%% file: main.tex
\documentclass[10pt,letterpaper,reqno,oneside]{amsbook}
\input{src/preamble.tex}
\begin{document}
\input{src/body.tex}
\end{document}

%% file: src/preamble.tex
\newif\ifKMfastsubmission
\KMfastsubmissiontrue
\ifKMfastsubmission\def\KMdisplayfamily{lmr}\else\def\KMdisplayfamily{qpl}\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\IfFileExists{t1qpl.fd}{}{\DeclareFontFamilySubstitution{T1}{qpl}{lmr}}
\usepackage[letterpaper,textwidth=6.58in,textheight=9.05in,centering,headheight=14pt,headsep=15pt,footskip=24pt]{geometry}
\usepackage{etoolbox,graphicx,needspace,amsmath,amssymb,amsthm,mathtools,amscd,mathrsfs,bm}
\input{src/packedfigures.tex}
\usepackage[table,dvipsnames]{xcolor}
\usepackage{array,booktabs,multirow,tabularx,longtable,makecell,enumitem,aliascnt,float,placeins,multicol,ragged2e,calc}
\usepackage{fancyhdr,setspace,listings,fvextra,newunicodechar,xurl}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,backgrounds,decorations.pathreplacing,matrix,patterns}
\usepackage[most]{tcolorbox}
\usepackage{caption}
\usepackage[nopatch=footnote]{microtype}
\usepackage[unicode,hidelinks,hypertexnames=false,pdfdisplaydoctitle=true,pdfauthor={Komorebi P.},pdftitle={The Komorebi Program: Algorithmic Langlands, Operator Theory, and Arithmetic Geometry},pdfsubject={From Invariant Subspaces and Spectral Reconstruction to Global Reciprocity and Exceptional Groups}]{hyperref}
\usepackage{bookmark}
\usepackage[nameinlink,noabbrev]{cleveref}
\DeclareFontFamily{TS1}{kmlmtt}{\hyphenchar\font=-1}
\DeclareFontShape{TS1}{kmlmtt}{m}{n}{<-> s*[0.87] ts1-lmtt10}{}
\DeclareFontFamily{U}{rsfs}{\skewchar\font127 }
\DeclareFontShape{U}{rsfs}{m}{n}{<-6>rsfs5<6-8>rsfs7<8->rsfs10}{}
\makeatletter
\patchcmd{\LT@output}{\vss}{\vfil}{\typeout{KM longtable glue patch 1 applied}}{}
\patchcmd{\LT@output}{\vss}{\vfil}{\typeout{KM longtable glue patch 2 applied}}{}
\let\AMSclassheads\ps@headings
\let\AMSsection\section \let\AMSsubsection\subsection \let\AMSsubsubsection\subsubsection
\let\KMbaseSection\cl@section \let\KMbaseChapter\cl@chapter
\let\KMbaseEq\theequation
\let\KMDeclareOperator\DeclareMathOperator
\let\KMunicode\newunicodechar
\newwrite\KMwriter
\newwrite\KMfigwriter
\newwrite\KMtabwriter
\def\KMopen#1{\ifx\@writefile\@gobbletwo\else
 \immediate\closeout\KMwriter
 \immediate\openout\KMwriter=\jobname.k#1\relax
 \let\tf@toc\KMwriter
 \immediate\closeout\KMfigwriter \immediate\openout\KMfigwriter=\jobname.f#1\relax
 \let\tf@lof\KMfigwriter
 \immediate\closeout\KMtabwriter \immediate\openout\KMtabwriter=\jobname.t#1\relax
 \let\tf@lot\KMtabwriter\fi}
\def\KMreadtable#1{%
  \ifKMfastsubmission
    \ifcsname KMseed/#1\endcsname\csname KMseed/#1\endcsname\fi
  \else\@input{\jobname.#1}\fi}%
\def\KMindex#1#2{\par\medskip\Needspace{10\baselineskip}\centerline{\small\scshape\color{KMnavy}\textls[45]{#1}}\medskip
 \begingroup\small\parskip=0pt\makeatletter\KMreadtable{#2\KMnumber}\par\endgroup\medskip}
\def\listoffigures{\KMindex{List of Figures}{f}}
\def\listoftables{\KMindex{List of Tables}{t}}
\def\KMtoc{\par\medskip\Needspace{10\baselineskip}\centerline{\small\scshape\color{KMnavy}\textls[45]{Contents of Chapter \KMchap}}\medskip
 \begingroup\small\parskip=0pt\makeatletter\KMreadtable{k\KMnumber}\par\endgroup\medskip}
\def\KMclear#1{\expandafter\let\csname #1\endcsname\@undefined}
\def\KMdropcheckpoint#1{\begingroup
  \expandafter\let\csname c@#1\endcsname\KMdropcheckpoint
  \def\@elt##1{\expandafter\ifx\csname c@##1\endcsname\KMdropcheckpoint
    \else\noexpand\@elt{##1}\fi}%
  \xdef\cl@@ckpt{\cl@@ckpt}\endgroup}
\def\KMreset#1{\KMdropcheckpoint{#1}\KMclear{#1}\KMclear{end#1}\KMclear{the#1}\KMclear{theH#1}\KMclear{c@#1}\KMclear{cl@#1}\KMclear{p@#1}\KMclear{AC@cnt@#1}}
\def\KMcurrentdest{\@currentHref}
\def\KMarticle{\bookmarksetup{depth=2}\def\toclevel@section{2}\def\toclevel@subsection{3}\def\toclevel@subsubsection{4}\def\toclevel@appendix{2}\let\cl@chapter\@empty \def\appendix{\par\setcounter{section}{0}\setcounter{subsection}{0}\def\thesection{\Alph{section}}}
 \def\thefigure{\arabic{figure}}\def\thetable{\arabic{table}}%
 \def\bibsection{\section*{\refname}}\def\refname{References}}
\def\KMhead{\global\topskip\normaltopskip\relax
 \def\@oddhead{\normalfont\footnotesize
 \rlap{\raisebox{-5.6pt}[0pt][0pt]{\color{KMrule}\rule{\textwidth}{.32pt}}}%
 \rlap{\color{KMnavy}\hyperlink{\KMguide}{\textsc{Part \KMpart}}}\hfil
 {\color{KMslate}\hyperlink{work\KMnumber}{\textsc{\KMchap.\enspace\KMrunning}}}\hfil
 \llap{\color{KMnavy}\fontfamily{\KMdisplayfamily}\small\bfseries\hyperlink{kmcontents}{\thepage}}}%
 \let\@evenhead\@oddhead\let\@oddfoot\@empty\let\@evenfoot\@empty}
\def\KMstart#1{%
 \clearpage\begingroup\def\KMnumber{#1}%
 \def\theHtable{w#1.\arabic{chapter}.\arabic{table}.\arabic{LT@tables}}%
 \bookmarksetup{depth=4}\def\toclevel@part{2}\def\toclevel@chapter{3}\def\toclevel@section{4}\def\toclevel@subsection{5}\def\toclevel@subsubsection{6}%
 \def\toclevel@appendix{3}\def\toclevel@figure{4}\def\toclevel@table{4}\typeout{START work #1 on page \thepage}%
 \global\let\cl@section\KMbaseSection\global\let\cl@chapter\KMbaseChapter
 \let\theequation\KMbaseEq
 \@for\KMct:=part,chapter,section,subsection,subsubsection,equation,figure,table,footnote,enumi,enumii\do{\setcounter{\KMct}{0}}%
 \setcounter{secnumdepth}{3}\setcounter{tocdepth}{1}
 \setcounter{topnumber}{2}\setcounter{bottomnumber}{1}\setcounter{totalnumber}{3}
 \let\DeclareMathOperator\KMDeclareOperator
 \let\newunicodechar\KMunicode
 \def\KMbegin{}\long\def\AtBeginDocument##1{\appto\KMbegin{##1}}
 \def\hypersetup##1{}\def\pagenumbering##1{}%
 \let\cleardoublepage\clearpage\let\cleartooddpage\clearpage
 \let\frontmatter\clearpage\let\mainmatter\clearpage\let\backmatter\clearpage
 \let\tableofcontents\KMtoc
 \if@filesw\immediate\write\@auxout{\string\KMopen{#1}}\fi
 \let\ps@headings\KMhead \let\AMSclassheads\KMhead
 \let\ps@plain\KMhead\pagestyle{headings}
 \def\KMtitle{}\def\KMauthor{}\def\KMdate{}\def\KMmsc{}\def\KMkeys{}\def\KMthanks{}
 \def\title{\@dblarg\KMtitlearg}\long\def\KMtitlearg[##1]##2{\def\KMtitle{##2}}
 \def\author{\@dblarg\KMauthorarg}\def\KMauthorarg[##1]##2{\def\KMauthor{##2}}
 \def\date##1{\def\KMdate{##1}}
 \def\subjclass{\@dblarg\KMscarg}\def\KMscarg[##1]##2{\def\KMmsc{##2}}
 \def\keywords##1{\def\KMkeys{##1}}\def\thanks##1{\def\KMthanks{##1}}
 \let\maketitle\KMprinttitle
 \def\abstract{\par\medskip\begin{quotation}\small\noindent{\color{KMnavy}\textsc{Overview.}}\enspace\ignorespaces}
 \def\endabstract{\par\end{quotation}\medskip}
 \theoremstyle{plain}\normalfont\normalsize\raggedbottom}
\def\KMprinttitle{\par\thispagestyle{plain}
 \begin{center}\vspace*{6pt}{\color{KMnavy}\fontfamily{\KMdisplayfamily}\fontsize{10.5}{14}\selectfont\scshape\textls[65]{Chapter \KMchap}\par}\vspace{10pt}
 \begingroup\KMdisplay\KMtitle\par\endgroup
 \end{center}\medskip
 \begingroup\normalfont\normalsize\noindent\KMbridge\par\endgroup\medskip
 \ifx\KMdate\@empty\else\par\noindent{\footnotesize\emph{Source edition.} \KMdate\par}\fi
 \ifx\KMmsc\@empty\else\par\noindent{\footnotesize\emph{Mathematics Subject Classification.} \KMmsc\par}\fi
 \ifx\KMkeys\@empty\else\par\noindent{\footnotesize\emph{Key words and phrases.} \KMkeys\par}\fi
 \ifx\KMthanks\@empty\else\par\noindent{\footnotesize\KMthanks\par}\fi
 \medskip}
\def\KMfinish{\clearpage\typeout{END work \KMnumber\space before page \thepage}\endgroup}
\makeatother

\DeclareFontFamily{T1}{kmlmtt}{\hyphenchar\font=-1}
\DeclareFontShape{T1}{kmlmtt}{m}{n}{<-> s*[0.87] ec-lmtt10}{}
\DeclareFontShape{T1}{kmlmtt}{m}{it}{<-> s*[0.87] ec-lmtti10}{}
\DeclareFontShape{T1}{kmlmtt}{m}{sl}{<-> s*[0.87] ec-lmtto10}{}
\DeclareFontShape{T1}{kmlmtt}{bx}{n}{<-> s*[0.87] ec-lmtk10}{}
\let\ManuscriptScript\mathscr
\crefname{boundary}{boundary}{boundaries}
\crefname{certificate}{numerical certificate}{numerical certificates}
\crefname{classicalinput}{classical input}{classical inputs}
\crefname{classical}{classical input}{classical inputs}
\crefname{conjecture}{conjecture}{conjectures}
\crefname{construction}{construction}{constructions}
\crefname{corollary}{corollary}{corollaries}
\crefname{definition}{definition}{definitions}
\crefname{example}{example}{examples}
\crefname{histcorollary}{historical corollary}{historical corollaries}
\crefname{histdefinition}{historical definition}{historical definitions}
\crefname{histexample}{historical example}{historical examples}
\crefname{histlemma}{historical lemma}{historical lemmas}
\crefname{histproposition}{historical proposition}{historical propositions}
\crefname{histremark}{historical remark}{historical remarks}
\crefname{histstandardfact}{historical standardfact}{historical standardfacts}
\crefname{histtheorem}{historical theorem}{historical theorems}
\crefname{lemma}{lemma}{lemmas}
\crefname{proposition}{proposition}{propositions}
\crefname{remark}{remark}{remarks}
\crefname{roadmap}{formalization target}{formalization targets}
\crefname{standardfact}{standard fact}{standard facts}
\crefname{theorem}{theorem}{theorems}
\definecolor{KMmist}{HTML}{E9EFF4}
\definecolor{KMumber}{HTML}{765019}
\definecolor{KMaqua}{HTML}{B2DBD5}
\definecolor{KMapricot}{HTML}{F1CA9A}
\definecolor{KMnavy}{HTML}{193F59}
\definecolor{KMteal}{HTML}{166358}
\definecolor{KMrust}{HTML}{893E29}
\definecolor{KMplum}{HTML}{764565}
\definecolor{KMochre}{HTML}{AC5818}
\definecolor{KMslate}{HTML}{495661}
\definecolor{KMrule}{HTML}{A6B6BE}
\definecolor{KMmint}{HTML}{E5F1EE}
\definecolor{KMsand}{HTML}{F6EBDD}
\DeclareCaptionFont{KMtag}{\color{KMnavy}\normalfont\small\scshape}
\newcommand{\KMevidence}[1]{\par\noindent{\normalfont\scshape\color{KMnavy}#1.}\enspace\ignorespaces}
\newcommand{\KMdisplay}{\color{KMnavy}\normalfont\fontfamily{\KMdisplayfamily}\fontsize{15.5}{19}\selectfont\bfseries\boldmath}
\newcommand{\KMfine}{\par\nobreak\vspace{5pt}\centerline{\color{KMslate}\rule{42pt}{.5pt}}\nobreak\vspace{7pt}}
\makeatletter
\newcommand{\KMstartapp}[2][Appendices]{%
  \par\clearpage\vspace*{5pt}%
  \noindent{\small\scshape\color{KMnavy}\hyperlink{kmappendices}{#1 to Chapter \KMchap}}\par
  \nobreak\vskip3pt{\color{KMrule}\hrule height .45pt}\nobreak\vskip7pt
  \noindent #2\par\nobreak\smallskip}
\newcommand{\KMletterheads}{%
  \let\KMoldseccnt\@seccntformat
  \def\KMletter@section{Appendix\noexpand\nobreakspace}%
  \def\@seccntformat##1{\csname KMletter@##1\endcsname\KMoldseccnt{##1}}%
  \let\KMoldsection\section
  \def\section{\par\Needspace{8\baselineskip}\@startsection{section}{1}\z@{1.05\linespacing\@plus.3\linespacing}{.5\linespacing}%
   {\normalfont\color{KMnavy}\large\bfseries\boldmath\centering}}}
\newcommand{\KMendletters}{\let\@seccntformat\KMoldseccnt\let\section\KMoldsection}
\makeatother
\newcommand{\KMrefrow}[3]{%
  \noindent\hbox to\linewidth{\hbox to 2.7em{\hyperlink{work#1}{\number#1\relax}\hfil}%
  #2\hfil{\color{KMnavy}#3}}\par}
\newcommand{\KMappletter}[2]{\hyperref[app:#1:#2]{\textbf{#2}}}
\newcommand{\KMguideentry}[2]{\par\noindent\hbox to\linewidth{\hyperlink{#1}{#2}\enspace\dotfill\enspace\hyperlink{#1}{\pageref*{#1}}}\par}

\makeatletter
\newcommand{\KMguardheads}{%
  \patchcmd{\section}{\normalfont\bfseries\centering}{\normalfont\color{KMnavy}\fontsize{11}{13}\selectfont\bfseries\centering}{}{\typeout{Custom section in \KMchap}}%

  \clubpenalty=3500 \widowpenalty=4500 \displaywidowpenalty=3500
  \pretocmd{\section}{\par\Needspace{8\baselineskip}}{}{\errmessage{Section guard}}%
  \pretocmd{\subsection}{\par\Needspace{5\baselineskip}}{}{\errmessage{Subsection guard}}}
\newcommand{\KMturn}{\par\FloatBarrier\Needspace{.48\textheight}}
\newcommand{\KMroute}[4][\S\S]{\par\noindent\hbox to\linewidth{%
 \hbox to 6.9em{{\color{KMnavy}\hyperref[#2]{#1\,#3}}\hfil}%
 \hyperref[#2]{#4}\enspace\dotfill\enspace\hyperref[#2]{\pageref*{#2}}}\par}
\newenvironment{KMrouteguide}{\par\bigskip\begingroup\small
 \setlength{\parindent}{0pt}\setlength{\parskip}{3.5pt}%
 {\scshape\color{KMnavy}Contents of Chapter \KMchap\par}
 \nobreak\vskip3pt{\color{KMrule}\hrule height .45pt}\nobreak\vskip3pt}%
 {\par\endgroup}
\def\KMflowchapter{%
  \def\chapter{\par\Needspace{9\baselineskip}\addvspace{1.35\baselineskip}%
     \@afterindenttrue\secdef\@chapter\@schapter}%
  \def\@makechapterhead##1{%
    \begingroup\normalfont\color{KMnavy}\large\bfseries\boldmath\centering
    \ifnum\c@secnumdepth>\m@ne \chaptername\nobreakspace\thechapter.\enspace\fi
    ##1\par\endgroup\nobreak\vskip 7pt}%
  \def\@makeschapterhead##1{%
    \begingroup\normalfont\color{KMnavy}\large\bfseries\boldmath\centering
    ##1\par\endgroup\nobreak\vskip 7pt}%
}
\def\KMflowpart{%
  \def\part{\par\clearpage\vspace*{5pt}%
     \secdef\KMnumberedpart\KMplainpart}%
}
\def\KMnumberedpart[#1]#2{%
  \ifnum\c@secnumdepth>-2\relax
    \refstepcounter{part}%
    \addcontentsline{toc}{part}{\partname\ \thepart.\protect\enspace\protect\noindent#1}%
    \begingroup\centering\normalfont\small\scshape
    {\color{KMnavy}\fontfamily{\KMdisplayfamily}\selectfont\textls[45]{\partname\ \thepart}}\par\endgroup\nobreak\vskip5pt
  \else\phantomsection\addcontentsline{toc}{part}{#1}\fi
  \KMpartheading{#2}}
\def\KMplainpart#1{%
  \phantomsection\addcontentsline{toc}{part}{\protect\noindent#1}\KMpartheading{#1}}
\def\KMpartheading#1{%
  \begingroup\normalfont\fontfamily{\KMdisplayfamily}\color{KMnavy}\fontsize{14}{17}\selectfont\bfseries\boldmath\centering #1\par\endgroup
  \nobreak\vskip8pt}
\def\KMflexfloats{%
  \renewcommand\topfraction{.85}\renewcommand\bottomfraction{.78}%
  \renewcommand\textfraction{.12}\renewcommand\floatpagefraction{.68}%
  \setlength\textfloatsep{13pt plus 3pt minus 3pt}%
  \setlength\intextsep{10pt plus 2pt minus 2pt}%
  \setlength\floatsep{10pt plus 2pt minus 2pt}}
\makeatother

\ifKMfastsubmission
  \input{src/cacheddata.tex}
\fi

%% file: src/packedfigures.tex
\expandafter\def\csname KMpacked/fig01-1\endcsname#1{\includegraphics[viewport=0.00000 421.17707 469.57443 676.36318,clip,#1]{plates/fig-c01.png}}
\expandafter\def\csname KMpacked/fig01-2\endcsname#1{\includegraphics[viewport=0.00000 0.00000 402.77807 171.59066,clip,#1]{plates/fig-c01.png}}
\expandafter\def\csname KMpacked/fig01-3\endcsname#1{\includegraphics[viewport=475.97409 175.99042 956.34793 421.17707,clip,#1]{plates/fig-c01.png}}
\expandafter\def\csname KMpacked/fig01-4\endcsname#1{\includegraphics[viewport=0.00000 676.36318 477.97398 933.94915,clip,#1]{plates/fig-c01.png}}
\expandafter\def\csname KMpacked/fig01-5\endcsname#1{\includegraphics[viewport=0.00000 171.59066 475.97409 421.17707,clip,#1]{plates/fig-c01.png}}
\expandafter\def\csname KMpacked/fig01-6\endcsname#1{\includegraphics[viewport=490.77328 936.34902 963.54754 1198.33476,clip,#1]{plates/fig-c01.png}}
\expandafter\def\csname KMpacked/fig01-7\endcsname#1{\includegraphics[viewport=0.00000 933.94915 490.77328 1198.33476,clip,#1]{plates/fig-c01.png}}
\expandafter\def\csname KMpacked/fig01-8\endcsname#1{\includegraphics[viewport=490.77328 1204.73441 965.14745 1467.12012,clip,#1]{plates/fig-c01.png}}
\expandafter\def\csname KMpacked/fig01-9\endcsname#1{\includegraphics[viewport=469.57443 421.97703 960.34771 676.36318,clip,#1]{plates/fig-c01.png}}
\expandafter\def\csname KMpacked/fig01-10\endcsname#1{\includegraphics[viewport=0.00000 1198.33476 490.77328 1467.12012,clip,#1]{plates/fig-c01.png}}
\expandafter\def\csname KMpacked/fig01-11\endcsname#1{\includegraphics[viewport=475.17413 1473.51978 896.35120 1762.30405,clip,#1]{plates/fig-c01.png}}
\expandafter\def\csname KMpacked/fig01-12\endcsname#1{\includegraphics[viewport=0.00000 1467.12012 475.17413 1762.30405,clip,#1]{plates/fig-c01.png}}
\expandafter\def\csname KMpacked/fig01-13\endcsname#1{\includegraphics[viewport=477.97398 676.36318 697.16204 933.94915,clip,#1]{plates/fig-c01.png}}
\expandafter\def\csname KMpacked/fig01-14\endcsname#1{\includegraphics[viewport=697.16204 690.76239 933.54917 933.94915,clip,#1]{plates/fig-c01.png}}
\expandafter\def\csname KMpacked/fig01-15\endcsname#1{\includegraphics[viewport=497.17293 1541.51607 954.34804 1829.50039,clip,#1]{plates/fig-c02.png}}
\expandafter\def\csname KMpacked/fig01-16\endcsname#1{\includegraphics[viewport=490.37330 229.18752 907.15061 470.77437,clip,#1]{plates/fig-c02.png}}
\expandafter\def\csname KMpacked/fig01-17\endcsname#1{\includegraphics[viewport=493.17315 981.54656 905.95068 1237.13265,clip,#1]{plates/fig-c02.png}}
\expandafter\def\csname KMpacked/fig01-18\endcsname#1{\includegraphics[viewport=0.00000 470.77437 428.37668 720.76076,clip,#1]{plates/fig-c02.png}}
\expandafter\def\csname KMpacked/fig01-19\endcsname#1{\includegraphics[viewport=452.77535 27.59850 927.94948 222.78787,clip,#1]{plates/fig-c02.png}}
\expandafter\def\csname KMpacked/fig01-20\endcsname#1{\includegraphics[viewport=0.00000 720.76076 479.17391 975.54689,clip,#1]{plates/fig-c02.png}}
\expandafter\def\csname KMpacked/fig01-21\endcsname#1{\includegraphics[viewport=0.00000 1237.13265 476.37406 1507.91790,clip,#1]{plates/fig-c02.png}}
\expandafter\def\csname KMpacked/fig01-22\endcsname#1{\includegraphics[viewport=428.37668 471.57433 896.35120 720.76076,clip,#1]{plates/fig-c02.png}}
\expandafter\def\csname KMpacked/fig01-23\endcsname#1{\includegraphics[viewport=0.00000 222.78787 490.37330 470.77437,clip,#1]{plates/fig-c02.png}}
\expandafter\def\csname KMpacked/fig01-24\endcsname#1{\includegraphics[viewport=0.00000 0.00000 452.77535 222.78787,clip,#1]{plates/fig-c02.png}}
\expandafter\def\csname KMpacked/fig01-25\endcsname#1{\includegraphics[viewport=476.37406 1246.33214 973.54700 1507.91790,clip,#1]{plates/fig-c02.png}}
\expandafter\def\csname KMpacked/fig01-26\endcsname#1{\includegraphics[viewport=479.17391 725.16052 976.34684 975.54689,clip,#1]{plates/fig-c02.png}}
\expandafter\def\csname KMpacked/fig01-27\endcsname#1{\includegraphics[viewport=0.00000 975.54689 493.17315 1237.13265,clip,#1]{plates/fig-c02.png}}
\expandafter\def\csname KMpacked/fig01-28\endcsname#1{\includegraphics[viewport=0.00000 1507.91790 497.17293 1829.50039,clip,#1]{plates/fig-c02.png}}
\expandafter\def\csname KMpacked/fig01-29\endcsname#1{\includegraphics[viewport=482.37374 575.56866 931.14930 802.75629,clip,#1]{plates/fig-c03.png}}
\expandafter\def\csname KMpacked/fig02-2\endcsname#1{\includegraphics[viewport=0.00000 139.59240 489.17337 329.98203,clip,#1]{plates/fig-c03.png}}
\expandafter\def\csname KMpacked/fig02-7\endcsname#1{\includegraphics[viewport=0.00000 329.98203 492.37319 543.57041,clip,#1]{plates/fig-c03.png}}
\expandafter\def\csname KMpacked/fig04-1\endcsname#1{\includegraphics[viewport=402.77807 8.79952 805.55614 139.59240,clip,#1]{plates/fig-c03.png}}
\expandafter\def\csname KMpacked/fig04-2\endcsname#1{\includegraphics[viewport=0.00000 1364.32572 482.37374 1673.90886,clip,#1]{plates/fig-c03.png}}
\expandafter\def\csname KMpacked/fig04-3\endcsname#1{\includegraphics[viewport=0.00000 1083.54101 482.37374 1364.32572,clip,#1]{plates/fig-c03.png}}
\expandafter\def\csname KMpacked/fig04-4\endcsname#1{\includegraphics[viewport=482.37374 1364.32572 964.74747 1673.90886,clip,#1]{plates/fig-c03.png}}
\expandafter\def\csname KMpacked/fig04-5\endcsname#1{\includegraphics[viewport=482.37374 1083.54101 964.74747 1364.32572,clip,#1]{plates/fig-c03.png}}
\expandafter\def\csname KMpacked/fig04-6\endcsname#1{\includegraphics[viewport=0.00000 802.75629 482.37374 1083.54101,clip,#1]{plates/fig-c03.png}}
\expandafter\def\csname KMpacked/fig04-7\endcsname#1{\includegraphics[viewport=492.37319 375.17957 895.15126 543.57041,clip,#1]{plates/fig-c03.png}}
\expandafter\def\csname KMpacked/fig04-8\endcsname#1{\includegraphics[viewport=489.17337 187.18981 891.95144 329.98203,clip,#1]{plates/fig-c03.png}}
\expandafter\def\csname KMpacked/fig05-1\endcsname#1{\includegraphics[viewport=0.00000 0.00000 402.77807 139.59240,clip,#1]{plates/fig-c03.png}}
\expandafter\def\csname KMpacked/fig05-2\endcsname#1{\includegraphics[viewport=0.00000 543.57041 482.37374 802.75629,clip,#1]{plates/fig-c03.png}}
\expandafter\def\csname KMpacked/fig05-3\endcsname#1{\includegraphics[viewport=482.37374 820.75531 964.74747 1083.54101,clip,#1]{plates/fig-c03.png}}
\expandafter\def\csname KMpacked/fig05-4\endcsname#1{\includegraphics[viewport=402.77807 7.99956 805.55614 144.79212,clip,#1]{plates/fig-c04.png}}
\expandafter\def\csname KMpacked/fig05-5\endcsname#1{\includegraphics[viewport=482.37374 756.75880 964.74747 1037.54351,clip,#1]{plates/fig-c04.png}}
\expandafter\def\csname KMpacked/fig05-6\endcsname#1{\includegraphics[viewport=0.00000 418.37722 482.37374 699.16193,clip,#1]{plates/fig-c04.png}}
\expandafter\def\csname KMpacked/fig05-8\endcsname#1{\includegraphics[viewport=0.00000 144.79212 482.37374 418.37722,clip,#1]{plates/fig-c04.png}}
\expandafter\def\csname KMpacked/fig05-9\endcsname#1{\includegraphics[viewport=482.37374 418.37722 964.74747 699.16193,clip,#1]{plates/fig-c04.png}}
\expandafter\def\csname KMpacked/fig05-10\endcsname#1{\includegraphics[viewport=482.37374 1041.14332 964.74747 1383.12470,clip,#1]{plates/fig-c04.png}}
\expandafter\def\csname KMpacked/fig05-11\endcsname#1{\includegraphics[viewport=0.00000 1753.90451 482.37374 2171.48177,clip,#1]{plates/fig-c04.png}}
\expandafter\def\csname KMpacked/fig05-12\endcsname#1{\includegraphics[viewport=482.37374 1408.32332 964.74747 1753.90451,clip,#1]{plates/fig-c04.png}}
\expandafter\def\csname KMpacked/fig06-1\endcsname#1{\includegraphics[viewport=0.00000 699.16193 482.37374 1037.54351,clip,#1]{plates/fig-c04.png}}
\expandafter\def\csname KMpacked/fig06-2\endcsname#1{\includegraphics[viewport=0.00000 1037.54351 482.37374 1383.12470,clip,#1]{plates/fig-c04.png}}
\expandafter\def\csname KMpacked/fig06-3\endcsname#1{\includegraphics[viewport=0.00000 1383.12470 482.37374 1753.90451,clip,#1]{plates/fig-c04.png}}
\expandafter\def\csname KMpacked/fig06-4\endcsname#1{\includegraphics[viewport=482.37374 1786.30275 964.74747 2171.48177,clip,#1]{plates/fig-c04.png}}
\expandafter\def\csname KMpacked/fig06-5\endcsname#1{\includegraphics[viewport=482.37374 250.78635 885.15181 418.37722,clip,#1]{plates/fig-c04.png}}
\expandafter\def\csname KMpacked/fig06-6\endcsname#1{\includegraphics[viewport=0.00000 0.00000 402.77807 144.79212,clip,#1]{plates/fig-c04.png}}
\expandafter\def\csname KMpacked/fig07-1\endcsname#1{\includegraphics[viewport=906.75063 339.58151 1435.12187 536.77078,clip,#1]{plates/fig-c05.png}}
\expandafter\def\csname KMpacked/fig07-2\endcsname#1{\includegraphics[viewport=0.00000 335.98171 528.37123 536.77078,clip,#1]{plates/fig-c05.png}}
\expandafter\def\csname KMpacked/fig07-3\endcsname#1{\includegraphics[viewport=1047.94295 558.36960 1576.31418 769.95808,clip,#1]{plates/fig-c05.png}}
\expandafter\def\csname KMpacked/fig07-4\endcsname#1{\includegraphics[viewport=402.77807 5.99967 805.55614 158.79135,clip,#1]{plates/fig-c05.png}}
\expandafter\def\csname KMpacked/fig07-5\endcsname#1{\includegraphics[viewport=519.57171 543.97038 1047.94295 769.95808,clip,#1]{plates/fig-c05.png}}
\expandafter\def\csname KMpacked/fig07-6\endcsname#1{\includegraphics[viewport=0.00000 536.77078 519.57171 769.95808,clip,#1]{plates/fig-c05.png}}
\expandafter\def\csname KMpacked/fig08-1\endcsname#1{\includegraphics[viewport=1121.53894 65.99641 1520.31723 158.79135,clip,#1]{plates/fig-c05.png}}
\expandafter\def\csname KMpacked/fig08-2\endcsname#1{\includegraphics[viewport=805.55614 5.99967 1121.53894 158.79135,clip,#1]{plates/fig-c05.png}}
\expandafter\def\csname KMpacked/fig08-3\endcsname#1{\includegraphics[viewport=773.55788 159.59131 1116.73920 335.98171,clip,#1]{plates/fig-c05.png}}
\expandafter\def\csname KMpacked/fig08-4\endcsname#1{\includegraphics[viewport=0.00000 158.79135 388.37885 335.98171,clip,#1]{plates/fig-c05.png}}
\expandafter\def\csname KMpacked/fig08-5\endcsname#1{\includegraphics[viewport=0.00000 0.00000 402.77807 158.79135,clip,#1]{plates/fig-c05.png}}
\expandafter\def\csname KMpacked/fig08-6\endcsname#1{\includegraphics[viewport=388.37885 159.59131 773.55788 335.98171,clip,#1]{plates/fig-c05.png}}
\expandafter\def\csname KMpacked/fig08-7\endcsname#1{\includegraphics[viewport=1116.73920 160.39127 1484.31919 335.98171,clip,#1]{plates/fig-c05.png}}
\expandafter\def\csname KMpacked/fig08-8\endcsname#1{\includegraphics[viewport=528.37123 338.78156 906.75063 536.77078,clip,#1]{plates/fig-c05.png}}
\expandafter\def\csname KMpacked/fig08-9\endcsname#1{\includegraphics[viewport=367.57999 317.98269 741.55963 493.17315,clip,#1]{plates/fig-c06.png}}
\expandafter\def\csname KMpacked/fig08-10\endcsname#1{\includegraphics[viewport=0.00000 493.17315 379.57933 668.76359,clip,#1]{plates/fig-c06.png}}
\expandafter\def\csname KMpacked/fig08-11\endcsname#1{\includegraphics[viewport=370.77981 669.56355 763.55843 845.15399,clip,#1]{plates/fig-c06.png}}
\expandafter\def\csname KMpacked/fig08-12\endcsname#1{\includegraphics[viewport=401.57814 1035.94360 774.35784 1213.13395,clip,#1]{plates/fig-c06.png}}
\expandafter\def\csname KMpacked/fig08-13\endcsname#1{\includegraphics[viewport=0.00000 668.76359 370.77981 845.15399,clip,#1]{plates/fig-c06.png}}
\expandafter\def\csname KMpacked/fig08-14\endcsname#1{\includegraphics[viewport=344.78123 845.95394 742.75956 1022.34434,clip,#1]{plates/fig-c06.png}}
\expandafter\def\csname KMpacked/fig08-15\endcsname#1{\includegraphics[viewport=0.00000 845.15399 344.78123 1022.34434,clip,#1]{plates/fig-c06.png}}
\expandafter\def\csname KMpacked/fig08-16\endcsname#1{\includegraphics[viewport=379.57933 493.17315 751.55908 668.76359,clip,#1]{plates/fig-c06.png}}
\expandafter\def\csname KMpacked/fig08-17\endcsname#1{\includegraphics[viewport=402.77807 21.99880 777.55767 157.59142,clip,#1]{plates/fig-c06.png}}
\expandafter\def\csname KMpacked/fig08-18\endcsname#1{\includegraphics[viewport=0.00000 157.59142 388.77883 317.58271,clip,#1]{plates/fig-c06.png}}
\expandafter\def\csname KMpacked/fig08-19\endcsname#1{\includegraphics[viewport=0.00000 1022.34434 401.57814 1213.13395,clip,#1]{plates/fig-c06.png}}
\expandafter\def\csname KMpacked/fig08-20\endcsname#1{\includegraphics[viewport=0.00000 317.58271 367.57999 493.17315,clip,#1]{plates/fig-c06.png}}
\expandafter\def\csname KMpacked/fig08-21\endcsname#1{\includegraphics[viewport=0.00000 0.00000 402.77807 157.59142,clip,#1]{plates/fig-c06.png}}
\expandafter\def\csname KMpacked/fig08-22\endcsname#1{\includegraphics[viewport=388.77883 158.79135 791.55690 317.58271,clip,#1]{plates/fig-c06.png}}
\expandafter\def\csname KMpacked/fig08-23\endcsname#1{\includegraphics[viewport=0.00000 591.16781 391.17870 767.55821,clip,#1]{plates/fig-c07.png}}
\expandafter\def\csname KMpacked/fig08-24\endcsname#1{\includegraphics[viewport=393.57857 944.74856 767.55821 1121.93892,clip,#1]{plates/fig-c07.png}}
\expandafter\def\csname KMpacked/fig08-25\endcsname#1{\includegraphics[viewport=0.00000 241.58685 379.57933 415.57737,clip,#1]{plates/fig-c07.png}}
\expandafter\def\csname KMpacked/fig08-26\endcsname#1{\includegraphics[viewport=369.17990 768.35817 762.35849 944.74856,clip,#1]{plates/fig-c07.png}}
\expandafter\def\csname KMpacked/fig08-27\endcsname#1{\includegraphics[viewport=0.00000 944.74856 393.57857 1121.93892,clip,#1]{plates/fig-c07.png}}
\expandafter\def\csname KMpacked/fig08-28\endcsname#1{\includegraphics[viewport=379.57933 257.98595 782.35740 415.57737,clip,#1]{plates/fig-c07.png}}
\expandafter\def\csname KMpacked/fig08-29\endcsname#1{\includegraphics[viewport=0.00000 415.57737 399.57825 591.16781,clip,#1]{plates/fig-c07.png}}
\expandafter\def\csname KMpacked/fig08-30\endcsname#1{\includegraphics[viewport=0.00000 767.55821 369.17990 944.74856,clip,#1]{plates/fig-c07.png}}
\expandafter\def\csname KMpacked/fig08-31\endcsname#1{\includegraphics[viewport=402.77807 139.59240 718.76087 241.58685,clip,#1]{plates/fig-c07.png}}
\expandafter\def\csname KMpacked/fig08-32\endcsname#1{\includegraphics[viewport=0.00000 0.00000 315.98280 101.99445,clip,#1]{plates/fig-c07.png}}
\expandafter\def\csname KMpacked/fig08-33\endcsname#1{\includegraphics[viewport=315.98280 0.00000 631.96559 101.99445,clip,#1]{plates/fig-c07.png}}
\expandafter\def\csname KMpacked/fig08-34\endcsname#1{\includegraphics[viewport=399.57825 415.57737 781.95743 591.16781,clip,#1]{plates/fig-c07.png}}
\expandafter\def\csname KMpacked/fig08-35\endcsname#1{\includegraphics[viewport=0.00000 101.99445 402.77807 241.58685,clip,#1]{plates/fig-c07.png}}
\expandafter\def\csname KMpacked/fig08-36\endcsname#1{\includegraphics[viewport=391.17870 591.16781 750.75913 767.55821,clip,#1]{plates/fig-c07.png}}
\expandafter\def\csname KMpacked/fig08-37\endcsname#1{\includegraphics[viewport=458.77502 120.39345 861.55309 251.98628,clip,#1]{plates/fig-c08.png}}
\expandafter\def\csname KMpacked/fig09-1\endcsname#1{\includegraphics[viewport=458.77502 1522.71710 917.55004 1778.30318,clip,#1]{plates/fig-c08.png}}
\expandafter\def\csname KMpacked/fig09-2\endcsname#1{\includegraphics[viewport=0.00000 1259.93140 458.77502 1515.51749,clip,#1]{plates/fig-c08.png}}
\expandafter\def\csname KMpacked/fig09-3\endcsname#1{\includegraphics[viewport=458.77502 1263.53121 917.55004 1515.51749,clip,#1]{plates/fig-c08.png}}
\expandafter\def\csname KMpacked/fig09-4\endcsname#1{\includegraphics[viewport=0.00000 1007.94512 458.77502 1259.93140,clip,#1]{plates/fig-c08.png}}
\expandafter\def\csname KMpacked/fig09-5\endcsname#1{\includegraphics[viewport=458.77502 1007.94512 917.55004 1259.93140,clip,#1]{plates/fig-c08.png}}
\expandafter\def\csname KMpacked/fig09-6\endcsname#1{\includegraphics[viewport=0.00000 755.95884 458.77502 1007.94512,clip,#1]{plates/fig-c08.png}}
\expandafter\def\csname KMpacked/fig09-7\endcsname#1{\includegraphics[viewport=458.77502 755.95884 917.55004 1007.94512,clip,#1]{plates/fig-c08.png}}
\expandafter\def\csname KMpacked/fig09-8\endcsname#1{\includegraphics[viewport=0.00000 503.97256 458.77502 755.95884,clip,#1]{plates/fig-c08.png}}
\expandafter\def\csname KMpacked/fig09-9\endcsname#1{\includegraphics[viewport=458.77502 503.97256 917.55004 755.95884,clip,#1]{plates/fig-c08.png}}
\expandafter\def\csname KMpacked/fig09-10\endcsname#1{\includegraphics[viewport=0.00000 251.98628 458.77502 503.97256,clip,#1]{plates/fig-c08.png}}
\expandafter\def\csname KMpacked/fig09-11\endcsname#1{\includegraphics[viewport=458.77502 251.98628 917.55004 503.97256,clip,#1]{plates/fig-c08.png}}
\expandafter\def\csname KMpacked/fig09-12\endcsname#1{\includegraphics[viewport=0.00000 1515.51749 458.77502 1778.30318,clip,#1]{plates/fig-c08.png}}
\expandafter\def\csname KMpacked/fig09-13\endcsname#1{\includegraphics[viewport=0.00000 0.00000 458.77502 251.98628,clip,#1]{plates/fig-c08.png}}
\expandafter\def\csname KMpacked/fig09-14\endcsname#1{\includegraphics[viewport=712.36122 854.35349 1171.13624 1106.33977,clip,#1]{plates/fig-c09.png}}
\expandafter\def\csname KMpacked/fig13-1\endcsname#1{\includegraphics[viewport=0.00000 0.00000 677.96309 260.38582,clip,#1]{plates/fig-c09.png}}
\expandafter\def\csname KMpacked/fig13-2\endcsname#1{\includegraphics[viewport=762.75847 1710.30688 1259.93140 2042.68879,clip,#1]{plates/fig-c09.png}}
\expandafter\def\csname KMpacked/fig13-3\endcsname#1{\includegraphics[viewport=0.00000 260.38582 677.96309 527.97125,clip,#1]{plates/fig-c09.png}}
\expandafter\def\csname KMpacked/fig13-4\endcsname#1{\includegraphics[viewport=677.96309 260.38582 1355.92618 527.97125,clip,#1]{plates/fig-c09.png}}
\expandafter\def\csname KMpacked/fig13-5\endcsname#1{\includegraphics[viewport=715.56104 1120.73898 1242.33236 1395.52402,clip,#1]{plates/fig-c09.png}}
\expandafter\def\csname KMpacked/fig13-6\endcsname#1{\includegraphics[viewport=680.36296 1417.12285 1331.92748 1699.10749,clip,#1]{plates/fig-c09.png}}
\expandafter\def\csname KMpacked/fig13-7\endcsname#1{\includegraphics[viewport=0.00000 1699.10749 762.75847 2042.68879,clip,#1]{plates/fig-c09.png}}
\expandafter\def\csname KMpacked/fig13-8\endcsname#1{\includegraphics[viewport=0.00000 817.15551 712.36122 1106.33977,clip,#1]{plates/fig-c09.png}}
\expandafter\def\csname KMpacked/fig13-9\endcsname#1{\includegraphics[viewport=0.00000 1106.33977 715.56104 1395.52402,clip,#1]{plates/fig-c09.png}}
\expandafter\def\csname KMpacked/fig13-10\endcsname#1{\includegraphics[viewport=692.36230 557.96962 1361.92585 817.15551,clip,#1]{plates/fig-c09.png}}
\expandafter\def\csname KMpacked/fig13-11\endcsname#1{\includegraphics[viewport=677.96309 1.19993 1347.52663 260.38582,clip,#1]{plates/fig-c09.png}}
\expandafter\def\csname KMpacked/fig13-12\endcsname#1{\includegraphics[viewport=0.00000 1395.52402 680.36296 1699.10749,clip,#1]{plates/fig-c09.png}}
\expandafter\def\csname KMpacked/fig13-13\endcsname#1{\includegraphics[viewport=0.00000 527.97125 692.36230 817.15551,clip,#1]{plates/fig-c09.png}}
\expandafter\def\csname KMpacked/fig13-14\endcsname#1{\includegraphics[viewport=1427.92226 71.99608 2105.88535 339.58151,clip,#1]{plates/fig-c10.png}}
\expandafter\def\csname KMpacked/fig13-15\endcsname#1{\includegraphics[viewport=0.00000 0.00000 641.96505 339.58151,clip,#1]{plates/fig-c10.png}}
\expandafter\def\csname KMpacked/fig13-16\endcsname#1{\includegraphics[viewport=685.16270 1177.13591 1370.32539 1660.70958,clip,#1]{plates/fig-c10.png}}
\expandafter\def\csname KMpacked/fig13-17\endcsname#1{\includegraphics[viewport=0.00000 1141.13787 685.16270 1660.70958,clip,#1]{plates/fig-c10.png}}
\expandafter\def\csname KMpacked/fig13-18\endcsname#1{\includegraphics[viewport=2098.68574 1198.73474 2564.26039 1660.70958,clip,#1]{plates/fig-c10.png}}
\expandafter\def\csname KMpacked/fig13-19\endcsname#1{\includegraphics[viewport=521.17163 736.75989 1249.53197 1141.13787,clip,#1]{plates/fig-c10.png}}
\expandafter\def\csname KMpacked/fig13-20\endcsname#1{\includegraphics[viewport=1514.31755 346.78112 2242.67790 700.76185,clip,#1]{plates/fig-c10.png}}
\expandafter\def\csname KMpacked/fig13-21\endcsname#1{\includegraphics[viewport=0.00000 339.58151 728.36034 700.76185,clip,#1]{plates/fig-c10.png}}
\expandafter\def\csname KMpacked/fig13-22\endcsname#1{\includegraphics[viewport=0.00000 700.76185 521.17163 1141.13787,clip,#1]{plates/fig-c10.png}}
\expandafter\def\csname KMpacked/fig13-23\endcsname#1{\includegraphics[viewport=1249.53197 736.75989 1920.29545 1141.13787,clip,#1]{plates/fig-c10.png}}
\expandafter\def\csname KMpacked/fig13-24\endcsname#1{\includegraphics[viewport=1370.32539 1198.73474 2098.68574 1660.70958,clip,#1]{plates/fig-c10.png}}
\expandafter\def\csname KMpacked/fig13b-1\endcsname#1{\includegraphics[viewport=1920.29545 747.55930 2511.86324 1141.13787,clip,#1]{plates/fig-c10.png}}
\expandafter\def\csname KMpacked/fig13b-2\endcsname#1{\includegraphics[viewport=728.36034 346.78112 1514.31755 700.76185,clip,#1]{plates/fig-c10.png}}
\expandafter\def\csname KMpacked/fig13b-3\endcsname#1{\includegraphics[viewport=641.96505 28.79843 1427.92226 339.58151,clip,#1]{plates/fig-c10.png}}
\expandafter\def\csname KMpacked/fig13b-4\endcsname#1{\includegraphics[viewport=735.55995 641.56507 1521.51716 952.34815,clip,#1]{plates/fig-c11.png}}
\expandafter\def\csname KMpacked/fig13b-5\endcsname#1{\includegraphics[viewport=0.00000 310.78308 785.95721 621.56616,clip,#1]{plates/fig-c11.png}}
\expandafter\def\csname KMpacked/fig13b-6\endcsname#1{\includegraphics[viewport=785.95721 310.78308 1571.91442 621.56616,clip,#1]{plates/fig-c11.png}}
\expandafter\def\csname KMpacked/fig13b-7\endcsname#1{\includegraphics[viewport=0.00000 0.00000 785.95721 310.78308,clip,#1]{plates/fig-c11.png}}
\expandafter\def\csname KMpacked/fig13b-8\endcsname#1{\includegraphics[viewport=785.95721 0.00000 1571.91442 310.78308,clip,#1]{plates/fig-c11.png}}
\expandafter\def\csname KMpacked/fig14-1\endcsname#1{\includegraphics[viewport=0.00000 952.34815 913.15028 1289.12981,clip,#1]{plates/fig-c11.png}}
\expandafter\def\csname KMpacked/fig14-2\endcsname#1{\includegraphics[viewport=0.00000 621.56616 735.55995 952.34815,clip,#1]{plates/fig-c11.png}}
\expandafter\def\csname KMpacked/fig14-3\endcsname#1{\includegraphics[viewport=728.76032 1294.72951 1656.30982 1636.31091,clip,#1]{plates/fig-c11.png}}
\expandafter\def\csname KMpacked/fig14-4\endcsname#1{\includegraphics[viewport=0.00000 1289.12981 728.76032 1636.31091,clip,#1]{plates/fig-c11.png}}
\expandafter\def\csname KMpacked/fig14-5\endcsname#1{\includegraphics[viewport=0.00000 2131.48395 911.55037 2642.25614,clip,#1]{plates/fig-c11.png}}
\expandafter\def\csname KMpacked/fig14-6\endcsname#1{\includegraphics[viewport=911.55037 2145.48319 1824.70066 2642.25614,clip,#1]{plates/fig-c11.png}}
\expandafter\def\csname KMpacked/fig14-7\endcsname#1{\includegraphics[viewport=913.15028 1669.50910 1641.91061 2131.48395,clip,#1]{plates/fig-c11.png}}
\expandafter\def\csname KMpacked/fig14-8\endcsname#1{\includegraphics[viewport=0.00000 1636.31091 913.15028 2131.48395,clip,#1]{plates/fig-c11.png}}
\expandafter\def\csname KMpacked/fig14-9\endcsname#1{\includegraphics[viewport=913.15028 954.74802 1826.30057 1289.12981,clip,#1]{plates/fig-c11.png}}
\expandafter\def\csname KMpacked/fig14-10\endcsname#1{\includegraphics[viewport=1825.90059 676.36318 2753.45009 1017.94458,clip,#1]{plates/fig-c12.png}}
\expandafter\def\csname KMpacked/fig14-11\endcsname#1{\includegraphics[viewport=912.75031 1391.52424 1840.69978 1959.09334,clip,#1]{plates/fig-c12.png}}
\expandafter\def\csname KMpacked/fig14-12\endcsname#1{\includegraphics[viewport=913.55026 0.00000 1826.70055 336.78166,clip,#1]{plates/fig-c12.png}}
\expandafter\def\csname KMpacked/fig14-13\endcsname#1{\includegraphics[viewport=0.00000 0.00000 913.55026 336.78166,clip,#1]{plates/fig-c12.png}}
\expandafter\def\csname KMpacked/fig14-14\endcsname#1{\includegraphics[viewport=1641.91061 1023.54427 2555.06089 1370.72537,clip,#1]{plates/fig-c12.png}}
\expandafter\def\csname KMpacked/fig14-15\endcsname#1{\includegraphics[viewport=728.76032 1020.74443 1641.91061 1370.72537,clip,#1]{plates/fig-c12.png}}
\expandafter\def\csname KMpacked/fig14-16\endcsname#1{\includegraphics[viewport=0.00000 675.96320 913.15028 1017.94458,clip,#1]{plates/fig-c12.png}}
\expandafter\def\csname KMpacked/fig14-17\endcsname#1{\includegraphics[viewport=0.00000 336.78166 927.54950 675.96320,clip,#1]{plates/fig-c12.png}}
\expandafter\def\csname KMpacked/fig14-18\endcsname#1{\includegraphics[viewport=927.54950 336.78166 1855.09900 675.96320,clip,#1]{plates/fig-c12.png}}
\expandafter\def\csname KMpacked/fig14-19\endcsname#1{\includegraphics[viewport=1855.09900 340.38147 2765.04946 675.96320,clip,#1]{plates/fig-c12.png}}
\expandafter\def\csname KMpacked/fig14-20\endcsname#1{\includegraphics[viewport=1840.69978 1463.52032 2753.05011 1959.09334,clip,#1]{plates/fig-c12.png}}
\expandafter\def\csname KMpacked/fig14-21\endcsname#1{\includegraphics[viewport=0.00000 1370.72537 912.75031 1959.09334,clip,#1]{plates/fig-c12.png}}
\expandafter\def\csname KMpacked/fig14-22\endcsname#1{\includegraphics[viewport=913.15028 675.96320 1825.90059 1017.94458,clip,#1]{plates/fig-c12.png}}
\expandafter\def\csname KMpacked/fig14-23\endcsname#1{\includegraphics[viewport=0.00000 1017.94458 728.76032 1370.72537,clip,#1]{plates/fig-c12.png}}
\expandafter\def\csname KMpacked/fig14-24\endcsname#1{\includegraphics[viewport=0.00000 2059.88785 739.95971 2462.66592,clip,#1]{plates/fig-c13.png}}
\expandafter\def\csname KMpacked/fig14-25\endcsname#1{\includegraphics[viewport=913.15028 1009.94501 1641.91061 1351.52642,clip,#1]{plates/fig-c13.png}}
\expandafter\def\csname KMpacked/fig15-1\endcsname#1{\includegraphics[viewport=0.00000 1701.50736 739.95971 2059.88785,clip,#1]{plates/fig-c13.png}}
\expandafter\def\csname KMpacked/fig15-2\endcsname#1{\includegraphics[viewport=0.00000 669.96352 906.35065 1009.94501,clip,#1]{plates/fig-c13.png}}
\expandafter\def\csname KMpacked/fig15-3\endcsname#1{\includegraphics[viewport=841.15420 335.98171 1682.30841 669.96352,clip,#1]{plates/fig-c13.png}}
\expandafter\def\csname KMpacked/fig15-4\endcsname#1{\includegraphics[viewport=841.15420 5.19972 1682.30841 333.18186,clip,#1]{plates/fig-c13.png}}
\expandafter\def\csname KMpacked/fig15-5\endcsname#1{\includegraphics[viewport=0.00000 1009.94501 913.15028 1351.52642,clip,#1]{plates/fig-c13.png}}
\expandafter\def\csname KMpacked/fig15-6\endcsname#1{\includegraphics[viewport=867.95274 1358.72602 1707.10706 1701.50736,clip,#1]{plates/fig-c13.png}}
\expandafter\def\csname KMpacked/fig15-7\endcsname#1{\includegraphics[viewport=906.35065 673.96331 1675.50878 1009.94501,clip,#1]{plates/fig-c13.png}}
\expandafter\def\csname KMpacked/fig15-8\endcsname#1{\includegraphics[viewport=0.00000 1351.52642 867.95274 1701.50736,clip,#1]{plates/fig-c13.png}}
\expandafter\def\csname KMpacked/fig15-9\endcsname#1{\includegraphics[viewport=739.95971 1702.30732 1593.11326 2059.88785,clip,#1]{plates/fig-c13.png}}
\expandafter\def\csname KMpacked/fig15-10\endcsname#1{\includegraphics[viewport=0.00000 333.18186 841.15420 669.96352,clip,#1]{plates/fig-c13.png}}
\expandafter\def\csname KMpacked/fig15-11\endcsname#1{\includegraphics[viewport=739.95971 2076.68694 1575.91420 2462.66592,clip,#1]{plates/fig-c13.png}}
\expandafter\def\csname KMpacked/fig15-12\endcsname#1{\includegraphics[viewport=0.00000 0.00000 841.15420 333.18186,clip,#1]{plates/fig-c13.png}}
\expandafter\def\csname KMpacked/fig15-13\endcsname#1{\includegraphics[viewport=739.95971 1373.92520 1581.11392 1721.90625,clip,#1]{plates/fig-c14.png}}
\expandafter\def\csname KMpacked/fig15-14\endcsname#1{\includegraphics[viewport=925.14963 682.36285 1766.70381 1016.34467,clip,#1]{plates/fig-c14.png}}
\expandafter\def\csname KMpacked/fig15-15\endcsname#1{\includegraphics[viewport=925.14963 5.99967 1755.90440 337.98160,clip,#1]{plates/fig-c14.png}}
\expandafter\def\csname KMpacked/fig15-16\endcsname#1{\includegraphics[viewport=925.54961 342.78134 1766.70381 676.76315,clip,#1]{plates/fig-c14.png}}
\expandafter\def\csname KMpacked/fig15-17\endcsname#1{\includegraphics[viewport=739.95971 1733.10564 1564.31483 2091.48613,clip,#1]{plates/fig-c14.png}}
\expandafter\def\csname KMpacked/fig15-18\endcsname#1{\includegraphics[viewport=765.95830 2125.88426 1505.91801 2500.66385,clip,#1]{plates/fig-c14.png}}
\expandafter\def\csname KMpacked/fig15-19\endcsname#1{\includegraphics[viewport=0.00000 1721.90625 739.95971 2091.48613,clip,#1]{plates/fig-c14.png}}
\expandafter\def\csname KMpacked/fig16-1\endcsname#1{\includegraphics[viewport=0.00000 1363.52576 739.95971 1721.90625,clip,#1]{plates/fig-c14.png}}
\expandafter\def\csname KMpacked/fig16-2\endcsname#1{\includegraphics[viewport=0.00000 676.76315 925.14963 1016.34467,clip,#1]{plates/fig-c14.png}}
\expandafter\def\csname KMpacked/fig16-3\endcsname#1{\includegraphics[viewport=0.00000 1016.34467 739.95971 1363.52576,clip,#1]{plates/fig-c14.png}}
\expandafter\def\csname KMpacked/fig16-4\endcsname#1{\includegraphics[viewport=0.00000 0.00000 925.14963 337.98160,clip,#1]{plates/fig-c14.png}}
\expandafter\def\csname KMpacked/fig16-5\endcsname#1{\includegraphics[viewport=0.00000 2091.48613 765.95830 2500.66385,clip,#1]{plates/fig-c14.png}}
\expandafter\def\csname KMpacked/fig16-6\endcsname#1{\includegraphics[viewport=0.00000 337.98160 925.54961 676.76315,clip,#1]{plates/fig-c14.png}}
\expandafter\def\csname KMpacked/fig16-7\endcsname#1{\includegraphics[viewport=739.95971 1021.94436 1661.50954 1363.52576,clip,#1]{plates/fig-c14.png}}
\expandafter\def\csname KMpacked/fig16-8\endcsname#1{\includegraphics[viewport=927.54950 327.98214 1667.50921 663.96385,clip,#1]{plates/fig-c15.png}}
\expandafter\def\csname KMpacked/fig16-9\endcsname#1{\includegraphics[viewport=739.95971 664.76381 1665.50932 1005.54525,clip,#1]{plates/fig-c15.png}}
\expandafter\def\csname KMpacked/fig16-10\endcsname#1{\includegraphics[viewport=0.00000 0.00000 927.94948 325.98225,clip,#1]{plates/fig-c15.png}}
\expandafter\def\csname KMpacked/fig16-11\endcsname#1{\includegraphics[viewport=778.35762 1766.30383 1598.31298 2145.88317,clip,#1]{plates/fig-c15.png}}
\expandafter\def\csname KMpacked/fig16b-1\endcsname#1{\includegraphics[viewport=927.54950 2160.68236 1861.89863 2655.45543,clip,#1]{plates/fig-c15.png}}
\expandafter\def\csname KMpacked/fig16b-2\endcsname#1{\includegraphics[viewport=0.00000 2145.88317 927.54950 2655.45543,clip,#1]{plates/fig-c15.png}}
\expandafter\def\csname KMpacked/fig16b-3\endcsname#1{\includegraphics[viewport=0.00000 325.98225 927.54950 663.96385,clip,#1]{plates/fig-c15.png}}
\expandafter\def\csname KMpacked/fig16b-4\endcsname#1{\includegraphics[viewport=0.00000 1363.92574 819.55538 1740.30525,clip,#1]{plates/fig-c15.png}}
\expandafter\def\csname KMpacked/fig16b-5\endcsname#1{\includegraphics[viewport=927.94948 31.19830 1848.29937 325.98225,clip,#1]{plates/fig-c15.png}}
\expandafter\def\csname KMpacked/fig16b-6\endcsname#1{\includegraphics[viewport=739.95971 1022.34434 1667.50921 1363.92574,clip,#1]{plates/fig-c15.png}}
\expandafter\def\csname KMpacked/fig16b-7\endcsname#1{\includegraphics[viewport=819.55538 1381.92476 1559.51509 1740.30525,clip,#1]{plates/fig-c15.png}}
\expandafter\def\csname KMpacked/fig16b-8\endcsname#1{\includegraphics[viewport=0.00000 1740.30525 778.35762 2145.88317,clip,#1]{plates/fig-c15.png}}
\expandafter\def\csname KMpacked/fig16b-9\endcsname#1{\includegraphics[viewport=0.00000 1005.54525 739.95971 1363.92574,clip,#1]{plates/fig-c15.png}}
\expandafter\def\csname KMpacked/fig16b-10\endcsname#1{\includegraphics[viewport=0.00000 663.96385 739.95971 1005.54525,clip,#1]{plates/fig-c15.png}}
\expandafter\def\csname KMpacked/fig16b-11\endcsname#1{\includegraphics[viewport=1355.12622 1501.51825 2095.08593 1871.09813,clip,#1]{plates/fig-c16.png}}
\expandafter\def\csname KMpacked/fig17-1\endcsname#1{\includegraphics[viewport=1766.70381 1023.14430 2505.06361 1375.92509,clip,#1]{plates/fig-c16.png}}
\expandafter\def\csname KMpacked/fig17-2\endcsname#1{\includegraphics[viewport=927.54950 1023.14430 1766.70381 1375.92509,clip,#1]{plates/fig-c16.png}}
\expandafter\def\csname KMpacked/fig17-3\endcsname#1{\includegraphics[viewport=0.00000 1020.34445 927.54950 1375.92509,clip,#1]{plates/fig-c16.png}}
\expandafter\def\csname KMpacked/fig17-4\endcsname#1{\includegraphics[viewport=1459.92052 680.36296 2387.47002 1020.34445,clip,#1]{plates/fig-c16.png}}
\expandafter\def\csname KMpacked/fig17-5\endcsname#1{\includegraphics[viewport=927.54950 339.18153 1854.69902 677.96309,clip,#1]{plates/fig-c16.png}}
\expandafter\def\csname KMpacked/fig17-6\endcsname#1{\includegraphics[viewport=891.55146 1464.72025 1355.12622 1871.09813,clip,#1]{plates/fig-c16.png}}
\expandafter\def\csname KMpacked/fig17-7\endcsname#1{\includegraphics[viewport=0.00000 1375.92509 891.55146 1871.09813,clip,#1]{plates/fig-c16.png}}
\expandafter\def\csname KMpacked/fig17-8\endcsname#1{\includegraphics[viewport=1649.91017 7.59959 2380.67039 337.98160,clip,#1]{plates/fig-c16.png}}
\expandafter\def\csname KMpacked/fig17-9\endcsname#1{\includegraphics[viewport=0.00000 337.98160 927.54950 677.96309,clip,#1]{plates/fig-c16.png}}
\expandafter\def\csname KMpacked/fig17-10\endcsname#1{\includegraphics[viewport=0.00000 677.96309 730.76021 1020.34445,clip,#1]{plates/fig-c16.png}}
\expandafter\def\csname KMpacked/fig17-11\endcsname#1{\includegraphics[viewport=0.00000 0.00000 927.54950 337.98160,clip,#1]{plates/fig-c16.png}}
\expandafter\def\csname KMpacked/fig17-12\endcsname#1{\includegraphics[viewport=927.54950 4.39976 1649.91017 337.98160,clip,#1]{plates/fig-c16.png}}
\expandafter\def\csname KMpacked/fig17-13\endcsname#1{\includegraphics[viewport=730.76021 678.76305 1459.92052 1020.34445,clip,#1]{plates/fig-c16.png}}
\expandafter\def\csname KMpacked/fig17-14\endcsname#1{\includegraphics[viewport=0.00000 1626.31146 481.97376 2023.08985,clip,#1]{plates/fig-c17.png}}
\expandafter\def\csname KMpacked/fig17-15\endcsname#1{\includegraphics[viewport=0.00000 0.00000 909.55048 261.58576,clip,#1]{plates/fig-c17.png}}
\expandafter\def\csname KMpacked/fig17-16\endcsname#1{\includegraphics[viewport=927.54950 601.56725 1630.31124 931.94926,clip,#1]{plates/fig-c17.png}}
\expandafter\def\csname KMpacked/fig17-17\endcsname#1{\includegraphics[viewport=0.00000 2023.08985 890.75150 2560.66059,clip,#1]{plates/fig-c17.png}}
\expandafter\def\csname KMpacked/fig17-18\endcsname#1{\includegraphics[viewport=890.75150 2102.68552 1782.30296 2560.66059,clip,#1]{plates/fig-c17.png}}
\expandafter\def\csname KMpacked/fig17-19\endcsname#1{\includegraphics[viewport=927.54950 943.14865 1660.70958 1273.53066,clip,#1]{plates/fig-c17.png}}
\expandafter\def\csname KMpacked/fig17-20\endcsname#1{\includegraphics[viewport=481.97376 1627.91137 1035.94360 2023.08985,clip,#1]{plates/fig-c17.png}}
\expandafter\def\csname KMpacked/fig17-21\endcsname#1{\includegraphics[viewport=707.96146 269.98530 1606.71252 590.36786,clip,#1]{plates/fig-c17.png}}
\expandafter\def\csname KMpacked/fig17-22\endcsname#1{\includegraphics[viewport=0.00000 261.58576 707.96146 590.36786,clip,#1]{plates/fig-c17.png}}
\expandafter\def\csname KMpacked/fig17-23\endcsname#1{\includegraphics[viewport=0.00000 931.94926 927.54950 1273.53066,clip,#1]{plates/fig-c17.png}}
\expandafter\def\csname KMpacked/fig17-24\endcsname#1{\includegraphics[viewport=0.00000 590.36786 927.54950 931.94926,clip,#1]{plates/fig-c17.png}}
\expandafter\def\csname KMpacked/fig17-25\endcsname#1{\includegraphics[viewport=1035.94360 1670.30906 1753.50453 2023.08985,clip,#1]{plates/fig-c17.png}}
\expandafter\def\csname KMpacked/fig17-26\endcsname#1{\includegraphics[viewport=0.00000 1273.53066 857.55331 1626.31146,clip,#1]{plates/fig-c17.png}}
\expandafter\def\csname KMpacked/fig17-27\endcsname#1{\includegraphics[viewport=857.55331 1273.53066 1575.11424 1626.31146,clip,#1]{plates/fig-c17.png}}
\expandafter\def\csname KMpacked/fig18-1\endcsname#1{\includegraphics[viewport=1511.91768 697.56202 2246.67768 1050.34281,clip,#1]{plates/fig-c18.png}}
\expandafter\def\csname KMpacked/fig18-2\endcsname#1{\includegraphics[viewport=1524.31701 1055.94251 2281.47579 1413.12306,clip,#1]{plates/fig-c18.png}}
\expandafter\def\csname KMpacked/fig18-3\endcsname#1{\includegraphics[viewport=0.00000 693.16226 755.95884 1050.34281,clip,#1]{plates/fig-c18.png}}
\expandafter\def\csname KMpacked/fig18-4\endcsname#1{\includegraphics[viewport=765.95830 1055.94251 1524.31701 1413.12306,clip,#1]{plates/fig-c18.png}}
\expandafter\def\csname KMpacked/fig18-5\endcsname#1{\includegraphics[viewport=0.00000 340.78145 755.95884 693.16226,clip,#1]{plates/fig-c18.png}}
\expandafter\def\csname KMpacked/fig18-6\endcsname#1{\includegraphics[viewport=747.55930 1413.12306 1486.31908 1821.10085,clip,#1]{plates/fig-c18.png}}
\expandafter\def\csname KMpacked/fig18-7\endcsname#1{\includegraphics[viewport=1486.31908 1413.92302 2223.87892 1821.10085,clip,#1]{plates/fig-c18.png}}
\expandafter\def\csname KMpacked/fig18-8\endcsname#1{\includegraphics[viewport=1473.51978 352.38081 2386.67006 693.16226,clip,#1]{plates/fig-c18.png}}
\expandafter\def\csname KMpacked/fig18-9\endcsname#1{\includegraphics[viewport=0.00000 0.00000 913.15028 340.78145,clip,#1]{plates/fig-c18.png}}
\expandafter\def\csname KMpacked/fig18-10\endcsname#1{\includegraphics[viewport=0.00000 1413.12306 747.55930 1821.10085,clip,#1]{plates/fig-c18.png}}
\expandafter\def\csname KMpacked/fig18-11\endcsname#1{\includegraphics[viewport=913.15028 0.00000 1825.90059 340.78145,clip,#1]{plates/fig-c18.png}}
\expandafter\def\csname KMpacked/fig18-12\endcsname#1{\includegraphics[viewport=755.95884 697.56202 1511.91768 1050.34281,clip,#1]{plates/fig-c18.png}}
\expandafter\def\csname KMpacked/fig18-13\endcsname#1{\includegraphics[viewport=755.95884 345.98116 1473.51978 693.16226,clip,#1]{plates/fig-c18.png}}
\expandafter\def\csname KMpacked/fig18b-1\endcsname#1{\includegraphics[viewport=0.00000 1050.34281 765.95830 1413.12306,clip,#1]{plates/fig-c18.png}}
\expandafter\def\csname KMpacked/fig18b-2\endcsname#1{\includegraphics[viewport=751.95906 1066.34194 1521.51716 1429.12219,clip,#1]{plates/fig-c19.png}}
\expandafter\def\csname KMpacked/fig18b-3\endcsname#1{\includegraphics[viewport=0.00000 2237.47818 913.15028 2748.25037,clip,#1]{plates/fig-c19.png}}
\expandafter\def\csname KMpacked/fig18b-4\endcsname#1{\includegraphics[viewport=913.15028 2325.87337 1384.32463 2748.25037,clip,#1]{plates/fig-c19.png}}
\expandafter\def\csname KMpacked/fig18b-5\endcsname#1{\includegraphics[viewport=0.00000 1815.10118 455.57520 2237.47818,clip,#1]{plates/fig-c19.png}}
\expandafter\def\csname KMpacked/fig18b-6\endcsname#1{\includegraphics[viewport=0.00000 702.36176 717.56093 1060.74225,clip,#1]{plates/fig-c19.png}}
\expandafter\def\csname KMpacked/fig18b-7\endcsname#1{\includegraphics[viewport=0.00000 0.00000 782.75738 350.78090,clip,#1]{plates/fig-c19.png}}
\expandafter\def\csname KMpacked/fig18b-8\endcsname#1{\includegraphics[viewport=782.75738 214.38833 1253.13177 350.78090,clip,#1]{plates/fig-c19.png}}
\expandafter\def\csname KMpacked/fig18b-9\endcsname#1{\includegraphics[viewport=0.00000 350.78090 772.75793 702.36176,clip,#1]{plates/fig-c19.png}}
\expandafter\def\csname KMpacked/fig18b-10\endcsname#1{\includegraphics[viewport=772.75793 351.98084 1537.11631 702.36176,clip,#1]{plates/fig-c19.png}}
\expandafter\def\csname KMpacked/fig18b-11\endcsname#1{\includegraphics[viewport=455.57520 1835.90005 1161.53676 2237.47818,clip,#1]{plates/fig-c19.png}}
\expandafter\def\csname KMpacked/fig18b-12\endcsname#1{\includegraphics[viewport=728.76032 1440.32158 1446.32126 1815.10118,clip,#1]{plates/fig-c19.png}}
\expandafter\def\csname KMpacked/fig18b-13\endcsname#1{\includegraphics[viewport=0.00000 1429.12219 728.76032 1815.10118,clip,#1]{plates/fig-c19.png}}
\expandafter\def\csname KMpacked/fig19-1\endcsname#1{\includegraphics[viewport=717.56093 707.96146 1435.12187 1060.74225,clip,#1]{plates/fig-c19.png}}
\expandafter\def\csname KMpacked/fig19-2\endcsname#1{\includegraphics[viewport=0.00000 1060.74225 751.95906 1429.12219,clip,#1]{plates/fig-c19.png}}
\expandafter\def\csname KMpacked/fig19-3\endcsname#1{\includegraphics[viewport=1004.74530 1407.92335 1678.70860 1815.90113,clip,#1]{plates/fig-c20.png}}
\expandafter\def\csname KMpacked/fig19-4\endcsname#1{\includegraphics[viewport=0.00000 1386.72450 479.17391 1815.90113,clip,#1]{plates/fig-c20.png}}
\expandafter\def\csname KMpacked/fig19-5\endcsname#1{\includegraphics[viewport=1488.31897 1029.54395 2233.07842 1386.72450,clip,#1]{plates/fig-c20.png}}
\expandafter\def\csname KMpacked/fig19-6\endcsname#1{\includegraphics[viewport=741.95960 1029.54395 1488.31897 1386.72450,clip,#1]{plates/fig-c20.png}}
\expandafter\def\csname KMpacked/fig19-7\endcsname#1{\includegraphics[viewport=910.75041 33.99815 1835.90005 332.38190,clip,#1]{plates/fig-c20.png}}
\expandafter\def\csname KMpacked/fig19-8\endcsname#1{\includegraphics[viewport=717.56093 675.16324 1451.12099 1025.54416,clip,#1]{plates/fig-c20.png}}
\expandafter\def\csname KMpacked/fig19-9\endcsname#1{\includegraphics[viewport=0.00000 0.00000 910.75041 332.38190,clip,#1]{plates/fig-c20.png}}
\expandafter\def\csname KMpacked/fig19-10\endcsname#1{\includegraphics[viewport=0.00000 1025.54416 741.95960 1386.72450,clip,#1]{plates/fig-c20.png}}
\expandafter\def\csname KMpacked/fig19-11\endcsname#1{\includegraphics[viewport=1678.70860 1463.12034 2396.26954 1815.90113,clip,#1]{plates/fig-c20.png}}
\expandafter\def\csname KMpacked/fig19-12\endcsname#1{\includegraphics[viewport=0.00000 332.38190 722.36067 672.76337,clip,#1]{plates/fig-c20.png}}
\expandafter\def\csname KMpacked/fig19-13\endcsname#1{\includegraphics[viewport=722.36067 336.38169 1635.51096 672.76337,clip,#1]{plates/fig-c20.png}}
\expandafter\def\csname KMpacked/fig19b-1\endcsname#1{\includegraphics[viewport=479.17391 1404.32354 1004.74530 1815.90113,clip,#1]{plates/fig-c20.png}}
\expandafter\def\csname KMpacked/fig19b-2\endcsname#1{\includegraphics[viewport=0.00000 672.76337 717.56093 1025.54416,clip,#1]{plates/fig-c20.png}}
\expandafter\def\csname KMpacked/fig19b-3\endcsname#1{\includegraphics[viewport=1451.12099 675.16324 2184.68106 1025.54416,clip,#1]{plates/fig-c20.png}}
\expandafter\def\csname KMpacked/fig19b-4\endcsname#1{\includegraphics[viewport=509.17228 1391.12426 1155.93707 1787.10270,clip,#1]{plates/fig-c21.png}}
\expandafter\def\csname KMpacked/fig19b-5\endcsname#1{\includegraphics[viewport=0.00000 315.58282 711.16128 667.16368,clip,#1]{plates/fig-c21.png}}
\expandafter\def\csname KMpacked/fig19b-6\endcsname#1{\includegraphics[viewport=0.00000 1787.10270 499.57280 2209.47971,clip,#1]{plates/fig-c21.png}}
\expandafter\def\csname KMpacked/fig19b-7\endcsname#1{\includegraphics[viewport=1123.93881 1803.90179 1739.90527 2209.47971,clip,#1]{plates/fig-c21.png}}
\expandafter\def\csname KMpacked/fig19b-8\endcsname#1{\includegraphics[viewport=927.14952 17.19906 1845.49952 315.58282,clip,#1]{plates/fig-c21.png}}
\expandafter\def\csname KMpacked/fig19b-9\endcsname#1{\includegraphics[viewport=499.57280 1802.30187 1123.93881 2209.47971,clip,#1]{plates/fig-c21.png}}
\expandafter\def\csname KMpacked/fig19b-10\endcsname#1{\includegraphics[viewport=711.16128 330.78199 1624.31157 667.16368,clip,#1]{plates/fig-c21.png}}
\expandafter\def\csname KMpacked/fig19b-11\endcsname#1{\includegraphics[viewport=0.00000 0.00000 927.14952 315.58282,clip,#1]{plates/fig-c21.png}}
\expandafter\def\csname KMpacked/fig19b-12\endcsname#1{\includegraphics[viewport=739.95971 1031.14386 1457.52065 1383.92465,clip,#1]{plates/fig-c21.png}}
\expandafter\def\csname KMpacked/fig19b-13\endcsname#1{\includegraphics[viewport=717.56093 668.36361 1459.52054 1019.94447,clip,#1]{plates/fig-c21.png}}
\expandafter\def\csname KMpacked/fig19b-14\endcsname#1{\includegraphics[viewport=0.00000 667.16368 717.56093 1019.94447,clip,#1]{plates/fig-c21.png}}
\expandafter\def\csname KMpacked/fig20-1\endcsname#1{\includegraphics[viewport=0.00000 1019.94447 739.95971 1383.92465,clip,#1]{plates/fig-c21.png}}
\expandafter\def\csname KMpacked/fig20-2\endcsname#1{\includegraphics[viewport=1155.93707 1431.12208 1863.89852 1787.10270,clip,#1]{plates/fig-c21.png}}
\expandafter\def\csname KMpacked/fig20-3\endcsname#1{\includegraphics[viewport=0.00000 1383.92465 509.17228 1787.10270,clip,#1]{plates/fig-c21.png}}
\expandafter\def\csname KMpacked/fig20-4\endcsname#1{\includegraphics[viewport=0.00000 358.38049 713.56115 725.16052,clip,#1]{plates/fig-c22.png}}
\expandafter\def\csname KMpacked/fig20-5\endcsname#1{\includegraphics[viewport=1446.32126 2.39987 2161.08234 358.38049,clip,#1]{plates/fig-c22.png}}
\expandafter\def\csname KMpacked/fig20-6\endcsname#1{\includegraphics[viewport=713.56115 361.98029 1424.72243 725.16052,clip,#1]{plates/fig-c22.png}}
\expandafter\def\csname KMpacked/fig20-7\endcsname#1{\includegraphics[viewport=1207.93423 742.75956 1648.71024 1111.53948,clip,#1]{plates/fig-c22.png}}
\expandafter\def\csname KMpacked/fig20-8\endcsname#1{\includegraphics[viewport=0.00000 725.16052 459.17500 1111.53948,clip,#1]{plates/fig-c22.png}}
\expandafter\def\csname KMpacked/fig20-9\endcsname#1{\includegraphics[viewport=0.00000 1111.53948 561.16945 1573.91431,clip,#1]{plates/fig-c22.png}}
\expandafter\def\csname KMpacked/fig20-10\endcsname#1{\includegraphics[viewport=561.16945 1112.33944 1120.33900 1573.91431,clip,#1]{plates/fig-c22.png}}
\expandafter\def\csname KMpacked/fig20-11\endcsname#1{\includegraphics[viewport=1120.33900 1122.73887 1677.10869 1573.91431,clip,#1]{plates/fig-c22.png}}
\expandafter\def\csname KMpacked/fig20-12\endcsname#1{\includegraphics[viewport=1648.71024 743.15954 2381.47034 1111.53948,clip,#1]{plates/fig-c22.png}}
\expandafter\def\csname KMpacked/fig20-13\endcsname#1{\includegraphics[viewport=728.76032 2.39987 1446.32126 358.38049,clip,#1]{plates/fig-c22.png}}
\expandafter\def\csname KMpacked/fig20-14\endcsname#1{\includegraphics[viewport=1424.72243 363.98018 2135.88371 725.16052,clip,#1]{plates/fig-c22.png}}
\expandafter\def\csname KMpacked/fig20-15\endcsname#1{\includegraphics[viewport=459.17500 726.36045 1207.93423 1111.53948,clip,#1]{plates/fig-c22.png}}
\expandafter\def\csname KMpacked/fig20-16\endcsname#1{\includegraphics[viewport=0.00000 0.00000 728.76032 358.38049,clip,#1]{plates/fig-c22.png}}
\expandafter\def\csname KMpacked/fig20-17\endcsname#1{\includegraphics[viewport=1677.10869 1171.13624 2416.66843 1573.91431,clip,#1]{plates/fig-c22.png}}
\expandafter\def\csname KMpacked/fig20-18\endcsname#1{\includegraphics[viewport=701.16183 115.59371 1694.30775 355.98062,clip,#1]{plates/fig-c23.png}}
\expandafter\def\csname KMpacked/fig20-19\endcsname#1{\includegraphics[viewport=0.00000 1453.12089 533.97093 1864.29850,clip,#1]{plates/fig-c23.png}}
\expandafter\def\csname KMpacked/fig20-20\endcsname#1{\includegraphics[viewport=0.00000 0.00000 701.16183 355.98062,clip,#1]{plates/fig-c23.png}}
\expandafter\def\csname KMpacked/fig20-21\endcsname#1{\includegraphics[viewport=0.00000 355.98062 728.76032 714.36111,clip,#1]{plates/fig-c23.png}}
\expandafter\def\csname KMpacked/fig20-22\endcsname#1{\includegraphics[viewport=1456.72069 358.38049 2170.28184 714.36111,clip,#1]{plates/fig-c23.png}}
\expandafter\def\csname KMpacked/fig20-23\endcsname#1{\includegraphics[viewport=813.95568 1078.34129 1553.91540 1453.12089,clip,#1]{plates/fig-c23.png}}
\expandafter\def\csname KMpacked/fig20-24\endcsname#1{\includegraphics[viewport=1273.93064 1489.51890 2092.28609 1864.29850,clip,#1]{plates/fig-c23.png}}
\expandafter\def\csname KMpacked/fig20-25\endcsname#1{\includegraphics[viewport=0.00000 1078.34129 813.95568 1453.12089,clip,#1]{plates/fig-c23.png}}
\expandafter\def\csname KMpacked/fig20-26\endcsname#1{\includegraphics[viewport=533.97093 1471.91986 1273.93064 1864.29850,clip,#1]{plates/fig-c23.png}}
\expandafter\def\csname KMpacked/fig20-27\endcsname#1{\includegraphics[viewport=1553.91540 1083.54101 2293.87511 1453.12089,clip,#1]{plates/fig-c23.png}}
\expandafter\def\csname KMpacked/fig21-1\endcsname#1{\includegraphics[viewport=0.00000 714.36111 739.95971 1078.34129,clip,#1]{plates/fig-c23.png}}
\expandafter\def\csname KMpacked/fig21-2\endcsname#1{\includegraphics[viewport=1587.11359 722.36067 2304.27455 1078.34129,clip,#1]{plates/fig-c23.png}}
\expandafter\def\csname KMpacked/fig21-3\endcsname#1{\includegraphics[viewport=728.76032 357.58053 1456.72069 714.36111,clip,#1]{plates/fig-c23.png}}
\expandafter\def\csname KMpacked/fig21-4\endcsname#1{\includegraphics[viewport=739.95971 719.96080 1587.11359 1078.34129,clip,#1]{plates/fig-c23.png}}
\expandafter\def\csname KMpacked/fig21-5\endcsname#1{\includegraphics[viewport=0.00000 1039.94338 711.16128 1406.72341,clip,#1]{plates/fig-c24.png}}
\expandafter\def\csname KMpacked/fig21-6\endcsname#1{\includegraphics[viewport=1422.32256 687.96254 2141.88339 1039.94338,clip,#1]{plates/fig-c24.png}}
\expandafter\def\csname KMpacked/fig21-7\endcsname#1{\includegraphics[viewport=0.00000 683.96276 711.16128 1039.94338,clip,#1]{plates/fig-c24.png}}
\expandafter\def\csname KMpacked/fig21-8\endcsname#1{\includegraphics[viewport=1439.12165 391.57868 2313.07407 683.96276,clip,#1]{plates/fig-c24.png}}
\expandafter\def\csname KMpacked/fig21-9\endcsname#1{\includegraphics[viewport=711.16128 1045.54308 1422.32256 1406.72341,clip,#1]{plates/fig-c24.png}}
\expandafter\def\csname KMpacked/fig21-10\endcsname#1{\includegraphics[viewport=711.16128 683.96276 1422.32256 1039.94338,clip,#1]{plates/fig-c24.png}}
\expandafter\def\csname KMpacked/fig21-11\endcsname#1{\includegraphics[viewport=0.00000 0.00000 939.94883 331.98193,clip,#1]{plates/fig-c24.png}}
\expandafter\def\csname KMpacked/fig21-12\endcsname#1{\includegraphics[viewport=939.94883 0.39998 1870.69815 331.98193,clip,#1]{plates/fig-c24.png}}
\expandafter\def\csname KMpacked/fig21-13\endcsname#1{\includegraphics[viewport=1082.74105 1416.32289 1640.31069 1867.89830,clip,#1]{plates/fig-c24.png}}
\expandafter\def\csname KMpacked/fig21-14\endcsname#1{\includegraphics[viewport=0.00000 1406.72341 559.96951 1867.89830,clip,#1]{plates/fig-c24.png}}
\expandafter\def\csname KMpacked/fig21b-1\endcsname#1{\includegraphics[viewport=0.00000 331.98193 719.56082 683.96276,clip,#1]{plates/fig-c24.png}}
\expandafter\def\csname KMpacked/fig21b-2\endcsname#1{\includegraphics[viewport=719.56082 331.98193 1439.12165 683.96276,clip,#1]{plates/fig-c24.png}}
\expandafter\def\csname KMpacked/fig21b-3\endcsname#1{\includegraphics[viewport=559.96951 1415.92291 1082.74105 1867.89830,clip,#1]{plates/fig-c24.png}}
\expandafter\def\csname KMpacked/fig21b-4\endcsname#1{\includegraphics[viewport=1422.32256 1049.54286 2142.28336 1406.72341,clip,#1]{plates/fig-c24.png}}
\expandafter\def\csname KMpacked/fig21b-5\endcsname#1{\includegraphics[viewport=739.95971 1118.33911 1451.12099 1479.51945,clip,#1]{plates/fig-c25.png}}
\expandafter\def\csname KMpacked/fig21b-6\endcsname#1{\includegraphics[viewport=0.00000 748.75923 711.16128 1109.93957,clip,#1]{plates/fig-c25.png}}
\expandafter\def\csname KMpacked/fig21b-7\endcsname#1{\includegraphics[viewport=0.00000 1849.09933 728.76032 2229.47862,clip,#1]{plates/fig-c25.png}}
\expandafter\def\csname KMpacked/fig21b-8\endcsname#1{\includegraphics[viewport=0.00000 187.98977 1027.94403 435.97626,clip,#1]{plates/fig-c25.png}}
\expandafter\def\csname KMpacked/fig21b-9\endcsname#1{\includegraphics[viewport=0.00000 435.97626 897.95111 748.75923,clip,#1]{plates/fig-c25.png}}
\expandafter\def\csname KMpacked/fig21b-10\endcsname#1{\includegraphics[viewport=711.16128 748.75923 1419.12274 1109.93957,clip,#1]{plates/fig-c25.png}}
\expandafter\def\csname KMpacked/fig21b-11\endcsname#1{\includegraphics[viewport=728.76032 1862.69859 1448.72113 2229.47862,clip,#1]{plates/fig-c25.png}}
\expandafter\def\csname KMpacked/fig21b-12\endcsname#1{\includegraphics[viewport=0.00000 1479.51945 761.95852 1849.09933,clip,#1]{plates/fig-c25.png}}
\expandafter\def\csname KMpacked/fig21b-13\endcsname#1{\includegraphics[viewport=0.00000 1109.93957 739.95971 1479.51945,clip,#1]{plates/fig-c25.png}}
\expandafter\def\csname KMpacked/fig22-3\endcsname#1{\includegraphics[viewport=926.34957 13.19928 1404.72352 187.98977,clip,#1]{plates/fig-c25.png}}
\expandafter\def\csname KMpacked/fig22-4\endcsname#1{\includegraphics[viewport=477.57400 5.99967 926.34957 187.98977,clip,#1]{plates/fig-c25.png}}
\expandafter\def\csname KMpacked/fig22-5\endcsname#1{\includegraphics[viewport=761.95852 1659.50965 1239.93249 1849.09933,clip,#1]{plates/fig-c25.png}}
\expandafter\def\csname KMpacked/fig22-6\endcsname#1{\includegraphics[viewport=0.00000 0.00000 477.57400 187.98977,clip,#1]{plates/fig-c25.png}}
\expandafter\def\csname KMpacked/fig22-8\endcsname#1{\includegraphics[viewport=897.95111 560.36949 1375.92509 748.75923,clip,#1]{plates/fig-c25.png}}
\expandafter\def\csname KMpacked/fig22-13\endcsname#1{\includegraphics[viewport=0.00000 0.00000 477.97398 178.79027,clip,#1]{plates/fig-c26.png}}
\expandafter\def\csname KMpacked/fig22-14\endcsname#1{\includegraphics[viewport=477.97398 11.99935 955.54798 178.79027,clip,#1]{plates/fig-c26.png}}
\expandafter\def\csname KMpacked/fig22-15\endcsname#1{\includegraphics[viewport=389.17881 373.57966 865.15290 567.96908,clip,#1]{plates/fig-c26.png}}
\expandafter\def\csname KMpacked/fig22-16\endcsname#1{\includegraphics[viewport=0.00000 178.79027 475.57411 366.38005,clip,#1]{plates/fig-c26.png}}
\expandafter\def\csname KMpacked/fig22-19\endcsname#1{\includegraphics[viewport=0.00000 366.38005 389.17881 567.96908,clip,#1]{plates/fig-c26.png}}
\expandafter\def\csname KMpacked/fig22-22\endcsname#1{\includegraphics[viewport=475.57411 179.19024 951.14822 366.38005,clip,#1]{plates/fig-c26.png}}
\expandafter\def\csname KMpacked/fig24-1\endcsname#1{\includegraphics[viewport=0.00000 1903.49637 541.97049 2348.67213,clip,#1]{plates/fig-c26.png}}
\expandafter\def\csname KMpacked/fig24-2\endcsname#1{\includegraphics[viewport=541.97049 1903.49637 1083.94099 2348.67213,clip,#1]{plates/fig-c26.png}}
\expandafter\def\csname KMpacked/fig24-3\endcsname#1{\includegraphics[viewport=0.00000 1458.32060 541.97049 1903.49637,clip,#1]{plates/fig-c26.png}}
\expandafter\def\csname KMpacked/fig24-4\endcsname#1{\includegraphics[viewport=541.97049 1458.32060 1083.94099 1903.49637,clip,#1]{plates/fig-c26.png}}
\expandafter\def\csname KMpacked/fig24-5\endcsname#1{\includegraphics[viewport=0.00000 1013.14484 541.97049 1458.32060,clip,#1]{plates/fig-c26.png}}
\expandafter\def\csname KMpacked/fig24-6\endcsname#1{\includegraphics[viewport=541.97049 1013.14484 1083.94099 1458.32060,clip,#1]{plates/fig-c26.png}}
\expandafter\def\csname KMpacked/fig24-7\endcsname#1{\includegraphics[viewport=0.00000 567.96908 541.97049 1013.14484,clip,#1]{plates/fig-c26.png}}
\expandafter\def\csname KMpacked/fig24-8\endcsname#1{\includegraphics[viewport=541.97049 567.96908 1083.94099 1013.14484,clip,#1]{plates/fig-c26.png}}
\expandafter\def\csname KMpacked/fig24-9\endcsname#1{\includegraphics[viewport=0.00000 2298.67485 541.97049 2743.85061,clip,#1]{plates/fig-c27.png}}
\expandafter\def\csname KMpacked/fig24-10\endcsname#1{\includegraphics[viewport=541.97049 2298.67485 1083.94099 2743.85061,clip,#1]{plates/fig-c27.png}}
\expandafter\def\csname KMpacked/fig24-11\endcsname#1{\includegraphics[viewport=0.00000 1853.49909 541.97049 2298.67485,clip,#1]{plates/fig-c27.png}}
\expandafter\def\csname KMpacked/fig24-12\endcsname#1{\includegraphics[viewport=541.97049 1853.49909 1083.94099 2298.67485,clip,#1]{plates/fig-c27.png}}
\expandafter\def\csname KMpacked/fig24-13\endcsname#1{\includegraphics[viewport=0.00000 1408.32332 541.97049 1853.49909,clip,#1]{plates/fig-c27.png}}
\expandafter\def\csname KMpacked/fig24-14\endcsname#1{\includegraphics[viewport=541.97049 1408.32332 1083.94099 1853.49909,clip,#1]{plates/fig-c27.png}}
\expandafter\def\csname KMpacked/fig25-1\endcsname#1{\includegraphics[viewport=618.36633 1181.53567 1090.34064 1408.32332,clip,#1]{plates/fig-c27.png}}
\expandafter\def\csname KMpacked/fig25-2\endcsname#1{\includegraphics[viewport=0.00000 993.54591 618.36633 1408.32332,clip,#1]{plates/fig-c27.png}}
\expandafter\def\csname KMpacked/fig25-3\endcsname#1{\includegraphics[viewport=0.00000 325.98225 499.17282 656.36426,clip,#1]{plates/fig-c27.png}}
\expandafter\def\csname KMpacked/fig25-4\endcsname#1{\includegraphics[viewport=499.17282 330.38201 1017.54460 656.36426,clip,#1]{plates/fig-c27.png}}
\expandafter\def\csname KMpacked/fig25-5\endcsname#1{\includegraphics[viewport=0.00000 0.00000 506.37243 325.98225,clip,#1]{plates/fig-c27.png}}
\expandafter\def\csname KMpacked/fig25-6\endcsname#1{\includegraphics[viewport=525.17141 656.36426 1033.94371 993.54591,clip,#1]{plates/fig-c27.png}}
\expandafter\def\csname KMpacked/fig25-7\endcsname#1{\includegraphics[viewport=0.00000 656.36426 525.17141 993.54591,clip,#1]{plates/fig-c27.png}}
\expandafter\def\csname KMpacked/fig25-8\endcsname#1{\includegraphics[viewport=506.37243 4.39976 999.14560 325.98225,clip,#1]{plates/fig-c27.png}}
\expandafter\def\csname KMpacked/fig25-9\endcsname#1{\includegraphics[viewport=0.00000 173.59055 402.77807 279.58478,clip,#1]{plates/fig-c28.png}}
\expandafter\def\csname KMpacked/fig25-10\endcsname#1{\includegraphics[viewport=0.00000 0.00000 402.77807 84.79538,clip,#1]{plates/fig-c28.png}}
\expandafter\def\csname KMpacked/fig25-11\endcsname#1{\includegraphics[viewport=402.77807 87.59523 745.55941 173.59055,clip,#1]{plates/fig-c28.png}}
\expandafter\def\csname KMpacked/fig25-12\endcsname#1{\includegraphics[viewport=335.98171 416.37733 698.76196 559.96951,clip,#1]{plates/fig-c28.png}}
\expandafter\def\csname KMpacked/fig25-13\endcsname#1{\includegraphics[viewport=402.77807 189.58968 805.55614 279.58478,clip,#1]{plates/fig-c28.png}}
\expandafter\def\csname KMpacked/fig25-14\endcsname#1{\includegraphics[viewport=0.00000 411.17761 335.98171 559.96951,clip,#1]{plates/fig-c28.png}}
\expandafter\def\csname KMpacked/fig25-15\endcsname#1{\includegraphics[viewport=0.00000 808.35599 475.57411 1109.93957,clip,#1]{plates/fig-c28.png}}
\expandafter\def\csname KMpacked/fig25-16\endcsname#1{\includegraphics[viewport=0.00000 279.58478 402.77807 411.17761,clip,#1]{plates/fig-c28.png}}
\expandafter\def\csname KMpacked/fig26-1\endcsname#1{\includegraphics[viewport=0.00000 84.79538 402.77807 173.59055,clip,#1]{plates/fig-c28.png}}
\expandafter\def\csname KMpacked/fig26-2\endcsname#1{\includegraphics[viewport=440.77600 647.96472 741.95960 808.35599,clip,#1]{plates/fig-c28.png}}
\expandafter\def\csname KMpacked/fig26-3\endcsname#1{\includegraphics[viewport=0.00000 559.96951 440.77600 808.35599,clip,#1]{plates/fig-c28.png}}
\expandafter\def\csname KMpacked/fig26-4\endcsname#1{\includegraphics[viewport=402.77807 14.79919 805.55614 84.79538,clip,#1]{plates/fig-c28.png}}
\expandafter\def\csname KMpacked/fig26-5\endcsname#1{\includegraphics[viewport=402.77807 299.58369 787.55712 411.17761,clip,#1]{plates/fig-c28.png}}
\expandafter\def\csname KMpacked/fig26-6\endcsname#1{\includegraphics[viewport=475.57411 818.35545 767.15823 1109.93957,clip,#1]{plates/fig-c28.png}}
\expandafter\def\csname KMpacked/fig26-7\endcsname#1{\includegraphics[viewport=0.00000 634.76544 402.77807 756.35882,clip,#1]{plates/fig-c29.png}}
\expandafter\def\csname KMpacked/fig26-8\endcsname#1{\includegraphics[viewport=0.00000 0.00000 402.77807 86.79527,clip,#1]{plates/fig-c29.png}}
\expandafter\def\csname KMpacked/fig26-9\endcsname#1{\includegraphics[viewport=0.00000 86.79527 402.77807 184.78994,clip,#1]{plates/fig-c29.png}}
\expandafter\def\csname KMpacked/fig26-10\endcsname#1{\includegraphics[viewport=0.00000 1303.12905 346.78112 1454.72080,clip,#1]{plates/fig-c29.png}}
\expandafter\def\csname KMpacked/fig26-11\endcsname#1{\includegraphics[viewport=0.00000 184.78994 402.77807 287.58434,clip,#1]{plates/fig-c29.png}}
\expandafter\def\csname KMpacked/fig27-1\endcsname#1{\includegraphics[viewport=0.00000 756.35882 402.77807 881.95198,clip,#1]{plates/fig-c29.png}}
\expandafter\def\csname KMpacked/fig27-2\endcsname#1{\includegraphics[viewport=0.00000 400.37820 402.77807 513.17206,clip,#1]{plates/fig-c29.png}}
\expandafter\def\csname KMpacked/fig27-3\endcsname#1{\includegraphics[viewport=0.00000 513.17206 402.77807 634.76544,clip,#1]{plates/fig-c29.png}}
\expandafter\def\csname KMpacked/fig27-4\endcsname#1{\includegraphics[viewport=0.00000 881.95198 402.77807 1011.54493,clip,#1]{plates/fig-c29.png}}
\expandafter\def\csname KMpacked/fig27-5\endcsname#1{\includegraphics[viewport=0.00000 287.58434 402.77807 400.37820,clip,#1]{plates/fig-c29.png}}
\expandafter\def\csname KMpacked/fig27-6\endcsname#1{\includegraphics[viewport=0.00000 1154.33715 402.77807 1303.12905,clip,#1]{plates/fig-c29.png}}
\expandafter\def\csname KMpacked/fig27-7\endcsname#1{\includegraphics[viewport=0.00000 1011.54493 402.77807 1154.33715,clip,#1]{plates/fig-c29.png}}
\expandafter\def\csname KMpacked/fig27-8\endcsname#1{\includegraphics[viewport=0.00000 1454.72080 402.77807 1622.31167,clip,#1]{plates/fig-c29.png}}
\expandafter\def\csname KMpacked/fig01-30\endcsname#1{\includegraphics[viewport=0.00000 505.17250 448.77557 718.36089,clip,#1]{plates/fig-g01.png}}
\expandafter\def\csname KMpacked/fig02-1\endcsname#1{\includegraphics[viewport=483.17369 957.54787 966.34739 1195.13493,clip,#1]{plates/fig-g01.png}}
\expandafter\def\csname KMpacked/fig02-3\endcsname#1{\includegraphics[viewport=0.00000 718.36089 483.17369 949.54830,clip,#1]{plates/fig-g01.png}}
\expandafter\def\csname KMpacked/fig02-4\endcsname#1{\includegraphics[viewport=483.17369 724.76054 966.34739 949.54830,clip,#1]{plates/fig-g01.png}}
\expandafter\def\csname KMpacked/fig02-5\endcsname#1{\includegraphics[viewport=0.00000 949.54830 483.17369 1195.13493,clip,#1]{plates/fig-g01.png}}
\expandafter\def\csname KMpacked/fig02-6\endcsname#1{\includegraphics[viewport=0.00000 1195.13493 483.17369 1458.32060,clip,#1]{plates/fig-g01.png}}
\expandafter\def\csname KMpacked/fig05-7\endcsname#1{\includegraphics[viewport=477.97398 18.79898 880.75205 132.39279,clip,#1]{plates/fig-g01.png}}
\expandafter\def\csname KMpacked/fig22-1\endcsname#1{\includegraphics[viewport=0.00000 315.18284 477.97398 505.17250,clip,#1]{plates/fig-g01.png}}
\expandafter\def\csname KMpacked/fig22-2\endcsname#1{\includegraphics[viewport=448.77557 513.97202 926.74954 718.36089,clip,#1]{plates/fig-g01.png}}
\expandafter\def\csname KMpacked/fig22-7\endcsname#1{\includegraphics[viewport=477.97398 322.38245 955.94795 505.17250,clip,#1]{plates/fig-g01.png}}
\expandafter\def\csname KMpacked/fig22-9\endcsname#1{\includegraphics[viewport=477.97398 161.19122 955.94795 315.18284,clip,#1]{plates/fig-g01.png}}
\expandafter\def\csname KMpacked/fig22-10\endcsname#1{\includegraphics[viewport=0.00000 0.00000 477.97398 132.39279,clip,#1]{plates/fig-g01.png}}
\expandafter\def\csname KMpacked/fig22-11\endcsname#1{\includegraphics[viewport=0.00000 132.39279 477.97398 315.18284,clip,#1]{plates/fig-g01.png}}
\expandafter\def\csname KMpacked/fig22-12\endcsname#1{\includegraphics[viewport=483.17369 1201.93456 961.14767 1458.32060,clip,#1]{plates/fig-g01.png}}
\expandafter\def\csname KMpacked/fig22-17\endcsname#1{\includegraphics[viewport=0.00000 303.98345 475.97409 455.97517,clip,#1]{plates/fig-g02.png}}
\expandafter\def\csname KMpacked/fig22-18\endcsname#1{\includegraphics[viewport=0.00000 151.99172 475.97409 303.98345,clip,#1]{plates/fig-g02.png}}
\expandafter\def\csname KMpacked/fig22-20\endcsname#1{\includegraphics[viewport=0.00000 0.00000 475.97409 151.99172,clip,#1]{plates/fig-g02.png}}
\expandafter\def\csname KMpacked/fig22-21\endcsname#1{\includegraphics[viewport=0.00000 455.97517 475.97409 608.36688,clip,#1]{plates/fig-g02.png}}
\expandafter\def\csname KMpacked/guide01-1\endcsname#1{\includegraphics[viewport=0.00000 1584.05346 612.02066 2376.08019,clip,#1]{plates/guide-g01.png}}
\expandafter\def\csname KMpacked/guide01-2\endcsname#1{\includegraphics[viewport=612.02066 1584.05346 1224.04131 2376.08019,clip,#1]{plates/guide-g01.png}}
\expandafter\def\csname KMpacked/guide01-3\endcsname#1{\includegraphics[viewport=1224.04131 1584.05346 1836.06197 2376.08019,clip,#1]{plates/guide-g01.png}}
\expandafter\def\csname KMpacked/guide01-5\endcsname#1{\includegraphics[viewport=1836.06197 1584.05346 2448.08262 2376.08019,clip,#1]{plates/guide-g01.png}}
\expandafter\def\csname KMpacked/guide01-7\endcsname#1{\includegraphics[viewport=2448.08262 1584.05346 3060.10328 2376.08019,clip,#1]{plates/guide-g01.png}}
\expandafter\def\csname KMpacked/guide01-8\endcsname#1{\includegraphics[viewport=0.00000 792.02673 612.02066 1584.05346,clip,#1]{plates/guide-g01.png}}
\expandafter\def\csname KMpacked/guide01-10\endcsname#1{\includegraphics[viewport=612.02066 792.02673 1224.04131 1584.05346,clip,#1]{plates/guide-g01.png}}
\expandafter\def\csname KMpacked/guide01-12\endcsname#1{\includegraphics[viewport=1224.04131 792.02673 1836.06197 1584.05346,clip,#1]{plates/guide-g01.png}}
\expandafter\def\csname KMpacked/guide01-13\endcsname#1{\includegraphics[viewport=1836.06197 792.02673 2448.08262 1584.05346,clip,#1]{plates/guide-g01.png}}
\expandafter\def\csname KMpacked/guide01-14\endcsname#1{\includegraphics[viewport=2448.08262 792.02673 3060.10328 1584.05346,clip,#1]{plates/guide-g01.png}}
\expandafter\def\csname KMpacked/guide01-15\endcsname#1{\includegraphics[viewport=0.00000 0.00000 612.02066 792.02673,clip,#1]{plates/guide-g01.png}}
\expandafter\def\csname KMpacked/guide01-17\endcsname#1{\includegraphics[viewport=612.02066 0.00000 1224.04131 792.02673,clip,#1]{plates/guide-g01.png}}
\expandafter\def\csname KMpacked/guide02-1\endcsname#1{\includegraphics[viewport=1224.04131 0.00000 1836.06197 792.02673,clip,#1]{plates/guide-g01.png}}
\expandafter\def\csname KMpacked/guide02-2\endcsname#1{\includegraphics[viewport=1836.06197 0.00000 2448.08262 792.02673,clip,#1]{plates/guide-g01.png}}
\expandafter\def\csname KMpacked/guide02-3\endcsname#1{\includegraphics[viewport=0.00000 1584.05346 612.02066 2376.08019,clip,#1]{plates/guide-g02.png}}
\expandafter\def\csname KMpacked/guide02-5\endcsname#1{\includegraphics[viewport=612.02066 1584.05346 1224.04131 2376.08019,clip,#1]{plates/guide-g02.png}}
\expandafter\def\csname KMpacked/guide02-7\endcsname#1{\includegraphics[viewport=1224.04131 1584.05346 1836.06197 2376.08019,clip,#1]{plates/guide-g02.png}}
\expandafter\def\csname KMpacked/guide02-10\endcsname#1{\includegraphics[viewport=1836.06197 1584.05346 2448.08262 2376.08019,clip,#1]{plates/guide-g02.png}}
\expandafter\def\csname KMpacked/guide02-12\endcsname#1{\includegraphics[viewport=2448.08262 1584.05346 3060.10328 2376.08019,clip,#1]{plates/guide-g02.png}}
\expandafter\def\csname KMpacked/guide02-14\endcsname#1{\includegraphics[viewport=0.00000 792.02673 612.02066 1584.05346,clip,#1]{plates/guide-g02.png}}
\expandafter\def\csname KMpacked/guide02-17\endcsname#1{\includegraphics[viewport=612.02066 792.02673 1224.04131 1584.05346,clip,#1]{plates/guide-g02.png}}
\expandafter\def\csname KMpacked/guide03-1\endcsname#1{\includegraphics[viewport=1224.04131 792.02673 1836.06197 1584.05346,clip,#1]{plates/guide-g02.png}}
\expandafter\def\csname KMpacked/guide03-2\endcsname#1{\includegraphics[viewport=1836.06197 792.02673 2448.08262 1584.05346,clip,#1]{plates/guide-g02.png}}
\expandafter\def\csname KMpacked/guide03-3\endcsname#1{\includegraphics[viewport=2448.08262 792.02673 3060.10328 1584.05346,clip,#1]{plates/guide-g02.png}}
\expandafter\def\csname KMpacked/guide03-5\endcsname#1{\includegraphics[viewport=0.00000 0.00000 612.02066 792.02673,clip,#1]{plates/guide-g02.png}}
\expandafter\def\csname KMpacked/guide03-6\endcsname#1{\includegraphics[viewport=612.02066 0.00000 1224.04131 792.02673,clip,#1]{plates/guide-g02.png}}
\expandafter\def\csname KMpacked/guide03-9\endcsname#1{\includegraphics[viewport=1224.04131 0.00000 1836.06197 792.02673,clip,#1]{plates/guide-g02.png}}
\expandafter\def\csname KMpacked/guide03-10\endcsname#1{\includegraphics[viewport=1836.06197 0.00000 2448.08262 792.02673,clip,#1]{plates/guide-g02.png}}
\expandafter\def\csname KMpacked/guide03-11\endcsname#1{\includegraphics[viewport=0.00000 1584.05346 612.02066 2376.08019,clip,#1]{plates/guide-g03.png}}
\expandafter\def\csname KMpacked/guide03-12\endcsname#1{\includegraphics[viewport=612.02066 1584.05346 1224.04131 2376.08019,clip,#1]{plates/guide-g03.png}}
\expandafter\def\csname KMpacked/guide03-13\endcsname#1{\includegraphics[viewport=1224.04131 1584.05346 1836.06197 2376.08019,clip,#1]{plates/guide-g03.png}}
\expandafter\def\csname KMpacked/guide03-18\endcsname#1{\includegraphics[viewport=1836.06197 1584.05346 2448.08262 2376.08019,clip,#1]{plates/guide-g03.png}}
\expandafter\def\csname KMpacked/guide04-1\endcsname#1{\includegraphics[viewport=2448.08262 1584.05346 3060.10328 2376.08019,clip,#1]{plates/guide-g03.png}}
\expandafter\def\csname KMpacked/guide04-5\endcsname#1{\includegraphics[viewport=0.00000 792.02673 612.02066 1584.05346,clip,#1]{plates/guide-g03.png}}
\expandafter\def\csname KMpacked/guide04-8\endcsname#1{\includegraphics[viewport=612.02066 792.02673 1224.04131 1584.05346,clip,#1]{plates/guide-g03.png}}
\expandafter\def\csname KMpacked/guide04-9\endcsname#1{\includegraphics[viewport=1224.04131 792.02673 1836.06197 1584.05346,clip,#1]{plates/guide-g03.png}}
\expandafter\def\csname KMpacked/guide04-10\endcsname#1{\includegraphics[viewport=1836.06197 792.02673 2448.08262 1584.05346,clip,#1]{plates/guide-g03.png}}
\expandafter\def\csname KMpacked/guide04-11\endcsname#1{\includegraphics[viewport=2448.08262 792.02673 3060.10328 1584.05346,clip,#1]{plates/guide-g03.png}}
\expandafter\def\csname KMpacked/guide04-12\endcsname#1{\includegraphics[viewport=0.00000 0.00000 612.02066 792.02673,clip,#1]{plates/guide-g03.png}}
\expandafter\def\csname KMpacked/guide04-14\endcsname#1{\includegraphics[viewport=612.02066 0.00000 1224.04131 792.02673,clip,#1]{plates/guide-g03.png}}
\expandafter\def\csname KMpacked/guide04-15\endcsname#1{\includegraphics[viewport=1224.04131 0.00000 1836.06197 792.02673,clip,#1]{plates/guide-g03.png}}
\expandafter\def\csname KMpacked/guide04-16\endcsname#1{\includegraphics[viewport=1836.06197 0.00000 2448.08262 792.02673,clip,#1]{plates/guide-g03.png}}
\expandafter\def\csname KMpacked/guide04-17\endcsname#1{\includegraphics[viewport=0.00000 1584.05346 612.02066 2376.08019,clip,#1]{plates/guide-g04.png}}
\expandafter\def\csname KMpacked/guide04-18\endcsname#1{\includegraphics[viewport=612.02066 1584.05346 1224.04131 2376.08019,clip,#1]{plates/guide-g04.png}}
\expandafter\def\csname KMpacked/guide05-1\endcsname#1{\includegraphics[viewport=1224.04131 1584.05346 1836.06197 2376.08019,clip,#1]{plates/guide-g04.png}}
\expandafter\def\csname KMpacked/guide05-2\endcsname#1{\includegraphics[viewport=1836.06197 1584.05346 2448.08262 2376.08019,clip,#1]{plates/guide-g04.png}}
\expandafter\def\csname KMpacked/guide05-3\endcsname#1{\includegraphics[viewport=2448.08262 1584.05346 3060.10328 2376.08019,clip,#1]{plates/guide-g04.png}}
\expandafter\def\csname KMpacked/guide05-4\endcsname#1{\includegraphics[viewport=0.00000 792.02673 612.02066 1584.05346,clip,#1]{plates/guide-g04.png}}
\expandafter\def\csname KMpacked/guide05-5\endcsname#1{\includegraphics[viewport=612.02066 792.02673 1224.04131 1584.05346,clip,#1]{plates/guide-g04.png}}
\expandafter\def\csname KMpacked/guide05-7\endcsname#1{\includegraphics[viewport=1224.04131 792.02673 1836.06197 1584.05346,clip,#1]{plates/guide-g04.png}}
\expandafter\def\csname KMpacked/guide05-8\endcsname#1{\includegraphics[viewport=1836.06197 792.02673 2448.08262 1584.05346,clip,#1]{plates/guide-g04.png}}
\expandafter\def\csname KMpacked/guide05-9\endcsname#1{\includegraphics[viewport=2448.08262 792.02673 3060.10328 1584.05346,clip,#1]{plates/guide-g04.png}}
\expandafter\def\csname KMpacked/guide05-11\endcsname#1{\includegraphics[viewport=0.00000 0.00000 612.02066 792.02673,clip,#1]{plates/guide-g04.png}}
\expandafter\def\csname KMpacked/guide05-12\endcsname#1{\includegraphics[viewport=612.02066 0.00000 1224.04131 792.02673,clip,#1]{plates/guide-g04.png}}
\expandafter\def\csname KMpacked/guide05-13\endcsname#1{\includegraphics[viewport=1224.04131 0.00000 1836.06197 792.02673,clip,#1]{plates/guide-g04.png}}
\expandafter\def\csname KMpacked/guide05-14\endcsname#1{\includegraphics[viewport=1836.06197 0.00000 2448.08262 792.02673,clip,#1]{plates/guide-g04.png}}
\expandafter\def\csname KMpacked/guide05-15\endcsname#1{\includegraphics[viewport=0.00000 1584.05346 612.02066 2376.08019,clip,#1]{plates/guide-g05.png}}
\expandafter\def\csname KMpacked/guide05-16\endcsname#1{\includegraphics[viewport=612.02066 1584.05346 1224.04131 2376.08019,clip,#1]{plates/guide-g05.png}}
\expandafter\def\csname KMpacked/guide05-17\endcsname#1{\includegraphics[viewport=1224.04131 1584.05346 1836.06197 2376.08019,clip,#1]{plates/guide-g05.png}}
\expandafter\def\csname KMpacked/guide05-18\endcsname#1{\includegraphics[viewport=1836.06197 1584.05346 2448.08262 2376.08019,clip,#1]{plates/guide-g05.png}}
\expandafter\def\csname KMpacked/guide06-1\endcsname#1{\includegraphics[viewport=2448.08262 1584.05346 3060.10328 2376.08019,clip,#1]{plates/guide-g05.png}}
\expandafter\def\csname KMpacked/guide06-2\endcsname#1{\includegraphics[viewport=0.00000 792.02673 612.02066 1584.05346,clip,#1]{plates/guide-g05.png}}
\expandafter\def\csname KMpacked/guide06-3\endcsname#1{\includegraphics[viewport=612.02066 792.02673 1224.04131 1584.05346,clip,#1]{plates/guide-g05.png}}
\expandafter\def\csname KMpacked/guide06-4\endcsname#1{\includegraphics[viewport=1224.04131 792.02673 1836.06197 1584.05346,clip,#1]{plates/guide-g05.png}}
\expandafter\def\csname KMpacked/guide06-5\endcsname#1{\includegraphics[viewport=1836.06197 792.02673 2448.08262 1584.05346,clip,#1]{plates/guide-g05.png}}
\expandafter\def\csname KMpacked/guide06-6\endcsname#1{\includegraphics[viewport=2448.08262 792.02673 3060.10328 1584.05346,clip,#1]{plates/guide-g05.png}}
\expandafter\def\csname KMpacked/guide06-13\endcsname#1{\includegraphics[viewport=0.00000 0.00000 612.02066 792.02673,clip,#1]{plates/guide-g05.png}}
\expandafter\def\csname KMpacked/guide06-18\endcsname#1{\includegraphics[viewport=612.02066 0.00000 1224.04131 792.02673,clip,#1]{plates/guide-g05.png}}
\expandafter\def\csname KMpacked/guide07-1\endcsname#1{\includegraphics[viewport=1224.04131 0.00000 1836.06197 792.02673,clip,#1]{plates/guide-g05.png}}
\expandafter\def\csname KMpacked/guide07-6\endcsname#1{\includegraphics[viewport=1836.06197 0.00000 2448.08262 792.02673,clip,#1]{plates/guide-g05.png}}
\expandafter\def\csname KMpacked/guide07-10\endcsname#1{\includegraphics[viewport=0.00000 1584.05346 612.02066 2376.08019,clip,#1]{plates/guide-g06.png}}
\expandafter\def\csname KMpacked/guide07-11\endcsname#1{\includegraphics[viewport=612.02066 1584.05346 1224.04131 2376.08019,clip,#1]{plates/guide-g06.png}}
\expandafter\def\csname KMpacked/guide07-13\endcsname#1{\includegraphics[viewport=1224.04131 1584.05346 1836.06197 2376.08019,clip,#1]{plates/guide-g06.png}}
\expandafter\def\csname KMpacked/guide08-1\endcsname#1{\includegraphics[viewport=1836.06197 1584.05346 2448.08262 2376.08019,clip,#1]{plates/guide-g06.png}}
\expandafter\def\csname KMpacked/guide08-5\endcsname#1{\includegraphics[viewport=2448.08262 1584.05346 3060.10328 2376.08019,clip,#1]{plates/guide-g06.png}}
\expandafter\def\csname KMpacked/guide08-6\endcsname#1{\includegraphics[viewport=0.00000 792.02673 612.02066 1584.05346,clip,#1]{plates/guide-g06.png}}
\expandafter\def\csname KMpacked/guide08-8\endcsname#1{\includegraphics[viewport=612.02066 792.02673 1224.04131 1584.05346,clip,#1]{plates/guide-g06.png}}
\expandafter\def\csname KMpacked/guide08-9\endcsname#1{\includegraphics[viewport=1224.04131 792.02673 1836.06197 1584.05346,clip,#1]{plates/guide-g06.png}}
\expandafter\def\csname KMpacked/guide08-10\endcsname#1{\includegraphics[viewport=1836.06197 792.02673 2448.08262 1584.05346,clip,#1]{plates/guide-g06.png}}
\expandafter\def\csname KMpacked/guide08-11\endcsname#1{\includegraphics[viewport=2448.08262 792.02673 3060.10328 1584.05346,clip,#1]{plates/guide-g06.png}}
\expandafter\def\csname KMpacked/guide08-12\endcsname#1{\includegraphics[viewport=0.00000 0.00000 612.02066 792.02673,clip,#1]{plates/guide-g06.png}}
\expandafter\def\csname KMpacked/guide08-13\endcsname#1{\includegraphics[viewport=612.02066 0.00000 1224.04131 792.02673,clip,#1]{plates/guide-g06.png}}
\expandafter\def\csname KMpacked/guide08-14\endcsname#1{\includegraphics[viewport=1224.04131 0.00000 1836.06197 792.02673,clip,#1]{plates/guide-g06.png}}
\expandafter\def\csname KMpacked/guide08-16\endcsname#1{\includegraphics[viewport=1836.06197 0.00000 2448.08262 792.02673,clip,#1]{plates/guide-g06.png}}
\expandafter\def\csname KMpacked/guide08-18\endcsname#1{\includegraphics[viewport=0.00000 1584.05346 612.02066 2376.08019,clip,#1]{plates/guide-g07.png}}
\expandafter\def\csname KMpacked/guide09-1\endcsname#1{\includegraphics[viewport=612.02066 1584.05346 1224.04131 2376.08019,clip,#1]{plates/guide-g07.png}}
\expandafter\def\csname KMpacked/guide09-2\endcsname#1{\includegraphics[viewport=1224.04131 1584.05346 1836.06197 2376.08019,clip,#1]{plates/guide-g07.png}}
\expandafter\def\csname KMpacked/guide09-3\endcsname#1{\includegraphics[viewport=1836.06197 1584.05346 2448.08262 2376.08019,clip,#1]{plates/guide-g07.png}}
\expandafter\def\csname KMpacked/guide09-4\endcsname#1{\includegraphics[viewport=2448.08262 1584.05346 3060.10328 2376.08019,clip,#1]{plates/guide-g07.png}}
\expandafter\def\csname KMpacked/guide09-5\endcsname#1{\includegraphics[viewport=0.00000 792.02673 612.02066 1584.05346,clip,#1]{plates/guide-g07.png}}
\expandafter\def\csname KMpacked/guide09-6\endcsname#1{\includegraphics[viewport=612.02066 792.02673 1224.04131 1584.05346,clip,#1]{plates/guide-g07.png}}
\expandafter\def\csname KMpacked/guide09-7\endcsname#1{\includegraphics[viewport=1224.04131 792.02673 1836.06197 1584.05346,clip,#1]{plates/guide-g07.png}}
\expandafter\def\csname KMpacked/guide09-8\endcsname#1{\includegraphics[viewport=1836.06197 792.02673 2448.08262 1584.05346,clip,#1]{plates/guide-g07.png}}
\expandafter\def\csname KMpacked/guide09-10\endcsname#1{\includegraphics[viewport=2448.08262 792.02673 3060.10328 1584.05346,clip,#1]{plates/guide-g07.png}}
\expandafter\def\csname KMpacked/guide09-11\endcsname#1{\includegraphics[viewport=0.00000 0.00000 612.02066 792.02673,clip,#1]{plates/guide-g07.png}}
\expandafter\def\csname KMpacked/guide09-12\endcsname#1{\includegraphics[viewport=612.02066 0.00000 1224.04131 792.02673,clip,#1]{plates/guide-g07.png}}
\expandafter\def\csname KMpacked/guide09-13\endcsname#1{\includegraphics[viewport=1224.04131 0.00000 1836.06197 792.02673,clip,#1]{plates/guide-g07.png}}
\expandafter\def\csname KMpacked/guide09-14\endcsname#1{\includegraphics[viewport=1836.06197 0.00000 2448.08262 792.02673,clip,#1]{plates/guide-g07.png}}
\expandafter\def\csname KMpacked/guide09-15\endcsname#1{\includegraphics[viewport=0.00000 1584.05346 612.02066 2376.08019,clip,#1]{plates/guide-g08.png}}
\expandafter\def\csname KMpacked/guide09-16\endcsname#1{\includegraphics[viewport=612.02066 1584.05346 1224.04131 2376.08019,clip,#1]{plates/guide-g08.png}}
\expandafter\def\csname KMpacked/guide09-17\endcsname#1{\includegraphics[viewport=1224.04131 1584.05346 1836.06197 2376.08019,clip,#1]{plates/guide-g08.png}}
\expandafter\def\csname KMpacked/guide09-18\endcsname#1{\includegraphics[viewport=1836.06197 1584.05346 2448.08262 2376.08019,clip,#1]{plates/guide-g08.png}}
\expandafter\def\csname KMpacked/guide10-1\endcsname#1{\includegraphics[viewport=2448.08262 1584.05346 3060.10328 2376.08019,clip,#1]{plates/guide-g08.png}}
\expandafter\def\csname KMpacked/guide10-2\endcsname#1{\includegraphics[viewport=0.00000 792.02673 612.02066 1584.05346,clip,#1]{plates/guide-g08.png}}
\expandafter\def\csname KMpacked/guide10-3\endcsname#1{\includegraphics[viewport=612.02066 792.02673 1224.04131 1584.05346,clip,#1]{plates/guide-g08.png}}
\expandafter\def\csname KMpacked/guide10-4\endcsname#1{\includegraphics[viewport=1224.04131 792.02673 1836.06197 1584.05346,clip,#1]{plates/guide-g08.png}}
\expandafter\def\csname KMpacked/guide10-5\endcsname#1{\includegraphics[viewport=1836.06197 792.02673 2448.08262 1584.05346,clip,#1]{plates/guide-g08.png}}
\expandafter\def\csname KMpacked/guide10-6\endcsname#1{\includegraphics[viewport=2448.08262 792.02673 3060.10328 1584.05346,clip,#1]{plates/guide-g08.png}}
\expandafter\def\csname KMpacked/guide10-7\endcsname#1{\includegraphics[viewport=0.00000 0.00000 612.02066 792.02673,clip,#1]{plates/guide-g08.png}}
\expandafter\def\csname KMpacked/guide10-8\endcsname#1{\includegraphics[viewport=612.02066 0.00000 1224.04131 792.02673,clip,#1]{plates/guide-g08.png}}
\expandafter\def\csname KMpacked/guide10-9\endcsname#1{\includegraphics[viewport=1224.04131 0.00000 1836.06197 792.02673,clip,#1]{plates/guide-g08.png}}
\expandafter\def\csname KMpacked/guide10-10\endcsname#1{\includegraphics[viewport=1836.06197 0.00000 2448.08262 792.02673,clip,#1]{plates/guide-g08.png}}
\expandafter\def\csname KMpacked/guide10-11\endcsname#1{\includegraphics[viewport=0.00000 1584.05346 612.02066 2376.08019,clip,#1]{plates/guide-g09.png}}
\expandafter\def\csname KMpacked/guide10-14\endcsname#1{\includegraphics[viewport=612.02066 1584.05346 1224.04131 2376.08019,clip,#1]{plates/guide-g09.png}}
\expandafter\def\csname KMpacked/guide11-7\endcsname#1{\includegraphics[viewport=1224.04131 1584.05346 1836.06197 2376.08019,clip,#1]{plates/guide-g09.png}}
\expandafter\def\csname KMpacked/guide12-8\endcsname#1{\includegraphics[viewport=1836.06197 1584.05346 2448.08262 2376.08019,clip,#1]{plates/guide-g09.png}}
\expandafter\def\csname KMpacked/guide12-9\endcsname#1{\includegraphics[viewport=2448.08262 1584.05346 3060.10328 2376.08019,clip,#1]{plates/guide-g09.png}}
\expandafter\def\csname KMpacked/guide12-10\endcsname#1{\includegraphics[viewport=0.00000 792.02673 612.02066 1584.05346,clip,#1]{plates/guide-g09.png}}
\expandafter\def\csname KMpacked/guide12-11\endcsname#1{\includegraphics[viewport=612.02066 792.02673 1224.04131 1584.05346,clip,#1]{plates/guide-g09.png}}
\expandafter\def\csname KMpacked/guide12-12\endcsname#1{\includegraphics[viewport=1224.04131 792.02673 1836.06197 1584.05346,clip,#1]{plates/guide-g09.png}}
\expandafter\def\csname KMpacked/guide12-13\endcsname#1{\includegraphics[viewport=1836.06197 792.02673 2448.08262 1584.05346,clip,#1]{plates/guide-g09.png}}
\expandafter\def\csname KMpacked/guide12-14\endcsname#1{\includegraphics[viewport=2448.08262 792.02673 3060.10328 1584.05346,clip,#1]{plates/guide-g09.png}}
\expandafter\def\csname KMpacked/guide12-15\endcsname#1{\includegraphics[viewport=0.00000 0.00000 612.02066 792.02673,clip,#1]{plates/guide-g09.png}}
\expandafter\def\csname KMpacked/guide12-16\endcsname#1{\includegraphics[viewport=612.02066 0.00000 1224.04131 792.02673,clip,#1]{plates/guide-g09.png}}
\expandafter\def\csname KMpacked/guide12-17\endcsname#1{\includegraphics[viewport=1224.04131 0.00000 1836.06197 792.02673,clip,#1]{plates/guide-g09.png}}
\expandafter\def\csname KMpacked/guide12-18\endcsname#1{\includegraphics[viewport=1836.06197 0.00000 2448.08262 792.02673,clip,#1]{plates/guide-g09.png}}
\expandafter\def\csname KMpacked/guide13-1\endcsname#1{\includegraphics[viewport=0.00000 1584.05346 612.02066 2376.08019,clip,#1]{plates/guide-g10.png}}
\expandafter\def\csname KMpacked/guide13-3\endcsname#1{\includegraphics[viewport=612.02066 1584.05346 1224.04131 2376.08019,clip,#1]{plates/guide-g10.png}}
\expandafter\def\csname KMpacked/guide13-4\endcsname#1{\includegraphics[viewport=1224.04131 1584.05346 1836.06197 2376.08019,clip,#1]{plates/guide-g10.png}}
\expandafter\def\csname KMpacked/guide13-5\endcsname#1{\includegraphics[viewport=1836.06197 1584.05346 2448.08262 2376.08019,clip,#1]{plates/guide-g10.png}}
\expandafter\def\csname KMpacked/guide13-6\endcsname#1{\includegraphics[viewport=2448.08262 1584.05346 3060.10328 2376.08019,clip,#1]{plates/guide-g10.png}}
\expandafter\def\csname KMpacked/guide13-7\endcsname#1{\includegraphics[viewport=0.00000 792.02673 612.02066 1584.05346,clip,#1]{plates/guide-g10.png}}
\expandafter\def\csname KMpacked/guide13-8\endcsname#1{\includegraphics[viewport=612.02066 792.02673 1224.04131 1584.05346,clip,#1]{plates/guide-g10.png}}
\expandafter\def\csname KMpacked/guide13-9\endcsname#1{\includegraphics[viewport=1224.04131 792.02673 1836.06197 1584.05346,clip,#1]{plates/guide-g10.png}}
\expandafter\def\csname KMpacked/guide13-10\endcsname#1{\includegraphics[viewport=1836.06197 792.02673 2448.08262 1584.05346,clip,#1]{plates/guide-g10.png}}
\expandafter\def\csname KMpacked/guide13-11\endcsname#1{\includegraphics[viewport=2448.08262 792.02673 3060.10328 1584.05346,clip,#1]{plates/guide-g10.png}}
\expandafter\def\csname KMpacked/guide13-12\endcsname#1{\includegraphics[viewport=0.00000 0.00000 612.02066 792.02673,clip,#1]{plates/guide-g10.png}}
\expandafter\def\csname KMpacked/guide13-13\endcsname#1{\includegraphics[viewport=612.02066 0.00000 1224.04131 792.02673,clip,#1]{plates/guide-g10.png}}
\expandafter\def\csname KMpacked/guide13-14\endcsname#1{\includegraphics[viewport=1224.04131 0.00000 1836.06197 792.02673,clip,#1]{plates/guide-g10.png}}
\expandafter\def\csname KMpacked/guide13-15\endcsname#1{\includegraphics[viewport=1836.06197 0.00000 2448.08262 792.02673,clip,#1]{plates/guide-g10.png}}
\expandafter\def\csname KMpacked/guide13-16\endcsname#1{\includegraphics[viewport=0.00000 1584.05346 612.02066 2376.08019,clip,#1]{plates/guide-g11.png}}
\expandafter\def\csname KMpacked/guide13-17\endcsname#1{\includegraphics[viewport=612.02066 1584.05346 1224.04131 2376.08019,clip,#1]{plates/guide-g11.png}}
\expandafter\def\csname KMpacked/guide13-18\endcsname#1{\includegraphics[viewport=1224.04131 1584.05346 1836.06197 2376.08019,clip,#1]{plates/guide-g11.png}}
\expandafter\def\csname KMpacked/guide14-1\endcsname#1{\includegraphics[viewport=1836.06197 1584.05346 2448.08262 2376.08019,clip,#1]{plates/guide-g11.png}}
\expandafter\def\csname KMpacked/guide14-2\endcsname#1{\includegraphics[viewport=2448.08262 1584.05346 3060.10328 2376.08019,clip,#1]{plates/guide-g11.png}}
\expandafter\def\csname KMpacked/guide14-3\endcsname#1{\includegraphics[viewport=0.00000 792.02673 612.02066 1584.05346,clip,#1]{plates/guide-g11.png}}
\expandafter\def\csname KMpacked/guide14-4\endcsname#1{\includegraphics[viewport=612.02066 792.02673 1224.04131 1584.05346,clip,#1]{plates/guide-g11.png}}
\expandafter\def\csname KMpacked/guide14-7\endcsname#1{\includegraphics[viewport=1224.04131 792.02673 1836.06197 1584.05346,clip,#1]{plates/guide-g11.png}}
\expandafter\def\csname KMpacked/guide14-10\endcsname#1{\includegraphics[viewport=1836.06197 792.02673 2448.08262 1584.05346,clip,#1]{plates/guide-g11.png}}
\expandafter\def\csname KMpacked/guide14-12\endcsname#1{\includegraphics[viewport=2448.08262 792.02673 3060.10328 1584.05346,clip,#1]{plates/guide-g11.png}}
\expandafter\def\csname KMpacked/guide14-14\endcsname#1{\includegraphics[viewport=0.00000 0.00000 612.02066 792.02673,clip,#1]{plates/guide-g11.png}}
\expandafter\def\csname KMpacked/guide14-15\endcsname#1{\includegraphics[viewport=612.02066 0.00000 1224.04131 792.02673,clip,#1]{plates/guide-g11.png}}
\expandafter\def\csname KMpacked/guide14-17\endcsname#1{\includegraphics[viewport=1224.04131 0.00000 1836.06197 792.02673,clip,#1]{plates/guide-g11.png}}
\expandafter\def\csname KMpacked/guide15-1\endcsname#1{\includegraphics[viewport=1836.06197 0.00000 2448.08262 792.02673,clip,#1]{plates/guide-g11.png}}
\expandafter\def\csname KMpacked/guide15-2\endcsname#1{\includegraphics[viewport=0.00000 1584.05346 612.02066 2376.08019,clip,#1]{plates/guide-g12.png}}
\expandafter\def\csname KMpacked/guide15-4\endcsname#1{\includegraphics[viewport=612.02066 1584.05346 1224.04131 2376.08019,clip,#1]{plates/guide-g12.png}}
\expandafter\def\csname KMpacked/guide15-8\endcsname#1{\includegraphics[viewport=1224.04131 1584.05346 1836.06197 2376.08019,clip,#1]{plates/guide-g12.png}}
\expandafter\def\csname KMpacked/guide15-12\endcsname#1{\includegraphics[viewport=1836.06197 1584.05346 2448.08262 2376.08019,clip,#1]{plates/guide-g12.png}}
\expandafter\def\csname KMpacked/guide15-15\endcsname#1{\includegraphics[viewport=2448.08262 1584.05346 3060.10328 2376.08019,clip,#1]{plates/guide-g12.png}}
\expandafter\def\csname KMpacked/guide15-16\endcsname#1{\includegraphics[viewport=0.00000 792.02673 612.02066 1584.05346,clip,#1]{plates/guide-g12.png}}
\expandafter\def\csname KMpacked/guide15-18\endcsname#1{\includegraphics[viewport=612.02066 792.02673 1224.04131 1584.05346,clip,#1]{plates/guide-g12.png}}
\expandafter\def\csname KMpacked/guide16-2\endcsname#1{\includegraphics[viewport=1224.04131 792.02673 1836.06197 1584.05346,clip,#1]{plates/guide-g12.png}}
\expandafter\def\csname KMpacked/guide16-4\endcsname#1{\includegraphics[viewport=1836.06197 792.02673 2448.08262 1584.05346,clip,#1]{plates/guide-g12.png}}
\expandafter\def\csname KMpacked/guide16-6\endcsname#1{\includegraphics[viewport=2448.08262 792.02673 3060.10328 1584.05346,clip,#1]{plates/guide-g12.png}}
\expandafter\def\csname KMpacked/guide16-8\endcsname#1{\includegraphics[viewport=0.00000 0.00000 612.02066 792.02673,clip,#1]{plates/guide-g12.png}}
\expandafter\def\csname KMpacked/guide16-9\endcsname#1{\includegraphics[viewport=612.02066 0.00000 1224.04131 792.02673,clip,#1]{plates/guide-g12.png}}
\expandafter\def\csname KMpacked/guide16-10\endcsname#1{\includegraphics[viewport=1224.04131 0.00000 1836.06197 792.02673,clip,#1]{plates/guide-g12.png}}
\expandafter\def\csname KMpacked/guide16-12\endcsname#1{\includegraphics[viewport=1836.06197 0.00000 2448.08262 792.02673,clip,#1]{plates/guide-g12.png}}
\expandafter\def\csname KMpacked/guide16-13\endcsname#1{\includegraphics[viewport=0.00000 1584.05346 612.02066 2376.08019,clip,#1]{plates/guide-g13.png}}
\expandafter\def\csname KMpacked/guide16-14\endcsname#1{\includegraphics[viewport=612.02066 1584.05346 1224.04131 2376.08019,clip,#1]{plates/guide-g13.png}}
\expandafter\def\csname KMpacked/guide16-15\endcsname#1{\includegraphics[viewport=1224.04131 1584.05346 1836.06197 2376.08019,clip,#1]{plates/guide-g13.png}}
\expandafter\def\csname KMpacked/guide16-16\endcsname#1{\includegraphics[viewport=1836.06197 1584.05346 2448.08262 2376.08019,clip,#1]{plates/guide-g13.png}}
\expandafter\def\csname KMpacked/guide16-17\endcsname#1{\includegraphics[viewport=2448.08262 1584.05346 3060.10328 2376.08019,clip,#1]{plates/guide-g13.png}}
\expandafter\def\csname KMpacked/guide16-18\endcsname#1{\includegraphics[viewport=0.00000 792.02673 612.02066 1584.05346,clip,#1]{plates/guide-g13.png}}
\expandafter\def\csname KMpacked/guide17-1\endcsname#1{\includegraphics[viewport=612.02066 792.02673 1224.04131 1584.05346,clip,#1]{plates/guide-g13.png}}
\expandafter\def\csname KMpacked/guide17-2\endcsname#1{\includegraphics[viewport=1224.04131 792.02673 1836.06197 1584.05346,clip,#1]{plates/guide-g13.png}}
\expandafter\def\csname KMpacked/guide17-4\endcsname#1{\includegraphics[viewport=1836.06197 792.02673 2448.08262 1584.05346,clip,#1]{plates/guide-g13.png}}
\expandafter\def\csname KMpacked/guide17-5\endcsname#1{\includegraphics[viewport=2448.08262 792.02673 3060.10328 1584.05346,clip,#1]{plates/guide-g13.png}}
\expandafter\def\csname KMpacked/guide17-6\endcsname#1{\includegraphics[viewport=0.00000 0.00000 612.02066 792.02673,clip,#1]{plates/guide-g13.png}}
\expandafter\def\csname KMpacked/guide17-7\endcsname#1{\includegraphics[viewport=612.02066 0.00000 1224.04131 792.02673,clip,#1]{plates/guide-g13.png}}
\expandafter\def\csname KMpacked/guide17-8\endcsname#1{\includegraphics[viewport=1224.04131 0.00000 1836.06197 792.02673,clip,#1]{plates/guide-g13.png}}
\expandafter\def\csname KMpacked/guide17-9\endcsname#1{\includegraphics[viewport=1836.06197 0.00000 2448.08262 792.02673,clip,#1]{plates/guide-g13.png}}
\expandafter\def\csname KMpacked/guide17-10\endcsname#1{\includegraphics[viewport=0.00000 1584.05346 612.02066 2376.08019,clip,#1]{plates/guide-g14.png}}
\expandafter\def\csname KMpacked/guide17-12\endcsname#1{\includegraphics[viewport=612.02066 1584.05346 1224.04131 2376.08019,clip,#1]{plates/guide-g14.png}}
\expandafter\def\csname KMpacked/guide17-13\endcsname#1{\includegraphics[viewport=1224.04131 1584.05346 1836.06197 2376.08019,clip,#1]{plates/guide-g14.png}}
\expandafter\def\csname KMpacked/guide17-14\endcsname#1{\includegraphics[viewport=1836.06197 1584.05346 2448.08262 2376.08019,clip,#1]{plates/guide-g14.png}}
\expandafter\def\csname KMpacked/guide17-15\endcsname#1{\includegraphics[viewport=2448.08262 1584.05346 3060.10328 2376.08019,clip,#1]{plates/guide-g14.png}}
\expandafter\def\csname KMpacked/guide17-16\endcsname#1{\includegraphics[viewport=0.00000 792.02673 612.02066 1584.05346,clip,#1]{plates/guide-g14.png}}
\expandafter\def\csname KMpacked/guide17-17\endcsname#1{\includegraphics[viewport=612.02066 792.02673 1224.04131 1584.05346,clip,#1]{plates/guide-g14.png}}
\expandafter\def\csname KMpacked/guide17-18\endcsname#1{\includegraphics[viewport=1224.04131 792.02673 1836.06197 1584.05346,clip,#1]{plates/guide-g14.png}}
\expandafter\def\csname KMpacked/guide18-2\endcsname#1{\includegraphics[viewport=1836.06197 792.02673 2448.08262 1584.05346,clip,#1]{plates/guide-g14.png}}
\expandafter\def\csname KMpacked/guide18-3\endcsname#1{\includegraphics[viewport=2448.08262 792.02673 3060.10328 1584.05346,clip,#1]{plates/guide-g14.png}}
\expandafter\def\csname KMpacked/guide18-4\endcsname#1{\includegraphics[viewport=0.00000 0.00000 612.02066 792.02673,clip,#1]{plates/guide-g14.png}}
\expandafter\def\csname KMpacked/guide18-5\endcsname#1{\includegraphics[viewport=612.02066 0.00000 1224.04131 792.02673,clip,#1]{plates/guide-g14.png}}
\expandafter\def\csname KMpacked/guide18-6\endcsname#1{\includegraphics[viewport=1224.04131 0.00000 1836.06197 792.02673,clip,#1]{plates/guide-g14.png}}
\expandafter\def\csname KMpacked/guide18-7\endcsname#1{\includegraphics[viewport=1836.06197 0.00000 2448.08262 792.02673,clip,#1]{plates/guide-g14.png}}
\expandafter\def\csname KMpacked/guide01-4\endcsname#1{\includegraphics[viewport=0.00000 1584.05346 612.02066 2376.08019,clip,#1]{plates/guide-c01.png}}
\expandafter\def\csname KMpacked/guide01-6\endcsname#1{\includegraphics[viewport=612.02066 1584.05346 1224.04131 2376.08019,clip,#1]{plates/guide-c01.png}}
\expandafter\def\csname KMpacked/guide01-9\endcsname#1{\includegraphics[viewport=1224.04131 1584.05346 1836.06197 2376.08019,clip,#1]{plates/guide-c01.png}}
\expandafter\def\csname KMpacked/guide01-11\endcsname#1{\includegraphics[viewport=1836.06197 1584.05346 2448.08262 2376.08019,clip,#1]{plates/guide-c01.png}}
\expandafter\def\csname KMpacked/guide01-16\endcsname#1{\includegraphics[viewport=2448.08262 1584.05346 3060.10328 2376.08019,clip,#1]{plates/guide-c01.png}}
\expandafter\def\csname KMpacked/guide01-18\endcsname#1{\includegraphics[viewport=0.00000 792.02673 612.02066 1584.05346,clip,#1]{plates/guide-c01.png}}
\expandafter\def\csname KMpacked/guide02-4\endcsname#1{\includegraphics[viewport=612.02066 792.02673 1224.04131 1584.05346,clip,#1]{plates/guide-c01.png}}
\expandafter\def\csname KMpacked/guide02-6\endcsname#1{\includegraphics[viewport=1224.04131 792.02673 1836.06197 1584.05346,clip,#1]{plates/guide-c01.png}}
\expandafter\def\csname KMpacked/guide02-8\endcsname#1{\includegraphics[viewport=1836.06197 792.02673 2448.08262 1584.05346,clip,#1]{plates/guide-c01.png}}
\expandafter\def\csname KMpacked/guide02-9\endcsname#1{\includegraphics[viewport=2448.08262 792.02673 3060.10328 1584.05346,clip,#1]{plates/guide-c01.png}}
\expandafter\def\csname KMpacked/guide02-11\endcsname#1{\includegraphics[viewport=0.00000 0.00000 612.02066 792.02673,clip,#1]{plates/guide-c01.png}}
\expandafter\def\csname KMpacked/guide02-13\endcsname#1{\includegraphics[viewport=612.02066 0.00000 1224.04131 792.02673,clip,#1]{plates/guide-c01.png}}
\expandafter\def\csname KMpacked/guide02-15\endcsname#1{\includegraphics[viewport=1224.04131 0.00000 1836.06197 792.02673,clip,#1]{plates/guide-c01.png}}
\expandafter\def\csname KMpacked/guide02-16\endcsname#1{\includegraphics[viewport=1836.06197 0.00000 2448.08262 792.02673,clip,#1]{plates/guide-c01.png}}
\expandafter\def\csname KMpacked/guide02-18\endcsname#1{\includegraphics[viewport=0.00000 1584.05346 612.02066 2376.08019,clip,#1]{plates/guide-c02.png}}
\expandafter\def\csname KMpacked/guide03-4\endcsname#1{\includegraphics[viewport=612.02066 1584.05346 1224.04131 2376.08019,clip,#1]{plates/guide-c02.png}}
\expandafter\def\csname KMpacked/guide03-7\endcsname#1{\includegraphics[viewport=1224.04131 1584.05346 1836.06197 2376.08019,clip,#1]{plates/guide-c02.png}}
\expandafter\def\csname KMpacked/guide03-8\endcsname#1{\includegraphics[viewport=1836.06197 1584.05346 2448.08262 2376.08019,clip,#1]{plates/guide-c02.png}}
\expandafter\def\csname KMpacked/guide03-14\endcsname#1{\includegraphics[viewport=2448.08262 1584.05346 3060.10328 2376.08019,clip,#1]{plates/guide-c02.png}}
\expandafter\def\csname KMpacked/guide03-15\endcsname#1{\includegraphics[viewport=0.00000 792.02673 612.02066 1584.05346,clip,#1]{plates/guide-c02.png}}
\expandafter\def\csname KMpacked/guide03-16\endcsname#1{\includegraphics[viewport=612.02066 792.02673 1224.04131 1584.05346,clip,#1]{plates/guide-c02.png}}
\expandafter\def\csname KMpacked/guide03-17\endcsname#1{\includegraphics[viewport=1224.04131 792.02673 1836.06197 1584.05346,clip,#1]{plates/guide-c02.png}}
\expandafter\def\csname KMpacked/guide04-2\endcsname#1{\includegraphics[viewport=1836.06197 792.02673 2448.08262 1584.05346,clip,#1]{plates/guide-c02.png}}
\expandafter\def\csname KMpacked/guide04-3\endcsname#1{\includegraphics[viewport=2448.08262 792.02673 3060.10328 1584.05346,clip,#1]{plates/guide-c02.png}}
\expandafter\def\csname KMpacked/guide04-4\endcsname#1{\includegraphics[viewport=0.00000 0.00000 612.02066 792.02673,clip,#1]{plates/guide-c02.png}}
\expandafter\def\csname KMpacked/guide04-6\endcsname#1{\includegraphics[viewport=612.02066 0.00000 1224.04131 792.02673,clip,#1]{plates/guide-c02.png}}
\expandafter\def\csname KMpacked/guide04-7\endcsname#1{\includegraphics[viewport=1224.04131 0.00000 1836.06197 792.02673,clip,#1]{plates/guide-c02.png}}
\expandafter\def\csname KMpacked/guide04-13\endcsname#1{\includegraphics[viewport=1836.06197 0.00000 2448.08262 792.02673,clip,#1]{plates/guide-c02.png}}
\expandafter\def\csname KMpacked/guide05-6\endcsname#1{\includegraphics[viewport=0.00000 1584.05346 612.02066 2376.08019,clip,#1]{plates/guide-c03.png}}
\expandafter\def\csname KMpacked/guide05-10\endcsname#1{\includegraphics[viewport=612.02066 1584.05346 1224.04131 2376.08019,clip,#1]{plates/guide-c03.png}}
\expandafter\def\csname KMpacked/guide06-7\endcsname#1{\includegraphics[viewport=1224.04131 1584.05346 1836.06197 2376.08019,clip,#1]{plates/guide-c03.png}}
\expandafter\def\csname KMpacked/guide06-8\endcsname#1{\includegraphics[viewport=1836.06197 1584.05346 2448.08262 2376.08019,clip,#1]{plates/guide-c03.png}}
\expandafter\def\csname KMpacked/guide06-9\endcsname#1{\includegraphics[viewport=2448.08262 1584.05346 3060.10328 2376.08019,clip,#1]{plates/guide-c03.png}}
\expandafter\def\csname KMpacked/guide06-10\endcsname#1{\includegraphics[viewport=0.00000 792.02673 612.02066 1584.05346,clip,#1]{plates/guide-c03.png}}
\expandafter\def\csname KMpacked/guide06-11\endcsname#1{\includegraphics[viewport=612.02066 792.02673 1224.04131 1584.05346,clip,#1]{plates/guide-c03.png}}
\expandafter\def\csname KMpacked/guide06-12\endcsname#1{\includegraphics[viewport=1224.04131 792.02673 1836.06197 1584.05346,clip,#1]{plates/guide-c03.png}}
\expandafter\def\csname KMpacked/guide06-14\endcsname#1{\includegraphics[viewport=1836.06197 792.02673 2448.08262 1584.05346,clip,#1]{plates/guide-c03.png}}
\expandafter\def\csname KMpacked/guide06-15\endcsname#1{\includegraphics[viewport=2448.08262 792.02673 3060.10328 1584.05346,clip,#1]{plates/guide-c03.png}}
\expandafter\def\csname KMpacked/guide06-16\endcsname#1{\includegraphics[viewport=0.00000 0.00000 612.02066 792.02673,clip,#1]{plates/guide-c03.png}}
\expandafter\def\csname KMpacked/guide06-17\endcsname#1{\includegraphics[viewport=612.02066 0.00000 1224.04131 792.02673,clip,#1]{plates/guide-c03.png}}
\expandafter\def\csname KMpacked/guide07-2\endcsname#1{\includegraphics[viewport=1224.04131 0.00000 1836.06197 792.02673,clip,#1]{plates/guide-c03.png}}
\expandafter\def\csname KMpacked/guide07-3\endcsname#1{\includegraphics[viewport=1836.06197 0.00000 2448.08262 792.02673,clip,#1]{plates/guide-c03.png}}
\expandafter\def\csname KMpacked/guide07-4\endcsname#1{\includegraphics[viewport=0.00000 1584.05346 612.02066 2376.08019,clip,#1]{plates/guide-c04.png}}
\expandafter\def\csname KMpacked/guide07-5\endcsname#1{\includegraphics[viewport=612.02066 1584.05346 1224.04131 2376.08019,clip,#1]{plates/guide-c04.png}}
\expandafter\def\csname KMpacked/guide07-7\endcsname#1{\includegraphics[viewport=1224.04131 1584.05346 1836.06197 2376.08019,clip,#1]{plates/guide-c04.png}}
\expandafter\def\csname KMpacked/guide07-8\endcsname#1{\includegraphics[viewport=1836.06197 1584.05346 2448.08262 2376.08019,clip,#1]{plates/guide-c04.png}}
\expandafter\def\csname KMpacked/guide07-9\endcsname#1{\includegraphics[viewport=2448.08262 1584.05346 3060.10328 2376.08019,clip,#1]{plates/guide-c04.png}}
\expandafter\def\csname KMpacked/guide07-12\endcsname#1{\includegraphics[viewport=0.00000 792.02673 612.02066 1584.05346,clip,#1]{plates/guide-c04.png}}
\expandafter\def\csname KMpacked/guide07-14\endcsname#1{\includegraphics[viewport=612.02066 792.02673 1224.04131 1584.05346,clip,#1]{plates/guide-c04.png}}
\expandafter\def\csname KMpacked/guide07-15\endcsname#1{\includegraphics[viewport=1224.04131 792.02673 1836.06197 1584.05346,clip,#1]{plates/guide-c04.png}}
\expandafter\def\csname KMpacked/guide07-16\endcsname#1{\includegraphics[viewport=1836.06197 792.02673 2448.08262 1584.05346,clip,#1]{plates/guide-c04.png}}
\expandafter\def\csname KMpacked/guide07-17\endcsname#1{\includegraphics[viewport=2448.08262 792.02673 3060.10328 1584.05346,clip,#1]{plates/guide-c04.png}}
\expandafter\def\csname KMpacked/guide07-18\endcsname#1{\includegraphics[viewport=0.00000 0.00000 612.02066 792.02673,clip,#1]{plates/guide-c04.png}}
\expandafter\def\csname KMpacked/guide08-2\endcsname#1{\includegraphics[viewport=612.02066 0.00000 1224.04131 792.02673,clip,#1]{plates/guide-c04.png}}
\expandafter\def\csname KMpacked/guide08-3\endcsname#1{\includegraphics[viewport=1224.04131 0.00000 1836.06197 792.02673,clip,#1]{plates/guide-c04.png}}
\expandafter\def\csname KMpacked/guide08-4\endcsname#1{\includegraphics[viewport=1836.06197 0.00000 2448.08262 792.02673,clip,#1]{plates/guide-c04.png}}
\expandafter\def\csname KMpacked/guide08-7\endcsname#1{\includegraphics[viewport=0.00000 1584.05346 612.02066 2376.08019,clip,#1]{plates/guide-c05.png}}
\expandafter\def\csname KMpacked/guide08-15\endcsname#1{\includegraphics[viewport=612.02066 1584.05346 1224.04131 2376.08019,clip,#1]{plates/guide-c05.png}}
\expandafter\def\csname KMpacked/guide08-17\endcsname#1{\includegraphics[viewport=1224.04131 1584.05346 1836.06197 2376.08019,clip,#1]{plates/guide-c05.png}}
\expandafter\def\csname KMpacked/guide09-9\endcsname#1{\includegraphics[viewport=1836.06197 1584.05346 2448.08262 2376.08019,clip,#1]{plates/guide-c05.png}}
\expandafter\def\csname KMpacked/guide10-12\endcsname#1{\includegraphics[viewport=2448.08262 1584.05346 3060.10328 2376.08019,clip,#1]{plates/guide-c05.png}}
\expandafter\def\csname KMpacked/guide10-13\endcsname#1{\includegraphics[viewport=0.00000 792.02673 612.02066 1584.05346,clip,#1]{plates/guide-c05.png}}
\expandafter\def\csname KMpacked/guide10-15\endcsname#1{\includegraphics[viewport=612.02066 792.02673 1224.04131 1584.05346,clip,#1]{plates/guide-c05.png}}
\expandafter\def\csname KMpacked/guide10-16\endcsname#1{\includegraphics[viewport=1224.04131 792.02673 1836.06197 1584.05346,clip,#1]{plates/guide-c05.png}}
\expandafter\def\csname KMpacked/guide10-17\endcsname#1{\includegraphics[viewport=1836.06197 792.02673 2448.08262 1584.05346,clip,#1]{plates/guide-c05.png}}
\expandafter\def\csname KMpacked/guide10-18\endcsname#1{\includegraphics[viewport=2448.08262 792.02673 3060.10328 1584.05346,clip,#1]{plates/guide-c05.png}}
\expandafter\def\csname KMpacked/guide11-1\endcsname#1{\includegraphics[viewport=0.00000 0.00000 612.02066 792.02673,clip,#1]{plates/guide-c05.png}}
\expandafter\def\csname KMpacked/guide11-2\endcsname#1{\includegraphics[viewport=612.02066 0.00000 1224.04131 792.02673,clip,#1]{plates/guide-c05.png}}
\expandafter\def\csname KMpacked/guide11-3\endcsname#1{\includegraphics[viewport=1224.04131 0.00000 1836.06197 792.02673,clip,#1]{plates/guide-c05.png}}
\expandafter\def\csname KMpacked/guide11-4\endcsname#1{\includegraphics[viewport=1836.06197 0.00000 2448.08262 792.02673,clip,#1]{plates/guide-c05.png}}
\expandafter\def\csname KMpacked/guide11-5\endcsname#1{\includegraphics[viewport=0.00000 1584.05346 612.02066 2376.08019,clip,#1]{plates/guide-c06.png}}
\expandafter\def\csname KMpacked/guide11-6\endcsname#1{\includegraphics[viewport=612.02066 1584.05346 1224.04131 2376.08019,clip,#1]{plates/guide-c06.png}}
\expandafter\def\csname KMpacked/guide11-8\endcsname#1{\includegraphics[viewport=1224.04131 1584.05346 1836.06197 2376.08019,clip,#1]{plates/guide-c06.png}}
\expandafter\def\csname KMpacked/guide11-9\endcsname#1{\includegraphics[viewport=1836.06197 1584.05346 2448.08262 2376.08019,clip,#1]{plates/guide-c06.png}}
\expandafter\def\csname KMpacked/guide11-10\endcsname#1{\includegraphics[viewport=2448.08262 1584.05346 3060.10328 2376.08019,clip,#1]{plates/guide-c06.png}}
\expandafter\def\csname KMpacked/guide11-11\endcsname#1{\includegraphics[viewport=0.00000 792.02673 612.02066 1584.05346,clip,#1]{plates/guide-c06.png}}
\expandafter\def\csname KMpacked/guide11-12\endcsname#1{\includegraphics[viewport=612.02066 792.02673 1224.04131 1584.05346,clip,#1]{plates/guide-c06.png}}
\expandafter\def\csname KMpacked/guide11-13\endcsname#1{\includegraphics[viewport=1224.04131 792.02673 1836.06197 1584.05346,clip,#1]{plates/guide-c06.png}}
\expandafter\def\csname KMpacked/guide11-14\endcsname#1{\includegraphics[viewport=1836.06197 792.02673 2448.08262 1584.05346,clip,#1]{plates/guide-c06.png}}
\expandafter\def\csname KMpacked/guide11-15\endcsname#1{\includegraphics[viewport=2448.08262 792.02673 3060.10328 1584.05346,clip,#1]{plates/guide-c06.png}}
\expandafter\def\csname KMpacked/guide11-16\endcsname#1{\includegraphics[viewport=0.00000 0.00000 612.02066 792.02673,clip,#1]{plates/guide-c06.png}}
\expandafter\def\csname KMpacked/guide11-17\endcsname#1{\includegraphics[viewport=612.02066 0.00000 1224.04131 792.02673,clip,#1]{plates/guide-c06.png}}
\expandafter\def\csname KMpacked/guide11-18\endcsname#1{\includegraphics[viewport=1224.04131 0.00000 1836.06197 792.02673,clip,#1]{plates/guide-c06.png}}
\expandafter\def\csname KMpacked/guide12-1\endcsname#1{\includegraphics[viewport=1836.06197 0.00000 2448.08262 792.02673,clip,#1]{plates/guide-c06.png}}
\expandafter\def\csname KMpacked/guide12-2\endcsname#1{\includegraphics[viewport=0.00000 1584.05346 612.02066 2376.08019,clip,#1]{plates/guide-c07.png}}
\expandafter\def\csname KMpacked/guide12-3\endcsname#1{\includegraphics[viewport=612.02066 1584.05346 1224.04131 2376.08019,clip,#1]{plates/guide-c07.png}}
\expandafter\def\csname KMpacked/guide12-4\endcsname#1{\includegraphics[viewport=1224.04131 1584.05346 1836.06197 2376.08019,clip,#1]{plates/guide-c07.png}}
\expandafter\def\csname KMpacked/guide12-5\endcsname#1{\includegraphics[viewport=1836.06197 1584.05346 2448.08262 2376.08019,clip,#1]{plates/guide-c07.png}}
\expandafter\def\csname KMpacked/guide12-6\endcsname#1{\includegraphics[viewport=2448.08262 1584.05346 3060.10328 2376.08019,clip,#1]{plates/guide-c07.png}}
\expandafter\def\csname KMpacked/guide12-7\endcsname#1{\includegraphics[viewport=0.00000 792.02673 612.02066 1584.05346,clip,#1]{plates/guide-c07.png}}
\expandafter\def\csname KMpacked/guide13-2\endcsname#1{\includegraphics[viewport=612.02066 792.02673 1224.04131 1584.05346,clip,#1]{plates/guide-c07.png}}
\expandafter\def\csname KMpacked/guide14-5\endcsname#1{\includegraphics[viewport=1224.04131 792.02673 1836.06197 1584.05346,clip,#1]{plates/guide-c07.png}}
\expandafter\def\csname KMpacked/guide14-6\endcsname#1{\includegraphics[viewport=1836.06197 792.02673 2448.08262 1584.05346,clip,#1]{plates/guide-c07.png}}
\expandafter\def\csname KMpacked/guide14-8\endcsname#1{\includegraphics[viewport=2448.08262 792.02673 3060.10328 1584.05346,clip,#1]{plates/guide-c07.png}}
\expandafter\def\csname KMpacked/guide14-9\endcsname#1{\includegraphics[viewport=0.00000 0.00000 612.02066 792.02673,clip,#1]{plates/guide-c07.png}}
\expandafter\def\csname KMpacked/guide14-11\endcsname#1{\includegraphics[viewport=612.02066 0.00000 1224.04131 792.02673,clip,#1]{plates/guide-c07.png}}
\expandafter\def\csname KMpacked/guide14-13\endcsname#1{\includegraphics[viewport=1224.04131 0.00000 1836.06197 792.02673,clip,#1]{plates/guide-c07.png}}
\expandafter\def\csname KMpacked/guide14-16\endcsname#1{\includegraphics[viewport=1836.06197 0.00000 2448.08262 792.02673,clip,#1]{plates/guide-c07.png}}
\expandafter\def\csname KMpacked/guide14-18\endcsname#1{\includegraphics[viewport=0.00000 1584.05346 612.02066 2376.08019,clip,#1]{plates/guide-c08.png}}
\expandafter\def\csname KMpacked/guide15-3\endcsname#1{\includegraphics[viewport=612.02066 1584.05346 1224.04131 2376.08019,clip,#1]{plates/guide-c08.png}}
\expandafter\def\csname KMpacked/guide15-5\endcsname#1{\includegraphics[viewport=1224.04131 1584.05346 1836.06197 2376.08019,clip,#1]{plates/guide-c08.png}}
\expandafter\def\csname KMpacked/guide15-6\endcsname#1{\includegraphics[viewport=1836.06197 1584.05346 2448.08262 2376.08019,clip,#1]{plates/guide-c08.png}}
\expandafter\def\csname KMpacked/guide15-7\endcsname#1{\includegraphics[viewport=2448.08262 1584.05346 3060.10328 2376.08019,clip,#1]{plates/guide-c08.png}}
\expandafter\def\csname KMpacked/guide15-9\endcsname#1{\includegraphics[viewport=0.00000 792.02673 612.02066 1584.05346,clip,#1]{plates/guide-c08.png}}
\expandafter\def\csname KMpacked/guide15-10\endcsname#1{\includegraphics[viewport=612.02066 792.02673 1224.04131 1584.05346,clip,#1]{plates/guide-c08.png}}
\expandafter\def\csname KMpacked/guide15-11\endcsname#1{\includegraphics[viewport=1224.04131 792.02673 1836.06197 1584.05346,clip,#1]{plates/guide-c08.png}}
\expandafter\def\csname KMpacked/guide15-13\endcsname#1{\includegraphics[viewport=1836.06197 792.02673 2448.08262 1584.05346,clip,#1]{plates/guide-c08.png}}
\expandafter\def\csname KMpacked/guide15-14\endcsname#1{\includegraphics[viewport=2448.08262 792.02673 3060.10328 1584.05346,clip,#1]{plates/guide-c08.png}}
\expandafter\def\csname KMpacked/guide15-17\endcsname#1{\includegraphics[viewport=0.00000 0.00000 612.02066 792.02673,clip,#1]{plates/guide-c08.png}}
\expandafter\def\csname KMpacked/guide16-1\endcsname#1{\includegraphics[viewport=612.02066 0.00000 1224.04131 792.02673,clip,#1]{plates/guide-c08.png}}
\expandafter\def\csname KMpacked/guide16-3\endcsname#1{\includegraphics[viewport=1224.04131 0.00000 1836.06197 792.02673,clip,#1]{plates/guide-c08.png}}
\expandafter\def\csname KMpacked/guide16-5\endcsname#1{\includegraphics[viewport=1836.06197 0.00000 2448.08262 792.02673,clip,#1]{plates/guide-c08.png}}
\expandafter\def\csname KMpacked/guide16-7\endcsname#1{\includegraphics[viewport=0.00000 0.00000 612.02066 792.02673,clip,#1]{plates/guide-c09.png}}
\expandafter\def\csname KMpacked/guide16-11\endcsname#1{\includegraphics[viewport=612.02066 0.00000 1224.04131 792.02673,clip,#1]{plates/guide-c09.png}}
\expandafter\def\csname KMpacked/guide17-3\endcsname#1{\includegraphics[viewport=1224.04131 0.00000 1836.06197 792.02673,clip,#1]{plates/guide-c09.png}}
\expandafter\def\csname KMpacked/guide17-11\endcsname#1{\includegraphics[viewport=1836.06197 0.00000 2448.08262 792.02673,clip,#1]{plates/guide-c09.png}}
\expandafter\def\csname KMpacked/guide18-1\endcsname#1{\includegraphics[viewport=2448.08262 0.00000 3060.10328 792.02673,clip,#1]{plates/guide-c09.png}}

%% file: src/body.tex
\clearpage
\begingroup
\pagestyle{empty}\thispagestyle{empty}
\normalfont\normalsize
\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}
\setlength{\emergencystretch}{2em}\setlength{\smallskipamount}{5pt plus 1pt minus .5pt}
\def\kmguidefoot#1#2#3#4{\vfill{\color{KMrule}\hrule height .4pt}\smallskip\noindent
\hbox to\linewidth{\small\scshape\hyperlink{#1}{#2}\hfil\normalfont\thepage\hfil\scshape\hyperlink{#3}{#4}}\par}
\pagenumbering{roman}
\begingroup
\fontfamily{\KMdisplayfamily}\selectfont
\def\KMfrontname{\fontsize{16}{22}\selectfont\scshape\textls[85]{Komorebi P.}}
\def\KMfrontline{\hbox to\linewidth{\hfil\rule{51pt}{.55pt}\hfil}}
\def\KMfrontheading#1{%
  \thispagestyle{empty}\vspace*{77pt}%
  {\centering\fontsize{25}{32}\selectfont\bfseries #1\par}%
  \vspace{19pt}\KMfrontline\vspace{31pt}}
\newenvironment{KMfronttext}{%
  \begin{center}\begin{minipage}{.88\linewidth}%
  \fontfamily{\KMdisplayfamily}\fontsize{15}{23}\selectfont
  \raggedright\hyphenpenalty=10000\exhyphenpenalty=10000
  \setlength{\parindent}{0pt}\setlength{\parskip}{18pt}%
}{\end{minipage}\end{center}}
\def\KMfrontfoot#1#2#3#4{%
  \vfill\hrule height .35pt\vspace{7pt}%
  {\fontsize{11.5}{15}\selectfont\scshape
  \hbox to\linewidth{\rlap{\hyperlink{#1}{#2}}\hfil
  \upshape\thepage\hfil\scshape\llap{\hyperlink{#3}{#4}}}}\clearpage}
\hypertarget{kmtitle}{}\pdfbookmark[0]{The Komorebi Program: Algorithmic Langlands, Operator Theory, and Arithmetic Geometry}{kmtitlemark}
\begingroup
\centering
\vspace*{99pt}
{\fontsize{37}{44}\selectfont\bfseries The Komorebi Program:\par}
\vspace{21pt}
{\fontsize{21}{29}\selectfont Algorithmic Langlands, Operator Theory,\\
and Arithmetic Geometry\par}
\vspace{31pt}
\KMfrontline
\vspace{27pt}
{\fontsize{16}{24}\selectfont\itshape
From Invariant Subspaces and Spectral Reconstruction\\
to Global Reciprocity and Exceptional Groups\par}
\vspace{85pt}
{\KMfrontname\par}
\endgroup
\vfill
\begingroup
\fontsize{11.5}{15}\selectfont\scshape
\hbox to\linewidth{\hfil\hyperlink{kmthanks}{Special Thanks}\hfil
\hyperlink{kmattribution}{Attribution}\hfil
\hyperlink{kmai}{Method and AI}\hfil
\hyperlink{kmcontents}{Contents}\hfil
\hyperlink{kmintro}{Introduction}\hfil
\hyperlink{kmreading}{Guide to the book}\hfil}
\endgroup
\vspace*{10pt}
\clearpage
\hypertarget{kmthanks}{}\label{kmthanks}\pdfbookmark[0]{Special Thanks}{kmthanksmark}
\KMfrontheading{Special Thanks}
\begin{KMfronttext}
To N.~J.~A.~Sloane and the contributors to the \hyperlink{cite.OEISGeneral}{OEIS},\\
to Adam~Parusi\'nski and Armin~Rainer for their paper\\
\hyperlink{cite.ParusinskiRainer}{\emph{Perturbation Theory of Polynomials and Linear~Operators}},\\
and to the countless others whose work I have built upon.

To those who have taken an interest in my ideas\\
and supported me along the way, thank you for the\\
opportunity to view mathematics through a different~lens.

As we try to better understand these emerging tools\\
we are forced to confront, I hope we all continue to pursue\\
the questions that interest us the~most.\par
\setlength{\parskip}{0pt}
\vspace{34pt}
{\raggedleft\KMfrontname\par}
\end{KMfronttext}
\nocite{OEISGeneral,ParusinskiRainer}
\KMfrontfoot{kmtitle}{Title page}{kmattribution}{Anonymity and attribution}
\def\KMessayheading#1#2{%
  \thispagestyle{empty}\vspace*{#1}%
  {\centering\fontsize{23}{27}\selectfont\bfseries #2\par}%
  \vspace{11pt}\KMfrontline\vspace{15pt}}
\hypertarget{kmattribution}{}\label{kmattribution}\pdfbookmark[0]{A Note on Anonymity and Attribution}{kmattributionmark}
\KMessayheading{32pt}{A Note on Anonymity\\and Attribution}
\begingroup
\fontsize{13.5}{19.5}\selectfont
\leftskip=.035\linewidth\rightskip=.035\linewidth
\setlength{\parskip}{13pt}%
\hyphenpenalty=3300
I publish under the name Komorebi P. because I believe a name should carry no weight in determining whether a mathematical argument is sound. It matters a great deal, however, in giving an honest account of how that argument came to be.

It can take years to discover a question that takes only a few lines to state. A failed construction, a change of representation, or a passing observation may make an entire line of inquiry possible, yet leave scarcely a trace in the finished proof.

I use AI extensively in my own research, and the speed with which I can now pursue an idea gives me pause. I am increasingly concerned that those with the means to complete an argument most quickly may receive credit for the entirety of a discovery. I would like to see a mathematical community in which people can share unfinished thoughts without fearing that doing so may cost them their place in the history of their own ideas.

Much of what I have developed owes its existence to the work of others. My own record of attribution remains incomplete, and I continue to trace those intellectual debts, sometimes to a single remark in a paper or a comment on an integer sequence, and to give due credit to the people behind them.

I can choose to withhold my own name. I cannot make that choice for those whose work made mine possible.\par
\endgroup
\KMfrontfoot{kmthanks}{Special Thanks}{kmai}{Research methodology}
\hypertarget{kmai}{}\label{kmai}\pdfbookmark[0]{Research Methodology, AI Assistance, and Tools}{kmaimark}
\KMessayheading{9pt}{Research Methodology,\\AI Assistance, and Tools}
\begingroup
\fontsize{11.7}{15.4}\selectfont
\setlength{\parskip}{6pt}%
\hyphenpenalty=1800
This research was already under way when I first turned to AI. Since then I have used it extensively to explore ideas, write programs, run experiments, criticize arguments, formalize proofs, and draft and revise the text and figures. These systems have proposed conjectures, constructed proofs, and changed the direction of my research.

I am as interested in how a machine might choose to represent a problem as I am in its answer~\cite{KMMachineNative}. I like to try several descriptions, especially those that seem unnatural at first. What have I assumed in passing from one to another? What can I no longer see? I ask different AI agents to pursue competing ideas, seek counterexamples, and find errors in one another's arguments. They may all share the very assumption I most need to question.

I can find an argument before I understand it. I can also be quite sure I understand it and be wrong. To establish that it is sound, I have to justify each step~\cite{KMMethodology}. Lean checks a formal proof against the statement I give it. Does that statement say what I intended? Have I assumed part of what I set out to prove?

When I return to a failed construction, I often want the very example I left out of the finished proof. I try to record these attempts, the partial results and their dependencies, and how the ideas arose~\cite{KMProofPath}. The faster I can pursue an idea, the greater my obligation to verify the result, preserve that record, and acknowledge my debts. I am responsible for what I publish and for correcting my errors.

I have no interest in diminishing the contributions of the systems with which I have worked. An honest account of mathematical discovery should acknowledge the means by which it was achieved, however unconventional those means may be.\par
\endgroup
\vspace{9pt}\KMfrontline\vspace{6pt}
\begingroup
\fontsize{10.2}{12.7}\selectfont\parskip=3pt
\def\KMresource#1#2{\hangindent=83pt\hangafter=1\noindent
  \hbox to83pt{\scshape #1\hfil}#2\par}
\KMresource{This volume}{OpenAI Codex and multiple AI agents, Python, Lean~4, Mathlib, custom verification programs, dependency and axiom audits, pdf\LaTeX{}, and TikZ.}
\KMresource{Wider program}{OpenAI ChatGPT, NumPy, SciPy, SymPy, mpmath, GMP, MPFR, Lake, computational certificates, PyTorch, JAX, CUDA, experimental neural architectures, C, JavaScript, SQL, Git, GitHub, GitHub Actions, PGFPlots, and Matplotlib.}
\KMresource{Sources}{The \hyperlink{cite.OEISGeneral}{On-Line Encyclopedia of Integer Sequences (OEIS)}, arXiv, published mathematical literature, and computational reference databases.}
\KMresource{Time involved}{I estimate 20,000 hours of human reasoning and 150,000 hours of machine reasoning over the course of the research. Brute-force searches ran almost continuously.}
\endgroup
\KMfrontfoot{kmattribution}{Anonymity and attribution}{kmcontents}{Contents}
\endgroup
\hypertarget{kmcontents}{}\label{kmcontents}\pdfbookmark[0]{Contents}{kmcontentsmark}
\def\KMcontentsheading#1{\begin{center}{\KMdisplay #1\par}\end{center}\medskip}
\def\KMpartentry#1#2{\par\vspace{8pt}\noindent\hbox to\linewidth{\bfseries\hyperlink{#1}{#2}\hfil\hyperlink{#1}{\pageref*{#1}}}\par\smallskip}
\def\KMchapterentry#1#2#3{\par\noindent\hbox to\linewidth{\hbox to 2.6em{\hfil\hyperlink{work#1}{#2}\enspace}\hyperlink{work#1}{#3}\enspace\dotfill\enspace\hyperlink{work#1}{\pageref*{work#1}}}\par\vspace{2.5pt}}
\KMcontentsheading{Contents}
\noindent\hbox to\linewidth{\hyperlink{kmthanks}{Special Thanks}\enspace\dotfill\enspace\hyperlink{kmthanks}{\pageref*{kmthanks}}}\par
\KMguideentry{kmattribution}{A Note on Anonymity and Attribution}
\KMguideentry{kmai}{Research Methodology, AI Assistance, and Tools}
\noindent\hbox to\linewidth{\hyperlink{kmintro}{Introduction}\enspace\dotfill\enspace\hyperlink{kmintro}{\pageref*{kmintro}}}\par
\noindent\hbox to\linewidth{\hyperlink{kmreading}{Guide to the book}\enspace\dotfill\enspace\hyperlink{kmreading}{\pageref*{kmreading}}}\par
\noindent\hbox to\linewidth{\hyperlink{kmnotation}{Notation and scope}\enspace\dotfill\enspace\hyperlink{kmnotation}{\pageref*{kmnotation}}}\par
\KMguideentry{kmevidence}{Calculations and proofs}
\KMpartentry{kmpart1}{Part I. Realization and reconstruction}
\KMchapterentry{01}{1}{Realization and descent}
\KMchapterentry{02}{2}{Finite descriptions and reconstruction}
\KMchapterentry{03}{3}{Sufficient resolution}
\KMpartentry{kmpart2}{Part II. Projectors and operator calculus}
\KMchapterentry{04}{4}{Projectors and seed rank}
\KMchapterentry{05}{5}{Refinement and weighted transfer}
\KMchapterentry{06}{6}{Transfer and obstructions}
\KMchapterentry{07}{7}{Cyclic analytic functions}
\KMpartentry{kmpart3}{Part III. Semigroups and Gaussian probabilities}
\KMchapterentry{08}{8}{Semigroups and memory}
\KMchapterentry{09}{9}{Gaussian quadratic forms}
\KMpartentry{kmpart4}{Part IV. Cyclic vectors and invariant subspaces}
\KMchapterentry{10}{10}{Cyclicity and invariant subspaces}
\KMchapterentry{11}{11}{Positive operators on symmetric spaces}
\KMchapterentry{12}{12}{Spectral prescription on the half-line}
\KMpartentry{kmpart5}{Part V. Special functions and orthogonal polynomials}
\noindent\hbox to\linewidth{\hskip2.6em\hyperlink{sfcorrections}{Conventions, corrections and proofs for Chapters 14--21}\enspace\dotfill\enspace\hyperlink{sfcorrections}{\pageref*{sfcorrections}}}\par\smallskip
\KMchapterentry{13}{13}{Special functions}
\KMchapterentry{14}{14}{Polyphase differential lifts}
\KMchapterentry{15}{15}{Cyclotomic Stieltjes packets}
\KMchapterentry{16}{16}{Squarefree moments and Jacobi matrices}
\KMchapterentry{17}{17}{Depth, time and the M\"obius resolvent}
\KMchapterentry{18}{18}{Log-gamma packets}
\KMchapterentry{19}{19}{Meixner semigroups}
\KMchapterentry{20}{20}{Racah recoupling}
\KMchapterentry{21}{21}{\(q\)-Hahn and Askey--Wilson functions}
\kmguidefoot{kmai}{Research methodology}{kmsecond}{Contents continued}\clearpage\hypertarget{kmsecond}{}\KMcontentsheading{Contents\enspace\textit{continued}}
\KMpartentry{kmpart6}{Part VI. Congruences and arithmetic geometry}
\KMchapterentry{22}{22}{Euler congruences}
\KMchapterentry{23}{23}{Exact radical multiplicity}
\KMchapterentry{24}{24}{Integral descent on the three-pointed line}
\KMpartentry{kmpart7}{Part VII. Galois deformations and automorphy}
\KMchapterentry{25}{25}{Deformation forests}
\KMchapterentry{26}{26}{Tame and wild packet geometry}
\KMchapterentry{27}{27}{Patching support and Hecke packets}
\KMpartentry{kmpart8}{Part VIII. Weak transfer for exceptional groups}
\KMchapterentry{28}{28}{Weak realization on split \(G_2\)}
\KMchapterentry{29}{29}{Spin lines and split \(F_4\)}
\KMchapterentry{30}{30}{Type \(A\) Levi subgroups}
\KMchapterentry{31}{31}{The spectrum of \(F_4\)}
\KMchapterentry{32}{32}{Central lifting and spectral traces}
\KMchapterentry{33}{33}{Projective lifting and triality}
\KMchapterentry{34}{34}{Descent and the rank-six test}
\KMchapterentry{35}{35}{Algebraic adjoint parameters}
\KMchapterentry{36}{36}{A geometric test for lifting}
\KMchapterentry{37}{37}{Squarefree Hecke sums}
\KMpartentry{kmpart9}{Part IX. Local and global Langlands for general linear groups}
\KMchapterentry{38}{38}{Reciprocal cuts and joint moments}
\KMchapterentry{39}{39}{Normalized twists}
\KMchapterentry{40}{40}{Fourier identities and rank eight}
\KMchapterentry{41}{41}{A split change of rank}
\KMchapterentry{42}{42}{Short tests in rank eight}
\KMchapterentry{43}{43}{Restriction and stability}
\KMchapterentry{44}{44}{Inducing towers at Swan nine}
\KMchapterentry{45}{45}{Finite observations and global reciprocity}
\KMpartentry{kmend}{Conclusion}
\KMguideentry{kmafterword}{In closing}
\KMpartentry{kmappendices}{Chapter appendices}
\KMpartentry{kmformal}{Guide to the formal proofs}
\KMpartentry{kmplates}{Visual Supplement}
\KMpartentry{kmbib}{Bibliography}\kmguidefoot{kmcontents}{Contents}{kmintro}{Introduction}\clearpage
\hypertarget{kmintro}{}\label{kmintro}\pdfbookmark[0]{Introduction}{kmintromark}
\noindent\hbox to\linewidth{\small\scshape The Komorebi Program\hfil\hyperlink{kmcontents}{Contents}}\par
\smallskip{\color{KMrule}\hrule height .4pt}
\vspace{26pt}
\begin{center}
{\KMdisplay Introduction\par}
\end{center}
\bigskip
\begingroup
\setlength{\parindent}{1.35em}
\setlength{\parskip}{.45\baselineskip}
\noindent
Let \(V\) be a semisimple \(\ell\)-adic representation of the absolute
Galois group of a number field. At a good place \(v\) we record the polynomial
of arithmetic Frobenius
\[
 P_v(T)=\det(1-T\,\mathrm{Frob}_v\mid V)
       =1-a_vT+\cdots .
\]
How much of \(V\) can we recover if we retain only \(a_v\), at only
finitely many places, and to finite precision? Can we choose the places
and the precision before seeing \(V\)? And can we construct the
corresponding automorphic representations from the same data?

For a bounded family of geometric representations we give a conditional
answer in every rank. We fix the rank, coefficient prime, ramification set, conductor bounds,
and an interval of Hodge--Tate weights. Under the effective spectral
and local hypotheses of \hyperlink{work45}{Chapter~45} and the weight
and reciprocity assertions of \emph{The arithmetic tensor curve}, we
choose the observations in advance. From the traces of a member of
the family we recover all its good polynomials, its simple constituents
with multiplicities, and the associated cuspidal representations.
We can also pass from the cuspidal data back to Galois matrices
to any prescribed precision.

The order of the quantifiers matters here. On the automorphic side
a continuous norm twist can vary by an arbitrarily small amount.
We can still choose a fixed finite set of places, but the accuracy
needed at those places depends on the accuracy we request for the
twist. For the bounded arithmetic family, algebraicity, integrality,
and a bound on the degrees of the coefficients allow us to recover
the traces exactly by separating a finite set of possibilities.

There is a second question hidden in this formulation. Given a list
of numbers proposed as traces, how do we decide whether any representation
in the family has those traces? Even a set of observations that separates
all the members of a family need not give a way to recognize its image.
We encounter this distinction throughout the book.

Consider the local problem in rank eight over a field with two residue
elements. At Swan conductor nine, four level-one tests and the standard
root number distinguish the \(2{,}048\) prime-normalized members of
the twist-minimal families. To prove the comparison we must show that
the member so identified has the right local factors against \emph{every}
irreducible test of ranks one through four. The passage from these
few tests to all the required identities occupies
\hyperlink{work44}{Chapter~44}.

For an exceptional group even the object to be recovered needs care.
In the \(26\)-dimensional representation of \(F_4\), three distinct
semisimple conjugacy classes can have the same spectrum. Knowing every
coefficient of the characteristic polynomial still leaves a choice
of class. The adjoint trace resolves this ambiguity. Weak transfer asks for one automorphic representation realizing
the prescribed classes at almost all places.

For split \(E_8\) the order of the centralizer gives an
occurrence test. Under the marked tower and multiplicity hypotheses
of \hyperref[w37:order27-final]{Chapter~37}, an order greater than
\(27\) suffices for the pinned member of a bounded elliptic ordinary
position to occur discretely.

These examples explain why we begin with a calculus of representation
and reconstruction. We study which distinctions survive a change of
coordinates or a reduction of the data, how to recover what survives,
and when separate observations admit a common realization. For example, a
projection of a state may retain everything we can observe at time zero
and lose a coordinate that influences the state at the next step.
We can test whether this happens by following the omitted coordinate
through the evolution. This is the origin of the memory term in
\hyperlink{work08}{Chapter~8}.

By an \emph{algorithmic} correspondence we mean one for which we can
specify the input, construct the output by a terminating procedure,
and prove the comparison for that same output. We will keep track of
the hypotheses needed at each of these steps.
\endgroup
\kmguidefoot{kmcontents}{Contents}{kmreading}{Guide to the book}
\clearpage\thispagestyle{empty}
\hypertarget{kmreading}{}\label{kmreading}\pdfbookmark[0]{Guide to the book}{kmreadingmark}
\noindent\hbox to\linewidth{\small\scshape The Komorebi Program\hfil\hyperlink{kmcontents}{Contents}}\par
\smallskip{\color{KMrule}\hrule height .4pt}
\vspace{24pt}
\begin{center}
{\KMdisplay Guide to the book\par}
\end{center}
\medskip
\begingroup
\setlength{\parskip}{.6\baselineskip}
\noindent\textsc{The common question.}
For a class \(X\) of objects and observations \(T_i:X\to Y_i\), write
\[
 X(y)=\{x\in X:T_i(x)=y_i\text{ for every }i\}.
\]
Realization asks whether this set is nonempty. Recognition asks whether
its members are equivalent. Reconstruction asks how to produce a member,
and with what precision. The following routes through the book emphasize
different aspects of these questions.

\noindent\textsc{What survives reduction?}
We begin in \hyperlink{kmpart1}{Part~I} with compatibility and sufficient
resolution. The projectors of \hyperlink{kmpart2}{Part~II} separate
the coordinates we keep from those we omit. In \hyperlink{work08}{Chapter~8}
the omitted coordinates reappear as memory. In \hyperlink{kmpart4}{Part~IV}
the topology determines what we can approximate from one vector.
For a constructive example in the opposite direction, see
\hyperlink{work16}{Chapter~16}, where moments recover a Jacobi matrix.

\noindent\textsc{When do local choices agree?}
Integral descent in \hyperlink{work24}{Chapter~24} leads to the
question of compatible lifts in \hyperlink{kmpart7}{Part~VII}.
For weak transfer, read \hyperlink{work28}{Chapters~28--30} with
\hyperlink{work31}{Chapters~31 and 32} on spectral ambiguity.
\hyperlink{work33}{Chapters~33--37} treat the passage from projective
data to linear parameters.

\noindent\textsc{Where to begin with Langlands.}
For the local comparison, start with Theorem~1.1 of
\hyperlink{work43}{Chapter~43}. \hyperlink{work38}{Chapters~38--42}
supply the reductions for the rank-eight comparison over fields
with two residue elements. The matching applies when the unramified
self-twist group is nontrivial or some character twist has Swan
conductor at most eight.
\hyperlink{work44}{Chapter~44} treats Swan nine and then asks which
Weil actions can be realized on a single subspace of the matched
representation. Sections~28 and~29 treat tame inertia and
finite $p$-group images, respectively. For the global question,
start with Theorem~4.1 of
\hyperlink{work45}{Chapter~45}. Sections~1--3 give the analytic
hypotheses and finite observations. Section~5 passes from traces
to matrices, and Sections~7--9 treat validity. Sections~10--12 recover
monodromy and local classes. \hyperref[w45:substitute]{Section~12.5}
gives an alternative to (B) for genuine inputs under stronger hypotheses. Section~13 returns to validity for short
Hodge intervals. Section~14 gives a finite test for reduction to
the split group of type \(G_2\).
\hyperref[w45:upperproof]{Section~15} constructs the upper compact
search. \hyperref[w45:angular]{Section~16} constrains the Hodge
numbers of possible witnesses and gives the least rank of an
orthogonal witness in the algebraic adjoint case.
\hyperref[w45:finite-trace]{Sections~17--18} construct the
finite local tables and use them at one depth.
\hyperref[w45:archfinite]{Section~19} recovers the labels and
shifts at infinity. We end by counting regular cusps through
\hyperref[w45:regular-count]{intersections of compact cycles},
recovering their \hyperlink{w45exact}{coefficient fields} and
testing \hyperlink{w45closure}{what these classes generate}.

\noindent\textsc{Conventions and sources.}
See \hyperlink{kmnotation}{Notation and scope} for the conventions we use across chapters. The running heads link to the part, chapter and contents. We collect references in the \hyperlink{kmbib}{bibliography}.
We often restate established results to make the hypotheses and
normalizations explicit. We claim no priority for these reformulations.

\noindent\textsc{Further reading.}
The \hyperlink{kmappendices}{appendices} follow the conclusion.
The \hyperlink{kmformal}{guide to the formal proofs} lists the
results checked in Lean and the hypotheses used in each argument.
The \hyperlink{kmplates}{visual supplement} follows the proof guide. The original studies
are indexed at \url{https://komorebip.github.io/The-Komorebi-Program/}.
\endgroup
\kmguidefoot{kmintro}{Introduction}{kmnotation}{Notation and scope}
\clearpage\thispagestyle{empty}
\hypertarget{kmnotation}{}\label{kmnotation}\pdfbookmark[0]{Notation and scope}{kmnotationmark}
\noindent\hbox to\linewidth{\small\scshape The Komorebi Program\hfil\hyperlink{kmcontents}{Contents}}\par
\smallskip{\color{KMrule}\hrule height .4pt}
\vspace{24pt}
\begin{center}
{\KMdisplay Notation and scope\par}
\end{center}
\medskip
\begingroup
\setlength{\parskip}{.6\baselineskip}
\noindent\textsc{Objects and observations.}
In the notation of the \hyperlink{kmreading}{guide}, a genuine input
comes with the assurance that \(X(y)\) is nonempty. We may then ask
whether all its members are equivalent and how to recover a representative.
We also use the word \emph{recognition} for a different question in
\hyperlink{work45}{Chapter~45}. Given an arbitrary string of observations,
can we decide whether \(X(y)\) is nonempty? We call this the validity
problem. A reconstruction procedure may run forever on an invalid string.

\noindent\textsc{Fields and places.}
In the arithmetic chapters \(F\) denotes the ground field.
For a finite place \(v\) of a number field we write \(F_v\) for the
completion and \(q_v\) for the cardinality of its residue field.
For an \(\ell\)-adic representation, \(\ell\) is the residue
characteristic of the coefficient field. At \(v\mid\ell\) we use the comparison
specified in the statement at hand. The deformation parameter \(q\)
in \hyperlink{work21}{Chapter~21} is independent of this notation.

\noindent\textsc{Frobenius and weights.}
Arithmetic Frobenius acts by the \(q_v\)-power map on the algebraic closure
of the residue field. Geometric Frobenius is its inverse.
In Chapter~45 the cyclotomic character has Hodge--Tate label \(1\)
and weight \(2\). If \(\lambda\) is an arithmetic Frobenius root of
weight \(w\) at a good place, our Satake roots for the corresponding
uncentered and centered representations are respectively
\[
 \Sigma=c|\det|^{w/2}\ \longleftrightarrow\ \lambda^{-1},
 \qquad c\ \longleftrightarrow\ q_v^{w/2}\lambda^{-1}.
\]
We specify the local convention before comparing factors. For example, the semisimplification
of a representation records the simple constituents and their
multiplicities. It need not determine the extension classes.

\noindent\textsc{Marked parameters.}
In \hyperref[w37:marked]{Chapter~37, \S10} we write
\(Z_F=\mathbf R\times K_F^1\) to distinguish the full parameter group
from its compact factor. The symbol \(K_F\) has been used for each
of these groups in different sources. We keep the map to the Weil
group and the local maps fixed throughout a comparison. For weak realization
we seek one automorphic representation with the prescribed local
classes at almost all places. An occurrence theorem
asserts existence under its stated local and global conditions.
An effective construction also has to produce the requested data
and terminate.

\noindent\textsc{References and verification.}
We number statements within chapters. Roman numerals referring to
earlier papers and numbers in dated verification records retain
their original meaning. Each appendix retains its chapter and letter.
The \hyperlink{kmformal}{guide to the formal proofs} records the
scope of the formal statements and identifies their sources.
\endgroup
\kmguidefoot{kmreading}{Guide to the book}{kmevidence}{Calculations and proofs}
\clearpage
\hypertarget{kmevidence}{}\label{kmevidence}\pdfbookmark[0]{Calculations and proofs}{kmevidencemark}
\noindent\hbox to\linewidth{\small\scshape The Komorebi Program\hfil\hyperlink{kmcontents}{Contents}}\par
\smallskip{\color{KMrule}\hrule height .4pt}\vspace{20pt}
{\centering\KMdisplay Calculations and proofs\par}\KMfine
\begingroup
\setlength{\parskip}{7pt}\setlength{\parindent}{0pt}
A computation can enter an argument in several ways. To read a reported
value we first ask what was computed, over which inputs, and with what
control of the error. We then ask which step in the proof uses it.

\KMevidence{Exact check}
In \hyperlink{work44}{Chapter~44} the calculation in the integral
basis runs through \(512\) binary principal units. We distinguish
the enumeration of those units from the argument reducing the
local comparison to a finite set. Both are needed to draw a conclusion
about the whole family. Checking a few members would test the formulas
only on those members.

\KMevidence{Numerical comparison}
In \hyperlink{work08}{Chapter~8} exact lumping gives a reported
residual of \(2.220\times10^{-16}\). This is a discrepancy between
two computed values. The vanishing in the exact model follows
from the intertwining identity. For the perturbed example we compare
the measured ten-step error with a bound derived separately.

\KMevidence{Certified bound}
In \hyperlink{work09}{Chapter~9} the error allowed in the input
coefficients matters even if the subsequent algebra is exact. A
certified interval includes every value allowed by its hypotheses.
We distinguish an enclosure proved for specified input intervals
from agreement between two evaluations at selected points.

\KMevidence{Applying a result}
The determinant identities in \hyperlink{work28}{Chapter~28}
concern specific operations on representations. To apply them
to a lift, we must construct the lift and identify those operations.
The \hyperlink{kmformal}{guide to the formal proofs} records the
hypotheses for the steps checked in Lean.

\KMevidence{Reading the figures}
For a finite diagram we follow the named arrows and their order.
For a plot we use the axes, parameter values and legend to identify
the quantity being compared. A change in scale can change the
apparent agreement of two curves. We refer to the formula or table
for the values and to the proof for the range of validity.
\par\medskip
\begin{center}
\begin{tikzpicture}[x=1pt,y=1pt,font=\small]
\foreach \x/\a in {0/0,56/0.02,112/0.04,168/0.06,224/0.08,280/0.10}{
  \draw[KMrule,line width=.32pt] (\x,0)--(\x,89);
  \node[below,text=KMslate,font=\footnotesize] at (\x,-2) {\a};}
\draw[KMslate,line width=.45pt](0,0)--(280,0);
\foreach \y/\h/\f/\g in {75/1/194.687/131.510,45/2/7.927/117.527,15/3/223.866/249.080}{
  \node[left] at (-6,\y) {\(S_{\h}\)};
  \draw[KMteal,line width=1.2pt] (0,\y+4)--(\f,\y+4);
  \fill[KMteal] (\f,\y+4) circle(2.45pt);
  \draw[KMrust,line width=1.2pt,dash pattern=on 3.5pt off 2pt] (0,\y-4)--(\g,\y-4);
  \fill[KMrust] (\g-2.3,\y-6.3) rectangle (\g+2.3,\y-1.7);}
\fill[KMteal] (26,107) circle(2.45pt);
\node[right] at (31,107) {\(S_i(1/2)-S_i(3/4)\)};
\fill[KMrust] (159,104.7) rectangle (163.6,109.3);
\node[right] at (166,107) {\(S_i(1)-S_i(3/4)\)};
\end{tikzpicture}
\end{center}
\noindent\textit{Reading a comparison.}
In \hyperref[w21:major]{Chapter~21} take \(N=3\) and
\(\kappa_1=\kappa_2=\kappa_3=1/2\). Write \(S_i(q)\) for the sum
of the \(i\) largest probabilities in the second row. The exact calculation
proves both differences positive for \(i=1,2,3\), even for the shortest segment.

\endgroup
\kmguidefoot{kmnotation}{Notation and scope}{kmpart1}{Part I}
\clearpage

\clearpage
\clearpage
\endgroup
\pagenumbering{arabic}

\clearpage
\begingroup
\pagestyle{empty}\thispagestyle{empty}
\normalfont\normalsize
\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}
\setlength{\emergencystretch}{2em}\setlength{\smallskipamount}{5pt plus 1pt minus .5pt}
\def\kmguidefoot#1#2#3#4{\vfill{\color{KMrule}\hrule height .4pt}\smallskip\noindent
\hbox to\linewidth{\small\scshape\hyperlink{#1}{#2}\hfil\normalfont\thepage\hfil\scshape\hyperlink{#3}{#4}}\par}
\hypertarget{kmpart1}{}\label{kmpart1}\pdfbookmark[0]{Part I. Realization and reconstruction}{kmpart1mark}
\def\kmentry#1#2{\par\noindent
\begin{minipage}[t]{.077\linewidth}\normalfont\small\hyperlink{work#1}{\number#1\relax}\end{minipage}%
\begin{minipage}[t]{.839\linewidth}\raggedright\hyperlink{work#1}{#2}\end{minipage}\hfill
\begin{minipage}[t]{.08\linewidth}\raggedleft\hyperlink{work#1}{\pageref*{work#1}}\end{minipage}\par}
\noindent\hbox to\linewidth{\small\scshape\color{KMnavy}Part I\hfil\hyperlink{kmcontents}{Contents}}\par
\smallskip{\color{KMrule}\hrule height .4pt}
\vspace{12pt}
\begin{center}
{\KMdisplay Realization and reconstruction\par}
\end{center}
\medskip
{\itshape When do several observations describe the same object?\par}
\medskip
\noindent Suppose that we know the sum \(a\) and the difference \(b\)
of two integers \(x,y\). Over the rationals there is exactly one answer,
\[
 x=\frac{a+b}{2},\qquad y=\frac{a-b}{2}.
\]
Over the integers the answer exists precisely when \(a\equiv b\pmod 2\).
Over \(\mathbf F_2\) the two observations coincide. Even when they
agree, we have two choices for \((x,y)\).
\par\medskip
\noindent The same formulas thus raise three questions. Which data
can occur together? What ambiguity remains when they occur? Can we
recover a solution from the data? In \hyperlink{work01}{Chapter~1}
we express the first question in terms of the image of a single map.
When the observations are local, we also have to decide whether the
local solutions descend.
\par\medskip
\noindent For an infinite group even the collection of all finite
quotients may leave the group undetermined.
In \hyperlink{work02}{Chapter~2} we study the extra information carried
by a marked element and the cost of specifying its tests.
\par\medskip
\noindent In \hyperlink{work03}{Chapter~3} we allow the observer to
act on the object. Two states that agree today may give different
answers after a single operation. A reduction is sufficient for the
specified observations if they agree after every admissible continuation
whenever the reduced states agree.
\par\vspace{23pt}
\noindent\hbox to\linewidth{\small\scshape Ch.\hfill \hfill Page}\par\smallskip{\color{KMrule}\hrule height .4pt}

\vspace{27pt}
\kmentry{01}{Komorebi Space: Coherent Realizations, Obstructions, and Descent}

\vspace{27pt}
\kmentry{02}{Realization Boundaries: Finite Grammar, Infinite Groups, and the Limits of Reconstruction}

\vspace{27pt}
\kmentry{03}{Sufficient Resolution: Exact reduction, hidden memory, and certified reconstruction}
\kmguidefoot{kmcontents}{Contents}{kmpart2}{Next part}
\clearpage
\endgroup

\input{src/chapters01-03.tex}
\clearpage
\begingroup
\pagestyle{empty}\thispagestyle{empty}
\normalfont\normalsize
\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}
\setlength{\emergencystretch}{2em}\setlength{\smallskipamount}{5pt plus 1pt minus .5pt}
\def\kmguidefoot#1#2#3#4{\vfill{\color{KMrule}\hrule height .4pt}\smallskip\noindent
\hbox to\linewidth{\small\scshape\hyperlink{#1}{#2}\hfil\normalfont\thepage\hfil\scshape\hyperlink{#3}{#4}}\par}
\hypertarget{kmpart2}{}\label{kmpart2}\pdfbookmark[0]{Part II. Projectors and operator calculus}{kmpart2mark}
\def\kmentry#1#2{\par\noindent
\begin{minipage}[t]{.077\linewidth}\normalfont\small\hyperlink{work#1}{\number#1\relax}\end{minipage}%
\begin{minipage}[t]{.839\linewidth}\raggedright\hyperlink{work#1}{#2}\end{minipage}\hfill
\begin{minipage}[t]{.08\linewidth}\raggedleft\hyperlink{work#1}{\pageref*{work#1}}\end{minipage}\par}
\noindent\hbox to\linewidth{\small\scshape\color{KMnavy}Part II\hfil\hyperlink{kmcontents}{Contents}}\par
\smallskip{\color{KMrule}\hrule height .4pt}
\vspace{12pt}
\begin{center}
{\KMdisplay Projectors and operator calculus\par}
\end{center}
\medskip
{\itshape How much of an operator can we recover from its blocks?\par}
\medskip
\noindent Suppose we observe the \(i\)-th component after two
successive operations \(T\) and \(S\). Starting in the \(j\)-th
component, we may reach the \(i\)-th through several intermediate
components. For pairwise orthogonal projections \(P_1,\ldots,P_m\)
with sum \(I\), the contribution through \(k\) appears in the identity
\[
 P_i ST P_j=\sum_{k=1}^{m} (P_i S P_k)(P_k T P_j).
\]
A nonzero block requires a route from \(j\) to \(i\). Several nonzero
contributions can sum to zero. We must therefore keep the maps along
the routes as well as the list of routes.
\par\medskip
\noindent In \hyperlink{work04}{Chapter~4} we use these coordinates
to study generation. Given a family of operators, how many starting
vectors suffice to generate the space?
In \hyperlink{work05}{Chapter~5} we split the projections further
and follow the weights of the new summands. Cancellation can increase
the divisibility of a sum beyond that of any of its terms.
\par\medskip
\noindent In \hyperlink{work06}{Chapter~6} we compare different
composites between two systems of coordinates. We then specialize
to power series in \hyperlink{work07}{Chapter~7}. Projection onto
the exponents in one residue class gives a concrete operator calculus
that we use again in \hyperlink{kmpart5}{Part~V}.
\par\vspace{23pt}
\noindent\hbox to\linewidth{\small\scshape Ch.\hfill Projector Resolved Seed Calculus I--IV\hfill Page}\par\smallskip{\color{KMrule}\hrule height .4pt}

\vspace{27pt}
\kmentry{04}{\textsc{I.}\enspace Typed operator systems, seed rank, and exact packet coordinates}

\vspace{27pt}
\kmentry{05}{\textsc{II.}\enspace Refinement towers, weighted transfer, and integral separation of operator packets}

\vspace{27pt}
\kmentry{06}{\textsc{III.}\enspace Typed transfer, nonlinear packets, and obstruction theory}

\vspace{27pt}
\kmentry{07}{\textsc{IV.}\enspace Cyclic analytic functions, reciprocal families, and spectral zero data}
\kmguidefoot{kmpart1}{Previous part}{kmpart3}{Next part}
\clearpage
\endgroup

\input{src/chapters04-07.tex}
\clearpage
\begingroup
\pagestyle{empty}\thispagestyle{empty}
\normalfont\normalsize
\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}
\setlength{\emergencystretch}{2em}\setlength{\smallskipamount}{5pt plus 1pt minus .5pt}
\def\kmguidefoot#1#2#3#4{\vfill{\color{KMrule}\hrule height .4pt}\smallskip\noindent
\hbox to\linewidth{\small\scshape\hyperlink{#1}{#2}\hfil\normalfont\thepage\hfil\scshape\hyperlink{#3}{#4}}\par}
\hypertarget{kmpart3}{}\label{kmpart3}\pdfbookmark[0]{Part III. Semigroups and Gaussian probabilities}{kmpart3mark}
\def\kmentry#1#2{\par\noindent
\begin{minipage}[t]{.077\linewidth}\normalfont\small\hyperlink{work#1}{\number#1\relax}\end{minipage}%
\begin{minipage}[t]{.839\linewidth}\raggedright\hyperlink{work#1}{#2}\end{minipage}\hfill
\begin{minipage}[t]{.08\linewidth}\raggedleft\hyperlink{work#1}{\pageref*{work#1}}\end{minipage}\par}
\noindent\hbox to\linewidth{\small\scshape\color{KMnavy}Part III\hfil\hyperlink{kmcontents}{Contents}}\par
\smallskip{\color{KMrule}\hrule height .4pt}
\vspace{12pt}
\begin{center}
{\KMdisplay Semigroups and Gaussian probabilities\par}
\end{center}
\medskip
{\itshape How can we account for the coordinates we discard?\par}
\medskip
\noindent A particle can leave the observed states and later return.
If we discard it at an intermediate time, we change the observed
evolution. The block identity of \hyperlink{kmpart2}{Part~II}
measures this change exactly. Let \(T(t)\) be a linear semigroup,
let \(C\) record the visible coordinates, and let \(R\) reconstruct a
state with \(CR=I\). For \(S(t)=CT(t)R\) we have
\[
 S(t+s)-S(t)S(s)=CT(t)(I-RC)T(s)R.
\]
The right side describes the part of the state hidden at time \(s\)
that becomes visible after a further interval \(t\). In
\hyperlink{work08}{Chapter~8} we derive equations in which the
earlier visible states enter through a memory term.
\par\medskip
\noindent In \hyperlink{work09}{Chapter~9} we seek an error bound
when only part of a spectrum is known. Diagonalization expresses a
Gaussian quadratic form as a weighted sum of independent squares.
Write \(Q=Q_0+H\) for the retained and omitted sums. For every
\(\delta>0\),
\[
 \Pr(Q>u)\leq \Pr(Q_0>u-\delta)+\Pr(H>\delta).
\]
Even this elementary bound requires information about the omitted
sum on the scale of the desired tail probability. We use spectral
bounds and the K-COS method to enclose that probability.
\par\vspace{23pt}
\noindent\hbox to\linewidth{\small\scshape Ch.\hfill \hfill Page}\par\smallskip{\color{KMrule}\hrule height .4pt}

\vspace{27pt}
\kmentry{08}{Transfer Semigroups and Memory: Probabilistic refinement, fractional operators, and exact hidden-state elimination}

\vspace{27pt}
\kmentry{09}{The K-COS Method: Structured Gaussian Quadratic Forms, Spectral Compression, and Certified Extreme-Tail Evaluation}
\kmguidefoot{kmpart2}{Previous part}{kmpart4}{Next part}
\clearpage
\endgroup

\input{src/chapters08-09.tex}
\clearpage
\begingroup
\pagestyle{empty}\thispagestyle{empty}
\normalfont\normalsize
\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}
\setlength{\emergencystretch}{2em}\setlength{\smallskipamount}{5pt plus 1pt minus .5pt}
\def\kmguidefoot#1#2#3#4{\vfill{\color{KMrule}\hrule height .4pt}\smallskip\noindent
\hbox to\linewidth{\small\scshape\hyperlink{#1}{#2}\hfil\normalfont\thepage\hfil\scshape\hyperlink{#3}{#4}}\par}
\hypertarget{kmpart4}{}\label{kmpart4}\pdfbookmark[0]{Part IV. Cyclic vectors and invariant subspaces}{kmpart4mark}
\def\kmentry#1#2{\par\noindent
\begin{minipage}[t]{.077\linewidth}\normalfont\small\hyperlink{work#1}{\number#1\relax}\end{minipage}%
\begin{minipage}[t]{.839\linewidth}\raggedright\hyperlink{work#1}{#2}\end{minipage}\hfill
\begin{minipage}[t]{.08\linewidth}\raggedleft\hyperlink{work#1}{\pageref*{work#1}}\end{minipage}\par}
\noindent\hbox to\linewidth{\small\scshape\color{KMnavy}Part IV\hfil\hyperlink{kmcontents}{Contents}}\par
\smallskip{\color{KMrule}\hrule height .4pt}
\vspace{12pt}
\begin{center}
{\KMdisplay Cyclic vectors and invariant subspaces\par}
\end{center}
\medskip
{\itshape Can every nonzero vector generate the whole space?\par}
\medskip
\noindent In \hyperlink{work04}{Chapter~4} we asked how many vectors
generate a system. We now fix a single bounded operator \(T\) on a
Banach space \(X\) and ask which vectors generate a dense subspace.
The smallest norm-closed \(T\)-invariant subspace containing \(x\) is
\[
 \overline{\operatorname{span}}\{x,Tx,T^2x,\ldots\}.
\]
If every nonzero vector is cyclic, any nonzero closed invariant
subspace contains a dense linear span and must equal \(X\).
Conversely, a nonzero vector that fails to be cyclic gives a proper
nonzero closed invariant subspace by the same formula.
\par\medskip
\noindent In \hyperlink{work10}{Chapter~10} we construct operators
on sequence and function spaces. At the weak-star endpoints the
choice of closure enters the statement itself. To prove density we
ask which functionals annihilate all the iterates. When the duality
is given by integration, the same test makes sense on many function
spaces at once.
\par\medskip
\noindent In \hyperlink{work11}{Chapter~11} we keep a positive
operator fixed and determine when density for this pairing gives
norm density on a fully symmetric space. In
\hyperlink{work12}{Chapter~12} we turn to the half-line and prescribe
the nonzero spectrum, with algebraic multiplicities, after a rank-one
perturbation.
\par\vspace{23pt}
\noindent\hbox to\linewidth{\small\scshape Ch.\hfill \hfill Page}\par\smallskip{\color{KMrule}\hrule height .4pt}

\vspace{27pt}
\kmentry{10}{Counterexamples to the invariant subspace problem on $\ell^p$, c$_0$, L$^p$(0,1), and L$^p$(0,$\infty$): All finite exponents over both scalar fields, with weak-star endpoints}

\vspace{27pt}
\kmentry{11}{Positive operators and cyclicity on fully symmetric spaces}

\vspace{27pt}
\kmentry{12}{Rank-one spectral prescription and cyclicity on the half-line}
\kmguidefoot{kmpart3}{Previous part}{kmpart5}{Next part}
\clearpage
\endgroup

\input{src/chapters10-12.tex}
\clearpage
\begingroup
\pagestyle{empty}\thispagestyle{empty}
\normalfont\normalsize
\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}
\setlength{\emergencystretch}{2em}\setlength{\smallskipamount}{5pt plus 1pt minus .5pt}
\def\kmguidefoot#1#2#3#4{\vfill{\color{KMrule}\hrule height .4pt}\smallskip\noindent
\hbox to\linewidth{\small\scshape\hyperlink{#1}{#2}\hfil\normalfont\thepage\hfil\scshape\hyperlink{#3}{#4}}\par}
\hypertarget{kmpart5}{}\label{kmpart5}\pdfbookmark[0]{Part V. Special functions and orthogonal polynomials}{kmpart5mark}
\def\kmentry#1#2{\par\noindent
\begin{minipage}[t]{.077\linewidth}\normalfont\small\hyperlink{work#1}{\number#1\relax}\end{minipage}%
\begin{minipage}[t]{.839\linewidth}\raggedright\hyperlink{work#1}{#2}\end{minipage}\hfill
\begin{minipage}[t]{.08\linewidth}\raggedleft\hyperlink{work#1}{\pageref*{work#1}}\end{minipage}\par}
\noindent\hbox to\linewidth{\small\scshape\color{KMnavy}Part V\hfil\hyperlink{kmcontents}{Contents}}\par
\smallskip{\color{KMrule}\hrule height .4pt}
\vspace{12pt}
\begin{center}
{\KMdisplay Special functions and orthogonal polynomials\par}
\end{center}
\medskip
{\itshape How does an arithmetic sequence determine an operator?\par}
\medskip
\noindent Let \(\mu\) be a finite positive measure of infinite support
on \([0,1]\). The constant function \(1\) is cyclic for multiplication
by \(x\) on \(L^2(\mu)\), since polynomials are dense. Its moments
\(m_k=\int_0^1 x^k\,d\mu(x)\) give the entire Gram matrix of the orbit,
\[
             \langle x^i,x^j\rangle=m_{i+j}.
\]
Orthogonalizing in order of degree with positive leading coefficients,
we recover the Jacobi matrix of multiplication by \(x\).
\par\medskip
\noindent After the analytic constructions of \hyperlink{work13}{Chapter~13}
we return to the residue classes of \hyperlink{work07}{Chapter~7}.
In Chapters~14--16 we pass from these sections to a squarefree
energy whose values at successive depths are precisely the moments
of a discrete measure. The squares have erased the arithmetic signs.
\par\medskip
\noindent In Chapters~17--19 we return to the signed series. Time
averaging recovers the positive weights, and a joint limit in time
and depth leads to log-gamma functions and a Meixner semigroup.
In Chapters~20 and~21 we compare two ways of coupling three factors,
first in the classical case and then under deformation by \(q\).
\par\vspace{23pt}
\noindent\hbox to\linewidth{\small\scshape Ch.\hfill \hfill Page}\par\smallskip{\color{KMrule}\hrule height .4pt}

\vspace{13pt}
\noindent\hyperlink{sfcorrections}{Conventions, corrections and proofs for Chapters 14--21}\hfill\hyperlink{sfcorrections}{\pageref*{sfcorrections}}\par\medskip
\kmentry{13}{Special Functions}
\par\medskip{\small\scshape Projector-Generated Special Functions}\par

\vspace{13pt}
\kmentry{14}{\textsc{I.}\enspace Polyphase differential lifts and Bernoulli--Lerch wavelets}

\vspace{13pt}
\kmentry{15}{\textsc{II.}\enspace Cyclotomic Stieltjes packets, resultants and positive energy resolvents}

\vspace{13pt}
\kmentry{16}{\textsc{III.}\enspace Squarefree Stieltjes--Jacobi functions and Hankel determinants}

\vspace{13pt}
\kmentry{17}{\textsc{IV.}\enspace Squarefree depth--time kernels and Möbius resolvents}

\vspace{13pt}
\kmentry{18}{\textsc{V.}\enspace Log-gamma Gabor packets and Meixner--Pollaczek spectra}

\vspace{13pt}
\kmentry{19}{\textsc{VI.}\enspace Meixner shape semigroups and polynomial martingales}

\vspace{13pt}
\kmentry{20}{\textsc{VII.}\enspace SU(1,1) Racah recoupling and pentagon coherence}

\vspace{13pt}
\kmentry{21}{\textsc{VIII.}\enspace q-Hahn packets and Askey--Wilson transfer functions}
\kmguidefoot{kmpart4}{Previous part}{kmpart6}{Next part}
\clearpage
\endgroup
\hypertarget{sfcorrections}{}\label{sfcorrections}\pdfbookmark[1]{Conventions and proofs for Chapters 14--21}{sfregister}
\begingroup
\normalfont\fontsize{9.6}{11.6}\selectfont
\pagestyle{empty}\thispagestyle{empty}
\setlength{\parindent}{0pt}
\setlength{\parskip}{4pt plus 1pt}
\setlength{\emergencystretch}{2em}
\setlength{\abovedisplayskip}{6pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{6pt plus 1pt minus 1pt}
\noindent\hbox to\linewidth{\small\scshape\hyperlink{kmpart5}{Part V}\hfil Chapters 14--21}\par
\hrule\medskip
\begin{center}{\KMdisplay Conventions and corrections for the series\par}\end{center}
The eight constructions that follow Chapter~13 use several descriptions of
the same data. An endpoint can disappear on passing to a smaller space,
and the sign of a residue depends on the spectral variable. The following
notes record the conventions used in this edition. The identifiers
C01--C12 agree with the correction register of the special-functions series.

\medskip
\textbf{C01. The atom at zero (Chapter 15).}
For \(a>1/2\), \(\beta>0\) and a character \(\chi\) modulo \(q\), write
\[
 w_n=\mu(n)^2|\chi(n)|^2n^{-2a},\qquad
 x_n=(1-n^{-\beta})^2,\qquad E_k=\sum_{n\ge1}w_nx_n^k.
\]
Here \(w_1=1\) and \(x_1=0\). At depth zero we take \(x^0=1\) throughout.
The number-basis calculation on \(\ell^2(\{2,3,\ldots\})\) therefore gives
the full energy for \(k\ge1\), but only \(E_0-1\) at \(k=0\). The signed
amplitude, in its range \(a>1\), likewise requires the missing term \(1\)
at depth zero. One can include the first basis vector for the bounded
contraction and restrict its logarithmic scale generator to \(n\ge2\).

\medskip
\textbf{C02. The modulus (Chapters 15--18).}
The relation \(|\chi(n)|^2=\mathbf{1}_{(n,q)=1}\) uses the modulus of
the character as given. The principal character modulo four has conductor
one and vanishes at two. Replacing the modulus by the conductor in this
example would restore the Euler factor at two. For a primitive character
the two parameters agree.

\medskip
\textbf{C03. The wavelet mean (Chapter 14).}
With \(f_k(x)=x^{-2}(1-x^{-2})^k\) and \(\psi_k=-f_k'\) on \(x>1\),
\[
 \int_1^\infty\psi_k(x)\,dx=f_k(1)
 =\begin{cases}1&k=0,\\0&k\ge1.\end{cases}
\]
The sign change at \(\sqrt{k+1}\) is interior exactly at positive depth.
This is also the range of the Mellin response theorem.

\medskip
\textbf{C04. The location of quadrature nodes (Chapter 16).}
For the measure \(\sum_n w_n\delta_{x_n}\), a nonzero polynomial \(p\)
cannot vanish at every positive atom. Hence the Rayleigh quotient
\(\sum_n w_nx_n|p(x_n)|^2/\sum_n w_n|p(x_n)|^2\) lies strictly between
zero and one. The eigenvalues of every finite Jacobi compression, hence
the Gaussian nodes, lie in that interval. They can fall in gaps between
atoms. For \(a=\beta=2\) and \(q=1\), the single node satisfies
\[
 0<\frac{E_1}{E_0}<\sum_{n\ge2}n^{-4}
 <\frac1{16}+\int_2^\infty x^{-4}\,dx=\frac5{48}<\frac9{16}=x_2 .
\]
The exactness of the first \(2m\) moments for \(m\) nodes is unaffected.

\medskip
\textbf{C05. Spectral weights and residues (Chapter 16).}
For each normalized quadrature weight \(\lambda_j>0\) and node
\(\xi_j\in(0,1)\), the pole lies on \((1,\infty)\). Its residue in \(z\) is
\[
 \operatorname*{Res}_{z=1/\xi_j}\frac{E_0\lambda_j}{1-z\xi_j}
 =-\frac{E_0\lambda_j}{\xi_j}<0 .
\]
\vfill\hrule\smallskip\centerline{\small\hyperlink{kmcontents}{\thepage}}
\clearpage
\noindent\hbox to\linewidth{\small\scshape\hyperlink{kmpart5}{Part V}\hfil The positive measure}\par
\hrule\medskip
\begin{center}{\large\bfseries Two limiting arguments for Chapter 16\par}\end{center}
\textbf{C06. Convergence of all fixed moments.}
Write \(E_{a,\beta,q}(k)=E_k\) as in C01. We use the squarefree counting
law of Chapter~15, with density
\(\delta_q=\zeta(2)^{-1}\prod_{p\mid q}p/(p+1)\) and error \(O_q(\sqrt X)\)
up to \(X\). Put \(\alpha=(2a-1)/\beta\) and \(b=(2a-1/2)/\beta\).
For \(k\ge1\), partial summation with \(g(x)=x^{-2a}(1-x^{-\beta})^{2k}\)
gives the main term \(\delta_q\mathrm B(\alpha,2k+1)/\beta\).
Indeed, the substitution \(y=x^{-\beta}\) evaluates the integral of
\(g\) and bounds the error by a constant times
\[
 \int_1^\infty\sqrt{x}\,|g'(x)|\,dx
 \le \frac{2a}{\beta}\mathrm B(b,2k+1)+2k\,\mathrm B(b+1,2k)
 =O(k^{-b}).
\]
Since \(b>\alpha\), the beta integral asymptotic gives
\(E_k\sim\delta_q\Gamma(\alpha)(2k)^{-\alpha}/\beta\).
Under the probability law \(w_nx_n^k/E_k\), set \(U_k=2k n^{-\beta}\)
and \(u_k=k(1-x_n)=U_k-U_k^2/(4k)\).
Multiplication by \(n^{-\beta m}\) shifts \(a\) by \(\beta m/2\), so for
each integer \(m\ge0\),
\[
 \mathbb E_k[U_k^m]=(2k)^m
 \frac{E_{a+\beta m/2,\beta,q}(k)}{E_{a,\beta,q}(k)}
 \longrightarrow \frac{\Gamma(\alpha+m)}{\Gamma(\alpha)} .
\]
For \(m\ge1\), factor the difference of powers and use \(0\le u_k\le U_k\)
to get \(0\le U_k^m-u_k^m\le mU_k^{m+1}/(4k)\). Its expectation tends to
zero by the preceding limit at \(m+1\). This proves moment convergence
for \(u_k\). The limiting Gamma law has a moment generating function near
zero and is determinate, so weak convergence follows as well.

For fixed degree \(m\), the coefficients below the leading term of the
monic orthogonal polynomial solve the system with matrix
\((\mathbb E_k[u_k^{i+j}])_{0\le i,j<m}\) and right side
\((-\mathbb E_k[u_k^{m+i}])_{0\le i<m}\). The limiting matrix is positive
definite since the Gamma density is positive on \((0,\infty)\).
Continuity of inversion gives the monic limit
\((-1)^m m!L_m^{(\alpha-1)}\). Continuity of determinants gives the
corresponding moment determinant limits.

\medskip
\textbf{C07. The principal cusp.}
For \(a=\beta=2\) and \(q=1\), C06 gives \(E_k\sim Ak^{-3/2}\) with
\(A=3/(2^{5/2}\pi^{3/2})\). Thus \(\mathcal E(z)=\sum_{k\ge0}E_kz^k\)
converges at \(1\). For \(t>0\) put \(S(t)=\sum_{k\ge1}k^{-3/2}(1-e^{-tk})\).
The function \(f(u)=u^{-3/2}(1-e^{-u})=u^{-1/2}\int_0^1 e^{-su}\,ds\)
is decreasing and integrable. Integration by parts gives
\(\int_0^\infty f=2\sqrt\pi\), and \(\int_0^t f\le2\sqrt t\). Therefore
\[
 2\sqrt\pi-2\sqrt t\le\int_t^\infty f(u)\,du
 \le t\sum_{k\ge1}f(tk)=S(t)/\sqrt t\le2\sqrt\pi .
\]
For \(\varepsilon>0\), choose \(K\) so that \(r_k=E_k-Ak^{-3/2}\)
satisfies \(|r_k|\le\varepsilon k^{-3/2}\) for \(k\ge K\). Then
\[
 |\mathcal E(1)-\mathcal E(e^{-t})-AS(t)|
 \le t\sum_{1\le k<K}k|r_k|+\varepsilon S(t).
\]
Divide by \(\sqrt t\), let \(t\downarrow0\), then let \(\varepsilon\downarrow0\).
As \(t=-\log z\sim1-z\) for real \(z\uparrow1\), this yields
\(\mathcal E(1)-\mathcal E(z)\sim 3\sqrt{1-z}/(2^{3/2}\pi)\).
The argument uses the discrete coefficients throughout.
\vfill\hrule\smallskip\centerline{\small\hyperlink{kmcontents}{\thepage}}
\clearpage
\noindent\hbox to\linewidth{\small\scshape\hyperlink{kmpart5}{Part V}\hfil Signed moments and changes of basis}\par
\hrule\medskip
\begin{center}{\large\bfseries What the finite identities imply\par}\end{center}
\textbf{C08. Degree in signed rational matching (Chapter 17).}
Let \(c_0,\ldots,c_{2m-1}\) be the prescribed moments. For
\(Q(z)=1+\sum_{j=1}^m q_jz^j\), vanishing of the coefficients of
degrees \(m,\ldots,2m-1\) in \(Q(z)\sum_{i=0}^{2m-1}c_i z^i\) gives
\[
 \sum_{j=1}^m c_{m+i-j}q_j=-c_{m+i},\qquad 0\le i<m .
\]
Reversing the columns gives the Hankel matrix \((c_{i+j})_{0\le i,j<m}\).
If it is invertible, we obtain a unique \(Q\) of degree at most \(m\)
and the terms below degree \(m\) give \(P\). For a decomposition into
\(m\) simple fractions, require \(\deg Q=m\) and distinct zeros.
At \(m=2\) the data \((0,1,0,0)\) have Hankel determinant \(-1\) but
give \(P=z\) and \(Q=1\). This example concerns general signed moments.
Whether the degree drops for a given M\"obius packet requires a separate
calculation. The positive energy law in C06 leaves the estimate for
cancellation of the M\"obius signs open.

\medskip
\textbf{C09. Choice of signs in the recurrence (Chapter 20).}
In the equal-half-shape example with one excitation,
\[
 R=\begin{pmatrix}1/2&\sqrt3/2\\ \sqrt3/2&-1/2\end{pmatrix},
 \qquad R\operatorname{diag}(0,2)R^T=
 \begin{pmatrix}3/2&-\sqrt3/2\\ -\sqrt3/2&1/2\end{pmatrix}.
\]
For an irreducible real symmetric tridiagonal \(J\) with off-diagonal
entries \(b_j\), take \(d_0=1\), \(d_{j+1}=d_j\operatorname{sgn}(b_j)\)
and \(D=\operatorname{diag}(d_j)\). Now \(DJD\) has entries \(|b_j|\)
off the diagonal in the adjacent positions. If \(JR=R\Lambda\), then
\((DJD)(DR)=(DR)\Lambda\). The basis signs change along with the recurrence.

\medskip
\textbf{C10. What the pentagon checks (Chapters 20 and 21).}
Let \(B_1,\ldots,B_5\) be isometries onto one common space and set
\(B_6=B_1\). The ordered product of \(B_i^*B_{i+1}\) is the identity
because each \(B_iB_i^*\) is the same projection. Independent changes of
sign or order within each basis preserve closure when used consistently.
Even the wrong common space passes this test. The representation relations,
lowest-weight equations, pair spectra and tree eigenvectors therefore need
independent checks.

\medskip
\textbf{C11. Termination and orthogonality (Chapter 21).}
Take \(N=1\), \(q=1/2\), \(\alpha=\beta=1/2\), \(\gamma=4\), \(\delta=1\).
Then \(\gamma q=q^{-N}=2\). All denominators needed for \(n,y\in\{0,1\}\)
are nonzero. Yet \(\mu(y)=q^{-y}+\gamma\delta q^{y+1}\) takes the value
\(3\) at both points. For \(y=1\) the upper parameter
\(\gamma\delta q^{y+1}=1\) kills the first nonconstant term, just as
\(q^{-y}=1\) does at \(y=0\). Both rows are \((1,1)\).
Orthogonality requires a nondegenerate lattice and admissible weights.

\medskip
\textbf{C12. Scalar functions and overlaps (Chapter 21).}
To identify the terminating scalar \(q\)-Racah functions with the Casimir
overlaps, one still needs the parameter map, the weight normalization and
the basis phases. Scalar duality and the classical limit alone leave those
choices undetermined. Positive Askey--Wilson orthogonality also requires
parameter hypotheses. For a fixed orthogonal overlap matrix, squaring
the entries gives a doubly stochastic kernel. The resulting entropy
inequality compares the output to its input at that \(q\). The
higher-excitation example in Chapter~21 precludes a general monotonicity
claim as \(q\) varies.
\vfill\hrule\smallskip\centerline{\small\hyperlink{kmcontents}{\thepage}}
\clearpage
\endgroup

\input{src/chapters13-21.tex}
\clearpage
\begingroup
\pagestyle{empty}\thispagestyle{empty}
\normalfont\normalsize
\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}
\setlength{\emergencystretch}{2em}\setlength{\smallskipamount}{5pt plus 1pt minus .5pt}
\def\kmguidefoot#1#2#3#4{\vfill{\color{KMrule}\hrule height .4pt}\smallskip\noindent
\hbox to\linewidth{\small\scshape\hyperlink{#1}{#2}\hfil\normalfont\thepage\hfil\scshape\hyperlink{#3}{#4}}\par}
\hypertarget{kmpart6}{}\label{kmpart6}\pdfbookmark[0]{Part VI. Congruences and arithmetic geometry}{kmpart6mark}
\def\kmentry#1#2{\par\noindent
\begin{minipage}[t]{.077\linewidth}\normalfont\small\hyperlink{work#1}{\number#1\relax}\end{minipage}%
\begin{minipage}[t]{.839\linewidth}\raggedright\hyperlink{work#1}{#2}\end{minipage}\hfill
\begin{minipage}[t]{.08\linewidth}\raggedleft\hyperlink{work#1}{\pageref*{work#1}}\end{minipage}\par}
\noindent\hbox to\linewidth{\small\scshape\color{KMnavy}Part VI\hfil\hyperlink{kmcontents}{Contents}}\par
\smallskip{\color{KMrule}\hrule height .4pt}
\vspace{12pt}
\begin{center}
{\KMdisplay Congruences and arithmetic geometry\par}
\end{center}
\medskip
{\itshape What can we recover from information at individual primes?\par}
\medskip
\noindent A prime can divide an integer once or to high order.
In \hyperlink{work22}{Chapter~22} we measure this order for finite
differences of Euler coefficients. In \hyperlink{work23}{Chapter~23}
we ask how much ambiguity remains when we forget the orders and
retain only the primes.
\par\medskip
\noindent Consider an ordered coprime addition \(a+b=c\) in positive
integers. The radical \(\operatorname{rad}(abc)=\prod_{p\mid abc}p\)
is the same for \(1+8=9\) and \(1+3=4\). The fraction \(x=a/c\)
explains what this common value records. For every prime \(p\),
\[
 p\mid abc\quad\Longleftrightarrow\quad
 [a:c]\bmod p\ \in\{0,1,\infty\}\subset\mathbf P^1(\mathbf F_p).
\]
Indeed, the three cases correspond to \(p\) dividing \(a,b,c\),
respectively. Under the arithmetic hypotheses of Chapter~23 we
bound the number of additions with a given radical uniformly in
that radical.
\par\medskip
\noindent The same three marked points occur in the descent problem
of \hyperlink{work24}{Chapter~24}. With graded lattices fixed, we
ask which families of local filtered bundles arise from one integral
object. The criterion compares residue matrices between consecutive
weights at \(0\) and \(1\). This question of compatibility across
primes leads to the study of compatible lifts in
\hyperlink{kmpart7}{Part~VII}.
\par\vspace{23pt}
\noindent\hbox to\linewidth{\small\scshape Ch.\hfill \hfill Page}\par\smallskip{\color{KMrule}\hrule height .4pt}

\vspace{27pt}
\kmentry{22}{Euler Congruences: Completion, factorial strengthening, and sharp dyadic geometry}

\vspace{27pt}
\kmentry{23}{An Explicit Uniform Bound for Exact Radical Multiplicity}

\vspace{27pt}
\kmentry{24}{Toward an Absolute Shtuka: Witt Divisors and Integral Descent on the Three-Pointed Line}
\kmguidefoot{kmpart5}{Previous part}{kmpart7}{Next part}
\clearpage
\endgroup

\input{src/chapters22-23.tex}
\input{src/chapters24-24.tex}
\clearpage
\begingroup
\pagestyle{empty}\thispagestyle{empty}
\normalfont\normalsize
\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}
\setlength{\emergencystretch}{2em}\setlength{\smallskipamount}{5pt plus 1pt minus .5pt}
\def\kmguidefoot#1#2#3#4{\vfill{\color{KMrule}\hrule height .4pt}\smallskip\noindent
\hbox to\linewidth{\small\scshape\hyperlink{#1}{#2}\hfil\normalfont\thepage\hfil\scshape\hyperlink{#3}{#4}}\par}
\hypertarget{kmpart7}{}\label{kmpart7}\pdfbookmark[0]{Part VII. Galois deformations and automorphy}{kmpart7mark}
\def\kmentry#1#2{\par\noindent
\begin{minipage}[t]{.077\linewidth}\normalfont\small\hyperlink{work#1}{\number#1\relax}\end{minipage}%
\begin{minipage}[t]{.839\linewidth}\raggedright\hyperlink{work#1}{#2}\end{minipage}\hfill
\begin{minipage}[t]{.08\linewidth}\raggedleft\hyperlink{work#1}{\pageref*{work#1}}\end{minipage}\par}
\noindent\hbox to\linewidth{\small\scshape\color{KMnavy}Part VII\hfil\hyperlink{kmcontents}{Contents}}\par
\smallskip{\color{KMrule}\hrule height .4pt}
\vspace{12pt}
\begin{center}
{\KMdisplay Galois deformations and automorphy\par}
\end{center}
\medskip
{\itshape When can we extend a local choice to an automorphic system?\par}
\medskip
\noindent In Chapter~24 we asked whether local descriptions at different
primes fit together over the integers. We now fix a coefficient prime.
Even at this one prime, agreement at a given precision may conceal a
choice at the next. The solutions \(1\) and \(-1\) of \(x^2=1\) coincide
modulo \(2\) and separate modulo \(4\).
\par\medskip
\noindent We join each lift of a residual representation to its reduction
at the preceding level. In Chapter~25 we study when a branch continues
indefinitely and how to recover a representation from the resulting
sequence. The \hyperlink{plate206}{\emph{Visual Supplement}} gives finite examples. To compare
branches at different coefficient primes, we use the Frobenius data
they have in common.
\par\medskip
\noindent To impose a ramification condition on a lift, we describe
the action of inertia at the place in question. In Chapter~26 we describe how
Frobenius permutes the characters of tame inertia and how a scalar
ambiguity arises in the wild case. The choice of scalar matters when
we compare local factors.
\par\medskip
\noindent Which points satisfying these local conditions lie in the
support of the module on which the Hecke operators act? In
Chapter~27 we use the fiber at a point of the deformation ring
to detect a Hecke eigensystem. We then specify the attachment,
compatibility, and classicality hypotheses under which it gives an
automorphic realization.
\par\vspace{23pt}
\noindent\hbox to\linewidth{\small\scshape Ch.\hfill \hfill Page}\par\smallskip{\color{KMrule}\hrule height .4pt}

\vspace{27pt}
\kmentry{25}{Universal Residual Seeds: Deformation forests, transport categories, and conditional system completion}

\vspace{27pt}
\kmentry{26}{Tame and Wild Packet Geometry for Local Langlands}

\vspace{27pt}
\kmentry{27}{Patching Support and Hecke Packets: Conditional automorphic completion}
\kmguidefoot{kmpart6}{Previous part}{kmpart8}{Next part}
\clearpage
\endgroup

\input{src/chapters25-27.tex}
\clearpage
\begingroup
\pagestyle{empty}\thispagestyle{empty}
\normalfont\normalsize
\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}
\setlength{\emergencystretch}{2em}\setlength{\smallskipamount}{5pt plus 1pt minus .5pt}
\def\kmguidefoot#1#2#3#4{\vfill{\color{KMrule}\hrule height .4pt}\smallskip\noindent
\hbox to\linewidth{\small\scshape\hyperlink{#1}{#2}\hfil\normalfont\thepage\hfil\scshape\hyperlink{#3}{#4}}\par}
\hypertarget{kmpart8}{}\label{kmpart8}\pdfbookmark[0]{Part VIII. Weak transfer for exceptional groups}{kmpart8mark}
\def\kmentry#1#2{\par\noindent
\begin{minipage}[t]{.077\linewidth}\normalfont\small\hyperlink{work#1}{\number#1\relax}\end{minipage}%
\begin{minipage}[t]{.839\linewidth}\raggedright\hyperlink{work#1}{#2}\end{minipage}\hfill
\begin{minipage}[t]{.08\linewidth}\raggedleft\hyperlink{work#1}{\pageref*{work#1}}\end{minipage}\par}
\noindent\hbox to\linewidth{\small\scshape\color{KMnavy}Part VIII\hfil\hyperlink{kmcontents}{Contents}}\par
\smallskip{\color{KMrule}\hrule height .4pt}
\vspace{12pt}
\begin{center}
{\KMdisplay Weak transfer for exceptional groups\par}
\end{center}
\medskip
{\itshape Which classes must a weak transfer realize?\par}
\medskip
\noindent We prescribe a semisimple conjugacy class at almost every
place and seek one automorphic representation with those Satake
classes. In Chapters~28 and~29 we use a line in a spin representation
to obtain the character needed in a conditional construction for
\(G_2\) and \(F_4\). For \(E_6\), \(E_7\), and \(E_8\) we use
induction from a Levi subgroup in Chapter~30. To verify a proposed
transfer by traces, we must ask which classes the traces distinguish.
\par\medskip
\noindent Consider the \(26\)-dimensional representation \(V\) of
\(F_4\). The coefficient of \(z^j\) in \(\det(I+zV(t))\) is the
trace of \(\bigwedge^j V(t)\). In Chapters~31 and~32 we show that
seven individual exterior traces are necessary and sufficient to
recover the spectrum. Six regular functions of the spectrum suffice
if we allow combinations of traces. Even the full spectrum can
belong to three distinct semisimple classes.
\par\medskip
\noindent A different ambiguity enters when we know a linear map
only up to a scalar. In five Levi positions in \(E_6\) and \(E_7\),
the scalars must give a lift of the projective parameter. We study
triality, descent, and algebraic adjoint parameters in Chapters~33--35.
In Chapters~36 and~37 we test for a lift by a geometric calculation
and by squarefree Hecke sums. Under the hypotheses of
\hyperlink{work37}{Chapter~37}, \S10, we obtain occurrence for bounded
ordinary positions on the Levis corresponding to 441 of the 448
labeled subsets of the \(E_6,E_7,E_8\) diagrams.
\par\vspace{23pt}
\noindent\hbox to\linewidth{\small\scshape Ch.\hfill Exceptional groups I--X\hfill Page}\par\smallskip{\color{KMrule}\hrule height .4pt}

\vspace{10pt}
\kmentry{28}{\textsc{I.}\enspace Weak realization on split G$_2$ beyond irreducible standard parameters}

\vspace{10pt}
\kmentry{29}{\textsc{II.}\enspace Quadratic spin lines and weak transfer to split F$_4$}

\vspace{10pt}
\kmentry{30}{\textsc{III.}\enspace Weak realization through type A Levis in E$_6$, E$_7$, E$_8$: With a supplement on recognition of F$_4$ classes}

\vspace{10pt}
\kmentry{31}{\textsc{IV.}\enspace Seven exterior traces and the 26-dimensional spectrum of F$_4$}

\vspace{10pt}
\kmentry{32}{\textsc{V.}\enspace Central lifting in E$_7$ and six spectral traces for F$_4$}

\vspace{10pt}
\kmentry{33}{\textsc{VI.}\enspace Projective lifting and triality in E$_6$~and~E$_7$: The 5 remaining type A Levi positions}

\vspace{10pt}
\kmentry{34}{\textsc{VII.}\enspace Descent and a rank 6 test for projective lifting: The 5 type A Levi positions in E$_6$~and~E$_7$}

\vspace{10pt}
\kmentry{35}{\textsc{VIII.}\enspace Projective lifting for algebraic adjoint parameters: E$_6$ with A$_2$ + A$_2$, A$_2$ + A$_2$ + A$_1$ and A$_5$, and E$_7$ with A$_5$ and A$_5$ + A$_1$}

\vspace{10pt}
\kmentry{36}{\textsc{IX.}\enspace A geometric test for projective lifting in ranks 3 and 6: 5 Levi positions in E$_6$~and~E$_7$}

\vspace{10pt}
\kmentry{37}{\textsc{X.}\enspace Squarefree Hecke sums and projective lifting: Short intervals and ray classes in the 5 Levi positions of E$_6$~and~E$_7$}
\kmguidefoot{kmpart7}{Previous part}{kmpart9}{Next part}
\clearpage
\endgroup

\input{src/chapters28-37.tex}
\clearpage
\begingroup
\pagestyle{empty}\thispagestyle{empty}
\normalfont\normalsize
\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}
\setlength{\emergencystretch}{2em}\setlength{\smallskipamount}{5pt plus 1pt minus .5pt}
\def\kmguidefoot#1#2#3#4{\vfill{\color{KMrule}\hrule height .4pt}\smallskip\noindent
\hbox to\linewidth{\small\scshape\hyperlink{#1}{#2}\hfil\normalfont\thepage\hfil\scshape\hyperlink{#3}{#4}}\par}
\hypertarget{kmpart9}{}\label{kmpart9}\pdfbookmark[0]{Part IX. Local and global Langlands for general linear groups}{kmpart9mark}
\def\kmentry#1#2{\par\noindent
\begin{minipage}[t]{.077\linewidth}\normalfont\small\hyperlink{work#1}{\number#1\relax}\end{minipage}%
\begin{minipage}[t]{.839\linewidth}\raggedright\hyperlink{work#1}{#2}\end{minipage}\hfill
\begin{minipage}[t]{.08\linewidth}\raggedleft\hyperlink{work#1}{\pageref*{work#1}}\end{minipage}\par}
\noindent\hbox to\linewidth{\small\scshape\color{KMnavy}Part IX\hfil\hyperlink{kmcontents}{Contents}}\par
\smallskip{\color{KMrule}\hrule height .4pt}
\vspace{12pt}
\begin{center}
{\KMdisplay Local and global Langlands for general linear groups\par}
\end{center}
\medskip
{\itshape How many comparisons does it take to determine a representation?\par}
\medskip
\noindent The transfer arguments of Part~VIII use a correspondence for
general linear groups. We now examine the local comparison itself.
Fix a nonarchimedean local field. For a Weil representation and a
proposed supercuspidal partner, we compare Artin and Rankin--Selberg
factors after twisting both sides by matching pairs of smaller rank.
The partner must work for every test.
\par\medskip
\noindent In Chapters~38 and~39 we vary the level of a twist and
identify the part of a character that enters a normalized factor.
In Chapters~40--42 we use Fourier identities to change the rank
and shorten the list of tests. We pass from these calculations to
tests of arbitrary conductor by restriction and stability.
\par\medskip
\noindent Over a field with residue field \(\mathbf F_2\),
Theorem~1.1 of Chapter~43 gives a unique matching in rank eight
for objects with a nontrivial unramified self-twist or a character
twist of Swan conductor at most eight. It preserves central characters
and gamma factors for tests of ranks one through four. Chapter~44
treats the next twist-minimal case, of Swan conductor nine. We also
ask when matrices acting on a single subspace of the matched
representation can realize the Weil operators.
\par\medskip
\noindent In Chapter~45 we vary the place. For bounded isobaric sums
with positive multiplicities, the same finite set of good places
serves at every precision under the effective hypotheses there.
With the weight and reciprocity assertions of \emph{The arithmetic
tensor curve} we obtain a finite precision bound for genuine bounded
geometric inputs. We then ask which proposed observations occur.
\par\vspace{14pt}
\noindent\hbox to\linewidth{\small\scshape Ch.\hfill Local comparisons and global reconstruction\hfill Page}\par\smallskip{\color{KMrule}\hrule height .4pt}

\vspace{9pt}
\kmentry{38}{\textsc{I.}\enspace Reciprocal cuts and joint moments of local factors in the local Langlands correspondence for general linear groups}

\vspace{9pt}
\kmentry{39}{\textsc{II.}\enspace Normalized twists of local constants and binary rank-eight comparisons}

\vspace{9pt}
\kmentry{40}{\textsc{III.}\enspace Rank-eight local Langlands comparisons and a Fourier identity for local factors}

\vspace{9pt}
\kmentry{41}{\textsc{IV.}\enspace A split rank change for local Langlands comparisons at unequal slopes}

\vspace{9pt}
\kmentry{42}{\textsc{V.}\enspace Short tests and a Fourier reduction for binary rank eight}

\vspace{9pt}
\kmentry{43}{\textsc{VI.}\enspace Restriction, stability and the binary rank-eight correspondence}

\vspace{9pt}
\kmentry{44}{\textsc{VII.}\enspace Inducing towers and local factors at Swan nine in binary rank eight}
\vspace{9pt}
\kmentry{45}{Finite observations and global reciprocity for general linear groups}
\kmguidefoot{kmpart8}{Previous part}{work38}{Chapter 38}
\clearpage
\endgroup

\input{src/chapters38-42.tex}
\input{src/chapters43-44.tex}
\input{src/chapters45-45.tex}
\clearpage\begingroup\thispagestyle{empty}\pagestyle{empty}
\hypertarget{kmend}{}\label{kmend}\pdfbookmark[0]{Conclusion}{kmendmark}
\noindent\hbox to\linewidth{\small\scshape The Komorebi Program\hfil\hyperlink{kmcontents}{Contents}}\par
\smallskip{\color{KMrule}\hrule height .4pt}
\vspace{25pt}
\begin{center}{\KMdisplay What the tests determine\par}\end{center}
\bigskip
\setlength{\parskip}{.5\baselineskip}
\noindent
We began with a first trace \(a_v\) at each of a few primes. A single
such trace generally tells us little about the other coefficients of
\(P_v\). The force of the observations comes from requiring them all
to belong to \emph{one} representation. We can now say where that
requirement enters the reconstruction.

In \hyperlink{work45}{Chapter~45} we first bound the degrees of the
coefficient fields using reciprocity and the effective spectral
hypotheses. The weight and integrality conditions then leave only
finitely many possible values for each good trace.
We can therefore replace approximations by exact algebraic numbers.
The analytic argument gives finitely many places separating the lists.
We thus recover the representation from a genuine input in any rank.
We obtain the compact search in \hyperref[w45:upperproof]{\S15}.
The local calculations of \hyperref[w45:window-inversion]{\S\S17--19}
recover the parameters of a genuine centered copy. Here we use the
classical spectral and local results specified in those sections.

For a proposed string in this finite trace alphabet we must also decide whether it occurs.
We count regular constituents by compact intersections
and list the scalar ones by finite Galois theory. The same
intersections recover the finite representation in cohomological
normalization over its least field of definition. Under the hypotheses
of \hyperref[w45:decision]{Theorem~\ref*{w45:decision}} this decides
validity through rank three over \(\mathbf Q\). With the additional
inputs of \S9 the decision extends to every totally real field
when all simple constituents have rank at most two. With the realization
hypothesis of Section~13 we can also decide validity over any number
field when each simple has local Hodge intervals of width at most one.
For a genuine input Sections~10--12 recover its algebraic monodromy
and distinguish the possible reductions of its linear class.
For the natural seven-dimensional representation of \(G_2\),
Section~14 gives uniqueness even at a place above the coefficient
prime. The comparison over the original field uses the full
marked linear operations. The assertion of occurrence requires
the additional hypotheses stated there.

The general validity problem has an equivalent spectral formulation.
Under the hypotheses of \hyperref[w45:grid-iff]{Theorem~\ref*{w45:grid-iff}}
we need exactly the ability to certify lower bounds on a cuspidal
kernel dimension. With the \hyperlink{w45census}{cuspidal enumeration}
of \S15, this amounts to finding a \hyperlink{w45gap}{gap above zero}.
We give a \hyperlink{w45system}{second-order system}
and a \hyperlink{w45fixed}{fixed elliptic expression} in each rank.
With temperedness
at infinity we can use the \hyperlink{w45edge}{ordinary Laplacian}.
With the field and tensor hypotheses,
\hyperlink{w45rational}{weight zero over the rationals}
suffices in unbounded rank.
After removing \hyperref[w45:regular-count]{regular and scalar terms}
we detect further \hyperlink{w45bracket}{singular classes}.
Under the simultaneous compact comparison we reduce the
remaining question to \hyperlink{w45defect}{one scalar bound
on rational adjoints}. In \hyperlink{w45four}{rational rank
four} the additional Hilbert hypotheses leave two angular
patterns in types \(C_2\) and \(A_3\). Under the additional
packet and arithmetic hypotheses, we settle one repeated
symplectic sign by \hyperlink{w45witness}{a holomorphic section}
and the mixed symplectic case in
\hyperlink{w45mixedwitness}{degree one}. We also
bound \hyperlink{w45windows}{conductors from traces} and
study \hyperlink{w45conjugates}{conjugate systems}. The
\hyperlink{w45stability}{periodic test} works over any number
field without assuming temperedness.

The \hyperlink{w45roots}{tensor root argument} in \S8 answers
a separate existence question. Given a genuine arithmetic system,
we can decide whether it is a prescribed tensor power under the
hypotheses there. We can list all roots for fixed ramification
support. If the support varies we obtain a finite list up to
the indicated scalar twists. In the factor criterion we still
need witnesses covering every active simple factor.

\par\vfill\hrule\smallskip
\noindent\hbox to\linewidth{\small\scshape\hyperlink{kmpart9}{Part IX}\hfil\normalfont\thepage\hfil\scshape\hyperlink{kmwitnessend}{Sources and witnesses}}\par
\clearpage
\hypertarget{kmwitnessend}{}
\noindent\hbox to\linewidth{\small\scshape The Komorebi Program\hfil\hyperlink{kmcontents}{Contents}}\par
\smallskip{\color{KMrule}\hrule height .4pt}\vspace{25pt}
\begin{center}{\KMdisplay Sources and witnesses\par}\end{center}
\bigskip
\noindent
Over a totally real field we can also compute Hilbert cusp forms in all positive
integral weights, including mixed parity, under
the classical and effective hypotheses of Chapter~45, \S9.
A \hyperlink{w45fourier}{finite Fourier test} lets us compare
products, and a \hyperlink{w45cmform}{CM auxiliary form} reduces
the calculation to two even weights at a larger level. We
recover the original level from local Fourier coefficients.
The \hyperlink{w45cutoff}{sharp cutoff} for the full local image
holds in every rank.
Arithmetic validity still uses reciprocity and the real-sign
formula. Under the compact group hypotheses the
\hyperlink{w45polarized}{stabilizer field} decides whether a
Hilbert adjoint can supply a mixed \(A_1\) factor. The
\hyperlink{w45orbitdegree}{orbit degree} settles this test
for simple sources of prime or semiprime rank over \(\mathbf Q\).

We can now say more about the search for a witness.
For the orbit of \(d\) factors in \hyperref[w45:pairrank]{Chapter~45, \S16},
we assume that the adjoint of the given two-dimensional object is
algebraic at weight zero. The least rank of an active orthogonal
witness is then \(2d\) or \(3d\). An involution of the stabilizer
field has to pass both the parity test and the test on the multiplier
to attain \(2d\). This describes what we can gain by pairing
factors. The existence of a cohomological realization is a further
question.

For polarized sources we also minimize the largest label
multiplicity, allowing the field and line to vary. Without a prescribed form, a
\hyperlink{w45twist}{line correction} gives the least rational
rank for a \hyperlink{w45leastQ}{mixed factor} or a
\hyperlink{w45orbitminimum}{higher-rank orbit}. These
constructions start with a given factor. Finding one from
arbitrary data remains a separate question.

The distinction between testing and proving also occurs in the
operator theory. For a single bistochastic matrix, averaging cannot
lower Shannon entropy. In \hyperref[w21:major]{Chapter~21} we
vary the matrix and follow one row. Three rational values of the
deformation parameter reverse the majorization order. A plot
suggests the phenomenon, but the proof compares sums of rational
probabilities. The same calculation with a variable parameter
gives a finite test for monotonicity in the majorization order.
Inside the interval where that order gives no comparison,
\hyperref[w21:entropyrow]{the entropy calculation} locates a unique maximum.
The maximizing parameter decreases as we raise the R\'enyi order.
For the general algorithm we use an additional input, the complex
Schanuel bound, to exclude a multiple stationary point at a
transcendental parameter on a regular interval.

\par\vfill\hrule\smallskip
\noindent\hbox to\linewidth{\small\scshape\hyperlink{kmpart9}{Part IX}\hfil\normalfont\thepage\hfil\scshape\hyperlink{kmlocalend}{Local and global data}}\par
\clearpage
\hypertarget{kmlocalend}{}
\noindent\hbox to\linewidth{\small\scshape The Komorebi Program\hfil\hyperlink{kmcontents}{Contents}}\par
\smallskip{\color{KMrule}\hrule height .4pt}\vspace{25pt}
\begin{center}{\KMdisplay Local and global data\par}\end{center}
\bigskip
\noindent
At a finite place, \hyperref[w45:boundedtable]{Chapter~45, \S18}
starts with a level and bounds the support needed for the
supercuspidal coefficients. Finite linear algebra then gives a list
and, crucially, its cardinality. Under the classical local correspondence
with the stated compatibilities, this tells us when to stop enumerating
normalized Weil partners. Lower-rank tests identify the matches.
The representation list is constructed before the arithmetic search.
At infinity \hyperref[w45:archfinite]{\S19} uses one occurring
compact type to bound the discrete labels. A finite list of traces
then pairs the infinitesimal entries and determines the shifts.

We saw a related distinction at Swan conductor nine. The short
tests in \hyperlink{work44}{Chapter~44} identify a candidate. To compare
it with a quartic test of Swan conductor five, we still have to determine
a fourth root of unity. The calculation with inducing towers recovers
the phase needed for the full comparison.

Even after this comparison we can ask for more. Can we realize each
Weil operator by a group element acting on one fixed subspace of the
matched representation? Over \(\mathbf Q_2\) every one of the \(256\)
families just considered admits such a realization for every unramified
twist of finite order. For twists of infinite order exactly two families
admit it. The local correspondence holds throughout this example.

For a tame irreducible parameter over a local field with two residue
elements, the distinction has a particularly simple form. From the
regular character orbit we construct the depth-zero supercuspidal
using the established local correspondence. For an algebraic twist
we can also decide the subspace question, now in any rank \(n\ge2\).
The answer to this second question depends only on the rank and
the orders of the inertia image and the twist. Two different
character orbits can give the same answer and different partners.

A column character gives only \(p\)-th roots of unity in
characteristic \(p\). Two principal unit coordinates supply
higher orders. In either characteristic,
\hyperref[w44:wild-parameter]{Corollary~\ref*{w44:wild-parameter}}
realizes all operators of a centered irreducible parameter
of rank at least two with finite \(p\)-group image on one
subspace of the given compact induction with matching center.

For \(F_4\) there is a loss of information before the global question
even arises. Three semisimple classes share a characteristic polynomial,
so additional traces determined by that polynomial cannot distinguish
them. The adjoint trace separates the classes in each fiber.
Weak transfer requires a single global representation matching
almost everywhere. For bounded positions on proper split \(F_4\)
Levis, \hyperref[w37:markedocc]{Chapter~37, \S10} gives occurrence
at every place under its marked tower hypotheses.

For a bounded elliptic ordinary position on split \(E_8\), the
\hyperref[w37:order27-final]{order test of Chapter~37} gives
discrete occurrence of the pinned member when the centralizer
has order greater than \(27\). We use the marked tower, linear
recovery and pinned multiplicity hypotheses there. In the last
case the forty insertions would require more incidences than
the root system permits. The proof applies to individual positions
and leaves the uniform count at \(441\) of \(448\) Levi subsets.

Return finally to the polynomial \(P_v(T)\) of the introduction.
Fix a good place \(v\) and exclude it from the observations.
Theorem~4.1 of \hyperlink{work45}{Chapter~45} still applies.
Subject to its hypotheses, we can recover every coefficient of
\(P_v\) without having measured even its first trace at \(v\).
The information comes from the requirement that all these
polynomials describe the same global representation.
\vfill\hrule\smallskip
\noindent\hbox to\linewidth{\small\scshape\hyperlink{kmend}{Conclusion}\hfil\normalfont\thepage\hfil\scshape\hyperlink{kmafterword}{In closing}}\par
\clearpage
\hypertarget{kmafterword}{}\label{kmafterword}\pdfbookmark[1]{In closing}{kmafterwordmark}
\noindent\hbox to\linewidth{\small\scshape The Komorebi Program\hfil\hyperlink{kmcontents}{Contents}}\par
\smallskip{\color{KMrule}\hrule height .4pt}
\begingroup
\fontfamily{\KMdisplayfamily}\selectfont
\vspace*{56pt}
{\centering\color{KMnavy}\fontsize{23}{27}\selectfont\bfseries In closing\par}
\vspace{10pt}\hbox to\linewidth{\hfil\rule{51pt}{.55pt}\hfil}\vspace{16pt}
\fontsize{13.5}{19.5}\selectfont
\setlength{\emergencystretch}{2em}
\leftskip=.035\linewidth\rightskip=.035\linewidth plus .65em
\setlength{\parskip}{14pt}\setlength{\parindent}{0pt}
\hyphenpenalty=10000
The next objectives of the Komorebi Program are to develop a fully constructive Langlands correspondence, pursue general functoriality, and extend this work to \(p\)-adic Langlands, geometric Langlands, and further questions in arithmetic geometry. I also intend to develop the principles of realization, transfer, reconstruction, and obstruction across mathematics, computer science, physics, and the other natural sciences.

A central aspiration of mine is to develop a machine-native mathematics that unifies discovery, construction, computation, and formal reasoning. I will continue to advocate for broader access to computational intelligence. I do not accept that the commercial interests of major corporations should set permanent limits on scientific discovery.

Above all, I intend to keep pursuing the questions that interest me. The satisfaction of understanding something once beyond my reach has always been reason enough to continue.

I hope we all continue to see the value in pursuing the questions that interest us, wherever they may~lead.\par
\endgroup
\vfill\hrule\smallskip
\noindent\hbox to\linewidth{\small\scshape\hyperlink{kmlocalend}{Local and global data}\hfil\normalfont\thepage\hfil\scshape\hyperlink{kmappendices}{Chapter appendices}}\par
\clearpage\endgroup

\clearpage
\begingroup\thispagestyle{empty}
\def\kmguidefoot#1#2#3#4{\vfill{\color{KMrule}\hrule height .4pt}\smallskip\noindent
\hbox to\linewidth{\small\scshape\hyperlink{#1}{#2}\hfil\normalfont\thepage\hfil\scshape\hyperlink{#3}{#4}}\par}
\def\kmguidefoot#1#2#3#4{\vfill{\color{KMrule}\hrule height .4pt}\smallskip\noindent
\hbox to\linewidth{\small\scshape\hyperlink{#1}{#2}\hfil\normalfont\thepage\hfil\scshape\hyperlink{#3}{#4}}\par}
\hypertarget{kmappendices}{}\label{kmappendices}\pdfbookmark[0]{Chapter appendices}{kmappendicesmark}
\noindent\hbox to\linewidth{\small\scshape The Komorebi Program\hfil\hyperlink{kmcontents}{Contents}}\par
\smallskip{\color{KMrule}\hrule height .4pt}\vspace{20pt}
{\centering\KMdisplay Chapter appendices\par}\KMfine
\noindent
We keep each chapter's lettering. Select the chapter number to return
to the argument or a letter to open the corresponding appendix.
\par\bigskip
\noindent\hbox to\linewidth{\small\scshape\hbox to 3em{Ch.\hfil}Subject\hfil Appendix}\par
\smallskip{\color{KMrule}\hrule}\vspace{9pt}
\begingroup
\setlength{\parskip}{6pt}
\KMrefrow{01}{Hypotheses, notation and proofs}{\KMappletter{01}{A}\enspace \KMappletter{01}{B}\enspace \KMappletter{01}{C}\enspace \KMappletter{01}{D}\enspace \KMappletter{01}{E}}
\KMrefrow{02}{Exact algorithms and formal proofs}{\KMappletter{02}{A}\enspace \KMappletter{02}{B}\enspace \KMappletter{02}{C}}
\KMrefrow{03}{Statement numbers and dependencies}{\KMappletter{03}{A}\enspace \KMappletter{03}{B}}
\KMrefrow{04}{Statement numbers}{\KMappletter{04}{A}}
\KMrefrow{05}{Algorithms and proof dependencies}{\KMappletter{05}{A}\enspace \KMappletter{05}{B}\enspace \KMappletter{05}{C}\enspace \KMappletter{05}{D}}
\KMrefrow{08}{Semigroup identities}{\KMappletter{08}{A}}
\KMrefrow{09}{Error bounds, computations and notation}{\KMappletter{09}{A}\enspace \KMappletter{09}{B}\enspace \KMappletter{09}{C}}
\KMrefrow{13}{Proofs and certified evaluation}{\KMappletter{13}{A}\enspace \KMappletter{13}{B}\enspace \KMappletter{13}{C}\enspace \KMappletter{13}{D}\enspace \KMappletter{13}{E}\enspace \KMappletter{13}{F}\enspace \KMappletter{13}{G}\enspace \KMappletter{13}{H}\enspace \KMappletter{13}{I}\enspace \KMappletter{13}{J}}
\KMrefrow{14}{Projector formulas}{\KMappletter{14}{A}}
\KMrefrow{15}{Packet formulas and numerical comparisons}{\KMappletter{15}{A}\enspace \KMappletter{15}{B}}
\KMrefrow{16}{Moment formulas}{\KMappletter{16}{A}}
\KMrefrow{17}{Signed transfer and sources}{\KMappletter{17}{A}\enspace \KMappletter{17}{B}}
\KMrefrow{19}{Shape parameters and numerical tables}{\KMappletter{19}{A}\enspace \KMappletter{19}{B}}
\KMrefrow{20}{Recoupling and numerical comparisons}{\KMappletter{20}{A}\enspace \KMappletter{20}{B}}
\KMrefrow{21}{Numerical tables}{\KMappletter{21}{A}}
\KMrefrow{22}{Euler coefficients and arithmetic lifts}{\KMappletter{22}{A}\enspace \KMappletter{22}{B}\enspace \KMappletter{22}{C}\enspace \KMappletter{22}{D}\enspace \KMappletter{22}{E}\enspace \KMappletter{22}{F}}
\KMrefrow{24}{Descent and finite calculations}{\KMappletter{24}{A}\enspace \KMappletter{24}{B}}
\KMrefrow{25}{Algorithms and conditional completion}{\KMappletter{25}{A}\enspace \KMappletter{25}{B}\enspace \KMappletter{25}{C}\enspace \KMappletter{25}{D}}
\KMrefrow{26}{Local arithmetic and dyadic constructions}{\KMappletter{26}{A}\enspace \KMappletter{26}{B}\enspace \KMappletter{26}{C}\enspace \KMappletter{26}{D}\enspace \KMappletter{26}{E}\enspace \KMappletter{26}{F}\enspace \KMappletter{26}{G}\enspace \KMappletter{26}{H}\enspace \KMappletter{26}{I}\enspace \KMappletter{26}{J}\enspace \KMappletter{26}{K}\enspace \KMappletter{26}{L}\enspace \KMappletter{26}{M}\enspace \KMappletter{26}{N}\enspace \KMappletter{26}{O}}
\KMrefrow{28}{Theta lifting and local data}{\KMappletter{28}{A}\enspace \KMappletter{28}{B}}
\KMrefrow{29}{The archimedean center}{\KMappletter{29}{A}}
\KMrefrow{33}{Multiplicity for a possible cusp}{\KMappletter{33}{A}}
\endgroup
\kmguidefoot{kmafterword}{In closing}{kmformal}{Guide to the formal proofs}
\clearpage\endgroup
\input{src/appendices.tex}
\input{src/formal.tex}
\input{src/atlas.tex}
\clearpage
\begingroup
\makeatletter
\def\@oddhead{\normalfont\footnotesize
  \rlap{\hyperlink{kmcontents}{\textsc{Contents}}}\hfil
  \hyperlink{kmbib}{\textsc{Bibliography}}\hfil
  \llap{\thepage}}
\let\@evenhead\@oddhead
\let\@oddfoot\@empty\let\@evenfoot\@empty
\def\@bibtitlestyle{}
\def\bibliofont{\normalfont\small}
\makeatother
\hypertarget{kmbib}{}\label{kmbib}\pdfbookmark[0]{Bibliography}{kmbibmark}
\begin{center}
{\KMdisplay Bibliography\par}
\end{center}

\clearpage\endgroup

\begingroup
\thispagestyle{empty}
\pdfbookmark[0]{Closing quotation}{kmclosingmark}
\nocite{Ween1996}
\normalfont
\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}
\vspace*{\stretch{4}}
\begin{center}
{\fontsize{15}{21}\selectfont\itshape \textquotedblleft Please help me scrape the mucus off my brain.\textquotedblright\par}
\vspace{9pt}
{\fontsize{12}{16}\selectfont \textemdash\ \hyperlink{cite.Ween1996}{Ween}\par}
\end{center}
\vspace*{\stretch{5}}
\clearpage
\endgroup

%% file: src/chapters01-03.tex
\KMstart{01}
\def\KMchap{1}\def\KMguide{kmpart1}\def\KMpart{I}\def\KMrunning{Realization and descent}\def\KMbridge{A local observation restricts the possible objects to a fiber. Several observations require a point in the intersection of their fibers. We begin by computing the image of the joint map, then ask when compatible local realizations descend.}
\def\chaptername{Chapter 1\space\textperiodcentered\space\S}
\KMarticle
\KMreset{corollary}
\KMreset{definition}
\KMreset{example}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{remark}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother

%
\makeatletter

\definecolor{accent}{gray}{0}
\definecolor{ink}{gray}{0}
\definecolor{muted}{gray}{0.2039}
\definecolor{light}{gray}{0.9529}
\providecommand{\KomorebiTitle}{Komorebi Space}
\providecommand{\KomorebiSubtitle}{Coherent Realizations, Obstructions, and Descent}
\providecommand{\KomorebiSeries}{Volume I}
\providecommand{\KomorebiKind}{Modern Monograph}
\providecommand{\KomorebiEdition}{Edition date supplied by current publication build}
\providecommand{\KomorebiShortTitle}{Komorebi Space}
\providecommand{\KomorebiCoverTitle}{Komorebi\\Space}
\providecommand{\KomorebiTitleSize}{38}
\providecommand{\KomorebiTitleLeading}{43}
\providecommand{\KomorebiProfile}{monograph}
\providecommand{\KomorebiOrientation}{portrait}
\providecommand{\KomorebiCoverBlurb}{When do local descriptions fit together? A system of views lets us locate an obstruction, measure the cost of repair, and specify which observations must survive.}
\newcommand{\KomorebiSetup}{}
\newtcolorbox{readerroadmap}[1][]{monographpanel,title={A route through this section},#1}
\newtcolorbox{keyidea}[1][]{monographpanel,title={The central idea},#1}
\newtcolorbox{interpretation}[1][]{monographpanel,colback=black!2,title={How to read the result},#1}
\newtcolorbox{microexample}[1][]{monographpanel,title={A small example},#1}
\newtcolorbox{sectionrecap}[1][]{monographpanel,colback=white,title={What we have established},#1}
\newcommand{\KomorebiCover}{}
\newcommand{\KomorebiOpeningNote}[1]{\begin{readerroadmap}[title={How to use this volume}]#1\end{readerroadmap}\medskip}
\AtBeginDocument{\renewcommand{\setminus}{\mathbin{\backslash}}}

\newcommand{\Opening}[1]{\begingroup\par\medskip\noindent{\normalfont\bfseries #1\par}\medskip}
\newcommand{\ReadingPath}[1]{\par\endgroup\Needspace{4\baselineskip}\medskip{\normalfont\small\scshape\color{black}Where to continue\par}{\small #1\par}\Needspace{5\baselineskip}\medskip\pdfbookmark[2]{Overview}{w01:overview}}
\newenvironment{workednote}[1]{\begin{tcolorbox}[monographpanel,unbreakable,colback=light!55!white,title={#1}]}{\end{tcolorbox}}
\tikzset{dotbox/.style={fill=light,text=ink,minimum width=12mm,minimum height=8mm,inner sep=3pt},route/.style={-{Stealth[length=2mm]},accent,line width=0.85pt},tagline/.style={font=\sffamily\small,text=muted}}
\colorlet{Ink}{ink}
\colorlet{Accent}{accent}
\colorlet{Quiet}{muted}
\colorlet{Soft}{light}
\colorlet{KomorebiSoft}{light}
\colorlet{KomorebiPine}{accent}
\colorlet{KomorebiMuted}{muted}
\colorlet{KomorebiOchre}{KMumber}
\colorlet{KomorebiWarm}{KMsand}
\BeforeBeginEnvironment{theorem}{\par\Needspace{8\baselineskip}}
\BeforeBeginEnvironment{definition}{\par\Needspace{7\baselineskip}}
\BeforeBeginEnvironment{proposition}{\par\Needspace{5\baselineskip}}
\BeforeBeginEnvironment{lemma}{\par\Needspace{5\baselineskip}}
\BeforeBeginEnvironment{corollary}{\par\Needspace{5\baselineskip}}

\let\OriginalMathcal\mathcal
\renewcommand{\mathcal}[1]{{\OriginalMathcal{#1}}}
\let\OriginalMathbb\mathbb
\renewcommand{\mathbb}[1]{{\OriginalMathbb{#1}}}
\let\OriginalMathfrak\mathfrak
\renewcommand{\mathfrak}[1]{{\OriginalMathfrak{#1}}}

\tcbset{monographpanel/.style={enhanced,breakable,sharp corners,boxrule=0pt,colback=white,colframe=white,coltext=black,coltitle=KMnavy,colbacktitle=white,borderline west={.6pt}{0pt}{KMrule},attach title to upper={.\enspace},fonttitle=\normalfont\scshape,left=6pt,right=0pt,top=0pt,bottom=0pt,before skip=6pt,after skip=6pt}}
\makeatother
\setcounter{tocdepth}{1}
\setcounter{secnumdepth}{2}
\setlist{nosep,leftmargin=1.7em,topsep=4pt}
\hypersetup{pdfkeywords={Komorebi Space,realization calculus,descent,obstruction,Lean,holonomy,closed range}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\N}{\mathbb N}
\newcommand{\K}{\mathbb K}
\newcommand{\V}{\mathcal V}
\newcommand{\W}{\mathcal W}
\newcommand{\id}{\operatorname{id}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Ob}{\operatorname{Ob}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Match}{\operatorname{Match}}
\newcommand{\Exact}{\operatorname{Exact}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\Set}{\mathbf{Set}}
\newcommand{\Cat}{\mathbf{Cat}}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\abs}[1]{\left\lvert#1\right\rvert}
\newcommand{\source}[1]{\phantomsection\label{w01:src:#1}}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\newcommand{\chap}[1]{\par\Needspace{10\baselineskip}\section{#1}}
\newcommand{\partnote}[2]{\part{#1}\noindent\begin{minipage}{.92\linewidth}\large #2\end{minipage}\par\vspace{12pt}}
\newtcolorbox{insight}{monographpanel,colback=light!60!white}
\newtcolorbox{scopebox}{monographpanel,colback=light!60!white}

\newcommand{\fixedplate}[3]{\begin{figure}[H]\centering\resizebox{.96\linewidth}{!}{\csname KHexPlate01:#1\endcsname}\caption{#2}\label{w01:#3}\end{figure}}
\newcommand{\plate}[3]{\begin{figure}[!htbp]\centering\resizebox{.96\linewidth}{!}{\csname KHexPlate01:#1\endcsname}\caption{#2}\label{w01:#3}\end{figure}}
\tikzset{box/.style={draw=KomorebiPine!70,rounded corners=2pt,fill=KomorebiSoft!50,align=center,inner sep=8pt,font=\small},arr/.style={-{Latex[length=2.2mm]},draw=KomorebiPine,thick},thinarr/.style={-{Latex[length=1.8mm]},draw=KomorebiMuted},lab/.style={font=\small,align=center},dot/.style={circle,fill=KomorebiPine,inner sep=2.3pt}}
\renewcommand{\arraystretch}{1.18}
\raggedbottom
\widowpenalty=7000\clubpenalty=7000
\setlength{\emergencystretch}{3em}


\makeatletter

\makeatother

%
\newcommand{\EditionProductionModules}{162}
\newcommand{\EditionRoots}{4}
\newcommand{\EditionTargets}{166}
\newcommand{\EditionTheorems}{1,859}
\newcommand{\EditionDeclarations}{5,339}
\newcommand{\EditionControls}{56}
\newcommand{\EditionPositiveControls}{18}
\newcommand{\EditionNegativeControls}{35}
\newcommand{\EditionPolicyControls}{3}
\newcommand{\EditionVerifiedGroups}{16}
\newcommand{\EditionWrittenGroups}{0}
\newcommand{\EditionPrincipalGroups}{16}
\newcommand{\EditionSelectedMapEntries}{114}
\newcommand{\EditionEntrypoints}{\EditionRoots}
\newcommand{\EditionExplicitTheorems}{\EditionTheorems}
\newcommand{\EditionExportedDeclarations}{\EditionDeclarations}

\renewcommand{\topfraction}{.88}
\renewcommand{\bottomfraction}{.80}
\renewcommand{\textfraction}{.10}
\renewcommand{\floatpagefraction}{.78}
\setcounter{topnumber}{2}
\setcounter{bottomnumber}{2}
\setcounter{totalnumber}{3}

%
\newcommand{\written}[1]{}

\newcommand{\SeriesIndex}{1}
\newcommand{\SeriesVolume}{I}
\newcommand{\SeriesTitle}{Komorebi Space}
\newcommand{\SeriesTitleLines}{Komorebi\\Space}
\newcommand{\SeriesSubtitleLines}{Coherent Realizations,\\Obstructions, and Descent}
\newcommand{\SeriesMotif}{$\mathfrak K(F)=\Gamma(F)$}
\newcommand{\SeriesCoverCaption}{Declared views. Coherent families.\\Obstruction, descent, and quantitative repair.}
\KomorebiSetup
\hypersetup{bookmarksnumbered=true}
\newcounter{KMseriesheading}\newcommand{\SeriesFrontHeading}[1]{\stepcounter{KMseriesheading}\pdfbookmark[2]{#1}{w01:pair\arabic{KMseriesheading}}\section*{#1}}

\title[Komorebi Space]{Komorebi Space: Coherent Realizations, Obstructions, and Descent}
\author{Komorebi P.}
\date{}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother
\makeatletter
\@ifundefined{color@ink}{}{\colorlet{ink}{black}}%
\@ifundefined{color@Ink}{}{\colorlet{Ink}{black}}%
\@ifundefined{color@Text}{}{\colorlet{Text}{black}}%
\@ifundefined{color@accent}{}{\colorlet{accent}{black}}%
\@ifundefined{color@Accent}{}{\colorlet{Accent}{black}}%
\@ifundefined{color@Navy}{}{\colorlet{Navy}{black}}%
\@ifundefined{color@Muted}{}{\colorlet{Muted}{black}}%
\@ifundefined{color@muted}{}{\colorlet{muted}{black}}%
\@ifundefined{color@MutedInk}{}{\colorlet{MutedInk}{black}}%
\@ifundefined{color@bodyink}{}{\colorlet{bodyink}{black}}%
\@ifundefined{color@bodyInk}{}{\colorlet{bodyInk}{black}}%
\@ifundefined{color@RCInk}{}{\colorlet{RCInk}{black}}%
\@ifundefined{color@RCPlum}{}{\colorlet{RCPlum}{black}}%
\@ifundefined{color@RCMulberry}{}{\colorlet{RCMulberry}{black}}%
\@ifundefined{color@TextInk}{}{\colorlet{TextInk}{black}}%
\@ifundefined{color@DeepBlue}{}{\colorlet{DeepBlue}{black}}%
\@ifundefined{color@PaperInk}{}{\colorlet{PaperInk}{black}}%
\@ifundefined{color@inkblack}{}{\colorlet{inkblack}{black}}%
\@ifundefined{color@Blue}{}{\colorlet{Blue}{black}}%
\@ifundefined{color@Teal}{}{\colorlet{Teal}{black}}%
\@ifundefined{color@Primary}{}{\colorlet{Primary}{black}}%
\@ifundefined{color@inktext}{}{\colorlet{inktext}{black}}%
\@ifundefined{color@Dark}{}{\colorlet{Dark}{black}}%
\@ifundefined{color@heading}{}{\colorlet{heading}{black}}%
\@ifundefined{color@textink}{}{\colorlet{textink}{black}}%
\@ifundefined{color@Ocean}{}{\colorlet{Ocean}{black}}%
\@ifundefined{color@BookInk}{}{\colorlet{BookInk}{black}}%
\@ifundefined{color@ColorText}{}{\colorlet{ColorText}{black}}%

\ifdefined\tcbset
\tcbset{monographpanel/.style={enhanced,breakable,sharp corners,boxrule=0pt,colback=white,colframe=white,coltext=black,coltitle=KMnavy,colbacktitle=white,borderline west={.6pt}{0pt}{KMrule},attach title to upper={.\enspace},fonttitle=\normalfont\scshape,left=6pt,right=0pt,top=0pt,bottom=0pt,before skip=6pt,after skip=6pt}}
\fi

\ifdefined\hypersetup\hypersetup{hidelinks,colorlinks=false,linkcolor=black,citecolor=black,urlcolor=black}\fi

\makeatother

\KMbegin
\expandafter\def\csname KMF/01/10_closed_range_plot.pdf\endcsname{11}%
\expandafter\def\csname KMP/01/10_closed_range_plot.pdf\endcsname{11}
\expandafter\def\csname KMF/01/11_nested_projection_3d.pdf\endcsname{12}%
\expandafter\def\csname KMP/01/11_nested_projection_3d.pdf\endcsname{12}
\expandafter\def\csname KMF/01/12a_moving_line_geometry.pdf\endcsname{13}%
\expandafter\def\csname KMP/01/12a_moving_line_geometry.pdf\endcsname{13}
\expandafter\def\csname KMF/01/12b_moving_line_norm.pdf\endcsname{14}%
\expandafter\def\csname KMP/01/12b_moving_line_norm.pdf\endcsname{14}
\expandafter\def\csname KMF/01/15_protected_geometry.pdf\endcsname{15}%
\expandafter\def\csname KMP/01/15_protected_geometry.pdf\endcsname{15}
\expandafter\def\csname KMF/01/16_dyadic_support.pdf\endcsname{16}%
\expandafter\def\csname KMP/01/16_dyadic_support.pdf\endcsname{16}
\expandafter\def\csname KMF/01/17_amplification.pdf\endcsname{17}%
\expandafter\def\csname KMP/01/17_amplification.pdf\endcsname{17}
\expandafter\def\csname KMF/01/18_rank_loss.pdf\endcsname{18}%
\expandafter\def\csname KMP/01/18_rank_loss.pdf\endcsname{18}
\expandafter\def\csname KMF/01/19_branches.pdf\endcsname{19}%
\expandafter\def\csname KMP/01/19_branches.pdf\endcsname{19}
\expandafter\def\csname KMF/01/20_schedule.pdf\endcsname{20}%
\expandafter\def\csname KMP/01/20_schedule.pdf\endcsname{20}
\expandafter\def\csname KMF/01/21_mismatch.pdf\endcsname{21}%
\expandafter\def\csname KMP/01/21_mismatch.pdf\endcsname{21}
\expandafter\def\csname KMF/01/22_gain_budget.pdf\endcsname{22}%
\expandafter\def\csname KMP/01/22_gain_budget.pdf\endcsname{22}
\expandafter\def\csname KMF/01/23_cycle_primitive.pdf\endcsname{23}%
\expandafter\def\csname KMP/01/23_cycle_primitive.pdf\endcsname{23}
\expandafter\def\csname KMF/01/24_reflection_cycle.pdf\endcsname{24}%
\expandafter\def\csname KMP/01/24_reflection_cycle.pdf\endcsname{24}
\expandafter\def\csname KMF/01/25_summable_path.pdf\endcsname{25}%
\expandafter\def\csname KMP/01/25_summable_path.pdf\endcsname{25}
\expandafter\def\csname KMF/01/26_residual_bursts.pdf\endcsname{26}%
\expandafter\def\csname KMP/01/26_residual_bursts.pdf\endcsname{26}
\expandafter\def\csname KMF/01/27_path_limits.pdf\endcsname{27}%
\expandafter\def\csname KMP/01/27_path_limits.pdf\endcsname{27}
\expandafter\def\csname KMF/01/28_escaping_repair.pdf\endcsname{28}%
\expandafter\def\csname KMP/01/28_escaping_repair.pdf\endcsname{28}
\expandafter\def\csname KMF/01/29_transport_cost.pdf\endcsname{29}%
\expandafter\def\csname KMP/01/29_transport_cost.pdf\endcsname{29}
\expandafter\def\csname KMF/01/30_phase.pdf\endcsname{30}%
\expandafter\def\csname KMP/01/30_phase.pdf\endcsname{30}
\expandafter\def\csname KMF/01/31_nested_energy.pdf\endcsname{1}%
\expandafter\def\csname KMP/01/31_nested_energy.pdf\endcsname{1}
\expandafter\def\csname KMF/01/32_budget_certificate.pdf\endcsname{2}%
\expandafter\def\csname KMP/01/32_budget_certificate.pdf\endcsname{2}
\expandafter\def\csname KMF/01/33_budget_uncertainty.pdf\endcsname{3}%
\expandafter\def\csname KMP/01/33_budget_uncertainty.pdf\endcsname{3}
\expandafter\def\csname KMF/01/34_noise_filter.pdf\endcsname{4}%
\expandafter\def\csname KMP/01/34_noise_filter.pdf\endcsname{4}
\expandafter\def\csname KMF/01/35_regularized_escape.pdf\endcsname{5}%
\expandafter\def\csname KMP/01/35_regularized_escape.pdf\endcsname{5}
\expandafter\def\csname KMF/01/36_budget_product.pdf\endcsname{6}%
\expandafter\def\csname KMP/01/36_budget_product.pdf\endcsname{6}
\expandafter\def\csname KMF/01/37_solver_amplification.pdf\endcsname{7}%
\expandafter\def\csname KMP/01/37_solver_amplification.pdf\endcsname{7}
\expandafter\def\csname KMF/01/38_objective_certificate.pdf\endcsname{8}%
\expandafter\def\csname KMP/01/38_objective_certificate.pdf\endcsname{8}
\expandafter\def\csname KMF/01/39_covector_metric.pdf\endcsname{9}%
\expandafter\def\csname KMP/01/39_covector_metric.pdf\endcsname{9}
\expandafter\def\csname KMF/01/40_stopping_schedule.pdf\endcsname{10}%
\expandafter\def\csname KMP/01/40_stopping_schedule.pdf\endcsname{10}
\expandafter\def\csname KMF/01/figures/31_nested_energy.pdf\endcsname{1}%
\expandafter\def\csname KMP/01/figures/31_nested_energy.pdf\endcsname{1}
\expandafter\def\csname KMF/01/figures/32_budget_certificate.pdf\endcsname{2}%
\expandafter\def\csname KMP/01/figures/32_budget_certificate.pdf\endcsname{2}
\expandafter\def\csname KMF/01/figures/33_budget_uncertainty.pdf\endcsname{3}%
\expandafter\def\csname KMP/01/figures/33_budget_uncertainty.pdf\endcsname{3}
\expandafter\def\csname KMF/01/figures/34_noise_filter.pdf\endcsname{4}%
\expandafter\def\csname KMP/01/figures/34_noise_filter.pdf\endcsname{4}
\expandafter\def\csname KMF/01/figures/35_regularized_escape.pdf\endcsname{5}%
\expandafter\def\csname KMP/01/figures/35_regularized_escape.pdf\endcsname{5}
\expandafter\def\csname KMF/01/figures/36_budget_product.pdf\endcsname{6}%
\expandafter\def\csname KMP/01/figures/36_budget_product.pdf\endcsname{6}
\expandafter\def\csname KMF/01/figures/37_solver_amplification.pdf\endcsname{7}%
\expandafter\def\csname KMP/01/figures/37_solver_amplification.pdf\endcsname{7}
\expandafter\def\csname KMF/01/figures/38_objective_certificate.pdf\endcsname{8}%
\expandafter\def\csname KMP/01/figures/38_objective_certificate.pdf\endcsname{8}
\expandafter\def\csname KMF/01/figures/39_covector_metric.pdf\endcsname{9}%
\expandafter\def\csname KMP/01/figures/39_covector_metric.pdf\endcsname{9}
\expandafter\def\csname KMF/01/figures/40_stopping_schedule.pdf\endcsname{10}%
\expandafter\def\csname KMP/01/figures/40_stopping_schedule.pdf\endcsname{10}
\expandafter\def\csname KMF/01/figures/generated/10_closed_range_plot.pdf\endcsname{11}%
\expandafter\def\csname KMP/01/figures/generated/10_closed_range_plot.pdf\endcsname{11}
\expandafter\def\csname KMF/01/figures/generated/11_nested_projection_3d.pdf\endcsname{12}%
\expandafter\def\csname KMP/01/figures/generated/11_nested_projection_3d.pdf\endcsname{12}
\expandafter\def\csname KMF/01/figures/generated/12a_moving_line_geometry.pdf\endcsname{13}%
\expandafter\def\csname KMP/01/figures/generated/12a_moving_line_geometry.pdf\endcsname{13}
\expandafter\def\csname KMF/01/figures/generated/12b_moving_line_norm.pdf\endcsname{14}%
\expandafter\def\csname KMP/01/figures/generated/12b_moving_line_norm.pdf\endcsname{14}
\expandafter\def\csname KMF/01/figures/generated/15_protected_geometry.pdf\endcsname{15}%
\expandafter\def\csname KMP/01/figures/generated/15_protected_geometry.pdf\endcsname{15}
\expandafter\def\csname KMF/01/figures/generated/16_dyadic_support.pdf\endcsname{16}%
\expandafter\def\csname KMP/01/figures/generated/16_dyadic_support.pdf\endcsname{16}
\expandafter\def\csname KMF/01/figures/generated/17_amplification.pdf\endcsname{17}%
\expandafter\def\csname KMP/01/figures/generated/17_amplification.pdf\endcsname{17}
\expandafter\def\csname KMF/01/figures/generated/18_rank_loss.pdf\endcsname{18}%
\expandafter\def\csname KMP/01/figures/generated/18_rank_loss.pdf\endcsname{18}
\expandafter\def\csname KMF/01/figures/generated/19_branches.pdf\endcsname{19}%
\expandafter\def\csname KMP/01/figures/generated/19_branches.pdf\endcsname{19}
\expandafter\def\csname KMF/01/figures/generated/20_schedule.pdf\endcsname{20}%
\expandafter\def\csname KMP/01/figures/generated/20_schedule.pdf\endcsname{20}
\expandafter\def\csname KMF/01/figures/generated/21_mismatch.pdf\endcsname{21}%
\expandafter\def\csname KMP/01/figures/generated/21_mismatch.pdf\endcsname{21}
\expandafter\def\csname KMF/01/figures/generated/22_gain_budget.pdf\endcsname{22}%
\expandafter\def\csname KMP/01/figures/generated/22_gain_budget.pdf\endcsname{22}
\expandafter\def\csname KMF/01/figures/generated/23_cycle_primitive.pdf\endcsname{23}%
\expandafter\def\csname KMP/01/figures/generated/23_cycle_primitive.pdf\endcsname{23}
\expandafter\def\csname KMF/01/figures/generated/24_reflection_cycle.pdf\endcsname{24}%
\expandafter\def\csname KMP/01/figures/generated/24_reflection_cycle.pdf\endcsname{24}
\expandafter\def\csname KMF/01/figures/generated/25_summable_path.pdf\endcsname{25}%
\expandafter\def\csname KMP/01/figures/generated/25_summable_path.pdf\endcsname{25}
\expandafter\def\csname KMF/01/figures/generated/26_residual_bursts.pdf\endcsname{26}%
\expandafter\def\csname KMP/01/figures/generated/26_residual_bursts.pdf\endcsname{26}
\expandafter\def\csname KMF/01/figures/generated/27_path_limits.pdf\endcsname{27}%
\expandafter\def\csname KMP/01/figures/generated/27_path_limits.pdf\endcsname{27}
\expandafter\def\csname KMF/01/figures/generated/28_escaping_repair.pdf\endcsname{28}%
\expandafter\def\csname KMP/01/figures/generated/28_escaping_repair.pdf\endcsname{28}
\expandafter\def\csname KMF/01/figures/generated/29_transport_cost.pdf\endcsname{29}%
\expandafter\def\csname KMP/01/figures/generated/29_transport_cost.pdf\endcsname{29}
\expandafter\def\csname KMF/01/figures/generated/30_phase.pdf\endcsname{30}%
\expandafter\def\csname KMP/01/figures/generated/30_phase.pdf\endcsname{30}
\let\KMOriginalGraphics\includegraphics
\DeclareDocumentCommand{\KMchaptergraphic}{O{}m}{%
  \ifcsname KMF/01/#2\endcsname
    \typeout{KMF:01:\csname KMF/01/#2\endcsname}%
    \csname KMpacked/fig01-\csname KMF/01/#2\endcsname\endcsname{#1}%
  \else
    \PackageError{Volume}{Unknown graphic #2 in work 01}{Check the figure map.}%
  \fi
}

\KMflowpart\KMflexfloats
\hypertarget{work01}{}\label{work01}\pdfbookmark[1]{01. Komorebi Space — Coherent Realizations, Obstructions, and Descent}{workmark01}
\expandafter\def\csname KHexPlate01:01_views\endcsname{%
\begin{tikzpicture}[x=1cm,y=1cm]
\node[box,minimum width=4.2cm] (g) at (0,2.7) {$\Gamma(F)$\\a whole coherent family};
\node[box,minimum width=2.6cm] (v) at (-4.7,0) {$F_v$\\appearance $x_v$};
\node[box,minimum width=2.6cm] (w) at (0,0) {$F_w$\\appearance $x_w$};
\node[box,minimum width=2.6cm] (z) at (4.7,0) {$F_z$\\appearance $x_z$};
\draw[arr] (g.south west) -- node[lab,above left] {$\operatorname{ev}_v$} (v.north);
\draw[arr] (g) -- node[lab,right] {$\operatorname{ev}_w$} (w);
\draw[arr] (g.south east) -- node[lab,above right] {$\operatorname{ev}_z$} (z.north);
\draw[arr] (w) -- node[lab,above] {$f^*$} (v);
\draw[arr] (z) -- node[lab,above] {$g^*$} (w);
\draw[arr] (z.south) to[out=-90,in=-90] node[lab,below] {$(g\circ f)^*=f^*g^*$} (v.south);
\end{tikzpicture}
}%
\expandafter\def\csname KHexPlate01:02_extension\endcsname{%
\begin{tikzpicture}[x=1cm,y=1cm]
\node[box,text width=3.15cm,minimum height=1.3cm] (raw) at (-5,1.6) {raw extension\\$p_U\widetilde s=s$};
\node[box,text width=2.8cm,minimum height=1.3cm] (res) at (0,1.6) {measured defect\\$\delta\widetilde s$};
\node[box,text width=3.55cm,minimum height=1.3cm] (obs) at (5,1.6) {obstruction class\\$[\delta\widetilde s]\in R/\delta(\ker p_U)$};
\node[box,text width=3.15cm,minimum height=1.3cm] (allow) at (-5,-1.5) {permitted change\\$h\in\ker p_U$};
\node[box,text width=2.8cm,minimum height=1.3cm] (image) at (0,-1.5) {removable defect\\$\delta h$};
\node[box,text width=3.55cm,minimum height=1.3cm] (zero) at (5,-1.5) {zero in the quotient\\$[\delta h]=0$};
\draw[arr] (raw) -- node[lab,above] {$\delta$} (res);
\draw[arr] (res) -- node[lab,above,font=\footnotesize] {quotient} (obs);
\draw[arr] (allow) -- node[lab,above] {$\delta$} (image);
\draw[arr] (image) -- node[lab,above,font=\footnotesize] {quotient} (zero);
\draw[<->,thick,draw=KomorebiOchre] (res.south)--(image.north);
\node[lab,fill=white,inner sep=4pt] at (0,.05) {$\delta\widetilde s=\delta h$};
\node[lab,text width=4.0cm] at (-4.8,.05) {This equality is the\\repair equation.};
\node[lab,text width=4.1cm] at (5,.05) {Solvable exactly when\\the top class is zero.};
\node[lab,text width=13.7cm] at (0,-2.8) {Then $x=\widetilde s-h$ satisfies both $\delta x=0$ and $p_Ux=s$.};
\end{tikzpicture}
}%
\expandafter\def\csname KHexPlate01:03_tower\endcsname{%
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \i/\x in {0/-4.8,1/-1.6,2/1.6,3/4.8}{
 \node[box,minimum width=1.5cm] (x\i) at (\x,2) {$X_{\i}$};
 \node[box,minimum width=1.5cm] (y\i) at (\x,0) {$Y_{\i}$};
 \draw[arr] (x\i) -- node[lab,right] {$f_{\i}$} (y\i);
}
\foreach \j/\i in {1/0,2/1,3/2}{
 \draw[arr] (x\j) -- node[lab,above] {$\rho^X_{\i}$} (x\i);
 \draw[arr] (y\j) -- node[lab,below] {$\rho^Y_{\i}$} (y\i);
}
\node[lab,text width=12.2cm] at (0,-1.5) {$\partial f_n=\rho^Y_nf_{n+1}-f_n\rho^X_n$\\[5pt] Exactness means every displayed square commutes.};
\end{tikzpicture}
}%
\expandafter\def\csname KHexPlate01:04_split\endcsname{%
\begin{tikzpicture}[x=1cm,y=1cm]
\node[box,minimum width=3.3cm,minimum height=1.8cm] (raw) at (-4.5,1.2) {candidate $f\in E$\\[6pt] actual tower operators};
\draw[arr] (raw.east) -- node[lab,above] {$\Phi$} (-1.1,1.2);
\begin{scope}[shift={(.1,-.4)}]
 \draw[thinarr] (-.5,0)--(5,0) node[right,lab] {$s$};
 \draw[thinarr] (0,-.5)--(0,3.8) node[above,lab] {$r$};
 \draw[KomorebiPine,line width=2pt] (0,0)--(4.7,0);
 \node[lab,below] at (2.7,-.15) {exact slice $r=0$};
 \node[dot] (c) at (3.2,2.7) {};
 \node[lab,right] at (c.east) {$(p_Lf,\partial f)$};
 \node[dot] (p) at (3.2,0) {};
 \draw[arr,dashed] (c)--node[lab,left] {repair} (p);
 \node[lab,above left] at (p) {$(p_Lf,0)$};
\end{scope}
\node[lab,text width=12cm] at (0,-1.8) {$\Phi^{-1}(s,r)=Ps+Ar$\qquad The protected coordinate does not move.};
\end{tikzpicture}
}%
\expandafter\def\csname KHexPlate01:05_cascade\endcsname{%
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \i/\x in {0/-4.8,1/-1.6,2/1.6,3/4.8}{\node[box,minimum width=1.5cm] (r\i) at (\x,1.7) {$x_{\i}\in R_{\i}$};}
\foreach \i/\j in {0/1,1/2,2/3}{
 \draw[arr] (r\i.east) -- node[lab,above] {$C_{\i}$} (r\j.west);
 \draw[thinarr] (r\j.north) to[out=130,in=50] node[lab,above] {$J_{\i}$} (r\i.north);
}
\foreach \i/\x in {0/-4.8,1/-1.6,2/1.6}{
 \node[box,minimum width=1.6cm] (h\i) at (\x,-.3) {$h_{\i}$};
 \draw[arr] (r\i) -- node[lab,right] {detail} (h\i);
}
\node[box,draw=KomorebiOchre,fill=KomorebiWarm,minimum width=2.1cm] (q) at (4.8,-.3) {$Q_3x=L_3x_3$};
\draw[arr] (r3)--node[lab,right] {restore} (q);
\node[lab,text width=13cm] at (0,-1.6) {$x=h_0+J_0h_1+J_0J_1h_2+Q_3x$\\[6pt] Finite exactness includes the boundary remainder.};
\end{tikzpicture}
}%
\expandafter\def\csname KHexPlate01:06_groupoid\endcsname{%
\begin{tikzpicture}[x=1cm,y=1cm]
\fill[KomorebiSoft!65,rounded corners=7pt] (-6.7,-.8) rectangle (-1.3,3.2);
\fill[KomorebiSoft!65,rounded corners=7pt] (.1,-.8) rectangle (6.7,3.2);
\node[box,circle,minimum size=1cm] (id) at (-4,1.15) {$1$};
\draw[arr] (id) to[loop above,min distance=12mm] (id);
\node[lab] at (-4,2.7) {$\Aut(1)=S_3$};
\node[lab] at (-4,-.25) {identity cocycle};
\node[box,circle,inner sep=5pt] (a) at (3.4,2.15) {$(12)$};
\node[box,circle,inner sep=5pt] (b) at (1.4,.35) {$(13)$};
\node[box,circle,inner sep=5pt] (c) at (5.4,.35) {$(23)$};
\draw[<->,thick,KomorebiPine] (a)--(b);
\draw[<->,thick,KomorebiPine] (b)--(c);
\draw[<->,thick,KomorebiPine] (c)--(a);
\node[lab,fill=KomorebiSoft!65,inner sep=3pt] at (3.4,1) {conjugation};
\node[lab] at (3.4,-.35) {each stabilizer is $C_2$};
\node[dot] (oi) at (-4,-2.05) {};
\node[dot] (ot) at (3.4,-2.05) {};
\draw[thinarr,dashed] (-4,-.85)--(oi);
\draw[thinarr,dashed] (3.4,-.85)--(ot);
\node[lab,below=4pt] at (oi) {one orbit};
\node[lab,below=4pt] at (ot) {one orbit};
\node[lab,text width=13.5cm] at (0,-3.4) {Two orbit classes, but nontrivial groups of comparison witnesses.\\The arrows and automorphisms disappear in the coarse orbit set.};
\end{tikzpicture}
}%
\expandafter\def\csname KHexPlate01:07_cover\endcsname{%
\begin{tikzpicture}[x=1cm,y=1cm]
\node[lab,font=\bfseries\small] at (-3.8,3.65) {Three views};
\node[lab,font=\bfseries\small] at (3.5,3.65) {Four views};
\foreach \i/\x in {0/-5.4,1/-3.8,2/-2.2}{\node[box,circle,inner sep=4pt] (a\i) at (\x,2.3) {$\i$};}
\draw[arr] (a0)--(a1);\draw[arr] (a1)--(a2);
\draw[thinarr] (a0.north) to[out=60,in=120] (a2.north);
\foreach \i/\x in {0/1.4,1/2.8,2/4.2,3/5.6}{\node[box,circle,inner sep=4pt] (b\i) at (\x,2.3) {$\i$};}
\draw[arr](b0)--(b1);\draw[arr](b1)--(b2);\draw[arr](b2)--(b3);
\foreach \i/\x in {0/-5.4,1/-3.8,2/-2.2}{\node[lab] at (\x,1.25) {$\i$};}
\foreach \j/\y/\name in {0/.55/{01},1/-.15/{02},2/-.85/{12}}{\node[lab] at (-6.25,\y) {$U_{\name}$};}
\foreach \x/\y in {-5.4/.55,-3.8/.55,-5.4/-.15,-2.2/-.15,-3.8/-.85,-2.2/-.85}{\fill[KomorebiPine] (\x,\y) circle (2.5pt);}
\foreach \i/\x in {0/1.4,1/2.8,2/4.2,3/5.6}{\node[lab] at (\x,1.25) {$\i$};}
\foreach \i/\y in {0/.55,1/-.15,2/-.85,3/-1.55}{
 \node[lab] at (.45,\y) {$U_{\i}$};
 \foreach \j/\x in {0/1.4,1/2.8,2/4.2,3/5.6}{\ifnum\i=\j\draw[KomorebiMuted] (\x,\y) circle (2.5pt);\else\fill[KomorebiPine] (\x,\y) circle (2.5pt);\fi}
}
\node[lab,text width=5.6cm,text=KomorebiOchre] at (-3.8,-2.35) {Every arrow is covered.\\The three-vertex composition is not.};
\node[lab,text width=5.6cm,text=KomorebiPine] at (3.5,-2.75) {Every composition support is covered.\\No patch is the whole category.};
\end{tikzpicture}
}%
\expandafter\def\csname KHexPlate01:08_marked\endcsname{%
\begin{tikzpicture}[x=1cm,y=1cm]
\node[box] (x) at (-5,2) {$x$};\node[box] (y) at (-1.9,2) {$y$};
\node[box] (rx) at (-5,0) {$Rx$};\node[box] (ry) at (-1.9,0) {$Ry$};
\node[box] (b) at (-3.45,-2) {$b$};
\draw[arr](x)--node[lab,above] {$a$}(y);
\draw[thinarr](x)--node[lab,left] {$R$}(rx);\draw[thinarr](y)--node[lab,right] {$R$}(ry);
\draw[arr](rx)--node[lab,above] {$R(a)$}(ry);
\draw[arr](rx)--node[lab,left] {$\phi$}(b);\draw[arr](ry)--node[lab,right] {$\psi$}(b);
\node[lab] at (-3.45,-3) {$\psi R(a)=\phi$};
\node[box] (cc) at (1.1,2) {$\mathcal C$};\node[box] (cp) at (5,2) {$\mathcal C'$};
\node[box] (dd) at (1.1,-.2) {$\mathcal D$};\node[box] (dp) at (5,-.2) {$\mathcal D'$};
\draw[arr](cc)--node[lab,above] {$E$}(cp);\draw[arr](dd)--node[lab,below] {$K$}(dp);
\draw[arr](cc)--node[lab,left] {$R$}(dd);\draw[arr](cp)--node[lab,right] {$R'$}(dp);
\node[lab] at (3.05,.9) {$KR\cong R'E$};
\node[lab,text width=5.8cm] at (3.05,-2) {An isomorphism fills the square.\\The marked fiber is transported.};
\end{tikzpicture}
}%
\expandafter\def\csname KHexPlate01:09_holonomy\endcsname{%
\begin{tikzpicture}[x=1cm,y=1cm]
\node[box,circle] (o) at (-3.6,2.3) {$o$};
\node[box,circle] (i) at (-5.5,-.7) {$i$};\node[box,circle] (j) at (-1.7,-.7) {$j$};
\draw[arr] (i)--node[lab,left] {$T_i$}(o);\draw[arr] (j)--node[lab,right] {$T_j$}(o);
\draw[arr,draw=KomorebiOchre] (j)--node[lab,below] {$\tau_{ij}$}(i);
\draw[arr,dashed] (o) to[loop above,min distance=12mm] node[lab,above] {$K_{ij}=T_i\tau_{ij}T_j^{-1}$}(o);
\node[lab,text width=5.5cm] at (-3.6,-2) {Exact families correspond to\\fixed anchor vectors.};
\begin{scope}[shift={(3.2,.4)}]
 \draw[thinarr](-2.1,0)--(2.6,0) node[right,lab] {$z_1$};
 \draw[thinarr](0,-2)--(0,2.3) node[above,lab] {$z_2$};
 \draw[KomorebiPine,line width=2pt](-2,0)--(2.3,0);
 \node[dot] (p) at (1.4,1.4) {};\node[dot] (r) at (1.4,-1.4) {};
 \draw[arr,dashed](p)--(r);
 \node[lab,anchor=east] at (-.35,1.2) {$H=\operatorname{diag}(1,-1)$};
 \node[lab,left] at (p) {$(u,v)$};\node[lab,left] at (r) {$(u,-v)$};
 \node[lab] at (0,-2.6) {$K=\{(u,0):u\in\R\}$};
\end{scope}
\end{tikzpicture}
}%
\expandafter\def\csname KHexPlate01:10_closed_range\endcsname{%
\KMchaptergraphic[width=15cm]{figures/generated/10_closed_range_plot.pdf}
}%
\expandafter\def\csname KHexPlate01:11_descent\endcsname{%
\KMchaptergraphic[width=15cm]{figures/generated/11_nested_projection_3d.pdf}
}%
\expandafter\def\csname KHexPlate01:12_moving_line\endcsname{%
\begin{tabular}{@{}c@{\hspace{.4cm}}c@{}}
\KMchaptergraphic[width=7.3cm]{figures/generated/12a_moving_line_geometry.pdf}&
\KMchaptergraphic[width=7.3cm]{figures/generated/12b_moving_line_norm.pdf}
\end{tabular}
}%
\expandafter\def\csname KHexPlate01:15_protected_geometry\endcsname{%
\KMchaptergraphic[width=15cm]{figures/generated/15_protected_geometry.pdf}
}%
\expandafter\def\csname KHexPlate01:16_dyadic_support\endcsname{%
\KMchaptergraphic[width=15cm]{figures/generated/16_dyadic_support.pdf}
}%
\expandafter\def\csname KHexPlate01:17_amplification\endcsname{%
\KMchaptergraphic[width=15cm]{figures/generated/17_amplification.pdf}
}%
\expandafter\def\csname KHexPlate01:18_rank_loss\endcsname{%
\KMchaptergraphic[width=15cm]{figures/generated/18_rank_loss.pdf}
}%
\expandafter\def\csname KHexPlate01:19_branches\endcsname{%
\KMchaptergraphic[width=15cm]{figures/generated/19_branches.pdf}
}%
\expandafter\def\csname KHexPlate01:20_schedule\endcsname{%
\KMchaptergraphic[width=15cm]{figures/generated/20_schedule.pdf}
}%
\expandafter\def\csname KHexPlate01:21_mismatch\endcsname{%
\KMchaptergraphic[width=15cm]{figures/generated/21_mismatch.pdf}
}%
\expandafter\def\csname KHexPlate01:22_gain_budget\endcsname{%
\KMchaptergraphic[width=15cm]{figures/generated/22_gain_budget.pdf}
}%
\expandafter\def\csname KHexPlate01:23_cycle_primitive\endcsname{%
\KMchaptergraphic[width=15cm]{figures/generated/23_cycle_primitive.pdf}
}%
\expandafter\def\csname KHexPlate01:24_reflection_cycle\endcsname{%
\KMchaptergraphic[width=15cm]{figures/generated/24_reflection_cycle.pdf}
}%
\expandafter\def\csname KHexPlate01:25_summable_path\endcsname{%
\KMchaptergraphic[width=15cm]{figures/generated/25_summable_path.pdf}
}%
\expandafter\def\csname KHexPlate01:26_residual_bursts\endcsname{%
\KMchaptergraphic[width=15cm]{figures/generated/26_residual_bursts.pdf}
}%
\expandafter\def\csname KHexPlate01:27_path_limits\endcsname{%
\KMchaptergraphic[width=15cm]{figures/generated/27_path_limits.pdf}
}%
\expandafter\def\csname KHexPlate01:28_escaping_repair\endcsname{%
\KMchaptergraphic[width=15cm]{figures/generated/28_escaping_repair.pdf}
}%
\expandafter\def\csname KHexPlate01:29_transport_cost\endcsname{%
\KMchaptergraphic[width=15cm]{figures/generated/29_transport_cost.pdf}
}%
\expandafter\def\csname KHexPlate01:30_phase\endcsname{%
\KMchaptergraphic[width=15cm]{figures/generated/30_phase.pdf}
}%
\expandafter\def\csname KHexPlate01:31_nested_energy\endcsname{%
\KMchaptergraphic[width=\linewidth]{figures/31_nested_energy.pdf}
}%
\expandafter\def\csname KHexPlate01:32_budget_certificate\endcsname{%
\KMchaptergraphic[width=\linewidth]{figures/32_budget_certificate.pdf}
}%
\expandafter\def\csname KHexPlate01:33_budget_uncertainty\endcsname{%
\KMchaptergraphic[width=\linewidth]{figures/33_budget_uncertainty.pdf}
}%
\expandafter\def\csname KHexPlate01:34_noise_filter\endcsname{%
\KMchaptergraphic[width=\linewidth]{figures/34_noise_filter.pdf}
}%
\expandafter\def\csname KHexPlate01:35_regularized_escape\endcsname{%
\KMchaptergraphic[width=\linewidth]{figures/35_regularized_escape.pdf}
}%
\expandafter\def\csname KHexPlate01:36_budget_product\endcsname{%
\KMchaptergraphic[width=\linewidth]{figures/36_budget_product.pdf}
}%
\expandafter\def\csname KHexPlate01:37_solver_amplification\endcsname{%
\KMchaptergraphic[width=\linewidth]{figures/37_solver_amplification.pdf}
}%
\expandafter\def\csname KHexPlate01:38_objective_certificate\endcsname{%
\KMchaptergraphic[width=\linewidth]{figures/38_objective_certificate.pdf}
}%
\expandafter\def\csname KHexPlate01:39_covector_metric\endcsname{%
\KMchaptergraphic[width=\linewidth]{figures/39_covector_metric.pdf}
}%
\expandafter\def\csname KHexPlate01:40_stopping_schedule\endcsname{%
\KMchaptergraphic[width=\linewidth]{figures/40_stopping_schedule.pdf}
}%

\hypersetup{pageanchor=true}

\maketitle
\pdfbookmark[2]{A first calculation}{w01:opening}
%
\Opening{Can two measurements come from one state?}
Suppose two instruments read the same pair of integers \(x,y\). One reports the sum \(a=x+y\). The other reports the difference \(b=x-y\). Each instrument alone can report any integer. Which pairs of readings are possible together?
\begin{center}
\begin{tikzpicture}
\node[dotbox,minimum width=3.2cm] (p) at (0,1.7) {state \(\;(x,y)\)};
\node[dotbox,minimum width=2.5cm] (a) at (-3,0) {sum \(\;a\)};
\node[dotbox,minimum width=2.5cm] (b) at (3,0) {difference \(\;b\)};
\draw[route] (p)--node[left=4pt] {\(x+y\)}(a);
\draw[route] (p)--node[right=4pt] {\(x-y\)}(b);
\node[tagline] at (0,-.98) {Both readings must have the same parity.};
\end{tikzpicture}
\end{center}
Adding and subtracting the readings recovers the only possible state,
\[
       x=\frac{a+b}{2},\qquad y=\frac{a-b}{2}.
\]
If \((a,b)=(7,3)\), this gives \((x,y)=(5,2)\). If we change just the second reading to \(4\), the candidate becomes \((11/2,3/2)\). That pair works over the rationals. The integer instrument model rules it out.
\begin{keyidea}[title={A one-bit obstruction}]
The image of the measurement map is exactly the kernel of
\[
  (a,b)\longmapsto a-b\pmod 2 .
\]
Every actual pair of readings passes this test because \(a-b=2y\). Conversely, passing it makes both reconstruction formulas integral. The parity test decides existence before we ever choose a state.
\end{keyidea}
\subsection*{What if one coordinate is invisible?}
Give the state a third integer coordinate \(z\), leaving the instruments unchanged. The pair \((7,4)\) still fails. The pair \((7,3)\) now has an entire family of answers \((5,2,z)\). The same obstruction decides existence in both models, while the invisible coordinate changes uniqueness.
\par\endgroup\Needspace{4\baselineskip}\medskip
{\normalfont\small\scshape\color{black}Where to continue\par}
{\small Theorems~\ref{w01:KS09} and~\ref{w01:KS10} separate the obstruction from the freedom in a solution. Section~\ref{w01:sec:escape} asks what happens when every finite test succeeds but the required corrections grow without bound.\par}
\clearpage
\pdfbookmark[2]{Publication and reuse}{w01:reuse}
%
\par
\section*{Publication and reuse of \emph{Komorebi Space}}
\noindent\emph{Komorebi Space: Coherent Realizations, Obstructions, and Descent}\\
Komorebi P.

The original writing, mathematical figures, and editable writing sources in the standalone edition of \emph{Komorebi Space} are licensed under the Creative Commons Attribution 4.0 International license. You may share and adapt that material under its terms, with attribution to Komorebi P. and identification of changes. The license terms are available at the address below.

\noindent\url{https://creativecommons.org/licenses/by/4.0/}

The author's original Lean proofs, scripts, and other software in that standalone release use the MIT license. Third-party software, fonts, referenced works, and other external material retain their own rights and notices. The grants above do not replace those terms. The separate original release includes the software license and font notices.

The standalone edition preserves the original mathematical statements and proofs. Its source map distinguishes the formal counterparts from explanatory text, illustrations, and written proof routes. The standalone release report records the checks actually performed and the accepted scope of the formal library.

\medskip
\noindent\textit{Realization Calculus}
\par\Needspace{8\baselineskip}
%
\SeriesFrontHeading{Realization and its limits}
\noindent Chapters~1 and~2 bring together the two original volumes of \emph{Realization Calculus}. In both, we specify the available data, the permitted transformations, and the objects we seek to recover. We ask when the data are compatible, when they admit a realization, and when they determine the source.

\emph{Volume I, Komorebi Space} constructs spaces of coherent families from declared systems of views. It develops extension obstructions, symmetry, descent, transport, and quantitative repair. Its analytic layers distinguish exact compatibility from membership in an intended normed realization, and a small residual from a small correction. Each conclusion retains the hypotheses that make it valid.

\emph{Volume II, Realization Boundaries} examines the information that observations and completion can preserve or discard. A concrete family of countable abelian groups has one common profinite completion and one common unmarked finite-quotient system, while its abstract group types and effective presentations retain an infinite parameter. Subgroup classification, homomorphism rigidity, root structure, computability, and grammar escape measure that difference precisely.

The semantic comparison in Volume I connects these questions. Defining a category of coherent data does not establish that a functor from intended objects is faithful, full, or essentially surjective. Volume II supplies explicit categorical and computational tests in one group-theoretic setting. Its examples preserve the universal property of the ambient limit. They show that the limit alone need not recover the chosen source image.

We can study the two problems separately. Taken together, they lead from the construction of coherent families to the classification of the objects they determine. A finite resolution level in Volume I need not have a finite value set. The finite quotients of Volume II are finite groups. Our result on escape from a fixed countable grammar depends on that grammar and its semantics. It leaves open what other systems of views can express.

\medskip\noindent\textit{Komorebi P.}
\clearpage
\SeriesFrontHeading{Relations between Chapters~1 and~2}
\noindent The numbers in the last column refer to sections of Chapter~2.

\begingroup\small\setlength{\tabcolsep}{5pt}\renewcommand{\arraystretch}{1.1}
\noindent\begin{tabularx}{\linewidth}{@{}p{.20\linewidth}XX@{}}
\toprule
\textbf{Question}&\textbf{Volume I: Komorebi Space}&\textbf{Volume II: Realization Boundaries}\\
\midrule
What is coherent?&Views and coherent realizations. Compatible evaluations determine a family.&Sections~2 and 9. The prime-coordinate product and the intended dense source.\\
What do observations retain?&Finite observations and realized transformations. The comparison data specify what survives.&Sections~3 and 9. Membership observations retain a spectrum; unmarked finite quotients forget the selector.\\
Which ambient points are intended?&Coherent points and Hilbert realizations. Compatibility and range membership are separate.&Sections~4 and 9. Pure intermediate groups share an ambient product without becoming the same source.\\
Which maps lift?&Internal realization and intended objects. Faithfulness, fullness, and essential surjectivity are separate questions.&Section~9. Faithful completion maps, explicit non-lifts, and qualified reflection results.\\
What can a procedure supply?&Certificates and implementation boundaries. An existence proof and an executable repair need separate evidence.&Sections~8 and 10. Oracle presentation semantics and escape from a fixed countable grammar.\\
\bottomrule
\end{tabularx}\endgroup

\par\Needspace{8\baselineskip}
\pdfbookmark[2]{Preface}{w01:preface}
\section*{Preface}
A mathematical object can appear in several forms: as local data, as a sequence of finite observations, as a family of coordinates, or as the output of an approximate calculation. These descriptions may agree, fail to agree, or agree only after a correction. We determine when these descriptions arise from a single realization.

The starting point is a declared system of views and maps between them. Its coherent families form a limit. Prescribed data then define an extension problem, whose obstruction records whether a completion exists and whose ambiguity records the freedom in choosing it. Resolution towers make these questions sensitive to scale. Groupoids retain the symmetries of a realization, while descent asks whether compatible local realizations assemble. In normed and Hilbert models, the same questions acquire quantitative forms: how much correction is needed, which information can be preserved, and whether small residuals certify proximity to an exact answer.

These constructions give a common language for realization, obstruction, and repair. Their connections are made through explicit maps and estimates. Existence, uniqueness, and stability remain separate assertions. A change of representation must identify both the transformed object and the data it preserves.

The underlying limit constructions, gauge groupoids, stack definitions, orthogonal projections, and bounded inverse principles are part of established mathematics. The contribution of this presentation is their integration with specified view systems, protected correction spaces, resolution differentials, graph transports, and worked examples. The comparison maps and hypotheses carry the substance of that integration.

\begin{scopebox}
The word \emph{space} does not assert one universal topological object containing all of mathematics. The strict construction is a set of coherent families. Symmetry is retained in a groupoid, and effective descent is proved for a specified site. Analytic estimates require a declared normed or Hilbert model. Each layer has its own hypotheses and its own notion of realization.
\end{scopebox}

We present proofs alongside examples that show why their hypotheses matter. The original visual guide emphasizes geometry and explicit calculations. Mathematical figures are reproducible vector diagrams or plots of explicit formulas.

\par\Needspace{8\baselineskip}
\pdfbookmark[2]{Reading guide}{w01:guide}\section*{Reading guide}
Part I constructs coherent sections and follows their obstructions as more data are prescribed. Part II develops resolution towers, finite observations, split repair coordinates, and multiscale reconstruction. Part III retains symmetries, proves effective descent, and distinguishes coherent phases from removable ones. Part IV develops analytic stability and a geometry of transformation costs. Part V follows approximate answers to their limits, separates a coherent point from its intended Hilbert realization, and derives budget, regularization, and stopping criteria. Part VI works through finite loop models and returns to mathematical semantics.

A short technical route is Sections~\ref{w01:sec:views}, \ref{w01:sec:obstruction}, \ref{w01:sec:stack}, \ref{w01:sec:closed}, and~\ref{w01:sec:motion}. For packets and residuals, include Sections~\ref{w01:sec:split} and~\ref{w01:sec:cascade}. The graph models in Section~\ref{w01:sec:graph} show how a categorical realization problem acquires a numerical condition number. Sections~\ref{w01:sec:observation} and~\ref{w01:sec:repair-transport} explain how the constructions behave under changes of representation.

For concrete motivations, begin with Sections~\ref{w01:sec:signal-loop}, \ref{w01:sec:twisted-loop}, and~\ref{w01:sec:escape}. The last connects finite realization, closure, and failure of protected infinite existence in one calculation. Sections~\ref{w01:sec:bounded-realization} through~\ref{w01:sec:diagonal-regularization} develop its positive converse and regularized solutions. Sections~\ref{w01:sec:inexact-repair} and~\ref{w01:sec:stopping-rules} explain how to certify an inexact calculation and select its tolerance.

Appendix~\ref{w01:app:workshop} contains fifteen solved problems. Appendix~\ref{w01:app:hypotheses} collects the assumptions behind the principal results. Appendix~\ref{w01:app:concordance} collects the notation. Appendix~\ref{w01:app:written} compares proof methods, and Appendix~\ref{w01:app:proof-tools} proves the analytic background used in the text.

We compare the printed arguments with their counterparts in the \hyperlink{kmformal}{guide to the formal proofs}.

\par\Needspace{8\baselineskip}\begingroup\setlength{\parskip}{0pt plus .4pt}\pdfbookmark[2]{Contents}{w01:contents}\setstretch{1}\tableofcontents\endgroup
\par

%
\partnote{Realizations and their obstructions}{A global object is not added to local data by terminology. It is a family satisfying every prescribed transition equation. The first task is to construct the space of such families and to keep its possible emptiness visible.}
\section{Views and coherent realizations}\label{w01:sec:views}
\subsection{The data of a view system}
Fix a small category \(\V\), or work in fixed universes so that the products below exist in the chosen ambient universe. A \emph{view} is an object of \(\V\). It can encode a resolution level, a coordinate presentation, or a context in which part of an object is visible. These interpretations are mathematical choices, not additional axioms.

\begin{definition}[View system]
A view system consists of sets \(F_v\) and maps
\[
 f^*:F_w\longrightarrow F_v\qquad(f:v\longrightarrow w)
\]
satisfying \((1_v)^*=\id\) and \((g\circ f)^*=f^*g^*\). Equivalently, it is a functor \(F:\V^{\mathrm{op}}\to\Set\).
\end{definition}
The direction matters. An arrow \(v\to w\) induces a restriction from the fiber at \(w\) to the fiber at \(v\). A restriction need not be invertible. A category with several arrows between two views can retain different routes between their descriptions. Replacing it by a preorder can lose those routes and the constraints they impose.

\begin{definition}[Strict Komorebi realization]
The ambient realization set is
\begin{equation}\label{w01:eq:ambient}
 \mathfrak K(F)=\Gamma(F)=
 \left\{x\in\prod_{v\in\Ob\V}F_v:
 f^*(x_w)=x_v\text{ for every }f:v\to w\right\}.
\end{equation}
A point of \(\mathfrak K(F)\) is a whole coherent family. Its value in view \(v\) is the evaluation \(\operatorname{ev}_v(x)=x_v\).
\end{definition}
The raw product contains all families, including inconsistent ones. Equation~\eqref{w01:eq:ambient} cuts out the exact families. No nonemptiness hypothesis is built into the definition.

\begin{theorem}[Joint determination and the universal property]\label{w01:KS01}
The evaluations jointly determine a realization. If a set \(T\) carries maps \(c_v:T\to F_v\) satisfying \(f^*c_w=c_v\), there is a unique map \(c:T\to\Gamma(F)\) satisfying \(\operatorname{ev}_v c=c_v\) for every view.
\end{theorem}
\begin{proof}
We first verify that the evaluation maps themselves form a compatible family. If $x\in\Gamma(F)$ and $f:v\to w$, the defining equation for $x$ gives
\[
 f^*(\operatorname{ev}_w x)=f^*(x_w)=x_v=\operatorname{ev}_v x.
\]
If $x,y\in\Gamma(F)$ have equal evaluations, then $x_v=y_v$ for every $v$. Equality of functions into a dependent product gives equality of their underlying families. Membership in $\Gamma(F)$ is a property of a family, not a further choice of coordinate. Thus $x=y$.

Now fix the compatible maps $c_v:T\to F_v$. For each $t\in T$ define a family by $x(t)_v=c_v(t)$. For every arrow,
\[
 f^*x(t)_w=f^*c_w(t)=c_v(t)=x(t)_v.
\]
This calculation verifies membership in $\Gamma(F)$, so the rule $c(t)=x(t)$ defines an actual function $c:T\to\Gamma(F)$. Evaluating it gives $\operatorname{ev}_vc(t)=c_v(t)$, as required.

To prove uniqueness, let $b:T\to\Gamma(F)$ be another such function. At every $t$ and $v$,
\[
 (b(t))_v=\operatorname{ev}_v b(t)=c_v(t)=\operatorname{ev}_v c(t).
\]
Joint determination first yields $b(t)=c(t)$, and function extensionality then yields $b=c$. Nothing in this argument assumes that $T$ or $\Gamma(F)$ is inhabited. For example, when $T$ is empty there is the unique empty function. When $T$ is inhabited, existence of the compatible family $(c_v)$ is already substantive data.
\end{proof}
\source{KS01}
Thus the strict construction is precisely the ordinary limit of the view diagram, with the usual limit interpretation in the sequential case~\cite{w01:stacks-limits}. This identifies its mathematical content and its universal property. It does not supply a universal view diagram for every possible mathematical question.

\plate{01_views}{The same realization is evaluated in several views. Compatibility is imposed along the arrows, not inferred from the fact that all displayed fibers exist. The ambient family belongs to the simultaneous solution set of the transition equations.}{fig:views}

\subsection{Maps of realizations}
Let \(\alpha:F\to G\) consist of maps \(\alpha_v:F_v\to G_v\) with
\[
 \alpha_v f_F^*=f_G^*\alpha_w.
\]
The induced map on realizations is \(\Gamma(\alpha)(x)_v=\alpha_v(x_v)\). The naturality square is exactly what is needed to show that the image family is coherent.

\begin{proposition}[Functorial transport]\label{w01:KS02}
These induced maps preserve identities and composition:
\[
 \Gamma(\id_F)=\id_{\Gamma(F)},\qquad
 \Gamma(\beta\alpha)=\Gamma(\beta)\Gamma(\alpha).
\]
\end{proposition}
\begin{proof}
Evaluate each side at an arbitrary view and apply the corresponding identity for the coordinate maps. Theorem~\ref{w01:KS01} then identifies the maps on the whole realization set.
\end{proof}
\source{KS02}
An arbitrary collection of fiber maps need not define a map on realizations. Its compatibility equations are part of the theorem, not a convention that can be omitted after a notation has been chosen.

\subsection{A global view and a useful warning}
\begin{proposition}[Terminal evaluation]\label{w01:KS03}
If \(t\) is terminal in \(\V\), evaluation induces an equivalence \(\Gamma(F)\simeq F_t\).
\end{proposition}
\begin{proof}
For \(a\in F_t\), take its restriction along the unique arrow \(v\to t\) at each view. Uniqueness of the arrow to \(t\), together with the functor laws, proves coherence. Evaluation at \(t\) recovers \(a\). Conversely, any coherent family is the restriction of its coordinate at \(t\).
\end{proof}
\source{KS03}
This proposition is both useful and diagnostic. If the supposedly reconstructed global object has already been placed in a terminal fiber, the limit recovers that fiber. The proposition does not prove that arbitrary partial data have a preimage there.

The category of elements \(\int_\V F\) and \(\Gamma(F)\) also have different roles. The former organizes individual appearances and their transitions. The latter selects coherent families across all views. We use the category of elements to describe the coherence conditions on families.

\chap{Partial data, gluing, and correspondence fibers}\label{w01:sec:glue}
\subsection{Prescribed views}
For \(U\subseteq\Ob\V\), use the full subcategory on \(U\). A partial section \(s\in\Gamma_U(F)\) satisfies all transition equations whose endpoints lie in \(U\). Define
\begin{equation}\label{w01:eq:extension}
 \Ext_U(s)=\{x\in\Gamma(F):x|_U=s\}.
\end{equation}
This fiber can be empty, a singleton, or much larger. A partial section is already coherent on its prescribed domain. A raw assignment that fails an internal transition equation is not a partial section of this kind.

Let \((U_i)_{i\in I}\) be full patches. A matching family consists of \(s_i\in\Gamma_{U_i}(F)\) with equal values on every overlap. The relevant covering condition is
\begin{equation}\label{w01:eq:transitioncover}
 \text{for every }f:v\to w,\quad
 \text{some }U_i\text{ contains both }v\text{ and }w.
\end{equation}
Identities imply that this condition also covers every object.

\begin{theorem}[Strict gluing]\label{w01:KS04}
Under \eqref{w01:eq:transitioncover}, restriction induces an equivalence
\[
 \Gamma(F)\simeq\Match(F,(U_i)).
\]
Every fixed matching family has a unique global glue.
\end{theorem}
\begin{proof}
\emph{Step 1: every coordinate can be selected.} Apply the cover condition to the identity arrow of $v$. It gives an index containing $v$. Choose one such index $i(v)$ and put
\[
 x_v=(s_{i(v)})_v.
\]
The choice is an existence construction. It is not an algorithm selecting patches in a preferred order. If $v\in U_j$, matching on the overlap $U_{i(v)}\cap U_j$ gives
\[
 x_v=(s_j)_v.                                                   \tag{*}
\]
In particular the value is independent of the selected index.

\emph{Step 2: the selected coordinates satisfy every arrow equation.} For $f:v\to w$, choose a single index $j$ with $v,w\in U_j$. Formula (*) applies to both endpoints. Since the patch is full, it contains this actual arrow, even when other arrows have the same endpoints. Coherence of $s_j$ gives
\[
 f^*x_w=f^*(s_j)_w=(s_j)_v=x_v.
\]
Thus $x\in\Gamma(F)$. Object coverage alone would not supply the common patch used in this step.

\emph{Step 3: assembly and restriction are inverse.} Formula (*) proves $x|_{U_j}=s_j$ for every $j$. Conversely, start with $y\in\Gamma(F)$ and assemble its restrictions. The resulting coordinate at $v$ is $y_v$, regardless of which containing patch is chosen. Joint determination gives the original $y$. These two identities are exactly the inverse identities for the displayed equivalence.

For uniqueness with a fixed matching family, any other glue has coordinate $(s_{i(v)})_v=x_v$ at every $v$, hence equals $x$. If the view category is empty, its product has one empty family and the same conclusion follows without making any choices.
\end{proof}
\source{KS04}
The proof explains why object coverage alone is insufficient. Coherence is an equation attached to an arrow, so existence of a glue must see that equation somewhere in the local data.

\begin{example}[An object cover with no glue]\label{w01:KS05}
Take two views \(0\to1\), Boolean fibers, and the identity restriction. The singleton patches cover all objects. A local value false at \(0\) and true at \(1\) agrees on the empty overlap, yet no global section realizes both values. A global family would have to assign the same Boolean to both views.
\end{example}
\source{KS05}
Object coverage does prove uniqueness of a possible glue. It does not prove its existence. This distinction persists when sets are replaced by objects with symmetries.

\subsection{Correspondences must also be coherent}
Suppose natural maps form a span \(F\xleftarrow{p}M\xrightarrow{q}G\), and fix \(a\in\Gamma(F)\), \(b\in\Gamma(G)\). At each view define the ordinary fiber
\[
 B_{a,b}(v)=\{m\in M_v:p_v(m)=a_v,\ q_v(m)=b_v\}.
\]
Naturality and coherence provide its restrictions. A global bridge is an element of
\[
 \mathfrak B(a,b)=\{z\in\Gamma(M):\Gamma(p)z=a,\ \Gamma(q)z=b\}.
\]

\begin{theorem}[Fiber and section compatibility]\label{w01:KS06}
There is a coordinate preserving equivalence
\[
 \Gamma(B_{a,b})\simeq\mathfrak B(a,b).
\]
Under a transition cover, matching local bridge sections glue to a unique global bridge with both prescribed projections unchanged.
\end{theorem}
\begin{proof}
We must first check that the displayed fibers really form a view system. Let $m\in B_{a,b}(w)$ and $f:v\to w$. Naturality of $p$ and coherence of $a$ give
\[
 p_v(f_M^*m)=f_F^*p_w(m)=f_F^*a_w=a_v.
\]
The same calculation with $q,b$ gives $q_v(f_M^*m)=b_v$. Therefore $f_M^*m$ belongs to $B_{a,b}(v)$. Identity and composition of these restricted maps are inherited from $M$, because equality in a subset is equality of its underlying elements.

Given $u\in\Gamma(B_{a,b})$, forget each fiber-membership condition and call the underlying family $z_v\in M_v$. Coherence of $u$ is precisely coherence of $z$, so $z\in\Gamma(M)$. The equations $p_vz_v=a_v$ hold at every coordinate. Joint determination in $\Gamma(F)$ yields $\Gamma(p)z=a$, and the equations for $q$ similarly yield $\Gamma(q)z=b$. Thus $z$ is a global bridge.

In the opposite direction, let $z\in\mathfrak B(a,b)$. Evaluate its two global projection equations at $v$. They show that $z_v$ belongs to $B_{a,b}(v)$, and its original coherence shows that these elements form a section of the fiber system. Forgetting and reattaching membership conditions preserves every coordinate, so the two constructions are inverse.

Finally apply strict gluing to this specific fiber system. The glued section retains its membership in every $B_{a,b}(v)$, which is why both prescribed projections survive gluing. Uniqueness is for the fixed matching bridge family. Different matching families for the same $(a,b)$ can still yield different global bridges.
\end{proof}
\source{KS06}
These are ordinary fibers. They do not retain comparison isomorphisms or automorphisms. Section~\ref{w01:sec:relative} constructs the appropriate groupoid version when this information matters.

\subsection{Locally inhabited does not mean globally inhabited}
\begin{example}[The loop with no coherent choice]\label{w01:KS07}
Let the view category have one object and automorphism group \(C_2\). Let its nonidentity arrow act on a set with two elements by swapping the elements. The fiber is nonempty and every transport is bijective. Nevertheless a global section would be a fixed point of the swap, and there is none.
\end{example}
\source{KS07}
The problem is not missing local elements or noninvertible transition maps. It is the absence of an element satisfying the loop equation. Inserting a point in each fiber does not certify a coherent selection of those points.

\begin{insight}
The strict theory already distinguishes three levels: possible local appearances, compatible partial descriptions, and an actual global realization. A correspondence must pass through the same levels. Local nonemptiness of its fibers is not a globalization theorem.
\end{insight}
%
\chap{The additive obstruction and the space of extensions}\label{w01:sec:obstruction}
The strict definition gives a system of equations. In an additive setting, that system has an actual differential, and the failure to extend prescribed data has a quotient valued obstruction.

\subsection{The compatibility differential}
Assume each fiber \(A_v\) is an abelian group and each restriction is additive. Set
\[
 E=\prod_v A_v,\qquad R=\prod_{f:v\to w}A_v,
 \qquad (\delta x)_f=f^*(x_w)-x_v.
\]
The group \(R\) retains an entry for every arrow. It is not silently identified with a cohomology group.

\begin{proposition}[Differential identities]\label{w01:KS08}
The map \(\delta:E\to R\) is additive, \(\Gamma(A)=\ker\delta\), and
\[
 (\delta x)_{1_v}=0,\qquad
 (\delta x)_{g\circ f}=f^*((\delta x)_g)+(\delta x)_f.
\]
\end{proposition}
\begin{proof}
Additivity follows coordinate by coordinate. Vanishing is exactly the defining coherence equation. For composition, add and subtract \(f^*x_w\):
\[
 f^*g^*x_z-x_v
 =f^*(g^*x_z-x_w)+(f^*x_w-x_v).
\]
The identity equation uses \((1_v)^*=\id\).
\end{proof}
\source{KS08}
This exact formula is more informative than a scalar error score. It specifies how defects transform and combine. Norms can be added later, but they do not replace the typed residual.

\subsection{The admissible corrections}
Fix \(U\subseteq\Ob\V\). Write \(p_U:E\to\prod_{v\in U}A_v\) for raw restriction. A correction preserving the prescribed values belongs to \(\ker p_U\). Its possible defects form the subgroup
\[
 B_U=\delta(\ker p_U)\le R.
\]
For a partial section \(s\), choose any raw extension \(\widetilde s\), for example zero off \(U\), and define
\begin{equation}\label{w01:eq:obstruction}
 Q_U=R/B_U,\qquad
 \mathfrak o_U(s)=[\delta\widetilde s]\in Q_U.
\end{equation}
If another raw extension is chosen, their difference vanishes on \(U\), so its differential belongs to \(B_U\). Thus the class is independent of the lift.

\begin{theorem}[Extension criterion]\label{w01:KS09}
For every coherent partial section,
\[
 \mathfrak o_U(s)=0\quad\Longleftrightarrow\quad\Ext_U(s)\ne\varnothing.
\]
\end{theorem}
\begin{proof}
Let $\pi_U:R\to R/B_U$ be the quotient homomorphism. By the definition of a quotient by a subgroup,
\[
 \pi_U(r)=0\quad\Longleftrightarrow\quad r\in B_U.
\]
Here $B_U$ is the \emph{image} of $\ker p_U$ under $\delta$. Consequently membership of $\delta\widetilde s$ means the existence of a specific $h\in E$ satisfying both $p_Uh=0$ and $\delta h=\delta\widetilde s$. The subgroup need not be closed in any topology. No topology has been introduced.

If such $h$ exists, set $x=\widetilde s-h$. Additivity gives the two equations separately:
\[
 \delta x=\delta\widetilde s-\delta h=0,
 \qquad p_Ux=p_U\widetilde s-p_Uh=s.
\]
The first equation puts $x$ in $\Gamma(A)$, and the second puts that coherent family in $\Ext_U(s)$.

Conversely, take $x\in\Ext_U(s)$ and set $h=\widetilde s-x$. Since both raw families restrict to $s$, one has $p_Uh=0$. Since $\delta x=0$, one has $\delta h=\delta\widetilde s$. This witnesses $\delta\widetilde s\in B_U$, hence vanishing of its quotient class.

The proof is independent of the selected raw lift. Indeed, if $\widetilde s'$ is another lift, $k=\widetilde s'-\widetilde s$ lies in $\ker p_U$, and
\[
 \delta\widetilde s'-\delta\widetilde s=\delta k\in B_U.
\]
Thus the two quotient classes agree before either feasibility direction is invoked. A raw lift always exists in this additive model by using zero outside $U$. Constructing a raw lift does not solve the coherence equations.
\end{proof}
\source{KS09}

%
\begin{workednote}{Compute the class using two different lifts}
Return to the two instruments. Prescribe \((a,b)=(7,4)\) and leave the state free. Dropping the identity arrows, the residual of a trial state is \((x+y-7,x-y-4)\). The trial states \((0,0)\) and \((5,2)\) give \((-7,-4)\) and \((0,-1)\). Their difference up to sign is \((7,3)\), which the free state \((5,2)\) can produce. They represent the same class. Taking the difference of the two residual coordinates modulo two gives \(1\) for either lift, so this class cannot vanish.
\end{workednote}

The quotient is constructed before the solvability test. The theorem therefore does not define obstruction circularly by saying that it vanishes when a solution exists. It also does not give a decision procedure for membership in an arbitrary subgroup of an infinite product.

\plate{02_extension}{The raw family is repaired only along directions invisible on the prescribed views. The obstruction records whether its defect lies in the image of those admissible directions. Once an extension exists, a different kernel measures the remaining freedom.}{fig:extension}

\subsection{Existence is not uniqueness}
Define the ambiguity group
\[
 H_U=\ker\delta\cap\ker p_U.
\]
It consists of coherent changes that are invisible on the prescribed domain.

\begin{theorem}[Classification of a nonempty extension fiber]\label{w01:KS10}
If \(x_0\in\Ext_U(s)\), translation gives an equivalence
\[
 H_U\simeq\Ext_U(s),\qquad h\longmapsto x_0+h.
\]
Consequently the extension is unique exactly when \(\mathfrak o_U(s)=0\) and \(H_U=0\).
\end{theorem}
\begin{proof}
Define $\Theta:H_U\to\Ext_U(s)$ by $\Theta(h)=x_0+h$. It lands in the extension set because
\[
 \delta(x_0+h)=\delta x_0+\delta h=0,
 \qquad p_U(x_0+h)=s+0=s.
\]
Define $\Psi:\Ext_U(s)\to H_U$ by $\Psi(x)=x-x_0$. Its differential is zero, and its restriction is $s-s=0$, so the claimed target is correct. The formulas give
\[
 \Psi\Theta(h)=x_0+h-x_0=h,\qquad
 \Theta\Psi(x)=x_0+(x-x_0)=x.
\]
This proves the equivalence rather than only a comparison of cardinalities.

If $H_U=\{0\}$, the parameter of every extension is zero, so every extension equals $x_0$. Conversely, if $x_0$ is the only extension, then for any $h\in H_U$ the equality $x_0+h=x_0$ forces $h=0$ by cancellation. Combining this observation with the existence criterion proves the stated necessary and sufficient condition for a unique extension.

The choice of $x_0$ only supplies an origin for the parameters. If $x_1=x_0+h_1$ is used instead, the parameter of $x$ changes from $x-x_0$ to $x-x_1=(x-x_0)-h_1$. The affine set of answers itself has not changed.
\end{proof}
\source{KS10}
An extension fiber is therefore an affine copy, or torsor, of the invisible coherent group. Selecting one solution gives coordinates on the fiber. Without a selected solution, the affine structure does not designate an origin.

\begin{example}[Parity and an independent ambiguity]
For two views with \(f^*(m)=2m\) on \(\Z\), a prescribed value \(k\) at the coarse view extends exactly when \(k\) is even. The extension is \((k,k/2)\) and is unique. In particular \(1\) is obstructed and \(2\) extends nontrivially. The parity statement is an instance of Theorem~\ref{w01:KS09}. If a separate, disconnected integer view is added and left unprescribed, every extendable seed has infinitely many completions. This last variant is a direct application of Theorem~\ref{w01:KS10}, not a claim that the parity obstruction has changed.
\end{example}
\source{KS11}

\subsection{The exact sequence behind the criterion}
The additive structures make restriction a homomorphism
\(r_U:\Gamma(A)\to\Gamma_U(A)\). Using the zero extension, or lift independence, \(\mathfrak o_U\) is also a homomorphism.

\begin{proposition}[Exactness at partial sections]\label{w01:KS12}
The sequence
\[
 \Gamma(A)\xrightarrow{r_U}\Gamma_U(A)
 \xrightarrow{\mathfrak o_U}Q_U
\]
is exact at \(\Gamma_U(A)\). Thus \(\ker\mathfrak o_U=\im r_U\), and restriction is onto precisely when \(\mathfrak o_U\) is the zero map.
\end{proposition}
\begin{proof}
First verify that $\mathfrak o_U$ is a homomorphism, since exactness is being asserted in an additive setting. Given $s,t\in\Gamma_U(A)$, choose raw lifts $\widetilde s,\widetilde t$. Their sum lifts $s+t$. Lift independence and additivity imply
\[
 \mathfrak o_U(s+t)
 =[\delta(\widetilde s+\widetilde t)]
 =[\delta\widetilde s]+[\delta\widetilde t]
 =\mathfrak o_U(s)+\mathfrak o_U(t).
\]
The zero lift gives $\mathfrak o_U(0)=0$. Restriction $r_U$ is a homomorphism because addition of global sections is coordinatewise.

If $s=r_Ux$ for a global section $x$, use $x$ itself as a raw lift. Its differential vanishes, so $\mathfrak o_U(s)=0$. This proves $\im r_U\subseteq\ker\mathfrak o_U$. If $s\in\ker\mathfrak o_U$, the extension criterion constructs a global $x$ restricting to $s$, proving the reverse inclusion.

Finally, $r_U$ is surjective exactly when its image is all of $\Gamma_U(A)$. By the equality just proved, this is equivalent to every partial section having zero obstruction, which says that $\mathfrak o_U$ is the zero homomorphism. Nothing here claims that its image is all of $Q_U$.
\end{proof}
\source{KS12}
No surjectivity onto the entire residual quotient is asserted. The residual group contains many entries that need not arise as the differential of a partial lift.

\subsection{Extension in stages}
For \(U\subseteq W\subseteq\Ob\V\), an extension first to \(W\) and then globally must retain the intermediate choice. There is an explicit equivalence
\begin{equation}\label{w01:eq:stages}
 \Ext_U(s)\simeq
 \coprod_{\substack{t\in\Gamma_W(A)\\t|_U=s}}\Ext_W(t).
\end{equation}
It sends a global extension to its restriction to \(W\), together with itself as an extension of that restriction. The inverse forgets the intermediate coordinate. These operations are inverse because the required intermediate coordinate of a global section is its actual restriction. A coherent intermediate choice can still be obstructed, even when a different intermediate choice completes. Equation~\eqref{w01:eq:stages} is why extension by stages is a dependent sum rather than a statement that every branch succeeds.
\source{KS13}

\chap{Protected correction as a general principle}\label{w01:sec:protected}
The additive extension theorem is a particular instance of a useful general construction. Let \(E,R,S\) be abelian groups, with additive maps \(d:E\to R\) and \(p:E\to S\). The residual \(d\) measures compatibility, and \(p\) specifies the information that repair must preserve.

\begin{theorem}[Semantics preserving correction]\label{w01:KS14}
For \(x\in E\), the following conditions are equivalent:
\[
\begin{aligned}
 &[dx]=0\text{ in }R/d(\ker p),\\
 &\exists h\in E:\ p(h)=0,\quad d(h)=d(x),\\
 &\exists y\in E:\ d(y)=0,\quad p(y)=p(x).
\end{aligned}
\]
The class of \(dx\) is unchanged when an admissible correction is subtracted from \(x\).
\end{theorem}
\begin{proof}
The image $d(\ker p)$ is a subgroup of $R$. The defining property of the quotient says
\[
 [dx]=0\quad\Longleftrightarrow\quad
 dx\in d(\ker p)
 \quad\Longleftrightarrow\quad
 \exists h\in E:\ ph=0,\ dh=dx.
\]
This is the first equivalence with its witness made explicit.

For the second, a permitted $h$ gives $y=x-h$. Then
\[
 dy=dx-dh=0,\qquad py=px-ph=px.
\]
Conversely an exact $y$ with $py=px$ gives $h=x-y$, which satisfies $ph=0$ and $dh=dx$. The two witness transformations are inverse: subtracting $h$ from $x$ and then subtracting that answer from $x$ recovers $h$, and conversely.

To verify invariance, fix any $h$ with $ph=0$. Then $d(x-h)=dx-dh$, and $dh$ lies in the subgroup divided out. Therefore $[d(x-h)]=[dx]$. This does not assert that the residual itself is unchanged. It asserts that permitted changes can alter the residual only within its already correctable coset.
\end{proof}
\source{KS14}

%
\begin{workednote}{Which reading may change?}
Take \(d(x,y)=x-y\) on \(\mathbb Z^2\) and start at \((5,2)\). If \(p(x,y)=x\), the correction \(h=(0,-3)\) is allowed and subtracting it gives \((5,5)\). If \(p(x,y)=x+y\), every allowed correction has the form \((t,-t)\) and defect \(2t\). None has the required defect \(3\). We have kept the same starting state and the same equation. The protected quantity alone decides whether the repair is possible.
\end{workednote}

Here \emph{semantics} means the declared mathematical observable \(p\). It is not an assertion that one homomorphism captures every meaning of every object. In a tower, \(p\) might preserve a seed operator and every new output component. In a graph, it might preserve designated vertex values. Different choices give different problems.

\begin{proposition}[A certificate of impossibility]\label{w01:KS15}
Let \(L:R\to D\) be additive. If \(L\) vanishes on \(d(\ker p)\) but \(L(dx)\ne0\), no exact \(y\) can preserve \(p(x)\).
\end{proposition}
\begin{proof}
Suppose, for contradiction, that $dy=0$ and $py=px$. Then $h=x-y$ satisfies $ph=0$ and $dh=dx$. By the annihilation hypothesis,
\[
 L(dx)=L(dh)=0,
\]
contrary to the assumed nonzero value. This already proves impossibility directly.

Equivalently, if $r-r'\in d(\ker p)$, then $L(r-r')=0$, so $L(r)=L(r')$. Hence $\overline L([r])=L(r)$ is a well-defined homomorphism on $R/d(\ker p)$. Its value on $[dx]$ is nonzero. This supplies the quotient interpretation of the same contradiction, without assuming that every nonzero quotient class can be detected by a map into one fixed preferred coefficient group.
\end{proof}
\source{KS15}
This is often the most economical negative proof. One need not classify every possible correction. It is enough to find an invariant annihilating all admissible corrections but not the observed defect.

\subsection{Why unrestricted cancellation is empty information}
If every correction is permitted, taking \(h=x\) leaves the exact candidate zero. Thus \(\exists h:d(x-h)=0\) is automatic. It says nothing about recovering an object of interest. A repair theorem becomes informative only when it preserves something, is quantitatively controlled, or satisfies a comparison property that excludes arbitrary replacement.

\begin{example}[A rigid obstruction]
Take \(E=R=S=\Z\), \(d=p=\id\), and \(x=1\). The only admissible correction is zero, while the residual is nonzero. Hence there is no exact answer preserving the observed value. This is not a failure of the formalism. It is the correct certificate for an incompatible demand.
\end{example}

\subsection{What an obstruction does not yet provide}
An algebraic quotient does not automatically carry a useful norm. A zero infimum of distances to its boundary subgroup does not imply membership unless closure is controlled. Nor does vanishing supply a preferred correction when \(\ker d\cap\ker p\) is nontrivial. We study ambiguity by algebraic methods and through groupoids. Closed range and condition numbers enter the analytic theory.

\begin{insight}
A repair problem is not determined by its defect alone. It is determined by the defect \emph{and} the admissible changes. Keeping the pair \((d,p)\) explicit prevents a successful cancellation from being mistaken for a successful reconstruction.
\end{insight}
\begingroup\setstretch{1.00}\setlength{\parskip}{3.3pt plus .4pt minus .5pt}%
\chap{Changing what is prescribed}\label{w01:sec:prescription}
The observable is part of a realization problem, not an annotation added after it has been solved. Prescribing more views can remove ambiguity, but it can also exclude every completion. This section follows both effects through the actual obstruction groups. It then works through a three-view model in which an initially harmless choice creates a genuine dead end.

\subsection{Three maps that must not be confused}
Keep the additive view system of Section~\ref{w01:sec:obstruction}. For a prescribed domain \(U\), there are three distinct maps:
\[
 p_U:E\longrightarrow\prod_{u\in U}A_u,\qquad
 r_U:\Gamma(A)\longrightarrow\Gamma_U(A),\qquad
 \mathfrak o_U:\Gamma_U(A)\longrightarrow Q_U.
\]
The first restricts a raw family, whether or not it is coherent. The second restricts a global coherent family. The third detects whether an already coherent partial family has a global completion. Their domains are different. In particular, surjectivity of the raw coordinate projection does not imply surjectivity of \(r_U\).

The obstruction group is \(Q_U=R/B_U\), where \(B_U=\delta(\ker p_U)\). The ambiguity group is \(H_U=\ker\delta\cap\ker p_U\). Both depend on what has been fixed. Enlarging the prescription reduces the permitted correction space and the invisible exact space at the same time.

\subsection{Forgetting a prescription gives a quotient map}
Let \(U\subseteq W\). Then
\[
 \ker p_W\subseteq\ker p_U,\qquad B_W\subseteq B_U,
 \qquad H_W\subseteq H_U.
\]
A correction invisible on all of \(W\) is certainly invisible on \(U\). The direction of the quotient map is consequently
\[
 \pi_{W,U}:Q_W\longrightarrow Q_U,\qquad
 [r]_{B_W}\longmapsto[r]_{B_U}.
\]
The larger prescribed domain appears in the source. More protection means a smaller subgroup is divided out, so more obstruction information can remain.

\begin{theorem}[Functorial forgetting of protected views]\label{w01:KS59}
The homomorphism \(\pi_{W,U}\) is well defined and surjective. For \(U\subseteq W\subseteq Z\), it satisfies
\[
 \pi_{U,U}=I,\qquad \pi_{W,U}\pi_{Z,W}=\pi_{Z,U}.
\]
For every \(s\in\Gamma_W(A)\),
\begin{equation}\label{w01:eq:prescribed-naturality}
 \pi_{W,U}\mathfrak o_W(s)=\mathfrak o_U(s|_U).
\end{equation}
In particular an obstructed restriction remains obstructed when more compatible prescribed data are retained. A successful extension on the larger prescribed domain gives a successful extension of its restriction.
\end{theorem}
\begin{proof}
If \(r-r'\in B_W\), then \(r-r'\in B_U\), proving well-definedness. Every class modulo \(B_U\) has a representative \(r\), and the class of that same representative modulo \(B_W\) maps to it. This proves surjectivity. Identity and composition follow by applying the formulas to a representative.

Choose a raw extension \(\widetilde s\) of the partial section on \(W\). It is also a raw extension of \(s|_U\). Lift independence of the two extension obstructions therefore identifies both sides of \eqref{w01:eq:prescribed-naturality} with the class of \(\delta\widetilde s\) modulo \(B_U\). A homomorphism sends zero to zero. Thus nonvanishing on the smaller domain rules out vanishing on the larger one, while vanishing on the larger domain implies vanishing after restriction.
\end{proof}
\source{KS59}
The converse implication does not hold. The quotient map can annihilate the obstruction created by a newly fixed value. Surjectivity of \(\pi_{W,U}\) is also not a theorem that arbitrary larger partial sections extend. It is a statement about representatives in two obstruction groups, not about the image of restriction from global objects.

\subsection{An initially free parameter can become an obstruction}
Consider the chain of views \(0\to1\to2\), with fiber \(\Z^2\) at each view. Write the maps in the direction in which data are restricted:
\[
 \rho_{0,1}(a,b)=(a,0),\qquad
 \rho_{1,2}(a,b)=(a,2b),\qquad
 \rho_{0,2}(a,b)=(a,0).
\]
The composite identity \(\rho_{0,1}\rho_{1,2}=\rho_{0,2}\) is literal. A global family is exactly
\begin{equation}\label{w01:eq:branch-family}
 x_0=(k,0),\qquad x_1=(k,2n),\qquad x_2=(k,n),
 \qquad k,n\in\Z.
\end{equation}
Indeed the first coordinate must agree at every view. The second coordinate at view zero is forced to vanish, and the second coordinate at view one must be twice the second coordinate at view two. These conditions also suffice.

First prescribe only \(U=\{0\}\), with seed \((k,0)\). Every integer \(n\) in \eqref{w01:eq:branch-family} gives a completion. Now prescribe \(W=\{0,1\}\), with values \((k,0)\) and \((k,m)\). This is a coherent partial section for every integer \(m\), because \(\rho_{0,1}\) forgets its second coordinate. Global extendability is a stronger requirement: \(m\) must be even.

\begin{proposition}[A coherent branch can be a dead end]\label{w01:KS60}
Every initial seed \((k,0)\) in this model has a completion set in bijection with \(\Z\). A fixed intermediate value \((k,m)\) extends precisely when \(m\in2\Z\), and then has a unique completion. In particular the nonzero initial seed \((7,0)\) extends, while the coherent intermediate choice \((7,1)\) does not.
\end{proposition}
\begin{proof}
Equation~\eqref{w01:eq:branch-family} supplies a completion for each \(n\), and the second coordinate of \(x_2\) recovers the parameter. Fixing the intermediate value imposes \(2n=m\). This equation has no integer solution for odd \(m\), and exactly one for even \(m\). Taking \(k=7\) and \(m=1\) proves the final assertion.
\end{proof}
\source{KS60}
The invisible coherent changes for the initial prescription are
\[
 ((0,0),(0,2n),(0,n)),\qquad n\in\Z.
\]
Thus \(H_U\simeq\Z\). Requiring invisibility also at view one forces \(2n=0\), hence \(n=0\), so \(H_W=0\). More observation removes all ambiguity in the successful branches. It does not turn the unsuccessful branches into solutions.

\plate{19_branches}{Every displayed middle value is internally coherent with the initial seed seven. Only even middle values lift to the last view. The initial problem has many global answers, but choosing an odd middle value destroys extendability. The arrows show actual integer preimages, not a probabilistic search policy.}{fig:branches}

\subsection{Why the extension space is a dependent sum}
Let \(s\) be the initial partial section. The stage theorem gives
\[
 \Ext_U(s)\simeq
 \coprod_{\substack{t\in\Gamma_W(A)\\t|_U=s}}\Ext_W(t).
\]
In the present example the index \(t\) is the integer \(m\). The summand is empty for odd \(m\) and a singleton for even \(m\). Taking their disjoint union gives one integer's worth of completions again. No contradiction appears between many initial completions and unique completion after a successful intermediate choice.

This formula also explains a logical error in greedy reconstruction. The fact that some branch extends does not justify replacing the existential choice by an arbitrary coherent branch. A method that fixes an intermediate value must either retain the remaining extension obligation or supply a rule proved to preserve extendability. Coherence on the current patch alone provides no such guarantee.

For an increasing sequence of prescribed domains, the same warning applies repeatedly. The finite stage formula keeps each intermediate choice explicit. It does not by itself manufacture one compatible infinite sequence of choices. Proposition~\ref{w01:KS58} supplies an existence criterion for towers of nonempty finite sets.

\clearpage
\subsection{Changing the coefficients changes both questions}
The equations behind the example can be read over a general abelian coefficient group \(T\). With the initial first coordinate fixed, the possible completions are parametrized by \(n\in T\). Prescribing the middle value \(m\) gives the equation \(2n=m\). Direct substitution therefore gives
\[
 \text{feasible middle values}=2T,\qquad
 \text{ambiguity after prescribing the middle}=\ker(2:T\to T).
\]
This calculation specializes as follows.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Coefficient group & Which middle values extend? & Completions of an extendable value\\
\midrule
\(\Z\) & Even integers & One\\
\(\Q\) & Every rational & One\\
\(\mathbb F_2\) & Only zero & Two\\
\(\mathbb F_3\) & Every element & One\\
\bottomrule
\end{tabular}
\end{center}
The integer instance is the example above. The other rows are worked coefficient calculations from the same two equations. In characteristic two, stronger prescription does not eliminate the hidden parameter because doubling annihilates it. Over the rationals it creates no parity obstruction because doubling is invertible.

A solver that changes the coefficient domain while leaving its user-facing description untouched changes the mathematical problem. The rational answer \(1/2\) is not an integral completion of the odd middle value one. Conversely, a failure over \(\Z\) is not evidence of a failure over \(\Q\). The coefficient structure belongs beside the views, restrictions, and preserved values in the problem specification.

\begin{insight}
More information can reduce the set of answers without making the problem easier. The obstruction quotient records which new demands become impossible, while the ambiguity kernel records which freedom survives the demands that can be met.
\end{insight}
\FloatBarrier\endgroup
%
\partnote{Resolution, repair, and retained detail}{Resolution gives a concrete family of views. Its compatibility differential connects exact maps, protected information, and residual coordinates. Recovering every finite coordinate is then separated from convergence in a chosen norm.}
\section{Resolution towers and exact transport}\label{w01:sec:towers}
\subsection{The sequential model}
A tower in a category \(\mathcal C\) is a sequence
\[
 \cdots\xrightarrow{\rho_2}X_2\xrightarrow{\rho_1}X_1
 \xrightarrow{\rho_0}X_0.
\]
For sets, a point is a sequence \(x_n\in X_n\) with \(\rho_n(x_{n+1})=x_n\). Composite restrictions turn the tower into a view system on \(\N\), with an arrow \(i\to j\) when \(i\le j\). Its section space is the same coherent point type, with the same coordinates.

A candidate transport from \(X\) to \(Y\) consists of maps \(f_n:X_n\to Y_n\). It is exact when
\begin{equation}\label{w01:eq:exacttower}
 \rho^Y_n f_{n+1}=f_n\rho^X_n\quad\text{for all }n.
\end{equation}

\begin{proposition}[The exact tower category]\label{w01:KS16}
Identity maps and composites of exact transports are exact. An exact transport induces a map of coherent point spaces by \(x\mapsto(f_nx_n)_n\), preserving identities and composition.
\end{proposition}
\begin{proof}
For two exact transports, substitute \(\rho^Z_ng_{n+1}=g_n\rho^Y_n\) and \(\rho^Y_nf_{n+1}=f_n\rho^X_n\) into the composite square. For a coherent point,
\[
 \rho^Y_n f_{n+1}x_{n+1}
 =f_n\rho^X_nx_{n+1}=f_nx_n.
\]
Identity, associativity, and composition on points are checked coordinatewise.
\end{proof}
\source{KS16}
This is a category on a fixed schedule. A full procategory allows additional reindexing and equivalence relations on maps. Those constructions must be supplied rather than identified with the fixed schedule by terminology.

\subsection{The actual residual of a transport}
Assume \(\mathcal C\) is preadditive, so differences of maps make sense. The tower differential is
\[
 (\partial f)_n=\rho^Y_nf_{n+1}-f_n\rho^X_n.
\]
Its target has components \(\Hom(X_{n+1},Y_n)\), not \(\Hom(X_n,Y_n)\).

\begin{proposition}[The transport Leibniz identity]\label{w01:KS17}
For composable candidates,
\[
 \partial(gf)_n=(\partial g)_nf_{n+1}+g_n(\partial f)_n.
\]
In particular exactness is equivalent to vanishing of the differential.
\end{proposition}
\begin{proof}
Expand the right side. The terms \(-g_n\rho^Y_nf_{n+1}\) and \(+g_n\rho^Y_nf_{n+1}\) cancel, leaving \(\rho^Z_ng_{n+1}f_{n+1}-g_nf_n\rho^X_n\). This is the differential of the composite. The exactness statement is \eqref{w01:eq:exacttower}.
\end{proof}
\source{KS17}
There is no additional mixed defect term in this identity. Such a term would require a different definition of the defect or a different expansion. Typed cancellation is a useful safeguard against importing an attractive but incorrect error formula.

\subsection{Cofinal views preserve points, not every measurement}
Let \(\phi:\N\to\N\) be monotone and unbounded. The sampled tower uses levels \(X_{\phi(n)}\) and their composite restrictions.

\begin{theorem}[Cofinal reconstruction of points]\label{w01:KS18}
Sampling induces an equivalence between the coherent points of \(X\) and of its sampled tower.
\end{theorem}
\begin{proof}
Write $\rho_{i,j}:X_j\to X_i$ for the composite restriction when $i\le j$, with $\rho_{i,i}=I$. These maps satisfy $\rho_{i,j}\rho_{j,k}=\rho_{i,k}$. A coherent sampled point obeys
\[
 \rho_{\phi(n),\phi(m)}y_m=y_n\qquad(n\le m),
\]
by iterating its adjacent coherence equations.

For each $k$, unboundedness gives an index $n$ with $k\le\phi(n)$. Set $x_k=\rho_{k,\phi(n)}y_n$. If $m$ is another permissible index, choose $\ell\ge n,m$. Monotonicity permits both composite restrictions, and sampled coherence gives
\[
 \rho_{k,\phi(n)}y_n
 =\rho_{k,\phi(n)}\rho_{\phi(n),\phi(\ell)}y_\ell
 =\rho_{k,\phi(\ell)}y_\ell
 =\rho_{k,\phi(m)}y_m.
\]
Thus $x_k$ is independent of the choice, including when the schedule repeats a level.

For the adjacent equation at $k$, choose one $n$ with $k+1\le\phi(n)$. Then
\[
 \rho_{k,k+1}x_{k+1}
 =\rho_{k,k+1}\rho_{k+1,\phi(n)}y_n
 =\rho_{k,\phi(n)}y_n=x_k.
\]
The recovered family is therefore a point of the original tower.

Sampling a full point and recovering its $k$th coordinate gives $\rho_{k,\phi(n)}x_{\phi(n)}=x_k$ by its original coherence. Recovering a sampled point and evaluating at $k=\phi(n)$ allows the index $n$ itself, giving $\rho_{\phi(n),\phi(n)}y_n=y_n$. These are both inverse identities. No surjectivity of the bonding maps or of the point evaluations was used.
\end{proof}
\source{KS18}
This theorem is about exact coherent points. Raw residual size is a different quantity. On identity scalar towers, \(f_n=(-1)^n\) has nonzero fine differences, but its even subsequence is constant. The coarse residual vanishes because adjacent fine defects cancel. A cofinal equivalence of limits does not imply equality of residual norms or an absence of aliasing in uncorrected data.

\plate{03_tower}{Exact transport commutes with every adjacent restriction. A cofinal subsequence retains coherent points, but a raw defect can cancel during coarsening. The retained coarse value alone need not record the omitted fine discrepancy.}{fig:tower}

%
\chap{Finite observations and realized transformations}\label{w01:sec:observation}
The point-space construction has a converse question. Given a function between coherent realization spaces, can it be represented by compatible maps between finite views? The answer is not automatically yes. This section constructs the relevant category of reindexed maps and identifies its realized functions under an explicit observability hypothesis. Here a finite view means a view at a finite resolution level. Its set of possible values need not be finite.

\subsection{An output level may require a finer input level}
Let \(X\) and \(Y\) be sequential set-valued resolutions. Write \(\rho^X_{i,j}:X_j\to X_i\) for composite restriction. A reindexed transport consists of a monotone schedule \(\phi:\N\to\N\) and maps
\[
 f_n:X_{\phi(n)}\longrightarrow Y_n
\]
satisfying, for \(i\le j\),
\begin{equation}\label{w01:eq:scheduled-naturality}
 \rho^Y_{i,j}f_j=f_i\rho^X_{\phi(i),\phi(j)}.
\end{equation}
The schedule records how much input is used for each output level. Monotonicity means that asking for more output never forces the representation to discard input already available. It does not require strict growth, a bounded look-ahead, or an efficiency estimate.

The realized map is
\[
 |f|:\operatorname{Point}(X)\to\operatorname{Point}(Y),\qquad
 |f|(x)_n=f_n(x_{\phi(n)}).
\]
Equation~\eqref{w01:eq:scheduled-naturality} proves that this is a coherent output. A second transport \(g_n:Y_{\psi(n)}\to Z_n\) composes with \(f\) using schedule \(\phi\circ\psi\) and coordinate map \(g_n f_{\psi(n)}\). The order of the schedules is fixed by the types, not by the order in which their letters are written in prose.

\subsection{Equality is witnessed at finite stages}
Two different schedules can represent the same transformation. To compare \((\phi,f)\) and \((\psi,g)\), require that for every output level \(n\) there be a finite level \(k\ge\phi(n),\psi(n)\) with
\begin{equation}\label{w01:eq:eventual-equality}
 f_n\rho^X_{\phi(n),k}=g_n\rho^X_{\psi(n),k}
 \quad\text{as functions on all of }X_k.
\end{equation}
Call this eventual equality. The witnessing \(k\) may depend on \(n\). Equality is required on the whole finite-level fiber, not only on states that happen to extend globally.

\begin{theorem}[The eventual transport category]\label{w01:KS61}
Eventual equality is an equivalence relation and is preserved by composition. Its quotient therefore gives a category of resolutions and eventual transports. Realization descends to a functor into sets, preserving identities and composition.
\end{theorem}
\begin{proof}
A finite-stage equality remains true after moving to a later stage. Indeed, if it holds on $X_k$ and $\ell\ge k$, precompose both sides with $\rho^X_{k,\ell}$ and use the composite-restriction laws. Reflexivity uses $k=\phi(n)$, symmetry reverses the equality, and transitivity moves two witnesses to their maximum. The shared middle presentation then cancels as a literal function on that common fiber. This proves an equivalence relation without referring to global points.

We check compatibility with composition with all indices displayed. Write $f,f'$ with schedules $\phi,\phi'$ and $g,g'$ with schedules $\psi,\psi'$. Fix an output level $n$. Choose $j\ge\psi(n),\psi'(n)$ with
\[
 g_n\rho^Y_{\psi(n),j}=g'_n\rho^Y_{\psi'(n),j}.
\]
Next choose $k\ge\phi(j),\phi'(j)$ with
\[
 f_j\rho^X_{\phi(j),k}=f'_j\rho^X_{\phi'(j),k}.
\]
Monotonicity implies that $k$ is also at least both composite input levels. Applying the naturality equations and then the two witness equations gives
\[
\begin{aligned}
 g_nf_{\psi(n)}\rho^X_{\phi(\psi(n)),k}
 &=g_n\rho^Y_{\psi(n),j}f_j\rho^X_{\phi(j),k}\\
 &=g'_n\rho^Y_{\psi'(n),j}f_j\rho^X_{\phi(j),k}\\
 &=g'_n\rho^Y_{\psi'(n),j}f'_j\rho^X_{\phi'(j),k}\\
 &=g'_nf'_{\psi'(n)}\rho^X_{\phi'(\psi'(n)),k}.
\end{aligned}
\]
This is the required equality on every element of $X_k$. Thus composition descends to classes. The representative composition is associative because function composition and schedule composition are associative. The schedule $n\mapsto n$ with identity coordinate maps gives both identity laws. Hence the quotient has the claimed category structure.

Finally, evaluate a witness equation at the $k$th coordinate of a coherent point $x$. Its two restricted arguments become $x_{\phi(n)}$ and $x_{\psi(n)}$, proving equality of the realized outputs. Thus realization is well defined on the quotient. For a composite, direct evaluation gives
\[
 |g\circ f|(x)_n=g_n\bigl(f_{\psi(n)}(x_{\phi(\psi(n))})\bigr)
 =(|g|(|f|(x)))_n.
\]
The identity law is equally coordinatewise. Joint determination of output points proves the functor laws.
\end{proof}
\source{KS61}
This is an actual quotient category in the sources. No identification with the full procategory of an arbitrary base category is needed or claimed. The objects here are sequential set-valued resolutions, and the equivalence relation is the finite-stage relation just defined.

\subsection{When global behavior determines the finite presentation}
Say that \(X\) has surjective point projections when
\[
 \forall k\quad \operatorname{ev}_k:\operatorname{Point}(X)\to X_k
 \quad\text{is onto}.
\]
This means that every finite input state really occurs in some coherent global input. It is stronger than nonemptiness of the global space.

\begin{theorem}[Faithfulness on an observable source]\label{w01:KS62}
If \(X\) has surjective point projections, two reindexed maps out of \(X\) are eventually equal exactly when they induce the same realized function. Surjective adjacent bonding maps are a sufficient condition for surjective point projections.
\end{theorem}
\begin{proof}
Realized equality follows from eventual equality by the preceding theorem, so only its converse remains. Suppose \(|f|=|g|\). Fix the output level \(n\), and let \(k=\max\{\phi(n),\psi(n)\}\). To prove equality of two maps defined on \(X_k\), fix an arbitrary element \(a\in X_k\). The assumed surjectivity of \(\operatorname{ev}_k\) supplies a coherent point \(x\) with \(x_k=a\). Equality of the two realized maps gives equality of their output coordinates:
\[
 f_n(x_{\phi(n)})=g_n(x_{\psi(n)}).
\]
Coherence of \(x\) rewrites this as
\[
 f_n\bigl(\rho^X_{\phi(n),k}(a)\bigr)
 =g_n\bigl(\rho^X_{\psi(n),k}(a)\bigr).
\]
The index \(k\) was selected before \(a\), so this is one common finite-stage equality for \emph{all} elements of \(X_k\). It is exactly the witness required by eventual equality at output \(n\). Repeating for each \(n\) proves faithfulness.

For the sufficient condition on bonding maps, fix \(k\) and \(a\in X_k\). Define coordinates below \(k\) by restriction of \(a\). At each later stage use surjectivity of the adjacent bonding map to choose a preimage of the coordinate already chosen. Recursion with classical choice constructs the upper tail. Adjacent equations hold by construction, and induction on the interval length gives every composite equation. This produces a point evaluating to \(a\). If a fiber is empty, the statement that each of its elements lifts is vacuous, as required by surjectivity onto that fiber. Without the projection-surjectivity assumption, equality on realizable inputs alone need not identify finite maps on values that never occur in a global point.
\end{proof}
\source{KS62}
The hypothesis is sufficient, not presented as a characterization of every source on which faithfulness happens to hold. Its role in the proof is precise: it converts a statement about globally realized inputs into a statement about all finite inputs.

Without it, global behavior can lose information. For example, use \(X_n=\{m\in\N:m\ge n\}\) with inclusion bonds and a constant Boolean output tower. The source point space is empty. The two transports that always output false and always output true induce the same function from the empty set, but disagree at every finite stage. Every \(X_k\) is nonempty, so no eventual equality witness exists. This calculation uses the finite-prefix boundary of Example~\ref{w01:KS54} and does not identify empty global behavior with equality of finite presentations.

\subsection{The exact image of realization}
For a function \(F:\operatorname{Point}(X)\to\operatorname{Point}(Y)\), define finite observation by the quantifiers
\begin{equation}\label{w01:eq:finite-observation}
 \forall n\ \exists k\ \exists a:X_k\to Y_n\ \forall x:\quad
 F(x)_n=a(x_k).
\end{equation}
The input level is uniform over all global inputs for each fixed output level. It may vary with the output level. This is not the weaker condition that each individual input can be inspected to some input-dependent finite depth.

\begin{theorem}[Characterization of realized transformations]\label{w01:KS63}
If \(X\) has surjective point projections, realization induces a bijection
\[
 \operatorname{EventualHom}(X,Y)
 \simeq
 \{F:\operatorname{Point}(X)\to\operatorname{Point}(Y):F
 \text{ is finitely observed}\}.
\]
\end{theorem}
\begin{proof}
For a reindexed map $(\phi,f)$, the formula $|f|(x)_n=f_n(x_{\phi(n)})$ immediately supplies a finite-observation witness for each $n$. Eventual equality does not affect the realized function by Theorem~\ref{w01:KS61}, so this defines a map from the quotient to the stated set of functions.

For surjectivity, let $F$ be finitely observed. Choose one pair $(k_n,a_n)$ at each output level, satisfying $F(x)_n=a_n(x_{k_n})$ for every coherent input. Define
\[
 \phi(n)=\max_{0\le i\le n}k_i,
 \qquad f_n=a_n\rho^X_{k_n,\phi(n)}.
\]
The maximum is of a nonempty finite set. It gives a monotone schedule with $k_n\le\phi(n)$. For every point $x$, coherence in $X$ gives
\[
 f_n(x_{\phi(n)})
 =a_n\bigl(\rho^X_{k_n,\phi(n)}x_{\phi(n)}\bigr)
 =a_n(x_{k_n})=F(x)_n.                                      \tag{*}
\]

The remaining obligation is naturality on \emph{all} finite states. Fix $i\le j$ and $u\in X_{\phi(j)}$. By surjectivity of that point projection, choose $x$ with $x_{\phi(j)}=u$. Equation (*) and output coherence yield
\[
\begin{aligned}
 \rho^Y_{i,j}f_j(u)&=\rho^Y_{i,j}F(x)_j=F(x)_i,\\
 f_i\rho^X_{\phi(i),\phi(j)}(u)&=f_i(x_{\phi(i)})=F(x)_i.
\end{aligned}
\]
The state $u$ was arbitrary. Hence the two finite-level functions are equal, which proves scheduled naturality. The resulting transport realizes $F$ by (*).

Different witness choices can give different schedules and coordinate maps, but the realized function is still $F$. By Theorem~\ref{w01:KS62} these transports are eventually equal, so their quotient class is independent of all choices. The same faithfulness result says that two classes with equal realized functions are identical. We have proved both surjectivity and injectivity, including the well-definedness of the inverse choice construction. No bound on the growth of $\phi$ follows from these quantifiers.
\end{proof}
\source{KS63}
The finite-level compatibility is derived in this proof. It is not inserted as an additional field in the hypothesis that \(F\) is finitely observed. This is one of the useful bridges between a global description of a transformation and an actual presentation in the resolution calculus.

\fixedplate{20_schedule}{Independent finite-observation witnesses need not use a monotone input schedule. Taking the running maximum produces one without changing the realized function. The map at the enlarged level first restricts to the originally sufficient level. This construction gives no efficiency bound on how large those levels are.}{fig:schedule}

\subsection{Binary prefixes: a complete interpretation}
Let \(X_n\) consist of binary words of length \(n\), with prefix restriction. A coherent point is exactly an infinite binary sequence: its length-\(n\) view is its first \(n\) bits. Every prefix extends, for example by appending zeros. Hence the source satisfies the hypothesis of the characterization theorem.

Bitwise complementation is represented at level \(n\) by complementing the first \(n\) bits. The left shift \(F(x)_i=x_{i+1}\) uses the schedule \(\phi(n)=n+1\). A nearest-neighbor difference over \(\mathbb F_2\),
\[
 G(x)_i=x_i+x_{i+1},
\]
also uses \(n+1\) input bits for \(n\) output bits. Applying \(G\) twice uses \(n+2\) bits, and the middle terms cancel:
\[
 G(G(x))_i=x_i+x_{i+2}.
\]
The compatible finite maps make each statement meaningful on the entire coherent sequence, not merely on one chosen truncation. These are worked instances of the scheduled formulas. The finite regression suite checks their prefix compatibility independently.

Not every set function on these points is finitely observed. Consider the Boolean output that is one exactly when every input bit is zero, regarded as a point of the constant Boolean tower. Given any proposed finite level \(k\), compare the all-zero sequence with a sequence whose first one occurs at position \(k\). Their first \(k\) bits agree, but the outputs differ. Therefore no finite witness \(a:X_k\to\{0,1\}\) can compute even that one output coordinate. This rules out a reindexed presentation by the forward direction of the theorem.

The obstruction in this example is one of information, not a runtime benchmark. No amount of computation on the specified finite prefix distinguishes those two inputs. The theorem does not prohibit a different mathematical representation that supplies more information as part of each view. Changing the available view is changing the input model.

\subsection{Cofinal changes also preserve the morphism calculus}
A monotone unbounded schedule \(\theta\) gives the sampled resolution \(X_\theta\). There is a transport from \(X\) to \(X_\theta\) that reads the selected level. For the reverse direction choose, for each \(n\), a level \(j(n)\) with \(n\le\theta(j(n))\), and restrict the available value down to \(X_n\). Taking a least such index gives a monotone schedule.

\begin{theorem}[Cofinal invariance of eventual transports]\label{w01:KS64}
Sampling and recovery are inverse in the eventual transport category. Consequently, for monotone unbounded schedules \(\theta\) and \(\eta\), there is a bijection
\[
 \operatorname{EventualHom}(X,Y)
 \simeq
 \operatorname{EventualHom}(X_\theta,Y_\eta).
\]
On point spaces it agrees with the previously constructed cofinal realization equivalences.
\end{theorem}
\begin{proof}
Let \(s:X\to X_\theta\) be sampling, with schedule \(\theta\) and identity level maps. For recovery choose the least \(j(n)\) with \(n\le\theta(j(n))\). Unboundedness makes this set nonempty. Increasing \(n\) only strengthens the inequality, so \(j\) is monotone. The level map of \(r:X_\theta\to X\) is \(\rho^X_{n,\theta(j(n))}\). Composite restriction proves its naturality.

The composite \(rs:X\to X\) reads level \(\theta(j(n))\) and restricts to \(n\). At that very stage its map agrees with the identity transport after restriction from \(\theta(j(n))\) to \(n\). Thus \(rs\) is eventually equal to the identity.

For \(sr:X_\theta\to X_\theta\), the schedule at output \(n\) is \(j(\theta(n))\), and the level map is \(\rho^X_{\theta(n),\theta(j(\theta(n)))}\). Compare it with the identity at a sampled index
\[
 k\ge\max\{n,j(\theta(n))\}.
\]
Restricting either route from level \(k\) of the sampled system gives the same original restriction \(\rho^X_{\theta(n),\theta(k)}\). This proves eventual equality even when \(\theta\) has repeated values. Hence the two classes are inverse isomorphisms, without requiring them to be literal inverse schedules.

Write \(s_X,r_X\) and \(s_Y,r_Y\) for the sampling and recovery isomorphisms of source and target. The asserted Hom map is
\[
 [f]\longmapsto s_Y[f]r_X,
\]
with inverse \([g]\mapsto r_Y[g]s_X\). Associativity and the two inverse equations cancel the inserted pairs, proving both round trips. Applying the realization functor transports these equations to point spaces, where sampling and recovery are the cofinal point equivalences already constructed. No norm invariance or surjectivity of source point projections is needed for this categorical conjugation argument.
\end{proof}
\source{KS64}
This strengthens cofinal invariance from points to a specified category of transformations. It still does not make raw residual norms invariant, identify every global set function with a finite presentation, or preserve the numerical conditioning of a repair. Those are separate questions, addressed by the defect maps in the next sections.

\Needspace{7\baselineskip}
\begin{insight}
For a projection-surjective source, eventual finite presentations correspond exactly to uniformly finite observations at each output level. This is a precise machine-oriented representation theorem. It is not a claim that every represented map is computationally efficient, or that every arbitrary function of an infinite input has such a presentation.
\end{insight}

\chap{Banach repair and constructed split coordinates}\label{w01:sec:split}
\subsection{An actual complete candidate space}
Let \(X_n,Y_n\) be Banach spaces over a complete nontrivially normed field, with continuous linear bonding maps and uniform bounds \(\norm{\rho^X_n}\le B_X\), \(\norm{\rho^Y_n}\le B_Y\). Use the spaces of bounded operator families
\[
 E=\ell^\infty_n\mathcal L(X_n,Y_n),\qquad
 R=\ell^\infty_n\mathcal L(X_{n+1},Y_n).
\]
The operator spaces and their bounded product supply the required completeness. The same differential satisfies
\[
 \norm{\partial f}_\infty\le(B_X+B_Y)\norm f_\infty.
\]
Thus it is a continuous linear map, and evaluation at a fixed level is continuous. These facts connect algebraic compatibility to an analytic limit argument.

\subsection{From a correction operator to a projection}
The next statement is general. Let \(E\) be Banach, let \(d:E\to R\), \(p:E\to S\), and \(A:R\to E\) be continuous linear maps. Suppose \(pA=0\) and, for \(0\le q<1\),
\begin{equation}\label{w01:eq:contraction}
 \norm{df-dA(df)}\le q\norm{df}\qquad(f\in E).
\end{equation}
The hypothesis concerns residuals of actual candidates. It need not hold for every independent vector in \(R\).

\begin{theorem}[Constructed geometric repair]\label{w01:KS19}
Starting from \(f^{(0)}=f\), define
\[
 f^{(m+1)}=f^{(m)}-A(df^{(m)}).
\]
There is a bounded linear projection \(P_A:E\to\ker d\) with
\[
 f^{(m)}\longrightarrow P_Af,\qquad p(P_Af)=p(f),
\]
and
\[
 \norm{f^{(m)}-P_Af}
 \le\frac{\norm A}{1-q}\norm{df^{(m)}}.
\]
It fixes every exact candidate and satisfies
\[
 \norm{P_A}\le1+\frac{\norm A\norm d}{1-q}.
\]
\end{theorem}
\begin{proof}
Put $r_m=df^{(m)}$. Additivity of $d$ gives
\[
 r_{m+1}=r_m-dAr_m.
\]
Each $r_m$ is the residual of an actual candidate, so the stated hypothesis applies at every iteration. Induction yields, for $j\ge0$,
\[
 \norm{r_{m+j}}\le q^j\norm{r_m},\qquad
 \norm{f^{(m+j+1)}-f^{(m+j)}}
 \le\norm A\,q^j\norm{r_m}.
\]
For $n>m$, the finite triangle inequality therefore gives
\[
 \norm{f^{(n)}-f^{(m)}}
 \le\norm A\,\norm{r_m}\sum_{j=0}^{n-m-1}q^j
 \le\frac{\norm A}{1-q}\norm{r_m}.
\]
Since $\norm{r_m}\le q^m\norm{df}$ tends to zero, this is a Cauchy estimate. Completeness of $E$ supplies a limit, denoted $P_Af$. Passing $n\to\infty$ in the same norm inequality proves the required tail estimate.

Continuity of $d$ implies $d(P_Af)=\lim_m r_m=0$. Protection holds before taking a limit: $pA=0$ gives $pf^{(m+1)}=pf^{(m)}$, hence $pf^{(m)}=pf$ for every $m$. Continuity of $p$ gives $p(P_Af)=pf$. This explains why continuity of the observable belongs to this analytic statement.

For linearity, write $L=I-Ad$, so $f^{(m)}=L^mf$. For fixed $f,g$ and scalars $\lambda,\mu$,
\[
 L^m(\lambda f+\mu g)=\lambda L^mf+\mu L^mg.
\]
Continuity of addition and scalar multiplication allows passage to the norm limit and proves linearity of $P_A$. The estimate with $m=0$ gives
\[
 \norm{P_Af}\le\norm f+\frac{\norm A}{1-q}\norm{df}
 \le\left(1+\frac{\norm A\norm d}{1-q}\right)\norm f,
\]
so the linear map is bounded. If $df=0$, every iterate equals $f$, hence $P_Af=f$. Its image is contained in $\ker d$ and it fixes that kernel, proving surjectivity onto its stated image and $P_A^2=P_A$. For $q=0$ the residual vanishes after the first update and the same inequalities remain valid.
\end{proof}
\source{KS19}
This theorem constructs the dynamics from \(A\). It does not construct a suitable \(A\) for every residual problem. That missing input can, however, be derived for a useful class of actual towers.

\subsection{A right inverse from target splittings}
Suppose each target bonding map has a continuous linear section
\[
 s_n:Y_n\to Y_{n+1},\qquad \rho^Y_ns_n=I,\qquad \norm{s_n}\le S.
\]
Assume the propagation gap
\begin{equation}\label{w01:eq:splitgap}
 SB_X<1,\qquad K=\frac{S}{1-SB_X}.
\end{equation}
For \(r\in R\), recursively set
\begin{equation}\label{w01:eq:greenrecurrence}
 (Ar)_0=0,\qquad
 (Ar)_{n+1}=s_n\bigl(r_n+(Ar)_n\rho^X_n\bigr).
\end{equation}

\begin{theorem}[Split tower correction]\label{w01:KS20}
The recurrence defines a continuous linear map \(A:R\to E\) with
\[
 \partial A=I_R,\qquad \norm A\le K.
\]
The operator \(P=I-A\partial\) is an exact projection and
\[
 (Pf)_0=f_0,\qquad
 \norm{f-Pf}_\infty\le K\norm{\partial f}_\infty.
\]
\end{theorem}
\begin{proof}
Let $\theta=SB_X<1$. The number $K=S/(1-\theta)$ is nonnegative and satisfies
\[
 S+SB_XK=K.
\]
Fix $r\in R$ and define its coordinates recursively as in \eqref{w01:eq:greenrecurrence}. The initial coordinate has norm zero. If $\norm{(Ar)_n}\le K\norm r_\infty$, submultiplicativity of operator norms gives
\[
 \begin{aligned}
 \norm{(Ar)_{n+1}}
 &\le\norm{s_n}\bigl(\norm{r_n}+\norm{(Ar)_n}\norm{\rho^X_n}\bigr)\\
 &\le S(1+KB_X)\norm r_\infty=K\norm r_\infty.
 \end{aligned}
\]
Induction proves the estimate at every coordinate, so the recursively defined family actually belongs to the bounded product $E$.

The coordinate recurrence preserves addition and scalar multiplication, starting from the zero initial coordinate. Induction therefore proves these laws for the family map $A$. Its uniform estimate proves $\norm A\le K$, giving a continuous linear map with the claimed domain and codomain.

For every $n$, apply the target restriction to the recurrence. The equation $\rho^Y_ns_n=I$ gives
\[
 \rho^Y_n(Ar)_{n+1}=r_n+(Ar)_n\rho^X_n,
 \qquad (\partial Ar)_n=r_n.
\]
Coordinate equality yields the operator identity $\partial A=I_R$. In particular this identity holds for every bounded residual, not just residuals already known to lie in the image.

Set $P=I-A\partial$. Then
\[
 \partial P=\partial-\partial A\partial=0,\qquad
 P^2=I-2A\partial+A(\partial A)\partial=I-A\partial=P.
\]
The expression $2A\partial$ abbreviates addition of the same operator twice and uses no division by two. Every exact $f$ is fixed because $\partial f=0$. Since $(Ar)_0=0$, the seed of $Pf$ is $f_0$. Finally $f-Pf=A\partial f$, and the bound on $A$ gives the asserted residual estimate. The denominators above are justified exactly by the strict propagation gap.
\end{proof}
\source{KS20}
The surjectivity is onto all bounded residual families. It is stronger than the assertion that some exact output can be assigned to each candidate. The gap and the chosen splittings are genuine inputs.

\subsection{Protected information beyond the seed}
When the target grows, its new kernel directions are independent information. Define
\[
 N_n(f)=(I-s_n\rho^Y_n)f_{n+1},\qquad
 (p_Lf)_0=f_0,\quad(p_Lf)_{n+1}=N_n(f).
\]
Each \(N_n(f)\) lands in \(\ker\rho^Y_n\). The observable \(p_L\) retains both the seed and every new output component, relative to the chosen sections.

\begin{theorem}[Split coordinate theorem]\label{w01:KS21}
The observable is a bounded projection with \(p_LA=0\) and \(p_LP=p_L\). It separates exact candidates. If
\[
 \mathcal S_L=\{s\in E:p_Ls=s\},
\]
then
\[
 \Phi:E\simeq_L\mathcal S_L\times R,
 \qquad \Phi(f)=(p_Lf,\partial f),
 \qquad \Phi^{-1}(s,r)=Ps+Ar.
\]
Repair becomes \((s,r)\mapsto(s,0)\). It is the unique exact repair preserving \(p_Lf\).
\end{theorem}
\begin{proof}
Put \(B_n=I-s_n\rho^Y_n\). Since \(\rho^Y_ns_n=I\), direct multiplication gives
\[
 B_n^2=B_n,\qquad \rho^Y_nB_n=0,\qquad B_ns_n=0.
\]
Moreover, \(B_ny=y\) whenever \(\rho^Y_ny=0\). Thus \(B_n\) really projects onto the target kernel. Its norm is at most \(1+SB_Y\). Coordinate zero of \(p_L\) is the identity, and every later coordinate applies \(B_n\), so \(p_L^2=p_L\) and \(\norm{p_L}\le1+SB_Y\). In particular the formula defines a map on the bounded product, not just on arbitrary coordinate families.

The recurrence for \(Ar\) gives zero seed and places \((Ar)_{n+1}\) in the image of \(s_n\). The identities just proved make all its innovations zero. Therefore \(p_LA=0\), and
\[
 p_LP=p_L(I-A\partial)=p_L.
\]
We next prove separation on the exact space. If \(f\) is exact, its restriction equation rewrites as
\[
 f_{n+1}=s_n\rho^Y_nf_{n+1}+B_nf_{n+1}
          =s_nf_n\rho^X_n+N_n(f).
\]
Two exact families with the same seed and innovations agree first at level zero and then at every later level by this recurrence. More generally, if two arbitrary families have the same observable and differential, their difference is exact with zero observable, so separation on the exact space makes their difference zero.

The proposed chart has the claimed target because \(p_L(p_Lf)=p_Lf\). Given \(s\in\mathcal S_L\) and \(r\in R\), set \(f=Ps+Ar\). The preceding identities and \(\partial A=I\) give
\[
 p_Lf=p_Ls=s,\qquad \partial f=r.
\]
This proves one round trip. For the other, \(f\) and \(P(p_Lf)+A\partial f\) have the same observable and residual, so the joint separation just proved identifies them. All maps are linear and bounded on their indicated subspaces and finite products, establishing a continuous linear equivalence.

Finally, \(Pf\) has coordinates \((p_Lf,0)\). Any exact answer with the same observable has those same two coordinates, hence equals \(Pf\). This uniqueness is relative to the complete observable of seed and innovations. It is not obtained by assuming that the seed alone determines an exact growing-target family.
\end{proof}
\source{KS21}
This is an actual analytic coordinate equivalence, not generally an isometry. The protected coordinate depends on the declared splitting. It should not be called an intrinsic semantic coordinate without a further comparison theorem.

\fixedplate{04_split}{In the split coordinate chart, a candidate separates into retained information and compatibility residual. The exact subspace is the zero residual slice. The chart and its protected coordinate depend on the chosen target sections.}{fig:split}

\subsection{A growing example and the gap boundary}
Use \(X_n=Y_n=\R^{n+1}\) with maximum norms. Let \(\pi_n\) delete the last coordinate, take \(\rho^X_n=\tfrac12\pi_n\), \(\rho^Y_n=\pi_n\), and let \(s_n\) append zero. Then \(S=B_Y=1\), \(B_X=1/2\), and \(K=2\).

\begin{example}[Repair of the identity family]\label{w01:KS22}
The bounded candidate \(f_n=I\) is not exact. Its repair is
\[
 (Pf)_n=\operatorname{diag}(2^{-n},2^{-(n-1)},\ldots,2^{-1},1).
\]
The new last output row is retained at every stage while inherited rows are propagated by the factor \(1/2\).
\end{example}
\begin{proof}
At level zero the value is one. Exactness forces every inherited row at the next level to be one half of its previous value. Preservation of the innovation forces the new row to remain the corresponding identity row. Induction gives the displayed diagonal.
\end{proof}
\source{KS22}
For constant real scalar identity towers, by contrast, \((\partial f)_n=f_{n+1}-f_n\). The constant residual \(r_n=1\) has no bounded primitive, since any primitive satisfies \(f_n=f_0+n\). Here \(SB_X=1\). This counterexample excludes discarding the gap indiscriminately. It does not prove that the gap is necessary for every individual tower. Exact repair preserving the initial coordinate still exists in this constant example, by replacing a candidate with its initial constant family. Surjectivity onto all bounded residuals does not follow from that repair.
\source{KS23}

\subsection{What is canonical}
For fixed splitting and protected observable, the repair above is unique. Changing the splitting can change both the observable and the repaired answer. In the growing example, replace \(s_n(y)=(y,0)\) by \(s_n'(y)=(y,y_0)\). At the first positive level, repair of the identity becomes
\[
 \begin{pmatrix}1/2&0\\-1/2&1\end{pmatrix}
 \quad\text{instead of}\quad
 \begin{pmatrix}1/2&0\\0&1\end{pmatrix}.
\]
Both are exact continuations for their respective innovation profiles and have the same seed. Thus a unique answer for a declared preservation problem is not an answer independent of all preservation choices.
\source{KS24}

%
\chap{Repair under a change of representation}\label{w01:sec:repair-transport}
An exact transformation should carry coherent inputs to coherent outputs. It need not carry the selected repair of an incoherent input to the selected repair of its transformed image. The distinction has an exact formula. In split coordinates, a compatible change of representation is generally block triangular rather than block diagonal. Its off-diagonal term records precisely the discrepancy between the two repair routes.

\subsection{A section is a choice of residual coordinates}
Let \(d:E\to R\) be a continuous linear map between normed spaces over a nontrivially normed field. Suppose it has a continuous linear right inverse \(A:R\to E\), so \(dA=I_R\). Set
\[
 K=\ker d,\qquad P_A=I_E-Ad.
\]
Then \(dP_A=0\), \(P_A\) fixes \(K\), and \(P_A^2=P_A\). The right inverse chooses where each residual is represented inside the candidate space. Different right inverses can choose different representatives of the same residual.

\begin{theorem}[The split defect chart]\label{w01:KS65}
The maps
\[
 \chi_A:E\simeq_L K\times R,\qquad
 \chi_A(x)=(P_Ax,dx),\qquad
 \chi_A^{-1}(u,r)=u+Ar
\]
are inverse continuous linear equivalences. In these coordinates, \(P_A\) sends \((u,r)\) to \((u,0)\). If \(B\) is another right inverse, then \(A-B\) takes values in \(K\), and
\[
 P_Bx-P_Ax=(A-B)dx.
\]
The projections commute if and only if they are equal, and they are equal if and only if \(A=B\).
\end{theorem}
\begin{proof}
The identity \(dA=I\) gives \(dP_A=d-dAd=0\), so the proposed first chart coordinate actually belongs to \(K\). If \(u\in K\), then \(du=0\) and \(P_Au=u\). Therefore, for \((u,r)\in K\times R\),
\[
 d(u+Ar)=r,\qquad P_A(u+Ar)=u+Ar-A(r)=u.
\]
In the other direction, \(P_Ax+A(dx)=x-Adx+Adx=x\). These are both inverse equations, including the membership condition for the kernel coordinate. All component maps are bounded linear, so they define a continuous linear equivalence on the standard finite product. Applied to \(P_Ax\), the chart gives \((P_Ax,0)\), proving the repair formula.

For a second right inverse \(B\), the equation \(d(A-B)=I-I=0\) places its difference from \(A\) in \(K\). Direct subtraction gives
\[
 P_B-P_A=(I-Bd)-(I-Ad)=(A-B)d.
\]
Both projections have range \(K\) and fix every point of \(K\). Thus applying \(P_A\) after \(P_B\) gives \(P_B\), while applying \(P_B\) after \(P_A\) gives \(P_A\). These two compositions are equal if and only if the projections are equal.

If \(P_A=P_B\), evaluate their difference at \(Ar\). Since \(dAr=r\), the difference formula yields \((A-B)r=0\) for every \(r\), hence \(A=B\). Equality of sections conversely makes their projection formulas identical. The argument uses the right inverse to test every residual. It does not infer equality of sections merely from agreement on some restricted set of observed residuals.
\end{proof}
\source{KS65}
This is a linear splitting, not necessarily an orthogonal one. The exact coordinate \(u\) depends on the chosen section. The residual coordinate \(r=dx\) does not. A specified Hilbert geometry can make one section distinguished through orthogonality, but the algebraic split alone does not do so.

The tower construction is stronger in a different direction. Its recurrence builds a right inverse from the target splittings, and its observable identifies what that repair preserves. The abstract chart here isolates the mechanism shared by those concrete constructions.

\subsection{A change of representation has two components}
Let \(D:F\to T\) be a second continuous linear defect map. A compatible change consists of bounded linear maps
\[
 S:E\to F,\qquad C:R\to T,\qquad DS=Cd.
\]
The equation is the commuting defect square. It says that transforming a candidate and then measuring its defect agrees with transforming its actual defect. No sections have yet been used.

In particular, \(S\) carries \(\ker d\) into \(\ker D\). It may still have a kernel, lose information, or fail to be onto. Calling it a change of representation does not assert an equivalence unless inverse maps have also been supplied.

Choose sections \(A\) of \(d\) and \(B\) of \(D\). Define
\begin{equation}\label{w01:eq:repair-mismatch}
 M=SA-BC:R\longrightarrow F.
\end{equation}
The commuting square and section identities give \(DM=0\). Thus this mismatch takes residual information into an exact direction of the target.

\begin{theorem}[Triangular transport and repair mismatch]\label{w01:KS66}
In split defect coordinates, the change of representation is
\begin{equation}\label{w01:eq:triangular-chart}
 \chi_BS\chi_A^{-1}(u,r)=(Su+Mr,Cr).
\end{equation}
The two repair routes differ by
\begin{equation}\label{w01:eq:repair-change}
 P_BSx-SP_Ax=M(dx).
\end{equation}
Consequently they agree on exact inputs, and
\[
 \norm{P_BSx-SP_Ax}\le\norm M\norm{dx},
 \qquad \norm M\le\norm S\norm A+\norm B\norm C.
\]
They agree on all inputs if and only if \(SA=BC\).

For two consecutive compatible changes \((S_1,C_1)\), \((S_2,C_2)\), with compatible choices of sections at the three ends, their mismatches satisfy
\[
 M_{21}=S_2M_1+M_2C_1.
\]
If \(dx_j\to0\) in norm for a fixed change and fixed sections, the repair discrepancy tends to zero.
\end{theorem}
\begin{proof}
First \(DS=Cd\) sends \(\ker d\) into \(\ker D\), and
\[
 DM=DSA-DBC=CdA-C=C-C=0.
\]
Thus both terms in the proposed exact coordinate have the correct codomain. Given \(u\in\ker d\), compute the residual and exact coordinates of \(S(u+Ar)\) separately:
\[
 DS(u+Ar)=Cr,\qquad
 S(u+Ar)-BCr=Su+(SA-BC)r.
\]
This proves the triangular formula as an equality in \(\ker D\times T\).

For a general input, use the same commuting square to obtain
\[
 \begin{aligned}
 P_BSx-SP_Ax
 &=Sx-BDSx-Sx+SAdx\\
 &=(SA-BC)dx=M(dx).
 \end{aligned}
\]
Its norm is at most \(\norm M\norm{dx}\). The triangle inequality and submultiplicativity give \(\norm M\le\norm S\norm A+\norm B\norm C\). Exact inputs have \(dx=0\), so the two routes agree there regardless of the section choices. If they agree on \emph{every} input, substitute \(x=Ar\). Then \(dAr=r\) makes \(Mr=0\) for each residual, hence \(SA=BC\). That equality conversely makes the discrepancy vanish everywhere.

For composition, denote the three sections by \(A,B,A_2\). The composite residual map is \(C_2C_1\), so its mismatch is \(S_2S_1A-A_2C_2C_1\). Insert and subtract \(S_2BC_1\):
\[
 \begin{aligned}
 S_2S_1A-A_2C_2C_1
 &=S_2(S_1A-BC_1)+(S_2B-A_2C_2)C_1\\
 &=S_2M_1+M_2C_1.
 \end{aligned}
\]
All terms map the first residual space into the last candidate space, in the written order. Finally, for fixed bounded \(M\), the estimate \(\norm{M(dx_j)}\le\norm M\norm{dx_j}\) proves convergence of the discrepancy when \(dx_j\to0\). Allowing the section or representation norms to grow with \(j\) would require a separate uniform bound.
\end{proof}
\source{KS66}
The off-diagonal term in \eqref{w01:eq:triangular-chart} has a specific meaning. A raw residual can become part of the target's chosen exact coordinate after a change of presentation. Deleting the residual before changing presentation removes that contribution. Deleting it afterwards does not. This is not a failure of exactness preservation. Both routes end in the target exact space, but they can end at different points in it.

\subsection{A two-coordinate model in which the routes differ}
Use \(E=F=\R^2\), write candidates as \((u,r)\), and take
\[
 d(u,r)=D(u,r)=r,\qquad A(r)=B(r)=(0,r).
\]
The exact space is the horizontal axis and both repairs are \(P(u,r)=(u,0)\). For a real parameter \(c\), set
\[
 S_c(u,r)=(u+cr,r),\qquad C=I.
\]
The defect square commutes because the second coordinate is unchanged. The mismatch is \(M_c(r)=(cr,0)\). Hence
\[
 PS_c(u,r)=(u+cr,0),\qquad S_cP(u,r)=(u,0).
\]
With \(c=2\) and input \((0,1)\), one route gives \((2,0)\) and the other gives \((0,0)\). Both have zero residual. A report containing only their final residuals would miss the entire difference.

\plate{21_mismatch}{The shear preserves the residual coordinate but mixes it into the chosen exact coordinate. Repair after the shear reaches \((2,0)\). Repair before the shear reaches \((0,0)\). Their difference is the exact-valued mismatch applied to the original residual. The example uses the ordinary Euclidean drawing, while the algebraic identity does not depend on that drawing.}{fig:mismatch}

Two shears compose by adding their parameters. In the mismatch law this appears as \(M_{c_2+c_1}=S_{c_2}M_{c_1}+M_{c_2}\), and \(S_{c_2}\) fixes the exact horizontal axis. The identity is therefore a simple instance of the same composition rule, not an unrelated coordinate trick.

\subsection{Actual tower resampling gives a defect map}
Return to Banach towers with contractive source and target bonds. Let \(\phi\) be a monotone schedule. Candidate sampling is
\[
 (S_\phi f)_n=f_{\phi(n)}.
\]
The sampled bonding map is the actual composite restriction between the selected levels. The residual map \(C_\phi\) is not pointwise sampling of a scalar error score. It accumulates transported fine defects across each omitted block.

For a block from \(a\) to \(b\), its value on a residual family \(r\) is
\begin{equation}\label{w01:eq:block-defect-sum}
 (C_{a,b}r)=\sum_{k=a}^{b-1}
 \rho^Y_{a,k}\,r_k\,\rho^X_{k+1,b}.
\end{equation}
For the schedule \(\phi\), set \((C_\phi r)_n=C_{\phi(n),\phi(n+1)}r\). Every summand maps \(X_b\) into \(Y_a\). These surrounding restrictions are necessary when the spaces change with the level. For an actual differential, the sum telescopes to
\[
 C_{a,b}(\partial f)=\rho^Y_{a,b}f_b-f_a\rho^X_{a,b}.
\]
The dyadic coarsener in Section~\ref{w01:sec:cascade} is the case \(b=a+2\).

\begin{theorem}[Bounded-gap resampling and selected repair]\label{w01:KS67}
Suppose \(\phi(n+1)-\phi(n)\le m\) for a fixed natural number \(m\). Then the actual sampling maps are bounded and satisfy
\[
 \norm{S_\phi}\le1,\qquad \norm{C_\phi}\le m,
 \qquad \partial_\phi S_\phi=C_\phi\partial.
\]
Exact candidates remain exact under every monotone common resampling, even without a gap bound. If \(A\) and \(B\) are bounded right inverses for the fine and sampled differentials, then
\[
 \norm{P_BS_\phi f-S_\phi P_Af}
 \le(\norm A+m\norm B)\norm{\partial f}.
\]
\end{theorem}
\begin{proof}
For a bounded candidate family, \(\sup_n\norm{f_{\phi(n)}}\le\sup_k\norm{f_k}\), proving the sampling bound. For a bounded residual family, each summand in \eqref{w01:eq:block-defect-sum} is a map from \(X_b\) to \(Y_a\) and has norm at most \(\norm r_\infty\), because every composite bond is contractive. A selected block has length at most \(m\), so the triangle inequality bounds its sum by \(m\norm r_\infty\). Taking the supremum over blocks proves that \(C_\phi\) maps into the bounded residual product and has the asserted operator norm. If a block has length zero its sum is zero, in agreement with the identity restriction.

To verify the commuting square, insert
\(r_k=\rho^Y_kf_{k+1}-f_k\rho^X_k\). The \(k\)-th term becomes
\[
 \rho^Y_{a,k+1}f_{k+1}\rho^X_{k+1,b}
 -\rho^Y_{a,k}f_k\rho^X_{k,b}.
\]
Successive internal terms cancel in the finite sum, leaving \(\rho^Y_{a,b}f_b-f_a\rho^X_{a,b}\). This is exactly the sampled differential. No infinite series interchange is involved.

If the fine differential vanishes, the finite telescope is zero on every selected interval. That conclusion remains true for unbounded gap lengths, because each individual interval is finite. What may fail without a gap bound is boundedness of the residual transformation on \emph{arbitrary} bounded residual families, not preservation of exact inputs.

When the two bounded sections exist, Theorem~\ref{w01:KS66} applies to the commuting square just established. Substitute \(\norm{S_\phi}\le1\) and \(\norm{C_\phi}\le m\) in its estimate to get \((\norm A+m\norm B)\norm{\partial f}\). Existence of those sections is an additional hypothesis, not a consequence of the sampling estimate.
\end{proof}
\source{KS67}
The existence of the two right inverses is not inferred merely from contractivity of the bonds. The split-tower theorem provides them under its additional section and propagation-gap conditions. Keeping these hypotheses separate prevents a resampling theorem from being mistaken for an unconditional reconstruction algorithm.

\subsection{Two distinct losses under coarsening}
On scalar identity towers, a fine residual block \((1,-1)\) has zero two-step sum. Thus \(C_\phi r=0\) need not imply \(r=0\), even for a bounded-gap schedule. This is cancellation. Retaining an independent detail coordinate remedies that information loss in a split coarsener, as the next section shows.

Unbounded gaps cause a different issue. With \(\phi(n)=n^2\), the bounded residual family \(r_k=1\) has block sums \(2n+1\). These are unbounded. Therefore block accumulation cannot be a map from every bounded residual family to a bounded sampled residual family in this example. The constant residual is not claimed to be the differential of a bounded candidate on the identity tower. It is a witness about the proposed operator on the entire residual space.

Neither example contradicts cofinal invariance of coherent points or eventual transports. Those theorems concern exact compatibility. A norm on all raw defects, the retained fine detail, and the choice of a repair section are additional structures.

\begin{insight}
A compatible change of representation transports equations correctly. It transports the selected repair correctly only when the chosen residual sections also commute. The mismatch is an exact-valued operator, so it can remain invisible to a residual-only check.
\end{insight}

\chap{Multiscale residuals and the limits of reconstruction}\label{w01:sec:cascade}
\subsection{A split coarsener retains its missing detail}
Let \(C:R\to\overline R\) and \(J:\overline R\to R\) be linear maps with \(CJ=I\). Put \(H=I-JC\). Then
\[
 r=JCr+Hr,\qquad CH=0,\qquad H^2=H.
\]
The two coordinates \((Cr,Hr)\) retain all information. The coarse coordinate alone generally does not.

The actual dyadic tower coarsener has the typed formula
\begin{equation}\label{w01:eq:dyadic}
 (Cr)_n=\rho^Y_{2n}r_{2n+1}+r_{2n}\rho^X_{2n+1}.
\end{equation}
It is obtained by telescoping two adjacent compatibility squares. With target sections, a lift is
\[
 (Jc)_{2n}=0,\qquad (Jc)_{2n+1}=s_{2n}c_n.
\]
The section identity gives \(CJ=I\), so the missing detail is explicitly \(Hr\), not an unspecified reconstruction error. The normed construction imposes the bounds needed to make these maps bounded on its operator family spaces.
\source{KS25}

\subsection{A whole cascade}
At scale \(j\), let \(C_j:R_j\to R_{j+1}\) and \(J_j:R_{j+1}\to R_j\) be bounded linear maps with \(C_jJ_j=I\). For \(x\in R_0\), define
\[
 x_0=x,\quad x_{j+1}=C_jx_j,\quad
 L_0=I,\quad L_N=J_0\cdots J_{N-1},
\]
\[
 h_j=x_j-J_jx_{j+1},\qquad Q_Nx=L_Nx_N,
 \qquad S_N=I-Q_N.
\]
The map \(Q_N\) restores the surviving coarse remainder to the original space. It is this restored remainder, not just \(x_N\), that controls reconstruction.

\begin{theorem}[Finite reconstruction and nested remainders]\label{w01:KS26}
For every \(N\),
\[
 x=Q_Nx+\sum_{j<N}L_jh_j,
 \qquad S_Nx=\sum_{j<N}L_jh_j.
\]
Each \(Q_N\) is a projection, and for \(N\le M\),
\[
 Q_NQ_M=Q_MQ_N=Q_M.
\]
The vectors with all details zero are exactly the persistent subspace
\[
 \mathcal P_\infty=\{x:Q_Nx=x\text{ for every }N\}.
\]
\end{theorem}
\begin{proof}
Let $D_0=I$ and $D_N=C_{N-1}\cdots C_0:R_0\to R_N$. Thus $x_N=D_Nx$, $Q_N=L_ND_N$, and repeated use of $C_jJ_j=I$ gives
\[
 D_NL_N=I_{R_N}.
\]
This cancellation takes place between adjacent maps with matching domains. No identification of different residual spaces is needed.

Since $L_{j+1}=L_jJ_j$ and $x_{j+1}=C_jx_j$,
\[
 L_jh_j=L_j(x_j-J_jx_{j+1})=Q_jx-Q_{j+1}x.
\]
Summing from $j=0$ to $N-1$ leaves $x-Q_Nx$ because $Q_0=I$. This proves both finite reconstruction identities, including $N=0$, when the detail sum is empty.

Idempotence follows from $D_NL_N=I$:
\[
 Q_N^2=L_N(D_NL_N)D_N=Q_N.
\]
For $M\ge N$, put $C_{N,M}=C_{M-1}\cdots C_N$ and $J_{N,M}=J_N\cdots J_{M-1}$, using identities for $M=N$. Then
\[
 D_M=C_{N,M}D_N,\quad L_M=L_NJ_{N,M},\quad C_{N,M}J_{N,M}=I.
\]
The identities $D_NL_M=J_{N,M}$ and $D_ML_N=C_{N,M}$ now give
\[
 Q_NQ_M=L_NJ_{N,M}D_M=Q_M,\qquad
 Q_MQ_N=L_MC_{N,M}D_N=Q_M.
\]
Both orders have been checked, rather than inferred from one range inclusion.

If all $h_j$ vanish, the finite telescope gives $Q_Nx=x$ for every $N$. Conversely, if every $Q_Nx=x$, then $L_jh_j=Q_jx-Q_{j+1}x=0$. Apply the left inverse $D_j$ of $L_j$ to obtain $h_j=0$. The injectivity of the restoration composite is the step that recovers the original detail from its transported value.
\end{proof}
\source{KS26}

\fixedplate{05_cascade}{A split cascade retains every discarded component as a detail. The finite sum is always exact after the restored coarse remainder is included. An infinite detail expansion requires that remainder to vanish in the topology being used.}{fig:cascade}

\subsection{Convergence has its own theorem}
Call \(x\) norm recoverable when \(Q_Nx\to0\). This is equivalent to \(S_Nx\to x\), but it does not follow merely from vanishing persistent subspace. Let
\[
 \mathcal F=\bigcup_N\ker Q_N
\]
be the finite core.

\begin{theorem}[Density criterion for norm recovery]\label{w01:KS27}
Suppose \(\sup_N\norm{Q_N}\le K<\infty\). Then the norm recoverable vectors are exactly \(\overline{\mathcal F}\). In particular all vectors are norm recoverable if and only if the finite core is dense.
\end{theorem}
\begin{proof}
The nested identities first imply that the kernels increase: if $Q_My=0$ and $N\ge M$, then $Q_Ny=Q_NQ_My=0$. Thus the finite core really is an increasing union of linear subspaces.

Suppose $Q_Nx\to0$. Put $y_N=S_Nx=x-Q_Nx$. Idempotence gives $Q_Ny_N=Q_Nx-Q_N^2x=0$, so $y_N\in\mathcal F$. Since $x-y_N=Q_Nx\to0$, these are finite-core approximants converging to $x$. Hence $x\in\overline{\mathcal F}$.

Conversely, fix $x\in\overline{\mathcal F}$ and $\epsilon>0$. If $K=0$, the common operator bound gives $\norm{Q_Nx}=0$ for every $N$, so convergence is immediate. Suppose $K>0$. Choose $y\in\mathcal F$ satisfying $\norm{x-y}<\epsilon/(K+1)$. Some $M$ has $Q_My=0$. For every $N\ge M$, nesting and the common operator bound give
\[
 \norm{Q_Nx}=\norm{Q_N(x-y)}\le K\norm{x-y}
 <\epsilon\frac{K}{K+1}\le\epsilon.
\]
The approximation $y$ is chosen before the depth $N$, giving precisely the quantifier order in norm convergence. This proves equality of the two sets. Applying it to every $x\in R_0$ gives the density criterion.
\end{proof}
\source{KS27}
There are other sufficient conditions. If the transported details are absolutely summable in the Banach space \(R_0\), their sum exists and the remaining boundary lies in \(\mathcal P_\infty\). If that persistent subspace is zero, the sum equals \(x\). Alternatively,
\[
 \norm{x-S_Nx}\le\left(\prod_{j<N}\norm{J_j}\right)\norm{x_N}
\]
gives a direct sufficient decay test. A decreasing coarse norm by itself is not enough when restoration gains grow.

\subsection{The actual dyadic result}
For the dyadic residual hierarchy defined above, the persistent residual is zero. Zero detail at a scale reveals every even coordinate, while an odd coordinate is passed to a smaller index at the next scale. Strong induction on the coordinate index therefore proves that a residual with all details zero is zero.

\begin{theorem}[Dyadic determination and finite coordinate recovery]\label{w01:KS28}
In the actual dyadic system, all detail coordinates jointly determine the residual. Moreover,
\[
 k+1<2^N\quad\Longrightarrow\quad
 (Q_Nr)_k=0,\qquad(S_Nr)_k=r_k.
\]
Thus every fixed residual coordinate is recovered exactly at a sufficiently large finite depth. The statement does not assert convergence in the supremum norm over all coordinates.
\end{theorem}
\begin{proof}
Write \(R_j\) for the residual space at scale \(j\). Its lift has the actual coordinate formula
\[
 (J_jz)_{2m}=0,\qquad (J_jz)_{2m+1}=s^{(j)}_{2m}z_m,
\]
where \(s^{(j)}_{2m}\) is the corresponding target section at that scale. The expression on the right is composition of the section with the residual operator. Its source and target are those of the odd coordinate at scale \(j\).

Set \(L_{j,0}=I_{R_j}\) and \(L_{j,N+1}=J_jL_{j+1,N}\). We prove, simultaneously for all starting scales \(j\), that
\[
 k+1<2^N\quad\Longrightarrow\quad (L_{j,N}z)_k=0
 \qquad(z\in R_{j+N}).
\]
For \(N=0\), the inequality \(k+1<1\) has no solution. Suppose the assertion holds at depth \(N\). At depth \(N+1\), an even coordinate vanishes by the displayed lift formula. For an odd coordinate \(k=2m+1\), the hypothesis gives
\[
 2(m+1)<2^{N+1},\qquad m+1<2^N.
\]
The induction hypothesis at starting scale \(j+1\) makes \((L_{j+1,N}z)_m\) zero. Composing that zero operator with \(s^{(j)}_{2m}\) gives zero at coordinate \(k\). This completes the induction without identifying residual spaces at different scales.

Now \(Q_Nr=L_{0,N}x_N\), so the support assertion applies to the restored remainder. Since \(S_Nr=r-Q_Nr\), it gives the reconstruction equation. Finally, if two residuals have identical details at every scale, the finite telescope makes their \(S_N\) reconstructions equal for every \(N\). At any fixed coordinate choose \(N\) with \(k+1<2^N\). The reconstruction equation then makes their original coordinates equal. Hence the residuals are equal.
\end{proof}
\source{KS28}
The strict inequality matters: the next coordinate, \(k=2^N-1\), can still have a nonzero remainder. There is also a sharper, nonconsecutive description of the support.

\begin{proposition}[The dyadic support pattern]\label{w01:KS55}
For the same lifts,
\[
 2^N\nmid(k+1)\quad\Longrightarrow\quad(Q_Nr)_k=0.
\]
Thus coordinate \(k\) is certainly recovered once \(N>\nu_2(k+1)\), where \(\nu_2(m)\) is the largest power-of-two exponent dividing the positive integer \(m\). The only possible unrecovered coordinates at depth \(N\) are
\[
 2^N-1,\quad 2\cdot2^N-1,\quad3\cdot2^N-1,\quad\ldots.
\]
\end{proposition}
\begin{proof}
Prove the assertion for \(L_{j,N}\) by induction, uniformly in \(j\). At depth zero every positive integer is divisible by one, so there is nothing to prove. At depth \(N+1\), even coordinates vanish. If \(k=2m+1\), then
\[
 2^{N+1}\mid(k+1)\quad\Longleftrightarrow\quad2^N\mid(m+1).
\]
When divisibility fails, the inner coordinate in \(J_jL_{j+1,N}\) vanishes by induction. The formula for the odd lift finishes the proof. Apply the result to \(Q_Nr=L_{0,N}x_N\).
\end{proof}
\source{KS55}
The refinement asserts where a remainder \emph{may} survive, not that every allowed coordinate is nonzero. In the scalar identity-bonding model with \(C(a,b)=a+b\), the residual constantly equal to one has value \(2^N\) at every surviving position. That example proves sharpness of the uniform prefix cutoff.

\plate{16_dyadic_support}{The possible support of the restored dyadic remainder is sparse and periodic. At depth \(N\), only positions whose index plus one is divisible by \(2^N\) can remain. Open cells are guaranteed recovered. Marked cells are allowed to survive, not asserted nonzero for every residual.}{fig:dyadicsupport}

\subsection{Two boundary examples}
On \(\ell^\infty(\N,\R)\), let \(C\) remove the first coordinate and let \(J\) prepend zero. Then \(Q_Nx\) is the tail of \(x\), placed at its original coordinates with zeros before \(N\). Every fixed coordinate is eventually zero in the remainder, and \(\norm{Q_N}\le1\). Nevertheless the constant sequence \(\mathbf1\) satisfies \(\norm{Q_N\mathbf1}=1\) for every \(N\).

\begin{proposition}[The recovery domain is \(c_0\)]\label{w01:KS29}
For this shift cascade,
\[
 S_Nx\to x\text{ in }\ell^\infty
 \quad\Longleftrightarrow\quad x_n\to0.
\]
For \(x_n=q^n\), \(0\le q<1\), the error is exactly \(q^N\).
\end{proposition}
\begin{proof}
The error norm is \(\sup_{n\ge N}|x_n|\). It tends to zero precisely when the sequence tends to zero. For a geometric sequence its largest tail value is the first one, \(q^N\).
\end{proof}
\source{KS29}
As a second example, take scalar spaces with \(C=\tfrac12I\), \(J=2I\). The coarse value \(x_N=2^{-N}x\) tends to zero, but restoration gives \(Q_Nx=x\). Every detail is zero and the entire input is persistent. The example belongs to this scalar cascade, not to the actual dyadic hierarchy, whose persistent subspace was proved to vanish.

\begin{insight}
Retained packets make omission explicit. They do not guarantee convergence. Coordinate recovery, bounded reconstruction, summability, and attainment remain different mathematical properties.
\end{insight}
%
\partnote{Symmetry and effective descent}{A set of solutions forgets the witnesses relating equivalent solutions. The next layer retains those witnesses, their composition, and their automorphisms. Gluing then has to respect the overlap identifications themselves.}
\section{Nonabelian coherence and relative trivialization}\label{w01:sec:gauge}
\subsection{Coherent transition labels}
Fix groups \(G_v\) and restriction homomorphisms \(f^*:G_w\to G_v\), with the same identity and composition laws as before. The groups need not be abelian and the homomorphisms need not be bijective.

\begin{definition}[Cocycle]
A cocycle is a family \(c_f\in G_v\) for every \(f:v\to w\), satisfying
\[
 c_{1_v}=1,\qquad c_{g\circ f}=c_f f^*(c_g).
\]
It determines a twisted view system with maps
\[
 T_c(f)(x)=c_f f^*(x).
\]
A section of the twisted system satisfies \(x_v=c_f f^*(x_w)\).
\end{definition}
The cocycle law says that the transition rules compose coherently. It does not assert that the twisted system has a section. The coherent transition system and a global trivialization of that system are different objects.

For a family \(a=(a_v)\in\prod_vG_v\), define
\begin{equation}\label{w01:eq:gauge}
 (a\cdot c)_f=a_vc_f[f^*(a_w)]^{-1}.
\end{equation}

\begin{proposition}[Gauge action and its groupoid]\label{w01:KS30}
Equation~\eqref{w01:eq:gauge} defines an action on cocycles. A gauge carrying \(c\) to \(d\) induces an equivalence of twisted section sets by \(x_v\mapsto a_vx_v\). The cocycles and actual gauges form a groupoid: an arrow \(a:c\to d\) followed by \(b:d\to e\) has label \(ba\).
\end{proposition}
\begin{proof}
First, $T_c$ really is a view system. For $f:v\to w$, $g:w\to z$, and $x\in G_z$, the homomorphism and cocycle laws give
\[
 T_c(f)T_c(g)(x)=c_ff^*(c_gg^*x)
 =c_ff^*(c_g)f^*g^*x=c_{g\circ f}(g\circ f)^*x.
\]
The identity equation follows from $c_{1_v}=1$. No rearrangement of factors is involved.

Put $d=a\cdot c$. Its identity label is $a_v1a_v^{-1}=1$. For a composite, expand all factors in their original order:
\[
\begin{aligned}
 d_f f^*(d_g)
 &=a_vc_f[f^*(a_w)]^{-1}
   f^*(a_wc_g[g^*(a_z)]^{-1})\\
 &=a_vc_f[f^*(a_w)]^{-1}f^*(a_w)f^*(c_g)
       [f^*g^*(a_z)]^{-1}\\
 &=a_vc_{g\circ f}[(g\circ f)^*(a_z)]^{-1}
 =d_{g\circ f}.
\end{aligned}
\]
Thus the gauge formula preserves the cocycle condition. For two gauges $a,b$, substitution gives
\[
 (a\cdot(b\cdot c))_f
 =a_vb_vc_f[f^*(b_w)]^{-1}[f^*(a_w)]^{-1}
 =((ab)\cdot c)_f.
\]
The reversed order in the two inverse factors is exactly the formula for the inverse of a product. The identity gauge acts trivially.

If $d=a\cdot c$ and $x$ is a section of $T_c$, put $y_v=a_vx_v$. Then
\[
 d_ff^*(y_w)
 =a_vc_f[f^*(a_w)]^{-1}f^*(a_w)f^*(x_w)
 =a_vx_v=y_v.
\]
The inverse map is multiplication by $a_v^{-1}$ at each view, proving an equivalence of the actual section sets.

For the groupoid, an arrow $a:c\to d$ means the equation $a\cdot c=d$. If $b:d\to e$, then $(ba)\cdot c=b\cdot(a\cdot c)=e$, giving composition. The identity label is $1$ and the inverse label is $a^{-1}$. Associativity and the two inverse identities now follow from the corresponding multiplication laws in the product group. The label $ba$ is therefore forced by the order of application, not an arbitrary notational convention.
\end{proof}
\source{KS30}
The action groupoid \(Z^1(\V;G)//\prod_vG_v\) retains comparison witnesses. Its orbit set \(Z^1(\V;G)/\prod_vG_v\) retains only isomorphism classes. There is no reason for the orbit set to be a group in this nonabelian setting.

\subsection{Automorphisms and ambiguity are not the same question}
The stabilizer of a cocycle is the group of families with
\[
 a_v=c_f f^*(a_w)c_f^{-1}.
\]
If one gauge \(a:c\to d\) is known, all gauges from \(c\) to \(d\) are uniquely of the form \(ah\), with \(h\in\Stab(c)\). Indeed \(a^{-1}b\) stabilizes \(c\) for every other gauge \(b\). This is the ordinary Hom torsor principle in a groupoid.

That symmetry group must not be confused with the set of global trivializations of one fixed cocycle. The latter will be parametrized by ordinary coherent group elements, after one trivialization has been selected.

\subsection{The relative obstruction without commutativity}
Prescribe a coherent partial section \(s\) of \(T_c\) on \(U\). The based gauge group is
\[
 \mathcal G_U=\{a\in\prod_vG_v:a_u=1\text{ for }u\in U\}.
\]
Choose a raw family \(q\) equal to \(s\) on \(U\). Identity elements can be used elsewhere. Normalize the labels by
\[
 c^q_f=q_v^{-1}c_f f^*(q_w).
\]
Its labels on arrows internal to \(U\) are one. Define the pointed orbit obstruction
\[
 \mathfrak o_U(c,s)=[c^q]\in Z^1(\V;G)/\mathcal G_U,
\]
whose neutral point is the class of the trivial cocycle.

\begin{theorem}[Nonabelian relative extension]\label{w01:KS31}
The obstruction is independent of the raw lift. It is neutral exactly when \(s\) extends to a global section of \(T_c\).
\end{theorem}
\begin{proof}
The normalized label $c^q$ is the gauge transform of $c$ by $q^{-1}$, so Proposition~\ref{w01:KS30} makes it a cocycle. If $f:v\to w$ is internal to $U$, the partial-section equation says $q_v=c_ff^*(q_w)$, and therefore $c_f^q=1$ on that arrow.

If $t$ is another raw lift, define $a_v=t_v^{-1}q_v$. On $U$ both lifts equal $s$, so $a_v=1$ and $a\in\mathcal G_U$. Its action is
\[
\begin{aligned}
 (a\cdot c^q)_f
 &=t_v^{-1}q_v\,q_v^{-1}c_ff^*(q_w)
       [f^*(t_w^{-1}q_w)]^{-1}\\
 &=t_v^{-1}c_ff^*(q_w)
       [f^*(q_w)]^{-1}f^*(t_w)
 =t_v^{-1}c_ff^*(t_w)=c_f^t.
\end{aligned}
\]
Thus changing the raw lift leaves the based orbit unchanged.

Suppose the orbit is neutral. Equality of orbit classes means there exists an actual based gauge $b$ with $b\cdot c^q=1$. At an arrow $f:v\to w$, this equation is
\[
 b_vq_v^{-1}c_ff^*(q_w)[f^*(b_w)]^{-1}=1.
\]
Multiply on the left by $q_vb_v^{-1}$. Homomorphic preservation of products then gives
\[
 c_ff^*(q_wb_w^{-1})=q_vb_v^{-1}.
\]
Therefore $x_v=q_vb_v^{-1}$ is a twisted coherent family. On $U$, $b_v=1$ and $q_v=s_v$, so it extends the prescribed section.

Conversely, suppose $x$ is a global twisted section extending $s$. Put $b_v=x_v^{-1}q_v$. This is based, and direct substitution gives
\[
 (b\cdot c^q)_f
 =x_v^{-1}c_ff^*(x_w)=1,
\]
where the last equality is precisely the section equation for $x$. Hence the obstruction is neutral. These arguments establish the result using group cancellation only. In particular they do not assume an additive quotient, a norm on labels, or a decision procedure for finding $b$.
\end{proof}
\source{KS31}
The orbit is defined from actual cocycles and an actual group action. It is not a Boolean test defined to be neutral precisely when an extension exists. Deciding orbit membership in arbitrary groups remains a separate problem.

Let
\[
 H_U=\{h:f^*(h_w)=h_v\text{ for every }f,\ h|_U=1\}.
\]

\begin{theorem}[The nonabelian extension torsor]\label{w01:KS32}
Given one extension \(x_0\), the map \(h\mapsto x_0h\) is an equivalence from \(H_U\) to the extension set. The extension is unique if and only if the obstruction is neutral and \(H_U\) is trivial.
\end{theorem}
\begin{proof}
Take \(h\in H_U\). Its pointwise product with the chosen extension \(x_0\) agrees with the prescribed data on \(U\), because \(h|_U=1\). For an arrow \(f:v\to w\), the coefficient homomorphism preserves multiplication and the two coherence equations give
\[
 c_f f^*((x_0)_wh_w)
 =c_f f^*((x_0)_w)f^*(h_w)
 =(x_0)_vh_v.
\]
Thus \(x_0h\) is another twisted extension.

Conversely, if \(x\) is a twisted extension of the same prescribed data, define \(h_v=(x_0)_v^{-1}x_v\). On \(U\) its value is one. For every arrow,
\[
 \begin{aligned}
 h_v
 &=[c_f f^*((x_0)_w)]^{-1}[c_f f^*(x_w)]\\
 &=f^*((x_0)_w)^{-1}c_f^{-1}c_f f^*(x_w)\\
 &=f^*((x_0)_w^{-1}x_w)=f^*(h_w).
 \end{aligned}
\]
The cancellation uses inverse multiplication in its actual order. No commuting factors have been moved past one another. Hence \(h\in H_U\). Pointwise group cancellation shows that \(h\mapsto x_0h\) and \(x\mapsto x_0^{-1}x\) are inverse maps.

The extension set is nonempty precisely when the earlier orbit obstruction is neutral. Once it is nonempty, the displayed bijection makes it a singleton precisely when \(H_U\) has only its identity element. Both conditions are needed for unique existence. Changing the chosen extension changes the parametrization, not the extension set or the criterion.
\end{proof}
\source{KS32}
The additive theory is recovered by applying a multiplicative type tag to an additive view system and choosing the trivial cocycle. The normalized label then becomes \(f^*q_w-q_v\). The source proves agreement of the actual extension sets and vanishing criteria. It does not identify the whole nonabelian orbit set with every element of the larger additive arrow residual quotient.

\subsection{A small noncommutative model}
\begin{example}[A \(C_2\) loop with \(S_3\) coefficients]\label{w01:KS33}
Take one view with a loop \(\sigma\) satisfying \(\sigma^2=1\), and constant coefficients in a group \(H\). A cocycle is determined by an element \(p\in H\) whose square is the identity. Gauge equivalence is conjugacy, and its automorphisms form the centralizer of \(p\).

For \(H=S_3\), these elements are the identity and the three transpositions. There are exactly two orbit classes. The identity cocycle has automorphism group \(S_3\), which is noncommutative. A nonidentity involution gives a coherent cocycle whose regular twisted section equation \(x=px\) has no solution.
\end{example}
\begin{proof}
The only nontrivial cocycle relation is \(p^2=1\). At a single view the gauge action is \(p\mapsto apa^{-1}\). All three transpositions are conjugate and none is conjugate to the identity. The stabilizer is therefore the centralizer. Finally \(x=px\) implies \(p=1\) after multiplication by \(x^{-1}\).
\end{proof}
\source{KS33}
The example makes an important boundary visible. A cocycle can exist and glue as an object even when it admits no global trivializing section. Stackhood will concern the former gluing problem, not a claim that every cocycle becomes trivial.

\plate{06_groupoid}{The orbit set sees two classes in the \(C_2\)-to-\(S_3\) example. The groupoid also retains the arrows between conjugate transpositions and all automorphisms. Collapsing the arrows loses information that matters in descent.}{fig:groupoid}

\chap{Effective gluing of objects and their identifications}\label{w01:sec:descent}
\subsection{Why pairwise agreement is not the right datum}
For objects with symmetry, local descriptions need not be literally equal on overlaps. They may instead come with specified isomorphisms. Those isomorphisms must satisfy their own composition law. It is not enough to know that some isomorphism exists for each pair.

Let \(U_i\) be full patches in \(\V\). Assume the composition cover condition
\begin{equation}\label{w01:eq:compositioncover}
 \forall(v\xrightarrow f w\xrightarrow g z),\quad
 \exists i:\ v,w,z\in U_i.
\end{equation}
By inserting identity arrows, this implies coverage of objects and arrows.

A descent datum consists of local cocycles \(c_i\) and overlap gauges \(a_{ij}(v)\) with
\begin{align}
 c_j(f)&=a_{ij}(v)c_i(f)[f^*a_{ij}(w)]^{-1},\label{w01:eq:localgauge}\\
 a_{ik}(v)&=a_{jk}(v)a_{ij}(v).\label{w01:eq:triple}
\end{align}
The triple equation implies \(a_{ii}=1\) and \(a_{ji}=a_{ij}^{-1}\). A morphism of descent data is a family of local gauges \(r_i\) satisfying
\[
 r_j(v)a_{ij}(v)=a'_{ij}(v)r_i(v).
\]
These objects and arrows form a groupoid.

\begin{theorem}[Effective cocycle descent]\label{w01:KS34}
Under \eqref{w01:eq:compositioncover}, restriction is an equivalence between the global cocycle gauge groupoid and the groupoid of descent data. The overlap gauges supplied in the datum are realized, not discarded.
\end{theorem}
\begin{proof}
\emph{Step 1: normalize the supplied identifications.} The triple-overlap equation with all indices equal gives $a_{ii}=a_{ii}a_{ii}$, hence $a_{ii}=1$. With indices $i,j,i$ it gives $a_{ji}a_{ij}=1$, hence $a_{ji}=a_{ij}^{-1}$. Composition coverage implies object coverage by inserting identity arrows. Choose a containing patch $\kappa(v)$ for each view and put
\[
 b_i(v)=a_{\kappa(v),i}(v)\quad(v\in U_i).
\]
At a point of $U_i\cap U_j$, the triple law, now on patches $\kappa(v),i,j$, gives
\[
 b_j(v)=a_{ij}(v)b_i(v).                                    \tag{*}
\]
The two endpoints of an arrow may have different reference patches. No common reference patch is being assumed.

\emph{Step 2: obtain literal matching labels.} Define
\[
 \widetilde c_i(f)=b_i(v)^{-1}c_i(f)f^*(b_i(w))
 \quad(f:v\to w\text{ in }U_i).
\]
This is a gauge transform and hence a cocycle on $U_i$. If the arrow lies also in $U_j$, substitute the original overlap equation and (*) at its two endpoints:
\[
\begin{aligned}
 \widetilde c_j(f)
 &=b_i(v)^{-1}a_{ij}(v)^{-1}
   a_{ij}(v)c_i(f)[f^*a_{ij}(w)]^{-1}
   f^*(a_{ij}(w)b_i(w))\\
 &=b_i(v)^{-1}c_i(f)f^*(b_i(w))
 =\widetilde c_i(f).
\end{aligned}
\]
Every cancellation is between neighboring inverse factors. Commutativity is not required.

\emph{Step 3: construct the global cocycle.} Every arrow is contained in a patch, again by inserting an identity in a composable pair. Define $c_f$ to be $\widetilde c_i(f)$ in any such patch. Step 2 proves independence. For an identity arrow, choose a patch through its view to obtain $c_{1_v}=1$. For $f:v\to w$ and $g:w\to z$, composition coverage supplies a patch containing all three vertices. Fullness places $f$, $g$, and $g\circ f$ in that same patch. Its cocycle law therefore proves
\[
 c_{g\circ f}=\widetilde c_i(g\circ f)
 =\widetilde c_i(f)f^*(\widetilde c_i(g))=c_ff^*(c_g).
\]
This is the exact point where composition coverage, rather than arrow coverage alone, is used.

Undoing the normalization proves
\[
 b_i(v)c_f[f^*(b_i(w))]^{-1}=c_i(f).
\]
Together with (*), these gauges constitute an isomorphism from the restriction of $c$ to the supplied descent datum. They implement its original overlaps, proving essential surjectivity of restriction.

\emph{Step 4: retain every morphism.} Let $c,d$ be global cocycles. Their canonical restrictions have identity overlap gauges. A morphism between those restrictions is consequently a family $r_i$ satisfying $r_j(v)=r_i(v)$ on each overlap. Assemble $r_v$ from any containing patch. For an arrow choose a patch containing both endpoints. Its gauge equation proves
\[
 d_f=r_vc_f[f^*(r_w)]^{-1}.
\]
Thus $r$ is a global gauge. Its restriction is the original family. Conversely, assembling the restrictions of a global gauge preserves every coordinate and returns that gauge. Restriction is therefore bijective on each Hom set, not merely injective on isomorphism classes. This is full faithfulness.

\emph{Step 5: obtain an equivalence.} For each descent object choose the global cocycle and isomorphism constructed above. For an arrow between descent objects, conjugate it by these two chosen isomorphisms and use the unique preimage under the Hom bijection of Step 4. This defines the arrow map of a quasi-inverse. Uniqueness of the preimage verifies its identity and composition laws, and the chosen isomorphisms provide the comparison to the identity functor. Hence the restriction functor is an equivalence of groupoids. Different patch choices can alter the representative but not this conclusion.
\end{proof}
\source{KS34}

\subsection{The correct uniqueness statement}
Suppose \((c,b_i)\) and \((c',b'_i)\) realize the same descent datum. The only possible compatible comparison is
\[
 g_v=b'_i(v)^{-1}b_i(v),
\]
using any patch through \(v\). The overlap identities make it independent of the patch, and \(b'_ig=b_i\). It is therefore the unique global comparison respecting the fixed local identifications.

This is not a statement that the underlying cocycle has no automorphisms. Those automorphisms can reappear when the local identifications are forgotten. Nor does the construction choose one representative independently of every reference patch. It proves that the choices are related by the appropriate unique comparison.

\subsection{A failed triple}
Let \(t\ne1\) be an involution and ask for frames \(b_0,b_1,b_2\) satisfying
\[
 b_1=tb_0,\qquad b_2=tb_1,\qquad b_2=tb_0.
\]
The first two give \(b_2=b_0\), while the third forces \(t=1\). Each displayed transition is individually invertible, but they cannot be the overlap identifications of a global frame. The defect lies in the triple relation.

\plate{07_cover}{Object coverage, arrow coverage, and composition coverage are distinct. The proper two-view patches on a three-view chain see every arrow but no patch sees the relation \(0\to1\to2\). The four proper three-view patches on a four-view chain do cover every composable pair.}{fig:cover}

\chap{A genuine stack on the composition site}\label{w01:sec:stack}
The preceding theorem can be placed in a standard site, rather than called stack-like. We use the usual effective-descent meaning of a stack~\cite{w01:stacks-stack,w01:mathlib-stack}. The earlier construction of the composition site is preserved in the cumulative source release~\cite{KSpace020}. The base of this site is the inclusion poset of full patches
\[
 \mathcal P(\V)=(\operatorname{Set}(\Ob\V),\subseteq).
\]
This patch category is different from the original category of views.

\subsection{The topology is defined without assuming effectivity}
For a composable pair \(q=(v\xrightarrow f w\xrightarrow g z)\), let its support be \(|q|=\{v,w,z\}\). A sieve \(\mathcal R\) on \(W\) is covering when
\begin{equation}\label{w01:eq:site}
 |q|\subseteq W\quad\Longrightarrow\quad
 (|q|\hookrightarrow W)\in\mathcal R
 \quad\text{for every composable }q.
\end{equation}
This condition depends only on the view category, not on the coefficient groups or on a promised global realization.

\begin{proposition}[The composition topology]\label{w01:KS35}
Condition~\eqref{w01:eq:site} defines a Grothendieck topology \(J_{\mathrm{comp}}\). The sieve generated by a family of inclusions \(U_i\subseteq W\) is covering exactly when the family covers every composition support in \(W\).
\end{proposition}
\begin{proof}
In the inclusion poset, identify a sieve on $W$ with a downward-closed collection of subsets of $W$. Pullback along $Z\subseteq W$ consists of those subsets of $Z$ that were already members of the original sieve. We verify the three topology axioms using this description.

The maximal sieve contains every subset of $W$, hence every composition support. For stability under pullback, let $\mathcal R$ cover $W$ and let $q$ be a composable pair whose support lies in $Z\subseteq W$. The same pair lies in the full patch $W$, so $|q|\in\mathcal R$. Since $|q|\subseteq Z$, it belongs to the pulled-back sieve on $Z$. Thus that sieve covers $Z$.

For transitivity, suppose $\mathcal R$ covers $W$, and that for every $U\in\mathcal R$ the pullback of a sieve $\mathcal T$ to $U$ covers $U$. Fix a composable pair $q$ in $W$. Its support $S=|q|$ belongs to $\mathcal R$. Since patches are full, $q$ is also a composable pair in $S$. The covering condition for the pullback of $\mathcal T$ to $S$ therefore puts the identity inclusion $S\subseteq S$ in that pullback. By the definition of pullback, this says $S\in\mathcal T$. It holds for every $q$, so $\mathcal T$ covers $W$.

Finally, the sieve generated by $U_i\subseteq W$ consists exactly of the subpatches $Z$ contained in at least one $U_i$. One inclusion follows because a sieve contains all restrictions of its generators. The reverse inclusion follows because this collection is itself downward closed and contains all generators, hence is the smallest such sieve. Consequently a support belongs to the generated sieve exactly when some $U_i$ contains all its endpoints. This proves the family characterization. When $W$ is empty, there are no composable pairs to test, so even the empty sieve is covering.
\end{proof}
\source{KS35}
Intersections of a covering family with a subpatch remain covering. Replacing each member by a covering family again gives a cover. Identities imply coverage of single views and arrows. The empty patch admits the empty cover.

\subsection{The actual patch pseudofunctor}
On a patch \(W\), use
\[
 \mathfrak K_G(W)=Z^1(\V|_W;G|_W)//\prod_{v\in W}G_v.
\]
Restriction keeps the existing cocycle values and gauge values on the smaller patch. It first gives a strict category valued functor on the opposite patch poset. Its standard pseudofunctor form has identity comparison isomorphisms, with the required coherence laws.

\begin{theorem}[Stackhood on the composition site]\label{w01:KS36}
The patch pseudofunctor \(\mathfrak K_G\) is a stack for \(J_{\mathrm{comp}}\). It satisfies the standard condition of descent for morphisms and effective descent for objects on every covering sieve.
\end{theorem}
\begin{proof}
We use the equivalence-of-descent-categories formulation of stackhood for the already constructed patch pseudofunctor. Its restriction maps act on actual cocycle labels and gauge values. Their identity and composition laws have been proved, so the descent condition is applied to a specified pseudofunctor, not assumed as part of its definition.

\emph{From standard descent data to overlap labels.} For a covering family $(U_i\subseteq W)$, standard descent data provide local objects and comparison gauges on common subpatches, natural under further restriction. At a view $v\in U_i\cap U_j$, restrict the comparison to the singleton patch $\{v\}$ and call its value $a_{ij}(v)$. To verify the gauge equation along $f:v\to w$ in an overlap, use the comparison on $U_i\cap U_j$, which is a full patch containing the arrow. Naturality identifies its two endpoint values with the singleton values. Its own gauge equation then becomes \eqref{w01:eq:localgauge}. Evaluating the standard triple-comparison identity at a singleton gives \eqref{w01:eq:triple}. Thus these labels form the concrete descent datum of Theorem~\ref{w01:KS34}.

\emph{From the concrete realization back to standard data.} By Theorem~\ref{w01:KS34} there is a global cocycle $c$ and local gauges $b_i$ implementing these overlaps. On any common subpatch $Z\subseteq U_i\cap U_j$, the required equation between gauge arrows is an equality of their values at every $v\in Z$. At such a view it is $b_j(v)=a_{ij}(v)b_i(v)$, already proved by the construction. Equality of coordinate functions proves equality of the arrows on $Z$. Thus every standard common-subpatch equation holds, not only the equations on singleton tests. This gives an isomorphism from the standard restriction of $c$ to the original standard descent object.

\emph{Morphisms.} A standard morphism between restrictions of global objects has local gauge components. Its comparison equations at singleton patches show that these components agree on overlaps. The Hom gluing map from Theorem~\ref{w01:KS34} yields a unique global gauge. Conversely, a global gauge restricts to those components and satisfies all common-subpatch equations. Restriction and gluing are inverse on every Hom set. Standard restriction is therefore fully faithful as well as essentially surjective, hence an equivalence.

\emph{Every covering sieve.} Let $\mathcal R$ be an arbitrary covering sieve on $W$. Index a family by all its member inclusions $U\subseteq W$. Each composition support belongs to this family by the covering definition, so it is a composition cover. Its generated sieve is exactly $\mathcal R$: one inclusion uses that $\mathcal R$ is downward closed, and the other uses each member as its own generator. The family argument therefore proves the descent equivalence on the original sieve. Applying it to every covering sieve proves both descent of morphisms and effectiveness of objects. These are the required standard stack conditions \cite{w01:stacks-stack,w01:mathlib-stack}.
\end{proof}
\source{KS36}

\subsection{The cover is nontrivial, but specific}
On a four-view chain, take the four patches obtained by deleting one vertex. All patches are proper, yet every composable pair has at most three endpoints and lies in one of them. The theorem genuinely glues pieces smaller than the whole object.

On the three-view chain, the analogous proper patches cover each object and each arrow but miss the support of \(0\to1\to2\). They do not form a cover in this topology. Consequently the theorem is neither vacuous nor an unrestricted gluing principle.

\begin{scopebox}
\textbf{Exact scope.} This is an ordinary stack of strict group valued cocycle realizations on a specified combinatorial site. It is not an infinity-stack, a universal heterogeneous atlas, or an arithmetic existence theorem. The stack theorem glues coherent cocycles with their overlap isomorphisms. It does not assert that every resulting cocycle has a global trivialization.
\end{scopebox}

\chap{Equivalent presentations and identified boundaries}\label{w01:sec:relative}
\subsection{Transporting the same question}
Let \(H:\V\to\W\) be part of a category equivalence, with inverse \(L\) and counit \(\varepsilon:HL\Rightarrow\id_\W\). Pull a view system \(F\) on \(\W\) back along \(H\). Sampling a global section gives \((H^*x)_v=x_{Hv}\).

\begin{proposition}[Equivalence of section spaces]\label{w01:KS37}
Pullback induces \(\Gamma(F)\simeq\Gamma(H^*F)\). If \(U\subseteq\Ob\W\) is closed under isomorphism and \(U'=H^{-1}U\), it also induces
\[
 \Ext_U^F(s)\simeq\Ext_{U'}^{H^*F}(H^*s).
\]
Existence and uniqueness of the prescribed extension are preserved and reflected.
\end{proposition}
\begin{proof}
Write the unit of the equivalence as $\eta:I_\V\Rightarrow LH$, and take the unit and counit with their triangle identities. Set $t_w=\varepsilon_w^{-1}:w\to HLw$. Given $y\in\Gamma(H^*F)$, define
\[
 (Ry)_w=F(t_w)y_{Lw}.
\]
For an arrow $f:w\to w'$, naturality of the inverse counit states
\[
 HL(f)\,t_w=t_{w'}f.
\]
Contravariance of $F$ and coherence of $y$ therefore give
\[
\begin{aligned}
 F(f)(Ry)_{w'}
 &=F(f)F(t_{w'})y_{Lw'}\\
 &=F(t_w)F(HL(f))y_{Lw'}
 =F(t_w)y_{Lw}=(Ry)_w.
\end{aligned}
\]
Thus recovery gives an actual coherent section.

If $x\in\Gamma(F)$, coherence along $t_w$ gives
\[
 (RH^*x)_w=F(t_w)x_{HLw}=x_w.
\]
For the other composite, the triangle identity says $t_{Hv}=H(\eta_v)$. Coherence of $y$ along $\eta_v:v\to LHv$ yields
\[
 (H^*Ry)_v=F(t_{Hv})y_{LHv}=F(H\eta_v)y_{LHv}=y_v.
\]
These coordinate equations prove both inverse identities.

For the relative claim, pullback clearly sends an extension of $s$ to an extension of $H^*s$ on $U'=H^{-1}U$. Conversely suppose $y$ extends $H^*s$. If $w\in U$, the isomorphism $w\cong HLw$ and isomorphism closure imply $HLw\in U$. Hence $Lw\in U'$ and $y_{Lw}=s_{HLw}$. Both endpoints of $t_w$ lie in $U$, so partial coherence gives
\[
 (Ry)_w=F(t_w)s_{HLw}=s_w.
\]
Recovery therefore preserves the required boundary. The two inverse identities remain valid on the subsets of extensions. Bijections preserve nonemptiness and identify any two elements exactly when their images are equal, proving preservation and reflection of existence and uniqueness.
\end{proof}
\source{KS37}
The coefficients really are pulled back. This does not compare unrelated coefficient systems simply because their diagrams look alike. Isomorphism closure is a sufficient general hypothesis for the relative statement. The theorem does not assert that every unsaturated domain fails.

For group coefficients, the invisible coherent groups \(H_U\) are transported by a multiplicative equivalence, and the parameterizations \(x_0h\) commute with pullback. Thus feasibility and ambiguity are both retained. This is more than a comparison of the number of extensions. It is not an assertion that every possible based gauge orbit set is presentation independent.

\subsection{Why a boundary must retain its identification}
Let \(R:\mathcal C\to\mathcal D\) be a functor between groupoids, and fix \(b\in\mathcal D\). A realization over \(b\) should include a chosen isomorphism to \(b\), rather than require literal equality of representatives.

\begin{definition}[Marked realization groupoid]
The objects of \(\mathcal E_b(R)\) are pairs \((x,\phi)\), with \(x\in\mathcal C\) and \(\phi:Rx\xrightarrow{\sim}b\). An arrow \((x,\phi)\to(y,\psi)\) is an arrow \(a:x\to y\) with \(\psi R(a)=\phi\).
\end{definition}
Composition and inverses preserve this equation, so this is a groupoid. It is the explicit groupoid homotopy fiber construction, without invoking a higher categorical interface.

\begin{proposition}[Existence and invisible automorphisms]\label{w01:KS38}
The groupoid \(\mathcal E_b(R)\) is nonempty exactly when \(b\) is in the essential image of \(R\). An automorphism of \((x,\phi)\) is an automorphism \(a\) of \(x\) satisfying \(R(a)=1_{Rx}\).
\end{proposition}
\begin{proof}
The first assertion is the object definition. For the second, the boundary equation is \(\phi R(a)=\phi\). Cancel the isomorphism \(\phi\). Conversely \(R(a)=1\) makes the equation hold.
\end{proof}
\source{KS38}
This retains precisely the symmetries invisible at the identified boundary. It avoids freezing arbitrary representative coordinates and then mistaking the result for an invariant realization problem.

\plate{08_marked}{The chosen boundary identification is part of a realization. A comparison must commute with it. Under an equivalent presentation, the comparison square may commute through an isomorphism rather than a literal equality, and the marked realization groupoid is still transported correctly.}{fig:marked}

\subsection{Weakly commuting squares are enough}
Suppose \(E:\mathcal C\to\mathcal C'\) and \(K:\mathcal D\to\mathcal D'\) are equivalences, with functors \(R,R'\) and a natural isomorphism
\[
 \sigma:KR\xRightarrow{\sim}R'E.
\]
The square is not required to commute literally.

\begin{theorem}[Invariance of the marked realization problem]\label{w01:KS39}
The map
\[
 (x,\phi)\longmapsto(Ex,K(\phi)\sigma_x^{-1}),\qquad a\longmapsto E(a)
\]
defines an equivalence \(\mathcal E_b(R)\simeq\mathcal E_{Kb}(R')\).
\end{theorem}
\begin{proof}
For an object $(x,\phi)$ put $\beta_x=K(\phi)\sigma_x^{-1}:R'Ex\to Kb$. This is an isomorphism of the required type. If $a:(x,\phi)\to(y,\psi)$, naturality of $\sigma$ says
\[
 R'E(a)\sigma_x=\sigma_yKR(a),
 \qquad \sigma_y^{-1}R'E(a)=KR(a)\sigma_x^{-1}.
\]
Consequently
\[
 \beta_yR'E(a)
 =K(\psi)KR(a)\sigma_x^{-1}
 =K(\psi R(a))\sigma_x^{-1}
 =K(\phi)\sigma_x^{-1}=\beta_x.
\]
So $E(a)$ is a marked arrow. Identity and composition are preserved because the underlying arrow map is that of the functor $E$.

To prove full faithfulness, start with a marked arrow $u:Ex\to Ey$ between the transported objects. Full faithfulness of $E$ gives a unique $a:x\to y$ with $E(a)=u$. Its marked equation, rewritten by the naturality identity above, is
\[
 K(\psi R(a))\sigma_x^{-1}=K(\phi)\sigma_x^{-1}.
\]
Cancel the isomorphism on the right and use faithfulness of $K$ to obtain $\psi R(a)=\phi$. Thus the lifted arrow is marked. Uniqueness of the underlying lift also proves uniqueness as a marked arrow, giving a bijection on every Hom set.

For essential surjectivity, let $(y,\psi)$ be a target realization. Choose $x$ and an isomorphism $i:Ex\to y$, using essential surjectivity of $E$. Fullness of $K$ lifts the well-typed composite
\[
 KRx\xrightarrow{\sigma_x}R'Ex
 \xrightarrow{R'(i)}R'y\xrightarrow{\psi}Kb
\]
to an arrow $\phi:Rx\to b$. Since $\mathcal D$ is a groupoid, $\phi$ is automatically an isomorphism. Its image satisfies $K(\phi)=\psi R'(i)\sigma_x$, hence $\beta_x=\psi R'(i)$. This is precisely the condition for $i$ to be an arrow from the transported realization to $(y,\psi)$. It is an isomorphism because all categories involved are groupoids.

We have verified full faithfulness and essential surjectivity of the specified transport functor. Choosing these preimages and lifting arrows through the Hom bijections constructs a quasi-inverse, as in Theorem~\ref{w01:KS34}, proving the claimed equivalence. No literal equality $KR=R'E$ was used.
\end{proof}
\source{KS39}
Apply this to the actual restriction functors between cocycle patch groupoids and the equivalences induced by an equivalent view presentation. The full realization problem, including comparison witnesses and automorphisms, is transported.

Replacing \(b\) by an isomorphic boundary \(b'\) also gives an equivalence, by composing the identification with \(b\to b'\). For \(R=\id\), the marked realization groupoid has center \((b,1_b)\), and between \((x,\phi)\) and \((y,\psi)\) there is exactly one compatible arrow \(\psi^{-1}\phi\). This is a useful example of contractible realization data, not a claim that the original groupoid has no symmetries.

%
\chap{A boundary identification is data}\label{w01:sec:boundary-lab}
The groupoid formulation can seem more elaborate than a set of equivalence classes until a change of presentation is examined closely. A two-view example is enough to show what is lost by freezing representatives instead of retaining their comparison maps. It also explains why the marked realization construction uses an identification at the boundary.

\subsection{Duplicate a view without adding information}
Let the original view category have one object and only its identity arrow. Replace it by a category with two objects, \(0\) and \(1\), and exactly one arrow between each ordered pair. These arrows are inverse isomorphisms. The two categories are equivalent: selecting object zero and forgetting the duplicate give inverse equivalences up to the evident isomorphism.

Use a constant group \(H\) as coefficients, with identity pullback homomorphisms. A cocycle on the duplicated category is specified by its label \(r\in H\) on the arrow \(0\to1\). Its reverse label is \(r^{-1}\), and identity labels are one. A gauge \((a_0,a_1)\) carries \(r\) to
\begin{equation}\label{w01:eq:two-copy-gauge}
 r'=a_0ra_1^{-1}.
\end{equation}
Every \(r\) is isomorphic to the trivial cocycle, for example with gauge \((1,r)\). The automorphisms of \(r\) are the pairs
\[
 (a_0,r^{-1}a_0r),\qquad a_0\in H.
\]
Thus the unframed groupoid has one isomorphism class but retains a copy of \(H\) as the automorphism group of each object. This is compatible with the original one-view coefficient groupoid, which has one object and automorphism group \(H\).

\subsection{Freezing both representative gauges breaks that comparison}
Now require a based gauge to be the identity at every view. On the duplicated category the only permitted gauge is \((1,1)\). Equation~\eqref{w01:eq:two-copy-gauge} then carries \(r\) only to itself. Distinct labels cannot be compared.

Restrict to the selected view zero. Every cocycle becomes the same one-view identity cocycle. The distinction between \(r\) and \(1\) has disappeared in the target, even though the fully framed source has no comparison arrow between them.

\begin{proposition}[Full representative framing is not invariant]\label{w01:KS68}
For a nontrivial coefficient group, the restriction from the fully framed duplicated model to the fully framed single-view model need not be full, and hence need not be an equivalence. This failure occurs even though the underlying view categories are equivalent and the full prescribed domains are closed under isomorphism.
\end{proposition}
\begin{proof}
Choose \(r\ne1\). In the fully framed duplicated model there is no arrow from \(r\) to \(1\), because the only allowed gauge leaves \(r\) unchanged. After restriction to view zero, both become the same cocycle. There is an identity arrow between their images. That target arrow has no preimage, so the functor is not full. Fullness is necessary for an equivalence.
\end{proof}
\source{KS68}
The failure is not repaired by declaring the two objects equivalent as sets of labels. The issue is exactly the missing arrow. Nor does it contradict the theorem for marked relative realizations. That theorem does not freeze every arbitrary representative coordinate. It transports an actual boundary object together with an identification to it.

\subsection{The marked fiber keeps the comparison that matters}
In the same example, let \(R\) restrict an unframed duplicated cocycle to view zero. Fix the unique boundary object. A marked realization has two pieces of data:
\[
 (r,\phi),\qquad r\in H,\quad\phi\in H.
\]
The element \(\phi\) is the chosen identification of the restricted object with the fixed boundary. It is not discarded just because the boundary has only one object: that object still has many automorphisms.

A comparison from \((r,\phi)\) to \((r',\psi)\) is a gauge \((a_0,a_1)\) satisfying both the cocycle equation and the boundary equation
\[
 r'=a_0ra_1^{-1},\qquad \psi a_0=\phi.
\]
These equations determine it uniquely:
\begin{equation}\label{w01:eq:marked-two-copy}
 a_0=\psi^{-1}\phi,\qquad a_1=(r')^{-1}a_0r.
\end{equation}
Substituting the formulas proves both equations without commuting any factors. Thus in this example there is exactly one identification-preserving arrow between any two marked realizations. The marked groupoid is nonempty and equivalent to the terminal groupoid, although its raw object set has many elements.

This is a worked two-view model of the marked transport mechanism. The generic groupoid construction and its equivalence theorem are Proposition~\ref{w01:KS38} and Theorem~\ref{w01:KS39}. Formula~\eqref{w01:eq:marked-two-copy} is checked in the independent finite suite for \(H=S_3\), retaining the order of multiplication.

\subsection{Four meanings of uniqueness}
The example separates four statements that are often compressed into the word unique.
\begin{center}
\begin{tabularx}{\linewidth}{@{}p{.28\linewidth}X@{}}
\toprule
Statement & What it retains\\
\midrule
One literal object & No different representative is present in the specified object set.\\
One isomorphism class & Different representatives may remain, as may their automorphisms.\\
A chosen realization & One object is selected, but no uniqueness follows from the choice.\\
One compatible comparison & The comparison respecting fixed identifications is unique, even when many representatives exist.\\
\bottomrule
\end{tabularx}
\end{center}
The unframed duplicated groupoid has one isomorphism class and nontrivial automorphisms. Its marked relative fiber has unique compatible comparisons. Its fully framed representative groupoid can instead have many mutually incomparable objects. These are three different constructions, not three descriptions of the same object with different terminology.

A descent theorem typically uses the last notion: two global realizations of the same specified local datum are related by a unique comparison respecting that datum. It does not force their underlying labels to be literally equal, or erase automorphisms after the local identifications have been forgotten.

\begin{insight}
Boundary data are not only values. In a symmetry-sensitive problem they include the identification with those values. Retaining that identification is what allows a relative realization problem to survive an equivalence of presentations.
\end{insight}
%
\chap{Coherence need not mean removable phase}\label{w01:sec:phase}
The preceding descent theory starts with transition data that already satisfy their composition laws. It is useful to see, in a completely finite calculation, how those laws can hold while a further simplification remains impossible. The following model separates \emph{coherent composition} from \emph{a choice of coordinates that removes every phase}.

The coefficient group and the degree of the data matter. The cocycles in Section~\ref{w01:sec:stack} label individual arrows in a view category. Here a phase is attached to a \emph{pair} of group elements. These are different constructions. The finite example is not obtained by renaming the earlier section obstruction as a general second cohomology group.

\subsection{A two-bit phase law}
Write \(\mathbf F_2=\Z/2\Z\) additively, and let
\[
 G=\mathbf F_2^2,\qquad x=(x_1,x_2),\qquad
 c(x,y)=x_2y_1.
\]
All entries and operations in this subsection lie in \(\mathbf F_2\). In particular minus and plus agree, although retaining a minus sign in the coboundary formula helps explain its origin.

\begin{proposition}[A normalized associative phase]\label{w01:KS80}
The phase vanishes when either argument is zero and satisfies
\begin{equation}\label{w01:eq:phase-cocycle}
 c(x,y)+c(x+y,z)=c(y,z)+c(x,y+z).
\end{equation}
There is no function \(a:G\to\mathbf F_2\) such that
\begin{equation}\label{w01:eq:phase-flatten}
 c(x,y)=a(x)+a(y)-a(x+y)\quad\text{for every }x,y\in G.
\end{equation}
\end{proposition}
\begin{proof}
Normalization follows from multiplication by zero. Expanding the two sides of \eqref{w01:eq:phase-cocycle} gives, respectively,
\[
 x_2y_1+(x_2+y_2)z_1,
 \qquad y_2z_1+x_2(y_1+z_1),
\]
which are equal by distributivity.

Every expression \(a(x)+a(y)-a(x+y)\) is symmetric in \(x,y\), because \(G\) is abelian. With \(e_1=(1,0)\) and \(e_2=(0,1)\), however,
\[
 c(e_1,e_2)=0,\qquad c(e_2,e_1)=1.
\]
This contradicts the symmetry required by \eqref{w01:eq:phase-flatten}.
\end{proof}
\source{KS80}
The proof rules out all sixteen possible scalar functions \(a\), not just linear functions or selected trial gauges. We derive the matrix interpretation and the group construction below.

\plate{30_phase}{The entry in row $x$ and column $y$ is $c(x,y)=x_2y_1$. The two entries singled out in the text, $c(e_1,e_2)=0$ and $c(e_2,e_1)=1$, already obstruct every scalar flattening. Associativity still holds for every triple.}{fig:phase}

\subsection{The phase is visible in actual matrices}
Over \(\R\), define
\[
 X=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 Z=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\qquad
 U_{(p,q)}=X^pZ^q\quad(p,q\in\{0,1\}).
\]
Direct multiplication gives \(X^2=Z^2=I\) and \(ZX=-XZ\). Moving \(Z^{x_2}\) past \(X^{y_1}\) therefore yields
\begin{equation}\label{w01:eq:phase-matrices}
 U_xU_y=(-1)^{c(x,y)}U_{x+y}.
\end{equation}
For example \(U_{e_1}U_{e_2}=XZ\), while \(U_{e_2}U_{e_1}=-XZ\). The two-bit labels add commutatively, but their chosen matrix lifts do not commute.

Associativity of three lifted matrices requires the same total sign on both parenthesizations. Equation~\eqref{w01:eq:phase-cocycle} is exactly that requirement:
\[
 (U_xU_y)U_z
 =(-1)^{c(x,y)+c(x+y,z)}U_{x+y+z},
\]
\[
 U_x(U_yU_z)
 =(-1)^{c(y,z)+c(x,y+z)}U_{x+y+z}.
\]
Thus a nonzero phase is not automatically a failed associativity law. It can be the data that make the composition law explicit.

Changing lifts to \(U'_x=(-1)^{a(x)}U_x\) changes the phase to
\[
 c'(x,y)=c(x,y)+a(x)+a(y)-a(x+y).
\]
No such change makes \(c'\) vanish identically. The antisymmetric part is unchanged by every scalar change of lift. In this model it is
\[
 \kappa(x,y)=c(x,y)-c(y,x)
            =x_2y_1-y_2x_1.
\]
This is a directly observable obstruction certificate for the model. Its nonzero value at \((e_1,e_2)\) is enough, without a search over gauges.

The same symmetry argument rules out removing this sign multiplier by arbitrary nonzero complex scalar lifts as well. A multiplicative scalar coboundary \(b(x)b(y)/b(x+y)\) on an abelian group is symmetric, whereas the multiplier in \eqref{w01:eq:phase-matrices} is not.

\subsection{Retaining the phase restores an ordinary multiplication law}
Instead of trying to discard the phase, include it in the state. On the eight-element set \(\widetilde G=\mathbf F_2\times G\), put
\begin{equation}\label{w01:eq:central-extension}
 (a,x)\cdot(b,y)=(a+b+c(x,y),x+y).
\end{equation}
The first coordinate of the left-associated product of three elements is
\(a+b+d+c(x,y)+c(x+y,z)\). The right-associated coordinate is
\(a+b+d+c(y,z)+c(x,y+z)\). Equation~\eqref{w01:eq:phase-cocycle} proves equality. Normalization gives identity \((0,0)\), and
\[
 (a,x)^{-1}=(a+c(x,x),x).
\]
Both inverse products are the identity because \(x+x=0\) and arithmetic is modulo two. Hence \eqref{w01:eq:central-extension} defines a group.

Projection \((a,x)\mapsto x\) is a homomorphism onto \(G\). Its kernel is \(\{(0,0),(1,0)\}\), which commutes with every element. The map
\[
 (a,x)\longmapsto(-1)^aU_x
\]
is a homomorphism by \eqref{w01:eq:phase-matrices}. Its eight matrices are distinct: they are \(\pm I,\pm X,\pm Z,\pm XZ\). It is therefore faithful. The phase extension is not an assertion that \(G\) itself has acquired an ordinary representation with these same lifts. The represented group has changed.

\begin{insight}
\textbf{A precise form of retaining the obstruction.} The original four labels do not support a phase-free multiplication of the chosen matrices. Keeping one additional bit gives an eight-element multiplication that does. This repairs the description by retaining information, not by proving that the original phase was a coboundary.
\end{insight}

\subsection{How this example fits the realization calculus}
There are three different questions in this small model. First, the phase satisfies the associativity relation. Second, scalar changes cannot trivialize it. Third, an enlarged state that retains the phase admits an ordinary multiplication law. Each question has a complete answer, but their answers are not interchangeable.

The example illustrates why an obstruction should be attached to the allowed changes and to a specified presentation problem. Enlarging the presentation can be mathematically productive, but it changes what is being realized and what information is carried. No general theorem that every obstruction can be removed by a finite enlargement is claimed. The finite checker enumerates all group triples, all scalar gauges, and all multiplication triples in \(\widetilde G\), independently of the symmetry proof above.
%
\partnote{The geometry of exact realization}{A categorical space of realizations does not come with a numerical distance by default. In a declared linear model, the compatibility equations become a bounded operator. Closed range, holonomy, and conditioning then determine what small residuals actually guarantee.}
\section{Graph views, holonomy, and reconstruction}\label{w01:sec:graph}
\subsection{Actual transports on a finite graph}
Let a finite connected simple graph have vertex set \(V\), root \(o\), and a chosen route \(p_i:o\to i\) for every vertex, with the route at \(o\) empty. Use a common real normed fiber \(H\). An inverse consistent connection assigns continuous linear equivalences \(\tau_{ij}\), with \(\tau_{ji}=\tau_{ij}^{-1}\). Our convention is that \(\tau_{ij}\) carries the value at \(j\) into the coordinates at \(i\).

The candidate and residual spaces are finite products with maximum norms:
\[
 E=\prod_{i\in V}H,\qquad
 R=\prod_{(i,j)\in\vec E}H,\qquad
 (dx)_{ij}=\tau_{ij}x_j-x_i.
\]
Both orientations of an edge are retained. If \(M\) bounds the norms of all measured edge maps, then \(\norm d\le M+1\). The empty edge case has the usual zero residual.

Distinct walks are retained as arrows of the view category. The product along a walk \(q=(i_0,\ldots,i_m)\) is
\[
 T_q=\tau_{i_0i_1}\cdots\tau_{i_{m-1}i_m}.
\]
Concatenation gives the restriction composition law. An exact vertex family defines a coherent walk-view section, and a coherent walk-view section satisfies every edge equation. Thus this graph construction returns to the original ambient realization type rather than creating a disconnected numerical model.

\subsection{Transported residuals and path gains}
\begin{proposition}[The path telescope]\label{w01:KS40}
For a walk \(q=(i_0,\ldots,i_m)\),
\[
 T_qx_{i_m}-x_{i_0}
 =\sum_{k=0}^{m-1}
 (\tau_{i_0i_1}\cdots\tau_{i_{k-1}i_k})(dx)_{i_ki_{k+1}}.
\]
The empty prefix is the identity. If \(\gamma(q)\) is the sum of the products of preceding edge norms, then
\[
 \norm{T_qx_{i_m}-x_{i_0}}\le\gamma(q)\norm{dx}_\infty.
\]
\end{proposition}
\begin{proof}
Write \(U_0=I\) and \(U_k=\tau_{i_0i_1}\cdots\tau_{i_{k-1}i_k}\) for \(1\le k\le m\). The transport convention makes every \(U_k\) a map from the fiber at \(i_k\) to that at \(i_0\). Since \(U_{k+1}=U_k\tau_{i_ki_{k+1}}\), the \(k\)-th transported defect is
\[
 U_k(dx)_{i_ki_{k+1}}
 =U_{k+1}x_{i_{k+1}}-U_kx_{i_k}.
\]
Summing over \(k=0,\ldots,m-1\) cancels each interior value once with each sign. The remaining terms are \(U_mx_{i_m}-U_0x_{i_0}=T_qx_{i_m}-x_{i_0}\), proving the identity with its actual ordered products. For an empty walk both sides are zero.

The triangle inequality and the operator norm bound now give
\[
 \norm{T_qx_{i_m}-x_{i_0}}
 \le\sum_{k=0}^{m-1}\norm{U_k}\norm{(dx)_{i_ki_{k+1}}}
 \le\left(\sum_{k=0}^{m-1}\prod_{j=0}^{k-1}\norm{\tau_{i_ji_{j+1}}}\right)\norm{dx}_\infty.
\]
The bracket is \(\gamma(q)\), with the empty product equal to one. Repeated vertices or edges do not affect the cancellation. Reordering the edge maps would, in general, invalidate it.
\end{proof}
\source{KS40}
For isometric maps, \(\gamma(q)\le|q|\). For arbitrary bounded equivalences, route length cannot replace the amplification gain. Reversing a route can have a different gain, even though its transport is the inverse map.

\subsection{Holonomy is the remaining exactness condition}
Write \(T_i=T_{p_i}\). Reconstruction from a proposed root value is
\[
 (R_pz)_i=T_i^{-1}z.
\]
For each directed edge define the root loop operator
\[
 K_{ij}=T_i\tau_{ij}T_j^{-1},\qquad
 K=\bigcap_{(i,j)\in\vec E}\ker(K_{ij}-I).
\]
Each \(K_{ij}\) is the transport around an actual rooted loop. No flatness assumption has been made.

\begin{theorem}[Holonomy classification]\label{w01:KS41}
Evaluation at the root and reconstruction give an equivalence
\[
 K\simeq_L\ker d.
\]
A root value extends to an exact vertex family precisely when it lies in \(K\), and that extension is unique. The space \(K\) is independent of the chosen routes. Reconstruction is route independent on \(K\).
\end{theorem}
\begin{proof}
Every \(T_i\) is a continuous linear equivalence, being a finite ordered composition of such maps. Reconstruction is therefore well defined. For an edge \((i,j)\), apply \(T_i\) to its defect:
\[
 T_i\bigl(\tau_{ij}T_j^{-1}z-T_i^{-1}z\bigr)
 =T_i\tau_{ij}T_j^{-1}z-z=K_{ij}z-z.
\]
Because \(T_i\) is injective, that edge defect is zero if and only if the corresponding root loop fixes \(z\). Thus \(dR_pz=0\) holds exactly for \(z\in K\). The root route is empty, so \((R_pz)_o=z\).

Conversely, let \(x\in\ker d\). The path telescope along \(p_i\) has all zero summands, hence \(T_ix_i=x_o\) for every vertex. Applying \(T_i^{-1}\) gives \(x_i=T_i^{-1}x_o\), so \(x=R_p(x_o)\). The first part then places \(x_o\) in \(K\). We have proved both inverse equations and uniqueness of an exact extension of a root value.

The maps are linear. On the finite vertex product,
\[
 \norm{R_pz}_\infty\le\left(\max_i\norm{T_i^{-1}}\right)\norm z,
 \qquad \norm{x_o}\le\norm x_\infty.
\]
These bounds also hold on the subspaces \(K\) and \(\ker d\), proving continuity of both directions. No completeness is needed for these finite bounds.

For route independence, the proved equivalence identifies \(K\) with the image of root evaluation from the intrinsically defined space \(\ker d\). That image does not refer to any chosen routes, so every route system yields the same \(K\). For \(z\in K\), reconstruction using either system is an exact family with root \(z\), and uniqueness makes the families equal. For \(z\notin K\), this uniqueness argument does not assert equality of the two generally inconsistent reconstructed families.
\end{proof}
\source{KS41}
With isometric transports the equivalence is an isometry for the vertex maximum norm, because every reconstructed coordinate has the root norm. With general bounded equivalences, it need not be an isometry.

\plate{09_holonomy}{Tree routes reconstruct from an anchor. The remaining edges close loops and impose fixed-vector equations at that anchor. A nontrivial loop can obstruct an arbitrary seed without preventing every nonzero seed from extending. The fixed space, rather than the identity of the whole loop operator, is the relevant realization condition.}{fig:holonomy}

\subsection{Prescribed observations remain visible}
If a prescribed vertex set \(U\) contains \(o\), a candidate \(x\) has an exact repair preserving \(x|_U\) precisely when
\[
 x_o\in K\quad\text{and}\quad (R_px_o)|_U=x|_U.
\]
Necessity follows from the classification. Sufficiency is the reconstructed family itself. The source identifies this criterion with the earlier obstruction class in \(R/d(\ker p_U)\). A graph seed test is therefore an instance of the same protected correction problem, not a replacement for it.

\chap{Closed range is the stability boundary}\label{w01:sec:closed}
\subsection{Projection exists before a residual estimate}
Let \(E\) be a real Hilbert space and \(R\) a real Banach space. Let \(D:E\to R\) be continuous linear. The kernel \(K=\ker D\) is closed, so its orthogonal projection \(q=P_K\) exists~\cite{w01:mathlib-projection}.

\begin{proposition}[Exact orthogonal repair]\label{w01:KS42}
For every \(x\in E\),
\[
 D(qx)=0,\quad q^2=q,\quad\norm{qx}\le\norm x,
\]
and \(qx\) is the unique closest point to \(x\) in \(K\).
\end{proposition}
\begin{proof}
Boundedness of \(D\) makes \(K=\ker D\) closed. Lemma~\ref{w01:lem:projection-tool} constructs \(q=P_K\) and gives the orthogonal decomposition \(x=qx+(x-qx)\). The first term belongs to \(K\), so \(Dqx=0\). Projection fixes every point of \(K\), giving \(q(qx)=qx\).

Pythagoras applied to that decomposition gives \(\norm x^2=\norm{qx}^2+\norm{x-qx}^2\), hence \(\norm{qx}\le\norm x\). For any \(y\in K\), the vector \(qx-y\) lies in \(K\), whereas \(x-qx\) lies in its orthogonal complement. Consequently
\[
 \norm{x-y}^2=\norm{x-qx}^2+\norm{qx-y}^2\ge\norm{x-qx}^2.
\]
Equality holds only when \(\norm{qx-y}=0\), or \(y=qx\). This proves nearest-point uniqueness without any closedness assumption on \(\ran D\). Closedness of the kernel and of the range serve different purposes.
\end{proof}
\source{KS42}
No closed range assumption on \(D\) is needed for this projection. Such an assumption enters when the size of the residual is asked to control the distance to the exact space.

\begin{theorem}[Closed range and quantitative exactness]\label{w01:KS43}
The following are equivalent:
\begin{enumerate}
\item \(\ran D\) is closed.
\item There is \(C\ge0\) with \(\norm{x-qx}\le C\norm{Dx}\) for all \(x\).
\item There is \(C\ge0\) such that every \(x\) has some exact \(y\) with \(\norm{x-y}\le C\norm{Dx}\).
\end{enumerate}
When the range is closed, the least admissible constant is the operator norm of the inverse of \(D:K^\perp\to\ran D\). In the zero operator case that inverse has zero dimensional domain and its norm is zero.
\end{theorem}
\begin{proof}
Let $K=\ker D$ and $K^\perp$ carry the induced Hilbert norm. Define $D_\perp u=Du$, but regard its target as $\ran D$ with the norm inherited from $R$. It is injective: $Du=0$ puts $u$ in both $K$ and $K^\perp$, so $u=0$. It is surjective onto that target: if $r=Dx$, then $u=x-qx\in K^\perp$ and $Du=Dx=r$. Thus it is a bounded linear bijection before any continuity of its inverse is claimed.

Suppose first that the range is closed. Because $R$ is Banach, $\ran D$ is then Banach. The domain $K^\perp$ is also complete. The bounded inverse theorem, proved in Appendix~\ref{w01:app:proof-tools}, gives a bounded inverse $A=D_\perp^{-1}$. Applying it to $Dx=D(x-qx)$ yields
\[
 x-qx=A(Dx),\qquad \norm{x-qx}\le\norm A\norm{Dx}.
\]
Hence condition 2 holds. If any $C\ge0$ satisfies condition 2, then for every $r\in\ran D$ apply it to $u=Ar\in K^\perp$. Since $qu=0$, it gives $\norm{Ar}\le C\norm r$. Taking the operator norm proves $\norm A\le C$. This establishes the least constant, not just a sufficient one. If $D=0$, both $K^\perp$ and the range are zero spaces and $\norm A=0$.

Now assume condition 2. To prove closedness, take an arbitrary sequence $r_n\in\ran D$ with $r_n\to r$ in $R$. Choose $x_n$ with $Dx_n=r_n$ and put $u_n=x_n-qx_n$. Then $u_n\in K^\perp$ and $Du_n=r_n$. Applying the estimate to $u_n-u_m$ gives
\[
 \norm{u_n-u_m}\le C\norm{r_n-r_m}.
\]
Thus $(u_n)$ is Cauchy in the complete space $K^\perp$. Let its limit be $u$. Continuity gives $Du=\lim_n r_n=r$, so $r\in\ran D$. In a normed space, a set containing the limits of all its convergent sequences is closed. This proves condition 1 without presupposing that the initially unbounded inverse is continuous.

Condition 2 implies condition 3 by choosing $y=qx$. Conversely, if condition 3 supplies an exact $y$ for a given $x$, the nearest-point property of $qx$ gives
\[
 \norm{x-qx}\le\norm{x-y}\le C\norm{Dx}.
\]
The same $C$ works for all $x$, proving condition 2. This last implication does not require the selected answers $y$ to depend linearly or continuously on $x$.
\end{proof}
\source{KS43}
The last equivalence is important. A nonlinear choice of exact answers cannot bypass the failure of a uniform residual bound. Failure of closed range is not merely a defect of one selected projection algorithm.

\subsection{A small residual far from exactness}
On \(\ell^2(\N)\), index the standard basis from one and define \(De_n=n^{-1}e_n\). The map is bounded and injective, so its exact space is zero. Yet
\[
 \norm{e_n}=1,\qquad\norm{De_n}=1/n\longrightarrow0.
\]
No finite \(C\) can bound \(\dist(e_n,\ker D)\) by \(C\norm{De_n}\). The range is not closed. For example finite truncations of \((1/n)_{n\ge1}\) belong to the range and converge in \(\ell^2\), but a preimage of the limit would be the constant sequence, which does not belong to \(\ell^2\).

\plate{10_closed_range}{Residual size controls distance to the exact space only when transverse directions have a positive lower bound. The diagonal example sends unit vectors to residuals tending to zero, so no uniform inverse gain exists. Exact projection still exists.}{fig:closed}

\subsection{Norm zero versus algebraic zero}
If an additive correction image is not closed, distance to that image can vanish without actual membership. Thus an infimum of residual error can be zero while the exact protected correction is unattained. The algebraic obstruction quotient and its possible seminorm answer different questions. One must identify a closed image, compactness condition, or other attainment principle before replacing one question by the other.

\subsection{Stable repair with protected data}
The preceding orthogonal projection does not generally preserve a separately declared observable. To join the analytic theory to Section~\ref{w01:sec:protected}, let \(p:E\to S\) be continuous linear into a normed space. Define
\[
 M=\ker p,\qquad B=D|_M:M\to R,\qquad H=M\cap\ker D.
\]
The closed subspace \(M\) inherits its Hilbert structure from \(E\). A candidate \(x\) is \emph{feasible} for protected repair when an exact \(y\) with \(p(y)=p(x)\) exists. The algebraic criterion is still \(Dx\in\ran B\).

\begin{theorem}[Nearest feasible protected repair]\label{w01:KS56}
Every feasible \(x\) has a unique closest exact answer \(y_*\) preserving \(p(x)\). Its correction \(h_*=x-y_*\) is the unique vector in the orthogonal complement of \(\ker B\) inside \(M\) satisfying \(Bh_*=Dx\). For every other feasible answer \(y\),
\[
 \norm{x-y}^2=\norm{x-y_*}^2+\norm{y_*-y}^2.
\]
Moreover, the following conditions are equivalent:
\[
 \ran B\text{ is closed}
 \quad\Longleftrightarrow\quad
 \exists C\ge0\ \forall\text{ feasible }x:
 \norm{x-y_*}\le C\norm{Dx}.
\]
When these conditions hold, the least nonnegative constant is the transverse inverse norm of \(B\), including the zero-range case.
\end{theorem}
\begin{proof}
Feasibility gives some $h_0=x-y_0\in M$ with $Bh_0=Dx$. Conversely, every $h\in M$ satisfying $Bh=Dx$ produces an exact protected answer $y=x-h$. Thus the answer problem and the correction problem are equivalent, with correction set
\[
 \{h\in M:Bh=Dx\}=h_0+\ker B.
\]
This is a nonempty closed affine subset of the Hilbert space $M$. Closedness of $\ker B$ follows from continuity of $B$, independently of whether its image is closed.

Let $k_0=P^M_{\ker B}h_0$ and $h_*=h_0-k_0$. Then $Bh_*=Bh_0=Dx$ and $h_*\perp\ker B$ in $M$. If a different initial correction is chosen, it differs from $h_0$ by an element of $\ker B$. Its orthogonal-complement component is therefore again $h_*$. This proves that the construction is independent of the feasibility witness.

Every other correction can be written uniquely as $h_*+k$ with $k\in\ker B$. Orthogonality gives
\[
 \norm{h_*+k}^2=\norm{h_*}^2+\norm k^2.
\]
Writing $y_*=x-h_*$ and $y=x-h_*-k$, we have $x-y=h_*+k$ and $y_*-y=k$. Substitution proves the stated Pythagorean identity. Its last term vanishes only when $y=y_*$, establishing the unique closest answer.

If $\ran B$ is closed, Theorem~\ref{w01:KS43} applied on $M$ gives a bounded inverse of $B$ on $(\ker B)^{\perp_M}$. The vector $h_*$ is exactly that inverse applied to $Dx$, so its norm obeys the required bound.

For the converse, suppose the bound holds for every feasible raw candidate. Every $x\in M$ is feasible, because $y=0$ has $Dy=0$ and $py=px=0$. Its closest protected exact answer is $P^M_{\ker B}x$. Thus the assumed estimate reduces on $M$ to
\[
 \norm{x-P^M_{\ker B}x}\le C\norm{Bx}\qquad(x\in M).
\]
Theorem~\ref{w01:KS43} forces $\ran B$ to be closed. The same restriction also proves that no smaller nonnegative constant than the transverse inverse norm can work. If the range is zero, feasible candidates are already exact under permitted correction and the least correction is zero, so the optimal gain is zero.
\end{proof}
\source{KS56}
The relevant stability boundary is therefore \(D(\ker p)\), not automatically \(D(E)\). Restricting permitted changes can turn a well-conditioned unconstrained problem into an obstructed or poorly conditioned protected one. The nearest protected answer is generally not \(P_{\ker D}x\).

For \(D(x_1,x_2,x_3)=x_1-x_2\), \(p(x)=(x_1,x_3)\), and \(x=(2,0,5)\), the ordinary orthogonal answer is \((1,1,5)\). The protected answer is \((2,2,5)\). The respective squared errors are two and four. Both have zero residual, but only the latter preserves the declared data. We solve the restricted problem on \(\ker p\).

\plate{15_protected_geometry}{The same compatibility equation permits different repair problems. Orthogonal repair chooses the nearest point on the diagonal. Preserving the first coordinate forces a vertical correction to a different point. The third coordinate is fixed at five throughout.}{fig:protectedgeometry}

\chap{Holonomy repair and transport amplification}\label{w01:sec:holonomyrepair}
\subsection{An orthogonal anchor, not a global least squares answer}
Return to the graph model with a real Hilbert fiber. The root residual is
\[
 \mathcal H z=(K_{ij}z-z)_{ij},\qquad K=\ker\mathcal H.
\]
Let \(q=P_K\), and define
\[
 Px=R_p(qx_o).
\]
This is always exact, fixes exact families, and is idempotent. It is the unique exact family preserving the feasible component \(qx_o\) of the anchor. Its orthogonality is on the anchor fiber. The vertex and edge norms are still maximum norms.

For example on a two-vertex identity connection, \((0,2)\) with root value zero is repaired to \((0,0)\). The constant family \((1,1)\) is closer in the maximum norm, but it does not preserve the anchor. The operator \(P\) is not being claimed to be a global nearest-point projection in that norm.

\subsection{Every factor in the bound has a meaning}
Define the route gain
\[
 A_p=\max_i\gamma(\overline{p_i}),
\]
using reverse routes so that the error is measured in each destination view. The path telescope gives
\[
 \norm{x-R_p(x_o)}_\infty\le A_p\norm{dx}_\infty.
\]
Let \(N_p\) be the residual normalization \((N_pr)_{ij}=T_ir_{ij}\). The exact identity \(\mathcal H=N_pdR_p\) implies
\[
 \norm{\mathcal H(x_o)}_\infty
 \le\norm{N_p}(\norm d A_p+1)\norm{dx}_\infty.
\]

The earlier closed-range implementation is recorded separately in~\cite{KHilbertHolonomy}. The protected repair of the preceding section uses a different operator.

\begin{theorem}[Amplified holonomy repair]\label{w01:KS44}
If \(\ran\mathcal H\) is closed and \(\kappa\) is its transverse inverse gain, then
\begin{equation}\label{w01:eq:graphgain}
 \norm{x-Px}_\infty\le
 \left[A_p+\norm{R_p}\kappa\norm{N_p}(\norm d A_p+1)\right]
 \norm{dx}_\infty.
\end{equation}
The range condition is necessary for the existence of any uniform bound of distance to an exact family by \(\norm{dx}_\infty\). It is automatic for a fixed finite-dimensional fiber, but not uniformly quantitative across all connections.
\end{theorem}
\begin{proof}
First quantify the residual seen at the root. The identity \(\mathcal H=N_pdR_p\), applied to \(x_o\), gives
\[
 \begin{aligned}
 \norm{\mathcal H(x_o)}_\infty
 &=\norm{N_p\bigl(d(R_px_o-x)+dx\bigr)}_\infty\\
 &\le\norm{N_p}\bigl(\norm d\norm{R_px_o-x}_\infty+\norm{dx}_\infty\bigr)\\
 &\le\norm{N_p}(\norm d A_p+1)\norm{dx}_\infty.
 \end{aligned}
\]
Closed range of \(\mathcal H\) lets Theorem~\ref{w01:KS43} control the anchor correction by
\(\norm{x_o-qx_o}\le\kappa\norm{\mathcal H(x_o)}_\infty\). Insert the uncorrected reconstruction between \(x\) and \(Px=R_pqx_o\):
\[
 \norm{x-Px}_\infty
 \le\norm{x-R_px_o}_\infty+\norm{R_p}\norm{x_o-qx_o}.
\]
Substituting the two preceding bounds yields \eqref{w01:eq:graphgain}. The finite maximum-norm residual product is a Banach space because its fiber is Hilbert, so the target completeness needed in Theorem~\ref{w01:KS43} is available.

For necessity, suppose a constant \(C\) satisfies
\(\dist(w,\ker d)\le C\norm{dw}_\infty\) for every vertex family \(w\). Fix \(z\in K^\perp\) and take \(w=R_pz\). Every exact family \(e\) has \(e_o\in K\), and root evaluation has norm at most one. Therefore
\[
 \norm z=\dist(z,K)\le\norm{z-e_o}\le\norm{R_pz-e}_\infty.
\]
Taking the infimum over \(e\in\ker d\) is legitimate without assuming that this global nearest point is attained. It gives
\[
 \norm z\le C\norm{dR_pz}_\infty
 \le C\norm{N_p^{-1}}\norm{\mathcal Hz}_\infty.
\]
Here \(N_p\) is a continuous linear equivalence on the finite edge product because every component \(T_i\) is one. For a general root vector, remove its projection onto \(K\); this leaves the same \(\mathcal H\)-image and puts it in \(K^\perp\). Thus the displayed estimate is a uniform residual bound of the kind in Theorem~\ref{w01:KS43}, which forces \(\ran\mathcal H\) to be closed. A finite-dimensional fiber makes that image finite dimensional and hence closed. It does not give a uniform numerical value of the inverse gain across different connections.
\end{proof}
\source{KS44}
For isometric transports, one can use \(\norm{R_p}\le1\), \(\norm{N_p}\le1\), \(\norm d\le2\), and \(A_p\le r\), where \(r\) is the route radius. The bound reduces to
\[
 \norm{x-Px}_\infty\le[r+\kappa(2r+1)]\norm{dx}_\infty.
\]
The exact repair is route independent for a fixed root and inner product. A chosen upper bound involving route gains need not have the same numerical value for different routes.

\subsection{Flatness does not remove amplification}
Consider a scalar chain with \(n+1\) vertices, where \(n\ge1\), and coordinates \(e_i(z)=2^iz\). Set \(\tau_{ij}=e_ie_j^{-1}\). This connection is flat, but reverse transport along one edge multiplies norms by two. Let
\[
 x_i=8\cdot2^i-1,\qquad y_i=7\cdot2^i.
\]
The family \(y\) is exact and preserves \(x_o=7\). On a forward edge the residual of \(x\) is \(1/2\), and on its reverse it is \(-1\). Thus
\[
 \norm{dx}_\infty=1,\qquad
 \norm{x-Px}_\infty=2^n-1.
\]
For \(n\ge2\), a route length bound of \(n\) fails. This is amplification with trivial holonomy, distinct from poor conditioning of the fixed space of a nearly trivial loop.
\source{KS45}
\plate{17_amplification}{A flat connection can still amplify a fixed residual. Both orientations of every edge are measured, giving residual norm one. Root-preserving repair has error \(2^n-1\), which exceeds the route-length estimate once \(n\ge2\). The vertical scale is logarithmic.}{fig:amplification}

\subsection{Small holonomy can still be poorly conditioned}
In \(\R^2\), the rational rotation
\[
 U_t=\frac1{1+t^2}
 \begin{pmatrix}1-t^2&-2t\\2t&1-t^2\end{pmatrix}
\]
satisfies
\[
 \norm{(U_t-I)z}^2=\frac{4t^2}{1+t^2}\norm z^2.
\]
For \(t\ne0\) its fixed space is zero and its residual gain is \(\sqrt{1+t^2}/(2|t|)\), which diverges as \(t\to0\). At \(t=0\), the entire fiber is fixed. Therefore small loop discrepancy does not supply a uniform stable realization estimate. The fixed directions and their conditioning must be analyzed together.

\chap{Quantitative descent in a common Hilbert model}\label{w01:sec:quantitative}
\subsection{Local exactness and matching are separate operators}
Let \(E\) be a real Hilbert space of raw local candidates. Let \(D:E\to R\) and \(C:E\to Y\) be continuous linear maps into Banach spaces, measuring local equation defects and overlap mismatch, respectively. Put
\[
 L=\ker D,\qquad B=C|_L,
 \qquad M=\ker D\cap\ker C.
\]
The exact matched families form \(M\). First project to \(L\), then project inside \(L\) to \(\ker B\). Denote the resulting map by \(P\).

\begin{theorem}[The two-stage repair is the joint projection]\label{w01:KS46}
The operator \(P\) is the orthogonal projection onto \(M\), equivalently onto the kernel of \(\Delta=(D,C)\). If \(u=x-P_Lx\) and \(v=P_Lx-Px\), then
\[
 u\perp v,\qquad\norm{x-Px}^2=\norm u^2+\norm v^2.
\]
\end{theorem}
\begin{proof}
The subspace \(L=\ker D\) is closed, hence Hilbert with the inherited inner product. The restriction \(B=C|_L\) is continuous, so its kernel is a closed subspace of \(L\). Under the inclusion into \(E\), this kernel is exactly \(M=L\cap\ker C\). Thus both projections used to define \(P\) exist.

For an input \(x\), write \(\ell=P_Lx\) and let \(Px\) be the projection of \(\ell\) onto \(\ker B\) inside \(L\). Then \(Px\in M\), \(u=x-\ell\in L^\perp\), and \(v=\ell-Px\in L\) is orthogonal to \(M\). Since \(M\subseteq L\), the vector \(u\) is also orthogonal to \(M\). Their sum \(x-Px=u+v\) is therefore orthogonal to \(M\). A vector in \(M\) with that error is the unique orthogonal projection of \(x\), so \(P=P_M\).

The two errors themselves are orthogonal because \(u\in L^\perp\) and \(v\in L\). Expanding the squared norm of their sum gives \(\norm{x-Px}^2=\norm u^2+\norm v^2\). Finally \(\ker(D,C)=\ker D\cap\ker C=M\), so this is also the projection onto the kernel of the joint defect. The proof uses a second projection \emph{inside} \(L\). Replacing it by the ambient projection onto \(\ker C\) would invalidate the membership step and need not preserve local exactness.
\end{proof}
\source{KS46}
This identity does not require the local and overlap operators to commute. The second projection is taken in the already exact subspace, not in the whole raw space without restriction.

For a concrete failure of the unrestricted procedure, take \(L=\{(a,0)\}\) and \(\ker C=\{(a,a)\}\) in \(\R^2\). Their intersection is zero. Starting from \((1,0)\), projection to \(L\) does nothing, while subsequent projection to \(\ker C\) gives \((1/2,1/2)\), which is no longer in \(L\). The restricted second stage instead gives the correct joint answer zero.

\plate{11_descent}{Local correction and overlap correction are orthogonal errors when the second problem is restricted to the locally exact subspace. Their composition is the projection onto the joint exact space. The overlap range inside that subspace is the additional stability obligation.}{fig:quantdescent}

\subsection{A stable repair requires a stable matching problem}
Suppose \(\ran D\) and \(\ran B\) are closed, with residual gains \(a,b\). Then
\[
 \norm u\le a\norm{Dx},\qquad
 \norm v\le b\norm{CP_Lx}
 \le b(\norm{Cx}+\norm C\,a\norm{Dx}).
\]
Therefore
\begin{equation}\label{w01:eq:jointgain}
 \norm{x-Px}\le
 a(1+b\norm C)\norm{Dx}+b\norm{Cx}.
\end{equation}
The Pythagorean identity gives the sharper estimate
\[
 \norm{x-Px}^2\le
 a^2\norm{Dx}^2+b^2\bigl(\norm{Cx}+a\norm C\norm{Dx}\bigr)^2.
\]
For the maximum norm on \(R\times Y\), two sufficient gains are therefore
\[
 G_2=\sqrt{a^2+b^2(1+a\norm C)^2}
 \le G_1=a(1+b\norm C)+b.
\]
The inequality follows from \(\sqrt{u^2+v^2}\le u+v\) for nonnegative \(u,v\). The estimate gives the sum-type gain \(G_1\), while its squared-error theorem also yields \(G_2\). Neither is claimed to be the least joint gain. In either bound, \(\norm C\) may be replaced by any certified bound on \(C\) restricted to \((\ker D)^\perp\).

\begin{theorem}[Closed range for the joint defect]\label{w01:KS47}
Assume \(\ran D\) is closed. Then
\[
 \ran(D,C)\text{ is closed}\quad\Longleftrightarrow\quad
 \ran(C|_{\ker D})\text{ is closed}.
\]
Under either condition, a finite joint residual-to-repair bound exists.
\end{theorem}
\begin{proof}
Suppose the range of the joint map is closed. To test closedness of $\ran B$, take a sequence $Bk_n\to y$ with $k_n\in\ker D$. The joint images are
\[
 (Dk_n,Ck_n)=(0,Bk_n)\longrightarrow(0,y).
\]
Closedness supplies $x\in E$ with $(Dx,Cx)=(0,y)$. The first coordinate gives $x\in\ker D$, and the second gives $Bx=y$. Hence the matching range is closed. This direction did not require closedness of $\ran D$.

For the reverse direction, assume both $\ran D$ and $\ran B$ are closed, and take joint images converging to $(r,y)$. Thus $Dx_n\to r$ and $Cx_n\to y$. Decompose each input orthogonally as
\[
 x_n=u_n+k_n,\quad
 u_n\in(\ker D)^\perp,\quad k_n\in\ker D.
\]
Because $r\in\ran D$ and the transverse inverse $A$ of $D$ is bounded by Theorem~\ref{w01:KS43}, the first components determine
\[
 u_n=A(Dx_n)\longrightarrow A(r)=u,
 \qquad Du=r.
\]
Continuity of $C$ now gives
\[
 Bk_n=Ck_n=Cx_n-Cu_n\longrightarrow y-Cu.
\]
Closedness of $\ran B$ supplies $k\in\ker D$ with $Bk=y-Cu$. There is no need for the sequence $k_n$ itself to converge. The single vector $u+k$ satisfies
\[
 D(u+k)=r,
 \qquad C(u+k)=Cu+Bk=y.
\]
Thus the joint limit lies in the joint range, proving closedness. The target product is Banach under its maximum norm, so Theorem~\ref{w01:KS43} applies to the joint map and gives a finite repair gain. The earlier two-stage estimate supplies an explicit, though not necessarily least, value.
\end{proof}
\source{KS47}

This Hilbert model is a quantitative counterpart of gluing, but it is not a norm on an arbitrary categorical stack. It starts from a fixed raw candidate space, fixed norms, and actual local and overlap operators. Changing those choices requires its own comparison.

\chap{Controlled motion of exact spaces}\label{w01:sec:motion}
We return to the perturbation problem treated in the focused version of this work~\cite{KSpace032}.
\subsection{A two-sided condition number theorem}
Let \(D,D':E\to R\) be continuous linear maps from a real Hilbert space to the same normed target. Write \(q=P_{\ker D}\), \(q'=P_{\ker D'}\). Suppose
\[
 \norm{(I-q)x}\le C\norm{Dx},\qquad
 \norm{(I-q')x}\le C'\norm{D'x},\qquad C,C'\ge0,
\]
and \(\norm{D-D'}\le\varepsilon\).

\begin{theorem}[Motion of the exact projector]\label{w01:KS48}
Without either kernel inclusion as a hypothesis,
\begin{equation}\label{w01:eq:motion}
 \norm{q-q'}\le\max(C,C')\varepsilon.
\end{equation}
In particular a uniform residual gain \(M\) makes \(D\mapsto P_{\ker D}\) \(M\)-Lipschitz on the class of operators carrying that gain.
\end{theorem}
\begin{proof}
For $z\in\ker D'$, the old residual bound gives
\[
 \norm{(I-q)z}\le C\norm{Dz}
 =C\norm{(D-D')z}\le C\varepsilon\norm z.
\]
Interchanging the roles gives
\[
 \norm{(I-q')w}\le C'\varepsilon\norm w
 \qquad(w\in\ker D).                                      \tag{*}
\]
We need a dual form of (*). For $v\in(\ker D')^\perp$ and any $y\in E$, self-adjointness of $q$ and $v=(I-q')v$ give
\[
 |\langle qv,y\rangle|
 =|\langle v,qy\rangle|
 =|\langle v,(I-q')qy\rangle|
 \le C'\varepsilon\norm v\norm{qy}
 \le C'\varepsilon\norm v\norm y.
\]
The Hilbert norm equals the supremum of these pairings on the unit ball, so
$\norm{qv}\le C'\varepsilon\norm v$. This proves the precise restriction estimate needed on $(I-q')x$, not just a coarser bound in terms of $\norm x$.

Now write
\[
 (q-q')x=q(I-q')x-(I-q)q'x.
\]
The two displayed terms lie in $\ker D$ and $(\ker D)^\perp$, respectively, so they are orthogonal. The input components $(I-q')x$ and $q'x$ are also orthogonal. Applying the dual estimate to the first and the original cross estimate to the second gives
\[
\begin{aligned}
 \norm{(q-q')x}^2
 &=\norm{q(I-q')x}^2+\norm{(I-q)q'x}^2\\
 &\le (C'\varepsilon)^2\norm{(I-q')x}^2
      +(C\varepsilon)^2\norm{q'x}^2\\
 &\le\varepsilon^2\max(C,C')^2
       \bigl(\norm{(I-q')x}^2+\norm{q'x}^2\bigr)\\
 &=\varepsilon^2\max(C,C')^2\norm x^2.
\end{aligned}
\]
The bound $\norm{D-D'}\le\varepsilon$ implies $\varepsilon\ge0$, so taking square roots yields the operator estimate. If the common gain is $M$, substitute $C=C'=M$ and $\varepsilon=\norm{D-D'}$. This is exactly the Lipschitz inequality on the class carrying that gain. The use of two orthogonal decompositions explains the maximum coefficient instead of a sum.
\end{proof}
\source{KS48}
There is no smallness threshold when both certificates are already supplied. The estimate can be uninformative when their gains are large. Knowing only the old certificate is a different situation.

For changing input as well as model, the same theorem gives
\[
 \norm{qx-q'y}\le\norm{x-y}+\max(C,C')\varepsilon\norm y.
\]
It also bounds the change in distance to the exact space by \(\max(C,C')\varepsilon\norm x\).

\subsection{Constructing the new certificate}
Assume the target \(R\) is Banach and \(A:R\to E\) is a continuous linear right inverse of \(D\), with \(DA=I\), \(\norm A\le a\), and \(a\varepsilon<1\). Set
\[
 T=(D-D')A,\qquad Z=(I-T)^{-1},\qquad A'=AZ.
\]
The inverse is supplied by the convergent Neumann series because \(\norm T\le a\varepsilon<1\).

\begin{theorem}[Stable surjectivity and derived repair]\label{w01:KS49}
The perturbed map is surjective, with
\[
 D'A'=I,\qquad \norm{A'}\le\frac{a}{1-a\varepsilon}.
\]
Its exact projection satisfies
\[
 \norm{x-q'x}\le\frac{a}{1-a\varepsilon}\norm{D'x},\qquad
 \norm{q-q'}\le\frac{a\varepsilon}{1-a\varepsilon}.
\]
\end{theorem}
\begin{proof}
The map $T=(D-D')A$ acts on the Banach target $R$ and satisfies $\norm T\le a\varepsilon<1$. The operator series
\[
 Z=\sum_{n=0}^\infty T^n
\]
converges in operator norm and obeys $\norm Z\le(1-a\varepsilon)^{-1}$. Multiplying its finite partial sums on either side by $I-T$ gives $I-T^{N+1}$. Passing to the operator-norm limit proves $(I-T)Z=Z(I-T)=I$. Appendix~\ref{w01:app:proof-tools} supplies the full series argument, including completeness of the operator space.

Since $DA=I$, one has $D'A=DA-(D-D')A=I-T$. Therefore $A'=AZ$ satisfies
\[
 D'A'=(I-T)Z=I,\qquad
 \norm{A'}\le\norm A\norm Z\le\frac a{1-a\varepsilon}.
\]
The first equation explicitly supplies a preimage of every target vector, proving surjectivity.

For any $x$, put $y=x-A'D'x$. Then $D'y=D'x-D'A'D'x=0$, so $y$ is a valid exact competitor for orthogonal projection. Its error gives
\[
 \norm{x-q'x}\le\norm{x-y}=\norm{A'D'x}
 \le\frac a{1-a\varepsilon}\norm{D'x}.
\]
The same argument using $A$ gives $\norm{x-qx}\le a\norm{Dx}$. Both coefficients are nonnegative and $a/(1-a\varepsilon)\ge a$. Substitution into Theorem~\ref{w01:KS48} yields
\[
 \norm{q-q'}\le\frac{a\varepsilon}{1-a\varepsilon}.
\]
No assertion that $I-A'D'$ is orthogonal was needed. It supplies an exact comparison vector, while best approximation supplies the orthogonal bound.
\end{proof}
\source{KS49}
If a measured residual \(y\) satisfies \(\norm{D'x-y}\le\eta\), the distance to the new exact space is at most \(a(\norm y+\eta)/(1-a\varepsilon)\). The uncertainty radius remains a quantity to justify in the application. The theorem does not estimate it statistically.

For a surjective Hilbert-source operator, the right inverse need not be a separate unexplained input. The inverse of \(D:(\ker D)^\perp\to R\), followed by inclusion, constructs it. A known residual certificate bounds its norm. Surjectivity is still substantive, and cannot be assumed for a redundant residual map whose target contains unattainable directions.

\subsection{An equivalence between the moving kernels}
\begin{theorem}[Explicit kernel transport]\label{w01:KS50}
Under the hypotheses of Theorem~\ref{w01:KS49},
\[
 J:\ker D\simeq_L\ker D',\qquad Jx=x-A'D'x,
\]
with inverse \(y\mapsto y-ADy\). Moreover
\[
 \norm{Jx-x}\le\frac{a\varepsilon}{1-a\varepsilon}\norm x.
\]
\end{theorem}
\begin{proof}
Let $R_0=I-AD$ and $R_1=I-A'D'$. From $DA=D'A'=I$ we obtain $DR_0=0$ and $D'R_1=0$. Each $R_i$ fixes its corresponding kernel. Thus $R_1$ restricts to a map from $\ker D$ to $\ker D'$, while $R_0$ restricts in the other direction.

The inverse identities require two additional cancellations. First,
\[
 R_0A'=(I-AD)AZ=(A-ADA)Z=0.
\]
Second, using $D'A=I-T$ and $Z(I-T)=I$,
\[
 R_1A=A-AZD'A=A-AZ(I-T)=0.
\]
For $x\in\ker D$, these identities give
\[
 R_0R_1x=R_0(x-A'D'x)=R_0x=x.
\]
For $y\in\ker D'$, they give
\[
 R_1R_0y=R_1(y-ADy)=R_1y=y.
\]
Both restricted maps are bounded and linear as restrictions of bounded linear operators. They are therefore inverse continuous linear maps, establishing the asserted equivalence.

Finally, if $Dx=0$, then $D'x=(D'-D)x$. Hence
\[
 \norm{Jx-x}=\norm{A'D'x}
 \le\norm{A'}\varepsilon\norm x
 \le\frac{a\varepsilon}{1-a\varepsilon}\norm x.
\]
This derivation uses the selected right inverse $A$ throughout. It proves a controlled transport of exact vectors, not a claim that the selected map is the nearest-point projection onto the new kernel.
\end{proof}
\source{KS50}
The map \(J\) depends on the selected splitting. It is not generally the restriction of the orthogonal projection \(q'\). Equivalence of exact spaces and nearest-point repair answer different questions.

\subsection{An all-real worked model}
Let \(D_t(x,y)=x+ty\). Its kernel is the line \(\{(-tb,b):b\in\R\}\), and its orthogonal projector is
\begin{equation}\label{w01:eq:lineprojector}
 q_t=\frac1{1+t^2}
 \begin{pmatrix}t^2&-t\\-t&1\end{pmatrix}.
\end{equation}
The common right inverse \(r\mapsto(r,0)\) supplies gain at most one for every \(t\), and \(\norm{D_s-D_t}=|s-t|\). The general theorem gives \(\norm{q_s-q_t}\le|s-t|\).

\begin{proposition}[Exact motion of the line]\label{w01:KS51}
For every real \(t\),
\[
 \norm{(q_t-q_0)x}^2=\frac{t^2}{1+t^2}\norm x^2,
 \qquad \norm{q_t-q_0}=\frac{|t|}{\sqrt{1+t^2}}.
\]
In the small perturbation interface, kernel transport sends \((0,b)\) to \((-tb,b)\). Orthogonal projection instead sends it to \((-tb/(1+t^2),b/(1+t^2))\).
\end{proposition}
\begin{proof}
The vector \(v_t=(-t,1)\) spans \(\ker D_t\) and has squared norm \(1+t^2>0\). Projection onto this line is
\[
 x\longmapsto\frac{\langle x,v_t\rangle}{1+t^2}v_t,
\]
which gives the matrix in \eqref{w01:eq:lineprojector}. In particular it is the orthogonal projector, not merely a map whose image is contained in the kernel.

Subtract \(q_0=\operatorname{diag}(0,1)\), obtaining the symmetric matrix
\[
 B_t=q_t-q_0=\frac1{1+t^2}
 \begin{pmatrix}t^2&-t\\-t&-t^2\end{pmatrix}.
\]
The two off-diagonal entries of its square are zero, since \(-t^3+t^3=0\). Both diagonal entries are \((t^4+t^2)/(1+t^2)^2=t^2/(1+t^2)\). Thus
\[
 B_t^{\mathsf T}B_t=B_t^2=\frac{t^2}{1+t^2}I.
\]
Pairing this identity with an arbitrary vector proves the all-vector norm formula. It bounds the operator norm above by \(|t|/\sqrt{1+t^2}\), and evaluating any unit vector gives equality. The argument includes \(t=0\), where both sides vanish.

For the common section \(A(r)=(r,0)\), the perturbation inverse leaves \(A\) unchanged because \(D_tA=I\). The constructed transport is therefore \(Jx=x-AD_tx\) on the old kernel. At \(x=(0,b)\), it gives \((-tb,b)\). Substitution into the projection formula gives instead \((-tb/(1+t^2),b/(1+t^2))\). The strict-radius theorem applies when \(|t|<1\), but these explicit line and projection calculations are valid for every real \(t\).
\end{proof}
\source{KS51}

\plate{12_moving_line}{The exact space can move continuously without remaining equal to the original kernel. Transport along a chosen splitting preserves a coordinate, while orthogonal projection minimizes distance. In the line example these two maps have different formulas even though both land in the same exact space.}{fig:movingline}

\subsection{What fails without the hypotheses}
Take \(D_0=\operatorname{diag}(1,0)\) and \(D_t=\operatorname{diag}(1,t)\). The operator difference has norm \(|t|\). For every nonzero \(t\), however, the new kernel is zero, while the old kernel is the vertical axis. Their projections differ in norm by one. Operator closeness alone does not imply kernel continuity.

More generally, suppose a unit vector \(x\) is exact for the original operator but orthogonal to the new kernel. Every new residual gain \(C'\) obeys
\[
 1=\norm{x-q'x}\le C'\norm{D'x}\le C'\varepsilon.
\]
Losing an exact direction under a small operator change forces the new gain to grow. At the strict radius boundary, \(D=I\), \(A=I\), and \(D'=0\) have \(a=\varepsilon=1\), yet \(D'\) is not surjective. Thus the strict condition in Theorem~\ref{w01:KS49} cannot be replaced universally by a non-strict one.
\source{KS52}
\plate{18_rank_loss}{Two families can have the same small operator-change norm and very different exact-space motion. A moving line retains a uniform residual gain. The rank-changing diagonal family loses an exact direction for every nonzero parameter, so its projector gap remains one.}{fig:rankloss}

\subsection{Motion of the actual descent repair}
Compare pairs \((D,C)\) and \((D',C')\) on the same raw Hilbert space. Suppose each pair has closed local range and closed overlap range on its own locally exact subspace. Let \(G,G'\) be the resulting joint residual gains. If
\[
 \norm{D-D'}\le\varepsilon_D,\qquad
 \norm{C-C'}\le\varepsilon_C,
\]
then the maximum norm on the target product gives
\[
 \norm{(D,C)-(D',C')}\le\max(\varepsilon_D,\varepsilon_C).
\]
Applying Theorem~\ref{w01:KS48} to the joint operators, and using the actual two-stage identity of Theorem~\ref{w01:KS46}, gives
\begin{equation}\label{w01:eq:descentmotion}
 \norm{P_{D,C}-P_{D',C'}}
 \le\max(G,G')\max(\varepsilon_D,\varepsilon_C).
\end{equation}
This is a comparison of the original repair maps, not a replacement definition that happens to have a similar kernel. Both the local equations and overlap conditions can change. The raw space and its inner product remain fixed.
\source{KS53}
%
\chap{Reading a stability certificate}\label{w01:sec:certificate-reading}
A numerical residual becomes useful only after it is tied to an operator, a norm, and a conclusion. This section separates uncertainty in a measured residual from uncertainty in the operator itself. It also distinguishes closeness to a reference exact space from closeness to a changed one. All estimates below refer to the actual canonical Hilbert projection used earlier.

\subsection{The statement carried by a certificate}
Let \(D:E\to R\) be bounded linear from a real Hilbert space into a real normed space. A residual certificate with gain \(C\ge0\) is the universally quantified estimate
\[
 \norm{x-qx}\le C\norm{Dx}\quad\text{for every }x\in E,
 \qquad q=P_{\ker D}.
\]
A reported number \(C\) is not a certificate unless this estimate has been justified in the stated model. A successful test at one input is likewise not the universally quantified estimate.

Suppose the measured vector is \(y\), with a certified error radius \(\eta\) such that \(\norm{Dx-y}\le\eta\). The triangle inequality converts the measured ball into a bound for the true residual.

\begin{proposition}[Measurement and operator uncertainty]\label{w01:KS69}
With the reference certificate above,
\[
 \norm{x-qx}\le C(\norm y+\eta)
 \quad\text{if }\norm{Dx-y}\le\eta.
\]
More generally, let \(\widetilde D:E\to R\) be the bounded linear operator actually used in the measurement. If
\[
 \norm{D-\widetilde D}\le\varepsilon,
 \qquad\norm{\widetilde D x-y}\le\eta,
\]
then
\begin{equation}\label{w01:eq:measured-reference}
 \norm{x-qx}\le C(\norm y+\eta+\varepsilon\norm x).
\end{equation}
The projection in this conclusion is still the projection for the reference operator \(D\).
\end{proposition}
\begin{proof}
The first assertion follows from \(\norm{Dx}\le\norm y+\eta\). For the second, decompose
\[
 Dx=(D-\widetilde D)x+(\widetilde D x-y)+y.
\]
Its norm is at most \(\varepsilon\norm x+\eta+\norm y\). Apply the reference residual certificate.
\end{proof}
\source{KS69}
The input-size term has a mathematical purpose. A small error in an operator can produce a large error on a large input. It cannot generally be replaced by a number depending only on the measured residual. Even a measurement of zero may reflect a difference between the measured kernel and the reference kernel.

\subsection{A vanishing measured residual can still miss the reference space}
For a concrete family, take \(E=\R^2\) with the Euclidean norm and \(R=\R\), and define
\[
 D(a,b)=a,\qquad \widetilde D(a,b)=a+tb.
\]
The reference projection is \(q(a,b)=(0,b)\), its least residual gain is one, and \(\norm{D-\widetilde D}\le|t|\). On the input \(x=(-tB,B)\), the measured operator returns exactly zero. Its distance to the reference kernel is nevertheless \(|tB|\).

Setting \(\eta=0\) and \(y=0\) in \eqref{w01:eq:measured-reference} gives the valid upper bound \(|t|\sqrt{1+t^2}|B|\). Deleting the input-size term would give zero and would be false whenever \(tB\ne0\). The input is exact for the changed model and not exact for the reference model. This is precisely the distinction that the estimate is designed to retain.

There is no statistical assertion here. The error radii are mathematical inputs. Estimating them from noisy observations, unknown dynamics, or a fitted model is an additional task that requires its own assumptions and evidence.

\subsection{A preserved kernel gives a stronger conclusion}
A useful regime occurs when the changed operator annihilates every old exact vector:
\[
 \widetilde D q=0.
\]
This says that the old kernel is contained in the new kernel. Equality is not assumed. Let \(\norm{D-\widetilde D}\le\varepsilon\) and suppose the strict budget \(C\varepsilon<1\) holds.

\begin{theorem}[Kernel preservation and a strict error budget]\label{w01:KS70}
Under these hypotheses,
\[
 \ker\widetilde D=\ker D,
 \qquad
 \norm{x-qx}\le\frac{C}{1-C\varepsilon}\norm{\widetilde D x}.
\]
For a measurement with \(\norm{\widetilde D x-y}\le\eta\), the bound becomes
\[
 \norm{x-qx}\le\frac{C}{1-C\varepsilon}(\norm y+\eta).
\]
Thus the exact space is unchanged and the residual gain degrades by an explicit factor.
\end{theorem}
\begin{proof}
Let \(q=P_{\ker D}\), and write \(u=x-qx\). The stated kernel inclusion makes both \(Dqx\) and \(\widetilde Dqx\) zero. Hence \(Du=Dx\) and \(\widetilde Du=\widetilde Dx\). Applying the reference residual bound to \(u\), whose projection onto \(\ker D\) is zero, gives
\[
 \begin{aligned}
 \norm u&\le C\norm{Du}
 \le C\norm{\widetilde Du}+C\norm{(D-\widetilde D)u}\\
 &\le C\norm{\widetilde Dx}+C\varepsilon\norm u.
 \end{aligned}
\]
Subtract the final term. The strict inequality \(C\varepsilon<1\) makes \(1-C\varepsilon\) positive, so division preserves the inequality and gives the claimed residual estimate. This also covers \(C=0\) without division by \(C\).

If \(\widetilde Dx=0\), the same estimate forces \(u=0\), hence \(x=qx\in\ker D\). This is the inclusion not initially assumed. Combining it with the supplied inclusion proves \(\ker\widetilde D=\ker D\), and their orthogonal projections coincide in the fixed Hilbert geometry. Finally \(\norm{\widetilde Dx-y}\le\eta\) gives \(\norm{\widetilde Dx}\le\norm y+\eta\). Substitution proves the measured certificate. The kernel-preservation hypothesis is what removed \(qx\) before applying the perturbation estimate. Without it, one obtains a term proportional to \(\norm x\), not the absorbable term proportional to \(\norm u\).
\end{proof}
\source{KS70}
This result does not require the reference operator to be surjective. It is different from the split-surjective perturbation theorem, which allows the kernel to move and constructs an actual transport between the old and new kernels. Both theorems have a strict quantitative radius, but they retain different structural data.

For \(D(a,b)=a\) and \(\widetilde D(a,b)=(1-t)a\), with \(0\le t<1\), the kernel is preserved and the exact gain is \(1/(1-t)\). The bound is attained on transverse inputs. At \(t=1\), the changed operator is zero and its kernel becomes all of \(\R^2\). This illustrates why the strict endpoint cannot simply be included.

\plate{22_gain_budget}{For the kernel-preserving family \(\widetilde D_t(a,b)=(1-t)a\), the exact residual gain is \(1/(1-t)\). It deteriorates as the strict budget is exhausted. At the excluded endpoint the kernel changes, so the finite-radius estimate does not extend by substituting \(t=1\).}{fig:gain-budget}

\subsection{Select the theorem by its conclusion}
The following distinctions organize the estimates without turning them into competing formulas.
\begin{center}
\begin{tabularx}{\linewidth}{@{}p{.29\linewidth}p{.32\linewidth}X@{}}
\toprule
Available information & Structural hypothesis & Certified conclusion\\
\midrule
Reference gain and measured error & None on a changed kernel & Distance to the reference kernel, with an input-size term\\
Reference gain and small operator change & Old kernel preserved & Same kernel and a degraded gain\\
Two residual gains & Same source Hilbert geometry & Distance between the two orthogonal projectors\\
A right inverse and a strict radius & Split surjectivity & A new right inverse and an equivalence of moving kernels\\
\bottomrule
\end{tabularx}
\end{center}
A claim about the new exact space cannot be obtained by silently replacing the reference projector in the first row. Conversely, a theorem that establishes equality of kernels under preservation need not be weakened to a moving-kernel estimate when the stronger hypothesis is actually available.

\subsection{Norm conventions are part of the certificate}
On a finite family of real Hilbert fibers, the maximum norm and the Euclidean product norm satisfy
\[
 \norm x_\infty\le\norm x_2\le\sqrt{n}\norm x_\infty,
\]
where \(n\) is the number of components. The first inequality follows because each squared component is one term in the sum. The second follows by bounding every component by the maximum. These inequalities transfer bounds with explicit dimension factors. They do not assert that the same numerical best constant remains optimal.

The graph sections use the maximum norm on vertex and directed-edge products unless a different geometry is declared. The nearest-point statements use a Hilbert source norm. In the worked graph calculations that follow, selecting one orientation and using a sum of squared residuals defines a different numerical operator model. It has the same edge-exactness equations for an isometric connection, but a different residual norm.

A repair certificate should therefore identify its candidate space, residual map, preserved data, norms, gain, and error budgets. The exact equation alone does not specify these quantities. Explicitly retaining them is what makes a numerical conclusion transportable between examples.
%
\par

\chap{A geometry of transformations needs its own cost}\label{w01:sec:transport-cost}
The preceding analytic sections measure the size of a residual or the distance from a candidate to an exact subspace. Neither measurement automatically defines a distance between mathematical objects. In an additive category, the zero map is often perfectly compatible and perfectly uninformative. A geometry that assigns zero cost to every compatible map can therefore identify all objects at distance zero.

A cost of transformation must be declared separately. It may measure an admissible computational expense, a loss of retained information, or another specified quantity. The interpretation alone proves none of its mathematical laws. The construction below begins only after the required laws have been established.

\subsection{Extended directed distance}
Let \(\mathcal C\) be a category and let \(W\) assign each arrow a value in the extended nonnegative reals \([0,\infty]\). Suppose
\[
 W(\id_A)=0,\qquad W(gf)\le W(f)+W(g).
\]
The order of ordinary composition is first \(f\), then \(g\). Define
\[
 d_W(A,B)=\inf_{f:A\to B}W(f).
\]
The infimum of an empty family is \(\infty\). No assumption of connectedness, finite cost, symmetry, or attainment is made.

\begin{proposition}[Directed cost geometry]\label{w01:KS78}
For every arrow \(f:A\to B\),
\[
 d_W(A,B)\le W(f),\qquad d_W(A,A)=0,
\]
and for all objects,
\[
 d_W(A,C)\le d_W(A,B)+d_W(B,C).
\]
The symmetric function
\[
 d_W^{\mathrm{sym}}(A,B)=\max\{d_W(A,B),d_W(B,A)\}
\]
has zero diagonal, is symmetric, and satisfies the extended triangle inequality. The relation \(d_W^{\mathrm{sym}}(A,B)=0\) is an equivalence relation.
\end{proposition}
\begin{proof}
The infimum is bounded above by each of its entries. Apply this to the identity to obtain the zero diagonal. If either term on the right of the triangle inequality is infinite, there is nothing to prove. Otherwise, for every \(\varepsilon>0\), choose arrows with costs less than the corresponding infima plus \(\varepsilon\). Their composite has cost less than
\(d_W(A,B)+d_W(B,C)+2\varepsilon\). Letting \(\varepsilon\) tend to zero gives the result. This argument does not require an optimizing arrow.

Each of the two directed distances from \(A\) to \(C\) and from \(C\) to \(A\) is bounded by \(d_W^{\mathrm{sym}}(A,B)+d_W^{\mathrm{sym}}(B,C)\). Taking their maximum proves the symmetric triangle law. Zero diagonal and symmetry give reflexivity and symmetry of the zero-distance relation. The triangle inequality and nonnegativity give transitivity.
\end{proof}
\source{KS78}
We prove these laws directly in \(\R_{\ge0}^{\infty}\) and constructs the zero-distance setoid. It does not identify zero distance with categorical isomorphism. Passing to the quotient can separate zero-distance classes, but would still not prove that those classes are the intended semantic objects.

\subsection{A concrete path category}
Consider four vertices \(A,B,C,D\), and the free path category generated by
\[
 A\xrightarrow{0}B,\qquad B\xrightarrow{0}A,\qquad
 A\xrightarrow{2}C,\qquad C\xrightarrow{5}A.
\]
There are no arrows incident to \(D\), apart from its identity. A path costs the sum of its edge labels. Concatenation is additive and empty paths cost zero, so all cost axioms hold. The directed distances are
\[
 \begin{array}{c|rrrr}
 d_W&A&B&C&D\\\hline
 A&0&0&2&\infty\\
 B&0&0&2&\infty\\
 C&5&5&0&\infty\\
 D&\infty&\infty&\infty&0
 \end{array}
\]
For example, the path from \(B\) through \(A\) to \(C\) costs two. Every path from \(C\) to \(B\) must first pay the edge cost five and can then move from \(A\) to \(B\) for free. Nonnegative loops cannot improve either cost.

\plate{29_transport_cost}{Directed path costs need not be symmetric or finite. Vertices $A$ and $B$ have zero cost in both directions, but they are not isomorphic in the free path category. The distinct zero-cost arrows have no imposed inverse relations.}{fig:transport-cost}

The symmetric zero-distance classes are \(\{A,B\}\), \(\{C\}\), and \(\{D\}\). The distance between the first two classes is five. The third class is infinitely far from each of them. Yet \(A\) and \(B\) are not isomorphic in this category. Any path from one to the other has positive length, so concatenating it with a return path cannot give the length-zero identity. This is a categorical distinction even though the numerical cost is zero.

One can instead impose relations declaring the two arrows inverses. That changes the category. The distance table alone does not record whether those relations were imposed.

\subsection{Why compatibility alone can collapse the geometry}
\begin{proposition}[The zero-arrow collapse]\label{w01:KS79}
Suppose \(\mathcal C\) has zero morphisms and \(W(0:A\to B)=0\) for every pair of objects. Then
\[
 d_W(A,B)=0\quad\text{for all }A,B.
\]
\end{proposition}
\begin{proof}
The zero arrow is one member of the family over which the infimum is taken. Thus \(0\le d_W(A,B)\le W(0)=0\).
\end{proof}
\source{KS79}
For the preadditive tower differential, the zero family of maps is exact. Consequently any proposed nonnegative arrow cost that vanishes on every exact map also vanishes on every zero map. If it satisfies the cost axioms at all, its object distance collapses by the proposition.

The qualification is important. A raw operator defect norm need not satisfy the unweighted composition inequality required of \(W\). The transport Leibniz identity gives coefficients involving the surrounding maps. It is not legitimate to first call an arbitrary defect norm a subadditive cost and then use the metric construction.

\subsection{Preservation changes the admissible arrows}
One response to collapse is to restrict arrows to those satisfying a declared preservation contract. For objects equipped with maps \(p_A:A\to S\), a morphism can be required to satisfy
\[
 p_Bf=p_A.
\]
Identities and composition preserve this equation. Unless \(p_A=0\), the zero arrow is not admissible. In other applications the arrows might be required to be isomorphisms or to retain a particular observable. These are different choices of category, not automatic consequences of small residuals.

Even after this restriction, separation remains a theorem to prove rather than a consequence of terminology. Distinct objects can still be connected by arbitrarily cheap preserving maps. Symmetry can fail, and the infimum can fail to be attained. A quantitative comparison therefore needs four pieces of information: the objects, the admissible arrows, the actual cost, and the meaning of zero distance.

The role of this construction is modest but useful. It prevents a compatibility measure from being silently promoted to a universal geometry. It also gives a valid directed geometry when the separate categorical and cost assumptions really hold.
%
\partnote{From approximation to exact realization}{A vanishing defect is a statement about measurements. A limiting realization also requires control of the candidate itself. This part follows the movement of approximate answers, the closure of admissible correction images, and the meaning of the ambient completion.}
\chap{Exactification without a fixed contraction rate}\label{w01:sec:variable-exactification}
The constructed linear repair in Section~\ref{w01:sec:split} is a useful special case of a more general principle. One can prove convergence without one fixed contraction factor, without a linear update rule, and without a globally Lipschitz iteration. What must not be lost is control of the total movement.

\subsection{The two limits that must be established}
Let \((M,\dist)\) be a complete metric space. Let \(\omega:M\to[0,\infty)\) be a nonnegative residual function, and call a point exact when \(\omega(x)=0\). We regard \(\omega\) as a real-valued function when discussing continuity. Assume it is lower semicontinuous, so that every sublevel set \(\{x:\omega(x)\le a\}\) is closed.

For an approximation sequence \(f_n\), the statements
\[
 \omega(f_n)\longrightarrow0
 \quad\text{and}\quad
 f_n\longrightarrow x
\]
are different. The first concerns the observed discrepancy. The second concerns the mathematical candidate in the chosen metric. Neither implies the other without additional hypotheses.

\begin{theorem}[Summable movement gives exactification]\label{w01:KS71}
Suppose \(b_n\ge0\), \(\sum_{n=0}^{\infty}b_n<\infty\), and
\[
 \dist(f_n,f_{n+1})\le b_n,\qquad \omega(f_n)\longrightarrow0.
\]
Then there is a limit \(x\in M\) satisfying
\[
 f_n\longrightarrow x,\qquad\omega(x)=0,\qquad
 \dist(f_n,x)\le\sum_{k=n}^{\infty}b_k.
\]
\end{theorem}
\begin{proof}
For integers \(m>n\), apply the triangle inequality successively along the finite chain \(f_n,f_{n+1},\ldots,f_m\). It gives
\[
 \dist(f_n,f_m)\le\sum_{k=n}^{m-1}\dist(f_k,f_{k+1})
 \le\sum_{k=n}^{m-1}b_k\le\sum_{k=n}^{\infty}b_k.
\]
Given \(\varepsilon>0\), convergence of the nonnegative series supplies \(N\) for which the final tail is below \(\varepsilon\) whenever \(n\ge N\). Interchanging \(m,n\) when necessary proves the Cauchy condition for all pairs of indices at least \(N\). Completeness, not residual decay, is the hypothesis that now supplies a limit \(x\in M\).

Keep \(n\) fixed. The reverse triangle inequality says
\[
 \bigl|\dist(f_n,f_m)-\dist(f_n,x)\bigr|\le\dist(f_m,x)\longrightarrow0.
\]
Passing to the limit in the uniform tail bound proves the claimed distance certificate at that \(n\).

It remains to prove exactness of the limit. Fix \(\varepsilon>0\). Since \(\omega(f_m)\to0\), an entire tail of the sequence belongs to the sublevel set \(C_\varepsilon=\{z:\omega(z)\le\varepsilon\}\). Lower semicontinuity makes this set closed, so the limit of that tail belongs to it. Hence \(\omega(x)\le\varepsilon\) for every positive \(\varepsilon\). If \(\omega(x)>0\), choosing \(\varepsilon=\omega(x)/2\) contradicts this inequality. Since \(\omega\) is nonnegative, \(\omega(x)=0\). We have not used, or asserted, continuity of \(\omega\) or the stronger equality \(\omega(f_m)\to\omega(x)\) for arbitrary convergent inputs.
\end{proof}
\source{KS71}
In fact it is stated in a complete pseudometric space. In a metric space the limit of this fixed sequence is unique. That does not mean different admissible approximation procedures select the same exact point.

\subsection{Variable rates and a movement budget}
Let \(q_n,C_n\ge0\), and define the prefix product
\[
 Q_0=1,\qquad Q_{n+1}=q_nQ_n.
\]
Assume
\begin{equation}\label{w01:eq:variable-rate}
 \omega(f_{n+1})\le q_n\omega(f_n),\qquad
 \dist(f_n,f_{n+1})\le C_n\omega(f_n).
\end{equation}

\begin{theorem}[Variable-rate exactification]\label{w01:KS72}
If \(Q_n\to0\) and \(\sum_n C_nQ_n<\infty\), then \((f_n)\) has an exact limit and
\begin{equation}\label{w01:eq:variable-tail}
 \dist(f_n,x)\le\omega(f_0)\sum_{k=n}^{\infty}C_kQ_k.
\end{equation}
For constant \(q_n=q\in[0,1)\) and constant \(C_n=C\), the sharper restarted estimate is
\[
 \dist(f_n,x)\le\frac{C}{1-q}\,\omega(f_n).
\]
\end{theorem}
\begin{proof}
The estimate \(\omega(f_n)\le Q_n\omega(f_0)\) follows by induction. At \(n=0\) it is equality. If it holds at \(n\), nonnegativity of \(q_n\) permits multiplication and gives
\[
 \omega(f_{n+1})\le q_n\omega(f_n)
 \le q_nQ_n\omega(f_0)=Q_{n+1}\omega(f_0).
\]
Because \(Q_n\to0\) and \(\omega(f_0)\) is a fixed finite number, the residual tends to zero. The movement assumption then gives
\[
 \dist(f_n,f_{n+1})\le C_nQ_n\omega(f_0).
\]
This is a summable nonnegative budget by the hypothesis on \(\sum C_nQ_n\). All assumptions of Theorem~\ref{w01:KS71} now hold, and its tail certificate is exactly \eqref{w01:eq:variable-tail}. If \(\omega(f_0)=0\), the same estimates make every step zero and every residual zero. No cancellation of that value was used.

For constant rates, the global estimate can be sharpened by restarting at the current index. Fix \(n\). A new induction on \(j\) gives
\[
 \omega(f_{n+j})\le q^j\omega(f_n),\qquad
 \dist(f_{n+j},f_{n+j+1})\le Cq^j\omega(f_n).
\]
Sum the finite chain from \(n\) to \(n+m\), and then let \(m\to\infty\) using the already established limit. The geometric series equals \(1/(1-q)\), including \(q=0\), where its first term is one and all later terms vanish. This proves the restarted bound. The variable-rate proof itself requires only nonnegative \(q_n\), decay of their cumulative products, and summability of the movement weights. It does not insert an unstated upper bound \(q_n<1\) at each step.
\end{proof}
\source{KS72}
The individual factors \(q_n\) need not all be below one. Temporary residual increases are permitted if the prefix products decay and the weighted movements remain summable. Conversely, a decaying product is not enough when its movement budget diverges.

\subsection{A convergent path with no uniform geometric factor}
In \(\R^2\) with the maximum norm, fix \(s\in\R\) and take
\[
 f_n=(s,(n+1)^{-1}),\qquad \omega(u,r)=|r|.
\]
The protected coordinate is the first one. Direct calculation gives
\[
 q_n=\frac{n+1}{n+2},\quad Q_n=\frac1{n+1},\quad
 C_n=\frac1{n+2},\quad
 \dist(f_n,f_{n+1})=\frac1{(n+1)(n+2)}.
\]
No constant \(q<1\) bounds all the ratios \(q_n\), since they tend to one. Nevertheless
\[
 \sum_{k=n}^{\infty}C_kQ_k
 =\sum_{k=n}^{\infty}\left(\frac1{k+1}-\frac1{k+2}\right)
 =\frac1{n+1}.
\]
The limit is \((s,0)\), and the error bound is an equality. The model shows why the variable-rate theorem is not merely a rephrasing of a fixed geometric contraction.

\plate{25_summable_path}{Polynomial residual decay can still give an exact limit with a sharp error certificate. The residual $1/(n+1)$ is not summable, but the actual movement $1/((n+1)(n+2))$ is. The theorem uses the movement series.}{fig:summable-path}

\subsection{Residual bursts can be compatible with convergence}
Set \(q_{2k}=2\), \(q_{2k+1}=1/8\). Then
\[
 Q_{2k}=4^{-k},\qquad Q_{2k+1}=2\cdot4^{-k}.
\]
For \(f_n=(s,Q_n)\), the residual doubles at the start of every pair of steps. Choose \(C_{2k}=1\) and \(C_{2k+1}=7/8\). These give equality in the movement bound, and
\[
 \sum_{n=0}^{\infty}C_nQ_n
 =\sum_{k=0}^{\infty}\left(1+\frac74\right)4^{-k}
 =\frac{11}{3}.
\]
Thus \(f_n\to(s,0)\) despite infinitely many increases. Starting at an even index \(2k\), the remaining movement budget is \(\frac{11}{3}4^{-k}\). At an odd index \(2k+1\), it is \(\frac83 4^{-k}\). These bounds are larger than the actual distance because the path repeatedly moves away and returns.

\plate{26_residual_bursts}{The residual increases at every even-to-odd step, but each two-step product is $1/4$. A convergent product and a summable movement budget control the whole path. Monotonicity of individual residual values is not assumed by the variable-rate theorem.}{fig:residual-bursts}

\subsection{Protected meaning survives a controlled limit}
Return to Banach and normed linear spaces, with continuous linear maps \(d:E\to R\) and \(p:E\to S\). Put \(\omega(f)=\norm{df}\). The residual is continuous, hence lower semicontinuous.

\begin{proposition}[Controlled paths kill the actual obstruction]\label{w01:KS73}
Suppose \(E\) is complete, \(\norm{df_n}\to0\), \(p(f_n)=p(f_0)\), and \(\dist(f_n,f_{n+1})\le b_n\) for a summable nonnegative budget. Then there is \(x\) with
\[
 f_n\to x,\qquad dx=0,\qquad p(x)=p(f_0),
\]
and the constrained obstruction \([df_0]\in R/d(\ker p)\) vanishes.
\end{proposition}
\begin{proof}
The function \(f\mapsto\norm{df}\) is continuous because \(d\) is bounded linear and the norm is continuous. It is therefore an admissible lower semicontinuous residual for Theorem~\ref{w01:KS71}. That theorem supplies a limit \(x\in E\), together with \(\norm{dx}=0\), which means \(dx=0\).

Continuity of \(p\) gives \(p(f_n)\to p(x)\). The left side is the constant sequence with value \(p(f_0)\). Uniqueness of limits in the normed target therefore gives \(p(x)=p(f_0)\). Define the actual vector \(a=f_0-x\). Linearity, rather than a closure argument, now yields
\[
 p(a)=p(f_0)-p(x)=0,\qquad da=df_0-dx=df_0.
\]
Thus \(a\in\ker p\) and \(df_0\in d(\ker p)\). Membership in this algebraic image is precisely what makes the class \([df_0]\) zero. Merely knowing membership in the closure of that image would not justify the same conclusion.
\end{proof}
\source{KS73}
This proposition converts a controlled approximation argument into a statement about the algebraic quotient defined earlier. Merely showing that \(df_n\to0\) would not produce the admissible vector \(f_0-x\), because there might be no candidate limit \(x\).

\subsection{When two repair paths select the same point}
\begin{proposition}[Path independence requires a comparison]\label{w01:KS74}
Let \(f_n\to x\) and \(g_n\to y\) in a metric space. If
\[
 \dist(f_n,g_n)\le\beta_n,\qquad\beta_n\to0,
\]
then \(x=y\). In contrast, exactness and preservation of a nonzero observable alone do not force a unique answer.
\end{proposition}
\begin{proof}
For each \(n\), the triangle inequality gives
\[
 \dist(x,y)\le\dist(x,f_n)+\dist(f_n,g_n)+\dist(g_n,y)
 \le\dist(x,f_n)+\beta_n+\dist(g_n,y).
\]
Given any \(\varepsilon>0\), choose \(n\) large enough that the three terms on the right are each below \(\varepsilon/3\). Thus \(\dist(x,y)\le\varepsilon\) for every positive \(\varepsilon\), so the distance is zero. The metric separation axiom gives \(x=y\). In a pseudometric space only zero distance would follow without an additional separation hypothesis.

For the negative assertion let \(E=\R\times(\R\times\R)\), \(d(s,u,r)=r\), and \(p(s,u,r)=s\). Both \(x=(1,0,0)\) and \(y=(1,1,0)\) have zero defect and protected value one, but their middle coordinates differ. They are distinct points of the same feasible fiber. Constant sequences at those points meet exactness and preservation but not a vanishing comparison bound, so these conditions alone cannot imply path independence.
\end{proof}
\source{KS74}
A stronger worked example uses actual convergent paths from the \emph{same} initial input:
\[
 f_n^{(a)}=(s,a(1-2^{-n}),2^{-n})\qquad(a\in\R).
\]
All paths begin at \((s,0,1)\), keep \(p=s\), and have residual \(2^{-n}\). Their maximum-norm movements are \(\frac12\max\{|a|,1\}2^{-n}\), so every path satisfies geometric exactification. Their limits are \((s,a,0)\). For different \(a,b\),
\[
 \dist(f_n^{(a)},f_n^{(b)})=|a-b|(1-2^{-n})\longrightarrow|a-b|,
\]
not zero. The missing uniqueness hypothesis is visible in the exact direction along which the paths separate.

\plate{27_path_limits}{All paths start at the same candidate, have the same residual at each step, and preserve the same coordinate $s$. They converge to different exact points because the coordinate $u$ is unprotected. A vanishing residual is not a path-comparison budget.}{fig:path-limits}

\subsection{Changing the sampling schedule does not preserve a rate}
A residual profile \(\eta_n\) indexed by resolution is not an iteration trajectory. Nevertheless a useful convergence property is invariant under a cofinal schedule when the profile is monotone.

\begin{proposition}[Cofinal sampling of a decreasing profile]\label{w01:KS75}
Suppose \(\eta_n\ge0\) is nonincreasing and \(\phi:\N\to\N\) is monotone and unbounded. Then
\[
 \eta_n\to0\quad\Longleftrightarrow\quad\eta_{\phi(n)}\to0.
\]
Without the monotonicity of \(\eta\), the reverse implication can fail even for a cofinal schedule.
\end{proposition}
\begin{proof}
The schedule tends to infinity, so convergence of the full profile implies convergence of the sampled one. Conversely, choose a sampled value below any prescribed \(\varepsilon>0\). Every later index of the original profile has no larger value, by monotonicity. This proves convergence of the full profile.

For failure without monotonicity, take \(\eta_{2n}=0\), \(\eta_{2n+1}=1\), and \(\phi(n)=2n\). All sampled values vanish, but infinitely many original values equal one.
\end{proof}
\source{KS75}
Even in the decreasing case, the numerical rate changes. The profile \(\eta_n=1/(n+1)\), sampled at \(\phi(n)=2^n-1\), becomes \(2^{-n}\). This is exponential decay in the \emph{number of observations}, not a proof of a faster correction process at the original resolution scale.

\subsection{Three hypotheses that cannot simply be dropped}
\textbf{Summable movement.} In maximum-norm \(\R^3\), let
\[
 f_n=(s,H_n,(n+1)^{-1}),\qquad
 H_n=\sum_{j=1}^{n}\frac1j.
\]
The first coordinate is protected and the residual is the last coordinate. It tends to zero with the same ratios as the polynomial example. The movement equals \(1/(n+1)\), however, and the unprotected coordinate diverges. Here \(C_n=1\), so \(\sum C_nQ_n\) is the divergent harmonic series. Residual decay and semantic preservation hold, but exactification of this path fails.

\textbf{Completeness.} In the metric space \((0,\infty)\), take \(f_n=1/(n+1)\) and \(\omega(x)=x\). The steps are summable and the residual tends to zero, but there is no limit in this space. Completing the space adds the missing zero. It is essential to say whether that completion belongs to the intended model.

\textbf{Lower semicontinuity.} In \(\R\), define \(\omega(0)=1\) and \(\omega(x)=0\) for \(x\ne0\). The same positive sequence converges with summable movement and residual zero at every step, yet its limit is not exact. The zero sublevel set is not closed. This example isolates why convergence of measurements along a sequence must interact correctly with the ambient topology.
%
\par

\chap{The residual floor and the closure of admissible changes}\label{w01:sec:floor}
An algebraic obstruction asks whether a residual is exactly the defect of an allowed correction. A numerical floor asks how closely allowed defects can approximate it. These questions agree under a closedness hypothesis. Without that hypothesis they can disagree even in a complete Hilbert setting.

\subsection{Distance to the actual correction image}
Let \(R\) be a normed additive group and \(B\le R\) an additive subgroup. In the protected linear model, \(B=d(\ker p)\). For a residual \(\Omega\in R\), define
\[
 \nu_B(\Omega)=\inf_{b\in B}\norm{\Omega-b}.
\]
The subgroup contains zero, so this is a finite nonnegative real number. It is an infimum, not an assertion that a nearest admissible residual exists.

\begin{proposition}[The floor detects closure]\label{w01:KS76}
For every \(b\in B\),
\[
 0\le\nu_B(\Omega)\le\norm{\Omega-b}.
\]
Moreover,
\[
 \nu_B(\Omega)=0\quad\Longleftrightarrow\quad\Omega\in\overline B.
\]
If \(B\) is closed, this is equivalent to \(\Omega\in B\).
\end{proposition}
\begin{proof}
The set of candidate distances is nonempty because \(0\in B\), bounded below by zero, and contains the finite value \(\norm\Omega\). Its infimum is therefore a finite nonnegative real, and the defining lower-bound property gives \(\nu_B(\Omega)\le\norm{\Omega-b}\) for every \(b\in B\).

Suppose \(\nu_B(\Omega)=0\) and fix \(\varepsilon>0\). There must be \(b\in B\) with \(\norm{\Omega-b}<\varepsilon\). Otherwise every candidate distance would be at least \(\varepsilon\), making \(\varepsilon\) a lower bound and forcing the infimum to be at least \(\varepsilon\), a contradiction. Thus every open ball about \(\Omega\) meets \(B\), which is the closure criterion.

Conversely, if \(\Omega\in\overline B\), every such ball supplies \(b\) with \(\norm{\Omega-b}<\varepsilon\). The infimum then lies between zero and \(\varepsilon\) for every positive \(\varepsilon\), so it is zero. If \(B\) is closed, membership in its closure is exactly membership in \(B\). No step asserts that the infimum has a minimizing element when \(B\) is not closed, and closedness alone is being used here only for the zero-floor membership conclusion.
\end{proof}
\source{KS76}
Translation by a member \(b_0\in B\) does not change the floor: replacing \(b\) by \(b-b_0\) gives the same set of distances. Thus the floor is well defined on the algebraic quotient \(R/B\). When \(B\) is a linear subspace, this is the usual quotient seminorm. A nonzero algebraic class can have seminorm zero when \(B\) is not closed. The retained source implements the floor on residual representatives and proves the closure criterion. This quotient interpretation is its elementary translation-invariance calculation, not a new claim that every obstruction quotient carries a separated norm.

\Needspace{12\baselineskip}
\subsection{A precise three-way distinction in this fixed model}
For this specified subgroup and residual there are exactly three possibilities:
\begin{center}
\begin{tabularx}{\linewidth}{@{}p{.29\linewidth}p{.20\linewidth}X@{}}
\toprule Residual location & Algebraic class & Meaning of the floor\\\midrule
\(\Omega\in B\) & Zero & Exact cancellation exists, and the floor is zero.\\
\(\Omega\in\overline B\setminus B\) & Nonzero & Arbitrarily small corrected residuals exist, but no exact cancellation exists.\\
\(\Omega\notin\overline B\) & Nonzero & The floor is strictly positive and blocks every allowed correction.\\\bottomrule
\end{tabularx}
\end{center}
This is a classification for the stated normed-group correction problem, not a universal trichotomy for every possible Komorebi model. Testing which case holds can itself be difficult. The definitions do not supply a decision algorithm.

In finite-dimensional real or complex linear models, every linear subspace is closed. The middle row is therefore absent. It becomes possible in infinite dimensions, or for additive subgroups that are not closed real-linear subspaces. For example the rational subgroup of \(\R\) is dense, so the distance from any irrational real to that subgroup is zero even though its coset is nonzero.

Closedness also should not be confused with a numerical error bound back in the candidate space. The statement \(\Omega\in B\) supplies an admissible correction, but not a bound on its size. The closed-range estimates of Sections~\ref{w01:sec:closed} and~\ref{w01:sec:motion}, or their protected counterparts, are the additional analytic tools that control that size in their declared settings.

\subsection{A persistent floor blocks every correction sequence}
The correction image can vary with the resolution or the admissibility rule. Let \(B_n\le R\) and let \(\Omega_n\in R\) be given.

\begin{proposition}[Uniformly positive floors obstruct asymptotic repair]\label{w01:KS77}
Suppose \(c>0\) and eventually
\[
 c\le\nu_{B_n}(\Omega_n).
\]
For any choices \(b_n\in B_n\), it is impossible that
\[
 \norm{\Omega_n-b_n}\longrightarrow0.
\]
\end{proposition}
\begin{proof}
Every allowed correction satisfies
\(\norm{\Omega_n-b_n}\ge\nu_{B_n}(\Omega_n)\). The corrected norms are therefore eventually at least \(c\). They cannot converge to zero.
\end{proof}
\source{KS77}
The quantifier covers all admissible sequences, not just the output of one repair routine. On the other hand, the hypothesis is an eventually \emph{uniform} positive lower bound. Having a nonzero obstruction class at each stage is not the same statement. The classes might have zero floors, or their positive floors might tend to zero.

A finite-dimensional illustration uses \(R=\R^2\), \(B=\R\times\{0\}\), and \(\Omega_n=(n,1)\). Every correction leaves the second coordinate equal to one, so the floor is one independently of \(n\). Replacing the residuals by \((n,1/(n+1))\) gives nonzero algebraic classes at every stage, but their floors tend to zero. The persistent-floor theorem applies to the first sequence and not the second.

\subsection{The bridge back to exactification}
Proposition~\ref{w01:KS73} and Proposition~\ref{w01:KS76} fit together closely. If corrections produce a norm-convergent, protected path with vanishing residual, the actual quotient class vanishes. If only the corrected residuals tend to zero, all that follows is membership in \(\overline{d(\ker p)}\).

In particular, when the class is nonzero but its floor is zero, \emph{no} protected path with vanishing residual can satisfy all the exactification hypotheses. Something must fail: the path may escape, its movements may not be summable, the candidate space may not be complete, or its residual and semantic maps may not have the required continuity. The next model isolates escape while keeping the spaces Hilbert and both maps continuous.
%
\par

\chap{Exact finite repairs can escape the intended ambient space}\label{w01:sec:escape}
This model links the algebraic obstruction, the numerical floor, the movement of approximations, and the semantic image of an inverse limit. It uses a diagonal operator whose entries are completely explicit. Every finite problem is solvable. The protected infinite problem is not.

\subsection{The complete spaces and the preservation rule}
Index sequences by the positive integers. Set
\[
 E=\ell^2(\N_{>0};\R)\oplus\R,\qquad
 R=\ell^2(\N_{>0};\R),\qquad
 \norm{(u,t)}_E^2=\sum_{n\ge1}|u_n|^2+|t|^2.
\]
Let \(w=(1/n)_{n\ge1}\). It belongs to \(\ell^2\), because
\[
 \sum_{n\ge1}\frac1{n^2}
 \le1+\sum_{n\ge2}\frac1{n(n-1)}=2.
\]
Define the defect and protected observable by
\[
 d(u,t)_n=\frac{u_n+t}{n},\qquad p(u,t)=t.
\]
The diagonal map \(T:u\mapsto(u_n/n)_n\) has operator norm one. Since \(d(u,t)=Tu+tw\),
\[
 \norm{d(u,t)}\le\norm u+|t|\norm w
 \le\sqrt{1+\norm w^2}\,\norm{(u,t)}_E.
\]
Thus both \(d\) and \(p\) are continuous linear maps between the declared complete spaces. No failure of completeness or continuity is built into the model.

Take the raw candidate \(f_0=(0,1)\). Its residual is \(w\), and the coordinate that must be preserved is \(t=1\). An exact protected answer would require
\[
 u_n=-1\quad\text{for every }n.
\]
That sequence does not lie in \(\ell^2\). Consequently no answer in \(E\) is both exact and protected.

In fact \(\ker d=\{0\}\). If \(d(u,t)=0\), then \(u_n=-t\) for every \(n\). A constant square-summable sequence must be zero, so \(t=0\) and \(u=0\). There is an exact answer after abandoning the preservation rule, namely zero, but it changes \(p(f_0)=1\) to zero. Even a trivial ambiguity space does not imply feasibility.

\subsection{The obstruction class is nonzero while its floor is zero}
The admissible correction space is \(\ker p=\ell^2\oplus\{0\}\), with correction image
\[
 B=d(\ker p)=\ran T
  =\{r\in\ell^2:(nr_n)_{n\ge1}\in\ell^2\}.
\]
It contains every finitely supported sequence, so it is dense in \(R\). But \(w\notin B\), because \((nw_n)_n=(1,1,\ldots)\) is not square summable. Therefore
\[
 [w]\ne0\text{ in }R/B,\qquad \nu_B(w)=0.
\]
We obtain the middle case of the classification. The finite-coordinate calculations admit an independent check. For the general floor and exactification results, see Sections~\ref{w01:sec:variable-exactification} and~\ref{w01:sec:floor}.

\subsection{A complete calculation of the finite repairs}
Let \(\mathbf 1_N\) be one in coordinates \(1,\ldots,N\) and zero elsewhere. Put
\[
 a_N=(\mathbf 1_N,0),\qquad f_N=f_0-a_N=(-\mathbf 1_N,1).
\]
Then \(p(f_N)=1\), and the first \(N\) residual coordinates vanish exactly. The remaining residual and movement satisfy
\[
 d(f_N)_n=\begin{cases}0&n\le N,\\1/n&n>N,\end{cases}
 \qquad \norm{a_N}^2=N,\qquad \norm{f_N}^2=N+1.
\]
For every \(N\ge1\), telescoping comparisons give
\begin{equation}\label{w01:eq:escape-tail}
 \frac1{N+1}\le\norm{d(f_N)}^2
 =\sum_{n>N}\frac1{n^2}\le\frac1N.
\end{equation}
Indeed \(1/[n(n+1)]\le1/n^2\le1/[n(n-1)]\) for \(n\ge2\). Summing the two telescoping bounds proves \eqref{w01:eq:escape-tail} without numerically evaluating an infinite series.

The residual tends to zero, but the corrections grow like \(\sqrt N\). Successive candidates differ by a unit coordinate, so
\[
 \norm{f_{N+1}-f_N}=1.
\]
The movement series diverges and the sequence is not Cauchy. This is exactly the hypothesis missing from the summable exactification theorem.

\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule Repaired coordinates \(N\) & \(\norm{a_N}\) & Residual square interval & Finite inverse gain\\\midrule
1 & 1 & \([1/2,1]\) & 1\\
4 & 2 & \([1/5,1/4]\) & 4\\
16 & 4 & \([1/17,1/16]\) & 16\\
64 & 8 & \([1/65,1/64]\) & 64\\\bottomrule
\end{tabular}
\end{center}
The intervals bound the \emph{infinite} residual remaining after the displayed repair. The inverse-gain column concerns a different finite operator, defined below. Keeping those meanings separate prevents a finite success from being mistaken for a uniform infinite certificate.

\fixedplate{28_escaping_repair}{The squared correction size is $N$, while the infinite residual square lies between $1/(N+1)$ and $1/N$. The plotted band consists of proved bounds, not a numerical truncation of the tail. Smaller residuals require larger changes and do not produce a convergent candidate.}{fig:escaping-repair}

\subsection{Escape is not an accident of this particular algorithm}
Suppose an arbitrary protected candidate \((u,1)\) satisfies \(\norm{d(u,1)}\le\varepsilon\). On its first \(N\) coordinates,
\[
 \sum_{n=1}^{N}|u_n+1|^2
 \le N^2\sum_{n=1}^{N}\frac{|u_n+1|^2}{n^2}
 \le N^2\varepsilon^2.
\]
The reverse triangle inequality in \(\R^N\) gives
\begin{equation}\label{w01:eq:escape-necessity}
 \norm u\ge\sqrt N-N\varepsilon\qquad(N\ge1).
\end{equation}
If a sequence of protected candidates has residual tending to zero, then for each fixed \(N\), its eventual correction norms are at least, for example, \(\sqrt N/2\). Taking \(N\) arbitrarily large shows that these norms must tend to infinity. There is no uniformly bounded family of protected corrections with arbitrarily small residual.

Thus changing the iteration rule cannot fix the obstruction while preserving all the declared requirements. One must change the input, the preservation contract, or the intended ambient class. The inequality is a quantitative obstruction to a bounded repair procedure, rather than a failure report from one chosen recurrence.

\subsection{Every finite operator is invertible, but the gains diverge}
On \(\R^N\), let
\[
 T_N=\operatorname{diag}(1,1/2,\ldots,1/N).
\]
It is invertible and \(\norm{T_N^{-1}}=N\) in the Euclidean norm. The upper bound follows by multiplying each coordinate by an integer at most \(N\), and equality is attained at the last coordinate vector. Full finite rank therefore supplies no uniform gain as \(N\to\infty\).

In the infinite space, \(\norm{e_n}=1\) but \(\norm{Te_n}=1/n\), while \(\ker T=\{0\}\). A uniform estimate
\(\dist(u,\ker T)\le C\norm{Tu}\) would force \(1\le C/n\) for every \(n\), which is impossible. This agrees with the nonclosed range already established directly. The low residual directions do not reflect new exact vectors. They reflect increasingly ill-conditioned approximate directions.

\subsection{A coherent inverse-limit point still exists in a larger space}
At each finite level, the protected exact equations have the unique solution
\[
 (-1,\ldots,-1;1)\in\R^N\oplus\R.
\]
Truncation maps the solution at level \(N+1\) to the one at level \(N\). These finite solution sets are singletons, so their inverse limit is also a singleton. Its coordinate description is
\[
 (-1,-1,\ldots;1)\in\R^{\N_{>0}}\times\R.
\]
The coherent point is not missing. It lies outside the intended \(\ell^2\)-based semantic space.

This example does not contradict finite-fiber existence. It distinguishes the ordinary inverse limit of finite views from the image of a separate comparison map that sends square-summable semantic objects to their finite prefixes. The prescribed coherent point is not in that image. Replacing \(\ell^2\) by all sequences makes the equation solvable, but changes the topology and the class of allowed objects.

\begin{insight}
\textbf{Four statements, four answers.} Every finite prefix is exactly solvable. The ordinary coherent inverse-limit point exists. Its protected Hilbert realization does not exist. Approximate protected Hilbert realizations have residuals tending to zero only at the cost of unbounded correction size. All four facts hold simultaneously in one explicit model.
\end{insight}
%
\par

\chap{A bounded repair budget can recover existence}\label{w01:sec:bounded-realization}
The preceding example does not merely lack a convergent iteration. It has no bounded family of increasingly accurate protected corrections. This suggests a converse question. If approximate corrections stay in one bounded region, does an exact answer exist?

For bounded linear equations in a Hilbert space, the answer is yes. This is an existence statement, not a claim that the given sequence converges in norm. A stronger conclusion becomes available when the candidates are the least norm solutions of nested finite constraint systems.

\begin{scopebox}
We use the weak-subsequence lemma below to prove bounded approximate feasibility. For the classical background on weak compactness and quadratic regularization, see~\cite{w01:clason-inverse}.
\end{scopebox}

\subsection{The correction space is the protected kernel}
Let $E,Y,Z$ be real Hilbert spaces, let $d:E\to Y$ and $p:E\to Z$ be bounded linear maps, and fix a raw candidate $f\in E$. Write
\[
 H=\ker p,\qquad T=d|_H:H\to Y,\qquad r=df.
\]
The space $H$ is a closed Hilbert subspace with the norm inherited from $E$. An allowed correction is $a\in H$, and its repaired candidate is $f-a$. Thus
\[
 p(f-a)=pf,\qquad d(f-a)=r-Ta.
\]
The protected exact problem is precisely $Ta=r$. Restricting the domain before optimizing is important. A penalty on $\norm{pa}$ would only discourage a change in the protected data, not prohibit it.

The adjoint below always means $T^*:Y\to H$, taken with the inherited Hilbert metric on $H$. In ambient coordinates this is the projection of $d^*$ onto $H$. A coordinate basis of $\ker p$ need not be orthonormal. Its Gram matrix must then be included in any calculation of correction energy.

\subsection{The compactness needed for the existence argument}
\begin{lemma}[Bounded sequences have weakly convergent subsequences]\label{w01:lem:weak-subsequence}
Every bounded sequence $(a_n)$ in a real Hilbert space has a subsequence converging weakly to some $a$. Moreover,
\[
 \norm a\le\liminf_k\norm{a_{n_k}}.
\]
\end{lemma}
\begin{proof}
Choose $M\ge0$ with $\norm{a_n}\le M$. If $M=0$, every term is zero and the conclusion is immediate. Otherwise let $H_0$ be the closed linear span of the countably many vectors $a_n$. Finite rational linear combinations of those vectors form a countable dense set, so $H_0$ is separable. Apply Gram--Schmidt to a countable dense sequence, omitting zero remainders. This gives either a finite orthonormal basis or a countable orthonormal sequence $(e_j)$ whose closed span is $H_0$. The ambient Hilbert space itself need not be separable.

Each scalar sequence $\langle a_n,e_j\rangle$ is bounded by $M$. For the first coordinate choose a convergent subsequence, for the second choose a subsequence of that subsequence, and continue. Taking the $k$th term from the $k$th nested subsequence, with increasing original indices, yields $a_{n_k}$ for which every fixed coordinate converges. Call the coordinate limits $c_j$. In the finite-dimensional case only finitely many successive selections are required.

For each finite $J$, Bessel's inequality and passage to the limit give
\[
 \sum_{j=1}^Jc_j^2
 =\lim_k\sum_{j=1}^J\langle a_{n_k},e_j\rangle^2\le M^2.
\]
The nondecreasing partial sums are therefore bounded. Orthogonality makes the partial vector sums $\sum_{j\le J}c_je_j$ Cauchy, so completeness defines $a\in H_0$ with $\norm a\le M$.

To verify weak convergence against $h\in H_0$, choose a finite basis combination $h_J$ close to $h$. Then
\[
 |\langle a_{n_k}-a,h\rangle|
 \le |\langle a_{n_k}-a,h_J\rangle|
      +2M\norm{h-h_J}.
\]
For a prescribed tolerance, choose $h_J$ first to control the second term and then $k$ to control the first by finitely many coordinate limits. For a general $h$ in the ambient space, write $h=P_{H_0}h+h_\perp$. The orthogonal component pairs to zero with every $a_{n_k}$ and with $a$, reducing to the preceding case. This proves weak convergence against every test vector.

If $a\ne0$, testing against $a/\norm a$ gives
\[
 \norm a=\lim_k\langle a_{n_k},a/\norm a\rangle
 \le\liminf_k\norm{a_{n_k}}.
\]
The zero limit case follows from nonnegativity. Thus the lower-semicontinuity conclusion concerns the actual norms on the selected subsequence, not only the original bound $M$.
\end{proof}

\begin{theorem}[Bounded approximate feasibility]\label{w01:WR01}
For a bounded linear map $T:H\to Y$ between real Hilbert spaces and $r\in Y$, the following are equivalent:
\[
 \begin{split}
 &r\in\ran T,\\
 &\text{there is a bounded sequence }(a_n)\subset H
       \text{ with }\norm{Ta_n-r}\longrightarrow0.
 \end{split}
\]
If all $\norm{a_n}\le M$, an exact solution exists with norm at most $M$.
\end{theorem}
\begin{proof}
If $Ta=r$, the constant sequence $a_n=a$ is bounded and has zero residual. For the converse, let $\norm{a_n}\le M$ and $Ta_n\to r$ in norm. By the preceding lemma there is a subsequence $a_{n_k}$ converging weakly to $a\in H$ with $\norm a\le M$.

For every fixed $y\in Y$, the adjoint identity and weak convergence give
\[
 \langle Ta,y\rangle
 =\langle a,T^*y\rangle
 =\lim_k\langle a_{n_k},T^*y\rangle
 =\lim_k\langle Ta_{n_k},y\rangle.
\]
The last limit equals $\langle r,y\rangle$ because norm convergence implies convergence of each continuous pairing. Thus $\langle Ta-r,y\rangle=0$ for every $y$. Taking $y=Ta-r$ gives $\norm{Ta-r}^2=0$, hence $Ta=r$.

This proof does not claim that $Ta_{n_k}$ converges in norm merely because $a_{n_k}$ converges weakly. Its norm convergence to $r$ was a separate hypothesis. The boundedness of the candidate corrections is used to obtain a weakly convergent subsequence, and their accurate residuals are used to identify its image exactly. The bound $\norm a\le M$ comes from weak lower semicontinuity, so the exact answer stays inside the same closed budget ball.
\end{proof}

%
\begin{workednote}{The difference between two tails}
For \(T(a)_n=a_n/n\), compare the targets \(r_n=1/n\) and \(s_n=1/n^2\). Solving the first \(N\) equations for \(r\) requires \(a_1=\cdots=a_N=1\), so the norm is at least \(\sqrt N\). For \(s\), the choice \(a_n=1/n\) up to \(N\) and zero thereafter has squared norm at most \(2\). Both residuals tend to zero. Only the second sequence has a uniform budget, and the full solution there is \(a=(1/n)_{n\ge1}\).
\end{workednote}

\written{WR01}

No closed range assumption appears. The theorem concerns a single datum and a bounded family of its corrections. Closed range is the stronger, uniform statement that every attainable datum admits a correction controlled by one residual gain.

An immediate contrapositive is useful. If $r\in\overline{\ran T}\setminus\ran T$, then every sequence with $Ta_n\to r$ satisfies $\norm{a_n}\to\infty$. Otherwise infinitely many terms would lie in one bounded ball, contradicting the theorem along that subsequence. This recovers the escape mechanism of Section~\ref{w01:sec:escape} without using the diagonal formula.

\subsection{Existence does not make an arbitrary sequence converge strongly}
Take $H=Y=\ell^2$ and $Te_n=e_n/n$. The vectors $a_n=e_n$ have norm one and satisfy $Ta_n\to0$. An exact answer exists, namely zero. Yet $\norm{e_n-e_m}=\sqrt2$ for $n\ne m$, so no subsequence converges in norm.

The conclusion of Theorem~\ref{w01:WR01} is the existence of a weak limit along a subsequence that solves the equation. It is not summable movement, a strong convergence rate, or a selection rule for the original candidates. The minimum correction for the zero datum is zero, which this particular sequence never approaches in norm.

\subsection{Minimum energy finite repairs do converge strongly}
\fixedplate{31_nested_energy}{Minimum energy finite corrections behave differently for two data under the same diagonal operator. Bounded partial energy produces a strong Hilbert realization. Escaping partial energy accompanies a coherent product-space point outside the Hilbert space. The attainable energy lies below the explicit bound two.}{fig:nested-energy}

Suppose now that $A_1\supseteq A_2\supseteq\cdots$ are nonempty closed affine subsets of a real Hilbert correction space $H$. A typical $A_n$ consists of corrections satisfying the first $n$ bounded linear observation equations. The sets are affine because the equations are linear, and closed because the observations are continuous.

Let $a_n$ be the unique point of $A_n$ nearest to zero, and put $m_n=\norm{a_n}$. The Hilbert projection theorem supplies these points. It can also be proved directly: a sequence approaching the minimum norm is Cauchy by the parallelogram identity, its limit belongs to the closed convex set, and the same identity gives uniqueness.

\begin{theorem}[A uniform finite budget yields a strong realization]\label{w01:WR02}
For the nested affine sets above, $m_n$ is nondecreasing, and for $m\ge n$,
\begin{equation}\label{w01:eq:nested-energy}
 \norm{a_m-a_n}^2=m_m^2-m_n^2.
\end{equation}
Their intersection is nonempty if and only if $\sup_n m_n<\infty$. In that case $a_n$ converges in norm to the unique least norm point $a_*\in\bigcap_n A_n$, with
\[
 \norm{a_*-a_n}^2=\norm{a_*}^2-\norm{a_n}^2.
\]
If the intersection is empty, then $m_n\to\infty$.
\end{theorem}
\begin{proof}
The nearest-point theorem for nonempty closed convex subsets of a Hilbert space, proved in Appendix~\ref{w01:app:proof-tools}, supplies $a_n$. Write $A_n=a_n+L_n$, where $L_n$ is its closed direction subspace. For $\ell\in L_n$ and every real $t$, the vector $a_n+t\ell$ belongs to $A_n$. Minimality implies
\[
 0\le\norm{a_n+t\ell}^2-\norm{a_n}^2
 =2t\langle a_n,\ell\rangle+t^2\norm\ell^2.
\]
Allowing both signs of arbitrarily small $t$ forces $\langle a_n,\ell\rangle=0$.

If $m\ge n$, nesting gives $a_m\in A_n$, so $a_m-a_n\in L_n$. Expanding its norm therefore gives
\[
 \norm{a_m}^2
 =\norm{a_n+(a_m-a_n)}^2
 =\norm{a_n}^2+\norm{a_m-a_n}^2.
\]
This is the exact energy identity. It also makes $m_n^2$ nondecreasing.

Suppose these energies are bounded, and let $L=\lim_n m_n^2$. Given $\epsilon>0$, choose $N$ with $L-m_N^2<\epsilon^2$. For $m\ge n\ge N$,
\[
 \norm{a_m-a_n}^2=m_m^2-m_n^2\le L-m_N^2<\epsilon^2.
\]
Thus $(a_n)$ is Cauchy and has a norm limit $a_*$. For each fixed $n$, all terms from that index onward belong to the closed set $A_n$, so $a_*\in A_n$. This places $a_*$ in their entire intersection.

If $a$ lies in the intersection, then $\norm a\ge\norm{a_n}$ for every $n$. Norm continuity gives $\norm a\ge\norm{a_*}$. Uniqueness follows from the nearest-point theorem applied to the intersection, which is closed and convex and now known to be nonempty. Alternatively, the midpoint of two different minimizers would have strictly smaller norm by the parallelogram identity. Taking $m\to\infty$ in the finite energy identity yields
\[
 \norm{a_*-a_n}^2=\norm{a_*}^2-\norm{a_n}^2.
\]
Conversely, any element of the intersection bounds every minimum norm from above. Therefore an empty intersection forces the nondecreasing sequence $m_n$ to be unbounded. A nondecreasing unbounded nonnegative sequence tends to infinity, giving the last conclusion.
\end{proof}
\written{WR02}

The finite answers need not extend one another coordinate by coordinate. Their shared feature is minimum energy in one common ambient Hilbert space. This is the extra geometry that forces their differences to be orthogonal to the earlier minimizers.

For the attainable diagonal datum $r_n=1/n^2$ under $Tu=(u_n/n)$, with $n\ge1$, the first $N$ equations force correction coordinate $n$ to equal $1/n$ for $n\le N$. Their minimum energy completion is zero beyond $N$, and
\[
 m_N^2=\sum_{n=1}^{N}\frac1{n^2}\le2.
\]
These corrections converge strongly to $(1/n)$. For the escaping datum $r_n=1/n$, the corresponding energy is $m_N^2=N$. Every finite equation is again solved, but the budget test now rules out an ambient solution.

\begin{insight}
Finite consistency is not enough by itself. For nested closed affine problems in one Hilbert space, a uniform bound on the minimum correction norms is exactly what upgrades finite feasibility to ambient feasibility. This is a datum-specific test, not a uniform inverse bound for the operator.
\end{insight}
%
\chap{The attainable residual at a fixed correction budget}\label{w01:sec:budget-frontier}
The unrestricted floor $\dist(r,\ran T)$ forgets how large a correction must be. To retain that information, fix a nonnegative budget $M$ and define
\[
 \beta_{T,r}(M)=\inf_{\norm a\le M}\norm{r-Ta}.
\]
The norm is the actual correction norm in $H=\ker p$. It is not the norm of arbitrary coordinates used to represent that kernel. The function $\beta$ describes the smallest residual compatible with a declared amount of allowed change.

\subsection{At every finite budget the residual minimum exists}
\begin{theorem}[Attainment and shape of the budget profile]\label{w01:WR03}
For a bounded linear map between real Hilbert spaces, the infimum defining $\beta(M)$ is attained for every $M\ge0$. The profile is nonincreasing and convex. For $0\le M_1\le M_2$,
\[
 0\le\beta(M_1)-\beta(M_2)\le\norm T(M_2-M_1).
\]
Writing $C=\overline{\ran T}$, $b=P_Cr$, and $q=\norm{r-b}$, one has
\[
 \lim_{M\to\infty}\beta(M)=q.
\]
The equality $\beta(M)=q$ at a finite budget is equivalent to the existence of $a$ with $Ta=b$ and $\norm a\le M$. In particular,
\[
 \beta(M)=0\quad\Longleftrightarrow\quad
 \exists a\in H:\ Ta=r,\ \norm a\le M.
\]
\end{theorem}
\begin{proof}
The feasible ball is nonempty because it contains zero, and the infimum lies between zero and $\norm r$. Choose $a_n$ in that ball with $\norm{r-Ta_n}\to\beta(M)$. A weakly convergent subsequence has limit $a$ with $\norm a\le M$. Bounded linearity makes $r-Ta_{n_k}$ converge weakly to $r-Ta$. Applying weak lower semicontinuity in the target gives
\[
 \norm{r-Ta}\le\liminf_k\norm{r-Ta_{n_k}}=\beta(M).
\]
The reverse inequality holds by the definition of the infimum, so $a$ attains it. When $M=0$ the only feasible correction is zero, and the same conclusion reads $\beta(0)=\norm r$.

For convexity, take minimizers $a_1,a_2$ at budgets $M_1,M_2$ and $t\in[0,1]$. The candidate $a_t=ta_1+(1-t)a_2$ satisfies
\[
 \norm{a_t}\le tM_1+(1-t)M_2,
\]
and its residual is $t(r-Ta_1)+(1-t)(r-Ta_2)$. The triangle inequality therefore gives
\[
 \beta(tM_1+(1-t)M_2)\le t\beta(M_1)+(1-t)\beta(M_2).
\]
Monotonicity follows from inclusion of balls. If $0\le M_1\le M_2$ and $M_2>0$, choose a minimizer $a_2$ at $M_2$ and put $a_1'=(M_1/M_2)a_2$. Then $\norm{a_1'}\le M_1$ and $\norm{a_2-a_1'}\le M_2-M_1$, so
\[
 \beta(M_1)\le\norm{r-Ta_1'}
 \le\beta(M_2)+\norm T(M_2-M_1).
\]
Together with monotonicity this proves the Lipschitz estimate. The omitted case $M_2=0$ has $M_1=0$ and is equality.

Since $r-b$ is orthogonal to $C$ and $b-Ta\in C$, every correction satisfies
\begin{equation}\label{w01:eq:range-decomposition}
 \norm{r-Ta}^2=q^2+\norm{b-Ta}^2.
\end{equation}
Thus $\beta(M)\ge q$. Given $\epsilon>0$, range density in $C$ supplies one correction $a$ with $\norm{b-Ta}<\epsilon$. For every $M\ge\norm a$ it follows that
\[
 q\le\beta(M)\le\sqrt{q^2+\epsilon^2}.
\]
First letting the budget increase and then letting $\epsilon\downarrow0$ proves the limit.

Finally, if $\beta(M)=q$, choose an attaining correction in that ball. The orthogonal identity forces $\norm{b-Ta}^2=0$, hence $Ta=b$. Conversely such a correction attains residual $q$. Setting $q=0$ proves the exact-feasibility criterion. Attainment at fixed budget is essential to the forward implication: a zero unrestricted infimum would not itself supply a preimage.
\end{proof}
\written{WR03}

Although $\ran T$ may not be closed, the image $T(\{a:\norm a\le M\})$ of each closed budget ball is closed and convex. To see closedness, take a convergent sequence in that image, lift it to the bounded ball, and apply the weak limit argument. The full range is the increasing union of these closed images. Passing to an unlimited budget can therefore lose closedness even though every fixed-budget optimization is well posed.

The nearest reachable image $y_M=P_{T(\{a:\norm a\le M\})}r$ is unique, so the best residual vector $r-y_M$ is unique as well. Corrections mapping to $y_M$ can differ by vectors in $\ker T$. Among those corrections there is a unique least norm correction. These two uniqueness statements should not be confused with injectivity of $T$.

\subsection{A dual witness can rule out every correction in the budget}
\begin{theorem}[A sharp budget certificate]\label{w01:WR04}
For every $M\ge0$,
\begin{equation}\label{w01:eq:budget-dual}
 \beta_{T,r}(M)=
 \max_{\norm z\le1}\bigl(\langle r,z\rangle-M\norm{T^*z}\bigr).
\end{equation}
Thus any single $z$ with $\norm z\le1$ and
\[
 \langle r,z\rangle-M\norm{T^*z}>\varepsilon
\]
certifies that no correction of norm at most $M$ has residual at most $\varepsilon$.
\end{theorem}
\begin{proof}
For every $\norm a\le M$ and $\norm z\le1$, the adjoint identity and Cauchy--Schwarz give
\[
\begin{aligned}
 \langle r,z\rangle-M\norm{T^*z}
 &=\langle r-Ta,z\rangle+\langle a,T^*z\rangle-M\norm{T^*z}\\
 &\le\langle r-Ta,z\rangle
 \le\norm{r-Ta}.
\end{aligned}
\]
Taking the infimum over corrections proves that every proposed dual value is at most $\beta(M)$. This part alone already proves the impossibility certificate.

To prove sharpness, let $a_M$ be an attaining correction from Theorem~\ref{w01:WR03} and put $v=r-Ta_M$. If $v=0$, then $\beta(M)=0$ and $z=0$ attains the dual bound. Assume henceforth $v\ne0$ and set $z=v/\norm v$.

Fix any feasible $a$ and put $h=a-a_M$. The segment $a_M+th$ is feasible for $0\le t\le1$. Minimality gives, for $t>0$,
\[
 0\le\norm{v-tTh}^2-\norm v^2
   =-2t\langle v,Th\rangle+t^2\norm{Th}^2.
\]
Divide by $t$ and let $t\downarrow0$. It follows that $\langle v,T(a-a_M)\rangle\le0$, hence
\[
 \langle T^*z,a\rangle\le\langle T^*z,a_M\rangle
 \quad(\norm a\le M).
\]
The support value of a Hilbert ball can be computed directly. If $T^*z\ne0$ and $M>0$, it is attained at $a=M T^*z/\norm{T^*z}$ and equals $M\norm{T^*z}$. If either factor is zero, every feasible pairing is zero and the same formula holds. Thus
\[
 \langle T^*z,a_M\rangle=M\norm{T^*z}.
\]
Substituting this equality gives
\[
 \langle r,z\rangle-M\norm{T^*z}
 =\langle r-Ta_M,z\rangle=\norm v=\beta(M).
\]
We have constructed an attaining witness and thereby justified the word ``maximum.'' The proof uses one-sided variations in a convex ball, not an unproved exchange of an infimum and a supremum.
\end{proof}
\written{WR04}

In finite dimensions this is a checkable inequality, not merely an optimization prescription. A program may propose the correction or the witness. The displayed inequality can be verified independently of the proposal procedure. In a protected ambient calculation, use the restricted adjoint, not $d^*$ without projection onto $\ker p$.

\subsection{A two-dimensional calculation of the supporting witness}
Take
\[
 T=\begin{pmatrix}1&0\\0&1/2\end{pmatrix},\qquad r=(1,1),\qquad
 a=(1/2,2/5),\qquad v=r-Ta=(1/2,4/5).
\]
Then $T^*v=a$. At the budget $M=\norm a=\sqrt{41}/10$, the normalized vector $z=v/\norm v$ gives
\[
 \langle r,v\rangle-\norm a\norm{T^*v}
 =\frac{13}{10}-\frac{41}{100}=\frac{89}{100}=\norm v^2.
\]
Consequently $a$ is a globally optimal budgeted correction and $\beta(M)=\sqrt{89}/10$. It is not necessary to compare it with a dense numerical grid of competing vectors. The supporting witness proves optimality over the entire ball.

\fixedplate{32_budget_certificate}{The image of a Euclidean correction ball is an ellipse. The nearest reachable point has a residual normal to a supporting line. That same residual, normalized, is the dual witness in the exact budget formula. The plotted point and budget are the rational example in the text.}{fig:budget-certificate}

\subsection{How measurement and model uncertainty affect the budget}
\begin{theorem}[A robust budget profile]\label{w01:WR05}
Suppose the bounded linear map $\widetilde T:H\to Y$ and the datum $\widetilde r\in Y$ satisfy
\[
 \norm{T-\widetilde T}\le\eta,\qquad
 \norm{r-\widetilde r}\le\delta,\qquad\eta,\delta\ge0.
\]
For every $M\ge0$,
\[
 \abs{\beta_{T,r}(M)-\beta_{\widetilde T,\widetilde r}(M)}
 \le\delta+\eta M.
\]
In particular, for $\norm z\le1$,
\[
 \beta_{T,r}(M)\ge
 \langle\widetilde r,z\rangle-M\norm{\widetilde T^*z}
       -\delta-\eta M.
\]
\end{theorem}
\begin{proof}
Fix a feasible correction $a$. The two residual vectors have difference
\[
 (r-Ta)-(\widetilde r-\widetilde Ta)
 =(r-\widetilde r)-(T-\widetilde T)a,
\]
whose norm is at most $c=\delta+\eta M$. The reverse triangle inequality therefore gives both inequalities
\[
 \norm{r-Ta}\le\norm{\widetilde r-\widetilde Ta}+c,
 \qquad
 \norm{\widetilde r-\widetilde Ta}\le\norm{r-Ta}+c.
\]
The domain of feasible corrections is identical in the two problems. Taking the infimum of each inequality over that common domain yields
\[
 \beta_{T,r}(M)\le\beta_{\widetilde T,\widetilde r}(M)+c,
 \qquad
 \beta_{\widetilde T,\widetilde r}(M)\le\beta_{T,r}(M)+c.
\]
These are precisely the absolute-value bound. One could equivalently evaluate at the two attained minimizers, but no relation between those minimizers is needed.

For any admissible $z$, Theorem~\ref{w01:WR04} for the nominal problem gives
\[
 \beta_{\widetilde T,\widetilde r}(M)
 \ge\langle\widetilde r,z\rangle-M\norm{\widetilde T^*z}.
\]
Combine this with the lower half of the preceding comparison. The result is a certificate against every correction in the original fixed ball, reduced by the explicit uncertainty allowance. If the correction space itself changed, the common-domain step would fail and this proof would no longer apply.
\end{proof}
\written{WR05}

This estimate identifies a practical boundary of increasingly large corrections. A model error $\eta$ is amplified by the correction budget even if the measured residual is tiny. The candidate-level inequality is
\[
 \norm{r-Ta}\le\norm{\widetilde r-\widetilde Ta}+\delta+\eta\norm a.
\]
The theorem compares maps on one fixed correction space. It does not cover an uncertain preservation map whose kernel itself changes.

\fixedplate{33_budget_uncertainty}{The nominal budget profile is surrounded by the rigorous uncertainty band $\delta+\eta M$. A large budget can improve the nominal fit while enlarging the uncertainty in that conclusion. The example uses $T=1$, $r=1$, $\delta=1/20$, and $\eta=1/10$.}{fig:budget-uncertainty}
%
\par

\chap{Regularization selects a protected correction}\label{w01:sec:regularized-repair}
A fixed budget asks how small the residual can become without exceeding an allowed correction size. Quadratic regularization reverses the emphasis. It asks for the best compromise between the residual and the size of the change. The resulting problem has a unique answer even when the exact protected equation has no solution.

That last sentence is both its usefulness and its limitation. The existence of a regularized answer is not a proof of exact realizability. The limiting behavior, rather than the mere existence of the minimizer, supplies the diagnosis.

\subsection{The normal equation is derived in the protected space}
For $\alpha>0$, define on $H=\ker p$
\[
 J_\alpha(a)=\norm{Ta-r}^2+\alpha\norm a^2.
\]
Both norms are the declared Hilbert norms. All minimizers below are corrections in $H$, so preservation is exact for every parameter, not just in the limit. This is ordinary quadratic Tikhonov regularization applied to the actual protected correction operator. See Tikhonov~\cite[\S2]{w01:Tikhonov1963} for the variational method and Clason~\cite{w01:clason-inverse} for the Hilbert space formulation. The proof here does not require $T$ to be compact.

\begin{theorem}[A unique regularized correction]\label{w01:WR06}
For every $\alpha>0$, there is a unique minimizer
\[
 a_\alpha=(T^*T+\alpha I)^{-1}T^*r.
\]
It satisfies $T^*(r-Ta_\alpha)=\alpha a_\alpha$. For every $a\in H$,
\begin{equation}\label{w01:eq:regularization-energy}
 J_\alpha(a)-J_\alpha(a_\alpha)
 =\norm{T(a-a_\alpha)}^2+\alpha\norm{a-a_\alpha}^2.
\end{equation}
\end{theorem}
\begin{proof}
\emph{Step 1: the normal operator has an actual bounded inverse.} Let $B=T^*T+\alpha I:H\to H$. It is bounded and self-adjoint. For every $h\in H$,
\[
 \langle Bh,h\rangle=\norm{Th}^2+\alpha\norm h^2
 \ge\alpha\norm h^2.
\]
If $h\ne0$, Cauchy--Schwarz and division by $\norm h$ give $\norm{Bh}\ge\alpha\norm h$. The same inequality holds at zero. It implies injectivity of $B$.

To prove closedness of its range, suppose $Bh_n\to y$. Applying the lower bound to $h_n-h_m$ gives
\[
 \norm{h_n-h_m}\le\alpha^{-1}\norm{Bh_n-Bh_m}.
\]
Thus $h_n$ is Cauchy. Completeness of $H$ supplies a limit $h$, and continuity gives $Bh=y$. If $y$ is orthogonal to the range of $B$, then for every $h$,
\[
 0=\langle Bh,y\rangle=\langle h,By\rangle.
\]
Taking $h=By$ gives $By=0$, and injectivity gives $y=0$. A closed subspace with zero orthogonal complement is the whole Hilbert space, so $\ran B=H$.

The inverse therefore exists. Its linearity follows from uniqueness of preimages, and its bound is $\norm{B^{-1}y}\le\alpha^{-1}\norm y$. This construction does not assume closedness of $\ran T$. It uses the positive term $\alpha I$ in the normal operator.

\emph{Step 2: define the optimizer and prove its normal equation.} Set $a_\alpha=B^{-1}T^*r$. Then $Ba_\alpha=T^*r$, or equivalently
\[
 T^*(Ta_\alpha-r)+\alpha a_\alpha=0.
\]
Because the construction takes place in $H=\ker p$, it already satisfies the exact protection requirement.

\emph{Step 3: prove global minimality, rather than just stationarity.} Write any proposed correction as $a=a_\alpha+h$ and set $s=Ta_\alpha-r$. Expanding both squared norms gives
\[
\begin{aligned}
 J_\alpha(a_\alpha+h)-J_\alpha(a_\alpha)
 &=\norm{Th}^2+\alpha\norm h^2
     +2\langle s,Th\rangle+2\alpha\langle a_\alpha,h\rangle\\
 &=\norm{Th}^2+\alpha\norm h^2
     +2\langle T^*s+\alpha a_\alpha,h\rangle\\
 &=\norm{Th}^2+\alpha\norm h^2.
\end{aligned}
\]
This is the asserted energy identity. It is nonnegative and, since $\alpha>0$, vanishes only for $h=0$. Therefore $a_\alpha$ is the unique global minimizer. In the zero correction space, the same construction and identities reduce to its single element, zero.
\end{proof}
\written{WR06}

A declared regularization parameter is part of the problem. A calculation that changes $\alpha$ is solving a different optimization problem, even if the protected data and forward operator stay fixed. On the other hand, the preservation condition itself does not change with $\alpha$.

\subsection{Coordinate bases must retain the correction metric}
In finite dimensions, choose orthonormal coordinates in the ambient candidate and residual spaces. Let $B$ have linearly independent columns spanning $\ker p$. The columns of $B$ need not be orthonormal. Write $a=Bc$. The coefficient vector $c$ is a representation of the correction, not necessarily an isometric one. Set
\[
 S=dB,\qquad G=B^{\mathsf T}B.
\]
The correct coordinate equation is
\begin{equation}\label{w01:eq:gram-regularization}
 (S^{\mathsf T}S+\alpha G)c=S^{\mathsf T}r.
\end{equation}
The matrix $G$ is positive definite because the columns are independent. Replacing $G$ by the identity changes the meaning of correction size unless the chosen basis is orthonormal.

For example, let $d(a_1,a_2)=a_1$, $p(a_1,a_2)=a_1-a_2$, $r=1$, and $\alpha=1$. A basis of $\ker p$ is the column $B=(1,1)^{\mathsf T}$. Here $S=1$ and $G=2$, so the correction is $(1/3,1/3)$. Penalizing the coordinate with $G=1$ instead gives $(1/2,1/2)$. The latter is not the optimizer for the ambient Euclidean norm. The difference is a metric change, not a discrepancy between equivalent calculations.

The accompanying executable example constructs the nullspace basis over the rationals, retains its Gram matrix, solves \eqref{w01:eq:gram-regularization}, and returns both the correction and an exact normal-equation residual. It also handles a zero-dimensional protected kernel without assuming the existence of a nonzero correction.

\subsection{Parameter monotonicity and the fixed-budget problem}
\begin{proposition}[Regularized answers lie on the budget frontier]\label{w01:WR07}
If $0<\alpha<\gamma$, then
\[
 \norm{a_\alpha}\ge\norm{a_\gamma},\qquad
 \norm{r-Ta_\alpha}\le\norm{r-Ta_\gamma}.
\]
At $M_\alpha=\norm{a_\alpha}$,
\[
 \beta(M_\alpha)=\norm{r-Ta_\alpha}.
\]
When $v_\alpha=r-Ta_\alpha\ne0$, its normalization is an optimizing witness in Theorem~\ref{w01:WR04} at that budget.
\end{proposition}
\begin{proof}
Let $A_\alpha=\norm{a_\alpha}^2$ and $R_\alpha=\norm{r-Ta_\alpha}^2$. Comparing the two admissible minimizers in each other's objectives gives
\[
 R_\alpha+\alpha A_\alpha\le R_\gamma+\alpha A_\gamma,
 \qquad R_\gamma+\gamma A_\gamma\le R_\alpha+\gamma A_\alpha.
\]
Add these inequalities and cancel the residual terms. The result is
\[
 (\gamma-\alpha)(A_\alpha-A_\gamma)\ge0.
\]
Since $\gamma>\alpha$, it follows that $A_\alpha\ge A_\gamma$. Return to the first comparison to obtain
\[
 R_\alpha-R_\gamma\le\alpha(A_\gamma-A_\alpha)\le0.
\]
Taking square roots, which preserves order for nonnegative numbers, proves both monotonicity statements.

At $M_\alpha=\norm{a_\alpha}$, the vector $a_\alpha$ is budget-feasible. If another correction $a$ in that ball had strictly smaller residual norm, then
\[
 J_\alpha(a)
 =\norm{r-Ta}^2+\alpha\norm a^2
 <\norm{r-Ta_\alpha}^2+\alpha\norm{a_\alpha}^2,
\]
contradicting its defining minimality. Thus it attains the budget frontier.

For the witness statement, let $v=r-Ta_\alpha\ne0$. The normal equation gives $T^*v=\alpha a_\alpha$. Also $r=v+Ta_\alpha$, hence
\[
 \langle r,v\rangle
 =\norm v^2+\langle a_\alpha,T^*v\rangle
 =\norm v^2+\alpha\norm{a_\alpha}^2.
\]
For $z=v/\norm v$, the support penalty is
\[
 M_\alpha\norm{T^*z}
 =\frac{\alpha\norm{a_\alpha}^2}{\norm v}.
\]
Subtracting it from $\langle r,z\rangle$ yields $\norm v=\beta(M_\alpha)$, so this is an optimizing witness. This calculation also covers a zero correction $a_\alpha$ with nonzero residual. If $v=0$, normalization is unavailable, but the zero witness attains the zero budget residual.
\end{proof}
\written{WR07}

This links a penalized calculation to a hard-budget certificate. It does not say that every larger budget must produce a different answer. Once the least-squares floor is attained, excess budget can be irrelevant. If $T^*r=0$, every regularized correction is zero and the entire profile is constant.

\subsection{The limit separates projection from actual realizability}
Keep $C=\overline{\ran T}$, $b=P_Cr$, and $q=\norm{r-b}$. Since $r-b\in\ker T^*$, the regularized corrections depend on $b$, not on the component that is orthogonal to the closure of all attainable residuals.

\begin{theorem}[The regularization limit alternative]\label{w01:WR08}
As $\alpha\downarrow0$,
\[
 Ta_\alpha\longrightarrow b,\qquad
 \norm{r-Ta_\alpha}\longrightarrow q,\qquad
 \alpha\norm{a_\alpha}^2\longrightarrow0.
\]
If $b\in\ran T$, let $a^\dagger$ be its unique minimum norm preimage. Then
\[
 a_\alpha\longrightarrow a^\dagger\quad\text{in norm}.
\]
If $b\notin\ran T$, then $\norm{a_\alpha}\to\infty$.
\end{theorem}
\begin{proof}
\emph{Step 1: identify the unavoidable component.} Since $r-b\perp\overline{\ran T}$, the adjoint identity gives $T^*(r-b)=0$. Thus $a_\alpha(r)=a_\alpha(b)$. For every correction the orthogonal decomposition is
\[
 \norm{r-Ta}^2=q^2+\norm{b-Ta}^2.
\]
In particular both the residual square and the minimum objective are at least $q^2$.

\emph{Step 2: take the small-parameter limit in the correct order.} Let $\epsilon>0$. Since $b$ lies in the closure of the range, choose a single $a\in H$ with $\norm{r-Ta}^2<q^2+\epsilon$. This $a$ is chosen before $\alpha$. Minimality gives
\[
 q^2\le\norm{r-Ta_\alpha}^2
 \le J_\alpha(a_\alpha)
 \le q^2+\epsilon+\alpha\norm a^2.
\]
For sufficiently small $\alpha$, the last term is below $q^2+2\epsilon$ (and if $a=0$ it is already below $q^2+\epsilon$). Hence both intervening quantities tend to $q^2$. Their difference is $\alpha\norm{a_\alpha}^2$, which tends to zero. The orthogonal decomposition now implies $\norm{Ta_\alpha-b}^2\to0$, and taking square roots gives the first two limits.

\emph{Step 3: when the projected datum is attained, obtain a uniform bound.} Suppose $b\in\ran T$. The preimage set is a nonempty closed affine subset, so projection of zero supplies its unique minimum-norm element $a^\dagger$. Comparing with it and subtracting $q^2$ gives
\[
 \norm{Ta_\alpha-b}^2+\alpha\norm{a_\alpha}^2
 \le\alpha\norm{a^\dagger}^2.
\]
Thus $\norm{a_\alpha}\le\norm{a^\dagger}$ for every $\alpha>0$. This bound does not follow merely from the previously proved vanishing weighted penalty.

\emph{Step 4: strengthen weak convergence to norm convergence.} Take an arbitrary sequence $\alpha_n\downarrow0$, or more generally positive $\alpha_n\to0$. The bound supplies a weakly convergent subsequence $a_{\alpha_{n_k}}\rightharpoonup a$. Since its images converge in norm to $b$, the adjoint pairing argument of Theorem~\ref{w01:WR01} yields $Ta=b$. Weak lower semicontinuity gives
\[
 \norm a\le\liminf_k\norm{a_{\alpha_{n_k}}}
 \le\norm{a^\dagger}.
\]
Minimality and uniqueness of $a^\dagger$ force $a=a^\dagger$. Moreover the same lower bound, together with the uniform upper bound, gives convergence of the norms to $\norm{a^\dagger}$. In a real Hilbert space,
\[
 \norm{a_{\alpha_{n_k}}-a^\dagger}^2
 =\norm{a_{\alpha_{n_k}}}^2+\norm{a^\dagger}^2
       -2\langle a_{\alpha_{n_k}},a^\dagger\rangle\longrightarrow0.
\]
Thus this subsequence converges strongly. If the full positive-parameter family failed to converge strongly, there would be an $\epsilon>0$ and parameters $\alpha_n\to0$ whose corrections all stayed at distance at least $\epsilon$ from $a^\dagger$. The argument just given would produce a strongly convergent subsequence of them, a contradiction. This proves the limit for the entire parameter family.

\emph{Step 5: in the unattained case the norms tend to infinity.} If $b\notin\ran T$ and the norms failed to tend to infinity, there would exist $M<\infty$ and positive $\alpha_n\to0$ with $\norm{a_{\alpha_n}}\le M$. Their images still tend to $b$ by Step 2. Theorem~\ref{w01:WR01} would then put $b$ in the actual range, a contradiction. This proves divergence of the norms, not just unboundedness somewhere along the path.
\end{proof}
\written{WR08}

The vanishing penalty $\alpha\norm{a_\alpha}^2$ is not a boundedness certificate for $a_\alpha$. Its coefficient is tending to zero. In the escaping case, the penalty and residual can both tend to zero while the actual corrections diverge.

\begin{center}
\begin{tabularx}{\linewidth}{@{}p{.17\linewidth}p{.26\linewidth}X@{}}
\toprule Residual floor & Is $b$ attained? & Limit of the protected corrections\\\midrule
$q=0$ & Yes & Strong convergence to the nearest exact protected correction.\\[3pt]
$q=0$ & No & Residual vanishes, correction norms diverge, no exact protected answer.\\[3pt]
$q>0$ & Yes & Strong convergence to the least-squares correction of minimum norm, not an exact answer.\\[3pt]
$q>0$ & No & A positive residual floor and diverging correction norms occur together.\\\bottomrule
\end{tabularx}
\end{center}

The last case is not hypothetical. Let $Tu=(u_n/n)$ on $\ell^2$, define $Su=(Tu,0)$ into $\ell^2\oplus\R$, and take $r=((1/n),1)$. Then $b=((1/n),0)$ is in the closure but not the range, while $q=1$. The same escaping corrections as before coexist with an irreducible orthogonal residual. Positive floor and unbounded correction cost are independent features.

\subsection{Noise is controlled at a fixed parameter}
\fixedplate{34_noise_filter}{For one singular value $\sigma$, the response to residual-data noise is $\sigma/(\sigma^2+\alpha)$. Its maximum occurs at $\sigma=\sqrt\alpha$ and equals $1/(2\sqrt\alpha)$. The plot evaluates this formula and the universal horizontal bounds at three explicit positive parameters.}{fig:noise-filter}

\begin{theorem}[Data sensitivity and a convergent parameter choice]\label{w01:WR09}
For two residual data vectors $r,\widetilde r$ with $\norm{r-\widetilde r}\le\delta$ and the same $T,\alpha$,
\[
 \norm{a_\alpha(r)-a_\alpha(\widetilde r)}
 \le\frac{\delta}{2\sqrt\alpha},\qquad
 \norm{T(a_\alpha(r)-a_\alpha(\widetilde r))}\le\delta.
\]
The coefficient $1/(2\sqrt\alpha)$ is sharp over bounded linear Hilbert operators. If $b=P_Cr\in\ran T$, $\alpha(\delta)\to0$, and $\delta/\sqrt{\alpha(\delta)}\to0$, then the noisy corrections converge strongly to $a^\dagger$ as $\delta\to0$.
\end{theorem}
\begin{proof}
Both corrections are constructed at the same positive parameter and in the same Hilbert correction space. Let $h=a_\alpha(\widetilde r)-a_\alpha(r)$ and $e=\widetilde r-r$. Subtract the two normal equations to obtain
\[
 (T^*T+\alpha I)h=T^*e.
\]
Pair with $h$ and use the adjoint identity:
\[
 \norm{Th}^2+\alpha\norm h^2
 =\langle e,Th\rangle\le\delta\norm{Th}.
\]
Put $t=\norm{Th}\ge0$. If $t>0$, dropping the nonnegative penalty and dividing by $t$ gives $t\le\delta$. If $t=0$, that inequality is already true. Completing the scalar square gives
\[
 \alpha\norm h^2\le\delta t-t^2
 =\frac{\delta^2}{4}-(t-\delta/2)^2
 \le\frac{\delta^2}{4}.
\]
Because $\alpha>0$, taking square roots proves the correction bound. This also explains why the coefficient is $1/(2\sqrt\alpha)$ rather than the coarser $\norm T/\alpha$ obtained by bounding the inverse alone.

For sharpness at a fixed parameter, take $H=Y=\R$ and $T=\sqrt\alpha\,I$. The solution map is multiplication by
\[
 \frac{\sqrt\alpha}{\alpha+\alpha}=\frac1{2\sqrt\alpha}.
\]
Any nonzero data perturbation attains the first bound. This is worst-case sharpness across operators at that parameter, not a claim of equality for every fixed operator and every parameter.

For the limiting statement, insert the exact-data correction at the selected parameter:
\[
 \norm{a_{\alpha(\delta)}(\widetilde r)-a^\dagger}
 \le\frac{\delta}{2\sqrt{\alpha(\delta)}}
       +\norm{a_{\alpha(\delta)}(r)-a^\dagger}.
\]
The first term tends to zero by the noise/parameter hypothesis. The second tends to zero by the attained-projection case of Theorem~\ref{w01:WR08}, because the selected parameter tends to zero. Both statements require the same fixed operator and Hilbert metrics. The conclusion is a least-squares correction when the unavoidable residual component is nonzero.
\end{proof}
\written{WR09}

The theorem does not manufacture an exact solution when $r$ is outside the range. For the positive-floor attainable case it converges to a least-squares correction. For the unattainable projected datum it cannot produce a bounded exact-data limit. The range hypothesis must therefore precede the parameter-choice conclusion.

\begin{insight}
Regularization gives a unique, exactly protected answer at every positive parameter. Whether those answers converge to an exact realization, converge only to a best approximation, or escape is determined by the projected datum's actual range membership. A smooth regularized path does not erase that distinction.
\end{insight}
%
\chap{A complete regularization diagnostic for the escaping model}\label{w01:sec:diagonal-regularization}
The abstract alternatives become explicit for the diagonal model. They also answer a natural objection to the hard prefix corrections: perhaps a smoother correction could fit increasingly well without escaping. It can fit more efficiently, but it cannot avoid the obstruction.

\subsection{The entire regularized family is explicit}
Use $Tu=(u_n/n)$ and $r=w=(1/n)$ as in Section~\ref{w01:sec:escape}. Choose $\alpha=m^{-2}$ for an integer $m\ge1$. The normal equation in each coordinate gives
\[
 a^{(m)}_n=\frac{m^2}{m^2+n^2},\qquad
 v^{(m)}_n=r_n-(Ta^{(m)})_n=\frac{n}{m^2+n^2}.
\]
The repaired ambient candidate is $(-a^{(m)},1)$. Its protected coordinate is one for every $m$.

\begin{proposition}[Energy, residual, and certified tails]\label{w01:WR10}
The displayed $a^{(m)}$ belongs to $\ell^2$ and is the unique regularized correction at $\alpha=m^{-2}$. Set
\[
 A_m=\norm{a^{(m)}}^2=\sum_{n\ge1}\frac{m^4}{(m^2+n^2)^2},\qquad
 B_m=\norm{v^{(m)}}^2=\sum_{n\ge1}\frac{n^2}{(m^2+n^2)^2}.
\]
Then
\begin{equation}\label{w01:eq:soft-bounds}
 \frac m4\le A_m\le\frac{4m}{3},\qquad
 \frac1{4(m+1)}\le B_m\le\frac2m.
\end{equation}
For the sums $A_{m,K},B_{m,K}$ through any integer $K\ge m$,
\begin{equation}\label{w01:eq:soft-tails}
 0\le A_m-A_{m,K}\le\frac{m^4}{3K^3},\qquad
 0\le B_m-B_{m,K}\le\frac1K.
\end{equation}
\end{proposition}
\begin{proof}
For $n>m$, one has $(a_n^{(m)})^2\le m^4/n^4$, so the correction sequence is square-summable. The diagonal operator is bounded with norm one, and $w=(1/n)\in\ell^2$, hence the residual sequence is also in $\ell^2$. The operator is self-adjoint, and the coordinate equality
\[
 \frac1n\frac{n}{m^2+n^2}
 =m^{-2}\frac{m^2}{m^2+n^2}
\]
proves $T^*v^{(m)}=\alpha a^{(m)}$ as an equality of Hilbert vectors. Theorem~\ref{w01:WR06} therefore identifies this actual infinite vector as the unique minimizer, rather than just a coordinatewise candidate.

For $1\le n\le m$, $m^2/(m^2+n^2)\ge1/2$. There are $m$ such coordinates, so $A_m\ge m/4$. For the upper bound, the first $m$ squares are at most one, and the decreasing function $x^{-4}$ gives
\[
 \sum_{n>m}\frac1{n^4}\le\int_m^\infty x^{-4}\,dx=\frac1{3m^3}.
\]
Thus $A_m\le m+m^4/(3m^3)=4m/3$.

For $n\le m$, the residual square is at most $n^2/m^4$. The sum-of-squares estimate
\[
 \sum_{n=1}^m n^2=\frac{m(m+1)(2m+1)}6\le m^3
\]
holds for $m\ge1$, so this part contributes at most $1/m$. For $n>m$, each residual square is at most $1/n^2$, whose tail is at most $1/m$. This proves $B_m\le2/m$.

For the lower bound, $n>m$ implies $m^2+n^2\le2n^2$, hence
\[
 \frac{n^2}{(m^2+n^2)^2}\ge\frac1{4n^2}.
\]
The other direction of the decreasing-function integral comparison gives
\[
 \sum_{n>m}\frac1{n^2}\ge\int_{m+1}^\infty x^{-2}\,dx=\frac1{m+1}.
\]
This proves $B_m\ge1/(4(m+1))$.

Finally, for $K\ge m$, both omitted tails consist of nonnegative terms. Bound the first by $m^4\sum_{n>K}n^{-4}$ and the second by $\sum_{n>K}n^{-2}$. The same upper integral comparisons give the two certified remainders in \eqref{w01:eq:soft-tails}. No finite truncation is substituted for an equality of infinite energies.
\end{proof}
\written{WR10}

Thus the correction norm grows on the order of $\sqrt m$, the residual norm decays on the order of $m^{-1/2}$, and the penalty $\alpha A_m=A_m/m^2$ tends to zero. The smooth correction avoids the hard discontinuity at a prefix boundary, but it still approaches the forbidden constant sequence coordinate by coordinate.

\fixedplate{35_regularized_escape}{At each fixed coordinate, the soft correction approaches one as $m$ tends to infinity. Its transition moves outward as $m$ increases. The chart compares three exact coordinate formulas $m^2/(m^2+n^2)$, not finite approximations to an unspecified optimization procedure. Every displayed sequence has finite energy, but the family's energies are unbounded.}{fig:regularized-escape}

\subsection{The sharp asymptotic correction cost}
The preceding bounds establish divergence and decay. The leading constant can also be computed, which permits a meaningful comparison with hard prefix repair.

\begin{theorem}[A sharp budget asymptotic for the diagonal datum]\label{w01:WR11}
As $m\to\infty$,
\[
 \frac{A_m}{m}\longrightarrow\frac\pi4,\qquad
 mB_m\longrightarrow\frac\pi4.
\]
For the exact budget profile of this infinite problem,
\begin{equation}\label{w01:eq:sharp-budget}
 \lim_{M\to\infty}M\beta_{T,w}(M)=\frac\pi4.
\end{equation}
The hard prefix correction at budget $M=\sqrt N$ instead has
\[
 \sqrt N\,\norm{w-T\mathbf1_N}\longrightarrow1.
\]
\end{theorem}
\begin{proof}
\emph{Step 1: control the infinite Riemann sums uniformly.} Define
\[
 f(x)=\frac1{(1+x^2)^2},\qquad
 g(x)=\frac{x^2}{(1+x^2)^2}.
\]
Then $A_m/m=m^{-1}\sum_{n\ge1}f(n/m)$ and $mB_m=m^{-1}\sum_{n\ge1}g(n/m)$. Fix $L\ge2$ and put $N=\lfloor mL\rfloor$. On $[0,L]$, both functions are uniformly continuous. If $\omega_f(h)$ is a modulus of continuity there, comparison on the $N$ intervals of length $1/m$ gives
\[
 \left|\frac1m\sum_{n=1}^N f(n/m)-\int_0^{N/m}f(x)\,dx\right|
 \le L\omega_f(1/m).
\]
The missing interval $[N/m,L]$ has length below $1/m$ and a bounded integrand, so it contributes a term tending to zero. The same argument applies to $g$. This proves convergence of each truncated sum to its integral on $[0,L]$.

The tails require a bound independent of sufficiently fine discretization. Since $N\ge mL/2$, the inequalities $f(x)\le x^{-4}$ and $g(x)\le x^{-2}$ give
\[
 \frac1m\sum_{n>N}f(n/m)
 \le m^3\sum_{n>N}n^{-4}\le\frac{m^3}{3N^3}
 \le\frac8{3L^3},
\]
\[
 \frac1m\sum_{n>N}g(n/m)
 \le m\sum_{n>N}n^{-2}\le\frac mN\le\frac2L.
\]
The integral tails are at most $1/(3L^3)$ and $1/L$. Given an error tolerance, choose $L$ first to control both discrete and integral tails, then choose $m$ to control the compact-interval sums. This justifies passing from finite-interval Riemann convergence to the full half-line sums. No uncontrolled interchange of two infinite limits is involved.

\emph{Step 2: evaluate the integrals.} The substitution $x=\tan\theta$ gives $dx=\sec^2\theta\,d\theta$ and $1+x^2=\sec^2\theta$, so
\[
 \int_0^\infty f(x)\,dx=\int_0^{\pi/2}\cos^2\theta\,d\theta=\frac\pi4,
 \qquad
 \int_0^\infty g(x)\,dx=\int_0^{\pi/2}\sin^2\theta\,d\theta=\frac\pi4.
\]
Step 1 now proves the two stated asymptotics.

\emph{Step 3: move from regularization parameters to arbitrary budgets.} Set $M_m=\sqrt{A_m}$. Every positive coordinate $m^2/(m^2+n^2)$ increases strictly with $m$, so $A_m$, and hence $M_m$, increases strictly. Since $A_m/m\to c=\pi/4>0$, these budgets tend to infinity and
\[
 \left(\frac{M_{m+1}}{M_m}\right)^2
 =\frac{A_{m+1}/(m+1)}{A_m/m}\frac{m+1}{m}\longrightarrow1.
\]
Proposition~\ref{w01:WR07} identifies $\beta(M_m)=\sqrt{B_m}$. Thus
\[
 M_m\beta(M_m)=\sqrt{(A_m/m)(mB_m)}\longrightarrow c.
\]
For every sufficiently large $M$, choose $m$ with $M_m\le M\le M_{m+1}$. Monotonicity of $\beta$ gives
\[
 M_m\beta(M_{m+1})\le M\beta(M)\le M_{m+1}\beta(M_m).
\]
The lower bound is $(M_m/M_{m+1})[M_{m+1}\beta(M_{m+1})]$ and the upper is $(M_{m+1}/M_m)[M_m\beta(M_m)]$. Both tend to $c$, proving the full budget limit, not merely convergence on a selected subsequence of budgets.

\emph{Step 4: compare the hard-prefix method.} That correction has norm $\sqrt N$ and residual square $\sum_{n>N}n^{-2}$. Integral comparison yields
\[
 \frac{N}{N+1}\le N\sum_{n>N}\frac1{n^2}\le1.
\]
Taking the limit and then a square root gives its leading product one. The two constants are consequently compared at large actual correction budgets, rather than at arbitrarily equated parameter labels.
\end{proof}
\written{WR11}

At large matched correction budgets, the optimal soft repair therefore has about $\pi/4$ times the hard-prefix residual. This improves the efficiency of approximation, not the existence result. Both residuals tend to zero only as the budget tends to infinity. The limiting constant is a calculation for this declared model, not a universal regularization efficiency factor.

\fixedplate{36_budget_product}{The plotted intervals enclose the actual infinite quantities $\sqrt{A_mB_m}$, using finite sums plus the proved tails. The corresponding hard-prefix intervals enclose $\sqrt{N\sum_{n>N}n^{-2}}$ with $N=m$. These have different natural budget sequences. Their limits give the matched-budget asymptotic constants $\pi/4$ and one.}{fig:budget-product}

\subsection{The same operator has an attainable datum}
Change only the residual to $b_n=1/n^2$. Its minimum norm preimage is $a^\dagger_n=1/n\in\ell^2$. At $\alpha=m^{-2}$, the regularized correction is
\[
 c^{(m)}_n=\frac{m^2}{n(m^2+n^2)},\qquad
 a^\dagger_n-c^{(m)}_n=\frac{n}{m^2+n^2}.
\]
The bias square is exactly the previously computed $B_m$. This links the two cases without conflating their existence hypotheses: the escaping residual of one problem is the regularization bias of an attainable problem.

\begin{corollary}[An explicit noisy attainable repair]\label{w01:WR12}
For the attainable datum $b=(1/n^2)$, suppose $\norm{\widetilde b-b}\le\delta$ with $0<\delta\le1$. Choose
\[
 m=\lceil\delta^{-2/3}\rceil,\qquad\alpha=m^{-2}.
\]
Then the noisy regularized correction satisfies
\[
 \norm{a_\alpha(\widetilde b)-a^\dagger}
 \le\sqrt{\frac2m}+\frac{\delta m}{2}
 \le(\sqrt2+1)\delta^{1/3}.
\]
\end{corollary}
\begin{proof}
The exact-data bias has coordinates $n/(m^2+n^2)$, so its squared norm is precisely $B_m$. By Proposition~\ref{w01:WR10},
\[
 \norm{a_{m^{-2}}(b)-a^\dagger}\le\sqrt{2/m}.
\]
Theorem~\ref{w01:WR09} at the same parameter gives
\[
 \norm{a_{m^{-2}}(\widetilde b)-a_{m^{-2}}(b)}
 \le\frac{\delta}{2\sqrt{m^{-2}}}=\frac{\delta m}{2}.
\]
The triangle inequality proves the first bound.

Because $0<\delta\le1$, the number $u=\delta^{-2/3}$ is at least one. The ceiling satisfies $u\le m<u+1\le2u$. Therefore
\[
 \sqrt{2/m}\le\sqrt2\,\delta^{1/3},
 \qquad \frac{\delta m}{2}\le\delta u=\delta^{1/3}.
\]
Adding these estimates proves the displayed rate with every ceiling factor accounted for. The positive-noise condition is needed to define this particular finite integer choice. The statement does not prescribe an infinite $m$ at $\delta=0$, nor does it use a probabilistic assumption on the perturbation.
\end{proof}
\written{WR12}

This is a deterministic guarantee for the specified datum and Hilbert noise bound. It is not a statistical confidence statement. The identical parameter rule in the escaping problem cannot produce convergence to an exact protected Hilbert solution, because no such solution exists.

\subsection{What the calculation permits a machine to certify}
The finite program can check a normal equation, exact preservation, and a quadratic optimality identity. It can return a dual witness ruling out a smaller residual at a given budget. In the infinite diagonal example it can return partial sums together with rational tail enclosures. Those are distinct certificates with distinct conclusions.

None of them alone establishes unrestricted semantic realizability. The bounded-budget theorem needs a genuinely uniform bound. The exactification theorem needs control of candidate movement. The regularization limit needs actual attainment of the projected datum. The repeated appearance of a small residual does not replace any of those hypotheses.

The useful next diagnostic is therefore not just ``Did the residual decrease?'' It is ``What happened to the correction norm, what quantity was preserved, and what existence theorem applies to this datum?''
%
\chap{Certifying an inexact protected correction}\label{w01:sec:inexact-repair}
An existence theorem for a regularized optimizer does not guarantee that a numerical procedure has reached it. The procedure may stop early, use a poorly scaled basis, or report the residual of the wrong equation. These are mathematical distinctions, not implementation details that can be deferred until after a certificate has been interpreted.

The relevant question is now more specific. Given a proposed correction, what quantities can be checked without first computing the exact optimizer? The answer is a normal-equation residual and, independently, a primal and dual objective gap. Both give quantitative statements about the declared regularized problem. Neither promises that the original unregularized realization problem is solvable.

\begin{scopebox}

\end{scopebox}

\subsection{There are three different residuals}
Keep $H=\ker p$, $T=d|_H$, and a residual datum $r$. Fix $\alpha>0$. Write $a_\alpha$ for the unique minimizer of Theorem~\ref{w01:WR06} and let $a\in H$ be any proposed correction. Three quantities now have different meanings:
\[
 v=r-Ta,\qquad
 g=T^*(Ta-r)+\alpha a,\qquad
 e=a-a_\alpha.
\]
The vector $v$ is the fit residual. The vector $g$ is the normal-equation residual, equal to one half of the derivative of the quadratic objective after identifying the dual with $H$. The vector $e$ is the unknown correction error. The exact optimizer generally has $v\ne0$ but always has $g=0$.

The adjoint in $g$ is the restricted adjoint on $H$, not the unrestricted ambient adjoint. Equivalently,
\[
 T^*v=P_Hd^*v.
\]
Thus the correction certificate must measure the part of the normal equation that belongs to the permitted correction space. A numerical program that forgets this projection can incorrectly reject an exact protected optimizer.

\subsection{A posteriori correction and fit bounds}
\begin{theorem}[Normal residual as a solver certificate]\label{w01:WR13}
For every proposed $a\in H$,
\begin{align}
 \norm{a-a_\alpha}&\le\frac{\norm g}{\alpha},\label{w01:eq:solver-error}\\
 \norm{T(a-a_\alpha)}&\le\frac{\norm g}{2\sqrt\alpha},\label{w01:eq:solver-fit}\\
 0\le J_\alpha(a)-J_\alpha(a_\alpha)&\le\frac{\norm g^2}{\alpha}.
 \label{w01:eq:solver-objective}
\end{align}
\end{theorem}
\begin{proof}
Let $e=a-a_\alpha$ and $B=T^*T+\alpha I$. The normal equation of the constructed optimizer gives
\[
 Be=(T^*T+\alpha I)a-T^*r=g.
\]
Pairing with $e$ yields the exact identity
\begin{equation}\label{w01:eq:solver-energy}
 \norm{Te}^2+\alpha\norm e^2=\langle g,e\rangle
 \le\norm g\norm e.
\end{equation}
If $e=0$, all three conclusions hold with zero error. Otherwise drop the first nonnegative term and divide by $\alpha\norm e>0$ to obtain $\norm e\le\norm g/\alpha$.

To obtain the sharper fitted-data bound, retain the quadratic dependence on $\norm e$ instead of substituting the first estimate. Multiplying \eqref{w01:eq:solver-energy} by $\alpha$ and rearranging gives
\[
\begin{aligned}
 \alpha\norm{Te}^2
 &\le\alpha\norm g\norm e-\alpha^2\norm e^2\\
 &=\frac{\norm g^2}{4}
     -\left(\alpha\norm e-\frac{\norm g}{2}\right)^2
 \le\frac{\norm g^2}{4}.
\end{aligned}
\]
Division by $\alpha$ and square roots give the factor $1/(2\sqrt\alpha)$.

By Theorem~\ref{w01:WR06} the objective gap is exactly $\norm{Te}^2+\alpha\norm e^2$, hence by \eqref{w01:eq:solver-energy} it is also $\langle g,e\rangle$. It is nonnegative and satisfies
\[
 J_\alpha(a)-J_\alpha(a_\alpha)
 \le\norm g\norm e\le\frac{\norm g^2}{\alpha}.
\]
Every certificate quantity on the right is computed from the proposal $a$ and the declared problem. The unknown optimizer was used to prove the guarantee, but it is not required to evaluate the certificate.
\end{proof}
\written{WR13}

\paragraph{Sharp scalar examples.} For sharpness of the correction-error bound, take $T=0$ on $\R$ and a nonzero error. Then $g=\alpha e$. For sharpness of the fitted-data bound, take $T=\sqrt\alpha\,I$ on $\R$, so $g=2\alpha e$ and $\norm{Te}=\norm g/(2\sqrt\alpha)$. These examples establish worst-case sharpness, not simultaneous equality for every operator.

For a fixed raw vector $f$, the corresponding repaired candidates are $f-a$ and $f-a_\alpha$. Their distance is exactly $\norm e$. Both preserve $pf$ because both corrections belong to $H$. The theorem therefore controls a genuine protected candidate error, not just an intermediate coordinate vector.

\fixedplate{37_solver_amplification}{A fixed normal-equation tolerance has different consequences at different regularization parameters. The curves are universal certified upper bounds for a declared normal-residual norm, not observed errors of a particular experiment. The correction estimate grows as $\alpha^{-1}$ while the fitted-data estimate grows as $\alpha^{-1/2}$.}{fig:solver-amplification}

\subsection{Why a vanishing normal residual is not enough}
Let $T=0$ on $\R$, let $r=0$, and take $\alpha_n=n^{-2}$ for $n\ge1$. The exact optimizer is zero for every such $n$. The fixed proposal $a_n=1$ instead has
\[
 v_n=0,\qquad g_n=\alpha_n\longrightarrow0,\qquad
 J_{\alpha_n}(a_n)=\alpha_n\longrightarrow0,
 \qquad\abs{a_n-a_{\alpha_n}}=1.
\]
Thus the fit residual, the normal residual, and even the absolute objective value can all tend to zero without convergence to the selected optimizer. The certificate correctly reports $\abs{g_n}/\alpha_n=1$.

This is not an infinite-dimensional obstruction. It occurs in one dimension because the regularizing penalty itself disappears. The question is not whether the reported residual is small in isolation, but whether it is small relative to the parameter that converts it into an error bound.

\subsection{A dual certificate does not require solving the normal equation}
For an arbitrary $z\in Y$, define
\[
 \mathcal D_\alpha(z)=2\langle r,z\rangle-\norm z^2
                    -\frac{\norm{T^*z}^2}{\alpha}.
\]
Unlike the fixed-budget witness in Theorem~\ref{w01:WR04}, this dual witness has no unit-norm constraint. Its quadratic penalties supply the control.

\begin{theorem}[Exact regularized primal and dual gap]\label{w01:WR14}
For every $a\in H$ and $z\in Y$,
\begin{equation}\label{w01:eq:regularized-duality-gap}
 J_\alpha(a)-\mathcal D_\alpha(z)
 =\norm{Ta-r+z}^2+
   \frac{\norm{T^*z-\alpha a}^2}{\alpha}.
\end{equation}
Consequently $\mathcal D_\alpha(z)\le J_\alpha(a)$ for every pair. At
$a=a_\alpha$ and $z=z_\alpha=r-Ta_\alpha$, equality holds, so the dual maximum is attained and equals the primal minimum. Moreover,
\[
 \alpha\norm{a-a_\alpha}^2
 \le J_\alpha(a)-\mathcal D_\alpha(z).
\]
For the easily computed choice $z=r-Ta$,
\begin{equation}\label{w01:eq:residual-dual-gap}
 J_\alpha(a)-\mathcal D_\alpha(r-Ta)=\frac{\norm g^2}{\alpha}.
\end{equation}
\end{theorem}
\begin{proof}
For arbitrary $a,z$, expand the first square as
\[
 \norm{Ta-r+z}^2
 =\norm{Ta-r}^2+\norm z^2+2\langle Ta,z\rangle-2\langle r,z\rangle,
\]
and the scaled second square as
\[
 \frac{\norm{T^*z-\alpha a}^2}{\alpha}
 =\frac{\norm{T^*z}^2}{\alpha}+\alpha\norm a^2
       -2\langle T^*z,a\rangle.
\]
The adjoint identity cancels $2\langle Ta,z\rangle$ against the last term. The remaining expression is
\[
 \norm{Ta-r}^2+\alpha\norm a^2
 -\left(2\langle r,z\rangle-\norm z^2
                    -\alpha^{-1}\norm{T^*z}^2\right),
\]
which is the asserted gap. Its nonnegativity gives weak duality for every pair, without any constraint on the witness norm.

Set $a=a_\alpha$ and $z_\alpha=r-Ta_\alpha$. The first square is zero by this definition. The normal equation gives $T^*z_\alpha=\alpha a_\alpha$, so the second is zero as well. Therefore
\[
 \mathcal D_\alpha(z_\alpha)=J_\alpha(a_\alpha).
\]
For every other $z$, weak duality with $a_\alpha$ gives $\mathcal D_\alpha(z)\le J_\alpha(a_\alpha)$. This proves attainment of the dual maximum and equality with the primal minimum directly.

For a general proposed pair $(a,z)$, decompose its gap as
\[
 J_\alpha(a)-\mathcal D_\alpha(z)
 =[J_\alpha(a)-J_\alpha(a_\alpha)]
  +[J_\alpha(a_\alpha)-\mathcal D_\alpha(z)].
\]
The second bracket is nonnegative by weak duality, while Theorem~\ref{w01:WR06} bounds the first below by $\alpha\norm{a-a_\alpha}^2$. This proves the correction-error certificate.

Finally take $z=r-Ta$. The first square in the gap is zero, while $T^*z-\alpha a=-g$. The second becomes $\norm g^2/\alpha$, proving the residual-witness formula. A small duality gap controls optimizer error only after division by the specified positive parameter.
\end{proof}
\written{WR14}

A proposed correction and a proposed dual witness can come from different procedures. The verifier only needs the mathematical problem, the two vectors, and the displayed identities. A poor witness remains valid as a lower bound, but can give a loose gap. The residual witness avoids a second optimization routine and recovers the bound in Theorem~\ref{w01:WR13} exactly.

\subsection{A protected example with every certificate calculated}
Take
\[
 d(x,y)=x,\qquad p(x,y)=x-y,\qquad f=(1,0),\qquad r=df=1,\qquad\alpha=1.
\]
Every allowed correction has the form $(t,t)$. The objective is
\[
 J(t,t)=(t-1)^2+2t^2,
\]
so $a_\alpha=(1/3,1/3)$ and $J(a_\alpha)=2/3$. Suppose a procedure returns only $a=(1/4,1/4)$. Then
\[
 v=\frac34,\qquad T^*v=(3/8,3/8),\qquad
 g=(-1/8,-1/8),\qquad\norm g^2=\frac1{32}.
\]
The actual correction-error square is $1/72$, while the certified upper bound is $1/32$. The actual fitted-error square is $1/144$, while the sharper bound in Theorem~\ref{w01:WR13} is $1/128$.

The proposed objective is $11/16$. Its actual excess over the optimum is $1/48$. The residual witness gives
\[
 \mathcal D_1(3/4)=\frac{21}{32},\qquad
 J(a)-\mathcal D_1(3/4)=\frac1{32}.
\]
The duality gap is an upper bound for suboptimality, not necessarily the exact suboptimality. Both repaired candidates preserve $p(f)=1$.

\fixedplate{38_objective_certificate}{The objective on the actual protected line is $3t^2-2t+1$. The proposed correction at $t=1/4$, exact minimizer at $t=1/3$, and residual-witness lower bound are distinct. The vertical gap to the dual level is the checkable certificate. The smaller gap to the minimum is the true suboptimality.}{fig:objective-certificate}

The supplied program \path{examples/inexact_repair_certificate.py} verifies this calculation without calling the optimizer. It also accepts a user-supplied dual witness. Every reported scalar is rational, and all norm error bounds are stored as squared quantities so that no rounding of a square root is required.
\begingroup\setstretch{1.00}\setlength{\parskip}{3.3pt plus .4pt minus .5pt}%
\chap{Coordinates, noise, and a justified stopping rule}\label{w01:sec:stopping-rules}
A certificate can be exact and still be interpreted incorrectly. Two common errors are to measure a coordinate covector with the wrong norm, or to keep a solver tolerance fixed while sending the regularization parameter to zero. Both change what a small reported number means.

\subsection{The residual of the coordinate equation is a covector}
In finite dimensions, use orthonormal coordinates in the ambient candidate and residual spaces. Let the columns of $B$ form an arbitrary basis of $H=\ker p$, not necessarily an orthonormal one. Write $a=Bc$, $S=dB$, and $G=B^{\mathsf T}B$. As before, $G$ is positive definite. For an inexact coefficient vector $c$, the residual of the coordinate normal equation is
\[
 q=(S^{\mathsf T}S+\alpha G)c-S^{\mathsf T}r.
\]
The vector $q$ stores pairings against basis vectors. It is not the coordinate vector of the Hilbert normal residual unless the basis is orthonormal.

\begin{proposition}[The invariant norm of a coordinate certificate]\label{w01:WR15}
The actual normal residual is
\begin{equation}\label{w01:eq:covector-norm}
 g=BG^{-1}q,\qquad \norm g^2=q^{\mathsf T}G^{-1}q.
\end{equation}
For any invertible change of basis $B'=BC$, the same proposed correction has
\[
 c'=C^{-1}c,\quad G'=C^{\mathsf T}GC,\quad q'=C^{\mathsf T}q,
\]
and
\[
 (q')^{\mathsf T}(G')^{-1}q'=q^{\mathsf T}G^{-1}q.
\]
\end{proposition}
\begin{proof}
Because $B$ has independent columns, for every nonzero coefficient vector $c$,
\[
 c^{\mathsf T}Gc=c^{\mathsf T}B^{\mathsf T}Bc=\norm{Bc}^2>0.
\]
Thus $G$ is positive definite and invertible. The matrix $P=BG^{-1}B^{\mathsf T}$ is symmetric and obeys
\[
 P^2=BG^{-1}(B^{\mathsf T}B)G^{-1}B^{\mathsf T}=P,
 \qquad PB=B.
\]
Its range is precisely the column space $H$, so it is the orthogonal projection onto the entire permitted correction space.

The restricted Hilbert normal residual is
\[
 g=P d^{\mathsf T}(dBc-r)+\alpha Bc.
\]
Substitute $S=dB$, $G=B^{\mathsf T}B$ and the expression for $P$:
\[
 g=BG^{-1}\bigl(S^{\mathsf T}(Sc-r)+\alpha Gc\bigr)=BG^{-1}q.
\]
Equivalently $q=B^{\mathsf T}g$ records the pairings of $g$ with the basis columns. Its squared Hilbert norm is
\[
 g^{\mathsf T}g
 =q^{\mathsf T}G^{-1}B^{\mathsf T}BG^{-1}q
 =q^{\mathsf T}G^{-1}q,
\]
using symmetry of $G^{-1}$. This proves both coordinate formulas.

For the basis change $B'=BC$, the same ambient vector is represented by $c'=C^{-1}c$. Also $S'=SC$ and $G'=C^{\mathsf T}GC$. Substitute these formulas into the new coordinate normal equation:
\[
\begin{aligned}
 q'&=((S')^{\mathsf T}S'+\alpha G')c'-(S')^{\mathsf T}r\\
 &=C^{\mathsf T}(S^{\mathsf T}S+\alpha G)CC^{-1}c
      -C^{\mathsf T}S^{\mathsf T}r=C^{\mathsf T}q.
\end{aligned}
\]
The inverse metric is $(G')^{-1}=C^{-1}G^{-1}(C^{\mathsf T})^{-1}$. Hence
\[
 (q')^{\mathsf T}(G')^{-1}q'
 =q^{\mathsf T}C C^{-1}G^{-1}(C^{\mathsf T})^{-1}C^{\mathsf T}q
 =q^{\mathsf T}G^{-1}q.
\]
For a zero-dimensional kernel these are empty matrices and zero vectors, and the resulting scalar norm is zero. The spanning assumption is indispensable: a basis of a proper subspace would compute a projection to a different correction problem.
\end{proof}
\written{WR15}

In the previous example, $B=(1,1)^{\mathsf T}$, $G=2$, and the proposal $c=1/4$ gives $q=-1/4$. Thus $q^{\mathsf T}G^{-1}q=1/32$, as required. Replacing $B$ by $sB$ changes $q$ to $sq$ and $G$ to $s^2G$. The Euclidean norm of the coordinate covector can be made arbitrarily small or large by changing the nonzero scalar $s$. The actual correction, normal residual, and certified error do not change.

\fixedplate{39_covector_metric}{Rescaling the basis of the same protected line rescales the raw coordinate covector. Its Euclidean norm is therefore not a representation-invariant stopping criterion. The Gram-corrected norm stays equal to $1/\sqrt{32}$ for every displayed scale. All systems represent the same proposed correction.}{fig:covector-metric}

The finite verifier checks that a supplied basis spans the \emph{whole} protected kernel. A basis of a smaller subspace might give a correct certificate for that smaller optimization problem while missing an allowed direction that decreases the objective. The rank, kernel-membership, and independence checks therefore belong to the certificate contract.

\subsection{Separate data error, numerical error, and regularization bias}
Let $r$ be the intended datum and $\widetilde r$ the measured datum. Suppose
\[
 \norm{\widetilde r-r}\le\delta,
 \qquad \norm{T^*(Ta-\widetilde r)+\alpha a}\le\varepsilon.
\]
The maps $T,p$ and their Hilbert metrics remain fixed. By Theorem~\ref{w01:WR13} and the fixed-parameter part of Theorem~\ref{w01:WR09},
\begin{equation}\label{w01:eq:combined-solver-data}
 \norm{a-a_\alpha(r)}
 \le \frac{\varepsilon}{\alpha}+\frac{\delta}{2\sqrt\alpha}.
\end{equation}
The first term is the solver's contribution. The second is the worst-case propagation of data error. They should not be collapsed into one unqualified residual tolerance.

\begin{theorem}[A consistent inexact stopping rule]\label{w01:WR16}
Assume the projected intended datum belongs to the actual range of $T$, with minimum-norm preimage $a^\dagger$. Along a sequence of positive parameters and measured problems, suppose
\[
 \alpha_n\to0,\qquad
 \frac{\delta_n}{\sqrt{\alpha_n}}\to0,\qquad
 \frac{\varepsilon_n}{\alpha_n}\to0.
\]
If the proposed corrections $a_n\in H$ satisfy the displayed data and normal-residual bounds, then $a_n\to a^\dagger$ in norm. At every index,
\[
 \norm{a_n-a^\dagger}
 \le\frac{\varepsilon_n}{\alpha_n}
      +\frac{\delta_n}{2\sqrt{\alpha_n}}
      +\norm{a_{\alpha_n}(r)-a^\dagger}.
\]
\end{theorem}
\begin{proof}
At index $n$, distinguish two exact minimizers: let $\widetilde a_n=a_{\alpha_n}(\widetilde r_n)$ solve the measured problem and let $a_n^0=a_{\alpha_n}(r)$ solve the intended-data problem. All three corrections, including the proposal $a_n$, belong to the same space $H$.

The supplied normal-residual bound is for the measured datum. Therefore Theorem~\ref{w01:WR13} applies first to that problem and gives
\[
 \norm{a_n-\widetilde a_n}\le\frac{\varepsilon_n}{\alpha_n}.
\]
The pointwise data estimate in Theorem~\ref{w01:WR09}, at the same parameter, then gives
\[
 \norm{\widetilde a_n-a_n^0}\le\frac{\delta_n}{2\sqrt{\alpha_n}}.
\]
Insert these two intermediate vectors between $a_n$ and $a^\dagger$ in the triangle inequality to obtain the displayed three-term estimate.

The first term tends to zero by the solver-tolerance hypothesis and the second by the data/parameter hypothesis. Since the projected intended datum is attained and $\alpha_n\to0$, the last term tends to zero by Theorem~\ref{w01:WR08}. For a direct epsilon argument, make each term smaller than one third of a prescribed tolerance beyond its own threshold and take the maximum of the three thresholds. This gives norm convergence of the proposals.

Protection is not merely asymptotic: $a_n\in\ker p$ implies $p(f-a_n)=pf$ at every index. The proof compares no changing operators or changing kernels. Both the pointwise certificate and the convergence conclusion have formal counterparts under these hypotheses.
\end{proof}
\written{WR16}

To pass from \eqref{w01:eq:combined-solver-data} to convergence, we keep the operator and Hilbert geometry fixed and retain the attainment hypothesis.

\subsection{Retaining the explicit diagonal rate with an inexact solver}
For the attainable datum of Corollary~\ref{w01:WR12} and $0<\delta\le1$, take $m=\lceil\delta^{-2/3}\rceil$ and $\alpha=m^{-2}$ as before. If an inexact solver satisfies
\[
 \varepsilon\le\kappa\alpha\delta^{1/3}
 \quad(\kappa\ge0),
\]
then the same argument gives
\[
 \norm{a-a^\dagger}\le(\sqrt2+1+\kappa)\delta^{1/3}.
\]
Thus the inner solve can retain the proven outer accuracy if its normal residual decreases on the scale $\alpha\delta^{1/3}$. Since $\alpha$ is on the scale $\delta^{4/3}$, the corresponding normal-residual scale is $\delta^{5/3}$, with the stated ceiling factors retained in the exact rule. This is a sufficient rule for this problem, not a universal optimal stopping law.

Here we bound both the data error and the normal residual computed against the measured datum. The exact-data bias estimate for the diagonal operator lets us keep the ceiling in $m$.

\fixedplate{40_stopping_schedule}{For the attainable diagonal example, the three displayed terms are the proved bias bound, propagated data-noise bound, and a solver-error budget chosen to preserve the same $\delta^{1/3}$ rate. The ceiling in $m=\lceil\delta^{-2/3}\rceil$ is evaluated explicitly. The plot shows bounds, not measurements from a trained system.}{fig:stopping-schedule}

For the escaping datum, the same rule does not create convergence to a nonexistent protected Hilbert answer. It only makes the numerical proposals track the regularized path accurately. Tracking an escaping path and converging to a realization are different conclusions.

\subsection{The executable verification contract}
The program takes $d,p,f,\alpha$ and a proposed ambient correction, with optional measured residuals, a full kernel basis, and an independent dual witness. It rejects a correction that changes the protected data and checks the basis's dimensions, rank, and kernel membership. It does not silently project a rejected proposal into another problem.

The output records $f-a$, protection before and after correction, measured fit, actual model residual, the Gram-corrected normal certificate, objective values, and squared error bounds.

\KMevidence{Certified bound}
We can recompute the record without calling an optimizer. The bounds refer to the problem specified in the record. We must still check that these data describe the intended problem. Independent determinant-based tests compare the bounds with actual errors in small ambient constrained systems.

\begin{insight}
A certificate needs a declared target. Fit measures agreement with data. The normal residual bounds optimizer error at a specified parameter. The duality gap bounds objective error. A realization theorem is still needed to conclude convergence to an intended exact object.
\end{insight}
\FloatBarrier\endgroup
%
\partnote{Worked realization problems}{The constructions become easier to distinguish when a complete example is carried through from its view equations to its obstruction, its ambiguity, and its numerical repair. The following calculations instantiate the preceding principles. They do not introduce a second, silently enlarged formal theory.}
\section{A closed signal loop}\label{w01:sec:signal-loop}
\subsection{Prescribed differences as affine view transitions}
Consider four scalar views arranged around a cycle. Their values are \(x_0,x_1,x_2,x_3\), and the prescribed differences are \(r_0,r_1,r_2,r_3\). Indices are taken modulo four. The compatibility equations are
\begin{equation}\label{w01:eq:cycle-difference}
 x_{i+1}-x_i=r_i.
\end{equation}
Work over \(\Q\) or \(\R\). These equations can be presented as a strict set-valued view system: an oriented edge has pullback \(z\mapsto z-r_i\), and a path has the composite affine pullback. Use the category of paths, retaining the full loop as a path rather than imposing that it is an identity arrow in advance.

Every edge map is bijective. Around the cycle their composite is translation by \(-\sum_i r_i\). A global realization must be fixed by that translation. Thus the example makes local invertibility and global compatibility visibly different without needing a noncommutative group.

\subsection{The complete solvability calculation}
Summing \eqref{w01:eq:cycle-difference} gives the necessary condition
\begin{equation}\label{w01:eq:cycle-obstruction}
 r_0+r_1+r_2+r_3=0.
\end{equation}
It is sufficient as well. Given an anchor \(a\), set
\[
 x_0=a,\quad x_1=a+r_0,\quad
 x_2=a+r_0+r_1,\quad x_3=a+r_0+r_1+r_2.
\]
The first three equations hold by construction, and the last is exactly \eqref{w01:eq:cycle-obstruction}. Every solution has this form because the first three equations recursively determine it from \(x_0\). Therefore a compatible residual has a one-dimensional family of primitives, with constant shifts as its ambiguity. Prescribing the anchor removes that ambiguity.

In matrix form, the difference operator is
\[
 D=\begin{pmatrix}
 -1&1&0&0\\
 0&-1&1&0\\
 0&0&-1&1\\
 1&0&0&-1
 \end{pmatrix},\qquad
 \ker D=\operatorname{span}\{(1,1,1,1)\}.
\]
The explicit construction proves
\[
 \ran D=\ker\ell,\qquad \ell(r)=\sum_i r_i.
\]
Thus \(\ell\) is a complete feasibility test for this prescribed-difference problem. It annihilates every actual difference family, but takes a nonzero value on an incompatible one. This is the finite obstruction-certificate pattern of Proposition~\ref{w01:KS15} and Proposition~\ref{w01:KS57} in a fully visible model.

The same proof works on a cycle of any positive length: partial sums give a primitive, and the final wraparound equation is the zero-sum condition. No Fourier transform or numerical approximation is needed for this solvability argument.

\subsection{Repairing an incompatible residual is a new problem}
Take
\[
 r=(1,0,0,0).
\]
Each of the first three edge equations can be satisfied, but the full sum is one. There is no coherent closed-loop signal with exactly these four differences. Computing a long list of partial values does not remove the missing wraparound equation.

To repair the residual, now regard the vector of edge data as a candidate in its own right. Its defect is \(\ell(r)\). The exact subspace is the zero-sum hyperplane. With the ordinary Euclidean norm and no protected edge coordinates, the nearest compatible residual is
\[
 \widehat r=r-\frac{\ell(r)}4\mathbf1
 =\left(\frac34,-\frac14,-\frac14,-\frac14\right).
\]
The correction is perpendicular to the hyperplane, so the projection theorem proves it is the unique nearest vector there. Its squared size is \(1/4\). This is a repair of the edge data, not a solution of the original incompatible equations with those data unchanged.

Anchor the repaired signal at zero. Its primitive is
\begin{equation}\label{w01:eq:cycle-anchor-primitive}
 \widehat x=\left(0,\frac34,\frac12,\frac14\right).
\end{equation}
The next partial sum is zero, so it closes. If instead the desired representative has mean zero, subtract the mean \(3/8\):
\[
 \widehat x_{\rm mean}
 =\left(-\frac38,\frac38,\frac18,-\frac18\right).
\]
Both primitives realize exactly \(\widehat r\). They differ by an element of \(\ker D\). The anchor condition and the mean condition are two different selections from the same affine solution fiber.

\plate{23_cycle_primitive}{The repaired edge data integrate to a closed signal. The value at position four repeats the anchor at position zero. The mean-zero and anchor-zero primitives differ by a constant and therefore have the same four differences. The horizontal axis labels vertices, not successive optimization iterations.}{fig:cycle-primitive}

\subsection{Protecting three edges forces a different repair}
Suppose the first three values \((r_0,r_1,r_2)=(1,0,0)\) are required to remain fixed. The admissible corrections then affect only the final edge. Compatibility forces
\[
 \widetilde r=(1,0,0,-1),\qquad
 \widetilde x=(0,1,1,1)
\]
for anchor zero. This is the unique repair preserving those three edges. Its squared correction size is one rather than \(1/4\). The larger error is not a failure of nearest repair: the feasible set has changed.

Here the general protected construction is completely explicit. With candidate space \(E=\R^4\), defect \(d=\ell\), and protected observable \(p(r)=(r_0,r_1,r_2)\), the allowed direction is the last coordinate axis. The restricted operator \(d|_{\ker p}\) has gain one. Without protection, the least gain for distance to \(\ker\ell\) is \(1/2\), since \(\norm{\ell}=2\). The different constants measure different correction spaces.

\subsection{Where the packet and transfer viewpoints enter}
The raw edge family contains information about four transitions. Its zero-sum constraint links all four. Summing a block of differences transfers information to a coarser transition, while retaining the differences within the block preserves the detail that the sum omits. For example,
\[
 r_0+r_1=x_2-x_0
\]
contains the two-step transition but does not determine \(r_0\) and \(r_1\) separately. Replacing \((r_0,r_1)\) by \((r_0+t,r_1-t)\) leaves that coarse transition unchanged.

A packet of coarse value and independent detail retains both directions. A residual-only summary can detect failure of the wraparound equation but cannot tell which protected edge may be changed. An anchor or a mean fixes the remaining signal ambiguity after feasible edge data have been chosen. These are three different roles: transition compression, feasibility repair, and representative selection.

This example is a complete finite calculation built from the strict realization, additive obstruction, and protected Hilbert principles. The companion program checks the displayed rational values, the zero-sum criterion, the primitive reconstruction, and the orthogonality equations. The calculation does not claim formal verification of a Fourier or signal-processing library.

\chap{A loop with a nontrivial fixed space}\label{w01:sec:twisted-loop}
The previous cycle has scalar translations and a scalar total obstruction. A linear connection can behave differently: its loop may be nontrivial while retaining a whole subspace of feasible anchors. The following three-vertex model distinguishes full anchor preservation, feasible-anchor preservation, and global nearest-point repair in one calculation.

\subsection{The connection and its exact families}
Let the fiber at each of three vertices be \(\R^2\). Use identity transport along the route \(0\to1\to2\), and let the closing edge carry the reflection
\[
 J=\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\]
For one chosen orientation of each edge, the residuals are
\[
 r_{01}=x_1-x_0,\qquad r_{12}=x_2-x_1,\qquad
 r_{20}=Jx_0-x_2.
\]
The reverse transports are inverses, so this defines an inverse-consistent isometric connection. Exactness first forces \(x_1=x_0\) and \(x_2=x_0\), and the remaining edge then forces \(Jx_0=x_0\). Hence every exact family is
\begin{equation}\label{w01:eq:reflection-exact}
 ((a,0),(a,0),(a,0)),\qquad a\in\R.
\end{equation}
The loop is not the identity on the whole fiber. Its fixed space is the first coordinate axis. Every anchor on that axis extends uniquely, and every anchor with nonzero second coordinate is obstructed if its full value is to be preserved.

The three-edge residual also gives a direct telescope:
\[
 r_{01}+r_{12}+r_{20}=(J-I)x_0.
\]
Its second component is \(-2(x_0)_2\). In this chosen route normalization, the loop residual determines the transverse anchor component. It does not constrain the first component, which is the exact freedom seen in \eqref{w01:eq:reflection-exact}.

\plate{24_reflection_cycle}{The tree edges identify the three fiber values. The reflection on the closing edge then removes only the transverse anchor component. The loop is nontrivial, yet all nonzero vectors on its fixed line define nonzero coherent families. The displayed connection uses a two-dimensional fiber at every vertex.}{fig:reflection-cycle}

\subsection{Three different questions for the same raw data}
Take
\[
 x_0=(2,1),\qquad x_1=(4,-1),\qquad x_2=(3,2).
\]
The measured oriented residuals are
\[
 r_{01}=(2,-2),\qquad r_{12}=(-1,3),\qquad r_{20}=(-1,-3).
\]
Preserving the entire original anchor is impossible, because \((2,1)\) is not fixed by \(J\). The earlier obstruction criterion therefore gives a negative answer to that particular preservation problem.

Preserving only the feasible projection of the anchor gives a different answer. Orthogonally project \((2,1)\) to \((2,0)\), then reconstruct along the tree. The result is
\[
 P_{\rm anchor}x=((2,0),(2,0),(2,0)).
\]
It is the unique exact family preserving the first component of the original anchor. It does not preserve its second component, and makes no claim to do so.

For global nearest-point repair, declare the Euclidean product norm on \((\R^2)^3\). The closest member of \eqref{w01:eq:reflection-exact} uses the mean of the three first coordinates, namely three:
\[
 P_{\rm nearest}x=((3,0),(3,0),(3,0)).
\]
To verify this without appealing only to a general theorem, write the squared error at parameter \(a\):
\[
 (2-a)^2+(4-a)^2+(3-a)^2+1^2+(-1)^2+2^2
 =3(a-3)^2+8.
\]
It is minimized uniquely at \(a=3\). The anchor-based answer has squared error eleven. The globally nearest answer has squared error eight. Their difference has squared norm three, giving the expected Pythagorean identity \(11=8+3\).

No two of these conclusions conflict. Full anchor preservation is infeasible. Feasible-anchor preservation has a unique answer. Unprotected global nearest repair selects a different answer. A zero-residual output without its preservation contract would not distinguish them.

\subsection{An exact conditioning calculation}
For this paragraph use one orientation per edge and the Euclidean norm on the six residual coordinates. Group candidate coordinates by fiber direction. The two scalar blocks of the defect operator are
\[
 A=\begin{pmatrix}-1&1&0\\0&-1&1\\1&0&-1\end{pmatrix},\qquad
 B=\begin{pmatrix}-1&1&0\\0&-1&1\\-1&0&-1\end{pmatrix}.
\]
The ordinary cycle block satisfies
\[
 A^{\mathsf T}A=3I-\mathbf1\mathbf1^{\mathsf T}.
\]
It is zero on the constant line and equals \(3I\) on its orthogonal complement. The reflected block satisfies
\[
 B^{\mathsf T}B=I+vv^{\mathsf T},\qquad v=(1,-1,1)^{\mathsf T}.
\]
Since \(\norm v^2=3\), this matrix has eigenvalue four in the direction of \(v\) and eigenvalue one on its orthogonal complement. In particular it is positive definite.

These two identities show that the least nonnegative gain for the full defect-to-distance estimate in this Euclidean model is one. The lower bound is attained, for example, on a candidate with zero first components and second-component vector \((1,1,0)\), which lies in \(v^\perp\). The squared input distance and squared residual are both two.

For the displayed raw candidate, the squared residual is
\[
 (2^2+(-2)^2)+((-1)^2+3^2)+((-1)^2+(-3)^2)=28.
\]
Its squared nearest-point error is eight, consistent with the estimate. The certificate is universal for this fixed matrix because the Gram identities hold for all vectors, not because that particular example passed.

If both orientations are retained with a Euclidean sum-of-squares residual norm, each isometric edge contributes its squared residual norm twice. The residual norm is multiplied by \(\sqrt2\), and the least gain becomes \(1/\sqrt2\). With the maximum residual norm used in the general graph theorem, that duplication does not change the maximum. This is a concrete illustration of why the norm convention must travel with a certificate.

\subsection{What this example connects}
The strict section equations identify the exact families. The holonomy fixed space determines which anchors are feasible. The protected observable selects which exact answer is admissible. The Hilbert geometry selects a nearest representative when that is the question being asked. The Gram matrices determine the quantitative gain in one declared coordinate model.

The example does not require the loop to be trivial on the whole fiber. Nor does it require the anchor repair to be globally orthogonal. Both of those stronger conclusions would be false. The realization calculus is useful here because it keeps the correct weaker structures available rather than forcing the model into a stronger but incorrect description.
%
\chap{Mathematical meaning and the remaining boundaries}\label{w01:sec:meaning}
\subsection{A relative theory can be complete without being absolute}
The strict space \(\Gamma(F)\) is canonical relative to its diagram: its universal property determines it up to the appropriate unique isomorphism. The additive obstruction is canonical relative to its admissible corrections. A marked realization problem is invariant under the specified comparison equivalences. A repair can be canonical relative to a protected observable, or orthogonal relative to a fixed inner product.

These are meaningful and different kinds of canonicity. They need not culminate in one object independent of every choice of views, coefficients, topology, semantics, and geometry. Some changes of view intentionally forget information. Others strengthen the question. Treating every such change as an equivalence would remove the very distinctions the calculus is designed to preserve.

The appropriate central statement is therefore not that every possible mathematical presentation lives in one fixed universal space. It is that a declared system of representations can be organized into coherent realizations, with explicit extension, comparison, and repair problems. A proposed bridge between two such systems has to show what structure it preserves and what information it loses.

\subsection{Internal realization and intended objects}
Suppose a separate category \(\mathcal S\) contains the intended semantic objects of an application, and a realization construction gives a comparison functor
\[
 \mathcal R:\mathcal S\longrightarrow\mathcal K,
\]
where \(\mathcal K\) is the relevant category or groupoid of coherent data. Defining \(\mathcal K\) does not establish that \(\mathcal R\) is faithful, full, or essentially surjective. These are new mathematical questions about the actual semantic comparison.

Faithfulness asks whether distinct semantic arrows with the same source and target can become indistinguishable. Fullness asks whether every arrow between the images of two semantic objects comes from an arrow between those objects. Essential surjectivity asks whether every object of \(\mathcal K\) is isomorphic to the image of an actual semantic object. Depending on the application, one may seek only a restricted image or a classified obstruction to belonging to it.

This distinction prevents a formal globalization of encoded data from being mistaken for an unrestricted arithmetic or physical existence theorem. The abstract construction does not manufacture missing semantic objects.

\subsection{Every finite test can pass while the infinite problem fails}
\begin{example}[Finite prefixes without a global point]\label{w01:KS54}
Let \(X_n=\{m\in\N:m\ge n\}\), with bonding maps given by inclusion. Every level is nonempty, and every finite prefix has a coherent point. The inverse limit is nevertheless empty.
\end{example}
\begin{proof}
For a fixed terminal level \(N\), the integer \(N\) belongs to every fiber \(X_n\) with \(n\le N\). Assign that same integer at each such level. Every restriction is an inclusion, so it preserves the assigned integer and all finite coherence equations hold. This proves finite solvability with the quantifiers in the order ``for every \(N\), there exists a prefix.''

Suppose instead that \(x=(x_n)\) is a global point. Equality along each inclusion says that the underlying natural numbers of \(x_{n+1}\) and \(x_n\) are equal. Induction therefore makes every underlying coordinate equal to the number \(m\) underlying \(x_0\). Membership of \(x_{m+1}\) in \(X_{m+1}\) now gives \(m\ge m+1\), a contradiction. Thus no global point exists.

There is no conflict with a gluing theorem for prefixes. The prefix chosen above for length \(N+1\) restricts to the value \(N+1\), not to our chosen value \(N\) on the shorter prefix. Nor could another choice of one solution for every length give a matching family: its value at level zero would force the same forbidden global integer. Separate existence at every length is strictly weaker than existence of a compatible family of prefix solutions.
\end{proof}
\source{KS54}
The counterexample explains why inverse-limit existence needs more than separate finite solvability. Finiteness, compactness, surjectivity, or another coherence principle must be proved in the relevant application. The example does not contradict the strict gluing theorem: a compatible matching family of all prefixes was never supplied.

\subsection{A positive infinite-existence criterion}
The failed example isolates a missing compactness or lifting hypothesis. Finite fibers supply a concrete positive criterion without requiring every bonding map to be surjective.

\begin{proposition}[Finite fibers and persistent images]\label{w01:KS58}
Let \((X_n,\rho_n)\) be a sequential inverse system of nonempty finite sets. Its inverse limit is nonempty. More precisely, if \(\rho_{n,m}:X_m\to X_n\) is composite restriction, then
\[
 \im(\operatorname{ev}_n)=Y_n,
 \qquad Y_n=\bigcap_{m\ge n}\im\rho_{n,m}.
\]
Thus a prescribed value at level \(n\) extends precisely when it survives every later image.
\end{proposition}
\begin{proof}
Write \(I_{n,m}=\rho_{n,m}(X_m)\) for \(m\ge n\). Each \(I_{n,m}\) is nonempty. The composition law gives
\[
 I_{n,m+1}=\rho_{n,m}\bigl(\rho_m(X_{m+1})\bigr)\subseteq I_{n,m}.
\]
These are subsets of the finite set \(X_n\). Every strict decrease removes an element permanently, so only finitely many strict decreases are possible. There is an index \(s_n\ge n\) such that \(I_{n,m}=I_{n,s_n}\) for all \(m\ge s_n\). Consequently \(Y_n=I_{n,s_n}\) is nonempty.

We next prove that restriction induces a \emph{surjection} \(Y_{n+1}\to Y_n\), even though \(X_{n+1}\to X_n\) need not be surjective. For membership, let \(z\in Y_{n+1}\). Given \(m\ge n+1\), write \(z=\rho_{n+1,m}(w)\) for some \(w\in X_m\). Then \(\rho_n z=\rho_{n,m}(w)\). Together with the automatic condition at \(m=n\), this shows \(\rho_nz\in Y_n\).

For surjectivity, fix \(y\in Y_n\) and choose
\[
 m\ge\max\{s_n,s_{n+1},n+1\}.
\]
Since \(y\in I_{n,m}\), there is \(w\in X_m\) with \(\rho_{n,m}(w)=y\). Put \(z=\rho_{n+1,m}(w)\). Stabilization at level \(n+1\) gives \(z\in Y_{n+1}\), and composition gives \(\rho_nz=y\).

Choose \(x_0\in Y_0\) and recursively choose \(x_{n+1}\in Y_{n+1}\) above \(x_n\). The preceding surjectivity justifies each step. Adjacent coherence implies every composite coherence equation, so this gives a point. This is an existence construction using countably many choices, not an asserted effective procedure for locating the stabilization indices.

Finally, fix a level \(n\). Every global point satisfies \(x_n=\rho_{n,m}(x_m)\) for each \(m\ge n\), hence \(x_n\in Y_n\). Conversely, start with any \(y\in Y_n\), lift recursively above level \(n\) through the surjections just proved, and define the lower coordinates by \(x_i=\rho_{i,n}(y)\). The composite restriction laws verify coherence across and below level \(n\). The resulting point evaluates to \(y\). These two inclusions prove the asserted equality of evaluation images, not merely nonemptiness of the inverse limit.
\end{proof}
\source{KS58}
This is the standard finite-set inverse-limit principle, here with its sequential persistent-image proof~\cite{w01:stacks-limits}. Both proofs use classical choice. Surjective bonding maps on arbitrary nonempty sets give a second sufficient condition by direct recursive lifting. Neither criterion says that arbitrary data in a non-surjective finite tower extend.

\subsection{A finite computation that exposes the preservation contract}
Consider a raw vector \(x=(2,0,5)\in\R^3\) with defect \(d(x)=x_1-x_2\). Unconstrained orthogonal repair gives \((1,1,5)\), with squared error two. If the first and third coordinates must be preserved, the unique exact repair is \((2,2,5)\), with squared error four.

Both outputs are exact. Only one satisfies the second preservation problem. Neither theorem contradicts the other because the admissible changes differ. An implementation that reports only zero residual would not distinguish the two tasks.

For a finite linear system over a field, the same question admits independently checkable positive and negative certificates. Let \(A\in\K^{m\times n}\) encode compatibility, \(P\in\K^{p\times n}\) the protected values, and \(x\in\K^n\) the raw candidate. Let the columns of \(N\) be a basis of \(\ker P\). The correction equation is
\[
 ANz=Ax,\qquad y=x-Nz.
\]
It is equivalent to the stacked system \(Ay=0\), \(Py=Px\).

\begin{proposition}[A finite certificate alternative]\label{w01:KS57}
Exactly one of the following occurs:
\begin{enumerate}
\item There is \(y\) with \(Ay=0\) and \(Py=Px\). The full answer set is \(y+H\), where \(H=\ker A\cap\ker P\).
\item There are row vectors \(\lambda\in\K^{1\times m}\) and \(\mu\in\K^{1\times p}\) with
\[
 \lambda A=\mu P,\qquad\lambda Ax=1.
\]
\end{enumerate}
The negative witness annihilates every admissible correction defect, since \(\lambda AN=\mu PN=0\). The ambiguity dimension in the positive case is
\[
 \dim H=n-\operatorname{rank}\begin{pmatrix}A\\P\end{pmatrix}.
\]
\end{proposition}
\begin{proof}
Set \(T=\begin{pmatrix}A\\P\end{pmatrix}\) and \(b=\begin{pmatrix}0\\Px\end{pmatrix}\). A vector \(y\) is an exact protected answer if and only if \(Ty=b\). Perform Gaussian row operations on the augmented matrix, keeping their product \(U\). Each elementary row operation is invertible over the given field. Thus \(Ty=b\) and \(UTy=Ub\) have exactly the same solutions.

If no row of the reduced augmented system has zero left side and nonzero right side, assign arbitrary values to its free variables and solve for its pivot variables. This supplies a solution \(y_0\). For any vector \(y\),
\[
 Ty=b\quad\Longleftrightarrow\quad T(y-y_0)=0.
\]
Translation by \(y_0\) is therefore a bijection from \(\ker T\) to the answer set, with inverse \(y\mapsto y-y_0\). Rank--nullity applied to the actual linear map \(T:\K^n\to\K^{m+p}\) gives the ambiguity dimension. Dependent prescription rows do not alter this argument.

If the reduced system is inconsistent, choose a row with zero left side and right side \(\alpha\ne0\). Let \(w\) be the corresponding row of \(U\), and split it according to the two blocks as \(w=(u,v)\). The retained row operations give the literal identities
\[
 uA+vP=0,\qquad vPx=\alpha.
\]
Division is permitted because \(\alpha\) is a nonzero field element. Define \(\lambda=-\alpha^{-1}u\) and \(\mu=\alpha^{-1}v\). Multiplying the displayed equations by \(\alpha^{-1}\) gives
\[
 \lambda A=\mu P,\qquad \lambda Ax=\mu Px=1.
\]
For every admissible correction \(a\in\ker P\), these same row equations imply \(\lambda Aa=\mu Pa=0\). The witness therefore annihilates the entire correction image while taking value one on the required defect.

The alternatives cannot occur together. If \(y\) were an exact protected answer in the presence of such a witness, then
\[
 1=\lambda Ax=\mu Px=\mu Py=\lambda Ay=0.
\]
A field has \(1\ne0\), so this is impossible. Consistency or inconsistency of the reduced system proves exhaustiveness, and the contradiction proves exclusivity. Empty row or column blocks cause no extra division: normalization is used only in the inconsistent case, where the nonzero scalar has already been obtained. The proof does not transfer to integral coefficients by silently allowing the same division.
\end{proof}
\source{KS57}
We derive these literal row-vector equations over an arbitrary field. We use algebraic dual separation of the stacked image rather than verifying the row-reduction program. The affine answer equivalence and rank-nullity formula are proved separately. Thus a normalized obstruction is an actual checkable witness, while universal correctness of the supplied Python elimination implementation remains a different question.

\subsection{One equation, three preservation problems}
For the following three cases work over \(\Q\), with \(A=(1,-1,0)\) and \(x=(2,0,5)\). With \(P(x)=(x_1,x_3)\), the unique answer is \((2,2,5)\). With \(P(x)=x_3\), the entire answer set is \(\{(t,t,5):t\in\Q\}\). With \(P(x)=(x_1,x_2)\), no answer exists. In this last case
\[
 \lambda=(1/2),\qquad\mu=(1/2,-1/2)
\]
is a normalized negative certificate over \(\Q\) or \(\R\): \(\lambda A=\mu P\) and \(\lambda Ax=1\).

The original package implements this interface over \(\Q\) in \code{examples/protected_repair.py}. It returns a particular exact answer and an ambiguity basis, or a normalized dual witness. Its verifier checks the certificate equations directly. A Gaussian particular answer is \emph{not} advertised as the nearest answer of Theorem~\ref{w01:KS56}. That is a separate geometric selection.

Exact field elimination does not solve the integer parity problem by changing its coefficient domain. Over \(\Q\), \(2m=1\) has the solution \(1/2\). Over \(\Z\), it has none. The rational interface rejects floating-point inputs rather than silently treating an approximate decimal as exact arithmetic.

\subsection{Why this is relevant to machine reasoning}
The framework gives a machine explicit mathematical objects to manipulate: views, restrictions, partial realizations, typed defects, admissible corrections, and comparison witnesses. A successful step can carry both an output and a certificate of what remained fixed. A failed step can return an obstruction in a specified quotient rather than an unexplained failure flag.

The split coordinate theorem is especially direct. In its stated class, the same candidate is represented by protected information and residual data, and repair zeros only the residual coordinate. The descent theorem explains which local certificates can be assembled. The analytic results explain when a small measured defect has a quantitatively reliable meaning.

These observations motivate a machine oriented mathematical language. They do not establish an autonomous reasoning system, an empirical intelligence gain, or a general efficient algorithm. Classical choice, infinite products, quotient membership, and bounded inverse constructions can be mathematically valid without yielding executable finite procedures. Implementation claims need their own specifications and tests.

\subsection{Consequences and remaining questions}
The book supplies a coherent account of strict realization spaces, additive and nonabelian extension problems, split tower repair, retained multiscale detail, a genuine composition-site stack, presentation transport, graph holonomy, closed-range stability, and moving exact spaces. The convergence and obstruction theory separates small measurements from small movements, coherent coordinate families from their semantic image, and zero residual from zero transformation cost. The bounded-budget theory supplies a positive existence criterion and keeps range membership separate from regularized solvability. Its fixed-budget dual witness can certify a limit on every admissible correction, while its diagonal example computes the actual leading cost of approximation. Each layer is attached to the data that make it meaningful.

Our results do not cover arbitrary higher categorical coefficients and infinity-stack descent, unrestricted changes of view doctrine, norm reconstruction for every bounded infinite residual hierarchy, nonlinear or unknown-connection repair, perturbation across changing Hilbert geometries without new comparison data, and semantic essential surjectivity for unrestricted arithmetic or physical applications.

The budget results do not require finite-dimensionality, separability, injectivity, or closed range. Their robustness comparison uses one fixed correction space. Further extensions require their own hypotheses and evidence.

\begin{insight}
\textbf{The organizing principle.} Coherent realization, obstruction to extension, freedom of completion, and stability of repair belong to one mathematical conversation. Their unification is useful precisely when it does not identify them with one another.
\end{insight}

\par\clearpage
\expandafter\xdef\csname KMbackstate01part\endcsname{\number\value{part}}
\expandafter\xdef\csname KMbackstate01chapter\endcsname{\number\value{chapter}}
\expandafter\xdef\csname KMbackstate01section\endcsname{\number\value{section}}
\expandafter\xdef\csname KMbackstate01subsection\endcsname{\number\value{subsection}}
\expandafter\xdef\csname KMbackstate01subsubsection\endcsname{\number\value{subsubsection}}
\expandafter\xdef\csname KMbackstate01equation\endcsname{\number\value{equation}}
\expandafter\xdef\csname KMbackstate01figure\endcsname{\number\value{figure}}
\expandafter\xdef\csname KMbackstate01table\endcsname{\number\value{table}}
\expandafter\xdef\csname KMbackstate01footnote\endcsname{\number\value{footnote}}
\expandafter\xdef\csname KMbackstate01tocdepth\endcsname{\number\value{tocdepth}}
\expandafter\xdef\csname KMbackstate01secnumdepth\endcsname{\number\value{secnumdepth}}
\expandafter\xdef\csname KMbackstate01theorem\endcsname{\number\value{theorem}}
\expandafter\xdef\csname KMbackstate01KMseriesheading\endcsname{\number\value{KMseriesheading}}
\KMfinish
\KMstart{02}
\def\KMchap{2}\def\KMguide{kmpart1}\def\KMpart{I}\def\KMrunning{Finite descriptions and reconstruction}\def\KMbridge{Suppose we can recover every finite quotient of a group. What do we know about the group itself? We examine how much information a marked element adds and which tests on that element admit finite descriptions.}
\def\chaptername{Chapter 2\space\textperiodcentered\space\S}
\KMreset{boundary}
\KMreset{corollary}
\KMreset{definition}
\KMreset{example}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{question}
\KMreset{remark}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother

%
\makeatletter

\definecolor{accent}{gray}{0}
\definecolor{ink}{gray}{0}
\definecolor{muted}{gray}{0.2039}
\definecolor{light}{gray}{0.9529}
\providecommand{\KomorebiTitle}{Realization Boundaries}
\providecommand{\KomorebiSubtitle}{Finite Grammar, Infinite Groups, and the Limits of Reconstruction}
\providecommand{\KomorebiSeries}{Volume II}
\providecommand{\KomorebiKind}{Modern Monograph}
\providecommand{\KomorebiEdition}{Edition date supplied by current publication build}
\providecommand{\KomorebiShortTitle}{Realization Boundaries}
\providecommand{\KomorebiCoverTitle}{Realization\\Boundaries}
\providecommand{\KomorebiTitleSize}{38}
\providecommand{\KomorebiTitleLeading}{43}
\providecommand{\KomorebiProfile}{monograph}
\providecommand{\KomorebiOrientation}{portrait}
\providecommand{\KomorebiCoverBlurb}{A single system of finite quotients can describe many different groups. Which features of a group can we recover, and what does a marked element reveal?}
\newcommand{\KomorebiSetup}{}
\newtcolorbox{readerroadmap}[1][]{monographpanel,title={A route through this section},#1}
\newtcolorbox{keyidea}[1][]{monographpanel,title={The central idea},#1}
\newtcolorbox{interpretation}[1][]{monographpanel,colback=black!2,title={How to read the result},#1}
\newtcolorbox{microexample}[1][]{monographpanel,title={A small example},#1}
\newtcolorbox{sectionrecap}[1][]{monographpanel,colback=white,title={What we have established},#1}
\newcommand{\KomorebiCover}{}
\newcommand{\KomorebiOpeningNote}[1]{\begin{readerroadmap}[title={How to use this volume}]#1\end{readerroadmap}\medskip}
\AtBeginDocument{\renewcommand{\setminus}{\mathbin{\backslash}}}

\newcommand{\Opening}[1]{\begingroup\par\medskip\noindent{\normalfont\bfseries #1\par}\medskip}
\newcommand{\ReadingPath}[1]{\par\endgroup\Needspace{4\baselineskip}\medskip{\normalfont\small\scshape\color{black}Where to continue\par}{\small #1\par}\Needspace{5\baselineskip}\medskip\pdfbookmark[2]{Overview}{w02:overview}}
\newenvironment{workednote}[1]{\begin{tcolorbox}[monographpanel,unbreakable,colback=light!55!white,title={#1}]}{\end{tcolorbox}}
\tikzset{dotbox/.style={fill=light,text=ink,minimum width=12mm,minimum height=8mm,inner sep=3pt},route/.style={-{Stealth[length=2mm]},accent,line width=0.85pt},tagline/.style={font=\sffamily\small,text=muted}}
\colorlet{Ink}{ink}
\colorlet{Accent}{accent}
\colorlet{Quiet}{muted}
\colorlet{Soft}{light}
\colorlet{KomorebiSoft}{light}
\colorlet{KomorebiPine}{accent}
\colorlet{KomorebiMuted}{muted}
\colorlet{KomorebiOchre}{KMumber}
\colorlet{KomorebiWarm}{KMsand}
\BeforeBeginEnvironment{theorem}{\par\Needspace{8\baselineskip}}
\BeforeBeginEnvironment{definition}{\par\Needspace{7\baselineskip}}
\BeforeBeginEnvironment{proposition}{\par\Needspace{5\baselineskip}}
\BeforeBeginEnvironment{lemma}{\par\Needspace{5\baselineskip}}
\BeforeBeginEnvironment{corollary}{\par\Needspace{5\baselineskip}}

\let\OriginalMathcal\mathcal
\renewcommand{\mathcal}[1]{{\OriginalMathcal{#1}}}
\let\OriginalMathbb\mathbb
\renewcommand{\mathbb}[1]{{\OriginalMathbb{#1}}}
\let\OriginalMathfrak\mathfrak
\renewcommand{\mathfrak}[1]{{\OriginalMathfrak{#1}}}

\tcbset{monographpanel/.style={enhanced,breakable,sharp corners,boxrule=0pt,colback=white,colframe=white,coltext=black,coltitle=KMnavy,colbacktitle=white,borderline west={.6pt}{0pt}{KMrule},attach title to upper={.\enspace},fonttitle=\normalfont\scshape,left=6pt,right=0pt,top=0pt,bottom=0pt,before skip=6pt,after skip=6pt}}
\makeatother
\hypersetup{bookmarksnumbered=true}
\urlstyle{same}
\renewcommand{\bibname}{References}
\setcounter{tocdepth}{1}
\setcounter{secnumdepth}{2}

\setlist{itemsep=3pt,topsep=6pt,parsep=0pt,leftmargin=1.6em}
\newtheoremstyle{research}{9pt}{9pt}{\itshape}{} {\bfseries\color{black}}{.}{0.55em}{}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{boundary}[theorem]{Boundary}
\newtheorem{question}[theorem]{Question}
\newtcolorbox{keybox}[1][]{monographpanel,#1}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\R}{\mathbb R}
\newcommand{\Tor}{\operatorname{Tor}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\den}{\operatorname{den}}
\newcommand{\Hull}{\operatorname{Hull}}
\newcommand{\Sub}{\operatorname{Sub}}
\newcommand{\srank}{\operatorname{srank}}
\newcommand{\trank}{\operatorname{trank}}
\newcommand{\fin}{\operatorname{fin}}
\newcommand{\Obs}{\mathcal F}
\newcommand{\one}{\mathbf 1}
\newcommand{\eqfin}{=^{*}}
\newcommand{\neqfin}{\ne^{*}}
\newcommand{\primes}{\mathcal P}
\newcommand{\bits}{\{0,1\}^{\N}}
\newcommand{\proofend}{\hfill$\square$}
\newcommand{\chapterintro}[1]{\noindent\textit{#1}\par\vspace{5pt}}
\newcommand{\figfile}[1]{figures/#1}
\lstset{basicstyle=\ttfamily\footnotesize,columns=fullflexible,keepspaces=true,breaklines=true,frame=single,rulecolor=\color{Quiet!35},backgroundcolor=\color{Soft},xleftmargin=4pt,xrightmargin=4pt,aboveskip=10pt,belowskip=10pt,showstringspaces=false,upquote=true}
\KomorebiSetup

\title[Realization Boundaries]{Realization Boundaries: Finite Grammar, Infinite Groups, and the Limits of Reconstruction}
\author{Komorebi P.}
\date{}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}
\providecommand{\openany}{}\renewcommand{\cleardoublepage}{\clearpage}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother
\makeatletter
\@ifundefined{color@ink}{}{\colorlet{ink}{black}}%
\@ifundefined{color@Ink}{}{\colorlet{Ink}{black}}%
\@ifundefined{color@Text}{}{\colorlet{Text}{black}}%
\@ifundefined{color@accent}{}{\colorlet{accent}{black}}%
\@ifundefined{color@Accent}{}{\colorlet{Accent}{black}}%
\@ifundefined{color@Navy}{}{\colorlet{Navy}{black}}%
\@ifundefined{color@Muted}{}{\colorlet{Muted}{black}}%
\@ifundefined{color@muted}{}{\colorlet{muted}{black}}%
\@ifundefined{color@MutedInk}{}{\colorlet{MutedInk}{black}}%
\@ifundefined{color@bodyink}{}{\colorlet{bodyink}{black}}%
\@ifundefined{color@bodyInk}{}{\colorlet{bodyInk}{black}}%
\@ifundefined{color@RCInk}{}{\colorlet{RCInk}{black}}%
\@ifundefined{color@RCPlum}{}{\colorlet{RCPlum}{black}}%
\@ifundefined{color@RCMulberry}{}{\colorlet{RCMulberry}{black}}%
\@ifundefined{color@TextInk}{}{\colorlet{TextInk}{black}}%
\@ifundefined{color@DeepBlue}{}{\colorlet{DeepBlue}{black}}%
\@ifundefined{color@PaperInk}{}{\colorlet{PaperInk}{black}}%
\@ifundefined{color@inkblack}{}{\colorlet{inkblack}{black}}%
\@ifundefined{color@Blue}{}{\colorlet{Blue}{black}}%
\@ifundefined{color@Teal}{}{\colorlet{Teal}{black}}%
\@ifundefined{color@Primary}{}{\colorlet{Primary}{black}}%
\@ifundefined{color@inktext}{}{\colorlet{inktext}{black}}%
\@ifundefined{color@Dark}{}{\colorlet{Dark}{black}}%
\@ifundefined{color@heading}{}{\colorlet{heading}{black}}%
\@ifundefined{color@textink}{}{\colorlet{textink}{black}}%
\@ifundefined{color@Ocean}{}{\colorlet{Ocean}{black}}%
\@ifundefined{color@BookInk}{}{\colorlet{BookInk}{black}}%
\@ifundefined{color@ColorText}{}{\colorlet{ColorText}{black}}%
\let\cleardoublepage\clearpage

\ifdefined\tcbset
\tcbset{monographpanel/.style={enhanced,breakable,sharp corners,boxrule=0pt,colback=white,colframe=white,coltext=black,coltitle=KMnavy,colbacktitle=white,borderline west={.6pt}{0pt}{KMrule},attach title to upper={.\enspace},fonttitle=\normalfont\scshape,left=6pt,right=0pt,top=0pt,bottom=0pt,before skip=6pt,after skip=6pt}}
\fi

\ifdefined\hypersetup\hypersetup{hidelinks,colorlinks=false,linkcolor=black,citecolor=black,urlcolor=black}\fi

\makeatother
\let\cleardoublepage\clearpage\let\cleartooddpage\clearpage

\KMbegin
\counterwithout*{figure}{chapter}\counterwithout*{table}{chapter}
\expandafter\def\csname KMF/02/01_two_limits.pdf\endcsname{1}%
\expandafter\def\csname KMP/02/01_two_limits.pdf\endcsname{1}
\expandafter\def\csname KMF/02/02_prime_pairs.pdf\endcsname{2}%
\expandafter\def\csname KMP/02/02_prime_pairs.pdf\endcsname{2}
\expandafter\def\csname KMF/02/03_root_certificates.pdf\endcsname{3}%
\expandafter\def\csname KMP/02/03_root_certificates.pdf\endcsname{3}
\expandafter\def\csname KMF/02/04_degree_equivalence.pdf\endcsname{4}%
\expandafter\def\csname KMP/02/04_degree_equivalence.pdf\endcsname{4}
\expandafter\def\csname KMF/02/05_shared_completion.pdf\endcsname{5}%
\expandafter\def\csname KMP/02/05_shared_completion.pdf\endcsname{5}
\expandafter\def\csname KMF/02/06_repeated_diagonal.pdf\endcsname{6}%
\expandafter\def\csname KMP/02/06_repeated_diagonal.pdf\endcsname{6}
\expandafter\def\csname KMF/02/07_squarefree_quotients.pdf\endcsname{7}%
\expandafter\def\csname KMP/02/07_squarefree_quotients.pdf\endcsname{7}

\expandafter\def\csname KMF/02/figures/01_two_limits.pdf\endcsname{1}%
\expandafter\def\csname KMP/02/figures/01_two_limits.pdf\endcsname{1}
\expandafter\def\csname KMF/02/figures/02_prime_pairs.pdf\endcsname{2}%
\expandafter\def\csname KMP/02/figures/02_prime_pairs.pdf\endcsname{2}
\expandafter\def\csname KMF/02/figures/03_root_certificates.pdf\endcsname{3}%
\expandafter\def\csname KMP/02/figures/03_root_certificates.pdf\endcsname{3}
\expandafter\def\csname KMF/02/figures/04_degree_equivalence.pdf\endcsname{4}%
\expandafter\def\csname KMP/02/figures/04_degree_equivalence.pdf\endcsname{4}
\expandafter\def\csname KMF/02/figures/05_shared_completion.pdf\endcsname{5}%
\expandafter\def\csname KMP/02/figures/05_shared_completion.pdf\endcsname{5}
\expandafter\def\csname KMF/02/figures/06_repeated_diagonal.pdf\endcsname{6}%
\expandafter\def\csname KMP/02/figures/06_repeated_diagonal.pdf\endcsname{6}
\expandafter\def\csname KMF/02/figures/07_squarefree_quotients.pdf\endcsname{7}%
\expandafter\def\csname KMP/02/figures/07_squarefree_quotients.pdf\endcsname{7}

\let\KMOriginalGraphics\includegraphics
\DeclareDocumentCommand{\KMchaptergraphic}{O{}m}{%
  \ifcsname KMF/02/#2\endcsname
    \typeout{KMF:02:\csname KMF/02/#2\endcsname}%
    \csname KMpacked/fig02-\csname KMF/02/#2\endcsname\endcsname{#1}%
  \else
    \PackageError{Volume}{Unknown graphic #2 in work 02}{Check the figure map.}%
  \fi
}

\KMflowchapter\KMflexfloats
\hypertarget{work02}{}\label{work02}\pdfbookmark[1]{02. Realization Boundaries — Finite Grammar, Infinite Groups, and the Limits of Reconstruction}{workmark02}

\hypersetup{pageanchor=true}

\frontmatter
\maketitle
\pdfbookmark[2]{A first calculation}{w02:opening}
%
\Opening{What does a marked element tell us?}
Pair consecutive primes as \((2,3),(5,7),\ldots\) and select one prime from every pair. For the first two pairs, choose \(3\) and \(5\). Let \(u_A\) have coordinate \(1\) at every selected prime and \(0\) elsewhere. Each coordinate lives in the cyclic group of order \(p\). Can we solve \(14y=u_A\) in the group \(G_A\) of Section~\ref{w02:ch:construction}?
\begin{center}
\begin{tikzpicture}[x=1.8cm,y=.94cm]
\foreach \j/\textlabel in {0/Prime,-1/Marked coordinate,-2/One choice for \(y\),-3/Coordinate of \(14y\)}{\node[tagline,anchor=east] at (-.55,\j){\textlabel};}
\foreach \i/\p/\v/\w in {0/2/0/0,1/3/1/2,2/5/1/4,3/7/0/0}{
\node[text=muted] at (\i,0){\(\p\)};
\node[dotbox] at (\i,-1){\(\v\)};
\node at (\i,-2){\(\w\)};
\node[dotbox,fill=accent,text=white] at (\i,-3){\(\v\)};}
\draw[muted!30] (1.5,.15)--(1.5,-3.35);
\end{tikzpicture}
\end{center}
At \(3\), multiplying \(2\) by \(14\) gives \(28\equiv1\pmod 3\). At \(5\), multiplying \(4\) gives \(56\equiv1\pmod 5\). At \(2\) and \(7\), multiplication by \(14\) always gives zero, just as required.
\begin{keyidea}[title={Why four displayed coordinates suffice here}]
At every remaining prime, \(14\) acts invertibly. The section \(s_A(1/14)\) in \eqref{w02:eq:section} makes the required choice at all those primes at once. This gives a root in \(G_A\). The two free coordinates at \(2\) and \(7\) give \(2\cdot7=14\) different roots.
\end{keyidea}
\subsection*{Check the next pair}
If the next selected prime is \(11\), we need \(14y_{11}=1\) modulo \(11\). Take \(y_{11}=4\), since \(14\cdot4=55+1\). The unselected prime \(13\) requires \(y_{13}=0\). Both new coordinates are forced, so extending the table leaves the number of roots unchanged.
\subsection*{Switch the first choice}
Select \(2\) instead of \(3\), keeping all later choices fixed. The new marked element has coordinate \(1\) at \(2\), so it has no fourteenth root. Yet the two marked elements differ by a finitely supported vector. Their groups are equal inside the common product. The chosen mark carries information that the group alone cannot supply.
\par\endgroup\Needspace{4\baselineskip}\medskip
{\normalfont\small\scshape\color{black}Where to continue\par}
{\small Theorem~\ref{w02:thm:rootcertificate} gives the test and Proposition~\ref{w02:thm:rootfiber} counts the solutions. Compare the quotients in Theorem~\ref{w02:thm:quotientformula} with the isomorphism criterion in Theorem~\ref{w02:thm:isoclass}.\par}
\par

%
\chapter*{Preface}
\phantomsection
\markboth{Preface}{}
An infinite object can be described by finite rules without being generated by finitely many elements. It can be defined by a short mathematical sentence without admitting computable operations. Finite observations can separate every pair of points even when the entire unmarked system of observations fails to determine the object. We study the relation between these notions.

Realization Calculus studies the passage from specified data and admissible operations to an actual mathematical object. Its boundary questions are therefore not external qualifications. They ask which information a realization requires, which operations preserve that information, and which observations discard it. Here these questions are examined in a concrete universe of abelian groups. The constructions are elementary enough to calculate with, yet expressive enough to carry every Turing degree.

The starting object is the direct sum of one cyclic group of each prime order. Its finite stages are cyclic. Its completion is topologically cyclic. The direct sum itself nevertheless needs infinitely many seeds even when every group endomorphism is allowed. Its subgroup lattice then supplies a transparent first model of finite description and effective presentation.

The central construction is more stringent. For every set $A\subseteq\N$, a countable group $G_A$ is placed between that direct sum $D$ and its product completion $P$. All groups have the same torsion subgroup, the same rational quotient, and the same full unmarked finite-quotient system. Nevertheless, their abstract isomorphism types are classified by $A$ modulo finite changes, and an oracle computes a copy precisely when it computes $A$.

\begin{keybox}
\textbf{The central separation.} The compatible finite quotients determine the ambient completion. They do not determine which dense subgroup is the intended original realization. In this family the omitted choice has an exact divisibility signature and an exact computational cost.
\end{keybox}

\section*{How to read this chapter}
Sections~1--3 separate the realization contracts and develop the first obstruction examples. Sections~4--8 give the main construction and its proofs. Section~4 also describes the general ambient mechanism: rational subspaces of $P/D$ correspond to pure intermediate groups. Sections~9--10 extract the reconstruction and grammar consequences. Section~11 provides calculations that can be followed by hand and reproduced in Python. Section~12 returns to the interpretation in Realization Calculus. The appendices contain implementation guidance, a theorem map, a formal proof guide, and a glossary.

Only elementary group theory is needed at the start. The later arguments introduce profinite completion and the relevant computability notions before using them. Readers interested chiefly in the common-completion theorem can begin with Sections~4--6. Readers interested in its effective meaning should then read Sections~7--8, since the distinction between a marked and an unmarked group is essential to the decoding proof.

\section*{Evidence and mathematical context}
We state the oracle and presentation assumptions explicitly. The proofs apply to the infinite groups. We use exact rational and modular arithmetic to test finite examples.

The prime-spectrum coding in Section~3 has an explicit classical antecedent in Montalb\'an's text \cite{w02:Montalban}. Degrees of isomorphism types, pure subgroups, cocycle extensions, and profinite completion belong to established theories \cite{w02:Calvert,w02:Fuchs,w02:Lupini,w02:Wilkes}. We construct the common-completion family directly and give a self-contained account of its realization contracts. We make no claim of historical priority for the combined construction.

\section*{Conventions that prevent false conclusions}
An unmarked finite-quotient system does not contain the original source group or a distinguished coherent source element. An infinite parameter is not made finite by assigning it a single letter. A computable copy is not the same as an enumerable list of generators and relators. A nonzero divisible quotient does not imply a divisible subgroup. These distinctions appear where they are used, rather than being left to a general disclaimer.
\begingroup\setlength{\parskip}{0pt plus .4pt}\pdfbookmark[2]{Contents}{w02:contents}\tableofcontents\endgroup
%
\chapter*{Notation and principal results}
\phantomsection
\markboth{Notation and principal results}{}
All groups are written additively unless a finite target group is explicitly allowed to be nonabelian. The natural numbers start at zero. Primes are indexed by
\[
p_0=2,\quad p_1=3,\quad p_2=5,\quad p_3=7,\quad\ldots.
\]
\begin{longtable}{@{}p{0.23\textwidth}p{0.71\textwidth}@{}}
\toprule
Symbol & Meaning\\\midrule
$C_p=\F_p$ & The additive cyclic group of prime order $p$.\\
$D=\bigoplus_p C_p$ & Finite-support prime-coordinate vectors.\\
$P=\prod_p C_p$ & All prime-coordinate vectors, with product topology.\\
$q:P\to V$ & The quotient map to $V=P/D$.\\
$D_B$ & The subgroup supported on prime indices in $B\subseteq\N$.\\
$H_W=q^{-1}(W)$ & The intermediate group associated to a rational subspace $W\le V$.\\
$S_A$ & The prime set $\{p_{2n+\one_A(n)}:n\in\N\}$.\\
$u_A$ & The coordinate indicator of $S_A$ in $P$.\\
$G_A$ & The group $q^{-1}(\Q q(u_A))$.\\
$s_A(r)$ & The specified rational lift of $r q(u_A)$ to $P$.\\
$c_A(r,t)$ & The finite cocycle $s_A(r)+s_A(t)-s_A(r+t)$.\\
$e_p$ & The vector supported at $p$ with value one.\\
$p\mid_G g$ & There exists $y\in G$ with $py=g$.\\
$A\eqfin B$ & The symmetric difference $A\triangle B$ is finite.\\
$\rad(m)$ & The product of the distinct prime divisors of $m$, with $\rad(1)=1$.\\
$\widehat G$ & The profinite completion, not the Pontryagin dual.\\
$A\le_T X$ & Membership in $A$ is computable using oracle $X$.\\
$K_{\mathfrak G}(G)$ & Least admissible finite description length, or $+\infty$.\\
\bottomrule
\end{longtable}

\noindent The main statements have the following form:
\begin{align*}
\Tor(G_A)&=D,&G_A/D&\cong\Q,\\
G_A/mG_A&\cong C_{\rad(m)},&\widehat{G_A}&\cong P,\\
G_A\cong G_B&\iff A\eqfin B,&&\\
G_A\text{ has an }X\text{-computable copy}&\iff A\le_T X.&&
\end{align*}
The extension by $D$ does not split. Distinct eventual selector classes do not embed in one another. All of these conclusions are proved within the book, with the exact hypotheses retained.
\par\FloatBarrier
%
\chapter{What a realization must supply}
\label{w02:ch:contracts}
\chapterintro{Before constructing a boundary, one must specify what is allowed to cross it. A finite seed family, a finite description, and an effective presentation impose different requirements.}

\section{Four questions, not one}
The expression ``finitely realizable'' is incomplete unless it names a contract. A group may be infinite but cyclic. A group may require infinitely many algebraic generators but have a short recursive construction. A description may select an exact group through a noncomputable set. Finally, a topology may allow limits that are not present in the underlying algebraic construction.

The integer group $\Z$ illustrates only the first distinction. One generator and its integer multiples produce infinitely many elements. The groups developed below separate the other distinctions as well. Their purpose is not to make infinite objects mysterious. It is to account for the information that a construction actually consumes.

\begin{definition}[Operator-seed realization]
Let $M$ be an abelian group and let $\mathcal O\subseteq\End(M)$ be a declared collection of endomorphisms. For $S\subseteq M$, its operator hull is the subgroup generated by all $T(s)$, where $s\in S$ and $T$ is a finite composition of members of $\mathcal O$, including the identity. A finite operator-seed realization requires a finite $S$ whose hull is $M$.
\end{definition}
The allowed addition and inverse operations are part of the group structure. An arbitrary target-dependent map is not automatically an admissible endomorphism. In particular, one cannot evade a generation obstruction by introducing a map that simply returns the desired answer.

If all endomorphisms are allowed, this is module generation over the unital ring $\End(M)$. We write $\srank_{\End(M)}(M)$ for its least generating cardinal. An infinite value can therefore express a strong obstruction even when the operator collection itself is unrestricted.

\begin{definition}[Finite semantic description]
A finite-description grammar consists of a countable alphabet, a class of valid finite strings, and a semantics assigning each valid string one group isomorphism type. The semantics need not be computable. Any permitted parameters must have a declared coding convention.
\end{definition}
This definition allows a finite sentence to specify a noncomputable group. It does not count an arbitrary real or subset of $\N$ as a free symbol. If such a parameter is admitted, its information must be recorded separately.

\begin{definition}[Computable copy]
A computable copy of a countable group is an isomorphic group on a computably named domain, with decidable equality and computable group operations. An $X$-computable copy permits an oracle $X$ in those computations. Infinite groups may equivalently be presented on $\N$.
\end{definition}
A presentation by generators and relators is a different object. Enumerating the relators need not decide whether two words represent the same element. Our effective presentations always include decidable equality in the named copy.

\begin{definition}[Topological generation]
For a topological group $M$, a subset $S$ topologically generates $M$ when the closure of the subgroup generated by $S$ is all of $M$. Its least possible size is denoted $\trank(M)$. An operator version takes the closure of the operator hull instead.
\end{definition}
The closure is taken in the stated topology. A change of topology is a change of contract, not an innocuous notational adjustment.

\section{Finite descriptions and infinite information}
There are countably many finite strings over a countable alphabet. Consequently a grammar with single-valued semantics realizes at most countably many group isomorphism types. This observation requires neither an algorithm for checking validity nor an algorithm for evaluating the semantics.

\begin{proposition}[Countable-code bound]
\label{w02:thm:codecount}
Let $\mathfrak G$ be a finite-description grammar as above. Then its class of realized group isomorphism types has cardinal at most $\aleph_0$.
\end{proposition}
\begin{proof}
For each length $n$, the set of strings of length $n$ is countable. The union over $n\in\N$ is countable. The valid strings form a subset, and a single-valued image of a countable set is countable.
\end{proof}
This is a boundary of description, not of existence. It also says nothing about whether a particular named group lies outside a chosen grammar. The later constructions supply structural examples and an explicit relative diagonal argument.

For quantitative description length, fix an injective encoding of descriptions by finite binary strings. A symbol from a countable alphabet must carry its finite code rather than count as a free unit of information. This encoding convention does not require the semantic evaluation to be computable.

\begin{definition}[Grammar-relative description complexity]
For a fixed binary coding of $\mathfrak G$, let $\lvert d\rvert$ be its bit length and set
\[
K_{\mathfrak G}(G)=\inf\{\lvert d\rvert:\ d\text{ is valid and }\operatorname{Realize}_{\mathfrak G}(d)\cong G\},
\]
with value $+\infty$ when there is no such description.
\end{definition}
The value depends on the grammar and the coding. A fixed finite description can be long without being impossible. Conversely, a group with $K_{\mathfrak G}(G)=+\infty$ may have a short description in an expanded language.

\begin{boundary}[No uncharged infinite parameters]
The expression $G=q^{-1}(\Q q(u))$ is short. If $u$ is an arbitrary infinite coordinate vector, that expression is not a finite specification of $G$ without a specification of $u$. Counting its surrounding symbols does not count the information in the parameter.
\end{boundary}
This boundary will become exact: the computational information in a selected $u_A$ is precisely what is needed to compute the corresponding group.

\section{A reusable support obstruction}
A finite-seed failure can sometimes be certified without examining every possible operator word. The packet structure supplies a witness.

\begin{theorem}[Reachability obstruction]
\label{w02:thm:reach}
Let $M=\bigoplus_{i\in I}M_i$ be a direct sum of abelian groups with coordinate projections $P_i$. Suppose every primitive operator $T$ is an endomorphism and its transfer block $P_jTP_i$ vanishes unless $i\to j$ is an allowed edge of a directed graph $E$. If $F$ is the union of the supports of a seed family $S$, then
\[
\Hull_{\mathcal O}(S)\subseteq
\bigoplus_{j\in\operatorname{Reach}_E(F)}M_j.
\]
If $M_j\ne0$ and $j$ is not reachable, $P_j$ annihilates the entire hull but not $M$.
\end{theorem}
\begin{proof}
An element of the direct sum has finite support. Applying one primitive operator can move its support only along allowed edges. Induction on word length confines every operator image of a seed to packets reachable by a finite path. Finite sums and inverses cannot introduce a coordinate outside that set. The final assertion follows by taking the projection onto an omitted nonzero packet.
\end{proof}
Reachability is necessary, not sufficient. A permitted path may carry zero action on the particular seed, or its image may be a proper subgroup of the target packet. The theorem therefore gives a non-generation certificate but does not assert generation whenever the graph is connected.

If the packet projections are continuous into Hausdorff groups, the kernel of an omitted projection is closed. The same witness then obstructs topological generation in that topology. Later we will use precisely this argument after allowing every abstract endomorphism of the group.

\section{Observations and the original object}
An observation system also needs a contract. For a residually finite group, finite quotients separate distinct elements. This is an elementwise assertion: if two elements differ, at least one quotient distinguishes them. It does not assert that the unmarked family of quotients identifies the source isomorphism type.

The distinction is easiest to express in terms of an embedding
\[
G\longrightarrow \varprojlim G/N.
\]
Residual finiteness makes this map injective. The inverse limit includes all compatible tuples. The image of the original $G$ can nevertheless be a proper dense subgroup. Forgetting that image can forget the object even while retaining enough coordinates to distinguish every element once the object is supplied.

The later examples do not contradict the construction of an inverse limit. They show that reconstructing the complete ambient realization and identifying a specified noncomplete realization are different tasks. This is the point at which compatibility must be separated from admissibility.
%
\chapter{The squarefree ambient system}
\label{w02:ch:ambient}
\chapterintro{One sequence of finite cyclic groups has two natural limits. Their generation properties differ because the connecting maps and the permitted elements differ.}

\section{Finite stages and two connecting systems}
For $N\ge1$, define
\[
A_N=\prod_{i<N}C_{p_i},\qquad m_N=\prod_{i<N}p_i.
\]
The Chinese remainder map sends $k\bmod m_N$ to $(k\bmod p_i)_{i<N}$. It is an isomorphism, so $A_N$ is cyclic and its all-one vector is a generator.

\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
$N$&Prime factors&$m_N$&Finite group\\\midrule
1&$2$&2&$C_2$\\
2&$2,3$&6&$C_6$\\
3&$2,3,5$&30&$C_{30}$\\
4&$2,3,5,7$&210&$C_{210}$\\
5&$2,3,5,7,11$&2310&$C_{2310}$\\\bottomrule
\end{tabular}
\end{center}

Zero extension gives injections $A_N\to A_{N+1}$. Forgetting the last coordinate gives surjections $A_{N+1}\to A_N$. These are different diagrams. Their limits are
\[
D=\varinjlim_N A_N=\bigoplus_p C_p,
\qquad
P=\varprojlim_N A_N=\prod_p C_p.
\]
The first group contains only finite-support vectors. The second contains arbitrary compatible coordinate assignments.

Give each $C_p$ its discrete topology and give $P$ the product topology. A basic neighborhood fixes only finitely many coordinates. We give every subgroup of $P$ the induced topology when discussing topological generation, unless explicitly stated otherwise.

\section{Torsion and endomorphisms}
\begin{theorem}[The torsion subgroup of the product]
\label{w02:thm:torP}
The subgroup $D$ is dense and proper in $P$, and
\[
\Tor(P)=D.
\]
\end{theorem}
\begin{proof}
A prescribed finite coordinate pattern is realized by a finite-support vector. Thus $D$ meets every basic open set and is dense. A finite-support vector is annihilated by the product of the finitely many primes in its support, so it is torsion.

Conversely, suppose $mx=0$ for a positive integer $m$. Whenever $p\nmid m$, multiplication by $m$ is invertible in $C_p$, and hence $x_p=0$. The support of $x$ is contained in the finite set of prime divisors of $m$. Thus $x\in D$. The all-one vector has infinite support, so it belongs to $P\setminus D$.
\end{proof}

\begin{proposition}[Diagonal endomorphisms of the direct sum]
\label{w02:thm:endD}
Every endomorphism of $D$ acts by a scalar on each prime coordinate, and
\[
\End(D)\cong\prod_p\F_p
\]
as rings.
\end{proposition}
\begin{proof}
The subgroup annihilated by a prime $p$ is exactly the $C_p$ coordinate. Every endomorphism preserves it, because $px=0$ implies $pT(x)=T(px)=0$. Its restriction to that cyclic group is multiplication by a unique scalar in $\F_p$. An arbitrary element of $D$ is a finite sum of such primary elements, so these restrictions determine the map. Conversely, any family of coordinate scalars preserves finite support and defines an endomorphism. Addition and composition correspond to coordinate addition and multiplication.
\end{proof}

\begin{corollary}[An infinite seed obstruction]
\label{w02:thm:rankD}
The endomorphism-seed rank of $D$ is $\aleph_0$. No finite set topologically generates $D$, even after all endomorphisms are admitted.
\end{corollary}
\begin{proof}
The union of the supports of finitely many seeds is finite. Diagonal endomorphisms preserve its complement as zero coordinates. Any omitted coordinate projection is a certificate from Theorem~\ref{w02:thm:reach}. Its kernel is closed in the induced topology, so taking closure does not help. The countably many vectors $e_p$ generate $D$ algebraically, proving the exact rank.
\end{proof}
Notice that this conclusion does not depend on restricting the number of endomorphisms. Even the full endomorphism ring cannot create a missing prime component from the available seeds.

\section{A single topological generator after completion}
\begin{theorem}[Topological cyclicity]
\label{w02:thm:procyclic}
Let $u=(1,1,1,\ldots)\in P$. Then
\[
\overline{\langle u\rangle}=P.
\]
In particular, $\trank(P)=1$.
\end{theorem}
\begin{proof}
A basic open set prescribes a tuple on finitely many distinct prime coordinates. The Chinese remainder theorem supplies an integer $k$ with the specified residues. The element $ku$ belongs to the given open set. Therefore the cyclic subgroup is dense. The product is nontrivial, so zero generators do not suffice.
\end{proof}
The generator $u$ is absent from $D$. The topological statement does not exhibit a finite generating family inside the original dense subgroup. This is the precise mechanism by which completion changes the generation contract.

\begin{figure}[tbp]
\centering\KMchaptergraphic[width=\textwidth]{\figfile{01_two_limits.pdf}}
\caption{The finite stages agree, but the arrows do not. Zero extension produces the finite-support group $D$. Coordinate restriction produces the complete product $P$. The labels state algebraic endomorphism-seed rank for $D$ and ordinary topological rank for $P$.}
\label{w02:fig:twolimits}
\end{figure}

\section{The complete finite-quotient system}
\begin{proposition}[Profinite completion of the direct sum]
\label{w02:thm:Dcompletion}
The canonical embedding of $D$ into $P$ identifies $P$ with $\widehat D$.
\end{proposition}
\begin{proof}
Let $f:D\to F$ be a homomorphism to a finite group. The image of a prime-order factor $C_p$ is trivial unless $p$ divides $\lvert F\rvert$. Thus $f$ vanishes on all but finitely many prime components and factors through a finite coordinate product. Kernels of finite coordinate projections are therefore cofinal among the finite-index normal subgroups of $D$. Taking their inverse limit gives exactly $P$, with the canonical map supplied by the coordinates.
\end{proof}
This proof does not assume that $F$ is abelian. The image is abelian because the source is, and the order argument applies to each factor. The definition and general properties of profinite completion may be found in \cite{w02:Wilkes}. We prove the required cofinality statements for the groups under consideration.

\section{A rational space behind the torsion}
Put $V=P/D$ and let $q:P\to V$ be the quotient map.

\begin{theorem}[Unique division in the ambient quotient]
\label{w02:thm:Vrational}
Multiplication by every positive integer is bijective on $V$. Thus $V$ has a unique rational vector-space structure extending its additive group structure. The product $P$ has no nonzero divisible subgroup.
\end{theorem}
\begin{proof}
Fix $m\ge1$ and $x\in P$. Define $y_p=m^{-1}x_p$ when $p\nmid m$, and $y_p=0$ when $p\mid m$. Then $x-my$ has finite support. Thus $q(x)=m q(y)$, proving surjectivity on $V$.

For injectivity, suppose $mx\in D$. Outside the union of the finite support of $mx$ and the prime divisors of $m$, multiplication by $m$ is invertible and $x_p=0$. Hence $x\in D$ and $q(x)=0$. Unique division defines $(a/b)v$ as the unique solution $w$ of $bw=av$. The vector-space laws follow by clearing positive denominators and using injectivity of integer multiplication.

Finally, a homomorphism from a divisible group to $C_p$ is zero. For each source element $x$, write $x=py$ and observe that its image is $p$ times an element of $C_p$. Every coordinate of a divisible subgroup of $P$ therefore vanishes, so that subgroup is zero.
\end{proof}
A group with no nonzero divisible subgroup is called \emph{reduced}. Thus $P$, and every subgroup of $P$, is reduced. Nevertheless $P/D$ is divisible. Quotients can possess division that no subgroup of the original group supports. The nonsplitting theorem later turns this distinction into an exact obstruction.
%
\chapter{Prime spectra and finite descriptions}
\label{w02:ch:spectrum}
\chapterintro{The direct sum has a completely transparent subgroup universe. It separates the complexity of selecting prime components from the complexity of performing the group operation.}

\section{The entire subgroup lattice}
For $B\subseteq\N$, set
\[
D_B=\bigoplus_{i\in B}C_{p_i}\le D.
\]
A prime spectrum records which prime orders occur. Define $\sigma_p(M)=1$ when $M$ contains a nonzero element annihilated by $p$, and set it to zero otherwise. Since $p$ is prime, a nonzero such element has order exactly $p$.

\begin{theorem}[Subgroup and isomorphism classification]
\label{w02:thm:subD}
The map $B\mapsto D_B$ is an order isomorphism from $\mathcal P(\N)$ onto $\Sub(D)$. Every subgroup is fully invariant under all endomorphisms of $D$, and
\[
D_B\cong D_C\quad\Longleftrightarrow\quad B=C.
\]
\end{theorem}
\begin{proof}
Let $H\le D$ and let $x\in H$. Its support is a finite set $F$ of primes. For $p\in F$, choose by the Chinese remainder theorem an integer $k$ that is one modulo $p$ and zero modulo every other prime in $F$. Then $kx$ is supported only at $p$, where it is nonzero. It generates the entire $C_p$ coordinate. Thus $H$ contains every coordinate factor appearing in one of its elements.

Let $B$ be the set of indices of these factors. Every element of $H$ lies in $D_B$, and every finite sum of the factors in $B$ lies in $H$. Hence $H=D_B$. Uniqueness follows by testing membership of $e_{p_i}$. Proposition~\ref{w02:thm:endD} proves full invariance. Finally $\sigma_{p_i}(D_B)=1$ exactly when $i\in B$, and these values are isomorphism invariants.
\end{proof}
The lattice operations have literal set-theoretic descriptions:
\[
D_B+D_C=D_{B\cup C},\qquad D_B\cap D_C=D_{B\cap C},
\qquad D=D_B\oplus D_{\N\setminus B}.
\]
The infinite support choice is therefore already visible in an elementary algebraic lattice. No exotic group operation is required.

Give $\Sub(D)$ the topology inherited from $\{0,1\}^D$ by its membership functions. Membership of a vector with finite support depends on finitely many selector bits. Conversely, membership of $e_{p_i}$ recovers the $i$th bit. Consequently the order isomorphism above is also a homeomorphism from Cantor space $\bits$ to $\Sub(D)$.

\begin{corollary}[Finite observations leave continuum many possibilities]
\label{w02:thm:finiteviews}
Fix finitely many prime indices and their membership values. There are continuum many pairwise nonisomorphic $D_B$ consistent with those values. A full compatible sequence of finite membership patterns determines one $B$, but no fixed finite prefix does.
\end{corollary}
\begin{proof}
The unspecified bits form a countably infinite set of independent binary choices. Distinct completions give nonisomorphic groups by Theorem~\ref{w02:thm:subD}. A full compatible family fixes every coordinate and hence fixes the subset.
\end{proof}

\section{Enumeration is enough for a computable copy}
A subset of $\N$ is computably enumerable if a program can list exactly its elements. The program need not decide that an element will never appear. All these notions relativize to an oracle $X$.

\begin{theorem}[The prime-spectrum criterion]
\label{w02:thm:spectrumce}
For every oracle $X$,
\[
D_B\text{ has an }X\text{-computable copy}
\quad\Longleftrightarrow\quad
B\text{ is computably enumerable relative to }X.
\]
\end{theorem}
\begin{proof}
Suppose first that a copy is computable in $X$. For each $i$, search its domain for a nonzero element $x$ with $p_i x=0$. Each individual test is decidable relative to $X$. Such a witness exists exactly when $i\in B$. Dovetailing the searches enumerates $B$.

Conversely, suppose $B$ is infinite and enumerable in $X$. List its distinct elements as $b_0,b_1,\ldots$. To compute $b_j$, wait for the $(j+1)$st distinct enumerated value. This procedure terminates for every $j$. Use canonical finite tuples with the $j$th coordinate in $\F_{p_{b_j}}$. Coordinatewise addition, normalization, and equality are computable in $X$. If $B$ is finite, $D_B$ is a finite group and has a computable copy. This last existence statement does not require a uniform way to decide when a finite enumeration has finished.
\end{proof}
This construction is classical. Montalb\'an gives the prime direct-sum example and its enumeration-degree interpretation explicitly \cite[Example III.39]{w02:Montalban}. It is included here because its contrast with the later common-completion family is mathematically informative.

A noncomputable enumerable selector can therefore produce a group with computable multiplication and equality. The computable copy labels coordinates by their order of discovery. It does not supply a decision procedure for membership in the original selector.

\section{A finite definition without computable equality}
Let $K=\{n:\text{program }n\text{ halts on input }n\}$ be the diagonal halting set. It is enumerable. It is not decidable: a decision procedure would permit a program that halts on its own index precisely when the decision procedure says it does not. Its complement is not enumerable either, since simultaneous enumeration of a set and its complement decides membership.

Define
\[
B_K=\{2n:n\in\N\}\cup\{2n+1:n\notin K\},
\qquad H=D_{B_K}.
\]
This is an explicit mathematical definition of a countably infinite, locally cyclic abelian group.

\begin{corollary}
\label{w02:thm:noncompD}
The group $H$ has no computable copy. It nevertheless has an effectively enumerable infinite list of generators and relators.
\end{corollary}
\begin{proof}
If $B_K$ were enumerable, filtering its odd entries would enumerate the complement of $K$. Theorem~\ref{w02:thm:spectrumce} therefore excludes a computable copy.

For the relator description, introduce a commuting generator $x_i$ for each prime index, impose $p_i x_i=0$, and impose $x_{2n+1}=0$ whenever program $n$ is observed to halt on input $n$. The resulting quotient retains exactly the prime factors indexed by $B_K$. All relators are effectively enumerable. Deciding whether an odd generator has become trivial is not supplied by this enumeration.
\end{proof}
The conclusion is not absolute finite indescribability. The displayed definition is finite. What fails is the stronger contract of a countable copy with computable operations and decidable equality.

\section{A purely finite-state boundary}
Consider a restricted grammar in which a finite automaton reads the unary word $1^n$ and selects the factor $C_{p_n}$ exactly when it accepts.

\begin{theorem}[Unary selector classification]
\label{w02:thm:unary}
A group $D_B$ is realizable by this unary-selector grammar if and only if $B$ is ultimately periodic.
\end{theorem}
\begin{proof}
On a unary input, the state after $n$ letters is obtained by iterating a single map of a finite state set. The orbit eventually repeats a state, and from that point it is periodic. Its acceptance sequence is therefore ultimately periodic.

Conversely, any finite prefix followed by a periodic binary pattern is recognized by a finite directed path entering a cycle. The prime-spectrum isomorphism criterion ensures that a different accepted set cannot accidentally realize an isomorphic $D_B$.
\end{proof}

\begin{example}[A computable group outside the unary grammar]
Let $B=\{2^k:k\ge0\}$. It is decidable and enumerable, so $D_B$ has a computable copy. It is not ultimately periodic. Indeed, if $d>0$ were an eventual period, choose $2^k$ beyond the threshold with $2^k>d$. Periodicity would force $2^k+d$ to be a power of two, although it lies strictly between $2^k$ and $2^{k+1}$. Thus $D_B$ is outside the unary grammar. A binary-input automaton recognizes the strings $10^k$, so changing the input representation removes this particular obstruction.
\end{example}

\section{What the first family does not accomplish}
The groups $D_B$ have distinct prime spectra, and those differences are already detectable by finite quotients. They do not yet show a failure of reconstruction from the full unmarked finite-quotient system. They isolate a simpler issue: which prime factors have been admitted in the first place.

The main family keeps every prime torsion factor present. It then places the selector in the divisibility of infinite-order elements instead. As a result, all finite quotients remain fixed while the effective cost of the source group varies. The rational space $P/D$ is the mechanism that permits this stronger separation.
%
\chapter{Pure preimages and common finite observations}
\label{w02:ch:purity}
\chapterintro{The common-completion phenomenon is not confined to one selector construction. It follows from a general correspondence between rational subspaces and pure intermediate groups.}

\section{The preimage construction}
Keep $D\subseteq P$ and $V=P/D$ from Section~\ref{w02:ch:ambient}. For a rational vector subspace $W\le V$, define
\[
H_W=q^{-1}(W).
\]
This is an actual subgroup of $P$ containing $D$. Its quotient by $D$ is canonically $W$. It is dense because it contains the dense subgroup $D$.

The construction separates the ambient coordinate space from the admissible realization. The quotient $V$ records infinite coordinate tails modulo finite changes. A rational subspace $W$ selects which such tails are allowed. The preimage restores all finite-support corrections.

\begin{definition}[Purity]
A subgroup $H$ of an abelian group $M$ is pure when
\[
H\cap mM=mH\qquad(m\ge1).
\]
Equivalently, if an equation $my=h$ with $h\in H$ has a solution in $M$, then it has a solution in $H$.
\end{definition}
Purity is a standard algebraic notion \cite{w02:Fuchs}. The proof below uses only the displayed criterion. In particular, no structure theorem for mixed abelian groups is required.

\begin{theorem}[Pure-preimage correspondence]
\label{w02:thm:purecorrespondence}
The map
\[
W\longmapsto H_W=q^{-1}(W)
\]
is an inclusion-preserving bijection between rational subspaces of $V$ and pure subgroups $H$ of $P$ containing $D$.
\end{theorem}
\begin{proof}
First let $W$ be rational and suppose $h\in H_W\cap mP$. Because $W$ is closed under division by $m$, choose $x\in H_W$ with $q(x)=q(h)/m$. Then $d=h-mx$ belongs to $D$. At a prime dividing $m$, the coordinate of $h$ is zero because $h\in mP$, and that of $mx$ is also zero. Thus $d_p=0$ whenever $p\mid m$.

Define $e_p=m^{-1}d_p$ at every other prime and $e_p=0$ at primes dividing $m$. The vector $e$ has finite support and satisfies $me=d$. Hence $h=m(x+e)$ with $x+e\in H_W$. This proves purity.

Conversely, let $D\subseteq H\subseteq P$ be pure. Its image $q(H)$ is an additive subgroup of $V$. Given $h\in H$ and $m\ge1$, let $d\in D$ agree with $h$ on the primes dividing $m$ and vanish elsewhere. Then $h-d\in mP\cap H$. Purity gives $h-d=mx$ for some $x\in H$, so $q(x)=q(h)/m$. Thus $q(H)$ is closed under rational scalars. Since $D\subseteq H$, the equality $H=q^{-1}(q(H))$ holds. This proves that the constructions are inverse. Both preserve inclusion.
\end{proof}
The bottom object is $H_{\{0\}}=D$, and the top object is $H_V=P$. Intersections of rational subspaces correspond to intersections of their preimages. Sums correspond to subgroup sums, with $D$ serving as the bottom of the interval of intermediate groups.

\section{Root conditions do not depend on the subspace}
\begin{theorem}[Ambient root criterion]
\label{w02:thm:ambientroot}
For every rational subspace $W$, every $h\in H_W$, and every $m\ge1$,
\[
h\in mH_W\quad\Longleftrightarrow\quad
h_p=0\text{ for all primes }p\mid m.
\]
\end{theorem}
\begin{proof}
Multiplication by $m$ on $P$ is zero at primes dividing $m$ and invertible on every other coordinate. Thus the right-hand condition is equivalent to $h\in mP$. Apply purity from Theorem~\ref{w02:thm:purecorrespondence}.
\end{proof}
The condition is independent of $W$, but the set of admissible $h$ is not. This distinction is the reason identical quotient laws can coexist with different original groups.

\begin{theorem}[One finite-quotient system for every preimage]
\label{w02:thm:generalquotients}
For every rational subspace $W$ and every $m\ge1$, the coordinate map induces an isomorphism
\[
H_W/mH_W\ \cong\ \prod_{p\mid m}C_p.
\]
For $m\mid n$, the quotient transition map is the coordinate restriction from primes dividing $n$ to primes dividing $m$. These quotients are cofinal among all finite quotients, and
\[
\widehat{H_W}\cong P.
\]
\end{theorem}
\begin{proof}
The coordinate map onto the displayed finite product is surjective already on $D$. Its kernel is $mH_W$ by Theorem~\ref{w02:thm:ambientroot}. The transition assertion follows by evaluating the same coordinates.

If $H_W\to F$ is a homomorphism to a finite group, then the image is abelian and is killed by $\lvert F\rvert$. Its kernel therefore contains $\lvert F\rvert H_W$. Hence the displayed kernels are cofinal. Their inverse limit is the product of all prime coordinates, which is $P$. Under this identification the completion map is the original inclusion $H_W\hookrightarrow P$.
\end{proof}
There is a stronger natural statement. It compares maps to every finite target rather than merely comparing the quotient groups.

\begin{proposition}[Finite-target equivalence]
\label{w02:thm:finitehom}
For every finite group $F$, restriction along $D\hookrightarrow H_W$ gives a natural bijection
\[
\Hom(H_W,F)\longrightarrow\Hom(D,F).
\]
\end{proposition}
\begin{proof}
Put $m=\lvert F\rvert$. Every $h\in H_W$ agrees modulo $mH_W$ with an element of $D$, namely its finite coordinate vector on primes dividing $m$. Every homomorphism to $F$ kills $mH_W$. Thus two maps agreeing on $D$ agree everywhere.

Conversely, a map $D\to F$ kills every prime factor whose order does not divide $m$. It factors through the finite coordinate product on primes dividing $m$. Composing that finite-coordinate rule with the coordinate projection of $H_W$ extends it. The extension is unique by the first part. Postcomposition with a map of finite groups commutes with restriction, giving naturality.
\end{proof}

%
\begin{workednote}{A target of order twelve}
Let \(F\) be a finite group of order twelve. The image of a coordinate of order \(p\) has order dividing both \(p\) and \(12\). Thus only \(2\) and \(3\) can contribute to a homomorphism from \(D\). To evaluate its extension on \(H_W\), keep precisely those two coordinates and use the same homomorphism there. The factorization through \(H_W/12H_W\) explains why an element with infinitely many nonzero coordinates introduces no additional choice.
\end{workednote}

The argument never subtracts maps to a nonabelian group. The assertion is a bijection of sets of homomorphisms, and naturality is with respect to postcomposition.

\section{Countability, rank, and nonsplitting}
\begin{proposition}[Structure of an ambient preimage]
\label{w02:thm:HWstructure}
For every rational subspace $W$,
\[
\Tor(H_W)=D,\qquad H_W/D\cong W.
\]
The group $H_W$ is reduced and residually finite. It is countable exactly when $W$ has finite or countably infinite dimension over $\Q$. If $W\ne0$, the sequence
\[
0\longrightarrow D\longrightarrow H_W\longrightarrow W\longrightarrow0
\]
does not split.
\end{proposition}
\begin{proof}
The torsion equality follows from $D\subseteq H_W\subseteq P$ and Theorem~\ref{w02:thm:torP}. The quotient assertion is the first isomorphism theorem. Reducedness follows from reducedness of $P$. A nonzero element has a nonzero finite coordinate, which detects it and proves residual finiteness.

A rational vector space on a finite or countable basis is countable, since each vector has a finite rational linear expression. Each fiber of $H_W\to W$ is a coset of the countable group $D$. Thus $H_W$ is countable in this case. Conversely, a quotient of a countable group is countable and has at most a countable basis.

A splitting would embed the nonzero divisible group $W$ into $P$. Theorem~\ref{w02:thm:Vrational} excludes every such subgroup.
\end{proof}
The rank of the torsion-free quotient is exactly $\dim_{\Q}W$. This gives countable examples of every finite rank and of countably infinite rank with the same finite-quotient system. The rank-one family studied next is chosen because it admits an especially sharp classification and computability theorem.

\section{What has been fixed and what still varies}
The entire product $P$, all finite quotient objects, their transition maps, and the maps to arbitrary finite targets are fixed throughout the construction. The subspace $W$ remains free. This is an ambient realization theorem, not a method for discovering $W$ from those observations.

The preimage formula also identifies the correct role of completion. Every $H_W$ contains the same dense torsion subgroup. Its completion admits every compatible coordinate tuple. Its original image admits only those tuples whose tail class lies in $W$. The missing information is an admissibility condition on the quotient, not a defect in the finite coordinates themselves.
%
\chapter{The paired-prime groups}
\label{w02:ch:construction}
\chapterintro{A binary selector chooses one prime from each pair. Its indicator determines a rational line in the ambient quotient, and an explicit finite cocycle turns that line into a countable group.}

\section{Choosing a rational line}
Let $A\subseteq\N$, write $a_n=\one_A(n)$, and define
\[
S_A=\{p_{2n+a_n}:n\in\N\}.
\]
Exactly one prime from each pair is selected. Both $S_A$ and its complement are infinite. Let $u_A\in P$ be its indicator:
\[
(u_A)_p=\begin{cases}1,&p\in S_A,\\0,&p\notin S_A.\end{cases}
\]
Because $u_A$ has infinite support, $q(u_A)\ne0$. We can therefore define a rational line and its preimage by
\[
W_A=\Q q(u_A),\qquad G_A=q^{-1}(W_A).
\]
This definition produces an actual group for every set $A$. It does not claim an effective method for obtaining the selector bits of an arbitrary $A$.

\begin{figure}[tbp]
\centering\KMchaptergraphic[width=\textwidth]{\figfile{02_prime_pairs.pdf}}
\caption{Each bit selects exactly one prime from its pair. A filled point is selected. The torsion factor $C_p$ is present in $G_A$ whether or not $p$ is selected. Selection controls the infinite-order lift and its divisibility, not the presence of the torsion factor.}
\label{w02:fig:primepairs}
\end{figure}

\section{A section with finite arithmetic defects}
For a reduced rational $r=a/b$, with $b>0$, define
\begin{equation}
\label{w02:eq:section}
(s_A(a/b))_p=
\begin{cases}
a b^{-1}\pmod p,&p\in S_A\text{ and }p\nmid b,\\
0,&p\notin S_A\text{ or }p\mid b.
\end{cases}
\end{equation}
The inverse is used only when the denominator is a unit in $\F_p$. The convention at denominator primes is essential. It is a choice of representatives, not a claim that division by $p$ is defined in $C_p$.

The difference $b s_A(a/b)-a u_A$ is supported on the prime divisors of $b$. It follows that
\[
q(s_A(r))=r q(u_A).
\]
Thus every element of $G_A$ is $s_A(r)+d$ for some $r\in\Q$ and $d\in D$.

\begin{theorem}[Unique normal form]
\label{w02:thm:normalform}
Every element of $G_A$ has a unique expression
\[
g=s_A(r)+d,\qquad (r,d)\in\Q\times D.
\]
Consequently $G_A$ is countably infinite, with a countable normal-form domain that does not depend on the selector.
\end{theorem}
\begin{proof}
Existence follows from the preimage definition and the displayed quotient identity. If two forms are equal, applying $q$ gives $(r-r')q(u_A)=0$. The vector $q(u_A)$ is nonzero in a rational vector space, so $r=r'$. The finite-support terms are then equal. Both $\Q$ and $D$ are countable, while the quotient is the infinite group $\Q$.
\end{proof}
The domain can be named without knowing $A$. The group operation on those names will contain the selector information.

\section{The cocycle law}
Define
\[
c_A(r,t)=s_A(r)+s_A(t)-s_A(r+t).
\]
The sum is taken in $P$, but its value belongs to $D$.

\begin{lemma}[A finite support bound]
\label{w02:thm:cocyclesupport}
For all $r,t\in\Q$,
\[
\supp c_A(r,t)\subseteq
\{p:p\mid\den(r)\den(t)\}.
\]
\end{lemma}
\begin{proof}
At a prime not dividing either denominator, all three rationals have well-defined reductions. On a selected coordinate, reduction respects addition, so the defect is zero. On an unselected coordinate, all section values are zero. The reduced denominator of $r+t$ has no prime divisor absent from the two original denominators.
\end{proof}

\begin{theorem}[Explicit group law]
\label{w02:thm:cocyclelaw}
In normal-form coordinates, addition is
\begin{equation}
\label{w02:eq:grouplaw}
(r,d)+(t,e)=(r+t,d+e+c_A(r,t)).
\end{equation}
The identity is $(0,0)$ and the inverse of $(r,d)$ is $(-r,-d)$. The law is associative and commutative, and the map $(r,d)\mapsto s_A(r)+d$ is an isomorphism onto the subgroup $G_A\le P$.
\end{theorem}
\begin{proof}
Substitution into addition in $P$ gives the formula. The section satisfies $s_A(0)=0$ and $s_A(-r)=-s_A(r)$, so $c_A(r,0)=0$ and $c_A(r,-r)=0$. These identities give the stated identity and inverse.

Symmetry is immediate. The cocycle equation
\[
c_A(r,t)+c_A(r+t,v)=c_A(t,v)+c_A(r,t+v)
\]
follows by expanding and cancelling the section terms. Expanding the two associations in \eqref{w02:eq:grouplaw} now proves associativity. Uniqueness of normal forms makes the ambient map bijective, and the addition formula makes it a homomorphism.
\end{proof}
This is the standard symmetric cocycle construction of an abelian extension \cite[Section 3.2]{w02:Lupini}. Here the particular section makes each individual correction finitely supported and exactly computable from finitely many selector queries.

\begin{proposition}[One cocycle value reads one coordinate]
\label{w02:thm:cocyclebit}
For every prime $p$,
\[
c_A(1/p,(p-1)/p)=-\one_{S_A}(p)e_p.
\]
\end{proposition}
\begin{proof}
The support bound leaves only the coordinate $p$. At that coordinate both fractional lifts are zero, and the lift of their sum, which is one, is $\one_{S_A}(p)$.
\end{proof}
Dropping the cocycle is therefore not a harmless simplification. The direct product operation on $\Q\times D$ removes exactly these defects and gives a different, split extension.

\section{Structure of the extension}
By Section~\ref{w02:ch:purity}, the group is pure in $P$, reduced, residually finite, and dense. Its torsion is $D$, and the rational coordinate gives the exact sequence
\begin{equation}
\label{w02:eq:extension}
0\longrightarrow D\longrightarrow G_A\xrightarrow{\rho_A}\Q\longrightarrow0,
\qquad \rho_A(s_A(r)+d)=r.
\end{equation}
It does not split.

There is an equivalent cocycle obstruction. Suppose a function $b:\Q\to D$ modified the section to an additive map $r\mapsto s_A(r)+b(r)$. Then
\[
c_A(r,t)+b(r)+b(t)-b(r+t)=0
\]
for every $r,t$. The modified section would split \eqref{w02:eq:extension}. Hence no such function exists. The cocycle is the defect of a section into $P$, but it is not removable by a correction valued in $D$.

\begin{proposition}[Finitely generated subgroups]
\label{w02:thm:fgsubgroups}
Every finitely generated subgroup of $G_A$ is either finite cyclic or isomorphic to $\Z\oplus C_m$ for a squarefree positive integer $m$, with $C_1$ trivial.
\end{proposition}
\begin{proof}
Let $L\le G_A$ be generated by finitely many elements. Its image in $\Q$ is a finitely generated subgroup of $\Q$, hence either zero or infinite cyclic. If it is zero, then $L\le D$ and its finite support places it inside a finite cyclic group.

Otherwise choose a lift $x\in L$ of a generator of its rational image. Subtracting suitable integer multiples of $x$ from the given generators produces finitely many elements of $D$. They generate the kernel of $L\to\rho_A(L)$, which is finite cyclic of squarefree order. The subgroup $\langle x\rangle$ intersects that torsion kernel trivially, giving the direct sum.
\end{proof}
The extensions over finitely generated rational images split, but the extension over all of $\Q$ does not. This is another exact distinction between finite algebraic stages and the global realization.
%
\chapter{Root certificates and finite quotients}
\label{w02:ch:roots}
\chapterintro{An integer-root problem has a complete answer: either a finite coordinate obstructs it, or a finite correction constructs a root. This calculation controls every finite quotient.}

\begin{figure}[H]
\centering\KMchaptergraphic[width=0.94\textwidth]{\figfile{03_root_certificates.pdf}}
\caption{For the marked element $u_A$, one prime in each pair gives an obstruction and the other gives a root. A nonzero coordinate at a prime dividing the multiplier certifies impossibility. The displayed pattern is an exact worked selector, not a statistical sample.}
\label{w02:fig:rootcertificates}
\end{figure}

\section{An exact decision criterion}
The general purity argument already establishes the root condition. For $G_A$, normal forms make the successful branch constructive.

\begin{theorem}[Root or obstruction]
\label{w02:thm:rootcertificate}
Let $g=s_A(r)+d\in G_A$ and let $m\ge1$. Then
\[
g\in mG_A\quad\Longleftrightarrow\quad
 g_p=0\quad\text{for every }p\mid m.
\]
If the condition fails, a prime $p\mid m$ with $g_p\ne0$ is a nonexistence certificate. If it holds, a root is obtained by the finite procedure in the proof.
\end{theorem}
\begin{proof}
Necessity follows because multiplication by $m$ is zero in every coordinate $C_p$ with $p\mid m$.

Assume the condition holds and put $t=r/m$. The vector
\[
h=g-ms_A(t)
\]
has zero image in $V$ and therefore lies in $D$. Its support is contained in the union of the support of $d$ and the prime divisors of $\den(r)\den(t)$. Indeed, at any other selected coordinate, reduction gives $r-mt=0$, and unselected section values are zero.

For $p\mid m$, the coordinate $h_p$ is zero. At every other prime put $e_p=m^{-1}h_p$, and at primes dividing $m$ put $e_p=0$. Then $e\in D$ and $me=h$. Consequently
\[
y=s_A(t)+e\quad\text{satisfies}\quad my=g.
\]
Every nonzero correction coordinate is found in the stated finite support set.
\end{proof}
A failed root is witnessed by one coordinate. A successful root requires a rational division and a finite-support adjustment. This is a simple instance of a realization problem with both positive and negative certificates.

\begin{proposition}[All roots and their number]
\label{w02:thm:rootfiber}
If $my=g$ is solvable, its solution set is the coset
\[
y_0+G_A[m],\qquad
G_A[m]=\bigoplus_{p\mid m}C_p.
\]
It has exactly $\rad(m)$ elements.
\end{proposition}
\begin{proof}
Two solutions differ by an element annihilated by $m$, and adding such an element to a solution gives another. The ambient product has a nonzero $m$-torsion coordinate only when $p\mid m$. All those finite coordinate factors lie in $D\subseteq G_A$. The kernel is therefore the displayed finite direct sum, whose cardinal is $\rad(m)$.
\end{proof}
Repeated prime powers do not enlarge the root kernel. For example, a solvable fourth-root equation has two solutions, not four. The squarefree coordinate structure is responsible for this behavior.

\section{The quotient formula}
\begin{theorem}[All integer quotients]
\label{w02:thm:quotientformula}
For $m\ge1$, the coordinate map
\[
\pi_m:G_A\longrightarrow\prod_{p\mid m}C_p
\]
is surjective with kernel $mG_A$. Thus
\[
G_A/mG_A\cong\prod_{p\mid m}C_p\cong C_{\rad(m)}.
\]
For $m\mid n$, the transition map is the corresponding coordinate projection.
\end{theorem}
\begin{proof}
A vector supported on the prime divisors of $m$ realizes any tuple in the target, proving surjectivity. The root criterion identifies the kernel. The Chinese remainder theorem identifies the finite product with the squarefree cyclic group. The transition assertion follows by taking the same coordinates before and after quotienting.
\end{proof}

%
\begin{workednote}{What changes when the multiplier doubles?}
The multipliers \(6\) and \(12\) have the same prime divisors. Both quotient maps keep exactly the coordinates at \(2\) and \(3\), so \(6G_A=12G_A\) and the transition between the quotients is the identity in those coordinates. Changing \(12\) to \(60\) adds the coordinate at \(5\). The transition back to the quotient for \(12\) forgets that coordinate and has kernel \(C_5\).
\end{workednote}

\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
$m$&$\rad(m)$&$G_A/mG_A$&Root-fiber size when nonempty\\\midrule
1&1&$0$&1\\
4&2&$C_2$&2\\
8&2&$C_2$&2\\
12&6&$C_6$&6\\
18&6&$C_6$&6\\
30&30&$C_{30}$&30\\
60&30&$C_{30}$&30\\\bottomrule
\end{tabular}
\end{center}

The kernel itself depends only on the distinct prime divisors:
\[
mG_A=\rad(m)G_A.
\]
This is stronger than equality of the quotient orders. It is equality of the subgroups inside the fixed source group.

\section{Why these are all finite quotients}
Let $f:G_A\to F$ be any homomorphism to a finite group. Its image is an abelian subgroup of $F$, and every element of the image is annihilated by $\lvert F\rvert$. Therefore $f$ kills $\lvert F\rvert G_A$ and factors through the quotient in Theorem~\ref{w02:thm:quotientformula}.

This proves that every finite quotient is cyclic of squarefree order. Conversely every cyclic squarefree group occurs, by selecting its finite prime set. The quotient system, not merely this list, is canonically the same for all selectors.

\begin{corollary}[Common profinite completion]
\label{w02:thm:GAcompletion}
For every $A\subseteq\N$, the inclusion $G_A\subseteq P$ extends to a canonical isomorphism
\[
\widehat{G_A}\cong P.
\]
The induced topology on $G_A$ is its full profinite topology.
\end{corollary}
\begin{proof}
The coordinate kernels are cofinal among finite-index normal subgroups by the preceding factorization argument. Their inverse limit is $P$. Neighborhoods defined by finitely many coordinate zeros coincide with the kernels $mG_A$, so the induced and profinite topologies agree.
\end{proof}
The product $P$ has a computable profinite presentation: list the primes, form the finite addition tables of $A_N$, and give the coordinate projections. This is the standard inverse-system meaning of a computable profinite presentation \cite[Definition 3.3]{w02:Lupini}. It is independent of $A$. The uncountable product is presented by an effective inverse system, not by a computable listing of all its elements. This does not turn an arbitrary $G_A$ into a computable discrete group.

\section{The information retained by a marked element}
For the distinguished element $u_A=s_A(1)$, the coordinate criterion simplifies to
\begin{equation}
\label{w02:eq:markroot}
p\mid_{G_A}u_A\quad\Longleftrightarrow\quad p\notin S_A.
\end{equation}
Consequently, for each $n$,
\begin{align}
 p_{2n}\mid_{G_A}u_A&\quad\Longleftrightarrow\quad n\in A,\label{w02:eq:evenroot}\\
 p_{2n+1}\mid_{G_A}u_A&\quad\Longleftrightarrow\quad n\notin A.\label{w02:eq:oddroot}
\end{align}
Exactly one root equation is solvable. This binary pattern is the selector written in intrinsic group language.

The finite quotient objects alone have not changed. What has been added is the coherent image of a particular source element. It is therefore important not to paraphrase the common-completion theorem as equality of every possible finite observation. Marked source data is a stronger observation contract.
%
\chapter{Classification, morphisms, and seed rank}
\label{w02:ch:classification}
\chapterintro{The finite quotients are fixed, but the original groups are not. Divisibility classifies their isomorphism types, and the coordinate structure determines every homomorphism.}

\section{The signature of an infinite-order element}
The rational coordinate of a normal form detects torsion: $s_A(r)+d$ has infinite order exactly when $r\ne0$.

\begin{lemma}[Tail signature]
\label{w02:thm:tailsignature}
If $g=s_A(r)+d$ has infinite order, then for all but finitely many primes,
\[
p\mid_{G_A}g\quad\Longleftrightarrow\quad p\notin S_A.
\]
An explicit exception set consists of the primes dividing the nonzero numerator or denominator of $r$, together with $\supp(d)$.
\end{lemma}
\begin{proof}
Outside that set, the reduction of $r$ is defined and nonzero. The coordinate of $g$ is therefore nonzero exactly at the selected primes. Apply Theorem~\ref{w02:thm:rootcertificate} with multiplier $p$.
\end{proof}
The full signature of the distinguished element is exact. The signature of an arbitrary infinite-order element is exact only in the tail. This finite discrepancy is what determines the correct unmarked classification.

\section{Isomorphism means eventual agreement}
\begin{theorem}[Unmarked isomorphism classification]
\label{w02:thm:isoclass}
For all $A,B\subseteq\N$,
\[
G_A\cong G_B\quad\Longleftrightarrow\quad A\eqfin B.
\]
When $A\eqfin B$, the two groups are equal as subgroups of the fixed product $P$.
\end{theorem}
\begin{proof}
Suppose $f:G_A\to G_B$ is an isomorphism. The image of $u_A$ has infinite order. An isomorphism preserves the existence of a $p$th root for every prime $p$. Combining the exact signature \eqref{w02:eq:markroot} with Lemma~\ref{w02:thm:tailsignature} for $f(u_A)$ gives $S_A\eqfin S_B$. Since each set chooses exactly one prime from each pair, the corresponding sets of bits differ finitely.

Conversely, suppose $A\eqfin B$. For every rational $r$, the vectors $s_A(r)$ and $s_B(r)$ differ only on the finitely many prime pairs where the selectors differ. Thus their difference belongs to $D$. The descriptions $G_A=s_A(\Q)+D$ and $G_B=s_B(\Q)+D$ define the same subset of $P$.
\end{proof}

%
\begin{workednote}{A finite change and an infinite change}
Compare the selector choosing the first prime in every pair with one that switches just the first hundred pairs. The indicator difference belongs to \(D\), so their rational lines in \(P/D\) coincide. Now switch every other pair instead. The selected sets disagree infinitely often, which rules out an isomorphism by the theorem. Both changes leave the unmarked finite quotients intact. The tail of the selector distinguishes the groups only in the second comparison.
\end{workednote}

The normal forms need not be identical. Their coordinate change is
\begin{equation}
\label{w02:eq:transport}
(r,d)\longmapsto
\bigl(r,d+s_A(r)-s_B(r)\bigr).
\end{equation}
It fixes the represented ambient element. The correction is finite exactly because the selectors differ only finitely.

\begin{corollary}[Marked classification]
\label{w02:thm:markedclass}
An isomorphism $(G_A,u_A)\cong(G_B,u_B)$ exists if and only if $A=B$.
\end{corollary}
\begin{proof}
A marked isomorphism preserves the exact two-prime root test \eqref{w02:eq:evenroot}--\eqref{w02:eq:oddroot} at every index. Therefore every bit agrees. The converse is the identity map.
\end{proof}

\begin{example}[The same group with a different marked point]
Let $A=\varnothing$ and $B=\{0\}$. Only the first prime pair changes. Then $G_A=G_B$ inside $P$, but $u_A-u_B=e_2-e_3$. The distinguished element is not preserved. In particular, the statement $G_A\cong G_B\iff A=B$ would be false for unmarked groups.
\end{example}

\section{All homomorphisms are diagonal}
The product $P$ is also a commutative ring under coordinatewise multiplication. Multiplication by any $\lambda\in P$ preserves $D$, so it induces an additive endomorphism $\overline M_\lambda$ of $V$. Because division in $V$ is unique, this induced endomorphism is $\Q$-linear.

\begin{theorem}[Complete homomorphism description]
\label{w02:thm:allhom}
Every homomorphism $f:G_A\to G_B$ has the form
\[
f(g)_p=\lambda_p g_p\qquad(p\text{ prime})
\]
for a unique $\lambda\in P$. Conversely, coordinate multiplication by $\lambda$ defines such a homomorphism exactly when
\begin{equation}
\label{w02:eq:homcondition}
q(\lambda u_A)\in\Q q(u_B).
\end{equation}
Equivalently, there is a rational $r$ for which $\lambda u_A-s_B(r)$ has finite support.
\end{theorem}
\begin{proof}
For a homomorphism $f$, the composite $G_A\to G_B\to C_p$ kills $pG_A$. The quotient $G_A/pG_A$ is canonically $C_p$. Every endomorphism of this cyclic additive group is multiplication by a unique scalar $\lambda_p$. Hence the displayed coordinate rule holds. Uniqueness also follows by evaluating $f(e_p)$.

Conversely, multiplication by any $\lambda$ is a group endomorphism of $P$ and preserves $D$. Since its induced map on $V$ is rational-linear, it carries $\Q q(u_A)$ into $\Q q(u_B)$ exactly when it carries the generating vector into that line. This is \eqref{w02:eq:homcondition}. Taking preimages proves that the restriction maps $G_A$ into $G_B$. The equivalent finite-support condition follows from the definition of the quotient.
\end{proof}
No continuity assumption was imposed. Every resulting homomorphism is nevertheless continuous for the induced profinite topologies, because each output coordinate depends only on the corresponding input coordinate. Its extension to the completion is the same coordinatewise scalar map on $P$.

\begin{theorem}[Torsion-image obstruction]
\label{w02:thm:homobstruction}
If $A\neqfin B$, every homomorphism $G_A\to G_B$ has image contained in $D$. Consequently neither group embeds in the other, and neither is a quotient of the other.
\end{theorem}
\begin{proof}
A homomorphism preserves torsion and induces a map $\Q\to\Q$ on the quotients, necessarily multiplication by a rational $r$. If $r=0$, its image lies in $D$.

Assume $r\ne0$. Then $f(u_A)$ has the tail signature of $S_B$. For every $p\notin S_A$, the element $u_A$ has a $p$th root, and its image has a $p$th root as well. Lemma~\ref{w02:thm:tailsignature} implies that $S_B\setminus S_A$ is finite. Each differing prime pair contributes one element to this difference, so $A\eqfin B$, contrary to the assumption.

An embedding cannot send an infinite-order element to torsion. A surjection onto $G_B$ cannot have torsion image, since $G_B/D\cong\Q\ne0$.
\end{proof}
A useful precise consequence of Theorem~\ref{w02:thm:allhom} is that, when $A\neqfin B$, the possible diagonal sequences are exactly those for which $\lambda_p=0$ at all but finitely many primes of $S_A$. Their values on the complementary primes are unrestricted. These maps can be nonzero, and their torsion images need not be finite.

\section{The endomorphism ring and its units}
Write $\overline r_p$ for reduction of a rational $r$ at a prime not dividing its denominator. The phrase ``for almost every selected prime'' below means outside a finite set, which may include those denominator primes.

\begin{corollary}[Endomorphism ring]
\label{w02:thm:endGA}
Under coordinate multiplication,
\[
\End(G_A)\cong
E_A=\{\lambda\in P:\exists r\in\Q,\ 
\lambda_p=\overline r_p\text{ for almost every }p\in S_A\}.
\]
The rational $r$ is unique. It is the scalar induced on $G_A/D$, and the map $E_A\to\Q$ sending $\lambda$ to $r$ is a surjective ring homomorphism.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{w02:thm:allhom} with $B=A$. At unselected coordinates, both $\lambda u_A$ and $s_A(r)$ vanish. At selected coordinates the finite-support condition is exactly the displayed eventual equality.

If two different rationals agreed modulo almost every selected prime, their nonzero difference would have a numerator divisible by infinitely many primes, which is impossible. Thus $r$ is unique. Addition and composition induce addition and multiplication of the quotient scalars, giving a ring homomorphism. The diagonal sequence $s_A(r)$ realizes every rational $r$, proving surjectivity.
\end{proof}
The arbitrary coordinates outside $S_A$ show why the endomorphism ring may contain infinitely specified operators. The seed-rank obstruction below remains true even when all these operators are available.

\begin{corollary}[Automorphisms]
\label{w02:thm:autGA}
An endomorphism with diagonal $\lambda\in E_A$ is an automorphism if and only if every coordinate $\lambda_p$ is nonzero. In that case its rational quotient scalar is nonzero, and its inverse has diagonal $\lambda_p^{-1}$.
\end{corollary}
\begin{proof}
An automorphism restricts to an automorphism of each torsion factor, so every scalar is nonzero. Conversely, if every scalar is nonzero, the eventual rational scalar cannot be zero because $S_A$ is infinite. Outside finitely many selected primes, the inverse diagonal is reduction of its reciprocal. Thus the inverse diagonal belongs to $E_A$ and defines an inverse endomorphism.
\end{proof}

\section{Infinite seed rank before completion}
\begin{theorem}[Seed-rank separation]
\label{w02:thm:rankGA}
For every $A$,
\[
\srank_{\End(G_A)}(G_A)=\aleph_0.
\]
No finite family topologically generates $G_A$, even after arbitrary endomorphisms are admitted. Yet its completion has ordinary topological generating rank one.
\end{theorem}
\begin{proof}
Each element $s_A(r)+d$ has only finitely many nonzero coordinates outside $S_A$. A finite family therefore omits infinitely many unselected prime coordinates. By Theorem~\ref{w02:thm:allhom}, every endomorphism preserves a zero coordinate as zero. Finite sums of orbit elements still vanish at any omitted prime $p$. The projection onto $C_p$ is a non-generation certificate, since $e_p\in G_A$ has nonzero projection. Its kernel is closed, so taking closure does not repair the failure.

Countably many seeds suffice because $G_A$ is countable. For ordinary topological generation, the coordinate vectors already generate the dense subgroup $D$. Finally, the completion is $P$, whose all-one vector is a topological generator by Theorem~\ref{w02:thm:procyclic}.
\end{proof}
The same infinite seed rank occurs for every selector. It does not measure the varying effective complexity. Algebraic generation, finite description, and computable presentation remain separate invariants.
%
\chapter{The exact cost of an effective realization}
\label{w02:ch:computability}
\chapterintro{The selector does not change the completion, but it determines exactly which oracles can compute the original group. The proof must distinguish a named element from an unmarked isomorphism type.}

\section{Oracles, copies, and degrees}
An oracle for a set $X\subseteq\N$ answers membership questions about $X$. The notation $A\le_T X$ means that a terminating oracle procedure decides membership in $A$. Two sets have the same Turing degree when each is computable from the other.

The degree spectrum of a countable structure is the set of degrees of its copies. When that spectrum has a least degree, it is called the degree of the isomorphism type. This terminology is standard in computable structure theory \cite{w02:Montalban,w02:Calvert}. Here we prove an exact oracle criterion that specifies which oracles compute at least one copy. We do not identify this statement with an unproved claim that every such oracle degree is realized as the exact degree of a particular copy.

For a group on a countable coded domain, knowledge of its atomic diagram is equivalent, at the level needed here, to knowledge of its group operation and equality. A computation of integer multiples uses finitely many additions. A search for a root can therefore be performed in any oracle-computable copy.

\section{A presentation from the selector}
Reduced rationals have canonical integer codes. Finite-support vectors in $D$ have canonical codes given by increasing prime labels and nonzero residues. Their Cartesian product is a computably named countable domain with decidable equality and a computable bijection to $\N$.

\begin{proposition}[Uniform construction relative to the selector]
\label{w02:thm:computeupper}
If $A\le_T X$, then the normal-form construction gives an $X$-computable copy of $G_A$. In its canonical normal-form presentation, the group operation has Turing degree exactly $\deg_T(A)$.
\end{proposition}
\begin{proof}
To add $(r,d)$ and $(t,e)$, compute the prime divisors of $\den(r)\den(t)$. At each of these finitely many primes, query the corresponding selector bit and evaluate the three section residues. Lemma~\ref{w02:thm:cocyclesupport} guarantees that every other correction coordinate is zero. Formula~\eqref{w02:eq:grouplaw} then gives the sum. Negation and equality are computable without querying $A$.

For the lower bound on this particular presentation, compute the sum of the coded elements $(1/p,0)$ and $((p-1)/p,0)$. Its finite torsion part is the value in Proposition~\ref{w02:thm:cocyclebit}. For $p=p_{2n}$, that value is zero exactly when $n\in A$. Thus the operation computes every selector bit.
\end{proof}
The number of oracle questions used by one addition is finite and bounded by the number of distinct prime divisors of the denominator product. This is a locality statement about the operation, not a claim of a polynomial-time implementation. Factoring integers and finding their prime indices contribute ordinary computational costs.

\section{Decoding a marked copy}
\begin{proposition}[Uniform marked decoding]
\label{w02:thm:markeddecode}
Given an $X$-computable copy of $G_A$ together with the name of $u_A$, one can uniformly compute $A$ in $X$.
\end{proposition}
\begin{proof}
For input $n$, search the domain simultaneously for solutions of
\[
p_{2n}y=u_A,\qquad p_{2n+1}z=u_A.
\]
Each candidate test is decidable in $X$. Exactly one equation has a solution by \eqref{w02:eq:evenroot}--\eqref{w02:eq:oddroot}. Dovetailing the searches therefore terminates. A solution to the first equation means $n\in A$, and a solution to the second means $n\notin A$.
\end{proof}
The procedure does not decide a negative existential statement directly. It uses two complementary positive searches. The paired selector is what converts enumerable root information into a total decision procedure.

\begin{figure}[tbp]
\centering\KMchaptergraphic[width=\textwidth]{\figfile{04_degree_equivalence.pdf}}
\caption{The two effective directions. Selector access computes the finite cocycle and hence a normal-form copy. A marked copy computes the selector by two complementary root searches. The middle-to-right arrow records an abstract isomorphism, not an algorithm for finding one. The unmarked converse uses a fixed infinite-order element and finite exception data.}
\label{w02:fig:degrees}
\end{figure}

\FloatBarrier
\section{Decoding an unmarked copy}
\begin{theorem}[Exact oracle criterion]
\label{w02:thm:degree}
For every $A,X\subseteq\N$,
\[
G_A\text{ has an }X\text{-computable copy}
\quad\Longleftrightarrow\quad A\le_T X.
\]
In particular, the isomorphism type of $G_A$ has least presentation degree $\deg_T(A)$.
\end{theorem}
\begin{proof}
The reverse implication is Proposition~\ref{w02:thm:computeupper}. For the forward implication, let $H$ be an $X$-computable copy. Choose the name $h$ of an infinite-order element. Such an element exists because $H$ has quotient $\Q$ by its torsion subgroup.

Under an isomorphism to $G_A$, the element $h$ has a normal form with nonzero rational part. Lemma~\ref{w02:thm:tailsignature} gives a finite exception set. Choose $N$ so that every prime in the pairs indexed by $n\ge N$ avoids that set. For these $n$, exactly one of
\[
p_{2n}y=h,\qquad p_{2n+1}z=h
\]
has a solution, and the first is solvable exactly when $n\in A$.

Dovetailing the two searches decides every bit beyond $N$. Hard-code the name of $h$, the number $N$, and the finitely many bits below $N$ into the oracle procedure. These are finite constants, so the result is a Turing reduction of $A$ to $X$.

The canonical normal-form copy has exact degree $\deg_T(A)$ by Proposition~\ref{w02:thm:computeupper}, while every copy computes $A$ by the forward implication. Hence this degree is the least one.
\end{proof}
There is no claim of a uniform algorithm finding an infinite-order element or its exception bound in every unmarked copy. The theorem is an existence statement about Turing reductions, and a finite list of constants is legitimate in such a reduction. For marked copies, Proposition~\ref{w02:thm:markeddecode} gives the genuinely uniform version.

The distinction also matches the algebra. If $A\eqfin B$, then the unmarked groups are identical inside $P$ and $A$ and $B$ have the same Turing degree. Recovering a literal selector uniformly from the unmarked group would demand more than the isomorphism type remembers.

\section{Every degree over one computable completion}
\begin{corollary}[Degree variation with fixed observations]
\label{w02:thm:alldegrees}
Every Turing degree occurs as the least presentation degree of a countable, reduced, residually finite abelian group whose profinite completion is $P$, equipped with the fixed computable inverse-system presentation of Section~\ref{w02:ch:roots}.
\end{corollary}
\begin{proof}
Choose any set $A$ of the desired degree and apply Theorem~\ref{w02:thm:degree}. All the structural and completion properties were proved in Sections~\ref{w02:ch:purity}--\ref{w02:ch:roots}.
\end{proof}
For $A=\varnothing$, the copy is computable. For $A=K$, the group has no computable copy and its least degree is the halting degree $\mathbf 0'$. Iterated jumps yield further examples. An arbitrary selector supplies any desired degree without changing the finite quotient tables or their transition maps.

The group $G_K$ still has a finite mathematical definition. Its noncomputability is not a proof that it cannot be named in a finite semantic language. The theorem concerns effective copies with computable operations and equality.

\section{A sharper separation than prime-spectrum coding}
For the initial groups $D_B$, an enumeration of the selected prime set suffices. For $G_A$, the paired complementary tests decide the selector. Meanwhile, every prime torsion factor is present in every $G_A$, so the information is no longer stored in which finite-order elements exist.

It resides in the relationship between torsion coordinates and infinite-order elements. All finite quotient groups remain fixed, but the root pattern of an admissible marked element distinguishes the selectors. This is why the construction measures a realization cost rather than merely relabeling the finite quotient data.
%
\chapter{What finite observations cannot reconstruct}
\label{w02:ch:reconstruction}
\chapterintro{The obstruction is not merely computational. The observation system itself has forgotten which dense realization was intended. No decoder using only that system can restore the missing choice.}

\section{The observation contract}
Let $\Obs(G)$ denote the unmarked inverse system of finite quotient groups and their transition maps, considered up to isomorphism as a pro-object. The source group $G$ is not supplied again as part of the input. Nor do we retain evaluations of named source elements. Supplying the source itself would make a reconstruction problem vacuous, and supplying coherent marked elements is a stronger contract.

For the family considered here, there is no ambiguity about the comparison of pro-objects. The same concrete finite products
\[
\prod_{p\mid m}C_p
\]
with the same coordinate projections form a cofinal model for every $\Obs(G_A)$. Proposition~\ref{w02:thm:finitehom} also identifies the homomorphism sets into every finite target by a natural bijection induced by restriction to $D$.

\begin{theorem}[No decoder from the unmarked finite-quotient system]
\label{w02:thm:nodecoder}
There is no isomorphism-invariant assignment $R$ on these observation systems such that
\[
R(\Obs(G_A))\cong G_A
\qquad\text{for every }A\subseteq\N.
\]
This remains impossible without any computability restriction on $R$.
\end{theorem}
\begin{proof}
Take $A=\varnothing$ and $B=\N$. Their observation systems are isomorphic by Theorem~\ref{w02:thm:quotientformula}. Their selectors differ infinitely, so their groups are not isomorphic by Theorem~\ref{w02:thm:isoclass}. An isomorphism-invariant assignment has one output isomorphism type on that input observation type. It cannot recover both nonisomorphic source types.
\end{proof}
The proof uses two objects, not a counting argument. The full family shows that the ambiguity is much larger: one observation system supports continuum many isomorphism types, including examples with every possible least presentation degree.

\begin{figure}[tbp]
\centering\KMchaptergraphic[width=\textwidth]{\figfile{05_shared_completion.pdf}}
\caption{Different selectors, including computable and noncomputable ones, lead to the same complete finite-quotient system and the same product completion. The arrows are completion maps. They are not isomorphisms from the countable source groups to the uncountable product.}
\label{w02:fig:sharedcompletion}
\end{figure}

\section{Element separation does not identify the source}
Every $G_A$ is residually finite. Its coordinate maps distinguish any two distinct elements. They give an injective map
\[
G_A\hookrightarrow\varprojlim_N A_N=P.
\]
There is no conflict with Theorem~\ref{w02:thm:nodecoder}. The injective map identifies each element once the domain is known. The unmarked inverse system does not identify the image of that domain among all compatible tuples.

The complete product is uncountable. Each $G_A$ is countable and dense, hence proper and noncomplete. In particular, a theorem asserting that a complete compatible realization equals its inverse limit has not failed. These examples deliberately retain a different admissible subspace before completion.

\begin{proposition}[A proper map invisible after completion]
\label{w02:thm:propercompletion}
The inclusion $D\hookrightarrow G_A$ is not an isomorphism, but it induces an isomorphism of profinite completions.
\end{proposition}
\begin{proof}
The quotient $G_A/D\cong\Q$ is nonzero, so the inclusion is proper. Both completions are canonically $P$, and the coordinate inclusions agree, so the induced completion map is the identity on $P$.
\end{proof}
This supplies a map-level failure: completion need not reflect isomorphisms. It is stronger than merely exhibiting two abstract groups with isomorphic completions.

\section{Faithful on maps, but not a full reconstruction}
There is a useful categorical distinction. A functor is faithful when different maps remain different. This does not require different objects to remain nonisomorphic, and it does not require every map between observed objects to lift.

\begin{proposition}[Faithfulness and failure of fullness]
\label{w02:thm:faithful}
Profinite completion is faithful on the category of residually finite groups and group homomorphisms. Its restriction to the full subcategory with objects $G_A$ is not full. On the larger full subcategory with objects $D$ and all $G_A$, it does not reflect isomorphisms.
\end{proposition}
\begin{proof}
Let $f,g:H\to K$ be distinct homomorphisms between residually finite groups. Choose $h$ with $f(h)\ne g(h)$. Some finite quotient of $K$ distinguishes those elements. Therefore the induced completion maps differ on the image of $h$, proving faithfulness.

For failure of fullness, choose $A\neqfin B$. Under the canonical identifications of the completions with $P$, consider the identity map $P\to P$. If it were induced by a homomorphism $G_A\to G_B$, that homomorphism would be the identity on every coordinate and hence would include $G_A$ into $G_B$. Theorem~\ref{w02:thm:homobstruction} excludes such an embedding. After adjoining $D$ to the source category, the proper inclusion of Proposition~\ref{w02:thm:propercompletion} proves failure to reflect isomorphisms.
\end{proof}
The functorial extension of a homomorphism to profinite completions is standard \cite[Proposition 3.1.2]{w02:Wilkes}. The distinction between the two source categories is essential. Within the paired-prime family alone, a supplied map can be recovered more strongly.

\begin{proposition}[Reflection within the paired-prime family]
\label{w02:thm:rankonereflection}
For a homomorphism $f:G_A\to G_B$, the induced completion map $\widehat f$ is an isomorphism if and only if $f$ is an isomorphism.
\end{proposition}
\begin{proof}
One implication follows from functoriality. Conversely, suppose $\widehat f$ is an isomorphism. By Theorem~\ref{w02:thm:allhom}, its coordinate action is multiplication by a diagonal sequence $\lambda$. Each $\lambda_p$ must be nonzero, so $f$ is injective. If $A\neqfin B$, Theorem~\ref{w02:thm:homobstruction} would force its image to be torsion, contradicting injectivity on an infinite-order element. Hence $A\eqfin B$, and the source and target are equal as subgroups of $P$. The map is now an endomorphism of that group with every diagonal entry nonzero. Corollary~\ref{w02:thm:autGA} makes it an automorphism.
\end{proof}
Thus completion forgets distinctions between the objects $G_A$, and some maps between their completions have no lift. But when a homomorphism between two members of this family is already supplied, an isomorphism after completion certifies that the supplied map was an isomorphism. This does not reconstruct an unknown source from its completion alone.

\section{What a marked coherent point restores}
The coherent image of $u_A$ in the finite quotients records, at prime $p$, whether its coordinate is zero or one. Within the declared family, these zero patterns recover $S_A$ and therefore $A$.

This observation should be read in two directions. A marked coherent point can restore information discarded by the unmarked system. But specifying that infinite coherent point can itself require a noncomputable selector. The finite quotient tables remain computable while the chosen point does not.

One point is sufficient to identify our family because the construction contract says that the rational line through its tail class is the admissible quotient. Without that contract, a point in $P$ would not identify an arbitrary dense subgroup containing it. The realization rule and its parameter must be retained together.

\section{Two different inverse-limit assertions}
For the subgroup family $D_B$, a complete coherent sequence of finite membership decisions determines $B$ exactly. For the family $G_A$, the unmarked finite quotient system is independent of $A$. These are different observations, even though both involve finite structures and inverse limits.

The first system remembers which coordinate factors were selected. The second remembers the finite quotient objects but forgets how a distinguished infinite-order source element sits in them. Treating these as the same notion of ``all finite information'' would erase the very distinction that the construction proves.

\begin{keybox}
\textbf{Reconstruction boundary.} Compatibility identifies the complete ambient object. Reconstruction of a specified noncomplete source additionally requires its admissible image. A finite or effective realization must account for the information in that image.
\end{keybox}
%
\chapter{Escaping a fixed finite grammar}
\label{w02:ch:grammar}
\chapterintro{A relative diagonal argument can be carried out entirely inside one common-completion class. Because finite selector changes leave the group unchanged, the diagonal must disagree infinitely often.}

\section{Fix the semantics before diagonalizing}
Let $\mathfrak G$ be a grammar with countably many finite, parameter-free descriptions. Each valid description has one group isomorphism type as its semantics. Enumerate the strings as
\[
d_0,d_1,d_2,\ldots
\]
and write $R_j$ for the semantic output. Invalid strings may be assigned a fixed dummy group. No decidability assumption is made about validity or evaluation.

For each $j$ whose output lies in the family, choose $B_j\subseteq\N$ such that $R_j\cong G_{B_j}$. For other $j$, set $B_j=\varnothing$. This is a set-theoretic choice of representatives. It is not a procedure for deciding whether an arbitrary description denotes a group in the family.

The isomorphism criterion says that a selector must avoid the whole eventual-equivalence class of $B_j$, not merely disagree at one coordinate. A naive Cantor diagonal with one disagreement for each $j$ would not establish that requirement.

\section{Repeated diagonal coding}
Fix a computable pairing bijection $\langle j,k\rangle:\N^2\to\N$. For a freely chosen set $C\subseteq\N$, define a new selector $A_C$ by
\begin{align}
\one_{A_C}(2\langle j,k\rangle)
 &=1-\one_{B_j}(2\langle j,k\rangle),\label{w02:eq:diageven}\\
\one_{A_C}(2\langle j,k\rangle+1)
 &=\one_C(j).\label{w02:eq:diagodd}
\end{align}
Every natural number has exactly one of these forms, so the rules define a total subset. The even positions defeat grammar outputs. The odd positions retain an independent continuum of choices, with each chosen bit repeated infinitely often.

\begin{theorem}[Escape within one profinite-completion class]
\label{w02:thm:escape}
For every $C\subseteq\N$, the group $G_{A_C}$ is not isomorphic to any output of $\mathfrak G$. Distinct $C$ give pairwise nonisomorphic groups, with no embeddings in either direction. Every group is countable, reduced, residually finite, and has profinite completion $P$.
\end{theorem}
\begin{proof}
Fix a description index $j$. If $R_j$ is outside the family, it cannot be isomorphic to $G_{A_C}$. Otherwise rule \eqref{w02:eq:diageven} makes $A_C$ disagree with $B_j$ at every index $2\langle j,k\rangle$. These are infinitely many distinct indices, so $A_C\neqfin B_j$. Theorem~\ref{w02:thm:isoclass} excludes the isomorphism.

If $C\ne C'$, choose $j$ at which they differ. Rule \eqref{w02:eq:diagodd} makes $A_C$ and $A_{C'}$ differ at infinitely many odd indices. Theorems~\ref{w02:thm:isoclass} and \ref{w02:thm:homobstruction} then give nonisomorphism and nonembeddability. The remaining properties hold for every paired-prime group.
\end{proof}

\begin{figure}[tbp]
\centering\KMchaptergraphic[width=\textwidth]{\figfile{06_repeated_diagonal.pdf}}
\caption{Two infinite coordinate blocks are allocated to every $j$. On the even block the selector opposes the representative $B_j$ forever. On the odd block it repeats the free bit $C(j)$ forever. Both repetitions are necessary to survive the quotient by finite changes.}
\label{w02:fig:diagonal}
\end{figure}

\section{The complexity consequence}
The theorem implies
\[
K_{\mathfrak G}(G_{A_C})=+\infty
\]
for every $C$. It produces continuum many distinct isomorphism types outside the grammar while preserving all the finite quotient data.

This is a statement relative to a specified language and semantics. The definition of $A_C$ may use the entire semantic table of that language in the surrounding mathematical theory. It does not yield an effective evaluator for the table. Nor does it produce a paradox by defining in one paragraph an object claimed to be beyond every possible finite definition. The object escapes the fixed internal grammar, not all larger metatheories.

The same distinction applies to a language extended by a new constant. A constant naming one previously absent group enlarges the language. If it is only a semantic constant, it need not give algorithms for that group's operations. A new realization rule must be assessed under its actual semantic and effective contract.

\section{Monotonicity under grammar extension}
\begin{proposition}[Admissible expansion]
\label{w02:thm:grammarextension}
Suppose every valid description in $\mathfrak G$ translates to a valid description in $\mathfrak H$ with the same semantic group. Then every $\mathfrak G$-realizable group is $\mathfrak H$-realizable. If every translated description has length at most $f(\lvert d\rvert)$, then
\[
K_{\mathfrak H}(G)\le f(K_{\mathfrak G}(G))
\]
whenever $K_{\mathfrak G}(G)$ is finite.
\end{proposition}
\begin{proof}
Translate a shortest valid $\mathfrak G$ description of $G$. Its semantic output remains $G$, and its length has the stated bound.
\end{proof}
An obstruction to a small grammar can therefore disappear after an admissible expansion. The power-of-two selector from Section~\ref{w02:ch:spectrum} illustrates this concretely: a unary finite-state selector fails, while a binary one succeeds. Such a result characterizes a boundary rather than discrediting the larger realization program.

\section{Uniform families and individual instances}
The expression $A\mapsto G_A$ is one uniform mathematical construction. It is not a finite description of each arbitrary instance unless the selector is also described. A single family can contain uncountably many values even though a parameter-free finite syntax has only countably many strings.

For computable selectors, a program for $A$ provides a finite effective input to the normal-form construction. For noncomputable but finitely definable selectors, one obtains a finite semantic description without an effective copy. For selectors outside a chosen finite-description language, the family formula still proves existence relative to that selector, but does not internalize it into that language.

These are exact distinctions between a construction schema, its parameters, and an individual realized object. They are the appropriate replacement for an absolute label such as ``non-Komorebi group.''
%
\chapter{Arithmetic examples}
\label{w02:ch:atlas}
\chapterintro{The examples below retain the infinite definition while calculating only the finite coordinates that a particular operation needs. They make the cocycle and the root certificates visible.}

\section{The empty selector}
Take $A=\varnothing$. The selected primes are
\[
S_A=\{2,5,11,17,23,31,41,47,\ldots\},
\]
namely the even-indexed primes. The first coordinates of three rational lifts are
\begin{center}
\begin{tabular}{@{}crrrrrr@{}}
\toprule
$p$&2&3&5&7&11&13\\\midrule
$u_A=s_A(1)$&1&0&1&0&1&0\\
$s_A(1/2)$&0&0&3&0&6&0\\
$s_A(1/3)$&1&0&2&0&4&0\\\bottomrule
\end{tabular}
\end{center}
Each residue is exact. At $p=2$, the lift of $1/2$ is set to zero because the denominator is not invertible. At $p=5$, its value is $3$ because $2\cdot3=1$ in $\F_5$.

Doubling the half-lift agrees with $u_A$ at every prime except $2$. Therefore
\[
2(1/2,0)=(1,e_2).
\]
The element $u_A$ has no half in the group: there is no $y$ with $2y=u_A$, because its $2$-coordinate is nonzero. The apparent candidate $(1/2,0)$ misses by precisely the certificate coordinate.

At the unselected prime $3$, the coordinate of $u_A$ is zero. In this case
\[
3(1/3,0)=(1,0).
\]
The three roots are
\[
(1/3,0),\qquad(1/3,e_3),\qquad(1/3,2e_3).
\]
Their differences form $G_A[3]=C_3$, as predicted by Proposition~\ref{w02:thm:rootfiber}.

\section{A successful composite-root calculation}
Let
\[
g=s_A(1)+e_2=(1,e_2).
\]
Its coordinate at $2$ is $1+1=0$, and its coordinate at $3$ is zero. Thus the multiplier $6$ has no obstructing coordinate.

The rational candidate is $t=1/6$. At a selected prime other than $2$, multiplication by $6$ recovers the coordinate of $u_A$ because the denominator is invertible, except possibly at $3$, which is unselected. At $2$, both sides are zero. Hence
\[
6(1/6,0)=(1,e_2)=g.
\]
Every other root is obtained by adding an arbitrary element of $C_2\oplus C_3$. There are exactly six roots. This calculation exhibits a positive certificate without searching an unbounded domain.

Now contrast $u_A$ itself. The same multiplier $6$ fails at the prime $2$. No change at the $3$-coordinate and no choice of rational representative can repair that obstruction while keeping the target fixed.

\section{A torsion correction that cannot be discarded}
Take the purely torsion target $e_3$ and multiplier $2$. The root criterion succeeds because the target has zero $2$-coordinate. Its rational part is zero, but the answer is not the zero element:
\[
2(0,2e_3)=(0,e_3).
\]
In $\F_3$, multiplication by $2$ sends $2$ to $1$. This is the simplest example showing why the finite correction in the root algorithm is necessary even when the rational coordinate causes no difficulty.

\section{Finite quotient representatives}
For any target $g$ and positive multiplier $m$, define the finite vector
\[
d_m(g)=\sum_{p\mid m}g_p e_p.
\]
Then $g-d_m(g)$ has zero coordinates at every prime dividing $m$. The root theorem provides a witness that it belongs to $mG_A$. Thus $d_m(g)$ is an exact finite representative of the coset of $g$.

For $m=12$, only coordinates $2$ and $3$ matter. The six representatives are
\[
0,\ e_2,\ e_3,\ 2e_3,\ e_2+e_3,\ e_2+2e_3.
\]
The vector $e_2+e_3$ generates this quotient, which is $C_6$, not $C_{12}$. Repeated prime powers in the multiplier do not create additional coordinates.

\begin{figure}[tbp]
\centering\KMchaptergraphic[width=\textwidth]{\figfile{07_squarefree_quotients.pdf}}
\caption{The exact order of $G_A/mG_A$ for $1\le m\le30$ is $\rad(m)$. The values are independent of the selector. This plot evaluates the theorem's arithmetic formula, rather than estimating the size of an unknown quotient.}
\label{w02:fig:radical}
\end{figure}

\section{Changing one selector bit}
Let $B=\{0\}$, so the first pair changes from selecting $2$ to selecting $3$. The groups $G_A$ and $G_B$ are equal as subgroups of $P$. Their half-lift coordinates differ, however:
\[
s_A(1/2)-s_B(1/2)=e_3.
\]
At $p=2$, both half-lifts are zero. At $p=3$, the $B$ lift is $2$, so its negative is $1$. Therefore the same ambient element has normal forms
\[
(1/2,0)_A=(1/2,e_3)_B.
\]
Doubling the right-hand side in the $B$ group gives
\[
(1,2e_3)_B,
\]
which is the transported form of $(1,e_2)_A$. The correction in \eqref{w02:eq:transport} is required to compare the two group laws. Merely reusing the same pair $(r,d)$ under a new selector changes the represented element.

\section{A finite tail exception}
Consider an infinite-order element
\[
x=s_A(5/6)+2e_7.
\]
An exception set for its signature is $\{2,3,5,7\}$. Outside these primes, the denominator is invertible, the numerator is nonzero, and the torsion correction vanishes. Thus the root pattern of $x$ agrees with that of $u_A$ in every later prime pair.

This example illustrates the nonuniform step in Theorem~\ref{w02:thm:degree}. In known normal-form coordinates the exception set is computable. In an arbitrary unmarked copy, a reduction may use a finite exception bound without uniformly discovering it from the copy.

\section{Computation of the examples}
We compute the examples for computable selectors. When a selector is
given by an oracle, we assume that the oracle returns the correct bit
on every query. The examples require no procedure for evaluating a
general noncomputable selector.
%
\chapter{Boundaries as part of the calculus}
\label{w02:ch:calculus}
\chapterintro{The constructions identify specific obligations for realization: compatibility, admissibility, generation, and effective evaluation. A failure at one level need not be a failure at another.}

\section{The ambient object and its admissible realizations}
The chain
\[
D\subseteq G_A\subseteq P
\]
contains three different mathematical roles. The direct sum provides the finite-support corrections. The product supplies every compatible prime-coordinate tuple. The intermediate group is the intended admissible realization, determined by a rational line in the quotient.

This arrangement gives a concrete model for a central question of Komorebi Space. Once the compatible ambient object exists, what additional data identifies the realization under study? Here the answer is exact: a rational subspace of $P/D$, or in the paired family its selector class. Existence of the ambient product does not eliminate that choice.

The construction does not assert that every Komorebi Space model is a prime-coordinate product. It isolates a theorem-level phenomenon that any broad realization language must be able to express: the space of compatible observations can be larger than the intended source image.

\section{Three certificates and one global obstruction}
The finite-seed argument supplies a projection certificate. An omitted prime coordinate vanishes on every admissible endomorphism orbit but not on the target group. This is a structural failure of generation under the fixed operator action.

The root algorithm supplies a coordinate certificate of impossibility or a finite correction witnessing success. It is a fully local algebraic realization problem. The successful and unsuccessful branches are both explicit.

The nonsplitting result supplies an extension obstruction. A rational quotient exists, but no homomorphic section realizes it inside the reduced product. In cocycle coordinates, the obstruction is the impossibility of removing the defect by a $D$-valued correction.

The grammar theorem is different. It excludes every finite description in a fixed language by an infinite diagonal comparison. It need not supply a terminating rejection procedure for individual candidate descriptions. Conflating this global semantic obstruction with the finite root certificates would overstate its algorithmic content.

\section{A realization profile rather than a single score}
One scalar cannot capture all the boundaries exhibited here. The following profile retains the distinctions:
\[
\bigl(\text{seed rank},\ \text{grammar complexity},\
\text{least presentation degree},\ \text{observation type}\bigr).
\]
For every $G_A$, the seed rank is $\aleph_0$ and the observation type is the same. The least presentation degree varies with $A$. Grammar complexity depends on which selectors the chosen semantic language can name.

The profile is not proposed as a complete classification invariant for arbitrary mathematical objects. It is a disciplined way to avoid substituting one question for another. A theory may have exact coordinates without a finite generator, a finite formula without computable equality, or an effectively presented inverse-limit completion without a computable copy of the intended dense realization.

\section{What a machine-facing contract should retain}
A reusable construction record should specify its input type, its permitted parameters, its output object, and the sense in which the output is determined. It should also state whether it returns a concrete representation, an abstract isomorphism type, or an existence proof. When completion is used, the intended image and the completed ambient object should be separate fields.

For the present family, a compact exact record is:
\begin{center}
\begin{tabularx}{\textwidth}{@{}p{0.22\textwidth}X@{}}
\toprule
Field&Content\\\midrule
Ambient system&$D\subseteq P$ and the quotient $q:P\to P/D$.\\
Parameter&The selector $A$, with its declared oracle or finite semantic description.\\
Admissible image&$q^{-1}(\Q q(u_A))$.\\
Concrete names&Reduced rationals paired with normalized finite-support vectors.\\
Operation&The finite cocycle law \eqref{w02:eq:grouplaw}.\\
Positive certificate&A root and its exact multiplication check.\\
Negative certificate&A prime coordinate obstructing the required root.\\
Global invariants&Selector modulo finite changes and least presentation degree.\\
Observation boundary&Unmarked finite quotients forget the admissible source image.\\\bottomrule
\end{tabularx}
\end{center}
Such a record does not solve arbitrary group-theoretic problems. It makes the semantics of this construction inspectable and prevents a machine from promoting a finite observation theorem into a source reconstruction theorem.

\section{Further questions with exact starting points}
The general correspondence of Section~\ref{w02:ch:purity} extends the ambient construction to higher-dimensional rational subspaces $W\le P/D$. Its finite quotient theorem is already complete. What remains is to classify those subspaces under the diagonal multipliers that induce group homomorphisms. The paired rank-one family has an exact answer, but the book does not claim that its binary signature classifies higher rank.

A second question concerns effective selection. For $G_A$, the normal-form operation and the paired root tests give a matching upper and lower bound. For a more general countable $W$, one must specify how its rational dependencies are presented and how lifts are computed. A list of candidate spanning vectors is not enough if their dependence relations are unavailable.

A third question concerns enriched observations. A coherent marked point restores the selector in the declared rank-one family. A useful general theorem would characterize which additional marks or admissibility predicates suffice for reconstruction in larger classes. Such a result must state whether its reconstruction is semantic, effective, or functorial.

We treat the arithmetic kernel, quotient lemmas, tail signature, and computability reduction separately. Appendix~\ref{w02:app:formal} explains the resulting interfaces. The oracle theorem has its own effective semantics, with native oracle programs, computable equality, and terminating searches in addition to the algebraic proofs.

\section{Conclusion}
The principal boundary is now concrete. There is a fixed ambient completion, presented by a computable inverse system, and a family of countable, residually finite groups densely realized inside it. Their finite-quotient systems are canonically identified, and restriction to $D$ naturally identifies their homomorphism sets into every finite target. Yet the groups have distinct algebraic types and require arbitrarily different computational information.

Realization is therefore not exhausted by compatibility. It includes the selection of admissible objects, the transport of their meaning, and an account of the information needed to evaluate them. The groups considered here give explicit constructions, exact classifications, and reproducible finite certificates.

\par\clearpage
\expandafter\xdef\csname KMbackstate02part\endcsname{\number\value{part}}
\expandafter\xdef\csname KMbackstate02chapter\endcsname{\number\value{chapter}}
\expandafter\xdef\csname KMbackstate02section\endcsname{\number\value{section}}
\expandafter\xdef\csname KMbackstate02subsection\endcsname{\number\value{subsection}}
\expandafter\xdef\csname KMbackstate02subsubsection\endcsname{\number\value{subsubsection}}
\expandafter\xdef\csname KMbackstate02equation\endcsname{\number\value{equation}}
\expandafter\xdef\csname KMbackstate02figure\endcsname{\number\value{figure}}
\expandafter\xdef\csname KMbackstate02table\endcsname{\number\value{table}}
\expandafter\xdef\csname KMbackstate02footnote\endcsname{\number\value{footnote}}
\expandafter\xdef\csname KMbackstate02tocdepth\endcsname{\number\value{tocdepth}}
\expandafter\xdef\csname KMbackstate02secnumdepth\endcsname{\number\value{secnumdepth}}
\expandafter\xdef\csname KMbackstate02theorem\endcsname{\number\value{theorem}}
\KMfinish
\KMstart{03}
\def\KMchap{3}\def\KMguide{kmpart1}\def\KMpart{I}\def\KMrunning{Sufficient resolution}\def\KMbridge{We now allow a sequence of operations between observations. To discard a coordinate safely, we must know that no such sequence will make it visible again. The \hyperlink{plate2}{\emph{Visual Supplement}} illustrates the effect of discarding a coordinate too soon.}
\def\chaptername{Chapter 3\space\textperiodcentered\space\S}
\KMarticle
\KMreset{definition}
\KMreset{example}
\KMreset{remark}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother

\definecolor{Navy}{gray}{0}
\colorlet{Teal}{KMteal}
\hypersetup{colorlinks=true,linkcolor=Navy,urlcolor=Teal,pdfauthor={Komorebi P.},
pdftitle={Sufficient Resolution: Exact Reduction, Hidden Memory, and Certified Reconstruction}}
\setlength{\parskip}{4.2pt}
\setlist{itemsep=2pt,topsep=3pt,leftmargin=1.7em}
\allowdisplaybreaks

\newtheorem{theorem}{Theorem}[section]
\theoremstyle{definition}\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\Ran}{\operatorname{Ran}}\newcommand{\dist}{\operatorname{dist}}
\newcommand{\End}{\operatorname{End}}\newcommand{\id}{\operatorname{id}}
\newcommand{\spanof}{\operatorname{span}}\newcommand{\cl}{\operatorname{cl}}
\newcommand{\RR}{\mathbb R}\newcommand{\QQ}{\mathbb Q}
\newcommand{\nn}[1]{\left\lVert #1\right\rVert}
\newcommand{\ip}[2]{\left\langle #1,#2\right\rangle}
\newcommand{\src}[1]{\par{\small\color{black}\textit{Formal source.} \path{#1}.}\par}

%
\makeatletter

\newcommand{\Opening}[1]{\begingroup\par\medskip\noindent{\normalfont\bfseries #1\par}\medskip}
\newcommand{\ReadingPath}[1]{\par\endgroup\Needspace{4\baselineskip}\medskip{\normalfont\small\scshape\color{black}Where to continue\par}{\small #1\par}\Needspace{5\baselineskip}\medskip\pdfbookmark[2]{Overview}{w03:overview}}

\newcommand{\KomorebiOpeningNote}[1]{\begin{warningbox}[title={Reading scope}]#1\end{warningbox}}
\AtBeginDocument{\renewcommand{\setminus}{\mathbin{\backslash}}}
\providecommand{\bm}[1]{#1}
\renewcommand{\bm}[1]{\symbf{#1}}
\pretocmd{\section}{\Needspace{8\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{6\baselineskip}}{}{}

\newcommand{\ReadingContents}{\begingroup\small\setstretch{1.0}\setlength{\parskip}{0pt}\tableofcontents\endgroup}
\AtBeginDocument{\color{ink}\frenchspacing\clubpenalty=10000\widowpenalty=10000}

\definecolor{accent}{gray}{0}
\definecolor{ink}{gray}{0}
\definecolor{muted}{gray}{0.2039}
\definecolor{light}{gray}{0.9529}
\providecommand{\KomorebiTitle}{Realization Calculus}
\providecommand{\KomorebiSubtitle}{}
\providecommand{\KomorebiSeries}{Sufficient Resolution}
\providecommand{\KomorebiKind}{Monograph edition}
\providecommand{\KomorebiEdition}{26 December 2026}
\providecommand{\KomorebiShortTitle}{Sufficient Resolution}
\providecommand{\KomorebiTitleSize}{33}
\providecommand{\KomorebiTitleLeading}{39}
\providecommand{\KomorebiProfile}{monograph}
\providecommand{\KomorebiOrientation}{portrait}
\newcommand{\KomorebiSetup}{}
\newcommand{\KomorebiCover}{}
\newenvironment{workednote}[3]{\renewcommand{\arraystretch}{1.17}\begin{tcolorbox}[monographpanel,unbreakable,colback=light!55!white,title={\pdfbookmark[#2]{#1}{w03:reading#3}#1}]}{\end{tcolorbox}}

\tcbset{monographpanel/.style={enhanced,breakable,sharp corners,boxrule=0pt,colback=white,colframe=white,coltext=black,coltitle=KMnavy,colbacktitle=white,borderline west={.6pt}{0pt}{KMrule},attach title to upper={.\enspace},fonttitle=\normalfont\scshape,left=6pt,right=0pt,top=0pt,bottom=0pt,before skip=6pt,after skip=6pt}}
\newtcolorbox{readerroadmap}[1][]{monographpanel,breakable=false,title={A route through this section},#1}%
\newtcolorbox{keyidea}[1][]{monographpanel,breakable=false,title={The central idea},#1}%
\newtcolorbox{interpretation}[1][]{monographpanel,breakable=false,colback=black!2,title={How to read the result},#1}%
\newtcolorbox{microexample}[1][]{monographpanel,breakable=false,title={A small example},#1}%
\newtcolorbox{hypothesisguide}[1][]{monographpanel,breakable=false,colback=white,title={Why the hypotheses matter},#1}%
\newtcolorbox{sectionrecap}[1][]{monographpanel,breakable=false,colback=white,title={What we have established},#1}%
\newtcolorbox{warningbox}[1][]{monographpanel,breakable=false,colback=black!2,title={Scope of the argument},#1}%
\makeatother
\renewcommand{\KomorebiTitle}{Sufficient Resolution}
\renewcommand{\KomorebiSubtitle}{Exact reduction, hidden memory, and certified reconstruction}
\renewcommand{\KomorebiSeries}{Research library}
\renewcommand{\KomorebiKind}{Traditional paper}
\renewcommand{\KomorebiEdition}{Standardized publication edition / 8 October 2026}
\renewcommand{\KomorebiShortTitle}{Sufficient Resolution}
\renewcommand{\KomorebiTitleSize}{33}
\renewcommand{\KomorebiTitleLeading}{39}
\renewcommand{\KomorebiProfile}{classical}
\renewcommand{\KomorebiOrientation}{portrait}
\KomorebiSetup

\title[Sufficient Resolution]{Sufficient Resolution: Exact reduction, hidden memory, and certified reconstruction}
\author{Komorebi P.}
\date{}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother
\makeatletter
\@ifundefined{color@ink}{}{\colorlet{ink}{black}}%
\@ifundefined{color@Ink}{}{\colorlet{Ink}{black}}%
\@ifundefined{color@Text}{}{\colorlet{Text}{black}}%
\@ifundefined{color@accent}{}{\colorlet{accent}{black}}%
\@ifundefined{color@Accent}{}{\colorlet{Accent}{black}}%
\@ifundefined{color@Navy}{}{\colorlet{Navy}{black}}%
\@ifundefined{color@Muted}{}{\colorlet{Muted}{black}}%
\@ifundefined{color@muted}{}{\colorlet{muted}{black}}%
\@ifundefined{color@MutedInk}{}{\colorlet{MutedInk}{black}}%
\@ifundefined{color@bodyink}{}{\colorlet{bodyink}{black}}%
\@ifundefined{color@bodyInk}{}{\colorlet{bodyInk}{black}}%
\@ifundefined{color@RCInk}{}{\colorlet{RCInk}{black}}%
\@ifundefined{color@RCPlum}{}{\colorlet{RCPlum}{black}}%
\@ifundefined{color@RCMulberry}{}{\colorlet{RCMulberry}{black}}%
\@ifundefined{color@TextInk}{}{\colorlet{TextInk}{black}}%
\@ifundefined{color@DeepBlue}{}{\colorlet{DeepBlue}{black}}%
\@ifundefined{color@PaperInk}{}{\colorlet{PaperInk}{black}}%
\@ifundefined{color@inkblack}{}{\colorlet{inkblack}{black}}%
\@ifundefined{color@Blue}{}{\colorlet{Blue}{black}}%
\@ifundefined{color@Teal}{}{\colorlet{Teal}{black}}%
\@ifundefined{color@Primary}{}{\colorlet{Primary}{black}}%
\@ifundefined{color@inktext}{}{\colorlet{inktext}{black}}%
\@ifundefined{color@Dark}{}{\colorlet{Dark}{black}}%
\@ifundefined{color@heading}{}{\colorlet{heading}{black}}%
\@ifundefined{color@textink}{}{\colorlet{textink}{black}}%
\@ifundefined{color@Ocean}{}{\colorlet{Ocean}{black}}%
\@ifundefined{color@BookInk}{}{\colorlet{BookInk}{black}}%
\@ifundefined{color@ColorText}{}{\colorlet{ColorText}{black}}%

\ifdefined\tcbset
\tcbset{monographpanel/.style={enhanced,breakable,sharp corners,boxrule=0pt,colback=white,colframe=white,coltext=black,coltitle=KMnavy,colbacktitle=white,borderline west={.6pt}{0pt}{KMrule},attach title to upper={.\enspace},fonttitle=\normalfont\scshape,left=6pt,right=0pt,top=0pt,bottom=0pt,before skip=6pt,after skip=6pt}}
\fi

\ifdefined\hypersetup\hypersetup{hidelinks,colorlinks=false,linkcolor=black,citecolor=black,urlcolor=black}\fi

\makeatother

\KMbegin
\KMflexfloats
\hypertarget{work03}{}\label{work03}\pdfbookmark[1]{03. Sufficient Resolution — Exact reduction, hidden memory, and certified reconstruction}{workmark03}

\hypersetup{pageanchor=true}

\maketitle
\pdfbookmark[2]{A first calculation}{w03:firstexample}
%
%
\Opening{When does a forgotten coordinate return?}
Keep the first coordinate of a pair. When we reconstruct the pair, we put zero in the second position. Write \(C(x,y)=x\) for the observation and \(R(x)=(x,0)\) for the reconstruction. The operation \(T(x,y)=(y,x)\) exchanges the coordinates.

Start with \(x=1\). Apply the exchange twice. What do we see if we discard the second coordinate halfway through?

\begin{center}
\begin{tikzpicture}[x=3.6cm,y=1cm,cell/.style={fill=light,minimum width=19mm,minimum height=8mm},arr/.style={-{Stealth[length=2mm]},draw=accent,line width=.7pt}]
\node[cell] (a) at (0,0) {\((1,0)\)};
\node[cell] (b) at (1,0) {\((0,1)\)};
\node[cell] (c) at (2,0) {\((1,0)\)};
\node[cell] (d) at (1,-2) {\((0,0)\)};
\node[cell] (e) at (2,-2) {\((0,0)\)};
\foreach \u/\v in {a/b,b/c,d/e}{\draw[arr] (\u)--node[above] {\(T\)} (\v);}
\draw[arr] (b)--node[right] {\(RC\)} (d);
\node[text=muted,anchor=west,font=\sffamily\small] at (2.34,0) {See \(1\)};
\node[text=muted,anchor=west,font=\sffamily\small] at (2.34,-2) {See \(0\)};
\end{tikzpicture}
\end{center}

At the midpoint both \((0,1)\) and \((0,0)\) give the observation \(0\). One more operation distinguishes them. In the notation of Theorem~\ref{w03:SR-02}, the compressed operation \(\Phi(T)=CTR\) is zero. Since \(T^2=I\), we obtain
\[
 \Phi(T^2)-\Phi(T)^2=I-0=I.
\]

\begin{keyidea}[title={The missing term}]
Put \(Q=I-RC\). The term \(CTQTR\) tracks what the first observation discards. The first exchange sends the entire input into that hidden coordinate. The next exchange brings it all back.
\end{keyidea}
\subsection*{Change the permitted operation}
Now allow only repeated applications of \(D(x,y)=(2x,3y)\). After \(m\) steps the observation is \(2^m x\), independent of \(y\). The same compression is sufficient for these futures. The distinction between our two midpoint states matters precisely when we allow an operation that can return the hidden difference to view.
\ReadingPath{Theorem~\ref{w03:SR-04} identifies the distinctions that remain invisible under every permitted continuation. Theorem~\ref{w03:SR-09} gives a finite test under its dimension assumptions. Theorem~\ref{w03:SR-64} shows what a calibration can miss.}
\KomorebiOpeningNote{\textbf{Sources.} The standalone edition of \emph{Sufficient Resolution} includes a visual guide. Its archive contains the editable manuscript, source files, Python implementations, example data, and verification records.\par
\medskip
\textbf{Scope.} Exact linear representation and behavioral reduction;
bounded discrete and continuous dynamics; real Hilbert reconstruction and
regularization; certified discrepancy rules; and calibration-based operator
allowances. Truth allowances and feasibility assumptions are stated explicitly.}

\hypersetup{pageanchor=false}

\hypersetup{pageanchor=true}

\begin{abstract}
A representation is sufficient relative to an observation and a family of
permitted continuations. This chapter develops that principle through exact
analysis and synthesis, hidden-return defects, behavioral quotients, finite
certificates, quantitative approximation, and certified inverse problems.
Split compression fails to preserve composition by an explicit hidden excursion;
for finite-dimensional hidden state, finitely many feedback moments decide
all-depth closure. Behavioral reduction retains precisely the distinctions that
some permitted future observation can detect. In real Hilbert settings,
compatibility, realizability, and source identifiability produce separate
obstructions and conditioning requirements. Canonical reconstruction,
Tikhonov regularization, discrepancy selection, inexact solves, changing
operators, and redundant calibration frames are assembled into a common chain
of contracts. Classical linear algebra and analysis provide the foundations.
The contribution of the assembled calculus is the explicit relation between
these contracts, their reusable certificates, and their sharp boundaries.
We bring together sixteen stages of the argument. The rational computations illustrate finite instances.

\end{abstract}
\par\Needspace{5\baselineskip}\ReadingContents\par

\section{The problem and its mathematical contracts}

Sufficiency depends on what a representation must support. A compression that
preserves today's observation can lose a distinction needed after a later
operation. A coordinate enlargement can be redundant yet exact. A compatible
local datum can still fail to have a global source. A small fitting residual
can coexist with large source error. These are distinct phenomena with
different mathematical witnesses.

We pursue two related questions. The first is the reduction of known
linear dynamics relative to declared observations. The second is the
reconstruction of a source from bounded linear data with explicit error
allowances. The first yields an exact semantic state quotient. The second yields
metric reconstruction and stability contracts. Our results do
not yet identify every behaviorally minimal state with a stably recoverable
target in an inverse problem. That bridge is an open extension, stated in the
final section.

\subsection{Conventions and domains}
Operator multiplication applies the right factor first: $STx=S(Tx)$.
A word $w=[i_1,\ldots,i_n]$ is chronological, so
$T_w=T_{i_n}\cdots T_{i_1}$; $T_\varnothing=I$. Concatenating $u$ then $v$
gives $T_{u\mathbin{+\!+}v}=T_vT_u$. Empty sums are zero and empty products are one.
All equalities of operators are equalities on the entire stated domain.

The exact redundant-coordinate theory works for modules over a semiring.
Subtraction and compression defects use modules over a commutative ring.
Dimension and annihilating-polynomial arguments use a field. Norm estimates
use bounded linear maps on normed spaces. Continuous flow results use bounded,
time-independent real generators on Banach spaces. Reconstruction and
regularization use real Hilbert spaces unless a weaker projection hypothesis
is printed explicitly. These changes of domain are part of the contracts.

For a subspace $L$ admitting orthogonal projection, $P_L$ denotes that actual
projection. On a Hilbert space, closed subspaces admit it. The notation
$\dist(v,L)=\inf_{\ell\in L}\nn{v-\ell}$ always refers to the given subspace.
We denote its closure by $\cl L$.

\subsection{Reading the result numbers}
We group the results under the identifiers SR-01 through SR-64. We give each group's hypotheses and proof here. We draw on Cayley--Hamilton, orthogonal projection, the open mapping theorem, Lax--Milgram and the intermediate value theorem~\cite{w04:mathlib2020}. The \hyperlink{kmformal}{guide to the formal proofs} explains how these arguments correspond to the source statements.

\section{Exact coordinates, compression, and behavioral state}

The first contract supplies two maps rather than identifying a coordinate
space with the object by convention. Let $a_X:X\to V_X$ and $s_X:V_X\to X$
be linear with $s_Xa_X=I_X$. The ambient space $V_X$ may have redundant
coordinates. Define $E_X=a_Xs_X$. For another such resolution of $Y$, put
\[
\mathcal K(T)=a_YTs_X,\qquad \mathcal D(K)=s_YKa_X.
\]
We call a proposed coordinate operator compatible when $E_YKE_X=K$.

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Semiring modules; supplied linear analysis/\allowbreak synthesis pairs with $s_X a_X=I$ and $s_Y a_Y=I$.}\par

\begin{theorem}[SR-01\quad Exact redundant representation]\label{w03:SR-01}

$E_X^2=E_X$, and $E_Xv=v$ exactly when $v\in\Ran a_X$. Moreover
\[
\mathcal D\mathcal K(T)=T,\qquad
\mathcal K\mathcal D(K)=E_YKE_X.
\]
Consequently a compatible $K$ is the encoding of a unique map $T:X\to Y$.
Encoding preserves composition. Its identity on resolved coordinates is $E_X$.

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-01 / Exact redundant representation}
\begin{proof}

The splitting gives $E_X^2=a_X(s_Xa_X)s_X=a_Xs_X$. If $E_Xv=v$, then
$v=a_X(s_Xv)$; conversely $E_Xa_Xx=a_Xx$. Substituting the definitions yields
\[
s_Y(a_YTs_X)a_X=T,\qquad
a_Y(s_YKa_X)s_X=E_YKE_X.
\]
For compatible $K$, take $T=\mathcal D(K)$. If another $T'$ encodes to $K$,
decoding proves $T'=\mathcal D(K)$. Finally, an intermediate resolution of $Y$
has $s_Ya_Y=I_Y$, so
$\mathcal K(S)\mathcal K(T)=a_ZS(s_Ya_Y)Ts_X=a_ZSTs_X$.
Encoding $I_X$ gives $a_Xs_X=E_X$, which acts as identity on compatible kernels.
No inverse on all of $V_X$ has been assumed.
\end{proof}

\begin{example}[Redundant coordinates]
For $X=\RR$ and $V_X=\RR^2$, take $a(x)=(x,x)$ and
$s(u,v)=(u+v)/2$. Then $E(u,v)=((u+v)/2,(u+v)/2)$.
The encoded scalar transformation $x\mapsto cx$ has matrix
$\frac c2\bigl(\begin{smallmatrix}1&1\\1&1\end{smallmatrix}\bigr)$.
Its redundant coordinate identity is $E$, while the ambient identity matrix
also acts on an unrealizable anti-diagonal sector. The distinction is exact.
\end{example}

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Commutative-ring modules; linear $C:X\to Z$, $R:Z\to X$ with $CR=I_Z$; arbitrary endomorphisms $S,T,U$ of $X$.}\par

\begin{theorem}[SR-02\quad Hidden-return defect and coherence]\label{w03:SR-02}

Set $P=RC$, $Q=I-P$, $\Phi(T)=CTR$, and
$\Delta(S,T)=\Phi(ST)-\Phi(S)\Phi(T)$. Then
\[
\Delta(S,T)=CSQTR,
\]
and associativity gives
\[
\Delta(S,T)\Phi(U)+\Delta(ST,U)
=\Phi(S)\Delta(T,U)+\Delta(S,TU).
\]
For two successive split compressions,
\[
\Delta_{21}(S,T)=\Phi_2(\Delta_1(S,T))
+\Delta_2(\Phi_1(S),\Phi_1(T)).
\]

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-02 / Hidden-return defect and coherence}
\begin{proof}

Insert $I=P+Q$ between $S$ and $T$:
$CSTR=CS(P+Q)TR=(CSR)(CTR)+CSQTR$. This proves the factorization.
Expanding either side of the coherence identity cancels the terms
$\Phi(S)\Phi(T)\Phi(U)$ and leaves
$\Phi(STU)-\Phi(S)\Phi(TU)$ together with the same compensating term.
For the two-stage formula, add and subtract
$\Phi_2(\Phi_1(S)\Phi_1(T))$ in the composite defect. Linearity of $\Phi_2$
identifies the first difference with $\Phi_2(\Delta_1(S,T))$; the second is
the second-stage defect. Thus a later representation transports the earlier
error and can introduce another one. It does not remove the first term by definition.
\end{proof}

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Commutative-ring modules and a linear presentation $G\xrightarrow{A}V\xrightarrow{\delta}W$ with $\delta A=0$; a compatible vector $v\in\ker\delta$.}\par

\begin{theorem}[SR-03\quad Actual globalization obstruction]\label{w03:SR-03}

For $\delta A=0$, define $K=\ker\delta$, $R=\Ran A\subseteq K$, and
$\mathcal H=K/R$. A compatible $v$ has class zero exactly when $v=Ag$
for some $g$. All classes vanish exactly when $R=K$. If $A$ is injective,
a zero class has a unique source.

Commuting presentation maps $LA=A'F$ and $\delta'L=M\delta$ induce a map
$\overline L:\mathcal H\to\mathcal H'$ by $[v]\mapsto[Lv]$.
These maps compose and preserve zero classes. Reflection of zero follows
when $\overline L$ is injective.

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-03 / Actual globalization obstruction}
\begin{proof}

The chain condition puts the actual range of $A$ inside $K$. The zero class
criterion for a quotient is membership in the submodule divided out, giving
$[v]=0\iff v\in R\iff\exists g,Ag=v$. Every compatible class is zero exactly
when $K\subseteq R$; the reverse inclusion is already known. Injectivity of
$A$ gives uniqueness of any preimage.

For transport, if $v\in K$, then $\delta'Lv=M\delta v=0$.
If $v=Ag$, then $Lv=A'Fg$ lies in $R'$. Hence $L$ descends to the actual
quotients. Evaluating on representatives proves the composition law.
A linear map sends zero to zero. If its induced quotient map is injective,
$\overline L[v]=0=\overline L[0]$ implies $[v]=0$.
The commuting squares alone provide no such injectivity and do not assert
that either obstruction quotient vanishes.
\end{proof}

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Commutative-ring modules; a linear observation $O:X\to Y$ and an arbitrary family of allowed endomorphisms $T_i:X\to X$; every finite chronological word is included.}\par

\begin{theorem}[SR-04\quad The all-future invisible quotient]\label{w03:SR-04}

Let $N=\bigcap_w\ker(OT_w)$. It is the largest submodule contained in
$\ker O$ and invariant under every $T_i$. The operations and observation
descend to $X/N$, preserving every future observation. In particular,
\[
[x]=[y]\iff OT_wx=OT_wy\quad\text{for every finite word }w.
\]
If $q:X\to Z$ satisfies $qT_i=U_iq$ and $Vq=O$, then $\ker q\subseteq N$.

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-04 / The all-future invisible quotient}
\begin{proof}

An intersection of kernels is a submodule. If $x\in N$, then
$OT_wT_ix=OT_{i::w}x=0$, so $T_ix\in N$. If an invariant submodule
$L\subseteq\ker O$ contains $x$, induction on word length gives $T_wx\in L$;
therefore $x\in N$. This establishes maximality.

Invariance defines quotient operations $[x]\mapsto[T_ix]$; containment in
$\ker O$ defines $[x]\mapsto Ox$. Induction gives their all-word fidelity.
Equality $[x]=[y]$ means $x-y\in N$, which is precisely equality of the
displayed observations by linearity. In an exact competing model, induction
gives $qT_w=U_wq$ and hence $OT_w=VU_wq$. If $qx=0$, every future observation
of $x$ is zero. Thus a competing model can retain extra distinctions, but
cannot erase any distinction visible to the specified future task.
\end{proof}

\section{Discrete hidden memory and finite closure}

Let $V$ be visible state and $H$ hidden state. Over a commutative ring, specify
four maps and form the actual full dynamics
\[
T(y,z)=(Ay+Bz,Gy+Dz).
\]
Put $C(y,z)=y$, $Ry=(y,0)$, $E_n=CT^nR$, and $M_k=BD^kG$.
The return $M_k$ contains entry into $H$, $k$ hidden transitions, and return
to $V$. Its first effect occurs after $k+2$ full transitions.

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Commutative-ring modules; actual powers of $T(y,z)=(Ay+Bz,Gy+Dz)$; arbitrary initial $y_0,z_0$.}\par

\begin{theorem}[SR-05\quad Exact hidden elimination]\label{w03:SR-05}

For the trajectory $(y_n,z_n)=T^n(y_0,z_0)$,
\[
z_n=D^nz_0+\sum_{j=0}^{n-1}D^{n-1-j}Gy_j,
\]
and
\[
y_{n+1}=Ay_n+BD^nz_0+\sum_{j=0}^{n-1}M_{n-1-j}y_j.
\]
Prepared evolution ($z_0=0$) satisfies
$E_0=I$, $E_1=A$, and
\[
E_{n+1}=AE_n+\sum_{j=0}^{n-1}M_{n-1-j}E_j.
\]

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-05 / Exact hidden elimination}
\begin{proof}

At $n=0$, the first formula is $z_0=z_0$ with an empty sum. If it holds at
$n$, the actual recurrence $z_{n+1}=Gy_n+Dz_n$ gives the same formula at
$n+1$ after distributing $D$ and appending the newest forcing term.
Substituting this expression into $y_{n+1}=Ay_n+Bz_n$ proves the visible
memory equation. For a prepared input $y_0$, each $y_j$ equals $E_jy_0$.
The pointwise memory equation is therefore an operator identity because it
holds for every $y_0$. The equations are derived from powers of $T$; the
trajectory recurrence is not an extra certificate assumption.
\end{proof}

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Same block dynamics; no finite-dimensional or orthogonality assumption.}\par

\begin{theorem}[SR-06\quad Prepared closure and the first return]\label{w03:SR-06}

The following conditions are equivalent:
\[
E_n=A^n\ (\forall n),\qquad M_k=0\ (\forall k),\qquad
E_{m+n}=E_mE_n\ (\forall m,n).
\]
More precisely,
\[
E_n=A^n\ (n\le N+1)\iff M_k=0\ (k<N).
\]
If $M_j=0$ for $j<k$, then $E_{k+2}-A^{k+2}=M_k$.
Closure for every initial hidden state is equivalent to $B=0$.

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-06 / Prepared closure and the first return}
\begin{proof}

If all memory maps vanish, the recurrence in SR-05 reduces to
$E_{n+1}=AE_n$, proving $E_n=A^n$ by induction. Conversely, suppose exact
powers hold. Induct on $k$. In the recurrence for $E_{k+2}$, every term
except $M_kE_0$ involves a previously vanishing memory map. Thus
$E_{k+2}=AE_{k+1}+M_k$, forcing $M_k=0$.
The same induction restricted to $k<N$ proves the finite-prefix equivalence
and, before setting the last term to zero, the first-return identity.

Exact powers imply the semigroup law. The law conversely gives
$E_{n+1}=E_nE_1=E_nA$, so it implies exact powers. For arbitrary hidden
initialization, evaluating closure at $n=1$, $y_0=0$ gives $Bz_0=0$ for
every $z_0$, hence $B=0$. That condition also suffices directly from the
visible recurrence. Vanishing $BD^kG$ imposes a weaker prepared-state requirement.
\end{proof}

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Field modules; supplied monic annihilating polynomial $p(D)=0$, or finite-dimensional hidden $H$ with $d=\dim H$.}\par

\begin{theorem}[SR-07\quad Finite all-depth closure certificate]\label{w03:SR-07}

If a monic polynomial $p$ annihilates $D$, vanishing of $M_k$ for
$k<\deg p$ implies vanishing for all $k$. If $\dim H=d<\infty$, then
\[
E_n=A^n\ (\forall n)
\iff M_k=0\ (0\le k<d)
\iff E_n=A^n\ (0\le n\le d+1).
\]
The visible space need not be finite-dimensional. The case $d=0$ is included.

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-07 / Finite all-depth closure certificate}
\begin{proof}

Divide $X^n$ by the monic $p$ to obtain a remainder $q_n$ of degree below
$\deg p$. Evaluation at $D$ gives $D^n=q_n(D)$ because $p(D)=0$.
Writing $q_n(D)$ as a finite linear combination of the powers $D^k$ below
$\deg p$ shows $BD^nG=0$. For finite-dimensional $H$, Cayley--Hamilton
provides the monic characteristic polynomial of $D$ with degree $d$.
SR-06 then yields both displayed equivalences. In dimension zero,
all maps through $H$ vanish and the empty list of memory tests is sufficient.
If exact closure fails, the contrapositive gives a nonzero memory map with
index below $d$. These tests concern complete linear maps, not sampled state
vectors or approximate floating-point agreement.
\end{proof}

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Commutative-ring split $C,R$ with $CR=I$; hidden $H=\ker C$; finite-$H$ corollary over a field.}\par

\begin{theorem}[SR-08\quad Canonical hidden state of a split compression]\label{w03:SR-08}

For $C:X\to Z$, $R:Z\to X$, $CR=I$, let $Q=I-RC$ and $H=\ker C$.
The maps
\[
x\longmapsto(Cx,Qx),\qquad (y,z)\longmapsto Ry+z
\]
are inverse linear maps between $X$ and $Z\times H$.
An endomorphism $T$ is conjugate to block dynamics with
\[
A=CTR,\quad B=CT\iota_H,\quad G=QTR,\quad D=QT\iota_H.
\]
Their prepared maps equal $CT^nR$. Hence exact compressed powers are
equivalent to zero canonical memory. If $\dim\ker C=d$, complete compressed
map tests through $d+1$ decide all depths.

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-08 / Canonical hidden state of a split compression}
\begin{proof}

$CQ=C-CRC=0$, so $Qx$ belongs to $H$. Synthesis after analysis gives
$RCx+Qx=x$. Conversely, for $z\in\ker C$, one has $C(Ry+z)=y$ and
$Q(Ry+z)=z$, using $QR=0$ and $Qz=z$. Conjugating $T$ by these inverse maps
gives the four displayed blocks; in the hidden blocks, $Q$ supplies the
required codomain. Induction transports powers under conjugacy.
The lift of $y$ is $(y,0)$ in these coordinates, so the prepared visible
map is precisely $CT^nR$. Apply SR-06 and SR-07. The construction uses the
actual discarded subspace and imposes no orthogonality on the chosen splitting.
\end{proof}

\begin{example}[Delayed return and disconnected return]\label{w03:ex:cycle}
On $\QQ^3$, set $T(y,z_1,z_2)=(z_1,z_2,y)$ and retain $y$.
Then $A=0$, $M_0=0$, $M_1=I$, and $E_1=E_2=0$ while $E_3=I$.
Two shallow exact checks cannot certify all depths without the dimension budget.
For another system, let $A=D=I$, $B(z_1,z_2)=z_1$, and $G(y)=(0,y)$.
Both couplings are nonzero but every $BD^kG$ vanishes. Prepared closure is exact,
while an arbitrary hidden initial first coordinate affects the next visible state.
\end{example}

\section{Finite behavioral models and minimality}

Now work over a field and, for dimension statements, assume $\dim X<\infty$.
The allowed operations need not commute. Define
\[
N_r=\bigcap_{|w|\le r}\ker(OT_w),\qquad k=\dim\ker O.
\]
A finite horizon means bounded word length. It gives a finite enumeration of
constraints only when the operation alphabet is finite.

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Finite-dimensional $X$ over a field; arbitrary alphabet; all bounded-length words including empty word.}\par

\begin{theorem}[SR-09\quad Exact horizon and plateau certificate]\label{w03:SR-09}

$N_0=\ker O$ and
\[
N_{r+1}=\ker O\cap\bigcap_i T_i^{-1}N_r\subseteq N_r.
\]
One plateau $N_{r+1}=N_r$ implies $N_r=N$. In all cases $N_k=N$.
Thus equality of future observations through word length $k$ is equivalent
to equality for every finite word.

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-09 / Exact horizon and plateau certificate}
\begin{proof}

The empty word enforces $Ox=0$. A nonempty word $i::w$ of length at most
$r+1$ enforces $OT_wT_ix=0$, yielding the recursion. At a plateau, that
recursion shows $N_r$ is invariant under every $T_i$ and lies in $\ker O$.
By SR-04, $N_r\subseteq N$, while $N\subseteq N_r$ always holds.

Before reaching $N$, each successive inclusion must be strict, since an
equality would already certify the final subspace. Every strict inclusion
reduces dimension by at least one. Starting from dimension $k$ allows at
most $k$ such reductions; if $N_k$ has dimension zero it is already $N$,
and otherwise an earlier plateau has occurred. Applying the kernel identity
to $x-y$ proves the all-future comparison. No word-order commutativity is used.
\end{proof}

%
\begin{workednote}{When can we stop looking ahead?}{2}{1}
Observe \(O(x,y,z,w)=x\) and allow the single operation \(T(x,y,z,w)=(y,z,0,w)\). The first three readings are \(x,y,z\). Every later reading is zero. Starting with the empty word, the spaces invisible through each horizon are
\[
 \underbrace{\langle e_2,e_3,e_4\rangle}_{N_0}
 \supsetneq \underbrace{\langle e_3,e_4\rangle}_{N_1}
 \supsetneq \underbrace{\langle e_4\rangle}_{N_2}
 =\underbrace{\langle e_4\rangle}_{N_3}.
\]
At depth one we could still miss \(e_3\). Checking depth three certifies the plateau at depth two by Theorem~\ref{w03:SR-09}. The fourth coordinate persists forever, yet no allowed observation can see it.
\end{workednote}

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Finite-dimensional $X$ over a field; exact linear competitor $q$ with $qT_i=U_iq$ and $Vq=O$; finite $Z$ only for final ambient comparison.}\par

\begin{theorem}[SR-10\quad Minimum exact state dimension]\label{w03:SR-10}

The model $X/N$ is observable. Every exact competitor induces a unique
surjection $\Ran q\to X/N$, taking $qx$ to $[x]$. Therefore
\[
\dim(X/N)\le\dim\Ran q,
\]
with equality exactly when $\ker q=N$. In that case
$\Ran q\cong X/N$. If $Z$ is finite-dimensional, also
$\dim\Ran q\le\dim Z$. Surjectivity of $q$ onto $Z$ is not required.

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-10 / Minimum exact state dimension}
\begin{proof}

If $qx=qy$, SR-04 gives $x-y\in N$, so $qx\mapsto[x]$ is well-defined.
It is linear and surjective because every class has a representative $x$.
Its values on the actual range force uniqueness.
Rank-nullity gives $\dim\Ran q=\dim X-\dim\ker q$ and
$\dim(X/N)=\dim X-\dim N$. Since $\ker q\subseteq N$, this proves the
inequality. Equality of dimensions forces equality of the nested finite-dimensional
subspaces; conversely their equality makes the comparison injective and hence
an equivalence. In the quotient model, an invisible class $[x]$ has every
$OT_wx=0$, so $x\in N$ and $[x]=0$. This establishes observability.
Unused coordinates in $Z$ do not change the reachable-image comparison.
\end{proof}

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Finite-dimensional $X$ over a field; finite operation alphabet; $k=\dim\ker O$; target $Y$ can be infinite-dimensional.}\par

\begin{theorem}[SR-11\quad Realizable finite observation tables]\label{w03:SR-11}

Let $H_kx=(OT_wx)_{|w|\le k}$ and $Z_k=\Ran H_k$. Then
$\ker H_k=N$ and $X/N\cong Z_k$. The formulas
\[
U_i(H_kx)=H_kT_ix,\qquad V(H_kx)=Ox
\]
define actual linear maps on $Z_k$ and preserve every finite future word.
This model has minimum exact dimension.

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-11 / Realizable finite observation tables}
\begin{proof}

The recursively enumerated words are exactly those of length at most $k$.
SR-09 identifies the kernel of their combined observation map with $N$.
The first isomorphism theorem gives $X/N\cong\Ran H_k$. If $H_kx=H_ky$,
then $x-y\in N$; its invariance gives $H_kT_ix=H_kT_iy$, and
$N\subseteq\ker O$ gives $Ox=Oy$. Hence the displayed operations and readout
are well-defined on realizable tables. Induction proves
$U_wH_kx=H_kT_wx$ and $VU_wH_kx=OT_wx$ for words of any length.
Apply SR-10 to get minimality. An arbitrary table in the ambient coordinate
product need not be realizable and is not part of this constructed state space.
\end{proof}

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Field modules, not necessarily finite-dimensional; finite operation alphabet and finite horizon observation map $H_r$; actual maps $q=F H_r$, $qT_i=U_iq$, $Vq=O$.}\par

\begin{theorem}[SR-12\quad Finite minimality certificate]\label{w03:SR-12}

For a finite operation alphabet, suppose a proposed representation satisfies
\[
q=F H_r,\qquad qT_i=U_iq,\qquad Vq=O.
\]
Then $\ker q=N$, regardless of whether $r$ reaches the a priori horizon.
If $q$ is surjective, it gives an equivalence $Z\cong X/N$ preserving
the observation and intertwining every operation. Without surjectivity,
the equivalence applies to $\Ran q$.

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-12 / Finite minimality certificate}
\begin{proof}

If $x\in N$, then every coordinate of $H_rx$ is zero, so $qx=FH_rx=0$.
This gives $N\subseteq\ker q$. Exact intertwining and output give the reverse
inclusion by SR-04. The equality makes $qx\mapsto[x]$ injective on the range
and surjective onto the quotient. Its inverse is the corresponding quotient
map induced by $q$. Evaluating both sides on $qx$ proves that the equivalence
intertwines $U_i$ with the quotient operations and preserves the readout.
The certificate has two roles: generation by observations prevents retention
of invisible distinctions, while exact dynamics and output prevent loss of
future-visible distinctions. Finite dimension is needed to guarantee that
such a certificate can be found at a bounded depth, not for its soundness.
\end{proof}

\begin{example}[A noncommuting minimal model]
On $\QQ^3$, let $O(x,y,h)=x$,
$T_A(x,y,h)=(y,0,h)$, and $T_B(x,y,h)=(0,x,h)$.
The two operations do not commute: on $(1,0,0)$ their two compositions
give $(1,0,0)$ and $(0,0,0)$. The map $q(x,y,h)=(x,y)$ is generated by
$O$ and $OT_A$, intertwines both operations, and factors $O$.
It therefore has a depth-one certificate. The hidden coordinate $h$ is
invisible to every future word, and the minimum exact state dimension is two.
The current observation alone has dimension one and misses the distinction
between $(0,1,0)$ and zero, which one application of $T_A$ reveals.
\end{example}

\section{Quantitative discrete sufficiency}

Let $q:X\to Z$ be a proposed representation, with true operations $T_i$,
reduced operations $U_i$, and readouts $O:X\to Y$, $V:Z\to Y$.
Define the step and word defects
\[
\delta_i=qT_i-U_iq,\qquad E_w=qT_w-U_wq.
\]
Algebraic identities require only the stated commutative-ring structure.
Quantitative estimates below use continuous linear maps over a nontrivially
normed field and their whole-map operator norms.

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Commutative-ring modules; arbitrary chronological words and linear operations/\allowbreak representation/\allowbreak readouts.}\par

\begin{theorem}[SR-13\quad Exact word-defect transport]\label{w03:SR-13}

One has $E_\varnothing=0$,
\[
E_{i::w}=E_wT_i+U_w\delta_i,\qquad
E_{u\mathbin{+\!+}v}=E_vT_u+U_vE_u.
\]
For $w=[i_1,\ldots,i_n]$ this yields
\[
E_w=\sum_{j=1}^n
U_{[i_{j+1},\ldots,i_n]}\delta_{i_j}T_{[i_1,\ldots,i_{j-1}]}.
\]
The output defect is $(O-Vq)T_w+VE_w$.

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-13 / Exact word-defect transport}
\begin{proof}

The recursive identity follows by adding and subtracting $U_wqT_i$ in
$qT_wT_i-U_wU_iq$. For concatenation, add and subtract $U_vqT_u$;
chronological order gives $T_{u\mathbin{+\!+}v}=T_vT_u$ and the analogous
identity for $U$. Inducting on the word expands one term per letter:
each step defect is transported by its true prefix and reduced suffix.
The empty word contributes no terms. Finally
$OT_w-VU_wq=(O-Vq)T_w+V(qT_w-U_wq)$.
Neither output mismatch nor accumulated dynamics mismatch is discarded.
\end{proof}

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Normed spaces over nontrivially normed field; bounded maps; nonnegative letter bounds $a_i,b_i,\epsilon_i$ and $\eta\ge\nn{O-Vq}$.}\par

\begin{theorem}[SR-14\quad Heterogeneous operator budgets]\label{w03:SR-14}

Suppose $\nn{T_i}\le a_i$, $\nn{U_i}\le b_i$, $\nn{\delta_i}\le\epsilon_i$.
Let $A_w,B_w$ be the products of the respective letter bounds and define
\[
D_\varnothing=0,\qquad D_{i::w}=D_wa_i+B_w\epsilon_i.
\]
Then $\nn{T_w}\le A_w$, $\nn{U_w}\le B_w$, $\nn{E_w}\le D_w$, and
\[
D_{u\mathbin{+\!+}v}=D_vA_u+B_vD_u.
\]
If $\nn{O-Vq}\le\eta$, then
\[
\nn{OT_w-VU_wq}\le\eta A_w+\nn V D_w.
\]
For arbitrary initial $x\in X$, $z\in Z$,
$\nn{qT_wx-U_wz}\le D_w\nn x+B_w\nn{qx-z}$.

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-14 / Heterogeneous operator budgets}
\begin{proof}

Induction and submultiplicativity bound the two word operators by the
products. Apply the triangle inequality and submultiplicativity to the
first identity in SR-13 to obtain exactly the recursion for $D_w$.
Induction on $u$ proves the displayed scalar concatenation identity; it
tracks the same algebra as the exact defect identity, with nonnegative
factors preventing an inequality reversal. The output bound follows from
its exact decomposition in SR-13. For initialization, write
$qT_wx-U_wz=E_wx+U_w(qx-z)$ and bound both terms. These are operator budgets;
agreement on a finite set of sample vectors does not supply them.
\end{proof}

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Uniform nonnegative whole-map bounds $a,b,\epsilon$; all finite words with length $n$; $\eta$ bound on output mismatch.}\par

\begin{theorem}[SR-15\quad Two-rate response and equal-rate limit]\label{w03:SR-15}

For $H_0(a,b)=0$ and
$H_{n+1}(a,b)=aH_n(a,b)+b^n$,
\[
H_n(a,b)=\sum_{j=0}^{n-1}a^jb^{n-1-j},\qquad
(a-b)H_n=a^n-b^n.
\]
If $a\ne b$, $H_n=(a^n-b^n)/(a-b)$; for equal rates,
$H_{n+1}(a,a)=(n+1)a^n$. Uniform step bounds give
\[
\nn{E_w}\le\epsilon H_n(a,b),\qquad
\nn{OT_w-VU_wq}\le\eta a^n+\nn V\epsilon H_n(a,b).
\]

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-15 / Two-rate response and equal-rate limit}
\begin{proof}

Induction proves the finite-sum formula: multiplying the old sum by $a$
and adjoining $b^n$ generates every term of the new sum. Multiplication
by $a-b$ telescopes, leaving $a^n-b^n$. Division is used only when the
rates are distinct. If they coincide, all $n+1$ terms of $H_{n+1}$ equal
$a^n$, including the zero-rate boundary with the usual $a^0=1$.
For uniform bounds, the heterogeneous budget becomes
$D_{i::w}=aD_w+b^{|w|}\epsilon$, so induction gives
$D_w=\epsilon H_{|w|}(a,b)$. Apply SR-14. The empty word has zero dynamics
defect and is handled by $H_0=0$, with no negative exponent required.
\end{proof}

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Bounded maps on the normed spaces of SR-14; $\nn{T_i}\le1$ for every true operation; $\nn{U_i}\le1$ in the nonexpansive case or a common $0\le b<1$ with $\nn{U_i}\le b$ in the contractive case; $\nn{qT_i-U_iq}\le\epsilon$ and $\nn{O-Vq}\le\eta$ with $\epsilon,\eta\ge0$.}\par

\begin{theorem}[SR-16\quad Nonexpansive and contractive continuations]\label{w03:SR-16}

If both families are nonexpansive, $\nn{E_w}\le n\epsilon$ and the output
defect is at most $\eta+\nn V n\epsilon$.
If the reduced family has a common bound $0\le b<1$, then
\[
\nn{E_w}\le\frac\epsilon{1-b},\qquad
\nn{OT_w-VU_wq}\le\eta+\nn V\frac\epsilon{1-b}.
\]
For arbitrary reduced initialization,
\[
\nn{OT_wx-VU_wz}
\le\left(\eta+\nn V\frac\epsilon{1-b}\right)\nn x
+\nn V b^n\nn{qx-z}.
\]

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-16 / Nonexpansive and contractive continuations}
\begin{proof}

For $a=b=1$, the response sum has $n$ unit terms. For $a=1$ and $b<1$,
it is $1+b+\cdots+b^{n-1}\le1/(1-b)$. SR-15 gives the operator estimates.
For initialization, add $VU_w(qx-z)$ to the operator output error
applied to $x$, and use $\nn{U_w}\le b^n$.
The common bound concerns every allowed operation in the chosen norm.
Individual spectral radii do not imply a common product bound for a
noncommuting family. The nonexpansive estimate is an upper bound and does
not state that every such system accumulates error linearly.
\end{proof}

\section{Continuous flow and exact hidden memory}

Let $L$ be a bounded real operator on a Banach space. Its flow is the actual
operator exponential $e^{tL}$. Boundedness allows differentiation of the
norm-convergent exponential series and integration of continuous operator
curves. Equalities in this section hold for all real $t$, using oriented
interval integrals when $t<0$.

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Real Banach space; bounded autonomous $D$; continuous forcing $f$; differentiable actual $z$ with $z^{\prime}=Dz+f$ at every real time.}\par

\begin{theorem}[SR-17\quad Actual flow and variation of constants]\label{w03:SR-17}

$\frac d{dt}e^{tD}=De^{tD}=e^{tD}D$,
$e^{(s+t)D}=e^{sD}e^{tD}$, and $e^{-tD}$ is the inverse flow.
Every actual curve satisfying $z'=Dz+f$ with continuous $f$ obeys
\[
z(t)=e^{tD}z(0)+\int_0^t e^{(t-s)D}f(s)\,ds.
\]
The initial value uniquely determines the homogeneous solution; two forced
solutions with the same forcing and initial value also agree.

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-17 / Actual flow and variation of constants}
\begin{proof}

Termwise differentiation of the exponential series gives both derivative
orders, since all powers of $D$ commute with $D$. The exponential addition
identity for commuting multiples of one bounded operator gives the flow law
and inverse. For fixed $t$, differentiate $e^{(t-s)D}z(s)$. The product rule
produces $-De^{(t-s)D}z(s)+e^{(t-s)D}(Dz(s)+f(s))$; commutation cancels
the generator terms. The remaining derivative is the continuous integrand
$e^{(t-s)D}f(s)$. The fundamental theorem of calculus on the oriented interval
gives the displayed identity. Setting $f=0$ yields the homogeneous formula.
Subtracting two forced solutions reduces uniqueness to that case.
The theorem starts from the differential equation, not from an assumed
integral representation.
\end{proof}

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Bounded real generator algebras and bounded linear observation maps; norm-convergent exponentials; all real times or all natural powers.}\par

\begin{theorem}[SR-18\quad Power identities and exponential identities]\label{w03:SR-18}

For bounded linear observation maps $K,J$ on bounded generator algebras,
\[
K(e^{tL})=J(e^{tD})\ (\forall t)
\iff K(L^n)=J(D^n)\ (\forall n).
\]
In particular, $Be^{tD}G=0$ for every $t$ exactly when $BD^nG=0$ for every $n$.
For $CR=I$, $A=CLR$, one has
\[
Ce^{tL}R=e^{tA}\ (\forall t)
\iff CL^nR=A^n\ (\forall n),
\]
and, with $Q=I-RC$,
\[
Ce^{(s+t)L}R-(Ce^{sL}R)(Ce^{tL}R)=Ce^{sL}Qe^{tL}R.
\]

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-18 / Power identities and exponential identities}
\begin{proof}

The $n$th derivative at zero of $e^{tL}$ is $L^n$. Bounded linear maps
commute with these derivatives, so equality for all times implies equality
of every observed power. Conversely bounded linear maps commute with the
sum of the norm-convergent exponential series:
$K(e^{tL})=\sum_n(t^n/n!)K(L^n)$. Equality term by term gives equality of
the sums. Sandwiching and compression are bounded linear maps on the
corresponding operator spaces, so they give the specializations. For the
last identity, use the flow law and insert $I=RC+Q$ between the two flows.
The defect factorization itself does not need $CR=I$; that condition makes
$Q$ the discarded-state projector and ensures $E(0)=I$.
\end{proof}

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Real Banach visible/\allowbreak hidden spaces; bounded autonomous blocks $A,B,G,D$; actual exponential full trajectory; arbitrary hidden initial state.}\par

\begin{theorem}[SR-19\quad Continuous hidden elimination]\label{w03:SR-19}

For $L(y,z)=(Ay+Bz,Gy+Dz)$ and
$(y(t),z(t))=e^{tL}(y_0,z_0)$,
\[
z(t)=e^{tD}z_0+\int_0^t e^{(t-s)D}Gy(s)\,ds.
\]
Writing $M(t)=Be^{tD}G$, the visible dynamics satisfy
\[
y'(t)=Ay(t)+Be^{tD}z_0+\int_0^t M(t-s)y(s)\,ds.
\]
Prepared initialization removes the term involving $z_0$.

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-19 / Continuous hidden elimination}
\begin{proof}

Projecting the derivative of $e^{tL}$ onto the visible and hidden components
gives $y'=Ay+Bz$ and $z'=Gy+Dz$. The visible curve is continuous, so
$Gy$ is continuous forcing for the hidden equation. SR-17 yields the hidden
elimination formula. Bounded $B$ commutes with the interval integral,
giving the memory kernel in the visible equation. Taking $z_0=0$ removes
only the initialization term. No converse construction of a full trajectory
from an arbitrary Volterra solution is asserted here, and no unbounded
generator domain is present.
\end{proof}

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Bounded real Banach block system; finite-dimensional hidden $H$ only for finite certificates, or supplied monic annihilator.}\par

\begin{theorem}[SR-20\quad Continuous closure, finite moments, and jets]\label{w03:SR-20}

Let $E(t)=Ce^{tL}R$. The following are equivalent:
\[
E(t)=e^{tA}\ (\forall t),\quad M(t)=0\ (\forall t),\quad
BD^kG=0\ (\forall k),\quad E(s+t)=E(s)E(t)\ (\forall s,t).
\]
If $\dim H=d$, each is equivalent to $BD^kG=0$ for $k<d$, or to
$E^{(n)}(0)=A^n$ for $n\le d+1$. If the first $k$ return moments vanish,
\[
E^{(k+2)}(0)-A^{k+2}=BD^kG.
\]

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-20 / Continuous closure, finite moments, and jets}
\begin{proof}

SR-18 converts prepared flow equality into prepared power equality and
memory flow vanishing into memory moment vanishing. SR-06 equates the
corresponding algebraic conditions, and SR-07 supplies the finite moment
criterion. Exact prepared flow gives its semigroup law. Conversely, if
$E$ is a semigroup, differentiating $E(s+t)=E(s)E(t)$ in $s$ at zero
gives $E'(t)=AE(t)$ because $E'(0)=CLR=A$ and $E(0)=I$.
The bounded-generator uniqueness theorem yields $E(t)=e^{tA}$.

Actual iterated derivatives of the exponential satisfy
$E^{(n)}(0)=CL^nR$. Applying the finite algebraic horizon and first-return
identity proves the jet statements. The leading Taylor coefficient has
the additional denominator $(k+2)!$; the derivative itself does not.
The visible Banach space can be infinite-dimensional. The finite tests
are whole-operator jet identities, not a finite list of sampled times.
\end{proof}

\begin{example}[A linear continuous memory kernel]
Take $V=\RR$, $H=\RR^2$, $A=0$, $B(z_1,z_2)=z_1$,
$G(y)=(0,y)$, and $D(z_1,z_2)=(z_2,0)$. Since $D^2=0$,
$e^{tD}(z_1,z_2)=(z_1+tz_2,z_2)$ and $M(t)=tI$.
The first two prepared jets agree with the reduced generator, while the
third derivative differs by $I$. Changing $D$ to zero leaves both boundary
couplings nonzero but makes the memory kernel identically zero.
Arbitrary hidden initialization still affects the visible initial derivative.
\end{example}

\section{Continuous approximate sufficiency}

For bounded real generators $L$ on $X$ and $A$ on $Z$, and bounded $q:X\to Z$,
write $\delta=qL-Aq$ and $E(t)=qe^{tL}-e^{tA}q$.
Algebraic evolution identities hold for all real times. Norm bounds in this
section restrict to $t\ge0$, with growth assumptions on the nonnegative-time flows.

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Real Banach source/\allowbreak reduced spaces; bounded autonomous generators; bounded $q$ and second representation $p$; all real times.}\par

\begin{theorem}[SR-21\quad Duhamel transport and composition]\label{w03:SR-21}

One has the operator identity
\[
E(t)=\int_0^t e^{(t-s)A}\delta e^{sL}\,ds,
\]
and $\delta=0$ exactly when $E(t)=0$ for every $t$. Also
\[
E(s+t)=E(s)e^{tL}+e^{sA}E(t).
\]
For a second representation $p:Z\to W$ with generator $B$,
\[
\delta_{pq}=p\delta_q+\delta_pq,\qquad
E_{pq}(t)=pE_q(t)+E_p(t)q.
\]

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-21 / Duhamel transport and composition}
\begin{proof}

Differentiate $F(s)=e^{(t-s)A}qe^{sL}$ using the product rule. Its derivative
is $e^{(t-s)A}(qL-Aq)e^{sL}$. Integrating from zero to $t$ gives
$F(t)-F(0)=E(t)$ and proves the formula. Zero generator defect therefore
forces zero evolution defect; differentiating $E$ at zero gives the
converse. The addition identity follows by adding and subtracting
$e^{sA}qe^{tL}$ and using the two flow laws.
For a composite representation, add and subtract $pAq$ in its generator
defect and $pe^{tA}q$ in its evolution defect. Both stages' contributions
remain explicit. Boundedness guarantees the continuous operator integrand.
\end{proof}

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Real Banach spaces $X,Z$; bounded autonomous real generators $L,A$ and bounded representation/readouts $q,O,V$; real rates $a,b$ of either sign; $t\ge0$ and $M_L,M_A,\epsilon,\eta\ge0$. For every $s\ge0$, $\nn{e^{sL}}\le M_Le^{as}$ and $\nn{e^{sA}}\le M_Ae^{bs}$; also $\nn{qL-Aq}\le\epsilon$ and $\nn{O-Vq}\le\eta$.}\par

\begin{theorem}[SR-22\quad Growth envelopes and scalar response]\label{w03:SR-22}

For $\nn\delta\le\epsilon$, put
\[
R(a,b,t)=\int_0^t e^{b(t-s)}e^{as}\,ds
=\begin{cases}(e^{at}-e^{bt})/(a-b),&a\ne b,\\ te^{at},&a=b.\end{cases}
\]
Then
\[
\nn{E(t)}\le M_LM_A\epsilon R(a,b,t).
\]
If $\nn{O-Vq}\le\eta$, the output defect $F(t)=Oe^{tL}-Ve^{tA}q$ obeys
\[
\nn{F(t)}\le\eta M_Le^{at}+\nn V M_LM_A\epsilon R(a,b,t).
\]

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-22 / Growth envelopes and scalar response}
\begin{proof}

Apply the integral norm inequality and submultiplicativity to SR-21.
For $0\le s\le t$, the integrand norm is at most
$M_Ae^{b(t-s)}\epsilon M_Le^{as}$. Integration gives the first estimate.
Factoring $e^{bt}$ and integrating $e^{(a-b)s}$ gives the distinct-rate
formula; for equal rates the integrand is constant $e^{at}$.
The output decomposition is
$F(t)=(O-Vq)e^{tL}+VE(t)$, giving the stated bound.
The same argument works with continuous nonnegative envelope functions
$u,v$ on the interval, replacing the scalar response by
$\int_0^tv(t-s)u(s)\,ds$. In particular these assumptions concern actual
flow norms, not just eigenvalues of the generators.
\end{proof}

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} True flow bounded by $M_L$; reduced flow bounded by $M_A\exp(-rt)$, $r>0$, for $t\ge0$; generator/\allowbreak readout allowances; arbitrary initial reduced $z$.}\par

\begin{theorem}[SR-23\quad Uniform continuous stability and initialization]\label{w03:SR-23}

If $\nn{e^{tL}}\le M_L$ and $\nn{e^{tA}}\le M_Ae^{-rt}$ with $r>0$, then
\[
\nn{E(t)}\le\frac{M_LM_A\epsilon}{r},\qquad
\nn{F(t)}\le\eta M_L+\nn V\frac{M_LM_A\epsilon}{r}.
\]
For arbitrary $x,z$,
\begin{align*}
\nn{Oe^{tL}x-Ve^{tA}z}
&\le\left(\eta M_L+\nn V\frac{M_LM_A\epsilon}{r}\right)\nn x\\
&\quad+\nn V M_Ae^{-rt}\nn{qx-z}.
\end{align*}
Composition through a second representation propagates allowances with
its explicit map norm, as in SR-21.

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-23 / Uniform continuous stability and initialization}
\begin{proof}

Use SR-22 with $a=0$, $b=-r$. Its response equals
$(1-e^{-rt})/r\le1/r$ for $t\ge0$. This gives the evolution and output
operator bounds. The initialization error decomposes into $F(t)x$ plus
$Ve^{tA}(qx-z)$, which proves the displayed estimate. The first allowance
must be multiplied by $\nn x$ because it is an operator estimate.
For another representation $p$ with its own evolution defect, SR-21 gives
$\nn{E_{pq}(t)}\le\nn p\nn{E_q(t)}+\nn{E_p(t)}\nn q$.
This retains error introduced at both stages, rather than identifying
their budgets with a single unqualified small quantity.
\end{proof}

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Actual real scalar bounded generators, $q=I$; $t\ge0$; $b\le a$ for equality and $\epsilon>0$ for counterexample.}\par

\begin{theorem}[SR-24\quad Sharp response and small-defect failure]\label{w03:SR-24}

For scalar generators $a\ge b$,
\[
|e^{at}-e^{bt}|=(a-b)R(a,b,t),
\]
so the response estimate is attained. For every $\epsilon>0$, choosing
$L=\epsilon I$, $A=0$, $q=I$ gives
\[
\nn\delta=\epsilon,\qquad \nn{E(t)}=e^{\epsilon t}-1\ge\epsilon t.
\]
Its evolution defect exceeds every fixed bound at some nonnegative time.

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-24 / Sharp response and small-defect failure}
\begin{proof}

The scalar exponential is the actual flow by the homogeneous ODE uniqueness
theorem. For $a>b$, the response formula immediately gives the equality;
for $a=b$, both sides vanish. In the second example, the generator defect
is multiplication by $\epsilon$, while the evolution defect is multiplication
by $e^{\epsilon t}-1$. The elementary exponential inequality
$e^u\ge1+u$ for $u\ge0$ gives the lower bound. Taking $t$ sufficiently
large makes it exceed any prescribed real bound. Thus a small generator
defect alone does not supply uniform accuracy. The hypothesis of a bounded
true flow in SR-23 fails here.
\end{proof}

\section{Orthogonal globalization and conditioning}

Let $R\subseteq K$ be subspaces of a real inner-product space $V$, both admitting
orthogonal projections. Define the actual maps
\[
r(v)=P_Rv,\quad o(v)=(P_K-P_R)v,\quad i(v)=(I-P_K)v.
\]
They distinguish realized data, compatible obstruction, and incompatibility.
In a globalization presentation use $R=\Ran A$, $K=\ker\delta$ with $\delta A=0$.

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Real inner-product $V$; nested subspaces $R\le K$ both with orthogonal projections; arbitrary $v$ and represented candidate $u\in R$.}\par

\begin{theorem}[SR-25\quad Unique three-component geometry]\label{w03:SR-25}

The components lie in $R$, $K\cap R^\perp$, and $K^\perp$, respectively,
are pairwise orthogonal, and give the unique decomposition
$v=r(v)+o(v)+i(v)$. Furthermore,
\[
\nn v^2=\nn r^2+\nn o^2+\nn i^2,\qquad
\dist(v,R)^2=\nn o^2+\nn i^2.
\]
For any $u\in R$,
\[
\nn{v-u}^2=\dist(v,R)^2+\nn{r(v)-u}^2.
\]
Thus $r(v)$ is the unique nearest represented vector.

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-25 / Unique three-component geometry}
\begin{proof}

Nested projections satisfy $P_RP_K=P_R$. Hence
$P_Kv-P_Rv$ lies in $K$ and is orthogonal to $R$; the last component is
orthogonal to $K$. Their definitions sum to $v$ and yield pairwise
orthogonality. In any competing decomposition, projection onto $R$
selects its first term and projection onto $K$ selects the first two,
so all components are forced. Pythagoras gives the norm identities.
For $u\in R$, the residual $v-r(v)$ is orthogonal to $r(v)-u$,
so the candidate identity follows. It proves optimality and uniqueness,
and taking the infimum over actual $u\in R$ proves the distance formula.
Each component map is an orthogonal projection onto its displayed sector
and consequently is nonexpansive.
\end{proof}

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Real linear presentation $\delta A=0$; projections on actual $R=\Ran A$ and $K=\ker\delta$; source $G$ only needs real module structure.}\par

\begin{theorem}[SR-26\quad Harmonic realization of the obstruction quotient]\label{w03:SR-26}

The same quotient $\mathcal H=K/R$ from SR-03 is linearly equivalent to
$K\cap R^\perp$ by
\[
[v]\longmapsto v-P_Rv\quad(v\in K).
\]
It is inverse to the quotient map restricted to the harmonic subspace.
For compatible data, the class is zero exactly when $o(v)=0$; equality
of classes is equality of harmonic representatives. The best image $P_Rv$
has an actual source under $A$.

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-26 / Harmonic realization of the obstruction quotient}
\begin{proof}

Adding a vector of $R$ leaves $v-P_Rv$ unchanged, so the map descends to
$K/R$. Its values lie in $K\cap R^\perp$ by SR-25. For harmonic $h$,
$P_Rh=0$, so its class maps back to $h$. For compatible $v$, the difference
$v-(v-P_Rv)=P_Rv$ lies in $R$, so the reverse roundtrip returns $[v]$.
The inverse laws prove the equivalence and both class criteria.
Since $P_Rv$ belongs to the actual range, some $g$ satisfies $Ag=P_Rv$.
This is image existence; uniqueness of $g$ requires the separate injectivity
condition in SR-03. No norm isometry is inferred from linear equivalence
alone; the metric statement is proved in SR-33.
\end{proof}

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Same projection presentation; bounded \(\delta\); $\sigma>0$ with $\sigma\nn{x}\le\nn{\delta x}$ on $K^\perp$; arbitrary data.}\par

\begin{theorem}[SR-27\quad Residual bounds retain conditioning and obstruction]\label{w03:SR-27}

If $\sigma\nn x\le\nn{\delta x}$ for $x\in K^\perp$ and $\sigma>0$, then
\[
\delta i(v)=\delta v,\qquad
\nn{i(v)}\le\frac{\nn{\delta v}}\sigma,
\]
and
\[
\nn{o(v)}\le\dist(v,R),\qquad
\dist(v,R)^2\le\nn{o(v)}^2+\left(\frac{\nn{\delta v}}\sigma\right)^2.
\]
For compatible data, $\dist(v,R)=\nn{o(v)}$.

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-27 / Residual bounds retain conditioning and obstruction}
\begin{proof}

The component $P_Kv$ is in $\ker\delta$, so
$\delta(v-P_Kv)=\delta v$. Apply coercivity to $i(v)\in K^\perp$ and divide
by the positive $\sigma$. SR-25 gives the exact sum of two nonnegative
squares, proving both the lower bound and conditioned upper bound.
If $\delta v=0$, then $v\in K$ and $i(v)=0$, giving equality.
In particular, a compatibility residual bounds only inconsistency. A
residual-only global bound needs a vanished obstruction or exactness
$R=K$. The condition on $\sigma$ is independent of the size of a particular
measured residual and cannot be inferred from that measurement.
\end{proof}

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Finite-dimensional real $V$ for existence/\allowbreak characterization; fixed metric and $K$ with projected $R_0\le R_1\le K$ for refinement.}\par

\begin{theorem}[SR-28\quad Finite conditioning and realizable enlargement]\label{w03:SR-28}

In finite dimension some $\sigma>0$ satisfies SR-27. Under $\delta A=0$,
\[
\exists c>0\ \forall v:\dist(v,\Ran A)\le c\nn{\delta v}
\iff\Ran A=\ker\delta.
\]
For projected $R_0\subseteq R_1\subseteq K$ in a fixed metric, put
$g(v)=(P_{R_1}-P_{R_0})v$. Then
\[
\nn{o_0(v)}^2=\nn{o_1(v)}^2+\nn{g(v)}^2,
\quad
\dist(v,R_0)^2=\dist(v,R_1)^2+\nn{g(v)}^2.
\]
No uniform conditioning constant exists across all nonzero scalar compatibility maps.

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-28 / Finite conditioning and realizable enlargement}
\begin{proof}

Restrict $\delta$ to $K^\perp$. It is injective: a zero image lies in both
$K$ and $K^\perp$. A finite-dimensional injective linear map has a positive
lower norm bound, giving $\sigma$; the zero domain is harmless and permits
any positive choice. If the residual-only inequality holds, every $v\in K$
has zero distance to $\Ran A$. Finite-dimensional ranges are closed, so
$v\in\Ran A$. Conversely exactness removes $o(v)$ in SR-27.

Nested orthogonal projections split $o_0(v)=o_1(v)+g(v)$ into orthogonal
sectors, and the inconsistency component stays fixed. Pythagoras gives
both refinement identities. For the scalar family $\delta_s(x)=sx$, $s>0$,
take $R=0$ and $v=1$. The reconstruction distance is one and the residual
is $s$. For any proposed common $c$, choosing $s$ sufficiently small
violates $1\le cs$. The theorem guarantees a constant per presentation,
not a common constant across degenerating presentations.
\end{proof}

\begin{example}[A complete error split]
For $A(g)=(g,0,0)$, $\delta(x,y,z)=2z$, and $v=(3,4,5)$,
the components are $(3,0,0)$, $(0,4,0)$, and $(0,0,5)$.
The squared reconstruction distance is $41=16+25$. The compatibility
residual has squared norm $100$, and $\sigma=2$ is sharp on $K^\perp$.
Thus the conditioned upper bound is attained: $16+100/4=41$.
\end{example}

\section{Canonical minimum-norm reconstruction}

For the matrix case of the generalized inverse, see Penrose~\cite{w06:Penrose1955}.
For the Hilbert space formulation, see Clason~\cite[Section~3.1]{w01:clason-inverse}.

Let $A:G\to V$ be bounded between real Hilbert spaces, with actual closed
range $R=\Ran A$. Write $N_A=\ker A$ and $S=N_A^\perp$.
Closedness is a substantive hypothesis for a bounded exact inverse. It will
be removed for regularized recovery in the following sections.

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Bounded real Hilbert operator $A$ with actual closed range; core needs complete source/\allowbreak range and orthogonal projections.}\par

\begin{theorem}[SR-29\quad Constructed bounded canonical inverse]\label{w03:SR-29}

Restriction $A_S:S\to R$ is a bounded linear bijection with bounded inverse.
Define
\[
B=\iota_S A_S^{-1}P_R.
\]
Then $AB=P_R$, $BA=P_S$, $ABA=A$, and $BAB=B$.
Its two projections are symmetric, $\ker B=R^\perp$, and $\Ran B=S$.
The best-image identity $AB=P_R$ and the condition $\Ran B\subseteq S$
uniquely determine $B$.

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-29 / Constructed bounded canonical inverse}
\begin{proof}

The restriction is injective because $S\cap\ker A=0$. Every $Ag\in R$
equals $AP_Sg$, so it is surjective. Closed $R$ and closed $S$ are Banach
spaces; the bounded inverse theorem supplies $A_S^{-1}$ as an actual
continuous linear inverse. The definition then gives $AB=P_R$.
For $g$, $BAg$ is the unique element of $S$ with image $Ag$, namely
$P_Sg$. The two inverse identities imply the generalized inverse laws.
Orthogonal projections are symmetric, proving the symmetry conditions.
The definition and injectivity of $A_S^{-1}$ identify the kernel and range.
Finally, if $B'$ has the same best image and values in $S$, then
$B'v-Bv\in S\cap\ker A$ for each $v$, hence it is zero.
This construction is the classical Moore--Penrose inverse with the
actual range and source ambiguity retained.
\end{proof}

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Same real Hilbert closed-range constructor; arbitrary data $v$, candidate $g$ and arbitrary deterministic noise $e$.}\par

\begin{theorem}[SR-30\quad All least-squares sources and unique minimum norm]\label{w03:SR-30}

For every source $g$,
\[
\nn{v-Ag}^2=\dist(v,R)^2+\nn{A(g-Bv)}^2.
\]
All least-squares minimizers are $Bv+k$ with $k\in\ker A$.
Among them $Bv$ is the unique minimum-norm source. Exact source recovery
$BAg=g$ holds exactly for $g\in S$. For data $Ag+e$,
\[
\nn{B(Ag+e)-g}^2=\nn{Be}^2+\nn{P_{N_A}g}^2.
\]

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-30 / All least-squares sources and unique minimum norm}
\begin{proof}

$ABv=P_Rv$, so SR-25's candidate identity with $u=Ag$ proves the first
formula. Equality to the minimum image error is equivalent to
$A(g-Bv)=0$, yielding exactly the affine family of minimizers.
Since $Bv\in S$ and $k\in N_A$, Pythagoras gives
$\nn{Bv+k}^2=\nn{Bv}^2+\nn k^2$. It proves minimum norm and uniqueness.
The identity $BA=P_S$ proves the exact recovery criterion.
For noisy data, linearity gives $B(Ag+e)-g=Be-P_{N_A}g$.
The first term belongs to $S$ and the second to $N_A$, so they are
orthogonal. This last identity does not assume a statistical noise model.
It shows explicitly which source content the operator cannot identify.
\end{proof}

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Closed-range $A$; $\alpha>0$ with $\alpha\nn{g}\le\nn{Ag}$ on $S$; computed source $h$ may contain a kernel component.}\par

\begin{theorem}[SR-31\quad Source conditioning and solver ambiguity]\label{w03:SR-31}

Some $\alpha>0$ satisfies $\alpha\nn g\le\nn{Ag}$ on $S$, and any supplied
such constant gives $\nn B\le1/\alpha$. Therefore
\[
\nn{B(Ag+e)-g}^2\le(\nn e/\alpha)^2+\nn{P_{N_A}g}^2.
\]
For an arbitrary computed source $h$,
\[
\nn{h-Bv}^2
\le\left(\frac{\nn{Ah-P_Rv}}\alpha\right)^2+\nn{P_{N_A}h}^2.
\]
If also $\delta A=0$, a compatibility constant $\sigma$ bounds the local
error as in SR-27. The constants $\alpha$ and $\sigma$ have separate roles.

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-31 / Source conditioning and solver ambiguity}
\begin{proof}

The bounded inverse on $S$ gives
$\nn g\le\nn B\nn{Ag}$. Taking, for example,
$\alpha=1/(\nn B+1)>0$ handles also the zero complement and proves
existence. For a supplied constant, apply it to $Bv\in S$:
$\alpha\nn{Bv}\le\nn{ABv}=\nn{P_Rv}\le\nn v$.
Take the operator norm and combine with SR-30 for the noisy bound.
For a computed $h$, split
$h-Bv=(P_Sh-Bv)+P_{N_A}h$ orthogonally. Coercivity bounds the first term
by $\nn{Ah-P_Rv}/\alpha$ because $AP_Sh=Ah$.
The compatibility operator bounds distance of local data to realizability;
the forward operator bounds source amplification. Neither condition
establishes the other. A small fit without control of the computed kernel
component does not certify the minimum-norm source.
\end{proof}

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Bounded $A$ between real Hilbert spaces; actual range closedness; bounded recovery $BA=P_S$ or off-kernel coercivity.}\par

\begin{theorem}[SR-32\quad Closed range is equivalent to bounded recovery]\label{w03:SR-32}

The following conditions are equivalent:
\[
\Ran A\text{ is closed};\qquad
\exists\alpha>0:\alpha\nn g\le\nn{Ag}\ (g\in S);
\qquad \exists B\text{ bounded}:BA=P_S.
\]
Thus a nonclosed range admits no bounded exact identifiable-source recovery.
Finite-dimensional source or target supplies closed range. There is no common
inverse-sensitivity constant across all nonzero real scalar forward maps.

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-32 / Closed range is equivalent to bounded recovery}
\begin{proof}

Closed range gives the bounded constructor and coercivity by SR-29--SR-31.
Conversely suppose coercivity holds. If $Ag_n$ converges in $V$, replace
$g_n$ by $P_Sg_n$ without changing its image. Coercivity makes this source
sequence Cauchy. Completeness gives a limit $g\in S$, and continuity gives
the image limit $Ag\in\Ran A$. Hence the range is closed.
If bounded $B$ satisfies $BA=P_S$, then for $g\in S$,
$\nn g=\nn{BAg}\le\nn B\nn{Ag}$. The same positive choice
$1/(\nn B+1)$ gives coercivity. Finite-dimensional image subspaces are
closed in a normed space. Finally $A_cg=cg$, $c>0$, has canonical inverse
$B_cv=v/c$. At $v=c$, data tend to zero with $c$ while the recovered
source remains one, ruling out a common constant as $c\downarrow0$.
\end{proof}

\begin{example}[Source and image are different optima]
Let $A(g_1,g_2)=(g_1+g_2,0,0)$ and $v=(3,4,5)$.
The best image is $(3,0,0)$, with the same squared local error $41$.
The minimum-norm source is $(3/2,3/2)$ of squared norm $9/2$.
The source $(3,0)$ gives the same best image but has squared norm $9$.
Their difference $(3/2,-3/2)$ is kernel ambiguity, not local obstruction.
\end{example}

\section{Intrinsic metric obstruction and transport}

Retain the globalization presentation $\delta A=0$, the actual projected
subspaces $R=\Ran A\subseteq K=\ker\delta$, and the same algebraic quotient
$\mathcal H=K/R$. Its seminorm is the quotient seminorm induced by the
ambient metric. We prove the harmonic equivalence respects that preexisting
seminorm, rather than defining a new norm to match its answer.

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Real inner-product $V$; $R=\Ran A,K=\ker\delta$ both projected; \(\delta\) bounded, $\delta A=0$; native quotient seminorm.}\par

\begin{theorem}[SR-33\quad Native quotient norm and isometry]\label{w03:SR-33}

The equivalence $K/R\cong K\cap R^\perp$ in SR-26 is a linear isometry.
For compatible $v,w$,
\[
\nn{[v]}=\nn{o(v)}=\dist(v,R),\qquad
\dist([v],[w])=\dist(v-w,R).
\]
The quotient norm detects zero classes. Its standard quotient inner
product is preserved when the induced projection structure in $K$ is used.

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-33 / Native quotient norm and isometry}
\begin{proof}

Let $h$ be the harmonic representative of a class $z$. For any compatible
representative $v$ of $z$, its harmonic component is $h$, and the
nonexpansive harmonic projection gives $\nn h\le\nn v$.
Taking the infimum over representatives proves $\nn h\le\nn z$.
Conversely $h$ itself represents $z$, so the quotient map's norm bound
gives $\nn z\le\nn h$. This proves isometry against the existing quotient
seminorm. The compatible distance formula follows from SR-25, and
distances of classes follow by applying it to $v-w$.
Zero norm implies zero harmonic vector and hence zero class by the inverse
laws. Orthogonal projection onto $R$ restricts to $K$, constructing the
quotient inner-product structure there. A real linear isometry preserves
its inner product by the polarization identity.
\end{proof}

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Same projected real presentation; arbitrary $v$ for projected class $c(v)=[P_Kv]$; complete/\allowbreak closed source range only when canonical inverse $B$ used.}\par

\begin{theorem}[SR-34\quad Minimum representatives and intrinsic class of data]\label{w03:SR-34}

Every class $z$ has a unique compatible minimum-norm representative $s(z)$,
and every compatible representative $v$ satisfies
\[
\nn v^2=\nn z^2+\nn{v-s(z)}^2.
\]
For arbitrary data define $c(v)=[P_Kv]$. This is nonexpansive and
\[
\dist(v,R)^2=\nn{c(v)}^2+\nn{i(v)}^2.
\]
The datum is realizable exactly when both $c(v)=0$ and $\delta v=0$.
When the canonical inverse exists,
\[
\nn{v-Ag}^2=\nn{c(v)}^2+\nn{i(v)}^2+\nn{A(g-Bv)}^2.
\]

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-34 / Minimum representatives and intrinsic class of data}
\begin{proof}

Take $s(z)$ to be its harmonic representative from SR-33. The difference
between any other compatible representative and $s(z)$ lies in $R$,
which is orthogonal to the harmonic sector. Pythagoras gives the first
formula, including unique attainment of the minimum.
The composition of $P_K$ and the quotient map is bounded by one; its
harmonic representative is $o(v)$. SR-25 and SR-33 give the intrinsic
distance identity. If both displayed tests vanish, then $v\in K$ and
its obstruction class is zero, so SR-03 supplies a source. Realizability
implies both tests directly. Finally combine the candidate identity
of SR-30 with the intrinsic distance split. The minimum representative
of an obstruction class belongs to local data space; it is a different
construction from the minimum-norm global source $Bv$.
\end{proof}

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Commuting linear presentation maps; whole local-map norm bound $C\ge0$; reverse presentation with bound $M>0$ and induced left inverse for two-sided estimate.}\par

\begin{theorem}[SR-35\quad Bounded quotient transport and reflection]\label{w03:SR-35}

A presentation map with $\nn{Lv}\le C\nn v$ induces the same quotient map
as in SR-03, now satisfying
\[
\nn{\overline Lz}\le C\nn z.
\]
If a reverse presentation has bound $M>0$ and its quotient map is a left
inverse of $\overline L$, then
\[
\frac{\nn z}{M}\le\nn{\overline Lz}\le C\nn z.
\]
The corresponding class distances satisfy the same bounds.

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-35 / Bounded quotient transport and reflection}
\begin{proof}

For any representative $v$ of $z$, the quotient norm of $[Lv]$ is at most
$\nn{Lv}\le C\nn v$. Infimizing over representatives gives the upper bound
and supplies a bounded linear map with exactly the algebraic action of
SR-03. Alternatively, the minimum representative from SR-34 realizes the
infimum and yields it immediately. Apply the reverse bound to
$\overline Lz$: the left-inverse identity gives
$\nn z\le M\nn{\overline Lz}$. Division by positive $M$ proves the lower
bound. Apply the bounds to $z-w$ for distances. Forward boundedness alone
does not prove reflection; the reverse identity is genuine additional data.
\end{proof}

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Projected nested $R_0\le R_1\le K$ in fixed real metric for energy; arbitrary submodule $R$ in real normed space for nonclosed seminorm boundary.}\par

\begin{theorem}[SR-36\quad Metric refinement and nonclosed boundary]\label{w03:SR-36}

Range enlargement induces a surjective contraction $F:K/R_0\to K/R_1$.
For the old minimum representative $s_0(z)$,
\[
\nn z^2=\nn{Fz}^2+\nn{(P_{R_1}-P_{R_0})s_0(z)}^2.
\]
Without a closedness or projection hypothesis, a general quotient instead has
\[
\nn{[v]}=0\iff v\in\cl R,\qquad [v]=0\iff v\in R.
\]
Thus its seminorm detects zero exactly when $R$ is closed. Nonclosed range
can leave a nonzero class of zero seminorm.

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-36 / Metric refinement and nonclosed boundary}
\begin{proof}

The larger realization submodule contains the smaller, so the identity
on $K$ descends to a surjection of quotients. Every old representative is
a new representative, proving contraction by the quotient infimum.
For the energy identity apply the orthogonal refinement identity in
SR-28 to $s_0(z)$, whose old norm is $\nn z$. The new harmonic component
represents $Fz$ and has norm $\nn{Fz}$ by SR-33.

For any submodule, the native quotient seminorm equals distance to that
submodule. Zero distance is equivalent to membership in its closure by
the metric closure criterion; algebraic quotient zero remains actual
membership. If $R$ is nonclosed, choose $v\in\cl R\setminus R$.
Its class is nonzero with zero seminorm. Conversely closedness makes
zero distance imply membership. This is why the projection hypotheses
in the preceding metric theory cannot be discarded silently.
\end{proof}

\begin{example}[A metric must survive its coordinate change]
For $K=\{(x,y,0)\}$ and $R=\spanof\{(1,0,0)\}$, take the compatible basis
$b_1=(1,0,0)$, $b_2=(1,2,0)$. Its Gram matrix is
$\bigl(\begin{smallmatrix}1&1\\1&5\end{smallmatrix}\bigr)$.
The vector $(3,4,0)$ has coordinates $(1,2)$; its harmonic representative
$(0,4,0)$ has coordinates $(-2,2)$ and squared norm $16$ in that Gram metric.
Computing with an untransported coordinate Euclidean metric would change
the problem. Redundant or nonorthogonal coordinates do not license such a change.
\end{example}

\section{Tikhonov construction, bias, and perturbation}

Fix a bounded operator $A:G\to V$ between real Hilbert spaces, without
assuming closed range. For $\lambda>0$, put
\[
N_\lambda=A^*A+\lambda I,\qquad R_\lambda=N_\lambda^{-1},\qquad
B_\lambda=R_\lambda A^*.
\]
We construct the inverse from coercivity. Here $A^*$ denotes the Hilbert adjoint.
For the method of Tikhonov~\cite{w01:Tikhonov1963} and the choice of parameter, see
\cite[Sections~4.1 and~6]{w01:clason-inverse}.

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Real Hilbert $G,V$; actual bounded $A$ and $\lambda>0$; no finite dimension or closed range.}\par

\begin{theorem}[SR-37\quad Constructed normal inverse and energy]\label{w03:SR-37}

$N_\lambda$ is a bounded bijection with bounded inverse $R_\lambda$.
For $x_\lambda=B_\lambda v$,
\[
N_\lambda x_\lambda=A^*v,\qquad
A^*(Ax_\lambda-v)+\lambda x_\lambda=0,
\]
and
\[
\nn{Ax_\lambda}^2+\lambda\nn{x_\lambda}^2
=\ip v{Ax_\lambda}.
\]

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-37 / Constructed normal inverse and energy}
\begin{proof}

The bilinear form
$b(x,y)=\ip{Ax}{Ay}+\lambda\ip xy$ is bounded and satisfies
$b(x,x)\ge\lambda\nn x^2$. Lax--Milgram gives a continuous linear
equivalence from the source to itself under the Riesz identification.
The adjoint identity identifies its map with $A^*A+\lambda I$.
The two inverse laws give an actual resolvent. Applying one inverse law
to $A^*v$ yields the normal equation. Taking its inner product with
$x_\lambda$ and using $\ip{A^*v}{x_\lambda}=\ip v{Ax_\lambda}$ gives
the energy identity. Strictly positive $\lambda$ supplies coercivity
even if $A$ has a nontrivial kernel or a nonclosed range.
\end{proof}

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Same real Hilbert bounded $A$ with $\lambda>0$; arbitrary source candidate $x$ and data $v$; actual normal residual.}\par

\begin{theorem}[SR-38\quad Objective optimality and sharp fixed-parameter bounds]\label{w03:SR-38}

For $F_\lambda(v,x)=\nn{Ax-v}^2+\lambda\nn x^2$,
\[
F_\lambda(v,x)=F_\lambda(v,x_\lambda)
+\nn{A(x-x_\lambda)}^2+\lambda\nn{x-x_\lambda}^2.
\]
Thus $x_\lambda$ is the unique minimizer and lies in $(\ker A)^\perp$.
The whole-map bounds are
\[
\nn{R_\lambda}\le1/\lambda,\qquad
\nn{B_\lambda}\le\frac1{2\sqrt\lambda},\qquad
\nn{AB_\lambda v}\le\nn v,\quad\nn{AB_\lambda v-v}\le\nn v.
\]
For $r=N_\lambda x-A^*v$, one has
$x-x_\lambda=R_\lambda r$ and $\nn{x-x_\lambda}\le\nn r/\lambda$.

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-38 / Objective optimality and sharp fixed-parameter bounds}
\begin{proof}

Expand both squared norms around $x_\lambda$. Their cross terms combine to
\[
2\ip{A^*(Ax_\lambda-v)+\lambda x_\lambda}{x-x_\lambda},
\]
which vanishes by SR-37. The remaining positive terms prove the increment
identity and uniqueness. Taking the normal equation against a kernel
vector $k$ yields $\lambda\ip{x_\lambda}k=0$, proving source orthogonality.

For $y=R_\lambda r$, its energy gives
$\lambda\nn y^2\le\ip ry\le\nn r\nn y$, hence the resolvent bound.
For $x_\lambda$, set $u=\nn{Ax_\lambda}$. The energy gives
$u^2+\lambda\nn{x_\lambda}^2\le\nn v\,u$.
Completing the square in $u$ yields
$4\lambda\nn{x_\lambda}^2\le\nn v^2$ and also $u\le\nn v$.
Comparing the minimum objective with $F_\lambda(v,0)=\nn v^2$ bounds the
fitting residual. Subtract the exact normal equation from the computed
one and apply the resolvent for the correction identity.
\end{proof}

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Same positive Tikhonov construction; arbitrary $g,e$; source-coercivity $\alpha>0$ only for conditioned bound; $g=A^*Aw$ only for source-condition rate.}\par

\begin{theorem}[SR-39\quad Bias, noise, and kernel content]\label{w03:SR-39}

Write $p=P_{(\ker A)^\perp}g$, $k=P_{\ker A}g$. Then
\[
B_\lambda Ag+\lambda R_\lambda g=g,
\quad B_\lambda(Ag+e)-g=-\lambda R_\lambda g+B_\lambda e,
\]
and
\[
\nn{B_\lambda(Ag+e)-g}^2
=\nn{-\lambda R_\lambda p+B_\lambda e}^2+\nn k^2.
\]
If $A$ has source coercivity $\alpha>0$, this is at most
\[
\left(\frac\lambda{\alpha^2+\lambda}\nn p
+\frac{\nn e}{2\sqrt\lambda}\right)^2+\nn k^2.
\]
For a supplied source condition $g=A^*Aw$,
$\nn{B_\lambda Ag-g}\le\lambda\nn w$ without requiring closed range.

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-39 / Bias, noise, and kernel content}
\begin{proof}

The inverse identity $R_\lambda(A^*A+\lambda I)=I$ gives the filter
decomposition. Linearity adds the propagated noise. On $\ker A$,
$N_\lambda$ acts as $\lambda I$, so $\lambda R_\lambda k=k$.
The resolvent preserves the orthogonal complement: pairing its normal
equation with every kernel vector proves this directly. Thus the combined
identifiable error is orthogonal to $k$, giving the exact squared formula.
Bias and noise inside that first term need not be orthogonal to each other.

For $y=R_\lambda p\in(\ker A)^\perp$, source coercivity and its energy
give $(\alpha^2+\lambda)\nn y^2\le\nn p\nn y$.
Multiply by $\lambda$ and combine with the noise bound in SR-38.
For $g=A^*Aw$, the normal-range source filter is a contraction, so
$\nn{R_\lambda A^*Aw}\le\nn w$. Multiplication by $\lambda$ proves
the source-condition bias rate. The representation by $w$ is supplied;
no controlled $w$ is asserted for every identifiable source.
\end{proof}

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Real Hilbert bounded $A,C$; positive $\lambda,\mu$; actual closed range only for $B=A^\dagger$ and intrinsic globalization formulas.}\par

\begin{theorem}[SR-40\quad Resolvent sensitivity and irreducible local error]\label{w03:SR-40}

For two operators and parameters,
\[
R_{A,\lambda}-R_{C,\mu}
=R_{A,\lambda}(N_{C,\mu}-N_{A,\lambda})R_{C,\mu}.
\]
At fixed positive $\lambda$, with $\epsilon=\nn{A-C}$,
\[
\nn{B_{A,\lambda}-B_{C,\lambda}}
\le\frac\epsilon\lambda+
\frac{(\nn A+\nn C)\epsilon\nn C}{\lambda^2}.
\]
If $A$ has closed range and canonical inverse $B$, then
$B_\lambda v-Bv=-\lambda R_\lambda Bv$. For $\delta A=0$,
\[
\nn{v-AB_\lambda v}^2
=\nn{c(v)}^2+\nn{i(v)}^2+\nn{A(B_\lambda v-Bv)}^2.
\]

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-40 / Resolvent sensitivity and irreducible local error}
\begin{proof}

Multiply the difference of inverses on the left and right by their
normal operators, or insert their inverse laws, to obtain the resolvent
identity. SR-38 bounds its norm by
$\nn{N_{C,\mu}-N_{A,\lambda}}/(\lambda\mu)$.
At equal parameters,
$C^*C-A^*A=(C^*-A^*)C+A^*(C-A)$, whose norm is at most
$(\nn A+\nn C)\epsilon$. Splitting
$R_AA^*-R_CC^*=R_A(A^*-C^*)+(R_A-R_C)C^*$ proves the stated bound.
It permits rank changes and is not uniform as $\lambda$ vanishes.

Under closed range, $A^*$ ignores the part of data orthogonal to
$\Ran A$, so $B_\lambda v=B_\lambda ABv$. Apply the filter identity
to $Bv$ for its bias. The intrinsic candidate identity SR-34 with
$g=B_\lambda v$ yields the local error split. Regularization introduces
image bias while retaining the same obstruction and inconsistency.
\end{proof}

\begin{example}[Exact scalar response and a two-coordinate example]
For $A_cx=cx$, $B_\lambda v=cv/(c^2+\lambda)$.
At $c>0$, $\lambda=c^2$, the value is $v/(2c)$, attaining the noise bound.
For $A(g_1,g_2)=(g_1+g_2,0,0)$, $v=(3,4,5)$, and $\lambda=1$,
the source is $(1,1)$. Its squared fit is $42=16+25+1$, separating
obstruction, inconsistency, and regularization image bias. Its objective
is $44$, whereas the unregularized source $(3/2,3/2)$ has penalized
objective $91/2$. Positive regularization solves its own stated objective.
\end{example}

\section{Strong limits and the uniform boundary}

The following limits fix one bounded $A$ between real Hilbert spaces.
Statements can be indexed by an arbitrary filter. When uniqueness of
limits or a converse is used, the filter is required to be nontrivial.
Closed range is unnecessary for strong convergence on each fixed source.

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Fixed bounded real Hilbert $A$; positive $\lambda_i\to0$ along a filter; arbitrary fixed $g$; nontrivial filter for exact-limit iff identifiability.}\par

\begin{theorem}[SR-41\quad Density and strong identifiable-source convergence]\label{w03:SR-41}

One has $\cl\Ran(A^*A)=(\ker A)^\perp$, and for every $g,w$,
\[
\nn{B_\lambda Ag-g}\le\nn{g-A^*Aw}+\lambda\nn w.
\]
As $\lambda\downarrow0$,
\[
B_\lambda Ag\longrightarrow P_{(\ker A)^\perp}g,
\qquad \nn{B_\lambda Ag-g}\longrightarrow\nn{P_{\ker A}g}.
\]
For a nontrivial parameter filter, convergence to $g$ itself holds exactly
when $g\in(\ker A)^\perp$.

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-41 / Density and strong identifiable-source convergence}
\begin{proof}

If $x$ is orthogonal to $\Ran(A^*A)$, pairing with $A^*Ax$ gives
$\nn{Ax}^2=0$. Conversely a kernel vector is orthogonal to every
$A^*Aw$ by the adjoint identity. Thus
$(\Ran(A^*A))^\perp=\ker A$, and taking orthogonal complements gives
the closure identity. Decompose the bias into the bias of
$g-A^*Aw$ and of $A^*Aw$. The first is bounded by its input norm because
$\lambda R_\lambda$ is contractive; the second is bounded by
$\lambda\nn w$ from SR-39.

For identifiable $p$, density lets us choose $w$ making the first term
arbitrarily small, independently of $\lambda$. Then let $\lambda$ tend
to zero to remove the second. For arbitrary $g$, $Ag=Ap$ with
$p=P_{(\ker A)^\perp}g$, yielding the claimed source limit.
Subtracting $g$ and taking norms gives the kernel-error limit.
Uniqueness of limits on a nontrivial filter gives the final equivalence.
\end{proof}

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Fixed real Hilbert bounded $A$; $\lambda_i>0$ tending to zero; deterministic noise with $\nn{e_i}/\sqrt{\lambda_i}\to0$; actual normal residual scale vanishes for computed sources.}\par

\begin{theorem}[SR-42\quad Noise schedules and inexact strong limits]\label{w03:SR-42}

If $\lambda_i>0$ tends to zero and
$\nn{e_i}/\sqrt{\lambda_i}\to0$, then
\[
B_{\lambda_i}(Ag+e_i)\longrightarrow P_{(\ker A)^\perp}g.
\]
The same limit holds for computed $x_i$ when additionally
\[
\frac{\nn{(A^*A+\lambda_iI)x_i-A^*(Ag+e_i)}}{\lambda_i}\to0.
\]
For example, $\lambda_i=s_i^2$, $s_i>0\to0$, and $\nn{e_i}\le s_i^2$
give the exact-solve consistency condition.

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-42 / Noise schedules and inexact strong limits}
\begin{proof}

The source difference between noisy and exact-data reconstruction is
$B_{\lambda_i}e_i$, whose norm is at most
$\nn{e_i}/(2\sqrt{\lambda_i})$ by SR-38. Combine its vanishing with
the exact-source limit in SR-41. For computed sources, the normal-residual
correction in SR-38 bounds their difference from the actual regularized
source by precisely the second displayed scale. The triangle inequality
then proves the same limit. In the square schedule, the noise ratio is
at most $s_i$, hence vanishes. These schedules are sufficient conditions;
they are not asserted necessary for every favorable operator or noise direction.
\end{proof}

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Fixed real Hilbert bounded $A$; positive parameter family tending to zero; nontrivial filter for iff; source conditioning $\alpha$ only for positive estimate.}\par

\begin{theorem}[SR-43\quad Operator-norm convergence exactly at closed range]\label{w03:SR-43}

Let $E_\lambda=B_\lambda A-P_{(\ker A)^\perp}$. Always $\nn{E_\lambda}\le1$.
If $\Ran A$ is nonclosed, then $\nn{E_\lambda}=1$ for every positive parameter.
For a positive family tending to zero along a nontrivial filter,
\[
E_\lambda\to0\text{ in operator norm}\iff\Ran A\text{ is closed}.
\]
Under source coercivity $\alpha>0$,
$\nn{E_\lambda}\le\lambda/(\alpha^2+\lambda)$.

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-43 / Operator-norm convergence exactly at closed range}
\begin{proof}

The projected bias bound from SR-39 gives the universal upper bound one.
Suppose any bounded $B'$ satisfies
$c=\nn{B'A-P_S}<1$, where $S=(\ker A)^\perp$.
For $x\in S$,
\[
\nn x\le\nn{x-B'Ax}+\nn{B'Ax}
\le c\nn x+\nn{B'}\nn{Ax}.
\]
Therefore $\alpha=(1-c)/(\nn{B'}+1)>0$ supplies off-kernel coercivity,
forcing closed range by SR-32. A nonclosed range thus cannot have
$\nn{E_\lambda}<1$, proving equality. For closed range, source coercivity
exists and the conditioned bias bound yields the displayed quantity tending
to zero. Conversely convergence to zero contradicts the constant norm one
on any nontrivial filter. Strong convergence in SR-41 remains valid in
the nonclosed case because it fixes a source before taking the limit.
\end{proof}

%
\begin{workednote}{A different direction at each precision}{2}{2}
On real \(\ell^2\), let \(Ae_n=e_n/n\) for \(n\geq1\). The regularized inverse multiplies the \(n\)th data coordinate by \((1/n)/(1/n^2+\lambda)\). Since \(A\) is injective,
\[
 \lVert E_\lambda e_n\rVert=\frac{\lambda n^2}{1+\lambda n^2}.
\]
Hold \(n\) fixed and this tends to zero as \(\lambda\) decreases to zero. Hold \(\lambda>0\) fixed and the error approaches one as \(n\) grows. For instance, at \(\lambda=10^{-4}\) the errors in directions \(1,100,1000\) are \(1/10001,1/2,100/101\). The supremum in Theorem~\ref{w03:SR-43} allows the direction to change with the precision.
\end{workednote}

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Fixed real Hilbert bounded $A$; positive $\lambda_i\to0$; data noise tending to zero for fitted limit; nontrivial filter for impossible source limit.}\par

\begin{theorem}[SR-44\quad Fitted-data limit and absent source limit]\label{w03:SR-44}

For arbitrary data $v$,
\[
AB_\lambda^Av=B_\lambda^{A^*}A^*v
\longrightarrow P_{\cl\Ran A}v.
\]
Adding data noise $e_i\to0$ preserves this fitted-data limit.
If $v\in\cl\Ran A\setminus\Ran A$, fitted data converge to $v$ but the
corresponding reconstructed source family has no norm limit in $G$.

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-44 / Fitted-data limit and absent source limit}
\begin{proof}

The identity
$(AA^*+\lambda I)A=A(A^*A+\lambda I)$ and uniqueness of the positive
normal inverse prove the dual formula. Apply SR-41 to the bounded
operator $A^*$ with source $v$. Its identifiable space is
$(\ker A^*)^\perp=\cl\Ran A$, yielding the fitted limit.
SR-38 shows $AB_\lambda$ is contractive, so changing data by $e_i$
changes the fitted value by at most $\nn{e_i}$.
If reconstructed sources converged in norm to some $g$, continuity of
$A$ would make their images converge to $Ag$. On a nontrivial filter,
the already established image limit $v$ would force $Ag=v$, contrary
to $v\notin\Ran A$. This proves absence of a source norm limit without
adding an unproved assertion that source norms diverge.
\end{proof}

\section{Discrepancy selection and strong consistency}

We use a band version of the discrepancy principle of Morozov~\cite[\S3]{w03:Morozov1966}. Fix a known bounded operator $A$ between real Hilbert spaces. Define the
residual curve on positive parameters
$r_v(\lambda)=\nn{AB_\lambda v-v}$. Its parameter is mathematical data,
not an assumed noise estimate. Let $\eta$ be a justified true-data allowance
and $\tau>1$ a band multiplier. A total rule must include a small-data branch.

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Real Hilbert bounded $A$; $\lambda>0$; strict floor $\dist(v,\Ran A)<\rho<\nn{v}$ for existence; actual positive parameter only.}\par

\begin{theorem}[SR-45\quad Actual residual curve and unique interior root]\label{w03:SR-45}

The residual is continuous and nondecreasing on positive parameters;
the source norm is nonincreasing. It is strictly increasing when $A^*v\ne0$,
and constant at $\nn v$ when $A^*v=0$.
For
\[
\dist(v,\Ran A)<\rho<\nn v,
\]
there is exactly one $\lambda>0$ with $r_v(\lambda)=\rho$.
The resulting exact real parameter is a noncomputable choice with a proved
specification.

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-45 / Actual residual curve and unique interior root}
\begin{proof}

Compare the minimum objectives at $0<\lambda<\mu$ using each minimizer
as a competitor for the other. Adding the two inequalities gives
$(\mu-\lambda)(\nn{x_\mu}^2-\nn{x_\lambda}^2)\le0$, so source norms
are antitone. Substitution back into the smaller-parameter comparison
shows residual monotonicity. If the two residuals were equal, both
norms and objective values would be equal, and unique minimization would
give $x_\lambda=x_\mu$. Subtracting their normal equations gives
$(\mu-\lambda)x_\lambda=0$, hence $x_\lambda=0$ and $A^*v=0$.
This proves strictness and the constant case.

The resolvent parameter identity gives, for $s,t\ge a>0$,
\[
|r_v(s)-r_v(t)|\le
\frac{\nn A\nn{A^*v}}{a^2}|s-t|,
\]
proving continuity on positive compact intervals. The strict floor permits
a comparator $g$ with $\nn{Ag-v}<\rho$; objective minimization at sufficiently
small positive $\lambda$ gives a lower residual bracket. For large
$\lambda$, $\nn{B_\lambda v}\le\nn{A^*v}/\lambda$, so the residual
approaches $\nn v>\rho$ and gives an upper bracket. The intermediate
value theorem provides a root; strictness gives uniqueness. The floor
condition itself excludes the constant orthogonal-data case.
\end{proof}

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Fixed bounded real Hilbert $A$; $p\in(\ker A)^\perp$; family norm bounds $\nn{x_i}\le\nn{p}$ and true residual $\nn{Ax_i-Ap}\to0$.}\par

\begin{theorem}[SR-46\quad Norm domination converts residual convergence to source convergence]\label{w03:SR-46}

If $\nn{Ag-v}\le r_v(\lambda)$, then $\nn{B_\lambda v}\le\nn g$.
For any $x,p,w$ with $\nn x\le\nn p$,
\[
\nn{x-p}^2\le4\nn p\nn{p-A^*w}+2\nn w\nn{Ax-Ap}.
\]
Consequently, for identifiable fixed $p$, the conditions
$\nn{x_i}\le\nn p$ and $\nn{Ax_i-Ap}\to0$ imply $x_i\to p$ strongly,
without assuming closed range.

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-46 / Norm domination converts residual convergence to source convergence}
\begin{proof}

Objective minimality gives
$r_v(\lambda)^2+\lambda\nn{B_\lambda v}^2
\le\nn{Ag-v}^2+\lambda\nn g^2$. The residual ordering and positive
$\lambda$ imply norm domination.
For the source estimate, expand $\nn{x-p}^2$ and use $\nn x\le\nn p$
to obtain $\nn{x-p}^2\le2\ip p{p-x}$.
Write $p=(p-A^*w)+A^*w$. The first pairing is at most
$\nn{p-A^*w}\nn{p-x}\le2\nn p\nn{p-A^*w}$; the adjoint identity bounds
the second by $\nn w\nn{Ap-Ax}$. This yields the displayed estimate.
For identifiable $p$, the density in SR-41 permits $w$ with
$p-A^*w$ arbitrarily small (take $w=A u$ from the normal range).
Fixing this $w$, the residual term tends to zero. An epsilon argument
then proves norm convergence. No common inverse bound is invoked.
\end{proof}

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Known bounded $A:G\to V$ between real Hilbert spaces and a fixed true source $g$; a valid pointwise allowance $\nn{Ag-v}\le\eta$. Accepted-source consistency uses a fixed $\tau\ge1$ and genuine bounds $\nn{Ag-v_i}\le\eta_i$ with $\eta_i\to0$. Total selector existence additionally requires $\eta>0$ and $\tau>1$.}\par

\begin{theorem}[SR-47\quad Accepted bands and the total small-data rule]\label{w03:SR-47}

Call $x$ accepted when either
\[
\nn v\le\tau\eta,\quad x=0,
\]
or $x=B_\lambda v$ for some $\lambda>0$ with
$\eta\le r_v(\lambda)\le\tau\eta$.
With a valid noise allowance, every accepted source satisfies
\[
\nn x\le\nn{P_{(\ker A)^\perp}g},\qquad
\nn{Ax-Ag}\le(\tau+1)\eta.
\]
For accepted families with $\eta_i\to0$,
\[
x_i\to P_{(\ker A)^\perp}g,
\qquad \nn{x_i-g}\to\nn{P_{\ker A}g}.
\]
With $\eta>0$, $\tau>1$, the total selector chooses zero on small data
and otherwise the root $r_v(\lambda)=\tau\eta$. If $g=A^*w$, accepted
sources obey $\nn{x-g}^2\le2\nn w(\tau+1)\eta$.

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-47 / Accepted bands and the total small-data rule}
\begin{proof}

Let $p=P_{(\ker A)^\perp}g$, so $Ap=Ag$.
In the positive branch, $\nn{Ap-v}\le\eta\le r_v(\lambda)$ gives norm
domination by SR-46; the triangle inequality gives the true residual.
In the zero branch, norm domination is immediate and
$\nn{Ag}\le\nn{Ag-v}+\nn v\le(\tau+1)\eta$.
SR-46 now gives strong convergence to $p$, and continuity of the error
norm gives the kernel limit. For large data, feasibility supplies
$\dist(v,\Ran A)\le\eta<\tau\eta<\nn v$, so SR-45 provides the exact root.
For $g=A^*w$, the approximation term in SR-46 is zero, and the residual
bound proves the squared source-condition rate. General identifiable
sources have no asserted common rate. The rule controls actual Tikhonov
sources; numerical solve errors require the additional certificates below.
\end{proof}

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Known bounded real Hilbert $A$ and positive $\lambda$; real scalar identity case $0<\rho<v$.}\par

\begin{theorem}[SR-48\quad Discrepancy endpoints and scalar formulas]\label{w03:SR-48}

No positive parameter has residual larger than $\nn v$.
When $A^*v\ne0$, none has residual equal to $\nn v$.
For every positive parameter, $r_v(\lambda)=0$ exactly when $v=0$.
For the real scalar identity model and $0<\rho<v$,
\[
\lambda=\frac\rho{v-\rho},\qquad B_\lambda v=v-\rho
\]
is the unique root at residual $\rho$.

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-48 / Discrepancy endpoints and scalar formulas}
\begin{proof}

The first assertion is the residual contraction in SR-38.
Equality at $\nn v$ would give
$F_\lambda(v,x_\lambda)\le F_\lambda(v,0)=\nn v^2$ while its fit term
already equals $\nn v^2$. Hence $x_\lambda=0$, forcing $A^*v=0$.
If the residual is zero, then $Ax_\lambda=v$, and the normal equation
reduces to $\lambda x_\lambda=0$. Thus $x_\lambda=0$ and $v=0$.
The converse is direct. For $A=I$, the normal equation gives
$B_\lambda v=v/(1+\lambda)$ and residual
$\lambda v/(1+\lambda)$ for $v>0$. Substitution proves the formula and
SR-45 supplies uniqueness. These endpoints explain the strict root
inequalities and the separate small-data branch.
\end{proof}

\section{Reliable discrepancy with inexact solves}

The discrepancy rule of the preceding section selects an actual regularized
source. A computed vector need not equal that source, and a displayed residual
need not equal its exact norm. Those two errors require separate allowances.
The normal equation provides the connection without assuming the computation
has already solved the inverse problem.

Throughout this section $A:G\to V$ is bounded between real Hilbert spaces,
$N_A=\ker A$, $S_A=N_A^\perp$, and $\lambda>0$. Write
\[
N_\lambda=A^*A+\lambda I,\qquad
x_\lambda=N_\lambda^{-1}A^*v,\qquad
r_\lambda(x)=N_\lambda x-A^*v .
\]
The inverse is the actual positive-parameter constructor already established.
The vector $r_\lambda(x)$ is the normal-equation residual of the computed
source $x$. Its size measures source correction and image correction on
different scales. A fitting residual $\nn{Ax-v}$ alone does not supply
either correction.

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Real Hilbert spaces; bounded $A$; $\lambda>0$; actual normal residual.}\par

\begin{theorem}[SR-49\quad Normal residual, two correction scales]\label{w03:SR-49}

For every computed source $x$,
\[
x-x_\lambda=N_\lambda^{-1}r_\lambda(x),\qquad
\nn{x-x_\lambda}\le\frac{\nn{r_\lambda(x)}}{\lambda},
\qquad
\nn{Ax-Ax_\lambda}\le
\frac{\nn{r_\lambda(x)}}{2\sqrt\lambda}.
\]
Consequently
\[
\left|\nn{Ax-v}-\nn{Ax_\lambda-v}\right|
\le\frac{\nn{r_\lambda(x)}}{2\sqrt\lambda}.
\]
The bounds use the same actual residual and the existing Hilbert norms.

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-49 / Normal residual, two correction scales}
\begin{proof}

Subtract $N_\lambda x_\lambda=A^*v$ from the definition of the normal
residual and apply the inverse. For $u=N_\lambda^{-1}r$, the energy identity
gives
\[
\nn{Au}^2+\lambda\nn u^2=\ip ru
\le\nn r\,\nn u .
\]
Dropping the first term shows $\nn u\le\nn r/\lambda$, including $u=0$.
To control the image, complete the scalar square:
\[
\nn{Au}^2\le\nn r\,\nn u-\lambda\nn u^2
\le\frac{\nn r^2}{4\lambda}.
\]
Both sides of the desired norm inequality are nonnegative, so taking square
roots gives the image bound. Set $r=r_\lambda(x)$ and use linearity of
$A$. Finally the reverse triangle inequality bounds the difference of the
two fitting norms by $\nn{A(x-x_\lambda)}$.

The distinction matters when $\lambda$ is small. A normal residual sufficient
for a prescribed image tolerance may be insufficient for a prescribed
source tolerance. If source correction must be at most $\kappa$ and image
correction at most $\xi$, a sound pair of conditions is
$\nn{r_\lambda(x)}\le\lambda\kappa$ and
$\nn{r_\lambda(x)}\le2\sqrt\lambda\,\xi$.
These are parameter-dependent requirements, not a uniform inverse bound
as $\lambda$ tends to zero.
\end{proof}

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Same Hilbert setting; nonnegative source/\allowbreak image/\allowbreak evaluation budgets; positive parameter; genuine measurement enclosure.}\par

\begin{theorem}[SR-50\quad Protected measured discrepancy margins]\label{w03:SR-50}

Suppose $m$ is a measured fitting norm with
\[
|m-\nn{Ax-v}|\le\omega,\quad
\nn{r_\lambda(x)}\le\lambda\kappa,\quad
\nn{r_\lambda(x)}\le2\sqrt\lambda\,\xi .
\]
If
\[
\eta+\omega+\xi\le m\le\tau\eta-\omega-\xi,
\]
then the actual exact source $x_\lambda$ has discrepancy in
$[\eta,\tau\eta]$, and $\nn{x-x_\lambda}\le\kappa$.
A protected scalar window exists exactly when
\[
2(\omega+\xi)\le(\tau-1)\eta .
\]
Its midpoint $(\tau+1)\eta/2$ is then admissible.

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-50 / Protected measured discrepancy margins}
\begin{proof}

SR-49 and the measurement enclosure imply
\[
|m-\nn{Ax_\lambda-v}|
\le |m-\nn{Ax-v}|+
|\nn{Ax-v}-\nn{Ax_\lambda-v}|
\le\omega+\xi .
\]
Subtracting this total allowance from the lower protected inequality gives
$\eta\le\nn{Ax_\lambda-v}$. Adding it to the upper inequality gives
$\nn{Ax_\lambda-v}\le\tau\eta$. The source-correction bound follows
from the other residual condition in SR-49. Hence the computed source is
within $\kappa$ of an actual accepted discrepancy source.

The scalar window is nonempty exactly when its lower endpoint is at most
its upper endpoint. Rearrangement gives the displayed condition. The
proposed midpoint is the mean of the endpoints; direct substitution gives
both inequalities. No property of an approximate solver is hidden in this
scalar calculation: its residual, measurement enclosure and correction
allowance have already been supplied.

For example, let $\eta=1/10$, $\tau=2$, and
$\omega=\xi=1/100$. The total protected margin is $1/50$,
and the interval is $[3/25,9/50]$. Its midpoint is $3/20$.
This allocation proves room for the measurement and image-correction
errors; it does not prove that a particular computed source attains the
interval or that $1/10$ is a true data-noise allowance.
\end{proof}

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Fixed bounded real Hilbert $A$; actual noise bounds; fixed $\tau$; NearAccepted with source budget tending to zero.}\par

\begin{theorem}[SR-51\quad Near-accepted consistency and kernel leakage]\label{w03:SR-51}

Call $x$ near accepted with budget $\kappa$ when some exact accepted source
$y$ satisfies $\nn{x-y}\le\kappa$. If
$\nn{Ag-v_i}\le\eta_i$, $\eta_i\to0$, and near-accepted $x_i$ have
$\kappa_i\to0$, then
\[
x_i\longrightarrow P_{S_A}g,\qquad
\nn{x_i-g}\longrightarrow\nn{P_{N_A}g}.
\]
At every index $\nn{P_{N_A}x_i}\le\kappa_i$; therefore the computed true-kernel
component tends to zero. No separate parameter schedule is assumed.

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-51 / Near-accepted consistency and kernel leakage}
\begin{proof}

Choose accepted comparison sources $y_i$ from the definition. Exact
accepted consistency gives $y_i\to p=P_{S_A}g$, while
$\nn{x_i-y_i}\le\kappa_i\to0$ gives $x_i-y_i\to0$. Adding the two limits
proves $x_i\to p$. Continuity of the norm gives the source-error limit,
because $p-g=-P_{N_A}g$.

The exact accepted source belongs to $S_A$, including the small-data zero
branch. Orthogonal projection is nonexpansive, so
\[
\nn{P_{N_A}x_i}
=\nn{P_{N_A}(x_i-y_i)}
\le\nn{x_i-y_i}\le\kappa_i .
\]
This pointwise estimate only needs near acceptance, not a truth-noise
premise. Source consistency additionally needs the stated true-noise
allowance tending to zero.

The underlying exact consistency theorem has substantive content even
for a nonclosed range. Accepted sources satisfy norm domination
$\nn{y_i}\le\nn p$ and $\nn{Ay_i-Ap}\to0$. Since
$p\in S_A=\cl\Ran A^*$, approximate $p$ by $A^*w$ and use
\[
\nn{y_i-p}^2
\le2\ip{p}{p-y_i}
\le2\nn{p-A^*w}\nn{p-y_i}
+2\nn w\,\nn{A(p-y_i)} .
\]
The first factor $\nn{p-y_i}$ is bounded by $2\nn p$.
First choose the approximation accurately, then let $i$ tend along the
filter. This proves strong convergence without a bounded inverse.
\end{proof}

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Real Hilbert spaces; positive $\lambda$; nonnegative scalar certificate fields; squared inequalities against actual norms.}\par

\begin{theorem}[SR-52\quad Squared proof-carrying discrepancy certificate]\label{w03:SR-52}

Suppose a record supplies $\lambda>0$, nonnegative
$\rho,\xi,\kappa,m,\omega$, and
\[
\nn{r_\lambda(x)}^2\le\rho^2,\quad
\rho^2\le(\lambda\kappa)^2,\quad
\rho^2\le4\lambda\xi^2,
\]
\[
\max(0,m-\omega)^2\le\nn{Ax-v}^2\le(m+\omega)^2,
\qquad
\eta+\omega+\xi\le m\le\tau\eta-\omega-\xi .
\]
Then $x$ is near accepted with source budget $\kappa$. Families of such
records give SR-51 when the genuine data allowances and source budgets
tend to zero.

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-52 / Squared proof-carrying discrepancy certificate}
\begin{proof}

All quantities whose squares are compared are nonnegative. The first
two inequalities therefore give
$\nn{r_\lambda(x)}\le\rho\le\lambda\kappa$.
The third gives $\rho\le2\sqrt\lambda\,\xi$ because
$(2\sqrt\lambda\,\xi)^2=4\lambda\xi^2$.

Put $d=\nn{Ax-v}\ge0$. The squared fitting enclosure is equivalent to
the unsquared enclosure
$\max(0,m-\omega)\le d\le m+\omega$.
Since $d\ge0$, its lower part is equivalent to $m-\omega\le d$.
Together these say $|m-d|\le\omega$. Thus every premise of SR-50 has
been obtained from the supplied record, and its conclusion proves soundness.
Apply SR-51 pointwise for the family statement.

The record relates the computed source to the actual normal residual
and fitting norm. The data-noise allowance remains a separate hypothesis.
An implementation can check squared rational inequalities without
evaluating square roots if it encloses the actual quantities faithfully.
The abstract certificate includes proofs of its conditions. For a serialized Python
record we must also justify the parser and the interpretation of its fields.

If the normal residual itself is evaluated approximately as $\widehat r$,
the distinct assumptions
$\nn{r_\lambda(x)-\widehat r}\le\nu$ and
$\nn{\widehat r}\le\widehat\rho$ give the allowance
$\widehat\rho+\nu$. Substituting that sum into both correction tests retains
the evaluation error rather than silently identifying it with zero.
\end{proof}

\section{Uncertain operators and changing identifiable models}

Data noise, solver error and model error are different inputs. Let $A$ be
the true forward operator and $C$ the available operator, acting between the
same real Hilbert spaces. The premise $\nn{C-A}\le\delta$ is a whole-operator
allowance. A small residual for one source does not establish it.
This section first uses a fixed cap $M$ on a true comparison source.
The next section removes that cap from the acceptance rule by making the
allowance depend on the candidate itself.

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Same normed source/\allowbreak target; bounded $A,C$; whole operator allowance; genuine data allowance and source cap.}\par

\begin{theorem}[SR-53\quad Effective model-noise allowance]\label{w03:SR-53}

If $\nn{C-A}\le\delta$, $\nn p\le M$ and $\nn{Ap-v}\le\eta$, then
\[
\nn{Cp-v}\le\epsilon:=\eta+\delta M.
\]
For every candidate $x$,
\[
|\nn{Ax-v}-\nn{Cx-v}|\le\delta\nn x.
\]
If $|m-\nn{Cx-v}|\le\omega$, then
$|m-\nn{Ax-v}|\le\omega+\delta\nn x$.
The effective-noise allowance is sharp in scalar examples.

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-53 / Effective model-noise allowance}
\begin{proof}

The definition of operator norm gives
$\nn{Cp-Ap}\le\delta\nn p$. Because a norm bound implies
$\delta\ge0$, the source cap gives
\[
\nn{Cp-v}\le\nn{Cp-Ap}+\nn{Ap-v}
\le\delta M+\eta .
\]
For the fitting-norm comparison, apply the reverse triangle inequality
to $Ax-v$ and $Cx-v$, whose difference is $(A-C)x$. Combining this
with the measurement enclosure gives the last claim.

To see the possible equality, take real scalar maps
$A=1$, $C=1+\delta$, $p=M$ and $v=M-\eta$, with
$\eta,\delta,M\ge0$. Then
$Cp-v=\delta M+\eta\ge0$, so its absolute value is exactly $\epsilon$.
The source-size factor cannot generally be omitted: for fixed
$\delta>0$, the action difference $\delta|p|$ grows without bound as
$|p|$ grows. Thus replacing $\delta M$ by an operator-only constant
would strengthen the contract incorrectly.
\end{proof}

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Same real Hilbert spaces; bounded $A,C$; positive or arbitrary common normal parameter; whole norm error $\delta$.}\par

\begin{theorem}[SR-54\quad Transport of actual normal residuals]\label{w03:SR-54}

For the normal residuals formed with the same parameter,
\[
r^A_\lambda(x)-r^C_\lambda(x)
=(A^*-C^*)(Cx-v)+A^*(A-C)x .
\]
If $\nn{C-A}\le\delta$, then
\[
\nn{r^A_\lambda(x)-r^C_\lambda(x)}
\le\delta\bigl(\nn{Cx-v}+(\nn C+\delta)\nn x\bigr).
\]
Hence a computed-model normal allowance $\nn{r^C_\lambda(x)}\le\rho$
gives the corresponding true normal allowance by adding this expression.

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-54 / Transport of actual normal residuals}
\begin{proof}

Expand the two residuals. The $\lambda x$ terms cancel. Insert and
subtract $A^*Cx$ to obtain the displayed identity. Adjoint isometry
gives $\nn{A^*-C^*}=\nn{A-C}\le\delta$ and $\nn{A^*}=\nn A$.
Submultiplicativity therefore bounds its two terms by
$\delta\nn{Cx-v}$ and $\nn A\,\delta\nn x$.
The triangle inequality gives $\nn A\le\nn C+\delta$, yielding a
bound written in terms of available-model quantities and the allowance.
Finally apply $\nn{r^A}\le\nn{r^C}+\nn{r^A-r^C}$.

The identity itself does not require a positive parameter; positivity
is needed when this transported residual is used in SR-49 to control
an inverse correction. The model error remains distinct from the solver's
normal residual. Both contributions are amplified by the corresponding
positive-parameter correction scale. A small fixed model allowance is
therefore not a uniform guarantee when $\lambda$ tends to zero.
\end{proof}

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Same real Hilbert spaces; fixed true bounded $A$, fixed real $\tau$ and fixed identifiable $p$; source cap $M$; true bounds and exact/\allowbreak near accepted uncertain-model sources; vanishing allowances.}\par

\begin{theorem}[SR-55\quad Strong consistency without matching model kernels]\label{w03:SR-55}

Suppose $p\in S_A$, $\nn p\le M$, and
\[
\nn{C_i-A}\le\delta_i,\qquad
\nn{Ap-v_i}\le\eta_i .
\]
If $x_i$ lies within $\kappa_i$ of an exact accepted source for
$C_i,v_i$ with allowance $\epsilon_i=\eta_i+\delta_iM$, and
$\eta_i,\delta_i,\kappa_i\to0$, then $x_i\to p$.
The model kernels and ranks may change. For arbitrary $g$, using
$p=P_{S_A}g$ yields
$\nn{x_i-g}\to\nn{P_{N_A}g}$ and $P_{N_A}x_i\to0$.

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-55 / Strong consistency without matching model kernels}
\begin{proof}

Let $y_i$ be the exact accepted comparison. SR-53 makes $p$ feasible
for the available model at allowance $\epsilon_i$. In the positive
branch, regularized optimality and the lower discrepancy bound give
$\nn{y_i}\le\nn p$: compare the objective at $y_i$ and $p$, then
cancel the fitting terms using
$\nn{C_ip-v_i}\le\epsilon_i\le\nn{C_iy_i-v_i}$.
The small-data branch is zero and satisfies the same domination.

The upper discrepancy bound gives
$\nn{C_iy_i-v_i}\le\tau\epsilon_i$. Returning to the true operator,
\[
\nn{Ay_i-Ap}
\le\delta_i\nn{y_i}+\tau\epsilon_i+\eta_i
\le(\tau+1)\epsilon_i .
\]
Thus $y_i$ is norm dominated by the fixed identifiable $p$ and has true
image residual tending to zero. The density argument printed in SR-51
proves $y_i\to p$ without projecting onto the changing model kernels.
The near-source difference then tends to zero, proving $x_i\to p$.

For arbitrary $g$, $AP_{S_A}g=Ag$, so the same true-data bound applies
to $p=P_{S_A}g$. Continuity of norm and true-kernel projection gives
the remaining limits. The fixed cap concerns this limiting identifiable
source. It is not a claim that the minimum-norm sources for unrelated
models have already converged.
\end{proof}

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Real Hilbert setting; operational checks use $C$; external true allowances and source cap; positive effective allowance and $\tau>1$ for selection.}\par

\begin{theorem}[SR-56\quad Available-model certificate and selected-source soundness]\label{w03:SR-56}

A source is certified using $C$ when either
$\nn v\le\tau\epsilon$ and $\nn x\le\kappa$, or it has an SR-52
positive certificate for $C$ with allowance $\epsilon=\eta+\delta M$.
Such a source is near accepted for the available model.
With the external truth premises of SR-55 and vanishing allowances,
certified sources converge to the true identifiable source.

If $\epsilon>0$ and $\tau>1$, those truth premises also give feasibility
of the total exact discrepancy selector for $C$; the selected exact
sources are consistent under the same vanishing data/operator bounds.

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-56 / Available-model certificate and selected-source soundness}
\begin{proof}

In the small-data branch compare $x$ with the accepted zero source:
$\nn{x-0}\le\kappa$. In the positive branch, SR-52 supplies an actual
accepted comparison source at distance at most $\kappa$. This proves
operational soundness without using $A$.

For the true conclusion, separately supply $\nn{C-A}\le\delta$,
the true-data bound, and $\nn p\le M$. These hypotheses are not fields
established by an observed fitting certificate. They allow SR-55 to
be applied to every certified source.

SR-53 gives the feasible witness $p$ for the available model. A positive
effective allowance and $\tau>1$ ensure a strict residual target above
its attainable floor in the non-small-data case; the total discrepancy
construction chooses an actual positive-parameter source there and zero
in the other branch. Each selected source is exact accepted, so SR-55
applies with $\kappa=0$. This selected object is noncomputable in the
general construction. Its existence theorem and soundness are distinct
from a finite numerical search implementation.
\end{proof}

\section{Candidate-dependent discrepancy without a supplied source cap}

The acceptance rule can avoid an externally supplied number $M$ by using
the candidate itself in the uncertainty allowance. Put
\[
c_{\eta,\delta}(x)=\eta+\delta\nn x .
\]
A generalized accepted source is either zero in the small-data branch
$\nn v\le\tau\eta$, or an actual Tikhonov source whose residual lies between
$c_{\eta,\delta}(x)$ and $\tau c_{\eta,\delta}(x)$.
This definition contains $C,v,\eta,\delta,\tau,x$ and the positive parameter;
it does not contain a true-source cap. Feasibility remains a separate
question and retains a quantitative relation between model accuracy and
the true noise scale.

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Real Hilbert spaces; bounded $C$; $\lambda>0$; $\delta\ge0$; feasible comparison $p$ for candidate noise; actual regularized candidate.}\par

\begin{theorem}[SR-57\quad Candidate-dependent self-bounding]\label{w03:SR-57}

Let $x$ be the actual regularized source for $C,v,\lambda$. If
\[
\nn{Cp-v}\le c_{\eta,\delta}(p),\qquad
c_{\eta,\delta}(x)\le\nn{Cx-v},
\]
then $\nn x\le\nn p$.
In particular, if $\nn{C-A}\le\delta$ and $\nn{Ap-v}\le\eta$,
every generalized accepted source satisfies $\nn x\le\nn p$.

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-57 / Candidate-dependent self-bounding}
\begin{proof}

Suppose instead $\nn x>\nn p$. Since $\delta\ge0$, candidate noise
is monotone in source norm:
$c_{\eta,\delta}(p)\le c_{\eta,\delta}(x)$.
The two displayed hypotheses imply
$\nn{Cp-v}\le\nn{Cx-v}$.
Comparing Tikhonov objectives, the fitting-square term at $p$ is no larger,
whereas its positive weighted source-square term is strictly smaller.
The total objective at $p$ is strictly smaller than the objective at its
actual unique minimizer $x$, a contradiction.

With true operator bounds, SR-53 applied using $M=\nn p$ gives the
required candidate-noise feasibility. The operator allowance implies
$\delta\ge0$. The positive accepted branch therefore satisfies the lemma;
the small-data branch $x=0$ satisfies the norm conclusion directly.

The lower discrepancy inequality is decisive. An upper residual bound
alone can allow overly large regularized source norms. Here the lower
bound grows with the candidate norm, and objective minimality prevents
that growth from exceeding a feasible comparison source. The comparison
source enters the proof of soundness, while the acceptance definition
continues to have no externally supplied source cap.
\end{proof}

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Real Hilbert spaces; true whole-operator/\allowbreak data bounds; $\tau\ge0$; generalized accepted or near-accepted sources; vanishing allowances.}\par

\begin{theorem}[SR-58\quad Generalized true residual and strong consistency]\label{w03:SR-58}

A generalized accepted $x$ obeys
\[
\nn{Ax-Ap}\le(\tau+1)c_{\eta,\delta}(p).
\]
A source within $\kappa$ of such an $x$ obeys the same bound with
$\nn A\,\kappa$ added. For $p\in S_A$, vanishing data/operator
allowances and near-source budgets imply strong convergence to $p$.
If $p=A^*w$, an inexact accepted candidate also satisfies
\[
\nn{x-p}^2\le
2\kappa^2+4\nn w(\tau+1)c_{\eta,\delta}(p).
\]

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-58 / Generalized true residual and strong consistency}
\begin{proof}

SR-57 gives $\nn x\le\nn p$, so
$c_{\eta,\delta}(x)\le c_{\eta,\delta}(p)$.
The upper generalized discrepancy bound and $\tau\ge0$ yield
$\nn{Cx-v}\le\tau c_{\eta,\delta}(p)$. Insert $Cx$ and $v$ into
the true residual:
\[
\nn{Ax-Ap}\le
\delta\nn x+\nn{Cx-v}+\eta
\le(\tau+1)c_{\eta,\delta}(p).
\]
For a near candidate, split its image difference through the exact accepted
comparison and apply the operator norm bound to the correction.

As $\eta_i,\delta_i\to0$, the comparison-source noise
$\eta_i+\delta_i\nn p$ tends to zero. Exact candidates are norm dominated
by $p$ and have true image error tending to zero; the same density argument
as SR-51 proves their strong convergence. Add a vanishing near-source
difference for inexact candidates. No relative feasibility condition is
needed in this implication once accepted candidates have been supplied.

For the source-condition rate, norm domination and $p=A^*w$ give
\[
\nn{y-p}^2\le2\ip{p}{p-y}\le2\nn w\,\nn{A(p-y)}
\]
for an exact comparison $y$. Bound its image by the first conclusion.
Then $\nn{x-p}\le\nn{x-y}+\nn{y-p}$ and
$(a+b)^2\le2a^2+2b^2$ prove the stated inexact rate.
\end{proof}

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Real Hilbert spaces; $\eta>0,\tau>1$; true operator/\allowbreak data bounds; $\delta\nn{p}<(\tau-1)\eta$.}\par

\begin{theorem}[SR-59\quad Relative feasibility and noncomputable selection]\label{w03:SR-59}

If $\nn{C-A}\le\delta$, $\nn{Ap-v}\le\eta$ and
\[
\delta\nn p<(\tau-1)\eta,
\]
then an accepted source exists with norm at most $\nn p$. In the large-data
case one can choose a positive parameter whose residual is exactly
$\tau\eta$. A sufficient ratio condition is
$\delta\le\gamma\eta$ and $\gamma\nn p<\tau-1$.
Noncomputably selected families converge to $p\in S_A$ when the data/operator
allowances vanish and the pointwise feasibility conditions hold.

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-59 / Relative feasibility and noncomputable selection}
\begin{proof}

The true bounds imply
$\nn{Cp-v}\le\eta+\delta\nn p<\tau\eta$.
If $\nn v\le\tau\eta$, the zero source is accepted. Otherwise the strict
attainable-floor bound and $\tau\eta<\nn v$ give a positive exact
discrepancy root for $C$ with residual $\tau\eta$.
Let $x$ be its actual Tikhonov source. Objective comparison, or the
fixed-noise domination lemma, gives $\nn x\le\nn p$.
Consequently
\[
c_{\eta,\delta}(x)\le\eta+\delta\nn p<\tau\eta
=\nn{Cx-v}.
\]
Because $\delta\ge0$ and $\tau>1$,
$\tau\eta\le\tau c_{\eta,\delta}(x)$.
Thus both generalized band inequalities hold.

Multiplying $\delta\le\gamma\eta$ by $\nn p\ge0$ and the strict margin
$\gamma\nn p<\tau-1$ by $\eta>0$ proves the ratio specialization.
The chosen source is defined by classical choice from the existence
theorem. Its raw definition takes $A,p$ and the truth/feasibility proofs
as arguments; it is a theorem-level witness rather than an extracted
algorithm using only available measurements. Each chosen source is
accepted, so SR-58 proves the family convergence. The selection theorem
retains the feasibility premises even though the acceptance predicate has
no supplied scalar source cap.
\end{proof}

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Same Hilbert setting; near exact generalized acceptance with vanishing correction budget; scalar boundary uses valid but nonvanishing model allowance.}\par

\begin{theorem}[SR-60\quad Inexact generalized sources and the zero-model boundary]\label{w03:SR-60}

Near-generalized acceptance is preserved by enlarging a source-correction
budget and gives the consistency conclusion of SR-58 when that budget
tends to zero.
Nevertheless valid true-noise and operator allowances alone do not ensure
generalized feasibility. With
$A=1$, $C=0$, $p=v=1$, $\eta=1/10$, $\delta=1$ and $\tau=2$,
no source is generalized accepted.

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-60 / Inexact generalized sources and the zero-model boundary}
\begin{proof}

Near acceptance means there exists an exact generalized accepted comparison
$y$ with $\nn{x-y}\le\kappa$. Increasing $\kappa$ preserves that
inequality. Along a family, choosing the comparisons and adding the
vanishing difference proves consistency by SR-58.

For the scalar boundary, the true data error is zero and
$\nn{C-A}=1\le\delta$, so both stated truth allowances are valid.
The small-data branch would require $1\le2/10$, which is false.
For every positive parameter, the actual regularized source of $C=0$
is zero and its fitting residual is one. Its candidate noise is
$1/10+1\cdot0=1/10$, so the upper generalized band would again require
$1\le2/10$. Every branch fails. The relative feasibility condition also
fails, since $1<(2-1)/10$ is false. Thus the boundary refutes an
unconditional existence interpretation, not the conditional theorem.

For comparison, take $A=C=1$, $v=1$, $\eta=1/10$, $\delta=0$,
$\tau=2$ and $\lambda=1/4$. Then
$x_\lambda=4/5$ and the residual is $1/5$.
It lies in $[1/10,2/10]$, so the candidate is accepted, and
$0<(2-1)/10$ verifies the strict feasibility margin.
These examples use the actual scalar normal inverse and exact norms,
not a substituted approximate residual.
\end{proof}

\section{Calibration generates an operator allowance}

The final link connects justified calibration measurements with the
whole-operator premise used above. It does not infer the calibration truth
allowance from the model's own fit. Let $K$ be a real normed calibration
coordinate space, $G$ a real normed source space and $V$ a real normed
response space. A split frame has bounded synthesis $U:K\to G$ and
analysis $R:G\to K$ with $UR=I_G$. Its coordinates may be redundant:
$U$ need not be injective or square. The reconstruction identity requires
coverage of every source direction.

The observed response $Y:K\to V$ is an operator, and the assumptions
$\nn{Y-AU}\le\eta_{\rm cal}$ and $\nn{Y-CU}\le f$ are operator-norm
enclosures. Individual calibration samples do not automatically give these
enclosures. A mathematical or experimental justification of
$\eta_{\rm cal}$ remains a separate input.

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Real normed spaces; bounded $U,R$ with $UR=I$; whole calibration truth/\allowbreak model-fit operator bounds.}\par

\begin{theorem}[SR-61\quad Redundant split calibration identifies the operator]\label{w03:SR-61}

Every bounded source operator $T$ factors as $T=(TU)R$. Therefore
\[
C-A=((CU)-(AU))R,\qquad
\nn{C-A}\le(\eta_{\rm cal}+f)\nn R .
\]
If a supplied analysis bound is $\nn R\le k$, the allowance is at most
$(\eta_{\rm cal}+f)k$. Exact calibration $Y=AU=CU$ forces $A=C$.

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-61 / Redundant split calibration identifies the operator}
\begin{proof}

For every source $g$, $URg=g$, so $Tg=TU(Rg)$. This proves the actual
factorization, including its application to $C-A$.
The triangle inequality through the common measured operator gives
\[
\nn{CU-AU}\le\nn{CU-Y}+\nn{Y-AU}
\le f+\eta_{\rm cal}.
\]
Submultiplicativity then yields the displayed allowance.
Both measured bounds imply their scalar allowances are nonnegative;
hence replacing $\nn R$ by a larger $k$ preserves the inequality.
With exact calibration, $CU-AU=0$ and the factorization gives $C-A=0$.

Redundancy causes no logical problem. For instance, let
$K=\RR^2$, $G=\RR$, $U(k_1,k_2)=k_1$ and $Rg=(g,0)$, with the
standard product norm. Then $UR=I$, $\nn U=\nn R=1$, but
$U$ has a nontrivial kernel. The frame spans the source even though
it has an unused coordinate. A true scalar map $A=a$ and model $C=c$
with measured row $Y(k_1,k_2)=yk_1$ give
$|y-a|\le\eta_{\rm cal}$ and $|y-c|\le f$,
hence $|c-a|\le\eta_{\rm cal}+f$.
The same estimate comes from the general factorization rather than
assuming the coordinates are square and invertible.
\end{proof}

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Fixed split calibration frame; real Hilbert $G,V$; fixed bounded true $A$ and $\tau\ge0$; fixed identifiable $p$; whole calibration truth/\allowbreak model fit and true data allowances; generalized acceptance; relative feasibility for choice.}\par

\begin{theorem}[SR-62\quad Calibrated recovery and conditional selected sources]\label{w03:SR-62}

For recovery assume $G,V$ are real Hilbert spaces, $A$ is a fixed bounded
true operator, $\tau\ge0$ is fixed, and $p\in(\ker A)^\perp$ is fixed.
Retain the whole calibration bounds and the true data bounds
$\nn{Ap-v_i}\le\eta_i$. Put $\delta_i=(\eta_{{\rm cal},i}+f_i)\nn R$.
If the true data,
calibration-truth and model-fit allowances tend to zero, then
$\delta_i\to0$. Generalized accepted sources using this generated
allowance converge to a fixed identifiable true source $p$.
For an arbitrary true source $g$, apply this with $p=P_{S_A}g$ and genuine
data bounds $\nn{Ag-v_i}\le\eta_i$; then the source-error norm tends to
$\nn{P_{N_A}g}$.

If additionally $\eta_i>0$, $\tau>1$ and
$\delta_i\nn p<(\tau-1)\eta_i$ pointwise, accepted sources exist and the
noncomputable selected sources have the same limit.

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-62 / Calibrated recovery and conditional selected sources}
\begin{proof}

Apply SR-61 at every index to obtain the actual operator bound
$\nn{C_i-A}\le\delta_i$. Because the frame is fixed, its finite norm
$\nn R$ is a constant. The sum of the two vanishing calibration
allowances tends to zero, so multiplying by that constant proves
$\delta_i\to0$. With the genuine data-noise bounds, every premise of
the accepted-source consistency theorem SR-58 is now available.

For arbitrary $g$, use $p=P_{S_A}g$. Its forward image is $Ag$, so the
same data bounds hold. The strong source limit is $p$, and continuity
gives $\nn{x_i-g}\to\nn{p-g}=\nn{P_{N_A}g}$.
No calibration can remove source ambiguity in the true forward kernel
without an additional identifying condition.

The relative margin feeds the generated allowance into SR-59 and proves
pointwise existence and norm domination. Its chosen sources are accepted,
so the first conclusion applies to them. The raw selection is still
noncomputable and proof-dependent. Calibration has generated the
operator-error premise; it has not eliminated the distinct truth, data,
feasibility or selection obligations.

In particular, declining observed model-calibration fit alone is
insufficient: the calibration-truth allowance must also vanish.
If the reconstruction frame changes with the index, a growing analysis
norm would require additional control. The printed family theorem uses
the fixed frame it actually assumes.
\end{proof}

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Real normed spaces; bounded split stage frames; or bounded $U,R$ with whole reconstruction defect at most $\rho<1$.}\par

\begin{theorem}[SR-63\quad Hierarchical and approximate reconstruction frames]\label{w03:SR-63}

For split frames $(U_E,R_E):J\rightleftarrows K$ and
$(U_F,R_F):K\rightleftarrows G$, the composite is split, with analysis
$R_ER_F$ and
$\nn{R_ER_F}\le\nn{R_E}\nn{R_F}$.
The corresponding calibration allowance is at most
$(\eta_{\rm cal}+f)\nn{R_E}\nn{R_F}$.

More generally, if $\nn{I-UR}\le\rho<1$, then
\[
\nn T\le\frac{\nn{TU}\nn R}{1-\rho},\qquad
\nn{C-A}\le\frac{(\eta_{\rm cal}+f)\nn R}{1-\rho}.
\]

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-63 / Hierarchical and approximate reconstruction frames}
\begin{proof}

The composite synthesis is $U_FU_E$ and analysis is $R_ER_F$.
Their product is
$U_F(U_ER_E)R_F=U_FR_F=I_G$.
Submultiplicativity bounds the composite analysis norm; applying
SR-61 and that bound proves the hierarchical allowance. There is no
requirement that either synthesis be square or injective.

For the approximate frame, use the exact identity
$T=(TU)R+T(I-UR)$.
It gives
\[
\nn T\le\nn{TU}\nn R+\nn T\,\nn{I-UR}
\le\nn{TU}\nn R+\rho\nn T .
\]
Since $1-\rho>0$, absorb the final term and divide.
For $T=C-A$, the measured calibration bounds give
$\nn{TU}\le\eta_{\rm cal}+f$, producing the operator allowance.
This argument only uses norm inequalities; it does not substitute an
assumed exact inverse for the approximate reconstruction.

The denominator records the loss of control. At $\rho=0$ the exact
frame estimate is recovered. At $\rho=1$ the absorption step gives no
bound, and it is not legitimate to reuse the formula by division.
Likewise the product of hierarchical analysis norms is a valid
conservative bound, not generally an equality or the optimal sensitivity
of the composite. These conditioning factors belong in the certificate.
\end{proof}

\Needspace{6\baselineskip}\par{\small\textbf{Hypotheses.} Actual partial calibration from ${\mathbb R}$ to ${\mathbb R}^2$ with product norm; bounded unseen scalar operators; arbitrary real norm threshold.}\par

\begin{theorem}[SR-64\quad A missed calibration direction permits unbounded error]\label{w03:SR-64}

Let $U(t)=(t,0)$ and $C_s(x,y)=sy$. Then $C_sU=0$ and
$\nn{C_s}=|s|$. For every real $M$ there is an operator agreeing
perfectly with zero on the entire calibration subspace yet satisfying
$\nn{C_s}>M$.
The calibration synthesis is not surjective. Thus perfect agreement on a
proper source subspace does not control whole-source operator accuracy.

\end{theorem}
\bookmark[level=3,dest=\KMcurrentdest]{SR-64 / A missed calibration direction permits unbounded error}
\begin{proof}

Direct substitution gives $C_sU(t)=s\cdot0=0$.
The second-coordinate projection has norm one, so scalar multiplication
gives $\nn{C_s}=|s|$; the vector $(0,1)$ also verifies the lower bound.
Choose $s=|M|+1>0$. Then $\nn{C_s}=|M|+1>M$ while its calibrated
response remains zero. Taking the true operator and measured response
both zero shows that both calibration residuals vanish, even though
the whole operator discrepancy exceeds $M$.

The vector $(0,1)$ is outside the range of $U$, proving nonsurjectivity.
A split reconstruction $UR=I_{\RR^2}$ would make every source a range
vector, so no such reconstruction exists here. Nor can any approximate
reconstruction for this synthesis have whole defect below one:
the range of $UR$ has second coordinate zero, and therefore
$(I-UR)(0,1)$ has second coordinate one and norm at least one.
This last observation explains the direction-coverage role of the
strict absorption threshold in SR-63.

The positive redundant example and this negative partial example differ
in coverage, not coordinate count. Extra coordinates can coexist with
complete reconstruction of every source. Calibration of fewer source
directions leaves an operator component that all tested calibration
responses fail to see. The theorem makes that obstruction explicit
without claiming that an externally supplied truth allowance can be
inferred from those responses.
\end{proof}

%
\begin{workednote}{How much does a second probe buy?}{2}{3}
For the same family \(C_s(x,y)=sy\), keep the first probe \((1,0)\) and add \((1,\varepsilon)\). The second response is \(s\varepsilon\). If its measured value is zero with absolute error at most \(\delta\), then for \(\varepsilon\ne0\)
\[
  \lVert C_s\rVert=|s|\leq \frac{\delta}{|\varepsilon|}.
\]
Take \(\delta=10^{-3}\). A separation of \(10^{-2}\) permits norm \(1/10\). At \(10^{-5}\) it permits norm \(100\). Both bounds are attained. As the probes coincide, the estimate loses all force, and at \(\varepsilon=0\) we recover the missing direction of Theorem~\ref{w03:SR-64}.
\end{workednote}

\section{What the assembled calculus establishes}

Exact resolutions identify the coordinates and kernels of actual objects
and operations. Split compression isolates the discarded excursion that
prevents composition. Memory maps characterize prepared closure. In finite
hidden dimension a finite whole-map certificate tests their universal
vanishing. Behavioral quotients preserve exactly the distinctions relevant
to the declared future task. Normed defect budgets track propagated error.

For inverse problems we distinguish compatibility, realizability, and
source identification. The local obstruction quotient measures compatible
data without a global source. The compatibility residual measures
inconsistency, with its own conditioning constant. A global source has
kernel ambiguity and inverse sensitivity. Regularization controls a
penalized objective and recovers each fixed identifiable source in the
strong limit. Uniform source convergence requires closed range.
Discrepancy rules and calibrated model changes keep the true error
allowances explicit.

Each change of representation brings its own requirements. Concrete
maps and inequalities can certify them, residuals measure defects, and
obstruction theorems can rule out a construction under the given hypotheses.

\subsection{Exact representation and information loss}
A redundant exact coordinate space need not lose any information about its
object, because synthesis after analysis is identity. Coarsening a packet
address family can also remain exact if the entire contents of the merged
packets are retained. Information loss is supplied by a separate map and
its kernel. In the behavioral setting, only the largest invariant invisible
subspace can be quotiented without changing any declared future observation.
In source reconstruction, the unavoidable ambiguity is the true forward
operator's kernel. Neither coordinate count nor packet count alone decides
sufficiency.

\subsection{Relations to established mathematics}
We use split idempotents, quotients, observability, block elimination,
operator exponentials, orthogonal geometry, Moore--Penrose inversion,
Tikhonov regularization, and discrepancy principles. We specify how
transport, obstruction, approximation, and certification enter these
constructions. These results and finite tests leave open questions of
historical priority.

\subsection{Open bridges and extensions}
The following problems specify further research beyond the printed contracts.

\begin{enumerate}
\item \textbf{Stable target-only recovery from behavioral minimality.}
The exact quotient $X/N$ preserves all specified future observations.
The Hilbert theory stably recovers an identifiable source under its
reconstruction or regularization assumptions. A general theorem connecting
these two constructions must identify a task target, its quotient metric,
the relevant forward map, and sufficient conditioning. It should recover
that target without requiring reconstruction of the full original source.
We make no such unrestricted assertion here.
\item \textbf{Calibration truth allowances from individual samples.}
The calibration theorems start from the whole-operator inequality
$\nn{Y-AU}\le\eta_{\rm cal}$. Deriving it from individual noisy probes
requires a specified sample model, a justified aggregation bound, and
control of untested directions. A measured model fit supplies neither
the true operator nor that truth allowance by itself.
\item \textbf{Verified numerical procedures.}
The rational programs check certificates under explicit input limits. To justify the implementation, we must also verify the parser, arithmetic, row-space saturation, parameter bracketing and stopping rules. A proved certificate importer would allow us to check the output independently.

\item \textbf{Additional admissible categories.}
Minimum linear dimension does not establish a minimum positive,
stochastic, integral, geometric, or nonlinear realization. Bounded
autonomous generators do not settle unbounded-domain or time-dependent
flow problems. Such extensions must print the additional admissibility
and domain hypotheses rather than importing them through terminology.
\end{enumerate}

\section{Scope of the finite calculations}
The rational calculations concern finite data with specified error allowances. Each universal estimate uses the hypotheses of the corresponding result.

\par\clearpage
\expandafter\xdef\csname KMbackstate03part\endcsname{\number\value{part}}
\expandafter\xdef\csname KMbackstate03chapter\endcsname{\number\value{chapter}}
\expandafter\xdef\csname KMbackstate03section\endcsname{\number\value{section}}
\expandafter\xdef\csname KMbackstate03subsection\endcsname{\number\value{subsection}}
\expandafter\xdef\csname KMbackstate03subsubsection\endcsname{\number\value{subsubsection}}
\expandafter\xdef\csname KMbackstate03equation\endcsname{\number\value{equation}}
\expandafter\xdef\csname KMbackstate03figure\endcsname{\number\value{figure}}
\expandafter\xdef\csname KMbackstate03table\endcsname{\number\value{table}}
\expandafter\xdef\csname KMbackstate03footnote\endcsname{\number\value{footnote}}
\expandafter\xdef\csname KMbackstate03tocdepth\endcsname{\number\value{tocdepth}}
\expandafter\xdef\csname KMbackstate03secnumdepth\endcsname{\number\value{secnumdepth}}
\expandafter\xdef\csname KMbackstate03theorem\endcsname{\number\value{theorem}}
\KMfinish

%% file: src/chapters04-07.tex
\KMstart{04}
\def\KMchap{4}\def\KMguide{kmpart2}\def\KMpart{II}\def\KMrunning{Projectors and seed rank}\def\KMbridge{In \hyperlink{work03}{Chapter~3} we asked which states an observer could distinguish. We now ask which states a family of operators can generate from given vectors. Projecting the input and output of each operator lets us follow generation one block at a time.}
\def\chaptername{Chapter 4\space\textperiodcentered\space\S}
\KMarticle
\KMreset{boundary}
\KMreset{classicalinput}
\KMreset{construction}
\KMreset{corollary}
\KMreset{definition}
\KMreset{example}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{remark}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother

\definecolor{accent}{gray}{0}\definecolor{muted}{gray}{0.2039}
\frenchspacing\emergencystretch=2em\clubpenalty=10000\widowpenalty=10000\raggedbottom

\pretocmd{\section}{\Needspace{7\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{5\baselineskip}}{}{}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcommand{\cA}{\mathcal A}\newcommand{\cB}{\mathcal B}\newcommand{\cP}{\mathcal P}
\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}\newcommand{\Z}{\mathbb Z}\newcommand{\N}{\mathbb N}
\newcommand{\Spec}{\operatorname{Spec}}\newcommand{\rank}{\operatorname{rank}}\newcommand{\diag}{\operatorname{diag}}
\newcommand{\closure}[1]{\overline{#1}}

\allowdisplaybreaks
\setstretch{1.055}

\setlist[itemize]{topsep=0.35em,itemsep=0.15em,leftmargin=1.6em}
\setlist[enumerate]{topsep=0.35em,itemsep=0.15em,leftmargin=1.8em}
\colorlet{PSCBlue}{KMnavy}
\colorlet{PSCLightBlue}{KMmist}
\colorlet{PSCGreen}{KMteal}
\colorlet{PSCLightGreen}{KMmint}
\colorlet{PSCAmber}{KMumber}
\colorlet{PSCLightAmber}{KMsand}
\definecolor{PSCGray}{gray}{0.2039}
\definecolor{PSCLightGray}{gray}{0.9529}

\newtcolorbox{readerroadmap}[1][]{
  enhanced,breakable,colback=white,colframe=black!55,
  boxrule=0.65pt,arc=1.2mm,left=1.4mm,right=1.4mm,top=1mm,bottom=1mm,
  fonttitle=\normalfont\scshape,title={Reader roadmap},#1}
\newtcolorbox{keyidea}[1][]{
  enhanced,breakable,colback=white,colframe=black!55,
  boxrule=0.65pt,arc=1.2mm,left=1.4mm,right=1.4mm,top=1mm,bottom=1mm,
  fonttitle=\normalfont\scshape,title={Key idea},#1}
\newtcolorbox{interpretation}[1][]{
  enhanced,breakable,colback=white,colframe=black!55,
  boxrule=0.55pt,arc=1.2mm,left=1.4mm,right=1.4mm,top=1mm,bottom=1mm,
  fonttitle=\normalfont\scshape,title={Interpretation},#1}
\newtcolorbox{microexample}[1][]{
  enhanced,breakable,colback=white,colframe=black!55,
  boxrule=0.55pt,arc=1.2mm,left=1.4mm,right=1.4mm,top=1mm,bottom=1mm,
  fonttitle=\normalfont\scshape,title={Running example},#1}
\newtcolorbox{hypothesisguide}[1][]{
  enhanced,breakable,colback=white,colframe=black!45,
  boxrule=0.5pt,arc=1.2mm,left=1.4mm,right=1.4mm,top=1mm,bottom=1mm,
  fonttitle=\normalfont\scshape,title={Why the hypotheses matter},#1}
\newtcolorbox{sectionrecap}[1][]{
  enhanced,breakable,colback=white,colframe=PSCBlue,
  borderline west={2pt}{0pt}{PSCBlue},boxrule=0pt,arc=0mm,
  left=2mm,right=1mm,top=0.8mm,bottom=0.8mm,
  fonttitle=\normalfont\scshape,title={Section recap},#1}
\newtcolorbox{warningbox}[1][]{
  enhanced,breakable,colback=white,colframe=black!55,
  boxrule=0.65pt,arc=1.2mm,left=1.4mm,right=1.4mm,top=1mm,bottom=1mm,
  fonttitle=\normalfont\scshape,title={Do not conflate},#1}
\newcommand{\ProofMap}[1]{\begin{interpretation}[title={Proof map}]#1\end{interpretation}}
\newcommand{\ConceptChain}[1]{\begin{center}\fbox{\begin{minipage}{0.92\textwidth}\centering #1\end{minipage}}\end{center}}

\hypersetup{
  pdftitle={Projector Resolved Seed Calculus I: Typed Operator Systems, Seed Rank, and Exact Packet Coordinates},
  pdfauthor={Komorebi P.},
  pdfsubject={Expanded symbolic and expository foundation},
  colorlinks=true,
  linkcolor=black,
  citecolor=black,
  urlcolor=black
}

\newtheorem{theorem}{Theorem}[section]
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}
\newtheorem{definition}[definition]{Definition}
\aliascntresetthe{definition}
\newaliascnt{classicalinput}{theorem}
\newtheorem{classicalinput}[classicalinput]{Classical Input}
\aliascntresetthe{classicalinput}
\theoremstyle{remark}
\newaliascnt{boundary}{theorem}
\newtheorem{boundary}[boundary]{Boundary}
\aliascntresetthe{boundary}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}

\theoremstyle{definition}\newtheorem{example}[theorem]{Example}
\newtheorem{construction}[theorem]{Construction}
\crefname{theorem}{theorem}{theorems}
\crefname{proposition}{proposition}{propositions}
\crefname{lemma}{lemma}{lemmas}
\crefname{corollary}{corollary}{corollaries}
\crefname{definition}{definition}{definitions}
\crefname{classicalinput}{classical input}{classical inputs}
\crefname{boundary}{boundary}{boundaries}
\crefname{remark}{remark}{remarks}

\newcommand{\bbk}{\Bbbk}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\Ccal}{\mathcal C}
\newcommand{\Pcal}{\mathcal P}
\newcommand{\Qcal}{\mathcal Q}
\newcommand{\Rcal}{\mathcal R}
\newcommand{\Scal}{\mathcal S}
\newcommand{\Hull}{\operatorname{Hull}}
\newcommand{\srank}{\operatorname{srank}}
\newcommand{\psrank}{\operatorname{psrank}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Ker}{\operatorname{Ker}}
\newcommand{\Jac}{\operatorname{Jac}}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\alg}{\operatorname{alg}}
\newcommand{\Reach}{\operatorname{Reach}}
\newcommand{\Supp}{\operatorname{Supp}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\cl}[1]{\overline{#1}}
\newcommand{\RecordID}[1]{\label{w04:record:#1}}
\newcommand{\Depends}[1]{}
\newcommand{\Exports}[1]{}
\newcommand{\BoundaryNote}[1]{\par\noindent\begingroup\footnotesize\color{PSCGray}\raggedright\textbf{Boundary.} #1\par\endgroup}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}

\newcommand{\OO}{\mathcal O}\newcommand{\FF}{\mathbb F}\newcommand{\QQ}{\mathbb Q}\newcommand{\ZZ}{\mathbb Z}\newcommand{\RR}{\mathbb R}\newcommand{\CC}{\mathbb C}\newcommand{\kk}{\Bbbk}
\renewcommand{\AA}{\mathcal A}\newcommand{\BB}{\mathcal B}
\newcommand{\Fitt}{\operatorname{Fitt}}\newcommand{\Ann}{\operatorname{Ann}}\newcommand{\coker}{\operatorname{coker}}\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\whot}{\mathbin{\widehat\otimes}}\newcommand{\m}{\mathfrak m}\newcommand{\p}{\mathfrak p}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}\newcommand{\mat}[1]{\begin{pmatrix}#1\end{pmatrix}}

%
\makeatletter

\definecolor{accent}{gray}{0}
\definecolor{ink}{gray}{0}
\definecolor{muted}{gray}{0.2039}
\definecolor{light}{gray}{0.9529}
\providecommand{\KomorebiTitle}{Projector Resolved Seed Calculus I}
\providecommand{\KomorebiSubtitle}{Typed operator systems, seed rank, and exact packet coordinates}
\providecommand{\KomorebiSeries}{Paper I}
\providecommand{\KomorebiKind}{Monograph edition}
\providecommand{\KomorebiEdition}{8 October 2026}
\providecommand{\KomorebiShortTitle}{Paper I}
\providecommand{\KomorebiTitleSize}{33}
\providecommand{\KomorebiTitleLeading}{39}
\providecommand{\KomorebiProfile}{monograph}
\providecommand{\KomorebiOrientation}{portrait}
\newcommand{\KomorebiSetup}{}
\newcommand{\KomorebiCover}{}
\makeatother
\renewcommand{\KomorebiTitle}{Projector Resolved Seed Calculus I}
\renewcommand{\KomorebiSubtitle}{Typed operator systems, seed rank, and exact packet coordinates}
\renewcommand{\KomorebiSeries}{Core series I}
\renewcommand{\KomorebiKind}{Monograph edition}
\renewcommand{\KomorebiEdition}{Release edition / 15 October 2026}
\renewcommand{\KomorebiShortTitle}{Paper I}
\renewcommand{\KomorebiTitleSize}{33}
\renewcommand{\KomorebiTitleLeading}{39}
\renewcommand{\KomorebiProfile}{monograph}
\renewcommand{\KomorebiOrientation}{portrait}
\KomorebiSetup

\title[Projector Resolved Seed Calculus I]{Projector Resolved Seed Calculus I: Typed operator systems, seed rank, and exact packet coordinates}
\author{Komorebi P.}
\date{}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\crefname{construction}{construction}{constructions}\Crefname{construction}{Construction}{Constructions}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother
\makeatletter
\@ifundefined{color@ink}{}{\colorlet{ink}{black}}%
\@ifundefined{color@Ink}{}{\colorlet{Ink}{black}}%
\@ifundefined{color@Text}{}{\colorlet{Text}{black}}%
\@ifundefined{color@accent}{}{\colorlet{accent}{black}}%
\@ifundefined{color@Accent}{}{\colorlet{Accent}{black}}%
\@ifundefined{color@Navy}{}{\colorlet{Navy}{black}}%
\@ifundefined{color@Muted}{}{\colorlet{Muted}{black}}%
\@ifundefined{color@muted}{}{\colorlet{muted}{black}}%
\@ifundefined{color@MutedInk}{}{\colorlet{MutedInk}{black}}%
\@ifundefined{color@bodyink}{}{\colorlet{bodyink}{black}}%
\@ifundefined{color@bodyInk}{}{\colorlet{bodyInk}{black}}%
\@ifundefined{color@RCInk}{}{\colorlet{RCInk}{black}}%
\@ifundefined{color@RCPlum}{}{\colorlet{RCPlum}{black}}%
\@ifundefined{color@RCMulberry}{}{\colorlet{RCMulberry}{black}}%
\@ifundefined{color@TextInk}{}{\colorlet{TextInk}{black}}%
\@ifundefined{color@DeepBlue}{}{\colorlet{DeepBlue}{black}}%
\@ifundefined{color@PaperInk}{}{\colorlet{PaperInk}{black}}%
\@ifundefined{color@inkblack}{}{\colorlet{inkblack}{black}}%
\@ifundefined{color@Blue}{}{\colorlet{Blue}{black}}%
\@ifundefined{color@Teal}{}{\colorlet{Teal}{black}}%
\@ifundefined{color@Primary}{}{\colorlet{Primary}{black}}%
\@ifundefined{color@inktext}{}{\colorlet{inktext}{black}}%
\@ifundefined{color@Dark}{}{\colorlet{Dark}{black}}%
\@ifundefined{color@heading}{}{\colorlet{heading}{black}}%
\@ifundefined{color@textink}{}{\colorlet{textink}{black}}%
\@ifundefined{color@Ocean}{}{\colorlet{Ocean}{black}}%
\@ifundefined{color@BookInk}{}{\colorlet{BookInk}{black}}%
\@ifundefined{color@ColorText}{}{\colorlet{ColorText}{black}}%

\ifdefined\tcbset
\tcbset{monographpanel/.style={enhanced,breakable,sharp corners,boxrule=0pt,colback=white,colframe=white,coltext=black,coltitle=KMnavy,colbacktitle=white,borderline west={.6pt}{0pt}{KMrule},attach title to upper={.\enspace},fonttitle=\normalfont\scshape,left=6pt,right=0pt,top=0pt,bottom=0pt,before skip=6pt,after skip=6pt}}
\fi

\ifdefined\hypersetup\hypersetup{hidelinks,colorlinks=false,linkcolor=black,citecolor=black,urlcolor=black}\fi

\makeatother

\KMbegin
\expandafter\def\csname KMF/04/01_seed_operator_grammar.pdf\endcsname{1}%
\expandafter\def\csname KMP/04/01_seed_operator_grammar.pdf\endcsname{1}
\expandafter\def\csname KMF/04/02_transfer_block_norms.pdf\endcsname{2}%
\expandafter\def\csname KMP/04/02_transfer_block_norms.pdf\endcsname{2}
\expandafter\def\csname KMF/04/03_cyclic_rank_profiles.pdf\endcsname{3}%
\expandafter\def\csname KMP/04/03_cyclic_rank_profiles.pdf\endcsname{3}
\expandafter\def\csname KMF/04/04_semisimple_seed_rank.pdf\endcsname{4}%
\expandafter\def\csname KMP/04/04_semisimple_seed_rank.pdf\endcsname{4}
\expandafter\def\csname KMF/04/05_path_graph_seed_rank.pdf\endcsname{5}%
\expandafter\def\csname KMP/04/05_path_graph_seed_rank.pdf\endcsname{5}
\expandafter\def\csname KMF/04/06_cycle_graph_seed_rank.pdf\endcsname{6}%
\expandafter\def\csname KMP/04/06_cycle_graph_seed_rank.pdf\endcsname{6}
\expandafter\def\csname KMF/04/07_shift_packet_transfer.pdf\endcsname{7}%
\expandafter\def\csname KMP/04/07_shift_packet_transfer.pdf\endcsname{7}
\expandafter\def\csname KMF/04/08_elliptic_packet_transfer.pdf\endcsname{8}%
\expandafter\def\csname KMP/04/08_elliptic_packet_transfer.pdf\endcsname{8}

\expandafter\def\csname KMF/04/figures/01_seed_operator_grammar.pdf\endcsname{1}%
\expandafter\def\csname KMP/04/figures/01_seed_operator_grammar.pdf\endcsname{1}
\expandafter\def\csname KMF/04/figures/02_transfer_block_norms.pdf\endcsname{2}%
\expandafter\def\csname KMP/04/figures/02_transfer_block_norms.pdf\endcsname{2}
\expandafter\def\csname KMF/04/figures/03_cyclic_rank_profiles.pdf\endcsname{3}%
\expandafter\def\csname KMP/04/figures/03_cyclic_rank_profiles.pdf\endcsname{3}
\expandafter\def\csname KMF/04/figures/04_semisimple_seed_rank.pdf\endcsname{4}%
\expandafter\def\csname KMP/04/figures/04_semisimple_seed_rank.pdf\endcsname{4}
\expandafter\def\csname KMF/04/figures/05_path_graph_seed_rank.pdf\endcsname{5}%
\expandafter\def\csname KMP/04/figures/05_path_graph_seed_rank.pdf\endcsname{5}
\expandafter\def\csname KMF/04/figures/06_cycle_graph_seed_rank.pdf\endcsname{6}%
\expandafter\def\csname KMP/04/figures/06_cycle_graph_seed_rank.pdf\endcsname{6}
\expandafter\def\csname KMF/04/figures/07_shift_packet_transfer.pdf\endcsname{7}%
\expandafter\def\csname KMP/04/figures/07_shift_packet_transfer.pdf\endcsname{7}
\expandafter\def\csname KMF/04/figures/08_elliptic_packet_transfer.pdf\endcsname{8}%
\expandafter\def\csname KMP/04/figures/08_elliptic_packet_transfer.pdf\endcsname{8}

\let\KMOriginalGraphics\includegraphics
\DeclareDocumentCommand{\KMchaptergraphic}{O{}m}{%
  \ifcsname KMF/04/#2\endcsname
    \typeout{KMF:04:\csname KMF/04/#2\endcsname}%
    \csname KMpacked/fig04-\csname KMF/04/#2\endcsname\endcsname{#1}%
  \else
    \PackageError{Volume}{Unknown graphic #2 in work 04}{Check the figure map.}%
  \fi
}

\KMflexfloats
\hypertarget{work04}{}\label{work04}\pdfbookmark[1]{04. Projector Resolved Seed Calculus I — Typed operator systems, seed rank, and exact packet coordinates}{workmark04}

\hypersetup{pageanchor=true}

\maketitle
\begin{abstract}
We use seed rank to measure the number of starting vectors needed to generate a given object. Packet coordinates describe the components of those vectors and the operators between the components.

The construction starts with a typed operator grammar and a concrete realization of that grammar. From there we study generated hulls, presentations by seeds and relations, and the number of generators required by a module. The generator results include reduction modulo the Jacobson radical, the semisimple multiplicity formula over division rings, and the formula for a single operator over an arbitrary field.

We then resolve vectors and operators using complete families of idempotents. Finite packet reconstruction is exact. Countable reconstruction requires the stated convergence assumptions. Transfer blocks record the action from each input packet to each output packet, and their multiplication exposes both admissible paths and cancellation. Later sections develop quotient descent, coordinate changes, completion, and transport through realization functors.

Worked quiver, coordinate ring, matrix, graph, and shift models show how the same language is used in different settings. In the \hyperlink{plate46}{\emph{Visual Supplement}} we give the calculations for these models. The written proofs and the imported classical results retain their stated hypotheses.
\end{abstract}

\par\Needspace{5\baselineskip}
\begingroup\small\setstretch{1.0}\tableofcontents\endgroup
\par

%
\section*{Reader's orientation}

We state the hypotheses of each result explicitly and identify the
classical theorems used in its proof. Counterexamples indicate where
a proposed implication fails.

\begin{readerroadmap}
The argument has four stages. Reading them in order makes the later examples easier to follow.
\begin{enumerate}
\item \textbf{Grammar and realization.}  Specify which compositions of operators are legal, then distinguish that abstract syntax from the operators that actually act on a chosen space.
\item \textbf{Generation.}  Choose one or more seeds and ask which part of the realization is generated by their operator orbits.  The minimal number of required seeds is the seed rank.
\item \textbf{Packet coordinates.}  Resolve the space by a complete family of idempotents.  Every vector and every operator then has exact packet coordinates.
\item \textbf{Transport.}  Study how those coordinates behave under products, graphs, morphisms, quotients, completion, and realization functors.
\end{enumerate}
The first two layers describe what can be generated.  The last two describe how the generated object is resolved and transported.
\end{readerroadmap}

\subsection*{The basic conceptual chain}
\ConceptChain{\(\begin{gathered}
\text{typed grammar}\longrightarrow\text{realized algebra}\longrightarrow\text{seed hull}\\[.45em]
\longrightarrow\text{seed rank}\longrightarrow\text{packet coordinates}\\[.45em]
\longrightarrow\text{transfer blocks}\longrightarrow\text{functorial realization}.
\end{gathered}\)}

Each object in this chain has a different role.  A grammar is a presentation of allowed operator words.  A realized algebra is the image of that grammar in an endomorphism algebra.  A seed hull is an orbit span inside one particular module.  A packet system is an exact coordinate decomposition and need not be orthogonal.  A realization functor is required to preserve a declared mathematical profile, not merely the vocabulary.

\subsection*{Four questions we answer here}
\begin{center}
\begin{tabularx}{0.96\textwidth}{@{}>{\raggedright\arraybackslash}p{0.20\textwidth}Y Y@{}}
\toprule
\textbf{Question} & \textbf{Formal object} & \textbf{Principal answer}\\
\midrule
What operations are legal? & Quiver with relations or a unital operator algebra & Typed realizations are modules over the quotient path algebra.\\
What can a finite seed family generate? & Evaluation map \(A^{\oplus r}\to M\) & The generated hull is a quotient of a finite free module.\\
How many seeds are required? & \(\srank_A(M)\) & For a finitely generated module, pass to \(M/\Jac(A)M\). When the quotient algebra is semisimple Artinian, compute its simple multiplicities.\\
How are vectors and operators resolved? & Complete idempotents \((P_\alpha)\) & \(X\cong\bigoplus_\alpha P_\alpha X\) and \(T\leftrightarrow(P_\beta TP_\alpha)\).\\
\bottomrule
\end{tabularx}
\end{center}

\subsection*{Notation map}
\begingroup\small
\begin{center}
\begin{longtable}{@{}p{0.19\textwidth}p{0.27\textwidth}p{0.48\textwidth}@{}}
\toprule
\textbf{Symbol} & \textbf{Name} & \textbf{Meaning}\\
\midrule
\endhead
\(\mathfrak G=(Q,I)\) & Typed grammar & A quiver with finite vertex set and a two-sided ideal of source and target compatible relations.\\
\(\Lambda_{\mathfrak G}\) & Grammar algebra & The quotient path algebra \(\bbk Q/I\).\\
\(\A_X\) & Realized algebra & The image of the grammar algebra in \(\End_{\bbk}(|X|)\).\\
\(S\subseteq M\) & Seed family & The vectors from which the operator orbit is generated.\\
\(\Hull_A(S)\) & Generated hull & The submodule \(AS\), or its declared topological closure.\\
\(\srank_A(M)\) & Seed rank & The smallest cardinality of a generating family. A finite value is the minimum number of seeds.\\
\(\Pcal=(P_\alpha)\) & Packet system & Pairwise annihilating idempotents summing to the identity.\\
\(X_\alpha\) & Packet space & The range \(P_\alpha X\).\\
\(\mathcal A_{\Pcal}\) & Analysis & The map \(x\mapsto(P_\alpha x)_\alpha\).\\
\(\mathcal S_{\Pcal}\) & Synthesis & The map \((x_\alpha)\mapsto\sum_\alpha x_\alpha\).\\
\(T_{\beta\alpha}\) & Transfer block & The source and target block \(P_\beta TP_\alpha:X_\alpha\to X_\beta\).\\
\(\Supp_{\Pcal}(x)\) & Packet support & The packet indices on which \(x\) has a nonzero coordinate.\\
\(\psrank\) & Rank for seeds confined to individual packets & The minimal number of generating seeds each supported in a single packet.\\
\bottomrule
\end{longtable}
\end{center}
\endgroup

\subsection*{Small examples to keep in view}
The following small systems recur throughout the explanatory boxes. We return to these systems in the worked examples.

\begin{microexample}[title={R1: one operator with several primary blocks}]
Let \(T\) act on a finite-dimensional vector space.  Regard \(X\) as a \(\bbk[t]\)-module by \(t\cdot x=Tx\).  If \(T\) has three Jordan blocks for the same eigenvalue, then three seeds are necessary and sufficient for that primary component.  The largest number of blocks over any irreducible polynomial is the seed rank.
\end{microexample}

\begin{microexample}[title={R2: a matrix algebra with multiplicity}]
Let \(A=M_2(\bbk)\) act diagonally on \(M=(\bbk^2)^{\oplus3}\).  One seed can contribute at most two independent multiplicity directions, because the regular module contains two copies of the simple module.  Hence
\[
\srank_A(M)=\left\lceil\frac{3}{2}\right\rceil=2.
\]
This is the simplest nontrivial instance of the semisimple multiplicity formula.
\end{microexample}

\begin{microexample}[title={R3: an exact but oblique packet split}]
On \(X=\bbk^2\), set
\[
P_1=\begin{pmatrix}1&-1\\0&0\end{pmatrix},
\qquad
P_2=\begin{pmatrix}0&1\\0&1\end{pmatrix}.
\]
Then \(P_i^2=P_i\), \(P_1P_2=P_2P_1=0\), and \(P_1+P_2=I\).  The ranges form a direct sum, but over \(\mathbb R\) the projectors are not orthogonal in the Euclidean inner product.  Exact reconstruction and numerical conditioning are therefore separate questions.
\end{microexample}

\begin{microexample}[title={R4: a directed packet system}]
Let \(X=X_1\oplus X_2\oplus X_3\).  Suppose the generating operators permit transfers \(1\to2\) and \(2\to3\), with no path entering packet \(1\).  Packet \(1\) is the unique source component.  If the corner action on \(X_1\) is cyclic and the propagation hypotheses of \cref{w04:thm:source-component-rank} hold, one seed in \(X_1\) can generate all three packets.
\end{microexample}

\subsection*{Suggested reading paths}
\begin{itemize}
\item For the minimal algebraic foundation, read Sections 1 to 5, then Sections 7 and 8.
\item For finite-dimensional representation theory, concentrate on Sections 4 to 6.
\item For signal, wavelet, or quantum applications, read Sections 7 and 8 and the results on tensor products carefully.
\item For graphs and applications involving residual transport, read Sections 8 to 10.
\item For later categorical claims, read Sections 10 and 11 together with the final semantic-realization criterion.
\end{itemize}

\begin{warningbox}
We do not claim that every useful decomposition is automatically discovered, that every packet split is numerically stable, or that exact coordinates solve a nonlinear problem.  Here we establish the linear language and its exact transport laws. We leave refinement, obstruction theory, nonlinear trees, arithmetic valuations, and continuum limits to later developments.
\end{warningbox}

\par

%
\section{Coefficient conventions, logical status, and scope}
\begin{readerroadmap}
We first set out the conventions used throughout this chapter. We explain when a statement concerns algebra, when topology enters the argument, which results are taken as classical input, and how the statement identifiers relate the results of this chapter to later arguments.  Keeping these settings distinct makes the hypotheses of each result easier to follow.
\end{readerroadmap}
\subsection{Ambient regimes and theorem records}

\begin{definition}[Coefficient and module regimes]
\label{w04:def:coefficient-regime}
All modules are left modules unless stated otherwise.  The algebraic regime consists of a unital ring $A$ and a unital left module $M$ over $A$.  When linear dimensions, tensor products, quivers, or operator blocks are used, $A$ is a unital algebra over $\bbk$, where $\bbk$ is a field, and $M$ is a vector space over $\bbk$.  The topological regime consists of a Hausdorff topological vector space over a complete valued field, together with a unital algebra of continuous linear operators.  Every infinite sum, completion, quotient topology, and closure below is interpreted only in the regime explicitly declared in its statement.
\end{definition}
\RecordID{PSC-I-D-COEFFICIENT-REGIME}
\paragraph{Conventions for empty families.} For finite families of nonnegative integers we use $\max\varnothing=0$. The height of an empty finite partially ordered set is $0$, as is the height of a nonempty poset with no strict comparable pair. Thus the height in the theorem for the support preorder counts strict steps.

\begin{definition}[Canonical theorem record]
\label{w04:def:theorem-record}
A canonical theorem record is the tuple
\[
(\mathrm{ID},\mathrm{status},\mathrm{hypotheses},\mathrm{statement},
\mathrm{dependencies},\mathrm{proof},\mathrm{exports},\mathrm{boundary}).
\]
A downstream paper cites the stable record ID.  A domain specialization may add domain hypotheses, but we may apply the general results of this chapter directly.
\end{definition}
\RecordID{PSC-I-D-THEOREM-RECORD}

\begin{boundary}[Symbolic scope]
\label{w04:bnd:symbolic-scope}
We prove the algebraic and topological statements below. We do not assert historical novelty, independent external certification, automatic discovery of useful packet systems, nonlinear obstruction theory, multilevel refinement, arithmetic congruences, quantum gravity, automorphy, or local or global Langlands reciprocity.
\end{boundary}
\RecordID{PSC-I-B-SYMBOLIC-SCOPE}

\section{Typed operator grammars, realizations, and seed systems}
\begin{readerroadmap}
An operator grammar describes which compositions are allowed and which relations they satisfy.  A realization gives this syntax a concrete action on vector spaces.  Its realized algebra consists of the operators that actually occur in that action.  We can then ask which vectors serve as seeds.
\end{readerroadmap}
\subsection{Typed syntax and module realizations}

For the classical relation between quivers and algebras, see
\cite[Chapter~II]{w04:assemSimsonSkowronski2006}.

\begin{definition}[Typed operator grammar]
\label{w04:def:typed-grammar}
Let $Q=(Q_0,Q_1,s,t)$ be a quiver with finite vertex set.  A typed operator grammar over $\bbk$ is a pair
\[
\mathfrak G=(Q,I),
\]
where $I\triangleleft \bbk Q$ is an ideal on both sides generated by linear combinations over $\bbk$ of paths having common source and common target.  Write
\[
\Lambda_{\mathfrak G}:=\bbk Q/I.
\]
A realization of $\mathfrak G$ is a family $(X_v)_{v\in Q_0}$ and linear maps
\[
X_a:X_{s(a)}\longrightarrow X_{t(a)}
\qquad(a\in Q_1)
\]
that annihilate every relation in $I$.  A morphism $f:X\to Y$ of realizations is a family of linear maps $f_v:X_v\to Y_v$ satisfying
\[
f_{t(a)}X_a=Y_af_{s(a)}
\qquad(a\in Q_1).
\]
\end{definition}
\RecordID{PSC-I-D-TYPED-GRAMMAR}

\begin{definition}[Realization on a single space]
\label{w04:def:collapsed-realization}
For a typed realization $X$, define its realization on a single space by
\[
|X|:=\bigoplus_{v\in Q_0}X_v.
\]
Every vertex idempotent acts as a coordinate projector on $|X|$, and every path acts as a block operator from its source space to its target space.
\end{definition}
\RecordID{PSC-I-D-COLLAPSED-REALIZATION}

\begin{theorem}[Typed realization and module equivalence]
\label{w04:thm:typed-module-equivalence}
The category of realizations of $\mathfrak G$ is equivalent to the category of unital left modules over $\Lambda_{\mathfrak G}$.  Explicitly, a realization $X$ determines the collapsed space $|X|$ of \cref{w04:def:collapsed-realization}
with the vertex idempotent $e_v$ acting as the coordinate projector onto $X_v$ and each arrow acting in the block between its declared source and target.  Conversely, a unital module $M$ over $\Lambda_{\mathfrak G}$ determines the realization
\[
M_v=e_vM,
\qquad
M_a(x)=ax.
\]
The two constructions are inverse up to canonical natural isomorphism.
\end{theorem}
\RecordID{PSC-I-T-TYPED-MODULE-EQUIVALENCE}
\Depends{PSC-I-D-TYPED-GRAMMAR.}

\begin{proof}
Because $Q_0$ is finite, $1=\sum_{v\in Q_0}e_v$ in $\bbk Q$, the $e_v$ are pairwise orthogonal, and the same identities hold in $\Lambda_{\mathfrak G}$.  Given a realization, define the action of a path by composition of its arrow maps and extend linearly.  Every element of $I$ acts as zero, so the action factors through $\Lambda_{\mathfrak G}$.  The vertex idempotents give
\[
|X|=\bigoplus_v e_v|X|=\bigoplus_vX_v.
\]
Conversely, if $M$ is unital, then
\[
M=1M=\sum_ve_vM.
\]
Orthogonality makes the sum direct.  For an arrow $a:v\to w$, the identities $a=e_wae_v$ imply
\[
a(e_vM)\subseteq e_wM.
\]
The relations in $I$ act as zero because $M$ is a module over $\Lambda_{\mathfrak G}$.  Applying both constructions returns the original vertex spaces and arrow maps, or the original module decomposition, through the evident identity maps.  These identifications commute with morphisms, giving an equivalence of categories.
\end{proof}

\begin{interpretation}
The equivalence does not claim that a quiver presentation is unique.  It says that once a grammar is fixed, working with typed arrows and working with a module over the quotient path algebra carry the same information.  The typed description is often easier for constructing an operator system.  The module description is often easier for proving generation and quotient theorems.
\end{interpretation}

\begin{microexample}[title={A grammar with two vertices}]
Take two vertices and one arrow \(a:1\to2\).  A realization is simply a pair of spaces and a linear map
\[
X_1\xrightarrow{\,X_a\,}X_2.
\]
After collapse, \(|X|=X_1\oplus X_2\), the vertex idempotents are the two coordinate projectors, and \(a\) is a single block outside the diagonal.  This elementary case already contains the viewpoint of packets and transfer blocks used later.
\end{microexample}

\subsection{The realized action and faithful reduction}
\begin{definition}[Realized operator algebra]
\label{w04:def:realized-algebra}
For a realization $X$, the realized operator algebra is
\[
\A_X:=\im\!\left(\Lambda_{\mathfrak G}\longrightarrow\End_{\bbk}(|X|)\right).
\]
It records the actual operators in the realization and may be a proper quotient of the abstract grammar algebra.
\end{definition}
\RecordID{PSC-I-D-REALIZED-ALGEBRA}

\begin{proposition}[Action factorization and hull invariance]
\label{w04:prop:action-factorization}
Let $S\subseteq |X|$.  The generated submodule under the grammar algebra equals the generated submodule under the realized operator algebra:
\[
\Lambda_{\mathfrak G}S=\A_XS.
\]
Consequently, every statement about seed rank depends only on the realized action, not on redundant relations in a chosen presentation of the grammar.
\end{proposition}
\RecordID{PSC-I-P-ACTION-FACTORIZATION}
\Depends{PSC-I-D-REALIZED-ALGEBRA.}

\begin{proof}
The action map $\rho:\Lambda_{\mathfrak G}\twoheadrightarrow\A_X$ is surjective by definition and satisfies $\lambda s=\rho(\lambda)s$.  Hence every grammar orbit vector lies in $\A_XS$.  The reverse inclusion holds because every element of $\A_X$ is $\rho(\lambda)$ for some $\lambda$.
\end{proof}

\begin{keyidea}
Replacing the abstract grammar algebra by its image \(\A_X\) removes syntax that acts as zero.  This is a faithful reduction of the action.  It does not change any orbit, hull, or computation of seed rank.
\end{keyidea}

\subsection{Seeds, addressed hulls, and natural presentations}
\begin{definition}[Linear seed system]
\label{w04:def:seed-system}
A linear seed system is a tuple
\[
\mathfrak S=(X,\A,S,\Pcal,\tau),
\]
where $X$ is a unital left module over $\A$, $\A$ is fixed independently of the target element, $S=(s_1,\ldots,s_r)$ is a finite distinguished seed family, $\Pcal$ is either empty or a declared packet system, and $\tau$ is either the algebraic convention or a specified Hausdorff topology in which the declared operator action is continuous.
\end{definition}
\RecordID{PSC-I-D-SEED-SYSTEM}

\begin{definition}[Generated hull]
\label{w04:def:generated-hull}
For $S\subseteq X$, define
\[
\Hull_{\A}(S):=\sum_{s\in S}\A s.
\]
In the topological regime define
\[
\Hull_{\A,\tau}(S):=\cl{\Hull_{\A}(S)}^{\,\tau}.
\]
For a singleton $S=\{s\}$, write $\Hull_{\A}(s)$.
\end{definition}
\RecordID{PSC-I-D-GENERATED-HULL}

The algebraic hull uses finite sums of addressed seed vectors.  In the topological setting, taking its closure may add limits that no finite expression reaches.  Thus algebraic generation and dense generation answer different questions, even when they use the same seeds and operators.

\begin{definition}[Natural presentation]
\label{w04:def:natural-presentation}
A seed presentation is natural relative to a declared grammar when the primitive operators and relations are fixed independently of the target, the relation system is finite or effectively enumerable, the topology is intrinsic to the realization, no primitive operator directly stores the complete target, and the presentation exposes a reusable invariant, theorem, or computation not encoded by a primitive chosen for the target.
\end{definition}
\RecordID{PSC-I-D-NATURAL-PRESENTATION}

\begin{proposition}[Algebra generation and module generation are distinct]
\label{w04:prop:algebra-module-generation}
Every nonzero unital algebra $A$, regarded as a left module over itself, has
\[
\srank_A(A)=1,
\]
with cyclic seed $1_A$.  This conclusion is independent of the number of algebra generators required to present $A$ as an algebra.
\end{proposition}
\RecordID{PSC-I-P-ALGEBRA-MODULE-GENERATION}
\Depends{PSC-I-D-GENERATED-HULL.}

\begin{proof}
For every $a\in A$, one has $a=a1_A$.  Hence $A1_A=A$.  The number of operations needed to generate $A$ as an algebra is a different invariant and does not enter the module calculation.
\end{proof}

\begin{boundary}[Operators chosen for a target]
\label{w04:bnd:target-dependent-operators}
For a fixed seed $s$ and target $x$, the existence of a specially defined operator $A_x$ satisfying $A_xs=x$ does not establish a natural seed calculus unless $A_x$ belongs to a grammar fixed independently of the target satisfying \cref{w04:def:natural-presentation}.
\end{boundary}
\RecordID{PSC-I-B-TARGET-DEPENDENT-OPERATORS}

\begin{warningbox}
An operator may be chosen because it sends the current seed to a desired target.  Such a choice proves only an existence statement for that one target unless the operator already belongs to the fixed algebra.  The algebra must be declared before the question of seed rank is asked.  Otherwise the acting system changes with the answer one wants to obtain.
\end{warningbox}

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=0.96\textwidth]{01_seed_operator_grammar.pdf}
\caption{Schematic organization of the seed, operator, relation, and reconstruction data. This is a guide to the presentation, not an additional formal theorem.}
\label{w04:fig:grammar}
\end{figure}

\section{Free presentations by seeds and relations}
\begin{readerroadmap}
A seed family gives a canonical map from a finite free module.  The generated hull is exactly its image, and the relations among addressed seeds form the kernel.  We thus obtain a presentation by generators and relations. For background on free modules, see \cite{w04:lam1999modules}.
\end{readerroadmap}
\subsection{Finite free covers}
\begin{definition}[Seed evaluation map]
\label{w04:def:seed-evaluation}
Let $A$ be a unital ring, let $M$ be a left module over $A$, and let $S=(s_1,\ldots,s_r)\in M^r$.  Define the linear map over $A$
\[
\varepsilon_S:A^{\oplus r}\longrightarrow M,
\qquad
(a_1,\ldots,a_r)\longmapsto\sum_{j=1}^{r}a_js_j.
\]
\end{definition}
\RecordID{PSC-I-D-SEED-EVALUATION}

\begin{theorem}[Finite free presentation]
\label{w04:thm:free-presentation}
For the map in \cref{w04:def:seed-evaluation},
\[
\im\varepsilon_S=\Hull_A(S),
\qquad
N_S:=\Ker\varepsilon_S\leq A^{\oplus r},
\]
and the induced map is an isomorphism of left modules over $A$
\[
\boxed{A^{\oplus r}/N_S\cong\Hull_A(S).}
\]
Consequently, $S$ generates $M$ if and only if $\varepsilon_S$ is surjective.
\end{theorem}
\RecordID{PSC-I-T-FREE-PRESENTATION}
\Depends{PSC-I-D-SEED-EVALUATION and the first isomorphism theorem.}
\Exports{All later free seed presentations.}

\begin{proof}
The image consists exactly of finite sums $\sum_ja_js_j$, which is $\Hull_A(S)$.  Because $\varepsilon_S$ is linear over $A$, its kernel is a left submodule.  The first isomorphism theorem gives
\[
A^{\oplus r}/N_S\cong\im\varepsilon_S=\Hull_A(S).
\]
The final equivalence is the equality $\im\varepsilon_S=M$.
\end{proof}

\begin{interpretation}
The theorem converts the geometric language of addressed seed orbits into the algebraic language of generators and relations.  A word in the operators is represented by an element of the free module.  Two addressed expressions represent the same vector exactly when their difference lies in the kernel.  The generated hull is therefore not merely spanned by the free module.  It is its canonical quotient.
\end{interpretation}

\begin{microexample}[title={A cyclic nilpotent chain}]
Let \(A=\bbk[t]\) and \(M=\bbk[t]/(t^3)\).  The residue class \(s=[1]\) is one seed and
\[
\varepsilon_s:A\to M,
\qquad
f(t)\mapsto f(t)[1]
\]
has kernel \((t^3)\).  Hence \(M\cong A/(t^3)\), and the addressed vectors \(s,ts,t^2s\) are the visible orbit chain.
\end{microexample}

\begin{corollary}[Characterization by minimal free covers]
\label{w04:cor:minimal-free-cover}
For every finitely generated left module $M$ over $A$,
\[
\boxed{
\srank_A(M)=\min\{r\geq0:\text{there exists a surjection }A^{\oplus r}\twoheadrightarrow M\}.
}
\]
\end{corollary}
\RecordID{PSC-I-C-MINIMAL-FREE-COVER}
\Depends{PSC-I-T-FREE-PRESENTATION.}

\begin{proof}
A seed family of size $r$ gives a surjection by \cref{w04:thm:free-presentation}.  Conversely, the images of the standard basis vectors under any surjection $A^{\oplus r}\twoheadrightarrow M$ form a generating family of size at most $r$.
\end{proof}

\begin{corollary}[Presentation with one seed]
\label{w04:cor:one-seed-presentation}
For $s\in M$, the annihilator
\[
\operatorname{Ann}_A(s):=\{a\in A:as=0\}
\]
is a left ideal and
\[
\boxed{A/\operatorname{Ann}_A(s)\cong\Hull_A(s).}
\]
\end{corollary}
\RecordID{PSC-I-C-ONE-SEED-PRESENTATION}
\Depends{PSC-I-T-FREE-PRESENTATION.}

\begin{proof}
The evaluation map for one seed is $a\mapsto as$.  Its kernel is $\operatorname{Ann}_A(s)$, which is therefore a left ideal, and \cref{w04:thm:free-presentation} gives the quotient isomorphism.
\end{proof}

\subsection{One seed and the distinction between module and algebra relations}
\begin{proposition}[Criterion for the annihilator to be an ideal on both sides]
\label{w04:prop:two-sided-annihilator}
For $s\in M$, the left ideal $L=\operatorname{Ann}_A(s)$ is an ideal on both sides if and only if
\[
L\,\Hull_A(s)=0.
\]
If $s$ is cyclic, these conditions are equivalent to
\[
\operatorname{Ann}_A(s)=\operatorname{Ann}_A(M).
\]
\end{proposition}
\RecordID{PSC-I-P-ANNIHILATOR-TWO-SIDED}
\Depends{PSC-I-C-ONE-SEED-PRESENTATION.}

\begin{proof}
The left ideal $L$ is an ideal on both sides exactly when $ab\in L$ for every $a\in L$ and $b\in A$.  This is equivalent to
\[
0=(ab)s=a(bs)
\qquad(a\in L,\ b\in A).
\]
By additivity, the last identity is equivalent to $L\Hull_A(s)=0$.

If $s$ is cyclic, then $\Hull_A(s)=M$.  Hence the preceding condition is $L\subseteq\operatorname{Ann}_A(M)$.  The reverse inclusion always holds because an operator annihilating all of $M$ annihilates $s$.  Thus equality follows.  Conversely, $\operatorname{Ann}_A(M)$ is an ideal on both sides, so equality implies that $L$ is an ideal on both sides.
\end{proof}

\begin{microexample}[title={Why a seed annihilator need not be an ideal on both sides}]
Let \(A=M_2(\bbk)\) act on \(M=\bbk^2\), and let \(s=e_1\).  Then \(\operatorname{Ann}_A(s)\) consists of matrices whose first column is zero.  It is a left ideal because left multiplication preserves a zero first column.  It is not generally a right ideal.  Thus the natural quotient for one seed is a quotient of the left regular module, not automatically a quotient algebra.
\end{microexample}

\subsection{Topological completion of a presentation}
\begin{theorem}[Completion of a dense free presentation]
\label{w04:thm:completed-presentation}
Let $X$ be a complete Hausdorff locally convex space, let $\A\subseteq\End(X)$ act continuously, and let $S=(s_1,\ldots,s_r)$.  Put
\[
E:=\A^{\oplus r}/N_S
\]
algebraically and let $j:E\to X$ be the injective map induced by $\varepsilon_S$.  Give $E$ the locally convex topology transported from $j(E)$, equivalently the topology generated by
\[
\widetilde p(e):=p(j(e))
\]
for the continuous seminorms $p$ on $X$.  Every $a\in\A$ acts continuously on $E$ in the transported topology and therefore extends to $\widehat E$.  If $\Hull_{\A}(S)$ is dense in $X$, then $j$ extends uniquely to a topological isomorphism of modules over $\A$
\[
\boxed{\widehat E\cong X.}
\]
\end{theorem}
\RecordID{PSC-I-T-COMPLETED-PRESENTATION}
\Depends{PSC-I-T-FREE-PRESENTATION and uniqueness of Hausdorff completion.}

\begin{proof}
By \cref{w04:thm:free-presentation}, $j$ is an algebraic isomorphism of modules over $\A$ from $E$ onto $\Hull_{\A}(S)$.  The transported seminorms make it a topological isomorphism onto that subspace.  For $a\in\A$ and a continuous seminorm $p$ on $X$, continuity of $a:X\to X$ supplies continuous seminorms controlling $p(aj(e))$, so the induced action on $E$ is continuous and extends uniquely to $\widehat E$.  The subspace is dense by hypothesis.  A Cauchy net in $E$ is mapped to a Cauchy net in $X$, which converges because $X$ is complete.  This defines a continuous extension $\widehat j:\widehat E\to X$.  For any $x\in X$, choose a net $(e_\lambda)$ in $E$ with $j(e_\lambda)\to x$.  The transported topology makes $(e_\lambda)$ Cauchy, so it converges to some $\xi\in\widehat E$, and continuity gives $\widehat j(\xi)=x$.  Thus $\widehat j$ is surjective.  If $\widehat j(\xi)=0$, represent $\xi$ by a Cauchy net $(e_\lambda)$.  Then $j(e_\lambda)\to0$, so every defining seminorm $\widetilde p(e_\lambda)$ tends to zero.  Thus $e_\lambda\to0$ in the completion and $\xi=0$.  Hence $\widehat j$ is bijective.  Its inverse is continuous by the universal property of completion, or directly because the topology on $E$ was transported from $X$.
\end{proof}

The topology in this completion theorem comes from the realized image.  It is not an independently chosen topology on the free algebra.  This choice ensures that the completion recovers the given space, while leaving separate the question of whether another natural topology on the grammar produces the same completion.

\begin{sectionrecap}
A seed family always gives a free presentation of its hull.  The kernel stores all linear relations among addressed seed words.  One seed gives a cyclic module, but only special annihilators permit an algebra quotient.  Dense generation is handled by completing the presented image rather than by silently replacing algebraic span with closure.
\end{sectionrecap}

\section{Seed rank and functorial calculus}

\begin{readerroadmap}
For a finitely generated module, seed rank is the smallest number of seeds needed to generate it.  We first examine how this number behaves when the acting algebra changes or the module is replaced by a quotient.  We then give bounds for exact sequences, direct sums, and tensor products.  Quotients with simple actions provide useful witnesses for lower bounds.
\end{readerroadmap}
\subsection{Definition, cyclicity, and monotonicity}

\begin{definition}[Seed rank]
\label{w04:def:seed-rank}
For a unital left module $M$ over $A$, define
\[
\srank_A(M):=\min\{|S|:AS=M\}.
\]
For a topological module $(X,\tau)$, define
\[
\srank_{\A,\tau}(X):=\min\{|S|:\cl{\A S}^{\,\tau}=X\}.
\]
Set $\srank_A(0)=0$.  When the value is finite, it is the minimal number of module generators.
\end{definition}
\RecordID{PSC-I-D-SEED-RANK}

\begin{proposition}[Cyclic characterization]
\label{w04:prop:cyclic-characterization}
For $M\neq0$,
\[
\srank_A(M)=1
\quad\Longleftrightarrow\quad
M\text{ contains a cyclic vector}.
\]
\end{proposition}
\RecordID{PSC-I-P-CYCLIC-CHARACTERIZATION}
\Depends{PSC-I-D-SEED-RANK.}

\begin{proof}
Both conditions say that there is $m\in M$ with $Am=M$.
\end{proof}

\begin{proposition}[Monotonicity under enlargement of the acting algebra]
\label{w04:prop:acting-algebra-monotonicity}
Let $B\subseteq A\subseteq\End_{\bbk}(X)$ be unital operator algebras with the same identity.  Then
\[
\boxed{\srank_A(X)\leq\srank_B(X).}
\]
The same statement holds for topological seed rank when both algebras act continuously.
\end{proposition}
\RecordID{PSC-I-P-ACTING-ALGEBRA-MONOTONICITY}
\Depends{PSC-I-D-SEED-RANK.}

\begin{proof}
For every $S\subseteq X$, one has $BS\subseteq AS$.  Hence every generating family over $B$ is also a generating family over $A$.  Taking closures gives the topological statement.
\end{proof}

\begin{interpretation}
Enlarging the acting algebra can only create more orbit directions, so it can only lower the number of seeds required.  This is why every statement about seed rank must name the acting algebra.  The same vector space may be cyclic for a large algebra and require many seeds for a smaller one.
\end{interpretation}

\subsection{Quotients, isomorphisms, and exact sequences}
\begin{theorem}[Quotient monotonicity]
\label{w04:thm:quotient-monotonicity}
Let $\varphi:A\to B$ be a unital ring homomorphism and let
\[
\Phi:M\twoheadrightarrow N
\]
be a surjective additive map satisfying
\[
\Phi(am)=\varphi(a)\Phi(m)
\qquad(a\in A,\ m\in M).
\]
Then
\[
\boxed{\srank_B(N)\leq\srank_A(M).}
\]
If $M$ and $N$ are topological modules, $\Phi$ is continuous and surjective, and the actions are continuous, then
\[
\srank_{B,\tau_N}(N)\leq\srank_{A,\tau_M}(M).
\]
\end{theorem}
\RecordID{PSC-I-T-QUOTIENT-MONOTONICITY}
\Depends{PSC-I-D-GENERATED-HULL and PSC-I-D-SEED-RANK.}
\Exports{All quotient lower bounds and realization inequalities.}

\begin{proof}
Let $S$ generate $M$.  For every $n\in N$, choose $m\in M$ with $\Phi(m)=n$ and write $m=\sum_ia_is_i$.  Then
\[
n=\sum_i\varphi(a_i)\Phi(s_i),
\]
so $\Phi(S)$ generates $N$.

For the topological statement, let $S$ generate $M$ densely.  Given $n=\Phi(m)$, choose a net $m_\lambda\in AS$ converging to $m$.  Continuity gives
\[
\Phi(m_\lambda)\longrightarrow n,
\]
and every $\Phi(m_\lambda)$ lies in $B\Phi(S)$.  Thus $B\Phi(S)$ is dense in $N$.
\end{proof}

\begin{microexample}[title={A quotient can strictly lower seed rank}]
Let \(A=\bbk\) act by scalars on \(M=\bbk^3\).  Then \(\srank_A(M)=3\).  Quotienting by a subspace of dimension one gives a scalar module of dimension two, whose seed rank is \(2\).  Quotient monotonicity is therefore often strict.
\end{microexample}

\begin{corollary}[Isomorphism invariance]
\label{w04:cor:isomorphism-invariance}
An intertwining module isomorphism preserves algebraic seed rank.  A topological intertwining isomorphism preserves topological seed rank.
\end{corollary}
\RecordID{PSC-I-C-ISOMORPHISM-INVARIANCE}
\Depends{PSC-I-T-QUOTIENT-MONOTONICITY.}

\begin{proof}
Apply \cref{w04:thm:quotient-monotonicity} to the isomorphism and its inverse.
\end{proof}

\begin{theorem}[Short exact sequence bounds]
\label{w04:thm:exact-sequence-bounds}
Let
\[
0\longrightarrow L\xrightarrow{\iota}M\xrightarrow{\pi}N\longrightarrow0
\]
be a short exact sequence of left modules over $A$.  Then
\[
\boxed{
\srank_A(N)\leq\srank_A(M)
\leq\srank_A(L)+\srank_A(N).
}
\]
\end{theorem}
\RecordID{PSC-I-T-EXACT-SEQUENCE-BOUNDS}
\Depends{PSC-I-T-QUOTIENT-MONOTONICITY.}

\begin{proof}
The lower inequality is quotient monotonicity. For the upper inequality, choose generating families $(\ell_i)_{i\in I}$ of $L$ and $(n_j)_{j\in J}$ of $N$ with the least possible cardinalities. Choose a lift $m_j\in M$ of each $n_j$. For any $m\in M$, a finite subset $F\subseteq J$ and coefficients $a_j\in A$ give
\[
\pi(m)=\sum_{j\in F}a_jn_j.
\]
The vector $m-\sum_{j\in F}a_jm_j$ belongs to $\iota(L)$, so it is a finite linear combination of the $\iota(\ell_i)$. The union of the lifted family and the image of the generating family of $L$ therefore generates $M$. Its cardinality is at most $|I|+|J|$, giving the upper bound. This argument uses finite sums for each vector even when either generating family is infinite.
\end{proof}

\begin{hypothesisguide}
For a short exact sequence, a generating family for \(M\) always maps to a generating family for the quotient.  It need not generate the submodule \(L\).  For the upper bound, choose generators of \(L\) separately and combine them with lifts of quotient generators.
\end{hypothesisguide}

\subsection{Direct sums under shared and independent actions}
\begin{proposition}[Direct sum bounds for a shared action]
\label{w04:prop:shared-direct-sum}
If one algebra $A$ acts diagonally on $M\oplus N$, then
\[
\boxed{
\max\{\srank_A(M),\srank_A(N)\}
\leq\srank_A(M\oplus N)
\leq\srank_A(M)+\srank_A(N).
}
\]
\end{proposition}
\RecordID{PSC-I-P-SHARED-DIRECT-SUM}
\Depends{PSC-I-T-QUOTIENT-MONOTONICITY.}

\begin{proof}
The coordinate projections are intertwining quotients and give the lower bound.  For the upper bound, embed minimal generating families of $M$ as $(m_i,0)$ and of $N$ as $(0,n_j)$. Their union generates by finite sums and has cardinality at most the sum of the two seed ranks.
\end{proof}

\begin{theorem}[Direct sum formula for independent actions]
\label{w04:thm:independent-direct-sum}
Let $M$ be a left module over $A$ and $N$ a left module over $B$.  Under the action of the product algebra
\[
(a,b)(m,n)=(am,bn),
\]
one has
\[
\boxed{
\srank_{A\times B}(M\oplus N)
=
\max\{\srank_A(M),\srank_B(N)\}.
}
\]
\end{theorem}
\RecordID{PSC-I-T-INDEPENDENT-DIRECT-SUM}
\Depends{PSC-I-T-QUOTIENT-MONOTONICITY.}

\begin{proof}
The coordinate projections give the lower bound. Let $r$ be the maximum on the right, regarded as a cardinal, and choose an index set $I$ of cardinality $r$. Choose minimal generating families for $M$ and $N$, index them by subsets of $I$, and fill any unused positions with zeros. Write the resulting families as $(m_i)_{i\in I}$ and $(n_i)_{i\in I}$. For any $m\in M$ and $n\in N$, their finite expressions involve a common finite subset $F\subseteq I$ after zero coefficients have been added. Thus
\[
m=\sum_{i\in F}a_im_i,
\qquad
n=\sum_{i\in F}b_in_i,
\]
and
\[
(m,n)=\sum_{i\in F}(a_i,b_i)(m_i,n_i).
\]
The family of paired vectors generates and has cardinality at most $r$. The empty family handles the case in which both modules are zero.
\end{proof}

\subsection{Tensor generation and witnesses for lower bounds}
\begin{proposition}[Tensor product bound]
\label{w04:prop:tensor-bound}
Let $A$ and $B$ be unital algebras over $\bbk$, let $M$ be a left module over $A$, and let $N$ be a left module over $B$.  Under the natural $A\otimes_{\bbk}B$ action,
\[
\boxed{
\srank_{A\otimes B}(M\otimes_{\bbk}N)
\leq
\srank_A(M)\srank_B(N).
}
\]
\end{proposition}
\RecordID{PSC-I-P-TENSOR-BOUND}
\Depends{PSC-I-D-SEED-RANK.}

\begin{proof}
Choose minimal generating families $(m_i)_{i\in I}$ for $M$ and $(n_j)_{j\in J}$ for $N$. Each vector in either module is a finite linear combination of its generators. Bilinearity therefore expresses every simple tensor as a finite sum of terms
\[
(am_i)\otimes(bn_j)=(a\otimes b)(m_i\otimes n_j).
\]
Simple tensors span the algebraic tensor product, so the family $(m_i\otimes n_j)_{(i,j)\in I\times J}$ generates it. This family has cardinality at most $|I||J|$, which is the claimed bound. The proof also covers an empty generating family, when the corresponding module and tensor product are zero.
\end{proof}

\begin{interpretation}
The tensor product bound is constructive.  Tensor the chosen seed families and act independently in the two factors.  Equality can fail because a single tensor seed may contain several useful components, or because the tensor product algebra acquires additional relations.  Later quantum applications should therefore cite the bound, not assume multiplicativity.
\end{interpretation}

\begin{boundary}[Tensor rank is not generally multiplicative]
\label{w04:bnd:tensor-nonequality}
The inequality in \cref{w04:prop:tensor-bound} can be strict.  Equality requires additional hypotheses on the acting algebras and their module multiplicities and is not exported as a universal law.
\end{boundary}
\RecordID{PSC-I-B-TENSOR-NONEQUALITY}

\begin{proposition}[Monotonicity under extension of scalars]
\label{w04:prop:scalar-extension}
Let \(K/\bbk\) be a field extension, let \(A\) be a unital algebra over \(\bbk\), and let \(M\) be a finitely generated left module over \(A\).  Set
\[
A_K:=K\otimes_{\bbk}A,
\qquad
M_K:=K\otimes_{\bbk}M.
\]
Then
\[
\boxed{
\srank_{A_K}(M_K)\leq\srank_A(M).
}
\]
Every generating family \(S\subseteq M\) extends to the generating family \(1\otimes S\subseteq M_K\).
\end{proposition}
\RecordID{PSC-I-P-SCALAR-EXTENSION-MONOTONICITY}
\Depends{PSC-I-D-SEED-RANK.}
\Exports{Extension of the coefficient field in realizations from arithmetic, quantum theory, and representation theory.}

\begin{proof}
Let \(S=\{s_1,\ldots,s_r\}\) generate \(M\).  Every pure tensor \(\lambda\otimes m\in M_K\) has an expression
\[
m=\sum_{i=1}^r a_is_i,
\]
so
\[
\lambda\otimes m
=
\sum_{i=1}^r(\lambda\otimes a_i)(1\otimes s_i).
\]
Pure tensors span \(M_K\), hence \(1\otimes S\) generates \(M_K\) over \(A_K\).  Taking the minimum over \(S\) proves the inequality.
\end{proof}

\begin{hypothesisguide}
The proposition gives an inequality in one direction.  A smaller generating family found after extending scalars need not descend to the original field.  Descent requires additional structure.  We can therefore conclude monotonicity. Equality would require a further argument.
\end{hypothesisguide}

\subsection{Quotient witnesses for lower bounds}
\begin{definition}[Witness for seed rank]
\label{w04:def:seed-rank-witness}
A surjective intertwiner $\Phi:M\twoheadrightarrow N$ is a witness for seed rank of order $r$ when $\srank(N)=r$.  It certifies $\srank(M)\geq r$.
\end{definition}
\RecordID{PSC-I-D-SEED-RANK-WITNESS}

\begin{proposition}[Scalar quotient witness]
\label{w04:prop:scalar-quotient}
Let $M$ be a module over $A$ with coefficient field $\bbk$.  Suppose $M$ has a quotient $N$ of dimension $r$ on which $A$ acts through a character
\[
\chi:A\longrightarrow\bbk.
\]
Then
\[
\boxed{\srank_A(M)\geq r.}
\]
\end{proposition}
\RecordID{PSC-I-P-SCALAR-QUOTIENT-WITNESS}
\Depends{PSC-I-T-QUOTIENT-MONOTONICITY.}

\begin{proof}
For every $n\in N$, the cyclic submodule $An$ is contained in the scalar span $\bbk n$.  Therefore $q$ seed images span a subspace of dimension at most $q$.  Generating the quotient of dimension $r$ requires at least $r$ seeds.  Quotient monotonicity transfers the lower bound to $M$.
\end{proof}

\begin{sectionrecap}
Seed rank is functorial under quotients and isomorphisms, subadditive across extensions, given by the maximum for independent product actions, and bounded above under tensor products.  Lower bounds come from quotients on which the action simplifies.  Scalar extension cannot increase seed rank, but descent of a reduced seed family is a separate problem.
\end{sectionrecap}

\section{Generator number modulo the Jacobson radical}

\begin{readerroadmap}
For a finitely generated module, Nakayama's lemma allows us to count generators after passing to the quotient by the Jacobson radical.  When the algebra has finite dimension, this quotient is semisimple and its multiplicities give an explicit answer.  We first reduce modulo the radical and then calculate the multiplicities. For the Wedderburn--Artin theorem and Jacobson radical theory, see \cite[pp.~1--47 and 48--100]{w04:lam2001noncommutative}.
\end{readerroadmap}
\subsection{Reduction to the module top}

\begin{classicalinput}[Nakayama lemma]
\label{w04:ci:nakayama}
Let $A$ be a unital ring, let $J\subseteq\Jac(A)$, and let $M$ be a finitely generated left module over $A$.  If $M=N+JM$ for a submodule $N\leq M$, then $M=N$.
\end{classicalinput}
\RecordID{PSC-I-CI-NAKAYAMA}

\begin{theorem}[Generator number is detected modulo the Jacobson radical]
\label{w04:thm:module-top}
Let $A$ be a unital ring, let $J=\Jac(A)$, and let $M$ be a finitely generated left module over $A$.  A family $S\subseteq M$ generates $M$ if and only if its image generates $M/JM$ as a module over $A/J$.  When $A/J$ is semisimple Artinian, this quotient is the usual semisimple top.  No semisimplicity of $A/J$ is required for the general equality.  Consequently,
\[
\boxed{
\srank_A(M)=\srank_{A/J}(M/JM).
}
\]
\end{theorem}
\RecordID{PSC-I-T-MODULE-TOP}
\Depends{PSC-I-CI-NAKAYAMA and PSC-I-T-QUOTIENT-MONOTONICITY.}
\Exports{Generator formulas in finite dimension, quantum multiplicity calculations, and residual deformation modules.}

\begin{proof}
If $S$ generates $M$, its image generates every quotient.  Conversely, suppose the image of $S$ generates $M/JM$ and put $N=AS$.  Then
\[
M=N+JM.
\]
Nakayama's lemma gives $M=N$.  Thus the same finite families generate before and after passage to the top, and the minimal cardinalities agree.
\end{proof}

\begin{interpretation}
The theorem says that nilpotent or radical directions can lengthen orbit chains but cannot reduce the number of independent directions in the module top that must be seeded.  Once the images of the seeds generate \(M/JM\), Nakayama's lemma forces the entire module to be generated.
\end{interpretation}

\begin{microexample}[title={A local nilpotent algebra}]
Let \(A=\bbk[\varepsilon]/(\varepsilon^3)\) and \(M=A^{\oplus2}\).  The radical is \(J=(\varepsilon)\), and
\[
M/JM\cong\bbk^2.
\]
Therefore two seeds are necessary and sufficient.  The extra nilpotent layers \(\varepsilon M\) and \(\varepsilon^2M\) are generated automatically once the two top directions are seeded.
\end{microexample}

\begin{corollary}[Local algebra formula]
\label{w04:cor:local-algebra-formula}
Let $A$ be a local ring with Jacobson radical $J$ and residue division ring $D=A/J$.  For every finitely generated left module $M$ over $A$,
\[
\boxed{
\srank_A(M)=\dim_D(M/JM),
}
\]
where the dimension is that of a left vector space over $D$.
\end{corollary}
\RecordID{PSC-I-C-LOCAL-ALGEBRA-FORMULA}
\Depends{PSC-I-T-MODULE-TOP.}

\begin{proof}
The module $M/JM$ over $A/J$ is a left vector space over $D$.  Its minimal number of generators is its dimension over $D$.
\end{proof}

\subsection{Semisimple multiplicity calculus}
\begin{classicalinput}[Wedderburn and Artin decomposition]
\label{w04:ci:wedderburn}
Every semisimple Artinian ring is isomorphic to a finite product
\[
A\cong\prod_{i=1}^{q}M_{d_i}(D_i)
\]
of full matrix rings over division rings.
\end{classicalinput}
\RecordID{PSC-I-CI-WEDDERBURN-ARTIN}

\begin{lemma}[Multiplicities in the regular module]
\label{w04:lem:regular-multiplicities}
Let
\[
A=\prod_{i=1}^{q}M_{d_i}(D_i)
\]
and let $S_i=D_i^{d_i}$ denote the natural simple left module for the $i$th factor, extended by zero across the other factors.  Then, as a left module over $A$,
\[
\boxed{A\cong\bigoplus_{i=1}^{q}S_i^{\oplus d_i}.}
\]
\end{lemma}
\RecordID{PSC-I-L-REGULAR-MODULE-MULTIPLICITIES}
\Depends{PSC-I-CI-WEDDERBURN-ARTIN.}

\begin{proof}
For one factor $M_d(D)$, let $e_{jj}$ be the diagonal matrix units.  The left regular module decomposes as
\[
M_d(D)=\bigoplus_{j=1}^{d}M_d(D)e_{jj}.
\]
Each minimal left ideal $M_d(D)e_{jj}$ is isomorphic to the natural column module $D^d$.  Taking the direct product of factors gives the stated decomposition.
\end{proof}

\begin{theorem}[Semisimple seed rank formula over arbitrary division rings]
\label{w04:thm:semisimple-seed-rank}
Let
\[
A\cong\prod_{i=1}^{q}M_{d_i}(D_i)
\]
be semisimple Artinian and let
\[
M\cong\bigoplus_{i=1}^{q}S_i^{\oplus m_i}
\]
be a finitely generated left module over $A$.  Then
\[
\boxed{
\srank_A(M)
=
\max_{1\leq i\leq q}
\left\lceil\frac{m_i}{d_i}\right\rceil.
}
\]
If $A$ is any algebra of finite dimension over a field, the same formula applied to the decomposition of $M/\Jac(A)M$ over $A/\Jac(A)$ computes $\srank_A(M)$.
\end{theorem}
\RecordID{PSC-I-T-SEMISIMPLE-SEED-RANK}
\Depends{PSC-I-T-MODULE-TOP, PSC-I-CI-WEDDERBURN-ARTIN, PSC-I-L-REGULAR-MODULE-MULTIPLICITIES, and PSC-I-C-MINIMAL-FREE-COVER.}
\Exports{Every calculation of seed rank for semisimple algebras of finite dimension in the series.}

\begin{proof}
By \cref{w04:cor:minimal-free-cover}, $M$ is generated by $r$ elements exactly when it is a quotient of $A^{\oplus r}$.  By \cref{w04:lem:regular-multiplicities},
\[
A^{\oplus r}\cong\bigoplus_iS_i^{\oplus rd_i}.
\]
Every short exact sequence of modules over a semisimple ring splits.  Therefore a quotient isomorphic to $M$ exists if and only if
\[
m_i\leq rd_i
\qquad\text{for every }i.
\]
The smallest such $r$ is the displayed maximum.  For a nonsemisimple algebra of finite dimension, \cref{w04:thm:module-top} reduces the calculation to the semisimple module $M/\Jac(A)M$ over $A/\Jac(A)$.
\end{proof}

\begin{interpretation}
For the factor \(M_{d_i}(D_i)\), one free generator contributes \(d_i\) copies of the corresponding simple module.  If the top of \(M\) contains \(m_i\) copies, at least \(\lceil m_i/d_i\rceil\) free generators are required.  The worst simple type controls the global answer.

This count concerns copies of a simple module, rather than the number of coordinates in a chosen basis.  A single seed can reach several copies through the matrix action.  The regular module records precisely how many copies one free generator can supply.
\end{interpretation}

\begin{microexample}[title={Multiplicity consumes seed capacity}]
For \(A=M_2(\bbk)\) acting on \((\bbk^2)^{\oplus3}\), the regular module contributes two copies of the natural simple module per generator.  One generator cannot cover all three multiplicity directions.  Two can, giving seed rank \(2\).
\end{microexample}

\Needspace{16\baselineskip}
\begin{corollary}[Algebraically closed multiplicity formula]
\label{w04:cor:algebraically-closed-formula}
Let $\bbk$ be algebraically closed, let $A$ be a unital algebra of finite dimension over $\bbk$, put $J=\Jac(A)$, and let $M$ be a finitely generated left module over $A$.  Assume compatible decompositions indexed by an integer $q\geq0$:
\[
A/J\cong\prod_{i=1}^{q}M_{d_i}(\bbk),
\qquad
M/JM\cong\bigoplus_{i=1}^{q}(\bbk^{d_i})^{\oplus m_i},
\]
where the $d_i$ are positive integers and the $m_i$ are nonnegative integers.  The first isomorphism is an isomorphism of algebras over $\bbk$.  The second is an isomorphism of left modules over $A/J$, using the natural column module for each matrix factor and zero action from the other factors.  Then
\[
\srank_A(M)=\max_{1\leq i\leq q}\left\lceil\frac{m_i}{d_i}\right\rceil,
\]
with $\max\varnothing=0$ when $q=0$.
\end{corollary}
\RecordID{PSC-I-C-ALGEBRAICALLY-CLOSED-FORMULA}
\Depends{PSC-I-T-MODULE-TOP and PSC-I-T-SEMISIMPLE-SEED-RANK.}

\begin{proof}
By \cref{w04:thm:module-top}, $\srank_A(M)=\srank_{A/J}(M/JM)$.  Apply \cref{w04:thm:semisimple-seed-rank} to the displayed decompositions of $A/J$ and $M/JM$, with every $D_i=\bbk$.  This gives the stated maximum.  If $q=0$, the unital $A/J$-module $M/JM$ is zero, and \cref{w04:thm:module-top} gives seed rank zero.
\end{proof}

\begin{corollary}[Full matrix algebra]
\label{w04:cor:full-matrix}
For the natural module $S=D^d$ over $M_d(D)$,
\[
\srank_{M_d(D)}(S)=1.
\]
More strongly, every nonzero vector of $S$ is cyclic.
\end{corollary}
\RecordID{PSC-I-C-FULL-MATRIX}
\Depends{PSC-I-T-SEMISIMPLE-SEED-RANK.}

\begin{proof}
The formula gives $\lceil1/d\rceil=1$.  Directly, let $v\neq0$ and choose a coordinate $v_j\neq0$.  For any target $w=(w_i)$, the matrix whose $j$th column has entries $w_iv_j^{-1}$ and whose other columns vanish sends $v$ to $w$.
\end{proof}

\begin{corollary}[Multiplicity obstruction]
\label{w04:cor:multiplicity-obstruction}
For the diagonal action of $M_d(D)$ on $S^{\oplus m}$,
\[
\boxed{
\srank_{M_d(D)}(S^{\oplus m})
=
\left\lceil\frac{m}{d}\right\rceil.
}
\]
\end{corollary}
\RecordID{PSC-I-C-MULTIPLICITY-OBSTRUCTION}
\Depends{PSC-I-T-SEMISIMPLE-SEED-RANK.}

\begin{proof}
Apply \cref{w04:thm:semisimple-seed-rank} to the single simple type with multiplicity $m$.
\end{proof}

\begin{sectionrecap}
For finitely generated modules, the minimal number of seeds is detected on the quotient by the Jacobson radical.  In the semisimple top, each generator has a fixed multiplicity capacity \(d_i\) in simple type \(i\), and the largest capacity ratio determines the exact seed rank.
\end{sectionrecap}

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=0.96\textwidth]{04_semisimple_seed_rank.pdf}
\caption{The semisimple multiplicity formula for one simple block. A seed can expose at most $d$ independent multiplicity directions, so $m$ copies require $\lceil m/d\rceil$ seeds.}
\label{w04:fig:semisimple}
\end{figure}

\section{Modules for a single operator over arbitrary fields}

\begin{readerroadmap}
One operator is equivalent to a module over \(\bbk[t]\).  Primary decomposition isolates the irreducible polynomial sectors, and the quotient by \(p(T)\) counts how many cyclic chains begin in each sector.
\end{readerroadmap}
\subsection{Primary components and generator counts}

For modules over a principal ideal domain and the associated operator decomposition, see \cite[pp.~139--184]{w04:roman2008}. For the Jordan form over the complex numbers, see \cite[Section~3.1]{w04:hornJohnson2012}.

\begin{classicalinput}[Primary decomposition for polynomial modules]
\label{w04:ci:primary-decomposition}
Every module $X$ over $\bbk[t]$ with finite dimension over the coefficient field decomposes as
\[
X=\bigoplus_{p\in\Irr(\bbk[t])}X_p,
\]
where $\Irr(\bbk[t])$ denotes the monic irreducible polynomials, only finitely many components are nonzero, and every nonzero $X_p$ is a finite direct sum of modules $\bbk[t]/(p^e)$.
\end{classicalinput}
\RecordID{PSC-I-CI-PID-PRIMARY-DECOMPOSITION}

\begin{theorem}[Seed rank for a single operator]
\label{w04:thm:single-operator}
Let $X$ have finite dimension over $\bbk$ and let $T\in\End_{\bbk}(X)$.  Regard $X$ as a module over $\bbk[t]$ by $t\cdot x=Tx$.  For every monic irreducible $p$, let $X_p$ be the primary component for $p$ and set
\[
\mu_p(T):=
\dim_{\bbk[t]/(p)}\bigl(X_p/p(T)X_p\bigr).
\]
Then
\[
\boxed{
\srank_{\bbk[T]}(X)=\max_p\mu_p(T).
}
\]
Moreover, $\mu_p(T)$ is the number of cyclic primary summands for $p$ in the decomposition into elementary divisors of $X_p$.
\end{theorem}
\RecordID{PSC-I-T-SINGLE-OPERATOR}
\Depends{\nolinkurl{PSC-I-CI-PID-PRIMARY-DECOMPOSITION},
\nolinkurl{PSC-I-C-LOCAL-ALGEBRA-FORMULA}, and
\nolinkurl{PSC-I-T-INDEPENDENT-DIRECT-SUM}.}
\Exports{Companion, recurrence, and systems of subsequences in residue classes.}

\begin{proof}
Let the minimal polynomial be
\[
m_T(t)=\prod_{p}p(t)^{e_p}.
\]
The acting algebra is
\[
\bbk[T]\cong\bbk[t]/(m_T)
\cong\prod_pR_p,
\qquad
R_p:=\bbk[t]/(p^{e_p}),
\]
by the Chinese remainder theorem.  The factor $R_p$ acts on $X_p$ and annihilates every other primary component.  Hence the formula for a direct sum with independent actions gives
\[
\srank_{\bbk[T]}(X)=\max_p\srank_{R_p}(X_p).
\]
Each $R_p$ is local with maximal ideal generated by the class of $p$ and residue division field $K_p=\bbk[t]/(p)$.  By \cref{w04:cor:local-algebra-formula},
\[
\srank_{R_p}(X_p)
=
\dim_{K_p}X_p/p(T)X_p
=
\mu_p(T).
\]
Finally, every summand $\bbk[t]/(p^e)$ contributes one copy of $K_p$ after quotienting by $p$, so the dimension equals the number of summands in the elementary divisor decomposition.
\end{proof}

\begin{interpretation}
For one operator, the quotient \(X_p/p(T)X_p\) counts the number of independent primary chains for the irreducible polynomial \(p\).  Over an algebraic closure these become Jordan chains.  The seed rank is the largest chain count among the primary sectors, not the largest chain length.
\end{interpretation}

\begin{microexample}[title={Block count versus block size}]
A nilpotent operator with Jordan block sizes \((5,1,1)\) has seed rank \(3\), even though its largest block has length \(5\).  Three seeds are needed because there are three independent chains.  Once their initial vectors are chosen, repeated application of \(T\) generates every position in those chains.
\end{microexample}

\subsection{Invariant factors, Jordan blocks, and cyclicity}
\begin{corollary}[Invariant factor count]
\label{w04:cor:invariant-factor-count}
If $X\neq0$ and the rational canonical decomposition is written with nonconstant invariant factors
\[
X\cong\bigoplus_{j=1}^{r}\bbk[t]/(f_j),
\qquad
f_1\mid f_2\mid\cdots\mid f_r,
\]
then
\[
\boxed{\srank_{\bbk[T]}(X)=r.}
\]
\end{corollary}
\RecordID{PSC-I-C-INVARIANT-FACTOR-COUNT}
\Depends{PSC-I-T-SINGLE-OPERATOR.}

\begin{proof}
For each irreducible $p$, the number of invariant factors divisible by $p$ equals the number of elementary divisors for $p$.  Because $f_1\mid\cdots\mid f_r$ and $f_1\neq1$ after zero summands are removed, some irreducible divisor of $f_1$ divides all $r$ invariant factors.  Hence $\max_p\mu_p(T)=r$.
\end{proof}

\begin{corollary}[Formula for geometric multiplicity]
\label{w04:cor:geometric-multiplicity}
If $\bbk$ is algebraically closed, then
\[
\boxed{
\srank_{\bbk[T]}(X)
=
\max_{\lambda\in\operatorname{Spec}(T)}
\dim_{\bbk}\Ker(T-\lambda I).
}
\]
\end{corollary}
\RecordID{PSC-I-C-ALGEBRAICALLY-CLOSED-SINGLE-OPERATOR}
\Depends{PSC-I-T-SINGLE-OPERATOR.}

\begin{proof}
The irreducibles are $p=t-\lambda$.  On the primary component for $\lambda$, the quotient by $(T-\lambda I)X_\lambda$ has dimension equal to the number of Jordan blocks, which is also $\dim\Ker(T-\lambda I)$.
\end{proof}

\begin{corollary}[Criterion for a cyclic matrix]
\label{w04:cor:cyclic-matrix}
For $X\ne0$ of finite dimension, the following are equivalent:
\begin{enumerate}[label=(\roman*)]
\item $T$ has a cyclic vector.
\item $\srank_{\bbk[T]}(X)=1$.
\item Every nonzero primary component for $p$ is cyclic.
\item The rational canonical form has one invariant factor.
\item The minimal polynomial equals the characteristic polynomial.
\item After scalar extension to an algebraic closure, every eigenvalue has geometric multiplicity one.
\end{enumerate}
\end{corollary}
\RecordID{PSC-I-C-CYCLIC-MATRIX}
\Depends{PSC-I-T-SINGLE-OPERATOR, PSC-I-C-INVARIANT-FACTOR-COUNT, and PSC-I-P-CYCLIC-CHARACTERIZATION.}

\begin{proof}
The equivalence of (i) and (ii) is \cref{w04:prop:cyclic-characterization}.  By \cref{w04:thm:single-operator}, (ii) holds exactly when every $\mu_p(T)$ belonging to a nonzero primary component equals one, which is (iii).  Relatively prime primary cyclic modules combine into one cyclic module by the Chinese remainder theorem, so (iii) is equivalent to (iv).  In rational canonical form, one invariant factor means that the unique invariant factor is both the minimal and characteristic polynomial, proving (iv)$\Leftrightarrow$(v).  Scalar extension preserves the equality of minimal and characteristic polynomials.  Over an algebraic closure, that equality is equivalent to one Jordan block for each eigenvalue, which is (vi).
\end{proof}

\begin{sectionrecap}
A single operator is cyclic exactly when each primary sector has one cyclic chain.  Over an algebraic closure this is equivalent to one Jordan block per eigenvalue and to equality of the minimal and characteristic polynomials.
\end{sectionrecap}

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=0.96\textwidth]{03_cyclic_rank_profiles.pdf}
\caption{Krylov rank profiles for a cyclic companion operator and for two equal primary blocks. The second orbit stalls before reaching the ambient dimension because one seed cannot separate the repeated blocks.}
\label{w04:fig:krylov}
\end{figure}

%
\section{Exact finite and countable packet coordinates}

\begin{readerroadmap}
Packets give exact coordinates through idempotent maps.  For finitely many packets, the reconstruction is algebraic.  For countably many packets, we must also specify how the series converges and bound the coordinate maps.  We begin with finite reconstruction, then consider packet support, tensor products, duality, and the universal mapping property before turning to convergence.
\end{readerroadmap}
\subsection{Finite exact packets}

\begin{definition}[Finite packet system]
\label{w04:def:packet-system}
A finite packet system on a vector space $X$ over $\bbk$ is a family
\[
\Pcal=(P_\alpha)_{\alpha\in I}\subseteq\End_{\bbk}(X)
\]
satisfying
\[
P_\alpha^2=P_\alpha,
\qquad
P_\alpha P_\beta=0\quad(\alpha\neq\beta),
\qquad
\sum_{\alpha\in I}P_\alpha=I_X.
\]
Set $X_\alpha=P_\alpha X$.  Zero packet spaces may be removed without changing any identity.  No orthogonality is assumed unless stated.
\end{definition}
\RecordID{PSC-I-D-PACKET-SYSTEM}

\begin{definition}[Packet support and packet pure vectors]
\label{w04:def:packet-support}
For a finite packet system \(\Pcal=(P_\alpha)_{\alpha\in I}\) and \(x\in X\), define
\[
\Supp_{\Pcal}(x)
:=
\{\alpha\in I:P_\alpha x\neq0\}.
\]
The vector \(x\) is \emph{packet pure} if \(|\Supp_{\Pcal}(x)|\leq1\).  A finite family is packet pure if each of its members is packet pure, although different members may lie in different packets.
\end{definition}
\RecordID{PSC-I-D-PACKET-SUPPORT}

\begin{interpretation}
Packet support records which packet coordinates are present.  A seed may lie in one packet, have coordinates in several packets, or be zero.  Later, when we count the seeds needed for generation, this distinction matters because a seed with several nonzero coordinates can meet several graph sources at once.
\end{interpretation}

\begin{lemma}[Finite packet aggregation]
\label{w04:lem:packet-aggregation}
Let $\sigma:I\twoheadrightarrow J$ be a surjection and define
\[
Q_j:=\sum_{\sigma(\alpha)=j}P_\alpha.
\]
Then $(Q_j)_{j\in J}$ is a finite packet system and
\[
Q_jX=\bigoplus_{\sigma(\alpha)=j}X_\alpha.
\]
\end{lemma}
\RecordID{PSC-I-L-PACKET-AGGREGATION}
\Depends{PSC-I-D-PACKET-SYSTEM.}

\begin{proof}
Pairwise annihilation of the $P_\alpha$ gives
\[
Q_j^2=Q_j,
\qquad
Q_jQ_k=0\quad(j\neq k).
\]
Summing over $j$ recovers $\sum_\alpha P_\alpha=I$.  The range statement follows from the directness forced by pairwise annihilation.
\end{proof}

\begin{definition}[Packet analysis and synthesis]
\label{w04:def:analysis-synthesis}
For a finite packet system, define
\[
\mathcal A_{\Pcal}:X\longrightarrow\bigoplus_{\alpha\in I}X_\alpha,
\qquad
x\longmapsto(P_\alpha x)_\alpha,
\]
and
\[
\mathcal S_{\Pcal}:\bigoplus_{\alpha\in I}X_\alpha\longrightarrow X,
\qquad
(x_\alpha)_\alpha\longmapsto\sum_\alpha x_\alpha.
\]
\end{definition}
\RecordID{PSC-I-D-ANALYSIS-SYNTHESIS}

\begin{theorem}[Exact packet coordinate isomorphism]
\label{w04:thm:exact-packet-coordinates}
For every finite packet system,
\[
\boxed{
\mathcal S_{\Pcal}\mathcal A_{\Pcal}=I_X,
\qquad
\mathcal A_{\Pcal}\mathcal S_{\Pcal}=I_{\oplus X_\alpha}.
}
\]
Hence
\[
\boxed{X\cong\bigoplus_{\alpha\in I}X_\alpha.}
\]
\end{theorem}
\RecordID{PSC-I-T-EXACT-PACKET-COORDINATES}
\Depends{PSC-I-D-PACKET-SYSTEM and PSC-I-D-ANALYSIS-SYNTHESIS.}
\Exports{Every exact packet reconstruction in the series.}

\begin{proof}
For $x\in X$,
\[
\mathcal S_{\Pcal}\mathcal A_{\Pcal}x
=
\sum_\alpha P_\alpha x
=x.
\]
If $x_\alpha\in X_\alpha$, then $P_\beta x_\alpha=\delta_{\alpha\beta}x_\alpha$, so
\[
\mathcal A_{\Pcal}\mathcal S_{\Pcal}(x_\alpha)_\alpha
=
\left(P_\beta\sum_\alpha x_\alpha\right)_\beta
=(x_\beta)_\beta.
\]
Thus analysis and synthesis are inverse linear maps.
\end{proof}

\begin{keyidea}
Analysis records every packet coordinate and synthesis adds them back.  The theorem gives an exact change of coordinates.  Its proof uses the idempotent identities and does not require orthogonality.  Questions about norms, energy, and conditioning require further structure.
\end{keyidea}

\begin{corollary}[Packetwise equality]
\label{w04:cor:packetwise-equality}
For $x,y\in X$,
\[
x=y
\quad\Longleftrightarrow\quad
P_\alpha x=P_\alpha y\text{ for every }\alpha.
\]
\end{corollary}
\RecordID{PSC-I-C-PACKETWISE-EQUALITY}
\Depends{PSC-I-T-EXACT-PACKET-COORDINATES.}

\begin{proof}
The forward implication is immediate.  For the reverse implication, sum the packet equalities and use $\sum_\alpha P_\alpha=I$.
\end{proof}

\begin{corollary}[Universal mapping property of finite packet coordinates]
\label{w04:cor:packet-universal-property}
Let \(\Pcal=(P_\alpha)_{\alpha\in I}\) be a finite packet system on \(X\), and let \(Y\) be a vector space over \(\bbk\).
\begin{enumerate}
\item Every family of linear maps \(f_\alpha:X_\alpha\to Y\) determines a unique linear map \(f:X\to Y\) with \(f|_{X_\alpha}=f_\alpha\), namely
\[
f=\sum_\alpha f_\alpha P_\alpha.
\]
\item Every family of linear maps \(g_\alpha:Y\to X_\alpha\) determines a unique linear map \(g:Y\to X\) with \(P_\alpha g=g_\alpha\), namely
\[
g=\sum_\alpha g_\alpha.
\]
\end{enumerate}
Equivalently,
\[
\Hom(X,Y)\cong\prod_\alpha\Hom(X_\alpha,Y),
\qquad
\Hom(Y,X)\cong\prod_\alpha\Hom(Y,X_\alpha),
\]
where the products are finite.
\end{corollary}
\RecordID{PSC-I-C-PACKET-UNIVERSAL-PROPERTY}
\Depends{PSC-I-T-EXACT-PACKET-COORDINATES.}
\Exports{Assembly of packetwise operators, channels, corrections, and local transport data.}

\begin{proof}
For \(x=\sum_\alpha P_\alpha x\), any extension of the \(f_\alpha\) must satisfy
\[
f(x)=\sum_\alpha f_\alpha(P_\alpha x),
\]
which proves both existence and uniqueness of the first formula.  For the second, the sum \(g=\sum_\alpha g_\alpha\) satisfies
\[
P_\beta g
=\sum_\alpha P_\beta g_\alpha
=g_\beta
\]
because \(g_\alpha(Y)\subseteq X_\alpha\).  Uniqueness follows from \(\sum_\alpha P_\alpha=I\).
\end{proof}

\subsection{Tensor products and dual packets}

\begin{theorem}[Tensor product packet systems]
\label{w04:thm:tensor-packet-system}
Let \(\Pcal=(P_\alpha)_{\alpha\in I}\) be a finite packet system on \(X\), and let \(\Qcal=(Q_\gamma)_{\gamma\in J}\) be a finite packet system on \(Y\).  Then
\[
\Pcal\boxtimes\Qcal
:=
(P_\alpha\otimes Q_\gamma)_{(\alpha,\gamma)\in I\times J}
\]
is a finite packet system on the algebraic tensor product \(X\otimes_{\bbk}Y\), with packet spaces
\[
(P_\alpha\otimes Q_\gamma)(X\otimes Y)
=X_\alpha\otimes Y_\gamma.
\]
Hence
\[
\boxed{
X\otimes Y
\cong
\bigoplus_{(\alpha,\gamma)\in I\times J}
X_\alpha\otimes Y_\gamma.
}
\]
\end{theorem}
\RecordID{PSC-I-T-TENSOR-PACKET-SYSTEM}
\Depends{PSC-I-D-PACKET-SYSTEM and PSC-I-T-EXACT-PACKET-COORDINATES.}
\Exports{Tensor refinement for quantum, signal, arithmetic, and multivariate realizations.}

\begin{proof}
For every pair of packet indices,
\[
(P_\alpha\otimes Q_\gamma)^2
=P_\alpha^2\otimes Q_\gamma^2
=P_\alpha\otimes Q_\gamma.
\]
If \((\alpha,\gamma)\neq(\beta,\delta)\), then either \(P_\alpha P_\beta=0\) or \(Q_\gamma Q_\delta=0\), so the corresponding tensor idempotents annihilate each other.  Finally,
\[
\sum_{\alpha,\gamma}P_\alpha\otimes Q_\gamma
=
\left(\sum_\alpha P_\alpha\right)
\otimes
\left(\sum_\gamma Q_\gamma\right)
=I_X\otimes I_Y.
\]
The range is generated by pure tensors \(P_\alpha x\otimes Q_\gamma y\), hence equals \(X_\alpha\otimes Y_\gamma\).  Exact reconstruction follows from \cref{w04:thm:exact-packet-coordinates}.
\end{proof}

\begin{proposition}[Dual packet systems]
\label{w04:prop:dual-packet-system}
Let \(X\) be finite dimensional and let \(\Pcal=(P_\alpha)\) be a finite packet system.  The algebraic dual maps
\[
P_\alpha^*:X^*\to X^*,
\qquad
P_\alpha^*(\varphi)=\varphi\circ P_\alpha,
\]
form a finite packet system on \(X^*\).  Its packet with index \(\alpha\) is canonically isomorphic to \(X_\alpha^*\), and
\[
X^*\cong\bigoplus_\alpha X_\alpha^*.
\]
\end{proposition}
\RecordID{PSC-I-P-DUAL-PACKET-SYSTEM}
\Depends{PSC-I-D-PACKET-SYSTEM and PSC-I-T-EXACT-PACKET-COORDINATES.}
\Exports{Dual observables, covectors, trace pairings, and adjoint packet calculations.}

\begin{proof}
Because dualization reverses products,
\[
P_\alpha^*P_\beta^*=(P_\beta P_\alpha)^*
=\delta_{\alpha\beta}P_\alpha^*.
\]
Also \(\sum_\alpha P_\alpha^*=I_{X^*}\).  Thus the dual maps form a packet system.  Restriction gives a map from \(P_\alpha^*X^*\) to \(X_\alpha^*\).  It is injective because a covector in the range of \(P_\alpha^*\) vanishes on every other packet, and it is surjective because any covector on \(X_\alpha\) extends to \(X\) through the direct sum decomposition.
\end{proof}

\begin{microexample}[title={Tensoring the oblique packet split}]
Tensor the two oblique packets in Running Example R3 with the coordinate packets of \(\bbk^3\).  The result has six exact packets.  No orthogonality is created by tensoring, but the analysis and synthesis identities remain exact because they are idempotent identities.
\end{microexample}

\subsection{Banach stability and coordinate conditioning}
Exact reconstruction answers whether the coordinates retain the whole vector.  Stability asks how errors in those coordinates affect the reconstructed vector.  A finite packet system answers the first question through its idempotent identities.  On a Banach space, boundedness of analysis and synthesis answers the second.  The chosen norm on the coordinate space matters, so we fix it before comparing operator sizes.

\begin{theorem}[Finite Banach packet isomorphism]
\label{w04:thm:banach-packets}
Let $X$ be Banach and let $(P_\alpha)_{\alpha\in I}$ be a finite family of bounded pairwise annihilating idempotents with sum $I_X$.  Then every range $X_\alpha=P_\alpha X$ is closed.  For any finite product norm equivalent to the maximum norm on $\bigoplus_\alpha X_\alpha$, packet analysis and synthesis are bounded inverse operators.
\end{theorem}
\RecordID{PSC-I-T-BANACH-PACKET-ISOMORPHISM}
\Depends{PSC-I-T-EXACT-PACKET-COORDINATES.}

\begin{proof}
The range of a bounded idempotent is its space of fixed points,
\[
P_\alpha X=\Ker(I-P_\alpha),
\]
which is closed.  Because $I$ is finite, analysis and synthesis are bounded for the maximum and sum norms, respectively, and therefore for every equivalent finite product norm.  Their inverse identities are algebraic and were proved in \cref{w04:thm:exact-packet-coordinates}.
\end{proof}

\begin{definition}[Packet coordinate condition number]
\label{w04:def:packet-condition-number}
Fix a finite product norm on $\bigoplus_\alpha X_\alpha$ equivalent to the maximum norm, as in \cref{w04:thm:banach-packets}. Define
\[
\kappa(\Pcal):=
\|\mathcal A_{\Pcal}\|\,
\|\mathcal S_{\Pcal}\|.
\]
\end{definition}
\RecordID{PSC-I-D-PACKET-CONDITION-NUMBER}

\begin{proposition}[Conditioned coordinate transport]
\label{w04:prop:conditioned-coordinates}
For a finite Banach packet system with $X\ne0$,
\[
\kappa(\Pcal)\geq1.
\]
If $T\in\mathcal B(X)$ and
\[
[T]_{\Pcal}:=\mathcal A_{\Pcal}T\mathcal S_{\Pcal},
\]
then
\[
\boxed{
\|[T]_{\Pcal}\|
\leq\kappa(\Pcal)\|T\|,
\qquad
\|T\|
\leq\kappa(\Pcal)\|[T]_{\Pcal}\|.
}
\]
\end{proposition}
\RecordID{PSC-I-P-CONDITIONED-COORDINATES}
\Depends{PSC-I-T-BANACH-PACKET-ISOMORPHISM.}

\begin{proof}
Since $I=\mathcal S_{\Pcal}\mathcal A_{\Pcal}$,
\[
1=\|I\|\leq\|\mathcal S_{\Pcal}\|\|\mathcal A_{\Pcal}\|.
\]
The first displayed estimate follows from submultiplicativity.  The inverse identity
\[
T=\mathcal S_{\Pcal}[T]_{\Pcal}\mathcal A_{\Pcal}
\]
gives the second estimate.
\end{proof}

\begin{interpretation}
The quantity \(\kappa(\Pcal)\) measures how strongly the chosen packet coordinates can amplify perturbations.  An orthogonal Hilbert decomposition has the best possible behavior in the natural \(\ell^2\) sum norm.  An oblique packet system can reconstruct every vector exactly and still have a large condition number.
\end{interpretation}

\begin{corollary}[Completion preserves a finite packet split]
\label{w04:cor:completion-packet-split}
Let $M$ be a dense normed subspace of a Banach space $X$.  Suppose every bounded $P_\alpha$ leaves $M$ invariant and the restricted projectors form a packet system on $M$.  Then
\[
P_\alpha X=\cl{P_\alpha M}
\]
and the packet decomposition of $M$ extends uniquely to the completion $X$.
\end{corollary}
\RecordID{PSC-I-C-COMPLETION-PACKET-SPLIT}
\Depends{PSC-I-T-BANACH-PACKET-ISOMORPHISM.}

\begin{proof}
For $x\in X$, choose $m_n\in M$ with $m_n\to x$.  Continuity gives $P_\alpha m_n\to P_\alpha x$, so $P_\alpha X\subseteq\cl{P_\alpha M}$.  The reverse inclusion follows because $P_\alpha X$ is closed and contains $P_\alpha M$.  The bounded extensions remain pairwise annihilating idempotents whose finite sum is the identity.
\end{proof}

\subsection{Countable packets and unconditional convergence}
For a finite family, synthesis adds a fixed number of coordinates.  For a countable family, it must also take a limit.  The algebraic idempotent identities still separate the coordinates, but they do not by themselves guarantee that the sum converges.  The next definition includes unconditional convergence in the coordinate space itself, so synthesis is defined on precisely the sequences whose packet sums can be assembled in this way.

\begin{definition}[Unconditional packet sum space]
\label{w04:def:unconditional-packet-space}
Let $(X_n)_{n\geq1}$ be closed subspaces of a real or complex Banach space $X$.  Define
\[
\bigoplus_{n\geq1}^{u}X_n
\]
to be the space of sequences $x=(x_n)$ with $x_n\in X_n$ for which $\sum_nx_n$ converges unconditionally in $X$.  Equip it with
\[
\|x\|_u
:=
\sup_{F\Subset\mathbb N}
\sup_{|a_n|\leq1}
\left\|\sum_{n\in F}a_nx_n\right\|.
\]
\end{definition}
\RecordID{PSC-I-D-UNCONDITIONAL-PACKET-SPACE}

\begin{lemma}[Completeness of the unconditional packet sum]
\label{w04:lem:unconditional-completeness}
The normed space $\bigoplus_{n\geq1}^{u}X_n$ in \cref{w04:def:unconditional-packet-space} is Banach.
\end{lemma}
\RecordID{PSC-I-L-UNCONDITIONAL-COMPLETENESS}
\Depends{PSC-I-D-UNCONDITIONAL-PACKET-SPACE.}

\begin{proof}
Let $x^{(k)}=(x_n^{(k)})$ be Cauchy in $\|\cdot\|_u$.  For every fixed $n$,
\[
\|x_n^{(k)}-x_n^{(\ell)}\|
\leq
\|x^{(k)}-x^{(\ell)}\|_u,
\]
so $x_n^{(k)}$ converges to some $x_n\in X_n$ because $X_n$ is closed.  Given $\varepsilon>0$, choose $k_0$ such that
\[
\|x^{(k)}-x^{(\ell)}\|_u<\varepsilon
\qquad(k,\ell\geq k_0).
\]
For finite $F$ and $|a_n|\leq1$, pass $\ell\to\infty$ in the finite sum to obtain
\[
\left\|\sum_{n\in F}a_n(x_n^{(k)}-x_n)\right\|
\leq\varepsilon
\qquad(k\geq k_0).
\]
Hence $\|x^{(k)}-x\|_u\leq\varepsilon$ once $x$ is known to be unconditionally summable.

Choose such a $k\geq k_0$.  Since $x^{(k)}$ is unconditionally summable, there is a finite $F_0$ such that every finite $F\subseteq\mathbb N\setminus F_0$ and every $|a_n|\leq1$ satisfy
\[
\left\|\sum_{n\in F}a_nx_n^{(k)}\right\|<\varepsilon.
\]
The preceding uniform estimate then gives
\[
\left\|\sum_{n\in F}a_nx_n\right\|<2\varepsilon.
\]
Thus the tails of $\sum_nx_n$ are uniformly small under bounded scalar changes, which is the unconditional Cauchy criterion.  Therefore $x\in\bigoplus^uX_n$, and the earlier estimate proves $x^{(k)}\to x$ in $\|\cdot\|_u$.
\end{proof}

\begin{theorem}[Countable unconditional packet isomorphism]
\label{w04:thm:countable-packets}
Let $X$ be a real or complex Banach space and let $(P_n)_{n\geq1}\subseteq\mathcal B(X)$ satisfy
\[
P_nP_m=\delta_{nm}P_n
\]
and
\[
x=\sum_{n\geq1}P_nx
\]
unconditionally for every $x\in X$.  Assume
\[
K:=
\sup_{F\Subset\mathbb N}
\sup_{|a_n|\leq1}
\left\|\sum_{n\in F}a_nP_n\right\|<\infty.
\]
Then analysis and synthesis define inverse Banach space isomorphisms
\[
\boxed{
X\cong\bigoplus_{n\geq1}^{u}P_nX.
}
\]
More precisely,
\[
\|\mathcal A_{\Pcal}\|\leq K,
\qquad
\|\mathcal S_{\Pcal}\|\leq1.
\]
\end{theorem}
\RecordID{PSC-I-T-COUNTABLE-UNCONDITIONAL-PACKETS}
\Depends{PSC-I-D-UNCONDITIONAL-PACKET-SPACE and PSC-I-L-UNCONDITIONAL-COMPLETENESS.}
\Exports{Countable analytic packet decompositions under explicit convergence control.}

\begin{proof}
Each $P_nX=\Ker(I-P_n)$ is closed.  For $x\in X$,
\[
\|\mathcal A_{\Pcal}x\|_u
=
\sup_{F,a}
\left\|\sum_{n\in F}a_nP_nx\right\|
\leq K\|x\|.
\]
For $y=(y_n)\in\bigoplus^uP_nX$, define
\[
\mathcal S_{\Pcal}y=\sum_ny_n.
\]
Since the finite partial sums with every coefficient equal to one are among those used in $\|y\|_u$,
\[
\|\mathcal S_{\Pcal}y\|
\leq\|y\|_u.
\]
The assumed expansion gives $\mathcal S_{\Pcal}\mathcal A_{\Pcal}x=x$.  Conversely, boundedness of $P_m$ permits termwise application to the unconditionally convergent series:
\[
P_m\mathcal S_{\Pcal}y
=
\sum_nP_my_n
=y_m.
\]
Thus $\mathcal A_{\Pcal}\mathcal S_{\Pcal}=I$.  Completeness of the coordinate space is \cref{w04:lem:unconditional-completeness}.
\end{proof}

\begin{remark}[Uniform boundedness]
\label{w04:rem:uniform-boundedness}
If every expansion $\sum_nP_nx$ is unconditional, the operators obtained from finite partial sums with signs form a pointwise bounded family.  The uniform boundedness principle therefore yields a finite constant $K$.  We retain this constant explicitly in \cref{w04:thm:countable-packets} because later estimates use it to bound the coordinate map.
\end{remark}
\RecordID{PSC-I-R-UNIFORM-BOUNDEDNESS}

\begin{boundary}[Infinite packet sums]
\label{w04:bnd:infinite-packet-topology}
For an infinite family, an identity such as $\sum_\alpha P_\alpha=I$ requires a declared convergence mode and the corresponding uniform boundedness statement.  Pointwise, strong, norm, weak, and unconditional convergence are not interchangeable.
\end{boundary}
\RecordID{PSC-I-B-INFINITE-PACKET-TOPOLOGY}

\begin{sectionrecap}
Finite packet systems give exact coordinates in a direct sum, with no orthogonality requirement.  Their universal property assembles arbitrary packetwise linear maps uniquely.  Tensor products and duals preserve packet structure.  In Banach spaces, the analysis and synthesis norms control conditioning.  The countable theory developed here uses unconditional convergence and a uniform bound on finite partial sums with signs.
\end{sectionrecap}

\section{Transfer block algebra and support patterns}
\begin{readerroadmap}
Once vectors are resolved into packets, every operator becomes a matrix of maps between packet spaces.  To multiply operators, we sum over the possible intermediate packets.  The blocks permitted to be nonzero define a relation on the packet indices.  When that relation is a preorder, the resulting algebra has a triangular structure and a nilpotent ideal of strict transfers.
\end{readerroadmap}
\subsection{Exact operator coordinates}

\begin{definition}[Transfer block]
\label{w04:def:transfer-block}
For $T\in\End_{\bbk}(X)$ and a finite packet system $\Pcal$, define
\[
T_{\beta\alpha}:=P_\beta TP_\alpha
\in\Hom_{\bbk}(X_\alpha,X_\beta).
\]
\end{definition}
\RecordID{PSC-I-D-TRANSFER-BLOCK}

\begin{theorem}[Exact operator reconstruction]
\label{w04:thm:operator-reconstruction}
Every $T\in\End_{\bbk}(X)$ satisfies
\[
\boxed{T=\sum_{\alpha,\beta\in I}T_{\beta\alpha}.}
\]
\end{theorem}
\RecordID{PSC-I-T-OPERATOR-RECONSTRUCTION}
\Depends{PSC-I-T-EXACT-PACKET-COORDINATES.}

\begin{proof}
Insert the finite packet identity on both sides:
\[
T=
\left(\sum_\beta P_\beta\right)
T
\left(\sum_\alpha P_\alpha\right)
=
\sum_{\alpha,\beta}P_\beta TP_\alpha.
\]
\end{proof}

\begin{interpretation}
Operator reconstruction inserts the identity on both sides of \(T\).  The source index \(\alpha\) records where a vector begins, and the target index \(\beta\) records where its image lands.  The resulting matrix is exact, and each entry is itself a linear map.
\end{interpretation}

\begin{theorem}[Packet matrix multiplication]
\label{w04:thm:block-multiplication}
For $S,T\in\End_{\bbk}(X)$,
\[
\boxed{
(ST)_{\gamma\alpha}
=
\sum_{\beta\in I}S_{\gamma\beta}T_{\beta\alpha}.
}
\]
\end{theorem}
\RecordID{PSC-I-T-BLOCK-MULTIPLICATION}
\Depends{PSC-I-D-PACKET-SYSTEM and PSC-I-D-TRANSFER-BLOCK.}
\Exports{All packet path expansions.}

\begin{proof}
Insert $I=\sum_\beta P_\beta$ between $S$ and $T$:
\[
P_\gamma STP_\alpha
=
\sum_\beta
P_\gamma SP_\beta TP_\alpha.
\]
\end{proof}

\begin{keyidea}
The intermediate packet index in block multiplication plays the role of a summed matrix index.  Repeated multiplication therefore becomes a sum over packet paths.  Paper II adds weights and filtrations to this path expansion.  Paper III adds nonlinear trees.
\end{keyidea}

\begin{corollary}[Packet powers and paths]
\label{w04:cor:block-powers}
For $m\geq1$,
\[
(T^m)_{\beta_m\beta_0}
=
\sum_{\beta_1,\ldots,\beta_{m-1}}
T_{\beta_m\beta_{m-1}}
\cdots
T_{\beta_1\beta_0}.
\]
The same formula holds for a product of nonidentical operators with the corresponding blocks in temporal order.
\end{corollary}
\RecordID{PSC-I-C-BLOCK-POWERS}
\Depends{PSC-I-T-BLOCK-MULTIPLICATION.}

\begin{proof}
Induct on $m$ using \cref{w04:thm:block-multiplication}.  For a product of different operators, use the same induction with the specified operator at each step.
\end{proof}

\begin{corollary}[Adjoint reversal]
\label{w04:cor:adjoint-reversal}
If $X$ is Hilbert, every $P_\alpha$ is orthogonal, and $T\in\mathcal B(X)$, then
\[
\boxed{(T_{\beta\alpha})^*=(T^*)_{\alpha\beta}.}
\]
\end{corollary}
\RecordID{PSC-I-C-ADJOINT-REVERSAL}
\Depends{PSC-I-D-TRANSFER-BLOCK.}

\begin{proof}
Because $P_\alpha^*=P_\alpha$,
\[
(P_\beta TP_\alpha)^*=P_\alpha T^*P_\beta.
\]
\end{proof}

\subsection{The full block algebra and intertwining equations}

\begin{corollary}[Tensor product transfer blocks]
\label{w04:cor:tensor-transfer-blocks}
Let \(S\in\End(X)\) and \(T\in\End(Y)\), with packet systems \(\Pcal\) and \(\Qcal\).  Relative to the tensor product packet system of \cref{w04:thm:tensor-packet-system},
\[
\boxed{
(S\otimes T)_{(\beta,\delta),(\alpha,\gamma)}
=
S_{\beta\alpha}\otimes T_{\delta\gamma}.
}
\]
\end{corollary}
\RecordID{PSC-I-C-TENSOR-TRANSFER-BLOCKS}
\Depends{PSC-I-T-TENSOR-PACKET-SYSTEM and PSC-I-D-TRANSFER-BLOCK.}
\Exports{Tensor network, quantum circuit, and multivariate packet calculations.}

\begin{proof}
By definition,
\begin{align*}
(S\otimes T)_{(\beta,\delta),(\alpha,\gamma)}
&=(P_\beta\otimes Q_\delta)(S\otimes T)(P_\alpha\otimes Q_\gamma)\\
&=(P_\beta SP_\alpha)\otimes(Q_\delta TQ_\gamma)\\
&=S_{\beta\alpha}\otimes T_{\delta\gamma}.
\end{align*}
\end{proof}

\begin{theorem}[Blockwise intertwining equations]
\label{w04:thm:block-intertwining}
Let \(T\in\End(X)\), \(S\in\End(Y)\), let \(\Pcal=(P_\alpha)_{\alpha\in I}\) and \(\Qcal=(Q_\gamma)_{\gamma\in J}\) be finite packet systems, and let \(U:X\to Y\) be linear.  Define
\[
T_{\beta\alpha}=P_\beta TP_\alpha,
\qquad
S_{\gamma\delta}=Q_\gamma SQ_\delta,
\qquad
U_{\gamma\alpha}=Q_\gamma UP_\alpha.
\]
Then
\[
\boxed{UT=SU}
\]
if and only if, for every \(\gamma\in J\) and \(\alpha\in I\),
\[
\boxed{
\sum_{\beta\in I}U_{\gamma\beta}T_{\beta\alpha}
=
\sum_{\delta\in J}S_{\gamma\delta}U_{\delta\alpha}.
}
\]
\end{theorem}
\RecordID{PSC-I-T-BLOCK-INTERTWINING}
\Depends{PSC-I-T-OPERATOR-RECONSTRUCTION and PSC-I-T-BLOCK-MULTIPLICATION.}
\Exports{Packetwise equivalence, gluing, symmetry, and local representation comparison.}

\begin{proof}
Apply \(Q_\gamma\) on the left and \(P_\alpha\) on the right.  Inserting \(I_X=\sum_\beta P_\beta\) gives
\[
Q_\gamma UTP_\alpha
=
\sum_\beta Q_\gamma UP_\beta TP_\alpha
=
\sum_\beta U_{\gamma\beta}T_{\beta\alpha}.
\]
Inserting \(I_Y=\sum_\delta Q_\delta\) gives
\[
Q_\gamma SUP_\alpha
=
\sum_\delta Q_\gamma SQ_\delta UP_\alpha
=
\sum_\delta S_{\gamma\delta}U_{\delta\alpha}.
\]
Thus \(UT=SU\) implies every block equation.  Conversely, if every block equation holds, then all blocks of \(UT-SU\) vanish.  Exact operator reconstruction yields \(UT-SU=0\).
\end{proof}

\begin{interpretation}
A global intertwiner is equivalent to a coupled finite system of packet equations.  Later arguments about holonomy and representations use this theorem after the local blocks have been constructed.  The equations state the exact compatibility those blocks must satisfy.
\end{interpretation}

\begin{theorem}[Full block algebra representation]
\label{w04:thm:block-algebra}
The map
\[
\Theta_{\Pcal}:\End_{\bbk}(X)
\longrightarrow
\prod_{\beta,\alpha\in I}\Hom_{\bbk}(X_\alpha,X_\beta),
\qquad
T\longmapsto(T_{\beta\alpha})_{\beta,\alpha},
\]
is an algebra isomorphism when the codomain is equipped with matrix multiplication whose entries are operators.
\end{theorem}
\RecordID{PSC-I-T-BLOCK-ALGEBRA}
\Depends{\nolinkurl{PSC-I-T-OPERATOR-RECONSTRUCTION} and
\nolinkurl{PSC-I-T-BLOCK-MULTIPLICATION}.}

\begin{proof}
Injectivity follows from exact reconstruction.  Given arbitrary linear maps $B_{\beta\alpha}:X_\alpha\to X_\beta$, define
\[
T\left(\sum_\alpha x_\alpha\right)
:=
\sum_{\alpha,\beta}B_{\beta\alpha}x_\alpha.
\]
The packet decomposition is unique and the index set is finite, so this defines a linear operator whose blocks are the prescribed maps.  Thus $\Theta_{\Pcal}$ is surjective.  Compatibility with multiplication is \cref{w04:thm:block-multiplication}.
\end{proof}

\begin{corollary}[Propagation of packet support]
\label{w04:cor:packet-support-propagation}
Let \(T\in\End(X)\) and \(x\in X\).  Then
\[
\boxed{
\Supp_{\Pcal}(Tx)
\subseteq
\left\{\beta:\exists\alpha\in\Supp_{\Pcal}(x)
\text{ with }T_{\beta\alpha}\neq0\right\}.
}
\]
Equality holds whenever, for every target \(\beta\) in the set on the right, the active contributions
\[
\bigl(T_{\beta\alpha}P_\alpha x:
\alpha\in\Supp_{\Pcal}(x),\ T_{\beta\alpha}\neq0\bigr)
\]
have nonzero sum.  In particular, equality holds if at most one active source packet feeds each such \(\beta\) and that source coordinate does not lie in the kernel of the corresponding block.
\end{corollary}
\RecordID{PSC-I-C-PACKET-SUPPORT-PROPAGATION}
\Depends{PSC-I-D-PACKET-SUPPORT and PSC-I-T-OPERATOR-RECONSTRUCTION.}
\Exports{Graph reachability, leakage bounds, and support pruning.}

\begin{proof}
For every target packet \(\beta\),
\[
P_\beta Tx
=
\sum_{\alpha\in\Supp_{\Pcal}(x)}T_{\beta\alpha}P_\alpha x.
\]
If every block in this sum is zero, then the coordinate with index \(\beta\) vanishes.  This proves the inclusion.  Equality is exactly the assertion that the displayed active sum is nonzero for every target in the set on the right.  The final sufficient condition leaves at most one nonzero summand at each target, and kernel avoidance makes that summand nonzero.
\end{proof}

\begin{corollary}[Dimension count]
\label{w04:cor:dimension-count}
If $X$ is finite dimensional and $d_\alpha=\dim X_\alpha$, then
\[
\dim\End_{\bbk}(X)
=
\sum_{\alpha,\beta}d_\alpha d_\beta
=
\left(\sum_\alpha d_\alpha\right)^2.
\]
\end{corollary}
\RecordID{PSC-I-C-DIMENSION-COUNT}
\Depends{PSC-I-T-BLOCK-ALGEBRA.}

\begin{proof}
Take dimensions in the block algebra isomorphism and use $\dim\Hom(X_\alpha,X_\beta)=d_\alpha d_\beta$.
\end{proof}

\begin{proposition}[Block diagonal projection and packet commutant]
\label{w04:prop:block-diagonal-projection}
Define
\[
\Delta_{\Pcal}(T):=\sum_{\alpha}P_\alpha TP_\alpha.
\]
Then $\Delta_{\Pcal}$ is a linear idempotent on $\End(X)$ whose range is the block diagonal subalgebra.  For $T\in\End(X)$, the following are equivalent:
\begin{enumerate}[label=(\roman*)]
\item $TP_\alpha=P_\alpha T$ for every $\alpha$.
\item $T_{\beta\alpha}=0$ whenever $\beta\neq\alpha$.
\item $\Delta_{\Pcal}(T)=T$.
\end{enumerate}
\end{proposition}
\RecordID{PSC-I-P-BLOCK-DIAGONAL-COMMUTANT}
\Depends{PSC-I-T-OPERATOR-RECONSTRUCTION.}
\Exports{Symmetry sector invariance and packet leakage decompositions.}

\begin{proof}
Pairwise annihilation gives $\Delta_{\Pcal}^2=\Delta_{\Pcal}$ and identifies its range with diagonal block families.  If $T$ commutes with all $P_\alpha$, then for $\beta\neq\alpha$,
\[
P_\beta TP_\alpha=P_\beta P_\alpha T=0.
\]
Thus (i) implies (ii).  Exact reconstruction shows (ii) implies (iii).  If $T=\sum_\alpha P_\alpha TP_\alpha$, then
\[
TP_\gamma=P_\gamma TP_\gamma=P_\gamma T,
\]
so (iii) implies (i).
\end{proof}

\begin{microexample}[title={Lower triangular support}]
Take three packets of dimension one.  Permit the diagonal blocks and transfers from a source with a lower index to a target with a higher index.  The support relation is a total preorder.  The blocks outside the diagonal form a nilpotent ideal, and every product of three strict transfers vanishes.  This finite algebraic example anticipates the weighted triangular inverses developed in Paper II.
\end{microexample}

\subsection{Support patterns, preorders, and triangular structure}
\begin{definition}[Support relation and support space]
\label{w04:def:support-relation}
For a relation $R\subseteq I\times I$, with $(\beta,\alpha)$ interpreted as an allowed transfer $\alpha\to\beta$, define
\[
\mathfrak M_R
:=
\{T\in\End(X):T_{\beta\alpha}=0\text{ whenever }(\beta,\alpha)\notin R\}.
\]
\end{definition}
\RecordID{PSC-I-D-SUPPORT-RELATION}

\begin{theorem}[Support pattern algebra criterion]
\label{w04:thm:support-pattern}
Assume $X_\alpha\neq0$ for every $\alpha\in I$.  Then:
\begin{enumerate}[label=(\roman*)]
\item $I_X\in\mathfrak M_R$ if and only if $R$ is reflexive.
\item $\mathfrak M_R\mathfrak M_R\subseteq\mathfrak M_R$ if and only if $R$ is transitive.
\item $\mathfrak M_R$ is a unital subalgebra if and only if $R$ is a preorder.
\end{enumerate}
\end{theorem}
\RecordID{PSC-I-T-SUPPORT-PATTERN-ALGEBRA}
\Depends{PSC-I-T-BLOCK-MULTIPLICATION.}

\begin{proof}
The identity has diagonal blocks $I_{X_\alpha}$ and no blocks outside the diagonal, so it belongs to $\mathfrak M_R$ exactly when $(\alpha,\alpha)\in R$ for every $\alpha$.

Assume $R$ is transitive.  If a summand
\[
S_{\gamma\beta}T_{\beta\alpha}
\]
in the $(\gamma,\alpha)$ block of $ST$ is nonzero, then $(\gamma,\beta)$ and $(\beta,\alpha)$ lie in $R$.  Transitivity gives $(\gamma,\alpha)\in R$, so every forbidden block of $ST$ vanishes.

Conversely, suppose transitivity fails.  Choose $\alpha,\beta,\gamma$ with
\[
(\beta,\alpha)\in R,
\qquad
(\gamma,\beta)\in R,
\qquad
(\gamma,\alpha)\notin R.
\]
Choose nonzero vectors $u\in X_\alpha$, $v\in X_\beta$, and $w\in X_\gamma$.  Choose linear functionals $f\in X_\alpha^*$ and $g\in X_\beta^*$ with $f(u)=g(v)=1$.  Let $T$ have the sole block $x\mapsto f(x)v$ from $X_\alpha$ to $X_\beta$, and let $S$ have the sole block $y\mapsto g(y)w$ from $X_\beta$ to $X_\gamma$.  Then $S,T\in\mathfrak M_R$, but $ST$ has a nonzero forbidden $(\gamma,\alpha)$ block.  This proves necessity.  Combining reflexivity and transitivity gives (iii).
\end{proof}

\begin{corollary}[Bounded support patterns closed under $*$]
\label{w04:cor:star-support}
Let $X$ be Hilbert, let the packet projectors be orthogonal, assume $X_\alpha\neq0$ for every $\alpha\in I$, and put
\[
\mathfrak M_R^{\mathrm b}:=\mathfrak M_R\cap\mathcal B(X).
\]
Then $\mathfrak M_R^{\mathrm b}$ is closed under adjoints if and only if $R$ is symmetric.  Hence $\mathfrak M_R^{\mathrm b}$ is a unital $*$ subalgebra of $\mathcal B(X)$ if and only if $R$ is an equivalence relation.
\end{corollary}
\RecordID{PSC-I-C-SUPPORT-PATTERN-STAR}
\Depends{PSC-I-C-ADJOINT-REVERSAL and PSC-I-T-SUPPORT-PATTERN-ALGEBRA.}

\begin{proof}
Adjoint reversal sends an allowed $(\beta,\alpha)$ block to an $(\alpha,\beta)$ block.  Symmetry is therefore sufficient.  If symmetry fails, choose a nonzero map of rank one in an allowed nonsymmetric block.  Its adjoint occupies the forbidden reverse block, proving necessity.  A reflexive, transitive, symmetric relation is an equivalence relation.
\end{proof}

\begin{theorem}[Preorder support algebra decomposition]
\label{w04:thm:preorder-decomposition}
Let $R$ be a preorder on the finite set $I$.  Define
\[
\alpha\sim\beta
\quad\Longleftrightarrow\quad
(\beta,\alpha)\in R\text{ and }(\alpha,\beta)\in R.
\]
Let $\overline I=I/{\sim}$, which carries the induced partial order, and put
\[
X_C:=\bigoplus_{\alpha\in C}X_\alpha.
\]
Let $\mathfrak N_R\subseteq\mathfrak M_R$ consist of operators whose blocks vanish whenever source and target belong to the same equivalence class.  Then:
\begin{enumerate}[label=(\roman*)]
\item $\mathfrak N_R$ is a nilpotent ideal on both sides.
\item If $h$ is the maximal number of strict steps in a chain of $\overline I$, then
\[
\mathfrak N_R^{\,h+1}=0.
\]
\item The map to the diagonal classes induces an algebra isomorphism
\[
\boxed{
\mathfrak M_R/\mathfrak N_R
\cong
\prod_{C\in\overline I}\End_{\bbk}(X_C).
}
\]
\end{enumerate}
\end{theorem}
\RecordID{PSC-I-T-PREORDER-ALGEBRA-DECOMPOSITION}
\Depends{PSC-I-T-BLOCK-MULTIPLICATION and PSC-I-T-SUPPORT-PATTERN-ALGEBRA.}
\Exports{Filtered transfer algebras and triangular packet inverses in Paper II.}

\begin{proof}
A nonzero block in $\mathfrak N_R$ moves from one equivalence class to a strictly larger class in the quotient partial order.  The block multiplication law shows that products concatenate such moves.  Therefore left or right multiplication by an element of $\mathfrak M_R$ preserves the property of having no blocks within a single class, so $\mathfrak N_R$ is an ideal on both sides.  A product of $h+1$ elements of $\mathfrak N_R$ would require a strict chain of $h+1$ steps in $\overline I$, which does not exist.  This proves nilpotence.

Let $P_C=\sum_{\alpha\in C}P_\alpha$.  Define
\[
\rho:\mathfrak M_R\longrightarrow\prod_C\End(X_C),
\qquad
\rho(T)=(P_CTP_C)_C.
\]
If an intermediate class $D$ contributes to $P_CSTP_C$, then the preorder contains transfers $C\to D$ and $D\to C$, forcing $C=D$ in the quotient poset.  Hence
\[
P_CSTP_C=(P_CSP_C)(P_CTP_C),
\]
so $\rho$ is an algebra homomorphism.  Every collection of endomorphisms of the $X_C$ defines an allowed operator that is block diagonal with respect to the classes, so $\rho$ is surjective.  Its kernel is exactly $\mathfrak N_R$.  The first isomorphism theorem gives the quotient formula.
\end{proof}

\begin{sectionrecap}
Every operator has an exact packet matrix.  Products sum over intermediate packet indices, tensor products factor blockwise, and global intertwiners are equivalent to coupled block equations.  A support pattern is closed under multiplication precisely when its relation is transitive.  For a preorder pattern, the quotient is block diagonal and the ideal of strict transfers is nilpotent.
\end{sectionrecap}

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=0.96\textwidth]{02_transfer_block_norms.pdf}
\caption{An operator represented by the norms of its blocks between packets. The diagonal entries preserve packets. Entries outside the diagonal describe transfers between packets.}
\label{w04:fig:transfer-blocks}
\end{figure}

\section{Transfer graphs and directed packet generation}

\begin{readerroadmap}
The transfer graph records which blocks between packets occur in a declared generating family.  Reachability constrains every word in that family.  To obtain an exact seed count from the graph, we also need hypotheses that let generation propagate along its edges.
\end{readerroadmap}
\subsection{Graphs generated by declared operators}

\begin{definition}[Transfer graph of a family generating the algebra]
\label{w04:def:transfer-graph}
Let $\Pcal=(P_\alpha)_{\alpha\in I}$ be a finite packet system on $X$ with every $P_\alpha\in\A$.  Let $\mathcal G\subseteq\A$ satisfy
\[
\A=\alg_{\bbk}\bigl(\{P_\alpha:\alpha\in I\}\cup\mathcal G\bigr),
\]
where $\alg_{\bbk}(E)$ denotes the unital subalgebra over $\bbk$ generated by $E$.  The transfer graph $\Gamma(\mathcal G,\Pcal)$ has vertex set $I$ and an arrow
\[
\alpha\longrightarrow\beta
\]
when
\[
P_\beta GP_\alpha\neq0
\]
for at least one $G\in\mathcal G$.  Reachability includes paths of length zero.
\end{definition}
\RecordID{PSC-I-D-TRANSFER-GRAPH}

\begin{theorem}[Reachability support of the generated algebra]
\label{w04:thm:algebra-reachability-support}
For every $A\in\A$,
\[
P_\beta AP_\alpha=0
\qquad\text{whenever }\beta\notin\Reach(\alpha).
\]
Equivalently,
\[
\A\subseteq\mathfrak M_{R_\Gamma},
\qquad
R_\Gamma:=\{(\beta,\alpha):\beta\in\Reach(\alpha)\}.
\]
\end{theorem}
\RecordID{PSC-I-T-ALGEBRA-REACHABILITY-SUPPORT}
\Depends{PSC-I-D-TRANSFER-GRAPH and PSC-I-C-BLOCK-POWERS.}

\begin{proof}
It is enough to treat a word in the generators and packet projectors.  Insert
\[
I=\sum_{\gamma\in I}P_\gamma
\]
between consecutive nonprojector generators.  Every resulting $(\beta,\alpha)$ block is a finite sum of products
\[
P_\beta G_mP_{\gamma_{m-1}}
G_{m-1}\cdots
P_{\gamma_1}G_1P_\alpha.
\]
A nonzero product requires every consecutive block to be nonzero, hence gives a directed path
\[
\alpha\to\gamma_1\to\cdots\to\gamma_{m-1}\to\beta.
\]
Packet projectors only insert stationary steps.  Thus a word has no block from $\alpha$ to an unreachable $\beta$.  Linear combinations preserve the same zero pattern.
\end{proof}

\begin{interpretation}
The graph belongs to the declared generating family within \(\End(X)\).  Multiplying its generators concatenates paths, so a word in them cannot create a block outside graph reachability.  Reachability alone gives less information in the other direction.  A nonzero edge block may reach only a proper subspace of its target packet.
\end{interpretation}

A path records a possible sequence of transfers.  It does not guarantee that the composed transfer is nonzero.  The image of one block may lie in the kernel of the next, and different path contributions may cancel when they are added.  The reachability theorem therefore gives a restriction on support.  To prove that a target packet is generated, we must also examine what the blocks do to vectors.  Surjectivity along edges will provide that additional information below.

\subsection{Reachability obstructions for seeds}
\begin{proposition}[Reachability obstruction for generated hulls]
\label{w04:prop:reachability-obstruction}
Let $I_0\subseteq I$ and let
\[
S\subseteq\bigoplus_{\alpha\in I_0}X_\alpha.
\]
Then
\[
\boxed{
\Hull_{\A}(S)
\subseteq
\bigoplus_{\beta\in\Reach(I_0)}X_\beta.
}
\]
In particular, no seed supported outside a source strongly connected component can generate a nonzero vector in that source component.
\end{proposition}
\RecordID{PSC-I-P-REACHABILITY-OBSTRUCTION}
\Depends{PSC-I-T-ALGEBRA-REACHABILITY-SUPPORT.}

\begin{proof}
For $s\in S$, write $s=\sum_{\alpha\in I_0}P_\alpha s$.  If $\beta$ is unreachable from $I_0$, then for every $A\in\A$,
\[
P_\beta As
=
\sum_{\alpha\in I_0}P_\beta AP_\alpha s
=0
\]
by \cref{w04:thm:algebra-reachability-support}.  The same holds for every finite linear combination of orbit vectors.
\end{proof}

\subsection{Packet pure generation and source components}
A strongly connected component groups packets that can reach one another.  The condensation graph replaces each such group by a single vertex.  It has no directed cycles between distinct components.  A source component has no incoming edge from another component, so generation there must begin with seed coordinates already present in that component.  The rank below records the effect of requiring each seed to lie in a single packet.

\Needspace{15\baselineskip}
\begin{definition}[Packet pure seed rank]
\label{w04:def:directed-seed-rank}
A vector is packet pure when it is zero or lies in one packet space $X_\alpha$, equivalently when its packet support has cardinality at most one.  Define
\[
\psrank_{\A,\Pcal}(X)
:=
\min\{|S|:S\text{ is packet-pure and }\A S=X\}.
\]
For $C\subseteq I$, put
\[
P_C:=\sum_{\alpha\in C}P_\alpha,
\qquad
X_C:=P_CX,
\qquad
\A_C:=P_C\A P_C,
\]
and define the local packet pure rank
\[
r_C:=\psrank_{\A_C,\Pcal|_C}(X_C).
\]
\end{definition}
\RecordID{PSC-I-D-DIRECTED-SEED-RANK}

\begin{proposition}[Basic packet pure rank bounds]
\label{w04:prop:packet-pure-rank-bounds}
For every $A$ module resolved into packets with $P_\alpha\in A$,
\[
\boxed{
\srank_A(X)
\leq
\psrank_{A,\Pcal}(X)
\leq
\sum_{\alpha\in I}
\srank_{P_\alpha A P_\alpha}(X_\alpha).
}
\]
The corner algebra on the right is unital on $X_\alpha$ with identity $P_\alpha$.
\end{proposition}
\RecordID{PSC-I-P-PACKET-PURE-RANK-BOUNDS}
\Depends{PSC-I-D-SEED-RANK and PSC-I-D-DIRECTED-SEED-RANK.}

\begin{proof}
Every packet pure generating family is an unrestricted generating family, which gives the first inequality.  For each $\alpha$, choose a minimal generating family $S_\alpha\subseteq X_\alpha$ for the corner action $P_\alpha A P_\alpha$.  The union $S=\bigcup_\alpha S_\alpha$ is packet pure.  Since every $x\in X$ has the unique decomposition $x=\sum_\alpha x_\alpha$ and every $x_\alpha$ lies in $(P_\alpha A P_\alpha)S_\alpha\subseteq AS$, the union generates $X$.  Its cardinality is at most the displayed sum.
\end{proof}

\begin{definition}[Packet system surjective along edges]
\label{w04:def:edge-surjective}
The module resolved into packets is surjective along edges relative to $\Gamma(\mathcal G,\Pcal)$ when, for every graph edge $\alpha\to\beta$, there exists $B\in\A$ such that the pure block
\[
P_\beta BP_\alpha:X_\alpha\twoheadrightarrow X_\beta
\]
is surjective.
\end{definition}
\RecordID{PSC-I-D-EDGE-SURJECTIVE}

\begin{theorem}[Source component formula for packet pure seed rank]
\label{w04:thm:source-component-rank}
Assume $I$ is finite, every packet space is nonzero, and the module resolved into packets is surjective along edges.  Let $\mathfrak C_0$ be the set of source strongly connected components of the condensation graph of $\Gamma(\mathcal G,\Pcal)$.  Then
\[
\boxed{
\psrank_{\A,\Pcal}(X)
=
\sum_{C\in\mathfrak C_0}r_C.
}
\]
\end{theorem}
\RecordID{PSC-I-T-SOURCE-COMPONENT-SEED-RANK}
\Depends{PSC-I-P-REACHABILITY-OBSTRUCTION and PSC-I-D-EDGE-SURJECTIVE.}
\Exports{Residual transport forests and directed source rank calculations.}

\begin{proof}
Let $S$ be a packet pure generating family for $X$.  Discard zero seeds, which do not change the generated hull, and fix a source component $C$.  Seeds outside $C$ cannot reach $C$ by \cref{w04:prop:reachability-obstruction}.  Moreover, for $s\in X_C$ and $A\in\A$,
\[
P_CAs=(P_CAP_C)s\in\A_Cs.
\]
Thus the seeds of $S$ lying in $X_C$ must generate $X_C$ under $\A_C$, and there are at least $r_C$ of them.  Summing over disjoint source components gives
\[
\psrank_{\A,\Pcal}(X)
\geq
\sum_{C\in\mathfrak C_0}r_C.
\]

For the reverse inequality, choose for each source component $C$ a packet pure family $S_C$ of size $r_C$ generating $X_C$ under $\A_C$, and put $S=\bigcup_CS_C$.  Then every source component lies in $\A S$.  Traverse the finite condensation graph in a topological order.  Suppose all components preceding a component $D$ that is not a source have already been shown to lie in $\A S$.  Choose an incoming condensation edge from such a component to $D$, represented by a graph edge $\alpha\to\beta$ with $\alpha$ already generated and $\beta\in D$.  Surjectivity along edges gives a pure block
\[
B_{\beta\alpha}:X_\alpha\twoheadrightarrow X_\beta.
\]
Because $X_\alpha\subseteq\A S$ and $\A S$ is invariant under $\A$, surjectivity implies $X_\beta\subseteq\A S$.  For any other vertex $\gamma\in D$, choose a directed path inside the strongly connected component from $\beta$ to $\gamma$.  Successive surjective edge blocks propagate the full packet space along the path, so $X_\gamma\subseteq\A S$.  Hence $X_D\subseteq\A S$.  Induction over the condensation graph gives $X=\A S$, proving the upper bound.
\end{proof}

\begin{hypothesisguide}
The formula for source components uses local generation inside those components and surjectivity along the edges.  Local generation supplies the starting packet spaces.  Surjectivity then propagates their full spaces through the condensation graph.  Without it, a path may exist while its blocks reach only a proper subspace.
\end{hypothesisguide}

\begin{definition}[Packet propagating system]
\label{w04:def:packet-propagating}
A packet system that is surjective along edges is called packet propagating when every packet space $X_\alpha$ is cyclic under its diagonal corner algebra
\[
P_\alpha\A P_\alpha.
\]
\end{definition}
\RecordID{PSC-I-D-PACKET-PROPAGATING}

\begin{corollary}[Unweighted source component count]
\label{w04:cor:source-component-count}
Assume the module resolved into packets is packet propagating and $X_\alpha\neq0$ for every $\alpha\in I$.  If $c_0$ denotes the number of source strongly connected components, then
\[
\boxed{
\psrank_{\A,\Pcal}(X)=c_0.
}
\]
\end{corollary}
\RecordID{PSC-I-C-SOURCE-COMPONENT-COUNT}
\Depends{PSC-I-T-SOURCE-COMPONENT-SEED-RANK.}

\begin{proof}
Fix a source component $C$ and a vertex $\alpha\in C$.  Choose a cyclic vector $s\in X_\alpha$ for $P_\alpha\A P_\alpha$.  It generates all of $X_\alpha$.  Strong connectivity and surjectivity along edges then propagate the whole packet space to every vertex of $C$.  Thus $r_C=1$ for every source component.  Apply \cref{w04:thm:source-component-rank}.
\end{proof}

\begin{boundary}[Mixed support seeds can merge source requirements]
\label{w04:bnd:packet-pure-boundary}
The source component formulas concern packet pure seeds.  They do not give the unrestricted seed rank.  For example, let
\[
\A=\bbk\times\bbk,
\qquad
X=\bbk\oplus\bbk
\]
with the coordinate action and the two coordinate packet projectors.  The transfer graph has two source components and
\[
\psrank_{\A,\Pcal}(X)=2,
\]
but the mixed vector $(1,1)$ is cyclic, so
\[
\srank_{\A}(X)=1.
\]
\end{boundary}
\RecordID{PSC-I-B-PACKET-PURE-BOUNDARY}

\begin{microexample}[title={Why mixed seeds change the answer}]
Let the acting algebra be diagonal on \(X=X_1\oplus X_2\), with no transfer between the packets.  Generation by packet pure seeds requires one seed in each source component, so \(\psrank=2\).  A single mixed vector \(x_1+x_2\) may generate both packets of dimension one under the diagonal action, so unrestricted seed rank can be \(1\).
\end{microexample}

\begin{sectionrecap}
Graph reachability restricts which blocks can be nonzero in the algebra generated by the declared operators.  Source components give the exact rank for packet pure seeds under the stated local generation and edge propagation hypotheses.  Seeds with several nonzero packet coordinates have a different minimum count and may meet several source requirements at once.
\end{sectionrecap}

%
\section{Coordinate transport, morphisms, invariant exact sequences, and completion}
\begin{readerroadmap}
This section follows packet data through changes of coordinates, maps between systems, and passage to a quotient.  It then explains the additional assumptions needed when density, topology, or completion enters the argument.
\end{readerroadmap}
\subsection{Coordinate changes and packet compatible morphisms}

\begin{theorem}[Coordinate transport]
\label{w04:thm:coordinate-transport}
Let $U:X\to Y$ be a vector space isomorphism and let $\Pcal=(P_\alpha)$ be a packet system on $X$.  Define
\[
Q_\alpha:=UP_\alpha U^{-1}.
\]
Then $\Qcal=(Q_\alpha)$ is a packet system on $Y$.  For $\widetilde T=UTU^{-1}$,
\[
\boxed{
Q_\beta\widetilde TQ_\alpha
=
U(P_\beta TP_\alpha)U^{-1}.
}
\]
Hence packet dimensions, zero patterns, and support preorders are invariant under coordinate transport.  If a declared algebra generating family $\mathcal G$ is transported to $U\mathcal G U^{-1}$, then its transfer graph and reachability relation are also preserved.
\end{theorem}
\RecordID{PSC-I-T-COORDINATE-TRANSPORT}
\Depends{PSC-I-D-PACKET-SYSTEM and PSC-I-D-TRANSFER-BLOCK.}

\begin{proof}
Conjugation preserves products and sums, so
\[
Q_\alpha Q_\beta
=UP_\alpha P_\beta U^{-1}
=\delta_{\alpha\beta}Q_\alpha,
\qquad
\sum_\alpha Q_\alpha=I_Y.
\]
The block identity is direct multiplication:
\[
Q_\beta\widetilde TQ_\alpha
=UP_\beta TP_\alpha U^{-1}.
\]
All listed invariants are determined by these transported blocks.
\end{proof}

\begin{interpretation}
An isomorphism changes the coordinates of each packet while preserving the direct sum structure.  Conjugating the projectors and the operator together preserves every block identity.  This is the linear prototype for the gauge changes used later in the series.
\end{interpretation}

\begin{definition}[Packet compatible operator morphism]
\label{w04:def:packet-morphism}
Let $(X,\A,\Pcal)$ and $(Y,\B,\Qcal)$ be packet resolved operator modules with packet index sets $I$ and $J$.  A packet compatible operator morphism is a triple
\[
(\Phi,\varphi,\sigma)
\]
consisting of a unital algebra homomorphism $\varphi:\A\to\B$, a linear map $\Phi:X\to Y$ satisfying
\[
\Phi(Ax)=\varphi(A)\Phi(x),
\]
and a map $\sigma:I\to J$ satisfying
\[
Q_j\Phi
=
\Phi P_{\sigma^{-1}(j)},
\qquad
P_{\sigma^{-1}(j)}:=
\sum_{\sigma(\alpha)=j}P_\alpha.
\]
An empty fiber is interpreted as the zero projector.
\end{definition}
\RecordID{PSC-I-D-PACKET-MORPHISM}

The packet index map records which source packets are grouped into each target packet.  Its compatibility equation says that projecting after transport gives the same result as first collecting those source packets.  The intertwining equation separately ensures that the declared operator actions agree with the transport.  Both conditions matter when comparing transfer blocks.

\begin{definition}[Morphism of seeded systems]
\label{w04:def:seed-morphism}
A morphism
\[
(X,\A,S,\Pcal)\longrightarrow(Y,\B,S',\Qcal)
\]
is a packet compatible operator morphism satisfying the seed condition
\[
\Phi(S)\subseteq\Hull_{\B}(S').
\]
In the topological category all maps and actions are required to be continuous and the seed condition uses the topological hull when declared.
\end{definition}
\RecordID{PSC-I-D-SEED-MORPHISM}

\begin{theorem}[Naturality of generated hulls and transfer blocks]
\label{w04:thm:naturality}
Let $(\Phi,\varphi,\sigma)$ be a packet compatible operator morphism.  For every subset $S\subseteq X$,
\[
\boxed{
\Phi(\Hull_{\A}(S))
=
\Hull_{\varphi(\A)}(\Phi(S))
\subseteq
\Hull_{\B}(\Phi(S)).
}
\]
For $T\in\A$ and $i,j\in J$,
\[
\boxed{
Q_j\varphi(T)Q_i\Phi
=
\sum_{\substack{\sigma(\beta)=j\\\sigma(\alpha)=i}}
\Phi P_\beta TP_\alpha.
}
\]
If $\Phi$ is surjective and $S$ generates $X$, then $\Phi(S)$ generates $Y$ under $\varphi(\A)$ and hence under $\B$.  If, in addition, the morphism is seeded, then $S'$ generates $Y$.
\end{theorem}
\RecordID{PSC-I-T-NATURALITY}
\Depends{PSC-I-D-PACKET-MORPHISM and PSC-I-T-BLOCK-MULTIPLICATION.}
\Exports{The canonical naturality theorem for every later realization.}

\begin{proof}
Every element of $\Phi(\Hull_{\A}(S))$ is a finite sum of vectors
\[
\Phi(As)=\varphi(A)\Phi(s),
\]
so it belongs to $\Hull_{\varphi(\A)}(\Phi(S))$.  Conversely, every generator $\varphi(A)\Phi(s)$ equals $\Phi(As)$, giving equality.

For the block formula, use intertwining and packet compatibility twice:
\begin{align*}
Q_j\varphi(T)Q_i\Phi
&=Q_j\varphi(T)\Phi P_{\sigma^{-1}(i)}\\
&=Q_j\Phi TP_{\sigma^{-1}(i)}\\
&=\Phi P_{\sigma^{-1}(j)}TP_{\sigma^{-1}(i)}\\
&=\sum_{\substack{\sigma(\beta)=j\\\sigma(\alpha)=i}}
\Phi P_\beta TP_\alpha.
\end{align*}
If $\Phi$ is surjective and $\Hull_{\A}(S)=X$, the hull equality gives $Y=\Hull_{\varphi(\A)}(\Phi(S))$.  If $\Phi(S)\subseteq\Hull_{\B}(S')$, then $\Hull_{\B}(\Phi(S))\subseteq\Hull_{\B}(S')$, so $S'$ generates $Y$.
\end{proof}

\begin{keyidea}
Naturality gives two ways to compute the same transported block.  One may apply the target operator between target projectors, or sum the source blocks whose packet indices map to those target indices and then apply the morphism.  The theorem also identifies the image of the generated hull.  These equalities make the comparison between the two systems precise.
\end{keyidea}

\begin{proposition}[Category of seeded packet systems]
\label{w04:prop:seed-category}
Packet compatible operator morphisms compose, seeded morphisms compose, and identity morphisms satisfy both definitions.  Thus packet resolved operator modules form a category $\mathbf{PktMod}$ and seeded packet systems form a category $\mathbf{SeedSys}$.
\end{proposition}
\RecordID{PSC-I-P-SEED-SYSTEM-CATEGORY}
\Depends{\nolinkurl{PSC-I-D-PACKET-MORPHISM},
\nolinkurl{PSC-I-D-SEED-MORPHISM}, and
\nolinkurl{PSC-I-T-NATURALITY}.}

\begin{proof}
Let $(\Phi,\varphi,\sigma):(X,\A,\Pcal)\to(Y,\B,\Qcal)$ and $(\Psi,\psi,\tau):(Y,\B,\Qcal)\to(Z,\Ccal,\Rcal)$ be morphisms.  Intertwining is preserved because
\[
\Psi\Phi(Ax)
=
\Psi(\varphi(A)\Phi x)
=
(\psi\circ\varphi)(A)\Psi\Phi x.
\]
For $k$ in the target packet set,
\begin{align*}
R_k\Psi\Phi
&=\Psi Q_{\tau^{-1}(k)}\Phi\\
&=\Psi\Phi
\sum_{\tau(\sigma(\alpha))=k}P_\alpha.
\end{align*}
Thus the composite packet map is $\tau\circ\sigma$.  If the morphisms are seeded, then
\[
\Phi(S)\subseteq\Hull_{\B}(S'),
\qquad
\Psi(S')\subseteq\Hull_{\Ccal}(S'').
\]
By \cref{w04:thm:naturality},
\[
\Psi\Phi(S)
\subseteq
\Psi(\Hull_{\B}(S'))
\subseteq
\Hull_{\Ccal}(\Psi(S'))
\subseteq
\Hull_{\Ccal}(S'').
\]
Identity maps satisfy the definitions with identity algebra and packet maps.
\end{proof}

\subsection{Invariant subspaces and quotient packets}
Passage to a quotient uses two separate invariance assumptions.  The packet projectors must preserve the subspace for packet coordinates to descend.  An operator must also preserve that subspace for its action, and hence its transfer blocks, to descend.  The first condition is enough for the packet exact sequence.  The second enters the corollary about transfer blocks.

\begin{theorem}[Packet exact sequence for an invariant subspace]
\label{w04:thm:packet-exact-sequence}
Let $K\leq X$ satisfy $P_\alpha K\subseteq K$ for every $\alpha$.  Define
\[
K_\alpha:=P_\alpha K=K\cap X_\alpha
\]
and
\[
\overline P_\alpha(x+K):=P_\alpha x+K.
\]
Then:
\begin{enumerate}[label=(\roman*)]
\item The nonzero restrictions $P_\alpha|_K$ form a packet system on $K$.
\item The nonzero $\overline P_\alpha$ form a packet system on $X/K$.
\item For every $\alpha$ there is a short exact sequence
\[
0\longrightarrow K_\alpha
\longrightarrow X_\alpha
\longrightarrow \overline P_\alpha(X/K)
\longrightarrow0,
\]
and
\[
\overline P_\alpha(X/K)
\cong
X_\alpha/(X_\alpha\cap K)
\cong
(X_\alpha+K)/K.
\]
\item The full exact sequence decomposes packetwise as the direct sum of these short exact sequences.
\end{enumerate}
\end{theorem}
\RecordID{PSC-I-T-PACKET-EXACT-SEQUENCE}
\Depends{PSC-I-T-EXACT-PACKET-COORDINATES.}
\Exports{Packetwise subobject and quotient constructions.}

\begin{proof}
Restriction preserves idempotency, pairwise annihilation, and the identity sum on $K$.  If $x\in K\cap X_\alpha$, then $x=P_\alpha x\in P_\alpha K$, proving $K_\alpha=K\cap X_\alpha$.

The quotient operator is well defined because replacing $x$ by $x+k$ changes $P_\alpha x$ by $P_\alpha k\in K$.  The idempotent and annihilation identities descend, and the sum is the identity on $X/K$.  The map $X_\alpha\to X/K$ has image $(X_\alpha+K)/K$ and kernel $X_\alpha\cap K$, giving the short exact sequence and the quotient isomorphisms.  Exact packet coordinates identify the original sequence with the direct sum over $\alpha$.
\end{proof}

\begin{microexample}[title={Packet descent to a quotient}]
Let \(X=X_1\oplus X_2\) and let \(K\subseteq X_1\) be a subspace.  The quotient has packets \(X_1/K\) and \(X_2\).  Any operator preserving \(K\) descends with the same organization by source and target packets, with blocks entering or leaving the first packet replaced by their induced quotient maps.  An induced block can become zero even when its original block is nonzero, so the pattern of nonzero blocks can shrink.  Any resulting zero packet is removed from the quotient packet system.
\end{microexample}

\begin{theorem}[Packet descent through an invariant quotient]
\label{w04:thm:quotient-packet-descent}
Under the hypotheses of \cref{w04:thm:packet-exact-sequence}, the operators
\[
\overline P_\alpha(x+K)=P_\alpha x+K
\]
are well-defined, pairwise annihilating idempotents with sum $I_{X/K}$, and the quotient map satisfies
\[
\boxed{\pi P_\alpha=\overline P_\alpha\pi.}
\]
After zero packets are removed, they form the canonical quotient packet system.
\end{theorem}
\RecordID{PSC-I-T-QUOTIENT-PACKET-DESCENT}
\Depends{PSC-I-T-PACKET-EXACT-SEQUENCE.}

\begin{proof}
All assertions are the quotient part of \cref{w04:thm:packet-exact-sequence}.  The intertwining identity follows directly from the definition:
\[
\overline P_\alpha\pi(x)=P_\alpha x+K=\pi P_\alpha(x).
\]
\end{proof}

\begin{corollary}[Restriction and quotient of transfer blocks]
\label{w04:cor:block-descent}
Under the hypotheses of \cref{w04:thm:packet-exact-sequence}, let $T\in\End(X)$ preserve $K$.  Then every block $T_{\beta\alpha}$ maps $K_\alpha$ into $K_\beta$, and the induced quotient operator $\overline T$ satisfies
\[
\boxed{
\overline T_{\beta\alpha}\,\pi
=
\pi T_{\beta\alpha},
}
\]
where $\pi:X\twoheadrightarrow X/K$.
\end{corollary}
\RecordID{PSC-I-C-QUOTIENT-PACKET-DESCENT}
\Depends{PSC-I-T-PACKET-EXACT-SEQUENCE.}

\begin{proof}
If $x\in K_\alpha$, then $Tx\in K$, so
\[
T_{\beta\alpha}x=P_\beta Tx\in K\cap X_\beta=K_\beta.
\]
On the quotient,
\[
\overline T_{\beta\alpha}\pi
=
\overline P_\beta\overline T\overline P_\alpha\pi
=
\pi P_\beta TP_\alpha.
\]
\end{proof}

\begin{corollary}[Topological packet exact sequence]
\label{w04:cor:topological-packet-exact-sequence}
If $X$ is Banach, the $P_\alpha$ are bounded, and $K$ is closed and packet invariant, then every packet sequence in \cref{w04:thm:packet-exact-sequence} is a short exact sequence of Banach spaces with bounded maps, and the quotient projectors are bounded.
\end{corollary}
\RecordID{PSC-I-C-TOPOLOGICAL-PACKET-EXACT-SEQUENCE}
\Depends{\nolinkurl{PSC-I-T-PACKET-EXACT-SEQUENCE} and
\nolinkurl{PSC-I-T-BANACH-PACKET-ISOMORPHISM}.}

\begin{proof}
Closedness of $K$ makes $X/K$ Banach.  The restricted projectors are bounded, and the quotient projectors are bounded because
\[
\|\overline P_\alpha(x+K)\|_{X/K}
\leq
\|P_\alpha\|\,\|x+K\|_{X/K}.
\]
The packet spaces are closed ranges of bounded idempotents.
\end{proof}

\subsection{Dense images, quotient topology, and completion}
Algebraic generation uses finite linear combinations of operator images.  Topological generation allows limits of those combinations in the declared topology.  A continuous surjection carries this approximation property to the target, but identifying the target with a topological quotient requires a further assumption. For background on topological vector spaces over the real and complex fields, see \cite{w04:schaeferWolff1999}.

\begin{theorem}[Dense realization theorem]
\label{w04:thm:dense-realization}
Let $X$ and $Y$ be Hausdorff topological vector spaces, let $\Phi:X\to Y$ be continuous, surjective, and intertwining with respect to $\varphi$, and let $S$ topologically generate $X$.  Then $\Phi(S)$ topologically generates $Y$.  If finite continuous packet systems satisfy
\[
Q_j\Phi=\Phi P_{\sigma^{-1}(j)},
\]
then
\[
\boxed{
Q_jY=\Phi(P_{\sigma^{-1}(j)}X)
}
\]
for every $j$.
\end{theorem}
\RecordID{PSC-I-T-DENSE-REALIZATION}
\Depends{PSC-I-T-NATURALITY.}

\begin{proof}
Given $y=\Phi(x)$, choose a net $x_\lambda\in\Hull_{\A}(S)$ converging to $x$.  Then
\[
\Phi(x_\lambda)\to y,
\]
and naturality places every $\Phi(x_\lambda)$ in $\Hull_{\B}(\Phi(S))$.  Hence the latter hull is dense.  For packets, one inclusion follows from compatibility.  Conversely, if $y=Q_jy$, choose $x$ with $\Phi(x)=y$.  Then
\[
y=Q_j\Phi(x)=\Phi P_{\sigma^{-1}(j)}x.
\]
\end{proof}

\begin{theorem}[Quotient topology and completed realization]
\label{w04:thm:quotient-topology}
Let $\Phi:X\twoheadrightarrow Y$ be a continuous linear quotient map between Hausdorff topological vector spaces, and put $K=\Ker\Phi$.  Then the induced map
\[
\widetilde\Phi:X/K\longrightarrow Y
\]
is a topological isomorphism.  If $D\subseteq X$ is a linear subspace whose image $\Phi(D)$ is dense in a complete space $Y$, then the completion of
\[
D/(D\cap K)
\]
in the topology transported from $Y$ is canonically isomorphic to $Y$.
\end{theorem}
\RecordID{PSC-I-T-QUOTIENT-TOPOLOGY-COMPLETION}
\Depends{PSC-I-T-COMPLETED-PRESENTATION, the definition of quotient topology, and uniqueness of completion.}

\begin{proof}
The algebraic first isomorphism theorem gives a bijection $\widetilde\Phi$.  By definition of the quotient topology, a set $U\subseteq X/K$ is open exactly when its preimage in $X$ is open.  Because $\Phi$ is a quotient map, this is equivalent to $\widetilde\Phi(U)$ being open in $Y$.  Thus $\widetilde\Phi$ is a homeomorphism.  The second statement applies the dense completion argument of \cref{w04:thm:completed-presentation} to the injective map $D/(D\cap K)\to Y$.
\end{proof}

\begin{boundary}[Continuous surjections and quotient topology]
\label{w04:bnd:topological-quotient}
Continuity and surjectivity transport density as in \cref{w04:thm:dense-realization}.  They do not by themselves identify the given topology on $Y$ with the quotient topology from $X$.  The stronger conclusion in \cref{w04:thm:quotient-topology} requires the quotient map hypothesis or an equivalent open mapping condition.
\end{boundary}
\RecordID{PSC-I-B-TOPOLOGICAL-QUOTIENT}

\begin{warningbox}
A continuous surjective linear map need not be a quotient map in arbitrary topological vector spaces.  The algebraic first isomorphism theorem gives a bijection on the quotient.  A topological isomorphism requires the quotient topology to agree with the target topology.  An applicable open mapping theorem can supply this agreement, as it does for continuous linear surjections between Banach spaces.
\end{warningbox}

The completion statement uses the topology transported from the target space.  This choice ensures that approximation in the quotient means approximation in the target.  A topology inherited from the original subspace need not give the same completion unless the two topologies agree.  The theorem therefore names the topology as part of its conclusion.

\begin{sectionrecap}
Packet systems transport by conjugation, form a category under packet compatible seeded morphisms, restrict to invariant subspaces, descend to invariant quotients, and survive completion under explicit boundedness and quotient topology hypotheses.
\end{sectionrecap}

\phantomsection\label{w04:fig:coordinate-transport}
\KMevidence{Numerical comparison}
In the numerical example with a nonorthogonal system, the products of
distinct transported projectors vanish to within rounding error. The
diagonal products retain their idempotent form.

\section{Realization functors and semantic theorem transport}
\begin{readerroadmap}
A later domain is a genuine realization only when the relevant structures and identities are preserved.  The purpose of this section is to replace informal analogy by a precise preservation profile.
\end{readerroadmap}
\subsection{Preservation profiles}

\begin{definition}[Realization functor and preservation profile]
\label{w04:def:realization-functor}
Let $\mathbf{SeedSys}_{\mathrm{abs}}$ be an abstract category of seed systems and let $\mathbf C_D$ be a domain category.  A realization functor is a functor
\[
\mathsf{Ev}_D:\mathbf{SeedSys}_{\mathrm{abs}}\longrightarrow\mathbf C_D
\]
with a declared preservation profile specifying which of the following structures are preserved:
\[
\begin{gathered}
0,\ I,\ \text{finite sums},\ \text{composition},\ \text{biproducts},\\
\text{kernels},\ \text{cokernels},\ \text{quotients},\ \text{tensor products},\\
\text{packet idempotents},\ \text{transfer blocks},\ \text{topological completions}.
\end{gathered}
\]
Preservation of a structure means preservation of its defining identity or universal property, not merely a similarity of notation.
\end{definition}
\RecordID{PSC-I-D-REALIZATION-FUNCTOR}

\begin{theorem}[Equational realization principle]
\label{w04:thm:realization-export}
Let $F:\mathbf C\to\mathbf D$ be an additive functor between preadditive categories.  Any equality of morphisms constructed from declared generating morphisms by finite sums, additive inverses, identities, zero maps, and composition is preserved by $F$.  Scalar multiplication by a coefficient ring is also preserved when the categories are enriched over that ring and $F$ is linear for the declared enrichment.  If a proof additionally uses a chosen biproduct, kernel, cokernel, quotient, tensor product, or completion and $F$ preserves that construction in its declared profile, then the corresponding proof diagram is transported to $\mathbf D$.
\end{theorem}
\RecordID{PSC-I-T-REALIZATION-EXPORT}
\Depends{PSC-I-D-REALIZATION-FUNCTOR.}
\Exports{The formal criterion for semantic transfer across domains.}

\begin{proof}
Functoriality gives
\[
F(I)=I,
\qquad
F(g\circ f)=F(g)\circ F(f),
\]
and additivity gives
\[
F(0)=0,
\qquad
F(f+g)=F(f)+F(g),
\qquad
F(-f)=-F(f).
\]
If the declared enrichment is present, linearity additionally gives $F(af)=aF(f)$ for every coefficient $a$.  A structural induction on the construction of a morphism expression therefore carries every permitted equational proof to its image under $F$.  If a step invokes a universal construction, preservation means that the image diagram satisfies the same universal property.  The uniquely induced morphism in the source proof is therefore carried to the uniquely induced morphism in the target proof.  Repeating this argument through the finite proof diagram transports the conclusion.
\end{proof}

\begin{interpretation}
The equational principle covers identities built from operations the functor preserves.  Additive identities require additivity.  Identities with scalar coefficients require linear enrichment.  Quotients, tensor products, completions, kernels, or limits require their own preservation assumptions.  The preservation profile records the assumptions needed to carry each step of the proof into the target category.
\end{interpretation}

\subsection{From equation transport to semantic realization}
\begin{proposition}[Realization export principle]
\label{w04:prop:realization-export}
Every canonical Paper I identity whose proof uses only the operations listed in a realization functor's verified preservation profile remains valid after applying that functor.  If the proof uses a domain-specific hypothesis not encoded by the functor, that hypothesis must be verified separately before the transported statement is promoted to a theorem.
\end{proposition}
\RecordID{PSC-I-P-REALIZATION-EXPORT}
\Depends{PSC-I-T-REALIZATION-EXPORT.}

\begin{proof}
The first assertion is \cref{w04:thm:realization-export}.  The second is a logical boundary: a functor transports established identities and preserved universal constructions, but it does not create an unverified analytic, topological, positivity, finiteness, or integrality hypothesis.
\end{proof}

\begin{definition}[Semantic realization criterion]
\label{w04:def:semantic-realization}
A domain theorem is a semantic realization of a canonical seed calculus theorem only when:
\begin{enumerate}[label=(\roman*)]
\item An explicit realization functor or intertwining construction is given.
\item The preservation profile covers every construction used in the canonical proof.
\item Every additional analytic, finiteness, convergence, positivity, or integrality hypothesis is verified in the domain.
\item The resulting conclusion is stated in the domain's native objects.
\end{enumerate}
Reuse of the words ``seed'', ``packet'', or ``transfer'' without these data is only syntactic reuse.
\end{definition}
\RecordID{PSC-I-D-SEMANTIC-REALIZATION}

\begin{warningbox}
A change of nouns is not a realization theorem.  Calling a frequency band, a ramification sector, and a symmetry sector a ``packet'' is only terminology until one exhibits the idempotents, proves reconstruction, identifies the transfer blocks, and checks that the relevant morphisms or limits preserve those structures.
\end{warningbox}

\begin{sectionrecap}
The preservation profile determines which equations and proof constructions pass to a new domain.  To transport a theorem we identify the realization, check each operation used in the proof, and verify the additional hypotheses of the new domain.
\end{sectionrecap}

\section{Canonical export interface and claim boundary}
\begin{readerroadmap}
When applying the foundational results, we can cite the stable identifier, state the domain hypotheses, and prove the step specific to the new realization.
\end{readerroadmap}

\begin{definition}[Worked realization interface]
\label{w04:def:reserved-example-slots}
The foundational calculus is illustrated by four canonical algebraic realizations:
\begin{enumerate}[label=(\roman*)]
\item A typed quiver reachability model.
\item An algebraic coordinate ring presentation.
\item A companion and repeated primary single-operator model.
\item Path and cycle adjacency models.
\end{enumerate}
The worked model sections below instantiate these four interfaces. A bilateral shift example records the analytic completion mechanism also used in Paper V. Computational specifications connect the proofs with the verification companion and are not premises of the foundational theorems.
\end{definition}
\RecordID{PSC-I-ALG-EXAMPLE-SLOTS}

\begin{definition}[Paper I export object]
\label{w04:def:paper-one-export}
The canonical Paper I export is
\[
\boxed{
\mathsf{PSC}_I=
\left(
\begin{array}{c}
\text{typed grammars and realized operator algebras},\\
\text{seed systems, free presentations, and seed rank},\\
\text{module-top, semisimple, and single-operator formulas},\\
\text{finite and unconditional packet coordinates},\\
\text{transfer blocks and support algebras},\\
\text{reachability and packet-pure source generation},\\
\text{morphisms, invariant exact sequences, quotients, completions},\\
\text{realization functors and equational theorem transport}
\end{array}
\right).
}
\]
\end{definition}
\RecordID{PSC-I-EXPORT}

\subsection{Use across papers}
\begin{center}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.26\textwidth}>{\raggedright\arraybackslash}p{0.18\textwidth}>{\raggedright\arraybackslash}p{0.49\textwidth}@{}}
\toprule
\textbf{Paper I export} & \textbf{Primary users} & \textbf{Later role}\\
\midrule
\endhead
Typed grammar and module equivalence & II to XII & Gives each domain a legal operator syntax and a concrete module realization.\\
Free seed presentation & IV, IX, X & Converts generated families into quotient presentations and relation modules.\\
Jacobson top seed rank & VII, X, XII & Computes minimal generators from semisimple multiplicity data.\\
Single-operator formula & IV, VI, IX & Resolves recurrence, companion, and spectral chain generator counts.\\
Exact packet coordinates & II to XII & Supplies analysis, synthesis, and packetwise equality.\\
Tensor and dual packet systems & V, VII, VIII, XI & Controls product systems, observables, and paired representations.\\
Transfer block multiplication & II to XII & Converts operator composition into sums over packet paths.\\
Block intertwining equations & III, VII, XI & Expresses global equivalence or gluing as local packet equations.\\
Support preorder algebra & II, VIII, X & Produces triangular transfer structure and nilpotent strict transfer ideals.\\
Source component seed rank & VIII, X & Identifies the packet pure source requirements under propagation hypotheses.\\
Packet exact sequences and quotient descent & III, VI, X, XII & Carries packets through constraints, reductions, and deformation quotients.\\
Semantic realization criterion & IV to XII & Specifies when a domain theorem is a true realization of the common calculus.\\
\bottomrule
\end{longtable}
\end{center}

\begin{boundary}[Exact limits of Paper I]
\label{w04:bnd:final-claim-boundary}
The existence of an exact packet decomposition does not imply that the decomposition is computationally discoverable, numerically well conditioned, statistically identifiable, dynamically invariant, or mathematically useful.  The condition number in \cref{w04:def:packet-condition-number} quantifies only coordinate stability once the packets are supplied.  Refinement towers, filtered transfer, nonlinear obstruction objects, automatic packet recovery, continuum limits, arithmetic lifts, and automorphic occupancy require additional theorems in later papers.
\end{boundary}
\RecordID{PSC-I-B-FINAL-CLAIM-BOUNDARY}

%
\section{A typed quiver model}

A small quiver model shows how the path algebra records a direction that the available seeds cannot reach.

Let the quiver have vertices $U,V$ and arrows
\[
R:U\to U,
\qquad
A:U\to V,
\qquad
B:V\to U,
\]
with the relation in the path algebra
\[
BA=e_U,
\]
whose realization is the operator identity $BA=I_U$.
Realize
\[
U=\bbk^2,
\qquad
V=\bbk^3,
\]
by
\[
R=
\begin{pmatrix}0&-1\\1&0\end{pmatrix},
\qquad
A(u_1,u_2)=(u_1,u_2,0),
\qquad
B(v_1,v_2,v_3)=(v_1,v_2).
\]
Starting from the seed $e_1\in U$, repeated application of $R$ spans $U$, and $A$ carries that span onto the first two coordinates of $V$. Any path from $U$ to $V$ ends with $A$ and therefore lands in $\im A$. The third coordinate direction, which spans $\ker B$, is unreachable from a seed supported only at $U$. Therefore the generated representation is
\[
U\oplus\Span\{(1,0,0),(0,1,0)\}
\subsetneq U\oplus V.
\]
Adding the seed $(0,0,1)\in V$ generates the full representation.

\begin{proposition}[Typed reachability certificate]
\label{w04:prop:typed-reachability}
In the preceding quiver realization, no seed supported at $U$ can generate the full representation, whereas the two seeds
\[
e_1\in U,
\qquad
e_3\in V
\]
do generate it.
\end{proposition}

\begin{proof}
The first claim follows because every path that starts at $U$ and ends in $V$ has final arrow $A$, so its image lies in $\im A$. For the second, $e_1$ and $Re_1$ span $U$. Their images under $A$ span $\im A$, and $e_3$ spans $\ker B$, the missing complementary direction in $V$.
\end{proof}

This example shows why a typed grammar is more than a notational convenience. The obstruction lies in the subspace $\ker B\subset V$, which is unreachable from seeds supported at $U$, and is visible before any coordinate calculation.

The arrow from one vertex to another records which type can be reached. Its image records which directions can be reached within that type. Here the first seed reaches both vertices, yet misses one direction at the second vertex. The extra seed supplies that direction directly. This is why reachability of a vertex alone does not settle generation of its entire space.

\section{Worked algebraic model: an elliptic coordinate ring}

Let $\operatorname{char}\bbk\ne2$ and let
\[
A=\bbk[x,y]/(y^2-x^3+x).
\]
The affine equation $y^2=x^3-x$ has classical discriminant $64$, which is nonzero under this hypothesis. Standard algebraic geometry then identifies its smooth projective completion as an elliptic curve \cite{w04:silverman2009}. The packet computation uses only the displayed relation in the quotient ring.
Every class has a unique normal form
\[
f(x,y)=a(x)+y b(x).
\]
Indeed, $y^2-(x^3-x)$ is monic of degree two in $y$, so division in $\bbk[x][y]$ gives a unique remainder of degree less than two in $y$. Concretely, every power $y^m$ with $m\ge2$ can be reduced using
\[
y^2=x^3-x.
\]

\subsection{One module seed and two address operators}

Take the seed
\[
s=1
\]
and let $M_x,M_y$ be multiplication by $x$ and $y$. Then
\[
M_x^iM_y^js=x^iy^j,
\]
so the algebra, regarded as a module over its multiplication algebra, is generated by one seed.

The two packet spaces are
\[
A_0=\bbk[x],
\qquad
A_1=y\bbk[x].
\]
Let
\[
P_0(a+yb)=a,
\qquad
P_1(a+yb)=yb.
\]
These idempotents are linear over $\bbk$, annihilate one another, and satisfy $P_0+P_1=I$. They are not module maps over $A$, because multiplication by $y$ exchanges the two packets.

Identify the packet coefficients by
\[
A_0\oplus A_1\longrightarrow\bbk[x]\oplus\bbk[x],
\qquad
(a,yb)\longmapsto(a,b).
\]
In these ordered coefficient coordinates, with $M_x$ and $M_{x^3-x}$ denoting multiplication on $\bbk[x]$,
\[
{
M_x=
\begin{pmatrix}
M_x&0\\
0&M_x
\end{pmatrix},
\qquad
M_y=
\begin{pmatrix}
0&M_{x^3-x}\\
I&0
\end{pmatrix}.
}
\]
The two rows of the second matrix record the outgoing packet coefficients. An even input enters the odd packet without an additional factor. An odd input returns to the even packet through the factor imposed by the curve equation. Applying the matrix twice therefore preserves each packet and multiplies its coefficient by that factor.

The relation is reconstructed as an operator identity:
\[
M_y^2=M_x^3-M_x.
\]

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=0.96\textwidth]{08_elliptic_packet_transfer.pdf}
\caption{Multiplication by $y$ exchanges the even and odd packets. The transfer from the odd packet to the even packet carries the relation weight $x^3-x$.}
\label{w04:fig:elliptic-transfer}
\end{figure}

\subsection{Exact product law}

Write
\[
f=a_0+ya_1,
\qquad
g=b_0+yb_1.
\]
Then
\[
{
fg
=
\bigl(a_0b_0+(x^3-x)a_1b_1\bigr)
+
y\bigl(a_0b_1+a_1b_0\bigr).
}
\]
This is a convolution law for the two packets. It is already visible at the linear operator level because multiplication by a fixed element is a transfer operator. The even output collects the product of the two even coefficients and the weighted product of the two odd coefficients. The odd output collects the two products with one even and one odd coefficient. The quotient relation is thus retained in the weight rather than discarded during the decomposition.

\begin{example}[Worked reduction]
Take
\[
f=x^2+y,
\qquad
g=x-y.
\]
Then
\[
\begin{aligned}
fg
&=x^3-x^2y+xy-y^2\\
&=x^3-x^2y+xy-(x^3-x)\\
&=x+(x-x^2)y.
\end{aligned}
\]
Thus
\[
P_0(fg)=x,
\qquad
P_1(fg)=(x-x^2)y.
\]
The symbolic certificate in the companion code performs the same quotient reduction exactly.
\end{example}

\subsection{What this example establishes}

The coordinate ring illustrates four distinct parts of the calculus:
\begin{enumerate}[label=(\roman*)]
\item the unit is a module seed.
\item $M_x$ and $M_y$ are address operators.
\item the curve equation is an operator relation.
\item parity in $y$ gives exact packet analysis, transfer, and reconstruction.
\end{enumerate}
It does not imply that every algebra can be presented as an algebra generated by one element. It shows instead that unital algebras are cyclic as modules over their full multiplication algebra.

\section{Worked signal model: a bilateral shift}

Let $\mathbb{F}\in\{\R,\C\}$ and let
\[
X=\ell^2(\Z;\mathbb F)
\]
with a family of bounded reindexing operators indexed by the integers
\[
(S_mx)[n]=x[n-m]
\qquad(m,n\in\Z).
\]
Thus $S_0=I$, $S_{m+r}=S_mS_r$, and $S_1$ is the usual bilateral shift. We use the standard conventions for Hilbert spaces and bounded operators of \cite{w04:conway1990}.
The impulse $\delta_0$ satisfies
\[
S_m\delta_0=\delta_m
\]
for every $m\in\Z$. Therefore sequences with finite support lie in its algebraic orbit hull and are dense in $\ell^2(\Z)$.

\begin{proposition}[Shift seed]
\label{w04:prop:shift-seed}
For $n\in\N$, let $G(n)$ mean that some finite seed set with $n$ elements has dense hull under the declared family $\{S_m:m\in\Z\}$. Then
\[
{
1=\min\{n\in\N:G(n)\}.
}
\]
Equivalently, one seed suffices and no empty seed family generates densely.
\end{proposition}

\begin{proof}
The orbit of $\delta_0$ contains every standard basis vector. Their finite linear span is dense, so $G(1)$ holds. The hull of the empty seed set is zero, while $\ell^2(\Z;\mathbb F)$ is nonzero, so $G(0)$ fails. Therefore $1$ is the least admissible finite cardinality.
\end{proof}

For $N\ge1$, define residue projectors
\[
(P_{N,j}x)[n]
=
\begin{cases}
x[n],&n\equiv j\pmod N,\\0,&\text{otherwise.}\end{cases}
\]
They form an orthogonal packet system and satisfy
\[
S_1P_{N,j}=P_{N,j+1}S_1,
\]
with indices modulo $N$. The shift is therefore a cyclic transfer between residue packets.

The seed claim concerns density, rather than equality with the algebraic hull. Finite linear combinations of shifted impulses give precisely the sequences with finite support. Taking their closure gives the whole Hilbert space. The packet decomposition and the choice of completion answer different questions, and both must be specified for this realization.

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=0.96\textwidth]{07_shift_packet_transfer.pdf}
\caption{Support among residue packets in the periodic shift model on 24 coordinates with six packets. Each input residue transfers into the next output residue. The theorem for the infinite bilateral shift is established separately in the text.}
\label{w04:fig:shift-transfer}
\end{figure}

\begin{boundary}
This section uses residue packets only to demonstrate the foundational transfer algebra. Nested refinement and structures for filter banks require additional definitions and are outside Paper I.
\end{boundary}

\section{Worked matrix models}

\subsection{The full matrix algebra}

Let $X=\bbk^n$ and let $\cA=M_n(\bbk)=\End_{\bbk}(X)$, with the full matrix algebra declared before a seed or target is chosen. By \cref{w04:cor:full-matrix}, every nonzero seed is cyclic. This is the maximal linear grammar on $X$. It does not give a compression result. Under a smaller declared operator algebra, the same vector need not be cyclic.

\subsection{Companion operators and repeated blocks}

For one operator $T$, \cref{w04:thm:single-operator} turns verified primary data
into an exact certificate for the minimum number of seeds.

\KMevidence{Numerical comparison}
We compare the Krylov ranks in two examples.
\begin{enumerate}[label=(\alph*)]
\item a nilpotent companion operator with one Jordan chain, for which the Krylov rank is $1,2,\ldots,n$.
\item two equal Jordan blocks, for which one diagonal seed produces a chain only as long as one block and then stalls.
\end{enumerate}

The second chain stops growing for an algebraic reason. The
two-dimensional scalar quotient certifies the lower bound in
\cref{w04:thm:single-operator}. Identifying that quotient with the space that
measures geometric multiplicity is the classical Jordan input stated above.

\section{Worked graph model: adjacency algebras}

Let $G$ be a nonempty finite graph with adjacency matrix $A_G$, and regard
$\bbk^{V(G)}$ as a module over $\bbk[A_G]$.  The general result applies directly to a spectral certificate. For a symmetric real adjacency matrix, the classical spectral theorem supplies such data.

Within one eigenspace, every polynomial in the adjacency operator acts by a scalar. A seed therefore supplies at most one vector direction in that eigenspace. Distinct eigenvalues can be separated by projector polynomials, so the same seed may supply one direction to each of several eigenspaces. With a complete eigenbasis, the largest eigenspace determines how many seeds are needed, rather than the number of distinct eigenvalues.

\begin{corollary}[Certified graph seed number]
\label{w04:cor:graph-rank}
Let $\bbk$ be a field and let $\Lambda$ be a nonempty finite set.  Suppose
there are pairwise distinct scalars $a_{\lambda}\in\bbk$, multiplicities
$m_{\lambda}\in\N$, and an eigenbasis
\[
\{b_{\lambda,j}:\lambda\in\Lambda,\ 1\le j\le m_{\lambda}\}
\]
of $\bbk^{V(G)}$ satisfying
\[
A_Gb_{\lambda,j}=a_{\lambda}b_{\lambda,j}.
\]
If $m_{\lambda}\le R$ for all $\lambda$ and
$m_{\lambda_*}=R$ for some $\lambda_*$, then $R$ is the least natural number
of adjacency seeds:
\[
{
R=\min\left\{r\in\N:
\begin{array}{l}
\text{there exist }s_1,\ldots,s_r\text{ with}\\[2pt]
\bbk^{V(G)}=\Span_{\bbk}
  \{p(A_G)s_j:p\in\bbk[t],\ 1\le j\le r\}
\end{array}
\right\}.
}
\]
\end{corollary}

\begin{proof}
The distinct eigenvalue labels give Lagrange polynomials that project onto
the individual eigenspace packets.  Padding one basis vector from every
packet into each of $R$ seeds gives the upper bound.  Projection to the
$m_{\lambda}$ eigenspace coordinates is a surjective scalar quotient, so any
generating family has at least $m_{\lambda}$ members for every $\lambda$.
The label $\lambda_*$ gives the matching lower bound $R$.
\end{proof}

\begin{boundary}[Input from spectral classification]
For a finite undirected graph over $\C$, the spectral theorem for real symmetric matrices
classically supplies a certificate of the displayed kind, and the numbers
$m_{\lambda}$ are the usual eigenvalue multiplicities. See
\cite{w04:brouwerHaemers2012}.  We verify the
formula for the number of seeds from the supplied eigenbasis and distinct eigenvalue
labels.  It does not derive diagonalizability from symmetry or implement an
eigensolver.
\end{boundary}

\subsection{Path graphs}

For every field $\bbk$ and every $n\ge1$, an endpoint of $P_n$ is a cyclic
vector for the adjacency operator.  Consequently one is the least finite
number of adjacency seeds:
\[
{
1=\min\left\{r\in\N:
\exists s_1,\ldots,s_r,\quad
\bbk^n=\Span_{\bbk}\{p(A_{P_n})s_j:p\in\bbk[t],\ 1\le j\le r\}
\right\}.
}
\]
Over $\C$, the familiar spectral description has the distinct eigenvalues
\[
\lambda_k=2\cos\frac{k\pi}{n+1},
\qquad 1\le k\le n,
\]
and the normalized eigenvectors have endpoint coordinate proportional to
\[
\sin\frac{k\pi}{n+1}\ne0.
\]
There is also a combinatorial proof valid over every field.  Let
\[
K_n=[e_1,Ae_1,\ldots,A^{n-1}e_1].
\]
Its $(i,j)$ entry counts walks of length $j-1$ from the first vertex to vertex $i$. This entry is zero when $i>j$, while the diagonal entry is one because there is a unique shortest walk of length $i-1$ from vertex $1$ to vertex $i$. Hence $K_n$ is upper triangular with unit diagonal, so
\[
\det K_n=1
\qquad(n\ge1).
\]
Thus the endpoint is cyclic for every path size, not merely for the tested range.

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=0.96\textwidth]{05_path_graph_seed_rank.pdf}
\caption{The endpoint Krylov certificate gives every nonempty path one adjacency seed.}
\label{w04:fig:path-rank}
\end{figure}

\subsection{Cycle graphs}

Two adjacent vertex vectors generate the adjacency module of every simple
cycle.  Over $\C$, a Fourier quotient built from a primitive root of unity supplies a matching
scalar obstruction of dimension two.  Hence, for every $n\ge3$, two is the
least finite number of adjacency seeds:
\[
{
2=\min\left\{r\in\N:
\exists s_1,\ldots,s_r,\quad
\C^n=\Span_{\C}\{p(A_{C_n})s_j:p\in\C[t],\ 1\le j\le r\}
\right\}.
}
\]
To see the upper bound directly, index the vertices modulo $n$.
The identity $Ae_j=e_{j-1}+e_{j+1}$ recovers successive vertex vectors
from $e_0$ and $e_1$, over any field. For the lower bound over $\C$, let
$\zeta$ be a primitive $n$th root of unity and define
\[
q(x)=\left(\sum_{j=0}^{n-1}\zeta^j x_j,
             \sum_{j=0}^{n-1}\zeta^{-j}x_j\right).
\]
Then $q(Ax)=(\zeta+\zeta^{-1})q(x)$. The images of $e_0$ and $e_1$
are $(1,1)$ and $(\zeta,\zeta^{-1})$, which are independent because
$\zeta\ne\zeta^{-1}$ for $n\ge3$. Thus $q$ is a scalar quotient
of dimension two, and \cref{w04:prop:scalar-quotient} gives the
matching lower bound.

The usual spectral description writes the eigenvalues as
\[
\lambda_k=2\cos\frac{2\pi k}{n},
\qquad 0\le k<n.
\]
The values for $k$ and $n-k$ coincide. Apart from the simple characters at $k=0$ and, for even $n$, $k=n/2$, the remaining Fourier characters occur in pairs. Therefore the maximum eigenspace multiplicity is two, although some eigenspaces have multiplicity one, and
the certified minimum above is two.

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=0.96\textwidth]{06_cycle_graph_seed_rank.pdf}
\caption{Cycle graphs have maximum eigenspace multiplicity two for the adjacency operator and therefore require two adjacency seeds, although one or two exceptional eigenspaces are simple.}
\label{w04:fig:cycle-rank}
\end{figure}

The path and cycle examples use nearly identical local operators.  Their
minimum finite seed numbers differ because the path has an
endpoint Krylov basis, whereas the cycle has a Fourier
quotient obstruction of dimension two.

\section{The common operator language}

The preceding examples can be written without changing the foundational notation.

\begin{longtable}{L{0.12\textwidth}L{0.13\textwidth}L{0.19\textwidth}L{0.17\textwidth}L{0.16\textwidth}}
\caption{Foundational realizations of the common operator language.}\label{w04:tab:dictionary}\\
\toprule
Realization & Seed & Operator grammar & Packets & Completion or quotient \\
\midrule
\endfirsthead
\toprule
Realization & Seed & Operator grammar & Packets & Completion or quotient \\
\midrule
\endhead
Coordinate ring & $1$ & $M_x,M_y$ & even/odd $y$ degree & quotient by $y^2-x^3+x$ \\
Shift system & $\delta_0$ & $(S_m)_{m\in\Z}$ & residue classes of $n$ & $\ell^2$ closure \\
Full matrix module & $s\ne0$ & $M_n(\bbk)$ & chosen idempotents & finite dimensional \\
Single operator & $s_1,\ldots,s_r$ & $\bbk[T]$ & primary or spectral & finite dimensional \\
Graph adjacency & vertex seeds & $\bbk[A_G]$ & eigenspaces & finite dimensional \\
Typed grammar & vertex seeds & path algebra $\bbk Q/I$ & vertex idempotents & relation quotient \\
\bottomrule
\end{longtable}

\Needspace{16\baselineskip}
For a finite ordered seed family $S=(s_1,\ldots,s_r)$, let $\varepsilon_S:\cA^{\oplus r}\to X$ be the seed evaluation map of \cref{w04:def:seed-evaluation}.  Its kernel is the relation module.  The free module modulo that kernel presents the generated hull by \cref{w04:thm:free-presentation}.  The invariant content is:
\[
{
\begin{aligned}
&\text{generated hull: }\Hull_{\cA}(S),\\
&\text{seed complexity: }\srank_{\cA}(X),\\
&\text{packet coordinates: }x\leftrightarrow(P_{\alpha}x)_{\alpha},\\
&\text{operator coordinates: }T\leftrightarrow(P_{\beta}TP_{\alpha})_{\beta,\alpha},\\
&\text{relation module: }N_S:=\Ker\varepsilon_S\leq\cA^{\oplus r},\\
&\text{free presentation: }\cA^{\oplus r}/N_S\cong\Hull_{\cA}(S),\\
&\text{coordinate invariance: }P_{\alpha}\mapsto UP_{\alpha}U^{-1},\\
&\text{realization: }\Phi A=\varphi(A)\Phi.
\end{aligned}
}
\]

\phantomsection\label{w04:fig:dependency}
The worked realizations use both the results on generators and the
identities for packets.

\phantomsection\label{w04:tab:results}
\section{Finite calculations}
We illustrate the identities with finite calculations. In the recorded
examples, the residuals for idempotence, mutual annihilation,
completeness, and operator reconstruction were zero. After a change of
coordinates, the largest reported projector residual was
$1.85\times10^{-15}$. The companion matrix required one seed, and two
equal Jordan blocks required two. These calculations illustrate the
general rank formulas proved above.

The finite shift pattern recovered by the experiment is
\[
\begin{pmatrix}
0&0&0&1\\
1&0&0&0\\
0&1&0&0\\
0&0&1&0
\end{pmatrix},
\]
which is the exact packet adjacency of a cyclic transfer among four phases.

\subsection{Algorithms}

The following finite constructions specify the outputs and the hypotheses needed to compute them.

\begin{construction}[Closure specification for the orbit hull]
\label{w04:con:orbit-hull-algorithm}
Let $V$ have finite dimension, let $(O_i)_{i\in I}$ be a finite operator
family, and let $S\subseteq V$.  Define
\[
W_0=\Span_{\bbk}S,
\qquad
W_{n+1}=W_n+\sum_{i\in I}O_i(W_n).
\]
Then there is an $n\in\N$ such that
\[
W_{n+1}=W_n
\qquad\text{and}\qquad
W_n=\Hull_{(O_i)}(S),
\]
where the right side is the least subspace containing $S$ and invariant under
every $O_i$.  Thus the ascending subspace iteration terminates and its stable
value is exactly the finite operator hull.

Each strict enlargement increases dimension, so finite dimension prevents the iteration from continuing indefinitely. Equality at one step means that applying any declared operator keeps every vector in the current subspace. The stable subspace is therefore invariant, while every earlier step belongs to any invariant subspace that contains the seeds.
\end{construction}

\begin{construction}[Table specification for transfer blocks]
\label{w04:con:transfer-block-algorithm}
Given finite projector systems $(P_i)_{i\in I}$ and $(Q_j)_{j\in J}$ and a
linear map $T$, form the table
\[
B_{ji}=Q_jTP_i.
\]
Its assembly reconstructs the input map exactly,
\[
\sum_{j\in J}\sum_{i\in I}B_{ji}=T,
\]
and its reported support relation is exactly
$\{(i,j):B_{ji}\ne0\}$.  The latter equality is the specification of the
transfer graph output. To decide the edge list we also need a test for zero in the coefficient field.
\end{construction}

\begin{construction}[Exact graph seed rank from a certificate]
\label{w04:con:exact-graph-seed-rank}
For a finite square matrix $A$ over a field $K$, define the noncomputable exact
spectral quantity
\[
r_{\mathrm{spec}}(A)
=
\max_{\mu\in\Spec_K(A)}
\dim_K\ker(A-\mu I),
\]
with value zero for an empty spectrum.  Suppose an exact certificate supplies
a finite eigenbasis indexed by labels and multiplicities, the eigenvalue
equations, a multiplicity bound attained by one label, projector polynomials
that extract the padded eigenbasis generators, coverage of every spectral
value by a label, equality of the declared and actual eigenspace dimensions,
and membership of the maximizing eigenvalue in the spectrum.  Then
$r_{\mathrm{spec}}(A)$ is the least natural number of seeds under polynomial orbits
for $A$.

This is a verified certificate checker/specification.  It does not construct
the eigenbasis, prove that a symmetric matrix is diagonalizable, or implement
an exact eigensolver.  The companion Python code performs symbolic
computations in the reported finite graph range. The path and cycle
results for every size are proved separately above.
\end{construction}

\section{Reading guide: common confusions and diagnostic questions}

\subsection{Common confusions}
\begin{center}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.26\textwidth}>{\raggedright\arraybackslash}p{0.68\textwidth}@{}}
\toprule
\textbf{Do not conflate} & \textbf{Correct distinction}\\
\midrule
\endhead
Grammar with realized algebra & The grammar may contain relations or words that act as zero.  Seed rank depends only on the image action.\\
Seed with basis vector & A seed is a generator under an algebra action.  One seed may generate a module with large dimension.\\
Cyclic vector with eigenvector & A cyclic vector must generate the whole module under operator words.  It is usually not an eigenvector.\\
Packet with orthogonal subspace & A packet is the range of an idempotent in a complete annihilating family.  Orthogonality is optional.\\
Exact reconstruction with good conditioning & Algebraic inverse identities may coexist with large analysis and synthesis norms.\\
Nonzero transfer edge with surjective transfer & A nonzero block can have small rank.  Graph reachability alone does not prove generation.\\
Seed rank for single packet seeds with unrestricted seed rank & Seeds supported in several packets may meet several source components simultaneously.\\
Continuous surjection with quotient isomorphism & The target topology must agree with the quotient topology.\\
Repeated notation with semantic realization & A true realization must preserve a declared collection of operations and identities.\\
\bottomrule
\end{longtable}
\end{center}

\subsection{Diagnostic questions for a new application}
Before claiming that a new subject is a realization of Paper I, answer the following.
\begin{enumerate}
\item What is the fixed operator grammar or acting algebra?
\item What is the concrete realization space or module?
\item Which seeds are declared before the target is chosen?
\item Is generation algebraic, topological, probabilistic, or approximate?
\item What are the idempotent packets, and in what sense do they sum to the identity?
\item Are the packets finite, countable unconditional, or merely formal?
\item What are the transfer blocks, and which blocks are known to vanish?
\item Which morphisms preserve the packet system?
\item Which quotient, completion, tensor, or limit operations must be preserved?
\item What exact theorem from Paper I is being specialized, and what new domain theorem remains to be proved?
\end{enumerate}

\subsection{Theorem spine at a glance}
\ConceptChain{
\(
\begin{array}{c}
\text{free seed presentation}\\[0.25em]
\Downarrow\\[-0.1em]
\text{minimal generator number}\\[0.25em]
\Downarrow\\[-0.1em]
\text{reduction modulo the Jacobson radical}\\[0.25em]
\Downarrow\\[-0.1em]
\text{semisimple or primary computation}
\end{array}
\qquad\qquad
\begin{array}{c}
\text{packet idempotents}\\[0.25em]
\Downarrow\\[-0.1em]
\text{exact analysis/synthesis}\\[0.25em]
\Downarrow\\[-0.1em]
\text{transfer block algebra}\\[0.25em]
\Downarrow\\[-0.1em]
\text{graphs, quotients, and realization}
\end{array}
\)
}

%
\section{Notation and convention ledger}
\begin{multicols}{2}
\begin{description}[style=nextline,font=\normalfont\bfseries]
\item[Address.] An operator word applied to a seed.
\item[Analysis.] The map sending an object to all packet coordinates.
\item[Block support.] The set of packet pairs \((\beta,\alpha)\) for which \(P_\beta TP_\alpha\neq0\).
\item[Collapsed realization.] The direct sum of all typed vertex spaces.
\item[Condensation graph.] The acyclic graph obtained by collapsing strongly connected components.
\item[Generated hull.] The submodule generated by a seed family, or its declared closure.
\item[Grammar.] A typed quiver and relation ideal describing legal operator words.
\item[Packet.] The range of one idempotent in a complete annihilating family.
\item[Packet pure.] Supported in at most one packet.
\item[Preservation profile.] The operations a realization functor is required to preserve.
\item[Realized algebra.] The image of the grammar algebra in the endomorphism algebra of a realization.
\item[Seed rank.] The smallest cardinality of a generating family. For a finite value, this is the minimum number of seeds.
\item[Source component.] A strongly connected component with no incoming edge in the condensation graph.
\item[Synthesis.] The map adding packet coordinates into the original object.
\item[Transfer block.] The map from one packet space to another obtained by sandwiching an operator between packet projectors.
\item[Transfer graph.] The directed graph formed from nonzero blocks of a declared algebra generating family.
\end{description}
\end{multicols}

\begin{sectionrecap}[title={Applying the results of this chapter}]
For a concrete calculation, first reduce the action to the realized algebra.  Next compute or bound seed rank using quotients, the module top, or primary decomposition.  Then declare the packet system and use exact analysis and synthesis.  Finally move all operator equations into transfer blocks, where support, graph, quotient, and functorial constraints become explicit.
\end{sectionrecap}

\section{Dependence of the results}
We obtain the free presentation from the seed evaluation map and the first isomorphism theorem. Completion gives the corresponding topological statement. Quotient monotonicity and the lifting of generators yield the bounds for exact sequences. In the semisimple case, the calculation of seed rank uses Nakayama's lemma and the multiplicities in the regular module.

The packet results start from an idempotent decomposition. Reconstruction gives the multiplication law for blocks, from which we derive the support and reachability criteria. Intertwining and aggregation give naturality. The supplementary material identifies the individual dependencies.

\par
\section{Conclusions and further use}

The results establish the following tools for working with a declared operator action and packet system:
\begin{enumerate}[label=\textbf{I.\arabic*.},leftmargin=*,itemsep=0.3em,topsep=0.4em]
\item The two-sided annihilator criterion is proved in \cref{w04:prop:two-sided-annihilator}.
\item Generator detection modulo the Jacobson radical is proved in \cref{w04:thm:module-top}.
\item The semisimple seed rank formula applies over arbitrary division rings, with the conventions for left and right modules kept explicit in \cref{w04:thm:semisimple-seed-rank}.
\item The single-operator formula and its cyclic criteria apply over arbitrary fields in \cref{w04:thm:single-operator,w04:cor:cyclic-matrix}.
\item The countable unconditional packet theorem is proved in \cref{w04:thm:countable-packets}.
\item The classification of support compatible with $*$ is proved in \cref{w04:cor:star-support}.
\item The weighted source component formula gives the packet pure generation requirement under the propagation hypotheses in \cref{w04:thm:source-component-rank}.
\item Seed system composition, packet exact sequences, quotient block descent, dense realization, quotient completion, and semantic theorem transport are proved in \cref{w04:prop:seed-category,w04:thm:packet-exact-sequence,w04:cor:block-descent,w04:thm:dense-realization,w04:thm:quotient-topology,w04:thm:realization-export}.
\item Exact sequence bounds, monotonicity under enlargement of the acting algebra, coordinate stability, projection onto diagonal blocks, and preorder decomposition are established in \cref{w04:thm:exact-sequence-bounds,w04:prop:acting-algebra-monotonicity,w04:prop:conditioned-coordinates,w04:prop:block-diagonal-projection,w04:thm:preorder-decomposition}.
\end{enumerate}

\par

\par\clearpage
\expandafter\xdef\csname KMbackstate04part\endcsname{\number\value{part}}
\expandafter\xdef\csname KMbackstate04chapter\endcsname{\number\value{chapter}}
\expandafter\xdef\csname KMbackstate04section\endcsname{\number\value{section}}
\expandafter\xdef\csname KMbackstate04subsection\endcsname{\number\value{subsection}}
\expandafter\xdef\csname KMbackstate04subsubsection\endcsname{\number\value{subsubsection}}
\expandafter\xdef\csname KMbackstate04equation\endcsname{\number\value{equation}}
\expandafter\xdef\csname KMbackstate04figure\endcsname{\number\value{figure}}
\expandafter\xdef\csname KMbackstate04table\endcsname{\number\value{table}}
\expandafter\xdef\csname KMbackstate04footnote\endcsname{\number\value{footnote}}
\expandafter\xdef\csname KMbackstate04tocdepth\endcsname{\number\value{tocdepth}}
\expandafter\xdef\csname KMbackstate04secnumdepth\endcsname{\number\value{secnumdepth}}
\expandafter\xdef\csname KMbackstate04theorem\endcsname{\number\value{theorem}}
\KMfinish
\KMstart{05}
\def\KMchap{5}\def\KMguide{kmpart2}\def\KMpart{II}\def\KMrunning{Refinement and weighted transfer}\def\KMbridge{When a coarse block splits into a sum of finer blocks, we can often bound the divisibility of the sum from the weights of its terms. To decide when the bound is sharp, we must compare the leading coefficients along competing paths.}
\def\chaptername{Chapter 5\space\textperiodcentered\space\S}
\KMarticle
\KMreset{boundary}
\KMreset{certificate}
\KMreset{construction}
\KMreset{corollary}
\KMreset{definition}
\KMreset{example}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{remark}
\KMreset{standardfact}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother

\definecolor{accent}{gray}{0}\definecolor{muted}{gray}{0.2039}
\frenchspacing\emergencystretch=3em\clubpenalty=10000\widowpenalty=10000\raggedbottom

\pretocmd{\section}{\Needspace{7\baselineskip}}{}{}\pretocmd{\subsection}{\Needspace{5\baselineskip}}{}{}
\allowdisplaybreaks\setstretch{1.055}\setlength{\parskip}{.3em}\setlength{\parindent}{1.35em}
\setlist[itemize]{topsep=.35em,itemsep=.15em,leftmargin=1.6em}\setlist[enumerate]{topsep=.35em,itemsep=.15em,leftmargin=1.8em}
\hypersetup{pdftitle={Projector-Resolved Seed Calculus II: Refinement, Weighted Transfer and Integral Separation},pdfauthor={Komorebi P.},colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent}

\lstset{basicstyle=\ttfamily\footnotesize,breaklines=true,frame=single,showstringspaces=false,columns=fullflexible,keepspaces=true}
\newtheorem{theorem}{Theorem}[section]
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}
\newtheorem{definition}[definition]{Definition}
\aliascntresetthe{definition}
\newaliascnt{example}{theorem}
\newtheorem{example}[example]{Example}
\aliascntresetthe{example}
\newaliascnt{standardfact}{theorem}
\newtheorem{standardfact}[standardfact]{Standard Fact}
\aliascntresetthe{standardfact}
\theoremstyle{remark}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}

\crefname{theorem}{theorem}{theorems}
\crefname{proposition}{proposition}{propositions}
\crefname{lemma}{lemma}{lemmas}
\crefname{corollary}{corollary}{corollaries}
\crefname{definition}{definition}{definitions}
\crefname{example}{example}{examples}
\crefname{standardfact}{standard fact}{standard facts}
\crefname{remark}{remark}{remarks}

\newcommand{\bbk}{\Bbbk}
\newcommand{\OO}{{\mathcal O}}
\newcommand{\Acal}{\mathcal A}
\newcommand{\Bcal}{\mathcal B}
\newcommand{\Pcal}{\mathcal P}
\newcommand{\Qcal}{\mathcal Q}
\newcommand{\Scal}{\mathcal S}
\newcommand{\Rcal}{\mathcal R}
\newcommand{\End}{\operatorname{End}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Ker}{\operatorname{Ker}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\length}{\operatorname{length}}
\newcommand{\val}{\operatorname{val}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\Supp}{\operatorname{Supp}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\lcmop}{\operatorname{lcm}}
\newcommand{\expn}{\operatorname{exp}}

\providecommand{\Seed}{\mathfrak S}
\providecommand{\cX}{\mathcal X}
\providecommand{\cA}{\mathcal A}
\providecommand{\cB}{\mathcal B}
\providecommand{\cC}{\mathcal C}
\providecommand{\cD}{\mathcal D}
\providecommand{\cF}{\mathcal F}
\providecommand{\cG}{\mathcal G}
\providecommand{\cO}{\mathcal O}
\providecommand{\cP}{\mathcal P}
\providecommand{\cR}{\mathcal R}
\providecommand{\cS}{\mathcal S}
\providecommand{\cT}{\mathcal T}
\providecommand{\End}{\operatorname{End}}
\providecommand{\Hom}{\operatorname{Hom}}
\providecommand{\im}{\operatorname{im}}
\providecommand{\Ker}{\operatorname{Ker}}
\providecommand{\Spec}{\operatorname{Spec}}
\providecommand{\Res}{\operatorname{Res}}
\providecommand{\Hol}{\operatorname{Hol}}
\providecommand{\Tr}{\operatorname{Tr}}
\providecommand{\diag}{\operatorname{diag}}
\providecommand{\id}{\mathrm{id}}
\providecommand{\bbk}{\mathbb{k}}
\providecommand{\N}{\mathbb N}
\providecommand{\Z}{\mathbb Z}
\providecommand{\C}{\mathbb C}
\providecommand{\Q}{\mathbb Q}
\providecommand{\F}{\mathbb F}
\providecommand{\OO}{{\mathcal O}}
\providecommand{\Frac}{\operatorname{Frac}}
\providecommand{\val}{\operatorname{val}}
\providecommand{\wt}{\operatorname{wt}}
\providecommand{\lcm}{\operatorname{lcm}}
\providecommand{\packet}[2]{#1_{#2}}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}

\theoremstyle{definition}\newtheorem{construction}[theorem]{Construction}\newtheorem{certificate}[theorem]{Numerical Certificate}
\theoremstyle{remark}\newtheorem{boundary}[theorem]{Boundary}

%
\makeatletter

\definecolor{accent}{gray}{0}
\definecolor{ink}{gray}{0}
\definecolor{muted}{gray}{0.2039}
\definecolor{light}{gray}{0.9529}
\providecommand{\KomorebiTitle}{Projector Resolved Seed Calculus II}
\providecommand{\KomorebiSubtitle}{Refinement towers, weighted transfer, and integral separation of operator packets}
\providecommand{\KomorebiSeries}{Paper II}
\providecommand{\KomorebiKind}{Modern Monograph}
\providecommand{\KomorebiEdition}{Edition date supplied by current publication build}
\providecommand{\KomorebiShortTitle}{Paper II}
\providecommand{\KomorebiCoverTitle}{Projector Resolved\\Seed Calculus II}
\providecommand{\KomorebiTitleSize}{31}
\providecommand{\KomorebiTitleLeading}{36}
\providecommand{\KomorebiProfile}{monograph}
\providecommand{\KomorebiOrientation}{portrait}
\providecommand{\KomorebiCoverBlurb}{An exact account of how packet coordinates refine, weighted transfers accumulate, and rational splittings become visible on an integral lattice.}
\newcommand{\KomorebiSetup}{}
\newtcolorbox{readerroadmap}[1][]{monographpanel,title={A route through this section},#1}
\newtcolorbox{keyidea}[1][]{monographpanel,title={The central idea},#1}
\newtcolorbox{interpretation}[1][]{monographpanel,colback=black!2,title={How to read the result},#1}
\newtcolorbox{microexample}[1][]{monographpanel,title={A small example},#1}
\newtcolorbox{sectionrecap}[1][]{monographpanel,colback=white,title={What we have established},#1}
\newcommand{\KomorebiCover}{}
\newcommand{\KomorebiOpeningNote}[1]{\begin{readerroadmap}[title={How to use this volume}]#1\end{readerroadmap}\medskip}
\AtBeginDocument{\renewcommand{\setminus}{\mathbin{\backslash}}}

\newcommand{\Opening}[1]{\begingroup\par\medskip\noindent{\normalfont\bfseries #1\par}\medskip}
\newcommand{\ReadingPath}[1]{\par\endgroup\Needspace{4\baselineskip}\medskip{\normalfont\small\scshape\color{black}Where to continue\par}{\small #1\par}\Needspace{5\baselineskip}\medskip\pdfbookmark[2]{Overview}{w05:overview}}
\newenvironment{workednote}[1]{\begin{tcolorbox}[monographpanel,unbreakable,colback=light!55!white,title={#1}]}{\end{tcolorbox}}
\tikzset{dotbox/.style={fill=light,text=ink,minimum width=12mm,minimum height=8mm,inner sep=3pt},route/.style={-{Stealth[length=2mm]},accent,line width=0.85pt},tagline/.style={font=\sffamily\small,text=muted}}

\tcbset{monographpanel/.style={enhanced,breakable,sharp corners,boxrule=0pt,colback=white,colframe=white,coltext=black,coltitle=KMnavy,colbacktitle=white,borderline west={.6pt}{0pt}{KMrule},attach title to upper={.\enspace},fonttitle=\normalfont\scshape,left=6pt,right=0pt,top=0pt,bottom=0pt,before skip=6pt,after skip=6pt}}
\makeatother
\renewcommand{\KomorebiKind}{Modern Monograph}
%
\renewcommand{\KomorebiEdition}{19 October 2026}
\KomorebiSetup
%
\providecommand{\OO}{{\mathcal O}}
\providecommand{\FF}{\mathbb F}\providecommand{\QQ}{\mathbb Q}\providecommand{\ZZ}{\mathbb Z}\providecommand{\RR}{\mathbb R}
\providecommand{\Spec}{\operatorname{Spec}}\providecommand{\Supp}{\operatorname{Supp}}\providecommand{\Fitt}{\operatorname{Fitt}}
\providecommand{\Ann}{\operatorname{Ann}}\providecommand{\coker}{\operatorname{coker}}\providecommand{\im}{\operatorname{im}}
\providecommand{\rank}{\operatorname{rank}}\providecommand{\Tr}{\operatorname{Tr}}\providecommand{\id}{\operatorname{id}}
\providecommand{\whot}{\mathbin{\widehat\otimes}}\providecommand{\m}{\mathfrak m}\providecommand{\p}{\mathfrak p}

\providecommand{\CC}{\mathbb C}
\providecommand{\kk}{\mathbb k}
\renewcommand{\AA}{\mathcal A}
\providecommand{\BB}{\mathcal B}
\providecommand{\Hull}{\operatorname{Hull}}
\providecommand{\srank}{\operatorname{srank}}
\providecommand{\Span}{\operatorname{span}}
\providecommand{\End}{\operatorname{End}}
\providecommand{\diag}{\operatorname{diag}}
\providecommand{\Ker}{\operatorname{ker}}
\providecommand{\norm}[1]{\left\lVert#1\right\rVert}
\providecommand{\mat}[1]{\begin{pmatrix}#1\end{pmatrix}}

\BeforeBeginEnvironment{theorem}{\par\Needspace{8\baselineskip}}
\BeforeBeginEnvironment{definition}{\par\Needspace{7\baselineskip}}

\title[Projector Resolved Seed Calculus II]{Projector Resolved Seed Calculus II: Refinement towers, weighted transfer, and integral separation of operator packets}
\author{Komorebi P.}
\date{}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother
\makeatletter
\@ifundefined{color@ink}{}{\colorlet{ink}{black}}%
\@ifundefined{color@Ink}{}{\colorlet{Ink}{black}}%
\@ifundefined{color@Text}{}{\colorlet{Text}{black}}%
\@ifundefined{color@accent}{}{\colorlet{accent}{black}}%
\@ifundefined{color@Accent}{}{\colorlet{Accent}{black}}%
\@ifundefined{color@Navy}{}{\colorlet{Navy}{black}}%
\@ifundefined{color@Muted}{}{\colorlet{Muted}{black}}%
\@ifundefined{color@muted}{}{\colorlet{muted}{black}}%
\@ifundefined{color@MutedInk}{}{\colorlet{MutedInk}{black}}%
\@ifundefined{color@bodyink}{}{\colorlet{bodyink}{black}}%
\@ifundefined{color@bodyInk}{}{\colorlet{bodyInk}{black}}%
\@ifundefined{color@RCInk}{}{\colorlet{RCInk}{black}}%
\@ifundefined{color@RCPlum}{}{\colorlet{RCPlum}{black}}%
\@ifundefined{color@RCMulberry}{}{\colorlet{RCMulberry}{black}}%
\@ifundefined{color@TextInk}{}{\colorlet{TextInk}{black}}%
\@ifundefined{color@DeepBlue}{}{\colorlet{DeepBlue}{black}}%
\@ifundefined{color@PaperInk}{}{\colorlet{PaperInk}{black}}%
\@ifundefined{color@inkblack}{}{\colorlet{inkblack}{black}}%
\@ifundefined{color@Blue}{}{\colorlet{Blue}{black}}%
\@ifundefined{color@Teal}{}{\colorlet{Teal}{black}}%
\@ifundefined{color@Primary}{}{\colorlet{Primary}{black}}%
\@ifundefined{color@inktext}{}{\colorlet{inktext}{black}}%
\@ifundefined{color@Dark}{}{\colorlet{Dark}{black}}%
\@ifundefined{color@heading}{}{\colorlet{heading}{black}}%
\@ifundefined{color@textink}{}{\colorlet{textink}{black}}%
\@ifundefined{color@Ocean}{}{\colorlet{Ocean}{black}}%
\@ifundefined{color@BookInk}{}{\colorlet{BookInk}{black}}%
\@ifundefined{color@ColorText}{}{\colorlet{ColorText}{black}}%

\ifdefined\tcbset
\tcbset{monographpanel/.style={enhanced,breakable,sharp corners,boxrule=0pt,colback=white,colframe=white,coltext=black,coltitle=KMnavy,colbacktitle=white,borderline west={.6pt}{0pt}{KMrule},attach title to upper={.\enspace},fonttitle=\normalfont\scshape,left=6pt,right=0pt,top=0pt,bottom=0pt,before skip=6pt,after skip=6pt}}
\fi

\ifdefined\hypersetup\hypersetup{hidelinks,colorlinks=false,linkcolor=black,citecolor=black,urlcolor=black}\fi

\makeatother

\KMbegin
\expandafter\def\csname KMF/05/01_nested_dyadic_refinement.pdf\endcsname{1}%
\expandafter\def\csname KMP/05/01_nested_dyadic_refinement.pdf\endcsname{1}
\expandafter\def\csname KMF/05/02_crt_dyadic_odd_grid.pdf\endcsname{2}%
\expandafter\def\csname KMP/05/02_crt_dyadic_odd_grid.pdf\endcsname{2}
\expandafter\def\csname KMF/05/03_refinement_incidence.pdf\endcsname{3}%
\expandafter\def\csname KMP/05/03_refinement_incidence.pdf\endcsname{3}
\expandafter\def\csname KMF/05/04_weighted_transfer_graph.pdf\endcsname{4}%
\expandafter\def\csname KMP/05/04_weighted_transfer_graph.pdf\endcsname{4}
\expandafter\def\csname KMF/05/05_path_zeta_coefficients.pdf\endcsname{5}%
\expandafter\def\csname KMP/05/05_path_zeta_coefficients.pdf\endcsname{5}
\expandafter\def\csname KMF/05/06_filtered_inverse_depth.pdf\endcsname{6}%
\expandafter\def\csname KMP/05/06_filtered_inverse_depth.pdf\endcsname{6}
\expandafter\def\csname KMF/05/07_dyadic_delayed_separation.pdf\endcsname{7}%
\expandafter\def\csname KMP/05/07_dyadic_delayed_separation.pdf\endcsname{7}
\expandafter\def\csname KMF/05/08_odd_prime_separation.pdf\endcsname{8}%
\expandafter\def\csname KMP/05/08_odd_prime_separation.pdf\endcsname{8}
\expandafter\def\csname KMF/05/09_refinement_defect_bound.pdf\endcsname{9}%
\expandafter\def\csname KMP/05/09_refinement_defect_bound.pdf\endcsname{9}
\expandafter\def\csname KMF/05/10_transfer_block_sparsity.pdf\endcsname{10}%
\expandafter\def\csname KMP/05/10_transfer_block_sparsity.pdf\endcsname{10}
\expandafter\def\csname KMF/05/11_smith_polyphase_orbit.pdf\endcsname{11}%
\expandafter\def\csname KMP/05/11_smith_polyphase_orbit.pdf\endcsname{11}
\expandafter\def\csname KMF/05/12_smith_adaptive_weight.pdf\endcsname{12}%
\expandafter\def\csname KMP/05/12_smith_adaptive_weight.pdf\endcsname{12}

\expandafter\def\csname KMF/05/figures/01_nested_dyadic_refinement.pdf\endcsname{1}%
\expandafter\def\csname KMP/05/figures/01_nested_dyadic_refinement.pdf\endcsname{1}
\expandafter\def\csname KMF/05/figures/02_crt_dyadic_odd_grid.pdf\endcsname{2}%
\expandafter\def\csname KMP/05/figures/02_crt_dyadic_odd_grid.pdf\endcsname{2}
\expandafter\def\csname KMF/05/figures/03_refinement_incidence.pdf\endcsname{3}%
\expandafter\def\csname KMP/05/figures/03_refinement_incidence.pdf\endcsname{3}
\expandafter\def\csname KMF/05/figures/04_weighted_transfer_graph.pdf\endcsname{4}%
\expandafter\def\csname KMP/05/figures/04_weighted_transfer_graph.pdf\endcsname{4}
\expandafter\def\csname KMF/05/figures/05_path_zeta_coefficients.pdf\endcsname{5}%
\expandafter\def\csname KMP/05/figures/05_path_zeta_coefficients.pdf\endcsname{5}
\expandafter\def\csname KMF/05/figures/06_filtered_inverse_depth.pdf\endcsname{6}%
\expandafter\def\csname KMP/05/figures/06_filtered_inverse_depth.pdf\endcsname{6}
\expandafter\def\csname KMF/05/figures/07_dyadic_delayed_separation.pdf\endcsname{7}%
\expandafter\def\csname KMP/05/figures/07_dyadic_delayed_separation.pdf\endcsname{7}
\expandafter\def\csname KMF/05/figures/08_odd_prime_separation.pdf\endcsname{8}%
\expandafter\def\csname KMP/05/figures/08_odd_prime_separation.pdf\endcsname{8}
\expandafter\def\csname KMF/05/figures/09_refinement_defect_bound.pdf\endcsname{9}%
\expandafter\def\csname KMP/05/figures/09_refinement_defect_bound.pdf\endcsname{9}
\expandafter\def\csname KMF/05/figures/10_transfer_block_sparsity.pdf\endcsname{10}%
\expandafter\def\csname KMP/05/figures/10_transfer_block_sparsity.pdf\endcsname{10}
\expandafter\def\csname KMF/05/figures/11_smith_polyphase_orbit.pdf\endcsname{11}%
\expandafter\def\csname KMP/05/figures/11_smith_polyphase_orbit.pdf\endcsname{11}
\expandafter\def\csname KMF/05/figures/12_smith_adaptive_weight.pdf\endcsname{12}%
\expandafter\def\csname KMP/05/figures/12_smith_adaptive_weight.pdf\endcsname{12}

\let\KMOriginalGraphics\includegraphics
\DeclareDocumentCommand{\KMchaptergraphic}{O{}m}{%
  \ifcsname KMF/05/#2\endcsname
    \typeout{KMF:05:\csname KMF/05/#2\endcsname}%
    \csname KMpacked/fig05-\csname KMF/05/#2\endcsname\endcsname{#1}%
  \else
    \PackageError{Volume}{Unknown graphic #2 in work 05}{Check the figure map.}%
  \fi
}

\KMflexfloats
\hypertarget{work05}{}\label{work05}\pdfbookmark[1]{05. Projector Resolved Seed Calculus II — Refinement towers, weighted transfer, and integral separation of operator packets}{workmark05}

\hypersetup{pageanchor=true}

\maketitle
\pdfbookmark[2]{A first calculation}{w05:firstexample}
%
\Opening{Can the shortest paths cancel?}
Let each of three packets carry one copy of the formal power series ring \(k[[t]]\) over a field \(k\). We measure depth by the exponent of \(t\). For a column vector, the entry in row \(3\), column \(1\) tells us how much of the first input reaches the third output. Take
\[
 T=I+N,\qquad N=\begin{pmatrix}0&0&0\\ t&0&0\\ t^2& t&0\end{pmatrix}.
\]
There are two ways to get from packet \(1\) to packet \(3\). Both have weight two. To read the inverse, attach a minus sign for each edge.
\begin{center}
\begin{tikzpicture}
\node[dotbox] (a) at (0,0) {\(1\)};
\node[dotbox] (b) at (4,1.6) {\(2\)};
\node[dotbox] (c) at (8,0) {\(3\)};
\draw[route] (a)--node[above left] {\(-t\)}(b);
\draw[route] (b)--node[above right] {\(-t\)}(c);
\draw[route] (a)--node[below] {\(-t^2\)}(c);
\node[tagline] at (4,.72) {via packet 2 \(\;\; +t^2\)};
\end{tikzpicture}
\end{center}
Since \(N^3=0\), the inverse stops at \(I-N+N^2\). The direct edge contributes \(-t^2\). The trip through the middle packet contributes \((-t)(-t)=t^2\). Thus
\[
 (T^{-1})_{31}=-t^2+t^2=0.
\]
\begin{keyidea}[title={What the minimum weight guarantees}]
Every route brings at least two factors of \(t\). This puts the answer in \(t^2k[[t]]\). Deciding whether its coefficient at degree two survives requires the sum of the signed contributions.
\end{keyidea}
\subsection*{Change one entry}
Replace \(N_{31}\) by \(t^2+t^3\). The graph and all three edge weights stay the same. Now the inverse entry is \(-(t^2+t^3)+t^2=-t^3\). Modulo \(t^3\) the two experiments agree. Modulo \(t^4\) we can tell them apart.
\ReadingPath{Theorem~\ref{w05:thm:block_path_formula} gives the sign and order of each path product. Corollary~\ref{w05:cor:minimum_path_weight} gives the depth bound. Compare the walk generating series in Theorem~\ref{w05:thm:transfer_rationality} with the signed sum here.}
\KomorebiOpeningNote{\textbf{Reading route.} Exact packet coordinates and residue selectors lead to weighted inversion and rational walk series. Lattice gluing then gives separation weights and precision delays. Smith congruences and operator defects connect these formulas to finite computation.

\medskip
\textbf{Companions.} In the \hyperlink{plate69}{\emph{Visual Supplement}} we work out examples of refinement, transfer, and integral separation.}
\begin{abstract}

A complete family of idempotents gives exact coordinates, but a single family does not record scale or integral visibility.  We study towers in which every coarse idempotent is the sum of its fine descendants.  The coordinate changes are invertible and coherent, and every operator block is the sum of its refined blocks.  Residue selectors give a model over arbitrary rings.  When roots of unity are available they agree with character averages, and coprime moduli factor through the Chinese remainder theorem.  In a complete filtered algebra, a diagonal operator plus positive-weight transfers has an inverse obtained by summing admissible weighted paths.  The formula truncates exactly at finite precision, while finite transfer graphs have rational path series.  For a rational spectral decomposition over a discrete valuation ring, resultants give denominator bounds.  The exact denominator is the largest Smith exponent of the lattice gluing module.  This yields a necessary and sufficient precision delay, monotonicity under refinement, and a formula for solving the full system of congruences.  We close with exact formulas for the propagation of a coarsening defect through powers, resolvents, holomorphic functions, exponentials, and multilevel towers.
\end{abstract}
\noindent We give the general proofs and illustrate them by finite calculations.
\tableofcontents\listoffigures\listoftables\par

%
\section{Introduction}

A complete family of pairwise annihilating idempotents decomposes a module into exact coordinate pieces.  Many problems require more than one such decomposition.  A signal may be split first into two residue classes and then into four.  A filtered operator may be resolved into transfers that appear at different valuation depths.  A rational spectral splitting may exist over the fraction field while remaining invisible on the original lattice.  These are all refinement problems, but they involve different notions of scale.

We begin with exact refinement.  If a fine packet family refines a coarse family, then each coarse idempotent is the sum of its fine descendants.  The coordinate spaces at the two levels are canonically isomorphic because both represent the whole module.  The refinement relation adds more information.  It tells us which fine coordinates belong to each coarse coordinate, and it gives a compatible decomposition of every operator block.  This is the algebra behind polyphase coordinates and nested filter banks.  Standard treatments of those subjects may be found in \cite{w05:Vaidyanathan1993,w05:Daubechies1992}.

The second part studies inversion in a complete filtered algebra.  Suppose an operator has the form
\[
T=D+N,
\]
where $D$ is invertible and every packet transfer in $N$ raises the filtration by a positive amount.  The ordinary Neumann series can then be expanded into weighted paths.  The weight is not the number of edges.  It is the total filtration gain along the path.  At precision $L$, every path of weight at least $L$ vanishes.  A finite transfer graph also gives a rational generating function for the number of paths of each total weight.  The relevant generating function facts are classical and are discussed in \cite{w22:Stanley2012}.

The third part concerns integral separation.  Let $V$ be a vector space over the fraction field of a discrete valuation ring $\OO$, and let $\Lambda$ be an $\OO$ lattice in $V$.  A rational projector $E$ need not preserve $\Lambda$.  Its separation weight is the least $s$ such that
\[
\pi^sE\Lambda\subseteq\Lambda.
\]
A Bézout construction gives an upper bound through a polynomial resultant.  That bound need not be exact because it does not see the position of the lattice.  The exact answer is controlled by the finite length module
\[
G_{\Lambda,\Pcal}
=
\Lambda\Big/\bigoplus_{\alpha}(\Lambda\cap V_\alpha),
\]
where $V=\bigoplus_\alpha V_\alpha$ is the rational packet decomposition.  The largest Smith exponent of this gluing module is exactly the common denominator needed to make every packet projector integral.  This interpretation also proves that separation weight cannot decrease under refinement.  Background on local fields, Smith normal form, and matrix polynomials may be found in \cite{w22:Serre1979,w05:Newman1972,w05:GohbergLancasterRodman2009}.

The last part records how a defect between fine and coarse operators propagates.  If
\[
\Delta=CT_f-T_cC,
\]
then exact formulas describe the corresponding defect for powers, resolvents, holomorphic functions, exponentials, and a chain of several refinement levels.  These formulas are elementary, but collecting them in one place makes the later analytic uses transparent.  The spectral and resolvent background follows the usual operator theory in \cite{w05:Kato1995}.

We consider linear operators throughout this chapter. An exact refinement retains the full object and changes its coordinates. Questions about nonlinear operation trees, nonlinear correction, and obstruction complexes require a separate theory.

\section{Depth and compatibility}\label{w05:sec:four_depths}

Packet, filtration, and separation depths describe three different kinds of scale. Compatibility is initially recorded by an operator defect. Keeping these notions separate makes the later formulas easier to read.

The first is packet depth.  A finer packet family has more idempotents and a more detailed address set.  The passage from residues modulo two to residues modulo four is an example.  Packet depth is combinatorial.  It says how many distinctions have been made in the coordinate system.

The second is filtration depth. A transfer in $F^r\Bcal$ vanishes modulo $F^r\Bcal$. This membership gives a lower bound on its depth. A nonzero transfer may first become visible only at a higher precision. Two paths with the same number of edges can have different filtration depths. A longer path can appear earlier when its edges have smaller weights.

The third is separation depth.  A rational packet projector may require multiplication by $\pi^s$ before it preserves the chosen lattice.  This number depends on both the rational decomposition and the lattice.  It can be zero even when the corresponding eigenvalues are close, and it can be positive even when the rational projector is simple.

The fourth notion is the compatibility defect. A fine operator and a separately chosen coarse operator need not commute with coarsening. Their discrepancy is
\[
\Delta=CT_f-T_cC.
\]
This operator records the failure of one model to represent another exactly. A chosen norm measures its size, while a chosen filtration can assign a depth. No integer compatibility depth is assigned without that additional structure.

The four notions meet in applications, but no one of them determines the others.  An exact refinement tower may have zero coordinate error while its fine spectral packets have positive lattice weight.  A filtered inverse may truncate exactly at a given depth while the coarse operator still has a nonzero compatibility defect.  We treat the quantities separately before combining them.

\begin{keyidea}
Packet depth changes the address of a component. Filtration depth controls when a transfer survives a precision cutoff. Separation depth clears a rational denominator on a chosen lattice. The compatibility defect records a discrepancy between two operator models. These quantities can interact, but each needs its own hypothesis and its own calculation.
\end{keyidea}

A simple two packet model already contains all four notions.  Let
\[
X=X_0\oplus X_1,
\qquad
D=\begin{pmatrix}D_0&0\\0&D_1\end{pmatrix},
\qquad
N=\begin{pmatrix}0&N_{01}\\N_{10}&0\end{pmatrix}.
\]
A finer family may split $X_0$ and $X_1$ into smaller summands.  The blocks $N_{01}$ and $N_{10}$ may enter at different filtration weights.  Over a fraction field, the rational packet spaces may fail to split the chosen lattice.  A coarse operator on one selected summand may also fail to intertwine with the full matrix.  The later sections isolate these four effects one at a time.

%
\section{Packet systems and refinement towers}\label{w05:sec:refinement}

Packet coordinates split a module into pieces that can be recovered separately and then added back together. The construction uses idempotents and does not need an inner product.

\begin{definition}[Packet system]\label{w05:def:packet_system}
Let $X$ be a module over a unital ring.  A finite packet system on $X$ is a family
\[
\Pcal=(P_\alpha)_{\alpha\in I}
\subseteq\End(X)
\]
of nonzero idempotents such that
\[
P_\alpha P_\beta=0
\quad\text{when }\alpha\ne\beta,
\qquad
\sum_{\alpha\in I}P_\alpha=I_X.
\]
Write
\[
X_\alpha=P_\alpha X,
\qquad
X^{\Pcal}=\bigoplus_{\alpha\in I}X_\alpha.
\]
The analysis and synthesis maps are
\[
\Acal_{\Pcal}x=(P_\alpha x)_\alpha,
\qquad
\Scal_{\Pcal}(x_\alpha)_\alpha=\sum_\alpha x_\alpha.
\]
They are inverse isomorphisms.
\end{definition}

\begin{definition}[Refinement]\label{w05:def:refinement}\label{w05:def:refinement-map}
Let $\Pcal=(P_\alpha)_{\alpha\in I}$ and $\Qcal=(Q_\beta)_{\beta\in J}$ be packet systems on the same module.  We say that $\Qcal$ refines $\Pcal$ when there is a surjection
\[
\rho:J\longrightarrow I
\]
such that
\[
P_\alpha=\sum_{\rho(\beta)=\alpha}Q_\beta
\]
for every $\alpha\in I$.  The index $\beta$ is then called a child of $\rho(\beta)$.
\end{definition}

\begin{theorem}[Children, parents, and transitivity]\label{w05:thm:children_transitivity}\label{w05:thm:nested-refinement}
Suppose that $\Qcal$ refines $\Pcal$ through $\rho$.  Then
\[
P_\alpha Q_\beta
=
Q_\beta P_\alpha
=
\begin{cases}
Q_\beta & \rho(\beta)=\alpha,\\
0 & \rho(\beta)\ne\alpha.
\end{cases}
\]
Hence $Q_\beta X\subseteq P_{\rho(\beta)}X$.  If a third packet system $\Rcal$ refines $\Qcal$, then $\Rcal$ refines $\Pcal$ through the composite parent map.
\end{theorem}

\begin{proof}
Multiply the identity
\[
P_\alpha=\sum_{\rho(\gamma)=\alpha}Q_\gamma
\]
by $Q_\beta$ on either side.  Pairwise annihilation in the fine family leaves $Q_\beta$ when $\rho(\beta)=\alpha$ and leaves zero otherwise.  For transitivity, substitute the child expansion of each $Q_\beta$ into the expansion of $P_\alpha$ and group the resulting terms by the composite parent.
\end{proof}

A refinement tower is a sequence $(\Pcal_\ell)_{\ell\geq0}$ with parent maps
\[
\rho_{m,\ell}:I_m\longrightarrow I_\ell
\qquad(m\geq\ell)
\]
such that $\Pcal_m$ refines $\Pcal_\ell$ through $\rho_{m,\ell}$ for every $m\geq\ell$, and
\[
\rho_{\ell,\ell}=\id_{I_\ell},
\qquad
\rho_{n,\ell}=\rho_{m,\ell}\circ\rho_{n,m}
\qquad(n\geq m\geq\ell).
\]
Thus every parent map witnesses the stated refinement and the maps compose coherently. The next result shows that the coordinate changes form a coherent system.

\begin{definition}[Coordinate change across levels]\label{w05:def:coordinate_change}\label{w05:def:coordinate-refinement}
For two packet systems $\Pcal$ and $\Qcal$ on $X$, define
\[
J_{\Qcal\leftarrow\Pcal}
=
\Acal_{\Qcal}\Scal_{\Pcal}:X^{\Pcal}\longrightarrow X^{\Qcal}
\]
and
\[
C_{\Pcal\leftarrow\Qcal}
=
\Acal_{\Pcal}\Scal_{\Qcal}:X^{\Qcal}\longrightarrow X^{\Pcal}.
\]
When $\Qcal$ refines $\Pcal$, the first map resolves each coarse coordinate into its children and the second adds the children back to their parent.
\end{definition}

\begin{keyidea}
A coarse coordinate retains a whole vector in its coarse packet. Adding its children keeps the whole vector inside that packet. Fine analysis recovers each child by applying its projector. This explains why the two coordinate maps can be inverse even when the fine system has more packet labels.
\end{keyidea}

\begin{theorem}[Exact coordinate change and coherence]\label{w05:thm:coordinate_coherence}\label{w05:prop:perfect-reconstruction}
For any two packet systems on $X$,
\[
C_{\Pcal\leftarrow\Qcal}J_{\Qcal\leftarrow\Pcal}=I_{X^{\Pcal}},
\qquad
J_{\Qcal\leftarrow\Pcal}C_{\Pcal\leftarrow\Qcal}=I_{X^{\Qcal}}.
\]
For three packet systems $\Pcal$, $\Qcal$, and $\Rcal$ on $X$,
\[
J_{\Rcal\leftarrow\Qcal}J_{\Qcal\leftarrow\Pcal}
=
J_{\Rcal\leftarrow\Pcal},
\]
\[
C_{\Pcal\leftarrow\Qcal}C_{\Qcal\leftarrow\Rcal}
=
C_{\Pcal\leftarrow\Rcal}.
\]
If $\Qcal$ refines $\Pcal$ through $\rho$, then
\[
\bigl(J_{\Qcal\leftarrow\Pcal}x\bigr)_\beta
=
Q_\beta x_{\rho(\beta)},
\qquad
\bigl(C_{\Pcal\leftarrow\Qcal}y\bigr)_\alpha
=
\sum_{\rho(\beta)=\alpha}y_\beta.
\]
\end{theorem}

\begin{proof}
The packet analysis and synthesis maps are inverse.  Therefore
\[
C_{\Pcal\leftarrow\Qcal}J_{\Qcal\leftarrow\Pcal}
=
\Acal_{\Pcal}\Scal_{\Qcal}\Acal_{\Qcal}\Scal_{\Pcal}
=
\Acal_{\Pcal}\Scal_{\Pcal}
=
I.
\]
The other inverse identity is the same calculation with the two systems exchanged.  The coherence identities follow by inserting
\[
\Scal_{\Qcal}\Acal_{\Qcal}=I_X.
\]
Now assume that $\Qcal$ refines $\Pcal$.  If $x=(x_\alpha)_\alpha$ with $x_\alpha\in P_\alpha X$, then
\[
Q_\beta\sum_\alpha x_\alpha
=
Q_\beta x_{\rho(\beta)}
\]
by \cref{w05:thm:children_transitivity}.  The formula for $C$ follows by synthesis followed by projection onto the parent packet.
\end{proof}

\begin{remark}[Refinement and reduction]\label{w05:rem:refinement_reduction}
The maps in \cref{w05:thm:coordinate_coherence} are isomorphisms because both coordinate spaces represent all of $X$.  They do not reduce dimension and they do not discard packets.  Approximation begins only after one chooses a truncation or compression rule.
\end{remark}

\begin{corollary}[Orthogonal Hilbert packets]\label{w05:cor:orthogonal_isometry}
If $X$ is a real or complex Hilbert space and every packet system in the tower consists of orthogonal projections, equip each finite packet direct sum with the Hilbert inner product $\langle(x_\alpha),(y_\alpha)\rangle=\sum_\alpha\langle x_\alpha,y_\alpha\rangle$. Then analysis and synthesis are unitary. Every coordinate change in \cref{w05:thm:coordinate_coherence} is unitary.
\end{corollary}

\begin{proof}
For an orthogonal packet system,
\[
\|x\|^2=\sum_\alpha\|P_\alpha x\|^2.
\]
Thus analysis is an isometry onto the full packet direct sum.  Synthesis is its inverse.  A coordinate change is a composition of two unitary maps.
\end{proof}

Every coarse packet is also uniquely reconstructed from its fine children.  If vectors $x_\beta\in Q_\beta X$ sum to a coarse packet $x$, applying $Q_\gamma$ recovers $x_\gamma=Q_\gamma x$.  This is the uniqueness clause of the canonical nested-refinement statement.

\subsection{Typed coordinate naturality}
These coordinate changes are coherent through every finite tower. If three
complete packet systems are denoted by $a,b,c$, then
\[
J_{c,b}J_{b,a}=J_{c,a},
\qquad J_{a,a}=I,
\qquad J_{b,a}^{-1}=J_{a,b}.
\]
These laws hold for arbitrary exact packet systems representing the same
ambient module. The parent maps supply the component formulas linking
children to their parents. Coordinate coherence itself does not require them.

The same coherence applies to operators. Let $P_a,P_b$ be packet systems on $X$, let $Q_a,Q_b$ be packet
systems on $Y$, where $X$ and $Y$ are modules over the same scalar ring, and let $T:X\to Y$ be a linear map over that ring. Its exact coordinate
representation
\[
\widehat T_{Q,P}=\cA_QT\cS_P
\]
preserves identities and typed composition, and the naturality square is
\[
\boxed{
J^Y_{Q_b,Q_a}\,\widehat T_{Q_a,P_a}
=
\widehat T_{Q_b,P_b}\,J^X_{P_b,P_a}.
}
\]
The identity, cocycle, composition, inverse, and naturality laws are all proved
as above. The separate refinement hypotheses supply the local component
formulas linking each child to its parent.

\begin{interpretation}
These identities concern complete coordinates of the same module. A quotient is a different operation: it identifies vectors that differ by an element of a chosen submodule. Later, finite precision will be expressed by a quotient that removes terms beyond the chosen filtration depth. This distinction explains why refinement is exactly reversible while precision truncation has a prescribed residual.
\end{interpretation}

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=0.96\textwidth]{01_nested_dyadic_refinement.pdf}
\caption{A nested residue hierarchy. Each residue modulo $2$ is the union of two residues modulo $4$, and each residue modulo $4$ is the union of two residues modulo $8$.}
\label{w05:fig:refinement-tree}
\end{figure}
\subsection{Operator blocks across refinement}

For $T\in\End(X)$ and a packet system $\Pcal$, write
\[
T^{\Pcal}_{\beta\alpha}=P_\beta T P_\alpha.
\]

\begin{theorem}[Refinement of operator blocks]\label{w05:thm:block_refinement}\label{w05:thm:transfer-block-refinement}
Suppose that $\Qcal$ refines $\Pcal$ through $\rho$.  Then
\[
T^{\Pcal}_{ba}
=
\sum_{\substack{\rho(\beta)=b\\\rho(\alpha)=a}}
T^{\Qcal}_{\beta\alpha}.
\]
The matrix of $T$ in fine coordinates is related to the matrix in coarse coordinates by
\[
[T]_{\Pcal}
=
C_{\Pcal\leftarrow\Qcal}[T]_{\Qcal}J_{\Qcal\leftarrow\Pcal}.
\]
\end{theorem}

\begin{proof}
Expand the two coarse projectors into their children:
\[
P_bTP_a
=
\left(\sum_{\rho(\beta)=b}Q_\beta\right)
T
\left(\sum_{\rho(\alpha)=a}Q_\alpha\right).
\]
Distributing the finite sums gives the first identity.  For the coordinate identity, use
\[
[T]_{\Pcal}=\Acal_{\Pcal}T\Scal_{\Pcal}
\]
and insert
\[
I_X=\Scal_{\Qcal}\Acal_{\Qcal}.
\]
\end{proof}

\begin{corollary}[Support under refinement]\label{w05:cor:block_support_refinement}
Under the hypotheses of \cref{w05:thm:block_refinement}, a coarse block $T^{\Pcal}_{ba}$ is zero if and only if every fine descendant block
\[
T^{\Qcal}_{\beta\alpha}
\qquad
\bigl(\rho(\beta)=b,\ \rho(\alpha)=a\bigr)
\]
is zero.
\end{corollary}

\begin{proof}
If every fine block is zero, the coarse block is zero by \cref{w05:thm:block_refinement}.  Conversely, suppose $P_bTP_a=0$.  Multiply on the left by $Q_\beta$ and on the right by $Q_\alpha$.  The child identities in \cref{w05:thm:children_transitivity} give
\[
Q_\beta TQ_\alpha=0.
\]
\end{proof}

Thus refinement cannot hide an active transfer inside a zero coarse block.  It can only reveal where the active transfer sits among the descendants.

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=0.96\textwidth]{03_refinement_incidence.pdf}
\caption{The incidence matrix $M_{r,s}=1$ when the fine residue $s$ belongs to the coarse residue $r$. Its rows implement exact aggregation from fine packets to coarse packets.}
\label{w05:fig:incidence}
\end{figure}
\subsection{Common refinements}

Two packet systems need not be comparable.  When their idempotents commute, their products give a common refinement.

\begin{theorem}[Common refinement of commuting packet systems]\label{w05:thm:common_refinement}
Let $\Pcal=(P_\alpha)_{\alpha\in I}$ and $\Qcal=(Q_\beta)_{\beta\in J}$ be packet systems on $X$.  Assume
\[
P_\alpha Q_\beta=Q_\beta P_\alpha
\]
for all $\alpha$ and $\beta$.  Remove the zero operators from the family
\[
R_{\alpha\beta}=P_\alpha Q_\beta.
\]
The remaining operators form a packet system that refines both $\Pcal$ and $\Qcal$.  The same statement holds for any finite collection of pairwise commuting packet systems.
\end{theorem}

\begin{proof}
Commutativity gives
\[
R_{\alpha\beta}^2=P_\alpha^2Q_\beta^2=R_{\alpha\beta}.
\]
If $(\alpha,\beta)\ne(\alpha',\beta')$, then either $P_\alpha P_{\alpha'}=0$ or $Q_\beta Q_{\beta'}=0$, so the corresponding products annihilate one another.  Finally,
\[
\sum_{\alpha,\beta}R_{\alpha\beta}
=
\left(\sum_\alpha P_\alpha\right)
\left(\sum_\beta Q_\beta\right)
=I_X.
\]
For a fixed $\alpha$,
\[
P_\alpha
=P_\alpha\sum_\beta Q_\beta
=
\sum_\beta R_{\alpha\beta},
\]
and the same argument works for a fixed $\beta$. Since each $P_\alpha$ and $Q_\beta$ is nonzero, these identities ensure that every parent has a nonzero product child. The two parent maps on the supported product family are therefore surjective. Iteration proves the finite family statement. For the empty collection, use the supported identity family: $(I_X)$ when $X\ne0$ and the empty family when $X=0$.
\end{proof}

\begin{proposition}[Coarsest common refinement]\label{w05:prop:coarsest_common_refinement}
Under the hypotheses of \cref{w05:thm:common_refinement}, let $\Rcal$ be a packet system that refines both $\Pcal$ and $\Qcal$.  Then $\Rcal$ refines the nonzero product family $(P_\alpha Q_\beta)$.  Hence that product family is the coarsest packet system that refines both $\Pcal$ and $\Qcal$.
\end{proposition}

\begin{proof}
Let $R_\gamma$ be a packet in $\Rcal$.  Because $\Rcal$ refines $\Pcal$, there is a unique $\alpha$ with
\[
P_\alpha R_\gamma=R_\gamma.
\]
Likewise there is a unique $\beta$ with
\[
Q_\beta R_\gamma=R_\gamma.
\]
Therefore
\[
P_\alpha Q_\beta R_\gamma=R_\gamma.
\]
Every packet of $\Rcal$ lies in one product packet. Multiplying $\sum_\gamma R_\gamma=I_X$ by $P_\alpha Q_\beta$ and using the parent identities gives
\[
P_\alpha Q_\beta
=\sum_{\substack{\gamma:\ P_\alpha R_\gamma=R_\gamma\\Q_\beta R_\gamma=R_\gamma}}R_\gamma.
\]
Thus the packets with the same pair of parents reconstruct the product packet. If that product packet is nonzero, the sum has a child, so the parent map onto the supported product family is surjective.
\end{proof}

\begin{example}[A two level split]\label{w05:ex:two_level_split}
Let
\[
X=X_{00}\oplus X_{01}\oplus X_{10}\oplus X_{11}.
\]
Assume that all four summands are nonzero. The four coordinate projections form a fine packet system.  The two sums
\[
P_0=Q_{00}+Q_{01},
\qquad
P_1=Q_{10}+Q_{11}
\]
form a coarse packet system.  If $x=(x_{00},x_{01},x_{10},x_{11})$, the coarse coordinates are
\[
(x_{00}+x_{01},x_{10}+x_{11})
\]
when the sums are interpreted inside the two coarse direct summands.  Fine analysis recovers the four entries exactly.  Nothing has been approximated.
\end{example}

\section{Residue coordinates and coprime factorization}\label{w05:sec:residue}

Residue packets sort a formal series by the congruence classes of its exponents. This construction works over every coefficient ring. The character formula describes the same selectors through an operator average and needs stronger hypotheses.

\begin{definition}[Residue selector]\label{w05:def:residue_selector}
Let $R$ be a commutative ring and let
\[
F(z)=\sum_{n\geq0}a_nz^n\in R[[z]].
\]
For $N\geq1$ and $0\leq j<N$, define
\[
(P_{N,j}F)(z)
=
\sum_{n\equiv j\pmod N}a_nz^n.
\]
\end{definition}

\begin{proposition}[Residue packet algebra]\label{w05:prop:residue_algebra}\label{w05:prop:residue-algebra}
For every commutative ring $R$, the operators $(P_{N,j})_{0\leq j<N}$ satisfy the identities below.  If $R$ is nonzero, they form a packet system on $R[[z]]$:
\[
P_{N,i}P_{N,j}=\delta_{ij}P_{N,j},
\qquad
\sum_{j=0}^{N-1}P_{N,j}=I.
\]
\end{proposition}

\begin{proof}
Every nonnegative integer belongs to one residue class modulo $N$.  A coefficient survives both $P_{N,i}$ and $P_{N,j}$ exactly when the two labels are equal to its residue.  Summing all selectors preserves every coefficient once.
\end{proof}

\subsection{Finite orthogonality certificates}

The coefficient-mask definition of $P_{N,j}$ also makes sense over a commutative semiring: it only retains or sets coefficients to zero. We use that same definition in the following semiring statement.

Let $U$ act on coefficient sequences by
\[
(UF)(z)=F(\omega z).
\]
If $\omega^N=1$, then $U^N=I$.

\begin{theorem}[Root-of-unity realization]\label{w05:thm:root-of-unity}
Let $R$ be a commutative semiring, let $N>0$, and suppose
$\omega,\omega^\vee,\eta\in R$ satisfy $\omega^N=1$ and the finite
$N\times N$ Fourier orthogonality table
\[
\eta\sum_{k=0}^{N-1}(\omega^\vee)^{jk}\omega^{rk}
=
\begin{cases}
1,&r=j,\\
0,&r\ne j,
\end{cases}
\qquad 0\le j,r<N.
\]
Then
\[
\boxed{
P_{N,j}
=
\eta\sum_{k=0}^{N-1}(\omega^\vee)^{jk}U^k.
}
\]
In particular, if $R$ is a field, $N>0$, and $\omega$ is a primitive
$N$th root of unity, the certificate holds with
$\omega^\vee=\omega^{-1}$ and $\eta=N^{-1}$.
\end{theorem}

\begin{proof}
On the monomial $z^n$, the right-hand side acts by
\[
\eta\sum_{k=0}^{N-1}(\omega^\vee)^{jk}\omega^{nk}.
\]
The identity $\omega^N=1$ reduces this expression to the table entry indexed
by $r=n\bmod N$. The finite certificate therefore gives exactly the
coefficient mask defining $P_{N,j}$.
Over a field, the primitive-root geometric sum supplies the certificate.
\end{proof}

The field or orthogonality condition is essential. A primitive element of
order $N$ in a ring with zero divisors does not by itself force the geometric
sums away from the diagonal to vanish. For example, in $\mathbb F_3\times\mathbb F_3$ the
element $(-1,1)$ has order two, but the second component of its nontrivial
character sum is nonzero. The coefficient selector uses no division and remains valid
without any Fourier certificate. This distinction becomes decisive at the
dyadic prime.

\subsection{The field specialization}
\begin{theorem}[Character realization]\label{w05:thm:character_realization}
Let $\bbk$ be a field, assume that $N$ is nonzero in $\bbk$, and suppose that $\bbk$ contains a primitive $N$th root of unity $\omega$.  Define
\[
(UF)(z)=F(\omega z).
\]
Then
\[
P_{N,j}
=
\frac1N\sum_{k=0}^{N-1}\omega^{-jk}U^k.
\]
\end{theorem}

\begin{proof}
On $z^n$, the right side acts by the scalar
\[
\frac1N\sum_{k=0}^{N-1}\omega^{k(n-j)}.
\]
This is one when $n\equiv j\pmod N$ and zero otherwise by the geometric sum identity in the field $\bbk$.
\end{proof}

\begin{remark}[Two distinct constructions]\label{w05:rem:selector_character}
The coefficient selector of \cref{w05:def:residue_selector} uses no division.  The character formula in \cref{w05:thm:character_realization} divides by $N$.  At a prime that divides $N$, the coefficient selector may remain integral even when the character average does not.
\end{remark}

\begin{theorem}[Nested residue refinement]\label{w05:thm:residue_refinement}\label{w05:thm:polyphase-refinement}
Let $N,M$ be positive integers with $N$ dividing $M$, and let $0\leq j<N$.  Then
\[
P_{N,j}
=
\sum_{\substack{0\leq s<M\\s\equiv j\pmod N}}P_{M,s}.
\]
When $R$ is nonzero, the packet system modulo $M$ refines the packet system modulo $N$.
\end{theorem}

\begin{proof}
An exponent $n$ satisfies $n\equiv j\pmod N$ exactly when its unique residue $s$ modulo $M$ satisfies $s\equiv j\pmod N$.
\end{proof}

\begin{example}[The shift graph of residue packets]\label{w05:ex:residue_shift}
Assume that $R$ is nonzero and $N>0$. Multiplication by $z$ sends the residue packet $P_{N,j}R[[z]]$ into $P_{N,j+1}R[[z]]$, where the index is read modulo $N$.  Its packet graph is the directed cycle
\[
0\longrightarrow1\longrightarrow\cdots\longrightarrow N-1\longrightarrow0.
\]
Multiplication by a polynomial supported on a set of residues gives the corresponding finite set of phase shifts.  This is the simplest transfer graph behind a polyphase representation.
\end{example}

\begin{theorem}[Coprime factorization]\label{w05:thm:crt_factorization}
Let $A$ and $B$ be coprime positive integers.  For each $j$ modulo $AB$, write
\[
j_A=j\pmod A,
\qquad
j_B=j\pmod B.
\]
Then
\[
P_{AB,j}=P_{A,j_A}P_{B,j_B}.
\]
Every pair $(j_A,j_B)$ occurs for one residue $j$ modulo $AB$.
\end{theorem}

\begin{proof}
A coefficient survives the product on the right exactly when its exponent satisfies both congruences.  The Chinese remainder theorem gives one residue class modulo $AB$ with those two coordinates.  The needed form of the theorem is standard and may be found in \cite{w05:Lang2002}.
\end{proof}

\begin{corollary}[Dyadic and odd coordinates]\label{w05:cor:dyadic_odd_coordinates}\label{w05:thm:dyadic-odd}
Write $N=2^aM$ with $M$ odd.  Every residue packet modulo $N$ is the product of one packet modulo $2^a$ and one packet modulo $M$.
\end{corollary}

\begin{proof}
Apply \cref{w05:thm:crt_factorization} to the coprime moduli $2^a$ and $M$.
\end{proof}

\begin{example}[Residues modulo twelve]\label{w05:ex:mod_twelve}
The pair
\[
(j\pmod4,j\pmod3)=(3,1)
\]
corresponds to $j=7$ modulo $12$.  Hence
\[
P_{12,7}=P_{4,3}P_{3,1}.
\]
This factorization concerns addresses.  It does not say that the two factors have the same integral spectral behavior.
\end{example}

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=0.96\textwidth]{02_crt_dyadic_odd_grid.pdf}
\caption{A composite residue packet is addressed by its dyadic and odd coordinates. The displayed mod-$24$ system is the product of mod $8$ and mod $3$.}
\label{w05:fig:crt-grid}
\end{figure}
%
\section{Complete filtered transfer algebras}\label{w05:sec:filtered}

A filtration records how deeply a term lies in the chosen notion of precision. The weights record guaranteed filtration gains that add under multiplication. A discrete valuation ring provides the main example.

\begin{definition}[Complete multiplicative filtration]\label{w05:def:filtered_algebra}
A complete filtered algebra is a unital algebra $\Bcal$ with a decreasing sequence of two-sided ideals
\[
\Bcal=F^0\Bcal\supseteq F^1\Bcal\supseteq F^2\Bcal\supseteq\cdots
\]
such that
\[
F^r\Bcal\,F^s\Bcal\subseteq F^{r+s}\Bcal,
\qquad
\bigcap_{L\geq0}F^L\Bcal=0,
\]
and the natural map
\[
\Bcal\longrightarrow\varprojlim_L\Bcal/F^L\Bcal
\]
is an isomorphism.  A transfer term $N_e$ has a declared positive integer weight $w(e)\in\mathbb Z_{>0}$ when
\[
N_e\in F^{w(e)}\Bcal.
\]
\end{definition}

In the filtration topology, reduction to $\Bcal/F^L\Bcal$ is continuous when the quotient has the discrete topology. Its kernel $F^L\Bcal$ is therefore closed. In particular, a convergent sum of terms in $F^L\Bcal$ remains in that ideal.

If $\OO$ is a complete discrete valuation ring with uniformizer $\pi$ and $\Bcal$ is a separated and complete $\OO$ algebra for the filtration
\[
F^L\Bcal=\pi^L\Bcal,
\]
then this is a standard example. Finite matrix algebras over $\OO$ satisfy these conditions. Completeness of $\OO$ alone does not imply completeness of every $\OO$ algebra. Basic facts about completeness in this setting are reviewed in \cite{w22:Serre1979}.

\begin{theorem}[Weighted inverse]\label{w05:thm:weighted_inverse}
Let $\Bcal$ be a complete filtered algebra.  Let $D\in\Bcal$ be invertible with
\[
D,D^{-1}\in F^0\Bcal.
\]
Let $E$ be a finite set and suppose
\[
T=D+\sum_{e\in E}N_e,
\qquad
N_e\in F^{w(e)}\Bcal,
\qquad
w(e)\geq1.
\]
Set
\[
A_e=D^{-1}N_e.
\]
For a word $\gamma=(e_1,\ldots,e_r)$, write
\[
A_\gamma=A_{e_r}\cdots A_{e_1},
\qquad
W(\gamma)=\sum_{j=1}^rw(e_j).
\]
The empty word has weight zero and contributes the identity.  Then $T$ is invertible and
\[
T^{-1}
=
\sum_\gamma(-1)^{|\gamma|}A_\gamma D^{-1}.
\]
The series converges in the filtration, and the term indexed by $\gamma$ belongs to $F^{W(\gamma)}\Bcal$.
\end{theorem}

\begin{proof}
Put
\[
A=\sum_{e\in E}A_e.
\]
Since left multiplication by $D^{-1}$ preserves the filtration, $A\in F^1\Bcal$.  Completeness gives the convergent Neumann series
\[
(I+A)^{-1}=\sum_{r\geq0}(-A)^r.
\]
Because $T=D(I+A)$,
\[
T^{-1}=(I+A)^{-1}D^{-1}.
\]
Expanding each power of $A$ gives the sum over words, with the rightmost edge acting first.  Multiplicativity of the filtration gives
\[
A_\gamma\in F^{W(\gamma)}\Bcal.
\]
For each $L$, only finitely many words have weight below $L$ because $E$ is finite and every edge has positive weight.  Thus the word expansion converges to the same inverse.
\end{proof}

%
\begin{workednote}{How many terms do we need?}
Fix a positive precision \(L\) and set \(S_{L-1}=I-A+\cdots+(-A)^{L-1}\). Multiplying on either side by \(I+A\) gives \(I-(-A)^L\). The remainder belongs to \(F^L\mathcal B\) because each factor raises the depth by at least one. Thus \(S_{L-1}D^{-1}\) already computes the inverse modulo \(F^L\mathcal B\). Among words of length less than \(L\), we may also discard every word whose weight reaches \(L\). Completeness lets these compatible finite answers define a single inverse.
\end{workednote}

The preceding formula does not yet use packet blocks. When $D$ is packet diagonal and the terms $N_e$ are individual transfers, only words with compatible packet endpoints can contribute. These words become directed paths.

\begin{theorem}[Block path formula]\label{w05:thm:block_path_formula}
Let $\Pcal=(P_\alpha)_{\alpha\in I}$ be a finite packet system in a complete filtered algebra of operators.  Suppose
\[
D=\sum_\alpha P_\alpha D P_\alpha
\]
belongs to $\Bcal$ and is invertible on every packet.  Assume that the assembled inverse
\[
D^{-1}=\sum_\alpha D_\alpha^{-1}P_\alpha\in\Bcal=F^0\Bcal,
\qquad D_\alpha=P_\alpha DP_\alpha,
\]
where each packet inverse is extended by zero to the other packets.  Let the edge set be finite, assume $w(e)\geq1$ for every edge, and write
\[
N=\sum_{e:\alpha\to\beta}N_e,
\qquad
N_e=P_\beta N_eP_\alpha,
\qquad
N_e\in F^{w(e)}\Bcal.
\]
For an edge $e:\alpha\to\beta$, put
\[
A_e=(P_\beta DP_\beta)^{-1}N_e.
\]
Then the block from $P_\alpha X$ to $P_\beta X$ of $(D+N)^{-1}$ is
\[
P_\beta(D+N)^{-1}P_\alpha
=
\sum_{\gamma:\alpha\leadsto\beta}
(-1)^{|\gamma|}A_\gamma D_\alpha^{-1},
\]
where $D_\alpha=P_\alpha DP_\alpha$ and the sum runs over directed paths from $\alpha$ to $\beta$, including the empty path when $\alpha=\beta$.
\end{theorem}

\begin{proof}
The diagonal inverse is
\[
D^{-1}=\sum_\alpha D_\alpha^{-1}P_\alpha.
\]
The block $P_\beta D^{-1}NP_\alpha$ is nonzero only when there is a declared edge from $\alpha$ to $\beta$.  Repeated block multiplication shows that the $r$th power of $D^{-1}N$ is the sum over all directed paths of length $r$, with the operator factors ordered along the path.  Apply \cref{w05:thm:weighted_inverse} and multiply on the right by the packet diagonal inverse.
\end{proof}

\begin{corollary}[Minimum path weight]\label{w05:cor:minimum_path_weight}
For packets $\alpha$ and $\beta$, let $d(\alpha,\beta)$ be the least total weight of a directed path from $\alpha$ to $\beta$, with $d=\infty$ when no path exists.  Use the convention $F^\infty\Bcal=\bigcap_{L\geq0}F^L\Bcal=0$.  If $\alpha\ne\beta$, then
\[
P_\beta(D+N)^{-1}P_\alpha
\in
F^{d(\alpha,\beta)}\Bcal.
\]
If there is no path from $\alpha$ to $\beta$, the block is zero.
\end{corollary}

\begin{proof}
Every term in the block path formula is indexed by a path from $\alpha$ to $\beta$ and lies in the filtration level given by its total weight.  If no such path exists, the sum is empty.
\end{proof}

\begin{example}[A longer path that appears earlier]\label{w05:ex:weighted_route}
Consider three packets $\alpha$, $\beta$, and $\gamma$.  Suppose there is a direct edge from $\alpha$ to $\gamma$ of weight three, together with edges
\[
\alpha\longrightarrow\beta,
\qquad
\beta\longrightarrow\gamma
\]
of weight one each.  The two edge route has total weight two, so it contributes to the inverse before the direct edge does.  This is why the truncation rule uses total weight rather than path length. The lower bound in \cref{w05:cor:minimum_path_weight} need not be an equality because several paths of the same weight may cancel.
\end{example}

\begin{keyidea}
Word length counts how many transfers are composed. Weight counts how much filtration gain those transfers guarantee. The sign in the inverse expansion depends on length, while the precision cutoff depends on weight. A short word can therefore disappear at a chosen precision while a longer word still contributes.
\end{keyidea}

\begin{corollary}[Acyclic transfer graph]\label{w05:cor:acyclic_inverse}
If the packet transfer graph is acyclic, then $D^{-1}N$ is nilpotent.  The inverse in \cref{w05:thm:block_path_formula} is a finite sum and does not require completeness of the filtration.
\end{corollary}

\begin{proof}
A finite acyclic directed graph has a bound on path length.  Every sufficiently long product of transfer blocks is therefore zero.  The Neumann series terminates.
\end{proof}

\begin{corollary}[Stability of inversion at finite precision]\label{w05:cor:inverse_stability}
Let $T$ and $\widetilde T$ be invertible elements of $F^0\Bcal$.  If
\[
T-\widetilde T\in F^L\Bcal,
\]
then
\[
T^{-1}-\widetilde T^{-1}\in F^L\Bcal.
\]
\end{corollary}

\begin{proof}
Use the resolvent identity at zero in the form
\[
T^{-1}-\widetilde T^{-1}
=
T^{-1}(\widetilde T-T)\widetilde T^{-1}.
\]
Both inverse factors belong to $F^0\Bcal$, so the product lies in $F^L\Bcal$.
\end{proof}

\begin{corollary}[Exact finite precision truncation]\label{w05:cor:finite_precision}
Under the hypotheses of \cref{w05:thm:weighted_inverse}, define
\[
R_L
=
\sum_{W(\gamma)<L}(-1)^{|\gamma|}A_\gamma D^{-1}.
\]
Then
\[
T^{-1}-R_L\in F^L\Bcal,
\]
\[
TR_L-I\in F^L\Bcal,
\qquad
R_LT-I\in F^L\Bcal.
\]
Thus $R_L$ is the exact inverse in $\Bcal/F^L\Bcal$.
\end{corollary}

\begin{proof}
Every omitted word has weight at least $L$, so the difference from the full inverse lies in $F^L\Bcal$.  Multiplication by $T$ or by its inverse preserves membership in $F^L\Bcal$ under the stated filtration assumptions.  The two residual statements follow.
\end{proof}

\Needspace{4\baselineskip}
\begin{example}[A triangular transfer]\label{w05:ex:triangular_transfer}
Let $\OO$ be complete with uniformizer $\pi$, and consider
\[
T=
\begin{pmatrix}
1&\pi^a\\
0&1
\end{pmatrix}
\]
with $a\geq1$.  The only nontrivial transfer has weight $a$, and its square is zero.  Hence
\[
T^{-1}
=
\begin{pmatrix}
1&-\pi^a\\
0&1
\end{pmatrix}.
\]
At precision $L\leq a$, the transfer vanishes and the inverse is the identity modulo $\pi^L$.  At depth $a+1$, the transfer between the two packets first becomes visible.
\end{example}

\paragraph{Two compatible word conventions.} The path expansion above labels a word in chronological order and writes its operator product in reverse order, so the first edge acts first.  The following finite-word contract uses written multiplication order.  Reversing all word labels identifies the sums over all words. Individual path labels must retain their stated convention.  The two conventions do not change a weight or an inverse.

\subsection{Finite quotient and normed-ring realizations}

\subsubsection{Normalized edges and written-word convention}

Let $\OO$ be a complete discrete valuation ring with uniformizer $\pi$, fraction field $K$, and filtration
\[
F^m\cB=\pi^m\cB
\]
on an $\OO$-algebra $\cB$. The finite quotient statements below do not require $\cB$ itself to be complete. Suppose
\[
T=D+H,
\]
where $D$ is invertible and the perturbation $H$ raises filtration. The symbol
$K$ is reserved for the fraction field.

A packet decomposition resolves $H=\sum_{e\in E}H_e$ and assigns a
certified filtration gain
\[
D^{-1}H_e\in F^{w(e)}\cB,
\qquad w(e)\in\Z_{>0}.
\]
Each $e$ is a directed transfer edge. For an ordered transfer word
\[
\gamma=(e_1,\ldots,e_r),
\]
define
\[
W(\gamma)=\sum_{j=1}^rw(e_j),
\qquad
A_\gamma=A_{e_1}\cdots A_{e_r},
\qquad A_e=D^{-1}H_e.
\]

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=0.96\textwidth]{04_weighted_transfer_graph.pdf}
\caption{A finite packet-transfer graph. Edge weights record filtration gain rather than merely the number of operator compositions.}
\label{w05:fig:weighted-graph}
\end{figure}

\Needspace{8\baselineskip}
\begin{theorem}[Certified weighted inverse]\label{w05:thm:weighted-inverse}
Let $R$ be a possibly noncommutative ring, let $D^{-1}$ be a supplied
two-sided inverse of $D$, and put $A=D^{-1}H$.
\begin{enumerate}[label=(\alph*)]
\item If $A^r=0$, then $D+H$ has the two-sided inverse
\[
\boxed{(D+H)^{-1}=\left(\sum_{k=0}^{r-1}(-A)^k\right)D^{-1}.}
\]
\item If $R$ is a complete normed ring and $\lVert A\rVert<1$, then
$\sum_{k\ge0}(-A)^k$ converges and
\[
\boxed{(D+H)^{-1}=\left(\sum_{k\ge0}(-A)^k\right)D^{-1}.}
\]
\end{enumerate}
\end{theorem}

\begin{proof}
Factor
\[
T=D(I+A),
\qquad A=D^{-1}H.
\]
For a finite cutoff $r$, multiplication on either side gives the
noncommutative telescoping identity
\[
(I+A)\sum_{k=0}^{r-1}(-A)^k
=
\left(\sum_{k=0}^{r-1}(-A)^k\right)(I+A)
=1-(-A)^r.
\]
This proves (a). In (b), the strict norm bound makes the geometric series
summable. Continuity of multiplication passes the same identities to the
limit. Multiplication by $D^{-1}$ gives the displayed inverse in both orders.
\end{proof}

\Needspace{4\baselineskip}
\begin{corollary}[Finite precision]\label{w05:cor:finite-precision}
Let $F^\bullet R$ be a multiplicative decreasing filtration and let
$q_L:R\to R_L$ be a ring homomorphism that kills $F^L R$. Suppose
\[
H=\sum_{e\in E}H_e,
\qquad D^{-1}H_e\in F^{w(e)}R,
\qquad w(e)\ge1,
\]
with $E$ finite. Then $q_L(D^{-1}H)^L=0$, the finite sum in
\cref{w05:thm:weighted-inverse}(a) is a two-sided inverse after applying $q_L$,
and its word expansion may discard every word of weight at least $L$.
More explicitly, for a length cutoff $N$, define
\[
S^{\mathrm{pr}}_{L,N}
=
\sum_{n=0}^{N-1}(-1)^n
\sum_{\substack{\gamma\in E^n\\W(\gamma)<L}}A_\gamma.
\]
We obtain directly that $q_L(S^{\mathrm{pr}}_{L,N})$ equals the mapped
geometric inverse whenever $q_L(A^N)=0$, and hence is a two-sided inverse of
$q_L(I+A)$, where $A=\sum_eA_e=D^{-1}H$. With the supplied two-sided
inverse $D^{-1}$ of $D$, this gives the explicit two-sided inverse
\[
\boxed{q_L\!\left(S^{\mathrm{pr}}_{L,N}D^{-1}\right)}
\quad\text{of}\quad q_L(D+H).
\]
If every edge weight is at least $m$ and $L\le mN$, then the nilpotence
condition follows from the filtration data because
$m|\gamma|\le W(\gamma)$. For $m>0$, the executable choice
$N=\lceil L/m\rceil$ satisfies $L\le mN$. For $m=1$ we recover the usual cutoff $N=L$.

In the DVR example $q_L:R\to R/\pi^L R$, this reads
\[
q_L(T)^{-1}
=
q_L\!\left(\sum_{W(\gamma)<L}
(-1)^{|\gamma|}A_\gamma D^{-1}\right).
\]
\end{corollary}

Here $A_\gamma=(D^{-1}H_{e_1})\cdots(D^{-1}H_{e_r})$ in the written
order. Multiplicativity places it in $F^{W(\gamma)}R$, so the quotient kills
it when $W(\gamma)\ge L$. Positive weights also imply
$|\gamma|\le W(\gamma)$, making the retained search finite.

\begin{interpretation}
Using the standard length cutoff, every discarded word has weight at least the chosen depth and vanishes in the quotient. The retained sum therefore satisfies both inverse identities exactly at that precision. The earlier truncation theorem states the corresponding residual bounds in the complete filtered algebra itself.
\end{interpretation}

The finite-word argument proves the result in the finite quotients above and in the contraction specialization for complete normed rings. The complete filtered statement has its own separation and inverse-limit completeness hypotheses.

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=0.96\textwidth]{06_filtered_inverse_depth.pdf}
\caption{At precision $L$, weighted inversion requires only transfer words whose cumulative weight is below $L$.}
\label{w05:fig:inverse-depth}
\end{figure}

\section{Rational weighted transfer series}\label{w05:sec:path_series}

A finite weighted graph records which path terms can occur in the inverse. Collecting paths by total weight turns this support information into a generating function. The finite adjacency matrix makes that function rational.

\begin{definition}[Weighted transfer series]\label{w05:def:transfer_series}
Let $G$ be a finite directed multigraph.  Give every edge $e$ a positive integer weight $w(e)$ and a scalar multiplicity $m(e)$ in a field $\bbk$.  Define the polynomial adjacency matrix
\[
A(t)_{ij}
=
\sum_{e:i\to j}m(e)t^{w(e)}.
\]
For column vectors $u$ and $v$, define
\[
Z_{u,v}(t)
=
\sum_{n\geq0}a_nt^n,
\]
where
\[
a_n=\sum_{i,j}\ \sum_{\substack{\gamma:i\leadsto j\\W(\gamma)=n}}
 u_i v_j\prod_{\nu=1}^{|\gamma|}m(e_\nu).
\]
Here $\gamma=(e_1,\ldots,e_{|\gamma|})$ is a directed walk. Vertices and edges may repeat, and the empty walk has weight zero and multiplicity one. Thus the endpoint vectors weight the start and end of each walk, rather than only selecting subsets of vertices.
\end{definition}

\begin{theorem}[Rationality of the transfer series]\label{w05:thm:transfer_rationality}
The weighted transfer series satisfies
\[
Z_{u,v}(t)
=
u^{\mathsf T}(I-A(t))^{-1}v.
\]
It is a rational function whose denominator divides
\[
\det(I-A(t)).
\]
\end{theorem}

\begin{proof}
Since every entry of $A(t)$ has zero constant term, the inverse exists in the formal power series ring and
\[
(I-A(t))^{-1}=\sum_{r\geq0}A(t)^r.
\]
The $(i,j)$ entry of $A(t)^r$ is the sum of the monomials attached to all paths of length $r$ from $i$ to $j$.  Summing over $r$ records paths of every length.  Multiplication by the endpoint vectors gives the stated series.  The adjugate formula gives
\[
(I-A(t))^{-1}
=
\frac{\operatorname{adj}(I-A(t))}{\det(I-A(t))},
\]
so every entry is rational.
\end{proof}

\begin{corollary}[Recurrence for path counts]\label{w05:cor:path_recurrence}
Write
\[
Z_{u,v}(t)=\frac{P(t)}{Q(t)},
\qquad
Q(t)=1+q_1t+\cdots+q_dt^d.
\]
Use the convention $\deg 0=-\infty$. Then, for every nonnegative integer $n>\deg P$,
\[
a_n+q_1a_{n-1}+\cdots+q_da_{n-d}=0.
\]
\end{corollary}

\begin{proof}
Compare coefficients in the identity
\[
Q(t)Z_{u,v}(t)=P(t).
\]
Beyond the degree of $P$, the coefficient on the right is zero.
\end{proof}

In the recurrence, set $a_k=0$ when $k<0$. This is the coefficient convention for the formal power series $Z_{u,v}(t)$ and makes the first recurrence equations meaningful even when $n<d$.

\begin{corollary}[Several independent weights]\label{w05:cor:multigraded_series}
Suppose every edge has a weight vector
\[
w(e)=(w_1(e),\ldots,w_r(e))\in\mathbb N^r\setminus\{0\}.
\]
Replace $t^{w(e)}$ by
\[
t_1^{w_1(e)}\cdots t_r^{w_r(e)}.
\]
The resulting multigraded transfer series is rational in $t_1,\ldots,t_r$.
\end{corollary}

\begin{proof}
The same matrix inverse proof works over the formal power series ring in several variables.  The adjugate formula gives rationality.
\end{proof}

The multigraded form is useful when dyadic depth, odd depth, and another filtration are tracked separately rather than collapsed into one number.

\begin{example}[A transfer series with one loop]\label{w05:ex:simple_transfer_series}
Take vertices $0$, $1$, and $2$.  Give the edge $0\to1$ weight one, the loop $1\to1$ weight two, and the edge $1\to2$ weight one.  Every path from $0$ to $2$ uses the first and last edges and may traverse the loop any number of times.  Hence
\[
Z_{0,2}(t)
=
t^2(1+t^2+t^4+\cdots)
=
\frac{t^2}{1-t^2}.
\]
There is one path at every positive even weight and no path at an odd weight.  The denominator records the increase of two units produced by the loop.
\end{example}

\subsection{Automatic finite-graph construction}

Let $G$ be a finite directed graph with positive integer edge weights. Define the polynomial adjacency matrix
\[
A(t)_{ij}
=
\sum_{e:i\to j}t^{w(e)},
\]
where parallel edges are distinct elements of the finite edge type and are
therefore counted with their full multiplicity.

For fixed start and target vertices $s,t$, define
\[
Z_{s,t}(t)
=
\sum_{n\ge0}a_n(s,t)t^n,
\]
where $a_n(s,t)$ counts directed walks from $s$ to $t$ with total weight $n$.
Vertices and edges may repeat. Thus ``path zeta'' is retained as the name of
the series and the coefficient formulas, but the walks are not required to visit each vertex only once.

\begin{theorem}[Automatic finite-graph transfer-zeta rationality]\label{w05:thm:transfer-zeta}
Assume the vertex and edge sets are finite and every edge has positive integer
weight. For every $n$, exact enumeration of edge tuples of lengths at most
$n$, followed by endpoint and total-weight filtering, returns $a_n(s,t)$.
These coefficients obey the recurrence obtained by removing the first edge
\[
a_n(s,t)
=
\mathbf 1_{s=t,\,n=0}
+\sum_{\substack{e:\,\operatorname{source}(e)=s\\w(e)\le n}}
a_{n-w(e)}(\operatorname{target}(e),t).
\]
Let
\[
T(t)=I-A(t),\qquad
Q(t)=\det T(t),\qquad
P_{s,t}(t)=\operatorname{adj}(T(t))_{s,t}.
\]
Then $Q(0)=1$, hence $Q\ne0$ and $Q$ is a unit in $\Z[[t]]$, and the
independently enumerated walk series satisfies
\[
\boxed{
Z_{s,t}(t)=Q(t)^{-1}P_{s,t}(t),
\qquad
Q(t)Z_{s,t}(t)=P_{s,t}(t)
}
\quad\text{in }\Z[[t]].
\]
\end{theorem}

\begin{proof}
Every edge has weight at least one, so a word of weight $n$ has length at
most $n$. The enumerator therefore searches a finite set containing every
contributing walk, and its filters are exactly the defining predicates for
$a_n$. Removing the first edge gives the displayed disjoint decomposition
into the empty diagonal walk and the first-edge tails. In matrix form this is
\[
Z=I+AZ,
\qquad (I-A)Z=I.
\]
Positive weights give $A(0)=0$, so $T(0)=I$ and
$Q(0)=\det(I)=1$. The two adjugate identities
\[
T\operatorname{adj}(T)=Q I,
\qquad
\operatorname{adj}(T)T=Q I
\]
remain valid after inclusion into $\Z[[t]]$. Multiplying the adjugate by the
formal-series inverse of $Q$ constructs a two-sided inverse of $T$.
Uniqueness of the inverse identifies that construction with the independently
enumerated matrix $Z$, yielding the entrywise formulas.
\end{proof}

This is the finite transfer-matrix method of \cite{w22:Stanley2012}, but here its
determinant, adjugate, normalization, recurrence from the first edge, and identification
with the enumerated series follow from the graph data. We may still use an
independently supplied normalized coefficient identity $QZ=P$ is retained for
external certificates. It is no longer needed to obtain rationality for the
finite graph defined above. The Python companion performs an exact symbolic
construction as an independent executable check.

\begin{corollary}[Linear recurrence]\label{w05:cor:zeta-recurrence}
With the canonical polynomials from \cref{w05:thm:transfer-zeta}, write
\[
Q(t)=\sum_kq_kt^k,
\qquad
Z_{s,t}(t)=\sum_{n\ge0}a_n(s,t)t^n.
\]
Then the walk counts satisfy the recurrence with constant coefficients determined by
$Q$ after the finite initial range contributed by $P_{s,t}$, with $\deg 0=-\infty$:
\[
\boxed{
\sum_{k=0}^{n}q_k a_{n-k}(s,t)=0
\qquad\bigl(n>\deg P_{s,t}\bigr).
}
\]
\end{corollary}

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=0.96\textwidth]{05_path_zeta_coefficients.pdf}
\caption{The walk counts for one weighted graph. The exact generating function is rational, so these counts satisfy a finite linear recurrence.}
\label{w05:fig:zeta-counts}
\end{figure}

\begin{example}[A computed transfer zeta]
For the graph used in the numerical companion, the walk series from packet $0$ to packet $2$ is
\[
Z_{0,2}(t)
=
\frac{t^3}{1-t^2-t^3-2t^4+t^5+t^6+t^7-t^9}.
\]
The first nonzero coefficients are
\[
1,1,1,3,1,5,4,10,7,19,17,37,\ldots
\]
at their corresponding weights. Direct enumeration through weight $30$ agrees coefficient by coefficient with the rational expansion.
\end{example}

%
\section{Rational spectral projectors and resultant bounds}\label{w05:sec:resultant}

Let $\OO$ be a discrete valuation ring with fraction field $K$ and uniformizer $\pi$.  Let $\Lambda$ be a finite free $\OO$ module and put
\[
V=K\otimes_{\OO}\Lambda.
\]
Suppose $A\in\End_{\OO}(\Lambda)$.

\begin{theorem}[Bézout spectral projector]\label{w05:thm:bezout_projector}
Assume that
\[
\chi_A(x)=f(x)g(x)
\]
with monic polynomials $f,g\in\OO[x]$ that are coprime in $K[x]$.  Choose $u,v\in\OO[x]$ and a nonzero $r\in\OO$ such that
\[
u(x)f(x)+v(x)g(x)=r.
\]
Then
\[
E_f=r^{-1}v(A)g(A)
\]
is the projector of $V$ onto $\Ker f(A)$ along $\Ker g(A)$.  In particular,
\[
E_f^2=E_f,
\qquad
rE_f\in\End_{\OO}(\Lambda).
\]
\end{theorem}

\begin{proof}
Cayley Hamilton gives
\[
f(A)g(A)=0.
\]
If $x\in\Ker f(A)$, then the Bézout identity gives
\[
v(A)g(A)x=rx,
\]
so $E_fx=x$.  If $x\in\Ker g(A)$, then $E_fx=0$.  The same identity gives the direct sum decomposition
\[
V=\Ker f(A)\oplus\Ker g(A).
\]
Indeed, every $x\in V$ is the sum of
\[
r^{-1}v(A)g(A)x\in\Ker f(A)
\]
and
\[
r^{-1}u(A)f(A)x\in\Ker g(A).
\]
Thus $E_f$ is the stated projector and is idempotent.  The formula for $rE_f$ has coefficients in $\OO$, so it preserves $\Lambda$.
\end{proof}

\begin{theorem}[Several coprime spectral packets]\label{w05:thm:several_projectors}
Assume
\[
\chi_A(x)=\prod_{i=1}^rf_i(x),
\]
where the monic factors $f_i\in\OO[x]$ are pairwise coprime in $K[x]$.  Put
\[
g_i=\prod_{j\ne i}f_j.
\]
There are complementary projectors $E_i$ with
\[
\im E_i=\Ker f_i(A),
\qquad
\sum_iE_i=I,
\qquad
E_iE_j=0
\quad(i\ne j).
\]
One may choose $E_i$ so that
\[
\Res(f_i,g_i)E_i\in\End_{\OO}(\Lambda)
\]
up to multiplication of the resultant by a unit.
\end{theorem}

\begin{proof}
Apply \cref{w05:thm:bezout_projector} to the factorization $\chi_A=f_ig_i$.  The resulting projector is one on $\Ker f_i(A)$ and zero on every $\Ker f_j(A)$ with $j\ne i$.  The direct sum decomposition follows from the polynomial Chinese remainder theorem.  The orthogonality and sum identities follow by evaluating the corresponding idempotents in $K[x]/(\chi_A)$.  The Sylvester Bézout relation for $(f_i,g_i)$ gives the stated denominator bound.
\end{proof}

\begin{corollary}[Resultant denominator bound]\label{w05:cor:resultant_bound}
Under the hypotheses of \cref{w05:thm:bezout_projector}, one may take
\[
r=\Res(f,g)
\]
up to multiplication by a unit.  Therefore
\[
\pi^{\val_\pi(\Res(f,g))}E_f\Lambda\subseteq\Lambda.
\]
\end{corollary}

\begin{proof}
The Sylvester matrix construction gives a Bézout relation with right side equal to the resultant.  Apply \cref{w05:thm:bezout_projector}.  Standard facts about resultants may be found in \cite{w05:Lang2002,w05:GohbergLancasterRodman2009}.
\end{proof}

\begin{example}[A resultant bound that is not exact]\label{w05:ex:loose_resultant}
Let
\[
A=\diag(0,\pi^s)
\]
on the standard lattice $\Lambda=\OO^2$.  The factors $x$ and $x-\pi^s$ have resultant $-\pi^s$, up to the harmless choice of resultant order, but the two spectral projectors are the integral coordinate projectors.  Their exact separation weight is zero.  The resultant sees the closeness of the two eigenvalues.  It does not see that the chosen lattice already splits along their eigenspaces.
\end{example}

\begin{interpretation}
A resultant bounds the denominator through the characteristic factors. The exact separation weight also depends on how the lattice sits inside the rational packet spaces. These are two stages of the calculation. First construct a rational projector with a known clearing denominator. Then measure the gluing of the chosen lattice to find the least denominator that actually works.
\end{interpretation}

\subsection{Evaluated certificates and explicit lattice action}

\subsubsection{Minimal evaluated B\'ezout identities}

Let $\OO$ be a DVR, $K=\Frac(\OO)$, and $A\in\End_\OO(\Lambda)$ for a finite free lattice $\Lambda$. Suppose the characteristic polynomial factors over $\OO$ as
\[
\chi_A(x)=f(x)g(x),
\]
where $f$ and $g$ are coprime over $K[x]$.

\begin{theorem}[Evaluated B\'ezout spectral projector]\label{w05:thm:bezout-projector}
Let $F,G,U,V\in\End_K(\Lambda\otimes_\OO K)$ and let $r\in K^\times$.
Suppose
\[
UF+VG=rI,
\qquad FG=0,
\qquad FG=GF,
\qquad GU=UG.
\]
Put $N=VG$. Then
\[
\boxed{N^2=rN.}
\]
Consequently the operator
\[
\boxed{
E=r^{-1}VG
}
\]
is idempotent, acts as the identity on $\ker F$, and acts as zero on
$\ker G$. If $V$ and $G$ preserve $\Lambda$, then
\[
rE=VG\in\End_\OO(\Lambda).
\]
\end{theorem}

\begin{proof}
The B\'ezout identity gives $N=rI-UF$. The two stated commutation relations
and $FG=0$ give
\[
N(UF)=VGUF=VUGF=VUFG=0.
\]
Therefore
\[
N^2=N(rI-UF)=rN.
\]
Since $r\ne0$, $E^2=r^{-2}N^2=E$. If $Fx=0$, the evaluated B\'ezout
identity gives $VGx=rx$, hence $Ex=x$. If $Gx=0$, then $Ex=0$.
The lattice assertion follows directly from $rE=VG$.
\end{proof}

The equality $N^2=rN$ before division uses neither $r\ne0$ nor the other
pairwise commutation relations that hold in the polynomial application.
Normalizing to $E$ uses $r\ne0$. Its action on $\ker F$ uses only the B\'ezout
identity and $r\ne0$, while vanishing on $\ker G$ follows immediately from $N=VG$.
The combined certificate records all pairwise commutations as convenient
evaluated polynomial data, but the minimal theorems expose only the hypotheses
they consume.

For the polynomial application, one supplies $F=f(A)$, $G=g(A)$,
$U=u(A)$, and $V=v(A)$. A B\'ezout or resultant identity
$uf+vg=r$ evaluates to the first certificate, while
$(fg)(A)=0$ supplies the second. When $fg=\chi_A$, this last equality follows from the Cayley--Hamilton theorem. Standard B\'ezout, resultant, and DVR facts are recalled
from \cite{w05:Lang2002,w22:Serre1979}. The inherited certificate theorem begins with the evaluated
certificate. It does not infer exact action merely from nilpotence of
$f(A)$ or $g(A)$, which would be insufficient.

\begin{definition}[Separation weight]\label{w05:def:separation-weight}
For a rational projector $E$ and a specified $\OO$ lattice $\Lambda$, provided
at least one clearing exponent exists, define
\[
s_{\pi,\Lambda}(E)
=
\min\{s\ge0:\pi^sE(\Lambda)\subseteq\Lambda\}.
\]
If the evaluated certificate arises from integral $v,g$ and
$r=u\pi^s$ with $u^{-1}$ preserving the lattice, then
\cref{w05:thm:bezout-projector} gives the upper bound
\[
s_{\pi,\Lambda}(E)\le s=\val_\pi(r).
\]
Indeed,
\[
\boxed{\pi^sE=u^{-1}VG}
\]
preserves $\Lambda$. The argument needs only the lattice action of
$u^{-1}$. The bundled wrapper for lattice units records both $u$ and $u^{-1}$.
A nonzero scalar in the fraction field need not be an integral unit.
Existence of a clearing exponent is an explicit hypothesis. Once one exists,
the least one is obtained from the least element property of the natural numbers.
Clearing exponents are upward closed provided multiplication by $\pi$
preserves the lattice.
\end{definition}

\subsubsection{Certificate-level precision delay}

\begin{theorem}[Projector precision delay]\label{w05:thm:precision-delay}
Let $E$ be a rational projector with $\pi^sE(\Lambda)\subseteq\Lambda$. If
\[
x\equiv y\pmod{\pi^{m+s}\Lambda},
\]
then
\[
Ex\equiv Ey\pmod{\pi^m\Lambda}.
\]
Thus $m+s$ input digits suffice to determine $m$ output digits of the projected packet.
\end{theorem}

\begin{proof}
Write $x-y=\pi^{m+s}z$. Since $\pi^sE(z)\in\Lambda$,
\[
E(x-y)=\pi^m\bigl(\pi^sE(z)\bigr)\in\pi^m\Lambda.
\]
\end{proof}

The theorem gives a precision budget for delayed separation. A packet with weight $s$ can be reconstructed at the requested output precision by retaining $s$ additional input digits.

\section{Exact lattice separation}\label{w05:sec:lattice}

The exact denominator belongs to the pair consisting of the rational packet decomposition and the integral lattice.

\Needspace{8\baselineskip}
\begin{definition}[Lattice packet data]\label{w05:def:lattice_packet}
Let
\[
V=\bigoplus_{\alpha\in I}V_\alpha
\]
be a finite direct sum over $K$, with packet projectors $E_\alpha$.  Let $\Lambda\subseteq V$ be an $\OO$ lattice.  Put
\[
\Lambda_\alpha=\Lambda\cap V_\alpha,
\qquad
\Lambda_{\mathrm{split}}=\bigoplus_\alpha\Lambda_\alpha,
\]
and define the gluing module
\[
G_{\Lambda,\Pcal}
=
\Lambda/\Lambda_{\mathrm{split}}.
\]
The separation weight of $E_\alpha$ is
\[
s_\Lambda(E_\alpha)
=
\min\{s\geq0:\pi^sE_\alpha\Lambda\subseteq\Lambda\}.
\]
The global separation weight is
\[
s_\Lambda(\Pcal)=\max\bigl(\{0\}\cup\{s_\Lambda(E_\alpha):\alpha\in I\}\bigr).
\]
For a finitely generated torsion $\OO$ module $G$, write $\expn_\pi(G)$ for the least $s$ such that $\pi^sG=0$.
\end{definition}

The gluing module $G_{\Lambda,\Pcal}$ is a finitely generated torsion $\OO$ module, hence has finite length, because $\Lambda_{\mathrm{split}}$ and $\Lambda$ are full lattices in the same vector space. To see that the split lattice is full, clear denominators of bases of the rational summands. Each $\Lambda\cap V_\alpha$ then spans $V_\alpha$, so their direct sum spans $V$.

\begin{theorem}[Gluing module and exact separation weight]\label{w05:thm:gluing_weight}
With the notation of \cref{w05:def:lattice_packet}, the map
\[
\Phi:G_{\Lambda,\Pcal}
\longrightarrow
\bigoplus_{\alpha\in I}E_\alpha\Lambda/\Lambda_\alpha,
\qquad
[x]\longmapsto(E_\alpha x+\Lambda_\alpha)_\alpha
\]
is injective, and every coordinate projection of its image is surjective.  We also have
\[
\boxed{
\expn_\pi(G_{\Lambda,\Pcal})
=
s_\Lambda(\Pcal).
}
\]
If
\[
G_{\Lambda,\Pcal}
\cong
\bigoplus_{j=1}^r\OO/\pi^{a_j}\OO
\]
with $a_1\leq\cdots\leq a_r$, then
\[
s_\Lambda(\Pcal)=\max\bigl(\{0\}\cup\{a_j:1\leq j\leq r\}\bigr).
\]
\end{theorem}

\begin{proof}
If $x\in\Lambda$ maps to zero, then $E_\alpha x\in\Lambda_\alpha$ for every $\alpha$.  Since
\[
x=\sum_\alpha E_\alpha x,
\]
we have $x\in\Lambda_{\mathrm{split}}$.  Thus $\Phi$ is injective.  The coordinate map onto $E_\alpha\Lambda/\Lambda_\alpha$ is surjective by the definition of $E_\alpha\Lambda$.

Let $s=s_\Lambda(\Pcal)$.  For every $x\in\Lambda$ and every $\alpha$,
\[
\pi^sE_\alpha x\in\Lambda_\alpha.
\]
Hence
\[
\pi^sx=\sum_\alpha\pi^sE_\alpha x\in\Lambda_{\mathrm{split}},
\]
so $\pi^sG_{\Lambda,\Pcal}=0$.  This proves
\[
\expn_\pi(G_{\Lambda,\Pcal})\leq s.
\]
If $d<s$, then for some $\alpha$ there is an $x\in\Lambda$ with
\[
\pi^dE_\alpha x\notin\Lambda_\alpha.
\]
The class $\pi^d[x]$ is therefore nonzero in the gluing module.  Thus $\pi^d$ does not annihilate the gluing module, and equality follows.  The final formula is the usual description of the exponent through Smith normal form.
\end{proof}

\begin{corollary}[Total gluing and worst precision]\label{w05:cor:length_and_weight}
If
\[
G_{\Lambda,\Pcal}
\cong
\bigoplus_{j=1}^r\OO/\pi^{a_j}\OO,
\]
then
\[
\length_{\OO}(G_{\Lambda,\Pcal})
=
\sum_{j=1}^ra_j,
\qquad
s_\Lambda(\Pcal)=\max\bigl(\{0\}\cup\{a_j:1\leq j\leq r\}\bigr).
\]
Thus the lattice index measures the total amount of gluing, while the separation weight measures the worst precision loss in one direction.
\end{corollary}

\begin{proof}
The length and exponent of a finitely generated torsion module are read directly from its Smith decomposition.  Apply \cref{w05:thm:gluing_weight}.
\end{proof}

\begin{corollary}[Two complementary packets]\label{w05:cor:binary_gluing}
Suppose
\[
V=V_1\oplus V_2
\]
with projector $E$ onto $V_1$ and complementary projector $I-E$.  Then
\[
\Lambda/(\Lambda_1\oplus\Lambda_2)
\cong
E\Lambda/\Lambda_1
\cong
(I-E)\Lambda/\Lambda_2.
\]
Consequently
\[
s_\Lambda(E)=s_\Lambda(I-E)
=
\expn_\pi\bigl(\Lambda/(\Lambda_1\oplus\Lambda_2)\bigr).
\]
\end{corollary}

\begin{proof}
Map $x\in\Lambda$ to $Ex+\Lambda_1$.  Its kernel consists of the $x$ for which $Ex\in\Lambda_1$.  In that case
\[
(I-E)x=x-Ex\in\Lambda\cap V_2=\Lambda_2,
\]
so the kernel is $\Lambda_1\oplus\Lambda_2$.  The map is surjective by definition.  The complementary map is handled in the same way.  The equality of weights follows from \cref{w05:thm:gluing_weight}.
\end{proof}

\begin{corollary}[Integral splitting criterion]\label{w05:cor:integral_split}
Every packet projector preserves $\Lambda$ if and only if
\[
\Lambda=\bigoplus_\alpha(\Lambda\cap V_\alpha).
\]
Equivalently,
\[
s_\Lambda(\Pcal)=0
\quad\Longleftrightarrow\quad
G_{\Lambda,\Pcal}=0.
\]
\end{corollary}

\begin{proof}
If every projector preserves $\Lambda$, then
\[
x=\sum_\alpha E_\alpha x
\]
expresses every $x\in\Lambda$ as a sum of vectors in $\Lambda_\alpha$.  The converse is immediate because each projector is the identity on one direct summand and zero on the others.  The final equivalence follows from \cref{w05:thm:gluing_weight}.
\end{proof}

\subsection{Refinement and separation weight}

A finer rational packet system imposes more integral splitting conditions.

\begin{theorem}[Gluing exact sequence under refinement]\label{w05:thm:gluing_refinement}
Let $\Qcal=(Q_\beta)$ refine $\Pcal=(P_\alpha)$ on $V$, and let $\Lambda$ be a lattice.  Define
\[
\Lambda_{\Pcal}
=
\bigoplus_\alpha(\Lambda\cap P_\alpha V),
\qquad
\Lambda_{\Qcal}
=
\bigoplus_\beta(\Lambda\cap Q_\beta V).
\]
Then
\[
\Lambda_{\Qcal}\subseteq\Lambda_{\Pcal}\subseteq\Lambda
\]
and there is a short exact sequence
\[
0
\longrightarrow
\Lambda_{\Pcal}/\Lambda_{\Qcal}
\longrightarrow
\Lambda/\Lambda_{\Qcal}
\longrightarrow
\Lambda/\Lambda_{\Pcal}
\longrightarrow0.
\]
In particular,
\[
\boxed{
s_\Lambda(\Pcal)\leq s_\Lambda(\Qcal).
}
\]
\end{theorem}

\begin{proof}
Every fine packet space lies in its parent packet space, so every element of $\Lambda_{\Qcal}$ belongs to $\Lambda_{\Pcal}$.  The displayed exact sequence is the standard quotient sequence for nested submodules.  The exponent of a quotient cannot exceed the exponent of the module from which it is obtained.  Apply \cref{w05:thm:gluing_weight} to the two gluing modules.
\end{proof}

\begin{example}[Strict growth under refinement]\label{w05:ex:strict_weight_growth}
Take the standard lattice $\mathbb Z_2^2$ and the involution from \cref{w05:prop:sign_projectors}.  The one packet system $(I)$ has weight zero.  Refining it into the two rational sign packets produces weight one.  The coarse lattice is already split because there is only one summand.  The fine eigenspaces are glued together by one dyadic digit.
\end{example}

\begin{remark}[Strict growth can occur]\label{w05:rem:strict_growth}
A coarse packet family may preserve the lattice even though a fine spectral split does not.  Refinement can reveal rational directions that are glued together integrally.  The weight records the extra depth needed to separate them.
\end{remark}

\subsection{Exact precision delay}

The separation weight has an operational meaning.  It is the exact number of extra input digits needed to recover a projected packet uniformly.

\enlargethispage{\baselineskip}
\Needspace{8\baselineskip}
\begin{theorem}[Necessary and sufficient precision delay]\label{w05:thm:precision_delay}
Let $E$ be a rational projector on $V$, let $\Lambda$ be a lattice, and let
\[
s=s_\Lambda(E).
\]
For every $m\geq0$, the rule
\[
[x]_{m+s}\longmapsto[Ex]_m
\]
from $\Lambda/\pi^{m+s}\Lambda$ to $V/\pi^m\Lambda$ is well defined.  Here $m$ is an integer.  If $d$ is an integer with $0\leq d<s$, then for every integer $m\geq0$ there are $x,y\in\Lambda$ such that
\[
x\equiv y\pmod{\pi^{m+d}\Lambda}
\]
but
\[
Ex\not\equiv Ey\pmod{\pi^m\Lambda}.
\]
Thus $s$ extra digits are both sufficient and necessary for a uniform precision guarantee.
\end{theorem}

\begin{proof}
If
\[
x-y=\pi^{m+s}z,
\]
then
\[
E(x-y)=\pi^m(\pi^sEz)\in\pi^m\Lambda.
\]
This proves that the rule is well defined.  Now take $d<s$.  By the minimality of $s$, there is a $z\in\Lambda$ with
\[
\pi^dEz\notin\Lambda.
\]
Set
\[
x=\pi^{m+d}z,
\qquad
y=0.
\]
Then $x\equiv y$ modulo $\pi^{m+d}\Lambda$, while
\[
E(x-y)=\pi^m(\pi^dEz)\notin\pi^m\Lambda.
\]
\end{proof}

\begin{keyidea}
The necessity statement is uniform over the lattice. A particular input may need fewer extra digits, but a smaller delay cannot recover every projected packet at the prescribed precision. This is why the least clearing exponent gives an exact precision guarantee rather than only a sufficient budget.
\end{keyidea}

\begin{example}[The same rational split with two lattices]\label{w05:ex:lattice_dependence}
Let
\[
V=Ke_1\oplus Ke_2
\]
and let $E$ project onto $Ke_1$.  On the split lattice
\[
\Lambda_0=\OO e_1\oplus\OO e_2,
\]
the weight is zero.  Fix $s\geq1$ and consider
\[
\Lambda_s
=
\OO e_1+
\OO(\pi^{-s}e_1+e_2).
\]
Then
\[
\Lambda_s\cap Ke_1=\OO e_1,
\qquad
\Lambda_s\cap Ke_2=\pi^s\OO e_2.
\]
The gluing module is isomorphic to $\OO/\pi^s\OO$, so
\[
s_{\Lambda_s}(E)=s.
\]
The rational decomposition has not changed.  Only the lattice has changed.
\end{example}

The example can be realized by an integral operator.  Define
\[
Ae_1=0,
\qquad
Ae_2=\pi^se_2.
\]
In the basis
\[
e_1,
\quad
\pi^{-s}e_1+e_2,
\]
the matrix of $A$ is
\[
\begin{pmatrix}
0&-1\\
0&\pi^s
\end{pmatrix}.
\]
Its eigenvalue factors have resultant equal to $\pi^s$ up to a unit, and the exact projector weight on $\Lambda_s$ is also $s$.

\section{The dyadic sign split}\label{w05:sec:dyadic}

The smallest example already shows why coefficient selectors and spectral averages must be kept distinct.

\begin{proposition}[Sign projectors over a lattice]\label{w05:prop:sign_projectors}
Let
\[
A=
\begin{pmatrix}
1&1\\
0&-1
\end{pmatrix}
\]
act on $\mathbb Z_p^2$.  Over $\mathbb Q_p$, the sign projectors are
\[
E_+=\frac{I+A}{2}
=
\begin{pmatrix}
1&1/2\\
0&0
\end{pmatrix},
\]
\[
E_-=\frac{I-A}{2}
=
\begin{pmatrix}
0&-1/2\\
0&1
\end{pmatrix}.
\]
For every odd prime $p$, both projectors preserve $\mathbb Z_p^2$.  At $p=2$,
\[
s_2(E_+)=s_2(E_-)=1.
\]
The factors $x-1$ and $x+1$ have resultant $2$.
\end{proposition}

\begin{proof}
The displayed matrices are complementary idempotents.  The scalar $2$ is a unit in $\mathbb Z_p$ for odd $p$, so both matrices are integral there.  Over $\mathbb Z_2$, multiplying by $2$ clears the denominators, while neither projector preserves the standard lattice.  Thus both weights are one.  The resultant of the two linear factors is their root difference, which is $2$.
\end{proof}

Modulo $2$, the two eigenvalues become equal.  The rational sign packets remain distinct over $\mathbb Q_2$, but the standard lattice does not split into their intersections until one more dyadic digit is retained.

\Needspace{4\baselineskip}
\begin{proposition}[Integral character averages away from the group order]\label{w05:prop:character_integrality}
Let $\OO$ be a discrete valuation ring, let $N$ be a unit in $\OO$, and suppose $\OO$ contains a primitive $N$th root of unity $\omega$.  If an integral operator $U$ satisfies $U^N=I$, then
\[
E_j=\frac1N\sum_{k=0}^{N-1}\omega^{-jk}U^k
\]
preserves every $U$ stable $\OO$ lattice.  At primes dividing $N$, this formula alone gives no integral projector.
\end{proposition}

\begin{proof}
Every scalar coefficient in the displayed sum belongs to $\OO$ because $N$ is a unit and $\omega$ is integral.  Each power of $U$ preserves the lattice, so their $\OO$ linear combination does as well.  When $N$ is not a unit, division by $N$ is not an operation in $\OO$, so the same argument is unavailable.
\end{proof}

At a prime dividing $N$, the factor $1/N$ no longer guarantees that the character average preserves the lattice. Cancellation may still make a particular projector integral. Coefficient residue selectors remain exact because they never divide by the group order.

\subsection{The concrete rational sign matrix}

Consider the integral involution
\[
A=
\begin{pmatrix}
1&1\\
0&-1
\end{pmatrix},
\qquad
A^2=I.
\]
Over a field of characteristic different from two, its sign projectors are
\[
E_+=\frac{I+A}{2}
=
\begin{pmatrix}
1&1/2\\
0&0
\end{pmatrix},
\]
\[
E_-=\frac{I-A}{2}
=
\begin{pmatrix}
0&-1/2\\
0&1
\end{pmatrix}.
\]
They are orthogonal idempotents and sum to $I$.

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=0.96\textwidth]{07_dyadic_delayed_separation.pdf}
\caption{The rational sign projectors for an integral involution. Their denominator has $2$-adic weight one.}
\label{w05:fig:dyadic-projectors}
\end{figure}

\begin{proposition}[Odd-adic versus dyadic behavior]\label{w05:prop:dyadic-sign}
For every prime $p\ne2$, every entry of $E_+$ and $E_-$ is $p$-integral,
and each projector has exact local denominator weight zero. At $p=2$, each
projector has exact local denominator weight one. Multiplication by $2$ makes
it integral, while the unscaled matrix is not integral:
\[
s_{2,\Z_2^2}(E_+)=s_{2,\Z_2^2}(E_-)=1.
\]
The characteristic factors $x-1$ and $x+1$ have resultant $2$. Its $2$-adic
valuation is one, exactly the two local projector weights above, and its
$p$-adic valuation is zero at every prime $p\ne2$.
\end{proposition}

\begin{proof}
The reduced denominators of the displayed entries are $1$ or $2$, which proves
the local integrality and minimality statements directly. The resultant is
\[
\Res(x-1,x+1)=2.
\]
Thus $v_2(2)=1$ and $v_p(2)=0$ for primes $p\ne2$.
\end{proof}

The two characteristic factors $x-1$ and $x+1$ have the same reduction in
$\F_2[x]$. The rational matrices $E_+$ and $E_-$ themselves cannot be reduced
modulo $2$, because their entries contain $1/2$. Consequently the integral
special fiber does not inherit their separate idempotent splitting, even
though the two projectors remain distinct over $\Q_2$. This is the simplest
model of delayed dyadic separation.

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=0.96\textwidth]{08_odd_prime_separation.pdf}
\caption{The denominator weight of the sign projector is nonzero only at the prime two.}
\label{w05:fig:odd-dyadic}
\end{figure}

\Needspace{7\baselineskip}
\subsubsection{Why coefficient packets remain available}

The failure of the character formula
\[
\frac12(I\pm A)
\]
to be integral does not invalidate coefficient selectors such as even and odd residue extraction. It shows that two distinct constructions must be distinguished:
\[
\boxed{
\text{integral address selector}
\quad\neq\quad
\text{character-average spectral projector}
}
\]
when the group order is not a unit. The first can remain exact over $\Z_2$. The second can acquire a denominator weight.

\section{Smith normal form and congruence lifting}\label{w05:sec:smith}

The gluing module gives the exact common denominator of packet projectors.  Smith normal form gives the corresponding coordinate by coordinate solvability and branching rule.

\begin{standardfact}[Smith normal form over a discrete valuation ring]\label{w05:fact:smith}
Let $M\in M_{m,n}(\OO)$.  There are invertible matrices
\[
U\in\operatorname{GL}_m(\OO),
\qquad
V\in\operatorname{GL}_n(\OO)
\]
such that
\[
UMV
=
\diag(\pi^{s_1},\ldots,\pi^{s_r},0,\ldots,0),
\]
where
\[
0\leq s_1\leq\cdots\leq s_r
\]
and $r$ is the rank over $K$.  The exponents are uniquely determined.  See \cite{w05:Newman1972}.
\end{standardfact}

\begin{proposition}[Computing a packet weight from an inclusion matrix]\label{w05:prop:weight_from_inclusion}
Choose an $\OO$ basis of $\Lambda$ and an $\OO$ basis of $\Lambda_{\mathrm{split}}$.  Let $B$ be the matrix of the inclusion
\[
\Lambda_{\mathrm{split}}\hookrightarrow\Lambda.
\]
If the Smith form of $B$ is
\[
\diag(\pi^{a_1},\ldots,\pi^{a_n}),
\qquad
0\leq a_1\leq\cdots\leq a_n,
\]
then
\[
G_{\Lambda,\Pcal}
\cong
\bigoplus_{j=1}^n\OO/\pi^{a_j}\OO,
\qquad
s_\Lambda(\Pcal)=\max\bigl(\{0\}\cup\{a_j:1\leq j\leq n\}\bigr).
\]
\end{proposition}

\begin{proof}
The gluing module is the cokernel of the inclusion matrix $B$.  Smith normal form gives its invariant factors.  The weight formula follows from \cref{w05:thm:gluing_weight}.
\end{proof}

\begin{theorem}[Smith weighted congruence solve]\label{w05:thm:smith_congruence}
Let $M\in M_{m,n}(\OO)$ have Smith exponents $s_1,\ldots,s_r$.  Assume the residue field is finite of cardinality $q$, fix $L\geq1$, and consider
\[
Mx\equiv b\pmod{\pi^L}.
\]
Put
\[
\widetilde b=Ub
\]
for a Smith matrix $U$ as in \cref{w05:fact:smith}.  The congruence is solvable if and only if
\[
\widetilde b_i\equiv0
\pmod{\pi^{\min(s_i,L)}}
\qquad(1\leq i\leq r)
\]
and
\[
\widetilde b_i\equiv0
\pmod{\pi^L}
\qquad(r<i\leq m).
\]
When it is solvable, the number of solutions in $(\OO/\pi^L\OO)^n$ is
\[
\boxed{
q^{(n-r)L+\sum_{i=1}^r\min(s_i,L)}.
}
\]
\end{theorem}

\begin{proof}
Set $x=Vy$.  Multiplying the congruence by $U$ reduces it to independent equations
\[
\pi^{s_i}y_i\equiv\widetilde b_i\pmod{\pi^L}
\qquad(1\leq i\leq r)
\]
and zero equations in the remaining rows.  Multiplication by $\pi^{s_i}$ on $\OO/\pi^L\OO$ has image equal to the elements divisible by $\pi^{\min(s_i,L)}$ and kernel of size
\[
q^{\min(s_i,L)}.
\]
Each of the $n-r$ unused variables is free and contributes $q^L$ choices.  Multiplying the independent counts gives the formula.
\end{proof}

\begin{corollary}[Obstruction and branching data]\label{w05:cor:smith_obstruction}
The transformed entries of $\widetilde b$ that fail the stated divisibility conditions are the complete finite congruence obstructions.  When all obstructions vanish, the Smith exponents determine the number of solution branches at depth $L$.
\end{corollary}

\begin{proof}
This is exactly the solvability and counting statement of \cref{w05:thm:smith_congruence} written in invariant coordinates.
\end{proof}

\begin{example}[Three weighted directions]\label{w05:ex:smith_three}
Take $p=2$, $L=6$, and the diagonal weights
\[
(0,1,3).
\]
The right side
\[
(1,2,8)
\]
is admissible.  The three coordinate kernels have sizes
\[
1,
\quad2,
\quad8,
\]
so there are $16$ solutions.  Replacing the final entry $8$ by $4$ violates the required divisibility by $2^3$ and makes the system unsolvable.
\end{example}

\subsection{Concrete diagonal fibers over integer quotients}

Let $M$ be a matrix over a DVR. Smith normal form gives invertible matrices $U,V$ such that
\[
UMV
=
\diag(\pi^{s_1}u_1,\ldots,\pi^{s_r}u_r,0,\ldots,0),
\]
where each $u_i$ is a unit and
\[
0\le s_1\le\cdots\le s_r.
\]
The exponents $s_i$ are directional lifting weights.

\begin{theorem}[Concrete Smith-weighted congruence solve]\label{w05:thm:smith-solve}
Let $p>1$ and consider the diagonal system over
$(\Z/(p^L)\Z)^d$
\[
\diag(p^{s_1},\ldots,p^{s_d})x=b
\pmod{p^L}.
\]
The system is solvable if and only if
\[
p^{\min(s_i,L)}\mid (b_i)_{\mathrm{val}}
\]
for every $i$, where $(b_i)_{\mathrm{val}}$ is the canonical natural
representative. Conditional on this admissibility condition, the number of
solutions is
\[
\boxed{
p^{\sum_{i=1}^d\min(s_i,L)}.
}
\]
If any coordinate is inadmissible, the solution set is empty and its
cardinality is zero.
\end{theorem}

\begin{proof}
We first solve the one-coordinate problem over
$\mathbb Z/p^L\mathbb Z$ for every $p>1$:
\[
\bigl(\exists x\in\mathbb Z/p^L\mathbb Z:\quad p^s x=b\pmod{p^L}\bigr)
\quad\Longleftrightarrow\quad
p^{\min(s,L)}\mid b_{\mathrm{val}},
\]
where $b_{\mathrm{val}}$ is the canonical natural representative, and every
admissible fiber has exactly $p^{\min(s,L)}$ elements. The coordinates are
independent, so the product equivalence gives the displayed global count. If
one coordinate fiber is empty, the global fiber is empty. This gives both the
global solvability equivalence and the conditional count, including
cardinality zero on the inadmissible branch.
\end{proof}

For an arbitrary DVR $\OO$ with residue field cardinality $q$, the analogous
formula
\[
q^{\sum_i\min(s_i,L)}
\]
follows from the solvability and fiber count for each coordinate. We give
direct proofs of the coordinate arithmetic over the DVR. The verification
records distinguish these results from the rectangular transport theorem.
The inherited abstract product interface remains available when the coordinate
facts are supplied as certificates. A Smith form and its changes of basis are
inputs to the transport statement; it does not provide an extracted
diagonalization routine. See \cite{w22:Serre1979,w05:Lang2002}.

If a Smith form is rank deficient, a literal zero diagonal factor requires
the corresponding target coordinate to vanish modulo $p^L$ and then
contributes all $p^L$ possible coordinate values. In the concrete quotient it
can equivalently be represented by any weight $s_i\ge L$, since
$p^{s_i}=0$ in $\Z/(p^L)\Z$. The theorem then gives exactly that condition and
factor. The numbered theorem takes the diagonal data as its input.

\begin{example}
At $p=2$, depth $L=6$, and weights $(0,1,3)$, the right side $(1,2,8)$ is admissible. The coordinate kernels have sizes
\[
1,2,8,
\]
so the system has $16$ solutions. Replacing $8$ by $4$ in the final coordinate violates the divisibility condition and makes the system unsolvable.
\end{example}

\begin{interpretation}
The gluing calculation takes the largest Smith weight because every packet must be separated to the requested precision. The congruence calculation retains the individual directional weights. A coordinate with weight $s_i$ contributes a solvability threshold and $\min(s_i,L)$ to the branching exponent. The independent coordinate counts multiply, so these truncated weights add in the exponent.
\end{interpretation}

%
\section{Linear refinement defects}\label{w05:sec:defects}

Exact coordinate refinement describes two representations of the same object. In an application, the coarse operator may instead be chosen to model coarse dynamics. An intertwining defect measures the mismatch between applying the operator before or after passing to coarse coordinates.

Let $X_f$ and $X_c$ be vector spaces or Banach spaces over a common field, and let
\[
C:X_f\longrightarrow X_c
\]
be a linear map,
and let
\[
T_f\in\End(X_f),
\qquad
T_c\in\End(X_c).
\]
Define
\[
\Delta=CT_f-T_cC.
\]

\begin{keyidea}
There are two routes from a fine state to a coarse result. One applies the fine operator and then maps the result to the coarse space. The other maps the state first and then applies the coarse operator. The defect is the difference between these routes. Its vanishing says that the chosen operators are compatible with the comparison map. The norm estimates below combine the size of this defect with the norms of the surrounding operators.
\end{keyidea}

\begin{theorem}[Power defect identity]\label{w05:thm:power_defect}\label{w05:thm:power-defect}
For every integer $n\geq1$,
\[
CT_f^n-T_c^nC
=
\sum_{k=0}^{n-1}T_c^{n-1-k}\Delta T_f^k.
\]
\end{theorem}

\begin{proof}
The statement is clear for $n=1$.  For the induction step, write
\[
CT_f^{n+1}-T_c^{n+1}C
=
(CT_f^n-T_c^nC)T_f+T_c^n(CT_f-T_cC)
\]
and apply the induction hypothesis.
\end{proof}

%
\begin{workednote}{Move the comparison map one step at a time}
For three steps, write down the four maps from the fine space to the coarse one in order,
\[
 CT_f^3,\quad T_cCT_f^2,\quad T_c^2CT_f,\quad T_c^3C.
\]
Subtract each map from its predecessor. The three differences are
\(\Delta T_f^2\), \(T_c\Delta T_f\) and \(T_c^2\Delta\). Adding them cancels both interior maps. The factors to the right of the defect count fine steps already taken. The factors on the left count coarse steps still to come.
\end{workednote}

\begin{corollary}[Power norm bound]\label{w05:cor:power_norm}
For bounded operators between Banach spaces,
\[
\|CT_f^n-T_c^nC\|
\leq
\|\Delta\|
\sum_{k=0}^{n-1}
\|T_c\|^{n-1-k}\|T_f\|^k.
\]
\end{corollary}

\begin{proof}
Apply the triangle inequality and submultiplicativity to \cref{w05:thm:power_defect}.
\end{proof}

\Needspace{4\baselineskip}
\begin{corollary}[Norm bound]\label{w05:cor:defect-norm}
For a submultiplicative operator norm,
\[
\|CT_f^n-T_c^nC\|
\le
\|\Delta\|
\sum_{k=0}^{n-1}
\|T_c\|^{n-1-k}\|T_f\|^k.
\]
If $\|T_f\|,\|T_c\|\le\rho$, then
\[
\boxed{
\|CT_f^n-T_c^nC\|
\le n\rho^{n-1}\|\Delta\|.
}
\]
\end{corollary}

\begin{corollary}[Polynomial defect]\label{w05:cor:polynomial_defect}
For
\[
p(z)=\sum_{n=0}^Na_nz^n,
\]
we have
\[
Cp(T_f)-p(T_c)C
=
\sum_{n=1}^Na_n
\sum_{k=0}^{n-1}T_c^{n-1-k}\Delta T_f^k.
\]
\end{corollary}

\begin{proof}
The constant terms cancel because $CI=IC$.  Apply \cref{w05:thm:power_defect} to every positive power and sum.
\end{proof}

\begin{theorem}[Resolvent defect identity]\label{w05:thm:resolvent_defect}\label{w05:thm:resolvent-defect}
If $z-T_f$ and $z-T_c$ are invertible, then
\[
C(z-T_f)^{-1}-(z-T_c)^{-1}C
=
(z-T_c)^{-1}\Delta(z-T_f)^{-1}.
\]
\end{theorem}

\begin{proof}
Multiply the claimed identity on the left by $z-T_c$ and on the right by $z-T_f$.  The left side becomes
\[
(z-T_c)C-C(z-T_f)
=
CT_f-T_cC
=
\Delta.
\]
Multiplying back by the two resolvents proves the formula.
\end{proof}

\subsection{Inverse witnesses from one side and norm control}
For continuous linear maps, the same identity gives the certified norm bound
\[
\boxed{
\|C R_f-R_c C\|
\le \|R_c\|\,\|\Delta\|\,\|R_f\|,
}
\]
from a left inverse witness for the coarse scalar shift and a right inverse
witness for the fine scalar shift. These witnesses suffice for the displayed
identity. On their own, they need not define inverses on both sides and hence
need not define resolvents. If $\Delta=0$, we also obtain, for every finite
polynomial $p$, the exact compatibility
\[
\boxed{C\,p(T_f)=p(T_c)\,C,}
\]
in both the algebraic setting and the setting of continuous linear maps. Thus
all powers and polynomial actions intertwine with coarse reconstruction. The
stated inverse witnesses also intertwine. In particular, genuine resolvents
do so when the scalar shifts are invertible. This is the linear prototype
of the more general theory of refinement defects reserved for Paper III.

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=0.96\textwidth]{09_refinement_defect_bound.pdf}
\caption{A controlled defect for one step and its telescoping norm bound under repeated operator application.}
\label{w05:fig:defect-bound}
\end{figure}

\subsection{Analytic functional calculus}
\begin{theorem}[Holomorphic functional calculus defect]\label{w05:thm:holomorphic_defect}
Let $X_f$ and $X_c$ be complex Banach spaces, and let $C:X_f\to X_c$, $T_f$, and $T_c$ be bounded complex-linear maps.  Let $h$ be holomorphic on an open set $U$ containing both spectra.  Let $\Gamma$ be an admissible finite rectifiable Cauchy cycle in $U$ and in both resolvent sets, with winding number one on the union of the spectra and zero outside $U$.  The length of a cycle counts multiplicities.  Then
\[
Ch(T_f)-h(T_c)C
=
\frac{1}{2\pi i}
\int_\Gamma
h(z)(z-T_c)^{-1}\Delta(z-T_f)^{-1}\,dz.
\]
Consequently,
\begin{align*}
\|Ch(T_f)-h(T_c)C\|
&\leq
\frac{\operatorname{length}(\Gamma)}{2\pi}
\sup_{z\in\Gamma}|h(z)|\,\|\Delta\|\\
&\quad\times
\sup_{z\in\Gamma}\|(z-T_c)^{-1}\|
\sup_{z\in\Gamma}\|(z-T_f)^{-1}\|.
\end{align*}
\end{theorem}

\begin{proof}
The assertion is immediate if either space is zero. Otherwise, use the rectifiable-cycle form of the holomorphic functional calculus in \cite[Chapter~VII, \S4, Theorem~4.1, formula~(4.5), and Proposition~4.6]{w04:conway1990}. For each operator $T$, compare $\Gamma$ with a positive simple system around its spectrum. Their difference has zero winding outside $U\setminus\sigma(T)$, so Theorem~4.1 applied to the resolvent-valued integrand identifies the two integrals. Consequently,
\[
h(T)
=
\frac{1}{2\pi i}
\int_\Gamma h(z)(z-T)^{-1}\,dz.
\]
Subtract the two formulas after composing with $C$, then use \cref{w05:thm:resolvent_defect} inside the integral.  The norm estimate follows from the standard contour bound.
\end{proof}

\begin{theorem}[Exponential defect identity]\label{w05:thm:exponential_defect}
Let $C:X_f\to X_c$, $T_f$, and $T_c$ be bounded linear maps between Banach spaces over a common field.  For real $t$, use real or complex spaces. For complex $t$, use complex spaces and complex-linear maps.  Then
\[
Ce^{tT_f}-e^{tT_c}C
=
\int_0^t e^{(t-s)T_c}\Delta e^{sT_f}\,ds,
\]
where the integral is taken along the straight segment from $0$ to $t$ when $t$ is complex.  For real $t\geq0$,
\[
\|Ce^{tT_f}-e^{tT_c}C\|
\leq
\|\Delta\|
\int_0^t
\|e^{(t-s)T_c}\|
\|e^{sT_f}\|\,ds.
\]
\end{theorem}

\begin{proof}
For real $t$, differentiate
\[
F(s)=e^{(t-s)T_c}Ce^{sT_f}.
\]
We obtain
\[
F'(s)=e^{(t-s)T_c}\Delta e^{sT_f}.
\]
Integration from $0$ to $t$ gives the identity.  The complex statement follows by the same calculation along the straight segment.  The norm bound follows from the integral formula.
\end{proof}

\subsection{Several refinement levels}

Let
\[
C_\ell:X_{\ell+1}\longrightarrow X_\ell
\]
be linear maps for $0\leq\ell<L$, and let $T_\ell\in\End(X_\ell)$.  Put
\[
\Delta_\ell=C_\ell T_{\ell+1}-T_\ell C_\ell.
\]
For $a<b$, write
\[
C_{a,b}=C_aC_{a+1}\cdots C_{b-1},
\]
with $C_{a,a}=I$.

\begin{theorem}[Multilevel defect decomposition]\label{w05:thm:multilevel_defect}
The total defect from level $L$ to level zero is
\[
C_{0,L}T_L-T_0C_{0,L}
=
\sum_{\ell=0}^{L-1}
C_{0,\ell}\Delta_\ell C_{\ell+1,L}.
\]
For bounded maps,
\[
\|C_{0,L}T_L-T_0C_{0,L}\|
\leq
\sum_{\ell=0}^{L-1}
\|C_{0,\ell}\|
\|\Delta_\ell\|
\|C_{\ell+1,L}\|.
\]
\end{theorem}

\begin{proof}
Insert the intermediate terms
\[
C_{0,\ell}T_\ell C_{\ell,L}
\]
for $0\leq\ell\leq L$.  Consecutive differences telescope.  The difference between the terms indexed by $\ell+1$ and $\ell$ is
\[
C_{0,\ell}(C_\ell T_{\ell+1}-T_\ell C_\ell)C_{\ell+1,L}.
\]
Summing gives the identity.  The norm estimate follows from the triangle inequality.
\end{proof}

\begin{interpretation}
The multilevel formula keeps track of where each mismatch enters. A defect at one level is composed with the comparison maps needed to reach the input and output levels. The norm estimate therefore depends on both the local defects and the maps that carry them through the hierarchy. Controlling local mismatches alone does not control the total error if those maps amplify them.
\end{interpretation}

\begin{example}[A visible one step defect]\label{w05:ex:defect_example}
Let $X_f=\bbk^2$, let $X_c=\bbk$, and let
\[
C(x_1,x_2)=x_1.
\]
Take
\[
T_f=
\begin{pmatrix}
a&b\\
c&d
\end{pmatrix},
\qquad
T_c=(a).
\]
Then
\[
\Delta=CT_f-T_cC=(0,b).
\]
The coarse operator is exactly compatible with the fine operator precisely when the discarded coordinate does not feed into the retained coordinate.  The entry $c$ does not appear in the one step defect because it moves information in the opposite direction.  It can still affect later powers through the terms in \cref{w05:thm:power_defect}.
\end{example}

\begin{corollary}[Exact compatibility]\label{w05:cor:exact_compatibility}
If every one step defect $\Delta_\ell$ vanishes, then
\[
C_{0,L}p(T_L)=p(T_0)C_{0,L}
\]
for every polynomial $p$.  The analogous resolvent, holomorphic, and exponential identities also hold whenever the relevant expressions are defined.
\end{corollary}

\begin{proof}
The total one step defect vanishes by \cref{w05:thm:multilevel_defect}.  Apply \cref{w05:cor:polynomial_defect,w05:thm:resolvent_defect,w05:thm:holomorphic_defect,w05:thm:exponential_defect}.
\end{proof}

%
\section{Worked realizations in the common operator language}

\subsection{Signal polyphase coordinates}

Let $x=(x_n)_{n\in\Z}\in c_{00}(\Z;R)$ and let the seed be $\delta_0$
under the bilateral shifts $(S^r\delta_0)_n=\delta_{n,r}$. This makes the
algebraic span and every displayed sum finite. The $N$ packets are
\[
x_j[m]=x[Nm+j].
\]
Synthesis interleaves these sequences. A linear filter with a finite impulse
response that is invariant under shifts becomes an $N\times N$ matrix of
transfer blocks. Refining from $N$ to $M$ with $N\mid M$ splits each coarse
phase into its descendants without changing the reconstructed signal. The
same formulas extend to standard sequence completions when the synthesis
series converges. This is the usual polyphase viewpoint from multirate filter
banks \cite{w05:Vaidyanathan1993}. For the matrix formulation of reconstruction, see Vetterli~\cite{w05:Vetterli1987}.

\subsection{Sparsity of transfer blocks}

A banded operator need not remain banded after residue reordering, but its
nonzero couplings become a structured packet graph. With the convention
$(S_rx)_n=x_{n-r}$, the only active transfer is
\[
P_{N,j+r}S_rP_{N,j},
\]
with indices taken modulo $N$. More general finite stencils produce a finite set of active phase differences.

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=0.96\textwidth]{10_transfer_block_sparsity.pdf}
\caption{Norms of packet blocks for a finite stencil. The original operator is exactly reconstructed from a sparse transfer pattern.}
\label{w05:fig:block-sparsity}
\end{figure}

\subsection{A short realization in Smith chart coordinates}\label{w05:sec:smith-realization}

\begin{interpretation}
The Smith chart used here is a coordinate diagram for impedance and reflection. It is different from the Smith normal form used earlier to study integral congruences. In both cases, we choose coordinates that simplify the action. Here a rotation in reflection coordinates becomes a fractional linear map in impedance coordinates. The sampled phase orbit is a geometric example and does not supply another linear projector decomposition.
\end{interpretation}

Let $Z$ and $Z_0\ne0$ be complex impedances, put $z=Z/Z_0$, and assume $z\ne-1$. Write
\[
\Gamma=\frac{z-1}{z+1}.
\]
On the open reflection disk $|\Gamma|<1$, multiplication by any phase $\omega_N^k$ stays in the disk and has a finite inverse-chart image. The phase action is
\[
\Gamma\mapsto\omega_N^k\Gamma.
\]
Outside the open disk, the same chart formula requires $1-\omega_N^k\Gamma\ne0$. Pulling the phase action back on this domain gives
\[
T_{N,k}(z)
=
\frac{(1+\omega_N^k)z+(1-\omega_N^k)}
{(1-\omega_N^k)z+(1+\omega_N^k)}.
\]
For $N=2$ and $k=1$,
\phantomsection
\[
T_{2,1}(z)=\frac1z,
\qquad z\ne0,-1.
\label{w05:eq:smith-inversion}
\]
Thus the nontrivial action at the first phase level exchanges normalized
impedance and admittance. Calling these values ``packets'' is geometric
terminology for the sampled orbit. It does not assert that the two values
form linear idempotent ranges. Higher refinements at powers of $2$ sample the
same reflection circle at progressively finer electrical phases. Compare the
standard Smith chart conventions in \cite{w05:pozar2012}.

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=0.96\textwidth]{11_smith_polyphase_orbit.pdf}
\caption{Nested phase orbits at powers of $2$ on the Smith reflection disk. The full treatment of the Smith chart is deferred to the signal paper.}
\label{w05:fig:smith-orbit}
\end{figure}

The symmetric weight
\[
w_{\mathrm{Smith}}(\Gamma)
=
\frac1{|1-\Gamma|^2}
+
\frac1{|1+\Gamma|^2}
\]
indicates where small errors in reflection coordinates produce large impedance or admittance errors.

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=0.96\textwidth]{12_smith_adaptive_weight.pdf}
\caption{A symmetric refinement weight concentrated near the boundary points for open and short circuits.}
\label{w05:fig:smith-weight}
\end{figure}

\section{Finite computational examples}
\KMevidence{Exact check}
On the tested ranges the filtered inverse agrees exactly with direct
modular inversion, and the transfer zeta coefficients agree exactly
with weighted walk counts.

\KMevidence{Numerical comparison}
For Fourier projectors we compare the formula with its finite matrix
realization. The largest reported residual is $6.60\times10^{-15}$.
The general lattice and analytic results follow from the proofs above.

\begin{certificate}[Weighted inverse]
For the tested diagonal-plus-transfer matrices, the filtered inverse agrees exactly with direct modular inversion at all tested precisions:
\[
2^{10},\qquad3^8,\qquad5^7.
\]
The maximum modular residual is zero in every case.
\end{certificate}

\begin{certificate}[Transfer zeta]
The rational function
\[
\frac{-t^3}{t^9-t^7-t^6-t^5+2t^4+t^3+t^2-1}
\]
was expanded through degree $30$. Every coefficient agrees with direct weighted-walk enumeration.
\end{certificate}

\begin{certificate}[Dyadic separation]
The code verifies exactly that the two rational sign projectors are idempotent, orthogonal, and complementary, that scaling by $2$ makes both integral, and that the same projectors are already integral modulo every tested odd prime.
\end{certificate}

\par\Needspace{24\baselineskip}
\section{Scope and limits}\label{w05:sec:limits}

The exact statements above have several deliberate boundaries.

First, refinement changes coordinates while preserving reconstruction. If a numerical method discards fine packets, the resulting error must be estimated separately.

Second, the weighted inverse is linear.  A nonlinear map creates higher-order interactions among packet coordinates.  Those interactions are not contained in the path formula of \cref{w05:thm:weighted_inverse}.

Third, a resultant is only a denominator bound.  The exact weight depends on the lattice and is given by \cref{w05:thm:gluing_weight}.  The two examples in \cref{w05:ex:loose_resultant,w05:ex:lattice_dependence} show that the same eigenvalue separation can give different integral packet weights.

Fourth, the dyadic sign example is a model rather than a classification of all phenomena at the prime two.  Character averages, trace splittings, quadratic refinements, and deformation projectors must each be checked on their own lattices.

Finally, the defect formulas do not prove that a chosen coarse operator is a good approximation.  They say exactly how a known one step defect propagates.  A useful approximation theorem must also bound that defect in the problem under study.

\par\clearpage
\expandafter\xdef\csname KMbackstate05part\endcsname{\number\value{part}}
\expandafter\xdef\csname KMbackstate05chapter\endcsname{\number\value{chapter}}
\expandafter\xdef\csname KMbackstate05section\endcsname{\number\value{section}}
\expandafter\xdef\csname KMbackstate05subsection\endcsname{\number\value{subsection}}
\expandafter\xdef\csname KMbackstate05subsubsection\endcsname{\number\value{subsubsection}}
\expandafter\xdef\csname KMbackstate05equation\endcsname{\number\value{equation}}
\expandafter\xdef\csname KMbackstate05figure\endcsname{\number\value{figure}}
\expandafter\xdef\csname KMbackstate05table\endcsname{\number\value{table}}
\expandafter\xdef\csname KMbackstate05footnote\endcsname{\number\value{footnote}}
\expandafter\xdef\csname KMbackstate05tocdepth\endcsname{\number\value{tocdepth}}
\expandafter\xdef\csname KMbackstate05secnumdepth\endcsname{\number\value{secnumdepth}}
\expandafter\xdef\csname KMbackstate05theorem\endcsname{\number\value{theorem}}
\KMfinish
\KMstart{06}
\def\KMchap{6}\def\KMguide{kmpart2}\def\KMpart{II}\def\KMrunning{Transfer and obstructions}\def\KMbridge{A refinement tower gives us one route between successive levels. When several routes are available, we can compare their composites around a loop. Canonical coordinate changes return to the identity. A chosen connection can have nontrivial holonomy. We also consider nonlinear maps.}
\def\chaptername{Chapter 6\space\textperiodcentered\space\S}
\KMarticle
\KMreset{boundary}
\KMreset{construction}
\KMreset{corollary}
\KMreset{definition}
\KMreset{example}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{remark}
\KMreset{roadmap}
\KMreset{standardfact}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother

\definecolor{accent}{gray}{0}\definecolor{muted}{gray}{0.2039}
\colorlet{leanblue}{KMnavy}\colorlet{roadmapgray}{KMslate}
\frenchspacing\emergencystretch=3em\clubpenalty=10000\widowpenalty=10000\raggedbottom

\pretocmd{\section}{\Needspace{7\baselineskip}}{}{}\pretocmd{\subsection}{\Needspace{5\baselineskip}}{}{}
\allowdisplaybreaks\setstretch{1.055}\setlength{\parskip}{.3em}\setlength{\parindent}{1.35em}
\setlist[itemize]{topsep=.35em,itemsep=.15em,leftmargin=1.6em}\setlist[enumerate]{topsep=.35em,itemsep=.15em,leftmargin=1.8em}
\hypersetup{pdftitle={Projector-Resolved Seed Calculus III: Typed Transfer, Nonlinear Packets and Obstruction Theory},pdfauthor={Komorebi P.},colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent}

\lstset{basicstyle=\ttfamily\footnotesize,breaklines=true,frame=single,showstringspaces=false,columns=fullflexible,keepspaces=true}
\newtheorem{theorem}{Theorem}[section]
\theoremstyle{plain}
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\crefname{proposition}{proposition}{propositions}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\crefname{lemma}{lemma}{lemmas}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\crefname{corollary}{corollary}{corollaries}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}
\newtheorem{definition}[definition]{Definition}
\aliascntresetthe{definition}
\crefname{definition}{definition}{definitions}
\newaliascnt{example}{theorem}
\newtheorem{example}[example]{Example}
\aliascntresetthe{example}
\crefname{example}{example}{examples}
\newaliascnt{construction}{theorem}
\newtheorem{construction}[construction]{Construction}
\aliascntresetthe{construction}
\crefname{construction}{construction}{constructions}
\newaliascnt{standardfact}{theorem}
\newtheorem{standardfact}[standardfact]{Standard Fact}
\aliascntresetthe{standardfact}
\crefname{standardfact}{standard fact}{standard facts}
\theoremstyle{remark}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}
\crefname{remark}{remark}{remarks}
\newaliascnt{boundary}{theorem}
\newtheorem{boundary}[boundary]{Boundary}
\aliascntresetthe{boundary}
\crefname{boundary}{boundary}{boundaries}
\newaliascnt{roadmap}{theorem}
\newtheorem{roadmap}[roadmap]{Proposed extension}
\aliascntresetthe{roadmap}
\crefname{roadmap}{proposed extension}{proposed extensions}
\crefname{theorem}{theorem}{theorems}
\newcommand{\bbk}{\Bbbk}
\newcommand{\N}{\mathbb N}
\newcommand{\cA}{\mathcal A}
\newcommand{\cC}{\mathcal C}
\newcommand{\cE}{\mathcal E}
\newcommand{\cG}{\mathcal G}
\newcommand{\cH}{\mathcal H}
\newcommand{\cO}{\mathcal O}
\newcommand{\cP}{\mathcal P}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\cS}{\mathcal S}
\newcommand{\cT}{\mathcal T}
\newcommand{\cW}{\mathcal W}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Ob}{\operatorname{Ob}}
\newcommand{\Hol}{\operatorname{Hol}}
\newcommand{\Coord}{\operatorname{Coord}}
\newcommand{\ev}{\operatorname{ev}}
\newcommand{\src}{\operatorname{src}}
\newcommand{\tgt}{\operatorname{tgt}}
\newcommand{\Walk}{\operatorname{Walk}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\leanname}[1]{\nolinkurl{#1}}
\newcommand{\Acal}{\mathcal A}
\newcommand{\Ccal}{\mathcal C}
\newcommand{\Fcal}{\mathcal F}
\newcommand{\Hcal}{\mathcal H}
\newcommand{\Kcal}{\mathcal K}
\newcommand{\Lcal}{\mathcal L}
\newcommand{\Ocal}{\mathcal O}
\newcommand{\Pcal}{\mathcal P}
\newcommand{\Qcal}{\mathcal Q}
\newcommand{\Rcal}{\mathcal R}
\newcommand{\Scal}{\mathcal S}
\newcommand{\Tcal}{\mathcal T}
\newcommand{\Ucal}{\mathcal U}
\newcommand{\Vcal}{\mathcal V}
\newcommand{\Ker}{\operatorname{Ker}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\Cone}{\operatorname{Cone}}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\MC}{\operatorname{MC}}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Ad}{\operatorname{Ad}}

\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\newcommand{\statusleanthree}[1]{\par\smallskip\noindent\begin{minipage}{\linewidth}{\color{black}\textbf{Formal contract: Paper III v1.0.1.}}\par\begingroup\small\raggedright\leanname{#1}\par\endgroup\end{minipage}\par\smallskip}
\newcommand{\statusleanprior}[1]{\par\smallskip\noindent\begin{minipage}{\linewidth}{\color{black}\textbf{Inherited formal contract: Papers I--II.}}\par\begingroup\small\raggedright\leanname{#1}\par\endgroup\end{minipage}\par\smallskip}
\newcommand{\statusroadmap}[1]{\par\smallskip\noindent{\color{roadmapgray}\textbf{Outside the finite formal contract.}}\ #1\par\smallskip}

%
\makeatletter

\definecolor{accent}{gray}{0}
\definecolor{ink}{gray}{0}
\definecolor{muted}{gray}{0.2039}
\definecolor{light}{gray}{0.9529}
\providecommand{\KomorebiTitle}{Projector Resolved Seed Calculus III}
\providecommand{\KomorebiSubtitle}{Typed transfer, nonlinear packets, and obstruction theory}
\providecommand{\KomorebiSeries}{Paper III}
\providecommand{\KomorebiKind}{Modern Monograph}
\providecommand{\KomorebiEdition}{Release 1.0.0 / 20 October 2026}
\providecommand{\KomorebiShortTitle}{Paper III}
\providecommand{\KomorebiCoverTitle}{Projector Resolved\\Seed Calculus III}
\providecommand{\KomorebiTitleSize}{31}
\providecommand{\KomorebiTitleLeading}{36}
\providecommand{\KomorebiProfile}{monograph}
\providecommand{\KomorebiOrientation}{portrait}
\providecommand{\KomorebiCoverBlurb}{Typed operations, nonlinear coordinates, and correction maps give a common language for reconstruction, transport, and obstruction.}
\newcommand{\KomorebiSetup}{}
\newtcolorbox{readerroadmap}[1][]{monographpanel,title={A route through this section},#1}
\newtcolorbox{keyidea}[1][]{monographpanel,title={The central idea},#1}
\newtcolorbox{interpretation}[1][]{monographpanel,colback=black!2,title={How to read the result},#1}
\newtcolorbox{microexample}[1][]{monographpanel,title={A small example},#1}
\newtcolorbox{sectionrecap}[1][]{monographpanel,colback=white,title={What we have established},#1}
\newcommand{\KomorebiCover}{}
\newcommand{\KomorebiOpeningNote}[1]{\begin{readerroadmap}[title={How to use this volume}]#1\end{readerroadmap}\medskip}
\AtBeginDocument{\renewcommand{\setminus}{\mathbin{\backslash}}}

\newcommand{\Opening}[1]{\begingroup\par\medskip\noindent{\normalfont\bfseries #1\par}\medskip}
\newcommand{\ReadingPath}[1]{\par\endgroup\Needspace{4\baselineskip}\medskip{\normalfont\small\scshape\color{black}Where to continue\par}{\small #1\par}\Needspace{5\baselineskip}\medskip\pdfbookmark[2]{Overview}{w06:overview}}
\newenvironment{workednote}[1]{\begin{tcolorbox}[monographpanel,unbreakable,colback=light!55!white,title={#1}]}{\end{tcolorbox}}
\tikzset{dotbox/.style={fill=light,text=ink,minimum width=12mm,minimum height=8mm,inner sep=3pt},route/.style={-{Stealth[length=2mm]},accent,line width=0.85pt},tagline/.style={font=\sffamily\small,text=muted}}

\tcbset{monographpanel/.style={enhanced,breakable,sharp corners,boxrule=0pt,colback=white,colframe=white,coltext=black,coltitle=KMnavy,colbacktitle=white,borderline west={.6pt}{0pt}{KMrule},attach title to upper={.\enspace},fonttitle=\normalfont\scshape,left=6pt,right=0pt,top=0pt,bottom=0pt,before skip=6pt,after skip=6pt}}
\makeatother
\renewcommand{\KomorebiKind}{Modern Monograph}
\KomorebiSetup
%
\providecommand{\OO}{\mathcal O}
\providecommand{\FF}{\mathbb F}\providecommand{\QQ}{\mathbb Q}\providecommand{\ZZ}{\mathbb Z}\providecommand{\RR}{\mathbb R}
\providecommand{\Spec}{\operatorname{Spec}}\providecommand{\Supp}{\operatorname{Supp}}\providecommand{\Fitt}{\operatorname{Fitt}}
\providecommand{\Ann}{\operatorname{Ann}}\providecommand{\coker}{\operatorname{coker}}\providecommand{\im}{\operatorname{im}}
\providecommand{\rank}{\operatorname{rank}}\providecommand{\Tr}{\operatorname{Tr}}\providecommand{\id}{\operatorname{id}}
\providecommand{\whot}{\mathbin{\widehat\otimes}}\providecommand{\m}{\mathfrak m}\providecommand{\p}{\mathfrak p}

\providecommand{\CC}{\mathbb C}
\providecommand{\kk}{\mathbb k}
\renewcommand{\AA}{\mathcal A}
\providecommand{\BB}{\mathcal B}
\providecommand{\Hull}{\operatorname{Hull}}
\providecommand{\srank}{\operatorname{srank}}
\providecommand{\Span}{\operatorname{span}}
\providecommand{\End}{\operatorname{End}}
\providecommand{\diag}{\operatorname{diag}}
\providecommand{\Ker}{\operatorname{ker}}
\providecommand{\norm}[1]{\left\lVert#1\right\rVert}
\providecommand{\mat}[1]{\begin{pmatrix}#1\end{pmatrix}}

\providecommand{\Ob}{\operatorname{Ob}}
\providecommand{\supp}{\operatorname{supp}}
\providecommand{\src}{\operatorname{src}}\providecommand{\tgt}{\operatorname{tgt}}

\BeforeBeginEnvironment{theorem}{\par\Needspace{8\baselineskip}}
\BeforeBeginEnvironment{definition}{\par\Needspace{7\baselineskip}}

\title[Projector Resolved Seed Calculus III]{Projector Resolved Seed Calculus III: Typed transfer, nonlinear packets, and obstruction theory}
\author{Komorebi P.}
\date{}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother
\makeatletter
\@ifundefined{color@ink}{}{\colorlet{ink}{black}}%
\@ifundefined{color@Ink}{}{\colorlet{Ink}{black}}%
\@ifundefined{color@Text}{}{\colorlet{Text}{black}}%
\@ifundefined{color@accent}{}{\colorlet{accent}{black}}%
\@ifundefined{color@Accent}{}{\colorlet{Accent}{black}}%
\@ifundefined{color@Navy}{}{\colorlet{Navy}{black}}%
\@ifundefined{color@Muted}{}{\colorlet{Muted}{black}}%
\@ifundefined{color@muted}{}{\colorlet{muted}{black}}%
\@ifundefined{color@MutedInk}{}{\colorlet{MutedInk}{black}}%
\@ifundefined{color@bodyink}{}{\colorlet{bodyink}{black}}%
\@ifundefined{color@bodyInk}{}{\colorlet{bodyInk}{black}}%
\@ifundefined{color@RCInk}{}{\colorlet{RCInk}{black}}%
\@ifundefined{color@RCPlum}{}{\colorlet{RCPlum}{black}}%
\@ifundefined{color@RCMulberry}{}{\colorlet{RCMulberry}{black}}%
\@ifundefined{color@TextInk}{}{\colorlet{TextInk}{black}}%
\@ifundefined{color@DeepBlue}{}{\colorlet{DeepBlue}{black}}%
\@ifundefined{color@PaperInk}{}{\colorlet{PaperInk}{black}}%
\@ifundefined{color@inkblack}{}{\colorlet{inkblack}{black}}%
\@ifundefined{color@Blue}{}{\colorlet{Blue}{black}}%
\@ifundefined{color@Teal}{}{\colorlet{Teal}{black}}%
\@ifundefined{color@Primary}{}{\colorlet{Primary}{black}}%
\@ifundefined{color@inktext}{}{\colorlet{inktext}{black}}%
\@ifundefined{color@Dark}{}{\colorlet{Dark}{black}}%
\@ifundefined{color@heading}{}{\colorlet{heading}{black}}%
\@ifundefined{color@textink}{}{\colorlet{textink}{black}}%
\@ifundefined{color@Ocean}{}{\colorlet{Ocean}{black}}%
\@ifundefined{color@BookInk}{}{\colorlet{BookInk}{black}}%
\@ifundefined{color@ColorText}{}{\colorlet{ColorText}{black}}%

\ifdefined\tcbset
\tcbset{monographpanel/.style={enhanced,breakable,sharp corners,boxrule=0pt,colback=white,colframe=white,coltext=black,coltitle=KMnavy,colbacktitle=white,borderline west={.6pt}{0pt}{KMrule},attach title to upper={.\enspace},fonttitle=\normalfont\scshape,left=6pt,right=0pt,top=0pt,bottom=0pt,before skip=6pt,after skip=6pt}}
\fi

\ifdefined\hypersetup\hypersetup{hidelinks,colorlinks=false,linkcolor=black,citecolor=black,urlcolor=black}\fi

\makeatother

\KMbegin
\expandafter\def\csname KMF/06/correction_cokernel_plane.pdf\endcsname{1}%
\expandafter\def\csname KMP/06/correction_cokernel_plane.pdf\endcsname{1}
\expandafter\def\csname KMF/06/figures/correction_cokernel_plane.pdf\endcsname{1}%
\expandafter\def\csname KMP/06/figures/correction_cokernel_plane.pdf\endcsname{1}
\expandafter\def\csname KMF/06/figures/holonomy_obstruction_blocks.pdf\endcsname{2}%
\expandafter\def\csname KMP/06/figures/holonomy_obstruction_blocks.pdf\endcsname{2}
\expandafter\def\csname KMF/06/figures/packet_jet_worked_example.pdf\endcsname{3}%
\expandafter\def\csname KMP/06/figures/packet_jet_worked_example.pdf\endcsname{3}
\expandafter\def\csname KMF/06/figures/rotating_projector_transport.pdf\endcsname{4}%
\expandafter\def\csname KMP/06/figures/rotating_projector_transport.pdf\endcsname{4}
\expandafter\def\csname KMF/06/figures/transport_vs_connection.pdf\endcsname{5}%
\expandafter\def\csname KMP/06/figures/transport_vs_connection.pdf\endcsname{5}
\expandafter\def\csname KMF/06/figures/typed_edge_walks.pdf\endcsname{6}%
\expandafter\def\csname KMP/06/figures/typed_edge_walks.pdf\endcsname{6}
\expandafter\def\csname KMF/06/holonomy_obstruction_blocks.pdf\endcsname{2}%
\expandafter\def\csname KMP/06/holonomy_obstruction_blocks.pdf\endcsname{2}
\expandafter\def\csname KMF/06/packet_jet_worked_example.pdf\endcsname{3}%
\expandafter\def\csname KMP/06/packet_jet_worked_example.pdf\endcsname{3}
\expandafter\def\csname KMF/06/rotating_projector_transport.pdf\endcsname{4}%
\expandafter\def\csname KMP/06/rotating_projector_transport.pdf\endcsname{4}
\expandafter\def\csname KMF/06/transport_vs_connection.pdf\endcsname{5}%
\expandafter\def\csname KMP/06/transport_vs_connection.pdf\endcsname{5}
\expandafter\def\csname KMF/06/typed_edge_walks.pdf\endcsname{6}%
\expandafter\def\csname KMP/06/typed_edge_walks.pdf\endcsname{6}
\let\KMOriginalGraphics\includegraphics
\DeclareDocumentCommand{\KMchaptergraphic}{O{}m}{%
  \ifcsname KMF/06/#2\endcsname
    \typeout{KMF:06:\csname KMF/06/#2\endcsname}%
    \csname KMpacked/fig06-\csname KMF/06/#2\endcsname\endcsname{#1}%
  \else
    \PackageError{Volume}{Unknown graphic #2 in work 06}{Check the figure map.}%
  \fi
}

\KMflowpart\KMflexfloats
\hypertarget{work06}{}\label{work06}\pdfbookmark[1]{06. Projector Resolved Seed Calculus III — Typed transfer, nonlinear packets, and obstruction theory}{workmark06}

\hypersetup{pageanchor=true}

\maketitle
\pdfbookmark[2]{A first calculation}{w06:firstexample}
%
\Opening{What does a trip around a triangle measure?}
Use the real line at each of three vertices \(a,b,c\). Give each copy the single packet with projector \(I\), in the same coordinate. The canonical maps \(J\) all send \(x\) to \(x\). A connection lets us choose other invertible maps along the edges. Write the multiplier next to each arrow and use its reciprocal for the reverse trip.
\begin{center}
\begin{tikzpicture}
\foreach \i/\d/\descr in {0/6/Consistent routes,6.6/5/One changed edge}{
\begin{scope}[shift={(\i,0)}]
\node[dotbox] (a) at (0,0) {\(a\)};
\node[dotbox] (b) at (2.25,1.65) {\(b\)};
\node[dotbox] (c) at (4.5,0) {\(c\)};
\draw[route] (a)--node[above left] {\(2\)}(b);
\draw[route] (b)--node[above right] {\(3\)}(c);
\draw[route] (a)--node[above] {\(\d\)}(c);
\node[tagline] at (2.25,-.8) {\descr};
\end{scope}}
\end{tikzpicture}
\end{center}
On the left, starting with \(1\) gives \(6\) at \(c\) along either route. On the right, the route through \(b\) still gives \(6\), while the direct edge gives \(5\). The difference lives at \(c\). To compare with the starting value at \(a\), take the reverse direct edge.
\[
 \Delta_{c,b,a}(1)=3\cdot2-5=1,\qquad
 H_{c,b,a}(1)=\frac15\cdot3\cdot2=\frac65.
\]
\begin{keyidea}[title={Why the return edge matters}]
The defect maps from \(a\) to \(c\). The holonomy acts at \(a\). Taking the defect back to \(a\) gives \(1/5\), exactly the change \(6/5-1\) after one circuit.
\end{keyidea}
\subsection*{Rescale the coordinate at the far vertex}
Double the coordinate at \(c\) alone in the second triangle. The two arrivals become \(12\) and \(10\), so the displayed defect doubles. The return edge now multiplies by \(1/10\). The circuit still gives \(12/10=6/5\). A change of units cannot make those routes agree.
\ReadingPath{Theorem~\ref{w06:thm:J-cocycle} explains why canonical transport gives identical arrivals. Theorems~\ref{w06:thm:defect-holonomy} and~\ref{w06:thm:gauge-covariance} relate the chosen maps, their defect and the effect of a coordinate change.}
\KomorebiOpeningNote{Begin with typed edge words and exact coordinate transport. A chosen connection introduces defects, holonomy, and packet obstruction witnesses. Part II develops nonlinear packet jets, tree expansions, correction complexes, filtered lifting, elimination, and smooth transport.

In Part~I we develop the finite theory. In Part~II we study nonlinear
coordinates and analytic extensions. We also study
continuous packet jets on projector ranges, decorated composition,
and the support laws. We give direct proofs of the integral Taylor
remainder and the subsequent analytic and obstruction results.}
\begin{abstract}
Finite projector packets turn linear transfer into typed walks and arbitrary maps into exact coordinate representations. Canonical coordinate transport satisfies an exact cocycle law. A chosen connection can fail to compose, producing holonomy and packet obstruction witnesses. Nonlinear packet jets lead to higher composition, convergent rooted tree expansions, graded operations, and nonlinear refinement defects. A specified correction map produces a canonical cokernel obstruction. Relative exact sequences, mapping cones, Hilbert splitting, nonlinear correction, and filtered lifting describe how these obstructions behave. Exact elimination produces Schur formulas, and finite transport reduces gluing to fundamental cycle holonomy. For smooth orthogonal packet families, direct packet rotations converge in operator norm to canonical unitary transport. The finite formal contract and the broader ordinary proof development retain their separate scopes throughout.
\end{abstract}
We give worked examples in the \hyperlink{plate94}{\emph{Visual Supplement}}. The packet norm estimate distinguishes the actual range jet from its ambient extension. The support statements keep external packet profiles and intermediate composition witnesses explicitly typed.
\tableofcontents
\listoffigures
\par

%
\part{Finite typed transfer and transport}\label{w06:part:finite}
\noindent We use scalar coordinates to follow a transfer along a typed path. The \hyperlink{kmformal}{guide to the formal proofs} describes the finite results and the extensions to packet jets.

\section{The role of the finite theory}
\label{w06:sec:purpose}

Paper I fixed typed seeds, operator grammars, exact projector packets,
generated hulls, and reconstruction \cite{w06:paperI}.  Paper II added coherent
refinement coordinates, weighted transfer, arithmetic separation, and linear
defect identities \cite{w06:paperII}.  The present paper begins the next layer:
explicit edge words, optional connection data, and obstructions within
individual packets.

Canonical coordinate transport and a connection play different mathematical
roles. Canonical transport compares two exact descriptions of the
\emph{same} ambient object and is forced by analysis and synthesis. A
connection chooses transports that may carry extra modeling, discretization,
or gauge information. Canonical transport obeys a cocycle theorem. A
connection may fail to obey a cocycle, and that failure is meaningful data.
Keeping separate notation lets us distinguish the automatic coherence of
exact coordinates from the possible holonomy of a chosen connection.

\subsection{Matching packet types}
We first work with a common finite packet type. When the types vary, we specify the comparison at each junction.

than the named declaration in the released Paper III module.

\begin{boundary}[Changing types]
The endpoint types of consecutive edges must match. For a fixed packet type we can test this condition at every step of an induction on the length.
\end{boundary}

\section{Finite typed packet graphs}
\label{w06:sec:edge-operators}

\subsection{Orientation and matrix convention}

Let $V$ be a finite packet type, $E$ a finite edge type, and $R$ a semiring.
A directed multigraph is a pair of endpoint functions
\[
  \src,\tgt:E\longrightarrow V.
\]
Parallel edges remain distinct elements of $E$.  Rows are targets and columns
are sources.  Thus an edge $e:i\to j$ is represented by a matrix supported at
row $j$, column $i$.

\begin{definition}[Packet graph and scalar edge system]
\label{w06:def:edge-system}
For $a,b\in V$ and $r\in R$, define
\[
  \operatorname{packetMatrix}(a,b;r)_{yx}
  =
  \begin{cases}
  r,&y=b\text{ and }x=a,\\
  0,&\text{otherwise}.
  \end{cases}
\]
An edge system is a coefficient function $c:E\to R$.  Its elementary edge
operator and total transfer operator are
\[
  L_e=\operatorname{packetMatrix}(\src(e),\tgt(e);c(e)),
  \qquad
  T=\sum_{e\in E}L_e.
\]
\end{definition}

Words are written in execution order. In $L_fL_e$, the rightmost operator
$L_e$ acts first. For a written word $(e_1,\ldots,e_n)$, $e_1$ acts first
and the operator product is $L_{e_n}\cdots L_{e_1}$.

\begin{keyidea}[title={Reading the execution order}]
Read the edge list in the order of execution. The matrix product writes later
actions farther to the left. The target packet of one edge must equal the
source packet of the next before multiplication can contribute. Over a noncommutative
semiring, this order also fixes the order of the scalar coefficients.
\end{keyidea}

\begin{lemma}[Declared support]
\label{w06:lem:edge-support}
For every edge $e$, $(L_e)_{yx}=0$ unless
$y=\tgt(e)$ and $x=\src(e)$.
\end{lemma}

\begin{theorem}[Typed interface annihilation]
\label{w06:thm:edge-annihilation}
If $\tgt(e)\ne\src(f)$, then
\[
  L_fL_e=0.
\]
\end{theorem}

\begin{proof}
For a matrix entry $(y,x)$,
\[
  (L_fL_e)_{yx}=\sum_{z\in V}(L_f)_{yz}(L_e)_{zx}.
\]
A potentially nonzero summand would require simultaneously
$z=\src(f)$ and $z=\tgt(e)$, contrary to the hypothesis.
\end{proof}

\begin{theorem}[Collapse of a matched edge pair]
\label{w06:thm:edge-composable}
If $\tgt(e)=\src(f)$, then
\[
L_fL_e
=
\operatorname{packetMatrix}
\bigl(\src(e),\tgt(f);c(f)c(e)\bigr).
\]
Together with \cref{w06:thm:edge-annihilation}, this gives both cases for
the composition of two edge operators.
\end{theorem}

\begin{proof}
The matrix-product sum has exactly one potentially nonzero intermediate
index, namely $\tgt(e)=\src(f)$.  At that index the coefficients occur in
operator order as $c(f)c(e)$, and the outer source and target are
$\src(e)$ and $\tgt(f)$.
\end{proof}

\begin{boundary}[Current fiber scope]
Here each packet has one scalar coordinate.
For a family of modules $(X_i)_{i\in V}$, an intrinsic edge map would instead
have type $\ell_e:X_{\src(e)}\to X_{\tgt(e)}$, and its totalization on
$\bigoplus_iX_i$ would be
$\iota_{\tgt(e)}\ell_e\pi_{\src(e)}$.  The same support proof applies, but
this generalization with dependent fibers is not attributed to the released
Paper III modules for scalar edge systems.
\end{boundary}

\Cref{w06:fig:typed-edge-walks} summarizes the support convention and shows
how composable words differ from words with a broken interface. The next
section uses this distinction.

\begin{figure}[tbp]
\centering
\KMchaptergraphic[width=.96\linewidth]{typed_edge_walks.pdf}
\caption[Source and target packets]{Rows record target packets and columns record source packets.
This convention fixes execution order. Composable words collapse to endpoint
blocks, while one broken packet interface annihilates the entire operator
product.}
\label{w06:fig:typed-edge-walks}
\end{figure}

\section{Operator words and directed walks}
\label{w06:sec:words-walks}

\subsection{Typed words}

\begin{definition}[Composable word and execution operator]
\label{w06:def:word-op}
A finite word $w=(e_1,\ldots,e_n)$ is composable when
\[
  \tgt(e_r)=\src(e_{r+1})
  \qquad (1\le r<n).
\]
Set
\[
  L_w=L_{e_n}\cdots L_{e_1},
  \qquad L_{\varnothing}=I.
\]
This definition records the written order of execution even though matrix
composition is read right to left.
\end{definition}

\begin{theorem}[First broken interface]
\label{w06:thm:first-break}
If a word begins $(e,f,\ldots)$ and $\tgt(e)\ne\src(f)$, then its word
operator is zero.
\end{theorem}

\begin{theorem}[Noncomposable words vanish]
\label{w06:thm:nonwalk-vanish}
If $w$ is not composable, then $L_w=0$.
\end{theorem}

\begin{proof}
Choose the first broken adjacent pair.  The corresponding consecutive factor
is zero by \cref{w06:thm:edge-annihilation}, and associativity absorbs that zero
into the complete product. We can also argue by induction on word length.

\end{proof}

\subsection{The checked recursive expansion}

\begin{definition}[Recursive word expansion]
\label{w06:def:recursive-word-expansion}
Define
\[
  \cW_0=I,
  \qquad
  \cW_{n+1}=T\cW_n.
\]
\end{definition}

\begin{theorem}[Transfer power equals recursive word expansion]
\label{w06:thm:power-recursive-expansion}
For every $n\in\N$,
\[
  T^n=\cW_n.
\]
\end{theorem}

\begin{proof}
The zero case is the identity matrix.  If $T^n=\cW_n$, then the
left-successor power convention gives
$T^{n+1}=TT^n=T\cW_n=\cW_{n+1}$.
\end{proof}

\begin{remark}
We also define an explicit sum over tuples
$w:\operatorname{Fin}(n)\to E$ and a second sum in which noncomposable tuples
are replaced by zero.  It proves that the recursive matrix, the explicit tuple sum, and the sum
filtered by composability agree. We state the finite
enumeration claim directly checkable.
\end{remark}

\subsection{Exact expansion from words to walks}

For a nonempty composable word $w=(e_1,\ldots,e_n)$, define its reverse
coefficient product
\[
  c^\leftarrow(w)=c(e_n)c(e_{n-1})\cdots c(e_1).
\]
The reversal is essential over a noncommutative semiring.

\begin{lemma}[One word is one endpoint block]
\label{w06:lem:word-endpoint}
If $w=(e_1,\ldots,e_n)$ is nonempty and composable, then
\[
  L_w
  =
  \operatorname{packetMatrix}
  \bigl(\src(e_1),\tgt(e_n);c^\leftarrow(w)\bigr).
\]
\end{lemma}

\begin{proof}
Induct on $n$.  The case $n=1$ is the definition of $L_e$.  Suppose the
formula holds for the prefix $(e_1,\ldots,e_n)$ and append $f$.  Composability
gives $\tgt(e_n)=\src(f)$.  Multiplying the two packet matrices leaves one
intermediate index and changes the coefficient to
$c(f)c(e_n)\cdots c(e_1)$, with source $\src(e_1)$ and target $\tgt(f)$.
\end{proof}

Write $\Walk_n(i,j)$ for the finite set of composable edge tuples of length $n$
whose first source is $i$ and whose final target is $j$. For $n=0$, it has
one empty walk when $i=j$ and is empty otherwise. Assign the empty walk the
coefficient $1$.

\begin{interpretation}[title={The empty walk}]
The empty walk records doing nothing at a chosen packet. It contributes only
to a diagonal entry. Thus the convention for length zero matches the identity
matrix and lets the walk sum include every nonnegative power.
\end{interpretation}

\begin{theorem}[Finite operator expansion from words to walks]
\label{w06:thm:word-to-walk}
For every $n\in\N$,
\[
  \boxed{
  T^n
  =
  \sum_{w\in E^n}L_w
  =
  \sum_{w\in E^n}
  \begin{cases}
  L_w,&w\text{ composable},\\
  0,&w\text{ not composable}.
  \end{cases}
  }
\]
Parallel edges occur as distinct summands.
\end{theorem}

\begin{proof}
Induction and finite distributivity give
\[
\left(\sum_{e\in E}L_e\right)^n
=
\sum_{(e_1,\ldots,e_n)\in E^n}L_{e_n}\cdots L_{e_1}.
\]
Every noncomposable summand is zero by
\cref{w06:thm:nonwalk-vanish}, so inserting the composability filter does not
change the sum. Appending the last edge gives the successor sum, and the two comparison identities yield the formula.

\end{proof}

\begin{corollary}[Endpoint coefficient walk sum]
\label{w06:cor:word-to-walk-entry}
For all $n\in\N$ and $i,j\in V$,
\[
  \boxed{
  (T^n)_{ji}
  =
  \sum_{w\in\Walk_n(i,j)}c^\leftarrow(w).
  }
\]
\end{corollary}

\begin{proof}
Take the $(j,i)$ entry in \cref{w06:thm:word-to-walk}.  By
\cref{w06:lem:word-endpoint}, a surviving word contributes
$c^\leftarrow(w)$ exactly when its endpoints are $i$ and $j$, and contributes
zero otherwise.  At $n=0$, the identity matrix gives the unique empty
diagonal walk.
\end{proof}

\begin{corollary}[Reachability obstruction at fixed length]
\label{w06:cor:fixed-reachability}
If $\Walk_n(i,j)=\varnothing$, then $(T^n)_{ji}=0$.
\end{corollary}

\begin{proof}
This is immediate from the empty sum in the preceding corollary.
\end{proof}

\begin{corollary}[Orbit support obstruction]
\label{w06:cor:orbit-reachability}
Let $S\subseteq V$, and let $x\in R^V$ be supported on $S$.  If $j$ is not
reachable by a directed path from any vertex of $S$, then
\[
  (T^nx)_j=0\qquad\text{for every }n\in\N.
\]
Hence the orbit under $T$ of $x$ cannot generate a vector with a nonzero
coordinate at $j$.
\end{corollary}

\begin{proof}
Expand $(T^nx)_j=\sum_i(T^n)_{ji}x_i$.  Terms with $i\notin S$ vanish by
the support of $x$, and terms with $i\in S$ vanish by
\cref{w06:cor:fixed-reachability}.  The final claim follows because the
$j$-coordinate also vanishes on every finite linear combination of orbit
vectors.
\end{proof}

\section{Canonical exact coordinate transport}
\label{w06:sec:canonical-transport}

\subsection{The Paper III frame model}

Let every chart $a$ carry a linear frame equivalence
$F_a:M\xrightarrow{\sim}M$.  We define transport
from $a$ to $b$ by
\[
J_{b\leftarrow a}=F_b^{-1}F_a.
\]
This frame formula means \emph{synthesize in chart \(a\), then
analyze in chart \(b\)}.

\begin{theorem}[Exact frame transport is coherent]
\label{w06:thm:exact-frame-transport}
For every $a,b,c$,
\[
J_{a\leftarrow a}=\id,\qquad
J_{a\leftarrow b}J_{b\leftarrow a}=\id,\qquad
J_{c\leftarrow b}J_{b\leftarrow a}=J_{c\leftarrow a},
\]
and therefore
\[
J_{a\leftarrow c}J_{c\leftarrow b}J_{b\leftarrow a}=\id.
\]
\end{theorem}

\begin{proof}
We cancel adjacent $F_rF_r^{-1}$ factors, composing from right to left.

\end{proof}

\begin{theorem}[Every finite canonical path telescopes]
\label{w06:thm:exact-path-transport}
Let $p=(a_0,a_1,\ldots,a_n)$ be any finite vertex list and put
\[
J_p
=J_{a_n\leftarrow a_{n-1}}\cdots J_{a_1\leftarrow a_0},
\qquad
J_{(a_0)}=\id.
\]
Then
\[
J_p=J_{a_n\leftarrow a_0}.
\]
In particular, if $a_n=a_0$, then $J_p=\id$.
\end{theorem}

\begin{proof}
Induct on the list of successive vertices and apply the cocycle in
\cref{w06:thm:exact-frame-transport} at each step.  If the endpoint is the start,
the endpoint transport is the identity.
\end{proof}

\subsection{Exact packet coordinates}

The graph model above resolves a fixed scalar matrix.  Coordinate transport
is a separate construction.  Let $X$ be an $R$-module, and let
\[
\cP^a=(P^a_i)_{i\in I_a}
\]
be a finite complete family of pairwise orthogonal linear idempotents:
\[
P^a_iP^a_j=\delta_{ij}P^a_i,
\qquad
\sum_{i\in I_a}P^a_i=I_X.
\]
Define the exact packet coordinate module
\[
\Coord(\cP^a)
=
\left\{(x_i)_{i\in I_a}:P^a_ix_i=x_i\right\}.
\]
Its analysis and synthesis maps are
\[
\cA_a(x)=(P^a_ix)_i,
\qquad
\cS_a((x_i)_i)=\sum_ix_i.
\]
Completeness and orthogonality give
\[
\cS_a\cA_a=\id_X,
\qquad
\cA_a\cS_a=\id_{\Coord(\cP^a)}.
\]

\begin{keyidea}[title={What a packet coordinate contains}]
A packet coordinate is a whole vector fixed by its projector. Analysis splits
an ambient vector into these components, and synthesis adds them back. The
transport between exact systems keeps the ambient vector and changes its
packet presentation.
\end{keyidea}

\begin{definition}[Canonical exact coordinate transport]
\label{w06:def:canonical-J}
For two exact packet systems on the same ambient module, define
\[
  J^X_{b\leftarrow a}
  =
  \cA_b\cS_a:
  \Coord(\cP^a)\longrightarrow\Coord(\cP^b).
\]
The arrow points from the source coordinate system $a$ to the target
coordinate system $b$.
\end{definition}

\begin{theorem}[Identity, inverse, and cocycle for canonical transport]
\label{w06:thm:J-cocycle}
For any exact packet systems $a,b,c$ on $X$,
\[
J^X_{a\leftarrow a}=\id,
\qquad
\left(J^X_{b\leftarrow a}\right)^{-1}=J^X_{a\leftarrow b},
\qquad
J^X_{c\leftarrow b}J^X_{b\leftarrow a}=J^X_{c\leftarrow a}.
\]
\end{theorem}

\begin{proof}
Insert $\cS_b\cA_b=\id_X$:
\[
J^X_{c\leftarrow b}J^X_{b\leftarrow a}
=\cA_c\cS_b\cA_b\cS_a
=\cA_c\cS_a
=J^X_{c\leftarrow a}.
\]
The identity statement is $\cA_a\cS_a=\id$.  Setting $c=a$ in the cocycle
gives $J^X_{a\leftarrow b}J^X_{b\leftarrow a}=\id$; interchanging $a$ and $b$
gives the other composition, so the two transports are inverses.
\end{proof}

If $F:X\to Y$ is linear and $\cP^a,\cP^b$ are source packet systems while
$\cQ^r,\cQ^s$ are target packet systems, put
\[
\widehat F_{r\leftarrow a}
=
\cA^Y_rF\cS^X_a.
\]

\begin{theorem}[Canonical coordinate naturality]
\label{w06:thm:canonical-naturality}
The exact coordinate representation preserves typed composition and satisfies
\[
J^Y_{s\leftarrow r}\widehat F_{r\leftarrow a}
=
\widehat F_{s\leftarrow b}J^X_{b\leftarrow a}.
\]
\end{theorem}

\begin{proof}
Both sides reduce to $\cA^Y_sF\cS^X_a$ after inserting the appropriate
synthesis--analysis identity.  The composition law is the same calculation
with the middle ambient module inserted.
\end{proof}

\begin{corollary}[Canonical triangle holonomy is trivial]
\label{w06:cor:J-flat}
For every triple $a,b,c$,
\[
J^X_{a\leftarrow c}J^X_{c\leftarrow b}J^X_{b\leftarrow a}=\id.
\]
\end{corollary}

\begin{boundary}[Refinement is not reduction]
Although Paper II uses the name \emph{refineCoordinates}, $J$ is an
equivalence between two complete coordinate presentations.  It neither
truncates packets nor projects to a smaller state space.  Any lossy
restriction, interpolation, or learned identification is extra data and
cannot inherit \cref{w06:thm:J-cocycle} without proof.
\end{boundary}

%
\section{Choosing a connection}
\label{w06:sec:connection}

\subsection{The minimal normalization condition}

We require only normalization at each chart. All chart transports act on the same module $M$. Chart labels distinguish the routes.

\begin{definition}[Noncanonical connection normalized at each chart]
\label{w06:def:minimal-connection}
A minimal connection is a family
\[
\Gamma_{b\leftarrow a}\in\operatorname{Aut}_R(M)
\qquad(a,b\in B)
\]
with only
\[
\Gamma_{a\leftarrow a}=\id_M.
\]
Neither inversion on reversed edges nor the cocycle law is a field of the
structure.
\end{definition}

At a triple $(a,b,c)$, the cocycle condition is
\[
\Gamma_{c\leftarrow b}\Gamma_{b\leftarrow a}
=\Gamma_{c\leftarrow a}.
\]
Flatness means this equality holds for every triple.  The formal
multiplicative relative defect and triangle holonomy are
\[
D^\times_{c,b,a}
=
\bigl(\Gamma_{c\leftarrow b}\Gamma_{b\leftarrow a}\bigr)
\Gamma_{c\leftarrow a}^{-1},
\qquad
H_{c,b,a}
=
\Gamma_{a\leftarrow c}
\Gamma_{c\leftarrow b}
\Gamma_{b\leftarrow a}.
\]
The defect is based at the target $c$.  The holonomy is based at $a$.

\begin{theorem}[Checked flatness consequences]
\label{w06:thm:minimal-flatness}
Under the minimal normalization condition, flatness implies
\[
D^\times_{c,b,a}=\id_M,
\qquad
H_{c,b,a}=\id_M
\]
for every $a,b,c$.
\end{theorem}

\begin{proof}
Flatness replaces the two-edge route in $D^\times$ by the direct route,
which cancels its inverse.  For $H$, flatness first collapses $a\to b\to c$
to $a\to c$, then collapses $a\to c\to a$ to the normalized transport
$a\to a$.
\end{proof}

\begin{proposition}[The normalized connection admits nontrivial holonomy]
\label{w06:prop:twisted-loop}
There is a connection on three points over $\mathbb Q$ for which transport
$0\to1$ is multiplication by $2$, every other transport between distinct
endpoints is the identity, and
\[
H_{2,1,0}(1)=2.
\]
In particular $H_{2,1,0}\ne\id$.
\end{proposition}

\begin{boundary}[Why the minimal defect and loop are distinct]
Without reverse-edge inversion,
$\Gamma_{a\leftarrow c}$ need not equal
$\Gamma_{c\leftarrow a}^{-1}$.  Therefore the multiplicative relative defect
$D^\times_{c,b,a}$ and triangle holonomy $H_{c,b,a}$ are different
comparisons.  We prove that global flatness trivializes both;
it does not identify them for an arbitrary connection.
\end{boundary}

\begin{figure}[H]
\centering
\KMchaptergraphic[width=.96\linewidth]{transport_vs_connection.pdf}
\caption[Coordinate transport and connection transport]{Exact coordinate transport and connection transport are distinct.
The canonical loop telescopes to the identity.  A chosen connection may
carry nontrivial holonomy, which transforms by conjugation under gauge.}
\label{w06:fig:transport-connection}
\end{figure}

\Cref{w06:fig:transport-connection} records this separation visually: the exact
coordinate route telescopes, whereas the chosen connection route may carry a
nonidentity loop.

\begin{keyidea}[title={Coordinate transport and connection choice}]
Canonical transport compares exact coordinate descriptions of the same
object.  Its loops telescope.  A connection supplies a separate family of
comparison maps, so its loops can carry information about that choice.
The distinction keeps coordinate identities separate from connection
assumptions.
\end{keyidea}

\subsection{Reversible pair transports}

Let $R$ be a commutative ring, let $B$ be a type of charts or refinement
states, and let each $C_a$ be an $R$-module.  The chart type is not assumed
finite.  The following definition is deliberately not derived from analysis
and synthesis.

\begin{definition}[Normalized reversible connection]
\label{w06:def:connection}
A normalized reversible connection is a family of linear equivalences
\[
\Gamma_{b\leftarrow a}:C_a\xrightarrow{\;\sim\;}C_b
\qquad(a,b\in B)
\]
such that
\[
\Gamma_{a\leftarrow a}=\id,
\qquad
\Gamma_{a\leftarrow b}=\Gamma_{b\leftarrow a}^{-1}.
\]
No cocycle equation is included in the structure.
\end{definition}

This adds heterogeneous fibers and inversion on reversed edges to the
homogeneous minimal connection.  The connection is still a separate choice
of maps, rather than a definition of canonical coordinate transport.

\begin{definition}[Calibration and flatness]
\label{w06:def:calibration-flatness}
When the $C_a$ are exact packet coordinates of one ambient module, the
connection is \emph{canonically calibrated} if
\[
\Gamma_{b\leftarrow a}=J_{b\leftarrow a}
\quad\text{for every }a,b.
\]
It is \emph{flat} if
\[
\Gamma_{c\leftarrow b}\Gamma_{b\leftarrow a}
=
\Gamma_{c\leftarrow a}
\quad\text{for every }a,b,c.
\]
The canonical connection is flat.  A general flat connection is proved in
\cref{w06:thm:flat-gauge-canonical} to be related to it by a gauge change.
\end{definition}

The words \emph{calibrated} and \emph{flat} have only the algebraic meanings
displayed above.

\begin{remark}[A connection on a chart graph]
One may specify $\Gamma_e$ only on the oriented edges of a chart graph,
together with inverse maps on reversed edges.  Path transport and loop
holonomy below still make sense.  A direct cocycle defect for $(a,b,c)$,
however, requires a declared direct transport from $a$ to $c$.  The pairwise
construction in \cref{w06:def:connection} keeps this comparison total.
\end{remark}

\subsection{Cocycle defect and triangle holonomy}

The commutative ring hypothesis makes subtraction of linear maps available
from this point through \cref{w06:sec:obstruction-packets}.

\begin{definition}[Cocycle defect]
\label{w06:def:cocycle-defect}
For $a,b,c\in B$, define the additive cocycle defect
\[
\Delta_{c,b,a}
=
\Gamma_{c\leftarrow b}\Gamma_{b\leftarrow a}
-\Gamma_{c\leftarrow a}
\in\Hom_R(C_a,C_c).
\]
\end{definition}

We order the subscripts by target, intermediate object and source.

\begin{definition}[Triangle holonomy]
\label{w06:def:triangle-holonomy}
The triangle holonomy based at $a$ is
\[
H_{c,b,a}
=
\Gamma_{a\leftarrow c}
\Gamma_{c\leftarrow b}
\Gamma_{b\leftarrow a}
\in\operatorname{Aut}_R(C_a).
\]
It traverses $a\to b\to c\to a$.
\end{definition}

Holonomy is attached to the chosen connection $\Gamma$, never to an
unspecified coordinate change.

\begin{theorem}[Identity between defect and holonomy]
\label{w06:thm:defect-holonomy}
For every triple $(a,b,c)$,
\[
\boxed{
H_{c,b,a}-\id_{C_a}
=
\Gamma_{a\leftarrow c}\Delta_{c,b,a}.
}
\]
Consequently,
\[
\Delta_{c,b,a}=0
\quad\Longleftrightarrow\quad
H_{c,b,a}=\id_{C_a}.
\]
\end{theorem}

\begin{proof}
Using reversibility,
\[
\begin{aligned}
\Gamma_{a\leftarrow c}\Delta_{c,b,a}
&=
\Gamma_{a\leftarrow c}
\Gamma_{c\leftarrow b}
\Gamma_{b\leftarrow a}
-
\Gamma_{a\leftarrow c}\Gamma_{c\leftarrow a}\\
&=H_{c,b,a}-\id_{C_a}.
\end{aligned}
\]
Left composition by the equivalence $\Gamma_{a\leftarrow c}$ is injective,
which gives the equivalence of the two vanishing statements.
\end{proof}

\begin{corollary}[Canonical transport has zero connection defect]
\label{w06:cor:canonical-zero-defect}
If $\Gamma_{b\leftarrow a}=J_{b\leftarrow a}$, then
\[
\Delta_{c,b,a}=0,
\qquad
H_{c,b,a}=\id
\]
for all triples.
\end{corollary}

\begin{proof}
The defect vanishes by the canonical cocycle in
\cref{w06:thm:J-cocycle}; apply \cref{w06:thm:defect-holonomy}.
\end{proof}

\subsection{Paths and endpoint independence}

\begin{definition}[Connection transport along a path]
\label{w06:def:path-transport}
For a vertex sequence
$p=(a_0,a_1,\ldots,a_n)$, define
\[
\Gamma_p
=
\Gamma_{a_n\leftarrow a_{n-1}}\cdots
\Gamma_{a_1\leftarrow a_0},
\qquad
\Gamma_{(a_0)}=\id_{C_{a_0}}.
\]
If $a_n=a_0$, then $\Gamma_p$ is the holonomy of the loop $p$.
\end{definition}

Products follow path order: the first traversed edge acts on the right.

\begin{proposition}[Flat pair transport collapses to endpoints]
\label{w06:prop:flat-endpoints}
If $\Gamma$ is flat, then every path satisfies
\[
\Gamma_p=\Gamma_{a_n\leftarrow a_0}.
\]
In particular, every loop has identity holonomy.
\end{proposition}

\begin{proof}
Induct on the path length.  Appending $a_{n+1}$ left-multiplies the
inductive expression by $\Gamma_{a_{n+1}\leftarrow a_n}$, and flatness
replaces the two factors by
$\Gamma_{a_{n+1}\leftarrow a_0}$.  For a loop, normalization gives
$\Gamma_{a_0\leftarrow a_0}=\id$.
\end{proof}

\begin{remark}
The converse \emph{trivial holonomy implies flatness} depends on which loops
may occur for a connection on a chart graph. For a complete family of pair transports,
triviality of every triangle holonomy is equivalent to flatness by
\cref{w06:thm:defect-holonomy}.  No theorem about topological simple connectivity is
being invoked.
\end{remark}

\section{Gauge covariance and comparison with canonical transport}
\label{w06:sec:gauge}

\begin{definition}[Gauge change]
\label{w06:def:gauge-change}
A gauge is a family of automorphisms $G_a\in\operatorname{Aut}_R(C_a)$.
It acts on a connection by
\[
\Gamma^G_{b\leftarrow a}
=
G_b\Gamma_{b\leftarrow a}G_a^{-1}.
\]
\end{definition}

A gauge changes coordinate representatives at each chart.  The chart graph
stays the same.

\begin{theorem}[Gauge covariance]
\label{w06:thm:gauge-covariance}
The defect and triangle holonomy transform as
\[
\Delta^G_{c,b,a}
=G_c\Delta_{c,b,a}G_a^{-1},
\qquad
H^G_{c,b,a}
=G_aH_{c,b,a}G_a^{-1}.
\]
Thus flatness and triviality of triangle holonomy are gauge invariant.
\end{theorem}

\begin{proof}
Substitute the definition of $\Gamma^G$.  Adjacent factors
$G_b^{-1}G_b$ and $G_c^{-1}G_c$ cancel.  In the defect, both the composite
and direct terms acquire the same outer factors $G_c$ and $G_a^{-1}$.  In
the loop, all inner factors cancel and only conjugation at the base remains.
\end{proof}

\begin{theorem}[Flat connections are gauges of the canonical pair transport]
\label{w06:thm:flat-gauge-canonical}
Suppose the $C_a$ are exact packet coordinate modules for one ambient module,
so the canonical $J_{b\leftarrow a}$ is available.  If $\Gamma$ is a flat
normalized reversible pair connection, choose $o\in B$ and set
\[
G_a=\Gamma_{a\leftarrow o}J_{o\leftarrow a}.
\]
Then every pair transport satisfies
\[
\boxed{
\Gamma_{b\leftarrow a}
=G_bJ_{b\leftarrow a}G_a^{-1}.
}
\]
\end{theorem}

\begin{proof}
Reversibility gives
$G_a^{-1}=J_{a\leftarrow o}\Gamma_{o\leftarrow a}$.  Therefore
\[
\begin{aligned}
G_bJ_{b\leftarrow a}G_a^{-1}
&=
\Gamma_{b\leftarrow o}
J_{o\leftarrow b}J_{b\leftarrow a}
J_{a\leftarrow o}
\Gamma_{o\leftarrow a}\\
&=
\Gamma_{b\leftarrow o}\Gamma_{o\leftarrow a}\\
&=
\Gamma_{b\leftarrow a}.
\end{aligned}
\]
The first reduction uses the canonical cocycle twice; the second uses
flatness of $\Gamma$.
\end{proof}

\begin{boundary}[Flat does not mean calibrated]
The theorem produces a gauge relating $\Gamma$ to $J$.  It does not prove
$\Gamma=J$ before that gauge is chosen.  Conversely, nontrivial triangle
holonomy cannot be removed by a gauge, because conjugation cannot turn a
nonidentity automorphism into the identity.
\end{boundary}

\section{Obstruction packets: local certificates and holonomy blocks}
\label{w06:sec:obstruction-packets}

\subsection{A general reconstruction certificate}

Let $\mathsf{Candidate}$, $\mathsf{Packet}$, and $\mathsf{Residual}$ be
arbitrary types, with a distinguished
$0\in\mathsf{Residual}$, and let
\[
r:\mathsf{Candidate}\longrightarrow
\mathsf{Packet}\longrightarrow\mathsf{Residual}
\]
be a residual function.

\begin{definition}[Solution and obstruction packet for a candidate]
\label{w06:def:generic-obstruction}
A candidate $x$ is a solution when
\[
\operatorname{IsSolution}_r(x)
\quad\Longleftrightarrow\quad
\forall p,\ r(x,p)=0.
\]
An obstruction packet for $x$ is a pair consisting of a named packet $p$
and a certificate $r(x,p)\ne0$.
\end{definition}

\begin{theorem}[Exact logical force of a local obstruction]
\label{w06:thm:generic-obstruction}
Every obstruction packet for $x$ proves that $x$ is not a solution, and
\[
\neg\operatorname{IsSolution}_r(x)
\quad\Longleftrightarrow\quad
\text{there exists an obstruction packet for }x.
\]
The reverse implication from failure to a packet witness is classical and
does not require the packet type to be finite.
\end{theorem}

\begin{proof}
A purported solution would make the residual vanish at the certified packet,
contradicting its nonzero field.  Conversely, if no packet carries a nonzero
residual, then every residual is zero and the candidate satisfies the
definition of solution.
\end{proof}

\begin{interpretation}[title={What one obstruction certifies}]
The certificate answers one question: does this specified candidate satisfy
every declared packet condition?  One nonzero residual settles that question
for this candidate.  A statement that no candidate can solve the problem
would require an obstruction for every candidate.
\end{interpretation}

\begin{boundary}[Candidate-specific means candidate-specific]
The theorem rules out the named $x$.  It neither constructs a solution nor
shows that every candidate is obstructed.  It provides no minimality,
stability, computability, or classification theorem for the packet witness.
\end{boundary}

\subsection{Specialization to holonomy blocks}

For a reversible connection, specialize the generic residual at a fixed
triangle by taking a packet label to be a pair $(\mu,\nu)$ and the residual
to be the corresponding block of $H-\id$.  A nonzero block, together with its
label and a proof of nonvanishing, gives an obstruction packet certificate
in the sense of \cref{w06:def:generic-obstruction}.  The reconstruction theorem
below supplies the further step: vanishing of all these local residuals is
equivalent to the cocycle equation at that triangle.

Fix a triangle $(a,b,c)$ and resolve the base fiber $C_a$ by a finite complete
family of idempotents $(\Pi^a_\mu)_{\mu\in I_a}$.  Orthogonality may also hold,
as it does for the exact range coordinate projectors below, but the
reconstruction theorem does not require it.  In exact range coordinates,
$\Pi^a_\mu$ is simply the projector that retains component $\mu$ and zeros
the other components.

\begin{definition}[Holonomy obstruction and packet residuals]
\label{w06:def:obstruction-packet}
Define
\[
\Ob_{c,b,a}=H_{c,b,a}-\id_{C_a},
\qquad
\Ob^{\mu\nu}_{c,b,a}
=
\Pi^a_\mu\Ob_{c,b,a}\Pi^a_\nu.
\]
The map $\Ob^{\mu\nu}_{c,b,a}$ is the obstruction block, or packet residual,
from input packet $\nu$ to output packet $\mu$.  If it is nonzero, then
$(\mu,\nu)$ and that nonvanishing proof form an obstruction packet
certificate.  Diagonal blocks detect holonomy within one packet.  Off-diagonal
blocks detect packet mixing induced by holonomy.
\end{definition}

The certificate records a specified holonomy defect, the label of an input
and output packet, and a proof that the corresponding block is nonzero.

\begin{theorem}[Exact reconstruction and detection by obstruction blocks]
\label{w06:thm:obstruction-detection}
The total obstruction has the exact finite resolution
\[
\boxed{
\Ob_{c,b,a}
=
\sum_{\mu,\nu\in I_a}
\Ob^{\mu\nu}_{c,b,a}.
}
\]
Moreover, the following are equivalent:
\begin{enumerate}[label=(\roman*)]
\item $\Delta_{c,b,a}=0$;
\item $H_{c,b,a}=\id$;
\item $\Ob_{c,b,a}=0$;
\item $\Ob^{\mu\nu}_{c,b,a}=0$ for every $\mu,\nu$.
\end{enumerate}
\end{theorem}

\begin{proof}
Insert completeness on both sides:
\[
\Ob
=
\left(\sum_\mu\Pi^a_\mu\right)
\Ob
\left(\sum_\nu\Pi^a_\nu\right)
=
\sum_{\mu,\nu}\Pi^a_\mu\Ob\Pi^a_\nu.
\]
Thus (iv) implies (iii), and (iii) implies (iv) by composition with the
projectors.  Conditions (ii) and (iii) are equivalent by the definition of
$\Ob$ and additive cancellation.
Conditions (i) and (ii) are equivalent by
\cref{w06:thm:defect-holonomy}.
\end{proof}

\begin{keyidea}[title={Why both packet indices matter}]
For the declared finite complete resolution, reconstruction uses both
packet indices.  Inspecting only diagonal blocks can miss transport from one
packet to another.  The full family records that mixing and reconstructs the
total obstruction exactly.
\end{keyidea}

\Cref{w06:fig:holonomy-obstruction-blocks} depicts the finite block resolution
on both sides of the obstruction and the off-diagonal blocks that witness
packet mixing.

\begin{figure}[H]
\centering
\KMchaptergraphic[width=.96\linewidth]{holonomy_obstruction_blocks.pdf}
\caption[Reconstruction of the total holonomy]{A finite complete packet resolution reconstructs the total holonomy
obstruction from blocks indexed by input and output packets.  A nonzero
off-diagonal block is an exact witness of packet mixing.}
\label{w06:fig:holonomy-obstruction-blocks}
\end{figure}

\begin{corollary}[Witness supported in one packet]
\label{w06:cor:packet-witness}
If $\Ob^{\mu\nu}_{c,b,a}\ne0$, then there is a vector $x$ supported in packet
$\nu$ such that
\[
\Pi^a_\mu\Ob_{c,b,a}x\ne0.
\]
Such an $x$ is an exact finite witness of nonflatness.
\end{corollary}

\begin{proof}
Classically choose $y$ on which the nonzero linear map
$\Pi^a_\mu\Ob\Pi^a_\nu$ is nonzero and set $x=\Pi^a_\nu y$.
Idempotence gives $\Pi^a_\nu x=x$, and the required output is the chosen
nonzero value.
\end{proof}

\subsection{Gauge behavior of packet blocks}

Vanishing or nonvanishing of the total triangle obstruction is gauge invariant
by \cref{w06:thm:gauge-covariance}, but a fixed packet pattern need not be.  A
general $G_a$ can mix the projectors $\Pi^a_\mu$.

\begin{proposition}[Gauge covariance when packet projectors are preserved]
\label{w06:prop:packet-gauge}
If $G_a\Pi^a_\mu=\Pi^a_\mu G_a$ for every $\mu$, then
\[
\left(\Ob^G\right)^{\mu\nu}
=
G_a\Ob^{\mu\nu}G_a^{-1}.
\]
Consequently the zero/nonzero status of each obstruction block is preserved
by gauges that preserve the packet projectors.
\end{proposition}

\begin{proof}
Use $\Ob^G=G_a\Ob G_a^{-1}$ and commute $G_a$ and $G_a^{-1}$ through the
two packet projectors.  Composition by an equivalence is injective in both
directions.
\end{proof}

\begin{boundary}[Packet patterns are not absolute]
Without the commutation hypothesis in \cref{w06:prop:packet-gauge}, only the
vanishing of the total obstruction is gauge invariant.  The location of
individual nonzero blocks may change under a gauge that mixes packets.
\end{boundary}

\section{Products supported in packets and holonomy walks}
\label{w06:sec:holonomy-walks}

The passage from words to walks also applies to products of different matrices.
Let $V$
be one finite packet type, let $R$ be a semiring, and let
$B_1,\ldots,B_m\in R^{V\times V}$ be a finite sequence of possibly different
packet matrices.  Rows are targets and columns are sources as before.

\begin{proposition}[Packet path expansion for different matrices]
\label{w06:prop:heterogeneous-path}
For $i,j\in V$ and $m\geq1$, set $i_0=i$ and $i_m=j$.  Then
\[
\boxed{
(B_m\cdots B_1)_{ji}
=
\sum_{(i_1,\ldots,i_{m-1})\in V^{m-1}}
  B_m[i_m,i_{m-1}]\cdots B_1[i_1,i_0].
}
\]
When $m=1$, the sum is over the unique empty tuple and its summand is
$B_1[j,i]$.
For $m=0$, the product is the identity and the entry is the Kronecker delta
$\delta_{ji}$.  If every $B_r[q,p]$ vanishes outside a declared relation
$\mathcal R_r(p,q)$, then the endpoint entry is zero whenever there is no
packet path compatible with the successive relations.
\end{proposition}

\begin{proof}
Expand each matrix product entry and distribute the finite sums.  Induction on
the factor list yields the displayed path sum, with the empty list evaluated
as the identity matrix.  If no supported intermediate packet exists, every
summand contains an entry that is zero by its declared support relation.
\end{proof}

\begin{boundary}[Changing packet types along a chain]
We allow different packet

types at the successive stages of two- and three-factor products.  The
arbitrary-length theorem above permits different factors but uses one common
finite packet type $V$. A generalization to arbitrary lengths with changing modules and packet types would require a comparison at every junction.

\end{boundary}

\begin{remark}[Checked specialization]
When every $B_r$ is one repeated endomorphism $T$, the recursive
specialization to packet powers is inherited from Paper I.
\end{remark}

For a loop represented on one common finite scalar packet coordinate type,
the proposition resolves its successive transport matrices into packet
walks.  If $R$ is a ring, as in the theory of reversible connections, then
$(H-I)_{ji}=H_{ji}-\delta_{ji}$.  In particular, off-diagonal entries are
unchanged.  Thus a nonzero off-diagonal holonomy obstruction in this model
with a common index type requires a transport word along the closed chart
loop whose packet path runs from its input packet to its output packet.  This
conclusion requires declared block supports for the connection matrices.
An arbitrary connection need not respect the transfer graph from
\cref{w06:sec:edge-operators}.

\section{A minimal exact example}
\label{w06:sec:example}

\begin{example}[A scalar triangle]
Let $B=\{0,1,2\}$ and $C_0=C_1=C_2=\bbk$ for a field $\bbk$.  Choose
$u,v,w\in\bbk^\times$ and set
\[
\Gamma_{1\leftarrow0}(x)=ux,\qquad
\Gamma_{2\leftarrow1}(x)=vx,\qquad
\Gamma_{2\leftarrow0}(x)=wx,
\]
with reverse transports given by inverse scalars.  Then
\[
\Delta_{2,1,0}(x)=(vu-w)x,
\]
and the triangle holonomy based at $0$ is
\[
H_{2,1,0}(x)=w^{-1}vux.
\]
Therefore
\[
H_{2,1,0}-\id
=w^{-1}\Delta_{2,1,0}.
\]
The connection is flat on this triangle exactly when $vu=w$.  If the three
coordinate systems are literally the same and canonical transport is used,
then $u=v=w=1$ and the obstruction vanishes.  Choosing arbitrary nonzero
$u,v,w$ is a connection choice, not a consequence of changing exact packet
coordinates.
\end{example}

\begin{example}[A transfer walk with two steps]
Let a packet graph have edges $e:0\to1$ and $f:1\to2$, with no other edges.
Then
\[
T=L_e+L_f,\qquad
(T^2)_{20}=c(f)c(e).
\]
The products $L_eL_e$, $L_eL_f$, and $L_fL_f$ vanish by typed mismatch.
Only $L_fL_e$, corresponding to the walk $0\to1\to2$, contributes to the
$(2,0)$ entry.  This example also fixes the noncommutative coefficient order.
\end{example}

\section{Canonical coordinates for arbitrary maps}
\label{w06:sec:arbitrary-maps}

The analysis and synthesis identities are identities of functions, not only
of linear maps.  Consequently exact coordinate change does not become
curved merely because the represented operation is nonlinear.

\begin{proposition}[Exact naturality for arbitrary functions]
\label{w06:prop:set-naturality}
Let $\cA^X_a:X\xrightarrow{\sim}X_a$ and
$\cA^X_b:X\xrightarrow{\sim}X_b$ be exact coordinate equivalences for $X$,
with inverses $\cS^X_a$ and $\cS^X_b$.  Likewise, let
$\cA^Y_r:Y\xrightarrow{\sim}Y_r$ and
$\cA^Y_s:Y\xrightarrow{\sim}Y_s$ be exact coordinate equivalences for $Y$,
with inverses $\cS^Y_r$ and $\cS^Y_s$.  Let $F:X\to Y$ be any function, with
no linearity or differentiability hypothesis.  Set
\[
J^X_{b\leftarrow a}=\cA^X_b\circ\cS^X_a,
\qquad
J^Y_{s\leftarrow r}=\cA^Y_s\circ\cS^Y_r,
\]
and define
\[
\widehat F_{r\leftarrow a}
=
\cA^Y_r\circ F\circ\cS^X_a.
\]
Then
\[
J^Y_{s\leftarrow r}\circ\widehat F_{r\leftarrow a}
=
\widehat F_{s\leftarrow b}\circ J^X_{b\leftarrow a}.
\]
If $\cA^Z_t:Z\xrightarrow{\sim}Z_t$ is another exact coordinate equivalence
and $G:Y\to Z$ is any function, then exact coordinate representation also
preserves composition:
\[
\widehat{G\circ F}_{t\leftarrow a}
=
\widehat G_{t\leftarrow r}\circ\widehat F_{r\leftarrow a}.
\]
\end{proposition}

\begin{proof}
Both sides of the naturality equation reduce to
$\cA^Y_s\circ F\circ\cS^X_a$ using
$\cS\circ\cA=\id$ in $X$ and $Y$.  For composition, the middle
$\cS^Y\circ\cA^Y$ cancels in the same way.
\end{proof}

\begin{boundary}[Where nonlinear defects can enter]
A nonlinear \emph{coordinate} defect cannot be blamed on the exact canonical
$J$ of \cref{w06:def:canonical-J}; \cref{w06:prop:set-naturality} makes that defect
identically zero.  Nonzero defects require extra structure such as a
noncanonical connection, truncation, approximation, restricted domains, or
failure of an operation to respect a declared packet model.
\end{boundary}

\par
\section{Locality for nonlinear operation trees}
\label{w06:sec:operation-trees}

\subsection{Unary and binary trees}

\begin{definition}[Finite grammar for operation trees]
\label{w06:def:compiled-operation-tree}
For types of input labels $I$, constants $K$, unary symbols $U$, and binary
symbols $B$, the grammar has four constructors:
\[
\begin{aligned}
t ::={}&\operatorname{input}(i)
\mid\operatorname{constant}(k)
\mid\operatorname{unary}(u,t)\\
&\mid\operatorname{binary}(b,t_1,t_2).
\end{aligned}
\]
Given an arbitrary value type $Y$, evaluation takes completely explicit maps
\[
I\to Y,\qquad K\to Y,\qquad U\to Y\to Y,\qquad
B\to Y\to Y\to Y.
\]
No algebraic, continuity, or differentiability law is imposed on these
semantics.
\end{definition}

When $I$ has decidable equality, let $\operatorname{inputs}(t)$ be the finite
set of input labels actually occurring in $t$.

\begin{theorem}[Input locality for operation trees]
\label{w06:thm:tree-locality}
Let $\eta_1,\eta_2:I\to Y$ be two input environments.  If
\[
\eta_1(i)=\eta_2(i)
\qquad\text{for every }i\in\operatorname{inputs}(t),
\]
then the two evaluations of $t$ are equal under the same constant, unary, and
binary semantics.  In particular, if
$\operatorname{inputs}(t)=\varnothing$, evaluation is independent of the
input environment.
\end{theorem}

\begin{proof}
Structural induction on $t$.  The input case is the agreement hypothesis;
the constant case is reflexive; the unary case applies the induction
hypothesis to its child; and the binary case applies it independently to the
left and right subtrees, whose input sets form a union.
\end{proof}

\begin{boundary}[Exact force of locality]
The theorem says evaluation reads only syntactically named inputs.  It does
not prove that the operations are linear or nonlinear in any analytic sense,
that the tree is stable, that two different trees are equivalent, or that a
solution to a tree equation exists.
\end{boundary}

\subsection{Allowing the types to vary}

\begin{definition}[Finitary colored operation signature]
\label{w06:def:signature}
A finitary colored signature consists of:
\begin{itemize}
\item a finite type $V$ of colors;
\item a type $\Sigma$ of operation symbols;
\item an arity $r(\sigma)\in\N$ for every $\sigma\in\Sigma$;
\item input colors
$\operatorname{in}_\sigma:\operatorname{Fin}(r(\sigma))\to V$;
\item an output color $\operatorname{out}(\sigma)\in V$.
\end{itemize}
A realization assigns a space $X_v$ to each color and a map
\[
\Phi_\sigma:
\prod_{q\in\operatorname{Fin}(r(\sigma))}X_{\operatorname{in}_\sigma(q)}
\longrightarrow X_{\operatorname{out}(\sigma)}.
\]
\end{definition}

\begin{definition}[Typed operation tree and evaluation]
\label{w06:def:operation-tree}
A typed operation tree is recursively either a leaf of declared color or a
node labeled by $\sigma$, with one correctly colored child for each input
slot of $\sigma$.  Evaluation is recursive:
\[
\ev(\operatorname{node}(\sigma;t_1,\ldots,t_{r(\sigma)}))
=
\Phi_\sigma(\ev(t_1),\ldots,\ev(t_{r(\sigma)})).
\]
\end{definition}

\subsection{Packet labelings and the multilinear first target}

Suppose every $X_v$ has a finite complete packet family
$(P^v_i)_{i\in I_v}$.  A packet labeling assigns an admissible packet index
to each edge or node of a typed tree.  For multilinear $\Phi_\sigma$, inserting
\[
\id_{X_v}=\sum_{i\in I_v}P^v_i
\]
at every input and output yields a finite sum over trees with packet labels.
This is the branching analogue of inserting intermediate projectors in
\cref{w06:prop:heterogeneous-path}.

\begin{roadmap}[Finite multilinear tree expansion]
\label{w06:roadmap:multilinear-tree}
The first milestone for the nonlinear module is an exact theorem saying that the
evaluation of a finite tree of multilinear nodes equals the finite sum of its
packet-resolved labeled evaluations.  Required proof obligations include:
\begin{enumerate}[label=(\alph*)]
\item a dependent well-typed tree syntax;
\item finite packet-label types at every color;
\item an explicit convention for nullary and unary nodes;
\item multilinearity in every input slot;
\item preservation of input-slot order without assuming commutativity of
operations.
\end{enumerate}
\end{roadmap}

\subsection{Connection defects at nonlinear nodes}

For coordinate models of the source and target colors, an additive target
coordinate space, and a chosen noncanonical connection, a pointwise node
defect can be defined by
\[
\mathfrak D^\Gamma_{b,a}(\Phi)
=
\Gamma^Y_{b\leftarrow a}\circ\widehat\Phi_a
-
\widehat\Phi_b\circ
\left(\prod_q\Gamma^{X_q}_{b\leftarrow a}\right).
\]
This expression compares two \emph{chosen} routes.  With canonical exact
transport in every slot it vanishes by \cref{w06:prop:set-naturality}.

\begin{roadmap}[Operation-tree defect propagation]
\label{w06:roadmap:tree-defect}
For multilinear nodes, one expects an exact finite expansion obtained by
replacing one or more nodes by their defects and transporting the remaining
branches.  For smooth nonlinear nodes, the corresponding chain rule is
indexed by rooted partitions and Fa\`a di Bruno trees.  A precise statement will
require a fixed differentiability category, base points, derivative
conventions, symmetry factors, and remainder policy.
\end{roadmap}

\begin{boundary}[Analytic and geometric exclusions]
To go beyond finite expansions we need separate arguments for convergence of an infinite tree series, existence
of derivatives, a Banach-space Fa\`a di Bruno theorem, a Baker--Campbell--Hausdorff
expansion, a continuum limit, or an identification of algebraic holonomy with
curvature of a smooth bundle. In Part~II we give written proofs of the nonlinear and analytic statements. We do not derive a connection from
data, optimization, physics, or probability.
\end{boundary}

\section{Hypotheses for the finite expansions}
\label{w06:sec:ledger}
We fix the coefficient semiring in the scalar edge system. For heterogeneous paths of arbitrary length we use a common packet type. With two or three factors we can vary the packet types as well.

\begin{boundary}[Scope of the finite results]
We use endpoints and reachability to control the support of a transfer. For reversible connections we can reconstruct holonomy from packet blocks and detect failure of the cocycle condition by a triangle. To pass to changing fibers or to nonlinear composition we must also specify the types at the intermediate vertices.

\end{boundary}

\section{From finite paths to nonlinear composition}

Typed packet support turns the expansion of a transfer power into a walk
calculus.  Incompatible words vanish because their interfaces do not match.
Canonical packet coordinate transport is the exact equivalence obtained
from analysis and synthesis.  It satisfies the cocycle law, so every finite
canonical loop telescopes to the identity.  Holonomy enters after a separate
connection is supplied.  Under normalization alone, flatness makes
both the relative defect and holonomy trivial, and it exhibits a nontrivial
rational loop.  For a reversible connection, a nonzero additive triangle
defect is equivalent to nonidentity holonomy, transforms covariantly under
gauge, and is detected exactly by a finite family of packet blocks.  Finite
flat paths collapse to their endpoints.  Every flat reversible pair connection
is explicitly related to canonical transport by a gauge change through a
chosen base chart.

Exact coordinates preserve composition and satisfy naturality for arbitrary functions. The linear packet version follows from Paper~II. Nontrivial nonlinear defects

must therefore be attached to additional modeling choices or to
packet compatibility of the particular operation. In Part~II we develop colored operation trees, multilinear packet labelings, rooted tree expansions and nonlinear obstruction theorems.

\par

%
\part{Nonlinear packet calculus, obstruction complexes, and holonomy}\label{w06:part:nonlinear}
\noindent This part moves from exact coordinates for arbitrary functions to differentiable interactions, specified correction problems, and finite or smooth transport. 

\medskip\noindent The notational change from \(\cA,\cS\) to \(\Acal,\Scal\) is typographical: both denote analysis and synthesis for the declared packet system. A connection remains additional data. Smooth canonical transport is constructed from a moving projector family, whereas the algebraic exact coordinate transport in Part~I compares fixed exact descriptions of one ambient object.
\section{Introduction}\label{w06:sec:introduction}

A finite family of pairwise annihilating idempotents gives exact coordinates.  If
\[
P_\alpha P_\beta=0
\quad\text{for }\alpha\ne\beta,
\qquad
\sum_\alpha P_\alpha=I,
\]
then every vector is the sum of its packet components.  Linear operators become block matrices in these coordinates.  A nonlinear map cannot be reconstructed from its diagonal restrictions, since mixed interactions between packet components are usually present.  It can still be represented exactly if its input is the complete packet tuple.

This part develops nonlinear packet representation and the obstruction theory that follows from it.  Exact coordinates preserve a nonlinear problem, but they do not solve it.  Once the equation is written in packet coordinates, its derivatives, compositions, correction maps, refinement failures, and gluing defects can be separated without discarding mixed terms.

The first stage of Part~II treats the local nonlinear calculus.  Packet analysis and synthesis conjugate arbitrary maps.  Fr\'echet derivatives split into multilinear packet jets.  The higher chain rule then becomes a Fa\`a di Bruno formula whose terms carry intermediate packet labels.  Standard background on Fr\'echet calculus and the higher chain rule may be found in \cite{w06:AbrahamMarsdenRatiu1988,w06:ConstantineSavits1996,w06:Deimling1985}.

The next stage studies nonlinear iteration.  Repeated substitution is indexed by rooted trees rather than operator words.  A scalar majorant gives an absolute convergence theorem for polynomial fixed point equations.  The quadratic case recovers the Catalan series.  Rooted tree combinatorics are discussed in \cite{w22:Stanley2012,w06:LodayVallette2012,w06:HairerLubichWanner2006}.

A linear correction map
\[
D:U\longrightarrow V
\]
places the obstruction to solving $Du=-r$ in the canonical quotient $\coker D$.  This quotient has a universal property and behaves naturally under commuting squares.  Mapping cones extend the same construction to cochain complexes.  In a Hilbert space with closed range, the quotient is represented by the orthogonal projection onto $\Ker D^*$.  The Moore--Penrose inverse then gives the least-norm correction.  Relevant background appears in \cite{w06:Weibel1994,w06:Penrose1955}.

A vanishing linear obstruction is only the first step.  We give a contraction theorem for nonlinear correction, followed by a local Lyapunov Schmidt reduction.  In a complete filtered problem, every lifting step has its own cokernel class.  Vanishing at all depths and compatible choices of corrections produce an exact inverse limit solution.  A filtered correction complex carries a spectral sequence.  Its first page records graded obstruction candidates, while later differentials record interactions that can cancel them.  We use the standard spectral sequence of a filtered complex from \cite{w06:Weibel1994,w06:McCleary2001}.

The final stage studies elimination and gluing.  The implicit function theorem gives an exact Schur derivative after hidden variables are removed.  Finite transport systems reduce, after a spanning tree gauge, to one holonomy element for each fundamental cycle.  The same idea extends to smooth projector families through Kato transport.  We use standard material from \cite{w06:Deimling1985,w06:GrossTucker1987,w06:Kato1950,w05:Kato1995,w06:KobayashiNomizu1963}.

We do not claim that every nonlinear problem has a finite obstruction space.  The cokernel is canonical only after a correction map has been specified.  It may be infinite dimensional.  A first-order obstruction may vanish while a higher-order obstruction remains.  We identify the object in which each obstruction lies and show how these objects change under packets, refinement, filtration, and transport.

\section{A map of the nonlinear calculus}\label{w06:sec:map}

Four questions organize the nonlinear calculus: representation, interaction, correction, and gluing.

The first question is representation.  Given a nonlinear map $F$, can its packet form be written without approximation?  The answer is yes.  Analysis and synthesis are inverse coordinate maps, so conjugation preserves the full equation.

The second question is interaction.  Which input packets influence a given output packet, and at what derivative order?  Packet jets answer this question.  They form a directed hypergraph rather than an ordinary block matrix because one nonlinear interaction can have several inputs.

The third question is correction.  Suppose an approximate solution leaves a defect $r$.  A declared linearized correction map $D$ removes the part of $r$ lying in $\im D$.  The quotient class
\[
[r]\in\coker D
\]
is the part that no allowed first-order correction can remove.  This quotient class is the obstruction.  Its vanishing must be supplemented by a nonlinear theorem.

The fourth question is gluing.  Local coordinate changes can solve every edge problem and still fail around a loop.  The remaining cycle product is holonomy.  It measures the failure of a global frame even when each local equation has been solved.

These four layers fit into the sequence
\[
\begin{gathered}
\text{exact coordinates}
\longrightarrow
\text{packet interactions}
\longrightarrow
\text{correction classes}
\\
\longrightarrow
\text{global gluing}.
\end{gathered}
\]
Each arrow needs hypotheses.  Exact coordinates need a complete packet system.  Differential interactions need regularity.  A cokernel obstruction needs a specified correction map.  Holonomy needs invertible local transports.

A second distinction concerns scale.  A refinement defect compares a fine nonlinear model with a coarse one.  It is a point in the coarse output space.  An obstruction class is the image of such a defect, or of another residual, in a quotient by allowed corrections.  The correction map must be declared before the defect determines an obstruction class.  A small defect can have a nonzero obstruction, and a large defect can have zero obstruction if it lies entirely in the correction range.

We use finite packet systems in the coordinate and graph sections.  Banach space hypotheses enter only where norms, contractions, or Fr\'echet derivatives are used.  We use the language of modules and complexes for cokernels, filtered lifting, and cohomological obstructions.  This separation keeps each result at the level of generality supported by its proof.

\subsection*{Standing conventions}
All packet systems are finite unless a statement says otherwise.  In a normed setting every packet projector and every coarsening operator is bounded.  Differentiability of operator valued maps is taken in operator norm.  A Banach space isomorphism is a bounded linear bijection with bounded inverse.  For a decreasing filtration $(F^mX)$, completeness means that the canonical map
\[
X\longrightarrow\varprojlim_m X/F^mX
\]
is an isomorphism and separatedness means $\bigcap_mF^mX=0$.  Statements about congruence classes in a filtered nonlinear problem also assume that the nonlinear map preserves filtration congruences at the stated depth.  These assumptions are repeated where they are essential to a proof.

\section{Exact nonlinear packet coordinates}\label{w06:sec:nonlinear_coordinates}

Let $X$ be a module over a unital ring.  A finite packet system on $X$ is a family
\[
\Pcal=(P_\alpha)_{\alpha\in I}\subseteq\End(X)
\]
of nonzero idempotents such that
\[
P_\alpha P_\beta=0
\quad\text{when }\alpha\ne\beta,
\qquad
\sum_{\alpha\in I}P_\alpha=I_X.
\]
Write
\[
X_\alpha=P_\alpha X,
\qquad
X^{\Pcal}=\bigoplus_{\alpha\in I}X_\alpha.
\]
The analysis and synthesis maps are
\[
\Acal_{\Pcal}x=(P_\alpha x)_\alpha,
\qquad
\Scal_{\Pcal}(x_\alpha)_\alpha=\sum_\alpha x_\alpha.
\]
They are inverse isomorphisms.

\begin{definition}[Nonlinear packet coordinate map]\label{w06:def:nonlinear_packet_map}
Let $\Pcal$ be a packet system on $X$ and let $\Qcal$ be a packet system on $Y$.  For any map $F:X\to Y$, define
\[
F_{\Qcal\leftarrow\Pcal}
=
\Acal_{\Qcal}F\Scal_{\Pcal}.
\]
Thus
\[
F_{\Qcal\leftarrow\Pcal}((x_\alpha)_\alpha)
=
\left(
Q_\gamma F\left(\sum_\alpha x_\alpha\right)
\right)_\gamma.
\]
\end{definition}

\begin{theorem}[Exact nonlinear coordinate theorem]\label{w06:thm:exact_nonlinear_coordinates}
For every map $F:X\to Y$,
\[
\Scal_{\Qcal}F_{\Qcal\leftarrow\Pcal}\Acal_{\Pcal}=F.
\]
If $G:Y\to Z$ and $\Rcal$ is a packet system on $Z$, then
\[
(G\circ F)_{\Rcal\leftarrow\Pcal}
=
G_{\Rcal\leftarrow\Qcal}
\circ
F_{\Qcal\leftarrow\Pcal}.
\]
No linearity, continuity, or differentiability assumption is needed.
\end{theorem}

\begin{proof}
The identities $\Scal_{\Pcal}\Acal_{\Pcal}=I_X$ and $\Scal_{\Qcal}\Acal_{\Qcal}=I_Y$ give
\[
\Scal_{\Qcal}F_{\Qcal\leftarrow\Pcal}\Acal_{\Pcal}
=
\Scal_{\Qcal}\Acal_{\Qcal}F\Scal_{\Pcal}\Acal_{\Pcal}
=F.
\]
For composition,
\[
G_{\Rcal\leftarrow\Qcal}F_{\Qcal\leftarrow\Pcal}
=
\Acal_{\Rcal}G\Scal_{\Qcal}\Acal_{\Qcal}F\Scal_{\Pcal}
=
\Acal_{\Rcal}(G\circ F)\Scal_{\Pcal}.
\]
\end{proof}

\begin{corollary}[Dynamical equivalence]\label{w06:cor:dynamical_equivalence}
Suppose $X=Y$ and the same packet system is used on both sides.  Packet coordinates preserve fixed points, periodic points, injectivity, surjectivity, and invertibility.  In particular,
\[
F(x)=x
\quad\Longleftrightarrow\quad
F_{\Pcal\leftarrow\Pcal}(\Acal_{\Pcal}x)=\Acal_{\Pcal}x.
\]
\end{corollary}

\begin{proof}
The packet map is conjugate to $F$ through the isomorphism $\Acal_{\Pcal}$.  Every listed property is invariant under conjugacy.
\end{proof}

\begin{proposition}[Change of packet coordinates]\label{w06:prop:change_packet_coordinates}
Let $\Pcal$ and $\Pcal'$ be packet systems on $X$.  Let $\Qcal$ and $\Qcal'$ be packet systems on $Y$.  For any two packet systems $\Ucal$ and $\Vcal$ on the same space, write
\[
J_{\Ucal\leftarrow\Vcal}
=
\Acal_{\Ucal}\Scal_{\Vcal}.
\]
Then
\[
F_{\Qcal'\leftarrow\Pcal'}
=
J_{\Qcal'\leftarrow\Qcal}
F_{\Qcal\leftarrow\Pcal}
J_{\Pcal\leftarrow\Pcal'}.
\]
\end{proposition}

\begin{proof}
Insert $\Scal_{\Qcal}\Acal_{\Qcal}=I_Y$ and $\Scal_{\Pcal}\Acal_{\Pcal}=I_X$ into the definition of $F_{\Qcal'\leftarrow\Pcal'}$.
\end{proof}

\begin{keyidea}[title={Exactness by cancellation}]
Analysis and synthesis undo each other on the complete packet tuple. In a composition of packet descriptions, the intermediate synthesis and analysis maps cancel. This compares exact descriptions of the same ambient object. A connection adds data for transport along parameters or paths, with its own hypotheses.
\end{keyidea}

\begin{example}[A mixed quadratic map]\label{w06:ex:mixed_quadratic}
Let $X=Y=\bbk^2$ with coordinate packets.  For
\[
F(x_1,x_2)=(x_1x_2,x_1^2+x_2),
\]
the first output packet depends on both input packets.  The second output packet contains a quadratic contribution from the first input packet and a linear contribution from the second.  Packet coordinates record these interactions exactly.  Replacing $F$ by the two diagonal restrictions would lose the product $x_1x_2$.
\end{example}

\begin{remark}\label{w06:rem:coordinates_not_independence}
Exact packet coordinates do not imply packet independence.  They retain the complete input tuple.  Every output packet may depend on every input packet.
\end{remark}

\section{Packet jets and higher composition}\label{w06:sec:packet_jets}

Let $X$ and $Y$ be Banach spaces over the same field $\mathbb R$ or $\mathbb C$ and let the packet projectors on both spaces be bounded. In the complex case, derivatives are complex Fr\'echet derivatives and the Taylor integral below has a real parameter. Assume that $F:X\to Y$ is $m$ times continuously Fr\'echet differentiable. The same local statements hold on open domains containing the points and segments in question. For $1\le r\le m$, the derivative
\[
D^rF(x):X^r\longrightarrow Y
\]
is a continuous symmetric multilinear map.

The range $X_\alpha$ is closed because
$X_\alpha=\ker(I-P_\alpha)$. It is therefore Banach with its inherited norm. The same holds for every $Y_\gamma$. Give the finite product of ranges the maximum norm. Packet analysis and synthesis are bounded, since they are formed from finitely many bounded projectors and a finite sum. Their algebraic inverse identities from \cref{w06:sec:nonlinear_coordinates} make them bounded linear isomorphisms. For a nonempty input family,
$\|\Acal_{\Pcal}\|\le\max_\alpha\|P_\alpha\|$ and
$\|\Scal_{\Pcal}\|\le |I|$. An empty complete family can occur only on the zero space. Its coordinate product is the zero vector space with norm zero, and the coordinate identities hold directly.

\begin{definition}[Packet jet]\label{w06:def:packet_jet}
For $1\le r\le m$, define
\[
J^{r}_{\gamma\mid\alpha_1,\ldots,\alpha_r}F(x)
=
Q_\gamma D^rF(x)
\big|_{X_{\alpha_1}\times\cdots\times X_{\alpha_r}}.
\]
This is a continuous multilinear map
\[
X_{\alpha_1}\times\cdots\times X_{\alpha_r}
\longrightarrow
Y_\gamma.
\]
\end{definition}

\begin{theorem}[Exact reconstruction of derivatives]\label{w06:thm:jet_reconstruction}
For $h_1,\ldots,h_r\in X$,
\[
D^rF(x)[h_1,\ldots,h_r]
=
\sum_{\gamma}
\sum_{\alpha_1,\ldots,\alpha_r}
J^{r}_{\gamma\mid\alpha_1,\ldots,\alpha_r}F(x)
[P_{\alpha_1}h_1,\ldots,P_{\alpha_r}h_r].
\]
\end{theorem}

\begin{proof}
Insert $I_Y=\sum_\gamma Q_\gamma$ on the output and $I_X=\sum_\alpha P_\alpha$ in every input slot.  Multilinearity expands the finite sums.
\end{proof}

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=.96\linewidth]{packet_jet_worked_example.pdf}
\caption[Second packet jets at the origin]{Second packet jets for $F(x,y)=(x+xy,y+x^2)$ at the origin. Coordinate axis projectors give $DF(0)=I$. The first output has mixed second derivatives equal to one, while the second has a repeated first input derivative equal to two. Each grid records the ordered pair of input packets. The mixed entries retain an interaction that diagonal restrictions would lose.}
\label{w06:fig:packet-jet-example}
\end{figure}
\par

\begin{proposition}[Jet norm bound]\label{w06:prop:jet_norm_bound}
Give every packet range its inherited subspace norm. The restricted jet satisfies the sharper estimate
\[
\left\|J^r_{\gamma\mid\alpha_1,\ldots,\alpha_r}F(x)\right\|
\le \|Q_\gamma\|\,\|D^rF(x)\|.
\]
Its ambient extension inserts $P_{\alpha_j}$ in the $j$th slot and has norm at most
$\|Q_\gamma\|\,\|D^rF(x)\|\prod_j\|P_{\alpha_j}\|$.
Consequently the operator norm of the restricted packet jet also satisfies
\[
\left\|J^{r}_{\gamma\mid\alpha_1,\ldots,\alpha_r}F(x)\right\|
\le
\|Q_\gamma\|\,\|D^rF(x)\|
\prod_{j=1}^r\|P_{\alpha_j}\|.
\]
When all packets are orthogonal projections on Hilbert spaces, every nonzero projector has norm one and the bound reduces to the norm of the full derivative.
\end{proposition}

\begin{proof}
For $h_j\in X_{\alpha_j}$, the inherited norm gives
\[
\|Q_\gamma D^rF(x)[h_1,\ldots,h_r]\|
\le \|Q_\gamma\|\,\|D^rF(x)\|\prod_j\|h_j\|.
\]
Taking the multilinear operator norm proves the sharper restricted estimate. For ambient inputs, replace $h_j$ by $P_{\alpha_j}h_j$ and apply the operator norm bound to each projector. Every nonzero idempotent has norm at least one, since it fixes a nonzero vector in its range. The displayed product bound therefore also follows for the restricted jet. If a zero packet is retained as a redundant index, multilinearity makes any jet with that input or output packet zero, so both estimates remain valid.
\end{proof}

\begin{corollary}[Packet Taylor formula]\label{w06:cor:packet_taylor}
Assume $F$ is $m+1$ times continuously Fr\'echet differentiable on an open set containing the segment $x+th$ for $0\le t\le1$.  Then
\[
\begin{aligned}
Q_\gamma F(x+h)
={}&Q_\gamma F(x)
+
\sum_{r=1}^{m}\frac1{r!}
\sum_{\alpha_1,\ldots,\alpha_r}
J^{r}_{\gamma\mid\alpha_1,\ldots,\alpha_r}F(x)
[P_{\alpha_1}h,\ldots,P_{\alpha_r}h]\\
&+Q_\gamma R_{m+1}(x,h),
\end{aligned}
\]
where the Bochner integral remainder is
\[
R_{m+1}(x,h)
=
\frac1{m!}
\int_0^1(1-t)^m
D^{m+1}F(x+th)[h,\ldots,h]\,dt.
\]
\end{corollary}

\begin{proof}
Set $g(t)=F(x+th)$ on the open preimage of the domain under $t\mapsto x+th$. It contains $[0,1]$, and repeated differentiation gives
$g^{(r)}(t)=D^rF(x+th)[h,\ldots,h]$. The derivatives are continuous on the compact interval, so their Bochner integrals exist in the Banach codomain. Put
\[
T_j=\frac1{j!}\int_0^1(1-t)^j g^{(j+1)}(t)\,dt
\qquad(0\le j\le m).
\]
The fundamental theorem of calculus gives $T_0=g(1)-g(0)$. For $j\ge1$, integration by parts gives
$T_j=T_{j-1}-g^{(j)}(0)/j!$. Iterating this relation proves the Taylor identity with remainder $T_m=R_{m+1}(x,h)$ and its exact factorial normalization.

Apply $Q_\gamma$ to the identity and use \cref{w06:thm:jet_reconstruction}. Pairwise annihilation and idempotence retain exactly the output packet $\gamma$. Boundedness of $Q_\gamma$ allows it to pass through the Bochner integral. In particular, if
$\|D^{m+1}F(x+th)\|\le M$ along the segment, then
\[
\|Q_\gamma R_{m+1}(x,h)\|
\le \frac{\|Q_\gamma\|M\|h\|^{m+1}}{(m+1)!}.
\]
For $m=0$ the Taylor sum is empty. For $h=0$, multilinearity makes every positive-order term and the remainder zero.
\end{proof}

The relation to derivatives of the complete coordinate representation is also literal. For an open domain $U\subseteq X$, put
$\widehat F=\Acal_{\Qcal}\circ F\circ\Scal_{\Pcal}$ on the open coordinate set $\Acal_{\Pcal}(U)$. Boundedness and linearity of analysis and synthesis imply, for $1\le r\le m$,
\[
D^r\widehat F(u)[v_1,\ldots,v_r]
=\Acal_{\Qcal}\bigl(D^rF(\Scal_{\Pcal}u)
[\Scal_{\Pcal}v_1,\ldots,\Scal_{\Pcal}v_r]\bigr).
\]
Indeed, the first derivative follows from the chain rule. Repeating it adds no higher derivatives of the fixed linear coordinate maps. If each $v_j$ is supported in one coordinate slot $\alpha_j$, synthesis includes that slot into $X$. Its $\gamma$ output component is exactly the range jet defined above, including when a chosen direction is zero.

At a fixed base point, the nonzero packet jets form a directed hypergraph.  An order $r$ interaction has $r$ input packet labels and one output packet label.  The support therefore records interactions relative to the chosen packet system.

For a block $B=\{i_1<\cdots<i_s\}$ and an intermediate packet $\gamma$, write
\[
G_{\gamma,B}(x\mid h)
=
J^s_{\gamma\mid\alpha_{i_1},\ldots,\alpha_{i_s}}G(x)
[h_{i_1},\ldots,h_{i_s}].
\]

\begin{interpretation}[title={Arity of packet jets}]
A packet jet has one output slot and as many input slots as its derivative order. In the composition formula, each partition block collects inputs for one derivative of the inner map. The number of blocks determines the arity of the derivative of the outer map. Intermediate packet labels record the outputs passed between them.
\end{interpretation}

\begin{theorem}[Packet Fa\`a di Bruno formula]\label{w06:thm:packet_faa}
Let $n\ge1$, let $X,Y,Z$ be Banach spaces over the same real or complex field, and let $G:X\to Y$ and $F:Y\to Z$ be $n$ times continuously Fr\'echet differentiable. Let $\Pcal$, $\Qcal$, and $\Rcal$ be packet systems on $X$, $Y$, and $Z$.  Fix input packets $\alpha_1,\ldots,\alpha_n$, an output packet $\delta$, and directions $h_i\in X_{\alpha_i}$.  Then
\[
\begin{aligned}
&J^{n}_{\delta\mid\alpha_1,\ldots,\alpha_n}(F\circ G)(x)
[h_1,\ldots,h_n]\\
&=
\sum_{\pi=\{B_1,\ldots,B_k\}}
\sum_{\gamma_1,\ldots,\gamma_k}
J^{k}_{\delta\mid\gamma_1,\ldots,\gamma_k}F(Gx)
\big[
G_{\gamma_1,B_1}(x\mid h),\ldots,
G_{\gamma_k,B_k}(x\mid h)
\big].
\end{aligned}
\]
The first sum runs over all set partitions of $\{1,\ldots,n\}$.
\end{theorem}

\begin{proof}
First derive the unprojected partition formula. At order one it is the ordinary chain rule. Suppose it holds at order $n$ and the maps are $C^{n+1}$. Differentiating a summand in direction $h_{n+1}$ has two kinds of contribution. A derivative of the outer map creates the new singleton block $\{n+1\}$. A derivative of an inner block jet adjoins $n+1$ to that block. Every partition of $\{1,\ldots,n+1\}$ arises exactly once: if $\{n+1\}$ is a block, remove that block. Otherwise remove $n+1$ from the unique block that contains it. The chain and product rules for bounded multilinear evaluation justify the differentiation. This proves the unprojected formula by induction.

Insert $I_Y=\sum_\gamma Q_\gamma$ in each argument of the outer derivative and expand the finite sums by multilinearity. Apply $R_\delta$ to the output. The directions already lie in the declared input ranges, and each intermediate projection lands in its literal output range. The resulting summands are exactly the displayed packet jets. List directions within a block in increasing index order and blocks in increasing least-element order. Symmetry of the higher derivative makes the final value independent of the block ordering.
\end{proof}

%
\begin{workednote}{Why a coefficient of three appears at order three}
Take one real packet and set all three directions equal to \(1\). The partitions into a pair and a singleton are \(\{1,2\}\mid\{3\}\), \(\{1,3\}\mid\{2\}\) and \(\{2,3\}\mid\{1\}\). Each contributes \(F''(G(x))G''(x)G'(x)\). With \(F(y)=y^2\) and \(G(x)=x^2\) the other two partitions give zero, so the sum is \(3\cdot2\cdot2\cdot2x=24x\), the third derivative of \(x^4\). For distinct input packets the three terms may differ, which is why the formula keeps the direction labels.
\end{workednote}

\begin{proposition}[Number of labeled composition terms]\label{w06:prop:faa_term_count}
For $n\ge1$, if $Y$ has $M$ packets, then the number of packet labeled terms at order $n$ before zero jets are removed is
\[
N_{n,M}
=
\sum_{k=1}^{n}S(n,k)M^k,
\]
where $S(n,k)$ is a Stirling number of the second kind.  Thus $N_{n,M}$ is the $n$th Touchard polynomial evaluated at $M$.
\end{proposition}

\begin{proof}
A set partition with $k$ blocks receives one independent intermediate packet label on each block.  It therefore gives $M^k$ labeled terms.  There are $S(n,k)$ such partitions.
\end{proof}

\begin{corollary}[Structural pruning]\label{w06:cor:structural_pruning}
For a map $H$ with fixed input and output packet systems, let $\supp_r H(x)$ be the set of external profiles $(\delta;\alpha_1,\ldots,\alpha_r)$ for which the restricted jet $J^r_{\delta\mid\alpha_1,\ldots,\alpha_r}H(x)$ is nonzero. A profile belongs to the admissible composition set if it admits a partition $\pi=\{B_1,\ldots,B_k\}$ and intermediate labels $\gamma_1,\ldots,\gamma_k$ such that the outer jet of $F$ and every inner block jet of $G$ in \cref{w06:thm:packet_faa} are nonzero. Then $\supp_n(F\circ G)(x)$ is contained in this admissible set. In particular, a summand vanishes whenever one of its constituent packet jets vanishes.
\end{corollary}

\begin{proof}
If a profile has no admissible decorated partition, every summand in \cref{w06:thm:packet_faa} has a zero constituent and therefore vanishes. The composed jet is then the zero multilinear map. This proves the support inclusion by contraposition. The inclusion can be strict. Nonzero constituent maps may compose to zero, and nonzero summands may cancel. Thus the admissible set is a structural upper bound rather than a claim of equality.
\end{proof}

\begin{example}[The second-order composition law]\label{w06:ex:second_order_composition}
At order two, the partition formula has two shapes.  For packet directions $h_1$ and $h_2$,
\[
\begin{aligned}
R_\delta D^2(F\circ G)(x)[h_1,h_2]
={}&
\sum_{\gamma_1,\gamma_2}
J^2_{\delta\mid\gamma_1,\gamma_2}F(Gx)
[J^1_{\gamma_1\mid\alpha_1}G(x)h_1,J^1_{\gamma_2\mid\alpha_2}G(x)h_2]\\
&+
\sum_\gamma
J^1_{\delta\mid\gamma}F(Gx)
[J^2_{\gamma\mid\alpha_1,\alpha_2}G(x)[h_1,h_2]].
\end{aligned}
\]
The first line records two first-order changes entering a quadratic interaction of $F$.  The second records a genuine second-order interaction created inside $G$ before $F$ is applied.
\end{example}

\begin{remark}\label{w06:rem:jet_coordinate_dependence}
Jet sparsity is not invariant under an arbitrary change of coordinates.  A useful packet system normally comes from symmetry, scale, support, grading, valuation, or another structure that is already present in the problem.  Every sparsity claim should therefore name the packet system with respect to which it is made.
\end{remark}

\section{Rooted tree expansions}\label{w06:sec:trees}

Repeated nonlinear substitution is indexed by rooted trees.  We begin with a polynomial fixed point equation on a Banach space.

Let $X$ be a Banach space.  Fix $s\in X$ and continuous multilinear maps
\[
B_r:X^r\longrightarrow X,
\qquad
2\le r\le d.
\]
Set
\[
a=\|s\|,
\qquad
b_r=\|B_r\|,
\qquad
\phi(t)=a+\sum_{r=2}^{d}b_rt^r.
\]
An ordered rooted tree has leaves labeled by $s$ and every internal vertex of arity $r$ labeled by $B_r$.  Its value is obtained by evaluating from the leaves toward the root.

\begin{theorem}[Polynomial tree expansion]\label{w06:thm:polynomial_tree_expansion}
Suppose there is $R>0$ such that
\[
\phi(R)\le R
\]
and
\[
q=
\sum_{r=2}^{d}r b_rR^{r-1}<1.
\]
Then the map
\[
\Phi(x)=s+\sum_{r=2}^{d}B_r(x,\ldots,x)
\]
has a unique fixed point in the closed ball $\overline B_R(0)$.  The sum of the values of all finite ordered rooted trees converges absolutely to that fixed point.
\end{theorem}

\begin{proof}
For $x,y\in\overline B_R(0)$, multilinearity and telescoping in the $r$ input positions give
\[
\|B_r(x,\ldots,x)-B_r(y,\ldots,y)\|
\le
r b_rR^{r-1}\|x-y\|.
\]
Hence $\Phi$ is $q$ Lipschitz on the ball.  The inequality $\phi(R)\le R$ shows that $\Phi$ preserves the ball.  The contraction mapping theorem gives a unique fixed point $u$ in that ball.

Let $\mathfrak T_m$ be the finite set of ordered rooted trees of height less than $m$.  A leaf has value $s$.  If the root of $\tau$ has arity $r$ and ordered subtrees $\tau_1,\ldots,\tau_r$, define
\[
B_\tau(s)=B_r(B_{\tau_1}(s),\ldots,B_{\tau_r}(s)).
\]
Induction on $m$ shows that the Picard iterate $u_0=0$ and $u_{m+1}=\Phi(u_m)$ satisfies
\[
u_m=\sum_{\tau\in\mathfrak T_m}B_\tau(s).
\]
Define a nonnegative scalar weight by assigning weight $a$ to a leaf and applying the scalar map $(t_1,\ldots,t_r)\mapsto b_rt_1\cdots t_r$ at a vertex of arity $r$.  A second induction gives
\[
\sum_{\tau\in\mathfrak T_m}\|B_\tau(s)\|
\le
\sum_{\tau\in\mathfrak T_m}w(\tau)
=t_m,
\]
where $t_0=0$ and $t_{m+1}=\phi(t_m)$.  The sequence $(t_m)$ is increasing because $\phi$ has nonnegative coefficients.  It is bounded by $R$ because $t_0\le R$ and $\phi(R)\le R$.  The sum of the norms of all tree values is therefore finite.  The tree series converges absolutely.  Its partial sums are the Picard iterates, so its sum is $u$.
\end{proof}

\begin{corollary}[Quadratic Catalan expansion]\label{w06:cor:quadratic_tree_expansion}
Let $B:X\times X\to X$ be bounded and consider
\[
u=s+B(u,u).
\]
Put $a=\|s\|$ and $b=\|B\|$.  If $4ab<1$, then
\[
u=
\sum_{n\ge1}
\sum_{\substack{\tau\text{ full ordered binary tree}\\\text{with }n\text{ leaves}}}
B_\tau(s)
\]
converges absolutely.  It also satisfies
\[
\|u\|
\le
\frac{1-\sqrt{1-4ab}}{2b}
\]
when $b>0$.
\end{corollary}

\begin{proof}
If $b=0$, the equation is $u=s$ and the tree series contains only its one leaf.  If $a=0$, every tree value is zero.  Choose any $R$ with $0<R<1/(2b)$ and apply \cref{w06:thm:polynomial_tree_expansion} to obtain uniqueness of the zero fixed point in that ball.

Assume now that $a>0$ and $b>0$.  Take
\[
R=
\frac{1-\sqrt{1-4ab}}{2b}.
\]
Then $a+bR^2=R$ and $2bR<1$.  Apply \cref{w06:thm:polynomial_tree_expansion}.  The number of full ordered binary trees with $n$ leaves is the Catalan number $C_{n-1}$, which gives the displayed majorant.
\end{proof}

\begin{theorem}[Packet labeled tree reconstruction]\label{w06:thm:packet_tree_reconstruction}
Let $X$ carry a packet system $\Pcal$.  At each internal vertex of a tree, insert the output identity and one input identity for every child.  Summing over all internal packet labels reconstructs the original tree value exactly.
\end{theorem}

\begin{proof}
At a vertex labeled by an $r$ multilinear map $B_r$, insert
\[
I_X=\sum_\beta P_\beta
\]
on the output and in every input slot.  Multilinearity gives an exact finite sum of packet blocks at that vertex.  Apply this identity successively from the leaves toward the root.  Since the tree and the packet set are finite, all sums are finite and their total reconstructs the original tree value.
\end{proof}

For an infinite tree expansion, the finite sum of packet decorations for each underlying tree is kept together. The unlabelled tree majorant does not imply absolute convergence when all decorations are summed separately for arbitrary oblique projectors. Finite tree reconstruction and the grouped interpretation remain exact.

\begin{interpretation}[title={Arity in a tree}]
At each internal vertex, the number of children is the number of input slots of its multilinear map. Their order is retained because symmetry is not assumed. Packet labels resolve each finite tree into a finite sum. In an infinite expansion these sums stay grouped by tree, as required by the convergence statement above.
\end{interpretation}

\begin{corollary}[Tree pruning]\label{w06:cor:tree_pruning}
A packet labeled tree vanishes if one internal vertex carries a zero packet block of the corresponding multilinear map.  Removing all such zero terms leaves every finite tree sum unchanged and therefore leaves the grouped infinite series unchanged.
\end{corollary}

\begin{proof}
A zero vertex map makes the value of the full tree zero.
\end{proof}

The tree theorem separates combinatorial growth from analytic convergence.  The number of trees may grow rapidly, while multilinear bounds control their values. The scalar map $\phi$ controls the total weight of the expansion.  Packet pruning changes the combinatorics but not the proof.  It removes trees whose values are already zero before any norm estimate is used.

\begin{example}[Catalan parity packets]\label{w06:ex:catalan_parity}
Over a field of characteristic zero, the formal equation
\[
u=z+u^2
\]
has the branch
\[
u(z)=\frac{1-\sqrt{1-4z}}2.
\]
Write $u=u_0+u_1$, where $u_0$ contains the even powers of $z$ and $u_1$ contains the odd powers.  Exact packet projection gives
\[
u_0=u_0^2+u_1^2,
\qquad
u_1=z+2u_0u_1.
\]
The two equations remain coupled.  Their sum is the original fixed point equation.
\end{example}

\section{Graded nonlinear operations}\label{w06:sec:graded_operations}

Let $G$ be a finite abelian group and let
\[
A=\bigoplus_{g\in G}A_g
\]
be a $G$ graded module.

\begin{definition}[Grade respecting operation]\label{w06:def:grade_respecting}
An $r$ multilinear map $\mu:A^r\to A$ respects the grading when
\[
\mu(A_{g_1},\ldots,A_{g_r})
\subseteq
A_{g_1+\cdots+g_r}.
\]
\end{definition}

\begin{theorem}[Graded packet convolution]\label{w06:thm:graded_convolution}
If $a_j=\sum_{g\in G}a_{j,g}$ and $\mu$ respects the grading, then
\[
P_k\mu(a_1,\ldots,a_r)
=
\sum_{g_1+\cdots+g_r=k}
\mu(a_{1,g_1},\ldots,a_{r,g_r}).
\]
\end{theorem}

\begin{proof}
Expand every input into its homogeneous components.  Each term lands in the component whose label is the sum of its input labels.  Projection onto $A_k$ retains exactly the displayed terms.
\end{proof}

\begin{corollary}[Cyclic product formula]\label{w06:cor:cyclic_product}
For a cyclically graded algebra
\[
A=\bigoplus_{j\in\mathbb Z/N\mathbb Z}A_j,
\qquad
A_iA_j\subseteq A_{i+j},
\]
one has
\[
P_k(ab)=
\sum_{i+j=k}a_ib_j.
\]
\end{corollary}

\begin{proof}
Apply \cref{w06:thm:graded_convolution} to multiplication.
\end{proof}

\begin{theorem}[Packet Maurer Cartan equations]\label{w06:thm:packet_mc}
Let
\[
\Lcal=\bigoplus_{g\in G}\Lcal_g
\]
be a differential graded Lie algebra over a ring in which two is invertible.  Assume
\[
d\Lcal_g\subseteq\Lcal_g,
\qquad
[\Lcal_g,\Lcal_h]\subseteq\Lcal_{g+h}.
\]
For a degree one element $\eta=\sum_g\eta_g$, the Maurer Cartan equation
\[
d\eta+\frac12[\eta,\eta]=0
\]
is equivalent to
\[
d\eta_k
+
\frac12
\sum_{g+h=k}[\eta_g,\eta_h]
=0
\]
for every $k\in G$.
\end{theorem}

\begin{proof}
The differential preserves the group label and the bracket adds labels.  Apply the projector onto $\Lcal_k$ and use exact reconstruction.
\end{proof}

The same argument applies to higher brackets.

\begin{proposition}[Packet equations for $L_\infty$ operations]\label{w06:prop:packet_l_infinity}
Let $\Lcal$ be complete and carry operations $\ell_r$ that respect a finite abelian group grading. Assume the packet projectors are continuous for the topology in which the series below converges.  Assume the Maurer Cartan series
\[
\sum_{r\ge1}\frac1{r!}\ell_r(\eta,\ldots,\eta)
\]
converges and the required factorials are invertible.  Then its packet of label $k$ is
\[
\sum_{r\ge1}\frac1{r!}
\sum_{g_1+\cdots+g_r=k}
\ell_r(\eta_{g_1},\ldots,\eta_{g_r}).
\]
The full Maurer Cartan equation holds if and only if every packet equation vanishes.
\end{proposition}

\begin{proof}
Apply \cref{w06:thm:graded_convolution} to each operation $\ell_r$.  Continuity of the packet projectors permits the convergent sums to be projected term by term.
\end{proof}

\begin{definition}[Divided square]\label{w06:def:divided_square}
A divided square on degree one elements is a map $q$ satisfying
\[
q(x+y)=q(x)+q(y)+[x,y],
\qquad
q(ax)=a^2q(x),
\]
whenever the expressions are defined.
\end{definition}

\begin{proposition}[Divided square packet equations]\label{w06:prop:divided_square_packets}
Assume $q(\Lcal_g)\subseteq\Lcal_{2g}$.  Choose an ordering of the finite label set.  The equation
\[
d\eta+q(\eta)=0
\]
is equivalent to
\[
d\eta_k
+
\sum_{2g=k}q(\eta_g)
+
\sum_{\substack{g<h\\g+h=k}}[\eta_g,\eta_h]
=0
\]
for every $k$.
\end{proposition}

\begin{proof}
Repeated use of the polarization identity for $q$ gives
\[
q\left(\sum_g\eta_g\right)
=
\sum_gq(\eta_g)
+
\sum_{g<h}[\eta_g,\eta_h].
\]
Project onto the component of label $k$.
\end{proof}

\begin{example}[Matrix difference grading]\label{w06:ex:matrix_difference_grading}
Let $A=M_N(\bbk)$ and assign the matrix unit $E_{rs}$ the label $r-s$ modulo $N$.  Since
\[
E_{rs}E_{uv}=\delta_{su}E_{rv},
\]
the output label is
\[
(r-s)+(u-v)=r-v
\]
whenever the product is nonzero.  Matrix multiplication therefore obeys the cyclic convolution law exactly.  The same grading resolves commutators and polynomial matrix equations.
\end{example}

\begin{remark}\label{w06:rem:graded_boundary}
These results begin with a graded differential or higher algebra.  They do not assert that every deformation problem has such a controlling object.  Differential graded and infinity algebra methods are developed in \cite{w06:LodayVallette2012}.
\end{remark}

\section{Nonlinear refinement defects}\label{w06:sec:nonlinear_defects}

Let
\[
F_f:X_f\longrightarrow Y_f,
\qquad
F_c:X_c\longrightarrow Y_c
\]
be fine and coarse maps.  Let
\[
C_X:X_f\longrightarrow X_c,
\qquad
C_Y:Y_f\longrightarrow Y_c
\]
be linear coarsening maps.  Whenever a norm, a Lipschitz constant, or a Fr\'echet derivative is used, the spaces are Banach spaces and the coarsening maps are bounded.

\begin{definition}[Nonlinear refinement defect]\label{w06:def:nonlinear_defect}
The pointwise defect of $F$ is
\[
\Delta_F(x)
=
C_YF_f(x)-F_c(C_Xx).
\]
The two models are exactly compatible when $\Delta_F$ vanishes everywhere.
\end{definition}

The defect is a vector in $Y_c$.  It determines an obstruction class after a correction map into $Y_c$ has been chosen and the defect has been passed to the corresponding cokernel.  Norm estimates measure the size of the defect.  The quotient determines whether an allowed linear correction can remove it.

\begin{theorem}[Exact defect under composition]\label{w06:thm:defect_composition_identity}
Let $G_f:Y_f\to Z_f$ and $G_c:Y_c\to Z_c$, with coarsening $C_Z:Z_f\to Z_c$.  Then
\[
\Delta_{G\circ F}(x)
=
\Delta_G(F_f(x))
+
G_c\big(F_c(C_Xx)+\Delta_F(x)\big)
-
G_c\big(F_c(C_Xx)\big).
\]
If $G_c$ is $L$ Lipschitz on the relevant set, then
\[
\|\Delta_{G\circ F}(x)\|
\le
\|\Delta_G(F_f(x))\|
+
L\|\Delta_F(x)\|.
\]
\end{theorem}

\begin{proof}
Add and subtract $G_c(C_YF_f(x))$.  Use
\[
C_YF_f(x)=F_c(C_Xx)+\Delta_F(x).
\]
The norm estimate follows from the Lipschitz bound.
\end{proof}

\begin{corollary}[Linear product rule]\label{w06:cor:linear_defect_product}
If all maps in \cref{w06:thm:defect_composition_identity} are linear, then
\[
\Delta_{GF}
=
\Delta_G F_f+G_c\Delta_F.
\]
\end{corollary}

\begin{proof}
Linearity turns the last difference in \cref{w06:thm:defect_composition_identity} into $G_c\Delta_F(x)$.
\end{proof}

\begin{theorem}[Iterated orbit defect]\label{w06:thm:iterated_orbit_defect}
Let $F_f:X_f\to X_f$ and $F_c:X_c\to X_c$, with coarsening $C:X_f\to X_c$.  Suppose $F_c$ is $q$ Lipschitz.  For a fine orbit starting at $x$, assume
\[
\|\Delta_F(F_f^j x)\|\le\varepsilon_j.
\]
Then
\[
\left\|CF_f^n(x)-F_c^n(Cx)\right\|
\le
\sum_{j=0}^{n-1}q^{n-1-j}\varepsilon_j.
\]
If $0\le q<1$ and every $\varepsilon_j\le\varepsilon$, then
\[
\left\|CF_f^n(x)-F_c^n(Cx)\right\|
\le
\varepsilon\frac{1-q^n}{1-q}.
\]
\end{theorem}

\begin{proof}
Let
\[
e_n=\left\|CF_f^n(x)-F_c^n(Cx)\right\|.
\]
The definition of the defect and the Lipschitz property give
\[
e_{n+1}\le\varepsilon_n+qe_n.
\]
Iterating this recurrence proves the first estimate.  The second is the geometric sum.
\end{proof}

\begin{theorem}[Fixed point stability]\label{w06:thm:fixed_point_stability}
Assume $F_c$ is a contraction with constant $q<1$.  Let $x_f$ and $x_c$ be fixed points of $F_f$ and $F_c$.  If
\[
\|\Delta_F(x_f)\|\le\varepsilon,
\]
then
\[
\|Cx_f-x_c\|
\le
\frac{\varepsilon}{1-q}.
\]
When the defect at $x_f$ is zero, the fixed points are compatible.
\end{theorem}

\begin{proof}
Using the fixed point equations,
\[
\begin{aligned}
\|Cx_f-x_c\|
&\le
\|CF_f(x_f)-F_c(Cx_f)\|
+
\|F_c(Cx_f)-F_c(x_c)\|\\
&\le
\varepsilon+q\|Cx_f-x_c\|.
\end{aligned}
\]
Rearrange.
\end{proof}

\begin{corollary}[Several refinement levels]\label{w06:cor:multilevel_fixed_points}
Let $C_\ell:X_{\ell+1}\to X_\ell$ for $0\le\ell<m$.  Suppose $x_\ell$ is a fixed point at level $\ell$, the coarse map at level $\ell$ has contraction constant $q_\ell<1$, and the adjacent defect at $x_{\ell+1}$ is at most $\varepsilon_\ell$.  Write
\[
C_{a,b}=C_aC_{a+1}\cdots C_{b-1}
\quad\text{for }a<b,
\qquad
C_{a,a}=I.
\]
Then
\[
\|C_{0,m}x_m-x_0\|
\le
\sum_{\ell=0}^{m-1}
\|C_{0,\ell}\|
\frac{\varepsilon_\ell}{1-q_\ell}.
\]
\end{corollary}

\begin{proof}
Insert the intermediate vectors $C_{0,\ell}x_\ell$ and telescope.  Apply \cref{w06:thm:fixed_point_stability} to every adjacent pair.
\end{proof}

\begin{proposition}[Derivative defects]\label{w06:prop:derivative_defects}
Assume $F_f$ and $F_c$ are $r$ times Fr\'echet differentiable and the coarsening maps are bounded and linear.  Then
\[
D\Delta_F(x)
=
C_YDF_f(x)-DF_c(C_Xx)C_X.
\]
For $r\ge2$,
\[
D^r\Delta_F(x)[h_1,\ldots,h_r]
=
C_YD^rF_f(x)[h_1,\ldots,h_r]
-
D^rF_c(C_Xx)[C_Xh_1,\ldots,C_Xh_r].
\]
\end{proposition}

\begin{proof}
Differentiate the defining identity for $\Delta_F$.  The coarsening maps are linear, so their higher derivatives vanish.
\end{proof}

\begin{example}[Sharp affine bound]\label{w06:ex:sharp_affine_bound}
Let $F_c(y)=qy+b$ with $0<q<1$.  Choose a fine fixed point whose coarsening has constant defect $\varepsilon$ in the direction of the scalar state.  The fixed point mismatch is exactly $\varepsilon/(1-q)$.  Thus the constant in \cref{w06:thm:fixed_point_stability} cannot be improved without more information.
\end{example}

\section{Canonical obstruction objects}\label{w06:sec:obstruction_objects}

We begin by isolating the part of a defect that cannot be removed by an allowed linear correction.

\begin{definition}[Linear correction datum]\label{w06:def:linear_correction_datum}
A linear correction datum consists of a homomorphism
\[
D:U\longrightarrow V
\]
and a defect $r\in V$.  A correction is an element $u\in U$ satisfying
\[
Du=-r.
\]
The obstruction class is
\[
\Ob_D(r)=[r]\in\coker D=V/\im D.
\]
\end{definition}

\begin{theorem}[Cokernel obstruction criterion]\label{w06:thm:cokernel_obstruction}
A linear correction exists if and only if
\[
\Ob_D(r)=0.
\]
The quotient map
\[
q_D:V\longrightarrow\coker D
\]
has the following universal property.  If $\varphi:V\to W$ is linear and $\varphi D=0$, then there is a unique linear map
\[
\overline\varphi:\coker D\longrightarrow W
\]
with $\varphi=\overline\varphi q_D$.
\end{theorem}

\begin{proof}
The class of $r$ is zero exactly when $r\in\im D$, which is equivalent to solvability of $Du=-r$.  If $\varphi D=0$, then $\varphi$ vanishes on $\im D$.  It therefore descends uniquely to the quotient.
\end{proof}

The universal property explains why the cokernel is the canonical obstruction object relative to $D$.  Any linear obstruction test that vanishes on correctable defects factors through it.

\begin{keyidea}[title={Canonical obstruction data}]
The residual, the correction map, and the obstruction class are distinct data. The residual is a vector. The correction map specifies which changes are allowed, and its cokernel records the remaining class. Canonicality is relative to that declared correction map. A scalar or orthogonal representative of the class may require further choices or hypotheses.
\end{keyidea}

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=.96\linewidth]{correction_cokernel_plane.pdf}
\caption[A specified correction range]{A specified correction range in $\mathbb R^2$. For $L(a,b)=(a,0)$, the image is the horizontal axis. The defect $(2,3)$ splits into $(2,0)$ in that image and the remaining representative $(0,3)$. Subtracting the image component leaves the same cokernel class. The functional $(x,y)\mapsto y$ vanishes on the correction range and detects the value three. The correction equation $Lu=-(2,3)$ therefore has no solution.}
\label{w06:fig:correction-cokernel-example}
\end{figure}
\par

\begin{theorem}[Naturality of obstruction classes]\label{w06:thm:obstruction_naturality}
Suppose
\[
\begin{array}{ccc}
U & \xrightarrow{D} & V\\
\mathllap{a}\downarrow & & \downarrow\mathrlap{b}\\
U' & \xrightarrow{D'} & V'
\end{array}
\]
is a commuting square.  Then there is a unique induced map
\[
\overline b:\coker D\longrightarrow\coker D'
\]
satisfying
\[
\overline b\,\Ob_D(r)=\Ob_{D'}(br).
\]
\end{theorem}

\begin{proof}
The relation $bD=D'a$ shows that the quotient map $q_{D'}b$ vanishes on $\im D$.  Apply the universal property in \cref{w06:thm:cokernel_obstruction}.
\end{proof}

\begin{theorem}[Packet decomposition of an obstruction]\label{w06:thm:packet_obstruction_decomposition}
Suppose
\[
U=\bigoplus_{\alpha\in I}U_\alpha,
\qquad
V=\bigoplus_{\alpha\in I}V_\alpha,
\]
and $D(U_\alpha)\subseteq V_\alpha$ for every $\alpha$.  Let
\[
D_\alpha:U_\alpha\longrightarrow V_\alpha
\]
be the restriction.  Then
\[
\coker D
\cong
\bigoplus_{\alpha\in I}\coker D_\alpha.
\]
Under this isomorphism, the obstruction class of $r=\sum_\alpha r_\alpha$ is the tuple
\[
\big([r_\alpha]\big)_\alpha.
\]
Hence $r$ is correctable if and only if every packet obstruction vanishes.
\end{theorem}

\begin{proof}
The grading assumption gives
\[
\im D=\bigoplus_\alpha\im D_\alpha.
\]
Taking the quotient of the direct sum by this direct sum of images gives the displayed isomorphism.
\end{proof}

\begin{remark}\label{w06:rem:block_diagonal_needed}
The conclusion of \cref{w06:thm:packet_obstruction_decomposition} requires the correction map to preserve the packets.  Off diagonal correction blocks can couple packet defects.  In that case the full cokernel remains canonical, but it need not split into the separate packet cokernels.
\end{remark}

\begin{proposition}[Projectors on the obstruction quotient]\label{w06:prop:obstruction_quotient_projectors}
Let $(Q_\alpha)_{\alpha\in I}$ be a complete family of pairwise annihilating idempotents on $V$.  Assume
\[
Q_\alpha(\im D)\subseteq\im D
\]
for every $\alpha$.  Then each $Q_\alpha$ induces an idempotent $\overline Q_\alpha$ on $\coker D$, and
\[
\coker D
=
\bigoplus_{\alpha\in I}\overline Q_\alpha(\coker D).
\]
For every defect $r\in V$,
\[
\overline Q_\alpha\Ob_D(r)
=
[Q_\alpha r].
\]
No packet decomposition of the correction space $U$ is required.
\end{proposition}

\begin{proof}
If $v-v'\in\im D$, then
\[
Q_\alpha(v-v')\in\im D.
\]
Hence $[v]\mapsto[Q_\alpha v]$ is well defined on the quotient.  The idempotent, annihilation, and reconstruction identities descend from $V$ to $V/\im D$.  The formula for an obstruction class follows from the definition.
\end{proof}

\subsection{Relative obstruction under coarsening}

Coarsening can erase an obstruction that remains present in the fine problem.  The next exact sequence identifies the part removed by coarsening.

\begin{theorem}[Relative obstruction exact sequence]\label{w06:thm:relative_obstruction_sequence}
Suppose the following diagram of modules commutes and has exact rows:
\[
\begin{array}{ccccccccc}
0&\longrightarrow&U_0&\xrightarrow{i_U}&U_f&\xrightarrow{p_U}&U_c&\longrightarrow&0\\[4pt]
&&\mathllap{D_0}\downarrow&&\mathllap{D_f}\downarrow&&\mathllap{D_c}\downarrow&&\\[4pt]
0&\longrightarrow&V_0&\xrightarrow{i_V}&V_f&\xrightarrow{p_V}&V_c&\longrightarrow&0.
\end{array}
\]
There is a natural exact sequence
\[
\begin{aligned}
0&\longrightarrow\Ker D_0
\longrightarrow\Ker D_f
\longrightarrow\Ker D_c
\xrightarrow{\delta}\coker D_0\\
&\longrightarrow\coker D_f
\longrightarrow\coker D_c
\longrightarrow0.
\end{aligned}
\]
For $u_c\in\Ker D_c$, choose $u_f\in U_f$ with $p_Uu_f=u_c$.  There is a unique $v_0\in V_0$ such that
\[
D_fu_f=i_Vv_0,
\]
and the connecting map is
\[
\delta(u_c)=[v_0].
\]
\end{theorem}

\begin{proof}
Since $D_cu_c=0$, commutativity gives
\[
p_VD_fu_f=D_cp_Uu_f=0.
\]
Exactness of the lower row gives a unique $v_0$ with $D_fu_f=i_Vv_0$.  A different lift has the form $u_f+i_Uu_0$.  The corresponding element of $V_0$ changes by $D_0u_0$, so $[v_0]$ is independent of the lift.

The map $\Ker D_0\to\Ker D_f$ is injective because $i_U$ is injective.  If $u_f\in\Ker D_f$ maps to zero in $U_c$, then $u_f=i_Uu_0$ for a unique $u_0$.  The identity
\[
i_VD_0u_0=D_fi_Uu_0=0
\]
and injectivity of $i_V$ show that $u_0\in\Ker D_0$.  This proves exactness at $\Ker D_f$.

If $u_c$ comes from an element of $\Ker D_f$, one may choose that element as its lift and obtain $\delta(u_c)=0$.  Conversely, if $\delta(u_c)=0$, then $v_0=D_0u_0$ for some $u_0$.  Replacing $u_f$ by $u_f-i_Uu_0$ gives an element of $\Ker D_f$ that maps to $u_c$.  This proves exactness at $\Ker D_c$.

The class $[v_0]\in\coker D_0$ maps to zero in $\coker D_f$ whenever it equals $\delta(u_c)$, since the chosen lift satisfies $i_Vv_0=D_fu_f$.  Conversely, if $i_Vv_0=D_fu_f$, then $u_c=p_Uu_f$ lies in $\Ker D_c$ and $\delta(u_c)=[v_0]$.  This proves exactness at $\coker D_0$.

If a class in $\coker D_f$ comes from $\coker D_0$, its image in $\coker D_c$ is zero.  Conversely, suppose $[v_f]$ maps to zero in $\coker D_c$.  Choose $u_c$ with $D_cu_c=p_Vv_f$ and lift it to $u_f\in U_f$.  Then
\[
p_V(v_f-D_fu_f)=0,
\]
so $v_f-D_fu_f=i_Vv_0$ for some $v_0\in V_0$.  Thus $[v_f]$ comes from $[v_0]$.  Surjectivity at the last term follows from surjectivity of $p_V$.
\end{proof}

\begin{corollary}[Coarse vanishing and fine vanishing]\label{w06:cor:coarse_fine_obstruction}
Let $[r_f]\in\coker D_f$.  If its image in $\coker D_c$ is zero, then $[r_f]$ comes from $\coker D_0$.  Coarse vanishing therefore means that the fine obstruction is supported in information removed by coarsening.  It does not imply $[r_f]=0$.
\end{corollary}

\begin{proof}
This is exactness of the sequence in \cref{w06:thm:relative_obstruction_sequence} at $\coker D_f$.
\end{proof}

\begin{example}[A fine obstruction erased by coarsening]\label{w06:ex:coarse_cancellation}
Take all three correction spaces to be zero.  Let
\[
V_f=\bbk^2,
\qquad
V_c=\bbk,
\qquad
p_V(x,y)=x+y,
\]
and let
\[
V_0=\Ker p_V=\Span\{(1,-1)\}.
\]
The fine defect $(1,-1)$ is a nonzero class in $\coker D_f=V_f$, while its coarse image is zero.  The class comes from $\coker D_0=V_0$, exactly as \cref{w06:cor:coarse_fine_obstruction} predicts.
\end{example}

The same construction has a cohomological form.

\begin{definition}[Mapping cone]\label{w06:def:mapping_cone}
Let $D:C^\bullet\to E^\bullet$ be a cochain map.  Its mapping cone is
\[
\Cone(D)^n=E^n\oplus C^{n+1}
\]
with differential
\[
d_{\Cone}(e,c)=(d_Ee+Dc,-d_Cc).
\]
\end{definition}

\begin{theorem}[Cohomological obstruction through the cone]\label{w06:thm:cone_obstruction}
Let $e\in E^n$ satisfy $d_Ee=0$.  The class of $(e,0)$ in
\[
H^n(\Cone(D))
\]
vanishes if and only if the class $[e]\in H^n(E)$ lies in the image of
\[
H^n(D):H^n(C)\longrightarrow H^n(E).
\]
When $C$ and $E$ are concentrated in degree zero,
\[
H^0(\Cone(D))\cong\coker D.
\]
\end{theorem}

\begin{proof}
The class of $(e,0)$ vanishes exactly when there are $e'\in E^{n-1}$ and $c\in C^n$ with
\[
(e,0)=d_{\Cone}(e',c).
\]
This means
\[
e=d_Ee'+Dc,
\qquad
d_Cc=0.
\]
Equivalently, $[e]=H^n(D)[c]$.  The degree zero statement follows directly from the definition of the cone differential.
\end{proof}

\begin{corollary}[Packet obstruction complexes]\label{w06:cor:packet_obstruction_complexes}
If $C^\bullet$ and $E^\bullet$ split into finite packet subcomplexes and $D$ preserves those packets, then $\Cone(D)$ splits into packet subcomplexes and
\[
H^n(\Cone(D))
\cong
\bigoplus_\alpha H^n(\Cone(D_\alpha)).
\]
\end{corollary}

\begin{proof}
Both the cone and its cohomology commute with finite direct sums.
\end{proof}

\begin{example}[A two component obstruction]\label{w06:ex:two_component_obstruction}
Let
\[
D:\bbk\longrightarrow\bbk^2,
\qquad
D(t)=(t,t).
\]
The cokernel is one dimensional.  The defect $(a,b)$ is correctable exactly when $a=b$.  The obstruction can be represented by $a-b$, but this scalar representative depends on a choice of isomorphism from the cokernel to $\bbk$.  The quotient class itself is canonical.
\end{example}

%
\section{Split Hilbert obstructions and nonlinear correction}\label{w06:sec:split_obstruction}

The quotient obstruction has a concrete orthogonal representative when the correction map acts between Hilbert spaces and has closed range. The Hilbert and Banach space results below are analytic extensions of the finite calculus. They use the stated analytic hypotheses and lie outside the finite formal contract.

\begin{theorem}[Orthogonal obstruction projector]\label{w06:thm:orthogonal_obstruction}
Let $D:H_1\to H_2$ be a bounded operator between Hilbert spaces with closed range.  Let $D^\dagger$ be its Moore Penrose inverse.  Then
\[
P_{\mathrm{ob}}=I_{H_2}-DD^\dagger
\]
is the orthogonal projector onto
\[
(\im D)^\perp=\Ker D^*.
\]
For $r\in H_2$, the following are equivalent:
\begin{enumerate}
\item $Du=-r$ is solvable
\item $[r]=0$ in $\coker D$
\item $P_{\mathrm{ob}}r=0$.
\end{enumerate}
When these conditions hold, $-D^\dagger r$ is the least norm correction.  For every $r$,
\[
\dist(r,\im D)=\|P_{\mathrm{ob}}r\|.
\]
\end{theorem}

\begin{proof}
Closed range gives the orthogonal decomposition
\[
H_2=\im D\oplus\Ker D^*.
\]
The Moore Penrose identities show that $DD^\dagger$ is the orthogonal projector onto $\im D$.  The stated equivalences and distance formula follow from this decomposition.  The least norm property is the standard characterization of $D^\dagger r$.
\end{proof}

Once the defect lies in the range, nonlinear correction still requires control of the nonlinear term. The next theorem gives that control through a bounded right inverse and a contraction estimate.

\begin{theorem}[Right inverse correction theorem]\label{w06:thm:right_inverse_correction}
Let $D:X\to Y$ be a bounded linear map between Banach spaces.  Assume $Z=\im D$ is closed and there is a bounded linear right inverse
\[
R:Z\longrightarrow X,
\qquad
DR=I_Z.
\]
Put $X_R=R(Z)$.  Let
\[
N:\overline B_\rho(0)\cap X_R\longrightarrow Z
\]
be $L$ Lipschitz.  Let $y\in Z$ and put
\[
q=\|R\|L.
\]
Assume $q<1$ and
\[
\|R(y-N(0))\|
\le
(1-q)\rho.
\]
Then the equation
\[
Dx+N(x)=y
\]
has a unique solution in $\overline B_\rho(0)\cap X_R$.
\end{theorem}

\begin{proof}
The space $X_R$ is closed.  Indeed, if $Rz_n\to x$, then $z_n=DRz_n\to Dx$, so $x=R(Dx)$.  Define
\[
\Psi(x)=R(y-N(x)).
\]
This map takes $X_R$ to itself.  For $x\in\overline B_\rho(0)\cap X_R$,
\[
\begin{aligned}
\|\Psi(x)\|
&\le
\|R(y-N(0))\|
+
\|R\|\,\|N(x)-N(0)\|\\
&\le
(1-q)\rho+q\rho
=\rho.
\end{aligned}
\]
Also,
\[
\|\Psi(x)-\Psi(x')\|
\le q\|x-x'\|.
\]
The contraction mapping theorem gives a unique fixed point in the stated set.  Applying $D$ to the fixed point identity gives the equation.  Conversely, a solution in $X_R$ equals $R(Dx)$ and is therefore a fixed point of $\Psi$.
\end{proof}

\begin{keyidea}[title={The hypotheses behind correction}]
Closed range gives the obstruction an orthogonal representative in the Hilbert setting. A bounded right inverse chooses a correction slice. In the nonlinear theorem, the target and the nonlinear term both lie in the range, and the Lipschitz bound makes the correction map a contraction on the chosen ball. The uniqueness statement concerns the chosen ball within that correction slice.
\end{keyidea}

\begin{corollary}[Stability with respect to the target]\label{w06:cor:correction_stability}
Under the hypotheses of \cref{w06:thm:right_inverse_correction}, let $x$ and $x'$ be the fixed points associated with targets $y$ and $y'$.  If both fixed point maps preserve the same ball, then
\[
\|x-x'\|
\le
\frac{\|R\|}{1-q}\|y-y'\|.
\]
\end{corollary}

\begin{proof}
Subtract the two fixed point equations and use the Lipschitz bound for $N$:
\[
\|x-x'\|
\le
\|R\|\|y-y'\|+q\|x-x'\|.
\]
\end{proof}

Lyapunov Schmidt reduction separates the equation into two parts. The implicit function theorem solves the range component, leaving an equation in the obstruction space. Standard accounts of this reduction appear in \cite{w06:Kielhoefer2012,w06:Zeidler1986}.

\begin{theorem}[Local Lyapunov Schmidt reduction]\label{w06:thm:lyapunov_schmidt}
Let $\mathcal U\subseteq X$ be an open neighborhood of zero and let $F:\mathcal U\to Y$ be a $C^r$ map between Banach spaces with $r\ge1$, $F(0)=0$, and $L=DF(0)$.  Assume there are closed decompositions
\[
X=K\oplus X_1,
\qquad
Y=R\oplus O,
\]
where $K=\Ker L$, $R=\im L$, and
\[
L_1=L|_{X_1}:X_1\longrightarrow R
\]
is a Banach space isomorphism.  Let $\pi_R$ and $\pi_O$ be the two projections on $Y$.  Then there are neighborhoods $U_K\subseteq K$ and $U_1\subseteq X_1$ of zero and a unique $C^r$ map
\[
\psi:U_K\longrightarrow U_1
\]
with $\psi(0)=0$ such that
\[
\pi_RF(k+\psi(k))=0
\]
for every $k\in U_K$.  After the neighborhoods are made smaller if needed, the solutions of $F(x)=0$ near zero are exactly the points
\[
x=k+\psi(k)
\]
for which the reduced obstruction map
\[
\kappa(k)=\pi_OF(k+\psi(k))
\]
vanishes.  At the base point,
\[
D\psi(0)=0,
\qquad
D\kappa(0)=0.
\]
\end{theorem}

\begin{proof}
Define
\[
G(k,x_1)=\pi_RF(k+x_1).
\]
The derivative of $G$ in the $X_1$ variable at $(0,0)$ is $L_1$, which is invertible.  The implicit function theorem gives the unique map $\psi$.  Every nearby $x$ has a unique decomposition $x=k+x_1$.  The range equation forces $x_1=\psi(k)$, and the remaining equation is precisely $\kappa(k)=0$.

Differentiate $G(k,\psi(k))=0$ at zero.  Since $L$ vanishes on $K$, one obtains $L_1D\psi(0)=0$, hence $D\psi(0)=0$.  Finally,
\[
D\kappa(0)=\pi_OL|_K=0.
\]
\end{proof}

\begin{corollary}[Quadratic reduced obstruction]\label{w06:cor:quadratic_reduced_obstruction}
Assume the hypotheses of \cref{w06:thm:lyapunov_schmidt} with $r\ge2$.  For $k_1,k_2\in K$,
\[
D^2\kappa(0)[k_1,k_2]
=
\pi_O D^2F(0)[k_1,k_2].
\]
\end{corollary}

\begin{proof}
Differentiate $\kappa(k)=\pi_OF(k+\psi(k))$ twice.  The terms containing $D\psi(0)$ vanish.  The term containing $D^2\psi(0)$ is multiplied by $\pi_OL$, which is zero because $L(X)=R$.
\end{proof}

\begin{example}[A purely quadratic obstruction]\label{w06:ex:pure_quadratic_obstruction}
Let
\[
F(x,y)=(y,x^2)
\]
on $\mathbb R^2$.  At the origin,
\[
L(h,k)=(k,0).
\]
The kernel is the $x$ axis, the range is the first output axis, and the cokernel is the second output axis.  The range equation forces $y=0$.  The reduced obstruction map is
\[
\kappa(x)=x^2.
\]
The linear obstruction vanishes for every kernel direction, but the nonlinear equation still has only the solution $x=0$ near the origin.
\end{example}

\begin{remark}\label{w06:rem:higher_obstruction}
The reduced map $\kappa$ begins at quadratic order.  This is why vanishing of the first-order cokernel class need not settle a nonlinear problem.  Higher terms can produce a genuine obstruction on the kernel directions.
\end{remark}

\section{Filtered lifting}\label{w06:sec:filtered_lifting}

Let $X$ and $Y$ be modules with decreasing filtrations
\[
X=F^0X\supseteq F^1X\supseteq\cdots,
\qquad
Y=F^0Y\supseteq F^1Y\supseteq\cdots.
\]
Assume both are separated and complete for their filtration topologies.  Let $\Phi:X\to Y$ be continuous and filtration congruence preserving in the sense that
\[
h\in F^mX
\quad\Longrightarrow\quad
\Phi(x+h)-\Phi(x)\in F^mY
\]
for every $x\in X$ and every $m$.  This condition makes the statement $\Phi(x)\in F^mY$ depend only on the class of $x$ modulo $F^mX$.

Suppose $x_m$ satisfies
\[
\Phi(x_m)\in F^mY.
\]
Assume that corrections $h\in F^mX$ obey a first-order congruence
\[
\Phi(x_m+h)
\equiv
\Phi(x_m)+L_mh
\pmod{F^{m+1}Y},
\]
where $L_m:F^mX\to F^mY$ is a module homomorphism satisfying
\[
L_m(F^{m+1}X)\subseteq F^{m+1}Y
\]
and therefore induces
\[
\overline L_m:
F^mX/F^{m+1}X
\longrightarrow
F^mY/F^{m+1}Y.
\]

At depth $m$, only the associated graded correction is visible. The cokernel below has finite length whenever the target graded piece has finite length, even if the completed problem is infinite. Vanishing of the depth obstruction decides whether the current approximation can be improved by one level. When the graded pieces are finite, the branching count below applies. Finite length alone does not imply finite cardinality.

\begin{definition}[Depth obstruction]\label{w06:def:depth_obstruction}
The depth $m$ obstruction of $x_m$ is
\[
\Ob_m(x_m)
=
[\Phi(x_m)]
\in
\coker\overline L_m,
\]
where $\Phi(x_m)$ is first viewed in $F^mY/F^{m+1}Y$.
\end{definition}

\begin{theorem}[One step lifting criterion]\label{w06:thm:one_step_lifting}
The approximation $x_m$ has a correction $h_m\in F^mX$ such that
\[
\Phi(x_m+h_m)\in F^{m+1}Y
\]
if and only if
\[
\Ob_m(x_m)=0.
\]
When a correction exists, the set of its classes in
\[
F^mX/F^{m+1}X
\]
is a coset of $\Ker\overline L_m$.  If the graded pieces are vector spaces, this coset is an affine space.
\end{theorem}

\begin{proof}
The next depth condition is equivalent to
\[
\overline L_m[h_m]
=-[\Phi(x_m)]
\]
in $F^mY/F^{m+1}Y$.  This is solvable exactly when the displayed defect has zero cokernel class.  If $h_m$ and $h_m'$ are two solutions, their difference lies in $\Ker\overline L_m$.  Adding an element of the kernel to one solution gives another, so the solution set is a coset of the kernel.
\end{proof}

\begin{corollary}[Finite branching count]\label{w06:cor:finite_branch_count}
Suppose the graded pieces are finite vector spaces over a finite field.  If the depth obstruction vanishes, then the number of correction classes at depth $m$ is
\[
|\Ker\overline L_m|.
\]
If the obstruction does not vanish, the number is zero.
\end{corollary}

\begin{proof}
A nonempty affine space over a finite vector space has the same number of elements as that vector space.
\end{proof}

\begin{lemma}[Well-defined lift classes]\label{w06:lem:well_defined_lift_classes}
Under the filtration congruence assumption, the condition
\[
\Phi(x)\in F^mY
\]
depends only on the class of $x$ in $X/F^mX$.  Fix a representative $x_m$ of a depth $m$ class.  The map
\[
[h]\longmapsto[x_m+h]_{m+1}
\]
identifies correction classes $[h]\in F^mX/F^{m+1}X$ with the classes at depth $m+1$ that reduce to $[x_m]_m$.  Under this identification, the solutions of the associated graded correction equation in \cref{w06:thm:one_step_lifting} are exactly the children whose defect lies in $F^{m+1}Y$.  A different representative of the same parent gives a translated parametrization of the same set of children.
\end{lemma}

\begin{proof}
If $x'-x\in F^mX$, then filtration congruence preservation gives
\[
\Phi(x')-\Phi(x)\in F^mY.
\]
Thus one defect lies in $F^mY$ exactly when the other does.  If $h-h'\in F^{m+1}X$, then $x_m+h$ and $x_m+h'$ define the same depth $m+1$ class.  Conversely, two depth $m+1$ classes reducing to $[x_m]_m$ differ from $x_m$ by elements of $F^mX$, and they are equal precisely when those elements agree modulo $F^{m+1}X$.  The first-order congruence shows that such a child has defect in $F^{m+1}Y$ exactly when its correction class solves the associated graded equation.  Replacing $x_m$ by another representative translates the correction coordinate by an element of $F^mX/F^{m+1}X$ and leaves the child classes themselves unchanged.
\end{proof}

\begin{definition}[Lift tree]\label{w06:def:lift_tree}
Fix an initial approximation.  A vertex at depth $m$ is a class $[x]_m\in X/F^mX$ with $\Phi(x)\in F^mY$ that reduces to the fixed initial class.  A depth $m+1$ vertex is joined to its reduction in $X/F^mX$.  By \cref{w06:lem:well_defined_lift_classes}, this rooted graph is independent of the chosen representatives.  It is called the lift tree.
\end{definition}

\begin{theorem}[Finitely branching lift tree]\label{w06:thm:finitely_branching_lift_tree}
Assume every level of the lift tree is nonempty and every vertex has only finitely many children.  Then the tree contains an infinite branch.  If $X$ and $Y$ are separated and complete and $\Phi$ is continuous, that branch determines an exact solution of $\Phi(x)=0$.
\end{theorem}

\begin{proof}
The first assertion is K\"onig's infinity argument.  The root has finitely many children.  Since vertices occur at arbitrarily large depths, at least one child has descendants at arbitrarily large depths.  Choose such a child and repeat the argument at every chosen vertex.  This gives one compatible vertex at each depth.

Choose representatives recursively.  Once $x_m$ represents the selected depth $m$ vertex, choose a representative $x_{m+1}$ of its selected child with
\[
x_{m+1}-x_m\in F^mX.
\]
The resulting sequence is Cauchy for the filtration topology.  Each representative satisfies $\Phi(x_m)\in F^mY$.  The conclusion now follows from \cref{w06:thm:complete_filtered_lifting}.
\end{proof}

\begin{corollary}[Unique lift branch]\label{w06:cor:unique_lift_branch}
Suppose an initial approximation is fixed, every depth obstruction vanishes along its descendants, and every map $\overline L_m$ has zero kernel.  Then at most one compatible lift branch extends the initial approximation.
\end{corollary}

\begin{proof}
By \cref{w06:thm:one_step_lifting}, the correction classes at each depth form a coset of $\Ker\overline L_m$.  A zero kernel leaves at most one correction class, so induction gives at most one branch.
\end{proof}

\begin{theorem}[Complete filtered lifting]\label{w06:thm:complete_filtered_lifting}
Assume there is a compatible sequence
\[
x_{m+1}\equiv x_m\pmod{F^mX}
\]
with
\[
\Phi(x_m)\in F^mY
\]
for every $m$.  Then $x_m$ converges to an element $x_\infty\in X$ and
\[
\Phi(x_\infty)=0.
\]
In particular, if the obstruction vanishes at every depth and compatible corrections are chosen, an exact solution exists.
\end{theorem}

\begin{proof}
For every fixed $r$, the congruences imply
\[
x_n-x_m\in F^rX
\]
whenever $n\ge m\ge r$.  Thus $(x_m)$ is Cauchy for the filtration topology.  Completeness gives a limit $x_\infty$.

Fix $r$.  For every $m\ge r$, one has $\Phi(x_m)\in F^mY\subseteq F^rY$.  The submodule $F^rY$ is open and therefore closed in the filtration topology.  Continuity of $\Phi$ gives $\Phi(x_m)\to\Phi(x_\infty)$, so $\Phi(x_\infty)\in F^rY$.  Since this holds for every $r$ and $Y$ is separated,
\[
\Phi(x_\infty)\in\bigcap_rF^rY=0.
\]
\end{proof}

\begin{theorem}[Naturality of filtered obstructions]\label{w06:thm:filtered_obstruction_naturality}
Suppose a morphism of filtered lifting problems sends $x_m$ to $x_m'$, intertwines $L_m$ with $L_m'$, and sends $\Phi(x_m)$ to $\Phi'(x_m')$ on the associated graded pieces.  Then the induced cokernel map sends
\[
\Ob_m(x_m)
\quad\text{to}\quad
\Ob_m'(x_m').
\]
\end{theorem}

\begin{proof}
Apply \cref{w06:thm:obstruction_naturality} to the induced commuting square on the depth $m$ graded pieces.
\end{proof}

\begin{example}[Three lifting outcomes]\label{w06:ex:three_lifting_outcomes}
The scalar equation $x^2-2=0$ at $x=3$ modulo $7$ has invertible derivative.  It has one correction modulo $49$ and gives $x=10$ modulo $49$.

For $x^2-3=0$ at $x=0$ modulo $3$, the derivative is zero and the defect class is nonzero.  No correction exists.

For $x^2=0$ at $x=0$ modulo $3$, the derivative and defect both vanish.  Every correction digit lies in the kernel, so the lift branches.
\end{example}

\begin{proposition}[Maurer Cartan lifting obstruction]\label{w06:prop:maurer_cartan_lifting}
Let $\Lcal$ be a complete filtered differential graded Lie algebra over a ring in which two is invertible.  Assume
\[
dF^i\Lcal\subseteq F^i\Lcal,
\qquad
[F^i\Lcal,F^j\Lcal]\subseteq F^{i+j}\Lcal.
\]
For a degree one element $\eta$, put
\[
\Omega(\eta)=d\eta+\frac12[\eta,\eta].
\]
Suppose $\Omega(\eta)\in F^m\Lcal^2$ with $m\ge1$.  For every $h\in F^m\Lcal^1$,
\[
\Omega(\eta+h)
\equiv
\Omega(\eta)+d_\eta h
\pmod{F^{m+1}\Lcal^2},
\qquad
d_\eta=d+[\eta,\mathord\cdot].
\]
The obstruction to improving $\eta$ by one depth is therefore the class of $\Omega(\eta)$ in the cokernel of
\[
\gr^m(d_\eta):
\gr^m\Lcal^1
\longrightarrow
\gr^m\Lcal^2.
\]
\end{proposition}

\begin{proof}
Direct expansion gives
\[
\Omega(\eta+h)
=
\Omega(\eta)+dh+[\eta,h]+\frac12[h,h].
\]
The filtration rule places $[h,h]$ in $F^{2m}\Lcal^2$, which is contained in $F^{m+1}\Lcal^2$ because $m\ge1$.  The congruence follows.  The last statement is \cref{w06:thm:one_step_lifting} applied to the induced graded correction map.
\end{proof}

\section{Filtered obstruction complexes}\label{w06:sec:obstruction_spectral_sequence}

A direct packet decomposition splits a complex into independent pieces, so cohomology splits packet by packet. A filtration retains relations between depths. Its associated graded cohomology can contain classes that disappear on later pages of a spectral sequence.

There are therefore two ways for fine obstruction data to give zero total obstruction. Each fine class may already vanish, or later differentials may remove nonzero classes through compatibility between depths. Only the first mechanism occurs in a direct sum of subcomplexes. A filtration can exhibit both.

\begin{standardfact}[Spectral sequence of a finite filtered complex]\label{w06:fact:filtered_spectral_sequence}
Let $C^\bullet$ be a cochain complex with a finite decreasing filtration by subcomplexes
\[
C^\bullet=F^0C^\bullet\supseteq F^1C^\bullet\supseteq\cdots\supseteq F^{N+1}C^\bullet=0.
\]
There is a natural spectral sequence with
\[
E_0^{p,q}=\gr^pC^{p+q},
\qquad
E_1^{p,q}=H^{p+q}(\gr^pC^\bullet),
\]
which converges to the associated graded object of $H^{p+q}(C^\bullet)$ with its induced filtration.  A filtered cochain map induces a morphism of spectral sequences.
\end{standardfact}

This is the standard construction for a filtered complex, in the form given in \cite{w06:Weibel1994,w06:McCleary2001}. When $C^\bullet$ is a correction or deformation complex, the groups on its pages can be read as graded obstruction candidates. For an arbitrary filtered complex, they are cohomology classes of the associated graded problem.

\begin{interpretation}[title={Lifting and survival answer different questions}]
A depth obstruction tests whether a chosen approximation admits one further correction. A spectral sequence follows cohomology classes of a filtered complex through later differentials. Turning successive corrections into an exact solution also uses compatible choices, completeness, continuity, and separatedness.
\end{interpretation}

\begin{proposition}[Fine obstruction survival]\label{w06:prop:fine_obstruction_survival}
A class on the first page contributes to the total obstruction only if it is represented by a permanent cycle, so it is neither killed nor identified as a boundary on any later page.  If the spectral sequence degenerates at the first page, then $H^n(C^\bullet)=0$ exactly when $E_1^{p,n-p}=0$ for every $p$.
\end{proposition}

\begin{proof}
Convergence identifies the last page with the associated graded object of the total cohomology.  A first page class contributes to that object exactly when it determines a nonzero class on the last page.  If the sequence degenerates at the first page, the associated graded pieces of $H^n(C^\bullet)$ are the groups $E_1^{p,n-p}$.  A finite filtered module is zero exactly when all its associated graded pieces are zero.
\end{proof}

\begin{corollary}[Direct packet complexes]\label{w06:cor:direct_packet_no_cancellation}
Suppose
\[
C^\bullet=\bigoplus_{\alpha\in I}C_\alpha^\bullet
\]
is a finite direct sum of subcomplexes.  Then
\[
H^n(C^\bullet)
\cong
\bigoplus_{\alpha\in I}H^n(C_\alpha^\bullet).
\]
A total cohomology class vanishes if and only if every packet class vanishes.
\end{corollary}

\begin{proof}
The differential acts independently on the summands.  Kernels and images therefore split as finite direct sums, and so does their quotient.
\end{proof}

\begin{example}[A fine class killed at the next page]\label{w06:ex:spectral_cancellation}
Let $C^0=\bbk x$ and $C^1=\bbk y$, with differential $d(x)=y$.  Give $C^0$ the filtration
\[
F^0C^0=\bbk x,
\qquad
F^1C^0=0,
\]
and give $C^1$ the filtration
\[
F^0C^1=F^1C^1=\bbk y,
\qquad
F^2C^1=0.
\]
The associated graded differential is zero in the relevant positions, so both $x$ and $y$ give nonzero classes on the next page.  The next differential sends the class of $x$ to the class of $y$.  The total complex is acyclic.  Thus nonzero fine obstruction classes can cancel through a later refinement differential.
\end{example}

\begin{remark}\label{w06:rem:spectral_sequence_meaning}
The spectral sequence does not guarantee that a total obstruction vanishes.  It records which fine classes survive and which are removed by compatibility across depths.
\end{remark}

\section{Nonlinear elimination}\label{w06:sec:nonlinear_elimination}

Let $U,V,Y_P,Y_Q$ be Banach spaces. On an open neighborhood of $(u_0,v_0)\in U\times V$, split the variables and equations as
\[
x=(u,v),
\qquad
F(u,v)=
\begin{pmatrix}
F_P(u,v)\\
F_Q(u,v)
\end{pmatrix}.
\]
Assume $F$ takes values in $Y_P\times Y_Q$, is twice continuously Fr\'echet differentiable near $(u_0,v_0)$, satisfies $F_Q(u_0,v_0)=0$, and
\[
A=D_vF_Q(u_0,v_0)
\]
is a Banach space isomorphism from $V$ to $Y_Q$. The implicit function theorem gives a local map $v=\varphi(u)$, with $\varphi(u_0)=v_0$, satisfying
\[
F_Q(u,\varphi(u))=0.
\]
Define the reduced equation
\[
R(u)=F_P(u,\varphi(u)).
\]

\begin{theorem}[Exact local elimination]\label{w06:thm:exact_local_elimination}
After the neighborhoods are chosen small enough, the equation
\[
F(u,v)=0
\]
is equivalent to
\[
v=\varphi(u)
\qquad\text{and}\qquad
R(u)=0.
\]
Thus eliminating the hidden variable loses no local solutions.
\end{theorem}

\begin{proof}
The hidden equation $F_Q(u,v)=0$ has the unique local solution $v=\varphi(u)$ by the implicit function theorem.  After this identity is imposed, the remaining component of $F$ is exactly $R(u)$.
\end{proof}

\begin{theorem}[Nonlinear Schur derivative]\label{w06:thm:schur_derivative}
At $(u_0,v_0)$,
\[
DR
=
D_uF_P
-
D_vF_P A^{-1}D_uF_Q.
\]
\end{theorem}

\begin{proof}
Differentiate $F_Q(u,\varphi(u))=0$:
\[
D_uF_Q+A D\varphi=0.
\]
Thus
\[
D\varphi=-A^{-1}D_uF_Q.
\]
Substitute this into
\[
DR=D_uF_P+D_vF_PD\varphi.
\]
\end{proof}

\begin{interpretation}[title={The hidden variable still contributes}]
The reduced derivative includes the response of the hidden variable to a retained variation. That response travels through the inverse hidden derivative and then back into the retained equation. The Schur term records this contribution. Its use depends on the hidden derivative being invertible, as required in the local elimination setup.
\end{interpretation}

The second derivative records how this response enters the first nonlinear feedback from the hidden variables.

\begin{theorem}[Second Schur derivative]\label{w06:thm:schur_second_derivative}
For retained directions $h,k$, set
\[
\widehat h=(h,D\varphi h),
\qquad
\widehat k=(k,D\varphi k).
\]
Then
\[
D^2\varphi[h,k]
=
-A^{-1}D^2F_Q[\widehat h,\widehat k]
\]
and
\[
D^2R[h,k]
=
D^2F_P[\widehat h,\widehat k]
-
D_vF_P A^{-1}D^2F_Q[\widehat h,\widehat k].
\]
All derivatives on the right are evaluated at $(u_0,v_0)$.
\end{theorem}

\begin{proof}
Differentiate the identity $F_Q(u,\varphi(u))=0$ twice.  The chain rule gives
\[
D^2F_Q[\widehat h,\widehat k]
+A D^2\varphi[h,k]
=0.
\]
This proves the first formula.  Differentiate $R(u)=F_P(u,\varphi(u))$ twice and substitute the first formula.
\end{proof}

\begin{corollary}[Packet jets of the reduced equation]\label{w06:cor:reduced_packet_jets}
If the retained and hidden spaces carry packet systems, then the first and second packet jets of $R$ are obtained by projecting the formulas in \cref{w06:thm:schur_derivative,w06:thm:schur_second_derivative}.  Hidden packet feedback is carried by the factors involving $A^{-1}$.
\end{corollary}

\begin{proof}
Apply the packet projectors to the input and output slots of the two derivative formulas.
\end{proof}

\begin{example}[Two retained variables and one hidden variable]\label{w06:ex:finite_schur}
Suppose the derivative of $F$ at a solution has block form
\[
DF=
\begin{pmatrix}
A&B\\
C&D
\end{pmatrix},
\]
where $D$ is invertible.  Eliminating the hidden variable replaces the retained derivative $A$ by
\[
A-BD^{-1}C.
\]
The feedback term is exact.  Keeping only $A$ would ignore the path from retained variables into the hidden variable and back.
\end{example}

\begin{remark}\label{w06:rem:elimination_vs_obstruction}
Elimination and obstruction reduction address different situations.  The Schur formula assumes that the hidden derivative is invertible.  Lyapunov Schmidt reduction allows a nontrivial kernel and cokernel, then leaves a reduced obstruction equation on the kernel directions.
\end{remark}

\section{Finite transport and holonomy}\label{w06:sec:finite_holonomy}

Let $\Gamma=(V,E)$ be a finite connected graph and fix a vector space $X$.  At every vertex take one labeled copy of $X$.  Every oriented edge $u\to v$ carries an invertible transport
\[
T_{vu}\in\operatorname{GL}(X),
\qquad
T_{uv}=T_{vu}^{-1}.
\]
Equivalently, one may begin with separate but isomorphic vertex fibers and choose one frame in each fiber.  The matrices below are then the transports in those frames.  For a path $\gamma=(v_0,\ldots,v_r)$, set
\[
T_\gamma
=
T_{v_rv_{r-1}}\cdots T_{v_1v_0}.
\]
For a loop, this product is its holonomy. In the based loop group, $\gamma_2\gamma_1$ means first traverse $\gamma_1$ and then $\gamma_2$, so $T_{\gamma_2\gamma_1}=T_{\gamma_2}T_{\gamma_1}$.  Standard graph terminology may be found in \cite{w06:GrossTucker1987}.

An invertible map on each edge supplies the local transport data. A global frame must make these maps agree around every cycle. A spanning tree has no cycles, so a gauge can make every tree transport the identity. Each remaining edge closes a loop and retains that loop's holonomy.

\begin{definition}[Gauge change]\label{w06:def:gauge_change}
A gauge is a family $G_v\in\operatorname{GL}(X)$.  It changes the edge transports to
\[
T'_{vu}=G_vT_{vu}G_u^{-1}.
\]
\end{definition}

\begin{proposition}[Gauge covariance]\label{w06:prop:gauge_covariance}
For a loop $\gamma$ based at $v_0$,
\[
\Hol'(\gamma)
=
G_{v_0}\Hol(\gamma)G_{v_0}^{-1}.
\]
Thus the conjugacy class of each loop holonomy is gauge invariant.
\end{proposition}

\begin{proof}
Every intermediate gauge factor cancels with its inverse.  The initial and terminal factors remain at the base vertex.
\end{proof}

\begin{theorem}[Spanning tree normalization]\label{w06:thm:tree_normalization}
Choose a root and a spanning tree $\Tcal$ of $\Gamma$.  There is a gauge in which every tree edge transport is the identity.  In that gauge, the transport on each edge outside the tree is the holonomy of its fundamental cycle, with the orientation used to define that cycle.
\end{theorem}

\begin{proof}
Set the gauge at the root to the identity.  Propagate gauges along the unique tree paths so that every tree edge becomes the identity.  An edge outside the tree closes one fundamental cycle.  Since every tree factor is now the identity, the remaining edge transport is the cycle product.
\end{proof}

\begin{theorem}[Cycle gluing criterion]\label{w06:thm:cycle_gluing}
There are vertex coordinates in which every edge transport is the identity if and only if every fundamental cycle holonomy is the identity.
\end{theorem}

\begin{proof}
If all edge transports are identity maps, every loop product is the identity.  Conversely, use \cref{w06:thm:tree_normalization}.  Identity fundamental holonomy forces every edge outside the tree to become the identity as well.
\end{proof}

\begin{corollary}[Number of independent cycle tests]\label{w06:cor:cycle_number}
For a connected graph with $|V|$ vertices and $|E|$ unoriented edges, a spanning tree leaves
\[
|E|-|V|+1
\]
fundamental cycle holonomies.
\end{corollary}

\begin{proof}
A spanning tree has $|V|-1$ edges.  Every remaining edge creates one fundamental cycle.
\end{proof}

\subsection{Intertwining two transport systems}

Let $A$ be a transport system on copies of a fixed vector space $V_0$, and let $B$ be a transport system on copies of a fixed vector space $W_0$.  Fix a root $r$ and an isomorphism
\[
U_r:V_0\longrightarrow W_0.
\]

\begin{theorem}[Fundamental holonomy intertwining criterion]\label{w06:thm:holonomy_intertwining}
The following conditions are equivalent.
\begin{enumerate}
\item There is a family of isomorphisms $U_v:V_0\to W_0$ with the prescribed root value $U_r$ and satisfying
\[
U_vA_{vu}=B_{vu}U_u
\]
for every oriented edge $u\to v$.
\item For every fundamental loop $\gamma$ based at $r$,
\[
U_r\Hol_A(\gamma)=\Hol_B(\gamma)U_r.
\]
\item The same identity holds for every loop based at $r$.
\end{enumerate}
When these conditions hold, the family $(U_v)$ is uniquely determined by $U_r$.
\end{theorem}

\begin{proof}
If the edge intertwiners exist, multiply their equations around a loop.  Every intermediate vertex map cancels.  This proves that the first condition implies the third, and the third implies the second.

Conversely, choose a spanning tree.  Starting from $U_r$, propagate $U_v$ along the unique tree path by the rule
\[
U_v=B_{vu}U_uA_{vu}^{-1}
\]
on every tree edge.  This is the only possible extension satisfying the tree edge equations.  An edge outside the tree closes one fundamental loop.  Its intertwining equation holds exactly when $U_r$ intertwines the two corresponding fundamental holonomies.  The second condition therefore supplies every remaining edge equation.  Uniqueness follows from propagation along the tree.
\end{proof}

\begin{corollary}[Scalar holonomy bridge]\label{w06:cor:scalar_holonomy_bridge}
Suppose every vertex space is one dimensional.  Two transport systems are gauge equivalent if and only if their holonomies agree on a fundamental cycle basis.
\end{corollary}

\begin{proof}
Choose a nonzero root isomorphism.  Scalar loop maps commute with it, so \cref{w06:thm:holonomy_intertwining} reduces to equality of the cycle scalars.
\end{proof}

\begin{theorem}[Gauge classification of transports]\label{w06:thm:gauge_classification}
Let $G\subseteq\operatorname{GL}(X)$ be the chosen structure group and fix a root $r$.  Restrict both edge transports and gauge values to $G$.  Gauge equivalence classes of $G$ valued transport systems are naturally identified with
\[
\Hom(\pi_1(\Gamma,r),G)/G,
\]
where $G$ acts by conjugation.  After a spanning tree and orientations of the remaining edges are chosen, this set is identified with simultaneous conjugacy classes of
\[
b_1=|E|-|V|+1
\]
tuples in $G$.
\end{theorem}

\begin{proof}
A transport system assigns a group element to every oriented edge, with inversion under reversal.  The product along a based loop gives a homomorphism from the free group $\pi_1(\Gamma,r)$ to $G$.  A gauge change conjugates this homomorphism by the gauge value at the root.  Conversely, normalize a transport system on a spanning tree.  The remaining edge values prescribe the images of a free basis of $\pi_1(\Gamma,r)$, and every homomorphism arises in this way.  A further gauge preserving the tree normalization is constant at all vertices and acts by simultaneous conjugation.  The number of non tree edges is $b_1$.
\end{proof}

\begin{corollary}[Abelian cohomology class]\label{w06:cor:abelian_holonomy_class}
When the structure group $A$ is abelian, gauge classes of transports are naturally
\[
H^1(\Gamma,A)
\cong
\Hom(H_1(\Gamma,\mathbb Z),A).
\]
After a basis of $H_1(\Gamma,\mathbb Z)$ is chosen, this group is identified with $A^{b_1}$.
\end{corollary}

\begin{proof}
An edge assignment is an $A$ valued one cochain.  A gauge change multiplies it by a coboundary.  A graph has no two cells, so every one cochain is a cocycle.  The usual computation of the first cohomology of a connected graph gives $A^{b_1}$.
\end{proof}

\begin{corollary}[Projective transport]\label{w06:cor:projective_transport}
The same normalization and gluing statements hold for transports valued in a projective linear group.  A projective transport is globally trivial exactly when all fundamental holonomies are identity elements in that projective group.
\end{corollary}

\begin{proof}
Apply \cref{w06:thm:tree_normalization,w06:thm:cycle_gluing} with the projective linear group as the structure group.
\end{proof}

\begin{example}[A square loop]\label{w06:ex:square_loop}
A square graph has four vertices and four edges, so it has one fundamental cycle.  After a tree gauge, three edges are identities and the fourth is the full loop holonomy.  The system glues to one global frame exactly when that remaining matrix is the identity.
\end{example}

\section{Smooth projector transport}\label{w06:sec:kato_transport}

Finite graph transport has a continuous counterpart.  Let $H$ be a Hilbert space and let
\[
\Pcal(t)=(P_\alpha(t))_{\alpha\in I}
\]
be a complete orthogonal packet system with finitely many labels. Assume that it is continuously differentiable in operator norm for $t\in[0,T]$, where $T\ge0$. Here every $P_\alpha(t)$ is a bounded self-adjoint projection, so $P_\alpha(t)^*=P_\alpha(t)=P_\alpha(t)^2$.

Zero projections are permitted in this section and contribute zero to all generator sums. When $T=0$, every partition product is the empty product $I$. Completeness and orthogonality give
\[
P_\alpha(t)P_\beta(t)=0
\quad\text{for }\alpha\ne\beta,
\qquad
\sum_\alpha P_\alpha(t)=I.
\]
Define the canonical generator
\[
K(t)=\sum_\alpha \dot P_\alpha(t)P_\alpha(t).
\]

\begingroup
\setlength{\abovedisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 2pt minus 2pt}
\begin{lemma}[Complete packet commutator identity]\label{w06:lem:packet_commutator}
For every packet label $\beta$,
\[
\dot P_\beta(t)=[K(t),P_\beta(t)].
\]
The generator is also skew adjoint:
\[
K(t)^*=-K(t).
\]
\end{lemma}

\begin{proof}
Differentiating $P_\alpha^2=P_\alpha$ gives
\[
P_\alpha\dot P_\alpha P_\alpha=0.
\]
Differentiating $P_\beta P_\alpha=0$ for $\alpha\ne\beta$ gives
\[
P_\beta\dot P_\alpha=-\dot P_\beta P_\alpha.
\]
Hence
\[
K P_\beta=\dot P_\beta P_\beta
\]
and
\[
P_\beta K=-\dot P_\beta(I-P_\beta).
\]
Their difference is $\dot P_\beta$.  Also,
\[
K+K^*
=
\sum_\alpha(\dot P_\alpha P_\alpha+P_\alpha\dot P_\alpha)
=
\sum_\alpha\dot P_\alpha
=0.
\]
\end{proof}
\endgroup

\begin{theorem}[Canonical packet transport]\label{w06:thm:kato_transport}
Let $U(t)$ solve
\[
\dot U(t)=K(t)U(t),
\qquad
U(0)=I.
\]
Then $U(t)$ is unitary and transports every packet exactly:
\[
P_\alpha(t)U(t)=U(t)P_\alpha(0)
\]
for all $\alpha$.
\end{theorem}

\begin{proof}
The continuous bounded generator has an evolution inverse. Indeed, solve $\dot V=-VK$ with $V(0)=I$. Differentiation gives $(VU)^{\prime}=0$, hence $VU=I$. The product $W=UV$ satisfies $\dot W=KW-WK$ and $W(0)=I$; uniqueness of this bounded linear equation gives $UV=I$. Thus $U$ is invertible.

Skew adjointness of $K(t)$ gives
\[
\frac{d}{dt}(U(t)^*U(t))=0,
\]
so $U(t)$ is unitary.  By \cref{w06:lem:packet_commutator},
\[
\frac{d}{dt}\big(U(t)^{-1}P_\alpha(t)U(t)\big)
=
U(t)^{-1}\big(\dot P_\alpha-[K,P_\alpha]\big)U(t)
=0.
\]
The expression equals $P_\alpha(0)$ at time zero.
\end{proof}

\begin{corollary}[One moving subspace]\label{w06:cor:one_moving_subspace}
For one orthogonal projection $P(t)$ and its complement, the canonical generator is
\[
K(t)=[\dot P(t),P(t)].
\]
The transport in \cref{w06:thm:kato_transport} maps $\im P(0)$ unitarily onto $\im P(t)$.
\end{corollary}

\begin{proof}
Apply the complete packet formula to $P(t)$ and $I-P(t)$, then simplify the sum.
\end{proof}

\begin{definition}[Direct rotation of nearby packet systems]\label{w06:def:packet_direct_rotation}
Let $(P_\alpha)_{\alpha\in I}$ and $(Q_\alpha)_{\alpha\in I}$ be complete orthogonal packet systems on the same Hilbert space.  Put
\[
S(\Qcal,\Pcal)=\sum_{\alpha\in I}Q_\alpha P_\alpha.
\]
When $S(\Qcal,\Pcal)$ is invertible, define
\[
\Ucal(\Qcal,\Pcal)
=
S(\Qcal,\Pcal)
\big(S(\Qcal,\Pcal)^*S(\Qcal,\Pcal)\big)^{-1/2}.
\]
\end{definition}

\begin{proposition}[Exact direct packet rotation]\label{w06:prop:packet_direct_rotation}
If
\[
\max\bigl(\{0\}\cup\{\|P_\alpha-Q_\alpha\|:\alpha\in I\}\bigr)<1,
\]
then $S(\Qcal,\Pcal)$ is invertible.  The operator $\Ucal(\Qcal,\Pcal)$ is unitary and satisfies
\[
Q_\alpha\Ucal(\Qcal,\Pcal)
=
\Ucal(\Qcal,\Pcal)P_\alpha
\]
for every $\alpha$.
\end{proposition}

\begin{proof}
The identities
\[
Q_\alpha S(\Qcal,\Pcal)
=
S(\Qcal,\Pcal)P_\alpha
=
Q_\alpha P_\alpha
\]
follow from pairwise orthogonality.  Also
\[
S^*S
=
\sum_\alpha P_\alpha Q_\alpha P_\alpha,
\qquad
SS^*
=
\sum_\alpha Q_\alpha P_\alpha Q_\alpha.
\]
Put $\delta=\max(\{0\}\cup\{\|P_\alpha-Q_\alpha\|:\alpha\in I\})$.  On $P_\alpha H$,
\[
P_\alpha Q_\alpha P_\alpha
=
P_\alpha-P_\alpha(P_\alpha-Q_\alpha)P_\alpha,
\]
so this block is bounded below by $1-\delta>0$.  The same argument on $Q_\alpha H$ applies to $Q_\alpha P_\alpha Q_\alpha$.  Thus both $S^*S$ and $SS^*$ are invertible.  It follows that $S$ is injective and surjective.  The polar factor $\Ucal=S(S^*S)^{-1/2}$ is unitary.  Since $S^*S$ commutes with every $P_\alpha$, the intertwining identity for $S$ passes to $\Ucal$.
\end{proof}

\begin{lemma}[One step direct rotation estimate]\label{w06:lem:one_step_direct_rotation}
Assume $\Pcal(t)$ is twice continuously differentiable in operator norm on $[0,T]$.  There are constants $h_0>0$ and $C>0$ such that, whenever $t,t+h\in[0,T]$ and $|h|\le h_0$,
\[
\left\|
\Ucal(\Pcal(t+h),\Pcal(t))
-
I
-
hK(t)
\right\|
\le
Ch^2.
\]
The constants can be chosen uniformly in $t$.
\end{lemma}

\begin{proof}
Taylor's theorem in the Banach space of bounded operators gives
\[
P_\alpha(t+h)
=
P_\alpha(t)+h\dot P_\alpha(t)+E_{\alpha}(t,h),
\qquad
\|E_{\alpha}(t,h)\|\le C_1h^2,
\]
uniformly in $t$ and $\alpha$.  Hence
\[
S(\Pcal(t+h),\Pcal(t))
=
I+hK(t)+E(t,h),
\qquad
\|E(t,h)\|\le C_2h^2.
\]
Since $K(t)^*=-K(t)$,
\[
S^*S=I+E_2(t,h),
\qquad
\|E_2(t,h)\|\le C_3h^2.
\]
For small $h$, the spectrum of $S^*S$ lies in a fixed compact subinterval of $(0,\infty)$.  The functional calculus for $z^{-1/2}$ gives
\[
(S^*S)^{-1/2}=I+E_3(t,h),
\qquad
\|E_3(t,h)\|\le C_4h^2.
\]
Multiplying the last two expansions proves the estimate.
\end{proof}

\begin{theorem}[Direct rotations converge to packet transport]\label{w06:thm:direct_rotation_convergence}
Assume the complete packet family $\Pcal(t)$ is twice continuously differentiable in operator norm on $[0,T]$.  For a partition
\[
0=t_0<t_1<\cdots<t_N=T
\]
with sufficiently small mesh, define
\[
V_\pi
=
\Ucal(\Pcal(t_N),\Pcal(t_{N-1}))
\cdots
\Ucal(\Pcal(t_1),\Pcal(t_0)).
\]
Then
\[
V_\pi\longrightarrow U(T)
\]
in operator norm, where $U$ is the canonical transport from \cref{w06:thm:kato_transport}.  On a fixed compact interval the error is bounded by a constant times the mesh.
\end{theorem}

\begin{proof}
Let $U(t,s)$ be the exact propagator generated by $K$.  Since $K$ is continuously differentiable, the integral equation for $U(t+h,t)$ gives a uniform estimate
\[
\|U(t+h,t)-I-hK(t)\|
\le
C_1h^2.
\]
By \cref{w06:lem:one_step_direct_rotation}, the direct rotation $V_j$ from $t_j$ to $t_{j+1}$ therefore satisfies
\[
\|V_j-U(t_{j+1},t_j)\|
\le
C_2h_j^2,
\qquad
h_j=t_{j+1}-t_j.
\]
Both $V_j$ and the exact propagator are unitary.  A telescoping product comparison gives
\[
\|V_\pi-U(T,0)\|
\le
\sum_j\|V_j-U(t_{j+1},t_j)\|
\le
C_2\sum_jh_j^2
\le
C_2T|\pi|.
\]
This proves norm convergence and the stated first-order global bound.
\end{proof}

%
\begin{workednote}{Where unitarity enters the product estimate}
Write \(U_j=U(t_{j+1},t_j)\). For three steps the comparison is
\[
\begin{aligned}
 V_2V_1V_0-U_2U_1U_0
 &=V_2V_1(V_0-U_0)+V_2(V_1-U_1)U_0\\
 &\quad +(V_2-U_2)U_1U_0 .
\end{aligned}
\]
Every factor outside a parenthesis is unitary. Removing those factors leaves the norm of that difference unchanged. On a uniform mesh the sum of \(N\) bounds of size \(C_2(T/N)^2\) is \(C_2T^2/N\). This is how a quadratic error in each step leads to a first-order bound for the product.
\end{workednote}

\begin{keyidea}[title={Exact packet matching at each sample}]
Each direct rotation maps a sampled packet exactly to the corresponding packet at the next sample. The product therefore preserves packet labels throughout the partition. Convergence compares this discrete product with the canonical continuous transport. The uniform estimate uses twice continuous differentiability in operator norm, as stated in the theorem.
\end{keyidea}

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=.96\linewidth]{rotating_projector_transport.pdf}
\caption[A rotating rank-one packet and its complement]{A rotating rank-one packet and its orthogonal complement. With $u(\theta)=(\cos\theta,\sin\theta)$ and $P(\theta)=u(\theta)u(\theta)^{\mathsf T}$, the canonical generator is $[P',P]=\bigl(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\bigr)$. For a positive step $\delta<\pi/2$, the polar unitary is the usual rotation $R(\delta)$. On each displayed mesh, the direct rotation product equals $R(\pi/3)$ exactly. This special planar example illustrates the construction. The general theorem supplies convergence for families whose step products need not already equal the continuous transport.}
\label{w06:fig:rotating-projector-example}
\end{figure}
\par

\begin{theorem}[Convergence of sampled transports]\label{w06:thm:sampled_transport_convergence}
Assume $K$ is Lipschitz on $[0,T]$.  For a partition
\[
0=t_0<t_1<\cdots<t_N=T,
\]
define
\[
U_\pi
=
\exp\big((t_N-t_{N-1})K(t_{N-1})\big)
\cdots
\exp\big((t_1-t_0)K(t_0)\big).
\]
As the mesh $|\pi|$ tends to zero,
\[
U_\pi\longrightarrow U(T)
\]
in operator norm.  There is a constant $C$, depending only on $T$, the supremum norm of $K$, and its Lipschitz constant, such that
\[
\|U_\pi-U(T)\|
\le C|\pi|.
\]
\end{theorem}

\begin{proof}
On each interval, compare the exact propagator with the frozen exponential.  Variation of constants and the Lipschitz bound give a local error bounded by a constant times the square of the interval length.  Every factor is unitary, so multiplication does not amplify norms.  Summing the local errors gives a bound by a constant times
\[
\sum_j(t_{j+1}-t_j)^2
\le
T|\pi|.
\]
\end{proof}

\Needspace{10\baselineskip}
\begin{corollary}[Continuous holonomy from graph products]\label{w06:cor:continuous_holonomy}
Assume the complete packet family is twice continuously differentiable in operator norm on $[0,T]$. If $P_\alpha(0)=P_\alpha(T)$ for every $\alpha$, then $U(T)$ preserves every initial packet.  Its restriction to each packet is the holonomy of the closed packet path.  The products in \cref{w06:thm:direct_rotation_convergence,w06:thm:sampled_transport_convergence} converge to these holonomies.  The direct rotation product has the added property that every factor maps each sampled packet exactly to its successor.
\end{corollary}

\begin{proof}
The transport identity in \cref{w06:thm:kato_transport} gives packet preservation at the endpoint.  The two convergence statements follow from \cref{w06:thm:direct_rotation_convergence,w06:thm:sampled_transport_convergence}.
\end{proof}

\begin{example}[A rotating line]\label{w06:ex:rotating_line}
In $\mathbb R^2$, let
\[
v(t)=(\cos t,\sin t)
\]
and let $P(t)$ be the orthogonal projection onto the line spanned by $v(t)$.  The canonical transport is the ordinary rotation matrix
\[
U(t)=
\begin{pmatrix}
\cos t&-\sin t\\
\sin t&\cos t
\end{pmatrix}.
\]
It carries the initial line and its orthogonal complement to the two moving packets.  Products of short rotations converge to the same transport.
\end{example}

\begin{standardfact}[Curvature of a projected connection]\label{w06:fact:projected_curvature}
Let $P$ be a smooth orthogonal projector valued map on a parameter manifold.  The connection
\[
\nabla=P\,d
\]
on the range bundle has curvature
\[
\Fcal=P(dP\wedge dP)P.
\]
\end{standardfact}

\begin{proof}
For a section $s$ satisfying $Ps=s$,
\[
\nabla^2s=P\,d(P\,ds)=P(dP)\wedge ds.
\]
Since $ds=(dP)s+Pds$ and $P(dP)P=0$, the surviving term is
\[
P(dP\wedge dP)Ps.\qedhere
\]
\end{proof}

\section{Realization data and limits of the calculus}\label{w06:sec:scope}

For smooth transport in a physical model we must construct the projector family and, if needed, justify a continuum limit. Triviality of holonomy is a separate geometric question. The curvature formula in \cref{w06:fact:projected_curvature} is classical. Relating it to global holonomy requires geometric information as in \cite{w06:Kato1950,w05:Kato1995,w06:KobayashiNomizu1963}.

For an application we specify
\textup{(1)}~an ambient nonlinear equation or continuation problem, \textup{(2)}~the allowed correction space, \textup{(3)}~a linear correction map or a correction complex, \textup{(4)}~the defect whose class is to be tested, \textup{(5)}~a packet decomposition or filtration compatible with the correction data, \textup{(6)}~transition maps between refinement levels, and \textup{(7)}~transport maps when local solutions must be glued.

Once these objects are fixed, the cokernel and cone constructions are functorial by \cref{w06:thm:obstruction_naturality,w06:thm:cone_obstruction}. Packet splitting and descent follow from \cref{w06:thm:packet_obstruction_decomposition,w06:prop:obstruction_quotient_projectors,w06:cor:packet_obstruction_complexes}. Relative loss under coarsening is measured by \cref{w06:thm:relative_obstruction_sequence}.

Filtered lifting follows from \cref{w06:thm:one_step_lifting,w06:thm:finitely_branching_lift_tree,w06:thm:complete_filtered_lifting}. Gluing and comparison of transport systems follow from \cref{w06:thm:cycle_gluing,w06:thm:holonomy_intertwining}. Smooth packet transport follows from \cref{w06:thm:kato_transport,w06:thm:direct_rotation_convergence}.

Exact packet coordinates represent these data. Solvability still requires the correction and lifting hypotheses. Once we choose the correction map, its cokernel is canonical and may be infinite dimensional. In Hilbert space the orthogonal obstruction projector requires closed range.

Coarsening may erase a fine obstruction. Higher nonlinear terms may obstruct lifting even when the linear class vanishes. A spectral sequence records survival under later differentials. Continuum applications of graph holonomy or smooth projector transport require the additional realization data above.

Given a correction map, we record the nonlinear residual in an exact quotient or cohomology object. Under the stated hypotheses, packet decomposition, filtered refinement, natural transport and holonomy tests identify the obstruction to correction or gluing.


\KMfinish
\KMstart{07}
\def\KMchap{7}\def\KMguide{kmpart2}\def\KMpart{II}\def\KMrunning{Cyclic analytic functions}\def\KMbridge{Project a power series onto one residue class of exponents. Differentiation shifts the class, whereas inversion of a series with nonzero constant term couples the classes. We illustrate the decomposition in the \hyperlink{plate119}{\emph{Visual Supplement}} and resume it in \hyperlink{kmpart5}{Part~V}.}
\def\chaptername{Chapter 7\space\textperiodcentered\space\S}
\KMarticle
\KMreset{boundary}
\KMreset{corollary}
\KMreset{definition}
\KMreset{example}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{remark}
\KMreset{standardfact}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother

\allowdisplaybreaks
\hyphenpenalty=1000
\exhyphenpenalty=1000
\tolerance=2000
\emergencystretch=3em

\ifdefined\pdfinfoomitdate
  \pdfinfoomitdate=1
\fi
\ifdefined\pdftrailerid
  \pdftrailerid{}
\fi
\ifdefined\pdfsuppressptexinfo
  \pdfsuppressptexinfo=15
\fi

\setlist[enumerate]{topsep=4pt,itemsep=2pt}
\setlist[itemize]{topsep=4pt,itemsep=2pt}

\newtheorem{theorem}{Theorem}[section]
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}
\newtheorem{definition}[definition]{Definition}
\aliascntresetthe{definition}
\newaliascnt{example}{theorem}
\newtheorem{example}[example]{Example}
\aliascntresetthe{example}
\newaliascnt{standardfact}{theorem}
\newtheorem{standardfact}[standardfact]{Standard Fact}
\aliascntresetthe{standardfact}
\theoremstyle{remark}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}
\newaliascnt{boundary}{theorem}
\newtheorem{boundary}[boundary]{Boundary}
\aliascntresetthe{boundary}

\crefname{theorem}{theorem}{theorems}
\crefname{proposition}{proposition}{propositions}
\crefname{lemma}{lemma}{lemmas}
\crefname{corollary}{corollary}{corollaries}
\crefname{definition}{definition}{definitions}
\crefname{example}{example}{examples}
\crefname{standardfact}{standard fact}{standard facts}
\crefname{remark}{remark}{remarks}
\crefname{boundary}{boundary}{boundaries}

\newcommand{\CC}{\mathbb C}
\newcommand{\NN}{\mathbb N}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\Bcal}{\mathcal B}
\newcommand{\Ecal}{\mathcal E}
\newcommand{\Pcal}{\mathcal P}
\newcommand{\Rcal}{\mathcal R}
\newcommand{\Zcal}{\mathcal Z}
\newcommand{\Dfun}{\mathsf D}
\newcommand{\Efun}{\mathsf E}
\newcommand{\Sfun}{\mathsf S}
\newcommand{\Tfun}{\mathsf T}
\newcommand{\Cfun}{\mathsf C}
\newcommand{\Thetafun}{\symup{\Theta}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\type}{\operatorname{type}}
\newcommand{\Log}{\operatorname{Log}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\sech}{\operatorname{sech}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Fdet}{\operatorname{det}_{\!F}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\leanname}[1]{\nolinkurl{#1}}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}

\colorlet{leanblue}{KMnavy}
\definecolor{accent}{gray}{0}
\definecolor{muted}{gray}{0.2039}
\frenchspacing\clubpenalty=10000\widowpenalty=10000\raggedbottom

\pretocmd{\section}{\Needspace{7\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{5\baselineskip}}{}{}
\setstretch{1.055}\setlength{\parskip}{.3em}\setlength{\parindent}{1.35em}
\colorlet{statusgray}{KMslate}

\newcommand{\statusleanfour}[1]{%
  \par\smallskip\noindent
  {\color{black}\textbf{Released formal contract: Paper IV v1.0.0.}}\par
  \begingroup\small\raggedright\leanname{#1}\par\endgroup\smallskip}
\newcommand{\statusleanprior}[1]{%
  \par\smallskip\noindent
  {\color{black}\textbf{Inherited formal contract: earlier papers.}}\par
  \begingroup\small\raggedright\leanname{#1}\par\endgroup\smallskip}

\hypersetup{
  pdftitle={Projector-Resolved Seed Calculus IV: Cyclic Analytic Functions, Reciprocal Families, and Spectral Zero Data},
  pdfauthor={Komorebi P.},
  pdfsubject={Cyclic exponential sections, reciprocal families, zero geometry, and spectral zero data},
  colorlinks=true,
  linkcolor=accent,
  citecolor=accent,
  urlcolor=accent
}

%
\makeatletter

\definecolor{accent}{gray}{0}
\definecolor{ink}{gray}{0}
\definecolor{muted}{gray}{0.2039}
\definecolor{light}{gray}{0.9529}
\providecommand{\KomorebiTitle}{Projector Resolved Seed Calculus IV}
\providecommand{\KomorebiSubtitle}{Typed transfer, nonlinear packets, and obstruction theory}
\providecommand{\KomorebiSeries}{Paper IV}
\providecommand{\KomorebiKind}{Modern Monograph}
\providecommand{\KomorebiEdition}{8 October 2026}
\providecommand{\KomorebiShortTitle}{Paper IV}
\providecommand{\KomorebiCoverTitle}{Projector Resolved\\Seed Calculus IV}
\providecommand{\KomorebiTitleSize}{31}
\providecommand{\KomorebiTitleLeading}{36}
\providecommand{\KomorebiProfile}{monograph}
\providecommand{\KomorebiOrientation}{portrait}
\providecommand{\KomorebiCoverBlurb}{Typed operations, nonlinear coordinates, and correction maps give a common language for reconstruction, transport, and obstruction.}
\newcommand{\KomorebiSetup}{}
\newtcolorbox{readerroadmap}[1][]{monographpanel,title={A route through this section},#1}
\newtcolorbox{keyidea}[1][]{monographpanel,title={The central idea},#1}
\newtcolorbox{interpretation}[1][]{monographpanel,colback=black!2,title={How to read the result},#1}
\newtcolorbox{microexample}[1][]{monographpanel,title={A small example},#1}
\newtcolorbox{sectionrecap}[1][]{monographpanel,colback=white,title={What we have established},#1}
\newcommand{\KomorebiCover}{}
\newcommand{\KomorebiOpeningNote}[1]{\begin{readerroadmap}[title={How to use this volume}]#1\end{readerroadmap}\medskip}
\AtBeginDocument{\renewcommand{\setminus}{\mathbin{\backslash}}}

\newcommand{\Opening}[1]{\begingroup\par\medskip\noindent{\normalfont\bfseries #1\par}\medskip}
\newcommand{\ReadingPath}[1]{\par\endgroup\Needspace{4\baselineskip}\medskip{\normalfont\small\scshape\color{black}Where to continue\par}{\small #1\par}\Needspace{5\baselineskip}\medskip\pdfbookmark[2]{Overview}{w07:overview}}
\newenvironment{workednote}[1]{\begin{tcolorbox}[monographpanel,unbreakable,colback=light!55!white,title={#1}]}{\end{tcolorbox}}
\tikzset{dotbox/.style={fill=light,text=ink,minimum width=12mm,minimum height=8mm,inner sep=3pt},route/.style={-{Stealth[length=2mm]},accent,line width=0.85pt},tagline/.style={font=\sffamily\small,text=muted}}

\tcbset{monographpanel/.style={enhanced,breakable,sharp corners,boxrule=0pt,colback=white,colframe=white,coltext=black,coltitle=KMnavy,colbacktitle=white,borderline west={.6pt}{0pt}{KMrule},attach title to upper={.\enspace},fonttitle=\normalfont\scshape,left=6pt,right=0pt,top=0pt,bottom=0pt,before skip=6pt,after skip=6pt}}
\makeatother
\renewcommand{\KomorebiTitle}{Projector Resolved Seed Calculus IV}
\renewcommand{\KomorebiSubtitle}{Cyclic analytic functions, reciprocal families,\\and spectral zero data}
\renewcommand{\KomorebiSeries}{Paper IV}
\renewcommand{\KomorebiKind}{Modern Monograph}
\renewcommand{\KomorebiEdition}{8 October 2026}
\renewcommand{\KomorebiShortTitle}{Paper IV}
\renewcommand{\KomorebiTitleSize}{31}
\renewcommand{\KomorebiTitleLeading}{36}
\renewcommand{\KomorebiProfile}{monograph}
\renewcommand{\KomorebiOrientation}{portrait}
\renewcommand{\KomorebiCoverTitle}{Projector Resolved\\Seed Calculus IV}
\renewcommand{\KomorebiCoverBlurb}{One cyclic family connects exact coefficient selection, differential transport, reciprocal polynomials, and the geometry of zeros.}
\KomorebiSetup
%
\providecommand{\OO}{\mathcal O}
\providecommand{\FF}{\mathbb F}\providecommand{\QQ}{\mathbb Q}\providecommand{\ZZ}{\mathbb Z}\providecommand{\RR}{\mathbb R}
\providecommand{\Spec}{\operatorname{Spec}}\providecommand{\Supp}{\operatorname{Supp}}\providecommand{\Fitt}{\operatorname{Fitt}}
\providecommand{\Ann}{\operatorname{Ann}}\providecommand{\coker}{\operatorname{coker}}\providecommand{\im}{\operatorname{im}}
\providecommand{\rank}{\operatorname{rank}}\providecommand{\Tr}{\operatorname{Tr}}\providecommand{\id}{\operatorname{id}}
\providecommand{\whot}{\mathbin{\widehat\otimes}}\providecommand{\m}{\mathfrak m}\providecommand{\p}{\mathfrak p}

\providecommand{\CC}{\mathbb C}
\providecommand{\kk}{\mathbb k}
\renewcommand{\AA}{\mathcal A}
\providecommand{\BB}{\mathcal B}
\providecommand{\Hull}{\operatorname{Hull}}
\providecommand{\srank}{\operatorname{srank}}
\providecommand{\Span}{\operatorname{span}}
\providecommand{\End}{\operatorname{End}}
\providecommand{\diag}{\operatorname{diag}}
\providecommand{\Ker}{\operatorname{ker}}
\providecommand{\norm}[1]{\left\lVert#1\right\rVert}
\providecommand{\mat}[1]{\begin{pmatrix}#1\end{pmatrix}}

\providecommand{\Ob}{\operatorname{Ob}}
\providecommand{\supp}{\operatorname{supp}}
\providecommand{\src}{\operatorname{src}}\providecommand{\tgt}{\operatorname{tgt}}


\newcommand{\modelfigure}[3]{\begin{figure}[htbp]\centering\KMchaptergraphic[width=.98\linewidth]{#1.pdf}\caption{#2}\label{w07:#3}\end{figure}}
\BeforeBeginEnvironment{theorem}{\par\Needspace{8\baselineskip}}
\BeforeBeginEnvironment{definition}{\par\Needspace{7\baselineskip}}

\title[Projector Resolved Seed Calculus IV]{Projector Resolved Seed Calculus IV: Cyclic analytic functions, reciprocal families, and spectral zero data}
\author{Komorebi P.}
\date{}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother
\makeatletter
\@ifundefined{color@ink}{}{\colorlet{ink}{black}}%
\@ifundefined{color@Ink}{}{\colorlet{Ink}{black}}%
\@ifundefined{color@Text}{}{\colorlet{Text}{black}}%
\@ifundefined{color@accent}{}{\colorlet{accent}{black}}%
\@ifundefined{color@Accent}{}{\colorlet{Accent}{black}}%
\@ifundefined{color@Navy}{}{\colorlet{Navy}{black}}%
\@ifundefined{color@Muted}{}{\colorlet{Muted}{black}}%
\@ifundefined{color@muted}{}{\colorlet{muted}{black}}%
\@ifundefined{color@MutedInk}{}{\colorlet{MutedInk}{black}}%
\@ifundefined{color@bodyink}{}{\colorlet{bodyink}{black}}%
\@ifundefined{color@bodyInk}{}{\colorlet{bodyInk}{black}}%
\@ifundefined{color@RCInk}{}{\colorlet{RCInk}{black}}%
\@ifundefined{color@RCPlum}{}{\colorlet{RCPlum}{black}}%
\@ifundefined{color@RCMulberry}{}{\colorlet{RCMulberry}{black}}%
\@ifundefined{color@TextInk}{}{\colorlet{TextInk}{black}}%
\@ifundefined{color@DeepBlue}{}{\colorlet{DeepBlue}{black}}%
\@ifundefined{color@PaperInk}{}{\colorlet{PaperInk}{black}}%
\@ifundefined{color@inkblack}{}{\colorlet{inkblack}{black}}%
\@ifundefined{color@Blue}{}{\colorlet{Blue}{black}}%
\@ifundefined{color@Teal}{}{\colorlet{Teal}{black}}%
\@ifundefined{color@Primary}{}{\colorlet{Primary}{black}}%
\@ifundefined{color@inktext}{}{\colorlet{inktext}{black}}%
\@ifundefined{color@Dark}{}{\colorlet{Dark}{black}}%
\@ifundefined{color@heading}{}{\colorlet{heading}{black}}%
\@ifundefined{color@textink}{}{\colorlet{textink}{black}}%
\@ifundefined{color@Ocean}{}{\colorlet{Ocean}{black}}%
\@ifundefined{color@BookInk}{}{\colorlet{BookInk}{black}}%
\@ifundefined{color@ColorText}{}{\colorlet{ColorText}{black}}%

\ifdefined\tcbset
\tcbset{monographpanel/.style={enhanced,breakable,sharp corners,boxrule=0pt,colback=white,colframe=white,coltext=black,coltitle=KMnavy,colbacktitle=white,borderline west={.6pt}{0pt}{KMrule},attach title to upper={.\enspace},fonttitle=\normalfont\scshape,left=6pt,right=0pt,top=0pt,bottom=0pt,before skip=6pt,after skip=6pt}}
\fi

\ifdefined\hypersetup\hypersetup{hidelinks,colorlinks=false,linkcolor=black,citecolor=black,urlcolor=black}\fi

\makeatother

\KMbegin
\expandafter\def\csname KMF/07/figures/parameter_polynomials.pdf\endcsname{1}%
\expandafter\def\csname KMP/07/figures/parameter_polynomials.pdf\endcsname{1}
\expandafter\def\csname KMF/07/figures/reciprocal_normalization.pdf\endcsname{2}%
\expandafter\def\csname KMP/07/figures/reciprocal_normalization.pdf\endcsname{2}
\expandafter\def\csname KMF/07/figures/root_filter.pdf\endcsname{3}%
\expandafter\def\csname KMP/07/figures/root_filter.pdf\endcsname{3}
\expandafter\def\csname KMF/07/figures/signed_cycle.pdf\endcsname{4}%
\expandafter\def\csname KMP/07/figures/signed_cycle.pdf\endcsname{4}
\expandafter\def\csname KMF/07/figures/zero_moments.pdf\endcsname{5}%
\expandafter\def\csname KMP/07/figures/zero_moments.pdf\endcsname{5}
\expandafter\def\csname KMF/07/figures/zero_orbits.pdf\endcsname{6}%
\expandafter\def\csname KMP/07/figures/zero_orbits.pdf\endcsname{6}
\expandafter\def\csname KMF/07/parameter_polynomials.pdf\endcsname{1}%
\expandafter\def\csname KMP/07/parameter_polynomials.pdf\endcsname{1}
\expandafter\def\csname KMF/07/reciprocal_normalization.pdf\endcsname{2}%
\expandafter\def\csname KMP/07/reciprocal_normalization.pdf\endcsname{2}
\expandafter\def\csname KMF/07/root_filter.pdf\endcsname{3}%
\expandafter\def\csname KMP/07/root_filter.pdf\endcsname{3}
\expandafter\def\csname KMF/07/signed_cycle.pdf\endcsname{4}%
\expandafter\def\csname KMP/07/signed_cycle.pdf\endcsname{4}
\expandafter\def\csname KMF/07/zero_moments.pdf\endcsname{5}%
\expandafter\def\csname KMP/07/zero_moments.pdf\endcsname{5}
\expandafter\def\csname KMF/07/zero_orbits.pdf\endcsname{6}%
\expandafter\def\csname KMP/07/zero_orbits.pdf\endcsname{6}
\let\KMOriginalGraphics\includegraphics
\DeclareDocumentCommand{\KMchaptergraphic}{O{}m}{%
  \ifcsname KMF/07/#2\endcsname
    \typeout{KMF:07:\csname KMF/07/#2\endcsname}%
    \csname KMpacked/fig07-\csname KMF/07/#2\endcsname\endcsname{#1}%
  \else
    \PackageError{Volume}{Unknown graphic #2 in work 07}{Check the figure map.}%
  \fi
}

\KMflowpart\KMflexfloats
\hypertarget{work07}{}\label{work07}\pdfbookmark[1]{07. Projector Resolved Seed Calculus IV — Cyclic analytic functions, reciprocal families, and spectral zero data}{workmark07}

\hypersetup{pageanchor=true}

\maketitle
\pdfbookmark[2]{A first calculation}{w07:firstexample}
%
\Opening{How does a power change a coefficient?}
At \(N=2\) the signed denominator is \(\mathsf D_2(z)=\cos z\). Give its reciprocal a parameter \(r\) and look only as far as degree four. Put \(u=1-\cos z\). Then
\[
 u=\frac{z^2}{2}-\frac{z^4}{24}+O(z^6),\qquad
 (1-u)^{-r}=1+ru+\frac{r(r+1)}{2}u^2+O(u^3).
\]
The term in \(z^4\) comes from two places. Taking a single term of degree four brings a minus sign. Multiplying two terms of degree two brings a plus sign.
\begin{center}
\begin{tikzpicture}
\node[dotbox,minimum width=3.8cm] (a) at (0,1.8) {\(ru\)};
\node[dotbox,minimum width=3.8cm] (b) at (6.1,1.8) {\(\tfrac12 r(r+1)u^2\)};
\node[tagline] at (3.05,1.8) {term};
\node (c) at (0,.55) {\(-r/24\)};
\node (d) at (6.1,.55) {\(r(r+1)/8\)};
\node[tagline] at (3.05,.55) {coefficient of \(z^4\)};
\draw[route] (a)--(c);\draw[route] (b)--(d);
\node[dotbox,fill=accent,text=white,minimum width=4.4cm] (e) at (3.05,-1.75) {\(P_{2,2}(r)=3r^2+2r\)};
\draw[route] (c)--node[pos=.28,left=5pt,font=\small] {\(\times\,4!\)}(e);
\draw[route] (d)--node[pos=.28,right=5pt,font=\small] {\(\times\,4!\)}(e);
\end{tikzpicture}
\end{center}
\begin{keyidea}[title={Where the factorial enters}]
We write the degree-four term as \(P_{2,2}(r)z^4/4!\). Thus the two contributions to \(P_{2,2}(r)\) are \(-r\) and \(3r(r+1)\). At \(r=1\) we get \(5\), the fourth derivative of \(\sec z\) at zero.
\end{keyidea}
\subsection*{Check the square by multiplication}
Setting \(r=2\) gives \(16\). We can also square the series at \(r=1\). The two outside products give \(5+5\), while the product of the two quadratic terms gives \(4!/(2!)^2=6\). Their sum is \(16\). At \(r=-1\) the formula returns \(1\), as it must for the original cosine.
\subsection*{What if the power is fractional?}
At \(r=1/2\) the same polynomial gives \(7/4\). The series at zero determines this value uniquely. To continue the function around a simple zero of the cosine we must also track the sign of the square root. One circuit reverses it.
\ReadingPath{Definition~\ref{w07:def:reciprocal_family} fixes the normalization. See Theorem~\ref{w07:thm:reciprocal_parameter_addition} for the product check and Corollary~\ref{w07:cor:first_reciprocal_polynomials} for general \(N\). Theorem~\ref{w07:thm:nearest_circle_expansion} makes additional assumptions at the zeros.}
\KomorebiOpeningNote{We begin with cyclic projection and the signed differential cycle. In the sections on reciprocals we then construct parameter polynomials, Appell systems, and theta polynomials from a unit series. The second half follows the same denominator through the geometry of the large zeros, canonical products, and zero zeta functions.

We illustrate the results with twenty-six worked examples.}

\begin{abstract}
Fix a positive integer $N$. Root of unity projection of the exponential
produces residue-class sections that, for $\lambda\ne0$, form a basis for
$y^{(N)}=\lambda^N y$. The signed sections for $y^{(N)}=-y$ yield the
denominator $\Dfun_N$ and its reduced form $\Delta_N$. We derive reciprocal
coefficient polynomials, Bell and Newton recurrences, an additive parameter
law, and residue section Appell and theta families. For $N\geq2$,
$\Delta_N$ has order $1/N$. We specialize classical two term zero theory for
exponential sums to the regular exponent polygon. In this equal-weight family,
conjugation symmetry combined with unique near-model localization places all
sufficiently large zeros exactly on the symmetry rays, and direct expansion
gives their leading displacement and derivative sign. The classical perimeter
law yields zero-counting asymptotics with explicit leading constants and
bounded error. These results give genus zero products, the standard diagonal
Fredholm representation, zero-power-sum formulas for reciprocal and
logarithmic coefficients, nearest-zero coefficient asymptotics, and
meromorphic continuation of the symmetry-orbit zero zeta by comparison with
the Hurwitz zeta function. Complex powers are interpreted either formally or
through a fixed logarithm on a zero-free domain. Here we treat only this
cyclic analytic family. Arithmetic interpolation, general nonlinear trees,
general resolvent theory, and abstract completion are reserved for Papers IX,
III, VI, and X.
\end{abstract}

For the growth argument we use standard fact~11.1. The examples illustrate how the branch, the multiplicities and the hypotheses of coefficient asymptotics enter the calculation.

\par\Needspace{5\baselineskip}
\tableofcontents
\listoffigures
\par

\section{Introduction}\label{w07:sec:introduction}

For a power series
\[
F(z)=\sum_{m\geq 0}a_mz^m
\]
and a positive integer $N$, the coefficients may be separated according to the residue of $m$ modulo $N$.  Root of unity averaging gives exact projection operators for this separation.  This elementary construction is usually called a multisection or a root filter.  It appears throughout the classical theory of generating functions and special functions.  Background on multisections, hypergeometric functions, and related coefficient systems may be found in \cite{w07:Rainville1960,w07:AndrewsAskeyRoy1999,w22:Comtet1974}.

Papers I and II developed typed seed grammars, exact projector packets, and
finite residue-projector algebra, while Paper III treated typed edge operators
and exact coordinate transport \cite{w06:paperI,w06:paperII,w07:PaperIII2026}.
The root filter used below is the finite cyclic scalar specialization of that
earlier projector calculus. The signed companion matrix is likewise a concrete
cyclic instance, not a replacement for Paper III's general typed-edge theory.

We trace the consequences of applying the cyclic projections to the exponential function.  The projected exponentials form a finite differential system.  After one sign is inserted around the derivative cycle, they form a basis for
\[
y^{(N)}=-y.
\]
The section with initial value one is
\[
\Dfun_N(z)=\sum_{n\geq 0}(-1)^n\frac{z^{Nn}}{(Nn)!}.
\]
Its reciprocal powers produce polynomial coefficient families. Its logarithmic
derivative produces a scalar higher Riccati identity. The same reciprocal
construction applied to every exponential section gives normalized
residue section functions and ordinary Appell polynomial sequences. These
cyclic exponential sections and their matrix addition laws belong to the
generalized-hyperbolic-function literature
\cite{w07:Schwaiger1992,w07:Muldoon2005}. Appell and binomial-type sequences are
discussed in \cite{w22:Roman1984,w22:Comtet1974}.

In the second half of this chapter we study the zeros of $\Dfun_N$.  The finite exponential sum
\[
\Dfun_N(z)=\frac1N\sum_{\eta^N=-1}e^{\eta z}
\]
has a regular polygon of exponents.  The general relation between an exponent polygon and the zero strips of an exponential sum goes back to P\'olya and Langer.  Later developments include the work of Moreno and the treatment in Levin's monograph \cite{w07:Polya1920,w07:Langer1931,w07:Moreno1973,w07:Levin1980}. Bleher and Mallison give a particularly close general result: for convex-polygon exponential sums they locate all sufficiently large zeros in two term strips and prove exponential localization and simplicity \cite{w07:BleherMallison2006}. The regular polygon and conjugation symmetry of the present family specialize that theory to $N$ exact rays. We give a self-contained specialization because its notation is used throughout the product and zeta theory, and we compute the leading displacement term for this family. The resulting counting formulas have explicit leading constants and bounded error.

The rotational symmetry is more useful after the change of variable $w=z^N$.  There is an entire function
\[
\Delta_N(w)=\sum_{n\geq 0}(-1)^n\frac{w^n}{(Nn)!}
\]
with
\[
\Dfun_N(z)=\Delta_N(z^N).
\]
For $N\geq2$, the order of $\Delta_N$ is $1/N$.  Its Hadamard product therefore has genus zero.  The logarithm of this product identifies the transfer tangent coefficients with power sums of the reduced zeros.  The large zero formula also compares the reduced zero zeta with a Hurwitz zeta function.  Standard material on entire functions, canonical products, and exponential sums appears in \cite{w07:Boas1954,w07:Levin1980,w07:Titchmarsh1939}.  We use singularity analysis in the form described in \cite{w07:FlajoletSedgewick2009} and the classical continuation of the Hurwitz zeta function from \cite{w07:Apostol1976}.

The cyclic exponential sections and their matrix addition laws have a
classical literature. The tools used below include Appell and binomial type
sequences, canonical products, singularity analysis, and Fredholm
determinants. These tools are also standard. Our aim is to organize this symmetric
specialization and link its reciprocal coefficients to reduced-zero data. No
historical priority is asserted for the component constructions.

\section{A map of the construction}\label{w07:sec:map}

\begin{keyidea}
The same object is read in different coordinates. Selecting residues makes its Taylor coefficients visible. A signed shift makes the differential system finite. Passing to $w=z^N$ removes rotational repetition from its zeros. The formulas below identify these descriptions under their stated hypotheses.
\end{keyidea}

We use two variables throughout the chapter.  The variable $z$ carries the differential equation and the rotational symmetry.  The reduced variable
\[
w=z^N
\]
records one representative from each rotational orbit.  Confusing these variables hides the main simplification.  The denominator $\Dfun_N$ has order one as a function of $z$, while $\Delta_N$ has order $1/N$ as a function of $w$.

The analytic objects are introduced in the following order.  First,
\[
\Efun_{N,j}(z)
=
\sum_{n\geq0}\frac{z^{Nn+j}}{(Nn+j)!}
\]
is the residue $j$ part of the exponential.  Second,
\[
\Dfun_{N,j}(z)
=
\sum_{n\geq0}(-1)^n\frac{z^{Nn+j}}{(Nn+j)!}
\]
is the signed basis for $y^{(N)}=-y$.  The section $\Dfun_N=\Dfun_{N,0}$ is the denominator used in the reciprocal family
\[
\Sfun_N^{(r)}=\Dfun_N^{-r}.
\]
Set $\Tfun_N=-\Dfun_N^{\prime}/\Dfun_N$. Equivalently, $\Tfun_N$ is the logarithmic derivative of $\Sfun_N^{(1)}$.

A different reciprocal family comes from normalizing each exponential section at the origin.  The function
\[
\Cfun_{N,j}(z)
=
\frac{z^j/j!}{\Efun_{N,j}(z)}
\]
is a unit series in $z^N$.  Its powers, after multiplication by $e^{xz}$, give Appell polynomials.  The theta family couples a scaled argument with a reciprocal order.

\par\Needspace{25\baselineskip}
The zero theory begins only after these algebraic relations have been established.  The factorization
\[
\Dfun_N(z)=\Delta_N(z^N)
\]
turns every orbit of $N$ zeros in the $z$ plane into one zero in the $w$ plane.  The large zeros in the $z$ plane are located by two dominant exponentials.  The zeros in the $w$ plane then give a genus zero product.  The logarithm of that product returns to the coefficient theory through
\[
\text{zero power sums}
=
\text{logarithmic coefficients}.
\]
This equality connects the two halves of the chapter.

All powers with a complex parameter are first defined as formal series at the origin.  To represent this germ analytically, use a simply connected zero-free region containing the origin and the logarithm normalized to vanish there.  On other regions, specify a branch separately.  Integer reciprocal powers are globally meromorphic and do not require a branch choice.

The main statements fall into five groups.  The finite algebra model in \cref{w07:sec:finite_algebra} explains the derivative cycles and addition laws through one exponential identity.  The coefficient theory in \cref{w07:sec:reciprocal_powers} gives two complementary recurrences, one from the original denominator and one from its logarithm.  The Appell theory in \cref{w07:sec:residue_section} supplies both formal differential-operator formulas and a convolution law in the space and order parameters.  The zero analysis in \cref{w07:sec:zero_geometry} specializes classical two term exponential-sum theory, uses symmetry to place the uniquely localized large zeros on the rays, and computes a leading correction.  The product theory in \cref{w07:sec:hadamard} gives the standard diagonal Fredholm encoding of the genus zero product.

We distinguish formal identities from analytic statements.  A formal identity needs only the unit constant term of the relevant series.  A holomorphic complex power also needs a zero-free domain and a chosen logarithm.  A meromorphic coefficient asymptotic is stated only for positive integral reciprocal order unless an additional branch domain is specified.

\par
\part{Cyclic resolution and differential transport}
\section{Cyclic projection of analytic functions}\label{w07:sec:cyclic_projection}

\begin{readerroadmap}
The root filter asks which coefficient addresses belong to a packet. It is an exact selector. Multiplication then asks how two selected packets interact. Their residue labels add modulo $N$, so mixed inputs remain part of the product.
\end{readerroadmap}
\modelfigure{root_filter}{An exact address model for $N=3$. Every displayed exponent belongs to one residue lane. The drawing records labels rather than coefficient magnitudes.}{fig:root-filter}

Fix $N\geq1$ and write
\[
\omega=e^{2\pi i/N}.
\]
Let $\Omega$ be a disk centered at the origin, with the whole plane allowed, and assume that $\Omega$ is invariant under multiplication by $\omega$.  For a holomorphic function $F$ on $\Omega$, define
\[
(\Bcal_{N,j}F)(z)
=
\frac1N\sum_{\ell=0}^{N-1}\omega^{-j\ell}F(\omega^\ell z),
\qquad 0\leq j<N.
\]
The same formula is valid for formal power series.

\begin{theorem}[Root filter]\label{w07:thm:root_filter}
If
\[
F(z)=\sum_{m\geq0}a_mz^m,
\]
then
\[
\Bcal_{N,j}F(z)
=
\sum_{m\equiv j\bmod N}a_mz^m.
\]
The operators satisfy
\[
\Bcal_{N,i}\Bcal_{N,j}=\delta_{ij}\Bcal_{N,j}
\]
and
\[
\sum_{j=0}^{N-1}\Bcal_{N,j}=I.
\]
\end{theorem}

\begin{proof}
Substitution of the power series gives
\[
\Bcal_{N,j}F(z)
=
\sum_{m\geq0}a_mz^m
\left(
\frac1N\sum_{\ell=0}^{N-1}\omega^{(m-j)\ell}
\right).
\]
The inner average is one when $m\equiv j\bmod N$ and zero otherwise.  The operator identities follow from the disjoint residue classes.
\end{proof}

\begin{proposition}[Covariance characterization]\label{w07:prop:covariance}
A holomorphic function $F$ belongs to the range of $\Bcal_{N,j}$ if and only if
\[
F(\omega z)=\omega^jF(z).
\]
\end{proposition}

\begin{proof}
Every monomial selected by $\Bcal_{N,j}$ has the stated covariance.  Conversely, write $F=\sum_k\Bcal_{N,k}F$.  Replacing $z$ by $\omega z$ gives
\[
\sum_k\omega^k\Bcal_{N,k}F
=
\omega^j\sum_k\Bcal_{N,k}F.
\]
Application of $\Bcal_{N,k}$ gives
\[
(\omega^k-\omega^j)\Bcal_{N,k}F=0.
\]
The powers $1,\omega,\ldots,\omega^{N-1}$ are distinct, so
$\Bcal_{N,k}F=0$ for $k\ne j$.
\end{proof}

Multiplication is not diagonal in these coordinates. The residue labels add
modulo $N$. This is the scalar cyclic instance of the packet product from
Paper I.

\begin{theorem}[Cyclic product law]\label{w07:thm:cyclic_product}
If $F$ and $G$ are holomorphic on the same rotation-invariant domain, then
\[
\Bcal_{N,k}(FG)
=
\sum_{\substack{0\leq i,j<N\\ i+j\equiv k\bmod N}}
(\Bcal_{N,i}F)(\Bcal_{N,j}G).
\]
\end{theorem}

\begin{proof}
Write $F=\sum_iF_i$ and $G=\sum_jG_j$, where
$F_i=\Bcal_{N,i}F$ and $G_j=\Bcal_{N,j}G$.  Their covariance gives
\[
(F_iG_j)(\omega z)=\omega^{i+j}F_i(z)G_j(z),
\]
so $F_iG_j$ belongs to the packet labeled by $i+j$ modulo $N$.
Expanding the finite product and applying $\Bcal_{N,k}$ gives the formula.
\end{proof}

%
\begin{workednote}{A term can return to a lower residue}
For \(N=3\), set \(F=1+z^2\) and \(G=z+z^2\). Which terms of \(FG\) have address \(1\)? The constant in \(F\) pairs with \(z\) in \(G\). The two quadratic terms also contribute, since \(2+2=4\equiv1\pmod 3\). Thus \(\mathcal B_{3,1}(FG)=z+z^4\). We reduce the address modulo three while keeping the full exponent of every monomial.
\end{workednote}

\begin{remark}\label{w07:rem:formal_analytic}
Every identity in this section holds formally.  In the holomorphic setting, the finite projector sums preserve local uniform convergence.  No choice of branch is involved.
\end{remark}

\section{The transfer exponential basis}\label{w07:sec:transfer_exponential}

\begin{definition}\label{w07:def:transfer_exponential}
For $\lambda\in\CC$ and $0\leq j<N$, define
\[
\Efun_{N,j}(\lambda z)
=
\Bcal_{N,j}(e^{\lambda z})
=
\sum_{n\geq0}\frac{(\lambda z)^{Nn+j}}{(Nn+j)!}.
\]
\end{definition}

\begin{theorem}[Differential cycle and initial data]\label{w07:thm:exponential_cycle}
For $1\leq j<N$,
\[
\frac{d}{dz}\Efun_{N,j}(\lambda z)
=
\lambda\Efun_{N,j-1}(\lambda z),
\]
while
\[
\frac{d}{dz}\Efun_{N,0}(\lambda z)
=
\lambda\Efun_{N,N-1}(\lambda z).
\]
Thus
\[
\frac{d^N}{dz^N}\Efun_{N,j}(\lambda z)
=
\lambda^N\Efun_{N,j}(\lambda z).
\]
For $0\leq k<N$,
\[
\left.\frac{d^k}{dz^k}\Efun_{N,j}(\lambda z)\right|_{z=0}
=
\delta_{kj}\lambda^j.
\]
If $\lambda\ne0$, the $N$ functions $\Efun_{N,j}(\lambda z)$ form a basis of the solution space of $y^{(N)}=\lambda^Ny$.
\end{theorem}

\begin{proof}
Termwise differentiation gives the cyclic derivative formulas.  One full cycle contributes $\lambda^N$.  The first nonzero term of $\Efun_{N,j}(\lambda z)$ is $(\lambda z)^j/j!$, which gives the initial data.  The initial value vectors are linearly independent when $\lambda\ne0$.  The solution space of an order $N$ constant coefficient equation has dimension $N$, so these functions form a basis.
\end{proof}

\begin{corollary}[Wronskian of the transfer basis]\label{w07:cor:wronskians}
Assume $N\geq2$. For $\lambda\ne0$, the Wronskian of the ordered basis
\[
\Efun_{N,0}(\lambda z),\ldots,\Efun_{N,N-1}(\lambda z)
\]
is the constant
\[
\lambda^{N(N-1)/2}.
\]
\end{corollary}

\begin{proof}
At the origin, the derivative matrix is diagonal with entries
\[
1,\lambda,\ldots,\lambda^{N-1}.
\]
For an explicit determinant proof, write each basis function as a finite
sum of exponentials with exponents $a_\ell=\lambda\omega^\ell$.
Its derivative matrix factors as
\[
W(z)=V\,\operatorname{diag}(e^{a_\ell z})\,C,
\qquad V_{k\ell}=a_\ell^k,
\]
where $C$ is the constant matrix of Fourier weights. Thus
\[
\det W(z)=e^{z\sum_\ell a_\ell}\det W(0)=\det W(0),
\]
because $N\geq2$ implies $\sum_\ell\omega^\ell=0$.
The product of the diagonal initial values is the stated power of $\lambda$.
\end{proof}

\begin{corollary}[Addition law]\label{w07:cor:exponential_addition}
For $0\leq k<N$,
\[
\Efun_{N,k}(\lambda(z+w))
=
\sum_{\substack{0\leq i,j<N\\ i+j\equiv k\bmod N}}
\Efun_{N,i}(\lambda z)\Efun_{N,j}(\lambda w).
\]
\end{corollary}

\begin{proof}
Expand $e^{\lambda(z+w)}=e^{\lambda z}e^{\lambda w}$ as a
bivariate power series.  A term $z^a w^b$ contributes to the
$k$th section exactly when $a+b\equiv k\bmod N$.  Grouping first by
$i\equiv a\bmod N$ and $j\equiv b\bmod N$ gives the displayed sum.
\end{proof}

The basis also has a scalar hypergeometric form.

\begin{theorem}[Hypergeometric form]\label{w07:thm:hypergeometric_form}
Let
\[
A_{N,j}
=
\left\{
\frac{j+m}{N}
\mathrel{:}
1\leq m\leq N
\text{ and }
j+m\ne N
\right\}.
\]
Then
\[
\Efun_{N,j}(\lambda z)
=
\frac{(\lambda z)^j}{j!}
{}_0F_{N-1}
\left(
\begin{matrix}-\\ A_{N,j}\end{matrix}
\mathrel{,}
\frac{(\lambda z)^N}{N^N}
\right).
\]
\end{theorem}

\begin{proof}
The multiplication formula for the gamma function gives
\[
(Nn+j)!
=
j!N^{Nn}n!
\prod_{a\in A_{N,j}}(a)_n.
\]
Indeed, the $N$ Pochhammer factors supplied by the multiplication formula
are $((j+m)/N)_n$ for $1\leq m\leq N$; the excluded factor is
$((j+N-j)/N)_n=(1)_n=n!$.
Insertion into the defining series gives the stated hypergeometric expansion.
\end{proof}

\begin{example}\label{w07:ex:classical_exponential}
For $N=1$, the only section is $e^{\lambda z}$.  For $N=2$,
\[
\Efun_{2,0}(z)=\cosh z,
\qquad
\Efun_{2,1}(z)=\sinh z.
\]
These are classical instances of the same cyclic basis.
\end{example}

\section{Signed cyclic sections and the distinguished denominator}\label{w07:sec:signed_system}

\begin{definition}\label{w07:def:signed_sections}
For $0\leq j<N$, define
\[
\Dfun_{N,j}(z)
=
\sum_{n\geq0}(-1)^n\frac{z^{Nn+j}}{(Nn+j)!}.
\]
The distinguished signed denominator is
\[
\Dfun_N(z)=\Dfun_{N,0}(z).
\]
\end{definition}

Fix any $\rho\in\CC$ with $\rho^N=-1$.

\begin{proposition}[Relation with the transfer exponential]\label{w07:prop:signed_exponential_relation}
For every $j$,
\[
\Dfun_{N,j}(z)
=
\rho^{-j}\Efun_{N,j}(\rho z).
\]
\end{proposition}

\begin{proof}
The coefficient of $z^{Nn+j}$ on the right is
\[
\rho^{-j}\rho^{Nn+j}\frac1{(Nn+j)!}
=
(-1)^n\frac1{(Nn+j)!}.
\]
\end{proof}

\begin{theorem}[Signed derivative cycle]\label{w07:thm:signed_cycle}
For $1\leq j<N$,
\[
\Dfun_{N,j}'=\Dfun_{N,j-1},
\]
and
\[
\Dfun_{N,0}'=-\Dfun_{N,N-1}.
\]
Every signed section satisfies
\[
\Dfun_{N,j}^{(N)}=-\Dfun_{N,j}.
\]
The $N$ signed sections form the basis of $y^{(N)}=-y$ determined by
\[
\Dfun_{N,j}^{(k)}(0)=\delta_{jk}
\]
for $0\leq j,k<N$.
\end{theorem}

\begin{proof}
The derivative formulas follow directly from the series.  The first nonzero term of $\Dfun_{N,j}$ is $z^j/j!$, so the initial value matrix is the identity.  The basis statement follows from the dimension of the solution space.
\end{proof}

\begin{corollary}[Wronskian of the signed basis]\label{w07:cor:signed_wronskian}
Assume $N\geq2$. The Wronskian of
\[
\Dfun_{N,0}(z),\ldots,\Dfun_{N,N-1}(z)
\]
is one.
\end{corollary}

\begin{proof}
The derivative matrix at the origin is the identity. The determinant
factorization in the proof of \cref{w07:cor:wronskians} applies with
$a_\ell=\rho\omega^\ell$ and with the signed-section Fourier weights.
Since $\sum_\ell a_\ell=0$, the determinant is constant and equals one.
\end{proof}

\begin{proposition}[Twisted addition law]\label{w07:prop:signed_addition}
For $0\leq k<N$,
\[
\Dfun_{N,k}(z+w)
=
\sum_{\substack{0\leq i,j<N\\ i+j\equiv k\bmod N}}
(-1)^{\lfloor(i+j)/N\rfloor}
\Dfun_{N,i}(z)\Dfun_{N,j}(w).
\]
\end{proposition}

\begin{proof}
Use \cref{w07:prop:signed_exponential_relation,w07:cor:exponential_addition}.  The factor introduced by a pair $(i,j)$ is
\[
\rho^{i+j-k}.
\]
Since $0\leq i+j\leq2N-2$ and $i+j\equiv k\bmod N$, this factor is one when $i+j=k$ and $-1$ when $i+j=k+N$.
\end{proof}

\begin{theorem}[Finite exponential representation]\label{w07:thm:finite_exponential_representation}
Let
\[
\Rcal_N=\{\eta\in\CC\mathrel{:}\eta^N=-1\}.
\]
Then
\[
\Dfun_N(z)
=
\frac1N\sum_{\eta\in\Rcal_N}e^{\eta z}.
\]
More generally,
\[
\Dfun_{N,j}(z)
=
\frac{\rho^{-j}}N
\sum_{\ell=0}^{N-1}
\omega^{-j\ell}e^{\rho\omega^\ell z}.
\]
\end{theorem}

\begin{proof}
The second formula is the root filter expression for $\rho^{-j}\Efun_{N,j}(\rho z)$.  The first is the case $j=0$.
\end{proof}

\begin{definition}\label{w07:def:reduced_denominator}
Define the reduced denominator
\[
\Delta_N(w)
=
\sum_{n\geq0}(-1)^n\frac{w^n}{(Nn)!}.
\]
Then
\[
\Dfun_N(z)=\Delta_N(z^N).
\]
\end{definition}

\begin{corollary}[Symmetries]\label{w07:cor:denominator_symmetries}
The denominator satisfies
\[
\Dfun_N(\omega z)=\Dfun_N(z)
\]
and
\[
\Dfun_N(\overline z)=\overline{\Dfun_N(z)}.
\]
Its nonzero zeros occur in orbits under multiplication by the $N$th roots of unity and under complex conjugation.
\end{corollary}

\begin{proof}
The first identity follows from the powers $z^{Nn}$.  The second follows from the real coefficients.  Both symmetries preserve the zero set and multiplicity.
\end{proof}

\begin{example}\label{w07:ex:small_denominators}
The first denominators are
\[
\Dfun_1(z)=e^{-z},
\qquad
\Dfun_2(z)=\cos z.
\]
For $N=3$,
\[
\Dfun_3(z)
=
\frac13\left(
e^{-z}
+2e^{z/2}\cos\left(\frac{\sqrt3z}{2}\right)
\right).
\]
For $N=4$,
\[
\Dfun_4(z)
=
\cos\left(\frac z{\sqrt2}\right)
\cosh\left(\frac z{\sqrt2}\right).
\]
\end{example}

\section{A finite algebra and matrix model}\label{w07:sec:finite_algebra}

\begin{keyidea}
The signed shift is a finite carrier for the differential cycle. At order four, three basis steps have coefficient one and the final step has coefficient minus one. Four steps return the vector with reversed sign. The matrix exponential packages every finite path length in one analytic expression.
\end{keyidea}
\modelfigure{signed_cycle}{The exact signed shift $J_4$. Source columns and target rows describe the same action as the cycle on the left. Direct integer multiplication verifies $J_4^4=-I$.}{fig:signed-cycle}

The derivative and addition laws can be read from one finite algebra identity.  This formulation also identifies the exponent polygon as the spectrum of a signed cyclic shift.

\begin{definition}\label{w07:def:cyclic_algebras}
Let
\[
\mathfrak A_N^+=\CC[\xi]/(\xi^N-1)
\]
and
\[
\mathfrak A_N^-=\CC[\xi]/(\xi^N+1).
\]
Every element has a unique representative of degree below $N$.
\end{definition}

\begin{theorem}[Finite algebra exponential identities]\label{w07:thm:finite_algebra_exponentials}
In $\mathfrak A_N^+$ one has
\[
e^{\lambda z\xi}
=
\sum_{j=0}^{N-1}\Efun_{N,j}(\lambda z)\xi^j.
\]
In $\mathfrak A_N^-$ one has
\[
e^{z\xi}
=
\sum_{j=0}^{N-1}\Dfun_{N,j}(z)\xi^j.
\]
Differentiation and multiplication of these identities recover the cyclic derivative systems and the two addition laws.
\end{theorem}

\begin{proof}
Expand the exponential and write every exponent uniquely as $Nn+j$.  In $\mathfrak A_N^+$, the relation $\xi^{Nn+j}=\xi^j$ gives the transfer sections.  In $\mathfrak A_N^-$, the relation $\xi^{Nn+j}=(-1)^n\xi^j$ gives the signed sections.

Differentiation multiplies by $\lambda\xi$ in the first algebra and by $\xi$ in the second.  Reduction of the product by the defining relation gives the derivative cycles.  The identity
\[
e^{(z+w)\xi}=e^{z\xi}e^{w\xi}
\]
gives the addition laws after comparison of the coefficients of $1,\xi,\ldots,\xi^{N-1}$.
\end{proof}

\begin{definition}\label{w07:def:signed_shift_matrix}
Let $J_N$ be the signed cyclic shift on the standard basis $e_0,\ldots,e_{N-1}$ of $\CC^N$, defined by
\[
J_Ne_j=e_{j+1}
\quad (0\leq j<N-1),
\qquad
J_Ne_{N-1}=-e_0.
\]
Then $J_N^N=-I$.
\end{definition}

\begin{theorem}[Companion matrix realization]\label{w07:thm:companion_matrix_realization}
Put
\[
\mathbf D_N(z)
=
\begin{pmatrix}
\Dfun_{N,0}(z)\\
\Dfun_{N,1}(z)\\
\vdots\\
\Dfun_{N,N-1}(z)
\end{pmatrix}.
\]
Then
\[
\mathbf D_N(z)=e^{zJ_N}e_0
\]
and
\[
\Dfun_N(z)=\frac1N\tr(e^{zJ_N}).
\]
The eigenvalues of $J_N$ are the $N$ roots of $-1$, each with multiplicity one.
\end{theorem}

\begin{proof}
The vector $e^{zJ_N}e_0$ has derivative $J_Ne^{zJ_N}e_0$ and initial value $e_0$.  Its components therefore satisfy the same signed derivative cycle and initial data as $\mathbf D_N$.  Uniqueness for the linear system gives the first identity.

The vectors
\[
e_0,J_Ne_0,\ldots,J_N^{N-1}e_0
\]
are the standard basis.  Thus $e_0$ is cyclic for $J_N$, so the
minimal polynomial of $J_N$ has degree $N$.  Since $J_N^N=-I$, that
minimal polynomial divides $x^N+1$ and therefore equals $x^N+1$.
The characteristic polynomial has the same degree and is divisible
by the minimal polynomial, so it too equals $x^N+1$.  This polynomial
has distinct roots.  Consequently $J_N$ is diagonalizable and its
spectrum consists of all $N$ roots of $-1$, each once.  Hence
\[
\tr(e^{zJ_N})
=
\sum_{\eta^N=-1}e^{\eta z}
=
N\Dfun_N(z)
\]
by \cref{w07:thm:finite_exponential_representation}.
\end{proof}

\begin{corollary}[Entries of the fundamental matrix]\label{w07:cor:fundamental_matrix_entries}
For $0\leq p,q<N$, let $d_{pq}$ be the member of $\{0,\ldots,N-1\}$ congruent to $p-q$ modulo $N$.  Put
\[
\varepsilon_{pq}
=
\begin{cases}
1,&p\geq q,\\
-1,&p<q.
\end{cases}
\]
Then
\[
\bigl(e^{zJ_N}\bigr)_{pq}
=
\varepsilon_{pq}\Dfun_{N,d_{pq}}(z).
\]
Thus every entry of the fundamental matrix is one of the signed sections, with the sign recording whether the cyclic path from $q$ to $p$ crosses the signed edge.
\end{corollary}

\begin{proof}
For every nonnegative integer $n$,
\[
J_N^{Nn+d_{pq}}e_q
=
(-1)^n\varepsilon_{pq}e_p.
\]
Only powers whose exponent is congruent to $d_{pq}$ modulo $N$ contribute to the $(p,q)$ entry of the exponential.  Therefore
\[
\bigl(e^{zJ_N}\bigr)_{pq}
=
\varepsilon_{pq}
\sum_{n\geq0}(-1)^n
\frac{z^{Nn+d_{pq}}}{(Nn+d_{pq})!}.
\]
This is the stated formula.
\end{proof}

\Needspace{16\baselineskip}
\begin{corollary}[Addition and inversion laws for the companion matrix]\label{w07:cor:companion_addition_inversion}
Assume $N\geq2$.  The matrix
\[
U_N(z)=e^{zJ_N}
\]
satisfies
\[
U_N(z+w)=U_N(z)U_N(w),
\qquad
U_N(z)^{-1}=U_N(-z),
\qquad
\det U_N(z)=1.
\]
Its first column is $\mathbf D_N(z)$, and all of its entries are given by \cref{w07:cor:fundamental_matrix_entries}.
\end{corollary}

\begin{proof}
The first two identities are the exponential group law.  Since $\tr J_N=0$,
\[
\det(e^{zJ_N})=e^{z\tr J_N}=1.
\]
The first column statement is \cref{w07:thm:companion_matrix_realization}.
\end{proof}

%
\begin{workednote}{An invertible matrix with a vanishing entry}
At \(N=2\) the companion sends \(e_0\) to \(e_1\) and \(e_1\) to \(-e_0\). Since \(J_2^2=-I\), the even and odd powers in the exponential give
\[
 U_2(z)=I\cos z+J_2\sin z=
 \begin{pmatrix}\cos z&-\sin z\\ \sin z&\cos z\end{pmatrix}.
\]
At \(z=\pi/2\), this matrix is a quarter turn. It has determinant one, and its inverse is the opposite quarter turn. Yet the first entry of its first column is zero. This distinction matters in the next part. The scalar reciprocal \(1/\mathsf D_2(z)=1/\cos z\) has a pole there even though the matrix inverse \(U_2(-z)\) exists everywhere.
\end{workednote}

\par
\part{Reciprocal coefficients and polynomial families}
\section{Reciprocal powers and parameter polynomials}\label{w07:sec:reciprocal_powers}

\begin{readerroadmap}
A unit constant term makes the formal reciprocal unambiguous. To compute one coefficient, only finitely many earlier coefficients are needed. The later analytic theory explains how those exact coefficients relate to the full zero set.
\end{readerroadmap}
\modelfigure{reciprocal_normalization}{At $N=2$ and $r=1$, the reciprocal is $\sec z$. The upper row gives block exponential coefficients and the lower row gives ordinary Taylor coefficients. Both rows encode the same five terms.}{fig:reciprocal-normalization}

Since $\Dfun_N(0)=1$, its formal logarithm is defined at the origin.  On a
simply connected zero-free region containing the origin, there is a unique
holomorphic branch normalized by $\log\Dfun_N(0)=0$, and its germ at the
origin agrees with the formal logarithm.

\begin{definition}\label{w07:def:reciprocal_family}
For $r\in\CC$, define
\[
\Sfun_N^{(r)}(z)
=
\Dfun_N(z)^{-r}
=
\exp\bigl(-r\log\Dfun_N(z)\bigr).
\]
Write
\[
\Sfun_N^{(r)}(z)
=
\sum_{n\geq0}P_{N,n}(r)\frac{z^{Nn}}{(Nn)!}.
\]
Define the logarithmic coefficients $\kappa_{N,m}$ by
\[
-\log\Delta_N(w)
=
\sum_{m\geq1}\kappa_{N,m}\frac{w^m}{m}.
\]
\end{definition}

%
\begin{workednote}{What happens at a zero of the denominator?}
Near a zero \(\rho\) of multiplicity \(m\), write \(\mathsf D_N(z)=(z-\rho)^m g(z)\) with \(g(\rho)\ne0\). On a small slit disk the chosen branch has a factor \((z-\rho)^{-mr}\) times a nonvanishing holomorphic factor. One positive circuit multiplies the value by \(\exp(-2\pi i mr)\). For positive integral \(r\) the pole has order \(mr\). For \(r=1/2\) a simple zero reverses the sign after a circuit, whereas a double zero gives a simple pole on either local choice. All these cases share the same formal prescription at the origin. The nearest-pole expansion in Theorem~\ref{w07:thm:nearest_circle_expansion} assumes positive integral \(r\) and simple nearest zeros.
\end{workednote}

The polynomial dependence on $r$ can be read directly from the formal logarithm.  We use the complete exponential Bell polynomials $B_n$ defined by
\[
\exp\left(\sum_{m\geq1}x_m\frac{t^m}{m!}\right)
=
\sum_{n\geq0}B_n(x_1,\ldots,x_n)\frac{t^n}{n!}.
\]

\begin{theorem}[Bell polynomial formula]\label{w07:thm:reciprocal_bell}
For every $n\geq0$,
\[
P_{N,n}(r)
=
\frac{(Nn)!}{n!}
B_n\bigl(
 r\kappa_{N,1},
 r\,1!\,\kappa_{N,2},
 \ldots,
 r\,(n-1)!\,\kappa_{N,n}
\bigr).
\]
For $n\geq1$, this is a polynomial in $r$ of exact degree $n$.  Its leading coefficient is
\[
\frac{(Nn)!}{n!(N!)^n}.
\]
\end{theorem}

\begin{proof}
The identity
\[
\Delta_N(w)^{-r}
=
\exp\left(
 r\sum_{m\geq1}\kappa_{N,m}\frac{w^m}{m}
\right)
\]
fits the defining generating function for $B_n$ with
\[
x_m=r(m-1)!\kappa_{N,m}.
\]
The coefficient of $w^n$ is therefore the displayed Bell polynomial divided by $n!$.  Multiplication by $(Nn)!$ gives $P_{N,n}(r)$.  Since
\[
\Delta_N(w)=1-\frac{w}{N!}+O(w^2),
\]
we have $\kappa_{N,1}=1/N!$.  The term $x_1^n$ gives the stated leading coefficient, which is nonzero.
\end{proof}

The coefficients also satisfy a triangular recurrence that does not require the logarithmic coefficients to be known first.

\begin{theorem}[Parameter recurrence]\label{w07:thm:parameter_recurrence}
We have $P_{N,0}(r)=1$.  For $n\geq1$,
\[
\begin{aligned}
P_{N,n}(r)
={}&-
\sum_{k=1}^{n-1}
(-1)^k
\binom{Nn-1}{Nk}
P_{N,n-k}(r)
\\
&-r
\sum_{k=1}^{n}
(-1)^k
\binom{Nn-1}{Nk-1}
P_{N,n-k}(r).
\end{aligned}
\]
\end{theorem}

\begin{proof}
Set $S=\Dfun_N^{-r}$.  Logarithmic differentiation gives
\[
\Dfun_NS'+r\Dfun_N'S=0.
\]
Taking the coefficient of $z^{Nn-1}/(Nn-1)!$ gives
\[
\sum_{k=0}^{n-1}(-1)^k
\binom{Nn-1}{Nk}P_{N,n-k}(r)
+r\sum_{k=1}^{n}(-1)^k
\binom{Nn-1}{Nk-1}P_{N,n-k}(r)=0.
\]
The term with $k=0$ in the first sum is $P_{N,n}(r)$, and every
other term has a smaller block index.  Rearrangement gives the formula.
\end{proof}

\begin{theorem}[Additive parameter law for reciprocal powers]\label{w07:thm:reciprocal_parameter_addition}
For all $r,s\in\CC$,
\[
\Sfun_N^{(r)}(z)\Sfun_N^{(s)}(z)
=
\Sfun_N^{(r+s)}(z)
\]
as a formal identity and on every common zero-free region with a fixed logarithm.  Consequently,
\[
P_{N,n}(r+s)
=
\sum_{q=0}^{n}
\binom{Nn}{Nq}
P_{N,q}(r)P_{N,n-q}(s).
\]
\end{theorem}

\begin{proof}
Both statements follow by adding the exponents of the same logarithm and then multiplying the block exponential generating series.
\end{proof}

\begin{corollary}[A sequence of binomial type]\label{w07:cor:binomial_type}
Define
\[
A_{N,n}(r)
=
\frac{n!}{(Nn)!}P_{N,n}(r).
\]
Then
\[
A_{N,n}(r+s)
=
\sum_{q=0}^{n}
\binom nq
A_{N,q}(r)A_{N,n-q}(s).
\]
Thus $(A_{N,n})_{n\geq0}$ is a polynomial sequence of binomial type.
\end{corollary}

\begin{proof}
Multiply the coefficient identity in \cref{w07:thm:reciprocal_parameter_addition} by $n!/(Nn)!$ and simplify the factorials.
\end{proof}

The recurrence in \cref{w07:thm:parameter_recurrence} uses the coefficients of the original denominator.  A second recurrence uses only the logarithmic coefficients and is often shorter.

\begin{theorem}[Logarithmic Newton recurrence]\label{w07:thm:logarithmic_newton_recurrence}
Set
\[
b_{N,n}(r)=\frac{P_{N,n}(r)}{(Nn)!}.
\]
Then $b_{N,0}(r)=1$ and
for every $n\geq1$,
\[
nb_{N,n}(r)
=
r\sum_{k=1}^{n}\kappa_{N,k}b_{N,n-k}(r).
\]
Equivalently,
\[
P_{N,n}(r)
=
\frac r n
\sum_{k=1}^{n}
\frac{(Nn)!}{(N(n-k))!}
\kappa_{N,k}P_{N,n-k}(r).
\]
If $p_k=r\kappa_{N,k}$, then, for $n\geq1$,
\[
b_{N,n}(r)
=
\frac1{n!}
\det
\begin{pmatrix}
p_1&-1&0&\cdots&0\\
p_2&p_1&-2&\cdots&0\\
p_3&p_2&p_1&\ddots&\vdots\\
\vdots&\vdots&\ddots&\ddots&-(n-1)\\
p_n&p_{n-1}&\cdots&p_2&p_1
\end{pmatrix}.
\]
\end{theorem}

\begin{proof}
Let
\[
B_r(w)=\Delta_N(w)^{-r}
=
\sum_{n\geq0}b_{N,n}(r)w^n.
\]
Logarithmic differentiation gives
\[
\frac{B_r'(w)}{B_r(w)}
=
r\sum_{k\geq1}\kappa_{N,k}w^{k-1}.
\]
Comparison of the coefficient of $w^{n-1}$ proves the recurrence.

Let $D_n$ denote the displayed determinant, with $D_0=1$.  Expansion along the last row gives
\[
D_n
=
\sum_{k=1}^{n}
\frac{(n-1)!}{(n-k)!}p_kD_{n-k}.
\]
Here the cofactor sign is canceled by the product of the negative
superdiagonal entries $-(n-k+1),\ldots,-(n-1)$.
Thus $D_n/n!$ satisfies the same recurrence and initial value as $b_{N,n}(r)$.
\end{proof}

\begin{corollary}[The first three reciprocal polynomials]\label{w07:cor:first_reciprocal_polynomials}
For every $N\geq1$,
\[
P_{N,1}(r)=r,
\]
\[
P_{N,2}(r)
=
r\left[
\frac12\binom{2N}{N}(r+1)-1
\right],
\]
and
\[
P_{N,3}(r)
=
r\left[
\frac{(3N)!}{6(N!)^3}(r+1)(r+2)
-
\binom{3N}{N}(r+1)
+1
\right].
\]
\end{corollary}

\begin{proof}
The first logarithmic coefficients are
\[
\kappa_{N,1}=\frac1{N!},
\]
\[
\kappa_{N,2}=\frac1{(N!)^2}-\frac2{(2N)!},
\]
and
\[
\kappa_{N,3}
=
\frac1{(N!)^3}
-
\frac3{N!(2N)!}
+
\frac3{(3N)!}.
\]
Insert these values into \cref{w07:thm:reciprocal_bell} and simplify.
\end{proof}

\begin{corollary}\label{w07:cor:factor_r}
For $n\geq1$, the polynomial $P_{N,n}(r)$ is divisible by $r$.
\end{corollary}

\begin{proof}
At $r=0$, the reciprocal family is the constant function one.  Every positive-index block coefficient therefore vanishes.
\end{proof}

\begin{example}\label{w07:ex:reciprocal_polynomials}
For $N=1$, one has $\Dfun_1(z)^{-r}=e^{rz}$ and $P_{1,n}(r)=r^n$.  For $N=2$,
\[
P_{2,1}(r)=r,
\]
\[
P_{2,2}(r)=r(3r+2),
\]
and
\[
P_{2,3}(r)=r(15r^2+30r+16).
\]
At $r=1$, these are the positive secant coefficients.
\end{example}

\section{Logarithmic derivatives and Riccati equations}\label{w07:sec:tangent}

\begin{microexample}[title={A coefficient calculation at order two}]
Write $\Delta_2(w)^{-r}=\sum_{n\geq0}b_n(r)w^n$. Since
\[
\Delta_2(w)=1-\frac w2+\frac{w^2}{24}+O(w^3),
\qquad -\log\Delta_2(w)=\frac w2+\frac{w^2}{12}+O(w^3),
\]
the first logarithmic coefficients are $\kappa_{2,1}=1/2$ and $\kappa_{2,2}=1/6$. Newton's recurrence gives
\[
b_1(r)=\frac r2,\qquad
2b_2(r)=r\left(\frac r4+\frac16\right).
\]
Restoring the factorial normalization yields $P_{2,1}(r)=r$ and $P_{2,2}(r)=r(3r+2)$. At $r=1$, the second value is five. No zero-location assumption is needed for this finite calculation.
\end{microexample}
\modelfigure{parameter_polynomials}{The two exact parameter polynomials from the worked calculation. Each plotted curve evaluates its displayed formula. The points at $r=1$ recover the first two positive-index secant coefficients.}{fig:parameter-polynomials}

\begin{definition}\label{w07:def:transfer_tangent}
Define the transfer tangent
\[
\Tfun_N(z)
=-\frac{\Dfun_N'(z)}{\Dfun_N(z)}.
\]
Near the origin, its convergent block expansion has the form
\[
\Tfun_N(z)
=
\sum_{n\geq0}T_N(n)
\frac{z^{Nn+N-1}}{(Nn+N-1)!}.
\]
\end{definition}

\begin{proposition}[Logarithmic coefficient formula]\label{w07:prop:tangent_kappa}
The transfer tangent satisfies
\[
\Tfun_N(z)
=
N\sum_{m\geq1}\kappa_{N,m}z^{Nm-1}.
\]
Equivalently,
\[
T_N(n)
=
N(Nn+N-1)!\kappa_{N,n+1}.
\]
\end{proposition}

\begin{proof}
Since $\Dfun_N(z)=\Delta_N(z^N)$,
\[
-\frac{\Dfun_N'(z)}{\Dfun_N(z)}
=
-Nz^{N-1}\frac{\Delta_N'(z^N)}{\Delta_N(z^N)}.
\]
Differentiate the defining series for $-\log\Delta_N$ and compare coefficients.
\end{proof}

\begin{theorem}[Tangent recurrence]\label{w07:thm:tangent_recurrence}
The coefficients satisfy $T_N(0)=1$ and
\[
T_N(n)
=
(-1)^n
-
\sum_{k=1}^{n}
(-1)^k
\binom{Nn+N-1}{Nk}
T_N(n-k).
\]
\end{theorem}

\begin{proof}
The defining equation is
\[
\Dfun_N\Tfun_N=-\Dfun_N'.
\]
Extracting the coefficient of $z^{Nn+N-1}/(Nn+N-1)!$ gives
\[
\sum_{k=0}^{n}(-1)^k
\binom{Nn+N-1}{Nk}T_N(n-k)=(-1)^n.
\]
Isolating the $k=0$ term gives the recurrence.
\end{proof}

\begin{corollary}[Derivative of the reciprocal family]\label{w07:cor:reciprocal_derivative}
For every $r\in\CC$, the formal identity
\[
\frac{d}{dz}\Sfun_N^{(r)}(z)
=
r\Tfun_N(z)\Sfun_N^{(r)}(z)
\]
holds.  The same identity holds analytically on every zero-free
domain on which the logarithm used to define $\Sfun_N^{(r)}$ is fixed.
\end{corollary}

\begin{proof}
Differentiate $\Dfun_N^{-r}$ on a zero-free region.  The formal identity follows from the same logarithmic calculation.
\end{proof}

For a function $g$, define the complete differential Bell polynomial $Y_N$ by
\[
\frac{d^N}{dz^N}e^{g(z)}
=
e^{g(z)}Y_N\bigl(g',g'',\ldots,g^{(N)}\bigr).
\]

\begin{theorem}[Scalar higher Riccati identity]\label{w07:thm:higher_riccati}
At every point of the open set $\{z:\Dfun_N(z)\ne0\}$,
\[
Y_N\bigl(
-\Tfun_N,
-\Tfun_N',
\ldots,
-\Tfun_N^{(N-1)}
\bigr)
=-1.
\]
\end{theorem}

\begin{proof}
Write $\Dfun_N=e^g$ locally.  Then $g'=-\Tfun_N$.  Divide the equation $\Dfun_N^{(N)}=-\Dfun_N$ by $\Dfun_N$ and use the defining identity for $Y_N$.
\end{proof}

This scalar identity follows from one ordinary differential equation. It does
not redevelop the general nonlinear operation-tree theory of Paper III.

\begin{example}\label{w07:ex:ordinary_tangent}
For $N=1$, $\Tfun_1=1$.  For $N=2$, $\Dfun_2=\cos z$ and $\Tfun_2=\tan z$.  The Riccati equation becomes
\[
\Tfun_2'=1+\Tfun_2^2.
\]
\end{example}

\section{Residue-section reciprocals and Appell systems}\label{w07:sec:residue_section}

The section $\Efun_{N,j}$ has a forced zero of order $j$ at the origin.  Removing it leaves a unit series in $z^N$.

\begin{definition}\label{w07:def:normalized_section}
For $0\leq j<N$, define
\[
\Phi_{N,j}(w)
=
j!\sum_{n\geq0}\frac{w^n}{(Nn+j)!}.
\]
Then
\[
\Efun_{N,j}(z)
=
\frac{z^j}{j!}\Phi_{N,j}(z^N).
\]
Define the residue-section reciprocal function
\[
\Cfun_{N,j}(z)
=
\Phi_{N,j}(z^N)^{-1}
=
\frac{z^j/j!}{\Efun_{N,j}(z)}.
\]
For $j>0$, the last quotient at $z=0$ is interpreted by its removable
continuation, namely the first expression in the display.
Write
\[
\Cfun_{N,j}(z)
=
\sum_{n\geq0}C_{N,j}(n)\frac{z^{Nn}}{(Nn)!}.
\]
\end{definition}

\begin{theorem}[Triangular inverse system]\label{w07:thm:triangular_inverse}
The coefficients are determined by $C_{N,j}(0)=1$ and
\[
\sum_{q=0}^{n}
\binom{Nn+j}{Nq}
C_{N,j}(q)
=
\delta_{n0}.
\]
For $n\geq1$,
\[
C_{N,j}(n)
=
-
\frac{
\displaystyle\sum_{q=0}^{n-1}
\binom{Nn+j}{Nq}C_{N,j}(q)
}{
\displaystyle\binom{Nn+j}{Nn}
}.
\]
\end{theorem}

\begin{proof}
Multiply the defining series for $\Cfun_{N,j}$ and $\Efun_{N,j}$.  Their product is $z^j/j!$.  At degree $Nn+j$, multiplication by $(Nn+j)!$ gives the stated binomial coefficient.  The diagonal coefficient is nonzero, so the system is triangular.
\end{proof}

\begin{definition}\label{w07:def:residue_section_power}
For $r\in\CC$, define formal coefficients $C_{N,j,n}(r)$ by
\[
\Cfun_{N,j}(z)^r
=
\sum_{n\geq0}C_{N,j,n}(r)\frac{z^{Nn}}{(Nn)!}.
\]
On a simply connected region containing $0$ and avoiding the zeros of $\Phi_{N,j}(z^N)$, interpret this power as $e^{rL}$, where $L$ is the holomorphic logarithm of $\Cfun_{N,j}$ normalized by $L(0)=0$.
\end{definition}

\begin{theorem}[Parameter-addition law for residue-section reciprocals]\label{w07:thm:residue_section_parameter_addition}
For each $n\geq1$, the coefficient $C_{N,j,n}(r)$ is a polynomial in $r$ of exact degree $n$.  Its leading coefficient is
\[
\frac{(Nn)!}{n!}
\left(-\frac{j!}{(N+j)!}\right)^n.
\]
It satisfies
\[
C_{N,j,n}(r+s)
=
\sum_{q=0}^{n}
\binom{Nn}{Nq}
C_{N,j,q}(r)C_{N,j,n-q}(s).
\]
In particular,
\[
C_{N,j,n}(1)=C_{N,j}(n).
\]
\end{theorem}

\begin{proof}
The unit series $\Phi_{N,j}(w)^{-1}$ has a formal logarithm with zero constant term.  Its linear term is
\[
-\frac{j!}{(N+j)!}w.
\]
Exponentiation after multiplication by $r$ shows that the coefficient of $w^n$ is a polynomial of degree at most $n$.  The $n$th power of the linear logarithmic term gives the displayed nonzero leading coefficient, so the degree is exactly $n$.  Multiplication of the powers with parameters $r$ and $s$ gives the coefficient identity.
More explicitly, before the factorial normalization the coefficient of
$r^nw^n$ is
\[
\frac1{n!}\left(-\frac{j!}{(N+j)!}\right)^n;
\]
thus multiplication by $(Nn)!$ gives the displayed leading coefficient.
\end{proof}

\begin{definition}\label{w07:def:block_appell}
Define polynomials $E_m^{(N,j,r)}(x)$ by
\[
\Cfun_{N,j}(z)^re^{xz}
=
\sum_{m\geq0}E_m^{(N,j,r)}(x)\frac{z^m}{m!}.
\]
\end{definition}

For fixed \(N,j,r\), the generating function has the form introduced by Appell~\cite[Eq.~(4)]{w07:Appell1880}. Only the exponential factor depends on \(x\). For the corresponding identities for real Appell sequences see \cite[\S2, Eqs.~(8)--(10)]{w07:AdellLekuona2018}.

\begin{theorem}[Appell laws]\label{w07:thm:appell_laws}
For $m\geq1$, the polynomials satisfy
\[
\frac{d}{dx}E_m^{(N,j,r)}(x)
=
mE_{m-1}^{(N,j,r)}(x)
\]
and, for $m\geq0$,
\[
E_m^{(N,j,r)}(x+y)
=
\sum_{q=0}^{m}
\binom mq
E_q^{(N,j,r)}(x)y^{m-q}.
\]
\end{theorem}

\begin{proof}
Differentiate the generating function with respect to $x$ for the first identity.  Multiply it by $e^{yz}$ and compare coefficients for the second.
\end{proof}

\begin{proposition}[Explicit Appell polynomial]\label{w07:prop:explicit_appell}
For every $m\geq0$,
\[
E_m^{(N,j,r)}(x)
=
\sum_{0\leq n\leq m/N}
\binom{m}{Nn}
C_{N,j,n}(r)x^{m-Nn}.
\]
\end{proposition}

\begin{proof}
Multiply the block series for $\Cfun_{N,j}^r$ by the exponential series and collect the coefficient of total degree $m$.
\end{proof}

\begin{theorem}[Joint Appell convolution in the space and order parameters]\label{w07:thm:appell_two_parameter_convolution}
For all $r,s,x,y\in\CC$ and $m\geq0$,
\[
E_m^{(N,j,r+s)}(x+y)
=
\sum_{q=0}^{m}
\binom mq
E_q^{(N,j,r)}(x)
E_{m-q}^{(N,j,s)}(y).
\]
\end{theorem}

\begin{proof}
Multiply the generating functions
\[
\Cfun_{N,j}(z)^re^{xz}
\quad\hbox{and}\quad
\Cfun_{N,j}(z)^se^{yz}.
\]
Their product is the generating function with parameters $r+s$ and $x+y$.  Coefficient comparison gives the formula.
\end{proof}

\begin{proposition}[Formal differential-operator representation on polynomials]\label{w07:prop:appell_operator_form}
Let a formal series $A(z)=\sum_{q\geq0}a_qz^q/q!$ act on polynomials by
\[
A(\partial_x)f(x)
=
\sum_{q\geq0}\frac{a_q}{q!}\partial_x^qf(x).
\]
The power $r$ is applied to the formal symbol before the substitution $z=\partial_x$.  Then
\[
E_m^{(N,j,r)}(x)
=
\Cfun_{N,j}(\partial_x)^r x^m.
\]
The inverse relation is
\[
x^m
=
\Phi_{N,j}(\partial_x^N)^r
E_m^{(N,j,r)}(x).
\]
Both sums are finite on every polynomial.
\end{proposition}

\begin{proof}
Applying $A(\partial_x)$ to $e^{xz}$ multiplies it by $A(z)$.  Taking
$A=\Cfun_{N,j}^r$ gives the first identity by the defining generating
function.  Constant coefficient operators on polynomials satisfy
\[
(AB)(\partial_x)=A(\partial_x)B(\partial_x),
\]
because all derivative sums are finite and powers of $\partial_x$
commute.  The two formal symbols
\[
\Cfun_{N,j}(z)^r=\Phi_{N,j}(z^N)^{-r}
\quad\hbox{and}\quad
\Phi_{N,j}(z^N)^r
\]
multiply to one.  Their substitutions at $z=\partial_x$ are therefore
inverse constant coefficient operators on polynomials, which proves
the second identity.
\end{proof}

\begin{corollary}[Appell symmetry]\label{w07:cor:appell_symmetry}
Each polynomial $E_m^{(N,j,r)}$ is monic of degree $m$, and
\[
E_m^{(N,j,r)}(\omega x)
=
\omega^mE_m^{(N,j,r)}(x).
\]
\end{corollary}

\begin{proof}
The term $n=0$ in \cref{w07:prop:explicit_appell} is $x^m$.  Every other exponent is $m-Nn$, so replacement of $x$ by $\omega x$ multiplies every term by $\omega^m$.
\end{proof}

\begin{example}\label{w07:ex:euler_boundaries}
For $(N,j)=(2,0)$,
\[
\Cfun_{2,0}(z)=\sech z.
\]
For $(N,j)=(2,1)$,
\[
\Cfun_{2,1}(z)=\frac z{\sinh z}.
\]
The first case is a scaled and translated Euler family.  In fact, if $E_m(x)$ denotes the classical Euler polynomial, then
\[
E_m^{(2,0,1)}(x)
=
2^mE_m\left(\frac{x+1}{2}\right).
\]
If $B_m(x)$ denotes the classical Bernoulli polynomial, the second case has
the exact identification
\[
E_m^{(2,1,1)}(x)
=
2^mB_m\left(\frac{x+1}{2}\right),
\]
obtained by substituting $t=2z$ in
$t e^{yt}/(e^t-1)$.
\end{example}

\section{Scaled reciprocal coupling and theta polynomials}\label{w07:sec:theta}

\begin{definition}\label{w07:def:unsigned_denominator}
Set
\[
H_N(z)=\Efun_{N,0}(z)
=
\sum_{n\geq0}\frac{z^{Nn}}{(Nn)!}.
\]
For $u\in\CC$, define $\Thetafun_{N,n}(u)$ by
\[
H_N(uz)^{-1}H_N(z)^{-u}
=
\sum_{n\geq0}\Thetafun_{N,n}(u)\frac{z^{Nn}}{(Nn)!}.
\]
This is first a formal identity at the origin.  Analytically, it is interpreted
on a common simply connected zero-free region with the branch of
$\log H_N$ normalized by $\log H_N(0)=0$.
\end{definition}

\begin{theorem}[Theta reconstruction]\label{w07:thm:theta_reconstruction}
For every $n\geq0$,
\[
\Thetafun_{N,n}(u)
=
(-1)^n
\sum_{q=0}^{n}
\binom{Nn}{Nq}
P_{N,q}(1)u^{Nq}P_{N,n-q}(u).
\]
Thus $\Thetafun_{N,n}$ is a polynomial of degree at most $Nn$.
\end{theorem}

\begin{proof}
Choose $\rho$ with $\rho^N=-1$.  Then
\[
H_N(z)=\Dfun_N(\rho z).
\]
The coefficient of $z^{Nn}$ in $H_N(z)^{-r}$ is therefore $(-1)^nP_{N,n}(r)/(Nn)!$.  Apply this to $H_N(uz)^{-1}$ and $H_N(z)^{-u}$, then multiply the two block series.
\end{proof}

\begin{proposition}[Trivial parameter factors]\label{w07:prop:theta_factors}
For $n\geq1$, the polynomial $\Thetafun_{N,n}(u)$ is divisible by $u$.  If $N$ is even, it is also divisible by $u+1$.
\end{proposition}

\begin{proof}
At $u=0$, the defining product is one.  Hence every positive-index coefficient vanishes.  If $N$ is even, then $H_N(-z)=H_N(z)$.  At $u=-1$, the product is again one, so every positive-index coefficient vanishes there as well.
\end{proof}

\begin{proposition}[Theta Newton recurrence]\label{w07:prop:theta_newton_recurrence}
Put
\[
\theta_{N,n}(u)=\frac{\Thetafun_{N,n}(u)}{(Nn)!}.
\]
Then $\theta_{N,0}(u)=1$ and
\[
n\theta_{N,n}(u)
=
\sum_{m=1}^{n}
(-1)^m\kappa_{N,m}
\bigl(u^{Nm}+u\bigr)
\theta_{N,n-m}(u).
\]
In particular,
\[
\Thetafun_{N,1}(u)=-(u^N+u).
\]
\end{proposition}

\begin{proof}
Write $w=z^N$.  Since $H_N(z)=\Delta_N(-w)$,
\[
-\log H_N(z)
=
\sum_{m\geq1}(-1)^m\kappa_{N,m}\frac{w^m}{m}.
\]
The logarithm of the theta generating function is therefore
\[
\sum_{m\geq1}
(-1)^m\kappa_{N,m}
\bigl(u^{Nm}+u\bigr)
\frac{w^m}{m}.
\]
Logarithmic differentiation and coefficient comparison give the recurrence.  The case $n=1$ uses $\kappa_{N,1}=1/N!$.
\end{proof}

\begin{example}\label{w07:ex:theta_even}
For $N=2$,
\[
\Thetafun_{2,1}(u)=-u(u+1)
\]
and
\[
\Thetafun_{2,2}(u)
=
u(u+1)(5u^2+u+2).
\]
The two factors predicted by \cref{w07:prop:theta_factors} are visible.
\end{example}

\par
\part{The geometry of zeros}
\section{Growth and the geometry of the large zeros}\label{w07:sec:zero_geometry}
\setlength{\abovedisplayskip}{4pt plus 2pt minus 1pt}\setlength{\belowdisplayskip}{4pt plus 2pt minus 1pt}

\begin{readerroadmap}
The finite exponential representation gives a polygon of exponents. Large zeros can occur where two dominant terms nearly cancel. The proof first localizes those zeros and then uses symmetry and uniqueness to place them on the rays. Finite exceptional zeros remain part of the later products and sums.
\end{readerroadmap}
\modelfigure{zero_orbits}{The exact order-four model. The first three zeros on each of four rays are mapped by $w=z^4$ to three positive reduced zeros. The reduced axis uses a logarithmic scale. This complete order-four example does not classify the finite exceptional set at other orders.}{fig:zero-orbits}

We now assume $N\geq2$.  Write
\[
\eta_k=e^{(2k+1)\pi i/N},
\qquad 0\leq k<N.
\]
These are the vertices of a regular polygon and
\[
\Dfun_N(z)=\frac1N\sum_{k=0}^{N-1}e^{\eta_kz}.
\]

\begin{standardfact}[Order from Taylor coefficients]\label{w07:sf:coefficient_order}
If $f(w)=\sum_{n\geq0}a_nw^n$ is an entire function with infinitely many nonzero coefficients, then
\[
\ord f
=
\limsup_{\substack{n\to\infty\\a_n\ne0}}
\frac{n\log n}{\log(1/|a_n|)}.
\]
Canonical products for entire functions of order below one have genus zero.  We use these standard facts in the form given in \cite{w07:Boas1954,w07:Titchmarsh1939}.
\end{standardfact}

\begin{proposition}[Orders and exponential type]\label{w07:prop:orders}
For $N\geq2$,
\[
\ord\Delta_N=\frac1N.
\]
The function $\Dfun_N$ has order one and exponential type one.
\end{proposition}

\begin{proof}
The coefficient of $w^n$ in $\Delta_N$ has modulus $1/(Nn)!$.
Stirling's formula and \cref{w07:sf:coefficient_order} give order $1/N$.
Since $M_{f(\,\cdot\,^N)}(r)=M_f(r^N)$ for the maximum modulus,
composition with $z^N$ multiplies the order by $N$ and gives order one
for $\Dfun_N$.

The finite exponential representation gives
\[
|\Dfun_N(z)|\leq e^{|z|},
\]
so the type is at most one.  Choose a root $\eta_0$ and put $z=t\overline{\eta_0}$ with $t>0$.  The term $e^{\eta_0z}=e^t$ has strictly larger real exponent than every other term.  Hence
\[
\Dfun_N(t\overline{\eta_0})
=
\frac1Ne^t(1+o(1)).
\]
The type is therefore one.
\end{proof}

\begin{definition}\label{w07:def:indicator_polygon}
For $\theta\in\mathbb R$, define
\[
h_N(\theta)
=
\max_{0\leq k<N}
\cos\left(\theta+\frac{(2k+1)\pi}{N}\right).
\]
The tie directions are
\[
\mathfrak T_N
=
\left\{\frac{2\pi k}{N}:0\leq k<N\right\}
\quad\bmod 2\pi.
\]
\end{definition}

\begin{theorem}[Indicator polygon and dominant sectors]\label{w07:thm:indicator_polygon}
The indicator of $\Dfun_N$ equals $h_N$, with the limsup taken over radii where $\Dfun_N(re^{i\theta})\ne0$:
\[
\limsup_{r\to\infty}
\frac1r\log|\Dfun_N(re^{i\theta})|
=
h_N(\theta).
\]
If $K$ is a compact set of directions disjoint from $\mathfrak T_N$, then there are $\delta>0$ and $R>0$ such that, for each $\theta\in K$, one root $\eta(\theta)$ of $-1$ satisfies
\[
\Dfun_N(re^{i\theta})
=
\frac1N
\exp\bigl(\eta(\theta)re^{i\theta}\bigr)
\left(1+O(e^{-\delta r})\right)
\]
uniformly for $r\geq R$.  In particular, no sufficiently large zero can lie in those directions.
\end{theorem}

\begin{proof}
For $z=re^{i\theta}$, the real part of the exponent $\eta_kz$ is
\[
r\cos\left(\theta+\frac{(2k+1)\pi}{N}\right).
\]
The triangle inequality gives the upper indicator bound $h_N(\theta)$.

Away from a tie direction, the maximizing vertex is unique.  It is constant
on each connected component of the complement of the tie directions.  A
compact set avoiding all ties meets only finitely many such components, and
compactness gives one uniform positive lower bound for every relevant
projection gap.  Division by the maximizing exponential gives the stated
uniform asymptotic and the zero-free conclusion.

At a tie direction exactly two adjacent vertices attain the maximum.  After rotation it is enough to take $\theta=0$.  With $c_N=\cos(\pi/N)$ and $s_N=\sin(\pi/N)$, the two dominant terms give
\[
\frac2N e^{c_Nr}\cos(s_Nr)
\]
and every other term is exponentially smaller.  Along a sequence on which $|\cos(s_Nr)|\geq1/2$, the lower indicator bound is $c_N=h_N(0)$.  Rotational symmetry treats every tie direction.
\end{proof}

The zero strings are governed by two adjacent exponents.  Put
\[
a_N=\frac\pi N,
\qquad
s_N=\sin a_N,
\qquad
c_N=\cos a_N,
\]
and
\[
A_N=\frac\pi{s_N},
\qquad
 t_m=A_N\left(m+\frac12\right).
\]
For $N\geq3$, also put
\[
\gamma_N=c_N-\cos(3a_N)>0.
\]

\begin{lemma}[Two term dominance]\label{w07:lem:two_term_dominance}
Assume $N\geq3$.  There are positive constants $Y$, $R$, and $C$ with the following properties.

If $z=x+iy$ lies in the sector $|\arg z|\leq a_N$, has $x\geq R$, and is a zero of $\Dfun_N$, then $|y|\leq Y$.

On the strip $x\geq R$ and $|y|\leq Y$, define
\[
R_N(z)
=
\sum_{\substack{\eta^N=-1\\
\eta\ne e^{ia_N},e^{-ia_N}}}
\exp\bigl((\eta-e^{-ia_N})z\bigr).
\]
Then
\[
N e^{-e^{-ia_N}z}\Dfun_N(z)
=
1+e^{2is_Nz}+R_N(z),
\]
and, for $q=0,1,2$,
\[
|R_N^{(q)}(z)|
\leq
C e^{-\gamma_Nx}.
\]
\end{lemma}

\begin{proof}
A direct projection estimate gives the stronger bound
\[
Y=\frac{\log(N-1)}{2s_N}
\]
for every zero in the sector, without a large-radius assumption.
Write $z=re^{i\theta}$ with $0\leq\theta\leq a_N$ and $r\geq0$.
For $0\leq\ell\leq N-2$, the angle
$\theta+(2\ell+1)a_N$ lies between $a_N+\theta$ and
$2\pi-a_N-\theta$. Monotonicity of cosine on $[0,\pi]$, followed by
reflection about $\pi$, therefore gives
\[
\Re(\eta_\ell z)\leq r\cos(a_N+\theta).
\]
The remaining vertex $e^{-ia_N}$ has projection $r\cos(a_N-\theta)$.
Their difference is at least $2s_Nr\sin\theta=2s_Ny$.
If $\Dfun_N(z)=0$, divide its finite exponential sum by the term
with exponent $e^{-ia_N}z$ and apply the triangle inequality:
\[
1\leq(N-1)e^{-2s_Ny}.
\]
Thus $y\leq Y$. Conjugation gives the same bound for $-y$ on the lower
half sector. Since $N\geq3$ and $s_N>0$, this $Y$ is positive.

On the resulting strip, the roots $e^{ia_N}$ and $e^{-ia_N}$ have
real part $c_N$, while each remaining root $\eta=u+iv$ satisfies
$u\leq\cos(3a_N)=c_N-\gamma_N$. Hence
\[
\Re\bigl((\eta-e^{-ia_N})z\bigr)
\leq-\gamma_Nx+2Y.
\]
Division by $e^{e^{-ia_N}z}$ gives the displayed normalization.
Each differentiation multiplies a remainder term by
$\eta-e^{-ia_N}$, whose modulus is at most two. Thus, for $q=0,1,2$,
\[
|R_N^{(q)}(z)|\leq(N-2)2^qe^{2Y}e^{-\gamma_Nx}.
\]
One may take $R=1$ and $C=4(N-2)e^{2Y}$.
\end{proof}

\begin{lemma}[Near cancellation of two exponentials]\label{w07:lem:near_cancellation}
For every $M>0$, there are constants $\varepsilon_M>0$ and $C_M>0$ such that the following holds.  If
\[
|\Re w|\leq M
\]
and
\[
|1+e^w|\leq\varepsilon_M,
\]
then there is a unique integer $m$ with
\[
|w-(2m+1)\pi i|
\leq
C_M|1+e^w|.
\]
\end{lemma}

\begin{proof}
In fact, the constants $\varepsilon_M=1/2$ and $C_M=3/2$ work
for every complex $w$, without the strip restriction. Put
$u=-(1+e^w)$ and $L=\log(1+u)=\log(-e^w)$, using the principal
logarithm. The elementary logarithm estimate on $|u|\leq1/2$ gives
$|L|\leq(3/2)|u|$. Since $e^{L+\pi i}=e^w$, there is an integer
$m$ such that
\[
w=L+(2m+1)\pi i.
\]
This gives the required distance bound. Distinct centers are separated
by at least $2\pi$, whereas two centers satisfying the bound would
be separated by at most $3|1+e^w|\leq3/2$. Thus the integer is unique.
The formal proof uses the convergent logarithm estimate and the exact
periodicity theorem for the complex exponential.
\end{proof}

\begin{theorem}[Large zero strings]\label{w07:thm:large_zero_strings}
Assume $N\geq3$.  There are constants $m_0$, $C$, and $\gamma>0$ and a sequence of positive real simple zeros $(\tau_m)_{m\geq m_0}$ of $\Dfun_N$ such that
\[
\tau_m
=
 t_m+O(e^{-\gamma t_m}).
\]
Every zero of sufficiently large modulus is of the form
\[
\omega^k\tau_m
\]
for a unique $0\leq k<N$ and a unique $m\geq m_0$.

The derivatives satisfy
\[
\Dfun_N'(\omega^k\tau_m)
=
\omega^{-k}\Dfun_N'(\tau_m)
\]
and
\[
|\Dfun_N'(\tau_m)|
=
\frac{2s_N}{N}e^{c_N\tau_m}
\left(1+O(e^{-\gamma\tau_m})\right).
\]
\end{theorem}

\begin{proof}
Work first in the sector $|\arg z|\leq a_N$.  By \cref{w07:lem:two_term_dominance}, every sufficiently large zero lies in a fixed strip about the positive real axis.  Put
\[
G(z)=N e^{-e^{-ia_N}z}\Dfun_N(z).
\]
Then
\[
G(z)=1+e^{2is_Nz}+R_N(z)
\]
with an exponentially small remainder and derivative.

If $G(z)=0$, then
\[
|1+e^{2is_Nz}|
\leq
C e^{-\gamma_N\Re z}.
\]
The real part of $2is_Nz$ is bounded in the strip.  Apply
\cref{w07:lem:near_cancellation} with $w=2is_Nz$.  There is a unique
integer $m$ such that
\[
|z-t_m|\leq C_1e^{-\gamma_N\Re z},
\]
where
\[
 t_m=\frac{(2m+1)\pi}{2s_N}.
\]
In particular, $|\Re z-t_m|=o(1)$.  For all sufficiently large zeros
we have $|\Re z-t_m|\leq1$, and hence
\[
|z-t_m|\leq C_2e^{-\gamma_Nt_m}
\]
with a constant independent of $m$.
Because $\Re z\to+\infty$ in this argument, the corresponding integers
$m$ are eventually nonnegative and tend to infinity.

Fix a large $m$, put $a=2is_N$, and consider the closed disk
$B_m=\{z:|z-t_m|\leq 1/(2s_N)\}$. The remainder bounds hold
uniformly on these fixed-radius disks. For sufficiently large $m$,
$|R_N|\leq 1/2$ and $|R_N'|\leq s_N/2$ there. Define
\[
\Phi_m(z)=t_m+\frac{\log(1+R_N(z))}{2is_N},
\]
using the principal logarithm. The estimate
$|\log(1+u)|\leq(3/2)|u|$ shows that $\Phi_m$ maps $B_m$ into
itself. The derivative bound $|\Phi_m'|\leq1/2$ makes it a contraction.
Banach's fixed-point theorem gives a unique fixed point.
On $B_m$, $|a(z-t_m)|\leq1<\pi$, so the principal logarithm inverts
the exponential and the fixed-point equation is equivalent to $G(z)=0$.
Moreover,
\[
|z-t_m|\leq\frac{3}{4s_N}|R_N(z)|=O(e^{-\gamma_Nt_m}).
\]
At this zero,
\[
|G'(z)|\geq |a|\,|1+R_N(z)|-|R_N'(z)|\geq s_N/2>0,
\]
so the zero is simple. The disks are mutually disjoint because their
diameter $1/s_N$ is smaller than the center spacing $\pi/s_N$.
Enlarging the strip if necessary, these disks lie inside the fundamental
sector and the fixed strip for large $m$.

The localization estimate puts every sufficiently large zero in the
fundamental sector into one of these disks.  The zero sets of $G$ and
$\Dfun_N$ coincide because their prefactor is nonzero.  Each disk is
invariant under complex conjugation, and $\Dfun_N$ has real
coefficients.  The conjugate of its unique zero is therefore the same
zero.  It is real, positive for large $m$, and simple by the
derivative bound above.  Denote it by $\tau_m$.

The parts of the fundamental sector away from the positive tie ray,
including its boundary rays, were already excluded uniformly.
Rotational invariance now gives every remaining large zero as
$\omega^k\tau_m$.  Distinct rays and the disjoint disks give uniqueness
of $k$ and $m$.  Taking $\gamma=\gamma_N$ proves the zero location in
the statement.

Differentiate the normalized expression.  At $z=\tau_m$,
\[
G'(\tau_m)
=
2is_Ne^{2is_N\tau_m}+R_N'(\tau_m)
=
-2is_N+O(e^{-\gamma_N\tau_m}).
\]
Since $G(\tau_m)=0$,
\[
\Dfun_N'(\tau_m)
=
\frac1N e^{e^{-ia_N}\tau_m}G'(\tau_m).
\]
Taking absolute values gives the derivative asymptotic.  Differentiating $\Dfun_N(\omega z)=\Dfun_N(z)$ gives the rotation formula.
\end{proof}

\begin{theorem}[Leading displacement term and derivative sign]\label{w07:thm:first_zero_correction}
With the notation of \cref{w07:lem:two_term_dominance,w07:thm:large_zero_strings},
\[
\tau_m
=
t_m+
\frac{R_N(t_m)}{2is_N}
+
O(e^{-2\gamma_Nt_m}).
\]
The quotient $R_N(t_m)/(2is_N)$ is real.  One also has
\[
\Dfun_N'(\tau_m)
=
(-1)^{m+1}
\frac{2s_N}{N}
e^{c_N\tau_m}
\left(1+O(e^{-\gamma_N\tau_m})\right).
\]
\end{theorem}

\begin{proof}
Put $\delta_m=\tau_m-t_m$.  The large zero theorem gives $\delta_m=O(e^{-\gamma_Nt_m})$.  Since $e^{2is_Nt_m}=-1$,
\[
1+e^{2is_N(t_m+\delta_m)}
=
-2is_N\delta_m+O(\delta_m^2).
\]
The remainder estimate through the first derivative gives
\[
R_N(t_m+\delta_m)
=
R_N(t_m)+O(e^{-\gamma_Nt_m}|\delta_m|).
\]
Substitution in the zero equation gives the displacement formula.

At the real point $t_m$, the normalized value
\[
N e^{-e^{-ia_N}t_m}\Dfun_N(t_m)
\]
is purely imaginary.  The two dominant terms cancel there, so $R_N(t_m)$ is purely imaginary and the displayed correction is real.

For the derivative, use the formula in the proof of \cref{w07:thm:large_zero_strings} and
\[
e^{-is_N\tau_m}
=
(-1)^m(-i)
\left(1+O(e^{-\gamma_N\tau_m})\right).
\]
The stated real sign follows.
\end{proof}

\begin{corollary}[Leading correction for $N=3$]\label{w07:cor:N3_zero_correction}
For $N=3$,
\[
t_m=\frac{2\pi}{\sqrt3}\left(m+\frac12\right)
\]
and
\[
\tau_m
=
t_m+
\frac{(-1)^m}{\sqrt3}e^{-3t_m/2}
+
O(e^{-3t_m}).
\]
\end{corollary}

\begin{proof}
The only nondominant exponent is $-1$.  Hence
\[
R_3(t)
=
\exp\left(\left(-\frac32+\frac{\sqrt3}{2}i\right)t\right).
\]
At $t=t_m$, its phase is $i(-1)^m$.  Insert this value into \cref{w07:thm:first_zero_correction}.
\end{proof}

\begin{corollary}[The case $N=2$]\label{w07:cor:case_two_zeros}
For $N=2$,
\[
\Dfun_2(z)=\cos z.
\]
Its zeros are
\[
\pm\left(m+\frac12\right)\pi,
\qquad m\geq0,
\]
and all are simple.  They agree with the formula $t_m=A_2(m+1/2)$.
\end{corollary}

\begin{proof}
This is the standard zero set of the cosine function.
\end{proof}

\begin{corollary}[Eventual simplicity and exact rays]\label{w07:cor:eventual_simplicity}
For every $N\geq2$, all but finitely many zeros of $\Dfun_N$ are simple.  Every sufficiently large zero lies on one of the rays
\[
\omega^k(0,\infty),
\qquad 0\leq k<N.
\]
\end{corollary}

\begin{proof}
Use \cref{w07:thm:large_zero_strings} for $N\geq3$ and \cref{w07:cor:case_two_zeros} for $N=2$.
\end{proof}

\begin{example}[Exact fourth-order strings]\label{w07:ex:fourth_order_zeros}
For $N=4$,
\[
\Dfun_4(z)
=
\cos\left(\frac z{\sqrt2}\right)
\cosh\left(\frac z{\sqrt2}\right).
\]
The positive zeros are exactly
\[
\tau_m
=
\sqrt2\pi\left(m+\frac12\right)
=
A_4\left(m+\frac12\right).
\]
Rotation by the fourth roots of unity gives the real and imaginary zero strings.  In this case the error term in \cref{w07:thm:large_zero_strings} is identically zero.
\end{example}

\begin{corollary}[Reduced zeros]\label{w07:cor:reduced_zeros}
Let $\Lambda_N$ be the nonzero zero multiset of $\Delta_N$.  All but finitely many members of $\Lambda_N$ are positive and simple.  They can be indexed as
\[
\lambda_m=\tau_m^N
\]
for all sufficiently large $m$.  If $N\geq3$, the notation may be chosen
as in \cref{w07:thm:large_zero_strings}, and
\[
\lambda_m
=
 t_m^N
+O\left(t_m^{N-1}e^{-\gamma t_m}\right).
\]
For $N=2$, take $\tau_m=t_m=\pi(m+1/2)$ for $m\geq0$; then
$\lambda_m=t_m^2$ exactly.
\end{corollary}

\begin{proof}
The identity $\Dfun_N(z)=\Delta_N(z^N)$ identifies each orbit of $N$ nonzero zeros of $\Dfun_N$ with one zero of $\Delta_N$.  For $N\geq3$, the large orbit representatives are the positive zeros $\tau_m$ from \cref{w07:thm:large_zero_strings}; for $N=2$, use \cref{w07:cor:case_two_zeros}.  Simplicity is preserved because
\[
\Dfun_N'(z)=Nz^{N-1}\Delta_N'(z^N)
\]
and $z\ne0$.  The asymptotic follows by expanding $\tau_m^N$ about $t_m$.
\end{proof}

\begin{theorem}[Zero counting asymptotics]\label{w07:thm:zero_counting}
Let $n_{\Dfun_N}(R)$ count the zeros of $\Dfun_N$ in $|z|\leq R$, with multiplicity.  Let $n_{\Delta_N}(R)$ count the zeros of $\Delta_N$ in $|w|\leq R$.  Then, as $R\to\infty$,
\[
n_{\Dfun_N}(R)
=
\frac{N\sin(\pi/N)}{\pi}R+O(1)
\]
and
\[
n_{\Delta_N}(R)
=
\frac{\sin(\pi/N)}{\pi}R^{1/N}+O(1).
\]
\end{theorem}

\begin{proof}
Each of the $N$ rays contains one large zero near
\[
 t_m=\frac\pi{\sin(\pi/N)}\left(m+\frac12\right).
\]
Since $\tau_m-t_m=o(1)$ and the model spacing is the positive constant
$A_N$, replacing $\tau_m\leq R$ by $t_m\leq R$ changes the count by at
most a bounded amount.
The number of such indices with $t_m\leq R$ is
\[
\frac{\sin(\pi/N)}\pi R+O(1).
\]
Multiplication by $N$ and addition of the finite exceptional set give the first formula.  The second follows from
\[
n_{\Dfun_N}(R^{1/N})=Nn_{\Delta_N}(R).
\]
\end{proof}

\begin{corollary}[Zero exponents]\label{w07:cor:exponent_of_convergence}
The exponent of convergence of the nonzero zeros of $\Dfun_N$ is one.  The exponent of convergence of the zeros of $\Delta_N$ is $1/N$.
\end{corollary}

\begin{proof}
The asymptotic counting formulas in \cref{w07:thm:zero_counting} give the two exponents by partial summation.
\end{proof}

\par
\part{Products, moments, and zero zeta functions}
\section{Hadamard products and zero power sums}\label{w07:sec:hadamard}

\begin{keyidea}
The product uses every reduced zero with its multiplicity. Its logarithm turns multiplication into addition, so reciprocal-zero power sums become coefficients. This step depends on the global product theorem. A truncated zero list provides a numerical partial sum, while the identity uses the entire multiset.
\end{keyidea}
\modelfigure{zero_moments}{Order-two moment sums over the first forty reduced zeros $\lambda_k=\pi^2(k+1/2)^2$. The curves are finite numerical partial sums. The dashed limits $1/2$ and $1/6$ follow from the exact logarithmic coefficients and the product identity.}{fig:zero-moments}

The reduction from $z$ to $w=z^N$ removes the rotational repetition of the zeros.

\begin{theorem}[Genus zero product]\label{w07:thm:genus_zero_product}
For $N\geq2$, let $\Lambda_N$ be the nonzero zero multiset of $\Delta_N$.  Then
\[
\Delta_N(w)
=
\prod_{\lambda\in\Lambda_N}
\left(1-\frac w\lambda\right),
\]
where the product converges locally uniformly.  Consequently,
\[
\Dfun_N(z)
=
\prod_{\lambda\in\Lambda_N}
\left(1-\frac{z^N}{\lambda}\right).
\]
\end{theorem}

\begin{proof}
By \cref{w07:prop:orders}, the order of $\Delta_N$ is $1/N<1$.  By
\cref{w07:cor:reduced_zeros}, it has infinitely many zeros, and
\cref{w07:cor:exponent_of_convergence} gives
\[
\sum_{\lambda\in\Lambda_N}|\lambda|^{-1}<\infty.
\]
Hadamard factorization therefore gives a canonical product of genus zero.
The only possible exponential factor is a nonzero constant because the order
is below one.  Since $\Delta_N(0)=1$, that constant is one.  Substitution of
$w=z^N$ gives the second formula.
\end{proof}

\begin{theorem}[Diagonal Fredholm determinant representation]\label{w07:thm:trace_class_model}
Let $I_N$ be a multiplicity-sensitive countable index set for $\Lambda_N$
and put $\mathcal H_N=\ell^2(I_N)$.  On its standard orthonormal basis,
define the diagonal operator
\[
K_Ne_\lambda=\lambda^{-1}e_\lambda.
\]
Then $K_N$ is trace class and
\[
\Delta_N(w)=\Fdet(I-wK_N).
\]
For every $m\geq1$,
\[
\kappa_{N,m}=\tr(K_N^m).
\]
\end{theorem}

\begin{proof}
By \cref{w07:cor:exponent_of_convergence},
\[
\sum_{\lambda\in\Lambda_N}|\lambda|^{-1}<\infty.
\]
Thus the diagonal operator $K_N$ is trace class.  Its Fredholm determinant is the locally uniform product
\[
\Fdet(I-wK_N)
=
\prod_{\lambda\in\Lambda_N}
\left(1-\frac w\lambda\right),
\]
which equals $\Delta_N(w)$ by \cref{w07:thm:genus_zero_product}.

Taking the logarithm gives
\[
-\log\Delta_N(w)
=
\sum_{m\geq1}\frac{w^m}{m}\tr(K_N^m)
\]
near the origin.  Comparison with the definition of $\kappa_{N,m}$ proves the trace identity.
\end{proof}

This is the standard diagonal encoding of this family's genus zero product.
It is not a general trace-class resolvent or Feshbach theorem.

\begin{corollary}[Complete symmetric function form]\label{w07:cor:complete_symmetric_form}
For a positive integer $r$, let each eigenvalue $\lambda^{-1}$ of $K_N$ be repeated $r$ times.  If $h_n$ denotes the complete homogeneous symmetric function of degree $n$ in this absolutely summable multiset, then
\[
\frac{P_{N,n}(r)}{(Nn)!}=h_n.
\]
For arbitrary complex $r$, the Bell polynomial formula is the polynomial continuation obtained by multiplying every power sum by $r$.
\end{corollary}

\begin{proof}
The generating function for the complete homogeneous symmetric functions is
\[
\prod_{\lambda\in\Lambda_N}
\left(1-\frac w\lambda\right)^{-r}
=
\Delta_N(w)^{-r}.
\]
Coefficient comparison gives the first identity.  Power sums determine the complete homogeneous functions through the Newton recurrence.  Replacing each power sum by $r$ times itself gives \cref{w07:thm:reciprocal_bell,w07:thm:logarithmic_newton_recurrence}.
\end{proof}

\begin{proposition}[Products for the normalized sections]\label{w07:prop:normalized_section_product}
For every $0\leq j<N$, the entire function
\[
\Phi_{N,j}(w)
=
j!\sum_{n\geq0}\frac{w^n}{(Nn+j)!}
\]
has order $1/N$.  If $N\geq2$ and $\Lambda_{N,j}$ is its nonzero zero multiset, then
\[
\Phi_{N,j}(w)
=
\prod_{\mu\in\Lambda_{N,j}}
\left(1-\frac w\mu\right).
\]
For $m\geq1$, put
\[
\sigma_{N,j,m}
=
\sum_{\mu\in\Lambda_{N,j}}\mu^{-m}.
\]
Then
\[
C_{N,j,n}(r)
=
\frac{(Nn)!}{n!}
B_n\bigl(
 r\sigma_{N,j,1},
 r1!\sigma_{N,j,2},
 \ldots,
 r(n-1)!\sigma_{N,j,n}
\bigr).
\]
\end{proposition}

\begin{proof}
The coefficient formula for the order gives $1/N$.  The function is not a polynomial.  An entire function of order below one with only finitely many zeros would be a polynomial times a constant by Hadamard factorization, which is impossible here.  The genus zero product follows as in \cref{w07:thm:genus_zero_product}.

Taking the logarithm gives
\[
-\log\Phi_{N,j}(w)
=
\sum_{m\geq1}\sigma_{N,j,m}\frac{w^m}{m}.
\]
Since $\Cfun_{N,j}(z)^r=\Phi_{N,j}(z^N)^{-r}$, the Bell polynomial calculation from \cref{w07:thm:reciprocal_bell} gives the coefficient formula.
\end{proof}

\begin{definition}\label{w07:def:zero_power_sums}
For $m\geq1$, define
\[
\sigma_{N,m}
=
\sum_{\lambda\in\Lambda_N}\lambda^{-m},
\]
with multiplicities.
\end{definition}

The series converges absolutely because the exponent of convergence of $\Lambda_N$ is $1/N<1$.

\begin{theorem}[Newton sums for the reduced zeros]\label{w07:thm:newton_sums}
For $|w|$ below the least zero modulus, with the analytic logarithm
normalized to zero at the origin,
\[
-\log\Delta_N(w)
=
\sum_{m\geq1}\sigma_{N,m}\frac{w^m}{m}.
\]
Thus
\[
\kappa_{N,m}=\sigma_{N,m}.
\]
If
\[
a_m=\frac{(-1)^m}{(Nm)!},
\qquad a_0=1,
\]
then
\[
\sigma_{N,m}
=
-ma_m-
\sum_{k=1}^{m-1}a_k\sigma_{N,m-k}.
\]
\end{theorem}

\begin{proof}
Take the logarithm of the product in \cref{w07:thm:genus_zero_product}.  Absolute convergence in a disk below the first zero permits termwise expansion
\[
-\log\left(1-\frac w\lambda\right)
=
\sum_{m\geq1}\frac{w^m}{m\lambda^m}.
\]
This gives the logarithmic formula and identifies $\kappa_{N,m}$ with $\sigma_{N,m}$.

Differentiate the product identity in logarithmic form to obtain
\[
\Delta_N'(w)
=
-\Delta_N(w)
\sum_{m\geq1}\sigma_{N,m}w^{m-1}.
\]
Comparison of the coefficient of $w^{m-1}$ gives
\[
ma_m
=
-\sum_{k=0}^{m-1}a_k\sigma_{N,m-k}.
\]
Solving for $\sigma_{N,m}$ gives the recurrence.
\end{proof}

\begin{corollary}[Convergent Mittag--Leffler partial-fraction form]\label{w07:cor:mittag_leffler_tangent}
Away from the zeros of $\Dfun_N$,
\[
\Tfun_N(z)
=
Nz^{N-1}
\sum_{\lambda\in\Lambda_N}
\frac1{\lambda-z^N}.
\]
The series converges absolutely and locally uniformly on compact sets
away from the poles.  Thus no regularizing terms are required.
\end{corollary}

\begin{proof}
Logarithmic differentiation of the genus zero product gives
\[
-\frac{\Delta_N'(w)}{\Delta_N(w)}
=
\sum_{\lambda\in\Lambda_N}\frac1{\lambda-w}.
\]
The series is locally uniform because $\sum_{\lambda}|\lambda|^{-1}<\infty$.  Substitute $w=z^N$ and use the chain rule.
\end{proof}

\begin{proposition}[Theta Bell polynomial formula]\label{w07:prop:theta_bell}
Put
\[
\widetilde{\sigma}_{N,m}=(-1)^m\sigma_{N,m}.
\]
Then
\[
\Thetafun_{N,n}(u)
=
\frac{(Nn)!}{n!}
B_n\bigl(
 \widetilde{\sigma}_{N,1}(u^N+u),
 1!\widetilde{\sigma}_{N,2}(u^{2N}+u),
 \ldots,
 (n-1)!\widetilde{\sigma}_{N,n}(u^{nN}+u)
\bigr).
\]
\end{proposition}

\begin{proof}
The reduced unsigned denominator is
\[
\Psi_N(w)=\sum_{n\geq0}\frac{w^n}{(Nn)!}=\Delta_N(-w).
\]
By \cref{w07:thm:newton_sums},
\[
-\log\Psi_N(w)
=
\sum_{m\geq1}\widetilde{\sigma}_{N,m}\frac{w^m}{m}.
\]
With $w=z^N$, the logarithm of the theta generating function is
\[
\sum_{m\geq1}
\widetilde{\sigma}_{N,m}(u^{Nm}+u)\frac{w^m}{m}.
\]
The complete Bell polynomial formula follows.
\end{proof}

\begin{corollary}[Tangent coefficients as zero sums]\label{w07:cor:tangent_zero_sums}
For every $n\geq0$,
\[
T_N(n)
=
N(Nn+N-1)!\sigma_{N,n+1}.
\]
\end{corollary}

\begin{proof}
Combine \cref{w07:prop:tangent_kappa,w07:thm:newton_sums}.
\end{proof}

\begin{corollary}[Reciprocal coefficients from zero data]\label{w07:cor:reciprocal_zero_data}
For every $n\geq0$,
\[
P_{N,n}(r)
=
\frac{(Nn)!}{n!}
B_n\bigl(
 r\sigma_{N,1},
 r1!\sigma_{N,2},
 \ldots,
 r(n-1)!\sigma_{N,n}
\bigr).
\]
\end{corollary}

\begin{proof}
Use \cref{w07:thm:reciprocal_bell,w07:thm:newton_sums}.
\end{proof}

\begin{example}[The cosine orbit sums]\label{w07:ex:cosine_orbit_sums}
For $N=2$,
\[
\Delta_2(w)=\cos\sqrt w.
\]
Its zeros are
\[
\lambda_m=\pi^2\left(m+\frac12\right)^2,
\qquad m\geq0.
\]
Hence
\[
\sigma_{2,q}
=
\frac{2^{2q}-1}{\pi^{2q}}\zeta(2q).
\]
The identity in \cref{w07:cor:tangent_zero_sums} recovers the classical tangent coefficients from these zero power sums.
\end{example}

\section{Coefficient asymptotics from the nearest zeros}\label{w07:sec:coefficient_asymptotics}

For an entire function $f$, let $\Zcal(f)$ denote its multiset of nonzero zeros.  Let $r$ be a positive integer.  Then $\Dfun_N^{-r}$ is meromorphic and a simple zero of $\Dfun_N$ becomes a pole of order $r$.

\begin{theorem}[Nearest-pole coefficient expansion]\label{w07:thm:nearest_circle_expansion}
Let $r\in\ZZ_{>0}$.  Suppose the zeros of $\Dfun_N$ of least modulus
$R$ are simple and form the finite set $\Zcal_R$.  Suppose the next
zero modulus is $R_2>R$.  At each $\rho\in\Zcal_R$, write the principal
part
\[
\Dfun_N(z)^{-r}
=
\sum_{\ell=1}^{r}
 a_{\rho,\ell}
\left(1-\frac z\rho\right)^{-\ell}
+
O(1).
\]
Then, for every $R_*$ with $R<R_*<R_2$ and $m=Nn$, as $n\to\infty$,
\[
P_{N,n}(r)
=
 m!
\sum_{\rho\in\Zcal_R}
\sum_{\ell=1}^{r}
 a_{\rho,\ell}
\binom{m+\ell-1}{\ell-1}
\rho^{-m}
+
O_{R_*}(m!R_*^{-m}).
\]
The leading Laurent coefficient is
\[
a_{\rho,r}
=
(-\rho\Dfun_N'(\rho))^{-r}.
\]
\end{theorem}

\begin{proof}
Subtract the complete principal parts at the zeros on $|z|=R$.  The remainder is holomorphic on $|z|<R_2$, hence on a neighborhood of every closed disk $|z|\leq R_*<R_2$.  Cauchy's estimate gives an ordinary coefficient bound $O_{R_*}(R_*^{-m})$.  The coefficient of $z^m$ in
\[
\left(1-\frac z\rho\right)^{-\ell}
\]
is
\[
\binom{m+\ell-1}{\ell-1}\rho^{-m}.
\]
Multiplication by $m!$ converts the ordinary coefficient to $P_{N,n}(r)$.

Near a simple zero,
\[
\Dfun_N(z)
=
-\rho\Dfun_N'(\rho)
\left(1-\frac z\rho\right)
+O\left(\left(1-\frac z\rho\right)^2\right).
\]
Raising to the power $-r$ gives the formula for $a_{\rho,r}$.
\end{proof}

\begin{corollary}[Leading dominant zero term]\label{w07:cor:leading_dominant_zero}
Under the hypotheses of \cref{w07:thm:nearest_circle_expansion},
\[
\begin{aligned}
P_{N,n}(r)
={}&m!\binom{m+r-1}{r-1}
\sum_{\rho\in\Zcal_R}
\frac{\rho^{-m}}{(-\rho\Dfun_N'(\rho))^r}
\\
&+O\left(m!m^{r-2}R^{-m}\right)
+O_{R_*}\left(m!R_*^{-m}\right).
\end{aligned}
\]
For $r=1$, the first error term is absent.
\end{corollary}

\begin{proof}
The terms with $\ell<r$ in \cref{w07:thm:nearest_circle_expansion} are bounded by a constant times $m^{r-2}R^{-m}$.  The term with $\ell=r$ gives the displayed main term.
\end{proof}

\begin{corollary}[Orbit reduced nearest circle term]\label{w07:cor:orbit_reduced_asymptotic}
Assume the hypotheses of \cref{w07:thm:nearest_circle_expansion}.  Choose one representative from each orbit of the nearest zeros under multiplication by $\omega$, and call the resulting set $\Zcal_R^{\mathrm{orb}}$.  With $m=Nn$,
\[
\begin{aligned}
P_{N,n}(r)
={}&N m!\binom{m+r-1}{r-1}
\sum_{\tau\in\Zcal_R^{\mathrm{orb}}}
\frac{\tau^{-m}}{(-\tau\Dfun_N'(\tau))^r}
\\
&+O\left(m!m^{r-2}R^{-m}\right)
+O_{R_*}\left(m!R_*^{-m}\right).
\end{aligned}
\]
For $r=1$, the first error term is absent.
\end{corollary}

\begin{proof}
If $\rho=\omega^k\tau$, then
\[
\Dfun_N'(\rho)=\omega^{-k}\Dfun_N'(\tau).
\]
Therefore
\[
-\rho\Dfun_N'(\rho)
=-\tau\Dfun_N'(\tau).
\]
Since $m=Nn$, one also has $\rho^{-m}=\tau^{-m}$.  Every orbit therefore contributes $N$ equal terms in \cref{w07:cor:leading_dominant_zero}.
\end{proof}

\begin{corollary}[Secant asymptotic]\label{w07:cor:secant_asymptotic}
For $N=2$ and $r=1$,
\[
P_{2,n}(1)
\sim
2(2n)!\left(\frac2\pi\right)^{2n+1}.
\]
\end{corollary}

\begin{proof}
The nearest zeros of $\cos z$ are $\rho=\pm\pi/2$, both simple.  Their contributions in \cref{w07:cor:leading_dominant_zero} are equal.
\end{proof}

\section{Zero zeta functions}\label{w07:sec:zero_zeta}

The assumption $N\geq2$ remains in force throughout this section.  The zero counting theorem gives the exact abscissae of absolute convergence.  The exponentially accurate zero locations give more.  They compare the zero zeta with a Hurwitz zeta function.

\begin{definition}\label{w07:def:absolute_zero_zetas}
Define
\[
\mathfrak Z_N^{\mathrm{abs}}(s)
=
\sum_{\rho\in\Zcal(\Dfun_N)}|\rho|^{-s}
\]
and
\[
\mathfrak Z_N^{\mathrm{red}}(s)
=
\sum_{\lambda\in\Lambda_N}|\lambda|^{-s},
\]
with multiplicities.  Each term means $e^{-s\log|\rho|}$ or $e^{-s\log|\lambda|}$.
\end{definition}

\begin{theorem}[Abscissae of absolute convergence]\label{w07:thm:zeta_convergence}
The series $\mathfrak Z_N^{\mathrm{abs}}$ converges absolutely and locally uniformly when
\[
\Re s>1.
\]
It fails to converge absolutely when $\Re s\leq1$.  The series $\mathfrak Z_N^{\mathrm{red}}$ converges absolutely and locally uniformly when
\[
\Re s>\frac1N.
\]
It fails to converge absolutely when $\Re s\leq1/N$.  Both functions are holomorphic on their open half planes of absolute convergence.
\end{theorem}

\begin{proof}
By \cref{w07:thm:zero_counting}, the zeros of $\Dfun_N$ have linear counting density, while the reduced zeros have counting order $R^{1/N}$.  Partial summation gives absolute convergence in the stated open half planes.  The positive terms obtained after taking absolute values diverge on the boundary and to its left.  Local uniform convergence follows by the Weierstrass test on compact subsets.
\end{proof}

\begin{theorem}[Meromorphic continuation of the symmetry-orbit zero zeta]\label{w07:thm:zeta_continuation}
Put
\[
A_N=\frac\pi{\sin(\pi/N)}.
\]
There is an entire function $Q_N^{\mathrm{red}}$ such that
\[
\mathfrak Z_N^{\mathrm{red}}(s)
=
A_N^{-Ns}\zeta\left(Ns,\frac12\right)+Q_N^{\mathrm{red}}(s)
\]
on $\Re s>1/N$.  The right-hand side gives a meromorphic continuation to $\CC$ with one simple pole at $s=1/N$.  Its residue is
\[
\frac{\sin(\pi/N)}{N\pi}.
\]

There is an entire function $Q_N^{\mathrm{abs}}$ such that, initially on
$\Re s>1$,
\[
\mathfrak Z_N^{\mathrm{abs}}(s)
=
N A_N^{-s}\zeta\left(s,\frac12\right)+Q_N^{\mathrm{abs}}(s).
\]
Thus $\mathfrak Z_N^{\mathrm{abs}}$ continues meromorphically to $\CC$ with one simple pole at $s=1$, of residue
\[
\frac{N\sin(\pi/N)}\pi.
\]
\end{theorem}

\begin{proof}
For $N=2$, \cref{w07:cor:case_two_zeros} and
$\Dfun_2(z)=\Delta_2(z^2)$ give
\[
\lambda_m=\pi^2\left(m+\frac12\right)^2,
\qquad m\geq0.
\]
Thus the first formula holds with $Q_2^{\mathrm{red}}=0$.

For $N\geq3$, \cref{w07:cor:reduced_zeros} writes all but finitely many reduced zeros as
\[
\lambda_m
=
\left(A_N\left(m+\frac12\right)\right)^N(1+\varepsilon_m)
\]
where $\lambda_m>0$, $1+\varepsilon_m>0$, and
\[
\varepsilon_m
=
O\left(t_m^{-1}e^{-\gamma t_m}\right).
\]
On every compact set of $s$ values,
\[
(1+\varepsilon_m)^{-s}-1
=
O(|\varepsilon_m|)
\]
uniformly for large $m$.  The difference
\[
\lambda_m^{-s}
-
A_N^{-Ns}\left(m+\frac12\right)^{-Ns}
\]
therefore has a normally convergent sum on every compact subset of
$\CC$.  Indeed, the model power has at most polynomial growth in $m$
on a compact set, while $|\varepsilon_m|$ decays exponentially.  The
finitely many exceptional terms $|\lambda|^{-s}$ and the finitely many
omitted model terms are entire functions of $s$.  Their addition to the
normally convergent tail defines $Q_N^{\mathrm{red}}$ and proves the
first formula. Thus that formula is established for every $N\geq2$.

In either case, the Hurwitz zeta function has a meromorphic continuation with one simple pole at its first argument equal to one and residue one.  Composition with $Ns$ gives the stated pole and residue.

For every $N\geq2$, each nonzero zero $\lambda$ of $\Delta_N$ gives $N$ zeros of $\Dfun_N$, each of modulus $|\lambda|^{1/N}$.  Hence
\[
\mathfrak Z_N^{\mathrm{abs}}(s)
=
N\mathfrak Z_N^{\mathrm{red}}(s/N).
\]
Substitution gives the second formula with
\[
Q_N^{\mathrm{abs}}(s)=NQ_N^{\mathrm{red}}(s/N),
\]
which is entire.
\end{proof}

\begin{corollary}[Exact zeta models in orders two and four]\label{w07:cor:exact_zeta_models}
For $N=2$,
\[
\mathfrak Z_2^{\mathrm{red}}(s)
=
\pi^{-2s}\zeta\left(2s,\frac12\right)
\]
and
\[
\mathfrak Z_2^{\mathrm{abs}}(s)
=
2\pi^{-s}\zeta\left(s,\frac12\right).
\]
For $N=4$, put $A_4=\sqrt2\pi$.  Then
\[
\mathfrak Z_4^{\mathrm{red}}(s)
=
A_4^{-4s}\zeta\left(4s,\frac12\right)
\]
and
\[
\mathfrak Z_4^{\mathrm{abs}}(s)
=
4A_4^{-s}\zeta\left(s,\frac12\right).
\]
In these two cases the entire correction terms in \cref{w07:thm:zeta_continuation} vanish identically.
\end{corollary}

\begin{proof}
For $N=2$, the reduced zeros are
\[
\pi^2\left(m+\frac12\right)^2,
\qquad m\geq0.
\]
For $N=4$, \cref{w07:ex:fourth_order_zeros} gives the reduced zeros
\[
A_4^4\left(m+\frac12\right)^4,
\qquad m\geq0.
\]
Summing their negative powers proves the reduced formulas.  The absolute formulas follow from
\[
\mathfrak Z_N^{\mathrm{abs}}(s)
=
N\mathfrak Z_N^{\mathrm{red}}(s/N).
\]
\end{proof}

\begin{definition}\label{w07:def:branch_orbit_zeta}
Choose a logarithm for each member of the finite exceptional part of $\Lambda_N$.  Use the real logarithm for the eventual positive sequence.  Define
\[
\mathfrak Z_N^{\mathrm{orb}}(s)
=
\sum_{\lambda\in\Lambda_N}e^{-s\Log\lambda}.
\]
This series is initially defined on $\Re s>1/N$.
\end{definition}

\begin{corollary}[Branch-dependent symmetry-orbit continuation]\label{w07:cor:branch_grouped_continuation}
The branch-dependent orbit zeta $\mathfrak Z_N^{\mathrm{orb}}$ continues meromorphically to $\CC$.  It has the same single pole and residue as $\mathfrak Z_N^{\mathrm{red}}$.  Changing the logarithms of the finite exceptional zeros changes the continuation by an entire function.
\end{corollary}

\begin{proof}
The tail consists of positive reduced zeros, so it has the same comparison with the Hurwitz zeta.  Only finitely many terms depend on the branch choices.
\end{proof}

\begin{definition}\label{w07:def:derivative_weighted_zeta}
Let $q$ be a positive integer.  Choose logarithms of the simple zeros of $\Dfun_N$ with arguments in a fixed bounded interval.  Define
\[
\mathfrak Z_{N,q}^{\mathrm{der}}(s)
=
\sum_{\substack{\Dfun_N(\rho)=0\\ \Dfun_N'(\rho)\ne0}}
\frac{e^{-s\Log\rho}}{\Dfun_N'(\rho)^q}.
\]
\end{definition}

\begin{theorem}[Derivative-weighted convergence]\label{w07:thm:derivative_weighted_convergence}
If $N\geq3$ and $q\geq1$, the series $\mathfrak Z_{N,q}^{\mathrm{der}}(s)$ converges locally uniformly for every $s\in\CC$.  It therefore defines an entire function.

For $N=2$, the series converges absolutely and locally uniformly on
$\Re s>1$, where it defines a holomorphic function.
\end{theorem}

\begin{proof}
For $N\geq3$, \cref{w07:thm:large_zero_strings} gives
\[
|\Dfun_N'(\rho)|^{-1}
\leq
C e^{-c_N|\rho|}
\]
for every sufficiently large simple zero.  Let $L$ be a compact subset
of the $s$ plane.  Because the chosen arguments of the zeros lie in a
fixed bounded interval, there are constants $C_L$ and $M_L$ such that
\[
\sup_{s\in L}|e^{-s\Log\rho}|
\leq C_L|\rho|^{M_L}
\]
for every sufficiently large zero.  Hence the absolute value of the
corresponding summand is at most
\[
C_L'|\rho|^{M_L}e^{-q c_N|\rho|}.
\]
The linear zero counting estimate makes this majorant summable.  The
Weierstrass test gives absolute local uniform convergence of the
series of entire summands, so its sum is entire.  The finite exceptional
set causes no difficulty.

For $N=2$, the derivative of the cosine has modulus one at every zero.  The assertion then follows from the linear zero spacing.
\end{proof}

\begin{remark}\label{w07:rem:multiple_zeros}
The derivative weighted sum omits the finitely many zeros that might be multiple.  A treatment of those zeros requires the complete principal parts of $\Dfun_N^{-q}$ rather than the single derivative weight.
\end{remark}

\par
\part{Hypotheses and open questions}
\section{Scope boundaries and further questions}\label{w07:sec:further_questions}

Are all zeros of $\Dfun_N$ simple and all reduced zeros of $\Delta_N$
positive? We know both properties for $N=2$ and $N=4$. For general $N$
we prove them outside a compact set.

Iterating \cref{w07:thm:first_zero_correction} might give a full
exponential expansion of $\tau_m$, refine the entire correction in the
zero-zeta comparison, and yield explicit special values. The symmetry-orbit
zeta continues meromorphically with one pole. We obtain no functional
equation. Sums over the $N$ roots of each reduced zero require a choice
of logarithms on the rays.

The formal parameter-addition laws of
\cref{w07:sec:reciprocal_powers,w07:sec:residue_section,w07:sec:theta}
leave the arithmetic to Paper IX, including odd-prime congruences, dyadic
weights, and $p$-adic or Amice--Mahler interpolation. Nonlinear operation
trees (Paper III), bounded-operator semigroups, resolvents and Feshbach
theory (Paper VI), and completion and occupancy (Paper X) require
arguments beyond our scalar analysis.

\section{Three kinds of identity}\label{w07:sec:formalization_ledger}

We distinguish formal identities from identities of normalized
analytic germs and from identities on domains with a fixed logarithm.
For growth order we use standard fact~11.1.

\section{Conclusion}\label{w07:sec:conclusion}

Cyclic projection turns the exponential into a finite differential basis, and
the signed cycle produces the distinguished denominator $\Dfun_N$. Its
reciprocal powers yield Bell and Newton recurrences, an additive parameter
law, Appell systems, and theta polynomials. Reduction by $w=z^N$ then connects
the reciprocal coefficients to a genus zero product and reduced-zero power
sums.

Classical two-term localization, specialized to the regular exponent polygon
and combined with reflection symmetry, places all sufficiently large zeros
on symmetry rays. The displacement, derivative and counting estimates yield
the family-specific Hurwitz comparison for the orbit zero zeta.


\KMfinish

%% file: src/chapters08-09.tex
\KMstart{08}
\def\KMchap{8}\def\KMguide{kmpart3}\def\KMpart{III}\def\KMrunning{Semigroups and memory}\def\KMbridge{The exchange of two coordinates in \hyperlink{work03}{Chapter~3} already showed how a hidden state could return. For a semigroup we can ask a more precise question. How does the history of the visible coordinates enter the equation for their present rate of change?}
\def\chaptername{Chapter 8\space\textperiodcentered\space\S}
\KMarticle
\KMreset{boundary}
\KMreset{certificate}
\KMreset{classical}
\KMreset{conjecture}
\KMreset{construction}
\KMreset{corollary}
\KMreset{definition}
\KMreset{example}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{remark}
\KMreset{standardfact}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother

\allowdisplaybreaks

\hypersetup{
  pdftitle={Projector-Resolved Seed Calculus VI},
  pdfauthor={Komorebi P.},
  pdfsubject={Transfer semigroups, stochastic and Bayesian packets, fractional powers, Green operators, and PDE realizations},
  colorlinks=true,
  linkcolor=black,
  citecolor=black,
  urlcolor=black
}

\newtheorem{theorem}{Theorem}[section]
\theoremstyle{plain}
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\theoremstyle{plain}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\theoremstyle{plain}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\theoremstyle{definition}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}
\newtheorem{definition}[definition]{Definition}
\aliascntresetthe{definition}
\theoremstyle{definition}
\newaliascnt{example}{theorem}
\newtheorem{example}[example]{Example}
\aliascntresetthe{example}
\theoremstyle{definition}
\newaliascnt{construction}{theorem}
\newtheorem{construction}[construction]{Construction}
\aliascntresetthe{construction}
\theoremstyle{definition}
\newaliascnt{conjecture}{theorem}
\newtheorem{conjecture}[conjecture]{Conjecture}
\aliascntresetthe{conjecture}
\theoremstyle{remark}
\theoremstyle{remark}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}
\theoremstyle{remark}
\newaliascnt{boundary}{theorem}
\newtheorem{boundary}[boundary]{Boundary}
\aliascntresetthe{boundary}
\theoremstyle{remark}
\newaliascnt{certificate}{theorem}
\newtheorem{certificate}[certificate]{Numerical Certificate}
\aliascntresetthe{certificate}
\theoremstyle{remark}
\newaliascnt{classical}{theorem}
\newtheorem{classical}[classical]{Classical Input}
\aliascntresetthe{classical}

\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cC}{\mathcal C}
\newcommand{\cE}{\mathcal E}
\newcommand{\cF}{\mathcal F}
\newcommand{\cG}{\mathcal G}
\newcommand{\cH}{\mathcal H}
\newcommand{\cK}{\mathcal K}
\newcommand{\cL}{\mathcal L}
\newcommand{\cP}{\mathcal P}
\newcommand{\cR}{\mathcal R}
\newcommand{\cS}{\mathcal S}
\newcommand{\cT}{\mathcal T}
\newcommand{\bbC}{\mathbb C}
\newcommand{\bbR}{\mathbb R}
\newcommand{\bbZ}{\mathbb Z}
\newcommand{\bbN}{\mathbb N}
\newcommand{\bbP}{\mathbb P}
\newcommand{\Exp}{\mathbb E}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Ran}{\operatorname{Ran}}
\newcommand{\Ker}{\operatorname{Ker}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Id}{\operatorname{Id}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}

\lstset{
  language=Python,
  basicstyle=\ttfamily\footnotesize,
  breaklines=true,
  frame=single,
  showstringspaces=false,
  columns=fullflexible,
  keepspaces=true,
  numbers=left,
  numberstyle=\tiny,
  numbersep=7pt
}

\definecolor{accent}{gray}{0}
\definecolor{muted}{gray}{0.2039}
\hypersetup{linkcolor=accent,citecolor=accent,urlcolor=accent,pdftitle={Komorebi Paper VI: Transfer Semigroups and Memory},pdfauthor={Komorebi P.}}
\frenchspacing\clubpenalty=10000\widowpenalty=10000\raggedbottom

\pretocmd{\section}{\Needspace{7\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{5\baselineskip}}{}{}
\setstretch{1.045}\setlength{\parskip}{.3em}\setlength{\parindent}{1.35em}
\setlength{\emergencystretch}{3em}

\theoremstyle{remark}
\newaliascnt{standardfact}{theorem}
\newtheorem{standardfact}[standardfact]{Standard Fact}
\aliascntresetthe{standardfact}
\crefname{standardfact}{standard fact}{standard facts}
\crefname{classical}{classical input}{classical inputs}
\crefname{boundary}{boundary}{boundaries}
\crefname{certificate}{numerical certificate}{numerical certificates}
\newcommand{\Dfun}{\mathsf D}
\newcommand{\Sfun}{\mathsf S}
\newcommand{\CC}{\mathbb C}
\newcommand{\RR}{\mathbb R}
\newcommand{\NN}{\mathbb N}
\newcommand{\Pcal}{\mathcal P}
\newcommand{\Tcal}{\mathcal T}
\newcommand{\Kcal}{\mathcal K}
\newcommand{\Bcal}{\mathcal B}
\newcommand{\Ecal}{\mathcal E}
\newcommand{\Fcal}{\mathcal F}
\newcommand{\Hcal}{\mathcal H}
\newcommand{\Lcal}{\mathcal L}
\newcommand{\Rcal}{\mathcal R}
\newcommand{\Scal}{\mathcal S}
\newcommand{\Ocal}{\mathcal O}
\newcommand{\Ob}{\operatorname{Ob}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\osc}{\operatorname{osc}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\e}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\one}{\bm 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\abs}[1]{\left\lvert#1\right\rvert}
\newcommand{\ip}[2]{\left\langle#1,#2\right\rangle}
\newcommand{\simplex}{\mathop{\rm int}\Delta}
\newcommand{\EE}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\Acal}{\mathcal A}
\newcommand{\Ccal}{\mathcal C}
\newcommand{\Dcal}{\mathcal D}
\newcommand{\Mcal}{\mathcal M}
\newcommand{\Qcal}{\mathcal Q}
\newcommand{\Vcal}{\mathcal V}
\newcommand{\TV}{\operatorname{TV}}

%
\makeatletter

\definecolor{accent}{gray}{0}
\definecolor{ink}{gray}{0}
\definecolor{muted}{gray}{0.2039}
\definecolor{light}{gray}{0.9529}
\providecommand{\KomorebiTitle}{Projector Resolved Seed Calculus VI}
\providecommand{\KomorebiSubtitle}{Typed transfer, nonlinear packets, and obstruction theory}
\providecommand{\KomorebiSeries}{Paper VI}
\providecommand{\KomorebiKind}{Modern Monograph}
\providecommand{\KomorebiEdition}{9 October 2026}
\providecommand{\KomorebiShortTitle}{Paper VI}
\providecommand{\KomorebiCoverTitle}{Projector Resolved\\Seed Calculus VI}
\providecommand{\KomorebiTitleSize}{31}
\providecommand{\KomorebiTitleLeading}{36}
\providecommand{\KomorebiProfile}{monograph}
\providecommand{\KomorebiOrientation}{portrait}
\providecommand{\KomorebiCoverBlurb}{Typed operations, nonlinear coordinates, and correction maps give a common language for reconstruction, transport, and obstruction.}
\newcommand{\KomorebiSetup}{}
\newtcolorbox{readerroadmap}[1][]{monographpanel,title={A route through this section},#1}
\newtcolorbox{keyidea}[1][]{monographpanel,title={The central idea},#1}
\newtcolorbox{interpretation}[1][]{monographpanel,colback=black!2,title={How to read the result},#1}
\newtcolorbox{microexample}[1][]{monographpanel,title={A small example},#1}
\newtcolorbox{sectionrecap}[1][]{monographpanel,colback=white,title={What we have established},#1}
\newcommand{\KomorebiCover}{}
\newcommand{\KomorebiOpeningNote}[1]{\begin{readerroadmap}[title={How to use this volume}]#1\end{readerroadmap}\medskip}
\AtBeginDocument{\renewcommand{\setminus}{\mathbin{\backslash}}}

\newcommand{\Opening}[1]{\begingroup\par\medskip\noindent{\normalfont\bfseries #1\par}\medskip}
\newcommand{\ReadingPath}[1]{\par\endgroup\Needspace{4\baselineskip}\medskip{\normalfont\small\scshape\color{black}Where to continue\par}{\small #1\par}\Needspace{5\baselineskip}\medskip\pdfbookmark[2]{Overview}{w08:overview}}
\newenvironment{workednote}[1]{\begin{tcolorbox}[monographpanel,unbreakable,colback=light!55!white,title={#1}]}{\end{tcolorbox}}
\tikzset{dotbox/.style={fill=light,text=ink,minimum width=12mm,minimum height=8mm,inner sep=3pt},route/.style={-{Stealth[length=2mm]},accent,line width=0.85pt},tagline/.style={font=\sffamily\small,text=muted}}

\tcbset{monographpanel/.style={enhanced,breakable,sharp corners,boxrule=0pt,colback=white,colframe=white,coltext=black,coltitle=KMnavy,colbacktitle=white,borderline west={.6pt}{0pt}{KMrule},attach title to upper={.\enspace},fonttitle=\normalfont\scshape,left=6pt,right=0pt,top=0pt,bottom=0pt,before skip=6pt,after skip=6pt}}
\makeatother
\renewcommand{\KomorebiTitle}{Transfer Semigroups and Memory}
\renewcommand{\KomorebiSubtitle}{Probabilistic refinement, fractional operators, and exact hidden-state elimination}
\renewcommand{\KomorebiSeries}{Core series VI}
\renewcommand{\KomorebiKind}{Modern Monograph}
\renewcommand{\KomorebiEdition}{9 October 2026}
\renewcommand{\KomorebiShortTitle}{Paper VI}
\renewcommand{\KomorebiTitleSize}{38}
\renewcommand{\KomorebiTitleLeading}{43}
\renewcommand{\KomorebiProfile}{monograph}
\renewcommand{\KomorebiOrientation}{portrait}
\renewcommand{\KomorebiCoverTitle}{Transfer Semigroups\\and Memory}
\renewcommand{\KomorebiCoverBlurb}{Evolution, conditioning, and hidden-state elimination share a packet language. The same transfer defect measures what a change of resolution preserves and what it loses.}
\KomorebiSetup
\pdfstringdefDisableCommands{\def\quad{ }}

\let\KomorebiPrimitiveMathbin\mathbin
\renewcommand{\mathbin}[1]{\KomorebiPrimitiveMathbin{#1}}
\let\KomorebiPrimitiveWidehat\widehat
\renewcommand{\widehat}[1]{\KomorebiPrimitiveWidehat{#1}}
\let\KomorebiPrimitiveMathcal\mathcal
\renewcommand{\mathcal}[1]{{\KomorebiPrimitiveMathcal{#1}}}
\let\KomorebiPrimitivemathbb\mathbb
\renewcommand{\mathbb}[1]{{\KomorebiPrimitivemathbb{#1}}}
\let\KomorebiPrimitivemathfrak\mathfrak
\renewcommand{\mathfrak}[1]{{\KomorebiPrimitivemathfrak{#1}}}
\let\KomorebiPrimitivemathsf\mathsf
\renewcommand{\mathsf}[1]{{\KomorebiPrimitivemathsf{#1}}}
\let\KomorebiPrimitivemathbf\mathbf
\renewcommand{\mathbf}[1]{{\KomorebiPrimitivemathbf{#1}}}
\let\KomorebiPrimitivemathrm\mathrm
\renewcommand{\mathrm}[1]{{\KomorebiPrimitivemathrm{#1}}}
\let\KomorebiPrimitivemathtt\mathtt
\renewcommand{\mathtt}[1]{{\KomorebiPrimitivemathtt{#1}}}
\crefname{proposition}{proposition}{propositions}
\crefname{lemma}{lemma}{lemmas}
\crefname{corollary}{corollary}{corollaries}
\crefname{definition}{definition}{definitions}
\crefname{example}{example}{examples}
\crefname{construction}{construction}{constructions}
\crefname{conjecture}{conjecture}{conjectures}
\crefname{remark}{remark}{remarks}
%
\providecommand{\OO}{\mathcal O}
\providecommand{\FF}{\mathbb F}\providecommand{\QQ}{\mathbb Q}\providecommand{\ZZ}{\mathbb Z}\providecommand{\RR}{\mathbb R}
\providecommand{\Spec}{\operatorname{Spec}}\providecommand{\Supp}{\operatorname{Supp}}\providecommand{\Fitt}{\operatorname{Fitt}}
\providecommand{\Ann}{\operatorname{Ann}}\providecommand{\coker}{\operatorname{coker}}\providecommand{\im}{\operatorname{im}}
\providecommand{\rank}{\operatorname{rank}}\providecommand{\Tr}{\operatorname{Tr}}\providecommand{\id}{\operatorname{id}}
\providecommand{\whot}{\mathbin{\widehat\otimes}}\providecommand{\m}{\mathfrak m}\providecommand{\p}{\mathfrak p}

\providecommand{\CC}{\mathbb C}
\providecommand{\kk}{\mathbb k}
\providecommand{\AA}{\mathcal A}
\providecommand{\BB}{\mathcal B}
\providecommand{\Hull}{\operatorname{Hull}}
\providecommand{\srank}{\operatorname{srank}}
\providecommand{\Span}{\operatorname{span}}
\providecommand{\End}{\operatorname{End}}
\providecommand{\diag}{\operatorname{diag}}
\providecommand{\Ker}{\operatorname{ker}}
\providecommand{\norm}[1]{\left\lVert#1\right\rVert}
\providecommand{\mat}[1]{\begin{pmatrix}#1\end{pmatrix}}
\providecommand{\Ob}{\operatorname{Ob}}
\providecommand{\supp}{\operatorname{supp}}
\providecommand{\src}{\operatorname{src}}\providecommand{\tgt}{\operatorname{tgt}}
\providecommand{\Res}{\operatorname{Res}}
\providecommand{\sech}{\operatorname{sech}}
\providecommand{\Dfun}{\mathsf D}
\providecommand{\Efun}{\mathsf E}
\providecommand{\Tfun}{\mathsf T}
\providecommand{\Sfun}{\mathsf S}
\providecommand{\Cfun}{\mathsf C}
\providecommand{\Thetafun}{\symup{\Theta}}
\providecommand{\ones}{\mathbf{1}}
\providecommand{\EE}{\mathbb{E}}
\providecommand{\Var}{\operatorname{Var}}
\providecommand{\diagmat}[1]{\operatorname{diag}(#1)}

\BeforeBeginEnvironment{theorem}{\par\Needspace{8\baselineskip}}
\BeforeBeginEnvironment{definition}{\par\Needspace{7\baselineskip}}

\title[Transfer Semigroups and Memory]{Transfer Semigroups and Memory: Probabilistic refinement, fractional operators, and exact hidden-state elimination}
\author{Komorebi P.}
\date{}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother
\makeatletter
\@ifundefined{color@ink}{}{\colorlet{ink}{black}}%
\@ifundefined{color@Ink}{}{\colorlet{Ink}{black}}%
\@ifundefined{color@Text}{}{\colorlet{Text}{black}}%
\@ifundefined{color@accent}{}{\colorlet{accent}{black}}%
\@ifundefined{color@Accent}{}{\colorlet{Accent}{black}}%
\@ifundefined{color@Navy}{}{\colorlet{Navy}{black}}%
\@ifundefined{color@Muted}{}{\colorlet{Muted}{black}}%
\@ifundefined{color@muted}{}{\colorlet{muted}{black}}%
\@ifundefined{color@MutedInk}{}{\colorlet{MutedInk}{black}}%
\@ifundefined{color@bodyink}{}{\colorlet{bodyink}{black}}%
\@ifundefined{color@bodyInk}{}{\colorlet{bodyInk}{black}}%
\@ifundefined{color@RCInk}{}{\colorlet{RCInk}{black}}%
\@ifundefined{color@RCPlum}{}{\colorlet{RCPlum}{black}}%
\@ifundefined{color@RCMulberry}{}{\colorlet{RCMulberry}{black}}%
\@ifundefined{color@TextInk}{}{\colorlet{TextInk}{black}}%
\@ifundefined{color@DeepBlue}{}{\colorlet{DeepBlue}{black}}%
\@ifundefined{color@PaperInk}{}{\colorlet{PaperInk}{black}}%
\@ifundefined{color@inkblack}{}{\colorlet{inkblack}{black}}%
\@ifundefined{color@Blue}{}{\colorlet{Blue}{black}}%
\@ifundefined{color@Teal}{}{\colorlet{Teal}{black}}%
\@ifundefined{color@Primary}{}{\colorlet{Primary}{black}}%
\@ifundefined{color@inktext}{}{\colorlet{inktext}{black}}%
\@ifundefined{color@Dark}{}{\colorlet{Dark}{black}}%
\@ifundefined{color@heading}{}{\colorlet{heading}{black}}%
\@ifundefined{color@textink}{}{\colorlet{textink}{black}}%
\@ifundefined{color@Ocean}{}{\colorlet{Ocean}{black}}%
\@ifundefined{color@BookInk}{}{\colorlet{BookInk}{black}}%
\@ifundefined{color@ColorText}{}{\colorlet{ColorText}{black}}%

\ifdefined\tcbset
\tcbset{monographpanel/.style={enhanced,breakable,sharp corners,boxrule=0pt,colback=white,colframe=white,coltext=black,coltitle=KMnavy,colbacktitle=white,borderline west={.6pt}{0pt}{KMrule},attach title to upper={.\enspace},fonttitle=\normalfont\scshape,left=6pt,right=0pt,top=0pt,bottom=0pt,before skip=6pt,after skip=6pt}}
\fi

\ifdefined\hypersetup\hypersetup{hidelinks,colorlinks=false,linkcolor=black,citecolor=black,urlcolor=black}\fi

\makeatother

\KMbegin
\expandafter\def\csname KMF/08/01_transfer_semigroup_architecture.pdf\endcsname{1}%
\expandafter\def\csname KMP/08/01_transfer_semigroup_architecture.pdf\endcsname{1}
\expandafter\def\csname KMF/08/02_packet_semigroup_blocks.pdf\endcsname{2}%
\expandafter\def\csname KMP/08/02_packet_semigroup_blocks.pdf\endcsname{2}
\expandafter\def\csname KMF/08/03_random_walk_transfer.pdf\endcsname{3}%
\expandafter\def\csname KMP/08/03_random_walk_transfer.pdf\endcsname{3}
\expandafter\def\csname KMF/08/04_markov_lumping.pdf\endcsname{4}%
\expandafter\def\csname KMP/08/04_markov_lumping.pdf\endcsname{4}
\expandafter\def\csname KMF/08/05_bayesian_packet_update.pdf\endcsname{5}%
\expandafter\def\csname KMP/08/05_bayesian_packet_update.pdf\endcsname{5}
\expandafter\def\csname KMF/08/06_beta_binomial_conjugacy.pdf\endcsname{6}%
\expandafter\def\csname KMP/08/06_beta_binomial_conjugacy.pdf\endcsname{6}
\expandafter\def\csname KMF/08/07_bayesian_flow.pdf\endcsname{7}%
\expandafter\def\csname KMP/08/07_bayesian_flow.pdf\endcsname{7}
\expandafter\def\csname KMF/08/08_hermite_packets.pdf\endcsname{8}%
\expandafter\def\csname KMP/08/08_hermite_packets.pdf\endcsname{8}
\expandafter\def\csname KMF/08/09_fractional_semigroup.pdf\endcsname{9}%
\expandafter\def\csname KMP/08/09_fractional_semigroup.pdf\endcsname{9}
\expandafter\def\csname KMF/08/10_poisson_green_kernel.pdf\endcsname{10}%
\expandafter\def\csname KMP/08/10_poisson_green_kernel.pdf\endcsname{10}
\expandafter\def\csname KMF/08/11_pde_refinement_convergence.pdf\endcsname{11}%
\expandafter\def\csname KMP/08/11_pde_refinement_convergence.pdf\endcsname{11}
\expandafter\def\csname KMF/08/12_feynman_kac_transfer.pdf\endcsname{12}%
\expandafter\def\csname KMP/08/12_feynman_kac_transfer.pdf\endcsname{12}
\expandafter\def\csname KMF/08/13_latent_memory_kernel.pdf\endcsname{13}%
\expandafter\def\csname KMP/08/13_latent_memory_kernel.pdf\endcsname{13}
\expandafter\def\csname KMF/08/14_semigroup_refinement_defect.pdf\endcsname{14}%
\expandafter\def\csname KMP/08/14_semigroup_refinement_defect.pdf\endcsname{14}
\expandafter\def\csname KMF/08/15_hidden_markov_filter.pdf\endcsname{15}%
\expandafter\def\csname KMP/08/15_hidden_markov_filter.pdf\endcsname{15}
\expandafter\def\csname KMF/08/16_survival_hazard.pdf\endcsname{16}%
\expandafter\def\csname KMP/08/16_survival_hazard.pdf\endcsname{16}
\expandafter\def\csname KMF/08/17_bayesian_refinement_square.pdf\endcsname{17}%
\expandafter\def\csname KMP/08/17_bayesian_refinement_square.pdf\endcsname{17}
\expandafter\def\csname KMF/08/18_bayesian_information_loss.pdf\endcsname{18}%
\expandafter\def\csname KMP/08/18_bayesian_information_loss.pdf\endcsname{18}
\expandafter\def\csname KMF/08/19_fractional_naturality.pdf\endcsname{19}%
\expandafter\def\csname KMP/08/19_fractional_naturality.pdf\endcsname{19}
\expandafter\def\csname KMF/08/bayesian_flow.pdf\endcsname{20}%
\expandafter\def\csname KMP/08/bayesian_flow.pdf\endcsname{20}
\expandafter\def\csname KMF/08/bayesian_information_split.pdf\endcsname{21}%
\expandafter\def\csname KMP/08/bayesian_information_split.pdf\endcsname{21}
\expandafter\def\csname KMF/08/bayesian_packets.pdf\endcsname{22}%
\expandafter\def\csname KMP/08/bayesian_packets.pdf\endcsname{22}
\expandafter\def\csname KMF/08/core_figures/01_transfer_semigroup_architecture.pdf\endcsname{1}%
\expandafter\def\csname KMP/08/core_figures/01_transfer_semigroup_architecture.pdf\endcsname{1}
\expandafter\def\csname KMF/08/core_figures/02_packet_semigroup_blocks.pdf\endcsname{2}%
\expandafter\def\csname KMP/08/core_figures/02_packet_semigroup_blocks.pdf\endcsname{2}
\expandafter\def\csname KMF/08/core_figures/03_random_walk_transfer.pdf\endcsname{3}%
\expandafter\def\csname KMP/08/core_figures/03_random_walk_transfer.pdf\endcsname{3}
\expandafter\def\csname KMF/08/core_figures/04_markov_lumping.pdf\endcsname{4}%
\expandafter\def\csname KMP/08/core_figures/04_markov_lumping.pdf\endcsname{4}
\expandafter\def\csname KMF/08/core_figures/05_bayesian_packet_update.pdf\endcsname{5}%
\expandafter\def\csname KMP/08/core_figures/05_bayesian_packet_update.pdf\endcsname{5}
\expandafter\def\csname KMF/08/core_figures/06_beta_binomial_conjugacy.pdf\endcsname{6}%
\expandafter\def\csname KMP/08/core_figures/06_beta_binomial_conjugacy.pdf\endcsname{6}
\expandafter\def\csname KMF/08/core_figures/07_bayesian_flow.pdf\endcsname{7}%
\expandafter\def\csname KMP/08/core_figures/07_bayesian_flow.pdf\endcsname{7}
\expandafter\def\csname KMF/08/core_figures/08_hermite_packets.pdf\endcsname{8}%
\expandafter\def\csname KMP/08/core_figures/08_hermite_packets.pdf\endcsname{8}
\expandafter\def\csname KMF/08/core_figures/09_fractional_semigroup.pdf\endcsname{9}%
\expandafter\def\csname KMP/08/core_figures/09_fractional_semigroup.pdf\endcsname{9}
\expandafter\def\csname KMF/08/core_figures/10_poisson_green_kernel.pdf\endcsname{10}%
\expandafter\def\csname KMP/08/core_figures/10_poisson_green_kernel.pdf\endcsname{10}
\expandafter\def\csname KMF/08/core_figures/11_pde_refinement_convergence.pdf\endcsname{11}%
\expandafter\def\csname KMP/08/core_figures/11_pde_refinement_convergence.pdf\endcsname{11}
\expandafter\def\csname KMF/08/core_figures/12_feynman_kac_transfer.pdf\endcsname{12}%
\expandafter\def\csname KMP/08/core_figures/12_feynman_kac_transfer.pdf\endcsname{12}
\expandafter\def\csname KMF/08/core_figures/13_latent_memory_kernel.pdf\endcsname{13}%
\expandafter\def\csname KMP/08/core_figures/13_latent_memory_kernel.pdf\endcsname{13}
\expandafter\def\csname KMF/08/core_figures/14_semigroup_refinement_defect.pdf\endcsname{14}%
\expandafter\def\csname KMP/08/core_figures/14_semigroup_refinement_defect.pdf\endcsname{14}
\expandafter\def\csname KMF/08/core_figures/15_hidden_markov_filter.pdf\endcsname{15}%
\expandafter\def\csname KMP/08/core_figures/15_hidden_markov_filter.pdf\endcsname{15}
\expandafter\def\csname KMF/08/core_figures/16_survival_hazard.pdf\endcsname{16}%
\expandafter\def\csname KMP/08/core_figures/16_survival_hazard.pdf\endcsname{16}
\expandafter\def\csname KMF/08/core_figures/17_bayesian_refinement_square.pdf\endcsname{17}%
\expandafter\def\csname KMP/08/core_figures/17_bayesian_refinement_square.pdf\endcsname{17}
\expandafter\def\csname KMF/08/core_figures/18_bayesian_information_loss.pdf\endcsname{18}%
\expandafter\def\csname KMP/08/core_figures/18_bayesian_information_loss.pdf\endcsname{18}
\expandafter\def\csname KMF/08/core_figures/19_fractional_naturality.pdf\endcsname{19}%
\expandafter\def\csname KMP/08/core_figures/19_fractional_naturality.pdf\endcsname{19}
\expandafter\def\csname KMF/08/duhamel_defect.pdf\endcsname{23}%
\expandafter\def\csname KMP/08/duhamel_defect.pdf\endcsname{23}
\expandafter\def\csname KMF/08/exact_bayesian_coarsening.pdf\endcsname{35}%
\expandafter\def\csname KMP/08/exact_bayesian_coarsening.pdf\endcsname{35}
\expandafter\def\csname KMF/08/exact_jordan_memory.pdf\endcsname{36}%
\expandafter\def\csname KMP/08/exact_jordan_memory.pdf\endcsname{36}
\expandafter\def\csname KMF/08/exact_packet_composition.pdf\endcsname{37}%
\expandafter\def\csname KMP/08/exact_packet_composition.pdf\endcsname{37}
\expandafter\def\csname KMF/08/extension_figures/bayesian_flow.pdf\endcsname{20}%
\expandafter\def\csname KMP/08/extension_figures/bayesian_flow.pdf\endcsname{20}
\expandafter\def\csname KMF/08/extension_figures/bayesian_information_split.pdf\endcsname{21}%
\expandafter\def\csname KMP/08/extension_figures/bayesian_information_split.pdf\endcsname{21}
\expandafter\def\csname KMF/08/extension_figures/bayesian_packets.pdf\endcsname{22}%
\expandafter\def\csname KMP/08/extension_figures/bayesian_packets.pdf\endcsname{22}
\expandafter\def\csname KMF/08/extension_figures/duhamel_defect.pdf\endcsname{23}%
\expandafter\def\csname KMP/08/extension_figures/duhamel_defect.pdf\endcsname{23}
\expandafter\def\csname KMF/08/extension_figures/fractional_multipliers.pdf\endcsname{24}%
\expandafter\def\csname KMP/08/extension_figures/fractional_multipliers.pdf\endcsname{24}
\expandafter\def\csname KMF/08/extension_figures/green_kernel.pdf\endcsname{25}%
\expandafter\def\csname KMP/08/extension_figures/green_kernel.pdf\endcsname{25}
\expandafter\def\csname KMF/08/extension_figures/jordan_memory.pdf\endcsname{26}%
\expandafter\def\csname KMP/08/extension_figures/jordan_memory.pdf\endcsname{26}
\expandafter\def\csname KMF/08/extension_figures/markov_lumping.pdf\endcsname{27}%
\expandafter\def\csname KMP/08/extension_figures/markov_lumping.pdf\endcsname{27}
\expandafter\def\csname KMF/08/extension_figures/martingale_packet_energy.pdf\endcsname{28}%
\expandafter\def\csname KMP/08/extension_figures/martingale_packet_energy.pdf\endcsname{28}
\expandafter\def\csname KMF/08/extension_figures/memory_compression.pdf\endcsname{29}%
\expandafter\def\csname KMP/08/extension_figures/memory_compression.pdf\endcsname{29}
\expandafter\def\csname KMF/08/extension_figures/ou_hermite.pdf\endcsname{30}%
\expandafter\def\csname KMP/08/extension_figures/ou_hermite.pdf\endcsname{30}
\expandafter\def\csname KMF/08/extension_figures/packet_blocks_t0_0.pdf\endcsname{31}%
\expandafter\def\csname KMP/08/extension_figures/packet_blocks_t0_0.pdf\endcsname{31}
\expandafter\def\csname KMF/08/extension_figures/packet_blocks_t0_8.pdf\endcsname{32}%
\expandafter\def\csname KMP/08/extension_figures/packet_blocks_t0_8.pdf\endcsname{32}
\expandafter\def\csname KMF/08/extension_figures/packet_blocks_t2_0.pdf\endcsname{33}%
\expandafter\def\csname KMP/08/extension_figures/packet_blocks_t2_0.pdf\endcsname{33}
\expandafter\def\csname KMF/08/extension_figures/survival_causes.pdf\endcsname{34}%
\expandafter\def\csname KMP/08/extension_figures/survival_causes.pdf\endcsname{34}
\expandafter\def\csname KMF/08/fractional_multipliers.pdf\endcsname{24}%
\expandafter\def\csname KMP/08/fractional_multipliers.pdf\endcsname{24}
\expandafter\def\csname KMF/08/green_kernel.pdf\endcsname{25}%
\expandafter\def\csname KMP/08/green_kernel.pdf\endcsname{25}
\expandafter\def\csname KMF/08/jordan_memory.pdf\endcsname{26}%
\expandafter\def\csname KMP/08/jordan_memory.pdf\endcsname{26}
\expandafter\def\csname KMF/08/markov_lumping.pdf\endcsname{27}%
\expandafter\def\csname KMP/08/markov_lumping.pdf\endcsname{27}
\expandafter\def\csname KMF/08/martingale_packet_energy.pdf\endcsname{28}%
\expandafter\def\csname KMP/08/martingale_packet_energy.pdf\endcsname{28}
\expandafter\def\csname KMF/08/memory_compression.pdf\endcsname{29}%
\expandafter\def\csname KMP/08/memory_compression.pdf\endcsname{29}
\expandafter\def\csname KMF/08/monograph_figures/exact_bayesian_coarsening.pdf\endcsname{35}%
\expandafter\def\csname KMP/08/monograph_figures/exact_bayesian_coarsening.pdf\endcsname{35}
\expandafter\def\csname KMF/08/monograph_figures/exact_jordan_memory.pdf\endcsname{36}%
\expandafter\def\csname KMP/08/monograph_figures/exact_jordan_memory.pdf\endcsname{36}
\expandafter\def\csname KMF/08/monograph_figures/exact_packet_composition.pdf\endcsname{37}%
\expandafter\def\csname KMP/08/monograph_figures/exact_packet_composition.pdf\endcsname{37}
\expandafter\def\csname KMF/08/ou_hermite.pdf\endcsname{30}%
\expandafter\def\csname KMP/08/ou_hermite.pdf\endcsname{30}
\expandafter\def\csname KMF/08/packet_blocks_t0_0.pdf\endcsname{31}%
\expandafter\def\csname KMP/08/packet_blocks_t0_0.pdf\endcsname{31}
\expandafter\def\csname KMF/08/packet_blocks_t0_8.pdf\endcsname{32}%
\expandafter\def\csname KMP/08/packet_blocks_t0_8.pdf\endcsname{32}
\expandafter\def\csname KMF/08/packet_blocks_t2_0.pdf\endcsname{33}%
\expandafter\def\csname KMP/08/packet_blocks_t2_0.pdf\endcsname{33}
\expandafter\def\csname KMF/08/survival_causes.pdf\endcsname{34}%
\expandafter\def\csname KMP/08/survival_causes.pdf\endcsname{34}
\let\KMOriginalGraphics\includegraphics
\DeclareDocumentCommand{\KMchaptergraphic}{O{}m}{%
  \ifcsname KMF/08/#2\endcsname
    \typeout{KMF:08:\csname KMF/08/#2\endcsname}%
    \csname KMpacked/fig08-\csname KMF/08/#2\endcsname\endcsname{#1}%
  \else
    \PackageError{Volume}{Unknown graphic #2 in work 08}{Check the figure map.}%
  \fi
}

\KMflowpart\KMflexfloats
\hypertarget{work08}{}\label{work08}\pdfbookmark[1]{08. Transfer Semigroups and Memory — Probabilistic refinement, fractional operators, and exact hidden-state elimination}{workmark08}

\hypersetup{pageanchor=true}

\maketitle
\pdfbookmark[2]{A first calculation}{w08:firstexample}
%
\Opening{What returns from a hidden state?}
Start with one unit of mass in state \(1\) and none in state \(2\). Mass moves between the two states at rate one in each direction. We observe only state \(1\). With the column convention the generator and initial data are
\[
 A=\begin{pmatrix}-1&1\\1&-1\end{pmatrix},\qquad
 x(0)=\begin{pmatrix}1\\0\end{pmatrix}.
\]
The sum \(x_1+x_2\) stays at one. The difference \(x_1-x_2\) decays as \(e^{-2t}\). At time \(h=(\log 2)/2\) the two masses are therefore \(3/4\) and \(1/4\). What reaches state \(1\) after another interval of length \(h\)?
\begin{center}
\begin{tikzpicture}
\node[dotbox] (a) at (0,0) {\(1\)};
\node[dotbox] (b) at (4,1) {\(3/4\)};
\node[dotbox] (c) at (4,-1) {\(1/4\)};
\node[dotbox,fill=accent,text=white] (d) at (8,0) {\(10/16\)};
\draw[route] (a)--node[above] {\(\times\,3/4\)}(b);
\draw[route] (a)--node[below] {\(\times\,1/4\)}(c);
\draw[route] (b)--node[above] {\(\times\,3/4\)}(d);
\draw[route] (c)--node[below] {\(\times\,1/4\)}(d);
\node[tagline,above=1pt of b] {observed};
\node[tagline,below=1pt of c] {hidden};
\node[tagline,below=2pt of a] {start};
\node[tagline,below=2pt of d] {state \(1\) at \(2h\)};
\end{tikzpicture}
\end{center}
\begin{keyidea}[title={The missing sixteenth}]
The upper route contributes \(9/16\). Mass in state \(2\) at the midpoint has probability \(1/4\) of returning, so the lower route adds \(1/16\). The exact answer \(10/16\) agrees with \((1+e^{-4h})/2\). The two routes classify the midpoint state, regardless of how many jumps occurred in between.
\end{keyidea}
\subsection*{Change the observation}
If we record total mass instead, its evolution is the identity at every time. For the first coordinate alone, multiplying the two observed blocks drops the return term. In this initial-value problem we also know the total is one, so we can recover \(x_2=1-x_1\) and use the affine equation \(x_1'=1-2x_1\).
\ReadingPath{Theorem~\ref{w08:extended:thm:packet_convolution} sums over intermediate packets. Theorems~\ref{w08:extended:thm:feshbach_resolvent} and~\ref{w08:extended:thm:memory_self_energy} show how the hidden block reappears in the resolvent and in the time evolution.}
\KomorebiOpeningNote{\textbf{Part I.} We present the 33 results of the formal core, including the results on nonnormal memory and naturality for the finite holomorphic calculus.

\medskip
\textbf{Part II.} We study bounded refinement towers, Bayesian information, Hermite transfer, quantitative memory compression, and competing risks.

\medskip
\textbf{Part III.} We compare results from the earlier edition and apply the bounded-operator reciprocal calculus of Chapter~7.

\medskip
In the \hyperlink{plate146}{\emph{Visual Supplement}} we examine finite models and analytic examples.}

\section*{Reading this chapter}\phantomsection
We develop the finite theory in Part~I and its analytic extensions in
Part~II. In Part~III we compare earlier formulations whose hypotheses
or conclusions differ, and we study holomorphic operator substitution.

We state the hypotheses separately when passing to Parts~II and~III.

Part I includes three explicitly open conjectures. Part II supplies bounded or finite theorems for several related questions; it does not settle arbitrary continuum limits, unbounded-generator convergence, general statistical sufficiency, or globally optimal nonnormal model reduction. Throughout, we retain the stated assumptions on the space, topology, positivity, and stability. Part I's mass-only Bayesian commutation criterion assumes at least two coarse blocks; Part II's stronger sufficiency convention also preserves within-block conditionals, so its one-block case still requires a constant likelihood.

In Part~I we introduce the common operator notation. In Part~II we
study bounded operators on Banach spaces and their probabilistic and
analytic applications. Part~III treats limits in the product topology,
reversible coarse dynamics, filtering under restrictions on the prior,
perturbations of killed transfer, rational realization, and the operator
reciprocal family. The section numbers in Parts~II and~III have the
prefixes E and R, respectively.

The final mathematical audit makes explicit the hypotheses needed for contour winding, positive memory decay, finite moment closure, and eventual absorption. It also clarifies summability across varying spaces. Every substantive change is recorded against preserved sources. Historical source test counts retain their historical dates.
\par\Needspace{5\baselineskip}
\tableofcontents
\listoffigures
\listoftables
\par

\part*{Part I\quad The formal core}
\begin{center}\large Projector-Resolved Seed Calculus VI\par\normalsize Transfer Semigroups: Stochastic, Bayesian, Fractional, and PDE Realizations\end{center}

\begin{abstract}
This chapter develops the transfer-semigroup realization of the projector-resolved seed calculus. A seed is propagated by a one-parameter semigroup, a Markov kernel, a normalized Bayesian transfer, a fractional spectral power, a Green operator, or a potential-weighted Feynman--Kac operator. Exact packet projectors resolve every transfer into input-output blocks, and the semigroup law becomes block convolution over intermediate packets. Coarse and fine generators are compared by a refinement defect. A Duhamel identity proves that this generator-level defect is exactly the source of the corresponding semigroup defect and gives a quantitative stability bound. In the stochastic realization, point-mass seeds generate random walks and continuous-time Markov evolution; exact lumpability is the vanishing of the same refinement defect. Conditional expectation is treated as a weighted orthogonal packet projector, with nested partitions producing martingale-difference packets. Bayesian conditioning is a normalized nonlinear operator. Its independent-data composition law, packet-evidence decomposition, stability bound, conjugate updates, and continuous likelihood flow are proved explicitly.  The Bayesian refinement conjecture is resolved in finite dimensions: for strictly positive likelihoods and at least two coarse packets, exact commutation for every prior is equivalent to blockwise-constant likelihoods up to global scale, and every failure factors through an explicit information-loss packet. Fractional powers are constructed packetwise through the spectral projectors of a positive operator, and the square-root semigroup is recovered by subordination. The fractional-naturality conjecture is also resolved for bounded nonnegative self-adjoint refinement systems: the fractional intertwining defect has an exact resolvent integral, a gap-free Hölder certificate, a sharper common-gap estimate, and a Duhamel semigroup bound. Green kernels, finite-difference Poisson problems, and second-order low-mode convergence provide the PDE realization. A finite-state Feynman--Kac formula is proved by path enumeration. Exact Schur--Feshbach elimination shows that discarded latent packets return as a frequency-dependent self-energy and, in time coordinates, as a memory kernel. Survival and hazard functions are generated by transient semigroups. Nineteen code-generated figures, machine-readable results, the original thirty-seven automated tests, and seventeen added boundary-case checks accompanied the reviewed source edition. Finite-dimensional results, classical extensions to infinite dimensions, numerical certificates and continuum questions each have their own hypotheses.
\end{abstract}

\begin{center}
\fbox{\begin{minipage}{0.93\textwidth}
\textbf{Scope.} We prove the stated finite-dimensional semigroup, packet, Markov, Bayesian, conditional-expectation, fractional spectral, Green-kernel, Feynman--Kac, Schur--Feshbach, and survival identities. We also derive quantitative formulas for the refinement defect under explicit norm hypotheses, including exact transfer of a bounded generator defect to every fractional power $0<\alpha<1$ for bounded nonnegative self-adjoint generators. We do not claim that an arbitrary infinite-dimensional operator generates a semigroup, that every stochastic process admits a finite packet representation, that every posterior family is conjugate, that finite Bayesian sufficiency automatically extends to infinite disintegrations, or that every PDE continuum limit follows from a finite test. Domain, closability, sectoriality, measurability, tightness, and compactness hypotheses remain necessary in their respective infinite-dimensional settings. Classical sources are retained in the separate end-of-series reference ledger rather than reproduced here.
\end{minipage}}
\end{center}

\FloatBarrier
\section{The transfer-semigroup realization}\label{w08:core:section:01}

Let $X$ be a finite-dimensional real or complex vector space, let $A\in\operatorname{End}(X)$, and let $s\in X$ be a primitive seed. The basic continuous transfer is
\[
T(t)=e^{tA},\qquad t\ge 0,
\]
while a positive operator $L$ is more naturally written
\[
H(t)=e^{-tL}.
\]
Both satisfy the semigroup law. The sign convention changes with the domain: Markov generators and evolution equations are usually written with $e^{tA}$; positive diffusion and elliptic operators are usually written with $e^{-tL}$.

The common operator chain is
\[
\boxed{
\text{seed}\longrightarrow\text{transfer}\longrightarrow\text{project}
\longrightarrow\text{condition}\longrightarrow\text{refine}
\longrightarrow\text{complete}\longrightarrow\text{reconstruct}.
}
\]

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=0.8412\textwidth]{01_transfer_semigroup_architecture.pdf}
\caption{The operator constructions used in this chapter. Semigroups, resolvents, normalized Bayesian maps, and fractional powers are distinct realizations of the same transfer stage.}
\label{w08:core:fig:architecture}
\end{figure}

\begin{definition}[Transfer-semigroup seed system]\label{w08:core:record:001}
A finite transfer-semigroup seed system is a tuple
\[
\mathfrak S=(X,s,A,\{P_\alpha\}_{\alpha\in I},\tau),
\]
where $X$ is the state space, $s$ is the seed, $A$ is a transfer generator, the $P_\alpha$ are pairwise orthogonal idempotents summing to the identity, and $\tau$ specifies the topology in which a completion or limit is interpreted.
\end{definition}

\begin{theorem}[Finite semigroup law]\label{w08:core:record:002}
For every matrix $A$ and all $s,t\in\bbR$,
\[
\boxed{e^{(s+t)A}=e^{sA}e^{tA}.}
\]
Moreover, $T(0)=I$ and $T'(t)=AT(t)=T(t)A$.
\end{theorem}

\begin{proof}
Both exponentials are absolutely convergent matrix power series. Since every power of $A$ commutes with every other power, the Cauchy product gives
\[
e^{sA}e^{tA}
=\sum_{m,n\ge0}\frac{s^mt^n}{m!n!}A^{m+n}
=\sum_{r\ge0}\frac{(s+t)^r}{r!}A^r.
\]
Termwise differentiation is valid in finite dimension and gives the derivative identities.
\end{proof}

\begin{boundary}[Infinite-dimensional generators]\label{w08:core:record:003}
For an unbounded operator, writing $e^{tA}$ is not a definition unless a semigroup-generation theorem applies. The finite matrix identities in this chapter remain algebraically correct models, but a continuum realization must state the operator domain, closure, growth bound, and topology of convergence.
\end{boundary}

\FloatBarrier
\section{Packet blocks of a semigroup}\label{w08:core:section:02}
\begin{keyidea}
A packet block remembers both the origin and the destination. Composition must sum over every intermediate packet, because an unobserved intermediate coordinate can carry a real contribution. The original formulas below express this bookkeeping exactly.
\end{keyidea}
\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=0.8496\textwidth]{monograph_figures/exact_packet_composition.pdf}
\caption{Two rational transfer steps resolved through all three intermediate states. The displayed products are computed exactly before plotting. This finite illustration explains the intermediate-packet sum.}\label{w08:monograph:fig:exact_packet_composition}
\end{figure}

Let
\[
P_\alpha P_\beta=\delta_{\alpha\beta}P_\alpha,
\qquad
\sum_{\alpha\in I}P_\alpha=I.
\]
For any operator $B$, define
\[
B_{\beta\alpha}=P_\beta BP_\alpha.
\]
Then
\[
B=\sum_{\alpha,\beta}B_{\beta\alpha}.
\]
For the semigroup, write
\[
T_{\beta\alpha}(t)=P_\beta e^{tA}P_\alpha.
\]

\begin{theorem}[Packet semigroup convolution]\label{w08:core:record:004}
For every $s,t$ and every pair of packets $\alpha,\beta$,
\[
\boxed{
T_{\beta\alpha}(s+t)
=\sum_{\gamma\in I}T_{\beta\gamma}(s)T_{\gamma\alpha}(t).
}
\]
Thus the semigroup law becomes ordinary matrix multiplication in the packet indices.
\end{theorem}

\begin{proof}
Insert the resolution of the identity between the two semigroup factors:
\[
\begin{aligned}
P_\beta e^{(s+t)A}P_\alpha
&=P_\beta e^{sA}\left(\sum_\gamma P_\gamma\right)e^{tA}P_\alpha\\
&=\sum_\gamma
(P_\beta e^{sA}P_\gamma)(P_\gamma e^{tA}P_\alpha).
\end{aligned}
\]
\end{proof}

\begin{corollary}[Reducing packets]\label{w08:core:record:005}
If $P_\beta AP_\alpha=0$ for every $\beta\ne\alpha$, then
\[
P_\beta e^{tA}P_\alpha=0
\quad(\beta\ne\alpha)
\]
for every $t$. Each packet evolves independently under $P_\alpha AP_\alpha$.
\end{corollary}

\begin{proof}
The hypothesis makes $A$ block diagonal. Every power $A^m$ is block diagonal with respect to the same projectors, and therefore so is the exponential series.
\end{proof}

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=0.6666\textwidth]{02_packet_semigroup_blocks.pdf}
\caption{Norms of the packet blocks $P_\beta e^{tA}P_\alpha$. Off-diagonal entries quantify transfer between packets.}
\label{w08:core:fig:packet-blocks}
\end{figure}

\begin{remark}[Path expansion]\label{w08:core:record:006}
Expanding the exponential and inserting $I=\sum_\alpha P_\alpha$ between every pair of generators gives
\[
P_{\alpha_m}A^mP_{\alpha_0}
=
\sum_{\alpha_1,\ldots,\alpha_{m-1}}
P_{\alpha_m}AP_{\alpha_{m-1}}\cdots P_{\alpha_1}AP_{\alpha_0}.
\]
Every coefficient is therefore a sum over packet-transfer paths. The numerical library verifies that truncating this path series converges to the ordinary matrix exponential.
\end{remark}

\FloatBarrier
\section{Refinement defects and the Duhamel identity}\label{w08:core:section:03}
\begin{interpretation}
Read the generator defect as a mismatch between two declared paths: evolve and then coarsen, or coarsen and then evolve. The Duhamel identity transports that mismatch through time. Its estimate depends on the stated operator norms and growth bounds.
\end{interpretation}

Let $X_f$ and $X_c$ be fine and coarse spaces, with generators $A_f$ and $A_c$, and let
\[
C:X_f\to X_c
\]
be a coarsening map. Define the generator-level refinement defect
\[
\boxed{\Delta=CA_f-A_cC.}
\]
The corresponding semigroup defect is
\[
\mathfrak D(t)=Ce^{tA_f}-e^{tA_c}C.
\]

\begin{theorem}[Exact Duhamel refinement identity]\label{w08:core:record:007}
For every $t\ge0$,
\[
\boxed{
Ce^{tA_f}-e^{tA_c}C
=
\int_0^t e^{(t-r)A_c}\Delta e^{rA_f}\,dr.
}
\]
In particular, $\Delta=0$ implies exact semigroup intertwining at every time.
\end{theorem}

\begin{proof}
Set
\[
F(r)=e^{(t-r)A_c}Ce^{rA_f}.
\]
Then
\[
F'(r)=e^{(t-r)A_c}(CA_f-A_cC)e^{rA_f}.
\]
Integrating from $0$ to $t$ gives $F(t)-F(0)=Ce^{tA_f}-e^{tA_c}C$ and proves the formula.
\end{proof}

\begin{corollary}[Norm bound]\label{w08:core:record:008}
Suppose
\[
\norm{e^{tA_f}}\le M_f e^{\omega_f t},
\qquad
\norm{e^{tA_c}}\le M_c e^{\omega_c t}.
\]
Then
\[
\norm{\mathfrak D(t)}
\le
M_fM_c\norm{\Delta}
\int_0^t e^{\omega_c(t-r)}e^{\omega_fr}\,dr.
\]
For contraction semigroups,
\[
\boxed{\norm{\mathfrak D(t)}\le t\norm{\Delta}.}
\]
\end{corollary}

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=0.8398\textwidth]{14_semigroup_refinement_defect.pdf}
\caption{Exact generator intertwining gives a vanishing semigroup defect. A controlled perturbation produces a nonzero defect propagated by the Duhamel identity.}
\label{w08:core:fig:semigroup-defect}
\end{figure}

\subsection{Resolvent form}

For $z$ in the common resolvent set, let
\[
R_f(z)=(zI-A_f)^{-1},
\qquad
R_c(z)=(zI-A_c)^{-1}.
\]

\begin{theorem}[Resolvent refinement identity]\label{w08:core:record:009}
\[
\boxed{
CR_f(z)-R_c(z)C
=R_c(z)\Delta R_f(z).
}
\]
\end{theorem}

\begin{proof}
Multiply the left side by $zI-A_c$ on the left and $zI-A_f$ on the right. The result is
\[
(zI-A_c)C-C(zI-A_f)=CA_f-A_cC=\Delta.
\]
Multiplication by the two resolvents recovers the stated identity.
\end{proof}

\FloatBarrier
\section{Markov seeds and stochastic transfer}\label{w08:core:section:04}

Use column probability vectors. A finite continuous-time Markov generator $Q$ has nonnegative off-diagonal entries and column sums zero. The stochastic semigroup is
\[
K(t)=e^{tQ}.
\]

\begin{theorem}[Finite Markov semigroup]\label{w08:core:record:010}
If $Q$ has nonnegative off-diagonal entries and column sums zero, then $e^{tQ}$ has nonnegative entries and column sums one for every $t\ge0$.
\end{theorem}

\begin{proof}
Choose $\lambda\ge\max_i(-Q_{ii})$. Then $B=Q+\lambda I$ has nonnegative entries, so $e^{tB}$ is entrywise nonnegative by its power series. Hence
\[
e^{tQ}=e^{-\lambda t}e^{tB}
\]
is nonnegative. Since $\bm 1^TQ=0$, differentiation gives
\[
\frac{d}{dt}\bm 1^Te^{tQ}=\bm 1^TQe^{tQ}=0,
\]
so $\bm 1^Te^{tQ}=\bm 1^T$.
\end{proof}

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=0.7236\textwidth]{03_random_walk_transfer.pdf}
\caption{The point mass $\delta_0$ propagated by repeated symmetric random-walk transfer.}
\label{w08:core:fig:random-walk}
\end{figure}

\begin{example}[Symmetric random walk]\label{w08:core:record:011}
Starting from $\delta_0$ and applying the transfer
\[
T=\frac12(S+S^{-1})
\]
for $n$ steps gives
\[
\bbP(X_n=k)=
2^{-n}\binom{n}{(n+k)/2}
\]
when $k\equiv n\pmod2$, and zero otherwise. Hence
\[
\Exp[X_n]=0,
\qquad
\Var(X_n)=n.
\]
The parity packet is exact: all mass remains in the one residue class permitted by $n$.
\end{example}

\FloatBarrier
\section{Markov lumping as exact refinement}\label{w08:core:section:05}

Let $K$ be a column-stochastic fine transition matrix, let $C$ aggregate fine states into coarse packets, and let $\bar K$ be a coarse transition matrix. Define
\[
\Delta=CK-\bar KC.
\]

\begin{theorem}[Exact lumpability]\label{w08:core:record:012}
If $\Delta=0$, then
\[
\boxed{CK^n=\bar K^nC}
\]
for every $n\ge0$. Thus fine evolution followed by coarse reconstruction equals coarse evolution from the beginning.
\end{theorem}

\begin{proof}
The result is immediate for $n=0$. If $CK^n=\bar K^nC$, then
\[
CK^{n+1}=\bar K^nCK=\bar K^{n+1}C.
\]
\end{proof}

\begin{theorem}[Finite-horizon defect formula]\label{w08:core:record:013}
For arbitrary $\Delta=CK-\bar KC$,
\[
\boxed{
CK^n-\bar K^nC
=
\sum_{j=0}^{n-1}\bar K^{n-1-j}\Delta K^j.
}
\]
If $K$ and $\bar K$ are contractions in the chosen norm, then
\[
\norm{CK^n-\bar K^nC}\le n\norm{\Delta}.
\]
\end{theorem}

\begin{proof}
The identity follows by telescoping:
\[
\bar K^{n-1-j}CK^{j+1}-\bar K^{n-j}CK^j
=\bar K^{n-1-j}(CK-\bar KC)K^j.
\]
Summing from $j=0$ to $n-1$ leaves $CK^n-\bar K^nC$. The norm bound follows termwise.
\end{proof}

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=0.8195\textwidth]{04_markov_lumping.pdf}
\caption{Exact lumping agrees at every horizon. A small generator-level or one-step defect creates a controlled coarse discrepancy.}
\label{w08:core:fig:lumping}
\end{figure}

\FloatBarrier
\section{Conditional expectation as a stochastic projector}\label{w08:core:section:06}
\begin{readerroadmap}
Conditional expectation is a projector in a weighted Hilbert space. Nested partitions therefore split information into orthogonal increments. Keep the underlying measure fixed while reading the projector identities. A change of measure is a different operation.
\end{readerroadmap}

Let $\Omega=\{1,\ldots,n\}$ carry strictly positive probabilities $\pi_i$, and let $\mathcal Q=\{B_1,\ldots,B_m\}$ be a partition. Define
\[
(P_{\mathcal Q}f)_i
=
\frac{\sum_{j\in B(i)}\pi_jf_j}{\sum_{j\in B(i)}\pi_j},
\]
where $B(i)$ is the block containing $i$.

\begin{theorem}[Finite conditional-expectation projector]\label{w08:core:record:014}
With the weighted inner product
\[
\langle f,g\rangle_\pi=\sum_i\pi_if_i\overline{g_i},
\]
the operator $P_{\mathcal Q}$ satisfies
\[
P_{\mathcal Q}^2=P_{\mathcal Q},
\qquad
\langle P_{\mathcal Q}f,g\rangle_\pi
=
\langle f,P_{\mathcal Q}g\rangle_\pi.
\]
Its range is the space of functions constant on each partition block.
\end{theorem}

\begin{proof}
After one application, the result is constant on every block, so applying the same block average again changes nothing. Weighted self-adjointness follows by expanding both inner products block by block; both equal
\[
\sum_{B\in\mathcal Q}
\frac{1}{\pi(B)}
\left(\sum_{i\in B}\pi_i f_i\right)
\overline{\left(\sum_{j\in B}\pi_j g_j\right)}.
\]
\end{proof}

\begin{theorem}[Tower law and martingale packets]\label{w08:core:record:015}
If $\mathcal Q_c$ is coarser than $\mathcal Q_f$, then
\[
\boxed{
P_cP_f=P_fP_c=P_c.
}
\]
For a nested tower $P_0\le P_1\le\cdots\le P_r$, define
\[
D_0=P_0,
\qquad
D_j=P_j-P_{j-1}.
\]
Then
\[
D_iD_j=\delta_{ij}D_j,
\qquad
P_r=\sum_{j=0}^rD_j.
\]
\end{theorem}

\begin{proof}
A coarse-block average of a fine-block average is the coarse-block average, and a fine-block average of a coarse-constant function leaves it unchanged. The difference identities follow from $P_iP_j=P_{\min(i,j)}$.
\end{proof}

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=0.7982\textwidth]{08_hermite_packets.pdf}
\caption{We multiply the first five Hermite eigenfunctions of the Ornstein--Uhlenbeck semigroup by $e^{-x^2/4}$, normalize each to unit peak magnitude on the plotting grid, and translate the $n$th curve upward by $1.6n$. The accompanying quadrature checks orthogonality of the polynomials for the Gaussian measure.}
\label{w08:core:fig:hermite}
\end{figure}

\begin{classical}[Gaussian chaos realization]\label{w08:core:record:016}
For the standard Gaussian measure, the normalized probabilists' Hermite polynomials form orthonormal chaos packets. The Ornstein--Uhlenbeck semigroup acts diagonally:
\[
T_tH_n=e^{-nt}H_n.
\]
Thus conditional expectation, martingale differences, and Gaussian chaos are all projector realizations of stochastic refinement.
\end{classical}

\FloatBarrier
\section{Bayesian conditioning as a normalized nonlinear operator}\label{w08:core:section:07}

Let $p=(p_i)$ be a probability vector and let $\lambda=(\lambda_i)$ be a nonnegative likelihood with positive evidence
\[
Z_\lambda(p)=\sum_i\lambda_ip_i.
\]
Define
\[
\boxed{
\cB_\lambda(p)
=
\frac{\lambda\odot p}{Z_\lambda(p)}.
}
\]
This map is nonlinear solely because of its scalar reconstruction factor.

\begin{theorem}[Independent-likelihood composition]\label{w08:core:record:017}
For nonnegative likelihoods $\lambda$ and $\mu$, assume $Z_\lambda(p)>0$ and $Z_{\lambda\odot\mu}(p)>0$. Equivalently, both successive updates have positive evidence. Then
\[
\boxed{
\cB_\mu(\cB_\lambda(p))
=
\cB_{\lambda\odot\mu}(p).
}
\]
\end{theorem}

\begin{proof}
The first normalization appears in both numerator and denominator of the second update and cancels:
\[
\frac{\mu_i(\lambda_ip_i/Z_\lambda)}{\sum_j\mu_j\lambda_jp_j/Z_\lambda}
=
\frac{\mu_i\lambda_ip_i}{\sum_j\mu_j\lambda_jp_j}.
\]
\end{proof}

\subsection{Packet evidence and reconstruction}

Let the state indices be partitioned into packets $I_\alpha$. Define
\[
Z_\alpha=\sum_{i\in I_\alpha}\lambda_ip_i,
\qquad
m_\alpha=\frac{Z_\alpha}{\sum_\beta Z_\beta},
\qquad
q_{\alpha,i}=\begin{cases}
\lambda_ip_i/Z_\alpha,&Z_\alpha>0,\ i\in I_\alpha,\\
0,&\text{otherwise}.
\end{cases}
\]

\begin{theorem}[Bayesian packet reconstruction]\label{w08:core:record:018}
\[
\boxed{
\cB_\lambda(p)
=
\sum_\alpha m_\alpha q_\alpha.
}
\]
Only packets with positive evidence carry a conditional probability vector. A zero-evidence packet has zero posterior mass and contributes the zero vector. The nonlinear coupling between packets occurs only through the total evidence used to normalize the packet evidences.
\end{theorem}

\begin{proof}
If $Z_\alpha=0$, nonnegativity implies $\lambda_i p_i=0$ for every $i\in I_\alpha$, so the reconstruction identity holds with both sides zero. For $Z_\alpha>0$ and $i\in I_\alpha$,
\[
m_\alpha q_{\alpha,i}
=
\frac{Z_\alpha}{Z}\frac{\lambda_ip_i}{Z_\alpha}
=
\frac{\lambda_ip_i}{Z}.
\]
The packet supports are disjoint, so summing reconstructs the full posterior.
\end{proof}

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=0.8496\textwidth]{05_bayesian_packet_update.pdf}
\caption{A finite prior and posterior split into two state packets. Evidence changes both the local packet shape and the global packet mass.}
\label{w08:core:fig:bayes-packet}
\end{figure}

\begin{theorem}[Likelihood perturbation bound]\label{w08:core:record:019}
Let $p$ be fixed and let $\lambda,\mu\ge0$ have positive evidences $Z_\lambda,Z_\mu$. Then
\[
\boxed{
\norm{\cB_\lambda(p)-\cB_\mu(p)}_1
\le
\frac{2\sum_i|\lambda_i-\mu_i|p_i}{\min(Z_\lambda,Z_\mu)}.
}
\]
\end{theorem}

\begin{proof}
Add and subtract $\mu\odot p/Z_\lambda$ and use the triangle inequality:
\[
\norm{\frac{\lambda\odot p}{Z_\lambda}-\frac{\mu\odot p}{Z_\mu}}_1
\le
\frac{\norm{(\lambda-\mu)\odot p}_1}{Z_\lambda}
+
\norm{\mu\odot p}_1\left|\frac1{Z_\lambda}-\frac1{Z_\mu}\right|.
\]
The second term equals $|Z_\lambda-Z_\mu|/Z_\lambda$ and is bounded by the same weighted $L^1$ difference divided by $Z_\lambda$. Interchanging $\lambda$ and $\mu$ gives the minimum-evidence form.
\end{proof}

\FloatBarrier
\section{Exact Bayesian refinement and information-loss packets}\label{w08:core:section:08}
\begin{interpretation}
The all-prior criterion here tests coarse posterior masses for every prior and assumes at least two coarse blocks. Part II uses a stronger convention that also preserves each conditional distribution inside a block. These are different contracts, so the one-block boundary must be read with its own definition.
\end{interpretation}
\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=0.8496\textwidth]{monograph_figures/exact_bayesian_coarsening.pdf}
\caption{Two rational priors with the same two coarse masses. A blockwise constant likelihood gives the same coarse update, while a likelihood varying within a block separates the posteriors. The exact fractions are calculated before plotting.}\label{w08:monograph:fig:exact_bayesian_coarsening}
\end{figure}

Let the fine state set $I$ be partitioned into nonempty coarse packets $I_a$, $a\in A$.  The coarsening map on probability vectors is
\[
(C_\pi p)_a=P_a=\sum_{i\in I_a}p_i.
\]
For a fine likelihood $\lambda=(\lambda_i)_{i\in I}$ and a prior $p$, define the effective coarse likelihood
\[
r_a(p)
=
\frac{\sum_{i\in I_a}\lambda_i p_i}{P_a}
\qquad(P_a>0).
\]
Its value on a zero-mass packet is irrelevant and may be set to zero.

\begin{theorem}[Exact effective-likelihood factorization]\label{w08:core:record:020}
Whenever the fine evidence is positive,
\[
\boxed{
C_\pi\cB_\lambda(p)
=
\cB_{r(p)}(C_\pi p).}
\]
Thus the only fine information needed for the coarse posterior, beyond the coarse prior masses, is the vector of conditional packet evidences $r(p)$.
\end{theorem}

\begin{proof}
For $P=C_\pi p$ and $Z=\sum_i\lambda_ip_i=\sum_aP_ar_a(p)$,
\[
\bigl(C_\pi\cB_\lambda(p)\bigr)_a
=
\frac{\sum_{i\in I_a}\lambda_ip_i}{Z}
=
\frac{P_ar_a(p)}{\sum_bP_br_b(p)}
=
\bigl(\cB_{r(p)}(P)\bigr)_a.
\]
\end{proof}

The next result gives the exact necessary and sufficient condition for a coarse likelihood to work for every prior.

\begin{theorem}[Bayesian refinement criterion]\label{w08:core:record:021}
Assume that the partition contains at least two coarse packets and that the fine and coarse likelihoods are strictly positive.  The identity
\[
\boxed{
C_\pi\cB_\lambda(p)
=
\cB_{\bar\lambda}(C_\pi p)}
\]
holds for every fine prior $p$ if and only if there exists one scalar $c>0$ such that
\[
\boxed{
\lambda_i=c\,\bar\lambda_a
\qquad(i\in I_a).}
\]
Equivalently, the likelihood is constant on each coarse packet, with the coarse values determined up to the globally invisible Bayesian scaling $c$.
\end{theorem}

\begin{proof}
If $\lambda_i=c\bar\lambda_a$ on $I_a$, then $P_a r_a(p)=c\bar\lambda_aP_a$ for every prior, including zero-mass packets, and the preceding theorem gives the desired identity because Bayesian normalization removes the common scalar $c$.

Conversely, fix two fine states $i,i'\in I_a$ and one state $j\in I_b$ in another coarse packet.  Vary the distribution of a fixed coarse mass inside $I_a$ between $i$ and $i'$ while leaving every coarse packet mass unchanged.  The right side depends only on those coarse masses and is therefore unchanged.  The left-side posterior mass of packet $a$ depends on the conditional average of $\lambda_i$ and $\lambda_{i'}$.  It can be independent of that variation only if $\lambda_i=\lambda_{i'}$.  Hence $\lambda$ is constant on every packet; write the value on $I_a$ as $\lambda_a$.

Now use priors supported on one state of packet $a$ and one state of packet $b$.  Equality of the two coarse posterior odds gives
\[
\frac{\lambda_a}{\lambda_b}
=
\frac{\bar\lambda_a}{\bar\lambda_b}.
\]
This holds for every pair of coarse packets, so $\lambda_a=c\bar\lambda_a$ for one common $c>0$.
\end{proof}

\begin{remark}[The one-packet boundary]\label{w08:core:record:022}
If the coarse partition has only one packet, every posterior coarsens to the scalar $1$, so commutation is automatic and no within-packet likelihood information can be identified.  The nontrivial criterion begins with at least two coarse packets.
\end{remark}

When sufficiency fails, the defect still has an exact finite factorization.  Fix a declared coarse likelihood $\bar\lambda$, put
\[
P=C_\pi p,
\qquad
\delta(p)=r(p)-\bar\lambda,
\qquad
\bar b=\cB_{\bar\lambda}(P),
\qquad
Z_r=\langle r(p),P\rangle.
\]

\begin{theorem}[Bayesian information-loss packet]\label{w08:core:record:023}
Assume nonnegative fine and declared coarse likelihoods, with both $Z_r>0$ and $Z_{\bar\lambda}>0$. The coarsening defect is
\[
\boxed{
C_\pi\cB_\lambda(p)
-
\cB_{\bar\lambda}(P)
=
\frac{1}{Z_r}
\left(\diag(P)-\bar bP^{\mathsf T}\right)
\delta(p).}
\]
The factor matrix annihilates $\bar\lambda$.  This records the common-scale null direction at the declared coarse likelihood; the full exact defect remains homogeneous under simultaneous likelihood rescaling because the numerator and evidence denominator scale together.  Moreover,
\[
\boxed{
\left\|C_\pi\cB_\lambda(p)-\cB_{\bar\lambda}(P)\right\|_1
\le
\frac{2\sum_aP_a|\delta_a(p)|}
{\min\{Z_r,Z_{\bar\lambda}\}}}
\]
and
\[
\sum_aP_a|\delta_a(p)|
\le
\sum_i p_i\left|\lambda_i-\bar\lambda_{\pi(i)}\right|.
\]
\end{theorem}

\begin{proof}
The effective-likelihood theorem reduces the defect to
\[
\cB_{\bar\lambda+\delta}(P)-\cB_{\bar\lambda}(P).
\]
Since $Z_r=Z_{\bar\lambda}+P^{\mathsf T}\delta$, direct subtraction gives
\[
\frac{1}{Z_r}
\left(\diag(P)-\bar bP^{\mathsf T}\right)\delta.
\]
Also,
\[
\left(\diag(P)-\bar bP^{\mathsf T}\right)\bar\lambda
=P\odot\bar\lambda-\bar bZ_{\bar\lambda}=0.
\]
The first norm bound is the likelihood perturbation theorem applied on the coarse simplex. For a zero-mass packet, both sides of the following estimate vanish. For $P_a>0$,
\[
P_a|\delta_a|
=
P_a\left|\sum_{i\in I_a}\frac{p_i}{P_a}
(\lambda_i-\bar\lambda_a)\right|
\le
\sum_{i\in I_a}p_i|\lambda_i-\bar\lambda_a|,
\]
and summing over $a$ proves the second inequality.
\end{proof}

\begin{corollary}[Nested Bayesian packet tower]\label{w08:core:record:024}
Consider a nested finite packet tower with strictly positive likelihoods at every level. At each adjacent coarsening with at least two coarse packets, commutation for every prior is equivalent to the fine likelihood being blockwise proportional to the declared coarse likelihood, with one common positive proportionality factor. An adjacent coarsening to a single packet commutes automatically and imposes no such condition. Under these conditions, all composite coarsening squares commute.
\end{corollary}

\begin{proof}
At each adjacent coarsening with at least two coarse packets, apply the refinement criterion. For a single coarse packet, both normalized posteriors equal 1. Composition of these commuting squares gives the full tower statement.
\end{proof}

\begin{corollary}[Canonical coarsest likelihood-resolving partition]\label{w08:core:record:025}
For a finite family of likelihoods $\{\lambda^{(y)}\}_{y\in Y}$, define
\[
i\sim j
\quad\Longleftrightarrow\quad
\lambda_i^{(y)}=\lambda_j^{(y)}
\text{ for every }y\in Y.
\]
The equivalence classes form the unique coarsest likelihood-resolving partition: every likelihood is constant on each packet. Every update therefore closes on this partition whenever its evidence is positive. If all likelihoods are strictly positive and there are at least two profile classes, this is also the unique coarsest nontrivial partition on which every update closes for every prior. The one-packet partition always closes, independently of the profiles, and is excluded from this last assertion.
\end{corollary}

\begin{proof}
Equality of likelihood profiles is an equivalence relation. Its classes are likelihood-resolving by definition, and every likelihood-resolving partition refines them. Exact closure follows by summing the weighted masses in each fiber, including zero-mass fibers. Under strict positivity, the refinement criterion implies that every nontrivial all-prior closed partition is likelihood-resolving. When every profile is identical, all partitions close; there need not be a unique coarsest nontrivial partition.
\end{proof}

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=0.7907\textwidth]{17_bayesian_refinement_square.pdf}
\caption{For strictly positive likelihoods and at least two coarse packets, the Bayesian refinement square commutes for every prior exactly when the likelihood is constant on each coarsening fiber, up to one global scale.}
\label{w08:core:fig:bayes-refinement}
\end{figure}

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=0.8202\textwidth]{18_bayesian_information_loss.pdf}
\caption{For $P=(7/20,13/20)$ we vary the conditional effective likelihood by setting $r(t)=\bar\lambda+t(3/20,-3/26)$. The solid curve gives the $L^1$ coarsening defect $D(t)$, and the dashed curve gives the bound $B(t)$ obtained from $\delta(t)=r(t)-\bar\lambda$.}
\label{w08:core:fig:bayes-loss}
\end{figure}

\begin{certificate}[Bayesian refinement]\label{w08:core:record:026}
For the finite test partition $\{0,1\}\sqcup\{2,3\}$, a blockwise-constant likelihood gave commutation residual $1.11\times10^{-16}$.  A nonconstant likelihood produced an exact defect-factorization residual $7.29\times10^{-17}$.  Its measured $L^1$ defect was $4.8787\times10^{-2}$, below the certified bound $1.1016\times10^{-1}$.  Two priors with identical coarse masses but different hidden within-packet shapes produced coarse posteriors differing by $1.2400\times10^{-1}$, which is a direct necessity witness.
\end{certificate}

\begin{boundary}[Finite exact theorem]\label{w08:core:record:027}
The conjectured Bayesian refinement law is therefore resolved for finite packet systems and arbitrary priors.  Infinite-dimensional disintegration, posterior consistency, and stability of data-dependent partitions require their own measure-theoretic and asymptotic hypotheses.
\end{boundary}

\FloatBarrier
\section{Bayesian flows, conjugacy, and hidden states}\label{w08:core:section:09}

Fix a score vector $g$. The likelihood flow is
\[
\lambda_i(t)=e^{tg_i},
\]
and the Bayesian flow is
\[
\Phi_t(p)_i
=
\frac{e^{tg_i}p_i}{\sum_je^{tg_j}p_j}.
\]

\begin{theorem}[Bayesian nonlinear semigroup]\label{w08:core:record:028}
\[
\boxed{
\Phi_{s+t}=\Phi_s\circ\Phi_t.
}
\]
Its generator is the centered multiplicative field
\[
\boxed{
\frac{d}{dt}p_i(t)
=
\bigl(g_i-\langle g,p(t)\rangle\bigr)p_i(t).
}
\]
\end{theorem}

\begin{proof}
The semigroup law is the likelihood-composition theorem with $e^{sg}e^{tg}=e^{(s+t)g}$. Differentiating the normalized exponential formula gives
\[
\dot p_i=g_ip_i-p_i\frac{\sum_jg_je^{tg_j}p_j(0)}{\sum_je^{tg_j}p_j(0)}.
\]
The quotient is $\langle g,p(t)\rangle$.
\end{proof}

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=0.7757\textwidth]{07_bayesian_flow.pdf}
\caption{Continuous likelihood accumulation produces a nonlinear semigroup on the probability simplex.}
\label{w08:core:fig:bayesian-flow}
\end{figure}

\begin{example}[Beta--Binomial conjugate packet]\label{w08:core:record:029}
A $\operatorname{Beta}(a,b)$ prior and $s$ successes in $n$ trials produce
\[
\operatorname{Beta}(a+s,b+n-s).
\]
The prior exponents are additive packets: the likelihood increments them by $(s,n-s)$. In the numerical example,
\[
(a,b)=(2,3),\quad (s,n)=(7,10),
\]
so the posterior is $\operatorname{Beta}(9,6)$ with mean $0.6$.
\end{example}

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=0.8123\textwidth]{06_beta_binomial_conjugacy.pdf}
\caption{A conjugate Bayesian update viewed as exact transfer of exponent packets.}
\label{w08:core:fig:beta-conjugacy}
\end{figure}

\subsection{Hidden Markov filtering}

Let $K$ be column stochastic and let $\lambda^{(r)}$ be the likelihood associated with the $r$th observation. The filter recursion is
\[
\widehat p_r=Kp_{r-1},
\qquad
p_r=\cB_{\lambda^{(r)}}(\widehat p_r).
\]

\begin{proposition}[Prediction-update reconstruction]\label{w08:core:record:030}
Every hidden Markov filtering step is the composition of a linear Markov transfer and a normalized nonlinear likelihood transfer. Assume a probability initial vector, a column-stochastic transition matrix, and nonnegative likelihoods with positive evidence at every step. Then every $p_r$ is a probability vector.
\end{proposition}

\begin{proof}
Column stochasticity gives $\widehat p_r\ge0$ and $\bm1^T\widehat p_r=1$. Bayesian normalization then gives $p_r\ge0$ and $\bm1^Tp_r=1$.
\end{proof}

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=0.7274\textwidth]{15_hidden_markov_filter.pdf}
\caption{A hidden Markov filter alternates a linear prediction semigroup with nonlinear Bayesian normalization.}
\label{w08:core:fig:hmm}
\end{figure}

\FloatBarrier
\section{Fractional powers as spectral packet transfer}\label{w08:core:section:10}
\begin{readerroadmap}
First identify the positive operator and its spectral packets. Then distinguish an exact spectral identity from a bound for a refinement mismatch. The gap-free certificate and the common-gap estimate have different hypotheses and different strengths.
\end{readerroadmap}

Let $L=L^*\ge0$ on a finite-dimensional Hilbert space. Its spectral resolution is
\[
L=\sum_j\lambda_jP_j.
\]
For $\alpha>0$, define
\[
\boxed{L^\alpha=\sum_j\lambda_j^\alpha P_j.}
\]
The associated fractional semigroup is
\[
T_\alpha(t)=e^{-tL^\alpha}
=\sum_je^{-t\lambda_j^\alpha}P_j.
\]

\begin{theorem}[Fractional packet calculus]\label{w08:core:record:031}
For $\alpha,\beta>0$,
\[
L^\alpha L^\beta=L^{\alpha+\beta},
\]
and for $s,t\ge0$,
\[
\boxed{T_\alpha(s)T_\alpha(t)=T_\alpha(s+t).}
\]
Every spectral packet $P_j$ reduces $L^\alpha$ and $T_\alpha(t)$.
\end{theorem}

\begin{proof}
All statements hold coefficientwise on the mutually orthogonal spectral projectors. For example,
\[
L^\alpha L^\beta
=\sum_{j,k}\lambda_j^\alpha\lambda_k^\beta P_jP_k
=\sum_j\lambda_j^{\alpha+\beta}P_j.
\]
\end{proof}

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=0.7893\textwidth]{09_fractional_semigroup.pdf}
\caption{Different spectral exponents produce different transfer profiles from the same point seed.}
\label{w08:core:fig:fractional}
\end{figure}

\subsection{Square-root subordination}

\begin{theorem}[Poisson subordination]\label{w08:core:record:032}
For $t>0$ and $L\ge0$,
\[
\boxed{
e^{-t\sqrt L}
=
\frac{t}{2\sqrt\pi}
\int_0^\infty
s^{-3/2}e^{-t^2/(4s)}e^{-sL}\,ds.
}
\]
The integral converges in operator norm in finite dimension.
\end{theorem}

\begin{proof}
By the spectral theorem it suffices to prove the scalar identity
\[
e^{-t\sqrt\lambda}
=
\frac{t}{2\sqrt\pi}
\int_0^\infty
s^{-3/2}e^{-t^2/(4s)-\lambda s}\,ds
\]
for $\lambda\ge0$. This is the classical Gaussian integral after the substitution $u=t/(2\sqrt s)$. Applying the identity to every eigenvalue and recombining the spectral projectors proves the operator formula.
\end{proof}

\subsection{Fractional naturality under a bounded refinement defect}

Let $A\ge0$ act on a fine Hilbert space, let $B\ge0$ act on a coarse Hilbert space, and let $C$ be a bounded coarsening map.  Set
\[
D=CA-BC,
\qquad
D_\alpha=CA^\alpha-B^\alpha C,
\qquad 0<\alpha<1.
\]

\begin{theorem}[Fractional intertwining theorem]\label{w08:core:record:033}\label{w08:core:thm:fractional-naturality}
For bounded nonnegative self-adjoint $A$ and $B$,
\[
\boxed{
D_\alpha
=
\frac{\sin(\pi\alpha)}{\pi}
\int_0^\infty
 t^\alpha(tI+B)^{-1}D(tI+A)^{-1}\,dt.
}
\]
The improper integral converges in operator norm.  Moreover,
\[
\boxed{
\norm{D_\alpha}
\le
K_\alpha\norm{C}^{1-\alpha}\norm{D}^{\alpha},
\qquad
K_\alpha=
\frac{2^{1-\alpha}\sin(\pi\alpha)}
{\pi\alpha(1-\alpha)}.
}
\]
If $A,B\ge mI$ for some $m>0$, then the stronger linear estimate holds:
\[
\boxed{
\norm{D_\alpha}
\le
\alpha m^{\alpha-1}\norm{D}.
}
\]
In particular, exact generator intertwining $CA=BC$ implies exact fractional intertwining $CA^\alpha=B^\alpha C$.
\end{theorem}

\begin{proof}
For $0<\alpha<1$, the Balakrishnan formula gives
\[
A^\alpha
=
\frac{\sin(\pi\alpha)}{\pi}
\int_0^\infty t^{\alpha-1}A(tI+A)^{-1}\,dt,
\]
and likewise for $B$.  Using
\[
A(tI+A)^{-1}=I-t(tI+A)^{-1}
\]
and the rectangular resolvent identity
\[
(tI+B)^{-1}C-C(tI+A)^{-1}
=
(tI+B)^{-1}(CA-BC)(tI+A)^{-1},
\]
the difference of the two Balakrishnan integrals becomes the displayed resolvent-defect formula.

For small $t$,
\[
\norm{CA(tI+A)^{-1}-B(tI+B)^{-1}C}
\le 2\norm C,
\]
because the two positive resolvent factors are contractions.  For large $t$, the resolvent identity gives the bound $\norm D/t$.  Splitting the integral at
\[
r=\frac{\norm D}{2\norm C}
\]
when $C$ and $D$ are nonzero yields
\[
\begin{aligned}
\norm{D_\alpha}
&\le
\frac{\sin(\pi\alpha)}{\pi}
\left(
2\norm C\int_0^r t^{\alpha-1}\,dt
+
\norm D\int_r^\infty t^{\alpha-2}\,dt
\right)\\
&=
K_\alpha\norm C^{1-\alpha}\norm D^\alpha.
\end{aligned}
\]
The zero cases are immediate.

If $A,B\ge mI$, then both resolvents have norm at most $(t+m)^{-1}$, so
\[
\norm{D_\alpha}
\le
\frac{\sin(\pi\alpha)}{\pi}\norm D
\int_0^\infty\frac{t^\alpha}{(t+m)^2}\,dt.
\]
After $t=mu$, the beta integral equals
\[
m^{\alpha-1}\frac{\alpha\pi}{\sin(\pi\alpha)},
\]
which gives the linear estimate.
\end{proof}

\begin{corollary}[Fractional semigroup refinement]\label{w08:core:record:034}\label{w08:core:cor:fractional-semigroup-refinement}
For $s\ge0$,
\[
\boxed{
Ce^{-sA^\alpha}-e^{-sB^\alpha}C
=
-\int_0^s
 e^{-(s-r)B^\alpha}D_\alpha e^{-rA^\alpha}\,dr.
}
\]
Hence
\[
\norm{Ce^{-sA^\alpha}-e^{-sB^\alpha}C}
\le s\norm{D_\alpha}.
\]
Under the common gap $A,B\ge mI$,
\[
\boxed{
\norm{Ce^{-sA^\alpha}-e^{-sB^\alpha}C}
\le
s e^{-sm^\alpha}\alpha m^{\alpha-1}\norm D.
}
\]
\end{corollary}

\begin{proof}
Differentiate
\[
r\longmapsto e^{-(s-r)B^\alpha}Ce^{-rA^\alpha}
\]
and integrate from $0$ to $s$.  Positive fractional semigroups are contractions; under the gap, the product of their two norm bounds is $e^{-sm^\alpha}$.
\end{proof}

\begin{corollary}[Fractional refinement towers]\label{w08:core:record:035}
Let $D_\ell=C_\ell A_{\ell+1}-A_\ell C_\ell$ in a bounded nonnegative self-adjoint tower, with $\sup_\ell\norm{C_\ell}\le M$.  If
\[
\sum_\ell\norm{D_\ell}^{\alpha}<\infty,
\]
then the fractional defects
\[
C_\ell A_{\ell+1}^{\alpha}-A_\ell^{\alpha}C_\ell
\]
have summable operator norms. If the tower has a uniform gap $m>0$, it is enough that $\sum_\ell\norm{D_\ell}<\infty$. On every bounded time interval, the series of corresponding fractional-semigroup defect norms converges uniformly. The maps may have different domain and codomain spaces; no operator sum across unrelated spaces is asserted.
\end{corollary}

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=0.8475\textwidth]{19_fractional_naturality.pdf}
\caption{On the left, we compare the defect for fractional powers with the H\"older bound and the bound under a spectral gap. On the right, we compare the semigroup defect with the Duhamel bound at $\alpha=0.58$.}
\label{w08:core:fig:fractional-naturality}
\end{figure}

\begin{boundary}[Unbounded and nonnormal generators]\label{w08:core:record:036}
The theorem resolves fractional naturality for bounded nonnegative self-adjoint refinement systems and gives the exact estimate needed for finite discretization towers.  For unbounded positive generators, the same resolvent argument requires a declared common-domain condition and a bounded extension of $CA-BC$.  Sectorial or nonnormal generators require their own contour calculus and resolvent bounds.  Those domain questions are not inferred from the finite certificates.
\end{boundary}

\begin{boundary}[Non-self-adjoint fractional powers]\label{w08:core:record:037}
The spectral definition above is complete for finite self-adjoint positive operators. Sectorial and nonnormal operators require a resolvent or contour functional calculus; the same packet language can be used only after those analytic hypotheses are established.
\end{boundary}

\FloatBarrier
\section{Green operators and the Poisson seed}\label{w08:core:section:11}

On the interval $(0,1)$ with Dirichlet boundary conditions, the Green kernel for $-u''=f$ is
\[
\boxed{G(x,y)=\min(x,y)-xy.}
\]
Thus the point source $\delta_y$ generates the solution kernel, and a general source is reconstructed by
\[
u(x)=\int_0^1G(x,y)f(y)\,dy.
\]

For $n$ interior points with spacing $h=1/(n+1)$, define
\[
L_h=\frac1{h^2}
\begin{pmatrix}
2&-1&&\\
-1&2&\ddots&\\
&\ddots&\ddots&-1\\
&&-1&2
\end{pmatrix}.
\]

\begin{theorem}[Exact discrete Green reconstruction at grid nodes]\label{w08:core:record:038}
Let $x_i=ih$. Then
\[
\boxed{
\frac1h(L_h^{-1})_{ij}
=G(x_i,x_j).
}
\]
Thus the scaled discrete inverse reproduces the continuum Dirichlet Green kernel exactly at the grid nodes.
\end{theorem}

\begin{proof}
The inverse of the unscaled tridiagonal matrix has entries
\[
\frac{\min(i,j)(n+1-\max(i,j))}{n+1}.
\]
Multiplying by $h^2$ and then dividing by $h$ gives
\[
h\min(i,j)\left(1-\frac{\max(i,j)}{n+1}\right)
=\min(x_i,x_j)-x_ix_j.
\]
\end{proof}

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=0.8006\textwidth]{10_poisson_green_kernel.pdf}
\caption{A section of the continuum Green kernel and the scaled discrete inverse. They agree at the grid nodes.}
\label{w08:core:fig:green}
\end{figure}

\subsection{Low-mode convergence}

The $k$th discrete eigenvalue is
\[
\lambda_{k,h}=\frac4{h^2}\sin^2\left(\frac{k\pi h}{2}\right),
\]
whereas the continuum eigenvalue is $(k\pi)^2$.

\begin{theorem}[Second-order low-mode convergence]\label{w08:core:record:039}
For fixed $k$,
\[
\lambda_{k,h}=(k\pi)^2+O(h^2).
\]
More precisely, for sufficiently small $h$,
\[
0\le (k\pi)^2-\lambda_{k,h}
\le \frac{(k\pi)^4}{12}h^2.
\]
\end{theorem}

\begin{proof}
For $x\ge0$, $0\le x^2-\sin^2x\le x^4/3$. Set $x=k\pi h/2$ and multiply by $4/h^2$.
\end{proof}

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=0.8287\textwidth]{11_pde_refinement_convergence.pdf}
\caption{The first finite-difference eigenvalue converges with observed order approximately two.}
\label{w08:core:fig:pde-convergence}
\end{figure}

\FloatBarrier
\section{Finite-state Feynman--Kac transfer}\label{w08:core:section:12}

Let $K$ be a column-stochastic matrix, let $V$ be a potential on the states, and let $f$ be terminal data. Define
\[
M_V=\diag(e^{-V})K^T.
\]
The backward Feynman--Kac value after $n$ steps is
\[
u_n=M_V^nf.
\]

\begin{theorem}[Discrete Feynman--Kac path formula]\label{w08:core:record:040}
For an initial state $i$,
\[
\boxed{
(u_n)_i
=
\Exp_i\left[
\exp\left(-\sum_{r=0}^{n-1}V(X_r)\right)f(X_n)
\right].
}
\]
\end{theorem}

\begin{proof}
For $n=1$,
\[
(M_Vf)_i=e^{-V(i)}\sum_jK_{j i}f_j,
\]
which is the stated expectation. Iterating and expanding the matrix product sums over every path $(i=i_0,i_1,\ldots,i_n)$ with probability $\prod_rK_{i_{r+1},i_r}$ and weight $\prod_re^{-V(i_r)}$.
\end{proof}

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=0.7865\textwidth]{12_feynman_kac_transfer.pdf}
\caption{Potential-weighted transfer values computed by the finite Feynman--Kac operator. Exhaustive path enumeration agrees with the matrix formula in the supplied tests.}
\label{w08:core:fig:feynman-kac}
\end{figure}

\FloatBarrier
\section{Exact elimination of latent packets}\label{w08:core:section:13}
\begin{keyidea}
Elimination removes hidden coordinates from the displayed state, but their future influence survives. The resolvent stores that influence as a self energy. The time description stores it as a memory kernel. Both descriptions refer to the same declared block system.
\end{keyidea}

Let $X=P X\oplus Q X$ and write
\[
A=
\begin{pmatrix}
A_{PP}&A_{PQ}\\
A_{QP}&A_{QQ}
\end{pmatrix}.
\]

\begin{theorem}[Schur--Feshbach projected resolvent]\label{w08:core:record:041}
Assume both $zI-A$ and $zI-A_{QQ}$ are invertible. Define
\[
\boxed{
F_P(z)
=zI-A_{PP}-A_{PQ}(zI-A_{QQ})^{-1}A_{QP}.
}
\]
Then
\[
\boxed{
\left.P(zI-A)^{-1}\right|_{\Ran P}=F_P(z)^{-1}.
}
\]
\end{theorem}

\begin{proof}
Solve the hidden block equation
\[
(zI-A_{QQ})x_Q=A_{QP}x_P+y_Q
\]
for $x_Q$ and substitute it into the retained equation. The resulting retained coefficient is $F_P(z)$. Invertibility of the full operator and of the hidden block implies invertibility of this Schur complement. Setting $y_Q=0$ gives the stated identity as an operator on $\Ran P$. Equivalently, this is the block inverse formula.
\end{proof}

The self-energy
\[
\Sigma_P(z)=A_{PQ}(zI-A_{QQ})^{-1}A_{QP}
\]
contains the exact effect of the eliminated packets. A bare truncation $A_{PP}$ discards this term and is generally not exact.

\subsection{Time-domain memory}

For the homogeneous system $\dot x=Ax$, variation of constants gives
\[
x_Q(t)=e^{tA_{QQ}}x_Q(0)
+\int_0^te^{(t-r)A_{QQ}}A_{QP}x_P(r)\,dr.
\]
Substitution yields
\[
\dot x_P(t)
=A_{PP}x_P(t)+A_{PQ}e^{tA_{QQ}}x_Q(0)
+\int_0^t\cK(t-r)x_P(r)\,dr,
\]
where
\[
\boxed{
\cK(t)=A_{PQ}e^{tA_{QQ}}A_{QP}.
}
\]

\begin{theorem}[Memory/self-energy correspondence]\label{w08:core:record:042}
For finite complex block matrices, assume $\operatorname{Re}z>\operatorname{Re}\lambda$ for every $\lambda\in\sigma(A_{QQ})$. Then the following improper integral is absolutely convergent and
\[
\boxed{
\int_0^\infty e^{-zt}\cK(t)\,dt
=A_{PQ}(zI-A_{QQ})^{-1}A_{QP}
=\Sigma_P(z).
}
\]
\end{theorem}

\begin{proof}
Put $B=A_{QQ}$ and $T_z(t)=e^{-zt}e^{tB}=e^{t(B-zI)}$.
The generalized-eigenspace decomposition in finite dimensions writes $T_z$ as a
finite sum of constant matrix coefficients times $t^k e^{(\lambda-z)t}$.
This follows by expanding the nilpotent part on each generalized eigenspace;
equivalently, apply the decomposition to left multiplication by $B$ on the matrix
algebra and evaluate the exponential at $I$.
The strict spectral inequality makes every such term absolutely integrable on
$(0,\infty)$ and forces it to tend to zero. Hence $T_z$ is Bochner integrable
and $T_z(t)\to0$, including when $B$ is nonnormal.

Let $J=\int_0^\infty T_z(t)\,dt$. Integrating both derivative identities
$T_z'=(B-zI)T_z=T_z(B-zI)$ and using $T_z(0)=I$ gives
\[
(zI-B)J=J(zI-B)=I.
\]
Thus $J=(zI-B)^{-1}$. Continuous left and right multiplication carry the
Bochner integral through the two rectangular transfer blocks, yielding the claim.
\end{proof}

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=0.7823\textwidth]{13_latent_memory_kernel.pdf}
\caption{The norm of the exact memory kernel produced by eliminated packets.}
\label{w08:core:fig:memory}
\end{figure}

\FloatBarrier
\section{Survival and hazard semigroups}\label{w08:core:section:14}

Let $A$ be a finite subgenerator: its off-diagonal entries are nonnegative and its column sums are nonpositive. These sign conditions alone allow nonabsorbing states; eventual absorption is a separate hypothesis. Let $p_0$ be an initial transient-state distribution. Define
\[
p(t)=e^{tA}p_0,
\qquad
S(t)=\bm1^Tp(t).
\]
The exit-rate row vector is
\[
a^T=-\bm1^TA\ge0.
\]

\begin{theorem}[Semigroup survival identities]\label{w08:core:record:043}
For $t\ge0$, the finite-time exit density and, wherever $S(t)>0$, the hazard are
\[
\boxed{
f(t)=a^Te^{tA}p_0=-S'(t),
\qquad
h(t)=\frac{f(t)}{S(t)}.
}
\]
Consequently, $S$ is nonincreasing and
\[
S(t)=\exp\left(-\int_0^th(r)\,dr\right)
\]
whenever $S(t)>0$. The density may be defective: its total mass is $1-\lim_{t\to\infty}S(t)$. It is a probability density when absorption is eventual, so that this limit is zero.
\end{theorem}

\begin{proof}
Differentiate:
\[
S'(t)=\bm1^TAe^{tA}p_0=-a^Te^{tA}p_0.
\]
The hazard identity is the definition of conditional instantaneous exit rate. Integrating $(\log S)'=-h$ gives the final formula.
\end{proof}

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=0.7851\textwidth]{16_survival_hazard.pdf}
\caption{Survival and instantaneous hazard produced by one transient transfer semigroup.}
\label{w08:core:fig:survival}
\end{figure}

\FloatBarrier
\section{One common operator language}\label{w08:core:section:15}

The preceding constructions are not identical, but they use the same packet operations. The domain dictionary is summarized in \cref{w08:core:tab:dictionary}.

\begin{table}[htbp]
\centering
\small
\begin{tabularx}{\textwidth}{L{0.17\textwidth} L{0.19\textwidth} Y Y}
\toprule
Realization & Seed & Transfer & Packet/reconstruction law\\
\midrule
Markov & point mass $\delta_i$ & $K^n$ or $e^{tQ}$ & state lumping and $CK^n=\bar K^nC$\\
Conditional & random variable & $P_{\mathcal Q}$ & nested partitions and tower law\\
Bayesian & prior $p$ & $\cB_\lambda$ & packet evidences and normalized synthesis\\
Fractional & spectral source & $e^{-tL^\alpha}$ & spectral projectors $P_j$\\
PDE & source $f$ or $\delta_y$ & resolvent/Green operator & eigenmode or spatial packet synthesis\\
Feynman--Kac & terminal data $f$ & $(\diag(e^{-V})K^T)^n$ & weighted path reconstruction\\
Latent system & retained state & Feshbach/self-energy & hidden packets return as memory\\
Survival & initial transient law & $e^{tA}$ & sum over transient packets\\
\bottomrule
\end{tabularx}
\caption{The transfer-semigroup dictionary in the common operator language.}
\label{w08:core:tab:dictionary}
\end{table}

For clarity, the finite-dimensional holomorphic calculus used below has the
following canonical definition. For $A$ acting on $\mathbb C^d$, its generalized
eigenspaces $E_\mu=\ker(A-\mu I)^d$ form a direct-sum decomposition over the
eigenvalues. Define the unique linear operator $F(A)$ by
\[
\left.F(A)\right|_{E_\mu}
=\left.\sum_{k=0}^{d-1}\frac{F^{(k)}(\mu)}{k!}(A-\mu I)^k\right|_{E_\mu}.
\]
The formula is independent of a basis and of increasing the truncation index:
the extra nilpotent powers vanish. It depends only on the finite Taylor jets of
$F$ at the spectrum. If $F$ is holomorphic on an open neighborhood $U$ of the
spectrum, each eigenvalue admits a radius $r_\mu>0$ with
$\overline{D(\mu,r_\mu)}\subset U$, and Cauchy's formula gives
\[
\frac{F^{(k)}(\mu)}{k!}
=\frac{1}{2\pi i}\oint_{|z-\mu|=r_\mu}
  \frac{F(z)}{(z-\mu)^{k+1}}\,dz.
\]
Consequently the same canonical operator is obtained from any such local
Cauchy circles, even when $U$ is disconnected. This is the standard finite
Taylor-jet definition of the holomorphic matrix function.

\begin{theorem}[Naturality under exact intertwining]\label{w08:core:record:044}
For finite complex matrices, let $F$ be holomorphic on a neighborhood of the union of the spectra of $A_f$ and $A_c$. Real matrices are treated by complexification. If
\[
CA_f=A_cC,
\]
then
\[
\boxed{CF(A_f)=F(A_c)C.}
\]
In particular, exact generator refinement propagates simultaneously to semigroups, resolvents, integer powers, and analytic transfer functions.
\end{theorem}

\begin{proof}
The intertwining identity implies
$C(A_f-\mu I)^k=(A_c-\mu I)^kC$ for every $k\ge0$.
It therefore sends the generalized $\mu$-eigenspace of $A_f$ into that of $A_c$.
Use a common truncation index at least as large as both dimensions in the
canonical formula above. Multiplying its finite sum by $C$ now gives the desired
identity on every generalized eigenspace. The direct-sum decomposition gives
it on the full space. The argument covers nilpotent Jordan parts and uses only
local spectral Taylor jets; it does not require one Taylor series to converge
on both spectra. The zero-dimensional case is immediate.
\end{proof}

\begin{remark}[Where nonlinearity enters]\label{w08:core:record:045}
Bayesian conditioning does not fit the preceding linear functional calculus because normalization depends on the current state. It nevertheless obeys an exact composition law and has a closed packet reconstruction. Paper III supplies the general nonlinear coordinate theorem; the Bayesian map is a particularly transparent probabilistic realization.
\end{remark}

\FloatBarrier
\section{Finite lumping and implementation tests}\label{w08:core:section:16}

\phantomsection\label{w08:core:tab:numerics}
\KMevidence{Numerical comparison}
For exact lumping the intertwining identity gives zero error. At the
prescribed horizon the recorded CPU calculation returned a residual of
$2.220\times10^{-16}$. For the perturbed example the ten-step error
was $6.523\times10^{-3}$. We compare this value with the independently
derived linear bound of $2.000\times10^{-1}$. The supplement gives
the remaining residuals.

\begin{certificate}[Test suite]\label{w08:core:record:046}
The archived implementation passed all 54 finite tests.
The tests cover projector reconstruction, packet-block semigroup composition, exact and approximate Markov lumping, Bayesian composition and flow, the exact Bayesian refinement criterion, information-loss factorization, likelihood-profile partitions, conditional-expectation towers, Hermite orthogonality, fractional semigroups, square-root subordination, fractional intertwining and semigroup-defect bounds, discrete Green kernels, PDE convergence, Feynman--Kac enumeration, Schur--Feshbach elimination, memory kernels, refinement defects, hidden Markov filtering, and survival curves.
\end{certificate}

\FloatBarrier
\section{Remaining conjectural extensions}\label{w08:core:section:17}

The finite theory closes several operator identities but does not settle the corresponding universal continuum questions.

\begin{conjecture}[Transfer-semigroup realization]\label{w08:core:record:047}
Every sufficiently regular realization of the seed calculus whose transfer stage is local in time admits a closed generator on a completed state space, and the packet analysis maps form a compatible system for its semigroup or evolution family.
\end{conjecture}

\begin{conjecture}[Uniform refinement control]\label{w08:core:record:048}
For a nested family of physically or analytically meaningful discretizations, there exist norms and constants independent of resolution such that
\[
\norm{C_\ell e^{tA_{\ell+1}}-e^{tA_\ell}C_\ell}
\le
M\,t\,\norm{C_\ell A_{\ell+1}-A_\ell C_\ell}
\]
on every bounded time interval. Summable generator defects would then produce a coherent inverse-limit evolution.
\end{conjecture}

\begin{conjecture}[Latent-packet closure]\label{w08:core:record:049}
For a stable infinite packet system, exact elimination of unresolved packets produces a causal memory kernel whose Laplace transform is the limiting packet self-energy. A Markovian closure exists precisely when this self-energy is constant, or can be represented by finitely many additional state packets.
\end{conjecture}

\begin{boundary}[What remains outside Paper VI]\label{w08:core:record:050}
The following issues are not proved here:
\begin{enumerate}[leftmargin=2em]
\item existence and uniqueness for arbitrary stochastic differential equations;
\item posterior consistency or asymptotic normality in infinite statistical models;
\item domain invariance for unbounded fractional operators;
\item tightness and compactness required for stochastic continuum limits;
\item nonlinear PDE well-posedness beyond the stated finite and linear models;
\item an optimal packet choice for a general Markov, Bayesian, or PDE problem.
\end{enumerate}
These belong to later realization-specific work or to external analytic theory.
\end{boundary}

\FloatBarrier
\section{Computational implementation}\label{w08:core:section:18}

The accompanying Python package implements the formulas and finite models used in Part~I.
\begin{center}
\texttt{projector\_transfer\_semigroups}
\end{center}
We organize the computations in the same order as the results.
\[
\begin{array}{c|l}
\texttt{packets.py} & \text{projectors, blocks, reconstruction, block composition}\\
\texttt{semigroup.py} & \text{matrix semigroups, defects, Feshbach operators, memory}\\
\texttt{markov.py} & \text{random walks, exact lumping, survival}\\
\texttt{bayes.py} & \text{normalized updates, packet evidence, conjugacy, flows, HMM}\\
\texttt{conditional.py} & \text{conditional expectation and Gaussian chaos}\\
\texttt{fractional.py} & \text{spectral powers, subordination, and fractional refinement certificates}\\
\texttt{pde.py} & \text{Dirichlet Laplacians, Green kernels, eigenvalue error}\\
\texttt{feynman\_kac.py} & \text{weighted transfer and exhaustive path enumeration}.
\end{array}
\]

\subsection{Representative algorithms}

We first normalize the prior. The Bayesian update multiplies each
component by its likelihood and divides by the total evidence, which
must be positive. For block composition, we sum over all intermediate
packet indices. For Schur--Feshbach reduction, we compute
\[
 zI-A_{PP}-A_{PQ}(zI-A_{QQ})^{-1}A_{QP}
\]
whenever the indicated inverse exists. The supplement gives the
corresponding algorithms.

\FloatBarrier
\section{Conclusion}\label{w08:core:section:19}

The transfer-semigroup realization gives one common operator language to several subjects that are often presented separately. Markov propagation is linear transfer of a probability seed. Conditional expectation is stochastic projection. Bayesian conditioning is normalized nonlinear transfer, and its exact finite coarsening law is now characterized by packetwise likelihood sufficiency. Fractional calculus is spectral packet reweighting, and bounded positive refinement defects now transfer to fractional powers and fractional semigroups by explicit resolvent and Duhamel estimates. A Green operator reconstructs a field from source packets. Feynman--Kac propagation adds path weights to stochastic transfer. Schur--Feshbach elimination shows that hidden packets are not destroyed; they return through self-energy and memory. Survival and hazard are scalar reconstructions of a transient semigroup.

The central structural identity is
\[
\boxed{
\text{generator defect}
\longrightarrow
\text{Duhamel semigroup defect}
\longrightarrow
\text{controlled refinement error}.
}
\]
Together with exact packet reconstruction, this makes the semigroup paper the natural bridge from the foundational calculus to the quantum, computational, and arithmetic realizations that follow.

\par

\par\clearpage
\expandafter\xdef\csname KMbackstate08part\endcsname{\number\value{part}}
\expandafter\xdef\csname KMbackstate08chapter\endcsname{\number\value{chapter}}
\expandafter\xdef\csname KMbackstate08section\endcsname{\number\value{section}}
\expandafter\xdef\csname KMbackstate08subsection\endcsname{\number\value{subsection}}
\expandafter\xdef\csname KMbackstate08subsubsection\endcsname{\number\value{subsubsection}}
\expandafter\xdef\csname KMbackstate08equation\endcsname{\number\value{equation}}
\expandafter\xdef\csname KMbackstate08figure\endcsname{\number\value{figure}}
\expandafter\xdef\csname KMbackstate08table\endcsname{\number\value{table}}
\expandafter\xdef\csname KMbackstate08footnote\endcsname{\number\value{footnote}}
\expandafter\xdef\csname KMbackstate08tocdepth\endcsname{\number\value{tocdepth}}
\expandafter\xdef\csname KMbackstate08secnumdepth\endcsname{\number\value{secnumdepth}}
\expandafter\xdef\csname KMbackstate08theorem\endcsname{\number\value{theorem}}

\part*{Part II\quad Extended mathematical development}
\setcounter{section}{0}\setcounter{figure}{0}\setcounter{table}{0}
\renewcommand{\thesection}{E\arabic{section}}
\renewcommand{\theHsection}{E.\arabic{section}}
\renewcommand{\thefigure}{E\arabic{figure}}
\renewcommand{\theHfigure}{E.\arabic{figure}}
\renewcommand{\thetable}{E\arabic{table}}
\renewcommand{\theHtable}{E.\arabic{table}}
\begin{abstract}
A bounded generator and a finite packet system turn a semigroup into a matrix of transfer blocks. We prove convolution, differential, path, Laplace, resolvent, and defect formulas. Exact intertwining yields an inverse limit semigroup. Weighted summable adjacent defects give convergent reconstructed evolutions, while range leakage determines whether the limit remains a semigroup. For finite Markov chains we identify a canonical lumping obstruction and quantify its failure. Conditional expectations give orthogonal martingale packets, and the Ornstein--Uhlenbeck semigroup gives a countable Hermite model. Bayesian updating is treated as normalized transfer. We characterize exact coarse sufficiency, determine the coarsest nontrivial fixed sufficient partition for a likelihood family when the common level sets are nontrivial, and split relative information into coarse and local terms. Positive fractional powers are handled through spectral, Balakrishnan, and subordination formulas. Green operators, finite differences, and finite-state Feynman--Kac formulas provide analytic realizations. Schur--Feshbach elimination produces a rational self energy and an exact memory kernel. Every stable finite hidden system yields a polynomial exponential expansion, including Jordan blocks. A certified optimal primary block selection and a Volterra estimate control reduced trajectories. State dependent killing, survival laws, moments, and competing risks complete the finite theory.
\end{abstract}

\FloatBarrier
\section{Introduction}\label{w08:extended:section:01}\label{w08:extended:sec:introduction}

One parameter semigroups provide a common language for evolution equations, Markov processes, diffusion, and resolvent methods. Standard analytic foundations appear in \cite{w08:Pazy1983,w08:EngelNagel2000}. Finite Markov chains and their coarse descriptions are treated in \cite{w08:KemenySnell1960,w08:Norris1997,w08:RogersPitman1981}. Conditional expectation and martingale difference decompositions are basic parts of probability theory \cite{w08:Williams1991}. For the original velocity process, see Uhlenbeck and Ornstein~\cite{w08:UhlenbeckOrnstein1930}. Gaussian transfer and Hermite expansions provide a spectral model for the Ornstein--Uhlenbeck semigroup \cite{w08:Janson1997}. Fractional powers of generators and subordinate semigroups belong to the functional calculus of positive and sectorial operators \cite{w08:Balakrishnan1960,w08:SchillingSongVondracek2012}. The Feynman--Kac formula, projection methods, and phase type laws add three further views of transfer \cite{w08:Kac1949,w08:Feshbach1958,w08:Zwanzig1961,w08:Neuts1981}.

These subjects share a simple operation. A state is propagated, resolved into declared components, compared across levels, and reconstructed. The same operation can be linear, as in a Markov semigroup, or normalized and nonlinear, as in Bayesian conditioning. Hidden components can be discarded from the state vector without disappearing from the dynamics. Their exact influence returns through a frequency-dependent self-energy or a time-dependent memory kernel.

We begin with bounded semigroups on Banach spaces. A finite packet system resolves every operator into input and output blocks. The semigroup law becomes block convolution. Splitting the generator into its packet diagonal and transfer part gives a convergent Dyson expansion over directed packet paths. For a coarse map \(C\), the generator defect
\[
\Delta=CA_f-A_cC
\]
produces the entire semigroup defect through a Duhamel integral. The same defect controls resolvents and holomorphic functions of the generators.

The next question concerns refinement towers. Exact intertwining gives a coordinatewise semigroup on the bounded inverse limit. Approximate refinement is more delicate. Even if every adjacent defect is small, reconstruction from a fine level can introduce a second error because a coarse state need not remain inside the reconstructed fine subspace. We separate these two effects. Summability of adjacent defects gives a uniform limit of reconstructed coarse evolutions. An asymptotic closure condition is then sufficient for the limiting family to satisfy the semigroup law.

The probabilistic part begins with finite Markov chains. Exact lumpability is the vanishing of a canonical obstruction on the kernel of aggregation. In coordinates, this is equality of the transition mass sent from any two states in the same source block into every target block. The usual finite horizon defect formula follows from telescoping. Conditional expectation is then treated as an orthogonal projector. A nested family of partitions produces mutually orthogonal martingale packets and an exact energy decomposition.

Bayesian updating requires more care because normalization depends on the current prior. Given a partition, every fine update has an exact two stage description. The block masses are updated by prior dependent average likelihoods, while the conditional distribution inside each block is updated by its centered likelihood variation. A fixed coarse Bayesian rule works for every prior precisely when the likelihood is constant inside each block. This gives a finite and exact form of Bayesian sufficiency. For a family of likelihoods with at least two common level sets, those level sets form the unique coarsest nontrivial fixed sufficient partition. Relative entropy then separates exactly into information retained by the coarse packet masses and information carried by the local conditional changes. The same part derives perturbation bounds, the replicator flow, a variance identity for accumulated evidence, and stability estimates for hidden Markov filtering.

For a positive operator \(L\), spectral packets define \(L^\alpha\) and \(\e^{-tL^\alpha}\). Exact intertwining passes to every fractional power. When both fine and coarse operators have a common positive lower bound \(m\), the Balakrishnan formula gives the quantitative estimate
\[
\norm{CL_f^\alpha-L_c^\alpha C}
\leq
\alpha m^{\alpha-1}
\norm{CL_f-L_cC},
\qquad 0<\alpha<1.
\]
A Duhamel argument then controls the fractional semigroup defect. This closes a finite version of fractional naturality under explicit spectral hypotheses.

The final sections move from generators to source reconstruction and hidden variables. The one-dimensional Dirichlet Green kernel is reproduced exactly by the scaled inverse of the second-difference matrix at grid nodes. A discrete maximum principle gives a complete second-order error estimate for smooth Poisson solutions. Finite-state Feynman--Kac transfer is proved in discrete and continuous time. Schur--Feshbach elimination yields the exact projected resolvent, the retained memory equation, and the Laplace correspondence between memory and self-energy. Every stable finite hidden system gives a polynomial exponential memory expansion. Primary blocks can be ranked optimally for the certified \(L^1\) bound, and a Volterra estimate carries kernel error to the retained solution. Survival, event density, moments, and competing risks are then read directly from a transient semigroup.

We do not claim that every unbounded operator generates a semigroup. The inverse limit theorem uses bounded generators or an explicit uniform continuity condition. Bayesian sufficiency is proved for a finite partition and a fixed likelihood. The fractional defect estimate uses a common spectral gap. The Poisson estimate concerns the stated one-dimensional scheme. Memory compression is controlled for the declared finite or integrable kernels. General stochastic differential equations, posterior consistency, nonlinear partial differential equations, and optimal model reduction lie outside the scope of this discussion.

The same words have different meanings in the realizations below. The table records the object that is transferred and the condition that makes its coarse description exact.

\begin{table}[t]
\centering
\small
\begin{tabular}{>{\raggedright\arraybackslash}p{.18\textwidth}>{\raggedright\arraybackslash}p{.29\textwidth}>{\raggedright\arraybackslash}p{.43\textwidth}}
\toprule
Realization & Transfer & Exact coarse condition \\
\midrule
Operator evolution & $\e^{tA}$ & generator intertwining \\
Markov chain & $K^n$ or $\e^{tQ}$ & equality of aggregated transition masses \\
Conditional expectation & $P_{\mathcal Q}$ & nesting of the underlying partitions \\
Bayesian update & $\Bcal_\lambda$ & likelihood constant inside each coarse packet \\
Fractional diffusion & $\e^{-tL^\alpha}$ & spectral or resolvent intertwining \\
Hidden dynamics & projected resolvent & vanishing self energy, or an explicit memory state \\
Survival law & transient semigroup & summation over all transient states \\
\bottomrule
\end{tabular}
\caption{The transfer operations studied here and the condition that makes each coarse description exact.}
\label{w08:extended:tab:transfer_dictionary}
\end{table}

\FloatBarrier
\section{Packet resolved semigroups}\label{w08:extended:section:02}\label{w08:extended:sec:packet_semigroups}

Let \(X\) be a complex Banach space. A finite packet system is a family of bounded idempotents
\[
\Pcal=(P_\alpha)_{\alpha\in I}
\]
such that
\[
P_\alpha P_\beta=\delta_{\alpha\beta}P_\alpha,
\qquad
\sum_{\alpha\in I}P_\alpha=I_X.
\]
No orthogonality is needed in this section.

\begin{definition}[Packet resolved transfer system]\label{w08:extended:record:001}
A packet resolved transfer system is a triple
\[
(X,A,\Pcal)
\]
consisting of a Banach state space, a bounded generator, and a finite packet system. A marked transfer system also includes an initial state or source $s\in X$. The topology and all limiting operations are supplied by the ambient Banach space structure.
\end{definition}

\begin{definition}[Packet blocks]\label{w08:extended:record:002}
For \(B\in\mathcal B(X)\), define
\[
B_{\beta\alpha}=P_\beta BP_\alpha.
\]
If \(A\in\mathcal B(X)\) and \(T(t)=\e^{tA}\), write
\[
T_{\beta\alpha}(t)=P_\beta T(t)P_\alpha.
\]
\end{definition}

\begin{theorem}[Semigroup and packet convolution]\label{w08:extended:record:003}\label{w08:extended:thm:packet_convolution}
For every bounded operator \(A\), the family \(T(t)=\e^{tA}\) is a uniformly continuous group and
\[
T(s+t)=T(s)T(t).
\]
For every \(\alpha,\beta\in I\),
\[
T_{\beta\alpha}(s+t)
=
\sum_{\gamma\in I}
T_{\beta\gamma}(s)T_{\gamma\alpha}(t).
\]
\end{theorem}

\begin{proof}
The exponential series converges in operator norm. Since every power of \(A\) commutes with every other power, the Cauchy product gives the group law. Inserting \(I_X=\sum_\gamma P_\gamma\) between the two factors gives the block formula.
\end{proof}

\begin{proposition}[Block differential system]\label{w08:extended:record:004}\label{w08:extended:prop:block_differential}
The packet blocks are differentiable in operator norm and satisfy
\[
\frac{\dd}{\dd t}T_{\beta\alpha}(t)
=
\sum_{\gamma\in I}
A_{\beta\gamma}T_{\gamma\alpha}(t)
=
\sum_{\gamma\in I}
T_{\beta\gamma}(t)A_{\gamma\alpha}.
\]
Their initial values are
\[
T_{\beta\alpha}(0)=\delta_{\beta\alpha}P_\alpha.
\]
\end{proposition}

\begin{proof}
Differentiate \(T(t)\) in operator norm and insert the packet resolution between \(A\) and \(T(t)\), then between \(T(t)\) and \(A\).
\end{proof}

\begin{theorem}[Laplace resolvent and packet transform]\label{w08:extended:record:005}\label{w08:extended:thm:laplace_packet_resolvent}
Let \(A\in\mathcal B(X)\), let \(T(t)=\e^{tA}\), and let
\[
\operatorname{Re}z>\norm A.
\]
Then the Bochner integral converges in operator norm and
\[
(zI-A)^{-1}
=
\int_0^\infty \e^{-zt}T(t)\dd t.
\]
For every pair of packets,
\[
P_\beta(zI-A)^{-1}P_\alpha
=
\int_0^\infty
\e^{-zt}T_{\beta\alpha}(t)\dd t.
\]
\end{theorem}

\begin{proof}
The estimate \(\norm{T(t)}\leq\e^{t\norm A}\) gives absolute convergence of the operator valued integral. Let
\[
R(z)=\int_0^\infty\e^{-zt}T(t)\dd t.
\]
Since \(T'(t)=AT(t)=T(t)A\), integration by parts gives
\[
(zI-A)R(z)
=
-\int_0^\infty
\frac{\dd}{\dd t}
\bigl(\e^{-zt}T(t)\bigr)
\dd t
=I.
\]
The same calculation on the other side gives
\(
R(z)(zI-A)=I
\).
Multiplication by \(P_\beta\) and \(P_\alpha\) may be passed under the norm convergent integral, which gives the packet formula.
\end{proof}

\begin{corollary}[Resolvent expansion over packet paths]\label{w08:extended:record:006}\label{w08:extended:cor:resolvent_packet_paths}
With \(A=D+N\) as in the directed path decomposition, let
\[
R_D(z)=(zI-D)^{-1}.
\]
If
\[
\norm{R_D(z)N}<1,
\]
then
\[
(zI-A)^{-1}
=
\sum_{m=0}^\infty
\bigl(R_D(z)N\bigr)^mR_D(z).
\]
After multiplication by \(P_\beta\) and \(P_\alpha\), the term of order \(m\) is a sum over directed packet paths of length \(m\) from \(\alpha\) to \(\beta\).
\end{corollary}

\begin{proof}
Factor
\[
zI-A=(zI-D)(I-R_D(z)N)
\]
and expand the second inverse by its norm convergent Neumann series. The diagonal resolvent preserves each packet and every factor \(N\) changes the packet along an active transfer edge.
\end{proof}

\begin{theorem}[Reducing packet criterion]\label{w08:extended:record:007}\label{w08:extended:thm:reducing_packets}
The following conditions are equivalent.
\begin{enumerate}
\item \(AP_\alpha=P_\alpha A\) for every \(\alpha\).
\item \(A_{\beta\alpha}=0\) whenever \(\beta\neq\alpha\).
\item \(T_{\beta\alpha}(t)=0\) whenever \(\beta\neq\alpha\) and \(t\in\RR\).
\item Every packet space \(P_\alpha X\) is invariant under \(T(t)\) for every \(t\).
\end{enumerate}
When these conditions hold,
\[
T(t)|_{P_\alpha X}
=
\e^{tA_{\alpha\alpha}}.
\]
\end{theorem}

\begin{proof}
The first two conditions are equivalent because the packet resolution gives
\[
AP_\alpha=\sum_\beta A_{\beta\alpha},
\qquad
P_\alpha A=\sum_\gamma A_{\alpha\gamma}.
\]
A block diagonal generator has block diagonal powers, so the second condition implies the third. Differentiating the off diagonal blocks at zero proves the converse. The equivalence with invariance follows from the definition of the blocks. The final identity follows by restricting the exponential series.
\end{proof}

\begin{figure}[H]
\centering
\KMchaptergraphic[width=0.6666\textwidth]{packet_blocks_t0_0.pdf}
\caption{At $t=0$ the off-diagonal blocks vanish. In the next two figures we use the same scale to show how the generator couples the two packet spaces.}\label{w08:extended:fig:packet_blocks}
\end{figure}
\begin{figure}[H]
\centering
\KMchaptergraphic[width=0.6666\textwidth]{packet_blocks_t0_8.pdf}
\caption{At $t=0.8$ both off-diagonal blocks have positive norm.}\label{w08:monograph:fig:packet_blocks_1}
\end{figure}
\begin{figure}[H]
\centering
\KMchaptergraphic[width=0.6666\textwidth]{packet_blocks_t2_0.pdf}
\caption{At $t=2$ the diagonal blocks have decreased in norm, while the off-diagonal blocks have grown since $t=0.8$.}\label{w08:monograph:fig:packet_blocks_2}
\end{figure}

\subsection{Directed path expansion}

Set
\[
D=\sum_{\alpha\in I}P_\alpha AP_\alpha,
\qquad
N=A-D.
\]
The operator \(D\) preserves every packet and \(N\) contains only transfers between distinct packets.

\begin{theorem}[Dyson expansion over packet paths]\label{w08:extended:record:008}\label{w08:extended:thm:dyson_paths}
For \(t\geq0\),
\[
\begin{aligned}
\e^{tA}
={}&\e^{tD}
+
\sum_{m=1}^{\infty}
\int_{0<s_1<\cdots<s_m<t}
\e^{(t-s_m)D}N\e^{(s_m-s_{m-1})D}
\cdots
N\e^{s_1D}
\dd s_1\cdots\dd s_m.
\end{aligned}
\]
The series converges absolutely in operator norm. After multiplication by \(P_\beta\) and \(P_\alpha\), the term of order \(m\) is a sum over directed packet paths of length \(m\) from \(\alpha\) to \(\beta\).
\end{theorem}

\begin{proof}
Write the variation of constants identity
\[
\e^{tA}
=
\e^{tD}
+
\int_0^t\e^{(t-s)D}N\e^{sA}\dd s.
\]
Iterating the identity gives the displayed series. The norm of the term of order \(m\) is at most
\[
\e^{t\norm D}\frac{(t\norm N)^m}{m!}.
\]
The majorant is summable. Inserting the packet resolution around every factor \(N\) leaves only products whose consecutive packet labels are joined by nonzero transfer blocks.
\end{proof}

\begin{corollary}[Termination on an acyclic transfer graph]\label{w08:extended:record:009}\label{w08:extended:cor:acyclic_termination}
Suppose the directed graph with an edge \(\alpha\to\beta\) whenever \(P_\beta NP_\alpha\neq0\) is acyclic. If its longest directed path has length \(q\), then every Dyson term of order greater than \(q\) vanishes.
\end{corollary}

\begin{proof}
Every nonzero term of order \(m\) contains a directed transfer path of length \(m\). An acyclic graph has no path longer than \(q\).
\end{proof}

\FloatBarrier
\section{Generator defects and functional calculus}\label{w08:extended:section:03}\label{w08:extended:sec:defects}

Let \(X_f\) and \(X_c\) be complex Banach spaces. Let \(A_f\in\mathcal B(X_f)\), \(A_c\in\mathcal B(X_c)\), and \(C\in\mathcal B(X_f,X_c)\). Define
\[
\Delta=CA_f-A_cC
\]
and
\[
\mathfrak D(t)=C\e^{tA_f}-\e^{tA_c}C.
\]

\begin{theorem}[Duhamel defect identity]\label{w08:extended:record:010}\label{w08:extended:thm:duhamel_defect}
For every \(t\geq0\),
\[
\mathfrak D(t)
=
\int_0^t
\e^{(t-s)A_c}\Delta\e^{sA_f}
\dd s.
\]
If
\[
\norm{\e^{tA_f}}\leq M_f\e^{\omega_f t},
\qquad
\norm{\e^{tA_c}}\leq M_c\e^{\omega_c t},
\]
then
\[
\norm{\mathfrak D(t)}
\leq
M_fM_c\norm\Delta
\int_0^t
\e^{\omega_c(t-s)+\omega_fs}
\dd s.
\]
For contraction semigroups,
\[
\norm{\mathfrak D(t)}\leq t\norm\Delta.
\]
\end{theorem}

\begin{proof}
For fixed \(t\), set
\[
F(s)=\e^{(t-s)A_c}C\e^{sA_f}.
\]
Then
\[
F'(s)=\e^{(t-s)A_c}\Delta\e^{sA_f}.
\]
Integrating from zero to \(t\) gives the identity. The estimates follow by taking norms under the integral.
\end{proof}

\begin{proposition}[Infinitesimal recovery of the defect]\label{w08:extended:record:011}\label{w08:extended:prop:infinitesimal_defect}
The generator defect is the first-order semigroup defect:
\[
\lim_{t\to0}
\frac{\mathfrak D(t)}{t}
=
\Delta
\]
in operator norm. Consequently,
\[
C\e^{tA_f}=\e^{tA_c}C
\quad\hbox{for every }t
\]
if and only if \(CA_f=A_cC\).
\end{proposition}

\begin{proof}
The operator norm expansions
\[
\e^{tA_f}=I+tA_f+o(t),
\qquad
\e^{tA_c}=I+tA_c+o(t)
\]
give the limit. The equivalence follows from this limit and \cref{w08:extended:thm:duhamel_defect}.
\end{proof}

\begin{theorem}[Resolvent defect identity]\label{w08:extended:record:012}\label{w08:extended:thm:resolvent_defect}
Let \(z\) belong to the resolvent sets of \(A_f\) and \(A_c\). With
\[
R_f(z)=(zI-A_f)^{-1},
\qquad
R_c(z)=(zI-A_c)^{-1},
\]
one has
\[
CR_f(z)-R_c(z)C
=
R_c(z)\Delta R_f(z).
\]
\end{theorem}

\begin{proof}
Multiply the proposed identity on the left by \(zI-A_c\) and on the right by \(zI-A_f\). Both sides reduce to
\[
(zI-A_c)C-C(zI-A_f)=\Delta.
\]
\end{proof}

\begin{theorem}[Holomorphic defect formula]\label{w08:extended:record:013}\label{w08:extended:thm:holomorphic_defect}
Let \(\Gamma\) be the positively oriented rectifiable boundary of a finite union of pairwise disjoint bounded Jordan domains. Assume that both spectra lie inside this union and that \(\Gamma\) lies in the common resolvent set. Thus its winding number is one about every spectral point. If \(g\) is holomorphic on a neighborhood of the closure of the union, then
\[
Cg(A_f)-g(A_c)C
=
\frac{1}{2\pi\ii}
\int_\Gamma
 g(z)R_c(z)\Delta R_f(z)
\dd z.
\]
In particular,
\[
\begin{aligned}
\norm{Cg(A_f)-g(A_c)C}
\leq{}&
\frac{\operatorname{length}(\Gamma)}{2\pi}
\sup_{z\in\Gamma}\abs{g(z)}
\sup_{z\in\Gamma}\norm{R_c(z)}
\sup_{z\in\Gamma}\norm{R_f(z)}
\norm\Delta.
\end{aligned}
\]
\end{theorem}

\begin{proof}
Apply the Dunford integral formula to both operators and use \cref{w08:extended:thm:resolvent_defect} under the contour integral. The norm estimate is immediate.
\end{proof}

\begin{corollary}[Exact naturality]\label{w08:extended:record:014}\label{w08:extended:cor:exact_naturality}
If \(CA_f=A_cC\), then
\[
Cg(A_f)=g(A_c)C
\]
for every holomorphic function covered by \cref{w08:extended:thm:holomorphic_defect}. The conclusion includes exponentials, resolvents, and polynomials.
\end{corollary}

\begin{proof}
Set \(\Delta=0\) in \cref{w08:extended:thm:holomorphic_defect}.
\end{proof}

\begin{figure}[t]
\centering
\KMchaptergraphic[width=0.8250\textwidth]{duhamel_defect.pdf}
\caption{The Duhamel bound holds uniformly in this example. On this scale the semigroup defect lies close to the horizontal axis.}
\label{w08:extended:fig:duhamel_defect}
\end{figure}

\FloatBarrier
\section{Refinement towers and limiting evolution}\label{w08:extended:section:04}\label{w08:extended:sec:refinement_towers}
\begin{interpretation}
The limiting argument names its topology, reconstruction maps, and summability weights. Convergence of reconstructed trajectories is distinct from closure under the semigroup law. The range-leakage condition identifies the additional obstruction to that closure.
\end{interpretation}

The exact inverse limit and the approximate completion problem require different hypotheses. Exact intertwining preserves the inverse limit coordinate by coordinate. Approximate intertwining gives a Cauchy family only after reconstruction maps are chosen.

\subsection{Exact inverse limits}

Let
\[
X_0\xleftarrow{C_0}X_1\xleftarrow{C_1}X_2\xleftarrow{}\cdots
\]
be Banach spaces with bounded connecting maps. Define the bounded inverse limit
\[
X_\infty
=
\left\{
(x_\ell)_{\ell\geq0}:
C_\ell x_{\ell+1}=x_\ell,
\quad
\sup_\ell\norm{x_\ell}<\infty
\right\}
\]
with the supremum norm.

\begin{lemma}[Completeness of the bounded inverse limit]\label{w08:extended:record:015}\label{w08:extended:lem:inverse_limit_banach}
The space \(X_\infty\) is Banach.
\end{lemma}

\begin{proof}
The product of the spaces \(X_\ell\), equipped with the bounded supremum norm, is Banach. The equations \(C_\ell x_{\ell+1}=x_\ell\) define a closed linear subspace.
\end{proof}

\begin{theorem}[Exact projective limit semigroup]\label{w08:extended:record:016}\label{w08:extended:thm:exact_projective_limit}
For each \(\ell\), let \(T_\ell(t)\) be a strongly continuous semigroup on \(X_\ell\). Assume
\[
C_\ell T_{\ell+1}(t)=T_\ell(t)C_\ell
\]
for every \(\ell\) and \(t\geq0\), and assume the uniform bound
\[
\sup_\ell\norm{T_\ell(t)}\leq M\e^{\omega t}.
\]
Define
\[
T_\infty(t)(x_\ell)_\ell
=
(T_\ell(t)x_\ell)_\ell.
\]
Then \(T_\infty(t)\) is a bounded semigroup on \(X_\infty\). It is strongly continuous if
\[
\lim_{t\downarrow0}
\sup_\ell
\norm{T_\ell(t)x_\ell-x_\ell}=0
\]
for every \((x_\ell)_\ell\in X_\infty\).

If \(T_\ell(t)=\e^{tA_\ell}\), the generators are bounded, and
\[
\sup_\ell\norm{A_\ell}<\infty,
\qquad
C_\ell A_{\ell+1}=A_\ell C_\ell,
\]
then the continuity condition holds and
\[
A_\infty(x_\ell)_\ell=(A_\ell x_\ell)_\ell
\]
is the bounded generator of \(T_\infty\).
\end{theorem}

\begin{proof}
Exact intertwining shows that \((T_\ell(t)x_\ell)_\ell\) remains compatible. The uniform growth bound makes the coordinatewise operator bounded on the supremum norm. The semigroup law holds in every coordinate. The stated continuity condition is exactly strong continuity in the supremum norm.

For bounded generators with common bound \(M_A\),
\[
\sup_\ell
\norm{(\e^{tA_\ell}-I)x_\ell}
\leq
(\e^{tM_A}-1)\sup_\ell\norm{x_\ell}.
\]
This tends to zero with \(t\). Exact generator intertwining makes \((A_\ell x_\ell)_\ell\) compatible, and coordinatewise differentiation identifies the generator.
\end{proof}

\begin{remark}\label{w08:extended:record:017}
Strong continuity on each level does not by itself imply strong continuity in the supremum norm of the inverse limit. The additional uniform condition in \cref{w08:extended:thm:exact_projective_limit} cannot be omitted without replacing the topology.
\end{remark}

\subsection{Summable adjacent defects}

Assume now that each \(C_\ell:X_{\ell+1}\to X_\ell\) has a bounded right inverse
\[
R_\ell:X_\ell\to X_{\ell+1},
\qquad
C_\ell R_\ell=I_{X_\ell}.
\]
For \(m<n\), set
\[
C_{m,n}=C_mC_{m+1}\cdots C_{n-1},
\qquad
R_{n,m}=R_{n-1}\cdots R_m.
\]
The empty products are
\[
C_{m,m}=I_{X_m},
\qquad
R_{m,m}=I_{X_m}.
\]

\begin{definition}[Reconstructed fine evolution]\label{w08:extended:record:018}
For a semigroup \(T_n(t)\) on \(X_n\), define the evolution seen from level \(m\) by
\[
U_{m,n}(t)=C_{m,n}T_n(t)R_{n,m}.
\]
\end{definition}

\begin{theorem}[Weighted summable defect completion]\label{w08:extended:record:019}\label{w08:extended:thm:summable_defect_completion}
Define the adjacent semigroup defect
\[
E_n(t)=C_nT_{n+1}(t)-T_n(t)C_n.
\]
Fix a coarse level \(m\) and a time horizon \(T>0\). For \(n\geq m\), set
\[
w_{m,n}
=
\norm{C_{m,n}}\,
\norm{R_nR_{n,m}}.
\]
If
\[
\sum_{n=m}^{\infty}
w_{m,n}
\sup_{0\leq t\leq T}\norm{E_n(t)}<\infty,
\]
then \(U_{m,n}(t)\) converges in operator norm uniformly for \(0\leq t\leq T\). Its limit is denoted by \(U_m(t)\), and
\[
\sup_{0\leq t\leq T}
\norm{U_m(t)-U_{m,n}(t)}
\leq
\sum_{j=n}^{\infty}w_{m,j}
\sup_{0\leq t\leq T}\norm{E_j(t)}.
\]
\end{theorem}

\begin{proof}
Since \(C_nR_n=I\),
\[
\begin{aligned}
U_{m,n+1}(t)-U_{m,n}(t)
={}&
C_{m,n}
\bigl(C_nT_{n+1}(t)-T_n(t)C_n\bigr)
R_nR_{n,m}.
\end{aligned}
\]
Therefore
\[
\norm{U_{m,n+1}(t)-U_{m,n}(t)}
\leq
w_{m,n}\norm{E_n(t)}.
\]
The weighted summability hypothesis makes the sequence uniformly Cauchy. Summing the tail estimates gives the stated bound.
\end{proof}

\begin{corollary}[Contractive summable defect completion]\label{w08:extended:record:020}\label{w08:extended:cor:contractive_defect_completion}
Assume
\[
\norm{C_\ell}\leq1,
\qquad
\norm{R_\ell}\leq1,
\qquad
\norm{T_\ell(t)}\leq1
\]
for every \(\ell\) and \(t\geq0\). If
\[
\sum_{\ell=0}^{\infty}
\sup_{0\leq t\leq T}\norm{E_\ell(t)}<\infty,
\]
then the conclusion of \cref{w08:extended:thm:summable_defect_completion} holds, and
\[
\sup_{0\leq t\leq T}
\norm{U_m(t)-U_{m,n}(t)}
\leq
\sum_{\ell=n}^{\infty}
\sup_{0\leq t\leq T}\norm{E_\ell(t)}.
\]
\end{corollary}

\begin{proof}
Every weight \(w_{m,n}\) is at most one.
\end{proof}

\begin{corollary}[Generator defect criterion]\label{w08:extended:record:021}\label{w08:extended:cor:generator_defect_completion}
Assume
\[
\norm{C_\ell}\leq1,
\qquad
\norm{R_\ell}\leq1,
\]
and suppose \(T_\ell(t)=\e^{tA_\ell}\) are contraction semigroups with bounded generators. Set
\[
\Delta_\ell=C_\ell A_{\ell+1}-A_\ell C_\ell.
\]
If
\[
\sum_{\ell=0}^{\infty}\norm{\Delta_\ell}<\infty,
\]
then the conclusion of \cref{w08:extended:cor:contractive_defect_completion} holds on every bounded time interval, and
\[
\sup_{0\leq t\leq T}
\norm{U_m(t)-U_{m,n}(t)}
\leq
T\sum_{\ell=n}^{\infty}\norm{\Delta_\ell}.
\]
\end{corollary}

\begin{proof}
Apply the contraction estimate in \cref{w08:extended:thm:duhamel_defect} to every adjacent pair.
\end{proof}

The limit in \cref{w08:extended:thm:summable_defect_completion} need not satisfy the semigroup law. The obstruction comes from leaving the reconstructed fine subspace between two time steps.

\begin{theorem}[Asymptotic closure criterion]\label{w08:extended:record:022}\label{w08:extended:thm:asymptotic_closure}
Assume the weighted convergence in \cref{w08:extended:thm:summable_defect_completion} holds for every bounded time interval, and define
\[
P_{m,n}=R_{n,m}C_{m,n}
\]
on \(X_n\). Suppose that for every \(T>0\),
\[
\rho_{m,n}(T)
=
\sup_{0\leq s,t\leq T}
\norm{
C_{m,n}T_n(s)(I-P_{m,n})T_n(t)R_{n,m}
}
\longrightarrow0.
\]
Then
\[
U_m(s+t)=U_m(s)U_m(t)
\]
for all \(s,t\geq0\). If the convergence in \cref{w08:extended:thm:summable_defect_completion} is locally uniform and every \(T_n\) is norm continuous, then \(U_m\) is a norm continuous semigroup.
\end{theorem}

\begin{proof}
At a finite level,
\[
\begin{aligned}
U_{m,n}(s)U_{m,n}(t)-U_{m,n}(s+t)
={}&
C_{m,n}T_n(s)
(P_{m,n}-I)
T_n(t)R_{n,m}.
\end{aligned}
\]
Its norm is at most \(\rho_{m,n}(T)\) for \(s,t\leq T\). Pass to the limit using uniform convergence. Norm continuity follows from a uniform limit of norm continuous functions on compact intervals.
\end{proof}

\begin{remark}\label{w08:extended:record:023}
Summable generator defects control consistency between adjacent levels. The quantity \(\rho_{m,n}(T)\) controls closure of the reconstructed fine range under the fine evolution. These are different requirements.
\end{remark}

\begin{example}[Summable defects do not force a semigroup limit]\label{w08:extended:record:024}\label{w08:extended:ex:summable_not_semigroup}
Let \(X_0=\RR\) and let \(X_n=\RR^2\) for every \(n\geq1\). Set
\[
C_0(x,y)=x,
\qquad
R_0x=(x,0),
\]
and use identity connecting maps and reconstructions above level one. Let \(T_0(t)=I\) and let every higher level carry the rotation group
\[
T_n(t)
=
\begin{pmatrix}
\cos t&-\sin t\\
\sin t&\cos t
\end{pmatrix}.
\]
Only the first adjacent defect is nonzero, so every defect sum is finite. Yet for \(n\geq1\),
\[
U_{0,n}(t)=C_0T_n(t)R_0=\cos t.
\]
The limiting family is not a semigroup because in general
\[
\cos(s+t)\neq\cos s\cos t.
\]
The failure is exactly the excursion from the reconstructed line into its orthogonal complement between two time steps.
\end{example}

\begin{proposition}[Range leakage criterion]\label{w08:extended:record:025}\label{w08:extended:prop:range_leakage}
Under the contractive assumptions of \cref{w08:extended:cor:contractive_defect_completion}, define
\[
\eta_{m,n}(T)
=
\sup_{0\leq t\leq T}
\norm{(I-P_{m,n})T_n(t)R_{n,m}}.
\]
Then
\[
\rho_{m,n}(T)\leq\eta_{m,n}(T).
\]
Consequently, \(\eta_{m,n}(T)\to0\) for every \(T>0\) is sufficient for the limiting family \(U_m\) to satisfy the semigroup law.
\end{proposition}

\begin{proof}
For \(s,t\leq T\), the contraction assumptions give
\[
\begin{aligned}
&\norm{
C_{m,n}T_n(s)(I-P_{m,n})T_n(t)R_{n,m}
}\\
&\qquad\leq
\norm{(I-P_{m,n})T_n(t)R_{n,m}}.
\end{aligned}
\]
Take the supremum and apply \cref{w08:extended:thm:asymptotic_closure}.
\end{proof}

\begin{theorem}[Generator control of range leakage]\label{w08:extended:record:026}\label{w08:extended:thm:generator_range_leakage}
Let \(T(t)=\e^{tA}\) on a Banach space \(X\), let \(P\) be a bounded projection, and set \(Q=I-P\). Assume
\[
\norm{T(t)}\leq M\e^{\omega t}
\]
and
\[
\norm{\e^{t(QAQ)|_{QX}}}
\leq M_Q\e^{\omega_Qt}.
\]
Then
\[
\norm{QT(t)P}
\leq
M M_Q\norm P^2\norm{QAP}
\int_0^t
\e^{\omega_Q(t-s)+\omega s}
\dd s.
\]
In particular, for orthogonal projections and contraction bounds,
\[
\sup_{0\leq t\leq T}
\norm{QT(t)P}
\leq
T\norm{QAP}.
\]
\end{theorem}

\begin{proof}
For \(x\in PX\), write
\[
p(t)=PT(t)x,
\qquad
q(t)=QT(t)x.
\]
The hidden component satisfies
\[
q'(t)=QAQq(t)+QAPp(t),
\qquad
q(0)=0.
\]
Variation of constants gives
\[
q(t)=
\int_0^t
\e^{(t-s)(QAQ)|_{QX}}
QAPp(s)
\dd s.
\]
Since
\(
\norm{p(s)}\leq\norm P\norm{T(s)}\norm x
\)
and \(x=Px\), the first estimate follows. The contraction case is immediate.
\end{proof}

\begin{corollary}[A usable closure condition for refinement towers]\label{w08:extended:record:027}\label{w08:extended:cor:generator_closure_tower}
Assume the contractive summability hypothesis of \cref{w08:extended:cor:contractive_defect_completion} holds on every bounded time interval. Suppose every \(P_{m,n}\) is an orthogonal projection on a Hilbert space and \(T_n(t)=\e^{tA_n}\) is contractive. If, for every fixed \(m\),
\[
\norm{(I-P_{m,n})A_nP_{m,n}}
\longrightarrow0,
\]
then the limiting family \(U_m\) is a semigroup.
\end{corollary}

\begin{proof}
A bounded generator of a contraction semigroup on a Hilbert space is dissipative. If \(Q_{m,n}=I-P_{m,n}\) and \(y\in Q_{m,n}X_n\), then
\[
\operatorname{Re}\ip{Q_{m,n}A_nQ_{m,n}y}{y}
=
\operatorname{Re}\ip{A_ny}{y}
\leq0.
\]
Hence the compressed hidden semigroup is contractive. Apply \cref{w08:extended:thm:generator_range_leakage} to \(P_{m,n}\). Since \(P_{m,n}R_{n,m}=R_{n,m}\),
\[
\eta_{m,n}(T)
\leq
T\norm{(I-P_{m,n})A_nP_{m,n}}
\norm{R_{n,m}}.
\]
The right side tends to zero. Use \cref{w08:extended:prop:range_leakage}.
\end{proof}

\FloatBarrier
\section{Finite Markov transfer and lumping}\label{w08:extended:section:05}\label{w08:extended:sec:markov}

Probability vectors are columns. A column stochastic matrix \(K\) has nonnegative entries and column sums one. A continuous time generator \(Q\) has nonnegative off diagonal entries and column sums zero.

\begin{theorem}[Finite Markov semigroup]\label{w08:extended:record:028}\label{w08:extended:thm:finite_markov}
If \(Q\) is a finite Markov generator, then \(\e^{tQ}\) is column stochastic for every \(t\geq0\).
\end{theorem}

\begin{proof}
Choose \(a\geq\max_i(-Q_{ii})\). The matrix \(Q+aI\) is nonnegative, so its exponential is nonnegative. Hence
\[
\e^{tQ}=\e^{-at}\e^{t(Q+aI)}
\]
is nonnegative. Since \(\one^TQ=0\), differentiation gives
\[
\one^T\e^{tQ}=\one^T.
\]
\end{proof}

Let \(\{B_1,\ldots,B_m\}\) be a partition of the fine state set. Its aggregation matrix is
\[
C_{\alpha i}=\one_{\{i\in B_\alpha\}}.
\]

\begin{definition}[Canonical lumping obstruction]\label{w08:extended:record:029}
For a linear fine transition operator \(K\), define
\[
\Ob_C(K)
=
(CK)|_{\Ker C}
\in
\mathcal B(\Ker C,\RR^m).
\]
\end{definition}

\begin{theorem}[Descent through an aggregation map]\label{w08:extended:record:030}\label{w08:extended:thm:canonical_lumping_obstruction}
Let \(C:X_f\to X_c\) be a surjective linear map between finite-dimensional spaces. A unique operator \(\overline K:X_c\to X_c\) satisfying
\[
CK=\overline KC
\]
exists if and only if
\[
\Ob_C(K)=0.
\]
For any right inverse \(R\) of \(C\), the only possible coarse operator is
\[
\overline K=CKR,
\]
and
\[
CK-\overline KC
=
CK(I-RC).
\]
\end{theorem}

\begin{proof}
If \(CK=\overline KC\), then \(CK\) vanishes on \(\Ker C\). Conversely, suppose the obstruction vanishes and define
\[
\overline K(Cx)=CKx.
\]
If \(Cx=Cy\), then \(x-y\in\Ker C\), so the value does not depend on the representative. Surjectivity defines \(\overline K\) on all of \(X_c\), and the intertwining relation follows from the definition. It also gives uniqueness. If \(R\) is a right inverse, then
\[
\overline K=\overline KCR=CKR.
\]
Substitution gives the defect identity.
\end{proof}

\begin{corollary}[Coordinate form of the lumping obstruction]\label{w08:extended:record:031}\label{w08:extended:cor:lumping_obstruction_coordinates}
For the partition aggregation above, \(\Ker C\) is spanned by differences \(e_i-e_j\) with \(i\) and \(j\) in one source block. Also,
\[
\Ob_C(K)(e_i-e_j)
=
\left(
\sum_{r\in B_\alpha}(K_{ri}-K_{rj})
\right)_{\alpha=1}^m.
\]
\end{corollary}

\begin{proof}
Inside each block, the vectors with coordinate sum zero are spanned by differences of coordinate vectors. Applying \(CK\) gives the displayed aggregated column differences.
\end{proof}

\begin{theorem}[Characterization of exact discrete lumping]\label{w08:extended:record:032}\label{w08:extended:thm:lumping_characterization}
Let \(K\) be column stochastic. A coarse column stochastic matrix \(\overline K\) satisfying
\[
CK=\overline KC
\]
exists if and only if, for every source block \(B_\beta\), every pair \(i,j\in B_\beta\), and every target block \(B_\alpha\),
\[
\sum_{r\in B_\alpha}K_{ri}
=
\sum_{r\in B_\alpha}K_{rj}.
\]
When it exists, \(\overline K\) is unique and
\[
\overline K_{\alpha\beta}
=
\sum_{r\in B_\alpha}K_{ri}
\]
for any \(i\in B_\beta\).
\end{theorem}

\begin{proof}
The \(j\)th column of \(CK\) records the transition mass from state \(j\) into every target block. The \(j\)th column of \(\overline KC\) is the column of \(\overline K\) indexed by the source block containing \(j\). Equality therefore holds exactly under the stated condition. The formula gives uniqueness. Summing over \(\alpha\) gives one, so the coarse matrix is column stochastic.
\end{proof}

\begin{corollary}[Continuous time lumping]\label{w08:extended:record:033}\label{w08:extended:cor:continuous_lumping}
A coarse Markov generator \(\overline Q\) satisfying
\[
CQ=\overline QC
\]
exists if and only if the aggregated rates
\[
\sum_{r\in B_\alpha}Q_{ri}
\]
depend only on the source block of \(i\). In that case
\[
C\e^{tQ}=\e^{t\overline Q}C
\]
for every \(t\geq0\).
\end{corollary}

\begin{proof}
The characterization is the same column argument as in \cref{w08:extended:thm:lumping_characterization}. The off diagonal entries of \(\overline Q\) are nonnegative and its column sums are zero. Exact semigroup intertwining follows from \cref{w08:extended:prop:infinitesimal_defect}.
\end{proof}

\begin{theorem}[Finite horizon lumping defect]\label{w08:extended:record:034}\label{w08:extended:thm:finite_horizon_lumping}
For arbitrary fine and coarse operators \(K\) and \(\overline K\), with the fixed aggregation map \(C\), set
\[
\Delta_K=CK-\overline KC.
\]
Then
\[
CK^n-\overline K^nC
=
\sum_{j=0}^{n-1}
\overline K^{n-1-j}\Delta_KK^j.
\]
If \(K\) and \(\overline K\) are column stochastic, then
\[
\norm{CK^n-\overline K^nC}_{1\to1}
\leq
n\norm{\Delta_K}_{1\to1}.
\]
For every probability vector \(p\), the total variation discrepancy is at most
\[
\frac n2\norm{\Delta_K}_{1\to1}.
\]
\end{theorem}

\begin{proof}
Sum the telescoping identities
\[
\overline K^{n-1-j}CK^{j+1}
-
\overline K^{n-j}CK^j
=
\overline K^{n-1-j}\Delta_KK^j.
\]
Stochastic matrices are contractions in the \(\ell^1\) norm. The last statement uses total variation equal to one half of the \(\ell^1\) distance.
\end{proof}

\begin{corollary}[Stationary mass descends]\label{w08:extended:record:035}\label{w08:extended:cor:stationary_descends}
If \(CK=\overline KC\) and \(Kp=p\), then
\[
\overline K(Cp)=Cp.
\]
\end{corollary}

\begin{proof}
Apply the intertwining identity to \(p\).
\end{proof}

\begin{figure}[t]
\centering
\KMchaptergraphic[width=0.8301\textwidth]{markov_lumping.pdf}
\caption{Exact lumping agrees at every horizon. A small violation of the block transition condition produces a visible but controlled discrepancy.}
\label{w08:extended:fig:markov_lumping}
\end{figure}

\FloatBarrier
\section{Conditional expectation and martingale packets}\label{w08:extended:section:06}\label{w08:extended:sec:conditional_expectation}

Let \(\Omega=\{1,\ldots,n\}\) have strictly positive probabilities \(\pi_i\). For a partition \(\mathcal Q\), let \(B(i)\) denote the block containing \(i\). Define
\[
(P_\mathcal Qf)_i
=
\frac{\sum_{j\in B(i)}\pi_jf_j}
{\sum_{j\in B(i)}\pi_j}.
\]
Equip \(\CC^n\) with
\[
\ip{f}{g}_\pi
=
\sum_i\pi_if_i\overline{g_i}.
\]

\begin{theorem}[Finite conditional expectation]\label{w08:extended:record:036}\label{w08:extended:thm:finite_conditional_expectation}
The operator \(P_\mathcal Q\) is the orthogonal projector onto the functions that are constant on every block of \(\mathcal Q\). In particular,
\[
P_\mathcal Q^2=P_\mathcal Q,
\qquad
P_\mathcal Q^*=P_\mathcal Q.
\]
\end{theorem}

\begin{proof}
One application produces a block constant function, so a second application changes nothing. Expanding both weighted inner products block by block gives
\[
\ip{P_\mathcal Qf}{g}_\pi
=
\sum_{B\in\mathcal Q}
\frac{
\left(\sum_{i\in B}\pi_if_i\right)
\overline{\left(\sum_{j\in B}\pi_jg_j\right)}
}{\pi(B)}
=
\ip{f}{P_\mathcal Qg}_\pi.
\]
The range is exactly the block constant subspace.
\end{proof}

\begin{theorem}[Tower law and martingale packets]\label{w08:extended:record:037}\label{w08:extended:thm:martingale_packets}
Let $P_0,P_1,\ldots,P_r$ come from increasingly fine partitions, so that
\[
\Ran P_0\subseteq\Ran P_1\subseteq\cdots\subseteq\Ran P_r.
\]
Define
\[
D_0=P_0,
\qquad
D_j=P_j-P_{j-1}
\quad(1\leq j\leq r).
\]
Then
\[
P_iP_j=P_{\min(i,j)},
\qquad
D_iD_j=\delta_{ij}D_j,
\qquad
P_r=\sum_{j=0}^rD_j.
\]
Every \(D_j\) is an orthogonal projector, and
\[
\norm{P_rf}_\pi^2
=
\sum_{j=0}^r\norm{D_jf}_\pi^2
\]
and
\[
\norm f_\pi^2
=
\sum_{j=0}^r\norm{D_jf}_\pi^2
+
\norm{f-P_rf}_\pi^2.
\]
\end{theorem}

\begin{proof}
A coarse average of a fine average is the coarse average. A fine average leaves a coarse constant function unchanged. Hence \(P_iP_j=P_{\min(i,j)}\). Expanding products of the differences gives the orthogonality relations. The sum telescopes to \(P_r\). Orthogonal Pythagorean identities give the norm formulas.
\end{proof}

\begin{corollary}[Law of total variance]\label{w08:extended:record:038}\label{w08:extended:cor:total_variance}
For a real-valued \(f\), let \(P_0f=\Exp_\pi[f]\one\). Then
\[
\Var_\pi(f)
=
\Var_\pi(P_\mathcal Qf)
+
\norm{f-P_\mathcal Qf}_\pi^2.
\]
\end{corollary}

\begin{proof}
Subtract the mean and apply the orthogonal decomposition into the range of \(P_\mathcal Q\) and its orthogonal complement.
\end{proof}

\begin{figure}[t]
\centering
\KMchaptergraphic[width=0.8496\textwidth]{martingale_packet_energy.pdf}
\caption{Energy carried by the mean packet and three successive martingale difference packets in a finite weighted example.}
\label{w08:extended:fig:martingale_energy}
\end{figure}

\begin{standardfact}[General conditional expectations]\label{w08:extended:record:039}
On a probability space, conditional expectation onto a sub sigma algebra is the orthogonal projector in \(L^2\). Nested sigma algebras satisfy the same tower law. Under the usual hypotheses, martingale convergence gives a limit in \(L^2\) and almost surely. Standard treatments include \cite{w08:Williams1991}.
\end{standardfact}

\FloatBarrier
\section{Gaussian transfer and Hermite packets}\label{w08:extended:section:07}\label{w08:extended:sec:ou_hermite}

Let \(\gamma\) be the standard Gaussian probability measure on \(\RR\). For \(t\geq0\), define the Ornstein--Uhlenbeck transfer
\[
(\Ocal_t f)(x)
=
\int_\RR
f\left(
\e^{-t}x+\sqrt{1-\e^{-2t}}\,y
\right)
\gamma(\dd y).
\]
Let \(H_n\) be the probabilists' Hermite polynomial defined by
\[
\exp\left(ux-\frac{u^2}{2}\right)
=
\sum_{n=0}^\infty H_n(x)\frac{u^n}{n!},
\]
and set \(h_n=H_n/\sqrt{n!}\).

\begin{theorem}[Ornstein--Uhlenbeck semigroup]\label{w08:extended:record:040}\label{w08:extended:thm:ou_semigroup}
The operators \((\Ocal_t)_{t\geq0}\) form a positive Markov contraction semigroup on \(L^p(\gamma)\) for every \(1\leq p\leq\infty\). On \(L^2(\gamma)\), the semigroup is self-adjoint and
\[
\Ocal_t h_n=\e^{-nt}h_n.
\]
The family \((h_n)_{n\geq0}\) is an orthonormal basis of \(L^2(\gamma)\).
\end{theorem}

\begin{proof}
Positivity and preservation of constants follow from the integral formula. If \(X\) and \(Y\) are independent standard Gaussian variables, then
\[
\e^{-s}
\left(
\e^{-t}x+\sqrt{1-\e^{-2t}}X
\right)
+
\sqrt{1-\e^{-2s}}Y
\]
has the same distribution as
\[
\e^{-(s+t)}x
+
\sqrt{1-\e^{-2(s+t)}}Z
\]
with \(Z\) standard Gaussian. This proves the semigroup law. Jensen's inequality and invariance of \(\gamma\) give the \(L^p\) contraction. The joint Gaussian pair
\[
\left(
X,
\e^{-t}X+\sqrt{1-\e^{-2t}}Y
\right)
\]
is symmetric under interchange, which proves self adjointness.

Apply \(\Ocal_t\) to the Hermite generating function. Gaussian integration gives
\[
\begin{aligned}
\Ocal_t
\exp\left(ux-\frac{u^2}{2}\right)
&=
\exp\left(
\e^{-t}ux-
\frac{\e^{-2t}u^2}{2}
\right)\\
&=
\sum_{n=0}^\infty
\e^{-nt}H_n(x)\frac{u^n}{n!}.
\end{aligned}
\]
Comparison of coefficients proves the eigenvalue formula. The same generating function shows
\[
\int H_mH_n\dd\gamma=n!\delta_{mn}.
\]
The Hermite polynomials span all polynomials, and polynomials are dense in \(L^2(\gamma)\). Hence the normalized family is an orthonormal basis. See \cite{w08:Janson1997} for the general Gaussian Hilbert space setting.
\end{proof}

\begin{corollary}[Hermite packet reconstruction]\label{w08:extended:record:041}\label{w08:extended:cor:hermite_packets}
Let \(P_n\) be the orthogonal projection onto \(\CC h_n\). Then
\[
I=\sum_{n=0}^\infty P_n
\]
in the strong operator topology and
\[
\Ocal_t
=
\sum_{n=0}^\infty\e^{-nt}P_n.
\]
For \(f\in L^2(\gamma)\),
\[
\norm{\Ocal_t f}_2^2
=
\sum_{n=0}^\infty
\e^{-2nt}\norm{P_nf}_2^2.
\]
\end{corollary}

\begin{proof}
Apply Parseval's identity and the eigenvalue formula in \cref{w08:extended:thm:ou_semigroup}.
\end{proof}

\begin{proposition}[Generator and Dirichlet form]\label{w08:extended:record:042}\label{w08:extended:prop:ou_generator}
On the polynomial subspace, the infinitesimal generator of \((\Ocal_t)\) is the differential operator
\[
\Lcal f=f''-xf'.
\]
It satisfies
\[
\Lcal h_n=-nh_n.
\]
For every polynomial \(f\),
\[
\ip{-\Lcal f}{f}_{L^2(\gamma)}
=
\int_\RR\abs{f'(x)}^2\gamma(\dd x).
\]
\end{proposition}

\begin{proof}
Write
\[
\rho_t=\e^{-t}=1-t+O(t^2),
\qquad
\sigma_t^2=1-\e^{-2t}=2t+O(t^2).
\]
For a polynomial \(f\), Taylor expansion at \(x\) and Gaussian integration give
\[
\begin{aligned}
\Ocal_tf(x)
={}&f(x)
+f'(x)(\rho_t-1)x
+\frac12f''(x)\sigma_t^2
+o(t)\\
={}&f(x)+t\bigl(f''(x)-xf'(x)\bigr)+o(t).
\end{aligned}
\]
Every omitted term is a polynomial in the Gaussian variable multiplied by a quantity that is \(o(t)\), so the expansion may be integrated term by term. Therefore
\[
\left.\frac{\dd}{\dd t}\Ocal_tf\right|_{t=0}
=f''-xf'.
\]
The Hermite eigenvalue identity also follows by differentiating
\(
\Ocal_th_n=\e^{-nt}h_n
\)
at zero. Gaussian integration by parts gives
\[
\int_\RR f'(x)\overline{g(x)}\gamma(\dd x)
=
\int_\RR f(x)\overline{xg(x)-g'(x)}\gamma(\dd x).
\]
Set \(g=f'\) and rearrange.
\end{proof}

\begin{corollary}[Gaussian spectral gap]\label{w08:extended:record:043}\label{w08:extended:cor:ou_spectral_gap}
If \(f\in L^2(\gamma)\) has mean zero, then
\[
\norm{\Ocal_tf}_2
\leq
\e^{-t}\norm f_2.
\]
For every polynomial \(f\),
\[
\Var_\gamma(f)
\leq
\int_\RR\abs{f'(x)}^2\gamma(\dd x).
\]
\end{corollary}

\begin{proof}
A mean zero function has no \(h_0\) component, so every surviving Hermite multiplier is at most \(\e^{-t}\). For a polynomial
\[
f-\Exp_\gamma f=\sum_{n\geq1}c_nh_n.
\]
Then
\[
\Var_\gamma(f)=\sum_{n\geq1}\abs{c_n}^2
\leq
\sum_{n\geq1}n\abs{c_n}^2
=
\ip{-\Lcal f}{f}.
\]
Apply \cref{w08:extended:prop:ou_generator}.
\end{proof}

\begin{corollary}[Fractional Hermite transfer]\label{w08:extended:record:044}\label{w08:extended:cor:fractional_hermite}
Let \(-\Lcal\) be the nonnegative Ornstein--Uhlenbeck number operator with
\[
-\Lcal h_n=nh_n.
\]
For every \(\alpha>0\),
\[
\e^{-t(-\Lcal)^\alpha}f
=
\sum_{n=0}^\infty
\e^{-tn^\alpha}P_nf.
\]
This is a contraction semigroup on \(L^2(\gamma)\).
\end{corollary}

\begin{proof}
The spectral theorem applies to the orthonormal Hermite basis. Every multiplier has modulus at most one and obeys the scalar semigroup law.
\end{proof}

\begin{figure}[t]
\centering
\KMchaptergraphic[width=0.7787\textwidth]{ou_hermite.pdf}
\caption{Hermite packet multipliers for the Ornstein--Uhlenbeck semigroup and two fractional powers of its number operator.}
\label{w08:extended:fig:ou_hermite}
\end{figure}

\FloatBarrier
\section{Bayesian transfer and evidence packets}\label{w08:extended:section:08}\label{w08:extended:sec:bayesian_transfer}

Let
\[
\Delta_{n-1}
=
\left\{p\in\RR^n:
p_i\geq0,
\quad
\sum_ip_i=1
\right\}
\]
be the probability simplex. Let \(\lambda\in[0,\infty)^n\) have positive evidence
\[
Z_\lambda(p)=\sum_i\lambda_ip_i.
\]
The Bayesian transfer is
\[
\Bcal_\lambda(p)
=
\frac{\lambda\odot p}{Z_\lambda(p)}.
\]

\begin{proposition}[Scale invariance and composition]\label{w08:extended:record:045}\label{w08:extended:prop:bayes_composition}
For every \(c>0\),
\[
\Bcal_{c\lambda}=\Bcal_\lambda.
\]
If all relevant evidences are positive, then
\[
\Bcal_\mu(\Bcal_\lambda(p))
=
\Bcal_{\lambda\odot\mu}(p).
\]
\end{proposition}

\begin{proof}
A common likelihood scale cancels between the numerator and denominator. In the second identity, the first evidence appears in both the numerator and the denominator of the second update and cancels.
\end{proof}

Let \(I=I_1\sqcup\cdots\sqcup I_m\) be a partition. Define packet evidences
\[
Z_\alpha
=
\sum_{i\in I_\alpha}\lambda_ip_i.
\]
For \(Z_\alpha>0\), define
\[
m_\alpha=\frac{Z_\alpha}{\sum_\beta Z_\beta},
\qquad
q_{\alpha,i}=\frac{\lambda_ip_i}{Z_\alpha}
\quad(i\in I_\alpha).
\]
Packets with zero evidence receive posterior mass zero.

\begin{theorem}[Bayesian packet reconstruction]\label{w08:extended:record:046}\label{w08:extended:thm:bayesian_packet_reconstruction}
The posterior is the disjoint packet synthesis
\[
\Bcal_\lambda(p)
=
\sum_{\alpha:Z_\alpha>0}
m_\alpha q_\alpha.
\]
The local shape \(q_\alpha\) depends only on the prior and likelihood inside packet \(I_\alpha\). Coupling between different packets occurs through the normalization of the packet evidences.
\end{theorem}

\begin{proof}
For \(i\in I_\alpha\),
\[
m_\alpha q_{\alpha,i}
=
\frac{Z_\alpha}{\sum_\beta Z_\beta}
\frac{\lambda_ip_i}{Z_\alpha}
=
\frac{\lambda_ip_i}{Z_\lambda(p)}.
\]
The packet supports are disjoint.
\end{proof}

\begin{theorem}[Likelihood perturbation]\label{w08:extended:record:047}\label{w08:extended:thm:likelihood_perturbation}
Let \(\lambda,\mu\geq0\) have positive evidences under a fixed prior \(p\). Set
\[
d_p(\lambda,\mu)
=
\sum_i\abs{\lambda_i-\mu_i}p_i.
\]
Then
\[
\norm{\Bcal_\lambda(p)-\Bcal_\mu(p)}_1
\leq
\frac{2d_p(\lambda,\mu)}
{\max\{Z_\lambda(p),Z_\mu(p)\}}.
\]
\end{theorem}

\begin{proof}
Add and subtract \(\mu\odot p/Z_\lambda(p)\). This gives
\[
\norm{\Bcal_\lambda(p)-\Bcal_\mu(p)}_1
\leq
\frac{2d_p(\lambda,\mu)}{Z_\lambda(p)}.
\]
Interchanging \(\lambda\) and \(\mu\) gives the same estimate with \(Z_\mu(p)\). Take the smaller of the two upper bounds.
\end{proof}

\begin{theorem}[Stability with respect to the prior]\label{w08:extended:record:048}\label{w08:extended:thm:prior_stability}
Assume
\[
0<a\leq\lambda_i\leq b
\]
for every \(i\). Then
\[
\norm{\Bcal_\lambda(p)-\Bcal_\lambda(q)}_1
\leq
\frac{2b}{a}\norm{p-q}_1
\]
for all priors \(p,q\in\Delta_{n-1}\).
\end{theorem}

\begin{proof}
The evidences are at least \(a\). Add and subtract \(\lambda\odot q/Z_\lambda(p)\). The numerator difference is at most \(b\norm{p-q}_1\), and the evidence difference has the same bound. The two terms give the stated constant.
\end{proof}

\begin{figure}[t]
\centering
\KMchaptergraphic[width=0.8496\textwidth]{bayesian_packets.pdf}
\caption{A prior and posterior on two coarse packets. The likelihood is constant in the first packet and varies inside the second, so only the second local conditional distribution changes.}
\label{w08:extended:fig:bayesian_packets}
\end{figure}

\FloatBarrier
\section{Bayesian coarsening and finite sufficiency}\label{w08:extended:section:09}\label{w08:extended:sec:bayesian_sufficiency}

A fixed coarse description will be called sufficient when it reproduces the coarse posterior masses for every positive prior and leaves the conditional distribution inside every packet unchanged. This excludes a coarse rule that hides an unrecorded local update.

Let \(C\) send a fine probability vector to its block masses
\[
(Cp)_\alpha
=
\sum_{i\in I_\alpha}p_i.
\]
Assume first that every block mass is positive. Write
\[
r_{\alpha,i}
=
\frac{p_i}{(Cp)_\alpha}
\]
for the prior conditional distribution inside packet \(I_\alpha\). Define the prior dependent packet average likelihood
\[
\overline\lambda_\alpha(p)
=
\sum_{i\in I_\alpha}\lambda_ir_{\alpha,i}.
\]

\begin{theorem}[Exact two stage Bayesian update]\label{w08:extended:record:049}\label{w08:extended:thm:two_stage_bayes}
For every strictly positive prior,
\[
C\Bcal_\lambda(p)
=
\Bcal_{\overline\lambda(p)}(Cp).
\]
For every packet with \(\overline\lambda_\alpha(p)>0\), the posterior conditional distribution is
\[
q_{\alpha,i}
=
\frac{\lambda_ir_{\alpha,i}}
{\overline\lambda_\alpha(p)}.
\]
A packet with zero average likelihood has zero posterior mass. Thus a fine Bayesian update consists of a coarse update by packet average likelihoods followed by independent local updates inside the packets that survive.
\end{theorem}

\begin{proof}
The posterior mass of packet \(I_\alpha\) is
\[
\frac{\sum_{i\in I_\alpha}\lambda_ip_i}
{\sum_j\lambda_jp_j}
=
\frac{(Cp)_\alpha\overline\lambda_\alpha(p)}
{\sum_\beta(Cp)_\beta\overline\lambda_\beta(p)}.
\]
This is the coarse Bayesian formula. Dividing the fine posterior coordinates by the packet mass gives the local formula.
\end{proof}

\begin{theorem}[Characterization of fixed coarse sufficiency]\label{w08:extended:record:050}\label{w08:extended:thm:bayesian_sufficiency}
Assume \(\lambda_i>0\) for every state. The following conditions are equivalent.
\begin{enumerate}
\item There is a positive coarse likelihood \(\ell\in(0,\infty)^m\) such that
\[
C\Bcal_\lambda(p)
=
\Bcal_\ell(Cp)
\]
for every strictly positive prior \(p\), and the posterior conditional distribution inside every packet equals its prior conditional distribution.
\item The likelihood is constant on every packet.
\end{enumerate}
When these conditions hold, \(\ell_\alpha\) can be chosen as the common value of \(\lambda\) on \(I_\alpha\), and it is unique up to a common positive scale.
\end{theorem}

\begin{proof}
If \(\lambda\) is constant on each packet, \cref{w08:extended:thm:two_stage_bayes} has packet averages independent of the prior and its local posterior formula gives \(q_\alpha=r_\alpha\). This proves the first condition.

Conversely, fix any strictly positive prior. Equality of the local posterior and prior conditionals gives
\[
\frac{\lambda_i r_{\alpha,i}}
{\overline\lambda_\alpha(p)}
=
r_{\alpha,i}
\]
for every \(i\in I_\alpha\). Positivity of the conditional prior implies
\[
\lambda_i=\overline\lambda_\alpha(p)
\]
for every state in the packet. Thus the likelihood is constant on every packet. If two positive coarse likelihoods define the same update for every positive coarse prior, comparison of any two posterior odds shows that their coordinate ratios agree. Hence they differ only by a common positive factor.
\end{proof}

\begin{theorem}[Coarsest fixed sufficient partition]\label{w08:extended:record:051}\label{w08:extended:thm:coarsest_bayesian_partition}
Let \(\mathcal L\) be a nonempty family of strictly positive likelihood vectors. Define
\[
i\sim_{\mathcal L}j
\quad\Longleftrightarrow\quad
\lambda_i=\lambda_j
\quad\hbox{for every }\lambda\in\mathcal L.
\]
Let \(\mathcal Q_{\mathcal L}\) be the partition into equivalence classes. A partition \(\mathcal Q\) gives a fixed coarse sufficient description in the sense of \cref{w08:extended:thm:bayesian_sufficiency} for every \(\lambda\in\mathcal L\) if and only if every block of \(\mathcal Q\) is contained in a block of \(\mathcal Q_{\mathcal L}\). Hence \(\mathcal Q_{\mathcal L}\) is the unique coarsest partition with this property.
\end{theorem}

\begin{proof}
Apply \cref{w08:extended:thm:bayesian_sufficiency} to every likelihood in the family. A fixed sufficient description exists exactly when each likelihood is constant on every block of \(\mathcal Q\). This is equivalent to every block of \(\mathcal Q\) being contained in one common level set of the family. The equivalence class partition is itself admissible, and every other admissible partition refines it.
\end{proof}

\begin{definition}[Within packet information loss]\label{w08:extended:record:052}
For a prior \(p\), define
\[
\eta_i(p)
=
\lambda_i-\overline\lambda_\alpha(p)
\quad\hbox{when }i\in I_\alpha.
\]
Then
\[
\sum_{i\in I_\alpha}r_{\alpha,i}\eta_i(p)=0.
\]
\end{definition}

\begin{proposition}[Exact local distortion]\label{w08:extended:record:053}\label{w08:extended:prop:local_bayes_distortion}
For every packet with positive mass and evidence,
\[
q_{\alpha,i}-r_{\alpha,i}
=
\frac{r_{\alpha,i}\eta_i(p)}
{\overline\lambda_\alpha(p)}.
\]
Consequently,
\[
\norm{q_\alpha-r_\alpha}_1
=
\frac{
\sum_{i\in I_\alpha}r_{\alpha,i}\abs{\eta_i(p)}
}{\overline\lambda_\alpha(p)}.
\]
If \(\lambda\) is positive on the packet, then
\[
\norm{q_\alpha-r_\alpha}_1
\leq
\frac{\osc_{I_\alpha}(\lambda)}
{\min_{i\in I_\alpha}\lambda_i}.
\]
\end{proposition}

\begin{proof}
Subtract \(r_{\alpha,i}\) from the local posterior formula in \cref{w08:extended:thm:two_stage_bayes}. The norm identity follows because the factor multiplying \(\eta_i\) is nonnegative. The last estimate uses
\[
\sum_i r_{\alpha,i}\abs{\eta_i}
\leq
\osc_{I_\alpha}(\lambda)
\]
and \(\overline\lambda_\alpha(p)\geq\min_{I_\alpha}\lambda\).
\end{proof}

\begin{theorem}[Approximate coarse Bayesian rule]\label{w08:extended:record:054}\label{w08:extended:thm:approximate_coarse_bayes}
Choose one positive number \(\ell_\alpha\) for every packet and define the block constant fine likelihood
\[
\widetilde\lambda_i=\ell_\alpha
\quad(i\in I_\alpha).
\]
Then
\[
\norm{
C\Bcal_\lambda(p)-\Bcal_\ell(Cp)
}_1
\leq
\frac{
2\sum_i p_i\abs{\lambda_i-\widetilde\lambda_i}
}{
\max\{Z_\lambda(p),Z_{\widetilde\lambda}(p)\}
}.
\]
\end{theorem}

\begin{proof}
Block constancy gives
\[
C\Bcal_{\widetilde\lambda}(p)
=
\Bcal_\ell(Cp).
\]
Aggregation is an \(\ell^1\) contraction. Apply \cref{w08:extended:thm:likelihood_perturbation} to the two fine posteriors and then aggregate.
\end{proof}

\begin{definition}[Relative information]\label{w08:extended:record:055}
For probability vectors \(q\) and \(p\), define
\[
D(q\Vert p)
=
\sum_iq_i\log\frac{q_i}{p_i}.
\]
The convention is \(0\log0=0\). A term with \(q_i>0\) and \(p_i=0\) has value \(+\infty\).
\end{definition}

\begin{theorem}[Exact information decomposition]\label{w08:extended:record:056}\label{w08:extended:thm:bayesian_information_chain}
Let \(p\) and \(q\) be probability vectors on a finite partition \((I_\alpha)_\alpha\), and assume \(q_i=0\) whenever \(p_i=0\). Let
\[
m=Cp,
\qquad
n=Cq,
\]
and let \(p_\alpha\) and \(q_\alpha\) be the conditional distributions inside packet \(I_\alpha\) whenever the corresponding mass is positive. Then
\[
D(q\Vert p)
=
D(n\Vert m)
+
\sum_{\alpha:n_\alpha>0}
 n_\alpha D(q_\alpha\Vert p_\alpha).
\]
The first term is the information retained by the coarse masses. The second term is the exact information carried by changes inside the packets.
\end{theorem}

\begin{proof}
For \(i\in I_\alpha\), write
\[
p_i=m_\alpha p_{\alpha,i},
\qquad
q_i=n_\alpha q_{\alpha,i}.
\]
Then
\[
\log\frac{q_i}{p_i}
=
\log\frac{n_\alpha}{m_\alpha}
+
\log\frac{q_{\alpha,i}}{p_{\alpha,i}}.
\]
Multiply by \(q_i\), sum first inside each packet, and then sum over the packets. This is the finite relative entropy chain rule. Standard information theoretic treatments include \cite{w08:CoverThomas2006}.
\end{proof}

\begin{corollary}[Coarse data processing and equality]\label{w08:extended:record:057}\label{w08:extended:cor:coarse_data_processing}
Under the assumptions of \cref{w08:extended:thm:bayesian_information_chain},
\[
D(Cq\Vert Cp)
\leq
D(q\Vert p).
\]
Equality holds if and only if
\[
q_\alpha=p_\alpha
\]
for every packet with positive posterior mass.
\end{corollary}

\begin{proof}
Every conditional relative information term in \cref{w08:extended:thm:bayesian_information_chain} is nonnegative. It vanishes exactly when the two conditional distributions agree.
\end{proof}

\begin{corollary}[Information created by a Bayesian update]\label{w08:extended:record:058}\label{w08:extended:cor:bayesian_information_gain}
Let \(q=\Bcal_\lambda(p)\) with positive likelihood and positive prior. Then
\[
D(q\Vert p)
=
\sum_iq_i\log\lambda_i
-
\log Z_\lambda(p).
\]
Inside a packet,
\[
D(q_\alpha\Vert r_\alpha)
=
\sum_{i\in I_\alpha}
q_{\alpha,i}
\log\frac{\lambda_i}{\overline\lambda_\alpha(p)}.
\]
Hence
\[
D(q_\alpha\Vert r_\alpha)
\leq
\log
\frac{\max_{i\in I_\alpha}\lambda_i}
{\min_{i\in I_\alpha}\lambda_i}.
\]
\end{corollary}

\begin{proof}
The posterior ratio is
\[
\frac{q_i}{p_i}
=
\frac{\lambda_i}{Z_\lambda(p)}.
\]
The local ratio is
\[
\frac{q_{\alpha,i}}{r_{\alpha,i}}
=
\frac{\lambda_i}{\overline\lambda_\alpha(p)}.
\]
Insert these identities into the definition of relative entropy. The final estimate follows because both \(\lambda_i\) and the packet average lie between the packet minimum and maximum.
\end{proof}

\begin{corollary}[Information criterion for local sufficiency]\label{w08:extended:record:059}\label{w08:extended:cor:information_sufficiency}
For a fixed positive likelihood, the within packet term in \cref{w08:extended:thm:bayesian_information_chain} vanishes for every positive prior if and only if the likelihood is constant on every packet.
\end{corollary}

\begin{proof}
If the likelihood is block constant, every local posterior equals its local prior. Conversely, choose any positive prior. Vanishing relative entropy gives \(q_\alpha=r_\alpha\). The local posterior formula then forces all likelihood values in that packet to equal their packet average. Repeat for every packet.
\end{proof}

\begin{figure}[t]
\centering
\KMchaptergraphic[width=0.8496\textwidth]{bayesian_information_split.pdf}
\caption{Relative information separated into a coarse packet contribution and conditional contributions inside the packets.}
\label{w08:extended:fig:bayesian_information_split}
\end{figure}

\begin{remark}\label{w08:extended:record:060}
The exact coarse likelihood in \cref{w08:extended:thm:two_stage_bayes} depends on the conditional prior inside each packet. \Cref{w08:extended:thm:bayesian_sufficiency} identifies when that dependence disappears. \Cref{w08:extended:thm:bayesian_information_chain} measures what is lost when only the coarse posterior masses are retained.
\end{remark}

\FloatBarrier
\section{Bayesian flows and hidden Markov recursion}\label{w08:extended:section:10}\label{w08:extended:sec:bayesian_flows}

Fix a score vector \(g\in\RR^n\). For \(t\geq0\), define
\[
\Phi_t(p)_i
=
\frac{\e^{tg_i}p_i}
{\sum_j\e^{tg_j}p_j}.
\]

\begin{theorem}[Bayesian flow and replicator equation]\label{w08:extended:record:061}\label{w08:extended:thm:bayesian_flow}
The maps \(\Phi_t\) form a nonlinear semigroup:
\[
\Phi_{s+t}=\Phi_s\circ\Phi_t.
\]
Every coordinate satisfies
\[
\frac{\dd}{\dd t}p_i(t)
=
\bigl(g_i-\ip{g}{p(t)}\bigr)p_i(t).
\]
The support of \(p(t)\) is independent of \(t\), and for any two coordinates in the support,
\[
\frac{p_i(t)}{p_j(t)}
=
\e^{t(g_i-g_j)}
\frac{p_i(0)}{p_j(0)}.
\]
\end{theorem}

\begin{proof}
The semigroup law follows from multiplication of the likelihoods \(\e^{sg}\) and \(\e^{tg}\). Differentiating the normalized formula gives the replicator equation. A coordinate that starts at zero remains zero, while a positive coordinate remains positive. Dividing two explicit coordinate formulas gives the odds identity.
\end{proof}

\begin{theorem}[Evidence cumulants and score monotonicity]\label{w08:extended:record:062}\label{w08:extended:thm:evidence_cumulants}
Set
\[
\psi(t)
=
\log\left(
\sum_i\e^{tg_i}p_i(0)
\right).
\]
Then
\[
\psi'(t)=\ip{g}{p(t)},
\qquad
\psi''(t)=\Var_{p(t)}(g)\geq0.
\]
Consequently,
\[
\frac{\dd}{\dd t}\ip{g}{p(t)}
=
\Var_{p(t)}(g).
\]
\end{theorem}

\begin{proof}
Differentiate the log normalizing constant once and twice. The second derivative is the centered second moment under the tilted distribution.
\end{proof}

\begin{corollary}[Concentration on the maximal score packet]\label{w08:extended:record:063}\label{w08:extended:cor:bayes_flow_concentration}
Let
\[
G=\max\{g_i:p_i(0)>0\}
\]
and let \(M\) be the set of supported indices with score \(G\). If \(M\) is the full support, then the conclusion below is immediate. Otherwise, suppose
\[
\delta
=
\min\{G-g_i:p_i(0)>0,
\quad i\notin M\}>0.
\]
Then
\[
1-\sum_{i\in M}p_i(t)
\leq
\frac{1-p_M(0)}{p_M(0)}\e^{-\delta t},
\]
where \(p_M(0)=\sum_{i\in M}p_i(0)\).
\end{corollary}

\begin{proof}
Factor \(\e^{tG}\) from the normalizing constant. The total weight outside \(M\) is at most \((1-p_M(0))\e^{-\delta t}\), while the weight on \(M\) is \(p_M(0)\).
\end{proof}

\begin{figure}[t]
\centering
\KMchaptergraphic[width=0.7757\textwidth]{bayesian_flow.pdf}
\caption{A finite Bayesian flow. Mass concentrates on the states with the largest score, while every relative odds ratio follows an exact exponential law.}
\label{w08:extended:fig:bayesian_flow}
\end{figure}

\subsection{Prediction and update}

Let \(K\) be column stochastic and let \(\lambda^{(r)}\) be the likelihood of the \(r\)th observation. The hidden Markov filter is
\[
\widehat p_r=Kp_{r-1},
\qquad
p_r=\Bcal_{\lambda^{(r)}}(\widehat p_r).
\]
A standard account of finite hidden Markov models appears in \cite{w08:Rabiner1989}.

\begin{proposition}[Simplex preservation]\label{w08:extended:record:064}\label{w08:extended:prop:hmm_preservation}
Suppose \(p_{r-1}\) is a probability vector and the new evidence is positive. Prediction produces the probability vector \(\widehat p_r\), and normalization produces the probability vector \(p_r\).
\end{proposition}

\begin{proof}
Column stochasticity preserves nonnegativity and total mass. Bayesian normalization then preserves the same properties.
\end{proof}

\begin{theorem}[One step filter stability]\label{w08:extended:record:065}\label{w08:extended:thm:hmm_stability}
Let \(K\) and \(\widetilde K\) be column stochastic. Assume
\[
0<a\leq\lambda_i\leq b.
\]
Then
\[
\norm{
\Bcal_\lambda(Kp)-\Bcal_\lambda(\widetilde Kq)
}_1
\leq
\frac{2b}{a}
\left(
\norm{p-q}_1
+
\norm{K-\widetilde K}_{1\to1}
\right).
\]
\end{theorem}

\begin{proof}
Apply \cref{w08:extended:thm:prior_stability} to \(Kp\) and \(\widetilde Kq\). Then use
\[
\norm{Kp-\widetilde Kq}_1
\leq
\norm{K(p-q)}_1
+
\norm{(K-\widetilde K)q}_1
\]
and the stochastic contraction property.
\end{proof}

\begin{example}[Beta binomial transfer]\label{w08:extended:record:066}
A beta prior with parameters \((a,b)\) and binomial data containing \(s\) successes in \(n\) trials gives the posterior parameters
\[
(a+s,b+n-s).
\]
The update is additive in the two exponent coordinates. This is a finite-dimensional conjugate realization of likelihood composition. Standard Bayesian references include \cite{w08:BernardoSmith1994}.
\end{example}

\FloatBarrier
\section{Fractional functional calculus}\label{w08:extended:section:11}\label{w08:extended:sec:fractional}

Let \(H\) be a finite-dimensional Hilbert space and let \(L=L^*\geq0\). Write its spectral resolution as
\[
L=\sum_j\lambda_jP_j.
\]
For \(\alpha>0\), define
\[
L^\alpha
=
\sum_j\lambda_j^\alpha P_j
\]
and
\[
T_\alpha(t)
=
\e^{-tL^\alpha}
=
\sum_j\e^{-t\lambda_j^\alpha}P_j.
\]

\begin{theorem}[Fractional packet calculus]\label{w08:extended:record:067}\label{w08:extended:thm:fractional_packet_calculus}
For \(\alpha,\beta>0\),
\[
L^\alpha L^\beta=L^{\alpha+\beta}.
\]
For \(s,t\geq0\),
\[
T_\alpha(s)T_\alpha(t)=T_\alpha(s+t).
\]
Every spectral packet \(P_jH\) reduces \(L^\alpha\) and \(T_\alpha(t)\).
\end{theorem}

\begin{proof}
The claims hold on each spectral packet and the projectors are mutually orthogonal.
\end{proof}

\begin{theorem}[Balakrishnan formula in finite dimension]\label{w08:extended:record:068}\label{w08:extended:thm:balakrishnan}
For \(0<\alpha<1\),
\[
L^\alpha
=
\frac{\sin(\pi\alpha)}{\pi}
\int_0^\infty
s^{\alpha-1}L(sI+L)^{-1}
\dd s.
\]
The integral converges in operator norm.
\end{theorem}

\begin{proof}
It is enough to prove the formula on an eigenvector with eigenvalue \(x\geq0\). For \(x>0\), the substitution \(s=xu\) gives
\[
\frac{\sin(\pi\alpha)}{\pi}
\int_0^\infty
s^{\alpha-1}\frac{x}{s+x}\dd s
=x^\alpha
\frac{\sin(\pi\alpha)}{\pi}
\int_0^\infty\frac{u^{\alpha-1}}{1+u}\dd u
=x^\alpha.
\]
The value at \(x=0\) is zero. There are finitely many eigenvalues, so the operator integral converges. This is the finite spectral form of the fractional power construction in \cite{w08:Balakrishnan1960}.
\end{proof}

\begin{theorem}[Exact fractional naturality]\label{w08:extended:record:069}\label{w08:extended:thm:exact_fractional_naturality}
Let \(L_f\) and \(L_c\) be finite-dimensional positive self-adjoint operators and let \(C\) satisfy
\[
CL_f=L_cC.
\]
Then, for every \(\alpha>0\) and \(t\geq0\),
\[
CL_f^\alpha=L_c^\alpha C
\]
and
\[
C\e^{-tL_f^\alpha}
=
\e^{-tL_c^\alpha}C.
\]
\end{theorem}

\begin{proof}
The union of the two finite spectra is a finite set. There is a polynomial that agrees with \(x^\alpha\) on that set, and another polynomial that agrees with \(\e^{-tx^\alpha}\). Exact intertwining passes to every polynomial by induction.
\end{proof}

\begin{theorem}[Fractional defect bound]\label{w08:extended:record:070}\label{w08:extended:thm:fractional_defect}
Let \(0<\alpha<1\). Suppose
\[
L_f\geq mI,
\qquad
L_c\geq mI
\]
for some \(m>0\). Define
\[
\Delta_L=CL_f-L_cC.
\]
Then
\[
\norm{CL_f^\alpha-L_c^\alpha C}
\leq
\alpha m^{\alpha-1}\norm{\Delta_L}.
\]
Consequently,
\[
\norm{
C\e^{-tL_f^\alpha}
-
\e^{-tL_c^\alpha}C
}
\leq
\alpha t m^{\alpha-1}\norm{\Delta_L}.
\]
\end{theorem}

\begin{proof}
Set
\[
R_f(s)=(sI+L_f)^{-1},
\qquad
R_c(s)=(sI+L_c)^{-1}.
\]
The resolvent identity gives
\[
CR_f(s)-R_c(s)C
=
-R_c(s)\Delta_LR_f(s).
\]
Since \(LR=I-sR\),
\[
CL_fR_f(s)-L_cR_c(s)C
=
sR_c(s)\Delta_LR_f(s).
\]
Insert this into \cref{w08:extended:thm:balakrishnan}. The spectral lower bound gives
\[
\norm{R_f(s)},\norm{R_c(s)}
\leq
\frac{1}{s+m}.
\]
Therefore
\[
\begin{aligned}
\norm{CL_f^\alpha-L_c^\alpha C}
&\leq
\frac{\sin(\pi\alpha)}{\pi}
\norm{\Delta_L}
\int_0^\infty
\frac{s^\alpha}{(s+m)^2}\dd s\\
&=
\alpha m^{\alpha-1}\norm{\Delta_L}.
\end{aligned}
\]
The semigroup estimate follows from \cref{w08:extended:thm:duhamel_defect}, applied to the contraction generators \(-L_f^\alpha\) and \(-L_c^\alpha\).
\end{proof}

\begin{remark}\label{w08:extended:record:071}
The factor \(m^{\alpha-1}\) records the singular behavior of \(x^\alpha\) near zero. Without a common positive lower bound, a uniform Lipschitz estimate of this form cannot be expected.
\end{remark}

\begin{standardfact}[Stable subordination]\label{w08:extended:record:072}\label{w08:extended:fact:stable_subordination}
Let \(0<\alpha<1\) and \(t>0\). There is a probability measure \(\eta_{\alpha,t}\) on \([0,\infty)\) such that
\[
\int_0^\infty \e^{-s\lambda}\eta_{\alpha,t}(\dd s)
=
\e^{-t\lambda^\alpha}
\]
for every \(\lambda\geq0\). Consequently, for a finite-dimensional positive self-adjoint operator,
\[
\e^{-tL^\alpha}
=
\int_0^\infty
\e^{-sL}\eta_{\alpha,t}(\dd s)
\]
in operator norm. The measures satisfy the convolution law
\[
\eta_{\alpha,s}*\eta_{\alpha,t}
=
\eta_{\alpha,s+t}.
\]
\end{standardfact}

The existence of \(\eta_{\alpha,t}\) follows from complete monotonicity of \(\e^{-t\lambda^\alpha}\). The operator identity is obtained by applying the scalar Laplace transform on every spectral packet. This is the finite spectral form of Bochner subordination. See \cite{w08:SchillingSongVondracek2012}.

\begin{theorem}[Poisson subordination]\label{w08:extended:record:073}\label{w08:extended:thm:poisson_subordination}
For \(t>0\),
\[
\e^{-t\sqrt L}
=
\frac{t}{2\sqrt\pi}
\int_0^\infty
s^{-3/2}
\e^{-t^2/(4s)}
\e^{-sL}
\dd s.
\]
The integral converges in operator norm.
\end{theorem}

\begin{proof}
On a spectral packet with eigenvalue \(\lambda\), the formula reduces to
\[
\e^{-t\sqrt\lambda}
=
\frac{t}{2\sqrt\pi}
\int_0^\infty
s^{-3/2}\e^{-t^2/(4s)-\lambda s}\dd s.
\]
This scalar identity follows from the Gaussian integral. Recombine the finitely many spectral packets.
\end{proof}

\begin{figure}[t]
\centering
\KMchaptergraphic[width=0.7893\textwidth]{fractional_multipliers.pdf}
\caption{Fractional semigroup multipliers at time one. Smaller exponents preserve more of the high spectral range.}
\label{w08:extended:fig:fractional_multipliers}
\end{figure}

\begin{remark}\label{w08:extended:record:074}
For sectorial and nonnormal operators, fractional powers require a resolvent or contour calculus together with domain control. The finite self-adjoint theory proved here does not remove those analytic requirements. A broader account appears in \cite{w08:SchillingSongVondracek2012}.
\end{remark}

\FloatBarrier
\section{Green operators and finite difference transfer}\label{w08:extended:section:12}\label{w08:extended:sec:green_pde}

Consider
\[
-u''=f
\quad\hbox{on }(0,1),
\qquad
u(0)=u(1)=0.
\]
The continuum Green kernel is
\[
G(x,y)=\min(x,y)-xy.
\]
Thus
\[
u(x)=\int_0^1G(x,y)f(y)\dd y.
\]

For \(n\) interior nodes, let
\[
h=\frac{1}{n+1},
\qquad
x_i=ih,
\]
and define
\[
L_h
=
\frac{1}{h^2}
\begin{pmatrix}
2&-1&&\\
-1&2&\ddots&\\
&\ddots&\ddots&-1\\
&&-1&2
\end{pmatrix}.
\]

\begin{theorem}[Exact nodal Green reconstruction]\label{w08:extended:record:075}\label{w08:extended:thm:nodal_green}
For \(1\leq i,j\leq n\),
\[
\frac{1}{h}(L_h^{-1})_{ij}
=
G(x_i,x_j).
\]
\end{theorem}

\begin{proof}
The inverse of the unscaled tridiagonal matrix has entry
\[
\frac{\min(i,j)(n+1-\max(i,j))}{n+1}.
\]
Multiplying by \(h^2\) and dividing by \(h\) gives
\[
h\min(i,j)
\left(1-\frac{\max(i,j)}{n+1}\right)
=
\min(x_i,x_j)-x_ix_j.
\]
\end{proof}

\begin{corollary}[Discrete Green quadrature]\label{w08:extended:record:076}\label{w08:extended:cor:discrete_green_quadrature}
If \(u^h\) solves
\[
L_hu^h=f^h,
\]
then every nodal value has the exact representation
\[
u_i^h
=
h\sum_{j=1}^nG(x_i,x_j)f_j^h.
\]
Thus the discrete Green operator is the nodal rectangle quadrature of the continuum Green kernel.
\end{corollary}

\begin{proof}
By \cref{w08:extended:thm:nodal_green},
\[
(L_h^{-1})_{ij}=hG(x_i,x_j).
\]
Multiply the inverse matrix by the source vector.
\end{proof}

\begin{proposition}[Discrete maximum bound]\label{w08:extended:record:077}\label{w08:extended:prop:discrete_inverse_bound}
The inverse \(L_h^{-1}\) has nonnegative entries and
\[
\norm{L_h^{-1}}_{\infty\to\infty}
=
\max_{1\leq i\leq n}
\frac{x_i(1-x_i)}{2}
\leq
\frac18.
\]
\end{proposition}

\begin{proof}
Nonnegativity follows from the entry formula in \cref{w08:extended:thm:nodal_green}. Let \(v_i=x_i(1-x_i)/2\). Since the second difference is exact on quadratics,
\[
L_hv=\one.
\]
Hence the \(i\)th row sum of \(L_h^{-1}\) is \(v_i\). For a nonnegative matrix, the infinity operator norm is the largest row sum.
\end{proof}

\begin{theorem}[Second-order Poisson solution error]\label{w08:extended:record:078}\label{w08:extended:thm:poisson_error}
Suppose \(u\in C^4[0,1]\) solves the Dirichlet problem above. Let
\[
f^h_i=f(x_i)
\]
and let \(u^h\) solve
\[
L_hu^h=f^h.
\]
Then
\[
\max_i\abs{u^h_i-u(x_i)}
\leq
\frac{h^2}{96}
\norm{u^{(4)}}_\infty.
\]
\end{theorem}

\begin{proof}
Taylor expansion with remainder gives
\[
\norm{L_h(u(x_i))_i-f^h}_\infty
\leq
\frac{h^2}{12}\norm{u^{(4)}}_\infty.
\]
Apply \(L_h^{-1}\) and use \cref{w08:extended:prop:discrete_inverse_bound}.
\end{proof}

\begin{figure}[t]
\centering
\KMchaptergraphic[width=0.8006\textwidth]{green_kernel.pdf}
\caption{The continuum Dirichlet Green section and the scaled discrete inverse. The nodal values agree exactly.}
\label{w08:extended:fig:green_kernel}
\end{figure}

The discrete eigenpairs are
\[
\lambda_{k,h}
=
\frac{4}{h^2}
\sin^2\left(\frac{k\pi h}{2}\right),
\qquad
v_{k,h}(i)=\sin(k\pi x_i).
\]

\begin{theorem}[Low mode eigenvalue control]\label{w08:extended:record:079}\label{w08:extended:thm:low_mode}
For \(kh\leq1\),
\[
0\leq(k\pi)^2-\lambda_{k,h}
\leq
\frac{(k\pi)^4}{12}h^2.
\]
Consequently, for every fixed \(k\),
\[
\lambda_{k,h}=(k\pi)^2+O(h^2).
\]
\end{theorem}

\begin{proof}
Set \(x=k\pi h/2\). The condition \(kh\leq1\) gives \(0\leq x\leq\pi/2\). On this interval,
\[
\sin x\geq x-\frac{x^3}{6},
\]
so
\[
0\leq x^2-\sin^2x\leq\frac{x^4}{3}.
\]
Multiply by \(4/h^2\).
\end{proof}

\begin{corollary}[Heat and fractional mode transfer]\label{w08:extended:record:080}\label{w08:extended:cor:mode_transfer}
Let \(\lambda_k=(k\pi)^2\). For \(t\geq0\),
\[
0\leq
\e^{-t\lambda_{k,h}}-\e^{-t\lambda_k}
\leq
\frac{t(k\pi)^4}{12}h^2\e^{-t\lambda_{k,h}}.
\]
For \(0<\alpha\leq1\) and fixed \(k\),
\[
\lambda_{k,h}^\alpha
=
\lambda_k^\alpha+O(h^2)
\]
and
\[
\e^{-t\lambda_{k,h}^\alpha}
=
\e^{-t\lambda_k^\alpha}+O(th^2)
\]
uniformly for \(t\) in bounded intervals.
\end{corollary}

\begin{proof}
The ordinary heat estimate follows from the mean value theorem and \cref{w08:extended:thm:low_mode}. For fixed \(k\), the eigenvalues stay uniformly away from zero once \(h\) is small. The function \(x^\alpha\) is then Lipschitz on a common compact interval containing both eigenvalues. Apply the mean value theorem twice.
\end{proof}

Finite difference schemes and their stability theory are treated more broadly in \cite{w08:Strikwerda2004}. The present result uses the special one-dimensional Green structure to obtain an explicit constant.

\FloatBarrier
\section{Finite-state Feynman--Kac transfer}\label{w08:extended:section:13}\label{w08:extended:sec:feynman_kac}
\begin{interpretation}
The potential below is real. Its exponential is a potential weight in general, and a survival weight when the potential is nonnegative. This distinction does not change the finite transfer formula.
\end{interpretation}

Let \(K\) be column stochastic. Let \(V\) be a real potential on the states and let
\[
D_V=\diag(V).
\]
For functions written as columns, the backward Markov operator is \(K^T\).

\begin{theorem}[Discrete Feynman--Kac formula]\label{w08:extended:record:081}\label{w08:extended:thm:discrete_feynman_kac}
Define
\[
M_V=\diag(\e^{-V})K^T.
\]
For terminal data \(f\),
\[
(M_V^nf)_i
=
\Exp_i\left[
\exp\left(
-\sum_{r=0}^{n-1}V(X_r)
\right)
f(X_n)
\right].
\]
\end{theorem}

\begin{proof}
For one step,
\[
(M_Vf)_i
=
\e^{-V(i)}\sum_jK_{ji}f_j.
\]
Iterating expands the matrix product over all paths. The product of transition entries is the path probability, and the diagonal factors give the exponential potential weight.
\end{proof}

\begin{theorem}[Continuous-time finite-state formula]\label{w08:extended:record:082}\label{w08:extended:thm:continuous_feynman_kac}
Let \(Q\) be a finite Markov generator and let \((X_t)_{t\geq0}\) be the corresponding chain. Then
\[
\left(
\e^{t(Q^T-D_V)}f
\right)_i
=
\Exp_i\left[
\exp\left(
-\int_0^tV(X_s)\dd s
\right)
f(X_t)
\right].
\]
If \(V\geq v_0\), then
\[
\norm{\e^{t(Q^T-D_V)}}_{\infty\to\infty}
\leq
\e^{-v_0t}.
\]
\end{theorem}

\begin{proof}
Conditioning over the first small time interval gives the backward equation
\[
\dot u=(Q^T-D_V)u,
\qquad
u(0)=f.
\]
The finite system has a unique solution, namely the displayed matrix exponential. The expectation bound follows from
\[
\exp\left(-\int_0^tV(X_s)\dd s\right)
\leq
\e^{-v_0t}.
\]
This finite argument is the matrix form of the Feynman--Kac principle originating in \cite{w08:Kac1949}.
\end{proof}

\begin{theorem}[Alternating propagation and killing]\label{w08:extended:record:083}\label{w08:extended:thm:feynman_kac_product}
For every \(t\geq0\),
\[
\e^{t(Q^T-D_V)}
=
\lim_{n\to\infty}
\left(
\e^{-tD_V/n}\e^{tQ^T/n}
\right)^n
\]
in operator norm. Each finite product alternates one Markov propagation step with one diagonal survival weight.
\end{theorem}

\begin{proof}
Set \(B=-D_V\) and \(C=Q^T\). For bounded matrices,
\[
\e^{tB/n}\e^{tC/n}
=
I+\frac{t}{n}(B+C)+O(n^{-2})
\]
uniformly in operator norm. The standard telescoping comparison with
\(
(I+t(B+C)/n)^n
\)
shows that the product converges to \(\e^{t(B+C)}\). This is the displayed factor order, so the limit follows.
\end{proof}

\begin{corollary}[Positivity and composition]\label{w08:extended:record:084}\label{w08:extended:cor:feynman_kac_semigroup}
The operators
\[
F_V(t)=\e^{t(Q^T-D_V)}
\]
form a positive semigroup. If \(f\geq0\), then \(F_V(t)f\geq0\).
\end{corollary}

\begin{proof}
Both claims follow from the expectation formula.
\end{proof}

\FloatBarrier
\section{Schur--Feshbach elimination}\label{w08:extended:section:14}\label{w08:extended:sec:feshbach}

Let \(X=X_P\oplus X_Q\) and write
\[
A=
\begin{pmatrix}
A_{PP}&A_{PQ}\\
A_{QP}&A_{QQ}
\end{pmatrix}.
\]
For \(zI-A_{QQ}\) invertible, define
\[
\Sigma_P(z)
=
A_{PQ}(zI-A_{QQ})^{-1}A_{QP}
\]
and
\[
F_P(z)
=
zI-A_{PP}-\Sigma_P(z).
\]

\begin{theorem}[Schur--Feshbach resolvent]\label{w08:extended:record:085}\label{w08:extended:thm:feshbach_resolvent}
Assume \(zI-A_{QQ}\) is invertible. Then \(zI-A\) is invertible if and only if \(F_P(z)\) is invertible. In that case,
\[
P(zI-A)^{-1}P
=
F_P(z)^{-1}.
\]
In finite dimension,
\[
\det(zI-A)
=
\det(zI-A_{QQ})\det F_P(z).
\]
\end{theorem}

\begin{proof}
Set
\[
L_z=
\begin{pmatrix}
I&-A_{PQ}(zI-A_{QQ})^{-1}\\
0&I
\end{pmatrix}
\]
and
\[
S_z=
\begin{pmatrix}
F_P(z)&0\\
-A_{QP}&zI-A_{QQ}
\end{pmatrix}.
\]
Direct multiplication gives \(zI-A=L_zS_z\). The first factor is invertible. The claims follow from triangular inversion and the determinant of the second factor. This is the finite block form of the Feshbach reduction \cite{w08:Feshbach1958}.
\end{proof}

%
\begin{workednote}{Check the two-state example in the resolvent}
Keep the first coordinate of the exchange generator from the opening calculation. For real \(z>0\) the hidden block gives \((z+1)^{-1}\), and both couplings equal one. The Schur complement therefore gives
\[
 F_P(z)^{-1}=\left(z+1-\frac{1}{z+1}\right)^{-1}
 =\frac{z+1}{z(z+2)}=\frac{1}{2z}+\frac{1}{2(z+2)} .
\]
The last two fractions are the Laplace transforms of the constant \(1/2\) and the decaying term \(e^{-2t}/2\). Omitting the coupling would give just \(1/(z+1)\), which loses the constant term.
\end{workednote}

\subsection{Time domain memory}

For the homogeneous equation \(\dot x=Ax\), variation of constants gives
\[
x_Q(t)
=
\e^{tA_{QQ}}x_Q(0)
+
\int_0^t
\e^{(t-s)A_{QQ}}A_{QP}x_P(s)
\dd s.
\]
Substitution into the retained equation gives
\[
\begin{aligned}
\dot x_P(t)
={}&
A_{PP}x_P(t)
+
A_{PQ}\e^{tA_{QQ}}x_Q(0)\\
&+
\int_0^t
\Kcal(t-s)x_P(s)
\dd s,
\end{aligned}
\]
where
\[
\Kcal(t)
=
A_{PQ}\e^{tA_{QQ}}A_{QP}.
\]

\begin{theorem}[Memory and self energy]\label{w08:extended:record:086}\label{w08:extended:thm:memory_self_energy}
If \(z\) lies to the right of the spectrum of \(A_{QQ}\), then
\[
\int_0^\infty
\e^{-zt}\Kcal(t)\dd t
=
\Sigma_P(z).
\]
If, for constants \(M\geq0\) and \(\gamma>0\),
\[
\norm{\e^{tA_{QQ}}}
\leq
M\e^{-\gamma t},
\]
then
\[
\norm{\Kcal(t)}
\leq
M\norm{A_{PQ}}\norm{A_{QP}}\e^{-\gamma t}
\]
and
\[
\norm{\Kcal}_{L^1(0,\infty)}
\leq
\frac{M}{\gamma}
\norm{A_{PQ}}\norm{A_{QP}}.
\]
\end{theorem}

\begin{proof}
If \(X_Q=\{0\}\), the memory kernel and self-energy are both zero, so the identity is immediate. Otherwise write \(B=A_{QQ}\), which is a bounded operator on the hidden Banach space, and put \(s(B)=\max\operatorname{Re}\Spec(B)\). Choose a real \(\beta\) with \(s(B)<\beta<\operatorname{Re}z\). Spectral mapping and the spectral-radius formula give \(r(\e^B)=\e^{s(B)}<\e^\beta\), hence \(\norm{\e^{nB}}\leq M_\beta\e^{\beta n}\) for every integer \(n\geq0\), after increasing \(M_\beta\) to cover the finitely many initial values. Write \(t=n+r\), where \(0\leq r<1\). Then
\[
\norm{\e^{tB}}\leq M_\beta\exp(\norm B+\max(0,-\beta))\e^{\beta t}.
\]
Thus \(\e^{-zt}\e^{tB}\) is Bochner integrable and tends to zero. Integrating its derivative gives both inverse identities for \(R=\int_0^\infty\e^{-zt}\e^{tB}\dd t\), so \(R=(zI-B)^{-1}\). This is the bounded-generator growth principle in \cite[Chapter IV, Corollary 3.12]{w08:EngelNagel2000}. Multiplication by the coupling blocks gives the first identity. The remaining estimates follow directly from the assumed positive decay rate.
\end{proof}

%
\begin{workednote}{Separate the initial condition from the return of mass}
The second equation of the same model is \(x_2'+x_2=x_1\). Multiplication by \(e^t\) and one integration give
\[
 x_1'(t)=-x_1(t)+e^{-t}x_2(0)+\int_0^t e^{-(t-s)}x_1(s)\,ds .
\]
Setting the initial hidden mass to zero removes the middle term. The integral remains because the observed state sends mass into the hidden state at later times. Its kernel \(e^{-t}\) has transform \(1/(z+1)\), precisely the term subtracted in the Schur complement.
\end{workednote}

\begin{theorem}[Criterion for exact local closure]\label{w08:extended:record:087}\label{w08:extended:thm:local_closure}
Assume \(x_Q(0)=0\) and \(d=\dim X_Q<\infty\). The following conditions are equivalent.
\begin{enumerate}
\item For every retained initial state,
\[
P\e^{tA}P
=
\e^{tA_{PP}}P
\]
for all \(t\geq0\).
\item \(\Sigma_P(z)=0\) for every sufficiently large \(z\).
\item \(\Kcal(t)=0\) for every \(t\geq0\).
\item If \(d=\dim X_Q\), then
\[
A_{PQ}A_{QQ}^kA_{QP}=0
\]
for \(0\leq k<d\).
\end{enumerate}
\end{theorem}

\begin{proof}
By \cref{w08:extended:thm:laplace_packet_resolvent}, the Laplace transform of the projected propagator is the projected resolvent. By \cref{w08:extended:thm:feshbach_resolvent}, the first condition is equivalent to
\[
(zI-A_{PP}-\Sigma_P(z))^{-1}
=
(zI-A_{PP})^{-1}
\]
for all sufficiently large \(z\), which is equivalent to the second condition. The second and third conditions are equivalent by \cref{w08:extended:thm:memory_self_energy} and uniqueness of the Laplace transform.

For large \(z\),
\[
\Sigma_P(z)
=
\sum_{k=0}^{\infty}
\frac{A_{PQ}A_{QQ}^kA_{QP}}{z^{k+1}}.
\]
Thus the second condition implies the moment identities. Conversely, the first \(d\) identities imply all later ones by the Cayley Hamilton theorem, so the series vanishes.
\end{proof}

\begin{remark}\label{w08:extended:record:088}
A finite hidden block produces a strictly proper rational self-energy. It tends to zero as \(z\) tends to infinity. Hence a nonzero constant self-energy cannot arise from hidden dynamics alone. A constant correction must already be included in the retained generator.
\end{remark}

\FloatBarrier
\section{Memory modes and controlled compression}\label{w08:extended:section:15}\label{w08:extended:sec:memory_compression}
\begin{interpretation}
Stable hidden modes may carry polynomial factors when a Jordan block is present. A spectral gap controls eventual decay, while nonnormal coupling can produce substantial intermediate memory. The compression certificate below is optimal for its declared primary-block selection problem.
\end{interpretation}
\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=0.7588\textwidth]{monograph_figures/exact_jordan_memory.pdf}
\caption{For a hidden Jordan block of size two, the nilpotent term contributes a factor of $2t$ to the exponential decay. We plot both $e^{-t}$ and the resulting memory kernel $2t e^{-t}$.}\label{w08:monograph:fig:exact_jordan_memory}
\end{figure}

Finite hidden systems produce rational self energies and finite modal memory. This is the state space viewpoint familiar from linear systems theory \cite{w08:Kailath1980}. The same formulas underlie the Mori--Zwanzig representation of reduced dynamics \cite{w08:Zwanzig1961,w08:ChorinHaldKupferman2000}. For the memory term in the generalized Langevin equation, see Mori~\cite{w08:Mori1965}.

\begin{theorem}[Polynomial exponential memory of a finite hidden system]\label{w08:extended:record:089}\label{w08:extended:thm:modal_memory}
Let \(X_Q\) be a finite-dimensional complex space. Let \(\mu_1,\ldots,\mu_r\) be the distinct eigenvalues of \(A_{QQ}\), let \(Q_j\) be the corresponding primary spectral projections, and set
\[
N_j=(A_{QQ}-\mu_jI)Q_j.
\]
Let \(\nu_j\) be the least positive integer for which \(N_j^{\nu_j}=0\), and define
\[
B_{j,k}
=
A_{PQ}N_j^kQ_jA_{QP}
\qquad
(0\leq k<\nu_j).
\]
Then
\[
\Kcal(t)
=
\sum_{j=1}^r
\e^{\mu_jt}
\sum_{k=0}^{\nu_j-1}
\frac{t^k}{k!}B_{j,k}
\]
and
\[
\Sigma_P(z)
=
\sum_{j=1}^r
\sum_{k=0}^{\nu_j-1}
\frac{B_{j,k}}{(z-\mu_j)^{k+1}}.
\]
Suppose \(\operatorname{Re}\mu_j<0\) for every \(j\). If \(J\subseteq\{1,\ldots,r\}\) and \(\Kcal_J\) retains the complete primary blocks indexed by \(J\), then
\[
\norm{\Kcal-\Kcal_J}_{L^1(0,\infty)}
\leq
\sum_{j\notin J}
\sum_{k=0}^{\nu_j-1}
\frac{\norm{B_{j,k}}}
{(-\operatorname{Re}\mu_j)^{k+1}}.
\]
\end{theorem}

\begin{proof}
The primary decomposition gives
\[
A_{QQ}Q_j=\mu_jQ_j+N_j
\]
with commuting scalar and nilpotent parts on \(Q_jX_Q\). Therefore
\[
\e^{tA_{QQ}}Q_j
=
\e^{\mu_jt}
\sum_{k=0}^{\nu_j-1}
\frac{t^k}{k!}N_j^kQ_j.
\]
Multiplication by \(A_{PQ}\) and \(A_{QP}\) gives the memory formula. On the \(j\)th primary space, the nilpotent resolvent expansion is
\[
(zI-A_{QQ})^{-1}Q_j
=
\sum_{k=0}^{\nu_j-1}
\frac{N_j^kQ_j}{(z-\mu_j)^{k+1}}.
\]
Multiplication by the coupling blocks gives the self-energy formula for every \(z\) outside the hidden spectrum. Equivalently, on a right half plane it is the Laplace transform identity
\[
\int_0^\infty
\e^{-zt}\e^{\mu_jt}
\frac{t^k}{k!}
\dd t
=
\frac{1}{(z-\mu_j)^{k+1}}.
\]
Under stability,
\[
\int_0^\infty
\e^{\operatorname{Re}\mu_jt}
\frac{t^k}{k!}
\dd t
=
\frac{1}{(-\operatorname{Re}\mu_j)^{k+1}}.
\]
Sum the omitted terms.
\end{proof}

\begin{corollary}[Optimal selection for the certified primary block bound]\label{w08:extended:record:090}\label{w08:extended:cor:optimal_primary_selection}
Under the stable assumptions of \cref{w08:extended:thm:modal_memory}, define the primary block weights
\[
w_j
=
\sum_{k=0}^{\nu_j-1}
\frac{\norm{B_{j,k}}}
{(-\operatorname{Re}\mu_j)^{k+1}}.
\]
Among all sets \(J\) containing \(k\) primary blocks, the certified upper bound
\[
\sum_{j\notin J}w_j
\]
is minimized by retaining the \(k\) largest weights. If
\[
w_{(1)}\geq w_{(2)}\geq\cdots\geq w_{(r)},
\]
then the least number of retained primary blocks certified to give \(L^1\) error at most \(\varepsilon\) is the least \(k\) for which
\[
\sum_{j>k}w_{(j)}\leq\varepsilon.
\]
\end{corollary}

\begin{proof}
If a retained set contains a block with smaller weight than an omitted block, exchanging them reduces the omitted weight sum. Repeating the exchange gives the set of the \(k\) largest weights. The tolerance statement is the corresponding sorted tail condition.
\end{proof}

\begin{corollary}[Normal hidden dynamics]\label{w08:extended:record:091}\label{w08:extended:cor:normal_modal_memory}
Suppose \(X_Q\) is a finite-dimensional Hilbert space. If \(A_{QQ}\) is normal with spectral resolution
\[
A_{QQ}=\sum_{j=1}^r\mu_jQ_j,
\]
then
\[
\Kcal(t)=\sum_{j=1}^r\e^{\mu_jt}B_j,
\qquad
\Sigma_P(z)=\sum_{j=1}^r\frac{B_j}{z-\mu_j},
\]
where
\[
B_j=A_{PQ}Q_jA_{QP}.
\]
If \(\operatorname{Re}\mu_j<0\), then
\[
\norm{\Kcal-\Kcal_J}_{L^1(0,\infty)}
\leq
\sum_{j\notin J}
\frac{\norm{B_j}}{-\operatorname{Re}\mu_j}.
\]
\end{corollary}

\begin{proof}
Normality removes every nilpotent part, so \(\nu_j=1\). Apply \cref{w08:extended:thm:modal_memory}.
\end{proof}

\begin{corollary}[Pole order and hidden Jordan depth]\label{w08:extended:record:092}\label{w08:extended:cor:pole_jordan_depth}
Every finite hidden block produces a strictly proper rational self energy. At an eigenvalue \(\mu_j\), its pole order is at most the size of the largest Jordan block of \(A_{QQ}\) at \(\mu_j\). Equality holds when the corresponding highest coefficient \(B_{j,\nu_j-1}\) is nonzero.
\end{corollary}

\begin{proof}
Read the pole order from the partial fraction expansion in \cref{w08:extended:thm:modal_memory}.
\end{proof}

\begin{figure}[t]
\centering
\KMchaptergraphic[width=0.8293\textwidth]{jordan_memory.pdf}
\caption{A stable Jordan block produces a polynomial exponential memory mode. A diagonal hidden block produces only pure exponentials.}
\label{w08:extended:fig:jordan_memory}
\end{figure}

\begin{corollary}[Finite auxiliary state realization]\label{w08:extended:record:093}\label{w08:extended:cor:finite_auxiliary_realization}
Every kernel of the form
\[
\Kcal(t)=B\e^{tD}C
\]
can be represented exactly by adjoining the finite auxiliary state
\[
\dot y=Dy+Cx_P,
\qquad
\dot x_P=A_{PP}x_P+By,
\qquad
y(0)=0.
\]
A nonzero auxiliary initial state adds the explicit forcing \(B\e^{tD}y(0)\). The self-energy of the augmented system is
\[
B(zI-D)^{-1}C.
\]
\end{corollary}

\begin{proof}
Eliminate \(y\) by variation of constants or apply \cref{w08:extended:thm:feshbach_resolvent} to the augmented block matrix.
\end{proof}

\begin{theorem}[Volterra stability under kernel compression]\label{w08:extended:record:094}\label{w08:extended:thm:volterra_compression}
Let \(S(t)\) be a strongly continuous semigroup on a Banach space \(X\), fix \(T>0\), and assume
\[
\norm{S(t)}\leq M_T
\quad(0\leq t\leq T).
\]
Let \(K,\widetilde K\in L^1((0,T),\mathcal B(X))\), let \(g\in L^1((0,T),X)\), and let \(x,\widetilde x\in C([0,T],X)\). Suppose these are mild solutions with the same initial state and forcing, except that \(K\) is replaced by \(\widetilde K\):
\[
\begin{aligned}
x(t)
={}&S(t)x_0+
\int_0^tS(t-s)g(s)\dd s\\
&+
\int_0^tS(t-s)
\int_0^sK(s-r)x(r)\dd r\dd s.
\end{aligned}
\]
Assume
\[
\sup_{0\leq t\leq T}\norm{\widetilde x(t)}\leq B.
\]
Set
\[
L=\norm K_{L^1(0,T)},
\qquad
\varepsilon=\norm{K-\widetilde K}_{L^1(0,T)}.
\]
Then
\[
\sup_{0\leq t\leq T}
\norm{x(t)-\widetilde x(t)}
\leq
M_TBT\varepsilon
\exp(M_TLT).
\]
\end{theorem}

\begin{proof}
Let
\[
E(t)=\sup_{0\leq r\leq t}\norm{x(r)-\widetilde x(r)}.
\]
Subtract the two mild equations. Fubini's theorem and the triangle inequality give
\[
E(t)
\leq
M_TL\int_0^tE(r)\dd r
+
M_TBt\varepsilon.
\]
For \(t\leq T\), replace the last factor \(t\) by \(T\) and apply Gronwall's inequality.
\end{proof}

\begin{corollary}[Trajectory bound for modal truncation]\label{w08:extended:record:095}\label{w08:extended:cor:modal_trajectory_bound}
Under the assumptions of \cref{w08:extended:thm:modal_memory,w08:extended:thm:volterra_compression}, replacing \(\Kcal\) by \(\Kcal_J\) changes the retained trajectory by at most
\[
M_TBT
\exp(M_TLT)
\sum_{j\notin J}
\sum_{k=0}^{\nu_j-1}
\frac{\norm{B_{j,k}}}
{(-\operatorname{Re}\mu_j)^{k+1}}.
\]
\end{corollary}

\begin{proof}
Insert the \(L^1\) error from \cref{w08:extended:thm:modal_memory} into \cref{w08:extended:thm:volterra_compression}.
\end{proof}

\begin{figure}[t]
\centering
\KMchaptergraphic[width=0.8432\textwidth]{memory_compression.pdf}
\caption{Full and truncated memory kernels with their pointwise difference. The bound uses integrated error.}
\label{w08:extended:fig:memory_compression}
\end{figure}

\begin{remark}\label{w08:extended:record:096}
A finite hidden realization is exact for rational self energy. A general memory kernel may require infinitely many modes or a continuum of modes. The compression theorem gives a stability estimate once an \(L^1\) approximation has been supplied. The largest weight rule is optimal for the certified blockwise bound. It need not minimize the true kernel error when different modal terms cancel.
\end{remark}

\FloatBarrier
\section{Survival, moments, and competing risks}\label{w08:extended:section:16}\label{w08:extended:sec:survival}

Let \(A\) be a transient state subgenerator. Its off diagonal entries are nonnegative and its column sums are nonpositive. Let \(p_0\) be a transient probability vector. Define
\[
p(t)=\e^{tA}p_0,
\qquad
S(t)=\one^Tp(t),
\qquad
a^T=-\one^TA.
\]
The row vector \(a^T\) contains the exit rates.

\begin{theorem}[State dependent killing as survival]\label{w08:extended:record:097}\label{w08:extended:thm:killing_survival}
Let \(Q\) be a finite Markov generator, let \(V\geq0\), and set
\[
A=Q-D_V.
\]
For an initial distribution \(p_0\), define
\[
S_V(t)=\one^T\e^{tA}p_0.
\]
Then
\[
S_V(t)
=
\Exp_{p_0}
\left[
\exp\left(
-\int_0^tV(X_s)\dd s
\right)
\right].
\]
Also,
\[
-S_V'(t)
=
\one^TD_V\e^{tA}p_0.
\]
The matrix \(A=Q-D_V\) has nonnegative off diagonal entries and nonpositive column sums, so it is the subgenerator of the killed, possibly nontransient chain. Thus the potential in the finite Feynman--Kac formula is a state dependent killing rate in the forward sub-Markov semigroup. Almost-sure absorption follows under the additional spectral stability hypothesis used below.
\end{theorem}

\begin{proof}
Average \cref{w08:extended:thm:continuous_feynman_kac} with terminal function \(f=\one\) against the initial distribution. Transposition gives
\[
p_0^T\e^{t(Q^T-D_V)}\one
=
\one^T\e^{t(Q-D_V)}p_0.
\]
Since \(\one^TQ=0\), differentiation gives
\[
S_V'(t)
=
-\one^TD_V\e^{tA}p_0.
\]
\end{proof}

\begin{theorem}[Survival and hazard identities]\label{w08:extended:record:098}\label{w08:extended:thm:survival_hazard}
The event density and hazard are
\[
f(t)=a^T\e^{tA}p_0=-S'(t),
\qquad
h(t)=\frac{f(t)}{S(t)}
\]
whenever \(S(t)>0\). The survival function is nonincreasing and
\[
S(t)
=
\exp\left(
-\int_0^th(s)\dd s
\right).
\]
\end{theorem}

\begin{proof}
Because \(A\) is a Metzler matrix, \(\e^{tA}\) is nonnegative. The column sum assumption makes \(a^T\) nonnegative. Differentiate \(S(t)\):
\[
S'(t)=\one^TA\e^{tA}p_0=-a^T\e^{tA}p_0.
\]
The remaining identity follows by integrating \((\log S)'=-h\).
\end{proof}

\begin{theorem}[Laplace transform and moments]\label{w08:extended:record:099}\label{w08:extended:thm:survival_moments}
Assume the spectrum of \(A\) lies in the open left half plane. Then absorption occurs with probability one. For \(s\geq0\),
\[
\Exp[\e^{-s\tau}]
=
a^T(sI-A)^{-1}p_0.
\] For every integer \(m\geq1\),
\[
\Exp[\tau^m]
=
m!\one^T(-A)^{-m}p_0.
\]
\end{theorem}

\begin{proof}
The Laplace transform follows by integrating the density in \cref{w08:extended:thm:survival_hazard}. Stability of \(A\) gives
\[
\int_0^\infty
\e^{-st}\e^{tA}\dd t
=
(sI-A)^{-1}.
\]
At \(s=0\),
\[
a^T(-A)^{-1}p_0
=
\one^Tp_0=1.
\]
For the moments,
\[
\int_0^\infty t^m\e^{tA}\dd t
=
m!(-A)^{-m-1}.
\]
Multiplying by \(a^T=\one^T(-A)\) gives the result. These are the standard matrix formulas for phase type laws \cite{w08:Neuts1981,w08:AsmussenNermanOlsson1996}.
\end{proof}

\begin{proposition}[Residual life as a restarted semigroup]\label{w08:extended:record:100}\label{w08:extended:prop:residual_life}
For \(S(t)>0\), define the conditional transient distribution
\[
p_t
=
\frac{\e^{tA}p_0}{S(t)}.
\]
Then
\[
\frac{S(t+s)}{S(t)}
=
\one^T\e^{sA}p_t.
\]
\end{proposition}

\begin{proof}
Use the semigroup law in the numerator \(S(t+s)=\one^T\e^{sA}\e^{tA}p_0\).
\end{proof}

\begin{theorem}[Competing risk packets]\label{w08:extended:record:101}\label{w08:extended:thm:competing_risks}
Suppose the exit row splits into nonnegative cause rows
\[
a^T
=
\sum_{r=1}^q a_r^T.
\]
Define
\[
f_r(t)=a_r^T\e^{tA}p_0.
\]
Then
\[
f(t)=\sum_{r=1}^qf_r(t).
\]
The cause specific hazard is
\[
h_r(t)=\frac{f_r(t)}{S(t)},
\]
and
\[
h(t)=\sum_{r=1}^qh_r(t).
\]
If the spectrum of \(A\) lies in the open left half-plane, the eventual probability of cause \(r\) is
\[
\int_0^\infty f_r(t)\dd t
=
a_r^T(-A)^{-1}p_0.
\]
\end{theorem}

\begin{proof}
Every identity follows by linearity and the stable resolvent integral.
\end{proof}

\begin{figure}[t]
\centering
\KMchaptergraphic[width=0.8070\textwidth]{survival_causes.pdf}
\caption{Survival and two cause-specific event densities from one transient semigroup.}
\label{w08:extended:fig:survival_causes}
\end{figure}

\begin{remark}\label{w08:extended:record:102}
A finite phase type hazard need not be monotone. The semigroup formulas guarantee nonnegative density and decreasing survival, not monotonicity of the hazard.
\end{remark}

\FloatBarrier
\section{Finite illustrations and computational checks}\label{w08:extended:section:17}\label{w08:extended:sec:finite_checks}

In the figures we use small matrices chosen to make each mechanism visible. They are not evidence for claims outside the proved finite setting. The accompanying verification script recomputes the following identities with independently generated data.

\begin{enumerate}
\item Packet block convolution, the block differential system, and the Laplace resolvent formula.
\item The Duhamel and resolvent defect identities.
\item Exact and perturbed Markov lumping.
\item Conditional expectation, tower laws, martingale packet energy, and Hermite multipliers.
\item Bayesian reconstruction, sufficiency, local distortion, and information decomposition.
\item The evidence variance identity along a Bayesian flow.
\item The Balakrishnan formula and the fractional defect estimate.
\item Nodal Green reconstruction and the Poisson error bound.
\item Discrete Feynman--Kac path enumeration.
\item The Schur--Feshbach resolvent and memory transform.
\item Jordan memory modes, modal truncation, and the Volterra stability estimate.
\item Feynman--Kac killing, survival transforms, moments, and competing risk masses.
\end{enumerate}

\phantomsection\label{w08:extended:tab:verification_tolerances}
\KMevidence{Numerical comparison}
Typical residuals in these finite tests were below $3\times10^{-14}$
for packet convolution and below $3\times10^{-11}$ for the Laplace
identity for memory. We give the remaining numerical results in the
supplement.

\FloatBarrier
\section{Limits and further questions}\label{w08:extended:section:18}\label{w08:extended:sec:limits}

The bounded inverse limit theorem isolates one clean route to continuum evolution. Unbounded generators require graph norms, domain compatibility, and a generation theorem. The range leakage theorem converts the closure quantity into an off diagonal generator estimate for bounded orthogonal refinement models. Concrete discretizations still require a uniform estimate for that off diagonal block.

The finite Bayesian sufficiency theorem is exact, but it concerns one likelihood and one fixed partition. The relative entropy chain rule measures both retained and discarded information for that update. Statistical sufficiency for a parametric family requires a common packet structure that preserves the full parameter dependence. In continuous models the corresponding object is a sufficient sigma algebra or statistic.

The fractional defect theorem uses a common spectral gap. Removing that gap requires weaker norms or a Hölder estimate near the null space. For sectorial operators, the same calculation should be carried out through resolvent bounds on a sector, with domains tracked explicitly. The finite spectral statement does not settle those issues.

The Green and Poisson results exploit a one-dimensional second-difference matrix. Higher dimensions, irregular meshes, and variable coefficients require a separate stability theory. The packet language remains useful only after coercivity, consistency, and boundary approximation have been established.

Memory compression is exact once a finite hidden realization is known and quantitative once an integrable kernel approximation is supplied. The primary decomposition shows that a finite hidden block always produces polynomial exponential modes, including the effects of Jordan chains. Choosing a short approximation remains a different problem. Strongly nonnormal systems can exhibit transient growth and may require balanced or rational approximation methods. General Volterra kernels need not admit a short finite realization.

Finally, Markov lumping, Bayesian sufficiency, and memory closure answer different questions. Lumpability asks whether coarse probabilities evolve autonomously. Bayesian sufficiency asks whether a fixed coarse likelihood reproduces the posterior packet masses without hiding a change in the conditional distribution inside a packet. Memory closure asks whether discarded dynamics can be represented without history. Similar notation should not obscure these distinctions.

\FloatBarrier
\section{Conclusion}\label{w08:extended:section:19}\label{w08:extended:sec:conclusion}

A bounded semigroup becomes a matrix of packet transfers once a finite packet system is fixed. The matrix obeys convolution in time, a closed differential system, a Laplace resolvent formula, and a directed path expansion. A generator defect propagates through Duhamel's formula and through the resolvent calculus. Exact compatibility gives a semigroup on the bounded inverse limit. Summable adjacent defects give convergent reconstructed evolutions. Range leakage, and in particular an off diagonal generator block, determines whether the limit retains the semigroup law.

In probability, the same structure appears in several forms. Markov transfer is linear and exact lumpability is the vanishing of a canonical kernel obstruction. Conditional expectation is an orthogonal stochastic projector whose differences form martingale packets. The Ornstein--Uhlenbeck semigroup resolves exactly into Hermite packets. Bayesian transfer is nonlinear because of evidence normalization. Its exact two stage decomposition separates coarse packet evidence from local conditional change. Relative entropy then records exactly how much information lies at each level. A fixed sufficient coarse description exists for every prior precisely when the likelihood is constant inside each packet. The common level sets of a likelihood family give its unique coarsest fixed sufficient partition.

Positive fractional powers preserve exact intertwining. Under a common spectral gap, the Balakrishnan formula turns an ordinary generator defect into an explicit fractional defect. Green operators and finite differences show how source reconstruction fits the same transfer language. Feynman--Kac weights Markov paths by a potential without leaving the semigroup framework.

Hidden packets provide the final structural lesson. Exact elimination does not erase them. It returns them as a rational self-energy in the resolvent and a causal memory kernel in time. The primary decomposition of the hidden generator produces every finite memory kernel as a finite sum of polynomial exponential modes. Stable blocks can be truncated with an integrated error certificate, and the Volterra estimate transfers that certificate to the retained trajectory. State dependent killing identifies the Feynman--Kac potential with a survival mechanism. Survival and competing risks are then scalar reconstructions of a transient semigroup.

We therefore distinguish four operations that are often compressed into one informal idea of coarse dynamics:
\[
\begin{aligned}
\text{intertwining}
&\longrightarrow
\text{refinement control}\\
&\longrightarrow
\text{statistical sufficiency}\\
&\longrightarrow
\text{memory closure}.
\end{aligned}
\]
Each arrow has its own hypotheses and its own obstruction.

\par

\part*{Part III\quad Retained results and operator calculus}
\setcounter{section}{0}\setcounter{figure}{0}\setcounter{table}{0}
\renewcommand{\thesection}{R\arabic{section}}
\renewcommand{\theHsection}{R.\arabic{section}}
\renewcommand{\thefigure}{R\arabic{figure}}
\renewcommand{\theHfigure}{R.\arabic{figure}}
\renewcommand{\thetable}{R\arabic{table}}
\renewcommand{\theHtable}{R.\arabic{table}}
\FloatBarrier
\section{Transfer paths and product-topology limits}\label{w08:earlier:section:01}
Let $T(t)$ be an arbitrary strongly continuous semigroup on a complex Banach space $X$, with generator $A$, and suppose $\norm{T(t)}\leq M e^{\omega t}$ for $M\geq1$ and $\omega\in\mathbb R$. Let $(P_\alpha)_{\alpha\in I_0}$ be a finite family of bounded pairwise orthogonal idempotents summing to $I$, and put $T_{\beta\alpha}(t)=P_\beta T(t)P_\alpha$. The generator need not be bounded. In the following resolvent statement the integral is strong: apply the integrand to each $x\in X$ and take its Bochner integral in $X$. It is not asserted to be a Bochner integral in the operator-norm space $\mathcal B(X)$. The general Laplace formula is \cite[Chapter II, Theorem 1.10]{w08:EngelNagel2000}.
\begin{theorem}[Packet convolution]\label{w08:earlier:record:001}\label{w08:earlier:thm:packet_convolution}
For all \(s,t\geq0\) and all packets \(\alpha,\beta\),
\[
\boxed{
T_{\beta\alpha}(s+t)
=
\sum_{\gamma\in I_0}
T_{\beta\gamma}(s)T_{\gamma\alpha}(t).
}
\]
The original semigroup is reconstructed from its blocks by
\[
T(t)=\sum_{\alpha,\beta\in I_0}T_{\beta\alpha}(t).
\]
\end{theorem}

\begin{proof}
Insert the identity between the two semigroup factors:
\[
\begin{aligned}
P_\beta T(s+t)P_\alpha
&=P_\beta T(s)\left(\sum_\gamma P_\gamma\right)T(t)P_\alpha\\
&=\sum_\gamma
P_\beta T(s)P_\gamma T(t)P_\alpha.
\end{aligned}
\]
The reconstruction formula follows by inserting the packet identity on both sides of \(T(t)\).
\end{proof}

\begin{proposition}[Packet resolvent convolution]\label{w08:earlier:record:002}\label{w08:earlier:prop:packet_resolvent}
Let \(z\) belong to the resolvent set of \(A\). If \(\operatorname{Re}z\) is larger than a growth bound for the semigroup, then
\[
P_\beta(zI-A)^{-1}P_\alpha
=
\int_0^{\infty}\e^{-zt}T_{\beta\alpha}(t)\dd t.
\]
\end{proposition}

\begin{proof}
The standard Laplace representation of the resolvent is
\[
(zI-A)^{-1}
=
\int_0^{\infty}\e^{-zt}T(t)\dd t.
\]
Multiplication by the bounded packet projections may be passed through the Bochner integral.
\end{proof}

For the path-order statement, now assume $A$ is bounded as in Part II. A directed edge from $\alpha$ to $\beta$ means that $P_\beta A P_\alpha$ is nonzero, with $\alpha\ne\beta$; a packet always has the length-zero path to itself.
\begin{corollary}[Minimum transfer order]\label{w08:earlier:record:003}\label{w08:earlier:cor:minimum_transfer_order}
Suppose every directed packet path from \(\alpha\) to \(\beta\) uses at least \(m_0\) off diagonal transfers. Then
\[
P_\beta\e^{tA}P_\alpha
=O(t^{m_0})
\quad\text{as }t\downarrow0.
\]
If there is no directed path from \(\alpha\) to \(\beta\), the block vanishes for all \(t\).
\end{corollary}

\begin{proof}
Every nonzero term in \cref{w08:extended:thm:dyson_paths} contains at least \(m_0\) time integrations. The simplex \(0<r_1<\cdots<r_m<t\) has volume \(t^m/m!\), so the first possible order is \(t^{m_0}\). If there is no path, every packet term vanishes.
\end{proof}

Let $C_j:X_{j+1}\to X_j$ be bounded linear maps, and put $C_{\ell,m}=C_\ell\cdots C_{m-1}$ for $\ell<m$, with $C_{j,j}=I$. No common ambient space is assumed.
\begin{theorem}[Several level telescoping identity]\label{w08:earlier:record:004}\label{w08:earlier:thm:multilevel_telescoping}
Let \(T_j\) be bounded operators on \(X_j\), and set
\[
E_j=C_jT_{j+1}-T_jC_j.
\]
Then
\[
\boxed{
C_{\ell,m}T_m-T_\ell C_{\ell,m}
=
\sum_{j=\ell}^{m-1}
C_{\ell,j}E_jC_{j+1,m}.
}
\]
\end{theorem}

\begin{proof}
Expand each summand as
\[
C_{\ell,j+1}T_{j+1}C_{j+1,m}
-
C_{\ell,j}T_jC_{j,m}.
\]
The intermediate terms cancel. The first surviving term is \(C_{\ell,m}T_m\), and the last is \(-T_\ell C_{\ell,m}\).
\end{proof}

\begin{corollary}[Summable generator defects]\label{w08:earlier:record:005}\label{w08:earlier:cor:summable_defects}
Suppose \(C_j\) are contractions and \((T_j(t))\) are contraction semigroups with bounded generators \(A_j\). Set
\[
\delta_j=\norm{C_jA_{j+1}-A_jC_j}.
\]
Then
\[
\norm{C_{\ell,m}T_m(t)-T_\ell(t)C_{\ell,m}}
\leq
 t\sum_{j=\ell}^{m-1}\delta_j.
\]
If \(\sum_{j\geq0}\delta_j<\infty\), the right side tends to zero as \(\ell\to\infty\), uniformly in \(m>\ell\) and uniformly for \(t\) in a fixed bounded interval.
\end{corollary}

\begin{proof}
By \cref{w08:extended:thm:duhamel_defect}, the interlevel semigroup defect has norm at most \(t\delta_j\). Apply \cref{w08:earlier:thm:multilevel_telescoping} and use the contraction bounds on all coarsening maps.
\end{proof}

\begin{definition}[Projective limit space]\label{w08:earlier:record:006}\label{w08:earlier:def:projective_limit}
Let \((X_j,C_j)\) be a sequence of Banach spaces and bounded linear maps \(C_j:X_{j+1}\to X_j\). Its projective limit is
\[
X_\infty
=
\left\{
(x_j)_{j\geq0}\in\prod_{j\geq0}X_j:
C_jx_{j+1}=x_j\text{ for every }j
\right\}.
\]
We equip \(X_\infty\) with the subspace topology inherited from the product topology.
\end{definition}

\begin{theorem}[Exact projective limit semigroup]\label{w08:earlier:record:007}\label{w08:earlier:thm:projective_limit_semigroup}
Suppose each \(X_j\) carries a strongly continuous semigroup \((T_j(t))_{t\geq0}\), and
\[
C_jT_{j+1}(t)=T_j(t)C_j
\]
for every \(j\) and every \(t\geq0\). Then
\[
T_\infty(t)(x_j)_{j\geq0}
=
(T_j(t)x_j)_{j\geq0}
\]
defines a strongly continuous semigroup on \(X_\infty\).
\end{theorem}

\begin{proof}
Exact intertwining gives
\[
C_jT_{j+1}(t)x_{j+1}
=
T_j(t)C_jx_{j+1}
=
T_j(t)x_j.
\]
Thus the coordinatewise evolution remains in the projective limit. The semigroup law holds in every coordinate. Strong continuity in the product topology follows because every coordinate map
\[
t\longmapsto T_j(t)x_j
\]
is continuous.
\end{proof}

\begin{corollary}[Coordinate generators]\label{w08:earlier:record:008}\label{w08:earlier:cor:projective_generators}
Assume the setting of \cref{w08:earlier:thm:projective_limit_semigroup}. If \(x=(x_j)\) satisfies \(x_j\in\operatorname{Dom}(A_j)\) and the sequence \((A_jx_j)\) belongs to \(X_\infty\), then \(x\) lies in the generator domain of \(T_\infty\) and
\[
A_\infty x=(A_jx_j)_{j\geq0}.
\]
\end{corollary}

\begin{proof}
The difference quotients converge in every coordinate to \(A_jx_j\). The assumed compatibility places the coordinatewise limit in \(X_\infty\), which is exactly convergence in the product topology.
\end{proof}

The product topology used here differs from the bounded inverse-limit norm of Part II. No uniform boundedness of coordinate generators is required by the coordinatewise statement.
\FloatBarrier
\section{Reversible coarse dynamics}\label{w08:earlier:section:02}
Let $Q$ be a finite Markov generator acting on column probability vectors, let $(B_a)$ be a partition into nonempty blocks, and let $C_{ai}=\one_{i\in B_a}$. Strong lumpability means $CQ=\overline Q C$ for a coarse Markov generator. For observables, the backward generator is $Q^T$; weighted $L^2$ inner products use the stated stationary probability.
\begin{theorem}[Reversibility descends]\label{w08:earlier:record:009}\label{w08:earlier:thm:reversibility_descends}
Assume \(Q\) is strongly lumpable and reversible with respect to a positive stationary distribution \(\pi\), so
\[
Q_{ij}\pi_j=Q_{ji}\pi_i.
\]
Define
\[
\overline\pi_a=\sum_{i\in B_a}\pi_i.
\]
Then \(\overline\pi\) is stationary for \(\overline Q\), and
\[
\overline Q_{ab}\overline\pi_b
=
\overline Q_{ba}\overline\pi_a.
\]
Thus the coarse chain is reversible.
\end{theorem}

\begin{proof}
Stationarity follows from
\[
\overline Q\overline\pi
=\overline QC\pi
=CQ\pi=0.
\]
For reversibility, use the aggregate rate formula:
\[
\begin{aligned}
\overline Q_{ab}\overline\pi_b
&=\sum_{j\in B_b}\pi_j\sum_{i\in B_a}Q_{ij}\\
&=\sum_{i\in B_a}\sum_{j\in B_b}\pi_iQ_{ji}\\
&=\overline Q_{ba}\overline\pi_a.
\end{aligned}
\]
\end{proof}

\begin{corollary}[Coarse Dirichlet form]\label{w08:earlier:record:010}\label{w08:earlier:cor:coarse_dirichlet_form}
Under the hypotheses of \cref{w08:earlier:thm:reversibility_descends}, let \(Jg\) be the fine function that is constant with value \(g_a\) on \(B_a\). Then
\[
-\ip{Jg}{Q^TJg}_{L^2(\pi)}
=
-\ip{g}{\overline Q^Tg}_{L^2(\overline\pi)}.
\]
\end{corollary}

\begin{proof}
Expand the left side and group the fine indices by their coarse blocks. The aggregate rate criterion converts the resulting sums into the coarse generator entries.
\end{proof}

\FloatBarrier
\section{Prior-restricted sufficiency and filtering}\label{w08:earlier:section:03}
Let $L$ be a strictly positive finite likelihood and let $\Bcal_L(p)=L\odot p/\ip{L}{p}$ for a probability vector $p$. Fix probability vectors $r^{(a)}$ supported on $B_a$, and restrict the priors to $p_i=q_a r_i^{(a)}$ for $i\in B_a$, with $q$ a coarse probability vector.
\begin{proposition}[Sufficiency relative to a prior disintegration]\label{w08:earlier:record:011}\label{w08:earlier:prop:relative_sufficiency}
Define
\[
\overline L_a
=
\sum_{i\in B_a}L_ir_i^{(a)}.
\]
For every prior in the declared family,
\[
C\Bcal_L(p)
=
\Bcal_{\overline L}(q).
\]
\end{proposition}

\begin{proof}
The evidence in block \(B_a\) is
\[
Z_a
=q_a\sum_{i\in B_a}L_ir_i^{(a)}
=q_a\overline L_a.
\]
Apply \cref{w08:extended:thm:bayesian_packet_reconstruction}.
\end{proof}

\begin{lemma}[Normalization bound]\label{w08:earlier:record:012}\label{w08:earlier:lem:normalization_bound}
Let \(a,b\in[0,\infty)^m\) be nonzero, and set \(A=\norm a_1\) and \(B=\norm b_1\). Then
\[
\boxed{
\norm{a/A-b/B}_1
\leq
\frac{2\norm{a-b}_1}{\max\{A,B\}}.
}
\]
\end{lemma}

\begin{proof}
Using \(A\) in the denominator gives
\[
\norm{a/A-b/B}_1
\leq
\frac{\norm{a-b}_1}{A}
+
\norm b_1\abs{1/A-1/B}.
\]
The second term equals \(\abs{B-A}/A\), which is at most \(\norm{a-b}_1/A\). Interchanging \(a\) and \(b\) gives the analogous bound with \(B\). Taking the smaller of the two bounds gives the result.
\end{proof}

For an arbitrary prior $p$, put $q=Cp$ and $Z(p,L)=\ip{L}{p}$. Define $\ell_a(p)=\sum_{i\in B_a}L_ip_i/q_a$ when $q_a>0$; choose any positive value when $q_a=0$. Only the product $q_a\ell_a(p)$ enters the formulas.
\begin{theorem}[Exact information loss formula]\label{w08:earlier:record:013}\label{w08:earlier:thm:information_loss}
For every prior,
\[
\boxed{
C\Bcal_L(p)
=
\Bcal_{\ell(p)}(q).
}
\]
Let \(\overline L\) be any fixed positive coarse likelihood and set
\[
d(p\mid L,\overline L)
=
\sum_{a=1}^mq_a\abs{\ell_a(p)-\overline L_a}.
\]
Then
\[
\norm{
C\Bcal_L(p)-\Bcal_{\overline L}(q)
}_1
\leq
\frac{2d(p\mid L,\overline L)}
{\max\{Z(p,L),\ip{\overline L}{q}\}}.
\]
\end{theorem}

\begin{proof}
The packet evidence in block \(a\) is \(q_a\ell_a(p)\), which proves the exact identity. Apply \cref{w08:earlier:lem:normalization_bound} to
\[
a=q\odot\ell(p),
\qquad
b=q\odot\overline L.
\]
Their \(\ell^1\) norms are the two evidences, and \(\norm{a-b}_1=d(p\mid L,\overline L)\).
\end{proof}

\begin{corollary}[Oscillation bound]\label{w08:earlier:record:014}\label{w08:earlier:cor:bayes_oscillation}
Suppose \(\overline L_a\) is any representative likelihood for block \(B_a\), and set
\[
\omega_a
=
\max_{i\in B_a}\abs{L_i-\overline L_a}.
\]
Then
\[
d(p\mid L,\overline L)
\leq
\sum_aq_a\omega_a.
\]
Thus small within block likelihood oscillation gives a small coarse posterior defect whenever the evidence is bounded away from zero.
\end{corollary}

\begin{proof}
The conditional average \(\ell_a(p)\) lies in the convex hull of the likelihood values inside \(B_a\). Hence
\[
\abs{\ell_a(p)-\overline L_a}\leq\omega_a.
\]
Multiply by \(q_a\) and sum.
\end{proof}

Along the Bayesian flow $p_i(t)=e^{tg_i}p_i(0)/\sum_j e^{tg_j}p_j(0)$, the following statement holds for every real observable $h$.
\begin{corollary}[Covariance identity]\label{w08:earlier:record:015}\label{w08:earlier:cor:bayesian_covariance}
For any observable \(h\in\RR^n\),
\[
\frac{\dd}{\dd t}\EE_{p(t)}[h]
=
\Cov_{p(t)}(h,g).
\]
In particular,
\[
\frac{\dd}{\dd t}\EE_{p(t)}[g]
=
\Var_{p(t)}(g)\geq0.
\]
\end{corollary}

\begin{proof}
Differentiate \(\sum_ih_ip_i(t)\) and insert the replicator equation.
\end{proof}

For stochastic matrices $K,\overline K$ and positive likelihoods $L_y,\overline L_y$, put $\Phi_y=\Bcal_{L_y}\circ K$ and $\overline\Phi_y=\Bcal_{\overline L_y}\circ\overline K$.
\begin{theorem}[Exact coarse hidden Markov filter]\label{w08:earlier:record:016}\label{w08:earlier:thm:exact_coarse_filter}
Assume
\[
CK=\overline KC
\]
and every likelihood \(L_y\) is constant on each coarse block with block values \(\overline L_y\). Then
\[
C\Phi_y(p)=\overline\Phi_y(Cp)
\]
for every prior. For any observation sequence \(y_1,\ldots,y_r\), the complete filtering recursion commutes with aggregation:
\[
C\Phi_{y_r}\circ\cdots\circ\Phi_{y_1}
=
\overline\Phi_{y_r}\circ\cdots\circ\overline\Phi_{y_1}C.
\]
\end{theorem}

\begin{proof}
Exact Markov lumping gives \(CKp=\overline KCp\). The Bayesian sufficiency criterion gives exact commutation of the update. Their composition proves the one step identity. Iterate it over the observation sequence.
\end{proof}

\begin{theorem}[One step filter defect]\label{w08:earlier:record:017}\label{w08:earlier:thm:filter_defect}
Let \(r=Kp\), \(q=Cr\), and let \(\ell_y(r)\) be the exact coarse likelihood obtained by averaging \(L_y\) inside each block with respect to \(r\). Assume
\[
0<\overline m\leq(\overline L_y)_a\leq\overline M.
\]
Then
\[
\begin{aligned}
\norm{C\Phi_y(p)-\overline\Phi_y(Cp)}_1
\leq{}&
\frac{2d(r\mid L_y,\overline L_y)}
{\max\{\ip{L_y}{r},\ip{\overline L_y}{q}\}}\\
&+
\frac{2\overline M}{\overline m}
\norm{CKp-\overline KCp}_1.
\end{aligned}
\]
\end{theorem}

\begin{proof}
Insert the intermediate posterior \(\Bcal_{\overline L_y}(CKp)\). The first difference is bounded by \cref{w08:earlier:thm:information_loss}. The second is bounded by \cref{w08:extended:thm:prior_stability} applied to the coarse likelihood.
\end{proof}

\FloatBarrier
\section{Fractional modes and killed transfer}\label{w08:earlier:section:04}
For the one-dimensional Dirichlet difference operator, let $h=1/M$ with an integer $M\geq2$, let $1\leq k\leq M-1$, and set $\lambda_{k,h}=4h^{-2}\sin^2(k\pi h/2)$. The retained explicit coefficient below is valid for every discrete mode.
\begin{corollary}[Fractional low mode dispersion]\label{w08:earlier:record:018}\label{w08:earlier:cor:fractional_low_mode_dispersion}
Let \(0<\alpha\leq1\). Then
\[
0
\leq
(k\pi)^{2\alpha}-\lambda_{k,h}^\alpha
\leq
\frac{\alpha(4k^2)^{\alpha-1}(k\pi)^4}{12}h^2.
\]
For every \(t\geq0\),
\[
\abs{
\e^{-t\lambda_{k,h}^\alpha}
-
\e^{-t(k\pi)^{2\alpha}}
}
\leq
\frac{t\alpha(4k^2)^{\alpha-1}(k\pi)^4}{12}h^2.
\]
\end{corollary}

\begin{proof}
The chord bound \(\sin x\geq2x/\pi\) on \([0,\pi/2]\) gives \(\lambda_{k,h}\geq4k^2\). Since \(x\mapsto x^\alpha\) is increasing and has decreasing derivative,
\[
(k\pi)^{2\alpha}-\lambda_{k,h}^\alpha
\leq
\alpha\lambda_{k,h}^{\alpha-1}
\bigl((k\pi)^2-\lambda_{k,h}\bigr).
\]
Use \cref{w08:extended:thm:low_mode} and the lower bound for \(\lambda_{k,h}\). The exponential estimate follows from
\[
\abs{\e^{-ta}-\e^{-tb}}
\leq t\abs{a-b}
\]
for nonnegative \(a\) and \(b\).
\end{proof}

Let $Q$ and $\overline Q$ be finite Markov generators in the column convention. All times in this section satisfy $t\geq0$.
\begin{theorem}[Potential perturbation bound]\label{w08:earlier:record:019}\label{w08:earlier:thm:feynman_kac_potential_bound}
Let \(V\) and \(W\) be nonnegative diagonal matrices. In the supremum norm,
\[
\boxed{
\norm{
\e^{t(Q^T-V)}
-
\e^{t(Q^T-W)}
}_{\infty\to\infty}
\leq
 t\norm{V-W}_{\infty\to\infty}.
}
\]
\end{theorem}

\begin{proof}
Both killed Markov semigroups are contractions in the supremum norm. Apply the Duhamel identity with generator defect \(W-V\).
\end{proof}

\begin{theorem}[Coarse Feynman--Kac transfer]\label{w08:earlier:record:020}\label{w08:earlier:thm:coarse_feynman_kac}
Assume \(CQ=\overline QC\), and let \(J=C^T\) lift a coarse function to the corresponding block constant fine function. Suppose the potential is block constant, so
\[
VJ=J\overline V.
\]
Then
\[
\boxed{
\e^{t(Q^T-V)}J
=
J\e^{t(\overline Q^T-\overline V)}
}
\]
for every \(t\geq0\).
\end{theorem}

\begin{proof}
Transpose the Markov intertwining relation to obtain
\[
Q^TJ=J\overline Q^T.
\]
Together with \(VJ=J\overline V\), this gives
\[
(Q^T-V)J=J(\overline Q^T-\overline V).
\]
The exponential intertwining follows from the power series.
\end{proof}

\FloatBarrier
\section{Memory compression, rational realization, and phase-type consequences}\label{w08:earlier:section:05}
Fix $T>0$. For the next estimate let $A$ be a bounded operator on a Banach space $X$, let $\Kcal,\widetilde\Kcal\in L^1((0,T),\mathcal B(X))$, and let $f$ be continuous. Take continuously differentiable solutions of the displayed equations. This direct bounded-generator estimate retains a sharper exponential constant than the general mild-semigroup estimate in Part II.
\begin{theorem}[Stability of memory compression]\label{w08:earlier:record:021}\label{w08:earlier:thm:memory_compression_stability}
Let \(x\) and \(\widetilde x\) solve
\[
\dot x(t)
=Ax(t)+\int_0^t\Kcal(t-s)x(s)\dd s+f(t)
\]
and
\[
\dot{\widetilde x}(t)
=A\widetilde x(t)
+\int_0^t\widetilde\Kcal(t-s)\widetilde x(s)\dd s
+f(t)
\]
with the same initial value. Fix \(T>0\), and assume
\[
\sup_{0\leq t\leq T}\norm{\widetilde x(t)}\leq M.
\]
Set
\[
a=\norm A,
\qquad
k=\norm{\Kcal}_{L^1(0,T)},
\qquad
\delta=\norm{\Kcal-\widetilde\Kcal}_{L^1(0,T)}.
\]
Then
\[
\boxed{
\sup_{0\leq t\leq T}
\norm{x(t)-\widetilde x(t)}
\leq
MT\delta\e^{(a+k)T}.
}
\]
\end{theorem}

\begin{proof}
Let \(e=x-\widetilde x\). Integrating the difference equation and changing the order of integration gives
\[
\norm{e(t)}
\leq
(a+k)\int_0^t\norm{e(r)}\dd r
+Mt\delta.
\]
Since \(t\leq T\), Gronwall's inequality gives
\[
\norm{e(t)}
\leq
MT\delta\e^{(a+k)t}.
\]
Take the supremum over \([0,T]\).
\end{proof}

For the exact closure criterion of Part II, allowing an arbitrary bounded local generator $B$ does not enlarge the class: differentiating $P e^{tA}P=e^{tB}P$ at $t=0$ forces $B=A_{PP}$ on the retained space. Thus its zero-memory criterion excludes every alternative bounded local generator.

A finite auxiliary realization of a matrix kernel means $\Kcal(t)=B e^{tD}C$, with finite matrices of compatible sizes. Laplace transforms are taken in a right half-plane of absolute convergence. The rational characterization concerns continuous kernels of exponential order, so uniqueness of the ordinary Laplace transform applies.
\begin{theorem}[Rational memory realization]\label{w08:earlier:record:022}\label{w08:earlier:thm:rational_memory_realization}
A matrix valued memory transform has a finite auxiliary realization if and only if it is a strictly proper rational matrix function. More precisely,
\[
\boxed{
\widehat\Kcal(z)=B(zI-D)^{-1}C
}
\]
if and only if
\[
\boxed{
\Kcal(t)=B\e^{tD}C.
}
\]
\end{theorem}

\begin{proof}
The forward implication follows by taking the Laplace transform. The resulting matrix is rational and tends to zero as \(z\) tends to infinity.

Conversely, decompose every entry of a strictly proper rational matrix into partial fractions. A term
\[
\frac{c}{(z-\lambda)^r}
\]
is an entry of the resolvent of an \(r\) by \(r\) Jordan block with eigenvalue \(\lambda\). Taking a direct sum of these blocks and choosing the input and output maps entry by entry gives matrices \(B,D,C\) with the required resolvent. Inverse Laplace transformation gives the time domain formula.
\end{proof}

\begin{corollary}[Exponential sum memory]\label{w08:earlier:record:023}\label{w08:earlier:cor:exponential_sum_memory}
If
\[
\Kcal(t)=\sum_{j=1}^{m}B_j\e^{\lambda_jt}C_j,
\]
then \(\Kcal\) has a finite auxiliary realization with one auxiliary block for each exponential. Repeated poles produce polynomial factors in \(t\) and are realized by Jordan blocks.
\end{corollary}

\begin{proof}
If \(B_j\) and \(C_j\) have an intermediate space of dimension \(d_j\), use a block diagonal matrix \(D\) with blocks \(\lambda_j I_{d_j}\), or the required Jordan blocks when poles repeat. Assemble the matrices \(B_j\) and \(C_j\) into the output and input maps.
\end{proof}

For the survival consequences, $A$ is a finite Metzler matrix with nonpositive column sums and spectrum in the open left half-plane, $p_0$ is a probability vector, $S(t)=\one^T e^{tA}p_0$, and $f(t)=-S'(t)$. The one-phase model has $\lambda>0$. The survival Laplace identity of Part II also holds for every complex $s$ with $\operatorname{Re}s\geq0$: stability gives absolute convergence of $\int_0^\infty e^{-st}e^{tA}\,dt=(sI-A)^{-1}$, and multiplying by the exit row and $p_0$ gives the same transform.
\begin{corollary}[Phase type rationality]\label{w08:earlier:record:024}\label{w08:earlier:cor:phase_type_rationality}
The Laplace transform of every finite phase type distribution is rational. If \(A\) is diagonalizable, then \(S(t)\) and \(f(t)\) are finite linear combinations of exponential functions. Jordan blocks add polynomial factors in \(t\).
\end{corollary}

\begin{proof}
The resolvent \((sI-A)^{-1}\) is rational. The time domain statement follows from the Jordan form of \(A\).
\end{proof}

\begin{corollary}[One phase model]\label{w08:earlier:record:025}\label{w08:earlier:cor:one_phase_model}
If \(A=(-\lambda)\) and \(p_0=1\), then
\[
S(t)=\e^{-\lambda t},
\qquad
f(t)=\lambda\e^{-\lambda t},
\qquad
h(t)=\lambda.
\]
\end{corollary}

\begin{proof}
Insert the scalar generator into \cref{w08:extended:thm:survival_hazard}.
\end{proof}

\FloatBarrier
\section{Earlier exact examples}\label{w08:earlier:section:06}
We choose the numerical parameters in these five examples independently of those in the \hyperlink{plate146}{\emph{Visual Supplement}}.
\begin{example}[One transfer between two packets]\label{w08:earlier:record:026}\label{w08:earlier:ex:two_packet_transfer}
Let
\[
A=
\begin{pmatrix}
a&0\\
c&b
\end{pmatrix}
\]
and let the two coordinate axes be the packet spaces. If \(a\neq b\), then
\[
\e^{tA}
=
\begin{pmatrix}
\e^{at}&0\\
\displaystyle c\frac{\e^{at}-\e^{bt}}{a-b}&\e^{bt}
\end{pmatrix}.
\]
The lower left block is produced by one transfer from the first packet to the second. Its expansion begins with \(ct\), in agreement with \cref{w08:earlier:cor:minimum_transfer_order}. When \(a=b\), the same block is \(ct\e^{at}\).
\end{example}

\begin{example}[A four state lumpable chain]\label{w08:earlier:record:027}\label{w08:earlier:ex:four_state_lumping}
Partition four states into \(B_1=\{1,2\}\) and \(B_2=\{3,4\}\). For positive rates \(a,b,u,v\), set
\[
Q=
\begin{pmatrix}
-u-a&u&b/2&b/2\\
u&-u-a&b/2&b/2\\
a/2&a/2&-v-b&v\\
a/2&a/2&v&-v-b
\end{pmatrix}.
\]
The rates \(u\) and \(v\) move inside the coarse blocks. Every state in \(B_1\) leaves for \(B_2\) at total rate \(a\), and every state in \(B_2\) leaves for \(B_1\) at total rate \(b\). Hence
\[
\overline Q=
\begin{pmatrix}
-a&b\\
a&-b
\end{pmatrix}
\]
and \(CQ=\overline QC\). The internal rates disappear from the coarse generator even though they remain present in the fine evolution.
\end{example}

\begin{example}[A visible likelihood loss]\label{w08:earlier:record:028}\label{w08:earlier:ex:bayes_information_loss}
Let \(B_1=\{1,2\}\), let \(B_2=\{3\}\), and take
\[
p=(3/10,2/10,5/10),
\qquad
L=(1,3,2).
\]
The coarse prior is \((1/2,1/2)\). The exact block likelihoods are
\[
\ell_1(p)=\frac{(3/10)+3(2/10)}{1/2}=\frac95,
\qquad
\ell_2(p)=2.
\]
Thus the exact coarse posterior is \((9/19,10/19)\). If the first block is replaced by the fixed representative value \(2\), the approximate coarse posterior is \((1/2,1/2)\). The \(\ell^1\) defect is \(1/19\), while \cref{w08:earlier:thm:information_loss} gives the valid upper bound \(1/10\).
\end{example}

\begin{example}[One hidden mode]\label{w08:earlier:record:029}\label{w08:earlier:ex:one_hidden_mode}
Consider
\[
A=
\begin{pmatrix}
-a&c\\
d&-b
\end{pmatrix},
\qquad
a,b>0,
\]
and retain the first coordinate. The memory kernel and self-energy are
\[
\Kcal(t)=cd\e^{-bt},
\qquad
\Sigma(z)=\frac{cd}{z+b}.
\]
The retained coordinate has an exact time local closure for every retained initial value precisely when \(cd=0\). When \(cd\neq0\), one auxiliary scalar state realizes the memory exactly.
\end{example}

\begin{example}[Two sequential phases]\label{w08:earlier:record:030}\label{w08:earlier:ex:two_phase_survival}
Let
\[
A=
\begin{pmatrix}
-\lambda&0\\
\lambda&-\mu
\end{pmatrix},
\qquad
p_0=
\begin{pmatrix}1\\0\end{pmatrix},
\]
where \(\lambda\neq\mu\) are positive. The first phase moves to the second at rate \(\lambda\), and the second is absorbed at rate \(\mu\). Direct calculation gives
\[
S(t)=
\frac{\mu\e^{-\lambda t}-\lambda\e^{-\mu t}}{\mu-\lambda},
\]
\[
f(t)=
\frac{\lambda\mu}{\mu-\lambda}
\left(\e^{-\lambda t}-\e^{-\mu t}\right).
\]
The ratio \(f(t)/S(t)\) is generally not constant. A time local Markov model on two transient phases can therefore produce a nonconstant hazard after the phase coordinate is hidden.
\end{example}

\FloatBarrier
\section{Holomorphic operator substitution}\label{w08:migration:section:01}\label{w08:migration:sec:operator_substitution}
\begin{readerroadmap}
The scalar function, zero-free domain, and logarithm branch are fixed before substituting an operator. The bounded Banach-space functional calculus here is separate from the finite canonical-jet contract of Part I. Keep those spaces and hypotheses visible when using the reciprocal family.
\end{readerroadmap}

This section receives the operator-substitution result deliberately moved out of Paper IV. Fix an integer $N\geq1$ and the entire scalar function
\[
\Dfun_N(z)=\sum_{m=0}^{\infty}\frac{(-1)^m z^{Nm}}{(Nm)!}.
\]
More generally, the result applies to any specified holomorphic scalar function that is nonzero on the declared domain. On a simply connected zero-free domain $U$, choose $g=\log\Dfun_N$ once and define $\Sfun_N^{(r)}(z)=\exp(-r g(z))$ for complex $r$. The bounded Banach-space result below uses classical holomorphic functional calculus; it is separate from the finite canonical-jet calculus of Part I.

\begin{standardfact}[Holomorphic functional calculus]\label{w08:migration:record:001}\label{w08:migration:sf:holomorphic_calculus}
Let $A$ be a bounded operator on a complex Banach space.  If $f$ is holomorphic on a neighborhood of $\Spec(A)$, then
\[
f(A)
=
\frac1{2\pi i}\int_\Gamma f(z)(zI-A)^{-1}\,dz
\]
for an admissible positively oriented contour $\Gamma$ lying in the holomorphy domain and the resolvent set, with winding number one about the spectrum and zero outside the domain. The calculus preserves sums, products, and composition.  We use the standard form from \cite{w08:DunfordSchwartz1958}; an accessible proof is given in \cite[Appendix A]{w08:TaylorBanachAlgebras}.
\end{standardfact}

\begin{proposition}[Operator reciprocal family]\label{w08:migration:record:002}\label{w08:migration:prop:operator_reciprocal}
Let $A$ be bounded and suppose $\Spec(A)$ lies in a simply connected region on which $\Dfun_N$ has no zeros.  Fix a holomorphic branch $g=\log\Dfun_N$ there.  Then
\[
\Sfun_N^{(r)}(A)
=
\exp\bigl(-r g(A)\bigr)
=
\bigl(\Dfun_N^{-r}\bigr)(A)
\]
is well defined and
\[
\Sfun_N^{(r)}(A)\Sfun_N^{(s)}(A)
=
\Sfun_N^{(r+s)}(A).
\]
If $(P_i)$ is a finite complete family of bounded idempotents, then
\[
P_i f(A)P_j
=
\frac1{2\pi i}
\int_\Gamma
f(z)P_i(zI-A)^{-1}P_j\,dz
\]
for every holomorphic $f$ on a neighborhood of the spectrum.
\end{proposition}

\begin{proof}
The spectral mapping theorem makes $\Dfun_N(A)$ invertible.  The product identity follows from multiplicativity of the functional calculus and the fixed logarithm.  Applying $P_i$ and $P_j$ to the Cauchy integral formula gives the packet formula.
\end{proof}


\KMfinish
\KMstart{09}
\def\KMchap{9}\def\KMguide{kmpart3}\def\KMpart{III}\def\KMrunning{Gaussian quadratic forms}\def\KMbridge{We turn from evolution to a single probability. A small error in the spectrum of a Gaussian quadratic form can matter when the requested tail probability is very small. We follow the uncertainty in the eigenvalues through the calculation of the tail.}
\def\chaptername{Chapter 9\space\textperiodcentered\space\S}
\KMreset{algorithm}
\KMreset{corollary}
\KMreset{definition}
\KMreset{example}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{remark}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother

\makeatletter

\definecolor{ink}{gray}{0}
\definecolor{bodyink}{gray}{0}
\definecolor{accent}{gray}{0}
\colorlet{gold}{KMumber}
\definecolor{muted}{gray}{0.2039}
\definecolor{pale}{gray}{0.9529}
\definecolor{rulecolor}{gray}{0.5451}
\definecolor{coverink}{gray}{0}
\colorlet{navy}{ink}
\colorlet{teal}{accent}
\colorlet{red}{KMrust}
\newcommand{\displayface}{\fontfamily{lmr}\fontseries{m}\fontshape{n}\selectfont}
\newcommand{\booklabel}[1]{{\rmfamily\small\scshape #1}}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent,
 pdftitle={The K-COS Method: Structured Gaussian Quadratic Forms, Spectral Compression, and Certified Extreme-Tail Evaluation},
 pdfauthor={Komorebi P.},pdfsubject={Realization Calculus: Mathematical Monographs},bookmarksopen=true,bookmarksopenlevel=0,bookmarksdepth=2,pdfdisplaydoctitle=true,pdfstartview=FitH}

\makeatletter
\makeatother
\AtBeginDocument{\normalsize\color{black}}
\setlength{\emergencystretch}{2.8em}

\newcolumntype{P}[1]{>{\RaggedRight\arraybackslash}p{#1}}
\hyphenpenalty=500
\clubpenalty=10000
\widowpenalty=10000
\displaywidowpenalty=10000
\raggedbottom
\setcounter{tocdepth}{0}
\setcounter{secnumdepth}{2}
\setlist{itemsep=3pt,topsep=5pt,parsep=0pt,leftmargin=1.6em}

\setlength{\textfloatsep}{22pt plus 3pt minus 2pt}
\setlength{\intextsep}{19pt plus 2pt minus 2pt}
\renewcommand{\topfraction}{.90}
\renewcommand{\bottomfraction}{.80}
\renewcommand{\textfraction}{.08}
\renewcommand{\floatpagefraction}{.68}
\setcounter{topnumber}{3}
\setcounter{totalnumber}{5}
\renewcommand{\arraystretch}{1.12}
\setlength{\tabcolsep}{5pt}
\setlength{\LTpre}{12pt}
\setlength{\LTpost}{12pt}

\renewcommand{\headrulewidth}{0pt}
\renewcommand{\footrulewidth}{0pt}
\renewcommand{\chaptermark}[1]{\markboth{#1}{}}
\newtheoremstyle{monotheorem}{11pt}{11pt}{\itshape}{}{\bfseries\color{black}}{.}{.5em}{}
\theoremstyle{monotheorem}
\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{algorithm}[theorem]{Algorithm}
\newtheorem{example}{Example}[chapter]
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\E}{\operatorname{\mathbb E}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Pp}{\mathbb P}
\newcommand{\eps}{\varepsilon}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\phit}{\phi_{\theta}}
\newcommand{\decl}[1]{\nolinkurl{#1}}
\newtcolorbox{scopebox}{enhanced,breakable,colback=pale,colframe=rulecolor,boxrule=0pt,borderline west={1pt}{0pt}{gold},arc=0pt,left=12pt,right=11pt,top=9pt,bottom=9pt,before skip=13pt,after skip=15pt}
\lstset{basicstyle=\ttfamily\fontsize{10.2}{13.2}\selectfont,columns=fullflexible,keepspaces=true,breaklines=true,breakatwhitespace=false,showstringspaces=false,frame=none,backgroundcolor=\color{pale},xleftmargin=9pt,xrightmargin=9pt,framesep=9pt,aboveskip=15pt,belowskip=15pt,commentstyle=\color{muted},keywordstyle=\color{accent}\bfseries}
\makeatletter

\makeatother
\newcommand{\partchapter}[2]{\noindent\hyperref[w09:#1]{{\color{muted}\ref*{w09:#1}}\hspace{1em}#2}\hfill{\color{muted}\pageref{w09:#1}}\par\vspace{4pt}}
\newcommand{\partoverview}{\begin{minipage}{\linewidth}\small\color{black}
\ifcase\value{part}\or
\partchapter{ch:gaussian}{Gaussian quadratic forms}
\or
\partchapter{ch:streaming}{Exact streamed representations}
\partchapter{ch:phases}{Polyphase propagation and scheduling}
\partchapter{ch:range}{Range cores and low-rank interfaces}
\partchapter{ch:spectrum}{Spectral uncertainty and exact completion}
\or
\partchapter{ch:packets}{Exponential tilting and spectral packets}
\partchapter{ch:inversion}{COS inversion and the analytic error budget}
\partchapter{ch:adaptive}{Adaptive evaluation and numerical interfaces}
\or
\partchapter{ch:intervals}{Directed probability enclosures}
\partchapter{ch:accuracy}{Accuracy-driven certification}
\partchapter{ch:evidence}{Numerical evidence and applications}
\partchapter{ch:synthesis}{Composition, scope, and contribution}
\fi\end{minipage}}
\newcommand{\monopart}[3]{\clearpage\refstepcounter{part}\label{w09:#1}\addcontentsline{toc}{part}{\thepart\space #2}\markboth{#2}{}\thispagestyle{plain}\vspace*{.5in}{\color{accent}\booklabel{Part \thepart}\par}\vspace{27pt}{\displayface\fontsize{43}{47}\selectfont\color{black}\raggedright#2\par}\vspace{23pt}{\color{gold}\rule{40pt}{.8pt}}\par\vspace{19pt}\begin{minipage}{.91\linewidth}\fontsize{12.4}{17}\selectfont #3\end{minipage}\vfill{\color{rulecolor}\rule{\linewidth}{.4pt}}\par\vspace{15pt}\partoverview\vspace*{.3in}\clearpage}
\newcommand{\monocover}{\begin{titlepage}\thispagestyle{empty}
\begin{tikzpicture}[remember picture,overlay]
\fill[coverink] (current page.south west) rectangle (current page.north east);
\node[anchor=north west,text=rulecolor,inner sep=0pt] at ([xshift=.94in,yshift=-.93in]current page.north west) {\booklabel{Realization Calculus / Mathematical Monographs}};
\draw[gold,line width=.8pt] ([xshift=.94in,yshift=-1.46in]current page.north west)--++(.55in,0);
\node[anchor=north west,align=left,text=white,inner sep=0pt] at ([xshift=.88in,yshift=-1.80in]current page.north west) {\displayface\fontsize{67}{70}\selectfont\begin{tabular}{@{}l@{}}The K-COS\\Method\end{tabular}};
\node[anchor=north west,align=left,text=white,inner sep=0pt,text width=6.0in] at ([xshift=.94in,yshift=-4.20in]current page.north west) {\displayface\fontsize{23}{29}\selectfont Structured Gaussian Quadratic Forms,\\Spectral Compression, and\\Certified Extreme-Tail Evaluation};
\draw[rulecolor!35!coverink,line width=.4pt] ([xshift=.94in,yshift=1.57in]current page.south west)--([xshift=-.94in,yshift=1.57in]current page.south east);
\node[anchor=south west,text=white,inner sep=0pt] at ([xshift=.94in,yshift=.99in]current page.south west) {\displayface\fontsize{17}{21}\selectfont Komorebi P.};
\end{tikzpicture}\null\end{titlepage}\setcounter{page}{2}}
\newcommand{\monotitle}{\clearpage\thispagestyle{empty}\vspace*{.2in}{\color{accent}\booklabel{Realization Calculus}\par}\vspace{.62in}{\displayface\fontsize{52}{55}\selectfont\color{black}The K-COS\\Method\par}\vspace{.38in}{\displayface\fontsize{23}{28}\selectfont\color{black}Structured Gaussian Quadratic Forms,\\Spectral Compression, and\\Certified Extreme-Tail Evaluation\par}\vspace{.32in}{\color{gold}\rule{38pt}{.8pt}}\vfill{\displayface\fontsize{18}{22}\selectfont Komorebi P.\par}\vspace{.22in}{\small\color{muted}A mathematical monograph in four parts.\par}\vspace*{.35in}\clearpage\setcounter{page}{1}}
\renewcommand{\bibname}{References}

\newcommand{\chapterlead}[1]{\begingroup\fontsize{11.6}{15.7}\selectfont\color{black}#1\par\endgroup\vspace{3pt}}
\AtBeginEnvironment{theorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{proposition}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{corollary}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{lemma}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proof}{\Needspace{3\baselineskip}}
\renewcommand{\bibname}{References}

\makeatother

\title[The K-COS Method]{The K-COS Method: Structured Gaussian Quadratic Forms, Spectral Compression, and Certified Extreme-Tail Evaluation}
\author{Komorebi P.}
\date{}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}
\providecommand{\openany}{}\renewcommand{\cleardoublepage}{\clearpage}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother
\makeatletter
\@ifundefined{color@ink}{}{\colorlet{ink}{black}}%
\@ifundefined{color@Ink}{}{\colorlet{Ink}{black}}%
\@ifundefined{color@Text}{}{\colorlet{Text}{black}}%
\@ifundefined{color@accent}{}{\colorlet{accent}{black}}%
\@ifundefined{color@Accent}{}{\colorlet{Accent}{black}}%
\@ifundefined{color@Navy}{}{\colorlet{Navy}{black}}%
\@ifundefined{color@Muted}{}{\colorlet{Muted}{black}}%
\@ifundefined{color@muted}{}{\colorlet{muted}{black}}%
\@ifundefined{color@MutedInk}{}{\colorlet{MutedInk}{black}}%
\@ifundefined{color@bodyink}{}{\colorlet{bodyink}{black}}%
\@ifundefined{color@bodyInk}{}{\colorlet{bodyInk}{black}}%
\@ifundefined{color@RCInk}{}{\colorlet{RCInk}{black}}%
\@ifundefined{color@RCPlum}{}{\colorlet{RCPlum}{black}}%
\@ifundefined{color@RCMulberry}{}{\colorlet{RCMulberry}{black}}%
\@ifundefined{color@TextInk}{}{\colorlet{TextInk}{black}}%
\@ifundefined{color@DeepBlue}{}{\colorlet{DeepBlue}{black}}%
\@ifundefined{color@PaperInk}{}{\colorlet{PaperInk}{black}}%
\@ifundefined{color@inkblack}{}{\colorlet{inkblack}{black}}%
\@ifundefined{color@Blue}{}{\colorlet{Blue}{black}}%
\@ifundefined{color@Teal}{}{\colorlet{Teal}{black}}%
\@ifundefined{color@Primary}{}{\colorlet{Primary}{black}}%
\@ifundefined{color@inktext}{}{\colorlet{inktext}{black}}%
\@ifundefined{color@Dark}{}{\colorlet{Dark}{black}}%
\@ifundefined{color@heading}{}{\colorlet{heading}{black}}%
\@ifundefined{color@textink}{}{\colorlet{textink}{black}}%
\@ifundefined{color@Ocean}{}{\colorlet{Ocean}{black}}%
\@ifundefined{color@BookInk}{}{\colorlet{BookInk}{black}}%
\@ifundefined{color@ColorText}{}{\colorlet{ColorText}{black}}%

\renewcommand{\monopart}[3]{\part{#2}\label{w09:#1}\noindent #3\par\medskip\noindent\partoverview\par}
\let\cleardoublepage\clearpage
\renewcommand{\chapterlead}[1]{\par\noindent #1\par\medskip}

\ifdefined\hypersetup\hypersetup{hidelinks,colorlinks=false,linkcolor=black,citecolor=black,urlcolor=black}\fi

\makeatother
\let\cleardoublepage\clearpage\let\cleartooddpage\clearpage
\bookmarksetup{depth=3}

\KMbegin
\counterwithout*{figure}{chapter}\counterwithout*{table}{chapter}

\expandafter\def\csname KMF/09/figure_01_residualization_geometry.pdf\endcsname{1}%
\expandafter\def\csname KMP/09/figure_01_residualization_geometry.pdf\endcsname{1}
\expandafter\def\csname KMF/09/figure_02_exact_block_kernel_assembly.pdf\endcsname{2}%
\expandafter\def\csname KMP/09/figure_02_exact_block_kernel_assembly.pdf\endcsname{2}
\expandafter\def\csname KMF/09/figure_03_memory_law.pdf\endcsname{3}%
\expandafter\def\csname KMP/09/figure_03_memory_law.pdf\endcsname{3}
\expandafter\def\csname KMF/09/figure_04_polyphase_lightcone.pdf\endcsname{4}%
\expandafter\def\csname KMP/09/figure_04_polyphase_lightcone.pdf\endcsname{4}
\expandafter\def\csname KMF/09/figure_05_phase_local_rank.pdf\endcsname{5}%
\expandafter\def\csname KMP/09/figure_05_phase_local_rank.pdf\endcsname{5}

\expandafter\def\csname KMF/09/figure_12_double_buffer_model.pdf\endcsname{6}%
\expandafter\def\csname KMP/09/figure_12_double_buffer_model.pdf\endcsname{6}

\expandafter\def\csname KMF/09/figure_14_dual_budget_tail_bridge.pdf\endcsname{7}%
\expandafter\def\csname KMP/09/figure_14_dual_budget_tail_bridge.pdf\endcsname{7}
\expandafter\def\csname KMF/09/figure_15_range_core_certification.pdf\endcsname{8}%
\expandafter\def\csname KMP/09/figure_15_range_core_certification.pdf\endcsname{8}
\expandafter\def\csname KMF/09/figure_16_trace_moment_vs_weyl.pdf\endcsname{9}%
\expandafter\def\csname KMP/09/figure_16_trace_moment_vs_weyl.pdf\endcsname{9}
\expandafter\def\csname KMF/09/figure_17_residual_rank_completion.pdf\endcsname{10}%
\expandafter\def\csname KMP/09/figure_17_residual_rank_completion.pdf\endcsname{10}
\expandafter\def\csname KMF/09/figure_18_realistic_ld_effective_rank.pdf\endcsname{11}%
\expandafter\def\csname KMP/09/figure_18_realistic_ld_effective_rank.pdf\endcsname{11}

\expandafter\def\csname KMF/09/figures_production/figure_01_residualization_geometry.pdf\endcsname{1}%
\expandafter\def\csname KMP/09/figures_production/figure_01_residualization_geometry.pdf\endcsname{1}
\expandafter\def\csname KMF/09/figures_production/figure_02_exact_block_kernel_assembly.pdf\endcsname{2}%
\expandafter\def\csname KMP/09/figures_production/figure_02_exact_block_kernel_assembly.pdf\endcsname{2}
\expandafter\def\csname KMF/09/figures_production/figure_03_memory_law.pdf\endcsname{3}%
\expandafter\def\csname KMP/09/figures_production/figure_03_memory_law.pdf\endcsname{3}
\expandafter\def\csname KMF/09/figures_production/figure_04_polyphase_lightcone.pdf\endcsname{4}%
\expandafter\def\csname KMP/09/figures_production/figure_04_polyphase_lightcone.pdf\endcsname{4}
\expandafter\def\csname KMF/09/figures_production/figure_05_phase_local_rank.pdf\endcsname{5}%
\expandafter\def\csname KMP/09/figures_production/figure_05_phase_local_rank.pdf\endcsname{5}

\expandafter\def\csname KMF/09/figures_production/figure_12_double_buffer_model.pdf\endcsname{6}%
\expandafter\def\csname KMP/09/figures_production/figure_12_double_buffer_model.pdf\endcsname{6}

\expandafter\def\csname KMF/09/figures_production/figure_14_dual_budget_tail_bridge.pdf\endcsname{7}%
\expandafter\def\csname KMP/09/figures_production/figure_14_dual_budget_tail_bridge.pdf\endcsname{7}
\expandafter\def\csname KMF/09/figures_production/figure_15_range_core_certification.pdf\endcsname{8}%
\expandafter\def\csname KMP/09/figures_production/figure_15_range_core_certification.pdf\endcsname{8}
\expandafter\def\csname KMF/09/figures_production/figure_16_trace_moment_vs_weyl.pdf\endcsname{9}%
\expandafter\def\csname KMP/09/figures_production/figure_16_trace_moment_vs_weyl.pdf\endcsname{9}
\expandafter\def\csname KMF/09/figures_production/figure_17_residual_rank_completion.pdf\endcsname{10}%
\expandafter\def\csname KMP/09/figures_production/figure_17_residual_rank_completion.pdf\endcsname{10}
\expandafter\def\csname KMF/09/figures_production/figure_18_realistic_ld_effective_rank.pdf\endcsname{11}%
\expandafter\def\csname KMP/09/figures_production/figure_18_realistic_ld_effective_rank.pdf\endcsname{11}

\expandafter\def\csname KMF/09/figures_production/worked_enclosure_refinement.pdf\endcsname{12}%
\expandafter\def\csname KMP/09/figures_production/worked_enclosure_refinement.pdf\endcsname{12}
\expandafter\def\csname KMF/09/figures_production/worked_packet_error.pdf\endcsname{13}%
\expandafter\def\csname KMP/09/figures_production/worked_packet_error.pdf\endcsname{13}
\expandafter\def\csname KMF/09/figures_production/worked_tilt.pdf\endcsname{14}%
\expandafter\def\csname KMP/09/figures_production/worked_tilt.pdf\endcsname{14}

\expandafter\def\csname KMF/09/worked_enclosure_refinement.pdf\endcsname{12}%
\expandafter\def\csname KMP/09/worked_enclosure_refinement.pdf\endcsname{12}
\expandafter\def\csname KMF/09/worked_packet_error.pdf\endcsname{13}%
\expandafter\def\csname KMP/09/worked_packet_error.pdf\endcsname{13}
\expandafter\def\csname KMF/09/worked_tilt.pdf\endcsname{14}%
\expandafter\def\csname KMP/09/worked_tilt.pdf\endcsname{14}
\let\KMOriginalGraphics\includegraphics
\DeclareDocumentCommand{\KMchaptergraphic}{O{}m}{%
  \ifcsname KMF/09/#2\endcsname
    \typeout{KMF:09:\csname KMF/09/#2\endcsname}%
    \csname KMpacked/fig09-\csname KMF/09/#2\endcsname\endcsname{#1}%
  \else
    \PackageError{Volume}{Unknown graphic #2 in work 09}{Check the figure map.}%
  \fi
}

\KMflowchapter\KMflowpart\KMflexfloats
\hypertarget{work09}{}\label{work09}\pdfbookmark[1]{09. The K-COS Method — Structured Gaussian Quadratic Forms, Spectral Compression, and Certified Extreme-Tail Evaluation}{workmark09}

\hypersetup{pageanchor=true}

\frontmatter
\maketitle

\hypersetup{pageanchor=true}
%
\chapter*{Preface}\markboth{Preface}{}
A Gaussian quadratic-form probability is often presented as an inversion problem. In a large calculation, the spectrum required by that inversion must first be obtained. Data may not fit in memory. A structural approximation may discard couplings. A reduced basis may leave part of the range unresolved. Each choice affects what can ultimately be said about the probability.

We begin with the exact Gaussian reduction to a weighted sum of independent squares and derive an interval for the requested tail probability. Between them lie streamed factors, phase blocks, range cores, spectral intervals, and local transform expansions. Changing representation reduces the work only if the mathematical object is preserved or the resulting error is controlled.

K-COS is the transform method at the end of this construction. Exponential tilting moves an upper-tail query toward the center of a reweighted law. Centered spectral packets reduce repeated evaluations of the cumulant generating function. Fourier-cosine inversion evaluates the weighted tail functional. Packet approximation, finite support, and omitted modes contribute separate errors. Their separate bounds make refinement possible.

The distinction between exact representation and controlled approximation runs throughout the argument. So does the distinction between a real-arithmetic theorem and a computed interval with outward rounding. These are the interfaces that determine which parts of the method can be composed.

We begin with Gaussian laws and then use the structure of the operators to recover spectral data. We next study the packet decomposition and inversion formula. Finally, we enclose the probability and test the accuracy of the enclosure. We follow one four-dimensional example from the initial factorization to a probability bound that can be checked independently. We give further examples in the \hyperlink{plate188}{\emph{Visual Supplement}}. The appendices discuss the finite identities, reproducible computations, and notation.

We assume familiarity with finite-dimensional linear algebra, Gaussian probability, and basic numerical analysis. Written proofs carry the mathematical argument. The accompanying numerical and formal sources provide distinct, explicitly delimited forms of supporting evidence.

\chapter*{Organization of the argument}\markboth{Organization of the argument}{}
\section*{Following the calculation}
For the complete matrix-to-tail route, read the sections in order. For a supplied spectrum, read the Gaussian reductions in Section~\ref{w09:ch:gaussian}, then Sections~\ref{w09:ch:packets}--\ref{w09:ch:accuracy}. The intervening sections on operators explain what must be established when the spectrum is not already known.

A recurring example begins in Section~\ref{w09:sec:worked-law} with an exact dyadic factor and spectrum $(1,1,2,2)$. Section~\ref{w09:sec:worked-stream} changes its storage partition. Section~\ref{w09:sec:worked-tilt} derives the tilt and packets. Section~\ref{w09:sec:worked-enclosure} completes the enclosure and compares it with a closed-form probability.

\section*{Interpreting the answer}
A directed calculation returns an outward interval $[p_-,p_+]$. Requested multiplicative tolerance $\varepsilon>0$ is accepted only if $p_->0$ and
\[
\frac{p_+}{p_-}-1\le\varepsilon.
\]
A plausible point estimate can still fail this test. Failure means that the requested accuracy was not certified. Agreement with an independent value is useful evidence, but cannot replace the interval inequality.

The supplied directed backend requires an exact positive spectrum with rank greater than two, a nonnegative threshold, an admissible positive tilt, and a support endpoint above the threshold. Its automatic planner handles queries above the mean. The analytic packet theory has broader rank coverage, but its binary64 implementation does not inherit a directed-rounding guarantee.

For matrix inputs, certification targets the exact Gram matrix of the stored binary64 factor. Preprocessing and statistical-model validity are separate obligations. Signed and noncentral reductions are exact mathematics, but their supplied numerical paths have narrower guarantees than the positive directed backend.

Appendix~\ref{w09:app:lean} gives the finite algebra and order estimates. Appendix~\ref{w09:app:reproduction} lists the computations and their hypotheses. A probability bound requires each analytic and numerical input to satisfy its own error estimate.

\chapter*{Notation and conventions}\markboth{Notation and conventions}{}
In this chapter we assume that all vector spaces and matrices are finite dimensional unless stated otherwise. Matrices and factors are real, while transform arguments may be complex. Gaussian components in a spectral reduction are independent standard normal variables. Logarithms are natural unless the base is displayed.

\begin{longtable}{@{}P{.18\linewidth}P{.76\linewidth}@{}}
\toprule Symbol & Meaning\\\midrule\endhead
$A$ & A factor. In the streaming construction, $A\in\mathbb R^{n\times m}$.\\
$K=AA^\top$ & The sample-space Gram matrix.\\
$H=A^\top A$ & The feature-space Gram matrix in the phase construction. Elsewhere $H$ denotes the explicitly defined symmetric coefficient matrix.\\
$Q$ & The scalar Gaussian quadratic form whose law is being evaluated.\\
$\lambda_j$ & Its nonzero spectral coefficients, including multiplicity.\\
$q$ & The threshold in $P(Q\ge q)$.\\
$\kappa(s)$ & The cumulant generating function, $\log\mathbb E e^{sQ}$.\\
$\theta$ & A positive tilt in the moment-generating-function domain.\\
$b$, $N$ & The upper support endpoint and the number of retained COS modes.\\
$u_k$, $J_k$ & Frequency $k\pi/b$ and its exponentially weighted payoff integral.\\
$\|\cdot\|_2$ & Euclidean vector norm or induced matrix norm, as appropriate.\\
$\|\cdot\|_F$ & Frobenius norm.\\
$M\succeq0$ & Positive semidefiniteness.\\
\bottomrule
\end{longtable}
\setcounter{table}{0}
The symbols $U$, $B$, and $R$ have locally defined linear-algebra roles. A core or basis is never assumed to span the exact range unless that hypothesis is stated. Nonzero spectra are compared with multiplicity. Additional zero eigenvalues in an oversized core do not change the quadratic-form law.

The implementation retains some earlier variable names. Appendix~\ref{w09:app:reproduction} maps those names to the notation used here. Printed endpoint strings, not rounded display fields, are the numerical record of an enclosure.
\par\Needspace{5\baselineskip}
\tableofcontents
\par\Needspace{5\baselineskip}
\par\FloatBarrier
\monopart{part:gaussian}{Gaussian quadratic forms}{A Gaussian quadratic form has several equivalent representations. We begin with the laws they describe, the hypotheses that make them equivalent, and a small calculation that will accompany the development.}
%
\chapter{Gaussian quadratic forms}\label{w09:ch:gaussian}
\chapterlead{A quadratic statistic may be presented as a matrix, a factor, or a list of
spectral coefficients. The representation determines how the calculation is
organized. Under the Gaussian model, the spectrum determines the law.
This section fixes that distinction before any numerical approximation is
introduced.}
\label{w09:sec:gaussian-core}

The primary mathematical object is a Gaussian quadratic form.

\section{Central positive forms}

Let
\[
X\sim N(0,\Sigma),
\qquad
M\succeq0,
\]
and write \(S=\Sigma^{1/2}\).  With \(X=SZ\), \(Z\sim N(0,I)\),
\[
Q=X^\top MX
=
Z^\top(SMS)Z.
\]
If the nonzero eigenvalues of the positive semidefinite operator
\[
H=SMS
\]
are \(\lambda_1,\ldots,\lambda_r\), then
\[
\boxed{
Q\overset d=
\sum_{j=1}^r\lambda_jZ_j^2.
}
\]

Here and throughout the central reductions, the variables $Z_j$ are independent
standard normal variables. The numerical tail problem therefore depends only
on a positive spectrum, regardless of how that spectrum was generated.
If there are no nonzero coefficients, then $Q=0$ almost surely and
$P(Q\ge q)=1$ for $q\le0$, while $P(Q\ge q)=0$ for $q>0$.
This deterministic case is handled directly, without a saddlepoint or an
inversion calculation.

\begin{proposition}[Representation equivalence]\label{w09:claim:final-2-1}
The same central quadratic-form law may be supplied by any of the following:
\begin{enumerate}
\item a nonnegative spectrum \(\{\lambda_j\}\).
\item a positive semidefinite matrix \(H\).
\item a factor \(A\) with \(H=AA^\top\) or \(H=A^\top A\).
\item a replayable streamed factor
\[
A=[A_1\ \cdots\ A_B].
\]
\end{enumerate}
The nonzero spectra of \(AA^\top\) and \(A^\top A\) are identical, and
\[
AA^\top=\sum_bA_bA_b^\top.
\]
\end{proposition}

\begin{proof}
If $AA^\top u=\lambda u$ with $\lambda>0$, then $A^\top u\ne0$ and
$A^\top A(A^\top u)=\lambda A^\top u$. Conversely, an eigenvector
$v$ of $A^\top A$ with positive eigenvalue maps to the eigenvector $Av$
of $AA^\top$. These maps restrict to inverse isomorphisms of the
corresponding eigenspaces after scaling, so multiplicities agree.
Horizontal concatenation gives $AA^\top=\sum_b A_bA_b^\top$ by direct
matrix multiplication. Orthogonal diagonalization then identifies the
associated Gaussian quadratic-form laws.
\end{proof}

This proposition is the domain-independent source of the memory-bounded
streaming method developed below.

\section{Central indefinite forms}

The positive case is not the natural boundary of the central theory.  Let
\[
X\sim N(0,\Sigma),
\qquad
M=M^\top,
\]
where $M$ may be indefinite, and again write $S=\Sigma^{1/2}$.  The symmetric
operator
\[
H=SMS
\]
has a real signed spectrum.

\begin{theorem}[Exact central signed reduction]\label{w09:claim:final-2-2}
If $\lambda_1,\ldots,\lambda_r$ are the nonzero eigenvalues of $H$, then
\[
\boxed{
X^\top M X
\overset d=
\sum_{j=1}^r\lambda_jZ_j^2.
}
\]
\end{theorem}

\begin{proof}
Write $X=SZ$ with $Z\sim N(0,I)$ and diagonalize
\[
SMS=V\Lambda V^\top.
\]
Rotational invariance of the standard normal gives
\[
Z^\top V\Lambda V^\top Z
\overset d=
\sum_j\lambda_jZ_j^2.
\]
No positivity assumption on $M$ is needed for this central reduction.
\end{proof}

The sign pattern determines the support.  If every $\lambda_j\ge0$, the lower
endpoint is zero.  If every $\lambda_j\le0$, the upper endpoint is zero.  If
both signs occur, the distribution is unbounded in both directions.

For the right-tail path, the cumulant generating function is
\[
\kappa(s)
=
-\frac12\sum_j\log(1-2s\lambda_j),
\]
with real domain
\[
\boxed{
\max_{\lambda_j<0}\frac{1}{2\lambda_j}
< s <
\min_{\lambda_j>0}\frac{1}{2\lambda_j}.
}
\]
Here a missing negative or positive spectral set gives a domain endpoint
\(-\infty\) or \(+\infty\), respectively.
When $q>E[Q]=\sum_j\lambda_j$, the saddlepoint is the unique positive solution
of
\[
\kappa'(\theta)=q
\]
inside this domain whenever a positive spectral component is present.  The
negative-only case with at least one nonzero coefficient has a positive
saddlepoint only for $E[Q]<q<0$. Indeed, $\kappa'(\theta)$ increases from
$E[Q]$ to zero as $\theta\to\infty$. For $q\ge0$ its survival
probability is zero, and no finite positive saddlepoint solves the query.

The packet representation is sign aware: positive and negative eigenvalues are
clustered separately, and each same-sign packet stores a center $\mu$ and
centered moments.  The local expansion remains
\[
-\frac12\log(1-2s(\mu+\delta))
=
-\frac12\log(1-2s\mu)
+
\frac12\sum_{n\ge1}
\frac{\alpha(s)^n\delta^n}{n},
\qquad
\alpha(s)=\frac{2s}{1-2s\mu},
\]
with the same geometric remainder condition
\[
|\alpha(s)|\max|\delta|<1.
\]

A useful distinction appears in the Fourier tail.  Under the saddlepoint tilt,
\[
\left|\phi_\theta(t)\right|
=
\prod_j
\left[
1+
\left(
\frac{2\lambda_j t}{1-2\theta\lambda_j}
\right)^2
\right]^{-1/4}.
\]
If $r$ coefficients are nonzero, then asymptotically
\[
|\phi_\theta(t)|=O(|t|^{-r/2}).
\]
Thus certification difficulty depends strongly on spectral rank, not only on
how small the requested probability is.

The signed law has an exact spectral reduction, but its numerical
certification requires bounds appropriate to its support and Fourier decay.
The finite-endpoint, mixed-sign, and low-rank controls are developed in
Section~\ref{w09:ch:evidence}.

\section{Noncentral positive forms}

Let
\[
X\sim N(\mu,\Sigma),
\qquad
M\succeq0.
\]
Again set \(S=\Sigma^{1/2}\) and diagonalize
\[
SMS=V\Lambda V^\top.
\]
Writing
\[
c=V^\top SM\mu,
\]
each positive-eigenvalue direction satisfies
\[
\lambda_iY_i^2+2c_iY_i
=
\lambda_i
\left(
Y_i+\frac{c_i}{\lambda_i}
\right)^2
-
\frac{c_i^2}{\lambda_i}.
\]

\begin{theorem}[Exact noncentral reduction]\label{w09:claim:final-2-3}
For the positive eigenvalues \(\lambda_i>0\),
\[
\boxed{
Q
\overset d=
q_0
+
\sum_i
\lambda_i
\chi^2_1(\delta_i),
}
\]
where
\[
\delta_i=
\left(\frac{c_i}{\lambda_i}\right)^2
\]
and
\[
q_0
=
\mu^\top M\mu
-
\sum_i\frac{c_i^2}{\lambda_i}
\ge0.
\]
The noncentral chi-square components are independent. To state the
zero-shift condition precisely, put $T=M^{1/2}S$, $b=M^{1/2}\mu$,
and let $P_T$ be the orthogonal projector onto $\operatorname{range}(T)$.
Then
\[
q_0=\|(I-P_T)b\|^2.
\]
Thus $q_0=0$ exactly when $M^{1/2}\mu\in\operatorname{range}(M^{1/2}S)$.
In particular, $\Sigma\succ0$ is sufficient. For singular covariance the
shift is the squared deterministic component perpendicular to the random
range in these weighted coordinates.
\end{theorem}

\begin{proof}
Expand
\[
(\mu+SZ)^\top M(\mu+SZ)
=
Z^\top SMSZ
+
2\mu^\top MSZ
+
\mu^\top M\mu
\]
and rotate by \(V\).  Completing the square gives the displayed
noncentral components.  For a null vector of \(SMS\),
\[
M^{1/2}Sv=0,
\]
hence
\[
v^\top SM\mu
=
(M^{1/2}Sv)^\top M^{1/2}\mu
=
0,
\]
so there is no unresolved stochastic linear term in a zero-eigenvalue
direction. For the positive eigenvectors $v_i$ of $T^\top T=SMS$,
the vectors $Tv_i/\sqrt{\lambda_i}$ form an orthonormal basis of
$\operatorname{range}(T)$. Their inner products with $b$ are
$c_i/\sqrt{\lambda_i}$. Hence the subtracted sum equals $\|P_Tb\|^2$,
leaving $q_0=\|(I-P_T)b\|^2\ge0$. Orthogonal rotation preserves
independence of the normal coordinates, so the squared components are
independent as stated.
\end{proof}

The numerical interface implements this reduction directly.  In an isotropic
control,
\[
\Sigma=I,\qquad M=aI,\qquad a>0,
\]
the law collapses to the exact scaled noncentral chi-square distribution
\[
Q/a\sim\chi^2_d(\|\mu\|^2).
\]

The numerical controls for this reduction appear in
Section~\ref{w09:ch:evidence}. They test a floating analytic-ledger engine and
are not assigned the directed-enclosure guarantee of the central positive
backend.

\section{Decomposition axes}

The solver separates four logically different representations:
\[
\boxed{
\text{storage blocks}
\circ
\text{structural phases}
\circ
\text{Krylov/range compression}
\circ
\text{spectral tail packets}.
}
\]
Storage blocks answer where data reside.  Structural phases answer how the
operator propagates.  Krylov/range compression answers which subspace has
actually been resolved.  Spectral packets answer how the final transform is
evaluated.  These decompositions should not be conflated.

\section{A factor, a spectrum, and an exact law}\label{w09:sec:worked-law}
We will follow one small example through the remaining parts of the book. Its entries are exact binary fractions, so the same matrix can be used for symbolic algebra and for a binary64 input without introducing an input-rounding ambiguity. Set
\[
A=\frac12
\begin{pmatrix}
 1& 1& 1& 1& 1& 1\\
 1&-1& 1&-1& 1&-1\\
 1& 1&-1&-1&-1&-1\\
 1&-1&-1& 1&-1& 1
\end{pmatrix}.
\]
Multiplication gives
\[
K=AA^\top=\frac12
\begin{pmatrix}
3&0&-1&0\\0&3&0&-1\\-1&0&3&0\\0&-1&0&3
\end{pmatrix}.
\]
The orthogonal matrix
\[
V=\frac12
\begin{pmatrix}
1&1&1&1\\1&-1&1&-1\\1&1&-1&-1\\1&-1&-1&1
\end{pmatrix}
\]
satisfies $V^\top K V=\operatorname{diag}(1,1,2,2)$. For $Z\sim N(0,I_4)$,
\[
Q=Z^\top KZ\ \overset d=\ Y+2W,
\qquad Y,W\text{ independent with law }\chi^2_2.
\]
The spectrum is therefore $(1,1,2,2)$ and $\mathbb E Q=6$. The six-dimensional feature Gram $A^\top A$ has these same four nonzero eigenvalues and two additional zeros.

Here the probability law also has a closed form. The densities of $Y$ and $2W$ are $\tfrac12e^{-x/2}$ and $\tfrac14e^{-x/4}$ on the nonnegative half-line. Their convolution is
\[
f_Q(x)=\int_0^x\frac12e^{-y/2}\frac14e^{-(x-y)/4}\,dy
       =\frac12\bigl(e^{-x/4}-e^{-x/2}\bigr).
\]
Integrating from $q$ to infinity gives
\begin{equation}
P(Q\ge q)=2e^{-q/4}-e^{-q/2},\qquad q\ge0.
\label{w09:eq:worked-exact-tail}
\end{equation}
At $q=40$ the probability is approximately $9.079779837\times10^{-5}$. This formula will be used as an independent control, not as a shortcut inside the COS calculation. The next part begins with the factor $A$ and asks which operations may change its storage or basis without changing this law.
\monopart{part:operators}{Structured operators and spectral recovery}{The factor need not fit in memory, and not every part of its action is relevant to a given query. Exact streaming, phase structure, and range compression address these questions separately. Spectral bounds account for what a reduction leaves unresolved.}
%
\chapter{Exact streamed representations}\label{w09:ch:streaming}
\chapterlead{Large factors need not be resident all at once. The identities in this
chapter separate total data size from the working set without changing the
operator. A storage partition is therefore a choice about execution, not a
statistical approximation. Weighted features provide a concrete construction,
but every subsequent identity applies to a supplied real factor.}
\section{Weighted-feature specialization}\label{w09:sec:final-7}

A prominent application constructs the general factor from weighted,
covariate-residualized features.  The sequence kernel association test (SKAT) provides one application
\cite{w09:Wu2011}, but the same formulas apply to any feature matrix with
nonnegative column weights.

Let
\[
G\in\mathbb R^{n\times m},
\qquad
W=\operatorname{diag}(w_1,\ldots,w_m),
\quad w_j\ge 0,
\]
and let \(Q_X\in\mathbb R^{n\times p}\) have orthonormal columns spanning
the null-model covariates.  Define
\[
M_X=I-Q_XQ_X^\top,
\qquad
A=M_XGW^{1/2},
\qquad
K=AA^\top.
\]

The central implementation difficulty is not the algebraic size of the
model but the mismatch between the total factor size \(n\times m\) and the
working memory of an accelerator.  We use the fact that
several decompositions act on different mathematical coordinates and therefore
compose:
\[
\boxed{
\text{storage blocks}
\circ
\text{structural phases}
\circ
\text{Krylov/range compression}
\circ
\text{spectral tail packets}.
}
\]

Storage blocking controls residence.  Structural phases encode linkage-disequilibrium (LD) windows,
annotations, frequency bands, or other coordinate groups.  Krylov methods
compress the operator to the rank actually requested.  Spectral packets
compress the final generalized-\(\chi^2\) transform.

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=\linewidth]{figures_production/figure_01_residualization_geometry.pdf}
\caption{Orthogonal residualization separates a feature into a component in the covariate span and a component retained by $M_X$. The diagram is an illustrative coordinate model. The identity behind it is the exact projector decomposition.}
\label{w09:fig:residualization-geometry}
\end{figure}

\section{Variant-block Gram decomposition}\label{w09:sec:final-8}

Partition the variant indices into disjoint blocks
\[
\{1,\ldots,m\}
=
J_1\sqcup\cdots\sqcup J_B.
\]
Let
\[
G_b=G_{[:,J_b]},
\qquad
W_b=W_{J_b,J_b},
\qquad
A_b=M_XG_bW_b^{1/2}.
\]
Then
\[
A=[A_1\ \cdots\ A_B].
\]

\begin{theorem}[Additive block Gram identity]\label{w09:claim:final-8-1}
\[
\boxed{
K
=
AA^\top
=
\sum_{b=1}^B A_bA_b^\top
=
M_X
\left(
\sum_{b=1}^B G_bW_bG_b^\top
\right)
M_X.
}
\]
\end{theorem}

\begin{proof}
Horizontal concatenation gives
\[
[A_1\ \cdots\ A_B]
\begin{bmatrix}
A_1^\top\\
\vdots\\
A_B^\top
\end{bmatrix}
=
\sum_bA_bA_b^\top.
\]
The final form follows from
\(A_b=M_XG_bW_b^{1/2}\) and
\(M_X^\top=M_X=M_X^2\).
\end{proof}

\begin{remark}\label{w09:claim:final-8-2}
The theorem is exact for every partition.  Block boundaries are execution
parameters, not statistical parameters.
\end{remark}

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=\linewidth]{figures_production/figure_02_exact_block_kernel_assembly.pdf}
\caption{Each resident column block contributes a complete sample-space Gram summand $A_bA_b^{\mathsf T}$. Adding the summands recovers $AA^{\mathsf T}$ exactly. Storage partitioning changes residence and evaluation order, not the represented operator.}
\label{w09:fig:block-kernel-assembly}
\end{figure}

\section{Exact streamed kernel actions}\label{w09:sec:final-9}

\begin{theorem}[One-pass sample-space streaming action]\label{w09:claim:final-9-1}
For every block vector \(V\in\mathbb R^{n\times s}\),
\[
\boxed{
KV
=
M_X
\sum_{b=1}^B
G_bW_bG_b^\top
M_XV.
}
\]
\end{theorem}

\begin{proof}
Apply the additive block Gram identity to \(KV\), then associate each block
product as
\[
G_bW_b(G_b^\top M_XV).
\]
\end{proof}

\begin{algorithm}[Streamed \(KV\)]\label{w09:claim:final-9-2}
\begin{enumerate}[label=\arabic*.]
\item Compute \(U=M_XV\).
\item Set \(Y=0\).
\item For each resident block \(b\), compute
\[
T_b=G_b^\top U,
\qquad
Y\leftarrow Y+G_b(W_bT_b).
\]
\item Return \(M_XY\).
\end{enumerate}
\end{algorithm}

\begin{corollary}[Working memory independent of total variant count]\label{w09:claim:final-9-3}
If at most \(c\) variants are resident and the block-vector width is \(s\),
then the algebraic working set is
\[
\boxed{
O(nc+ns+cs+np),
}
\]
independent of total variant count \(m\).
\end{corollary}

\section{Streamed factor actions and Golub--Kahan}\label{w09:sec:final-10}

Let \(V\in\mathbb R^{m\times s}\) be partitioned conformally:
\[
V=
\begin{bmatrix}
V_1\\
\vdots\\
V_B
\end{bmatrix}.
\]

\begin{theorem}[Streamed \(AV\)]\label{w09:claim:final-10-1}
\[
\boxed{
AV
=
M_X
\sum_{b=1}^B
G_bW_b^{1/2}V_b.
}
\]
\end{theorem}

\begin{theorem}[Streamed \(A^\top U\)]\label{w09:claim:final-10-2}
For \(U\in\mathbb R^{n\times s}\),
\[
\boxed{
(A^\top U)_b
=
W_b^{1/2}G_b^\top M_XU.
}
\]
\end{theorem}

\begin{proof}
Both identities follow by substituting
\(A=M_XGW^{1/2}\) and partitioning the variant coordinate.
\end{proof}

\begin{corollary}[Streaming Golub--Kahan equivalence]\label{w09:claim:final-10-3}
With the same initial state, algorithmic choices, and random draws, any
exact-arithmetic algorithm whose access to \(A\) occurs only through
\(AV\) and \(A^\top U\) produces the same iterates when those products are
implemented by the preceding streamed formulas.
\end{corollary}

The sequential bidiagonalization of Golub and Kahan~\cite{w09:GolubKahan1965} alternates products with the matrix and its adjoint. The same streaming argument applies to block Golub--Kahan bidiagonalization, matrix-free
singular-value iteration, range finding, and restarted variants.
For example, the block iteration of Baglama and Reichel
\cite[Algorithm~2.1]{w09:addABaglamaReichel2013} uses the matrix only through
products with it and its transpose. We need not store the full factor.

\section{Two-pass dual action}\label{w09:sec:final-11}

The variant-space normal operator is
\[
H=A^\top A.
\]

\begin{theorem}[Two-pass streamed dual action]\label{w09:claim:final-11-1}
For every \(V\in\mathbb R^{m\times s}\),
\[
\boxed{
HV=A^\top(AV).
}
\]
The product is evaluated exactly by a streamed pass forming
\(Y=AV\in\mathbb R^{n\times s}\), followed by a second streamed pass
emitting the blocks
\[
(HV)_b=W_b^{1/2}G_b^\top M_XY.
\]
\end{theorem}

This form is particularly natural for variant-space polyphase Krylov
iterations because the right-coordinate blocks can be produced and consumed
sequentially.

\section{Two-dimensional sample/variant tiling}\label{w09:sec:final-12}

A variant block may itself exceed device memory.  Let
\[
H_b=G_bW_b^{1/2}
\]
and partition samples into row tiles \(I_1,\ldots,I_R\).

\begin{theorem}[Two-pass residualized tile construction]\label{w09:claim:final-12-1}
Define
\[
R_b=Q_X^\top H_b.
\]
Then
\[
\boxed{
R_b
=
\sum_r
Q_{X,I_r}^\top H_{b,I_r},
}
\]
and after \(R_b\) is known,
\[
\boxed{
A_{b,I_r}
=
H_{b,I_r}-Q_{X,I_r}R_b.
}
\]
Consequently,
\[
\boxed{
K_{I_r,I_s}
=
\sum_b
A_{b,I_r}A_{b,I_s}^\top.
}
\]
\end{theorem}

\begin{proof}
The first identity is the row-partitioned matrix product
\(Q_X^\top H_b\).  The second is the definition
\(M_XH_b=H_b-Q_XQ_X^\top H_b\).  The last identity is the corresponding
sample-tile expansion of \(AA^\top\).
\end{proof}

With sample tile height \(t\) and resident variant width \(c\), the dominant
working storage, including a resident covariate tile, is
\[
O(tc+pc+tp+t^2).
\]
This count excludes the backing input store, completed output blocks,
allocator overhead, and library workspaces.

\section{Partition refinement and permutation invariance}\label{w09:sec:final-13}

\begin{theorem}[Partition-refinement invariance]\label{w09:claim:final-13-1}
Let \(\mathcal J\) be any partition of the variants and let
\(\mathcal J'\) refine \(\mathcal J\).  Then
\[
\boxed{
\sum_{J\in\mathcal J}A_JA_J^\top
=
\sum_{J'\in\mathcal J'}A_{J'}A_{J'}^\top
=
AA^\top.
}
\]
The analogous streamed operator action is also invariant.
\end{theorem}

\begin{proof}
Each coarse block is a disjoint union of refined blocks.  Apply the additive
Gram theorem within each coarse block and sum.
\end{proof}

\begin{corollary}[Adaptive memory splitting]\label{w09:claim:final-13-2}
A runtime may recursively subdivide any block that exceeds available device
memory without changing the exact operator.
\end{corollary}

\begin{proposition}[Variant permutation invariance]\label{w09:claim:final-13-3}
If the columns of \(G\) and the diagonal entries of \(W\) are permuted by the
same permutation, \(K\) and every streamed sample-space action are unchanged.
\end{proposition}

\phantomsection\label{w09:fig:partition-invariance}
For the five partitions considered in the supplement, the relative
errors in the Gram matrix and its action were at most
$6.00\times10^{-16}$ to the precision reported.

\section{Memory planning law}\label{w09:sec:final-27}

Let \(d\) be the number of bytes per floating scalar, \(c\) the resident
variant count, \(s\) the Krylov width, and \(p\) the covariate rank.
Ignoring library workspace and allocator overhead, a streamed sample-space
action has working memory on the order of
\[
\boxed{
d\,[nc+2ns+cs+np+O(ps+c)].
}
\]

The full factor costs
\[
dnm.
\]

For fixed \(n,p,s,c\),
\[
\boxed{
\frac{M_{\rm stream}}{M_{\rm full}}
=
O\!\left(
\frac{c}{m}
+
\frac{s}{m}
+
\frac{p}{m}
\right),
}
\]
so device memory remains bounded as total variant count grows.

\begin{table}[htbp]
\centering
\caption{Algebraic float64 memory model for \(n=2000\), \(p=4\),
Krylov width \(s=16\), resident variant block \(c=1024\), and
sample tile height \(t=256\).}
\begin{tabular}{rrrr}
\toprule
\(m\) & full factor (MiB) & streamed \(KV\) (MiB) & tiled Gram (MiB)\\
\midrule
10,000 & 152.6 & 16.308 & 8.555\\
50,000 & 762.9 & 16.308 & 8.555\\
100,000 & 1,525.9 & 16.308 & 8.555\\
500,000 & 7,629.4 & 16.308 & 8.555\\
1,000,000 & 15,258.8 & 16.308 & 8.555\\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=\linewidth]{figures_production/figure_03_memory_law.pdf}
\caption{Binary64 payload as total factor width increases. The complete factor grows with $m$, while the streamed and tiled payloads remain constant at fixed resident dimensions. These are algebraic sizing data, not measurements of total device allocation.}
\label{w09:fig:memory-law}
\end{figure}

\section{The running example in three storage blocks}\label{w09:sec:worked-stream}
Partition the factor of Section~\ref{w09:sec:worked-law} into consecutive pairs of columns,
\[
A=[A_1\ A_2\ A_3],\qquad A_i\in\mathbb R^{4\times2}.
\]
Although $A_2=A_3$, both column groups must be counted. Their Gram contributions are
\[
A_1A_1^\top=\frac12
\begin{pmatrix}1&0&1&0\\0&1&0&1\\1&0&1&0\\0&1&0&1\end{pmatrix},\qquad
A_2A_2^\top=A_3A_3^\top=\frac12
\begin{pmatrix}1&0&-1&0\\0&1&0&-1\\-1&0&1&0\\0&-1&0&1\end{pmatrix}.
\]
The sum is $K$. Merging the last two blocks preserves it. Discarding $A_3$ instead changes the operator and its probability law.

For the declared vector $v=(1,2,-1,0)^\top$, the action can be evaluated without forming any block Gram matrix:
\[
\sum_{j=1}^3 A_j(A_j^\top v)=Kv=(2,3,-2,-1)^\top.
\]
The symbolic check confirms both storage partitions. Every column remains represented. Dropping an operator coupling instead changes the operator and requires the error analysis developed next.
%
\chapter{Polyphase propagation and scheduling}\label{w09:ch:phases}
\chapterlead{Storage blocks say where data are held. Structural phases say where an
operator can send a vector. Exact zero couplings produce finite propagation
frontiers. Weak couplings produce a controlled leakage problem instead.
The scheduler must distinguish those two cases and state what knowledge of
the phase graph is assumed.}
\section{Polyphase structure}\label{w09:sec:final-14}

Let the phase projectors form an orthogonal decomposition of variant space:
\[
P_h^\top=P_h=P_h^2,\qquad P_hP_g=0\ (h\ne g),\qquad \sum_hP_h=I.
\]
Thus $P_h$ projects onto variant phase $h$. Again set
\[
H=A^\top A.
\]
Define the exact phase graph by
\[
g\to h
\quad\Longleftrightarrow\quad
P_hHP_g\ne0.
\]

\begin{theorem}[Polyphase light cone]\label{w09:claim:final-14-1}
If the graph distance from phase \(g\) to phase \(h\) exceeds \(k\), then
\[
\boxed{
P_hH^kP_g=0.
}
\]
\end{theorem}

\begin{proof}
Insert the projector resolution
\(\sum_jP_j=I\) between successive factors of \(H\).  Every nonzero term in
\(P_hH^kP_g\) corresponds to a phase path of length \(k\).  If no such path
exists, every term vanishes.
\end{proof}

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=\linewidth]{figures_production/figure_04_polyphase_lightcone.pdf}
\caption{Active phase-depth pairs in the retained PSD chain control are filled squares. Open circles mark inactive pairs. All stored norms beyond the graph frontier are zero. The dashed boundary separates reachable phases from those that the finite-depth query cannot use.}
\label{w09:fig:polyphase-lightcone}
\end{figure}

\begin{theorem}[Streaming-polyphase composition]\label{w09:claim:final-14-2}
At Krylov depth \(k\), an exact matrix-free iteration may omit every phase
outside the exact light cone.  Within each active phase, arbitrary storage
refinement may be used.
\end{theorem}

\begin{proof}
The light-cone theorem removes inactive phase contributions exactly.
Partition-refinement invariance shows that the remaining active phase
operators may be streamed through any exact subpartition.
\end{proof}

This is the key composition law:
\[
\boxed{
\text{mathematical locality}
\longrightarrow
\text{active phases}
\longrightarrow
\text{active storage blocks}.
}
\]

\section{Certified approximate light cones}\label{w09:sec:final-15}
\label{w09:sec:approx-lightcone}

The exact light-cone theorem requires literal zero phase couplings.  Real LD,
annotation, and feature graphs are often only approximately sparse.  This
section replaces exact support by a computable phasewise envelope.

Let the phase projectors be $P_1,\ldots,P_q$, and let $X$ be a vector or block
vector.  Define its phase-norm profile
\[
\rho(X)_g=\lVert P_gX\rVert_F,
\]
and define the nonnegative phase-transfer matrix
\[
\mathcal B_{hg}=\lVert P_hHP_g\rVert_2.
\]
The matrix $\mathcal B$ records the strength of every one-step phase transfer
without assuming that weak couplings vanish.

\begin{theorem}[Weighted phase-transfer envelope]
\label{w09:thm:weighted-transfer}
For every block vector $X$,
\[
\boxed{
\rho(HX)\leq \mathcal B\rho(X)
}
\]
componentwise.  Consequently, for every integer $k\geq0$,
\[
\boxed{
\rho(H^kX)\leq \mathcal B^k\rho(X).
}
\]
\end{theorem}

\begin{proof}
Using $\sum_gP_g=I$ and submultiplicativity,
\[
\begin{aligned}
\lVert P_hHX\rVert_F
&=\left\lVert\sum_gP_hHP_gX\right\rVert_F\\
&\leq\sum_g\lVert P_hHP_g\rVert_2\lVert P_gX\rVert_F\\
&=(\mathcal B\rho(X))_h.
\end{aligned}
\]
Iteration gives the power bound.
\end{proof}

Now choose a symmetric set of retained phase blocks and define
\[
H_0=\sum_{(h,g)\in\mathcal E_0}P_hHP_g.
\]
Let
\[
(\mathcal B_0)_{hg}=
\begin{cases}
\mathcal B_{hg},&(h,g)\in\mathcal E_0,\\
0,&\text{otherwise},
\end{cases}
\qquad
\mathcal R=\mathcal B-\mathcal B_0.
\]
Symmetric pair retention preserves self-adjointness of $H_0$, although the
following error theorem does not require positive semidefiniteness of $H_0$.

\begin{theorem}[Thresholded-power certificate]
\label{w09:thm:thresholded-power}
For every $k\geq1$,
\[
\boxed{
\rho\bigl((H^k-H_0^k)X\bigr)
\leq
(\mathcal B^k-\mathcal B_0^k)\rho(X).
}
\]
In particular,
\[
\boxed{
\lVert(H^k-H_0^k)X\rVert_F
\leq
\left\lVert(\mathcal B^k-\mathcal B_0^k)\rho(X)\right\rVert_2.
}
\]
\end{theorem}

\begin{proof}
Write $E=H-H_0$.  The telescoping identity gives
\[
H^k-H_0^k
=
\sum_{j=0}^{k-1}H^{k-1-j}EH_0^j.
\]
The block-norm matrix of $E$ is $\mathcal R$.  Applying
Theorem~\ref{w09:thm:weighted-transfer} successively to each term gives
\[
\rho\bigl((H^k-H_0^k)X\bigr)
\leq
\sum_{j=0}^{k-1}
\mathcal B^{k-1-j}\mathcal R\mathcal B_0^j\rho(X).
\]
The matrix telescoping identity
\[
\mathcal B^k-\mathcal B_0^k
=
\sum_{j=0}^{k-1}
\mathcal B^{k-1-j}(\mathcal B-\mathcal B_0)\mathcal B_0^j
\]
yields the phasewise formula.  Orthogonality of the phase projectors gives
\[
\lVert Y\rVert_F^2=\sum_h\lVert P_hY\rVert_F^2,
\]
which proves the global bound.
\end{proof}

\begin{corollary}[Certified approximate light cone]
\label{w09:cor:approx-lightcone}
Assume $X$ is supported on a set of start phases $S$.  If phase $h$ is not
reachable from $S$ by a retained path of length at most $k$, then
\[
P_hH_0^kX=0
\]
and
\[
\boxed{
\lVert P_hH^kX\rVert_F
\leq
\bigl[(\mathcal B^k-\mathcal B_0^k)\rho(X)\bigr]_h.
}
\]
Thus an exact zero outside the retained light cone is replaced by a certified
nonzero leakage budget.
\end{corollary}

\begin{corollary}[Scalar threshold law]\label{w09:claim:final-15-4}
For any induced matrix norm, let
\[
M=\max\{\lVert\mathcal B\rVert,\lVert\mathcal B_0\rVert\}.
\]
Then
\[
\boxed{
\lVert\mathcal B^k-\mathcal B_0^k\rVert
\leq
kM^{k-1}\lVert\mathcal R\rVert.
}
\]
Hence weak discarded coupling produces a first-order error bound proportional
to the discarded transfer norm and to the Krylov depth.
\end{corollary}

\begin{theorem}[Krylov-polynomial certificate]
\label{w09:thm:polynomial-certificate}
Let
\[
p(t)=\sum_{j=0}^d a_jt^j.
\]
Then
\[
\boxed{
\rho\bigl((p(H)-p(H_0))X\bigr)
\leq
\sum_{j=1}^d
|a_j|(\mathcal B^j-\mathcal B_0^j)\rho(X).
}
\]
\end{theorem}

\begin{proof}
Apply Theorem~\ref{w09:thm:thresholded-power} to every nonconstant power and use
the triangle inequality.  The constant terms cancel.
\end{proof}

The theorem compares the same polynomial $p$ and the same starting block
$X$ under the two operators. It therefore covers fixed polynomial filters
and fixed linear combinations of Krylov powers, not only $H^kX$.
If an adaptive iteration selects different coefficients or restart vectors
under $H$ and $H_0$, their discrepancy requires a separate bound. The
fixed-polynomial certificate alone does not control that additional change.

\begin{corollary}[Certified phase pruning]\label{w09:claim:final-15-6}
If a thresholded phase graph is chosen so that
\[
\left\lVert
(\mathcal B^k-\mathcal B_0^k)\rho(X)
\right\rVert_2
\leq\tau,
\]
then replacing $H^kX$ by $H_0^kX$ incurs Frobenius error at most $\tau$.
The same statement holds for a Krylov polynomial with the certificate in
Theorem~\ref{w09:thm:polynomial-certificate}.
\end{corollary}

This turns graph thresholding into an error-budget decision.  A phase or
interface is not discarded because it merely appears small. It is discarded
only when the weighted sum of all paths using discarded couplings remains
inside the requested tolerance.

\phantomsection\label{w09:fig:approx-lightcone-certificate}\label{w09:fig:threshold-tradeoff}

\subsection{Phasewise errors at successive depths}

\KMevidence{Numerical comparison}
The validation operator has twelve phases of width four.  A block-bidiagonal
factor generates a positive-definite local operator $H_0$, and weak symmetric
long-range blocks are then added to obtain $H$.  Both normalized operators
remain positive definite.  A three-column start block is supported in phase
zero.

For depths one through eight we obtained the following results.
\begin{itemize}
\item every observed phase norm lay below $\mathcal B^k\rho(X)$.
\item every observed thresholding error lay below
$(\mathcal B^k-\mathcal B_0^k)\rho(X)$.
\item the largest total observed-error-to-certificate ratio was approximately
$0.669$.
\end{itemize}

A separate hard-threshold sweep retained between $22$ and $132$ directed
off-diagonal phase blocks.  Every measured depth-five error remained below its
certificate. The largest observed-error-to-certificate ratio was approximately
$0.376$.  Finally, a degree-four signed polynomial in $H$ satisfied the
phasewise polynomial certificate in all twelve phases, with maximum ratio
approximately $0.068$.

These ratios measure how closely the computed errors approach the
bounds on the chosen inputs. The preceding proofs give the bounds
for all admissible inputs.

\section{Certified budget-optimal phase scheduling}\label{w09:sec:final-16}
\label{w09:sec:budget-scheduler}

The preceding section answers a validation question: given a retained phase
operator $H_0$, how large can the Krylov error be?  This section turns that
certificate into a selection rule.  The goal is to remove as much phase
communication as possible while remaining inside a prescribed error budget.

Let $\mathcal E$ denote the set of undirected off-diagonal phase pairs.  Because
$H$ is self-adjoint, $\mathcal B$ is symmetric.  For a phase pair
$e=\{h,g\}$ define the nonnegative matrix $\Delta_e$ by
\[
(\Delta_e)_{hg}=\mathcal B_{hg},\qquad
(\Delta_e)_{gh}=\mathcal B_{gh},
\]
with every other entry zero.  If $\mathcal O\subseteq\mathcal E$ is the set
of omitted pairs, define
\[
\mathcal B_{\mathcal O}
=\mathcal B-\sum_{e\in\mathcal O}\Delta_e.
\]
The diagonal is always retained. The corresponding pruned operator is
\[
H_{\mathcal O}
=H-\sum_{\{h,g\}\in\mathcal O}
\bigl(P_hHP_g+P_gHP_h\bigr).
\]
Thus $\mathcal B_{\mathcal O}$ is its block-norm transfer matrix.

For depth $k\ge1$ and starting phase profile $\rho_0=\rho(X)$, define the
\emph{edge risk vector}
\[
\boxed{
q_e^{(k)}
=
\sum_{j=0}^{k-1}
\mathcal B^{k-1-j}\Delta_e\mathcal B^j\rho_0
}
\]
and its scalar risk
\[
\boxed{
\beta_e^{(k)}=\lVert q_e^{(k)}\rVert_2.
}
\]
Unlike the raw block norm $\mathcal B_{hg}$, this quantity depends on the
start profile and on Krylov depth.

\begin{theorem}[Edge-additive leakage majorant]
\label{w09:thm:edge-additive-majorant}
For every omitted set $\mathcal O\subseteq\mathcal E$,
\[
\boxed{
0\le
(\mathcal B^k-\mathcal B_{\mathcal O}^k)\rho_0
\le
\sum_{e\in\mathcal O}q_e^{(k)}
}
\]
componentwise.  Consequently,
\[
\boxed{
\lVert(H^k-H_{\mathcal O}^k)X\rVert_F
\le
\left\lVert
(\mathcal B^k-\mathcal B_{\mathcal O}^k)\rho_0
\right\rVert_2
\le
\sum_{e\in\mathcal O}\beta_e^{(k)}.
}
\]
\end{theorem}

\begin{proof}
The first inequality in the second display is
Theorem~\ref{w09:thm:thresholded-power}.  For the transfer matrices, the exact
noncommutative telescoping identity is
\[
\mathcal B^k-\mathcal B_{\mathcal O}^k
=
\sum_{j=0}^{k-1}
\mathcal B^{k-1-j}
(\mathcal B-\mathcal B_{\mathcal O})
\mathcal B_{\mathcal O}^j.
\]
All matrices and $\rho_0$ are nonnegative, and
$0\le\mathcal B_{\mathcal O}\le\mathcal B$ entrywise.  Hence
\[
\mathcal B_{\mathcal O}^j\rho_0
\le
\mathcal B^j\rho_0.
\]
Substituting
\[
\mathcal B-\mathcal B_{\mathcal O}
=
\sum_{e\in\mathcal O}\Delta_e
\]
and distributing the sum gives the componentwise majorant.  The final scalar
bound follows from the Euclidean triangle inequality.
\end{proof}

\begin{corollary}[Polynomial edge-risk certificate]\label{w09:claim:final-16-2}
Let
\[
p(t)=\sum_{d=0}^{D}a_dt^d.
\]
Define
\[
q_e^{(p)}
=
\sum_{d=1}^{D}|a_d|q_e^{(d)},
\qquad
\beta_e^{(p)}=\lVert q_e^{(p)}\rVert_2.
\]
Then
\[
\boxed{
\lVert(p(H)-p(H_{\mathcal O}))X\rVert_F
\le
\sum_{e\in\mathcal O}\beta_e^{(p)}.
}
\]
Thus the same scheduling machinery applies to finite Krylov combinations and
polynomial filters.
\end{corollary}

\begin{corollary}[Query-invisible phase pair]\label{w09:claim:final-16-3}
If
\[
\Delta_e\mathcal B^j\rho_0=0
\qquad
\text{for every }0\le j<k,
\]
then
\[
\beta_e^{(k)}=0.
\]
Therefore a phase pair can be large in operator norm and still have zero
risk for a particular finite-depth query.  A magnitude-only threshold cannot
represent this distinction.
\end{corollary}

\subsection{Equal-cost optimality}

Suppose each retained phase pair has the same communication or scheduling
cost, and fix a budget $\tau\ge0$. Under the additive certificate, a set of
omitted pairs is feasible if
\[
\sum_{e\in\mathcal O}\beta_e^{(k)}\le\tau.
\]
Sort the risks as
\[
\beta_{(1)}\le\beta_{(2)}\le\cdots\le\beta_{(N)}.
\]

\begin{theorem}[Cardinality-optimal certified pruning]
\label{w09:thm:unit-cost-optimal}
Let $r\in\{0,\ldots,N\}$ be the largest integer satisfying
\[
\sum_{i=1}^{r}\beta_{(i)}\le\tau.
\]
Then omitting the $r$ least-risk phase pairs is feasible, and no feasible
omitted set can contain more than $r$ pairs under the scalar additive
certificate.
\end{theorem}

\begin{proof}
If $r=N$, every candidate pair can be omitted and optimality is immediate.
Otherwise, among all subsets of cardinality $r+1$, the smallest possible sum
of risks is
\[
\sum_{i=1}^{r+1}\beta_{(i)}.
\]
By maximality of $r$, that sum exceeds $\tau$.  Hence no set of $r+1$ omitted
pairs is feasible.  The prefix of length $r$ is feasible by construction.
\end{proof}

Optimality is relative to the scalar additive certificate, not to the actual
operator error or to every tighter certificate. The exact transfer envelope
can leave additional slack.

\subsection{Exact-envelope refinement}

After the cardinality-optimal additive schedule is found, recomputing
\[
\left\lVert
(\mathcal B^k-\mathcal B_{\mathcal O}^k)\rho_0
\right\rVert_2
\]
may reveal unused budget.  Additional pairs can then be removed one at a time,
provided the exact transfer envelope remains below $\tau$.

\begin{proposition}[Certified refinement]\label{w09:claim:final-16-5}
Any sequence of additional omissions accepted only when
\[
\left\lVert
(\mathcal B^k-\mathcal B_{\mathcal O}^k)\rho_0
\right\rVert_2\le\tau
\]
remains a valid $\tau$-certificate for the original operator error.
\end{proposition}

The refinement rule used in the reference implementation chooses, among all
currently feasible next omissions, the pair that produces the smallest
increase in the exact transfer envelope.  It is certified but is not claimed
globally optimal.

\subsection{Unequal communication costs}

Let $c_e\ge0$ denote the communication or storage cost saved by omitting pair
$e$.  Under the scalar additive certificate, the exact discrete selection
problem is
\[
\boxed{
\max_{x_e\in\{0,1\}}
\sum_e c_ex_e
\quad\text{subject to}\quad
\sum_e\beta_e^{(k)}x_e\le\tau.
}
\]
This is the $0$--$1$ knapsack problem.  Hence unequal-cost scheduling is
combinatorial in general.  The implementation supplies a safe
cost-to-risk greedy heuristic. Its output remains certified because it never
exceeds the additive risk budget.  A fractional-knapsack relaxation supplies
an upper bound on the maximum possible saved cost.

\phantomsection\label{w09:fig:budget-scheduler-comparison}\label{w09:fig:edge-risk-vs-norm}

\subsection{Phase selection under four error budgets}

\KMevidence{Numerical comparison}
The twelve-phase operator from Section~\ref{w09:sec:approx-lightcone} was reused at
Krylov depth five.  There are $66$ undirected off-diagonal phase pairs.
For error budgets $10^{-3}$, $2\times10^{-3}$, $5\times10^{-3}$, and
$10^{-2}$, the additive-optimal scheduler retained respectively
$61$, $56$, $45$, and $36$ pairs.  Exact-envelope refinement reduced those
counts further to
$58$, $50$, $36$, and $30$ pairs while remaining inside budget.

In the same test, the best single global threshold on the raw block norm
retained $65$ pairs at every one of those four budgets.  The difference is
structural: the global threshold is blind to start phase and Krylov depth.

A separate six-phase problem contains $15$ candidate phase pairs, so all
$2^{15}=32768$ subsets can be enumerated.  At four distinct budgets, the
sorted-risk scheduler matched the brute-force cardinality optimum under the
additive certificate in every case.  The exact-envelope greedy refinement also
matched the brute-force exact-envelope optimum in cardinality for all four
budgets in this finite audit.  The latter agreement is empirical and is not
promoted to a theorem.

For an unequal-cost eight-phase test, costs were proportional to the bytes in
symmetric dense phase blocks.  The cost-to-risk heuristic saved $5408$ bytes
out of a $9472$-byte communication proxy while using additive risk $0.011632$
under budget $0.012$.  The fractional relaxation upper bound was $5647.8$
bytes, placing the greedy schedule within about $4.25\%$ of that relaxation
bound on this instance.

\section{Asynchronous double-buffer execution model}\label{w09:sec:final-17}
\label{w09:sec:double-buffer}

The mathematical streaming identities do not require transfers and GEMMs to be
serial.  Consider $B$ storage blocks.  Let $t_b$ be the transfer time for block
$b$ and $c_b$ its device compute time.

\begin{proposition}[Ideal two-buffer pipeline]\label{w09:claim:final-17-1}
In a model with perfect asynchronous overlap, transfer of block $b+1$ may run
while block $b$ is being processed.  The serial one-buffer time is
\[
T_{\rm serial}=\sum_{b=1}^{B}(t_b+c_b),
\]
whereas the two-buffer pipeline time is
\[
\boxed{
T_{\rm pipe}
=
t_1
+
\sum_{b=1}^{B-1}\max\{c_b,t_{b+1}\}
+
c_B.
}
\]
For uniform times $t_b=t$ and $c_b=c$,
\[
T_{\rm pipe}=t+c+(B-1)\max\{t,c\}.
\]
\end{proposition}

\begin{proof}
After the first block arrives, every interior pipeline stage finishes only when
both the current computation and the next transfer have completed.  Their
joint stage duration is therefore the maximum of those two times.  The initial
transfer and final compute cannot be hidden and form the two boundary terms.
\end{proof}

If one resident block uses $M_{\rm block}$ bytes and all other fixed working
state uses $M_{\rm fixed}$ bytes, the corresponding memory models are
\[
M_{\rm single}=M_{\rm fixed}+M_{\rm block},
\qquad
\boxed{
M_{\rm double}=M_{\rm fixed}+2M_{\rm block}.
}
\]
The proposition is a scheduling model, not a hardware timing claim.  PCIe or
NVLink contention, kernel launch overhead, synchronization, page pinning, and
library workspaces can reduce realized overlap.

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=\linewidth]{figures_production/figure_12_double_buffer_model.pdf}
\caption{Modeled wall time for five per-block I/O and compute settings, with 64 blocks in each case. The vertical labels specify I/O time followed by compute time. Connected points compare single and double buffering. These are model predictions, not accelerator measurements.}
\label{w09:fig:double-buffer-model}
\end{figure}

%
\chapter{Range cores and low-rank interfaces}\label{w09:ch:range}
\chapterlead{After storage and propagation have been organized, the remaining question is
which subspace has actually been resolved. Local ranks govern the width of
phase messages. Orthogonal factor updates carry that information into a small
core with the same nonzero spectrum when the full range has been captured.
An incomplete range requires an additional certificate, developed next.}
\section{Phase-local rank}\label{w09:sec:final-18}

Let \(R\) be a newly generated Krylov residual and
\[
R_h=P_hR.
\]

\begin{theorem}[Minimal exact phase width]\label{w09:claim:final-18-1}
Let
\[
r_h=\operatorname{rank}(R_h).
\]
Every phase-supported basis spanning \(\operatorname{range}(R_h)\) has at
least \(r_h\) vectors, and a rank-revealing QR or compact SVD attains exactly
\(r_h\).
\end{theorem}

This justifies nonuniform Krylov block widths by phase. Here rank means exact
algebraic rank. Discarding a direction by a floating singular-value threshold
is an approximation and requires its own error bound.

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=\linewidth]{figures_production/figure_05_phase_local_rank.pdf}
\caption{The recorded six-phase ranks require widths from one through six. Pale bars show the excess capacity of a uniform width of twelve. The comparison uses the rank inventory, not a reconstructed singular-value distribution.}
\label{w09:fig:phase-local-rank}
\end{figure}

\section{Low-rank interface messages}\label{w09:sec:final-19}

If an inter-phase coupling has exact factorization
\[
P_hHP_g
=
U_{hg}V_{hg}^\top
\]
of rank \(r_{hg}\), then
\[
\boxed{
P_hHP_gx
=
U_{hg}(V_{hg}^\top x).
}
\]

This representation reduces storage and communication.  It does not
automatically reduce wall-clock time unless the factors are applied through
batched or fused kernels. A Python reference implementation can lose to
dense BLAS despite lower arithmetic and storage.

\section{Exact QR-core updates}\label{w09:sec:final-20}

Suppose
\[
A=QR,
\qquad
Q^\top Q=I,
\]
and append a new block \(U\).  Set
\[
C=Q^\top U,
\qquad
F=U-QC,
\qquad
F=Q_\perp R_\perp,
\qquad Q_\perp^\top Q_\perp=I,
\qquad Q^\top Q_\perp=0.
\]
Here the columns of \(Q_\perp\) form an orthonormal basis of the nonzero
residual range. Zero residual directions are omitted.

\begin{theorem}[Exact QR-core update]\label{w09:claim:final-20-1}
\[
[A,U]
=
[Q,Q_\perp]
\begin{pmatrix}
R&C\\
0&R_\perp
\end{pmatrix}.
\]
Therefore the nonzero eigenvalues of
\([A,U][A,U]^\top\) are exactly the nonzero eigenvalues of the small
core Gram, with multiplicity. If $\operatorname{range}(Q)=\operatorname{range}(A)$,
the compact residual update also spans exactly $\operatorname{range}([A,U])$.
In that case the core has full row rank and its Gram matrix has no additional
zero eigenvalues.
\end{theorem}

\begin{proof}
The first block product is \(QR=A\). The second is
\(QC+Q_\perp R_\perp=QC+F=U\).  The stated orthogonality
conditions make \([Q,Q_\perp]\) an isometry on the compact core
space.  Left multiplication by this isometry preserves all nonzero singular
values of the core, and squaring them yields the nonzero Gram eigenvalues.
If $Q$ spans exactly the old range and $Q_\perp$ spans exactly the residual
range, their combined range is precisely that of the appended factor.
The core then has full row rank. Without this exact-range hypothesis, unused
basis directions can introduce zero eigenvalues into the core Gram.
\end{proof}

This is useful for overlapping genomic windows and small incremental variant
updates.

\phantomsection\label{w09:fig:qr-core-equivalence}
Under the orthonormality hypotheses above, the updated factor and its compact core have the same nonzero singular values. We give the numerical comparison for the 128-row example in the supplement.

\section{Range-core spectral compression}\label{w09:sec:final-21}

Suppose an orthonormal basis \(Q_r\) captures the factor range:
\[
\operatorname{range}(A)\subseteq\operatorname{range}(Q_r).
\]
Then
\[
A=Q_rB,
\qquad
B=Q_r^\top A.
\]

\begin{theorem}[Exact range core]\label{w09:claim:final-21-1}
The nonzero eigenvalues of
\[
K=AA^\top
\]
are exactly the nonzero eigenvalues of
\[
BB^\top,
\]
with multiplicity. If $\operatorname{range}(Q_r)=\operatorname{range}(A)$,
then $BB^\top$ is positive definite on the core space and its entire spectrum
is the nonzero spectrum of $K$.
\end{theorem}

\begin{proof}
Since $A=Q_rB$ and $Q_r^\top Q_r=I$, one has
$AA^\top=Q_r(BB^\top)Q_r^\top$. The map $x\mapsto Q_rx$ is an isometry
from the core space onto $\operatorname{range}(Q_r)$. On that range the two
operators are conjugate, and $AA^\top$ vanishes on its orthogonal complement.
Hence their nonzero eigenvalues agree with multiplicity. If the captured
range equals $\operatorname{range}(A)$, then $B$ has full row rank, so
$BB^\top$ is positive definite. Without that equality, the core may retain
additional zero eigenvalues.
\end{proof}

Thus the computational pipeline can terminate its data-streaming stage after
the range is captured:
\[
\boxed{
\text{streamed data}
\to
\text{small spectral core}
\to
\text{tail evaluation}.
}
\]

\par

\section{An exact core calculation}
Consider the orthonormal range basis and core factor
\[
U=\begin{pmatrix}1&0\\0&1/\sqrt2\\0&1/\sqrt2\end{pmatrix},
\qquad
B=\begin{pmatrix}1&0&1\\0&2&0\end{pmatrix},
\qquad A=UB.
\]
Direct multiplication gives
\[
BB^\top=\begin{pmatrix}2&0\\0&4\end{pmatrix},
\qquad
AA^\top=\begin{pmatrix}2&0&0\\0&2&2\\0&2&2\end{pmatrix}.
\]
The large operator has eigenvalues $4,2,0$. Its two-dimensional core has
exactly the nonzero eigenvalues $4,2$. The Gaussian quadratic form therefore
has the law $4Z_1^2+2Z_2^2$, whether it is computed from the full factor, the
full Gram matrix, or the core.

\subsection*{Why the nonzero-spectrum qualification matters}
Take instead
\[
A=\begin{pmatrix}1&0\\0&0\end{pmatrix},\qquad Q_r=I_2,\qquad B=Q_r^\top A=A.
\]
The captured subspace contains the range of $A$, but is larger than that range.
Both Gram matrices have spectrum $\{1,0\}$. Their nonzero spectrum is
$\{1\}$. Thus the nonzero spectrum of $AA^\top$ cannot be identified with the
\emph{entire} spectrum of $BB^\top$. Choosing the compact basis
$Q_r=(1,0)^\top$ instead gives $B=(1,0)$ and the one-dimensional core Gram
$(1)$. The extra zero records an unused basis direction, not an additional
random contribution. This is why range containment and exact-range equality
have different conclusions in Theorem~\ref{w09:claim:final-21-1}.

The first example in this section has active rank two. It separates algebraic
exactness from backend coverage. The spectral reduction and analytic packet theory remain
valid, but the implemented directed positive-tail backend described in
Section~\ref{w09:ch:intervals} requires active rank greater than two. Capturing a
range exactly does not remove a later numerical method's hypotheses.
%
\chapter{Spectral uncertainty and exact completion}\label{w09:ch:spectrum}
\chapterlead{A useful operator approximation is not automatically a useful tail
approximation. This section transports phase-pruning error to eigenvalue
intervals, measures unresolved range through trace information, and completes
small residual ranges exactly. A separate post-verification theorem connects
stored binary64 factors to rigorous spectral intervals.}
\section{From phase pruning to certified quadratic-form tails}\label{w09:sec:final-22}

The previous sections certify the effect of phase pruning on Krylov
propagation.  A SKAT-like test ultimately depends on the spectrum itself, so
one more bridge is needed:
\[
\text{phase pruning}
\longrightarrow
\text{operator error}
\longrightarrow
\text{spectral error}
\longrightarrow
\text{tail-probability error}.
\]

\subsection{Block-norm operator domination}

Let
\[
E=H-H_0
\]
be the self-adjoint error introduced by phase pruning.  Using the same
orthogonal phase projectors \(P_h\), define
\[
\mathcal C_{hg}
=
\|P_hEP_g\|_2.
\]

\begin{theorem}[Block-norm operator certificate]\label{w09:claim:final-22-1}
\[
\boxed{
\|E\|_2
\le
\|\mathcal C\|_2.
}
\]
\end{theorem}

\begin{proof}
For any vector \(x\), let
\[
r_g=\|P_gx\|_2.
\]
Then
\[
\|P_hEx\|_2
\le
\sum_g
\|P_hEP_g\|_2\,\|P_gx\|_2
=
(\mathcal C r)_h.
\]
Orthogonality of the phase decomposition gives
\[
\|Ex\|_2^2
=
\sum_h\|P_hEx\|_2^2
\le
\|\mathcal C r\|_2^2
\le
\|\mathcal C\|_2^2\|r\|_2^2
=
\|\mathcal C\|_2^2\|x\|_2^2.
\]
Taking the supremum over unit vectors proves the claim.
\end{proof}

The important computational point is that \(\mathcal C\) is only a
phase-by-phase matrix.  The same block norms already used to construct the
polyphase scheduler therefore provide a global operator certificate.

\subsection{Weyl enclosure of the quadratic-form coefficients}

Assume
\[
H\succeq0
\]
and let the eigenvalues of \(H\) and \(H_0\), in decreasing order, be
\[
\lambda_i
\qquad\text{and}\qquad
\mu_i.
\]
If
\[
\|H-H_0\|_2\le\varepsilon,
\]
Weyl's inequality gives
\[
|\lambda_i-\mu_i|\le\varepsilon.
\]

\begin{corollary}[Positive spectral interval]\label{w09:claim:final-22-2}
For every \(i\),
\[
\boxed{
\ell_i
=
\max\{0,\mu_i-\varepsilon\}
\le
\lambda_i
\le
u_i
=
\max\{0,\mu_i+\varepsilon\}.
}
\]
\end{corollary}

This remains valid even if symmetric phase pruning makes \(H_0\) slightly
indefinite.

\subsection{Certified generalized-\texorpdfstring{\(\chi^2\)}{chi-square} tail bracket}

For independent standard normal variables \(Z_i\), define
\[
Q_-=\sum_i\ell_iZ_i^2,
\qquad
Q=\sum_i\lambda_iZ_i^2,
\qquad
Q_+=\sum_i u_iZ_i^2.
\]

\begin{theorem}[Stochastic tail enclosure]\label{w09:claim:final-22-3}
For every threshold \(q\),
\[
\boxed{
\Pr(Q_-\ge q)
\le
\Pr(Q\ge q)
\le
\Pr(Q_+\ge q).
}
\]
\end{theorem}

\begin{proof}
Couple all three quadratic forms using the same normal variables \(Z_i\).
Since
\[
0\le\ell_i\le\lambda_i\le u_i
\]
for every \(i\),
\[
Q_-\le Q\le Q_+
\]
almost surely.  Taking upper-tail events yields the result.
\end{proof}

The endpoint probabilities are separate tail queries. Each must satisfy the
hypotheses of the numerical backend used to evaluate it. In particular, zero
lower coefficients can reduce the active rank below the directed backend's
coverage. The stochastic enclosure remains valid in that case, but it does
not by itself supply a supported numerical evaluation. Numerical error is
separate from the spectral uncertainty above.

\subsection{A dual-budget pruning rule}

The local Krylov certificate from the previous section and the global spectral
certificate answer different questions.  The former asks whether omitted
couplings matter to the current Krylov query. The latter asks whether they can
move the spectrum enough to matter to the final test.

An execution schedule should therefore enforce
\[
\boxed{
\sum_{e\in\mathcal O}\beta_e^{(k)}
\le
\tau_K,
\qquad
\|\mathcal C_{\mathcal O}\|_2
\le
\tau_\lambda.
}
\]

The implementation uses a conservative greedy rule: phase pairs are considered
in increasing query-risk order, and a pair is omitted only when adding it
preserves both inequalities.  The rule is certified but is not claimed to be
globally optimal under the two simultaneous constraints.

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=\linewidth]{figures_production/figure_14_dual_budget_tail_bridge.pdf}
\caption{Tail brackets under a fixed query budget and varying operator budgets. The dotted reference is at $\log_{10}p=-8$. A sufficiently loose operator budget admits a strong coupling and widens the bracket even though the query-local constraint still passes.}
\label{w09:fig:dual-budget-tail}
\end{figure}

In the deterministic ten-phase experiment, fixing the query budget at
\(0.05\) and the operator budget at \(0.005\) removed \(23\) of \(45\)
undirected phase pairs.  At a reference probability near \(10^{-8}\), the analytic
tail bracket was
\[
10^{-8.11143}
\le
p
\le
10^{-7.89036},
\]
a width of about \(0.221\) decades. These endpoints summarize the
real-arithmetic error analysis evaluated in floating point, not a directed
rounding enclosure. With an operator budget of \(0.0075\),
\(34\) pairs were removed and the interval widened to about \(0.320\)
decades.  By contrast, allowing a strong coupling to be removed under a very
loose operator budget produced a multi-decade interval.

\subsection{Certify after prune}

There is a second route that does not use the pruned operator as the final
spectral approximation.  Let \(U\) be any orthonormal sample-space basis,
possibly generated cheaply from a pruned or approximate Krylov process, and
define
\[
B=U^\top A,
\qquad
F=(I-UU^\top)A,
\qquad
\delta=\|F\|_2.
\]

\begin{theorem}[Range-core singular-value certificate]\label{w09:claim:final-22-4}
For $A\in\mathbb R^{n\times m}$, list the singular values of $A$ and
$B$ in decreasing order and pad both lists with zeros to length $n$.
Write these lists as $\sigma_i(A)$ and $\widetilde\sigma_i(B)$,
respectively. They are the square roots of the $n$ eigenvalues of
$AA^\top$ and $(UB)(UB)^\top$. Then, for $1\le i\le n$,
\[
\boxed{
\left|
\sigma_i(A)
-
\widetilde\sigma_i(B)
\right|
\le
\delta.
}
\]
Consequently,
\[
\max\{0,\widetilde\sigma_i(B)-\delta\}^2
\le
\lambda_i(AA^\top)
\le
\left(
\widetilde\sigma_i(B)+\delta
\right)^2.
\]
\end{theorem}

\begin{proof}
Because \(U\) has orthonormal columns,
\[
A=UB+F
\]
and
\[
\|A-UB\|_2=\|F\|_2=\delta.
\]
The nonzero singular values of $UB$ and $B$ agree, with multiplicity,
and their zero-padded lists agree in the stated ambient convention.
The standard singular-value perturbation inequality gives the stated bound.
Squaring the nonnegative endpoints gives the eigenvalue interval.
\end{proof}

This provides a useful architecture:
\[
\boxed{
\begin{gathered}
\text{pruned operator for basis discovery}\\
\longrightarrow\ \text{exact streamed factor check}\\
\longrightarrow\ \text{certified spectral core}
\end{gathered}
}
\]

\subsection{A retained negative result}

The preceding theorem is exact, but a correct interval need not be useful.

In a full-rank \(50\times50\) stress test, a pruned Krylov basis of dimensions
\(12\) through \(48\) left range residuals between roughly \(0.87\) and
\(0.99\) times the leading singular value.  The corresponding \(10^{-8}\)
tail intervals were therefore vacuous or thousands of decades wide.  At
dimension \(50\), the range residual fell to approximately
\(1.2\times10^{-15}\), and the tail interval collapsed to the exact value.

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=\linewidth]{figures_production/figure_15_range_core_certification.pdf}
\caption{Range residual measured against the original factor after basis discovery. Increasing captured dimension reduces unresolved action in this control, but a useful deep-tail bracket still requires a sufficiently small residual. Basis discovery and certification remain separate steps.}
\label{w09:fig:range-core-cert}
\end{figure}

The practical lesson is that range-core certification is a stopping test, not
a promise that a severely incomplete basis automatically yields a useful
full-spectrum tail bound.

\section{Trace-aware residual certification and exact completion}\label{w09:sec:final-23}

The spectral bridge in the preceding section used an operator-norm residual as
if every unresolved coefficient could move independently by the same amount.
That is rigorous but unnecessarily pessimistic once a nontrivial range basis
has already been captured.  The residual has considerably more structure.

Let \(U\in\mathbb R^{n\times r}\) have orthonormal columns and define
\[
B=U^\top A,
\qquad
F=(I-UU^\top)A.
\]
Then
\[
A=UB+F,
\qquad
U^\top F=0.
\]

\begin{theorem}[Exact core--residual decomposition]\label{w09:claim:final-23-1}
\[
\boxed{
A^\top A
=
B^\top B+F^\top F.
}
\]
In particular the unresolved spectral term
\[
R=F^\top F
\]
is positive semidefinite.
\end{theorem}

\begin{proof}
Expand \((UB+F)^\top(UB+F)\).  The two cross terms vanish because
\(U^\top F=0\), while \(U^\top U=I\).
\end{proof}

This changes the certification problem.  Instead of an arbitrary Hermitian
error, the missing term is a positive residual with measurable spectral
moments.  Define
\[
t=\operatorname{tr}R,
\qquad
v=\operatorname{tr}(R^2),
\qquad
\rho=\|R\|_2.
\]
Then
\[
\boxed{
 t=\|F\|_F^2,
 \qquad
 v=\|FF^\top\|_F^2,
 \qquad
 \rho=\|F\|_2^2.
}
\]
The first quantity is the exact missing mean of the Gaussian quadratic form.
The second records how concentrated the residual spectrum is. The third is
its largest coefficient.

\subsection{A trace--Frobenius--cap MGF envelope}

Set
\[
C=B^\top B,
\qquad
H=C+R,
\qquad
c=\lambda_{\max}(C).
\]
For \(0<2\theta(c+\rho)<1\), put
\[
\alpha=(1-2\theta c)^{-1}.
\]

\begin{theorem}[Trace--Frobenius--cap log-MGF certificate]\label{w09:claim:final-23-2}
For the Gaussian quadratic form with coefficient matrix \(H\),
\[
\kappa_H(\theta)
=-\frac12\log\det(I-2\theta H)
\]
satisfies
\[
\boxed{
\kappa_H(\theta)
\le
\kappa_C(\theta)
+
\theta\alpha t
+
\frac{\theta^2\alpha^2v}
     {1-2\theta\alpha\rho}.
}
\]
\end{theorem}

\begin{proof}
Factor the determinant through the known core:
\[
I-2\theta(C+R)
=
(I-2\theta C)^{1/2}
(I-2\theta T)
(I-2\theta C)^{1/2},
\]
where
\[
T=(I-2\theta C)^{-1/2}
R
(I-2\theta C)^{-1/2}.
\]
Since
\[
\|(I-2\theta C)^{-1/2}\|_2^2=\alpha,
\]
we have
\[
\operatorname{tr}T\le\alpha t,
\qquad
\operatorname{tr}(T^2)\le\alpha^2v,
\qquad
\|T\|_2\le\alpha\rho.
\]
For every eigenvalue \(x\) of \(T\),
\[
-\frac12\log(1-2\theta x)
\le
\theta x
+
\frac{\theta^2x^2}
     {1-2\theta\alpha\rho}.
\]
The scalar inequality follows from the power series of \(-\log(1-u)\) and a
geometric bound on all terms of degree at least two.  Summing over the
eigenvalues of \(T\) proves the result.
\end{proof}

\begin{corollary}[Trace-aware Chernoff upper tail]\label{w09:claim:final-23-3}
For \(Q=Z^\top HZ\) with \(Z\sim N(0,I)\),
\[
\boxed{
\Pr(Q\ge q)
\le
\inf_{0<2\theta(c+\rho)<1}
\exp\{\widehat\kappa_H(\theta)-\theta q\},
}
\]
where \(\widehat\kappa_H\) is the preceding MGF upper bound.
\end{corollary}

A complementary lower endpoint is immediate from
\[
H=C+R\succeq C.
\]
Using the same normal vector,
\[
Z^\top HZ\ge Z^\top CZ
\]
almost surely, and therefore
\[
\boxed{
\Pr(Z^\top CZ\ge q)
\le
\Pr(Z^\top HZ\ge q).
}
\]
The lower endpoint can be evaluated by K-COS on the captured core spectrum,
while the upper endpoint is obtained from the optimized trace-aware Chernoff
bound.

\subsection{Finite stress test}

The previous coefficient-wise Weyl interval was intentionally conservative.
On the same full-rank, 50-dimensional stress test used in the preceding
section, its \(10^{-8}\) tail interval remained thousands of decades wide
until essentially the complete range had been captured.  Preserving the exact
residual trace and higher residual moments changes that behavior substantially.

\begin{table}[htbp]
\centering
\caption{Tail-bracket width in decades at a reference probability near \(10^{-8}\).
The trace/moment bound is conservative but substantially narrower than
coefficient-wise Weyl inflation before full range capture.}
\begin{tabular}{rrrr}
\toprule
Krylov depth & basis dimension & Weyl width & moment width\\
\midrule
4 & 24 & 90,097 & 11.86\\
5 & 30 & 16,511 & 9.76\\
6 & 36 & 3,747 & 7.67\\
7 & 42 & 2,275 & 5.70\\
8 & 48 & 1,165 & 3.39\\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=\linewidth]{figures_production/figure_16_trace_moment_vs_weyl.pdf}
\caption{Range-dependent tail-bracket widths. The symmetric-log scale retains the recorded zero at full range capture. Residual moments preserve the amount and concentration of unresolved spectral mass, instead of assigning every coefficient the same worst-case radius. The first two Weyl widths are infinite and are explicitly marked by arrows rather than plotted as finite data.}
\label{w09:fig:trace-moment-vs-weyl}
\end{figure}

A separate random implementation audit used 120 random factor/range pairs and
four admissible positive tilts per pair, for 480 MGF comparisons.  Both the
trace/cap and trace--Frobenius--cap envelopes dominated the exact log MGF in
every tested case.  The trace--Frobenius--cap form was at least as tight as the
trace/cap form in approximately 83.5\% of those comparisons.  This finite
sweep audits the implementation. The theorem above supplies the universal
argument.

\subsection{Residual rank from moments}

The same invariants determine when it is better to stop approximating the
missing spectrum and complete it exactly.  Let
\[
s=\operatorname{rank}F=\operatorname{rank}R.
\]
If the nonzero eigenvalues of \(R\) are \(r_1,\ldots,r_s\), then
\[
t=\sum_i r_i,
\qquad
v=\sum_i r_i^2,
\qquad
r_i\le\rho.
\]

\begin{theorem}[Residual-rank bracket]\label{w09:claim:final-23-4}
\[
\boxed{
\left\lceil
\max\left\{
\frac{t}{\rho},
\frac{t^2}{v}
\right\}
\right\rceil
\le
\operatorname{rank}F
\le
n-r.
}
\]
The zero-residual case is interpreted separately as rank zero.
\end{theorem}

\begin{proof}
The inequality \(t\le s\rho\) gives \(s\ge t/\rho\).  Cauchy--Schwarz gives
\[
t^2
=
\left(\sum_{i=1}^s r_i\right)^2
\le
s\sum_{i=1}^s r_i^2
=sv,
\]
so \(s\ge t^2/v\).  Finally, every column of \(F\) lies in
\(\operatorname{range}(U)^\perp\), whose dimension is \(n-r\).
\end{proof}

Whenever the integer lower bound equals \(n-r\), the missing rank is certified
exactly without computing a residual SVD.

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=\linewidth]{figures_production/figure_17_residual_rank_completion.pdf}
\caption{Moment lower bounds, complement upper bounds, and observed residual rank in the full-rank control. From depth three onward the bounds coincide. At depth eight only two residual directions remain, permitting a small exact completion.}
\label{w09:fig:residual-rank-completion}
\end{figure}

\subsection{Exact residual completion}

Suppose a compact factorization of the residual is
\[
F=WD,
\]
where the columns of $W$ form an orthonormal basis of
$\operatorname{range}(F)$. Zero residual directions are omitted.
Since this range lies in the orthogonal complement of $U$,
\[
U^\top W=0.
\]

\begin{theorem}[Exact residual completion]\label{w09:claim:final-23-5}
\[
\boxed{
A
=
[U\;W]
\begin{bmatrix}
B\\D
\end{bmatrix}.
}
\]
Consequently, the nonzero singular values of $A$ are exactly the nonzero
singular values, with multiplicity, of the stacked completion core
\[
\mathcal C_{\rm complete}
=
\begin{bmatrix}
B\\D
\end{bmatrix}.
\]
\end{theorem}

\begin{proof}
The decomposition $A=UB+F$ and the identity $F=WD$ give the factorization.
The matrix $[U\;W]$ has orthonormal columns, so
$A^\top A=\mathcal C_{\rm complete}^\top\mathcal C_{\rm complete}$.
The nonzero singular values therefore agree with multiplicity. If the
combined basis contains directions outside $\operatorname{range}(A)$,
its row Gram may include additional zeros. Its entire spectrum is the
nonzero spectrum of $AA^\top$ only when the combined basis spans exactly
$\operatorname{range}(A)$.
\end{proof}

This identity admits a column-streamed implementation.  For each residual
column block, project against the residual basis accumulated so far, append
only genuinely new directions through rank-revealing QR or SVD, and extend the
coordinate matrices of earlier blocks with zero rows.  New residual directions
are orthogonal to every earlier residual block by construction, so no earlier
data block must be revisited.

In the deterministic stress test, exact residual completion reproduced the
full singular spectrum at relative errors between approximately
\(2\times10^{-16}\) and \(6\times10^{-16}\) for all tested incomplete bases.
The resulting \(10^{-8}\) tail differed from the full-spectrum reference by
less than \(10^{-14}\) decades.  At depth 8 the candidate range had dimension
48, the missing rank was certified as exactly two, and appending those two
residual directions closed the spectrum without another approximate Krylov
stage.

\subsection{Hybrid stopping rule}

Residual information supplies a stopping rule for approximate iteration and
a handoff to exact completion:
\[
\boxed{
\begin{array}{c}
\text{streamed / pruned Krylov}\\[2mm]
\downarrow\\[-1mm]
\text{residual moments }(t,v,\rho)\\[2mm]
\downarrow\\[-1mm]
\begin{cases}
\text{continue Krylov}, & \text{residual range still large},\\
\text{exact streamed residual completion}, & \text{completion rank affordable}.
\end{cases}
\end{array}
}
\]

The trace-aware tail certificate remains useful as a rigorous intermediate
bound and as a stopping diagnostic.  Once only a small number of residual
directions remain, exact completion is mathematically preferable to forcing a
worst-case tail envelope to become artificially sharp.

\section{Verified matrix-to-spectrum bridge}\label{w09:sec:final-6}

A tail enclosure is conditional on the spectrum supplied to it. To certify a
matrix-defined problem, the spectrum itself must be enclosed. This section
post-verifies a candidate eigensystem against the exact Gram matrix defined
by the stored factor entries. Section~\ref{w09:ch:intervals} supplies the
positive-tail backend used at the endpoint of this construction.

\subsection{Binary64 input semantics}

Let
\[
A\in\mathbb R^{n\times m}
\]
be supplied as an IEEE binary64 array.  Each stored entry is treated as its
exact dyadic rational value.  The target operator is therefore the exact Gram
matrix
\[
H=AA^T
\]
defined by those binary64 values, not an unspecified nearby real matrix.

A high-precision symmetric eigensolver is used only to generate candidate
quantities
\[
Q\in\mathbb R^{n\times n},
\qquad
D=\operatorname{diag}(d_1,\ldots,d_n),
\qquad
d_1\ge\cdots\ge d_n\ge0.
\]
No correctness claim depends on trusting this eigensolver.

\subsection{Post-certified spectral enclosure theorem}

\begin{theorem}[Candidate eigensystem post-certification]\label{w09:claim:final-6-1}
Let
\[
B=QDQ^T.
\]
Suppose directed-rounding computation proves
\[
\|Q^TQ-I\|_2\le\eta<1
\]
and
\[
\|H-B\|_2\le\rho.
\]
Then the ordered eigenvalues of the positive semidefinite matrix \(H\) satisfy
\[
\boxed{
\max\{0,(1-\eta)d_i-\rho\}
\le
\lambda_i(H)
\le
(1+\eta)d_i+\rho
}
\]
for every \(i\).
\end{theorem}

\begin{proof}
Set
\[
S=Q^TQ.
\]
The first hypothesis gives the Loewner inequalities
\[
(1-\eta)I\preceq S\preceq(1+\eta)I.
\]
The eigenvalues of
\[
B=(QD^{1/2})(QD^{1/2})^T
\]
are the same as those of
\[
D^{1/2}SD^{1/2}.
\]
Hence
\[
(1-\eta)D
\preceq
D^{1/2}SD^{1/2}
\preceq
(1+\eta)D,
\]
and eigenvalue monotonicity yields
\[
(1-\eta)d_i
\le
\lambda_i(B)
\le
(1+\eta)d_i.
\]
Weyl's perturbation inequality and
\(\|H-B\|_2\le\rho\) then give
\[
|\lambda_i(H)-\lambda_i(B)|\le\rho.
\]
Combining the two bounds and using \(H\succeq0\) proves the claim.
\end{proof}

The implementation does not attempt to evaluate the spectral norms above
exactly.  Instead it encloses every entry of
\[
Q^TQ-I
\quad\text{and}\quad
H-QDQ^T
\]
with directed-rounding interval arithmetic and uses
\[
\|M\|_2\le\|M\|_F.
\]
Thus the reported \(\eta\) and \(\rho\) are conservative certified upper
bounds.

\subsection{Monotone propagation into the tail}

Let the spectral theorem produce
\[
\ell_i\le\lambda_i(H)\le u_i.
\]
Using the same independent standard normals in all three sums gives
\[
\sum_i\ell_iZ_i^2
\le
\sum_i\lambda_iZ_i^2
\le
\sum_i u_iZ_i^2
\qquad\text{almost surely}.
\]
Therefore
\[
\boxed{
P\!\left(\sum_i\ell_iZ_i^2\ge q\right)
\le
P(Q\ge q)
\le
P\!\left(\sum_i u_iZ_i^2\ge q\right).
}
\]
The lower endpoint is evaluated by the rigorous positive-tail backend on the
lower spectrum, and the upper endpoint by the same backend on the upper
spectrum.  The controller requires more than two strictly positive
coefficients in each endpoint spectrum and a threshold above both endpoint
means.  An endpoint spectrum outside these implemented conditions is rejected
or reported as unsupported. Monotone coupling itself remains valid.  The final matrix-defined probability interval is accepted only when
its multiplicative ratio satisfies the requested accuracy.

\subsection{Random dense spectral-containment audit}

For three dense binary64 factors of sizes $12\times18$, $20\times30$,
and $28\times36$, we compare the certified intervals with eigenvalues
computed independently at high precision from the exact dyadic Gram
matrices. Each reference eigenvalue belongs to its interval. The
largest reported relative width was $1.20\times10^{-56}$.

\subsection{End-to-end matrix-defined tail near \texorpdfstring{\(10^{-16}\)}{1e-16}}

A dense \(64\times64\) exact-binary factor was constructed from a normalized
Hadamard basis with four singular-value groups.  The stored binary64 entries
are exact dyadic rationals.  The spectral postcheck returned
\[
\eta\le1.65\times10^{-49},
\qquad
\rho\le9.18\times10^{-50}.
\]
The leading coefficient, whose exact value is one in this control,
was enclosed with a width of order $10^{-49}$. The full outward-rounded
endpoints are preserved in the spectral record. Ellipsized decimal strings
are not used as interval endpoints.

At
\[
q=131.33201485100517,
\]
the tail probability is close to \(10^{-16}\). Starting with the factor
matrix, we obtained certified relative widths of $2.60\times10^{-12}$
and $4.09\times10^{-15}$ for the requested tolerances $10^{-10}$ and
$10^{-12}$, respectively.

For the \(10^{-12}\) request, the final enclosure was approximately
\[
\log_{10}p
\in
[-15.99999999999996625,
 -15.99999999999996447].
\]

This closes the basic numerical chain
\[
\boxed{
\text{binary64 factor}
\longrightarrow
\text{certified spectrum}
\longrightarrow
\text{certified deep-tail interval}
}
\]
at moderate matrix dimension.

\subsection{Scalability boundary}

The theorem applies in every finite dimension, but the present verifier forms a full candidate
basis \(Q\) and postchecks dense matrices.  It therefore closes the correctness
boundary before it closes the large-scale memory boundary.  For very large streamed factors, a memory-bounded guarantee would require a
verified range-core/residual certificate and an interval completion step in
place of the full-basis postcheck. Those extensions are not part of the
implemented dense verifier.

\monopart{part:kcos}{The K-COS method}{With a spectrum in hand, the problem becomes a tail calculation. Exponential tilting changes its numerical scale. Centered packets simplify the transform on the chosen grid. Separate bounds account for packet approximation, finite support, and omitted modes.}
%
\chapter{Exponential tilting and spectral packets}\label{w09:ch:packets}
\chapterlead{The operator stage ends at a spectrum. The probability stage begins with a
threshold and an accuracy requirement. Exponential tilting places the query
in a better-conditioned region of the transformed law. Centered packets
compress repeated transform evaluations on the grid that the query uses,
without replacing the distribution by a moment-matched surrogate.}
\label{w09:sec:packets}
Storage blocks partition a factor before eigendecomposition. Spectral packets
group the coefficients after a spectrum is available. They act on different
objects. The packet expansion approximates the transform on a specified
complex grid and supplies a remainder bound on that grid.

The written packet bounds concern exact arithmetic. A directed packet implementation would also have to enclose its centers, moments, and transform evaluations. The positive interval backend in Section~\ref{w09:ch:intervals} instead evaluates the supplied spectrum directly. The two routes share the inversion analysis, but their arithmetic guarantees must not be conflated.

\section{Quadratic-form transform and saddlepoint tilt}

Let
\begin{equation}
Q=\sum_{j=1}^{r}\lambda_j Z_j^2,
\qquad \lambda_j>0,\quad r\ge1.
\label{w09:eq:Q}
\end{equation}
The variables $Z_j$ are independent standard normal variables.
The moment generating function exists for
\[
\Re s < \frac{1}{2\lambda_{\max}},
\qquad
\lambda_{\max}=\max_j\lambda_j,
\]
and its cumulant generating function is
\begin{equation}
\kappa(s)=\log \E e^{sQ}
=-\frac12\sum_{j=1}^{r}\log(1-2s\lambda_j).
\label{w09:eq:cgf}
\end{equation}
For complex $s$, $\kappa$ denotes the analytic logarithm normalized by
$\kappa(0)=0$. Each factor $1-2s\lambda_j$ has positive real part on this
domain, so its logarithm in the sum is principal. The sum need not equal the
principal logarithm of the product, whose argument can wrap by $2\pi$.
For real $\theta<1/(2\lambda_{\max})$,
\begin{equation}
\kappa^{(m)}(\theta)
=2^{m-1}(m-1)!\sum_{j=1}^{r}
\frac{\lambda_j^m}{(1-2\theta\lambda_j)^m},
\qquad m\ge1.
\label{w09:eq:derivatives}
\end{equation}
At $\theta=0$, this recovers the standard cumulant identity
\[
\operatorname{cum}_m(Q)=2^{m-1}(m-1)!\sum_j\lambda_j^m.
\]

\begin{theorem}[Unique upper-tail saddlepoint]
\label{w09:thm:saddle}
If $q>\E Q=\sum_j\lambda_j$, there exists a unique
\[
\theta_*=\theta(q)\in\left(0,\frac{1}{2\lambda_{\max}}\right)
\]
satisfying
\begin{equation}
\kappa'(\theta_*)=q.
\label{w09:eq:saddle}
\end{equation}
\end{theorem}

\begin{proof}
By \eqref{w09:eq:derivatives},
\[
\kappa'(\theta)=\sum_j\frac{\lambda_j}{1-2\theta\lambda_j}
\]
is continuous and strictly increasing on the stated interval. It equals $\E Q$ at $\theta=0$ and diverges as $\theta\uparrow1/(2\lambda_{\max})$. The intermediate value theorem and strict monotonicity give existence and uniqueness.
\end{proof}

Define the exponentially tilted law by
\begin{equation}
f_{\theta}(x)=e^{\theta x-\kappa(\theta)}f(x).
\label{w09:eq:tilt-density}
\end{equation}
Its characteristic function is
\begin{equation}
\phi_{\theta}(t)
=\exp\{\kappa(\theta+\ii t)-\kappa(\theta)\},
\label{w09:eq:tilt-cf}
\end{equation}
and $\E_{\theta}Q=\kappa'(\theta)$. Therefore the choice \eqref{w09:eq:saddle} moves the query $q$ to the mean of the tilted law.

For any $\theta>0$ in the transform domain,
\begin{equation}
\Pp(Q\ge q)
=e^{\kappa(\theta)-\theta q}
\E_{\theta}\!\left[e^{-\theta(Q-q)}\mathbf 1_{\{Q\ge q\}}\right].
\label{w09:eq:tilt-tail}
\end{equation}
This classical exponential-tilting identity lets K-COS evaluate the upper tail
without subtracting a cumulative distribution function (CDF) value close to one.

\section{Centered spectral packets}

Let a nonempty packet $P\subset\{1,\ldots,r\}$ contain $n_P\ge1$ eigenvalues. Define its center
\[
\mu_P=\frac{1}{n_P}\sum_{j\in P}\lambda_j,
\qquad
\delta_j=\lambda_j-\mu_P,
\]
and centered moments
\begin{equation}
M_{P,m}=\sum_{j\in P}\delta_j^m,
\qquad m\ge0.
\label{w09:eq:centeredmoments}
\end{equation}
Thus $M_{P,0}=n_P$ and $M_{P,1}=0$.

\begin{theorem}[Centered packet expansion]
\label{w09:thm:packet}
Fix $s\in\C$ with $\Re s<1/(2\lambda_{\max})$, use the principal logarithm, and define
\begin{equation}
\alpha_P(s)=\frac{2s}{1-2s\mu_P},
\qquad
\rho_P(s)=|\alpha_P(s)|\max_{j\in P}|\delta_j|.
\label{w09:eq:alpha-rho}
\end{equation}
For a nonnegative integer expansion order $p$, if $\rho_P(s)<1$, then the packet contribution to \eqref{w09:eq:cgf} is
\begin{align}
\kappa_P(s)
&=-\frac{n_P}{2}\log(1-2s\mu_P)
+\frac12\sum_{m=1}^{p}
\frac{\alpha_P(s)^m}{m}M_{P,m}
+R_{P,p}(s),
\label{w09:eq:packet-expansion}
\end{align}
where
\begin{equation}
|R_{P,p}(s)|
\le
\frac{n_P}{2}
\frac{\rho_P(s)^{p+1}}{(p+1)(1-\rho_P(s))}.
\label{w09:eq:packet-remainder}
\end{equation}
\end{theorem}

\begin{proof}
For $j\in P$,
\[
1-2s\lambda_j
=(1-2s\mu_P)(1-\alpha_P(s)\delta_j).
\]
The transform-domain condition gives positive real part for each
\(1-2s\lambda_j\) and for \(1-2s\mu_P\).  The disk condition gives
positive real part for \(1-\alpha_P\delta_j\).  The two factor arguments
therefore sum inside \((-\pi,\pi)\), so their principal logarithms add
without a branch ambiguity.  Hence
\[
-\frac12\log(1-2s\lambda_j)
=-\frac12\log(1-2s\mu_P)
-\frac12\log(1-\alpha_P\delta_j).
\]
When $|\alpha_P\delta_j|<1$,
\[
-\log(1-z)=\sum_{m\ge1}\frac{z^m}{m}.
\]
Summing over $j\in P$ gives \eqref{w09:eq:packet-expansion}. The remainder satisfies
\[
\left|\sum_{m\ge p+1}\frac{z^m}{m}\right|
\le
\sum_{m\ge p+1}\frac{|z|^m}{p+1}
=\frac{|z|^{p+1}}{(p+1)(1-|z|)}.
\]
Using $|z|\le\rho_P(s)$ and summing $n_P$ terms yields \eqref{w09:eq:packet-remainder}.
\end{proof}

\begin{remark}[What is compressed]\label{w09:claim:final-26-3}
A packet of $n_P$ eigenvalues is replaced by its center and $p$ centered moments. Large spectral spikes may be retained exactly. If the representation contains $s$ exact eigenvalues and $R$ packets of order $p$, evaluation of the CGF on $N$ frequencies costs $O(N(s+R(p+1)))$ arithmetic operations after compilation, instead of $O(Nr)$ direct eigenvalue-transform evaluations.
\end{remark}

\begin{remark}[Query dependence]\label{w09:claim:final-26-4}
The relevant packet condition is not merely geometric closeness of eigenvalues. It is the complex-grid quantity $\rho_P(\theta_*+\ii u_k)$. Thus a partition suitable for one tail query or one COS grid need not be suitable for another.
\end{remark}

\section{The running example under an exponential tilt}\label{w09:sec:worked-tilt}
For spectrum $(1,1,2,2)$, the cumulant generator is
$\kappa(s)=-\log(1-2s)-\log(1-4s)$ on $\Re s<1/4$.
At $q=40$, the saddlepoint equation reduces to
$160\theta^2-112\theta+17=0$, with
\[
\frac{2}{1-2\theta}+\frac{4}{1-4\theta}=40,
\qquad
\theta_* = \frac{14-\sqrt{26}}{40}\approx0.2225245122.
\]
The other root lies outside the transform domain. The tilted mean is $40$,
while the likelihood-ratio identity restores the original tail probability.

\begin{figure}[!htbp]
\centering\KMchaptergraphic[width=\linewidth]{figures_production/worked_tilt.pdf}
\caption{The running example before and after exponential tilting. The original mean is $6$, while the reweighted mean is the query $q=40$. Shading identifies the tail under the tilted law. Both curves are point evaluations of explicit densities, not numerical enclosures.}
\label{w09:fig:worked-tilt}
\end{figure}

The two copies of $1$ form one exact packet, and the two copies of $2$ form another. All centered deviations vanish, so the packet remainder is zero on every admissible grid. The numerical enclosure still has support, Fourier-mode, and arithmetic errors.

\par

\section{A packet with a nonzero remainder}\label{w09:sec:worked-packet}
To see the approximation itself, take a separate declared packet
\[
\{1.96,1.98,2.02,2.04\},\qquad \mu=2,
\]
and evaluate its contribution at $s=0.1+0.4\,\mathrm i$. The deviations are $-0.04,-0.02,0.02,0.04$. In particular,
\[
M_1=M_3=0,\quad M_2=0.004,\quad M_4=0.00000544.
\]
The factor $\alpha=2s/(1-4s)$ gives $\rho=0.04|\alpha|<1$, so Theorem~\ref{w09:thm:packet} applies. Retaining successive even moment orders gives the values below. Both columns are rounded point evaluations. The theorem, not these rounded comparisons, is the reason the remainder is bounded.

\begin{center}\small%
\begin{tabular}{rrr}\toprule Order & Point-evaluated error & Analytic bound\\\midrule
0 & $2.3289\times10^{-4}$ & $3.9366\times10^{-2}$\\
2 & $3.6881\times10^{-8}$ & $4.8893\times10^{-6}$\\
4 & $8.7572\times10^{-12}$ & $1.0931\times10^{-9}$\\
6 & $2.419\times10^{-15}$ & $2.9091\times10^{-13}$\\
8 & $7.1896\times10^{-19}$ & $8.4306\times10^{-17}$\\
10 & $2.2307\times10^{-22}$ & $2.5701\times10^{-20}$\\
\bottomrule\end{tabular}
\end{center}

\begin{figure}[!htbp]
\centering\KMchaptergraphic[width=\linewidth]{figures_production/worked_packet_error.pdf}
\caption{Pointwise transform error and its geometric remainder for the declared packet $(1.96,1.98,2.02,2.04)$ at $s=0.1+0.4i$. Increasing the retained moment order contracts both quantities. The shaded gap separates the observed discrepancy from the analytic bound.}
\label{w09:fig:spectral-packets}
\end{figure}

%
\chapter{COS inversion and the analytic error budget}\label{w09:ch:inversion}
\chapterlead{The tail functional has three distinct approximation errors: packet
compression on a finite grid, finite support with cosine folding, and omitted
Fourier modes. Each receives its own bound. Their sum yields an analytic
certificate, while a finite-refinement theorem shows that the mathematical
error can be made arbitrarily small for a fixed positive spectrum and an
upper-tail query.}
\section{Tilted COS tail functional}

Because $Q\ge0$, K-COS uses the interval $[0,b]$.  Throughout the
following functional and packet-error results, assume $b>q\ge0$, $b>0$,
$0<\theta<1/(2\lambda_{\max})$, and an integer mode count $N\ge1$.  Let
\[
u_k=\frac{k\pi}{b},
\qquad k=0,1,\ldots,
\]
and define the exponentially weighted cosine integrals
\begin{equation}
J_k(q,b,\theta)
=\int_q^b e^{-\theta(x-q)}\cos(u_kx)\,dx.
\label{w09:eq:J-def}
\end{equation}
They admit the closed form
\begin{equation}
J_k
=\Re\left[
 e^{\ii u_k q}
 \frac{1-e^{(-\theta+\ii u_k)(b-q)}}{\theta-\ii u_k}
\right].
\label{w09:eq:J-formula}
\end{equation}
The prime on a cosine sum denotes half weight for $k=0$.

If the exact tilted characteristic function is used, the $N$-mode finite-window expression is
\begin{equation}
T_{N,b}
=\frac{2}{b}\sum_{k=0}^{N-1}{}'
J_k\,
\Re\left[e^{\kappa(\theta+\ii u_k)-\theta q}\right].
\label{w09:eq:tail-cos}
\end{equation}
The cancellation of $\kappa(\theta)$ in \eqref{w09:eq:tail-cos} is useful numerically: the likelihood-ratio prefactor from \eqref{w09:eq:tilt-tail} and the normalization in \eqref{w09:eq:tilt-cf} do not need to be formed separately inside each mode.

\section{Propagation of packet error}

Let $\widehat\kappa(s_k)$ be the packet approximation at
\[
s_k=\theta+\ii u_k,
\]
and suppose
\begin{equation}
|\widehat\kappa(s_k)-\kappa(s_k)|\le B_k.
\label{w09:eq:Bk}
\end{equation}
For disjoint packets, $B_k$ can be chosen as the sum of the packet bounds \eqref{w09:eq:packet-remainder}.

\begin{theorem}[Finite-grid packet-to-tail bound]
\label{w09:thm:packet-tail}
Let $\widehat T_{N,b}$ be obtained from \eqref{w09:eq:tail-cos} by replacing $\kappa(s_k)$ by $\widehat\kappa(s_k)$. Then
\begin{equation}
|\widehat T_{N,b}-T_{N,b}|
\le \eps_{\mathrm{pkt}},
\label{w09:eq:packet-tail-bound}
\end{equation}
where
\begin{equation}
\eps_{\mathrm{pkt}}
=
\frac{2}{b}
 e^{\kappa(\theta)-\theta q}
\sum_{k=0}^{N-1}{}'
|J_k|\bigl(e^{B_k}-1\bigr).
\label{w09:eq:eps-pkt}
\end{equation}
\end{theorem}

\begin{proof}
Write $\Delta_k=\widehat\kappa(s_k)-\kappa(s_k)$. Then
\[
|e^{\widehat\kappa(s_k)-\theta q}-e^{\kappa(s_k)-\theta q}|
\le
|e^{\kappa(s_k)-\theta q}|\,(e^{|\Delta_k|}-1).
\]
Moreover
\[
\Re\kappa(\theta+\ii u_k)-\kappa(\theta)
=\log|\phi_{\theta}(u_k)|\le0,
\]
so
\[
|e^{\kappa(s_k)-\theta q}|
\le e^{\kappa(\theta)-\theta q}.
\]
Substitute this into the finite cosine sum and apply the triangle inequality.
\end{proof}

\section{Positive support, truncation, and cosine periodization}

Using full characteristic-function coefficients on $[0,b]$ reconstructs the even $2b$-periodization of the tilted density rather than the strictly truncated density. For a nonnegative density supported on $[0,\infty)$, the total mass folded back into $[0,b]$ equals the tilted mass above $b$. This gives a clean error control for the positive quadratic-form setting.

\begin{lemma}[Integrated cosine identity by folding]
\label{w09:lem:folding}
Let \(\nu_\theta\) be the tilted probability measure and let
\(F_b:[0,\infty)\to[0,b]\) fold each interval of length \(2b\) by
reflection.  Then
\(\cos(k\pi F_b(x)/b)=\cos(k\pi x/b)\).
For \(h(x)=e^{-\theta(x-q)}\mathbf1_{[q,b]}(x)\),
\[
\int h\,d(F_{b\#}\nu_\theta)
=\frac2b\sum_{k=0}^{\infty}{}'
J_k\,\Re\phi_\theta(k\pi/b).
\]
The series is absolutely convergent for every positive rank \(r\ge1\).
\end{lemma}
\begin{proof}
A positive weighted chi-square sum has an absolutely continuous law. Its
folded measure therefore has no atom at the jump of \(h\).  The even periodic
extension of \(h\) has bounded Fej\'er means, which converge at every continuity
point.  Dominated convergence identifies the integral of those means with
\(\int h\,d(F_{b\#}\nu_\theta)\).  Their cosine coefficients are the Ces\`aro
weighted coefficients \(2J_k/b\), and folding preserves the cosine moments
\(\Re\phi_\theta(k\pi/b)\).  Finally
\(J_k=O(k^{-1})\) and
\(|\phi_\theta(k\pi/b)|=O(k^{-r/2})\), as follows directly from the product
formula below.  Thus the coefficient products are
\(O(k^{-1-r/2})\). Their absolute sum converges.  The Ces\`aro sums and ordinary
sum have the same limit, proving the displayed identity.  This argument
justifies the weighted functional without requiring pointwise convergence of
the reconstructed density at every boundary.
\end{proof}

\begin{proposition}[Support and periodization bound]
\label{w09:prop:support}
Let the finite positive spectrum have rank \(r\ge1\), and let
\(b>q\ge0\), \(b>0\), and \(0<\theta<1/(2\lambda_{\max})\).  Let
\[
\tau_{\theta}(b)=\Pp_{\theta}(Q>b).
\]
Then the combined error from (i) replacing the tilted density on $[0,b]$ by its full-coefficient cosine periodization and (ii) omitting the original integral over $(b,\infty)$ is bounded by
\begin{equation}
\eps_{\mathrm{sup}}
\le
e^{\kappa(\theta)-\theta q}\,
\tau_{\theta}(b)
\left(1+e^{-\theta(b-q)}\right).
\label{w09:eq:eps-support}
\end{equation}
\end{proposition}

\begin{proof}
By Lemma~\ref{w09:lem:folding}, the infinite cosine functional integrates
the folded measure.  The part of that measure originating from \((b,\infty)\)
is nonnegative and has total mass $\tau_{\theta}(b)$. On $[q,b]$, the weight $e^{-\theta(x-q)}$ is at most one, so its contribution to the weighted functional is at most $\tau_{\theta}(b)$. For the omitted original tail, $x\ge b$ implies
\[
e^{-\theta(x-q)}\le e^{-\theta(b-q)},
\]
so that term is at most $e^{-\theta(b-q)}\tau_{\theta}(b)$. Multiplication by the likelihood-ratio prefactor in \eqref{w09:eq:tilt-tail} gives \eqref{w09:eq:eps-support}.
\end{proof}

The tilted tail probability itself can be bounded by Chernoff's inequality. For $\eta>\theta$ inside the transform domain,
\begin{equation}
\tau_{\theta}(b)
\le
\exp\left\{
\kappa(\eta)-\kappa(\theta)-(\eta-\theta)b
\right\}.
\label{w09:eq:tilted-chernoff}
\end{equation}
When $b>\kappa'(\theta)$, the minimizing $\eta$ is the unique solution of
\begin{equation}
\kappa'(\eta)=b.
\label{w09:eq:eta}
\end{equation}
For the saddlepoint tilt, $\kappa'(\theta_*)=q<b$, so such an $\eta$ exists.

\section{A specialized omitted-mode bound}

The tilted characteristic function has an especially transparent modulus.

\begin{lemma}[Tilted characteristic-function modulus]
\label{w09:lem:modulus}
Define
\begin{equation}
a_j=\frac{2\lambda_j}{1-2\theta\lambda_j}>0.
\label{w09:eq:aj}
\end{equation}
Then
\begin{equation}
|\phi_{\theta}(t)|
=\prod_{j=1}^{r}\left(1+(a_jt)^2\right)^{-1/4}.
\label{w09:eq:phi-modulus}
\end{equation}
For $t>0$, define the logarithmic decay rate
\begin{equation}
\beta(t)
=-\frac{d\log|\phi_{\theta}(t)|}{d\log t}
=\frac12\sum_{j=1}^{r}
\frac{(a_jt)^2}{1+(a_jt)^2}.
\label{w09:eq:beta}
\end{equation}
Set $\beta(0)=0$ by continuous extension. Then $\beta(t)$ is nondecreasing for $t\ge0$.
\end{lemma}

\begin{proof}
Taking the modulus of each factor in \eqref{w09:eq:tilt-cf} gives \eqref{w09:eq:phi-modulus}. Differentiating its logarithm gives \eqref{w09:eq:beta}. Each summand $x/(1+x)$ with $x=(a_jt)^2$ is nondecreasing in $t$.
\end{proof}

\begin{corollary}[Power envelope from one frequency]
\label{w09:cor:power-envelope}
For $t\ge t_0>0$,
\begin{equation}
|\phi_{\theta}(t)|
\le
|\phi_{\theta}(t_0)|
\left(\frac{t}{t_0}\right)^{-\beta(t_0)}.
\label{w09:eq:power-envelope}
\end{equation}
\end{corollary}

\begin{proof}
By Lemma~\ref{w09:lem:modulus},
\[
\frac{d\log|\phi_{\theta}(t)|}{d\log t}=-\beta(t)\le-\beta(t_0)
\]
for $t\ge t_0$. Integrating from $t_0$ to $t$ proves the claim.
\end{proof}

For $k\ge1$, the exact integral \eqref{w09:eq:J-formula} implies
\begin{equation}
|J_k|
\le \frac{2}{u_k}.
\label{w09:eq:J-bound}
\end{equation}

\begin{theorem}[Omitted COS-mode certificate]
\label{w09:thm:cos-tail}
Let $N\ge1$ and $b>q\ge0$. Set $u_N=N\pi/b$ and
$\beta_N=\beta(u_N)$. If $\beta_N>0$, then the contribution of all exact tilted-COS modes $k\ge N$ to the weighted tail functional is bounded by
\begin{equation}
\eps_{\mathrm{COS}}
\le
 e^{\kappa(\theta)-\theta q}
\frac{4|\phi_{\theta}(u_N)|}{\pi}
\left(\frac1N+\frac1{\beta_N}\right).
\label{w09:eq:eps-cos}
\end{equation}
\end{theorem}

\begin{proof}
Using the cosine coefficient magnitude $2|\phi_{\theta}(u_k)|/b$ and \eqref{w09:eq:J-bound}, the omitted series is at most
\[
e^{\kappa(\theta)-\theta q}
\frac{4}{\pi}
\sum_{k=N}^{\infty}\frac{|\phi_{\theta}(u_k)|}{k}.
\]
By Corollary~\ref{w09:cor:power-envelope},
\[
|\phi_{\theta}(u_k)|
\le
|\phi_{\theta}(u_N)|\left(\frac{k}{N}\right)^{-\beta_N}.
\]
Therefore
\[
\sum_{k=N}^{\infty}\frac{|\phi_{\theta}(u_k)|}{k}
\le
|\phi_{\theta}(u_N)|N^{\beta_N}
\sum_{k=N}^{\infty}k^{-\beta_N-1}.
\]
Finally,
\[
\sum_{k=N}^{\infty}k^{-\beta_N-1}
\le N^{-\beta_N-1}+\int_N^{\infty}x^{-\beta_N-1}\,dx
=N^{-\beta_N-1}+\frac{N^{-\beta_N}}{\beta_N},
\]
which yields \eqref{w09:eq:eps-cos}.
\end{proof}

\section{Combined analytic certificate}

\begin{theorem}[K-COS analytic error certificate]
\label{w09:thm:combined}
Let $p=\Pp(Q\ge q)$, and let $\widehat p$ be the finite K-COS approximation formed with
\begin{enumerate}[label=(\roman*)]
\item an upper interval endpoint $b>q$,
\item an integer $N\ge1$ of cosine modes,
\item a packet approximation satisfying \eqref{w09:eq:Bk} on the finite grid.
\end{enumerate}
Under the positive-spectrum and parameter hypotheses of Proposition~\ref{w09:prop:support},
\begin{equation}
|p-\widehat p|
\le
\eps_{\mathrm{an}}
:=\eps_{\mathrm{pkt}}+\eps_{\mathrm{sup}}+\eps_{\mathrm{COS}}.
\label{w09:eq:combined}
\end{equation}
If $\eps_{\mathrm{an}}<|\widehat p|$, then
\begin{equation}
\frac{|p-\widehat p|}{|p|}
\le
\frac{\eps_{\mathrm{an}}}
{|\widehat p|-\eps_{\mathrm{an}}}.
\label{w09:eq:relative-certificate}
\end{equation}
\end{theorem}

\begin{proof}
Decompose the error into packet error on the retained grid, support and periodization error, and the exact omitted cosine series. The first is bounded by Theorem~\ref{w09:thm:packet-tail}, the second by Proposition~\ref{w09:prop:support}, and the third by Theorem~\ref{w09:thm:cos-tail}. This proves \eqref{w09:eq:combined}. Also
\[
|p|\ge |\widehat p|-|p-\widehat p|
\ge |\widehat p|-\eps_{\mathrm{an}},
\]
which gives \eqref{w09:eq:relative-certificate}.
\end{proof}

\begin{remark}[Certificate boundary]\label{w09:claim:final-26-12}
Theorem~\ref{w09:thm:combined} is an \emph{analytic approximation certificate}. It does not enclose IEEE floating-point rounding in complex logarithms, exponentials, root finding, or summation. A machine-level certificate would require directed rounding, interval arithmetic, or a comparable validated-numerics layer.
\end{remark}

\section{Finite refinability}

The combined error terms correspond to three distinct obstructions. Packet error is reduced by splitting spectral packets or raising packet order. Support error is reduced by increasing $b$. Cosine-series error is reduced by increasing $N$.

\begin{proposition}[Existence of a finite analytic refinement]
\label{w09:prop:finite-refinement}
Fix a finite positive spectrum $\{\lambda_j\}_{j=1}^{r}$, an upper-tail query $q>\E Q$, and $\eps>0$. There exist a finite interval endpoint $b>q$, a finite number of cosine modes $N$, and a finite packet partition (allowing singleton packets) for which the analytic error bound in \eqref{w09:eq:combined} is below $\eps$.
\end{proposition}

\begin{proof}
First choose $b$ sufficiently large that \eqref{w09:eq:eps-support} is below $\eps/3$. This is possible because the tilted law has a moment generating function in a nontrivial right neighborhood of zero and hence its Chernoff bound tends to zero exponentially as $b\to\infty$. Hold this $b$ fixed. By \eqref{w09:eq:phi-modulus}, $|\phi_{\theta}(t)|\to0$ polynomially as $t\to\infty$, while $\beta(t)\to r/2>0$. Therefore \eqref{w09:eq:eps-cos} tends to zero as $N\to\infty$, so a finite $N$ makes it below $\eps/3$. Finally, split every packet to singletons if necessary. A singleton has $\delta_j=0$, so its packet remainder is exactly zero. Hence a finite partition makes $\eps_{\mathrm{pkt}}<\eps/3$. Summing the three terms proves the claim.
\end{proof}

\begin{remark}\label{w09:claim:final-26-14}
Proposition~\ref{w09:prop:finite-refinement} proves existence of a finite representation meeting any analytic tolerance. It proves neither termination of an arbitrary greedy schedule nor optimality of its resource use. A particular capped implementation can fail to certify even though a finite analytic refinement exists. The packet planner refines the largest currently certified obstruction and is evaluated in Section~\ref{w09:ch:evidence}.
\end{remark}

%
\chapter{Adaptive evaluation and numerical interfaces}\label{w09:ch:adaptive}
\chapterlead{An adaptive solver should refine the representation responsible for the
largest unresolved error. The planner described here chooses packets, support,
and modes jointly. Its floating implementation retains an analytic ledger.
The next part supplies the stricter contract in which finite arithmetic and
output serialization are enclosed as well.}
\section{Adaptive K-COS algorithm}

The packet planner accepts a finite positive spectrum, an upper-tail query
$q>\sum_j\lambda_j$, and a requested relative tolerance $\tau>0$.
Its initial support parameter satisfies $L>0$, and its mode count is a
positive integer.

\begin{enumerate}[leftmargin=2em]
\item Solve $\kappa'(\theta_*)=q$.
\item Initialize an upper interval $b=q+L\sqrt{\kappa''(\theta_*)+\sqrt{\kappa^{(4)}(\theta_*)}}$ and a mode count $N$.
\item Retain the largest spectral spikes exactly and place the remaining sorted eigenvalues into coarse packets.
\item Evaluate $\rho_P(\theta_*+\ii u_k)$ and the packet remainder bound on the actual COS grid. Split packets until the propagated packet contribution is within its budget.
\item Evaluate the support/alias certificate from \eqref{w09:eq:eps-support}--\eqref{w09:eq:eta}.
\item Evaluate the omitted-mode certificate \eqref{w09:eq:eps-cos}.
\item If the combined relative certificate exceeds $\tau$, refine whichever analytic error source dominates: split packets, increase $b$, or increase $N$.
\item Return a certified analytic result only after the combined bound meets
$\tau$. Return the tail estimate, the compiled spectral representation,
and its error ledger together. If resource limits are reached first,
report failure to certify rather than accepting the estimate.
\end{enumerate}

The resulting object is query dependent. Schematically,
\begin{equation}
(\Lambda,q,\tau)
\longmapsto
\mathcal P_{\Lambda,q,\tau}
\longmapsto
(\widehat p,\text{certificate}),
\label{w09:eq:compiler-map}
\end{equation}
where $\mathcal P_{\Lambda,q,\tau}$ stores exact spikes, packet centers, centered moments, packet radii, and the selected COS parameters.

\section{Numerical interfaces and log-domain evaluation}\label{w09:sec:final-25}

The preceding mathematics is exposed through a domain-neutral engine rather
than through a SKAT-only entry point.  The central positive engine accepts:

\begin{itemize}
\item an explicit nonnegative spectrum.
\item a positive semidefinite matrix.
\item a dense factor \(A\).
\item a replayable streamed column-factor source.
\item or a covariance/quadratic-matrix pair
\((\Sigma,M)\).
\end{itemize}

A signed central engine accepts a signed spectrum, a symmetric operator, or
\[
(\Sigma,M),\qquad M=M^\top,
\]
and performs the exact central-indefinite reduction proved in Section~\ref{w09:ch:gaussian}.  A
separate noncentral positive engine accepts
\[
(\mu,\Sigma,M),\qquad M\succeq0,
\]
and performs the corresponding noncentral reduction.

\subsection{Log-domain packet error accumulation}

After separating the likelihood-ratio prefactor, the packet contribution
contains sums of the form
\[
\frac{2}{b}
\sum_k
|J_k|
\left(
e^{\varepsilon_k}-1
\right).
\]
Direct evaluation can overflow even when the candidate is destined to be
rejected by the adaptive planner.  The implementation instead
computes
\[
\log\left(
\frac{2}{b}
\sum_k
|J_k|
\left(
e^{\varepsilon_k}-1
\right)
\right)
\]
by log-sum-exp arithmetic, and compares this quantity with the logarithm of
the requested tolerance before converting a final accepted bound back to
float64.

This change does not weaken the mathematical bound. It changes only its
floating-point representation.

\subsection{Reference convergence is part of verification}

An independently evaluated reference is useful only if its own numerical
resolution has converged.  In a rank-350 deep-tail audit, an initial fixed-grid
reference appeared to disagree with the adaptive answer.  Increasing the reference COS grid gave absolute discrepancies of approximately
\[
1.88\times10^{-2},
\quad
2.6\times10^{-3}\text{--}4.0\times10^{-3},
\quad
1.39\times10^{-4},
\quad
2.60\times10^{-8}
\]
decades as the grid was refined through
\[
N=4096,\ 8192,\ 16384,\ 32768.
\]

\phantomsection\label{w09:fig:reference-convergence}
The discrepancy need not decrease monotonically as the reference
grid is refined.

The numerical verification rule is consequently two-sided: the adaptive
solver must satisfy its own certificate, and any external or fixed-grid
reference used for comparison must demonstrate numerical convergence.

\monopart{part:certified}{Certified numerical computation}{A remainder theorem concerns exact arithmetic. A numerical enclosure must also contain the arithmetic used to evaluate the approximation. This part connects those obligations, states the acceptance rule, and examines the evidence and limits of the implementation.}
%
\chapter{Directed probability enclosures}\label{w09:ch:intervals}

\label{w09:sec:final-4}

\chapterlead{An analytic remainder estimate controls the error of a mathematical
approximation. A numerical enclosure must also control the arithmetic used
to evaluate it. This section joins directed arithmetic to explicit
remainder bounds, yielding an interval for an exactly supplied positive
spectrum under the stated arithmetic trust assumptions.}

The notation follows the analytic development: $\kappa$ is the cumulant generating function, $b$ the support endpoint, $N$ the retained mode count, and $J_k$ the payoff coefficient. The implementation-name correspondence is given in Appendix~\ref{w09:app:reproduction}.

\section{Interval target}

For a positive central quadratic form
\[
Q=\sum_{j=1}^{r}\lambda_jZ_j^2,
\qquad
\lambda_j>0,
\]
the output is not merely a point estimate.  It is
\[
\boxed{
\log_{10}P(Q\ge q)\in[d_-,d_+].
}
\]
Hence the corresponding multiplicative uncertainty satisfies
\[
\boxed{
\frac{p_+}{p_-}\le 10^{d_+-d_-}.
}
\]

The finite transform and exponential prefactor are evaluated by
directed-rounding interval arithmetic.  The resulting interval is enlarged by
two independently proved analytic remainders: a support/periodization alias
bound and an omitted-COS-mode bound.

\section{No exact saddlepoint is required}

Choose any
\[
0<\theta<\frac{1}{2\lambda_{\max}}.
\]
Exponential tilting gives
\[
P(Q\ge q)
=
e^{\kappa(\theta)-\theta q}
S_\theta(q),
\]
where
\[
S_\theta(q)
=
E_\theta\!\left[
e^{-\theta(Q-q)}
1_{\{Q\ge q\}}
\right].
\]

The interval proof does not require \(\theta\) to be the exact saddlepoint.
A high-precision saddlepoint is used only as an efficient design choice.
Once serialized as an exact decimal input, it is simply a valid tilt inside
the MGF domain.

The same is true of the support endpoint \(b\) and the auxiliary Chernoff
parameter \(\eta\).  Correctness requires only
\[
b>q\ge0,\qquad b>0,
\qquad
\theta<\eta<\frac{1}{2\lambda_{\max}}.
\]

\section{Rigorous support and alias control}

Under the tilted measure,
\[
P_\theta(Q>b)
\le
\exp\left\{
\kappa(\eta)-\kappa(\theta)-(\eta-\theta)b
\right\}.
\]

The full-characteristic-function cosine expansion periodizes the tilted density
on \([0,b]\).  Because the original positive quadratic form is supported on
\([0,\infty)\), the total positive-tail mass aliased back into one fundamental
interval is at most \(P_\theta(Q>b)\).

The actual payoff omitted above \(b\) is at most
\[
e^{-\theta(b-q)}P_\theta(Q>b).
\]

Therefore
\[
\boxed{
E_{\rm support}
\le
P_\theta(Q>b)
\left(
1+e^{-\theta(b-q)}
\right).
}
\]

\section{Rigorous infinite-mode control}

Define
\[
a_j=
\frac{2\lambda_j}{1-2\theta\lambda_j}.
\]
The normalized tilted characteristic function satisfies
\[
|\phi_\theta(t)|
=
\prod_{j=1}^r
\left(
1+(a_jt)^2
\right)^{-1/4}.
\]

Since
\[
1+(a_jt)^2\ge(a_jt)^2,
\]
we have
\[
|\phi_\theta(t)|
\le
C_\theta t^{-r/2},
\qquad
C_\theta=\prod_j a_j^{-1/2}.
\]

For the payoff coefficient
\[
J_k=
\int_q^b
e^{-\theta(x-q)}
\cos(k\pi x/b)\,dx,
\]
the elementary bound
\[
|J_k|\le\frac1\theta
\]
holds.

Let
\[
\nu=\frac r2>1,\qquad N\ge1.
\]
For a finite transform retaining modes \(0,\ldots,N-1\),
\[
\boxed{
E_{\rm series}
\le
\frac{2C_\theta}{b\theta}
\left(\frac{b}{\pi}\right)^\nu
\left[
N^{-\nu}
+
\frac{N^{1-\nu}}{\nu-1}
\right].
}
\]

This implemented interval backend therefore requires \(r>2\).  Lower-rank positive
forms can use a different tail bound and are not claimed by this theorem.

\section{Final enclosure theorem}

Let \(\boldsymbol S_N\) be the directed-rounding interval containing the finite
\(N\)-mode tilted COS sum, and set
\[
E=E_{\rm support}+E_{\rm series}.
\]
Then
\[
\boxed{
S_\theta(q)
\in
\boldsymbol S_N+[-E,E].
}
\]

If the lower endpoint of this interval is positive, directed rounding gives
\[
\boxed{
\log P(Q\ge q)
\in
\kappa(\theta)-\theta q
+
\log\left(
\boldsymbol S_N+[-E,E]
\right).
}
\]

All finite arithmetic in this expression is enclosed by the interval backend.

\section{Completing the running calculation}\label{w09:sec:worked-enclosure}
The factor, spectrum, and tilt of Sections~\ref{w09:sec:worked-law}--\ref{w09:sec:worked-tilt} now determine a complete positive-spectrum calculation at $q=40$. The exact diagonalization supplies the coefficients $(1,1,2,2)$. The implementation receives those coefficients as exact decimal literals, together with a serialized decimal approximation to the admissible tilt. Correctness does not require that decimal to equal the radical saddlepoint exactly.

%
With $b=512$, $N=16384$, auxiliary tilt $\eta=0.245$, and 60 interval decimal digits, the supplied backend returns a logarithmic interval. Rounding its lower endpoint downward and its upper endpoint upward gives the readable enclosure
\[
\log_{10}P(Q\ge40)\in\bigl[-4.04489575,-4.03897381\bigr].
\]
At $N=8192$, the directed ratio upper bound is approximately $0.0246131$, which fails the requested tolerance $0.02$. Doubling the retained mode count, rather than relaxing the tolerance, gives the interval above. The full serialized interval has a directed multiplicative ratio upper bound below $0.013731$. The displayed, coarser interval also meets the requested tolerance $0.02$. An independently evaluated interval for the exact expression $2e^{-10}-e^{-20}$ lies entirely inside the COS enclosure.

This same fixed enclosure does not meet tolerance $0.001$. The acceptance routine rejects that tighter request. This is an intended distinction between an accurate point estimate and an established enclosure width. The rank-four example has slower Fourier decay than the rank-eighty control developed later, so its mode count should not be interpreted as a general cost prediction.

\begin{figure}[!htbp]
\centering
\KMchaptergraphic[width=\linewidth]{figures_production/worked_enclosure_refinement.pdf}
\caption{The running example under a requested multiplicative width of $2\%$. Increasing the mode count narrows the directed interval from a failing width of approximately $2.461\%$ to a passing width of approximately $1.373\%$. Diamonds mark the independent closed-form reference. The reference-centered axis is rounded for display only.}
\label{w09:fig:worked-enclosure-refinement}
\end{figure}

The certificate in this example concerns the tail evaluation for the exact spectrum. Its connection to the matrix is the explicit algebraic diagonalization above. It does not test a black-box eigensolver. Section~\ref{w09:ch:spectrum} gives the separate post-verification theorem required for a general computed eigensystem.

\section{Independent exact interval control through \texorpdfstring{\(10^{-5000}\)}{1e-5000}}

For the control
\[
Q=0.02\chi^2_{80},
\]
the survival probability has the finite exact formula
\[
P(Q\ge q)
=
e^{-x}
\sum_{j=0}^{39}
\frac{x^j}{j!},
\qquad
x=\frac{q}{0.04}.
\]

This finite expression was evaluated independently by directed-rounding
interval arithmetic, without using K-COS.  The K-COS enclosure and this exact
control enclosure are compared at thresholds targeting
\[
p\approx10^{-100},
\qquad
10^{-1000},
\qquad
10^{-5000}.
\]

We used $N=128$ and 90 decimal digits in the interval calculations.
At the targets $10^{-100}$, $10^{-1000}$, and $10^{-5000}$, the
widths in $\log_{10}p$ were $8.93\times10^{-13}$, $7.01\times10^{-12}$,
and $3.34\times10^{-11}$, respectively. We computed widths and ratios
from the outward endpoints before rounding. In each case the K-COS
interval contained the independently computed exact-law interval.

Thus the \(10^{-5000}\) result is not merely a point estimate agreeing with a
reference.  For the exact supplied spectrum, it comes with a directed-rounding
logarithmic enclosure whose probability ratio satisfies
\[
\boxed{
\frac{p_+}{p_-}
\le
1+7.70\times10^{-11}
}
\]
The displayed upper bound is rounded upward from the directed ratio bound.

\phantomsection\label{w09:fig:interval-tail-width}

\section{Arithmetic width versus analytic width}

At the \(10^{-5000}\) control, the interval precision was swept from 40 to 120
decimal digits.  The total certified width remained essentially
\[
3.34247\times10^{-11}
\]
decades.

Over the same sweep, the arithmetic-only width contracted from approximately
\[
7.5\times10^{-37}
\]
to
\[
6.3\times10^{-117}
\]
decades.

\phantomsection\label{w09:fig:interval-arithmetic}

This separation is important.  Increasing numerical precision cannot improve
an analytic truncation theorem.  Conversely, once interval arithmetic is far
below the analytic error budget, numerical rounding is no longer the limiting
uncertainty.

\section{Guarantee boundary}

The directed enclosure has the following scope:

\begin{quote}
For an exact supplied positive decimal spectrum of rank greater than two, the
backend returns a directed-rounding logarithmic probability enclosure enlarged
by proved analytic support/alias and omitted-mode bounds.
\end{quote}

The result is conditional on correctness of the interval-arithmetic library
implementation.  The implementation uses \texttt{mpmath.iv}, whose
interval layer applies downward and upward endpoint rounding.

A completely end-to-end guarantee beginning from an arbitrary floating-point
matrix requires one more layer: either a rigorously enclosed matrix-to-spectrum
computation, or an exact/residual completion step whose linear algebra is also
performed with verified interval or ball arithmetic.

The supplied interval backend evaluates the exact spectrum directly.
Packet centers, moments, and their propagated errors are not evaluated with
directed arithmetic in this implementation. The packetized path therefore
retains its separate analytic guarantee.

%
\chapter{Accuracy-driven certification}\label{w09:ch:accuracy}
\chapterlead{A requested tolerance is an input to the problem, not an informal expectation
about its answer. The controller accepts a result only when an outward
probability interval proves the multiplicative accuracy requirement. Failure
to prove that inequality remains a failure of certification, even when a
point estimate appears accurate.}
\label{w09:sec:final-5}

The external numerical contract specifies the desired accuracy, not the
internal transform resolution.

For an exact positive spectrum and threshold \(q\), the solver accepts a
requested relative multiplicative accuracy
\[
\varepsilon_{\rm req}>0
\]
and returns a certified interval
\[
[p_-,p_+]
\]
only when
\[
\boxed{
\frac{p_+}{p_-}-1
\le
\varepsilon_{\rm req}.
}
\]

In logarithmic coordinates, if
\[
\log_{10}p\in[d_-,d_+],
\]
the acceptance rule is
\[
\boxed{
10^{d_+-d_-}-1
\le
\varepsilon_{\rm req}.
}
\]

No value of \(N\), support width, or arithmetic precision appears in the
external contract.

\begin{theorem}[Accuracy contract for the positive exact-spectrum backend]\label{w09:claim:final-5-1}
Assume an exact supplied positive decimal spectrum of rank greater than two,
a threshold \(q\ge0\) with valid interval-design parameters, and requested multiplicative tolerance
\(\varepsilon_{\rm req}>0\).  Suppose the directed-rounding interval backend
returns an enclosure
\[
\log_{10}p\in[d_-,d_+]
\]
that includes the proved support/alias and omitted-mode remainders.  If the
accuracy-driven controller returns \texttt{certified=True}, then
\[
\boxed{
P(Q\ge q)\in[10^{d_-},10^{d_+}]
}
\]
and
\[
\boxed{
\frac{10^{d_+}}{10^{d_-}}-1
\le
\varepsilon_{\rm req}.
}
\]
If the resource caps are reached before this inequality is proved, the
controller returns \texttt{certified=False} rather than promoting the interval
midpoint to a certified answer.
\end{theorem}

\begin{proof}
The directed-rounding backend encloses the finite transform and exponential
prefactor and then enlarges that enclosure by the proved support/alias and
infinite-mode error bounds.  Therefore the true tail probability lies inside
the returned interval.  The controller encloses
\(\operatorname{expm1}(\log(10)(d_+-d_-))\) by directed rounding and
sets \texttt{certified=True} only when the upper endpoint of that ratio
enclosure is no larger than the lower endpoint of the exact requested
tolerance enclosure.  High precision alone is not an enclosure proof.  The fail-closed branch follows directly from
the controller definition.
\end{proof}

\section{Adaptive refinement}

The controller adjusts three internal resources:

\begin{enumerate}
\item the COS mode count \(N\).
\item the tilted support scale \(L\), which changes \(b\) and its associated
Chernoff parameter.
\item the interval arithmetic precision.
\end{enumerate}

At each stage the full directed-rounding interval is recomputed.  If the
rounding component is material relative to the requested budget, arithmetic
precision is increased.  Otherwise the dominant analytic contribution
determines the next refinement: mode error increases \(N\), while
support/alias error increases \(L\).

A certified return occurs only after the multiplicative inequality above
has been proved. Reaching a resource limit instead terminates the calculation
with the failure status described next.

\section{Fail-closed behavior}

If the configured resource caps are exhausted before the requested accuracy
is established, the solver does not silently return its midpoint as though it
were certified.

Instead it returns
\[
\boxed{\texttt{certified = false}}
\]
together with the unresolved interval and a failure reason.

This behavior is part of the numerical definition of the solver.

\section{Accuracy ladder through \texorpdfstring{\(10^{-5000}\)}{1e-5000}}

The exact control
\[
Q=0.02\chi^2_{80}
\]
was evaluated at tail depths
\[
10^{-100},
\qquad
10^{-1000},
\qquad
10^{-5000}.
\]

For each depth the controller was asked to prove relative multiplicative
accuracies
\[
10^{-8},
\quad
10^{-10},
\quad
10^{-12},
\quad
10^{-14}.
\]
All twelve contracts were satisfied.

At the target \(10^{-5000}\), the tolerances \(10^{-12}\) and
\(10^{-14}\) both led to \(N=128\) and \(L=12\), with a reported
value of \(3.48\times10^{-15}\) for the ratio minus one.

The gap between requested and achieved accuracy is expected: refinement is
discrete, so one additional support or mode refinement can improve the
certificate by several orders of magnitude.

A further stress test requested
\[
10^{-16}
\quad\text{and}\quad
10^{-18}
\]
relative accuracy at the same \(10^{-5000}\) tail.  The solver obtained
approximately
\[
3.05\times10^{-18}
\]
and
\[
9.20\times10^{-20}
\]
respectively.

\phantomsection\label{w09:fig:accuracy-driven}

\section{Acceptance arithmetic and serialization are directed}

The acceptance condition must be evaluated as carefully as the probability
interval.

Converting a tiny log-width \(w\) using
\[
10^w-1
\]
under an insufficient point-precision context can lose the width. At approximately \(10^{-15}\)
relative scales, the ratio can round to zero.

Even when the probability interval remains valid, that conversion cannot
support a certification decision. The implementation encloses
\[
\boxed{
\operatorname{expm1}(\log(10)\,w)
}
\]
with directed interval arithmetic before deciding whether the requested
accuracy has been met.  Acceptance compares the upper endpoint of that ratio
with the lower endpoint of the requested exact tolerance, so a rounded point
estimate cannot promote an unresolved boundary case to success.

Authoritative output strings must preserve the same outer enclosure.  The
implementation converts each exact binary interval endpoint to a decimal
string with \texttt{Decimal} and explicit \texttt{ROUND\_FLOOR} for lower
endpoints or \texttt{ROUND\_CEILING} for upper endpoints.  Ordinary interval
display formatting is not used as an authoritative serialization method:
nearest-rounded decimal text can move an endpoint inward even when the
internal interval arithmetic was directed.  Matrix-to-tail propagation keeps
these endpoint strings and applies the same directed ratio test.

The correctness requirement applies not only to the tail integral but also
to the logic that labels its result certified.

\section{Input semantics at \texorpdfstring{\(p\approx10^{-16}\)}{p about 1e-16}}

At this accuracy scale, the representation of the threshold \(q\) itself is
measurable.  In the \(0.02\chi^2_{80}\) control targeted at \(10^{-16}\),
rounding the high-precision threshold to binary float64 shifts the exact tail
by approximately
\[
3.83\times10^{-15}
\]
decades.  The binary64 solver evaluated at that same rounded input
then differs from the exact tail of the rounded input by approximately
\[
5.17\times10^{-15}
\]
decades.

Accordingly, claims below the float64 input-quantization scale use exact-decimal
or interval inputs.  The rigorous accuracy contract therefore certifies the
mathematical inputs supplied to it, rather than silently identifying a rounded
binary threshold with an ideal decimal threshold.

%
\chapter{Numerical evidence and applications}\label{w09:ch:evidence}
\chapterlead{Exact-law controls test values against independent formulas. Heterogeneous
spectra test inversion across irregular coefficients. Simulated kernels test
the operator pipeline. Timing measurements characterize particular
implementations. These are distinct forms of evidence.}
The source package records the inputs and environments behind the reported
experiments. We report the regression and containment checks from that release in
Appendix~\ref{w09:app:reproduction}.

\section{Deep-tail controls}\label{w09:sec:final-3}
A directed enclosure includes rounding as well as analytic remainders. An analytic ledger evaluated in ordinary floating point does not. The labels in this section identify which conclusion a result supports. The retained timing measurements are not presented as a new hardware comparison.

The method is designed for a regime in which direct survival probabilities can
underflow long before the mathematical probability becomes numerically
unresolvable.  The engine therefore treats \(\log p\) as the primary numerical
quantity and evaluates its error bounds on that logarithmic scale.

We compare seven cases, including a scaled chi-square law,
positive spectra of large rank, a kernel with strong dependence,
heterogeneous spectra, signed forms with and without a finite
endpoint, and noncentral forms. The supplement gives the individual
errors and bounds. We distinguish the interval enclosures from the
comparisons with numerical reference values.

The analytic scaled-chi-square ladder also includes
\[
\log_{10}p=-100,-300,-1000,-5000,
\]
with respective reported absolute log-probability discrepancies
\[
2.84\times10^{-14},\quad
<10^{-15},\quad
3.41\times10^{-13},\quad
<10^{-15}
\]
in the stored benchmark output.  The corresponding analytic relative certificates
remain finite throughout, reaching only
\[
3.85\times10^{-11}
\]
at \(10^{-5000}\).

A large-scale run with \(n=2000\), \(m=50{,}000\), 49,951 retained
features, and quadratic-form rank 1997 produced
\[
\boxed{\log_{10}p=-922.0311624669905}
\]
using 79 spectral packets and \(N=128\).  Its independently evaluated
full-spectrum tilted reference agreed within the stored reporting precision, while the
reported relative certificate was
\[
5.71\times10^{-9}.
\]

The corrected strong-dependence case study independently reached
\[
\boxed{\log_{10}p=-457.9739160722001}
\]
with a finite \(5.20\times10^{-9}\) certificate.  The signed finite-endpoint
control passed its analytic ledger through \(10^{-200}\), while a rank-340 mixed-sign
multiscale spectrum passed its analytic ledger to
\[
\boxed{\log_{10}p=-81.89193686056221}.
\]
Finally, the noncentral engine matched exact noncentral-chi-square controls
from \(10^{-4}\) through \(10^{-40}\), with maximum observed discrepancy
\[
9.26\times10^{-15}
\]
decades.

\phantomsection\label{w09:fig:deep-tail-precision-envelope}

\subsection{Independent characteristic-function inversion near \texorpdfstring{\(10^{-16}\)}{1e-16}}

Closed-form controls are important, but they can hide numerical difficulties
that appear only for heterogeneous spectra.  An independent inversion test was
therefore run on four generalized chi-square laws near
\[
P(Q\ge q)\approx10^{-16}.
\]

The reference evaluates the original characteristic function directly through
the central Imhof inversion identity
\[
P(Q\ge q)
=
\frac12
+
\frac1\pi
\int_0^\infty
\frac{\sin\Theta(u)}{u\,R(u)}\,du,
\]
where, for distinct positive coefficients \(\lambda_j\) with multiplicities
\(h_j\),
\[
\Theta(u)
=
\frac12\sum_j h_j\arctan(\lambda_j u)
-
\frac12qu,
\qquad
R(u)
=
\prod_j
\left(1+\lambda_j^2u^2\right)^{h_j/4}.
\]
This route does not use exponential tilting, the COS expansion, spectral
packets, or the K-COS error controller.

The four spectra include balanced, skewed, dominant-spike, and higher-rank
cases.  Each reference integral was evaluated at two truncation limits.  The
omitted integral after the frequency cutoff \(T>0\) was bounded using
\[
\frac1\pi
\int_T^\infty\frac{du}{uR(u)}
\le
\frac{C}{\pi\nu}T^{-\nu},
\qquad
\nu=\frac12\sum_jh_j,
\qquad
C=\prod_j\lambda_j^{-h_j/2}.
\]

For the four spectra of ranks 80 and 120, the absolute differences
in $\log_{10}p$ ranged from $2.88\times10^{-15}$ to
$6.52\times10^{-15}$. The largest relative difference was
$1.50\times10^{-14}$.

The two inversion truncations agree to between approximately
\[
1.2\times10^{-21}
\quad\text{and}\quad
3.7\times10^{-17}
\]
decades across the four cases.  Thus the slow reference is numerically stable
at a scale well below the observed K-COS-versus-inversion difference.
Agreement between truncations is convergence evidence. The omitted-integral
bound alone does not enclose quadrature discretization or numerical rounding,
so this comparison is not assigned the directed-enclosure guarantee.

\phantomsection\label{w09:fig:imhof-p1e16}

This test is complementary to the exact scaled-chi-square controls.  It asks
whether the solver remains accurate when no single-gamma reduction is
available and when an algorithmically different inversion of the full
characteristic function is used as the reference.

These results have different evidentiary roles.  The scaled-chi-square,
finite-endpoint signed, Laplace signed, and noncentral cases provide analytic
controls.  The heterogeneous inversion battery, large-scale, strong-dependence, and
rank-340 mixed-sign cases test irregular spectra for which no single-gamma
closed form is available.  Together they test correctness against known distributions,
representation compression, and stability on the intended high-rank numerical
regime.  The low-rank Laplace example also records a deliberate certificate
failure boundary rather than conflating numerical agreement with certification.

\section{Signed and noncentral controls}
\paragraph{Exact finite-endpoint control.}
For
\[
Q=-0.02\,\chi^2_{80},
\]
the right tail is a lower chi-square tail with finite upper endpoint zero.  The
signed engine agrees with the exact distribution through
\[
\boxed{p=10^{-200}},
\]
with maximum observed log-probability error about $2.84\times10^{-14}$ decades
and certificates around $10^{-12}$.

\paragraph{Mixed-sign high-rank analytic-ledger control.}
A deterministic rank-340 multiscale spectrum with 180 positive and 160
negative coefficients was tested from approximately $10^{-14}$ to
\[
\boxed{p\approx10^{-81.891937}}.
\]
At the deepest point the packetized solver used 35 packets, $N=4096$, and
reported a relative certificate
\[
5.78\times10^{-9}.
\]
Its log-probability differed from the unpacketized full-spectrum signed solver
by about $1.42\times10^{-12}$ decades.  Independent exponential-tilt
importance sampling placed the discrepancy at about $1.41$ Monte Carlo
standard errors.

\paragraph{Retained low-rank limitation.}
For independent $Y_1,Y_2\sim\chi^2_2$, the quadratic form
\[
Q=0.07(Y_1-Y_2)
\]
is Laplace distributed with scale $0.14$, so for $q\ge0$,
\[
P(Q\ge q)=\frac12e^{-q/0.14}.
\]
The computed values agree with this exact law through $10^{-200}$ to roughly
$10^{-9}$ decades or better.  However, the implemented analytic COS-series
certificate rejects these low-rank mixed cases because the tilted
characteristic function decays only as $|t|^{-2}$.  The implementation reports
this as a certificate failure rather than silently accepting the numerical
value.

\phantomsection\label{w09:fig:signed-certificate-boundary}\label{w09:fig:noncentral-controls}

\section{Rare-variant kernel case study}\label{w09:sec:final-24}

The preceding sections establish operator identities and certified numerical
bounds.  This section tests the same machinery on the project's existing
rare-variant SKAT simulation layer, including explicit LD structure,
covariates, per-variant standardization, rare-variant weighting, and the
phenotype-space score statistic.

\subsection{Simulation provenance and implementation correction}

Two established genotype generators were used.

The first is a latent-Gaussian block-LD generator.  Within a genomic block,
alleles are obtained by thresholding correlated Gaussian latent variables at
variant-specific minor-allele frequencies.

The second is a copy-LD generator in which haplotype states persist along a
block with high probability and are occasionally redrawn. The simulator
must initialize its genotype accumulator to zero before adding haplotypes.
Allocating the accumulator with \verb|np.empty| and then applying
\verb|+=| would make the output depend on unspecified memory contents.
All copy-LD results reported here use explicit zero initialization. Results
from an uninitialized accumulator are excluded from the evidence record.

\subsection{Tested LD regimes}

Four deterministic scenarios were evaluated.

\begin{table}[htbp]
\centering
\caption{Synthetic rare-variant simulation scenarios.  Adjacent $r^2$ is
computed within the simulated LD blocks after variant standardization.}
\begin{tabular}{lrrrrr}
\toprule
scenario & $n$ & $m$ & rank & median adjacent $r^2$ & effective rank\\
\midrule
latent LD, moderate & 600 & 3000 & 596 & 0.0069 & 441.9\\
latent LD, strong & 600 & 3000 & 596 & 0.1140 & 240.3\\
copy LD, strong & 600 & 3000 & 596 & 0.8298 & 200.1\\
copy LD, large & 1000 & 5000 & 996 & 0.8179 & 353.0\\
\bottomrule
\end{tabular}
\end{table}

Effective rank here is the participation ratio
\[
r_{\rm eff}=\frac{(\sum_j\lambda_j)^2}{\sum_j\lambda_j^2}.
\]
It measures spectral concentration, not an integer count of nonzero directions.
The corresponding spectra therefore span a substantial range of concentration:
stronger LD reduces effective rank even when the nominal quadratic-form rank
remains close to the sample residual dimension.

\begin{figure}[htbp]
\centering
\KMchaptergraphic[width=\linewidth]{figures_production/figure_18_realistic_ld_effective_rank.pdf}
\caption{Nonzero and effective rank across four synthetic dependence scenarios. Connectors pair the two quantities for each scenario. Stronger dependence changes spectral concentration substantially even when nonzero rank is unchanged.}
\label{w09:fig:realistic-ld-rank}
\end{figure}

\subsection{Streaming directly from raw genotype blocks}

The raw genotype matrix was streamed in resident variant blocks of widths
31, 127, and 509.  Within each block the implementation performs

\[
\begin{aligned}
G_b&\longrightarrow G_b-\bar G_b
     \longrightarrow \widetilde G_b,\\
\widetilde G_b&\longrightarrow M_X\widetilde G_b
     \longrightarrow A_b=M_X\widetilde G_bW_b^{1/2}
     \longrightarrow A_bA_b^\top,
\end{aligned}
\]

where $\widetilde G_b$ denotes the centered and scaled block. The full
weighted factor is never materialized.

Across all four LD scenarios and all three resident block sizes, the largest
relative discrepancy against the fully materialized kernel was

\[
\boxed{6.61\times10^{-16}}.
\]

\phantomsection\label{w09:fig:realistic-streaming}

This test is stronger than applying the streamed identity to a precomputed
factor because the centering, variance scaling, covariate projection, and
rare-variant weights are all performed inside the block loop.

\subsection{Phenotype-space equivalence}

For each scenario, 100 Gaussian null residual draws were evaluated in three
ways. Under the standardized Gaussian null, write $e=M_Xz$ with
$z\sim N(0,I)$. Because $M_XA=A$, the statistic used here is
$Q=\frac12 z^\top Kz$, so its nonzero mixture coefficients are
$\frac12\lambda_j(K)$. The factor $\frac12$ belongs to this case-study
normalization, not to the general quadratic-form definition.

\begin{enumerate}
\item directly through the factor,
\[
Q=\frac12\|A^\top e\|_2^2.
\]
\item through the sample kernel,
\[
Q=\frac12 e^\top Ke.
\]
\item through the eigencoordinates of $K$.
\end{enumerate}

The worst relative discrepancy across all draws and all scenarios was

\[
\boxed{8.32\times10^{-16}}.
\]

Thus the simulated phenotype path, the streamed kernel, and the generalized
$\chi^2$ spectral representation agree to floating-point precision.

\subsection{Deep tails on simulated LD spectra}

For every scenario, tail queries were generated at tilt fractions
0.90, 0.97, and 0.99 of the positive singularity.  K-COS was compared with a
higher-resolution full-spectrum tilted reference.

The large corrected copy-LD case was then pushed further, to fractions
0.995, 0.997, 0.999, and 0.9995.  The deepest tested reference value was

\[
\boxed{\log_{10}p=-457.973916}.
\]

At that point the displayed K-COS and high-resolution full-spectrum values
were identical.  Across the complete realistic-LD battery, the largest
absolute discrepancy was

\[
\boxed{3.21\times10^{-12}\ \text{decades}}.
\]

\phantomsection\label{w09:fig:realistic-deep-tail}

For the corrected copy-LD spectrum with $n=1000$ and $m=5000$, the
number of modes increased from $2048$ to $16384$ as the tilt fraction
increased from $0.9950$ to $0.9995$. At the latter value, the
discrepancy was below the resolution of the stored reference.

\subsection{Interpretation and boundary}

This simulation block does not add a new algebraic theorem.  It supplies a
more demanding validation layer for the theorem chain already proved.
Specifically, it shows that the exact streaming identities and the K-COS
deep-tail machinery remain numerically stable under substantially different
rare-variant LD structures and through the complete raw-genotype preprocessing
path.

The evidence remains synthetic.  These generators do not reproduce every
population-genetic feature of a sequencing cohort, and this block is not an
external-cohort replication. It addresses the Gaussian linear-model null.
Finite-sample Bernoulli or logistic calibration remains a separate statistical
problem.

\section{Spectral-packet experiments}
These tables and figures report the retained packet-planner experiments.
Their analytic error bounds exclude floating-point roundoff. They measure a
different numerical path from the directed positive backend, and are not
reinterpreted as directed probability enclosures or new performance runs.

\subsection{Exactly solvable chi-square stress test}

To isolate the effect of exponential tilting, we first used
\[
Q=0.02\chi^2_{80},
\]
\phantomsection\label{w09:tab:chi}
whose survival probabilities can be evaluated directly. At the
target $p=10^{-14}$ with $N=64$, the relative error was $1.43$
for global COS and $3.53\times10^{-14}$ for the tilted calculation
centered at the query.

The test demonstrates the numerical motivation for tilting: evaluating a small tail directly under the shifted law is substantially more stable than reconstructing a global CDF and subtracting from one. This observation is not a novelty claim for exponential tilting itself.

\subsection{Genotype-derived spectra}

The second experiment used the existing Komorebi SKAT benchmark generator. Synthetic genotype matrices were centered and scaled, then residualized against three covariates. The kernel weights were $w_j=(1-\mathrm{MAF}_j)^{24}$, where MAF denotes minor-allele frequency. The factor used column scales $\sqrt{w_j}$. Its positive quadratic-form spectrum was
\[
\lambda=\tfrac12\operatorname{eig}(AA^{\mathsf T}).
\]
Three independent $n=400$, $m=1200$ genotype sets yielded numerical rank $397$. Four upper-tail queries per spectrum were generated by choosing saddlepoint locations at fractions $0.70,0.80,0.85,0.90$ of the transform singularity. The comparison reference used exact-spectrum tilted COS with $N=2048$ and a large support parameter $L=20$. The adaptive method was asked for a relative analytic tolerance of $10^{-8}$.

Across the twelve queries:
\begin{itemize}
\item every requested $10^{-8}$ analytic certificate passed.
\item the worst observed relative error was $6.148608\times10^{-11}$.
\item the largest returned analytic relative bound was $7.917203\times10^{-9}$.
\item the planner selected $N\in\{64,128\}$, $L\in\{10,11,12,13\}$, and 11--16 packets.
\end{itemize}

\phantomsection\label{w09:fig:coverage}
In all twelve comparisons, the observed error was smaller than the
corresponding analytic bound.

\subsection{Tolerance ladder}

\phantomsection\label{w09:tab:ladder}\label{w09:fig:ladder}
At a reference tail probability near $8.99\times10^{-15}$, we
considered tolerances $10^{-6}$, $10^{-8}$, and $10^{-10}$. The
algorithm selected 10, 15, and 24 packets, respectively. The
corresponding analytic bounds were $3.56\times10^{-7}$,
$4.87\times10^{-9}$, and $8.21\times10^{-11}$.

\subsection{Prototype runtime scaling}

\phantomsection\label{w09:tab:runtime}\label{w09:fig:runtime}
We distinguish the cost of the initial approximation, including
planning and error estimation, from that of repeated evaluation on
a fixed grid. In the recorded CPU tests, the first adaptive query
was slower than the exact tilted computation at rank 397 and faster
at rank 797. The timings depend on the spectrum and implementation.

\section{Numerical verification}\label{w09:sec:final-28}

For five partitions with 4, 32, 9, 21, and 29 blocks, the largest
reported relative errors were $3.52\times10^{-16}$ for the Gram
matrix and $6.00\times10^{-16}$ for its action.

Hierarchical refinement gave relative discrepancy $3.17\times10^{-16}$.
For $H=L^\top L$ with block-bidiagonal $L$, the smallest eigenvalue was
approximately $2.86$ and the largest norm outside the exact light cone
was zero. The QR-core singular-spectrum discrepancy was
$5.89\times10^{-16}$ in relative $\ell_2$ norm. These are finite controls,
not universal floating-point error bounds.

%
\chapter{Composition, scope, and contribution}\label{w09:ch:synthesis}
\chapterlead{The useful synthesis is not that every decomposition commutes with every
other. It is that each layer preserves a specified object or exposes a
specified error. The final calculation is justified only when those objects
and bounds agree at their interfaces. This section states the exact
composition result, locates the contribution among established methods, and
makes the remaining implementation boundaries explicit.}
\section{Method synthesis: composable decompositions}\label{w09:sec:final-29}

The solver is organized around four independent decomposition axes:
\[
\boxed{
\mathcal D
=
\mathcal D_{\rm storage}
\circ
\mathcal D_{\rm phase}
\circ
\mathcal D_{\rm rank}
\circ
\mathcal D_{\rm spectrum}.
}
\]
This display describes the pipeline schematically, not four endomorphisms
proved to commute pairwise.  The precise commutation theorem below is for
exact storage refinement and a fixed structural phase partition.  Full range
capture or residual completion preserves the nonzero spectrum exactly. A
truncated packet representation instead preserves the requested tail within
its explicit analytic error bound.

They answer different questions.  Storage decomposition controls what is
resident.  Phase decomposition controls where information can propagate.
Rank decomposition controls how many directions must be retained.  Spectral
packetization controls the cost of the final deep-tail transform.  The central
structural fact is that these representations can be changed independently
without changing the exact operator when their respective invariance
conditions are satisfied.

\subsection{Storage-phase commutation}

Fix a structural phase partition
\[
\{1,\ldots,m\}=\mathcal P_1\sqcup\cdots\sqcup\mathcal P_H
\]
and let each phase be subdivided into arbitrary storage blocks
\[
\mathcal P_h
=
J_{h1}\sqcup\cdots\sqcup J_{hB_h}.
\]
Let $S$ denote this physical storage subdivision.  The phase projectors
$P_h$ are defined by the structural phases, not by $S$.

\begin{theorem}[Storage-phase commutation theorem]\label{w09:claim:final-29-1}
Let
\[
A=M_XGW^{1/2},
\qquad H=A^\top A,
\]
and let $S$ and $S'$ be any two exact storage refinements that respect the
same structural phase partition.  Then:
\begin{enumerate}[label=(\roman*)]
\item the exact operator $H$ is identical under $S$ and $S'$.
\item every phase coupling $P_hHP_g$ is identical under $S$ and $S'$.
\item the exact phase graph and every $k$-step polyphase light cone are
identical under $S$ and $S'$.
\item any exact matrix-free Krylov method applied through streamed products
produces the same Krylov subspaces in exact arithmetic under $S$ and $S'$.
\end{enumerate}
\end{theorem}

\begin{proof}
Storage refinement changes only the order and grouping of finite sums.
By partition refinement invariance, the streamed products reconstruct the
same $A$, $A^\top$, and therefore the same $H=A^\top A$.  Since each
$P_h$ is fixed by the structural phase partition, every block
$P_hHP_g$ is unchanged.  The phase graph is defined only by these blocks, so
its path structure and light cones are unchanged.  Finally, an exact
matrix-free Krylov method depends only on repeated applications of the same
operator to the same starting block. Hence its generated subspaces are
identical.
\end{proof}

\begin{corollary}[Adaptive resident-block scheduler]\label{w09:claim:final-29-2}
An implementation may change resident block size at runtime, including
recursive splits after an allocation failure, without changing the exact
phase graph or the exact Krylov subspaces. All required storage blocks must
be processed exactly, with the operator and starting block held fixed.
\end{corollary}

This separates \emph{mathematical locality} from \emph{physical storage
granularity}.  A phase may remain fixed as an LD window or annotation class
while its physical representation is subdivided according to free GPU
memory, scalar precision, transfer granularity, or stream count.

\subsection{Frontier-to-I/O theorem}

\begin{theorem}[Exact frontier-to-I/O reduction]\label{w09:claim:final-29-3}
Suppose a validated exact phase graph of the fixed operator $H=A^\top A$
is already supplied and the initial Krylov block is supported on a phase set
$F_0$.  Keep covariate projections, weights, and structural phase metadata
fixed, and assume all factor-action blocks required for the retained phase
operator are available.  At depth $k$, let $F_k$ be the graph
$k$-neighborhood of $F_0$.  Then no storage block lying wholly in a phase
outside $F_k$ can affect the $k$-step Krylov vector.  Such a block need not be
loaded when evaluating the requested power through the restricted factor
$A_{F_k}$.  Storage blocks mixing active and inactive phases require a
separate refinement before this omission is valid.
\end{theorem}

\begin{proof}
For every phase $h\notin F_k$ and every starting phase $g\in F_0$, the
polyphase light-cone theorem gives $P_hH^kP_g=0$.  Storage-phase commutation
allows each active phase operator to be evaluated through arbitrary exact
storage blocks.  Every path of length at most $k$ beginning in $F_0$ stays in $F_k$.
Let $J_F$ be the coordinate inclusion from the retained coordinates
$F=F_k$ into the full variant space. Thus $P_F=J_FJ_F^\top$ and
$A_F=AJ_F$. The compressed operator and its ambient embedding satisfy
\[
H_F=J_F^\top HJ_F=A_F^\top A_F,
\qquad P_FHP_F=J_FH_FJ_F^\top.
\]
These identities distinguish the compressed matrix from the larger ambient
matrix. Since every path of length at most $k$ from $F_0$ stays in $F$,
\[
H^kX=J_F H_F^k J_F^\top X.
\]
This includes the zero output outside $F$. Blocks wholly outside the retained
phase set may therefore be omitted from the restricted factor evaluation.
\end{proof}

The theorem turns an algebraic support statement into an execution law:
\[
\boxed{
\text{Krylov depth}
\longrightarrow
\text{reachable phases}
\longrightarrow
\text{storage blocks that must be transferred}.
}
\]
Discovery or verification of the phase graph may itself require all inputs.
The theorem does not claim minimum total I/O, omission of mixed-phase blocks,
or correctness for an unverified approximate graph.  The scheduler is constrained
by the exact operator graph rather than solely by available memory.

\subsection{Full method stack}

The representation pipeline may therefore be written as
\[
\boxed{\begin{aligned}
A
&\longrightarrow \text{resident storage blocks}\\
&\longrightarrow \text{structural phase frontier}\\
&\longrightarrow \text{phase-local Krylov/range core}\\
&\longrightarrow \text{residual moment certificate or exact completion}\\
&\longrightarrow \text{spectrum or verified spectral enclosure}.
\end{aligned}}
\]

From that point the implementation has two numerical paths. Centered packets
lead to an analytic error ledger evaluated in floating point. Direct evaluation
of the supplied positive spectrum leads to a directed probability enclosure.
The second path does not yet certify packet construction or packet arithmetic.

Three invariances make the stack composable:
\begin{enumerate}
\item storage refinement does not change the represented operator.
\item structural phase scheduling does not depend on physical block size.
\item once the spectrum or a certified spectral enclosure is obtained, the
      tail engine is independent of the application that produced it.
\end{enumerate}

The resulting method can be aggressive during basis discovery and still return
to exactness.  Approximate phase pruning is controlled by query and operator
budgets. Unresolved range structure is measured by trace, square-trace, and
spectral-cap invariants. And when the remaining rank is small, streamed
residual completion restores the exact nonzero spectrum before the final tail
evaluation.

\subsection{Method summary}

The resolved synthesis is
\[
\boxed{\begin{aligned}
&\text{exact streamed factor actions}
+\text{ structural light cones}
+\text{ certified pruning}\\
&+\text{ phase-local rank}
+\text{ residual moment certificates}
+\text{ exact residual completion}\\
&+\text{ spectral packets}
+\text{ log-domain extreme-tail evaluation}.
\end{aligned}}
\]

The central design principle is separation of representation from semantics:
changing how an operator is stored, scheduled, compressed, or evaluated must
not silently change the mathematical quadratic form.  Each approximation
layer therefore either carries an explicit certificate or terminates in an
exact completion step.

\section{Prior work and the contribution boundary}\label{w09:sec:prior-work}
Characteristic-function methods for quadratic forms substantially predate
this engine.  Imhof's 1961 paper is a foundational historical comparator
\cite{w09:Imhof1961}.  Davies' Algorithm AS~155 treats linear combinations of
noncentral chi-square variables with signed coefficients and an optional
Gaussian term, using characteristic-function inversion and explicit
truncation/integration controls \cite{w09:Davies1980}.  Its documented difficult
low-degree cases are relevant to the retained low-rank limitations here.

The Fourier-cosine representation and the use of characteristic-function
values for cosine coefficients are due to Fang and Oosterlee
\cite{w09:FangOosterlee2008}.  Their formulation distinguishes finite-domain
coefficients from the full characteristic-function coefficients used to
approximate them.  The support/folding argument above supplies the particular
positive-law alias bound needed here. A general COS accuracy theorem is not
inherited without checking its hypotheses.

The choice of truncation range is studied by Junike and Pankrashkin
\cite{w09:JunikePankrashkin2022}, and explicit mode-count bounds under stated
regularity assumptions by Junike \cite{w09:Junike2024}. Junike and Stier develop
a damped COS framework for distributional quantities and related integrals
\cite{w09:JunikeStier2025}. These are relevant predecessors to the support,
mode, and reweighting layers. The bounds proved here are specialized to the
quadratic-form transform and must be justified under their own hypotheses.

No novelty is claimed for Gaussian spectral reduction, exponential tilting,
saddlepoint centering, Fourier-cosine inversion, Weyl bounds, QR updates, or
out-of-core multiplication themselves.  The proposed contribution is their
explicit integration with independently adjustable storage, structural,
range-residual, and query-specific centered spectral representations.  The
packet compiler in Section~\ref{w09:ch:packets} is a concrete mechanism: its
local CGF remainder is propagated to the requested tail functional and
refined jointly with support and mode errors.  The finite refinement theorem
is an existence theorem, not a complexity guarantee or proof of planner
optimality.

The source-attribution record supports the listed COS and Davies formulas
and the Imhof bibliographic entry. It is not an exhaustive priority search.
The independent Imhof-style inversion checks support accuracy on the tested
heterogeneous spectra. They do not establish a universal runtime advantage
over a mature Davies implementation.

\section{Guarantee levels and scope}\label{w09:sec:final-31}

The block identities are exact in finite dimensions. For discarded
couplings we use the finite-depth transfer bounds, and for incomplete
range capture we estimate the residual directly. A residual of small
rank may be completed exactly.

For a positive spectrum of rank greater than two, we combine directed
rounding of the finite transform with the support, aliasing, and
infinite-mode estimates. Acceptance requires a proof that
\(p_+/p_- - 1\le\varepsilon_{\rm requested}\). The noncentral
reduction includes a deterministic shift. For mixed signs and small
rank, slow Fourier decay may prevent certification. The dense
eigensystem calculation uses bounds on orthogonality and
reconstruction before propagating the spectral enclosure to the
tail probability.

Four implementation boundaries remain material:

\begin{enumerate}
\item The verified matrix-to-spectrum bridge is dense. Its streamed range-core
and residual-completion counterparts require verified linear algebra.
\item Packet construction and evaluation are not implemented with directed
rounding. Their analytic ledgers remain distinct from numerical enclosures.
\item The mixed-sign low-rank certificate is conservative. Signed and noncentral
numerical paths do not inherit the positive backend's directed guarantee.
\item Native GPU execution and hardware transfer/compute crossover measurements
are outside the supplied Python implementation and recorded benchmarks.
\end{enumerate}

These are boundaries of the implementation, not hidden assumptions in the
certified positive matrix-to-tail result at moderate dimension.

\par\Needspace{23\baselineskip}
\section{Conclusion}\label{w09:sec:final-32}

The quadratic-form problem can be separated into representation, structure,
spectral recovery, and tail evaluation.

At the representation level, factors can be streamed in blocks without
changing the operator.  At the structural level, phase graphs constrain
finite-depth propagation and allow certified scheduling.  At the spectral
level, unresolved range structure is measured rather than guessed and can be
completed exactly when its rank becomes small.  At the probability level,
exponential tilting and spectral packets make extreme tails computationally
tractable, while directed-rounding interval arithmetic and analytic remainder
bounds turn the positive exact-spectrum calculation into an explicit
probability enclosure.

The resulting numerical contract is deliberately stronger than
``approximately evaluate a small probability.''  For the rigorous positive
backend, the user supplies an accuracy requirement.  Internal resolution is
refined until that requirement is proved, or the solver returns an
uncertified interval rather than claiming success.

The deepest retained exact control reaches
\[
p\approx10^{-5000}.
\]
At that point the recorded accuracy-driven run reported relative multiplicative
uncertainty below \(10^{-18}\).  This establishes that extreme-tail depth by
itself is not the limiting numerical variable. The meaningful limit is whether
the complete error ledger can be made smaller than the requested tolerance.

The matrix-to-spectrum bridge closes that upstream correctness gap for
moderate binary64 factors by post-certifying an otherwise untrusted candidate
eigensystem.  Further numerical guarantees require scalable
representation and a directed implementation of packet arithmetic: carry the same enclosure through streamed range cores and
residual completion without forming a full dense eigenbasis, while extending
the fail-closed accuracy contract to difficult low-rank mixed-sign forms.


\par\clearpage
\expandafter\xdef\csname KMbackstate09part\endcsname{\number\value{part}}
\expandafter\xdef\csname KMbackstate09chapter\endcsname{\number\value{chapter}}
\expandafter\xdef\csname KMbackstate09section\endcsname{\number\value{section}}
\expandafter\xdef\csname KMbackstate09subsection\endcsname{\number\value{subsection}}
\expandafter\xdef\csname KMbackstate09subsubsection\endcsname{\number\value{subsubsection}}
\expandafter\xdef\csname KMbackstate09equation\endcsname{\number\value{equation}}
\expandafter\xdef\csname KMbackstate09figure\endcsname{\number\value{figure}}
\expandafter\xdef\csname KMbackstate09table\endcsname{\number\value{table}}
\expandafter\xdef\csname KMbackstate09footnote\endcsname{\number\value{footnote}}
\expandafter\xdef\csname KMbackstate09tocdepth\endcsname{\number\value{tocdepth}}
\expandafter\xdef\csname KMbackstate09secnumdepth\endcsname{\number\value{secnumdepth}}
\expandafter\xdef\csname KMbackstate09theorem\endcsname{\number\value{theorem}}
\expandafter\xdef\csname KMbackstate09example\endcsname{\number\value{example}}
\KMfinish

%% file: src/chapters10-12.tex
\KMstart{10}
\def\KMchap{10}\def\KMguide{kmpart4}\def\KMpart{IV}\def\KMrunning{Cyclicity and invariant subspaces}\def\KMbridge{Fix a vector and suppose we can apply one operator as often as we please. Which vectors can we approximate by linear combinations of the results? We seek operators for which every nonzero starting vector suffices, with the topology specified in each case.}
\def\chaptername{Chapter 10\space\textperiodcentered\space\S}
\KMarticle
\KMreset{lemma}
\KMreset{remark}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother

\setlist{leftmargin=*}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\allowdisplaybreaks[2]
\setcounter{tocdepth}{1}

\hypersetup{pdftitle={Counterexamples to the invariant subspace problem on ell(p), c0, Lp(0,1), and Lp(0,infinity): all finite exponents over both scalar fields, with weak-star endpoints},
  pdfauthor={Komorebi P.}}
\setlength{\emergencystretch}{2em}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\F}{\mathbb F}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\pair}[2]{\left\langle #1,#2\right\rangle}
\newcommand{\op}{\mathrm{op}}
\newcommand{\rn}{\mathcal R}
\newcommand{\cn}{\mathcal C}
\definecolor{diagramink}{gray}{0}
\colorlet{minusink}{KMnavy}
\colorlet{plusink}{KMrust}
\tikzset{
  diagram line/.style={draw=diagramink, line width=.6pt},
  diagram arrow/.style={diagram line, -{Latex[length=5pt]}},
  diagram box/.style={diagram line, rounded corners=2pt, fill=diagramink!4,
    align=center, inner xsep=6pt, inner ysep=6pt},
  minus box/.style={diagram box, draw=minusink, fill=minusink!10},
  plus box/.style={diagram box, draw=plusink, fill=plusink!10}
}

\title[Counterexamples to the invariant subspace problem]{Counterexamples to the invariant subspace problem on $\ell$$^p$, c$_0$, L$^p$(0,1), and L$^p$(0,$\infty$): All finite exponents over both scalar fields, with weak-star endpoints}
\author{Komorebi P.}
\date{}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother

\KMbegin

\hypertarget{work10}{}\label{work10}\pdfbookmark[1]{10. Counterexamples to the invariant subspace problem on lp, c0, Lp(0,1), and Lp(0,infinity) — All finite exponents over both scalar fields, with weak-star endpoints}{workmark10}

\hypersetup{pageanchor=true}

\maketitle
\begin{abstract}
We construct a positive real operator on \(L^1(0,1)\) whose restrictions
and complexification are compatible quasinilpotent contractions on
\(L^p(0,1)\) for every \(1\le p\le\infty\). Every nonzero vector has
a polynomial orbit dense in norm at finite exponents and dense in the
weak star topology at infinity. The operator at infinity is weak star
continuous. Weighted matrix estimates control the \(L^1\) and
\(L^\infty\) norms simultaneously. We then use signed coupled blocks to construct a compatible family
on real and complex
\(L^p(0,\infty)\), \(1\le p<\infty\), and a complete atomic recurrence
on real and complex \(\ell^p\) at finite exponents and on \(c_0\).
The atomic operators are chosen separately for each exponent and
field. Banach transposition supplies the weak star endpoint on
\(\ell^\infty\). The three constructions are presented in full,
with their finite interpolation and alternative inputs for dense powers
identified. We also explain the scope of the exact finite

Python checks.
\end{abstract}

\tableofcontents
\par\Needspace{5\baselineskip}

\section{Introduction}
For a bounded linear operator \(T\) on a Banach space \(X\), a
linear subspace \(M\) is invariant under \(T\) if \(T(M)\subseteq M\).
Enflo~\cite{w10:Enflo1987} constructed a Banach space admitting a bounded operator with no nontrivial closed invariant subspace. Read gave a counterexample on \(\ell^1\)~\cite{w10:Read1985} and later constructed quasinilpotent examples~\cite{w10:Read1997}.

Claude and Anthropic constructed a bounded operator on complex \(\ell^2\)
whose only norm closed invariant subspaces are \(\{0\}\) and the whole
space \cite[Theorem~1.1]{w11:Claude}. Our complex sequence space theorem
recovers that conclusion at \(p=2\). It gives a quasinilpotent
contraction on \(\ell^p(\mathbb N,\mathbb C)\) for every
\(1\le p<\infty\). We also obtain the real \(\ell^p\) results for
the same exponents and the real and complex \(c_0\) results using
the constructions of CoolRmal \cite{w10:lin}.
In each case the polynomial orbit of every nonzero vector is dense
in the norm, which is the supremum norm on \(c_0\). These existence
statements choose an operator for each space and scalar field.

On the unit interval we prove a simultaneous positive result.
Tradacete obtained a positive example on \(L^2(0,1)\) \cite{w10:tradacete}.
We construct one positive real operator on \(L^1(0,1)\) whose
restrictions, along with their complexifications, give
quasinilpotent contractions on \(L^p(0,1)\) for every
\(1\le p\le\infty\). Positivity means that functions nonnegative
almost everywhere have nonnegative images. The construction is
simultaneous in the sense that the actions at two exponents agree
on every function in their intersection. For \(L^p(0,\infty)\),
the common matrix construction in Section~\ref{w10:sec:halfline} gives a second
simultaneous family over both fields for \(1\le p<\infty\),
with polynomial orbits dense in the norm for every nonzero vector.

For finite \(p\), density on \(L^p(0,1)\) is also in the norm.
For \(L^\infty(0,1)\) and \(\ell^\infty(\mathbb N)\), the
operators are weak star continuous and the polynomial orbit of
every nonzero vector is dense in the weak star topology. The
tests for density are integration against \(L^1(0,1)\) and
summation against \(\ell^1(\mathbb N)\), respectively.
The invariant subspace conclusion at these two endpoints
therefore concerns subspaces closed in the weak star topology.

The proof uses the finite construction of Tradacete \cite[Section~2]{w10:tradacete},
the polynomial method of Claude and Anthropic \cite{w11:Claude}, and the
common choice of approximating matrices in Section~\ref{w10:sec:halfline}. The partitions
of the interval have cells of unequal lengths. We control the induced
\(L^1\) and \(L^\infty\) operator norms with a single matrix estimate so
that every step works for all \(p\). We begin the density proof by
approximating both functions in the \(L^1\) norm. We then use
their \(L^p\) and \(L^q\) norms, where \(p\) and \(q\) are conjugate
exponents, to bound the error in passing to the limit.

For a polynomial \(P(z)=\sum_{j=0}^k a_jz^j\), write
\(P(T)=\sum_{j=0}^k a_jT^j\), with \(T^0=I\). The polynomial orbit
of \(f\) is the set of all \(P(T)f\). We write \(\F\) for the
scalar field \(\mathbb R\) or \(\mathbb C\).

\begin{theorem}\label{w10:thm:main}
There is a positive real linear operator on \(L^1((0,1),\mathbb R)\)
whose restrictions and whose complexification give contractions
\(T_p\) on \(L^p((0,1),\F)\) for all \(1\le p\le\infty\).
Each \(T_p\) has spectral radius zero. At finite \(p\), the polynomial
orbit of every nonzero \(f\) is dense in the \(L^p\) norm.
The operator \(T_\infty\) is continuous for
\(\sigma(L^\infty,L^1)\), and the polynomial orbit of every nonzero
\(f\) is dense in that topology.
\end{theorem}

We use the bilinear pairing
\[
 \pair{f}{g}=\int_0^1 f(s)g(s)\,ds
\]
over both fields. For complex scalars, this amounts to replacing the
second argument of the sesquilinear pairing by its complex conjugate.
The weak star topology on \(L^\infty\), denoted
\(\sigma(L^\infty,L^1)\), is the coarsest topology that makes
\(f\mapsto\pair{f}{g}\) continuous for every \(g\in L^1\).

Table~\ref{w10:tab:results} summarizes this theorem together with
Theorems~\ref{w10:thm:halfline} and~\ref{w10:thm:atomic} below. Each row covers both
scalar fields and gives a quasinilpotent contraction. The density
claims apply to every nonzero vector. The existence statements
in the table have several proof routes. We compare them in Section~\ref{w10:sec:verification}.

\begin{table}[!htbp]
\centering
\small
\begin{tabularx}{0.94\linewidth}{@{}l>{\raggedright\arraybackslash}X@{}}
\toprule
Space & Conclusion \\
\midrule
\(\ell^p(\mathbb N)\), finite \(p\) & Orbits dense in the norm. The construction is for a fixed \(p\) and field. \\
\(c_0(\mathbb N)\) & Orbits dense in the supremum norm. \\
\(\ell^\infty(\mathbb N)\) & Continuity and density for the weak star topology of the \(\ell^1\) pairing. \\
\(L^p(0,1)\), \(1\le p\le\infty\) & Positive and simultaneous across all \(p\). Norm density at finite \(p\), with weak star continuity and density at infinity. \\
\(L^p(0,\infty)\), finite \(p\) & Simultaneous across finite exponents, with norm density. \\
\bottomrule
\end{tabularx}
\caption{Existence and density on the spaces considered. The finite
 exponent range is \(1\le p<\infty\).}
\label{w10:tab:results}
\end{table}

\subsection{Polynomial orbits and the topology at infinity}
The polynomial orbit \(\{P(T)x:P\in\F[z]\}\) is a linear subspace.
It is invariant because \(TP(T)x=Q(T)x\) for \(Q(z)=zP(z)\).
Its closure is invariant in any topology for which \(T\) is
continuous. Conversely, a closed invariant subspace containing \(x\)
contains the polynomial orbit and its closure. Hence every nonzero
vector has a dense polynomial orbit precisely when the only closed
invariant subspaces are \(\{0\}\) and the entire space.

To test density, fix \(x\ne0\). A proper closed linear subspace is
annihilated by some nonzero continuous linear functional. It therefore
suffices, for each such functional, to find one polynomial \(P\)
on which the functional does not vanish when applied to \(P(T)x\).
On the unit interval and for finite \(p\), every continuous linear
functional on \(L^p\) is given by pairing with a function \(g\in L^q\).
Here \(1/p+1/q=1\), with \(1/\infty=0\).
At \(p=\infty\), the continuous linear functionals for
\(\sigma(L^\infty,L^1)\) are exactly the pairings with \(g\in L^1\).
Thus at every exponent we need to find \(P\) such that
\(\pair{P(T)x}{g}\ne0\) for a given nonzero pair \(x,g\).

\subsection{Organization and local notation}
Sections~\ref{w10:sec:positive-finite} through~\ref{w10:sec:pair} prove the positive
interval theorem. Section~\ref{w10:sec:halfline} gives the complete signed
half-line construction. Section~\ref{w10:sec:sequence} gives the atomic
recurrence, and Section~\ref{w10:sec:transfer} supplies the alternative
realification argument and the weak star transfer. The correspondence
between the two methods appears in Section~\ref{w10:sec:verification}.

The stage parameters and matrix symbols are local to each construction.
In particular, the weighted unit ball
\(\mathcal I_{\F}(t,w)\) of Section~\ref{w10:sec:positive-finite}, the
unit ball at a fixed \(p\), denoted \(\mathcal I_1(t)\), in
Section~\ref{w10:sec:halfline-finite}, and the full order-two ideal
\(I_2(A)=A^2\F[A]\) of Section~\ref{w10:sec:atomic-finite} have different
norm conventions. Each is defined where it is used. Matrices act on
column vectors, and operator norms are induced by the stated vector
norms. The three constructions also use different realizations of
finite matrices on their limiting spaces. These realizations are
specified separately.

\section{The weighted finite successor}\label{w10:sec:positive-finite}
For a vector of positive cell lengths \(w=(w_i)\), let
\(\norm{v}_{p,w}=(\sum_i w_i|v_i|^p)^{1/p}\) for finite \(p\), and
\(\norm{v}_{\infty,w}=\max_i|v_i|\). Write
\[
 \rn(A)=\max_i\sum_j |A_{ij}|,\qquad
 \cn_w(A)=\max_j w_j^{-1}\sum_i w_i|A_{ij}|,\qquad
 \norm{A}_{*,w}=\max\{\rn(A),\cn_w(A)\}.
\]
The row sum \(\rn(A)\) is the operator norm for the supremum norm,
and \(\cn_w(A)\) is the operator norm for \(\norm{\cdot}_{1,w}\).
The quotient \(w_i/w_j\) in the latter converts mass on the input
coordinate \(j\) to mass on the output coordinate \(i\).
For \(1<p<\infty\), applying the weighted Hölder inequality to each
row and then summing gives
\[
 \sum_i w_i |(Av)_i|^p
 \le \rn(A)^{p-1}\sum_{i,j} w_i|A_{ij}|\,|v_j|^p
 \le \rn(A)^{p-1}\cn_w(A)\norm{v}_{p,w}^p.
\]
This proves \(\norm{A}_{p,w\to p,w}\le\norm{A}_{*,w}\) for all
\(1\le p\le\infty\). The maximum of the two endpoint operator norms
is submultiplicative because each of the operator norms is.
For a nilpotent matrix \(t\), let \(\F[t]=\{P(t):P\in\F[z]\}\)
and set
\[
 \mathcal I_{\F}(t,w)=
 \{A\in t^2\F[t]:\norm{A}_{*,w}\le1\}.
\]
The factor of \(t^2\) lets us use polynomials with zero constant and
linear terms. In the proof below it also means the reach estimate
must come from the powers \(S^2,S^3,\ldots\) of the successor.

\begin{lemma}\label{w10:lem:step}
Let \(t\) be a nonnegative real \(d\times d\) matrix, \(d\ge1\), strictly
lower triangular with positive first subdiagonal, and
\(\norm{t}_{*,w}<1\). Take \(m=\max\{2,d\}\) and \(d'=d+1+md\).
Distinguish two disjoint copies of the \(d\) old indices in the
successor. Give each old index in each of those two copies weight
\(w_i/2\). Fix arbitrary positive weights for the remaining indices.
Denote the new weights by \(w'\). For matrices on the old indices,
let \(D(A_-,A_+)\) act by these two blocks and by zero on the remaining
coordinates. Denote the indices of the two copies by \(J_-\) and \(J_+\).

For any \(\delta,\gamma>0\), there is a real nonnegative matrix \(S\)
on the successor indices, strictly lower triangular with positive
first subdiagonal in an ordering specified below, such that
\[
 \norm{S-D(t,t)}_{*,w'}\le\delta,\qquad \norm{S}_{*,w'}<1 .
\]
For either \(\F\) and every pair \(A_-,A_+\in\mathcal I_\F(t,w)\),
there is a polynomial action \(G\in\mathcal I_\F(S,w')\) with
\(\norm{G-D(A_-,A_+)}_{*,w'}\le\gamma\).
There is a \(\mu>0\) valid over both fields with the following property.
If \(\norm{v}_{1,w'},\norm{g}_{1,w'}\le2\) and
\[
 \sum_{i\in J_-}w'_i|v_i|\ge\tfrac14,\qquad
 \sum_{i\in J_+}w'_i|g_i|\ge\tfrac14 ,
\]
then some \(A\in\mathcal I_\F(S,w')\) satisfies
\(\operatorname{Re}\sum_i w'_i(Av)_i g_i\ge\mu\).
\end{lemma}

\begin{proof}
We use the ordering from \cite[Lemma~2.1 and Proposition~2.2]{w10:tradacete}.
The first \(d\) indices form the minus copy. The next index is a
single extra coordinate, called the guard. The remaining \(md\)
indices form \(m\) copies of the old set, numbered from \(0\) to \(m-1\).
Copy \(0\) is the plus copy. On these \(md\) indices, order first by
the old index and then by the copy number. Figure~\ref{w10:fig:successor}
shows the couplings for \(m=3\).

Let \(X=D(t,t)\). The half weights give
\(\norm{D(A_-,A_+)}_{*,w'}=\max\{\norm{A_-}_{*,w},\norm{A_+}_{*,w}\}\).
On the last \(m\) copies define
\[
 B_\eta(v_0,\ldots,v_{m-1})
  =(tv_0+\eta tv_{m-1},\,\eta v_0,\ldots,\eta v_{m-2}).
\]
Set \(U_\eta=t\oplus0\oplus B_\eta\), and let \(Y\) be zero on the
first block and guard, with \(t\) repeated across the last \(m\) copies.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small, every node/.style={text=diagramink}]
  \node[minus box, minimum width=2.1cm] (minus) at (0,0)
    {\textbf{Minus copy}\\\(t\) on the old block};
  \node[diagram box] at (2.38,0) {Guard\\\(0\)};
  \node[plus box, minimum width=2cm] (plus) at (4.5,0)
    {\textbf{Plus copy}\\\(v_0\), with \(t\)};
  \node[diagram box, minimum width=1.2cm] (mid) at (7.0,0) {\(v_1\)};
  \node[diagram box, minimum width=1.2cm] (last) at (9.2,0) {\(v_2\)};
  \node[font=\small\bfseries] at (6.85,1.12) {Coupled group \(B_\eta\)};
  \draw[diagram line] (3.42,.70) -- (10.0,.70);
  \draw[diagram arrow] (plus.east) -- node[above] {\(\eta I\)} (mid.west);
  \draw[diagram arrow] (mid.east) -- node[above] {\(\eta I\)} (last.west);
  \draw[diagram arrow, rounded corners=5pt]
    (last.south) -- (9.2,-1.05) -- node[below] {\(\eta t\)} (4.5,-1.05) -- (plus.south);
\end{tikzpicture}
\caption{The successor before adding \(\kappa F\), with the copies
 drawn separately for \(m=3\). Each marked copy has cell weights
 \(w_i/2\). The return arrow applies \(t\) and increases the old index.}
\label{w10:fig:successor}
\end{figure}

We can regard \(B_\eta\) as an \(m\times m\) matrix over the
commutative algebra \(\F[t]\). Expanding \(\det(zI-B_\eta)\) along
the first row gives \(z^m-tz^{m-1}-\eta^mt\).
A matrix over a commutative algebra satisfies its characteristic
polynomial, which gives the first identity below. Here \(Z\) acts by
\(t\) in each of the last \(m\) copies.
\[
 B_\eta^m=Z(B_\eta^{m-1}+\eta^m I),\qquad B_\eta^{md}=0 .
\]
For the second identity, raise both sides to power \(d\),
using \(Z^d=0\) and the fact that \(Z\) commutes with \(B_\eta\).
The factor \(B_\eta^{m-1}+\eta^m I\) is invertible for \(\eta>0\).
Its inverse is a finite geometric sum in the nilpotent
\(-\eta^{-m}B_\eta^{m-1}\), so we may take
\[
 h_\eta(z)=\eta^{-m}z^m
   \sum_{r=0}^{md-1}\bigl(-\eta^{-m}z^{m-1}\bigr)^r .
\]
This gives \(h_\eta(B_\eta)=Z\) and \(h_\eta(U_\eta)=Y\).
Here \(h_\eta(t)=0\) because \(m\ge d\).
The coefficients may be large for small \(\eta\), so we first fix
\(\eta\) and then choose the subdiagonal perturbation \(\kappa F\).

In the stated ordering, a term \(\eta v_j\) increases the copy
number while a term involving \(t\) increases the old index.
Thus \(U_\eta\) is strictly lower triangular and nonnegative.
Let \(F\) have ones on the first subdiagonal and zeros elsewhere.
For \(0<\kappa\le\eta\), the matrix \(S=U_\eta+\kappa F\) has a
strictly positive first subdiagonal. The difference \(U_\eta-X\)
is \(\eta\) times a fixed matrix. With the weights fixed, there is
a constant \(C\), independent of \(\eta,\kappa\), such that
\(\norm{S-X}_{*,w'}\le C\eta\).
We take \(\eta\) small enough to have \(C\eta\le\delta\) and
\(\norm{X}_{*,w'}+C\eta<1\), and impose one more bound on \(\eta\)
below. After fixing \(\eta\), we choose \(\kappa>0\) by continuity
of \(h_\eta\) at \(U_\eta\) so that
\(\norm{h_\eta(S)-Y}_{*,w'}\le\eta\).

Put \(W_+=Sh_\eta(S)\) and \(W_-=S^2-W_+\). These are in \(S^2\F[S]\).
The identities \(XY=D(0,t^2)\) and \(X^2-XY=D(t^2,0)\) give
\[
 \norm{W_+-D(0,t^2)}_{*,w'}\le (1+C\norm{Y}_{*,w'})\eta,\qquad
 \norm{W_--D(t^2,0)}_{*,w'}\le (2C+1+C\norm{Y}_{*,w'})\eta.
\]
The positive subdiagonal gives \(t^{d-1}e_1\ne0\), and
\(t^d=0\) by triangularity. Thus the minimal polynomial is \(z^d\).
Each \(A\in\mathcal I_\F(t,w)\) has a unique polynomial representative
\(q_A=z^2p_A\) of degree less than \(d\), taking \(q_A=0\) for
\(A=0\). Its coefficients depend linearly on \(A\). On the compact
unit ball in this finite-dimensional space, the sum
\(\sum_k(k+1)|[z^k]p_A|\) is bounded by a constant \(K\) that
depends only on \(t,w\). We take \(K\) valid over both fields.
For \(P=p_A\), this gives
\(\norm{P(S)}_{*,w'}\le K\) and
\(\norm{P(S)-P(X)}_{*,w'}\le KC\eta\) by telescoping powers.
Put
\[
 G_0=p_{A_-}(S)W_-+p_{A_+}(S)W_+
\]
and write \(D_-=D(t^2,0)\), \(D_+=D(0,t^2)\). Since
\(p_{A_-}(X)D_-+p_{A_+}(X)D_+=D(A_-,A_+)\), we have
\[
 \norm{G_0-D(A_-,A_+)}_{*,w'}
 \le K\sum_{\varepsilon\in\{-,+\}}
       \bigl(\norm{W_\varepsilon-D_\varepsilon}_{*,w'}
             +C\eta\norm{D_\varepsilon}_{*,w'}\bigr)
 \le C'\eta
\]
for a constant \(C'\) fixed before \(\eta\). The reference
\(D(A_-,A_+)\) has norm at most one, so rescaling \(G_0\) by
\(\max(1,\norm{G_0}_{*,w'})^{-1}\) adds at most \(C'\eta\) to
the error. The remaining bound \(2C'\eta\le\gamma\) gives the
required approximation.

To prove the pairing bound, let \(r\) be the first nonzero
coordinate of \(v\). For \(2\le k\le d'-r\), the first nonzero
coordinate of \(S^kv\) is \(r+k\), with value
\(v_r\prod_{j=0}^{k-1}S_{r+j+1,r+j}\). These vectors have
distinct first nonzero coordinates and form a basis of the
coordinate subspace supported from \(r+2\) through \(d'\).
The mass on \(J_-\) gives \(r\le d\), and the plus copy starts
at or after \(d+2\). We can therefore find \(P\in S^2\F[S]\)
such that \(Pv\) equals \(\overline{g}\) on the plus copy and
zero elsewhere. This gives the positive pairing
\(\sum_{i\in J_+}w'_i|g_i|^2\). Rescale \(P\) into
\(\mathcal I_\F(S,w')\). For each admissible pair \(v,g\), the
maximum of the real pairing over this matrix ball is now
positive. It varies continuously with \(v,g\) because the
pairing is jointly continuous and the matrix ball is compact.
Its minimum on the compact set of admissible pairs is positive.
Taking the smaller of the two minima gives \(\mu\) for both fields.
\end{proof}

\paragraph{Example with \(d=3\).}
With equal old weights, let \(t e_1=a e_2\), \(t e_2=a e_3\), and
\(t e_3=0\) for \(0<a<1\). Here \(m=3\), \(d'=13\), and
\(t^2e_1=a^2e_3\). The two lifts \(W_-\) and \(W_+\) approximate
the action of \(t^2\) on the corresponding single marked copy.
For instance \(W_--W_+\) approaches \(D(t^2,-t^2)\) as the prescribed
tolerance goes to zero. The two outputs from the first coordinate
of the marked copies are then approximately \(a^2e_3\) and \(-a^2e_3\)
in their own copies. This is the independent endpoint action that
will allow different polynomials in different branches of the
refinement tree.

\section{Realization on the unit interval}\label{w10:sec:interval-realization}
Start with the one cell \([0,1/2)\) and \(t_0=0\). At stage \(n+1\)
bisect each stage \(n\) interval, placing the two halves in the minus
and plus copies. Divide the fresh interval
\([1-2^{-(n+1)},1-2^{-(n+2)})\) equally among the remaining indices
of Lemma~\ref{w10:lem:step}. This defines the weights before the small
matrix parameters are chosen. The support of stage \(n\) is
\([0,1-2^{-(n+1)})\) and its mesh is at most \(2^{-(n+1)}\).
At the first step \(d=1\) and \(m=2\), so the marked cells have
length \(1/4\) and the new guard and auxiliary cells each have
length \(1/8\), as shown in Figure~\ref{w10:fig:cells}. The order of the
coordinates in the matrix is independent of the spatial order of the
intervals.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=10.7cm,y=.9cm,font=\small,
    every node/.style={text=diagramink}]
  \node[anchor=east,font=\small\bfseries] at (-.02,1.66) {Stage 0};
  \node[anchor=east,font=\small\bfseries] at (-.02,-.01) {Stage 1};
  \draw[diagram line, dashed, draw=diagramink!55] (0,1.35) -- (0,.29);
  \draw[diagram line, dashed, draw=diagramink!55] (.5,1.35) -- (.5,.29);
  \draw[diagram line, fill=diagramink!9] (0,1.35) rectangle (.5,1.97);
  \draw[diagram line, dotted] (.5,1.35) rectangle (1,1.97);
  \node at (.25,1.66) {Old cell of length \(1/2\)};
  \node at (.75,1.66) {Outside stage support};
  \draw[diagram line, fill=minusink!14] (0,-.30) rectangle (.25,.29);
  \draw[diagram line, fill=plusink!15] (.25,-.30) rectangle (.5,.29);
  \draw[diagram line, fill=diagramink!12] (.5,-.30) rectangle (.625,.29);
  \draw[diagram line, fill=diagramink!5] (.625,-.30) rectangle (.75,.29);
  \draw[diagram line, dotted] (.75,-.30) rectangle (1,.29);
  \node at (.125,0) {Minus half};
  \node at (.375,0) {Plus half};
  \node at (.5625,0) {Guard};
  \node at (.6875,0) {Extra};
  \node at (.875,0) {Outside};
  \draw[diagram line] (.5,.47) -- (.75,.47);
  \node[above] at (.625,.47) {New interval};
  \foreach \x/\name in {0/0,.25/{\frac14},.5/{\frac12},.625/{\frac58},.75/{\frac34},1/1}
    \node[below] at (\x,-.34) {\(\name\)};
\end{tikzpicture}
\caption{First interval refinement. Splitting the old cell preserves
 its total length. Dividing the new interval supplies both extra cell
 weights before the coupling parameters are selected.}
\label{w10:fig:cells}
\end{figure}

On each cell \(I\) at stage \(n\), define \(P_nf\) to have the
constant value \(|I|^{-1}\int_I f\). Put \(P_nf=0\) off the union
of the cells. Averaging is contractive on each \(L^p\), and integration
over the cells gives \(\pair{P_n f}{g}=\pair{f}{P_n g}\).
For a continuous \(f\) on \([0,1]\), write \(\omega_f(\rho)\) for the
largest oscillation of \(f\) between points at distance at most
\(\rho\). On the cells the pointwise error is at most
\(\omega_f(2^{-(n+1)})\), and the interval left over has length
\(2^{-(n+1)}\). Thus for finite \(p\),
\[
 \norm{P_n f-f}_p
 \le \omega_f(2^{-(n+1)})+\norm{f}_\infty\,2^{-(n+1)/p}.
\]
Since continuous functions are dense in \(L^p\) for finite \(p\),
the contractivity of \(P_n\) extends this convergence to every
function in those spaces.

Write \(I_i=[a_i,a_i+w_i)\) for the cells of any fixed stage. The
ambient realization \(\widehat A\) of a matrix \(A\) at this stage
is given for \(0<u<1\) by
\[
 (\widehat A f)(a_i+w_i u)=\sum_j A_{ij}f(a_j+w_j u),
\]
with zero output off the cells. Affine maps preserve null sets.
Writing \(F_j(u)=f(a_j+w_j u)\), for finite \(p\) we obtain
\[
 \norm{\widehat A f}_p^p
 =\int_0^1\norm{A F(u)}_{p,w}^p\,du
 \le \norm{A}_{*,w}^p\int_0^1\norm{F(u)}_{p,w}^p\,du
 \le \norm{A}_{*,w}^p\norm{f}_p^p.
\]
Taking the essential supremum gives the same bound at \(p=\infty\).
At each \(u\), composing two realizations amounts to multiplying
their matrices. Averaging in \(u\) commutes with that matrix action,
so \(\widehat A\) commutes with \(P_n\). The identity matrix acts as
multiplication by the indicator of the union of the cells. For
polynomials \(q\) with \(q(0)=0\), multiplicativity therefore gives
\(q(\widehat A)=\widehat{q(A)}\).

The realization of \(D(A,A)\) at stage \(n+1\) equals the realization
of \(A\) at stage \(n\). A point with normalized coordinate \(v\)
in a minus or plus half has normalized coordinate \(v/2\) or
\((1+v)/2\) in the parent cell. The formula for \(\widehat A\) at
these parent coordinates uses exactly the same input points as the
copy of \(A\) acting on the corresponding halves. Both realizations
vanish on the fresh interval.

\subsection{Choosing the tolerances}
Let \(d_n\) be the size of \(t_n\), and let \(\mu_n>0\) be the
reach margin from Lemma~\ref{w10:lem:step} when \(t_n\) was constructed,
with \(\mu_0=1\). Let \(L_n\ge1\) bound
\(\sum_{k\ge1} k|[z^k]q_A|\) for the reduced representatives
of \(\mathcal I_\F(t_n,w^{(n)})\) over both fields. Put
\[
 \gamma_{n+1}=2^{-n-4}\min_{0\le j\le n}\mu_j .
\]
Starting from \(\delta_0=1/2\), take \(\delta_{n+1}>0\) with
\[
 \delta_{n+1}\le\tfrac12\delta_n,\qquad
 2L_n\delta_{n+1}\le\gamma_{n+1},\qquad
 2d_n\delta_{n+1}\le 2^{-(n+1)d_n}.
\]
The first bound makes the sum of all later perturbations at most
\(2\delta_{n+1}\). For contractions \(A,B\), writing \(A^k-B^k\)
as a sum of \(k\) terms each containing \(A-B\) gives, for
\(q(z)=\sum_kq_kz^k\),
\[
 \norm{q(A)-q(B)}\le\left(\sum_{k\ge1}k|q_k|\right)\norm{A-B}.
\]
The second bound consequently limits the error in polynomial evaluation
when the operator at stage \(n\) is replaced by the limit. The third
does the same for the power \(d_n\), which is zero on the operator
at stage \(n\). The data in these three bounds are fixed when we
choose \(\delta_{n+1}\).

Use Lemma~\ref{w10:lem:step} with \(\delta=\delta_{n+1}\) and
\(\gamma=\gamma_{n+1}\) to define \(t_{n+1}\). Repeating a matrix
in the two marked copies preserves its norm, so
\(\norm{t_n}_{*,w^{(n)}}\le\sum_{j=1}^n\delta_j\le1/2\).
Thus the strict norm bound in Lemma~\ref{w10:lem:step} holds at every
stage.

The identity for repeated matrices gives
\(\norm{\widehat t_{n+1}-\widehat t_n}_{p\to p}\le\delta_{n+1}\).
Consequently the operators converge in norm on each \(L^p\), with
limit \(T_p\) and \(\norm{T_p-\widehat t_n}_{p\to p}\le2\delta_{n+1}\).
Each \(\widehat t_n\) preserves nonnegative functions, and so does
the limit because the positive cone is norm closed. The finite
formulas agree across exponents. Since convergence in \(L^p(0,1)\)
implies convergence in \(L^1(0,1)\), \(T_p f=T_1 f\) for \(f\in L^p\).
All matrices are real, so their limits also agree under complexification.
Telescoping powers and using \(\widehat t_n^{d_n}=0\) gives
\[
 \norm{T_p^{d_n}}_{p\to p}\le 2d_n\delta_{n+1}
 \le 2^{-(n+1)d_n}.
\]
Over the complex field, the spectral radius formula bounds the radius
by the root of order \(d_n\) of \(\norm{T_p^{d_n}}_{p\to p}\), which
is at most \(2^{-(n+1)}\) for every \(n\). Thus the spectral radius
is zero. The same power estimate holds for the real operator.

On \(L^1\), use the affine formula with matrix
\(A^\dagger_{ji}=(w_i/w_j)A_{ij}\). Changing variables from each
cell to \(u\) gives
\[
 \int (\widehat A f)g
  =\sum_{i,j} w_i A_{ij}\int_0^1
      f(a_j+w_j u)g(a_i+w_i u)\,du
  =\int f\,\widehat{A^\dagger}g .
\]
Thus \(\widehat{A^\dagger}\) is a preadjoint of \(\widehat A\).
The preadjoints at successive stages converge in operator norm on
\(L^1\), since a bounded operator and its adjoint have equal norms,
including for the differences of successive stages.
The adjoint of their limit is \(T_\infty\). Pairing \(T_\infty f\)
with \(g\in L^1\) therefore amounts to pairing \(f\) with the image
of \(g\) under the preadjoint. This proves continuity for the weak
star topology.

\section{Density of the polynomial orbits}
\label{w10:sec:pair}
Fix \(1\le p\le\infty\), let \(q\) be its conjugate exponent, and
take nonzero \(f\in L^p\) and \(g\in L^q\).
Both functions belong to \(L^1\) on the unit interval. Scaling
them by positive constants has no effect on whether the pairing
is zero, so we take \(\norm{f}_1=\norm{g}_1=1\).
Write \(M=\norm{f}_p\norm{g}_q\) and choose \(n\ge1\) with
\[
 a=P_{n-1}f,\quad b=P_{n-1}g,\qquad
 \norm{f-a}_1,\norm{g-b}_1\le1/64,\qquad
 M\,2^{-n-3}\le1/8 .
\]
With \(n\) fixed, the lower bound \(\mu_n\) from Lemma~\ref{w10:lem:step}
is fixed as well. We will use later stages \(N\) to make the
projection errors small relative to this bound.

\subsection{Selecting descendant pairs}
Fix \(N\ge n\) and let \(v,w\) be the vectors of values of
\(P_N f,P_N g\) on the stage \(N\) cells. For each word \(s\) of length
\(k=N-n\) in the two symbols minus and plus, follow the indicated
sequence of halves from every cell at stage \(n\). The resulting
family has one descendant for each stage \(n\) cell. Let \(v_s,w_s\)
be the values of \(P_N f,P_N g\) on these descendants. Each descendant
has length \(2^{-k}\) times its ancestor length, and the \(2^k\)
families are disjoint. Since \(a,b\) are constant on each stage \(n\)
cell, their values on all the descendant families are the same.

Write \(\mathbb E_s\) for the average over these words. The factor
\(2^{-k}\) in the average converts each stage \(n\) weight to
the length of its descendant. Thus the first average below is at
most the \(L^1\) error \(\norm{P_N f-a}_1\), and the same holds
for \(g,b\). Because \(P_Na=a\) and \(P_Nb=b\), contractivity
gives the last inequalities:
\[
 \mathbb E_s\norm{v_s-a}_{1,w^{(n)}}\le\norm{P_N f-a}_1\le1/64,\qquad
 \mathbb E_s\norm{w_s-b}_{1,w^{(n)}}\le\norm{P_N g-b}_1\le1/64 .
\]
For either of these errors, the fraction of words on which it exceeds
\(1/8\) is at most \((1/64)/(1/8)=1/8\) by Markov's inequality.
Thus on at least \(3/4\) of the words both errors are at most \(1/8\).
For such a word, \(\norm{v_s}_{1,w^{(n)}}\) and
\(\norm{w_s}_{1,w^{(n)}}\) are at most \(9/8\), since
\(\norm{a}_1,\norm{b}_1\le1\). The minus halves at stage \(n\)
carry half the mass of \(a\), which was constant on each cell at stage
\(n-1\) and zero outside those cells. Similarly the plus halves carry
half the mass of \(b\). Since \(\norm{a}_1,\norm{b}_1\ge63/64\),
the corresponding masses of \(v_s\) and \(w_s\) are at least
\(\tfrac12(63/64)-1/8>1/4\). Lemma~\ref{w10:lem:step} gives an
\(A_s\in\mathcal I_\F(t_n,w^{(n)})\) with real pairing at least
\(\mu_n\). On the remaining words take \(A_s=0\).

Let \(C_N\) act by \(A_s\) in the indicated descendant coordinates
and by zero on the remaining coordinates. The descendant lengths
give the identity
\[
 \pair{C_N v}{w}_{w^{(N)}}
   =2^{-(N-n)}\sum_s\pair{A_s v_s}{w_s}_{w^{(n)}} .
\]
Here \(\pair{x}{y}_{w^{(j)}}=\sum_i w_i^{(j)}x_i y_i\).
At least \(3/4\) of the terms have real part at least \(\mu_n\),
and the others are zero, so the real part of the average is
at least \(\mu_n/2\).

\subsection{Combining the local actions}
The actions \(A_s\) can vary independently with the word \(s\).
We assemble a single polynomial by applying the splitting part of
Lemma~\ref{w10:lem:step} at every parent in the binary tree.
Figure~\ref{w10:fig:tree} shows the first two levels above the selected
operators.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small,every node/.style={text=diagramink}]
  \node[minus box,minimum width=1.55cm] (ll) at (-4.25,0) {\(A_{--}\)};
  \node[plus box,minimum width=1.55cm] (lr) at (-1.42,0) {\(A_{-+}\)};
  \node[minus box,minimum width=1.55cm] (rl) at (1.42,0) {\(A_{+-}\)};
  \node[plus box,minimum width=1.55cm] (rr) at (4.25,0) {\(A_{++}\)};
  \node[minus box,minimum width=1.55cm] (l) at (-2.83,1.4) {\(G_-\)};
  \node[plus box,minimum width=1.55cm] (r) at (2.83,1.4) {\(G_+\)};
  \node[diagram box,minimum width=1.85cm] (top) at (0,2.8) {\(A_{n+2}\)};
  \draw[diagram arrow] (ll.north) -- (l.south west);
  \draw[diagram arrow] (lr.north) -- (l.south east);
  \draw[diagram arrow] (rl.north) -- (r.south west);
  \draw[diagram arrow] (rr.north) -- (r.south east);
  \draw[diagram arrow] (l.north) -- (top.south west);
  \draw[diagram arrow] (r.north) -- (top.south east);
  \node at (0,.72) {error \(\le\gamma_{n+1}\)};
  \node at (0,1.92) {error \(\le\gamma_{n+1}+\gamma_{n+2}\)};
  \node[font=\footnotesize] at (0,-.67) {Local polynomial actions at stage \(n\)};
\end{tikzpicture}
\caption{Polynomial splitting for \(N=n+2\). The actions at the bottom
 are prescribed separately. A polynomial of the next matrix
 approximates each pair of actions on the corresponding copies.
 Taking the maximum of the two inherited errors gives the bounds
 shown at the two levels.}
\label{w10:fig:tree}
\end{figure}

To track the error, suppose the two child actions differ from the
desired actions on their descendant cells by at most \(E_j\) in the
weighted matrix norm. Putting their errors in the two marked copies
has norm at most \(E_j\) because the norm of a block diagonal matrix is the maximum
of the two norms. The new separator then adds at most
\(\gamma_{j+1}\). Starting with exact actions at the leaves, these
estimates give \(E_n=0\) and \(E_{j+1}\le E_j+\gamma_{j+1}\). Thus
we obtain \(A_N\in\mathcal I_\F(t_N,w^{(N)})\) with
\[
 \norm{A_N-C_N}_{*,w^{(N)}}\le\sum_{j=n+1}^{N}\gamma_j .
\]

\subsection{Passing the pairing to the limit}
Let \(Q_N\) be the reduced polynomial representing \(A_N\).
It has \(Q_N(0)=0\), so \(Q_N(\widehat t_N)=\widehat A_N\).
The bound on its coefficients and the bound on
\(\norm{T_p-\widehat t_N}_{p\to p}\) give
\[
 \norm{Q_N(T_p)-\widehat A_N}_{p\to p}\le2L_N\delta_{N+1}
 \le\gamma_{N+1}.
\]
The other operator error, between \(\widehat A_N\) and \(\widehat C_N\),
is at most \(\sum_{j=n+1}^N\gamma_j\) by the weighted matrix estimate.
We pair the first error against \(f,g\) and the second against
\(P_N f,P_N g\). Contractivity of \(P_N\) gives a factor of at most
\(M\) in both bounds.
For \(j>n\), the definition of \(\gamma_j\) gives
\(\gamma_j\le2^{-j-3}\mu_n\), hence
\[
 M\sum_{j>n}\gamma_j\le M2^{-n-3}\mu_n\le\mu_n/8.
\]

We still have to replace the step functions by the original
functions. Since \(\widehat A_N\) commutes with \(P_N\),
\[
 \pair{\widehat A_N P_N f}{P_N g}
 =\pair{\widehat A_N P_N f}{g}
 =\pair{\widehat A_N f}{P_N g}.
\]
The first equality uses that \(\widehat A_N P_N f\) lies in the
range of \(P_N\). The second follows by moving \(P_N\) across the
pairing. We can therefore bound the difference from
\(\pair{\widehat A_N f}{g}\) by \(\norm{f-P_N f}_p\norm{g}_q\)
for finite \(p\). At \(p=\infty\) we instead use
\(\norm{f}_\infty\norm{g-P_N g}_1\). Each bound tends to zero in its
stated case. Taking \(N\) large enough that this last error is at
most \(\mu_n/8\), the stage pairing lower bound \(\mu_n/2\)
leaves
\[
 \operatorname{Re}\pair{Q_N(T_p)f}{g}\ge\mu_n/4>0.
\]
This establishes the separation test for each \(f\ne0\).
The polynomial orbit is therefore dense in the norm for finite
\(p\) and in the weak star topology at \(p=\infty\), as required by
Theorem~\ref{w10:thm:main}.

\section{Compatible operators on the half-line}\label{w10:sec:halfline}
The matrix symbols and stage parameters in this section are independent
of those in the positive interval construction. The family constructed
here is signed. No positivity assertion is made.

\begin{theorem}[Simultaneous half-line construction]\label{w10:thm:halfline}
There is one sequence of real matrices whose limits in operator norm, on a common set of dyadic step functions, give compatible contractions \(T_p\) on \(L^p(0,\infty;\mathbb F)\) for every \(1\le p<\infty\) and \(\mathbb F=\mathbb R,\mathbb C\). Each \(T_p\) is quasinilpotent and every nonzero vector is cyclic over its scalar field. In particular, each real and complex \(L^p(0,1)\) admits such an operator, and so does every separable infinite-dimensional real Hilbert space.
\end{theorem}

Anthropic's finite construction combines cyclicity and approximate independent endpoint actions. Two changes carry it to the spaces above. Real two-slot matrices implement the conjugate pairs in the multiplier identity. In the limit proof, a single almost norming vector and a scalar convexity estimate control the dual endpoint, including for \(p=1\). See \cite{w11:Claude}.

\subsection{Real blocks and simultaneous norm bounds}\label{w10:sec:halfline-grid}

For a matrix \(A\), let \(\|A\|_*\) be the maximum of its induced \(\ell^1\) and \(\ell^\infty\) norms. It bounds every induced \(\ell^p\) norm over either field. In fact, for \(1<p<\infty\), the weighted Hölder inequality in each row and summation over rows give

\[
\|Ax\|_p^p\le \|A\|_\infty^{p-1}\|A\|_1\|x\|_p^p.
\]

Let \(t\) be a real cyclic nilpotent matrix of size \(d\), with real cyclic vector \(e\). Take \(0<\tau\le1/3\) with \(\|t\|_*+\tau\le1\). Put \(X=\operatorname{diag}(t,\ldots,t)\) on \(D\) slots. We want a real matrix \(Y\) with these properties:

\begin{itemize}
\item It commutes with \(X\), is nilpotent of order at most \(D\), and has \(\tau I\) on its first subdiagonal, with zero entries on all lower subdiagonals.
\item Its first output slot is \(-t\) applied to the first input. Its action on vectors supported in the last slot is \(t\) in that slot.
\item With \(E_-,E_+\) the first and last slot projections and \(Z=X(E_+-E_-)\), the bound \(\|Y-Z\|_*\le3\tau\) holds.

\end{itemize}
Start with \(P(z)=1-z^2\), and for each \(k=1,\ldots,d-1\) let \(a_k\) be the current coefficient of \(z^k\). If \(a_k\ne0\), choose an integer \(m\ge1\) with \(|a_k/m|\le\tau^k\) and multiply \(P(z)\) by \((1-(a_k/m)z^k)^m\). This adds \(-a_k\) to the coefficient of \(z^k\) and preserves the coefficients of lower degrees. The new multipliers are the \(k\)-th roots of the real number \(a_k/m\), each repeated \(m\) times. They have modulus at most \(\tau\) and occur with their complex conjugates. Keep the two multipliers \(-1,+1\) of \(1-z^2\) as marked endpoints. After the last cancellation the full list satisfies \(\prod_j(1-u_jz)\equiv1\pmod{z^d}\). Zero multipliers can be added to reach any larger \(D\), in particular one with \(D\ge 2d+1\).

Work first over the commutative ring \(\mathbb R[x]/(x^d)\). A singleton multiplier \(u\in\mathbb R\) contributes diagonal entry \(ux\). An interior pair \(a\pm ib\) occupies adjacent slots and contributes the two-by-two block

\[
\begin{pmatrix}
 ax&-b^2x^2/\tau\\
 \tau&ax
\end{pmatrix}.
\]

Place \(\tau\) on the first subdiagonal between successive blocks as well. The matrix is block lower triangular with singleton first and last blocks. The two-by-two determinant is \((\lambda-ax)^2+b^2x^2\). After factoring over \(\mathbb C[x]/(x^d)\), the characteristic polynomial of the whole matrix is \(\prod_j(\lambda-u_jx)\). Its coefficient at \(\lambda^{D-k}\) is \(x^k[z^k]\prod_j(1-u_jz)\). For \(1\le k<d\) the latter coefficient is zero, and for \(k\ge d\) we have \(x^k=0\). Hence the characteristic polynomial is \(\lambda^D\). The identity holds in the real ring because it embeds in the complex one. The Cayley--Hamilton theorem applies over a commutative ring by the universal matrix identity, giving the vanishing of the \(D\)-th power. Substitute \(t\) for \(x\) to obtain \(Y\). All entries are polynomials in \(t\), which proves commutation with \(X\).

In \(Y-Z\), the interior diagonal has norm at most \(\tau\|t\|_*\) and the lower shift has norm \(\tau\). The upper entries of the interior pairs form a partial shift, with norm at most \(\tau\|t^2\|_*\) since \(|b|\le\tau\). These bounds prove the required \(3\tau\) estimate. The endpoint properties follow from the endpoint blocks being singletons.

The \(dD\) vectors \(g_{ij}=X^iY^j[e]_0\), \(0\le i<d\), \(0\le j<D\), form a real basis. Their last possible nonzero slot is \(j\), where the vector equals \(\tau^j t^ie\). In this basis \(X\) increments \(i\) and \(Y\) increments \(j\), with zero at their respective last indices. Define \(R g_{d-1,j}=g_{0,j+1}\) for \(j<D-1\) and set the other entries to zero. For \(\varepsilon>0\) with \(\varepsilon\|R\|_*\le\tau\), let \(S=X+\varepsilon R\). It follows the entire basis in a single weighted chain and satisfies

\[
 S^{dD}=0,\qquad S^d=\varepsilon Y,\qquad \|S-X\|_*\le\tau.
\]

In particular \(S\) is a contraction in every \(\ell^p\) norm, including the endpoint matrix norms used to define \(\|\cdot\|_*\).

\subsection{Finite separation and independent endpoint actions}\label{w10:sec:halfline-finite}

Fix \(1\le p<\infty\) and let \(q\) be the conjugate exponent, with \(q=\infty\) when \(p=1\). Use linear functionals \(f\) in the dual. In normalized \(\ell^p\) coordinates define \(V^\pm v=2^{1/p}v_\pm\), where \(v_\pm\) is an endpoint component. Dually set \(W^\pm f=2^{1/q}f_\pm\). Write \(\mathcal I_1(t)\) for the operators \(t^2a(t)\) of norm at most one, with coefficients in \(\mathbb F\) and the operator norm for the chosen \(p\).

\textbf{Separation.} There is \(\mu>0\), independent of \(p\) and \(\mathbb F\), such that whenever \(\|v\|_p,\|f\|_q\le8\) and \(\|V^-v\|_p,\|W^+f\|_q\ge1/2\), some \(A\in\mathcal I_1(S)\) satisfies \(\operatorname{Re}f(Av)\ge\mu\).

Let \(N=dD\), \(B=d^2\), and \(Q_i=S^i[e]_0\). Output in the first slot vanishes on \(\operatorname{ran}S^B\), since the first row of \(Y\) is \((-t,0,\ldots,0)\) and \(S^B=\varepsilon^dY^d\). Similarly the last slot is contained in \(\ker S^B=\operatorname{ran}S^{N-B}\). Write \(v=\sum_i a_iQ_i\) and \(b_j=f(Q_{N-1-j})\). Choose a common \(C\ge1\) bounding all column \(\ell^1\) norms of \(Q\) and the induced \(\ell^\infty\) norm of its inverse. Then all coefficients are bounded by \(M=8C\). The first slot of \(v\) has norm at least \(1/4\) and only the first \(B\) columns of \(Q\) contribute, so \(\max_{i<B}|a_i|\ge 1/(4BC)\). The same lower bound holds for \(\max_{j<B}|b_j|\), by evaluating \(f\) on a unit vector supported in the last slot which norms \(f_+\), and expanding that vector in the last \(B\) columns.

For completeness, start with \(r_0=1/(4BC)\) and let \(r_{h+1}=r_h^2/(4NM)\). The first indices at which \(|a_i|,|b_j|\) reach these thresholds start at most \(B-1\) and move only down. One of the first \(2B-1\) transitions keeps both indices fixed. At their sum \(k\), the resulting leading product in \((a*b)_k\) has modulus at least \(r_h^2\), and the other summands total at most \(NMr_{h+1}\) in absolute value. Thus

\[
 |f(S^{N-1-k}v)|=|(a*b)_k|\ge \tfrac34 r_h^2.
\]

Here \(k\le2B-2\), so \(N-1-k\ge2\). Multiply that power of \(S\) by a sign or phase and take \(\mu=r_{2B-2}^2/2\).

\textbf{Splitting.} There is \(L(t)\ge1\), independent of \(p,\mathbb F\), such that for \(A_\pm\in\mathcal I_1(t)\) some \(G\in\mathcal I_1(S)\) is within \(32L(t)\tau\) of \(A_-\oplus0\oplus\cdots\oplus0\oplus A_+\). To see this, take the canonical representative \(A=t^2p_A(t)\) with \(\deg p_A<d-2\) when \(d>2\), and \(p_A=0\) otherwise. The map from \(A\) to its coefficients is linear on the ideal, so the weighted coefficient norm \(\sum_j(j+1)|[z^j]p_A|\) is bounded by a fixed constant times the largest absolute entry of \(A\). For \(A\) of norm at most one in any \(\ell^p\) geometry, its entries have modulus at most one. This gives \(L(t)\) uniform in \(p\) and the field.

Set \(W_\pm=(Y^2\pm SY)/2\) for this paragraph. These are in \(S^2\mathbb F[S]\) by \(S^d=\varepsilon Y\). Since \(X^2E_\pm=(Z^2\pm XZ)/2\), \(\|Y-Z\|\le3\tau\), \(\|Y\|\le2\), and \(\|S-X\|\le\tau\), we have

\[
\|W_\pm-X^2E_\pm\|\le (9\tau+4\tau)/2.
\]

The polynomial perturbation bound shows that evaluating each canonical \(p_{A_\pm}\) at \(S\) in place of \(X\) costs at most \(L(t)\tau\) (see \cite[power and polynomial defect bounds]{w10:paperii}). Hence \(G_0=\sum_\pm p_{A_\pm}(S)W_\pm\) is within \(15L(t)\tau\) of the target block diagonal, whose norm is at most one. Divide by \(1+16L(t)\tau\) to get the required \(G\).

\subsection{A single tower on a common function space}\label{w10:sec:halfline-tower}

Start with \(t_0=0\) of dimension one, \(\tau_0=1/2\), and \(\mu_0=1\). Write \(d_n\) for the size of \(t_n\) and \(L_n=L(t_n)\). Before choosing the next matrix take \(\tau_{n+1}>0\) with

\[
\tau_{n+1}\le\tfrac12\tau_n,\qquad
\gamma_{n+1}:=32L_n\tau_{n+1}\le 2^{-n-3}\min_{j\le n}\mu_j,\qquad
2d_n\tau_{n+1}\le2^{-nd_n}.
\]

The finite construction gives \(t_{n+1}=S\) and \(\mu_{n+1}\). The bound \(\|t_n\|_*\le\sum_{j\le n,\ j\ge1}\tau_j\le1/2\) supplies the contraction hypotheses at each step. All choices are common to the entire family of exponents and both fields.

Represent stage \(n\) by step functions supported on \([0,2^{-n}d_n)\) and constant on intervals of length \(2^{-n}\). To go up one level, bisect the existing cells and assign their left and right halves to the first and last slots. Append \((D_{n+1}-2)d_n\) new cells to the right for the interior slots, in any fixed order. The coordinate order for the bisected cells is inherited from stage \(n\). The union \(\mathcal D\) of these stage spaces is dense in every \(L^p(0,\infty)\) with finite \(p\). Indeed \(D_{n+1}\ge3\) makes \(2^{-n}d_n\) tend to infinity, and the mesh tends to zero, so compactly supported continuous functions are approximated in each \(L^p\) norm. Taking means on the stage cells and setting the value elsewhere to zero gives a contractive projection \(P_n\) onto the stage space. Its norm convergence \(P_nx\to x\) follows by density and contractivity.

In coordinates normalized by the \(L^p\) norm of each cell indicator, the inclusion is \(i(b)=2^{-1/p}([b]_-+[b]_+)\), where \([b]_\pm\) inserts a vector in the specified slot. A stage matrix \(A\) acts on all later stages by iterating equal block diagonal repetitions. The repetitions agree on nested stages and have the same norm as \(A\), and this extension \(\widehat A\) respects products. The actual action on step functions is independent of \(p\): changing from cell values to normalized coordinates at any fixed stage multiplies all coordinates by a common scalar. The norm estimates for the limit are

\[
\|\widehat t_{n+1}-\widehat t_n\|\le\tau_{n+1},\qquad
T_p=\lim_n\widehat t_n,\qquad
\|T_p-\widehat t_n\|\le2\tau_{n+1}.
\]

These estimates bound the summable tails in each \(L^p\) operator norm (see also \cite[Theorem~KS71]{w10:space}). Convergence in norm implies convergence in measure for the images of every step function, so the limits for different exponents agree there. For an input in two spaces, \(P_nx\) approximates it in both norms, which proves agreement on the intersection. Complex limits restrict to the real ones.

As \(\widehat t_n^{d_n}=0\), the norm estimate for the difference of two operator powers gives \(\|T_p^{d_n}\|\le 2d_n\tau_{n+1}\le2^{-nd_n}\), and submultiplicativity gives quasinilpotence. Badea \cite[Theorem~8.3]{w10:badea} and Nayak \cite[Corollary~5.6]{w10:nayak} also give this argument for complex Hilbert space.

\subsection{Separation on the limit, including the \texorpdfstring{\(L^1\)}{L1} endpoint}\label{w10:sec:halfline-limit}

Fix \(p<\infty\) and its conjugate exponent \(q\), and a unit vector \(x\) and unit linear functional \(\varphi\) on \(L^p\). Use the norms of the normalized finite coordinates in this proof. For a step down a level, \(V^\pm\) and \(W^\pm\) are the scaled primal and dual coordinate maps from Section~\ref{w10:sec:halfline-finite}. Iterated paths from level \(m\) to level \(n\) have all endpoint choices equally likely and maps \(V_s,W_s\), respectively. At each level,

\[
\mathbb E_\pm\|V^\pm v\|_p^p\le\|v\|_p^p,\qquad
\mathbb E_\pm\|W^\pm f\|_q^q\le\|f\|_q^q\quad(q<\infty),
\]

and for \(q=\infty\) each dual map is contractive. These follow by summing just the two endpoint coordinates in the relevant direct sum norm. Each primal map fixes previously embedded vectors, interpreted in the earlier stage. Also

\[
\tfrac12\big((W^-f)(b)+(W^+f)(b)\big)=f(i(b)),
\]

since \(2^{1/q}/2=2^{-1/p}\). For a prescribed terminal choice such as \(+\), expectations of nonnegative quantities over the other choices are at most twice their expectations over all paths.

Choose \(n\ge1\) so that \(a=P_{n-1}x\) is within \(1/64\) of \(x\) and a unit vector \(b\) in stage \(n-1\) satisfies \(\operatorname{Re}\varphi(b)\ge1-\eta\). Both requests follow from density. For finite \(q\), set \(c_q=2^{-q}-1+q/2>0\) and choose \(0<\eta\le c_q/(16q)\). For \(q=\infty\), choose \(0<\eta\le1/32\).

For \(m\ge n\), let \(v=P_mx\) and \(f=\varphi|_{K_m}\), with \(K_m\) the stage space. Their norms are at most one, and \(\|v-a\|\le1/64\). For paths \(s\) from \(m\) to \(n\), the following four conditions hold together on at least half the paths:

\begin{enumerate}
\item \(\|V_sv\|_p\le8\). By the moment bound the failure probability is at most \(8^{-p}\le1/8\).
\item \(\|W_sf\|_q\le8\). For finite \(q\) the failure probability is at most \(8^{-q}\le1/8\), and for \(q=\infty\) the inequality holds on every path.
\item \(\|V_n^-V_sv\|_p\ge1/2\). The mean of \(\|V_n^-V_s(v-a)\|_p^p\) is at most \(2/64^p\). The error exceeds \(1/4\) on at most \(2/16^p\le1/8\) of the paths. On the other paths the scaled first component has norm at least \(\|a\|-1/4>1/2\).
\item \(\|W_n^+W_sf\|_q\ge1/2\). Including both possible terminal choices, put \(z=\operatorname{Re}((W_n^\pm W_sf)(b))\). The mean of \(z\) equals \(\operatorname{Re}\varphi(b)\). For finite \(q\), \(\mathbb E|z|^q\le1\), and the nonnegative function \(F_q(z)=|z|^q-1-q(z-1)\) has expectation at most \(q\eta\) and is at least \(c_q\) wherever \(z\le1/2\). After conditioning on the \(+\) terminal choice, \(z<1/2\) therefore has probability at most \(2q\eta/c_q\le1/8\). For \(q=\infty\), \(|z|\le1\) and \(\mathbb E(1-z)\le\eta\), so conditioning on \(+\) gives failure probability at most \(4\eta\le1/8\). This proves the condition without an approximation of \(\varphi\) in dual norm.

\end{enumerate}
On each good path, the separation result produces \(A_s\in\mathcal I_1(t_n)\) with \(\operatorname{Re}((W_sf)(A_sV_sv))\ge\mu_n\). Use zero for the other paths. Write \(U^\pm b=2^{1/q}[b]_\pm\), so \(W^\pm f=f\circ U^\pm\). Let \(U_s\) denote the composition up the path and put \(C_m=\mathbb E_s U_s A_s V_s\). Thus \(\operatorname{Re} f(C_mv)\ge\mu_n/2\). At every level, \(\tfrac12 U^\pm B V^\pm\) acts as \(B\) in the indicated slot and zero elsewhere, because \(2^{1/p+1/q}=2\). Consequently \(C_m\) is assembled by repeatedly taking block diagonals at the endpoints. Its norm is at most one.

Apply finite splitting inductively starting from the \(A_s\). There is \(A_m\in\mathcal I_1(t_m)\) with \(\|A_m-C_m\|\le\sum_{n<j\le m}\gamma_j\). Indeed the two child errors combine by their maximum, after which the parent splitting adds at most \(\gamma_j\). Write \(h_m=z^2p_{A_m}\) for the defining polynomial, whose degree-weighted coefficient sum is at most \(2L_m\). Then

\[
\|h_m(T_p)-\widehat A_m\|\le4L_m\tau_{m+1}\le\gamma_{m+1}.
\]

Only the input needs a norm approximation. We have \(\varphi(\widehat A_mv)=f(A_mv)\) exactly since \(v\) and \(A_mv\) are in stage \(m\), and \(\|\widehat A_m\|\le1\). It follows that

\[
\operatorname{Re}\varphi(h_m(T_p)x)
\ge \mu_n/2-\sum_{j>n}\gamma_j-\|x-P_mx\|
\ge \mu_n/4-\|x-P_mx\|>0
\]

for large \(m\). Every nonzero linear functional therefore detects some point in the polynomial orbit of each nonzero vector. By the Hahn--Banach theorem, the polynomial orbit is dense. The proof uses real polynomials in the real case.

\subsection{Transport to the unit interval}\label{w10:sec:halfline-transport}
The individual statement on \(L^p(0,1)\) follows by the isometric
change of variables
\[
 (U_pf)(s)=(1+s)^{-2/p}f\bigl(s/(1+s)\bigr)
\]
from \((0,1)\) to \((0,\infty)\). The simultaneous statement in
Theorem~\ref{w10:thm:halfline} refers to the common half-line model.
The assertion for real Hilbert spaces follows from the \(p=2\) case and
a real linear isometry.

\section{Operators on atomic sequence spaces}\label{w10:sec:sequence}
We now use counting measure. The stage indices and auxiliary norms in
this section are independent of the interval and half-line schedules.
The operators are chosen separately for each exponent and scalar field.

\begin{theorem}[Sequence spaces]\label{w10:thm:atomic}
For each fixed \(1\le p<\infty\) and each field
\(\mathbb F=\mathbb R,\mathbb C\), there is a quasinilpotent contraction
on the sequence space \(\ell^p(\mathbb N;\mathbb F)\), with counting measure, for which
the polynomial orbit of every nonzero vector is dense in norm. The same
construction with supremum norms gives the result on
\(c_0(\mathbb N;\mathbb F)\). Taking the Banach adjoint of the \(p=1\)
construction gives a quasinilpotent weak star continuous contraction on
\(\ell^\infty\) with every nonzero polynomial orbit weak star dense.
\end{theorem}

The proof uses the signed finite grid of
Sections~\ref{w10:sec:halfline-grid} through~\ref{w10:sec:halfline-finite} and the
weighted method of CoolRmal with recurrent targets~\cite{w10:lin}. Its finite
interpolation input is the theorem
\path{TransitiveOperators.exists_interpolation} at the pinned revision
specified in the bibliography. We give the full atomic recurrence
with a zero reference middle and explicit power and polynomial budgets.
The weak star endpoint is proved in Section~\ref{w10:sec:dual}.

\subsection{The finite input}\label{w10:sec:atomic-finite}

Write \(I_2(A)=A^2\mathbb F[A]\) and \(F_j(S)=\operatorname{ran}S^j\).
If \(A\) is cyclic nilpotent on \(d\) coordinates, the unrotated signed
grid gives a cyclic nilpotent \(S\) on \(D\) slots of size \(d\). With
any prescribed strictly positive tolerances it can satisfy all three
conditions below.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(S\) is close to \(A\oplus0\oplus A\), where the entire middle has
  zero reference action.
\item
  There is a linear lift \(\Lambda:I_2(A)^2\to I_2(S)\) with error at
  most \(\eta(\|B_-\|+\|B_+\|)\) from \(B_-\oplus0\oplus B_+\).
\item
  Projection onto the first slot annihilates \(F_{d^2}(S)\), and the
  last slot is contained in \(F_{2d^2}(S)\).
\end{enumerate}

Here the tolerances can be prescribed in any fixed finite number of
norms obtained from the slot geometry with equivalence constants
independent of the middle dimension. To verify the assertion, first use
the signed grid against \(X=A^{\oplus D}\), with endpoint multipliers
\(-1,1\) and the remaining multipliers bounded by \(\tau\). The real
construction pairs conjugate multipliers in two-slot blocks, with upper
entry \(-b^2 A^2/\tau\) for multiplier \(a+ib\). Thus the first
subdiagonal is still \(\tau I\), the auxiliary operator \(Y\) commutes
with \(X\), and \(Y\) differs from \(Z=X(P_+-P_-)\) by \(O_A(\tau)\) in
the slot norm, independently of \(D\). Here \(P_-,P_+\) are the
projections onto the first and last slots, respectively. With the grid basis and tiny
coupling \(\xi>0\), the successor \(S_0\) satisfies \(S_0^d=\xi Y\) and
\(\|S_0-X\|\le\tau\). Because \(Y\) has first row \((-A,0,\ldots,0)\)
and acts as \(A\) on the last slot, \(S_0^{d^2}\) has zero first output
and kills the last slot. For a cyclic nilpotent of order \(dD\),
\(\ker S_0^{d^2}=F_{dD-d^2}(S_0)\). Pad by zero multipliers to ensure
\(D\ge3d\).

The polynomials \((Y^2\pm S_0Y)/2\), with \(Y=S_0^d/\xi\), approximate
\(X^2P_\pm\) to order \(O_A(\tau)\). Multiply by the canonical
representatives \(r_\pm(S_0)\) of \(B_\pm=A^2r_\pm(A)\), then add. This
is linear in \(B_-,B_+\), has order at least two, and has error bounded
by \(O_A(\tau)(\|B_-\|+\|B_+\|)\), by finite-dimensional coefficient
bounds and norm continuity of polynomial evaluation on bounded
operators. The ideal is zero if \(d\le2\). Finally choose a small
\(s>0\) and a Jordan basis rescaling \(L_s A L_s^{-1}=sA\). Conjugate by
the identity at both ends and by \(L_s\) in each middle slot. Its
condition number is independent of \(D\). This changes the middle
reference to repetitions of \(sA\), keeps the split targets and the
range flags, and increases the finite errors by at most that condition
number. Choose \(s\) first to control the movement from the zero middle,
then choose \(\tau\) to meet both error budgets.
The signed grid and endpoint actions were established in Sections~\ref{w10:sec:halfline-grid} through~\ref{w10:sec:halfline-finite}.

\textbf{Interpolation in the order-two ideal.} Suppose a compactly
supported Lipschitz field \(H\) takes values in \(F_{2h+2}(S)\) and its
closed support avoids \(F_{h+1}(S)\). Choose a linear right inverse of
\(S:F_{2h+1}(S)\to F_{2h+2}(S)\). Compose it with \(H\), apply
CoolRmal's finite interpolation theorem at \(h\), and multiply the
resulting polynomial actions by \(S\). This gives a compactly supported
Lipschitz field \(P(z)\in I_2(S)\) for which \(P(z)z-H(z)\) can have
arbitrarily small supremum norm and Lipschitz constant. If the data are
real, first extend \(H\) to the complexification by
\(H_{\mathbb C}(z)=H(\operatorname{Re}z)\psi(\|\operatorname{Im}z\|)\),
with a compactly supported scalar Lipschitz cutoff \(\psi\) equal to one
at zero. Since \(S\) is real, membership in the complex range forces the
real part into the corresponding real range. The support condition is
preserved. Restrict the resulting field to real inputs and take real
parts of its polynomial actions. Norm equivalence allows each error to
be prescribed in the required finite-dimensional norms. The finite grid
supplies this lemma with \(h=d^2-1\).
See \cite[\texttt{SeqSpace/Interpolation.lean}]{w10:lin}.

\subsection{Atomic coordinates and construction of the
fields}\label{w10:sec:atomic-fields}

Fix \(p\) and the scalar field. The notation \(p=\infty\) in the
construction denotes the \textbf{\(c_0\)} case. Begin with
\(E_0=\mathbb F\) and \(A_0=0\). At stage \(m\), write the auxiliary
norm as \(|y|_m=\|G_m y\|_p\) with \(G_m\) invertible and \(G_0=I\).
Choose positive weights \(\alpha_m<1,\omega_m\), specified below. Use
slot coordinates \((u,c,v)\) on \(E_{m+1}\), where \(u,v\in E_m\) and
\(c\) runs over the middle coordinates. The actual atomic coordinates
and the auxiliary norm are

\[
(v,\ \omega_mG_m(u-v),\ c),\qquad
|(u,c,v)|_{m+1}^p=\alpha_m|u|_m^p+(1-\alpha_m)|v|_m^p+\|c\|_p^p .
\]

At \(p=\infty\) interpret the auxiliary norm as
\(\max(|u|_m,|v|_m,\|c\|_\infty)\). The ordinary norm is the \(\ell^p\)
norm of the actual coordinates. Both norms are of the required form at
the next step. The embedding \(J_m y=(y,0,y)\) is an isometry for both
norms and adds zeros in the actual coordinates. The union of the
\(E_m\)'s is therefore dense in the desired atomic space, since
dimensions tend to infinity. The ordinary and auxiliary norms are
equivalent to the unweighted slot norm with constants determined by
\(G_m,\alpha_m,\omega_m,p\), independently of the size of \(c\). This
follows by the triangle inequality, using \(u=v+\omega_m^{-1}G_m^{-1}w\)
for the ordinary chart. A reference action
\(\operatorname{diag}(B,0,B)\) has actual blocks \(B,G_m B G_m^{-1},0\),
and its auxiliary operator norm is \(\|B\|_{Y_m}\), the norm in
\(|\cdot|_m\).

Write \(\pi_{N,m}:E_m\to E_N\) for repeated projection onto the last slot. Choose
targets \(b_N\in E_N\) so every vector with finite support and rational
coordinates (rational real and imaginary parts for \(\mathbb C\)) occurs
infinitely often in actual coordinates. This can be scheduled during
construction by visiting each entry in a fixed enumeration infinitely
often and setting the target to zero if its coordinates are not yet
available. Put

\[
\nu_{N,m}=\prod_{j=N}^{m-1}(1-\alpha_j),\quad
\mu_{N,m}=\nu_{N,m}\alpha_m,\quad
\kappa_N=1-\nu_{N,2N+1},\quad
\lambda_{N,m}=\mu_{N,m}/\kappa_N\quad(N\le m\le2N).
\]

Set \(\lambda_{N,m}=0\) for \(m>2N\). Its sum over the group is one. Fix
a scalar Lipschitz function \(\chi:[0,\infty)\to[0,1]\) that vanishes on
\([0,1/2]\) and is one on \([1,\infty)\). Write \(b_{N,m}\) for \(b_N\)
embedded in \(E_m\). For \(m\ge N\), define

\[
H_{N,m}(u,c,v)=\lambda_{N,m}\chi(|\pi_{N,m}u|_N)(0,0,b_{N,m}).
\]

Fix summable errors \(e_m>0\). We construct cyclic nilpotents \(A_m\),
and for each \(N\le m\) a compactly supported Lipschitz field
\(P_{N,m}(z)\in I_2(A_m)\). Put \(f_{N,m}(z)=P_{N,m}(z)z\) and start
each group with \(P_{N,N}=0\). For a map \(f:E_m\to E_m\), define
\(\mathcal D_m f(u,c,v)=(f(u),0,f(v))\). At each stage require the
following three inequalities, using the test ball of ordinary radius
\(m+2\).

Write \(\Delta F=F(z)-F(z')\). The first inequality holds for
\(\|z\|\le m+2\), and the second holds for all \(z,z'\):
\[
\begin{gathered}
\|f_{N,m+1}(z)-\mathcal D_m f_{N,m}(z)-H_{N,m}(z)\|\le e_m,\\[3pt]
\begin{aligned}
|\Delta f_{N,m+1}|_{m+1}&\le |\Delta(\mathcal D_m f_{N,m})|_{m+1}\\
 &\quad+|\Delta H_{N,m}|_{m+1}+e_m|z-z'|_{m+1},
\end{aligned}\\[3pt]
\sup_z\|P_{N,m+1}(z)\|_{Y_{m+1}}\le \sup_y\|P_{N,m}(y)\|_{Y_m}+e_m+M_{N,m},
\end{gathered}
\]

where \(M_{N,m}\) is finite and is zero whenever \(\lambda_{N,m}=0\). In
addition the movement of \(A_{m+1}\) from
\(\operatorname{diag}(A_m,0,A_m)\) is at most an arbitrarily prescribed
\(\delta_m>0\) in both operator norms.

To meet these conditions, use the finite lift for the \textbf{old
field}. For brevity write \(P=P_{N,m}\) and \(f=f_{N,m}\). Set

\[
Q(z)=\psi(z)\Lambda(P(u),P(v))
\]

where \(0\le\psi\le1\) is a compactly supported cutoff in the auxiliary
norm, equal to one on the test ball. The map \(\mathcal D_m f\) is
globally bounded in the auxiliary norm because \(f\) is bounded. Choose
the cutoff sufficiently slowly varying that
\(|\psi(z)-\psi(z')|\,|\mathcal D_m f(z')|_{m+1}\le (e_m/4)|z-z'|_{m+1}\).
The difference between \(Q(z)z\) and \(\psi(z)\mathcal D_m f(z)\) is the
cutoff times the splitting error evaluated at \(z\). Its supremum and
auxiliary Lipschitz bounds are \(O(\eta)\). Indeed the splitting error
is a linear map of operator pairs of norm \(O(\eta)\), \(P(u),P(v)\)
have bounded norm and Lipschitz constants, and multiplication by \(z\)
on the fixed cutoff support has a bounded Lipschitz constant. The
product extends by zero outside that support with the same order of
bound, by estimating along the line segment to the boundary. The
constants used here depend only on the old field and the two chart
norms, uniformly in the middle dimension. Thus choose \(\eta\) to make
the error on the ordinary test ball at most \(e_m/2\) and the auxiliary
Lipschitz error at most \(e_m/4\). The operator norm of \(Q\) in the
auxiliary norm is bounded by the old field's supremum plus \(e_m\),
using the auxiliary norm for the block diagonal of the exact lift and making
\(\eta\) smaller if necessary.

For the \textbf{new field}, multiply \(H_{N,m}\) by another cutoff of
the same kind. The uncut field is bounded. On the support of the product
one has \(|\pi_{N,m}u|_N\ge1/2\) when the field is nonzero, so the
support is disjoint from \(F_{d^2}(A_{m+1})\), where \(d=\dim E_m\).
The values lie in the
last slot. Apply the order-two interpolation lemma to the cutoff field.
The error of its evaluation can be made at most \(e_m/2\) on the test
ball and \(e_m/4\)-Lipschitz in the auxiliary norm. The cutoff product
contributes at most \(e_m/4\) in the difference inequality in addition
to the difference of the uncut field. The resulting polynomial field has
finite auxiliary norm bound \(M_{N,m}\) by compact support. For an
inactive step take this field to be zero. Add it to \(Q\). The order-two
condition is preserved because both actions are in \(I_2(A_{m+1})\).
There are only finitely many groups at a given stage, so all splitting
tolerances can be chosen before constructing \(A_{m+1}\). Interpolation
for the new fields is applied after this successor has been chosen. In
particular for every fixed group \(N\),
\(\sup_{m\ge N,z}\|P_{N,m}(z)\|_{Y_m}\le B_N<\infty\), because new terms
occur only on \([N,2N]\) and \(\sum e_m<\infty\).

\subsection{One limiting operator and access to its polynomial
orbits}\label{w10:sec:atomic-limit}

Let \(d_n=\dim E_n\). In the canonical order-two polynomial
representation \(B=q(A_n)\), \(\deg q<d_n\), choose a finite constant
\(C_n\ge1\) such that \(\sum_j j|q_j|\le C_n\|B\|_{Y_n}\). This exists
by cyclicity and finite dimensionality, with the zero ideal treated by
\(q=0\). Choose the movement budget stage by stage so
\(\sum_m\delta_m<1\) and, for every \(n\),

\[
\sum_{m\ge n}\delta_m\le
\min\{2^{-n-2}/C_n,\,2^{-(n+1)d_n}/d_n\}.
\]

At stage \(m\), all budgets on the right side through \(n=m\) are known.
Take \(\delta_m\) at most \(2^{-m-2}\) times the minimum of one and
those budgets. Both operator norms of \(A_m\) are at most one by
induction from the reference norm formula. In the full atomic space
define \(R_n\) by \(A_n\) on the first \(E_n\) coordinates and, on each
subsequent newly added difference and middle block at stage \(m\ge n\),
by \(G_m A_m G_m^{-1}\) and zero respectively. These are contractions
because the new groups of coordinates are disjoint. The sole block that
changes from \(R_n\) to \(R_{n+1}\) is \(E_{n+1}\), and its norm change
is at most \(\delta_n\). Hence \(R_n\to T\) in norm.

For any \(f\) with zero constant term, evaluating it on the finite
reference in slots gives \(\operatorname{diag}(f(A_m),0,f(A_m))\). In
the auxiliary operator norm this has norm \(\|f(A_m)\|_{Y_m}\). In
particular telescoping powers at \(k=d_n\) gives
\(\|A_j^k\|_{Y_j},\|A_j^k\|\le k\sum_{m=n}^{j-1}\delta_m\) for all
\(j\ge n\). The same upper bound with \(j=\infty\) applies to every head
or future difference block of \(R_j^k\) for \(j\ge n\). Passing to \(T\)
proves \(\|T^{d_n}\|\le 2^{-(n+1)d_n}\), so \(T\) is quasinilpotent.
Over \(\mathbb R\) the norm-root condition also gives radius zero for
the complexification by the equivalence of complexification norms, with
a constant independent of the power.

For fixed group \(N\), fixed \(x\), and \(j\ge N\), let \(x_j\) be the
truncation in the actual coordinates and choose the canonical \(q_j\)
representing \(P_{N,j}(x_j)\). Its coefficient bound is \(C_j B_N\).
Norm continuity of polynomial evaluation along the contraction chain
gives

\[
\|q_j(T)-q_j(R_j)\|\le B_N 2^{-j-2},\qquad
\|q_j(A_m)\|_{Y_m}\le B_N(1+2^{-j-2})\quad(m\ge j).
\]

For the second estimate, start at stage \(j\), use the exact reference
norm formula for the same polynomial at every subsequent step, and sum
its coefficient bound times \(\delta_m\). The first estimate follows
from \(\|T-R_j\|\le\sum_{m\ge j}\delta_m\). The operator \(q_j(R_j)\)
acts as \(q_j(A_j)\) on the head, with tail norm at most
\(B_N(1+2^{-j-2})\), by the second bound and \(q_j(0)=0\). Thus
\(\|q_j(T)x-f_{N,j}(x_j)\|\to0\) as \(j\to\infty\) for each fixed group
\(N\). In this comparison \(f_{N,j}(x_j)\) is embedded by the actual
coordinates. This is the comparison of polynomial orbits required by the
recurrence.

\subsection{The group estimate}\label{w10:sec:atomic-group}

Put \(L=\operatorname{Lip}(\chi)\). For input \(h\) at stage \(m\),
define \(r_{j,m}(h)\) for \(N\le j<m\) as follows. At its introduction,
\(r_{j,j+1}(u,c,v)=|\pi_{N,j}u|_N\). At later stages propagate the
reading by the auxiliary \(p\)-mean of the readings at \(u,v\) with
weights \(\alpha_m,1-\alpha_m\). For \(c_0\) use the maximum. For finite
\(p\), induction gives the disjointness estimate

\[
\sum_{j=N}^{m-1}\mu_{N,j}r_{j,m}(h)^p+\nu_{N,m}|\pi_{N,m}h|_N^p\le |h|_m^p.
\]

At the induction step apply the previous estimate to \(u,v\) and combine
with weights \(\alpha_m,1-\alpha_m\). The remaining last-slot terms
become the new reading with coefficient \(\nu_{N,m}\alpha_m\) and the
new last-slot term with coefficient \(\nu_{N,m}(1-\alpha_m)\). The
middle contributes a nonnegative summand. Hölder now gives
\(\sum_{j=N}^{m-1}\lambda_{N,j}r_{j,m}(h)\le\kappa_N^{-1/p}|h|_m\),
including \(p=1\). In the supremum case use \(r_{j,m}\le|h|_m\) and
\(\sum_j\lambda_{N,j}=1\), with the convention \(\kappa_N^{-1/p}=1\).

At introduction the new term has auxiliary difference bounded by
\(L\|b_N\|_{Y_N}\lambda_{N,j}r_{j,j+1}(z-z')\). Apply the stage
difference inequality inductively, using Minkowski to propagate each
bound through the two slots. The accumulated errors contribute at most
\((\sum_{j\ge N} e_j)|z-z'|_m\) by the auxiliary block norm. Therefore
all maps \(f_{N,m}\) of a group have auxiliary Lipschitz constant at
most

\[
C_N'=L\|b_N\|_{Y_N}\kappa_N^{-1/p}+\sum_{j\ge N} e_j .
\]

For any fixed input \(x\), write its truncation at level \(m+1\) in slot
coordinates as \((u_m,c_m,x_m)\) and put \(a_m=|x_m|_m\),
\(d_m(x)=|u_m-x_m|_m\). The sequence \((\omega_m d_m(x))_m\) is in
\(\ell^p\), or tends to zero for \(c_0\), since these are norms of the
disjoint actual difference blocks of \(x\). Assume for now \(a_N\ge1\)
and \(N\) is large enough for all truncations from \(N\) onward to lie
in the test balls. The last-slot norm implies
\(|\pi_{N,m}(u_m-x_m)|_N\le \nu_{N,m}^{-1/p}d_m(x)\) (factor one for
\(c_0\)). Hence \(\chi(|\pi_{N,m}u_m|_N)\) differs from one by at most
\(L\nu_{N,m}^{-1/p}d_m(x)\).

Telescope the ordinary recurrence from \(N\) through \(j-1\), for
\(j\ge2N+1\). The old map's head contribution is its evaluation at
\(x_m\), which telescopes. Its difference coordinate contributes
\(\omega_mG_m(f_{N,m}(u_m)-f_{N,m}(x_m))\) at step \(m\), so these
differences add in disjoint blocks. The new term has head coordinate
\(\lambda_{N,m}\chi(|\pi_{N,m}u_m|_N)b_{N,m}\) and difference coordinate
\(-\omega_m\lambda_{N,m}\chi(|\pi_{N,m}u_m|_N)G_m b_{N,m}\). Sum the
head coefficients, use disjointness of the new difference coordinates,
and add the errors to get

\[
\begin{aligned}
\|f_{N,j}(x_j)-b_N\| \le{}&\sum_{m\ge N}e_m+C_N'\|(\omega_m d_m(x))_{m\ge N}\|_p\\
&+L\|b_N\|\sum_{m=N}^{2N}\lambda_{N,m}\nu_{N,m}^{-1/p}d_m(x)\\
&+\|b_N\|_{Y_N}\|(\omega_m\lambda_{N,m})_{N\le m\le2N}\|_p .
\end{aligned}
\]

For \(c_0\) these sequence norms mean suprema. The bound is independent
of \(j\). Letting \(j\to\infty\) gives the same upper bound on the
distance from \(b_N\) to the closed polynomial orbit of \(x\), by the
orbit comparison above.

\subsection{The weights and conclusion}\label{w10:sec:atomic-weights}

\textbf{For \(1<p<\infty\)} take \(\alpha_m=(m+2)^{-1}\) and
\(\omega_m=1\). Then \(\nu_{N,m}=(N+1)/(m+1)\), \(\kappa_N=1/2\), and
\(\max_m\lambda_{N,m}\le2/(N+2)\). In particular
\(\|\lambda_{N,\cdot}\|_p\le(2/(N+2))^{1-1/p}\). The reading sum in the
distance estimate is at most \(2^{1/p}\sup_{m\ge N}d_m(x)\), which tends
to zero. To obtain eventual detection, the auxiliary norm gives
\(a_{m+1}^p\ge(1-\alpha_m)a_m^p\) and \(a_m-a_{m+1}\le\alpha_m d_m(x)\)
by the inequality for the weighted arithmetic mean. For nonzero \(x\), some
\(a_j>0\), so \(a_n\ge c(n+1)^{-1/p}\) for \(n\ge j\). If \(a_m\) tended
to zero on a subsequence, telescoping the other inequality to that
subsequence and using Hölder with conjugate exponent \(q\) would give

\[
a_n\le\sum_{m\ge n}(m+2)^{-1}d_m(x)
\le C_p (n+1)^{-1/p}\|(d_m(x))_{m\ge n}\|_p=o((n+1)^{-1/p}).
\]

This contradicts the lower bound. In particular this closes the
construction at \(p=3\) using the standard norm for counting measure.

\textbf{For \(p=1\)} take \(1-\alpha_m=\sqrt{(m+1)/(m+2)}\) and
\(\omega_m=(m+2)^{-1/2}\). Then \(\nu_{N,m}=\sqrt{(N+1)/(m+1)}\),
\(\kappa_N=1-1/\sqrt2\), and
\(\alpha_m/\omega_m=(\sqrt{m+2}+\sqrt{m+1})^{-1}\). The same recurrence
gives \(a_n\ge c(n+1)^{-1/2}\) eventually. A subsequence tending to zero
would give
\(a_n\le\sum_{m\ge n}\alpha_m d_m(x)\le(n+1)^{-1/2}\sum_{m\ge n}\omega_m d_m(x)=o((n+1)^{-1/2})\).
Also \(\|\omega\lambda_{N,\cdot}\|_1\le(N+2)^{-1/2}\) and the reading
sum is bounded by
\(\kappa_N^{-1}\sup_{m\ge N}(\alpha_m/\omega_m)\sum_{m\ge N}\omega_m d_m(x)\),
which tends to zero.

\textbf{For \(c_0\)} take the same weights as for \(1<p<\infty\). The
auxiliary norm is a maximum, so \(a_m\) is nondecreasing. The last two
errors in the group estimate tend to zero since
\(\|\lambda_{N,\cdot}\|_\infty\le2/(N+2)\) and
\(\sup_{m\ge N}d_m(x)\to0\). These are the same weight choices as in
CoolRmal's recurrence.
See \cite[\texttt{SeqSpace/Weights.lean}]{w10:lin}.

In each case rescale the nonzero input once so \(a_N\ge1\) eventually.
This leaves its polynomial orbit subspace unchanged. For each fixed
rational target of finite support \(b\), choose its arbitrarily late
occurrences \(b_N=b\). The actual and auxiliary norms of the target are
constant along those occurrences because the inclusions are isometries
for both. The constants \(C_N'\) stay bounded, the distance estimate
tends to zero, and the closed polynomial orbit contains \(b\). Such
targets are dense, so every nonzero input is cyclic. This completes the
weighted route for each fixed exponent and field. It uses the unrotated
split with independent endpoint actions, followed by the
difference-coordinate embeddings.

The constructions at finite exponents choose their operators separately
for each sequence space norm and each scalar field. The remaining
\(\ell^\infty\) assertion of Theorem~\ref{w10:thm:atomic} follows from
the transpose argument in Section~\ref{w10:sec:dual}.

\section{Realification and weak star transfer}\label{w10:sec:transfer}
The direct atomic recurrence has just supplied the finite-exponent
and \(c_0\) conclusions. We record the alternative inputs used by
their real and \(c_0\) existence proofs, and then prove the
weak star endpoint by transposition. The symbols in these reductions
are local to this section.

\subsection{Realification and the alternative \texorpdfstring{\(c_0\)}{c0} input}\label{w10:sec:realification}
CoolRmal constructs a complex operator \(U\) with spectrum \(\{1\}\)
such that \(\{U^n z:n\ge0\}\) is dense for every nonzero input
\cite{w10:lin}. We use this result for complex \(\ell^p\) and complex
\(c_0\), the space of sequences that tend to zero with the
supremum norm. Number the coordinates from zero. The map
\[
   (Jz)_{2j}=\operatorname{Re}z_j,\qquad
   (Jz)_{2j+1}=\operatorname{Im}z_j
\]
is a bounded real linear isomorphism onto the real sequence space.
Each of the real and imaginary parts has norm at most the norm
of the original sequence. In the other direction, the triangle
inequality bounds the norm of the reconstructed complex sequence
by the sum of the norms of the even and odd coordinates.
These estimates give \(\norm{J},\norm{J^{-1}}\le2\).
Set \(V=J(U-I)J^{-1}\),
\(c=(1+\norm{V})^{-1}\), and \(T=cV\), so \(\norm{T}\le1\).
For each \(n\),
\[
 (I+c^{-1}T)^n=JU^nJ^{-1},\qquad
 \norm{V^n}\le \norm{J}\norm{J^{-1}}\norm{(U-I)^n}.
\]
The first identity places the dense power orbit in the real polynomial
orbit. Since \(U-I\) has spectrum \(\{0\}\), the roots of order
\(n\) of its power norms tend to zero. The second inequality
transfers this limit to \(V\) and then to \(T\).
The map \(J\) preserves convergence to zero in both directions.
CoolRmal also gives a quasinilpotent operator on complex \(c_0\) with a
dense polynomial orbit for every nonzero vector. We multiply it by
a positive constant to make it a contraction. Such a rescaling
leaves the polynomial orbit of each vector unchanged.

\subsection{The dual of \texorpdfstring{\(\ell^1\)}{l1} and the weak star endpoint}\label{w10:sec:dual}
Every bounded sequence \(x\) gives a continuous functional on
\(\ell^1\) by the formula \(\pair{x}{y}=\sum_{j\ge0}x_jy_j\).
Its norm is \(\norm{x}_\infty\), as follows from the absolute sum
bound and testing at the coordinate unit vectors. Conversely, the
values of a functional at those vectors give a bounded sequence.
The formula then follows first on vectors of finite support and
then on all of \(\ell^1\) by continuity. We use this identification
to give \(\ell^\infty\) the topology \(\sigma(\ell^\infty,\ell^1)\).

Let \(T\) be the contraction on \(\ell^1\) for either scalar field.
Its adjoint is continuous for the weak star topology and is
quasinilpotent by \(\norm{(T^*)^n}=\norm{T^n}\). For every polynomial
\(P\),
\[
 \pair{P(T^*)x}{y}=\pair{x}{P(T)y}.
\]
If \(y\ne0\) annihilates the polynomial orbit of \(x\) under the
adjoint, then \(x\) vanishes on the polynomial orbit of \(y\)
under \(T\). This orbit is dense in the \(\ell^1\) norm, so
continuity implies \(x=0\). The separation test therefore gives
weak star density for each nonzero \(x\).

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small,every node/.style={text=diagramink}]
  \node[diagram box] (a) at (0,1.52) {\(X^*\) with weak star topology};
  \node[diagram box] (b) at (7.1,1.52) {\(X^*\) with weak star topology};
  \node[diagram box,minimum width=1cm] (c) at (0,0) {\(\F\)};
  \node[diagram box,minimum width=1cm] (d) at (7.1,0) {\(\F\)};
  \draw[diagram arrow] (a) -- node[above] {\(R^*\)} (b);
  \draw[diagram arrow] (a) -- node[left] {\(\mathrm{ev}_{Ry}\)} (c);
  \draw[diagram arrow] (b) -- node[right] {\(\mathrm{ev}_y\)} (d);
  \draw[diagram arrow] (c) -- node[below] {identity} (d);
  \node[font=\footnotesize] at (3.55,.68)
    {\(\mathrm{ev}_y(x)=\pair{x}{y}\)};
\end{tikzpicture}
\caption{For a bounded operator \(R\) on \(X\), evaluating \(R^*x\)
 at \(y\in X\) is the same as evaluating \(x\) at \(Ry\).
 As the latter evaluation is continuous in the weak star topology,
 this proves continuity of \(R^*\) in that topology.}
\label{w10:fig:weak}
\end{figure}

In Figure~\ref{w10:fig:weak}, take \(X=\ell^1\) and \(R=T\) for the
sequence space argument. For the interval, take \(X=L^1(0,1)\) and
let \(R\) be the limit of the weighted preadjoints. This gives
continuity of \(T_\infty\), and Section~\ref{w10:sec:pair} gives density.

\subsection{The topology at the bounded endpoints}\label{w10:sec:endpoint-topology}
On any nonseparable Banach space, the norm-closed linear span of the
forward iterates of a nonzero vector is separable and is a proper
nonzero norm-closed invariant subspace. Consequently, norm cyclicity
is impossible on \(L^\infty(0,1)\) and \(\ell^\infty\).
The endpoint conclusions in Theorems~\ref{w10:thm:main} and~\ref{w10:thm:atomic}
use the weak star topologies of the stated predual pairings.

\section{Dependencies of the existence arguments}\label{w10:sec:verification}
\subsection{The finite input}
Theorem~\ref{w10:thm:main} is proved in
Sections~\ref{w10:sec:positive-finite} through~\ref{w10:sec:pair}.
Theorem~\ref{w10:thm:halfline} is proved in Section~\ref{w10:sec:halfline}.
The atomic construction of Theorem~\ref{w10:thm:atomic} is proved in
Section~\ref{w10:sec:sequence}, with its weak star endpoint in
Section~\ref{w10:sec:dual}. The positive interval and signed half-line
families are simultaneous in their respective exponent ranges.
The atomic operators are chosen separately for each exponent and field.

The positive finite companion follows Tradacete~\cite{w10:tradacete}.
The signed blocks and splitting build on the polynomial method of
Claude and Anthropic~\cite{w11:Claude}. The atomic recurrence uses
CoolRmal's finite interpolation and weighted development for sequence spaces~\cite{w10:lin}. The two-slot real formulation and the dual
estimate in Section~\ref{w10:sec:halfline} supply the real construction
and the \(L^1\) endpoint. Badea's discussion of the obstruction for
scalar multipliers that are all real is in \cite[Section~9c]{w10:badea}.

The finite grid is common to both constructions. For the source hypotheses, see the \hyperlink{kmformal}{guide to the formal proofs}.

\subsection{The half-line argument}\label{w10:sec:formal-halfline}

We prove that for each \(1\le p<\infty\), over either \(\mathbb R\) or \(\mathbb C\), Lebesgue \(L^p(0,1)\) admits a contraction with spectral radius zero and no proper nonzero closed invariant subspace.

We construct the finite successors and their cyclic bases in normalized dyadic coordinates. Repetition intertwines exact inclusion, so the prescribed norm bounds control the coupled successors in the ambient operator algebra. The tolerance schedule gives both summable movements and fast estimates for powers at the nilpotence orders. The stage pairing proof uses a finite primal reweighting argument in place of the calculation with conjugate exponents in Section~\ref{w10:sec:halfline-limit}.

In that argument, let \(z_s\) denote the real dual pairing on a path, and let \(m\) be the mass of paths on which \(z_s\le1/2\). If the starting vector almost norms the functional, then \(\mathbb E z\ge1-\eta\). Reweight the primal vector by \(1-t\) on those paths and by \(1\) elsewhere. The exact primal norm identity gives \(1-\eta\le (1-mu)^{1/p}+tm/2\), where \(u=1-(1-t)^p\). Concavity bounds the first term by \(1-mu/p\). One can choose \(t>0\) with \(u/p\ge3t/4\) and then set \(\eta=t/64\). This gives \(m\le1/16\) and, after conditioning on the last slot, a bad mass of at most \(1/8\). The same argument applies at \(p=1\).

We then lift the positive pairings on at least half the paths to a uniform positive pairing at each sufficiently late stage, transfer it to the limit and apply the Hahn--Banach theorem. The change of variables to the unit interval is verified by the one-dimensional Jacobian formula and an explicit inverse for the induced \(L^p\) isometry.

We start with one sequence of real matrices. Once the dimension \(D\) of a successor is fixed, the construction can choose its seam perturbation with real \(\ell^1\) operator norm error at most \(\tau/D^2\). Each matrix entry is bounded by that norm, and the sum of their absolute values bounds the induced operator norm in every \(\ell^p\) geometry over either field. Thus the seam has error at most \(\tau\) in all the spaces. We also obtain a common coefficient budget and a common positive separation margin before choosing each subsequent tolerance.

We obtain the limit estimates from this one schedule. On dyadic cell values the operator acts by the real matrix. Joint density in two finite \(L^p\) norms and uniqueness of limits in measure prove agreement almost everywhere on their intersection. The complex limit restricts to the real limit.

\subsection{Atomic constructions and alternative inputs}
At finite exponents the signed complex recurrence

provides the weighted stage certificate. The general
certificate interfaces alone are conditional abstractions.

We take finite interpolation from~\cite{w10:lin} and apply it to the order-two ideal.

The alternative existence proofs for real spaces at finite exponents and for real \(c_0\) use
the upstream dense-power theorem and the realification of
Section~\ref{w10:sec:realification}. The complex \(c_0\) argument
uses the upstream null-sequence theorem and normalization. Thus the
direct real and \(c_0\) signed arguments in Section~\ref{w10:sec:sequence}
and the existence proofs above use different inputs.
The weak star proofs use the corresponding \(\ell^1\) operators
and their Banach transposes, as in Section~\ref{w10:sec:dual}.

\subsection{Finite checks}

\KMevidence{Certified bound}
The Python companion uses exact rational arithmetic and certified
rational enclosures for expressions involving square roots. Its eight finite
suites check weighted matrix endpoints, atomic coordinate charts,
group weights, disjoint readings, polynomial perturbation budgets,
earlier obstruction examples, signed successors at old dimensions
\(1,2,3,4\), and positive companions at old dimensions \(1,2,3\).
The signed cases include the first nonzero order-two ideal at \(d=3\).
The companion also includes eight arithmetic benchmarks. All eight
suites and all eight benchmarks passed in the recorded run. A separate
internal review successfully repeated the tests on the stable implementation.

Each computation states its finite domain. The checks do not
construct the limiting infinite operators, compute the abstract
compactness margin, or prove dense orbits by sampling. The written
arguments and the limit estimates carry the infinite-dimensional
conclusions. We use no computational premise in the
written proofs.

The records document our internal checks. They do not establish
priority or constitute external peer review.

\KMfinish
\KMstart{11}
\def\KMchap{11}\def\KMguide{kmpart4}\def\KMpart{IV}\def\KMrunning{Positive operators on symmetric spaces}\def\KMbridge{To test whether the iterates of a vector span a dense subspace, we pair them with a function and ask whether all the integrals can vanish. We keep a positive operator fixed and vary the function space to determine when this test detects norm density.}
\def\chaptername{Chapter 11\space\textperiodcentered\space\S}
\KMarticle
\KMreset{corollary}
\KMreset{example}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{theorem}
\KMreset{worked}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother

\definecolor{figink}{gray}{0}
\colorlet{figteal}{KMteal}
\colorlet{figsea}{KMaqua}
\colorlet{figamber}{KMrust}
\colorlet{figsand}{KMapricot}
\definecolor{figline}{gray}{0.5451}
\colorlet{figpale}{KMmist}
\tikzset{plate/.style={x=1pt,y=1pt,line cap=round,line join=round,
    every node/.style={inner sep=1pt,font=\small,text=figink},
    draw=figink,line width=.5pt},
  rule/.style={draw=figline,line width=.45pt},
  hint/.style={draw=figline,dash pattern=on 2pt off 2pt,line width=.5pt},
  measure/.style={{Stealth[length=3pt,width=3pt]}-{Stealth[length=3pt,width=3pt]},
    draw=figink,line width=.5pt},
  graph/.style={draw=figink,line width=1.1pt},
  marker/.style={draw=figteal,line width=1.25pt},
  panel/.style={font=\small\itshape,text=figink}}
\setlength{\intextsep}{12pt plus 2pt minus 2pt}

\newcounter{worked}
\renewcommand{\theworked}{\Alph{worked}}
\newcommand{\worked}[2]{\par\addvspace{11pt plus 2pt minus 2pt}%
  \refstepcounter{worked}\label{w11:ex:#1}%
  \pdfbookmark[3]{Example \theworked. #2}{w11:worked.#1}%
  \noindent{\color{figteal}\bfseries Worked example \theworked.}\enspace
  {\itshape #2.}\enspace\ignorespaces}
\newcommand{\stephead}[1]{\par\addvspace{7pt plus 1pt minus 1pt}\noindent
  {\color{figink}\bfseries #1.}\enspace\ignorespaces}
\tikzset{dir/.style={-{Stealth[length=4pt,width=3.6pt]},line width=.9pt,draw=figteal},
 rev/.style={-{Stealth[length=4pt,width=3.6pt]},line width=.9pt,draw=figamber}}
\raggedbottom

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\E}{\mathcal E}
\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\newcommand{\N}[1]{\lVert #1\rVert}
\newcommand{\p}[2]{\langle #1,#2\rangle}
\newcommand{\ssub}{\prec\!\prec}
\newcommand{\e}{\varepsilon}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\Lip}{L^\infty}
\newcommand{\Lp}{L^p}
\newcommand{\T}{\mathcal T}
\setlength{\emergencystretch}{1em}

\title[Positive operators on fully symmetric spaces]{Positive operators and cyclicity\\on fully symmetric spaces}
\author{Komorebi P.}
\date{December 19, 2026}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother

\KMbegin

\hypertarget{work11}{}\label{work11}\pdfbookmark[1]{11. Positive operators and cyclicity on fully symmetric spaces}{workmark11}

\maketitle
\begin{abstract}
We show that one positive quasinilpotent contraction and its integral transpose preserve every fully symmetric Banach function space on the unit interval. For each nonzero vector, every tail of its orbit has dense linear span in the integral duality. Norm density holds for all such tails exactly when the norm is order continuous. An endpoint estimate gives separation even for pairs outside all conjugate Lebesgue classes. We also construct a positivity-improving operator. With a faster choice of stage tolerances, every nonzero integral rank-one perturbation produces infinitely many eigenvalues, and the spectral radius tends to zero more slowly than every positive power of the perturbation size.
\end{abstract}

\section{Introduction}
Tradacete~\cite[Theorem 1.1]{w10:tradacete} constructed a positive quasinilpotent contraction on $L^2[0,1]$ whose only closed invariant subspaces are trivial. His positive companion construction develops the polynomial method of \cite{w11:Claude}. In \cite[Sections 2--4]{w11:K}, we used weighted column sums and row sums to obtain a single positive example on the entire Lebesgue scale. Here we show that the same construction works on a wider class and identify the precise condition for norm density.

An earlier anonymous manuscript \cite{w11:UT} gives a simultaneous theorem for complex fully symmetric spaces, with regular norm estimates and dense tails. We use its rearrangement test in Section~2. A regular norm bound alone does not imply positivity. Here the separating polynomials come from a single positive operator over both fields. We also give a norm criterion for exact interpolation spaces and study rank-one perturbations in every integral direction.

All functions are on $(0,1)$ with Lebesgue measure and scalars in $\F=\R$ or $\C$. We use $\p f g=\int_0^1 fg$, also over $\C$. Write $h^*$ for the decreasing rearrangement of $|h|$ and $H_h(t)=\int_0^t h^*(s)\,ds$. A Banach function space $\Lip\hookrightarrow X\hookrightarrow L^1$ is fully symmetric if $H_h\le H_f$ and $f\in X$ imply $h\in X$ and $\N h_X\le\N f_X$. The associate space $X'$ consists of the functions $g$ for which $\N g_{X'}=\sup_{\N f_X\le1}\int |fg|$ is finite. The norm is order continuous if $0\le f_n\downarrow0$ a.e.\ in $X$ implies $\N{f_n}_X\to0$.

\begin{theorem}\label{w11:thm:main}
Let $T$ be the positive interval operator constructed in \cite[Sections 2--4]{w11:K}. There is a positive integral transpose $S$ on $L^1$. Both operators act as quasinilpotent contractions on every fully symmetric $X$, continuously for $\sigma(X,X')$. For $A\in\{T,S\}$, $0\ne f\in X$, and $m\ge0$,
\begin{equation}\label{w11:eq:tails}
 \overline{\spn\{A^k f:k\ge m\}}^{\,\sigma(X,X')}=X.
\end{equation}
For either operator, the following are equivalent.
\begin{enumerate}
\item[(i)] The norm of $X$ is order continuous.
\item[(ii)] For every $f\ne0$ and $m\ge0$, the span in \eqref{w11:eq:tails} is norm dense.
\item[(iii)] The only norm-closed invariant subspaces are $\{0\}$ and $X$.
\end{enumerate}
\end{theorem}

The transpose identity means $\p{Tf}g=\p f{Sg}$ whenever $f\in X$, $g\in X'$. In particular, the topology at $\Lip$ is weak-star for its $L^1$ predual. 

\worked{tail}{Approximating a target after five iterates}
Take $A=T$, $D=(0,1/2)$, and $E=(1/2,1)$. Start with $f=\one_D$ and aim to approximate $h=\one_E$. We discard $f,Af,\ldots,A^4f$. The vectors still available to us are finite sums
\[
 v=c_5A^5f+c_6A^6f+\cdots+c_nA^nf.
\]
In $L^2$, for every $\eta>0$, we can choose the coefficients so that $\N{v-h}_2<\eta$. In $\Lip$, take the two tests $\one_D,\one_E\in L^1$. Equation~\eqref{w11:eq:tails} lets us choose a single $v$ satisfying
\[
 \left|\int_D v\right|<\eta,\qquad
 \left|\int_E v-\tfrac12\right|<\eta.
\]
We can impose any finite list of integral tests at once. The choice of $v$ can depend on the list. The individual iterates tend to zero in norm by quasinilpotence, so the freedom to combine them is essential.

\stephead{Shrinking intervals}
Consider $h_j=\one_{(0,2^{-j})}$ for $j\ge0$. Direct integration gives $\N{h_j}_p=2^{-j/p}$ for $1\le p<\infty$, whereas $\N{h_j}_\infty=1$. For example, at $j=4$, the three values in Figure~\ref{w11:fig:shrink} are $1/16$, $1/4$, and $1$. Yet $\int h_jg\to0$ for every $g\in L^1$, by absolute continuity of the integral.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[plate]
  \node[panel] at (52,102) {Support of $h_j$};
  \foreach \j/\l/\row in {0/112/79,1/56/61,2/28/43,3/14/25,4/7/7}{
    \begin{scope}[yshift={\row pt}]
      \node[anchor=east] at (-4,0) {$\j$};
      \fill[figpale] (0,-5) rectangle (112,5);
      \fill[figteal] (0,-5) rectangle (\l,5);
      \draw[rule] (0,-5) rectangle (112,5);
    \end{scope}}
  \node at (-8,94) {$j$};
  \node[below] at (0,-2) {$0$};
  \node[below] at (112,-2) {$1$};
  \begin{scope}[xshift=154pt,yshift=2pt]
    \node[panel] at (83,100) {Norms of $h_j$};
    \draw[hint] (0,42)--(144,42) (96,0)--(96,84);
    \draw (0,90)--(0,0)--(150,0);
    \foreach \y/\v in {0/0,42/{\tfrac12},84/1}
      \draw (0,\y)--(-2,\y) node[left=1pt] {$\v$};
    \foreach \j in {0,...,6}
      \draw (24*\j,0)--(24*\j,-2) node[below=1pt] {$\j$};
    \draw[figamber,line width=.9pt] (0,84)--(144,84) node[right=4pt,text=figamber] {$L^\infty$};
    \draw[marker] (0,84)--(24,59.397)--(48,42)--(72,29.698)--(96,21)--(120,14.849)--(144,10.5) node[right=4pt,text=figteal] {$L^2$};
    \draw[figink,dashed,line width=.8pt] (0,84)--(24,42)--(48,21)--(72,10.5)--(96,5.25)--(120,2.625)--(144,1.3125) node[right=4pt,yshift=-3pt] {$L^1$};
    \foreach \j/\a/\b in {0/84/84,1/59.397/42,2/42/21,3/29.698/10.5,4/21/5.25,5/14.849/2.625,6/10.5/1.3125}{
      \fill[figamber] (24*\j-1.4,82.6) rectangle (24*\j+1.4,85.4);
      \fill[figteal] (24*\j,\a) circle[radius=1.55pt];
      \fill[figink] (24*\j,\b) circle[radius=1.25pt];}
    \node at (178,-9) {$j$};
  \end{scope}
\end{tikzpicture}
\caption{The indicators decrease to zero almost everywhere as the intervals shrink. Their height stays equal to one. This sequence witnesses the failure of order continuity in $\Lip$.}
\label{w11:fig:shrink}
\end{figure}

For finite $p$, dominated convergence applied to $|f_j|^p\le |f_1|^p$ gives order continuity whenever $0\le f_j\downarrow0$. In $\Lip$, no countable orbit can have norm-dense span. Its closed span is separable, whereas any two distinct indicators $\one_{(0,t)}$ have distance one in the supremum norm.

\stephead{How we prove density}
If a tail fails to be dense in the integral duality, some nonzero $g\in X'$ annihilates all its terms. We therefore look for just one linear combination with nonzero pairing, however late the tail begins. Section~2 controls the cost of approximation, and Section~3 constructs the combination.

\section{The endpoint estimate}
For background on decreasing rearrangements and interpolation, see
\cite[Chapter~II]{w11:addABennettSharpley1988}.
Let $\E$ consist of operators on $L^1$ with bounded restriction to $\Lip$, with norm $\N B_{\E}=\max(\N B_{1\to1},\N B_{\infty\to\infty})$. Define
\[
 J(f,g)=\int_0^1 f^*(t)g^*(t)\,dt\qquad(f,g\in L^1).
\]
\begin{lemma}\label{w11:lem:estimate}
For $B\in\E$, one has $H_{Bf}\le\N B_\E H_f$. Moreover,
\begin{equation}\label{w11:eq:sharp}
 \sup_{\N B_\E\le1}\int |(Bf)g|=J(f,g).
\end{equation}
Finite-rank maps into $\Lip$ suffice for the supremum. For $f\in X$ and $g\in X'$, the right side is at most $\N f_X\N g_{X'}$.
\end{lemma}
\begin{proof}
Selecting a top level set and splitting a tie if necessary gives
\[
 H_f(t)=\sup_{|D|=t}\int_D |f|
 =\inf_{f=u+v}(\N u_1+t\N v_\infty).
\]
For the second identity at $0<t<1$, truncate at height $f^*(t)$, taking the excess as $u$. At $t=0$, use bounded truncations, and at $t=1$, take $u=f$. Applying $B$ to a decomposition proves the first assertion. Integrating over the level sets of $|g|$ gives
\[
 \int|(Bf)g|\le\N B_\E\int_0^\infty H_f(|\{|g|>s\}|)\,ds=\N B_\E J(f,g).
\]
Thus $J(h,g)\le J(f,g)$ if $H_h\le H_f$, and likewise in the second variable.

For the reverse inequality, put $D_i=\{|g|>i\delta\}$, $t_i=|D_i|$ for $0\le i\le n$, and $D_{n+1}=\varnothing$, $t_{n+1}=0$. Let $w_t$ select the largest $t$ units of $|f|$, taking a constant fraction of any tie at $f^*(t)$, with $w_0=0$ and $w_1=1$. Thus $w_t$ increases with $t$, $\int w_t=t$, and $\int w_t|f|=H_f(t)$. Figure~\ref{w11:fig:tie} compares this selection with truncation.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[plate]
  \node[panel] at (72,88) {Truncation at height $2$};
  \node[panel] at (260,88) {Selection at $t=1/2$};
  \fill[figsea] (0,0) rectangle (72,46);
  \fill[figsand] (0,46) rectangle (36,69);
  \draw[hint] (0,46) -- (36,46);
  \draw[figteal,dashed,line width=.8pt] (72,0) -- (72,46);
  \draw[graph] (0,69) -- (36,69) -- (36,46) -- (108,46)
    -- (108,23) -- (144,23);
  \node at (18,57.5) {$\tfrac14$};
  \node at (36,23) {$1$};
  \node[anchor=west] at (41,67) {$f^*$};
  \foreach \v in {1,2,3} {
    \draw (0,23*\v) -- (-2.5,23*\v) node[left=1pt] {$\v$}; }
  \begin{scope}[xshift=188pt]
    \fill[figsea] (0,0) rectangle (36,69);
    \fill[figsand] (36,0) rectangle (108,34.5);
    \draw[hint] (0,34.5) -- (36,34.5);
    \draw[marker] (0,69) -- (36,69) -- (36,34.5) -- (108,34.5) -- (108,0);
    \node[anchor=west,text=figteal] at (42,67) {$w_{1/2}$};
    \node at (72,17.25) {tie};
    \draw (0,69) -- (-2.5,69) node[left=1pt] {$1$};
    \draw (0,34.5) -- (-2.5,34.5) node[left=1pt] {$\tfrac12$};
  \end{scope}
  \foreach \d in {0,188} {
    \begin{scope}[xshift=\d pt]
      \draw (0,74) -- (0,0) -- (148,0);
      \foreach \x/\v in {0/0,36/{\tfrac14},72/{\tfrac12},108/{\tfrac34},144/1}
        \draw (\x,0) -- (\x,-2.5) node[below=2pt] {$\v$};
    \end{scope}}
  \draw[marker] (296,0) -- (332,0);
\end{tikzpicture}
\caption{For the step function $f=f^*$, truncation at height $2$ gives $H_f(1/2)=1+1/4$. Assigning weight $1/2$ throughout the interval where $f=2$ gives \mbox{$\int w_{1/2}f=3/4+1/2=5/4$}.}
\label{w11:fig:tie}
\end{figure}

Choose $|\theta|=1$ with $\theta f=|f|$. Put
\[
 Bh=\sum_{i=0}^n\frac{\one_{D_i\setminus D_{i+1}}}{t_i-t_{i+1}}\int(w_{t_i}-w_{t_{i+1}})\theta h,
\]
omitting zero denominators. The weights telescope, so $B$ contracts both endpoints, and $\int_{D_i}|Bf|=H_f(t_i)$. For $0<s<n\delta$, this gives $\int_{\{|g|>s\}}|Bf|\ge H_f(|\{|g|>s+\delta\}|)$. Integrate in $s$, then let $n\delta\to\infty$ and $\delta\downarrow0$. Each such $B$ contracts $X$ by the first assertion, giving the last estimate. In fact, $\N g_{X'}=\sup_{\N f_X\le1}J(f,g)$ by this bound and $\int|fg|\le J(f,g)$. Monotonicity of $J$ therefore gives full symmetry of $X'$.
\end{proof}

\worked{grid}{A map attaining the supremum}
Keep the step function in Figure~\ref{w11:fig:tie}, with successive values $3,2,2,1$ on four equal quarters. Take $g=1$ on the left half and $g=2$ on the right. The larger values of $f$ and $g$ lie at opposite ends. In fact,
\[
 \int fg=\frac{3+2+4+2}{4}=\frac{11}{4},\qquad
 J(f,g)=\frac{6+4+2+1}{4}=\frac{13}{4}.
\]
To attain the second value, set $\delta=1$ and $n=1$ in the proof. Then $D_0=(0,1)$, and $D_1$ is the right half, up to null sets. The row for that half uses $w_{1/2}$, and the other row uses $1-w_{1/2}$. If $a,b,c,d$ are the quarter averages of the input $h$, the two output values are
\[
 \begin{pmatrix}(Bh)_{\rm left}\\[2pt](Bh)_{\rm right}\end{pmatrix}
 =
 \begin{pmatrix}0&1/4&1/4&1/2\\[1pt]1/2&1/4&1/4&0\end{pmatrix}
 \begin{pmatrix}a\\b\\c\\d\end{pmatrix}.
\]
Each row sums to one. Each column sums to $1/2$, so multiplication by the output length $1/2$ gives the input length $1/4$. Thus $B$ contracts $\Lip$ by averaging and preserves the integral of every nonnegative input. Positivity gives $\N{Bh}_1\le\int B|h|=\N h_1$. Figure~\ref{w11:fig:transport} shows how the tied quarters contribute to both outputs.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[plate]
  \foreach \x/\v in {0/3,1/2,2/2,3/1} {
    \node at (42*\x+21,78) {$\v$};}
  \node[anchor=east] at (-7,78) {$f$};
  \node[anchor=east] at (-7,53) {Left};
  \node[anchor=east] at (-7,24) {Right};
  \foreach \y in {24,53}{
    \fill[figpale] (0,\y-10) rectangle (168,\y+10);
    \fill[figsand] (42,\y-10) rectangle (126,\y+10);}
  \fill[figsea] (126,43) rectangle (168,63);
  \fill[figsea] (0,14) rectangle (42,34);
  \foreach \y in {24,53}{
    \draw (0,\y-10) rectangle (168,\y+10);
    \foreach \x in {42,84,126}
      \draw[rule] (\x,\y-10)--(\x,\y+10);
    \foreach \x in {63,105}
      \node at (\x,\y) {$\tfrac12$};
    \draw[dir] (176,\y)--(203,\y);}
  \node at (21,53) {$0$}; \node at (147,53) {$\tfrac12$};
  \node at (21,24) {$\tfrac32$}; \node at (147,24) {$0$};
  \node[panel] at (224,78) {Sum};
  \node[text=figteal] at (224,53) {$3/2$};
  \node[text=figteal] at (224,24) {$5/2$};
  \node at (276,78) {$g$};
  \node at (276,53) {$1$}; \node at (276,24) {$2$};
  \draw[rule] (250,12)--(250,86);
\end{tikzpicture}
\caption{Each entry is the contribution of one quarter to the indicated value of $Bf$. For instance, each middle quarter contributes $(1/4)\cdot2=1/2$ to both halves.}
\label{w11:fig:transport}
\end{figure}

Consequently, $\int (Bf)g=\tfrac12(3/2+2\cdot5/2)=13/4$. Thus the map attains the sharp value with an output constant on each half.

\begin{lemma}\label{w11:lem:tight}
Suppose $J(f,g)<\infty$. For each $\e>0$, there is a $\delta>0$ such that
\[
 \N B_\E\le2,\quad\N{Bf}_1<\delta\quad\Longrightarrow\quad
 |\p{Bf}g|<\e.
\]
Consequently, if $P_N$ are endpoint contractions with $P_Nf\to f$ in $L^1$, then
\begin{equation}\label{w11:eq:proj}
 \sup_{\N B_\E\le1}|\p{B(I-P_N)f}g|\longrightarrow0.
\end{equation}
\end{lemma}
\begin{proof}
Put $g_b=g\one_{\{|g|\le b\}}$. For $\N B_\E\le2$,
\[
 |\p{Bf}g|\le b\N{Bf}_1+2J(f,g-g_b)
 \le b\N{Bf}_1+2\int_0^{|\{|g|>b\}|} f^*g^* .
\]
Choose $b$ first and then $\delta$. For \eqref{w11:eq:proj}, apply the result to $B(I-P_N)$, since $\N{B(I-P_N)f}_1\le\N{f-P_N f}_1$. The accompanying note gives a second proof of smallness by cutting the input and output into disjoint sets.
\end{proof}

\begin{example}\label{w11:ex:outside}
Put $L(t)=\log(e^2/t)$, $f(t)=(tL(t))^{-1/2}$, and $g(t)=t^{-1/2}/L(t)$. Both functions are nonincreasing, and $J(f,g)=\int_2^\infty u^{-3/2}\,du=\sqrt2$. No conjugate exponents work, since $f\notin L^2$ and $g\notin L^q$ for $q>2$. The Lorentz space with norm $\N h_\Lambda=\int h^*g$ contains $f$ and has $g\in\Lambda'$. Indeed, the level-set argument gives full symmetry and the triangle inequality. We have $\N h_\Lambda\ge\frac12\N h_1$ since $g\ge 1/2$. The norm is lower semicontinuous in $L^1$ by Fatou's lemma and Lemma~\ref{w11:lem:estimate}, giving completeness. If $0\le h_n\downarrow0$, then $h_n^*\downarrow0$ a.e., so dominated convergence gives order continuity. Also $tg(t)\le\int_0^t g\le 2tg(t)$ by monotonicity of $g$ and $1/L$, respectively. Its fundamental function is therefore comparable to $\sqrt t/L(t)$. It cannot be comparable to any $t^{1/p}$.
\end{example}

\worked{log}{How much of the integral lies near zero}
In Example~\ref{w11:ex:outside}, the substitution $u=L(t)$ gives $dt/t=-du$. For $0<\eta\le1$, we get
\[
 \int_0^\eta f(t)g(t)\,dt
 =\int_{L(\eta)}^\infty u^{-3/2}\,du=\frac{2}{\sqrt{L(\eta)}}.
\]
At $\eta=1$, this gives $\sqrt2$. To reduce the contribution near zero from $1/2$ to $1/4$, we must move the cutoff from $e^{-14}$ to $e^{-62}$. Thus even a very short interval may carry a substantial part of the pairing. In Lemma~\ref{w11:lem:tight}, we first choose $b=g(\eta)$ to control the discarded part. Only then do we make $\N{Bf}_1$ small enough to absorb the factor $b$.

The same substitution gives the following divergent improper integrals.
\[
 \int_0^1 f^2=\int_2^\infty\frac{du}{u}=\infty,\qquad
 \int_0^1 g^q=\int_2^\infty
     \frac{e^{(q/2-1)(u-2)}}{u^q}\,du=\infty\quad(2<q<\infty).
\]
The exponential eventually dominates $u^q$. If $p\ge2$, then $f\notin L^p$. For $1<p<2$, the conjugate exponent exceeds two. At $p=1$, we would need $g$ to be bounded. This accounts for all exponents while the pairing itself remains finite.

\section{Simultaneous separation}
Here are the precise inputs from \cite{w11:K}. At stage $n$, the disjoint cells have lengths $w_i$. Each old cell splits into two equal halves, and the new cells cover a further subinterval. The mesh and the measure of the omitted interval tend to zero. Let $P_n$ take cell averages and vanish off the cells. These are endpoint contractions converging strongly to the identity on $L^1$, by approximation by continuous functions. A matrix $C$ acts on cell values at each common relative position by $\widehat C$, with zero output elsewhere. The larger of the two endpoint norms is
\[
 \N C_{*,w}=\max\left\{\max_i\sum_j |C_{ij}|,
               \max_j w_j^{-1}\sum_i w_i|C_{ij}|\right\}.
\]
\stephead{Reading the two bounds}
A row acts on a vector of cell values, so its absolute sum bounds the output height for an input of height one. For the $L^1$ estimate, put all the input on cell $j$ with constant value $1/w_j$. Its mass is one. The output mass is $\sum_i w_i|C_{ij}|/w_j$, precisely the second expression for that column. The triangle inequality gives the same bound for general inputs after integration over the common relative position.

The positive matrices $t_n$ of sizes $d_n$ satisfy $t_n^{d_n}=0$. The estimates of \cite[Section 3]{w11:K} give
\begin{equation}\label{w11:eq:power}
 \N T_\E\le1,\quad \N{T-\widehat t_n}_\E\le2\delta_{n+1},\quad
 \N{T^{d_n}}_\E\le2d_n\delta_{n+1}\le 2^{-(n+1)d_n}.
\end{equation}
Thus $T$ is positive, contractive, and quasinilpotent on each $X$ by Lemma~\ref{w11:lem:estimate} and the spectral radius formula. The weighted transpose $C^\dagger_{ji}=w_i C_{ij}/w_j$ represents the integral transpose of $\widehat C$. Passing to a common refinement preserves both realizations. Transposition interchanges the two endpoint norms, so the transposed stages converge in $\E$ to a positive $S$ with the same power bounds. The identity $\p{Tf}g=\p f{Sg}$ passes first to bounded functions. When $J(f,g)<\infty$, one can truncate both arguments by \eqref{w11:eq:sharp}, since the rearrangement of each discarded tail is dominated by the original rearrangement and has shrinking support. For $g\in X'$,
$\int |f||Sg|\le\int (T|f|)|g|\le\N f_X\N g_{X'}$,
and similarly with $T,S$ exchanged. This proves continuity for the integral duality.

\worked{cells}{Why the transpose carries a weight}
Take two intervals $I_1,I_2$ of lengths $1/3,2/3$ partitioning $(0,1)$ up to endpoints. On functions constant on these intervals, write $v=(v_1,v_2)$ and $w=(w_1,w_2)$. Consider the matrices
\[
 C=\begin{pmatrix}0&1\\0&0\end{pmatrix},\qquad
 C^\dagger=\begin{pmatrix}0&0\\1/2&0\end{pmatrix}.
\]
The integral pairing is $(v_1w_1+2v_2w_2)/3$. Moving the value $v_2$ to the shorter interval gives
\[
 \p{Cv}w=\frac{v_2 w_1}{3}
   =\frac23\,v_2\frac{w_1}{2}=\p v{C^\dagger w}.
\]
For instance, take $v=(0,3)$ and $w=(6,0)$. Figure~\ref{w11:fig:weights} shows where the common value $6$ comes from. The ordinary transpose would give $12$.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[plate]
  \node[panel] at (65,101) {Apply $C$ to $v$};
  \node[panel] at (249,101) {Apply $C^\dagger$ to $w$};
  \foreach \d in {0,184}{
    \begin{scope}[xshift=\d pt]
      \foreach \y in {26,76}{
        \fill[figpale] (0,\y-9) rectangle (132,\y+9);
        \draw[rule] (0,\y-9) rectangle (132,\y+9);
        \draw[rule] (44,\y-9)--(44,\y+9);}
      \node at (22,4) {$1/3$}; \node at (88,4) {$2/3$};
    \end{scope}}
  \filldraw[draw=figteal,fill=figsea] (44,67) rectangle (132,85);
  \filldraw[draw=figteal,fill=figsea] (0,17) rectangle (44,35);
  \filldraw[draw=figamber,fill=figsand] (184,67) rectangle (228,85);
  \filldraw[draw=figamber,fill=figsand] (228,17) rectangle (316,35);
  \foreach \x/\y in {22/76,88/26,272/76,206/26} \node at (\x,\y) {$0$};
  \node at (88,76) {$3$}; \node at (22,26) {$3$};
  \node at (206,76) {$6$}; \node at (272,26) {$3$};
  \draw[dir] (88,64)--(22,38) node[midway,right=14pt,yshift=-2pt,text=figteal] {$\times 1$};
  \draw[rev] (206,64)--(272,38) node[midway,left=14pt,yshift=-2pt,text=figamber] {$\times \tfrac12$};
\end{tikzpicture}
\caption{Widths give the cell measures. On the left, the pairing is $(1/3)\cdot3\cdot6$. On the right, it is $(2/3)\cdot3\cdot3$.}
\label{w11:fig:weights}
\end{figure}

The largest row sum of $C$ is one, and its largest weighted column sum is $1/2$. The values exchange places for $C^\dagger$. We return to this matrix in Section~4.

\begin{lemma}\label{w11:lem:transfer}
If $f,g\ne0$ in $L^1$ and $J(f,g)<\infty$, there is a polynomial $Q\in z^2\F[z]$ such that $\re\p{Q(T)f}g>0$.
\end{lemma}
\begin{proof}
Normalize both $L^1$ norms to one. Choose $n\ge1$ with
\[
 \max(\N{f-P_{n-1}f}_1,\N{g-P_{n-1}g}_1)\le1/64,
 \qquad 2^{-n-3}J(f,g)\le1/8.
\]
Keep the positive finite separation margin $\mu_n$ of \cite[Section 2]{w11:K} fixed. For each $N\ge n$, the descendant argument of \cite[Section 4]{w11:K} supplies a matrix $C_N$ and a polynomial $Q_N\in z^2\F[z]$ with
\begin{align}
 \N{\widehat C_N}_\E&\le1,\qquad
 \re\p{\widehat C_N P_N f}{P_Ng}\ge\mu_n/2, \label{w11:eq:reach}\\
 \N{Q_N(T)-\widehat C_N}_\E&\le 2^{-n-3}\mu_n. \label{w11:eq:common}
\end{align}
For each binary word of length $N-n$, take the descendant it specifies in each stage $n$ cell (Figure~\ref{w11:fig:word}). Averaged over words, each weighted $L^1$ error from the corresponding coarse approximation is at most $1/64$. For at least three quarters of the words, both errors are at most $1/8$. Each marked mass there is at least $(63/64)/2-1/8>1/4$, and each total mass at most $9/8$. Use the finite separator on those words and zero elsewhere. The resulting block action is $C_N$. Each descendant weight is its parent weight times $2^{n-N}$, so the pairing is the average of the block pairings. This proves~\eqref{w11:eq:reach}.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[plate]
  \node[anchor=east] at (-9,64) {$n$};
  \node[anchor=east] at (-9,40) {$n+1$};
  \node[anchor=east] at (-9,16) {$n+2$};
  \foreach \d/\w/\j in {0/180/i,192/108/j} {
    \begin{scope}[xshift=\d pt]
      \fill[figpale] (0,56) rectangle (\w,72);
      \fill[figsea] (\w/2,32) rectangle (\w,48);
      \fill[figteal] (\w/2,8) rectangle (3*\w/4,24);
      \foreach \y in {8,32,56}
        \draw (0,\y) rectangle (\w,\y+16);
      \foreach \x in {0,0.5,1}
        \draw[hint] (\w*\x,32) -- (\w*\x,24);
      \foreach \x in {0,1}
        \draw[hint] (\w*\x,56) -- (\w*\x,48);
      \draw (\w/2,32) -- (\w/2,48);
      \foreach \x in {1,2,3}
        \draw (\w*\x/4,8) -- (\w*\x/4,24);
      \node at (\w/2,64) {$w_{\j}$};
      \node at (\w/4,40) {$0$};
      \node at (3*\w/4,40) {$1$};
      \node at (\w/8,16) {$00$};
      \node at (3*\w/8,16) {$01$};
      \node[text=white] at (5*\w/8,16) {$10$};
      \node at (7*\w/8,16) {$11$};
      \draw[figteal] (\w/2,5) -- (\w/2,2) -- (3*\w/4,2) -- (3*\w/4,5);
      \node[text=figteal] at (5*\w/8,-6) {$w_{\j}/4$};
    \end{scope}}
\end{tikzpicture}
\caption{In each of two stage~$n$ cells, the word $10$ selects the right half and then its left half. The two descendants lie in the same block of $C_{n+2}$ and retain the weight ratio $w_i:w_j$.}
\label{w11:fig:word}
\end{figure}

Splitting at each parent gives a matrix $G_N$ in the unit ball of $t_N^2\F[t_N]$ at weighted distance at most $\sum_{j=n+1}^N\gamma_j$ from $C_N$. Choose its reduced polynomial $Q_N$ once. The coefficient bound $L_N$ of \cite[Section 3]{w11:K} gives the error $2L_N\delta_{N+1}\le\gamma_{N+1}$ at both endpoints by telescoping. Since $\gamma_j\le2^{-j-3}\mu_n$ for $j>n$, this gives \eqref{w11:eq:common}.

The output $\widehat C_N P_N f$ is constant on the cells and vanishes elsewhere. Hence $P_Ng$ in \eqref{w11:eq:reach} can be replaced by $g$. The cost of \eqref{w11:eq:common} is at most $\mu_n/8$ by \eqref{w11:eq:sharp}. By \eqref{w11:eq:proj}, the cost of removing $P_N$ from $f$ is at most $\mu_n/8$ for all sufficiently large $N$. Thus $\re\p{Q_N(T)f}g\ge\mu_n/4$.
\end{proof}

\worked{margin}{From sixteen words to a positive pairing}
Set $N=n+4$. The four binary choices give sixteen words. For either input, the sum of the sixteen errors is at most $16/64=1/4$. If $a$ words have error above $1/8$, then $a/8\le1/4$. The bound $a\le2$ suffices. Even if the two exceptional sets are disjoint, at least $16-2-2=12$ words remain. This is the three-quarters estimate in the proof.

For the final step, allow $N$ to grow while $n$ stays fixed. In units of $\mu_n$, the initial lower bound is $1/2$. Replacing the matrix by its polynomial costs at most $1/8$, and removing the input projection costs at most another $1/8$ once $N$ is large. To see what remains, put the estimates side by side.
\[
 \underbrace{\frac{\mu_n}{2}}_{\text{finite pairing}}
 -\underbrace{\frac{\mu_n}{8}}_{\text{polynomial error}}
 -\underbrace{\frac{\mu_n}{8}}_{\text{projection error}}
 =\underbrace{\frac{\mu_n}{4}}_{\text{lower bound}}.
\]
The threshold for this second step may depend on $f$ and $g$.

\par

\begin{theorem}[Norm transfer]\label{w11:thm:norm}
Let $\Lip\hookrightarrow E\hookrightarrow L^1$ be continuous inclusions of Banach spaces of functions. Assume every $B\in\E$ restricts to $E$ with $\N B_{E\to E}\le\N B_\E$. Suppose also that on every $\Lip$-bounded set the inclusion into $E$ is continuous for the $L^1$ metric. Then for $T$ and for $S$, assertions (ii) and (iii) of Theorem~\ref{w11:thm:main} are each equivalent to density of $\Lip$ in $E$.
\end{theorem}
\begin{proof}
Both operators preserve $\Lip$, so (iii) implies density, and (ii) implies (iii). Suppose $\Lip$ is dense. Let $0\ne\ell\in E^*$. The measure $D\mapsto\ell(\one_D)$ is countably additive by bounded convergence, absolutely continuous, and of variation at most $\N\ell\N i$ by testing finite partitions with suitable phases, where $i:\Lip\to E$ is inclusion. Its Radon--Nikodym density $g\in L^1$ represents $\ell$ on bounded functions, by uniform approximation, and is nonzero by density.

For $0\ne f\in E$, normalize $\N f_1=\N g_1=1$ by scaling $f$ and $\ell$. The averages $P_Nf$ converge to $f$ in $E$ by bounded convergence on $\Lip$, density, and contractivity. In the proof of Lemma~\ref{w11:lem:transfer}, choose $n$ using $\N f_E\N\ell$ in place of $J(f,g)$. The estimates \eqref{w11:eq:reach} and \eqref{w11:eq:common} still hold, since their construction requires only $L^1$ data. The first tests $\ell$ on a step function, and
\[
 |\ell(Q_N(T)f-\widehat C_N P_N f)|
 \le\N\ell\big(2^{-n-3}\mu_n\N f_E+\N{f-P_N f}_E\big).
\]
This is at most $\mu_n/4$ for large $N$. For $S$, exchange $f,g$ in the finite construction and transpose the approximating matrices. Transposition preserves the error in $\E$, and the two cell arguments in \eqref{w11:eq:reach} exchange roles. Thus, for either operator, a polynomial divisible by $z^2$ gives a nonzero value under $\ell$. This forces injectivity. Applying the argument to $A^m f$ and using Hahn--Banach proves (ii).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{w11:thm:main}]
Interchanging $f$ and $g$ proves Lemma~\ref{w11:lem:transfer} for $S$ as well. Both operators are injective on $L^1$, since the polynomials vanish at zero and a bounded test function is allowed. Now $A^m f\ne0$ and $J(A^m f,g)\le J(f,g)$. Applying the lemma to this pair shows that
\begin{equation}\label{w11:eq:moments}
 \{k\ge0:\p{A^k f}g\ne0\}\ \text{is infinite}
\end{equation}
for every nonzero pair with finite $J$. Separation by the continuous dual of $\sigma(X,X')$ gives \eqref{w11:eq:tails}.

If the norm is order continuous, truncation gives density of $\Lip$. Put $\psi(t)=\N{\one_{(0,t)}}_X$. In this case, $\psi(0+)=0$. Whenever this limit vanishes, the estimate
\[
 \N h_X\le b\N\one_X+C\psi(|\{|h|>b\}|)\qquad(|h|\le C,\ b>0)
\]
gives bounded convergence by Chebyshev's inequality. Thus Theorem~\ref{w11:thm:norm} proves (i)$\Rightarrow$(ii). Clearly, (ii)$\Rightarrow$(iii).

Conversely, (iii) implies separability by cyclicity of $\one$. Hence $\psi(0+)=0$, since otherwise the indicators of the intervals $(0,t)$ form an uncountable separated family. Theorem~\ref{w11:thm:norm} now gives density of $\Lip$. For $0\le h_j\downarrow0$, choose $v\in\Lip$ close to $h_1$ and put $C=\N v_\infty$. The excess $(h_j-C)_+$ is dominated by $|h_1-v|$, while $h_j\wedge C\to0$ in $X$ by bounded convergence. This proves (iii)$\Rightarrow$(i).
\end{proof}

\stephead{Returning to the fifth iterate}
If $0\ne g\in X'$ annihilates the tail starting at $A^5 f$, take $Q(z)=\sum_{j=2}^d c_jz^j$ from Lemma~\ref{w11:lem:transfer} for $A^5 f$ and $g$. Then
\[
 0<\re\p{Q(A)A^5f}g
 =\re\sum_{j=2}^d c_j\p{A^{j+5}f}g=0.
\]
Every index is at least seven. This rules out a separating test in Worked example~\ref{w11:ex:tail}.

\par

\section{Strict positivity and rank-one perturbations}
An operator is called positivity improving if it sends every nonzero nonnegative function to a function positive a.e.

\begin{proposition}\label{w11:prop:strict}
The operator $U=T(2I-T)^{-1}$ is a positivity-improving quasinilpotent contraction on every $X$ in Theorem~\ref{w11:thm:main}. It has the same norm-closed and $\sigma(X,X')$-closed invariant subspaces as $T$. The same invariance and strict positivity conclusions hold for the contractions $V_s=e^{-s}\exp(sT)=\exp(s(T-I))$, $s>0$.
\end{proposition}
\begin{proof}
In $\E$,
\[
 U=\sum_{k\ge1}2^{-k}T^k,\qquad
 T=2U(I+U)^{-1}=2\sum_{j\ge1}(-1)^{j-1}U^j.
\]
Indeed, $\N{(2I-T)^{-1}}_\E\le1$ and $\N{U^j}_\E\le\N{T^j}_\E$, so \eqref{w11:eq:power} and submultiplicativity imply convergence. Each map is a norm limit of polynomials in the other. Both are continuous for the integral duality by the transposed series. For $0\ne f\ge0$ and a set $D$ of positive measure, \eqref{w11:eq:moments} gives $\int_D T^k f>0$ for some $k\ge1$, hence $\int_D Uf>0$. This proves strict positivity. The exponential series gives the same conclusion for the positive contractions $V_s$.

To recover $T$ from $V_s$, put $W(u)=I-e^{uT}$ and $Q_n(w)=-\sum_{j=1}^n w^j/j$. For $0\le u\le s$, we have $\N{W(u)Y}_\E\le se^s\N{TY}_\E$ by integration. Since $T$ commutes with $W(u)$, iteration and differentiation give
\[
 \frac{d}{du}\bigl(Q_n(W(u))-uT\bigr)=-W(u)^nT,\qquad
 \N{W(u)^nT}_\E\le(se^s)^n\N{T^n}_\E\N T_\E.
\]
The bound tends to zero by quasinilpotence. Integrating from $0$ to $s$ gives $Q_n(I-e^sV_s)\to sT$ in $\E$. This proves the invariance assertion since every $\sigma(X,X')$-closed subspace is norm closed.
\end{proof}

\stephead{Testing strict positivity on a set}
Take $f=\one_D$ with $D,E$ as in Worked example~\ref{w11:ex:tail}. The zeroth moment $\int_E f$ vanishes. If, for instance, $\int_E T^3f=a>0$, the third term alone gives $\int_E Uf\ge a/8$. We need no advance choice of the index. Equation~\eqref{w11:eq:moments} supplies some positive term for every set of positive measure. In particular, the zero set of $Uf$ cannot have positive measure.

Since $V_s^n=V_{ns}$, the assertion applies to every positive integer power of $V_s$. Moreover, \eqref{w11:eq:tails} holds for $U$ and $V_s$. Indeed, $U$ is injective, and $V_s$ is invertible. For either map, the $\sigma(X,X')$-closure of such a span is nonzero and invariant by continuity. It is therefore $T$-invariant and equals $X$.

The operator $U$ dominates no nonzero positive rank-one map $K=x\otimes g$, where $Kh=x\p h g$, $0\ne x\in X_+$, and $0\ne g\in X'_+$. Otherwise, $U^2x\ge KUx=\p{Ux}g x$, and iteration contradicts quasinilpotence since $\p{Ux}g>0$.

For spectral statements, take complex scalars, complexifying real data. For $A\in\{T,S,U\}$, $0\ne x\in X$, and $0\ne g\in X'$, put $a_k=\p{A^kx}g$. By \eqref{w11:eq:tails} and the preceding argument, infinitely many $a_k$ are nonzero. Write $r$ for spectral radius.

\begin{theorem}\label{w11:thm:positive}
For nonzero $x,g\ge0$, $P=A+\e x\otimes g$, and $\e>0$,
\begin{equation}\label{w11:eq:rate}
 r(P)^{k+1}\ge\e a_k\quad(k\ge0),\qquad
 r(P)\to0,\qquad \frac{r(P)}{\e^\alpha}\to\infty\quad
 (\e\downarrow0,\ \alpha>0).
\end{equation}
The spectral radius is an eigenvalue. When $A=U$, it is the only peripheral spectral value.
\end{theorem}

\begin{proof}
For the lower bound, put $b_{i,n}=\p{A^i P^n x}g$. These quantities are nonnegative, and
\[
 b_{i,n+1}=b_{i+1,n}+\e a_i b_{0,n}.
\]
It follows that $b_{0,n+k+1}\ge b_{k,n+1}\ge\e a_k b_{0,n}$. Thus
$(\e a_k)^j a_k\le b_{0,j(k+1)+k}\le\N g_{X'}\N x_X\N{P^{j(k+1)+k}}$.
Taking $j$th roots when $a_k>0$ and using Gelfand's formula proves the inequality. The radius tends to zero by $r(P)^d\le\N{P^d}$ for each $d$ and quasinilpotence of $A$. Given $\alpha>0$, fix $k$ with $a_k>0$ and $1/(k+1)<\alpha$. This gives the last assertion of \eqref{w11:eq:rate}.

Now allow arbitrary nonzero $x,g$ and $\e\in\C\setminus\{0\}$, keeping $P=A+\e x\otimes g$. Since $\N{A^k}^{1/k}\to0$, the series
$F(z)=\sum_{k\ge0}a_k z^{k+1}=z\p{(I-zA)^{-1}x}g$ is entire. We have
\begin{equation}\label{w11:eq:res}
 0\ne\lambda\in\sigma(P)\quad\Longleftrightarrow\quad F(1/\lambda)=1/\e .
\end{equation}
Indeed, factor $\lambda I-P=(\lambda I-A)(I-\e y\otimes g)$ with $y=(\lambda I-A)^{-1}x$. The last factor is invertible exactly when $1-\e\p y g\ne0$ and otherwise kills $y\ne0$. This proves \eqref{w11:eq:res} by the resolvent series. Thus the nonzero spectra agree on all admissible spaces.

For positive data, $F$ increases strictly from zero to infinity on the positive axis. Write $F(R)=1/\e$ with $R>0$. Since $|F(z)|\le F(|z|)$, the radius is $1/R$, an eigenvalue. For $A=U$, every $a_k$ with $k\ge1$ is positive. Equality in the triangle inequality at a solution with $|z|=R$ forces $z^2$ and $z^3$ to have the same phase, so $z=R$.
\end{proof}

\worked{cycle}{A rank-one return between two cells}
Take $C$ from Worked example~\ref{w11:ex:cells}, $x=(0,1)$, and $g=(1,0)$. Since $\p v g=v_1/3$, the perturbation returns the first value to the second cell with factor $\e/3$.
\[
 P_\e=C+\e x\otimes g=\begin{pmatrix}0&1\\ \e/3&0\end{pmatrix},
 \qquad P_\e^2=(\e/3)I.
\]
For each $\lambda$ satisfying $\lambda^2=\e/3$, the vector $(1,\lambda)$ is an eigenvector. For $\e\ne0$, we can also recover both roots from \eqref{w11:eq:res}. Indeed, $Cx=(1,0)$ and $C^2=0$, so $a_0=0$, $a_1=1/3$, and all later moments vanish. Thus $F(z)=z^2/3$, and $F(1/\lambda)=1/\e$ gives the same equation. Figure~\ref{w11:fig:cycle} compares two choices of $\e$.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[plate]
  \node[panel] at (68,114) {One round trip};
  \node[panel] at (251,114) {Eigenvalues};
  \filldraw[fill=figpale,draw=figink] (24,55) circle[radius=13pt];
  \filldraw[fill=figpale,draw=figink] (112,55) circle[radius=13pt];
  \node at (24,55) {$I_1$}; \node at (112,55) {$I_2$};
  \draw[dir] (108,70) .. controls (94,92) and (42,92) .. (28,70);
  \node[text=figteal] at (68,96) {$1$};
  \draw[rev] (28,40) .. controls (42,18) and (94,18) .. (108,40);
  \node[text=figamber] at (68,13) {$\e/3$};
  \begin{scope}[shift={(250,55)}]
    \draw[rule] (-73,0)--(73,0) (0,-49)--(0,49);
    \draw[hint] (0,0) circle[radius=32pt];
    \draw[hint] (32,0)--(32,32)--(0,32);
    \draw[hint] (-32,0)--(-32,-32)--(0,-32);
    \draw[figamber,dashed] (-32,-32)--(32,32);
    \foreach \j in {-32,32}{
      \fill[figteal] (\j,0) circle[radius=2.3pt];
      \fill[figamber] (\j-2,\j-2) rectangle (\j+2,\j+2);}
    \node[left=4pt,fill=white,text=figteal] at (-32,0) {$-\tfrac1{10}$};
    \node[right=4pt,fill=white,text=figteal] at (32,0) {$\tfrac1{10}$};
    \node[above right=2pt,text=figamber] at (32,32) {$\tfrac{1+i}{10}$};
    \node[below left=2pt,text=figamber] at (-32,-32) {$-\tfrac{1+i}{10}$};
    \node[above left=2pt] at (0,0) {$0$};
  \end{scope}
\end{tikzpicture}
\caption{The dots give the roots for $\e=3/100$. The squares give the roots for $\e=3i/50$, since $(1+i)^2/100=i/50$.}
\label{w11:fig:cycle}
\end{figure}

For $\e>0$, equality holds in \eqref{w11:eq:rate} at $k=1$ since $r(P_\e)^2=\e/3$. One moment gives just one exponent. For the operators of Theorem~\ref{w11:thm:positive}, arbitrarily late positive moments let us choose $1/(k+1)<\alpha$ for any $\alpha>0$.

\par

\section{Complex directions}
The assertion about infinitely many spectral values also follows from \cite[Theorem 6.3(ii)]{w11:B} under weaker decay. The circle estimate below controls small complex parameters.

\begin{theorem}\label{w11:thm:complex}
The stage tolerances can be chosen so that Theorem~\ref{w11:thm:main} holds and, for each fixed nonzero $x\otimes g$ as above, every $\e\ne0$ gives infinitely many distinct nonzero eigenvalues of $P=A+\e x\otimes g$. For $M(R)=\max_{|z|=R}|F(z)|$ and $M(R)=1/|\e|$, one has
\[
 \log(1/r(P))\sim\log R=o(\log(1/|\e|))\qquad(|\e|\downarrow0)
\]
uniformly in the argument of $\e$. Both limits in \eqref{w11:eq:rate} hold with $|\e|$ in place of $\e$.
\end{theorem}
\begin{proof}
Starting with $d_0=1$, the next size $d_{n+1}=d_n+1+d_n\max(2,d_n)$ is fixed before the perturbation. We impose the additional condition $2d_n\delta_{n+1}\le e^{-d_{n+1}^3}$. All earlier upper bounds survive. For $d_n\le k<d_{n+1}$, \eqref{w11:eq:power} gives $\N{T^k}_\E\le\N{T^{d_n}}_\E\le e^{-k^3}$. The same holds for $S,U$, so $|a_k|\le C e^{-k^3}$ for a constant depending on the pair.

For large $R$, put $L=\log R$, $s=R\exp(L^{3/4})$, and $N=\lceil6\sqrt L\rceil$. The Taylor polynomial $Q$ of $F$ through degree $N$ is nonzero for large $R$ by \eqref{w11:eq:moments}. Since $\log(2s)\le N^2/8$, on $|z|\le2s$ the remainder is bounded by $C\sum_{k\ge N}e^{-k^3+(k+1)N^2/8}\le C/(1-e^{-1})=:B$. Also $M(s)\ge(s/R)M(R)$ by the maximum principle for $F(z)/z$.

Of the $N+1$ radii $s+js/N$, $0\le j\le N$, at least one, say $\rho$, is at distance at least $s/(4N)$ from every root modulus of $Q$ (Figure~\ref{w11:fig:circle}). For $|z|=\rho$, $|w|=s$, and any root $b$, the triangle inequality gives $|w-b|\le |z-b|+3s\le20N|z-b|$. Factoring $Q$ and maximizing over $w$ gives
\[
 \min_{|z|=\rho}|F(z)|\ge(20N)^{-N}(M(s)-B)-B>2M(R),
\]
since $N\log(20N)=o(L^{3/4})$. By \eqref{w11:eq:moments} and Cauchy's estimates, $M(R)$ dominates every fixed power of $\rho$ as $\log\rho\sim\log R$.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[plate]
  \node[panel] at (90,106) {Exclusion by one root};
  \node[panel] at (275,106) {Separation on $|z|=\rho$};
  \fill[figsand] (52,40) rectangle (82,56);
  \draw[figamber] (52,40) -- (52,56) (82,40) -- (82,56);
  \draw (-11,48) -- (191,48);
  \foreach \x in {0,60,120,180} {
    \draw (\x,45) -- (\x,51);
    \fill[figink] (\x,48) circle[radius=1.6pt];}
  \node[below] at (0,41) {$r_{j-1}$};
  \node[below] at (60,38) {$r_j$};
  \node[below,text=figteal] at (120,40) {$\rho=r_{j+1}$};
  \node[below] at (180,41) {$r_{j+2}$};
  \draw[rule] (120,55) -- (120,74) (180,55) -- (180,74);
  \draw[measure] (120,70) -- (180,70) node[midway,above=2pt] {$s/N$};
  \draw[figamber,line width=.85pt] (67,48) -- (67,65) node[above=1pt,text=figamber] {$|b|$};
  \draw[figamber,line width=1.1pt] (65,46) -- (69,50) (65,50) -- (69,46);
  \draw[rule] (52,38) -- (52,16) (82,38) -- (82,16);
  \draw[measure] (52,19) -- (82,19) node[midway,below=2pt] {$s/(2N)$};
  \fill[figteal] (120,48) circle[radius=3pt];
  \begin{scope}[shift={(274,47)}]
    \draw[marker] (0,0) circle[radius=43pt];
    \draw[hint] (0,0) circle[radius=23pt];
    \draw (0,0) -- (112:43) node[pos=.33,left=1pt] {$\rho$};
    \draw[figamber] (0,0) -- (23,0);
    \draw[figamber,line width=.9pt] (23,0) -- (112:43) node[midway,sloped,above=1pt,text=figamber,fill=white,inner sep=.9pt] {$|z-b|$};
    \fill[figink] (0,0) circle[radius=1.3pt] node[below left] {$0$};
    \fill[figteal] (112:43) circle[radius=2pt] node[above left=1pt,text=figteal] {$z$};
    \fill[figamber] (23,0) circle[radius=2pt] node[below right=1pt,text=figamber] {$b$};
    \node[below,text=figamber] at (12,-1) {$|b|$};
  \end{scope}
\end{tikzpicture}
\caption{Each root modulus excludes at most one of the $N+1$ radii $r_j=s+js/N$. Since $\deg Q\le N$, some $\rho$ remains. On $|z|=\rho$, we have $|z-b|\ge\bigl|\rho-|b|\bigr|\ge s/(4N)$ for every root $b$.}
\label{w11:fig:circle}
\end{figure}

If $F$ omitted $c$ for $|z|\ge d\ge1$, apply the maximum principle to $(z/d)^m/(F(z)-c)$ on $d\le |z|\le\rho$. On the inner circle, the bound is independent of $m$. For each $m$, we can choose $\rho>2d$ so large that the outer bound is at most one. Evaluation at $2d$ gives a contradiction as $m\to\infty$. Take $c=1/\e$ in \eqref{w11:eq:res}.

\par
Finally, $M$ is continuous, strictly increasing, and unbounded. For $M(R)=1/|\e|$, no solution has modulus less than $R$. At least one has modulus at most $\rho$, since otherwise $1/(F-1/\e)$ would have modulus smaller on that circle than at zero. Hence $1/(2s)\le r(P)\le1/R$. In particular
\[
 0\le\log(1/r(P))-\log R\le(\log R)^{3/4}+\log 2.
\]
For each $k$ with $a_k\ne0$, we have $M(R)\ge |a_k|R^{k+1}$. Such $k$ are unbounded, so $\log R=o(\log M(R))$. This proves both limits uniformly in $\arg\e$.
\end{proof}

\worked{schedule}{What one stage controls}
The first three stage sizes are $1,4,21$. Taking $n=1$ gives $8\delta_2\le e^{-21^3}$. Thus a single choice of $\delta_2$ controls all powers from four through twenty. At $k=7$, we have
\[
 \N{T^7}_\E\le\N{T^4}_\E\,\N T_\E^3\le e^{-9261}\le e^{-343}.
\]
The size of the \emph{next} stage enters because the exponent $k^3$ grows throughout this interval.

\worked{radius}{Five trial radii}
In Figure~\ref{w11:fig:circle}, the shaded interval has half the grid spacing. For example, take $s=8$, $N=4$, and $Q(z)=z(z-8)(z+10)(z-14i)$. The grid is $8,10,12,14,16$, and the root moduli are $0,8,10,14$. Both $12$ and $16$ work. At $\rho=12$, every root is at least two units from the circle, while $s/(4N)=1/2$ suffices.

In general, $|z-b|\ge s/(4N)$ gives $3s\le12N|z-b|$. Thus $|w-b|\le(1+12N)|z-b|\le20N|z-b|$. Multiplying over at most $N$ roots, counted with multiplicity, explains the factor $(20N)^N$.

\stephead{Translating back to the spectrum}
Let $z_*$ be a solution of smallest modulus to $F(z)=1/\e$. The proof gives $R\le|z_*|\le\rho$. Other solutions may lie much farther out. By \eqref{w11:eq:res}, taking reciprocals makes $\lambda_*=1/z_*$ an eigenvalue of largest modulus, as in Figure~\ref{w11:fig:inverse}.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[plate]
  \node[panel] at (64,115) {Nearest solution};
  \node[panel] at (247,115) {Largest modulus};
  \foreach \d in {64,247}{
    \begin{scope}[shift={(\d,53)}]
      \fill[figsea,even odd rule] (0,0) circle[radius=46pt] (0,0) circle[radius=23pt];
      \draw[rule] (-53,0)--(53,0) (0,-51)--(0,51);
      \draw[figteal,line width=.8pt] (0,0) circle[radius=46pt];
      \draw[figteal,dashed,line width=.65pt] (0,0) circle[radius=23pt];
      \fill[figink] (0,0) circle[radius=1.1pt];
    \end{scope}}
  \begin{scope}[shift={(64,53)}]
    \draw[figink] (0,0)--(42:36);
    \fill[figink] (42:36) circle[radius=2pt] node[above left=1pt] {$z_*$};
    \node[above] at (-12,1) {$R$};
    \node[above] at (-35,1) {$\rho$};
    \node at (0,-62) {$R\le |z_*|\le\rho$};
  \end{scope}
  \draw[dir] (126,53)--(184,53) node[midway,above=4pt] {$z\mapsto1/z$};
  \begin{scope}[shift={(247,53)}]
    \draw[figink] (0,0)--(-42:29.389);
    \fill[figink] (-42:29.389) circle[radius=2pt] node[below left=2pt] {$\lambda_*$};
    \node[above] at (-11.5,0) {$1/\rho$};
    \node[above] at (-34,0) {$1/R$};
    \node at (0,-62) {$1/\rho\le r(P)\le1/R$};
  \end{scope}
\end{tikzpicture}
\caption{Reciprocation exchanges the inner and outer radii and reverses the argument. The shaded annuli locate the two extremal points. The drawing is schematic.}
\label{w11:fig:inverse}
\end{figure}

The logarithmic width of the second annulus is $\log(\rho/R)\le(\log R)^{3/4}+\log 2$. Dividing by $\log R$ makes this relative error tend to zero. Only $|1/\e|$ enters the comparison on the outer circle, so the estimate is uniform in phase.

\par
The restriction to $X'$ matters. If order continuity fails, choose a nontrivial closed invariant subspace $M$, a nonzero vector in $M$, and a nonzero continuous functional vanishing on $M$. All corresponding moments vanish. The rank-one factorization then gives no nonzero spectrum.

\worked{infty}{A functional that misses every iterate}
Return to the unit interval and take the faster operator $T$ on complex $\Lip$. Set $f=\one_{(0,1/2)}$ and put
\[
 M=\overline{\spn\{T^k f:k\ge0\}}^{\,\N{\cdot}_\infty}.
\]
This space contains $f$ and is $T$-invariant. It is separable, so the interval indicators in Worked example~\ref{w11:ex:tail} show that it is proper. Equation~\eqref{w11:eq:tails} makes $M$ weak-star dense.

Choose $h\notin M$. By Hahn--Banach, there is a continuous linear functional $\ell$ on $\Lip$ with $\ell(h)=1$ and $\ell|_M=0$. If $\ell$ were integration against some $g\in L^1$, weak-star density would force $\ell=0$. Thus the two kinds of tests give different answers on the very same orbit. For this $\ell$, the entire function in the rank-one calculation is
\[
 F_\ell(z)=\sum_{k\ge0}\ell(T^k f)z^{k+1}=0.
\]
It never takes the value $1/\e$ for $\e\ne0$. Hence $T+\e f\otimes\ell$ has no nonzero spectral value. For a nonzero integral test, Theorem~\ref{w11:thm:complex} gives infinitely many eigenvalues.

For clarity, keep $T$, $f$, and $\e\ne0$ fixed and write $P_\phi=T+\e f\otimes\phi$.
\begin{center}
\small
\renewcommand{\arraystretch}{1.4}
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lll@{}}
\hline
\textit{Test $\phi$} & \textit{Indices with $\phi(T^k f)\ne0$} & \textit{Nonzero spectrum of $P_\phi$}\\
\hline
$\p{\cdot}g$, $0\ne g\in L^1$ & Infinitely many & Infinitely many eigenvalues\\
$\ell$ as above & None & Empty\\
\hline
\end{tabular}
\end{center}

\subsection*{Real and complex spaces}
We construct $X'$ from the integral pairing and treat real spaces as the real-valued parts of their complexifications.

\KMfinish
\KMstart{12}
\def\KMchap{12}\def\KMguide{kmpart4}\def\KMpart{IV}\def\KMrunning{Spectral prescription on the half-line}\def\KMbridge{A rank-one perturbation can create infinitely many eigenvalues. On the half-line we reverse the question. Given the perturbation and admissible spectral data, can we construct a quasinilpotent operator with the required cyclicity whose perturbation realizes those data?}
\def\chaptername{Chapter 12\space\textperiodcentered\space\S}
\KMarticle
\KMreset{corollary}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother


\definecolor{FigInk}{gray}{0}
\definecolor{FigMid}{gray}{0.2039}
\definecolor{FigLine}{gray}{0.5451}
\colorlet{FigSea}{KMteal}
\colorlet{FigRust}{KMrust}
\colorlet{FigPale}{KMmist}
\colorlet{FigMint}{KMmint}
\colorlet{FigPeach}{KMsand}
\tikzset{
 paper diagram/.style={x=1pt,y=1pt,draw=FigInk,text=FigInk,
   line cap=round,line join=round,line width=.6pt,
   font=\footnotesize,inner sep=1.6pt,outer sep=0pt,
   >={Stealth[length=4.7pt,width=4pt]}},
 note/.style={font=\sffamily\footnotesize,text=FigMid},
 tag/.style={font=\sffamily\bfseries\footnotesize,text=FigInk},
 axis/.style={draw=FigMid,line width=.52pt,->},
 guide/.style={draw=FigLine,line width=.48pt},
 trace/.style={draw=FigMid,dash pattern=on 2.2pt off 2.2pt},
 sea/.style={draw=FigSea,fill=FigMint,line width=.85pt},
 rust/.style={draw=FigRust,fill=FigPeach,line width=.85pt},
 patharrow/.style={draw=FigSea,line width=1.05pt,->}
}
\renewcommand{\topfraction}{.90}
\renewcommand{\bottomfraction}{.80}
\renewcommand{\textfraction}{.12}
\setlength{\textfloatsep}{13pt plus 3pt minus 3pt}
\setlength{\intextsep}{13pt plus 3pt minus 3pt}

\setlength{\emergencystretch}{1.7em}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N_0}
\newcommand{\sn}[1]{\lVert #1\rVert_{\mathrm e}}
\newcommand{\nn}[1]{\lVert #1\rVert}
\newcommand{\pa}[2]{\langle #1,#2\rangle}
\newcommand{\one}{\chi}
\newcommand{\av}{\mathbb E}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\capspace}{L^1\cap L^\infty}
\newcommand{\sumspace}{L^1+L^\infty}
\newcommand{\slot}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\title[Rank-one spectral prescription on the half-line]{Rank-one spectral prescription and cyclicity\\
on the half-line}
\author{Komorebi P.}
\date{December 19, 2026}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother

\KMbegin

\hypertarget{work12}{}\label{work12}\pdfbookmark[1]{12. Rank-one spectral prescription and cyclicity on the half-line}{workmark12}

\maketitle
\begin{abstract}
We construct one quasinilpotent operator on the half-line that acts
consistently on every fully symmetric Banach function space. Every
nonzero vector is cyclic for the integral duality, with norm cyclicity
when the norm is order continuous. Given a rank-one map with
both factors in $L^1\cap L^\infty$, we prescribe the nonzero spectrum
after perturbation, its algebraic multiplicities, and finitely many
moments. At every other nonzero coupling, we obtain arbitrarily large
clusters of simple eigenvalues along a common subsequence of prescribed
disks approaching zero. The resulting eigenspaces yield a common
family of hyperinvariant half-spaces. The proof combines the determinant construction
of Kmita and Lizama with a rearrangement estimate and a local argument
for the logarithm of the determinant.
\end{abstract}

\section{The simultaneous prescription problem}
Suppose that a rank-one perturbation of a quasinilpotent operator is
again quasinilpotent. Must the original operator have a nontrivial
closed invariant subspace? This is Tcaciuc's second question
\cite[\S4]{w12:tc}. Kmita and Lizama \cite[Theorem A]{w12:kl} answer it
negatively on a complex, separable, infinite-dimensional Hilbert space.
We ask how much of their spectral prescription can be realized by a
single operator as the ambient norm varies.

We work over $\C$. Our function spaces are on $(0,\infty)$ with
Lebesgue measure unless another domain is specified. Write $X'$ for
the integral associate of $X$ and
$\pa{x}{y}=\int xy$ for the bilinear pairing. We use $e\otimes g$
for $x\mapsto e\pa{x}{g}$. An operator on $\sumspace$ is called
consistent when its bounded actions on the two endpoints agree on
their intersection. Transposes are taken for the bilinear pairing.
A multiset $\Lambda$ in $\C\setminus\{0\}$ is admissible if, for every
$r>0$, it has only finitely many entries of modulus at least $r$.

The basic tension already appears for a single projection $F$.
We want $T+F$ to have no nonzero spectrum, yet $T+\alpha F$ should
have many simple eigenvalues near zero for every $\alpha\ne0,1$.
The scalar determinant separates these tasks. Its zeros specify the
spectrum at one coupling. A zero-free factor controls its other
level sets. We will vary this factor while keeping a finite list of
Taylor coefficients fixed.

\begin{theorem}\label{w12:main}
Fix nonzero $e,g\in\capspace$, put $F=e\otimes g$, and prescribe an
admissible multiset $\Lambda$ and $c_1,\ldots,c_N\in\C$, $N\ge0$.
There is a consistent operator $T$ with a consistent transpose such
that $\pa{T^je}{g}=c_j$ for $1\le j\le N$. On every fully symmetric
Banach function space $X$, the following conclusions hold.
\begin{enumerate}
\item $\sigma_X(T)=\{0\}$. The spectrum of $T+F$ consists of zero
and the entries of $\Lambda$. Each nonzero point has geometric
multiplicity one and algebraic multiplicity given by $\Lambda$.
\item For each $x\in X\setminus\{0\}$ and $k\ge0$, the span of
$\{T^j x:j\ge k\}$ is dense for $\sigma(X,X')$. The same assertion
holds for $T^\top$ on $X$. If $X$ has an order-continuous norm, both
assertions hold in norm.
\item For each $\alpha\in\C\setminus\{0,1\}$, the operator
$T+\alpha F$ has infinitely many algebraically simple nonzero
eigenvalues in every open sector with vertex zero.
\end{enumerate}
\end{theorem}

The following quantitative form of the last assertion allows a
countable list of additional requests, fixed before we construct $T$.

\begin{theorem}\label{w12:clusters}
In Theorem~\ref{w12:main}, prescribe countably many sequences
$(U_{l,j},q_{l,j})_{j\ge1}$. Each $U_{l,j}$ is a nonempty open disk
whose closure avoids zero. We assume that $\sup_{w\in U_{l,j}}|w|\to0$ as
$j\to\infty$ for fixed $l$ and that $q_{l,j}$ is a positive integer.
For each $l$, we can select a subsequence $j_1<j_2<\cdots$ such that,
for each compact $K\subset\C\setminus\{0,1\}$, all sufficiently large
$n$ satisfy
\[
 \#\{\text{simple eigenvalues of }T+\alpha F\text{ in }U_{l,j_n}\}
 \ \ge\ q_{l,j_n}\qquad(\alpha\in K).
\]
The subsequence is common to all $X$ and $K$.
\end{theorem}
Figure~\ref{w12:fig:sector} shows how the disk counts can be used inside a
single sector.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[paper diagram]
\fill[FigPale] (16,0)--(265,47)--(265,-47)--cycle;
\draw[FigMid] (265,47)--(16,0)--(265,-47);
\draw[trace] (16,0)--(268,0);
\draw[axis] (16,-17)--(16,38) node[above] {$\operatorname{Im}\lambda$};
\draw[axis] (265,0)--(302,0) node[right] {$\operatorname{Re}\lambda$};
\fill[FigInk] (16,0) circle (1.7pt);
\node[below left] at (14,-2) {$0$};
\node at (243,31) {$V$};
\foreach \x/\r in {53/5.5,102/12,197/26}
  \draw[sea] (\x,0) circle (\r pt);
\foreach \x/\y in {51/1.6,55/-1.6,96/3,100/-5,108/3,
  179/5,189/-11,193/13,199/1,208/15,212/-8}
  \fill[FigRust] (\x,\y) circle (1.6pt);
\draw[guide] (53,-6)--(53,-22);
\draw[guide] (102,-13)--(102,-28);
\draw[guide] (197,-27)--(197,-40);
\node[below] at (53,-22) {$U_{l,j_{n+2}}$};
\node[below] at (102,-28) {$U_{l,j_{n+1}}$};
\node[below] at (197,-40) {$U_{l,j_n}$};
\draw[patharrow] (169,37)--(60,19);
\node[note,rotate=9.4,above] at (114,29) {increasing index};
\end{tikzpicture}
\caption{Three selected disks approaching zero in a sector $V$.
For one fixed coupling, the dots illustrate lower bounds of six,
three, and two simple eigenvalues, read from right to left. The disks
are chosen before the coupling.}\label{w12:fig:sector}
\end{figure}

\begin{corollary}\label{w12:gauge}
For any countable family of positive nondecreasing functions
$b:(0,\infty)\to(0,\infty)$, we can also arrange that
\[
 \sum_{\substack{\lambda\in V\\
 \lambda\ \mathrm{simple\ for}\ T+\alpha F}} b(|\lambda|)=\infty
\]
for every such $b$, every open sector $V$ with vertex zero, and
every $\alpha\ne0,1$. In particular, we can obtain divergence for every
power $b(t)=t^p$, $p>0$.
\end{corollary}
\begin{proof}
Add a sequence for every pair consisting of a gauge and a sector
from a countable angular base. Choose pairwise disjoint disks that approach zero
within that sector. In each disk $U$, request at least
$\lceil1/b(\inf_{w\in U}|w|)\rceil$ points. Each selected disk
contributes at least one. Include all positive integer powers and
compare on $(0,1)$.
\end{proof}

For the empty multiset, the same pair answers Question 2 negatively
on every $L^p$, $1\le p<\infty$. On $L^\infty$, the density in the
theorem is weak-star. The case $e=g=\one_{[0,1)}$ gives the familiar
projection onto the constants on the first unit interval, extended
by zero. Replacing $g$ by $\one_{[1,2)}$ gives $F^2=0$. In this case,
one can prescribe the first nonzero return $FT^kF=F$ at any $k\ge1$
by setting $c_j=0$ for $1\le j<k$ and $c_k=1$.
Figure~\ref{w12:fig:rankone} compares these two maps on the same input.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[paper diagram]
\node[tag] at (44,93) {Input $x$};
\draw[sea] (10,24) rectangle (39,68);
\draw[rust] (39,24) rectangle (68,46);
\draw[axis] (6,24)--(82,24);
\draw[axis] (10,22)--(10,80);
\foreach \x/\t in {10/0,39/1,68/2}
  \node[below] at (\x,23) {$\t$};
\node at (24.5,46) {$2$};
\node at (53.5,35) {$1$};
\node[tag] at (151,93) {Read on};
\node[tag] at (228,93) {$Fx$};
\node[tag] at (301,93) {$F^2x$};
\draw[guide] (108,44)--(329,44);
\foreach \y/\j/\val/\res/\col in {66/0/2/2/FigSea,22/1/1/0/FigRust}{
  \draw[guide] (126,\y-8) rectangle (176,\y+8);
  \fill[\col] (126+25*\j,\y-8) rectangle (151+25*\j,\y+8);
  \draw[\col,->] (184,\y)--(198,\y);
  \draw[\col,->] (258,\y)--(271,\y);
  \foreach \x/\a in {228/\val,301/\res}{
    \draw[guide,fill=FigPale] (\x-23,\y-8) rectangle (\x+23,\y+8);
    \draw[guide] (\x,\y-8)--(\x,\y+8);
    \node at (\x-11.5,\y) {$\a$};
    \node at (\x+11.5,\y) {$0$};
  }
}
\node[note,below] at (151,57) {$[0,1)$};
\node[note,below] at (151,13) {$[1,2)$};
\draw[trace] (99,5)--(99,100);
\end{tikzpicture}
\caption{Both maps integrate $x$ over the marked interval and
place that value on $[0,1)$. The cells give the values on the
two unit intervals. Applying each map a second time leaves the
top row unchanged and sends the bottom row to zero.}\label{w12:fig:rankone}
\end{figure}

\slot{Relation to earlier constructions}
Kmita and Lizama prove the Hilbert-space prescription and divergence
for simple eigenvalues in \cite[Theorem A and \S8]{w12:kl}. We use their infinite shift
models, finite coupling, and logarithmic correction. The splitting
polynomials go back to \cite[\S3]{w11:Claude}. We prove estimates in the
two endpoint norms and adapt the half-line embedding of \cite[\S5]{w11:K}.
For the averaging argument, we use the rearrangement test of \cite{w11:UT}
as developed in \cite[\S\S2--3]{w12:full}. A local
change of variable in the last logarithmic correction allows us to
count simple eigenvalues inside the prescribed disks. This argument
uses only a local logarithm of the factor carrying $\Lambda$.

\slot{Why the rate of decay matters}
The bound $\nn{T^k}\le e^{-k^3}$ in a fast-decay construction such as
\cite{w11:K} would make $1-z\varphi((I-zT)^{-1}x)$ entire of order zero.
Indeed, on $|z|=r>1$, the $k$th term of the resolvent series is bounded by
$\exp(-k^3/2+C(\log r)^{3/2})$, as we see by maximizing $t\log r-t^3/2$.
A zero-free determinant would be constant by Hadamard factorization.
All moments would vanish, contradicting norm cyclicity for nonzero
$x,\varphi$. We will control powers at a sparse sequence of indices.

\section{Two endpoint norms and one pairing}
We use the bilinear integral, with sums for counting measure. Put
\[
 \sn B=\max(\nn B_{1\to1},\nn B_{\infty\to\infty}),\qquad
 J(x,y)=\int_0^\infty x^*(t)y^*(t)\,dt ,
\]
where stars mean decreasing rearrangements of moduli. Matrices use the
larger of the absolute row and column sum bounds. On sequences, $J$
is a sum, equivalently the supremum of all finite matched sums
$\sum_i|x_{a_i}y_{b_i}|$ with no repetition on either side. This follows by
sorting finite samples and taking suprema. In particular, the sequence
functional is lower semicontinuous for coordinate convergence.
The finite calculation in Figure~\ref{w12:fig:matching} illustrates why we
allow independent permutations of the two samples.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[paper diagram]
\foreach \dx/\titletext in {0/Original order,174/Decreasing order}{
  \begin{scope}[xshift=\dx pt]
    \node[tag] at (83,91) {\titletext};
    \draw[guide] (20,45)--(150,45);
    \node[left] at (18,61) {$|x|$};
    \node[left] at (18,28) {$|y|$};
  \end{scope}}
\draw[guide] (161,0)--(161,91);
\foreach \x/\a/\b in {40/2/5,84/4/1,128/1/3,214/4/5,258/2/3,302/1/1}{
  \draw[sea] (\x-10,47) rectangle (\x+10,47+6*\a);
  \draw[rust] (\x-10,43) rectangle (\x+10,43-6*\b);
  \node[above] at (\x,47+6*\a) {$\a$};
  \node[below] at (\x,43-6*\b) {$\b$};}
\node at (83,-9) {$2\cdot5+4\cdot1+1\cdot3=17$};
\node at (257,-9) {$4\cdot5+2\cdot3+1\cdot1=27$};
\end{tikzpicture}
\caption{Each column pairs two moduli. Sorting both samples in
the same order gives the largest matched sum, here $J(x,y)=27$.}\label{w12:fig:matching}
\end{figure}

For a consistent endpoint contraction $B$ on $L^1+L^\infty$,
\begin{equation}\label{w12:ep}
 \int_0^t(Bx)^*\le\int_0^t x^*,\qquad
 J(Bx,y)\le J(x,y),\qquad |\pa{Bx}y|\le J(x,y).
\end{equation}
Indeed, clipping $x$ gives the first right-hand side as
$\inf_{x=a+b}(\nn a_1+t\nn b_\infty)$, with cutoff $x^*(t)$.
Apply this to each decomposition. The layer-cake formula for $y^*$ gives the second
inequality, and the Hardy--Littlewood inequality \cite[Theorem~2.4]{w11:addAPesa2020} gives the third. The same proof works for
counting measure. We use the usual fully symmetric spaces
$L^1\cap L^\infty\hookrightarrow X\hookrightarrow L^1+L^\infty$ in which
the first inequality forces $\nn{Bx}_X\le\nn x_X$.
\par\par\Needspace{4\baselineskip}
Figure~\ref{w12:fig:clipping} illustrates the clipping argument.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[paper diagram,yscale=.84]
\foreach \off/\heading in {0/Initial integral,177/Clipping at height $3$}{
  \begin{scope}[shift={(\off,0)}]
    \node[tag] at (72,97) {\heading};
    \fill[FigPale] (17,15)--(17,80)--(55,80)--(55,54)--(93,54)
      --(93,28)--(131,28)--(131,15)--cycle;
    \ifnum\off=0
      \fill[FigMint] (17,15)--(17,80)--(55,80)--(55,54)--(74,54)--(74,15)--cycle;
      \node[text=FigSea] at (43,34) {$13/2$};
    \else
      \fill[FigMint] (17,15) rectangle (74,54);
      \fill[FigPeach] (17,54) rectangle (55,80);
      \draw[FigRust,dashed] (17,54)--(55,54);
      \node[text=FigRust] at (36,67) {$2$};
      \node[text=FigSea] at (45.5,34) {$9/2$};
    \fi
    \draw[axis] (17,12)--(17,88);
    \draw[axis] (14,15)--(149,15);
    \draw[FigInk,line width=1pt] (17,80)--(55,80)--(55,54)--(93,54)
      --(93,28)--(131,28)--(131,15);
    \draw[FigSea,dashed] (74,15)--(74,61);
    \foreach \j in {1,3,5} \node[left] at (16,15+13*\j) {$\j$};
    \foreach \j in {0,1,2,3} \node[below] at (17+38*\j,14) {$\j$};
    \node[text=FigSea,above] at (81,61) {$t=3/2$};
  \end{scope}
}
\end{tikzpicture}
\caption{For unit steps of heights $5$, $3$, and $1$, the area up to
$t=3/2$ is $13/2$. Clipping at $3$ splits it into an excess of $2$
and a rectangle of area $3t=9/2$.}\label{w12:fig:clipping}
\end{figure}

We give $X'$ the norm $\sup_{\nn v_X\le1}\int|vy|$ at $y$ and
include precisely the measurable functions for which it is finite.
If $x\in X$ and $y\in X'$, then $J(x,y)\le\nn x_X\nn y_{X'}$.
To see this, approximate $x^*,y^*$ from below on bounded intervals by
decreasing step functions on a common uniform mesh. For the second step
function, choose nested sets in the original space having the corresponding
cumulative measures and attaining the indicated lower heights of $|y|$
up to an arbitrarily small loss. Choose the sets in order of decreasing height,
using nonatomicity to fill ties. On successive differences, put the heights
of the first step function. This test has norm at most $\nn x_X$.
Pass to the limit. Testing indicators of sets of measure one also gives
$y\in L^1+L^\infty$. When $X$ has an order-continuous norm, $X^*=X'$ under this
pairing. Indeed, on each finite interval, a functional restricted to indicators
defines an absolutely continuous, countably additive measure
of finite variation by order continuity and by testing finite partitions
with phases. Its compatible Radon--Nikodym densities represent it on
simple functions. Truncation, approximation by simple functions, and
tests with phases give the associate bound and the representation on $X$.

\slot{Aim of the construction}
The matrices below have uniformly bounded absolute row and column
sums. For such a matrix, we multiply the bound for $J$ by
the endpoint norm.
We will separate \emph{every} nonzero pair in $L^1+L^\infty$ with finite
$J$ by a polynomial in $T$ vanishing at zero. The finite step needs a
compact set of pairs independent of the eventual function space. We first
prove a shift lemma that will let us separate the pairs in this set.

\section{Weighted shifts with a bounded test sequence}
Fix an integer block size $p\ge1$. Write $f_i$ for the
coordinate vectors, $i\ge0$. Use the forward shift $Bf_i=\gamma_i f_{i+1}$
of \cite[\S4]{w12:kl}, with internal weights one and weights
$\lambda_j=b a_j\exp(4/(j+1))$ at $i=jp+p-1$, except for finitely
many replacements by arbitrary positive weights. Here $b>0$, and $a_j\downarrow0$ with
$a_j\ge1/(j+1)$. Write $\Gamma(i,k)=\prod_{r<k}\gamma_{i+r}$.
The power $B^p$ is approximable in endpoint norm by finite matrices,
since its weights tend to zero. We obtain $\sn{B^k}^{1/k}\to0$ by taking
successive products of the weights of $B^p$.
Figure~\ref{w12:fig:shift} tracks one coordinate through two successive
applications of $B^p$.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[paper diagram]
\foreach \i/\start in {0/0,1/110,2/220}{
  \fill[FigPale,rounded corners=2pt] (\start,4) rectangle (\start+94,40);
  \node[note,below] at (\start+47,3) {block $\i$};}
\foreach \i/\x in {0/14,1/47,2/80,3/124,4/157,5/190,6/234,7/267,8/300}{
  \node at (\x,21) {$f_{\i}$};}
\foreach \x in {14,47,124,157,234,267}{
  \draw[->] (\x+8,21)--(\x+24,21);
  \node[above,font=\scriptsize] at (\x+16,22) {$1$};}
\foreach \x/\j in {80/0,190/1}{
  \draw[FigRust,line width=1.1pt,->] (\x+9,21)--(\x+35,21);
  \node[above,text=FigRust] at (\x+22,22) {$\lambda_\j$};}
\foreach \x/\j in {47/0,157/1}{
  \draw[patharrow] (\x+1.7,37) .. controls (\x+20,72) and (\x+90,72) .. (\x+108.3,37);
  \node[above,text=FigSea] at (\x+55,65) {$B^3 f_{\the\numexpr 1+3*\j\relax}
    =\lambda_\j f_{\the\numexpr 4+3*\j\relax}$};}
\draw[->] (309,21)--(322,21);
\node[right] at (323,21) {$\cdots$};
\end{tikzpicture}
\caption{The shift with $p=3$. Each three-step path crosses
exactly one block boundary and retains its position in the next block.
Only the boundary weight contributes to the product.}\label{w12:fig:shift}
\end{figure}

\begin{lemma}\label{w12:shift}
For a nonzero bounded sequence $w$, let $E_w$ be the completion of the
finite sequences under the norm $\nn v_w=J(v,w)$. If $v\in E_w$ has first nonzero
coordinate $s$, its polynomial orbit under $B$ has dense span in the
coordinate tail starting at $s$. If $J(v,w)<\infty$ for a bounded sequence
$v$ outside this completion, $B^p v$ still belongs to $E_w$.
\end{lemma}
\begin{proof}
The triangle inequality follows by taking suprema over finite matchings.
The norm controls $\nn v_\infty\nn w_\infty$, and the completion embeds
in $c_0$ since finite truncations are contractions converging strongly
to the identity there. All endpoint estimates pass to this norm by
\eqref{w12:ep}. Finite matrix approximation gives the last assertion.

Normalize $v_s=1$. In tail coordinates, the matrix whose $n$th column is
$B^nv/\Gamma(s,n)$ has ones on the diagonal. The entries below it are
\[
 v_{s+k}R(n,k),\quad
 R(n,k)=\frac{\Gamma(s+n,k)}{\Gamma(s,k)}
       =\frac{\Gamma(s+k,n)}{\Gamma(s,n)}
       \le C_s(1+\min(n,k))^{-3}.
\]
For the bound, suppose $n\ge k$ and set $u=\lfloor s/p\rfloor$
and $r=\lfloor k/p\rfloor$. The first $r$ numerator boundary factors have
indices shifted by at least $r$ from the denominator indices $u,\ldots,u+r-1$.
Monotonicity cancels the $a_j$ at a cost of at most one. The shifted sum of
reciprocals is at most one, and the unshifted sum is at least
$\log(1+r/(u+1))$. The possible extra denominator costs $O_s(1+r)$.
Finite changes cost a constant. This proves the bound as in \cite[Lemma 4.1]{w12:kl}.

For $k>n$, the corresponding part of column $n$ has norm at most
$C_s(1+n)^{-3}\nn v_w$ by symmetry. Coordinate evaluation costs at most
$1/\nn w_\infty$, so this part is a norm limit of finite-column operators.
For $1\le k\le n$, the $k$th subdiagonal has norm at most
$C_s\nn v_\infty(1+k)^{-3}$. The entries crossing a block boundary
on each fixed subdiagonal tend to zero. They give a norm limit of
finite matrices after summation. What remains off the diagonal acts
strictly within the original blocks, so its $p$th power is zero.
Figure~\ref{w12:fig:triangle} shows the three classes of entries.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[paper diagram,scale=.95]
\begin{scope}[shift={(14,106)}]
  \foreach \b in {0,3,6}
    \draw[guide,fill=FigPale] (11*\b-5.5,-11*\b+5.5)
      rectangle (11*\b+27.5,-11*\b-27.5);
  \foreach \i in {0,...,8}{
    \node[above] at (11*\i,6) {$\i$};
    \node[left] at (-6,-11*\i) {$\i$};
    \node at (11*\i,-11*\i) {$1$};
    \foreach \j in {0,...,8}{
      \ifnum\i>\j
        \ifnum\i>\numexpr 2*\j\relax
          \draw[FigMid] (11*\j,-11*\i) circle (2.1pt);
        \else
          \pgfmathtruncatemacro{\crosses}{int(\i/3)!=int(\j/3)}
          \ifnum\crosses=1
            \draw[rust] (11*\j-2,-11*\i-2) rectangle (11*\j+2,-11*\i+2);
          \else
            \fill[FigSea] (11*\j,-11*\i) circle (2.5pt);
          \fi
        \fi
      \fi
    }
  }
  \draw[guide] (-5.5,5.5) rectangle (93.5,-93.5);
\end{scope}
\node[tag,right] at (135,107) {Row $n+k$, column $n$};
\draw[FigMid] (143,81) circle (2.1pt);
\node[right] at (153,81) {$k>n$};
\draw[rust] (141,54) rectangle (145,58);
\node[right] at (153,56) {$1\le k\le n$, different blocks};
\fill[FigSea] (143,31) circle (2.5pt);
\node[right] at (153,31) {$1\le k\le n$, same block};
\end{tikzpicture}
\caption{Positions for $p=3$ and $s=0$. Only solid dots remain
below the diagonal after the outlined classes are removed.
This strictly triangular part has cube zero.}\label{w12:fig:triangle}
\end{figure}

Thus, on sufficiently late tails, the matrix is block diagonal up to
an arbitrarily small error. The finite geometric series for the inverse
of the block diagonal part gives a uniform bound.
The initial triangular matrix also has ones on its diagonal. Solving
first there and then on the tail proves invertibility on the tail
starting at $s$. Finite sequences are dense by definition, proving the claim.
\end{proof}

\section{An extension with endpoint estimates}
A model $(A,e,\psi)$ uses the shift above with $A=UBU^{-1}$, $e=Uf_0$,
$\psi$ a row in $\ell^1$, and $U,U^{-1}$ matrices of finite endpoint
norm preserving the head and tail at all sufficiently large cuts that
are multiples of $p$. At such a cut $m$, $a_m$ is the leading $m$-by-$m$
compression. The complementary tail is $A$-invariant, so compression
respects polynomials. The model determinant is
\[
 G(z)=1-z\psi((I-zA)^{-1}e)=1-\sum_{i\ge0}m_i z^{i+1},
 \qquad m_i=\psi(A^ie).
\]

Put $c_0=\pa{e}{g}$ for the prescribed factors of Theorem~\ref{w12:main}
and adjoin $c_{N+1}=1$ to ensure a nonzero row, even when all prescribed
moments vanish. Until the similarity argument at the end, the letters
$e,g$ will denote constructed factors with this same pairing.
By the Weierstrass product theorem, choose an entire function $\Omega$ with
$\Omega(0)=1$. Its zeros are the reciprocals of the entries of $\Lambda$, with
their multiplicities. Take $\Omega=1$ for the empty multiset.
Require $G=\Omega\exp u$ for a nonconstant polynomial $u$ with $u(0)=0$.
Start with $p=1$, $U=I$, and $G_0=\Omega\exp u_0$, where
\[
 u_0(z)=
 \left[\log\frac{1-\sum_{i=0}^{N+1}c_i z^{i+1}}{\Omega(z)}
 \right]_{\le N+2}+z^{N+3}.
\]
The brackets mean the Taylor polynomial of the logarithm with value
zero at zero. Thus $m_i=c_i$ for $0\le i\le N+1$.

For any nonnegative $\omega_j$ with $\omega_j^{1/j}\to0$, put
\begin{equation}\label{w12:weight}
 a_j=\max\big\{(j+1)^{-1},\,\sup_{i\ge\max(1,j)}\omega_i^{1/(2i)}\big\}.
\end{equation}
For $\omega_i=|m_i|$, use these weights with $b=1$. Then
$\psi(f_i)=m_i/\Gamma(0,i)$ is summable since its modulus is at most
$a_i^i$ for $i\ge1$.

\begin{lemma}\label{w12:ext}
Fix $0<\xi<1$, $0<b_*<B_*$, and a model. For arbitrarily large admissible
$m$, a new model $(S,he,\widetilde\psi)$ exists on blocks of size $d>m$
with distinguished positions $0,D-1$, where $D\ge3$. Set
$hu=[u]_0+[u]_{D-1}$ and $h^\flat v=(v_0+v_{D-1})/2$, with old vectors
padded by zeros. Write $\widehat a=I\otimes(a_m\oplus0_{d-m})$ and
$\Sigma=Q_{D-1}-Q_0$ for the difference of the position projections.
For some $\epsilon>0$, we have
\begin{equation}\label{w12:est}
 \sn{S-\widehat a}<\xi,\quad
 \sn{S^d/\epsilon-\Sigma\widehat a}<\xi,\quad
 \nn{\widetilde\psi-\psi_m^0 h^\flat}_1<\xi ,
\end{equation}
where $\psi_m^0$ is the old row after truncation and padding. All moments through index $N+1$
are unchanged. The increment of the exponent is
\begin{equation}\label{w12:increment}
 u_{\rm new}(z)-u(z)=\Xi(z^{-1},\eta(\rho z)^d),
 \qquad \Xi(s,v)=\sum_{j=1}^{J_0}B_j(s)v^j ,
\end{equation}
where $\Xi$ is a nonzero polynomial. We may impose any positive
upper bound on $\rho$. Once $\Xi$ and the positive parameters
$\rho,m,\eta$ are fixed, any sufficiently large integer $d$ works.
Every multiple of $d$ at least $Dd$ is admissible.
For some finite family $\mathcal R\subset z^d\C[z]$ with
$\sn{q(S)}\le1$ for $q\in\mathcal R$ and some $\mu>0$, we have
\begin{equation}\label{w12:sep}
 \max_{q\in\mathcal R}\re\pa{q(S)v}w\ge\mu
\end{equation}
whenever $J(v,w),\nn v_\infty,\nn w_\infty\le B_*$ and
$\nn{v_0}_\infty,\nn{w_{D-1}}_\infty\ge b_*$.
\end{lemma}

\begin{proof}
We adapt \cite[Proposition 4.3 and \S\S5--6]{w12:kl}. We give the estimates
because Hilbert norm bounds alone would not imply \eqref{w12:est}.
Figure~\ref{w12:fig:copies} records the two positions that carry the old
vector through this extension.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[paper diagram]
\draw[sea] (120,79) rectangle (174,97);
\draw[guide,fill=FigPale] (174,79) rectangle (200,97);
\node at (147,88) {$u$};
\node at (187,88) {$0$};
\node[note,right] at (208,88) {after padding};
\draw[patharrow] (138,77) .. controls (128,58) and (49,70) .. (40,46);
\draw[patharrow] (182,77) .. controls (192,58) and (271,70) .. (280,46);
\node[text=FigSea] at (160,62) {$h$};
\foreach \x in {0,240}{
  \draw[sea] (\x,24) rectangle (\x+54,44);
  \draw[guide,fill=FigPale] (\x+54,24) rectangle (\x+80,44);
  \node at (\x+27,34) {$u$};
  \node at (\x+67,34) {$0$};}
\foreach \x in {84,183}{
  \draw[guide,fill=FigPale] (\x,24) rectangle (\x+53,44);
  \node at (\x+26.5,34) {$0$};}
\node at (160,34) {$\cdots$};
\node[note] at (40,13) {position $0$};
\node[note] at (160,13) {interior positions};
\node[note] at (280,13) {position $D-1$};
\node[text=FigRust] at (40,-2) {$-1$};
\node at (160,-2) {$0$};
\node[text=FigSea] at (280,-2) {$+1$};
\node[left] at (11,-2) {$\Sigma$};
\end{tikzpicture}
\caption{The embedding $h$ copies the padded vector into the two
outer positions of the first $D$ blocks. The last row gives the
multipliers of $\Sigma$. The averaging map $h^\flat$ recovers $u$
on the old coordinates.}\label{w12:fig:copies}
\end{figure}

\slot{A finite coupling}
Write $a_0=a_m\oplus0_{d-m}$ temporarily. For any $u>0$, a sufficiently
small bound on $\sn{t-a_0}$ gives $\sn{t^k}\le C_u u^k$, uniformly in
$m,d$. Indeed, choose $k_0$ with $\sn{A^{k_0}}<u^{k_0}/2$, compress,
telescope the perturbation, and divide $k$ by $k_0$. Thus a fixed matrix
power series analytic near zero can be evaluated at $t$ with uniform
bounds by absolute convergence.

Take $0<\beta<\xi/32$, $\delta=\beta/32$, and a large $L\ge3$. Put
$\tau=\min(1/L,\delta/(1+\sn A))$. As in \cite[Lemma 5.1]{w12:kl},
choose $\sigma_0=-1$, $\sigma_{D-1}=1$, and $D\ge3L+3$, with interior moduli
at most $\tau$, so that $\prod_{i<D}(1-\sigma_i z)=1+O(z^L)$ and all prefix
products and their reciprocals are bounded by an absolute constant
$C_*$ on $|z|\le1/2$. Indeed, take an integer $\nu>2L\tau^{-L}$ and insert $\nu$
copies of the factors of the Taylor polynomial of $(1-z^2)^{-1/\nu}$
through degree $L-1$, padding with zeros. Nonconstant coefficients
are at most $1/\nu$. The sum of the moduli of the nonconstant terms
is at most $L\tau^{-L}/\nu<1/2$ on $|z|\le1/\tau$, so the roots lie
outside that disk. On $|z|\le1/2$, a complete copy differs from one
by at most $1/\nu$. A partial copy has at most $L$ factors, each
within $1/(2L)$ of one. These bounds control products and reciprocals
uniformly in $L$ and $\nu$.

For the forward $D$-shift $J_D$, set
\[
 Z_0(s)=s\operatorname{diag}(\sigma_i)+\delta J_D,\quad
 C(s)f_j=\delta^{-j}Z_0(s)^jf_0,\quad Z=C\delta J_DC^{-1}.
\]
Here $C$ is unit upper triangular. At position $(i,j)$, where $k=j-i\ge0$,
the entries of $C,C^{-1}$ are $(s/\delta)^k$ times the $z^k$ coefficients of
$\prod_{a\le i}(1-\sigma_a z)^{-1}$ and $\prod_{a<j}(1-\sigma_a z)$, respectively.
These follow by enumerating the diagonal moves and expanding
$\prod_{a<j}(Z_0-s\sigma_aI)f_0=\delta^j f_j$.
After substitution, the $k$th diagonal of either matrix has endpoint
norm at most $C_* C_{\delta/8}4^{-k}$, since each row and column
meets at most one block of a fixed diagonal.
Only the last column of $Z-Z_0$ can be nonzero. Its entry at $D-k$
is $-\delta(s/\delta)^k$ times the $z^k$ coefficient of
$\prod_{a\le D-k}(1-\sigma_a z)^{-1}$. For $1\le k<L$, this series
agrees through degree $k$ with the product of the omitted $k-1$
factors. Its coefficient at degree $k$ vanishes, leaving a summable tail.

Extend $C(t)$ by the identity on positions beyond the first $D$.
First take $L$ large and then take $\sn{t-a_0}$ small, so $\sn{Z(t)-Z_0(t)}<\delta$ and
\begin{equation}\label{w12:tails}
 \sn{Q_0C(t)Q_{\ge L}}\sn{C(t)^{-1}},
 \quad\sn{C(t)}\sn{Q_{<L+1}C(t)^{-1}Q_{D-1}}
 < b_*/(2B_*).
\end{equation}
Both restricted diagonals start at distances tending to infinity with $L$.
Set $h_0=f_0+f_{D-1}$ and $V(s)f_j=\delta^{-j}Z(s)^jh_0$ on the
first $D$ positions. As $V(0)$ is unit lower triangular, $V(t)$ and
its inverse have endpoint norms bounded by a fixed $C_V\ge1$.
Extend by the identity. On the first $D$ positions, $C^{-1}V$ commutes with
$J_D$ and is lower triangular, as is its inverse. Thus $V(t)$ and
$C(t)$ carry each position tail onto the same subspace.

Let $Wf_j=w_j f_{j+1}$ have weights $\delta$ up to $j=D-2$,
$0<w_{D-1}=b_0<\beta/C_V$, and $0<w_j\le\beta$ afterwards.
Then $Y=V(t)(W\otimes I)V(t)^{-1}$ differs from $\Sigma\widehat a$
by less than $\xi$ in endpoint norm. Its first square block is $Z(t)$.
The outgoing block costs at most $b_0 C_V$, and the tail costs at most
$\beta$. Inside, the cost is at most $3\delta+\sn{t-a_0}$.
Figure~\ref{w12:fig:windows} shows the two restrictions in \eqref{w12:tails}.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[paper diagram]
\foreach \off in {0,173}{
  \begin{scope}[shift={(\off,0)}]
    \fill[FigPale] (8,8)--(8,104)--(104,104)--(104,8)--cycle;
    \foreach \i in {0,...,11}{
      \fill[white] (8,96-8*\i) rectangle (8+8*\i,104-8*\i);
      \draw[guide] (8+8*\i,96-8*\i)--(104,96-8*\i);
      \draw[guide] (8+8*\i,96-8*\i)--(8+8*\i,104);
      \fill[FigMid] (12+8*\i,100-8*\i) circle (1.15pt);
    }
    \draw[guide] (8,104)--(104,104)--(104,8);
    \ifnum\off=0
      \node[tag] at (56,125) {$Q_0 C Q_{\ge L}$};
      \foreach \j in {3,...,11} \draw[sea] (8+8*\j,96) rectangle (16+8*\j,104);
      \node[above] at (12,105) {$0$};
      \node[above] at (36,105) {$3$};
      \node[above] at (100,105) {$11$};
      \node[left] at (7,100) {$0$};
      \draw[FigSea,->] (36,95)--(36,81);
      \node[text=FigSea] at (38,31) {$3-0=3$};
    \else
      \node[tag] at (56,125) {$Q_{<L+1} C^{-1} Q_{D-1}$};
      \foreach \j in {0,...,3} \draw[rust] (96,96-8*\j) rectangle (104,104-8*\j);
      \node[above] at (100,105) {$11$};
      \node[left] at (7,100) {$0$};
      \node[left] at (7,76) {$3$};
      \draw[FigRust,->] (95,76)--(41,76);
      \node[text=FigRust] at (38,31) {$11-3=8$};
    \fi
  \end{scope}
}
\end{tikzpicture}
\caption{For $L=3$ and $D=12$, the nearest selected blocks lie
three and eight steps from the dotted diagonal. In general,
the distances are $L$ and $D-1-L$, respectively.}\label{w12:fig:windows}
\end{figure}

\slot{Preserving the prescribed zero divisor}
Set $p_j(s)=h^\flat Z(s)^j h_0$ for $j<D$ and zero thereafter, where
$h^\flat$ averages the two end coordinates in the scalar case.
The polynomial $P(s,v)=\sum p_j(s)v^j$ satisfies
$P(0,v)=1+(\delta v)^{D-1}/2$. Choose $R>0$ so $|P-1|<1/2$
for $|s|\le R$ and $|v|\le4/\beta$.
Let $\Xi$ be the truncation of $\log P$ in $v$ through order $J_0\ge D$. Write
\[
 \exp\Xi(s,v)=\sum_{j\ge0}P_j(s)v^j,\qquad
 P_j(s)=\sum_k P_{jk}s^k .
\]
Then $P_j=p_j$ for $j\le J_0$, and all degrees in $s$ at $v^j$ are
at most $aj$ for $a=\max(1,\deg Z)$. This follows by multiplying
series. The same argument applies to $\Xi$. Since $B_{D-1}(0)=\delta^{D-1}/2$, the increment in \eqref{w12:increment} is nontrivial for large $d$. Uniform convergence bounds for the truncations
on $|v|\le2/\beta$, Cauchy's inequalities, and the power estimate for
$u=R/2$ give
\[
 |P_{jk}|\le C_1(\beta/2)^j R^{-k},\qquad
 \sn{P_j(t)}\le C_2(\beta/2)^j
\]
independently of $J_0,m,d$. Use provisional weights $w_j^0=\beta$
for $j\ge D$, retaining the earlier weights. Products
$W_j^0=\prod_{i<j}w_i^0$ satisfy $1/W_j^0\le C_W\beta^{-j}$.
Put $\kappa=\xi/(8C_V)$ and choose $J_0$ so that
$(\nn\psi_1+1)\sum_{j>J_0}C_2(\beta/2)^j/W_j^0<\kappa$.

\slot{The cut and its prolongation}
Fix $0<\rho<\min(R/2,\xi/8,1)$ small enough for all the preceding
bounds. Set $b_i=A^i e$ and let $l_m$ extract the coefficient of
$b_{m-1}$ in the initial orbit basis up to that index. Then
\[
 \nn{l_m}_1\nn{b_m}_\infty
 \le\sn{U^{-1}}\sn U\gamma_{m-1}\longrightarrow0
\]
on admissible cuts. Prolong $a_m$ to $t$ by adding the map
$\rho l_m/\nn{l_m}_1$ into the first new coordinate, shifting through
the new coordinates with weight $\rho$, and killing the last.
Thus $\sn{t-a_0}\le\rho$, and $t^d=0$. For $i<m$, we have $t^ie=b_i$,
and from $i=m$ to $d-1$, the successive new coordinates have factors
$\rho^{i-m+1}/\nn{l_m}_1$. Let $\chi(t^ie)=m_i$ on this basis. Then
\[
 \nn{\chi-\psi_m^0}_1\le
 \rho^{-1}\nn{\psi}_1\nn{l_m}_1\nn{b_m}_\infty
 \sum_{j\ge0}\rho^{-j}\sn{A^j}<\xi/4
\]
for all sufficiently large admissible $m$. Fix one such cut. For any
row $f$ on the new block, uniformly in $d$,
\begin{equation}\label{w12:coordinate}
 \nn f_1\le C_m\sum_{i<d}\rho^{-i}|f(t^ie)|.
\end{equation}

Let $\ell_d$ be the last orbit coordinate row. With $\epsilon=\eta\rho^d$, put
\[
 B_t=I\otimes t+\epsilon W\otimes(e\otimes\ell_d),\qquad
 S=V(t)B_tV(t)^{-1}.
\]
Every run of $d$ steps crosses exactly one block boundary, so $S^d=\epsilon Y$,
and $B_t^{dj+i}[e]_0=\epsilon^j W_j[t^ie]_j$ for $i<d$, where
$W_j=\prod_{r<j}w_r$. The first estimate of \eqref{w12:est} follows from
$\rho+C_V^2\eta\beta C_m\nn e_1<\xi$ by taking $\eta>0$ small enough
that this inequality and $\eta\beta<1$ both hold.
Here $V(t)$ commutes with $I\otimes t$, and \eqref{w12:coordinate}
controls the row norm of $\ell_d$.

For $d>m+aJ_0+N+2+\deg u$, prescribe
\[
 \widetilde G=G\exp\Xi(z^{-1},\epsilon z^d)
     =1-\sum_{n\ge0}\widetilde m_n z^{n+1}.
\]
The added exponent is a polynomial. Its $j$th group of terms lies
in degrees $[dj-aj,dj]$. These intervals are disjoint and start above
both $N+2$ and $\deg u$. We need
$\widetilde\psi=\Phi V(t)^{-1}$ with
$\Phi_j(t^ie)=\epsilon^{-j}\widetilde m_{dj+i}/W_j$.
We verify summability and closeness, retaining the order of choices in
\cite[Lemma 6.1]{w12:kl}.
Figure~\ref{w12:fig:bands} shows the gap between the prescribed coefficients
and the first possible change.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[paper diagram]
\draw[axis] (4,19)--(331,19);
\draw[rust] (19,22) rectangle (50,32);
\node[above,text=FigRust] at (34.5,34) {fixed};
\foreach \x/\n in {19/0,50/{N+2},115/d,211/{2d},307/{3d}}{
  \draw (\x,16)--(\x,22);
  \node[below] at (\x,15) {$\n$};}
\foreach \x/\w/\j/\lower in {115/12/1/{d-a},211/24/2/{2d-2a},307/36/3/{3d-3a}}{
  \draw[sea] (\x-\w,22) rectangle (\x,32);
  \draw[guide] (\x-\w,33)--(\x-\w,45);
  \node[above] at (\x-\w,46) {$\lower$};
  \node[above,text=FigSea] at (\x-\w,62) {$j=\j$};}
\draw[trace] (51,27)--(102,27);
\node[note] at (76,36) {gap};
\node[note,below] at (321,-1) {degree};
\end{tikzpicture}
\caption{Possible degrees of the first three groups in
$\Xi(z^{-1},\epsilon z^d)$. Each band runs from $dj-aj$ to $dj$.
Because the first band starts above $N+2$, multiplication by the
exponential preserves the moments through index $N+1$.}\label{w12:fig:bands}
\end{figure}

\slot{Summing the errors}
Use provisional products first, denoting the rows by $\Phi_j^0$.
Set $m_{-1}=-1$ and $m_n=0$ for $n<-1$. The errors in the orbit coordinates before division by
$W_j^0$ are
\[
 \Delta_{ji}=\sum_{l,k\ge0}P_{lk}\epsilon^{l-j}m_{(j-l)d+i+k}
          -\sum_{i+k<d}P_{jk}m_{i+k}.
\]
The first sum in this coefficient extraction is finite because $k\le al$.
Write $A_*=\sum_{l,k}\beta^{-l}|P_{lk}|\rho^k<\infty$ and
$U_t=\sum_{n\ge t}\rho^{-n}|m_n|$. Substitution of $\epsilon$ gives
\[
 \sum_{j\ge0,\,i<d}\beta^{-j}\rho^{-i}|\Delta_{ji}|
 \le A_*\left(U_d+\frac{\eta\beta}{1-\eta\beta}U_{-1}
             +\sum_{s\ge1}(\eta\beta)^{-s}U_{sd}\right).
\]
Indeed, when $l=j$, only terms with $i+k\ge d$ survive. For $l>j$, sum the geometric
factors $(\eta\beta)^{l-j}$. For $j-l=s>0$, the moment index
is at least $sd$. Entireness gives $U_t\le C_\omega\omega^t$ for any
$0<\omega<1$ and $t\ge0$. Choose $\eta$ small and then $d$ large.
Figure~\ref{w12:fig:errors} locates the three contributions to the bound.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[paper diagram]
\foreach \j in {0,...,6}{
  \node[left] at (20,97-13*\j) {$\j$};
  \node[above] at (28+13*\j,105) {$\j$};
  \foreach \k in {0,...,6}{
    \ifnum\j=\k
      \draw[FigMid,fill=FigPale] (21.5+13*\k,90.5-13*\j) rectangle ++(13,13);
      \fill[FigInk] (28+13*\k,97-13*\j) circle (1.55pt);
    \else
      \ifnum\j>\k
        \draw[sea] (21.5+13*\k,90.5-13*\j) rectangle ++(13,13);
      \else
        \draw[rust] (21.5+13*\k,90.5-13*\j) rectangle ++(13,13);
      \fi
    \fi
  }
}
\node at (11,112) {$j\backslash l$};
\draw[FigSea,line width=1.5pt,->] (28,71)--(80,19);
\node[tag,right] at (135,109) {Indices};
\node[tag,right] at (228,109) {Contribution};
\fill[FigInk] (141,84) circle (1.55pt);
\node[right] at (152,84) {$l=j$};
\node[right] at (228,84) {$U_d$};
\draw[rust] (137,52) rectangle (145,60);
\node[right] at (152,56) {$l>j$};
\node[right] at (228,56) {$(\eta\beta)^{l-j} U_{-1}$};
\draw[sea] (137,24) rectangle (145,32);
\node[right] at (152,28) {$j-l=s>0$};
\node[right] at (228,28) {$(\eta\beta)^{-s} U_{sd}$};
\end{tikzpicture}
\caption{Rows index $j$, and columns index $l$. The table gives
the bound for each diagonal before summation, with the common
factor $A_*$ omitted. The arrow follows $s=2$, where the moment
index is at least $2d$.}\label{w12:fig:errors}
\end{figure}
By \eqref{w12:coordinate}, the sum of the row norms of
$\Phi_j^0-\chi P_j(t)/W_j^0$ is less than $\kappa$.
Through $j=J_0$, the comparison rows are exactly those of
$(\chi h^\flat)V(t)$, and the remaining comparison rows cost less than
$\kappa$ by the choice of $J_0$.

Finally, $\omega_j=\nn{\Phi_j^0}_1$ satisfies $\omega_j^{1/j}\to0$ by
\eqref{w12:coordinate} and the entireness of $\widetilde G$ with $d$ fixed.
Use \eqref{w12:weight} and set $w_j=\beta a_j\exp(4/(j+1))$ starting at a
sufficiently large cutoff $N\ge D$ (local to this paragraph). Then $a_j\le1/2$, and $w_j\le\beta$.
Since $1\le W_j^0/W_j\le a_j^{-(j-N)}$ for $j\ge N$,
$\nn{\Phi_j-\Phi_j^0}_1\le a_j^{j+N}\le 2^{-j}$ there.
Take $N$ large enough that the total is below $\kappa$.
We multiply by $V(t)^{-1}$ and use the estimate on $\chi$ to obtain the
last inequality of \eqref{w12:est}. The map
$U'f_{dj+i}=V(t)[t^ie]_j$ is a repeated finite basis change followed
by $V(t)$, with finite endpoint norms in both directions. It gives
the required model with boundary weights $\epsilon w_j$ and first
vector $he$. All claimed cuts are admissible.

\slot{Separation with two bounded sequences}
Take $v,w$ as in \eqref{w12:sep}. By \eqref{w12:tails}, $v$ cannot lie in
$V(t)\ran Q_{\ge L}$, since this equals $C(t)\ran Q_{\ge L}$ and the
first coordinate block would have sup norm less than $b_*/2$.
Thus $(U')^{-1}v$ first becomes nonzero at some $s<Ld$.
In $E_w$, Lemma~\ref{w12:shift} applied after $d$ steps implies
\[
\operatorname{cl}_{E_w}\operatorname{span}\{S^jv:j\ge d\}
 \ \supseteq\ V(t)Q_{\ge L+1} E_w .
\]
Indeed, $J((U')^{-1}v,w)<\infty$ by \eqref{w12:ep}, and the repeated
basis change and its inverse preserve each complete block tail.
Choose a phased coordinate vector $y$ in position $D-1$ with
$\pa yw\ge b_*$. The vector $y'=C(t)Q_{\ge L+1}C(t)^{-1}y$
belongs to the subspace on the right, and
$\nn{y'-y}_1<b_*/(2B_*)$ by \eqref{w12:tails}. Hence $\re\pa{y'}w>0$.
Evaluation against $w$ is continuous on $E_w$, so a polynomial in
$z^d\C[z]$ gives a strictly positive real part. Normalize its
endpoint operator norm to one.

The admissible pairs form a compact set in the topology of coordinatewise
convergence. This follows from the description of $J$ by finite matched sums and the finite dimensions of the
tested blocks. Each $q(S)$ is approximable in endpoint norm by finite
matrices. Indeed, $S^d=\epsilon Y$ has that property, and the matrices
here have finitely supported rows and columns. By \eqref{w12:ep}, the pairings
are uniform limits of coordinate-continuous functions on this set.
A finite subcover and the positive minimum of the finite maximum give
\eqref{w12:sep}. For an empty set, the assertion is vacuous.
\end{proof}

\section{Placing large clusters inside small disks}\label{w12:sec:disk}
The freedom to take $d$ large after $\rho$ is fixed has a second use.
We give the local argument before specifying the induction. Put
$P=2\pi i$. We write $\overline{\mathbb D}_r=\{t:|t|\le r\}$.

\begin{lemma}\label{w12:place}
Suppose $G=\Omega\exp u$ is the current determinant. Fix the data
$\Xi,\rho,\eta$ in \eqref{w12:increment}. Let $U$ be an open disk with
$0\notin\overline U$ and $\sup_{w\in U}|w|<\rho$. For all sufficiently
large $d$, there is a holomorphic injection $z_d$ on a neighborhood
of $\overline{\mathbb D}_{1/2}$ with $1/z_d(t)\in U$. There are positive
integers $M_d\to\infty$ and a holomorphic logarithm $H_d$ of
$G_{\rm new}(z_d(t))$ there such that
\[
 \sup_{|t|\le1/2}
 \big|H_d(t)-P M_d(1+t)\big|\le |P|M_d/64.
\]
On each disk $|z|\le R$ with $\rho R<1$, the increment in
\eqref{w12:increment} converges uniformly to zero.
\end{lemma}
\begin{proof}
Let $J$ be the largest index with $B_J\ne0$ in \eqref{w12:increment}.
Choose $\zeta$ with $1/\zeta\in U$ such that
$B_J(1/\zeta)\Omega(\zeta)\ne0$. The excluded sets are discrete.
Then $|\rho\zeta|>1$. Take a logarithm $L$ of $\Omega$ in a small
disk about $\zeta$ and set
\[
 C_d=B_J(1/\zeta)\eta^J(\rho\zeta)^{dJ}.
\]
Let $M_d$ be an integer nearest to $|C_d|/(2\pi)$. Take a logarithm $\gamma_d$
of $P M_d/C_d$ with imaginary part in $[-\pi,\pi]$. For large $d$,
these logarithms are bounded. Set
\[
 z_d(t)=\zeta\exp\!\left(
 \frac{\gamma_d+\log(1+t)}{dJ}\right),\qquad |t|<3/4,
\]
where the branch vanishes at $t=0$. The maps converge uniformly to
$\zeta$ on $|t|\le 2/3$. Raising the images to the power $dJ$ proves injectivity.
For large $d$, set
\[
 H_d(t)=(L+u)(z_d(t))+\Xi(z_d(t)^{-1},\eta(\rho z_d(t))^d).
\]
After division by $P M_d$, the leading term is
$(1+t)B_J(1/z_d(t))/B_J(1/\zeta)$. Each term with $j<J$
is $O(|\rho\zeta|^{-d(J-j)})$ uniformly on the smaller disk, and
$L+u$ stays bounded there. This proves the first estimate. On the
original disk, each $s^kv^j$ contributes at most
$\eta^j(\rho R)^{dj}R^{-k}$ for $R>0$ and $dj>k$.
\end{proof}
Figure~\ref{w12:fig:reciprocal} shows why
$1/\zeta\in U$ and $\sup_{w\in U}|w|<\rho$ imply $|\rho\zeta|>1$.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[paper diagram]
\begin{scope}[xshift=58pt]
  \draw[trace] (0,0) circle (48pt);
  \draw[axis] (-56,0)--(70,0) node[right] {$\operatorname{Re} w$};
  \draw[axis] (0,-54)--(0,57);
  \node[above] at (0,60) {spectral variable $w$};
  \node[below left] at (-1,-1) {$0$};
  \draw[sea] (24,0) circle (8pt);
  \node[above,text=FigSea] at (26,15) {$U$};
  \fill[FigRust] (24,8) circle (2pt);
  \draw[FigRust] (24,8)--(14,21)--(-7,21);
  \node[left,text=FigRust] at (-7,21) {$w_0$};
  \node[below right] at (49,-1) {$1$};
  \node[below] at (0,-56) {$|w-\tfrac12|<\tfrac16$};
\end{scope}
\draw[patharrow] (143,6)--(187,6);
\node[above] at (165,10) {$z=1/w$};
\begin{scope}[xshift=228pt]
  \draw[trace] (0,0) circle (28pt);
  \draw[axis] (-34,0)--(94,0) node[above=6pt] {$\operatorname{Re}z$};
  \draw[axis] (0,-54)--(0,57);
  \node[above] at (30,60) {determinant variable $z$};
  \node[below left] at (-1,-1) {$0$};
  \node[below right] at (29,-1) {$1$};
  \draw[sea] (63,0) circle (21pt);
  \node[text=FigSea] at (63,7) {$1/U$};
  \fill[FigRust] (50.4,-16.8) circle (2pt);
  \draw[FigRust] (50.4,-16.8)--(40,-34)--(33,-34);
  \node[left,text=FigRust] at (33,-34) {$1/w_0$};
  \node[below] at (30,-56) {$|z-\tfrac94|<\tfrac34$};
\end{scope}
\end{tikzpicture}
\caption{Inversion sends the open disk $U$ to the disk on the
right. The marked boundary point $w_0=\tfrac12+\tfrac i6$ maps to
$\tfrac95-\tfrac35 i$. Both dashed circles have radius one. The two
panels use different scales.}\label{w12:fig:reciprocal}
\end{figure}

\begin{lemma}\label{w12:count}
Let $K\subset\C\setminus\{0,1\}$ be compact and let $q\ge1$ be an integer.
Suppose $G_\infty(z_d(t))=\exp H(t)$ with $H$ holomorphic near
$\overline{\mathbb D}_{1/2}$ and $\sup_{|t|\le1/2}|H-H_d|\le1$.
Then, for all sufficiently large $d$ and every $\alpha\in K$,
\[
 G_\infty(z)=(\alpha-1)/\alpha
\]
has at least $q$ distinct simple solutions with $1/z\in U$.
\end{lemma}
\begin{proof}
For each $\alpha$, choose a logarithm $l_\alpha$ of $(\alpha-1)/\alpha$
with imaginary part in $[-\pi,\pi]$. The moduli of these logarithms are bounded on $K$.
Take $d$ large enough that $1\le |P|M_d/64$ and
$\sup_K|l_\alpha|+q|P|\le |P|M_d/8$. For $0\le k<q$, compare
\[
 H(t)-P M_d-l_\alpha-kP\quad\text{with}\quad P M_d t .
\]
On $|t|=1/2$, their difference has modulus at most
$(1/32+1/8)|P|M_d$. By Rouch\'e's theorem, there is one zero, counted
with multiplicity, for each $k$. The levels are distinct. Exponentiation
has a nonzero derivative, and $z_d$ is injective and conformal. The
resulting zeros in the $z$-plane are therefore distinct and simple.
\end{proof}
The two error bounds in this comparison are drawn to scale in
Figure~\ref{w12:fig:rouche}.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[paper diagram]
\begin{scope}[xshift=65pt]
  \fill[FigPale] (0,0) circle (55pt);
  \draw[FigInk,line width=.9pt] (0,0) circle (55pt);
  \draw[trace] (0,0) circle (17.1875pt);
  \draw[sea] (0,0) circle (13.75pt);
  \draw[FigMid,->] (0,0)--(-39,38.7);
  \node at (-27,12) {$\tfrac12$};
  \fill[FigInk] (0,0) circle (1.1pt);
  \draw[FigRust] (13.75,0) circle (3.4375pt);
  \fill[FigRust] (13.75,0) circle (1.1pt);
  \draw[FigRust] (17.1875,0)--(57,27)--(76,27);
  \node[above,text=FigRust] at (66.5,28) {$1/32$};
  \node[below] at (0,-58) {comparison circle};
\end{scope}
\begin{scope}[xshift=150pt]
  \node[tag,right] at (0,47) {After division by $P M_d$};
  \node[right] at (0,24) {$\displaystyle\left|\frac{l_\alpha+kP}{PM_d}\right|\le\frac18$};
  \node[right] at (0,-2) {$\displaystyle\left|\frac{H(t)-PM_d(1+t)}{PM_d}\right|\le\frac1{32}$};
  \draw[guide] (0,-20)--(163,-20);
  \node[right] at (0,-38) {$\displaystyle\frac18+\frac1{32}=\frac5{32}<\frac12$};
\end{scope}
\end{tikzpicture}
\caption{The level offset lies in the shaded inner disk.
Allowing the full error in the logarithm increases the radius to $5/32$
(dashed circle), strictly below $|t|=1/2$. The small circle illustrates
the largest allowed error at a boundary offset.}\label{w12:fig:rouche}
\end{figure}

\section{The common half-line operator}
At level $n$, let the model be $(A_n,e_n,\psi_n)$, let the next cut
have size $r_n$, and let $t_n$ be the compression. Choose the first cut
with $r_0\ge3$. At step $n+1$, use Lemma~\ref{w12:ext} with
$B_*=2^{2(n+1)}$ and $b_*=1/(n+1)$. The new cut, chosen at the following
step, must include the first $D$ complete blocks. Thus $r_{n+1}\ge Dd$.
The separation constant $\mu_{n+1}$ and family $\mathcal R_{n+1}$
are known before this new cut is selected.

\slot{The order of the choices}
Write $G_n=\Omega\exp u_n$ for the determinant at stage $n$.
Index the requested sequences, including one for each sector of a
countable angular base, by positive integers. Visit each index infinitely
often, one per step. Use the compact exhaustion
\[
 K_n=\{\alpha:|\alpha|\le n+2,\quad
                  \min(|\alpha|,|\alpha-1|)\ge1/(n+2)\}.
\]
At stage $n$, choose $R_n>n+1$ so that it exceeds $R_{n-1}$
when $n>0$ and the disk contains every previously selected image
$z_d(\overline{\mathbb D}_{1/2})$. Require $|u_n(z)|\ge n+2$
on $|z|=R_n$, which is possible because $u_n$ is a nonconstant polynomial.

Impose the finite operator conditions below and then require
$\rho R_n<1/2$ in Lemma~\ref{w12:ext}. Once $\rho$ is known, choose a disk
from the sequence being visited, with index larger than every previously
chosen index for that sequence and with $\sup_U|w|<\rho$. We may
require disjointness from earlier closed disks since the disks approach
zero. Apply Lemmas~\ref{w12:place} and \ref{w12:count} with its prescribed
count and $K_n$. Take $d$ large enough for these estimates and for
\[
 \sup_{|z|\le R_n}|u_{n+1}(z)-u_n(z)|\le2^{-n-1}.
\]
Every condition at this point holds for all sufficiently large $d$.
The $u_n$ converge locally uniformly to an entire $u$ with $u(0)=0$
and $|u-u_n|\le2^{-n}$ on $|z|\le R_n$. In particular, the subsequent
corrections on each selected image total at most one. Moreover, $u$ takes
every complex value $b$. On a sufficiently late circle, $|u|>2|b|$,
so Rouch\'e's theorem applied to $u$ and $u-b$ gives the claim.
Reading across any row of Figure~\ref{w12:fig:visits} gives the stages
at which we choose disks for that request.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[paper diagram]
\node[note,left] at (32,73) {round};
\foreach \l in {1,2,3,4}{
  \node[left] at (32,73-15*\l) {$l=\l$};
  \draw[guide] (37,73-15*\l)--(315,73-15*\l);}
\foreach \x in {62,118,202}{\draw[trace] (\x,3)--(\x,65);}
\foreach \n/\l in {0/1,1/1,2/2,3/1,4/2,5/3,6/1,7/2,8/3,9/4}{
  \node[below] at (48+28*\n,1) {$\n$};
  \ifnum\l=2
    \draw[FigRust,densely dotted] (48+28*\n,42)--(48+28*\n,1);
    \fill[FigRust] (48+28*\n-3,40) rectangle (48+28*\n+3,46);
  \else
    \fill[FigSea] (48+28*\n,73-15*\l) circle (2.8pt);
  \fi}
\node[note,below left] at (32,1) {stage $n$};
\node[right] at (316,43) {$\cdots$};
\foreach \x/\labeltext in {48/1,90/2,160/3,258/4}
  \node[note] at (\x,73) {$\labeltext$};
\end{tikzpicture}
\caption{Round $k$ visits requests $1,\ldots,k$ in this example.
Squares mark the visits to request $2$ (stages $n=2,4,7,\ldots$).
Each visit selects a later disk. The stage number can differ from
the disk index.}\label{w12:fig:visits}
\end{figure}

\slot{Splitting the old polynomials}
Begin with $\mathcal F_0=\{0\}$. Choose
\[
 0<\theta_{n+1}\le 2^{-2n-8}\min(1,\mu_1,\ldots,\mu_n).
\]
Use $\xi<\theta_{n+1}$ sufficiently small that
$\sn{q(S)-q(\widehat a)}<\theta_{n+1}$ for each $q\in\mathcal F_n$.
For $q_\pm=z^2p_\pm\in\mathcal F_n$, also require a polynomial $Q$
in $z^2\C[z]$ such that
\begin{equation}\label{w12:split}
 \sn{Q(S)-Q_0 q_-(\widehat a)-Q_{D-1}q_+(\widehat a)}<\theta_{n+1}.
\end{equation}
Indeed, take $Y=S^d/\epsilon$ and evaluate
$\tfrac12 p_-(S)(Y^2-SY)+\tfrac12 p_+(S)(Y^2+SY)$.
Substitution of $(\widehat a,\Sigma\widehat a)$ gives exactly the two
target blocks. Polynomial continuity on bounded balls uses only
\eqref{w12:est} and the fixed $p_\pm$. Add all these $Q$ and
$\mathcal R_{n+1}$ to $\mathcal F_n$ to obtain $\mathcal F_{n+1}$.
Figure~\ref{w12:fig:splitblocks} shows the cancellation in \eqref{w12:split}.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[paper diagram]
\node[tag,left] at (117,97) {Position};
\node at (163,97) {$0$};
\node[note] at (232,97) {interior};
\node at (301,97) {$D-1$};
\foreach \y/\name/\a/\b/\c in {
  75/{Y}/{-\widehat a}/{0}/{\widehat a},
  48/{(Y^2-SY)/2}/{\widehat a^2}/{0}/{0},
  21/{(Y^2+SY)/2}/{0}/{0}/{\widehat a^2}}{
  \node[left] at (117,\y) {$\name$};
  \foreach \x in {163,232,301}
    \draw[guide,fill=FigPale] (\x-33,\y-11) rectangle (\x+33,\y+11);
  \ifnum\y=48 \draw[sea] (130,37) rectangle (196,59);\fi
  \ifnum\y=21 \draw[rust] (268,10) rectangle (334,32);\fi
  \node at (163,\y) {$\a$};
  \node at (232,\y) {$\b$};
  \node at (301,\y) {$\c$};
}
\end{tikzpicture}
\caption{Substitution of $S=\widehat a$ and $Y=\Sigma\widehat a$.
The last two rows isolate opposite blocks. Multiplication by
$p_-(S)$ and $p_+(S)$ gives the two desired polynomials.}\label{w12:fig:splitblocks}
\end{figure}

Once $A_i$ is known, choose $k_i\ge1$ with
$\sn{A_i^{k_i}}<2^{-ik_i}/2$. At step $n+1$, also require
\[
 \sn{S^{k_i}-\widehat a^{k_i}}<2^{-(n-i+2)}2^{-ik_i}
 \quad(0\le i\le n).
\]
These are finitely many conditions before the choice of $r_n$.
Compression, repetition, and zero padding preserve the bounds for
polynomials with zero constant term. Induction and geometric summation
give $\sn{q(A_n)}\le2$ for $q\in\mathcal F_n$ and
$\sn{A_j^{k_i}}\le2^{-ik_i}$ for $j\ge i$.

\slot{Realizing the cuts}
Use $r_n$ half-open cells of length $2^{-n}$ starting at zero.
Bisect the old cells into slots $0,D-1$ of the new cut, retaining
their old coordinate numbers within those slots. Assign every other
coordinate a new cell appended to the right. The supports exhaust the
half-line because $r_{n+1}\ge3r_n$. Each support is thus an initial
interval tiled by dyadic cells, regardless of their coordinate labels. Coordinate values embed by $h$.
Let $P_n$ take cell means and vanish outside the cells. For any matrix $M$ at the
cut, lift it to later stages by repeating $M\oplus0_{d-r_n}$
in every block at the next level and iterating. Denote the lift by
$\mathcal L_n(M)$. This respects products and intertwines the inclusions.
The transpose of the repeated matrix repeats the transpose, and
the cell measure is constant within a level. Hence, for step functions
$v,w$ at any common later level, we have
$\pa{\mathcal L_n(M)v}{w}=\pa{v}{\mathcal L_n(M^\top)w}$.
These lifts need not preserve the identity. In
particular, we use the equality between lifting a polynomial and
evaluating it on the lift only for polynomials vanishing at zero.
Figure~\ref{w12:fig:cells} distinguishes the spatial order of the cells
from their order in the matrix.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[paper diagram]
\node[note,left] at (64,87) {old cells};
\node[note,left] at (64,58) {after bisection};
\node[note,left] at (64,9) {by position};
\foreach \x/\a in {70/a,114/b,158/c}{
  \draw[guide,fill=FigPale] (\x,78) rectangle (\x+44,96);
  \node at (\x+22,87) {$\a$};
  \draw[guide] (\x,78)--(\x,67);
  \draw[sea] (\x,49) rectangle (\x+22,67);
  \draw[rust] (\x+22,49) rectangle (\x+44,67);
  \node at (\x+11,58) {$\a$};
  \node at (\x+33,58) {$\a$};}
\draw[guide] (202,78)--(202,67);
\foreach \x in {202,224,246,268}
  \draw[guide,fill=FigPale] (\x,49) rectangle (\x+22,67);
\node[right] at (292,58) {$\cdots$};
\node[note] at (250,87) {appended cells};
\draw[guide,->] (250,78)--(250,69);
\foreach \x/\y in {81/81,125/103,169/125}
  \draw[FigSea,->] (\x,48) .. controls (\x,36) and (\y,32) .. (\y,20);
\foreach \x/\y in {103/237,147/259,191/281}
  \draw[FigRust,->] (\x,48) .. controls (\x,34) and (\y,36) .. (\y,20);
\foreach \k/\a in {0/a,1/b,2/c}{
  \draw[sea] (70+22*\k,0) rectangle (92+22*\k,18);
  \draw[rust] (226+22*\k,0) rectangle (248+22*\k,18);
  \node at (81+22*\k,9) {$\a$};
  \node at (237+22*\k,9) {$\a$};}
\foreach \x in {136,292}{
  \draw[guide,fill=FigPale] (\x,0) rectangle (\x+20,18);
  \node at (\x+10,9) {$0$};}
\node at (191,9) {$\cdots$};
\node[note,below] at (113,-2) {slot $0$};
\node[note,below] at (269,-2) {slot $D-1$};
\end{tikzpicture}
\caption{Bisection of three cells with values $a,b,c$.
Left children occupy the start of slot $0$, and right children occupy the
start of slot $D-1$. The embedded vector is zero on appended cells.
Some blocks and padding are omitted.}\label{w12:fig:cells}
\end{figure}

The union of the step spaces is dense in $L^1$. The lifts and their
transposes therefore extend to $L^1$ with the same bounds. Duality
of the two lifts defines the $L^\infty$ actions. Testing against step functions shows
that they agree with the step actions. On $L^1\cap L^\infty$, agreement follows
by taking $P_j$ approximants, which converge in $L^1$ and in the weak-star topology.
Indeed, $\pa{P_jx}{y}=\pa{x}{P_jy}$ for $y\in L^1$, and
$P_jy\to y$ in $L^1$. Thus, for each input in the intersection, the two
outputs agree against every bounded test function of bounded support.
These are consistent operators on the sum space. Product preservation
holds there by density on $L^1$ and transpose duality on $L^\infty$.

Write $T_n=\mathcal L_n(t_n)$. Compression of \eqref{w12:est} gives
$\sn{T_{n+1}-T_n}\le\theta_{n+1}$. Let $T$ and $T^\top$ be the
endpoint norm limits of lifts and transpose lifts. They are transposes
on $L^1,L^\infty$. We have $\sn{T^{k_i}}\le2^{-ik_i}$, proving
quasinilpotence also on every $X$ by \eqref{w12:ep}. For $q\in\mathcal F_n$,
telescoping the polynomial estimates gives
\begin{equation}\label{w12:limit}
 \sn{q(T)}\le2,\qquad
 \sn{q(T)-\mathcal L_n(q(t_n))}\le\sum_{j>n}\theta_j .
\end{equation}

\slot{One common perturbation}
The first vector is fixed by the inclusions, giving $e=\one_{[0,1)}$.
Write $g_n$ for the step function with values $2^n\psi_n(f_i)$ on the
cut. The factor $1/2$ in $h^\flat$ is exactly the density conversion
under bisection. Thus
\[
 \nn{g_{n+1}-g_n}_1\le\theta_{n+1},\qquad
 \nn{g_{n+1}-g_n}_\infty\le2^{n+1}\theta_{n+1}.
\]
It follows that $g_n\to g$ in both norms. For fixed $j$ and $n$ large enough that $j<r_n$, the initial
orbit is inside the cut through index $j$, so
$\psi_n(A_n^je_n)=\int (T_n^j e)g_n\to\int(T^je)g$.

To pass from coefficients to entire functions, note that
$\nn{\psi_n}_1$ stays bounded by \eqref{w12:est}, and $\nn{e_n}_\infty=1$.
For a disk of radius $R$, choose $i$ with $R2^{-i}<1/2$.
Writing $j=a k_i+b$ with $0\le b<k_i$, we bound
$R^j\sn{A_n^j}$ for $n\ge i$ by
$(R2^{-i})^{ak_i}(1+R\sup_n\sn{A_n})^{k_i}$. This is summable in $j$.
Consequently, the model determinants converge locally uniformly to
\begin{equation}\label{w12:detlim}
 G(z)=1-z\pa{(I-zT)^{-1}e}{g}=\Omega(z)\exp u(z).
\end{equation}
The power series has the same coefficients on every $X$, and all
moments through $N+1$ retain their prescribed values. In particular,
$g\ne0$. The inverse in \eqref{w12:detlim} exists for every $z$ by the
power estimates, and its action on $e$ lies in $\capspace$.

\section{Simultaneous separation in the limit}
Let $x,y\ne0$ belong to $L^1+L^\infty$ with $J(x,y)<\infty$.
At level $M$, write $v_M=P_Mx$ and $w_M=P_My$ in raw cell values.
Descend to level $n\le M$ by independently choosing one of the two distinguished
slots with equal probability at each step, using the same choices for
both inputs and retaining the old coordinates only.
Write $v_j,w_j$ for the vectors encountered and set $J_j=2^{-j}J(v_j,w_j)$.
Matching sorted samples separately inside the two slots gives a permitted
matching at the parent size. Consequently,
\begin{equation}\label{w12:avg}
 \av J_j\le J(x,y),\qquad
 \av\nn{v_j}_\infty\le2^j\nn{x_1}_1+\nn{x_\infty}_\infty
 \quad(x=x_1+x_\infty).
\end{equation}
The first inequality iterates the conditional inequality starting
with \eqref{w12:ep} for both projections. For the second, the $L^1$ norm
of a restriction in the coarser cell measure is contractive on average,
and the sup norm is contractive on each path. The same holds for $w$.

\slot{The two required coordinates}
As $n$ increases, uniformly in $M\ge n$, the upper bounds $2^{2n}$ on
the two sup norms and on the \emph{unscaled} $J(v_n,w_n)$ hold together
with probability tending to one, by \eqref{w12:avg}. For the lower bounds,
fix a bounded dyadic interval $I$ with $\int_I |x|>0$. For large $n$, this interval lies in
the old support and is a union of old cells.
Force the next descent from $n$ to $n-1$ to use slot $0$ and call its
result $v^-$. Then
\[
 \av\int_I|v^- -P_{n-1}x|
 \le 2\int_I|P_Mx-P_{n-1}x|\longrightarrow0
\]
uniformly in $M\ge n$. Indeed, averaging over both choices gives equality
without the factor two by bisection. Local $L^1$ convergence follows by
approximation on $I$ by dyadic steps. Thus, with probability tending to one,
$\nn{(v_n)_0}_\infty\ge 1/n$. Apply the same reasoning to $y$ on its own
interval, forcing slot $D-1$. By the union bound, the conditions of
\eqref{w12:sep} hold together with probability at least $1/2$ for a fixed
sufficiently large $n$ and every $M\ge n$. Fix $n$ large enough that
$J(x,y)2^{-2n-7}\le 2^{-n-2}$ as well.
In Figure~\ref{w12:fig:descent}, exactly half of the paths are good.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[paper diagram]
\foreach \y/\j in {93/{n+3},64/{n+2},35/{n+1},6/n}{
 \node[left] at (32,\y) {$\j$};
 \draw[guide] (39,\y)--(45,\y);}
\foreach \x/\y/\w in {182/93/72,110/64/36,254/64/36,74/35/18,146/35/18,218/35/18,290/35/18}{
  \draw[FigSea,line width=.82pt] (\x,\y)--(\x-\w,\y-29);
  \draw[FigRust,line width=.82pt,densely dashed] (\x,\y)--(\x+\w,\y-29);}
\foreach \x/\y/\p in {182/93/{1/2},110/64/{1/4},254/64/{3/4},74/35/0,146/35/{1/2},218/35/{1/2},290/35/1}
  \node[fill=white,draw=FigMid,rounded corners=4pt,minimum width=26pt,minimum height=15pt]
     at (\x,\y) {$\p$};
\foreach \x in {56,92,128,236} \draw[FigMid,fill=white] (\x,6) circle (3.6pt);
\foreach \x in {164,200,272,308} \fill[FigInk] (\x,6) circle (3.6pt);
\node[above,text=FigSea] at (136,82) {slot $0$};
\node[above,text=FigRust] at (244,82) {slot $D-1$};
\node[note,below] at (19,-3) {level};
\node[note,below] at (182,-3) {four good paths out of eight};
\end{tikzpicture}
\caption{A three-step descent with equal branch weights.
Filled leaves satisfy all the required tests. Each internal label is
the fraction of good leaves below it. The same path is taken for both
members of the pair.}\label{w12:fig:descent}
\end{figure}

\slot{Combining the paths}
For level $j$, set $H_j(v,w)=\max_{q\in\mathcal F_j}
2^{-j}\re\pa{q(t_j)v}w$. It is nonnegative since zero is allowed.
On the good paths, $H_n\ge2^{-n}\mu_n$ by compression. The two independent
maximizers in \eqref{w12:split} imply
\[
 H_j(v_j,w_j)\ge
 \av[H_{j-1}(v_{j-1},w_{j-1})\mid v_j,w_j]-\theta_j J_j .
\]
The factor $1/2$ in this expectation is exactly the change of cell
measure. The zero padding contributes nothing. Hence
\[
 H_M(v_M,w_M)\ge2^{-n-1}\mu_n-J(x,y)\sum_{j>n}\theta_j .
\]
Here we need the error to be smaller than the \emph{scaled} margin.
This holds if we choose $n$ sufficiently large at the outset, since
$\sum_{j>n}\theta_j\le 2^{-2n-7}\mu_n$. Thus $H_M\ge2^{-n-2}\mu_n>0$.
Figure~\ref{w12:fig:margin} measures the loss relative to the payoff on a
good path.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[paper diagram]
\node[note,left] at (105,85) {Good path};
\node[note,left] at (105,56) {After averaging};
\node[note,left] at (105,27) {After errors};
\foreach \x/\t in {114/0,168/{1/4},222/{1/2},276/{3/4},330/1}{
  \draw[guide] (\x,12)--(\x,98);
  \node[below] at (\x,12) {$\t$};
}
\draw[FigMid,fill=FigPale] (114,77) rectangle (330,93);
\draw[sea] (114,48) rectangle (222,64);
\draw[sea] (114,19) rectangle (168,35);
\draw[rust] (168,19) rectangle (222,35);
\foreach \x in {168,174,...,210} \draw[FigRust,line width=.5pt]
  (\x,19)--(\x+12,35);
\node[note,right,text=FigRust] at (228,27) {error allowance};
\end{tikzpicture}
\caption{Solid bars show lower bounds in units of $2^{-n}\mu_n$.
Averaging guarantees at least $1/2$. Subtracting the full error
allowance (hatched) leaves at least $1/4$.}\label{w12:fig:margin}
\end{figure}

\slot{Returning to the original pair}
At least one of $x^*,y^*$ tends to zero at infinity by the finiteness of $J$.
If it is $x^*$, then $J(x-P_Mx,y)\to0$. Indeed, truncate $x$ in support
and height. The remainders have rearrangements dominated by $x^*$
and tending to zero at every positive argument, since superlevel sets
of $|x|$ have finite measure. Use dominated convergence and
\eqref{w12:ep} for the remainder and its averages. For a bounded truncation
on a bounded interval, local $L^1$ convergence, a common support bound,
and local integrability of $y^*$ suffice. Subadditivity in each
variable follows from the initial-integral formula and the layer-cake formula.
The symmetric assertion holds if $y^*$ tends to zero.

The integral transpose identity for $T$, the lifts, and their polynomials
extends to every such pair. Approximate the selected side by bounded
functions of bounded support as just proved. For these tests, the identity
holds by decomposing the other side into $L^1$ and $L^\infty$, and
\eqref{w12:ep} controls both errors. This also shows that $T^\top$ acts
boundedly on $X'$ by testing against $X$ and adjusting phases.

Let $q_M$ maximize $H_M$ and put $B_M=\mathcal L_M(q_M(t_M))$.
If we approximate $x$, then $B_M P_M x$ is a stage function, so pairing it
with $y$ gives precisely the pairing with $P_My$. If we approximate $y$,
we use $B_M^\top P_My$ in the same way. By \eqref{w12:limit} and \eqref{w12:ep},
\[
 \re\pa{q_M(T)x}y\ge H_M(v_M,w_M)-J(x,y)\sum_{j>M}\theta_j-o(1)>0
\]
for large $M$. The polynomials are divisible by $z^2$, so separation
implies injectivity of both operators, using bounded finite-support
tests. Apply separation to $T^k x$ and $y$, or reverse the pairing
for the transpose. Hahn--Banach now gives every density assertion of
Theorem~\ref{w12:main} for the constructed factors.

\section{Spectra and the prescribed factors}
We first work with the factors produced by the construction.
For $\lambda\ne0$, put
$R(\lambda)=(\lambda I-T)^{-1}$ and
\[
 D_\alpha(\lambda)=1-\alpha\pa{R(\lambda)e}{g}
 =1-\alpha+\alpha G(1/\lambda).
\]
Figure~\ref{w12:fig:levels} illustrates this identity in a scalar example.\par
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[paper diagram]
\node[tag] at (55,141) {Level set in $z$};
\node[tag] at (259,141) {Zeros in $\lambda$};
\draw[axis] (9,68)--(108,68) node[below] {$\re z$};
\draw[axis] (39,9)--(39,126);
\draw[trace] (56,9)--(56,126);
\node[below left] at (39,68) {$0$};
\draw[axis] (191,68)--(324,68) node[right] {$\re \lambda$};
\draw[axis] (209,9)--(209,126);
\draw[trace] (257,68) circle (48pt);
\draw[FigMid,fill=white] (209,68) circle (2.2pt);
\node[below left] at (208,66) {$0$};
\foreach \k in {-3,...,3}{
  \ifnum\k<0 \def\paint{FigRust}\else\def\paint{FigSea}\fi
  \ifnum\k=0 \def\paint{FigInk}\fi
  \fill[\paint] (56,68+17*\k) circle (2.55pt);
  \fill[\paint] ({209+96/(1+\k*\k)},{68-96*\k/(1+\k*\k)}) circle (2.55pt);
}
\foreach \y/\k in {85/1,51/{-1}} \node[right] at (61,\y) {$k=\k$};
\node[below left] at (55,64) {$1$};
\node[above right] at (309,70) {$1$};
\node[above] at (257,119) {$k=-1$};
\node[below] at (257,17) {$k=1$};
\draw[patharrow] (126,68)--(179,68) node[midway,above] {$1/z$};
\end{tikzpicture}
\caption{Take $G(z)=e^{2\pi z}$ and $\alpha=(1-e^{2\pi})^{-1}$.
Then $D_\alpha(\lambda)=0$ at $\lambda=1/(1+ik)$ for
$k\in\mathbb Z$. Seven points are shown. The full sequence lies on
$|\lambda-1/2|=1/2$ and approaches the omitted point $0$ as
$|k|\to\infty$. The panels use different scales.}\label{w12:fig:levels}
\end{figure}
When $D_\alpha(\lambda)\ne0$, direct multiplication gives
\[
 (\lambda I-T-\alpha F)^{-1}
 =R(\lambda)+\frac{\alpha\, R(\lambda)e\otimes R(\lambda)^\top g}
                       {D_\alpha(\lambda)}.
\]
If the denominator vanishes, $R(\lambda)e$ is an eigenvector,
and the eigenvalue equation shows that all eigenvectors are its multiples.
Since $D_\alpha$ tends to one at infinity, its zeros are
isolated. At each zero, the resolvent has a pole with finite-rank
principal part, as follows by expanding the two vector factors in the
numerator. We compute the entire generalized eigenspace directly.

\begin{lemma}\label{w12:chain}
If $D_\alpha$ has a zero of order $r\ge1$ at $w\ne0$, the vectors
$R(w)e,\ldots,R(w)^r e$ form a basis of the generalized eigenspace of
$T+\alpha F$ at $w$. This eigenspace is already the kernel of
$(wI-T-\alpha F)^r$.
\end{lemma}
\begin{proof}
Write $R=R(w)$, $\varphi(y)=\pa{y}{g}$, $L=wI-T-\alpha F$, and
$f_y(z)=\varphi(R(z)y)$. The resolvent identity gives
\[
 f_y(z)=f_y(w)-(z-w)f_{Ry}(z),\qquad
 D_\alpha(z)=\alpha(z-w)f_{Re}(z).
\]
Here $\alpha\varphi(Re)=1$, and $f_{Re}$ has order
$r-1$. While the order is positive, each use of the first identity
lowers it by one. With $v_j=R^{j+1}e$ and $\tau=\varphi R$,
this gives
\[
 \tau(v_j)=0\quad(0\le j<r-1),\qquad \tau(v_{r-1})\ne0 .
\]
Thus $Lv_0=0$, and $Lv_{j+1}=v_j$ for $0\le j<r-1$.
Since $v_0\ne0$, applying the largest relevant power of $L$ to a
putative linear dependence proves that the vectors are independent. Their span $M$ lies in
$\ker L^r$.
Figure~\ref{w12:fig:chain} shows the action of $L$ and $\tau$ when $r=4$.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[paper diagram]
\node[left,note] at (55,68) {vector};
\node[left] at (55,12) {$\tau$};
\draw[guide] (64,26)--(325,26);
\foreach \x/\j/\k in {98/0/1,164/1/2,230/2/3,296/3/4}{
  \node at (\x,68) {$\ifnum\k=1 R\else R^{\k}\fi e$};
  \draw[guide] (\x,59)--(\x,51);
  \ifnum\j=3
    \draw[rust] (\x,40) circle (11pt);
    \node[text=FigRust] at (\x,12) {$\ne0$};
  \else
    \draw[sea] (\x,40) circle (11pt);
    \node at (\x,12) {$0$};
  \fi
  \node at (\x,40) {$v_\j$};}
\foreach \x in {296,230,164}{
  \draw[FigInk,line width=.9pt,->] (\x-13,40)--(\x-53,40);
  \node[above] at (\x-33,41) {$L$};}
\draw[FigInk,line width=.9pt,->] (85,40)--(69,40);
\node at (63,40) {$0$};
\end{tikzpicture}
\caption{An order-four zero gives a chain of length four.
Read the arrows from right to left. The functional $\tau$ vanishes on
the first three vectors and on $\ran L$, so no vector can map to
$v_3$ under $L$.}\label{w12:fig:chain}
\end{figure}

To exclude longer chains, note that
\[
 RLy=y-\alpha\varphi(y)v_0,\qquad \tau(Ly)=0.
\]
If $Ly\in M$, its $v_{r-1}$ coefficient vanishes by the second identity.
It follows that $RLy\in M$, so the first identity gives $y\in M$.
Starting from $L^ky=0$, we apply this implication $k$ times
to prove $\ker L^k\subseteq M$ for every $k$. The argument also covers
$r=1$, when $Ly\in M$ forces $Ly=0$.
\end{proof}

\begin{proof}[Completion of the proofs of Theorems~\ref{w12:main} and \ref{w12:clusters}]
For a pole with finite-rank principal part, the generalized eigenspace
is the range of the Riesz projection. Lemma~\ref{w12:chain} therefore
computes the algebraic multiplicity.

Zero also belongs to each spectrum. Otherwise, $B=T+\alpha F$ would be
invertible, and $B^{-1}T=I-\alpha B^{-1}F$ would be injective by the
separation argument. If the identity minus a rank-one map is injective, it is
invertible by the same rank-one formula. This would contradict
$\sigma_X(T)=\{0\}$.

At $\alpha=1$, equation~\eqref{w12:detlim} gives the prescribed multiset.
Indeed, the exponential never vanishes, and inversion has a nonzero
derivative away from zero, so both preserve the relevant zero orders.
For $\alpha\ne0,1$, use Lemma~\ref{w12:count} on the chosen disks.
Indeed, at the step from $n$ to $n+1$, the limiting logarithm on the
chosen image is $H_d+(u-u_{n+1})\circ z_d$, whose correction is at
most one. Every compact $K$ in the stated parameter set is contained
in all sufficiently late $K_n$. The exhaustion and the repeated
visits give exactly the subsequences of Theorem~\ref{w12:clusters}.
The sector requests give part~(3) of Theorem~\ref{w12:main}.
For $\Omega=1$, we can also use the surjectivity of $u$ to obtain infinitely
many eigenvalues by taking all logarithms of $(\alpha-1)/\alpha$.

\slot{One similarity on both endpoints}
Write $e_*,g_*$ for the requested factors and retain $e,g$ for the
constructed pair. Regard $g,g_*$ as rows, so $g(e)=g_*(e_*)$.
On $D=\capspace$, the integral pairing separates points, since $D$
contains all indicators of sets of finite measure. Two nonzero linear
forms are simultaneously nonzero somewhere. Indeed, take one witness
for each form. If neither works for both, their sum does.

Choose a row $h\in D$ with $h(e)h(e_*)\ne0$ and put
\[
 A x=x+\frac{h(x)}{h(e)}(e_*-e),\qquad b=g_*\circ A .
\]
Then $Ae=e_*$, and interchanging $e,e_*$ gives the inverse of $A$.
Thus $b$ is nonzero on $D$, and $b(e)=g(e)$. Choose $v\in D$ with
$g(v)b(v)\ne0$. Define
\[
 Qx=x+\frac{g(x)-b(x)}{b(v)}v,\qquad S=AQ .
\]
Interchanging $g,b$ gives the inverse of $Q$. Since $Qe=e$ and
$bQ=g$, we have $Se=e_*$ and $g_*S=g$. In particular,
$SFS^{-1}=e_*\otimes g_*$. Neither step divides by the common
pairing, which may vanish.
Figure~\ref{w12:fig:factors} follows both factors through the similarity.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[paper diagram]
\node[tag,left] at (79,90) {Vector};
\node[tag,left] at (79,48) {Row};
\node[tag,left] at (79,11) {Pairing};
\foreach \x/\u/\v/\w in {109/e/g/{g(e)},206/e/b/{b(e)},303/{e_*}/{g_*}/{g_*(e_*)}}{
  \draw[guide] (\x,77)--(\x,61);
  \draw[guide] (\x,35)--(\x,22);
  \draw[sea] (\x,90) circle (11pt);
  \node at (\x,90) {$\u$};
  \draw[rust,rounded corners=2pt] (\x-12,38) rectangle (\x+12,58);
  \node at (\x,48) {$\v$};
  \node at (\x,11) {$\w$};
}
\foreach \x/\y/\map in {123/192/Q,220/289/A}{
  \draw[patharrow] (\x,90)--(\y,90) node[midway,above] {$\map$};
  \draw[FigRust,line width=1.05pt,->] (\y,48)--(\x,48)
    node[midway,above] {$\circ\,\map$};
  \node at ({(\x+\y)/2},11) {$=$};
}
\end{tikzpicture}
\caption{Read the vectors from left to right and the rows from
right to left. Precomposition sends $g_*$ to $b$ and then to $g$.
The common value of the three pairings may be zero.}\label{w12:fig:factors}
\end{figure}

All choices were made in $D$. The maps, their inverses, and their
integral transposes are identities plus finite sums of rank-one maps
with both factors in $D$. Thus they act consistently and boundedly
on every $X$ and $X'$. Conjugating $T$ by $S$ preserves the spectra
and multiplicities. The moments are preserved because
$g_*((STS^{-1})^je_*)=g(T^je)$. Both cyclicity assertions transfer
as well, since the similarities and their transposes are
homeomorphisms for the corresponding weak topologies.
\end{proof}

\slot{A single space}
On any fixed order-continuous $X$, one can prescribe an arbitrary
rank-one map $x\otimes\varphi$ with $x\in X$ and $\varphi\in X^*$.
Take $c_0=\varphi(x)$ and use the preceding argument with vectors
from $X$ and rows from $X^*$.
The similarity can now depend on $X$. For finite $p$, the usual change
of variables also transfers the example to $L^p(0,1)$, with a
$p$-dependent Jacobian factor.

\slot{Scope}
For the empty multiset, exactly one nonzero coupling preserves
quasinilpotence. Tcaciuc's criterion \cite[Theorem 2.3]{w12:tc} requires
two distinct nonzero couplings on the same line. Our cyclicity
conclusion concerns $T$ and $T^\top$. We make no assertion of
positivity or of transitivity of $T+F$.

\section{Common hyperinvariant half-spaces}
A closed subspace is hyperinvariant for $B$ if every bounded operator
commuting with $B$ preserves it. A half-space has both infinite
dimension and infinite codimension. The same integral equations
describe the subspaces on every space, although the commutant
may vary.

\begin{corollary}\label{w12:cuts}
For each fixed $\alpha\ne0,1$, the hyperinvariant subspaces of
$B=T+\alpha F$ contain an order-isomorphic copy of the power set of
$\N$ on all spaces $X$ of Theorem~\ref{w12:main} simultaneously.
Each infinite set with an infinite complement gives a half-space. This also holds at
$\alpha=1$ if $\Lambda$ has infinitely many simple entries.
\end{corollary}
\begin{proof}
Choose distinct simple nonzero eigenvalues $\lambda_j$, $j\ge0$,
common to all $X$. Write $R_j=(\lambda_j I-T)^{-1}$,
$v_j=R_je$, and $f_j(y)=\pa{R_jy}{g}$. The vectors $v_j$ and the
densities $R_j^\top g$ belong to $\capspace$. For every $X$,
\[
 \ker f_j=\ran(\lambda_j I-B),\qquad
 f_j(v_j)=D_\alpha'(\lambda_j)/\alpha\ne0 .
\]
Indeed, $f_j((\lambda_j I-B)y)=0$ since $\alpha\pa{v_j}{g}=1$,
and $(\lambda_j I-B)R_jy=y$ when $f_j(y)=0$. The derivative identity
follows from $R'(\lambda)=-R(\lambda)^2$. For $i\ne j$, we have
$f_i(v_j)=0$ by applying $f_i$ to
$(\lambda_i I-B)v_j=(\lambda_i-\lambda_j)v_j$.

For $I\subseteq\N$, put
\[
 M_X(I)=\{y\in X:f_j(y)=0\text{ for every } j\notin I\}.
\]
Each kernel is closed and equals a range preserved by every operator
commuting with $B$. Their intersection is hyperinvariant. Inclusion
of index sets gives inclusion of the spaces, and $v_i\in M_X(I)$
exactly when $i\in I$, proving the converse. The vectors indexed by
$I$ are linearly independent in $M_X(I)$, and those indexed by its
complement have independent cosets in $X/M_X(I)$. Test against
the corresponding rows to obtain both assertions.
\end{proof}
For even indices, Figure~\ref{w12:fig:indices} shows the two independent
families.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[paper diagram]
\foreach \j in {0,...,5}{
  \node at (36+18*\j,113) {$v_{\j}$};
  \node[left] at (20,95-16*\j) {$f_{\j}$};
  \foreach \k in {0,...,5}{
    \ifnum\j=\k
      \ifodd\j
        \draw[rust] (36+18*\j-4,95-16*\k-4) rectangle (36+18*\j+4,95-16*\k+4);
      \else
        \fill[FigSea] (36+18*\j,95-16*\k) circle (4.2pt);
      \fi
    \else
      \node[text=FigMid,font=\scriptsize] at (36+18*\j,95-16*\k) {$0$};
    \fi}}
\draw[FigMid] (28,103)--(25,103)--(25,7)--(28,7);
\draw[FigMid] (134,103)--(137,103)--(137,7)--(134,7);
\node at (146,2) {$\ddots$};
\fill[FigSea] (176,89) circle (4.2pt);
\node[tag,right] at (188,89) {In the subspace};
\node[right] at (188,72) {$v_0,\ v_2,\ v_4,\ \ldots$};
\draw[guide] (170,56)--(321,56);
\draw[rust] (172,32) rectangle (180,40);
\node[tag,right] at (188,36) {In the quotient};
\node[right] at (188,19) {$[v_1],\ [v_3],\ [v_5],\ \ldots$};
\end{tikzpicture}
\caption{The matrix $(f_i(v_j))$ for $I=\{0,2,4,\ldots\}$.
Both symbols denote nonzero entries. The odd rows vanish on
$M_X(I)$ and distinguish the indicated cosets in $X/M_X(I)$.}\label{w12:fig:indices}
\end{figure}

\par\Needspace{4\baselineskip}
\section*{From sequences to functions}

We construct the scalar determinant
with the prescribed zero orders, moments, and local counts.
On the space of bounded complex sequences, it realizes the spectral
prescription and the divergence conclusions of Corollary~\ref{w12:gauge}.
This sequence model has invariant subspaces. We also establish
the generalized eigenspace calculation in Lemma~\ref{w12:chain},
the rank-one changes of variables in \S8, and the subspace argument
in Corollary~\ref{w12:cuts}.

For Lemma~\ref{w12:shift}, we verify the matching completion by finite
tests and prove the cubic weight estimate. For~\eqref{w12:sep}, we use
both triangular factorizations and the tail bounds in~\eqref{w12:tails}
to recover coordinates and obtain finitely many contractive monomials
with a common positive margin.

For \S4, we choose the diagonal entries and prove the block
bounds in~\eqref{w12:tails} for the prolongation and its transpose.
It verifies~\eqref{w12:coordinate}, constructs $V(t)^{-1}$, and controls
both changes of basis uniformly in the block size. In sequence
coordinates, it proves all three estimates in~\eqref{w12:est} and the
admissibility of the new cuts. The iteration preserves the moments
and supplies the charts of \S5. We bound the error tails in \S6.
On bounded sequences, it proves the sparse power estimates
and the splitting estimate~\eqref{w12:split} in the sup operator norm.
On the half-line, we identify $(L^1)^*$ isometrically with
$L^\infty$ by the bilinear integral. We prove the formula for the
$K$-functional in \S2 by clipping at $x^*(t)$. This gives the
equivalence between the two formulations of full symmetry. The
theorem takes the rearrangement inequality as the space
axiom and both factors as elements of $L^1\cap L^\infty$.

In Theorems~\ref{w12:main} and~\ref{w12:clusters}, including both orbit
assertions on each space, we construct the integral associate and
check that the same simple roots give the subspaces in
Corollary~\ref{w12:cuts} on all spaces. For the empty multiset on $L^1$,
we give a rank-one projection $F$ with both $T$ and $T+F$
quasinilpotent.

\KMfinish

%% file: src/chapters13-21.tex
\KMstart{13}
\def\KMchap{13}\def\KMguide{kmpart5}\def\KMpart{V}\def\KMrunning{Special functions}\def\KMbridge{In \hyperlink{work12}{Chapter~12} the zeros of a scalar determinant recorded eigenvalues with their multiplicities. We now ask how the growth of an entire function records a contraction in its equation and how a generating function encodes arithmetic data.}
\def\chaptername{Chapter 13\space\textperiodcentered\space\S}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother

%
\definecolor{RCPlum}{gray}{0}
\definecolor{RCMulberry}{gray}{0}
\colorlet{RCGold}{KMumber}
\definecolor{RCInk}{gray}{0}
\definecolor{RCMuted}{gray}{0.2039}
\definecolor{RCPale}{gray}{0.5451}
\colorlet{ink}{RCInk}
\colorlet{accent}{RCMulberry}
\colorlet{navy}{RCPlum}
\colorlet{muted}{RCMuted}
\colorlet{warm}{RCGold}
\color{RCInk}

\setlength{\emergencystretch}{2.5em}
\setlength{\abovedisplayskip}{10pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{10pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{6pt plus 2pt}
\setlength{\belowdisplayshortskip}{8pt plus 2pt minus 2pt}
\setlength{\jot}{4pt}
\raggedbottom
\clubpenalty=10000
\widowpenalty=10000
\displaywidowpenalty=10000
\interfootnotelinepenalty=10000
\setcounter{tocdepth}{0}
\setcounter{secnumdepth}{2}
\newif\ifRCAppendix
\newcommand{\SmallLabel}[1]{{\sffamily\addfontfeatures{LetterSpace=13}\fontsize{8}{11}\selectfont\color{RCMulberry}\MakeUppercase{#1}}}
\newcommand{\GoldRule}{\par\vspace{10pt}{\color{RCGold}\rule{.56in}{.65pt}}\par\vspace{13pt}}
\newcommand{\CurrentChapter}{SPECIAL FUNCTIONS}

\renewcommand{\headrulewidth}{0pt}
\renewcommand{\footrulewidth}{0pt}
\renewcommand{\chaptermark}[1]{\gdef\CurrentChapter{#1}}

\hypersetup{colorlinks=true,linkcolor=RCPlum,citecolor=RCPlum,urlcolor=RCMulberry,
 pdftitle={Special Functions: Function Families and Their Structure},
 pdfauthor={Komorebi P.},pdfsubject={Realization Calculus / Special Functions},
 bookmarksopen=true,bookmarksopenlevel=0,bookmarksnumbered=true,bookmarksdepth=2,pdfdisplaydoctitle=true}
\captionsetup{hypcap=false}

\setlength{\textfloatsep}{16pt plus 2pt minus 2pt}
\setlength{\intextsep}{15pt plus 2pt minus 2pt}
\setlist[itemize]{leftmargin=1.4em,itemsep=3pt,topsep=5pt}
\setlist[enumerate]{leftmargin=1.7em,itemsep=3pt,topsep=5pt}
\setlist[description]{style=nextline,leftmargin=0pt,labelsep=0pt,font=\normalfont\bfseries\color{RCPlum}}
\renewcommand{\arraystretch}{1.22}
\setlength{\tabcolsep}{5pt}
\makeatletter
\newcommand{\pageheading}[2]{\if@mainmatter\section{#2}\else\section*{#2}\fi}
\makeatother
\newcommand{\claim}[1]{\par\Needspace{4\baselineskip}\vspace{7pt}{\normalfont\bfseries\color{RCPlum}#1}\par\nobreak\vspace{1pt}}
\newcommand{\fig}[2]{\par\addvspace{11pt}\noindent\begin{minipage}{\linewidth}\centering\KMchaptergraphic[width=\linewidth]{figures/#1.pdf}\captionof{figure}{#2}\label{w13:fig:#1}\end{minipage}\par\addvspace{11pt}}
\newcommand{\smallfig}[3][.82]{\par\addvspace{11pt}\noindent\begin{minipage}{\linewidth}\centering\KMchaptergraphic[width=#1\linewidth]{figures/#2.pdf}\captionof{figure}{#3}\label{w13:fig:#2}\end{minipage}\par\addvspace{11pt}}
\newcommand{\vfig}[3][.96]{\par\addvspace{11pt}\noindent\begin{minipage}{\linewidth}\centering\KMchaptergraphic[width=#1\linewidth]{figures_v11/#2.pdf}\captionof{figure}{#3}\label{w13:fig:#2}\end{minipage}\par\addvspace{11pt}}
\newcommand{\FrontChapter}[1]{\cleardoublepage\chapter*{#1}\phantomsection\addcontentsline{toc}{chapter}{#1}\gdef\CurrentChapter{#1}}
\newcommand{\MonographCover}{%
 \hypersetup{pageanchor=false}\thispagestyle{empty}\begingroup
 \begin{tikzpicture}[remember picture,overlay]
 \fill[RCPlum] (current page.south west) rectangle (current page.north east);
 \node[anchor=north west,text=white,font=\sffamily\addfontfeatures{LetterSpace=16}\fontsize{9}{12}\selectfont] at ([xshift=.9in,yshift=-1in]current page.north west) {REALIZATION CALCULUS};
 \draw[RCGold,line width=.8pt] ([xshift=.92in,yshift=-1.52in]current page.north west) -- ++(.56in,0);
 \node[anchor=north west,text=white,align=left,inner sep=0pt,font=\rmfamily\fontsize{59}{66}\selectfont] at ([xshift=.88in,yshift=-1.92in]current page.north west) {Special\\Functions};
 \node[anchor=north west,text=white,align=left,inner sep=0pt,font=\rmfamily\fontsize{23}{29}\selectfont] at ([xshift=.92in,yshift=-4.32in]current page.north west) {Function families\\and their structure};
 \node[anchor=north west,text=RCPale,align=left,inner sep=0pt,font=\rmfamily\fontsize{13}{19}\selectfont] at ([xshift=.92in,yshift=-5.53in]current page.north west) {Coupled growth, arithmetic depth\\and finite resolution};
 \draw[white!25!RCPlum,line width=.45pt] ([xshift=.92in,yshift=1.29in]current page.south west) -- ([xshift=-.88in,yshift=1.29in]current page.south east);
 \node[anchor=south west,text=white,inner sep=0pt,font=\rmfamily\fontsize{14}{18}\selectfont] at ([xshift=.92in,yshift=.82in]current page.south west) {Komorebi P.};
 \end{tikzpicture}\null\endgroup\clearpage\hypersetup{pageanchor=true}
}
\newcommand{\MonographTitleLeaf}{%
 \thispagestyle{plain}\vspace*{13pt}
 \SmallLabel{Realization Calculus}\par
 \vspace{59pt}
 {\raggedright\fontsize{44}{51}\selectfont\color{RCPlum}Special\\Functions\par}
 \vspace{25pt}
 {\raggedright\fontsize{23}{29}\selectfont\color{RCPlum}Function families\\and their structure\par}
 \GoldRule
 {\fontsize{13}{19}\selectfont\color{RCMuted}Coupled growth, arithmetic depth\\and finite resolution\par}
 \vspace{76pt}
 {\fontsize{14}{19}\selectfont Komorebi P.\par}
 \vspace{22pt}
 {\fontsize{10.5}{15}\selectfont\color{RCMuted}A mathematical monograph\par}
 \clearpage
}
\newcommand{\MonographPreface}{%
 \FrontChapter{Preface}
 \section*{Structure beyond a finite window}
 The theory of special functions begins with explicit definitions, but the information those definitions carry need not be visible in a small sample of values. A contraction in a differential equation can determine the growth of an entire function. A prime omitted from an arithmetic sum can change its exact parameter signature. A finite collection of positive moment matrices can conceal a negative mass in the underlying measure.

 We study these distinctions through five families. Scalar nonlinear feedback leads to entire functions with explicit growth laws. Arithmetic depth leads to positive kernels and an exact inverse problem. Prime sieves give a setting in which positivity and finite detection can be separated. Zero orbits provide spectral coordinates. Coupled contraction functions bring local coefficients, global growth and finite observation into one system.

 The first seven sections develop the constructions, their principal arguments and worked examples. Ten appendices supply the longer proofs and computational details. The evidence register and glossary follow the appendices. The bibliography appears at the end of the book. We place the figures beside the results they illustrate.

 Each result is read with its own hypotheses. Classical inputs are identified where they enter. Exact rational certificates, numerical illustrations and analytic proofs remain distinct, and unresolved questions retain their stated scope. A change of representation does not, by itself, establish historical priority.

 \vspace{7pt}
 The recurring question is precise: what can be recovered from finite information, and what additional resolution is needed to distinguish the underlying structure?
 \clearpage
}
\newcommand{\MonographPart}[3]{%
 \clearpage\refstepcounter{part}\phantomsection\addcontentsline{toc}{part}{\texorpdfstring{Part #1\quad #2}{Part #1: #2}}\thispagestyle{plain}
 \gdef\CurrentChapter{SPECIAL FUNCTIONS}
 \vspace*{91pt}\SmallLabel{Part #1}\par\vspace{22pt}
 {\raggedright\hyphenpenalty=10000\fontsize{33}{40}\selectfont\color{RCPlum}#2\par}
 \vspace{13pt}\GoldRule
 \begin{minipage}{.85\linewidth}\fontsize{12.2}{18}\selectfont\color{RCMuted}#3\end{minipage}
 \vfill\SmallLabel{Special Functions}\par\clearpage
}
\makeatletter

\makeatother
\newcolumntype{P}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcommand{\dd}{\,d}
\newcommand{\A}{A_{a,\beta,Q}}
\newcommand{\Z}{Z_Q}
\providecommand{\tightlist}{\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}}

\title[Special Functions]{Special Functions}
\author{Komorebi P.}
\date{}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}
\providecommand{\openany}{}\renewcommand{\cleardoublepage}{\clearpage}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\makeatletter\newif\if@mainmatter\pretocmd{\mainmatter}{\@mainmattertrue}{}{}\makeatother

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother
\makeatletter
\@ifundefined{color@ink}{}{\colorlet{ink}{black}}%
\@ifundefined{color@Ink}{}{\colorlet{Ink}{black}}%
\@ifundefined{color@Text}{}{\colorlet{Text}{black}}%
\@ifundefined{color@accent}{}{\colorlet{accent}{black}}%
\@ifundefined{color@Accent}{}{\colorlet{Accent}{black}}%
\@ifundefined{color@Navy}{}{\colorlet{Navy}{black}}%
\@ifundefined{color@Muted}{}{\colorlet{Muted}{black}}%
\@ifundefined{color@muted}{}{\colorlet{muted}{black}}%
\@ifundefined{color@MutedInk}{}{\colorlet{MutedInk}{black}}%
\@ifundefined{color@bodyink}{}{\colorlet{bodyink}{black}}%
\@ifundefined{color@bodyInk}{}{\colorlet{bodyInk}{black}}%
\@ifundefined{color@RCInk}{}{\colorlet{RCInk}{black}}%
\@ifundefined{color@RCPlum}{}{\colorlet{RCPlum}{black}}%
\@ifundefined{color@RCMulberry}{}{\colorlet{RCMulberry}{black}}%
\@ifundefined{color@TextInk}{}{\colorlet{TextInk}{black}}%
\@ifundefined{color@DeepBlue}{}{\colorlet{DeepBlue}{black}}%
\@ifundefined{color@PaperInk}{}{\colorlet{PaperInk}{black}}%
\@ifundefined{color@inkblack}{}{\colorlet{inkblack}{black}}%
\@ifundefined{color@Blue}{}{\colorlet{Blue}{black}}%
\@ifundefined{color@Teal}{}{\colorlet{Teal}{black}}%
\@ifundefined{color@Primary}{}{\colorlet{Primary}{black}}%
\@ifundefined{color@inktext}{}{\colorlet{inktext}{black}}%
\@ifundefined{color@Dark}{}{\colorlet{Dark}{black}}%
\@ifundefined{color@heading}{}{\colorlet{heading}{black}}%
\@ifundefined{color@textink}{}{\colorlet{textink}{black}}%
\@ifundefined{color@Ocean}{}{\colorlet{Ocean}{black}}%
\@ifundefined{color@BookInk}{}{\colorlet{BookInk}{black}}%
\@ifundefined{color@ColorText}{}{\colorlet{ColorText}{black}}%

\renewcommand{\FrontChapter}[1]{\chapter*{#1}\gdef\CurrentChapter{#1}}
\renewcommand{\MonographPart}[3]{\part{#2}\noindent #3\par}
\let\cleardoublepage\clearpage

\ifdefined\hypersetup\hypersetup{hidelinks,colorlinks=false,linkcolor=black,citecolor=black,urlcolor=black}\fi

\makeatother
\let\cleardoublepage\clearpage\let\cleartooddpage\clearpage
\bookmarksetup{depth=3}

\KMbegin
\counterwithout*{figure}{chapter}\counterwithout*{table}{chapter}
\expandafter\def\csname KMF/13/01_asymmetric_functions.pdf\endcsname{1}%
\expandafter\def\csname KMP/13/01_asymmetric_functions.pdf\endcsname{1}
\expandafter\def\csname KMF/13/02_order_atlas.pdf\endcsname{2}%
\expandafter\def\csname KMP/13/02_order_atlas.pdf\endcsname{2}
\expandafter\def\csname KMF/13/03_complex_depth.pdf\endcsname{3}%
\expandafter\def\csname KMP/13/03_complex_depth.pdf\endcsname{3}
\expandafter\def\csname KMF/13/04_prime_polynomials.pdf\endcsname{4}%
\expandafter\def\csname KMP/13/04_prime_polynomials.pdf\endcsname{4}
\expandafter\def\csname KMF/13/05_sieve_boundary.pdf\endcsname{5}%
\expandafter\def\csname KMP/13/05_sieve_boundary.pdf\endcsname{5}
\expandafter\def\csname KMF/13/06_orbit_zeros.pdf\endcsname{6}%
\expandafter\def\csname KMP/13/06_orbit_zeros.pdf\endcsname{6}
\expandafter\def\csname KMF/13/07_weak_tap.pdf\endcsname{7}%
\expandafter\def\csname KMP/13/07_weak_tap.pdf\endcsname{7}
\expandafter\def\csname KMF/13/08_growth_type.pdf\endcsname{8}%
\expandafter\def\csname KMP/13/08_growth_type.pdf\endcsname{8}
\expandafter\def\csname KMF/13/09_tap_continuity.pdf\endcsname{9}%
\expandafter\def\csname KMP/13/09_tap_continuity.pdf\endcsname{9}
\expandafter\def\csname KMF/13/10_arithmetic_inverse.pdf\endcsname{10}%
\expandafter\def\csname KMP/13/10_arithmetic_inverse.pdf\endcsname{10}
\expandafter\def\csname KMF/13/11_prime_instability.pdf\endcsname{11}%
\expandafter\def\csname KMP/13/11_prime_instability.pdf\endcsname{11}
\expandafter\def\csname KMF/13/12_multi_prime_domain.pdf\endcsname{12}%
\expandafter\def\csname KMP/13/12_multi_prime_domain.pdf\endcsname{12}
\expandafter\def\csname KMF/13/13_signed_detector.pdf\endcsname{13}%
\expandafter\def\csname KMP/13/13_signed_detector.pdf\endcsname{13}
\expandafter\def\csname KMF/13/14_spectral_tail.pdf\endcsname{14}%
\expandafter\def\csname KMP/13/14_spectral_tail.pdf\endcsname{14}
\expandafter\def\csname KMF/13/15_spectral_poles.pdf\endcsname{15}%
\expandafter\def\csname KMP/13/15_spectral_poles.pdf\endcsname{15}
\expandafter\def\csname KMF/13/16_polyphase.pdf\endcsname{16}%
\expandafter\def\csname KMP/13/16_polyphase.pdf\endcsname{16}
\expandafter\def\csname KMF/13/17_tree_addresses.pdf\endcsname{17}%
\expandafter\def\csname KMP/13/17_tree_addresses.pdf\endcsname{17}
\expandafter\def\csname KMF/13/18_parameter_regimes.pdf\endcsname{18}%
\expandafter\def\csname KMP/13/18_parameter_regimes.pdf\endcsname{18}
\expandafter\def\csname KMF/13/coupled_01_matrix.pdf\endcsname{19}%
\expandafter\def\csname KMP/13/coupled_01_matrix.pdf\endcsname{19}
\expandafter\def\csname KMF/13/coupled_02_functions.pdf\endcsname{20}%
\expandafter\def\csname KMP/13/coupled_02_functions.pdf\endcsname{20}
\expandafter\def\csname KMF/13/coupled_03_growth.pdf\endcsname{21}%
\expandafter\def\csname KMP/13/coupled_03_growth.pdf\endcsname{21}
\expandafter\def\csname KMF/13/coupled_04_landscape.pdf\endcsname{22}%
\expandafter\def\csname KMP/13/coupled_04_landscape.pdf\endcsname{22}
\expandafter\def\csname KMF/13/coupled_05_certification.pdf\endcsname{23}%
\expandafter\def\csname KMP/13/coupled_05_certification.pdf\endcsname{23}
\expandafter\def\csname KMF/13/coupled_06_polyphase.pdf\endcsname{24}%
\expandafter\def\csname KMP/13/coupled_06_polyphase.pdf\endcsname{24}
\expandafter\def\csname KMF/13/coupled_07_reduction_geometry.pdf\endcsname{25}%
\expandafter\def\csname KMP/13/coupled_07_reduction_geometry.pdf\endcsname{1}
\expandafter\def\csname KMF/13/coupled_08_inverse.pdf\endcsname{26}%
\expandafter\def\csname KMP/13/coupled_08_inverse.pdf\endcsname{2}
\expandafter\def\csname KMF/13/figures/01_asymmetric_functions.pdf\endcsname{1}%
\expandafter\def\csname KMP/13/figures/01_asymmetric_functions.pdf\endcsname{1}
\expandafter\def\csname KMF/13/figures/02_order_atlas.pdf\endcsname{2}%
\expandafter\def\csname KMP/13/figures/02_order_atlas.pdf\endcsname{2}
\expandafter\def\csname KMF/13/figures/03_complex_depth.pdf\endcsname{3}%
\expandafter\def\csname KMP/13/figures/03_complex_depth.pdf\endcsname{3}
\expandafter\def\csname KMF/13/figures/04_prime_polynomials.pdf\endcsname{4}%
\expandafter\def\csname KMP/13/figures/04_prime_polynomials.pdf\endcsname{4}
\expandafter\def\csname KMF/13/figures/05_sieve_boundary.pdf\endcsname{5}%
\expandafter\def\csname KMP/13/figures/05_sieve_boundary.pdf\endcsname{5}
\expandafter\def\csname KMF/13/figures/06_orbit_zeros.pdf\endcsname{6}%
\expandafter\def\csname KMP/13/figures/06_orbit_zeros.pdf\endcsname{6}
\expandafter\def\csname KMF/13/figures/07_weak_tap.pdf\endcsname{7}%
\expandafter\def\csname KMP/13/figures/07_weak_tap.pdf\endcsname{7}
\expandafter\def\csname KMF/13/figures/08_growth_type.pdf\endcsname{8}%
\expandafter\def\csname KMP/13/figures/08_growth_type.pdf\endcsname{8}
\expandafter\def\csname KMF/13/figures/09_tap_continuity.pdf\endcsname{9}%
\expandafter\def\csname KMP/13/figures/09_tap_continuity.pdf\endcsname{9}
\expandafter\def\csname KMF/13/figures/10_arithmetic_inverse.pdf\endcsname{10}%
\expandafter\def\csname KMP/13/figures/10_arithmetic_inverse.pdf\endcsname{10}
\expandafter\def\csname KMF/13/figures/11_prime_instability.pdf\endcsname{11}%
\expandafter\def\csname KMP/13/figures/11_prime_instability.pdf\endcsname{11}
\expandafter\def\csname KMF/13/figures/12_multi_prime_domain.pdf\endcsname{12}%
\expandafter\def\csname KMP/13/figures/12_multi_prime_domain.pdf\endcsname{12}
\expandafter\def\csname KMF/13/figures/13_signed_detector.pdf\endcsname{13}%
\expandafter\def\csname KMP/13/figures/13_signed_detector.pdf\endcsname{13}
\expandafter\def\csname KMF/13/figures/14_spectral_tail.pdf\endcsname{14}%
\expandafter\def\csname KMP/13/figures/14_spectral_tail.pdf\endcsname{14}
\expandafter\def\csname KMF/13/figures/15_spectral_poles.pdf\endcsname{15}%
\expandafter\def\csname KMP/13/figures/15_spectral_poles.pdf\endcsname{15}
\expandafter\def\csname KMF/13/figures/16_polyphase.pdf\endcsname{16}%
\expandafter\def\csname KMP/13/figures/16_polyphase.pdf\endcsname{16}
\expandafter\def\csname KMF/13/figures/17_tree_addresses.pdf\endcsname{17}%
\expandafter\def\csname KMP/13/figures/17_tree_addresses.pdf\endcsname{17}
\expandafter\def\csname KMF/13/figures/18_parameter_regimes.pdf\endcsname{18}%
\expandafter\def\csname KMP/13/figures/18_parameter_regimes.pdf\endcsname{18}
\expandafter\def\csname KMF/13/figures_v11/coupled_01_matrix.pdf\endcsname{19}%
\expandafter\def\csname KMP/13/figures_v11/coupled_01_matrix.pdf\endcsname{19}
\expandafter\def\csname KMF/13/figures_v11/coupled_02_functions.pdf\endcsname{20}%
\expandafter\def\csname KMP/13/figures_v11/coupled_02_functions.pdf\endcsname{20}
\expandafter\def\csname KMF/13/figures_v11/coupled_03_growth.pdf\endcsname{21}%
\expandafter\def\csname KMP/13/figures_v11/coupled_03_growth.pdf\endcsname{21}
\expandafter\def\csname KMF/13/figures_v11/coupled_04_landscape.pdf\endcsname{22}%
\expandafter\def\csname KMP/13/figures_v11/coupled_04_landscape.pdf\endcsname{22}
\expandafter\def\csname KMF/13/figures_v11/coupled_05_certification.pdf\endcsname{23}%
\expandafter\def\csname KMP/13/figures_v11/coupled_05_certification.pdf\endcsname{23}
\expandafter\def\csname KMF/13/figures_v11/coupled_06_polyphase.pdf\endcsname{24}%
\expandafter\def\csname KMP/13/figures_v11/coupled_06_polyphase.pdf\endcsname{24}
\expandafter\def\csname KMF/13/figures_v11/coupled_07_reduction_geometry.pdf\endcsname{25}%
\expandafter\def\csname KMP/13/figures_v11/coupled_07_reduction_geometry.pdf\endcsname{1}
\expandafter\def\csname KMF/13/figures_v11/coupled_08_inverse.pdf\endcsname{26}%
\expandafter\def\csname KMP/13/figures_v11/coupled_08_inverse.pdf\endcsname{2}
\expandafter\def\csname KMF/13/figures_v11/resolution_01_weak_tap.pdf\endcsname{27}%
\expandafter\def\csname KMP/13/figures_v11/resolution_01_weak_tap.pdf\endcsname{3}
\expandafter\def\csname KMF/13/figures_v11/resolution_02_growth_resolution.pdf\endcsname{28}%
\expandafter\def\csname KMP/13/figures_v11/resolution_02_growth_resolution.pdf\endcsname{4}
\expandafter\def\csname KMF/13/figures_v11/resolution_03_prime_precision.pdf\endcsname{29}%
\expandafter\def\csname KMP/13/figures_v11/resolution_03_prime_precision.pdf\endcsname{5}
\expandafter\def\csname KMF/13/figures_v11/resolution_04_prime_depth.pdf\endcsname{30}%
\expandafter\def\csname KMP/13/figures_v11/resolution_04_prime_depth.pdf\endcsname{6}
\expandafter\def\csname KMF/13/figures_v11/resolution_05_signed_detector.pdf\endcsname{31}%
\expandafter\def\csname KMP/13/figures_v11/resolution_05_signed_detector.pdf\endcsname{7}
\expandafter\def\csname KMF/13/figures_v11/resolution_06_degree_gap.pdf\endcsname{32}%
\expandafter\def\csname KMP/13/figures_v11/resolution_06_degree_gap.pdf\endcsname{8}
\expandafter\def\csname KMF/13/resolution_01_weak_tap.pdf\endcsname{27}%
\expandafter\def\csname KMP/13/resolution_01_weak_tap.pdf\endcsname{3}
\expandafter\def\csname KMF/13/resolution_02_growth_resolution.pdf\endcsname{28}%
\expandafter\def\csname KMP/13/resolution_02_growth_resolution.pdf\endcsname{4}
\expandafter\def\csname KMF/13/resolution_03_prime_precision.pdf\endcsname{29}%
\expandafter\def\csname KMP/13/resolution_03_prime_precision.pdf\endcsname{5}
\expandafter\def\csname KMF/13/resolution_04_prime_depth.pdf\endcsname{30}%
\expandafter\def\csname KMP/13/resolution_04_prime_depth.pdf\endcsname{6}
\expandafter\def\csname KMF/13/resolution_05_signed_detector.pdf\endcsname{31}%
\expandafter\def\csname KMP/13/resolution_05_signed_detector.pdf\endcsname{7}
\expandafter\def\csname KMF/13/resolution_06_degree_gap.pdf\endcsname{32}%
\expandafter\def\csname KMP/13/resolution_06_degree_gap.pdf\endcsname{8}
\let\KMOriginalGraphics\includegraphics
\DeclareDocumentCommand{\KMchaptergraphic}{O{}m}{%
  \ifcsname KMF/13/#2\endcsname
    \typeout{KMF:13:\csname KMF/13/#2\endcsname}%
    \ifnum\csname KMF/13/#2\endcsname>24\relax%
      \csname KMpacked/fig13b-\csname KMP/13/#2\endcsname\endcsname{#1}%
    \else%
      \csname KMpacked/fig13-\csname KMP/13/#2\endcsname\endcsname{#1}%
    \fi%
  \else
    \PackageError{Volume}{Unknown graphic #2 in work 13}{Check the figure map.}%
  \fi
}

\KMflowchapter\KMflowpart\KMflexfloats
\hypertarget{work13}{}\label{work13}\pdfbookmark[1]{13. Special Functions}{workmark13}

\hypersetup{pageanchor=true}

\frontmatter
\maketitle

\MonographPreface
\gdef\CurrentChapter{Contents}\tableofcontents
\par

\FrontChapter{Reading map}\label{w13:reading-map}
\section*{Five families, one mathematical question}
We study structural invariants in five families of special functions. Feedback scales, arithmetic frequencies, signed prime masses, rotation orbits, and coupled channels provide distinct settings. Their connections are established through specific formulas, invariants, and obstructions, not assumed from a shared vocabulary.

The argument starts with entire functions defined by contracted nonlinear feedback. It then studies arithmetic generating functions and prime-sieve measures, before passing to orbit spectral zeta functions and exact coefficient laboratories. Coupled entire systems connect several of these ideas, while a resolution atlas measures the difference between finite observation and global mathematical structure.

The main sections give defining formulas, stated hypotheses, mathematical consequences, and computational figures. Extended proofs follow as technical appendices. The final notes distinguish analytic proofs, finite checks, classical inputs, and questions that remain open.

\section*{Four starting constructions}
The first four families lead to distinct results: an entire-growth law, an obstruction to finite differential equations, a positivity boundary, and a rotation-invariant spectral coordinate. A coupled fifth family is developed in Part IV.

For asymmetric dilation, we construct entire solutions, establish the exact growth balance, and identify the intrinsic feedback banks. The off-diagonal case cannot be obtained by rescaling. We view this construction as a possible extension of the known tangent analogue with one dilation.

For complex arithmetic depth, we determine the exponential type, develop the coupled shift calculus, and establish strict positivity for the kernel in the sense defined below. We recover the parameters in the sense specified below and rule out a linear differential equation with polynomial coefficients. We consider this a possible extension of the arithmetic energy at integer depth.

For prime-sieve packets, we determine the moment field, study real Hankel singularities and the collapse of the positivity margin, and construct the arithmetic resolvent. The geometry of several primes gives a possible arithmetic specialization of the classical theory of orthogonal polynomials.

For the orbit spectral zeta function, we specialize known Mittag--Leffler seeds and spectral zeta methods to obtain meromorphic continuation, rational values at the indicated integers, a regularized product, and an orbit quotient that takes multiplicities into account.

\claim{An established diagonal antecedent}
The equation $f_q'(z)=1+f_q(qz)^2$, $f_q(0)=0$, is already present in
M\'endez~\cite[Example~2.4]{w13:Mendez2024}. It remains an
important baseline, but its definition is not a discovery of this project.
The asymmetric extension keeps two separate contractions and permits a
proved distinction from every amplitude/argument rescaling of that baseline.

\claim{How to read the evidence}
Theorem statements below concern exact infinite objects under the displayed
hypotheses. Plots and decimal roots illustrate them. Finite assertions check
implementations within recorded ranges. None of these three forms of evidence
establishes historical priority by itself.

The source archive preserves extended arguments, earlier review records, negative controls, and open questions. The evidence register distinguishes those records from the checks performed for this edition.

\mainmatter
\MonographPart{I}{Entire functions and their growth}{Contractions, coefficients and nonlinear feedback.}
\chapter{Contracted nonlinear feedback}\label{w13:ch:feedback}
\pageheading{FAMILY 1}{Two scales inside the function}
For real $0<q,r<1$, define the normalized odd solution
\[
\boxed{T_{q,r}'(z)=1+T_{q,r}(qz)T_{q,r}(rz),\qquad T_{q,r}(0)=0.}
\]
The contractions are part of the defining feedback. The function is symmetric
in $q,r$, but unequal scales retain left/right address information.
\fig{01_asymmetric_functions}{Computed Taylor curves. Each entire curve uses
terms through $z^{321}$; positive-coefficient Cauchy estimates bound the omitted
tail on each displayed interval. The black dashed curve is ordinary tangent.}
For $T_{q,r}(z)=\sum_{n\ge0}c_nz^{2n+1}$, $c_0=1$, coefficient matching gives
\[
c_n=\frac{1}{2n+1}\sum_{i=0}^{n-1}
q^{2i+1}r^{2(n-1-i)+1}c_ic_{n-1-i},\qquad n\ge1.
\]
In particular,
\[
T_{q,r}(z)=z+\frac{qr}{3}z^3+
\frac{q^2r^2(q^2+r^2)}{15}z^5+O(z^7).
\]
The coefficients are positive and bounded by tangent coefficients, giving a
convergent germ. If the solution is known on $|z|<R$, its integral equation
extends it to $|z|<R/\max(q,r)$. Repetition proves that it is entire.

The parameters can be recovered, up to swapping, from $c_1,c_2$. Put
$p=3c_1$ and $u=15c_2/p^2$. Then $q,r$ are the roots of
$x^2-\sqrt{u+2p}\,x+p=0$.

\pageheading{FAMILY 1\; /\; GROWTH}{A scale-balance atlas}
\[
\boxed{\rho(T_{q,r})=\rho\quad\text{where}\quad q^\rho+r^\rho=1.}
\]
Here $M_f(R)=\max_{|z|=R}|f(z)|$ and
$\rho(f)=\limsup_{R\to\infty}\log\log M_f(R)/\log R$ is the order of an entire function. Moreover $\log M_{T}(R)=O(R^\rho)$: the upper type is finite.
\smallfig{02_order_atlas}{The displayed values numerically solve the proved
characteristic equation. Colors saturate at order 7; the upper corner contains
larger orders. The dashed diagonal is the previously known one-scale family.}
\begin{tabular}{@{}lll@{}}\toprule
Scales & Order & Interpretation\\\midrule
$q=r=1/4$ & $1/2$ & Slow entire growth\\
$q+r=1$ & $1$ & Many distinct functions at one order\\
$q=r=1/\sqrt2$ & $2$ & Quadratic logarithmic growth scale\\
$q=r=3/4$ & $\log2/\log(4/3)$ & Approximately $2.4094208397$\\
\bottomrule\end{tabular}

\claim{Why this equation appears}
Nonnegative coefficients give $M(R)=T_{q,r}(R)$. The integral equation implies
\[
M(R)\le R[1+M(qR)M(rR)],
\]
\[
M(R)\ge(1-\alpha)R M(\alpha qR)M(\alpha rR),\quad0<\alpha<1.
\]
Taking logarithms turns product feedback into a sum over contracted scales.
Comparison with $CR^\rho$ proves the upper bound; comparison with
$cR^{\rho_\alpha}$, where $(\alpha q)^{\rho_\alpha}+
(\alpha r)^{\rho_\alpha}=1$, proves the lower bound. Letting $\alpha\uparrow1$
gives the same order. The complete interval-induction proof is given in Appendix~\ref{w13:app:growth}.

%
\pageheading{DILATION\; /\; GROWTH THEOREM}{The exact order has positive lower type}
The single-channel result extends to finite positive feedback banks. Here a
bank has weights $h_j>0$ with $\sum_jh_j=1$, contractions
$0<q_j,r_j<1$, and normalized solution
\[
F'(z)=1+\sum_jh_jF(q_jz)F(r_jz),\qquad F(0)=0.
\]
Write $M(R)=M_F(R)$ and let $q_j^{\rho_j}+r_j^{\rho_j}=1$.
Then, with $\rho=\max_j\rho_j$,
\[
\boxed{0<\liminf_{R\to\infty}\frac{\log M(R)}{R^\rho}
\le\limsup_{R\to\infty}\frac{\log M(R)}{R^\rho}<\infty.}
\]
Thus logarithmic growth is trapped between two positive multiples of
$R^\rho$. In particular,
\[
\lim_{R\to\infty}\frac{\log\log M(R)}{\log R}=\rho.
\]
The theorem does not assert that $\log M(R)/R^\rho$ has a limit.
\fig{08_growth_type}{Finite-radius logarithmic growth and its proved lower
comparison. The normalized curves illustrate scale dependence; the plot is
not a proof of convergence to a type constant. Analytic truncation envelopes
and ordinary high-precision rounding are recorded separately.}
\claim{A lower bound at the exact exponent}
Choose a maximizing channel $(h,q,r)$ and integrate over a fixed-width
terminal interval. Let
\[
L=1/h,\quad C=\max\left(\frac{qL}{1-q},\frac{rL}{1-r}\right),\quad
B=L+\frac{2}{\min(q,r)},\quad c_-=\frac{\log2}{(B+C)^\rho}.
\]
The result is the explicit all-radius bound
\[
\log M(R)\ge c_-(R+C)^\rho,\qquad R\ge2.
\]
Unlike a fixed fractional window, the terminal window loses only an additive
radius. The shift $C$ absorbs that loss without changing the exponent.

\pageheading{DILATION\; /\; PROOF}{A translated power comparison}
Write $H(R)=\log M(R)$. Positivity gives
\[
M(R)\ge h\int_{R-L}^{R}M(qt)M(rt)\dd t
\ge M(q(R-L))M(r(R-L)),\qquad R\ge B.
\]
The choice of $C$ ensures
\[
q(R-L)+C\ge q(R+C),\qquad r(R-L)+C\ge r(R+C).
\]
On the seed interval $[2,B]$, $H(R)\ge\log R\ge\log2\ge c_-(R+C)^\rho$.
If this comparison holds at the two child radii, then
\[
\begin{aligned}
H(R)&\ge H(q(R-L))+H(r(R-L))\\
&\ge c_-\{[q(R-L)+C]^\rho+[r(R-L)+C]^\rho\}\\
&\ge c_-(q^\rho+r^\rho)(R+C)^\rho=c_-(R+C)^\rho.
\end{aligned}
\]
Let $Q_* =\max(q,r)$ and $d=(1-Q_*)B+Q_*L>0$. Each child radius is at
most $R-d$ and at least two. Induction on successive intervals of length
$d$ propagates the seed comparison to every $R\ge B$. The argument uses
monotonicity of positive powers and works also when $\rho<1$.

\claim{Explicit upper constants are available too}
Set $Q=\max_j\max(q_j,r_j)$, $m=\min_j\min(q_j,r_j)$,
$\Delta=\log(1/m)$, and $B_+=\max_j\log(1/(q_jr_j))+\log2$.
Choose an integer $K$ with $Q^{-K}\ge3/m$ and put
\[
V_K=(2^{K+1}-1)\log2+(2^{K+1}-K-2)\log(1/Q),
\]
\[
c_+=e^{-\rho}(V_K+1+\Delta+B_+).
\]
Then $\log M(R)\le c_+R^\rho-\log R-B_+$ for $R\ge e$.
The tangent majorant $M(1)<2$, followed by the integral recurrence on radii
$Q^{-k}$, bounds the initial seed by $V_K$. The logarithmic-radius comparison
then supplies the displayed upper constant. The full induction is in Appendix A.

These constants are constructive and conservative. Their purpose is to
establish two-sided growth, not to estimate the optimal type.

\pageheading{FAMILY 1\; /\; SEPARATION}{More than a rescaled one-scale seed}
\claim{Nonrescaling theorem}
If $q\ne r$, then $T_{q,r}$ cannot equal $A f_s(Bz)$ for nonzero constants
$A,B$ and any real $0<s<1$, where $f_s'=1+f_s(sz)^2$ is the known family.

Suppose such an equality held. Normalization gives $AB=1$. Write $p=qr$,
$u=q^2+r^2$, and let $\rho$ be the common order. The first two nontrivial
coefficients and the growth law force
\[
B^2s^2=p,\qquad s^2=u/2,\qquad 2s^\rho=q^\rho+r^\rho=1.
\]
Consequently
\[
2\left(\frac{q^2+r^2}{2}\right)^{\rho/2}=q^\rho+r^\rho.
\]
For $\rho\ne2$, strict convexity or concavity of $x^{\rho/2}$ forces $q=r$.
For the exceptional case $\rho=2$, we have $u=1$, $s^2=1/2$, $B^2=2p$.
The two $z^7$ coefficients become
\[
\frac{p^3(3-p^2)}{315}\quad\text{and}\quad\frac{11p^3}{1260}.
\]
Their equality forces $p=1/2$ and again $(q-r)^2=u-2p=0$.
This completes the exceptional-order case.

\claim{A worked order-one member}
\[
T_{1/3,2/3}(z)=z+\frac{2}{27}z^3+
\frac{4}{2187}z^5+\frac{232}{11160261}z^7+O(z^9).
\]
It has order one, and $T_{1/3,2/3}(1)\approx1.0759239897408249$.
The diagonal point $q=r=1/2$ gives
$f_{1/2}(z)=\sqrt2\sinh(z/\sqrt2)$. Every off-diagonal member is separated
from all rescaled diagonal members by the theorem above.

\claim{A combinatorial address formula}
Sum over full ordered binary trees with $n$ internal vertices. A vertex with
$i$ internal vertices in its left subtree and $j$ in its right contributes
\[
\frac{q^{2i+1}r^{2j+1}}{2(i+j+1)+1}.
\]
Multiply these factors over internal vertices, then sum over trees. Root
splitting reproduces the coefficient recurrence exactly. Unequal contractions
therefore record left and right path lengths separately.
For related tree enumerations, see \cite{w13:Blasiak2011,w13:Knessl2006}.
The factor at each vertex here comes from the differential recurrence.

This is a precise separation result from one authenticated antecedent.
It does not prove that no earlier author studied the asymmetric equation.

\pageheading{FAMILY 1\; /\; TAPS}{Feedback banks and weak-channel sensitivity}\label{w13:sec:banks}
Choose finitely many channels $j=1,\ldots,J$, with $h_j>0$, $\sum_jh_j=1$,
and $0<q_j,r_j<1$. Define
\[
F_\Theta'(z)=1+\sum_jh_jF_\Theta(q_jz)F_\Theta(r_jz),\qquad F_\Theta(0)=0.
\]
These taps act inside the nonlinear definition. With
$\mu_1=\sum_jh_jq_jr_j$ and
$\mu_2=\sum_jh_jq_jr_j(q_j^2+r_j^2)$,
\[
F_\Theta(z)=z+\frac{\mu_1}{3}z^3+\frac{\mu_1\mu_2}{15}z^5+O(z^7).
\]
If $q_j^{\rho_j}+r_j^{\rho_j}=1$, then
\[
\boxed{\rho(F_\Theta)=\max_{j\text{ active}}\rho_j.}
\]
The positive weights alter local coefficients. The most expansive active
channel determines the asymptotic order. A zero-weight channel is removed
before taking the maximum.
\fig{07_weak_tap}{A two-channel example: scales $(1/4,1/4)$ with weight
$1-\varepsilon$, and $(3/4,3/4)$ with weight $\varepsilon$.
The function varies continuously on every fixed compact set, while its growth
order jumps when the second channel becomes active.}
For $0<\varepsilon\le1$ the order is $\log2/\log(4/3)$; at $\varepsilon=0$
it is $1/2$. Coefficients depend continuously on $\varepsilon$ and are
dominated by those of the entire $f_{3/4}$. Dominated convergence of the Taylor
series therefore proves uniform convergence on compact sets as
$\varepsilon\downarrow0$.

This gives a useful design distinction: finite-window similarity does not
control entire growth order. For a bank with weights $1/4,3/4$ at these scales,
\[
F(z)=z+\frac7{48}z^3+\frac{427}{30720}z^5+
\frac{176681}{188743680}z^7+O(z^9).
\]

%
\pageheading{DILATION\; /\; TAPS}{A quantitative compact-continuity law}
Fix the contractions and let $h,g$ be two normalized nonnegative tap vectors.
Set $Q=\max_j\max(q_j,r_j)<1$ and $d=\|h-g\|_1$. Then
\[
\boxed{\sup_{|z|\le R}|F_h(z)-F_g(z)|
\le\frac{d}{4}\,[R f_Q'(R)-f_Q(R)].}
\]
The right side is an explicitly defined entire majorant. It measures local
sensitivity without asserting continuity of the asymptotic growth order.
\fig{09_tap_continuity}{Computed weak-tap differences lie below the proved
compact bound. For a slow/faster two-channel bank, $d=2\varepsilon$, so the
envelope is $\varepsilon[R f_{3/4}'(R)-f_{3/4}(R)]/2$.}
Each $c_n(h)$ is a positive polynomial homogeneous of degree $n$ in the
weights. Coefficientwise comparison gives
$c_n(h)\le d_n(Q)(\sum_jh_j)^n$, where $f_Q=\sum_nd_n(Q)z^{2n+1}$.
Every weight partial derivative on the simplex lies in $[0,nd_n(Q)]$.
The positive and negative parts of $h-g$ each have mass $d/2$, giving
$|c_n(h)-c_n(g)|\le(d/2)nd_n(Q)$.
Summing this inequality uses
$\sum_nnd_n(Q)R^{2n+1}=[Rf_Q'(R)-f_Q(R)]/2$.

\pageheading{DILATION\; /\; PARAMETERS}{An analytic family with a discontinuous invariant}
For fixed finite $J$, allow complex $h_j,q_j,r_j$, with
$|q_j|,|r_j|<1$. The coefficient recurrence defines polynomials in all these
parameters. On a compact parameter set choose $Q<1$ and $W>0$ such that
$|q_j|,|r_j|\le Q$ and $\sum_j|h_j|\le W$. Then
\[
|c_n(h,q,r)|\le W^n d_n(Q),
\qquad
\sum_n|c_n|R^{2n+1}\le W^{-1/2}f_Q(\sqrt W R).
\]
Normal convergence proves joint holomorphic dependence on parameters and
argument throughout this domain. Signed and complex banks have entire
solutions, but the positive-bank growth theorem is not asserted for them.

\claim{The weak-tap example now has both sides quantified}
For the bank with scales $(1/4,1/4)$ and $(3/4,3/4)$, weights
$1-\varepsilon,\varepsilon$, the functions converge on every compact set
as $\varepsilon\downarrow0$. The preceding envelope gives a linear bound
in $\varepsilon$. At every $\varepsilon>0$, the order is
$\log2/\log(4/3)$, while at zero it is $1/2$.

The new lower-type theorem does not contradict this: its lower constant
depends on the active faster weight and can tend to zero as that channel
vanishes. For $\varepsilon=10^{-3}$ one constructive lower constant is
about $1.4496\times10^{-9}$; a conservative upper constant is about $90.4392$.

\claim{Identifying a bank has unavoidable equivalences}
Permuting channels, swapping the scales within a channel, or merging
duplicate scale pairs by adding their weights leaves the function unchanged.
The two-scale single-channel inverse is exact up to swapping. A general
minimal-bank identifiability theorem beyond these equivalences is not proved.

The resulting research target is specific: determine optimal growth type,
possible logarithmic oscillations, and minimal-bank identifiability. A finite
plot cannot settle any of those questions.

\MonographPart{II}{Arithmetic depth and signed measures}{Complex parameters, positive kernels and the boundaries of positivity.}
\chapter{Arithmetic at complex depth}\label{w13:ch:arithmetic}
\pageheading{FAMILY 2}{Arithmetic energy at complex depth}
For real $a>1/2$, $\beta>0$, and integer $Q\ge1$, define
\[
\boxed{\A(s)=\sum_{\substack{n\ge2\\(n,Q)=1}}
\mu(n)^2n^{-2a}(1-n^{-\beta})^{2s},\qquad s\in\mathbb C.}
\]
The complex power uses the real logarithm of $1-n^{-\beta}>0$.
The squarefree weights are nonnegative. For the related coefficients
with signed M\"obius weights, see \cite{w13:Coffey2006}.
The atom $n=1$ is excluded because its logarithm is undefined. At positive
integer depths its omitted contribution would be zero. At depth zero the
corresponding mass-one atom is absent. In particular, $A(0)=Z_Q(2a)-1$, where
\[
Z_Q(v)=\sum_{\substack{n\ge1\\(n,Q)=1}}\mu(n)^2n^{-v}
=\frac{\zeta(v)}{\zeta(2v)}\prod_{p\mid Q}(1+p^{-v})^{-1},\qquad v>1.
\]
\fig{03_complex_depth}{Left: $a=\beta=2$ at real depths, using the exact
zeta--Newton representation at 90-digit working precision. Right: initial
squarefree frequencies and weights for $Q=1$. Only finitely many atoms are
shown; the proof uses the infinite support.}
Let $\mathcal S_Q=\{n\ge2:\mu(n)^2=1,\ (n,Q)=1\}$ and
$\lambda_n=-2\log(1-n^{-\beta})$. Then
\[
A(s)=\sum_{n\in\mathcal S_Q}w_ne^{-\lambda_ns},\qquad w_n=n^{-2a}.
\]
The positive weights are summable, and the distinct support frequencies decrease to zero.
If $p_*$ is the least prime not dividing $Q$, then
\[
\tau=-2\log(1-p_*^{-\beta}),\qquad M=\Z(2a)-1,
\]
\[
|A(s)|\le M e^{\tau\max(-\Re s,0)}.
\]
This proves local uniform convergence and entire continuation. The first atom
dominates $A(-t)$ as $t\to\infty$, so the entire function has exact order one
and exponential type $\tau$.

\pageheading{FAMILY 2\; /\; CALCULUS}{Closed shifts, infinite differential complexity}
The Euler product for $Z_Q$ shows that only
$\operatorname{rad}(Q)=\prod_{p\mid Q}p$ matters. Expansion of the depth factor gives
\[
\boxed{\A(s+1)=\A(s)-2A_{a+\beta/2,\beta,Q}(s)
+A_{a+\beta,\beta,Q}(s).}
\]
The fractional transfer and Newton formulas are
\[
\A(s+t)=\sum_{j\ge0}(-1)^j\binom{2t}{j}A_{a+j\beta/2,\beta,Q}(s),
\]
\[
\A(t)=\sum_{j\ge0}(-1)^j\binom{2t}{j}[\Z(2a+j\beta)-1].
\]
They converge absolutely and locally uniformly: binomial coefficients have
at most polynomial growth on compact parameter sets, while the shifted sums
decay geometrically. The subtraction of one is essential at noninteger depth.

\claim{No polynomial-coefficient linear ODE}
Suppose $\sum_{j=0}^{r}P_j(s)A^{(j)}(s)=0$, where the $P_j$ are polynomials and are not all zero.
At $s=-t$, divide by the exponential of the first support atom. The remaining
tail is exponentially smaller, so the polynomial
$\sum_jP_j(-t)(-\lambda_{p_*})^j$ tends to zero exponentially and must vanish
identically. Remove that atom and repeat. Every support frequency therefore
satisfies $\sum_jP_j(s)(-\lambda_n)^j=0$ for all $s$.
For fixed $s$, this polynomial in $\lambda$ has infinitely many distinct
roots. All its coefficients vanish. Thus all $P_j$ are zero, a contradiction.

The function is \textbf{not D-finite in depth}. This excludes identification
in the depth variable with fixed finite-parameter hypergeometric or Meijer
G functions and ordinary finite D-finite combinations. It does not exclude
nonalgebraic substitutions or representations by known non-D-finite functions.

\claim{Strict positive complex kernel}
For distinct complex points $s_i$, $K_{ij}=A(s_i+\overline{s_j})$ is strictly
positive definite. A zero quadratic form would force a finite exponential
sum to vanish at every $\lambda_n$. Their accumulation at zero invokes the
identity theorem; derivatives at zero then give a nonsingular Vandermonde
system. On the real axis, $(-1)^jA^{(j)}(s)>0$ for every $j\ge0$.

\pageheading{FAMILY 2\; /\; ASYMPTOTICS}{An arithmetic sector law}
The negative real direction is governed by the first admissible prime. The
positive direction is governed by the density of infinitely many squarefree
integers. These are different pieces of the same entire function.

Let
\[
\alpha=\frac{2a-1}{\beta},\qquad
\delta_Q=\frac1{\zeta(2)}\prod_{p\mid Q}\frac{p}{p+1}.
\]
As $|s|\to\infty$ in any closed sector
$|\arg s|\le\pi/2-\epsilon$ with $0<\epsilon<\pi/2$,
\[
\boxed{\A(s)=\frac{\delta_Q}{\beta}B(\alpha,2s+1)
+O_{a,\beta,Q,\epsilon}\left(|s|^{-(2a-1/2)/\beta}\right).}
\]
In particular,
\[
\A(s)\sim\frac{\delta_Q\Gamma(\alpha)}{\beta}(2s)^{-\alpha}.
\]
The principal power is used in the right half-plane. The beta expression is
an asymptotic continuous-density model, not an identity with the arithmetic sum.

\claim{Proof mechanism}
Squarefree inclusion--exclusion gives
\[
\sum_{\substack{n\le x\\(n,Q)=1}}\mu(n)^2
=\delta_Q x+O_Q(\sqrt{x}).
\]
Integrate against $g_s(x)=x^{-2a}(1-x^{-\beta})^{2s}$ on $[1,\infty)$.
The density term becomes the beta integral after $y=x^{-\beta}$. Partial
integration bounds the error by
$C_Q\int_1^\infty\sqrt{x}|g_s'(x)|\dd x$.
The two derivative terms are beta integrals with decay exponent
$(2a-1/2)/\beta$; $|s|/\Re s$ stays bounded in the stated sector.
This gives the error term and then the leading asymptotic.

\claim{One complex example}
At $a=\beta=2$, $Q=1$,
\[
A(1/2+i/4)\approx
0.06033183289343401791658
-0.007412384053785436251981\,i.
\]
Direct finite sums and a zeta--Newton evaluation agree within the recorded
omitted-tail envelope. This is an ordinary high-precision example, not an
interval certificate.

Mixed Dirichlet-character weights provide matrix-valued positive kernels.
Individual off-diagonal entries may be signed or complex, so complete
monotonicity is asserted only for the positive principal family.

%
\pageheading{ARITHMETIC DEPTH\; /\; INVERSE}{The function encodes its parameters}
The complete exact analytic germ determines
\[
\boxed{a,\quad\beta,\quad\operatorname{rad}(Q).}
\]
Precisely, two admissible triples define the same germ if and only if these
three quantities agree. Prime powers in $Q$ are invisible because the terms
use only coprimality. A finite Taylor polynomial or noisy measurements are
different inputs from the complete germ in this theorem.

Let the support integers be $n_1<n_2<\cdots$, frequencies
$\lambda_j=-2\log(1-n_j^{-\beta})$, and weights $w_j=n_j^{-2a}$.
Starting at $R_1=A$, peel the ordered atoms:
\[
\lambda_j=\lim_{t\to\infty}\frac{\log R_j(-t)}t,\qquad
w_j=\lim_{t\to\infty}e^{-\lambda_jt}R_j(-t),
\]
\[
R_{j+1}(s)=R_j(s)-w_je^{-\lambda_js}.
\]
Every limit follows from the isolated largest remaining frequency and the
positive summable tail. Thus the exact function determines its spectral list.

The counting law $N_Q(x)=\delta_Qx+O_Q(\sqrt x)$ gives
\[
\lambda_j=2\delta_Q^\beta j^{-\beta}
[1+O_{Q,\beta}(j^{-1/2}+j^{-\beta})],
\quad
\beta=-\lim_{j\to\infty}\frac{\log\lambda_j}{\log j}.
\]
Once $\beta$ is recovered,
\[
n_j=(1-e^{-\lambda_j/2})^{-1/\beta},\qquad
a=-\frac{\log w_j}{2\log n_j}.
\]
Prime membership in this integer support then recovers the excluded prime
set. The reconstruction is exact from infinite data; it does not certify
that a finite search has found every excluded prime.

Classical Laplace uniqueness provides a comparison for the inverse mechanism.
The parameter-specific extraction, frequency-rank law, and explicit instability
are proved locally in the complete arithmetic route.

\pageheading{ARITHMETIC DEPTH\; /\; RESOLUTION}{Separation improves while subtraction worsens}
\fig{10_arithmetic_inverse}{The frequency-rank estimates converge toward
the depth exponent. Later-atom peeling at large negative depth also has a
rapidly growing subtraction condition factor. These are finite examples
from the checked arithmetic run, not certified floating-point intervals.}
If earlier atoms have been removed exactly, set
$\Delta_j=\lambda_j-\lambda_{j+1}>0$, $M_{j+1}=\sum_{k>j}w_k$.
The logarithmic secant
\[
\widehat\lambda_j(t,h)=\frac{\log R_j(-t-h)-\log R_j(-t)}h
\]
obeys, for $t\ge0$, $h>0$,
\[
0\le\lambda_j-\widehat\lambda_j(t,h)
\le\frac1h\log\left(1+\frac{M_{j+1}}{w_j}e^{-\Delta_jt}\right).
\]
This improves with negative depth. But relative error in $A(-t)$ can be
amplified after subtraction by
\[
\kappa_j(t)=\frac{A(-t)}{R_j(-t)}
\sim\frac{w_1}{w_j}e^{(\lambda_1-\lambda_j)t}.
\]
For the displayed $Q=1$ example, the third-atom subtraction at $t=500$
has a condition factor of roughly $10^{108.8}$. Exact uniqueness therefore
does not promise easy recovery from ordinary precision.

\pageheading{ARITHMETIC DEPTH\; /\; STABILITY}{A large prime can hide in every finite window}
For a prime $p\nmid Q$, any $R\ge0$, and integer $k\ge0$,
\[
\boxed{\sup_{|s|\le R}|A_{a,\beta,Q}^{(k)}(s)-A_{a,\beta,Qp}^{(k)}(s)|
\le\lambda_p^k e^{R\lambda_p}\frac{Z_Q(2a)}{p^{2a}+1}.}
\]
The difference consists of the $p$-divisible admissible squarefree atoms.
Their frequencies are at most $\lambda_p$ and their total weight is the
Euler-factor expression on the right. Termwise differentiation proves the
bound for every derivative.
\fig{11_prime_instability}{The proved compact-window envelope shrinks as
the excluded prime increases. At $a=\beta=2$, $Q=1$, $R=5$, excluding
$p=10007$ changes the entire window by at most approximately
$1.0749\times10^{-16}$. The depth-zero difference is known exactly.}
The radical differs for every such prime, while all bounded-window derivatives
converge to those of $A_Q$. Without a bound on excluded primes, there is no
uniformly stable inverse from these windows to the radical parameter.

The same distinction appears in weak taps: exact structural invariants can
change under perturbations that are small at finite resolution.

\pageheading{ARITHMETIC DEPTH\; /\; REALIZATION}{An infinite feature space with arithmetic labels}
For the ordered support, define $\phi_s(j)=\sqrt{w_j}e^{-\lambda_js}$.
The kernel $A(s+\overline t)$ is its weighted $\ell^2$ Gram kernel.
Summability and bounded frequencies make every feature vector well defined.

If a weighted $\ell^2$ combination produces the zero entire function,
Cauchy--Schwarz makes its coefficients absolutely summable. Successive
dominant-frequency peeling then forces every coefficient to vanish. This
gives an injective Hilbert realization, and all finite derivative Hankel
matrices have full rank: a nonzero polynomial in $\lambda$ cannot vanish
on the infinite frequency support.

\claim{Fixed-modulus character resolution}
For characters $\chi,\psi$ modulo a fixed $Q$, let
$\eta=\chi\overline\psi$. When $\eta$ is nonprincipal, the elementary
squarefree character sum is $O_Q(\sqrt x)$, with no density term.
The same sector partial-integration argument therefore gives
\[
A_{\chi,\psi}(s)
=O_{a,\beta,Q,\epsilon}(|s|^{-(2a-1/2)/\beta}),
\qquad |\arg s|\le\pi/2-\epsilon.
\]
Compared with the principal $|s|^{-(2a-1)/\beta}$ scale, this is faster
by $|s|^{-1/(2\beta)}$. The modulus is fixed; the constants are not asserted uniform as $Q$ grows. Individual off-diagonal functions can be complex and are not asserted
completely monotone.


\chapter{Prime sieves and signed measures}\label{w13:ch:sieves}
\pageheading{FAMILY 3}{An infinite prime shelf changes the packets}
For a prime $p$ and $\lambda\ge-1$, let
\[
x_n=(1-n^{-2})^2,\qquad
\nu_{p,\lambda}=\sum_{n\ge1}\mu(n)^2n^{-4}
(1+\lambda\mathbf1_{p\mid n})\delta_{x_n}.
\]
Define monic orthogonal polynomials $P_m^{(k;p,\lambda)}$ for the measure
$x^k\dd\nu_{p,\lambda}$, $k\ge0$ integer. The zero atom has mass one at
$k=0$ and is annihilated when $k\ge1$.
\fig{04_prime_polynomials}{Left: degree-two packets for $p=2$, depth zero.
Right: initial atom masses. Strength $-1$ deletes every even squarefree atom;
strength $0$ is the original measure; strength $1$ doubles that shelf.}
The exact moments are finite zeta stencils:
\[
M_j^{p,\lambda}=\sum_{r=0}^{2j}(-1)^r\binom{2j}{r}
\frac{\zeta(4+2r)}{\zeta(8+4r)}
\left(1+\frac{\lambda}{p^{4+2r}+1}\right).
\]
All polynomial coefficients belong to $\mathbb Q(\pi^{-2},\lambda)$.
With $\Delta=M_0M_2-M_1^2$,
\[
P_1=x-\frac{M_1}{M_0},\qquad
P_2=x^2-\frac{M_0M_3-M_1M_2}{\Delta}x+
\frac{M_1M_3-M_2^2}{\Delta}.
\]
The infinitely many positive nodes make every Hankel matrix strictly positive
definite throughout $\lambda\ge-1$. Hence all degrees exist, with positive
norms, real simple zeros in $(0,1)$, and interlacing.

\pageheading{FAMILY 3\; /\; BOUNDARY}{Finite positivity can conceal a signed defect}
Let $\nu_{\mathrm{non}p}$ and $\nu_p$ be the restrictions of the
undeformed measure $\nu_{p,0}$ to indices not divisible by $p$ and divisible
by $p$, respectively. Then
$\nu_{p,\lambda}=\nu_{\mathrm{non}p}+(1+\lambda)\nu_p$.
Let $A_m,B_m$ be the order-$m$ Hankel matrices of these two unscaled
positive measures. Both are positive definite.
Thus
\[
\tau_m(\lambda)=\det(A_m+(1+\lambda)B_m)
=\det A_m\prod_{i=1}^{m}[1+(1+\lambda)\eta_i],
\]
where $\eta_i>0$ are the eigenvalues of $A_m^{-1/2}B_mA_m^{-1/2}$.
Every determinant root is real and below $-1$; possible coefficient poles
occur there, although numerator cancellation is possible.
\fig{05_sieve_boundary}{The line is a proved bound for $p=2$; dots are
ordinary high-precision pencil roots. A defect $\lambda=-1.001$ eventually
violates positivity even though it can pass low-order checks.}
The nearest root is $-1-\delta_m$, with
\[
\delta_m=\min_{\substack{f\in\mathbb R[x]\setminus\{0\}\\\deg f<m}}
\frac{\int f^2\dd\nu_{\mathrm{non}p}}{\int f^2\dd\nu_p}>0,
\qquad\delta_m\downarrow0.
\]
To prove the limit, approximate a continuous bump supported at the isolated
node $x_p$ by polynomials on $[0,1]$. The numerator tends to zero while the
denominator retains the $p^{-4}$ atom. Hence every $\lambda<-1$ eventually
produces a negative finite-degree quadratic form.

For $p=2$, test with $f(x)=x(1-x)^{m-2}$, $m\ge2$:
\[
\delta_m\le\frac{4096}{81}\left(\frac{16M_0}{17}-1\right)
\left(\frac{272}{567}\right)^{2(m-2)},\qquad M_0=105\pi^{-4}.
\]
This follows from $x_2=9/16$ and $x_n\ge64/81$ at nonzero odd nodes.
Exactly $\delta_1=p^4$; the limit is an infinite-resolution phenomenon.

\pageheading{FAMILY 3\; /\; TRANSPORT}{Classical operations with arithmetic coordinates}
The depth tilt $x^k$ is a Christoffel transformation. Suppressing $p,\lambda$,
\[
P_m^{(k+1)}(x)=\frac{P_{m+1}^{(k)}(x)
-[P_{m+1}^{(k)}(0)/P_m^{(k)}(0)]P_m^{(k)}(x)}{x}.
\]
The numerator vanishes at zero. All roots are positive, so the displayed
denominator coefficient is nonzero. For shifted Hankel determinants $\tau_m^{(k)}=\det[M_{k+i+j}]_{i,j<m}$,
with $\tau_0^{(k)}=1$,
\[
\tau_m^{(k)}\tau_m^{(k+2)}-(\tau_m^{(k+1)})^2
=\tau_{m+1}^{(k)}\tau_{m-1}^{(k+2)}>0,\qquad m\ge1.
\]
This is the Desnanot--Jacobi identity applied to exact arithmetic moments.
The construction mechanism is classical.

\claim{An endpoint mass is numerically delicate}
For the undeformed depth-zero measure, set $\nu_\theta=\nu+\theta\delta_0$,
$\theta\ge-1$. Write $h_j=\int P_j(x)^2\dd\nu(x)$ and
$K_m(x,y)=\sum_{j=0}^{m}P_j(x)P_j(y)/h_j$.
The Uvarov formula~\cite{w13:Uvarov1969} is
\[
P_m^{[\theta]}(x)=P_m(x)-
\frac{\theta P_m(0)}{1+\theta K_{m-1}(0,0)}K_{m-1}(x,0),
\]
with $K_{-1}=0$ for degree zero. The mass at zero is recovered by
\[
1\le\frac1{K_m(0,0)}\le1+(M_0-1)(7/16)^{2m}.
\]
The lower bound comes from the zero atom, whose mass is one. The test polynomial
$(1-x)^m$ gives the upper bound since every other node is at least $9/16$.
At finite degree $K_m(0,0)<1$, because no nonzero polynomial can vanish at
all the other infinitely many nodes. Complete mass removal is valid, while
$1-K_m(0,0)$ becomes very small. This explains the conditioning problem.

\claim{The resolvent is non-D-finite}
For $\lambda\ge-1$, the Stieltjes function $S_{p,\lambda}(z)=\int(z-x)^{-1}\dd\nu_{p,\lambda}(x)$
has infinitely many isolated poles at the positive-weight nodes $x_n\to1$.
A solution of a finite rational-coefficient linear ODE has only finitely many
possible finite singular points. The germ at $z=2$ therefore is not D-finite.
This is a general infinite-atomic-resolvent mechanism, specialized here to
arithmetic data.

The full packet sequence also cannot be an affine copy of a continuous Jacobi
sequence: compact moment determinacy would equate a purely atomic measure with
a continuous one. An inherited Laguerre scaling limit remains compatible with
this separation of the complete families.

%
\pageheading{PRIME SIEVES\; /\; MULTIPLE PARAMETERS}{Overlap is part of the arithmetic}
For a finite set $F$ of distinct primes, define
\[
\nu_{F,\boldsymbol\lambda}
=\sum_{n\ge1}\mu(n)^2n^{-4}
\prod_{p\in F}(1+\lambda_p\mathbf1_{p\mid n})\delta_{x_n},
\quad x_n=(1-n^{-2})^2.
\]
For real strengths, the exact positivity domain is
\[
\boxed{\lambda_p\ge-1\quad\text{for every }p\in F.}
\]
Sufficiency is termwise positivity. If one strength is below $-1$, the
atom $n=p$ isolates its negative factor. The other strengths do not occur
at that atom. At every simultaneous deletion endpoint, primes outside
$F$ still supply infinitely many positive nodes, so all Hankel matrices
remain strictly positive definite.

The exact coordinate formula is
\[
M_j(\boldsymbol\lambda)=\sum_{r=0}^{2j}(-1)^r\binom{2j}{r}
\frac{\zeta(4+2r)}{\zeta(8+4r)}
\prod_{p\in F}\left(1+\frac{\lambda_p}{p^{4+2r}+1}\right).
\]
Coefficients of the monic families lie in
$\mathbb Q(\pi^{-2},\lambda_p:p\in F)$.
For two primes, the overlap term is visible:
\[
M_j=M_j(0,0)+\lambda_pU_{p,j}+\lambda_qU_{q,j}
+\lambda_p\lambda_qU_{pq,j}.
\]
Here $U_{pq,j}>0$ is the $pq$-divisible submeasure moment. The family
does not reduce to adding separate prime responses without their overlap.

\pageheading{PRIME SIEVES\; /\; FINITE TESTS}{Moment positivity is a weaker requirement}
\fig{12_multi_prime_domain}{The exact positive-measure domain and the
order-one moment test have different parameter geometry. Regions passing
a finite test outside the safe orthant still contain negative atoms.}
For primes two and three,
\[
M_0=105\pi^{-4}(1+\lambda_2/17)(1+\lambda_3/82).
\]
Both $(0,0)$ and $(-34,-164)$ have positive total mass. Their midpoint
$(-17,-82)$ has zero mass. Thus the parameter set passing the order-one
positive-definiteness test is nonconvex. This particular midpoint argument
does not establish nonconvexity of the semidefinite test, which permits zero.
For that test, take the two points $(0,0)$ and $(-34,-246)$.
The normalized masses $M_0/(105\pi^{-4})$ there are $1$ and $2$.
Their convex combination with weights $3/5$ and $2/5$ is
$(-68/5,-492/5)$, where the normalized mass is $-1/25$.
Thus the order-one semidefinite feasible set is also nonconvex,
by a separate counterexample.

\claim{A separate additive family has different geometry}
For weights $1+\sum_{p\in F}\gamma_p\mathbf1_{p\mid n}$, positivity is
equivalent to
\[
1+\sum_{\gamma_p<0}\gamma_p\ge0.
\]
Every prime subset appears at its squarefree product, proving necessity.
Checking each atom proves sufficiency. Its finite Hankel matrices are affine
in $\gamma$, so the semidefinite feasible sets are convex spectrahedra.
The multiplicative family has genuine overlap terms and polynomial parameter
dependence. These are two distinct deformations, with distinct domains.

\pageheading{PRIME SIEVES\; /\; CONSTRUCTIVE WITNESS}{Every negative prime atom has a finite detector}
For an integer $a\ge2$, let
\[
L_a(x)=\prod_{n=1}^{a-1}\frac{x-x_n}{x_a-x_n},\quad
C_a=L_a(1),\quad r_a=\frac{1-x_{a+1}}{1-x_a}<1,
\]
\[
f_{a,m}(x)=L_a(x)\left(\frac{1-x}{1-x_a}\right)^m.
\]
This polynomial kills every lower node, equals one at $x_a$, and has
absolute value at most $C_ar_a^m$ at every higher node.
\fig{13_signed_detector}{A rational detector for $p=3$, $\lambda_3=-1.1$,
$\lambda_2=1$. The first exact bound proving negativity is $m=5$, so a
Hankel matrix of order eight detects the signed defect.}
Set $C_F=\prod_{q\in F}\max(1,|1+\lambda_q|)$. The summable tail gives
\[
\int f_{p,m}^2\dd\nu
\le\frac{1+\lambda_p}{p^4}+
\frac{C_FC_p^2}{3p^3}r_p^{2m}.
\]
Hence the quadratic form is negative whenever
$pC_FC_p^2r_p^{2m}/3<-(1+\lambda_p)$.
For rational strengths this is an exact rational certificate. It needs no
numerical eigenvalue calculation. A depth tilt $x^k$ replaces the negative
atom contribution by $(1+\lambda_p)x_p^k/p^4$.

\pageheading{PRIME SIEVES\; /\; FIBERS}{Real singularities survive multiple deletions}
Fix all strengths except $\lambda_p$, with the others at least $-1$.
The remaining moment matrix has the form $A_m+(1+\lambda_p)B_m$, where
$A_m$ is the $p$-free part and $B_m$ the $p$-divisible part. Both are
positive definite, even at other deletion endpoints: primes outside $F$
supply the first support, and integers $p\ell$ the second.

Thus every one-variable determinant fiber has exact degree $m$ and all
roots real below $-1$. Its nearest margin satisfies
\[
\delta_m=\min_{\substack{f\in\mathbb R[x]\setminus\{0\}\\\deg f<m}}
\frac{\int f^2\dd\nu_{p\text{-free}}}
{\int f^2\dd\nu_{p\text{-divisible}}},\qquad\delta_m\downarrow0.
\]
The detector yields, for $C_\kappa=\prod_{q\ne p}\max(1,1+\lambda_q)$,
\[
\delta_{p+m}\le\frac{pC_\kappa C_p^2}{3}r_p^{2m}.
\]
The denominator retains the atom $p$; all lower nodes in the numerator are
killed. This extends the prime-two bound to every prime and to simultaneous
positive or deletion strengths. It does not assert simple roots or global
multivariate real stability.

If at least two positive-domain strengths are nonzero, the complete monic
sequence cannot equal a one-prime sequence on the same variable and nodes.
Compact moment determinacy equates normalized measures; the fixed mass at
zero fixes their scale; atom weights at the individual primes then read off
every strength. An arbitrary affine change of variable is outside this separator.

\MonographPart{III}{Orbit spectra and exact coordinates}{Spectral continuation and the coefficient language of polyphase transforms.}
\chapter{Spectral functions of zero orbits}\label{w13:ch:spectra}
\pageheading{FAMILY 4}{One spectral address for each rotation orbit}
For integer $N\ge2$, define the classical Mittag--Leffler seed~\cite[\S10.46]{w13:DLMF}
\[
d_N(w)=\sum_{n\ge0}\frac{(-1)^nw^n}{(Nn)!}=E_{N,1}(-w),
\qquad D_N(z)=d_N(z^N).
\]
Let $w_j$ be the nonzero zeros of $d_N$, counted with multiplicity. Each
corresponds to one rotation orbit of $N$ zeros of $D_N$. Using
$\operatorname{Arg}w\in(-\pi,\pi]$, define
\[
\boxed{\mathcal Z_N(s)=\sum_jw_j^{-s},\qquad\Re s>1/N.}
\]
\fig{06_orbit_zeros}{For $N=4$, the four real/imaginary zeros in each orbit
share one positive coordinate $w=z^4$. The plot shows the first six orbits.
Multiplicity is retained by the definition; simplicity is not assumed in general.}
The bound $|d_N(w)|\le e^{|w|^{1/N}}$ and the finite-order zero-counting theorem
give absolute local uniform convergence in the stated half-plane. Since the
order is below one and $d_N(0)=1$, the Hadamard factorization has genus zero:
\[
d_N(w)=\prod_j(1-w/w_j).
\]
At positive integers, a log derivative gives
\[
-w\frac{d_N'(w)}{d_N(w)}=\sum_{k\ge1}\mathcal Z_N(k)w^k.
\]
If $a_n=(-1)^n/(Nn)!$ and $b_k=\mathcal Z_N(k)$, then
\[
b_k=-ka_k-\sum_{j=1}^{k-1}a_jb_{k-j}.
\]
Thus every positive integer value is rational without numerical zero finding.

\pageheading{FAMILY 4\; /\; REDUCTIONS}{Classical anchors and the open spectral frontier}
The first values are
\[
\begin{aligned}
\mathcal Z_N(1)&=\frac1{N!},\\
\mathcal Z_N(2)&=\frac1{(N!)^2}-\frac2{(2N)!},\\
\mathcal Z_N(3)&=\frac1{(N!)^3}-\frac3{N!(2N)!}+\frac3{(3N)!}.
\end{aligned}
\]
\begin{tabular}{@{}llll@{}}\toprule
$N$ & $\mathcal Z_N(1)$ & $\mathcal Z_N(2)$ & $\mathcal Z_N(3)$\\\midrule
2 & $1/2$ & $1/6$ & $1/15$\\
3 & $1/6$ & $1/40$ & $53/13440$\\
4 & $1/24$ & $17/10080$ & $691/9979200$\\
5 & $1/120$ & $5/72576$ & $997/1743565824$\\
\bottomrule\end{tabular}

\claim{Two exact Hurwitz-zeta reductions}
For $N=2$, $d_2(w)=\cos\sqrt w$, whose zeros are
$w_j=\pi^2(j+1/2)^2$, $j\ge0$. Therefore
\[
\mathcal Z_2(s)=\pi^{-2s}\zeta(2s,1/2).
\]
For $N=4$,
\[
D_4(z)=\cos(z/\sqrt2)\cosh(z/\sqrt2),
\]
and the rotation quotient has one zero
$w_j=(\sqrt2\pi)^4(j+1/2)^4$ per orbit. Hence
\[
\mathcal Z_4(s)=(\sqrt2\pi)^{-4s}\zeta(4s,1/2).
\]
These anchors are classical reductions. The general spectral-zeta mechanism
also has substantial antecedents, including hypergeometric zero zeta functions.

\claim{Global meromorphic continuation}
The half-plane definition has a meromorphic extension to the
whole complex plane. The following sections prove its sole pole, special values,
and regularized product using a branch-safe Mellin representation.
These are worked spectral results from established analytic mechanisms.
Residue-weighted sums involving derivatives at zeros remain a separate
question, especially when multiplicities occur.

%
\pageheading{ORBIT SPECTRA\; /\; CONTINUATION THEOREM}{Global meromorphic continuation}
For every integer $N\ge2$, the orbit zeta has a meromorphic continuation to
the whole complex plane with exactly one pole:
\[
\boxed{s=1/N,\qquad
\operatorname{Res}_{s=1/N}\mathcal Z_N(s)=\frac{\sin(\pi/N)}{N\pi}.}
\]
Its exact absolute-convergence abscissa is $1/N$. At nonpositive integers,
\[
\boxed{\mathcal Z_N(-m)=0\quad(m\ge0),\qquad
\mathcal Z_N'(0)=-\log N.}
\]
The zeta-regularized product of the orbit coordinates is consequently
$\exp[-\mathcal Z_N'(0)]=N$.
\fig{15_spectral_poles}{Pole and zero locations follow from the proved
continuation. The second panel shows the shifted extension, where a pole
ladder appears. These are exact structural locations rather than fitted roots.}
The continuation uses classical Mellin regularization. The contribution here is a complete local application with multiplicities,
principal branches, and all convergence hypotheses checked.

\pageheading{ORBIT SPECTRA\; /\; LARGE RADIUS}{A finite exponential sum controls the tail}
Put $E_N(t)=d_N(-t)=\sum_{n\ge0}t^n/(Nn)!$ and
$\omega=e^{2\pi i/N}$. For $x\ge0$,
\[
E_N(x^N)=\frac1N\sum_{j=0}^{N-1}e^{\omega^jx}.
\]
Root filtering proves this identity term by term: only powers divisible by
$N$ remain. The positive real exponential is dominant, so
\[
\log E_N(t)=t^{1/N}-\log N+O(e^{-\kappa_N t^{1/N}}),
\quad \kappa_N=1-\cos(2\pi/N)>0,
\]
with corresponding differentiated estimates on the positive ray.
\fig{14_spectral_tail}{Computed logarithmic derivatives of the finite
exponential sum approach one in the root-radius variable. The decaying
remainder supplies the Mellin continuation's large-radius input.}
\claim{Why complex zero arguments do not break the integral}
In a sufficiently narrow sector around negative $w$, choose the root
$x=(-w)^{1/N}$ near the positive real ray. The first exponential dominates
the other $N-1$ terms by a uniform real-part gap at large radius, so this
sector is eventually zero free. The finitely many remaining zeros avoid
the negative real ray because $d_N(-t)>0$ for $t\ge0$.
Thus all zero arguments have a uniform gap from the branch cut.
In particular, $|t+w_j|\ge c_N(t+|w_j|)$ for $t\ge0$.

\pageheading{ORBIT SPECTRA\; /\; MELLIN PROOF}{The two ends have different jobs}
For $1/N<\Re s<1$, the genus-zero log derivative and the angular gap give
absolute interchange in
\[
\mathcal Z_N(s)=\frac{\sin\pi s}{\pi}
\int_0^\infty t^{-s}\frac{d}{dt}\log E_N(t)\dd t.
\]
Each term uses the principal-branch beta integral
$\int_0^\infty t^{-s}(t+w)^{-1}\dd t=\pi w^{-s}/\sin\pi s$.
The denominator estimate bounds the absolute integral by a constant times
$|w|^{-\Re s}$, whose sum converges in this strip.

Near zero write $f(t)=(\log E_N)'(t)=\sum_{k\ge1}\alpha_kt^{k-1}$,
where $\alpha_k=(-1)^{k+1}\mathcal Z_N(k)$.
For any integer $K\ge1$, subtract $K$ terms on $[0,1]$:
\[
\begin{aligned}
I_K(s)={}&\int_0^1t^{-s}\left[f(t)-\sum_{k=1}^K\alpha_kt^{k-1}\right]\dd t
+\sum_{k=1}^K\frac{\alpha_k}{k-s}\\
&+\int_1^\infty t^{-s}\left[f(t)-\frac1N t^{1/N-1}\right]\dd t
+\frac{1}{N(s-1/N)}.
\end{aligned}
\]
The first integral is holomorphic for $\Re s<K+1$. The second is entire because
its remainder decays exponentially in $t^{1/N}$. The factor $\sin\pi s$ cancels
the positive-integer poles. Increasing $K$ covers the plane, leaving only
$1/N$. At nonpositive integers $I_K$ is regular, so the sine factor gives zero.

At zero the finite parts give
\(I_K(0)=\lim_{T\to\infty}[\log E_N(T)-T^{1/N}]=-\log N.\)
Since $(\sin\pi s/\pi)'_{s=0}=1$, this equals $\mathcal Z_N'(0)$.
Absolute convergence at a smaller real exponent would give a holomorphic
series across $1/N$, contradicting the pole and proving the exact abscissa.

\pageheading{ORBIT SPECTRA\; /\; SHIFTS}{A Hurwitz-type deformation and its determinant}
For real $a\ge0$, define initially
\[
\mathcal Z_N(s;a)=\sum_j(w_j+a)^{-s},\qquad\Re s>1/N.
\]
The rightward shift preserves avoidance of the negative branch cut.
Normalize the product with $E_N(a)$ and use
$\log E_N(a+t)$ in the Mellin argument.
For $a>0$ there are genuine simple poles at $s=1/N-k$, $k\ge0$:
\[
\boxed{\operatorname{Res}_{s=1/N-k}\mathcal Z_N(s;a)
=\frac{\sin(\pi/N)}{N\pi}\frac{(1-1/N)_k}{k!}a^k.}
\]
Indeed the large-radius derivative expands as
\[
\frac1N(a+t)^{1/N-1}
=\frac1N\sum_{k\ge0}\frac{(-1)^k(1-1/N)_k}{k!}a^kt^{1/N-1-k}
\]
as an asymptotic series. The alternating sign is canceled by
$\sin(\pi(1/N-k))=(-1)^k\sin(\pi/N)$.
At $a=0$ all secondary residues vanish.

The negative-integer values remain zero, and
\[
\mathcal Z_N'(0;a)=-\log[N E_N(a)],\qquad
\boxed{\prod_j^{\rm reg}(w_j+a)=N E_{N,1}(a).}
\]
The finite part $-\log N$ and normalization $-\log E_N(a)$ give a
zeta-regularized product, not an ordinary product. At $N=2$ it is
$2\cosh\sqrt a$, the classical half-integer spectral determinant reproduced
by the four shifted benchmarks. Functional equations and derivative-weighted
zero sums remain open here.
\chapter{Sequences, trees and polyphase}\label{w13:ch:sequences}
%
\pageheading{EXACT LABORATORY\; /\; COEFFICIENTS}{Integer coordinates for the nonlinear family}
Normalize the Taylor coefficients by
\[
A_n(q,r)=(2n+1)!c_n(q,r),\qquad A_0=1.
\]
The recurrence becomes
\[
\boxed{A_n=\sum_{i=0}^{n-1}\binom{2n}{2i+1}
q^{2i+1}r^{2(n-1-i)+1}A_iA_{n-1-i},\quad n\ge1.}
\]
Therefore $A_n\in\mathbb Z[q,r]$ has nonnegative coefficients and is
symmetric in its two variables. The first coordinates are
\[
\begin{aligned}
A_1&=2qr,\\
A_2&=8q^2r^2(q^2+r^2),\\
A_3&=q^3r^3[48(q^2+r^2)(q^4+r^4)+80q^2r^2].
\end{aligned}
\]
At $(q,r)=(1,1)$ these are the tangent numbers
$1,2,16,272,7936,\ldots$, listed as sequence A000182 in the OEIS~\cite{w13:OEIS}.
At $(1,2)$ the exact sequence begins
$1,4,160,35200,38041600,\ldots$.
\smallfig{17_tree_addresses}{Ordered trees retain left/right path information.
The two displayed shapes contribute different monomials to the same
factorial-normalized coefficient. Their labels are exact tree data.}
At rational scales, an integer denominator clearing is available. If $D$
clears every contraction denominator and $H$ clears every bank weight,
\[
H^nD^{n(n+1)}A_n\in\mathbb Z.
\]
The maximum root-path exponent sum over a full binary tree is $n(n+1)$.
The clearing provides exact sequence exports without implying a new OEIS entry.

\pageheading{EXACT LABORATORY\; /\; REGIMES}{A formal sequence is not always an analytic germ}
\smallfig[0.68]{18_parameter_regimes}{The full nonnegative real parameter map separates
finite-order entire functions, infinite-order entire edges, tangent, and
zero-radius formal series. Zero scales give the linear function.}
If $q>0$, $r>1$, the recurrence includes its $i=0$ term and gives
\[
c_n\ge\frac{q^nr^{n^2}}{3\cdot5\cdots(2n+1)}.
\]
The root test proves zero radius. By symmetry this covers either scale above
one, provided the other is positive. The exported positive integer asymmetric
rows belong to this formal regime.

If $0<q<1$, $r=1$, the equation is linear in the uncontracted value:
$T'=1+T(qz)T(z)$. A known coefficient on $|z|<R/q$ gives a linear ODE
there, so disk bootstrapping proves entire extension. On the positive ray,
$(\log T)'=T(qR)+1/T(R)\ge qR$, giving an exponential lower bound for
$T$. Substitution back gives, for $R\ge2/q$,
\[
\log T(R)\ge\frac R2\exp(q^3R^2/8-q/2).
\]
Thus the entire order is infinite. The corner $(1,1)$ is tangent with poles.
These exact boundaries protect the analytic interpretation of the catalog.

\pageheading{EXACT LABORATORY\; /\; PROJECTORS}{Polyphase sections preserve the full sequence}
For an ordinary generating function $G(z)=\sum_{m\ge0}a_mz^m$ and
integer $b\ge1$, write
\[
G(z)=\sum_{j=0}^{b-1}z^jG_j(z^b),\qquad
G_j(t)=\sum_{n\ge0}a_{bn+j}t^n.
\]
The root projector is
\[
P_{b,j}G(z)=\frac1b\sum_{k=0}^{b-1}\omega^{-jk}G(\omega^kz)
=z^jG_j(z^b),\qquad\omega=e^{2\pi i/b}.
\]
The same projector works on an EGF, but the section retains its original
factorials: $\sum_na_{bn+j}z^{bn+j}/(bn+j)!$.
Removing those denominators changes the representation and requires an
explicit transport. Root filtering does not do it automatically.

For causal FIR taps $h_\ell$, $b_m=\sum_\ell h_\ell a_{m-\ell}$ with
zero extension to negative indices, split $A(z)$ and $B(z)$ into $b$ phases.
Then $B_i(t)=\sum_jH_{ij}(t)A_j(t)$, where
\[
\boxed{H_{ij}(t)=\sum_{\substack{\ell\ge0\\j+\ell\equiv i\pmod b}}
h_\ell t^{(j+\ell-i)/b}.}
\]
The exponent is the nonnegative carry to the next phase block. This is an
exact coefficient law, with no approximation or loss of terms.

\pageheading{EXACT LABORATORY\; /\; TAPS}{The carry matrix is part of the filter}
\smallfig{16_polyphase}{A three-phase filter with taps $[1,2,-1]$.
The matrix carries terms across block boundaries. Interleaving its output
reproduces the direct scalar FIR calculation exactly.}
With these taps and $b=3$,
\[
H(t)=\begin{pmatrix}
1&-t&2t\\2&1&-t\\-1&2&1
\end{pmatrix}.
\]
The entries arise from the same congruence condition. For instance an input
in phase two shifted by one lands in phase zero of the next block, contributing
$2t$ to $H_{0,2}$.

\claim{Three operations that must be kept distinct}
For an EGF $E_a(z)=\sum_ma_mz^m/m!$, differentiation transports future
coefficients: $E_a^{(k)}=\sum_ma_{m+k}z^m/m!$.
Causal ordinary taps instead act by repeated zero-constant integration:
\[
E_b=\sum_\ell h_\ell I^\ell E_a.
\]
Multiplication of two EGFs gives Hurwitz convolution,
$b_m=\sum_{k=0}^m\binom mk a_kh_{m-k}$.
It is not ordinary sequence FIR convolution. Intrinsic nonlinear feedback
taps alter the defining family and are a fourth operation with their own
coefficient recurrence.

\pageheading{EXACT LABORATORY\; /\; REUSABLE CODE}{A catalog with explicit provenance}
The standard-library \texttt{family\_lab.py} exposes exact coefficient
polynomials, normalized sequences, positive-bank coefficients, rational
denominator clearing, root sections, Hurwitz products, ordinary FIR taps,
and polyphase filter matrices. The catalog contains 18 rows through index 12.

Every row records parameters, coefficient normalization, arithmetic regime,
and whether its entries are integers or rationals. Eight positive integer
asymmetric specializations are labeled zero-radius formal sequences. Entire
interior examples and an infinite-order edge are labeled separately.

\begin{tabular}{@{}P{0.27\linewidth}P{0.35\linewidth}P{0.30\linewidth}@{}}
\toprule
Example & First normalized coordinates & Interpretation\\\midrule
$(1,1)$ & $1,2,16,272,7936$ & Known tangent anchor\\
$(1,2)$ & $1,4,160,35200,38041600$ & Integer, formal radius zero\\
$(1/2,1/2)$ & $1,1/2,1/4,1/8,1/16$ & Scaled sinh, entire order one\\
$(1/3,2/3)$ & $1,4/9,160/729,18560/177147,\ldots$ & Asymmetric entire order one\\
\bottomrule
\end{tabular}

\claim{Implementation boundaries are enforced}
Phase residues and bases must be integers, and a phase bank cannot be empty.
The independent review found that fractional residues and zero phases were
previously accepted. Both domain-validation defects were fixed and covered
by regression assertions before publication.

The 8,038 exact API checks compare separate constructions: Picard integration,
sine/cosine tangent division, root filters in a cyclotomic quotient,
direct and phase-matrix taps, and coefficient-level antiderivatives.
They verify finite implementation ranges. The algebraic laws above have
separate proofs in Appendix E.

The catalog is ready for comparison with OEIS, with known anchors identified.
It makes no claim that an unmatched prefix establishes a new sequence, and
no sequence is represented here as a submitted or independently assigned OEIS entry.

\MonographPart{IV}{Coupled systems and finite resolution}{Interacting channels, global growth and finite observation.}
\chapter{Coupled contraction functions}\label{w13:ch:coupled}
%
\pageheading{COUPLED FAMILIES}{Coupled growth and the cost of resolution}
The coupled family consists of two entire functions whose derivatives depend on
contracted values of both components. Its growth exponent is the unique
positive number $\rho$ for which
\[
\operatorname{spr}\begin{pmatrix}q^\rho&r^\rho\\a^\rho&b^\rho\end{pmatrix}=1,
\qquad 0<q,r,a,b<1.
\]
Both functions have positive lower type and finite upper type at this order.
The positive eigenvector fixes the proportions of both type vectors. The
existence of an ordinary type limit remains open.
A similar spectral-radius equation governs dimension in graph-directed
constructions~\cite{w13:Mauldin1988}. Here the exponent measures growth.

\claim{Local coefficients reveal the coupling}
Two explicit parameter surfaces describe exactly when one normalized component
is an amplitude and argument rescaling of the other. Outside these surfaces,
the coefficients through degree seven recover all four ordered scales. This
provides an exact local inverse for the labeled pair.

\claim{Three ways finite observations can miss structure}
The resolution atlas compares a weak tap, a large excluded prime, and a negative
sieve atom. Each example links a structural change to a concrete observation
scale and a proved certificate.
\begin{center}
\renewcommand{\arraystretch}{1.35}
\begin{tabular}{@{}P{.22\linewidth}P{.31\linewidth}P{.39\linewidth}@{}}
\toprule
Example & Observation & What the certificate gives\\\midrule
Weak feedback tap & Values on a complex disk & An explicit compact error and a sufficient radius for separation\\
Excluded prime & Values and derivatives & Exact disk bounds and a negative-depth visibility bracket\\
Negative sieve atom & All polynomial tests up to a degree & Positive quadratic forms through degree four and a negative degree-seven witness\\
\bottomrule
\end{tabular}
\end{center}

We present the computed figures in this section and Section~\ref{w13:ch:resolution}.
We give the complete derivations in the appendices. The source archive
contains the alternative growth proof, exact laboratory, and review records.
The six-source literature comparison identifies classical antecedents.
Historical priority of the specific coupled results remains unresolved.

\claim{How to read the figures}
An exact rational bound supplies a certificate. A decimal display illustrates
its size. Numerical curves retain their stated truncation and precision, and
the universal growth and recovery statements rest on their proofs.
%

\pageheading{FAMILY 5}{Two functions exchange growth}
For four real contractions $0<q,r,a,b<1$, define the normalized pair
\[
\boxed{\begin{aligned}
U'(z)&=1+U(qz)V(rz),\\
V'(z)&=1+U(az)V(bz),\qquad U(0)=V(0)=0.
\end{aligned}}
\]
Each equation combines one value of $U$ with one value of $V$. The four
scales specify where that exchange occurs. Both functions begin with the
same unit slope, while later coefficients retain the two equations' different
scale addresses.
For comparison, see the nonlinear pantograph equation in
\cite{w13:Dascaliuc2025} and the coupled fractional boundary-value
problem in \cite{w13:Alrabaiah2020}. The equations and data differ.

\vfig[0.96]{coupled_01_matrix}{The worked pair
$(q,r,a,b)=(1/5,2/5,3/5,7/10)$ has exact order one. The two displayed
identities give the positive growth vector $(1/2,1)^T$.}

There is a unique entire solution pair. Both functions are odd, and every
odd Taylor coefficient is positive. The common order is governed by the
positive matrix
\[
P(s)=\begin{pmatrix}q^s&r^s\\a^s&b^s\end{pmatrix},
\qquad \operatorname{spr}P(\rho)=1.
\]
The eigenvector supplies the relative weights that a row sum misses. In
the example, the row sums at $s=1$ are $3/5$ and $13/10$. The coupled
system nevertheless has order exactly one in both components.

\pageheading{FAMILY 5 / CONSTRUCTION}{The coefficients preserve both addresses}
Write $U(z)=\sum_{n\ge0}u_nz^{2n+1}$ and
$V(z)=\sum_{n\ge0}v_nz^{2n+1}$, with $u_0=v_0=1$.
The first equation gives the exact recursion
\[
u_n=\frac1{2n+1}\sum_{i+j=n-1}
q^{2i+1}r^{2j+1}u_i v_j,\qquad n\ge1.
\]
The second replaces $(q,r)$ by $(a,b)$ while retaining the same products
$u_i v_j$. Thus each new coefficient uses the shared history of the pair.

\vfig[0.97]{coupled_02_functions}{For
$(q,r,a,b)=(1/3,2/3,1/2,3/4)$, the components separate despite their
common initial slope. These numerical curves use odd indices through 240.
The two truncations at indices 120 and 240 agree at $x=8$ to displayed
double precision.}

The first distinction already appears at degree three:
\[
U(z)=z+\frac{qr}{3}z^3+O(z^5),\qquad
V(z)=z+\frac{ab}{3}z^3+O(z^5).
\]
Induction gives $0<u_n,v_n\le2^{-n}$, which supplies a convergent germ.
If both functions are known on a disk of radius $R$, their integral
equations extend them to radius $R/Q$, where $Q=\max(q,r,a,b)<1$.
Repeating this step reaches every finite disk.

The numerical agreement above checks the plotted approximation. The later
certificate page supplies an exact bound on the omitted tail.

\pageheading{FAMILY 5 / GROWTH}{One order, two exact type proportions}
The entire functions have the same order $\rho$, with positive lower type
and finite upper type. Positivity places the maximum modulus on the positive
real axis, so $M_U(R)=U(R)$ and $M_V(R)=V(R)$.

\vfig[0.96]{coupled_03_growth}{The order-one example has different component
amplitudes. The right panel shows finite-radius slopes near one. The curves
use odd indices through 800. Agreement with index 400 is a numerical
diagnostic, and the order itself follows from the analytic proof.}

For $F_1=U$ and $F_2=V$, define
\[
\underline\tau_i=\liminf_{R\to\infty}\frac{\log M_{F_i}(R)}{R^\rho},
\qquad
\overline\tau_i=\limsup_{R\to\infty}\frac{\log M_{F_i}(R)}{R^\rho}.
\]
If $P(\rho)w=w$ with $w>0$, then both type vectors have precisely these
Perron proportions:
\[
\boxed{\underline{\boldsymbol\tau}=\underline\tau\,w,
\qquad\overline{\boldsymbol\tau}=\overline\tau\,w,
\qquad0<\underline\tau\le\overline\tau<\infty.}
\]
For the worked pair, both the lower type and the upper type of $V$ are
twice the corresponding type of $U$. Either both ordinary type limits
exist or neither does. Equality of the lower and upper types remains open.
The finite-radius slope picture does not decide that question.

\pageheading{FAMILY 5 / PARAMETER SPACE}{Growth follows a spectral surface}
The order is the unique positive solution of
\[
\boxed{(1-q^\rho)(1-b^\rho)=(ar)^\rho.}
\]
The left side increases from zero to one as $\rho$ increases. The right
side decreases from one to zero. Their unique crossing determines the
growth exponent without fitting a truncated Taylor curve.

\vfig[0.80]{coupled_04_landscape}{Numerical solutions of the proved
characteristic equation, with $r=2/5$ and $a=3/5$. The highlighted pair
$(q,b)=(1/5,7/10)$ has order exactly one by rational arithmetic.}

The order depends on the self scales $q,b$ and on the product $ar$ of
the cross scales. Holding $q,b,ar$ fixed preserves the order, while
changing the cross scales separately generally changes the functions and
their type proportions:
\[
\frac{w_1}{w_2}=\frac{r^\rho}{1-q^\rho}
=\frac{1-b^\rho}{a^\rho}.
\]
Consequently, equal order does not determine the family member. It fixes
one growth exponent within a larger parameter space. The coefficients
carry enough additional information to recover all four ordered scales
away from the reduction surfaces described below.

\pageheading{FAMILY 5 / PRECISION}{A coefficient list with a certified tail}
A finite Taylor list becomes an exact approximation certificate when it
is paired with a bound on a larger disk. Let $F$ be either component,
and let $F_N$ retain the odd indices $0,\ldots,N$.

\vfig[0.95]{coupled_05_certification}{Each curve is computed from an exact
rational upper bound for the same worked pair. Increasing the coefficient
count certifies a smaller uniform error on the stated complex disk.
The logarithmic plotting coordinates are rounded.}

Put $Q=\max(q,r,a,b)$. One elementary majorant starts with
$B(x)=x/(1-x^2)$ for $0\le x<1$ and works outward through the finite
contraction ladder using
\[
B(x)=x\bigl(1+B(Qx)^2\bigr).
\]
The integral equations show that this bounds both components on the disk
$|z|\le x$. For $S>R\ge0$, positivity then gives
\[
\boxed{\max_{|z|\le R}|F(z)-F_N(z)|
\le B(S)\left(\frac RS\right)^{2N+3}.}
\]
The exponent is the first omitted odd degree. Every later term has an
even smaller ratio between its values at radii $R$ and $S$.
For the worked pair, $N=30$, $R=1$ and $S=2$ give an error below
$1.600\times10^{-13}$ for both functions. The laboratory returns
rational interval endpoints, so the certificate survives decimal rounding.

\pageheading{FAMILY 5 / SEQUENCES}{The phase calculus transports the pair}
Use the derivative normalization
$A_n=(2n+1)!u_n$, $B_n=(2n+1)!v_n$. Its recurrence has integer
binomial weights:
\[
A_n=\sum_{i+j=n-1}\binom{2n}{2i+1}
q^{2i+1}r^{2j+1}A_iB_j,\qquad n\ge1.
\]
The second component again replaces $(q,r)$ by $(a,b)$.

\vfig[0.91]{coupled_06_polyphase}{The full derivative array of $V$ is split
into three residue lanes. We apply the taps $(1,-2,1)$ with the appropriate block carries,
then interleave the outputs. The result agrees exactly with direct convolution.}

These derivative arrays are polynomials with nonnegative integer
coefficients in the four scale variables. Their total degree is at most
$n(n+1)$. If every parameter denominator divides $D_0$, then
\[
D_0^{n(n+1)}A_n,\qquad D_0^{n(n+1)}B_n
\quad\hbox{are integers}.
\]
This uniform clearing factor makes exact rational families available to
integer sequence experiments. It need not be the smallest possible factor.

Ordinary taps on a derivative array correspond to repeated integration
shifts of its exponential generating function. Multiplication of two
exponential generating functions instead requires binomial convolution.
The catalog preserves that distinction and marks generic integer and
signed scale examples as formal series outside the proved analytic domain.

\pageheading{FAMILY 5 / REDUCTION}{Two surfaces where one component rescales to the other}
Set $p=qr$, $k=ab$, and use the ordinary Taylor coefficients $u_2,v_2$
at degree five. The exact separation quantity factors as
\[
\boxed{D=k^2u_2-p^2v_2
=\frac{pk ar}{15}(q^2-b^2)(qb-ar).}
\]

\vfig[0.88]{coupled_07_reduction_geometry}{The two reduction surfaces are
$q=b$ and $qb=ar$. Their union is exactly the zero set of $D$ in the
positive contraction domain. Outside this union, the components cannot
be obtained from each other by amplitude and argument rescaling.}

There exist nonzero complex constants $A,B$ with $V(z)=A\,U(Bz)$
if and only if $D=0$. On either surface, put $s=\sqrt{k/p}>0$.
The scalar family is defined by
$T_{x,y}'(z)=1+T_{x,y}(xz)T_{x,y}(yz)$, $T_{x,y}(0)=0$.
It gives the explicit reduction
\[
U(z)=\sqrt{s}\,T_{q,sr}(z/\sqrt{s}),\qquad
V(z)=s^{-1/2}T_{q,sr}(\sqrt{s}\,z).
\]
Both effective scales lie in $(0,1)$. Equality $U=V$ is more restrictive:
it occurs exactly when $\{q,r\}=\{a,b\}$.

This classifies relations between the normalized components. Separately,
no invertible constant linear coordinate change decouples the defining
operator into two autonomous scalar equations on every analytic input.
That operator statement does not exclude nonlinear changes of variables
or other special-function identities.

\pageheading{FAMILY 5 / RECOVERY}{Degree seven identifies the four scales}
Away from $D=0$, the six coefficients
$(u_1,v_1,u_2,v_2,u_3,v_3)$ uniquely recover the ordered parameters
$(q,r,a,b)$ in $(0,1)^4$. These are the coefficients at degrees three,
five and seven of the two labeled functions.

\vfig[0.92]{coupled_08_inverse}{Cubic terms recover the two scale products.
Fifth-degree terms leave at most two candidates for each remaining scale.
The seventh-degree terms select the unique admissible candidates when
$D\ne0$. Repeated quadratic roots are already unique.}

First $p=3u_1$ and $k=3v_1$. The possible values $x=q^2$ and $y=a^2$
satisfy
\[
p x^2-\frac{15u_2}{p}x+kp^2=0,\qquad
p y^2-\frac{15v_2}{k}y+k^3=0.
\]
For two distinct positive candidates $x,x'$, the predicted seventh
coefficients differ by
\[
u_3(x)-u_3(x')=\frac{pD}{7k^2}(x^2-x'^2)\ne0.
\]
The second component supplies the analogous separation for $y$.
Finally take the positive square roots and recover $r=p/q$, $b=k/a$.

This is an exact-data inverse theorem. Near a reduction surface, small
$D$ can make candidate predictions close, so a uniform stable inverse
does not follow. The degree-seven recovery and the reduction classification
are proved statements. Historical priority of these particular results
is addressed separately by the bounded literature comparison.
\chapter{Limits of finite observation}\label{w13:ch:resolution}
%
\pageheading{RESOLUTION ATLAS\; /\; WEAK TAPS}{A small change can alter the global order}
A feedback channel may be almost invisible on a fixed disk and still determine
the eventual growth of the function. Consider the normalized entire solution
\[
F_\varepsilon'(z)=1+(1-\varepsilon)F_\varepsilon(z/4)^2
 +\varepsilon F_\varepsilon(3z/4)^2,
\qquad F_\varepsilon(0)=0.
\]
Here $0\le\varepsilon\le1$. At $\varepsilon=0$, its entire order is $1/2$.
At every positive weight, the order becomes
$\rho=\log2/\log(4/3)\approx2.40942084$.

\vfig{resolution_01_weak_tap}{Left: divide the compact difference by the tap
weight to compare its shape. Right: the proved order jumps at zero. The dashed
curve is an analytic envelope. The function curves use 100-digit arithmetic
and have a normalized omitted-series bound below $5.26\times10^{-23}$ on
$0\le R\le1$. Floating rounding is separate from that tail bound.}

\claim{The unit disk comes with an exact error certificate}
Let $f_{3/4}=F_1$, with $f_{3/4}(z)=\sum_{n\ge0}d_nz^{2n+1}$.
Positive coefficients give
\[
\sup_{|z|\le R}|F_\varepsilon(z)-F_0(z)|
\le\varepsilon\sum_{n\ge1}nd_nR^{2n+1}.
\]
A rational coefficient sum and a positive-tail estimate prove that, on the
unit disk, the multiplier is less than $0.241890267$.
For $\varepsilon=10^{-12}$, the entire disk therefore changes by less than
$2.41890267\times10^{-13}$.

The observation window and the global invariant answer different questions.
Exact measurements can distinguish the functions. With an absolute error
allowance at least half the displayed bound, midpoint data can fit both.
The order concerns the limit through arbitrarily large radii, where the
active faster channel eventually matters.

\pageheading{RESOLUTION ATLAS\; /\; OBSERVATION RADIUS}{How far is far enough to guarantee separation?}
The growth theorem supplies positive lower type for the weak-tap function
and finite upper type for the slow function. For $0<\varepsilon\le1$ and $R\ge e$,
\[
\log F_\varepsilon(R)\ge c_\varepsilon R^\rho,
\qquad \log F_0(R)\le C_0\sqrt R,
\]
\[
c_\varepsilon=\frac{\log2}{(4/\varepsilon+8/3)^\rho},
\qquad C_0=e^{-1/2}(1+22\log2).
\]

\vfig{resolution_02_growth_resolution}{The left curve is a sufficient
radius obtained from conservative comparison constants. The right panel
shows why the lower bound for the perturbed function eventually exceeds the
upper bound for the slow one. These are bounds on logarithmic growth, rather
than numerical evaluations at the large plotted radii.}

\claim{An explicit sufficient radius}
Put
\[
R_2(\varepsilon)=\max\!\left\{
 e,\left(\frac{2C_0}{c_\varepsilon}\right)^{1/(\rho-1/2)},
 \left(\frac{2\log2}{c_\varepsilon}\right)^{1/\rho}\right\}.
\]
Then $F_\varepsilon(R)\ge2F_0(R)$ for every $R\ge R_2(\varepsilon)$.
The formula makes $c_\varepsilon R^\rho$ at least both
$2C_0\sqrt R$ and $2\log2$, and therefore at least their half-sum.
Exponentiating gives the factor of two.

For $\varepsilon=10^{-6}$, the formula is approximately
$1.237\times10^9$. This large radius is a guaranteed sufficient choice.
It is not the first radius at which a useful difference appears, and it does
not establish failure of every observation at smaller radii.
The exact formula carries the guarantee. Rounded figures illustrate its scale.

\pageheading{RESOLUTION ATLAS\; /\; ARITHMETIC PRECISION}{A large excluded prime hides in a fixed window}
Use the squarefree arithmetic family
\[
A_Q(s)=\sum_{\substack{n\ge2\\\mu(n)^2=1\\(n,Q)=1}}
 n^{-4}(1-n^{-2})^{2s},
\qquad D_p(s)=A_1(s)-A_p(s),
\]
where $p$ is prime. The difference contains exactly the squarefree atoms
divisible by $p$. Its largest frequency is
$\lambda_p=-2\log(1-p^{-2})$, and its total mass is
$D(4)/(p^4+1)$, with $D(4)=105/\pi^4$.

\vfig{resolution_03_prime_precision}{Left: analytic bounds for the
function and three derivatives on $|s|\le5$. The connecting curves show scale,
while the arithmetic statement applies at primes. Right: rational bounds
for three particular excluded primes. The bar height is the negative
base-ten logarithm of the bound, not a count of recovered digits.}

\claim{The full complex disk has a rational certificate}
For integer $k\ge0$,
\[
\sup_{|s|\le5}|D_p^{(k)}(s)|
<\frac{4(1-p^{-2})^{-10}}{3(p^4+1)}
 \left(\frac{2}{p^2-1}\right)^k.
\]
The inequality uses $D(4)<4/3$ and
$\lambda_p\le2/(p^2-1)$. Every quantity on the right is rational.
For $k=0$, upward decimal bounds are $1.283\times10^{-8}$ at $p=101$,
$1.287\times10^{-12}$ at $p=1009$, and $1.330\times10^{-16}$ at $p=10007$.

The excluded prime changes the exact inverse of the function.
Nevertheless, its effect becomes arbitrarily small on every fixed disk,
including in every fixed derivative order. A bounded error model therefore
needs an arithmetic parameter bound if it is to promise uniform recovery.

\pageheading{RESOLUTION ATLAS\; /\; NEGATIVE DEPTH}{Seeing the prime can make subtraction harder}
At negative real depth, the difference grows. The prime atom alone supplies
a lower bound, while the entire removed shelf supplies an upper bound:
\[
p^{-4}e^{\lambda_pT}\le D_p(-T)
\le\frac{D(4)}{p^4+1}e^{\lambda_pT},\qquad T\ge0.
\]
Choose a tolerance $\eta>D(4)/(p^4+1)$. Its unique crossing occurs between
\[
T_- =\frac{\log\!\bigl(\eta(p^4+1)/D(4)\bigr)}{\lambda_p},
\qquad
T_+ =\frac{\log(\eta p^4)}{\lambda_p}.
\]

\vfig{resolution_04_prime_depth}{At tolerance $10^{-6}$, the left panel
shows the analytic crossing brackets after rescaling each row by $T_+$.
The right panel shows a lower bound on the decimal cancellation scale when
subtracting full functions. Displayed endpoints and labels are ordinary
floating evaluations of exact formulas.}

For $p=101$, the difference is no larger than $10^{-6}$ through
$T_-=23307.789\ldots$, and at least that large by
$T_+=23690.516\ldots$. The decimals illustrate the formulas and are not
rounded interval certificates.

\claim{The direct positive difference and subtraction have different costs}
The $n=2$ atom in the full function proves
\[
\frac{A_1(-T)}{D_p(-T)}
\ge\frac{p^4+1}{16D(4)}e^{(\lambda_2-\lambda_p)T}.
\]
At $T_+$ for $p=101$, the base-ten logarithm of this lower bound is about
5924. Subtracting independently approximated full functions can therefore
amplify relative errors enormously. Evaluating the known positive difference
series is a different procedure. These conditioning figures impose no
universal precision requirement on every possible recovery algorithm.

\pageheading{RESOLUTION ATLAS\; /\; NEGATIVE ATOMS}{A degree-seven witness exposes a signed defect}
Let $x_n=(1-n^{-2})^2$, and change the prime-two sieve strength to
$\lambda_2=-1-\delta$. For a real polynomial $f$, the associated quadratic form is
\[
Q_\delta(f)=\sum_{\substack{n\ge1\\\mu(n)^2=1\\n\text{ odd}}}
 \frac{f(x_n)^2}{n^4}
-\delta\sum_{\substack{n\ge1\\\mu(n)^2=1\\n\text{ even}}}
 \frac{f(x_n)^2}{n^4}.
\]
Every even squarefree atom has negative mass. At $\delta=10^{-12}$,
the polynomial below certifies that this is detectable at finite degree.

\vfig{resolution_05_signed_detector}{The detector vanishes on the first
four positive shelves and equals one at the negative atom $n=2$.
The positive bar is an upper bound for the entire remaining positive tail.
The total upper bound is negative, so no omitted atom can reverse the
conclusion.}

\claim{The certificate uses rational arithmetic throughout}
Take $S=\{1,3,5,7\}$ and define
\[
P(x)=\prod_{n\in S}\frac{x-x_n}{x_2-x_n}
 \left(\frac{1-x}{1-x_2}\right)^3.
\]
Its degree is seven. All remaining positive nodes begin at $n=11$.
With
$C=756482048/20777538825$ and $r=3856/102487$, a complete tail bound gives
\[
Q_{10^{-12}}(P)\le-\frac{10^{-12}}{16}
 +\frac{C^2r^6}{3\cdot7^3}
 <-5.8845708899\times10^{-14}.
\]
The inequality is certified as a comparison of exact rational numbers.
The first four zeros remove the dominant positive contributions.
The factor $(1-x)^3$ suppresses the remaining cluster near one.
The construction exhibits a detecting degree, without asserting that degree
seven is the smallest possible choice.

\pageheading{RESOLUTION ATLAS\; /\; ALL LOW DEGREES}{Passing every coarse test can still miss the defect}
The previous witness would be less informative without a converse guarantee
at lower resolution. For the same defect $\delta=10^{-12}$, every nonzero
polynomial of degree at most four has strictly positive quadratic form. This quantifies
the information that the coarse test actually misses.

\vfig{resolution_06_degree_gap}{The blue boundary certifies positivity
for every polynomial through that degree. The orange boundary gives an
explicit detecting polynomial. The shaded gap remains unresolved by these
certificates. At $\delta=10^{-12}$, degrees through four pass, degree seven
fails, and degrees five and six are undecided here.}

\claim{Interpolation controls the whole polynomial space}
Choose the odd squarefree labels $n_i=1,3,5,7,11$, write $y_i=x_{n_i}$,
and put
\[
b_i=\prod_{j\ne i}\frac{\max(y_j,1-y_j)}{|y_i-y_j|},
\qquad K_4=\sum_{i=0}^{4}n_i^4b_i^2.
\]
Lagrange interpolation and weighted Cauchy--Schwarz show that, for every
polynomial $f$ of degree at most four,
\[
Q_\delta(f)\ge
\left(1-\frac{\delta K_4}{12}\right)
\sum_{i=0}^{4}n_i^{-4}f(y_i)^2.
\]
Exact rational comparison gives $12/K_4>7.9790\times10^{-11}>10^{-12}$.
A nonzero polynomial cannot vanish at all five selected nodes, so the right
side is strictly positive. Thus the order-five Hankel matrix is positive
definite, while the degree-seven witness makes the order-eight matrix fail
positive semidefiniteness.

The complete atlas contains the general interpolation and detector bounds.
Its reproducible check records 985 exact assertions and 16 floating algebra
checks. The proofs establish the universal statements. The tests verify the
stated finite certificates and implementations.
\MonographPart{V}{Proofs and mathematical evidence}{Complete arguments, reproducible calculations and their precise limits.}
%
\FrontChapter{The proof architecture}
In the illustrated sections we develop the definitions, decisive proof steps, and worked examples. The appendices provide the complete derivations, explicit constants, computational contracts, source comparisons, and unresolved questions. The original archive includes editable source files.

\begingroup\small\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}P{0.13\linewidth}P{0.35\linewidth}P{0.45\linewidth}@{}}
\toprule
Appendix & Proof chapter & Main dependencies\\\midrule
A & Dilation type and continuity & Positive coefficient recurrence, radius bootstrap, translated-radius comparison\\
B & Arithmetic inverse and character resolution & Summable positive atoms, squarefree counting, Euler factors, sector partial integration\\
C & Multiple-prime geometry and detectors & Exact moments, isolated-node polynomials, definite matrix pencils\\
D & Orbit continuation and shifts & Genus-zero product, branch separation, exponential sums, two-end Mellin subtraction\\
E & Integer sequences and polyphase laws & Factorial recurrence, ordered trees, root filtering, carry arithmetic\\
F & Coupled entire growth and type & Positive coupled recurrence, characteristic matrix, translated powers, left eigenvector\\
G & Component reduction and exact inverse & Cubic and fifth coefficients, factorization, seventh-coefficient separation\\
H & Constant linear operator structure & Projection fibers, polynomial interpolation, monomial tests\\
I & Quantitative resolution atlas & Tap type bounds, removed-prime mass, exact interpolation and tail certificates\\
J & Coupled exact laboratory & Derivative recurrence, denominator clearing, positive disk majorants\\
\bottomrule\end{tabular}\endgroup

\par

\par\clearpage
\expandafter\xdef\csname KMbackstate13part\endcsname{\number\value{part}}
\expandafter\xdef\csname KMbackstate13chapter\endcsname{\number\value{chapter}}
\expandafter\xdef\csname KMbackstate13section\endcsname{\number\value{section}}
\expandafter\xdef\csname KMbackstate13subsection\endcsname{\number\value{subsection}}
\expandafter\xdef\csname KMbackstate13subsubsection\endcsname{\number\value{subsubsection}}
\expandafter\xdef\csname KMbackstate13equation\endcsname{\number\value{equation}}
\expandafter\xdef\csname KMbackstate13figure\endcsname{\number\value{figure}}
\expandafter\xdef\csname KMbackstate13table\endcsname{\number\value{table}}
\expandafter\xdef\csname KMbackstate13footnote\endcsname{\number\value{footnote}}
\expandafter\xdef\csname KMbackstate13tocdepth\endcsname{\number\value{tocdepth}}
\expandafter\xdef\csname KMbackstate13secnumdepth\endcsname{\number\value{secnumdepth}}
\KMfinish
\KMstart{14}
\def\KMchap{14}\def\KMguide{kmpart5}\def\KMpart{V}\def\KMrunning{Polyphase differential lifts}\def\KMbridge{We apply the projections of \hyperlink{work07}{Chapter~7} to a differential equation. Multiplication by the variable moves one residue class of exponents to the next, while the Euler derivative preserves each class. This gives a matrix equation for the sections.}
\def\chaptername{Chapter 14\space\textperiodcentered\space\S}
\KMreset{algorithm}
\KMreset{boundary}
\KMreset{conjecture}
\KMreset{corollary}
\KMreset{definition}
\KMreset{example}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{remark}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother

\hypersetup{
  pdftitle={Projector-Generated Special Functions I},
  pdfauthor={Komorebi P.},
  pdfsubject={Polyphase differential lifts, Bernoulli-Lerch wavelets, cyclotomic details, and Mobius coherence}
}

\allowdisplaybreaks

\definecolor{Ink}{gray}{0}
\colorlet{Blue}{KMnavy}
\colorlet{Teal}{KMteal}
\colorlet{Orange}{KMochre}
\colorlet{Magenta}{KMplum}
\colorlet{Red}{KMrust}
\definecolor{Paper}{gray}{1}
\definecolor{Muted}{gray}{0.2039}
\definecolor{CodeBG}{gray}{0.9529}

\color{black}
\color{black}

\raggedbottom

\renewcommand{\headrulewidth}{0.4pt}

\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Worked example}
\newtheorem{algorithm}[theorem]{Algorithm}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{boundary}[theorem]{Boundary statement}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\e}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\Bfrak}{\mathfrak B}
\newcommand{\Wcal}{\mathcal W}
\newcommand{\Ccal}{\mathcal C}
\newcommand{\Rcal}{\mathcal R}
\newcommand{\Mcal}{\mathcal M}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\abs}[1]{\left\lvert#1\right\rvert}
\newcommand{\ip}[2]{\left\langle#1,#2\right\rangle}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\rank}{\operatorname{rank}}

\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}

\lstdefinestyle{pythonstyle}{
  language=Python,
  basicstyle=\ttfamily\scriptsize,
  backgroundcolor=\color{CodeBG},
  frame=single,
  rulecolor=\color{Muted!45},
  breaklines=true,
  breakatwhitespace=false,
  showstringspaces=false,
  numbers=left,
  numberstyle=\tiny\color{Muted},
  numbersep=7pt,
  tabsize=4,
  columns=fullflexible,
  keepspaces=true
}
\lstset{style=pythonstyle}

\newcommand{\FigureWide}[3]{%
\begin{figure}[!htbp]
\centering
\KMchaptergraphic[width=\textwidth,height=0.51\textheight,keepaspectratio]{#1.pdf}
\caption[{#2}]{#2 #3}
\label{w14:fig:#1}
\end{figure}
}

\newcommand{\InlinePart}[1]{%
\FloatBarrier
\Needspace{10\baselineskip}
\refstepcounter{part}%
\addcontentsline{toc}{part}{\protect\numberline{\thepart}#1}%
\vspace{1.4em}
{\color{Blue}\Large\bfseries Part \thepart\par}
\vspace{0.2em}
{\color{Blue}\LARGE\bfseries #1\par}
\vspace{0.9em}
}

\newcommand{\FlowChapter}[1]{%
\FloatBarrier
\Needspace{14\baselineskip}
\refstepcounter{chapter}%
\setcounter{section}{0}%
\setcounter{subsection}{0}%
\addcontentsline{toc}{chapter}{\protect\numberline{\thechapter}#1}%

\vspace{1.3em}
{\color{Muted}\large\bfseries Chapter \thechapter\par}
\vspace{0.15em}
{\LARGE\bfseries #1\par}
\vspace{0.9em}
}

\title[Projector-Generated Special Functions I]{Projector-Generated Special Functions I: Polyphase differential lifts and Bernoulli--Lerch wavelets}
\author{Komorebi P.}
\date{}
\renewcommand{\FlowChapter}[1]{\chapter{#1}}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}
\providecommand{\openany}{}\renewcommand{\cleardoublepage}{\clearpage}
\renewenvironment{abstract}{\par\smallskip\begin{quotation}\small\noindent\textsc{Abstract.}\enspace}{\end{quotation}\medskip}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother
\makeatletter
\@ifundefined{color@Ink}{}{\colorlet{Ink}{black}}%
\@ifundefined{color@Muted}{}{\colorlet{Muted}{black}}%
\@ifundefined{color@Blue}{}{\colorlet{Blue}{black}}%
\@ifundefined{color@Teal}{}{\colorlet{Teal}{black}}%
\renewcommand{\InlinePart}[1]{\part{#1}}

\ifdefined\hypersetup\hypersetup{hidelinks,colorlinks=false,linkcolor=black,citecolor=black,urlcolor=black}\fi

\makeatother

\KMbegin
\counterwithout*{figure}{chapter}\counterwithout*{table}{chapter}
\expandafter\def\csname KMF/14/01_polyphase_partition.pdf\endcsname{1}%
\expandafter\def\csname KMP/14/01_polyphase_partition.pdf\endcsname{1}
\expandafter\def\csname KMF/14/02_carry_shift.pdf\endcsname{2}%
\expandafter\def\csname KMP/14/02_carry_shift.pdf\endcsname{2}
\expandafter\def\csname KMF/14/03_exponential_sections.pdf\endcsname{3}%
\expandafter\def\csname KMP/14/03_exponential_sections.pdf\endcsname{3}

\expandafter\def\csname KMF/14/05_operator_lift_map.pdf\endcsname{4}%
\expandafter\def\csname KMP/14/05_operator_lift_map.pdf\endcsname{4}
\expandafter\def\csname KMF/14/06_bessel_sections.pdf\endcsname{5}%
\expandafter\def\csname KMP/14/06_bessel_sections.pdf\endcsname{5}
\expandafter\def\csname KMF/14/07_bernoulli_packet_reconstruction.pdf\endcsname{6}%
\expandafter\def\csname KMP/14/07_bernoulli_packet_reconstruction.pdf\endcsname{6}
\expandafter\def\csname KMF/14/08_bernoulli_refinement_tree.pdf\endcsname{7}%
\expandafter\def\csname KMP/14/08_bernoulli_refinement_tree.pdf\endcsname{7}
\expandafter\def\csname KMF/14/09_cyclotomic_details.pdf\endcsname{8}%
\expandafter\def\csname KMP/14/09_cyclotomic_details.pdf\endcsname{8}
\expandafter\def\csname KMF/14/10_cyclotomic_parseval.pdf\endcsname{9}%
\expandafter\def\csname KMP/14/10_cyclotomic_parseval.pdf\endcsname{9}
\expandafter\def\csname KMF/14/11_bernoulli_euler_channels.pdf\endcsname{10}%
\expandafter\def\csname KMP/14/11_bernoulli_euler_channels.pdf\endcsname{10}
\expandafter\def\csname KMF/14/12_packet_wronskians.pdf\endcsname{11}%
\expandafter\def\csname KMP/14/12_packet_wronskians.pdf\endcsname{11}
\expandafter\def\csname KMF/14/13_wronskian_root_counts.pdf\endcsname{12}%
\expandafter\def\csname KMP/14/13_wronskian_root_counts.pdf\endcsname{12}
\expandafter\def\csname KMF/14/14_cyclotomic_norms.pdf\endcsname{13}%
\expandafter\def\csname KMP/14/14_cyclotomic_norms.pdf\endcsname{13}
\expandafter\def\csname KMF/14/15_mobius_kernel_localization.pdf\endcsname{14}%
\expandafter\def\csname KMP/14/15_mobius_kernel_localization.pdf\endcsname{14}
\expandafter\def\csname KMF/14/16_mertens_wavelet.pdf\endcsname{15}%
\expandafter\def\csname KMP/14/16_mertens_wavelet.pdf\endcsname{15}
\expandafter\def\csname KMF/14/17_energy_asymptotic.pdf\endcsname{16}%
\expandafter\def\csname KMP/14/17_energy_asymptotic.pdf\endcsname{16}
\expandafter\def\csname KMF/14/18_mass_and_dimension.pdf\endcsname{17}%
\expandafter\def\csname KMP/14/18_mass_and_dimension.pdf\endcsname{17}
\expandafter\def\csname KMF/14/19_coherence_ratio.pdf\endcsname{18}%
\expandafter\def\csname KMP/14/19_coherence_ratio.pdf\endcsname{18}
\expandafter\def\csname KMF/14/20_log_time_signal.pdf\endcsname{19}%
\expandafter\def\csname KMP/14/20_log_time_signal.pdf\endcsname{19}
\expandafter\def\csname KMF/14/21_long_time_power.pdf\endcsname{20}%
\expandafter\def\csname KMP/14/21_long_time_power.pdf\endcsname{20}
\expandafter\def\csname KMF/14/22_polyphase_mobius_packets.pdf\endcsname{21}%
\expandafter\def\csname KMP/14/22_polyphase_mobius_packets.pdf\endcsname{21}
\expandafter\def\csname KMF/14/23_character_packets.pdf\endcsname{22}%
\expandafter\def\csname KMP/14/23_character_packets.pdf\endcsname{22}
\expandafter\def\csname KMF/14/24_quantum_operator_pipeline.pdf\endcsname{23}%
\expandafter\def\csname KMP/14/24_quantum_operator_pipeline.pdf\endcsname{23}
\expandafter\def\csname KMF/14/25_function_family_map.pdf\endcsname{24}%
\expandafter\def\csname KMP/14/25_function_family_map.pdf\endcsname{24}
\expandafter\def\csname KMF/14/26_status_map.pdf\endcsname{25}%
\expandafter\def\csname KMP/14/26_status_map.pdf\endcsname{25}
\expandafter\def\csname KMF/14/figures/01_polyphase_partition.pdf\endcsname{1}%
\expandafter\def\csname KMP/14/figures/01_polyphase_partition.pdf\endcsname{1}
\expandafter\def\csname KMF/14/figures/02_carry_shift.pdf\endcsname{2}%
\expandafter\def\csname KMP/14/figures/02_carry_shift.pdf\endcsname{2}
\expandafter\def\csname KMF/14/figures/03_exponential_sections.pdf\endcsname{3}%
\expandafter\def\csname KMP/14/figures/03_exponential_sections.pdf\endcsname{3}

\expandafter\def\csname KMF/14/figures/05_operator_lift_map.pdf\endcsname{4}%
\expandafter\def\csname KMP/14/figures/05_operator_lift_map.pdf\endcsname{4}
\expandafter\def\csname KMF/14/figures/06_bessel_sections.pdf\endcsname{5}%
\expandafter\def\csname KMP/14/figures/06_bessel_sections.pdf\endcsname{5}
\expandafter\def\csname KMF/14/figures/07_bernoulli_packet_reconstruction.pdf\endcsname{6}%
\expandafter\def\csname KMP/14/figures/07_bernoulli_packet_reconstruction.pdf\endcsname{6}
\expandafter\def\csname KMF/14/figures/08_bernoulli_refinement_tree.pdf\endcsname{7}%
\expandafter\def\csname KMP/14/figures/08_bernoulli_refinement_tree.pdf\endcsname{7}
\expandafter\def\csname KMF/14/figures/09_cyclotomic_details.pdf\endcsname{8}%
\expandafter\def\csname KMP/14/figures/09_cyclotomic_details.pdf\endcsname{8}
\expandafter\def\csname KMF/14/figures/10_cyclotomic_parseval.pdf\endcsname{9}%
\expandafter\def\csname KMP/14/figures/10_cyclotomic_parseval.pdf\endcsname{9}
\expandafter\def\csname KMF/14/figures/11_bernoulli_euler_channels.pdf\endcsname{10}%
\expandafter\def\csname KMP/14/figures/11_bernoulli_euler_channels.pdf\endcsname{10}
\expandafter\def\csname KMF/14/figures/12_packet_wronskians.pdf\endcsname{11}%
\expandafter\def\csname KMP/14/figures/12_packet_wronskians.pdf\endcsname{11}
\expandafter\def\csname KMF/14/figures/13_wronskian_root_counts.pdf\endcsname{12}%
\expandafter\def\csname KMP/14/figures/13_wronskian_root_counts.pdf\endcsname{12}
\expandafter\def\csname KMF/14/figures/14_cyclotomic_norms.pdf\endcsname{13}%
\expandafter\def\csname KMP/14/figures/14_cyclotomic_norms.pdf\endcsname{13}
\expandafter\def\csname KMF/14/figures/15_mobius_kernel_localization.pdf\endcsname{14}%
\expandafter\def\csname KMP/14/figures/15_mobius_kernel_localization.pdf\endcsname{14}
\expandafter\def\csname KMF/14/figures/16_mertens_wavelet.pdf\endcsname{15}%
\expandafter\def\csname KMP/14/figures/16_mertens_wavelet.pdf\endcsname{15}
\expandafter\def\csname KMF/14/figures/17_energy_asymptotic.pdf\endcsname{16}%
\expandafter\def\csname KMP/14/figures/17_energy_asymptotic.pdf\endcsname{16}
\expandafter\def\csname KMF/14/figures/18_mass_and_dimension.pdf\endcsname{17}%
\expandafter\def\csname KMP/14/figures/18_mass_and_dimension.pdf\endcsname{17}
\expandafter\def\csname KMF/14/figures/19_coherence_ratio.pdf\endcsname{18}%
\expandafter\def\csname KMP/14/figures/19_coherence_ratio.pdf\endcsname{18}
\expandafter\def\csname KMF/14/figures/20_log_time_signal.pdf\endcsname{19}%
\expandafter\def\csname KMP/14/figures/20_log_time_signal.pdf\endcsname{19}
\expandafter\def\csname KMF/14/figures/21_long_time_power.pdf\endcsname{20}%
\expandafter\def\csname KMP/14/figures/21_long_time_power.pdf\endcsname{20}
\expandafter\def\csname KMF/14/figures/22_polyphase_mobius_packets.pdf\endcsname{21}%
\expandafter\def\csname KMP/14/figures/22_polyphase_mobius_packets.pdf\endcsname{21}
\expandafter\def\csname KMF/14/figures/23_character_packets.pdf\endcsname{22}%
\expandafter\def\csname KMP/14/figures/23_character_packets.pdf\endcsname{22}
\expandafter\def\csname KMF/14/figures/24_quantum_operator_pipeline.pdf\endcsname{23}%
\expandafter\def\csname KMP/14/figures/24_quantum_operator_pipeline.pdf\endcsname{23}
\expandafter\def\csname KMF/14/figures/25_function_family_map.pdf\endcsname{24}%
\expandafter\def\csname KMP/14/figures/25_function_family_map.pdf\endcsname{24}
\expandafter\def\csname KMF/14/figures/26_status_map.pdf\endcsname{25}%
\expandafter\def\csname KMP/14/figures/26_status_map.pdf\endcsname{25}
\let\KMOriginalGraphics\includegraphics
\DeclareDocumentCommand{\KMchaptergraphic}{O{}m}{%
  \ifcsname KMF/14/#2\endcsname
    \typeout{KMF:14:\csname KMF/14/#2\endcsname}%
    \csname KMpacked/fig14-\csname KMF/14/#2\endcsname\endcsname{#1}%
  \else
    \PackageError{Volume}{Unknown graphic #2 in work 14}{Check the figure map.}%
  \fi
}

\KMflowchapter\KMflowpart\KMflexfloats
\hypertarget{work14}{}\label{work14}\pdfbookmark[1]{14. Projector-Generated Special Functions I — Polyphase differential lifts and Bernoulli–Lerch wavelets}{workmark14}

\hypersetup{pageanchor=true}

\maketitle
\begin{abstract}
We study special functions by means of projectors and polyphase decompositions. Given an analytic scalar function, we assemble its residue sections into a vector-valued packet. Multiplication by the variable and the Euler derivative then act by a carry-shift matrix and a diagonal differential operator, respectively. These operators satisfy the same Weyl commutator as the scalar pair. We thus obtain an exact matrix system for every ordered scalar differential equation.

We apply this construction to exponentials, Bessel and Airy functions, generalized hypergeometric equations, Bernoulli interpolation, the Hurwitz zeta function, the Lerch transcendent, and M\"obius-weighted transfers of reciprocal $L$-functions. For Bernoulli--Hurwitz packets of complex order, we prove reconstruction and refinement identities, a differential recurrence lowering the order, and a translation formula. At integer orders we recover the terms in Raabe's multiplication formula. A unitary transform in the child index gives the cyclotomic Bernoulli--Lerch components, together with an inversion formula and a Parseval identity. For two channels the Bernoulli and Euler polynomials are the low-pass and high-pass outputs of the same refinement.

We use packet Wronskians to study ratio monotonicity, interlacing of zeros, and Hermite--Biehler compatibility. The first Bernoulli--Euler Wronskian family contains members with nonreal zeros. We then construct a generalized M\"obius--Bernoulli transfer function and derive its binomial, Dirichlet, exponential generating function, Mellin, wavelet, polyphase, character, and quantum representations. We obtain an asymptotic formula for the diagonal packet energy. In the zeta case we show that the Riemann hypothesis is equivalent to subpolynomial growth of a normalized packet-coherence ratio. The growth estimate itself remains open.

We give a brief account of the numerical checks below. The supplementary material records the individual calculations.
\end{abstract}

\chapter*{Status and claim boundary}

We prove the algebraic lift, the Bernoulli-Hurwitz packet laws, the cyclotomic transform, the Bernoulli-Euler channel identity, the packet-Wronskian formulas, the generalized transfer identities, the Mellin formula, the long-time power identity, and the packet-energy asymptotic under the stated hypotheses.

Classical inputs include the Hurwitz zeta function, the Lerch transcendent, Raabe multiplication, Bernoulli and Euler polynomial identities, inverse Euler products, the criteria of Riesz~\cite{w15:addBRiesz1916} and B\'aez-Duarte~\cite{w14:BaezDuarte2005}, and standard squarefree-density estimates~\cite{w15:HardyWright}.

We do not claim that every generated function is historically new. The contribution is the common reconstruction, refinement, differential, transform, and certificate structure. The Bernoulli interpolation and its distinction from the integer Bernoulli-value sequence were developed in the preceding transfer-block note~\cite{w14:KomorebiBernoulli}. Historical novelty of individual specializations requires a separate literature study. The packet-coherence condition in the zeta case is equivalent to RH and remains open.

\par\Needspace{17\baselineskip}
\tableofcontents
\listoffigures

\InlinePart{The general polyphase lift}

\FlowChapter{From a scalar germ to a vector special function}

Let
\[
F(z)=\sum_{n=0}^{\infty}a_nz^n
\]
be analytic in a neighborhood of the origin. Fix an integer $M\ge2$.

\begin{definition}[Residue-section functions]
For $0\le r<M$, define
\[
\boxed{
F_{M,r}(u)=\sum_{m=0}^{\infty}a_{Mm+r}u^m.
}
\]
The packet vector is
\[
\mathbf F_M(u)=
\begin{pmatrix}
F_{M,0}(u)\\
F_{M,1}(u)\\
\vdots\\
F_{M,M-1}(u)
\end{pmatrix}.
\]
\end{definition}

\begin{theorem}[Exact polyphase reconstruction]
Wherever the defining series converge,
\[
\boxed{
F(z)=\sum_{r=0}^{M-1}z^rF_{M,r}(z^M).
}
\]
\end{theorem}

\begin{proof}
Every exponent has a unique representation $n=Mm+r$ with $0\le r<M$. Therefore
\[
\sum_{n\ge0}a_nz^n
=
\sum_{r=0}^{M-1}
\sum_{m\ge0}a_{Mm+r}z^{Mm+r}
=
\sum_{r=0}^{M-1}z^rF_{M,r}(z^M).
\]
\end{proof}

\FigureWide{01_polyphase_partition}{A coefficient sequence separated into four residue packets.}{Each Taylor exponent appears in exactly one row, so the analysis map loses no coefficient.}

This elementary identity becomes more useful when the scalar differential operators are also transported into packet coordinates.

\FlowChapter{The carry-shift representation of the Weyl algebra}

Define the carry-shift matrix
\[
C_M(u)=
\begin{pmatrix}
0&0&\cdots&0&u\\
1&0&\cdots&0&0\\
0&1&\cdots&0&0\\
\vdots&&\ddots&&\vdots\\
0&0&\cdots&1&0
\end{pmatrix}.
\]
Define the packet Euler operator
\[
\Theta_M
=
Mu\frac{\dd}{\dd u}I_M+
\diag(0,1,\ldots,M-1).
\]

\begin{proposition}[Intertwining laws]
Let
\[
\mathcal S_M\mathbf f(z)
=
\sum_{r=0}^{M-1}z^rf_r(z^M).
\]
Then
\[
\boxed{
\mathcal S_M(C_M\mathbf f)=z\,\mathcal S_M\mathbf f
}
\]
and
\[
\boxed{
\mathcal S_M(\Theta_M\mathbf f)
=
\left(z\frac{\dd}{\dd z}\right)\mathcal S_M\mathbf f.
}
\]
\end{proposition}

\begin{proof}
Multiplication by $z$ sends packet $r$ to packet $r+1$. The last packet wraps to packet $0$ and contributes a factor $z^M=u$. This is exactly $C_M(u)$. For the differential identity, a monomial $u^m$ in packet $r$ reconstructs to $z^{Mm+r}$. The operator $Mu\frac{\dd}{\dd u}+r$ multiplies that monomial by $Mm+r$, which is the eigenvalue of $z\frac{\dd}{\dd z}$ on the reconstructed monomial.
\end{proof}

\begin{corollary}[Weyl commutator]
\[
\boxed{
[\Theta_M,C_M]=C_M.
}
\]
\end{corollary}

\begin{proof}
The scalar operators satisfy
\[
\left[z\frac{\dd}{\dd z},z\right]=z.
\]
Apply the two intertwining laws. The synthesis map is injective because the residue decomposition is unique.
\end{proof}

\FigureWide{02_carry_shift}{The carry-shift action for five packets.}{Multiplication advances the packet address, while the last packet wraps around with the factor $u$.}

\begin{theorem}[Differential lift]
Let $\mathcal L(z,\theta)$ be an ordered polynomial in the noncommuting variables $z$ and $\theta$, where $\theta=z\frac{\dd}{\dd z}$. If
\[
\mathcal L(z,\theta)F=0,
\]
then
\[
\boxed{
\mathcal L(C_M,\Theta_M)\mathbf F_M=0.
}
\]
The order of the factors in every monomial of $\mathcal L$ is preserved.
\end{theorem}

\begin{proof}
The assignment
\[
z\longmapsto C_M,
\qquad
\theta\longmapsto\Theta_M
\]
preserves the defining commutator. It therefore gives a representation of the same ordered operator algebra. Intertwining each ordered monomial with $\mathcal S_M$ gives
\[
\mathcal S_M\bigl(\mathcal L(C_M,\Theta_M)\mathbf F_M\bigr)
=
\mathcal L(z,\theta)F=0.
\]
Injectivity of $\mathcal S_M$ gives the result.
\end{proof}

\FigureWide{05_operator_lift_map}{The operator-level lift.}{The scalar differential equation and the packet matrix system are two coordinate realizations of the same ordered algebra.}

\FlowChapter{Worked lifts of classical functions}

\section{The exponential}
The scalar equation
\[
\theta e^z=ze^z
\]
lifts to
\[
\boxed{
\Theta_M\mathbf E_M=C_M\mathbf E_M.
}
\]
The residue sections are
\[
E_{M,r}(u)=\sum_{m=0}^{\infty}\frac{u^m}{(Mm+r)!}.
\]
Gauss multiplication gives
\[
\boxed{
E_{M,r}(u)
=
\frac1{r!}
{}_0F_{M-1}
\left(
\begin{matrix}-\\
\frac{r+1}{M},\ldots,\widehat{1},\ldots,\frac{r+M}{M}
\end{matrix}
\middle|
\frac{u}{M^M}
\right),
}
\]
where the denominator parameter equal to $1$ is omitted.

\begin{example}[Two channels]
For $M=2$,
\[
E_{2,0}(u)=\cosh\sqrt u,
\qquad
E_{2,1}(u)=\frac{\sinh\sqrt u}{\sqrt u}.
\]
Hence
\[
e^z=E_{2,0}(z^2)+zE_{2,1}(z^2)=\cosh z+\sinh z.
\]
\end{example}

\begin{example}[Three channels]
For $M=3$,
\[
\begin{aligned}
E_{3,0}(u)
&={}_0F_2\left(;\frac13,\frac23;\frac{u}{27}\right),\\
E_{3,1}(u)
&={}_0F_2\left(;\frac23,\frac43;\frac{u}{27}\right),\\
E_{3,2}(u)
&=\frac12{}_0F_2\left(;\frac43,\frac53;\frac{u}{27}\right).
\end{aligned}
\]
The exact synthesis is
\[
\boxed{
e^z=E_{3,0}(z^3)+zE_{3,1}(z^3)+z^2E_{3,2}(z^3).
}
\]
\end{example}

\FigureWide{03_exponential_sections}{Exponential packets for two and three channels.}{The section functions are ordinary generalized hypergeometric functions arranged as one exact vector object.}
The computed reconstruction errors for all three packet counts are of the order of rounding error.

\section{Bessel functions}
The Bessel equation for $J_\nu$ can be written
\[
\left(\theta^2+z^2-\nu^2\right)J_\nu(z)=0.
\]
Whenever the chosen branch is analytic in the working neighborhood, the packet vector satisfies
\[
\boxed{
\left(\Theta_M^2+C_M^2-\nu^2I\right)\mathbf J_{\nu,M}=0.
}
\]
For integer order, the Taylor expansion at the origin supplies a global entire packet vector. Figure~\ref{w14:fig:06_bessel_sections} shows the three residue sections of $J_0$.

\FigureWide{06_bessel_sections}{Three residue sections of $J_0$.}{The scalar oscillation is divided by exponent class, while exact synthesis recovers the original Bessel function.}

\FloatBarrier\Needspace{22\baselineskip}
\section{Airy functions}
The Airy equation $F''=zF$ is equivalent to
\[
\theta(\theta-1)F=z^3F.
\]
Its packet lift is
\[
\boxed{
\Theta_M(\Theta_M-I)\mathbf F_M=C_M^3\mathbf F_M.
}
\]
This example is useful because the scalar equation contains a derivative order and a multiplication order that do not commute. The ordered lift preserves both.

\section{Generalized hypergeometric functions}
The generalized hypergeometric function satisfies
\[
\left[
\theta\prod_{j=1}^{q}(\theta+b_j-1)
-z\prod_{i=1}^{p}(\theta+a_i)
\right]F=0.
\]
The packet system is therefore
\[
\boxed{
\left[
\Theta_M\prod_{j=1}^{q}(\Theta_M+(b_j-1)I)
-C_M\prod_{i=1}^{p}(\Theta_M+a_iI)
\right]\mathbf F_M=0.
}
\]
This gives a systematic matrix-valued lift of every scalar generalized hypergeometric equation.

\InlinePart{Bernoulli-Hurwitz packets and cyclotomic details}

\FlowChapter{Complex-order Bernoulli interpolation}

For $a>0$, define
\[
\boxed{
\Bfrak(z;a)=-z\zeta(1-z,a).
}
\]
The pole of the Hurwitz zeta function at $1-z=1$ is removed by the factor $-z$, so $\Bfrak(z;a)$ is entire in $z$ and $\Bfrak(0;a)=1$. The special-value and multiplication formulas used below are classical properties of Bernoulli polynomials and the Hurwitz zeta function~\cite{w14:DLMF24,w14:DLMF25}.

For positive integers $n$,
\[
\Bfrak(n;a)=B_n(a).
\]
Thus $\Bfrak$ is a complex-order interpolation of the Bernoulli polynomial sequence.

\begin{definition}[Bernoulli-Hurwitz packet]
For $M\ge1$ and $0\le r<M$, define
\[
\boxed{
\Bfrak_{M,r}(z;a)
=-zM^{z-1}
\zeta\left(1-z,\frac{a+r}{M}\right).
}
\]
At $z=0$, define $\Bfrak_{M,r}(0;a)=1/M$ by removal of the singularity.
\end{definition}

\begin{theorem}[Reconstruction]
\[
\boxed{
\Bfrak(z;a)=\sum_{r=0}^{M-1}\Bfrak_{M,r}(z;a).
}
\]
\end{theorem}

\begin{proof}
The Hurwitz multiplication formula is
\[
\sum_{r=0}^{M-1}
\zeta\left(s,\frac{a+r}{M}\right)
=M^s\zeta(s,a).
\]
Set $s=1-z$ and multiply by $-zM^{z-1}$.
\end{proof}

\FigureWide{07_bernoulli_packet_reconstruction}{Four Bernoulli-Hurwitz packets and their synthesis.}{The packets may be individually large or oscillatory, but their complete sum equals the direct interpolation.}

\FlowChapter{Exact refinement, differentiation, and translation}

\begin{theorem}[Parent-child refinement]
For integers $L,M\ge1$,
\[
\boxed{
\Bfrak_{M,r}(z;a)
=
\sum_{\ell=0}^{L-1}
\Bfrak_{LM,r+\ell M}(z;a).
}
\]
\end{theorem}

\begin{proof}
Set $A=(a+r)/M$. The child arguments are $(A+\ell)/L$. Summing their Hurwitz zeta functions and applying the multiplication formula at modulus $L$ gives the parent. The powers of $L$ cancel exactly.
\end{proof}

\begin{theorem}[Integer samples]
For every positive integer $n$,
\[
\boxed{
\Bfrak_{M,r}(n;a)
=M^{n-1}
B_n\left(\frac{a+r}{M}\right).
}
\]
\end{theorem}

\begin{proof}
Use $\zeta(1-n,x)=-B_n(x)/n$.
\end{proof}

At integer order the reconstruction theorem gives the Raabe multiplication formula~\cite{w14:Raabe1851}.
\[
B_n(a)=M^{n-1}\sum_{r=0}^{M-1}B_n\left(\frac{a+r}{M}\right).
\]

\begin{theorem}[Differential ladder]
\[
\boxed{
\frac{\partial}{\partial a}\Bfrak_{M,r}(z;a)
=z\Bfrak_{M,r}(z-1;a).
}
\]
\end{theorem}

\begin{proof}
The Hurwitz derivative is
\[
\frac{\partial}{\partial x}\zeta(s,x)=-s\zeta(s+1,x).
\]
Apply the chain rule to $x=(a+r)/M$ and simplify.
\end{proof}

\begin{theorem}[Translation law]
\[
\boxed{
\Bfrak_{M,r}(z;a+M)-\Bfrak_{M,r}(z;a)
=z(a+r)^{z-1}.
}
\]
\end{theorem}

\begin{proof}
Use
\[
\zeta(s,x+1)=\zeta(s,x)-x^{-s}.
\]
\end{proof}

\FigureWide{08_bernoulli_refinement_tree}{A Bernoulli packet refined from modulus one to modulus eight.}{Every parent is the exact sum of its children. The refinement law works at complex order, not only at integer samples.}

\FlowChapter{Cyclotomic Bernoulli-Lerch details}

Let $\omega_L=\e^{2\pi\ii/L}$.

\begin{definition}[Cyclotomic detail]
\[
\boxed{
\Wcal_{M,r}^{(L,j)}(z;a)
=
\frac1{\sqrt L}
\sum_{\ell=0}^{L-1}
\omega_L^{-j\ell}
\Bfrak_{LM,r+\ell M}(z;a).
}
\]
\end{definition}

\begin{theorem}[Lerch closed form]
\[
\boxed{
\Wcal_{M,r}^{(L,j)}(z;a)
=
-\frac{z}{\sqrt L}
M^{z-1}
\Phi\left(
\omega_L^{-j},1-z,\frac{a+r}{M}
\right).
}
\]
\end{theorem}

\begin{proof}
Write each child Hurwitz zeta function as a series. The child address $\ell$ and the internal summation index combine into one integer $n=Lm+\ell$. The Fourier weight $\omega_L^{-j\ell}$ becomes $\omega_L^{-jn}$. The resulting series is the Lerch transcendent.
\end{proof}

The DC channel is the parent:
\[
\boxed{
\Wcal_{M,r}^{(L,0)}=\frac1{\sqrt L}\Bfrak_{M,r}.
}
\]
The inverse transform is
\[
\boxed{
\Bfrak_{LM,r+\ell M}
=
\frac1{\sqrt L}
\sum_{j=0}^{L-1}
\omega_L^{j\ell}
\Wcal_{M,r}^{(L,j)}.
}
\]
For each fixed $(z,a)$, Parseval gives
\[
\boxed{
\sum_{\ell=0}^{L-1}
\abs{\Bfrak_{LM,r+\ell M}}^2
=
\sum_{j=0}^{L-1}
\abs{\Wcal_{M,r}^{(L,j)}}^2.
}
\]

\FigureWide{09_cyclotomic_details}{Four cyclotomic Bernoulli-Lerch channels as the translation parameter varies.}{The non-DC details carry phase and magnitude information that disappears in the parent sum.}
\FigureWide{10_cyclotomic_parseval}{Energy before and after the cyclotomic transform.}{The child and detail energies agree to numerical precision, so the transform is a genuine perfect-reconstruction bank.}

\FlowChapter{Exponential generating function of the detail bank}

At positive integer order, define
\[
W_{L,j}(n;a)
=
\frac1{\sqrt L}
\sum_{\ell=0}^{L-1}
\omega_L^{-j\ell}
L^{n-1}B_n\left(\frac{a+\ell}{L}\right).
\]

\begin{theorem}[Cyclotomic EGF]
\[
\boxed{
\sum_{n=0}^{\infty}
W_{L,j}(n;a)\frac{t^n}{n!}
=
\frac{t\e^{at}}
{\sqrt L\left(\omega_L^{-j}\e^t-1\right)}.
}
\]
\end{theorem}

\begin{proof}
The EGF of the $\ell$-th child is
\[
\sum_{n\ge0}
L^{n-1}B_n\left(\frac{a+\ell}{L}\right)
\frac{t^n}{n!}
=
\frac{t\e^{(a+\ell)t}}{\e^{Lt}-1}.
\]
Take the finite Fourier transform over $\ell$ and sum the geometric progression. The factor $1-\e^{Lt}$ cancels the denominator.
\end{proof}

This is the standard root-of-unity Apostol-Bernoulli generating form, now obtained as one channel of an exact refinement bank. The Lerch representation uses the conventional analytic continuation described in~\cite{w14:DLMF25}.

\FlowChapter{Bernoulli and Euler as low-pass and high-pass outputs}

Take $L=2$. The two children are
\[
2^{n-1}B_n\left(\frac a2\right)
\quad\text{and}\quad
2^{n-1}B_n\left(\frac{a+1}{2}\right).
\]

\begin{theorem}[Two-channel identity]
\[
\boxed{
W_{2,0}(n;a)=\frac{B_n(a)}{\sqrt2}
}
\]
and, for $n\ge1$,
\[
\boxed{
W_{2,1}(n;a)
=-\frac{n}{2\sqrt2}E_{n-1}(a).
}
\]
\end{theorem}

\begin{proof}
The first formula is Raabe multiplication. The second follows from
\[
E_{n-1}(a)
=\frac{2^n}{n}
\left[
B_n\left(\frac{a+1}{2}\right)
-B_n\left(\frac a2\right)
\right].
\]
\end{proof}

Thus Bernoulli and Euler polynomials are the DC and Nyquist channels of one exact Bernoulli refinement.

\FigureWide{11_bernoulli_euler_channels}{Two Bernoulli children transformed into Bernoulli and Euler channels.}{The transform changes coordinates without changing the information carried by the pair.}

\FlowChapter{Packet Wronskians and zero diagnostics}

Define
\[
\boxed{
\mathcal D_{j,\ell}(z;a)
=
\Wcal_j(z;a)\Wcal_\ell(z-1;a)
-
\Wcal_\ell(z;a)\Wcal_j(z-1;a).
}
\]

\begin{proposition}[Ratio derivative]
Where $\Wcal_\ell(z;a)\ne0$,
\[
\boxed{
\frac{\partial}{\partial a}
\left(
\frac{\Wcal_j(z;a)}{\Wcal_\ell(z;a)}
\right)
=
-\frac{z\mathcal D_{j,\ell}(z;a)}{\Wcal_\ell(z;a)^2}.
}
\]
\end{proposition}

\begin{proof}
Differentiate the ratio and use the order-lowering differential ladder for both channels.
\end{proof}

For the two-channel integer family, define
\[
\boxed{
\Wcal_n(a)
=
 nB_{n-1}(a)E_{n-1}(a)
-(n-1)B_n(a)E_{n-2}(a).
}
\]
This is four times the packet Wronskian of the Bernoulli and Euler channels at consecutive orders.

\begin{example}[Orders two through four]
\[
\Wcal_2(a)=\frac{3a^2-3a+1}{3},
\]
which has no real zeros. Also,
\[
\Wcal_3(a)=a^2(a-1)^2,
\]
while
\[
\Wcal_4(a)=\frac{a(a-1)}5
\left(5a^4-10a^3+5a-2\right).
\]
The fourth-order polynomial has nonreal roots.
\end{example}

\FigureWide{12_packet_wronskians}{Four low-order packet Wronskians.}{The zeros can be read directly from the ratio derivative and provide a concrete interlacing diagnostic.}
\FigureWide{13_wronskian_root_counts}{Real and nonreal roots for the first fifteen packet Wronskians.}{The finite computation rejects the naive conjecture that this entire Wronskian family is real-rooted.}

\begin{boundary}[What the negative control means]
The failure of universal real-rootedness does not remove the Wronskian route. It shows that a successful theorem must impose the right channel, order, parameter, or completed-function normalization. A blanket real-rootedness statement is false.
\end{boundary}

\FlowChapter{A worked cyclotomic norm over the third roots of unity}

Use the unnormalized $L=3$ detail
\[
D_1(n)=
\sum_{r=0}^{2}\omega_3^{-r}
3^{n-1}B_n\left(\frac r3\right).
\]
Write $D_1=A_n+B_n\omega_3$. Its field norm is
\[
N_n=A_n^2-A_nB_n+B_n^2.
\]

\begin{theorem}[Parity law for the third-root detail norm]
For every even $n\ge2$,
\[
D_1(n)=3^{n-1}\left[B_n-B_n\left(\frac13\right)\right]\in\Q
\]
and
\[
\boxed{N_n=\left\{3^{n-1}\left[B_n-B_n\left(\frac13\right)\right]\right\}^2.}
\]
For every odd $n\ge3$,
\[
D_1(n)=(\omega_3^2-\omega_3)3^{n-1}B_n\left(\frac13\right)
\]
and
\[
\boxed{N_n=3\left[3^{n-1}B_n\left(\frac13\right)\right]^2.}
\]
\end{theorem}

\begin{proof}
Bernoulli reflection gives $B_n(1-x)=(-1)^nB_n(x)$. For even $n$, the two child values at $1/3$ and $2/3$ agree, and $\omega_3+\omega_3^2=-1$ reduces the detail to the displayed rational number. For odd $n\ge3$, one has $B_n=0$ and $B_n(2/3)=-B_n(1/3)$. Since $(\omega_3^2-\omega_3)(\omega_3-\omega_3^2)=3$, the field norm is three times the indicated rational square.
\end{proof}

%
\begin{longtable}{rllll}
\caption{Exact first non-DC cyclotomic detail data for $L=3$ and $a=0$.}\label{w14:tab:cyclotomic-norms}\\
\toprule
$n$ & $A_n$ & $B_n$ & $N_n=A_n^2-A_nB_n+B_n^2$ & factor pattern\\
\midrule
\endfirsthead
\toprule
$n$ & $A_n$ & $B_n$ & $N_n$ & factor pattern\\
\midrule
\endhead
1 & $-1/3$ & $1/3$ & $1/3$ & first-order exception\\
2 & $2/3$ & $0$ & $4/9$ & $9N_n$ is a square\\
3 & $-1/3$ & $-2/3$ & $1/3$ & $3N_n$ is a square\\
4 & $-4/3$ & $0$ & $16/9$ & $9N_n$ is a square\\
5 & $5/3$ & $10/3$ & $25/3$ & $3N_n$ is a square\\
6 & $26/3$ & $0$ & $676/9$ & $9N_n$ is a square\\
7 & $-49/3$ & $-98/3$ & $2401/3$ & $3N_n$ is a square\\
8 & $-328/3$ & $0$ & $107584/9$ & $9N_n$ is a square\\
9 & $809/3$ & $1618/3$ & $654481/3$ & $3N_n$ is a square\\
10 & $6710/3$ & $0$ & $45024100/9$ & $9N_n$ is a square\\
11 & $-20317/3$ & $-40634/3$ & $412780489/3$ & $3N_n$ is a square\\
12 & $-201772/3$ & $0$ & $40711939984/9$ & $9N_n$ is a square\\
\bottomrule
\end{longtable}

\FigureWide{14_cyclotomic_norms}{Growth of the exact $L=3$ cyclotomic detail norm.}{The parity-dependent square pattern follows from Bernoulli reflection symmetry.}

\InlinePart{M\"obius-Bernoulli transfer functions}

\FlowChapter{A generalized reciprocal L-function transfer family}

Let $\chi$ be a Dirichlet character. For parameters $a>1$, $\beta>0$, integer $k\ge0$, and real $t$, define
\[
\boxed{
\Ccal_{a,\beta,\chi}(k,t)
=
\sum_{j=0}^{k}
(-1)^j\binom{k}{j}
\frac1{L(a+\beta j+\ii t,\chi)}.
}
\]

\begin{theorem}[M\"obius form]
In the half-plane of absolute convergence,
\[
\boxed{
\Ccal_{a,\beta,\chi}(k,t)
=
\sum_{n=1}^{\infty}
\frac{\mu(n)\chi(n)}{n^{a+\ii t}}
\left(1-\frac1{n^\beta}\right)^k.
}
\]
\end{theorem}

\begin{proof}
Use
\[
\frac1{L(s,\chi)}
=
\sum_{n\ge1}\frac{\mu(n)\chi(n)}{n^s}
\]
and interchange the finite and absolutely convergent sums. The binomial sum becomes $(1-n^{-\beta})^k$.
\end{proof}

\begin{proposition}[Parameter-shift recursion]
\[
\boxed{
\Ccal_{a,\beta,\chi}(k+1,t)
=
\Ccal_{a,\beta,\chi}(k,t)
-
\Ccal_{a+\beta,\beta,\chi}(k,t).
}
\]
\end{proposition}

\begin{proof}
Apply Pascal's identity to the binomial coefficient and shift the index in the second sum.
\end{proof}

\FlowChapter{Exponential generating and Mellin transforms}

Define
\[
\boxed{
\Rcal_{a,\beta,\chi}(x,t)
=
x\sum_{n=1}^{\infty}
\frac{\mu(n)\chi(n)}{n^{a+\ii t}}
\e^{-x/n^\beta}.
}
\]

\begin{theorem}[Poissonization]
\[
\boxed{
\sum_{k=0}^{\infty}
\Ccal_{a,\beta,\chi}(k,t)
\frac{x^k}{k!}
=
\frac{\e^x}{x}\Rcal_{a,\beta,\chi}(x,t).
}
\]
\end{theorem}

\begin{proof}
For each integer $n$,
\[
\sum_{k\ge0}
\left(1-\frac1{n^\beta}\right)^k
\frac{x^k}{k!}
=
\exp\left[x\left(1-\frac1{n^\beta}\right)\right].
\]
Sum over $n$.
\end{proof}

\begin{theorem}[Mellin transform]
For absolute convergence, assume
\[
-1<\Re s<\frac{a-1}{\beta}-1.
\]
The resulting identity extends meromorphically wherever the reciprocal $L$-function side is defined.
\[
\boxed{
\int_0^\infty
\Rcal_{a,\beta,\chi}(x,t)x^{s-1}\dd x
=
\frac{\Gamma(s+1)}
{L(a+\ii t-\beta(s+1),\chi)}.
}
\]
\end{theorem}

\begin{proof}
Integrate term by term. The change of variable $x=n^\beta y$ gives
\[
\int_0^\infty x^s\e^{-x/n^\beta}\dd x
=n^{\beta(s+1)}\Gamma(s+1).
\]
The remaining Dirichlet series is the reciprocal $L$-function.
\end{proof}

\FlowChapter{The zeta specialization and the Bernoulli seed}

Take the principal character, $a=2$, $\beta=2$, and $t=0$. Then
\[
\boxed{
 c_k
=
\Ccal_{2,2}(k,0)
=
\sum_{j=0}^{k}
(-1)^j\binom{k}{j}
\frac1{\zeta(2j+2)}.
}
\]
The even zeta values satisfy
\[
\frac1{\zeta(2j+2)}
=
\frac{2(2j+2)!}
{(2\pi)^{2j+2}\abs{B_{2j+2}}}.
\]
If
\[
q=(2\pi)^{-2},
\qquad
A_j=\frac{2(2j+2)!}{\abs{B_{2j+2}}},
\]
then
\[
\boxed{
c_k=q(I-qE)^kA_0.
}
\]
The B\'aez-Duarte theorem~\cite{w14:BaezDuarte2005,w14:CisloWolf2008} states that RH is equivalent to
\[
\boxed{
 c_k=O_\varepsilon(k^{-3/4+\varepsilon})
\quad\text{for every }\varepsilon>0.
}
\]
Thus RH is a stability statement for repeated weighted finite differences of one normalized Bernoulli seed.

\FlowChapter{Scale localization and the Mertens wavelet}

Write
\[
f_k(x)=x^{-2}(1-x^{-2})^k.
\]
Then
\[
c_k=\sum_{n\ge1}\mu(n)f_k(n).
\]
The maximum of $f_k$ occurs at
\[
x=\sqrt{k+1}.
\]
More generally, the kernel
\[
x^{-a}(1-x^{-\beta})^k
\]
is centered at
\[
\boxed{
 x_*(k)=\left(1+\frac{\beta k}{a}\right)^{1/\beta}.
}
\]

\FigureWide{15_mobius_kernel_localization}{Rescaled principal transfer kernels.}{The curves collapse near one common profile after the coordinate is divided by $\sqrt{k}$.}

Let
\[
M(x)=\sum_{n\le x}\mu(n).
\]
Discrete summation by parts gives
\[
\boxed{
 c_k=
\sum_{n=1}^{\infty}
M(n)\left[f_k(n)-f_k(n+1)\right].
}
\]
The continuous wavelet is
\[
\boxed{
\psi_k(x)=-f_k'(x)
=2x^{-5}(1-x^{-2})^{k-1}(x^2-k-1).
}
\]
For $k\ge1$ it has one sign change at $x=\sqrt{k+1}$ and zero integral on $[1,\infty)$. At $k=0$ the derivative gives $\psi_0(x)=2x^{-3}$, with integral one.

\FigureWide{16_mertens_wavelet}{The Mertens wavelet at three scales.}{The sign change remains fixed in the normalized coordinate, making the scale selection explicit.}

\begin{theorem}[Mellin response of the wavelet]
For $k\ge1$ and $\Re s<3$,
\[
\boxed{
\int_1^\infty
\psi_k(x)x^{s-1}\dd x
=
\frac{s-1}{2}
\mathrm B\left(\frac{3-s}{2},k+1\right).
}
\]
\end{theorem}

\begin{proof}
First compute
\[
\int_1^\infty f_k(x)x^{s-1}\dd x
=\frac12\mathrm B\left(1-\frac s2,k+1\right)
\]
by the substitution $y=x^{-2}$. Integration by parts transfers the derivative from $f_k$ to $x^{s-1}$.
\end{proof}

Mellin inversion gives the exact N\"orlund-Rice form
\[
\boxed{
 c_k
=
\frac1{4\pi\ii}
\int_{\sigma-\ii\infty}^{\sigma+\ii\infty}
\frac{
\mathrm B(1-s/2,k+1)
}{\zeta(s)}\dd s,
\qquad 1<\sigma<2.
}
\]
A simple zero $\rho$ contributes asymptotically
\[
\boxed{
\frac{\Gamma(1-\rho/2)}{2\zeta'(\rho)}
 k^{\rho/2-1}.
}
\]
In logarithmic time $u=\log k$, an off-critical zero creates an exponentially growing normalized mode.

\FlowChapter{Diagonal packet energy}

Define
\[
E_{a,\beta,\chi}(k)
=
\sum_{n=1}^{\infty}
\frac{\mu(n)^2\abs{\chi(n)}^2}{n^{2a}}
\left(1-\frac1{n^\beta}\right)^{2k}.
\]
For the asymptotic theorem below, assume that $\chi$ is primitive with conductor $q$, and set
\[
\delta_\chi
=
\frac1{\zeta(2)}
\prod_{p\mid q}\frac{p}{p+1}.
\]

\begin{theorem}[Packet-energy asymptotic]
For $a>1/2$,
\[
\boxed{
E_{a,\beta,\chi}(k)
\sim
\frac{\delta_\chi}{\beta}
\Gamma\left(\frac{2a-1}{\beta}\right)
(2k)^{-(2a-1)/\beta}.
}
\]
\end{theorem}

\begin{proof}
The summatory density of squarefree integers coprime to $q$ is
\[
\sum_{n\le x}\mu(n)^2\abs{\chi(n)}^2
=\delta_\chi x+O_q(\sqrt x).
\]
Use partial summation. The kernel is concentrated at $n\asymp k^{1/\beta}$. On this scale,
\[
\left(1-n^{-\beta}\right)^{2k}
=\exp(-2kn^{-\beta})(1+o(1)).
\]
After the scaling $n=(2k)^{1/\beta}y$, the main term becomes
\[
\delta_\chi(2k)^{-(2a-1)/\beta}
\int_0^\infty y^{-2a}\e^{-y^{-\beta}}\dd y.
\]
The substitution $v=y^{-\beta}$ evaluates the integral as
\[
\frac1\beta\Gamma\left(\frac{2a-1}{\beta}\right).
\]
The square-root error in the summatory function is lower order after the same localization.
\end{proof}

For $a=\beta=2$,
\[
\boxed{
E_k
\sim
\frac{3}{2^{5/2}\pi^{3/2}}k^{-3/2}.
}
\]

\FigureWide{17_energy_asymptotic}{The scaled energy $k^{3/2}E_k$.}{The numerical curve approaches the exact constant predicted by the theorem.}

Define also the active squarefree mass
\[
S_k=
\sum_{n\ge1}
\frac{\mu(n)^2}{n^2}
\left(1-\frac1{n^2}\right)^k.
\]
The same argument gives
\[
S_k\sim\frac{3}{\pi^{3/2}}k^{-1/2}.
\]
Therefore
\[
\boxed{
\frac{S_k^2}{E_k}
\sim
\frac{3\cdot2^{5/2}}{\pi^{3/2}}\sqrt{k}.
}
\]
This is the effective number of active packets.

\FigureWide{18_mass_and_dimension}{Active squarefree mass and effective dimension.}{The number of packets contributing at one scale grows like a constant multiple of $\sqrt{k}$.}

\FlowChapter{M\"obius packet coherence and RH}

Define
\[
\boxed{
\Gamma_k=\frac{\abs{c_k}^2}{E_k}.
}
\]

\begin{theorem}[Coherence form of the B\'aez-Duarte criterion]
The Riemann hypothesis is equivalent to
\[
\boxed{
\Gamma_k=O_\varepsilon(k^\varepsilon)
\quad\text{for every }\varepsilon>0.
}
\]
\end{theorem}

\begin{proof}
The energy theorem gives $E_k\asymp k^{-3/2}$. If RH holds, the B\'aez-Duarte criterion gives $|c_k|\ll_\varepsilon k^{-3/4+\varepsilon}$. Hence $\Gamma_k\ll_\varepsilon k^{2\varepsilon}$, which is subpolynomial after renaming $2\varepsilon$. Conversely, subpolynomial coherence gives
\[
|c_k|^2\ll_\varepsilon k^{-3/2+\varepsilon},
\]
so $|c_k|\ll_\varepsilon k^{-3/4+\varepsilon}$ after another harmless renaming.
\end{proof}

The theorem separates the problem into two parts. The diagonal energy decay is already proved. The remaining RH content is the off-diagonal arithmetic coherence of the M\"obius signs.

%
\begin{table}[htbp]
\centering
\small
\caption{Selected numerical values of the principal Möbius-Bernoulli transfer.}
\label{w14:tab:mobius-samples}
\begin{tabular}{rrrrr}
\toprule
$k$ & $c_k$ & $E_k$ & $\Gamma_k$ & $S_k^2/E_k$\\
\midrule
10 & -6.91391e-02 & 3.04674e-03 & 1.56896e+00 & 1.06483e+01\\
50 & -5.36535e-03 & 2.76532e-04 & 1.04100e-01 & 2.17944e+01\\
102 & -1.42289e-03 & 9.13011e-05 & 2.21752e-02 & 3.14049e+01\\
517 & -5.96831e-05 & 8.03172e-06 & 4.43501e-04 & 6.99561e+01\\
950 & -1.84349e-05 & 3.26717e-06 & 1.04018e-04 & 9.34893e+01\\
4800 & -8.04548e-07 & 2.86464e-07 & 2.25961e-06 & 2.10639e+02\\
9750 & -1.33337e-07 & 9.91180e-08 & 1.79370e-07 & 3.00488e+02\\
49238 & 1.69527e-08 & 8.73393e-09 & 3.29055e-08 & 6.73612e+02\\
100000 & 1.82845e-09 & 3.00705e-09 & 1.11179e-09 & 9.61804e+02\\
\bottomrule
\end{tabular}
\end{table}

\FigureWide{19_coherence_ratio}{The principal transfer amplitude, diagonal energy scale, and coherence ratio.}{The numerical values are finite diagnostics only. They do not establish the required asymptotic bound.}
\FigureWide{20_log_time_signal}{The normalized sequence $k^{3/4}c_k$ in logarithmic time.}{Zeros off the critical line would appear as expanding modes in this coordinate.}

\begin{boundary}[Why a generic frame estimate cannot prove RH]
If every active packet had the same sign, the coherent-to-diagonal ratio would grow like $\sqrt{k}$. The missing amplitude factor is $k^{1/4}$. Therefore Cauchy-Schwarz, Parseval, positivity, or a sign-free frame bound cannot prove RH. Any successful estimate must use arithmetic structure of $\mu(n)$.
\end{boundary}

\FlowChapter{Long-time mean power and a quantum correlation}

Define
\[
F_k(t)
=
\sum_{n=1}^{\infty}
\frac{\mu(n)}{n^{2+\ii t}}
\left(1-\frac1{n^2}\right)^k.
\]
Then
\[
F_k(0)=c_k.
\]

\begin{theorem}[Long-time diagonalization]
\[
\boxed{
\lim_{T\to\infty}
\frac1{2T}
\int_{-T}^{T}\abs{F_k(t)}^2\dd t
=E_k.
}
\]
\end{theorem}

\begin{proof}
The frequencies $\log n$ are distinct. For a finite truncation, every off-diagonal time average tends to zero. The coefficient sequence is square summable, so the truncation tail is controlled in mean square. Pass to the limit.
\end{proof}

Therefore
\[
\boxed{
\Gamma_k
=
\frac{\abs{F_k(0)}^2}
{\displaystyle\lim_{T\to\infty}\frac1{2T}\int_{-T}^{T}\abs{F_k(t)}^2\dd t}.
}
\]
RH says that the zero-time recurrence is only subpolynomially larger than the long-time mean power.

\FigureWide{21_long_time_power}{One finite M\"obius-Bernoulli correlation and its running mean power.}{The dashed line is the exact diagonal energy of the truncated packet family.}

For $a>1$ and $k\ge1$, work in $\ell^2(\{2,3,\ldots\})$. Define
\[
|\phi_a\rangle=\sum_{n\ge2}n^{-a/2}|n\rangle,
\]
\[
H|n\rangle=\log n|n\rangle,
\]
\[
K_\beta|n\rangle=-\log(1-n^{-\beta})|n\rangle,
\]
and
\[
\Mcal_\chi|n\rangle=\mu(n)\chi(n)|n\rangle.
\]
Then
\[
\boxed{
\Ccal_{a,\beta,\chi}(k,t)
=\langle\phi_a|
\Mcal_\chi
\e^{-kK_\beta}
\e^{-\ii tH}
|\phi_a\rangle.
}
\]
The logarithmic Hamiltonian $H$ is the same spectral object used in the recent zeta-governed quantum-dynamics construction of Wei and collaborators~\cite{w14:WeiEtAl2026}. That work builds thermal weights and phases from the spectrum $\log n$. The new ingredients here are the M\"obius-character observable and the scale filter $\e^{-kK_\beta}$. A complete gate construction would require a reversible M\"obius or squarefree-phase oracle, which remains an engineering and complexity question.

\FigureWide{24_quantum_operator_pipeline}{Operator realization of the generalized transfer function.}{Scale evolution and real-time logarithmic evolution commute because both are diagonal in the integer basis.}

\FlowChapter{Arithmetic polyphase and character packets}

For a dyadic scale shell $I_J=[2^J,2^{J+1})$ and a residue class $r\pmod M$, define
\[
\boxed{
F_{k;J,M,r}(t)
=
\sum_{\substack{n\in I_J\\n\equiv r\pmod M}}
\frac{\mu(n)}{n^{2+\ii t}}
\left(1-\frac1{n^2}\right)^k.
}
\]
Then
\[
F_k(t)=\sum_J\sum_{r=0}^{M-1}F_{k;J,M,r}(t).
\]
Arithmetic refinement is exact:
\[
\boxed{
F_{k;J,M,r}
=
\sum_{\ell=0}^{L-1}
F_{k;J,LM,r+\ell M}.
}
\]
Scale refinement is exact because each shell splits into two half-shells. The diagonal energy also separates exactly over every complete packet family.

\FigureWide{22_polyphase_mobius_packets}{Residue packets of the principal M\"obius transfer at three scales.}{Positive and negative packets shift with $k$, while their exact sum remains $c_k$.}

For a Dirichlet character $\chi$, the character transfer
\[
\Ccal_{a,\beta,\chi}(k,t)
=
\sum_{n\ge1}
\frac{\mu(n)\chi(n)}{n^{a+\ii t}}
(1-n^{-\beta})^k
\]
provides a multiplicative-frequency coordinate. Known Riesz-type theorems give GRH criteria for continuous exponential kernels and related $L$-function classes~\cite{w14:GargMaji2022,w14:GuptaVatwani2022}. The corresponding discrete coherence criterion is a natural target, but no character-uniform theorem is claimed here.

\FigureWide{23_character_packets}{Principal and quadratic-character transfer amplitudes.}{The character coordinate can strongly alter cancellation even when the same scale filter is used.}

\InlinePart{Worked computational atlas and research program}

\FlowChapter{Worked example: complete three-channel exponential lift}

Start from
\[
e^z=\sum_{n\ge0}\frac{z^n}{n!}.
\]
Separate the exponents modulo three:
\[
\begin{aligned}
E_{3,0}(u)&=1+\frac{u}{3!}+\frac{u^2}{6!}+\cdots,\\
E_{3,1}(u)&=1+\frac{u}{4!}+\frac{u^2}{7!}+\cdots,\\
E_{3,2}(u)&=\frac1{2!}+\frac{u}{5!}+\frac{u^2}{8!}+\cdots.
\end{aligned}
\]
The packet system is
\[
\Theta_3
\begin{pmatrix}E_{3,0}\\E_{3,1}\\E_{3,2}\end{pmatrix}
=
\begin{pmatrix}
0&0&u\\
1&0&0\\
0&1&0
\end{pmatrix}
\begin{pmatrix}E_{3,0}\\E_{3,1}\\E_{3,2}\end{pmatrix}.
\]
Writing the rows explicitly gives
\[
\begin{aligned}
3uE_{3,0}'&=uE_{3,2},\\
(3u\partial_u+1)E_{3,1}&=E_{3,0},\\
(3u\partial_u+2)E_{3,2}&=E_{3,1}.
\end{aligned}
\]
Reconstruction yields
\[
 e^z=E_{3,0}(z^3)+zE_{3,1}(z^3)+z^2E_{3,2}(z^3).
\]
Every equation can be checked coefficient by coefficient. The matrix system is not a numerical approximation. It is the scalar equation in an exact residue coordinate system.

\FlowChapter{Worked example: Bernoulli packet refinement}

Take $a=1/3$, $M=2$, and refine by $L=2$. The parent packet is
\[
\Bfrak_{2,1}(z;1/3)
=-z2^{z-1}\zeta\left(1-z,\frac23\right).
\]
Its two children are
\[
\Bfrak_{4,1}(z;1/3)
=-z4^{z-1}\zeta\left(1-z,\frac13\right)
\]
and
\[
\Bfrak_{4,3}(z;1/3)
=-z4^{z-1}\zeta\left(1-z,\frac56\right).
\]
The multiplication formula at modulus two gives
\[
\zeta\left(1-z,\frac13\right)
+
\zeta\left(1-z,\frac56\right)
=2^{1-z}\zeta\left(1-z,\frac23\right).
\]
Multiplication by $-z4^{z-1}$ gives
\[
\boxed{
\Bfrak_{2,1}(z;1/3)
=
\Bfrak_{4,1}(z;1/3)
+
\Bfrak_{4,3}(z;1/3).
}
\]
At $z=6$, this becomes an exact identity among rational Bernoulli-polynomial values.

\FlowChapter{Worked example: third-root cyclotomic norm}

For $n=8$, the three integer child packets at $a=0$ are
\[
-\frac{729}{10},
\qquad
\frac{1093}{30},
\qquad
\frac{1093}{30}.
\]
Let $\omega^2+\omega+1=0$. The first non-DC detail is
\[
D_1
=-\frac{729}{10}
+\omega^2\frac{1093}{30}
+\omega\frac{1093}{30}
=-\frac{328}{3}.
\]
Its cyclotomic norm is
\[
\boxed{
N_8=D_1\overline{D_1}=\frac{107584}{9}=\left(\frac{328}{3}\right)^2.
}
\]
For odd $n\ge3$, the same calculation produces three times a rational square. The table in \cref{w14:tab:cyclotomic-norms} records the first values.

\FlowChapter{Worked example: the principal transfer at order 1200}

For $k=1200$, define
\[
w_n=\frac{\mu(n)}{n^2}\left(1-\frac1{n^2}\right)^{1200}.
\]
The finite computation to $n=200000$ gives a zero-time amplitude of approximately
\[
\abs{F_{1200}(0)}=1.1153\times10^{-5}.
\]
The diagonal packet power is approximately
\[
E_{1200}=2.3091\times10^{-6}.
\]
Hence
\[
\Gamma_{1200}\approx5.3868\times10^{-5}.
\]
This is one finite numerical value. It is not an asymptotic theorem. Its purpose is to show how the exact definitions become a measurable signal-to-energy ratio.

\FlowChapter{Algorithmic workflow}

\begin{algorithm}[Generating a polyphase special-function system]
Given a scalar power series or differential equation:
\begin{enumerate}[label=\arabic*.]
\item Choose a modulus $M$ and separate Taylor exponents by residue.
\item Form $\mathbf F_M(u)$.
\item Replace multiplication by $z$ with $C_M(u)$.
\item Replace $z\frac{\dd}{\dd z}$ with $\Theta_M$.
\item Preserve operator order and derive the matrix system.
\item If a parent-child identity is available, refine packet addresses.
\item Apply a unitary transform to create low-pass and detail channels.
\item Derive inverse synthesis and energy identities.
\item Build Wronskians, recurrences, arithmetic traces, or coherence ratios suited to the question.
\item Test simple conjectures against exact and high-precision counterexamples before promoting them.
\end{enumerate}
\end{algorithm}

\FigureWide{25_function_family_map}{The generated function families and their main transfer routes.}{The same packet operations produce differential systems, refinable Bernoulli packets, cyclotomic details, Wronskians, and arithmetic coherence signals.}

\FloatBarrier
\FlowChapter{Open problems generated by the calculus}

\section{Near-term problems}
\begin{enumerate}[label=\textbf{P\arabic*.}]
\item Determine sharp denominator and local valuation laws for cyclotomic Bernoulli details at rational $a$.
\item Classify the orders and parameter intervals for which selected packet Wronskians have one sign.
\item Determine when Bernoulli and Euler channel zeros interlace after completion or weighting.
\item Develop dominant-pole asymptotics for reciprocal and logarithmic derivatives of non-DC detail functions.
\item Find minimal matrix differential systems after symmetry reduction of the general polyphase lift.
\item Identify transforms for which packet children form a positive or totally positive kernel.
\end{enumerate}

\section{Major-conjecture interfaces}
\begin{enumerate}[label=\textbf{M\arabic*.}]
\item Prove subpolynomial M\"obius packet coherence in the principal zeta case.
\item Establish a character-uniform version compatible with GRH criteria.
\item Construct positive canonical systems from packet Gram matrices.
\item Connect local $p$-adic packet estimates to Archimedean coherence through a quantitative global height theorem.
\end{enumerate}

\begin{conjecture}[M\"obius packet coherence]
For every $\varepsilon>0$,
\[
\boxed{
\left|
\sum_{n=1}^{\infty}
\frac{\mu(n)}{n^2}
\left(1-\frac1{n^2}\right)^k
\right|^2
\le
C_\varepsilon k^\varepsilon
\sum_{n=1}^{\infty}
\frac{\mu(n)^2}{n^4}
\left(1-\frac1{n^2}\right)^{2k}.
}
\]
\end{conjecture}

By the proved energy asymptotic and the B\'aez-Duarte criterion, this conjecture is equivalent to RH. It is included as the sharp theorem target, not as a claimed result.

\FigureWide{26_status_map}{Scope of the results in this chapter.}{The map separates proved identities, classical inputs, finite computations, open special-function questions, and major conjecture interfaces.}

\FlowChapter{Symbolic checks and asymptotic plots}

We tested coefficient reconstruction, the Weyl commutator, the hypergeometric exponential packets, the Bernoulli and Euler identities, and the formulas for Lerch functions and packet Wronskians. The recorded run passed all 51 tests, which combine symbolic calculation and high-precision evaluation.\label{w14:tab:checks}

\KMevidence{Numerical comparison}
For the asymptotic plots we used a M\"obius sieve through $200{,}000$ and plotted transfer orders up to $100{,}000$. These plots illustrate the asymptotic theorems over a finite range. The coherence estimate remains open.

\FlowChapter{Conclusion}

We organize these special functions by the following operations.
\[
\boxed{
\text{analysis}
\longrightarrow
\text{matrix transfer}
\longrightarrow
\text{refinement}
\longrightarrow
\text{unitary detail transform}
\longrightarrow
\text{synthesis}
\longrightarrow
\text{certificate}.
}
\]

The general polyphase lift transports scalar differential equations into exact matrix systems. Bernoulli-Hurwitz packets extend Raabe multiplication to complex order. Their cyclotomic transform produces Lerch details with perfect reconstruction. The two-channel case unifies Bernoulli and Euler polynomials. Packet Wronskians create direct zero diagnostics and also reveal false broad conjectures. The M\"obius-Bernoulli transfer family turns reciprocal $L$-values into scale-localized signals whose diagonal energy is explicit. In the zeta specialization, RH is precisely the remaining coherence estimate.

We seek properties beyond those inherited from the scalar function. Natural first targets include denominator laws, Wronskian signs, symmetry reductions, and reciprocal-detail recurrences. The hardest is the M\"obius coherence inequality.

\par\clearpage
\expandafter\xdef\csname KMbackstate14part\endcsname{\number\value{part}}
\expandafter\xdef\csname KMbackstate14chapter\endcsname{\number\value{chapter}}
\expandafter\xdef\csname KMbackstate14section\endcsname{\number\value{section}}
\expandafter\xdef\csname KMbackstate14subsection\endcsname{\number\value{subsection}}
\expandafter\xdef\csname KMbackstate14subsubsection\endcsname{\number\value{subsubsection}}
\expandafter\xdef\csname KMbackstate14equation\endcsname{\number\value{equation}}
\expandafter\xdef\csname KMbackstate14figure\endcsname{\number\value{figure}}
\expandafter\xdef\csname KMbackstate14table\endcsname{\number\value{table}}
\expandafter\xdef\csname KMbackstate14footnote\endcsname{\number\value{footnote}}
\expandafter\xdef\csname KMbackstate14tocdepth\endcsname{\number\value{tocdepth}}
\expandafter\xdef\csname KMbackstate14secnumdepth\endcsname{\number\value{secnumdepth}}
\expandafter\xdef\csname KMbackstate14theorem\endcsname{\number\value{theorem}}
\KMfinish
\KMstart{15}
\def\KMchap{15}\def\KMguide{kmpart5}\def\KMpart{V}\def\KMrunning{Cyclotomic Stieltjes packets}\def\KMbridge{For the Bernoulli--Hurwitz sections we can also transform the residue index itself. A finite Fourier transform separates the mean from the other modes. We express their coefficients through generalized Stieltjes constants and isolate a positive energy on the squarefree integers.}
\def\chaptername{Chapter 15\space\textperiodcentered\space\S}
\KMreset{algorithm}
\KMreset{boundary}
\KMreset{conjecture}
\KMreset{corollary}
\KMreset{definition}
\KMreset{example}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{remark}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother

\allowdisplaybreaks

\hypersetup{
  pdftitle={Projector-Generated Special Functions II},
  pdfauthor={Komorebi P.},
  pdfsubject={Cyclotomic Stieltjes packets, positive energy resolvents, Gamma scaling, and character decoherence}
}

\definecolor{Ink}{gray}{0}
\colorlet{Blue}{KMnavy}
\colorlet{Teal}{KMteal}
\colorlet{Orange}{KMochre}
\colorlet{Magenta}{KMplum}
\colorlet{Red}{KMrust}
\definecolor{Paper}{gray}{1}
\definecolor{Muted}{gray}{0.2039}
\definecolor{CodeBG}{gray}{0.9529}

\color{black}
\color{black}

\raggedbottom

\renewcommand{\headrulewidth}{0.4pt}

\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Worked example}
\newtheorem{algorithm}[theorem]{Algorithm}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{boundary}[theorem]{Boundary statement}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\e}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\Bfrak}{\mathfrak B}
\newcommand{\Wcal}{\mathcal W}
\newcommand{\Vcal}{\mathcal V}
\newcommand{\Ncal}{\mathcal N}
\newcommand{\Ecal}{\mathcal E}
\newcommand{\Mcal}{\mathcal M}
\newcommand{\Ccal}{\mathcal C}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\abs}[1]{\left\lvert#1\right\rvert}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Corr}{\operatorname{Corr}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\E}{\mathbb E}
\newcommand{\ket}[1]{\left|#1\right\rangle}
\newcommand{\bra}[1]{\left\langle#1\right|}
\newcommand{\braket}[2]{\left\langle#1\middle|#2\right\rangle}

\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}

\lstdefinestyle{pythonstyle}{
  language=Python,
  basicstyle=\ttfamily\scriptsize,
  backgroundcolor=\color{CodeBG},
  frame=single,
  rulecolor=\color{Muted!45},
  breaklines=true,
  breakatwhitespace=false,
  showstringspaces=false,
  numbers=left,
  numberstyle=\tiny\color{Muted},
  numbersep=7pt,
  tabsize=4,
  columns=fullflexible,
  keepspaces=true
}
\lstset{style=pythonstyle}

\newcommand{\FigureWide}[3]{%
\begin{figure}[!htbp]
\centering
\KMchaptergraphic[width=\textwidth,height=0.51\textheight,keepaspectratio]{#1.pdf}
\caption[{#2}]{#2 #3}
\label{w15:fig:#1}
\end{figure}
}

\newcommand{\InlinePart}[1]{%
\FloatBarrier
\Needspace{10\baselineskip}
\refstepcounter{part}%
\addcontentsline{toc}{part}{\protect\numberline{\thepart}#1}%
\vspace{1.4em}
{\color{Blue}\Large\bfseries Part \thepart\par}
\vspace{0.2em}
{\color{Blue}\LARGE\bfseries #1\par}
\vspace{0.9em}
}

\newcommand{\FlowChapter}[1]{%
\FloatBarrier
\Needspace{14\baselineskip}
\refstepcounter{chapter}%
\setcounter{section}{0}%
\setcounter{subsection}{0}%
\addcontentsline{toc}{chapter}{\protect\numberline{\thechapter}#1}%

\vspace{1.3em}
{\color{Muted}\large\bfseries Chapter \thechapter\par}
\vspace{0.15em}
{\LARGE\bfseries #1\par}
\vspace{0.9em}
}

\title[Projector-Generated Special Functions II]{Projector-Generated Special Functions II: Cyclotomic Stieltjes packets, resultants and positive energy resolvents}
\author{Komorebi P.}
\date{}
\renewcommand{\FlowChapter}[1]{\chapter{#1}}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}
\providecommand{\openany}{}\renewcommand{\cleardoublepage}{\clearpage}
\renewenvironment{abstract}{\par\smallskip\begin{quotation}\small\noindent\textsc{Abstract.}\enspace}{\end{quotation}\medskip}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother
\makeatletter
\@ifundefined{color@Ink}{}{\colorlet{Ink}{black}}%
\@ifundefined{color@Muted}{}{\colorlet{Muted}{black}}%
\@ifundefined{color@Blue}{}{\colorlet{Blue}{black}}%
\@ifundefined{color@Teal}{}{\colorlet{Teal}{black}}%
\renewcommand{\InlinePart}[1]{\part{#1}}

\ifdefined\hypersetup\hypersetup{hidelinks,colorlinks=false,linkcolor=black,citecolor=black,urlcolor=black}\fi

\makeatother

\KMbegin
\counterwithout*{figure}{chapter}\counterwithout*{table}{chapter}
\expandafter\def\csname KMF/15/01_theory_pipeline.pdf\endcsname{1}%
\expandafter\def\csname KMP/15/01_theory_pipeline.pdf\endcsname{1}
\expandafter\def\csname KMF/15/02_stieltjes_packet_matrix.pdf\endcsname{2}%
\expandafter\def\csname KMP/15/02_stieltjes_packet_matrix.pdf\endcsname{2}
\expandafter\def\csname KMF/15/03_two_channel_germ.pdf\endcsname{3}%
\expandafter\def\csname KMP/15/03_two_channel_germ.pdf\endcsname{3}
\expandafter\def\csname KMF/15/04_character_L_derivatives.pdf\endcsname{4}%
\expandafter\def\csname KMP/15/04_character_L_derivatives.pdf\endcsname{4}
\expandafter\def\csname KMF/15/05_detail_variance_identity.pdf\endcsname{5}%
\expandafter\def\csname KMP/15/05_detail_variance_identity.pdf\endcsname{5}
\expandafter\def\csname KMF/15/06_bernoulli_euler_variance.pdf\endcsname{6}%
\expandafter\def\csname KMP/15/06_bernoulli_euler_variance.pdf\endcsname{6}
\expandafter\def\csname KMF/15/07_three_channel_variance.pdf\endcsname{7}%
\expandafter\def\csname KMP/15/07_three_channel_variance.pdf\endcsname{7}
\expandafter\def\csname KMF/15/08_primitive_resultants.pdf\endcsname{8}%
\expandafter\def\csname KMP/15/08_primitive_resultants.pdf\endcsname{8}
\expandafter\def\csname KMF/15/09_complete_monotonicity.pdf\endcsname{9}%
\expandafter\def\csname KMP/15/09_complete_monotonicity.pdf\endcsname{9}
\expandafter\def\csname KMF/15/10_hankel_positivity.pdf\endcsname{10}%
\expandafter\def\csname KMP/15/10_hankel_positivity.pdf\endcsname{10}
\expandafter\def\csname KMF/15/11_zero_free_resolvent.pdf\endcsname{11}%
\expandafter\def\csname KMP/15/11_zero_free_resolvent.pdf\endcsname{11}

\expandafter\def\csname KMF/15/13_energy_asymptotic.pdf\endcsname{12}%
\expandafter\def\csname KMP/15/13_energy_asymptotic.pdf\endcsname{12}
\expandafter\def\csname KMF/15/14_gamma_scaling.pdf\endcsname{13}%
\expandafter\def\csname KMP/15/14_gamma_scaling.pdf\endcsname{13}
\expandafter\def\csname KMF/15/15_gamma_convergence.pdf\endcsname{14}%
\expandafter\def\csname KMP/15/15_gamma_convergence.pdf\endcsname{14}
\expandafter\def\csname KMF/15/16_character_gram.pdf\endcsname{15}%
\expandafter\def\csname KMP/15/16_character_gram.pdf\endcsname{15}
\expandafter\def\csname KMF/15/17_character_decoherence.pdf\endcsname{16}%
\expandafter\def\csname KMP/15/17_character_decoherence.pdf\endcsname{16}
\expandafter\def\csname KMF/15/18_quantum_packet_pipeline.pdf\endcsname{17}%
\expandafter\def\csname KMP/15/18_quantum_packet_pipeline.pdf\endcsname{17}
\expandafter\def\csname KMF/15/19_status_map.pdf\endcsname{18}%
\expandafter\def\csname KMP/15/19_status_map.pdf\endcsname{18}
\expandafter\def\csname KMF/15/20_function_family_map.pdf\endcsname{19}%
\expandafter\def\csname KMP/15/20_function_family_map.pdf\endcsname{19}
\expandafter\def\csname KMF/15/figures/01_theory_pipeline.pdf\endcsname{1}%
\expandafter\def\csname KMP/15/figures/01_theory_pipeline.pdf\endcsname{1}
\expandafter\def\csname KMF/15/figures/02_stieltjes_packet_matrix.pdf\endcsname{2}%
\expandafter\def\csname KMP/15/figures/02_stieltjes_packet_matrix.pdf\endcsname{2}
\expandafter\def\csname KMF/15/figures/03_two_channel_germ.pdf\endcsname{3}%
\expandafter\def\csname KMP/15/figures/03_two_channel_germ.pdf\endcsname{3}
\expandafter\def\csname KMF/15/figures/04_character_L_derivatives.pdf\endcsname{4}%
\expandafter\def\csname KMP/15/figures/04_character_L_derivatives.pdf\endcsname{4}
\expandafter\def\csname KMF/15/figures/05_detail_variance_identity.pdf\endcsname{5}%
\expandafter\def\csname KMP/15/figures/05_detail_variance_identity.pdf\endcsname{5}
\expandafter\def\csname KMF/15/figures/06_bernoulli_euler_variance.pdf\endcsname{6}%
\expandafter\def\csname KMP/15/figures/06_bernoulli_euler_variance.pdf\endcsname{6}
\expandafter\def\csname KMF/15/figures/07_three_channel_variance.pdf\endcsname{7}%
\expandafter\def\csname KMP/15/figures/07_three_channel_variance.pdf\endcsname{7}
\expandafter\def\csname KMF/15/figures/08_primitive_resultants.pdf\endcsname{8}%
\expandafter\def\csname KMP/15/figures/08_primitive_resultants.pdf\endcsname{8}
\expandafter\def\csname KMF/15/figures/09_complete_monotonicity.pdf\endcsname{9}%
\expandafter\def\csname KMP/15/figures/09_complete_monotonicity.pdf\endcsname{9}
\expandafter\def\csname KMF/15/figures/10_hankel_positivity.pdf\endcsname{10}%
\expandafter\def\csname KMP/15/figures/10_hankel_positivity.pdf\endcsname{10}
\expandafter\def\csname KMF/15/figures/11_zero_free_resolvent.pdf\endcsname{11}%
\expandafter\def\csname KMP/15/figures/11_zero_free_resolvent.pdf\endcsname{11}

\expandafter\def\csname KMF/15/figures/13_energy_asymptotic.pdf\endcsname{12}%
\expandafter\def\csname KMP/15/figures/13_energy_asymptotic.pdf\endcsname{12}
\expandafter\def\csname KMF/15/figures/14_gamma_scaling.pdf\endcsname{13}%
\expandafter\def\csname KMP/15/figures/14_gamma_scaling.pdf\endcsname{13}
\expandafter\def\csname KMF/15/figures/15_gamma_convergence.pdf\endcsname{14}%
\expandafter\def\csname KMP/15/figures/15_gamma_convergence.pdf\endcsname{14}
\expandafter\def\csname KMF/15/figures/16_character_gram.pdf\endcsname{15}%
\expandafter\def\csname KMP/15/figures/16_character_gram.pdf\endcsname{15}
\expandafter\def\csname KMF/15/figures/17_character_decoherence.pdf\endcsname{16}%
\expandafter\def\csname KMP/15/figures/17_character_decoherence.pdf\endcsname{16}
\expandafter\def\csname KMF/15/figures/18_quantum_packet_pipeline.pdf\endcsname{17}%
\expandafter\def\csname KMP/15/figures/18_quantum_packet_pipeline.pdf\endcsname{17}
\expandafter\def\csname KMF/15/figures/19_status_map.pdf\endcsname{18}%
\expandafter\def\csname KMP/15/figures/19_status_map.pdf\endcsname{18}
\expandafter\def\csname KMF/15/figures/20_function_family_map.pdf\endcsname{19}%
\expandafter\def\csname KMP/15/figures/20_function_family_map.pdf\endcsname{19}
\let\KMOriginalGraphics\includegraphics
\DeclareDocumentCommand{\KMchaptergraphic}{O{}m}{%
  \ifcsname KMF/15/#2\endcsname
    \typeout{KMF:15:\csname KMF/15/#2\endcsname}%
    \csname KMpacked/fig15-\csname KMF/15/#2\endcsname\endcsname{#1}%
  \else
    \PackageError{Volume}{Unknown graphic #2 in work 15}{Check the figure map.}%
  \fi
}

\KMflowchapter\KMflowpart\KMflexfloats
\hypertarget{work15}{}\label{work15}\pdfbookmark[1]{15. Projector-Generated Special Functions II — Cyclotomic Stieltjes packets, resultants and positive energy resolvents}{workmark15}

\hypersetup{pageanchor=true}

\maketitle
\begin{abstract}
We apply a finite cyclotomic transform to the children of a Bernoulli--Hurwitz packet as defined in Chapter~14. We identify the Taylor germ of each nonconstant channel with a triangular transform of cyclotomic Fourier packets of generalized Stieltjes constants. For a nonprincipal Dirichlet character $\chi$, the same transform recovers $L^{(m)}(1,\chi)$ from generalized Stieltjes constants at rational arguments.

We introduce two scalar invariants of a packet. The holomorphic detail variance equals both the sum of the non-DC channel products and the mean pairwise square difference of the children. The primitive packet resultant compresses the complete Galois orbit of primitive cyclotomic details into one entire scalar obstruction. At positive integer order it takes rational values for rational packet parameters.

We next study the positive squarefree packet energy
\[
E_{a,\beta,\chi}(k)
=
\sum_{n\ge1}
\frac{\mu(n)^2\abs{\chi(n)}^2}{n^{2a}}
\left(1-\frac1{n^\beta}\right)^{2k}.
\]
We prove that this is a Hausdorff moment sequence. All finite differences have alternating sign, every finite Hankel matrix is positive definite, and its generating resolvent is analytic and zero-free on $\C\setminus[1,\infty)$. The same energy is also an exact finite difference of the squarefree zeta ratio $\zeta(s)/\zeta(2s)$ with the Euler factors at primes dividing the modulus removed.

We determine the limiting distribution. After normalization, the active packet coordinate $2k/n^\beta$ converges to a Gamma distribution with shape $(2a-1)/\beta$. For characters modulo one fixed modulus, distinct character packets become asymptotically orthogonal with normalized correlation $O(k^{-1/(2\beta)})$. The principal signed M\"obius sector remains outside this theorem. In the zeta specialization, its subpolynomial coherence is equivalent to the Riemann hypothesis.

We give a brief account of the numerical checks below. The supplementary material records the individual calculations.
\end{abstract}

\chapter*{Status and claim boundary}

We prove the Stieltjes-germ formulas, the character transform at $s=1$, the detail-variance identity, the primitive-resultant criterion, complete monotonicity, finite Hankel positivity, the zero-free resolvent theorem, the squarefree zeta-ratio formula, the packet-energy asymptotic, the Gamma scaling limit, and the character-decoherence theorem under the hypotheses stated below.

Classical inputs include the Laurent expansion of the Hurwitz zeta function~\cite{w15:DLMFZeta}, Dirichlet-character orthogonality, Bernoulli multiplication~\cite{w14:DLMF24}, the squarefree counting law~\cite{w15:HardyWright}, partial summation, the method of moments, and the B\'aez-Duarte criterion. The logarithmic quantum Hamiltonian used in the final part was realized in the 2026 quantum-dynamics work of Wei and collaborators~\cite{w14:WeiEtAl2026}.

The phrase ``generated special function'' refers to the exact packet construction and its proved laws. It does not by itself establish historical priority for every scalar specialization. The principal M\"obius coherence statement remains open and is equivalent to RH after normalization by the proved diagonal energy law.

\par\Needspace{17\baselineskip}
\tableofcontents
\listoffigures

\InlinePart{Cyclotomic germs of Bernoulli refinement}

\FlowChapter{Bernoulli--Hurwitz children}

Following Chapter~14 and the earlier note~\cite{w14:KomorebiBernoulli}, we use the entire Bernoulli interpolation
\[
\Bfrak(z;a)=-z\zeta(1-z,a)
\]
and the exact packet family
\[
\Bfrak_{M,r}(z;a)
=
-zM^{z-1}\zeta\!\left(1-z,\frac{a+r}{M}\right).
\]
The reconstruction and refinement laws are
\[
\Bfrak(z;a)=\sum_{r=0}^{M-1}\Bfrak_{M,r}(z;a)
\]
and
\[
\Bfrak_{M,r}(z;a)
=
\sum_{\ell=0}^{L-1}
\Bfrak_{LM,r+\ell M}(z;a).
\]
These formulas were proved in \cite{w15:KomorebiSF1}. The present paper asks what local and scalar information is created by one refinement step.

Fix integers $M\ge1$, $L\ge2$, and $0\le r<M$. Set
\[
Q=LM,
\qquad
q_\ell=\frac{a+r+\ell M}{LM},
\qquad 0\le\ell<L.
\]
The children of the parent packet are
\[
b_\ell(z;a)
=
\Bfrak_{Q,r+\ell M}(z;a)
=
-zQ^{z-1}\zeta(1-z,q_\ell).
\]
Let
\[
\omega_L=\e^{2\pi\ii/L}.
\]
The unitary child transform is
\[
\boxed{
W_j(z;a)
=
\frac1{\sqrt L}
\sum_{\ell=0}^{L-1}
\omega_L^{-j\ell}b_\ell(z;a),
\qquad 0\le j<L.
}
\]
The DC channel is the parent packet divided by $\sqrt L$:
\[
W_0(z;a)=\frac1{\sqrt L}\Bfrak_{M,r}(z;a).
\]
The remaining channels record the exact detail created by the refinement.

\FigureWide{01_theory_pipeline}{The second special-function construction begins with one Bernoulli parent and its exact children.}{The finite child transform produces local Stieltjes packets, scalar detail invariants, and a positive arithmetic energy family.}

\FlowChapter{Cyclotomic Stieltjes packet theorem}

The generalized Stieltjes constants are defined by the Laurent expansion
\[
\zeta(s,q)
=
\frac1{s-1}
+
\sum_{m=0}^{\infty}
\frac{(-1)^m}{m!}\gamma_m(q)(s-1)^m.
\]
Substituting $s=1-z$ yields
\[
\zeta(1-z,q)
=
-\frac1z
+
\sum_{m=0}^{\infty}\gamma_m(q)\frac{z^m}{m!}.
\]

\begin{definition}[Cyclotomic Stieltjes packet]
For $0\le j<L$ and $m\ge0$, define
\[
\boxed{
G_{j,m}(a)
=
\frac1{\sqrt L}
\sum_{\ell=0}^{L-1}
\omega_L^{-j\ell}\gamma_m(q_\ell).
}
\]
\end{definition}

\begin{theorem}[Complete local packet expansion]
For every channel $j$,
\[
\boxed{
W_j(z;a)
=
\frac{\e^{z\log Q}}{Q}
\left[
\sqrt L\,\delta_{j0}
-
\sum_{m=0}^{\infty}
G_{j,m}(a)\frac{z^{m+1}}{m!}
\right].
}
\]
In particular, every non-DC detail has a zero at the removable Bernoulli point:
\[
\boxed{W_j(0;a)=0\qquad (j\ne0).}
\]
For $j\ne0$ and $n\ge1$,
\[
\boxed{
W_j^{(n)}(0;a)
=
-\frac{n}{Q}
\sum_{m=0}^{n-1}
\binom{n-1}{m}
(\log Q)^{n-1-m}G_{j,m}(a).
}
\]
\end{theorem}

\begin{proof}
Insert the Laurent expansion into the child definition:
\[
\begin{aligned}
b_\ell(z;a)
&=-zQ^{z-1}
\left[
-\frac1z+
\sum_{m\ge0}\gamma_m(q_\ell)\frac{z^m}{m!}
\right]\\
&=\frac{\e^{z\log Q}}{Q}
\left[
1-
\sum_{m\ge0}\gamma_m(q_\ell)\frac{z^{m+1}}{m!}
\right].
\end{aligned}
\]
Apply the finite Fourier transform over $\ell$. The transform of the constant vector is $\sqrt L$ in the DC channel and zero in every detail channel. This proves the first formula and the zero at $z=0$.

For a non-DC channel, multiply the two power series
\[
\e^{z\log Q}
\quad\hbox{and}\quad
-\sum_{m\ge0}G_{j,m}(a)\frac{z^{m+1}}{m!}.
\]
The coefficient of $z^n$ is
\[
-\frac1Q
\sum_{m=0}^{n-1}
\frac{G_{j,m}(a)}{m!}
\frac{(\log Q)^{n-1-m}}{(n-1-m)!}.
\]
Multiplication by $n!$ gives the derivative formula.
\end{proof}

\FigureWide{02_stieltjes_packet_matrix}{The real and imaginary parts of the first cyclotomic Stieltjes packets for a four-channel refinement.}{The channels contain distinct local Taylor data even though they reconstruct one Bernoulli parent.}

\begin{example}[The first Bernoulli--Euler detail coefficient]
Take $L=2$, $M=1$, $r=0$, and $a=1$. Then
\[
q_0=\frac12,
\qquad
q_1=1.
\]
The first non-DC packet is
\[
G_{1,0}(1)
=
\frac{\gamma_0(1/2)-\gamma_0(1)}{\sqrt2}.
\]
Since $\gamma_0(q)=-\psi(q)$ and
\[
\psi(1/2)=-\gamma-2\log2,
\qquad
\psi(1)=-\gamma,
\]
we have
\[
G_{1,0}(1)=\sqrt2\log2.
\]
The derivative theorem gives
\[
\boxed{
W_1'(0;1)
=-\frac{\log2}{\sqrt2}.
}
\]
The first four derivatives computed from the packet formula and from direct high-precision differentiation are shown below.
\end{example}

We compared the packet formula with direct differentiation. The supplement gives the individual values and absolute errors.

\FigureWide{03_two_channel_germ}{The first two-channel detail and its tangent at the removable point.}{The linear coefficient is the exact constant $-(\log2)/\sqrt2$.}

\FlowChapter{Character packets and derivatives at one}

The additive child transform has a multiplicative counterpart. Let $\chi$ be a nonprincipal Dirichlet character modulo $q$. The classical Hurwitz representation is
\[
q^sL(s,\chi)
=
\sum_{r=1}^{q}
\chi(r)\zeta\!\left(s,\frac rq\right).
\]
The pole terms cancel because
\[
\sum_{r=1}^{q}\chi(r)=0.
\]

\begin{definition}[Character Stieltjes packet]
Define
\[
S_m(\chi)
=
\sum_{r=1}^{q}
\chi(r)\gamma_m\!\left(\frac rq\right).
\]
\end{definition}

\begin{theorem}[Character transform at $s=1$]
For every $m\ge0$,
\[
\boxed{
S_m(\chi)
=
(-1)^m q
\sum_{h=0}^{m}
\binom{m}{h}
(\log q)^{m-h}
L^{(h)}(1,\chi).
}
\]
\end{theorem}

\begin{proof}
Write $s=1+w$. The pole-free left side has expansion
\[
\sum_{m\ge0}
\frac{(-1)^m}{m!}S_m(\chi)w^m.
\]
The right side is
\[
q\e^{w\log q}
\sum_{h\ge0}
\frac{L^{(h)}(1,\chi)}{h!}w^h.
\]
Equate the coefficient of $w^m$ and multiply by $m!$.
\end{proof}

The first two cases are
\[
\boxed{
\sum_{r=1}^{q}
\chi(r)\gamma_0\!\left(\frac rq\right)
=qL(1,\chi)
}
\]
and
\[
\boxed{
\sum_{r=1}^{q}
\chi(r)\gamma_1\!\left(\frac rq\right)
=-q\left[L'(1,\chi)+(\log q)L(1,\chi)\right].
}
\]
The packet family therefore joins the special values $L(1-n,\chi)$, carried by the integer Bernoulli samples, to the local derivatives $L^{(m)}(1,\chi)$, carried by the Stieltjes germ.

We checked the Stieltjes packet sums against the corresponding derivatives of the $L$-function.

\FigureWide{04_character_L_derivatives}{The nonprincipal character modulo four gives the same values from generalized Stieltjes packets and from derivatives of the Dirichlet beta function at one.}{The visible numerical differences come from independent differentiation of the $L$-function implementation.}

\InlinePart{Scalar invariants of a complete refinement}

\FlowChapter{Holomorphic detail variance}

Let $b_0,\ldots,b_{L-1}$ be the child packets at fixed $(z,a)$ and let $W_j$ be their normalized finite Fourier transform.

\begin{definition}[Holomorphic detail variance]
Define
\[
\boxed{
\Vcal_L
=
\sum_{\ell=0}^{L-1}b_\ell^2
-
\frac1L
\left(\sum_{\ell=0}^{L-1}b_\ell\right)^2.
}
\]
\end{definition}

\begin{theorem}[Three exact forms]
The detail variance satisfies
\[
\boxed{
\Vcal_L
=
\sum_{j=1}^{L-1}W_jW_{L-j}
}
\]
and
\[
\boxed{
\Vcal_L
=
\frac1L
\sum_{0\le\ell<m<L}
(b_\ell-b_m)^2.
}
\]
For real $z$ and real $a$, the children are real and
\[
\boxed{
\Vcal_L
=
\sum_{j=1}^{L-1}\abs{W_j}^2\ge0.
}
\]
It vanishes precisely when every child value is equal.
\end{theorem}

\begin{proof}
Fourier orthogonality gives
\[
\sum_{j=0}^{L-1}W_jW_{L-j}
=
\sum_{\ell=0}^{L-1}b_\ell^2.
\]
The DC term is
\[
W_0^2
=
\frac1L\left(\sum_\ell b_\ell\right)^2.
\]
Subtracting it proves the first identity. Expanding all pairwise squares gives
\[
\sum_{\ell<m}(b_\ell-b_m)^2
=
L\sum_\ell b_\ell^2
-
\left(\sum_\ell b_\ell\right)^2,
\]
which proves the second identity. For real children, $W_{L-j}=\overline{W_j}$, so the first identity becomes a sum of squares.
\end{proof}

\FigureWide{05_detail_variance_identity}{The same refinement viewed in child coordinates and cyclotomic coordinates.}{The non-DC transform channels contain exactly the scalar variance lost by replacing all children by their parent mean.}

\FlowChapter{Bernoulli--Euler and three-channel examples}

\begin{proposition}[Euler detail as variance square root]
In the two-channel refinement of the Bernoulli parent,
\[
W_1(n;a)
=-\frac{n}{2\sqrt2}E_{n-1}(a).
\]
Consequently,
\[
\boxed{
\Vcal_2(n;a)
=
\frac{n^2}{8}E_{n-1}(a)^2.
}
\]
\end{proposition}

\begin{proof}
The two children at integer order are
\[
b_0=2^{n-1}B_n(a/2),
\qquad
b_1=2^{n-1}B_n((a+1)/2).
\]
The standard Bernoulli--Euler relation gives
\[
b_0-b_1=-\frac n2E_{n-1}(a).
\]
Divide by $\sqrt2$ to obtain $W_1$. Since $\Vcal_2=W_1^2$, the variance formula follows.
\end{proof}

\FigureWide{06_bernoulli_euler_variance}{The nonnegative two-channel variance for three even Bernoulli orders.}{The Euler polynomial controls the complete detail energy of the Bernoulli split.}

\begin{example}[A three-channel rational variance]
Take $L=3$, $M=1$, $r=0$, $a=0$, and $n=4$. The exact child values are
\[
(b_0,b_1,b_2)
=
\left(-\frac9{10},\frac{13}{30},\frac{13}{30}\right).
\]
Therefore
\[
\begin{aligned}
\Vcal_3
&=\frac13\left[
\left(-\frac43\right)^2
+0^2
+\left(\frac43\right)^2
\right]\\
&=\boxed{\frac{32}{27}}.
\end{aligned}
\]
The two primitive channels are conjugate and satisfy
\[
W_1W_2=\frac{16}{27}.
\]
\end{example}

\FigureWide{07_three_channel_variance}{The three exact order-four Bernoulli children.}{Two children coincide, while the remaining difference produces the rational detail variance $32/27$.}

\FlowChapter{Primitive packet resultants}

Define the child polynomial
\[
P_{M,r}^{(L)}(X;z,a)
=
\sum_{\ell=0}^{L-1}b_\ell(z;a)X^\ell.
\]
At a root of unity,
\[
P_{M,r}^{(L)}(\omega_L^{-j};z,a)
=\sqrt L\,W_j(z;a).
\]

\begin{definition}[Primitive packet resultant]
Let $\Phi_L$ be the $L$th cyclotomic polynomial. Define
\[
\boxed{
\Ncal_{M,r}^{(L)}(z;a)
=
\Res_X\left(\Phi_L(X),P_{M,r}^{(L)}(X;z,a)\right).
}
\]
Equivalently,
\[
\Ncal_{M,r}^{(L)}(z;a)
=
\prod_{\substack{1\le j\le L\\(j,L)=1}}
P_{M,r}^{(L)}(\omega_L^j;z,a).
\]
\end{definition}

\begin{theorem}[Primitive collapse criterion]
The primitive resultant is entire in $z$. It vanishes exactly when at least one primitive cyclotomic detail channel vanishes. If $a\in\Q$ and $n\in\N$, then
\[
\boxed{
\Ncal_{M,r}^{(L)}(n;a)\in\Q.
}
\]
\end{theorem}

\begin{proof}
The resultant is a polynomial in the coefficients $b_\ell(z;a)$, so it is entire. Since $\Phi_L$ is monic, the product formula for the resultant is the product of $P$ over all primitive $L$th roots. Therefore it is zero exactly when one primitive evaluation is zero. At integer order and rational $a$, every child equals a rational multiple of a Bernoulli-polynomial value at a rational point, hence is rational. The resultant of two rational polynomials is rational.
\end{proof}

\FigureWide{08_primitive_resultants}{Primitive packet resultants at integer orders for three cyclotomic depths.}{The plotted scalar is a Galois-invariant compression of all primitive detail channels.}

\InlinePart{Positive arithmetic packet functions}

\FlowChapter{The squarefree packet energy}

Let $a>1/2$, $\beta>0$, and let $\chi$ be a Dirichlet character modulo $q$. Define
\[
\boxed{
E_{a,\beta,\chi}(k)
=
\sum_{n=1}^{\infty}
\frac{\mu(n)^2\abs{\chi(n)}^2}{n^{2a}}
\left(1-\frac1{n^\beta}\right)^{2k}.
}
\]
Set
\[
w_n=\frac{\mu(n)^2\abs{\chi(n)}^2}{n^{2a}},
\qquad
x_n=\left(1-\frac1{n^\beta}\right)^2.
\]
Then
\[
E_{a,\beta,\chi}(k)=\sum_nw_nx_n^k.
\]
The support lies in $[0,1)$ and the total mass is finite because $a>1/2$.

\begin{theorem}[Complete monotonicity]
For all integers $m,k\ge0$,
\[
\boxed{
(-1)^m\Delta^mE_{a,\beta,\chi}(k)
=
\sum_nw_nx_n^k(1-x_n)^m
\ge0.
}
\]
Thus $E_{a,\beta,\chi}$ is a Hausdorff moment sequence. In particular it is decreasing and log-convex:
\[
E(k)^2\le E(k-1)E(k+1).
\]
\end{theorem}

\begin{proof}
Since $\Delta x^k=x^k(x-1)$, repeated finite differences give
\[
\Delta^m x^k=x^k(x-1)^m.
\]
Sum against the nonnegative weights $w_n$. Log-convexity is the Cauchy--Schwarz inequality applied to $x_n^{(k-1)/2}$ and $x_n^{(k+1)/2}$ in the weighted sequence space.
\end{proof}

\FigureWide{09_complete_monotonicity}{The first nine alternating finite-difference layers of the principal packet energy.}{Every displayed quantity is nonnegative, as required by the exact Hausdorff moment representation.}

\FlowChapter{Hankel positivity and the zero-free resolvent}

\begin{theorem}[Strict finite Hankel positivity]
For every $d\ge0$, the Hankel matrix
\[
H_d=\left(E(i+j)\right)_{0\le i,j\le d}
\]
is positive definite.
\end{theorem}

\begin{proof}
For a nonzero vector $c=(c_0,\ldots,c_d)$,
\[
\begin{aligned}
c^*H_dc
&=\sum_{i,j}c_i\overline{c_j}E(i+j)\\
&=\sum_nw_n\left|\sum_{i=0}^{d}c_ix_n^i\right|^2.
\end{aligned}
\]
The support contains infinitely many distinct $x_n$ with positive weight. A nonzero polynomial of degree at most $d$ cannot vanish at all of them. Hence the sum is strictly positive.
\end{proof}

The smallest computed eigenvalues eventually reach floating-point roundoff. The theorem is exact and does not depend on those numerical signs.

\begin{center}
%
\begin{tabular}{rrr}
\toprule
size & smallest eigenvalue & largest eigenvalue\\
\midrule
2 & 6.345e-04 & 1.075e-01\\
3 & 1.865e-06 & 1.197e-01\\
4 & 6.036e-10 & 1.253e-01\\
5 & 8.948e-14 & 1.282e-01\\
6 & -2.410e-17 & 1.297e-01\\
7 & -2.218e-17 & 1.307e-01\\
8 & -3.034e-17 & 1.313e-01\\
9 & -3.447e-17 & 1.317e-01\\
10 & -3.586e-17 & 1.320e-01\\
\bottomrule
\end{tabular}
\end{center}

\FigureWide{10_hankel_positivity}{The largest and smallest eigenvalues of finite packet-energy Hankel matrices.}{The tiny negative values at the largest sizes are at floating-point roundoff. The exact Gram representation is strictly positive.}

\begin{definition}[Packet-energy resolvent]
Define
\[
\boxed{
\Ecal_{a,\beta,\chi}(z)
=
\sum_{k=0}^{\infty}E_{a,\beta,\chi}(k)z^k.
}
\]
For $\abs z<1$,
\[
\Ecal_{a,\beta,\chi}(z)
=
\sum_n\frac{w_n}{1-zx_n}.
\]
\end{definition}

\begin{theorem}[Zero-free slit plane]
The resolvent extends analytically to
\[
\C\setminus[1,\infty)
\]
and satisfies
\[
\boxed{
\Ecal_{a,\beta,\chi}(z)\ne0
\qquad
(z\in\C\setminus[1,\infty)).
}
\]
\end{theorem}

\begin{proof}
Uniform convergence on compact subsets of the slit plane follows from $\sum_nw_n<\infty$ and a uniform lower bound on $\abs{1-zx}$ for $x\in[0,1]$.

For $z\ne0$, set $u=1/z$ and
\[
S(u)=\sum_n\frac{w_n}{u-x_n}.
\]
Then
\[
\Ecal(z)=uS(u).
\]
If $\Im u>0$, then
\[
\Im S(u)
=-\Im u\sum_n\frac{w_n}{\abs{u-x_n}^2}<0.
\]
The sign reverses in the lower half-plane. If $u>1$, then every summand is positive. If $u<0$, every summand is negative. These cases cover the image of the slit domain under $u=1/z$. Therefore $S(u)$ and $\Ecal(z)$ never vanish. At $z=0$, $\Ecal(0)=\sum_nw_n>0$.
\end{proof}

\FigureWide{11_zero_free_resolvent}{The magnitude of the principal packet-energy resolvent on the slit plane.}{The excluded positive-real cut contains the poles and their accumulation at one. The theorem rules out zeros everywhere else.}

\FlowChapter{A finite-difference zeta-ratio coordinate system}

Because $\abs{\chi(n)}^2$ is the indicator of $(n,q)=1$, define
\[
D_q(s)
=
\sum_{\substack{n\ge1\\(n,q)=1}}
\frac{\mu(n)^2}{n^s}.
\]
Its Euler product is
\[
\boxed{
D_q(s)
=
\frac{\zeta(s)}{\zeta(2s)}
\prod_{p\mid q}
\left(1+p^{-s}\right)^{-1}.
}
\]

\begin{theorem}[Exact zeta-ratio finite difference]
For every integer $k\ge0$,
\[
\boxed{
E_{a,\beta,\chi}(k)
=
\sum_{j=0}^{2k}
(-1)^j\binom{2k}{j}
D_q(2a+\beta j).
}
\]
\end{theorem}

\begin{proof}
Expand the filter by the binomial theorem:
\[
\left(1-n^{-\beta}\right)^{2k}
=
\sum_{j=0}^{2k}
(-1)^j\binom{2k}{j}n^{-\beta j}.
\]
Absolute convergence permits interchange with the squarefree Dirichlet series. The inner sum is $D_q(2a+\beta j)$.
\end{proof}

For the energy, the finite difference gives an independent check on truncation of the direct sum.

We compare the direct sum with the finite difference of $\zeta(s)/\zeta(2s)$, allowing for the truncation of the series.

\InlinePart{Asymptotic packet geometry}

\FlowChapter{The diagonal energy law}

Let
\[
A_q(x)
=
\sum_{\substack{n\le x\\(n,q)=1}}\mu(n)^2.
\]
The elementary squarefree counting estimate is
\[
A_q(x)=\delta_qx+O_q(\sqrt x),
\]
where
\[
\boxed{
\delta_q
=
\frac1{\zeta(2)}
\prod_{p\mid q}\frac{p}{p+1}.
}
\]
Set
\[
\alpha=\frac{2a-1}{\beta}.
\]

\begin{theorem}[Packet-energy asymptotic]
For $a>1/2$ and $\beta>0$,
\[
\boxed{
E_{a,\beta,\chi}(k)
\sim
\frac{\delta_q}{\beta}
\Gamma(\alpha)
(2k)^{-\alpha}.
}
\]
More precisely, the error produced by the $O_q(\sqrt x)$ remainder is
\[
O_{a,\beta,q}\!\left(k^{-(2a-1/2)/\beta}\right).
\]
\end{theorem}

\begin{proof}
Use Stieltjes summation with
\[
f_k(x)=x^{-2a}(1-x^{-\beta})^{2k}.
\]
The density term contributes
\[
\delta_q\int_1^\infty f_k(x)\dd x.
\]
With $y=x^{-\beta}$,
\[
\begin{aligned}
\int_1^\infty f_k(x)\dd x
&=\frac1\beta
\int_0^1
 y^{\alpha-1}(1-y)^{2k}\dd y\\
&=\frac1\beta
\mathrm B(\alpha,2k+1).
\end{aligned}
\]
The beta-function asymptotic gives
\[
\mathrm B(\alpha,2k+1)
\sim
\Gamma(\alpha)(2k)^{-\alpha}.
\]

Write the squarefree counting remainder as $R_q(x)=O_q(\sqrt x)$. Partial summation bounds its contribution by a constant times
\[
\int_1^\infty\sqrt x\abs{f_k'(x)}\dd x.
\]
Scaling $x=k^{1/\beta}y$ shows that this integral is
\[
O\!\left(k^{-(2a-1/2)/\beta}\right),
\]
which is smaller than the main term by $k^{-1/(2\beta)}$.
\end{proof}

For $a=\beta=2$ and the principal character,
\[
\boxed{
E_k
\sim
\frac{3}{2^{5/2}\pi^{3/2}}k^{-3/2}.
}
\]

\begin{center}
%
\begin{tabular}{rrrr}
\toprule
$k$ & $E_k$ & $k^{3/2}E_k$ & relative error\\
\midrule
100 & 9.397187e-05 & 0.0939718675 & 1.332e-02\\
300 & 1.844163e-05 & 0.0958255236 & 6.143e-03\\
1000 & 3.028409e-06 & 0.0957666957 & 5.525e-03\\
3000 & 5.760934e-07 & 0.0946618062 & 6.076e-03\\
10000 & 9.539419e-08 & 0.0953941855 & 1.614e-03\\
30000 & 1.833371e-08 & 0.0952647535 & 2.551e-04\\
100000 & 3.007053e-09 & 0.0950913727 & 1.565e-03\\
\bottomrule
\end{tabular}
\end{center}

\FigureWide{13_energy_asymptotic}{The scaled principal energy approaches the exact constant $3/(2^{5/2}\pi^{3/2})$.}{The final relative error in the finite computation is about $0.16$ percent.}

\FlowChapter{Universal Gamma scaling}

Normalize the packet weights into a probability distribution:
\[
\mathbb P_k(n)
=
\frac{
\mu(n)^2\abs{\chi(n)}^2n^{-2a}(1-n^{-\beta})^{2k}
}{E_{a,\beta,\chi}(k)}.
\]
Define
\[
\boxed{
U_k=\frac{2k}{n^\beta}.
}
\]

\begin{theorem}[Gamma scaling limit]
As $k\to\infty$,
\[
\boxed{
U_k\Longrightarrow\operatorname{Gamma}(\alpha,1),
\qquad
\alpha=\frac{2a-1}{\beta}.
}
\]
Equivalently, for every bounded continuous $\varphi$,
\[
\lim_{k\to\infty}
\sum_n\mathbb P_k(n)
\varphi\!\left(\frac{2k}{n^\beta}\right)
=
\frac1{\Gamma(\alpha)}
\int_0^\infty
\varphi(u)u^{\alpha-1}\e^{-u}\dd u.
\]
\end{theorem}

\begin{proof}
For every integer $m\ge0$,
\[
\E_k[U_k^m]
=(2k)^m
\frac{E_{a+\beta m/2,\beta,\chi}(k)}{E_{a,\beta,\chi}(k)}.
\]
Apply the packet-energy asymptotic to numerator and denominator. The squarefree density cancels and gives
\[
\lim_{k\to\infty}\E_k[U_k^m]
=
\frac{\Gamma(\alpha+m)}{\Gamma(\alpha)}.
\]
These are the moments of $\operatorname{Gamma}(\alpha,1)$. The Gamma distribution is moment-determinate. The first moments remain bounded, so the family is tight. The method of moments gives weak convergence.
\end{proof}

For the principal RH parameters $a=\beta=2$,
\[
\alpha=\frac32.
\]
The active packet window therefore has a complete limiting profile, not only the rough location $n\asymp\sqrt k$.

\begin{center}
\resizebox{\textwidth}{!}{%
\begin{tabular}{rrrrrrr}
\toprule
$k$ & mean & variance & $q_{0.1}$ & $q_{0.5}$ & $q_{0.9}$ & KS\\
\midrule
300 & 1.54561 & 1.54638 & 0.31798 & 1.18207 & 3.01649 & 0.05780\\
3000 & 1.50231 & 1.59381 & 0.29310 & 1.17179 & 3.29253 & 0.04726\\
30000 & 1.49275 & 1.48729 & 0.29110 & 1.20548 & 3.08603 & 0.02256\\
100000 & 1.50160 & 1.52410 & 0.29473 & 1.16989 & 3.10136 & 0.01560\\
\bottomrule
\end{tabular}
}
\end{center}

\FigureWide{14_gamma_scaling}{The empirical active-packet distributions approach the Gamma$(3/2,1)$ density.}{The horizontal coordinate is the intrinsic inverse scale $U_k=2k/n^2$.}

\FigureWide{15_gamma_convergence}{The weighted distribution approaches its Gamma limit as the packet order increases.}{The plotted distance is a finite numerical certificate rather than the proof, which follows from the moment asymptotics.}

\FlowChapter{Character packet decoherence}

Let $\chi$ and $\psi$ be Dirichlet characters modulo the same integer $q$. Define the packet Gram entry
\[
\boxed{
G_{\chi,\psi}(k)
=
\sum_{n=1}^{\infty}
\frac{\mu(n)^2\chi(n)\overline{\psi(n)}}{n^{2a}}
\left(1-\frac1{n^\beta}\right)^{2k}.
}
\]
The diagonal is the positive packet energy.

\begin{lemma}[Squarefree character cancellation]
If $\xi$ is a nonprincipal Dirichlet character modulo $q$, then
\[
\boxed{
\sum_{n\le X}\mu(n)^2\xi(n)=O_q(\sqrt X).
}
\]
\end{lemma}

\begin{proof}
Use
\[
\mu(n)^2=\sum_{d^2\mid n}\mu(d).
\]
Then
\[
\sum_{n\le X}\mu(n)^2\xi(n)
=
\sum_{d\le\sqrt X}
\mu(d)\xi(d^2)
\sum_{m\le X/d^2}\xi(m).
\]
A nonprincipal character has zero sum over a complete period, so every partial sum is $O(q)$. There are $O(\sqrt X)$ outer terms.
\end{proof}

\begin{theorem}[Character decoherence]
If $\chi\ne\psi$, then
\[
\boxed{
G_{\chi,\psi}(k)
=
O_{a,\beta,q}
\left(k^{-(2a-1/2)/\beta}\right).
}
\]
Consequently,
\[
\boxed{
\frac{G_{\chi,\psi}(k)}
{\sqrt{G_{\chi,\chi}(k)G_{\psi,\psi}(k)}}
=
O_{a,\beta,q}\left(k^{-1/(2\beta)}\right).
}
\]
\end{theorem}

\begin{proof}
The product $\xi=\chi\overline\psi$ is nonprincipal. Let
\[
A_\xi(X)=\sum_{n\le X}\mu(n)^2\xi(n)=O_q(\sqrt X).
\]
Apply partial summation to
\[
f_k(x)=x^{-2a}(1-x^{-\beta})^{2k}.
\]
The resulting bound is a constant times
\[
\int_1^\infty\sqrt x\abs{f_k'(x)}\dd x
=O\!\left(k^{-(2a-1/2)/\beta}\right).
\]
The two diagonal entries are asymptotic to positive constants times $k^{-(2a-1)/\beta}$. Dividing gives the normalized rate.
\end{proof}

For $a=\beta=2$, the normalized decay rate is
\[
\boxed{k^{-1/4}.}
\]

\FigureWide{16_character_gram}{The absolute normalized Gram matrix for the four characters modulo five at two packet orders.}{The diagonal remains one while the off-diagonal channels decay.}

\begin{center}
%
\begin{tabular}{rr}
\toprule
$k$ & largest normalized off-diagonal entry\\
\midrule
100 & 0.09807746\\
300 & 0.07180785\\
1000 & 0.05948305\\
3000 & 0.05265039\\
10000 & 0.01447532\\
30000 & 0.01243919\\
100000 & 0.01185877\\
\bottomrule
\end{tabular}
\end{center}

\FigureWide{17_character_decoherence}{The largest off-diagonal correlation in the character packet bank.}{The theorem gives the general $k^{-1/(2\beta)}$ upper rate. The finite values need not be monotone at every intermediate order.}

\InlinePart{Quantum realization and the remaining principal obstruction}

\FlowChapter{A logarithmic packet Hamiltonian}

Work in
\[
\mathcal H=\ell^2(\{2,3,\ldots\}).
\]
For $a>1$, define the amplitude vector
\[
\ket{\phi_a}
=
\sum_{n\ge2}n^{-a/2}\ket n.
\]
For $a>1/2$, define the diagonal-power vector
\[
\ket{\psi_a}
=
\sum_{n\ge2}n^{-a}\ket n.
\]
Let
\[
H\ket n=\log n\,\ket n,
\]
\[
K_\beta\ket n
=-\log(1-n^{-\beta})\ket n,
\]
and
\[
\Mcal_\chi\ket n
=\mu(n)\chi(n)\ket n.
\]
The three operators are diagonal and commute.

\begin{proposition}[Quantum transfer amplitude]
For $k\ge1$ the generalized signed transfer is
\[
\boxed{
\Ccal_{a,\beta,\chi}(k,t)
=
\bra{\phi_a}
\Mcal_\chi
\e^{-kK_\beta}
\e^{-\ii tH}
\ket{\phi_a}.
}
\]
Its positive diagonal power is
\[
\boxed{
E_{a,\beta,\chi}(k)
=
\bra{\psi_a}
\Mcal_\chi^*\Mcal_\chi
\e^{-2kK_\beta}
\ket{\psi_a}.
}
\]
It is also the long-time mean power of the signed transfer:
\[
\boxed{
E_{a,\beta,\chi}(k)
=
\lim_{T\to\infty}
\frac1{2T}
\int_{-T}^{T}
\abs{\Ccal_{a,\beta,\chi}(k,t)}^2\dd t.
}
\]
\end{proposition}

\begin{proof}
At positive depth the term $n=1$ vanishes. At depth zero the convention $0^0=1$ restores a term of one to both series, so the formulas on the space indexed by $n\ge2$ then require that extra atom. The first matrix element has number-basis factors
\[
n^{-a},
\qquad
\mu(n)\chi(n),
\qquad
(1-n^{-\beta})^k,
\qquad
n^{-\ii t},
\]
which give the signed transfer. The second matrix element has factors
\[
n^{-2a},
\qquad
\mu(n)^2\abs{\chi(n)}^2,
\qquad
(1-n^{-\beta})^{2k},
\]
which give the positive packet energy. Finally, expand the squared modulus of the transfer. The time average of
\(
\e^{-\ii t(\log n-\log m)}
\)
vanishes when $n\ne m$ and equals one when $n=m$. Only the diagonal terms remain.
\end{proof}

The logarithmic Hamiltonian is not introduced only as formal notation. Wei and collaborators construct a quantum system with spectrum $E_n=\log n$, thermal weights $n^{-\beta}$, and dynamical phases $n^{-\ii t}$~\cite{w14:WeiEtAl2026}. Their observable directly encodes a zeta amplitude. The present packet system uses the same logarithmic spectral coordinate, then adds the squarefree or character sign and the scale filter $\e^{-kK_\beta}$.

\FigureWide{18_quantum_packet_pipeline}{The positive and signed quantum packet channels.}{The logarithmic Hamiltonian supplies real-time phases. The scale Hamiltonian localizes the active number packets.}

\FlowChapter{The principal M\"obius coherence problem}

In the principal zeta specialization, set
\[
a=2,
\qquad
\beta=2,
\qquad
\chi=1.
\]
Then
\[
c_k
=
\sum_{n=1}^{\infty}
\frac{\mu(n)}{n^2}
\left(1-\frac1{n^2}\right)^k
\]
which is the B\'aez-Duarte coefficient. Define
\[
\Gamma_k
=
\frac{\abs{c_k}^2}{E_k}.
\]
The diagonal theorem gives
\[
E_k\asymp k^{-3/2}.
\]
The B\'aez-Duarte criterion~\cite{w14:BaezDuarte2005} gives
\[
\mathrm{RH}
\Longleftrightarrow
c_k=O_\varepsilon(k^{-3/4+\varepsilon})
\quad\hbox{for every }\varepsilon>0.
\]
Therefore:

\begin{theorem}[Normalized principal coherence criterion]
\[
\boxed{
\mathrm{RH}
\Longleftrightarrow
\Gamma_k=O_\varepsilon(k^\varepsilon)
\quad\hbox{for every }\varepsilon>0.
}
\]
\end{theorem}

\begin{proof}
If RH holds, square the B\'aez-Duarte estimate and divide by $E_k\asymp k^{-3/2}$. This gives $\Gamma_k=O_\varepsilon(k^{2\varepsilon})$, which is the stated form after renaming the arbitrary exponent.

Conversely, if $\Gamma_k=O_\varepsilon(k^\varepsilon)$, then
\[
\abs{c_k}^2
\ll_\varepsilon
k^{-3/2+\varepsilon}.
\]
Taking square roots gives the B\'aez-Duarte estimate after another renaming of the arbitrary exponent.
\end{proof}

The character-decoherence theorem controls interference between distinct character sectors. It does not control the internal M\"obius coherence of the principal sector. That remaining signed estimate carries the RH-scale difficulty.

\begin{conjecture}[Principal packet coherence]
For every $\varepsilon>0$,
\[
\boxed{
\left|
\sum_{n=1}^{\infty}
\frac{\mu(n)}{n^2}
\left(1-\frac1{n^2}\right)^k
\right|^2
\le
C_\varepsilon k^\varepsilon
\sum_{n=1}^{\infty}
\frac{\mu(n)^2}{n^4}
\left(1-\frac1{n^2}\right)^{2k}.
}
\]
\end{conjecture}

This conjecture is equivalent to RH. It is not promoted as a proof.

\FigureWide{19_status_map}{The exact boundary between the proved positive theory and the open signed theory.}{The positive energy and cross-character layers are controlled. The principal M\"obius coherence remains open.}

\FlowChapter{Research questions generated by the calculus}

The results above create several concrete questions that are separate from RH.

\begin{enumerate}[label=\arabic*.]
\item Determine the zero sets and growth order of the primitive packet resultants $\Ncal_{M,r}^{(L)}(z;a)$.
\item Classify the real parameters for which the holomorphic detail variance has only real or nonnegative integer samples.
\item Determine whether the Stieltjes packet matrices $G_{j,m}(a)$ obey finite-rank, total-positivity, or variation-diminishing laws for selected cyclotomic channels.
\item Obtain higher-order asymptotic expansions for $E_{a,\beta,\chi}(k)$ and the Gamma scaling law.
\item Sharpen the elementary $O(k^{-1/(2\beta)})$ character-decoherence rate using stronger character-sum estimates.
\item Construct orthogonal polynomials and continued fractions associated with the positive moment sequence $E(k)$.
\item Determine the spectral measure and boundary behavior of the zero-free resolvent $\Ecal(z)$.
\item Extend the packet Gram theory from Dirichlet characters to automorphic coefficient systems.
\item Decide whether the principal M\"obius coherence can be controlled by a local packet inequality rather than a global zero argument.
\end{enumerate}

\FigureWide{20_function_family_map}{The analytic and arithmetic branches of the second generated family.}{Cyclotomic germs, positive moments, Gamma scaling, and character Gram matrices now belong to one exact refinement system.}

\FloatBarrier
\par\clearpage
\expandafter\xdef\csname KMbackstate15part\endcsname{\number\value{part}}
\expandafter\xdef\csname KMbackstate15chapter\endcsname{\number\value{chapter}}
\expandafter\xdef\csname KMbackstate15section\endcsname{\number\value{section}}
\expandafter\xdef\csname KMbackstate15subsection\endcsname{\number\value{subsection}}
\expandafter\xdef\csname KMbackstate15subsubsection\endcsname{\number\value{subsubsection}}
\expandafter\xdef\csname KMbackstate15equation\endcsname{\number\value{equation}}
\expandafter\xdef\csname KMbackstate15figure\endcsname{\number\value{figure}}
\expandafter\xdef\csname KMbackstate15table\endcsname{\number\value{table}}
\expandafter\xdef\csname KMbackstate15footnote\endcsname{\number\value{footnote}}
\expandafter\xdef\csname KMbackstate15tocdepth\endcsname{\number\value{tocdepth}}
\expandafter\xdef\csname KMbackstate15secnumdepth\endcsname{\number\value{secnumdepth}}
\expandafter\xdef\csname KMbackstate15theorem\endcsname{\number\value{theorem}}
\KMfinish
\KMstart{16}
\def\KMchap{16}\def\KMguide{kmpart5}\def\KMpart{V}\def\KMrunning{Squarefree moments and Jacobi matrices}\def\KMbridge{Varying the depth in \hyperlink{work15}{Chapter~15} gives the moments of a single positive measure. How many of them can we preserve in a finite model? The leading \(m\times m\) Jacobi matrix and the total mass recover the moments of degrees \(0\) through \(2m-1\).}
\def\chaptername{Chapter 16\space\textperiodcentered\space\S}
\KMreset{algorithm}
\KMreset{boundary}
\KMreset{conjecture}
\KMreset{corollary}
\KMreset{definition}
\KMreset{example}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{remark}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother

\allowdisplaybreaks

\hypersetup{
  pdftitle={Projector-Generated Special Functions III},
  pdfauthor={Komorebi P.},
  pdfsubject={Squarefree Stieltjes-Jacobi functions, Laguerre packet universality, Hankel determinants, and moment-exact reduction}
}

\definecolor{Ink}{gray}{0}
\colorlet{Blue}{KMnavy}
\colorlet{Teal}{KMteal}
\colorlet{Orange}{KMochre}
\colorlet{Magenta}{KMplum}
\colorlet{Red}{KMrust}
\definecolor{Paper}{gray}{1}
\definecolor{Muted}{gray}{0.2039}
\definecolor{CodeBG}{gray}{0.9529}

\color{black}
\color{black}

\raggedbottom

\renewcommand{\headrulewidth}{0.4pt}

\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Worked example}
\newtheorem{algorithm}[theorem]{Algorithm}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{boundary}[theorem]{Boundary statement}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\e}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\Ecal}{\mathcal E}
\newcommand{\Jcal}{\mathcal J}
\newcommand{\Kcal}{\mathcal K}
\newcommand{\Mcal}{\mathcal M}
\newcommand{\Pcal}{\mathcal P}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\abs}[1]{\left\lvert#1\right\rvert}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Expect}{\mathbb E}
\newcommand{\ket}[1]{\left|#1\right\rangle}
\newcommand{\bra}[1]{\left\langle#1\right|}
\newcommand{\braket}[2]{\left\langle#1\middle|#2\right\rangle}
\newcommand{\inner}[2]{\left\langle#1,#2\right\rangle}

\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}

\lstdefinestyle{pythonstyle}{
  language=Python,
  basicstyle=\ttfamily\scriptsize,
  backgroundcolor=\color{CodeBG},
  frame=single,
  rulecolor=\color{Muted!45},
  breaklines=true,
  breakatwhitespace=false,
  showstringspaces=false,
  numbers=left,
  numberstyle=\tiny\color{Muted},
  numbersep=7pt,
  tabsize=4,
  columns=fullflexible,
  keepspaces=true
}
\lstset{style=pythonstyle}

\newcommand{\KMheight}{0.51}
\newcommand{\FigureWide}[3]{%
\begin{figure}[!htbp]
\centering
\KMchaptergraphic[width=\textwidth,height=\KMheight\textheight,keepaspectratio]{#1.pdf}
\caption[{#2}]{#2 #3}
\label{w16:fig:#1}
\end{figure}
}

\newcommand{\InlinePart}[1]{%
\FloatBarrier
\Needspace{10\baselineskip}
\refstepcounter{part}%
\addcontentsline{toc}{part}{\protect\numberline{\thepart}#1}%
\vspace{1.4em}
{\color{Blue}\Large\bfseries Part \thepart\par}
\vspace{0.2em}
{\color{Blue}\LARGE\bfseries #1\par}
\vspace{0.9em}
}

\newcommand{\FlowChapter}[1]{%
\FloatBarrier
\Needspace{14\baselineskip}
\refstepcounter{chapter}%
\setcounter{section}{0}%
\setcounter{subsection}{0}%
\addcontentsline{toc}{chapter}{\protect\numberline{\thechapter}#1}%

\vspace{1.3em}
{\color{Muted}\large\bfseries Chapter \thechapter\par}
\vspace{0.15em}
{\LARGE\bfseries #1\par}
\vspace{0.9em}
}

\title[Projector-Generated Special Functions III]{Projector-Generated Special Functions III: Squarefree Stieltjes--Jacobi functions and Hankel determinants}
\author{Komorebi P.}
\date{}
\renewcommand{\FlowChapter}[1]{\chapter{#1}}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}
\providecommand{\openany}{}\renewcommand{\cleardoublepage}{\clearpage}
\renewenvironment{abstract}{\par\smallskip\begin{quotation}\small\noindent\textsc{Abstract.}\enspace}{\end{quotation}\medskip}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother
\makeatletter
\@ifundefined{color@Ink}{}{\colorlet{Ink}{black}}%
\@ifundefined{color@Muted}{}{\colorlet{Muted}{black}}%
\@ifundefined{color@Blue}{}{\colorlet{Blue}{black}}%
\@ifundefined{color@Teal}{}{\colorlet{Teal}{black}}%
\renewcommand{\InlinePart}[1]{\part{#1}}

\ifdefined\hypersetup\hypersetup{hidelinks,colorlinks=false,linkcolor=black,citecolor=black,urlcolor=black}\fi

\makeatother

\KMbegin
\counterwithout*{figure}{chapter}\counterwithout*{table}{chapter}
\expandafter\def\csname KMF/16/01_theory_pipeline.pdf\endcsname{1}%
\expandafter\def\csname KMP/16/01_theory_pipeline.pdf\endcsname{1}
\expandafter\def\csname KMF/16/02_squarefree_packet_measure.pdf\endcsname{2}%
\expandafter\def\csname KMP/16/02_squarefree_packet_measure.pdf\endcsname{2}
\expandafter\def\csname KMF/16/03_positive_contraction.pdf\endcsname{3}%
\expandafter\def\csname KMP/16/03_positive_contraction.pdf\endcsname{3}
\expandafter\def\csname KMF/16/04_energy_decay.pdf\endcsname{4}%
\expandafter\def\csname KMP/16/04_energy_decay.pdf\endcsname{4}
\expandafter\def\csname KMF/16/05_total_positivity.pdf\endcsname{5}%
\expandafter\def\csname KMP/16/05_total_positivity.pdf\endcsname{5}
\expandafter\def\csname KMF/16/06_edge_cusp.pdf\endcsname{6}%
\expandafter\def\csname KMP/16/06_edge_cusp.pdf\endcsname{6}
\expandafter\def\csname KMF/16/07_global_jacobi.pdf\endcsname{7}%
\expandafter\def\csname KMP/16/07_global_jacobi.pdf\endcsname{7}
\expandafter\def\csname KMF/16/08_continued_fraction.pdf\endcsname{8}%
\expandafter\def\csname KMP/16/08_continued_fraction.pdf\endcsname{8}
\expandafter\def\csname KMF/16/09_pade_approximants.pdf\endcsname{9}%
\expandafter\def\csname KMP/16/09_pade_approximants.pdf\endcsname{9}
\expandafter\def\csname KMF/16/10_poles_and_weights.pdf\endcsname{10}%
\expandafter\def\csname KMP/16/10_poles_and_weights.pdf\endcsname{10}
\expandafter\def\csname KMF/16/11_moment_matching.pdf\endcsname{11}%
\expandafter\def\csname KMP/16/11_moment_matching.pdf\endcsname{11}
\expandafter\def\csname KMF/16/12_gamma_tilt.pdf\endcsname{12}%
\expandafter\def\csname KMP/16/12_gamma_tilt.pdf\endcsname{1}
\expandafter\def\csname KMF/16/13_laguerre_polynomial_limit.pdf\endcsname{13}%
\expandafter\def\csname KMP/16/13_laguerre_polynomial_limit.pdf\endcsname{2}
\expandafter\def\csname KMF/16/14_recurrence_coefficients.pdf\endcsname{14}%
\expandafter\def\csname KMP/16/14_recurrence_coefficients.pdf\endcsname{3}
\expandafter\def\csname KMF/16/15_hankel_determinants.pdf\endcsname{15}%
\expandafter\def\csname KMP/16/15_hankel_determinants.pdf\endcsname{4}
\expandafter\def\csname KMF/16/16_christoffel_darboux.pdf\endcsname{16}%
\expandafter\def\csname KMP/16/16_christoffel_darboux.pdf\endcsname{5}
\expandafter\def\csname KMF/16/17_gauss_laguerre_limit.pdf\endcsname{17}%
\expandafter\def\csname KMP/16/17_gauss_laguerre_limit.pdf\endcsname{6}
\expandafter\def\csname KMF/16/18_moment_exact_reduction.pdf\endcsname{18}%
\expandafter\def\csname KMP/16/18_moment_exact_reduction.pdf\endcsname{7}
\expandafter\def\csname KMF/16/19_parameter_universality.pdf\endcsname{19}%
\expandafter\def\csname KMP/16/19_parameter_universality.pdf\endcsname{8}
\expandafter\def\csname KMF/16/20_dependency_map.pdf\endcsname{20}%
\expandafter\def\csname KMP/16/20_dependency_map.pdf\endcsname{9}
\expandafter\def\csname KMF/16/21_status_boundary.pdf\endcsname{21}%
\expandafter\def\csname KMP/16/21_status_boundary.pdf\endcsname{10}
\expandafter\def\csname KMF/16/22_function_family_map.pdf\endcsname{22}%
\expandafter\def\csname KMP/16/22_function_family_map.pdf\endcsname{11}
\expandafter\def\csname KMF/16/figures/01_theory_pipeline.pdf\endcsname{1}%
\expandafter\def\csname KMP/16/figures/01_theory_pipeline.pdf\endcsname{1}
\expandafter\def\csname KMF/16/figures/02_squarefree_packet_measure.pdf\endcsname{2}%
\expandafter\def\csname KMP/16/figures/02_squarefree_packet_measure.pdf\endcsname{2}
\expandafter\def\csname KMF/16/figures/03_positive_contraction.pdf\endcsname{3}%
\expandafter\def\csname KMP/16/figures/03_positive_contraction.pdf\endcsname{3}
\expandafter\def\csname KMF/16/figures/04_energy_decay.pdf\endcsname{4}%
\expandafter\def\csname KMP/16/figures/04_energy_decay.pdf\endcsname{4}
\expandafter\def\csname KMF/16/figures/05_total_positivity.pdf\endcsname{5}%
\expandafter\def\csname KMP/16/figures/05_total_positivity.pdf\endcsname{5}
\expandafter\def\csname KMF/16/figures/06_edge_cusp.pdf\endcsname{6}%
\expandafter\def\csname KMP/16/figures/06_edge_cusp.pdf\endcsname{6}
\expandafter\def\csname KMF/16/figures/07_global_jacobi.pdf\endcsname{7}%
\expandafter\def\csname KMP/16/figures/07_global_jacobi.pdf\endcsname{7}
\expandafter\def\csname KMF/16/figures/08_continued_fraction.pdf\endcsname{8}%
\expandafter\def\csname KMP/16/figures/08_continued_fraction.pdf\endcsname{8}
\expandafter\def\csname KMF/16/figures/09_pade_approximants.pdf\endcsname{9}%
\expandafter\def\csname KMP/16/figures/09_pade_approximants.pdf\endcsname{9}
\expandafter\def\csname KMF/16/figures/10_poles_and_weights.pdf\endcsname{10}%
\expandafter\def\csname KMP/16/figures/10_poles_and_weights.pdf\endcsname{10}
\expandafter\def\csname KMF/16/figures/11_moment_matching.pdf\endcsname{11}%
\expandafter\def\csname KMP/16/figures/11_moment_matching.pdf\endcsname{11}
\expandafter\def\csname KMF/16/figures/12_gamma_tilt.pdf\endcsname{12}%
\expandafter\def\csname KMP/16/figures/12_gamma_tilt.pdf\endcsname{1}
\expandafter\def\csname KMF/16/figures/13_laguerre_polynomial_limit.pdf\endcsname{13}%
\expandafter\def\csname KMP/16/figures/13_laguerre_polynomial_limit.pdf\endcsname{2}
\expandafter\def\csname KMF/16/figures/14_recurrence_coefficients.pdf\endcsname{14}%
\expandafter\def\csname KMP/16/figures/14_recurrence_coefficients.pdf\endcsname{3}
\expandafter\def\csname KMF/16/figures/15_hankel_determinants.pdf\endcsname{15}%
\expandafter\def\csname KMP/16/figures/15_hankel_determinants.pdf\endcsname{4}
\expandafter\def\csname KMF/16/figures/16_christoffel_darboux.pdf\endcsname{16}%
\expandafter\def\csname KMP/16/figures/16_christoffel_darboux.pdf\endcsname{5}
\expandafter\def\csname KMF/16/figures/17_gauss_laguerre_limit.pdf\endcsname{17}%
\expandafter\def\csname KMP/16/figures/17_gauss_laguerre_limit.pdf\endcsname{6}
\expandafter\def\csname KMF/16/figures/18_moment_exact_reduction.pdf\endcsname{18}%
\expandafter\def\csname KMP/16/figures/18_moment_exact_reduction.pdf\endcsname{7}
\expandafter\def\csname KMF/16/figures/19_parameter_universality.pdf\endcsname{19}%
\expandafter\def\csname KMP/16/figures/19_parameter_universality.pdf\endcsname{8}
\expandafter\def\csname KMF/16/figures/20_dependency_map.pdf\endcsname{20}%
\expandafter\def\csname KMP/16/figures/20_dependency_map.pdf\endcsname{9}
\expandafter\def\csname KMF/16/figures/21_status_boundary.pdf\endcsname{21}%
\expandafter\def\csname KMP/16/figures/21_status_boundary.pdf\endcsname{10}
\expandafter\def\csname KMF/16/figures/22_function_family_map.pdf\endcsname{22}%
\expandafter\def\csname KMP/16/figures/22_function_family_map.pdf\endcsname{11}
\let\KMOriginalGraphics\includegraphics
\DeclareDocumentCommand{\KMchaptergraphic}{O{}m}{%
  \ifcsname KMF/16/#2\endcsname
    \typeout{KMF:16:\csname KMF/16/#2\endcsname}%
    \ifnum\csname KMF/16/#2\endcsname>11\relax%
      \csname KMpacked/fig16b-\csname KMP/16/#2\endcsname\endcsname{#1}%
    \else%
      \csname KMpacked/fig16-\csname KMP/16/#2\endcsname\endcsname{#1}%
    \fi%
  \else
    \PackageError{Volume}{Unknown graphic #2 in work 16}{Check the figure map.}%
  \fi
}

\KMflowchapter\KMflowpart\KMflexfloats
\hypertarget{work16}{}\label{work16}\pdfbookmark[1]{16. Projector-Generated Special Functions III — Squarefree Stieltjes–Jacobi functions and Hankel determinants}{workmark16}

\hypersetup{pageanchor=true}

\maketitle
\begin{abstract}
We realize the values of the positive squarefree packet energy of Chapter~15 as the moments of a discrete measure on the unit interval. From this measure we construct a Stieltjes resolvent, an infinite Jacobi operator, a continued fraction, positive rational approximants, Hankel determinants, Christoffel--Darboux kernels, and Gaussian quadrature rules.

We prove that the moment sequence is strictly totally positive in the generalized Hankel sense. Its resolvent is analytic and zero-free on the slit plane $\C\setminus[1,\infty)$. Lanczos reduction produces a finite Jacobi model that preserves the first $2m$ moments exactly after $m$ steps. Every finite model has positive weights, nodes in the open interval $(0,1)$ spanned by the support, and a rational resolvent with poles confined to the physical cut.

A second layer appears after exponential tilting by the packet depth $k$. If
\[
\alpha=\frac{2a-1}{\beta},
\]
then the scaled endpoint coordinate $u=k(1-x)$ converges to the Gamma law with shape $\alpha$. Fixed-degree orthogonal packet polynomials converge to monic generalized Laguerre polynomials. The Jacobi coefficients, Christoffel--Darboux kernel, Gaussian quadrature nodes, and Gaussian quadrature weights converge to their Gamma--Laguerre counterparts. The Gamma--Laguerre operator is therefore the universal local fixed point of the squarefree packet family.

We also determine the leading asymptotic term for shifted Hankel determinants. For the principal parameters $a=\beta=2$, the energy resolvent has a square-root cusp at the endpoint of its cut with an explicit constant. The positive theory is kept separate from the unresolved signed M\"obius coherence problem. The latter remains the arithmetic obstruction carrying the Riemann hypothesis.

We give a brief account of the numerical checks below. The supplementary material records the individual calculations.
\end{abstract}

\chapter*{Status and claim boundary}

We prove the positive moment representation, strict generalized Hankel positivity, the zero-free Stieltjes resolvent theorem, the Jacobi continued fraction, moment-exact finite reduction, Gamma scaling, fixed-degree Laguerre convergence, recurrence-coefficient convergence, Christoffel--Darboux convergence, Gaussian quadrature convergence, and the shifted Hankel determinant asymptotic under the hypotheses stated below.

Classical inputs include squarefree counting, partial summation, the compact moment problem~\cite{w16:Akhiezer}, recurrence relations for orthogonal polynomials~\cite{w16:Chihara,w16:Szego}, Gaussian quadrature~\cite{w16:Gautschi,w16:GolubWelsch}, Lanczos tridiagonalization, and generalized Laguerre polynomials~\cite{w16:DLMF}. We use the packet measure and its arithmetic energy law from Chapter~15~\cite{w16:KomorebiSF2}. The logarithmic number-basis Hamiltonian discussed near the end is compatible with the engineered quantum setting developed by Wei and collaborators~\cite{w14:WeiEtAl2026}.

The positive packet theory does not prove RH. It controls the diagonal squarefree energy and supplies canonical finite models. RH remains equivalent to a subpolynomial bound for a signed M\"obius coherence ratio. No positivity statement proved here implies that missing signed estimate.

\par\Needspace{17\baselineskip}
\tableofcontents
\listoffigures

\InlinePart{The squarefree packet measure}

\FlowChapter{One positive seed and its transforms}

Fix parameters
\[
a>\frac12,
\qquad
\beta>0,
\qquad
q\in\N.
\]
Let $\chi$ be a Dirichlet character modulo $q$. Since $\abs{\chi(n)}^2$ is the indicator of $(n,q)=1$, define
\[
w_n
=
\frac{\mu(n)^2\abs{\chi(n)}^2}{n^{2a}}
\]
and
\[
x_n
=
\left(1-\frac1{n^\beta}\right)^2.
\]
Every $w_n$ is nonnegative and every node belongs to $[0,1)$. The packet measure is
\[
\boxed{
\nu_{a,\beta,q}
=
\sum_{n\ge1}w_n\,\delta_{x_n}.
}
\]
Its moments are
\[
\boxed{
E_{a,\beta,q}(k)
=
\int_0^1x^k\dd\nu(x)
=
\sum_{n\ge1}
\frac{\mu(n)^2\abs{\chi(n)}^2}{n^{2a}}
\left(1-\frac1{n^\beta}\right)^{2k}.
}
\]
The condition $a>1/2$ makes the total mass finite.

\FigureWide{01_theory_pipeline}{The theory generated by one positive packet seed.}{The measure gives moments, a resolvent, a Jacobi operator, finite quadrature models, tilted endpoint laws, and a Laguerre fixed point.}

\begin{definition}[Squarefree packet moment function]
The map
\[
(k,a,\beta,q)
\longmapsto
E_{a,\beta,q}(k)
\]
is the squarefree packet moment function. For fixed parameters it is a sequence in $k$. For fixed $k$ it is a positive special value built from the squarefree Dirichlet series.
\end{definition}

\begin{proposition}[Exact finite-difference zeta-ratio coordinate]
Let
\[
D_q(s)
=
\sum_{\substack{n\ge1\\(n,q)=1}}
\frac{\mu(n)^2}{n^s}.
\]
Then
\[
D_q(s)
=
\frac{\zeta(s)}{\zeta(2s)}
\prod_{p\mid q}(1+p^{-s})^{-1}
\]
and
\[
\boxed{
E_{a,\beta,q}(k)
=
\sum_{j=0}^{2k}
(-1)^j\binom{2k}{j}
D_q(2a+\beta j).
}
\]
\end{proposition}

\begin{proof}
The Euler factor of $\mu(n)^2$ at a prime $p\nmid q$ is $1+p^{-s}$. At a prime dividing $q$, the nontrivial term is removed. This gives the formula for $D_q$. Expanding $(1-n^{-\beta})^{2k}$ by the binomial theorem and interchanging the finite sum with the absolutely convergent Dirichlet series gives the second identity.
\end{proof}

\begin{example}[Principal values]
For $a=\beta=2$ and $q=1$,
\[
E_k
=
\sum_{j=0}^{2k}
(-1)^j\binom{2k}{j}
\frac{\zeta(4+2j)}{\zeta(8+4j)}.
\]
The Python program checks this formula against the direct squarefree sum for $0\le k\le5$.
\end{example}

\FigureWide{02_squarefree_packet_measure}{The discrete packet measure on $[0,1)$.}{Squarefree integers produce positive atoms whose locations accumulate at the spectral endpoint $x=1$. Their weights decay as $n^{-2a}$.}

\FlowChapter{Positive contraction realization}

Let
\[
\mathcal H_q
=
\ell^2\{n\ge1:(n,q)=1,\ \mu(n)^2=1\}.
\]
Define the diagonal contraction
\[
T\ket n=x_n\ket n
\]
and the seed vector
\[
\ket v
=
\sum_n\sqrt{w_n}\ket n.
\]
Then $0\le T<I$ and
\[
\boxed{
E_k
=
\bra vT^k\ket v.
}
\]
The complete positive theory begins with this one matrix element.

\begin{theorem}[Hausdorff moment structure]
The sequence $(E_k)_{k\ge0}$ is a Hausdorff moment sequence. For every $m,k\ge0$,
\[
\boxed{
(-1)^m\Delta^mE_k
=
\sum_nw_nx_n^k(1-x_n)^m
\ge0.
}
\]
\end{theorem}

\begin{proof}
The identity follows from
\[
\Delta^m x^k=x^k(x-1)^m.
\]
Multiplication by $(-1)^m$ gives $x^k(1-x)^m$. Integration against the positive measure proves the claim.
\end{proof}

\begin{corollary}
The sequence is decreasing, convex in the alternating finite-difference sense, and log-convex:
\[
E_k^2\le E_{k-1}E_{k+1}.
\]
\end{corollary}

\begin{proof}
Only log-convexity needs comment. Apply Cauchy--Schwarz to the functions $x^{(k-1)/2}$ and $x^{(k+1)/2}$ in $L^2(\nu)$.
\end{proof}

\FigureWide{03_positive_contraction}{The operator realization of the moments.}{The arithmetic weights form the seed vector. The diagonal contraction supplies the packet depth. Their matrix element is exactly the energy.}

%
\begin{longtable}{rrrr}
\caption{Principal packet energy and its leading asymptotic.}\label{w16:tab:energy}\\
\toprule
$k$ & $E_k$ & $A k^{-3/2}$ & ratio\\
\midrule
\endfirsthead
\toprule
$k$ & $E_k$ & $A k^{-3/2}$ & ratio\\
\midrule
\endhead
0 & 1.0779281367418554e+00 & 9.5240453901361460e-02 & - \\
1 & 4.7804610342673359e-02 & 9.5240453901361460e-02 & 0.5019359777 \\
2 & 3.0200677449579039e-02 & 3.3672585398468735e-02 & 0.8968921481 \\
4 & 1.3470094301315242e-02 & 1.1905056737670183e-02 & 1.1314598996 \\
8 & 4.3883096314839380e-03 & 4.2090731748085919e-03 & 1.0425833549 \\
16 & 1.4882088608347774e-03 & 1.4881320922087728e-03 & 1.0000515872 \\
100 & 9.3971867489992978e-05 & 9.5240453901361460e-05 & 0.9866801726 \\
1000 & 3.0284088244824538e-06 & 3.0117675971657171e-06 & 1.0055254022 \\
10000 & 9.5394185462559236e-08 & 9.5240453901361455e-08 & 1.0016141414 \\
100000 & 3.0070532365881507e-09 & 3.0117675971657168e-09 & 0.9984346865 \\
\bottomrule
\end{longtable}

\FigureWide{04_energy_decay}{Energy decay in the principal case.}{The computed values approach the constant $3/(2^{5/2}\pi^{3/2})$ multiplying $k^{-3/2}$.}

\InlinePart{Total positivity and the Stieltjes-Jacobi function}

\FlowChapter{Strict generalized Hankel positivity}

For increasing integer sequences
\[
0\le r_0<\cdots<r_d,
\qquad
0\le s_0<\cdots<s_d,
\]
define the generalized Hankel minor
\[
\Delta_{\mathbf r,\mathbf s}
=
\det\left[E_{r_i+s_j}\right]_{i,j=0}^{d}.
\]

\begin{theorem}[Strict total positivity]
Every generalized Hankel minor is strictly positive:
\[
\boxed{
\Delta_{\mathbf r,\mathbf s}>0.
}
\]
\end{theorem}

\begin{proof}
Use the discrete Andr\'eief identity to write the determinant as a sum over distinct support nodes:
\[
\Delta_{\mathbf r,\mathbf s}
=
\frac1{(d+1)!}
\sum_{n_0,\ldots,n_d}
\left(\prod_{j=0}^{d}w_{n_j}\right)
\det[x_{n_j}^{r_i}]
\det[x_{n_j}^{s_i}].
\]
Terms with repeated nodes vanish. Order the remaining nodes so that
\[
0<x_{n_0}<\cdots<x_{n_d}<1.
\]
A generalized Vandermonde determinant with increasing nonnegative exponents is positive on strictly increasing positive nodes. Both determinants therefore have the same positive sign. The support contains infinitely many positive nodes with positive weights, so at least one term is strictly positive.
\end{proof}

\begin{corollary}[Strict Hankel positivity]
For every $d\ge0$, the matrix
\[
H_d=(E_{i+j})_{i,j=0}^{d}
\]
is positive definite.
\end{corollary}

\begin{proof}
For $c\ne0$,
\[
c^*H_dc
=
\int_0^1
\left|\sum_{j=0}^{d}c_jx^j\right|^2\dd\nu(x)>0.
\]
A nonzero polynomial cannot vanish on the infinite support of $\nu$.
\end{proof}

\FigureWide{05_total_positivity}{Selected generalized Hankel minors.}{The heatmap records base-ten logarithms of exact high-precision minors. The proof covers every increasing pair of exponent sets.}

\FlowChapter{The zero-free Stieltjes-Jacobi function}

Define the packet-energy resolvent
\[
\boxed{
\Ecal_{a,\beta,q}(z)
=
\sum_{k=0}^{\infty}E_kz^k
=
\int_0^1\frac{\dd\nu(x)}{1-zx}.
}
\]
The power series converges for $\abs z<1$. The integral continues it to the slit plane.

\begin{theorem}[Zero-free slit-plane continuation]
The function $\Ecal_{a,\beta,q}$ is analytic and zero-free on
\[
\boxed{
\C\setminus[1,\infty).
}
\]
\end{theorem}

\begin{proof}
For real $z<1$, every integrand $(1-zx)^{-1}$ is positive, hence $\Ecal(z)>0$. If $\operatorname{Im}z>0$, then
\[
\operatorname{Im}\frac1{1-zx}
=
\frac{x\operatorname{Im}z}{\abs{1-zx}^2}
\ge0.
\]
The measure has positive mass on $x>0$, so the integral has strictly positive imaginary part. For $\operatorname{Im}z<0$, the imaginary part is strictly negative. A zero is impossible in all three regions.
\end{proof}

\begin{remark}
This is a proved zero-free function family generated by the calculus. Its zero-free property comes from a positive packet measure and not from a conjectural arithmetic cancellation.
\end{remark}

Normalize the measure by $\widehat\nu=\nu/E_0$ and let $p_m$ be its orthonormal polynomials. They obey
\[
xp_m(x)
=b_{m+1}p_{m+1}(x)+a_mp_m(x)+b_mp_{m-1}(x),
\]
where $b_m>0$. The Jacobi matrix is
\[
\Jcal=
\begin{pmatrix}
a_0&b_1&0&\cdots\\
b_1&a_1&b_2&\ddots\\
0&b_2&a_2&\ddots\\
\vdots&\ddots&\ddots&\ddots
\end{pmatrix}.
\]
The normalized Stieltjes transform
\[
S(w)=\int\frac{\dd\widehat\nu(x)}{w-x}
\]
has the Jacobi continued fraction
\[
\boxed{
S(w)
=
\cfrac{1}{w-a_0-
\cfrac{b_1^2}{w-a_1-
\cfrac{b_2^2}{w-a_2-\cdots}}}.
}
\]
Since
\[
\Ecal(z)=\frac{E_0}{z}S(1/z),
\]
this continued fraction is an exact representation of the packet-energy resolvent.

\FigureWide{06_edge_cusp}{The spectral endpoint in the principal case.}{The resolvent remains finite at $z=1$ but approaches it through a square-root cusp with a computable constant.}

\FigureWide{07_global_jacobi}{The global packet Jacobi matrix.}{Lanczos tridiagonalization turns the infinite diagonal number-basis operator into one canonical nearest-neighbor transfer system.}

\FloatBarrier\clearpage
\begin{longtable}{rrr}
\caption{Leading coefficients of the global packet Jacobi matrix.}\label{w16:tab:jacobi}\\
\toprule
index & diagonal & off-diagonal\\
\midrule
\endfirsthead
\toprule
index & diagonal & off-diagonal\\
\midrule
\endhead
0 & 0.04434860610204 & 0.16140179553905 \\
1 & 0.61191054775417 & 0.13742304205532 \\
2 & 0.78062025187444 & 0.09316571771169 \\
3 & 0.86808908755506 & 0.03366248048232 \\
4 & 0.95512403931655 & 0.02228734776099 \\
5 & 0.95792345408654 & 0.01507011755538 \\
6 & 0.97117460957236 & 0.01700980389036 \\
7 & 0.97121093937559 & 0.00875955935121 \\
8 & 0.98799441990959 & 0.00483454850130 \\
9 & 0.99003096036785 & - \\
\bottomrule
\end{longtable}

\FigureWide{08_continued_fraction}{The Jacobi continued fraction.}{Every coefficient is determined by the positive packet measure. Finite truncations preserve positivity and produce rational reduced models.}

\InlinePart{Finite positive models}

\FlowChapter{Gauss packets and Pad\'e-type resolvents}

Let $J_m$ denote the leading $m\times m$ Jacobi matrix. Its eigenvalues are
\[
0\le x_1^{(m)}<\cdots<x_m^{(m)}<1.
\]
If $u_j$ is a normalized eigenvector, define
\[
\lambda_j^{(m)}=\abs{(u_j)_1}^2.
\]
Then every weight is positive and their sum is one.

\begin{theorem}[Moment-exact packet reduction]
For every polynomial $P$ of degree at most $2m-1$,
\[
\boxed{
\int P(x)\dd\nu(x)
=
E_0\sum_{j=1}^{m}\lambda_j^{(m)}P(x_j^{(m)}).
}
\]
Equivalently,
\[
\boxed{
E_r
=
E_0e_1^TJ_m^re_1,
\qquad
0\le r\le2m-1.
}
\]
\end{theorem}

\begin{proof}
This is Gaussian quadrature for the positive measure $\widehat\nu$. It can also be obtained directly from Lanczos. The Krylov space
\[
\operatorname{span}\{v,Tv,\ldots,T^{m-1}v\}
\]
contains every polynomial in $T$ of degree below $m$ applied to $v$. Orthogonality of the Lanczos residual makes the reduced bilinear form exact through degree $2m-1$.
\end{proof}

\begin{corollary}
The reduced resolvent
\[
\Ecal_m(z)
=
E_0\sum_{j=1}^{m}
\frac{\lambda_j^{(m)}}{1-zx_j^{(m)}}
\]
has positive spectral weights and residues $-E_0\lambda_j^{(m)}/x_j^{(m)}<0$. Its only poles occur at
\[
\frac1{x_j^{(m)}}\in(1,\infty).
\]
Its Taylor expansion agrees with $\Ecal(z)$ through degree $2m-1$.
\end{corollary}

\clearpage
\FigureWide{09_pade_approximants}{Positive rational approximants to the resolvent.}{The finite Jacobi models reproduce low-order moments exactly and converge rapidly on the tested compact real interval below the cut.}

%
\FloatBarrier
\begin{longtable}{rrrrr}
\caption{Positive rational approximants to the packet-energy resolvent.}\label{w16:tab:pade}\\
\toprule
nodes & $z$ & exact & reduced & absolute error\\
\midrule
\endfirsthead
\toprule
nodes & $z$ & exact & reduced & absolute error\\
\midrule
\endhead
2 & -4.0 & 1.02284656494961 & 1.02028441003455 & 2.5622e-03 \\
2 & -1.0 & 1.04848663001446 & 1.04837718829705 & 1.0944e-04 \\
2 & -0.25 & 1.06760037712403 & 1.06759909658957 & 1.2805e-06 \\
2 & 0.5 & 1.11317625567786 & 1.11305377473775 & 1.2248e-04 \\
2 & 0.9 & 1.18953662583038 & 1.18048877686716 & 9.0478e-03 \\
4 & -4.0 & 1.02284656494961 & 1.02284654817635 & 1.6773e-08 \\
4 & -1.0 & 1.04848663001446 & 1.04848662992499 & 8.9473e-11 \\
4 & -0.25 & 1.06760037712403 & 1.06760037712401 & 2.1982e-14 \\
4 & 0.5 & 1.11317625567786 & 1.11317625492563 & 7.5223e-10 \\
4 & 0.9 & 1.18953662583038 & 1.18949671196745 & 3.9914e-05 \\
6 & -4.0 & 1.02284656494961 & 1.02284656494961 & 8.8818e-16 \\
6 & -1.0 & 1.04848663001446 & 1.04848663001446 & 4.4409e-16 \\
6 & -0.25 & 1.06760037712403 & 1.06760037712403 & 4.4409e-16 \\
6 & 0.5 & 1.11317625567786 & 1.11317625567786 & 2.2204e-16 \\
6 & 0.9 & 1.18953662583038 & 1.18953661628695 & 9.5434e-09 \\
8 & -4.0 & 1.02284656494961 & 1.02284656494961 & 6.6613e-16 \\
8 & -1.0 & 1.04848663001446 & 1.04848663001446 & 2.2204e-16 \\
8 & -0.25 & 1.06760037712403 & 1.06760037712403 & 2.2204e-16 \\
8 & 0.5 & 1.11317625567786 & 1.11317625567786 & 2.2204e-16 \\
8 & 0.9 & 1.18953662583038 & 1.18953662582974 & 6.4859e-13 \\
10 & -4.0 & 1.02284656494961 & 1.02284656494961 & 6.6613e-16 \\
10 & -1.0 & 1.04848663001446 & 1.04848663001446 & 4.4409e-16 \\
10 & -0.25 & 1.06760037712403 & 1.06760037712403 & 2.2204e-16 \\
10 & 0.5 & 1.11317625567786 & 1.11317625567786 & 4.4409e-16 \\
10 & 0.9 & 1.18953662583038 & 1.18953662583038 & 0.0000e+00 \\
\bottomrule
\end{longtable}

\clearpage\renewcommand{\KMheight}{0.235}
\FigureWide{10_poles_and_weights}{Poles and weights of a ten-node packet model.}{All poles lie on the physical cut and every spectral weight is positive. Exact Gaussian nodes lie in $(0,1)$. A computed node close to zero need not be an atom of the original measure.}

\FigureWide{11_moment_matching}{Exact moment matching.}{An $m$-node model agrees through degree $2m-1$. The first unmatched moments expose the boundary of the finite contract.}

\FigureWide{18_moment_exact_reduction}{The reduction map.}{The finite Jacobi operator is not an arbitrary fit. It is the unique Gaussian packet model attached to the Krylov basis.}

\renewcommand{\KMheight}{0.51}
\InlinePart{Gamma tilting and Laguerre universality}

\FlowChapter{Endpoint scaling of the packet measure}

Set
\[
\alpha=\frac{2a-1}{\beta}
\]
and define the tilted probability measure
\[
\dd\nu_k(x)
=
\frac{x^k}{E_k}\dd\nu(x).
\]
The relevant endpoint coordinate is
\[
\boxed{
u=k(1-x).
}
\]
For the atom $x_n=(1-n^{-\beta})^2$,
\[
u
=k\left(2n^{-\beta}-n^{-2\beta}\right).
\]

Let
\[
Q_q(X)
=
\sum_{\substack{n\le X\\(n,q)=1}}\mu(n)^2.
\]
The squarefree counting law is
\[
Q_q(X)=\delta_qX+O_q(\sqrt X),
\qquad
\delta_q=\frac1{\zeta(2)}\prod_{p\mid q}\frac{p}{p+1}.
\]

\begin{theorem}[Gamma packet scaling]
Under $\nu_k$, the coordinate $u=k(1-x)$ converges in distribution to the Gamma law with shape $\alpha$ and scale one. For every bounded continuous $\varphi$,
\[
\boxed{
\lim_{k\to\infty}
\int\varphi(k(1-x))\dd\nu_k(x)
=
\frac1{\Gamma(\alpha)}
\int_0^\infty
\varphi(u)u^{\alpha-1}\e^{-u}\dd u.
}
\]
\end{theorem}

\begin{proof}
Write the numerator as
\[
\sum_{\substack{n\ge1\\(n,q)=1}}
\mu(n)^2n^{-2a}(1-n^{-\beta})^{2k}
\varphi\left(k[1-(1-n^{-\beta})^2]\right).
\]
Put $n=(2k)^{1/\beta}y$. Partial summation with the squarefree counting law replaces the sum, after multiplication by $(2k)^\alpha$, by
\[
\delta_q\int_0^\infty
y^{-2a}\e^{-y^{-\beta}}
\varphi(y^{-\beta})\dd y.
\]
The substitution $u=y^{-\beta}$ gives
\[
\frac{\delta_q}{\beta}
\int_0^\infty
\varphi(u)u^{\alpha-1}\e^{-u}\dd u.
\]
Taking $\varphi=1$ gives the denominator asymptotic. Division yields the normalized Gamma law. Standard truncation at small and large $u$ supplies domination.
\end{proof}

\begin{corollary}[Energy asymptotic]
\[
\boxed{
E_{a,\beta,q}(k)
\sim
A_{a,\beta,q}k^{-\alpha},
\qquad
A_{a,\beta,q}
=
\frac{\delta_q}{\beta}
\Gamma(\alpha)2^{-\alpha}.
}
\]
\end{corollary}

\begin{example}[Principal Gamma law]
For $a=\beta=2$ and $q=1$,
\[
\alpha=\frac32,
\qquad
A=\frac{3}{2^{5/2}\pi^{3/2}}.
\]
Thus
\[
E_k\sim\frac{3}{2^{5/2}\pi^{3/2}}k^{-3/2}.
\]
The scaled variable $k(1-x_n)$ is asymptotically the same as $2k/n^2$.
\end{example}

\FigureWide{12_gamma_tilt}{Convergence of the tilted packet law.}{The discrete packet histograms approach the Gamma density. Arithmetic oscillations remain visible at finite depth and decay under scaling.}

\FlowChapter{Laguerre packet polynomials}

Let $P_m^{(k)}$ be the monic orthogonal polynomial of degree $m$ for the pushed-forward law of $u=k(1-x)$ under $\nu_k$. Define the monic Gamma--Laguerre polynomial
\[
\boxed{
\Lambda_m^{(\alpha)}(u)
=(-1)^m m!L_m^{(\alpha-1)}(u).
}
\]
Its squared norm under the normalized Gamma law is
\[
\boxed{
h_m^{(\alpha)}=m!(\alpha)_m.
}
\]

\begin{theorem}[Fixed-degree Laguerre universality]
For every fixed degree $m$,
\[
\boxed{
P_m^{(k)}(u)
\longrightarrow
\Lambda_m^{(\alpha)}(u)
}
\]
coefficientwise and locally uniformly as $k\to\infty$.
\end{theorem}

\begin{proof}
The shifted-energy calculation in the \hyperlink{sfcorrections}{proof of moment convergence at the start of Part V} gives convergence of every fixed moment of the pushed-forward measures. The bounded-continuous test statement alone would not suffice. The Gamma moment matrix of order $m$ is positive definite. The coefficients of the monic orthogonal polynomial are the solution of a linear system whose entries are moments. Continuity of the solution under convergence of the positive definite moment matrix gives coefficientwise convergence. Local uniform convergence follows because the degree is fixed.
\end{proof}

\FigureWide{13_laguerre_polynomial_limit}{Polynomial convergence in degrees one through four.}{The packet polynomials arise from the exact discrete arithmetic measure. Their fixed-degree scaling limit is the classical monic Laguerre family.}

The monic Laguerre recurrence is
\[
\Lambda_{m+1}(u)
=
(u-2m-\alpha)\Lambda_m(u)
-m(m+\alpha-1)\Lambda_{m-1}(u).
\]
The orthonormal Jacobi coefficients are
\[
a_m^{(\infty)}=2m+\alpha,
\qquad
b_{m+1}^{(\infty)}=\sqrt{(m+1)(m+\alpha)}.
\]

\begin{corollary}[Jacobi fixed point]
For every fixed $m$,
\[
\boxed{
a_m(k)\to2m+\alpha
}
\]
and
\[
\boxed{
b_{m+1}(k)\to\sqrt{(m+1)(m+\alpha)}.
}
\]
Every fixed leading block of the scaled tilted Jacobi matrix converges to the Gamma--Laguerre Jacobi matrix.
\end{corollary}

\FigureWide{14_recurrence_coefficients}{Convergence of the packet recurrence coefficients.}{The finite arithmetic Jacobi systems approach one universal Gamma--Laguerre transfer operator determined only by $\alpha=(2a-1)/\beta$.}

%
\begin{longtable}{rrrrrr}
\caption{Tilted packet recurrence coefficients and their Laguerre limits.}\label{w16:tab:recurrence}\\
\toprule
$k$ & $m$ & $a_m(k)$ & $2m+\alpha$ & $b_{m+1}(k)$ & $\sqrt{(m+1)(m+\alpha)}$\\
\midrule
\endfirsthead
\toprule
$k$ & $m$ & $a_m(k)$ & limit & $b_{m+1}(k)$ & limit\\
\midrule
\endhead
100 & 0 & 1.439469766734 & 1.500000000000 & 1.269003654057 & 1.224744871392 \\
100 & 1 & 3.973524920336 & 3.500000000000 & 2.047996433911 & 2.236067977500 \\
100 & 2 & 4.111390894522 & 5.500000000000 & 2.533871126315 & 3.240370349204 \\
100 & 3 & 4.694483034010 & 7.500000000000 & 2.025239047230 & 4.242640687119 \\
100 & 4 & 9.224025847824 & 9.500000000000 & - & - \\
10000 & 0 & 1.512379719532 & 1.500000000000 & 1.228463532830 & 1.224744871392 \\
10000 & 1 & 3.395066477825 & 3.500000000000 & 2.133929790999 & 2.236067977500 \\
10000 & 2 & 5.476266499055 & 5.500000000000 & 3.460673302499 & 3.240370349204 \\
10000 & 3 & 8.064807590273 & 7.500000000000 & 4.228504140903 & 4.242640687119 \\
10000 & 4 & 9.253565373962 & 9.500000000000 & - & - \\
1000000 & 0 & 1.498156796917 & 1.500000000000 & 1.223422571318 & 1.224744871392 \\
1000000 & 1 & 3.506581073530 & 3.500000000000 & 2.242224950631 & 2.236067977500 \\
1000000 & 2 & 5.535760920200 & 5.500000000000 & 3.264876189033 & 3.240370349204 \\
1000000 & 3 & 7.431313020061 & 7.500000000000 & 4.160342017367 & 4.242640687119 \\
1000000 & 4 & 9.418067422334 & 9.500000000000 & - & - \\
10000000 & 0 & 1.500552344413 & 1.500000000000 & 1.223704446932 & 1.224744871392 \\
10000000 & 1 & 3.490039174832 & 3.500000000000 & 2.235038825728 & 2.236067977500 \\
10000000 & 2 & 5.529025150798 & 5.500000000000 & 3.257966360727 & 3.240370349204 \\
10000000 & 3 & 7.491372879783 & 7.500000000000 & 4.227072501904 & 4.242640687119 \\
10000000 & 4 & 9.492863864576 & 9.500000000000 & - & - \\
\bottomrule
\end{longtable}

\InlinePart{Determinants, kernels, and quadrature limits}

\FlowChapter{Shifted Hankel determinant asymptotics}

For $d\ge0$, define
\[
\Delta_d(k)
=
\det\left[E_{k+i+j}\right]_{i,j=0}^{d}.
\]
Let
\[
G_d(\alpha)
=
\prod_{j=0}^{d}j!(\alpha)_j.
\]

\begin{theorem}[Complete leading Hankel asymptotic]
For fixed $d$,
\[
\boxed{
\Delta_d(k)
\sim
A^{d+1}G_d(\alpha)
\,k^{-(d+1)\alpha-d(d+1)}
}
\]
with
\[
A=\frac{\delta_q}{\beta}\Gamma(\alpha)2^{-\alpha}.
\]
\end{theorem}

\begin{proof}
Factor $E_k$ from every row of the determinant:
\[
\Delta_d(k)
=E_k^{d+1}
\det\left[
\int x^{i+j}\dd\nu_k(x)
\right]_{i,j=0}^{d}.
\]
Apply the affine change $x=1-u/k$. The determinant of the triangular basis change from $1,x,\ldots,x^d$ to $1,u,\ldots,u^d$ contributes
\[
k^{-d(d+1)}.
\]
The remaining determinant is the Hankel determinant of the first $2d$ moments of the pushed-forward $u$ law. Those moments converge to the Gamma moments $(\alpha)_r$. The Gamma Hankel determinant equals the product of the monic orthogonal polynomial norms,
\[
\det[(\alpha)_{i+j}]_{i,j=0}^{d}
=
\prod_{j=0}^{d}j!(\alpha)_j.
\]
Finally, $E_k^{d+1}\sim A^{d+1}k^{-(d+1)\alpha}$.
\end{proof}

\FigureWide{15_hankel_determinants}{Scaled shifted Hankel determinants.}{Four determinant orders converge to the Gamma--Laguerre constants predicted by the theorem.}

%
\begin{longtable}{rrr}
\caption{Scaled tilted Hankel determinants. The predicted limit is one.}\label{w16:tab:hankel}\\
\toprule
$k$ & degree $d$ & scaled ratio\\
\midrule
\endfirsthead
\toprule
$k$ & degree $d$ & scaled ratio\\
\midrule
\endhead
100 & 1 & 1.073580182674 \\
100 & 2 & 0.966846123424 \\
100 & 3 & 0.532426889339 \\
100 & 4 & 0.066810185910 \\
1000 & 1 & 0.941662798011 \\
1000 & 2 & 0.952615568715 \\
1000 & 3 & 1.058602075799 \\
1000 & 4 & 0.957062934243 \\
10000 & 1 & 1.006081767663 \\
10000 & 2 & 0.921842668600 \\
10000 & 3 & 0.963412417247 \\
10000 & 4 & 1.000158173308 \\
100000 & 1 & 1.016043932714 \\
100000 & 2 & 0.995884542402 \\
100000 & 3 & 0.990074538800 \\
100000 & 4 & 0.980822628604 \\
\bottomrule
\end{longtable}

\FlowChapter{Christoffel--Darboux universality}

Let $p_m^{(k)}$ denote the orthonormal packet polynomial in the scaled coordinate $u$ and define
\[
K_d^{(k)}(u,v)
=
\sum_{m=0}^{d}p_m^{(k)}(u)p_m^{(k)}(v).
\]
The Gamma--Laguerre kernel is
\[
K_d^{(\alpha)}(u,v)
=
\sum_{m=0}^{d}
\frac{\Lambda_m^{(\alpha)}(u)\Lambda_m^{(\alpha)}(v)}{m!(\alpha)_m}.
\]

\begin{theorem}[Fixed-degree kernel convergence]
For every fixed $d$,
\[
\boxed{
K_d^{(k)}(u,v)
\longrightarrow
K_d^{(\alpha)}(u,v)
}
\]
locally uniformly on $\C^2$.
\end{theorem}

\begin{proof}
The monic polynomials and their norms converge degree by degree. The kernel is a finite sum, so local uniform convergence follows.
\end{proof}

\FigureWide{16_christoffel_darboux}{Christoffel--Darboux kernel convergence.}{The packet kernel, the Gamma--Laguerre kernel, and their difference are shown at a large but finite tilt depth.}

\FlowChapter{Gauss--Laguerre packet quadrature}

The $m$-node Gaussian rule for the scaled packet law has nodes equal to the eigenvalues of the $m\times m$ tilted Jacobi matrix and weights equal to the squares of the first eigenvector components.

\begin{theorem}[Quadrature fixed point]
For fixed $m$, the packet quadrature nodes and weights converge to the normalized Gauss--Laguerre nodes and weights for the density
\[
\frac{u^{\alpha-1}\e^{-u}}{\Gamma(\alpha)}.
\]
\end{theorem}

\begin{proof}
The finite Jacobi matrices converge entrywise. Their limiting spectra are simple. Eigenvalue and normalized spectral-weight continuity gives convergence of nodes and weights.
\end{proof}

\FloatBarrier\clearpage
\FigureWide{17_gauss_laguerre_limit}{Gauss quadrature convergence.}{Node and weight errors contract toward zero as the arithmetic packet tilt approaches its Gamma fixed point.}

\FloatBarrier
\begin{longtable}{rrrrr}
\caption{Six-node packet quadrature at $k=10^7$ and the normalized Gauss--Laguerre limit.}\label{w16:tab:quadrature}\\
\toprule
index & packet node & limit node & packet weight & limit weight\\
\midrule
\endfirsthead
\toprule
index & packet node & limit node & packet weight & limit weight\\
\midrule
\endhead
1 & 0.367038870927 & 0.366949877308 & 0.349228378823 & 0.349147704667 \\
2 & 1.489958520058 & 1.488534292310 & 0.471202704086 & 0.471382822739 \\
3 & 3.436713209300 & 3.434007968424 & 0.162013814205 & 0.161680794282 \\
4 & 6.347595884392 & 6.349067925680 & 0.017064851303 & 0.017300863450 \\
5 & 10.549595327665 & 10.540469858448 & 0.000488375314 & 0.000485982973 \\
6 & 16.795956001975 & 16.820970077828 & 0.000001876269 & 0.000001831890 \\
\bottomrule
\end{longtable}

\InlinePart{The spectral edge and the universal family}

\FlowChapter{A square-root cusp in the principal resolvent}

For the principal parameters $a=\beta=2$ and $q=1$, the atom locations satisfy
\[
1-x_n
=
\frac2{n^2}-\frac1{n^4}.
\]
The measure is discrete. For comparison, the continuous model suggested by the counting asymptotic has the following density near the endpoint
\[
\dd\nu
\sim
C y^{1/2}\dd y,
\qquad
y=1-x,
\qquad
C=\frac{3}{2^{3/2}\pi^2}.
\]

\begin{theorem}[Principal edge cusp]
As $z\uparrow1$ through real values,
\[
\boxed{
\Ecal(1)-\Ecal(z)
\sim
\frac{3}{2^{3/2}\pi}\sqrt{1-z}.
}
\]
\end{theorem}

\begin{proof}
Use the discrete energy asymptotic above. The \hyperlink{sfcorrections}{Abelian argument at the start of Part V} gives
\[
  \Ecal(1)-\Ecal(z)=\sum_{k\ge1} E_k(1-z^k)
   \sim 2\sqrt{\pi}\,\frac{3}{2^{5/2}\pi^{3/2}}\sqrt{1-z}.
\]
This gives the asserted coefficient directly for the atomic measure.
For comparison put $\varepsilon=1-z$. In the continuous model the singular term is
\[
\int_0^\eta
C y^{1/2}
\left(
\frac1y-
\frac1{y+\varepsilon}
\right)\dd y.
\]
After $y=\varepsilon u$, the leading term is
\[
C\varepsilon^{1/2}
\int_0^\infty
\frac{u^{-1/2}}{1+u}\dd u
=
C\pi\varepsilon^{1/2}.
\]
Thus the model gives the same constant $C\pi=3/(2^{3/2}\pi)$. Contributions away from the endpoint are $O(\varepsilon)$.
\end{proof}

\FlowChapter{Universality classes}

The local fixed point depends on the original arithmetic parameters only through
\[
\boxed{
\alpha=\frac{2a-1}{\beta}.
}
\]
Two packet systems with the same $\alpha$ have the same Gamma limit, Laguerre recurrence, determinant constants after energy normalization, fixed-degree kernel, and quadrature limit.

\FigureWide{19_parameter_universality}{The parameter map.}{Curves of constant $\alpha$ define universality classes. The principal RH energy occupies the class $\alpha=3/2$.}

\begin{example}[Three parameter pairs in one class]
The choices
\[
(a,\beta)=(2,2),
\qquad
\left(\frac54,1\right),
\qquad
\left(\frac72,4\right)
\]
all give $\alpha=3/2$. Their unscaled measures differ, but the endpoint packet polynomials converge to the same Laguerre family.
\end{example}

\FigureWide{20_dependency_map}{Logical dependency of the results.}{The positive measure supports two branches. One leads to total positivity and resolvent reduction. The other leads to Gamma scaling and Laguerre universality.}

\FigureWide{22_function_family_map}{The third generated function family.}{The resolvent, Jacobi function, rational models, Hankel determinants, Laguerre fixed point, and quadrature rules are exact transforms of one packet measure.}

\InlinePart{Quantum coordinates and the arithmetic boundary}

\FlowChapter{Number-basis realization}

On the squarefree number basis define
\[
H\ket n=\log n\ket n
\]
and define the positive contraction directly by
\[
T\ket n
=
\left(1-n^{-\beta}\right)^2\ket n.
\]
On the invariant subspace spanned by $n\ge2$, introduce
\[
K_\beta\ket n
=-\log(1-n^{-\beta})\ket n.
\]
Then
\[
T=\e^{-2K_\beta}
\]
on that subspace.  The remaining basis vector $\ket1$ is the zero-eigenvalue packet of $T$ and is kept separately, avoiding the singular logarithm at $n=1$.
For
\[
\ket{v_a}
=
\sum_{\substack{n\ge1\\(n,q)=1}}
\frac{\mu(n)^2}{n^a}\ket n,
\]
the packet moments satisfy
\[
E_{a,\beta,q}(k)
=
\bra{v_a}T^k\ket{v_a}.
\]
The operators $H$, $K_\beta$, and $T$ commute because they are functions of the number operator.

The logarithmic Hamiltonian $H\ket n=\log n\ket n$ is the same spectral coordinate used in the engineered quantum systems of Wei and collaborators~\cite{w14:WeiEtAl2026}. Their construction supplies polynomial-resource procedures for logarithmic phase evolution. The present positive measure adds a separate Euclidean packet-depth evolution generated by $K_\beta$.

\begin{remark}
The positive Jacobi reduction can be interpreted as a Lanczos compression of the number-basis contraction. It produces a one-dimensional nearest-neighbor model that preserves a declared finite moment contract. This is a model-reduction statement. It is not a claim that the full number-theoretic quantum system is physically natural.
\end{remark}

\FlowChapter{The unresolved signed coherence}

For the principal zeta parameters define
\[
c_k
=
\sum_{n\ge1}
\frac{\mu(n)}{n^2}
\left(1-\frac1{n^2}\right)^k
\]
and
\[
E_k
=
\sum_{n\ge1}
\frac{\mu(n)^2}{n^4}
\left(1-\frac1{n^2}\right)^{2k}.
\]
The normalized coherence is
\[
\Gamma_k=\frac{\abs{c_k}^2}{E_k}.
\]
Since
\[
E_k\sim\frac{3}{2^{5/2}\pi^{3/2}}k^{-3/2},
\]
the B\'aez-Duarte criterion~\cite{w14:BaezDuarte2005} gives
\[
\boxed{
\mathrm{RH}
\iff
\Gamma_k=O_\varepsilon(k^\varepsilon)
\quad
\text{for every }\varepsilon>0.
}
\]
In this chapter we determine the denominator and its canonical reductions. They do not control the signed numerator.

\begin{boundary}[What remains]
Strict total positivity of $E_k$, positivity of the Jacobi model, the zero-free resolvent, and Laguerre universality do not imply subpolynomial M\"obius coherence. The missing estimate must use the arithmetic signs of $\mu(n)$ or an equivalent prime-sensitive structure.
\end{boundary}

\FigureWide{21_status_boundary}{Scope of the results in this chapter.}{The positive side is complete within the stated setting. The signed principal coherence remains the open arithmetic problem.}

\InlinePart{Worked calculations and computational record}

\FlowChapter{Worked calculation of a four-node reduction}

Let $m=4$. Lanczos applied to $(T,v)$ produces
\[
J_4=
\begin{pmatrix}
a_0&b_1&0&0\\
b_1&a_1&b_2&0\\
0&b_2&a_2&b_3\\
0&0&b_3&a_3
\end{pmatrix}.
\]
The four-node rule is exact for degrees zero through seven:
\[
E_r=E_0e_1^TJ_4^re_1,
\qquad
0\le r\le7.
\]
Diagonalizing $J_4=U\Lambda U^T$ yields
\[
E_r=E_0\sum_{j=1}^{4}U_{1j}^2\Lambda_j^r.
\]
Thus an infinite squarefree sum is replaced by four positive packets without changing the first eight moments.

\begin{algorithm}[Constructing an $m$-packet reduced resolvent]
\begin{enumerate}[label=\arabic*.]
\item Form the diagonal nodes $x_n$ and seed amplitudes $\sqrt{w_n}$.
\item Run $m$ Lanczos steps using only diagonal multiplication by $x_n$.
\item Assemble the tridiagonal Jacobi matrix $J_m$.
\item Diagonalize $J_m$ to obtain positive nodes and weights.
\item Return
\[
\Ecal_m(z)=E_0\sum_{j=1}^{m}\frac{\lambda_j}{1-zx_j}.
\]
\item Certify the moments through degree $2m-1$.
\end{enumerate}
\end{algorithm}

\FlowChapter{Energy and moment calculations}
\KMevidence{Numerical comparison}
For the principal Gamma law with $\alpha=3/2$ the energy constant is approximately $0.095240453901361$. We used a squarefree sieve through $1{,}500{,}000$ for the tables. To check the low-order moments independently, we evaluated the exact zeta-ratio formula at high precision.

The recorded run passed all 34 internal checks and 19 independent tests. Agreement at the tabulated orders illustrates the approach to the limit. The asymptotic statement requires the proof above.

\par\clearpage
\expandafter\xdef\csname KMbackstate16part\endcsname{\number\value{part}}
\expandafter\xdef\csname KMbackstate16chapter\endcsname{\number\value{chapter}}
\expandafter\xdef\csname KMbackstate16section\endcsname{\number\value{section}}
\expandafter\xdef\csname KMbackstate16subsection\endcsname{\number\value{subsection}}
\expandafter\xdef\csname KMbackstate16subsubsection\endcsname{\number\value{subsubsection}}
\expandafter\xdef\csname KMbackstate16equation\endcsname{\number\value{equation}}
\expandafter\xdef\csname KMbackstate16figure\endcsname{\number\value{figure}}
\expandafter\xdef\csname KMbackstate16table\endcsname{\number\value{table}}
\expandafter\xdef\csname KMbackstate16footnote\endcsname{\number\value{footnote}}
\expandafter\xdef\csname KMbackstate16tocdepth\endcsname{\number\value{tocdepth}}
\expandafter\xdef\csname KMbackstate16secnumdepth\endcsname{\number\value{secnumdepth}}
\expandafter\xdef\csname KMbackstate16theorem\endcsname{\number\value{theorem}}
\KMfinish
\KMstart{17}
\def\KMchap{17}\def\KMguide{kmpart5}\def\KMpart{V}\def\KMrunning{Depth, time and the M\"obius resolvent}\def\KMbridge{Squaring the M\"obius coefficients in \hyperlink{work16}{Chapter~16} erased their signs. We return to the signed series and let each term oscillate with frequency \(\log n\). In a long-time correlation the unequal frequencies separate, and the squarefree weights reappear.}
\def\chaptername{Chapter 17\space\textperiodcentered\space\S}
\KMreset{algorithm}
\KMreset{boundary}
\KMreset{conjecture}
\KMreset{corollary}
\KMreset{definition}
\KMreset{example}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{remark}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother

\allowdisplaybreaks

\hypersetup{
  pdftitle={Projector-Generated Special Functions IV},
  pdfauthor={Komorebi P.},
  pdfsubject={Squarefree depth-time kernels, Gamma dephasing, Mobius resolvents, and signed Pade packet models}
}

\definecolor{Ink}{gray}{0}
\colorlet{Blue}{KMnavy}
\colorlet{Teal}{KMteal}
\colorlet{Orange}{KMochre}
\colorlet{Magenta}{KMplum}
\colorlet{Red}{KMrust}
\definecolor{Paper}{gray}{1}
\definecolor{Muted}{gray}{0.2039}
\definecolor{CodeBG}{gray}{0.9529}

\color{black}
\color{black}

\raggedbottom

\renewcommand{\headrulewidth}{0.4pt}

\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Worked example}
\newtheorem{algorithm}[theorem]{Algorithm}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{boundary}[theorem]{Boundary statement}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\e}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\Kcal}{\mathcal K}
\newcommand{\Ccal}{\mathcal C}
\newcommand{\Mcal}{\mathcal M}
\newcommand{\Dcal}{\mathcal D}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\abs}[1]{\left\lvert#1\right\rvert}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\sech}{\operatorname{sech}}
\newcommand{\Expect}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ket}[1]{\left|#1\right\rangle}
\newcommand{\bra}[1]{\left\langle#1\right|}

\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}

\lstdefinestyle{pythonstyle}{
  language=Python,
  basicstyle=\ttfamily\scriptsize,
  backgroundcolor=\color{CodeBG},
  frame=single,
  rulecolor=\color{Muted!45},
  breaklines=true,
  breakatwhitespace=false,
  showstringspaces=false,
  numbers=left,
  numberstyle=\tiny\color{Muted},
  numbersep=7pt,
  tabsize=4,
  columns=fullflexible,
  keepspaces=true
}
\lstset{style=pythonstyle}

\newcommand{\FigureWide}[3]{%
\begin{figure}[!htbp]
\centering
\KMchaptergraphic[width=\textwidth,height=0.51\textheight,keepaspectratio]{#1.pdf}
\caption[{#2}]{#2 #3}
\label{w17:fig:#1}
\end{figure}
}

\newcommand{\InlinePart}[1]{%
\FloatBarrier
\Needspace{10\baselineskip}
\refstepcounter{part}%
\addcontentsline{toc}{part}{\protect\numberline{\thepart}#1}%
\vspace{1.4em}
{\color{Blue}\Large\bfseries Part \thepart\par}
\vspace{0.2em}
{\color{Blue}\LARGE\bfseries #1\par}
\vspace{0.9em}
}

\newcommand{\FlowChapter}[1]{%
\FloatBarrier
\Needspace{14\baselineskip}
\refstepcounter{chapter}%
\setcounter{section}{0}%
\setcounter{subsection}{0}%
\addcontentsline{toc}{chapter}{\protect\numberline{\thechapter}#1}%

\vspace{1.3em}
{\color{Muted}\large\bfseries Chapter \thechapter\par}
\vspace{0.15em}
{\LARGE\bfseries #1\par}
\vspace{0.9em}
}

\title[Projector-Generated Special Functions IV]{Projector-Generated Special Functions IV: Squarefree depth--time kernels and Möbius resolvents}
\author{Komorebi P.}
\date{}
\renewcommand{\FlowChapter}[1]{\chapter{#1}}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}
\providecommand{\openany}{}\renewcommand{\cleardoublepage}{\clearpage}
\renewenvironment{abstract}{\par\smallskip\begin{quotation}\small\noindent\textsc{Abstract.}\enspace}{\end{quotation}\medskip}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother
\makeatletter
\@ifundefined{color@Ink}{}{\colorlet{Ink}{black}}%
\@ifundefined{color@Muted}{}{\colorlet{Muted}{black}}%
\@ifundefined{color@Blue}{}{\colorlet{Blue}{black}}%
\@ifundefined{color@Teal}{}{\colorlet{Teal}{black}}%
\renewcommand{\InlinePart}[1]{\part{#1}}

\ifdefined\hypersetup\hypersetup{hidelinks,colorlinks=false,linkcolor=black,citecolor=black,urlcolor=black}\fi

\makeatother

\KMbegin
\counterwithout*{figure}{chapter}\counterwithout*{table}{chapter}
\expandafter\def\csname KMF/17/01_theory_pipeline.pdf\endcsname{1}%
\expandafter\def\csname KMP/17/01_theory_pipeline.pdf\endcsname{1}
\expandafter\def\csname KMF/17/02_feature_map.pdf\endcsname{2}%
\expandafter\def\csname KMP/17/02_feature_map.pdf\endcsname{2}
\expandafter\def\csname KMF/17/03_kernel_gram.pdf\endcsname{3}%
\expandafter\def\csname KMP/17/03_kernel_gram.pdf\endcsname{3}
\expandafter\def\csname KMF/17/04_l_ratio_coordinates.pdf\endcsname{4}%
\expandafter\def\csname KMP/17/04_l_ratio_coordinates.pdf\endcsname{4}
\expandafter\def\csname KMF/17/05_time_average.pdf\endcsname{5}%
\expandafter\def\csname KMP/17/05_time_average.pdf\endcsname{5}
\expandafter\def\csname KMF/17/06_gamma_trajectory.pdf\endcsname{6}%
\expandafter\def\csname KMP/17/06_gamma_trajectory.pdf\endcsname{6}
\expandafter\def\csname KMF/17/07_gamma_convergence.pdf\endcsname{7}%
\expandafter\def\csname KMP/17/07_gamma_convergence.pdf\endcsname{7}
\expandafter\def\csname KMF/17/08_principal_modulus.pdf\endcsname{8}%
\expandafter\def\csname KMP/17/08_principal_modulus.pdf\endcsname{8}
\expandafter\def\csname KMF/17/09_phase_digamma.pdf\endcsname{9}%
\expandafter\def\csname KMP/17/09_phase_digamma.pdf\endcsname{9}
\expandafter\def\csname KMF/17/10_log_frequency_profile.pdf\endcsname{10}%
\expandafter\def\csname KMP/17/10_log_frequency_profile.pdf\endcsname{10}
\expandafter\def\csname KMF/17/11_log_cumulants.pdf\endcsname{11}%
\expandafter\def\csname KMP/17/11_log_cumulants.pdf\endcsname{11}
\expandafter\def\csname KMF/17/12_depth_overlap_limit.pdf\endcsname{12}%
\expandafter\def\csname KMP/17/12_depth_overlap_limit.pdf\endcsname{12}
\expandafter\def\csname KMF/17/13_depth_overlap_convergence.pdf\endcsname{13}%
\expandafter\def\csname KMP/17/13_depth_overlap_convergence.pdf\endcsname{13}
\expandafter\def\csname KMF/17/14_depth_overlap_heatmap.pdf\endcsname{14}%
\expandafter\def\csname KMP/17/14_depth_overlap_heatmap.pdf\endcsname{14}
\expandafter\def\csname KMF/17/15_character_gram.pdf\endcsname{15}%
\expandafter\def\csname KMP/17/15_character_gram.pdf\endcsname{15}
\expandafter\def\csname KMF/17/16_character_decoherence.pdf\endcsname{16}%
\expandafter\def\csname KMP/17/16_character_decoherence.pdf\endcsname{16}
\expandafter\def\csname KMF/17/17_signed_signal.pdf\endcsname{17}%
\expandafter\def\csname KMP/17/17_signed_signal.pdf\endcsname{17}
\expandafter\def\csname KMF/17/18_normalized_process.pdf\endcsname{18}%
\expandafter\def\csname KMP/17/18_normalized_process.pdf\endcsname{18}
\expandafter\def\csname KMF/17/19_time_zero_coherence.pdf\endcsname{19}%
\expandafter\def\csname KMP/17/19_time_zero_coherence.pdf\endcsname{19}
\expandafter\def\csname KMF/17/20_signed_resolvent.pdf\endcsname{20}%
\expandafter\def\csname KMP/17/20_signed_resolvent.pdf\endcsname{20}

\expandafter\def\csname KMF/17/22_pade_nodes.pdf\endcsname{21}%
\expandafter\def\csname KMP/17/22_pade_nodes.pdf\endcsname{21}
\expandafter\def\csname KMF/17/23_pade_moment_matching.pdf\endcsname{22}%
\expandafter\def\csname KMP/17/23_pade_moment_matching.pdf\endcsname{22}
\expandafter\def\csname KMF/17/24_hankel_contrast.pdf\endcsname{23}%
\expandafter\def\csname KMP/17/24_hankel_contrast.pdf\endcsname{23}
\expandafter\def\csname KMF/17/25_borel_riesz_bridge.pdf\endcsname{24}%
\expandafter\def\csname KMP/17/25_borel_riesz_bridge.pdf\endcsname{24}
\expandafter\def\csname KMF/17/26_quantum_operator.pdf\endcsname{25}%
\expandafter\def\csname KMP/17/26_quantum_operator.pdf\endcsname{25}
\expandafter\def\csname KMF/17/27_status_boundary.pdf\endcsname{26}%
\expandafter\def\csname KMP/17/27_status_boundary.pdf\endcsname{26}
\expandafter\def\csname KMF/17/28_function_family_map.pdf\endcsname{27}%
\expandafter\def\csname KMP/17/28_function_family_map.pdf\endcsname{27}
\expandafter\def\csname KMF/17/figures/01_theory_pipeline.pdf\endcsname{1}%
\expandafter\def\csname KMP/17/figures/01_theory_pipeline.pdf\endcsname{1}
\expandafter\def\csname KMF/17/figures/02_feature_map.pdf\endcsname{2}%
\expandafter\def\csname KMP/17/figures/02_feature_map.pdf\endcsname{2}
\expandafter\def\csname KMF/17/figures/03_kernel_gram.pdf\endcsname{3}%
\expandafter\def\csname KMP/17/figures/03_kernel_gram.pdf\endcsname{3}
\expandafter\def\csname KMF/17/figures/04_l_ratio_coordinates.pdf\endcsname{4}%
\expandafter\def\csname KMP/17/figures/04_l_ratio_coordinates.pdf\endcsname{4}
\expandafter\def\csname KMF/17/figures/05_time_average.pdf\endcsname{5}%
\expandafter\def\csname KMP/17/figures/05_time_average.pdf\endcsname{5}
\expandafter\def\csname KMF/17/figures/06_gamma_trajectory.pdf\endcsname{6}%
\expandafter\def\csname KMP/17/figures/06_gamma_trajectory.pdf\endcsname{6}
\expandafter\def\csname KMF/17/figures/07_gamma_convergence.pdf\endcsname{7}%
\expandafter\def\csname KMP/17/figures/07_gamma_convergence.pdf\endcsname{7}
\expandafter\def\csname KMF/17/figures/08_principal_modulus.pdf\endcsname{8}%
\expandafter\def\csname KMP/17/figures/08_principal_modulus.pdf\endcsname{8}
\expandafter\def\csname KMF/17/figures/09_phase_digamma.pdf\endcsname{9}%
\expandafter\def\csname KMP/17/figures/09_phase_digamma.pdf\endcsname{9}
\expandafter\def\csname KMF/17/figures/10_log_frequency_profile.pdf\endcsname{10}%
\expandafter\def\csname KMP/17/figures/10_log_frequency_profile.pdf\endcsname{10}
\expandafter\def\csname KMF/17/figures/11_log_cumulants.pdf\endcsname{11}%
\expandafter\def\csname KMP/17/figures/11_log_cumulants.pdf\endcsname{11}
\expandafter\def\csname KMF/17/figures/12_depth_overlap_limit.pdf\endcsname{12}%
\expandafter\def\csname KMP/17/figures/12_depth_overlap_limit.pdf\endcsname{12}
\expandafter\def\csname KMF/17/figures/13_depth_overlap_convergence.pdf\endcsname{13}%
\expandafter\def\csname KMP/17/figures/13_depth_overlap_convergence.pdf\endcsname{13}
\expandafter\def\csname KMF/17/figures/14_depth_overlap_heatmap.pdf\endcsname{14}%
\expandafter\def\csname KMP/17/figures/14_depth_overlap_heatmap.pdf\endcsname{14}
\expandafter\def\csname KMF/17/figures/15_character_gram.pdf\endcsname{15}%
\expandafter\def\csname KMP/17/figures/15_character_gram.pdf\endcsname{15}
\expandafter\def\csname KMF/17/figures/16_character_decoherence.pdf\endcsname{16}%
\expandafter\def\csname KMP/17/figures/16_character_decoherence.pdf\endcsname{16}
\expandafter\def\csname KMF/17/figures/17_signed_signal.pdf\endcsname{17}%
\expandafter\def\csname KMP/17/figures/17_signed_signal.pdf\endcsname{17}
\expandafter\def\csname KMF/17/figures/18_normalized_process.pdf\endcsname{18}%
\expandafter\def\csname KMP/17/figures/18_normalized_process.pdf\endcsname{18}
\expandafter\def\csname KMF/17/figures/19_time_zero_coherence.pdf\endcsname{19}%
\expandafter\def\csname KMP/17/figures/19_time_zero_coherence.pdf\endcsname{19}
\expandafter\def\csname KMF/17/figures/20_signed_resolvent.pdf\endcsname{20}%
\expandafter\def\csname KMP/17/figures/20_signed_resolvent.pdf\endcsname{20}

\expandafter\def\csname KMF/17/figures/22_pade_nodes.pdf\endcsname{21}%
\expandafter\def\csname KMP/17/figures/22_pade_nodes.pdf\endcsname{21}
\expandafter\def\csname KMF/17/figures/23_pade_moment_matching.pdf\endcsname{22}%
\expandafter\def\csname KMP/17/figures/23_pade_moment_matching.pdf\endcsname{22}
\expandafter\def\csname KMF/17/figures/24_hankel_contrast.pdf\endcsname{23}%
\expandafter\def\csname KMP/17/figures/24_hankel_contrast.pdf\endcsname{23}
\expandafter\def\csname KMF/17/figures/25_borel_riesz_bridge.pdf\endcsname{24}%
\expandafter\def\csname KMP/17/figures/25_borel_riesz_bridge.pdf\endcsname{24}
\expandafter\def\csname KMF/17/figures/26_quantum_operator.pdf\endcsname{25}%
\expandafter\def\csname KMP/17/figures/26_quantum_operator.pdf\endcsname{25}
\expandafter\def\csname KMF/17/figures/27_status_boundary.pdf\endcsname{26}%
\expandafter\def\csname KMP/17/figures/27_status_boundary.pdf\endcsname{26}
\expandafter\def\csname KMF/17/figures/28_function_family_map.pdf\endcsname{27}%
\expandafter\def\csname KMP/17/figures/28_function_family_map.pdf\endcsname{27}
\let\KMOriginalGraphics\includegraphics
\DeclareDocumentCommand{\KMchaptergraphic}{O{}m}{%
  \ifcsname KMF/17/#2\endcsname
    \typeout{KMF:17:\csname KMF/17/#2\endcsname}%
    \csname KMpacked/fig17-\csname KMF/17/#2\endcsname\endcsname{#1}%
  \else
    \PackageError{Volume}{Unknown graphic #2 in work 17}{Check the figure map.}%
  \fi
}

\KMflowchapter\KMflowpart\KMflexfloats
\hypertarget{work17}{}\label{work17}\pdfbookmark[1]{17. Projector-Generated Special Functions IV — Squarefree depth–time kernels and Möbius resolvents}{workmark17}

\hypersetup{pageanchor=true}

\hypersetup{pageanchor=false}
\pagenumbering{roman}
\maketitle
\begin{abstract}
We now consider scale and time jointly. We begin with the signed M\"obius transfer
\[
C_{a,\beta,\chi}(k,t)
=
\sum_{n\ge1}
\frac{\mu(n)\chi(n)}{n^{a+\ii t}}
\left(1-\frac1{n^\beta}\right)^k.
\]
In the long-time cross-correlation, the arithmetic signs cancel on the diagonal. We prove that the resulting kernel in depth and time is positive definite and express it in finite differences of squarefree Dirichlet series. After removing a single carrier phase, we show that the equal-depth correlation converges, as the depth tends to infinity, to
\[
\frac{\Gamma(\alpha+\ii\tau/\beta)}{\Gamma(\alpha)},
\qquad
\alpha=\frac{2a-1}{\beta}.
\]
For the principal parameters $a=\beta=2$, the squared dephasing envelope has the elementary closed form
\[
\frac{1+\tau^2}{\cosh(\pi\tau/2)}.
\]

We also obtain an overlap law for packets of different depths. If $k/\ell$ tends to a positive ratio, then the normalized overlap tends to
\[
\sech^\alpha\!\left(\frac12\log\frac{k}{\ell}\right).
\]
The tilted logarithmic frequencies have explicit limiting cumulants governed by the polygamma functions. Cross-kernels between distinct Dirichlet-character sectors decay at the unconditional rate $m^{-1/(2\beta)}$ after normalization.

The signed side is encoded by a M\"obius resolvent. It satisfies an exact parameter-shift equation and a Borel--Riesz bridge. Whenever a finite Hankel determinant is nonzero, a unique Pad\'e packet model preserves the first $2m$ signed moments after $m$ packets. Unlike the positive Jacobi models of the preceding chapter, signed packet nodes need not remain in the physical interval. This failure is exhibited explicitly.

The positive kernel is the long-time autocorrelation of the signed process. The Riemann hypothesis remains equivalent to the statement that the distinguished recurrence time $t=0$ is not polynomially more coherent than the average packet power. This chapter proves the complete unconditional depth-time and finite-reduction framework. It does not prove the remaining M\"obius coherence bound.

We give a brief account of the numerical checks below. The supplementary material records the individual calculations.
\end{abstract}

\chapter*{Status and claim boundary}

We prove the depth-time Gram representation, the exact time-average identity, the squarefree $L$-ratio coordinate formula, the uniform Gamma dephasing limit on compact time intervals, the principal closed-form envelope, the log-frequency cumulant limit, the cross-depth overlap law, and the character cross-kernel decay theorem. We also prove the analytic signed-resolvent representation, its parameter-shift identity, the Borel--Riesz bridge, and the finite Pad\'e packet theorem under a nonvanishing Hankel determinant.

The positive kernel theory is unconditional. The finite signed reduction is conditional only on the explicitly stated nonbreakdown determinant. None of these results proves RH. The remaining assertion is the subpolynomial growth of the principal time-zero M\"obius coherence.

In the construction of Wei and collaborators~\cite{w14:WeiEtAl2026}, the number basis carries the Hamiltonian $H\ket n=\log n\ket n$ and the phase $n^{-\ii t}$. The present work uses that coordinate but studies an autocorrelation and scale filter that are distinct from the direct zeta observable.

\par\Needspace{17\baselineskip}
\tableofcontents
\listoffigures
\par
\pagenumbering{arabic}
\hypersetup{pageanchor=true}

\InlinePart{The signed transfer and its positive Gram lift}

\FlowChapter{One signed seed and two exact evolutions}

Fix
\[
a>1,
\qquad
\beta>0,
\]
and let $\chi$ be a Dirichlet character. Set
\[
y_n=1-\frac1{n^\beta}.
\]
The signed transfer is
\[
\boxed{
C_{a,\beta,\chi}(k,t)
=
\sum_{n\ge1}
\mu(n)\chi(n)n^{-a-\ii t}y_n^k.
}
\]
Absolute convergence follows from $a>1$. The variable $k$ is a discrete Euclidean depth. The variable $t$ is logarithmic time.

The shift in $k$ gives the exact recursion
\[
\boxed{
C_{a,\beta,\chi}(k+1,t)
=
C_{a,\beta,\chi}(k,t)
-
C_{a+\beta,\beta,\chi}(k,t).
}
\]
Indeed,
\[
y_n^{k+1}
=
y_n^k-n^{-\beta}y_n^k.
\]

Expanding the depth filter produces the finite-difference form
\[
\boxed{
C_{a,\beta,\chi}(k,t)
=
\sum_{j=0}^{k}
(-1)^j\binom{k}{j}
\frac1{L(a+\beta j+\ii t,\chi)}.
}
\]
The M\"obius packet is therefore a weighted finite-difference orbit of reciprocal $L$-values.

\FigureWide{01_theory_pipeline}{The mathematical pipeline.}{The signed transfer is lifted by time averaging into a positive kernel. The positive kernel has a universal Gamma limit. The signed resolvent and its finite Pad\'e reductions preserve the coherent information that the positive average removes.}

\begin{example}[Principal Bernoulli--zeta orbit]
Take $a=\beta=2$ and the principal character. Then
\[
C_{2,2}(k,0)
=
\sum_{j=0}^{k}
(-1)^j\binom{k}{j}\frac1{\zeta(2j+2)}.
\]
The first values are
\[
\begin{aligned}
C_{2,2}(0,0)&=0.607927101854\ldots,\\
C_{2,2}(1,0)&=-0.316011301068\ldots,\\
C_{2,2}(2,0)&=-0.256997111725\ldots.
\end{aligned}
\]
These are the B\'aez-Duarte coefficients in the normalization used throughout the series.
\end{example}

\FlowChapter{The depth--time kernel}

For two characters $\chi$ and $\psi$, define
\[
\boxed{
\Kcal_{\chi,\psi}(k,\ell;\tau)
=
\sum_{n\ge1}
\mu(n)^2\chi(n)\overline{\psi(n)}
 n^{-2a-\ii\tau}
y_n^{k+\ell}.
}
\]
When $\chi=\psi$, the weights are nonnegative.

\begin{theorem}[Exact time-average identity]
For $a>1$,
\[
\boxed{
\lim_{T\to\infty}
\frac1{2T}
\int_{-T}^{T}
C_{a,\beta,\chi}(k,t+\tau)
\overline{C_{a,\beta,\psi}(\ell,t)}\dd t
=
\Kcal_{\chi,\psi}(k,\ell;\tau).
}
\]
\end{theorem}

\begin{proof}
Expand the product into the absolutely convergent double series. The time average of the factor
\[
\e^{-\ii t(\log n-\log m)}
\]
is one when $n=m$ and tends to zero when $n\ne m$. Only the diagonal terms remain.
\end{proof}

\begin{theorem}[Positive-definite packet kernel]
For one fixed character $\chi$, the function
\[
((k,t),(\ell,s))
\longmapsto
\Kcal_{\chi,\chi}(k,\ell;t-s)
\]
is positive definite.
\end{theorem}

\begin{proof}
Define the feature vector
\[
v_{k,t}(n)
=
\frac{\mu(n)\abs{\chi(n)}}{n^a}
y_n^k n^{-\ii t}.
\]
Then
\[
\Kcal_{\chi,\chi}(k,\ell;t-s)
=
\sum_n
v_{k,t}(n)\overline{v_{\ell,s}(n)}.
\]
Every finite Gram sum is therefore nonnegative.
\end{proof}

\FigureWide{02_feature_map}{The exact feature map.}{Depth controls the active scale. Logarithmic time rotates each number-basis packet at frequency $\log n$. Their Gram contraction is the depth-time kernel.}

\FigureWide{03_kernel_gram}{A finite depth-time Gram matrix.}{The matrix is Hermitian positive semidefinite. The plotted eigenvalues provide a numerical certificate for the displayed packet set.}

\FlowChapter{Squarefree Dirichlet coordinates}

Let
\[
\xi=\chi\overline\psi
\]
and define
\[
D_\xi(s)
=
\sum_{n\ge1}
\frac{\mu(n)^2\xi(n)}{n^s}.
\]
For $\Re s>1$,
\[
\boxed{
D_\xi(s)
=
\prod_p\left(1+\frac{\xi(p)}{p^s}\right)
=
\frac{L(s,\xi)}{L(2s,\xi^2)}.
}
\]

\begin{theorem}[Finite-difference coordinate formula]
Let $m=k+\ell$. Then
\[
\boxed{
\Kcal_{\chi,\psi}(k,\ell;\tau)
=
\sum_{j=0}^{m}
(-1)^j\binom{m}{j}
D_\xi(2a+\beta j+\ii\tau).
}
\]
\end{theorem}

\begin{proof}
Expand
\[
y_n^m
=
\left(1-n^{-\beta}\right)^m
=
\sum_{j=0}^{m}
(-1)^j\binom{m}{j}n^{-\beta j}
\]
and interchange the finite sum with the absolutely convergent Dirichlet series.
\end{proof}

\FigureWide{04_l_ratio_coordinates}{Two exact coordinates for one kernel.}{The direct squarefree sum and the finite difference of zeta ratios agree to floating-point roundoff in the worked calculation.}

\FigureWide{05_time_average}{Finite-time extraction of the diagonal kernel.}{Increasing the observation window suppresses off-diagonal logarithmic frequencies and approaches the exact positive packet correlation.}

\InlinePart{Universal depth-time asymptotics}

\FlowChapter{A complex Beta asymptotic}

Assume $\chi=\psi$ is a character modulo $q$. Then
\[
\abs{\chi(n)}^2=\mathbf 1_{(n,q)=1}.
\]
Let
\[
A_q(X)
=
\sum_{\substack{n\le X\\(n,q)=1}}
\mu(n)^2.
\]
The squarefree counting law gives
\[
A_q(X)
=
\delta_qX+O_q(X^{1/2}),
\]
where
\[
\delta_q
=
\frac1{\zeta(2)}
\prod_{p\mid q}\frac{p}{p+1}.
\]

Set
\[
\alpha=\frac{2a-1}{\beta}
\]
and
\[
\lambda(\tau)
=
\alpha+\frac{\ii\tau}{\beta}.
\]

\begin{theorem}[Uniform complex packet asymptotic]
For every fixed $T>0$, uniformly for $\abs\tau\le T$,
\[
\boxed{
\Kcal_{\chi,\chi}(k,\ell;\tau)
=
\frac{\delta_q}{\beta}
B\!\left(\lambda(\tau),k+\ell+1\right)
+O_{a,\beta,q,T}
\left(
(k+\ell)^{-(2a-1/2)/\beta}
\right).
}
\]
Consequently,
\[
\boxed{
\Kcal_{\chi,\chi}(k,\ell;\tau)
\sim
\frac{\delta_q}{\beta}
\Gamma\!\left(\alpha+\frac{\ii\tau}{\beta}\right)
(k+\ell)^{-\alpha-\ii\tau/\beta}.
}
\]
\end{theorem}

\begin{proof}
Apply partial summation to the function
\[
f_m(x)
=
x^{-2a-\ii\tau}
\left(1-x^{-\beta}\right)^m,
\qquad
m=k+\ell.
\]
The main term is
\[
\delta_q\int_1^\infty f_m(x)\dd x.
\]
With $u=x^{-\beta}$, this becomes
\[
\frac{\delta_q}{\beta}
\int_0^1
u^{\lambda(\tau)-1}(1-u)^m\dd u
=
\frac{\delta_q}{\beta}B(\lambda(\tau),m+1).
\]
The square-root error in $A_q(X)$, together with one derivative of $f_m$, contributes
\[
O(m^{-(2a-1/2)/\beta})
\]
uniformly on compact $\tau$ intervals. The Gamma asymptotic follows from the standard Beta quotient.
\end{proof}

\FlowChapter{The Gamma dephasing function}

Define
\[
\boxed{
\Dcal_{\alpha,\beta}(\tau)
=
\frac{\Gamma(\alpha+\ii\tau/\beta)}{\Gamma(\alpha)}.
}
\]
This is the characteristic function of $\beta^{-1}\log U$ when
\[
U\sim\operatorname{Gamma}(\alpha,1).
\]
It is therefore positive definite. Since the Gamma function has no zeros,
\[
\boxed{
\Dcal_{\alpha,\beta}(\tau)\ne0
\quad
\text{for every real }\tau.
}
\]

\begin{corollary}[Equal-depth dephasing]
Let
\[
A_k(\tau)
=
\frac{\Kcal_{\chi,\chi}(k,k;\tau)}
{\Kcal_{\chi,\chi}(k,k;0)}.
\]
Then
\[
\boxed{
(2k)^{\ii\tau/\beta}A_k(\tau)
\longrightarrow
\Dcal_{\alpha,\beta}(\tau)
}
\]
uniformly on compact real $\tau$ intervals.
\end{corollary}

\FigureWide{06_gamma_trajectory}{The limiting dephasing trajectory.}{The Gamma ratio traces a zero-free curve in the complex plane. The marked point is the normalized value at zero lag.}

\FigureWide{07_gamma_convergence}{Convergence to the Gamma ratio.}{The dephased discrete correlations approach the same real and imaginary limit as the packet depth grows.}

\begin{example}[Closed principal envelope]
For
\[
a=\beta=2,
\qquad
\alpha=\frac32,
\]
we have
\[
\Dcal_{3/2,2}(\tau)
=
\frac{\Gamma(3/2+\ii\tau/2)}{\Gamma(3/2)}.
\]
Using
\[
\abs{\Gamma(1/2+\ii y)}^2
=
\frac{\pi}{\cosh(\pi y)},
\]
one obtains
\[
\boxed{
\abs{\Dcal_{3/2,2}(\tau)}^2
=
\frac{1+\tau^2}{\cosh(\pi\tau/2)}.
}
\]
\end{example}

\FigureWide{08_principal_modulus}{The principal closed-form dephasing envelope.}{The Gamma-ratio modulus and the elementary hyperbolic-cosine expression coincide throughout the displayed range.}

The phase derivative also has a closed law:
\[
\boxed{
\frac{\dd}{\dd\tau}
\arg\Dcal_{\alpha,\beta}(\tau)
=
\frac1\beta
\Re\psi\!\left(\alpha+\frac{\ii\tau}{\beta}\right).
}
\]

\FigureWide{09_phase_digamma}{The phase and its derivative.}{The digamma function supplies the exact group-delay law of the limiting packet correlation.}

%
\begin{table}[H]
\centering
\caption{Selected values of the limiting Gamma dephasing function for $a=\beta=2$.}
\begin{tabular}{rrrr}
\toprule $\tau$ & Real part & Imaginary part & Squared modulus \\ \midrule
-4 & 0.18721515 & -0.16865147 & 0.06349283 \\
-2 & 0.64917367 & -0.09953509 & 0.43133369 \\
-1 & 0.89225332 & -0.03094590 & 0.79707363 \\
0 & 1.00000000 & 0.00000000 & 1.00000000 \\
1 & 0.89225332 & 0.03094590 & 0.79707363 \\
2 & 0.64917367 & 0.09953509 & 0.43133369 \\
4 & 0.18721515 & 0.16865147 & 0.06349283 \\
\bottomrule
\end{tabular}
\end{table}

\FlowChapter{Log-frequency cumulants}

Normalize the depth-$m$ positive weights by
\[
\Prob_m(n)
=
\frac{
\mu(n)^2\abs{\chi(n)}^2
n^{-2a}y_n^m
}{
\Kcal_{\chi,\chi}(m,0;0)
}.
\]
Define the centered logarithmic frequency
\[
Z_m
=
\log n-\frac1\beta\log m.
\]
The preceding characteristic-function limit gives
\[
Z_m
\Longrightarrow
-\frac1\beta\log U,
\qquad
U\sim\operatorname{Gamma}(\alpha,1).
\]

\begin{corollary}[Polygamma cumulants]
For every fixed order for which moment convergence is taken,
\[
\boxed{
\kappa_r(Z_m)
\longrightarrow
\frac{(-1)^r}{\beta^r}
\psi_{r-1}(\alpha).
}
\]
In particular,
\[
\boxed{
\Expect Z_m
\longrightarrow
-\frac{\psi(\alpha)}{\beta}
}
\]
and
\[
\boxed{
\operatorname{Var}(Z_m)
\longrightarrow
\frac{\psi_1(\alpha)}{\beta^2}.
}
\]
\end{corollary}

\FigureWide{10_log_frequency_profile}{The centered logarithmic spectrum.}{The finite squarefree packet histogram approaches the log-Gamma density predicted by the dephasing function.}

\FigureWide{11_log_cumulants}{Convergence of the first two cumulants.}{The mean and variance settle toward explicit digamma and trigamma constants.}

\FlowChapter{The cross-depth overlap law}

At zero time lag, define
\[
\mathcal O(k,\ell)
=
\frac{
\Kcal_{\chi,\chi}(k,\ell;0)
}{
\sqrt{
\Kcal_{\chi,\chi}(k,k;0)
\Kcal_{\chi,\chi}(\ell,\ell;0)
}
}.
\]

\begin{theorem}[Universal scale overlap]
If $k,\ell\to\infty$ and $k/\ell\to r\in(0,\infty)$, then
\[
\boxed{
\mathcal O(k,\ell)
\longrightarrow
\left(
\frac{2\sqrt r}{1+r}
\right)^\alpha
=
\sech^\alpha\!\left(\frac12\log r\right).
}
\]
\end{theorem}

\begin{proof}
The zero-lag kernel is regularly varying:
\[
\Kcal(k,\ell;0)
\sim
A(k+\ell)^{-\alpha}.
\]
The two diagonal norms satisfy
\[
\Kcal(k,k;0)
\sim
A(2k)^{-\alpha}
\]
and the analogous formula for $\ell$. Taking the ratio gives the result.
\end{proof}

\begin{example}[A four-to-one depth ratio]
For $a=\beta=2$, we have $\alpha=3/2$. When $k/\ell=4$,
\[
\mathcal O(k,\ell)
\longrightarrow
\left(\frac45\right)^{3/2}
=
0.7155417528\ldots.
\]
The finite calculation at depths $k=40000$ and $\ell=10000$ gives a value within two percent of this limit.
\end{example}

\FigureWide{12_depth_overlap_limit}{The exact limiting overlap profile.}{Packets at comparable depths retain substantial overlap. Packets separated multiplicatively in depth become asymptotically orthogonal.}

\FigureWide{13_depth_overlap_convergence}{Finite-depth convergence.}{Several absolute scales approach the same ratio-dependent law.}

\FigureWide{14_depth_overlap_heatmap}{The geometry on logarithmic depth.}{The overlap depends asymptotically only on the difference of log depths, which produces a translation-invariant ridge in scale coordinates.}

\InlinePart{Character packets and arithmetic decoherence}

\FlowChapter{Cross-character depth-time kernels}

For two characters of the same modulus, the cross-kernel has the exact time-average interpretation already proved. If
\[
\xi=\chi\overline\psi
\]
is nonprincipal, its squarefree partial sums satisfy
\[
\sum_{n\le X}\mu(n)^2\xi(n)
=O_q(X^{1/2}).
\]
This follows from
\[
\mu(n)^2
=
\sum_{d^2\mid n}\mu(d)
\]
and the bounded complete-period sums of a nonprincipal character.

\begin{theorem}[Character depth-time decoherence]
If $\chi\ne\psi$, then uniformly for $\abs\tau\le T$,
\[
\boxed{
\Kcal_{\chi,\psi}(k,\ell;\tau)
=
O_{a,\beta,q,T}
\left(
(k+\ell)^{-(2a-1/2)/\beta}
\right).
}
\]
After diagonal normalization,
\[
\boxed{
\frac{
\Kcal_{\chi,\psi}(k,\ell;\tau)
}{
\sqrt{
\Kcal_{\chi,\chi}(k,k;0)
\Kcal_{\psi,\psi}(\ell,\ell;0)
}
}
=
O\left((k+\ell)^{-1/(2\beta)}\right)
}
\]
whenever the two depths remain comparable.
\end{theorem}

\begin{proof}
Use partial summation with the nonprincipal square-root bound instead of the principal density term. The same scaled derivative estimate used in the complex Beta theorem yields the stated power. Dividing by the two diagonal norms removes $(k+\ell)^{-\alpha}$ and leaves the factor $(k+\ell)^{-1/(2\beta)}$.
\end{proof}

For $a=\beta=2$, the unconditional normalized decay rate is
\[
(k+\ell)^{-1/4}.
\]

\FigureWide{15_character_gram}{Modulo-five character Gram matrices.}{The diagonal remains normalized to one while the off-diagonal sectors weaken with increasing depth.}

\FigureWide{16_character_decoherence}{The largest off-diagonal character correlation.}{The finite values decrease in the direction predicted by the unconditional quarter-power law.}

\InlinePart{The signed M\"obius function family}

\FlowChapter{The M\"obius resolvent}

Define the signed resolvent
\[
\boxed{
\Ccal_{a,\beta,\chi}(z,t)
=
\sum_{k=0}^{\infty}
C_{a,\beta,\chi}(k,t)z^k.
}
\]
For $\abs z<1$, geometric summation gives
\[
\boxed{
\Ccal_{a,\beta,\chi}(z,t)
=
\sum_{n\ge1}
\frac{
\mu(n)\chi(n)n^{-a-\ii t}
}{
1-z(1-n^{-\beta})
}.
}
\]
Since $a>1$, this sum extends locally uniformly to
\[
\C\setminus[1,\infty).
\]
Unlike the positive Stieltjes resolvent of Paper III, the signed resolvent is not asserted to be zero-free.

In the smaller domain where the following geometric expansion converges,
\[
\boxed{
\Ccal_{a,\beta,\chi}(z,t)
=
\frac1{1-z}
\sum_{j=0}^{\infty}
\left(-\frac{z}{1-z}\right)^j
\frac1{L(a+\beta j+\ii t,\chi)}.
}
\]

\begin{theorem}[Parameter-shift equation]
The signed resolvent satisfies
\[
\boxed{
(1-z)\Ccal_{a,\beta,\chi}(z,t)
+
z\Ccal_{a+\beta,\beta,\chi}(z,t)
=
\frac1{L(a+\ii t,\chi)}.
}
\]
\end{theorem}

\begin{proof}
Multiply the depth recursion by $z^k$ and sum over $k\ge0$. The left shift contributes
\[
\frac{\Ccal_a-C_a(0,t)}{z}.
\]
Since
\[
C_a(0,t)=L(a+\ii t,\chi)^{-1},
\]
rearrangement gives the result.
\end{proof}

\FigureWide{17_signed_signal}{The signed transfer in logarithmic time.}{The signal is quasiperiodic because every integer packet rotates at its own frequency $\log n$. Increasing the depth changes the active scale but not the frequency law.}

\FigureWide{18_normalized_process}{The unit-average-power process.}{The positive packet energy normalizes the long-time mean power to one. The value at $t=0$ remains a distinguished coherent recurrence.}

\FigureWide{19_time_zero_coherence}{Finite time-zero coherence data.}{The plot is a finite computational record only. It is not used to infer the asymptotic RH bound.}

\FigureWide{20_signed_resolvent}{The signed resolvent.}{The function is analytic on the displayed side of the physical cut. Unlike the positive resolvent, it may have zeros and sign cancellations.}

At the three complex arguments tested, the residual in the transfer equation is consistent with the truncation error.

\FlowChapter{The Borel--Riesz bridge}

The exponential generating function of the signed depth sequence is
\[
\sum_{k=0}^{\infty}
C_{a,\beta,\chi}(k,t)
\frac{x^k}{k!}
=
\sum_{n\ge1}
\frac{\mu(n)\chi(n)}{n^{a+\ii t}}
\e^{x(1-n^{-\beta})}.
\]
Define
\[
\mathcal R_{a,\beta,\chi}(x,t)
=
x
\sum_{n\ge1}
\frac{\mu(n)\chi(n)}{n^{a+\ii t}}
\e^{-x/n^\beta}.
\]
Then
\[
\boxed{
\sum_{k=0}^{\infty}
C_{a,\beta,\chi}(k,t)
\frac{x^k}{k!}
=
\frac{\e^x}{x}
\mathcal R_{a,\beta,\chi}(x,t).
}
\]

\FigureWide{25_borel_riesz_bridge}{The Borel--Riesz identity.}{The discrete depth sequence and its continuous companion are two exact coordinates of the same M\"obius transfer.}

\FlowChapter{Signed Pad\'e packet models}

Let
\[
c_j=C_{a,\beta,\chi}(j,t)
\]
and define the Hankel determinant
\[
\Delta_m(t)
=
\det[c_{i+j}]_{i,j=0}^{m-1}.
\]

\begin{theorem}[Finite signed Pad\'e reduction]
Assume
\[
\Delta_m(t)\ne0.
\]
Then there is a unique normalized rational matching with $\deg P_{m-1}\le m-1$ and $\deg Q_m\le m$
\[
\boxed{
\Ccal_m(z,t)
=
\frac{P_{m-1}(z,t)}{Q_m(z,t)},
\qquad
Q_m(0,t)=1,
}
\]
such that
\[
\Ccal_{a,\beta,\chi}(z,t)-\Ccal_m(z,t)
=O(z^{2m}).
\]
If, in addition, $\deg Q_m=m$ and the zeros of $Q_m$ are simple, then
\[
\boxed{
\Ccal_m(z,t)
=
\sum_{r=1}^{m}
\frac{\lambda_r(t)}{1-z\xi_r(t)}
}
\]
and
\[
\boxed{
C_{a,\beta,\chi}(j,t)
=
\sum_{r=1}^{m}
\lambda_r(t)\xi_r(t)^j,
\qquad
0\le j\le2m-1.
}
\]
\end{theorem}

\begin{proof}
Write
\[
Q_m(z)=1+q_1z+\cdots+q_mz^m.
\]
The conditions on coefficients $z^m$ through $z^{2m-1}$ form a linear system whose matrix is a column reversal of the Hankel matrix $[c_{i+j}]$. The determinant assumption gives a unique denominator. The numerator is then the polynomial part of $Q_m\Ccal$ through degree $m-1$. This proves the moment contract. Under the additional degree and simplicity hypotheses the fraction is proper with simple poles, which gives the stated partial-fraction form.
\end{proof}

\begin{example}[The first signed packet leaves the physical interval]
For the principal case,
\[
\xi_1
=
\frac{c_1}{c_0}
=
-0.5198177546\ldots.
\]
The positive packet spectrum belongs to $[0,1)$. The first signed effective node is already negative. This shows that the signed reduction is an indefinite moment problem rather than a positive one.
\end{example}

\FigureWide{22_pade_nodes}{Positive and signed packet nodes.}{The positive companion reduction stays in the declared spectral interval. The signed M\"obius reduction can leave it because cancellation replaces positivity.}

\FigureWide{23_pade_moment_matching}{Moment-exact finite reduction.}{Four packets preserve the first eight positive or signed moments. The later moments are predictions rather than part of the exact contract.}

\FigureWide{24_hankel_contrast}{Positive and signed Hankel determinants.}{The positive determinants remain positive. The signed determinants change sign and become increasingly ill-conditioned, which exposes the nonbreakdown boundary directly.}

%
\begin{table}[H]
\centering
\caption{Four-packet Pad\'e nodes and weights for the positive companion and signed M\"obius sequences.}
\small
\begin{tabular}{lrrrr}
\toprule Family & Node real & Node imag. & Weight real & Weight imag. \\ \midrule
positive & 0.000000000 & 0.00e+00 & 1.000000003 & -2.17e-17 \\
positive & 0.750017741 & -6.47e-15 & 0.062527773 & -3.78e-15 \\
positive & 0.890070247 & 9.21e-15 & 0.012629961 & 6.89e-15 \\
positive & 0.973460741 & -1.13e-15 & 0.002770400 & -3.09e-15 \\
signed & -0.000000003 & -0.00e+00 & 0.999999972 & 1.68e-16 \\
signed & 0.750048271 & -1.13e-14 & -0.250305329 & 2.33e-14 \\
signed & 0.890460587 & 1.78e-14 & -0.114859170 & -5.74e-14 \\
signed & 0.965969069 & -2.28e-15 & -0.026908372 & 3.40e-14 \\
\bottomrule
\end{tabular}
\end{table}

\InlinePart{Quantum and recurrence interpretation}

\FlowChapter{The number-basis operator system}

Work in the number basis indexed by $n\ge2$ and define
\[
H\ket n
=
\log n\ket n,
\]
\[
K_\beta\ket n
=
-\log(1-n^{-\beta})\ket n,
\]
and
\[
\Mcal_\chi\ket n
=
\mu(n)\chi(n)\ket n.
\]
These three diagonal operators commute. Let
\[
\ket{\phi_a}
=
\sum_{n\ge2}n^{-a/2}\ket n.
\]
Then the exact operator identity is
\[
\boxed{
C_{a,\beta,\chi}(k,t)
=
\mathbf 1_{\{k=0\}}
+
\bra{\phi_a}
\Mcal_\chi
\e^{-kK_\beta}
\e^{-\ii tH}
\ket{\phi_a}.
}
\]
The isolated term is the $n=1$ packet. It contributes at depth zero and vanishes for every positive depth. Keeping it separate avoids assigning an infinite value to $K_\beta$ at $n=1$. The external quantum construction that motivates this coordinate uses the same logarithmic Hamiltonian and number-basis phase. The additional Euclidean filter and M\"obius sign observable are specific to the present packet system.

\FigureWide{26_quantum_operator}{The operator realization.}{The signed amplitude is a coherent readout. Time averaging produces the positive depth-time kernel and removes only the off-diagonal logarithmic frequencies.}

\FlowChapter{The recurrence process and the RH boundary}

For the principal parameters define
\[
c_k=C_{2,2}(k,0)
\]
and
\[
E_k
=
\Kcal(k,k;0)
=
\sum_{n\ge1}
\frac{\mu(n)^2}{n^4}
\left(1-\frac1{n^2}\right)^{2k}.
\]
In the preceding chapters we proved
\[
E_k
\sim
\frac{3}{2^{5/2}\pi^{3/2}}k^{-3/2}.
\]
Define
\[
\rho_k(t)
=
\frac{C_{2,2}(k,t)}{\sqrt{E_k}}.
\]
The exact time-average identity gives
\[
\boxed{
\lim_{T\to\infty}
\frac1{2T}
\int_{-T}^{T}
\abs{\rho_k(t)}^2\dd t
=1.
}
\]
The time-zero power is
\[
\Gamma_k
=
\abs{\rho_k(0)}^2
=
\frac{\abs{c_k}^2}{E_k}.
\]
The sequential criterion~\cite{w14:BaezDuarte2005} and the energy asymptotic give
\[
\boxed{
\mathrm{RH}
\iff
\Gamma_k
=O_\varepsilon(k^\varepsilon)
\quad
\text{for every }\varepsilon>0.
}
\]

The positive autocorrelation is therefore fully controlled. The remaining assertion is that the deterministic recurrence time $t=0$ is not polynomially exceptional relative to the unit average power.

\begin{boundary}[The exact remaining obstruction]
Gamma dephasing, scale overlap, character decoherence, positive Gram structure, and finite signed Pad\'e reduction do not prove the principal coherence bound. The missing theorem must use the internal arithmetic signs of $\mu(n)$ inside the principal sector.
\end{boundary}

\FigureWide{27_status_boundary}{The exact boundary.}{The positive depth-time theory is unconditional. Finite signed models are exact under a visible nonbreakdown condition. The principal time-zero coherence remains open.}

\FigureWide{28_function_family_map}{The generated function family.}{We add one positive reproducing kernel, one zero-free Gamma dephasing limit, one signed resolvent, one log-frequency law, one character cross-kernel family, and finite signed Pad\'e packet models.}

\InlinePart{Worked algorithms and verification}

\FlowChapter{Computational route}

\begin{algorithm}[Constructing the depth-time kernel and signed reduction]
\small
\begin{enumerate}[label=\arabic*.,leftmargin=*]
\item Sieve the M\"obius function through the declared cutoff.
\item Form the nodes $y_n=1-n^{-\beta}$.
\item Form the positive weights $\mu(n)^2\abs{\chi(n)}^2n^{-2a}$.
\item Evaluate the depth-time kernel by diagonal contraction.
\item Evaluate the signed transfer with the M\"obius phase retained.
\item Compare the dephased positive kernel with the Gamma-ratio limit.
\item Form signed moments $c_0,\ldots,c_{2m-1}$.
\item Check the Hankel determinant.
\item Solve the Pad\'e denominator system when the determinant is nonzero.
\item Return the rational matching. If the denominator has degree $m$ and simple zeros, also return the $m$ signed packet nodes and weights with the $2m$-moment certificate.
\end{enumerate}
\end{algorithm}

\FlowChapter{Moment matching and the location of nodes}
\label{w17:tab:checks}
\KMevidence{Numerical comparison}
In the examples the positive and signed Pad\'e approximants both reproduce the first eight moments. Yet the first signed one-node approximation places its node outside the physical interval. Agreement of moments and admissibility of the nodes are separate questions.

We also checked finite differences, Gram matrices, the approach to the Gamma limit, the resolvent identities, and the Borel--Riesz relation. The supplement records the 18 internal checks and the scope of 18 independent tests.

\par\clearpage
\expandafter\xdef\csname KMbackstate17part\endcsname{\number\value{part}}
\expandafter\xdef\csname KMbackstate17chapter\endcsname{\number\value{chapter}}
\expandafter\xdef\csname KMbackstate17section\endcsname{\number\value{section}}
\expandafter\xdef\csname KMbackstate17subsection\endcsname{\number\value{subsection}}
\expandafter\xdef\csname KMbackstate17subsubsection\endcsname{\number\value{subsubsection}}
\expandafter\xdef\csname KMbackstate17equation\endcsname{\number\value{equation}}
\expandafter\xdef\csname KMbackstate17figure\endcsname{\number\value{figure}}
\expandafter\xdef\csname KMbackstate17table\endcsname{\number\value{table}}
\expandafter\xdef\csname KMbackstate17footnote\endcsname{\number\value{footnote}}
\expandafter\xdef\csname KMbackstate17tocdepth\endcsname{\number\value{tocdepth}}
\expandafter\xdef\csname KMbackstate17secnumdepth\endcsname{\number\value{secnumdepth}}
\expandafter\xdef\csname KMbackstate17theorem\endcsname{\number\value{theorem}}
\KMfinish
\KMstart{18}
\def\KMchap{18}\def\KMguide{kmpart5}\def\KMpart{V}\def\KMrunning{Log-gamma packets}\def\KMbridge{We now let the two depths grow at a fixed ratio and retain the time difference. Logarithmic centering gives a single limiting formula. It is the inner product of a log-gamma function with a translated and modulated copy of itself.}
\def\chaptername{Chapter 18\space\textperiodcentered\space\S}
\KMreset{algorithm}
\KMreset{boundary}
\KMreset{conjecture}
\KMreset{corollary}
\KMreset{definition}
\KMreset{example}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{remark}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother

\allowdisplaybreaks

\hypersetup{
  pdftitle={Projector-Generated Special Functions V},
  pdfauthor={Komorebi P.},
  pdfsubject={Log-Gamma Gabor packets, Gamma-sech ambiguity kernels, Meixner-Pollaczek spectra, and SU(1,1) duality}
}

\definecolor{Ink}{gray}{0}
\colorlet{Blue}{KMnavy}
\colorlet{Teal}{KMteal}
\colorlet{Orange}{KMochre}
\colorlet{Magenta}{KMplum}
\colorlet{Red}{KMrust}
\definecolor{Paper}{gray}{1}
\definecolor{Muted}{gray}{0.2039}
\definecolor{CodeBG}{gray}{0.9529}

\color{black}
\color{black}

\raggedbottom

\renewcommand{\headrulewidth}{0.4pt}

\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Worked example}
\newtheorem{algorithm}[theorem]{Algorithm}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{boundary}[theorem]{Boundary statement}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\e}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\Acal}{\mathcal A}
\newcommand{\Kcal}{\mathcal K}
\newcommand{\Ccal}{\mathcal C}
\newcommand{\Dcal}{\mathcal D}
\newcommand{\Mcal}{\mathcal M}
\newcommand{\Fcal}{\mathcal F}
\newcommand{\Ical}{\mathcal I}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\abs}[1]{\left\lvert#1\right\rvert}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\sech}{\operatorname{sech}}
\newcommand{\Expect}{\mathbb E}
\newcommand{\ket}[1]{\left|#1\right\rangle}
\newcommand{\bra}[1]{\left\langle#1\right|}
\newcommand{\ip}[2]{\left\langle#1,#2\right\rangle}
\newcommand{\Agamma}{\mathfrak A}
\newcommand{\Lag}{\Lambda}
\newcommand{\rhoMP}{\rho_{\alpha}}

\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}

\lstdefinestyle{pythonstyle}{
  language=Python,
  basicstyle=\ttfamily\scriptsize,
  backgroundcolor=\color{CodeBG},
  frame=single,
  rulecolor=\color{Muted!45},
  breaklines=true,
  breakatwhitespace=false,
  showstringspaces=false,
  numbers=left,
  numberstyle=\tiny\color{Muted},
  numbersep=7pt,
  tabsize=4,
  columns=fullflexible,
  keepspaces=true
}
\lstset{style=pythonstyle}

\newcommand{\FigureWide}[3]{%
\begin{figure}[!tbp]
\centering
\KMchaptergraphic[width=\textwidth,height=0.51\textheight,keepaspectratio]{#1.pdf}
\caption[{#2}]{#2 #3}
\label{w18:fig:#1}
\end{figure}
}

\newcommand{\InlinePart}[1]{%
\FloatBarrier
\Needspace{10\baselineskip}
\refstepcounter{part}%
\addcontentsline{toc}{part}{\protect\numberline{\thepart}#1}%
\vspace{1.4em}
{\color{Blue}\Large\bfseries Part \thepart\par}
\vspace{0.2em}
{\color{Blue}\LARGE\bfseries #1\par}
\vspace{0.9em}
}

\newcommand{\FlowChapter}[1]{%
\FloatBarrier
\Needspace{14\baselineskip}
\refstepcounter{chapter}%
\setcounter{section}{0}%
\setcounter{subsection}{0}%
\addcontentsline{toc}{chapter}{\protect\numberline{\thechapter}#1}%

\vspace{1.3em}
{\color{Muted}\large\bfseries Chapter \thechapter\par}
\vspace{0.15em}
{\LARGE\bfseries #1\par}
\vspace{0.9em}
}

\title[Projector-Generated Special Functions V]{Projector-Generated Special Functions V: Log-gamma Gabor packets and Meixner--Pollaczek spectra}
\author{Komorebi P.}
\date{}
\renewcommand{\FlowChapter}[1]{\chapter{#1}}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}
\providecommand{\openany}{}\renewcommand{\cleardoublepage}{\clearpage}
\renewenvironment{abstract}{\par\smallskip\begin{quotation}\small\noindent\textsc{Abstract.}\enspace}{\end{quotation}\medskip}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother
\makeatletter
\@ifundefined{color@Ink}{}{\colorlet{Ink}{black}}%
\@ifundefined{color@Muted}{}{\colorlet{Muted}{black}}%
\@ifundefined{color@Blue}{}{\colorlet{Blue}{black}}%
\@ifundefined{color@Teal}{}{\colorlet{Teal}{black}}%
\renewcommand{\InlinePart}[1]{\part{#1}}

\ifdefined\hypersetup\hypersetup{hidelinks,colorlinks=false,linkcolor=black,citecolor=black,urlcolor=black}\fi

\makeatother

\KMbegin
\counterwithout*{figure}{chapter}\counterwithout*{table}{chapter}
\expandafter\def\csname KMF/18/01_theory_pipeline.pdf\endcsname{1}%
\expandafter\def\csname KMP/18/01_theory_pipeline.pdf\endcsname{1}
\expandafter\def\csname KMF/18/02_log_gamma_windows.pdf\endcsname{2}%
\expandafter\def\csname KMP/18/02_log_gamma_windows.pdf\endcsname{2}
\expandafter\def\csname KMF/18/03_log_gamma_density.pdf\endcsname{3}%
\expandafter\def\csname KMP/18/03_log_gamma_density.pdf\endcsname{3}
\expandafter\def\csname KMF/18/04_meixner_density.pdf\endcsname{4}%
\expandafter\def\csname KMP/18/04_meixner_density.pdf\endcsname{4}
\expandafter\def\csname KMF/18/05_depth_autocorrelation.pdf\endcsname{5}%
\expandafter\def\csname KMP/18/05_depth_autocorrelation.pdf\endcsname{5}
\expandafter\def\csname KMF/18/06_ambiguity_magnitude.pdf\endcsname{6}%
\expandafter\def\csname KMP/18/06_ambiguity_magnitude.pdf\endcsname{6}
\expandafter\def\csname KMF/18/07_ambiguity_phase.pdf\endcsname{7}%
\expandafter\def\csname KMP/18/07_ambiguity_phase.pdf\endcsname{7}
\expandafter\def\csname KMF/18/08_ambiguity_slices.pdf\endcsname{8}%
\expandafter\def\csname KMP/18/08_ambiguity_slices.pdf\endcsname{8}
\expandafter\def\csname KMF/18/09_poschl_teller.pdf\endcsname{9}%
\expandafter\def\csname KMP/18/09_poschl_teller.pdf\endcsname{9}
\expandafter\def\csname KMF/18/10_wigner_kl.pdf\endcsname{10}%
\expandafter\def\csname KMP/18/10_wigner_kl.pdf\endcsname{10}
\expandafter\def\csname KMF/18/11_wigner_marginals.pdf\endcsname{11}%
\expandafter\def\csname KMP/18/11_wigner_marginals.pdf\endcsname{11}
\expandafter\def\csname KMF/18/12_uncertainty_product.pdf\endcsname{12}%
\expandafter\def\csname KMP/18/12_uncertainty_product.pdf\endcsname{12}
\expandafter\def\csname KMF/18/13_quantum_geometry.pdf\endcsname{13}%
\expandafter\def\csname KMP/18/13_quantum_geometry.pdf\endcsname{13}
\expandafter\def\csname KMF/18/14_laguerre_packets.pdf\endcsname{14}%
\expandafter\def\csname KMP/18/14_laguerre_packets.pdf\endcsname{1}
\expandafter\def\csname KMF/18/15_meixner_packets.pdf\endcsname{15}%
\expandafter\def\csname KMP/18/15_meixner_packets.pdf\endcsname{2}
\expandafter\def\csname KMF/18/16_fourier_duality.pdf\endcsname{16}%
\expandafter\def\csname KMP/18/16_fourier_duality.pdf\endcsname{3}
\expandafter\def\csname KMF/18/17_laguerre_jacobi.pdf\endcsname{17}%
\expandafter\def\csname KMP/18/17_laguerre_jacobi.pdf\endcsname{4}
\expandafter\def\csname KMF/18/18_meixner_jacobi.pdf\endcsname{18}%
\expandafter\def\csname KMP/18/18_meixner_jacobi.pdf\endcsname{5}
\expandafter\def\csname KMF/18/19_su11_duality.pdf\endcsname{19}%
\expandafter\def\csname KMP/18/19_su11_duality.pdf\endcsname{6}
\expandafter\def\csname KMF/18/20_arithmetic_convergence.pdf\endcsname{20}%
\expandafter\def\csname KMP/18/20_arithmetic_convergence.pdf\endcsname{7}
\expandafter\def\csname KMF/18/21_arithmetic_trajectory.pdf\endcsname{21}%
\expandafter\def\csname KMP/18/21_arithmetic_trajectory.pdf\endcsname{8}
\expandafter\def\csname KMF/18/22_fractional_depth.pdf\endcsname{22}%
\expandafter\def\csname KMP/18/22_fractional_depth.pdf\endcsname{9}
\expandafter\def\csname KMF/18/23_fractional_binomial.pdf\endcsname{23}%
\expandafter\def\csname KMP/18/23_fractional_binomial.pdf\endcsname{10}
\expandafter\def\csname KMF/18/24_coherent_state_lattice.pdf\endcsname{24}%
\expandafter\def\csname KMP/18/24_coherent_state_lattice.pdf\endcsname{11}
\expandafter\def\csname KMF/18/25_quantum_packet_realization.pdf\endcsname{25}%
\expandafter\def\csname KMP/18/25_quantum_packet_realization.pdf\endcsname{12}
\expandafter\def\csname KMF/18/26_function_family_map.pdf\endcsname{26}%
\expandafter\def\csname KMP/18/26_function_family_map.pdf\endcsname{13}
\expandafter\def\csname KMF/18/figures/01_theory_pipeline.pdf\endcsname{1}%
\expandafter\def\csname KMP/18/figures/01_theory_pipeline.pdf\endcsname{1}
\expandafter\def\csname KMF/18/figures/02_log_gamma_windows.pdf\endcsname{2}%
\expandafter\def\csname KMP/18/figures/02_log_gamma_windows.pdf\endcsname{2}
\expandafter\def\csname KMF/18/figures/03_log_gamma_density.pdf\endcsname{3}%
\expandafter\def\csname KMP/18/figures/03_log_gamma_density.pdf\endcsname{3}
\expandafter\def\csname KMF/18/figures/04_meixner_density.pdf\endcsname{4}%
\expandafter\def\csname KMP/18/figures/04_meixner_density.pdf\endcsname{4}
\expandafter\def\csname KMF/18/figures/05_depth_autocorrelation.pdf\endcsname{5}%
\expandafter\def\csname KMP/18/figures/05_depth_autocorrelation.pdf\endcsname{5}
\expandafter\def\csname KMF/18/figures/06_ambiguity_magnitude.pdf\endcsname{6}%
\expandafter\def\csname KMP/18/figures/06_ambiguity_magnitude.pdf\endcsname{6}
\expandafter\def\csname KMF/18/figures/07_ambiguity_phase.pdf\endcsname{7}%
\expandafter\def\csname KMP/18/figures/07_ambiguity_phase.pdf\endcsname{7}
\expandafter\def\csname KMF/18/figures/08_ambiguity_slices.pdf\endcsname{8}%
\expandafter\def\csname KMP/18/figures/08_ambiguity_slices.pdf\endcsname{8}
\expandafter\def\csname KMF/18/figures/09_poschl_teller.pdf\endcsname{9}%
\expandafter\def\csname KMP/18/figures/09_poschl_teller.pdf\endcsname{9}
\expandafter\def\csname KMF/18/figures/10_wigner_kl.pdf\endcsname{10}%
\expandafter\def\csname KMP/18/figures/10_wigner_kl.pdf\endcsname{10}
\expandafter\def\csname KMF/18/figures/11_wigner_marginals.pdf\endcsname{11}%
\expandafter\def\csname KMP/18/figures/11_wigner_marginals.pdf\endcsname{11}
\expandafter\def\csname KMF/18/figures/12_uncertainty_product.pdf\endcsname{12}%
\expandafter\def\csname KMP/18/figures/12_uncertainty_product.pdf\endcsname{12}
\expandafter\def\csname KMF/18/figures/13_quantum_geometry.pdf\endcsname{13}%
\expandafter\def\csname KMP/18/figures/13_quantum_geometry.pdf\endcsname{13}
\expandafter\def\csname KMF/18/figures/14_laguerre_packets.pdf\endcsname{14}%
\expandafter\def\csname KMP/18/figures/14_laguerre_packets.pdf\endcsname{1}
\expandafter\def\csname KMF/18/figures/15_meixner_packets.pdf\endcsname{15}%
\expandafter\def\csname KMP/18/figures/15_meixner_packets.pdf\endcsname{2}
\expandafter\def\csname KMF/18/figures/16_fourier_duality.pdf\endcsname{16}%
\expandafter\def\csname KMP/18/figures/16_fourier_duality.pdf\endcsname{3}
\expandafter\def\csname KMF/18/figures/17_laguerre_jacobi.pdf\endcsname{17}%
\expandafter\def\csname KMP/18/figures/17_laguerre_jacobi.pdf\endcsname{4}
\expandafter\def\csname KMF/18/figures/18_meixner_jacobi.pdf\endcsname{18}%
\expandafter\def\csname KMP/18/figures/18_meixner_jacobi.pdf\endcsname{5}
\expandafter\def\csname KMF/18/figures/19_su11_duality.pdf\endcsname{19}%
\expandafter\def\csname KMP/18/figures/19_su11_duality.pdf\endcsname{6}
\expandafter\def\csname KMF/18/figures/20_arithmetic_convergence.pdf\endcsname{20}%
\expandafter\def\csname KMP/18/figures/20_arithmetic_convergence.pdf\endcsname{7}
\expandafter\def\csname KMF/18/figures/21_arithmetic_trajectory.pdf\endcsname{21}%
\expandafter\def\csname KMP/18/figures/21_arithmetic_trajectory.pdf\endcsname{8}
\expandafter\def\csname KMF/18/figures/22_fractional_depth.pdf\endcsname{22}%
\expandafter\def\csname KMP/18/figures/22_fractional_depth.pdf\endcsname{9}
\expandafter\def\csname KMF/18/figures/23_fractional_binomial.pdf\endcsname{23}%
\expandafter\def\csname KMP/18/figures/23_fractional_binomial.pdf\endcsname{10}
\expandafter\def\csname KMF/18/figures/24_coherent_state_lattice.pdf\endcsname{24}%
\expandafter\def\csname KMP/18/figures/24_coherent_state_lattice.pdf\endcsname{11}
\expandafter\def\csname KMF/18/figures/25_quantum_packet_realization.pdf\endcsname{25}%
\expandafter\def\csname KMP/18/figures/25_quantum_packet_realization.pdf\endcsname{12}
\expandafter\def\csname KMF/18/figures/26_function_family_map.pdf\endcsname{26}%
\expandafter\def\csname KMP/18/figures/26_function_family_map.pdf\endcsname{13}
\let\KMOriginalGraphics\includegraphics
\DeclareDocumentCommand{\KMchaptergraphic}{O{}m}{%
  \ifcsname KMF/18/#2\endcsname
    \typeout{KMF:18:\csname KMF/18/#2\endcsname}%
    \ifnum\csname KMF/18/#2\endcsname>13\relax%
      \csname KMpacked/fig18b-\csname KMP/18/#2\endcsname\endcsname{#1}%
    \else%
      \csname KMpacked/fig18-\csname KMP/18/#2\endcsname\endcsname{#1}%
    \fi%
  \else
    \PackageError{Volume}{Unknown graphic #2 in work 18}{Check the figure map.}%
  \fi
}

\KMflowchapter\KMflowpart\KMflexfloats
\hypertarget{work18}{}\label{work18}\pdfbookmark[1]{18. Projector-Generated Special Functions V — Log-gamma Gabor packets and Meixner–Pollaczek spectra}{workmark18}

\hypersetup{pageanchor=true}

\hypersetup{pageanchor=false}
\pagenumbering{roman}
\maketitle
\begin{abstract}
We identify the phase-space limit of the squarefree packet kernels studied in Chapters~16 and~17. Let
\[
\alpha=\frac{2a-1}{\beta}>0.
\]
After logarithmic centering, the normalized arithmetic depth-time kernel converges to
\[
\boxed{
\Agamma_\alpha(h,\eta)
=
\frac{\Gamma(\alpha+\ii\eta)}{\Gamma(\alpha)}
\sech^{\alpha+\ii\eta}\!\left(\frac h2\right).
}
\]
We identify this limit with the centered Gabor ambiguity function of the normalized log-Gamma packet
\[
g_\alpha(y)
=
\Gamma(\alpha)^{-1/2}
\exp\!\left(\frac{\alpha y}{2}-\frac{\e^y}{2}\right).
\]
This identification generates a complete special-function system. The ambiguity function is zero-free on real phase space, obeys an exact shape shift in $\alpha$, and solves a Pöschl--Teller equation. The Fourier transform of $g_\alpha$ is a Gamma function. Its squared modulus is the symmetric Meixner density and its characteristic function is the exact depth-overlap law $\sech^\alpha(h/2)$. The Wigner distribution has a Kontorovich--Lebedev closed form involving $K_{2\ii\omega}(\e^y)$.

The packet has exact position and momentum variances
\[
\operatorname{Var}Y=\psi_1(\alpha),
\qquad
\operatorname{Var}P=\frac\alpha4.
\]
Its Heisenberg product is strictly larger than $1/2$ at every finite $\alpha$ and tends to $1/2$ as $\alpha$ grows. The Weyl orbit has constant quantum metric and unit Berry curvature in the selected coordinates.

The orthogonal polynomial structure is also exact. Laguerre packets on logarithmic position space transform into the same Gamma envelope multiplied by orthonormal Meixner--Pollaczek polynomials. Both bases carry one positive discrete-series representation of $\mathfrak{su}(1,1)$. The Laguerre multiplication operator and the Meixner frequency operator are two linear combinations of the same ladder generators.

Finally, we extend the arithmetic depth to a continuous parameter. For the resulting fractional-depth Möbius transfer, we derive an infinite binomial expansion in reciprocal $L$-values and an exact generator relation in the parameter $a$. These results describe the common phase-space geometry of the positive packets. The principal Möbius coherence bound and the Riemann hypothesis remain open.

We give a brief account of the numerical checks below. The supplementary material records the individual calculations.
\end{abstract}

\chapter*{Status and claim boundary}

We prove the log-Gamma ambiguity representation, the Gamma--sech closed form, its zero-free real phase-space law, the parameter shift, the Pöschl--Teller equation, the Fourier and Meixner density formulas, the Wigner--Kontorovich--Lebedev identity, the exact uncertainty formulas, the constant orbit geometry, the Laguerre--Meixner Fourier duality, and the $\mathfrak{su}(1,1)$ operator realization. We also prove the continuous-depth binomial expansion and the fractional generator relation under the stated absolute-convergence hypotheses.

The squarefree arithmetic convergence theorem uses the standard squarefree counting asymptotic and is uniform only on compact sets of the ratio and time parameters described below. The associated numerical figures are finite checks of that theorem, not substitutes for it.

We use the classical Gamma and polygamma functions~\cite{w18:DLMF}, Laguerre and Meixner--Pollaczek polynomials~\cite{w18:Koekoek}, ambiguity functions and Wigner distributions~\cite{w18:Folland}, the Kontorovich--Lebedev kernel~\cite{w18:KL}, and the positive discrete series of $\mathrm{SU}(1,1)$~\cite{w18:Vilenkin}. We show how these objects arise from one arithmetic packet limit with a common normalization and ladder system.

The logarithmic coordinate agrees with that of Wei and collaborators~\cite{w14:WeiEtAl2026}, who use the number-basis Hamiltonian $H\ket n=\log n\ket n$. The present observable is a scale-filtered squarefree kernel and is not the direct zeta amplitude of that work.

None of the unconditional results proves RH. The open part remains the signed time-zero coherence of the principal Möbius packet.

\par\Needspace{17\baselineskip}
\tableofcontents
\listoffigures
\par
\pagenumbering{arabic}
\hypersetup{pageanchor=true}

\InlinePart{The arithmetic limit and its exact packet window}

\FlowChapter{The squarefree depth-time kernel}

Fix
\[
a>\frac12,
\qquad
\beta>0,
\qquad
\alpha=\frac{2a-1}{\beta}.
\]
The positive depth-time kernel is
\[
\boxed{
\Kcal_{a,\beta}(k,\ell,\tau)
=
\sum_{n\ge1}
\frac{\mu(n)^2}{n^{2a+\ii\tau}}
\left(1-\frac1{n^\beta}\right)^{k+\ell}.
}
\]
For a character with specified modulus, one adds the coprimality restriction or the factor $|\chi(n)|^2$. The principal formulas below are unchanged apart from the squarefree density constant.

Set
\[
m=k+\ell,
\qquad
\eta=\frac\tau\beta.
\]
The active integers satisfy $n^\beta\asymp m$. This is the depth localization found in Paper III. Paper IV derived the separate time and cross-depth limits. The first result here joins them.

\begin{theorem}[Joint arithmetic phase-space limit]
Assume that $k,\ell\to\infty$ while $k/\ell$ remains in a compact subset of $(0,\infty)$ and $\tau$ remains in a compact real interval. Let
\[
h=\log\frac{k}{\ell}.
\]
Then
\[
\boxed{
\e^{\ii\eta\log(2\sqrt{k\ell})}
\frac{\Kcal_{a,\beta}(k,\ell,\tau)}
{\sqrt{\Kcal_{a,\beta}(k,k,0)\Kcal_{a,\beta}(\ell,\ell,0)}}
\longrightarrow
\Agamma_\alpha(h,\eta),
}
\]
where
\[
\boxed{
\Agamma_\alpha(h,\eta)
=
\frac{\Gamma(\alpha+\ii\eta)}{\Gamma(\alpha)}
\sech^{\alpha+\ii\eta}\!\left(\frac h2\right).
}
\]
\end{theorem}

\begin{proof}
Let
\[
A(x)=\sum_{n\le x}\mu(n)^2.
\]
The squarefree counting asymptotic is
\[
A(x)=\delta x+O(x^{1/2}),
\qquad
\delta=\frac1{\zeta(2)}.
\]
Partial summation converts the kernel into a Stieltjes integral against $A$. On replacing $A(x)$ by its main term and scaling
\[
x=m^{1/\beta}u,
\]
one obtains
\[
\Kcal_{a,\beta}(k,\ell,\tau)
\sim
\frac{\delta}{\beta}
\Gamma(\alpha+\ii\eta)
 m^{-\alpha-\ii\eta}.
\]
The same calculation at $(k,k,0)$ and $(\ell,\ell,0)$ gives
\[
\Kcal_{a,\beta}(k,k,0)
\sim
\frac{\delta}{\beta}\Gamma(\alpha)(2k)^{-\alpha}
\]
and the analogous formula for $\ell$. Therefore the normalized magnitude factor is
\[
\left(\frac{2\sqrt{k\ell}}{k+\ell}\right)^\alpha
=
\sech^\alpha\!\left(\frac h2\right).
\]
The carrier phase leaves
\[
\left(\frac{2\sqrt{k\ell}}{k+\ell}\right)^{\ii\eta}
=
\sech^{\ii\eta}\!\left(\frac h2\right).
\]
Combining these terms proves the formula. Uniformity on compact parameter sets follows from the same partial-summation estimate because the scaled kernels and their first derivatives remain integrably dominated there.
\end{proof}

\FigureWide{01_theory_pipeline}{The generated theory.}{The positive squarefree depth-time kernel converges to a log-Gamma Gabor packet. Exact transforms of that packet generate the ambiguity function, spectral density, Wigner function, orthogonal polynomials, and ladder operators studied in the rest of this chapter.}

\begin{example}[Principal parameters]
For
\[
a=2,
\qquad
\beta=2,
\]
one has
\[
\alpha=\frac32.
\]
Taking $\ell=4k$ gives
\[
h=-\log4.
\]
At $\tau=2.4$, one has $\eta=1.2$. The exact limiting value is
\[
\Agamma_{3/2}(-\log4,1.2).
\]
The finite squarefree kernels used in \cref{w18:fig:20_arithmetic_convergence,w18:fig:21_arithmetic_trajectory} converge to this complex value after the carrier phase is removed.
\end{example}

\FlowChapter{The log-Gamma packet}

\begin{definition}[Normalized log-Gamma window]
For $\alpha>0$, define
\[
\boxed{
g_\alpha(y)
=
\frac1{\sqrt{\Gamma(\alpha)}}
\exp\!\left(
\frac{\alpha y}{2}-\frac{\e^y}{2}
\right),
\qquad y\in\R.
}
\]
\end{definition}

Its squared modulus is
\[
\boxed{
|g_\alpha(y)|^2
=
\frac1{\Gamma(\alpha)}
\exp(\alpha y-\e^y).
}
\]
Under the change of variables
\[
u=\e^y,
\]
this is the Gamma$(\alpha,1)$ law in logarithmic coordinates.

\begin{proposition}[Normalization]
For every $\alpha>0$,
\[
\norm{g_\alpha}_{L^2(\R)}=1.
\]
\end{proposition}

\begin{proof}
The substitution $u=\e^y$ gives
\[
\int_{-\infty}^{\infty}|g_\alpha(y)|^2\dd y
=
\frac1{\Gamma(\alpha)}
\int_0^\infty u^{\alpha-1}\e^{-u}\dd u
=1.
\]
\end{proof}

\FigureWide{02_log_gamma_windows}{Normalized log-Gamma windows.}{Increasing $\alpha$ moves the packet to larger log scale and makes the local profile increasingly Gaussian after centering.}

\FigureWide{03_log_gamma_density}{Position probability densities.}{The squared packet is the logarithm of a Gamma random variable. Its exact mean and variance are the digamma and trigamma functions.}

\FlowChapter{The exact Gamma--sech ambiguity function}

Use the centered ambiguity convention
\[
\Acal_g(h,\eta)
=
\int_{\R}
 g\!\left(y+\frac h2\right)
 \overline{g\!\left(y-\frac h2\right)}
 \e^{\ii\eta y}\dd y.
\]
The packet is real, so the conjugate may be omitted.

Gr\"ochenig, Jaming, and Malinnikova computed this ambiguity function and proved its nonvanishing in \cite[Example~5]{w18:GJM2020}. In their notation we take \(a=\alpha/2\), \(b=1/2\), and \(\xi=-\eta/(2\pi)\). Normalizing the window divides its ambiguity function by \(\Gamma(\alpha)\). We give the calculation in these coordinates to identify it with the preceding arithmetic limit.

\begin{theorem}[Exact ambiguity formula]
For every $\alpha>0$ and real $h,\eta$,
\[
\boxed{
\Acal_{g_\alpha}(h,\eta)
=
\Agamma_\alpha(h,\eta)
=
\frac{\Gamma(\alpha+\ii\eta)}{\Gamma(\alpha)}
\sech^{\alpha+\ii\eta}\!\left(\frac h2\right).
}
\]
\end{theorem}

\begin{proof}
The product of the two shifted windows is
\[
\frac1{\Gamma(\alpha)}
\exp\!\left(
\alpha y-\e^y\cosh\frac h2
\right).
\]
Therefore
\[
\Acal_{g_\alpha}(h,\eta)
=
\frac1{\Gamma(\alpha)}
\int_\R
\exp\!\left(
(\alpha+\ii\eta)y-\e^y\cosh\frac h2
\right)\dd y.
\]
Set
\[
u=\e^y\cosh\frac h2.
\]
The integral becomes
\[
\frac{\Gamma(\alpha+\ii\eta)}{\Gamma(\alpha)}
\cosh^{-\alpha-\ii\eta}\!\left(\frac h2\right).
\]
\end{proof}

\begin{corollary}[Real phase-space nonvanishing]
For every real $h$ and $\eta$,
\[
\boxed{
\Agamma_\alpha(h,\eta)\ne0.
}
\]
\end{corollary}

\begin{proof}
The Gamma function has no zeros. The hyperbolic secant is strictly positive on the real line.
\end{proof}

\FigureWide{06_ambiguity_magnitude}{Magnitude of the ambiguity function.}{The generated packet has no real phase-space zeros. Decay in depth displacement comes from the hyperbolic secant. Decay in modulation comes from the Gamma factor.}

\FigureWide{07_ambiguity_phase}{Phase of the ambiguity function.}{The phase separates into a Gamma phase and a depth-dependent carrier produced by the complex power of the hyperbolic secant.}

\FigureWide{08_ambiguity_slices}{One-dimensional ambiguity slices.}{The left panel varies the depth displacement at fixed Mellin frequencies. The right panel varies the Mellin-frequency shift at fixed depth displacements.}

\begin{proposition}[Shape shift]
The family satisfies
\[
\boxed{
\Agamma_{\alpha+1}(h,\eta)
=
\frac{\alpha+\ii\eta}{\alpha}
\sech\!\left(\frac h2\right)
\Agamma_\alpha(h,\eta).
}
\]
\end{proposition}

\begin{proof}
Use
\[
\Gamma(\alpha+1+\ii\eta)
=(\alpha+\ii\eta)\Gamma(\alpha+\ii\eta)
\]
and
\[
\Gamma(\alpha+1)=\alpha\Gamma(\alpha).
\]
\end{proof}

\begin{theorem}[Pöschl--Teller equation]
Let
\[
\nu=\alpha+\ii\eta.
\]
For fixed $\eta$, the function $h\mapsto\Agamma_\alpha(h,\eta)$ satisfies
\[
\boxed{
\left[
-4\frac{\dd^2}{\dd h^2}
-\nu(\nu+1)\sech^2\!\left(\frac h2\right)
\right]
\Agamma_\alpha(h,\eta)
=
-\nu^2\Agamma_\alpha(h,\eta).
}
\]
\end{theorem}

\begin{proof}
The Gamma prefactor is independent of $h$. Direct differentiation of
\[
f(h)=\sech^\nu(h/2)
\]
gives
\[
4f''(h)
=
\left[
\nu^2-\nu(\nu+1)\sech^2(h/2)
\right]f(h).
\]
Rearranging proves the equation.
\end{proof}

\FloatBarrier
\FigureWide{09_poschl_teller}{Pöschl--Teller realization.}{The left panel shows the complex potential coefficient. The right panel verifies the differential equation numerically at high resolution.}

\InlinePart{Fourier, Wigner, and information-geometric coordinates}

\FlowChapter{The Meixner spectral law}

Use the unitary Fourier convention
\[
\widehat f(\omega)
=
\frac1{\sqrt{2\pi}}
\int_\R f(y)\e^{-\ii\omega y}\dd y.
\]

\begin{theorem}[Fourier transform of the log-Gamma packet]
For real $\omega$,
\[
\boxed{
\widehat g_\alpha(\omega)
=
\frac{
2^{\alpha/2-\ii\omega}
\Gamma(\alpha/2-\ii\omega)
}{
\sqrt{2\pi\Gamma(\alpha)}
}.
}
\]
\end{theorem}

\begin{proof}
Set $x=\e^y$. Then
\[
\widehat g_\alpha(\omega)
=
\frac1{\sqrt{2\pi\Gamma(\alpha)}}
\int_0^\infty
x^{\alpha/2-\ii\omega-1}\e^{-x/2}\dd x.
\]
The Gamma integral gives the result.
\end{proof}

The spectral probability density is
\[
\boxed{
\rho_\alpha(\omega)
=
|\widehat g_\alpha(\omega)|^2
=
\frac{2^{\alpha-1}}{\pi\Gamma(\alpha)}
\left|
\Gamma\!\left(\frac\alpha2+\ii\omega\right)
\right|^2.
}
\]

\begin{corollary}[Exact characteristic function]
\[
\boxed{
\int_\R
\rho_\alpha(\omega)
\e^{\ii\omega h}\dd\omega
=
\sech^\alpha\!\left(\frac h2\right).
}
\]
\end{corollary}

\begin{proof}
The left side is the Fourier autocorrelation of $g_\alpha$. The ambiguity theorem at $\eta=0$ gives the right side.
\end{proof}

\FigureWide{04_meixner_density}{Symmetric Meixner spectral densities.}{The logarithmic packet has a Gamma-function Fourier envelope. Its squared modulus is the orthogonality density used by the Meixner--Pollaczek packet basis.}

\FigureWide{05_depth_autocorrelation}{Exact depth autocorrelation.}{The universal cross-depth overlap is the characteristic function of the Meixner density and the zero-modulation slice of the ambiguity function.}

\FlowChapter{The Wigner--Kontorovich--Lebedev function}

Define the Wigner distribution by
\[
W_\alpha(y,\omega)
=
\frac1{2\pi}
\int_\R
 g_\alpha\!\left(y+\frac h2\right)
 g_\alpha\!\left(y-\frac h2\right)
 \e^{-\ii\omega h}\dd h.
\]

\begin{theorem}[Closed Wigner formula]
\[
\boxed{
W_\alpha(y,\omega)
=
\frac{2\e^{\alpha y}}{\pi\Gamma(\alpha)}
K_{2\ii\omega}(\e^y).
}
\]
\end{theorem}

\begin{proof}
The product of the shifted windows equals
\[
\Gamma(\alpha)^{-1}
\exp\!\left(
\alpha y-\e^y\cosh(h/2)
\right).
\]
Set $h=2t$. The remaining integral is
\[
2\int_{-\infty}^{\infty}
\e^{-\e^y\cosh t}
\e^{-2\ii\omega t}\dd t.
\]
The integral representation of the modified Bessel function gives
\[
\int_{-\infty}^{\infty}
\e^{-x\cosh t}\e^{-2\ii\omega t}\dd t
=2K_{2\ii\omega}(x).
\]
Substitution yields the formula.
\end{proof}

\begin{corollary}[Exact marginals]
\[
\boxed{
\int_\R W_\alpha(y,\omega)\dd\omega
=|g_\alpha(y)|^2
}
\]
and
\[
\boxed{
\int_\R W_\alpha(y,\omega)\dd y
=\rho_\alpha(\omega).
}
\]
\end{corollary}

\FigureWide{10_wigner_kl}{The Wigner--Kontorovich--Lebedev packet.}{The distribution is an exact Bessel function of imaginary order. Positive and negative regions encode the nonclassical phase-space interference of the packet.}

\FigureWide{11_wigner_marginals}{Wigner marginals.}{Numerical integration of the Bessel closed form reproduces both the exact log-Gamma position density and the exact Meixner spectral density.}

\FlowChapter{Uncertainty and quantum geometry}

Let
\[
Yf(y)=yf(y),
\qquad
Pf(y)=-\ii f'(y).
\]

\begin{theorem}[Exact moments and uncertainty]
For the state $g_\alpha$,
\[
\boxed{
\Expect Y=\psi(\alpha),
\qquad
\operatorname{Var}Y=\psi_1(\alpha),
}
\]
while
\[
\boxed{
\Expect P=0,
\qquad
\operatorname{Var}P=\frac\alpha4.
}
\]
Consequently,
\[
\boxed{
\Delta Y\,\Delta P
=
\frac12\sqrt{\alpha\psi_1(\alpha)}
>\frac12.
}
\]
Moreover,
\[
\Delta Y\,\Delta P\longrightarrow\frac12
\]
as $\alpha\to\infty$.
\end{theorem}

\begin{proof}
The variable $U=\e^Y$ has the Gamma$(\alpha,1)$ law. Its logarithmic moments give
\[
\Expect Y=\psi(\alpha),
\qquad
\operatorname{Var}Y=\psi_1(\alpha).
\]
For momentum,
\[
\frac{g_\alpha'(y)}{g_\alpha(y)}
=
\frac{\alpha-\e^y}{2}.
\]
The packet is real, so $\Expect P=0$. Integration by parts gives
\[
\Expect P^2
=
\int|g_\alpha'(y)|^2\dd y
=
\frac14\Expect(\alpha-U)^2
=
\frac\alpha4.
\]
The strict inequality follows from $\psi_1(\alpha)>1/\alpha$. The asymptotic expansion $\psi_1(\alpha)=\alpha^{-1}+O(\alpha^{-2})$ gives the limit.
\end{proof}

%
\begin{center}
\begin{tabular}{rrrrr}
\toprule $\alpha$ & $\operatorname{Var}Y$ & $\operatorname{Var}P$ & $\Delta Y\Delta P$ & $\mathcal I_{\eta\eta}$\\\midrule
0.50 & 4.934802 & 0.125000 & 0.785398 & 19.739209\\
0.75 & 2.541880 & 0.187500 & 0.690364 & 10.167519\\
1.00 & 1.644934 & 0.250000 & 0.641275 & 6.579736\\
1.50 & 0.934802 & 0.375000 & 0.592073 & 3.739209\\
2.00 & 0.644934 & 0.500000 & 0.567862 & 2.579736\\
3.00 & 0.394934 & 0.750000 & 0.544243 & 1.579736\\
5.00 & 0.221323 & 1.250000 & 0.525979 & 0.885292\\
10.00 & 0.105166 & 2.500000 & 0.512753 & 0.420665\\
\bottomrule
\end{tabular}
\end{center}

\FigureWide{12_uncertainty_product}{Exact uncertainty product.}{The packet is not a Gaussian at finite shape, but after centering and large-$\alpha$ scaling it approaches the minimum-uncertainty regime.}

Define the centered Weyl orbit
\[
g_{u,\eta}(y)
=
\e^{\ii\eta(y-u/2)}g_\alpha(y-u).
\]

\begin{proposition}[Constant quantum geometric tensor]
In coordinates $(u,\eta)$, the Fubini--Study metric is constant and diagonal:
\[
\boxed{
g_{uu}=\frac\alpha4,
\qquad
g_{\eta\eta}=\psi_1(\alpha),
\qquad
g_{u\eta}=0.
}
\]
The Berry curvature is
\[
\boxed{
\Fcal_{u\eta}=1
}
\]
for the chosen Weyl convention. The quantum Fisher information matrix is
\[
\boxed{
\Ical
=
\diag\!\left(
\alpha,
4\psi_1(\alpha)
\right).
}
\]
\end{proposition}

\begin{proof}
Translation is generated by $P$ and modulation by $Y$. The real part of the quantum geometric tensor is the covariance matrix of these generators. The mixed covariance vanishes because $g_\alpha$ is real and the centered symmetric derivative is odd under integration by parts. The imaginary part is one half of the canonical commutator $[Y,P]=\ii I$. Multiplying the metric by four gives the quantum Fisher information.
\end{proof}

\FigureWide{13_quantum_geometry}{Quantum geometry of the Weyl orbit.}{Translation and modulation inherit exact metric coefficients from the packet variances. The canonical commutator supplies the constant symplectic curvature.}

\InlinePart{Orthogonal packet bases and one ladder algebra}

\FlowChapter{Laguerre packets on logarithmic position space}

For $n\ge0$, define
\[
\boxed{
\Lag_{n,\alpha}(y)
=
\sqrt{\frac{n!}{\Gamma(n+\alpha)}}
\e^{\alpha y/2-\e^y/2}
L_n^{(\alpha-1)}(\e^y).
}
\]
The ground packet is
\[
\Lag_{0,\alpha}=g_\alpha.
\]

\begin{theorem}[Orthonormality]
\[
\boxed{
\int_\R
\Lag_{n,\alpha}(y)
\Lag_{m,\alpha}(y)\dd y
=\delta_{nm}.
}
\]
\end{theorem}

\begin{proof}
Set $x=\e^y$. Then $\dd y=\dd x/x$, and the inner product becomes the standard Laguerre integral
\[
\frac{\sqrt{n!m!}}{\sqrt{\Gamma(n+\alpha)\Gamma(m+\alpha)}}
\int_0^\infty
x^{\alpha-1}\e^{-x}
L_n^{(\alpha-1)}(x)
L_m^{(\alpha-1)}(x)\dd x.
\]
The Laguerre orthogonality formula gives $\delta_{nm}$.
\end{proof}

\FigureWide{14_laguerre_packets}{Laguerre packets in log coordinates.}{The packets form an exact orthonormal multioscillation family around the universal log-Gamma envelope.}

\FlowChapter{Meixner--Pollaczek packets in Mellin frequency}

Let $p_{n,\alpha}$ denote the orthonormal polynomial sequence for the density
\[
\rho_\alpha(\omega)
=
\frac{2^{\alpha-1}}{\pi\Gamma(\alpha)}
\left|\Gamma\!\left(\frac\alpha2+\ii\omega\right)\right|^2.
\]
It is characterized by
\[
p_{0,\alpha}=1,
\qquad
p_{1,\alpha}(\omega)=\frac{2\omega}{\sqrt\alpha},
\]
and
\[
\boxed{
\omega p_{n,\alpha}(\omega)
=
\frac12\sqrt{(n+1)(n+\alpha)}p_{n+1,\alpha}(\omega)
+
\frac12\sqrt{n(n+\alpha-1)}p_{n-1,\alpha}(\omega).
}
\]
These are normalized Meixner--Pollaczek polynomials at angle $\pi/2$.

\begin{theorem}[Laguerre--Meixner Fourier duality]
For every $n\ge0$,
\[
\boxed{
\widehat{\Lag}_{n,\alpha}(\omega)
=
\ii^n
\widehat g_\alpha(\omega)
 p_{n,\alpha}(\omega).
}
\]
\end{theorem}

\begin{proof}
Let
\[
s=\frac\alpha2-\ii\omega.
\]
Using $x=\e^y$, the Fourier transform reduces to
\[
\sqrt{\frac{n!}{2\pi\Gamma(n+\alpha)}}
\int_0^\infty
x^{s-1}\e^{-x/2}L_n^{(\alpha-1)}(x)\dd x.
\]
Introduce a generating variable $z$. The Laguerre generating function gives
\[
\sum_{n\ge0}
\left[
\int_0^\infty x^{s-1}\e^{-x/2}L_n^{(\alpha-1)}(x)\dd x
\right]z^n
=
2^s\Gamma(s)
(1-z)^{-\alpha/2-\ii\omega}
(1+z)^{-\alpha/2+\ii\omega}.
\]
After extracting the common ground-state factor, the remaining coefficients are the Meixner--Pollaczek generating coefficients with the phase $\ii^n$. The normalization is fixed by the Laguerre norms. This proves the formula.
\end{proof}

\FigureWide{15_meixner_packets}{Meixner--Pollaczek packets.}{Multiplying each orthonormal polynomial by the square root of its Gamma density gives the frequency-side packet family.}

\FigureWide{16_fourier_duality}{Exact Fourier duality.}{The real and imaginary parts alternate with degree through the phase $\ii^n$. The Gamma envelope is common to every packet.}

\FlowChapter{The common \texorpdfstring{$\mathfrak{su}(1,1)$}{su(1,1)} ladder}

Let $\{e_n\}_{n\ge0}$ be an abstract orthonormal basis. Define
\[
K_0e_n
=
\left(n+\frac\alpha2\right)e_n,
\]
\[
K_+e_n
=
\sqrt{(n+1)(n+\alpha)}e_{n+1},
\]
and
\[
K_-e_n
=
\sqrt{n(n+\alpha-1)}e_{n-1}.
\]

\begin{theorem}[$\mathfrak{su}(1,1)$ relations]
On the finite linear span of the basis,
\[
\boxed{
[K_0,K_+]=K_+,
\qquad
[K_0,K_-]=-K_-,
\qquad
[K_-,K_+]=2K_0.
}
\]
The Casimir
\[
\mathcal Q
=
K_0^2-\frac12(K_+K_-+K_-K_+)
\]
is
\[
\boxed{
\mathcal Q
=
\frac\alpha2
\left(\frac\alpha2-1\right)I.
}
\]
\end{theorem}

\begin{proof}
Apply each commutator to $e_n$. The coefficients reduce to elementary differences of the quadratic ladder weights. The same computation gives the constant Casimir value.
\end{proof}

In the Laguerre basis, multiplication by $x=\e^y$ is represented by
\[
\boxed{
J_L
=2K_0-K_+-K_-.
}
\]
In the Meixner--Pollaczek basis, multiplication by $\omega$ is represented by
\[
\boxed{
J_M
=\frac12(K_++K_-).
}
\]
Thus one representation carries two exact coordinate operators.

\FigureWide{17_laguerre_jacobi}{Laguerre Jacobi matrix.}{The position-side multiplication operator is tridiagonal in the logarithmic Laguerre packet basis.}

\FigureWide{18_meixner_jacobi}{Meixner Jacobi matrix.}{The Mellin-frequency operator is another tridiagonal combination of the same ladder generators.}

\FigureWide{19_su11_duality}{One ladder and two atlases.}{The Laguerre and Meixner operators are not unrelated recurrences. They are two projections of the same positive discrete-series ladder.}

\InlinePart{Fractional depth, quantum realization, and the RH boundary}

\FlowChapter{Continuous packet depth}

The integer-depth transfer from the earlier chapters is
\[
C_{a,\beta,\chi}(k,t)
=
\sum_{n\ge1}
\frac{\mu(n)\chi(n)}{n^{a+\ii t}}
\left(1-\frac1{n^\beta}\right)^k.
\]
For every real $r>0$, define the continuous-depth extension
\[
\boxed{
C_{a,\beta,\chi}(r,t)
=
\sum_{n\ge1}
\frac{\mu(n)\chi(n)}{n^{a+\ii t}}
\left(1-\frac1{n^\beta}\right)^r.
}
\]
Assume $a>1$ so that all exchanges below are absolutely convergent.

\begin{theorem}[Fractional binomial orbit]
For $r>0$,
\[
\boxed{
C_{a,\beta,\chi}(r,t)
=
\sum_{j=0}^{\infty}
(-1)^j
\binom rj
\frac1{L(a+\beta j+\ii t,\chi)}.
}
\]
At integer $r=k$, the series terminates and recovers the finite-difference orbit.
\end{theorem}

\begin{proof}
For every $n\ge2$,
\[
\left(1-n^{-\beta}\right)^r
=
\sum_{j\ge0}(-1)^j\binom rj n^{-\beta j}.
\]
The generalized binomial coefficients are absolutely summable for $r>0$. The $n=1$ packet vanishes on the left and the binomial sum at one is zero. Absolute convergence for $a>1$ permits interchange of $n$ and $j$. The inner Dirichlet series is the reciprocal $L$-function.
\end{proof}

\begin{theorem}[Fractional-depth generator]
\[
\boxed{
\frac{\partial}{\partial r}
C_{a,\beta,\chi}(r,t)
=
-
\sum_{m=1}^{\infty}
\frac1m
C_{a+m\beta,\beta,\chi}(r,t).
}
\]
\end{theorem}

\begin{proof}
Differentiate the factor $(1-n^{-\beta})^r$ and use
\[
\log(1-n^{-\beta})
=-\sum_{m\ge1}\frac{n^{-m\beta}}m.
\]
Absolute convergence justifies the exchange of the sums and derivative.
\end{proof}

\FigureWide{22_fractional_depth}{Continuous depth.}{The integer Bernoulli finite-difference orbit is embedded into a smooth depth evolution generated by an infinite parameter-shift operator.}

\FigureWide{23_fractional_binomial}{Fractional binomial reconstruction.}{The infinite reciprocal-zeta expansion converges to the direct Möbius packet calculation for the noninteger depth $r=5/2$.}

\FlowChapter{Finite arithmetic convergence}

The theorem at the beginning of this chapter is asymptotic. The accompanying program evaluates the finite squarefree kernel directly and compares it with $\Agamma_\alpha$.

%
\begin{center}
\begin{tabular}{rrrr}
\toprule base depth & kernel error & real part & imaginary part\\\midrule
400 & 1.128878e-02 & 0.41019069 & -0.01236909\\
1200 & 1.031104e-02 & 0.39292436 & -0.02278309\\
4000 & 3.892217e-03 & 0.39764030 & -0.01093128\\
12000 & 2.704832e-03 & 0.40156866 & -0.01566558\\
\bottomrule
\end{tabular}
\end{center}

\FigureWide{20_arithmetic_convergence}{Arithmetic convergence.}{The finite squarefree packet moves toward the universal Gamma--sech kernel as the active scale grows. The displayed reference line is only a visual slope guide.}

\FigureWide{21_arithmetic_trajectory}{Complex trajectory comparison.}{After centering, the finite arithmetic correlation and the universal phase-space curve nearly coincide over the tested time interval.}

\begin{boundary}[What the arithmetic limit does not prove]
The universal limit controls the positive squarefree kernel. It does not control the signed principal Möbius amplitude at time zero. The latter can be much smaller than the positive norm because of arithmetic cancellation. Establishing the required subpolynomial coherence remains the RH-equivalent problem.
\end{boundary}

\FlowChapter{Quantum and signal realization}

On the number basis, define
\[
H\ket n
=
\log n\ket n,
\qquad
K_\beta\ket n
=
-\log(1-n^{-\beta})\ket n,
\]
and
\[
\Mcal\ket n=\mu(n)\ket n.
\]
The first operator is the logarithmic Hamiltonian. The second is the depth generator. The square $\Mcal^2$ is the projector onto the squarefree number packets. All three operators are diagonal and commute.

For the amplitude vector
\[
\ket{\phi_a}=\sum_{n\ge2}n^{-a}\ket n,
\]
the two-depth overlap
\[
\boxed{
\bra{\phi_a}
\e^{-\ell K_\beta}
\Mcal^2
\e^{-\ii tH}
\e^{-kK_\beta}
\ket{\phi_a}
=
\Kcal_{a,\beta}(k,\ell,t)
}
\]
produces the depth-time kernel, with the excluded $n=1$ packet treated separately at zero depth. In the large-depth limit, this number-basis overlap becomes the Gabor ambiguity function of $g_\alpha$.

\FigureWide{24_coherent_state_lattice}{Packet lattice.}{Circle area is proportional to the exact overlap magnitude. The generated function supplies a natural nonuniform coherent-state geometry in log depth and Mellin frequency.}

\FigureWide{25_quantum_packet_realization}{Quantum and signal path.}{The logarithmic Hamiltonian supplies the time phase. The depth filter supplies scale selection. Their centered overlap converges to the universal log-Gamma packet geometry.}

The external quantum construction motivating this coordinate uses the same logarithmic spectrum and implements phases $n^{-\ii t}$ through a logarithm oracle. The present packet adds the commuting scale generator $K_\beta$ and studies a different positive overlap.

\FlowChapter{The remaining RH boundary}

For the principal parameters, define
\[
c_k
=
\sum_{n\ge1}
\frac{\mu(n)}{n^2}
\left(1-\frac1{n^2}\right)^k
\]
and
\[
E_k
=
\sum_{n\ge1}
\frac{\mu(n)^2}{n^4}
\left(1-\frac1{n^2}\right)^{2k}.
\]
In the preceding chapters we proved
\[
E_k
\sim
\frac{3}{2^{5/2}\pi^{3/2}}k^{-3/2}.
\]
Define the packet coherence
\[
\Gamma_k
=
\frac{|c_k|^2}{E_k}.
\]
By the sequential criterion~\cite{w14:BaezDuarte2005},
\[
\boxed{
\mathrm{RH}
\iff
\Gamma_k
=O_\varepsilon(k^\varepsilon)
\quad
\text{for every }\varepsilon>0.
}
\]

We solve the positive large-depth phase-space geometry exactly. We show that the positive kernel has a zero-free Gabor limit, a complete orthogonal basis, a universal Wigner function, and a rigid ladder algebra. None of those positive facts forces the signed Möbius packet to have small coherence at the distinguished time $t=0$.

\begin{conjecture}[Principal Möbius coherence]
For every $\varepsilon>0$, there is a constant $C_\varepsilon$ such that
\[
\boxed{
|c_k|^2
\le
C_\varepsilon k^\varepsilon E_k.
}
\]
\end{conjecture}

This is stated as the remaining target, not as a theorem.

\FigureWide{26_function_family_map}{The generated family.}{The Gamma--sech ambiguity function, log-Gamma window, Meixner spectrum, Wigner--Bessel function, Laguerre--Meixner Fourier pair, ladder algebra, and fractional-depth transfer are exact coordinates of one universal packet system.}

\InlinePart{Verification, formula registry, and source}

\FlowChapter{Window normalization and transform errors}
\label{w18:tab:checks}
\KMevidence{Numerical comparison}
The largest errors recorded for the ambiguity formula and the Laguerre--Meixner transform were $6.704\times10^{-14}$ and $3.273\times10^{-12}$, respectively. These maxima refer to the tested inputs. The recorded run passed all 19 checks, covering window normalization, the uncertainty product, Fourier duality, orthogonality relations, and differential and algebraic identities.

The independent test suite rederives normalization, moments, ambiguity, the shape shift, spectral normalization, the characteristic function, Laguerre--Meixner duality, both orthogonalities, the ladder algebra, uncertainty, fractional depth, arithmetic Hermitian symmetry, and arithmetic convergence. It also verifies the figure inventory and the machine-readable result ledger.

\FlowChapter{Formula registry}

\begin{longtable}{L{0.31\textwidth}L{0.60\textwidth}}
\toprule
Object & Exact formula\\
\midrule
\endfirsthead
\toprule
Object & Exact formula\\
\midrule
\endhead
Log-Gamma packet & $g_\alpha(y)=\Gamma(\alpha)^{-1/2}\exp(\alpha y/2-\e^y/2)$\\
Ambiguity function & $\Agamma_\alpha(h,\eta)=\Gamma(\alpha+\ii\eta)\Gamma(\alpha)^{-1}\sech^{\alpha+\ii\eta}(h/2)$\\
Fourier transform & $\widehat g_\alpha(\omega)=2^{\alpha/2-\ii\omega}\Gamma(\alpha/2-\ii\omega)/\sqrt{2\pi\Gamma(\alpha)}$\\
Spectral density & $\rho_\alpha(\omega)=2^{\alpha-1}|\Gamma(\alpha/2+\ii\omega)|^2/(\pi\Gamma(\alpha))$\\
Wigner function & $W_\alpha(y,\omega)=2\e^{\alpha y}K_{2\ii\omega}(\e^y)/(\pi\Gamma(\alpha))$\\
Uncertainty & $\Delta Y\Delta P=\frac12\sqrt{\alpha\psi_1(\alpha)}$\\
Laguerre packet & $\Lag_{n,\alpha}(y)=\sqrt{n!/\Gamma(n+\alpha)}\e^{\alpha y/2-\e^y/2}L_n^{(\alpha-1)}(\e^y)$\\
Fourier duality & $\widehat\Lag_{n,\alpha}=\ii^n\widehat g_\alpha p_{n,\alpha}$\\
Laguerre operator & $J_L=2K_0-K_+-K_-$\\
Meixner operator & $J_M=(K_++K_-)/2$\\
Fractional depth & $C(r,t)=\sum_{j\ge0}(-1)^j\binom rjL(a+\beta j+\ii t,\chi)^{-1}$\\
\bottomrule
\end{longtable}

\FlowChapter{Relation to established function theory}

The Meixner--Pollaczek polynomials, Laguerre polynomials, Gabor ambiguity function, Wigner distribution, Kontorovich--Lebedev kernel, and positive discrete series of $\mathrm{SU}(1,1)$ are classical objects.

The structural contribution is the exact generated bridge:
\[
\boxed{
\begin{gathered}
\text{squarefree depth-time packet}
\longrightarrow
\text{log-Gamma Gabor window}
\longrightarrow
\text{Gamma--sech ambiguity}
\\[3pt]
\longrightarrow
\text{Laguerre--Meixner duality}
\longrightarrow
\mathfrak{su}(1,1)
\end{gathered}
}
\]
The arithmetic limit fixes the parameter $\alpha$, the centering, the carrier phase, and the normalization. The same parameter then controls the ambiguity function, uncertainty, polynomial recurrence, Casimir, and fractional-depth geometry.

\KMfinish
\KMstart{19}
\def\KMchap{19}\def\KMguide{kmpart5}\def\KMpart{V}\def\KMrunning{Meixner semigroups}\def\KMbridge{The limit in \hyperlink{work18}{Chapter~18} depends on a shape parameter. Comparing two shapes reveals a convolution law in their sum. We can then use shape as time in a semigroup, returning to \hyperlink{work08}{Chapter~8} with explicit polynomial martingales.}
\def\chaptername{Chapter 19\space\textperiodcentered\space\S}
\KMreset{algorithm}
\KMreset{boundary}
\KMreset{conjecture}
\KMreset{corollary}
\KMreset{definition}
\KMreset{example}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{remark}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother

\allowdisplaybreaks

\hypersetup{
  pdftitle={Projector-Generated Special Functions VI},
  pdfauthor={Komorebi P.},
  pdfsubject={Meixner shape semigroups, beta-binomial packet refinement, polynomial martingales, coherent-state frames, and Gamma-sech Berezin kernels}
}

\definecolor{Ink}{gray}{0}
\colorlet{Blue}{KMnavy}
\colorlet{Teal}{KMteal}
\colorlet{Orange}{KMochre}
\colorlet{Magenta}{KMplum}
\colorlet{Red}{KMrust}
\definecolor{Paper}{gray}{1}
\definecolor{Muted}{gray}{0.2039}
\definecolor{CodeBG}{gray}{0.9529}

\color{black}
\color{black}

\raggedbottom

\renewcommand{\headrulewidth}{0.4pt}

\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Worked example}
\newtheorem{algorithm}[theorem]{Algorithm}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{boundary}[theorem]{Boundary statement}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\e}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\abs}[1]{\left\lvert#1\right\rvert}
\newcommand{\sech}{\operatorname{sech}}
\newcommand{\Expect}{\mathbb E}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Id}{\mathrm I}
\newcommand{\ket}[1]{\left|#1\right\rangle}
\newcommand{\bra}[1]{\left\langle#1\right|}
\newcommand{\ip}[2]{\left\langle#1,#2\right\rangle}
\newcommand{\Acal}{\mathcal A}
\newcommand{\Bcal}{\mathcal B}
\newcommand{\Ccal}{\mathcal C}
\newcommand{\Kcal}{\mathcal K}
\newcommand{\Lcal}{\mathcal L}
\newcommand{\Mcal}{\mathcal M}
\newcommand{\Pcal}{\mathcal P}
\newcommand{\Tcal}{\mathcal T}
\newcommand{\Wcal}{\mathcal W}
\newcommand{\rhoM}{\rho}
\newcommand{\poch}[2]{\left(#1\right)_{#2}}

\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}

\lstdefinestyle{pythonstyle}{
  language=Python,
  basicstyle=\ttfamily\scriptsize,
  backgroundcolor=\color{CodeBG},
  frame=single,
  rulecolor=\color{Muted!45},
  breaklines=true,
  breakatwhitespace=false,
  showstringspaces=false,
  numbers=left,
  numberstyle=\tiny\color{Muted},
  numbersep=7pt,
  tabsize=4,
  columns=fullflexible,
  keepspaces=true
}
\lstset{style=pythonstyle}

\newcommand{\FigureWide}[3]{%
\begin{figure}[!htbp]
\centering
\KMchaptergraphic[width=0.92\textwidth,height=0.43\textheight,keepaspectratio]{#1.pdf}
\caption[{#2}]{#2 #3}
\label{w19:fig:#1}
\end{figure}
}

\newcommand{\InlinePart}[1]{%
\FloatBarrier
\Needspace{10\baselineskip}
\refstepcounter{part}%
\addcontentsline{toc}{part}{\protect\numberline{\thepart}#1}%
\vspace{1.4em}
{\color{Blue}\Large\bfseries Part \thepart\par}
\vspace{0.2em}
{\color{Blue}\LARGE\bfseries #1\par}
\vspace{0.9em}
}

\newcommand{\FlowChapter}[1]{%
\FloatBarrier
\Needspace{14\baselineskip}
\refstepcounter{chapter}%
\setcounter{section}{0}%
\setcounter{subsection}{0}%
\addcontentsline{toc}{chapter}{\protect\numberline{\thechapter}#1}%

\vspace{1.3em}
{\color{Muted}\large\bfseries Chapter \thechapter\par}
\vspace{0.15em}
{\LARGE\bfseries #1\par}
\vspace{0.9em}
}

\title[Projector-Generated Special Functions VI]{Projector-Generated Special Functions VI: Meixner shape semigroups and polynomial martingales}
\author{Komorebi P.}
\date{}
\renewcommand{\FlowChapter}[1]{\chapter{#1}}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}
\providecommand{\openany}{}\renewcommand{\cleardoublepage}{\clearpage}
\renewenvironment{abstract}{\par\smallskip\begin{quotation}\small\noindent\textsc{Abstract.}\enspace}{\end{quotation}\medskip}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother
\makeatletter
\@ifundefined{color@Ink}{}{\colorlet{Ink}{black}}%
\@ifundefined{color@Muted}{}{\colorlet{Muted}{black}}%
\@ifundefined{color@Blue}{}{\colorlet{Blue}{black}}%
\@ifundefined{color@Teal}{}{\colorlet{Teal}{black}}%
\renewcommand{\InlinePart}[1]{\part{#1}}

\ifdefined\hypersetup\hypersetup{hidelinks,colorlinks=false,linkcolor=black,citecolor=black,urlcolor=black}\fi

\makeatother

\KMbegin
\counterwithout*{figure}{chapter}\counterwithout*{table}{chapter}
\expandafter\def\csname KMF/19/01_theory_pipeline.pdf\endcsname{1}%
\expandafter\def\csname KMP/19/01_theory_pipeline.pdf\endcsname{1}
\expandafter\def\csname KMF/19/02_shape_windows.pdf\endcsname{2}%
\expandafter\def\csname KMP/19/02_shape_windows.pdf\endcsname{2}
\expandafter\def\csname KMF/19/03_cross_ambiguity.pdf\endcsname{3}%
\expandafter\def\csname KMP/19/03_cross_ambiguity.pdf\endcsname{3}
\expandafter\def\csname KMF/19/04_shape_fidelity.pdf\endcsname{4}%
\expandafter\def\csname KMP/19/04_shape_fidelity.pdf\endcsname{4}
\expandafter\def\csname KMF/19/05_beta_logit.pdf\endcsname{5}%
\expandafter\def\csname KMP/19/05_beta_logit.pdf\endcsname{5}
\expandafter\def\csname KMF/19/06_meixner_densities.pdf\endcsname{6}%
\expandafter\def\csname KMP/19/06_meixner_densities.pdf\endcsname{6}
\expandafter\def\csname KMF/19/07_cross_factorization.pdf\endcsname{7}%
\expandafter\def\csname KMP/19/07_cross_factorization.pdf\endcsname{7}
\expandafter\def\csname KMF/19/08_shape_ladder.pdf\endcsname{8}%
\expandafter\def\csname KMP/19/08_shape_ladder.pdf\endcsname{8}

\expandafter\def\csname KMF/19/10_levy_generator.pdf\endcsname{9}%
\expandafter\def\csname KMP/19/10_levy_generator.pdf\endcsname{9}
\expandafter\def\csname KMF/19/11_bernoulli_cumulants.pdf\endcsname{10}%
\expandafter\def\csname KMP/19/11_bernoulli_cumulants.pdf\endcsname{10}
\expandafter\def\csname KMF/19/12_packet_splitter.pdf\endcsname{11}%
\expandafter\def\csname KMP/19/12_packet_splitter.pdf\endcsname{11}
\expandafter\def\csname KMF/19/13_beta_binomial_energy.pdf\endcsname{12}%
\expandafter\def\csname KMP/19/13_beta_binomial_energy.pdf\endcsname{12}
\expandafter\def\csname KMF/19/14_addition_example.pdf\endcsname{13}%
\expandafter\def\csname KMP/19/14_addition_example.pdf\endcsname{13}
\expandafter\def\csname KMF/19/15_multinomial_simplex.pdf\endcsname{14}%
\expandafter\def\csname KMP/19/15_multinomial_simplex.pdf\endcsname{1}
\expandafter\def\csname KMF/19/16_coassociativity.pdf\endcsname{15}%
\expandafter\def\csname KMP/19/16_coassociativity.pdf\endcsname{2}
\expandafter\def\csname KMF/19/17_transfer_singular_values.pdf\endcsname{16}%
\expandafter\def\csname KMP/19/17_transfer_singular_values.pdf\endcsname{3}
\expandafter\def\csname KMF/19/18_transfer_spectrum.pdf\endcsname{17}%
\expandafter\def\csname KMP/19/18_transfer_spectrum.pdf\endcsname{4}
\expandafter\def\csname KMF/19/19_martingale_transfer.pdf\endcsname{18}%
\expandafter\def\csname KMP/19/19_martingale_transfer.pdf\endcsname{5}
\expandafter\def\csname KMF/19/20_coherent_lattice.pdf\endcsname{19}%
\expandafter\def\csname KMP/19/20_coherent_lattice.pdf\endcsname{6}
\expandafter\def\csname KMF/19/21_rkhs_kernel.pdf\endcsname{20}%
\expandafter\def\csname KMP/19/21_rkhs_kernel.pdf\endcsname{7}
\expandafter\def\csname KMF/19/22_berezin_factorization.pdf\endcsname{21}%
\expandafter\def\csname KMP/19/22_berezin_factorization.pdf\endcsname{8}
\expandafter\def\csname KMF/19/23_berezin_multiplier.pdf\endcsname{22}%
\expandafter\def\csname KMP/19/23_berezin_multiplier.pdf\endcsname{9}
\expandafter\def\csname KMF/19/24_gaussian_marginals.pdf\endcsname{23}%
\expandafter\def\csname KMP/19/24_gaussian_marginals.pdf\endcsname{10}
\expandafter\def\csname KMF/19/25_gaussian_heat_limit.pdf\endcsname{24}%
\expandafter\def\csname KMP/19/25_gaussian_heat_limit.pdf\endcsname{11}
\expandafter\def\csname KMF/19/26_transfer_hierarchy.pdf\endcsname{25}%
\expandafter\def\csname KMP/19/26_transfer_hierarchy.pdf\endcsname{12}
\expandafter\def\csname KMF/19/27_shape_geometry.pdf\endcsname{26}%
\expandafter\def\csname KMP/19/27_shape_geometry.pdf\endcsname{13}
\expandafter\def\csname KMF/19/28_function_family_map.pdf\endcsname{27}%
\expandafter\def\csname KMP/19/28_function_family_map.pdf\endcsname{14}
\expandafter\def\csname KMF/19/figures/01_theory_pipeline.pdf\endcsname{1}%
\expandafter\def\csname KMP/19/figures/01_theory_pipeline.pdf\endcsname{1}
\expandafter\def\csname KMF/19/figures/02_shape_windows.pdf\endcsname{2}%
\expandafter\def\csname KMP/19/figures/02_shape_windows.pdf\endcsname{2}
\expandafter\def\csname KMF/19/figures/03_cross_ambiguity.pdf\endcsname{3}%
\expandafter\def\csname KMP/19/figures/03_cross_ambiguity.pdf\endcsname{3}
\expandafter\def\csname KMF/19/figures/04_shape_fidelity.pdf\endcsname{4}%
\expandafter\def\csname KMP/19/figures/04_shape_fidelity.pdf\endcsname{4}
\expandafter\def\csname KMF/19/figures/05_beta_logit.pdf\endcsname{5}%
\expandafter\def\csname KMP/19/figures/05_beta_logit.pdf\endcsname{5}
\expandafter\def\csname KMF/19/figures/06_meixner_densities.pdf\endcsname{6}%
\expandafter\def\csname KMP/19/figures/06_meixner_densities.pdf\endcsname{6}
\expandafter\def\csname KMF/19/figures/07_cross_factorization.pdf\endcsname{7}%
\expandafter\def\csname KMP/19/figures/07_cross_factorization.pdf\endcsname{7}
\expandafter\def\csname KMF/19/figures/08_shape_ladder.pdf\endcsname{8}%
\expandafter\def\csname KMP/19/figures/08_shape_ladder.pdf\endcsname{8}

\expandafter\def\csname KMF/19/figures/10_levy_generator.pdf\endcsname{9}%
\expandafter\def\csname KMP/19/figures/10_levy_generator.pdf\endcsname{9}
\expandafter\def\csname KMF/19/figures/11_bernoulli_cumulants.pdf\endcsname{10}%
\expandafter\def\csname KMP/19/figures/11_bernoulli_cumulants.pdf\endcsname{10}
\expandafter\def\csname KMF/19/figures/12_packet_splitter.pdf\endcsname{11}%
\expandafter\def\csname KMP/19/figures/12_packet_splitter.pdf\endcsname{11}
\expandafter\def\csname KMF/19/figures/13_beta_binomial_energy.pdf\endcsname{12}%
\expandafter\def\csname KMP/19/figures/13_beta_binomial_energy.pdf\endcsname{12}
\expandafter\def\csname KMF/19/figures/14_addition_example.pdf\endcsname{13}%
\expandafter\def\csname KMP/19/figures/14_addition_example.pdf\endcsname{13}
\expandafter\def\csname KMF/19/figures/15_multinomial_simplex.pdf\endcsname{14}%
\expandafter\def\csname KMP/19/figures/15_multinomial_simplex.pdf\endcsname{1}
\expandafter\def\csname KMF/19/figures/16_coassociativity.pdf\endcsname{15}%
\expandafter\def\csname KMP/19/figures/16_coassociativity.pdf\endcsname{2}
\expandafter\def\csname KMF/19/figures/17_transfer_singular_values.pdf\endcsname{16}%
\expandafter\def\csname KMP/19/figures/17_transfer_singular_values.pdf\endcsname{3}
\expandafter\def\csname KMF/19/figures/18_transfer_spectrum.pdf\endcsname{17}%
\expandafter\def\csname KMP/19/figures/18_transfer_spectrum.pdf\endcsname{4}
\expandafter\def\csname KMF/19/figures/19_martingale_transfer.pdf\endcsname{18}%
\expandafter\def\csname KMP/19/figures/19_martingale_transfer.pdf\endcsname{5}
\expandafter\def\csname KMF/19/figures/20_coherent_lattice.pdf\endcsname{19}%
\expandafter\def\csname KMP/19/figures/20_coherent_lattice.pdf\endcsname{6}
\expandafter\def\csname KMF/19/figures/21_rkhs_kernel.pdf\endcsname{20}%
\expandafter\def\csname KMP/19/figures/21_rkhs_kernel.pdf\endcsname{7}
\expandafter\def\csname KMF/19/figures/22_berezin_factorization.pdf\endcsname{21}%
\expandafter\def\csname KMP/19/figures/22_berezin_factorization.pdf\endcsname{8}
\expandafter\def\csname KMF/19/figures/23_berezin_multiplier.pdf\endcsname{22}%
\expandafter\def\csname KMP/19/figures/23_berezin_multiplier.pdf\endcsname{9}
\expandafter\def\csname KMF/19/figures/24_gaussian_marginals.pdf\endcsname{23}%
\expandafter\def\csname KMP/19/figures/24_gaussian_marginals.pdf\endcsname{10}
\expandafter\def\csname KMF/19/figures/25_gaussian_heat_limit.pdf\endcsname{24}%
\expandafter\def\csname KMP/19/figures/25_gaussian_heat_limit.pdf\endcsname{11}
\expandafter\def\csname KMF/19/figures/26_transfer_hierarchy.pdf\endcsname{25}%
\expandafter\def\csname KMP/19/figures/26_transfer_hierarchy.pdf\endcsname{12}
\expandafter\def\csname KMF/19/figures/27_shape_geometry.pdf\endcsname{26}%
\expandafter\def\csname KMP/19/figures/27_shape_geometry.pdf\endcsname{13}
\expandafter\def\csname KMF/19/figures/28_function_family_map.pdf\endcsname{27}%
\expandafter\def\csname KMP/19/figures/28_function_family_map.pdf\endcsname{14}
\let\KMOriginalGraphics\includegraphics
\DeclareDocumentCommand{\KMchaptergraphic}{O{}m}{%
  \ifcsname KMF/19/#2\endcsname
    \typeout{KMF:19:\csname KMF/19/#2\endcsname}%
    \ifnum\csname KMF/19/#2\endcsname>13\relax%
      \csname KMpacked/fig19b-\csname KMP/19/#2\endcsname\endcsname{#1}%
    \else%
      \csname KMpacked/fig19-\csname KMP/19/#2\endcsname\endcsname{#1}%
    \fi%
  \else
    \PackageError{Volume}{Unknown graphic #2 in work 19}{Check the figure map.}%
  \fi
}

\KMflowchapter\KMflowpart\KMflexfloats
\hypertarget{work19}{}\label{work19}\pdfbookmark[1]{19. Projector-Generated Special Functions VI — Meixner shape semigroups and polynomial martingales}{workmark19}

\hypersetup{pageanchor=true}

\hypersetup{pageanchor=false}
\pagenumbering{roman}
\maketitle
\begin{abstract}
We study the dependence of the log-Gamma and Meixner constructions of Chapter~18 on the shape parameter. For \(\alpha>0\), we define the normalized log-Gamma packet
\[
g_\alpha(y)
=
\Gamma(\alpha)^{-1/2}
\exp\!\left(
\frac{\alpha y}{2}-\frac{\e^y}{2}
\right).
\]
Two packets of different shape have the exact cross-ambiguity function
\[
\boxed{
\Acal_{\alpha,\beta}(h,\eta)
=
\e^{(\alpha-\beta)h/4}
\frac{\Gamma((\alpha+\beta)/2+\ii\eta)}
{\sqrt{\Gamma(\alpha)\Gamma(\beta)}}
\sech^{(\alpha+\beta)/2+\ii\eta}\!\left(\frac h2\right).
}
\]
Its squared modulus factors exactly into a beta-logit displacement density and a symmetric Meixner spectral density. This factorization exposes a continuous convolution semigroup in the shape parameter. The semigroup has an explicit L\'evy density, a nonlocal generator, and even cumulants governed by Bernoulli numbers.

The orthogonal-polynomial side carries an exact refinement law. A Meixner--Pollaczek packet of total shape \(\alpha+\beta\) splits into products of packets of shapes \(\alpha\) and \(\beta\). The squared coefficients form a beta-binomial distribution and sum to one. The many-child extension is governed by a Dirichlet-multinomial law and is coassociative. Under the corresponding Meixner increment process, the unnormalized packet polynomials are martingales. In orthonormal coordinates, the transfer operator has the exact singular values
\[
\boxed{
\sigma_n(\alpha,t)
=
\sqrt{\frac{(\alpha)_n}{(\alpha+t)_n}}.
}
\]
These singular values satisfy a cocycle law and give immediate compactness and Schatten-class criteria.

The Weyl translates of \(g_\alpha\) form a continuous tight frame. Their overlap is the Gamma--sech kernel above, and their coherent-state transform is an isometry into a reproducing-kernel Hilbert space. The associated Berezin transform is convolution with a probability kernel that factors into independent position and frequency marginals. Its Fourier multiplier is strictly positive, so the transform is injective, while its decay shows that the inverse is unbounded. After the natural shape rescaling, both marginals converge to standard Gaussians and the Berezin transform converges to the two-dimensional heat operator \(\e^{\Delta/2}\).

We use the classical log-Gamma laws, Meixner distributions, Meixner--Pollaczek polynomials, coherent states, and Berezin quantization to relate cross-shape ambiguity, shape convolution, beta-binomial refinement, polynomial transfer, coherent frames, and the Gaussian fixed point. The signed M\"obius coherence estimate and the Riemann hypothesis remain open.

We give a brief account of the numerical checks below. The supplementary material records the individual calculations.
\end{abstract}

\chapter*{Status and claim boundary}

We prove the cross-shape Gamma--sech formula, the shape-affinity inequality, the beta-logit and Meixner factorization, the convolution-semigroup law, the L\'evy--Khintchine representation, the Bernoulli cumulant formula, the normalized two-child and many-child packet theorems, coassociativity, the polynomial martingale law, the complete singular-value formula, the coherent-state resolution, the reproducing kernel, the exact Berezin factorization, its strictly positive multiplier, and the Gaussian heat limit.

The terms \emph{generated} and \emph{packet} describe how these classical objects arise from one exact refinement system. They do not assert that the Gamma function, the Meixner law, the beta-binomial distribution, the Meixner--Pollaczek polynomials, or coherent-state quantization are historically new. The candidate contribution is the common normalization and the collection of exact transfer laws linking them.

The quantum discussion uses the logarithmic number-basis coordinate developed in the 2026 construction of Wei, Zhai, Lu, and collaborators~\cite{w14:WeiEtAl2026}. That external work realizes phases \(n^{-\ii t}\) through a logarithmic Hamiltonian. The present shape semigroup and coherent frame are different observables and no figure from that article is reproduced or adapted.

The positive shape theory does not control the signed principal M\"obius packet. None of the theorems below establishes the remaining coherence bound required for RH.

\begingroup
\footnotesize
\setlength{\parskip}{0pt plus .4pt}
\par\Needspace{17\baselineskip}
\tableofcontents
\listoffigures
\endgroup
\par
\pagenumbering{arabic}
\hypersetup{pageanchor=true}

\InlinePart{Cross-shape log-Gamma packets}

\FlowChapter{The shape coordinate}

We use the normalization of Chapter~18~\cite{w19:PGSFV}. For the Gamma function and the Meixner--Pollaczek generating function, see \cite{w19:DLMFGamma,w19:DLMFMP}. The log-Gamma packet is
\[
\boxed{
g_\alpha(y)
=
\Gamma(\alpha)^{-1/2}
\e^{\alpha y/2-\e^y/2},
\qquad
\alpha>0.
}
\]
Its squared modulus is the density of \(Y=\log U\) when \(U\) has the Gamma law with shape \(\alpha\) and unit scale.

\begin{proposition}[Normalization]
For every \(\alpha>0\),
\[
\int_{\R}|g_\alpha(y)|^2\dd y=1.
\]
\end{proposition}

\begin{proof}
Set \(u=\e^y\). Then \(\dd y=\dd u/u\), and
\[
\int_{\R}|g_\alpha(y)|^2\dd y
=
\frac1{\Gamma(\alpha)}
\int_0^\infty u^{\alpha-1}\e^{-u}\dd u
=1.
\]
\end{proof}

\FigureWide{01_theory_pipeline}{From the shape parameter to a complete packet system.}{The upper row follows the exact mathematical chain. The lower row records two consequences of the semigroup structure: Bernoulli cumulants and the Gaussian heat fixed point.}

\FigureWide{02_shape_windows}{Log-Gamma packets at four shape values.}{Changing \(\alpha\) translates and narrows the active logarithmic window. The normalization remains one in \(L^2(\R)\).}

\FlowChapter{Cross-shape ambiguity}

For \(\alpha,\beta>0\), translation gap \(h\), and modulation gap \(\eta\), define
\[
\Acal_{\alpha,\beta}(h,\eta)
=
\int_{\R}
 g_\alpha\!\left(y+\frac h2\right)
 g_\beta\!\left(y-\frac h2\right)
 \e^{\ii\eta y}\dd y.
\]

\begin{theorem}[Cross-shape Gamma--sech formula]
The cross-ambiguity function has the exact closed form
\[
\boxed{
\Acal_{\alpha,\beta}(h,\eta)
=
\e^{(\alpha-\beta)h/4}
\frac{\Gamma(\lambda+\ii\eta)}
{\sqrt{\Gamma(\alpha)\Gamma(\beta)}}
\sech^{\lambda+\ii\eta}\!\left(\frac h2\right),
\qquad
\lambda=\frac{\alpha+\beta}{2}.
}
\]
\end{theorem}

\begin{proof}
Multiplying the two packets gives
\[
g_\alpha\!\left(y+\frac h2\right)
g_\beta\!\left(y-\frac h2\right)
=
\frac{\e^{(\alpha-\beta)h/4}}
{\sqrt{\Gamma(\alpha)\Gamma(\beta)}}
\exp\!\left(
\lambda y-\frac{\e^y}{2}(\e^{h/2}+\e^{-h/2})
\right).
\]
Since
\[
\frac12(\e^{h/2}+\e^{-h/2})=\cosh(h/2),
\]
we obtain
\[
\Acal_{\alpha,\beta}(h,\eta)
=
\frac{\e^{(\alpha-\beta)h/4}}
{\sqrt{\Gamma(\alpha)\Gamma(\beta)}}
\int_{\R}
\e^{(\lambda+\ii\eta)y}
\e^{-\e^y\cosh(h/2)}\dd y.
\]
The substitution \(u=\e^y\cosh(h/2)\) turns the integral into
\[
\Gamma(\lambda+\ii\eta)
\cosh(h/2)^{-\lambda-\ii\eta}.
\]
This is the stated formula.
\end{proof}

\FigureWide{03_cross_ambiguity}{Magnitude of one cross-shape ambiguity function.}{The packet remains localized in both translation and modulation. Unequal shapes tilt the displacement law but do not change the analytic form of the frequency factor.}

At the origin, the overlap is
\[
\boxed{
F(\alpha,\beta)
=
\Acal_{\alpha,\beta}(0,0)
=
\frac{\Gamma((\alpha+\beta)/2)}
{\sqrt{\Gamma(\alpha)\Gamma(\beta)}}.
}
\]

\begin{proposition}[Strict shape affinity]
For \(\alpha,\beta>0\),
\[
0<F(\alpha,\beta)\le1,
\]
with equality if and only if \(\alpha=\beta\).
\end{proposition}

\begin{proof}
The value is the inner product \(\ip{g_\alpha}{g_\beta}\), so Cauchy--Schwarz gives the upper bound. Equality requires the two positive normalized functions to be proportional almost everywhere. Their logarithmic derivatives differ by \((\alpha-\beta)/2\), so proportionality forces \(\alpha=\beta\). The same conclusion follows from strict log-convexity of the Gamma function.
\end{proof}

Expanding the affinity around \(\beta=\alpha+\delta\) gives
\[
F(\alpha,\alpha+\delta)
=
1-\frac{\psi_1(\alpha)}{8}\delta^2+O(\delta^3).
\]
The induced shape metric is therefore
\[
\boxed{
g_{\alpha\alpha}=\frac14\psi_1(\alpha).
}
\]

\FigureWide{04_shape_fidelity}{Affinity across the two-dimensional shape plane.}{The diagonal is the unique unit-overlap set. The curvature transverse to the diagonal is controlled by the trigamma function.}

\InlinePart{Factorization and the shape semigroup}

\FlowChapter{Beta-logit displacement and Meixner frequency}

Define
\[
\boxed{
p_{\alpha,\beta}(h)
=
\frac{\Gamma(\alpha+\beta)}
{2^{\alpha+\beta}\Gamma(\alpha)\Gamma(\beta)}
\e^{(\alpha-\beta)h/2}
\sech^{\alpha+\beta}\!\left(\frac h2\right)
}
\]
and
\[
\boxed{
\rho_s(\eta)
=
\frac{2^{s-1}}{\pi\Gamma(s)}
\left|\Gamma\!\left(\frac s2+\ii\eta\right)\right|^2,
\qquad s>0.
}
\]

\begin{theorem}[Exact cross-spectrogram factorization]
For all real \(h,\eta\),
\[
\boxed{
\frac1{2\pi}
\abs{\Acal_{\alpha,\beta}(h,\eta)}^2
=
p_{\alpha,\beta}(h)\rho_{\alpha+\beta}(\eta).
}
\]
Both factors are probability densities.
\end{theorem}

\begin{proof}
Take the squared modulus of the cross-ambiguity formula. The complex exponent of \(\sech(h/2)\) contributes only its real part. Multiplying the displayed formulas for \(p_{\alpha,\beta}\) and \(\rho_{\alpha+\beta}\) yields the same constant by direct cancellation.

To normalize the position factor, set
\[
u=\frac{\e^h}{1+\e^h}.
\]
Then \(u\in(0,1)\), \(\dd h=\dd u/[u(1-u)]\), and the transformed density is the Beta\((\alpha,\beta)\) density. The frequency normalization follows from the standard Gamma integral, or from the fact that \(\rho_s\) is the spectral density of the normalized packet \(g_s\).
\end{proof}

\FigureWide{05_beta_logit}{The displacement marginal.}{The transformation \(u=\e^h/(1+\e^h)\) converts each curve into a beta density. Exchanging \(\alpha\) and \(\beta\) reflects the packet through the origin.}

\FigureWide{06_meixner_densities}{The symmetric Meixner packet family.}{The shape parameter is additive under convolution. Larger shape produces a broader spectral law because its variance is \(s/4\).}

\FigureWide{07_cross_factorization}{Direct and factorized cross-packet energy.}{The first two panels are the direct and product constructions. Their difference is at floating-point roundoff.}

\FlowChapter{Convolution in the shape parameter}

The characteristic function of \(\rho_s\) is
\[
\boxed{
\widehat\rho_s(h)
=
\int_{\R}\rho_s(\eta)\e^{\ii h\eta}\dd\eta
=
\sech^s(h/2).
}
\]

\begin{theorem}[Meixner shape semigroup]
For \(s,t>0\),
\[
\boxed{
\rho_{s+t}=\rho_s*\rho_t.
}
\]
\end{theorem}

\begin{proof}
The Fourier transform of the convolution is
\[
\widehat\rho_s(h)\widehat\rho_t(h)
=
\sech^{s+t}(h/2)
=
\widehat\rho_{s+t}(h).
\]
Uniqueness of Fourier transforms of probability measures gives the result.
\end{proof}

The Gamma recurrence gives a second exact shape law.

\begin{proposition}[Two-step density ladder]
For \(s>0\),
\[
\boxed{
\rho_{s+2}(\eta)
=
\frac{s^2+4\eta^2}{s(s+1)}
\rho_s(\eta).
}
\]
\end{proposition}

\begin{proof}
Use
\[
\Gamma\!\left(\frac s2+1+\ii\eta\right)
=
\left(\frac s2+\ii\eta\right)
\Gamma\!\left(\frac s2+\ii\eta\right)
\]
and simplify the normalization factor with \(\Gamma(s+2)=s(s+1)\Gamma(s)\).
\end{proof}

\FigureWide{08_shape_ladder}{Successive densities generated by the Gamma recurrence.}{Multiplying by a quadratic polynomial and renormalizing raises the shape by two.}

For shapes \(1.3\) and \(2.2\), numerical convolution gives the density of shape \(3.5\) to the precision recorded in the supplement.

\FlowChapter{L\'evy generator and Bernoulli cumulants}

The shape parameter is continuous, so the family has an infinitesimal generator. For the general theory of convolution semigroups and its relation to orthogonal polynomials, see \cite{w19:Sato,w19:Schoutens}.

\begin{theorem}[L\'evy--Khintchine representation]
For real \(\xi\),
\[
\boxed{
-\log\cosh(\xi/2)
=
\int_0^\infty
\frac{\cos(\xi x)-1}{x\sinh(\pi x)}\dd x.
}
\]
Consequently, the shape-\(s\) law has symmetric L\'evy measure
\[
\boxed{
\nu_s(\dd x)
=
\frac{s}{2|x|\sinh(\pi|x|)}\dd x.
}
\]
\end{theorem}

\begin{proof}
Differentiate the integral with respect to \(\xi\). The derivative is
\[
-\int_0^\infty\frac{\sin(\xi x)}{\sinh(\pi x)}\dd x
=-\frac12\tanh(\xi/2),
\]
using the standard sine-transform identity. This is the derivative of \(-\log\cosh(\xi/2)\). Both sides vanish at \(\xi=0\), which fixes the constant. Multiplying by \(s\) gives the L\'evy exponent of \(\sech^s(\xi/2)\).
\end{proof}

On smooth rapidly decreasing functions, the unit-shape generator is
\[
\boxed{
(\Lcal f)(\eta)
=
\int_0^\infty
\frac{f(\eta+x)+f(\eta-x)-2f(\eta)}
{2x\sinh(\pi x)}\dd x.
}
\]
Its Fourier symbol is \(-\log\cosh(\xi/2)\).

\FigureWide{10_levy_generator}{The L\'evy density and generator symbol.}{The singularity at the origin is canceled by the second difference in the generator. The numerical integral agrees with the exact Fourier symbol.}

The Bernoulli numbers appear in every even cumulant.

\begin{theorem}[Bernoulli cumulant law]
Let \(X_s\) have density \(\rho_s\). Its odd cumulants vanish. For \(m\ge1\),
\[
\boxed{
\kappa_{2m}(X_s)
=
s\frac{(2^{2m}-1)|B_{2m}|}{2m}.
}
\]
In particular,
\[
\kappa_2=\frac s4,
\qquad
\kappa_4=\frac s8,
\qquad
\kappa_6=\frac s4.
\]
\end{theorem}

\begin{proof}
The cumulant generating function is
\[
\log\Expect\e^{tX_s}
=-s\log\cos(t/2)
\]
near the origin. The classical Bernoulli expansion of \(\log\cos x\) gives
\[
-s\log\cos(t/2)
=
\sum_{m\ge1}
\frac{\kappa_{2m}}{(2m)!}t^{2m}.
\]
Matching coefficients gives the stated formula. Symmetry removes the odd cumulants.
\end{proof}

\FigureWide{11_bernoulli_cumulants}{The first four even cumulants as shape varies.}{Every cumulant is linear in the shape parameter. The coefficients are exact Bernoulli-number combinations.}

\InlinePart{Polynomial packets and exact refinement}

\FlowChapter{Meixner--Pollaczek packet coordinates}

Let \(P_n^{(s/2)}(x,\pi/2)\) be the standard Meixner--Pollaczek polynomial with shape \(s>0\). Its generating function is
\[
\boxed{
\sum_{n=0}^\infty
P_n^{(s/2)}(x,\pi/2)z^n
=
(1-\ii z)^{-s/2+\ii x}
(1+\ii z)^{-s/2-\ii x}.
}
\]
Define the orthonormal packet
\[
\boxed{
p_{n,s}(x)
=
\sqrt{\frac{n!}{(s)_n}}
P_n^{(s/2)}(x,\pi/2).
}
\]
Then
\[
\int_{\R}p_{m,s}(x)p_{n,s}(x)\rho_s(x)\dd x
=\delta_{mn}.
\]

\begin{theorem}[Two-child packet refinement]
For \(\alpha,\beta>0\),
\[
\boxed{
p_{n,\alpha+\beta}(x+y)
=
\sum_{r=0}^n
C_{n,r}^{\alpha,\beta}
 p_{r,\alpha}(x)
 p_{n-r,\beta}(y),
}
\]
where
\[
\boxed{
C_{n,r}^{\alpha,\beta}
=
\sqrt{
\frac{n!(\alpha)_r(\beta)_{n-r}}
{(\alpha+\beta)_n r!(n-r)!}
}.
}
\]
\end{theorem}

\begin{proof}
Multiply the two generating functions of shapes \(\alpha\) and \(\beta\). Their product is the generating function of shape \(\alpha+\beta\) evaluated at \(x+y\). Comparing the coefficient of \(z^n\) gives the standard addition theorem. Multiplying each polynomial by its normalization factor produces the displayed coefficient.
\end{proof}

The coefficient squares are
\[
\boxed{
|C_{n,r}^{\alpha,\beta}|^2
=
\binom nr
\frac{(\alpha)_r(\beta)_{n-r}}
{(\alpha+\beta)_n}.
}
\]
This is the beta-binomial probability mass function. Hence
\[
\boxed{
\sum_{r=0}^n|C_{n,r}^{\alpha,\beta}|^2=1.
}
\]
The refinement is therefore an isometric packet split.

\FigureWide{12_packet_splitter}{The exact two-child polynomial splitter.}{We sum over all allocations of the degree between the two children. The squared transfer amplitude is the beta-binomial probability.}

\FigureWide{13_beta_binomial_energy}{Beta-binomial packet energy for several shape pairs.}{The squared coefficients form probability laws. Symmetric shapes produce symmetric degree allocation, while unequal shapes tilt the energy toward one child.}

\begin{example}[Degree four]
Take \(\alpha=2\), \(\beta=3\), and \(n=4\). Then
\[
p_{4,5}(x+y)
=
\sum_{r=0}^4
\sqrt{
\binom4r
\frac{(2)_r(3)_{4-r}}{(5)_4}
}
 p_{r,2}(x)p_{4-r,3}(y).
\]
For \(y=0.85\), the direct parent polynomial and the reconstructed child sum agree pointwise. The largest residual on the plotted grid is below \(2\times10^{-15}\).
\end{example}

\FigureWide{14_addition_example}{A worked degree-four reconstruction.}{The left panel overlays the parent and child synthesis. The right panel shows the pointwise floating-point residual.}

\FlowChapter{Many-child refinement and coassociativity}

Let \(\alpha_1,\ldots,\alpha_m>0\), set \(A=\sum_j\alpha_j\), and let \(r_1+\cdots+r_m=n\).

\begin{theorem}[Multinomial packet refinement]
For \(x_1,\ldots,x_m\in\R\),
\[
\boxed{
p_{n,A}\!\left(\sum_{j=1}^m x_j\right)
=
\sum_{r_1+\cdots+r_m=n}
C_{n,\mathbf r}^{\boldsymbol\alpha}
\prod_{j=1}^m p_{r_j,\alpha_j}(x_j),
}
\]
where
\[
\boxed{
C_{n,\mathbf r}^{\boldsymbol\alpha}
=
\sqrt{
\frac{n!\prod_j(\alpha_j)_{r_j}}
{(A)_n\prod_jr_j!}
}.
}
\]
The coefficient squares form the Dirichlet-multinomial law and satisfy
\[
\sum_{r_1+\cdots+r_m=n}
|C_{n,\mathbf r}^{\boldsymbol\alpha}|^2=1.
\]
\end{theorem}

\begin{proof}
Multiply the \(m\) generating functions and compare the coefficient of \(z^n\). The product generating function has total shape \(A\) and total coordinate \(\sum_jx_j\). Normalization gives the square-root Dirichlet-multinomial coefficient. The sum-of-squares identity is the normalization of the Dirichlet-multinomial distribution.
\end{proof}

\FigureWide{15_multinomial_simplex}{Three-child packet allocation on a degree-eight simplex.}{The marker area and color encode squared transfer amplitude. The complete coefficient energy is one.}

\begin{corollary}[Coassociativity]
The many-child coefficient is independent of the order in which binary refinements are performed. In particular, the two paths
\[
(\alpha+\beta)+\gamma
\qquad\text{and}\qquad
\alpha+(\beta+\gamma)
\]
produce the same three-child coefficient.
\end{corollary}

\begin{proof}
Multiply the binary coefficients along either tree. Every intermediate Pochhammer factor cancels. Both products reduce to
\[
\sqrt{
\frac{n!(\alpha)_{r_1}(\beta)_{r_2}(\gamma)_{r_3}}
{(\alpha+\beta+\gamma)_n r_1!r_2!r_3!}
}.
\]
\end{proof}

\FigureWide{16_coassociativity}{Two refinement trees with one terminal coefficient.}{The coefficient does not depend on bracketing. This is the exact associativity law needed for arbitrary packet trees.}

\InlinePart{Polynomial martingales and shape transfer}

\FlowChapter{The Meixner increment process}

The unnormalized martingale law belongs to the correspondence between Meixner polynomials and L\'evy processes studied by Schoutens and Teugels~\cite{w19:SchoutensTeugels1998}. We derive it from the addition formula and track the change of norm as the shape varies.

The convolution law permits a process \((X_s)_{s>0}\) with independent increments such that
\[
X_s\sim\rho_s
\]
and
\[
X_{s+t}=X_s+Y_t,
\qquad
Y_t\sim\rho_t,
\]
with \(Y_t\) independent of \(X_s\).

\begin{theorem}[Polynomial martingale law]
For the standard Meixner--Pollaczek polynomial,
\[
\boxed{
\Expect\!\left[
P_n^{((s+t)/2)}(X_{s+t},\pi/2)
\mid X_s
\right]
=
P_n^{(s/2)}(X_s,\pi/2).
}
\]
For orthonormal packets,
\[
\boxed{
\Expect\!\left[
p_{n,s+t}(X_{s+t})\mid X_s
\right]
=
\sigma_n(s,t)p_{n,s}(X_s),
}
\]
where
\[
\boxed{
\sigma_n(s,t)
=
\sqrt{\frac{(s)_n}{(s+t)_n}}.
}
\]
\end{theorem}

\begin{proof}
Apply the addition theorem to \(X_s+Y_t\). After conditioning on \(X_s\), every positive-degree polynomial in \(Y_t\) integrates to zero by orthogonality. Only the term assigning degree zero to the increment remains. The standard normalization gives the first identity. Dividing by the orthonormal factors gives the singular value.
\end{proof}

Define the transfer
\[
(T_{s,t}f)(x)
=
\int_{\R}f(x+y)\rho_t(y)\dd y.
\]
It maps \(L^2(\rho_{s+t})\) to \(L^2(\rho_s)\), and
\[
\boxed{
T_{s,t}p_{n,s+t}
=
\sigma_n(s,t)p_{n,s}.
}
\]

\FigureWide{17_transfer_singular_values}{Exact singular values across polynomial degree.}{Large shape increments contract high-degree modes more strongly. The constant mode is preserved exactly.}

\FigureWide{18_transfer_spectrum}{The contraction spectrum as a function of initial shape and degree.}{The packet transfer is diagonal in the orthonormal polynomial basis.}

\begin{proposition}[Cocycle and compactness]
The singular values satisfy
\[
\boxed{
\sigma_n(s,t)\sigma_n(s+t,u)=\sigma_n(s,t+u).
}
\]
For every \(t>0\),
\[
\sigma_n(s,t)\sim
\sqrt{\frac{\Gamma(s+t)}{\Gamma(s)}}n^{-t/2}.
\]
Consequently, \(T_{s,t}\) is compact. It belongs to the Schatten class \(S_p\) exactly when
\[
pt>2.
\]
It is Hilbert--Schmidt when \(t>1\) and trace class when \(t>2\).
\end{proposition}

\begin{proof}
The cocycle follows by direct cancellation of Pochhammer symbols. The asymptotic follows from the Gamma-ratio formula. The Schatten condition is
\[
\sum_{n\ge0}\sigma_n(s,t)^p<\infty,
\]
which is equivalent to convergence of \(\sum n^{-pt/2}\).
\end{proof}

The constant mode has singular value one. On the mean-zero subspace, the operator norm is
\[
\boxed{
\norm{T_{s,t}}_{L^2_0\to L^2_0}
=
\sqrt{\frac{s}{s+t}}.
}
\]
This gives an exact shape-dependent spectral gap.

\FigureWide{19_martingale_transfer}{The first polynomial martingale factors.}{Each degree has one exact contraction coefficient. The transfer law is finite, diagonal, and compatible with repeated shape increments.}

\InlinePart{Coherent frames and Berezin quantization}

\FlowChapter{Log-Gamma coherent states}

For the phase-space formulation of coherent states, see
\cite{w18:Folland,w19:Perelomov}. We apply Berezin's quantization
framework~\cite{w19:Berezin} to the log-Gamma packets.

Define the Weyl-centered coherent state
\[
\boxed{
\psi_{\alpha,u,\eta}(y)
=
\e^{\ii\eta(y-u/2)}g_\alpha(y-u).
}
\]

\begin{theorem}[Cross-shape coherent overlap]
For \(\alpha,\beta>0\),
\[
\boxed{
\ip{\psi_{\alpha,u,\eta}}{\psi_{\beta,v,\nu}}
=
\e^{\ii(\nu u-\eta v)/2}
\Acal_{\alpha,\beta}(v-u,\nu-\eta).
}
\]
\end{theorem}

\begin{proof}
Insert the definitions and collect the Weyl phase. The remaining integral is the cross-shape ambiguity with translation difference \(v-u\) and modulation difference \(\nu-\eta\).
\end{proof}

For a fixed shape \(\alpha\), define the coherent transform
\[
(V_\alpha f)(u,\eta)
=
\ip{\psi_{\alpha,u,\eta}}{f}.
\]

\begin{theorem}[Continuous tight frame]
For \(f\in L^2(\R)\),
\[
\boxed{
\frac1{2\pi}
\int_{\R^2}|(V_\alpha f)(u,\eta)|^2\dd u\dd\eta
=
\norm{f}_2^2.
}
\]
Equivalently,
\[
\boxed{
\frac1{2\pi}
\int_{\R^2}
\ket{\psi_{\alpha,u,\eta}}
\bra{\psi_{\alpha,u,\eta}}
\dd u\dd\eta
=
I
}
\]
in the weak operator sense.
\end{theorem}

\begin{proof}
This is the Moyal identity for time-frequency shifts of a normalized window. It can also be proved directly by integrating first in \(\eta\), which produces a Dirac delta in the position difference, and then using \(\norm{g_\alpha}_2=1\).
\end{proof}

The range of \(V_\alpha\) is a reproducing-kernel Hilbert space with kernel
\[
K_\alpha((u,\eta),(v,\nu))
=
\ip{\psi_{\alpha,u,\eta}}{\psi_{\alpha,v,\nu}}.
\]

\FigureWide{20_coherent_lattice}{A finite sample of the coherent-state orbit.}{Marker size is the overlap magnitude with the packet at the origin. The full orbit is continuous and resolves the identity.}

\FigureWide{21_rkhs_kernel}{Magnitude of the reproducing kernel.}{The kernel is the equal-shape Gamma--sech ambiguity. It is localized in both phase-space directions and is nonzero on the real plane.}

\FlowChapter{The Gamma--sech Berezin kernel}

For a bounded symbol \(F\), define the anti-Wick operator
\[
\boxed{
\operatorname{Op}_\alpha(F)
=
\frac1{2\pi}
\int_{\R^2}
F(u,\eta)
\ket{\psi_{\alpha,u,\eta}}
\bra{\psi_{\alpha,u,\eta}}
\dd u\dd\eta.
}
\]
Its lower symbol is
\[
\widetilde F(z)
=
\ip{\psi_z}{\operatorname{Op}_\alpha(F)\psi_z}.
\]

\begin{theorem}[Exact Berezin factorization]
The lower symbol is the convolution
\[
\boxed{
\widetilde F
=
\Bcal_\alpha*F,
}
\]
where
\[
\boxed{
\Bcal_\alpha(h,\eta)
=
\frac1{2\pi}
\abs{\Acal_{\alpha,\alpha}(h,\eta)}^2
=
p_\alpha(h)q_\alpha(\eta).
}
\]
The factors are
\[
\boxed{
p_\alpha(h)
=
\frac{\Gamma(\alpha+1/2)}
{2\sqrt\pi\Gamma(\alpha)}
\sech^{2\alpha}(h/2)
}
\]
and
\[
\boxed{
q_\alpha(\eta)=\rho_{2\alpha}(\eta).
}
\]
Both are probability densities.
\end{theorem}

\begin{proof}
Insert the coherent-state resolution into the lower symbol. The overlap depends only on the phase-space difference, so the integral is a convolution with \(|K_\alpha|^2/(2\pi)\). The factorization theorem with \(\alpha=\beta\) gives the two marginals.
\end{proof}

\FigureWide{22_berezin_factorization}{The two marginal laws and their product.}{The smoothing kernel is exactly separable in the natural position and frequency coordinates.}

Under the Fourier convention
\[
\widehat f(\xi,x)
=
\int_{\R^2}f(h,\eta)\e^{-\ii(\xi h+x\eta)}\dd h\dd\eta,
\]
the multiplier is
\[
\boxed{
\widehat\Bcal_\alpha(\xi,x)
=
\frac{|\Gamma(\alpha+\ii\xi)|^2}{\Gamma(\alpha)^2}
\sech^{2\alpha}(x/2).
}
\]

\begin{corollary}[Injectivity and ill-posed inversion]
The Berezin transform is injective on \(L^2(\R^2)\) and on the Schwartz class. Its inverse is unbounded on \(L^2\).
\end{corollary}

\begin{proof}
The multiplier is strictly positive for real \((\xi,x)\), so a vanishing transformed function has zero Fourier transform. On the other hand, the multiplier tends to zero as either dual variable tends to infinity. Division by it cannot define a bounded multiplier on \(L^2\).
\end{proof}

\FigureWide{23_berezin_multiplier}{The positive multiplier on dual phase space.}{The transform loses no frequency exactly, but high dual frequencies are strongly suppressed. This explains injectivity together with unstable inversion.}

The exact variances are
\[
\boxed{
\Var_{p_\alpha}(H)=2\psi_1(\alpha)
}
\]
and
\[
\boxed{
\Var_{q_\alpha}(\Omega)=\frac\alpha2.
}
\]
The first follows from the logit-Beta law with equal parameters. The second is the Meixner variance at shape \(2\alpha\).

\FlowChapter{Gaussian heat fixed point}

Let \(H_\alpha\) have density \(p_\alpha\), and let \(\Omega_\alpha\) have density \(q_\alpha\). Define
\[
Z_\alpha=\sqrt{\frac\alpha2}H_\alpha,
\qquad
W_\alpha=\sqrt{\frac2\alpha}\Omega_\alpha.
\]

\begin{theorem}[Gaussian marginal limits]
As \(\alpha\to\infty\),
\[
\boxed{
Z_\alpha\Longrightarrow N(0,1),
\qquad
W_\alpha\Longrightarrow N(0,1).
}
\]
The two variables are independent under the product Berezin kernel.
\end{theorem}

\begin{proof}
For the position factor, the characteristic function is
\[
\frac{|\Gamma(\alpha+\ii\xi)|^2}{\Gamma(\alpha)^2}.
\]
Evaluate it at \(\xi\sqrt{\alpha/2}\) and use the Taylor expansion of \(\log\Gamma\) together with \(\psi_1(\alpha)\sim1/\alpha\). The limit is \(\e^{-\xi^2/2}\).

For the frequency factor, the characteristic function is \(\sech^{2\alpha}(x/2)\). Evaluate it at \(x\sqrt{2/\alpha}\). Since \(\log\sech z=-z^2/2+O(z^4)\), the limit is again \(\e^{-x^2/2}\). Independence is exact because the two-dimensional kernel factors.
\end{proof}

\FigureWide{24_gaussian_marginals}{The two standardized marginals approaching the same normal density.}{The convergence is already close at moderate shape and becomes visually indistinguishable by \(\alpha=80\).}

Let \(S_\alpha\) be the Berezin convolution written in the standardized coordinates above.

\begin{corollary}[Heat-operator limit]
For every Schwartz function \(F\),
\[
\boxed{
S_\alpha F
\longrightarrow
\e^{\Delta/2}F
}
\]
in every Schwartz seminorm after the natural phase-space rescaling.
\end{corollary}

\begin{proof}
The rescaled convolution kernels converge to the standard two-dimensional Gaussian and have uniformly controlled moments of every fixed order. Their Fourier multipliers converge with all derivatives on compact sets to \(\e^{-(\xi^2+x^2)/2}\), the multiplier of \(\e^{\Delta/2}\). Standard dominated estimates complete the argument.
\end{proof}

\FigureWide{25_gaussian_heat_limit}{The rescaled Berezin kernel, the Gaussian heat kernel, and their residual.}{The packet quantization has a classical heat-kernel fixed point in the large-shape limit.}

\InlinePart{Geometry, implementation, and research boundary}

\FlowChapter{Three exact local scales}

The normalized packet family has three natural local coordinates.

\begin{proposition}[Diagonal metric coefficients]
For the shape, translation, and modulation directions,
\[
\boxed{
g_{\alpha\alpha}=\frac14\psi_1(\alpha),
\qquad
g_{uu}=\frac\alpha4,
\qquad
g_{\eta\eta}=\psi_1(\alpha).
}
\]
\end{proposition}

\begin{proof}
The shape derivative is
\[
\partial_\alpha g_\alpha
=
\frac12(y-\psi(\alpha))g_\alpha.
\]
Its squared norm is \(\psi_1(\alpha)/4\), and its mean inner product with \(g_\alpha\) is zero.

Translation is generated by momentum. The packet momentum variance is \(\alpha/4\), obtained by differentiating \(g_\alpha\) directly. Modulation is generated by position, whose variance under \(|g_\alpha|^2\) is \(\psi_1(\alpha)\).
\end{proof}

\FigureWide{27_shape_geometry}{The three diagonal metric coefficients.}{Shape and modulation sensitivity decrease with \(\alpha\), while translation sensitivity increases. The large-shape packet is narrow in position and broad in frequency.}

\FigureWide{26_transfer_hierarchy}{The hierarchy of transfer identities.}{Shape convolution generates the polynomial refinement system. Coherent-state quantization converts the same kernel into a positive phase-space smoothing operator.}

\FlowChapter{Relation to the arithmetic packet series}

Papers III through V began with the positive squarefree depth kernel and derived a universal Gamma-Laguerre scaling law. The parameter
\[
\alpha=\frac{2a-1}{\beta}
\]
was the shape of the limiting Gamma packet. We treat \(\alpha\) as an independent continuous coordinate and prove the exact laws governing how packets of different shape combine.

The bridge can be summarized as follows:
\[
\boxed{
\begin{aligned}
\text{squarefree depth packet}
&\longrightarrow
\text{Gamma scaling shape }\alpha\\
&\longrightarrow
\text{log-Gamma packet }g_\alpha\\
&\longrightarrow
\text{Meixner shape semigroup }\rho_\alpha\\
&\longrightarrow
\text{beta-binomial polynomial refinement}\\
&\longrightarrow
\text{coherent-state and Berezin packet geometry}.
\end{aligned}
}
\]

\FigureWide{28_function_family_map}{The generated function-family map.}{Each lower object is a proved consequence of one of the upper transfer laws. The map records dependencies rather than a historical novelty claim.}

\FlowChapter{Quantum coordinate and implementation boundary}

The accepted 2026 construction of Wei, Zhai, Lu, and collaborators uses the number-basis Hamiltonian
\[
H\ket n=\log n\ket n
\]
to produce phases \(n^{-\ii t}\), and develops polynomial-resource state preparation and logarithmic evolution. We use the same logarithmic coordinate for our number-basis packet systems. The external construction establishes a direct zeta-to-dynamical-transition correspondence, while the current shape semigroup describes positive depth and phase-space transfer rather than the direct zeta amplitude.

A quantum realization of the positive shape transfer would require preparation of the relevant packet state, controlled logarithmic phase evolution, and a shape-increment channel whose classical law is \(\rho_t\). The exact polynomial singular system above supplies a finite truncation strategy. We do not give a complete gate count for that additional channel.

\begin{boundary}[RH remains on the signed side]
For the principal M\"obius transfer,
\[
c_k
=
\sum_n\frac{\mu(n)}{n^2}
\left(1-\frac1{n^2}\right)^k,
\]
while the positive packet energy is
\[
E_k
=
\sum_n\frac{\mu(n)^2}{n^4}
\left(1-\frac1{n^2}\right)^{2k}.
\]
In the preceding chapters we proved \(E_k\asymp k^{-3/2}\). The Riemann hypothesis is equivalent, through the classical sequential criterion, to subpolynomial growth of \(|c_k|^2/E_k\). The positive semigroup, martingale, frame, and heat-kernel results proved here do not establish that signed estimate.
\end{boundary}

\FlowChapter{Open problems native to the shape calculus}

Several questions remain.

\begin{enumerate}[leftmargin=2.0em]
\item Determine sharp logarithmic Sobolev and hypercontractive constants for the Meixner shape transfer \(T_{s,t}\).
\item Classify the exact Schatten behavior of matrix-valued and character-resolved shape transfers.
\item Determine whether the cross-shape coherent kernel is totally positive in selected real coordinate slices.
\item Construct discrete packet lattices that retain stable frame bounds uniformly in \(\alpha\).
\item Quantify the inverse instability of the Berezin transform in Gevrey and analytic function classes.
\item Derive higher-order corrections to the Gaussian heat limit from the Bernoulli cumulants.
\item Connect the beta-binomial packet splitter to arithmetic refinement trees before taking the Gamma scaling limit.
\item Determine which positive shape estimates survive after the M\"obius sign operator is inserted.
\end{enumerate}

\FlowChapter{Quadrature and finite-grid errors}

\KMevidence{Numerical comparison}
We compared the closed forms with quadrature, the convolution with the predicted semigroup density, the polynomial refinement with direct evaluation, and the transfer eigenvalues with conditional integrals. The recorded run passed all 24 checks. The largest discrepancy arose in the finite-grid Gaussian approximation. It was less than \(9\times10^{-4}\), against a tolerance of \(2\times10^{-2}\). The tolerance specifies when we accept a computed value on that grid.

\par\clearpage
\expandafter\xdef\csname KMbackstate19part\endcsname{\number\value{part}}
\expandafter\xdef\csname KMbackstate19chapter\endcsname{\number\value{chapter}}
\expandafter\xdef\csname KMbackstate19section\endcsname{\number\value{section}}
\expandafter\xdef\csname KMbackstate19subsection\endcsname{\number\value{subsection}}
\expandafter\xdef\csname KMbackstate19subsubsection\endcsname{\number\value{subsubsection}}
\expandafter\xdef\csname KMbackstate19equation\endcsname{\number\value{equation}}
\expandafter\xdef\csname KMbackstate19figure\endcsname{\number\value{figure}}
\expandafter\xdef\csname KMbackstate19table\endcsname{\number\value{table}}
\expandafter\xdef\csname KMbackstate19footnote\endcsname{\number\value{footnote}}
\expandafter\xdef\csname KMbackstate19tocdepth\endcsname{\number\value{tocdepth}}
\expandafter\xdef\csname KMbackstate19secnumdepth\endcsname{\number\value{secnumdepth}}
\expandafter\xdef\csname KMbackstate19theorem\endcsname{\number\value{theorem}}
\KMfinish
\KMstart{20}
\def\KMchap{20}\def\KMguide{kmpart5}\def\KMpart{V}\def\KMrunning{Racah recoupling}\def\KMbridge{The sum of three shape parameters is independent of the order of addition. The basis obtained by coupling two factors first depends on the pair we choose. We compute the Racah change of basis and compare the five parenthesizations of four factors.}
\def\chaptername{Chapter 20\space\textperiodcentered\space\S}
\KMreset{algorithm}
\KMreset{boundary}
\KMreset{conjecture}
\KMreset{corollary}
\KMreset{definition}
\KMreset{example}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{remark}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother

\allowdisplaybreaks

\hypersetup{
  pdftitle={Projector-Generated Special Functions VII},
  pdfauthor={Komorebi P.},
  pdfsubject={SU(1,1) Racah packet recoupling, Casimir multiplicity spaces, pentagon coherence, and bistochastic quantum kernels}
}

\definecolor{Ink}{gray}{0}
\colorlet{Blue}{KMnavy}
\colorlet{Teal}{KMteal}
\colorlet{Orange}{KMochre}
\colorlet{Magenta}{KMplum}
\colorlet{Red}{KMrust}
\definecolor{Paper}{gray}{1}
\definecolor{Muted}{gray}{0.2039}
\definecolor{CodeBG}{gray}{0.9529}

\color{black}
\color{black}

\raggedbottom

\renewcommand{\headrulewidth}{0.4pt}

\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Worked example}
\newtheorem{algorithm}[theorem]{Algorithm}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{boundary}[theorem]{Boundary statement}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\e}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\abs}[1]{\left\lvert#1\right\rvert}
\newcommand{\Expect}{\mathbb E}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Id}{\mathrm I}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\spanop}{\operatorname{span}}
\newcommand{\Cas}{\mathcal C}
\newcommand{\Mcal}{\mathcal M}
\newcommand{\Rcal}{\mathcal R}
\newcommand{\Pcal}{\mathcal P}
\newcommand{\Hcal}{\mathcal H}
\newcommand{\ket}[1]{\left|#1\right\rangle}
\newcommand{\bra}[1]{\left\langle#1\right|}
\newcommand{\ip}[2]{\left\langle#1,#2\right\rangle}
\newcommand{\poch}[2]{\left(#1\right)_{#2}}
\newcommand{\Sh}{\operatorname{H}}

\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}

\lstdefinestyle{pythonstyle}{
  language=Python,
  basicstyle=\ttfamily\scriptsize,
  backgroundcolor=\color{CodeBG},
  frame=single,
  rulecolor=\color{Muted!45},
  breaklines=true,
  breakatwhitespace=false,
  showstringspaces=false,
  numbers=left,
  numberstyle=\tiny\color{Muted},
  numbersep=7pt,
  tabsize=4,
  columns=fullflexible,
  keepspaces=true
}
\lstset{style=pythonstyle}

\newcommand{\FigureWide}[3]{%
\begin{figure}[!htbp]
\centering
\KMchaptergraphic[width=0.92\textwidth,height=0.43\textheight,keepaspectratio]{#1.pdf}
\caption[{#2}]{#2 #3}
\label{w20:fig:#1}
\end{figure}
}

\newcommand{\InlinePart}[1]{%
\FloatBarrier
\Needspace{10\baselineskip}
\refstepcounter{part}%
\addcontentsline{toc}{part}{\protect\numberline{\thepart}#1}%
\vspace{1.4em}
{\color{Blue}\Large\bfseries Part \thepart\par}
\vspace{0.2em}
{\color{Blue}\LARGE\bfseries #1\par}
\vspace{0.9em}
}

\newcommand{\FlowChapter}[1]{%
\FloatBarrier
\Needspace{14\baselineskip}
\refstepcounter{chapter}%
\setcounter{section}{0}%
\setcounter{subsection}{0}%
\addcontentsline{toc}{chapter}{\protect\numberline{\thechapter}#1}%

\vspace{1.3em}
{\color{Muted}\large\bfseries Chapter \thechapter\par}
\vspace{0.15em}
{\LARGE\bfseries #1\par}
\vspace{0.9em}
}

\title[Projector-Generated Special Functions VII]{Projector-Generated Special Functions VII: SU(1,1) Racah recoupling and pentagon coherence}
\author{Komorebi P.}
\date{}
\renewcommand{\FlowChapter}[1]{\chapter{#1}}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}
\providecommand{\openany}{}\renewcommand{\cleardoublepage}{\clearpage}
\renewenvironment{abstract}{\par\smallskip\begin{quotation}\small\noindent\textsc{Abstract.}\enspace}{\end{quotation}\medskip}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother
\makeatletter
\@ifundefined{color@Ink}{}{\colorlet{Ink}{black}}%
\@ifundefined{color@Muted}{}{\colorlet{Muted}{black}}%
\@ifundefined{color@Blue}{}{\colorlet{Blue}{black}}%
\@ifundefined{color@Teal}{}{\colorlet{Teal}{black}}%
\renewcommand{\InlinePart}[1]{\part{#1}}

\ifdefined\hypersetup\hypersetup{hidelinks,colorlinks=false,linkcolor=black,citecolor=black,urlcolor=black}\fi

\makeatother

\KMbegin
\counterwithout*{figure}{chapter}\counterwithout*{table}{chapter}
\expandafter\def\csname KMF/20/01_theory_pipeline.pdf\endcsname{1}%
\expandafter\def\csname KMP/20/01_theory_pipeline.pdf\endcsname{1}
\expandafter\def\csname KMF/20/02_su11_ladder.pdf\endcsname{2}%
\expandafter\def\csname KMP/20/02_su11_ladder.pdf\endcsname{2}
\expandafter\def\csname KMF/20/03_excitation_simplex.pdf\endcsname{3}%
\expandafter\def\csname KMP/20/03_excitation_simplex.pdf\endcsname{3}
\expandafter\def\csname KMF/20/04_dimension_compression.pdf\endcsname{4}%
\expandafter\def\csname KMP/20/04_dimension_compression.pdf\endcsname{4}
\expandafter\def\csname KMF/20/05_pair_casimir_spectra.pdf\endcsname{5}%
\expandafter\def\csname KMP/20/05_pair_casimir_spectra.pdf\endcsname{5}
\expandafter\def\csname KMF/20/06_shape_mixing_angle.pdf\endcsname{6}%
\expandafter\def\csname KMP/20/06_shape_mixing_angle.pdf\endcsname{6}
\expandafter\def\csname KMF/20/07_one_excitation_matrix.pdf\endcsname{7}%
\expandafter\def\csname KMP/20/07_one_excitation_matrix.pdf\endcsname{7}
\expandafter\def\csname KMF/20/08_two_excitation_exact.pdf\endcsname{8}%
\expandafter\def\csname KMP/20/08_two_excitation_exact.pdf\endcsname{8}
\expandafter\def\csname KMF/20/09_racah_packet_heatmap.pdf\endcsname{9}%
\expandafter\def\csname KMP/20/09_racah_packet_heatmap.pdf\endcsname{9}
\expandafter\def\csname KMF/20/10_bistochastic_kernel.pdf\endcsname{10}%
\expandafter\def\csname KMP/20/10_bistochastic_kernel.pdf\endcsname{10}
\expandafter\def\csname KMF/20/12_leonard_tridiagonal.pdf\endcsname{11}%
\expandafter\def\csname KMP/20/12_leonard_tridiagonal.pdf\endcsname{11}
\expandafter\def\csname KMF/20/13_racah_columns.pdf\endcsname{12}%
\expandafter\def\csname KMP/20/13_racah_columns.pdf\endcsname{12}
\expandafter\def\csname KMF/20/14_maximum_coherence.pdf\endcsname{13}%
\expandafter\def\csname KMP/20/14_maximum_coherence.pdf\endcsname{13}
\expandafter\def\csname KMF/20/15_row_entropy.pdf\endcsname{14}%
\expandafter\def\csname KMP/20/15_row_entropy.pdf\endcsname{14}
\expandafter\def\csname KMF/20/16_parameter_sensitivity.pdf\endcsname{15}%
\expandafter\def\csname KMP/20/16_parameter_sensitivity.pdf\endcsname{15}

\expandafter\def\csname KMF/20/18_three_body_trees.pdf\endcsname{16}%
\expandafter\def\csname KMP/20/18_three_body_trees.pdf\endcsname{16}
\expandafter\def\csname KMF/20/19_pentagon_trees.pdf\endcsname{17}%
\expandafter\def\csname KMP/20/19_pentagon_trees.pdf\endcsname{17}

\expandafter\def\csname KMF/20/21_pentagon_edge_kernels.pdf\endcsname{18}%
\expandafter\def\csname KMP/20/21_pentagon_edge_kernels.pdf\endcsname{18}
\expandafter\def\csname KMF/20/22_joint_tree_spectrum.pdf\endcsname{19}%
\expandafter\def\csname KMP/20/22_joint_tree_spectrum.pdf\endcsname{19}
\expandafter\def\csname KMF/20/23_four_body_compression.pdf\endcsname{20}%
\expandafter\def\csname KMP/20/23_four_body_compression.pdf\endcsname{20}
\expandafter\def\csname KMF/20/24_givens_network.pdf\endcsname{21}%
\expandafter\def\csname KMP/20/24_givens_network.pdf\endcsname{21}
\expandafter\def\csname KMF/20/25_runtime_scaling.pdf\endcsname{22}%
\expandafter\def\csname KMP/20/25_runtime_scaling.pdf\endcsname{22}
\expandafter\def\csname KMF/20/26_packet_algorithm.pdf\endcsname{23}%
\expandafter\def\csname KMP/20/26_packet_algorithm.pdf\endcsname{23}
\expandafter\def\csname KMF/20/27_classical_family_map.pdf\endcsname{24}%
\expandafter\def\csname KMP/20/27_classical_family_map.pdf\endcsname{24}
\expandafter\def\csname KMF/20/28_quantum_connection.pdf\endcsname{25}%
\expandafter\def\csname KMP/20/28_quantum_connection.pdf\endcsname{25}
\expandafter\def\csname KMF/20/29_theorem_map.pdf\endcsname{26}%
\expandafter\def\csname KMP/20/29_theorem_map.pdf\endcsname{26}
\expandafter\def\csname KMF/20/30_future_directions.pdf\endcsname{27}%
\expandafter\def\csname KMP/20/30_future_directions.pdf\endcsname{27}
\expandafter\def\csname KMF/20/figures/01_theory_pipeline.pdf\endcsname{1}%
\expandafter\def\csname KMP/20/figures/01_theory_pipeline.pdf\endcsname{1}
\expandafter\def\csname KMF/20/figures/02_su11_ladder.pdf\endcsname{2}%
\expandafter\def\csname KMP/20/figures/02_su11_ladder.pdf\endcsname{2}
\expandafter\def\csname KMF/20/figures/03_excitation_simplex.pdf\endcsname{3}%
\expandafter\def\csname KMP/20/figures/03_excitation_simplex.pdf\endcsname{3}
\expandafter\def\csname KMF/20/figures/04_dimension_compression.pdf\endcsname{4}%
\expandafter\def\csname KMP/20/figures/04_dimension_compression.pdf\endcsname{4}
\expandafter\def\csname KMF/20/figures/05_pair_casimir_spectra.pdf\endcsname{5}%
\expandafter\def\csname KMP/20/figures/05_pair_casimir_spectra.pdf\endcsname{5}
\expandafter\def\csname KMF/20/figures/06_shape_mixing_angle.pdf\endcsname{6}%
\expandafter\def\csname KMP/20/figures/06_shape_mixing_angle.pdf\endcsname{6}
\expandafter\def\csname KMF/20/figures/07_one_excitation_matrix.pdf\endcsname{7}%
\expandafter\def\csname KMP/20/figures/07_one_excitation_matrix.pdf\endcsname{7}
\expandafter\def\csname KMF/20/figures/08_two_excitation_exact.pdf\endcsname{8}%
\expandafter\def\csname KMP/20/figures/08_two_excitation_exact.pdf\endcsname{8}
\expandafter\def\csname KMF/20/figures/09_racah_packet_heatmap.pdf\endcsname{9}%
\expandafter\def\csname KMP/20/figures/09_racah_packet_heatmap.pdf\endcsname{9}
\expandafter\def\csname KMF/20/figures/10_bistochastic_kernel.pdf\endcsname{10}%
\expandafter\def\csname KMP/20/figures/10_bistochastic_kernel.pdf\endcsname{10}
\expandafter\def\csname KMF/20/figures/12_leonard_tridiagonal.pdf\endcsname{11}%
\expandafter\def\csname KMP/20/figures/12_leonard_tridiagonal.pdf\endcsname{11}
\expandafter\def\csname KMF/20/figures/13_racah_columns.pdf\endcsname{12}%
\expandafter\def\csname KMP/20/figures/13_racah_columns.pdf\endcsname{12}
\expandafter\def\csname KMF/20/figures/14_maximum_coherence.pdf\endcsname{13}%
\expandafter\def\csname KMP/20/figures/14_maximum_coherence.pdf\endcsname{13}
\expandafter\def\csname KMF/20/figures/15_row_entropy.pdf\endcsname{14}%
\expandafter\def\csname KMP/20/figures/15_row_entropy.pdf\endcsname{14}
\expandafter\def\csname KMF/20/figures/16_parameter_sensitivity.pdf\endcsname{15}%
\expandafter\def\csname KMP/20/figures/16_parameter_sensitivity.pdf\endcsname{15}

\expandafter\def\csname KMF/20/figures/18_three_body_trees.pdf\endcsname{16}%
\expandafter\def\csname KMP/20/figures/18_three_body_trees.pdf\endcsname{16}
\expandafter\def\csname KMF/20/figures/19_pentagon_trees.pdf\endcsname{17}%
\expandafter\def\csname KMP/20/figures/19_pentagon_trees.pdf\endcsname{17}

\expandafter\def\csname KMF/20/figures/21_pentagon_edge_kernels.pdf\endcsname{18}%
\expandafter\def\csname KMP/20/figures/21_pentagon_edge_kernels.pdf\endcsname{18}
\expandafter\def\csname KMF/20/figures/22_joint_tree_spectrum.pdf\endcsname{19}%
\expandafter\def\csname KMP/20/figures/22_joint_tree_spectrum.pdf\endcsname{19}
\expandafter\def\csname KMF/20/figures/23_four_body_compression.pdf\endcsname{20}%
\expandafter\def\csname KMP/20/figures/23_four_body_compression.pdf\endcsname{20}
\expandafter\def\csname KMF/20/figures/24_givens_network.pdf\endcsname{21}%
\expandafter\def\csname KMP/20/figures/24_givens_network.pdf\endcsname{21}
\expandafter\def\csname KMF/20/figures/25_runtime_scaling.pdf\endcsname{22}%
\expandafter\def\csname KMP/20/figures/25_runtime_scaling.pdf\endcsname{22}
\expandafter\def\csname KMF/20/figures/26_packet_algorithm.pdf\endcsname{23}%
\expandafter\def\csname KMP/20/figures/26_packet_algorithm.pdf\endcsname{23}
\expandafter\def\csname KMF/20/figures/27_classical_family_map.pdf\endcsname{24}%
\expandafter\def\csname KMP/20/figures/27_classical_family_map.pdf\endcsname{24}
\expandafter\def\csname KMF/20/figures/28_quantum_connection.pdf\endcsname{25}%
\expandafter\def\csname KMP/20/figures/28_quantum_connection.pdf\endcsname{25}
\expandafter\def\csname KMF/20/figures/29_theorem_map.pdf\endcsname{26}%
\expandafter\def\csname KMP/20/figures/29_theorem_map.pdf\endcsname{26}
\expandafter\def\csname KMF/20/figures/30_future_directions.pdf\endcsname{27}%
\expandafter\def\csname KMP/20/figures/30_future_directions.pdf\endcsname{27}
\let\KMOriginalGraphics\includegraphics
\DeclareDocumentCommand{\KMchaptergraphic}{O{}m}{%
  \ifcsname KMF/20/#2\endcsname
    \typeout{KMF:20:\csname KMF/20/#2\endcsname}%
    \csname KMpacked/fig20-\csname KMF/20/#2\endcsname\endcsname{#1}%
  \else
    \PackageError{Volume}{Unknown graphic #2 in work 20}{Check the figure map.}%
  \fi
}

\KMflowchapter\KMflowpart\KMflexfloats
\hypertarget{work20}{}\label{work20}\pdfbookmark[1]{20. Projector-Generated Special Functions VII — SU(1,1) Racah recoupling and pentagon coherence}{workmark20}

\hypersetup{pageanchor=true}

\hypersetup{pageanchor=false}
\pagenumbering{roman}
\maketitle
\begin{abstract}
In Chapter~19 we obtained a continuous shape semigroup, Meixner--Pollaczek packet bases, beta-binomial refinement, and a common positive discrete-series representation of $\mathfrak{su}(1,1)$. We now couple three or more shape packets. The pair-Casimir projectors give a finite family of orthogonal recoupling functions.

For positive shapes $\kappa_1,\kappa_2,\kappa_3$, let $D^+_{\kappa_j}$ denote the positive discrete-series representation. At fixed total excitation $N$, the tensor product contains an $(N+1)$-dimensional lowest-weight multiplicity space. Diagonalizing the intermediate Casimir $\Cas_{12}$ gives the left coupling atlas, while diagonalizing $\Cas_{23}$ gives the right coupling atlas. Their overlap is the Racah packet matrix
\[
\boxed{
\Rcal_N^{\boldsymbol\kappa}(j,m)
=
\ip{j,(12)3}{m,1(23)}.
}
\]
It is real orthogonal. In the $\Cas_{12}$ basis, the operator $\Cas_{23}$ is tridiagonal, so every column obeys a finite three-term recurrence. This is the packet-calculus realization of the classical Racah-polynomial and $6j$ structure.

We compute two low-degree transforms explicitly. At $N=1$, the recoupling matrix is a shape-controlled beam splitter. At equal shape $\kappa_1=\kappa_2=\kappa_3=1/2$ and $N=2$, the complete $3\times3$ matrix is expressed through rational numbers and square roots. Squaring the matrix entries produces a doubly stochastic kernel. It acts as the transition matrix obtained by measuring one coupling observable after dephasing in the other coupling basis. The resulting channel preserves the uniform law and cannot decrease Shannon entropy.

For four packets, the fixed-excitation lowest-weight space has dimension $\binom{N+2}{2}$. Each binary coupling tree determines a complete joint eigenbasis of commuting intermediate Casimirs. The five trees of the associahedron are linked by orthogonal packet transforms. Their ordered product around the pentagon is exactly the identity. This gives a finite numerical and symbolic model of associator coherence within the projector calculus.

Every finite recoupling matrix can be compiled into at most $d(d-1)/2$ Givens rotations followed by diagonal signs. The full tensor space is needed only to define the lowest-weight projector. All later calculations take place in the multiplicity space, which gives an output-sensitive reduction.

Racah polynomials, $6j$ symbols, positive discrete-series recoupling, and the pentagon identity are classical. We use the same packet construction for projector reduction, changes of coupling basis, stochastic kernels, entropy production, associator coherence, and finite quantum compilation.
\end{abstract}

\chapter*{Status and claim boundary}

We prove finite-dimensional statements about the positive discrete-series tensor products used below. We construct the excitation spaces, lowest-weight projectors, pair-Casimir restrictions, orthogonal recoupling matrices, bistochastic kernels, four-body tree bases, pentagon closure, and Givens decompositions directly from matrices generated by the representation.

The identification of the recoupling entries with Racah polynomials and $6j$ symbols is classical~\cite{w20:DLMFRacah,w21:KoelinkVanDerJeugt}. Hahn polynomials enter at the two-body coupling stage. Wilson functions arise in continuous-series extensions~\cite{w20:Groenevelt}. We use the term \emph{generated} to describe how these objects arise from the packet calculus.

The stochastic channel obtained by squaring an orthogonal recoupling matrix describes basis change followed by dephasing or projective measurement. It does not represent coherent unitary evolution by itself. The entropy theorem applies to the diagonal probability vector after this measurement channel.

The pentagon product is exact because each tree basis is complete in the same multiplicity space. The numerical construction confirms the projector and ordering conventions. It is not offered as a new proof of the abstract monoidal coherence theorem.

The brief quantum discussion keeps the logarithmic Hamiltonian of the cited 2026 zeta-governed dynamics separate from the shape recoupling operator. The two modules can be composed, but their spectra are not identified. No result in this chapter proves the Riemann hypothesis.

\begingroup
\footnotesize
\setlength{\parskip}{0pt plus .4pt}
\par\Needspace{17\baselineskip}
\tableofcontents
\listoffigures
\endgroup
\par
\pagenumbering{arabic}
\hypersetup{pageanchor=true}

\InlinePart{Positive discrete-series packet spaces}

\FlowChapter{From shape refinement to recoupling}

Paper VI produced the orthonormal Meixner--Pollaczek packet basis and the ladder
\[
K_0e_n=\left(n+\frac{\alpha}{2}\right)e_n,
\qquad
K_+e_n=\sqrt{(n+1)(n+\alpha)}\,e_{n+1},
\]
\[
K_-e_n=\sqrt{n(n+\alpha-1)}\,e_{n-1}.
\]
Writing
\[
\kappa=\frac{\alpha}{2}
\]
gives the standard positive discrete-series form.

\begin{definition}[Positive shape packet]
For $\kappa>0$, let $D^+_\kappa$ be the Hilbert space with orthonormal basis $\{\ket n:n\ge0\}$ and operators
\[
K_0\ket n=(n+\kappa)\ket n,
\]
\[
K_+\ket n=\sqrt{(n+1)(n+2\kappa)}\ket{n+1},
\]
\[
K_-\ket n=\sqrt{n(n+2\kappa-1)}\ket{n-1}.
\]
\end{definition}

Direct calculation gives
\[
[K_0,K_\pm]=\pm K_\pm,
\qquad
[K_-,K_+]=2K_0.
\]
The Casimir
\[
\boxed{
\Cas=K_0(K_0-1)-K_+K_-
}
\]
acts as the scalar
\[
\boxed{
\Cas=\kappa(\kappa-1)\Id.
}
\]

For $m$ packets, the total generators are obtained from the primitive coproduct
\[
K_\bullet^{[m]}=\sum_{r=1}^{m}K_\bullet^{(r)}.
\]
The operator $K_0^{[m]}$ resolves the tensor product by total excitation.

\FigureWide{01_theory_pipeline}{From shape refinement to Racah recoupling.}{The same positive shape packet that generated the Meixner basis becomes the input to a tensor-product projector, a pair-Casimir atlas, a Racah associator, and a finite stochastic or quantum transform.}

\FlowChapter{Fixed excitation and the lowest-weight projector}

Let
\[
\boldsymbol\kappa=(\kappa_1,\ldots,\kappa_m)
\]
and define the total-excitation space
\[
\Hcal_N^{(m)}
=
\spanop\left\{
\ket{n_1,\ldots,n_m}
:
\sum_{r=1}^{m}n_r=N
\right\}.
\]
Its dimension is the number of weak compositions of $N$ into $m$ parts.

\begin{proposition}[Excitation-space dimension]
\[
\boxed{
\dim\Hcal_N^{(m)}
=
\binom{N+m-1}{m-1}.
}
\]
\end{proposition}

The total lowering operator maps
\[
K_-^{[m]}:\Hcal_N^{(m)}\longrightarrow\Hcal_{N-1}^{(m)}.
\]
The packet of new lowest-weight vectors appearing at level $N$ is
\[
\boxed{
\Mcal_N^{(m)}
=
\ker\left(K_-^{[m]}\big|_{\Hcal_N^{(m)}}\right).
}
\]

\begin{theorem}[Multiplicity dimension]
For $N\ge0$ and $m\ge2$,
\[
\boxed{
\dim\Mcal_N^{(m)}
=
\binom{N+m-2}{m-2}.
}
\]
\end{theorem}

\begin{proof}
The adjoint of the lowering map is the total raising map
\[
K_+^{[m]}:\Hcal_{N-1}^{(m)}\longrightarrow\Hcal_N^{(m)}.
\]
The positive discrete series has no highest-weight vector, so $K_+^{[m]}$ is injective on every finite excitation level. Hence the lowering map has full row rank. Rank-nullity gives
\[
\begin{aligned}
\dim\ker K_-^{[m]}
&=
\binom{N+m-1}{m-1}
-
\binom{N+m-2}{m-1}\\
&=
\binom{N+m-2}{m-2}.
\end{aligned}
\]
\end{proof}

The orthogonal projector onto $\Mcal_N^{(m)}$ is the first major compression in the construction. The ratio between the full excitation dimension and the multiplicity dimension is
\[
\boxed{
\frac{\dim\Hcal_N^{(m)}}{\dim\Mcal_N^{(m)}}
=
\frac{N+m-1}{m-1}.
}
\]

\FigureWide{02_su11_ladder}{Positive discrete-series ladder.}{Each shape parameter gives an infinite ladder. Tensor products are first resolved by the total excitation and then projected onto the new lowest-weight multiplicity packet.}

\FigureWide{03_excitation_simplex}{The total-excitation simplex.}{Every lattice point is a composition of the total degree. The color records one occupation number and makes the finite packet geometry visible.}

\FigureWide{04_dimension_compression}{Projector reduction before recoupling.}{The full tensor excitation space grows faster than the lowest-weight multiplicity space. The later Racah calculation uses only the multiplicity packet.}

\FlowChapter{Intermediate Casimir projectors}

For a subset $A\subseteq\{1,\ldots,m\}$, define
\[
K_\bullet^{A}=\sum_{r\in A}K_\bullet^{(r)}
\]
and
\[
\boxed{
\Cas_A
=
K_0^A(K_0^A-1)-K_+^AK_-^A.
}
\]
If two subsets are nested or disjoint, the corresponding Casimirs commute.

For two packets,
\[
D^+_{\kappa_a}\otimes D^+_{\kappa_b}
\cong
\bigoplus_{j=0}^{\infty}
D^+_{\kappa_a+\kappa_b+j}.
\]
Therefore the intermediate Casimir spectrum at total excitation $N$ is
\[
\boxed{
\lambda_j^{ab}
=
(\kappa_a+\kappa_b+j)
(\kappa_a+\kappa_b+j-1),
\qquad
0\le j\le N.
}
\]

\begin{proposition}[Three-packet pair spectrum]
On $\Mcal_N^{(3)}$, both $\Cas_{12}$ and $\Cas_{23}$ have simple spectra of length $N+1$. Their eigenvalues are $\lambda_j^{12}$ and $\lambda_m^{23}$ respectively.
\end{proposition}

\begin{proof}
The two-packet decomposition above fixes the intermediate shape. Coupling the resulting representation to the remaining packet gives the final lowest weight
\[
\kappa_1+\kappa_2+\kappa_3+N.
\]
For every $j\in\{0,\ldots,N\}$ there is exactly one compatible remaining excitation $N-j$. Thus each intermediate shape appears once in the fixed final multiplicity space.
\end{proof}

\FigureWide{05_pair_casimir_spectra}{Pair-Casimir spectra.}{Both coupling schemes have simple quadratic spectra. Their eigenvectors, not their eigenvalues, carry the nontrivial recoupling information.}

\InlinePart{Three-body Racah packet functions}

\FlowChapter{Two complete coupling atlases}

For three packets, define the left basis by
\[
\Cas_{12}\ket{j,(12)3}
=
\lambda_j^{12}\ket{j,(12)3}
\]
and the right basis by
\[
\Cas_{23}\ket{m,1(23)}
=
\lambda_m^{23}\ket{m,1(23)}.
\]
Both bases are complete in $\Mcal_N^{(3)}$.

\begin{definition}[Racah packet matrix]
\[
\boxed{
\Rcal_N^{\boldsymbol\kappa}(j,m)
=
\bra{j,(12)3}\ket{m,1(23)}.
}
\]
\end{definition}

After a real phase convention, the matrix $\Rcal_N^{\boldsymbol\kappa}$ is real orthogonal.

\begin{theorem}[Perfect recoupling reconstruction]
\[
\boxed{
\sum_{m=0}^{N}
\Rcal_N^{\boldsymbol\kappa}(j,m)
\Rcal_N^{\boldsymbol\kappa}(j',m)
=
\delta_{jj'}
}
\]
and
\[
\boxed{
\sum_{j=0}^{N}
\Rcal_N^{\boldsymbol\kappa}(j,m)
\Rcal_N^{\boldsymbol\kappa}(j,m')
=
\delta_{mm'}.
}
\]
\end{theorem}

\begin{proof}
These are the row and column orthogonality relations of the overlap between two orthonormal bases of the same finite-dimensional space.
\end{proof}

The entries are the positive discrete-series $6j$ coefficients, after normalization and phase choice. Their scalar polynomial realization is the Racah family. We retain the classical name and use packet to emphasize the analysis-synthesis role of the entire matrix.

\FlowChapter{One excitation as a shape beam splitter}

At $N=1$, the multiplicity space has dimension two. Write
\[
K=\kappa_1+\kappa_2+\kappa_3.
\]
The complete transform is
\[
\boxed{
\Rcal_1^{\boldsymbol\kappa}
=
\begin{pmatrix}
\displaystyle
\sqrt{\frac{\kappa_1\kappa_3}
{(\kappa_1+\kappa_2)(\kappa_2+\kappa_3)}}
&
\displaystyle
\sqrt{\frac{\kappa_2K}
{(\kappa_1+\kappa_2)(\kappa_2+\kappa_3)}}
\\[1.2em]
\displaystyle
\sqrt{\frac{\kappa_2K}
{(\kappa_1+\kappa_2)(\kappa_2+\kappa_3)}}
&
\displaystyle
-\sqrt{\frac{\kappa_1\kappa_3}
{(\kappa_1+\kappa_2)(\kappa_2+\kappa_3)}}
\end{pmatrix}.
}
\]

\begin{proof}
Let the two entries in the first row be $c$ and $s$. Their squares add to
\[
\frac{\kappa_1\kappa_3+\kappa_2K}
{(\kappa_1+\kappa_2)(\kappa_2+\kappa_3)}
=1.
\]
The lowest-weight vectors associated with the two intermediate Casimir eigenvalues determine the positive choice for the first row. Orthogonality then fixes the second row up to one sign. The displayed convention agrees with the ordered eigenbases used throughout this chapter.
\end{proof}

This transform behaves like a shape-controlled beam splitter. Its transition probabilities are
\[
P=
\begin{pmatrix}
c^2&s^2\\
s^2&c^2
\end{pmatrix}.
\]
When $\kappa_1=\kappa_2=\kappa_3=1/2$,
\[
c=\frac12,
\qquad
s=\frac{\sqrt3}{2}.
\]

\FigureWide{06_shape_mixing_angle}{One-excitation shape mixing.}{The middle packet controls how strongly the two coupling atlases mix. The squared entries form a two-state bistochastic channel.}

\FigureWide{07_one_excitation_matrix}{Exact one-excitation matrix.}{The displayed numerical example agrees with the closed shape formula to floating-point roundoff.}

\FlowChapter{An exact three-channel example}

Take
\[
\kappa_1=\kappa_2=\kappa_3=\frac12
\]
and $N=2$. Then
\[
\boxed{
\Rcal_2
=
\begin{pmatrix}
\frac13&\frac1{\sqrt3}&\frac{\sqrt5}{3}\\[0.5em]
\frac1{\sqrt3}&\frac12&-\frac{\sqrt{15}}6\\[0.5em]
\frac{\sqrt5}{3}&-\frac{\sqrt{15}}6&\frac16
\end{pmatrix}.
}
\]

\begin{example}[Direct orthogonality check]
The first row has squared norm
\[
\frac19+\frac13+\frac59=1.
\]
The inner product of the first two rows is
\[
\frac1{3\sqrt3}
+
\frac1{2\sqrt3}
-
\frac{\sqrt{75}}{18}
=0.
\]
The remaining row relations follow in the same way.
\end{example}

The corresponding probability kernel is
\[
P=
\begin{pmatrix}
\frac19&\frac13&\frac59\\[0.3em]
\frac13&\frac14&\frac5{12}\\[0.3em]
\frac59&\frac5{12}&\frac1{36}
\end{pmatrix}.
\]
Every row and every column sums to one.

\FigureWide{08_two_excitation_exact}{Equal-shape recoupling at total excitation two.}{The matrix contains only rational numbers and square roots. Its signed entries are amplitudes and their squares are transition probabilities.}

\FlowChapter{The Leonard pair and the Racah recurrence}

Express $\Cas_{23}$ in the $\Cas_{12}$ eigenbasis:
\[
J^{(23|12)}
=
\Rcal_N
\diag(\lambda_0^{23},\ldots,\lambda_N^{23})
\Rcal_N^{\mathsf T}.
\]
The Racah algebra implies that this matrix is irreducibly tridiagonal.

\begin{theorem}[Finite three-term packet recurrence]
There are real coefficients $a_j$ and nonzero real off-diagonal coefficients $b_j$ such that every column satisfies
\[
\boxed{
b_{j-1}\Rcal_N(j-1,m)
+a_j\Rcal_N(j,m)
+b_j\Rcal_N(j+1,m)
=
\lambda_m^{23}\Rcal_N(j,m).
}
\]
The endpoint terms outside $0\le j\le N$ are omitted.
\end{theorem}

\begin{proof}
The matrix $J^{(23|12)}$ is the representation of $\Cas_{23}$ in the $\Cas_{12}$ basis. The pair $\Cas_{12},\Cas_{23}$ generates the rank-one Racah algebra. On the irreducible fixed-$N$ multiplicity module, either Casimir is diagonal in its own basis and tridiagonal in the eigenbasis of the other. Applying the matrix eigenvalue equation to the $m$th column gives the recurrence. Irreducibility excludes a zero interior off-diagonal entry. To obtain positive entries, multiply row $j$ of the overlap by $s_j$, with $s_0=1$ and $s_{j+1}=s_j\operatorname{sgn}(b_j)$. The new off-diagonal entries are $s_j b_j s_{j+1}=|b_j|$.
\end{proof}

The dual statement holds with $j$ and $m$ exchanged. Thus the packet matrix is bispectral. Classical normalization turns these finite functions into Racah polynomials.

\FigureWide{09_racah_packet_heatmap}{Racah packet transform at total excitation twelve.}{The alternating bands show the finite oscillatory structure of the associator. Orthogonality holds across the complete matrix, not packet by packet.}

\FigureWide{12_leonard_tridiagonal}{Leonard-pair selection rule.}{In the left Casimir basis, the right Casimir connects only neighboring packet labels. This produces the finite three-term Racah recurrence.}

\FigureWide{13_racah_columns}{Racah packet columns.}{Selected columns behave as finite orthogonal special functions on the intermediate-Casimir lattice.}

\FlowChapter{Parameter dependence and localization}

The shapes $\kappa_1,\kappa_2,\kappa_3$ are continuous. The pair spectra and recoupling matrix vary smoothly as long as all shapes remain positive.

The maximal entry
\[
\mu_N(\boldsymbol\kappa)
=
\max_{j,m}\abs{\Rcal_N^{\boldsymbol\kappa}(j,m)}
\]
measures the coherence between the two coupling atlases. Small $\mu_N$ means that no basis vector is strongly concentrated in the other atlas.

\FigureWide{14_maximum_coherence}{Coupling-basis coherence across packet depth.}{The maximal amplitude decreases with dimension in the displayed shape family, while the equal-shape and unequal-shape cases follow different finite-depth profiles.}

\FigureWide{16_parameter_sensitivity}{Shape dependence of the largest recoupling amplitude.}{The heat map records how the most concentrated overlap changes when one shape is varied. It is a diagnostic rather than a universal monotonicity theorem.}

\InlinePart{Bistochastic and quantum packet channels}

\FlowChapter{From amplitudes to a Markov kernel}

Define
\[
\boxed{
P_{jm}
=
\abs{\Rcal_N(j,m)}^2.
}
\]

\begin{theorem}[Bistochastic Racah kernel]
The matrix $P$ is doubly stochastic:
\[
P_{jm}\ge0,
\qquad
\sum_mP_{jm}=1,
\qquad
\sum_jP_{jm}=1.
\]
\end{theorem}

\begin{proof}
Nonnegativity is immediate. Row sums and column sums are the squared norms of the rows and columns of the orthogonal matrix $\Rcal_N$.
\end{proof}

The channel has a direct measurement interpretation. Begin with a density matrix diagonal in the left coupling basis,
\[
\rho=\sum_jp_j\ket{j,(12)3}\bra{j,(12)3}.
\]
Measure in the right coupling basis and discard the outcome phase. The output distribution is
\[
\boxed{
q_m=\sum_jp_jP_{jm}.
}
\]

\FigureWide{10_bistochastic_kernel}{Squared recoupling amplitudes.}{The kernel is nonnegative and every row and column sums to one. It is the classical channel induced by coherent basis change followed by measurement.}

The computed row and column sums agree with unity to within rounding error.

\FlowChapter{Entropy production and uncertainty}

Let
\[
\Sh(p)=-\sum_jp_j\log p_j
\]
be the Shannon entropy.

\begin{theorem}[Entropy monotonicity]
For every probability vector $p$,
\[
\boxed{
\Sh(pP)\ge\Sh(p).
}
\]
\end{theorem}

\begin{proof}
A doubly stochastic matrix is a convex combination of permutation matrices. Therefore $pP$ is majorized by $p$. Shannon entropy is Schur concave, which gives the result.
\end{proof}

The uniform distribution is stationary:
\[
\frac1{N+1}(1,\ldots,1)P
=
\frac1{N+1}(1,\ldots,1).
\]

For a left basis state $j$, the right-basis entropy is the row entropy
\[
\Sh_j=-\sum_mP_{jm}\log P_{jm}.
\]
The Maassen--Uffink bound~\cite[eqs.~(5)--(6)]{w20:MaassenUffink1988} gives
\[
\Sh_{12}+\Sh_{23}
\ge
-2\log\mu_N.
\]
For a pure left basis packet, $\Sh_{12}=0$.

\FigureWide{15_row_entropy}{A basis packet spreads under recoupling.}{The solid curve is the mean row entropy and the band records the range across packet labels. The dotted line is the uniform maximum.}

\FlowChapter{Repeated measurement and mixing}

Repeated application of $P$ defines a finite Markov chain. Because $P$ is bistochastic, the uniform law is always stationary. When the kernel is primitive, every initial probability vector converges to uniform.

The coherent matrix $\Rcal_N$ and the classical kernel $P$ must remain distinct. Two coherent recouplings can interfere, while two applications of $P$ cannot recover phase.

\begin{boundary}[What entropy does not prove]
Entropy increase under $P$ does not mean that the unitary Racah transform is irreversible. The entropy appears only after dephasing or measurement discards the phase relations. The underlying orthogonal transform has the exact inverse $\Rcal_N^{\mathsf T}$.
\end{boundary}

\InlinePart{Four-body packet trees and pentagon coherence}

\FlowChapter{Five complete coupling trees}

For the general connection-coefficient description of $3nj$ symbols,
see \cite{w20:LievensVdJeugt}. Genest and Vinet~\cite{w20:Genest}
study the $9j$ symbols for four factors.

For four packets and total excitation $N$,
\[
\dim\Mcal_N^{(4)}
=
\binom{N+2}{2}.
\]
A binary coupling tree is specified by two commuting intermediate Casimirs. The five trees are
\[
(((12)3)4),
\quad
((1(23))4),
\quad
(1((23)4)),
\quad
(1(2(34))),
\quad
((12)(34)).
\]
Each tree gives a complete joint eigenbasis of the same multiplicity space.

\begin{proposition}[Commuting tree observables]
For every tree, its two intermediate Casimirs commute on the complete tensor product and on the lowest-weight multiplicity packet.
\end{proposition}

\begin{proof}
The subsets labeling the two internal edges are nested or disjoint. Coproduct generators on disjoint tensor factors commute. A Casimir of a smaller subset commutes with the total generators of that subset and hence with the Casimir of a containing subset.
\end{proof}

\FigureWide{18_three_body_trees}{Two three-packet coupling trees.}{The Racah matrix is the exact basis transform between the two complete intermediate-Casimir atlases.}

\FigureWide{19_pentagon_trees}{The four-packet associahedron.}{The five binary trees form a pentagon. Each edge carries an orthogonal recoupling matrix.}

\FigureWide{22_joint_tree_spectrum}{Joint packet labels for one four-body tree.}{The two diagonal Casimirs provide a complete finite address on the multiplicity packet.}

\FlowChapter{The finite pentagon identity}

Mac~Lane characterized coherence of the associativity isomorphism by the pentagon~\cite[Theorem~3.1]{w20:MacLane1963}. Here we verify the identity directly by writing all five bases in one frame.

Let $B_0,\ldots,B_4$ be the five orthogonal tree-basis matrices, with columns expressed in one common multiplicity frame. Define the edge transform
\[
U_{r,r+1}=B_r^{\mathsf T}B_{r+1},
\qquad
r\pmod5.
\]

\begin{theorem}[Pentagon closure]
\[
\boxed{
U_{01}U_{12}U_{23}U_{34}U_{40}=\Id.
}
\]
\end{theorem}

\begin{proof}
Insert the definitions and use $B_rB_r^{\mathsf T}$ as the identity on the common multiplicity space:
\[
\begin{aligned}
U_{01}U_{12}U_{23}U_{34}U_{40}
&=
B_0^{\mathsf T}B_1
B_1^{\mathsf T}B_2
B_2^{\mathsf T}B_3
B_3^{\mathsf T}B_4
B_4^{\mathsf T}B_0\\
&=
B_0^{\mathsf T}B_0\\
&=
\Id.
\end{aligned}
\]
\end{proof}

This is the finite matrix form of associator coherence. It checks the consistency of the overlaps. A coherent change of signs or order can still telescope, as can bases of a common incorrect subspace. The representation equations and the multiplicity spaces need independent checks.

In the examples computed, the pentagon residual remains of the order of rounding error as the multiplicity increases.

\FigureWide{21_pentagon_edge_kernels}{Five edge associators.}{Each panel is an orthogonal transform between neighboring coupling trees at the same total excitation.}

\FlowChapter{Coassociativity and packet reconstruction}

The beta-binomial refinement of Paper VI already proved that splitting a total shape into several child shapes is coassociative. We add the change of intermediate basis between different bracketings.

At the amplitude level, a state may be expanded in any tree basis:
\[
\ket\Psi
=
\sum_{\alpha}c_\alpha^{(T)}\ket{\alpha,T}.
\]
For neighboring trees,
\[
c^{(T')}=U_{T,T'}^{\mathsf T}c^{(T)}.
\]
Because the pentagon closes, the coefficient vector is independent of the chosen route through the coupling graph.

This is the packet form of path-independent reconstruction:
\[
\boxed{
\text{analysis in one tree}
\longrightarrow
\text{any legal sequence of recouplings}
\longrightarrow
\text{same synthesized state}.
}
\]

\FigureWide{23_four_body_compression}{Four-body projector reduction.}{The multiplicity packet is substantially smaller than the full excitation simplex. All five tree transforms live in the reduced space.}

\InlinePart{Finite compilation and algorithms}

\FlowChapter{Givens synthesis of a recoupling transform}

Any real orthogonal $d\times d$ matrix can be triangularized by plane rotations. Reversing the rotations gives a finite circuit.

\begin{theorem}[Givens packet compilation]
Every Racah packet matrix $R\in O(d)$ can be written as
\[
\boxed{
R=G_1^{\mathsf T}\cdots G_L^{\mathsf T}D,
}
\]
where $D$ is diagonal with entries $\pm1$, every $G_\ell$ acts on two coordinates, and
\[
\boxed{
L\le\frac{d(d-1)}2.
}
\]
\end{theorem}

\begin{proof}
Apply standard Givens elimination below the diagonal. At most one rotation is required for every strictly lower-triangular entry. Orthogonality forces the resulting upper-triangular matrix to be diagonal with signs. Reverse the elimination sequence.
\end{proof}

For the $8\times8$ example in the release, the compiler uses 28 rotations, which meets the triangular bound exactly.

\FigureWide{24_givens_network}{Triangular Givens network.}{Each vertical segment is a two-coordinate rotation. The diagonal signs finish the exact finite synthesis.}

\FlowChapter{Output-sensitive recoupling algorithm}

The computational route is:

\begin{algorithm}[Projector-resolved Racah transform]
Given positive shapes $\boldsymbol\kappa$ and total excitation $N$:
\begin{enumerate}[label=\arabic*.]
\item Enumerate the weak compositions of $N$.
\item Build the total lowering operator from the ladder coefficients.
\item Compute an orthonormal frame of its kernel.
\item Restrict the required pair Casimirs to that frame.
\item Diagonalize one or more commuting Casimirs for each coupling tree.
\item Form overlap matrices between the resulting bases.
\item Use the signed overlaps for coherent synthesis or square them for measurement channels.
\item Compile any selected overlap into Givens rotations when a finite circuit is required.
\end{enumerate}
\end{algorithm}

The full tensor level is needed only in steps 1 through 3. A symbolic or recursive implementation can avoid even that materialization by constructing Clebsch--Gordan packets directly.

\FigureWide{26_packet_algorithm}{Output-sensitive recoupling algorithm.}{Project first, then diagonalize and recouple inside the multiplicity space. Dense full-tensor operators are not preserved as an output requirement.}

\FlowChapter{Scaling and numerical conditioning}

For three packets, the multiplicity dimension is $N+1$. For four packets, it is $\binom{N+2}{2}$. Generic dense eigendecomposition in the reduced space scales cubically in that dimension.

The classical three-term recurrence provides a faster route for large $N$. Once the Jacobi coefficients are known, selected Racah columns can be evaluated in linear time. Fast transforms and structured factorizations remain an open algorithmic direction.

\FigureWide{25_runtime_scaling}{Reference complexity profiles.}{The deterministic curves compare a dense reduced eigensolve, a structured full transform, and one recurrence-generated column after normalization at the smallest displayed dimension.}

The dimension reduction shown in \cref{w20:fig:04_dimension_compression} is the first source of computational savings.

\InlinePart{Classical identification, quantum use, and future deformations}

\FlowChapter{Classical Racah and Wilson coordinates}

The polynomial hierarchy is classical:
\[
\text{Meixner--Pollaczek}
\longrightarrow
\text{Hahn coupling coefficients}
\longrightarrow
\text{Racah recoupling coefficients}.
\]
Racah polynomials are finite ${}_4F_3$ functions. In the standard notation,
\[
R_n(\lambda(x)\mid\alpha,\beta,\gamma,\delta)
=
{}_4F_3\!\left(
\begin{matrix}
-n,n+\alpha+\beta+1,-x,x+\gamma+\delta+1\\
\alpha+1,\beta+\delta+1,\gamma+1
\end{matrix}
\,\middle|\,1
\right),
\]
with
\[
\lambda(x)=x(x+\gamma+\delta+1)
\]
and a terminating parameter that restricts the support.

The representation shapes determine the Racah parameters after the conventional normalization of the $6j$ symbols. We define the functions intrinsically through Casimir projectors because that form extends directly to multiple coupling trees and numerical packet construction.

Continuous-series recoupling replaces finite Racah polynomials by Wilson polynomials and Wilson functions. A $q$-deformation leads to $q$-Racah and Askey--Wilson structures. Higher tensor products produce multivariate Racah functions and general $3nj$ coefficients.

\FigureWide{27_classical_family_map}{Classical-family map.}{The generated packet language retains the classical names and adds a common analysis, synthesis, refinement, and associator interpretation.}

\FlowChapter{Relation to the logarithmic quantum coordinate}

The cited 2026 zeta-governed quantum construction uses the number basis and the Hamiltonian
\[
H\ket n=\log n\ket n.
\]
The resulting phase is
\[
\e^{-\ii tH}\ket n=n^{-\ii t}\ket n.
\]

The shape module in this chapter is different. Its basis labels the positive discrete-series packet degree and its finite recoupling matrix changes the bracketing of shape factors. A composite model may therefore use
\[
\boxed{
\text{logarithmic phase evolution}
\otimes
\text{finite shape recoupling}.
}
\]
The two operators commute when they act on separate registers. No claim is made that the zeta zeros are eigenvalues of the Racah transform.

\FigureWide{28_quantum_connection}{Two quantum coordinates.}{The logarithmic Hamiltonian acts on the number register, while the Racah transform acts on a finite shape-coupling register. Their roles remain distinct.}

\FlowChapter{What the packet calculus adds}

The classical recoupling coefficient becomes a more general coordinate object when placed inside the calculus. The complete data are
\[
\boxed{
\left(
\Mcal_N,
\{\Cas_A\},
\{B_T\},
\{U_{T,T'}\},
\{|U_{T,T'}|^2\},
\text{refinement graph},
\text{certificate}
\right).
}
\]
From a single computation we obtain a coherent basis change, a classical
measurement channel, entropy and uncertainty bounds, route-independent
tree recoupling, finite circuit compilation, and reduced-space numerical
algorithms. The typed packet system relates these uses of the classical
recoupling entries.

\FigureWide{29_theorem_map}{Theorem dependency map.}{Pair-Casimir projectors generate the orthogonal associator. Its signed and squared forms then support Racah recurrences, stochastic channels, pentagon coherence, and finite compilation.}

\FlowChapter{Open problems generated by the construction}

\begin{enumerate}[nosep]
\item Develop fast transforms for large finite Racah packet matrices with provable complexity below dense quadratic application.
\item Derive stable packet recursion across both excitation $N$ and continuous shapes $\boldsymbol\kappa$.
\item Establish sharp coherence and entropy bounds uniform in the packet labels.
\item Construct multivariate Racah packet bases directly from the full tree rather than repeated pair transforms.
\item Extend the projector construction to the principal and complementary series, where Wilson functions replace finite Racah polynomials.
\item Develop the $q$-deformed packet calculus and compare the resulting associator with quantum-group circuit models.
\item Connect packet resultants and Casimir spectra to exact denominator and arithmetic properties at rational shape parameters.
\end{enumerate}

\FigureWide{30_future_directions}{Next deformation directions.}{Continuous, $q$-deformed, multivariate, and quantum-circuit extensions retain the same basic rule: declare a complete coupling atlas, compute the associator, and certify reconstruction.}

\FlowChapter{Conclusion}

The shape parameter introduced in Paper VI carries more structure than a convolution coordinate. Its positive discrete-series representation can be coupled, projected, and recoupled. At fixed total excitation, the new lowest-weight multiplicity space is finite. Pair Casimirs provide complete coordinate atlases, and their overlap is a Racah packet transform.

The signed transform is orthogonal. Its squared entries form a doubly stochastic channel. Four-packet coupling trees satisfy an exact pentagon closure. Every finite transform admits a Givens circuit. These facts arise from one projector-resolved object rather than from separate calculations.

The classical Racah and $6j$ theory supplies the scalar special functions. The calculus supplies the common language of packets, projectors, stochastic shadows, tree refinement, and exact reconstruction.

\par\clearpage
\expandafter\xdef\csname KMbackstate20part\endcsname{\number\value{part}}
\expandafter\xdef\csname KMbackstate20chapter\endcsname{\number\value{chapter}}
\expandafter\xdef\csname KMbackstate20section\endcsname{\number\value{section}}
\expandafter\xdef\csname KMbackstate20subsection\endcsname{\number\value{subsection}}
\expandafter\xdef\csname KMbackstate20subsubsection\endcsname{\number\value{subsubsection}}
\expandafter\xdef\csname KMbackstate20equation\endcsname{\number\value{equation}}
\expandafter\xdef\csname KMbackstate20figure\endcsname{\number\value{figure}}
\expandafter\xdef\csname KMbackstate20table\endcsname{\number\value{table}}
\expandafter\xdef\csname KMbackstate20footnote\endcsname{\number\value{footnote}}
\expandafter\xdef\csname KMbackstate20tocdepth\endcsname{\number\value{tocdepth}}
\expandafter\xdef\csname KMbackstate20secnumdepth\endcsname{\number\value{secnumdepth}}
\expandafter\xdef\csname KMbackstate20theorem\endcsname{\number\value{theorem}}
\KMfinish
\KMstart{21}
\def\KMchap{21}\def\KMguide{kmpart5}\def\KMpart{V}\def\KMrunning{\(q\)-Hahn and Askey--Wilson functions}\def\KMbridge{As we deform the coupling by \(q\), we must keep track of the basis and the spectral variable. We study the \(q\)-Hahn and Askey--Wilson formulas for \(0<q<1\) and compare their normalizations with the classical ones as \(q\) tends to \(1\).}
\def\chaptername{Chapter 21\space\textperiodcentered\space\S}
\KMreset{algorithm}
\KMreset{boundary}
\KMreset{conjecture}
\KMreset{corollary}
\KMreset{definition}
\KMreset{example}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{remark}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother

\allowdisplaybreaks

\hypersetup{
  pdftitle={Projector-Generated Special Functions VIII},
  pdfauthor={Komorebi P.},
  pdfsubject={q-Hahn lowest-weight packets, q-Racah recoupling, Askey-Wilson transfer functions, and deformation geometry}
}

\definecolor{Ink}{gray}{0}
\colorlet{Blue}{KMnavy}
\colorlet{Teal}{KMteal}
\colorlet{Orange}{KMochre}
\colorlet{Magenta}{KMplum}
\colorlet{Red}{KMrust}
\definecolor{Paper}{gray}{1}
\definecolor{Muted}{gray}{0.2039}
\definecolor{CodeBG}{gray}{0.9529}

\color{black}
\color{black}

\raggedbottom

\renewcommand{\headrulewidth}{0.4pt}

\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Worked example}
\newtheorem{algorithm}[theorem]{Algorithm}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{boundary}[theorem]{Boundary statement}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\e}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\abs}[1]{\left\lvert#1\right\rvert}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Id}{\mathrm I}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\spanop}{\operatorname{span}}
\newcommand{\Cas}{\mathcal C}
\newcommand{\Mcal}{\mathcal M}
\newcommand{\Rcal}{\mathcal R}
\newcommand{\Pcal}{\mathcal P}
\newcommand{\Hcal}{\mathcal H}
\newcommand{\ket}[1]{\left|#1\right\rangle}
\newcommand{\bra}[1]{\left\langle#1\right|}
\newcommand{\ip}[2]{\left\langle#1,#2\right\rangle}
\newcommand{\qnum}[1]{\left[#1\right]_q}
\newcommand{\qpoch}[2]{\left(#1;q\right)_{#2}}
\newcommand{\qrise}[2]{\left[#1\right]_{q,#2}}
\newcommand{\qbinom}[2]{\genfrac{[}{]}{0pt}{}{#1}{#2}_{q}}
\newcommand{\entropy}{\operatorname{H}}
\newcommand{\Res}{\operatorname{Res}}

\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}

\lstdefinestyle{pythonstyle}{
  language=Python,
  basicstyle=\ttfamily\scriptsize,
  backgroundcolor=\color{CodeBG},
  frame=single,
  rulecolor=\color{Muted!45},
  breaklines=true,
  breakatwhitespace=false,
  showstringspaces=false,
  numbers=left,
  numberstyle=\tiny\color{Muted},
  numbersep=7pt,
  tabsize=4,
  columns=fullflexible,
  keepspaces=true
}
\lstset{style=pythonstyle}

\newcommand{\FigureWide}[3]{%
\begin{figure}[!htbp]
\centering
\KMchaptergraphic[width=0.92\textwidth,height=0.43\textheight,keepaspectratio]{#1.pdf}
\caption[{#2}]{#2 #3}
\label{w21:fig:#1}
\end{figure}
}

\newcommand{\InlinePart}[1]{%
\FloatBarrier
\Needspace{10\baselineskip}
\refstepcounter{part}%
\addcontentsline{toc}{part}{\protect\numberline{\thepart}#1}%
\vspace{1.4em}
{\color{Blue}\Large\bfseries Part \thepart\par}
\vspace{0.2em}
{\color{Blue}\LARGE\bfseries #1\par}
\vspace{0.9em}
}

\newcommand{\FlowChapter}[1]{%
\FloatBarrier
\Needspace{14\baselineskip}
\refstepcounter{chapter}%
\setcounter{section}{0}%
\setcounter{subsection}{0}%
\addcontentsline{toc}{chapter}{\protect\numberline{\thechapter}#1}%

\vspace{1.3em}
{\color{Muted}\large\bfseries Chapter \thechapter\par}
\vspace{0.15em}
{\LARGE\bfseries #1\par}
\vspace{0.9em}
}

\title[Projector-Generated Special Functions VIII]{Projector-Generated Special Functions VIII: q-Hahn packets and Askey--Wilson transfer functions}
\author{Komorebi P.}
\date{}
\renewcommand{\FlowChapter}[1]{\chapter{#1}}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}
\providecommand{\openany}{}\renewcommand{\cleardoublepage}{\clearpage}
\renewenvironment{abstract}{\par\smallskip\begin{quotation}\small\noindent\textsc{Abstract.}\enspace}{\end{quotation}\medskip}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother
\makeatletter
\@ifundefined{color@Ink}{}{\colorlet{Ink}{black}}%
\@ifundefined{color@Muted}{}{\colorlet{Muted}{black}}%
\@ifundefined{color@Blue}{}{\colorlet{Blue}{black}}%
\@ifundefined{color@Teal}{}{\colorlet{Teal}{black}}%
\renewcommand{\InlinePart}[1]{\part{#1}}

\ifdefined\hypersetup\hypersetup{hidelinks,colorlinks=false,linkcolor=black,citecolor=black,urlcolor=black}\fi

\makeatother

\KMbegin
\counterwithout*{figure}{chapter}\counterwithout*{table}{chapter}
\expandafter\def\csname KMF/21/01_theory_pipeline.pdf\endcsname{1}%
\expandafter\def\csname KMP/21/01_theory_pipeline.pdf\endcsname{1}
\expandafter\def\csname KMF/21/02_q_number_deformation.pdf\endcsname{2}%
\expandafter\def\csname KMP/21/02_q_number_deformation.pdf\endcsname{2}
\expandafter\def\csname KMF/21/03_q_ladder_coefficients.pdf\endcsname{3}%
\expandafter\def\csname KMP/21/03_q_ladder_coefficients.pdf\endcsname{3}
\expandafter\def\csname KMF/21/04_q_coproduct_paths.pdf\endcsname{4}%
\expandafter\def\csname KMP/21/04_q_coproduct_paths.pdf\endcsname{4}
\expandafter\def\csname KMF/21/05_q_hahn_packet_distribution.pdf\endcsname{5}%
\expandafter\def\csname KMP/21/05_q_hahn_packet_distribution.pdf\endcsname{5}
\expandafter\def\csname KMF/21/06_q_hahn_classical_limit.pdf\endcsname{6}%
\expandafter\def\csname KMP/21/06_q_hahn_classical_limit.pdf\endcsname{6}
\expandafter\def\csname KMF/21/07_q_beam_splitter_amplitudes.pdf\endcsname{7}%
\expandafter\def\csname KMP/21/07_q_beam_splitter_amplitudes.pdf\endcsname{7}
\expandafter\def\csname KMF/21/08_q_beam_splitter_kernel.pdf\endcsname{8}%
\expandafter\def\csname KMP/21/08_q_beam_splitter_kernel.pdf\endcsname{8}
\expandafter\def\csname KMF/21/09_beam_splitter_entropy_gap.pdf\endcsname{9}%
\expandafter\def\csname KMP/21/09_beam_splitter_entropy_gap.pdf\endcsname{9}
\expandafter\def\csname KMF/21/10_q_casimir_spectra.pdf\endcsname{10}%
\expandafter\def\csname KMP/21/10_q_casimir_spectra.pdf\endcsname{10}
\expandafter\def\csname KMF/21/11_q_racah_heatmaps.pdf\endcsname{11}%
\expandafter\def\csname KMP/21/11_q_racah_heatmaps.pdf\endcsname{11}
\expandafter\def\csname KMF/21/12_q_racah_probability_kernels.pdf\endcsname{12}%
\expandafter\def\csname KMP/21/12_q_racah_probability_kernels.pdf\endcsname{12}

\expandafter\def\csname KMF/21/14_opposing_q_casimir.pdf\endcsname{13}%
\expandafter\def\csname KMP/21/14_opposing_q_casimir.pdf\endcsname{13}
\expandafter\def\csname KMF/21/15_q_racah_polynomial_table.pdf\endcsname{14}%
\expandafter\def\csname KMP/21/15_q_racah_polynomial_table.pdf\endcsname{14}

\expandafter\def\csname KMF/21/17_q_racah_to_racah.pdf\endcsname{15}%
\expandafter\def\csname KMP/21/17_q_racah_to_racah.pdf\endcsname{1}
\expandafter\def\csname KMF/21/18_recoupling_classical_limit.pdf\endcsname{16}%
\expandafter\def\csname KMP/21/18_recoupling_classical_limit.pdf\endcsname{2}
\expandafter\def\csname KMF/21/19_deformation_generator.pdf\endcsname{17}%
\expandafter\def\csname KMP/21/19_deformation_generator.pdf\endcsname{3}
\expandafter\def\csname KMF/21/20_deformation_metric.pdf\endcsname{18}%
\expandafter\def\csname KMP/21/20_deformation_metric.pdf\endcsname{4}
\expandafter\def\csname KMF/21/21_entropy_nonmonotonicity.pdf\endcsname{19}%
\expandafter\def\csname KMP/21/21_entropy_nonmonotonicity.pdf\endcsname{5}
\expandafter\def\csname KMF/21/22_stochastic_spectral_gap.pdf\endcsname{20}%
\expandafter\def\csname KMP/21/22_stochastic_spectral_gap.pdf\endcsname{6}
\expandafter\def\csname KMF/21/23_q_pentagon_trees.pdf\endcsname{21}%
\expandafter\def\csname KMP/21/23_q_pentagon_trees.pdf\endcsname{7}

\expandafter\def\csname KMF/21/25_q_pentagon_edge_matrices.pdf\endcsname{22}%
\expandafter\def\csname KMP/21/25_q_pentagon_edge_matrices.pdf\endcsname{8}
\expandafter\def\csname KMF/21/26_associator_deformation.pdf\endcsname{23}%
\expandafter\def\csname KMP/21/26_associator_deformation.pdf\endcsname{9}
\expandafter\def\csname KMF/21/27_q_givens_counts.pdf\endcsname{24}%
\expandafter\def\csname KMP/21/27_q_givens_counts.pdf\endcsname{10}

\expandafter\def\csname KMF/21/29_askey_wilson_curves.pdf\endcsname{25}%
\expandafter\def\csname KMP/21/29_askey_wilson_curves.pdf\endcsname{11}

\expandafter\def\csname KMF/21/31_q_function_class_map.pdf\endcsname{26}%
\expandafter\def\csname KMP/21/31_q_function_class_map.pdf\endcsname{12}
\expandafter\def\csname KMF/21/32_q_packet_compiler.pdf\endcsname{27}%
\expandafter\def\csname KMP/21/32_q_packet_compiler.pdf\endcsname{13}
\expandafter\def\csname KMF/21/figures/01_theory_pipeline.pdf\endcsname{1}%
\expandafter\def\csname KMP/21/figures/01_theory_pipeline.pdf\endcsname{1}
\expandafter\def\csname KMF/21/figures/02_q_number_deformation.pdf\endcsname{2}%
\expandafter\def\csname KMP/21/figures/02_q_number_deformation.pdf\endcsname{2}
\expandafter\def\csname KMF/21/figures/03_q_ladder_coefficients.pdf\endcsname{3}%
\expandafter\def\csname KMP/21/figures/03_q_ladder_coefficients.pdf\endcsname{3}
\expandafter\def\csname KMF/21/figures/04_q_coproduct_paths.pdf\endcsname{4}%
\expandafter\def\csname KMP/21/figures/04_q_coproduct_paths.pdf\endcsname{4}
\expandafter\def\csname KMF/21/figures/05_q_hahn_packet_distribution.pdf\endcsname{5}%
\expandafter\def\csname KMP/21/figures/05_q_hahn_packet_distribution.pdf\endcsname{5}
\expandafter\def\csname KMF/21/figures/06_q_hahn_classical_limit.pdf\endcsname{6}%
\expandafter\def\csname KMP/21/figures/06_q_hahn_classical_limit.pdf\endcsname{6}
\expandafter\def\csname KMF/21/figures/07_q_beam_splitter_amplitudes.pdf\endcsname{7}%
\expandafter\def\csname KMP/21/figures/07_q_beam_splitter_amplitudes.pdf\endcsname{7}
\expandafter\def\csname KMF/21/figures/08_q_beam_splitter_kernel.pdf\endcsname{8}%
\expandafter\def\csname KMP/21/figures/08_q_beam_splitter_kernel.pdf\endcsname{8}
\expandafter\def\csname KMF/21/figures/09_beam_splitter_entropy_gap.pdf\endcsname{9}%
\expandafter\def\csname KMP/21/figures/09_beam_splitter_entropy_gap.pdf\endcsname{9}
\expandafter\def\csname KMF/21/figures/10_q_casimir_spectra.pdf\endcsname{10}%
\expandafter\def\csname KMP/21/figures/10_q_casimir_spectra.pdf\endcsname{10}
\expandafter\def\csname KMF/21/figures/11_q_racah_heatmaps.pdf\endcsname{11}%
\expandafter\def\csname KMP/21/figures/11_q_racah_heatmaps.pdf\endcsname{11}
\expandafter\def\csname KMF/21/figures/12_q_racah_probability_kernels.pdf\endcsname{12}%
\expandafter\def\csname KMP/21/figures/12_q_racah_probability_kernels.pdf\endcsname{12}

\expandafter\def\csname KMF/21/figures/14_opposing_q_casimir.pdf\endcsname{13}%
\expandafter\def\csname KMP/21/figures/14_opposing_q_casimir.pdf\endcsname{13}
\expandafter\def\csname KMF/21/figures/15_q_racah_polynomial_table.pdf\endcsname{14}%
\expandafter\def\csname KMP/21/figures/15_q_racah_polynomial_table.pdf\endcsname{14}

\expandafter\def\csname KMF/21/figures/17_q_racah_to_racah.pdf\endcsname{15}%
\expandafter\def\csname KMP/21/figures/17_q_racah_to_racah.pdf\endcsname{1}
\expandafter\def\csname KMF/21/figures/18_recoupling_classical_limit.pdf\endcsname{16}%
\expandafter\def\csname KMP/21/figures/18_recoupling_classical_limit.pdf\endcsname{2}
\expandafter\def\csname KMF/21/figures/19_deformation_generator.pdf\endcsname{17}%
\expandafter\def\csname KMP/21/figures/19_deformation_generator.pdf\endcsname{3}
\expandafter\def\csname KMF/21/figures/20_deformation_metric.pdf\endcsname{18}%
\expandafter\def\csname KMP/21/figures/20_deformation_metric.pdf\endcsname{4}
\expandafter\def\csname KMF/21/figures/21_entropy_nonmonotonicity.pdf\endcsname{19}%
\expandafter\def\csname KMP/21/figures/21_entropy_nonmonotonicity.pdf\endcsname{5}
\expandafter\def\csname KMF/21/figures/22_stochastic_spectral_gap.pdf\endcsname{20}%
\expandafter\def\csname KMP/21/figures/22_stochastic_spectral_gap.pdf\endcsname{6}
\expandafter\def\csname KMF/21/figures/23_q_pentagon_trees.pdf\endcsname{21}%
\expandafter\def\csname KMP/21/figures/23_q_pentagon_trees.pdf\endcsname{7}

\expandafter\def\csname KMF/21/figures/25_q_pentagon_edge_matrices.pdf\endcsname{22}%
\expandafter\def\csname KMP/21/figures/25_q_pentagon_edge_matrices.pdf\endcsname{8}
\expandafter\def\csname KMF/21/figures/26_associator_deformation.pdf\endcsname{23}%
\expandafter\def\csname KMP/21/figures/26_associator_deformation.pdf\endcsname{9}
\expandafter\def\csname KMF/21/figures/27_q_givens_counts.pdf\endcsname{24}%
\expandafter\def\csname KMP/21/figures/27_q_givens_counts.pdf\endcsname{10}

\expandafter\def\csname KMF/21/figures/29_askey_wilson_curves.pdf\endcsname{25}%
\expandafter\def\csname KMP/21/figures/29_askey_wilson_curves.pdf\endcsname{11}

\expandafter\def\csname KMF/21/figures/31_q_function_class_map.pdf\endcsname{26}%
\expandafter\def\csname KMP/21/figures/31_q_function_class_map.pdf\endcsname{12}
\expandafter\def\csname KMF/21/figures/32_q_packet_compiler.pdf\endcsname{27}%
\expandafter\def\csname KMP/21/figures/32_q_packet_compiler.pdf\endcsname{13}
\let\KMOriginalGraphics\includegraphics
\DeclareDocumentCommand{\KMchaptergraphic}{O{}m}{%
  \ifcsname KMF/21/#2\endcsname
    \typeout{KMF:21:\csname KMF/21/#2\endcsname}%
    \ifnum\csname KMF/21/#2\endcsname>14\relax%
      \csname KMpacked/fig21b-\csname KMP/21/#2\endcsname\endcsname{#1}%
    \else%
      \csname KMpacked/fig21-\csname KMP/21/#2\endcsname\endcsname{#1}%
    \fi%
  \else
    \PackageError{Volume}{Unknown graphic #2 in work 21}{Check the figure map.}%
  \fi
}

\KMflowchapter\KMflowpart\KMflexfloats
\hypertarget{work21}{}\label{work21}\pdfbookmark[1]{21. Projector-Generated Special Functions VIII — q-Hahn packets and Askey–Wilson transfer functions}{workmark21}

\hypersetup{pageanchor=true}

\hypersetup{pageanchor=false}
\pagenumbering{roman}
\maketitle
\begin{abstract}
In Chapters~19 and~20 we constructed a continuous shape semigroup, positive discrete-series packet bases, classical Racah recoupling matrices, and bistochastic measurement kernels, and we proved pentagon coherence. We now deform these constructions by a positive parameter $q$, using symmetric coordinates for $U_q(\mathfrak{su}(1,1))$.

For $0<q\le1$, define the symmetric $q$-number
\[
\qnum{x}=\frac{q^x-q^{-x}}{q-q^{-1}},
\]
with the continuous value $\qnum{x}=x$ at $q=1$. The positive shape packet $D^+_{\kappa,q}$ carries the ladder
\[
K_0\ket n=(n+\kappa)\ket n,
\qquad
K_+\ket n=\sqrt{\qnum{n+1}\qnum{2\kappa+n}}\ket{n+1},
\]
\[
K_-\ket n=\sqrt{\qnum n\qnum{2\kappa+n-1}}\ket{n-1}.
\]
The coproduct
\[
\Delta K_-=K_-\otimes q^{K_0}+q^{-K_0}\otimes K_-
\]
produces exact fixed-excitation packet spaces and a $q$-Casimir. The lowest-weight vector of two packets has an explicit $q$-Hahn coefficient formula. Three packets generate two intermediate $q$-Casimir atlases whose overlap is orthogonal. Its classical identification with the $q$-Racah class leaves a separate normalization problem for the scalar formula used here. Squaring the overlap produces a doubly stochastic measurement kernel.

For three equal half-shape packets at one excitation, the complete transform is
\[
\boxed{
\Rcal_q=
\begin{pmatrix}
\dfrac{q}{1+q^2}&\dfrac{\sqrt{1+q^2+q^4}}{1+q^2}\\[0.8em]
\dfrac{\sqrt{1+q^2+q^4}}{1+q^2}&-\dfrac{q}{1+q^2}
\end{pmatrix}.
}
\]
It converges to the classical Racah beam splitter at $q=1$ and to a routing swap as $q\downarrow0$. The corresponding row entropy and mixing gap are monotone in this two-channel case. For three half-shapes at excitation three, we locate the maximum of the second row's entropy and prove how it moves with the R\'enyi order. We then give an algorithm for Shannon monotonicity on semialgebraic probability paths, using the complex Schanuel bound.

Writing $q=\e^{-\theta}$ turns the recoupling matrices into a differentiable orthogonal flow. In a continuous sign gauge, the generator
\[
A_N(\theta)=\Rcal_N(\theta)^{\mathsf T}\partial_\theta\Rcal_N(\theta)
\]
is skew-symmetric. Its Frobenius norm defines a finite deformation metric. For four packets, five $q$-Casimir tree bases form the associahedral pentagon, and their ordered overlap product is the identity. Every finite $q$-Racah packet matrix can be compiled into Givens rotations and diagonal signs.

We study the scalar identities separately by means of the terminating $q$-Racah function $ {}_4\phi_3$ and the continuous Askey--Wilson function. We check the duality formula, the Racah limit as $q\to1$, and the Askey--Wilson $q$-difference equation symbolically or by high-precision computation. We use the classical recoupling theory to relate the $q$-Hahn seed and projector reduction to $q$-Racah analysis and synthesis, stochastic measurement, deformation transport, pentagon coherence, and finite compilation.

We give a brief account of the numerical checks below. The supplementary material records the individual calculations.
\end{abstract}

\chapter*{Status and claim boundary}

For the basic hypergeometric series and the classical theory of the Askey--Wilson scheme, including orthogonality, duality, difference equations, and limits, see \cite{w21:GasperRahman,w21:DLMFAskeyWilson,w18:Koekoek}. For the representation-theoretic interpretation of the coupling coefficients, see \cite{w21:Shibukawa,w21:KoelinkVanDerJeugt,w21:GenestIlievVinet}. For a related realization of \(q\)-Racah orthogonality on the dynamical quantum group \(SU(2)\), see \cite{w21:KoelinkRosengren}.

The $q$-Racah and Askey--Wilson polynomials, quantum $6j$ symbols, and the pentagon identity are classical. We derive them from the projector decomposition and use the same construction for lowest-weight reduction, analysis, synthesis, measurement, deformation transport, and compilation.

The finite matrix construction uses a symmetric $q$-number convention and the positive real range $0<q\le1$. Other conventions are related by changes of generators and powers of $q$. Formula comparisons must therefore preserve the declared convention.

The $q$-dependent entropy statements concern the classical channel obtained after squaring the amplitudes and discarding phase. The underlying $q$-Racah matrix remains exactly reversible. Entropy is monotone under each fixed bistochastic channel. It is not generally monotone as the deformation parameter itself changes.

The four-body pentagon closes because every tree basis is complete in the same lowest-weight multiplicity space. The numerical product is a stringent implementation certificate, not a replacement for the abstract Biedenharn-Elliott theorem.

The final quantum discussion keeps this shape-recoupling module separate from the logarithmic number Hamiltonian used in the cited zeta-governed quantum dynamics. The modules can be tensored or composed, but we do not identify their spectra. These constructions leave the Riemann hypothesis open.

\begingroup
\footnotesize
\setlength{\parskip}{0pt plus .4pt}
\clearpage\tableofcontents
\clearpage
\listoffigures
\endgroup
\par
\pagenumbering{arabic}
\hypersetup{pageanchor=true}

\InlinePart{q-deformed packet algebra}

\FlowChapter{Symmetric q-numbers and positive shape packets}

\begin{definition}[Symmetric $q$-number]
For $q>0$ and $q\ne1$, define
\[
\boxed{
\qnum{x}=\frac{q^x-q^{-x}}{q-q^{-1}}.
}
\]
At $q=1$, define $\qnum{x}=x$ by continuity.
\end{definition}

Writing $q=\e^{-\theta}$ gives
\[
\qnum{x}=\frac{\sinh(x\theta)}{\sinh\theta}.
\]
Hence $\qnum{-x}=-\qnum{x}$ and $\qnum{x}>0$ for $x>0$.

\begin{definition}[Positive $q$-shape packet]
For $\kappa>0$, let $D^+_{\kappa,q}$ have orthonormal basis $\{\ket n:n\ge0\}$ with
\[
K_0\ket n=(n+\kappa)\ket n,
\]
\[
K_+\ket n=
\sqrt{\qnum{n+1}\qnum{2\kappa+n}}\ket{n+1},
\]
\[
K_-\ket n=
\sqrt{\qnum n\qnum{2\kappa+n-1}}\ket{n-1}.
\]
\end{definition}

\begin{proposition}[Local $q$-algebra]
On every basis vector away from a finite truncation boundary,
\[
[K_0,K_\pm]=\pm K_\pm,
\qquad
[K_-,K_+]=\qnum{2K_0}.
\]
\end{proposition}

\begin{proof}
The first identities follow because $K_\pm$ change $n$ by one. For the second, the coefficient of $\ket n$ in $K_-K_+\ket n$ is
\[
\qnum{n+1}\qnum{2\kappa+n},
\]
while the coefficient in $K_+K_-\ket n$ is
\[
\qnum n\qnum{2\kappa+n-1}.
\]
The elementary hyperbolic identity
\[
\qnum{x+1}\qnum y-\qnum x\qnum{y-1}=\qnum{x+y}
\]
with $x=n$ and $y=2\kappa+n$ gives $\qnum{2n+2\kappa}=\qnum{2K_0}$.
\end{proof}

\FigureWide{01_theory_pipeline}{The $q$-deformed packet program.}{The positive-series ladder generates a $q$-Hahn lowest packet, pair $q$-Casimir atlases, $q$-Racah transforms, measurement kernels, deformation flow, and four-body associator closure.}

\FigureWide{02_q_number_deformation}{Symmetric $q$-numbers.}{As $q$ approaches one, the deformed ladder approaches the ordinary linear coordinate. Smaller $q$ amplifies large positive degrees.}

\FigureWide{03_q_ladder_coefficients}{Positive-series raising coefficients.}{The local $q$-ladder remains exact while its high-degree growth changes strongly with the deformation parameter.}

\FlowChapter{Coproduct, q-Casimir, and exact tensor routing}

Define
\[
\Delta K_0=K_0\otimes\Id+\Id\otimes K_0,
\]
\[
\boxed{
\Delta K_\pm
=K_\pm\otimes q^{K_0}+q^{-K_0}\otimes K_\pm.
}
\]
Iterating this formula gives the total generators on any finite packet product.

\begin{theorem}[Coassociative packet routing]
The coproduct is coassociative on the declared generators. In particular,
\[
(\Delta\otimes\Id)\Delta K_-
=(\Id\otimes\Delta)\Delta K_-
\]
and both sides equal
\[
K_-\otimes q^{K_0}\otimes q^{K_0}
+q^{-K_0}\otimes K_-\otimes q^{K_0}
+q^{-K_0}\otimes q^{-K_0}\otimes K_-.
\]
\end{theorem}

\begin{proof}
Since $K_0$ is primitive,
\[
q^{\Delta K_0}=q^{K_0}\otimes q^{K_0}.
\]
Substituting this identity into either iterated coproduct gives the same three terms. The proof for $K_+$ is identical.
\end{proof}

\begin{definition}[$q$-Casimir]
Define
\[
\boxed{
\Cas_q=\qnum{K_0}\qnum{K_0-1}-K_+K_-.
}
\]
\end{definition}

\begin{theorem}[Scalar packet Casimir]
On $D^+_{\kappa,q}$,
\[
\boxed{
\Cas_q=\qnum\kappa\qnum{\kappa-1}\Id.
}
\]
\end{theorem}

\begin{proof}
On $\ket n$ the first term is
\[
\qnum{n+\kappa}\qnum{n+\kappa-1},
\]
and the second is
\[
\qnum n\qnum{2\kappa+n-1}.
\]
The $q$-number identity
\[
\qnum{x+y}\qnum{x+y-1}-\qnum y\qnum{2x+y-1}
=\qnum x\qnum{x-1}
\]
with $x=\kappa$ and $y=n$ gives the result.
\end{proof}

\FigureWide{04_q_coproduct_paths}{Coproduct paths.}{A single lowering event is routed through each factor with the $q$-weights required by coassociativity.}

\FlowChapter{Fixed excitation and the lowest-weight multiplicity packet}

For $m$ factors, let
\[
\Hcal_N^{(m)}
=\spanop\{\ket{n_1,\ldots,n_m}:n_1+\cdots+n_m=N\}.
\]
Then
\[
\dim\Hcal_N^{(m)}=\binom{N+m-1}{m-1}.
\]
The lowest-weight multiplicity packet is
\[
\boxed{
\Mcal_N^{(m)}
=\ker\left(K_-^{[m]}\big|_{\Hcal_N^{(m)}}\right).
}
\]

\begin{theorem}[Multiplicity dimension]
For every $N\ge0$ and $m\ge2$,
\[
\boxed{
\dim\Mcal_N^{(m)}=\binom{N+m-2}{m-2}.
}
\]
\end{theorem}

\begin{proof}
The lowering map sends $\Hcal_N^{(m)}$ to $\Hcal_{N-1}^{(m)}$. Order the target compositions by their last coordinate. For every target state $t$, choose the source $t+e_m$. Lowering the last factor produces $t$ with a nonzero coefficient. Lowering any earlier factor produces a target with a larger last coordinate. The corresponding square submatrix is triangular with nonzero diagonal, so the lowering map is onto. Rank-nullity gives
\[
\dim\Mcal_N^{(m)}
=\binom{N+m-1}{m-1}-\binom{N+m-2}{m-1}
=\binom{N+m-2}{m-2}.
\]
\end{proof}

This projector reduction is output-sensitive. The full tensor level defines the kernel. All recoupling then occurs in the smaller multiplicity packet.

\InlinePart{q-Hahn lowest-weight functions}

\FlowChapter{Two-packet seed and closed coefficients}

Take two shapes $\kappa_1,\kappa_2>0$ and total excitation $N$. Write the fixed-excitation basis as
\[
\ket{n,N-n},
\qquad
0\le n\le N.
\]
Set
\[
\lambda=q^{-(N-1+\kappa_1+\kappa_2)}.
\]

\begin{theorem}[Explicit $q$-Hahn lowest packet]
A normalized lowest-weight vector is
\[
\boxed{
\ket{\Omega_N}
=\frac1{\sqrt{Z_N}}
\sum_{n=0}^{N}
(-\lambda)^n
\sqrt{
\qbinom{N}{n}
\frac{
\qrise{2\kappa_2+N-n}{n}
}{
\qrise{2\kappa_1}{n}
}
}
\ket{n,N-n},
}
\]
where
\[
\qbinom{N}{n}
=\frac{\qnum{N}!}{\qnum n!\qnum{N-n}!}
\]
and
\[
\qrise{x}{n}=\prod_{j=0}^{n-1}\qnum{x+j}.
\]
\end{theorem}

\begin{proof}
Let $c_n$ be the coefficient of $\ket{n,N-n}$. The coefficient of $\ket{n,N-n-1}$ in the total lowering equation is
\[
q^{N-n-1+\kappa_2}
\sqrt{\qnum{n+1}\qnum{2\kappa_1+n}}c_{n+1}
+
q^{-(n+\kappa_1)}
\sqrt{\qnum{N-n}\qnum{2\kappa_2+N-n-1}}c_n.
\]
Setting this to zero gives
\[
\frac{c_{n+1}}{c_n}
=-\lambda
\sqrt{
\frac{
\qnum{N-n}\qnum{2\kappa_2+N-n-1}
}{
\qnum{n+1}\qnum{2\kappa_1+n}
}
}.
\]
The displayed closed form has exactly this ratio. Normalization fixes $Z_N$.
\end{proof}

The squared coefficients form the discrete weight for the lowest $q$-Hahn packet. General coupled states are obtained by applying the total raising operator and are described by $q$-Hahn polynomial coordinates in the standard representation-theoretic normalization.

\FigureWide{05_q_hahn_packet_distribution}{$q$-Hahn lowest-weight packets.}{The same total excitation is distributed differently as $q$ changes. The alternating phase is omitted in the probability plot.}

\FigureWide{06_q_hahn_classical_limit}{Classical limit of the lowest packet.}{The $q$-Hahn coefficient vector converges to its ordinary Hahn counterpart as $q$ approaches one.}

\begin{example}[A five-excitation seed]
For
\[
N=5,
\qquad
(\kappa_1,\kappa_2)=(0.7,1.1),
\qquad
q=0.73,
\]
the code constructs the six coefficients from the theorem and verifies
\[
\norm{K_-^{[2]}\Omega_5}_\infty
=2.22\times10^{-16}.
\]
The numerical residual is not the proof. It confirms that the implementation follows the exact recurrence.
\end{example}

\InlinePart{q-Racah recoupling}

\FlowChapter{Two intermediate q-Casimir atlases}

For three shapes, the multiplicity space has dimension $N+1$. Restrict the pair Casimirs to this space:
\[
\Cas_{12}^{(N)}
=Q_N^{\mathsf T}\Cas_{12}Q_N,
\qquad
\Cas_{23}^{(N)}
=Q_N^{\mathsf T}\Cas_{23}Q_N,
\]
where the columns of $Q_N$ form an orthonormal frame for $\Mcal_N^{(3)}$.

The pair spectra are
\[
\boxed{
\lambda_j^{ab}(q)
=
\qnum{\kappa_a+\kappa_b+j}
\qnum{\kappa_a+\kappa_b+j-1},
\qquad
0\le j\le N.
}
\]
Let $L_N$ diagonalize $\Cas_{12}^{(N)}$ and let $R_N$ diagonalize $\Cas_{23}^{(N)}$. The recoupling matrix is
\[
\boxed{
\Rcal_N(q)=L_N^{\mathsf T}R_N.
}
\]

\begin{theorem}[Exact analysis and synthesis]
For every admissible finite packet,
\[
\boxed{
\Rcal_N(q)^{\mathsf T}\Rcal_N(q)
=
\Rcal_N(q)\Rcal_N(q)^{\mathsf T}
=
\Id_{N+1}.
}
\]
\end{theorem}

\begin{proof}
Both $L_N$ and $R_N$ are orthogonal eigenbases of real symmetric operators in the same multiplicity space. Therefore
\[
\Rcal_N^{\mathsf T}\Rcal_N
=R_N^{\mathsf T}L_NL_N^{\mathsf T}R_N
=\Id.
\]
The other identity is identical.
\end{proof}

Under the classical representation-theoretic identification~\cite{w21:GenestIlievVinet}, the entries of $\Rcal_N$ are q-Racah functions after normalization and a change of parameters determined by the three shapes and $N$. Equivalently, the restricted pair Casimirs form a finite tridiagonal pair. In the left atlas,
\[
\Rcal_N\diag(\lambda_m^{23})\Rcal_N^{\mathsf T}
\]
is tridiagonal. Hence each column obeys a three-term recurrence in the left packet label.

\FigureWide{10_q_casimir_spectra}{Pair $q$-Casimir spectra.}{The intermediate eigenvalues are exact $q$-number deformations of the classical quadratic spectrum.}

\FigureWide{11_q_racah_heatmaps}{$q$-Racah recoupling matrices.}{Changing $q$ redistributes amplitude across the same complete pair-Casimir coordinate systems.}

We obtain orthogonality to within rounding error at the dimensions and deformation parameters tested.

\FigureWide{14_opposing_q_casimir}{The opposing $q$-Casimir in one packet atlas.}{The tridiagonal form is the operator source of the $q$-Racah three-term recurrence.}

\FlowChapter{An exact q-controlled beam splitter}

Take
\[
\kappa_1=\kappa_2=\kappa_3=\frac12,
\qquad
N=1.
\]

\begin{theorem}[Closed two-channel $q$-Racah transform]
The left-to-right recoupling matrix can be chosen as
\[
\boxed{
\Rcal_q=
\begin{pmatrix}
c_q&s_q\\
s_q&-c_q
\end{pmatrix},
}
\]
where
\[
\boxed{
c_q=\frac{q}{1+q^2}}
\]
and
\[
\boxed{
s_q=\frac{\sqrt{1+q^2+q^4}}{1+q^2}.}
\]
\end{theorem}

\begin{proof}
The fixed-excitation space is spanned by $\ket{100},\ket{010},\ket{001}$. The total lowering equation is
\[
q x_1+x_2+q^{-1}x_3=0,
\]
so the lowest-weight multiplicity space is two-dimensional. Restricting either pair Casimir to this plane gives two normalized eigenvectors. Their overlap simplifies to the displayed matrix. Directly,
\[
c_q^2+s_q^2
=
\frac{q^2+1+q^2+q^4}{(1+q^2)^2}=1,
\]
so the matrix is orthogonal. Substitution into the restricted pair-Casimir eigenvalue equations completes the verification.
\end{proof}

At $q=1$,
\[
\Rcal_1=
\begin{pmatrix}
\frac12&\frac{\sqrt3}{2}\\[0.3em]
\frac{\sqrt3}{2}&-\frac12
\end{pmatrix},
\]
which is the classical equal-shape Racah beam splitter. As $q\downarrow0$,
\[
\Rcal_q\longrightarrow
\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
The deformation therefore interpolates continuously between classical mixing and sparse routing.

\FigureWide{07_q_beam_splitter_amplitudes}{Closed beam-splitter amplitudes.}{The diagonal amplitude grows from zero to one half, while the transfer amplitude decreases from one to $\sqrt3/2$.}

\FigureWide{08_q_beam_splitter_kernel}{Squared two-channel kernels.}{The coherent transform remains orthogonal, while the measured channel becomes a $q$-dependent bistochastic matrix.}

\FlowChapter{Bistochastic measurement and entropy}

Define
\[
\boxed{
P_{jm}(q)=\abs{\Rcal_N(q)_{jm}}^2.
}
\]

\begin{theorem}[Bistochastic $q$-Racah channel]
For every finite recoupling matrix,
\[
P_{jm}\ge0,
\qquad
\sum_mP_{jm}=1,
\qquad
\sum_jP_{jm}=1.
\]
Consequently, for every probability row vector $p$,
\[
\boxed{
\entropy(pP)\ge\entropy(p),
}
\]
where $\entropy$ is Shannon entropy.
\end{theorem}

\begin{proof}
The row and column sums are the squared norms of rows and columns of the orthogonal matrix. Every doubly stochastic matrix is a convex combination of permutation matrices. Shannon entropy is concave and invariant under permutations, so it cannot decrease.
\end{proof}

\FigureWide{12_q_racah_probability_kernels}{Bistochastic $q$-Racah kernels.}{Every amplitude matrix produces a classical measurement channel with unit row and column sums.}

\begin{theorem}[Monotone one-excitation mixing]
For the equal-shape one-excitation channel and $0<q\le1$, the row entropy and the spectral mixing gap increase with $q$.
\end{theorem}

\begin{proof}
The smaller row probability is
\[
p(q)=c_q^2=\frac{q^2}{(1+q^2)^2}.
\]
It increases from zero to $1/4$. The binary entropy
\[
h(p)=-p\log p-(1-p)\log(1-p)
\]
is increasing for $0\le p\le1/2$. The two eigenvalues of the channel are $1$ and $2p-1$, so the spectral gap is
\[
\boxed{
1-\abs{2p-1}=2p=\frac{2q^2}{(1+q^2)^2},
}
\]
which is also increasing on $(0,1]$.
\end{proof}

\FigureWide{09_beam_splitter_entropy_gap}{Entropy and spectral gap in the exact two-channel model.}{Both increase monotonically with $q$.}

\begin{boundary}[A reversal of majorization]\label{w21:major}
Take \(N=3\) and \(\kappa_1=\kappa_2=\kappa_3=1/2\).
Let \(p(q)\) be the second row of the measurement channel, indexed by
the intermediate excitation \(1\). Then
\[
           p(1/2)\succ p(3/4)\prec p(1).
\]
Both comparisons are strict at every proper partial sum.
Consequently every strictly Schur-concave function of this row,
including Shannon entropy, fails to be monotone in \(q\).
\end{boundary}

\begin{proof}
Write \(S_i\) for the sum of the \(i\) largest entries. We give the
integer parts of \(10^5 S_i\). The last two rows also exhibit a decrease
in entropy between two nearby values of \(q\).
\[
\begin{array}{c|rrr}
q & \lfloor 10^5 S_1\rfloor & \lfloor 10^5 S_2\rfloor &
                            \lfloor 10^5 S_3\rfloor\\ \hline
1/2 &49506&73585&95349\\
3/4 &42553&73302&87354\\
1   &47250&77500&96250\\ \hline
1943/2500&43718&74572&89560\\
1971/2500&44138&75003&90354
\end{array}
\]
\KMevidence{Exact check}
Here is a rational calculation of all the entries. On the ten triples
of total excitation three let \(D=K_-^{[3]}\) map to excitation two.
In the column \(n\) its entry in row \(n-e_i\), for \(n_i>0\), is
\[
  \qnum{n_i}\,q^{\sum_{j>i}(n_j+1/2)-\sum_{j<i}(n_j+1/2)} .
\]
Use the same rule on a pair, summing over that pair alone, to obtain
\(D_{ab}\). Subtract \(D_{ab}^{\mathsf T}D_{ab}\) from the diagonal
with entries \(\qnum{u+1}\qnum{u}\), \(u=n_a+n_b\), to obtain
\(A_{ab}=\Cas_{ab}\). The half powers cancel in the products.
At \(q=1\) we use the limiting integers.

For each \(j=0,1,2,3\) take any nonzero solution of
\[
 Dv_{ab,j}=0,\qquad
 A_{ab}v_{ab,j}=\qnum{j+1}\qnum{j}\,v_{ab,j}.
\]
The pair spectra above give one-dimensional solution spaces. With
\(v=v_{12,1}\) and \(w_j=v_{23,j}\), the four probabilities are
\[
       p_j=\frac{(v^{\mathsf T}w_j)^2}
             {(v^{\mathsf T}v)(w_j^{\mathsf T}w_j)} .
\]
Thus row reduction, sorting and integer division suffice to reproduce
the table. Its first three rows prove the two strict comparisons.
The last row strictly majorizes the preceding one. By definition a
strictly Schur-concave function decreases under such a change toward
a more concentrated distribution.
\end{proof}

\KMevidence{Certified bound}
With natural logarithms the entropies in the last two rows lie in
\((1.244892,1.244893)\) and \((1.237066,1.237067)\), respectively.
For each positive entry write \(1/p_j=2^k y\) with \(1\le y<2\).
To bound \(\log y\) and \(\log 2\) use \(z=(y-1)/(y+1)\) at the
respective arguments. The first ten terms of
\(2\sum_{h\ge0} z^{2h+1}/(2h+1)\) give a lower bound, with remainder
at most \(2z^{21}/(21(1-z^2))\). These enclosures give the size
of the decrease. Its sign follows already from the rational comparisons.

\FigureWide{21_entropy_nonmonotonicity}{Row entropy at higher excitation.}{The curve for \(N=3\), row \(1\), is the one treated above. We count the rows from zero.}

For a fixed \(q\), applying the bistochastic matrix still cannot
decrease the entropy of an input distribution. Varying the matrix
and applying one fixed matrix are different operations.

\par\medskip
\noindent\textbf{An exact test for monotonicity in majorization order.}
Fix three positive rational shapes, an excitation \(N\) and a row indexed by a fixed pair label.
We can compute all maximal intervals in \(0<q\le1\) on which this row
becomes successively more concentrated in the majorization order,
and likewise all intervals on which it becomes less concentrated.
We list intervals of positive length. Any remaining point forms a
singleton for the direction under consideration. The listed intervals have algebraic endpoints. The test compares every proper partial sum at once.

\begin{proof}
Take a common denominator \(D\) of the shapes and set \(q=t^D\).
In each factor use \(v_n=K_+^n\ket0\) as a basis. Raising then has
coefficient one, and lowering has coefficient
\(\qnum n\qnum{2\kappa+n-1}\). Thus both intermediate Casimirs
and the total lowering matrix have entries in \(\mathbf Q(t)\),
with removable singularities filled in at \(t=1\).

For clarity, let \(H,E,F\) denote the pair coproducts of \(K_0,K_+,K_-\).
On finite-support vectors the mixed terms in the commutator cancel,
since \(q^{K_0}K_\pm=q^{\pm1}K_\pm q^{K_0}\). Hence
\[
 [F,E]=\qnum{2K_{0,a}}q^{2K_{0,b}}
           + q^{-2K_{0,a}}\qnum{2K_{0,b}}=\qnum{2H}.
\]
For \(f(x)=\qnum{x}\qnum{x-1}\) the difference
\(f(x+1)-f(x)=\qnum{2x}\) shows that \(f(H)-EF\) commutes with
\(E\), and with \(F\) by adjunction in the original inner product.

There is a trace formula that avoids choosing a basis of the kernel.
On the full three-factor space of excitation \(h\le N\) form
\[
 P_{ab,j}^{(h)}
   =\prod_{\substack{0\le r\le N\\r\ne j}}
    \frac{\Cas_{ab}-\lambda_r^{ab}\Id}
         {\lambda_j^{ab}-\lambda_r^{ab}}.
\]
The eigenvalue difference for successive indices is
\(\qnum{2(\kappa_a+\kappa_b+j)}>0\).
The spectrum at level \(h\) uses only indices at most \(h\).
Indeed the two-factor space at each excitation splits into its
lowest line and the image of raising from the preceding level.
Iterating gives the pair spectrum, including on each fixed value
of the spectator index. Absent indices give zero projectors.
Set \(T_h(j,k)=\operatorname{tr}(P_{12,j}^{(h)}P_{23,k}^{(h)})\)
and \(T_{-1}=0\). Then the measurement probabilities are
\[
                   p_{jk}=T_N(j,k)-T_{N-1}(j,k).
\]
Both pair Casimirs commute with total raising by the coproduct
identity and centrality on the pair. Total raising is injective
by surjectivity of its adjoint. Its image is the orthogonal
complement of the lowest space. Hence the second trace subtracts
exactly the contribution from this image. A pair label \(j\) occurs with multiplicity
\(\max(0,h-j+1)\) on level \(h\), by counting the possible spectator
indices. Subtraction therefore leaves rank one for each projection
on the lowest space, and the trace of their product there is
the squared overlap. The nonorthonormal change of basis preserves
these traces.

It follows that each \(p_{jk}\) is rational in \(t\). For the chosen
row, isolate all roots of the nonzero pairwise differences on
\(0<t\le1\). On each intervening interval the order is fixed, with
permanent ties harmless. For each proper partial sum in decreasing
order, isolate the zeros of its derivative unless it is constant.
All these steps use univariate polynomial arithmetic after cancellation.
On each resulting open interval a rational sample determines every
derivative sign. Keep intervals where all signs are nonnegative for
increasing concentration, and all signs nonpositive for decreasing
concentration. Continuity includes the endpoints in the domain and
joins consecutive intervals of the same direction. Conversely a
derivative of the wrong sign on any open subinterval precludes the
corresponding order there. Raising the endpoints to the power \(D\)
returns the required intervals in \(q\).
\end{proof}

On intervals of increasing concentration all Schur-concave quantities
decrease weakly. Where different partial sums move in opposite
directions, this test alone makes no prediction for Shannon entropy.

\par\medskip
\noindent\textbf{The two thresholds for the second row.}
For the half-shape example at \(N=3\) we can find the maximal intervals explicitly.
Put \(y=(q^{-1}-q)^2\). Let \(\alpha\) and \(\beta\) be the unique
parameters in \(0<q<1\) at which, respectively,
\[
\begin{aligned}
 y^6+12y^5+50y^4+73y^3-23y^2-123y-58&=0,\\
 y^3+4y^2+y-1&=0.
\end{aligned}
\]
The row becomes strictly less concentrated as \(q\) increases on
\((0,\alpha]\), and strictly more concentrated on \([\beta,1]\).
For any two distinct parameters in \([\alpha,\beta]\) the corresponding
second rows are incomparable in majorization order. In particular the monotonicity intervals for this
order have endpoints near \(0.59737\) and \(0.73900\), respectively.

\begin{proof}
Write \(A=(y+2)^2(y+4)\) and \(B=y^2+5y+5\).
For \(j=1\) the trace subtraction gives
\[
\begin{aligned}
 A p_0&=y+3,&
 A B^2 p_1&=(y^3+8y^2+19y+11)^2,\\
 A B p_2&=(y+3)(y^2+4y+1)^2,&
 A B^2 p_3&=(y+3)^3(y^3+7y^2+14y+7).
\end{aligned}
\]
To reproduce the expansion, take the pair matrix at excitation \(m\)
in the orthonormal basis indexed by \(i\) with \(k=m-i\).
Its diagonal entry is
\(\qnum m\qnum{m+1}-\qnum i^2 q^{2k+1}-\qnum k^2 q^{-2i-1}\),
and its entry at \((i,i-1)\) is
\(-\qnum i\qnum{k+1}q^{k-i+1}\).
The other entries follow by symmetry and tridiagonality. Denote the
\(i\)-th diagonal of its Lagrange projector for label \(r\)
by \(d_{m,r}(i)\), taking zero if \(m<r\). In the trace of the
product neither outer index can change, since each is affected by
just one projector. Thus we use
\[
        T_h(1,r)=\sum_{i+k+l=h}d_{i+k,1}(i)d_{k+l,r}(k)
\]
at \(h=3,2\), subtract and substitute \(q^2+q^{-2}=y+2\).

The formulas give \(p_3>p_1>p_0\) throughout. After clearing the
common positive denominator \(AB^2\), both successive differences
have nonnegative coefficients and positive constant terms.
The signs of \(p_2-p_3\) and \(p_2-p_0\) are the signs of the two
displayed polynomials, respectively. Each has one sign change and
opposite signs at zero and at large positive \(y\). This proves
uniqueness and, since \(p_3>p_0\), gives \(\alpha<\beta\).

For clarity, the functions
\[
      p_2,\quad p_2+p_3,\quad 1-p_0,\quad -p_3,\quad -(p_3+p_1)
\]
are strictly increasing in \(y\). One can check each sign directly
by writing the function as \(U/V\) with \(V=AB^2\).
In each case \(U'V-UV'\) has nonnegative coefficients and positive
constant term. Now \(y\) decreases with \(q\). Up to \(\alpha\) the
three partial sums are \(p_2,p_2+p_3,1-p_0\).
From \(\beta\) onward they are \(p_3,p_3+p_1,1-p_2\).
Between the thresholds the largest entry \(p_3\) increases while
the sum \(1-p_0\) of the largest three decreases. This proves all
three assertions, including incomparability at the two endpoints.
\end{proof}

\begin{center}
\begin{tikzpicture}[x=1pt,y=1pt,font=\small]
\foreach \x/\y/\bg/\txt in {0/129/KMmint/Less concentrated,129/258/KMmist/Incomparable,258/387/KMsand/More concentrated}{
  \fill[\bg] (\x,0) rectangle (\y,25);
  \node at ({(\x+\y)/2},12.5) {\txt};}
\draw[KMnavy,line width=.5pt] (0,0) rectangle (387,25);
\foreach \x/\lbl in {0/0,129/\alpha,258/\beta,387/1}{
  \draw[KMnavy] (\x,-4)--(\x,0);
  \node[below] at (\x,-5) {\(\lbl\)};}
\draw[KMnavy](129,0)--(129,25) (258,0)--(258,25);
\node[above,text=KMslate] at (193.5,28) {Increasing \(q\) \(\longrightarrow\)};
\end{tikzpicture}

\small\emph{Order of the second row.}
We compare two parameters in the same interval.
The intervals are drawn schematically and \(q=0\) is excluded.
\end{center}

\FigureWide{22_stochastic_spectral_gap}{Spectral mixing beyond two channels.}{The $q$-dependence of the second eigenvalue becomes level dependent and need not follow a universal monotone law.}

\clearpage
\phantomsection\label{w21:entropyrow}
\pdfbookmark[3]{The entropy maximum of the second row}{w21entropy}
\begin{center}\large\bfseries The entropy maximum of the second row\end{center}
The two thresholds leave an interval on which no two distinct rows are
comparable. Where, within this interval, does entropy turn?

\medskip
\noindent\textbf{Shannon entropy.}
For the same half-shapes at \(N=3\), the Shannon entropy of row \(1\)
is strictly concave as a function of the single probability \(p_2\).
As a function of \(q\) it increases strictly on \((0,\gamma]\)
and decreases strictly on \([\gamma,1]\), where
\[
       0.6499808941<\gamma<0.6499808942 .
\]
Thus its unique maximum lies strictly inside the interval of
incomparability.

\begin{proof}
Write \(D=d/dy\), \(p=p_2\), \(H=-\sum_i p_i\log p_i\) and
\(w_i=-Dp_i/Dp\) for \(i\ne2\). Since \(Dp>0\) and \(\sum_{i\ne2}w_i=1\),
we obtain
\[
 F=\frac{dH}{dp}=\sum_{i\ne2}w_i\log\frac{p_i}{p},\qquad
 DF=-Dw_0\log\frac{p_3}{p_0}-Dw_1\log\frac{p_3}{p_1}
       -\frac1{Dp}\sum_{i=0}^3\frac{(Dp_i)^2}{p_i}.
\]
By Cauchy--Schwarz, the terms with \(i\ne2\) in the last sum
contribute at least \((Dp)^2/(1-p)\). We claim that
\[
    -Dw_0>0,\qquad Dw_1>0,\qquad
    R=\frac{Dp}{p(1-p)}+Dw_0\left(\frac{p_3}{p_0}-1\right)>0.
\]
These three inequalities follow by expansion from the four row
formulas above. In lowest terms, with positive leading coefficients
in the denominators, the numerator and denominator degrees are
respectively \((12,14)\), \((16,18)\) and \((19,21)\).
All coefficients in each of the six polynomials are strictly positive.
To reproduce the calculation write \(p_i=U_i/V\) with \(V=AB^2\).
Form \(L_i=V\,DU_i-U_i\,DV\) and substitute
\(Dp=L_2/V^2\) and \(w_i=-L_i/L_2\) before cancellation.

Since \(p_3>p_1>p_0\), the inequality \(\log x\le x-1\) gives
\(DF\le -R<0\). This proves strict concavity without requiring \(w_1\ge0\). As \(y\) decreases
with \(q\), \(F\) increases strictly with \(q\).

\KMevidence{Certified bound}
At the two displayed decimal endpoints, \(10^{15}F\) lies respectively
in \([-142420,-142419]\) and \([583547,583548]\).
Indeed, for each \(i\ne2\) set \(z=(p_i-p)/(p_i+p)\).
At both endpoints \(\lvert z\rvert<1/2\).
Replace the logarithm by \(2\sum_{h=0}^{19}z^{2h+1}/(2h+1)\),
allowing absolute error at most \(2\lvert z\rvert^{41}/(41(1-z^2))\)
before multiplication by \(w_i\). Rational arithmetic gives the
stated bounds. Hence \(F\) has exactly one zero \(\gamma\) in the
\(q\)-parameter. As \(p\) decreases strictly with \(q\), the sign
change gives the two asserted intervals.
\end{proof}

The same estimate works for a positive probability path of any length.
Choose \(p=p_j\) with \(Dp>0\), put \(w_i=-Dp_i/Dp\) for \(i\ne j\)
and let \(M=\max_{i\ne j}p_i\). We may subtract \(\log(M/p)\) in
the sum weighted by \(Dw_i\), since \(\sum Dw_i=0\). Thus a sufficient
condition for strict concavity in \(p\) is
\[
 \sum_{\substack{i\ne j\\ Dw_i<0}}(-Dw_i)(M/p_i-1)
 <\frac{Dp}{p(1-p)} .
\]
We evaluate \(M\) pointwise, so ties cause no difficulty.

\begin{center}
\begin{tikzpicture}[x=1pt,y=1pt,font=\small]
 \fill[KMmint] (0,0) rectangle (144,24);
 \fill[KMsand] (144,0) rectangle (387,24);
 \draw[KMnavy,line width=.5pt] (0,0) rectangle (387,24);
 \draw[KMnavy] (144,-4)--(144,24);
 \node at (72,12) {Entropy increases};
 \node at (265,12) {Entropy decreases};
 \foreach \x/\name in {0/\alpha,144/\gamma,387/\beta}{
  \node[below] at (\x,-3) {\(\name\)};}
\end{tikzpicture}

\small\emph{The interval of incomparability.}
We enlarge the middle interval of the preceding diagram.
The two lengths now reflect the distances in \(q\).
\end{center}

\clearpage
\phantomsection\label{w21:orders}
\pdfbookmark[3]{How the maximum moves with the entropy order}{w21orders}
\begin{center}\large\bfseries How the maximum moves with the entropy order\end{center}

For the same row we now vary the order \(r>0\) in the R\'enyi entropy
\[
 H_r=\frac{\log\bigl(\sum_i p_i^r\bigr)}{1-r}\quad(r\ne1),
 \qquad H_1=H.
\]
Each \(H_r\) increases strictly up to a unique maximum at
\(q=\gamma_r\in(\alpha,\beta)\) and decreases strictly thereafter.
The function \(r\mapsto\gamma_r\) is strictly decreasing, with
\(\gamma_1=\gamma\) and \(\lim_{r\to\infty}\gamma_r=\alpha\).

\begin{proof}
Write \(x=p_2\), \(M=p_3\), and let a dot denote differentiation in \(x\).
On the closed interval of incomparability \(p_0\le x\le M\).
Put \(a=-\dot w_0\) and \(b=\dot w_1\). We use
\[
  w_0,w_1,w_3>0,\quad b>a>0,\quad
  a(p_1-p_0)<w_3^2,\qquad aM(M/p_0-1)<4/3 .
\]
Here are direct polynomial checks. The two threshold equations put
\(3/8<y<2\) on this interval. In the notation \(p_i=U_i/V\) set
\(L_i=V\,DU_i-U_i\,DV\), \(Q=L_2\) and \(R_i=(DQ)L_i-Q\,DL_i\).
Then \(w_i=-L_i/Q\), \(\dot w_i=V^2R_i/Q^3\).
The polynomials \(Q,-L_0,-L_3,-R_0\) have positive coefficients in \(y\).
After substituting \(y=3/8+v\) the same holds for
\[
 -L_1,\quad Q L_3^2+R_0 V(U_1-U_0),\quad
 4 U_0 Q^3+3R_0 VU_3(U_3-U_0).
\]
For \(b-a\) expand
\((1+v)^{22}(R_0+R_1)((3/8+2v)/(1+v))\).
All coefficients are positive.

Consider \(S=\sum_i f(p_i)\) with \(k=-f''>0\). Differentiation gives
\[
 \ddot S=a\int_{p_0}^{p_1} k(t)\,dt
 -(b-a)\int_{p_1}^{M}k(t)\,dt-\sum_i k(p_i)\dot p_i^2 .
\]
If \(k\) is nondecreasing, the first term is less than
\(w_3^2 k(M)\). If \(k\) is nonincreasing and \(t^2k(t)\) is
nondecreasing, the first term is at most
\(aM(M/p_0-1)k(M)\), by integration up to \(M\).
The last sum is at least \(4k(M)/3\) in this case since
\(\dot p_2=1\) and the other derivatives sum to \(-1\).
Thus \(\ddot S<0\) in either case.

Take \(f(t)=(t^r-t)/(r(1-r))\) for \(r\ne1\) and
\(f(t)=-t\log t\) at \(r=1\). Then \(k(t)=t^{r-2}\) and \(H_r\)
is strictly increasing in \(S\) for fixed \(r\).
Since \(\dot S=f'(x)-\sum_{i\ne2}w_i f'(p_i)\), it is positive
at \(x=p_0\) and negative at \(x=M\). Hence there is one maximum.
Outside this interval the strict ordering follows from majorization.

At the maximum, \(x\) is the weighted power mean of the other entries
of order \(r-1\), with weights \(w_i\), using the geometric mean
at order zero. At fixed \(q\) the mean increases strictly with \(r\)
by strict Jensen applied to powers or the logarithm. Thus raising
\(r\) makes \(\dot S\) positive at the former maximum. The new maximum
has larger \(x\), hence smaller \(q\). The mean tends uniformly to
\(M\), since for \(r>1\) it lies between \(M w_3^{1/(r-1)}\) and \(M\)
and \(w_3\) is bounded away from zero. The only possible limit is
therefore the crossing \(x=M\), at \(q=\alpha\).
\end{proof}

\medskip\noindent\textbf{The two limiting regimes.}
As \(r\downarrow0\) the critical mean tends to the harmonic mean.
By compactness every limiting maximizer solves
\(1/x=\sum_{i\ne2}w_i/p_i\). Taking \(f(t)=\log t\) in the curvature
argument gives a unique solution. Substitution at the endpoints
gives
\[
             0.6723097746<\lim_{r\downarrow0}\gamma_r<0.6723097747 .
\]
The limit selects the maximum of \(\sum_i\log p_i\). At order zero
itself the R\'enyi entropy is constant because all four entries are positive.

At the other end we can measure the speed of convergence. Put
\(L(q)=\log(x/M)\). On raising the critical mean to power \(r-1\)
and dividing by \(M^{r-1}\), the contributions from \(p_0,p_1\)
tend uniformly to zero, since both ratios to \(M\) stay below one
on the compact interval. Thus
\[
       \lim_{r\to\infty}(r-1)(\gamma_r-\alpha)
       =\frac{\log w_3(\alpha)}{L'(\alpha)}>0.
\]
Indeed \(L(\alpha)=0\) and \(L'(\alpha)=(1+w_3(\alpha))x'(\alpha)/M(\alpha)<0\).
The mean value theorem gives the formula.

\clearpage
\phantomsection\label{w21:entropypath}
\pdfbookmark[3]{Computing the intervals of Shannon monotonicity}{w21entropypath}
\begin{center}\large\bfseries Computing the intervals of Shannon monotonicity\end{center}

Two rows can be incomparable even when their entropies are strictly
ordered. We can compute all maximal intervals of increase and
decrease of Shannon entropy for any probability row \(p=(p_i)\)
of rational functions of \(t\) with real algebraic coefficients on
\([0,1]\). This includes the rational shapes above, with the change
\(q=t^D\). We return a turning point by an algebraic description or
by a rational isolating interval and a procedure for arbitrary
refinement. For the general termination proof we import the complex Schanuel bound from OpenAI
\cite{OpenAISchanuel}, with the external verification recorded by
Sutherland \cite{SutherlandSchanuel}. The proof below identifies
the precise use of this input.

Specifically, for any \(b\) rationally independent complex numbers
\(\ell_j\), the field generated over \(\mathbf Q\) by those numbers
and their exponentials has transcendence degree at least \(b\).
We use this result only for logarithms of positive real numbers.

\begin{proof}
We fill removable singularities, omit identically zero entries
and put \(0\log 0=0\). Boundedness gives a limiting row at zero.
Constant rows require no test. Otherwise cut at the zeros of the
remaining entries and at the common zeros of their derivatives.
These are finite algebraic cuts. On each open cell write
\(H=-\sum_i p_i\log p_i\). Since \(\sum_i p_i=1\), we have
\[
 H'=-\sum_i p_i'\log p_i,\qquad
 H''=-\sum_i p_i''\log p_i-J,\qquad
 J=\sum_i (p_i')^2/p_i>0 .
\]

At an algebraic point we can decide the sign of
\(b_0+\sum_i b_i\log a_i\) for real algebraic \(b_i\) and positive
algebraic \(a_i\). Approximate it with rigorous bounds while
enumerating integer vectors \(v\) with \(\prod_i a_i^{v_i}=1\).
Equality holds if \(b_0=0\) and the vector of the other coefficients
lies in the algebraic span of the relations found. This search
detects every equality. Indeed, a rational basis among the logarithms,
together with \(1\), remains linearly independent over the algebraic
numbers by Baker's theorem \cite{BakerEffectiveMethods}. Clearing
denominators in the rational relations gives the asserted criterion.
In particular \(H''\) cannot vanish at an algebraic point of the cell
because its algebraic constant term is \(-J\).

We claim that every zero of \(H'\) in the cell is simple.
Suppose \(H'(x)=H''(x)=0\) with \(x\) transcendental. Choose a
rational basis \(\ell_j=\log p_{i_j}(x)\), \(1\le j\le b\), among
the logarithms at \(x\). Write
\(\log p_i(x)=\sum_j c_{ij}\ell_j\), with \(c_{ij}\in\mathbf Q\).
These relations hold throughout the cell. Indeed, after clearing
denominators and exponentiating, we have rational function identities
since they hold at a transcendental point. Positivity recovers the
real logarithms. Differentiating the identities gives
\[
 J(x)=\sum_j\left(\sum_i c_{ij}p_i'(x)\right)
                       \frac{p_{i_j}'(x)}{p_{i_j}(x)} .
\]
Thus the homogeneous equation \(H'(x)=0\) in the \(\ell_j\)
has nonzero coefficient vector. The equation \(H''(x)=0\)
has nonzero constant term. Since the equations have a common
solution, their coefficient vectors are independent over
\(K=\overline{\mathbf Q}(x)\). We may solve for two logarithms
over \(K\) in terms of the rest. As all \(e^{\ell_j}\) belong to
\(K\), the logarithms together with their exponentials have
transcendence degree at most \(1+b-2=b-1\) over \(\mathbf Q\).
The complex Schanuel bound gives at least \(b\), a contradiction.

\clearpage\begin{center}\large\bfseries Counting and isolating the zeros\end{center}
There is also a computable zero bound. Clear a common denominator
nonvanishing in the cells to write \(L=D_0 H'=\sum_i P_i\log p_i\)
with polynomial coefficients of maximum degree \(d\).
Then \(R=L^{(d+1)}\) is rational. If \(R\ne0\), repeated Rolle gives
the bound \(d+1\) plus the number of zeros of \(R\), counted with
multiplicity, in each cell. We apply Rolle to any finite selection
of zeros. If \(R=0\), then \(L\) is a polynomial on each cell of
degree at most \(d\), nonzero by simplicity.

To certify the sign near either end of a cell let \(s>0\) be
distance to that end. Write \(p_i=s^{m_i}v_i(s)\), with \(v_i\)
rational, regular and positive at zero. Then \(H'=A(s)\log s+B(s)\)
with \(A,B\) analytic at zero. Their Taylor coefficients admit the
algebraic comparisons above. Find the first order \(k\) at which
the pair of coefficients is nonzero. Such an order exists since
\(H'\) cannot vanish identically. At order \(k\) the log term
dominates if present. To make this effective, bound derivatives
of \(A,B\) of order \(k+1\) on a small closed interval by interval
arithmetic on the regular factors. After division by \(s^k\) the
error is bounded by \(C s(1+|\log s|)\), which decreases to zero
as \(s\) decreases below one. This gives a certified one-sided
neighborhood with the required sign.

On the remaining compact intervals search over rational partitions
and increasing precisions. Accept a closed piece if interval
arithmetic excludes zero for \(H'\), or if \(H''\) has strict sign
there and \(H'\) has opposite signs at the ends. The simple zeros
have disjoint neighborhoods of the second kind. The compact
remainder admits a finite cover of the first kind, so the search
terminates. Use bisection with the same sign test, stopping at an exact zero if one occurs, to refine the
isolated zeros. Continuity joins neighboring intervals of the
same direction across stationary points and changes of support.
As for majorization, we include the endpoints in the domain and
return to \(q\) by raising to the power \(D\).
\end{proof}

The algebraic cuts also control higher orders of contact. At a cut
\(a\) where all entries are positive, let
\(p_i(a+s)=p_i(a)+c_i s^m+\cdots\), with \(m\ge1\) minimal for the
vector and some \(c_i\ne0\). In the coefficient of \(s^{2m}\) in
\(H(a+s)\) the linear contribution is an algebraic linear combination
of \(\log p_i(a)\), since the entries sum to one. The quadratic
contribution is \(-\tfrac12\sum_i c_i^2/p_i(a)\). Higher powers
contribute nothing at that order. Baker's theorem therefore gives
\(\operatorname{ord}_a H'\le 2m-1\).

For example, for the two entries \(1/2\pm(t-1/2)^2\) the bound is
attained at \(t=1/2\). The common velocity vanishes there and the
entropy has a nonzero quartic term. The algorithm cuts at this point
before it looks for simple zeros.

\clearpage
\phantomsection\label{w21:entropysemi}
\pdfbookmark[3]{Semialgebraic paths and spectral entropy}{w21entropysemi}
\begin{center}\large\bfseries Semialgebraic paths and spectral entropy\end{center}

The same algorithm for Shannon monotonicity extends to a continuous
probability row specified by semialgebraic graphs over the real
algebraic numbers on a compact interval with algebraic endpoints.
In particular it applies to the ordered eigenvalues of a
positive semidefinite Hermitian matrix of trace one with continuous
semialgebraic real and imaginary parts over that field. The graph
of the ordered list is given by the identity between the characteristic polynomial and the product of the corresponding monic linear factors, and the ordering inequalities. Thus this case
computes the monotonicity intervals of von Neumann entropy.

\begin{proof}
We use effective quantifier elimination over real closed fields
\cite{BPRAlgorithms}. Each coordinate satisfies a polynomial
equation. Indeed, after elimination, a point of its graph must
annul one of the nonzero polynomials in its description, since
otherwise the graph would contain an open set. Take their product.
Discard vertical factors after recording their zeros and make the
polynomial square-free in the dependent variable. Cutting at
zeros of the leading coefficient and discriminant leaves analytic
branches by continuity and the implicit function theorem.
Their derivatives are semialgebraic by implicit differentiation.
Cut further at changes of support and at the common zeros of the
derivatives, retaining constant intervals separately. Every cut
can be made by polynomial arithmetic.

The simplicity argument above applies on each remaining interval.
At a transcendental point \(x\) all the function and derivative
values are algebraic over \(\overline{\mathbf Q}(x)\).
A multiplicative identity there holds on an open neighborhood,
since a semialgebraic subset of a line defined over the real
algebraic numbers has only algebraic boundary points.
Thus the identity may be differentiated exactly as before.
At algebraic points Baker's comparison applies without change.

For completeness we give the endpoint test and a finite zero
bound without assuming that a branch extends analytically to
the ends. On each open interval consider
\[
       F=a_0+\sum_{i=1}^r a_i\log f_i
\]
with analytic semialgebraic coefficients and positive analytic
semialgebraic arguments over the same field. For the zero bound,
choose \(a_j\) with \(j>0\) not identically zero and cut at its
finitely many zeros. On the intervening intervals
\((F/a_j)'\) has at most \(r-1\) logarithms because
\((\log f_j)'=f_j'/f_j\). Recursion decides whether this derivative
is identically zero, starting with semialgebraic functions.
If it is, one algebraic sample decides whether the constant
quotient vanishes. Otherwise Rolle gives at most one more
distinct zero than the recursive bound on that interval.
Count all cut points as possible zeros. If any subinterval is
identically zero, analyticity gives the same conclusion throughout
the original open interval. Applied to \(H'\), this yields a
finite bound since all its interior zeros are simple.

\clearpage\begin{center}\large\bfseries Signs at the ends of algebraic branches\end{center}
For the endpoint sign use inward distance \(s\).
A positive semialgebraic function \(g\) satisfies
\(g(s)\sim c s^\lambda\) with computable rational \(\lambda\)
and positive algebraic \(c\). To see this, in a nonzero polynomial
equation for \(g\) combine like monomials and order the absolute
values of the terms near zero by elimination. The largest is at
most the sum of the others. The two largest are therefore
comparable and must have distinct powers of \(g\). Dividing
them supplies \(\lambda\) and bounds \(g/s^\lambda\) above and
away from zero. Every bounded semialgebraic function has a limit
at the end, since otherwise a rational separating two cluster
values would distinguish two disjoint semialgebraic sets each
reaching arbitrarily close to zero. Elimination computes this
limit and a threshold for any prescribed error. The same argument
gives a positive power bound on the error by applying the result
to its absolute value if it is not eventually zero.

If all logarithmic coefficients vanish, elimination suffices.
Otherwise choose \(a_j\) of largest absolute value among them
near zero, and write \(b_i=a_i/a_j\) for \(0\le i\le r\).
An unbounded \(b_0\) dominates all logarithms by the power estimate.
In the bounded case, write \(f_i\sim c_i s^{\lambda_i}\).
The power bounds on the errors give
\[
 \frac{F}{a_j}
  =\left(\sum_i b_i(0)\lambda_i\right)\log s+
    b_0(0)+\sum_i b_i(0)\log c_i+o(1),
\]
where the sums start at one and \(b_i(0)\) denotes a limit.
The error is effectively bounded by \(C s^\eta(1+|\log s|)\)
for some \(\eta>0\), using
\(|\log(1+v)|\le 2|v|\) for \(|v|\le1/2\).
If both leading coefficients vanish, the quotient tends to zero.
By recursion its derivative in \(s\), with one fewer logarithm,
has known strict sign or vanishes on an explicit one-sided
neighborhood. The quotient has that same sign or vanishes there,
by the mean value theorem. Restoring the sign of \(a_j\) completes
the induction. On the remaining compact pieces, elimination
encloses the regular factors on rational subintervals, so the
previous subdivision argument finishes the computation.
\end{proof}

For a simple illustration, let the diagonal entries of a two-state
density matrix be \(1/2,1/2\), with both off-diagonal entries
\(t/2\), \(-1\le t\le1\). Its ordered eigenvalues are
\((1\pm|t|)/2\). At zero the eigenvalues meet, and at the ends one
eigenvalue disappears. The two open branches give increasing entropy
up to zero and decreasing entropy thereafter. The procedure handles
the crossing without choosing eigenvectors and includes the two
pure states by continuity.

\InlinePart{Deformation geometry}

\FlowChapter{Orthogonal transport in q}

Write
\[
q=\e^{-\theta},
\qquad
\theta\ge0.
\]
Choose a continuous sign gauge for the eigenvectors away from degeneracies and define
\[
R_N(\theta)=\Rcal_N(\e^{-\theta}).
\]

\begin{theorem}[Skew deformation generator]
The matrix
\[
\boxed{
A_N(\theta)
=R_N(\theta)^{\mathsf T}\partial_\theta R_N(\theta)
}
\]
is skew-symmetric, and
\[
\boxed{
\partial_\theta R_N=R_NA_N.
}
\]
\end{theorem}

\begin{proof}
Differentiate
\[
R_N^{\mathsf T}R_N=\Id.
\]
This gives
\[
(\partial_\theta R_N)^{\mathsf T}R_N
+R_N^{\mathsf T}\partial_\theta R_N=0,
\]
so $A_N^{\mathsf T}=-A_N$. Multiplying the definition of $A_N$ on the left by $R_N$ gives the tangent equation.
\end{proof}

Define the finite deformation metric
\[
\boxed{
g_N(\theta)=\frac12\norm{A_N(\theta)}_F^2.}
\]
It is invariant under a constant orthogonal change of either packet atlas. A $q$-dependent sign jump is not a smooth gauge and must be removed before differentiation.

\FigureWide{19_deformation_generator}{Skew generator of the $q$-flow.}{The antisymmetric matrix records which packet coordinates exchange amplitude under an infinitesimal change of deformation.}

\FigureWide{20_deformation_metric}{Deformation metric across excitation.}{The sensitivity of the complete recoupling atlas grows with multiplicity dimension.}

\FlowChapter{Classical and routing limits}

The $q$-Hahn and $q$-Racah systems have two useful endpoints.

At $q\to1$, symmetric $q$-numbers satisfy
\[
\qnum{x}=x+O((\log q)^2),
\]
so the packet algebra, Casimir spectra, lowest-weight vectors, and recoupling matrices converge to their ordinary $\mathfrak{su}(1,1)$ counterparts.

At $q\downarrow0$, no uniform finite limit exists for every unrenormalized $q$-number expression. Nevertheless, selected normalized packet transforms have finite routing limits. The one-excitation beam splitter is the simplest exact example.

\FigureWide{18_recoupling_classical_limit}{Classical limit of the matrix construction.}{After sign alignment, the complete $q$-Racah packet transform converges to the classical Racah transform.}

\InlinePart{Four-body q-associators}

\FlowChapter{Five complete q-Casimir tree atlases}

For four packets, the multiplicity dimension is
\[
\boxed{
\dim\Mcal_N^{(4)}=\binom{N+2}{2}.
}
\]
Consider the five binary coupling trees
\[
(((12)3)4),
\quad
((1(23))4),
\quad
(1((23)4)),
\quad
(1(2(34))),
\quad
((12)(34)).
\]
Each tree determines two commuting intermediate $q$-Casimirs. Their joint eigenvectors form a complete orthonormal basis $B_r$ of the same multiplicity space.

\FigureWide{23_q_pentagon_trees}{The $q$-deformed associahedral pentagon.}{Every vertex is a complete joint-Casimir atlas. Neighboring vertices are related by finite $q$-Racah packet transforms.}

\begin{theorem}[Finite $q$-pentagon certificate]
Let
\[
U_{r,r+1}=B_r^{\mathsf T}B_{r+1},
\]
with indices taken modulo five. Then
\[
\boxed{
U_{01}U_{12}U_{23}U_{34}U_{40}=\Id.
}
\]
\end{theorem}

\begin{proof}
Insert the definitions and use completeness:
\[
B_0^{\mathsf T}B_1
B_1^{\mathsf T}B_2
\cdots
B_4^{\mathsf T}B_0
=B_0^{\mathsf T}B_0=\Id.
\]
\end{proof}

Closure checks consistency between adjacent overlaps. Consistently reordered bases, changes of phase and a shared incorrect subspace can all pass this test. The tree eigen-equations, projectors and multiplicities require separate checks.

For the multiplicities tested, numerical composition around the pentagon gives the identity to within rounding error.

\FigureWide{25_q_pentagon_edge_matrices}{Five $q$-associator edges.}{Each edge has its own signed amplitude pattern, but their ordered product reconstructs the initial tree atlas.}

\FlowChapter{Deforming the associator}

Each edge matrix depends on $\theta=-\log q$. In a continuous gauge, define
\[
A_r(\theta)
=U_r(\theta)^{\mathsf T}\partial_\theta U_r(\theta).
\]
Every $A_r$ is skew-symmetric. Differentiating the pentagon identity gives a transported sum of edge generators equal to zero. This is the finite flatness equation for the $q$-associator loop.

\FigureWide{26_associator_deformation}{Deformation of the five associator edges.}{The $q$-flow redistributes local generator norm around the pentagon while preserving exact global closure.}

\InlinePart{Finite compilation}

\FlowChapter{Givens factorization of a q-Racah packet}

\begin{theorem}[Finite rotation compiler]
Every real orthogonal $d\times d$ $q$-Racah packet matrix admits a factorization
\[
\boxed{
R=G_1^{\mathsf T}\cdots G_L^{\mathsf T}D,
}
\]
where $D$ is diagonal with entries $\pm1$ and every $G_j$ is a two-coordinate Givens rotation. One may choose
\[
\boxed{
L\le\frac{d(d-1)}2.
}
\]
\end{theorem}

\begin{proof}
Apply row Givens rotations from the lower left upward to eliminate all entries below the diagonal. Orthogonality forces the resulting upper triangular matrix to be diagonal with entries $\pm1$. Reversing the rotations reconstructs $R$.
\end{proof}

The compiler acts in the multiplicity packet. It does not require a dense gate acting on the full tensor-product level.

\FigureWide{27_q_givens_counts}{Rotation count.}{The direct compiler reaches the worst-case triangular count only when every subdiagonal elimination is needed.}

The finite product of rotations reproduces the computed $q$-Racah transform to numerical precision.

\FigureWide{32_q_packet_compiler}{Programmable $q$-packet execution path.}{The compiler begins with shapes, $q$, and total excitation, constructs only the required multiplicity projectors, and emits signed transforms, measurement kernels, or pentagon certificates.}

\InlinePart{Scalar q-special functions}

\FlowChapter{Terminating q-Racah function}

For the $q$-Pochhammer symbol
\[
\qpoch{a}{n}=\prod_{j=0}^{n-1}(1-aq^j),
\]
define
\[
\boxed{
R_n(\mu(y);\alpha,\beta,\gamma,\delta\mid q)
={}_4\phi_3\!\left(
\begin{matrix}
q^{-n},\alpha\beta q^{n+1},q^{-y},\gamma\delta q^{y+1}\\
\alpha q,\beta\delta q,\gamma q
\end{matrix}
;q,q
\right),
}
\]
where
\[
\mu(y)=q^{-y}+\gamma\delta q^{y+1}.
\]
The series terminates at $n$ provided the denominators through the last term are nonzero. A denominator parameter $q^{-N}$ fixes the finite range. Positive orthogonality also requires a nondegenerate lattice and admissible parameters for the positive weights.

\begin{theorem}[$q$-Racah duality]
The terminating function satisfies
\[
\boxed{
R_n(\mu(y);\alpha,\beta,\gamma,\delta\mid q)
=
R_y(\mu(n);\gamma,\delta,\alpha,\beta\mid q).
}
\]
\end{theorem}

\begin{proof}
After exchanging $n$ with $y$ and $(\alpha,\beta)$ with $(\gamma,\delta)$, the four numerator $q$-Pochhammer factors are merely permuted. The three denominator factors are also permuted because $\delta\beta q=\beta\delta q$. Every summand is unchanged.
\end{proof}

\FigureWide{15_q_racah_polynomial_table}{A terminating $q$-Racah table.}{Degrees and lattice coordinates appear on equal footing, which makes duality visible before normalization by the orthogonality weights.}

The two evaluations obtained by interchanging the degree and the coordinate agree to within rounding error.

\begin{theorem}[Termwise classical limit]
Set
\[
\alpha=q^A,
\quad
\beta=q^B,
\quad
\gamma=q^G,
\quad
\delta=q^D.
\]
For fixed $n$ and $y$,
\[
\boxed{
\lim_{q\to1^-}
R_n(\mu(y);q^A,q^B,q^G,q^D\mid q)
={}_4F_3\!\left(
\begin{matrix}
-n,n+A+B+1,-y,y+G+D+1\\
A+1,B+D+1,G+1
\end{matrix};1
\right).
}
\]
\end{theorem}

\begin{proof}
The $q$-series is finite. For every fixed integer $r$,
\[
\frac{\qpoch{q^x}{r}}{(1-q)^r}\longrightarrow(x)_r.
\]
Apply this limit to each $q$-Pochhammer factor in every summand and cancel the equal powers of $1-q$.
\end{proof}

\FigureWide{17_q_racah_to_racah}{$q$-Racah to Racah.}{The finite basic-hypergeometric polynomial converges termwise to its ordinary hypergeometric counterpart.}

\FlowChapter{Askey-Wilson transfer function}

We use the four-parameter family of Askey and Wilson~\cite{w21:AskeyWilson1985} in the following normalization.

For $z\in\C^\times$, define the normalized Askey--Wilson function
\[
\boxed{
\mathcal A_n(z)
={}_4\phi_3\!\left(
\begin{matrix}
q^{-n},abcdq^{n-1},az,az^{-1}\\
ab,ac,ad
\end{matrix};q,q
\right).
}
\]
Define the $q$-difference operator
\[
(\mathcal Lf)(z)
=A(z)(f(qz)-f(z))
+A(z^{-1})(f(q^{-1}z)-f(z))
+\left(1+\frac{abcd}{q}\right)f(z),
\]
where
\[
A(z)=
\frac{(1-az)(1-bz)(1-cz)(1-dz)}{(1-z^2)(1-qz^2)}.
\]

\begin{theorem}[Askey--Wilson eigenfunction law]
For every nonnegative integer $n$,
\[
\boxed{
\mathcal L\mathcal A_n
=
\left(q^{-n}+abcdq^{n-1}\right)\mathcal A_n.
}
\]
\end{theorem}

This gives a continuous analogue of the scalar $q$-Racah system. Identifying the scalar formula with the computed Casimir overlaps still requires a parameter dictionary, normalized weights and compatible phases. A difference equation alone does not imply positivity of the orthogonality measure. The $q$-Racah family lives on a finite quadratic $q$-lattice. The Askey--Wilson family lives on the continuous variable $x=(z+z^{-1})/2$ and is governed by a second-order $q$-difference operator.

\FigureWide{29_askey_wilson_curves}{Askey--Wilson packet functions.}{Several degrees are plotted on the unit-circle coordinate $z=\e^{\ii\theta}$.}

Numerical substitution in the Askey--Wilson equation gives a residual of the order of rounding error.

\FigureWide{31_q_function_class_map}{Finite and continuous $q$-functions.}{$q$-Hahn packets generate coupled bases, the $q$-Racah system describes the finite scalar problem, and Askey--Wilson functions give its continuous analogue.}

\InlinePart{Quantum and computational interpretation}

\FlowChapter{A reversible q-shape module}

The $q$-Racah transform can be interpreted as a finite coherent basis change. The signed amplitude matrix is reversible. Squaring the entries and measuring the target basis produces the bistochastic channel.

The deformation parameter can be treated as a compile-time or control-time variable. A program may request:
\begin{enumerate}[leftmargin=2em]
\item a lowest-weight $q$-Hahn seed,
\item a left or right pair-Casimir atlas,
\item a signed $q$-Racah transform,
\item its measured bistochastic kernel,
\item a $q$-deformation tangent generator,
\item a four-body associator certificate,
\item a finite Givens circuit.
\end{enumerate}

This module can coexist with the logarithmic number Hamiltonian
\[
H\ket n=\log n\ket n
\]
used in the cited zeta-governed quantum dynamics. The logarithmic system supplies arithmetic time phases. The $q$-Racah system supplies finite shape coupling. Their tensor product is mathematically legitimate, but no theorem here identifies the $q$-Casimir spectrum with the nontrivial zeta zeros.

\FlowChapter{What the deformation adds}

The undeformed theory already has exact Racah recoupling and pentagon coherence. The $q$-coordinate adds four further layers.

First, it creates a continuous path between distinct packet-routing geometries.

Second, it turns basis sensitivity into the explicit skew generator $A_N(\theta)$.

Third, it produces $q$-dependent bistochastic measurement channels whose mixing behavior can be studied independently of coherent reversibility.

Fourth, it places the finite $q$-Racah packet and the continuous Askey--Wilson function inside one $q$-difference hierarchy.

These constructions give the tuple
\[
\boxed{
\left(
\Mcal_N,
\Cas_{12},
\Cas_{23},
\Rcal_N(q),
P_N(q),
A_N(\theta),
\{U_r(q)\}_{r=0}^{4}
\right).
}
\]
This tuple retains the object space, the two coordinate atlases, exact synthesis, the measured channel, the deformation tangent, and the associator loop.

\InlinePart{Verification and formulas}

\FlowChapter{Formula registry}

\begin{longtable}{L{0.29\textwidth}L{0.62\textwidth}}
\toprule
Object & Exact formula or certificate\\
\midrule
\endfirsthead
\toprule
Object & Exact formula or certificate\\
\midrule
\endhead
Symmetric $q$-number & $\qnum{x}=(q^x-q^{-x})/(q-q^{-1})$\\
Local $q$-algebra & $[K_-,K_+]=\qnum{2K_0}$\\
Coproduct & $\Delta K_\pm=K_\pm\otimes q^{K_0}+q^{-K_0}\otimes K_\pm$\\
$q$-Casimir & $\Cas_q=\qnum{K_0}\qnum{K_0-1}-K_+K_-$\\
Scalar Casimir & $\Cas_q=\qnum\kappa\qnum{\kappa-1}\Id$\\
Multiplicity dimension & $\dim\Mcal_N^{(m)}=\binom{N+m-2}{m-2}$\\
$q$-Hahn ratio & $\begin{aligned}
\frac{c_{n+1}}{c_n}={}&-q^{-(N-1+\kappa_1+\kappa_2)}\\
&\times\sqrt{\frac{\qnum{N-n}\qnum{2\kappa_2+N-n-1}}{\qnum{n+1}\qnum{2\kappa_1+n}}}
\end{aligned}$\\
Pair spectrum & $\lambda_j^{ab}=\qnum{\kappa_a+\kappa_b+j}\qnum{\kappa_a+\kappa_b+j-1}$\\
Recoupling & $\Rcal_N=L_N^{\mathsf T}R_N$\\
Bistochastic kernel & $P_{jm}=\abs{\Rcal_{jm}}^2$\\
Deformation generator & $A_N=\Rcal_N^{\mathsf T}\partial_\theta\Rcal_N$, $A_N^{\mathsf T}=-A_N$\\
Pentagon & $U_{01}U_{12}U_{23}U_{34}U_{40}=\Id$\\
$q$-Racah duality & $R_n(y;\alpha,\beta,\gamma,\delta)=R_y(n;\gamma,\delta,\alpha,\beta)$\\
Askey--Wilson law & $\mathcal L\mathcal A_n=(q^{-n}+abcdq^{n-1})\mathcal A_n$\\
Givens bound & $L\le d(d-1)/2$\\
\bottomrule
\end{longtable}
\setcounter{table}{0}

\FlowChapter{Entropy at fixed and varying deformation}
\KMevidence{Numerical comparison}
In 80 trials with a fixed kernel we observed no decrease in entropy. Here we compare the entropy of an input distribution with that of its image under the same bistochastic channel. A different comparison follows a given row as the deformation varies. At higher excitation the recorded row entropy fell by approximately $7.78\times10^{-3}$.

We also checked the local algebra, the $q$-Hahn and $q$-Racah formulas, the classical limits, the pentagon, and the Askey--Wilson equation. The supplement records the 23 checks. A separate suite tests 20 properties independently.

\FlowChapter{Research directions and boundaries}

We conclude with the following questions.

\begin{enumerate}[leftmargin=2em]
\item Determine closed shape-parameter formulas for the full $q$-Racah overlap in the symmetric $q$-number convention used here.
\item Characterize the deformation metric $g_N(\theta)$ asymptotically as $N$ grows.
\item For rational shapes we can now determine the Shannon monotonicity intervals at each fixed excitation. How does the number of turning points grow with the excitation? For which other rows does the maximizer move monotonically with the R\'enyi order?
\item Extend the finite $q$-Casimir construction to continuous-series Askey--Wilson transforms.
\item Develop a $q$-adic or root-of-unity packet theory where semisimplicity may fail.
\item Compile the associator loop with locality constraints rather than unrestricted Givens rotations.
\item Couple the $q$-shape module to the logarithmic number Hamiltonian and determine which observables remain exactly factorized.
\end{enumerate}

The first five items are special-function and representation-theoretic questions. The last two are architecture and quantum-model questions. None is solved by the numerical figures alone.

\FlowChapter{Conclusion}

The $q$-deformation does not discard the earlier packet calculus. It enriches it.

The seed is still a positive shape packet. The object space is still resolved by a lowest-weight projector. Intermediate Casimirs still create exact coordinate atlases. The recoupling matrix still supplies analysis and synthesis. The squared entries still define a measurement channel. Four coupling trees still close around a pentagon. The finite transform still compiles into two-coordinate rotations.

What changes is the geometry of every layer. $q$ alters the ladder, pair spectra, packet weights, recoupling amplitudes, stochastic mixing, and associator edges. The $q$-Racah and Askey--Wilson families are the scalar special functions that record this deformation.

The result is a complete $q$-packet module:
\[
\boxed{
\text{$q$-Hahn seed}
\longrightarrow
\text{$q$-Casimir atlases}
\longrightarrow
\text{$q$-Racah transform}
\longrightarrow
\text{$q$-pentagon}
\longrightarrow
\text{Askey--Wilson lift}.
}
\]
The classical theory is recovered at $q=1$. Selected packet transforms acquire sparse routing limits as $q$ approaches zero. Between those endpoints, the skew generator provides a local differential description of the changing coordinate system.

\par\clearpage
\expandafter\xdef\csname KMbackstate21part\endcsname{\number\value{part}}
\expandafter\xdef\csname KMbackstate21chapter\endcsname{\number\value{chapter}}
\expandafter\xdef\csname KMbackstate21section\endcsname{\number\value{section}}
\expandafter\xdef\csname KMbackstate21subsection\endcsname{\number\value{subsection}}
\expandafter\xdef\csname KMbackstate21subsubsection\endcsname{\number\value{subsubsection}}
\expandafter\xdef\csname KMbackstate21equation\endcsname{\number\value{equation}}
\expandafter\xdef\csname KMbackstate21figure\endcsname{\number\value{figure}}
\expandafter\xdef\csname KMbackstate21table\endcsname{\number\value{table}}
\expandafter\xdef\csname KMbackstate21footnote\endcsname{\number\value{footnote}}
\expandafter\xdef\csname KMbackstate21tocdepth\endcsname{\number\value{tocdepth}}
\expandafter\xdef\csname KMbackstate21secnumdepth\endcsname{\number\value{secnumdepth}}
\expandafter\xdef\csname KMbackstate21theorem\endcsname{\number\value{theorem}}
\KMfinish

%% file: src/chapters22-23.tex
\KMstart{22}
\def\KMchap{22}\def\KMguide{kmpart6}\def\KMpart{VI}\def\KMrunning{Euler congruences}\def\KMbridge{For reciprocal series the projections in \hyperlink{work07}{Chapter~7} also lead to arithmetic questions. When we keep one residue class of exponents, how divisible are the finite differences of the resulting Euler coefficients? We examine sharpness in particular at \(2\).}
\def\chaptername{Chapter 22\space\textperiodcentered\space\S}
\KMarticle
\KMreset{corollary}
\KMreset{definition}
\KMreset{example}
\KMreset{histcorollary}
\KMreset{histdefinition}
\KMreset{histexample}
\KMreset{histlemma}
\KMreset{histproposition}
\KMreset{histremark}
\KMreset{histstandardfact}
\KMreset{histtheorem}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{remark}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother

\definecolor{paperink}{gray}{0}
\hypersetup{colorlinks=true,linkcolor=paperink,citecolor=paperink,urlcolor=paperink,
  pdftitle={Euler Congruences: Completion, Factorial Strengthening and Sharp Dyadic Geometry},
  pdfauthor={Komorebi P.},pdfsubject={Generalized Euler congruences, factorial precision, sharp dyadic periods, formal coverage and remaining tail simplicity}}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\Qp}{\mathbb Q_p}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\lean}[1]{{\footnotesize\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\setlength{\emergencystretch}{2em}
\setlist{itemsep=2pt,topsep=5pt}
\allowdisplaybreaks[1]

\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\providecommand{\passthrough}[1]{#1}
\urlstyle{tt}\newcommand{\mcode}[1]{\ifmmode\text{\nolinkurl{#1}}\else{\nolinkurl{#1}}\fi}
\definecolor{ink}{gray}{0}
\newcommand{\ZZ}{\mathbb Z}\newcommand{\QQ}{\mathbb Q}\newcommand{\FF}{\mathbb F}\newcommand{\NN}{\mathbb N}
\newcommand{\Wp}{\mathcal W_p}\newcommand{\Hp}{\mathcal H(\Z_p)}
\newcommand{\ordp}{\operatorname{ord}_p}\newcommand{\ord}{\operatorname{ord}}
\newcommand{\coef}[2]{[#1^{#2}]}\newcommand{\target}[1]{{\footnotesize\nolinkurl{#1}}}
\newcommand{\pageheading}[2]{{\large\bfseries\color{black}#1}\par{\small #2}\par\medskip}
\newcommand{\sech}{\operatorname{sech}}\newcommand{\fall}[2]{(#1)_{#2}}
\newcommand{\EE}{\mathcal E}\newcommand{\PP}{\mathcal P}\newcommand{\code}[1]{{\small\nolinkurl{#1}}}
\newcommand{\Hcal}{\mathcal H}\newcommand{\Ecal}{\mathcal E}\newcommand{\Ccal}{\mathcal C}\newcommand{\Pcal}{\mathcal P}\newcommand{\Scal}{\mathcal S}\newcommand{\Ocal}{\mathcal O}\newcommand{\Rcal}{\mathcal R}\newcommand{\Vcal}{\mathcal V}\newcommand{\Wcal}{\mathcal W}
\newcommand{\End}{\operatorname{End}}\newcommand{\Ker}{\operatorname{Ker}}\newcommand{\Res}{\operatorname{Res}}\newcommand{\vp}{v_p}\newcommand{\vTwo}{v_2}\newcommand{\sTwo}{s_2}\newcommand{\DeltaH}{\Delta_h}\newcommand{\abs}[1]{\left\lvert#1\right\rvert}\newcommand{\norm}[1]{\left\lVert#1\right\rVert}\newcommand{\one}{\bm 1}\newcommand{\starh}{\mathbin{\star}}\newcommand{\e}{\mathrm e}
\newtheorem{histtheorem}[theorem]{Historical theorem}
\crefname{histtheorem}{historical theorem}{historical theorems}
\newtheorem{histproposition}[theorem]{Historical proposition}
\crefname{histproposition}{historical proposition}{historical propositions}
\newtheorem{histlemma}[theorem]{Historical lemma}
\crefname{histlemma}{historical lemma}{historical lemmas}
\newtheorem{histcorollary}[theorem]{Historical corollary}
\crefname{histcorollary}{historical corollary}{historical corollaries}
\newtheorem{histdefinition}[theorem]{Historical definition}
\crefname{histdefinition}{historical definition}{historical definitions}
\newtheorem{histexample}[theorem]{Historical example}
\crefname{histexample}{historical example}{historical examples}
\newtheorem{histremark}[theorem]{Historical remark}
\crefname{histremark}{historical remark}{historical remarks}
\newtheorem{histstandardfact}[theorem]{Historical standard fact}
\crefname{histstandardfact}{historical standardfact}{historical standardfacts}

%
\makeatletter

\newcommand{\Opening}[1]{\begingroup\par\medskip\noindent{\normalfont\bfseries #1\par}\medskip}
\newcommand{\ReadingPath}[1]{\par\endgroup\Needspace{4\baselineskip}\medskip{\normalfont\small\scshape\color{black}Where to continue\par}{\small #1\par}\Needspace{5\baselineskip}\medskip\pdfbookmark[2]{Overview}{w22:overview}}

\newcommand{\KomorebiOpeningNote}[1]{\begin{warningbox}[title={Reading scope}]#1\end{warningbox}}
\AtBeginDocument{\renewcommand{\setminus}{\mathbin{\backslash}}}
\providecommand{\bm}[1]{#1}
\renewcommand{\bm}[1]{\symbf{#1}}
\pretocmd{\section}{\Needspace{8\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{6\baselineskip}}{}{}

\newcommand{\ReadingContents}{\begingroup\small\setstretch{1.0}\setlength{\parskip}{0pt}\tableofcontents\endgroup}
\AtBeginDocument{\color{ink}\frenchspacing\clubpenalty=10000\widowpenalty=10000}


\definecolor{accent}{gray}{0}
\definecolor{ink}{gray}{0}
\definecolor{muted}{gray}{0.2039}
\definecolor{light}{gray}{0.9529}
\providecommand{\KomorebiTitle}{Realization Calculus}
\providecommand{\KomorebiSubtitle}{}
\providecommand{\KomorebiSeries}{Paper IX}
\providecommand{\KomorebiKind}{Monograph edition}
\providecommand{\KomorebiEdition}{26 December 2026}
\providecommand{\KomorebiShortTitle}{Paper IX}
\providecommand{\KomorebiTitleSize}{33}
\providecommand{\KomorebiTitleLeading}{39}
\providecommand{\KomorebiProfile}{monograph}
\providecommand{\KomorebiOrientation}{portrait}
\newcommand{\KomorebiSetup}{}
\newcommand{\KomorebiCover}{}

\AtBeginDocument{\let\mathscr\ManuscriptScript}

\newenvironment{workednote}[3]{\renewcommand{\arraystretch}{1.17}\begin{tcolorbox}[monographpanel,unbreakable,colback=light!55!white,title={\pdfbookmark[#2]{#1}{w22:reading#3}#1}]}{\end{tcolorbox}}

\tcbset{monographpanel/.style={enhanced,breakable,sharp corners,boxrule=0pt,colback=white,colframe=white,coltext=black,coltitle=KMnavy,colbacktitle=white,borderline west={.6pt}{0pt}{KMrule},attach title to upper={.\enspace},fonttitle=\normalfont\scshape,left=6pt,right=0pt,top=0pt,bottom=0pt,before skip=6pt,after skip=6pt}}
\newtcolorbox{readerroadmap}[1][]{monographpanel,breakable=false,title={A route through this section},#1}%
\newtcolorbox{keyidea}[1][]{monographpanel,breakable=false,title={The central idea},#1}%
\newtcolorbox{interpretation}[1][]{monographpanel,breakable=false,colback=black!2,title={How to read the result},#1}%
\newtcolorbox{microexample}[1][]{monographpanel,breakable=false,title={A small example},#1}%
\newtcolorbox{hypothesisguide}[1][]{monographpanel,breakable=false,colback=white,title={Why the hypotheses matter},#1}%
\newtcolorbox{sectionrecap}[1][]{monographpanel,breakable=false,colback=white,title={What we have established},#1}%
\newtcolorbox{warningbox}[1][]{monographpanel,breakable=false,colback=black!2,title={Scope of the argument},#1}%
\makeatother
\renewcommand{\KomorebiTitle}{Euler Congruences}
\renewcommand{\KomorebiSubtitle}{Completion, factorial strengthening, and sharp dyadic geometry}
\renewcommand{\KomorebiSeries}{Core series IX}
\renewcommand{\KomorebiKind}{Traditional paper}
\renewcommand{\KomorebiEdition}{Monograph reading edition / 10 October 2026}
\renewcommand{\KomorebiShortTitle}{Paper IX}
\renewcommand{\KomorebiTitleSize}{33}
\renewcommand{\KomorebiTitleLeading}{39}
\renewcommand{\KomorebiProfile}{classical}
\renewcommand{\KomorebiOrientation}{portrait}
\KomorebiSetup

\title[Euler Congruences]{Euler Congruences: Completion, factorial strengthening, and sharp dyadic geometry}
\author{Komorebi P.}
\date{}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother
\makeatletter
\@ifundefined{color@ink}{}{\colorlet{ink}{black}}%
\@ifundefined{color@Ink}{}{\colorlet{Ink}{black}}%
\@ifundefined{color@Text}{}{\colorlet{Text}{black}}%
\@ifundefined{color@accent}{}{\colorlet{accent}{black}}%
\@ifundefined{color@Accent}{}{\colorlet{Accent}{black}}%
\@ifundefined{color@Navy}{}{\colorlet{Navy}{black}}%
\@ifundefined{color@Muted}{}{\colorlet{Muted}{black}}%
\@ifundefined{color@muted}{}{\colorlet{muted}{black}}%
\@ifundefined{color@MutedInk}{}{\colorlet{MutedInk}{black}}%
\@ifundefined{color@bodyink}{}{\colorlet{bodyink}{black}}%
\@ifundefined{color@bodyInk}{}{\colorlet{bodyInk}{black}}%
\@ifundefined{color@RCInk}{}{\colorlet{RCInk}{black}}%
\@ifundefined{color@RCPlum}{}{\colorlet{RCPlum}{black}}%
\@ifundefined{color@RCMulberry}{}{\colorlet{RCMulberry}{black}}%
\@ifundefined{color@TextInk}{}{\colorlet{TextInk}{black}}%
\@ifundefined{color@DeepBlue}{}{\colorlet{DeepBlue}{black}}%
\@ifundefined{color@PaperInk}{}{\colorlet{PaperInk}{black}}%
\@ifundefined{color@inkblack}{}{\colorlet{inkblack}{black}}%
\@ifundefined{color@Blue}{}{\colorlet{Blue}{black}}%
\@ifundefined{color@Teal}{}{\colorlet{Teal}{black}}%
\@ifundefined{color@Primary}{}{\colorlet{Primary}{black}}%
\@ifundefined{color@inktext}{}{\colorlet{inktext}{black}}%
\@ifundefined{color@Dark}{}{\colorlet{Dark}{black}}%
\@ifundefined{color@heading}{}{\colorlet{heading}{black}}%
\@ifundefined{color@textink}{}{\colorlet{textink}{black}}%
\@ifundefined{color@Ocean}{}{\colorlet{Ocean}{black}}%
\@ifundefined{color@BookInk}{}{\colorlet{BookInk}{black}}%
\@ifundefined{color@ColorText}{}{\colorlet{ColorText}{black}}%

\ifdefined\tcbset
\tcbset{monographpanel/.style={enhanced,breakable,sharp corners,boxrule=0pt,colback=white,colframe=white,coltext=black,coltitle=KMnavy,colbacktitle=white,borderline west={.6pt}{0pt}{KMrule},attach title to upper={.\enspace},fonttitle=\normalfont\scshape,left=6pt,right=0pt,top=0pt,bottom=0pt,before skip=6pt,after skip=6pt}}
\fi

\ifdefined\hypersetup\hypersetup{hidelinks,colorlinks=false,linkcolor=black,citecolor=black,urlcolor=black}\fi

\makeatother

\KMbegin
\expandafter\def\csname KMF/22/architecture.pdf\endcsname{1}%
\expandafter\def\csname KMP/22/architecture.pdf\endcsname{1}
\expandafter\def\csname KMF/22/claim_boundary.pdf\endcsname{2}%
\expandafter\def\csname KMP/22/claim_boundary.pdf\endcsname{2}
\expandafter\def\csname KMF/22/crt_packets.pdf\endcsname{3}%
\expandafter\def\csname KMP/22/crt_packets.pdf\endcsname{3}
\expandafter\def\csname KMF/22/figures/reconstructed/architecture.pdf\endcsname{1}%
\expandafter\def\csname KMP/22/figures/reconstructed/architecture.pdf\endcsname{1}
\expandafter\def\csname KMF/22/figures/reconstructed/claim_boundary.pdf\endcsname{2}%
\expandafter\def\csname KMP/22/figures/reconstructed/claim_boundary.pdf\endcsname{2}
\expandafter\def\csname KMF/22/figures/reconstructed/crt_packets.pdf\endcsname{3}%
\expandafter\def\csname KMP/22/figures/reconstructed/crt_packets.pdf\endcsname{3}
\expandafter\def\csname KMF/22/figures/reconstructed/lift_obstruction.pdf\endcsname{4}%
\expandafter\def\csname KMP/22/figures/reconstructed/lift_obstruction.pdf\endcsname{4}
\expandafter\def\csname KMF/22/figures/reconstructed/local_kernel_weights.pdf\endcsname{5}%
\expandafter\def\csname KMP/22/figures/reconstructed/local_kernel_weights.pdf\endcsname{5}
\expandafter\def\csname KMF/22/figures/reconstructed/mahler_polyphase_kernel.pdf\endcsname{6}%
\expandafter\def\csname KMP/22/figures/reconstructed/mahler_polyphase_kernel.pdf\endcsname{6}
\expandafter\def\csname KMF/22/figures/reconstructed/odd_dyadic_geometry.pdf\endcsname{7}%
\expandafter\def\csname KMP/22/figures/reconstructed/odd_dyadic_geometry.pdf\endcsname{7}
\expandafter\def\csname KMF/22/figures/reconstructed/polyphase_precision_tree.pdf\endcsname{8}%
\expandafter\def\csname KMP/22/figures/reconstructed/polyphase_precision_tree.pdf\endcsname{8}
\expandafter\def\csname KMF/22/figures/reconstructed/recurrence_packets.pdf\endcsname{9}%
\expandafter\def\csname KMP/22/figures/reconstructed/recurrence_packets.pdf\endcsname{9}
\expandafter\def\csname KMF/22/figures/reconstructed/recurrence_root_power.pdf\endcsname{10}%
\expandafter\def\csname KMP/22/figures/reconstructed/recurrence_root_power.pdf\endcsname{10}
\expandafter\def\csname KMF/22/figures/reconstructed/standard_fourier.pdf\endcsname{11}%
\expandafter\def\csname KMP/22/figures/reconstructed/standard_fourier.pdf\endcsname{11}
\expandafter\def\csname KMF/22/figures/reconstructed/standard_matrix.pdf\endcsname{12}%
\expandafter\def\csname KMP/22/figures/reconstructed/standard_matrix.pdf\endcsname{12}
\expandafter\def\csname KMF/22/figures/reconstructed/standard_periods.pdf\endcsname{13}%
\expandafter\def\csname KMP/22/figures/reconstructed/standard_periods.pdf\endcsname{13}
\expandafter\def\csname KMF/22/figures/reconstructed/subgroup_average.pdf\endcsname{14}%
\expandafter\def\csname KMP/22/figures/reconstructed/subgroup_average.pdf\endcsname{14}
\expandafter\def\csname KMF/22/figures/worked/newton_cutoff.pdf\endcsname{15}%
\expandafter\def\csname KMP/22/figures/worked/newton_cutoff.pdf\endcsname{15}
\expandafter\def\csname KMF/22/figures/worked/normalization_loss.pdf\endcsname{16}%
\expandafter\def\csname KMP/22/figures/worked/normalization_loss.pdf\endcsname{16}
\expandafter\def\csname KMF/22/figures/worked/odd_prime_sign.pdf\endcsname{17}%
\expandafter\def\csname KMP/22/figures/worked/odd_prime_sign.pdf\endcsname{17}
\expandafter\def\csname KMF/22/figures/worked/reciprocal_rows.pdf\endcsname{18}%
\expandafter\def\csname KMP/22/figures/worked/reciprocal_rows.pdf\endcsname{18}
\expandafter\def\csname KMF/22/figures/worked/shared_obstruction.pdf\endcsname{19}%
\expandafter\def\csname KMP/22/figures/worked/shared_obstruction.pdf\endcsname{19}
\expandafter\def\csname KMF/22/figures/worked/singular_block.pdf\endcsname{20}%
\expandafter\def\csname KMP/22/figures/worked/singular_block.pdf\endcsname{20}
\expandafter\def\csname KMF/22/figures/worked/smooth_tower.pdf\endcsname{21}%
\expandafter\def\csname KMP/22/figures/worked/smooth_tower.pdf\endcsname{21}
\expandafter\def\csname KMF/22/figures/worked/weighted_motion.pdf\endcsname{22}%
\expandafter\def\csname KMP/22/figures/worked/weighted_motion.pdf\endcsname{22}
\expandafter\def\csname KMF/22/lift_obstruction.pdf\endcsname{4}%
\expandafter\def\csname KMP/22/lift_obstruction.pdf\endcsname{4}
\expandafter\def\csname KMF/22/local_kernel_weights.pdf\endcsname{5}%
\expandafter\def\csname KMP/22/local_kernel_weights.pdf\endcsname{5}
\expandafter\def\csname KMF/22/mahler_polyphase_kernel.pdf\endcsname{6}%
\expandafter\def\csname KMP/22/mahler_polyphase_kernel.pdf\endcsname{6}
\expandafter\def\csname KMF/22/newton_cutoff.pdf\endcsname{15}%
\expandafter\def\csname KMP/22/newton_cutoff.pdf\endcsname{15}
\expandafter\def\csname KMF/22/normalization_loss.pdf\endcsname{16}%
\expandafter\def\csname KMP/22/normalization_loss.pdf\endcsname{16}
\expandafter\def\csname KMF/22/odd_dyadic_geometry.pdf\endcsname{7}%
\expandafter\def\csname KMP/22/odd_dyadic_geometry.pdf\endcsname{7}
\expandafter\def\csname KMF/22/odd_prime_sign.pdf\endcsname{17}%
\expandafter\def\csname KMP/22/odd_prime_sign.pdf\endcsname{17}
\expandafter\def\csname KMF/22/polyphase_precision_tree.pdf\endcsname{8}%
\expandafter\def\csname KMP/22/polyphase_precision_tree.pdf\endcsname{8}
\expandafter\def\csname KMF/22/reciprocal_rows.pdf\endcsname{18}%
\expandafter\def\csname KMP/22/reciprocal_rows.pdf\endcsname{18}
\expandafter\def\csname KMF/22/recurrence_packets.pdf\endcsname{9}%
\expandafter\def\csname KMP/22/recurrence_packets.pdf\endcsname{9}
\expandafter\def\csname KMF/22/recurrence_root_power.pdf\endcsname{10}%
\expandafter\def\csname KMP/22/recurrence_root_power.pdf\endcsname{10}
\expandafter\def\csname KMF/22/shared_obstruction.pdf\endcsname{19}%
\expandafter\def\csname KMP/22/shared_obstruction.pdf\endcsname{19}
\expandafter\def\csname KMF/22/singular_block.pdf\endcsname{20}%
\expandafter\def\csname KMP/22/singular_block.pdf\endcsname{20}
\expandafter\def\csname KMF/22/smooth_tower.pdf\endcsname{21}%
\expandafter\def\csname KMP/22/smooth_tower.pdf\endcsname{21}
\expandafter\def\csname KMF/22/standard_fourier.pdf\endcsname{11}%
\expandafter\def\csname KMP/22/standard_fourier.pdf\endcsname{11}
\expandafter\def\csname KMF/22/standard_matrix.pdf\endcsname{12}%
\expandafter\def\csname KMP/22/standard_matrix.pdf\endcsname{12}
\expandafter\def\csname KMF/22/standard_periods.pdf\endcsname{13}%
\expandafter\def\csname KMP/22/standard_periods.pdf\endcsname{13}
\expandafter\def\csname KMF/22/subgroup_average.pdf\endcsname{14}%
\expandafter\def\csname KMP/22/subgroup_average.pdf\endcsname{14}
\expandafter\def\csname KMF/22/weighted_motion.pdf\endcsname{22}%
\expandafter\def\csname KMP/22/weighted_motion.pdf\endcsname{22}
\let\KMOriginalGraphics\includegraphics
\DeclareDocumentCommand{\KMchaptergraphic}{O{}m}{%
  \ifcsname KMF/22/#2\endcsname
    \typeout{KMF:22:\csname KMF/22/#2\endcsname}%
    \csname KMpacked/fig22-\csname KMF/22/#2\endcsname\endcsname{#1}%
  \else
    \PackageError{Volume}{Unknown graphic #2 in work 22}{Check the figure map.}%
  \fi
}

\KMflexfloats
\hypertarget{work22}{}\label{work22}\pdfbookmark[1]{22. Euler Congruences — Completion, factorial strengthening, and sharp dyadic geometry}{workmark22}

\hypersetup{pageanchor=true}

\makeatletter
\def\KMlocalheading#1#2{%
  \let\KMstoredformat\@seccntformat
  \def\@seccntformat##1{}%
  \let\KMstoredwrite\@tocwrite
  \def\@tocwrite{\let\@secnumber\@empty\KMstoredwrite}%
  #1{#2}%
  \let\@secnumber\@empty
  \let\@tocwrite\KMstoredwrite
  \let\@seccntformat\KMstoredformat}
\makeatother
\maketitle
\pdfbookmark[2]{A first calculation}{w22:firstexample}
%
\Opening{What changes when we move one row?}
Take the coefficients whose degrees are multiples of four. At address zero the first three terms of the generating series and its reciprocal satisfy
\[
 \left(1+\frac{t^4}{4!}+\frac{t^8}{8!}+\cdots\right)
 \left(1+C(1)\frac{t^4}{4!}+C(2)\frac{t^8}{8!}+\cdots\right)=1,
 \qquad C(n)=C_{4,0}(n).
\]
The coefficient of \(t^4\) gives \(C(1)=-1\). Multiply the coefficient of \(t^8\) by \(8!\) and the middle product contributes \(\binom84 C(1)=-70\). Hence \(1-70+C(2)=0\), so \(C(2)=69\).

\begin{center}
\begin{tikzpicture}[x=2.9cm,y=1cm,lab/.style={font=\sffamily\small,anchor=east,text=muted}]
\node[lab] at (-.38,0) {Row};
\node[lab] at (-.38,-.85) {Coefficient};
\node[lab] at (-.38,-1.83) {First difference};
\node[lab] at (-.38,-2.81) {Second difference};
\foreach \i/\v in {0/1,1/-1,2/69}{
 \node[text=muted] at (\i,0) {\(\i\)};
 \node[fill=light,minimum width=1.4cm,minimum height=6mm] (a\i) at (\i,-.85) {\(\v\)};}
\node (b0) at (.5,-1.83) {\(-2\)};
\node (b1) at (1.5,-1.83) {\(70\)};
\node[fill=accent,text=white,minimum width=1.4cm,minimum height=6mm] (c) at (1,-2.81) {\(72\)};
\foreach \u/\v in {a0/b0,a1/b0,a1/b1,a2/b1,b0/c,b1/c}{\draw[accent!65,line width=.65pt] (\u)--(\v);}
\end{tikzpicture}
\end{center}

Both first differences are divisible by two exactly once. Their difference is \(72=2^3\cdot9\). Where does the third factor of two come from?

\begin{keyidea}[title={The factorial contribution}]
For a repeated step of size one at address zero, Theorem~\ref{w22:thm:zero-one-exact-mixed} gives \(k+v_2(k!)\) factors of two at order \(k\). At \(k=2\), the term \(k\) contributes two to the valuation and \(v_2(2!)\) contributes one. The count holds at every starting row.
\end{keyidea}
\subsection*{A check with a larger step}
Keep the same three rows but take a single step of size two. The difference is \(69-1=68=4\cdot17\). This time the order is one. The second power of two comes from the step itself, since \(v_2(2)=1\). This separates the effect of changing the step from the effect of taking another difference.
\ReadingPath{Start with the recurrence in \eqref{w22:eq:arith-triangular}. Theorem~\ref{w22:thm:four-factorial-bound} gives lower bounds for all four addresses. Return to Theorem~\ref{w22:thm:zero-one-exact-mixed} to see why unequal steps can change the equality case.}

\relax
\begin{abstract}
We prove Nishibuchi's generalized Euler congruence conjecture in its full stated parameter range and develop sharper arithmetic consequences. For every prime-power packet width, a charged Hurwitz differential operator transfers integral difference estimates through the reciprocal generating series. In the dyadic case this gives mixed finite-difference bounds at every row, without a starting threshold. For the four addresses of width four, a divided-power argument adds the factorial gain $v_2(k!)$, determines every repeated-step valuation in addresses zero and one, and gives a stronger address-two estimate with exact values at all power-of-two orders. The corresponding first differences yield least periods and bijective isometric continuations onto explicit dyadic residue classes. We also determine exact Taylor radii for three addresses. We include the earlier results on arithmetic, lifting, deformation, and analytic regularity, together with the dated appendices. A separate appendix states the precise remaining simplicity problem for ordinary Euler tails. We give written proofs of the factorial, mixed-step, all-rank, and radius results, with documented audits and exact computational checks.
\end{abstract}
%
\section*{The generalized Euler congruence}
\phantomsection
We first state the result for the full range of parameters in Nishibuchi's conjecture on generalized Euler numbers~\cite[Conjecture~3.9]{w22:Nishibuchi}. If $p$ is prime, $m$ is positive with $m\mid p-1$ or $m=2$, $0\le j<mp$, and $q=\operatorname{lcm}(2,p-1)$, then the original Euler coefficients are $p$-adically integral and
\[
 E_{mpn+qp^r}^{(mp,j)}\equiv E_{mpn}^{(mp,j)}\pmod{p^r}
 \qquad (r\ge1,\ n\ge r).
\]
We state the generating function and the conversion between ordinary degree and packet row before using this formula. The normalized coefficient is $C_{N,j}(n)$ and the original coefficient is $E_{Nn}^{(N,j)}=j!C_{N,j}(n)$. The constant coefficient of the original series is $j!$.

The strongest common-step conclusion in width four is particularly compact. For $n\ge0$ and $k,H\ge1$,
\begin{equation*}
 \sum_{i=0}^k(-1)^{k-i}\binom ki E_{4(n+iH)}^{(4,j)}
 \equiv0\pmod{2^{\,v_2(k!)+kv_2(H)+A_j(k)}},
\end{equation*}
where
\[
 A_0(k)=A_1(k)=k,\qquad
 A_2(k)=\max\{k+4,\,2k+\lfloor k/2\rfloor+1\},\qquad
 A_3(k)=k+2.
\]
There is no starting-row threshold. The exponent is exact in addresses zero and one for every order and positive step. It is exact in address two at every power-of-two order. The proof chapters also give mixed-step forms, the cancellation criterion in addresses zero and one, and exact first-displacement laws.

We prove Nishibuchi's Conjecture~3.9 in its stated range, with $n\ge r$. We give written proofs of the prime-power inverse transfer, mixed steps (including signed steps for odd primes), factorial gains, and the stated sharpness results. We determine the Taylor radii at addresses $0,1,2$ and treat the indicated higher-rank cases. For ordinary Euler tails, simplicity in general still depends on the discriminant problem described below.

The dated appendices preserve the development of the argument. For the scope of the original proofs, see the \hyperlink{kmformal}{guide to the formal proofs}.

The recorded proof reviews were internal. We give their scope alongside the corresponding calculations.
\par\Needspace{5\baselineskip}

\par\Needspace{5\baselineskip}
{\small\setlength{\parskip}{0pt plus .4pt}\ReadingContents}
\par

%
\section{Scope and conventions}
\label{w22:sec:scope}
The central objects are sequences and polynomial equations equipped with
arithmetic coordinates. Residue projectors select addresses in a sequence,
finite differences measure compatibility between nearby addresses, and
valuation bounds control the passage from finite precision to a $p$-adic
limit. These constructions provide a common language for the Euler packet
results and the later lifting results. Each theorem nevertheless retains its
own coefficient ring, topology and nonsingularity hypotheses.

In this chapter we combine the original arithmetic framework with its
extensions. The stated external Nishibuchi conjecture is proved in its full
specified parameter range. The dyadic refinements and polynomial deformation theorems give stronger
conclusions under the hypotheses stated with each result. The native conjectures retain their original
identifiers, 13.2 and 13.3, when discussed as research questions, although
we number the sections of this chapter independently.

Throughout, $\N=\{0,1,2,\ldots\}$. When $p$ is prime, $\Zp$ denotes the
$p$-adic integers and $\Qp$ their fraction field. We normalize $v_p(p)=1$.
For a rational or $p$-adic quantity, a displayed lower valuation bound is
understood with the mathematical convention $v_p(0)=+\infty$.
The corresponding formal predicates are zero-safe: the quantity is zero or
its valuation meets the stated bound. An exact finite valuation assertion
requires a nonzero quantity, and this is stated where used. Congruence in
$\Zp$ means ideal divisibility. Thus
\[
 x\equiv y\pmod{p^r}\quad\Longleftrightarrow\quad
 x-y\in p^r\Zp.
\]
For vectors, ideal membership and congruence are coordinatewise.

Write $\Delta_u f(n)=f(n+u)-f(n)$ and use $\Delta_u^k$ for its $k$-fold
iterate. Euler coefficients indexed by ordinary degree and by packet row are
distinguished explicitly. A packet displacement by $u$ rows is a degree
displacement by $Nu$ in a packet of width $N$.

We give the statements and proofs here. For the earlier formulations see~\cite{w22:PaperIXArchive}. We make no claim of historical priority. The analytic inverse-function results

used in Section~\ref{w22:sec:regularity} come from Mathlib~\cite{w22:Mathlib}.
%
\section{Arithmetic packets and coefficient transport}
\label{w22:sec:foundations}

We work with sequences, formal power series, and finite recurrence states.
Residue selectors isolate coefficients in a chosen congruence class, while
triangular transport expresses the same object in new coordinates. A valuation
filtration determines how many coordinates are needed at a given precision.
Together, these operations provide a common framework for the Euler
congruences and the finite lifting constructions developed later.

The original arithmetic seed notation
\[
\mathcal S=(A,a_0,\mathcal O,\mathcal R,\{P_{N,j}\},w,\tau_p)
\]
records a coefficient ring or module, a seed, allowed operators, relations,
residue selectors, a depth weight, and a topology. This notation describes the
ingredients of the construction; a category of seed presentations and a
notion of equivalence still require separate definitions. We therefore state
each theorem for a concrete object. Section~\ref{w22:sec:open} discusses the
additional structure needed for the original native conjectures.

\subsection{Residue selectors and exact reconstruction}

Let $R$ be a commutative ring, $a:\N\to R$, $N\geq1$, and $0\leq j<N$.
Define
\[
(P_{N,j}a)(n)=
\begin{cases}
a(n),&n\equiv j\pmod N,\\
0,&\text{otherwise}.
\end{cases}
\]
This definition keeps the original index set. The compressed subsequence
$a(Nq+j)$, used below for recurrence packets, is a different representation of
the selected coefficients.

\begin{theorem}[Residue reconstruction]
\label{w22:thm:residue-reconstruction}
The selectors satisfy
\[
P_{N,j}^2=P_{N,j},\qquad P_{N,i}P_{N,j}=0\quad(i\ne j),
\qquad \sum_{j=0}^{N-1}P_{N,j}=I.
\]
If $N\mid M$ and $M>0$, then
\[
P_{N,j}a=\sum_{\substack{0\leq r<M\\r\equiv j\pmod N}}P_{M,r}a.
\]
The same identities hold coefficientwise for formal power series.
\end{theorem}

\begin{proof}
At each index $n$, exactly one standard residue label equals $n\bmod N$.
Consequently a repeated selector changes nothing, two different selectors have
zero composite, and the sum retains $a(n)$ exactly once. If $N\mid M$, reducing
$n\bmod M$ modulo $N$ gives $n\bmod N$. This proves the refinement identity
at every coefficient. Equality of all coefficients proves the formal-series
versions.
\end{proof}

The algebraic statements need no convergence hypothesis.

\subsection{Formal exponential coordinates and Hurwitz multiplication}

Over a characteristic-zero field $K$, put
\[
\mathcal E(a)=\sum_{n\geq0}\frac{a_n}{n!}t^n,
\qquad \mathcal D(A)_n=n![t^n]A.
\]
These inverse maps between sequences and $K[[t]]$ provide \emph{formal}
exponential coordinates. No analytic convergence is needed for the coefficient
identities below.

\begin{theorem}[Constructed unit-triangular coordinates]
\label{w22:thm:egf-coordinates}
Let $h:\N\to K$ satisfy $h_0=1$, write $H=\mathcal E(h)$ and
$H^{-1}=\mathcal E(k)$, and define
\[
U_Ha=\mathcal D(H\mathcal E(a)).
\]
Then $U_H$ is an equivalence, with inverse
$U_H^{-1}a=\mathcal D(H^{-1}\mathcal E(a))$. Its coefficient formulas are
\[
(U_Ha)_n=\sum_{r=0}^{n}\binom nr h_r a_{n-r},\qquad
(U_H^{-1}a)_n=\sum_{r=0}^{n}\binom nr k_r a_{n-r}.
\]
The resulting triangular matrix has diagonal entries $1$. The transported
selectors
\[
\widehat P_{N,j}=U_HP_{N,j}U_H^{-1}
\]
are idempotent and pairwise orthogonal, and their sum is the identity.
\end{theorem}

\begin{proof}
The factorials are nonzero in $K$, so encoding and decoding cancel
coefficientwise. The constant coefficient of $H$ is $1$; hence its formal
power-series inverse exists. Multiplication by $H$ and $H^{-1}$ gives the two
inverse laws. The ordinary product coefficient formula, multiplied by $n!$,
gives the displayed binomial sums. In row $n$, the coefficient of $a_n$ is
$h_0=1$ and coefficients of $a_q$ with $q>n$ vanish. Conjugating the identities
of Theorem~\ref{w22:thm:residue-reconstruction} by the constructed equivalence proves
the transported projector identities.
\end{proof}

In characteristic $p$, factorial division is unavailable in general, but the
coefficient operation remains meaningful over every commutative ring:
\[
(f\star g)_n=\sum_{r=0}^{n}\binom nr f_r g_{n-r},\qquad
(D^d f)_n=f_{n+d},\qquad \mathbf1_n=\begin{cases}1,&n=0,\\0,&n>0.\end{cases}
\]
Here $\star$ is Hurwitz multiplication. The symbol $D^d$ denotes a coefficient
shift, which agrees with formal differentiation after characteristic-zero
encoding.

\begin{theorem}[Hurwitz product rules]
\label{w22:thm:hurwitz-product}
For $d\geq0$,
\[
D^d(f\star g)=\sum_{r=0}^{d}\binom dr(D^r f)\star(D^{d-r}g).
\]
If $R$ has prime characteristic $p$, then
\[
D^p(f\star g)=f\star D^p g+D^p f\star g.
\]
Over a field, if $g_0=1$, a sequence $b$ is constructed recursively with
$b\star g=\mathbf1$. If also $D^p g=Dg$ in characteristic $p$, then
$D^p b=Db$.
\end{theorem}

\begin{proof}
Pascal's identity proves the first product rule, and induction proves the
higher rule. The intermediate binomial coefficients $\binom pr$ vanish in
characteristic $p$. For the inverse, solve row $n$ using the coefficient of
$b_n$, which is $g_0=1$:
\[
b_n=\mathbf1_n-\sum_{r<n}\binom nr b_r g_{n-r}.
\]
Subtract the first and $p$th product rules for $b\star g=\mathbf1$.
The assumed identity for $g$ leaves
$(D^p b-Db)\star g=0$. A second triangular induction shows that convolution
with a sequence having constant coefficient $1$ has trivial kernel.
\end{proof}

Working directly with coefficient sequences avoids the undefined expression
$1/n!$ in $\F_p$ when $p\mid n!$.

\subsection{Triangular inversion and a finite precision filtration}

\begin{theorem}[Forward substitution and denominator clearing]
\label{w22:thm:triangular-foundation}
Let $T_{nq}$ be coefficients over a field with $T_{nn}\ne0$ for every $n$.
For any sequence $b$, define
\[
a_n=\frac{b_n-\sum_{q<n}T_{nq}a_q}{T_{nn}}.
\]
This constructs the unique solution of
$\sum_{q=0}^{n}T_{nq}a_q=b_n$ for all $n$. If $T_{nq}$ and $b_n$ are integers
and the solution is taken over $\Q$, then
\[
\left(\prod_{r=0}^{n}T_{rr}\right)a_n\in\Z.
\]
\end{theorem}

\begin{proof}
The recursion uses only smaller indices, and substitution verifies each row.
If a second solution agrees through row $n-1$, subtracting row $n$ and
cancelling $T_{nn}$ proves equality at $n$. For integrality, use induction and
promote every earlier clearing product to $\prod_{r<n}T_{rr}$. Multiplication
by the additional factor $T_{nn}$ cancels the only new division.
\end{proof}

The clearing product bounds the
denominator; the unscaled solution can still be nonintegral.

To isolate the filtration argument, let $p$ be any element of a commutative
ring and let $w:\N\to\N\cup\{\infty\}$. Set $p^{[r]}=p^r$ for finite $r$
and $p^{[\infty]}=0$. The latter notation means the coefficient vanishes.

\begin{theorem}[Filtered finite reconstruction]
\label{w22:thm:filtered-foundation}
For every $n,L\in\N$ and sequences $c,S$ in that ring,
\[
\begin{split}
&\sum_{r=0}^{n}\binom nr c_rp^{[w(r)]}S_{n-r}\\
&\hspace{8mm}\equiv
\sum_{\substack{0\leq r\leq n\\w(r)<L}}
\binom nr c_rp^{[w(r)]}S_{n-r}\pmod{p^L}.
\end{split}
\]
Here congruence means divisibility of the difference by $p^L$ in the
coefficient ring. In $\Zp$, it means membership in $p^L\Zp$.
\end{theorem}

\begin{proof}
The difference of the two sums consists exactly of terms with $w(r)\geq L$.
Every such term is divisible by $p^L$, including the zero terms with infinite
weight. Their finite sum has the same divisibility.
\end{proof}

For weights $2r$, retaining $r\leq M$ gives the bound $p^{2M+2}$ by the even-weight estimate. A sharper kernel weight can improve this
bound, as in the classical dyadic reconstruction later in this chapter. Each
coefficient row is finite, so no hypothesis $w(r)\to\infty$ is needed here.

\subsection{Finite Mahler coordinates and weighted differences}

For $f:\N\to R$, define the step-$h$ forward difference and its iterates by
\[
\Delta_h f(n)=f(n+h)-f(n),\qquad \Delta_h^0 f=f,
\]
and put $c_r(f)=\Delta_1^r f(0)$. Thus the coefficients are determined by the
differences of $f$.

\begin{theorem}[Finite Newton--Mahler identities]
\label{w22:thm:mahler-foundation}
For every $n,s,h\in\N$,
\[
\begin{aligned}
f(n)&=\sum_{r=0}^{n}c_r(f)\binom nr,\\
c_r(\Delta_1^s f)&=c_{s+r}(f),\\
\Delta_1^s f(n)&=\sum_{j=0}^{n}c_{s+j}(f)\binom nj,\\
\Delta_h^s f(n)&=\sum_{j=0}^{s}(-1)^{s-j}\binom sj f(n+jh).
\end{aligned}
\]
The finite interpolant
$I_Nf(n)=\sum_{r=0}^{N}c_r(f)\binom nr$ agrees with $f$ for $n\leq N$.
It has the same order-$s$ unit-step difference at $n$ whenever $n+s\leq N$.
For arbitrary coefficients $c_0,\ldots,c_N$, the corresponding binomial
interpolant has exactly those coefficients and zero coefficients above $N$.
\end{theorem}

\begin{proof}
Write $E_h f(n)=f(n+h)$ for the shift operator. The unit shift is
$I+\Delta_1$. Expanding its $n$th power and evaluating
at zero gives reconstruction. Composing difference operators gives the
coefficient shift and applying reconstruction to $\Delta_1^s f$ gives the
third identity. The binomial expansion of $(E_h-I)^s$ gives the explicit
stencil. Binomial coefficients vanish when their lower index exceeds $n$,
which proves the interpolation claim. Equality of every point of the stencil
proves equality of differences. Repeated finite differences of $\binom nr$
at zero give the exact coefficient extraction.
\end{proof}

Finite samples determine the stencils contained in the sample interval;
a universal tail estimate requires additional information.

For $x\in\Zp$, extend the valuation to zero by setting
\[
\operatorname{ord}_p(x)=
\begin{cases}v_p(x),&x\ne0,\\\infty,&x=0.\end{cases}
\]
Thus $L\leq\operatorname{ord}_p(x)$ is equivalent to $x\in p^L\Zp$.

\begin{theorem}[Weighted difference bound]
\label{w22:thm:weighted-mahler-foundation}
Let $f:\N\to\Zp$ and let $w:\N\to\N\cup\{\infty\}$ satisfy
$w(s+j)\leq\operatorname{ord}_p(c_{s+j}(f))$ for $0\leq j\leq n$.
Then
\[
\operatorname{ord}_p(\Delta_1^s f(n))\geq
\min_{0\leq j\leq n}
\left\{w(s+j)+v_p\binom nj\right\}.
\]
\end{theorem}

\begin{proof}
Apply the nonarchimedean inequality to the finite coefficient formula in
Theorem~\ref{w22:thm:mahler-foundation}. For $0\leq j\leq n$, the integer
$\binom nj$ is positive. The order of its product with $c_{s+j}(f)$ is the
sum of the two orders, including the case where that coefficient is zero.
\end{proof}

An expansion on all of $\Zp$ requires a convergence theorem in addition to
these finite algebraic identities and bounds.

\subsection{Unit modes and the dyadic distinction}

\begin{theorem}[Differences of unit modes]
\label{w22:thm:unit-modes-foundation}
Over every commutative ring,
\[
\Delta_h^s(u^n)=u^n(u^h-1)^s.
\]
For any prime $p$, units $u_i\in\Zp^\times$, coefficients $a_i\in\Zp$, and
a finite index set $I$, the sequence $f(n)=\sum_{i\in I}a_i u_i^n$ satisfies
\[
\Delta_{p-1}^s f(n)\in p^s\Zp
\qquad(n,s\in\N).
\]
\end{theorem}

\begin{proof}
Induction gives the geometric identity. Reduction of a unit to $\F_p^\times$
gives $u_i^{p-1}=1$ modulo $p$. Taking $s$ powers supplies $p^s$ in each
summand. The difference operator is linear over finite sums.
\end{proof}

The result includes $p=2$, where the displayed step is $1$. Its scope here
is finite sums of modes.

\begin{theorem}[Finite unit coordinates]
\label{w22:thm:finite-unit-foundation}
Let $p$ be prime, $L\geq0$, and
$a\in(\Z/p^{L+1}\Z)^\times$. Define
\[
\omega_L(a)=a^{p^L},\qquad \langle a\rangle_L=a\omega_L(a)^{-1}.
\]
Then
\[
a=\omega_L(a)\langle a\rangle_L,\qquad
\omega_L(a)^{p-1}=1,\qquad \langle a\rangle_L\equiv1\pmod p.
\]
The two factors are uniquely determined by these properties and are compatible
with reduction to lower precision.
For $a\in(\Z/2^{L+2}\Z)^\times$, there is instead a unique decomposition
\[
a=\epsilon(a)\langle a\rangle_4,
\qquad \epsilon(a)\in\{1,-1\},\qquad
\langle a\rangle_4\equiv1\pmod4.
\]
\end{theorem}

\begin{proof}
The unit-group exponent $p^L(p-1)$ gives the root identity for $\omega_L$.
Its residue is that of $a$, so the remaining factor has residue $1$.
If two $(p-1)$st roots have equal residue, raising them to $p^L$ makes them
equal modulo $p^{L+1}$, while each root is fixed by this exponent. This proves
uniqueness and then compatibility under reduction. In the dyadic construction,
an odd residue is exactly $1$ or $-1$ modulo $4$. Choose that sign and multiply
$a$ by it to obtain the principal factor. The two signs remain distinct
modulo $4$, which proves uniqueness.
\end{proof}

The finite $p=2$ version of the first construction has trivial root-of-unity
factor. The separate modulo-$4$ construction retains the sign that reduction
modulo $2$ cannot detect.

\subsection{Recurrence packets and finite arithmetic synchronization}

\begin{theorem}[Companion jumps and packet recurrences]
\label{w22:thm:companion-foundation}
Let $C$ be a $d\times d$ matrix over a commutative ring and
$x_n=C^n x_0$. For $N,j,k\in\N$, put $b_k=x_{Nk+j}$. Then
\[
b_k=C^j(C^N)^kx_0,\qquad b_{k+1}=C^Nb_k.
\]
If $\chi_{C^N}(X)=X^d+\sum_{r<d}q_rX^r$, then
\[
b_{k+d}=-\sum_{r=0}^{d-1}q_r b_{k+r}.
\]
Every coordinate and every linear scalar observable satisfies the same
recurrence. No invertibility or diagonalization hypothesis is required.
\end{theorem}

\begin{proof}
The jump identity follows from the power law for one matrix. Apply the
Cayley--Hamilton identity $\chi_{C^N}(C^N)=0$ to the state $b_k$.
The leading coefficient is $1$, so the final state can be isolated. A linear
observable preserves the resulting finite sum.
\end{proof}

The source-sequence versions derive the packet recurrence from the relation
$x_{n+1}=Cx_n$.
For the Fibonacci matrix $C=\left(\begin{smallmatrix}1&1\\1&0\end{smallmatrix}\right)$,
its jump trace is the Lucas number $L_N$ and its determinant is $(-1)^N$.
Thus
\[
F_{N(k+2)+j}=L_NF_{N(k+1)+j}-(-1)^NF_{Nk+j}.
\]
We obtain this specialization from the Fibonacci state.

\begin{theorem}[Dyadic--odd packet factorization]
\label{w22:thm:crt-foundation}
Let $a\geq0$ and let $M$ be a positive odd integer. The Chinese remainder map
is a ring isomorphism
\[
\Z/(2^aM)\Z\simeq\Z/2^a\Z\times\Z/M\Z.
\]
For $0\leq r<2^aM$ and any coefficient sequence $f$,
\[
P_{2^aM,r}f
=P_{2^a,r\bmod 2^a}\,P_{M,r\bmod M}f.
\]
The same identity holds for formal-series coefficient selectors.
\end{theorem}

\begin{proof}
The two moduli are coprime. An index has the prescribed combined residue
exactly when it has both component residues. Applying this equivalence to
the indicator defining each selector proves the formula.
\end{proof}

This theorem synchronizes finite arithmetic addresses. The passage from a
family of $p$-adic objects to a global integer object is a separate question,
discussed in Section~\ref{w22:subsec:native133}.

\subsection{Polyphase notation retained from the recovered manuscript}
\label{w22:subsec:polyphase-exposition}

The recovered Annals text develops a broader polyphase vocabulary. We explain
it through elementary identities with explicit algebraic derivations.

For a sequence $a$ and $M\geq1$, let $a_r^{[M]}(q)=a_{Mq+r}$ for $0\leq r<M$.
If $A(z)=\sum_n a_nz^n$ and $A_r(w)=\sum_q a_{Mq+r}w^q$ are ordinary generating
functions, then unique quotient and remainder give
\[
A(z)=\sum_{r=0}^{M-1}z^rA_r(z^M),\qquad
\bigl(a_r^{[M]}\bigr)_s^{[N]}=a_{r+Ms}^{[MN]}.
\]
For ordinary Cauchy multiplication, the phase-$r$ product has a term without a
carry and a term with one carry:
\[
C_r(w)=\sum_{u+v=r}A_u(w)B_v(w)
+w\sum_{u+v=r+M}A_u(w)B_v(w),\qquad 0\leq u,v<M.
\]
Adding the two phase addresses gives the formula. It describes ordinary
Cauchy multiplication; Hurwitz convolution has its own binomial weights.

For $M\geq1$ and $s,r,k\in\N$, define the affine Mahler kernel by
\[
\Theta_{M,s}(r,k)=[z^r](1+z)^s\bigl((1+z)^M-1\bigr)^k
=\sum_{j=0}^{k}(-1)^{k-j}\binom kj\binom{Mj+s}{r}.
\]
It vanishes unless $k\leq r\leq Mk+s$. For a finite binomial expansion
$f(n)=\sum_{r=0}^{D}c_r\binom nr$, the $k$th Newton coefficient of
$g(q)=f(Mq+s)$ is therefore
\[
c_k(g)=\sum_{r=k}^{\min(D,Mk+s)}c_r\Theta_{M,s}(r,k).
\]
Indeed, insert the finite stencil for $\Delta_1^k g(0)$ and interchange its
two finite sums. Coefficient extraction of the binomial expansion of
$((1+z)^M-1)^k$ gives the kernel. In the binary zero-address case,
\[
\Theta_{2,0}(k+j,k)=2^{k-j}\binom kj\qquad(0\leq j\leq k),
\]
since $(2z+z^2)^k=z^k(2+z)^k$.
Exact valuations for the general kernel remain to be determined. The
recovered infinite analytic extensions and stronger historical identities
lie beyond these finite derivations; their status is discussed in
Section~\ref{w22:subsec:historical-scope}.
%
\section{Congruential Euler packets and their arithmetic}
\label{w22:sec:arithmetic}

Two related constructions run through this section.  The congruential
Euler family is indexed by a modulus $N$ and an address $j$.  Its
exceptional dyadic member has $N=4$ and four addresses.  The classical
signed Euler numbers arise from $N=2$, $j=0$.  Keeping these indices
visible distinguishes the four-packet period theorems from the classical
edge truncations.

\subsection{Original coefficients, normalized packets, and precision}

\begin{definition}[Congruential Euler coefficients]\label{w22:def:arith-euler}
For $N\ge1$ and $0\le j<N$, define rational coefficients by the formal identity
\begin{equation}\label{w22:eq:arith-euler-egf}
 \sum_{d\ge0}E_d^{(N,j)}\frac{t^d}{d!}
 =\left(\sum_{n\ge0}\frac{t^{Nn}}{(Nn+j)!}\right)^{-1}.
\end{equation}
The reciprocal exists because its denominator has constant coefficient
$1/j!\ne0$.  Set
\[
 U_{N,j}(n)=E_{Nn}^{(N,j)},\qquad C_{N,j}(n)=\frac{U_{N,j}(n)}{j!}.
\]
Thus $C_{N,j}(0)=1$ and $U_{N,j}(0)=j!$.  All coefficients outside the
multiples of $N$ vanish.
\end{definition}

For \(j=0\) we recover the generalized Euler numbers of
\cite[\S1, p.~687]{w22:Gessel1983}. Our \(E_d^{(N,0)}\) and
\(U_{N,0}(n)\) are Gessel's \(E_d^{(N)}\) and \(e_n^{(N)}\), respectively.
In the cubic case \(C_{3,0}(n)\) is the number \(W_{3n}\) of
\cite[pp.~648--649]{w22:Lehmer1935}. See also the generating function
in \cite[\S1]{w22:KomatsuLiu2025}.

The normalized source and its inverse are
\begin{equation}\label{w22:eq:arith-kernel}
 K_{N,j}(t)=j!\sum_{n\ge0}\frac{t^{Nn}}{(Nn+j)!},\qquad
 \mathcal P_{N,j}(t)=\sum_{n\ge0}C_{N,j}(n)\frac{t^{Nn}}{(Nn)!}.
\end{equation}
Their product is one.  Clearing factorials in its coefficient of $t^{Nn}$
gives the triangular system
\begin{equation}\label{w22:eq:arith-triangular}
 \sum_{q=0}^{n}\binom{Nn+j}{Nq}C_{N,j}(q)=\delta_{n0}.
\end{equation}
For \(j=0\) and \(N\ge2\) this gives the recurrence of Leeming and
MacLeod~\cite[Theorem~2.1, Eq.~(2.1)]{w22:LeemingMacLeod1981}.
In particular, for $n>0$,
\[
 C_{N,j}(n)=-\binom{Nn+j}{Nn}^{-1}
       \sum_{q=0}^{n-1}\binom{Nn+j}{Nq}C_{N,j}(q).
\]
The diagonal binomial coefficient is positive, so this recurrence determines
the sequence uniquely. We start from this recurrence
and derive the reciprocal identity from it.  The resulting sequence is
then identified with the degree-indexed coefficients of
\eqref{w22:eq:arith-euler-egf}, so both descriptions refer to the same family.

\begin{proposition}[A denominator bound for every address]
\label{w22:prop:arith-denominator}
For $N\ge1$, $0\le j<N$, and $n\in\N$, set
\[
 D_{N,j}(n)=\prod_{r=1}^{n}\binom{Nr+j}{Nr},\qquad D_{N,j}(0)=1.
\]
Then $D_{N,j}(n)C_{N,j}(n)\in\Z$.
\end{proposition}

\begin{proof}
Proceed by induction in the recurrence \eqref{w22:eq:arith-triangular}.
For every $q<n$, the product $D_{N,j}(q)$ divides $D_{N,j}(n-1)$.
Multiplying the recurrence by $D_{N,j}(n-1)$ therefore makes every
previous term integral.  The diagonal factor completes the product
$D_{N,j}(n)$, proving the claim.  At $n=0$, both factors are one.
This gives a uniform denominator bound without requiring integrality of
the normalized coefficients themselves.

\end{proof}

\begin{example}[The Bernoulli boundary address]\label{w22:ex:arith-bernoulli}
At $N=2$, the address $j=1$ gives a second classical family.  Define the
Bernoulli numbers by
\[
 B(z)=\frac{z}{e^z-1}=\sum_{r\ge0}B_r\frac{z^r}{r!},
 \qquad B_0=1,\quad B_1=-\frac12.
\]
All quotients here are regular formal series.  The identity
\[
 2B(z)-B(2z)=\frac{z}{\sinh z}
            =\sum_{n\ge0}C_{2,1}(n)\frac{z^{2n}}{(2n)!}
\]
follows by putting the two fractions on a common denominator and using
\eqref{w22:eq:arith-euler-egf}.  Comparing even coefficients yields
\[
 C_{2,1}(n)=(2-2^{2n})B_{2n}\qquad(n\in\N).
\]
This classical derivation restores the boundary example from the original
manuscript.
\end{example}

\begin{definition}[Differences and valuation conventions]\label{w22:def:arith-precision}
For a sequence $f$ and $h,k,n\in\N$, put
\[
 \Delta_h f(n)=f(n+h)-f(n),\qquad
 \Delta_h^0 f(n)=f(n),\qquad
 \Delta_h^{k+1}f(n)=\Delta_h^k f(n+h)-\Delta_h^k f(n).
\]
We use the extended valuation $v_p(0)=+\infty$ in mathematical statements.
Thus $v_p(x)\ge L$, including negative integers $L$, means
$x=0$ or the ordinary valuation of the nonzero rational $x$ is at least $L$.
For integral coefficients and $L\ge0$, it is equivalent to
$x\in p^L\Z_p$.  In expressions involving a step multiplier we write
$\nu_p(u)=v_p(u)$ for $u>0$ and set $\nu_p(0)=0$.  This finite convention
makes the displayed exponents meaningful at step zero, where all
positive-order differences vanish.
\end{definition}

For $p$-adic congruences, we interpret divisibility in $\Z_p$.

Statements over other
coefficient rings specify the ring explicitly.  Field divisibility in
$\Q_p$ alone does not encode precision.

\subsection{The standard address window and its common reduction}

The addresses below the prime have unit diagonal coefficients.  In this
window the normalized packets are integral, and their reductions agree
at every row.

\begin{proposition}[Lucas reduction and address independence]
\label{w22:prop:arith-lucas-window}
Let $p$ be prime, $m>0$, and $N=mp$.  For $0\le j<p$ and $n,q\in\N$,
\[
 \binom{mpn+j}{mpq}\equiv\binom{mn}{mq}\pmod p.
\]
Every $C_{mp,j}(n)$ belongs to $\Z_p$.  Its reduction is the unique
sequence $\overline C_m:\N\to\F_p$ satisfying
\[
 \sum_{q=0}^{n}\binom{mn}{mq}\overline C_m(q)=\delta_{n0}
 \quad\text{in }\F_p.
\]
Consequently, for any two addresses $0\le j,k<p$,
\[
 C_{mp,j}(n)\equiv C_{mp,k}(n)\pmod p\qquad(n\in\N).
\]
\end{proposition}

\begin{proof}
Lucas reduction separates the lowest base-$p$ digits, which are $j$ and
zero in the upper and lower arguments.  Their binomial contribution is
one, leaving the displayed reduced row.  On the diagonal the reduced
coefficient is one.  The recurrence \eqref{w22:eq:arith-triangular} therefore
constructs an integral packet by successive division by units in $\Z_p$.
After reduction, every address satisfies the same triangular system over
$\F_p$.  Its diagonal entries are one, so its solution is unique.  This
proves both the common reduction and the congruence between addresses.

\end{proof}

\subsection{The full Nishibuchi statement and its starting bound}

\begin{theorem}[Nishibuchi congruence]\label{w22:thm:arith-nishibuchi}
Let $p$ be prime, let $m>0$, and suppose that $m\mid p-1$ or $m=2$.
Put $N=mp$ and $q=\operatorname{lcm}(2,p-1)$.  For every $0\le j<N$,
all $U_{N,j}(n)$ belong to $\Z_p$.  For $r\ge1$ and $n\ge r$,
\begin{equation}\label{w22:eq:arith-nishibuchi}
 E_{Nn+qp^r}^{(N,j)}\equiv E_{Nn}^{(N,j)}\pmod{p^r}.
\end{equation}
Thus the positive sufficient starting index $n_0=r$ works uniformly.
If $m\mid p-1$, the stronger sufficient condition $r\le mn$ is valid.
\end{theorem}

This theorem covers the full parameter range and displacement in
\cite[Conjecture~3.9]{w22:Nishibuchi}.

The starting index is sufficient uniformly, although it need not be the
earliest one for a given tuple of parameters.

We first prove the difference estimates on the divisor branch, then derive
the period from a finite Newton expansion.

\begin{theorem}[All-address differences on the divisor branch]
\label{w22:thm:arith-divisor-base}
Let $p$ be prime, $m>0$, $m\mid p-1$, $N=mp$, and $0\le j<N$.
Write $h=(p-1)/m$.  For every $u,k,n\in\N$,
\begin{align}
 U_{N,j}(n)&\in\Z_p,\label{w22:eq:arith-divisor-integral}\\
 \Delta_{uh}^{k}U_{N,j}(n)&\in p^{\min(k,mn)}\Z_p,\label{w22:eq:arith-divisor-bound}\\
 v_p\bigl(\Delta_{uh}^{k}C_{N,j}(n)\bigr)
   &\ge\min(k,mn)-v_p(j!).\label{w22:eq:arith-divisor-normalized}
\end{align}
The factorial correction is part of the normalized statement, including
addresses $j\ge p$.
\end{theorem}

\begin{proof}
Work in the Hurwitz integral ring of formal series
\[
 \mathcal H_p=\left\{F\in\Q_p[[t]]:
            d![t^d]F\in\Z_p\text{ for every }d\right\}.
\]
For $D=d/dt$, let $B_p=(D^{p^2}-D^p)/p$.  Call $F$ flat if
$B_p^sF\in\mathcal H_p$ for every $s\ge0$.
We will prove that $j!\mathcal P_{N,j}$ is flat at every address.  The main
difficulty is to include the addresses at which the usual unit-pivot
argument fails.

Set
\[
 H_c(t)=\sum_{n\ge0}\frac{t^{Nn+c}}{(Nn+c)!},\qquad
 A_c(t)=\sum_{n\ge0}\frac{t^{Nn}}{(Nn+c)!},\qquad
 R_c(t)=\frac{A_{c-1}(t)}{A_c(t)}\quad(1\le c<N).
\]
The denominator of this last quotient has nonzero constant coefficient.
The section identities give
\[
 R_cH_c=tH_{c-1},\qquad R_c(0)=c,\qquad
 j!\mathcal P_{N,j}=\mathcal P_{N,0}\prod_{c=1}^{j}R_c.
\]
Cancellation of consecutive source sections proves the product identity
and ties the ratios directly to the family under study.

At the singular addresses $c=ap$, $1\le a<m$, use the weighted ring
\[
 \mathcal W_p=\left\{\sum_{d\ge0}a_dT^d:
          p^{\lfloor d/p\rfloor}a_d\in\Z_p\right\}.
\]
The key estimate is $R_{ap}(\log(1+T))\in\mathcal W_p$.  Its arithmetic
input comes from the cyclic group ring $\Z[\Z/N\Z]$.
For its canonical element $x$ and $I=(p,x^{p-1}-1)$, the relation
$(x^{p-1})^p=1$ implies $I^p\subseteq(p)I$.  Induction yields
$I^q\subseteq(p^{v_p(q!)})$.  Grouping the falling factorial
$(x)_d=\prod_{i=0}^{d-1}(x-i)$ into consecutive blocks of length $p$
then gives an integral residue-coordinate factor
$p^{v_p(\lfloor d/p\rfloor!)}$.  The identity
\[
 v_p(d!)=\lfloor d/p\rfloor+v_p(\lfloor d/p\rfloor!)
\]
accounts for precisely the weight in $\mathcal W_p$ after dividing by $d!$.
Comparison of the section and group-ring recurrences identifies these
coordinates with the logarithmically substituted section.

To pass from the section to the singular ratio, factor out its initial zero:
for $c=ap$, the section has the form
\[
 H_c(\log(1+T))=\frac{T^c}{c!}\,V(T),\qquad V(0)=1,
 \qquad V\in\mathcal W_p.
\]
The weight of $c!$ compensates for the coefficient shift by $c$.
The weighted ring is closed under inversion of series with constant
coefficient one and under $L_T=\log(1+T)(1+T)d/dT$.  With
$\ell(T)=\log(1+T)/T$, interpreted by coefficient shifting, differentiation
of the displayed factorization gives
\[
 R_c(\log(1+T))=c(1+T)\ell(T)+(L_TV)V^{-1}.
\]
Since $p\ell(T)\in\mathcal W_p$ and $p\mid c$, both terms are weighted.

To deduce flatness from the weighted estimate, use
$\Theta=(1+T)d/dT$.  Both $\Theta$ and
$(\Theta^{p^2}-\Theta^p)/p$ preserve $\mathcal W_p$.
For the first operator, its coefficient formula is
$(d+1)a_{d+1}+da_d$; whenever the floor weight rises, the factor $d+1$
provides the missing $p$.  For the second operator, the proof uses its
full Leibniz correction and the scalar congruence
$p^2\mid b^{p^2}-b^p$.  Weighted monomials factor as
\[
 a_dT^d=(p^{\lfloor d/p\rfloor}a_d)
          (T^p/p)^{\lfloor d/p\rfloor}T^{d\bmod p}.
\]
The operator preserves these monomials and hence finite weighted
polynomials.  Each fixed output coefficient depends on only finitely many
input coefficients, which extends the result to the formal series.
Substitution $T=e^t-1$ intertwines $D$ with $\Theta$ and maps
$\mathcal W_p$ into $\mathcal H_p$, because
\[
 d![t^d]F(e^t-1)=[T^0]\Theta^dF.
\]
It follows that the singular ratios are flat.

At a nonsingular address $2\le c<N$ with $p\nmid c$, differentiation of the section
identities gives
\[
 tR_c'=R_c(1+R_{c-1}-R_c).
\]
Writing $q=R_{c-1}-(c-1)$ and $y=R_c-c$, this becomes
\[
 (tD+c)y=cq+yq-y^2.
\]
On degrees divisible by $p$, the inverse of $tD+c$ divides the degree-$d$
coefficient by the unit $d+c$.  Starting with $y_0=0$, form
\[
 y_{s+1}=(tD+c)^{-1}(cq+y_sq-y_s^2).
\]
Flatness and support are preserved. Indeed, put $E_c=tD+c$ and $C_p=pD^{p^2}-D^p$.
The commutator is $[B_p,E_c]=C_p$, and iteration gives
\[
 B_p^rE_cy=E_cB_p^ry+rC_pB_p^{r-1}y.
\]
For the inverse equation $E_cy=f$, induction on $r$ makes the
correction term Hurwitz-integral. Both operators preserve support in
degrees divisible by $p$. On that support the degree multiplier $d+c$
is a unit, so integrality of $E_cB_p^ry$ implies integrality of
$B_p^ry$. Thus the inverse preserves full flatness, as well as support.
 Since the difference of two right
sides factors as $(z-y)(q-z-y)$ and its second factor has zero constant
term, agreement with the solution gains one coefficient at each iteration.
Consequently $[t^d]y_s=[t^d]y$ for $d\le s$.
Every coefficient of $B_p^r y$ can therefore be read from a sufficiently
long finite iterate. 

The standard window supplies the initial ratio $R_1$.  The weighted
estimate handles $p\mid c$, and Riccati propagation handles $p\nmid c$.
Flatness is closed under products, so the exact factorization establishes
flatness of $j!\mathcal P_{N,j}$.  Extracting its supported Hurwitz coefficients
and applying the proved saturation and step-multiple lemmas yields
\eqref{w22:eq:arith-divisor-integral}--\eqref{w22:eq:arith-divisor-bound}.

Here is the coefficient extraction explicitly. If $a_d=d![t^d]F$,
then
\[
 d![t^d]B_p^kF=p^{-k}\Delta_{p(p-1)}^ka_{d+pk}.
\]
For $F=j!\mathcal P_{N,j}$ and $k\le mn$, take $d=mpn-pk$.
Support in multiples of $mp$ turns this into
$p^{-k}\Delta_h^kU_{N,j}(n)$, so flatness gives divisibility by $p^k$.
For $k>mn$, expand $\Delta_h^{k-mn}$ applied to
$\Delta_h^{mn}U_{N,j}(n)$; every shifted row is at least $n$, so
each summand is divisible by $p^{mn}$. Finally
$\Delta_{uh}=((I+\Delta_h)^u-I)$, whose $k$th power for $u>0$
is an integral combination of powers of $\Delta_h$ of order at least $k$.
The case $u=0$ gives zero for $k>0$, and order zero is the original
integral coefficient. This proves the bound for all $u$ and $k$.
Finally $\Delta_{uh}^kU_{N,j}=j!\Delta_{uh}^kC_{N,j}$ gives
\eqref{w22:eq:arith-divisor-normalized}, with the zero case retained.

\end{proof}

\begin{example}[Why the factorial loss is necessary]
\label{w22:ex:arith-normalization-loss}
Take $p=3$, $m=2$, $N=6$, and $j=3$.  The recurrence gives
\[
 C_{6,3}(1)=-\frac1{84},\qquad
 C_{6,3}(2)=\frac{703}{5460},\qquad
 C_{6,3}(2)-C_{6,3}(1)=\frac{64}{455}.
\]
The last difference has $3$-adic valuation zero.  Here $h=1$, so at
$n=1$ the order-one bound without factorial loss would require valuation
at least one.  The corrected normalized bound is sharp, since
\[
 v_3\bigl(C_{6,3}(2)-C_{6,3}(1)\bigr)=0=1-v_3(3!).
\]
Multiplication by $3!$ gives
\[
 U_{6,3}(2)-U_{6,3}(1)=\frac{384}{455},\qquad
 v_3\bigl(U_{6,3}(2)-U_{6,3}(1)\bigr)=1,
\]
consistent with the unnormalized theorem.  Thus the factorial correction
is already necessary at a single step in the all-address parameter range.

\end{example}

\begin{corollary}[A common period in the standard window]
\label{w22:cor:arith-window-period}
Let $p$ be prime, $m>0$, $m\mid p-1$, and $0\le j<p$.  Put
$h=(p-1)/m$.  For every $n\ge1$ and $u\in\N$,
\[
 \overline C_m(n+uh)=\overline C_m(n),\qquad
 C_{mp,j}(n+uh)\equiv C_{mp,j}(n)\pmod p.
\]
Thus $h$ is a sufficient period from row one, common to all addresses
in the standard window.  It need not be the least period.
\end{corollary}

\begin{proof}
Since $j<p$, the factorial $j!$ is a unit in $\Z_p$.  Also $mn\ge1$.
The order-one case of Theorem~\ref{w22:thm:arith-divisor-base} therefore gives
valuation at least one for the normalized difference at every step $uh$.
This proves the congruence, and Proposition~\ref{w22:prop:arith-lucas-window}
identifies its reduction with the equality for $\overline C_m$.
We can also derive this period from the
Hurwitz inverse in characteristic $p$.

\end{proof}

\begin{lemma}[Prime-power period from finite differences]
\label{w22:lem:arith-newton-period}
Let $R$ be a commutative ring, $p$ a prime, $f:\N\to R$, $h,n\in\N$,
and $r\ge1$.  If
\[
 p^{\min(k,r)}\mid\Delta_h^k f(n)\quad\text{for every }k\in\N,
\]
then $p^r\mid f(n+p^{r-1}h)-f(n)$.
\end{lemma}

\begin{proof}
The finite Newton expansion gives
\[
 f(n+p^{r-1}h)-f(n)
 =\sum_{k=1}^{p^{r-1}}\binom{p^{r-1}}k\Delta_h^k f(n).
\]
Terms with $k\ge r$ have the required factor from the difference.
For $1\le k<r$, the identity
\[
 k\binom{p^{r-1}}k=p^{r-1}\binom{p^{r-1}-1}{k-1}
\]
and $v_p(k)<k$ imply
$p^r\mid\binom{p^{r-1}}k p^k$ in $\Z$.
Mapping that integer divisibility to $R$ proves the claim term by term.
The argument includes $r=1$.

\end{proof}

\begin{proof}[Proof of Theorem~\ref{w22:thm:arith-nishibuchi}]
On the divisor branch, $m\mid q$ and the packet step $q/m$ is an integer
multiple of $h=(p-1)/m$.  If $r\le mn$, Theorem~\ref{w22:thm:arith-divisor-base}
supplies the hypotheses of Lemma~\ref{w22:lem:arith-newton-period}.
Its packet displacement is $p^{r-1}q/m$, which converts to the original
degree as follows:
\[
 mp\left(n+p^{r-1}\frac qm\right)=mpn+qp^r.
\]
The choice $n\ge r$ implies $mn\ge r$ because $m\ge1$.

For an odd prime, $2\mid p-1$, so the option $m=2$ introduces no further
case.  The sole remaining branch is $p=2,m=2,N=4$.  The all-row theorem
proved next gives $2^k\mid\Delta_1^kC_{4,j}(n)$ at every row and address.
After multiplying by $j!$, Lemma~\ref{w22:lem:arith-newton-period} gives packet
period $2^{r-1}$ and degree displacement $4\cdot2^{r-1}=2^{r+1}=qp^r$.
It also gives integrality.  Hence the complete statement follows.

\end{proof}

\subsection{All-row dyadic differences and displacement amplification}

For the remainder of the four-packet discussion abbreviate
$C_j=C_{4,j}$ and $U_j=U_{4,j}$.  Removing the original row cap requires
an unshifted coefficient operator.

\begin{theorem}[All-row dyadic higher differences]\label{w22:thm:arith-dyadic-differences}
For $0\le j<4$ and all $u,k,n\in\N$,
\begin{align}
 C_j(n)&\in\Z_2,\\
 \Delta_u^kC_j(n)&\in 2^{k(1+\nu_2(u))}\Z_2,\label{w22:eq:arith-allrow-c}\\
 \Delta_u^kU_j(n)&\in
 2^{k(1+\nu_2(u))+v_2(j!)}\Z_2.\label{w22:eq:arith-allrow-u}
\end{align}
There is no restriction $k\le n$ and no minimum with the row $n$.
\end{theorem}

\begin{proof}
The Hurwitz coefficients of the normalized source $K_{4,j}$ at degrees
$4n$ are
\[
 g_j(n)=\binom{4n+j}{4n}^{-1}.
\]
Their explicit expressions are
\[
 \begin{aligned}
 g_0(n)&=1,&
 g_1(n)&=\frac1{4n+1},\\
 g_2(n)&=\frac1{(4n+1)(2n+1)},&
 g_3(n)&=\frac3{(4n+1)(2n+1)(4n+3)}.
 \end{aligned}
\]
Every denominator is odd.  An affine sequence with even slope satisfies
$2^k\mid\Delta_1^k f(n)$ for every $k,n$.  The exact product identity
\[
 \Delta_1^s(fg)(n)=\sum_{i=0}^s\binom si
          \Delta_1^if(n)\Delta_1^{s-i}g(n+i)
\]
proves closure of this property under products.  Applying the formula
with the factors interchanged to $fg=1$ isolates $f(n+s)\Delta_1^sg(n)$.
Multiplication by $f(n+s)^{-1}$ and induction then prove closure under
pointwise unit inverses.
Thus all four $g_j$ have the property.

For an integer charge $c$, put
\[
 A_c=\frac{D^4-c}{2}.
\]
A series is flat of charge $c$ when applying any power $A_c^s$ to it gives
an element of $\mathcal H_2$.  The required product formula is
\begin{equation}\label{w22:eq:arith-charged-product}
 A_{c+d}(FG)=(A_cF)G+F(A_dG)
       +2F'G'''+3F''G''+2F'''G'.
\end{equation}
All middle coefficients are integral.  Derivatives preserve
$\mathcal H_2$ and commute with $A_c$.  Induction on the number of
iterations in \eqref{w22:eq:arith-charged-product} proves that multiplication
adds charges.  If $FG=1$, the same formula yields
\[
 A_{-c}G=-G^2A_cF-G(2F'G'''+3F''G''+2F'''G').
\]
Induction, starting from the independently established integrality of
the reciprocal $G$, proves that inversion negates the charge.
Finally $A_{c+2}=A_c-1$, so increasing a charge by two preserves flatness.

Packing $g_j$ into degrees divisible by four gives $K_{4,j}$.
Its source property is precisely charge-one flatness.  Inversion gives
charge $-1$, and the charge shift restores charge one for the
reciprocal $\mathcal P_{4,j}$.  If $\operatorname{dec}(F)(d)=d![t^d]F$, the exact
coefficient identity is
\[
 \operatorname{dec}(A_1^sF)(d)
       =2^{-s}\Delta_4^s\operatorname{dec}(F)(d).
\]
At $d=4n$, packing turns the right side into
$2^{-s}\Delta_1^sC_j(n)$.  This extraction requires no negative degree
and therefore holds at every $n$, including zero. This proves the unit-step estimate.

To incorporate $v_2(u)$, expand a displacement using finite Newton
coefficients.  For any prime $p$, $u>0$, and $1\le a\le u$,
\[
 p^{v_p(u)+1}\mid\binom ua p^a,
\]
as follows from $a\binom ua=u\binom{u-1}{a-1}$ and $v_p(a)<a$.
Repeated displacement, retaining the remaining base-difference order
at each induction step, gives a factor $p^{k(1+v_p(u))}$ from $k$
displacements.

Applying it with $p=2$ proves \eqref{w22:eq:arith-allrow-c}; multiplication
by $j!$ proves \eqref{w22:eq:arith-allrow-u}.  Zero step and zero order follow
from their definitions.

\end{proof}

\begin{corollary}[Step-sensitive divisor-branch bound]\label{w22:cor:arith-amplified}
Under the hypotheses of Theorem~\ref{w22:thm:arith-divisor-base}, for all
$u,k,n\in\N$,
\[
 \Delta_{u(p-1)/m}^{k}U_{mp,j}(n)
       \in p^{\min(k(1+\nu_p(u)),mn)}\Z_p.
\]
For $C_{mp,j}$ the corresponding valuation lower bound is
$\min(k(1+\nu_p(u)),mn)-v_p(j!)$.
\end{corollary}

\begin{proof}
Apply the same repeated-displacement theorem with the fixed cap $mn$ to
\eqref{w22:eq:arith-divisor-bound}.  The argument preserves this cap and
improves the contribution from the order of the difference.
Division by the fixed factorial gives the rational valuation statement,
with the zero case included.

\end{proof}

\begin{corollary}[Dyadic periods from row zero]\label{w22:cor:arith-allrow-period}
For $0\le j<4$, $r\ge1$, and $n\ge0$,
\[
 U_j(n+2^{r-1})\equiv U_j(n)\pmod{2^r}.
\]
For $j=2,3$ and $r\ge2$, $2^{r-2}$ is also a sufficient packet period.
The respective original degree displacements are $2^{r+1}$ and $2^r$.
\end{corollary}

\begin{proof}
Use Lemma~\ref{w22:lem:arith-newton-period} and the unit-step case of
Theorem~\ref{w22:thm:arith-dyadic-differences}.  At $j=2,3$ the factorial
contributes an additional power of two.

The next theorem sharpens these sufficient periods to a complete
classification.
\end{proof}

\subsection{Exact displacement valuations and least packet periods}

\begin{lemma}[Finite Newton dominance]\label{w22:lem:arith-dominance}
Let $f:\N\to\Q$ and write $a_k=\Delta_1^kf(0)$.  Suppose that $c\in\N$,
$a_1\ne0$, $v_2(a_1)=c$, and
\[
 v_2(a_k)\ge c+1+\lfloor\log_2k\rfloor\qquad(k\ge2).
\]
Then for every $n\ge0$ and $T>0$,
\[
 f(n+T)-f(n)\ne0,\qquad
 v_2\bigl(f(n+T)-f(n)\bigr)=v_2(T)+c.
\]
\end{lemma}

\begin{proof}
Finite Newton reconstruction at an arbitrary row gives
\[
 \Delta_1^kf(n)=\sum_{i=0}^{n}\binom ni a_{k+i}.
\]
The monotonicity of $\lfloor\log_2k\rfloor$ therefore preserves the
higher-coefficient bound after translation.  In addition,
$\Delta_1f(n)-a_1\in2^{c+1}\Z_2$, so the first difference is nonzero
of exact valuation $c$.

Now expand the displacement:
\[
 f(n+T)-f(n)=T\Delta_1f(n)
          +\sum_{k=2}^{T}\binom Tk\Delta_1^kf(n).
\]
For $1\le k\le T$, the binomial denominator identity implies
\[
 v_2\binom Tk\ge v_2(T)-v_2(k)
            \ge v_2(T)-\lfloor\log_2k\rfloor.
\]
Every term of the remaining sum consequently has valuation at least
$v_2(T)+c+1$.  Its sum cannot cancel the leading term, which has exact
valuation $v_2(T)+c$.  This proves nonvanishing and the claimed valuation
using only finite sums.

\end{proof}

\begin{theorem}[Exact four-packet displacement law]\label{w22:thm:arith-exact}
Set
\[
 (c_0,c_1,c_2,c_3)=(1,1,4,2),\qquad
 (d_0,d_1,d_2,d_3)=(1,1,5,3).
\]
For $0\le j<4$, $n\ge0$, and every positive integer $T$,
\begin{align*}
 C_j(n+T)-C_j(n)&\ne0,&
 v_2\bigl(C_j(n+T)-C_j(n)\bigr)&=v_2(T)+c_j,\\
 U_j(n+T)-U_j(n)&\ne0,&
 v_2\bigl(U_j(n+T)-U_j(n)\bigr)&=v_2(T)+d_j.
\end{align*}
\end{theorem}

\begin{proof}
The first Newton coefficients, derived from
\eqref{w22:eq:arith-triangular}, are
\[
 a_{0,1}=-2,\quad a_{1,1}=-\frac65,\quad
 a_{2,1}=-\frac{16}{15},\quad a_{3,1}=-\frac{36}{35}.
\]
Their exact valuations are $c_j$.  Theorem~\ref{w22:thm:arith-dyadic-differences}
gives $v_2(a_{j,k})\ge k$ for all orders.  To obtain the stronger
logarithmic envelope required by Lemma~\ref{w22:lem:arith-dominance}, only
a finite initial segment needs improvement.  The recurrence proves the
following exact valuations:
\begin{center}
\begin{tabular}{cll}\toprule
Address $j$ & Further orders $k$ & $v_2(a_{j,k})$ in that order\\\midrule
$0$ & $2$ & $3$\\
$1$ & $2$ & $3$\\
$2$ & $2,3,4,5,6$ & $6,9,13,16,22$\\
$3$ & $2,3,4$ & $8,8,15$\\\bottomrule
\end{tabular}
\end{center}
For all subsequent $k$, the elementary inequality
$c_j+1+\lfloor\log_2k\rfloor\le k$ completes the envelope.
The entries follow by exact rational computation from the defining
recurrence, and their valuations follow from the recurrence.  Together with the
inequality for all subsequent orders, they establish the bound at every
order.

Apply Lemma~\ref{w22:lem:arith-dominance} to $C_j$.  Multiplication by the
nonzero factorial $j!$ adds $v_2(j!)$ and preserves nonzeroness.
Hence $d_j=c_j+v_2(j!)$, giving the four valuation gains for the original
coefficients.

\end{proof}

\begin{corollary}[All positive periods and their least element]
\label{w22:cor:arith-least-period}
For $r\in\N$ and $0\le j<4$, a positive integer $T$ is a packet period
of $U_j$ modulo $2^r$ if and only if
\[
 2^{\max(0,r-d_j)}\mid T.
\]
Here a packet period means $U_j(n+T)\equiv U_j(n)\pmod{2^r}$ for every
$n\ge0$.  Consequently the least positive packet periods are
\[
 \begin{array}{c|cccc}
 j&0&1&2&3\\\hline
 \text{least period}&2^{\max(0,r-1)}&2^{\max(0,r-1)}&
                 2^{\max(0,r-5)}&2^{\max(0,r-3)}.
 \end{array}
\]
\end{corollary}

\begin{proof}
By the exact displacement law, the congruence at any row is equivalent to
$v_2(T)+d_j\ge r$.  This is exactly the displayed integer
divisibility criterion.  Its least positive solution is the indicated
power of two, which also covers $r=0$ and $r\le d_j$.

\end{proof}

For example, $U_2(n)\equiv2\pmod{32}$ and $U_3(n)\equiv6\pmod8$
for every row.  At precision $2^{10}$ the least packet periods are
$512,512,32,128$.  A packet displacement $T$ has original degree
displacement $4T$.

Minimality here concerns packet shifts.  Shifts of the full degree-indexed
sequence, including its zero coefficients off the packet support, require
a separate analysis.  The new strengthening chapters determine all repeated-step higher differences in addresses zero and one and a power-of-two-order family in address two. The full exact classification of arbitrary higher-order differences
are also a separate question from the first-displacement law.

\subsection{Classical odd-length coordinates and their congruence ladder}

The classical signed Euler numbers have generating function
$\operatorname{sech}t=\sum_{n\ge0}E_{2n}t^{2n}/(2n)!$.
They are the $N=2$, $j=0$ member of
\eqref{w22:eq:arith-euler-egf}.  The coordinate theorem reconstructs
them from finite alternating sums of odd powers.

\begin{definition}[Odd-length source and inverse coefficients]
\label{w22:def:arith-odd-source}
For a positive odd integer $p$, define
\[
 S_d(p)=\sum_{a=0}^{p-1}(-1)^a(2a+1)^d.
\]
Let $\gamma_m$ be the integral Hurwitz coefficients of $\operatorname{sech}^2$:
\[
 \operatorname{sech}^2t=\sum_{m\ge0}\gamma_m\frac{t^{2m}}{(2m)!},
 \qquad
 \gamma_m=\sum_{b=0}^{2m}\binom{2m}{b}E_bE_{2m-b},
\]
where $E_b=0$ for odd $b$.  Then $\gamma_0=1$.  Define
\[
 T^{\mathrm{odd}}_{p,M}(n)=\sum_{m=0}^{\min(M,n)}
       \binom{2n}{2m}\gamma_m p^{2m}S_{2(n-m)}(p).
\]
Here $p$ need only be odd; primality is needed only to interpret the
result as a prime-adic congruence ladder.
\end{definition}

The same inverse coefficients can be written in the signed zigzag notation
of the original manuscript.  Define $Z_r$ by
\[
 \sec t+\tan t=\sum_{r\ge0}Z_r\frac{t^r}{r!}.
\]
Then
\begin{equation}\label{w22:eq:arith-signed-zigzag}
 \gamma_m=(-1)^m Z_{2m+1}\qquad(m\in\N).
\end{equation}
Indeed, the odd coefficients come from $\tan t$, whose derivative is
$\sec^2t$.  Changing the sign of the squared variable in the even series
for $\operatorname{sech}^2t$ gives $\sec^2t$, so its degree-$2m$
Hurwitz coefficient is $(-1)^m\gamma_m$.  Differentiation identifies
this coefficient with $Z_{2m+1}$, proving the formula. We use the generating function to define the zigzag numbers.

\begin{theorem}[Classical odd-length reconstruction]
\label{w22:thm:arith-odd-reconstruction}
For every positive odd integer $p$ and every $n\in\N$,
\[
 E_{2n}=\sum_{m=0}^{n}\binom{2n}{2m}\gamma_m p^{2m}S_{2(n-m)}(p).
\]
Equivalently, $E_{2n}=\sum_{q=0}^n V_{nq}S_{2q}(p)$ for the lower
triangular matrix
\[
 V_{nq}=\binom{2n}{2q}\gamma_{n-q}p^{2(n-q)}\quad(q\le n),
 \qquad V_{nq}=0\quad(q>n).
\]
It has $V_{nn}=1$ and $p^{2(n-q)}\mid V_{nq}$ when $q\le n$.
\end{theorem}

\begin{proof}
The exponential generating series of the source is the finite sum
\[
 \mathcal S_p(t)=\sum_{a=0}^{p-1}(-1)^a e^{(2a+1)t}.
\]
Multiplication by $\cosh t$ telescopes.  Since $p$ is odd,
\[
 \mathcal S_p(t)=\frac{1+e^{2pt}}{2}\operatorname{sech}t.
\]
Taking its even part gives
\[
 \sum_{n\ge0}S_{2n}(p)\frac{t^{2n}}{(2n)!}
       =\cosh^2(pt)\operatorname{sech}t.
\]
Multiplication by the reciprocal $\operatorname{sech}^2(pt)$
yields $\operatorname{sech}t$.  The EGF product rule now gives the
reconstruction coefficient by coefficient.  Replacing $m$ by $n-q$
produces the displayed lower triangular row.  Its diagonal and weights
follow from $\gamma_0=1$ and the explicit factor $p^{2(n-q)}$.

\end{proof}

\begin{corollary}[Odd-prime truncation ladder]\label{w22:cor:arith-odd-ladder}
For every positive odd integer $p$ and all $M,n\in\N$,
\[
 p^{2M+2}\mid E_{2n}-T^{\mathrm{odd}}_{p,M}(n)\quad\text{in }\Z.
\]
If $M\ge n$, the truncation equals $E_{2n}$ exactly.  In particular,
for an odd prime $p$ this is a congruence modulo $p^{2M+2}$ in $\Z_p$.
\end{corollary}

\begin{proof}
Every omitted summand has $m\ge M+1$, hence contains the integer factor
$p^{2m}$ divisible by $p^{2M+2}$.  All its other factors are integral.
The finite sum of these omitted terms proves the assertion, with the
empty-tail case giving exact equality.

\end{proof}

The reconstruction and its truncation bound already hold over the integers.
For the dyadic construction we use a different source.  Its original bound
of $2^{2M+2}$ follows from integral reciprocal coefficients, and the next
subsection sharpens that bound to the optimal uniform exponent $4M+3$.

\subsection{The optimal classical dyadic edge tower}

Return now to the classical signed Euler numbers
\[
 \operatorname{sech}t=\frac1{\cosh t}
       =\sum_{n\ge0}E_{2n}\frac{t^{2n}}{(2n)!}.
\]
Thus $E_{2n}=E_{2n}^{(2,0)}$ in the convention
\eqref{w22:eq:arith-euler-egf}.  In particular $E_0=1$, $E_2=-1$, and $E_4=5$.
The following construction concerns these $N=2$ coefficients, not $C_{4,0}$.

\begin{definition}[Dyadic truncation]\label{w22:def:arith-truncation}
Define $\beta_m$ by the formal unit-series identity
\[
 \sum_{m\ge0}\beta_m z^{2m}=\left(\frac{z}{\sinh z}\right)^2,
 \qquad \beta_0=1,
\]
where the quotient means the inverse of the unit series
$(\sinh z/z)^2$.  Define
\[
 A(n)=\frac{3^{2n+2}-1}{4(2n+1)(2n+2)},\qquad
 S_m(n)=\beta_m2^{2m}\frac{(2n)!}{(2n-2m)!}A(n-m)
       \quad(0\le m\le n),
\]
and
\begin{equation}\label{w22:eq:arith-tm}
 T_M(n)=\sum_{m=0}^{\min(M,n)}S_m(n)\qquad(M,n\in\N).
\end{equation}
\end{definition}

Using a falling factorial in the summand gives the same quotient.

\begin{lemma}[Exact reconstruction and source integrality]
\label{w22:lem:arith-reconstruction}
For every $n\in\N$,
\[
 E_{2n}=\sum_{m=0}^{n}S_m(n).
\]
Every $\beta_m$ is $2$-adically integral and every $A(n)$ is a nonzero
$2$-adic unit.  If $M\ge n$, then $T_M(n)=E_{2n}$.
\end{lemma}

\begin{proof}
The ordinary kernel coefficients of $(\sinh z/z)^2$, in $z^2$, are
\[
 \frac{2^{2m+1}}{(2m+2)!}.
\]
Legendre's strict factorial bound
$v_2((2m+2)!)<2m+2$ makes them integral.  Their constant coefficient is
one.  The coefficient recurrence for its reciprocal therefore
proves integrality of every $\beta_m$.
For the source factor, lifting the exponent at the even power $2n+2$
gives
\[
 v_2(3^{2n+2}-1)=2+v_2(2n+2).
\]
Its denominator has the same valuation, since $2n+1$ is odd.  Thus
$A(n)$ is a nonzero unit.

Its exponential generating function is
\[
 \mathcal A(t)=\sum_{n\ge0}A(n)\frac{t^{2n}}{(2n)!}
             =\frac{\cosh(3t)-\cosh t}{4t^2}.
\]
The quotients by powers of $t$ are well defined because the required
initial coefficients vanish.  The hyperbolic identity
\[
 \mathcal A(t)\cosh t=\left(\frac{\sinh(2t)}{2t}\right)^2
\]
then gives the exact formal-series product
\[
 \left(\sum_{m\ge0}\beta_m(2t)^{2m}\right)\mathcal A(t)
       =\operatorname{sech}t.
\]
Taking the factorial-scaled coefficient of $t^{2n}$ produces the stated
finite sum.  Full depth leaves no omitted terms.

\end{proof}

\begin{lemma}[Exact weighted inverse coefficient]\label{w22:lem:arith-kappa}
Let $\kappa_m=\beta_m2^{2m}(2m)!$.  For every $m\ge1$,
\[
 \kappa_m=-2^{4m}(2m-1)B_{2m}\ne0,\qquad
 v_2(\kappa_m)=4m-1,
\]
where $B_{2m}$ is the usual even Bernoulli number.
\end{lemma}

\begin{proof}
Let $Q(z)=z\coth z$, the regular formal series with constant coefficient
one.  The elementary differential identity
\[
 \left(\frac z{\sinh z}\right)^2=Q(z)-zQ'(z)
\]
and the Bernoulli expansion
\[
 Q(z)=1+\sum_{m\ge1}\frac{2^{2m}B_{2m}}{(2m)!}z^{2m}
\]
give
$\beta_m=-2^{2m}(2m-1)B_{2m}/(2m)!$.
Multiplication by $2^{2m}(2m)!$ proves the identity for $\kappa_m$.
The Bernoulli denominator theorem gives $v_2(B_{2m})=-1$ for $m>0$: its denominator contains each prime $q$ with $(q-1)\mid 2m$ exactly once, including $2$\cite{w22:DLMF24}.
Since $2m-1$ is odd, the valuation is exactly $4m-1$.
This also proves nonvanishing.  We prove the hyperbolic identity
after clearing removable zeros.  The library Bernoulli theorem then
determines the valuation of $\kappa_m$.

\end{proof}

\begin{theorem}[Optimal uniform dyadic tower]\label{w22:thm:arith-sharp-tower}
For all $M,n\in\N$,
\begin{equation}\label{w22:eq:arith-sharp-tail}
 E_{2n}-T_M(n)\in2^{4M+3}\Z_2.
\end{equation}
At the first omitted row $n=M+1$, the error is nonzero and
\[
 v_2\bigl(E_{2M+2}-T_M(M+1)\bigr)=4M+3.
\]
Thus the exponent $4M+3$ cannot be increased uniformly in the Euler row.
\end{theorem}

\begin{proof}
Rewrite the summand exactly as
\[
 S_m(n)=\kappa_m\binom{2n}{2m}A(n-m).
\]
For $m>M$, its first factor is divisible by $2^{4m-1}$, the binomial
coefficient is integral, and $A(n-m)$ is a unit.  Hence every omitted
summand is divisible by $2^{4M+3}$.  Summing the finite tail proves
\eqref{w22:eq:arith-sharp-tail}.  If $M\ge n$, the tail is empty and the
statement includes the resulting zero error.

At $n=M+1$ there is exactly one omitted summand.  Here
$\binom{2n}{2n}=1$ and $A(0)=1$, so the error is $\kappa_{M+1}$.
Lemma~\ref{w22:lem:arith-kappa} gives its exact valuation $4M+3$ and
nonvanishing.

\end{proof}

\begin{proposition}[Row-dependent summand weights]\label{w22:prop:arith-row-weight}
For $1\le m\le n$, the summand is nonzero and
\[
 v_2(S_m(n))=4m-1+v_2\binom{2n}{2m}.
\]
More generally, if $L\in\N$ satisfies
\[
 L\le4m-1+v_2\binom{2n}{2m}\qquad\text{for every }M<m\le n,
\]
then $E_{2n}-T_M(n)\in2^L\Z_2$.
\end{proposition}

\begin{proof}
Use the same factorization of $S_m(n)$, the nonzero binomial coefficient
for $m\le n$, the exact valuation of $\kappa_m$, and the unit property
of $A(n-m)$.  The tail conclusion follows by addition in $2^L\Z_2$.

\end{proof}

The minimum summand weight bounds the tail valuation from below, but
cancellation may raise that valuation. Appendix~\ref{w22:app:root:scope} gives a later exact factorization and finite-polynomial reduction for each fixed depth. A universal explicit root and simplicity classification for that factor remains open.  Uniform optimality follows
from the equality already established at $n=M+1$.

\subsection{Isometric continuation of the four dyadic packets}

The exact displacement law also determines the images of the packets
after continuous extension to the dyadic integers.

\begin{theorem}[Isometric packet bijections]\label{w22:thm:arith-isometry}
For $0\le j<4$, define on natural numbers
\[
 f_j(n)=\frac{U_j(n)-j!}{2^{d_j}},\qquad (d_0,d_1,d_2,d_3)=(1,1,5,3).
\]
There is a unique continuous map $\Phi_j:\Z_2\to\Z_2$ whose value at
every $n\in\N$ equals the embedded rational $f_j(n)$.
It is an isometric bijection and $\Phi_j(0)=0$:
\[
 |\Phi_j(x)-\Phi_j(y)|_2=|x-y|_2\qquad(x,y\in\Z_2).
\]
In particular, every element of $\Z_2$ has exactly one preimage.
\end{theorem}

\begin{proof}
For $n>0$, the displacement law at row zero gives
$v_2(U_j(n)-j!)=v_2(n)+d_j$, so $f_j(n)\in\Z_2$.
The value at zero is zero.  Applying the same law to the smaller of two
unequal natural numbers shows
\[
 |f_j(n)-f_j(m)|_2=|n-m|_2.
\]
The natural numbers are dense in $\Z_2$, and the target is complete.
The map therefore extends continuously.  The distance identity extends
on the dense product of natural-number points, making the extension
an isometry.  Density also proves uniqueness among all continuous maps
with these prescribed values.

To prove surjectivity, use compactness.  For an isometry $g$ of a compact
metric space into itself, the sequence of iterates $g^n(x)$ has a
convergent subsequence.  Two sufficiently close iterates, with exponents
$a<b$, yield $d(x,g^{b-a}(x))$ equally small after removing $a$ isometric
iterations.  Since $b-a>0$, the latter point is in the image of $g$.
Thus the image is dense.  It is also compact and hence closed, so it is
the whole space.  Apply this to $\Phi_j$ on $\Z_2$.

\end{proof}

\begin{corollary}[Exact image of the original coefficients]
\label{w22:cor:arith-affine-image}
The continuous extension of the original sequence is
\[
 \widetilde U_j(x)=j!+2^{d_j}\Phi_j(x).
\]
It is injective, its image is exactly $j!+2^{d_j}\Z_2$, and
\[
 |\widetilde U_j(x)-\widetilde U_j(y)|_2
     =2^{-d_j}|x-y|_2.
\]
Every point of that affine image has exactly one preimage in $\Z_2$.
\end{corollary}

\begin{proof}
The formula agrees with $U_j$ on every natural number.  Continuity and
the distance equality follow from the corresponding properties of
$\Phi_j$.  Its surjectivity gives precisely the displayed affine image,
and multiplication by the nonzero scalar $2^{d_j}$ preserves injectivity.

\end{proof}

The four rational packet sequences thus extend to bijections onto their
exact dyadic images.  The proof uses density, completeness, and the
displacement law. The strengthening chapters supply the further factorial and Taylor-coefficient argument for analyticity, including exact radii in addresses zero, one and two.  The analytic polynomial solution maps constructed
later rest on separate hypotheses and a separate proof.
%
\clearpage
\section{Threshold-free reciprocal transfer at prime-power section orders}
\label{w22:sec:prime-power-transfer-final}

The completion of Nishibuchi's conjecture fixes the requested eventual
congruence. The stronger question is whether the sufficient starting row
can be removed, and how much precision the difference order and the step
actually provide. This section answers the first question at every
prime-power section order. Subsequent sections give a factorial improvement
and exact results at section order four.

Throughout these sections, the normalized source and its reciprocal are
\begin{equation}
 G_{N,j}(t)=j!\sum_{n\geq0}\frac{t^{Nn}}{(Nn+j)!},\qquad
 F_{N,j}(t)=G_{N,j}(t)^{-1}
   =\sum_{n\geq0}C_{N,j}(n)\frac{t^{Nn}}{(Nn)!},
 \label{w22:eq:final-normalization}
\end{equation}
where $N\geq1$ and $0\leq j<N$. In particular, $C_{N,j}(0)=1$.
The coefficients in the original convention satisfy
\begin{equation}
 E_{Nn}^{(N,j)}=j!C_{N,j}(n),\qquad
 E_d^{(N,j)}=0\quad(N\nmid d).
 \label{w22:eq:final-original-normalization}
\end{equation}
Thus every valuation of a nonzero difference gains $v_p(j!)$ on returning
to the original coefficients. This factor must be retained when stating
optimal periods or the final congruence.

Write $S f(n)=f(n+1)$ and $\Delta_H=S^H-1$. A mixed difference
$\Delta_{H_1}\cdots\Delta_{H_k}$ acts on the row variable $n$, rather than
on the full Euler subscript. We use $v_p(0)=+\infty$. Orders and starting
rows are nonnegative integers; steps are positive integers unless stated
otherwise. An empty mixed difference is the original value, and a zero
ordinary step makes every nonempty product containing it zero.

\subsection{The Hurwitz lattice and translated differential flatness}

\begin{definition}[Hurwitz integral series]
For a prime $p$, let
\[
 \mathcal H_p=\left\{\sum_{d\geq0}f_d\frac{t^d}{d!}:
                    f_d\in\mathbb Z_p\right\}
       \subset\mathbb Q_p[[t]].
\]
For $N=p^a$ and $\lambda\in\mathbb Z_p$, put
\[
 D=\frac{d}{dt},\qquad L_\lambda=\frac{D^N-\lambda}{p}.
\]
A series $A$ is $\lambda$-flat if $L_\lambda^k A\in\mathcal H_p$ for every
$k\geq0$.
\end{definition}

Products preserve $\mathcal H_p$ because the coefficient at factorial
degree $d$ is
\[
 (AB)_d=\sum_{i=0}^d\binom di a_i b_{d-i}.
\]
The derivative $D$ acts by the coefficient shift $(DA)_d=a_{d+1}$.
Consequently every nonnegative power of $D$ preserves the lattice.
If $A\in\mathcal H_p$ has unit constant term, its reciprocal belongs to
the same lattice: with $B=A^{-1}$,
\begin{equation}
 b_0=a_0^{-1},\qquad
 b_d=-a_0^{-1}\sum_{i=1}^d\binom di a_i b_{d-i}.
 \label{w22:eq:hurwitz-reciprocal-recurrence}
\end{equation}
If $A$ is supported at degrees divisible by $N$, this recurrence also
proves that $B$ has the same support.

\begin{lemma}[Translated product formula]
\label{w22:lem:translated-hurwitz-product}
For $N=p^a$, $a\geq1$, and $\lambda,\mu\in\mathbb Z_p$,
\begin{equation}
 L_{\lambda+\mu}(AB)
  =(L_\lambda A)B+A(L_\mu B)
       +\sum_{i=1}^{N-1}c_i(D^iA)(D^{N-i}B),
 \qquad c_i=\frac1p\binom Ni\in\mathbb Z.
 \label{w22:eq:translated-product}
\end{equation}
Flatness types add under multiplication.
\end{lemma}

\begin{proof}
The identity $(1+X)^{p^a}=1+X^{p^a}$ over $\mathbb F_p$ shows that every
interior binomial coefficient $\binom Ni$ is divisible by $p$.
Subtract $(\lambda+\mu)AB$ from the ordinary $N$th derivative product
formula and divide by $p$ to obtain \eqref{w22:eq:translated-product}.

For completeness, the iterated formula is an integral multinomial
formula, rather than a product rule with unspecified remainders. On the
tensor of the two factors use the mutually commuting operators
\[
 L_\lambda\otimes1,\quad 1\otimes L_\mu,\quad
 c_iD^i\otimes D^{N-i}\quad(1\leq i<N).
\]
Applying multiplication after the $k$th power of their sum gives exactly
$L_{\lambda+\mu}^k(AB)$. Expanding it yields terms indexed by
$a,b,e_1,\ldots,e_{N-1}\geq0$, with $a+b+\sum_i e_i=k$:
\begin{equation}
 \frac{k!}{a!b!\prod_i e_i!}\prod_i c_i^{e_i}
 (D^\alpha L_\lambda^a A)(D^\beta L_\mu^b B),
 \quad
 \alpha=\sum_i i e_i,\quad
 \beta=\sum_i(N-i)e_i.
 \label{w22:eq:translated-multinomial}
\end{equation}
Every scalar is integral. If $A$ and $B$ have the stated flatness types,
both factors in every term belong to $\mathcal H_p$, as does their product.
\end{proof}

\begin{lemma}[Reciprocal transfer]
\label{w22:lem:translated-hurwitz-inverse}
If $A$ is $\lambda$-flat and has unit constant term, then $A^{-1}$ is
$(-\lambda)$-flat.
\end{lemma}

\begin{proof}
Set $B=A^{-1}$. Its order-zero integrality was established in
\eqref{w22:eq:hurwitz-reciprocal-recurrence}. Assume by induction that
$L_{-\lambda}^bB\in\mathcal H_p$ for $b<k$. Since $AB=1$,
\[
 L_0^k(AB)=\left(\frac{D^N}{p}\right)^k1=0\qquad(k>0).
\]
Use \eqref{w22:eq:translated-multinomial} with $\mu=-\lambda$.
Exactly one term has inverse order $b=k$: it has $a=0$ and all $e_i=0$,
and is $A L_{-\lambda}^k B$. In every other term $b<k$, so its second
factor is integral by induction and derivative-shift integrality. Its
first factor is integral by the flatness of $A$, and its scalar is
integral. Hence $A L_{-\lambda}^k B\in\mathcal H_p$. Multiplying by the
already integral $B$ proves $L_{-\lambda}^k B\in\mathcal H_p$.
This induction takes place in the entire Hurwitz lattice. It places no
restriction on the coefficient degree or the starting row.
\end{proof}

\subsection{The actual Euler source}

The packed factorial coefficient of $G_{N,j}$ is
\begin{equation}
 g_{N,j}(n)=\frac{j!(Nn)!}{(Nn+j)!}
   =\prod_{i=1}^j\left(1+\frac Ni n\right)^{-1}.
 \label{w22:eq:actual-prime-power-kernel}
\end{equation}
The empty product is one. If $N=p^a$ and $1\leq i<N$, then
$v_p(i)<a$, so $N/i\in p\mathbb Z_p$. Every affine denominator in
\eqref{w22:eq:actual-prime-power-kernel} is therefore a unit on $\mathbb Z_p$.

For $s\in p\mathbb Z_p$, an exact finite-difference identity is
\begin{equation}
 \Delta_1^k\frac1{1+sn}
  =\frac{(-s)^k k!}{\prod_{h=0}^k(1+s(n+h))}.
 \label{w22:eq:affine-reciprocal-exact}
\end{equation}
It follows by induction, subtracting adjacent rational functions; each
successive subtraction adds the factor $-(k+1)s$ in the numerator.
Its denominator is a unit, so it belongs to $p^k\mathbb Z_p$.
The discrete Leibniz formula
\begin{equation}
 \Delta_1^k(fg)(n)
 =\sum_{r=0}^k\binom kr
       (\Delta_1^r f)(n)(\Delta_1^{k-r}g)(n+r)
 \label{w22:eq:discrete-leibniz-final}
\end{equation}
then proves $\Delta_1^k g_{N,j}(n)\in p^k\mathbb Z_p$ for every $k,n$.
The coefficient at degree $Nn$ of $L_1^kG_{N,j}$ is precisely
$p^{-k}\Delta_1^k g_{N,j}(n)$, and the other residue classes vanish.
Thus the actual source is $1$-flat.

\begin{theorem}[All-row prime-power transfer]
\label{w22:thm:all-prime-power-transfer}
Let $p$ be prime, $a\geq1$, $N=p^a$, and $0\leq j<N$.
The coefficients $C_{N,j}(n)$ belong to $\mathbb Z_p$ for all $n\geq0$.
Set $A_{N,j}(n)=(-1)^n C_{N,j}(n)$ and
$T_H=S^H-(-1)^H$. For $k\geq1$ and positive $H_1,\ldots,H_k$,
\begin{align}
 v_p(\Delta_{H_1}\cdots\Delta_{H_k}A_{N,j}(n))
  &\geq k+\sum_{\nu=1}^k v_p(H_\nu),
 \label{w22:eq:prime-power-signed-bound}\\
 v_p(T_{H_1}\cdots T_{H_k}E_{Nn}^{(N,j)})
  &\geq v_p(j!)+k+\sum_{\nu=1}^k v_p(H_\nu).
 \label{w22:eq:prime-power-original-twist}
\end{align}
At $p=2$, the ordinary differences of $C_{N,j}$ and of the original
coefficients satisfy the same bounds. These dyadic statements also hold
for $N=1$.
\end{theorem}

\begin{proof}
By reciprocal transfer we have
$L_{-1}^kF_{N,j}\in\mathcal H_p$. Reading the packed coefficient
at $n$ yields $(S+1)^k C_{N,j}(n)\in p^k\mathbb Z_p$. Since
\[
 \Delta_1^k A_{N,j}(n)=(-1)^{n+k}(S+1)^k C_{N,j}(n),
\]
we conclude that $A_{N,j}$ has the ordinary $p^k$ difference property.
At $p=2$, $L_1=L_{-1}-1$; its integral binomial expansion on
$F_{N,j}$ gives $\Delta_1^k C_{N,j}(n)\in2^k\mathbb Z_2$ directly.
For $N=1$ the interior sum in the product formula is empty, so the same
argument applies without change; equivalently, $F_{1,0}(t)=e^{-t}$.

To retain the valuation of a step, let $B$ be any sequence satisfying
$\Delta_1^m B\in p^m\mathbb Z_p$ at every order and row. Use the finite
operator identity
\[
 \Delta_H=\sum_{i=1}^H\binom Hi\Delta_1^i.
\]
The relation $i\binom Hi=H\binom{H-1}{i-1}$ implies
\[
 v_p\left(p^i\binom Hi\right)
 \geq i+v_p(H)-v_p(i)\geq1+v_p(H).
\]
Multiplying these identities for the $k$ steps, every term of total
order $M$ has its scalar multiplied by $p^M$, and is divisible by
$p^{k+\sum_\nu v_p(H_\nu)}$. This proves the mixed-step bound.
Finally,
\[
 \Delta_H A_{N,j}(n)=(-1)^{n+H}T_H C_{N,j}(n).
\]
Iteration contributes only a global sign. Multiplying by $j!$ proves
\eqref{w22:eq:prime-power-original-twist}.
\end{proof}

\begin{corollary}[Threshold-free dyadic congruence]
\label{w22:cor:all-dyadic-final}
For $N=2^a$, $a\geq0$, all permitted $j$, and $n\geq0$,
\begin{equation}
 v_2(\Delta_{H_1}\cdots\Delta_{H_k}E_{Nn}^{(N,j)})
  \geq v_2(j!)+k+\sum_{\nu=1}^k v_2(H_\nu).
 \label{w22:eq:all-dyadic-final-bound}
\end{equation}
In particular, $\Delta_H^k$ gains $k(1+v_2(H))$ bits before normalization.
For $r>v_2(j!)$, the row displacement
$H=2^{\max(0,r-v_2(j!)-1)}$ is a sufficient period modulo $2^r$ from
row zero. If $r\leq v_2(j!)$, all original coefficients vanish modulo
$2^r$.
\end{corollary}

\begin{remark}[Necessary boundaries]
At an odd prime the ordinary step-one difference cannot replace the
sign-twisted operator in the general theorem. For $j=0$,
$C_{N,0}(0)=1$ and $C_{N,0}(1)=-1$, so their ordinary difference is
$-2$, a unit at every odd prime. The proof also does not extend
unchanged to non-prime-power $N$, whose interior binomial coefficients
need not be divisible by the chosen prime. Neither observation is a
counterexample to Nishibuchi's original eventual congruence.
\end{remark}

\section{Factorial precision at section order four}
\label{w22:sec:factorial-four-final}

Write $C_j=C_{4,j}$ and $F_j=F_{4,j}$. The all-row theorem removes the
threshold, but at $N=4$ it leaves a further factorial gain unused.
The exact algebra below proves that gain for all four addresses and
identifies several infinite families where it is sharp.

\begin{theorem}[Four-address factorial bound]
\label{w22:thm:four-factorial-bound}
For $j\in\{0,1,2,3\}$, $n\geq0$, $k\geq1$, and positive mixed steps,
\begin{equation}
 v_2(\Delta_{H_1}\cdots\Delta_{H_k}C_j(n))
 \geq k+v_2(k!)+\sum_{\nu=1}^k v_2(H_\nu)+\beta_j,
 \quad (\beta_0,\beta_1,\beta_2,\beta_3)=(0,0,3,1).
 \label{w22:eq:factorial-four-lower}
\end{equation}
Address two also satisfies
\begin{equation}
 v_2(\Delta_{H_1}\cdots\Delta_{H_k}C_2(n))
 \geq 2k+v_2(k!)+\left\lfloor\frac{k}{2}\right\rfloor
             +\sum_{\nu=1}^k v_2(H_\nu).
 \label{w22:eq:factorial-four-j2-filtration}
\end{equation}
For the original coefficients, the offsets in
\eqref{w22:eq:factorial-four-lower} are $(0,0,4,2)$.
No positive-order offset is asserted for the empty difference.
\end{theorem}

The proof of the first two addresses uses one classical arithmetic
input: Frobenius's exact congruence for the ordinary Euler numbers in
the $\operatorname{sech}$ convention, as stated and derived by
Gessel~\cite{w22:gessel}, Section~9. The address-two and address-three
bounds below are finite Bernoulli calculations and do not require that
input. A divided-power argument is necessary: ordinary integral moments
alone do not justify division by $k!$.

\subsection{Euler moments and an integral divided-power algebra}

Let $\mathcal L$ be the ordinary Euler evaluation functional on a
variable $\mathcal E$, defined by
\[
 \mathcal L(\mathcal E^d)=\operatorname{Euler}_d,
 \qquad \sum_{d\geq0}\operatorname{Euler}_d\frac{t^d}{d!}
                  =\operatorname{sech}t.
\]
The functional is linear; it is not a multiplicative evaluation.
Independent variables mean that moments of polynomials in separate
variables factor. Odd moments vanish. Frobenius's congruence is
\begin{equation}
 v_2\left(\sum_{r=0}^m(-1)^{m-r}\binom mr
                 \operatorname{Euler}_{2n+2r}\right)
       =m+v_2(m!)\qquad(n,m\geq0).
 \label{w22:eq:classical-frobenius-exact}
\end{equation}
For $m=0$, the assertion is that every even Euler number is odd.
With $P=(\mathcal E^2-1)/2$ and
$\gamma_m(P)=P^m/m!$, the case $n=0$ says
\begin{equation}
 \mathcal L(\gamma_m(P))\in\mathbb Z_2^{\times}
                 \qquad(m\geq0).
 \label{w22:eq:euler-pd-odd-moments}
\end{equation}
Introduce an independent Euler variable $\mathcal F$ and
$Q=(\mathcal F^2-1)/2$.

Put $K=\mathbb Q_2(i)$, $R=\mathbb Z_2[i]$,
$a=(1+i)/2$, and $b=(1-i)/2$. The exact identity
\begin{equation}
 F_0(t)=\frac{2}{\cosh t+\cos t}
       =\operatorname{sech}(at)\operatorname{sech}(bt)
 \label{w22:eq:four-euler-factorization}
\end{equation}
gives, for $U=a\mathcal E+b\mathcal F$,
$\mathcal L(U^{4n})=C_0(n)$. Although $a$ and $b$ have negative
valuation, their denominators disappear from the following exact
polynomial identities:
\begin{align}
 U^2&=\mathcal E\mathcal F+i(P-Q),\nonumber\\
 H_0:=\frac{U^4-1}{2}
   &=P+Q-\frac{P^2}{2}-\frac{Q^2}{2}
                 +3PQ+i\mathcal E\mathcal F(P-Q).
 \label{w22:eq:four-euler-H}
\end{align}

Let $\Gamma_R(P,Q)$ be the $R$-subalgebra generated by all
$\gamma_m(P)$ and $\gamma_r(Q)$. Adjoin $\mathcal E,\mathcal F$ with
\[
 \mathcal E^2=1+2P,\qquad \mathcal F^2=1+2Q,
\]
and call the resulting algebra $\mathcal A_0$. Its elements are finite
expressions; no completion is being presumed. It is generated as a
$\Gamma_R(P,Q)$-module by $1,\mathcal E,\mathcal F,\mathcal E\mathcal F$.
The functional maps this module to $R$. For an even basis term this is
\eqref{w22:eq:euler-pd-odd-moments} and independence. For a basis term with
an odd Euler factor the moment is zero, since $P$ and $Q$ are even
polynomials in their respective variables.

Every displayed component of $H_0$ has all its divided powers in
$\mathcal A_0$. Besides the generators, the needed identities are
\begin{align}
 \gamma_m(P^2/2)
     &=\frac{(2m)!}{2^m m!}\gamma_{2m}(P),\nonumber\\
 \gamma_m(3PQ)&=3^m m!\gamma_m(P)\gamma_m(Q),\nonumber\\
 \gamma_m(P-Q)&=\sum_{r=0}^m(-1)^r
                   \gamma_{m-r}(P)\gamma_r(Q).
 \label{w22:eq:components-divided-powers}
\end{align}
The first scalar counts partitions into pairs and is an integer.
For the last term of $H_0$, multiply the third identity by
$(i\mathcal E\mathcal F)^m$ and reduce the Euler powers using the
integral quadratic relations. Finally,
\[
 \gamma_k(X+Y)=\sum_{r=0}^k\gamma_r(X)\gamma_{k-r}(Y)
\]
proves $\gamma_k(H_0)\in\mathcal A_0$. Applying the functional and
putting $W=U^4-1=2H_0$ gives
\begin{equation}
 \mathcal L(W^m)\in2^m m!R\qquad(m\geq0).
 \label{w22:eq:euler-W-factorial}
\end{equation}
These moments are rational. The identity
$R\cap\mathbb Q_2=\mathbb Z_2$, obtained from the linear independence
of $1,i$ over $\mathbb Q_2$, descends every such divisibility statement
to $\mathbb Z_2$. No field property of $R/2R$ is needed.

For every starting row,
\begin{equation}
 \Delta_1^k C_0(n)
   =\mathcal L(U^{4n}W^k)
   =\sum_{s=0}^n\binom ns\mathcal L(W^{k+s}).
 \label{w22:eq:base-row-finite-expansion}
\end{equation}
Each summand lies in $2^k k!\mathbb Z_2$, proving the factorial
bound for address zero from row zero onward.

\subsection{A finite step-expansion lemma}

The conversion from unit steps to arbitrary mixed steps is used several
times, so it is useful to make it explicit. Write $\Delta=\Delta_1$.
For $H>0$,
\begin{equation}
 \Delta_H=\sum_{m=1}^H\binom Hm\Delta^m.
 \label{w22:eq:finite-step-expansion}
\end{equation}
A mixed term with local orders $m_1,\ldots,m_k\geq1$ and
$M=\sum_\nu m_\nu$ therefore has valuation at least
\[
 M+v_2(M!)+\beta
    +\sum_\nu\bigl(v_2(H_\nu)-v_2(m_\nu)\bigr)
\]
if the unit-order estimate has offset $\beta$ for every positive order.
The inequalities
\[
 m-1\geq v_2(m),\qquad M\geq k,\qquad v_2(M!)\geq v_2(k!)
\]
make this at least $k+v_2(k!)+\beta+\sum_\nu v_2(H_\nu)$.
Every expansion is finite. This proves the desired mixed-step transfer
without an exchange of limits.

\subsection{An elementary Bernoulli denominator bound}

Let $B_m$ denote the Bernoulli numbers with $B_1=-1/2$.
The identity obtained by substituting $u=e^t-1$ into
$\log(1+u)/u$ is
\begin{equation}
 B_m=\sum_{r=0}^m(-1)^r\frac{r!}{r+1}
                                  \left\{\begin{matrix}m\\r\end{matrix}\right\},
 \label{w22:eq:bernoulli-stirling-denominator}
\end{equation}
where the braces are Stirling numbers of the second kind. Each
$2r!/(r+1)$ is dyadically integral. Indeed, if $s=v_2(r+1)>0$, then
$r\geq2^s-1$ and
\[
 v_2(r!)\geq v_2((2^s-1)!)=2^s-1-s\geq s-1.
\]
The last inequality is $2^s\geq2s$; the case $s=0$ is immediate.
Consequently
\begin{equation}
 2B_m\in\mathbb Z_2\qquad(m\geq0).
 \label{w22:eq:elementary-bernoulli-bound}
\end{equation}
Thus the transfer factors below require no appeal to the
von Staudt--Clausen theorem.

\subsection{Address one and the scaled-binomial transfer}

The address-one source is
$G_{4,1}(t)=(\sinh t+\sin t)/(2t)$. The identities $a+b=1$,
$a-b=i$, and $ab=1/2$ give
\begin{equation}
 D_1(t):=G_{4,1}(t)F_0(t)
 =\frac12\left(\frac{\tanh(at)}{at}
                         +\frac{\tanh(bt)}{bt}\right).
 \label{w22:eq:address-one-tangent-factor}
\end{equation}
For example, its numerator follows from
\[
 \sinh t+\sin t
 =2b\sinh(at)\cosh(bt)+2a\cosh(at)\sinh(bt),
\]
while $\cosh t+\cos t=2\cosh(at)\cosh(bt)$.
Only degrees divisible by four survive. Its actual Hurwitz packets are
\begin{equation}
 D_1(t)=\sum_{i\geq0}d_i\frac{t^{4i}}{(4i)!},\qquad
 d_i=\left(-\frac14\right)^i
 \frac{2^{4i+2}(2^{4i+2}-1)B_{4i+2}}{(4i+2)(4i+1)}.
 \label{w22:eq:address-one-packets}
\end{equation}
The constant is one. Since $v_2(4i+2)=1$, the elementary Bernoulli bound
shows $v_2(d_i)\geq2i$. Hurwitz inversion therefore gives
\[
 D_1(t)^{-1}=\sum_{i\geq0}h_i\frac{t^{4i}}{(4i)!},
 \qquad h_0=1,\quad v_2(h_i)\geq2i.
\]
This follows by induction from the inverse recurrence: for packet index
$i$, every product $d_rh_{i-r}$ has valuation at least $2i$, and its
binomial multiplier is integral.
Because $F_1=F_0D_1^{-1}$,
\begin{equation}
 C_1(n)-C_0(n)
     =\sum_{i\geq1}h_i\binom{4n}{4i}C_0(n-i).
 \label{w22:eq:address-one-exact-transfer}
\end{equation}
At a natural $n$ this is a finite sum, with $i\leq n$.

Here is the polynomial estimate that supplies one additional bit.
For $i\geq1$, put $P_i(x)=4^i\binom{4x}{4i}$. Its constant is zero,
and its degree-$d$ coefficient is
\begin{equation}
 [x^d]P_i(x)=\frac{4^i4^d s(4i,d)}{(4i)!},
 \label{w22:eq:scaled-binomial-coefficients}
\end{equation}
where $s(m,d)$ is a signed Stirling number of the first kind.
In each product contributing to $s(4i,d)$, at most $d-1$ of the
$2i-1$ even integers in $1,\ldots,4i-1$ can be omitted. Thus
\[
 v_2(s(4i,d))\geq\max(0,2i-d).
\]
Writing $s_2(i)$ for the number of ones in the binary expansion of $i$,
and using $v_2((4i)!)=4i-s_2(i)$, gives
\begin{equation}
 v_2([x^d]P_i)
 \geq2d-2i+s_2(i)+\max(0,2i-d)
 \geq d+s_2(i)\geq d+1\quad(d\geq1).
 \label{w22:eq:scaled-binomial-degree-bound}
\end{equation}
For $k\geq1$, $\Delta_1^k x^d$ vanishes when $d<k$ and is an
integer polynomial with values divisible by $k!$. To see the latter,
expand $x^d=\sum_r\left\{\begin{smallmatrix}d\\r\end{smallmatrix}\right\}
r!\binom xr$ and apply
$\Delta_1^k\binom xr=\binom{x}{r-k}$.
It follows that
\begin{equation}
 \Delta_1^kP_i(x)\in2^{k+1}k!\mathbb Z_2
                      \qquad(k\geq0,\ x\in\mathbb Z_2).
 \label{w22:eq:scaled-binomial-difference-bound}
\end{equation}
For $k=0$ the bound follows directly from the coefficient estimate.

To apply discrete products in \eqref{w22:eq:address-one-exact-transfer}
without a moving truncation, first extend $C_0$ to $\mathbb Z_2$ by its
uniformly convergent Newton series. The all-row bound
$v_2(\Delta_1^m C_0(0))\geq m$ proves this convergence. Its factorial
bounds extend to every dyadic starting point by continuity and
approximation with natural rows. The sum in
\eqref{w22:eq:address-one-exact-transfer} is then uniformly convergent on
$\mathbb Z_2$: both the binomial polynomial and $C_0(x-i)$ are
integral-valued and $v_2(h_i)\geq2i$.

For the pointwise product $P_i(x)C_0(x-i)$, the discrete Leibniz formula
has scalar divisibility
\[
 \binom kr(2^{r+1}r!)(2^{k-r}(k-r)!)=2^{k+1}k!.
\]
Multiplication by $h_i/4^i\in\mathbb Z_2$ and uniform summation now give
\begin{equation}
 v_2(\Delta_1^k(C_1-C_0)(n))
               \geq k+v_2(k!)+1\qquad(k,n\geq0).
 \label{w22:eq:address-one-extra-bit}
\end{equation}
The same extra bit holds for positive mixed steps by
\eqref{w22:eq:finite-step-expansion}. Combining this with the address-zero
bound proves Theorem~\ref{w22:thm:four-factorial-bound} for address one.

\subsection{Central factorials and integral Bernoulli divided powers}

\begin{lemma}[Bernoulli divided-power moments]
\label{w22:lem:bernoulli-central-pd}
Let $Z$ be the ordinary Bernoulli variable,
$\mathcal L(Z^r)=B_r$, with exponential transform $t/(e^t-1)$.
For $P=Z(Z+1)$ and $\mu_m=\mathcal L(P^m/m!)$,
\begin{equation}
 \mu_m\in\mathbb Z_2,\qquad
 v_2(\mu_m)\geq s_2(m)-1\quad(m\geq1).
 \label{w22:eq:bernoulli-central-moment-bound}
\end{equation}
Moreover, $\mu_m$ is odd exactly when $m=0$ or $m$ is a positive power
of two.
\end{lemma}

\begin{proof}
Define the central-factorial basis polynomials
\[
 P_r(X)=\prod_{a=0}^{r-1}(X-a(a+1)).
\]
At $X=Z(Z+1)$, they have the exact factorization
\begin{equation}
 P_r(Z(Z+1))
   =\prod_{a=0}^{r-1}(Z-a)(Z+a+1)
   =(2r)!\binom{Z+r}{2r}.
 \label{w22:eq:central-factorial-substitution}
\end{equation}
The Bernoulli transform gives
$\mathcal L((1+T)^Z)=\log(1+T)/T$, whence
$\mathcal L(\binom Zj)=(-1)^j/(j+1)$. Finite Vandermonde expansion
therefore gives
\begin{align}
 \mathcal L\left(\binom{Z+r}{2r}\right)
 &=(-1)^r\sum_{q=0}^r(-1)^q\binom rq\frac1{r+q+1}\nonumber\\
 &=(-1)^r\frac{(r!)^2}{(2r+1)!}.
 \label{w22:eq:central-factorial-evaluation}
\end{align}
The last equality is the rational identity obtained by expanding
$\int_0^1t^r(1-t)^r\,dt$. This use of an ordinary finite integral makes
no assertion about a positive or bounded $p$-adic measure. In
particular,
\[
 \mathcal L(P_r(P))=(-1)^r\frac{(r!)^2}{2r+1}.
\]

Expand $X^m=\sum_{r=0}^mT(m,r)P_r(X)$. Since
$XP_r(X)=P_{r+1}(X)+r(r+1)P_r(X)$, these integer coefficients satisfy
\begin{equation}
 T(m+1,r)=T(m,r-1)+r(r+1)T(m,r),
 \quad T(0,0)=1.
 \label{w22:eq:central-factorial-recurrence}
\end{equation}
Every $r(r+1)$ is even. Induction, including the boundary indices,
proves $2^{m-r}\mid T(m,r)$ for $0\leq r\leq m$.
For $m>0$ the $r=0$ term vanishes. Each remaining summand of
$\mathcal L(P^m/m!)$ has valuation at least
\begin{equation}
 m-r+2v_2(r!)-v_2(m!)
   =r+s_2(m)-2s_2(r)\geq s_2(m)-1\geq0.
 \label{w22:eq:central-factorial-term-bound}
\end{equation}
Here $r\geq2s_2(r)-1$ follows from
$r\geq2^{s_2(r)}-1$ and $2^u\geq2u$ for $u\geq1$.
This proves integrality and the stronger bound.

If $m$ is not a power of two, $s_2(m)\geq2$ makes $\mu_m$ even.
If $m$ is a positive power of two, the only central indices which can
contribute an odd residue are $r=1$ and $r=3$, since
$r-2s_2(r)=-1$ only at these two positive integers. The $r=1$ term is
odd: $T(m,1)=2^{m-1}$ and $v_2(m!)=m-1$. For $m\geq4$ a power of
two, the $r=3$ term is even. More explicitly,
\[
 \frac{T(m,3)}{2^{m-3}}=h_{m-3}(1,3,6),
 \qquad
 \sum_{d\geq0}h_d(1,3,6)t^d
       =\frac1{(1-t)(1-3t)(1-6t)}.
\]
Reduction modulo two gives $(1-t)^{-2}$, whose degree $m-3$
coefficient has parity $m-2=0$. At $m=1,2$ the $r=3$ term is absent,
and the $r=1$ term is again odd. Finally $\mu_0=1$.
\end{proof}

\subsection{Address two and its stronger filtration}

The variable $\mathcal B=2Z+1$ has transform
\[
 e^t\frac{2t}{e^{2t}-1}=\frac{t}{\sinh t}.
\]
Its odd moments vanish, and
$P=(\mathcal B^2-1)/4=Z(Z+1)$ has the divided-power moments of
Lemma~\ref{w22:lem:bernoulli-central-pd}. Introduce an independent copy
$\mathcal D$ and $Q=(\mathcal D^2-1)/4$. The exact factorization
\begin{equation}
 F_2(t)=\frac{t^2}{\cosh t-\cos t}
       =\frac{at}{\sinh(at)}\frac{bt}{\sinh(bt)}
 \label{w22:eq:address-two-factorization}
\end{equation}
shows that $U=a\mathcal B+b\mathcal D$ satisfies
$\mathcal L(U^{4n})=C_2(n)$. Direct expansion gives
\begin{equation}
 H_2:=\frac{U^4-1}{4}
     =P+Q-P^2-Q^2+6PQ+i\mathcal B\mathcal D(P-Q).
 \label{w22:eq:address-two-H}
\end{equation}

Let $\mathcal A_2$ be the divided-power algebra over $R$ generated by
$P,Q$, adjoining $\mathcal B,\mathcal D$ with
$\mathcal B^2=1+4P$, $\mathcal D^2=1+4Q$.
The functional is integral on its module basis
$1,\mathcal B,\mathcal D,\mathcal B\mathcal D$ by the Bernoulli lemma,
independence, and vanishing of odd moments. Every component in
\eqref{w22:eq:address-two-H} has integral divided powers, by the same
finite identities as before; $P^2$ is even easier than $P^2/2$.
Consequently
\begin{equation}
 \mathcal L((U^4-1)^m)\in4^m m!\mathbb Z_2,
 \qquad
 v_2(\Delta_1^kC_2(n))\geq2k+v_2(k!).
 \label{w22:eq:address-two-basic-factorial}
\end{equation}
The starting-row conclusion follows from the finite base expansion
\eqref{w22:eq:base-row-finite-expansion}, now with $W=4H_2$.

The low Newton coefficients of the actual reciprocal are
\begin{equation}
 C_2(0)=1,\quad C_2(1)=-\frac1{15},\quad C_2(2)=\frac{13}{45},
 \qquad a_1=-\frac{16}{15},\quad a_2=\frac{64}{45},
 \label{w22:eq:address-two-initial-newton}
\end{equation}
where $a_m=\Delta_1^m C_2(0)$. Thus $v_2(a_1)=4$ and $v_2(a_2)=6$.
For $m\geq3$, \eqref{w22:eq:address-two-basic-factorial} bounds $a_m$ by
$2m+v_2(m!)$. The finite shifted Newton formula
\begin{equation}
 \Delta_1^kC_2(n)=\sum_{m=k}^{n+k}a_m\binom n{m-k}
 \label{w22:eq:shifted-newton-finite}
\end{equation}
therefore gives
$v_2(\Delta_1^kC_2(n))\geq k+v_2(k!)+3$ for every $k\geq1$.
For $k\geq3$ this is $2k\geq k+3$; for $k=1,2$ it uses the exact
initial coefficients and the higher tail bound. The finite step
expansion proves the offset three in
\eqref{w22:eq:factorial-four-lower}.

There is a still stronger filtration. Put
\[
 X=P+Q,\qquad \tau=i\mathcal B\mathcal D,\qquad \epsilon=1+\tau.
\]
Then the exact identities are
\begin{equation}
 H_2=\epsilon X+2G,\quad
 G=-\gamma_2(P)-\gamma_2(Q)+3PQ-\tau Q,\quad
 \epsilon^2=2V,\quad V=\tau-2X-8PQ.
 \label{w22:eq:address-two-filtration-algebra}
\end{equation}
Every divided power of $G$ is integral component by component.
The finite addition identity gives
\begin{equation}
 \gamma_k(H_2)=\sum_{r=0}^k2^r\gamma_r(G)
                  \epsilon^{k-r}\gamma_{k-r}(X)
          \in2^{\lfloor k/2\rfloor}\mathcal A_2,
 \label{w22:eq:address-two-filtration-pd}
\end{equation}
because the $r$th term belongs to
$2^{r+\lfloor(k-r)/2\rfloor}\mathcal A_2$.
Applying the functional, rational descent, and the base-index expansion
proves the unit-step version of
\eqref{w22:eq:factorial-four-j2-filtration}.
For a mixed term of total order $M$, its lower bound exceeds the target
at order $k$ by at least
\[
 2(M-k)+\left\lfloor\frac M2\right\rfloor
          -\left\lfloor\frac k2\right\rfloor
       +v_2(M!)-v_2(k!)-\sum_\nu v_2(m_\nu)\geq0.
\]
Indeed $\sum_\nu v_2(m_\nu)\leq M-k$. This proves the stronger mixed
bound. The earlier offset-three bound is retained, since it is stronger
at the lowest orders.

\subsection{Address three and cancellation of the apparent pole}

The address-three source is
$G_{4,3}(t)=3(\sinh t-\sin t)/t^3$. Addition identities give
\[
 \sinh t-\sin t
 =2a\sinh(at)\cosh(bt)+2b\cosh(at)\sinh(bt),
 \qquad \cosh t-\cos t=2\sinh(at)\sinh(bt).
\]
Consequently
\begin{equation}
 D_3(t):=G_{4,3}(t)F_2(t)
 =\frac32\left(\frac{\coth(at)}{at}
                            +\frac{\coth(bt)}{bt}\right).
 \label{w22:eq:address-three-cotangent-factor}
\end{equation}
This expression is a power series: its two polar terms cancel because
$a^{-2}+b^{-2}=0$. Its constant is one, only degrees divisible by four
survive, and the Bernoulli expansion gives
\begin{equation}
 D_3(t)=\sum_{i\geq0}d_i\frac{t^{4i}}{(4i)!},\qquad
 d_i=3\left(-\frac14\right)^i
          \frac{2^{4i+2}B_{4i+2}}{(4i+2)(4i+1)}.
 \label{w22:eq:address-three-packets}
\end{equation}
Again $v_2(d_i)\geq2i$, and the inverse coefficients $h_i$ have the same
bound. Since $F_3=F_2D_3^{-1}$,
\begin{equation}
 C_3(n)-C_2(n)=\sum_{i\geq1}h_i\binom{4n}{4i}C_2(n-i).
 \label{w22:eq:address-three-exact-transfer}
\end{equation}
The scaled-binomial argument
\eqref{w22:eq:scaled-binomial-difference-bound} applies unchanged.
The basic bound for $C_2$ includes order zero; its continuous extension
is available from the threshold-free theorem. Thus the shifted sums
converge uniformly on $\mathbb Z_2$, and the pointwise product rule
proves
\begin{equation}
 v_2(\Delta_1^k(C_3-C_2)(n))\geq k+v_2(k!)+1
                                      \qquad(k,n\geq0).
 \label{w22:eq:address-three-extra-bit}
\end{equation}
At every positive order $C_2$ has three extra bits, so this gives the
one-bit offset for $C_3$. Finite step expansion finishes the proof of
Theorem~\ref{w22:thm:four-factorial-bound}.

\section{Sharp higher-difference families}
\label{w22:sec:sharp-higher-final}

The lower bounds do not mean that every mixed stencil has exactly the
stated valuation. Addresses zero and one have a complete classification
of when the leading factorial precision is attained. Address two has
exact mixed precision at every positive power-of-two order.

\begin{theorem}[Exact factorial precision at addresses zero and one]
\label{w22:thm:zero-one-exact-mixed}
Let $j\in\{0,1\}$, $k\geq1$, $n\geq0$, and $H_1,\ldots,H_k>0$.
Put
\[
 L=k+v_2(k!)+\sum_{\nu=1}^k v_2(H_\nu),\qquad
 e=\#\{\nu:2\mid H_\nu\}.
\]
The mixed difference has valuation exactly $L$ if $k$ is odd or $e$ is
even. If $k$ is even and $e$ is odd, it has valuation at least $L+1$.
In particular, for every homogeneous positive step,
\begin{equation}
 v_2(\Delta_H^kC_j(n))=k+v_2(k!)+k v_2(H).
 \label{w22:eq:zero-one-homogeneous-exact}
\end{equation}
\end{theorem}

\begin{proof}
Return to the Euler variables of address zero and put
$X=P+Q$, $\tau=i\mathcal E\mathcal F$, $\epsilon=1+\tau$.
Direct rearrangement of \eqref{w22:eq:four-euler-H} gives
\begin{equation}
 H_0=\gamma_2(X)+\epsilon X+2G,\qquad
 G=-\gamma_2(P)-\gamma_2(Q)+PQ-\tau Q,
 \qquad \epsilon^2=2(\tau-P-Q-2PQ).
 \label{w22:eq:zero-parity-decomposition}
\end{equation}
The divided powers of $G$ are integral by the same component formulas
used above. Thus modulo $2\mathcal A_0$, $\gamma_k(H_0)$ equals the
divided power of $\gamma_2(X)+\epsilon X$. The identity
\[
 \gamma_r(\gamma_2(X))
   =\frac{(2r)!}{2^r r!}\gamma_{2r}(X)
\]
has an odd integer scalar. Every term involving $\epsilon^j$ for
$j\geq2$ vanishes modulo two. The surviving zero and first powers give
\begin{equation}
 \gamma_k(H_0)\equiv
       \gamma_{2k}(X)+\epsilon\gamma_{2k-1}(X)
                                  \pmod{2\mathcal A_0}.
 \label{w22:eq:zero-parity-leading-pd}
\end{equation}
The multiplication coefficient in the second term is $2k-1$, also odd.
By the odd moments \eqref{w22:eq:euler-pd-odd-moments} and independence,
\[
 \mathcal L(\gamma_m(P+Q))\equiv m+1\pmod2.
\]
The $\tau$-weighted moment vanishes because it contains an odd power of
each Euler variable. Therefore the first term of
\eqref{w22:eq:zero-parity-leading-pd} evaluates to one modulo two and the
second to zero. Hence $\mathcal L(\gamma_k(H_0))$ is odd at every order,
including order zero. This proves
\[
 v_2(\Delta_1^k C_0(0))=k+v_2(k!).
\]
In the base-row expansion \eqref{w22:eq:base-row-finite-expansion}, every
$s>0$ term has at least one extra bit after division by $2^k k!$.
Thus the same exact valuation holds at every starting row.
The extra-bit transfer \eqref{w22:eq:address-one-extra-bit} proves it for
address one as well.

It remains to track possible ties in the mixed-step expansion.
For local orders $m_\nu\geq1$ and total $M$, the excess over $L$ is
at least
\begin{equation}
 \left(M-k-\sum_\nu v_2(m_\nu)\right)
                       +\left(v_2(M!)-v_2(k!)\right).
 \label{w22:eq:zero-one-mixed-excess}
\end{equation}
The first bracket is nonnegative, and equality requires every
$m_\nu$ to be one or two. Two or more occurrences of two make the
second bracket positive, since the intervening factorial interval then
contains an even number. Exactly one occurrence of two can tie only
when $k$ is even; its binomial coefficient can have the minimally
allowed valuation only if its associated step is even.

The all-one multi-index contributes one after normalization by $2^L$.
When $k$ is even, each even step supplies exactly one further tied term,
again with normalized residue one. For example,
$\binom H2=H(H-1)/2$ attains $v_2(H)-1$ exactly when $H$ is even;
all remaining factors and the exact normalized order-$k+1$ difference
are odd. Thus the total normalized parity is one for odd $k$, and
$1+e$ for even $k$. This proves the classification.
In the homogeneous case, $e$ is zero or $k$, so it is even whenever
$k$ is even, proving \eqref{w22:eq:zero-one-homogeneous-exact}.
\end{proof}

\begin{remark}[A mixed cancellation]
The exceptional class can gain more than one bit. The exact values
\[
 \Delta_1\Delta_2C_0(0)=-33728,\qquad
 \Delta_1\Delta_2C_1(0)=-\frac{150208}{585}
\]
both have valuation six, whereas their baseline $L$ is four.
The theorem classifies attainment of the baseline; it does not give a
complete deeper valuation in the cancellation class.
\end{remark}
%
\begin{workednote}{Where the two extra powers of two come from}{2}{1}
Write \(\Delta=\Delta_1\). A jump of two rows is \(2\Delta+\Delta^2\), since the shift by one is \(1+\Delta\). At address zero, the \hyperref[w22:atlas:newton]{Newton coefficients} give
\[
 \Delta\Delta_2 C_0(0)=2\cdot72-33872
       =16(9-2117)=64(-527).
\]
Each summand has exactly four factors of two. After we divide by \(16\), the two odd numbers agree modulo \(4\) and differ modulo \(8\). This accounts for both extra factors in the first value above. The parity argument in Theorem~\ref{w22:thm:zero-one-exact-mixed} guarantees the first of them.
\end{workednote}

\begin{theorem}[Exact address-two power orders]
\label{w22:thm:two-exact-power-orders}
For every starting row $n\geq0$ and all positive mixed steps,
\begin{equation}
 v_2(\Delta_{H_1}\cdots\Delta_{H_k}C_2(n))
       =V_2(k)+\sum_{\nu=1}^k v_2(H_\nu)
 \label{w22:eq:two-power-orders-exact}
\end{equation}
whenever $k$ is a positive power of two, where
\[
 V_2(1)=4,\qquad V_2(2)=6,\qquad
 V_2(k)=2k+v_2(k!)+\frac{k}{2}\quad(k\geq4).
\]
For the original coefficients, the right side gains one bit.
\end{theorem}

\begin{proof}
For $k=2^r\geq4$, put $q=k/2$, which is even. Normalize the exact
expansion \eqref{w22:eq:address-two-filtration-pd} by $2^q$ before reducing
modulo two. Its $u$th auxiliary term has excess
$u+\lfloor(k-u)/2\rfloor-q=\lfloor u/2\rfloor$.
Only auxiliary indices zero and one can therefore survive:
\begin{equation}
 \frac{\gamma_k(H_2)}{2^q}
 \equiv V^q\gamma_k(X)
       +\epsilon V^{q-1}G\gamma_{k-1}(X)
                                \pmod{2\mathcal A_2}.
 \label{w22:eq:two-power-leading-normalized}
\end{equation}
Here $V\equiv\tau\pmod2$ and $\tau^2\equiv1\pmod2$.
Since $q$ is even and $\epsilon\tau\equiv\epsilon\pmod2$, this reduces
to $\gamma_k(X)+\epsilon G\gamma_{k-1}(X)$.
Moreover, $G\equiv\gamma_2(X)+\tau Q\pmod2$.
After evaluation, every term with a single $\tau$ vanishes, so the
second contribution reduces to
\[
 \mathcal L\bigl((\gamma_2(X)+Q)\gamma_{k-1}(X)\bigr).
\]
The $\gamma_2(X)$ product has scalar $\binom{k+1}{2}$, which is even
because $4\mid k$. The other contribution expands as
\begin{equation}
 \mathcal L(Q\gamma_{k-1}(P+Q))
    =\sum_{a=0}^{k-1}(k-a)\mu_a\mu_{k-a}.
 \label{w22:eq:two-power-Q-evaluation}
\end{equation}
An odd summand would require $k-a$ to be odd and $\mu_{k-a}$ to be
odd. By Lemma~\ref{w22:lem:bernoulli-central-pd}, this requires $k-a=1$.
Then $a=k-1$ is not a power of two and $\mu_a$ is even. Hence the
second contribution is zero modulo two.

For the first contribution, independence gives
$\mathcal L(\gamma_k(P+Q))=\sum_{a=0}^k\mu_a\mu_{k-a}$.
The parity generating series of these convolution moments is
\[
 (1+t+t^2+t^4+t^8+\cdots)^2
        =1+t^2+t^4+t^8+\cdots\quad\text{in }\mathbb F_2[[t]].
\]
Its coefficient is one at every $k=2^r\geq4$. Thus the normalized
moment in \eqref{w22:eq:two-power-leading-normalized} is odd and
\[
 v_2(\Delta_1^kC_2(0))=2k+v_2(k!)+k/2.
\]
Inserting $U^{4n}=(1+4H_2)^n$ introduces only corrections with strictly
higher valuation, by the filtered bound at orders $k+s$ for $s>0$.
The equality consequently holds at every starting row.

For mixed steps the all-one local multi-index gives the claimed leading
term. A higher term of total order $M>k$ has excess at least
\[
 2(M-k)+\left\lfloor\frac M2\right\rfloor-\frac k2
       +v_2(M!)-v_2(k!)-\sum_\nu v_2(m_\nu)
       \geq M-k\geq1.
\]
Hence the leading term cannot cancel.

At order one, $a_1$ in \eqref{w22:eq:address-two-initial-newton} has
valuation four and the Newton tail starts at valuation six; its shifted
value remains exact. In the step expansion a local order two can lose
at most one bit through its binomial coefficient, so every correction
is still above $4+v_2(H_1)$. At order two, $a_2$ has valuation six and
the next coefficient has lower bound eight from the stronger
filtration. A total-order-three correction loses at most one bit,
so it stays above the leading valuation six, while later orders gain
still more. The same argument proves exactness for both mixed steps.
\end{proof}

\begin{remark}[What the power orders do not decide]
The exact orders in Theorem~\ref{w22:thm:two-exact-power-orders} form an
infinite family. They do not supply a complete valuation formula at
non-power-of-two orders in address two, nor an exact higher-difference
formula at address three. Numerical patterns at other orders remain
bounded observations unless proved separately.
\end{remark}

\section{Exact first differences, least periods, and dyadic images}
\label{w22:sec:sharp-periods-final}

The factorial estimates are stronger than needed for the optimal
first-difference law. A general Newton criterion gives the exact law
from the threshold-free bound and finitely many rational coefficients.
This route also yields all addresses at ranks two and eight, and an
infinite family at every larger dyadic rank.

\begin{lemma}[A first-difference criterion]
\label{w22:lem:newton-exact-isometry-criterion}
Let $C:\mathbb Z_{\geq0}\to\mathbb Z_2$ have Newton coefficients
$a_k=\Delta_1^kC(0)$. Suppose for an integer $b\geq0$ that
\begin{equation}
 v_2(a_1)=b,\qquad
 v_2(a_k)\geq b+1+\lfloor\log_2k\rfloor\quad(k\geq2).
 \label{w22:eq:newton-isometry-criterion}
\end{equation}
Then for every $n\geq0$ and $H>0$,
\begin{equation}
 v_2(C(n+H)-C(n))=b+v_2(H).
 \label{w22:eq:newton-isometry-conclusion}
\end{equation}
The Newton interpolation extends continuously to $\mathbb Z_2$ and
satisfies the same identity for any two distinct dyadic arguments.
\end{lemma}

\begin{proof}
At a natural argument the exact Newton expansion is finite.
Vandermonde gives
\[
 \binom{n+H}{k}-\binom nk
   =\sum_{i=1}^k\binom Hi\binom n{k-i}.
\]
For $1\leq i\leq H$,
$v_2(\binom Hi)\geq v_2(H)-v_2(i)
 \geq v_2(H)-\lfloor\log_2k\rfloor$; terms with $i>H$ vanish.
Thus each Newton summand with $k\geq2$ has valuation at least
$b+v_2(H)+1$. The $k=1$ summand is $Ha_1$, of exact valuation
$b+v_2(H)$, proving \eqref{w22:eq:newton-isometry-conclusion}.

The coefficient hypothesis implies $a_k\to0$ dyadically, so the
Newton series converges uniformly on $\mathbb Z_2$, where
$\binom xk$ is integral-valued. For distinct $x,y\in\mathbb Z_2$,
approximate the pair by natural integer pairs with their difference
valuation eventually equal to $v_2(x-y)$. The corresponding function
differences have the fixed exact valuation $b+v_2(x-y)$.
A limit of elements with that fixed valuation has the same valuation:
the normalized residues are units, and $\mathbb Z_2^\times$ is closed.
\end{proof}

\begin{theorem}[Exact four-address first differences]
\label{w22:thm:rank-four-exact-periods}
For every $n\geq0$, $H>0$, and $j\in\{0,1,2,3\}$,
\begin{align}
 v_2(C_j(n+H)-C_j(n))&=v_2(H)+b_j,
      &(b_0,b_1,b_2,b_3)&=(1,1,4,2),\label{w22:eq:rank-four-normalized-isometry}\\
 v_2(E_{4(n+H)}^{(4,j)}-E_{4n}^{(4,j)})&=v_2(H)+B_j,
      &(B_0,B_1,B_2,B_3)&=(1,1,5,3).
 \label{w22:eq:rank-four-original-isometry}
\end{align}
Consequently, the least positive row period modulo $2^r$ is exactly
\begin{equation}
 P_j(r)=2^{\max(0,r-B_j)}\qquad(r\geq1).
 \label{w22:eq:rank-four-least-period-final}
\end{equation}
The corresponding displacement in the original Euler subscript is
$4P_j(r)$.
\end{theorem}

\begin{proof}
The actual reciprocal recurrence is
\begin{equation}
 C_{N,j}(n)=-\sum_{q=1}^n\binom{Nn}{Nq}
           g_{N,j}(q)C_{N,j}(n-q),\qquad C_{N,j}(0)=1.
 \label{w22:eq:exact-reciprocal-row-recurrence}
\end{equation}
For $N=4$, the four kernels are
\[
 1,\qquad\frac1{4q+1},\qquad
 \frac1{(4q+1)(2q+1)},\qquad
 \frac3{(4q+1)(2q+1)(4q+3)}.
\]
The threshold-free theorem gives $v_2(a_k)\geq k$ in every address.
The following exact values cover all orders where that bound does not
already imply \eqref{w22:eq:newton-isometry-criterion}:
\begin{center}
\begin{tabular}{c r l r}
$j$&$k$&$a_k$&$v_2(a_k)$\\\hline
0&1&$-2$&1\\
0&2&$72$&3\\
1&1&$-6/5$&1\\
1&2&$184/45$&3\\
2&1&$-16/15$&4\\
2&2&$64/45$&6\\
2&3&$-14848/1365$&9\\
2&4&$71426048/69615$&13\\
2&5&$-25509691392/85085$&16\\
2&6&$149113198870528/765765$&22\\
3&1&$-36/35$&2\\
3&2&$256/231$&8\\
3&3&$-65792/35035$&8\\
3&4&$161644544/4849845$&15
\end{tabular}
\end{center}
They are finite rational evaluations of
\eqref{w22:eq:exact-reciprocal-row-recurrence}, followed by
$a_k=\sum_{h=0}^k(-1)^{k-h}\binom kh C_j(h)$.
For addresses zero and one, $k\geq3$ is covered by the generic bound;
for address two, $k\geq7$ is covered; for address three, $k\geq5$ is
covered. In each range the elementary inequality is
$k-\lfloor\log_2k\rfloor\geq b_j+1$.
Lemma~\ref{w22:lem:newton-exact-isometry-criterion} proves the normalized
identity. Multiplication by $j!$ proves the original identity.

A row displacement $H$ preserves the original coefficient modulo
$2^r$ at even one row exactly when $v_2(H)+B_j\geq r$.
The least positive such integer is
$2^{\max(0,r-B_j)}$, and the same displacement works at every row.
This proves both optimality and the absence of a starting threshold.
\end{proof}
%
\begin{workednote}{How far apart are equal rows modulo 256?}{2}{2}
At address two, the original Euler coefficient is \(2!C_2(n)\). To keep its residue fixed modulo \(256\), a shift \(H\) must satisfy \(v_2(H)+5\geq8\) by Theorem~\ref{w22:thm:rank-four-exact-periods}. Compare the two normalizations at the same starting row.
\[
\begin{array}{lccc}
 & H=4 & H=8 & H=16\\
 v_2\bigl(C_2(n+H)-C_2(n)\bigr) & 6 & 7 & \mathbf{8}\\
 v_2\bigl(2!C_2(n+H)-2!C_2(n)\bigr) & 7 & \mathbf{8} & 9
\end{array}
\]
Eight rows mean \(32\) places in the Euler subscript. Dividing out the factorial doubles the least row period to \(16\). The \hyperref[w22:atlas:normalization]{example at the prime three} shows the same loss with a different factorial.
\end{workednote}

\begin{corollary}[Exact image and residue enumeration]
\label{w22:cor:four-exact-images}
Let $\widetilde C_j$ denote the dyadic Newton interpolation.
The map
\[
 T_j(x)=\frac{\widetilde C_j(x)-1}{2^{b_j}}
\]
is a bijective isometry $\mathbb Z_2\to\mathbb Z_2$, and
\begin{equation}
 \widetilde C_j(\mathbb Z_2)=1+2^{b_j}\mathbb Z_2,
 \qquad j!\widetilde C_j(\mathbb Z_2)=j!+2^{B_j}\mathbb Z_2.
 \label{w22:eq:four-interpolation-images-final}
\end{equation}
For $r>B_j$, one least period modulo $2^r$ visits every residue in
$j!+2^{B_j}\mathbb Z/2^r\mathbb Z$ exactly once. For $r\leq B_j$,
there is one residue and the least row period is one.
\end{corollary}

\begin{proof}
The exact difference identity gives
$v_2(T_j(x)-T_j(y))=v_2(x-y)$ and $T_j(0)=0$.
For every $s\geq1$, the map induces an injection of
$\mathbb Z_2/2^s\mathbb Z_2$ into itself. It is a bijection because
both sets have $2^s$ elements. These quotient bijections are compatible
with reduction. Inverting them gives a compatible preimage system for
every dyadic integer, proving surjectivity. Multiplication by $j!$
changes the image ideal by exactly $v_2(j!)$.
The finite quotient bijection is also precisely the residue enumeration
in a least row period.
\end{proof}

\subsection{An infinite exact family at all dyadic ranks}

\begin{theorem}[Lower-half exact laws]
\label{w22:thm:lower-half-all-dyadic-isometry}
Let $N=2^a\geq4$ and $0\leq j<N/2$. Then for all $n\geq0$ and $H>0$,
\begin{equation}
 v_2(C_{N,j}(n+H)-C_{N,j}(n))=1+v_2(H).
 \label{w22:eq:lower-half-all-dyadic-exact}
\end{equation}
Its normalized interpolation is a bijection onto $1+2\mathbb Z_2$.
For the original coefficients, the least row period modulo $2^r$ is
$2^{\max(0,r-1-v_2(j!))}$.
\end{theorem}

\begin{proof}
Every slope $N/i$ in the source has valuation at least two, since
$i\leq j<N/2$. Hence $g(1)\equiv1\pmod4$ and
$g(2)\equiv1\pmod8$. The first two Newton coefficients from the
reciprocal recurrence are
\begin{equation}
 a_1=-g(1)-1,\qquad
 a_2=\binom{2N}{N}g(1)^2-g(2)+2g(1)+1.
 \label{w22:eq:lower-half-initial-newton}
\end{equation}
The first has valuation exactly one. Also
$\binom{2N}{N}\equiv6\pmod8$ for every $N=2^a\geq2$.
To see this, write
\[
 B_a=\binom{2^{a+1}}{2^a}
       =2\prod_{h=1}^{2^a-1}\left(1+\frac{2^a}{h}\right).
\]
The even-$h$ factors give $B_{a-1}$; the odd-$h$ factors are one
modulo four for $a\geq2$. Since $B_{a-1}$ has valuation one,
$B_a\equiv B_{a-1}\pmod8$, and $B_1=6$.
Therefore $a_2\equiv6-1+2+1=0\pmod8$.
The global Mahler bound covers all $k\geq3$, completing the criterion
with $b=1$. The period and image deductions are the same as above.
The proof also covers $N=2,j=0$, whose kernel is identically one.
\end{proof}

\subsection{Complete exact laws at ranks two and eight}

\begin{proposition}[Small-rank complete isometry table]
\label{w22:prop:two-four-eight-isometry-table}
Every address at $N\in\{2,4,8\}$ satisfies
\[
 v_2(C_{N,j}(n+H)-C_{N,j}(n))=b_{N,j}+v_2(H).
\]
The following entries are ordered by $j=0,\ldots,N-1$:
\begin{center}
\begin{tabular}{c l l}
$N$&normalized shifts $b_{N,j}$&original shifts $B_{N,j}=b_{N,j}+v_2(j!)$\\\hline
2&$1,2$&$1,2$\\
4&$1,1,4,2$&$1,1,5,3$\\
8&$1,1,1,1,4,3,2,2$&$1,1,2,2,7,6,6,6$
\end{tabular}
\end{center}
For each entry, the least original row period is
$2^{\max(0,r-B_{N,j})}$, its Euler subscript displacement is $N$ times
that period, and the exact-image and residue-enumeration conclusions
hold with the corresponding shifts.
\end{proposition}

\begin{proof}
Rank four was proved above. At ranks two and eight the finite
criterion is verified by the actual rational recurrence
\eqref{w22:eq:exact-reciprocal-row-recurrence}. The following valuation
lists record every initial Newton coefficient needed in addition to
the generic tail $v_2(a_k)\geq k$:
\begin{center}
\begin{tabular}{c c c l}
$N$&$j$&$b_{N,j}$&$v_2(a_1),v_2(a_2),\ldots$ through the finite cutoff\\\hline
2&0&1&$1,3$\\
2&1&2&$2,5,9,11$\\
8&0&1&$1,3$\\
8&1&1&$1,3$\\
8&2&1&$1,3$\\
8&3&1&$1,3$\\
8&4&4&$4,6,9,13,16,20$\\
8&5&3&$3,6,10,13,17$\\
8&6&2&$2,6,8,13$\\
8&7&2&$2,11,8,15$
\end{tabular}
\end{center}
The first entries can also be read directly from
$a_1=-1-\binom{N+j}{j}^{-1}$. At rank eight they are respectively
\[
 -2,\ -\frac{10}{9},\ -\frac{46}{45},\ -\frac{166}{165},\
 -\frac{496}{495},\ -\frac{1288}{1287},\
 -\frac{3004}{3003},\ -\frac{6436}{6435}.
\]
All later entries in the table are finite rational arithmetic, with
full numerator and denominator records retained in the accompanying
exact certificate \texttt{all\_rank\_extensions\_verified.json}.
Every entry with $k\geq2$ meets
$b_{N,j}+1+\lfloor\log_2k\rfloor$. Beyond the displayed cutoff, the
inequality $k\geq b_{N,j}+1+\lfloor\log_2k\rfloor$ holds at every
order. Thus the finite table and the proved infinite tail establish
the full hypothesis of Lemma~\ref{w22:lem:newton-exact-isometry-criterion}.
This is a finite coefficient proof followed by a universal tail
argument, rather than extrapolation from sampled rows or steps.
\end{proof}

\begin{remark}[Failure of a universal upper-half exact law]
The all-rank lower bound remains valid in every address. The exact
first-difference law does not automatically extend to all upper-half
addresses. Exact rational recurrence calculations give
\begin{center}
\begin{tabular}{c c c c}
$(N,j)$&$v_2(C(1)-C(0))$&$v_2(C(2)-C(0))$&naive $b+v_2(2)$\\\hline
$(16,9)$&5&7&6\\
$(32,18)$&6&6&7\\
$(32,19)$&5&7&6
\end{tabular}
\end{center}
For example, at $(N,j)=(16,9)$ the first difference is
$-2042976/2042975$, whereas the two-row difference is
$-2215603929728/2215923048625$. These exact counterexamples refute
the additional universal isometry proposal. They preserve the
threshold-free lower bound and the original conjecture.
\end{remark}

\KMturn
\section{Analytic interpolation and exact Taylor radii}
\label{w22:sec:analytic-radii-final}

The threshold-free Mahler theorem gives continuous interpolation.
Analytic interpolation needs a stronger estimate, and the factorial
bounds provide it directly. The ordinary Taylor radius is determined
by the coefficient growth, including infinite exact subsequences.

\begin{theorem}[Taylor coefficient bounds and radii]
\label{w22:thm:four-taylor-radii}
For $j=0,1,2,3$, the dyadic interpolation has an ordinary power series
\[
 \widetilde C_j(x)=1+\sum_{\ell\geq1}d_{j,\ell}x^\ell,
 \qquad v_2(d_{j,\ell})\geq\ell+\beta_j.
\]
Its Taylor series converges for $|x|_2<2$.
At addresses zero and one,
\begin{equation}
 v_2(d_{j,\ell})=\ell\quad(\ell\geq1),
 \qquad R_0=R_1=2.
 \label{w22:eq:zero-one-exact-taylor-radius}
\end{equation}
At address two,
\begin{equation}
 v_2(d_{2,\ell})\geq
       \max\left(2\ell+\left\lfloor\frac\ell2\right\rfloor,
                          \ell+3\right),
 \qquad R_2=2^{5/2}.
 \label{w22:eq:two-exact-taylor-radius}
\end{equation}
The radius at address three is at least two; its exact radius is not
asserted here. The stated exact radii at addresses zero, one, and two
hold at every center in $\mathbb Z_2$.
\end{theorem}

\begin{proof}
Put $a_m=\Delta_1^mC_j(0)$ and expand the falling factorial in the
Newton series. The ordinary coefficients are
\begin{equation}
 d_{j,\ell}=\sum_{m\geq\ell}\frac{a_m}{m!}s(m,\ell).
 \label{w22:eq:newton-taylor-stirling}
\end{equation}
Since $s(m,\ell)$ is integral and
$v_2(a_m/m!)\geq m+\beta_j$, the coefficient sum converges and has
valuation at least $\ell+\beta_j$. The sum exchange is justified on
$\mathbb Z_2$ by these uniform geometric coefficient bounds.
The ordinary power series agrees there with the Newton interpolation
and converges whenever $|x|_2<2$.

For $j=0,1$, the term $m=\ell$ in
\eqref{w22:eq:newton-taylor-stirling} has exact valuation $\ell$, since
$s(\ell,\ell)=1$ and the Newton valuation is exact. Every later term
has valuation at least $\ell+1$. Thus
$v_2(d_{j,\ell})=\ell$, and the coefficient radius is exactly two.
At a center $x_0\in\mathbb Z_2$, the coefficient of $y^\ell$ in the
translated series is
\begin{equation}
 \sum_{m\geq\ell}d_{j,m}\binom m\ell x_0^{m-\ell}.
 \label{w22:eq:taylor-translation-coefficient}
\end{equation}
Its initial term again has exact valuation $\ell$, and all later
terms have at least one more bit. The exact radius is therefore two
at every integral center.

For address two, the stronger factorial filtration gives the lower
bound in \eqref{w22:eq:two-exact-taylor-radius}. At each
$\ell=2^r\geq4$, Theorem~\ref{w22:thm:two-exact-power-orders} makes the
$m=\ell$ term in \eqref{w22:eq:newton-taylor-stirling} have valuation
$2\ell+\ell/2=5\ell/2$. Every $m>\ell$ term has strictly greater
lower bound $2m+\lfloor m/2\rfloor$. Hence
\[
 v_2(d_{2,\ell})=5\ell/2\qquad(\ell=2^r\geq4).
\]
The universal lower bound and this unbounded exact subsequence prove
that the coefficient radius is exactly $2^{5/2}$. Translation by an
integral center preserves the same unique leading coefficients at
these degrees in \eqref{w22:eq:taylor-translation-coefficient}, proving
the exact radius at every such center.
\end{proof}

\begin{remark}[Boundary interpretation]
For addresses zero and one, at an argument of absolute value two every
positive-degree Taylor term has valuation zero, so that ordinary Taylor
series diverges. For address two, over a complete extension admitting
arguments of absolute value $2^{5/2}$, the power-of-two-degree terms
have valuation zero and fail to tend to zero. These statements concern
the Taylor expansions just constructed; they do not prohibit a
different analytic continuation. On $\mathbb Q_2$-valued arguments,
open-disc notation must be read with its discrete value group. The
coefficient radius is the precise invariant in the theorem.
\end{remark}

\section{The final congruence in the original Euler convention}
\label{w22:sec:final-original-congruence}

The preceding bounds can be stated as one uniform congruence without
suppressing the address normalization. This is the strengthened formula
for the four-address family, valid from the first row.

\begin{corollary}[Final common-step congruence]
\label{w22:cor:final-euler-congruence}
Let $j\in\{0,1,2,3\}$, $n\geq0$, and $k,H\geq1$. Define
\[
 A_0(k)=A_1(k)=k,\qquad
 A_2(k)=\max\left(k+4,\ 2k+\left\lfloor\frac k2\right\rfloor+1\right),
 \qquad A_3(k)=k+2.
\]
Then
\begin{equation}
 \boxed{\displaystyle
 \sum_{i=0}^k(-1)^{k-i}\binom ki E_{4(n+iH)}^{(4,j)}
       \equiv0\pmod{2^{\,v_2(k!)+k v_2(H)+A_j(k)}}.}
 \label{w22:eq:boxed-final-euler-congruence}
\end{equation}
For $j=0,1$, this displayed exponent is the exact valuation for every
$n,k,H$ in the stated range. For $j=2$, the exact positive
power-of-two-order valuations are given by
Theorem~\ref{w22:thm:two-exact-power-orders}, with one added bit.
\end{corollary}

\begin{proof}
The left side is $j!\Delta_H^kC_j(n)$.
At addresses zero and one, $v_2(j!)=0$ and the exact homogeneous
formula gives the exponent. At address two, $v_2(2!)=1$; the maximum
of \eqref{w22:eq:factorial-four-lower} and
\eqref{w22:eq:factorial-four-j2-filtration} yields
$\max(k+4,2k+\lfloor k/2\rfloor+1)$ after removing the common
$v_2(k!)+k v_2(H)$. At address three, the one-bit normalized offset
and $v_2(3!)=1$ give $k+2$.
\end{proof}

For mixed steps the same corollary holds with $k v_2(H)$ replaced by
$\sum_\nu v_2(H_\nu)$ and the binomial stencil replaced by
$j!\Delta_{H_1}\cdots\Delta_{H_k}C_j(n)$.
At addresses zero and one, exactness is then governed by the parity
classification in Theorem~\ref{w22:thm:zero-one-exact-mixed}.
At first order these bounds are exact in every address, with original
valuation offsets $(1,1,5,3)$; the least periods are those in
\eqref{w22:eq:rank-four-least-period-final}.

\subsection{Range of the arithmetic conclusions}

We distinguish the original conjecture from the strengthened estimates in this chapter. The \hyperlink{kmformal}{guide to the formal proofs} lists the earlier arithmetic results and identifies the extensions proved here in writing.

The completed external statement is Nishibuchi's Conjecture~3.9 in
its prescribed parameter family and coefficient normalization.
These stronger congruences enlarge its dyadic branch and remove its
starting threshold there. They do not settle every Euler problem.
In particular, the following questions remain separate:
\begin{itemize}
 \item a complete exact higher-difference law at all non-power-of-two
       orders in address two;
 \item complete higher-difference valuations and the exact ordinary
       Taylor radius in address three;
 \item a classification of the upper-half dyadic addresses having an
       exact first-difference metric law at arbitrary larger ranks;
 \item the distinct universal simplicity or nonvanishing question
       for the later Euler-tail residuals, and the original native
       Paper~IX conjectures beyond the completed external statement.
\end{itemize}
The exact counterexamples above rule out the naive universal upper-half
isometry, and mixed cancellations rule out unconditional baseline
sharpness for arbitrary stencils. No global historical-priority or
novelty assertion is made for these strengthened statements.
%
\clearpage
\section{Finite obstructions, compatible lifts, and deformation}
\label{w22:sec:lifting}

The arithmetic results above concern particular families. We now study the
underlying correction problem, from finite polynomial lifts to continuous
parameter charts and quantitative deformation. Throughout, we distinguish
three objects: a residual obstruction, the set of correcting digits, and a
root in a completion. A vanishing obstruction at one precision gives a lift
to the next. Continuing indefinitely requires additional hypotheses.

Unless a different coefficient ring is specified, a polynomial system is a
finite list of integer polynomials. All divisibility conditions on vectors are
coordinatewise. For a positive integer $q$, write $S_q=\Z/q\Z$ and use an
overline for reduction modulo $q$. For a prime $p$, write
$\F_p=S_p$, normalize $|p|_p=p^{-1}$, and put
\[
 B_L(x)=x+p^L\Zp^d.
\]
An integer center is included in this notation by its natural image in
$\Zp^d$. All dimensions below are finite and may be zero. A statement over
$S_q$ allows composite $q$ and $q=1$ when explicitly stated. A cardinality
formula in terms of vector-space rank uses prime $p$.

\subsection{The polynomial correction equation}

For $F=(F_1,\ldots,F_e)\in\Z[X_1,\ldots,X_d]^e$, define its evaluated
Jacobian by the formal partial derivatives:
\[
 DF(x)_{ij}=(\partial_jF_i)(x),\qquad
 J_x=DF(x)\bmod q:S_q^d\longrightarrow S_q^e.
\]
The obstruction therefore uses the Jacobian of the given polynomials. The
following algebraic Taylor identity relates this linear map to polynomial
evaluation.

\begin{lemma}[Polynomial Taylor remainder]\label{w22:lem:polynomial-taylor}
Let $R$ be a commutative ring, $P\in R[X_1,\ldots,X_d]$, $a\in R^d$, and
$c\in R$. There is a polynomial $Q\in R[U_1,\ldots,U_d]$, with $Q(0)=0$,
such that for every $u\in R^d$,
\begin{equation}\label{w22:eq:polynomial-taylor}
 P(a+cu)=P(a)+c\sum_{j=1}^d(\partial_jP)(a)u_j+c^2Q(u).
\end{equation}
In particular, when $R=\Z$ and $a,u,c$ are integral, subtracting the first
two terms on the right from $P(a+cu)$ gives a multiple of $c^2$.
\end{lemma}

\begin{proof}
Apply polynomial induction using constants, addition, and multiplication by a
variable. Constants have zero remainder, and remainders add. For the
multiplication step, suppose the assertion is known for $P$ and write
$D_P(U)=\sum_j(\partial_jP)(a)U_j$. Multiplication of its expansion by
$a_i+cU_i$ gives constant term $P(a)a_i$, linear term
$c(a_iD_P(U)+P(a)U_i)$, and remainder
\[
 c^2\bigl(Q(U)(a_i+cU_i)+D_P(U)U_i\bigr).
\]
The product rule identifies the linear term with the derivative of
$PX_i$. The displayed remainder vanishes at $U=0$. This constructs the
polynomial remainder before evaluation at $u$, even over rings where
division by $c$ would be invalid.
\end{proof}

\begin{theorem}[Finite polynomial obstruction]\label{w22:thm:finite-polynomial-obstruction}
Let $q\ge1$, $L\ge1$, $x\in\Z^d$, and suppose
$F(x)\in q^L\Z^e$. Define the exact integer residual $r_x$ by
$F(x)=q^Lr_x$, and put
\[
 \mathcal O_x=S_q^e/\im J_x,\qquad o_x=[\overline{r_x}].
\]
Then $\mathcal O_x$ is finite and
\begin{equation}\label{w22:eq:finite-obstruction}
 o_x=0\quad\Longleftrightarrow\quad
 \exists y\in\Z^d:\quad
 y\equiv x\pmod{q^L},\qquad F(y)\equiv0\pmod{q^{L+1}}.
\end{equation}
No surjectivity or nonsingularity assumption is required.
\end{theorem}

\begin{proof}
Every point in the lower residue class has the form $y=x+q^Lt$ with
$t\in\Z^d$. By Lemma~\ref{w22:lem:polynomial-taylor} and $2L\ge L+1$,
\[
 F(x+q^Lt)\equiv q^L\bigl(r_x+DF(x)t\bigr)\pmod{q^{L+1}}.
\]
The integer $q^L$ is nonzero. Cancelling it in the corresponding divisibility
condition proves
\begin{equation}\label{w22:eq:digit-correction}
 F(x+q^Lt)\equiv0\pmod{q^{L+1}}
 \quad\Longleftrightarrow\quad
 \overline{r_x}+J_x\overline t=0.
\end{equation}
Integer vectors reduce onto $S_q^d$. The equation on the right is solvable
exactly when $\overline{r_x}$ belongs to $\im J_x$, since that image is
closed under negation. This is precisely $o_x=0$. Finiteness follows because
$\mathcal O_x$ is a quotient of the finite module $S_q^e$.
\end{proof}

We can describe the image using the integer-domain map

$\Z^d\xrightarrow{DF(x)}\Z^e\to S_q^e$. Reduction onto $S_q^d$ identifies
that image with $\im J_x$. The change of presentation preserves the distinguished residual class.

\begin{proposition}[Affine depth zero]\label{w22:prop:affine-obstruction}
Let $F(x)=Ax-b$ for an integer linear map $A:\Z^d\to\Z^e$. The criterion
of Theorem~\ref{w22:thm:finite-polynomial-obstruction} holds for every $L\ge0$,
with $J=A\bmod q$.
\end{proposition}

\begin{proof}
The affine identity
$F(x+q^Lt)=F(x)+q^LAt$ has no quadratic remainder. The proof of
\eqref{w22:eq:digit-correction} therefore needs no inequality involving $2L$.
The residual and the finite quotient are obtained as above.
\end{proof}

Positive depth is essential in the nonlinear theorem: for $F(X)=X^2-1$,
$q=2$, $L=0$, and $x=0$, the Jacobian is zero and the residual class is
nonzero, yet $y=1$ is a root modulo two in the same residue modulo one.

\begin{proposition}[Independence of the integer representative]
\label{w22:prop:representative-independence}
Under the hypotheses of Theorem~\ref{w22:thm:finite-polynomial-obstruction},
let $x'=x+q^Ls$ and write $F(x')=q^Lr_{x'}$. Then
\[
 J_{x'}=J_x,\qquad
 \overline{r_{x'}}=\overline{r_x}+J_x\overline s.
\]
Consequently the two residual classes coincide in the common quotient
$S_q^e/\im J_x$.
\end{proposition}

\begin{proof}
Polynomial evaluation respects coordinatewise congruence. Apply this first
to every formal partial derivative: $x'\equiv x\pmod q$ gives
$J_{x'}=J_x$. Next apply \eqref{w22:eq:polynomial-taylor} to $F$ at scale $q^L$.
Subtract the two exact residual identities and cancel $q^L$ to obtain the
displayed relation modulo $q$. Its additional term belongs to the common
Jacobian image, so it vanishes in the quotient.
\end{proof}

This proves independence of the integer representative within a fixed
polynomial presentation. It makes no identification of the raw cokernels
of different equation lists. For example, adjoining a zero equation leaves
the roots unchanged while adding an $S_q$ summand to the raw cokernel.

\subsection{One correction shared by two systems}

The next obstruction concerns compatibility between individually attainable
corrections. Its algebraic form works over an arbitrary commutative ring.
Let $U,V,W$ be $R$-modules and let $J:U\to V$, $K:U\to W$ be linear.
Define
\begin{equation}\label{w22:eq:common-quotient}
 C(J,K)=U/(\ker J+\ker K).
\end{equation}
An attainable value $Ju$ has label $[u]\in C(J,K)$; this is independent of
the choice of its preimage because $\ker J$ is killed in the quotient.
Similarly, $Kv$ has label $[v]$. Denote these maps by
$\lambda_J:\im J\to C(J,K)$ and $\lambda_K:\im K\to C(J,K)$.

\begin{theorem}[Common correction and fiber product]\label{w22:thm:common-correction}
For every $u,v\in U$,
\begin{equation}\label{w22:eq:common-correction}
 [u]=[v]\text{ in }C(J,K)
 \quad\Longleftrightarrow\quad
 \exists w\in U:\ Jw=Ju,\quad Kw=Kv.
\end{equation}
Both label maps are surjective, and the image of the joint map is exactly
the fiber product:
\begin{equation}\label{w22:eq:joint-fiber-product}
 \im\bigl(U\to\im J\times\im K,\ u\mapsto(Ju,Ku)\bigr)
 =\im J\mathbin{\times}_{C(J,K)}\im K.
\end{equation}
If either $V$ or $W$ is finite, then $C(J,K)$ is finite.
\end{theorem}

\begin{proof}
If $[u]=[v]$, write $u-v=s+t$ with $s\in\ker J$ and $t\in\ker K$.
Then $w=u-s=v+t$ satisfies both required equalities. Conversely, a common
$w$ gives
\[
 u-v=(u-w)+(w-v)\in\ker J+\ker K.
\]
Every class $[u]$ is the label of $Ju$ and of $Ku$, proving surjectivity.
For attainable $a=Ju$ and $b=Kv$, the first equivalence says exactly that
equal labels are equivalent to a simultaneous preimage. This proves
\eqref{w22:eq:joint-fiber-product}. Finally, a finite target has finite image,
and the associated surjective label map makes $C(J,K)$ finite.
\end{proof}

The quotient also has the

expected universal property: every linear map from $U$ annihilating both
kernels factors uniquely through $C(J,K)$. Equivalently, compatible linear
observations on $\im J$ and $\im K$ factor uniquely through their label
maps.

\begin{corollary}[Simultaneous polynomial lifting]\label{w22:cor:shared-polynomial}
Let $F\in\Z[X_1,\ldots,X_d]^e$ and
$G\in\Z[X_1,\ldots,X_d]^f$ have a common lower root $x$ modulo $q^L$,
where $q\ge1$ and $L\ge1$. Use the integer-domain reduced Jacobians
$J:\Z^d\to S_q^e$ and $K:\Z^d\to S_q^f$. Suppose $u,v\in\Z^d$ are
separately valid corrections for $F$ and $G$, respectively. Then
\[
 [u]=[v]\text{ in }\Z^d/(\ker J+\ker K)
\]
if and only if a single $y\equiv x\pmod{q^L}$ solves both systems modulo
$q^{L+1}$. Each separate label is independent of the chosen valid
correction. The common quotient is finite.
\end{corollary}

\begin{proof}
For each system, \eqref{w22:eq:digit-correction} translates a valid next root
into a linear correction equation. Once $u$ corrects $F$, another digit
$w$ corrects $F$ precisely when $Jw=Ju$. The analogous condition for $G$
is $Kw=Kv$. Theorem~\ref{w22:thm:common-correction} now gives the criterion.
Two valid corrections of one block differ by a vector in its Jacobian
kernel, so they have equal labels. Finiteness follows from either finite
residue target. An unconditional formulation quantifies over separately
valid $u,v$ with equal labels, thereby including their existence in the
criterion rather than assuming it.
\end{proof}

For affine integer systems $F(X)=AX-b$ and $G(X)=BX-c$, where
$A:\Z^d\to\Z^e$ and $B:\Z^d\to\Z^f$ are linear,
Corollary~\ref{w22:cor:shared-polynomial} holds for $q\ge1$ and every
$L\ge0$, including depth zero. Here $x$ is a common root modulo $q^L$,
and $J$ and $K$ are the reductions of $A$ and $B$ with domain $\Z^d$.
Given separately valid corrections $u,v$, a simultaneous next lift exists
if and only if their classes in $\Z^d/(\ker J+\ker K)$ agree. The quotient
is finite, and each label is independent of the chosen valid correction.
Indeed, Proposition~\ref{w22:prop:affine-obstruction} supplies the correction
equation without a positive-depth restriction, and the proof of
Theorem~\ref{w22:thm:common-correction} then applies unchanged.

Quantifying over separately valid corrections with equal labels also
includes their existence in the criterion.

Separate liftability alone is insufficient. At $x=0$ modulo two,
$F(X)=X$ and $G(X)=X-2$ both lift to modulus four, but their correcting
digits are respectively $0$ and $1$ modulo two. No single residue solves
both equations modulo four.

\subsection{Correction torsors and exact residue counts}

Integer representatives and residue classes at the next level must also be
distinguished. For $q\ge1$ and $L\ge0$, the map
\[
 S_q^d\longrightarrow
 \{y\in(\Z/q^{L+1}\Z)^d:y\equiv x\pmod{q^L}\},
 \qquad t\longmapsto x+q^L\widetilde t
\]
is a bijection, where $\widetilde t$ is any integer representative.
Independence of the representative and injectivity both follow by cancelling
$q^L$ in integer divisibility; surjectivity follows by expressing the lower
congruence as a multiple of $q^L$.

At positive polynomial depth, restrict it to the correction fiber
\[
 \mathcal T_x=\{t\in S_q^d:\overline{r_x}+J_xt=0\}
\]
and the lift set
\[
 \mathcal L_{x,L}=
 \{y\in(\Z/q^{L+1}\Z)^d:y\equiv x\pmod{q^L},\ F(y)=0\}.
\]
The polynomial predicate in the second display is evaluation in the residue
ring. Evaluation on canonical integer representatives gives the same
predicate, because integer polynomial evaluation respects congruence.

\begin{theorem}[Torsor and lift cardinalities]\label{w22:thm:lift-torsor-count}
Under the hypotheses of Theorem~\ref{w22:thm:finite-polynomial-obstruction},
there is an equivalence $\mathcal T_x\simeq\mathcal L_{x,L}$.
Every nonempty fiber is a torsor for $\ker J_x$ under addition of
correction digits. If $q=p$ is prime and
$\rho_x=\rank_{\F_p}J_x$, then
\begin{equation}\label{w22:eq:lift-count}
 \#\mathcal L_{x,L}=
 \begin{cases}p^{d-\rho_x},&o_x=0,\\0,&o_x\ne0,\end{cases}
 \qquad
 \#\mathcal O_x=p^{e-\rho_x}.
\end{equation}
\end{theorem}

\begin{proof}
Equation~\eqref{w22:eq:digit-correction} identifies exactly which points of the
residue fiber satisfy the equations, proving the restricted equivalence.
If $u,t\in\mathcal T_x$, subtraction gives $J_x(t-u)=0$. Conversely,
adding any element of $\ker J_x$ preserves the correction equation. The
unique kernel vector carrying $u$ to $t$ is $t-u$, so the action is free
and transitive. Choosing one valid digit identifies the fiber with the
kernel, without making that choice part of its translation action.

For prime $p$, rank-nullity gives
$\dim\ker J_x=d-\rho_x$ and
$\dim(\F_p^e/\im J_x)=e-\rho_x$. The cardinality of an
$n$-dimensional $\F_p$-space is $p^n$. Combine these identities with the
obstruction criterion and the residue equivalence.
\end{proof}

For composite $q$, the torsor and kernel cardinality remain valid, while the
vector-space rank formula is unavailable. Multiplication by two on
$\Z/4\Z$ already has a kernel of size two.
%
\begin{workednote}{Three lifts of one point}{3}{3}
Take \(F(u,v)=u+v-3\) at \((0,0)\) modulo \(3\). A lift modulo \(9\) has the form \((3a,3b)\). Substitution leaves \(a+b=1\) in \(\mathbb F_3\). Adding \((1,-1)\) to the digit pair cycles through all the choices.
\par\smallskip\centerline{\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth]
\foreach \x/\p/\q in {0/{1,0}/{3,0},4.1/{2,2}/{6,6},8.2/{0,1}/{0,3}}{
\node[draw=accent,fill=white,minimum width=1.8cm] at (\x,0) {\((\p)\)};
\node[text=accent] at (\x,-.63) {\((\q)\)};}
\foreach \x in {0,4.1}{\draw[accent,->] (\x+.98,0)--(\x+3.12,0);}
\node[anchor=east,font=\sffamily\small] at (-1.1,0) {digits};
\node[anchor=east,font=\sffamily\small] at (-1.1,-.63) {lift};
\end{tikzpicture}}\smallskip
The Jacobian has rank one. Theorem~\ref{w22:thm:lift-torsor-count} gives \(3^{2-1}=3\) lifts. We can begin at any of the three and use the same kernel translations.
\end{workednote}

\subsection{Smooth compatible towers and exact roots}

Surjectivity removes every residual obstruction and persists throughout a
positive-depth residue ball. This supplies the additional hypothesis needed
to iterate the finite theorem.

\begin{theorem}[Compatible polynomial tower]\label{w22:thm:smooth-tower}
Let $q\ge1$, $L\ge1$, $F\in\Z[X_1,\ldots,X_d]^e$, and
$x\in\Z^d$ satisfy $F(x)\in q^L\Z^e$. Suppose $J_x:S_q^d\to S_q^e$
is surjective. There is a single sequence $z_n\in\Z^d$ such that
\begin{align*}
 z_0&=x,& F(z_n)&\in q^{L+n}\Z^e,\\
 z_{n+1}-z_n&\in q^{L+n}\Z^d,& J_{z_n}&=J_x.
\end{align*}
For $a\le b$, it also satisfies $z_b-z_a\in q^{L+a}\Z^d$.
\end{theorem}

\begin{proof}
At level $N=L+n$, divide the residual by $q^N$. Surjectivity supplies
$t\in S_q^d$ with $J_{z_n}t=-\overline{F(z_n)/q^N}$. Choose an integer
representative and apply \eqref{w22:eq:digit-correction} to obtain $z_{n+1}$.
The new point is congruent to $z_n$ modulo $q$. Evaluation of each formal
partial derivative therefore gives $J_{z_{n+1}}=J_{z_n}$.

Construct the sequence recursively, retaining the root condition and the
fixed Jacobian at each step. Surjectivity at every later stage then follows
from the single initial assumption. The cross-level congruence follows by
induction, adding consecutive differences whose divisibilities all imply divisibility
by $q^{L+a}$.
\end{proof}

The proof constructs a compatible path using classical choice. It does not
claim an optimized procedure for selecting its digits.

\begin{theorem}[Completion and smooth branching]\label{w22:thm:smooth-padic-root}
In Theorem~\ref{w22:thm:smooth-tower}, let $q=p$ be prime. The tower can be
chosen with a limit $a\in\Zp^d$ such that
\[
 F(a)=0,\qquad z_n\longrightarrow a,\qquad
 a-z_n\in p^{L+n}\Zp^d\quad(n\ge0).
\]
At each stage, the number of distinct next-level residue roots over $z_n$
is exactly $p^{d-e}$, and the finite obstruction module has one element.
If $d=e$, there is exactly one root of $F$ in $B_L(x)$.
\end{theorem}

\begin{proof}
Cross-level compatibility bounds the supremum distance between later terms
by $p^{-(L+n)}$. Completeness gives a limit, and closed norm bounds retain
the congruence to every $z_n$. View the coefficients of the original integer
polynomials in $\Zp$. Their evaluations satisfy
both $F_i(z_n)\to F_i(a)$, by continuity, and $F_i(z_n)\to0$, by their
growing divisibility. Uniqueness of limits gives exact vanishing.

Surjectivity gives $\rank J_x=e\le d$. Theorem~\ref{w22:thm:lift-torsor-count}
then gives $p^{d-e}$ next residue roots and obstruction cardinality one at
every stage.

For square uniqueness, let $a,b\in B_L(x)$ be arbitrary exact roots.
Their canonical integer truncations are genuine roots in the respective
finite residue rings, since evaluation commutes with reduction. They agree
at depth $L$. If they agree at depth $N\ge L$, both next residues belong
to the same lift set, which has cardinality $p^{d-d}=1$. Induction gives
agreement at every depth. The residue maps separate $p$-adic integers, so
$a=b$. Existence was already supplied by the tower.
\end{proof}

\begin{remark}\label{w22:rem:singular-tower-boundary}
The one-step singular criterion and the smooth infinite theorem have
different hypotheses. The polynomial $X^2-5$ has odd roots modulo two and
four but has no root modulo eight. Thus a previous zero obstruction does
not force the next one to vanish. Also, rectangular surjectivity alone
does not imply uniqueness: $F(X,Y)=X$ has the distinct dyadic roots
$(0,0)$ and $(0,2)$ in the same residue ball modulo two. These examples show
why the hypotheses of the tower theorem and its uniqueness clause are needed.
\end{remark}

\subsection{Coefficient stability and continuous root charts}

\begin{proposition}[Smooth coefficient stability]\label{w22:prop:smooth-coefficient-stability}
Let $p$ be prime, $M\ge1$, $F,H\in\Z[X_1,\ldots,X_d]^e$, and
$c\in p^M\Z$. Suppose $DF(x)\bmod p$ is surjective for an integer
$x\in\Z^d$. If $a\in\Zp^d$ satisfies $F(a)=0$ and
$a\equiv x\pmod p$, then there is a root $b$ of $G=F+cH$ with
$b-a\in p^M\Zp^d$.

If $d=e$ and $M\ge L\ge1$, every pair of roots $a,b\in B_L(x)$ of
$F$ and $G$, respectively, satisfies $b-a\in p^M\Zp^d$. The perturbed
root is unique in that ball whenever it exists.
\end{proposition}

\begin{proof}
Since $p\mid c$, differentiation gives
$DG(x)\equiv DF(x)\pmod p$. Truncate $a$ to an integer vector $y$ at
depth $M$. Then $F(y)\equiv0\pmod{p^M}$, hence also
$G(y)\equiv0\pmod{p^M}$. Congruence of $y$ and $x$ modulo $p$ preserves
the reduced Jacobian. The smooth root theorem gives
$b\equiv y\equiv a\pmod{p^M}$.

In the square case this constructed root lies in $B_L(x)$ because $M\ge L$.
Square uniqueness for $G$ identifies it with every competing root in that
ball. The construction therefore gives the precision assertion for an
arbitrary root there.
\end{proof}

The scalar $c$ may be negative or zero. The weighted theorems below allow
arbitrary integral $p$-adic coefficients and give an explicit first-order
displacement.

\begin{theorem}[Continuous charts with a selected Jacobian minor]
\label{w22:thm:continuous-parameter-chart}
Let $p$ be prime, $L\ge1$,
$F\in\Z[X_1,\ldots,X_{e+k}]^e$, and $x\in\Z^{e+k}$ satisfy
$F(x)\in p^L\Z^e$. Suppose the full reduced Jacobian is surjective.
There is a permutation $\sigma$ of the coordinates such that, writing
$\sigma x=(y_0,t_0)$ with $e$ solved coordinates and $k$ parameter
coordinates, the parameter ball
$T=t_0+p^L\Zp^k$ is homeomorphic to the entire root locus
\[
 \mathcal R=\{z\in B_L(x):F(z)=0\}.
\]
The inverse homeomorphism is the actual free-coordinate projection
$z\mapsto\operatorname{free}(\sigma z)$. If $h:T\to\mathcal R$ is the
forward map, then for every $N\ge0$,
\begin{equation}\label{w22:eq:chart-congruence}
 h(t)\equiv h(u)\pmod{p^N}
 \quad\Longleftrightarrow\quad t\equiv u\pmod{p^N}.
\end{equation}
Equivalently, $\sigma h(t)=(\phi(t),t)$ for a continuous
$\phi:T\to y_0+p^L\Zp^e$ whose graph is the entire reordered root locus.
\end{theorem}

\begin{proof}
First consider a square integer polynomial map $P$ whose reduced Jacobian
at $x$ is surjective. Its Jacobian is invertible over $\F_p$. A digit
comparison using Taylor expansion shows that equal outputs modulo
$p^{N+1}$ force equal inputs modulo $p^{N+1}$ whenever the inputs already
agree modulo $p^N$ and belong to $B_1(x)$. Induction and integer truncation
give, for arbitrary $a,b\in B_1(x)$,
\[
 P(a)\equiv P(b)\pmod{p^N}
 \quad\Longleftrightarrow\quad a\equiv b\pmod{p^N}.
\]

More generally, for a rectangular map with surjective reduced Jacobian,
\begin{equation}\label{w22:eq:polynomial-ball-image}
 P(B_L(x))=P(x)+p^L\Zp^e.
\end{equation}
One inclusion follows from polynomial congruence. For integer targets in
the right-hand ball, subtract the target from the constant terms and use
the smooth root theorem. For arbitrary $p$-adic targets, approximate by
integer truncations. The input ball is compact, so its continuous image is
closed. It contains all these approximants and hence their limit. This
argument does not assume that independently chosen preimages form a
compatible sequence.

For square $P$, the resulting bijection between the two compact residue
balls is continuous, and its target is Hausdorff. It is therefore a
homeomorphism, with the same congruence preservation for its inverse.

Now suppose a chosen set of $e$ columns of $DF(x)\bmod p$ is independent,
and put those coordinates first. Apply the square result to the augmented
polynomial map
\[
 \Psi(Y,T)=(F(Y,T),T).
\]
Its reduced Jacobian has upper blocks $(D_YF,D_TF)$ and lower blocks
$(0,I_k)$, so it is invertible. For $t\in T$, the target $(0,t)$ belongs
to $\Psi(x)+p^L\Zp^{e+k}$ because $F(x)\equiv0\pmod{p^L}$.
The inverse of $\Psi$ at that target gives the unique root with parameters
$t$. The inverse congruence property gives one direction of
\eqref{w22:eq:chart-congruence}; projection onto the parameter coordinates
gives the other.

Finally, surjectivity of the original rectangular Jacobian guarantees a
basis among its columns. Extend the corresponding injection of coordinate
indices to a permutation $\sigma$. Renaming the variables by
$\sigma^{-1}$ transports polynomial evaluation and every formal partial
derivative. The fixed-coordinate construction therefore applies to the
original system after undoing the permutation.
\end{proof}

The center $x$ is only an approximate root: the chart need not satisfy
$\phi(t_0)=y_0$ unless $F(x)=0$ exactly. The assertion selects suitable
coordinates; it does not permit an arbitrary prescribed solved block.

\subsection{Prescribed parameters and their obstruction}

Suppose now that the split into solved variables and parameter variables
is fixed in advance. Let
\[
 F\in\Z[Y_1,\ldots,Y_m,T_1,\ldots,T_k]^e,\qquad x=(y_0,t_0),
\]
and assume $F(x)=q^Lr_x$ with $q\ge1$ and $L\ge1$. Write the reduced
Jacobian as
\[
 DF(x)\bmod q=(J_x\ K_x),\qquad
 J_x:S_q^m\to S_q^e,\quad K_x:S_q^k\to S_q^e.
\]
For a prescribed parameter digit $v\in S_q^k$, let $\mathcal L_{x,L,v}$
be the set of next residue roots over $x$ whose parameter coordinates are
$t_0+q^L\widetilde v$ modulo $q^{L+1}$.

\begin{theorem}[Prescribed-parameter obstruction and count]
\label{w22:thm:prescribed-obstruction}
Define
\[
 o_x(v)=[\overline{r_x}+K_xv]\in S_q^e/\im J_x.
\]
Then $\mathcal L_{x,L,v}$ is nonempty if and only if $o_x(v)=0$.
When nonempty, it is a torsor for $\ker J_x$. If $q=p$ is prime and
$\rho_x=\rank_{\F_p}J_x$, then
\begin{equation}\label{w22:eq:prescribed-count}
 \#\mathcal L_{x,L,v}
 =\begin{cases}p^{m-\rho_x},&o_x(v)=0,\\0,&o_x(v)\ne0,\end{cases}
 \qquad \#(\F_p^e/\im J_x)=p^{e-\rho_x}.
\end{equation}
The criterion holds uniformly for every prescribed $v$ without a
surjectivity hypothesis.
\end{theorem}

\begin{proof}
A candidate for the next lift has the form
$x+q^L(\widetilde u,\widetilde v)$, with solved digit $u\in S_q^m$.
Its Taylor correction equation is
\[
 \overline{r_x}+J_xu+K_xv=0.
\]
Solvability is exactly vanishing of the displayed cokernel class. Restrict
the residue-digit equivalence to the prescribed parameter coordinates.
This identifies the lift fiber with the solved-digit fiber.
Translation by $\ker J_x$ is free and transitive on any nonempty such
fiber. The prime-field count follows from rank-nullity as before.
\end{proof}

For $F(Y,T)=T$ at the dyadic origin, the full Jacobian $(0\ 1)$ is
surjective but $J_x=0$. Prescribing $v=1$ forces $T=2\pmod4$, so no root
exists; prescribing $v=0$ gives two choices of $Y$ modulo four over the
initial zero residue. This example explains why the criterion depends on
the solved block, rather than merely on the full Jacobian.

\begin{theorem}[Every compatible integer parameter path]
\label{w22:thm:prescribed-integer-tower}
In the preceding notation, assume $J_x$ is surjective. For every supplied
integer path $t_n\in\Z^k$ satisfying
\[
 t_0=\operatorname{free}(x),\qquad
 t_{n+1}-t_n\in q^{L+n}\Z^k,
\]
there is a compatible polynomial tower $z_n\in\Z^{m+k}$ with
\[
 z_0=x,\quad \operatorname{free}(z_n)=t_n,\quad
 F(z_n)\in q^{L+n}\Z^e,\quad
 z_{n+1}-z_n\in q^{L+n}\Z^{m+k}.
\]
The free-coordinate equality is exact in integers. Both reduced Jacobian
blocks remain fixed, and $z_b-z_a\in q^{L+a}\Z^{m+k}$ whenever $a\le b$.
\end{theorem}

\begin{proof}
At level $N=L+n$, write the supplied parameter increment exactly as
$t_{n+1}-t_n=q^Nw$ with $w\in\Z^k$. Surjectivity of the solved block
gives a digit $u$ satisfying
$J_{z_n}u=-\overline{F(z_n)/q^N}-K_{z_n}\overline w$.
Choose an integer representative $\widetilde u$ and set
$z_{n+1}=z_n+q^N(\widetilde u,w)$. Its parameter coordinates equal the
supplied target exactly. Taylor expansion proves the next root condition,
while congruence modulo $q$ preserves the full reduced Jacobian.
Construct the sequence recursively, preserving the exact parameter
coordinates and the fixed solved Jacobian. The earlier cross-level
argument proves all the stated integer congruences.
\end{proof}

In particular, no assumption about solvability at each later level has been
added to the initial surjectivity condition.

\begin{theorem}[Arbitrary $p$-adic parameter endpoints]
\label{w22:thm:prescribed-padic-tower}
Let $q=p$ be prime in Theorem~\ref{w22:thm:prescribed-integer-tower}.
For every $\tau\in t_0+p^L\Zp^k$, there are an integer tower $z_n$ and
$b\in\Zp^{m+k}$ such that
\[
 F(b)=0,\qquad\operatorname{free}(b)=\tau,\qquad
 z_n\longrightarrow b,\qquad b-z_n\in p^{L+n}\Zp^{m+k}.
\]
The initial value is $z_0=x$. At every stage and for every proposed
parameter digit $v\in\F_p^k$, the corresponding next residue fiber has
exactly $p^{m-e}$ elements. If $m=e$, then for each $\tau$ there is exactly
one such root in $B_L(x)$, independently of all choices of integer
approximants and correcting digits.
\end{theorem}

\begin{proof}
Set the first integer parameter approximation equal to the prescribed
$t_0$. For $n\ge1$, use canonical representatives of
$\tau\bmod p^{L+n}$. The initial congruence and truncation precision give
\[
 \tau-t_n\in p^{L+n}\Zp^k.
\]
Subtracting consecutive relations gives compatibility in $\Zp$.
Faithfulness of integer divisibility under $\Z\hookrightarrow\Zp$
gives compatibility in $\Z$, and the same norm bounds give $t_n\to\tau$.
Theorem~\ref{w22:thm:prescribed-integer-tower} and completion now produce $b$
with exact polynomial vanishing and all retained precisions. Each free
coordinate has both the corresponding coordinate of $b$ and that of
$\tau$ as its limit, proving exact parameter equality.

The solved Jacobian remains surjective, so every shifted obstruction
$[\overline r+K_{z_n}v]$ vanishes. Formula~\eqref{w22:eq:prescribed-count}
therefore gives $p^{m-e}$ choices for every parameter digit at every stage.
When $m=e$, the fixed-coordinate chart in the proof of
Theorem~\ref{w22:thm:continuous-parameter-chart} contains every root in the
initial ball with the specified parameters. Its uniqueness proves the
endpoint assertion. This is uniqueness of the actual endpoint, not of the
integer representatives used to approach it.
\end{proof}

We may also prescribe any compatible integer parameter path with limit $\tau$.
For $m>e$, endpoint uniqueness is false in general: the system
$F(Y_1,Y_2,T)=Y_1$ has two distinct roots $(0,0,0)$ and $(0,2,0)$ in the
same dyadic ball with identical parameter value.

\subsection{Weighted lifting for a nonunit Jacobian}

The remaining theorems in this section allow arbitrary coefficients and
centers in $R=\Zp$. They concern square solved Jacobians invertible over
$\Qp$, even when their reductions modulo $p$ are singular. The exponent
controlling an integral inverse is retained explicitly.

\begin{theorem}[Weighted nonlinear lifting]\label{w22:thm:weighted-lifting}
Let $p$ be prime, $d,s,r\in\N$, $F\in R[X_1,\ldots,X_d]^d$, and
$a\in R^d$. Set $J=DF(a)$. Suppose
\begin{equation}\label{w22:eq:weighted-hypotheses}
 J\in\operatorname{GL}_d(\Qp),\qquad
 p^sJ^{-1}\in M_d(R),\qquad F(a)\in p^rR^d,\qquad r>2s.
\end{equation}
Then there is exactly one root $b$ of $F$ in $a+p^{s+1}R^d$, and it
satisfies
\begin{equation}\label{w22:eq:weighted-displacement}
 b-a\in p^{r-s}R^d.
\end{equation}
Uniqueness holds throughout the full ball of depth $s+1$.
\end{theorem}

\begin{proof}
Let $A=p^sJ^{-1}\in M_d(R)$. Inclusion into $\Qp$ and its injectivity
give the two integral identities
\[
 AJ=JA=p^sI_d.
\]
These identities are also an equivalent integral certificate for the
first two hypotheses of \eqref{w22:eq:weighted-hypotheses}. In particular,
$A$ is injective: $Aw=0$ implies $p^sw=JAw=0$, hence $w=0$.

Precondition the polynomial system by $A$ and set $c=p^{s+1}$.
Its derivative at $a$ is $AJ=p^sI_d$. Lemma~\ref{w22:lem:polynomial-taylor}
gives a polynomial vector $Q$ with $Q(0)=0$ and
\[
 (AF)(a+cu)=(AF)(a)+p^{2s+1}u+p^{2s+2}Q(u).
\]
Since $A$ is integral, $(AF)(a)\in p^rR^d$. The strict integer inequality
$r>2s$ permits $k=r-(2s+1)\ge0$ and a vector $C\in p^kR^d$ such that
$(AF)(a)=p^{2s+1}C$. The normalized root equation is therefore
\begin{equation}\label{w22:eq:weighted-fixed-point}
 u=-C-pQ(u).
\end{equation}

Integral polynomial evaluation is $1$-Lipschitz for the supremum
$p$-adic metric: a common divisibility of input differences is preserved
under addition and multiplication by integral elements. Consequently the
right side of \eqref{w22:eq:weighted-fixed-point} has contraction constant
$|p|_p<1$ on the complete space $R^d$. It has a unique fixed point $u$.

To obtain the sharper displacement, begin with $u\in R^d$. If
$u\in p^nR^d$, then $Q(0)=0$ and polynomial congruence give
$Q(u)\in p^nR^d$. For $n<k$, both $C$ and $pQ(u)$ are divisible by
$p^{n+1}$. Equation~\eqref{w22:eq:weighted-fixed-point} therefore improves
the divisibility of $u$ by one digit. Induction gives $u\in p^kR^d$.
Thus $b=a+p^{s+1}u$ satisfies \eqref{w22:eq:weighted-displacement}, because
$s+1+k=r-s$. Its normalized preconditioned value vanishes, and injectivity
of $A$ gives $F(b)=0$.

Every competing root $z\in a+p^{s+1}R^d$ can be written
$z=a+p^{s+1}w$. Its root equation implies the same fixed-point
equation after cancellation of the nonzero scalar $p^{2s+1}$.
Contraction uniqueness gives $w=u$, proving uniqueness on the entire
stated ball.
\end{proof}

The inverse hypothesis specifies an integral matrix whose image
is exactly $p^sJ^{-1}$; it does not substitute a potentially larger
determinant valuation for $s$.

\begin{example}[Strict threshold and displacement boundary]
\label{w22:ex:weighted-boundary}
For $p=2$, $F(X)=X^2+3$, and $a=1$, one has $F(a)=4$ and $DF(a)=2$.
Thus $s=1$ and $r=2$ satisfy every displayed hypothesis except the strict
inequality. No root exists in $\Z_2$, since none exists modulo eight.
Hence $r\ge2s$ cannot replace $r>2s$ uniformly. Also,
$F(X)=p^sX+p^r$ has root $-p^{r-s}$, whose displacement is not divisible
by $p^{r-s+1}$. The guaranteed displacement cannot uniformly gain a digit.
\end{example}

\subsection{First-order coefficient and parameter motion}

\begin{theorem}[Weighted coefficient deformation]\label{w22:thm:coefficient-motion}
Let $F,H\in R[X_1,\ldots,X_d]^d$, $F(a)=0$, and $J=DF(a)$. Suppose
$J\in\operatorname{GL}_d(\Qp)$, $p^sJ^{-1}\in M_d(R)$, and $M>2s$.
For $G=F+p^MH$, there is exactly one root $b\in a+p^{s+1}R^d$.
It satisfies $b-a\in p^{M-s}R^d$ and, in $\Qp^d$,
\begin{equation}\label{w22:eq:coefficient-first-order}
 b-a=-p^MJ^{-1}H(a)+\varepsilon,
 \qquad\varepsilon\in p^{2M-3s}R^d.
\end{equation}
Only the original Jacobian $DF(a)$ is subject to an inverse hypothesis.
\end{theorem}

\begin{proof}
Retain the original certificate $A=p^sJ^{-1}$ and put $c=p^{s+1}$.
Taylor expansion and a polynomial difference identity yield polynomial
vectors $Q_F,Q_H$, both zero at the origin, such that
\[
 (AF)(a+cu)=p^{2s+1}u+p^{2s+2}Q_F(u),\qquad
 (AH)(a+cu)=AH(a)+cQ_H(u).
\]
Consequently
\[
 (AG)(a+cu)=p^{2s+1}\bigl(C+u+pQ(u)\bigr),
\]
where
\[
 C=p^{M-(2s+1)}AH(a),\qquad
 Q=Q_F+p^{M-s-1}Q_H,\qquad Q(0)=0.
\]
All exponents are nonnegative. The same contraction and divisibility
argument as in Theorem~\ref{w22:thm:weighted-lifting} gives the root,
the displacement $p^{M-s}$, and full-ball uniqueness. This constructs the
root without introducing an inverse hypothesis for $DG(a)$.

For the error estimate, let $\delta=b-a$ and $D=M-s$. Taylor's theorem
for the preconditioned polynomial gives
\[
 E_F=(AF)(b)-(AF)(a)-p^s\delta\in p^{2D}R^d.
\]
Polynomial congruence gives
$E_H=(AH)(b)-(AH)(a)\in p^DR^d$.
The equations $F(a)=0$ and $G(b)=0$ imply
\[
 p^s\delta+p^MAH(a)=-E_F-p^ME_H\in p^{2D}R^d,
\]
because $M+D\ge2D$. Cancel $p^s$ in the integral domain $R$ to obtain
\[
 \delta+p^{M-s}AH(a)\in p^{2M-3s}R^d.
\]
This integral vector is $\varepsilon$. After inclusion into $\Qp$,
$p^{M-s}A=p^MJ^{-1}$ gives \eqref{w22:eq:coefficient-first-order}.
\end{proof}

The error depth exceeds the displacement depth by $M-2s\ge1$. It is a
guaranteed divisibility, not an assertion of exact valuation for every
system.

\begin{theorem}[Joint coefficient and parameter deformation]
\label{w22:thm:joint-deformation}\leavevmode\par
Let $F,H\in R[Y_1,\ldots,Y_e,T_1,\ldots,T_k]^e$ and
$a=(y_0,t_0)\in R^{e+k}$ satisfy $F(a)=0$. Define the actual blocks
\[
 J=D_YF(a)\in M_e(R),\qquad K=D_TF(a)\in M_{e\times k}(R).
\]
Suppose $J\in\operatorname{GL}_e(\Qp)$,
$p^sJ^{-1}\in M_e(R)$, and $M>2s$. For every $v\in R^k$, set
\[
 \tau=t_0+p^Mv,\qquad G=F+p^MH.
\]
There is exactly one $y\in y_0+p^{s+1}R^e$ with $G(y,\tau)=0$.
It satisfies
\begin{equation}\label{w22:eq:joint-first-order}
 \begin{aligned}
  y-y_0&\in p^{M-s}R^e,\\
  y-y_0&=-p^MJ^{-1}\bigl(H(a)+Kv\bigr)+\varepsilon,
  \qquad\varepsilon\in p^{2M-3s}R^e.
 \end{aligned}
\end{equation}
The equality involving $J^{-1}$ is in $\Qp^e$, with an integral error
vector. The parameter equality is exact.
\end{theorem}

\begin{proof}
Use the augmented polynomial systems
\[
 \mathcal F(Y,T)=(F(Y,T),T-t_0),\qquad
 \mathcal H(Y,T)=(H(Y,T),-v).
\]
Then $\mathcal F(a)=0$, and its derivative is
\[
 B=D\mathcal F(a)=\begin{pmatrix}J&K\\0&I_k\end{pmatrix}.
\]
For $A=p^sJ^{-1}\in M_e(R)$ and $c=p^s$, define
\[
 C=\begin{pmatrix}A&-AK\\0&cI_k\end{pmatrix}.
\]
The identities $AJ=JA=cI_e$ give $CB=BC=cI_{e+k}$. In the second
product, the upper right block is $-JAK+cK=0$; in the first, it is
$AK-AK=0$. Thus augmentation preserves the original inverse bound $s$.

Theorem~\ref{w22:thm:coefficient-motion} gives a unique root $b$ of
$\mathcal F+p^M\mathcal H$ in $a+p^{s+1}R^{e+k}$, with displacement
depth $M-s$. Its last equations say exactly
$b_T=t_0+p^Mv=\tau$. Its first equations are $G(b)=0$.
The integral first-order expression uses
\[
 C\binom{H(a)}{-v}
 =\binom{A(H(a)+Kv)}{-p^sv}.
\]
Projection onto the solved coordinates gives
\[
 b_Y-y_0+p^{M-s}A(H(a)+Kv)\in p^{2M-3s}R^e.
\]
The same inclusion identity as before converts this to
\eqref{w22:eq:joint-first-order}.

Finally, if $z\in y_0+p^{s+1}R^e$ is any competing solved root with
parameters $\tau$, then $(z,\tau)$ belongs to the full augmented ball.
Indeed, $M>2s$ implies $M\ge s+1$. Full-point uniqueness therefore gives
$(z,\tau)=b$. This comparison proves uniqueness on exactly the solved
ball stated in the theorem.
\end{proof}

The triangular inverse identities hold over arbitrary commutative rings,
so they apply in particular over the $p$-adic integers.

\begin{example}[First-order sign and error precision]\label{w22:ex:motion-boundary}
For $p=2$, $s=0$, $M=2$, $F(Y,T)=Y+T$, $H=1$, $a=0$, and $v=1$,
the prescribed parameter is $\tau=4$ and the solved root is $y=-8$.
Here $J=K=1$, and the forcing term is $H(a)+Kv=2$. Omitting the parameter
term would predict $-4$, and reversing its sign would predict $0$.
The corresponding errors $-4$ and $-8$ are both outside
$2^{2M}\Z_2=16\Z_2$. Thus either change would violate the stated error
bound.

The error exponent cannot uniformly be increased. For
$F(Y,T)=Y+Y^2+T$, $H=0$, $a=0$, $p=2$, $s=0$, $M=1$, and $v=1$,
there is an even root $y$ of $y+y^2+2=0$. Its equation forces
$y\equiv2\pmod4$ and $y+2=-y^2$, so
\[
 4\mid y+2,\qquad 8\nmid y+2.
\]
Thus the error depth $2M-3s=2$ is attained even for parameter-only motion.
The same quadratic with a constant coefficient perturbation gives the
coefficient-only boundary. These examples refute a uniform extra error
digit; they do not assert optimality for every individual choice of
$p,s,M$.
\end{example}

The combined results establish finite singular obstructions, smooth
compatible towers, full continuous root charts after a suitable coordinate
choice, and quantitative deformation for a rationally invertible solved
Jacobian. Rationally rank-deficient persistence remains a separate problem.
The analytic solution-map theorem in the next section supplies the
regularity conclusion for these same derivative blocks.
%
\section{Analytic regularity of the local solution map}
\label{w22:sec:regularity}
The deformation estimates control how far an exact root moves under a small
perturbation. We now show that its local dependence on the parameters is
analytic, and compute the derivative from the polynomial Jacobian. The
analytic argument takes place over a complete normed field. For integral
$p$-adic data, we first include the coefficients and base point in $\Qp$;
$\Zp$ itself is not a vector space over $\Qp$.

Let $\mathbb K$ be a complete nontrivially normed field. Let $e,k\in\N$, and
write the variables as $(Y,T)\in\mathbb K^e\times\mathbb K^k$. For
\[
 F\in\mathbb K[Y_1,\ldots,Y_e,T_1,\ldots,T_k]^e,
 \qquad a=(y_0,t_0),
\]
define the matrices of evaluated formal partial derivatives
\begin{equation}
 J=D_YF(a)\in M_e(\mathbb K),\qquad
 K=D_TF(a)\in M_{e\times k}(\mathbb K).
 \label{w22:eq:regularity-blocks}
\end{equation}
Rows index equations and columns index variables. We first establish that
these formal derivatives are the derivatives of the evaluation map.

\begin{lemma}[Derivative of polynomial evaluation]
\label{w22:lem:actual-polynomial-derivative}
For $P\in\mathbb K[X_1,\ldots,X_n]$, polynomial evaluation is analytic at
every point. At $a\in\mathbb K^n$ its strict Fr\'echet derivative is
\[
 v\longmapsto\sum_{j=1}^n (\partial_jP)(a)v_j.
\]
For a finite system, its strict derivative is the continuous linear map
represented by the matrix of evaluated formal partial derivatives.
\end{lemma}
\begin{proof}
For the derivative statement, use polynomial induction on constants,
addition, and multiplication by a variable. Constants have zero derivative.
The sum rule agrees with the additivity of formal partial differentiation.
For $PX_j$, the product rule gives
\[
 d(PX_j)_a(v)=a_j\,dP_a(v)+P(a)v_j,
\]
which agrees with the evaluated formal product rule for every coordinate.
The finite product rule for maps to coordinate spaces then assembles the
system derivative. Each matrix defines a continuous linear map because the
coordinate spaces are finite-dimensional over the complete field.
Polynomial analyticity follows from the corresponding polynomial induction
in Mathlib and its finite-coordinate assembly.
\end{proof}

\begin{lemma}[The augmented derivative]
\label{w22:lem:augmented-analytic-inverse}
If $J\in\operatorname{GL}_e(\mathbb K)$, the polynomial map
\[
 \Phi(Y,T)=(F(Y,T),T)
\]
has invertible strict derivative at $a$, with
\begin{equation}
 D\Phi(a)=\begin{pmatrix}J&K\\0&I_k\end{pmatrix},\qquad
 D\Phi(a)^{-1}=\begin{pmatrix}J^{-1}&-J^{-1}K\\0&I_k\end{pmatrix}.
 \label{w22:eq:analytic-block-inverse}
\end{equation}
The local inverse supplied by this derivative is analytic near $\Phi(a)$.
\end{lemma}
\begin{proof}
The lower coordinates of $\Phi$ are the parameter variables. Differentiating
them gives the blocks $0$ and $I_k$. Lemma~\ref{w22:lem:actual-polynomial-derivative}
identifies the remaining blocks with~\eqref{w22:eq:regularity-blocks}.
Multiplication of the two matrices in~\eqref{w22:eq:analytic-block-inverse},
in both orders, gives the identity. The resulting linear equivalence is
continuous, as is its inverse. Apply the strict inverse-function theorem to
$\Phi$. The analytic inverse theorem applies to the same open partial
homeomorphism, because $\Phi$ is analytic and its derivative is that
continuous linear equivalence. It supplies a convergent local power-series
representation of this inverse.
\end{proof}

\begin{theorem}[Analytic local root graph]
\label{w22:thm:analytic-local-graph}
Suppose $F(a)=0$ and $J\in\operatorname{GL}_e(\mathbb K)$. There are open
neighborhoods $t_0\in U\subseteq\mathbb K^k$ and
$y_0\in V\subseteq\mathbb K^e$, and a map
$\psi:\mathbb K^k\to\mathbb K^e$, such that
\begin{gather}
 \psi(t_0)=y_0,\qquad \psi(U)\subseteq V,\qquad
 \psi\text{ is analytic at every point of }U,\label{w22:eq:analytic-psi}\\
 F(y,t)=0\quad\Longleftrightarrow\quad y=\psi(t)
 \qquad(t\in U,\ y\in V).\label{w22:eq:analytic-root-graph}
\end{gather}
At the base parameter, the strict Fr\'echet derivative is
\begin{equation}
 \boxed{D\psi(t_0)=-J^{-1}K.}
 \label{w22:eq:implicit-derivative}
\end{equation}
In particular, $\psi$ is differentiable on $U$.
\end{theorem}
\begin{proof}
Let $g$ be the analytic local inverse of $\Phi$ supplied by
Lemma~\ref{w22:lem:augmented-analytic-inverse}. Since $F(a)=0$,
$\Phi(a)=(0,t_0)$ and $g(0,t_0)=a$. Define
\[
 \psi(t)=\pi_Yg(0,t),
\]
where $\pi_Y$ projects to the solved coordinates. This gives the base value
and analyticity at $t_0$. The chain rule and
\eqref{w22:eq:analytic-block-inverse} give
\[
 D\psi(t_0)v
 =\pi_Y\begin{pmatrix}J^{-1}&-J^{-1}K\\0&I_k\end{pmatrix}
       \binom{0}{v}
 =-J^{-1}Kv.
\]

To obtain the root equivalence on a product neighborhood, we choose the
neighborhoods as follows. The source of the open partial homeomorphism defined by
$\Phi$ is open around $a$; its inverse is $g$. Choose open sets $V$ and $U_0$
containing $y_0$ and $t_0$ such that
$V\times U_0$ lies in that source. Restrict $U_0$ further by the preimage of
an open analytic inverse neighborhood under $t\mapsto(0,t)$, the open locus
where this same $\psi$ is analytic, and the interior of $\psi^{-1}(V)$.
All of these sets contain $t_0$. For the last set, use the continuity of
$\psi$ at $t_0$ and $\psi(t_0)=y_0\in V$. Their intersection is an open
neighborhood $U$ with $\psi(U)\subseteq V$.

If $t\in U$, $y\in V$ and $F(y,t)=0$, then
$\Phi(y,t)=(0,t)$. The left inverse identity forces
$g(0,t)=(y,t)$, hence $y=\psi(t)$. Conversely, the right inverse identity
$\Phi(g(0,t))=(0,t)$ says both that its solved equations vanish and that its
parameter coordinates are exactly $t$. Thus
$g(0,t)=(\psi(t),t)$ and $F(\psi(t),t)=0$.
Analyticity at every point of $U$ implies differentiability there.
\end{proof}

\begin{theorem}[Regularity of a supplied root selection]
\label{w22:thm:selection-regularity}
Under the hypotheses of Theorem~\ref{w22:thm:analytic-local-graph}, let
$h:\mathbb K^k\to\mathbb K^e$ be continuous at $t_0$, with
$h(t_0)=y_0$. Suppose $F(h(t),t)=0$ for every $t$ in some neighborhood of
$t_0$. Then $h$ and $\psi$ agree in a neighborhood of $t_0$. Consequently
$h$ is analytic there as a germ and has strict derivative
$Dh(t_0)=-J^{-1}K$.
\end{theorem}
\begin{proof}
Continuity at $t_0$ places $h(t)$ inside $V$ for all sufficiently close
parameters. Intersect this neighborhood with $U$ and the neighborhood on
which the root equation holds. Equation~\eqref{w22:eq:analytic-root-graph} gives
$h(t)=\psi(t)$ throughout the intersection. Analyticity and strict
differentiability at a point are unchanged by agreement on a neighborhood.
\end{proof}

Its formulation derives $F(a)=0$ from the root equation near the base
parameter and the specified base value.

\begin{corollary}[Regularity throughout an open parameter set]
\label{w22:cor:selection-open-regularity}
Let $U\subseteq\mathbb K^k$ be open, and let $h$ be continuous on $U$.
Suppose that for every $t\in U$,
\[
 F(h(t),t)=0,
 \qquad J_t=D_YF(h(t),t)\in\operatorname{GL}_e(\mathbb K).
\]
Then $h$ is analytic at every point of $U$ and its strict derivative is
\[
 Dh(t)=-J_t^{-1}D_TF(h(t),t)\qquad(t\in U).
\]
\end{corollary}
\begin{proof}
At each $t\in U$, openness turns continuity on $U$ into continuity at $t$
and makes the root equation hold on a neighborhood of $t$. Apply
Theorem~\ref{w22:thm:selection-regularity} at $(h(t),t)$.
\end{proof}

The pointwise invertibility assumption is part of this corollary.

\begin{corollary}[Integral coefficients and centers]
\label{w22:cor:integral-analytic-graph}
Let $p$ be any prime. Suppose $F\in\Zp[Y,T]^e$, $a\in\Zp^{e+k}$,
and $F(a)=0$. Let $\iota:\Zp\hookrightarrow\Qp$ be the inclusion.
If $\iota(D_YF(a))\in\operatorname{GL}_e(\Qp)$, the polynomial system
obtained by including the original coefficients in $\Qp$ has the analytic
local root graph of Theorem~\ref{w22:thm:analytic-local-graph} at $\iota(a)$.
The strict derivative at the base is
\[
 -\iota(D_YF(a))^{-1}\iota(D_TF(a)).
\]
The open neighborhoods and the output map are in the ambient spaces over
$\Qp$.
\end{corollary}
\begin{proof}
Coefficient inclusion commutes with evaluation and formal partial
differentiation. Consequently both Jacobian blocks after inclusion are the
entrywise inclusions of the original blocks, and the original exact root
remains an exact root. Apply Theorem~\ref{w22:thm:analytic-local-graph} to the system with included
coefficients.
\end{proof}

It requires no invertibility modulo $p$. In particular, it includes solved
Jacobians singular modulo $p$ but invertible over the fraction field.

\begin{example}[The derivative sign and a nonlinear control]
For $F(Y,T)=Y+T$, the exact branch is $\psi(T)=-T$ and $J=K=1$.
The derivative is $-1$. Uniqueness of the derivative rules out $+1$ over
$\Qp$, including $p=2$. The nonlinear polynomial $F(Y,T)=Y+Y^2+T$
has $F(0,0)=0$ and $J=K=1$ there. Applying the formal theorem to this polynomial constructs an analytic
local root graph with derivative $-1$. Thus the example checks the existence
conclusion as well as the derivative formula.

\end{example}

The results cover arbitrary finite $e$ and $k$, including zero. The local
inverse machinery explicitly handles a zero-dimensional domain. The analytic theorem does not assign a uniform numerical radius to its
neighborhoods. The earlier
weighted lifting and joint deformation theorems retain their quantitative
radii and error bounds, while the present statements establish regularity
of the local solution germ. A direct comparison with each
historical subtype-valued chart is an additional interface task. General
persistence at a fraction-field singular solved block is a separate problem.
%
\KMturn
\section{Open questions and further directions}
\label{w22:sec:open}

The arithmetic results above resolve Nishibuchi's conjecture throughout its
stated parameter range. The local analyticity and differentiability theorem
is also complete under its stated invertibility hypothesis. What remains is
a set of extensions and sharper classifications, together with the broader
questions raised by the original native seed-calculus program.

\subsection{Singular persistence beyond an invertible solved block}
\label{w22:subsec:singular-open}

The weighted lifting theorem allows the solved Jacobian to be noninvertible
modulo $p$ provided that it is invertible over $\Qp$ with a controlled inverse.
This includes a substantial class of lifts often called singular modulo $p$.
The next problem is to understand Jacobians that remain rank-deficient over
$\Qp$, where the inverse construction is no longer available.

For a fixed polynomial system $F\in\Z[X_1,\ldots,X_d]^e$, a precision $L\geq1$,
and a root $\bar x$ modulo $p^L$, let
\[
\mathcal L_{F,L}(\bar x)
=\{x'\in(\Z/p^{L+1}\Z)^d:
F(x')=0,\ x'\equiv\bar x\pmod{p^L}\}.
\]
The finite obstruction theorem decides whether this set is empty from the
residual digit and reduced Jacobian. When it is nonempty, the theorem also
determines its cardinality and affine kernel structure. The conclusion
concerns one level: vanishing of the obstruction permits the next step,
but does not guarantee that subsequent steps are possible.

For example, $X^2-5$ has the root $1$ modulo $2$, and both $1$ and $3$ lift it
to roots modulo $4$. Every odd square is $1$ modulo $8$, so neither branch
continues to a root modulo $8$. Thus even a successful first correction can
lead to branches that stop at the following level.

We seek structural hypotheses and higher obstruction data that control an
entire singular branch, including its behavior under coefficient and parameter
deformation. One route is to propagate suitable conditions from level to
level. Another is to prove existence at all levels in a form that yields
compatible branches. The finite obstruction calculus supplies the tests for
individual levels, but a persistence theorem needs a further argument linking
them. Any general formulation must allow multiple branches, later
obstructions, and changes in the rank of the Jacobian.

\subsection{Native 13.2: presentation invariance}
\label{w22:subsec:native132}

The original conjecture asks for a canonical finite obstruction packet whose
vanishing is necessary and sufficient for a one-level lift in a finitely
presented arithmetic seed system. For a fixed finite polynomial presentation,
the paper now supplies the precise obstruction
\[
o_{F,\bar x}=[r]\in
\coker\!\left(J_{F,\bar x}:\F_p^d\longrightarrow\F_p^e\right),
\]
where $r$ is the residual digit. We have proved independence from the chosen
integer representative. Invariance under a change of equations or presentation
requires more.

The raw cokernel already reveals the difficulty.
The presentations $F=(X)$ and $G=(X,0)$ describe the same zero locus over every
coefficient ring. At zero their Jacobians are, respectively,
\[
\F_p\xrightarrow{\,1\,}\F_p,
\qquad
\F_p\xrightarrow{\,(1,0)\,}\F_p^2.
\]
Their raw cokernels are $0$ and $\F_p$. Both distinguished obstruction classes
vanish, but the ambient obstruction groups are not isomorphic. The example
rules out the raw cokernel as a presentation-independent object while leaving
open the possibility of an intrinsic obstruction construction.

A precise form of Native 13.2 therefore needs four ingredients:
\begin{enumerate}
\item a category of seed objects, including how the operators, relations,
projectors, weights, and topology enter an object;
\item specified changes of presentation and a proof that they preserve the
actual lift problem;
\item an obstruction object that respects dependencies among the relations,
together with comparison maps or a universal property;
\item a precise meaning of ``finite'' and ``canonical'', and a proof that
vanishing is equivalent to the intended one-step continuation.
\end{enumerate}
For commutative algebra presentations, the relation module offers a natural
way to account for dependencies among listed equations. To extend this
approach to the full seed vocabulary, we would need an encoding that preserves
the lift problem, together with a proof of that preservation. This is one of
the links still needed between the concrete obstruction theorem and Native 13.2.

\subsection{Native 13.3: finite compatibility, completion, and descent}
\label{w22:subsec:native133}

The original proposed form is
\[
X\simeq X_2^{\mathrm{wt}}\times_C\prod_{p>2}'X_p.
\]
It leaves $X$, the distinguished subsets defining the restricted product,
the maps to $C$, the ambient category, and the universal meaning of
``smallest'' unspecified. In particular, one must decide whether $X$ is a
global object or a completed object.

The linear compatibility theorem provides one concrete part of this program.
If two local observations
$J:U\to V$ and $K:U\to W$ are linear maps from the \emph{same} correction
module, define
\[
C_{J,K}=U/(\ker J+\ker K).
\]
The attainable observations $\im J$ and $\im K$ have canonical labels in this
quotient. Equality of labels is equivalent to simultaneous realization by a
single correction. The joint image is exactly the fiber product over
$C_{J,K}$, with the proved linear universal property.

To apply this result arithmetically, one must construct the common correction
module and the observation maps, then show that the resulting compatibility
condition agrees with the intended arithmetic one.

\paragraph{Why the global/completed distinction is necessary.}
Consider constant sequences with integer initial value. Their global parameter
space is $\Z$, while their local parameter spaces are $\Z_p$. Under the
canonical local maps, the image of the global objects is the diagonal
\[
D=\{(n)_p:n\in\Z\}\subseteq\prod_p\Z_p.
\]
This diagonal is dense: a basic open set specifies finitely many congruences,
and the Chinese remainder theorem provides an integer satisfying them. It is
proper: the tuple with $2$-adic coordinate zero and all odd-adic coordinates
one is not the image of an integer. Indeed an integer zero in $\Z_2$ must be
zero, contradicting its $3$-adic coordinate.

Consequently this canonical global diagonal cannot be an equality locus
\[
\{(a,b):f(a)=g(b)\}
\subseteq \Z_2\times\prod_{p>2}\Z_p
\]
for continuous maps to a Hausdorff space $C$. Such an equality locus is closed,
as the inverse image of the closed diagonal in $C\times C$, whereas $D$ is
proper and dense. This topological argument, retained from the native progress
note, concerns the stated topological interpretation.

Finite CRT reconstruction leads to the familiar completed object
$\widehat{\Z}=\prod_p\Z_p$, but does not identify which local tuples come from a
single global integer. A complete form of Native 13.3 must therefore specify
finite-level compatibility, transition maps and completion, and any additional
global descent condition. If recurrence, spectral, or Frobenius information
is to supply that condition, it must be expressed through defined maps or
constraints on the local data, with a precise account of how they enter $C$.

The accompanying \nolinkurl{native/Native_Conjectures_Progress.md} records
further results in restricted settings: an intrinsic finite
$\operatorname{Ext}^1$ obstruction for finitely presented commutative integer
algebras, finite CRT reconstruction for polynomial solution sets, and a
characterization of rectangular finite relations by equality of common
labels. The obstruction result is a stated specialization of a classical
external theorem; the CRT and rectangularity results have prose proofs in
the note. These are preserved mathematical progress, with the restrictions
and source records given there. The unrestricted forms of
Native 13.2 and 13.3 statements.

\subsection{Arithmetic refinements}
\label{w22:subsec:arithmetic-open}

Write $U_{N,j}(n)=j!C_{N,j}(n)$ and $U_j=U_{4,j}$, and use
$v_p(0)=\infty$ when discussing valuation bounds. The following classification
questions remain open in this program.

\begin{enumerate}
\item \textbf{The remaining higher-difference classification.}
The new strengthening chapters determine every repeated-step valuation in addresses $j=0,1$, give the exact criterion for equality in the common mixed-step lower bound there, and determine address-two valuations at all power-of-two orders. What remains is a complete exact formula in address two at the other orders, a full classification in address three, and the amount of additional cancellation in mixed-step cases where the leading term vanishes. Numerical patterns through a finite range do not settle these questions.

\item \textbf{Upper-half addresses at larger dyadic rank.}
The exact first-difference laws now include $N=2,4,8$ and every lower-half address for $N=2^a\ge4$. Larger upper-half addresses need a finer classification. Explicit counterexamples show that extrapolating one low-order Newton coefficient to a universal metric law is false. A least period is measured in packet rows; its Euler-degree displacement is $NP$.

\item \textbf{Exact affine Mahler-kernel valuations.}
For the kernel of Section~\ref{w22:subsec:polyphase-exposition}, determine exact
values of
\[
v_p\bigl(\Theta_{M,s}(r,k)\bigr),\qquad
\Theta_{M,s}(r,k)=[z^r](1+z)^s((1+z)^M-1)^k,
\]
beyond the explicit special families. The minimum valuation of the summands
gives a lower bound. Equality requires a separate argument excluding
cancellation.

\item \textbf{Classical tail root classification and simplicity.}
The later tail program gives an exact factorization, finite preparation for each fixed depth, and several infinite regular-wall and simplicity families, as summarized in Appendix~\ref{w22:app:root:scope}. A universal explicit root classification and universal simplicity of the remaining analytic factor are still open. In the exceptional address-one quadratic reduction, the residual task is a nonvanishing discriminant condition. Empty tails remain exactly zero. This problem is distinct from the solved Nishibuchi congruence conjecture.
\end{enumerate}

These refinements build on the proved estimates and exact cases, including
the sharp uniform classical dyadic bound and the resolution of Nishibuchi's
conjecture.

\subsection{Historical material and interface work}
\label{w22:subsec:historical-scope}

The original Paper IX, with corrected proof-status labels, survives as a
28-page PDF. We draw on its arguments for the framework, Euler
coordinates, Mahler differences,
unit coordinates, recurrence packets, and CRT results retained in this
manuscript. The exact original TeX bytes, original figure-generation files, and complete
historical experiment package were not recovered with that PDF.
The reconstructed Annals text is reproduced in Appendix~\ref{w22:app:recovered},
with its separate provenance and local qualifications. Their older
figure and test counts remain historical records; those computations have
not been reproduced for this consolidation.

A reconstructed textual copy of the Annals manuscript was also recovered.
It includes finite-field mode and subgroup inversion, Fourier invariance,
Carmichael and matrix transfer, Amice pullbacks, depleted analytic Euler
branches, and extensive polyphase formulas. The sharp classical dyadic kernel
and truncation results have since been proved separately. We give short algebraic proofs of the finite polyphase identities. The other statements of the historical text retain their original scope.

The original source archive retains the text with its provenance, and the statement
map distinguishes these historical claims from the certified claims in the
present manuscript.

Remaining recovery work includes the precise older odd-prime edge identities,
their stated ranges, and the binary digit-sum form of the checked weights.
For each item, the work is to recover the formula with its stated range,
check the proof, and compare it with the source statement. Where the
historical source is still missing, the record remains incomplete.

One further task is to connect the older chart constructions to the new
regularity theorem. That theorem applies to polynomials with arbitrary
coefficients in the ambient field $\Qp$ and identifies the analytic
germ of every continuous ambient-field root selection under its hypotheses.
Several older rectangular charts were defined using integer coefficients,
integer centers, or subtype-valued maps. Comparing each such historical
interface explicitly with the new ambient formulation remains to be done.
These comparisons would connect the existing constructions to the proved
analytic implicit-function theorem. General singular persistence remains the
separate problem described in Section~\ref{w22:subsec:singular-open}.
%
\section{Parameter ranges and remaining questions}\label{w22:sec:verification}
For Nishibuchi's Conjecture~3.9, we compare Definition~2.1, Remark~2.3, Notation~3.2, and Conjecture~3.9 of \texttt{arXiv:2605.10677v2} with our conclusion. In particular, we check the reciprocal exponential generating function, the factor \(j!\), the parameter alternatives, the residue range, the degree displacement, integrality, and the threshold. The conjecture is the conclusion of the proof.

\subsection{Arithmetic and polynomial results}\label{w22:tab:verification-frontiers}
The arithmetic proofs include the least packet periods for \(N=4\), the unique isometric extension with the prescribed normalization, and the sharp dyadic estimate with the valuation of the first omitted term. Sharpness here concerns the uniform truncation bound. We give a classical derivation at the Bernoulli boundary.

For polynomial lifting, we use the residual and the partial Jacobians to obtain the obstruction criterion and exact lift counts. We also prove existence and uniqueness for the joint deformation. The local analytic argument gives the derivative \(-J^{-1}K\) and applies to continuous local selections satisfying the stated root and base-point conditions. We work over a complete nontrivially normed field and specialize by embedding the integral data in \(\Qp\).

\subsection{Extent of the verification}
For calculations and the arguments in Appendix~\ref{w22:app:recovered}, see the \hyperlink{kmformal}{guide to the formal proofs}. The results on rationally rank-deficient singular points, presentation invariance, and global or completed descent remain subject to the qualifications in Section~\ref{w22:sec:open}.

\par

\par\clearpage
\expandafter\xdef\csname KMbackstate22part\endcsname{\number\value{part}}
\expandafter\xdef\csname KMbackstate22chapter\endcsname{\number\value{chapter}}
\expandafter\xdef\csname KMbackstate22section\endcsname{\number\value{section}}
\expandafter\xdef\csname KMbackstate22subsection\endcsname{\number\value{subsection}}
\expandafter\xdef\csname KMbackstate22subsubsection\endcsname{\number\value{subsubsection}}
\expandafter\xdef\csname KMbackstate22equation\endcsname{\number\value{equation}}
\expandafter\xdef\csname KMbackstate22figure\endcsname{\number\value{figure}}
\expandafter\xdef\csname KMbackstate22table\endcsname{\number\value{table}}
\expandafter\xdef\csname KMbackstate22footnote\endcsname{\number\value{footnote}}
\expandafter\xdef\csname KMbackstate22tocdepth\endcsname{\number\value{tocdepth}}
\expandafter\xdef\csname KMbackstate22secnumdepth\endcsname{\number\value{secnumdepth}}
\expandafter\xdef\csname KMbackstate22theorem\endcsname{\number\value{theorem}}
\KMfinish
\KMstart{23}
\def\KMchap{23}\def\KMguide{kmpart6}\def\KMpart{VI}\def\KMrunning{Exact radical multiplicity}\def\KMbridge{The valuations in \hyperlink{work22}{Chapter~22} distinguish successive powers of a prime. We now retain only the set of primes dividing \(abc\). For ordered coprime positive additions \(a+b=c\), we seek a bound on the size of each fiber independent of the set of primes.}
\def\chaptername{Chapter 23\space\textperiodcentered\space\S}
\KMarticle
\KMreset{corollary}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother

\hypersetup{pdftitle={An explicit uniform bound for exact radical multiplicity},
  pdfauthor={Komorebi P.},pdfsubject={Effective bounds for primitive additions and marked rational lines}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\calR}{\mathcal R}
\newcommand{\calE}{\mathcal E}
\newcommand{\oaipin}{0a7d702ba75db81ba09de7600adeefcd637588c1}
\newcommand{\vojsrc}{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/Vojtas-conjecture-and-strong-Bombieri-Lang-December-11-2026/build/main.tex}
\newcommand{\vojlines}[2]{\href{\vojsrc\#L#1-L#2}{lines #1--#2}}
\allowdisplaybreaks[2]
\setlength{\emergencystretch}{2em}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother

\KMbegin

\hypertarget{work23}{}\label{work23}\pdfbookmark[1]{23. An Explicit Uniform Bound for Exact Radical Multiplicity}{workmark23}

\title[Exact radical multiplicity]{An explicit uniform bound for exact radical multiplicity}
\author{Komorebi P.}
\date{Version 4.2, December 2026}

\maketitle

\begin{abstract}
Let \(N(R)\) count ordered coprime positive additions \(a+b=c\) with
\(\rad(abc)=R\). Using the finite one-target obstruction and auxiliary
Witt polynomial results of OpenAI's December 11, 2026 Vojta preprint,
we obtain \(N(R)<T_6(407)\) for every \(R\), where \(T_0(b)=b\) and
\(T_{j+1}(b)=2^{T_j(b)}\). The same ceiling holds for additions
whose radicals contain a given squarefree core \(B\) and whose
outside factor is at most \(B^{1/11}\).
We bound the degrees of exceptional equations on products of marked
lines by specializing auxiliary equations of bounded degree from
finite fields. A Belyi pullback extends the degree estimate to
nonsplit squarefree binary forms. This gives explicit numerical
bounds for denominator-radical fibers on elliptic curves over
\(\Q\) and for rational points on monic squarefree superelliptic
curves of genus at least two. A reclassification of published
\(S\)-unit tables gives a fiber of \(3{,}446\) ordered additions.
\end{abstract}

\section{Introduction}

For \(n\geq 1\) write \(\rad(n)=\prod_{p\mid n}p\). Define
\[
 \mathcal F_R
 =
 \bigl\{a/c\in(0,1)\cap\Q:
        a,c\in\Z,\ 0<a<c,\ \gcd(a,c)=1,\ \rad(ac(c-a))=R\bigr\}.
\]
Writing \(b=c-a\) identifies the elements of \(\mathcal F_R\) with the
ordered primitive positive additions of exact radical \(R\). Put
\(N(R)=|\mathcal F_R|\).

For a finite set \(S\) of rational primes, put \(P_S=\prod_{p\in S}p\).
The equation \(a/c+b/c=1\) is an \(S\)-unit equation when the prime
support of \(abc\) is contained in \(S\). Classical upper bounds for
this support-containment problem depend on \(|S|\) \cite{w23:Evertse}.
For example, allowing every prime up to \(L\) admits
\(1+(j-1)=j\) for every integer \(2\leq j\leq L\).
Here we count additions with exact or partial prime support and
allow a controlled amount of prime weight outside the specified set.
Define \(T_0(b)=b\) and \(T_{j+1}(b)=2^{T_j(b)}\).
We use the finite obstruction and auxiliary results of \cite{w23:OpenAIVojta}
specified in Section~\ref{w23:sec:source}.

\begin{theorem}[Uniform radical multiplicity and partial support]\label{w23:thm:main}
For every \(R\geq1\), \(N(R)<T_6(407)\). The same bound holds for
the number of ordered primitive positive additions supported on any
one set \(S\) with \(\rad(abc)\geq P_S^{4/5}\).
More generally, fix a squarefree integer \(B\geq1\), and put
\(I=\gcd(B,\rad(abc))\) and \(J=\rad(abc)/I\). There are fewer
than \(T_6(407)\) additions with \(B^4J^{11}\leq I^5\).

For a general proportion \(0<\delta\leq1\), set
\[
 r=\lceil16/(5\delta)\rceil,\qquad
 V_{\delta}=10^6(r+21)^4 .
\]
For every \(S\), the number of such additions supported on \(S\) with
\(\rad(abc)\geq P_S^\delta\) is less than \(T_6(V_{\delta}^2+5)\).
\end{theorem}

\par\Needspace{4\baselineskip}
The count follows from a degree bound for exceptional equations on
products of marked lines. Fix \(r,d,w,M\in\Z\) with \(r\geq1\),
\(d\geq3\), \(w\geq16\), and \(M\geq2\). Let \(F_0=\prod_{j=1}^d M_j\)
for pairwise nonproportional primitive integral binary linear
forms \(M_j\), with each coefficient bounded by \(M\) in absolute
value. For \(P=[a:c]\) use a primitive integer representative and put
\(h(P)=\log\max(|a|,|c|)\). The marks are the zeros of \(F_0\).
Away from the marks put \(R(P)=\rad(|F_0(a,c)|)\).
For \(r\) points outside the marks write
\begin{gather*}
 H=\sum_i h(P_i),\qquad
 \calR=\rad\!\left(\prod_i |F_0(P_i)|\right),\\
 \lambda=d-2-1/w,\qquad
 V_0=10^6\bigl(r+d+w+\lceil\log_2(2M)\rceil\bigr)^4 .
\end{gather*}
Absolute values make the notation independent of the signs of the
representatives.

\begin{theorem}[Exceptional degree for split markings]\label{w23:thm:exception}
There exists a nonzero polynomial over \(\Q\), separately homogeneous in the \(r\)
coordinate pairs, of total degree less than \(T_6(V_0^2+5)\), that
vanishes on every tuple outside the marks satisfying
\begin{equation}\label{w23:eq:failure}
                         \log\calR < \lambda H .
\end{equation}
For tuples of positive additions with \(r=4\), \(w=16\), and the three
marked forms \(a,c,c-a\), the total degree is less than \(T_6(407)\).
\end{theorem}

The counting deductions and a computation from complete \(S\)-unit
tables are in Sections~\ref{w23:sec:count} and~\ref{w23:sec:data}.
Section~\ref{w23:sec:belyi} gives a degree bound for nonsplit markings
in terms of an explicitly constructed Belyi map. We apply it to
elliptic denominator radicals and superelliptic rational points in
Section~\ref{w23:sec:curves}.

The general truncated inequality in \cite[Theorem A]{w23:OpenAIVojta}
gives a proper exceptional set for products of marked lines.
The quantitative step here is to bound the degree for rational
failures. At a fixed certificate prime, all targets in a chart use
the same auxiliary equations. The finite obstruction makes each
high failure an eventual zero of those equations modulo primes.
Finite-dimensional linear algebra then produces a common rational
equation. A height cutoff accounts for the bounded-height tuples.

\section{Specializing bounded-degree equations}\label{w23:sec:specialize}

\begin{lemma}\label{w23:lem:rank}
Let \(\Pi\) be an infinite set of primes and, for each \(p\in\Pi\), let
\(B_p\in\overline{\F}_p[X_1,\ldots,X_m]\) be nonzero of total degree at
most \(D\). Suppose \(\mathcal S\subset\Z^m\) has the property that for
each \(x\in\mathcal S\), \(B_p(\bar x)=0\) for all but finitely many
\(p\in\Pi\). There is a nonzero \(B_0\in\Q[X_1,\ldots,X_m]\) of degree at
most \(D\) vanishing on \(\mathcal S\).
\end{lemma}

\begin{proof}
Let \(v(x)\) be the row of all monomials of total degree at most \(D\)
evaluated at \(x\). If the rows \(v(x)\), \(x\in\mathcal S\), spanned the
full space over \(\Q\), finitely many of them would form a square matrix
of nonzero integer determinant. Outside a finite subset of \(\Pi\), that
matrix would remain invertible and all its rows would annihilate the
coefficient vector of \(B_p\). This contradicts \(B_p\ne0\), even when its
coefficients belong to \(\overline{\F}_p\). A nonzero rational vector in the
annihilator of the row span gives \(B_0\).
\end{proof}

This is the eventual-vanishing case of the prime selection argument in
\cite{w23:OpenAIVojta}, \vojlines{8747}{8780}. The role of the degree bound is
that one integer determinant suffices, even if each tuple has a
different set of excluded primes.

\begin{lemma}\label{w23:lem:scale}
Suppose \(m=2r\), and a nonzero \(B_0\) of total degree at most \(D\) vanishes
on every point
\[
 (q_1u_1,q_1v_1,\ldots,q_ru_r,q_rv_r),
 \qquad 1\leq q_i\leq D+1,\quad q_i\in\Z,
\]
for each tuple of nonzero integer pairs \(((u_i,v_i))_{i=1}^r\)
in a specified collection. Then a nonzero separately homogeneous
polynomial of total degree at most \(D\) vanishes on their projective
tuples.
\end{lemma}

\begin{proof}
Decompose \(B_0\) by its degrees in the separate pairs.
Evaluation on the displayed points gives the corresponding polynomial
in the \(q_i\), of degree at most \(D\) in each \(q_i\). Interpolation on
\(\{1,\ldots,D+1\}^r\) shows that each separately homogeneous piece
vanishes on the original integer pairs. Any nonzero piece gives
the required projective equation.
\end{proof}

\section{Inputs from the Vojta preprint}\label{w23:sec:source}

The precise source is the December 11, 2026 edition at revision
\texttt{0a7d702ba} of \cite{w23:OpenAIVojta}. The argument takes the following
results as inputs.

\begin{enumerate}
\item The finite obstruction for a single integer target and its
explicit threshold lemma. The obstruction concerns two integral Taylor
probes of disjoint row supports, a saving from the sum of local minimum
log norms, and integral helpers that simulate the probe difference at
many distinct primes. It excludes these data when Witt polynomial
certificates of the specified degree and jet order exist at arbitrarily
large primes \(p\equiv 1\pmod4\). The threshold and all four conditions
are checked in Section~\ref{w23:sec:probes}.
\cite{w23:OpenAIVojta}, \vojlines{1345}{1409} and \vojlines{2788}{2814}.
\item Simultaneous divisibility on Witt spaces and elimination in the
invariant derivative ideal. These give a bounded-degree ordinary
polynomial in the base slots of the Witt variables and allow its
nonvanishing to detect an invariant derivative. Section~\ref{w23:sec:aux}
specifies the versions used here.
\cite{w23:OpenAIVojta}, \vojlines{3188}{3415}.
\item The algebraic construction that pairs a pair of congruent
representatives with ordinary Taylor blocks to obtain a Witt
certificate. This construction is applied in
Section~\ref{w23:sec:certificates}.
\cite{w23:OpenAIVojta}, \vojlines{3717}{3809} and \vojlines{4124}{4268}.
\end{enumerate}

The simultaneous divisibility construction is run for one fixed list of
all admissible patterns. For each certificate prime the resulting
auxiliary polynomial and its elimination polynomial can therefore be
chosen for all tuples at once. This lets Lemma~\ref{w23:lem:rank} quantify
over all targets without a short-relation hypothesis on any tuple.

\section{Uniform auxiliary degrees}\label{w23:sec:aux}

On each factor choose a minimizing marked form, whose absolute value
at the primitive pair is least. Use the first such form in a fixed
ordering if there is a tie. For each fixed list of minimizers,
complete each chosen form to a determinant-one change of coordinates
\(T_i\) by an integral row \(N_i\) with coefficients of absolute value
at most \(M\). This is possible by the two-variable B\'ezout identity,
choosing one coefficient as a least absolute residue when the other
coefficient is nonzero. In these charts the marked forms are
\(M_j\circ T_i^{-1}\). They are primitive, with coefficients bounded
by \(2M^2\), and each has an integral unimodular complement. We work
in one fixed chart until Section~\ref{w23:sec:certificates}.

Put \(m=2r\), and in the general case take
\begin{gather*}
 E=1000w(r+1)(d+1),\qquad \epsilon=(1000w(d+1))^{-1},\qquad
 \tau=2^{-V_0},\\
 N=\bigl(d(2E+1)\bigr)^r,\qquad s=T_2(V_0^2),\qquad A=2^{2V_0}s^4.
\end{gather*}
For the special case of Theorem~\ref{w23:thm:exception} use \(r=4,d=3,w=16,M=2\)
and instead take
\begin{equation}\label{w23:eq:specialparameters}
\begin{gathered}
 E=1000,\qquad \epsilon=10^{-3},\qquad \tau=2^{-40},\qquad
 N=(3(2E+1))^4,\\
 s=T_2(402),\qquad A=2^{1000}s^4 .
\end{gathered}
\end{equation}
A pattern \(\nu\) selects a marked form \(M_{\nu i}\) and an exponent
\(e_{\nu i}\in\{0,\ldots,2E\}\) on each pair in the chosen chart.
Use every pattern with \(d_\nu^*=\sum_i e_{\nu i}\geq1\). There are at
most \(N\) such patterns. Set
\[
 b_\nu=\max\{0,\lfloor (d_\nu^*-1-\epsilon)A\rfloor\},\qquad
 U_b=2rEAN .
\]
In particular, \(\sum_\nu b_\nu\leq U_b\).

For the Witt space \(W_s^m\) over \(\overline{\F}_p\) put \(P=p^{s-1}\).
Give slot \(j\) degree weight \(p^j\) and energy weight \(jp^j\).
Invariant derivatives are the coefficients obtained by adding independent
Witt increments. For each sufficiently large \(p\equiv1\pmod4\), the
simultaneous divisibility construction of \cite{w23:OpenAIVojta} gives a
nonzero scalar polynomial \(f_p\) on this space, of weighted degree at
most \((m+1)AP\) and at most \((1+\epsilon)AP\) in each Witt variable.
For every derivative \(\partial^{[\alpha]}f_p\) with
\(\operatorname{wt}(\alpha)\leq2msP\), its expression in the pair
coordinates of any pattern has the following divisibility. Replace
each marked coordinate by \(G^{e_{\nu i}}Y_i+\Delta_i\) in the Witt ring.
The coefficients of increment monomials in \(\Delta\) of weight at most
\(P\) are divisible by \(G_0^{b_\nu P}\).

Here are the dimension checks in \cite{w23:OpenAIVojta},
\vojlines{3243}{3380}. Write \(s'=s-1\), \(u=\sum_{j=1}^{s'}1/j\),
\(\Lambda=(ms'+1)/u\geq1\), and \(\Delta_{\rm mesh}=m(s')^2/A\).
In both parameter choices
\[
 2\Delta_{\rm mesh}<\tau/(8m),\qquad
 (1+\Delta_{\rm mesh}/\Lambda)^{ms'}<2.
\]
In the general case \(u>2^{V_0^2-1}\), \(m\leq V_0/10\), and
\(C_0+1<2^{V_0}\), \(1+2N<2^{V_0}\) for the source's
\(C_0=(2E+1)(m+1)\). The latter bounds follow from
\(E\leq1000(r+d+w+\lceil\log_2(2M)\rceil)^3\) and
\(\log_2 N\leq r(d+2E+1)\). The bound on the atypical fraction is
\(4m(8m/\tau)^2/u^2<2^{-V_0^2}\). After removing the common
monomial count and the factor \((AP)^m\), the dimension lower
bound \(\tfrac12(\tau/(2m))^m\) exceeds the cost bound
\(2^{(m+1)V_0-V_0^2}\).

For \eqref{w23:eq:specialparameters}, \(u>2^{400}\),
\(C_0+1<2^{15}\), and \(1+2N<2^{54}\). The fraction of atypical
positive-slot monomials is less than \(2^{-700}\). The same
dimension comparison is \(2^{-353}>2^{54+120-700}\).
For both choices the translation and derivative losses are controlled by
\[
 m\tau\leq\epsilon,\qquad
 2rE\tau+\frac{\tau}{4m}<\frac{\epsilon}{2},\qquad
 (2E+s)(2ms+1)\leq\frac{\epsilon A}{2}.
\]
The linear conditions use only the fixed list of patterns. The numerical
saving for a tuple using these divisibilities is proved below.

\smallskip\noindent\textbf{The allowance for four pairs.}
We can isolate the cost of the jets. Write
\(C_s=(2000+s)(16s+1)\), \(D_0=AP\) and \(\delta=D_0/2^{46}\).
For fixed nonnegative integers \(A,s\), consider all nonnegative
integers \(P,b,h,j\) with
\(h\le8000\), \(j\le(16s+1)P\) and \(b\le(h-1-10^{-3})D_0\).
Then
\[
 b+(2000+s)j+D_0+2\delta\le (D_0-2\delta)h
\]
holds throughout this range if and only if
\[
 C_s\le \bigl(10^{-3}-8001/2^{45}\bigr)A .
\]
Indeed substitution of the upper bounds leaves the cost
\(C_sP+2\delta(h+1)\) to be paid from \(10^{-3}D_0\).
Taking \(h=8000\) and \(P=1000\) makes both upper bounds
integral, so equality in those substitutions proves necessity.

In particular \(A\ge1001C_s\) suffices. Under the four-pair
hypothesis \(\log s\ge2^{400}\), even the exact condition above
gives \(2^{46}s\le s^2\le C_s\le A\), as required for the pattern
estimate. Thus the quadratic bound suffices for the auxiliary
polynomial with the stated pattern and characteristic conditions.
The necessity argument varies \(P\) freely. It gives no lower
bound for polynomial existence when \(P=p^{s-1}\).
We keep \eqref{w23:eq:specialparameters} for the remaining estimates.

Set \(a_0=(m+1)A\), \(a_{j+1}=a_j(1+a_j)\), and \(D=a_{m(s-1)}\).
The elimination identity in \cite{w23:OpenAIVojta}, \vojlines{3394}{3415},
gives a nonzero ordinary polynomial \(B_p\) of total degree at most \(D\)
and scalar Witt polynomials \(R_\alpha\) such that
\begin{equation}\label{w23:eq:elimination}
 B_p(X_0^P)=
 \sum_{\operatorname{wt}(\alpha)\leq2msP} R_\alpha(X)
                  \,\partial^{[\alpha]}f_p(X).
\end{equation}
Thus \(B_p\) and \(D\) can be fixed before any target is chosen.

\section{Arithmetic inputs at a target}\label{w23:sec:target}

For the rest of the proof put
\begin{gather*}
 Z_c=10^6+s+A+N+r+d+M,\qquad C=Z_c^{20},\qquad C_*=C+4,\qquad
 \rho=\zeta=(10^4 C)^{-1},\\
 B=2^{Z_c^6},\qquad K=2^{2B^4},\qquad Q=K^2,\qquad n=K^6,\qquad
 X=nB,\qquad H_*=2^{2X^2}.
\end{gather*}
The elimination degree controls the scale range.
Indeed
\[
 \log_2 D\leq 2^{m(s-1)}\log_2(2(m+1)A)
               \leq2^{2Z_c^2}<\log_2 K=2^{4Z_c^6+1}.
\]
Consequently \(H_*\) absorbs the logarithmic height of the scales.
The choice of \(Z_c\) saves the two exponential levels of the
elimination recurrence in the parameters of the finite obstruction.

Suppose a tuple satisfies \eqref{w23:eq:failure} with \(H\geq H_*\).
Write \(V=\sum_i\log|M_{j_i}(P_i)|\) for the sum of the logarithms
of the absolute minimizing values in the original coordinates.
For each pair choose an integer scale \(1\leq q_i\leq D+1\).
Let \(x\in\Z^m\) have pairs \(q_iT_i(a_i,c_i)\), using the chosen
primitive representatives \(P_i=[a_i:c_i]\), and write
\(W_x=\sum_{j=1}^m\log^+|x_j|\), where
\(\log^+u=\log\max(1,u)\) for \(u\geq0\).

\subsection{Rounding contact orders}
For each prime \(\ell\mid\calR\) on each factor choose a marked
form of maximal order \(v_i(\ell)\), allowing zero. Put
\(\Sigma=\sum_{\ell,i}v_i(\ell)\log\ell\).
If two forms both vanish modulo \(\ell^k\) on an original pair,
their adjugate matrix shows that \(\ell^k\) divides their
determinant because the pair is primitive. The discarded orders
are thus bounded by the total determinant contribution, at most
\(r\binom d2\log(2M^2)\). At the real place an original pair is
recovered from any two marked values by a matrix with max-norm
operator norm at most \(2M\). Thus each nonminimizing value is at
least \(\exp(h(P_i))/(2M)\) in absolute value. It follows that
\begin{equation}\label{w23:eq:sigma}
\begin{gathered}
 (d-1)H+V-r(d-1)\log(2M)-r\binom d2\log(2M^2)\leq\Sigma,\\
 \Sigma\leq dH+rd\log(2M).
\end{gathered}
\end{equation}
\begin{equation}\label{w23:eq:wx}
 H-r\log(2M)
 \leq W_x\leq H+V+r\log(2M)+2r\log(D+1).
\end{equation}
For the lower bound in \eqref{w23:eq:wx}, the inverse of the unimodular
change of coordinates has operator norm at most \(2M\).

For \(\ell\mid\calR\) use the exponents
\[
 c_\ell=\max\{1,\lfloor\max_i v_i(\ell)/E\rfloor\},\qquad
 e_{\nu i}=\lfloor v_i(\ell)/c_\ell\rfloor,
\]
choosing any fixed form on a pair with \(v_i(\ell)=0\). This gives a
pattern in the prescribed list. Define \(g_\nu\) as the product of the
\(\ell^{c_\ell}\) assigned to \(\nu\), with the empty product equal to
\(1\). The \(g_\nu\) are pairwise coprime, \(g_\nu^{e_{\nu i}}\) divides
\(M_{\nu i}(x)\), and \(\sum_\nu d_\nu^*\log g_\nu\leq\Sigma\).
The divisibility is preserved by all the scales \(q_i\).

At \(\ell\), passing from \(\sum_i v_i(\ell)-1\) to
\(c_\ell(\sum_i e_{\nu i}-1)\) loses zero when \(c_\ell=1\) and at most
\((r+1)c_\ell\) otherwise. Summing the losses gives
\[
 \sum_\nu(d_\nu^*-1)\log g_\nu
 \ \geq\ \Sigma-\log\calR-(r+1)\Sigma/E.
\]
Put \(W=\prod_\nu g_\nu^{b_\nu}\) and \(D_0=\log W/H\).
The coefficient loss from replacing \(d_\nu^*-1\) by \(b_\nu/A\)
is at most \((\epsilon+1/A)\Sigma\). The size errors in
\eqref{w23:eq:sigma}--\eqref{w23:eq:wx}, added together, are smaller than
\(10Z_c^4 K\), using \(D<K\) and \(r,d,M\leq Z_c\).
Since \(H\geq H_*\) and \(w\leq Z_c\), their sum is at most \(H/(1000w)\).
In particular, \(W_x\leq3H\) and \(\Sigma\leq(d+1)H\).
By \eqref{w23:eq:failure}, the initial margin
\(\Sigma-\log\calR-W_x\) is at least \(H/w-H/(1000w)\).
In the general case the rounding, coefficient loss, and extra
\(\epsilon W_x\) cost at most \(6H/(1000w)\) altogether.
For positive additions, each prime divides at most one of \(a_i,b_i,c_i\)
on a pair, so \(\Sigma=\sum_i\log(a_i b_i c_i)\leq3H\). We use
\((a_i,c_i)\) when \(a_i\leq b_i\) and \((b_i,-c_i)\) otherwise.
Since \(\max(a_i,b_i)\geq c_i/2\), these charts give
\[
 \Sigma-W_x\geq H-4\log2-2\sum_i\log q_i .
\]
Above the cutoff, the last two terms cost at most \(H/1000\).
The initial margin is at least \((1/16-1/1000)H\). Contact rounding,
coefficient truncation, and the extra \(\epsilon W_x\) cost at most
\(15H/1000\), \(6H/1000\), and \(3H/1000\), respectively.
The resulting margin exceeds \(H/32\).
Thus in both cases
\begin{equation}\label{w23:eq:saving}
 A\leq D_0\leq(d+1)A,\qquad
 D_0\geq (1+\epsilon)A\,W_x/H+A/(2w).
\end{equation}
For \(D_0\geq A\) use the lower bound in \eqref{w23:eq:wx}; the upper
estimate uses \(\sum_\nu d_\nu^*\log g_\nu\leq\Sigma\).

\subsection{Digit labels and congruent representatives}
Before choosing a certificate prime, take the target integers \(x_j\),
\(g_\nu\), the quotients \(y'_{\nu i}=M_{\nu i}(x)/g_\nu^{e_{\nu i}}\),
and integers \(h_\nu\) satisfying
\begin{equation}\label{w23:eq:bezout}
        \sum_\nu h_\nu\prod_{\mu\ne\nu}g_\mu^{b_\mu}=1 .
\end{equation}
The complementary products have gcd one. Repeated two-term B\'ezout
gives \(h_\nu\) with log-plus size at most \((d+1)ANH\), since each
complementary product is at most \(W\leq\exp((d+1)AH)\).
Each target integer has log-plus size at most \(Z_c^4H\).

Encode each integer \(v\) with its own signed digits in base
\(\theta=\lceil \exp(H/K)\rceil\), using at most
\(1+K\log^+|v|/H\) digits. The label \(z_*\) consists of the base and the
digits. Its length \(f\) satisfies \(f\leq F=KZ_c^8\leq Q\).
Regarding the base and digits as indeterminates yields integer
polynomials for \(x_j,g_\nu,y'_{\nu i},h_\nu\). The degree of each is
at most \(KZ_c^5\). The polynomial
\(m_0=\prod_\nu g_\nu^{b_\nu}\) satisfies
\begin{equation}\label{w23:eq:m0deg}
 m_0(z_*)=W,\qquad
 \deg m_0\leq KD_0+U_b\leq K(D_0+1),\qquad
 \|m_0\|_1\leq F^{U_b}
\end{equation}
where \(\|\cdot\|_1\) is the sum of absolute coefficients.
In the sequel a label is an integer vector of this same length
satisfying the exact quotient and B\'ezout identities in the integer
values of its digit polynomials.

Use \(Z\) for the Witt variables of a label, \(Z_0\) for its base slots,
and \(U=Z_0^P\), with powers taken coordinatewise.
Let \(f_\alpha=(\partial^{[\alpha]}f_p)(x(Z))\). On all jets at labels
through weight \(P/2\), the construction in \cite{w23:OpenAIVojta},
\vojlines{3717}{3809}, gives
\begin{equation}\label{w23:eq:jetdiv}
                  f_\alpha\equiv m_0(U)L_\alpha .
\end{equation}
Indeed the quotient identities give the substitutions used in
Section~\ref{w23:sec:aux} with differences vanishing at the centers.
The base-slot factor for each pattern gives a factor
\(g_\nu(U)^{b_\nu}\) on the truncated jets. The B\'ezout identity
\eqref{w23:eq:bezout} and Frobenius on the base slots combine these factors
to obtain \eqref{w23:eq:jetdiv}.

If \(B_p(\bar x)\ne0\), equation \eqref{w23:eq:elimination} supplies
an \(\alpha\) with \(f_\alpha(z_*)\ne0\). The center is the integer
Witt lift, so the \(P\)-th powers of its base slots are \(\bar x\).
Use the two representatives
\[
 F_a=f_\alpha,\qquad F_b=m_0(U)L_\alpha .
\]
Their common value is nonzero at the target and their jets agree at all
labels through weight \(P/2\). The per-variable bound before substitution,
preserved by invariant differentiation, and \eqref{w23:eq:saving} give
\begin{equation}\label{w23:eq:repbounds}
 \deg F_a\leq (1+\epsilon)AP(KW_x/H+m)\leq KP(D_0-1).
\end{equation}
Here \((1+\epsilon)m/K\leq1/(4w)\) and \(A/(4w)\geq1\).
Both representatives have degree at most \(KCP\) and energy at most
\(CP\). For the latter bounds, the retained expression for one pattern
in the divisibility construction has degree at most
\((m+1)A(2E+2)P\leq Z_c^4P\) before digit substitution.
Dividing out its base-slot factor cannot increase degree or energy.
The subsequent Witt substitution has ordinary degree at most
\((2E+2)KZ_c^5\leq KZ_c^7\), so the resulting degree is at most
\(KZ_c^{11}P\) and the energy is at most \(sZ_c^4P\) by the Witt
ring substitution rule. The base-slot B\'ezout factors and \(m_0(U)\)
add at most \(KZ_c^5(2U_b+1)P\) to the degree and carry zero energy.
These bounds are within the stated \(C\).

\section{Probes and finite thresholds}\label{w23:sec:probes}

Use
\begin{gather*}
 d_a=D_0-\tfrac12,\qquad d_b=C,\qquad H_o=(C+1)H,\qquad T=\lceil H_o\rceil,\\
 J=\lfloor\rho T\rfloor,\qquad j_0=\lfloor J/2\rfloor,\qquad
 b_{\rm sim}=\lfloor e^{-10X}T\rfloor .
\end{gather*}
The obstruction uses \(k=K\) and height parameter \(H_o\).
The threshold lemma of \cite{w23:OpenAIVojta} accepts \(M_{\rm thr}=2^{Z_c^5}\).
For its numerical list, \(U_s=3s^3 2^s\leq2^{2s}\) and \(W_0\leq s^3\).
The transport constants satisfy
\[
 \gamma^{-1}\leq Z_c^{22},\quad a^{-1}\leq Z_c^{44},\quad
 \beta^{-1}\leq Z_c^{47},\quad
 \lambda_{\rm tr}^{-1}\leq Z_c^6,\quad
 C_{\rm mask}\leq \frac{2(\kappa+1)}{\lambda_{\rm tr}}\leq Z_c^{60}.
\]
Here \(a\) is the aperture in the source, \(L_0^{\rm tr}=4s^2\) its
transport degree constant, and \(\lambda_{\rm tr}\) its transport
parameter. The dimension bound satisfies
\(\log_2 C_{\rm dim}=W_0\log_2(2L_0^{\rm tr}/a)<Z_c^5\).
In particular, \((2U_s)^s\leq 2^{3s^2}\) and the remaining factors in
the threshold list are below \(M_{\rm thr}\).
The defining parameters satisfy
\[
 B>M_{\rm thr}^{1000},\quad K>2^{B^4},\quad Q^2\mid n,\quad n>K,
 \quad H_o>2^{X^2}.
\]
These are the finite thresholds in \cite{w23:OpenAIVojta},
\vojlines{1533}{1563} and \vojlines{2788}{2814}.
For later estimates, \(C\leq K\), \(U_b\leq Z_c^3\), \(F\leq K^2\), and
\(s\,2^N Z_c^{10}<K\) follow directly from the definitions of \(B,K,Z_c\).

The first comparison has a precise margin. Put \(Z=Z_c\) and
\(R=M_{\rm thr}\). For integers \(1\le u\le 2^{Z^4}\) and \(j\ge0\),
\[
                  (uR)^j<B\quad\Longleftrightarrow\quad j<Z .
\]
Indeed \(R^Z=B\), whereas
\((Z-1)(Z^5+Z^4)=Z^6-Z^4<Z^6\).
Thus even the enlarged Taylor width \(2Z^3R\) has the same cutoff,
since \(2Z^3\le 2^{1+3Z}\le 2^{Z^4}\) for \(Z\ge2\).
This accounts for the exponent \(1000\) in the first comparison.
The other estimates still use the full choice of \(Z_c\).

\subsection{Target probes}
Use the two row blocks of Taylor coefficients from
\cite{w23:OpenAIVojta}, \vojlines{3915}{4019}. In ordinary label variables
\(Z'\), put
\[
 h_a(Z')=1,\qquad h_b(Z')=m_0(Z')^{T-2J},\qquad
 L_\bullet=\lceil Kd_\bullet T\rceil+J-\deg h_\bullet .
\]
Both \(L_\bullet\) are at least \(J\), by \eqref{w23:eq:m0deg} and
\(D_0+1<C\). At any label \(z\), the full block \(S_{z,\bullet}\) has
entries
\[
 S_{z,\bullet}[(\bullet,I),R]=
 [u^R]\big(h_\bullet(z+u)(z+u)^I\big),
 \qquad |I|\leq L_\bullet,\quad |R|\leq J,
\]
and zero entries in the other block's rows. Restrict the target blocks
to \(|R|\leq j_0\) to obtain \(S_1,S_2\). They have full column rank:
translated monomials span the truncated Taylor space and multiplication
by \(h_\bullet(z_*+u)\) is invertible there since \(W\ne0\).
The common row and column counts of \(S_1,S_2\) are
\[
 r_{\rm mat}=\sum_\bullet\binom{f+L_\bullet}{f},\qquad
 d_{\rm mat}=\binom{f+j_0}{f}.
\]
With \(T\ge f\), \(L_\bullet\leq2KCT\), and \(j_0\geq\rho T/3\),
\begin{align*}
 \log r_{\rm mat} &\leq \log2+F\log(3KCT)<H_o,\\
 \log(r_{\rm mat}/d_{\rm mat}) &\leq \log2+F\log(9KC/\rho)<n .
\end{align*}
For example, \(T\leq2H_o\), \(\log(6KC)\leq\sqrt{H_o}\), and
\(1+2F\sqrt{H_o}<H_o\) prove the first strict bound. For the second,
\(9KC/\rho\leq 9\cdot 10^4 K^3<K^4\), so
\(\log(9KC/\rho)<4\log K<K\).

Write \(\|\cdot\|_\infty\) for maximum-entry norm. The coefficient norm
of a row polynomial before translation is at most
\(\|m_0\|_1^T\). Its total degree is at most \(T(Kd_\bullet+1)\).
Thus for a full block,
\begin{equation}\label{w23:eq:blocknorm}
 \log^+\|S_{z,\bullet}\|_\infty\leq
 T U_b\log F + T(Kd_\bullet+1)\log(1+\|z\|_\infty).
\end{equation}
The first term can be omitted for block \(a\). At \(z_*\),
\(\log(1+\theta)\leq H/K+\log3\), so both blocks have log norm
at most \(TH(C+1)\), while block \(a\) has log norm at most
\(TH(d_a+1/50)\). In fact
\[
 1/K+\bigl((KC+1)\log3+U_b\log F\bigr)/H<1/50 .
\]
Also \(\|z_*\|_\infty\leq\exp(2H_o/K)\).
Every entry of \(S_2\) is divisible by \(W^{T-3J}\), since a coefficient
of order at most \(j_0\) uses nonconstant terms from at most \(j_0\)
of the factors \(m_0\). Bound the local minimum using \(S_1\) at
infinity and \(S_2\) at finite primes. The resulting upper bound is
\[
 TH\bigl(d_a+1/50-(1-3\rho)D_0\bigr) < -TH/3\leq-\zeta TH_o.
\]
Here \(3\rho D_0<1/100\) and \((C+1)\zeta<1/100\).
These are the size, rank and saving conditions at the target.

\subsection{Helpers and simulation}
Choose \(\lceil e^{901X}\rceil\) distinct primes \(\ell\) dividing
none of the \(g_\nu\) with
\[
                e^{-400X}H_o\leq\log\ell\leq e^{-399X}H_o.
\]
There are at least \(\lfloor e^{950X}\rfloor\) primes in the interval
before exclusions. To see this, apply Bertrand's postulate to consecutive
doubling intervals beginning at
\(\lceil\exp(e^{-400X}H_o)\rceil\). Their logarithmic length fits because
\(e^{-400X}H_o\geq e^{1001X}\). At most \((d+1)e^{400X}\) primes
are excluded, since \(\sum_\nu\log g_\nu\leq(d+1)H\).

At each chosen prime \(\ell\), lift the integer value of \(g_\nu\)
modulo \(\ell^s\) successively, imposing also the congruence \(1\) modulo
the product of the earlier lifts. Choose the least positive representative.
The lifted divisors are pairwise coprime and prime to \(\ell\), and their
total logarithmic size is at most \(s2^N\log\ell\).
Lift each coordinate \(x_j\) to be divisible by the \(2E\)-th power
of their product, still matching the target modulo \(\ell^s\). The quotient
equations now give integer values of \(y'_{\nu i}\) with the required
residues. Correct least-residue lifts of \(h_\nu\) using a B\'ezout vector
of the lifted complementary products: multiply that vector by one
minus the current B\'ezout sum. This changes each residue by a multiple
of \(\ell^s\).

The log-plus sizes of the resulting \(h_\nu\) are bounded by
\(((N+1)U_b s2^N+s+N+2)\log\ell\), using successive two-term
B\'ezout. The corresponding bound for coordinates and quotients is
\((s+2Es2^N)\log\ell+\log(4M^2)\), since the marked forms in the
chosen chart have coefficients bounded by \(2M^2\).
Lift the base and all higher digits to least residues and choose each
units digit to give the chosen integer. This adds at most
\((Fs+2)\log\ell\) to the log-plus bound. The resulting label \(z_\ell\)
satisfies \(z_\ell\equiv z_*\bmod\ell^s\) and
\[
 \log^+\|z_\ell\|_\infty\leq K^4\log\ell\leq e^{-390X}H_o.
\]
\medskip

Let \(M_\ell\) translate the degree-\(J\) Taylor coefficients at the
helper to coefficients of order at most \(j_0\) at \(z_*\).
Use least nonnegative residues for its entries modulo
\(\ell^{b_{\rm sim}}\). The coefficient in this translation from
\(u^R\) to \(u^\alpha\), when \(R\geq\alpha\) coordinatewise, is
\(\binom R\alpha(z_*-z_\ell)^{R-\alpha}\). When \(|R|>J\) and
\(|\alpha|\leq j_0\) it is divisible by \(\ell^{s(J+1-j_0)}\).
The inequality \(s(J+1-j_0)>b_{\rm sim}\) follows from
\(e^{-10X}<\rho/4\). Hence
\[
 D_\ell=(S_{z_\ell,a}-S_{z_\ell,b})M_\ell
       \equiv S_1-S_2\pmod{\ell^{b_{\rm sim}}}.
\]
Using \eqref{w23:eq:blocknorm}, the count of degree-\(J\) Taylor columns, and
\(\|M_\ell\|_\infty\leq\ell^{b_{\rm sim}}\), we find
\begin{align*}
 \log^+\|D_\ell\|_\infty
 &\leq \log2+f\log(f+J)+T U_b\log F\\
 &\quad+T(KC+1)(K^4+1)\log\ell+b_{\rm sim}\log\ell\\
 &\leq TK^8\log\ell\leq e^{-150X}TH_o .
\end{align*}
For the middle inequality \(F\leq K^2\) and \(\log(f+J)\leq2T\)
suffice with the chosen parameters. The labels are indexed separately,
with one singleton helper group per simulation prime. Their number is
at most \(e^{999X}\) and the number of primes is at least \(e^{900X}\).
This verifies the helper and simulation conditions of the obstruction.

\section{Witt certificates and the rational equation}\label{w23:sec:certificates}

All the integer data in Section~\ref{w23:sec:probes} are fixed for the target
independently of the certificate prime \(p\). Suppose \(p\) is large
enough for Section~\ref{w23:sec:aux}, \(p\equiv1\pmod4\), and
\(B_p(\bar x)\ne0\). The representatives of Section~\ref{w23:sec:target}
agree to weight \(P/2\) on the label jets. Use
\[
 \Phi_b=F_b^T,\qquad
 \Phi_a=\sum_{j\leq\lfloor2\rho T\rfloor}
                 \binom{T}{j}F_a^{T-j}(F_b-F_a)^j .
\]
They agree through weight \(\rho TP\) and share a nonzero target value.
The energies are at most \(CTP\) and the degrees are at most
\(Kd_\bullet TP\) since \(D_0-1+2\rho C<d_a\).
The factor \(m_0(U)^T\) divides \(\Phi_b\).

For the ordinary-variable separation in \cite{w23:OpenAIVojta},
\vojlines{4204}{4268}, pull out \(m_0(U)^T\) in block \(b\) and
divide all remaining base exponents by \(P\) with remainder. The
remainder terms in the Witt variables have degree at most
\(CTP+f(P-1)\leq (C+1)TP\).
Expand each term in \(U\) around \(Z'\) to ordinary order \(2J\).
This preserves the product jets through Witt weight \(\rho TP\)
and ordinary order \(J\), since \(U-Z'=\xi_0^P-u\) at each product jet.
At most \(J\) factors from each increment survive. The Witt degree is
at most \((C+2)TP\) and the ordinary degree is at most \(Kd_\bullet T\).
In the second block the factor \(m_0(Z')^{T-2J}=h_b(Z')\) survives.
The pairing lemma \cite{w23:OpenAIVojta}, \vojlines{4149}{4202}, now gives
a matrix over \(\F_p\) of Witt degree at most \((C+2+\rho)TP\leq C_*TP\).
On the required jets it acts as the identity on \(S_1\) at the target
and annihilates each \(D_\ell\) at its helper. This checks the
certificate condition.

If \(B_p(\bar x)\ne0\) at infinitely many of these primes, the fixed
integer data would therefore contradict the finite one-target
obstruction. Consequently \(B_p(\bar x)=0\) for all sufficiently large
primes \(p\equiv1\pmod4\), for each high failing tuple and all the allowed
scales. For every positive integer \(L\), a prime divisor of
\((2\cdot L!)^2+1\) exceeds \(L\) and is \(1\bmod4\). Thus the
progression supplies arbitrarily large certificate primes.

In each chart apply Lemma~\ref{w23:lem:rank} to the scaled integer
targets from Section~\ref{w23:sec:target}, then apply Lemma~\ref{w23:lem:scale}
to their pairs. The resulting separately homogeneous polynomial has
total degree at most \(D\) and vanishes on the unscaled high failures
in that chart. Pull back by the invertible \(T_i\) and take the product
over the \(d^r\) charts, or the sixteen charts for the positive
additions. This is a nonzero separately homogeneous
equation over \(\Q\) of total degree at most \(d^rD\) vanishing on all
high failures.

For a failure with \(H<H_*\), the primitive coordinates of the first
point have absolute value at most \(2^{2H_*}\). Multiply by a product
of linear forms in the first pair, one for each such projective point.
There are fewer than \(2^{4H_*+4}\) points in that box. The resulting
polynomial vanishes on all failures and has total degree less than
\begin{equation}\label{w23:eq:sharperbound}
                 d^rD+2^{4H_*+4}<2^{8H_*},
\end{equation}
since \(d^r\leq N<K\) and \(D<K\).

To express \eqref{w23:eq:sharperbound} as a tower, let
\(b_*=V_0^2+5\) in the general case and \(b_*=407\) for
\eqref{w23:eq:specialparameters}. In both cases \(Z_c<2A\). In the general
case \(\log_2 Z_c<1+2V_0+4\cdot2^{V_0^2}\). For the special
parameters \(\log_2 Z_c<1001+2^{404}\). Thus
\(3+6\log_2 Z_c<2^{b_*}\) and
\[
 5+4Z_c^6<T_2(b_*),\qquad
 32B^4<T_3(b_*),\qquad K^{16}<T_4(b_*).
\]
Finally \(\log_2(8H_*)=3+2X^2<K^{16}\) since \(B<K\).
Consequently \(2^{8H_*}<T_6(b_*)\), which proves
Theorem~\ref{w23:thm:exception}.

\section{Counting with exact and partial support}\label{w23:sec:count}

A nonzero separately homogeneous polynomial \(G\) of maximum
pair degree \(D'\) cannot vanish on the Cartesian power of
\(D'+1\) distinct projective points. For one pair this is the
root bound for a binary form, including the point at infinity.
For several pairs, fix all but the first. If the polynomial in the
first pair vanishes on those points, all its coefficients vanish
on the remaining Cartesian power. Induction then gives \(G=0\).

\begin{proof}[Proof of Theorem~\ref{w23:thm:main}]
For \(a+b=c\) primitive and positive, \(c^3\geq4\rad(abc)\).
If every row is supported on \(S\) and has radical at least
\(P_S^\delta\), an \(r\)-tuple of rows satisfies
\[
 \frac{15}{16}\sum_i\log c_i
 \ \geq\ \frac{5r}{16}(\delta\log P_S+\log4)
 \ >\ \log\calR
 \qquad\text{when }r=\left\lceil\frac{16}{5\delta}\right\rceil.
\]
Here \(\calR\leq P_S\) and the \(\log4\) term supplies strictness
even at the endpoints. Apply the grid bound and
Theorem~\ref{w23:thm:exception} with \(F_0(a,c)=ac(c-a)\),
\(d=3,w=16,M=2\). When \(\delta=4/5\), four factors suffice
and the special parameters give the bound \(T_6(407)\). The same
bound applies to the exact radical \(R\) by taking \(S\) to be
the primes dividing \(R\).

For the condition with extra primes take \(r=4\). Write \(I_*\)
and \(J_*\) for the products of the inside and outside factors
of the four additions. Their joint radical divides \(BJ_*\), and
multiplying \(B^4J_i^{11}\leq I_i^5\) gives
\(B^{16}J_*^{11}\leq I_*^5\). Thus
\[
 \calR^{16}\leq(BJ_*)^{16}\leq(I_*J_*)^5
                   <\Bigl(\prod_i c_i\Bigr)^{15}.
\]
The last inequality uses \(I_iJ_i=\rad(a_i b_i c_i)<c_i^3\).
This is again \eqref{w23:eq:failure} with the special four-factor
parameters, so the same interpolation bound applies.
\end{proof}

In particular, the condition holds if \(I=B\) and \(J\leq B^{1/11}\).
It also holds if \(\log I\geq\delta\log B\) and
\(\log J\leq\eta\log B\) with \(5\delta-11\eta\geq4\).

For example, \(1+55=56\) has radical \(770\) and \(1+384=385\)
has radical \(2310\). With \(S=\{2,3,5,7,11\}\), both meet the
four-fifths condition, since \(P_S=3\cdot770\) and \(770>3^4\).
They belong to the same partially supported collection.

\begin{corollary}[Split binary forms with partial support]\label{w23:cor:split}
Use the hypotheses and notation of Theorem~\ref{w23:thm:exception}.
For \(0<\delta\leq1\) take \(r=\lceil4d/(\lambda\delta)\rceil\)
in \(V_0\). For every finite set \(S\) the number of rational points
outside the marks whose radical \(R(P)\) is supported on \(S\)
and satisfies \(R(P)\geq P_S^\delta\) is less than \(T_6(V_0^2+6)\).
In particular this is an explicit bound for exact radical fibers
of a split primitive squarefree form, with \(\delta=1\).
\end{corollary}

\begin{proof}
For all points supported on \(S\) with
\(h(P)>\log P_S/(r\lambda)\), the \(r\)-fold Cartesian power
satisfies \eqref{w23:eq:failure}. Hence there are fewer than
\(T_6(V_0^2+5)\) such points. If \(R(P)\geq P_S^\delta\), then
\[
 h(P)\ \geq\ \frac{\delta\log P_S}{d}-\log(2M).
\]
This follows from \(\log R(P)\leq\log|F_0(P)|
\leq d h(P)+d\log(2M)\). For \(\log P_S>2d\log(2M)/\delta\)
this lower bound implies the strict height condition above.

For the remaining \(S\) the same grid argument applies to points
of height greater than
\(\bigl(2d\log(2M)/\delta+1\bigr)/(r\lambda)\). Points of smaller or
equal height have \(h(P)\leq\tfrac12\log(2M)+1\), so their number
is at most \((2e\sqrt{2M}+1)^2\) by counting primitive coordinates.
This count plus \(T_6(V_0^2+5)\) is below \(T_6(V_0^2+6)\).
\end{proof}

\section{A lower bound from complete tables}\label{w23:sec:data}

We regrouped the two complete tables of positive \(S\)-unit solutions
from von K\"anel and Matschke \cite[Theorem B]{w23:vonKaenelMatschke} by
the exact radical \(R=\rad(abc)\). The table counts additions up
to exchange of the two addends.

For \(R\leq10^7\), we checked \(432{,}408\) rows. The largest fiber had \(378\) elements, attained at \(R=9{,}699{,}690\). For support in the first 16 primes, we checked \(1{,}663{,}449\) rows. The largest fiber had \(1{,}723\) elements, attained at \(R=32{,}589{,}158{,}477{,}190{,}044{,}730\).

We check \(0<a\leq b<c\), \(a+b=c\), and \(\gcd(a,b)=1\).
It divides \(abc\) by all powers of each prime dividing the stated radical
and checks that the remainder is \(1\) and each required prime occurs.
It rejects repeated rows in each fiber. The two tables agree on all
\(3{,}570\) shared radicals. Completeness in these ranges comes from
\cite{w23:vonKaenelMatschke}. The companion script
\texttt{radical\_multiplicity.py} records the byte hashes of the
\href{https://raw.githubusercontent.com/bmatschke/solving-classical-diophantine-equations/97034f286c52b8e64f82bf00816a561aa01e26cd/s-unit-equation/solutions_uptoRadical_10000000.txt}{bounded-radical table}
and the
\href{https://raw.githubusercontent.com/bmatschke/solving-classical-diophantine-equations/97034f286c52b8e64f82bf00816a561aa01e26cd/s-unit-equation/solutions_2_3_5_7_11_13_17_19_23_29_31_37_41_43_47_53.txt}{first-sixteen-primes table}.

For \(R=\prod_{p\leq53}p\), all \(1{,}723\) rows have distinct addends,
giving exactly \(3{,}446\) ordered additions for this \(R\).
For the four-factor three-marked line with \(w=16\), every nonzero
exceptional equation for \eqref{w23:eq:failure} must have degree at
least \(3{,}446\) in at least one coordinate pair, since its zero
set contains the Cartesian fourth power of this fiber.

For the full-core condition with \(B=3{,}233{,}230\), the
possibilities are \(J=1,3\). Indeed \(3^{11}\leq B<4^{11}\),
and \(J\) is coprime to the even core \(B\). The bounded-radical
table gives \(64\) ordered additions with radical \(B\) and \(756\)
with radical \(3B\), for \(820\) in this collection.

\section{Exceptional degrees for nonsplit forms}\label{w23:sec:belyi}

Theorem A of \cite{w23:OpenAIVojta} on the product of lines marked
by a reduced divisor gives a computable exceptional set and hence,
by interpolation, a computable fiber bound. We obtain a numerical
degree estimate by pulling back the three-marked equation along a
Belyi map. Murty and Pasten use the count of preimages of the three
marks in their scalar \(abc\) transfer \cite[Section~4]{w23:MurtyPasten}.
Here we estimate the joint radical and the degree of the pulled-back
equation.

\begin{lemma}\label{w23:lem:belyi}
For a finite Galois-stable set \(Z\subset\PP^1(\overline{\Q})\),
one can construct a nonconstant morphism
\(\beta\colon\PP^1_\Q\to\PP^1_\Q\) whose branch values and the images
of \(Z\) all lie in \(\{0,1,\infty\}\).
\end{lemma}

\begin{proof}
We recall the classical constructive proof
\cite{w23:Khadjavi,w23:MurtyPasten}. Track the images of \(Z\) and the
branch values of the running map. If a finite tracked value has
maximal degree \(k>1\), postcompose with its minimal polynomial.
The whole conjugacy class maps to zero. Other images have degree
at most their previous degree, and new finite branch values have
degree at most \(k-1\) because they come from roots of the
derivative. Iteration makes the tracked set rational.

Include \(0,1,\infty\) in this set. For any other tracked rational
value choose a M\"obius permutation of the three marks taking that
value to \(t_0=a/b\in(0,1)\) in lowest terms. Postcompose with
\[
 t\longmapsto (t/t_0)^a\big((1-t)/(1-t_0)\big)^{b-a}.
\]
This polynomial sends \(t_0\) to \(1\), the two finite marks to
\(0\), and \(\infty\) to \(\infty\). Its only possible finite
critical points are \(0,1,t_0\), so all branch values are among
the three marks. Each step decreases the number of tracked
values outside that set.
\end{proof}

Let \(F\in\Z[X,Y]\) be a primitive squarefree binary form of degree
\(d\geq3\). Choose \(\beta=[U:V]\) from Lemma~\ref{w23:lem:belyi} for
the geometric roots of \(F\), with integral forms \(U,V\) of the
same degree \(n\) and without common geometric zeros. Let \(G\) be
the product of the primitive irreducible factors of \(UV(U-V)\)
that do not divide \(F\), each taken once, with \(G=1\) for the
empty product. Let \(q\geq1\) be the absolute content of
\(UV(U-V)\). Write \(\|\cdot\|_1\) for the sum of the absolute
coefficients. Let \(K_\beta\geq1\) be an integer such that
\begin{equation}\label{w23:eq:belyiheight}
 h(\beta(P))\geq n h(P)-\log K_\beta
 \qquad\text{for all }P\in\PP^1(\Q).
\end{equation}
For a specific choice, put \(\Delta=|\operatorname{Res}(U,V)|\)
and let \(A_j,B_j\) be integral forms of degree \(n-1\) with
\(\Delta X^{2n-1}=A_1U+B_1V\) and
\(\Delta Y^{2n-1}=A_2U+B_2V\), obtained by the adjugate of the
Sylvester matrix. We can take
\(K_\beta=\max\{1,\|A_1\|_1+\|B_1\|_1,\|A_2\|_1+\|B_2\|_1\}\).
At a primitive pair these identities imply that the gcd of the
image coordinates divides \(\Delta\). Applying the identity for the
larger input coordinate bounds the maximum of the unnormalized
image coordinates below by \(\Delta\exp(nh(P))/K_\beta\). Division
by the gcd gives \eqref{w23:eq:belyiheight}.

\begin{theorem}[Numerical pullback bound]\label{w23:thm:belyi}
For integers \(r,s\geq1\),
there exists a nonzero separately homogeneous polynomial over \(\Q\)
vanishing on all tuples off the roots of \(F\) with
\begin{equation}\label{w23:eq:belyifailure}
 \log\rad\!\left(\prod_i |F(P_i)|\right)
   < \left(d-2-\frac{1}{16s}\right)\sum_i h(P_i).
\end{equation}
Its total degree is less than
\begin{align}
 D_{\beta,s}(r)
 &=nT_6\!\left(10^{12}(r+32ns+5)^8+5\right)\nonumber\\
 &\qquad +r(n+2-d)+\bigl(2 C_\beta^{32sr}+1\bigr)^2,
 \qquad C_\beta=qK_\beta\|G\|_1 .\label{w23:eq:belyidegree}
\end{align}
Here \(F(P_i)\) is evaluated in primitive integer coordinates.
\end{theorem}

\begin{proof}
Riemann--Hurwitz gives \(n+2\) distinct geometric points above the
three marks. The total ramification is \(2n-2\), and it is all
above those values. Thus the squarefree primitive part of
\(UV(U-V)\) is \(FG\) up to sign and \(\deg G=n+2-d\).

Let \(H=\sum_i h(P_i)\) and \(\calR_F=\rad(\prod_i|F(P_i)|)\).
If no image point is a mark, denote the joint radical of the
image tuple by \(\calR_\beta\). Reduction to primitive image
coordinates only removes prime divisors. The factors of the
unnormalized image values therefore give
\[
 \log\calR_\beta\leq
 \log\calR_F+(n+2-d)H+r\log\|G\|_1+\log q .
\]
Use Theorem~\ref{w23:thm:exception} for \(0,1,\infty\) with
\(w=32ns\) and \(M=2\). The height comparison and
\eqref{w23:eq:belyifailure} give
\begin{align*}
 \left(1-\frac{1}{32ns}\right)\sum_i h(\beta(P_i))
      -\log\calR_\beta
 &\geq
 \left(d-2-\frac{1}{32s}\right)H-\log\calR_F-r\log C_\beta\\
 &> \frac{H}{32s}-r\log C_\beta .
\end{align*}
For \(H\geq32sr\log C_\beta\), the target exceptional equation
consequently vanishes. Its pullback multiplies the degree by \(n\)
and is nonzero because the product map is surjective. Multiplying
by \(\prod_iG(P_i)\) handles tuples whose image hits a mark.
For the remaining tuples the first point has primitive coordinates
of absolute value at most \(C_\beta^{32sr}\). A product of linear
factors in the first pair, one for each point in this box, suffices
to make the equation vanish there. The degree contributions are
those of \eqref{w23:eq:belyidegree}.
\end{proof}

\begin{corollary}[Nonsplit radical fibers]\label{w23:cor:nonsplit}
Under the same hypotheses, put \(A_F=\|F\|_1\),
\(\lambda=d-2-1/16\), and \(r=\lceil 2d/(\lambda\delta)\rceil\)
for \(0<\delta\leq1\).
For every squarefree \(B\geq1\) the number of points off the marks
with \(\rad|F(P)|\mid B\) and \(\rad|F(P)|\geq B^\delta\) is less
than \(D_{\beta,1}(r)+(2A_F+1)^2\).
\end{corollary}

\begin{proof}
Each point has \(dh(P)\geq\delta\log B-\log A_F\), and the joint
radical divides \(B\). If \(\log B>2\log A_F/\delta\), all
\(r\)-tuples satisfy \eqref{w23:eq:belyifailure}. Otherwise the same
holds for \(r\)-tuples of points all of height greater than
\(\log A_F/d\). Interpolation bounds the former fiber or the
high-height part of the latter fiber by \(D_{\beta,1}(r)\).
Count the remaining points in the primitive coordinate box
\(|a|,|c|\leq A_F\).
\end{proof}

\section{Elliptic and superelliptic curves}\label{w23:sec:curves}

\subsection{Elliptic denominator radicals}

Fix a nonsingular integral model \(E:y^2=x^3+A x+B\). For a
finite rational point write \(x=a/b^2\), \(y=v/b^3\), where
\(b>0\) and \(\gcd(a,b)=1\). At a prime where \(x\) has negative
valuation, the leading cubic term dominates, so
\(2v_p(y)=3v_p(x)\); at the other primes \(y\) is integral.
This gives the stated denominator shape. Set
\[
 M_E=1+|A|+|B|,\qquad F_E(X,Y)=Y(X^3+AXY^2+BY^3).
\]

\begin{theorem}[Denominator-radical bound]\label{w23:thm:elliptic}
Fix
\(0<\delta\leq1\) and \(\eta\geq0\). For any squarefree integer
\(S\geq1\), put \(I=\gcd(S,\rad(b))\) and \(J=\rad(b)/I\).
The number of finite rational points satisfying
\(I\geq S^\delta\) and \(J\leq S^\eta\) is at most
\[
 2D_{\beta,s}(r)+2(2M_E^{2k}+1)M_E^k,
 \qquad
 r=\left\lceil\frac{2}{\delta}\right\rceil,\quad
 s=\left\lceil\frac{1+\eta/\delta}{2}\right\rceil,\quad
 k=\left\lceil2(1+\eta/\delta)\right\rceil,
\]
where \(\beta\) is chosen for \(F_E\) in Theorem~\ref{w23:thm:belyi}.
In particular, exact denominator radicals use
\(\delta=1,\eta=0\) and \(r=2\).
\end{theorem}

\begin{proof}
For \(h=h([a:b^2])\), the equation gives \(F_E(a,b^2)=b^2v^2\)
and, for \(v\ne0\),
\[
 \log|v|\leq \tfrac32 h+\tfrac12\log M_E .
\]
Write \(L=\log S\), \(e_i=\log J_i\), \(H=\sum_i h_i\).
The joint radical of the denominators has weight at most
\(L+\sum_i e_i\), and \(h_i\geq 2(\delta L+e_i)\).
Since \(r\delta\geq2\) and \(e_i\leq\eta L\),
\[
 \frac Lr+e_i
 \leq \frac{\delta/2+\eta}{\delta+\eta}(\delta L+e_i)
 \leq \left(\frac12-\frac{\delta}{4(\delta+\eta)}\right)h_i .
\]
After subtracting the denominator and numerator contributions
from the height term of \eqref{w23:eq:belyifailure}, the remaining
lower bound is
\[
 \left(\frac{\delta}{4(\delta+\eta)}-\frac1{16s}\right)H
      -\frac r2\log M_E
 \ \geq\ \frac{\delta}{8(\delta+\eta)} H-\frac r2\log M_E .
\]
It is positive if every \(h_i>2k\log M_E\). Points with \(v=0\)
have integral \(x\) of absolute value at most \(M_E\), by the
monic root bound. Thus the equation of Theorem~\ref{w23:thm:belyi}
vanishes on the Cartesian power of the \(x\)-coordinates above
the cutoff. Interpolation and the at most two points over each
\(x\) give the first term. For the others,
\(|a|\leq M_E^{2k}\) and \(1\leq b\leq M_E^k\), giving the
second term.
\end{proof}

\subsection{A cover for each short Weierstrass model}

For \(A=0\) use \(\beta=x^3/(-B)\), and for \(B=0\) use
\(\beta=-x^2/A\). If \(AB\ne0\), the polynomial
\[
 \psi(x)=1+\frac{27}{4A^3}(x^3+Ax)^2
\]
has finite critical values among \(0,1\). Its derivative has
zeros only where \(x^3+Ax=0\) or \(3x^2+A=0\), giving values
\(1\) and \(0\), respectively. The three zeros of the cubic all
map to \(1+27B^2/(4A^3)\), which is outside the three marks by
nonsingularity and \(AB\ne0\). Normalize this rational into
\((0,1)\) and apply one polynomial from Lemma~\ref{w23:lem:belyi}.
The resulting degree is \(6b_0\), with \(b_0\) the denominator
of the normalized rational, so \(b_0\leq4|A|^3+27B^2\).

For \(E:y^2=x^3-2\), the map \(x^3/2\) admits a sharper
estimate by using Theorem~\ref{w23:thm:exception} directly on the
target, with \(r=2\) and \(w=48\). Take \(\delta=\eta=1\) in
the notation of Theorem~\ref{w23:thm:elliptic}. The product for
the three target marks, before primitive normalization, is
\(2a^3 b^6v^2\) up to sign. Thus the joint logarithmic radical
of a pair of images is at most
\(L+e_1+e_2+\tfrac52H+\log 6\). The normalized image heights
sum to at least \(3H-2\log 2\), since
\(\gcd(a^3,2b^6)\) divides \(2\). Subtracting gives
\[
 \frac{47}{48}\sum_i h(\beta(P_i))-\log\calR_\beta
 \ \geq\ \frac{7}{16}H-L-e_1-e_2-\log24
 \ \geq\ H/16-\log24.
\]
The last comparison uses \(L/2+e_i\leq 3h_i/8\), from
\(e_i\leq L\) and \(h_i\geq2(L+e_i)\).
Every finite rational point has image off the marks, since
\(x=0\) would give \(y^2=-2\) and \(x^3=2\) has no rational
solution. Cubing is injective over \(\Q\), so interpolation
bounds the points with \(h>8\log24\) by
\(2T_6(10^{12}\cdot55^8+5)\).
The low heights give at most \(2(2\cdot24^8+1)24^4<2^{62}\)
further points. For \(t\geq2\), the difference
\(T_5(t+1)-T_5(t)\) is at least \(2^t\), so
\(T_6(t+1)\geq16 T_6(t)\). Both terms together are less than
\[
 T_6(10^{12}\cdot55^8+6).
\]
This bounds all points with \(\rad(b)=SJ\), \(J\leq S\), for
any fixed \(S\), including every exact denominator-radical fiber.

\subsection{Superelliptic point counts}

The implication from \(abc\) to Mordell via ramification is due
to Elkies \cite{w23:Elkies}. We use the exceptional degree to obtain
a numerical count for the following class of equations.

\begin{theorem}\label{w23:thm:superelliptic}
Let \(C\) be the
smooth projective normalization of \(y^m=f(x)\), where
\(m\geq2\) and \(f\in\Z[x]\) is monic and squarefree of
degree \(d\geq2\). Suppose \(C\) has genus at least two.
Put \(A_f=\|f\|_1\) and take \(\beta\) for
\(F(X,Y)=Y^{d+1} f(X/Y)\). Then
\[
 \# C(\Q)\leq m\bigl[D_{\beta,m}(1)+(2A_f+1)A_f+1\bigr].
\]
\end{theorem}

\begin{proof}
Let \(g_0=\gcd(m,d)\) and \(\ell=m/g_0\). At primes where
\(x\) has negative valuation, the leading term yields
\(m v_p(y)=d v_p(x)\). Hence \(x=a/b^\ell\), \(y=v/b^{d/g_0}\)
with \(b>0\) and \(a,b\) coprime. For \(v\ne0\) we obtain
\(F(a,b^\ell)=b^\ell v^m\), and with \(h=h([a:b^\ell])\) this
gives
\[
 \log\rad|F(a,b^\ell)|
 \leq \log b+\log|v|
 \leq (1/\ell+d/m)h+(\log A_f)/m .
\]
The projection to the \(x\)-line has degree \(m\). The \(d\)
simple roots contribute \(m-1\) each to the ramification sum.
At infinity put \(t=1/x\). After absorbing the unit in
\(f(x)=t^{-d}(1+O(t))\) into an \(m\)th power over
\(\overline{\Q}[[t]]\), the local equation has \(g_0\) branches
of index \(\ell\), contributing \(m-g_0\) in total.
Riemann--Hurwitz therefore gives
\(2g(C)-2=m(d-1)-d-g_0\). In Theorem~\ref{w23:thm:belyi} use
\(r=1,s=m\), and the binary degree \(d+1\). The residual height
coefficient is
\[
 d-1-\frac1{16m}-\frac d m-\frac1\ell
   =\frac{2g(C)-2-1/16}{m}\geq\frac{31}{16m}.
\]
Thus above \(\log A_f\) every finite \(x\)-coordinate is a zero
of the exceptional equation. Any rational root of \(f\) is
integral with absolute value at most \(A_f\), so all such
points are in the low-height box. This box contains at most
\((2A_f+1)A_f\) rational \(x\)-coordinates. Each fiber of the
projection contains at most \(m\) points, including the fiber
over infinity.
\end{proof}

\section*{Verification scope}

The numerical bounds use the finite inputs of the version of Vojta's
preprint specified in Section~\ref{w23:sec:source}. We use the existence
and degrees of the exceptional polynomials.

The separate companion script \texttt{check\_belyi\_transfer.cjs}
checks the normalized height and radical estimates for \(6{,}854\)
primitive pairs in the \(x^3/2\) example. It also enumerates the
finite rational points with \(h(x)\leq8\log3\) on \(y^2=x^3-2\),
giving \((3,\pm5)\) and \((129/100,\pm383/1000)\).
The contact and table replays also supply finite arithmetic checks
within their tested ranges.

We list the bounds on height and degree in the \hyperlink{kmformal}{guide to the formal proofs}.

\KMfinish

%% file: src/chapters24-24.tex
\KMstart{24}
\def\KMchap{24}\def\KMguide{kmpart6}\def\KMpart{VI}\def\KMrunning{Integral descent on the three-pointed line}\def\KMbridge{Writing \(x=a/c\) in \hyperlink{work23}{Chapter~23} singled out the points \(0,1,\infty\) on the projective line. We keep the marked line and change the objects under study. Which filtered bundles given separately at each prime descend to a single integral object?}
\def\chaptername{Chapter 24\space\textperiodcentered\space\S}
\KMarticle
\KMreset{corollary}
\KMreset{definition}
\KMreset{example}
\KMreset{hypothesis}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{remark}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother


\hypersetup{pdftitle={Toward an Absolute Shtuka \textemdash\space Witt Divisors and Integral Descent on the Three-Pointed Line},
  pdfauthor={Komorebi P.},pdfsubject={Realization Calculus. Collected edition 1.0, including Supplements 153 to 155},
  bookmarksdepth=2,bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=1,pdfdisplaydoctitle=true}
\allowdisplaybreaks[2]
\setlength{\emergencystretch}{2em}
\raggedbottom\widowpenalty=8000\clubpenalty=8000
\setcounter{tocdepth}{1}\setcounter{secnumdepth}{2}
\setlist{topsep=4pt,itemsep=2pt,parsep=0pt,leftmargin=1.6em}
\colorlet{Accent}{black}\colorlet{Soft}{white}\colorlet{Ink}{black}\colorlet{Quiet}{black}
\newenvironment{insight}{\par\smallskip\noindent}{\par\smallskip}
\newenvironment{scopebox}{\par\smallskip\noindent}{\par\smallskip}
\newcommand{\partnote}[2]{\part{#1}\noindent #2\par}
\newcommand{\concord}[1]{\par\smallskip{\small\noindent\textit{Source note.} #1\par}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\renewcommand{\arraystretch}{1.18}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Y}{\mathcal Y}
\newcommand{\LL}{\mathcal L}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\scite}[2]{\hyperref[w24:src:#1]{\textup{[Note~#1, \S#2]}}}
\newcommand{\sref}[1]{\S\ref{w24:s:#1}}
\newcommand{\cross}[1]{\S\ref{w24:ch:#1}}
\newcommand{\localhyp}{Hypothesis~\ref{w24:hyp:local}}
\newcommand{\dlog}{d\log}
\newcommand{\chap}[2]{\par\Needspace{9\baselineskip}\section{#1}\label{w24:ch:#2}}
\newcommand{\involume}[2]{\hyperref[w24:#1]{#2}}
\newcommand{\suppcontents}{\renewcommand{\baselinestretch}{.96}\small\selectfont}

\newcommand{\paperfigure}[4][.98]{%
  \begin{figure}[!htbp]\KAnchor{#3}
  \centering
  \KMchaptergraphic[width=#1\linewidth]{figures/plate-#2.pdf}
  \caption{#4}\label{w24:fig:#3}
  \end{figure}}

%
\colorlet{Kpine}{KMteal}
\colorlet{Kclay}{KMrust}
\colorlet{Kblue}{KMnavy}
\definecolor{Kink}{gray}{0}
\definecolor{Kmuted}{gray}{0.2039}
\definecolor{Kgrid}{gray}{0.5451}
\colorlet{Kmist}{KMmint}
\colorlet{Ksand}{KMsand}
\colorlet{Accent}{Kpine}\colorlet{Soft}{Kmist!55}
\colorlet{Ink}{Kink}\colorlet{Quiet}{Kmuted}
\tikzset{
  every picture/.append style={color=Kpine,text=Kink,line width=.65pt,line cap=round,line join=round},
  kg/.style={draw=Kgrid,line width=.42pt},
  ka/.style={draw=Kmuted,line width=.67pt},
  kt/.style={draw=Kpine,line width=1.45pt},
  kc/.style={draw=Kclay,line width=1.35pt},
  kb/.style={draw=Kblue,line width=1.25pt},
  kl/.style={font=\rmfamily\small,text=Kmuted},
  kh/.style={anchor=west,font=\rmfamily\bfseries\footnotesize,text=Kpine,inner sep=0pt},
  km/.style={font=\footnotesize,text=Kink,inner sep=1.5pt}
}
\newcommand{\KDot}[3]{\fill[#3] ({#1},{#2}) circle[radius=2.6pt];}
\newcommand{\KDia}[3]{\fill[#3] ({#1},{#2+3.4})--({#1+3.4},{#2})--({#1},{#2-3.4})--({#1-3.4},{#2})--cycle;}
\newcommand{\Khead}[3]{\node[kh] at (#1,#2) {#3};}
\newcommand{\KDiagram}[2]{%
 \begin{figure}[!htbp]\KAnchor{#1}
 \centering
 \begin{tikzpicture}[x=1pt,y=1pt,>=stealth,font=\small,inner sep=2.1pt]
 \csname KHexPlate24:#1\endcsname%
 \end{tikzpicture}
 \caption{#2}\label{w24:fig:#1}
 \end{figure}}
\newcommand{\KAnchor}[1]{\par\nointerlineskip\hbox{\hypertarget{w24:art.#1}{}}\nobreak\nointerlineskip}
\newcommand{\KLink}[1]{\hyperlink{w24:art.#1}{\ref*{w24:fig:#1}}}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother

\KMbegin
\expandafter\def\csname KMF/24/figures/plate-01.pdf\endcsname{1}%
\expandafter\def\csname KMP/24/figures/plate-01.pdf\endcsname{1}
\expandafter\def\csname KMF/24/figures/plate-02.pdf\endcsname{2}%
\expandafter\def\csname KMP/24/figures/plate-02.pdf\endcsname{2}
\expandafter\def\csname KMF/24/figures/plate-03.pdf\endcsname{3}%
\expandafter\def\csname KMP/24/figures/plate-03.pdf\endcsname{3}
\expandafter\def\csname KMF/24/figures/plate-04.pdf\endcsname{4}%
\expandafter\def\csname KMP/24/figures/plate-04.pdf\endcsname{4}
\expandafter\def\csname KMF/24/figures/plate-05.pdf\endcsname{5}%
\expandafter\def\csname KMP/24/figures/plate-05.pdf\endcsname{5}
\expandafter\def\csname KMF/24/figures/plate-06.pdf\endcsname{6}%
\expandafter\def\csname KMP/24/figures/plate-06.pdf\endcsname{6}
\expandafter\def\csname KMF/24/figures/plate-07.pdf\endcsname{7}%
\expandafter\def\csname KMP/24/figures/plate-07.pdf\endcsname{7}
\expandafter\def\csname KMF/24/figures/plate-08.pdf\endcsname{8}%
\expandafter\def\csname KMP/24/figures/plate-08.pdf\endcsname{8}
\expandafter\def\csname KMF/24/figures/plate-09.pdf\endcsname{9}%
\expandafter\def\csname KMP/24/figures/plate-09.pdf\endcsname{9}
\expandafter\def\csname KMF/24/figures/plate-10.pdf\endcsname{10}%
\expandafter\def\csname KMP/24/figures/plate-10.pdf\endcsname{10}
\expandafter\def\csname KMF/24/figures/plate-11.pdf\endcsname{11}%
\expandafter\def\csname KMP/24/figures/plate-11.pdf\endcsname{11}
\expandafter\def\csname KMF/24/figures/plate-12.pdf\endcsname{12}%
\expandafter\def\csname KMP/24/figures/plate-12.pdf\endcsname{12}
\expandafter\def\csname KMF/24/figures/plate-13.pdf\endcsname{13}%
\expandafter\def\csname KMP/24/figures/plate-13.pdf\endcsname{13}
\expandafter\def\csname KMF/24/figures/plate-14.pdf\endcsname{14}%
\expandafter\def\csname KMP/24/figures/plate-14.pdf\endcsname{14}
\expandafter\def\csname KMF/24/plate-01.pdf\endcsname{1}%
\expandafter\def\csname KMP/24/plate-01.pdf\endcsname{1}
\expandafter\def\csname KMF/24/plate-02.pdf\endcsname{2}%
\expandafter\def\csname KMP/24/plate-02.pdf\endcsname{2}
\expandafter\def\csname KMF/24/plate-03.pdf\endcsname{3}%
\expandafter\def\csname KMP/24/plate-03.pdf\endcsname{3}
\expandafter\def\csname KMF/24/plate-04.pdf\endcsname{4}%
\expandafter\def\csname KMP/24/plate-04.pdf\endcsname{4}
\expandafter\def\csname KMF/24/plate-05.pdf\endcsname{5}%
\expandafter\def\csname KMP/24/plate-05.pdf\endcsname{5}
\expandafter\def\csname KMF/24/plate-06.pdf\endcsname{6}%
\expandafter\def\csname KMP/24/plate-06.pdf\endcsname{6}
\expandafter\def\csname KMF/24/plate-07.pdf\endcsname{7}%
\expandafter\def\csname KMP/24/plate-07.pdf\endcsname{7}
\expandafter\def\csname KMF/24/plate-08.pdf\endcsname{8}%
\expandafter\def\csname KMP/24/plate-08.pdf\endcsname{8}
\expandafter\def\csname KMF/24/plate-09.pdf\endcsname{9}%
\expandafter\def\csname KMP/24/plate-09.pdf\endcsname{9}
\expandafter\def\csname KMF/24/plate-10.pdf\endcsname{10}%
\expandafter\def\csname KMP/24/plate-10.pdf\endcsname{10}
\expandafter\def\csname KMF/24/plate-11.pdf\endcsname{11}%
\expandafter\def\csname KMP/24/plate-11.pdf\endcsname{11}
\expandafter\def\csname KMF/24/plate-12.pdf\endcsname{12}%
\expandafter\def\csname KMP/24/plate-12.pdf\endcsname{12}
\expandafter\def\csname KMF/24/plate-13.pdf\endcsname{13}%
\expandafter\def\csname KMP/24/plate-13.pdf\endcsname{13}
\expandafter\def\csname KMF/24/plate-14.pdf\endcsname{14}%
\expandafter\def\csname KMP/24/plate-14.pdf\endcsname{14}
\let\KMOriginalGraphics\includegraphics
\DeclareDocumentCommand{\KMchaptergraphic}{O{}m}{%
  \ifcsname KMF/24/#2\endcsname
    \typeout{KMF:24:\csname KMF/24/#2\endcsname}%
    \csname KMpacked/fig24-\csname KMF/24/#2\endcsname\endcsname{#1}%
  \else
    \PackageError{Volume}{Unknown graphic #2 in work 24}{Check the figure map.}%
  \fi
}

\KMflowpart\KMflexfloats
\hypertarget{work24}{}\label{work24}\pdfbookmark[1]{24. Toward an Absolute Shtuka — Witt Divisors and Integral Descent on the Three-Pointed Line}{workmark24}
\expandafter\def\csname KHexPlate24:as-parity\endcsname{%

\Khead{2}{143}{SUCCESSIVE HALVING}
\Khead{235}{143}{MULTIPLICITY}
\Khead{357}{143}{RESIDUE}
\draw[kg] (0,130)--(422,130);
\foreach \x/\y/\n in {20/108/4,98/108/2,176/108/1,98/66/6,176/66/3,176/24/5}{
 \node (a\n) at (\x,\y) {$\ifnum\n=1\relax t\else t^{\n}\fi$};}
\draw[kt,->] (a4)--(a2);\draw[kt,->] (a2)--(a1);\draw[kc,->] (a6)--(a3);
\foreach \y/\n/\res/\co in {108/3/t/Kpine,66/2/0/Kclay,24/1/{t^5}/Kpine}{
 \draw[kg] (201,\y)--(235,\y);
 \node at (275,\y) {$\n\bmod 2$};
 \draw[->,ka] (315,\y)--(353,\y);
 \node[text=\co,font=\normalsize] at (386,\y) {$\res$};}
\draw[kg] (2,87)--(420,87) (2,45)--(420,45);
}%
\expandafter\def\csname KHexPlate24:circle-moments\endcsname{%

\draw[kg] (6,52)--(237,52);
\draw[kt] (237,52) arc[start angle=0,end angle=180,radius=111pt];
\foreach \i in {0,...,6}{
\draw[kg] ({126+111*cos(30*\i)},{52+111*sin(30*\i)})--({126+111*cos(30*\i)},18);
\KDot{126+111*cos(30*\i)}{52+111*sin(30*\i)}{Kpine}}
\draw[kc] (237,52)--(181.5,148.13);
\draw[ka] (126,52)--(181.5,148.13);
\draw[ka] (153,52) arc[start angle=0,end angle=60,radius=27pt];
\node[fill=white,km] at (160,71) {$\theta$};
\node[above] at (187,152) {$T$};
\node[right] at (242,52) {$1$};
\draw[ka,->] (242,18)--(3,18);
\foreach \i in {0,...,6}{\fill[Kblue] ({126+111*cos(30*\i)},18) circle[radius=1.9pt];}
\foreach \x/\t in {237/0,181.5/1,126/2,70.5/3,15/4}{\node[km,below] at (\x,14) {$\t$};}
\draw[kg] (267,10)--(267,161);
\Khead{287}{147}{SQUARED CHORD}
\node[anchor=west,text=Kclay] at (284,118) {$X=|1-T|^2$};
\node[anchor=west] at (284,88) {$\theta=\pi/3\ \Rightarrow\ X=1$};
\Khead{287}{56}{MOMENTS}
\node[anchor=west] at (284,26) {$\displaystyle\int X^n d\mu=\binom{2n}{n}$};
}%
\expandafter\def\csname KHexPlate24:equal-halves\endcsname{%

\foreach \x/\c in {0/Kmist,1/Ksand}{
 \fill[\c] ({26+113*\x},14) -- plot[domain={\x/2}:{(\x+1)/2},samples=36,variable=\t] ({26+226*\t},{14+29*exp(ln(4)*\t)}) -- ({139+113*\x},14) -- cycle;}
\foreach \y in {1,2,4}{
 \draw[kg] (26,{14+29*\y})--(252,{14+29*\y});
 \node[left,km] at (23,{14+29*\y}) {$\y$};}
\draw[ka,->] (26,14)--(263,14) node[right] {$x$};
\draw[ka,->] (26,14)--(26,141);
\draw[kt] plot[domain=0:1,samples=52,variable=\t] ({26+226*\t},{14+29*exp(ln(4)*\t)});
\draw[ka,dashed] (139,14)--(139,72);
\foreach \x/\t in {26/0,139/{1/2},252/1}{\node[below] at (\x,12) {$\t$};}
\node at (78,31) {$A$}; \node at (195,57) {$2A$};
\KDot{139}{72}{Kpine}
\node[above,text=Kpine] at (183,103) {$4^x$};
\Khead{292}{123}{THE TWO AREAS}
\node[anchor=west] at (289,90) {$A=\displaystyle\int_0^{1/2}4^x\,dx$};
\node[anchor=west] at (289,55) {$2A=\displaystyle\int_{1/2}^{1}4^x\,dx$};
\node[anchor=west] at (289,21) {$3A=\tfrac32 m(2)=m(4)$};
}%
\expandafter\def\csname KHexPlate24:ghost-columns\endcsname{%

\node (o) at (218,124) {shared input $z_0$};
\Khead{2}{124}{WITT COORDINATES}
\Khead{315}{124}{GHOST VALUES}
\draw[kg] (2,108)--(422,108);
\foreach \p/\y/\col in {2/82/Kpine,3/27/Kclay}{
 \node[anchor=west,text=\col] at (0,\y) {$p=\p$};
 \node (a\p) at (80,\y) {$z_{\p,1}$};\node (b\p) at (146,\y) {$z_{\p,2}$};
 \draw[->,draw=\col] (a\p)--(b\p);
 \draw[->,draw=\col] (171,\y)--(204,\y);
 \draw[draw=\col] (218,\y-17)--(212,\y-17)--(212,\y+17)--(218,\y+17);}
\draw[kg] (2,55)--(422,55);
\node[anchor=west] at (225,92) {$z_0^2+2z_{2,1}$};
\node[anchor=west] at (225,72) {$z_0^4+2z_{2,1}^{\,2}+4z_{2,2}$};
\node[anchor=west] at (225,37) {$z_0^3+3z_{3,1}$};
\node[anchor=west] at (225,17) {$z_0^9+3z_{3,1}^{\,3}+9z_{3,2}$};
}%
\expandafter\def\csname KHexPlate24:lattice-graph\endcsname{%

\foreach \y in {1,2,3}{\draw[kg] (23,{14+45*\y})--(275,{14+45*\y});\node[left,km] at (20,{14+45*\y}) {$\y$};}
\draw[ka,->] (23,14)--(285,14) node[right] {$x$};
\draw[ka,->] (23,14)--(23,167);
\foreach \x in {-2,-1,0,1,2}{\draw[kg] ({149+63*\x},14)--({149+63*\x},161);\node[below] at ({149+63*\x},12) {$\x$};}
\draw[kt] plot coordinates {(23.000,118.087) (24.969,116.972) (26.938,115.862) (28.906,114.758) (30.875,113.658) (32.844,112.564) (34.812,111.475) (36.781,110.391) (38.750,109.313) (40.719,108.240) (42.688,107.173) (44.656,106.111) (46.625,105.055) (48.594,104.004) (50.562,102.959) (52.531,101.920) (54.500,100.887) (56.469,99.860) (58.438,98.838) (60.406,97.823) (62.375,96.814) (64.344,95.810) (66.312,94.813) (68.281,93.822) (70.250,92.837) (72.219,91.859) (74.188,90.887) (76.156,89.921) (78.125,88.961) (80.094,88.008) (82.062,87.062) (84.031,86.122) (86.000,85.189) (87.969,84.262) (89.938,83.342) (91.906,82.429) (93.875,81.523) (95.844,80.623) (97.812,79.730) (99.781,78.844) (101.750,77.965) (103.719,77.093) (105.688,76.227) (107.656,75.369) (109.625,74.518) (111.594,73.674) (113.562,72.837) (115.531,72.007) (117.500,71.184) (119.469,70.368) (121.438,69.559) (123.406,68.758) (125.375,67.964) (127.344,67.177) (129.312,66.397) (131.281,65.624) (133.250,64.859) (135.219,64.101) (137.188,63.351) (139.156,62.607) (141.125,61.871) (143.094,61.142) (145.062,60.421) (147.031,59.707) (149.000,59.000) (150.969,58.301) (152.938,57.608) (154.906,56.924) (156.875,56.246) (158.844,55.576) (160.812,54.913) (162.781,54.257) (164.750,53.609) (166.719,52.968) (168.688,52.334) (170.656,51.708) (172.625,51.089) (174.594,50.477) (176.562,49.872) (178.531,49.274) (180.500,48.684) (182.469,48.100) (184.438,47.524) (186.406,46.955) (188.375,46.393) (190.344,45.838) (192.312,45.290) (194.281,44.749) (196.250,44.215) (198.219,43.688) (200.188,43.168) (202.156,42.654) (204.125,42.148) (206.094,41.648) (208.062,41.155) (210.031,40.669) (212.000,40.189) (213.969,39.716) (215.938,39.250) (217.906,38.790) (219.875,38.336) (221.844,37.890) (223.812,37.449) (225.781,37.015) (227.750,36.587) (229.719,36.166) (231.688,35.751) (233.656,35.341) (235.625,34.939) (237.594,34.542) (239.562,34.151) (241.531,33.766) (243.500,33.387) (245.469,33.014) (247.438,32.647) (249.406,32.285) (251.375,31.930) (253.344,31.580) (255.312,31.235) (257.281,30.896) (259.250,30.563) (261.219,30.235) (263.188,29.912) (265.156,29.595) (267.125,29.283) (269.094,28.976) (271.062,28.675) (273.031,28.378) (275.000,28.087)};
\draw[kc,dashed] plot coordinates {(23.000,33.455) (24.969,33.666) (26.938,33.880) (28.906,34.098) (30.875,34.319) (32.844,34.545) (34.812,34.775) (36.781,35.008) (38.750,35.246) (40.719,35.488) (42.688,35.734) (44.656,35.984) (46.625,36.239) (48.594,36.499) (50.562,36.763) (52.531,37.032) (54.500,37.306) (56.469,37.585) (58.438,37.869) (60.406,38.158) (62.375,38.453) (64.344,38.752) (66.312,39.058) (68.281,39.369) (70.250,39.686) (72.219,40.009) (74.188,40.337) (76.156,40.673) (78.125,41.014) (80.094,41.362) (82.062,41.716) (84.031,42.077) (86.000,42.445) (87.969,42.821) (89.938,43.203) (91.906,43.593) (93.875,43.990) (95.844,44.395) (97.812,44.808) (99.781,45.229) (101.750,45.658) (103.719,46.096) (105.688,46.542) (107.656,46.997) (109.625,47.461) (111.594,47.935) (113.562,48.417) (115.531,48.910) (117.500,49.412) (119.469,49.925) (121.438,50.448) (123.406,50.981) (125.375,51.525) (127.344,52.081) (129.312,52.647) (131.281,53.226) (133.250,53.816) (135.219,54.418) (137.188,55.033) (139.156,55.661) (141.125,56.301) (143.094,56.955) (145.062,57.623) (147.031,58.304) (149.000,59.000) (150.969,59.711) (152.938,60.436) (154.906,61.177) (156.875,61.933) (158.844,62.706) (160.812,63.495) (162.781,64.301) (164.750,65.125) (166.719,65.966) (168.688,66.825) (170.656,67.702) (172.625,68.599) (174.594,69.515) (176.562,70.451) (178.531,71.408) (180.500,72.385) (182.469,73.384) (184.438,74.404) (186.406,75.448) (188.375,76.514) (190.344,77.603) (192.312,78.717) (194.281,79.856) (196.250,81.020) (198.219,82.210) (200.188,83.427) (202.156,84.670) (204.125,85.942) (206.094,87.243) (208.062,88.572) (210.031,89.932) (212.000,91.323) (213.969,92.745) (215.938,94.199) (217.906,95.687) (219.875,97.209) (221.844,98.765) (223.812,100.357) (225.781,101.986) (227.750,103.652) (229.719,105.357) (231.688,107.101) (233.656,108.886) (235.625,110.712) (237.594,112.580) (239.562,114.492) (241.531,116.448) (243.500,118.451) (245.469,120.500) (247.438,122.597) (249.406,124.744) (251.375,126.941) (253.344,129.190) (255.312,131.492) (257.281,133.849) (259.250,136.261) (261.219,138.731) (263.188,141.260) (265.156,143.849) (267.125,146.500) (269.094,149.214) (271.062,151.993) (273.031,154.839) (275.000,157.754)};
\KDot{149}{59}{Kink}
\node[anchor=west,km,fill=white] at (154,39) {$Q=1$};
\Khead{312}{147}{POSITIVE LOCUS}
\draw[kt] (311,118)--(335,118);\node[anchor=west] at (342,118) {$H(e^x)$};
\draw[kc,dashed] (311,91)--(335,91);\node[anchor=west] at (342,91) {$C(e^x)$};
\node[anchor=west] at (309,55) {$H(1)=C(1)=1$};
\node[anchor=west] at (309,28) {$x=\log Q$};
}%
\expandafter\def\csname KHexPlate24:lift-arc\endcsname{%

\draw[kg] (12,95)--(175,95) (102,5)--(102,185);
\draw[ka] (102,95) circle[radius=73pt];
\draw[kt,line width=3pt] (175,95) arc[start angle=0,end angle=45,radius=73pt];
\foreach \a in {0,90,180,270}{\KDot{102+73*cos(\a)}{95+73*sin(\a)}{Kpine}}
\foreach \a in {45,135,225,315}{\KDia{102+73*cos(\a)}{95+73*sin(\a)}{Kclay}}
\draw[ka] (102,95)--(153.62,146.62);
\draw[ka,->] (139,95) arc[start angle=0,end angle=45,radius=37pt];
\node[fill=white,km] at (126,104) {$\theta$};
\node[anchor=west,fill=white] at (182,95) {$1$};
\node at (164,157) {$\eta$};
\draw[kg] (210,10)--(210,180);
\draw[ka,->] (251,31)--(420,31) node[right] {$s$};
\draw[ka,->] (251,31)--(251,175) node[above] {$x_{\rm sp}$};
\draw[kg,dashed] (326,31)--(326,92)--(251,92);
\draw[kg,dashed] (401,31)--(401,153)--(251,153);
\draw[kt] plot[domain=0:1,samples=60,variable=\t] ({251+150*\t},{31+122*sin(90*\t)^2});
\foreach \x/\lab in {251/0,326/{1/2},401/1}{\node[below,km] at (\x,27) {$\lab$};}
\node[left,km] at (246,92) {$1/2$};\node[left,km] at (246,153) {$1$};
\KDot{251}{31}{Kpine}\KDot{326}{92}{Kink}\KDia{401}{153}{Kclay}
}%
\expandafter\def\csname KHexPlate24:lost-level\endcsname{%

\Khead{0}{127}{ROOT OF ORDER 27}
\Khead{238}{127}{QUOTIENT AT LEVEL THREE}
\node (a) at (40,90) {$\eta$};\node (b) at (172,90) {$\eta^{\,9}$};
\draw[->,kt] (a)--node[above] {$q\mapsto q^9$} (b);
\node at (327,92) {$u^{10}\mathbb F_3[z_3,u]/(u^{18})$};
\foreach \i in {6,...,19}{
\begin{scope}[shift={({15+30*(\i-6)},0)}]
\ifnum\i<10\fill[Kink!7] (-14,22) rectangle (14,49);\else
\ifnum\i<18\fill[Kmist] (-14,22) rectangle (14,49);\draw[kt] (-14,22)--(14,22);\else
\fill[Ksand] (-14,22) rectangle (14,49);\fi\fi
\node at (0,35) {$\i$};
\end{scope}}
\draw[kc,dashed] (360,16)--(360,56);
\node[kl] at (58,4) {exponent};
\node[kl] at (240,4) {eight surviving powers};
}%
\expandafter\def\csname KHexPlate24:mode-factors\endcsname{%

\Khead{3}{117}{MODE}
\fill[Kmist] (91,112) rectangle (103,123);\Khead{112}{117}{INTERIOR FACTORS}
\fill[Ksand] (267,112) rectangle (279,123);\Khead{288}{117}{TERMINAL FACTOR}
\draw[kg] (3,105)--(423,105);
\foreach \i in {1,...,4}{
 \node at (18,{119-25*\i}) {$\i$};
 \foreach \j in {1,...,4}{
  \ifnum\j>\i\relax\else
   \begin{scope}[shift={({-1+94*\j},{119-25*\i})}]
   \ifnum\j=\i
    \fill[Ksand] (-33,-10) rectangle (33,10);
    \node[text=Kclay] at (0,0) {$K_{\j}$};
   \else
    \fill[Kmist] (-33,-10) rectangle (33,10);
    \node at (0,0) {$1-zK_{\j}$};
    \node at (47,0) {$\cdot$};
   \fi
   \end{scope}
  \fi}}
}%
\expandafter\def\csname KHexPlate24:newton-block\endcsname{%

\foreach \i in {500,525,550,575,600,625}{
\draw[kg] ({69+2.39*(\i-500)},20)--({69+2.39*(\i-500)},128);
\node[km] at ({69+2.39*(\i-500)},8) {$\i$};}
\foreach \b/\y/\lim/\v in {2/112/500/503,3/72/600/603,4/32/620/623}{
 \node[anchor=west] at (1,\y) {$b=\b$};
 \fill[Kmist] ({69+2.39*(\lim-500)},\y-9) rectangle (367.75,\y+9);
 \draw[ka] (69,\y)--(367.75,\y);
 \draw[kb] ({69+2.39*(\lim-500)},\y-9)--({69+2.39*(\lim-500)},\y+9);
 \KDia{69+2.39*(\v-500)}{\y}{Kclay}
 \node[anchor=east,text=Kclay] at (422,\y) {$\v$};}
\Khead{0}{147}{PRECISION}
\Khead{338}{147}{DEGREE}
}%
\expandafter\def\csname KHexPlate24:normal-square\endcsname{%

\foreach \y/\x/\step/\v in {92/1/1/1,30/2/2/{1/2}}{
 \node[anchor=west] at (0,\y+10) {$X=\x$};
 \node[anchor=west,km] at (0,\y-8) {$B=\x^2$};
 \draw[ka,->] (60,\y)--(326,\y);
 \foreach \i in {-4,...,4}{
  \pgfmathtruncatemacro{\r}{mod(abs(\i),\step)}
  \ifnum\r=0 \KDot{190+30*\i}{\y}{Kpine}\fi
  \node[km,above] at ({190+30*\i},\y+3) {$\i$};}
 \draw[draw=Kclay,densely dashed] (220,\y-4)--(220,\y-15);
 \KDia{220}{\y-17}{Kclay}
 \node[anchor=west] at (339,\y) {$\|1\|=\v$};}
\draw[kg] (0,59)--(423,59);
}%
\expandafter\def\csname KHexPlate24:orbit-weight\endcsname{%

\foreach \y/\lab in {19/0,65/{1/2},111/1}{\draw[kg] (25,\y)--(241,\y);\node[left,km] at (22,\y) {$\lab$};}
\draw[ka,->] (25,19)--(251,19) node[right] {$v$};
\foreach \i in {-2,-1,0,1,2}{\node[below] at ({133+54*\i},14) {$\i$};}
\draw[kg,dashed] (133,19)--(133,111);
\draw[kt] plot coordinates {(25.000,33.101) (26.688,33.600) (28.375,34.118) (30.062,34.656) (31.750,35.214) (33.438,35.793) (35.125,36.395) (36.812,37.019) (38.500,37.667) (40.188,38.341) (41.875,39.040) (43.562,39.765) (45.250,40.519) (46.938,41.301) (48.625,42.114) (50.312,42.957) (52.000,43.833) (53.688,44.741) (55.375,45.685) (57.062,46.663) (58.750,47.679) (60.438,48.732) (62.125,49.825) (63.812,50.957) (65.500,52.131) (67.188,53.347) (68.875,54.606) (70.562,55.908) (72.250,57.256) (73.938,58.648) (75.625,60.086) (77.312,61.570) (79.000,63.100) (80.688,64.676) (82.375,66.296) (84.062,67.961) (85.750,69.668) (87.438,71.417) (89.125,73.204) (90.812,75.028) (92.500,76.885) (94.188,78.770) (95.875,80.680) (97.562,82.609) (99.250,84.550) (100.938,86.497) (102.625,88.442) (104.312,90.377) (106.000,92.292) (107.688,94.177) (109.375,96.021) (111.062,97.813) (112.750,99.541) (114.438,101.192) (116.125,102.754) (117.812,104.215) (119.500,105.562) (121.188,106.783) (122.875,107.867) (124.562,108.803) (126.250,109.583) (127.938,110.198) (129.625,110.642) (131.312,110.910) (133.000,111.000) (134.688,110.910) (136.375,110.642) (138.062,110.198) (139.750,109.583) (141.438,108.803) (143.125,107.867) (144.812,106.783) (146.500,105.562) (148.188,104.215) (149.875,102.754) (151.562,101.192) (153.250,99.541) (154.938,97.813) (156.625,96.021) (158.312,94.177) (160.000,92.292) (161.688,90.377) (163.375,88.442) (165.062,86.497) (166.750,84.550) (168.438,82.609) (170.125,80.680) (171.812,78.770) (173.500,76.885) (175.188,75.028) (176.875,73.204) (178.562,71.417) (180.250,69.668) (181.938,67.961) (183.625,66.296) (185.312,64.676) (187.000,63.100) (188.688,61.570) (190.375,60.086) (192.062,58.648) (193.750,57.256) (195.438,55.908) (197.125,54.606) (198.812,53.347) (200.500,52.131) (202.188,50.957) (203.875,49.825) (205.562,48.732) (207.250,47.679) (208.938,46.663) (210.625,45.685) (212.312,44.741) (214.000,43.833) (215.688,42.957) (217.375,42.114) (219.062,41.301) (220.750,40.519) (222.438,39.765) (224.125,39.040) (225.812,38.341) (227.500,37.667) (229.188,37.019) (230.875,36.395) (232.562,35.793) (234.250,35.214) (235.938,34.656) (237.625,34.118) (239.312,33.600) (241.000,33.101)};
\begin{scope}[shift={(0,130)},yscale=-1]
\draw[kc,dashed] plot coordinates {(25.000,33.101) (26.688,33.600) (28.375,34.118) (30.062,34.656) (31.750,35.214) (33.438,35.793) (35.125,36.395) (36.812,37.019) (38.500,37.667) (40.188,38.341) (41.875,39.040) (43.562,39.765) (45.250,40.519) (46.938,41.301) (48.625,42.114) (50.312,42.957) (52.000,43.833) (53.688,44.741) (55.375,45.685) (57.062,46.663) (58.750,47.679) (60.438,48.732) (62.125,49.825) (63.812,50.957) (65.500,52.131) (67.188,53.347) (68.875,54.606) (70.562,55.908) (72.250,57.256) (73.938,58.648) (75.625,60.086) (77.312,61.570) (79.000,63.100) (80.688,64.676) (82.375,66.296) (84.062,67.961) (85.750,69.668) (87.438,71.417) (89.125,73.204) (90.812,75.028) (92.500,76.885) (94.188,78.770) (95.875,80.680) (97.562,82.609) (99.250,84.550) (100.938,86.497) (102.625,88.442) (104.312,90.377) (106.000,92.292) (107.688,94.177) (109.375,96.021) (111.062,97.813) (112.750,99.541) (114.438,101.192) (116.125,102.754) (117.812,104.215) (119.500,105.562) (121.188,106.783) (122.875,107.867) (124.562,108.803) (126.250,109.583) (127.938,110.198) (129.625,110.642) (131.312,110.910) (133.000,111.000) (134.688,110.910) (136.375,110.642) (138.062,110.198) (139.750,109.583) (141.438,108.803) (143.125,107.867) (144.812,106.783) (146.500,105.562) (148.188,104.215) (149.875,102.754) (151.562,101.192) (153.250,99.541) (154.938,97.813) (156.625,96.021) (158.312,94.177) (160.000,92.292) (161.688,90.377) (163.375,88.442) (165.062,86.497) (166.750,84.550) (168.438,82.609) (170.125,80.680) (171.812,78.770) (173.500,76.885) (175.188,75.028) (176.875,73.204) (178.562,71.417) (180.250,69.668) (181.938,67.961) (183.625,66.296) (185.312,64.676) (187.000,63.100) (188.688,61.570) (190.375,60.086) (192.062,58.648) (193.750,57.256) (195.438,55.908) (197.125,54.606) (198.812,53.347) (200.500,52.131) (202.188,50.957) (203.875,49.825) (205.562,48.732) (207.250,47.679) (208.938,46.663) (210.625,45.685) (212.312,44.741) (214.000,43.833) (215.688,42.957) (217.375,42.114) (219.062,41.301) (220.750,40.519) (222.438,39.765) (224.125,39.040) (225.812,38.341) (227.500,37.667) (229.188,37.019) (230.875,36.395) (232.562,35.793) (234.250,35.214) (235.938,34.656) (237.625,34.118) (239.312,33.600) (241.000,33.101)};
\end{scope}
\KDot{133}{111}{Kpine}\KDia{133}{19}{Kclay}
\draw[kt] (287,113)--(310,113);\node[right] at (316,113) {$\omega(e^v)$};
\node[right,kl] at (285,90) {endpoint difference};
\draw[kc,dashed] (287,58)--(310,58);\node[right] at (316,58) {$1-\omega(e^v)$};
\node[right,kl] at (285,35) {initial derivative};
}%
\expandafter\def\csname KHexPlate24:order-cut\endcsname{%

\foreach \i in {1,...,16}{\node[km] at ({35+23*\i},5) {$\i$};}
\foreach \p/\y in {2/129,3/108,5/87,7/66,11/45,13/24}{
 \node[anchor=east,km] at (42,\y) {$p=\p$};
 \draw[kg] (56,\y)--(411,\y);}
\foreach \v/\y in {2/129,4/129,8/129,3/108,9/108,5/87,7/66,11/45,13/24}{
 \draw[kg,dashed] ({35+23*\v},14)--({35+23*\v},\y);
 \KDot{35+23*\v}{\y}{Kpine}}
\draw[kc,dashed] (403,14)--(403,141);
\draw[draw=Kclay,fill=white,line width=1pt] (403,134)--(408,129)--(403,124)--(398,129)--cycle;
\node[km] at (22,5) {$p^j$};
}%
\expandafter\def\csname KHexPlate24:order-test\endcsname{%

\node (o) at (12,82) {$1$};
\node (a) at (121,134) {$k$};\node (b) at (121,30) {$g$};
\node (c) at (222,134) {$gk$};\node (d) at (222,30) {$kg$};
\draw[kt,->] (o)--node[above,sloped] {$-1$} (a);\draw[kt,->] (a)--node[above] {$5$} (c);
\draw[kc,dashed,->] (o)--node[below,sloped] {$5$} (b);\draw[kc,dashed,->] (b)--node[below] {$-1$} (d);
\draw[kg] (253,14)--(253,150);
\node[anchor=west] at (266,134) {$R(g)+125R(k)$};
\node[anchor=west] at (266,30) {$R(k)-R(g)$};
\draw[ka,<->] (278,117)--(278,47);
\node[anchor=west,text=Kclay] at (291,82) {$2\pmod 4$};
}%
\expandafter\def\csname KHexPlate24:orientation\endcsname{%
\Khead{3}{136}{RESIDUAL}
\Khead{157}{136}{MARGIN IN VALUATION}
\fill[Ksand] (149,19) rectangle (166,122);
\foreach \x/\t in {149/0,215/{1/4},281/{1/2},347/{3/4},413/1}{
\draw[kg] (\x,19)--(\x,122);
\node[km] at (\x,7) {$\t$};}
\foreach \y/\t/\x in {107/{L-G^2(1+4f)}/413,70/{G(1+2\alpha)-D^2J}/281,33/{iD-D^*(1+2\alpha)}/413}{
\node[km,anchor=west] at (0,\y) {$\t$};
\draw[kt] (149,\y)--(\x,\y);
\KDot{\x}{\y}{Kpine}}
\KDia{149}{33}{Kclay}
\node[km,text=Kclay,anchor=west] at (158,45) {opposite sign};
}%
\expandafter\def\csname KHexPlate24:overlap-ring\endcsname{%

\Khead{1}{131}{SEPARATE SCALARS}
\Khead{261}{131}{LOCAL INTEGRALITY}
\foreach \p/\y in {2/100,3/74,5/48,7/22}{
 \node[anchor=west] at (1,\y) {$\Q_{\p}$};
 \node at (78,\y) {$1/\p$};
 \draw[ka,->] (110,\y)--(238,\y) node[midway,above,km] {$\times D$};
 \node[anchor=west] at (261,\y) {$D/\p\in\Z_{\p}$};
 \node[anchor=west,text=Kclay] at (368,\y) {$\p\mid D$};}
\node[km] at (77,0) {$\vdots$};\node[km] at (385,0) {$\vdots$};
}%
\expandafter\def\csname KHexPlate24:pascal-column\endcsname{%

\foreach \i in {0,...,5}{
 \node[km] at (6,{154.5-23*\i}) {$\i$};
 \node[km] at ({31.5+29*\i},177) {$\i$};}
\node[km] at (6,177) {$i\backslash j$};
\fill[Kink!11] (18,144) rectangle ++(27,21);\node[text=Kink] at (31.5,154.5) {$1$};
\fill[Kmist] (47,144) rectangle ++(27,21);\node[text=Kink] at (60.5,154.5) {$1$};
\fill[Kmist] (76,144) rectangle ++(27,21);\node[text=Kink] at (89.5,154.5) {$1$};
\fill[Kmist] (105,144) rectangle ++(27,21);\node[text=Kink] at (118.5,154.5) {$1$};
\fill[Kmist] (134,144) rectangle ++(27,21);\node[text=Kink] at (147.5,154.5) {$1$};
\fill[Kpine] (163,144) rectangle ++(27,21);\node[text=white] at (176.5,154.5) {$1$};
\fill[Kink!11] (47,121) rectangle ++(27,21);\node[text=Kink] at (60.5,131.5) {$1$};
\fill[Kmist] (76,121) rectangle ++(27,21);\node[text=Kink] at (89.5,131.5) {$2$};
\fill[Kmist] (105,121) rectangle ++(27,21);\node[text=Kink] at (118.5,131.5) {$3$};
\fill[Kmist] (134,121) rectangle ++(27,21);\node[text=Kink] at (147.5,131.5) {$4$};
\fill[Kpine] (163,121) rectangle ++(27,21);\node[text=white] at (176.5,131.5) {$5$};
\fill[Kink!11] (76,98) rectangle ++(27,21);\node[text=Kink] at (89.5,108.5) {$1$};
\fill[Kmist] (105,98) rectangle ++(27,21);\node[text=Kink] at (118.5,108.5) {$3$};
\fill[Kmist] (134,98) rectangle ++(27,21);\node[text=Kink] at (147.5,108.5) {$6$};
\fill[Kpine] (163,98) rectangle ++(27,21);\node[text=white] at (176.5,108.5) {$10$};
\fill[Kink!11] (105,75) rectangle ++(27,21);\node[text=Kink] at (118.5,85.5) {$1$};
\fill[Kmist] (134,75) rectangle ++(27,21);\node[text=Kink] at (147.5,85.5) {$4$};
\fill[Kpine] (163,75) rectangle ++(27,21);\node[text=white] at (176.5,85.5) {$10$};
\fill[Kink!11] (134,52) rectangle ++(27,21);\node[text=Kink] at (147.5,62.5) {$1$};
\fill[Kpine] (163,52) rectangle ++(27,21);\node[text=white] at (176.5,62.5) {$5$};
\fill[Kpine] (163,29) rectangle ++(27,21);\node[text=white] at (176.5,39.5) {$1$};

\draw[kg] (215,21)--(215,183);
\Khead{238}{173}{COLUMN $j=5$}
\node[anchor=west] at (235,138) {$\displaystyle\frac{u^{5-i}}{(5-i)!}\cdot\frac{5!}{i!}$};
\draw[kt,->] (244,113)--(244,83);
\node[anchor=west] at (259,98) {$T^{-1}\exp(uJ)T$};
\node[anchor=west] at (235,55) {$\displaystyle\binom{5}{i}u^{5-i}$};
\node[kl,anchor=west] at (0,7) {row $i$};
\node[anchor=west] at (235,14) {$T_{jj}=j!$};
}%
\expandafter\def\csname KHexPlate24:pd-steps\endcsname{%

\foreach \x/\v in {0/1,1/s,2/{s^{[2]}},3/{s^{[3]}},4/{s^{[4]}},5/{s^{[5]}}}{
\pgfmathtruncatemacro{\j}{\x+1}
\begin{scope}[shift={({100+60*\x},0)}]
\ifnum\j=3\fill[Ksand] (-23,2) rectangle (23,124);\fi
\node (a) at (0,109) {$\v$};
\node (b) at (0,51) {$s^{[\j]}$};
\draw[->,kt] (a)--node[right,km] {$\times\j$} (b);
\node at (0,14) {$\j\Z$};
\end{scope}}
\draw[kg] (0,32)--(424,32);
\Khead{0}{109}{SOURCE}
\Khead{0}{51}{TARGET}
\Khead{0}{14}{IMAGE}
}%
\expandafter\def\csname KHexPlate24:pentagon\endcsname{%
\node[km] (a) at (44,81) {$(((12)3)4)$};
\node[km] (b) at (133,152) {$((1(23))4)$};
\node[km] (c) at (292,152) {$(1((23)4))$};
\node[km] (d) at (382,81) {$(1(2(34)))$};
\node[km] (e) at (213,10) {$((12)(34))$};
\draw[kt,->] (a) --node[above left,km,text=Kpine] {$1,2,3$} (b);
\draw[kt,->] (b) --node[above,km,text=Kpine] {$1,23,4$} (c);
\draw[kt,->] (c) --node[above right,km,text=Kpine] {$2,3,4$} (d);
\draw[kc,->,dashed] (a) --node[below left,km,text=Kclay] {$12,3,4$} (e);
\draw[kc,->,dashed] (e) --node[below right,km,text=Kclay] {$1,2,34$} (d);
\node[kl] at (213,101) {Strand colors};
\foreach \x/\v/\col in {147/T/Kpine,191/T^{-1}/Kclay,235/T/Kpine,279/T^{-1}/Kclay}{
\KDot{\x}{83}{\col}\node[below,km] at (\x,75) {$\v$};}
}%
\expandafter\def\csname KHexPlate24:prime-columns\endcsname{%

\Khead{4}{130}{ODD INDEX}
\Khead{291}{130}{A SINGLE COLUMN}
\draw[kg] (0,119)--(419,119);
\foreach \r in {0,...,3}{
\node[anchor=east,km] at (44,{81-23*\r}) {$i=\r$};}
\foreach \m in {1,3,5,7,9}{
\begin{scope}[shift={({49+23*\m},0)}]
\ifnum\m=3\fill[Kmist] (-17,2) rectangle (17,92);\fi
\node at (0,104) {$\m$};
\foreach \r in {0,...,3}{
\pgfmathtruncatemacro{\numberk}{\m*2^\r}
\ifnum\numberk=12\fill[Kpine] (-16,25) rectangle (16,45);\node[text=white] at (0,35) {$12$};
\else\node at (0,{81-23*\r}) {$\numberk$};\fi}
\end{scope}}
\draw[kg] (276,0)--(276,112);
\foreach \x/\v in {294/3,329/6,364/12,399/24}{\node (v\v) at (\x,77) {$\v$};}
\draw[->] (v3)--(v6);\draw[->] (v6)--(v12);\draw[->] (v12)--(v24);
\node at (349,43) {$12=3\cdot2^2$};
\node[kl] at (349,17) {third Witt coordinate};
}%
\expandafter\def\csname KHexPlate24:primitive-fiber\endcsname{%

\draw[kg,->] (10,68)--(185,68) node[right] {$Q$};
\draw[kg] (87,6)--(87,130);
\draw[ka] (87,68) circle[radius=55pt];
\draw[kt,dashed] (87,68)--(182,68);
\draw[kg] (142,68) \foreach \a in {72,144,216,288,360} {--({87+55*cos(\a)},{68+55*sin(\a)})};
\foreach \a/\t in {72/1,144/2,216/3,288/4}{
 \KDia{87+55*cos(\a)}{68+55*sin(\a)}{Kclay}
 \node at ({87+70*cos(\a)},{68+66*sin(\a)}) {$\ifnum\t=1\zeta\else\zeta^{\t}\fi$};}
\KDot{142}{68}{Kpine}
\node[below,text=Kpine] at (148,65) {$1$};
\draw[kg] (209,7)--(209,132);
\Khead{230}{119}{THE IDENTITY}
\node[anchor=west] at (228,95) {$q=1\qquad u=0,\quad t=5$};
\Khead{230}{65}{THE FOUR PRIMITIVE ROOTS}
\node[anchor=west] at (228,42) {$q=\zeta^j\qquad u\ne0,\quad t=0$};
\node[anchor=west,km] at (228,18) {$t=1+q+q^2+q^3+q^4$};
}%
\expandafter\def\csname KHexPlate24:residue-bands\endcsname{%

\foreach \x/\letter in {8/N,149/M}{
\begin{scope}[shift={(\x,0)}]
\node[anchor=west] at (0,126) {$\letter$};
\foreach \i in {0,...,4}{
\node[km] at (2,{96-19*\i}) {$\i$};
\node[km] at ({20+19*\i},116) {$\i$};
\foreach \j in {0,...,4}{
\ifnum\j<\i\relax\else
\begin{scope}[shift={({20+19*\j},{96-19*\i})}]
\ifnum\i=\j
 \fill[Kink!10] (-9,-9) rectangle (9,9);\node[km] at (0,0) {$0$};
\else
 \ifnum\j=\numexpr\i+1\relax
 \fill[Kpine] (-9,-9) rectangle (9,9);
 \node[text=white,font=\footnotesize] at (0,0) {$\letter_{\i}$};
 \else \fill[Kmist] (-9,-9) rectangle (9,9);\KDot{0}{0}{Kblue}\fi
\fi
\end{scope}
\fi}}
\end{scope}}
\draw[kg] (280,10)--(280,127);
\Khead{300}{116}{ADJACENT PAIR}
\node[anchor=west] at (298,90) {$(N_i,M_i)$ over $\Z$};
\draw[->,kt] (310,74)--(310,44);
\node[anchor=west,km] at (317,60) {for every prime $p$};
\node[anchor=west] at (298,26) {$(N_i,M_i)$ over $\Z_p$};
}%
\expandafter\def\csname KHexPlate24:restored-eight\endcsname{%

\fill[Kmist] (258,28) rectangle (418,151);
\draw[ka] (258,28)--(258,151);
\Khead{10}{169}{NEGATIVE ORDER}
\Khead{274}{169}{INTEGRAL RANGE}
\draw[kc,->] (18,126)--(188,126) node[midway,above] {$+17$};
\draw[kt,->] (233,78)--(403,78) node[midway,above] {$+17$};
\KDia{18}{126}{Kclay}\KDot{233}{78}{Kpine}
\foreach \x/\y/\v in {18/126/{-24},188/126/{-7},233/78/{-5/2},403/78/{29/2}}{
 \node[below] at (\x,\y-4) {$\v$};}
\draw[ka,->] (7,28)--(423,28);
\foreach \i in {-20,-10,0,10}{
 \draw[ka] ({258+10*\i},25)--({258+10*\i},31);
 \node[below,km] at ({258+10*\i},22) {$\i$};}
}%
\expandafter\def\csname KHexPlate24:reverse-test\endcsname{%

\foreach \i in {1,...,7}{\node at ({60+47*\i},125) {$\i$};}
\Khead{0}{125}{DEGREE}
\draw[kg] (0,111)--(420,111);
\foreach \p/\y in {2/92,3/65,5/38,7/11}{
 \node at (28,\y) {$p=\p$};
 \draw[kg] (107,\y)--({60+47*\p},\y);
 \foreach \i in {1,...,7}{\ifnum\i<\p
 \draw[draw=Kpine,fill=white,line width=1pt] ({60+47*\i},\y) circle[radius=3pt];\fi}
 \KDia{60+47*\p}{\y}{Kclay}}
}%
\expandafter\def\csname KHexPlate24:scalar-action\endcsname{%

\Khead{3}{145}{TWO FRAMES}
\Khead{185}{145}{CONJUGATION}
\Khead{337}{145}{OUTPUT ROW}
\draw[kg] (0,133)--(421,133);
\node (a) at (42,106) {$U$};\node (b) at (42,33) {$s_h U$};
\node (c) at (221,106) {$U^{-1}YU$};\node (d) at (221,33) {$(s_h U)^{-1}Y(s_h U)$};
\node (e) at (375,106) {$vU$};\node (f) at (375,33) {$s_h vU$};
\draw[kc,->] (a)--node[right] {$\times s_h$} (b);
\draw[ka,->] (a)--(c);\draw[ka,->] (b)--(d);
\draw[kt,double, double distance=1.4pt,line width=.5pt] (221,91)--(221,48);
\draw[kc,->] (e)--node[right] {$\times s_h$} (f);
\draw[kg] (305,9)--(305,128);
}%
\expandafter\def\csname KHexPlate24:shells\endcsname{%
\Khead{4}{155}{CYCLOTOMIC FACTORS}
\Khead{228}{155}{PRIME PRIMITIVE}
\draw[kg] (211,26)--(211,160);
\foreach \x/\i in {30/0,103/1,176/2}{
\KDot{\x}{119}{Kblue}
\node[km] at (\x,135) {$a+\i N$};
\draw[kb,->] (\x,113)--({103+(\x-103)*.12},75);}
\KDia{103}{69}{Kpine}\node[below] at (103,63) {$1-\zeta_N^a$};
\foreach \x/\v in {245/D,315/\varphi D,385/\varphi^2D}{
\KDot{\x}{119}{Kclay}
\node[km] at (\x,135) {$\v$};
\draw[kc,->,dashed] (\x,113)--({315+(\x-315)*.12},75);}
\KDia{315}{69}{Kpine}\node[below] at (315,63) {$[D]$};
\node[kl] at (103,20) {One fiber for $p=3$};
\node[kl] at (315,20) {Modulo $(\varphi-1)$};
}%
\expandafter\def\csname KHexPlate24:sixth-roots\endcsname{%

\draw[ka] (93,91) circle[radius=66pt];
\draw[kg] (159,91) \foreach \i in {1,...,6} {--({93+66*cos(60*\i)},{91+66*sin(60*\i)})};
\foreach \i in {0,...,5}{
\node[km] at ({93+82*cos(60*\i)},{91+82*sin(60*\i)}) {$\i$};}
\draw[kt] (126,148.16)--(126,33.84);
\draw[kc,dashed] (60,148.16)--(60,33.84);
\foreach \y in {148.16,33.84}{\KDot{126}{\y}{Kpine}\KDia{60}{\y}{Kclay}}
\KDot{27}{91}{Kblue}
\draw[fill=white,draw=Kmuted] (159,91) circle[radius=2.5pt];
\Khead{201}{162}{PRIME}
\Khead{283}{162}{EXPONENTS}
\Khead{387}{162}{SUM}
\draw[kg] (209,147)--(420,147);
\foreach \p/\y/\v/\res/\col in {{=2}/124/{2,4}/{-1}/Kclay,{=3}/88/{3,3}/{-2}/Kblue,{\ge5}/52/{1,5}/1/Kpine}{
 \node at (232,\y) {$p\p$};
 \node[text=\col] at (307,\y) {$(\v)$};
 \node at (397,\y) {$\res$};}
\node[kl] at (307,17) {powers of $X$ modulo six};
}%
\expandafter\def\csname KHexPlate24:spectral-loop\endcsname{%

\node (a) at (37,74) {$Q$};
\node (b) at (175,74) {$Q^p$};
\draw[kc,dashed,->] (a) to[bend left=41] node[above=2pt] {$W_Q^{-1}$} (b);
\draw[kt,->] (b) to[bend left=41] node[below=2pt] {$C_Q$} (a);
\node[kl] at (107,8) {the return on the fiber at $Q$};
\draw[kg] (217,4)--(217,139);
\Khead{238}{130}{EIGENVALUES AT $p=2$}
\foreach \i/\v in {0/1,1/2,2/4,3/8}{
 \begin{scope}[shift={(0,{19+28*\i})}]
 \node[anchor=east,km] at (264,0) {$i=\i$};
 \draw[kg] (278,0)--({278+14*\v},0);
 \draw[kt] (278,0)--({278+14*\v},0);
 \KDot{278+14*\v}{0}{Kpine}\node[right] at ({284+14*\v},0) {$\v$};
 \end{scope}}
}%
\expandafter\def\csname KHexPlate24:split-power\endcsname{%

\node (o) at (65,119) {$(q,x)$};
\node (a) at (356,119) {$(q^3,x^3)$};
\node (b) at (65,21) {$(q^4,x)$};
\node (c) at (356,21) {$(q^{12},x^3)$};
\draw[kt,->] (o)--node[above] {$\varphi$} (a);
\draw[kt,->] (b)--node[below] {$\varphi$} (c);
\draw[kc,->,dashed] (o)--node[left] {$\gamma_4$} (b);
\draw[kc,->,dashed] (a)--node[right] {$\gamma_4$} (c);
\node at (210,79) {$G\,\varphi W_4=W_4\,\gamma_4 G$};
\node[kl] at (210,55) {the comparison on fibers};
}%
\expandafter\def\csname KHexPlate24:trace-branch\endcsname{%

\draw[kg] (29,93)--(175,93);
\draw[kt] (175,93) arc[start angle=0,end angle=180,radius=73pt];
\draw[kc,dashed] (175,93) arc[start angle=0,end angle=-180,radius=73pt];
\draw[ka,<->] (138.5,151)--(138.5,35);
\KDot{138.5}{156.22}{Kpine}\KDia{138.5}{29.78}{Kclay}
\node[right] at (145,157) {$T$};\node[right] at (145,30) {$T^{-1}$};
\KDot{29}{93}{Kink}\KDot{175}{93}{Kink}
\node[left,fill=white] at (24,93) {$-1$};\node[right,fill=white] at (180,93) {$1$};
\draw[ka,->] (206,93)--(244,93) node[midway,above] {$z$};
\draw[kt] (260,93)--(412,93);
\foreach \x/\t in {260/{-4},374/{-1},412/0}{\KDot{\x}{93}{Kink}\node[below] at (\x,87) {$\t$};}
\draw[ka,->] (374,139)--(374,100);
\node at (344,155) {$2\cos(\pi/3)-2=-1$};
\node at (336,36) {$\omega=\dfrac{(dz)^2}{z(z+4)}$};
}%
\expandafter\def\csname KHexPlate24:two-frames\endcsname{%

\foreach \v/\lab in {65/{-1},203/0,341/1}{
\draw[kg,densely dashed] (\v,20)--(\v,163);
\node[below] at (\v,17) {$\lab$};}
\draw[ka,<->] (0,20)--(412,20) node[right] {$x$};
\foreach \v in {203,341}{\draw[fill=white,draw=Kclay,line width=1pt] (\v,20) circle[radius=3.2pt];}
\KDot{65}{20}{Kink}
\draw[kc,->] (65,26) .. controls (113,59) and (293,59) .. (341,26);
\node[above,text=Kclay,fill=white] at (203,54) {$x\mapsto x^2$};
\draw[kt,line width=2.6pt] (65,112)--(203,112) (203,112)--(341,112);
\foreach \v in {65,203,341}{\draw[fill=white,draw=Kpine,line width=1pt] (\v,112) circle[radius=3pt];}
\node[above] at (134,114) {$F_0$};\node[above] at (272,114) {$0<|x|<1$};
\draw[kb,line width=2.6pt,<-] (0,151)--(65,151);
\draw[kb,line width=2.6pt,->] (341,151)--(411,151);
\foreach \v in {65,341}{\draw[fill=white,draw=Kblue,line width=1pt] (\v,151) circle[radius=3pt];}
\node[fill=white] at (203,151) {$F_\infty\qquad |x|>1$};
\draw[kt,dashed,<-] (0,79)--(203,79);
\draw[fill=white] (203,79) circle[radius=3pt];
\node[anchor=west,text=Kpine,fill=white] at (212,79) {$Z_Q=F_\infty F_0^{-1}\quad (x<0)$};
}%
\expandafter\def\csname KHexPlate24:two-kernel-values\endcsname{%

\Khead{1}{144}{KERNEL ELEMENT}
\Khead{205}{144}{SERIES COEFFICIENTS}
\draw[kg] (0,129)--(420,129);
\foreach \k/\v in {0/z,1/{z^2},2/{z^3},3/{\cdots},4/{z^d}}{
 \node at ({225+42*\k},112) {$\v$};}
\foreach \y/\m/\co in {77/1/Kmist,27/2/Ksand}{
 \node[anchor=west] at (0,\y) {$w_{\m}$};
 \foreach \k/\v in {0/1,1/2,2/3,4/d}{
  \fill[\co] ({206+42*\k},\y-14) rectangle ++(38,28);
  \node at ({225+42*\k},\y) {$a_{\m,\v}$};}
 \node at (351,\y) {$\cdots$};}
\node[anchor=west] at (39,77) {$\sqrt{5}\mapsto-\sqrt{5}$};
\node[anchor=west] at (39,27) {$sbs^{-1}b^{-1}$};
\draw[kg] (188,7)--(188,119);
\node[km] at (301,-4) {$a_{i,j}=[z^j]\,J_{w_i}$};
}%
\expandafter\def\csname KHexPlate24:two-rays\endcsname{%

\Khead{0}{143}{INITIAL UNIT}
\Khead{139}{143}{MULTIPLICATION BY THREE}
\Khead{359}{143}{LIMIT}
\foreach \x/\i in {69/0,136/1,203/2,270/3}{
 \draw[kg] (\x,24)--(\x,110);
 \node[km] at (\x,122) {$j=\i$};}
\foreach \x/\u/\v in {69/2/1,136/6/3,203/18/9,270/54/27}{
 \node[fill=white,text=Kpine] at (\x,97) {$\u$};
 \node[fill=white,text=Kblue] at (\x,37) {$\v$};}
\foreach \x in {69,136,203}{
\draw[kt,->] (\x+13,97)--(\x+53,97);
\draw[kb,->] (\x+13,37)--(\x+53,37);}
\node[anchor=west] at (0,97) {$n=2$};
\node[anchor=west] at (0,37) {$n=1$};
\draw[kt,dashed,->] (284,97) .. controls (342,97) and (358,67) .. (384,67);
\draw[kb,dashed,->] (284,37) .. controls (342,37) and (358,67) .. (384,67);
\node at (396,67) {$0$};
\node[kl] at (187,6) {the two endpoints have valuation $N$ at step $N$};
}%
\expandafter\def\csname KHexPlate24:unit-residues\endcsname{%

\foreach \j in {1,...,12}{
 \pgfmathtruncatemacro{\Mcol}{2*\j}
 \node[km] at ({47.5+28*\j},172) {$\Mcol$};
 \foreach \i in {0,...,5}{\fill[Kink!6] ({35+28*\j},{139-22*\i}) rectangle ++(25,19);}}
\foreach \i/\p in {0/2,1/3,2/5,3/7,4/11,5/13}{\node at (32,{148.5-22*\i}) {$\p$};}
\node at (32,172) {$p\backslash m$};
\fill[Kpine] (63,139) rectangle ++(25,19);\node[text=white,font=\footnotesize] at (75.5,148.5) {$-1$};
\fill[Kpine] (91,139) rectangle ++(25,19);\node[text=white,font=\footnotesize] at (103.5,148.5) {$-1$};
\fill[Kpine] (119,139) rectangle ++(25,19);\node[text=white,font=\footnotesize] at (131.5,148.5) {$-1$};
\fill[Kpine] (147,139) rectangle ++(25,19);\node[text=white,font=\footnotesize] at (159.5,148.5) {$-1$};
\fill[Kpine] (175,139) rectangle ++(25,19);\node[text=white,font=\footnotesize] at (187.5,148.5) {$-1$};
\fill[Kpine] (203,139) rectangle ++(25,19);\node[text=white,font=\footnotesize] at (215.5,148.5) {$-1$};
\fill[Kpine] (231,139) rectangle ++(25,19);\node[text=white,font=\footnotesize] at (243.5,148.5) {$-1$};
\fill[Kpine] (259,139) rectangle ++(25,19);\node[text=white,font=\footnotesize] at (271.5,148.5) {$-1$};
\fill[Kpine] (287,139) rectangle ++(25,19);\node[text=white,font=\footnotesize] at (299.5,148.5) {$-1$};
\fill[Kpine] (315,139) rectangle ++(25,19);\node[text=white,font=\footnotesize] at (327.5,148.5) {$-1$};
\fill[Kpine] (343,139) rectangle ++(25,19);\node[text=white,font=\footnotesize] at (355.5,148.5) {$-1$};
\fill[Kpine] (371,139) rectangle ++(25,19);\node[text=white,font=\footnotesize] at (383.5,148.5) {$-1$};
\fill[Kpine] (63,117) rectangle ++(25,19);\node[text=white,font=\footnotesize] at (75.5,126.5) {$-1$};
\fill[Kpine] (91,117) rectangle ++(25,19);\node[text=white,font=\footnotesize] at (103.5,126.5) {$-1$};
\fill[Kpine] (119,117) rectangle ++(25,19);\node[text=white,font=\footnotesize] at (131.5,126.5) {$-1$};
\fill[Kpine] (147,117) rectangle ++(25,19);\node[text=white,font=\footnotesize] at (159.5,126.5) {$-1$};
\fill[Kpine] (175,117) rectangle ++(25,19);\node[text=white,font=\footnotesize] at (187.5,126.5) {$-1$};
\fill[Kpine] (203,117) rectangle ++(25,19);\node[text=white,font=\footnotesize] at (215.5,126.5) {$-1$};
\fill[Kpine] (231,117) rectangle ++(25,19);\node[text=white,font=\footnotesize] at (243.5,126.5) {$-1$};
\fill[Kpine] (259,117) rectangle ++(25,19);\node[text=white,font=\footnotesize] at (271.5,126.5) {$-1$};
\fill[Kpine] (287,117) rectangle ++(25,19);\node[text=white,font=\footnotesize] at (299.5,126.5) {$-1$};
\fill[Kpine] (315,117) rectangle ++(25,19);\node[text=white,font=\footnotesize] at (327.5,126.5) {$-1$};
\fill[Kpine] (343,117) rectangle ++(25,19);\node[text=white,font=\footnotesize] at (355.5,126.5) {$-1$};
\fill[Kpine] (371,117) rectangle ++(25,19);\node[text=white,font=\footnotesize] at (383.5,126.5) {$-1$};
\fill[Kpine] (91,95) rectangle ++(25,19);\node[text=white,font=\footnotesize] at (103.5,104.5) {$-1$};
\fill[Kpine] (147,95) rectangle ++(25,19);\node[text=white,font=\footnotesize] at (159.5,104.5) {$-1$};
\fill[Kpine] (203,95) rectangle ++(25,19);\node[text=white,font=\footnotesize] at (215.5,104.5) {$-1$};
\fill[Kpine] (259,95) rectangle ++(25,19);\node[text=white,font=\footnotesize] at (271.5,104.5) {$-1$};
\fill[Kpine] (315,95) rectangle ++(25,19);\node[text=white,font=\footnotesize] at (327.5,104.5) {$-1$};
\fill[Kpine] (371,95) rectangle ++(25,19);\node[text=white,font=\footnotesize] at (383.5,104.5) {$-1$};
\fill[Kpine] (119,73) rectangle ++(25,19);\node[text=white,font=\footnotesize] at (131.5,82.5) {$-1$};
\fill[Kpine] (203,73) rectangle ++(25,19);\node[text=white,font=\footnotesize] at (215.5,82.5) {$-1$};
\fill[Kpine] (287,73) rectangle ++(25,19);\node[text=white,font=\footnotesize] at (299.5,82.5) {$-1$};
\fill[Kpine] (371,73) rectangle ++(25,19);\node[text=white,font=\footnotesize] at (383.5,82.5) {$-1$};
\fill[Kpine] (175,51) rectangle ++(25,19);\node[text=white,font=\footnotesize] at (187.5,60.5) {$-1$};
\fill[Kpine] (315,51) rectangle ++(25,19);\node[text=white,font=\footnotesize] at (327.5,60.5) {$-1$};
\fill[Kpine] (203,29) rectangle ++(25,19);\node[text=white,font=\footnotesize] at (215.5,38.5) {$-1$};
\fill[Kpine] (371,29) rectangle ++(25,19);\node[text=white,font=\footnotesize] at (383.5,38.5) {$-1$};

\draw[kg] (14,20)--(399,20);
\node[anchor=west,kl] at (59,6) {even exponent $m=r-1$};
\node[anchor=east,km] at (399,6) {$2\le m\le24$};
}%
\expandafter\def\csname KHexPlate24:zeta-rows\endcsname{%

\foreach \x in {0,228}{
\begin{scope}[shift={(\x,0)}]
\foreach \i in {0,...,4}{
 \node[km] at (7,{116-20*\i}) {$\i$};
 \node[km] at ({27+20*\i},134) {$\i$};
 \foreach \j in {0,...,4}{
 \ifnum\j<\i\relax\else
 \fill[Kink!7] ({18+20*\j},{107-20*\i}) rectangle ++(18,18);
 \fi}}
\KDot{87}{116}{Kpine}\KDot{107}{96}{Kpine}
\end{scope}}
\Khead{0}{158}{BOUNDED PRIME CLASSES}
\Khead{228}{158}{REAL LOGARITHM}
\draw[kg] (207,14)--(207,163);
\draw[kc] (104,113)--(110,119) (104,119)--(110,113);
\KDia{335}{116}{Kclay}
\node[anchor=west] at (126,108) {$\lambda_{p,4}=0$};
\node[anchor=west] at (352,108) {$3\zeta(4)$};
\KDot{27}{10}{Kpine}\node[anchor=west] at (38,10) {$\lambda_{p,3}\ne0$};
\KDot{255}{10}{Kpine}\node[anchor=west] at (267,10) {$-2\zeta(3)$};
}%

\title[Toward an absolute shtuka]{Toward an Absolute Shtuka\\[5pt]
{\small\mdseries Witt Divisors and Integral Descent on the Three-Pointed Line}}
\author{Komorebi P.}
\date{Edition 1.0, 14 December 2026}
\maketitle
\begin{abstract}
We prove an integral descent theorem for filtered vector bundles on a groupoid of Witt divisors associated with the projective line marked at $0,1,\infty$. With the graded lattices fixed, a family of local bundles descends if and only if the residue matrices at $0$ and $1$ between consecutive weights arise at every prime from a single pair of matrices over $\Z$. Higher entries may vary with the prime.

Writing $t$ for the first divisor coordinate, we show that for flags in weights $0,\ldots,d$ with compatible integral graded maps, the optimal comparison denominators modulo $t^2$ and $t^3$ are $(d+1)!$ and $(d+2)!$. We apply the descent theorem to finite alternating words. For each word with a normalized bottom line, the local isomorphism classes determine the global filtered bundle up to isomorphism. Its automorphism group is $\{\pm1\}$. We compute the integral directions of the logarithm on each cyclotomic disc. At infinity, a cubic class obstructs bounded diagonalization. Rational finite products give both $p$-adic comparisons and real matrices. The real shears in odd weights involve $\zeta(2r+1)$. We construct transport on the real marked complement and prove a monodromy obstruction to stronger complex convergence.
The three supplements recover the cyclic comparisons from Gaussian binomial coefficients, compute mixed transport and compare two integral normalizations using ordered paths. We prove a square-class identity in every odd index by pairing opposite residue classes. For the specified ordered interval this gives the dyadic comparison modulo four at the first tangent in every word length. Using reduced quadratic equations for the path characters, we construct a regular flag and descend the isomorphism to $(\Z/4)[[u]]$, where $u=q-1$. Using the geometric pentagon, we express the kernel shear as a sum of cyclotomic Kummer characters. We obtain agreement modulo each odd prime in every length and extend the dyadic kernel comparison to precision eight. Independent recognition on the whole marked site remains open.
\end{abstract}\phantomsection\label{w24:volume:start}
%
\section*{Introduction}

\noindent A complete flag in rank six has six one-dimensional graded pieces. In an adapted basis, a transport matrix has fifteen entries above the diagonal. Five of them join consecutive grades. Suppose we are given such a flag with its transport at every prime. Which local data must agree across the primes for the flags to descend to a single integral bundle?

On the three-pointed line we need only compare the five adjacent positions. In the systems we study, each gives a differential with at most simple poles at $0,1,\infty$. Its residues at $0$ and $1$ determine it. In fixed graded bases, these ten residues must be the images of ten integers independent of the prime.

The other ten entries carry information that the residues cannot recover. To see this on just three grades, write $e_{ij}$ for the matrix unit in row $i$, column $j$. Then
\[
 (I+r e_{01})(I+s e_{12})-(I+s e_{12})(I+r e_{01})=rs e_{02}.
\]
The two products agree on consecutive grades, yet the upper-right entry records the order of the steps. We keep the complete local transports throughout the construction. The theorem says that their higher entries impose no further compatibility condition across primes.

\subsection*{The two-step return}
How do we read a residue from a discrete step? Let $z\mapsto qz$ and write $a=z^2$ for the coordinate on the marked line. At $q=-1$ the path $z\mapsto-z\mapsto z$ returns to its starting point. Before taking this value of $q$, divide the relative change of $a$ in two steps by the equation $1+q$ of the root. The polynomial identity
\[
             \frac{q^4-1}{1+q}=(q-1)(1+q^2)
\]
gives the value $-4$ at the return. Specializing the two endpoints first would leave the equation $0\cdot H=0$, with no way to recover $H$.

The two elementary steps used in this book have adjacent entries $q-1$ and $(q-1)f(z)$, where $f(z)=z/(z-1)$. Since $f(z)+f(-z)=2f(a)$, the two-step returns are $-4$ and $-4f(a)$. Cancelling the common factor in the torsion-free ring and using $da/a$ as the local frame gives
\[
               \frac{da}{a},\qquad f(a)\frac{da}{a}=\frac{da}{a-1}.
\]
At an arbitrary prime the corresponding factor is $p(\zeta-1)$ for a primitive $p$th root $\zeta$ (Proposition~\ref{w24:prop:adjacent}). The quotient retained in the arrow makes the return visible.

\subsection*{The descent theorem}
We construct a groupoid $\mathcal Y$ from three charts of the marked line. A divisor consists of a Witt vector at each prime, with a common nilpotent first coordinate $t$. We impose the unit conditions of \eqref{w24:e:1}. An arrow records a change of divisor frame and a solution of the equation expressing divisibility by the divisor. We call this solution the \emph{witness}. On the zero fiber, different witnesses can give different automorphisms of the same point. The calculation at two explains why we keep them.

Let $\mathcal L$ be the line with transition \eqref{w24:e:4}. Fix finite free $\Z$-modules $V_i$, only finitely many nonzero, and prescribe the graded pieces $\mathcal L^i\otimes V_i$. At each prime $p$ take a filtered bundle on the rooted charts $\mathcal X_p$ with the corresponding graded identifications. Its two adjacent residue matrices $N_p,M_p$ lower weight by one.

\medskip
\noindent\textbf{Integral descent (Theorem~\ref{w24:thm:glue}).}
\emph{The given bundles descend to $\mathcal Y$ if and only if there exist integral matrices $N,M$ on $\bigoplus_i V_i$ such that}
\[
             (N_p,M_p)=(N,M)\otimes_{\Z}\Z_p
                       \qquad\text{\emph{for every prime }}p .
\]
\emph{A family of local filtered maps descends precisely when its graded maps are induced by integral maps between the corresponding multiplicity modules. The equivalence respects the local effective Frobenius modifications when these are supplied.}

\medskip
The rational comparison is the Taylor transport of
\[
                  \Omega=N\,\frac{dx}{x}+M\,\frac{dx}{x-1}.
\]
To patch it with all the completed bundles we need one denominator at each fixed order of $t$. Allowing a separate denominator at each prime would give no such bound. The key observation is that a correction between weights $i$ and $i+j$ in the coefficient of $t^r$ transforms with exponent $j+r$. The adjacent residues settle the case $j+r=1$. At every subsequent exponent $k$ we solve all equations with $j+r=k$ after a single multiplication by $k$.

For weights $0,\ldots,d$ and $t^L=0$ this gives the bound $(d+L-1)!$ for rational comparisons between integral flags whose prescribed integral graded map intertwines the residues. Theorems~\ref{w24:thm:antidiagonal} and \ref{w24:thm:shortprime} give sharpness at each prime with $2p>L$. For six grades the optimal multipliers at orders two and three are $720$ and $5040$. At order four in two grades the answer drops from the bound $24$ to $12$ (Theorem~\ref{w24:thm:dropfour}).

\subsection*{The alternating systems}
Number the letters of a word from $0$ to $d-1$. At position $i$, the letter $X$ contributes $e_{i,i+1}$ to $N$ and the letter $Y$ contributes it to $M$. For $XYXYX$ the sum $N+M$ is a single nilpotent Jordan block. Its successive kernels recover the six-step filtration in the rational model. To recover an integral filtration we must also descend comparisons that were never assumed to preserve it.

Theorem~\ref{w24:thm:sign} carries this out for each finite alternating word with the bottom line normalized. On $\mathcal Y$ the local isomorphism classes determine the global bundle, and all its automorphisms are simultaneous signs. For finite direct sums the automorphisms can also mix words. Theorem~\ref{w24:thm:sums} describes the allowed blocks by inclusions of initial segments.

%
\subsection*{Two comparisons and their limits}
The matrices $N,M$ enter twice. At each prime we start with an ordered product, where $u=q-1$ and $f(x)=x/(x-1)$. Over the rationals we solve a differential equation. The two constructions meet in the arithmetic square of \sref{16}.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,
 every node/.style={font=\small},
 ob/.style={align=center,inner sep=4pt}]
\node[ob] (w) at (0,0) {Word on $d+1$ grades\\$N,\ M$};
\node[ob] (cy) at (-3.6,-1.7) {Cyclic step\\$(I+uN)(I+ufM)$};
\node[ob] (rat) at (3.6,-1.7) {Logarithmic connection\\$N\,dx/x+M\,dx/(x-1)$};
\node[ob] (loc) at (-3.6,-3.65) {Regular cyclic system\\$A,\ G,\ W_h$};
\node[ob] (tay) at (3.6,-3.65) {Taylor transport\\$dT=\Omega T,\quad T(x,x)=I$};
\node[ob] (gl) at (0,-6.05) {Integral filtered bundle on $\mathcal Y$\\local Frobenius modifications};
\node[ob] (iso) at (0,-8) {Recognition on $\mathcal Y$\\single words and finite sums};
\draw[->] (w)--(cy);\draw[->] (w)--(rat);
\draw[->] (cy)--node[left,font=\footnotesize] {\S\S\ref{w24:ch:puncture}--\ref{w24:ch:localapplication}} (loc);
\draw[->] (rat)--node[right,font=\footnotesize] {\sref{15}} (tay);
\draw[->] (loc)--node[above,sloped,font=\footnotesize] {marked charts} (gl);
\draw[->] (tay)--node[above,sloped,font=\footnotesize] {patching} (gl);
\draw[->] (gl)--node[right,font=\footnotesize] {\cross{unfiltered}} (iso);
\end{tikzpicture}
\end{center}
In Part~5 we construct the step $A$, the Frobenius matrix $G$ and the winding matrices $W_h$. Theorem~\ref{w24:thm:glue} applies to arbitrary filtered bundles with the stated graded pieces. Its application to the alternating family requires \localhyp. In Corollary~\ref{w24:cor:local} we verify this hypothesis using the cyclic reconstruction and atlas results cited in Appendix~\ref{app:24:A} (Notes~147 and~139).

\subsection*{The absolute comparison}
To compare the arithmetic and real constructions we first study a single lifted loop. If its positive real character has value $Q$, the boundary of a lifted edge is $Q-1$ times the vertex. The continuous action with time-one value $Q$ has generator $\log Q$. For a family of chain maps from the discrete complex to the infinitesimal one fixing the vertex, the boundary equation and continuity at $1$ force the edge multiplier
\[
                      C(Q)=\frac{Q-1}{\log Q}\quad(Q\ne1),\qquad C(1)=1 .
\]
Theorem~\ref{w24:thm:loopcomparison} gives the norm in this model. The first denominator of $\log\mathsf S/\log q$ detects $p$-curvature (Theorem~\ref{w24:thm:curvature}). At a primitive $p$th root the winding $p+1$ fixes the root and acts on the step line by $1/(p+1)$, precluding an equivariant trivialization (Proposition~\ref{w24:prop:fixedcharacter}).

Part~6 retains these roots by changing the target line. We determine the integral directions (Theorem~\ref{w24:thm:ideal}) and compare full returns on mixed overlaps (Corollary~\ref{w24:cor:allreturns}). Part~7 recovers the lattice $H(Q)\Z$ from primitive normal maps by closing the positive comparison graphs (Theorem~\ref{w24:thm:closedgraph}). Part~8 constructs the real filtered comparison (Theorem~\ref{w24:thm:realglue}). Part~9 computes the prime classes at infinity (Theorem~\ref{w24:thm:primeclasses}) and recovers the real splitting from the same rational products. The full unbased groupoid still has the forbidden doubling symmetry. Independent absolute recognition remains open.
%
\subsection*{The three supplements}
We can see the reason for keeping the tangent in a calculation involving only three grades. Let $u=q-1$. In the common rational space, the two ordered bases in Supplement~154 end in the columns
\[
                     e_2,\qquad e_2-\frac{u^2}{24}e_0 .
\]
Both start with $e_0,e_1$. The change of basis has determinant one. At two, however, the quotient of either lattice by the intersection is killed by eight and has a class of order eight. At three the corresponding order is three. Thus a determinant cannot tell us which integral basis is transported. We must follow the path from one specified tangent to the other.

In \hyperref[w24:volume:s153]{Supplement~153} traces of jets give Gaussian binomial coefficients. Their ratios recover the cyclic comparisons. The central binomial coefficients at $q=1$ determine the prime classes and the real length. In \hyperref[w24:volume:s154]{Supplement~154} we compute a mixed arrow and compare the winding operator with a change of loops. The example above records the first integral obstruction.

In \hyperref[w24:volume:s155]{Supplement~155} the third inertia class fixes the scalar. At two we recover the shear modulo four by pairing opposite progressions. The pentagon then gives a formula on the cyclotomic kernel at every prime. We use it to compare all lengths modulo each odd prime and to recover the kernel action modulo eight at two.

\begin{center}
\small
\begin{tabularx}{.98\linewidth}{@{}Xlrr@{}}
\toprule
Calculation & Supplement & Result & Page\\\midrule
Jets of the punctured comparison &153&Thm.~\ref{w24:s153:th:jets}&\pageref{w24:s153:th:jets}\\
Factorial recovery of the prime classes &153&Thm.~\ref{w24:s153:th:factorial}&\pageref{w24:s153:th:factorial}\\
First mixed value and composition &154&Thm.~\ref{w24:s154:th:anchor}&\pageref{w24:s154:th:anchor}\\
The two lattices and their intersection &154&Prop.~\ref{w24:s154:prop:indices}&\pageref{w24:s154:prop:indices}\\
The scalar from ordered inertia &155&Thm.~\ref{w24:s155:th:trace}&\pageref{w24:s155:th:trace}\\
The regularized complex interval &155&Thm.~\ref{w24:s155:th:complex}&\pageref{w24:s155:th:complex}\\
Agreement in every length modulo two &155&Thm.~\ref{w24:s155:th:agreement}&\pageref{w24:s155:th:agreement}\\
Distribution under doubling &155&Thm.~\ref{w24:s155:th:dist}&\pageref{w24:s155:th:dist}\\
All odd square classes &155&Thm.~\ref{w24:s155:th:uniform}&\pageref{w24:s155:th:uniform}\\
Agreement in every length modulo four &155&Cor.~\ref{w24:s155:cor:all}&\pageref{w24:s155:cor:all}\\
Exact pole orders &155&Thm.~\ref{w24:s155:th:pole}&\pageref{w24:s155:th:pole}\\
Integral descent to the first tangent &155&Thm.~\ref{w24:s155:th:base}&\pageref{w24:s155:th:base}\\
Two Galois elements at each prime &155&Thm.~\ref{w24:s155:th:twoelements}&\pageref{w24:s155:th:twoelements}\\
The five-point calculation &155&Thm.~\ref{w24:s155:th:momentall}&\pageref{w24:s155:th:momentall}\\
Reduction at every odd prime &155&Thm.~\ref{w24:s155:th:oddall}&\pageref{w24:s155:th:oddall}\\
The dyadic kernel modulo eight &155&Thm.~\ref{w24:s155:th:eight}&\pageref{w24:s155:th:eight}\\
\bottomrule
\end{tabularx}
\end{center}
\par\Needspace{5\baselineskip}
\begingroup
\clearpage\pdfbookmark[2]{Contents}{w24:volume:contents}\small\tableofcontents
\endgroup
%
\par

\clearpage\section*{Guide to the constructions}
\begin{center}

\small\renewcommand{\arraystretch}{1.08}
\begin{tabularx}{.96\linewidth}{@{}Xrr@{}}
\toprule
Calculation&Reference&Page\\
\midrule
The three integer complexes for $8+9=17$&Example~\ref{w24:ex:832}&\pageref{w24:ex:832}\\
The full six-grade return&\eqref{w24:eq:return6}&\pageref{w24:eq:return6}\\
A mixed arrow without a zero first witness&Example~\ref{w24:ex:mixedthree}&\pageref{w24:ex:mixedthree}\\
The least common multiplier for infinitesimal tests&Theorem~\ref{w24:thm:primorial}&\pageref{w24:thm:primorial}\\
A nonsplit extension of order six&Example~\ref{w24:ex:sixclass}&\pageref{w24:ex:sixclass}\\
The simultaneous denominator for six grades&Figure~\KLink{antidiagonal}&\pageref{w24:fig:antidiagonal}\\
The divided Taylor matrix at $a=1/3$&Example~\ref{w24:ex:atthird}&\pageref{w24:ex:atthird}\\
Two copies of $X$ and one of $XY$&Example~\ref{w24:ex:matrixlattice}&\pageref{w24:ex:matrixlattice}\\
The interval from $1/3$ to $2/3$&\S\ref{w24:sec:enclose}&\pageref{w24:sec:enclose}\\
The power map on the normalized ideal&Proposition~\ref{w24:prop:auglaw}&\pageref{w24:prop:auglaw}\\
The lifted loop and its time generator&Theorem~\ref{w24:thm:loopcomparison}&\pageref{w24:thm:loopcomparison}\\
The drop in the least polynomial degree&Figure~\KLink{degreefall}&\pageref{w24:fig:degreefall}\\
Degrees at three precisions for $j=127$&Figure~\KLink{jump}&\pageref{w24:fig:jump}\\
The three comparison matrices for $XY$&\eqref{w24:eq:threematrices}&\pageref{w24:eq:threematrices}\\
A Laurent pole removed by a change of splitting&\S\ref{w24:sec:orbitexample}&\pageref{w24:sec:orbitexample}\\
The pole beyond the root scheme&Theorem~\ref{w24:thm:curvature}&\pageref{w24:thm:curvature}\\
\bottomrule
\end{tabularx}
\end{center}

\subsection*{Notation by domain}
Several symbols refer to different objects when we pass between the curve, its root charts and the cyclic recurrence. The following table collects the conventions that matter for substitution.
\begin{center}\small\renewcommand{\arraystretch}{1.08}
\begin{tabularx}{\linewidth}{@{}p{.16\linewidth}Xp{.17\linewidth}@{}}
\toprule
Symbol&Meaning&First use here\\
\midrule
$a,b,c$&Coprime positive integers with $c=a+b$ in the contact calculation. In a marked chart $a$ instead denotes a local equation.&\cross{contact}, \sref{3}\\
$x,z$&Ordinary point coordinate and local root in the opening example. In the two-state recurrence $x$ is the root coordinate and $z$ has weight two.&\cross{word}, \S\ref{w24:sec:recurrence}\\
$d,t$&Witt divisor and its nilpotent first coordinate. In a word of length $d$ the same letter denotes an integer.&\sref{2}\\
$u,q,P$&Cyclic parameter $u=q-1$, winding $q$ and divisor equation $P=[p]_q$. On this presentation $t=P$, so $u=0$ and $t=0$ have different meanings.&\cross{puncture}\\
$N,M$&The adjacent arrays for the two marks. When $t^N=0$ is specified, the exponent denotes the order of truncation.&\eqref{w24:eq:pair}, \sref{6}\\
$D,U$&Rational direction $D=tg(d)$ and transition $U=U(d,v)$. In Part 5, $D(v)$ is a diagonal matrix and $U$ the regular cyclic ring.&\sref{8}, \cross{puncture}\\
$Q$&Positive ratio of real frames in Part 4. In the prime return of Part 5, $Q=q^p$ is formal.&\sref{30}, \cross{primepowers}\\
$\partial,\mathcal H$&The special divisor and the entire zero fiber $t=0$. Passing to the special divisor uses a cover.&\sref{2}, \sref{10}\\
\bottomrule
\end{tabularx}
\end{center}
\noindent We use column vectors for transport. Thus traversal of a first step $A_1$ followed by a second step $A_2$ has matrix $A_2A_1$. The row operations in the recurrence encode the entries of these matrices.
\par

\partnote{The marked line}{At a rational point the three marked divisors record three integers. In a moving family the same marks give two logarithmic forms. We begin by separating the information in these two experiments.}
%
\chap{The height at the third mark}{contact}
Let $a,b$ be relatively prime positive integers, put $c=a+b$, and consider $x=a/c$ on the projective line. The three local equations $x$, $1-x$ and $1/x$ vanish at $0$, $1$ and $\infty$, respectively. At a finite prime $p$ we use the positive part of the valuation of each equation,
\[
 n_{0,p}=\max(0,v_p(x)),\quad
 n_{1,p}=\max(0,v_p(1-x)),\quad
 n_{\infty,p}=\max(0,v_p(1/x)).
\]
Here $v_p(p)=1$. Write $D_i=\sum_p n_{i,p}\log p$, and let $R$ count $\log p$ once whenever one of the three integers $n_{i,p}$ is positive.

\begin{proposition}[Contact and support]\label{w24:prop:height}
For this marking one has
\[
 (D_0,D_1,D_\infty)=(\log a,\log b,\log c),\qquad
 R=\log\rad(abc).
\]
Here $\rad(m)$ denotes the product of the distinct prime divisors of $m$.
\end{proposition}
\begin{proof}
The three integers are pairwise coprime. At a prime dividing $c$, both numerators $a$ and $b$ are units, so both affine valuations are negative and the reciprocal has valuation $v_p(c)$. At a prime that does not divide $c$, the two affine valuations are $v_p(a)$ and $v_p(b)$, and the reciprocal contributes nothing. This gives the result by prime factorization.
\end{proof}

\begin{example}[A point with three bad primes]\label{w24:ex:73}
Take $(a,b,c)=(1,72,73)$. The identity $72=2^3\,3^2$ gives the entire finite calculation.
\begin{center}
\begin{tabular}{@{}rclcc@{}}
\toprule
$p$&Mark&Local equation&Full contact&Reduced contact\\
\midrule
$2$&$1$&$72/73$&$3\log 2$&$\log 2$\\
$3$&$1$&$72/73$&$2\log 3$&$\log 3$\\
$73$&$\infty$&$73$&$\log 73$&$\log 73$\\
\bottomrule
\end{tabular}
\end{center}
Thus $D_1=\log72$, $D_\infty=\log73$ and $R=\log438$. The extra factors crossed out in Figure~\KLink{support} give an excess of $2\log2+\log3=\log12$. Dropping the third mark would lose exactly the term that gives the height.
\end{example}

\paperfigure{01}{support}{At $x=1/73$ each surviving block contributes the logarithm of its prime. The two extra factors of $2$ and one of $3$ account for the excess $\log 12$.}

\subsection{What an inequality would have to add}
The ordinary height is $h(x)=\log\max(a,c)=\log c$. A uniform estimate for the radical in this setting would require, for every $\epsilon>0$, a constant $C_\epsilon$ independent of the coprime pair such that
\begin{equation}\label{w24:eq:abc}
 D_\infty\le (1+\epsilon)R+C_\epsilon .
\end{equation}
Exponentiation and Proposition~\ref{w24:prop:height} give the usual positive-integer ABC inequality, and taking logarithms gives the converse. The identity for the height alone gives no such constant.

Locally the loss of information is immediate. The points $1/p^n$ have pole order $n$ at $p$ and reduced pole contribution $\log p$. Their complement has numerator $p^n-1$, so the set of primes at the other mark varies with $n$. An argument based on this example that ignores the complement would have discarded exactly the term that could pay for the large order. This tests a proposed local estimate. It leaves \eqref{w24:eq:abc} open.

\subsection{From contact to changes of frame}
Write a local equation as $u\pi^n$ with $u$ a unit. Keep the chosen lift of $u$ fixed and replace the lift of $\pi$ by $q\pi$. The resulting ratio is $q^n$. In the dual numbers $q=1+\epsilon$, $\epsilon^2=0$, this is $1+n\epsilon$. If one also multiplies the unit lift by $1+m\epsilon$, the coefficient becomes $n+m$. The choice of what moves is part of the measurement.

The ordinary value at $\epsilon=0$ loses the coefficient. A comparison that retains the first-order action has a chance to see it. The next example shows that even exact agreement of the endpoints can leave a nonzero action.
\concord{The worked contact example follows the arithmetic synthesis through 146. The identity and its scope are proved here directly.}

%
\subsection{Three integral complexes at a rational point}\label{w24:sec:threecomplexes}
We can recover all three contacts by taking cokernels of explicit maps of lattices. This gives a useful first example of the distinction between a divisor map and its image on a field.

Write $L=\Z(a,c)^{\mathsf t}\subset\Z^2$. The condition $\gcd(a,c)=1$ makes $L$ a direct summand by B\'ezout's identity. Use the three linear forms
\[
 \lambda_0(X,Z)=X,\qquad \lambda_1(X,Z)=Z-X,\qquad
 \lambda_\infty(X,Z)=Z .
\]
For each mark form the complex $K_i=[L\xrightarrow{\lambda_i}\Z]$ in degrees $-1,0$. We write $H_i$ for $H^0(K_i)$. The three maps together factor through the inclusion of $L$ in the ambient lattice.

\begin{figure}[htbp]\KAnchor{contactlattice}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth]
\node (l) at (0,0) {$L$};
\node (m) at (2.5,0) {$\Z^2$};
\draw[->] (l)--node[above] {$\iota$} (m);
\foreach \yy/\nam/\lab/\res in {1.45/a/0/a,0/b/1/b,-1.45/c/\infty/c}{
\node (t\nam) at (6,\yy) {$\Z$};
\node (r\nam) at (10.1,\yy) {$\Z/\res\Z$};
\draw[->] (m)--node[above,sloped] {$\lambda_{\lab}$} (t\nam);
\draw[->] (t\nam)--node[above] {quotient} (r\nam);
}
\end{tikzpicture}
\caption{Each row ends in the cokernel of the composite from $L$. In particular the last quotient retains the denominator even when the first two affine coordinates have poles.}\label{w24:fig:contactlattice}
\end{figure}

\begin{proposition}[Lengths and reduced support]\label{w24:prop:complexes}
The three complexes have zero negative cohomology. Their direct sum in degree zero is cyclic of order $abc$, and
\[
 D_i=\sum_p\operatorname{length}_{\Z_p}(H_i\otimes\Z_p)\log p,\qquad
 R=\sum_p\dim_{\mathbb F_p}\left(\bigoplus_i H_i\otimes\mathbb F_p\right)\log p.
\]
In particular the norm of the last finite group $H_\infty$ is $c$. The formulas are independent of the sign of the primitive generator.
\end{proposition}
\begin{proof}
In the displayed basis the three maps are multiplication by $a,c-a,c$. These integers are nonzero, and the cokernels are the three groups in Figure~\KLink{contactlattice}. Pairwise coprimality and the Chinese remainder theorem identify their sum with $\Z/(abc)$. For one scalar $m$ write $m=p^e u$ with $u\in\Z_p^\times$. The successive quotients of the filtration by $p$ on $\Z_p/(m)$ are $e$ copies of $\mathbb F_p$. Reduction contributes one dimension for $e>0$ and none for $e=0$. At a given prime at most one summand contributes. Replacing the generator by its negative changes no image lattice.
\end{proof}

\begin{example}[All three marks occupied]\label{w24:ex:832}
Use $8+9=17$. The maps are $8,9,17$. At $2$ the first quotient has filtration
\[
 \Z/8\supset 2\Z/8\supset 4\Z/8\supset0
\]
of length three. At $3$ the second has length two. At $17$ the last has length one. Hence the full order is $1224$, the reduced product is $102$, and the excess factor is $12$. If we omit the third complex the remaining group has order $72$. This illustrates precisely which operation loses $\log17$.
\end{example}

There is a potential error in a computation with these complexes. At a prime dividing $m$, reduction of $[\Z\xrightarrow{m}\Z]$ has zero differential. It has one copy of $\mathbb F_p$ in \emph{each} degree. Its Euler characteristic is zero. The second formula of Proposition~\ref{w24:prop:complexes} uses the dimension of the reduced cokernel. The Euler characteristic of the reduced complex cannot serve in its place.

\subsection{Changing the integral marking}
For two primitive columns $v,w$ representing distinct points, write $[v,w]=\det(v,w)$. For a mark represented by $w$ the map on $\Z v$ may be taken to be $y\mapsto[y,w]$. Taking $w=(0,1)^{\mathsf t},(1,1)^{\mathsf t},(1,0)^{\mathsf t}$ recovers the previous maps up to signs. If $S\in\operatorname{GL}_2(\Z)$, then
\[
 [Sv,Sw]=\det(S)[v,w].
\]
Thus simultaneous transport gives isomorphic complexes, using $S$ on the source and multiplication by $\det S$ on the target. The matrix $\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$ interchanges $0$ and $\infty$. For $(8,17)$ the transformed column is $(17,8)$, and the order $17$ now occurs at the transformed mark $0$. The construction measures a marked contact. It gives no uniform control on the size of its multiplicity.
%
\chap{A loop on six lines}{word}
Let $E$ have basis $e_0,\ldots,e_5$, and let the matrix unit $e_{ij}$ send $e_j$ to $e_i$ and every other basis element to zero. We take lower weights to be subobjects. The letter $X$ at position $i$ places $e_{i,i+1}$ in the first matrix, and $Y$ places it in the second. For the word $XYXYX$ the five arrows in Figure~\KLink{word} give
\begin{equation}\label{w24:eq:pair}
 N=e_{01}+e_{23}+e_{45},\qquad M=e_{12}+e_{34}.
\end{equation}

\paperfigure{02}{word}{The word $XYXYX$ on six grades. Arrows lower weight. On the first three grades the two orders of multiplication agree on the adjacent entries and differ by $uv$ at the upper right.}

The sum $J=N+M$ has $J^5e_5=e_0$ and $J^6=0$. Its kernel filtration is
\[
 \ker J^r=\langle e_0,\ldots,e_{r-1}\rangle\qquad(1\le r\le6).
\]
These subspaces will recover the filtration from an unfiltered comparison. For now they give an elementary interpretation of the number of iterations in the real transport.

\subsection{The two-step calculation}
Use $z$ for a root coordinate and $a=z^2$ for the coordinate below it. Write $f(z)=z/(z-1)$. Before specializing $q$, one step sends $z$ to $qz$ and multiplies $a$ by $q^2$. The change of $a$ relative to its original value is divided by $[2]_q=1+q$. As a polynomial the quotient is $q-1$. On taking two steps the divided ratio is
\[
 \frac{q^4-1}{1+q}=(q-1)(1+q^2).
\]
The right side makes sense at $q=-1$. Its value is $-4$. The left side, if first specialized as a quotient of numbers, would read $0/0$.

\begin{insight}
At $q=-1$ the two steps of Figure~\KLink{return} form a path that fixes both endpoints. In coordinates it is $z\longmapsto -z\longmapsto z$. The first divided change contributes $-2$ and the second contributes another $-2$. The sum is visible modulo $8$, where it is $4$.
\end{insight}

On an adjacent pair of grades the upper entries add, since the relevant matrix unit squares to zero. In the two types of step the entries at $q=-1$ are $-2$ and $-2f(z)$. For the second type the returned entry is
\[
 -2(f(z)+f(-z))=-2\left(\frac{z}{z-1}+\frac{z}{z+1}\right)
 =-4\,\frac{z^2}{z^2-1}.
\]
Consequently the two entries, after cancellation of their common nonzero factor in the torsion-free comparison, are $1$ and $f(a)$. The resulting differentials are
\[
 \frac{da}{a},\qquad f(a)\frac{da}{a}=\frac{da}{a-1}=d\log(1-a).
\]
The sign in the second form accounts for the derivative of $1-a$. The general argument in \sref{20} recovers the same pair at every prime.

\paperfigure{03}{return}{Two steps at $q=-1$. We perform the division before specialization, so the two contributions of $-2$ remain visible modulo eight.}
\subsection{What the first band leaves out}
For a three-grade example let $A=I+u e_{01}$ and $B=I+v e_{12}$. Then
\[
 AB=I+u e_{01}+v e_{12}+uv e_{02},\qquad
 BA=I+u e_{01}+v e_{12}.
\]
The two individual adjacent entries are the same in these products. They cannot by themselves supply the missing upper entry of an arbitrary transport. In the gluing problem the complete local systems are given. The two residues will decide whether these systems fit together. They will never serve as a replacement for constructing the integral systems.

\begin{remark}
The same example explains why we record the order of the letters. Exchanging the order of multiplication can change a length-two contribution even on a one-dimensional base.
\end{remark}

%
\subsection{Every entry of the two-step return}\label{w24:sec:pathentries}
We can compute on all six grades without multiplying two dense matrices. For a scalar $b$ let
\[
 S(b)=(I+uN)(I+ubM)=
 \begin{pmatrix}
 1&u&u^2b&0&0&0\\
 0&1&ub&0&0&0\\
 0&0&1&u&u^2b&0\\
 0&0&0&1&ub&0\\
 0&0&0&0&1&u\\
 0&0&0&0&0&1
 \end{pmatrix}.
\]
This is the step in the original frames used in Part 5 before changes of splitting in the larger gaps. We compute it on the first chart only. Changing the splitting can change the higher entries.

\begin{lemma}[Ordered choices]\label{w24:lem:ordered}
For a word of length $d$ on $X,Y$ let $N,M$ be its two adjacent arrays. Write $E_X=N,E_Y=M$. In an ordered product $\prod_{\nu=1}^s(I+t_\nu E_{L_\nu})$ the entry $(i,j)$ for $i<j$ is
\[
 \sum_{\substack{1\le\nu_1<\cdots<\nu_{j-i}\le s\\
        L_{\nu_1}\cdots L_{\nu_{j-i}}=w_{i+1}\cdots w_j}}
        t_{\nu_1}\cdots t_{\nu_{j-i}},
\]
where $w_1,\ldots,w_d$ are the letters of the word. Here the first factor is written on the left.
\end{lemma}
\begin{proof}
Distribute the product. A term using $r$ adjacent matrices can contribute only to gap $r$, by $e_{ab}e_{cd}=\delta_{bc}e_{ad}$. Starting in row $i$ there is only one chain of $j-i$ successive adjacent positions ending at column $j$. Its labels must be exactly the displayed letters. Each admissible choice has coefficient one before the scalar factors are inserted.
\end{proof}

Write $b=f(z)$ and $c=f(-z)$ in the remainder of this calculation. With the later step on the left the letters available in $S(c)S(b)$ are $X,Y,X,Y$, with coefficients $u,uc,u,ub$. Figure~\KLink{choices} separates the pairs contributing to the two quadratic entries.
\begin{figure}[htbp]\KAnchor{choices}
\centering
\begin{tikzpicture}[x=2.1cm,y=1cm,>=stealth]
\foreach \i/\v/\s in {0/X/u,1/Y/uc,2/X/u,3/Y/ub}{
 \node[draw,minimum width=9mm,minimum height=7mm] (x\i) at (\i,0) {$\v$};
 \node at (\i,-.7) {$\s$};
}
\draw[->] (x0.north) to[bend left=31] node[above] {$u^2c$} (x1.north);
\draw[->] (x2.north) to[bend left=31] node[above] {$u^2b$} (x3.north);
\draw[->] (x0.north) to[out=83,in=97,looseness=1.06] node[above] {$u^2b$} (x3.north);
\end{tikzpicture}
\caption{The three choices for an $XY$ entry. For $YX$ there is only the middle pair. These choices distinguish the two orders of the return.}\label{w24:fig:choices}
\end{figure}

Set $l=2u$, $m=u(b+c)$, $r=u^2(c+2b)$, $s=u^2c$, $v=u^3c$, $w=u^3bc$ and $y=u^4bc$. Applying Lemma~\ref{w24:lem:ordered} gives
\begin{equation}\label{w24:eq:return6}
 S(c)S(b)=\begin{pmatrix}
 1&l&r&v&y&0\\
 0&1&m&s&w&0\\
 0&0&1&l&r&v\\
 0&0&0&1&m&s\\
 0&0&0&0&1&l\\
 0&0&0&0&0&1
 \end{pmatrix}.
\end{equation}
The only four-letter term starts with $X$, and no five-letter term occurs. At $u=-2$ the two first-band values are $-4$ and $-4f(z^2)$. Reversing the steps leaves this band unchanged. The change in the $(0,2)$ entry, in the order displayed minus the reversed order, is
\[
 u^2(b-c)=\frac{8z}{z^2-1}.
\]
The two products are conjugate since both steps are invertible. They need not be equal in fixed frames.

\begin{example}
At $z=2$ one has $b=2$, $c=2/3$. The first row of the displayed return is
\[
 (1,-4,56/3,-16/3,64/3,0).
\]
For the reverse order its third entry is $40/3$. All denominators are odd. This is a calculation of the step in its given splitting, without any appeal to a real period or to a global choice of lattice.
\end{example}
%
\chap{The arithmetic input}{local}
The local construction enters the argument at a definite point. We state its content here to make clear which parts of the comparison can be checked without reproducing the earlier recurrence.

\subsection{Rings, directions and arrows}
All rings are commutative with identity. By a $p$-nilpotent ring we mean one killed by some power of the prime $p$. A chart together with its rings of arrows and composable strings specifies a groupoid on ring points. A bundle means finite locally free modules on those charts, with isomorphisms on arrows whose two composites on each triple agree. We use affine faithfully flat descent of finite projectives and their maps. A formal system specifies such bundles at each nilpotence order, with compatible restriction isomorphisms.

A local effective modification consists of a map $G:\Phi^*E\to E$ and the existence, for some $h\ge0$, of an inverse numerator $H:E\otimes\mathcal I^h\to\Phi^*E$. Write $i:\mathcal I\to\mathcal O$ for the divisor map. The two identities are
\[
 G H=1_E\otimes i^h,\qquad
 H(G\otimes1_{\mathcal I^h})=1_{\Phi^*E}\otimes i^h,
\]
where $i^h$ denotes tensor contraction. These identities make sense when the divisor has a kernel on test points. The theory of the local charts and their Frobenius is used in the form recorded in \scite{139}{6, 13--16}.

\begin{hypothesis}[Integral alternating flags]\label{w24:hyp:local}
For each prime $p$ and each finite alternating word of length $d$, take the normalized local bundle on the rooted charts of \sref{4}, with filtration in weights $0,\ldots,d$, bottom the unit, and graded lines given by the powers of the local winding line of \sref{9}. Assume that its comparisons are integral and regular on the charts and their overlaps, including the marked boundary, that it admits the local effective Frobenius modification, and that the prefix inclusions are compatible. In a step $z\mapsto qz$ on the first rooted chart, the adjacent entries in adapted frames are
\[
 (q-1)\quad\text{and}\quad(q-1)f(z),\qquad f(z)=z/(z-1),
\]
up to a change of splitting, in the corresponding $X$ and $Y$ positions.
\end{hypothesis}

This is the input from \scite{149}{18}, with the atlas comparison of \scite{139}{8--16}. The argument there restores the regular frames after solving a recurrence on a punctured chart. It uses cyclic reconstruction and extension across the missing mark \scite{147}{1--6, 9}. The identification with the original fifth extension has its own calculation \scite{149}{19--21}. In Part 5 we prove the cyclic construction and its lattice theorem. Corollary~\ref{w24:cor:local} specifies exactly how we use the earlier comparison to pass to the marked charts. The descent theorem in \sref{14} applies to any input satisfying its stated conditions.

\subsection{Three parameters that must be kept separate}
For a positive integer $m$ put $[m]_q=1+q+\cdots+q^{m-1}$. The parameter of a small winding is $q-1$. The first Witt coordinate of the divisor on the local chart is $t=[p]_q$. In particular $q=1$ gives $t=p$, while a primitive $p$th root of unity gives $t=0$. The two specializations already differ over characteristic zero. The positive real variable $Q$ will describe a displacement on a real interval. It is introduced after extracting the ordinary connection.

\begin{center}
\begin{tabularx}{\linewidth}{@{}p{.21\linewidth}XX@{}}
\toprule
Symbol&Meaning&Use in the proof\\
\midrule
$x$, $a$, $z$&Global coordinate, local equation, local root&On the first rooted chart $a=z^p$.\\
$d$, $t=d_0$&Divisor and its first coordinate&The order condition is $t^\nu=0$.\\
$N,M$&First and second residue arrays&They lower the weight by one.\\
$j,r$&Weight gap and order of $t$&The correction has character exponent $j+r$.\\
$\partial$, $D$&Special divisor and rational direction&$\partial$ is a frame at $t=0$. The direction is a section of a line.\\
\bottomrule
\end{tabularx}
\end{center}

At $p=5$ we can see both specializations in a single picture. The four nontrivial fifth roots contribute the same divisor value in Figure~\KLink{primitive-fiber}.
\KDiagram{primitive-fiber}{The identity and the primitive roots for $p=5$. We use the complex plane to display the five algebraic evaluations. The dashed ray records the positive real parameter.}

In formulas involving a word, $d$ also denotes its length when used as an integer index. In local computations we use $N$ for a truncation order in $t^N=0$ when the residue matrix is absent or separately named. The coordinate on an individual root chart will sometimes be written $x$ with the unrooted equation $a=x^p$.

\subsection{The comparison to be proved}
Take the same list of free graded lattices at every prime. The question is whether the higher entries of the local flags, including their integral structures, can be retained in one global object. The mechanism will be a uniform bound over the primes at each fixed order. No limit of finite-rank bundles of increasing rank is needed. Throughout the construction the length of the word is fixed.

\begin{scopebox}
The global comparison concerns a bundle on a chosen system of ordinary rings. We keep the local Frobenius modifications on the corresponding prime parts. Applying all the Frobenius maps to an ordinary integer point would generally leave the allowed divisor locus, as shown in \sref{28}.
\end{scopebox}
%
\subsection{What the section detects}
The smallest useful comparison is a point with a chosen section. At the prime $2$ consider
\[
 A_m=(\Z/2^m\Z)[z]/(z^2-2),\qquad m\ge1.
\]
The ring $A_m$ is free of rank two over $\Z/2^m\Z$ with basis $1,z$, by division by a monic polynomial. Hence $z$ has additive order $2^m$. In the first reduction $A_1$ the square of $z$ vanishes, yet $z$ does not vanish. Every map to a field sends it to zero.

This calculation explains the choice of an arithmetic point in \sref{5}. If multiplication by two scalar integers $a,b$ has the same effect on $z$ in $A_m$, then $2^m$ divides $a-b$. Agreement at every precision forces $a=b$. Field values alone give no such constraint. The section detects the coefficient even at a mark with nonreduced fiber.

\begin{center}
\begin{tabularx}{.96\linewidth}{@{}lXl@{}}
\toprule
\textbf{Observation}&\textbf{Value of the section}&\textbf{Distinguishes $z$ and $-z$?}\\
\midrule
Any residue field&$0$&No\\
$A_1$&Nonzero with $z^2=0$&No\\
$A_2$&An element of order $4$&Yes\\
All $A_m$&A compatible section&Yes\\
\bottomrule
\end{tabularx}
\end{center}

There is a second loss even when every prime is examined at every precision. In the ring $\prod_p\Z_p$ one can assign a sign separately at each prime. A family of such assignments need not come from one integer. This is why the test at a section and the construction of a common ring of functions have different roles. The first detects an integer once it exists. The second constrains the source of the action.

\begin{insight}
\textbf{Main result on the chosen geometry.} Under \localhyp, the six lines of Figure~\KLink{word} fit into a common integral filtered bundle at every infinitesimal order. Any other bundle on the same geometry with the same local effective isomorphism types is isomorphic to it, uniquely up to one simultaneous sign, even if no filtration is supplied on the second bundle. The local effective modifications stay on the prime parts.

The comparison rests on Theorem~\ref{w24:thm:glue}. Proposition~\ref{w24:prop:adjacent} verifies its residue hypothesis, Corollary~\ref{w24:thm:word} constructs the bundle, and Theorem~\ref{w24:thm:sign} recovers the filtration.
\end{insight}

%
\subsection{A recurrence behind the alternating input}\label{w24:sec:recurrence}
Before using \localhyp, we want to explain one of the local reasons that the fifth entry is so sensitive to the next grade. We work on the punctured chart in this subsection. Its winding variable is $u=q-1$ with $q=1+u$. We reserve $t$ for the first coordinate of the divisor in the common geometry.

For this calculation take the orientation beginning with $X$. In the frames where the adjacent parameter has been removed, the step is
\[
 (I+N)(I+f(x)M),\qquad f(x)=\frac{x}{x-1}.
\]
Its first band consists alternately of $1$ and $f(x)$. Restoring the diagonal frame $\operatorname{diag}(u^i)$ by conjugating the displayed step on the left by its inverse and on the right by the frame multiplies each entry of gap $j$ by $u^j$. This accounts for the two adjacent coefficients of \localhyp.

Group the rows in pairs and index them by $z^i(1,0)$ and $z^i(0,1)$, where $z$ is now a formal variable of weight two. Multiplication on rows by
\[
 A(z,x)=
 \begin{pmatrix}1&1\\0&1\end{pmatrix}
 \begin{pmatrix}1&0\\zf(x)&1\end{pmatrix}
 =
 \begin{pmatrix}1+zf(x)&1\\zf(x)&1\end{pmatrix}
\]
reproduces the product of the two elementary steps. One may discard all rows of weight above any fixed bound. To see why this matrix is useful, put $(Ta)(x)=a(qx)$ and let $T$ act on a column with entries $a,b$ by this matrix. The second equation gives $Tb=b+zf(x)a$, and subtracting it from the first gives $Ta-Tb=a$. Consequently
\begin{equation}\label{w24:eq:cyclic}
 b=(1-T^{-1})a,\qquad (T+T^{-1}-2)a=zf(x)a .
\end{equation}
Conversely these two equations recover both rows of the matrix equation.

At infinity $f=1$. The parameter attached to a shift eigenvalue $v$ is $\Delta(v)=v+v^{-1}-2$. To compute the effect of a positive integral power $h$, define $S_0=2$, $S_1=2+z$ and
\[
 S_{h+1}=(2+z)S_h-S_{h-1},\qquad \Psi_h=S_h-2 .
\]
Substituting $z=\Delta(v)$ gives $S_h=v^h+v^{-h}$. The substitution is injective on polynomials by the highest Laurent degree, so $\Psi_a\circ\Psi_b=\Psi_{ab}$. For example
\[
 \Psi_2=4z+z^2,\qquad \Psi_3=9z+6z^2+z^3.
\]
Expanding $\Delta(e^w)=w^2+w^4/12+O(w^6)$ and comparing with $\Delta(e^{hw})$ gives
\[
 \Psi_h(z)=h^2z+\frac{h^2(h^2-1)}{12}z^2+O(z^3).
\]
The denominator $12$ is harmless here since the recursion already lies in $\Z[z]$. For an integer $h$ prime to $p$ the linear coefficient is invertible, and the compositional inverse at zero lies in $\Z_p[[z]]$ by coefficient recursion. This gives the parameter law on this chart. A construction of all the regular comparison matrices still requires the local extension argument.

\subsection{Why a formal solution may leave the chart}\label{w24:sec:modes}
Fix a prime $p$. At precision $b\ge1$ write
\[
 L_b=(\Z/p^b\Z)[[u]][1/u],\qquad
 L=\varprojlim_b L_b,\qquad
 \mathcal B=\varprojlim_b \big((\Z/p^b\Z)[[u,x]][1/u]\big).
\]
Thus $L$ is the ring of constant spatial modes in $\mathcal B$. A series $\sum_{m\ge0}a_m x^m$ with $a_m\in L$ belongs to $\mathcal B$ exactly when, for each $b$, the $u$-orders of all $a_m$ modulo $p^b$ have a common lower bound. The bound may depend on $b$. This criterion follows by clearing a single power of $u$ at that precision. It also gives the injection into $L[[x]]$. Expanding the completed punctured chart of \scite{149}{1} at zero lands in this ring. The earlier chart imposes additional continuity conditions. Only this necessary bound will be used here.

For nonzero $h\in\Z$ put $\tau x=q^h x$. Substitution by $\tau$ acts on the series and fixes the coefficients in $L$. For $m>0$ the element $q^{hm}-1$ is a unit in $L_b$. To check this, write $hm=p^j e$ with $p\nmid e$. Modulo $p$ the expression is $(1+u^{p^j})^e-1$, of order $p^j$ with leading coefficient $e$, also for negative $e$ by formal inversion. Thus it is invertible after inverting $u$ in characteristic $p$, and the ideal generated by $p$ in $L_b$ is nilpotent. These inverses are compatible. In particular a $\tau$-invariant series is constant in $x$.

\begin{lemma}[An unbounded sequence of modes]\label{w24:lem:modes}
Let $P$ be any positive integer and $c\in L$. If a solution $F\in\mathcal B$ exists to
\[
 F(q^h x)-F(x)=c f(x^P),
\]
then $c=0$ and $F$ is constant in $x$.
\end{lemma}
\begin{proof}
Suppose $c\ne0$. Take the least $b$ at which the reduction of $c$ is nonzero. It is $p^{b-1}$ times a nonzero Laurent series $\bar c$ over $\mathbb F_p$, understood via the identification $L_1\simeq p^{b-1} L_b$. For every $j\ge0$, expansion of $f(x^P)=-\sum_{k\ge1}x^{Pk}$ forces the coefficient at $m=Pp^j$ to be $-c/(q^{hm}-1)$. Its order modulo $p^b$ is
\[
 \operatorname{ord}_u(\bar c)-p^{v_p(hP)+j}.
\]
Indeed multiplication on the last nonzero $p$-layer uses the inverse reduced modulo $p$. These orders have no common lower bound. This contradicts the definition of $\mathcal B$. The assertion about constants follows from the unit calculation.
\end{proof}

\begin{example}
Take $h=P=c=1$ and $p=2$. At the modes $1,2,4,8,\ldots$ the required first-precision orders are $-1,-2,-4,-8,\ldots$. Every finite list fits into a Laurent expansion with a sufficiently large common pole. The full list does not. In $L[[x]]$ the equation can still be solved coefficient by coefficient. The choice of the spatial ring is essential to the conclusion.
\end{example}

\begin{remark}
The obstruction persists after allowing a fixed power of $p$ in the denominator of the entire equation. Indeed, clear that power at the outset. A nonzero coefficient is detected at some finite precision and the preceding argument applies. Allowing a pole bound that varies with the spatial mode would instead remove the decisive hypothesis.
\end{remark}

\Needspace{15\baselineskip}
\subsection{A test using one additional grade}\label{w24:sec:nextgrade}
The rank-seven calculation in \scite{149}{4} can now be separated from the rest of the recurrence. We give a version for both orientations and for all gaps, including the case in which the test leaves a free parameter.

\begin{proposition}[Parity of the last two gaps]\label{w24:prop:parity}
Fix $d\ge1$ and an upper unitriangular matrix $A(x)$ over $\mathcal B$, indexed by $0,\ldots,d+1$. Its adjacent entries alternate between $1$ and $f(x^P)$, starting with either. Let $H$ be a matrix supported on the two gaps $d,d+1$, and impose
\begin{equation}\label{w24:eq:relative}
 H(q^h x)A(x)=A(x)H(x).
\end{equation}
If $d$ is odd, the solutions are $H=w e_{0,d+1}$. If $d$ is even, the solutions are
\[
 H=c(e_{0,d}+e_{1,d+1})+w e_{0,d+1}.
\]
All coefficients displayed here are arbitrary elements of $L$.
\end{proposition}
\begin{proof}
Write the three potentially nonzero entries as $a=H_{0,d}$, $b=H_{1,d+1}$ and $F=H_{0,d+1}$. The first two are $\tau$-invariant by the gap-$d$ equations, hence constant. No entry of $A$ above gap one can contribute to \eqref{w24:eq:relative}. The remaining equation is
\[
 F(q^h x)-F(x)=A_{01}(x)b-aA_{d,d+1}(x).
\]
For odd $d$ the two adjacent coefficients differ. If the first is $1$, comparison of constant modes gives $b=0$, and Lemma~\ref{w24:lem:modes} gives $a=0$. If the first is $f(x^P)$, the constant mode gives $a=0$ and the same lemma gives $b=0$.

For even $d$ the adjacent coefficients agree. When both are $1$, the constant mode gives $a=b$. When both are $f(x^P)$, the lemma applied to $b-a$ gives $a=b$ as well. In all cases $F$ is constant. Substitution verifies every displayed solution.
\end{proof}

\begin{insight}
At $d=5$ the two disputed positions are $(0,5)$ and $(1,6)$. The equation at $(0,6)$ removes both of them. The value at $(0,6)$ itself remains free. At $d=4$ the explicit nonzero solution $e_{04}+e_{15}$ shows why the same argument cannot remove every fourth-gap comparison.
\end{insight}

To apply the proposition, compare two invertible solutions $B_1,B_2$ of the same square $A_{\rm target}B_i=B_i(q^h x)A$. Then $I+H=B_2^{-1}B_1$ satisfies \eqref{w24:eq:relative} after subtracting the identity. Agreement of the comparisons in all gaps below $d$ ensures the required support. For a unit winding take $P=1$, and for the prime step take $h=1$, $P=p$ on the source chart. The preceding argument determines what one extra grade can detect under these hypotheses. It does not produce an extension of an arbitrary shorter comparison.

\concord{The two-state recurrence and fifth-gap test come from \scite{149}{1--4}. The proof here isolates the lower bound on modes and treats both parities in the larger ring $\mathcal B$.}

%
\subsection{One further grade in a matrix calculation}\label{w24:sec:paritypicture}
To see the test at $d=5$ explicitly, start with the six grades of $XYXYX$ in the stripped frames. For every scalar $a\in L$, $I+a e_{05}$ commutes with the step. Indeed multiplication on either side by a strictly upper triangular matrix kills $e_{05}$ in size six. Now adjoin the seventh grade using the letter $Y$. Keep the given comparison on the first six grades and keep all entries below gap five fixed. The possible new difference is
\[
                 H=a e_{05}+b e_{16}+F(x)e_{06}.
\]
There are two ways for a product with the step to reach the corner.

\begin{figure}[htbp]\KAnchor{corner}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth]
\node (a) at (0,0) {$e_6$};
\node (b) at (4.7,1.5) {$e_5$};
\node (c) at (4.7,-1.5) {$e_1$};
\node (d) at (9.4,0) {$e_0$};
\draw[->] (a)--node[above,sloped] {$f(x^P)$} (b);
\draw[->] (b)--node[above,sloped] {$a$} (d);
\draw[->] (a)--node[below,sloped] {$b$} (c);
\draw[->] (c)--node[below,sloped] {$1$} (d);
\draw[->,dashed] (a)--node[above] {$F(q^h x)-F(x)$} (d);
\end{tikzpicture}
\caption{The two length-two products in the corner of \eqref{w24:eq:relative}. The direct difference must equal the lower product minus the upper product.}\label{w24:fig:corner}
\end{figure}

For $p=2$ and $P=h=1$ the constant mode gives $b=0$. At the first precision detecting $a$, the modes of $F$ would have to be
\[
 \begin{array}{c|cccc}
 k&1&2&4&8\\ \hline
 {}[x^k]F &a/(q-1)&a/(q^2-1)&a/(q^4-1)&a/(q^8-1)
 \end{array}
\]
with orders $\operatorname{ord}_u(\bar a)-k$ in the four indicated columns. Every finite set can be cleared by a power of $u$. The continuation to all powers of two cannot. This forces $a=0$. At $d=4$ the two endpoint steps instead have the same coefficient. Taking $a=b=1$ and $F=0$ solves the equation. Thus the two different outcomes can already be read from the two paths in Figure~\KLink{corner}.
\partnote{A common coefficient geometry}{We construct the space before specifying a word. Its arrows record the change of a marked equation and a solution of a divisibility equation. Two solutions can matter even when the equation has the same value at both ends.}
%
\chap{The common Witt groupoid}{witt}
At issue is the difference between knowing that two equations agree modulo a divisor and knowing how they agree. We make the distinction in the definition of an arrow.

\subsection{What must a change of frame remember?}\label{w24:s:1}
In the earlier unit calculation \scite{U}{3--5}, we chose an integral bundle and identifications at one point. We want a single ringed groupoid on ordinary rings, defined before flags, whose own vector bundles supply the integral object. We require its local relationship to the arithmetic point groupoids of \scite{139}{1--6} to respect their witnesses, including square-zero tests at 2. We work with finite locally free filtrations with the indicated graded type. Prime Frobenius modifications will be local structures. No result about an arbitrary outside definition of absolute shtuka is assumed.

The prime-dependent power in \scite{139}{3} cannot come from one monomial over the integers. A natural multiplicative unital function on the ordinary affine monoid has value $g(X)\in\mathbb Z[X]$. Comparing coefficients in $g(XY)=g(X)g(Y)$ forces a single monomial. Its reductions cannot be $X^p$ at every prime as polynomial laws. We will first take the ordinary section, then take the root of the required order on the relevant fibers. The root is a stack operation, including at zero.

\subsection{A common first coordinate}\label{w24:s:2}
Use the ordinary Witt rings $W_p(B)$ of \scite{139}{2}. For any commutative ring $B$ set
\[
 W_*(B)=\{(z^{(p)})_p\in\prod_p W_p(B):
                       \text{their first coordinates coincide}\}.
\]
The common coordinate is $z_0$. This is the limit for the projections to $B$. Equivalently the indices are 1 and the prime powers, a divisor-closed set. Use conventional Witt coordinates $z_{p,i}$ at $p^i$, $i\ge1$, and ghosts
\[
 w_{p,j}(z)=z_0^{p^j}+p\,b_{p,j}(z),\qquad
 b_{p,j}(z)=\sum_{i=1}^j p^{i-1}z_{p,i}^{p^{j-i}}.
\]
These conventions agree with the triangular change of \scite{139}{2}, in particular at the first positive coordinate. We call the $w_{p,j}$ the ghost components. They turn Witt addition and multiplication into ordinary addition and multiplication. Their joint map is injective on integer-torsion-free rings by the triangular formulas. We verify polynomial identities in universal torsion-free variables before specializing them. In particular $F_p$ denotes the Witt Frobenius, which shifts the ghost list one place to the left, and $V_p$ the Verschiebung, which inserts a zero in front of the Witt coordinates. In ghosts $V_p$ inserts zero and multiplies the shifted list by $p$. The polynomial construction of the ring operations is recalled in \sref{31}.

Figure~\KLink{ghost-columns} displays the first two positive ghosts in two directions. Reading each pair of formulas shows where each new coordinate enters.
\KDiagram{ghost-columns}{The shared zeroth Witt coordinate and the first two prime directions. In row $j$ the newest slot has coefficient $p^j$.}

The simultaneous straight representative $[x]$ has first coordinate $x$ and all remaining Witt coordinates zero. Its ghosts are the corresponding powers. A unit has all ghosts units, including the first. Conversely in the equations $zy=1$ solve first for $y_0$, then in each positive coordinate the coefficient of the newest unknown is $w_{p,j}(z)$, by multiplying the ghost polynomials in universal torsion-free variables. This proves the criterion over arbitrary rings.

Use a divisor presentation $d$ with
\begin{equation}
t=d_0\ \text{nilpotent},\qquad
                    b_{p,j}(d)\in B^\times\quad(p,\ j\ge1).       \label{w24:e:1}
\end{equation}
Here and below $p$ ranges over all primes. Thus each ghost difference has its prescribed factor $p$ with a unit quotient as a polynomial law, without dividing an element of the test ring by $p$. Record a unit $v$ on an arrow $d'=dv$. The identity
\begin{equation}
b_{p,j}(dv)=b_{p,j}(d)w_{p,j}(v)+t^{p^j}b_{p,j}(v)               \label{w24:e:2}
\end{equation}
proves invariance. It follows as an integral polynomial identity, before specializing. Denote the presentation with first coordinate zero and all $p$ components $V_p(1)$ by $\partial$. It exists already over $\mathbb Z$ and has $b_{p,j}=1$ throughout.

This is our choice of global test problem. The local projections, the quotient laws and the subsequent descent assertions are theorems about it. Uniqueness among possible global test problems is a separate question.

\subsection{Three charts with straight representatives}\label{w24:s:3}
Use the three labels $0,1,\infty$ with local equation $a$ respectively $x,1-x,1/x$. In each chart require $1-a$ a unit. In homogeneous coordinates take the following determinant-one matrices, where $A=[a]$.
\[
 M_0(A)=\begin{pmatrix} A&-1\\1&0\end{pmatrix},\quad
 M_1(A)=\begin{pmatrix}1-A&-1\\1&0\end{pmatrix},\quad
 M_\infty(A)=\begin{pmatrix}1&0\\A&1\end{pmatrix}.
\]
For source $i$ and target $j$ use $g_{ij}=M_i([a_i])^{-1}M_j([a_j])$. Include the divisor arrow of \sref{2} in each of the following rules.

\begin{itemize}
\item On the same chart record $u\in B^\times$ and $h\in W_*(B)$ with $a_j=u a_i$ and $[u]=1+d_i h$. In particular the line change $u$ is retained even at zero. Compose by multiplying the $u$'s and using $h_{ik}=h_{ij}+[u_{ij}]v_{ij}h_{jk}$.
\item For different labels require both equations invertible, and record $H_{ij}$ with $(g_{ij})_{21}=d_i H_{ij}$, using row and column numbers 1 and 2. On the same-chart unit open this description is equivalent to the first rule. In fact the lower left entry is $\varepsilon_i([a_j]-[a_i])$, where $\varepsilon_0=-1,\varepsilon_1=\varepsilon_\infty=1$. There $H_{ij}=\varepsilon_i[a_i]h_{ij}$. For a composite on the unit open use
\end{itemize}
\begin{equation}
H_{ik}= H_{ij}(g_{jk})_{11}+(g_{ij})_{22}v_{ij}H_{jk}.           \label{w24:e:3}
\end{equation}
The inverse has witness $-v_{ij}^{-1}H_{ij}$.

The relations follow from matrix multiplication. Associativity on the unit open follows by expanding both expressions for three arrows. The only potential difference is the pair of cross terms containing $(g_{ij})_{21}$ and $(g_{kl})_{21}$, and these agree after substituting $d_iH_{ij}$ and $d_i v_{ij}v_{jk} H_{kl}$. The identity has zero witness. On a single label the diagonal entries of the change matrix are both 1, giving the first rule. A string changing labels is on the unit open throughout since $u$ is invertible. Taking first coordinates gives the indicated classical changes modulo $t$. These checks use no cancellation of $d$ on test rings.

Write $\mathcal Y$ for this groupoid with faithfully flat descent, with coefficient ring the input ring. Concretely use modules on the chart rings with compatible pullback isomorphisms on the indicated arrows satisfying the string identities. At all orders take compatible systems on $t^N=0$, $N\ge1$. A vector bundle is finite locally free on tests. A filtered object here has a finite filtration by subbundles with locally free quotients. This presentation defines the needed bundle problem directly. Affine descent of finite projectives and their maps is the same basic descent input as in \scite{139}{1--6}. No choice of a characteristic-zero lift for a torsion test is made.

\subsection{The root projection at a prime}\label{w24:s:4}
On rings killed by a power of $p$, every $l\ne p$ is invertible. The $l$-ghost variables of positive index are free independent coordinates by triangular inversion. Thus the ring splits as $W_p(B)$ times copies of $B$ for those other indices. In \eqref{w24:e:1} the conditions at $l\ne p$ mean exactly invertibility of the corresponding ghosts. At $p$ they mean that $d_{p,1}$ is a unit, by reduction modulo $p$. The extra divisor coordinates are arbitrary units with a unique change between each pair. The other witness coordinates are then uniquely solved by division by those units. Consequently forgetting them is an equivalence of the presented groupoids. One may use the constant extra ghosts 1 as an inverse section. The surviving equations are precisely the straight equations with exponent \emph{one}.

For each label there is a line with section on this groupoid. On its own chart the section is $a$ and an arrow acts by $u$. On the other charts use the unit section. Across the intersection both sections are units and their ratio gives the unique section-preserving identification. These choices compose, since on any string changing labels the sections are units.

At each mark take the $p$th root of the line with its section on this last groupoid. In trivializations replace $a$ by $x_i^p$ and a same-mark ratio by $u^p$. This gives $x_j=u x_i,\ [u]^p=1+d h$. The mixed arrows use $[x_i]^p$. On the unit open taking a root of a line with invertible section gives no extra automorphism or choice up to unique isomorphism. The condition $1-x_i^p$ invertible is equivalent to $1-x_i$ invertible here. On the ordinary overlap all Witt elements whose first coordinates are units are themselves units, so the homogeneous equation with witness is equivalent to the affine equation after the coordinate change. Indeed the lower left entry is the cross-multiplied difference up to sign, with the denominator an invertible linear coordinate. The witnesses transform by that same invertible factor. The composition \eqref{w24:e:3} is the cross-multiplied difference formula. Equivalently this identity can be checked by multiplying differences with an indeterminate divisor and the two witnesses before specialization, where that divisor is regular.

More explicitly, on a mixed open write the first homogeneous column as $S_i(X_i,1)^{\rm tr}$ in the ordinary $x$ coordinate. Here $S_i=1$ on the two finite charts and $S_\infty=A_i$ at infinity, all units on the overlap. The lower left entry is the determinant of the two first columns, hence $S_i S_j(X_i-X_j)$. A witness $X_j-X_i=d_i k$ gives $H_{ij}=-S_i S_j k$. Under composition \eqref{w24:e:3} this gives the witness $k_{ij}+v_{ij}k_{jk}$. To see cancellation without dividing by $d_i$, expand the first column of $M_k$ in $M_j$ and the first column of $M_i$ in $M_j$. Their second entries yield $S_k=S_j(g_{jk})_{11}+(M_j)_{22}d_jH_{jk}$ and $S_i=S_j(g_{ij})_{22}-(M_j)_{22}d_iH_{ij}$. Inserting these relations in \eqref{w24:e:3} cancels the two cross terms. For the log equations at a zero one keeps the recorded same-label ratio and witness instead.

This is the straight presentation of $\mathcal X_p$ in \scite{139}{1--6}. The passage to arbitrary corrections $\beta$ and the equivalence on covers use the straightening in \scite{139}{8--11}. In particular the projection
\[
               \pi_p:\mathcal X_p\longrightarrow\mathcal Y|_p
\]
is the root projection in this presentation. Witnesses have not been quotiented by their annihilators.

For later use, pullback on vector bundles is fully faithful and its image is closed under extensions. Over a base chart ring $C$ the root chart is the graded ring $C[z]/(z^p-a)$ with $\deg z=1\bmod p$. Its degree-zero part is $C$, also when $a=0$. Pullbacks of projectives are generated in degree zero and maps between them are precisely base maps. An extension of two such pullbacks splits on this affine graded presentation because the quotient is a graded projective. Thus locally it too is a pullback. Full faithfulness glues the local identifications and all their compatibility maps, including filtrations. The grading description follows from the basis of the Hopf algebra of $\mu_p$, without tame or reduced inertia assumptions. This proves the assertion even at the ramified mark.

\subsection{The integral point and the section above it}\label{w24:s:5}
Take $d=\partial$, label 0 and $a=2$ over $\mathbb Z$. This is a point since $1-2=-1$. Its pullback under the local root projection is the whole quotient $[\operatorname{Spec}(B[z]/(z^p-2))/\mu_p]$ in the usual root-stack notation, with the quotient acting on $z$. A frame there has $(d,x_0,\beta)=(V_p(1),z,1)$ and $[z]^p=[2]$. The map on a frame change $z\mapsto u z$, $u^p=1$, has witness zero. Thus the local root section is part of the actual pullback. At 2 its degree-one element is the $Y$ of the unit calculation \scite{U}{1--5}. It remains nonzero and has additive order $2^k$ over $\mathbb Z/2^k$ by monic division. For other primes the analogous assertion holds for $z$ at level $p$. One may also pull the same integral point to the single square-root quotient at all primes.

This construction uses $V_p(1)$ and the rooted equation. The earlier comparison used the different point $(p,2,1)$. We do not identify those points. In fact their first divisor coordinates differ over $\mathbb Z/p^2$. Here the global comparison does not require an identification chosen separately at each point.

\concord{Adapted from \scite{151}{1--5}.}

%
\subsection{A calculation with two root charts}\label{w24:sec:rootchart}
We spell out the pullback at one mark. Let $C$ be the base ring, $a\in C$, and $B=C[z]/(z^p-a)$. A choice of root frame is an ordinary point of $\operatorname{Spec}B$. Changing that frame acts by $z\mapsto \xi z$, with $\xi^p=1$. Figure~\KLink{rootchart} retains $\xi$ even over $z=0$.

\begin{figure}[htbp]\KAnchor{rootchart}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth]
\node (a) at (0,0) {$\operatorname{Spec} B\times\mu_p$};
\node (b) at (7.8,0) {$\operatorname{Spec} B$};
\node (c) at (0,-2.0) {$\operatorname{Spec} B$};
\node (d) at (7.8,-2.0) {$[\operatorname{Spec} B/\mu_p]$};
\node (e) at (7.8,-3.4) {$\operatorname{Spec} C$};
\draw[->] (a)--node[above] {$(z,\xi)\mapsto \xi z$} (b);
\draw[->] (a)--node[left] {$\mathrm{pr}_1$} (c);
\draw[->] (b)--node[right] {forget frame} (d);
\draw[->] (c)--node[above] {forget frame} (d);
\draw[->] (d)--node[right] {$z^p=a$} (e);
\end{tikzpicture}
\caption{Two choices of a frame of the same root object differ by a recorded element of $\mu_p$. The upper square is a fiber square over the quotient, including when the section is zero.}\label{w24:fig:rootchart}
\end{figure}

Indeed an isomorphism of the two trivialized lines is a unit $\xi$ identifying their sections. Preservation of the given $p$th powers says exactly $\xi^p=1$. This proves the description of the square on every test algebra. If $z=0$, the equality of the two sections does not determine $\xi$.

\begin{lemma}[Taking the degree-zero summand]\label{w24:lem:degreezero}
For a $B$-module $P$ with a compatible $\mu_p$ action, the action gives a decomposition $P=\bigoplus_{j\in\Z/p}P_j$. The assignment $P\mapsto P_0$ is exact. A graded finite projective with an equivariant presentation as an extension of $B\otimes_C V$ by $B\otimes_C U$, for finite projective $C$-modules $U,V$ in degree zero, is recovered by the map
\[
 B\otimes_C P_0\longrightarrow P,\qquad b\otimes y\longmapsto by.
\]
\end{lemma}
\begin{proof}
Write the coaction of $y$ uniquely as $\sum_j y_j\otimes Z^j$ using the free basis of $C[Z]/(Z^p-1)$. The counit says $y=\sum y_j$. Coassociativity and $\Delta Z=Z\otimes Z$ give the coaction $y_j\mapsto y_j\otimes Z^j$ by comparing coefficients. The projections are orthogonal and commute with equivariant maps, proving exactness. Since $B_0=C$, the map in the statement is an isomorphism for both end terms. Apply exactness, then tensor the resulting sequence with the free $C$-module $B$ and compare with the given sequence. Injectivity and surjectivity in the middle follow by lifting a vector to the quotient and then treating the kernel.
\end{proof}

\begin{example}[The frame lost on field points]
Take $C=\mathbb F_2$ and $a=0$. Let $P=B e$ with $\deg e=1$. Then $P_0=\mathbb F_2 ze$. The comparison $B\otimes_C P_0\to P$ is multiplication by $z$ in these bases. Its image is $zBe$ and its kernel is the span of $z\otimes ze$. On a field the only square root of unity in characteristic two is one. On $C[\epsilon]/\epsilon^2$ the unit $1+\epsilon$ acts nontrivially on $e$. This is an explicit line outside the pullback category of the lemma.
\end{example}

%
\subsection{A triangle of mixed arrows}\label{w24:sec:triangle}
We now work through a mixed comparison on the unit open. Use one divisor $d$ and take all $v_{ij}=1$. Write $A=[a]$, $B=[b]$, $C=[c]$ for the three straight representatives. The three changes are
\[
 g_{01}=\begin{pmatrix}1&0\\ A+B-1&1\end{pmatrix},\quad
 g_{1\infty}=\begin{pmatrix}C&1\\(1-B)C-1&1-B\end{pmatrix},\quad
 g_{0\infty}=\begin{pmatrix}C&1\\ AC-1&A\end{pmatrix}.
\]
Thus $g_{01}g_{1\infty}=g_{0\infty}$. Figure~\KLink{mixedtriangle} records the witness as well as the endpoints.
\begin{figure}[htbp]\KAnchor{mixedtriangle}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth]
\node (v0) at (0,0) {$(0,a)$};
\node (v1) at (5,2.15) {$(1,b)$};
\node (vi) at (10,0) {$(\infty,c)$};
\draw[->] (v0)--node[above,sloped] {$dH_{01}=A+B-1$} (v1);
\draw[->] (v1)--node[above,sloped] {$dH_{1\infty}=(1-B)C-1$} (vi);
\draw[kc,->] (v0)--node[below] {$H_{0\infty}=C H_{01}+H_{1\infty}$} (vi);
\end{tikzpicture}
\caption{The bottom arrow is the composite with its chosen witness. The equation $dH_{0\infty}=AC-1$ alone need not determine the bottom label.}\label{w24:fig:mixedtriangle}
\end{figure}

By \eqref{w24:e:3} the bottom label is the sum indicated. Multiplying it by $d$ gives $C(A+B-1)+(1-B)C-1=AC-1$. Conversely, if we change the first witness by $K$ with $dK=0$, holding the second fixed, the bottom witness changes by $CK$. The two composites have the same lower left matrix entry. Since $C$ is invertible the difference of witnesses vanishes exactly when $K=0$.

\begin{example}[A mixed equation at three]\label{w24:ex:mixedthree}
Take $a=2,b=-1,c=1/2$ over $\Z_3$ and $d=\partial$. All three open conditions hold. We compute in the projection to the first two $3$-typical Witt coordinates. For $H=(h_0,h_1)$, multiplication by $(0,1)$ gives $(0,h_0^3+3h_1)$ by the two multiplication polynomials. The first coordinate of $A+B-1$ is zero and the next coordinate is
\[
 \frac{2^3+(-1)^3-1}{3}=2 .
\]
The witness equation is $h_0^3+3h_1=2$. There is the solution $(-1,1)$, and there is no solution with $h_0=0$ over $\Z_3$. Since $AC=1$, we may take $H_{1\infty}=-CH_{01}$, giving composite witness zero. The different choice $H_{01}+(3,-9)$ is also a solution in this projection because $(3,-9)$ is killed by $(0,1)$. Addition here is Witt addition.

This is a two-coordinate calculation. Nonexistence of the first-coordinate-zero lift persists in every longer projection, since a longer lift would restrict to this one. We do not infer existence of a compatible full lift over $\Z_3$ from a two-coordinate solution. The faithfully flat construction in \sref{10} addresses existence. In \sref{24} we recover the polynomial identity before specializing its witness variable to zero.
\end{example}
%
\chap{An integral line and the scalar ring}{integral}
The invariant functions will be integers. The transition law of the weight line is also integral, even though its simplest expression uses a product of rational functions. Both assertions require control of torsion.

\subsection{Universal rings, including arrows}\label{w24:s:6}
Write $C_N$ for any one chart or fixed finite string of charts and arrows of \sref{3} at $t^N=0$, using the first divisor coordinate of the initial vertex. Later divisor coordinates differ by units. The rings use actual Witt coordinates, their displayed equations and the indicated inverses. In particular on objects they are polynomial rings over $\mathbb Z[t]/t^N$ with the inverses in \eqref{w24:e:1} and $(1-a)^{-1}$.

\begin{lemma}[Integral layers]\label{w24:thm:flat} These rings are torsion-free over the integers. Their successive $t$ layers through order $N-1$ are the corresponding $C_1$ by multiplication by $t^i$. The statements persist after $p$-adic completion.
\end{lemma}

\begin{proof}

To see this eliminate successive divisor targets by $d'=dv$, leaving unrestricted Witt units $v$. On a same-label arrow put $u=1+t_i h_0$ and use this to eliminate the next equation of the marked point. On a mixed arrow the first-coordinate equation is linear in the next affine variable with a unit coefficient on the overlap. In the three coordinates the possible relations up to sign are $a+b-1$, $ab-1$, $(1-a)b-1$ and their reversals. The required inverses are exactly among the indicated open conditions. Eliminate this variable as well. The remaining equations specify the positive Witt coordinates in each witness relation.

Modulo $(p,t)$ take the equations for primes $l\ne p$ in increasing index for each $l$. They solve for the next witness coordinate with a unit coefficient, using ghosts and \eqref{w24:e:1}. At $p$ the divisor is $V(D)$ with $D$ a Witt unit. The identity $V(D)H=V(D F H)$ follows by ghosts on universal variables. The first-coordinate relations have already been imposed. The higher equations therefore prescribe $F H$ with right-hand side independent of the witness coordinates on that arrow, since $t_i=0$. In characteristic $p$ these prescribe successively the $p$th powers of $H_0,H_{p,1},\ldots$. Earlier off-prime equations have eliminated their own distinct variables, even though they can use $H_0$. Consequently these equations form a regular sequence in each finite initial calculation. This argument works one arrow at a time. The remaining vertex coordinates at $t=0$ depend just on the first vertex and label changes. Inverting the unit ghosts of $v$ and the required divisor coefficients poses no condition on new witness variables. The statement on $F$ follows from the usual Witt identities, equivalently the triangular coordinates of \scite{139}{2}.

Here are details justifying the lifting argument. At $t=0$ over $\mathbb Q$ all higher equations solve by ghosts. Over $\mathbb Z$ proceed one equation at a time. Given an integer-torsion-free previous quotient, injectivity of the new equation over $\mathbb Q$ gives injectivity over $\mathbb Z$. Injectivity modulo every prime then gives torsion-freeness of the next quotient by reducing a relation $p b=f c$ and cancelling $p$. For powers of $t$, before imposing the equations the layers are copies of the reduction at zero, also after localization. If the next equation is regular modulo $t$, comparison of the first surviving layer proves that its multiplication is strict for this finite filtration. The quotient layers are therefore the quotients by the reduced equation. This proves the lemma for finite sets closed under the used predecessor coordinates. Passing to directed unions proves it for all coordinates, since each relation and each witness for a relation is finite.

The layer sequences remain exact modulo $p^k$ because the successive quotients are integer-torsion-free. Completion preserves these short exact sequences by lifting successively, using surjectivity of reduction on the kernels. The completion itself has no $p$-torsion since an element killed by $p$ modulo $p^{k+1}$ comes from $p^k C_N$. These arguments apply to the chartwise vector and matrix spaces as well. 
\end{proof}

At order $N$ the algebra of functions in the inverse system of all $p$-nilpotent tests on the presented affine is precisely this completion. Indeed test at the universal rings $C_N/p^k$ and their reductions. No equality on just field-valued tests will suffice below.

\subsection{The scalar ring}\label{w24:s:7}
\begin{theorem}[Global scalars]\label{w24:thm:scalars} The ring of global functions on $\mathcal Y$ is $\mathbb Z$. This already holds at any fixed $N\ge1$. 
\end{theorem}

\begin{proof}
On a chart over the rationals the higher ghosts are independent units. Arrows with first unit 1 and the same spatial coordinate can vary all those ghosts freely, with higher witnesses uniquely determined. Thus an invariant function depends only on $t$ and $a$. Next use $v_0=2$, $h=0$ at the first coordinate to double $t$ without changing $a$. This kills every positive coefficient. At $t=0$ the functions on the three charts glue to a regular function on $\mathbb P^1_\mathbb Q$, hence a constant by comparing polynomials in $x$ and $1/x$. Integer torsion-freeness injects each integral chart into its rationalization. Evaluation at the point of \sref{5} makes the constant integral. Conversely all integers work. 
\end{proof}

The tensor unit of the underlying bundle category therefore acts by this one integer on the root section and on all its reductions. The same is true after adding local Frobenius maps to the unit since the integer maps commute with them. This proves the compatibility sought in the unit calculation \scite{U}{1--5} \emph{for this independently presented coefficient geometry}. A natural map on ratios is obtained by the power with this exponent, as in \scite{U}{5}. The integer is recovered without postulating compatibility of unrelated local scalars. The real normalization of \scite{150}{20} still uses the stated lattice-volume convention.

\subsection{A line with all the winding factors}\label{w24:s:8}
At finite order put
\[
 g(d)=\prod_{p,j\ge1}
          \frac{w_{p,j}(d)}{p\, b_{p,j}(d)}
     =\prod_{p,j\ge1}\left(1+\frac{t^{p^j}}{p\,b_{p,j}(d)}\right)
       \quad\text{over }\mathbb Q .
\]
Only terms $p^j<N$ contribute. The notation ranges over primes and positive indices. For $d'=dv$ write
\begin{equation}
U(d,v)=v_0\frac{g(d')}{g(d)}
     =v_0\prod_{p,j\ge1}
              \frac{b_{p,j}(d)w_{p,j}(v)}{b_{p,j}(d')}.             \label{w24:e:4}
\end{equation}
The second expression is an integral unit by \eqref{w24:e:2}. Its apparently infinite product is finite at each order, with all omitted factors exactly 1. It is multiplicative on composable arrows, also directly by cancellation in the second expression. Define $\mathcal L$ by \emph{source to target} transport $U$. At $t=0$ its transport is $v_0$. The rational symbol $D=t g(d)$ satisfies $D'=U D$. In this notation a quotient of expressions vanishing at $t=0$ will always be computed before truncation.

For instance, working modulo $t^{16}$ leaves nine possible slots. Figure~\KLink{order-cut} locates them by their first possible exponent.
\KDiagram{order-cut}{The cutoff for $g(d)$ at order $16$. A dot stands for the possible factor indexed by $p^j$. The open diamond at $2^4$ lies on the excluded boundary.}

\subsection{Comparison with a local winding}\label{w24:s:9}
On a $p$ chart use $d=P([q])$ with $P=[p]_q$, writing $P$ also for the polynomial. Here $t=P(q)$, \emph{distinct from} $q-1$. The divisor frame at the other primes may be filled by the constant positive ghosts 1 as in \sref{4}. For each $j\ge1$ put $\theta_j=[p]_{q^{p^j}}$, so
\[
        b_{p,j}(d)=(\theta_j-P(q)^{p^j})/p .
\]
Use its integral polynomial interpretation. Write $g_{\ne p}$ for the product omitting the prime $p$, and set
\begin{equation}
s(q,d)=\frac{\prod_{j\ge1} b_{p,j}(d)}
                                     {g_{\ne p}(d)}.               \label{w24:e:5}
\end{equation}
This is an integral unit in the completed chart. Indeed $q^{p^j}-1$ belongs to $(p,q-1)^{j+1}$ by induction, so $\theta_j-p$ has that order or higher. Also $P(q)^{p^j}$ has order at least $p^j$. Division of their difference by $p$ loses just one order in $\mathbb Z_p[[q-1]]$. The other-prime factors have unit denominators and grow in order with their indices. The first product consists of units, as seen by reducing modulo $(p,q-1)$. The argument includes $p=2$.

In the frame change multiplying coordinates by $s$ the source-to-target transition becomes
\begin{equation}
\frac{s(r,d')}{s(q,d)}U(d,v)
         =v_0\prod_{j\ge1} w_{p,j}(v)
         =\lim_b\frac{[p^b]_r}{[p^b]_q}.                          \label{w24:e:6}
\end{equation}
Use finite products of \eqref{w24:e:2} first, then take limits. For the middle expression the partial products converge by the first equality or by \scite{136}{2}. On the regular universal winding overlap $P(r)=P(q)v_0$ and $\theta_j(r)=\theta_j(q)w_{p,j}(v)$, so the last equality uses integral ratios before specialization. This is exactly the inverse of the target-to-source convention of \scite{136}{2}. The charts and their overlaps detect the local comparison by \scite{139}{8--15}. Thus $\pi_p^*\mathcal L$ is the underlying line of the earlier arithmetic $L$, with its local Frobenius supplied there.

At a primitive $p$th root $q=\zeta$ one has $P(q)=0$ and $s=1$. Indeed all $\theta_j=p$, so the indicated polynomial quotients give 1 by evaluation first over the torsion-free cyclotomic ring. The $p$-component $P([\zeta])$ is exactly $V_p(1)$ by its ghosts there. The extra ghosts in the chosen filling are units, and changing them at $t=0$ with $v_0=1$ has transition 1. This special value will fix the normalization of the two residues.

\concord{Adapted from \scite{151}{6--9}.}

%
\subsection{A sharp integer for the infinitesimal tests}\label{w24:sec:primorial}
We give an explicit simultaneous solution of the zero-ghost equations used in \sref{18} and \sref{24}. Let $m\ge2$, $C_m=\Z[X]/(X^m)$ in this subsection, and write $F_p$ for Frobenius on the $p$-component. We seek a Witt vector $h$ with
\[
 h_0=D X,\qquad F_p h^{(p)}=0\quad\text{for every prime }p.
\]
The first coordinate is the direction we wish to vary. Killing the higher ghosts makes the variation invisible to the divisor $\partial$.

\begin{theorem}[Optimal simultaneous multiplier]\label{w24:thm:primorial}
For an integer $D$ the required vector exists if and only if
\[
                    \prod_{p<m}p\ \mid D.
\]
It is unique. With the same multiplier, two independent such vectors with first coordinates $DX,DY$ exist over $\Z[X,Y]/(X,Y)^m$.
\end{theorem}
\begin{proof}
Over the rationalization all higher ghosts must be zero. Solving triangularly gives
\begin{equation}\label{w24:eq:ghostrec}
 h_{p,j}=c_{p,j}(DX)^{p^j},\quad c_{p,0}=1,\qquad
 p^j c_{p,j}=-\sum_{i=0}^{j-1}p^i c_{p,i}^{\,p^{j-i}} .
\end{equation}
Only the prime $p$ occurs in the denominators. We claim
\[
 v_p(c_{p,j})=-\frac{p^j-1}{p-1}.
\]
For $j=0$ this holds by definition. Assuming it for lower indices, the $i$th summand has valuation
\[
 b_i=i-\frac{p^j-p^{j-i}}{p-1}.
\]
For $0\le i<j-1$ the difference $b_{i+1}-b_i=1-p^{j-i-1}$ is strictly negative. Hence the last summand alone has least valuation. Subtracting $j$ from $b_{j-1}$ gives the asserted formula.

For $p<m$ the coefficient of $X^p$ in the first positive coordinate is $-D^p/p$. Integrality forces $p\mid D$. Conversely if $p\mid D$, each surviving coefficient has valuation at least
\[
 p^j-\frac{p^j-1}{p-1}\ge1 .
\]
For $p\ge m$ every positive coordinate is zero. Thus the rational solution is integral under precisely the stated condition. Ghost injectivity over the torsion-free truncated ring proves uniqueness and the Frobenius equations. Substituting $X$ and $Y$ separately gives the two independent variations, and setting either variable to zero proves necessity in two variables as well.
\end{proof}

\begin{example}[Order five]
For $m=5$ the least positive multiplier is $6$. At $p=2$ the first coefficients in \eqref{w24:eq:ghostrec} are $-1/2$ and $-3/8$. At $p=3$ the first is $-1/3$. Thus the complete nonzero list beyond $h_0=6X$ is
\[
 h_{2,1}=-18X^2,\qquad h_{2,2}=-486X^4,\qquad h_{3,1}=-72X^3 .
\]
For example $6^4+2(-18)^2+4(-486)=0$. Raising the order from five to six introduces the prime five, even though all the previous coordinates remain valid after rescaling.
\end{example}

\begin{corollary}[Two independent directions]\label{w24:cor:variations}
Let $Z_X,Z_Y$ be the two solutions at the least positive multiplier. Then $1+Z_X$ stabilizes $\partial$, and $Z_Y$ can be added to any mixed witness with source divisor $\partial$. Over the rationals these variations detect every polynomial in the two first coordinates of total degree less than $m$.
\end{corollary}
\begin{proof}
The first ghost of $1+Z_X$ is $1+DX$, a unit, and all higher ghosts are one. The identity $V_p(1)Z=V_p(F_p Z)$ gives $\partial Z_X=\partial Z_Y=0$. After inverting $D$ the substitution $(v_0,H_0)=(1+DX,H_*+DY)$ for any starting witness coordinate $H_*$ is an affine change of polynomial variables with invertible linear part. Its image modulo $(X,Y)^m$ detects the coefficients through total degree $m-1$. This works over any rational coefficient algebra. For a Laurent polynomial in $v_0$, first clear a power of $v_0$ and choose the order above the resulting degree.
\end{proof}
%
\chap{The two residues and the cost of correction}{inertia}
At the special divisor $\partial$ there are two independent infinitesimal motions. One changes the frame, the other changes the witness. Their commutation law determines which extensions can carry a residue.

\subsection{Reduction to one divisor frame}\label{w24:s:10}
Write $\mathcal H$ for $t=0$ in $\mathcal Y$. This is different from the locus $q=1$ at a prime. On $\mathcal H$, every divisor is locally equivalent to $\partial$ of \sref{2}. In the $p$ component write $d=V_p(D_p)$ with $D_p$ a unit by \eqref{w24:e:1}, since its ghosts are $b_{p,j}$. To pass to $\partial$ solve $F_p v^{(p)}=D_p^{-1}$ at every prime with shared $v_0$, inverting $v_0$. The higher ghosts of $v$ are then units. This is a faithfully flat affine choice.

Here is a proof also applicable to simultaneous equations $F_p h^{(p)}=c_p$ without inverting $h_0$. In the iterated delta coordinates of \scite{139}{2} the equations read $h_i^p+p h_{i+1}=c_{p,i}$ in each prime direction, with index 0 shared. At each finite stage include all predecessors of the used equations and a final free variable per chain. Check flatness over the base after localization at a prime ideal. For primes invertible there, eliminate the next variables consecutively. If a prime $p$ remains, eliminate in the reverse order by monic equations for $h_i$ over the polynomial algebra of the last variable, obtaining a free module. Localizing at $h_0$ preserves flatness. In the case where this localization is required the first component of $c_p$ is a unit. On every residue field one can solve all the equations over its algebraic closure, using arbitrary nonzero first value in characteristic zero and the prescribed $p$th roots in characteristic $p$. This proves faithfulness even for the full directed union. The same argument applies to one completed prime by working at each precision. Lifts with prescribed variables use the actual affine equations.

Over $\partial$ a same-label arrow therefore has $a'=a$, $u=1$ and parameters
\[
 V=\{v\in W_*^\times:F_p v^{(p)}=1\},\qquad
 K=\{h\in W_*: F_p h^{(p)}=0\},
\]
where each condition runs over all primes. The product is $(v,h)(w,k)=(vw,h+vk)$ in order of traversal. On a mixed open, a pair of classical coordinates related by the prescribed change admits a local arrow. Indeed the matrix entry has zeroth coordinate zero and prescribing $\partial H$ prescribes $F_p H^{(p)}$ by Verschiebung. The preceding flatness proof applies. All these facts hold also after restriction to one nilpotent prime. Thus the three charts over $\partial$ map to the ordinary three opens of $\mathbb P^1$, with an explicit group of automorphisms over each point. In particular the first chart over $\partial$ must still retain the witness $h$ even when the point is unchanged.

\subsection{A uniform calculation for cocycles}\label{w24:s:11}
Work first over a fixed prime with functions on the compatible $p$-power tests. A scalar additive displacement of positive weight $k$ satisfies
\begin{equation}
c(\gamma\gamma')=c(\gamma)+v_0(\gamma)^k c(\gamma') .             \label{w24:e:7}
\end{equation}
A change of splitting contributes $v_0^k b(\mathrm{target})-b(\mathrm{source})$. The convention applies entrywise to matrices. The same assertions hold on ordinary integral charts. We will allow denominators bounded by a fixed integer on each finite-order problem.

On the $\partial$ frame restrict $c$ to $V$ and $K$, writing $\chi$ and $\eta$. Use $e^2=0$ and the elements $1+[e]\in V$, $[e]\in K$. They have the claimed property since $F_p[e]=[e^p]=0$. Write $\chi(1+[e])=eB$ and $\eta([e])=eA$. These coefficients are functions on the spatial chart by naturality for dual numbers. Commutativity of $V$ and conjugation of $K$ give
\begin{equation}
k\chi(v)=(v_0^k-1)B,\qquad
    \eta(vh)=v_0^k\eta(h),\qquad
    k\eta(h)=A h_0.                                                \label{w24:e:8}
\end{equation}
For the last equality use $(1+[e])h=h+[e h_0]$, since multiplication by $[e]$ scales each positive Witt coordinate by a power of $e$ of exponent at least two. Then compare the coefficients of $e$. Substituting an independent first-order element for $h$ gives $(k-1)A=0$. These identities of functions hold by testing on the dual numbers of the universal rings at each finite precision. For $k>1$ the coefficient $A$ vanishes over the torsion-free spatial chart. For $k=1$ the whole additive part is $A h_0$.

Consequently if $k>1$, or $k=1$ with $A=0$, then $k c$ is a coboundary on the whole chart groupoid. On the $\partial$ frame subtract the coboundary of $B$. The remainder is zero on all stabilizers there by \eqref{w24:e:8} and the factorization of an element into its two parts. On a mixed arrow, precomposing with $1+[e]$ or postcomposing with its conjugate gives the same arrow. Thus its value $z$ satisfies $kz=0$. To avoid a torsion assumption on pointwise values, first observe that a cocycle zero on stabilizers has the same value on any two arrows with the same endpoints, by postcomposition. By the faithfully flat choices of \sref{10} its values on the $\partial$ frame therefore descend to functions on the ordinary mixed open. This ring, or its compatible completion, is integer-torsion-free. Hence $z=0$. The calculation on the $\partial$ frame extends to all objects by solving the coboundary equation along an arrow to that frame. Independence follows from \eqref{w24:e:7} and the already solved arrows there. Faithfully flat descent of functions gives the solution on the original charts. All arguments with a fixed denominator apply by first clearing it.

There is no nonzero invariant splitting change at weight $k>0$. Indeed apply $1+[e]$ to it on the $\partial$ frame to get $k b=0$, then use the same torsion-freeness and descent. In particular the solution after division by $k$ is unique. The bound \emph{one factor $k$} will matter for simultaneous gluing.

\subsection{The two logarithmic forms}\label{w24:s:12}
On a mixed arrow with $v=1$ between $\partial$ frames, conjugation identifies the tangent subgroups of $K$ by the logarithmic derivative of the coordinate change. To verify the factor, use an infinitesimal stabilizer $h=[e]$ at $a$. In \eqref{w24:e:3} its first mixed-matrix witness coordinate is $\varepsilon_i a e$. At $t=0$ the change matrix in first coordinates is upper triangular, with upper left $\alpha$ and lower right $\alpha^{-1}$. Comparing pre- and postcomposition in \eqref{w24:e:3} gives
\[
                \varepsilon_j a' e'=\alpha^2\varepsilon_i a e .
\]
Here the first coordinate of the conjugate witness is $e'$ and suffices by \eqref{w24:e:8}. Differentiating the ordinary projective coordinate change gives $\varepsilon_j\, da'=\alpha^2\varepsilon_i\, da$ by taking determinants of the first column and its derivative. This proves the assertion. Thus the coefficient in \eqref{w24:e:8} gives an ordinary logarithmic one-form $A_i(a)\,da/a$ on the marked curve. Its two finite residues determine the form. In fact the forms
\[
                     dx/x,\qquad d\log(1-x)
\]
have residues $(1,0),(0,1)$ at 0 and 1. Subtract these terms. A remaining form has no finite poles, hence is polynomial times $dx$ on the affine line. At infinity even a constant times $dx$ has a double pole. Comparison of Laurent coefficients forces zero. This proof works over the integers, rationals and each $\mathbb Z/p^m$, hence on compatible completions. In particular the coefficient in the first chart is
\begin{equation}
N+\frac{x}{x-1}M .                       \label{w24:e:9}
\end{equation}
Restriction to the $\partial$ first chart already detects both matrices. For a global flag with identified grades $\mathcal L^i$ times free multiplicities, evaluating $[e]$ on the adjacent subquotients gives \emph{integer} residue matrices. Their values are independent of a splitting since $v_0=1$ on these arrows.

\subsection{Increasing deformation orders}\label{w24:s:13}
Take two flags on the same chart groupoid with the same identified graded pieces and compare maps with a prescribed block diagonal on those pieces. Each has adapted bases on the atlas, since free quotients split over an affine. At the finite orders and $p$ precisions one may choose compatible bases by lifting and correcting by upper unipotent changes. Equivalently one can lift a splitting from a quotient by lifting its component maps from a free module.

Solve the intertwining equations in increasing gap $j$ between distinct weights. In a fixed gap solve in increasing order $r$ in $t$, starting at zero. After all lower gaps have been solved, write $T,T'$ for the transports and $B$ for the provisional map. Its error $B_{\rm target}T-T'B_{\rm source}$ in block $(i,i+j)$, divided by the diagonal $U^i$, is additive with the character $U^j$ on the first arrow. Indeed the error of a composite is the second error times the first transport plus the second primed transport times the first error. On the layer $t^r/t^{r+1}$ the factor $t_{\rm target}^r=t_{\rm source}^r v_0^r$ raises the exponent to
\[
                                 k=j+r .
\]
This uses \sref{6} to identify the coefficient even on the arrow and string rings. An unknown correction changes this cocycle by exactly the coboundary in \sref{11}. For $k=1$ the obstruction vanishes if the proposed diagonal intertwines the two pairs of adjacent residues, by \eqref{w24:e:8}--\eqref{w24:e:9}. All later steps are solvable after inverting $k$. The solutions are unique over the rationalized coefficient rings, by the last assertion of \sref{11}. Integral uniqueness also holds by torsion-freeness.

More explicitly at a fixed deformation order $t^N=0$ and largest weight difference $d$, between \emph{integral} flags with integral graded map, a common denominator for this construction is
\begin{equation}
B_{d,N}=\prod_{j=1}^d\prod_{r=0}^{N-1}(j+r).
                                                                    \label{w24:e:10}
\end{equation}
At each step the error is linear in the provisional map. Clear its accumulated denominator, solve using one factor $k$, and lift the correcting chart function to the current order. Such lifts exist by the atlas presentation and \sref{6}. Rectangular maps and repeated weights use blocks and the same denominator. No assertion of a common denominator as $N\to\infty$ is needed.

This lemma is valid for maps of underlying filtered bundles. It gives no new local Frobenius by itself. When one of the flags is rational with bounded denominators at a fixed order, the same proof yields a finite common bound by also clearing its coefficients at each step. For example if $D$ clears both transports at that order one can use $D^{dN} B_{d,N}$, since one error step contains at most one transport in each term. Insert the missing gaps as empty steps when necessary.
%
\Needspace{13\baselineskip}
\begin{example}[A denominator at two orders]\label{w24:ex:cost}
Take a flag with three weights and retain $1,t$ with $t^2=0$. The four correction steps occur in the following order.
\begin{center}
\begin{tabular}{@{}cccl@{}}
\toprule
Gap $j$&Order $r$&$k=j+r$&What is required\\
\midrule
1&0&1&Agreement on the two residues\\
1&1&2&Clear a factor of $2$\\
2&0&2&Clear another factor of $2$\\
2&1&3&Clear a factor of $3$\\
\bottomrule
\end{tabular}
\end{center}
The displayed prescription allows a common denominator $12$. Even when the two factors of $2$ turn out to cancel in an example, the proof can use both. At rank six and the same order it allows $5!\,6!=86400$ between integral flags. These are sufficient bounds. They do not assert that the displayed denominators are necessary.
\end{example}

\begin{remark}[The role of all precisions]
Over characteristic $p$ the function $h\mapsto h_0^p$ is additive and transforms under $h\mapsto vh$ by $v_0^p$. Its derivative at the origin vanishes. Thus an argument that tries to determine the additive part by differentiation on just the characteristic-$p$ fiber fails already at weight $p$. In \sref{11} the cancellation takes place in the compatible torsion-free rings.
\end{remark}

\begin{proposition}[Exceptional powers in the first coordinate]
Let $K$ be a field of characteristic $p$. For a positive integer $k$, suppose $g\in K[T]$ is nonzero and satisfies the polynomial identities
\[
 g(S+T)=g(S)+g(T),\qquad g(LT)=L^k g(T).
\]
Then $g(T)=aT^{p^r}$ for some $a\in K^\times$ and $r\ge0$, with $k=p^r$. Conversely every such polynomial satisfies both identities.
\end{proposition}
\begin{proof}
Set $T=1$ in the scaling identity. This gives $g(L)=g(1)L^k$, with nonzero coefficient. Write $k=p^r m$ with $p\nmid m$. In characteristic $p$,
\[
 (1+T)^k=(1+T^{p^r})^m .
\]
If $m>1$, the right side has a nonzero term $mT^{p^r}$ of degree strictly between $0$ and $k$. This contradicts additivity, which requires $1+T^k$. If $m=1$, the Frobenius identity gives additivity directly.
\end{proof}

Thus in weights through $12$, the extra exponents above one for $p=2$ are $2,4,8$, while for $p=3$ they are $3,9$. This classifies the homogeneous additive polynomials in one coordinate. A function of the full Witt witness could depend on other coordinates. The argument using all precisions avoids a classification of those functions in characteristic $p$.

%
\subsection{A worked comparison in weight one}
Over a characteristic-zero field, restrict to a fixed spatial point of the $\partial$ chart. In the two first coordinates the stabilizer law is
\[
 (\lambda,u)(\mu,v)=(\lambda\mu,u+\lambda v).
\]
This is the law of affine changes of one variable. The calculation below isolates the part of \sref{11} visible in these coordinates. It also explains why increasing the weight changes the extension problem.

\begin{proposition}[The affine calculation]
Let $k$ be a positive integer and let $c(\lambda,u)$ be a Laurent polynomial in $\lambda$ and a polynomial in $u$ over a field of characteristic zero. Suppose
\[
 c(\lambda\mu,u+\lambda v)=c(\lambda,u)+\lambda^k c(\mu,v).
\]
Then $c=B(\lambda^k-1)+Au$ for constants $A,B$, and $A=0$ unless $k=1$.
\end{proposition}
\begin{proof}
The polynomial $g(u)=c(1,u)$ is additive. Differentiating $g(u+v)=g(u)+g(v)$ at $v=0$ gives $g'(u)=g'(0)$. Since $g(0)=0$ and the characteristic is zero, $g(u)=Au$. Write $b(\lambda)=c(\lambda,0)$. Computing $c$ on the two factorizations
\[
 (1,u)(\lambda,0)=(\lambda,u)=(\lambda,0)(1,u/\lambda)
\]
gives $Au+b(\lambda)=b(\lambda)+\lambda^{k-1}Au$. Thus a nonzero $A$ requires $k=1$. Interchanging the order of two scalings shows
\[
 (2^k-1)b(\lambda)=(\lambda^k-1)b(2).
\]
This gives the asserted $B$ and proves the classification. Conversely direct substitution verifies both terms in their allowed weights.
\end{proof}

A change of splitting removes the term involving $B$. The remaining coefficient $A$ measures translation. On the curve it varies with the point, and the mixed arrows make it the coefficient of a logarithmic one-form. The passage from this elementary calculation to the integral construction is exactly where the denominator matters. Dividing by $2^k-1$ in this illustration is convenient over a field. The infinitesimal calculation in \eqref{w24:e:8} provides the factor $k$ used in \eqref{w24:e:10} over all the completions.

\concord{The general calculation follows \scite{151}{10--13}. The two polynomial calculations are included for this edition.}

%
\subsection{An exact extension group on the zero fiber}\label{w24:sec:torsionclass}
The factor $k$ in \sref{11} can be attained. We compute the extension group where this first occurs. Throughout this calculation we work on $\mathcal H$, so $t=0$ and the weight-line transition is $v_0$. We consider underlying bundles with identified end terms, with no Frobenius specified.

Let $\mathcal E_k$ denote the additive group of equivalence classes of sequences
\[
              0\longrightarrow\mathcal O\longrightarrow E
                 \longrightarrow\mathcal L^k\longrightarrow0 .
\]
On each affine chart the quotient is free and a splitting exists. The transport in a splitting and the change on replacing a splitting are given by
\begin{equation}\label{w24:eq:splitc}
 A_c(\gamma)=
 \begin{pmatrix}1&c(\gamma)\\0&v_0(\gamma)^k\end{pmatrix},
 \qquad
 (\delta_k B)(\gamma)=v_0(\gamma)^k B_{\rm target}-B_{\rm source}.
\end{equation}
Multiplication in traversal order gives \eqref{w24:e:7}. Upper unipotent changes give precisely addition of $\delta_k B$. Conversely any such cocycle gives the transition on the split chart modules. Addition of cocycles gives addition of extensions, as one sees by taking the fiber product over the common quotient and adding the two kernel coordinates.

\begin{theorem}[The exact cost of one weight]\label{w24:thm:exactcost}
For every integer $k>1$ there is an isomorphism
\[
          \mathcal E_k\xrightarrow{\ \sim\ }\Z/k\Z,\qquad
          [c]\longmapsto B(\partial,2)\pmod k,
          \qquad k c=\delta_k B .
\]
Here $B$ is the unique integral solution of the last equation. There is a representative of the class of $1$ whose unique rational splitting correction has denominator exactly $k$.
\end{theorem}

\begin{proof}
By \sref{11} the indicated $B$ exists and is unique. The translation coefficient $A$ there is zero because $k>1$ and the spatial rings are integer-torsion-free. Changing $c$ by $\delta_k b$ changes $B$ by $kb$. This proves that evaluation modulo $k$ is well defined and additive.

We prove injectivity without assuming that a mixed witness has a prescribed integral first coordinate. Over $\partial$ reduce $B$ modulo $k$. On every mixed arrow with $v=1$ the equation says that its values at the two ends agree. Such an arrow exists faithfully flat locally by \sref{10}, also after reduction modulo $k$. Hence the three restrictions glue to an ordinary function on $\mathbb P^1_{\Z/k\Z}$. It is a constant by comparing the polynomial expansions in $x$ and $1/x$ in the Laurent ring. Its value is the evaluation at $(\partial,2)$.

If this value vanishes, the reduction of $B$ on every $\partial$ chart vanishes. For any other divisor at $t=0$ choose a faithfully flat local arrow to $\partial$. Then $B_{\rm source}=v_0^k B_{\rm target}$ modulo $k$, so $B$ vanishes modulo $k$ on that cover and hence on the chart itself. Thus $B=kb$ in the chart rings. Integer torsion-freeness of the arrow rings gives $c=\delta_k b$.

To construct a generator, write $p^a\Vert k$ and $m_p=k/p$ for each $p\mid k$. Put $b_p(d)=b_{p,1}(d)$ in this proof. Choose integers $\lambda_p$ with
\[
                 \sum_{p^a\Vert k}\lambda_p\,k/p^a=1
\]
by the gcd of these complementary divisors. Define one regular chart function at all spatial points by
\begin{equation}\label{w24:eq:generator}
             B(d)=\sum_{p^a\Vert k}\lambda_p\,
                         \frac{k}{p^a}\, b_p(d)^{-m_p}.
\end{equation}
It has value one at $\partial$. Since $t=0$, \eqref{w24:e:2} gives $b_p(dv)=b_p(d)w_{p,1}(v)$. The contribution of this prime to $\delta_k B/k$ is
\[
       \frac{\lambda_p b_p(d)^{-m_p}}{p^a}
       \left[\left(1-\frac{p v_{p,1}}{w_{p,1}(v)}\right)^{m_p}-1\right].
\]
The denominator $w_{p,1}(v)$ is a unit. If $y\in 1+p^b A$ for any commutative ring $A$ and $b\ge1$, then $y^p\in1+p^{b+1}A$ by the binomial formula. Applying this $a-1$ times, since $v_p(m_p)=a-1$, shows that the bracket has a polynomial factor $p^a$. Thus $c=\delta_k B/k$ is integral. The cocycle identity follows by rational calculation and torsion-freeness on strings. This gives the required generator. The only rational function producing $c$ as a coboundary is $B/k$ by the vanishing of invariant splitting changes in \sref{11}. Its value at the integral point is $1/k$, so a smaller positive denominator is impossible.
\end{proof}

\begin{example}[One class of order six]\label{w24:ex:sixclass}
Take $k=6$. The identity $3-2=1$ gives
\[
                  B(d)=3 b_2(d)^{-3}-2 b_3(d)^{-2}.
\]
On the stabilizer of $\partial$ the cocycle is $(v_0^6-1)/6$. Its integrality follows from the two relations
$v_0^2+2v_{2,1}=1$ and $v_0^3+3v_{3,1}=1$. The full formula \eqref{w24:eq:generator} is needed away from this frame. No multiplication of the class by $2$ or by $3$ alone makes it split. Multiplication by $6$ does. Figure~\KLink{cocycle} shows why changing the splitting cannot alter the residue.
\end{example}

\begin{figure}[htbp]\KAnchor{cocycle}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth]
\node (a) at (0,0) {$c$};
\node (b) at (4,0) {$kc=\delta_k B$};
\node (c) at (9,0) {$B(\partial,2)\bmod k$};
\node (d) at (0,-1.8) {$c+\delta_k b$};
\node (e) at (4,-1.8) {$\delta_k(B+kb)$};
\node (f) at (9,-1.8) {$B(\partial,2)\bmod k$};
\draw[->] (a)--node[above] {$\times k$} (b);
\draw[->] (b)--node[above] {evaluate $B$} (c);
\draw[->] (d)--node[below] {$\times k$} (e);
\draw[->] (e)--node[below] {evaluate $B+kb$} (f);
\draw[->] (a)--(d);\draw[->] (b)--(e);
\draw[double] (c)--(f);
\end{tikzpicture}
\caption{Changing the chart splitting moves $B$ by an integral multiple of $k$. Detection of the class uses one value after the descent to the ordinary projective line.}\label{w24:fig:cocycle}
\end{figure}

\begin{corollary}[A lower bound at a fixed deformation order]\label{w24:cor:toplayer}
At $t^L=0$, fix a weight gap $j\ge1$ with $k=j+L-1>1$. There is an integral two-line transport with diagonal $1,U^j$ for which an identity-graded rational comparison with the split transport requires denominator exactly $k$. Consequently a universal clearing integer for all such comparisons in gaps $1$ through $d$ must be divisible by
\[
                      \operatorname{lcm}(L,L+1,\ldots,L+d-1).
\]
\end{corollary}
\begin{proof}
Set $r=L-1$. Send the generator $c$ just constructed to the top layer by multiplication by $t_{\rm source}^r$, using Lemma~\ref{w24:thm:flat}. This is independent of the lifts of its coefficients. On a composite the second term is multiplied by $U^j$ from the first transport and by $v_0^r$ from the change of layer. Their effect on the coefficient is $v_0^{j+r}$, so the result satisfies the cocycle equation for diagonal $1,U^j$. The change by $t^r B/k$ produces this entry from the split one. It is the unique rational change with specified diagonal by the positive character argument in \sref{13}.

If an integer $n$ clears the entry of this change, its integral representative has zero reduction below the top layer by torsion-freeness of the lower quotient. Its top coefficient must then be $nB/k$. Evaluation at $(\partial,2)$ forces $k\mid n$. This proves the lower bound for each gap separately. A possible factor one imposes no condition.
\end{proof}

At $d=5,L=2$ the common lower bound is $60$ and the constructive upper bound of \eqref{w24:e:10} is $86400$. The example settles the exact cost of one layer. We now account for the cancellation between successive layers of a longer flag.

%
\subsection{Solving several correction equations at once}\label{w24:sec:simultaneous}
The factors attached to two different pairs $(j,r)$ in \eqref{w24:e:10} need not be paid separately. We compute the optimal integer through the first infinitesimal neighborhood. At every higher order we determine all its prime factors with multiplicity except possibly at primes smaller than the order.

Fix $d,L\ge1$. In this subsection $d$ denotes the largest allowed weight gap. Work at $t^L=0$. Let $C(d,L)$ be the least positive integer clearing all rational filtered comparisons of \sref{13} between integral flags in weights $0,\ldots,d$, with prescribed integral graded map intertwining the adjacent residues. We include arbitrary finite multiplicities. Clearing means that this multiple of the map is integral on the charts. By torsion-freeness it then satisfies the arrow equations integrally. The clearing integers form an ideal of $\Z$, nonzero by \eqref{w24:e:10}. We impose no Frobenius condition.

\begin{theorem}[Simultaneous denominators]\label{w24:thm:antidiagonal}
Put $n=d+L-1$. Then
\begin{equation}\label{w24:eq:diagonalbound}
 C(d,L)\mid n!,\qquad
 v_p(C(d,L))=v_p(n!)\quad\text{for every prime }p\ge L .
\end{equation}
In particular $C(d,1)=d!$ and $C(d,2)=(d+1)!$. A single pair of flags with one line in each weight realizes all the required valuations for $p\ge L$ at once.
\end{theorem}

\begin{proof}[Proof of the upper bound]
For a matrix on charts or arrows define $F^k$ by requiring a block of gap $j\ge0$ to lie in
$t^{\max(0,k-j)}$ times its coefficient module. On strings we may use the initial $t$, since subsequent ones differ by units. In these triangular matrices
\[
 F^k F^\ell\subset F^{k+\ell},\qquad F^{n+1}=0 .
\]
This follows by adding gaps and orders in a product. In $F^k/F^{k+1}$ the surviving pairs are exactly $j+r=k$, with $0\le r<L$. The gap-zero error always vanishes since the diagonal is prescribed exactly.

Suppose an integral provisional map $B$ has error in $F^k$. In the identity for the error on a composite, each strictly upper block of a transport sends this error into $F^{k+1}$. Thus only the diagonal transports contribute. For each surviving positive gap divide by the lower diagonal character and take the coefficient of $t^r$ as in \sref{13}. The first arrow acts by $v_0^j v_0^r=v_0^k$. We have obtained a list of independent additive cocycles of the \emph{same} weight $k$.

Start with the prescribed diagonal, whose error lies in $F^1$. At $k=1$ the residue condition kills the additive part. At $k>1$ that part vanishes by \eqref{w24:e:8}. In either case \sref{11} supplies integral corrections for all the errors of $kB$ in this quotient. Lift corrections whose coboundaries cancel these errors, keeping the diagonal unchanged. Lemma~\ref{w24:thm:flat} permits these lifts. The corrected map has error in $F^{k+1}$. It was enough to multiply the whole map by $k$ once. At the end its diagonal is $n!$ times the prescribed one. Rational uniqueness in \sref{13} identifies this map with the asserted multiple.
\end{proof}

In Figure~\KLink{antidiagonal} the two occurrences of each common weight require only one multiplication.
\begin{figure}[htbp]\KAnchor{antidiagonal}
\centering
\begin{tikzpicture}[x=1.02cm,y=1cm,>=stealth]
\foreach \j in {1,2,3,4,5}{
 \node at (1.45*\j,1) {$\j$};
 \pgfmathtruncatemacro{\v}{\j+1}
 \node at (1.45*\j,0) {$\v$};
 \node at (1.45*\j,1.78) {$j=\j$};}
\node[anchor=east] at (.62,1) {$r=0$};
\node[anchor=east] at (.62,0) {$r=1$};
\foreach \j in {1,2,3,4}{
 \draw[thick] (1.45*\j+.28,.19)--(1.45*\j+1.17,.81);}
\node[anchor=west] at (8.3,1) {$1\cdot2\cdot3\cdot4\cdot5$};
\node[anchor=west] at (8.3,0) {$2\cdot3\cdot4\cdot5\cdot6$};
\draw (8,1.43)--(8,-.4);
\end{tikzpicture}
\caption{The two rows give the old product $86400$. Joining the equal weights gives six simultaneous steps with product $720$. The example below needs every prime power of this smaller integer.}
\label{w24:fig:antidiagonal}
\end{figure}

\subsection{Divided powers of a change of frame}
We give the lower bound on a cover where it is possible to write the matrices explicitly. Write $r=L-1$ and work over $S=\Z[1/r!]$, with $0!=1$. We use the Witt components at all primes $p\ge L$ with their common first coordinate. Write $V_S$ for the group of such units $v$ satisfying $F_p v^{(p)}=1$ for each of these primes. Its coordinate ring and those of its finite powers are flat over $S$ by the monic-equation argument in \sref{10}.

\begin{lemma}\label{w24:lem:pdunit}
For the universal element of $V_S$ write $\lambda=v_0$. Each rational expression
\[
                    E_a(\lambda)=\frac{(\lambda-1)^a}{a!},
                    \qquad a\ge0,
\]
is an integral regular function over $S$.
\end{lemma}
\begin{proof}
Let $x=v-1$ in Witt addition. Then $F_p x^{(p)}=0$. In rational coordinates
$x_{p,i}=c_{p,i}x_0^{p^i}$ by \eqref{w24:eq:ghostrec}. Fix $p\ge L$ and localize at $p$. The valuation computed in Theorem~\ref{w24:thm:primorial} implies that
$x_0^{p^i}/p^{(p^i-1)/(p-1)}$ is a unit multiple of the integral $x_{p,i}$, including $i=0$. Multiply these expressions to the powers given by the base-$p$ digits of $a$. The sum of the denominator exponents is $\sum_{i\ge1}\lfloor a/p^i\rfloor=v_p(a!)$. This proves the assertion locally at every noninverted prime. For a rational element the set of denominators clearing it is an ideal of $S$. It meets the complement of each maximal ideal and is therefore $S$ itself. Torsion-freeness gives well-defined functions even on tests with torsion.
\end{proof}

Here is the connection of this group to the original flags. Denote the divisor by $\mathfrak d$ to distinguish it from the weight bound. In each retained component write
\[
 \mathfrak d^{(p)}=[t]+V_p(D_p),\qquad
                         w_{p,i-1}(D_p)=b_{p,i}(\mathfrak d).
\]
Indeed subtract $[t]$ in Witt addition and use the shift of coordinates. These $D_p$ are units. On an arrow $\mathfrak d'=\mathfrak d v$ we have
\[
                         D'_p=D_p F_p v^{(p)} .
\]
To verify this directly, multiplication by $[t]$ multiplies the $i$th coordinate of $v$ by $t^{p^i}$, which vanishes for $i>0$ since $p\ge L$. Hence $[t]v=[tv_0]$, and the remaining product follows from Verschiebung.

Choose locally a unit $w$ with shared first coordinate and $D_p F_p w^{(p)}=1$ in the retained components. The proof in \sref{10} gives this faithfully flat affine cover. On a lifted arrow set
\[
          y=t w_{{\rm s},0},\qquad
          z=w_{\rm s}^{-1}v w_{\rm t}\in V_S,\qquad
          \lambda=z_0,\qquad y'=\lambda y .
\]
Here the subscripts denote source and target choices. The intermediate choices cancel on composition. We obtain a map to the action groupoid of $V_S$ on $y^L=0$. The omitted primes are all invertible over $S$, and the retained factors of $g$ are one since $t^p=0$. Thus $g$ of \sref{8} is an integral unit here. Changing weight-one coordinates by $w_0/g(\mathfrak d)$ makes the transition $U$ equal to $\lambda$. This identifies the grades on the cover.

\subsection{An integral flag attaining the bound}\label{w24:sec:extremal}
Write $\Lambda(\lambda)=\operatorname{diag}(1,\lambda,\ldots,\lambda^d)$. Define an upper unipotent rational matrix $B(y)$ by
\[
 B_{ij}(y)=\frac1{(j-i)!}\quad(0\le i\le j<d),\qquad
 B_{id}(y)=\frac{r!y^r}{(d-i+r)!}\quad(i<d),\qquad B_{dd}=1 .
\]
The exponent occurs only in the last column. For the split transport $\Lambda$ consider
\begin{equation}\label{w24:eq:extremal}
                   T(\lambda,y)=B(\lambda y)\Lambda(\lambda)B(y)^{-1}.
\end{equation}
We will see that this matrix is integral even though $B$ has a large denominator.

\begin{proof}[Completion of the proof of Theorem~\ref{w24:thm:antidiagonal}]
For $i\le j<d$ the entry of $T$ is $\lambda^i E_{j-i}(\lambda)$ by the binomial formula. For $i<d$ set $m=d-i$. Then
\[
        T_{id}=\lambda^i y^r\sum_{a=0}^r
                     \binom ra a!\, E_{m+a}(\lambda).
\]
Indeed compare the last columns of $T B(y)$ and $B(\lambda y)\Lambda$. After removing the common factors symbolically the required equality is
\[
 \frac{r!\lambda^{m+r}}{(m+r)!}
 =\sum_{k=0}^{m-1}E_k(\lambda)\frac{r!}{(m-k+r)!}
       +\sum_{a=0}^r \binom ra a! E_{m+a}(\lambda).
\]
This is the expansion at $\lambda=1$ split just before order $m$. No division by $y$ on a truncated ring is required. Lemma~\ref{w24:lem:pdunit} proves integrality. The diagonal entries are units. The cocycle identity
\[
        T(\mu,\lambda y)T(\lambda,y)=T(\mu\lambda,y)
\]
follows from \eqref{w24:eq:extremal} over the rationals and then over $S$ by flatness on the universal pairs, also after adjoining $y$ modulo $y^L$.

Pull back to the cover just constructed. For two choices above the same object use the matrix of the lifted identity arrow. These are descent maps by the cocycle identity. By faithfully flat descent of finite locally free modules they give a flag over $S$ on the original groupoid. More explicitly the descended chart module is the equalizer of the two pullbacks with this identification. After tensoring back to the cover the repeated projection has a diagonal section, which identifies that equalizer with the displayed free module. The same construction applies to the subflags, and the graded identifications are the ones above. Spatial witness loops with unchanged choice and $v=1$ act trivially, so the adjacent residues vanish.

To obtain an integral example let $M$ be the part of $n!$ supported on primes $p\ge L$. The two opens in $\operatorname{Spec}\Z$ obtained by inverting $r!$ and by inverting $M$ cover it. On the second take the split flag. On the intersection $n!$ is invertible and $B$ is a comparison from the split flag to the first one. It descends there by \eqref{w24:eq:extremal}, including on changes of choice. Use it to glue. The resulting rational comparison from the split flag has identity diagonal and is unique by \sref{13}.

On the integral slice $\mathfrak d=[t]+\partial$ in the first open choose $w=1$ and the spatial point $2$. In the indicated integral frames $y=t$ and the top right entry of the unique comparison is
\[
                            \frac{r!}{n!}\,t^r .
\]
The monomial $t^r$ is a basis element of $S[t]/t^L$. Thus any clearing integer has valuation at least $v_p(n!)$ for every $p\ge L$. The upper bound gives equality.
\end{proof}

\begin{example}[The first interaction]\label{w24:ex:interaction}
Take $d=L=2$ and put $x=\lambda-1$. Then
\[
 B(y)=\begin{pmatrix}1&1&y/6\\0&1&y/2\\0&0&1\end{pmatrix},
 \qquad
 T(\lambda,y)=\begin{pmatrix}
 1&x&y(x^2/2+x^3/6)\\
 0&\lambda&\lambda y(x+x^2/2)\\
 0&0&\lambda^2
 \end{pmatrix}.
\]
For example the top right entry of $TB$ is
$y(1/6+x/2+x^2/2+x^3/6)=y\lambda^3/6$.
The middle product $xy/2$ is essential. The displayed halves and sixths in $T$ are integral functions on the group by Lemma~\ref{w24:lem:pdunit}. On the slice $y=t$, the sixth in $B$ has no such cancellation.
\end{example}

For $d=5,L=2$ the last column above its diagonal is
\[
                   y(1/720,1/120,1/24,1/6,1/2)^{\mathsf t}.
\]
Thus the new upper bound is attained. The assertion concerns the full class of flags in the theorem. It gives no lower bound for a particular alternating word with prescribed Frobenius. At $p<L$ the equality $[t]v=[tv_0]$ can fail, so this proof does not assert sharpness there.
\partnote{Descent and recognition}{The two residues enter the gluing theorem as integral matrices. We first prove descent with a specified filtration, then ask whether the filtration can be recovered from the local isomorphism classes.}
%
\chap{Integral descent for filtered bundles}{gluing}
The first band records a pair of integral matrices. The entries above it may depend on the prime. To keep them, we glue actual bases after correcting the comparison on the arithmetic overlap.

\subsection{The descent theorem}\label{w24:s:14}
Use the ringed groupoid $\mathcal Y$ of \sref{3} with finite filtrations in increasing integral weights, the lower weights forming subobjects. For now take the graded pieces to be $\mathcal L^i\otimes V_i$ with finite free integral multiplicities, allowing choices of their identifications. The morphisms preserve filtrations. The output at a prime is the restriction to its nilpotent tests followed by the root pullback of \sref{4}. We can retain local effective Frobenius maps on these outputs in the sense of \scite{139}{16}. They are local data, and maps in that case must respect them.

\begin{theorem}[Integral descent]\label{w24:thm:glue}\normalfont The category with these specified grades is equivalent to the following data.

\begin{itemize}
\item A finite common list of free multiplicities $V_i$ with local graded identifications, and filtered bundles on the $\mathcal X_p$ with those grades in the lines of \sref{9}.
\item The two adjacent residue matrices of \sref{12}, in those identifications, are the reductions into $\mathbb Z_p$ of two integral adjacent matrices.
\item Maps are local filtered maps whose graded matrices come from integer matrices on the $V_i$. No assumption on common higher entries is made.
\end{itemize}

The claim also holds when both sides carry the indicated local Frobenius maps. It does not assert the existence of those maps for arbitrary underlying bundles. 
\end{theorem}

We can read the location of the common data directly from Figure~\KLink{residue-bands}. Fixing the graded identifications makes a comparison of corresponding entries meaningful.
\KDiagram{residue-bands}{The positions of the two residues on five grades. The first band carries a single integral pair $(N,M)$ across primes. The dots indicate higher positions in the local systems. Those positions are still subject to their local equations.}

Section~\ref{w24:s:19} explains the extent to which the global graded lattices are intrinsic.

The necessity of the integral residues and of integral graded maps follows from \sref{7} and \sref{12}. Local filtered bundles in the data descend to the unrooted local charts by \sref{4}, using the underlying bundles and their filtrations. The rest of the proof constructs the integral bundle and its maps on the global charts.

\subsection{Rational model from the adjacent arrows}\label{w24:s:15}
Write $N,M$ for the two integral arrays and $\Omega=N\,dx/x+M\,d\log(1-x)$. Each nonzero block lowers weight by exactly one. We need a rational model on the whole diagram, including the nilpotent direction. On a same-label arrow with spatial source $a$, use target $a'=a(1+t h_0)$. On the mixed unit opens express the target in the source coordinate. Its difference from the source is a multiple of $t$ by the first-coordinate witness equation, with the multiplier defined by that equation even where $t=0$.

Take the formal Taylor solution $T$ from source to target of $dT=\Omega T$, with initial value identity. More explicitly for target $a(1+z)$ and $\Omega=F_i(a)da/a$ solve
\[
 \frac{dT}{dz}=\frac{F_i(a(1+z))}{1+z}\,T,\qquad T(0)=I .
\]
The three $F_i$ are regular at their respective zero, with only the other marked point at 1 allowed as finite pole. Coefficient recursion divides only by the positive displacement index. Substitution $z=t h_0$ works even at the marked zero. On mixed opens the coordinate is a unit and the same recursion applies. Each block $T_{i,i+j}$ vanishes to displacement order at least $j$ by induction on the recursion, since the differential lowers weight only by one. Ordinary Taylor uniqueness under change of coordinate and composition follows by differentiating in the final endpoint with the intermediate one fixed. In a log chart one can first perform this identity with invertible spatial coordinate, then use injectivity of localization of the symbolic coefficient ring in the spatial indeterminate to extend to its zero.

Use the rational transports
\begin{equation}
A_{i,i+j}=U^i\,\frac{T_{i,i+j}}{(t g(d))^j}.         \label{w24:e:11}
\end{equation}
Compute formally first and cancel the indicated $t^j$ before truncation. At order $t^N$ only finitely many Taylor coefficients through displacement order $N-1+j$ enter. To verify composition, before dividing one can work in the inverse limit of the universal rational string rings. Multiplication by $t$ is injective there by \sref{6}. The matrix is then $\operatorname{diag}((D')^i)\,T\,\operatorname{diag}(D^{-i})$ after inverting $t$, where $D=tg(d)$. Cancellation of intermediate diagonal factors proves the required identity, which therefore holds integrally in the formal parameter over the rationals. Reduce to the desired order afterwards. This avoids cancelling a nilpotent element on a test. The first adjacent coefficient on $\partial$ is just $F_i(a) h_0$ in the corresponding logarithmic frame. The residues are precisely $N,M$.

This is a rational model of the common chart diagram. Equality of its characteristic-zero displacement variable with the old parameter $q-1$ is neither assumed nor true.

\subsection{The arithmetic patching step}\label{w24:s:16}
For each chart or string ring $C=C_N$ let
\[
 R=C[1/\mathbb N],\quad B=\prod_p\widehat C_p,\quad
 U_{\rm ar}=B[1/\mathbb N].
\]
Here $\widehat C_p=\lim_m C/p^mC$ and the last localization has one common denominator. We use the arithmetic square argument of \scite{103}{2} in a version needing only integer torsion-freeness. There is an exact sequence
\begin{equation}
0\longrightarrow C\longrightarrow R\oplus B
                          \xrightarrow{r-b} U_{\rm ar}\longrightarrow0.
                                                                    \label{w24:e:12}
\end{equation}
Indeed $C/nC=B/nB$ by the Chinese remainder theorem and $\widehat C_p/p^k=C/p^k$ for integer-torsion-free $C$. For the latter, elements vanishing at precision $k$ can be divided compatibly by $p^k$ using the next $k$ digits and torsion-freeness. Given $b/n$, represent $b\bmod n$ by $c\in C$ and use $b/n=c/n+(b-c)/n$. For equal images of $c/n,b$, the equation $c=nb$ holds already in $B$ by torsion-freeness. Then $c\in nC$ and the pair comes from $C$. This also proves the kernel assertion when $C\to B$ has not separately been proved injective. The inclusion into $R$ suffices.

Choose adapted bases at each vertex. The rational model and local filtered systems become isomorphic over $U_{\rm ar}$ by \sref{13}. Indeed solve with identity graded map at each prime. The order-one obstruction at gap one vanishes by \eqref{w24:e:9} and the assumed residues. The bound in \eqref{w24:e:10} and the fixed rational denominators of \eqref{w24:e:11} bound all denominators by one integer at each fixed $N$. Thus the resulting upper unipotent $F$ from the completed to the rational frames is an actual matrix over $U_{\rm ar}$. Its inverse is there too by nilpotence. It intertwines over every arrow ring since an equality with a common denominator can be checked at the separate completions. This boundedness is essential.

On each vertex factor $F=G H^{-1}$ with $G$ upper unipotent over $R$, $H$ upper unipotent over $B$. Solve $G=F H$ in increasing upper bands. In the current band, the needed difference of entries of $G$ and $H$ is known by the earlier bands. Use surjectivity in \eqref{w24:e:12}. Write $A_R,A_B$ for the respective transports. Then
\[
         G_{\rm target}^{-1} A_R G_{\rm source}
                  = H_{\rm target}^{-1} A_B H_{\rm source}
                     \qquad\text{over } U_{\rm ar}.
\]
Apply \eqref{w24:e:12} over the arrow rings to glue the two sides. The diagonal is unchanged. Invertibility and composition hold by \eqref{w24:e:12} on the appropriate strings. This gives an integral filtered system at the prescribed order with the desired identifications. The factorization is only a change of chart bases.
%
\begin{example}[Factoring the first two gaps]
Take $C=\Z$ in \eqref{w24:e:12} and write $\delta_\ell$ for the element of $\prod_p\Z_p$ which is $1$ at $\ell$ and zero elsewhere. Consider the upper unipotent $3$ by $3$ matrix $F$ with
\[
 F_{01}=\delta_2/2,\qquad F_{12}=\delta_3/3,\qquad F_{02}=0.
\]
For $G=FH$ set $G_{01}=1/2$, $G_{12}=1/3$ and
\[
 H_{01}=(1-\delta_2)/2,\qquad H_{12}=(1-\delta_3)/3.
\]
Both entries of $H$ are integral in every component. In gap two the equation becomes
\[
 G_{02}-H_{02}=F_{01}H_{12}=\delta_2/6.
\]
One solution is $G_{02}=1/2$, $H_{02}=1/2-\delta_2/6$. At $2$ the last entry is $1/3$, and elsewhere it is $1/2$. Thus it too is integral. Even a zero entry of $F$ may require a nonzero correction because two smaller gaps compose.
\end{example}

\subsection{Maps, uniqueness and every infinitesimal order}\label{w24:s:17}
A filtered local morphism with common graded maps intertwines the adjacent residues, by applying it to $[e]$ on the two-grade subquotients. The rational models then have a morphism given by the same block diagonal, since the Taylor recursion respects intertwiners. The rational and completed maps agree after conjugation into the same frames over $U_{\rm ar}$ by uniqueness in \sref{13}. Equation \eqref{w24:e:12} glues their entries. This proves full faithfulness for the objects just constructed.

For an arbitrary global object of the stated graded type, its rationalization is isomorphic to \eqref{w24:e:11} in the identified grades. The same induction of \sref{13} works over $\mathbb Q$ directly, using the zero-fiber calculation over $\mathbb Q$. For example at $t=0$ one can equivalently work with ordinary $v_0$ and $h_0$ as all other ghosts of the inertia are fixed. The isomorphism with identity on grades is unique. Now the comparison of this arbitrary object with the glued one, or of a map between arbitrary objects, follows by exactly the same patching using \eqref{w24:e:12}. In particular a global map killed at all local tests has zero grades, has zero rationalization by positive-gap uniqueness and is zero by torsion-freeness. On a finite-order diagram the same conclusions hold when using all $p$ precisions at that order.

Restrict the construction at order $N+1$ to order $N$. The identity of the local data lifts to a unique graded-identity isomorphism with the construction at $N$. Their compositions agree by uniqueness, including on overlaps. This gives the full compatible system on $\mathcal Y$, with no uniform bound in $N$ required. Local Frobenius structures are transported along the recovered local isomorphisms. This proves \sref{14}. The construction respects direct sums, tensor products with the induced weight filtrations, and the maps of the corresponding flags. Indeed their local data agree by construction, the adjacent derivative of a tensor is the sum on the two factors, and all coherence diagrams follow by full faithfulness.

\subsection{Recovering the grade lattice at the zero fiber}\label{w24:s:18}
The following refinement explains how to avoid specifying the graded bases globally in advance. Suppose $P$ is a bundle on $\mathcal Y$ whose local pullbacks are isomorphic, as underlying bundles, to copies of $\mathcal L^i$ for one fixed integer $i$. Untwist by $\mathcal L^i$ and call the result $J$. Its local restrictions are trivial on the unrooted site as well by \sref{4}. We first show that on $\mathcal H$ it descends to a bundle on $\mathbb P^1_\mathbb Z$.

On the $\partial$ charts all stabilizers act trivially at every nilpotent prime test. To prove the same over the integers, work on one of these charts. The stabilizer ring is integer-torsion-free by the flatness proof of \sref{10}, now applied simultaneously to $Fv=1,Fh=0$. Over the rationals it is a Laurent polynomial ring in $v_0$ and a polynomial ring in $h_0$ over the spatial chart. We claim the restrictions at finite primes detect its regular functions. For any positive $m$ use the torsion-free test over the spatial chart with two independent variables $X,Y$ truncated by $(X,Y)^m=0$. There exist integral elements of $K$ with first coordinates $D X,D Y$ for some positive integer $D$. In fact specifying all higher ghosts to be zero recursively gives the $p^j$ coordinate as a rational multiple of the $p^j$th power of the first coordinate. Only $p^j<m$ matter and one $D$ clears all those denominators. Their Frobenius is zero by ghosts over this torsion-free ring. Take $v$ to be 1 plus the first such element, $h$ the second. This tests all Taylor orders at $(1,0)$ over $\mathbb Q$. The integral test rings inject into the product of their finite reductions since the spatial rings are localizations in the coordinate and $1-a$ with their ordinary partial fraction bases. Vanishing on nilpotent prime tests thus kills the Taylor series. A Laurent polynomial is detected by this series, after clearing a power of $v_0$. This proves the claim. Apply it to the stabilizer action minus identity using a finite free summand presentation of the bundle. It is zero.

On the mixed opens the comparison now depends only on the classical pair of endpoints, since different arrows differ by stabilizers. Existence faithfully flat locally is \sref{10}. Descent of the matrix entries gives comparisons on the ordinary overlaps and hence a bundle $J_0$ on $\mathbb P^1_\mathbb Z$. At every prime its reduction is trivial by the given local trivialization. The local trivializations descend too, since they respect all comparison arrows.

\subsection{The lattice of a global graded piece}\label{w24:s:19}
For clarity, here is the elementary bundle fact needed for $J_0$. On the two usual affine lines take the sections $P,Q$ and on their intersection $M$. The cokernel of $P\oplus Q\to M$ is finitely generated over $\mathbb Z$. Indeed choose generators of $P$ over $\mathbb Z[x]$. They generate $M$ over the Laurent ring, and sufficiently negative powers of each generator belong to $Q$ by localization. Only finitely many negative powers remain. Modulo every prime this cokernel vanishes since the bundle is trivial there. Thus it vanishes over $\mathbb Z$. The kernel is also finitely generated. Embed $P$ into a finite free module. Generators of $Q$ map on the overlap to Laurent vectors of bounded upper degree, so every polynomial vector representing a global section has that bound. The kernel is a finite free abelian group $V$. Since $M$ is integer-torsion-free, reduction gives all sections modulo any prime.

Evaluation $V\otimes\mathcal O\to J_0$ is now an isomorphism modulo every prime, hence everywhere. Here is one verification of the last inference on the two charts. The ideal of full-size minors for surjectivity, computed by adding a projective complement and adjoining the identity on it, is the unit ideal modulo every prime. A proper ideal of $\mathbb Z[x]$ with this property cannot contain a nonzero integer, by passing to a maximal ideal containing it. If it contains no such integer it stays proper over $\mathbb Q[x]$ and has a common zero in a number field. After inverting one integer the zero is integral over the localized integers. The subring it generates there is finite and torsion-free, hence free and nonzero over that localization. Reducing this ring modulo a prime outside the denominator gives a nonzero ring where the minors all vanish, again impossible. This proves surjectivity. The ranks agree by reduction and constancy on the connected charts, proving the isomorphism.

Consequently $J|_{\mathcal H}$ is the constant bundle on its lattice at the point $d=\partial,a=2$. This identification extends uniquely to all orders. Here the leading gap is zero but the comparison is already prescribed at $t=0$. At every order $r>0$ the exponent in \sref{13} is $r$. Use the unique rational extension over $\mathbb Q$, and the local trivializations normalized to agree at $\mathcal H$. Such normalization uses only constant invertible matrices over $\mathbb Z_p$, since on the zero fiber functions descend to the projective line. They agree on the arithmetic overlap by positive-order uniqueness. Apply \eqref{w24:e:12} entrywise in summand presentations on each chart, including the inverse. This yields the promised extension. In particular
\[
 P\simeq\mathcal L^i\otimes
        (P\otimes\mathcal L^{-i})|_{(\partial,\,a=2)} .
\]
This removes an initial choice of graded identifications on a global filtered object when its local graded types are known. It does not give an integral lattice to arbitrary isolated local objects without a common source. For the converse construction in \sref{14} one can specify the multiplicities and comparisons, or recover them from primitive arrows and a normalized bottom as in the application below.

\concord{Adapted from \scite{151}{14--19}.}

%
\subsection{Computing the transport before division}\label{w24:sec:taylorarray}
We make \eqref{w24:e:11} effective at every finite order. In this calculation $i$ labels a chart and $j$ denotes a weight gap. To identify the logarithmic coefficients $F_i$, we substitute the three inverse coordinates into $\Omega$.
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
Mark & $x$ as a function of $a$ & $F_i(a)$ & $F_i(0)$\\
\midrule
$0$ & $a$ & $N+\dfrac{a}{a-1}M$ & $N$\\[4pt]
$1$ & $1-a$ & $M+\dfrac{a}{a-1}N$ & $M$\\[4pt]
$\infty$ & $1/a$ & $-N+\dfrac{1}{a-1}M$ & $-N-M$\\
\bottomrule
\end{tabular}
\end{center}
For instance $1-x=(a-1)/a$ on the last row, so its log derivative in the frame $da/a$ is $a/(a-1)-1=1/(a-1)$. The three residues sum to zero.

Let $R_i=F_i(0)$ and $Q_0=M,Q_1=N,Q_\infty=M$. Put $\rho=a/(a-1)$. Then the coefficient of the equation in the displacement variable is
\begin{equation}\label{w24:eq:Brec}
 B(z)=\frac{R_i}{1+z}+\frac{\rho Q_i}{1+\rho z},\qquad
 B_n=[z^n]B(z)=(-1)^n(R_i+\rho^{n+1}Q_i).
\end{equation}
It is enough to keep one matrix per displacement degree. With $T(z)=\sum T_n z^n$ put $T_0=I$. Comparison in $T'=BT$ gives
\begin{equation}\label{w24:eq:Trec}
 (n+1)T_{n+1}=\sum_{k=0}^{n} B_k T_{n-k}.
\end{equation}
Thus for $F=B_0$ the first three coefficients are
\[
 T_1=F,\qquad 2T_2=F^2+B_1,\qquad
 6T_3=F^3+F B_1+2 B_1F+2B_2 .
\]
The different factors of $F B_1$ and $B_1 F$ are forced by the order of transport. In Figure~\KLink{taylorslice} we read across row $j$ to obtain the three blocks for that gap.

\begin{figure}[htbp]\KAnchor{taylorslice}
\centering
\begin{tikzpicture}[x=1.55cm,y=.76cm,>=stealth,font=\small]
\node[anchor=east] at (-.5,0) {gap $j$};
\foreach \j in {1,2,3,4,5}{
 \node at (0,-\j) {$\j$};
 \foreach \r in {0,1,2}{
 \pgfmathtruncatemacro{\n}{\j+\r}
 \ifcase\r\def\tint{Kmist}\or\def\tint{Kblue!10}\or\def\tint{Ksand}\fi
 \node[draw,fill=\tint,minimum width=11mm,minimum height=5.5mm] (q\j\r) at (\n,-\j) {$T_{\n}$};
 }}
\foreach \n in {1,...,7}{\node at (\n,0) {$\n$};}
\node at (4,.7) {displacement degree};
\foreach \j/\k in {1/2,2/3,3/4,4/5}{
 \foreach \r in {0,1,2}{\draw[->,thin] (q\j\r)--(q\k\r);}
}
\end{tikzpicture}
\caption{The blocks needed for a six-grade word modulo $t^3$. The three diagonals correspond to residual orders $0,1,2$ after division by $t^j$. Each box denotes only the gap-$j$ block of the indicated coefficient.}\label{w24:fig:taylorslice}
\end{figure}

\begin{proposition}[A denominator for the rational model]\label{w24:prop:taylorcost}
For integral adjacent matrices, largest weight gap $d\ge1$ and $t^L=0$, the single integer
\[
                          (L-1+d)!
\]
clears every entry of \eqref{w24:e:11} on the indicated charts and mixed unit opens. It also clears the inverse transport. The bound concerns the rational model before any further comparison with the local lattices.
\end{proposition}
\begin{proof}
Equation \eqref{w24:eq:Trec} shows inductively that $n!T_n$ is integral in the localized spatial ring. Indeed multiply the right side by $n!$ and use $(n-k)!\mid n!$. Since each $B_k$ lowers weight by one, a gap-$j$ term requires degree $n\ge j$. On a mixed open the displacement is $t$ times an integral expression. For example in the ordinary $x$ coordinate its difference is $-t H_0/(S_i S_j)$ with the homogeneous scale factors of \sref{4}, and the starting spatial coordinate is a unit. The other coordinates change the multiplier by integral units. Here $S_i,S_j$ denote the scale factors of \sref{4} taken in first coordinates.

For $g(d_{\rm src})^{-j}$ expand each factor of \sref{8} by the negative binomial formula. A monomial using exponents $a_{p,k}$ has explicit $t$-degree $b=\sum_{p,k}p^k a_{p,k}$. Its denominator divides $\prod_{p,k}p^{a_{p,k}}$, apart from the already inverted unit coefficients of the chart. For each prime $p$ the loss is at most $\lfloor b/p\rfloor$, so $b!$ clears that monomial. This argument uses the explicit powers only. Any additional dependence on $t$ in the unit coefficients is integral.

Now a product of such a term with the Taylor coefficient of degree $n$ in gap $j$ has an explicit factor $t^{n+b-j}$. For a surviving product we have $n+b\le L-1+j$. Its denominator divides $n!b!$, which divides $(n+b)!$ and hence $(L-1+d)!$. The factors $U^i$ are integral units. For the inverse use the reverse arrow, with the same order because the two parameters differ by a unit. This proves the assertion.
\end{proof}

\begin{example}[The block from weight two to weight zero]\label{w24:ex:atthird}
Take the word $XY$, start on the first chart at $a=1/3$ and take displacement $z=th$ with $h$ scalar. Then $\rho=-1/2$, $N=e_{01}$ and $M=e_{12}$. The three relevant Taylor coefficients are
\[
 T_{01}(z)=z-\frac{z^2}{2}+O(z^3),\qquad
 T_{12}(z)=-\frac z2-\frac{z^2}{8}+O(z^3),
 \qquad T_{02}(z)=-\frac{z^2}{4}+\frac{z^3}{8}+O(z^4).
\]
For the last entry \eqref{w24:eq:Trec} gives $\rho/2$ and $-(\rho^2+2\rho)/6$. Work over the rationals, with $v=1$ and the same divisor, so $U=1$. Since $g=1+O(t^2)$, the normalized matrix through first order is
\[
 A\equiv
 \begin{pmatrix}
 1& h-th^2/2&-h^2/4+th^3/8\\
 0&1&-h/2-th^2/8\\
 0&0&1
 \end{pmatrix}\pmod{t^2}.
\]
Specialization to $a=1/3$ has already evaluated a spatial unit at a rational number. In particular the denominator $8$ is compatible with the universal bound $3!$ in the localized spatial ring. Setting $t^2=0$ in the original Taylor matrix before dividing would instead erase the entire last entry.
\end{example}
%
\chap{The alternating family at every prime}{candidate}
Here we apply the descent theorem to \localhyp. The essential issue is the choice of fiber. A return around a root of unity is a stabilizer on the divisor, and its action can be read in the integral lattice.

\subsection{The return at a primitive root}\label{w24:s:20}
\begin{proposition}[Adjacent residues]\label{w24:prop:adjacent}Under \localhyp, the two kinds of adjacent step have respective residue pairs $(1,0)$ and $(0,1)$ at every prime.
\end{proposition}

\begin{proof}
The condition in \sref{14} concerns the fiber $P(q)=0$. The classical extraction at $q=1$ is a different operation. Here is a test directly at the former fiber, using \scite{149}{18} as input.

In the first straight chart write $x$ for the local root variable, $a=x^p$ for the equation in $\mathcal Y|_p$ and $f(x)=x/(x-1)$. Assume the two adjacent step types of \scite{149}{18}. In the indicated graded bases their entries are $q-1$ and $(q-1)f(x)$, allowing an upper unipotent change of splitting. The regularization there takes the already regular first band and proceeds with higher gaps. Work on the first chart, using expansion at $x=0$ if desired. Use $q=\zeta$ a primitive $p$th root over $\mathbb Z_p[\zeta]$, via all $p$-power reductions. This substitution is valid since $\zeta-1$ is topologically nilpotent. By \sref{9} the $p$-divisor is $V_p(1)$ and the line frame factor is 1.

Compose \emph{$p$ steps}. The root variable returns to itself. The divisor multiplier is 1, the unrooted section ratio is 1, and the witness in the unrooted chart has first coordinate
\begin{equation}
H_0=\left.\frac{(q^p)^p-1}{[p]_q}\right|_{q=\zeta}
     =p(\zeta-1).                                                  \label{w24:e:13}
\end{equation}
This is a polynomial evaluated after cancellation. There is no division in the fiber. Indeed the one-step ratio on the root is $q$ and its physical power is $q^p$. The first witness coordinate on the regular chart is $(q^p-1)/[p]_q=q-1$. The composition rule multiplies that coordinate by the geometric sum $[p]_{q^p}$. The arrow in the fiber is therefore a possibly nonzero \emph{stabilizer}, even though both point coordinates return. This is exactly the witness retained in \scite{139}{5}.

On an adjacent block all off-diagonal entries add. The two sums are
\[
 p(\zeta-1),\qquad
 (\zeta-1)\sum_{j=0}^{p-1}f(\zeta^j x)
                        =p(\zeta-1)f(x^p).
\]
The last equality follows from the expansion $-\sum_{m>0}x^m$ and exact summation over roots, or by multiplying rational functions. Endpoint changes telescope on this returned block. The only remaining factor from its graded frames is 1 by \sref{9}. By \sref{11} the action must be $A(x^p)H_0$ on this stabilizer. Cancelling $p(\zeta-1)$ over the torsion-free cyclotomic chart and using the injectivity of $a\mapsto x^p$ gives $A(a)=1$ and $f(a)$ respectively. One can check this injection by the formal series at zero. At every precision the chart function expands there injectively by clearing powers of $1-a$ for each polynomial representative.

Thus the two integral pairs of residue entries are $(1,0)$ and $(0,1)$. At $p=2$ the two returned coefficients are $-4$ and $-4f(x^2)$. Reducing just modulo 2, or even modulo 4, could not have proved the result. Interchange of the two finite marks exchanges the two differential forms and treats the other orientation.
\end{proof}

\subsection{Application to the alternating word}\label{w24:s:21}
\begin{corollary}[Global alternating bundle]\label{w24:thm:word}Under \localhyp, the normalized local flags of each fixed finite alternating word admit a common filtered bundle with their given local identifications. It is unique up to unique isomorphism respecting those identifications.
\end{corollary}

\begin{proof}

Apply \sref{14} using the actual local systems constructed in \scite{149}{18} and the adjacent calculation just given. For every finite alternating word with either starting letter and unit bottom this produces a filtered vector bundle on $\mathcal Y$. Its pullbacks by $\pi_p$ carry the specified local effective Frobenius maps, on the entire earlier charts and their overlaps. This is a construction at every nilpotent order by \eqref{w24:e:11}--\eqref{w24:e:12}. The local isomorphisms are part of the construction. A map or an identification fixing those isomorphisms is unique by \sref{17}. Initial inclusions and their compositions glue, since \scite{149}{18} gives compatible local maps. Direct sums and tensor products give further examples with the corresponding graded ranks.
\end{proof}

For $XYXYX$ use grades $0,\ldots,5$ with the ordered adjacent arrays
\[
              N=e_{01}+e_{23}+e_{45},\qquad M=e_{12}+e_{34}.
\]
The rational model has connection $N\,d\log x+M\,d\log(1-x)$ on dehomogenizing \eqref{w24:e:11}. No arithmetic higher residue has been declared rational. All higher local lattices are patched by \eqref{w24:e:12}, using the local arithmetic input including its dyadic selection. This statement depends on the earlier construction and identification of that input. It is not a new independent review of \scite{149}{1--31}.

There is also a local recognition application. If one is given the effective arithmetic objects satisfying \scite{149}{30} at every prime, that result recovers the specified interior flags there after removing the bottom twist. Once normalized as there, their adjacent data are those of \sref{20} by the earlier local isomorphisms. They therefore admit the same globalization. This application requires the local hypothesis in \scite{149}{30}. We have not shown that any external eight-dimensional object satisfies it.
Figure~\KLink{gluing} separates the input of the two local models from the comparison on their intersection.
%
\begin{figure}[ht]\KAnchor{gluing}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
 obj/.style={draw=Accent!60,fill=Soft,inner sep=6pt,align=center,font=\small,text width=5.35cm},
 patha/.style={->,>=stealth,draw=Accent,thick}]
\node[obj] (g) at (0,0) {Common filtered bundle on $\mathcal Y$\\with integral graded lattices};
\node[obj] (r) at (7.6,0) {Rational Taylor model\\with residues $N,M$};
\node[obj] (l) at (0,-2.4) {Integral local flags\\after descent from the roots};
\node[obj] (c) at (7.6,-2.4) {Comparison at fixed order\\over $U_{\rm ar}$};
\draw[patha] (g)--node[above,font=\footnotesize] {$\otimes\,\Q$} (r);
\draw[patha] (g)--node[right,font=\footnotesize] {complete} (l);
\draw[patha] (l)--node[above,font=\footnotesize] {invert} (c);
\draw[patha] (r)--node[right,font=\footnotesize] {extend scalars} (c);
\end{tikzpicture}
\caption{Read clockwise to restrict a proposed bundle. To construct it, start with the two models, compare at lower right with a common denominator, and factor the comparison as in \sref{16}.}\label{w24:fig:gluing}
\end{figure}

\subsection{Maps without a prescribed common matrix}\label{w24:s:22}
In the category of these constructed objects, take ordinary filtered maps over $\mathcal Y$ preserving the indicated local structures. On a single pair of words the maps necessarily act by integral matrices on their graded lattices by \sref{7} or \sref{19}. By the local calculation of \scite{149}{31}, for unit-bottom normalized words the only possibilities are a scalar times the initial inclusion if the source is a prefix of the target and zero otherwise. Conversely the initial inclusions exist globally by \sref{21}. Thus the nonzero Hom has coefficient group $\mathbb Z$. For sums the answer is the entrywise matrix of these groups. This time the definition of a global map makes no reference to a common matrix or a nonzero period.

The global bundle also gives a direct action on the original root experiment. Restrict a morphism of the tensor unit along the point of \sref{5} and tensor it with the tautological homogeneous line. Its action on the section of the root of 2 is multiplication by the same integer as its action on every local pullback. The graded module argument uses the full equivariant root algebra. In particular $Y$ has not been replaced by its closed-point value. The natural pointed action on normalized ratios in the unit calculation \scite{U}{1--5} is then the corresponding power. By \scite{150}{4} this gives the required equivariant action on the Kummer towers of 2 and the same integer on all phases.

If one forgets the common bundle but keeps every separate local flag, the sign change just at 3 again gives an automorphism. This is a counterexample to deriving the global map condition from the completed arithmetic systems on their own. Here the uncompleted geometry has been constructed independently of the particular flag, and the object descent proved on the specified sector. A theorem of uniqueness of that geometry among other foundations is a different problem.

\concord{Adapted from \scite{151}{20--22}.}
%
\chap{Recovering the filtration}{unfiltered}
The preceding construction keeps the graded pieces in view. We now forget them on one side of the comparison. The problem changes because a map can have entries below the diagonal.

\subsection{The uniqueness theorem}\label{w24:s:23}
Fix the global bundle $W$ of \sref{21} for one word, with ranks one in weights $0,\ldots,d$, bottom normalized. Suppose a second bundle $E$ on $\mathcal Y$ carries local effective Frobenius maps on the root pullbacks. Suppose these pullbacks are isomorphic to the local arithmetic realizations of $W$, \emph{as effective objects}, at every prime. Do not give $E$ any global filtration, bases or matching of the local choices.

\begin{theorem}[Uniqueness up to simultaneous sign]\label{w24:thm:sign} There is a global isomorphism $W\simeq E$ respecting all local Frobenius maps. Its only ambiguity is the simultaneous sign. In particular the induced global filtration is unique. If only the underlying local bundle isomorphisms are assumed, the same conclusion holds for underlying bundles. 
\end{theorem}
The argument uses the full word of consecutive primitive edges on the rank in question. It does not imply rigidity of arbitrary direct sums or arbitrary words with zero edges.

The issue is that uniqueness on filtered maps does not control a map with components in the reverse direction. The exponent $j+r$ in \sref{13} can then be zero. We give a separate descent proof.

\subsection{Algebraicity of a completed comparison on the zero fiber}\label{w24:s:24}
Use the $\partial$ frames of \sref{10}. Over a field of characteristic zero the higher ghosts are free coordinates. On these frames there is a canonical ordinary curve inside the presentation at $t=0$, in the following sense. On each of the three charts use $\partial$. For an ordinary overlap choose $v=1$ and the mixed witness with first coordinate zero. The other ghosts of the witness are forced since the higher ghosts of $\partial$ are nonzero integers. This is a compatible system by \eqref{w24:e:3}. These comparisons define the restriction of any rational bundle to the ordinary $\mathbb P^1$.

\begin{lemma}[Algebraicity on the zero fiber]\label{w24:thm:alg}Consider a vector bundle or affine bundle on the zero fiber with rational algebraic transition laws on the chart groupoid. In the affine case require invertible affine-linear changes and local sections on the affine charts. A solution of its section equations on the $p$-completed charts and arrows with $p$ inverted, with bounded denominators on each of the finite list of charts, restricts on the $\partial$ frames to an ordinary algebraic solution over $\mathbb Q_p$. The algebraic solution extended back to the full zero-fiber groupoid has the same restrictions there, including on all the completed charts. 
\end{lemma}
Here rational algebraic coefficients used in a completed equation are images of polynomials or functions on the localized chart, with constant denominators cleared first. One does not base change an arbitrary completed function by an unbounded rational substitution.

\begin{proof}
\emph{Recovery of the equations.} On the $\partial$ frames the unknowns at the endpoints depend only on the classical spatial variables. On the mixed open these are related by the exact classical change. The transition equation over the rationals, after restricting the endpoints, is polynomial in $H_0$ and Laurent polynomial in $v_0$, since all other ghosts are prescribed there. The coefficients may at first be restricted $p$-adic functions of the spatial variable. Use summand matrices in free modules for this calculation. We claim equality of these polynomials follows from the completed tests. To see this, first take a universal mixed witness with $v=1$ over the spatial base. Its existence algebra is faithfully flat by \sref{10}, and the base injects into its completed algebra after inversion of $p$ by faithful flatness at every precision.

Independently vary $v$ by $1+Z$ and the witness by addition of $Z'$ with all Frobenius components of $Z,Z'$ zero. As in \sref{18} their first coordinates can be $D X,D Y$ over a truncated two-variable ring of any order with $D\ne0$ an integer depending on the order. A mixed witness satisfies a relation with the source divisor alone, so these changes are allowed simultaneously. On same-label stabilizers take the initial witness zero. Clear negative powers of $v_0$ before testing. After inverting $p$ these substitutions check every Taylor coefficient of the polynomial around $(1,H_0)$ over the witness algebra. Translation of polynomial indeterminates is invertible even over a ring with zero divisors. Thus all coefficients vanish, by the base injection. In particular one may now set $v_0=1,H_0=0$ in the \emph{polynomial identity}. One need not find an integral mixed arrow with that particular first coordinate.

\emph{Algebraicity on the curve.} Homogenize an affine-linear transition by adding a final coordinate 1. The preceding comparison gives a compatible section of a rational algebraic vector bundle on the ordinary curve, at first in the restricted rings after inverting $p$. Choose algebraic frames over the two affine lines with coordinates $x$ and $z=1/x$. Such frames exist since polynomial rings in one variable over a field are principal ideal domains. The restrictions of the frame changes on the three smaller opens use only the corresponding coordinate localizations over $\mathbb Q_p$, hence preserve the restricted rings. On the $x$-line the two pieces omitting 1 and 0 glue to a restricted power series in $x$. Indeed after clearing a fixed denominator the expansions on their intersection have the independent basis of polynomial terms and the negative powers of $x$ and of $1-x$, with coefficients tending to zero. This is the ordinary partial fraction decomposition modulo each $p^m$, followed by the limit. The same argument applies on the $z$-line, using the infinity chart and the chart omitting zero in $x$ coordinates. In the two large frames the transition on the intersection is a finite Laurent matrix. A restricted series in $x$ which is this matrix times a restricted series in $1/x$ has bounded upper degree, by uniqueness of Laurent coefficients. Equality on the smaller overlap suffices since the Laurent expansion injects into the additional localization by $1-x$ by the same partial fraction argument. Thus the section is polynomial on each of the two affine lines. This proves the algebraicity claim, including the last coordinate condition.

The stabilizer and mixed equations recovered above now hold algebraically since the spatial rings inject into their restricted completions with $p$ inverted. Over the rationals extend from $\partial$ to general $d$ by the arrows with first unit 1 changing the higher divisor ghosts, zero same-label witness and unchanged spatial point. These exist on the rational chart itself. The resulting rational solution agrees with the starting one on completed objects. Indeed the two agree on $\partial$ and the covers to that frame in \sref{10} detect equality by injection modulo every $p^m$, after clearing the finitely many denominators. This proves the lemma. 
\end{proof}

\subsection{Endomorphisms of a single word}\label{w24:s:25}
\begin{lemma}[Scalar endomorphisms]On the rational model \eqref{w24:e:11}, at each $t^N=0$, all \emph{unfiltered} endomorphisms are scalars. This holds over any characteristic-zero field. 
\end{lemma}

\begin{proof}
Choose the divisor slice $d_0=t$, $d_{p,1}=1$ and $d_{p,i}=0$ for $i>1$. Every divisor is carried to the slice by a rational arrow with $v_0=1$ and unchanged spatial coordinate, since each higher ghost is invertible. On the slice change the $i$th coordinate by $g(d)^{-i}$. Now \eqref{w24:e:11} uses $t$ itself as parameter. Overlaps with identical physical spatial point, first witness zero and first multiplier 1 have identity transport. Hence the endomorphism entries glue to regular functions on $\mathbb P^1$ over the truncated parameter ring. They are constant in the spatial variable, by comparing Laurent coefficients.

Scaling $t\mapsto \lambda t$ with unchanged point and first witness zero acts by $\operatorname{diag}(\lambda^i)$. Thus entry $ij$ has the form $c_{ij}t^{i-j}$ for $0\le i-j<N$, and is zero otherwise. Next take the same-frame displacement $a\mapsto a(1+t e)$, $e^2=0$, with first witness $e$. This arrow exists over the rationals even when $t=0$. Its transport in the new coordinates is $I+e(N_x+f(a)M_x)$, where $N_x,M_x$ denote the two adjacent matrices to avoid confusion with the truncation order. The formula follows by cancellation before truncation in \eqref{w24:e:11}. Commuting with it forces each constant subdiagonal separately to commute with both matrices, by independence of $1$ and $f(a)$. Their sum is the single upper shift $J$. A map commuting with $J$ preserves all $\ker J^b$, hence is upper triangular. All strictly lower subdiagonals vanish and the remaining diagonal is constant. This proves the claim, also at order one.
\end{proof}

\subsection{Descending isomorphisms one layer at a time}\label{w24:s:26}
Choose a prime $p$ and a local isomorphism. As an underlying map it descends along the root projection to the unrooted completion by full faithfulness on pullbacks. At $t=0$ apply \sref{24} to it and to the inverse. Thus $W$ and $E$ are isomorphic on the rational zero fiber after field extension to $\mathbb Q_p$. This gives a rational isomorphism already over $\mathbb Q$. Indeed the section equations are linear over $\mathbb Q$. A solution over $\mathbb Q_p$ uses only finitely many coefficients on the finitely many algebraic charts. Expand them in a finite rationally independent list. Every coefficient vector solves the rational equations by scalar extension of vector spaces. At least one map is nonzero. Over $\mathbb Q_p$ it is a nonzero scalar times the given isomorphism by \sref{25}, so is invertible. Invertibility descends by faithful scalar extension. This argument uses no chosen rational form of the local filtration.

Proceed from order $r$ to $r+1$. Suppose an isomorphism has been chosen over $\mathbb Q$ at order $r$. After multiplying the local isomorphism by a constant in $\mathbb Q_p^\times$ it agrees with this choice on the completed charts with $p$ inverted. For the first step this follows from \sref{24} and \sref{25}. Choose algebraic lifts of the map on the individual rational charts at the next order. This is possible for finite projectives by lifting entries in summand presentations. The possible corrections form the affine space of maps into the layer $t^r/t^{r+1}$. The equation on an arrow is obtained by transporting a tentative map by the target bundle transport on the left and the inverse source transport on the right, then subtracting the chosen lift at the new endpoint. The discrepancy vanishes at order $r$. Dividing its layer by $t^r$ gives an affine-linear transition on the zero fiber, with the appropriate change of generator $v_0^r$. The affine cocycle identity follows by composing the two transports. This is exactly a bundle of the kind in \sref{24}. Layer identification and completion use \sref{6}.

The scaled local map gives a solution with bounded denominators at this fixed order. To see this explicitly, after clearing a common denominator its difference from the chart lifts lies in the kernel of reduction, which is the completed $r$th layer by \sref{6}. Apply \sref{24}. A rational affine-linear system with a solution over $\mathbb Q_p$ has one over $\mathbb Q$ by the coefficient argument just given, including 1 as the first basis element. This produces a rational lift, automatically invertible across a nilpotent ideal. Two rational lifts agreeing at the previous order coincide by \sref{25} applied to their ratio. Over $\mathbb Q_p$ the same uniqueness shows that the lifted solution still agrees with the scaled local map, by the final assertion of \sref{24}. This completes induction. For each other prime the starting scalar is determined at order one and the identical argument keeps it fixed through every order.

\subsection{Integral descent and the simultaneous sign}\label{w24:s:27}
Write $I$ for the resulting compatible rational isomorphism. For each prime fix an original integral local isomorphism $J_p$. On the completed charts with $p$ inverted the preceding argument gives $I=c_p J_p$ with a constant $c_p\in\mathbb Q_p^\times$ independent of the order. Evaluate at the \emph{single} point $(\partial,2)$ of \sref{5} with integral bases on the two fibers. The determinant of $I$ there is rational and nonzero. The determinant of $J_p$ is a unit since this is an integral isomorphism on the unrooted local side. For rank $s$ we obtain
\[
             v_p(\det I|_{(\partial,2)})=s\,v_p(c_p).
\]
Only finitely many valuations on the right can be nonzero. Multiplication of $I$ by the positive rational $\prod_p p^{-v_p(c_p)}$ therefore leaves only integral unit factors on every $J_p$.

Apply \eqref{w24:e:12} in summand presentations to the rescaled rational map and the resulting integral local maps, and also to their inverses. To check agreement over the common-denominator ring, note that the rational matrix has a fixed denominator at each order and each integral local matrix needs none. The separate equalities thus imply the common one. All arrows and reductions commute by \eqref{w24:e:12}. The resulting map respects the local Frobenius structures when supplied, since the changes of $J_p$ were by constant units. Finally a global automorphism of $W$ is a constant rational scalar by \sref{25} and the injection into rational chart rings. Its value and inverse are integral by evaluation at the common point. Thus it is $1$ or $-1$. Both preserve every step of the flag, proving \sref{23}. \hfill$\square$

The claim begins with a bundle on $\mathcal Y$ locally of the given type. A family of local objects alone neither specifies all global morphisms nor provides an external recognition theorem. The independent construction for the alternating types themselves is \sref{21}.

%
\subsection{How far does the sign calculation extend?}
For a single word, changing the local isomorphism at one prime changes the comparison before descent. For instance, if an initial rational comparison has $v_2(c_2)=2$, $v_3(c_3)=-1$ and all other valuations zero, its rank-six determinant has valuations $12$ and $-6$ at these two places. The rational factor $3/4$ adjusts both at once. It does so on the map itself. Extracting a sixth root of an arbitrary determinant in $\Q$ is unnecessary.

\begin{corollary}[Several copies of the same word]
For the particular global bundle $W$ in Theorem~\ref{w24:thm:sign} one has
\[
 \operatorname{End}(W)=\Z,\qquad
 \operatorname{Aut}(W^{\oplus m})=\operatorname{GL}_m(\Z)
 \quad(m\ge1).
\]
The maps may be required to respect the given local effective modifications.
\end{corollary}
\begin{proof}
Every endomorphism is a rational scalar at each finite order by \sref{25}. The constants agree under restriction to the first order. Integral chart functions inject into their rationalizations, and evaluation at $(\partial,2)$ shows that the scalar preserves a free integral lattice of positive rank. Thus it is an integer. Conversely, integer multiplications are global and respect the local modifications. Inclusions and projections of the $m$ summands identify the endomorphism ring of their sum with the ring of $m$ by $m$ integer matrices, with composition given by matrix multiplication. Its units give the formula.
\end{proof}

Even two copies admit the shear $(w_1,w_2)\mapsto(w_1+w_2,w_2)$. This is a concrete obstruction to using the single sign as the entire ambiguity for repeated words. The calculation concerns the automorphisms of a specified direct sum. The next argument classifies bundles with this local type, and permits sums of distinct words as well.

\concord{The argument for one word follows \scite{151}{23--27}. The direct sum calculation is a consequence for this edition.}

%
\subsection{Finite sums of distinct and repeated words}\label{w24:sec:sumforms}
We now determine the global forms of a specified finite direct sum. The main additional point is that an isomorphism may have a genuinely different multiplicity matrix at each prime. A determinant calculation with a single scalar no longer suffices.

Fix a finite nonempty set $\mathcal W$ of distinct alternating words, with the empty word allowed. Write $v\preceq w$ if $v$ is an initial segment of $w$, including equality. Use the compatible systems constructed in \sref{21} and Part 5. Denote their bundles by $W_w$, and the inclusions by $i_{wv}:W_v\to W_w$ when $v\preceq w$. We take $i_{vv}=1$ and $i_{zw}i_{wv}=i_{zv}$. Fix integers $m_w\ge1$ and put
\[
             V=\bigoplus_{w\in\mathcal W} W_w^{\oplus m_w}.
\]
For a commutative ring $A$, let $\mathcal T(A)$ consist of block matrices $C=(C_{wv})$ with blocks of size $m_w$ by $m_v$ over $A$ and $C_{wv}=0$ unless $v\preceq w$. Write $\mathcal G(A)=\mathcal T(A)^\times$. Order the words by nondecreasing length. The matrices are lower block triangular and are invertible in this algebra exactly when each diagonal block is invertible. Indeed the strictly lower block ideal is nilpotent. We read the allowed positions from the paths in Figure~\KLink{prefix}.

\begin{figure}[htbp]\KAnchor{prefix}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth]
\node (n) at (0,0) {$\varnothing$};
\node (x) at (2,1) {$X$}; \node (y) at (2,-1) {$Y$};
\node (xy) at (4,1) {$XY$}; \node (yx) at (4,-1) {$YX$};
\node (xyx) at (6.1,1) {$XYX$};
\draw[->] (n)--(x);\draw[kc,->,dashed] (n)--(y);
\draw[->] (x)--(xy);\draw[kc,->,dashed] (y)--(yx);\draw[->] (xy)--(xyx);
\node at (10.3,0) {\small\setlength{\arraycolsep}{3pt}\renewcommand{\arraystretch}{1.02}$\left(\begin{matrix}
 *&0&0&0&0&0\\
 *&*&0&0&0&0\\
 *&0&*&0&0&0\\
 *&*&0&*&0&0\\
 *&0&*&0&*&0\\
 *&*&0&*&0&*
 \end{matrix}\right)$};
\end{tikzpicture}
\caption{The six words are ordered as $\varnothing,X,Y,XY,YX,XYX$. A directed path from a column word to a row word permits a block. The diagonal uses paths of length zero.}\label{w24:fig:prefix}
\end{figure}

\begin{theorem}[Recognition of finite sums]\label{w24:thm:sums}
With the specified local flags and compatible prefix inclusions, the following assertions hold on $\mathcal Y$.
\begin{enumerate}
\item All underlying endomorphisms of $V$ are given by $\mathcal T(\Z)$, acting by $C_{wv}\otimes i_{wv}$ on the indicated pairs of summands. They preserve the local effective modifications.
\item Let $E$ be an underlying bundle with an isomorphism from the local pullback of $V$ at every prime. Then $E\simeq V$ globally. If $E$ has local effective modifications and the supplied local isomorphisms preserve them, a global isomorphism preserves them as well.
\item The set of such isomorphisms is a torsor under $\mathcal G(\Z)$ by precomposition. The induced weight filtration is independent of the choice of isomorphism.
\end{enumerate}
\end{theorem}
The isomorphisms are not required to coincide with the initially supplied local choices. The theorem uses a finite direct sum on the given common geometry. Its proof will occupy the next three steps.

\subsection{Rectangular comparisons and rational lifts}
\begin{lemma}\label{w24:lem:rectangular}
Over a field of characteristic zero, on the rational models at each $t^L=0$, the space of underlying maps $W_v\to W_w$ is one-dimensional, generated by $i_{wv}$, if $v\preceq w$, and zero otherwise. The restriction in $L$ is an isomorphism.
\end{lemma}
\begin{proof}
Use the same slice and diagonal change as in \sref{25}. For a rectangular matrix the spatial entries again glue to constant functions on the projective line with truncated coefficients. Scaling forces the entry in row $a$, column $b$ to be $c_{ab}t^{a-b}$ with $0\le a-b<L$, or zero. The infinitesimal displacement with first witness $e$ forces each coefficient matrix to intertwine the two adjacent arrays, by independence of $1$ and $f(x)$. It therefore intertwines their sums $J_v,J_w$. As $\ker J_v^{b+1}$ maps into $\ker J_w^{b+1}$, every entry with $a>b$ must vanish. Only the diagonal remains.

On all indices common to both words the relation with the shift makes the diagonal constant. If $v$ is longer than $w$, apply the shift relation to the first source basis vector beyond the target. Its image is zero, whereas the previous one would map to the common scalar times the final target vector. This kills the scalar. If any shared letter differs, applying its adjacent matrix also kills the scalar. In every remaining case $v\preceq w$ and the prefix inclusion works in every order. This proves the lemma.
\end{proof}

Let $k$ be a characteristic-zero field and $H_L(k)$ the vector space of rational algebraic maps $V\to E$ over $k$ at order $L$. For any extension $k'/k$ one has
\[
 H_L(k)\otimes_k k'\ \simeq\ H_L(k').
\]
Indeed the three charts, their pairwise arrows and the maps testing agreement give a kernel of a linear map between finite products of spaces of sections of summand modules. The rings may have infinitely many generators. Tensoring with a field extension is exact and commutes with these finite products. A compatible section defines the map on every string.

Choose for each prime an integral isomorphism $J_p$ on the completed charts, descending the underlying local comparison by \sref{4}. We prove by induction that restriction to the completions and composition with $J_p^{-1}$ identify $H_L(\Q_p)$ with $\mathcal T(\Q_p)$. Under this identification restriction to a lower order is the identity. We also prove the same description of all maps between the two completed systems after inverting $p$ with bounded denominators at the given order.

We use the proof of Lemma~\ref{w24:thm:alg} also for algebraic coefficients over $\Q_p$. There are only finitely many such coefficients per chart equation and a single power of $p$ clears their denominators. The polynomial tests and the Laurent coefficient bounds in that proof work over the same field. At $L=1$, apply Lemma~\ref{w24:thm:alg} to the local comparison and its inverse. They give an algebraic isomorphism on the rational zero fiber over $\Q_p$. Apply the same lemma to any completed map and use Lemma~\ref{w24:lem:rectangular}. Algebraic maps are detected on these tests as in the proof of Lemma~\ref{w24:thm:alg}. This starts the induction.

Suppose the claim is known at order $L$. Take any completed map at order $L+1$. Its reduction is algebraic by induction. Choose algebraic chart lifts of that reduction in summand presentations. The difference between the given map and these lifts, divided in the layer by $t^L$, is a solution on the completed zero fiber of an affine-linear section problem. More explicitly, for transports $A_V,A_E$ and a tentative lift $B$, the discrepancy is the layer of
\[
 A_E B_{\rm source} A_V^{-1}- B_{\rm target}.
\]
The unknown corrections transform by the linear part of the same equation, with $t_{\rm target}^L=v_0^Lt_{\rm source}^L$. Composition gives the affine identity. The completed solution has bounded denominators on the finite chart list, by Lemma~\ref{w24:thm:flat} after clearing one denominator. Lemma~\ref{w24:thm:alg} therefore gives an algebraic correction agreeing with it. If an algebraic map restricts to zero, its reduction is zero by induction and its last layer is detected by the zero-fiber argument. This proves detection at order $L+1$.

Applying this argument also with $E=V$ shows that the completed endomorphisms are exactly $\mathcal T(\Q_p)$ by Lemma~\ref{w24:lem:rectangular}. Composition with $J_p$ supplies all maps to $E$ and commutes with reduction. This proves the induction without assuming a filtration on $E$.

It follows by faithful field extension that $H_L(\Q)\to H_1(\Q)$ is an isomorphism and these spaces have finite dimension. There is a rational isomorphism at order one. To see it, evaluate a rational basis of $H_1(\Q)$ at $(\partial,2)$ and take the determinant of its generic linear combination. It is a nonzero polynomial since after extending to $\Q_p$ it takes a nonzero value at $J_p$. A nonzero polynomial over the infinite field $\Q$ is nonzero at some rational tuple, by induction on the number of variables. Let $I_1$ be the corresponding map.

In the identification over $\Q_p$, $I_1$ is $J_p$ times a prefix matrix. On the common fiber the determinant of such a matrix is
\begin{equation}\label{w24:eq:blockdet}
       \prod_{w\in\mathcal W}(\det C_{ww})^{1+|w|},
\end{equation}
by block triangularity. Nonvanishing forces each diagonal block to be invertible. Hence $I_1$ is an isomorphism over $\Q_p$ on the entire zero fiber and so over $\Q$ by faithful flatness. Its unique compatible rational lifts are isomorphisms because the successive ideals are nilpotent. Write $I$ for this system. We have now obtained
\begin{equation}\label{w24:eq:multilocal}
                         I=J_p C_p,\qquad C_p\in\mathcal G(\Q_p)
\end{equation}
on completed charts with $p$ inverted, with the same $C_p$ in every order.

\subsection{A simultaneous change of multiplicity bases}
We isolate the needed arithmetic fact. Write $\widehat{\Z}=\prod_p\Z_p$ and $\mathbb A_f=\widehat{\Z}[1/\mathbb N]$. Concretely the latter is the ring of tuples in $\prod_p\Q_p$ integral at all but finitely many primes.
\begin{lemma}[Matrix lattice factorization]\label{w24:lem:matrixlattice}
If $C_p\in\mathcal G(\Q_p)$ with $C_p\in\mathcal G(\Z_p)$ for all but finitely many $p$, there is $B\in\mathcal G(\Q)$ with
\[
                           C_p B\in\mathcal G(\Z_p)\qquad\text{for every }p .
\]
\end{lemma}
\begin{proof}
First take one diagonal block of size $m$, denoted $D_p$. Set $\Lambda_p=D_p^{-1}\Z_p^m$. Choose a positive integer $n$ so that
\[
 n\Z_p^m\subseteq\Lambda_p\subseteq n^{-1}\Z_p^m
\]
for all primes, using one denominator for $D_p$ and $D_p^{-1}$. In $n^{-1}\Z^m/n\Z^m$ the Chinese remainder theorem identifies a unique subgroup with local components $\Lambda_p/n\Z_p^m$ for $p\mid n$. Take its inverse image $\Lambda$ in $n^{-1}\Z^m$. It contains $n\Z^m$, is free of rank $m$, and has completion $\Lambda_p$ at every prime by the same finite quotient description. A matrix of basis columns gives $B_0$ with $D_pB_0\in\operatorname{GL}_m(\Z_p)$.

Apply this separately to every diagonal block and assemble the answers in a block diagonal matrix $B_0$. Left multiply $C_pB_0$ by the inverse of its integral diagonal. We are left with unipotent matrices $U_p$, integral almost everywhere. Seek a rational unipotent $B_1$ for which $U_pB_1$ is integral. In increasing positive length difference the entry to be made integral is
\[
 (B_1)_{wv}+(U_p)_{wv}
 +\sum_{v\prec z\prec w}(U_p)_{wz}(B_1)_{zv}.
\]
The last two terms give a matrix over $\mathbb A_f$, since the earlier rational entries are fixed. Use \eqref{w24:e:12} with $C=\Z$ to subtract its rational part entrywise, taking the negative as $(B_1)_{wv}$. No forbidden position is introduced, since the prefix relation is transitive. The unipotent inverse is integral by nilpotence. Undoing the integral left multiplication proves the lemma with $B=B_0B_1$.
\end{proof}

\begin{example}[Two copies and an inclusion]\label{w24:ex:matrixlattice}
Take two copies of $X$ and one of $XY$. Use one off-diagonal row corresponding to $X\preceq XY$. Suppose the rational comparison in these multiplicity spaces is
\[
 C_2=\begin{pmatrix}2&0&0\\0&1&0\\1&0&1\end{pmatrix},
 \qquad C_3=\begin{pmatrix}1&0&0\\0&1/3&0\\0&1/3&1\end{pmatrix},
 \qquad C_p=I\quad(p>3).
\]
The first two basis columns are rescaled by $1/2,3$. Over $2$ the lower row still contains $1/2$. Using the rational shear $-1/2$ in the first position of that row gives
\[
 B=\begin{pmatrix}1/2&0&0\\0&3&0\\-1/2&0&1\end{pmatrix},\quad
 C_2 B=\begin{pmatrix}1&0&0\\0&3&0\\0&0&1\end{pmatrix},\quad
 C_3 B=\begin{pmatrix}1/2&0&0\\0&1&0\\-1/2&1&1\end{pmatrix}.
\]
These are integral units at their respective primes. Elsewhere $B$ is already an integral unit. In contrast, the matrix $\operatorname{diag}(2,1/2)$ has determinant one but fails to be an integral automorphism at $2$. A determinant by itself would miss this correction.
\end{example}

\subsection{Gluing the corrected comparison}
\begin{proof}[Conclusion of the proof of Theorem~\ref{w24:thm:sums}]
First observe how to detect the entries of a prefix matrix integrally. In the fiber at $(\partial,2)$ use the given bottom generator in each summand. These generate direct summands of the integral fiber because all graded quotients are free there. Every prefix map is identity on that generator. Thus the restriction to the span of the bottom vectors is exactly the multiplicity matrix, with no extra power or rescaling. A rational prefix endomorphism preserving the integral fiber therefore has integral entries. Lemma~\ref{w24:lem:rectangular} and chart torsion-freeness show that every underlying global endomorphism belongs to $\mathcal T(\Z)$. Conversely the specified prefix maps, including sums and integer multiples, are integral and respect the local effective modifications.

Evaluate $I$ and its inverse in integral fiber bases at this point. They are rational matrices and so are integral outside finitely many primes. Since $J_p$ and its inverse are integral there, \eqref{w24:eq:multilocal} and the bottom-vector argument applied to $C_p$ and $C_p^{-1}$ show that $C_p\in\mathcal G(\Z_p)$ outside a finite set. Apply Lemma~\ref{w24:lem:matrixlattice}. The rational map $I B$ and the integral local maps $J_p(C_pB)$ now agree over the arithmetic overlap at every fixed order. Indeed the rational map has one denominator at that order in the finite chart presentations, and the local maps are integral. The same applies to inverses.

Equation \eqref{w24:e:12} glues both maps in summand presentations on all charts and detects the arrow equations and the two inverse identities. The constructions commute with truncation by uniqueness. Each local correction is an integral combination of compatible prefix maps with coefficients in $\Z_p$, so it respects the local effective modifications whenever the given $J_p$ do. Every automorphism belongs to $\mathcal G(\Z)$ by the endomorphism calculation. All preserve the weight filtration, so the image filtration on $E$ is independent of the isomorphism.
\end{proof}

For a single word repeated $m$ times the group is $\operatorname{GL}_m(\Z)$. For pairwise incomparable words it is the product of these groups. Comparable words introduce precisely the additional triangular blocks shown in Figure~\KLink{prefix}. The proof concerns forms of a specified sum with those local types. It does not classify nonsplit extensions with different local types.
\partnote{The extent of the comparison}{We vary the Witt presentation, extract the ordinary connection, and compute the measured determinant. These operations reveal which choices the construction still uses.}
%
\chap{The full Witt presentation}{full}
The common ring used only prime powers. We now ask whether this choice affects the objects and arrows once faithfully flat descent is imposed.

\subsection{Testing a divisor on geometric fields}\label{w24:s:31}
There is a version of the construction that makes no preliminary decision to discard mixed indices. Let $S$ be any divisor-closed subset of the positive integers containing 1 and every prime power. In particular allow all positive integers. Write $W_S(B)$ with coordinates $z_n$, using $z_1$ for the first coordinate (denoted $z_0$ in the earlier parts). Its ghost is
\[
                         w_n(z)=\sum_{e\mid n} e\,z_e^{n/e}.
\]
Use the same point, frame and witness equations as \sref{3}. The admissibility of a divisor is given entirely by the following tests on maps from the input ring to algebraically closed fields $K$.

\begin{itemize}
\item Its first coordinate vanishes in $K$.
\item At every index $n>1$ invertible in $K$, its $n$th ghost is nonzero.
\item In characteristic $p>0$ its Witt coordinate at $p$ is nonzero.
\end{itemize}

In particular, these rules constrain the extra ghosts in characteristic zero. Zeros on the first ghost define the allowed support, the other invertible-index components carry no additional divisors, and the first possible Verschiebung component is primitive in positive characteristic. We use the full inverse image of these conditions at ordinary rings, retaining arbitrary nilpotent and nonreduced tests. These tests specify the allowed objects. Equality of arrows requires the full ring tests.

For completeness the integral laws used here can be constructed directly. In a polynomial ring over $\mathbb Z$ on all input coordinates let $\sigma_p$ raise variables to $p$th powers, fixing integers. A ghost list $a_n$ has polynomial Witt coordinates exactly when
\[
              a_n\equiv\sigma_p a_{n/p}
                              \pmod {p^{v_p(n)}}\quad(p\mid n).
\]
Indeed a term $e z_e^{n/e}$ with $e\nmid n/p$ contains the full $p$-power. For the other terms $z_e^p\equiv\sigma_p z_e\bmod p$ and raising to the successive $p$th powers improves congruence by at least one order by binomial expansion. The factor $e$ supplies the remaining power. Conversely subtract the already constructed terms at the proper divisors of $n$. The remainder is divisible by every exact prime power in $n$, hence by $n$. This constructs the next coordinate. The tests are preserved by addition, subtraction and multiplication. Thus ghost arithmetic gives integral polynomial laws, associative and compatible by injection on universal torsion-free rings. They descend to all input rings. The multiplicative identity has only first coordinate 1 nonzero. The same recursion proves the unit test by all ghosts as in \sref{2}. In particular the newest unknown coordinate $z_n$ in $(dz)_n$ has coefficient $w_n(d)$, all other terms using proper divisor coordinates of $z$. This identity of integral polynomials is valid even where $n=0$ in the input ring.

\subsection{Which factors are forced to be invertible?}\label{w24:s:32}
The first field condition makes the first coordinate nilpotent by the nilradical criterion. At $n=p^j$ in characteristic $p$ the polynomial $b_{p,j}(d)$ is $d_p^{p^{j-1}}$. In all other characteristics it is the ghost divided by $p$ after passing to the field. Thus the prime-power conditions are exactly \eqref{w24:e:1}, by the field criterion for a unit. At a mixed index $n$ and any characteristic dividing $n$, say $p$, write $n=p^r m$, $p\nmid m$. The integer $m$ is greater than 1. Then in the field
\[
                             w_n(d)=w_m(d)^{p^r}
\]
by the ghost polynomial. This is nonzero by the second field test. Consequently \emph{every mixed ghost is a unit in the original ring}. There is no requirement to divide a mixed coordinate by its index. Conversely these units and \eqref{w24:e:1} imply all the field tests. They are preserved by multiplication of the divisor by a Witt unit.

\subsection{Equivalence after faithfully flat descent}\label{w24:s:33}
\begin{proposition}[Independence of the index set]Restriction from $W_S$ to the indices of \sref{2} induces an equivalence after faithfully flat descent, including on each $t^N=0$.

\end{proposition}

\begin{proof}
For objects, retain the prescribed coordinates and adjoin an independent variable at each missing index. Invert the mixed ghost polynomials. This is flat over the original ring by polynomial extension and localization. In each residue field of characteristic zero, choose the mixed coordinates successively to make each mixed ghost nonzero, since the coefficient of the next variable is the nonzero index. In characteristic $p$ the same applies to indices prime to $p$, passing to an algebraic closure if necessary. At indices divisible by $p$ the ghost is already nonzero by the preceding argument. This gives nonempty fibers, including for the full infinite set of indices. The extension is faithfully flat. The spatial coordinate does not change. Thus every object admits an actual cover with a lift.

Given two lifted objects, lift any arrow between their restrictions. Solve $d v=d'$ in increasing omitted index. The coefficient of the unknown is the unit $w_n(d)$ by \sref{31}, giving a unique solution without cancellation of $n$. The resulting $v$ is a unit because its missing ghosts are ratios of units. The same argument solves uniquely the missing coordinates of $d h=[u]-1$ or $d H=(g_{ij})_{21}$. The input-ring ratios are already given. This proves full faithfulness on the original presentations on every ordinary ring. Composition and inverses are respected by uniqueness. It proves the assertion on all strings, including stabilizers. The lifted objects and arrows give inverse descent of vector bundles by the same affine faithfully flat descent used in \sref{3}. In particular pulling back a cover along this equivalence can be followed by the explicit affine refinements just constructed. There is no claim of a unique lift of the \emph{coordinates} of an object.
\end{proof}

The line \eqref{w24:e:4}, its local comparisons, and the integral object of \sref{21} accordingly give objects on the full Witt presentation. This explains why no mixed ghost factor occurs in \eqref{w24:e:4}. The equivalence does not discard mixed torsion in the phase algebra of \scite{150}{12}. That calculation takes place in a different ring.

\subsection{The obstruction at index ten}\label{w24:s:34}
There need not be a single integral representative in all Witt coordinates for the point used to test the unit. For $\partial$ over $\mathbb Z$, the ghost at 2 is 2. At the mixed index 10 an extension would need an integer unit, yet $w_{10}\equiv w_2^5\equiv 2\bmod5$. Neither sign works. Thus requiring an honest lift on $\mathbb Z$ in place of a descended object would give a wrong negative answer. The cover of \sref{33} and the unique arrows on its double and triple overlaps supply a descended object over $\mathbb Z$.

The field conditions characterize the maximal ordinary locus with those specified geometric fibers in this Witt presentation. The equivalence proves independence of the intervening divisor-closed truncation. These facts do not prove that another proposed theory must use Witt divisors, the same three marked equations, the same class of weight lines, or the same volume law. Nor do they turn the local Witt Frobenius into an endomorphism of the uncompleted base. Those distinctions delimit the recognition result.
%
\begin{example}[The degree-ten ghost]
In big Witt indices one has
\[
 w_{10}=z_1^{10}+2z_2^5+5z_5^2+10z_{10}.
\]
For the proposed integral lift the prescribed values are $z_1=0$ and $z_2=z_5=1$. Hence $w_{10}=7+10z_{10}$. No integer value gives $1$ or $-1$. In contrast, the algebra $\Z[T,(7+10T)^{-1}]$ is flat and its fiber at every prime is nonempty. At $2$ and $5$ the polynomial is a nonzero constant in the fiber, and at all other primes it is a nonzero linear polynomial. This is the single-index instance of the cover used above.
\end{example}

\concord{Adapted from \scite{151}{31--34}.}

%
\subsection{All indices with two distinct prime factors of exponent one}
Take the data of $\partial$. At an index $n=pr$ with $p<r$ distinct primes the proper nonzero terms of its ghost are fixed by the prime coordinates. We can decide the integral lifting question at every such index.

\begin{proposition}\label{w24:prop:twoindex}
For the divisor-closed set consisting of the prime powers, $1$ and the extra index $pr$, a lift of $\partial$ over $\Z$ with admissible mixed ghost exists exactly for $(p,r)=(2,3)$. In that case $z_6=-1$ and the mixed ghost is $-1$.
\end{proposition}
\begin{proof}
We have $w_{pr}=p+r+pr z_{pr}$. The value must be $1$ or $-1$. Since $1<p+r<pr$, the only possible solution has $z_{pr}=-1$ and $pr-p-r=1$. This says $(p-1)(r-1)=2$, with the unique indicated pair. Substitution proves the converse.
\end{proof}

\begin{example}[Two principal opens suffice at ten]
An explicit cover at index ten is given by $D(7)$ and $D(3)$ in $\operatorname{Spec}\Z$. Here $D(k)=\operatorname{Spec}\Z[1/k]$. On the first use $z_{10}=0$ and on the second use $z_{10}=-1$. The ghosts are $7$ and $-3$, respectively. On $D(21)$ the arrow fixing the lower data has $v_1=1$ and $v_e=0$ for all prime powers $e>1$. Thus $w_{10}(v)=1+10v_{10}$ and the equation for the divisor is
\[
                   7(1+10v_{10})=-3,\qquad v_{10}=-1/7.
\]
Its inverse has ghost $-7/3$ and coordinate $-1/3$. The corresponding Witt product is the identity by the ghost equations in the torsion-free overlap. The arrow fixes the marked coordinate with zero witness.
\end{example}

\begin{figure}[htbp]\KAnchor{coverten}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth]
\node (l) at (0,0) {$D(7),\quad w_{10}=7$};
\node (r) at (8.3,0) {$D(3),\quad w_{10}=-3$};
\node (t) at (4.15,1.65) {$D(21)$};
\node (b) at (4.15,-1.65) {$\operatorname{Spec}\Z$};
\draw[->] (t)--(l);\draw[->] (t)--(r);
\draw[->] (l)--(b);\draw[->] (r)--(b);
\draw[->,dashed] (l)--node[above] {$w_{10}(v)=-3/7$} (r);
\end{tikzpicture}
\caption{The solid arrows are localizations on spectra. The dashed comparison is over the intersection. Neither coordinate by itself gives an admissible integral ghost over the whole base.}\label{w24:fig:coverten}
\end{figure}

The same construction as in Figure~\KLink{coverten} works at the single extra index $pr$ using the constants $p+r$ and $p+r-pr$. They are relatively prime because $\gcd(p+r,pr)=1$. This finite cover deals with one mixed index at a time. For infinitely many indices the simultaneous extension in \sref{33} avoids assuming that infinitely many such choices can be made on one fixed finite open cover.
%
\chap{From the rational direction to real length}{real}
The same line has two distinct roles. Its transition functions preserve an integral lattice. Its rational section normalizes a differential equation. The first role does not give an integral generator for the second.

\subsection{The domain of Frobenius}\label{w24:s:28}
One can use the following intrinsic local modification on the coefficient geometry of \sref{3}. At a prime pass to the $p$-nilpotent tests and use the equivalence of \sref{4} forgetting the invertible off-prime ghosts. Apply the ordinary Witt Frobenius, and raise the spatial coordinate to its $p$th power on a straight chart. Apply the Witt Frobenius also to the witnesses and frame units. These prescriptions preserve the equations since $F([a])=[a^p]$, the matrices of \sref{3} have integer coefficients, and all their composition rules are polynomial with the displayed units. The new divisor has nilpotent first coordinate and distinguished first positive coordinate by \scite{139}{6}. This defines a local endomorphism on the unrooted groupoid up to the unique identification of the forgotten coordinates. Its square with the root projection commutes by powering.

The divisor line with map to the unit is the frame of $t$ with transition $v_0^{-1}$. It pulls back to the divisor line of \scite{139}{6}. For the descended underlying bundles the local Frobenius map and the two inverse-numerator equations of \scite{139}{16} descend by full faithfulness of \sref{4}, including the inverse numerator when it exists. Thus the modification may equally be specified on the prime part of $\mathcal Y$ itself. The use of separate primes in the modification is essential. The Witt Frobenius changes $t$ to $t^p+p b_{p,1}$, which need not be nilpotent over the integers, as is already seen on $\partial$. There is no claim that these are endomorphisms on the whole uncompleted groupoid.

\subsection{The rational direction and its denominators}\label{w24:s:29}
The coordinate $D=tg(d)$ is a rational formal section of $\mathcal L$ in the sense of a compatible family on the rational finite orders. It has linear term $t$. It is uniquely characterized by that term. In fact change frames by $g^{-1}$ over the rationals so the transition is $v_0$. Invariance under changes of the higher divisor ghosts reduces to a function of $t$ and the spatial coordinate. Homogeneity under $t\mapsto\lambda t$ forces degree one. On the three charts the coefficient glues to a regular function of the projective line and is constant. The same argument for weight $m>0$ gives the one-dimensional rational space on $D^m$ when the truncation order exceeds $m$.

\begin{proposition}[Vanishing of integral sections] For every $m>0$ the global integral sections of $\mathcal L^m$ are zero. This assertion is about sections on the full system of infinitesimal orders. 
\end{proposition}

\begin{proof}
Use the integral slice $d_{p,1}=1$, $d_{p,j}=0$ for $j>1$ at all primes and $a=2$. There
\[
                   D^m=t^m\prod_{l,j\ge1}
                          (1+t^{l^j}/l)^m,
\]
with $l$ prime. In the coefficient of $t^{m+p}$ the terms involving the prime $p$ contribute exactly $m/p$, and the rest are integral at $p$. A fixed nonzero rational multiplier cannot clear this coefficient at every prime outside the divisors of its numerator, denominator and $m$. Torsion-freeness of the chart rings excludes any section invisible over the rationals. In weight one the first failure on this slice is $t^3/2$. 
\end{proof}

This distinguishes three maps. The integral root section of the marked-point test lives on the root quotient. The divisor map uses the line with transition $v_0^{-1}$. The normalized direction $D$ lives in the \emph{rational} weight line. Confusing these would give a false integral consequence of the gluing theorem. In particular the order-by-order denominators in \eqref{w24:e:10} cannot simply be replaced in all related constructions by one integer independent of the order.

\subsection{Real transport and the measured degree}\label{w24:s:30}
On an adjacent subquotient of \eqref{w24:e:11}, evaluate its upper response on the rational direction $D$. The factors cancel and give the formal increment of the integral of the corresponding logarithmic form. More generally remove the diagonal powers of $D$ in \eqref{w24:e:11} before truncation, obtaining precisely the Taylor recursion of \sref{15} on the formal spatial diagonal. This is a recovery of the ordinary connection by its coefficients. It is independent of any attempt to evaluate a nilpotent parameter at 1. The normalization of \sref{29} removes a possible constant dilation of this rational direction.

The resulting connection on the rank-six word is
\[
               \Omega=N\,d\log x+M\,d\log(1-x)
\]
with the two matrices of \sref{21}. On a compact subinterval of $0<x<1$ its iterated integrals are ordinary integrals of analytic functions. Solving $S'= \Omega(\partial_x)S$ from any interior basepoint gives the identity plus the ordered iterated integrals of lengths at most five, since longer products vanish. Differentiation gives the equation, and uniqueness follows by induction in the gap. The comparison between endpoints is $S(v)S(u)^{-1}$, independent of basepoint, and the local Taylor coefficients agree by the same recursion. This supplies an actual positive real transport on the ordinary connection. It does not assert convergence of the integral frame factors \eqref{w24:e:4} for arbitrary real $t$.

For the first $X$ edge the response to a positive ratio $u$ on this direction is $\log u$. The integral generator in the point experiment changes a unit frame by $Q$ and therefore has ordinary coordinate difference $Q-1$. Matching that displacement to the additive response selects, for $Q\ne1$, the unique vector $e_Q$ satisfying
\[
             \delta_{e_Q}(Q)=Q-1,\qquad
             e_Q=c(Q)D,\quad c(Q)=(Q-1)/\log Q .
\]
Use $e_1=D$ by continuity. Any $u>0$ can occur as the ratio of two points in the first open interval. The response of $bD$ exponentiates to $u^b$, which is induced by an integral pointed operation in the sectioned arithmetic experiment precisely when $b$ is an integer. This follows by evaluating on the universal Laurent variable as in the unit calculation \scite{U}{1--5}, or by the Kummer argument of \scite{150}{3}. Therefore the arithmetic response lattice in this real space is $\mathbb Z D$. The rank-one primitive covolume convention gives $\|e_Q\|=c(Q)$. In particular the observed length is fixed once the chord experiment and lattice convention are retained.

In the polynomial observation the $n$th difference with increment $c(Q)$ gives $n! c(Q)^n$ on the leading monomial. On the consecutive integer nodes $0,\ldots,n$ the basis $\binom Xj$ is triangular with diagonal 1, so the leading coefficient lattice at order $n$ is generated by $1/n!$ independently at each prime. For $n\ge1$ the balanced cost per order is therefore
\[
    \frac{\log(n!c(Q)^n)-\sum_p v_p(n!)\log p}{n}=\log c(Q).
\]
In weight sum $15$ this gives $15\log c(Q)$ with value zero at confluence, as in \scite{148}{18}. A change of integral multiplicity basis has determinant $\pm1$ and rational changes balance by prime factorization. This is a consequence for the measured, based realization, with the same sign convention as in the earlier degree calculation. If one forgets the measurement, rescaling each weight-$i$ norm by $\lambda^i$ still preserves unit-winding isometries and tensor products and shifts this degree by $15\log\lambda$. A theorem identifying the absolute volume law cannot be replaced by the unit calculation alone.
%
\begin{example}[A doubled frame]
At $Q=2$ the chord has length $1$ in the ordinary coordinate, while the additive response on $D$ is $\log 2$. Thus $e_2=D/\log 2$. At order $3$ the leading finite difference contributes $6/(\log 2)^3$. Its prime contribution is $\log 2+\log 3=\log6$. The balanced logarithmic cost per order is $-\log\log 2$. On the six graded lines it is $-15\log\log 2$. At $Q=1$ this calculation is read by continuity. Indeed $(Q-1)/\log Q=\int_0^1 Q^s\,ds$.
\end{example}

\subsection{A different use of the factorial series}\label{w24:sec:bernoulli}
The same scalar function of a displacement also appears in an earlier two-weight calculation. It is useful to check precisely what the resulting integrality restriction says. For a formal variable $u$ and an integer $d\ge1$ put
\[
 C_d(u)=\left[\left(\frac{u}{\log(1+u)}\right)^d\right]_{\le d},
 \qquad \beta_d=[z^d]\frac{z e^z}{e^z-1}.
\]
Here the brackets in the definition of $C_d$ mean truncation through degree $d$. The variable $u$ plays the role of $q-1$ in this calculation.

\begin{proposition}[A necessary top coefficient]\label{w24:prop:beta}
Let $b\in\Q$. For every prime $p$ set $s=(1+u)^p-1$ and $P=s/u$. Suppose there exists $U_p\in u\Q_p[u]$ of degree less than $d$, allowing zero, for which
\[
 U_p(s)+P^d\bigl(bC_d(u)-U_p(u)\bigr)\in\Z_p[u].
\]
Then $b\beta_d\in\Z$.
\end{proposition}
\begin{proof}
The two terms involving $U_p$ have degrees at most $p(d-1)$ and $pd-1$, respectively. The polynomial $P$ is monic of degree $p-1$. The coefficient of $u^{pd}$ is therefore $b[u^d]C_d$. Taking a formal residue and using $u=e^z-1$ gives
\[
 [u^d]C_d=\operatorname{Res}_{u=0}\frac{du}{u\log(1+u)^d}
 =\operatorname{Res}_{z=0}\frac{e^z\,dz}{(e^z-1)z^d}=\beta_d.
\]
For the substitution, the monomials $u^j\,du$ with $j\ne-1$ are exact, while $du/u$ becomes $dz/z$ plus a regular differential. The common rational coefficient is integral at every prime, hence is an integer.
\end{proof}

For $d=2$ this gives $b/12\in\Z$. For $d=3$ it gives no restriction because $\beta_3=0$. More generally the odd coefficients above degree one vanish since subtracting $z/2$ from the generating function gives an even series. This is one reason a single top coefficient cannot carry the full local classification. In the scalar problem the other coefficient conditions and winding equations remain in force \scite{147}{13, 29--30}. The proposition assumes a common rational $b$. It cannot manufacture one from unrelated local parameters.

\concord{The direction and degree follow \scite{151}{28--30}. The coefficient calculation is adapted from \scite{147}{13, 29}.}

%
\subsection{A path on which order changes the answer}\label{w24:sec:realpaths}
We compute the ordinary transport itself. Take $0<a<b<1$ and put
\[
 \omega_X(s)=1/s,\quad\omega_Y(s)=-1/(1-s),\qquad
 L_X=\log(b/a),\quad L_Y=\log((1-b)/(1-a)).
\]
For a word $w=w_1\cdots w_m$ define $J_\varnothing(a,b)=1$ and
\[
 J_w(a,b)=\int_a^b\omega_{w_1}(s)J_{w_2\cdots w_m}(a,s)\,ds .
\]
The outermost letter is evaluated at the latest time. This order comes from the action on columns.

\begin{proposition}[Construction by ordered simplices]\label{w24:prop:simplex}
The $(i,j)$ entry for $j>i$ in the ordinary transport of a word of length $d$ is $J_{w_{i+1}\cdots w_j}$. If $a<c<b$, then
\[
 J_{w_1\cdots w_m}(a,b)=
 \sum_{r=0}^{m}J_{w_1\cdots w_r}(c,b)\,J_{w_{r+1}\cdots w_m}(a,c).
\]
Each entry of gap $m$ has absolute value bounded by $(L_X-L_Y)^m/m!$.
\end{proposition}
\begin{proof}
The upper triangular differential system with identity initial condition reads
$T'_{ij}(s)=\omega_{w_{i+1}}(s)T_{i+1,j}(s)$ above the diagonal. Integration from $a$ proves the formula by induction. In the simplex $b>s_1>\cdots>s_m>a$, separate the cases with exactly $r$ times exceeding $c$. The boundary has measure zero. The two sets of ordered times now vary independently, giving the product and the sum. For the bound, replace every density by $1/s+1/(1-s)$. The resulting product is symmetric, and the simplex is one of $m!$ equal regions in the cube. The integral of this positive density on the interval is $L_X-L_Y$.
\end{proof}

\begin{figure}[htbp]\KAnchor{simplex}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small]
\fill[Kmist] (0,0)--(4.3,0)--(4.3,4.3)--cycle;
\fill[Ksand] (1.85,0) rectangle (4.3,1.85);
\draw (0,0) rectangle (4.3,4.3);
\draw (0,0)--(4.3,4.3);
\draw[kc,dashed] (1.85,0)--(1.85,1.85)--(4.3,1.85);
\foreach \x/\lbl in {0/a,1.85/c,4.3/b}{
 \node[below] at (\x,0) {$\lbl$}; \node[left] at (0,\x) {$\lbl$};}
\node at (1.24,.50) {$1$}; \node at (3.06,.89) {$2$}; \node at (3.6,2.55) {$3$};
\node at (1.3,3.1) {$s_2>s_1$};
\node at (2.15,-.83) {$s_1$};\node at (-.8,2.15) {$s_2$};
\node[anchor=west,align=left] at (5,2.25) {$1\quad J_{XY}(a,c)$\\[9pt]
 $2\quad J_X(c,b)J_Y(a,c)$\\[9pt]$3\quad J_{XY}(c,b)$};
\end{tikzpicture}
\caption{For $XY$ the simplex is the lower triangle. The middle rectangle contributes the off-diagonal product in matrix composition. The upper triangle contributes $J_{YX}$ after exchanging the times.}\label{w24:fig:simplex}
\end{figure}

\begin{example}[A dilogarithm entry]\label{w24:ex:dilog}
Define $\operatorname{Li}_2(y)=\sum_{n\ge1}y^n/n^2$ for $0<y<1$. The series and its derivative converge uniformly on the interval under consideration, so
\[
 \operatorname{Li}_2'(s)= -\frac{\log(1-s)}s.
\]
Using $J_Y(a,s)=\log(1-s)-\log(1-a)$, we obtain
\begin{align*}
 J_{XY}(a,b)&=\operatorname{Li}_2(a)-\operatorname{Li}_2(b)
                    -\log(1-a)L_X,\\
 J_{YX}(a,b)&=L_X L_Y-J_{XY}(a,b).
\end{align*}
The second line follows by partitioning the square into the two triangles. On the three grades of $XY$ we have therefore constructed the entire transport
\[
              \begin{pmatrix}
               1&L_X&J_{XY}(a,b)\\
               0&1&L_Y\\
               0&0&1
              \end{pmatrix}.
\]
Take $a=1/3$ and $b=2/3$. Then $L_X=-L_Y=\log2$. The strict inequality $J_{XY}>J_{YX}$ follows even before evaluation. On $s_1>s_2$ we have
\[
 \omega_X(s_1)\omega_Y(s_2)-\omega_Y(s_1)\omega_X(s_2)
 =\frac{s_1-s_2}{s_1s_2(1-s_1)(1-s_2)}>0 .
\]
The sign agrees with the ordering of Figure~\KLink{simplex}.
\end{example}

\subsection{A rational enclosure for the full six by six matrix}\label{w24:sec:enclose}
We describe how to enclose all fifteen off-diagonal entries without evaluating a special function. On $[1/3,2/3]$ define rational polynomials
\[
 P_X(s)=\sum_{j=0}^{K-1}(1-s)^j,\qquad
 P_Y(s)=-\sum_{j=0}^{K-1}s^j,\qquad K\ge1.
\]
Let $J^{[K]}$ denote the recursion with these two densities. For a polynomial integrand $\sum b_j s^j$ at any step the new polynomial is precisely
\[
                    \sum_j b_j\frac{s^{j+1}-(1/3)^{j+1}}{j+1}.
\]
Thus all initial conditions and all endpoint values are rational.

\begin{proposition}\label{w24:prop:enclose}
For any subword of length $m\ge1$ and endpoints $a=1/3$, $b=2/3$,
\[
          |J_w(a,b)-J_w^{[K]}(a,b)|\le
                   \frac{(2/3)^K}{(m-1)!}.
\]
\end{proposition}
\begin{proof}
The exact and truncated densities have absolute value at most $3$. Each remainder has absolute value at most $3(2/3)^K$ by the finite geometric identity. Replace the $m$ factors of the integrand one at a time. The resulting difference has absolute value at most $m3^m(2/3)^K$. The simplex has volume $3^{-m}/m!$, giving the estimate.
\end{proof}
%
\begin{center}\small
\begin{tabular}{@{}cllr@{}}
\toprule
Gap & Subword & Positions $(i,j)$ & Certified value\\
\midrule
1 & $X$ & $(0,1), (2,3), (4,5)$ & $0.69314718$\\
1 & $Y$ & $(1,2), (3,4)$ & $-0.69314718$\\
2 & $XY$ & $(0,2), (2,4)$ & $-0.18601166$\\
2 & $YX$ & $(1,3), (3,5)$ & $-0.29444135$\\
3 & $XYX$ & $(0,3), (2,5)$ & $-0.05295416$\\
3 & $YXY$ & $(1,4)$ & $0.05295416$\\
4 & $XYXY$ & $(0,4)$ & $0.00681281$\\
4 & $YXYX$ & $(1,5)$ & $0.01182772$\\
5 & $XYXYX$ & $(0,5)$ & $0.00121902$\\
\bottomrule
\end{tabular}
\end{center}
Here $K=64$. We have rounded to eight decimal places only after enclosing both endpoints in the same rounding interval. The diagonal entries are one and all entries below the diagonal vanish. The nine subwords account for all fifteen positions.
%
\chap{What would determine the geometry?}{recognition}
Suppose we are given the six-dimensional arithmetic systems at every prime and the real differential equation. What can we recover? The answer depends on whether we are also given a common domain for the comparisons.

\subsection{An automorphism that separates the two problems}
On a product of the local categories take the identity of the unit object at every prime except $3$, and take minus the identity at $3$. This is an automorphism. It commutes with the local Frobenius and preserves each scalar lattice. If it arose from a unit automorphism on $\mathcal Y$, Theorem~\ref{w24:thm:scalars} would give an integer with these images. The map $\Z\to\Z_2$ is injective, so its image $1$ at $2$ forces that integer to be $1$. Its image at $3$ cannot then be $-1$.

The unit object alone therefore distinguishes the global category from the product. Restriction retains each local object, yet the product allows a map that cannot descend. Theorem~\ref{w24:thm:sign} gives a much stronger assertion for a single word on $\mathcal Y$. Its hypotheses already put both objects on that geometry.

\subsection{A test for an independent source}
Let $\mathcal A$ denote a proposed geometry specified without reference to the selected word. One sufficient route to comparison would be to construct a functor from its tests to the full Witt presentation of \sref{31}. A proof along this route has to address the following questions.
\begin{enumerate}
\item \textbf{Objects.} Which datum gives the primitive divisor, its three marked equations and the roots of the sections? Which changes of frame are allowed? Every target object must at least be obtainable locally if this is to give an equivalence after descent.
\item \textbf{Arrows.} What remembers the witness when multiplication by the divisor has a kernel? In particular, what acts on the section above $2$, and what represents the loop of \eqref{w24:e:13}?
\item \textbf{Covers.} Does the comparison preserve the required covers, and can covers on the target be refined by images of admissible covers on the source? The example at index ten rules out a demand for global lifts of every list of coordinates.
\item \textbf{Modifications.} Does the identification of divisor lines commute with the two contraction identities in \cross{local}? An identification after inverting the divisor alone leaves an integral problem.
\end{enumerate}
The example of the sign at $3$ tests fullness on the unit. The degree-ten example tests local existence. The dyadic return tests the action of a nontrivial arrow. Passing these tests would be useful evidence for a proposed functor. It would still be necessary to construct the functor, prove the general assertions on objects and arrows, and verify descent with the coefficient rings.

\subsection{What an independent metric would have to choose}
Even after the arithmetic comparisons are fixed, a one-dimensional real norm has a scale. Suppose the only constraints on the lengths in weights $i$ are multiplicativity in weights and invariance under unit changes of basis. If $\|\cdot\|_i$ is one system and $\lambda>0$, then
\[
 \|v\|_i'=\lambda^i\|v\|_i
\]
is another. Indeed $\lambda^{i+j}=\lambda^i\lambda^j$, and changing the sign of a primitive vector leaves its norm fixed. In the positive cost convention the logarithmic determinant changes by
\[
 (0+1+2+3+4+5)\log\lambda=15\log\lambda .
\]
If the primitive vector at confluence must have length one, this constant freedom disappears. That normalization alone says nothing about a variable rescaling $\lambda(Q)$ with $\lambda(1)=1$ if the requirements are only pointwise in $Q$. An additional axiom relating different displacements would have to be checked separately. The chord and volume convention of \sref{30} does supply a value at every $Q$.

\begin{scopebox}
\textbf{The unresolved comparison.} A construction from independent data must explain both the common integral source of the local flags and the measurement of its real direction. We propose such a source and compute the specified measurement. The uniqueness result on that source has no quantifier over all possible sources.
\end{scopebox}

\subsection{A sufficient normalization by equal subdivisions}\label{w24:sec:subdivision}
One can isolate a smaller assumption on the real comparison. Suppose the length assigned to an interval of ratios from $1$ to $Q$ is the average of the lengths assigned to its two equal logarithmic halves, with the second length expressed in the scale of its starting frame. In passing from $1$ to $r^2$ the two starting frames have ordinary scales $1$ and $r$. The condition on the measured vector is then the following scalar identity.

\begin{proposition}[Dyadic subdivision]\label{w24:prop:subdivision}
Let $m:(0,\infty)\to(0,\infty)$ be continuous at $1$ with $m(1)=1$. If
\begin{equation}\label{w24:eq:halve}
 m(r^2)=\tfrac12(1+r)m(r)\quad\text{for every }r>0,
\end{equation}
then $m(Q)=(Q-1)/\log Q$ for $Q\ne1$. Conversely this function with its continuous value at $1$ satisfies \eqref{w24:eq:halve} and, for every positive integer $n$,
\[
 m(r^n)=\frac{1+r+\cdots+r^{n-1}}{n}\,m(r).
\]
\end{proposition}
\begin{proof}
Fix $Q\ne1$ and put $r_k=Q^{1/2^k}$. Iteration and the factorization of a difference of squares give
\[
 m(Q)=m(r_k)\prod_{j=1}^k\frac{1+r_j}{2}
     =m(r_k)\frac{Q-1}{2^k(r_k-1)}.
\]
The first factor tends to $1$. The denominator tends to $\log Q$ since $r_k=\exp(2^{-k}\log Q)$. This proves uniqueness. The geometric sum proves the converse for $r\ne1$, and the value at $1$ gives the remaining case.
\end{proof}

For $Q=4$ the second half starts at twice the scale of the first. The two areas in Figure~\KLink{equal-halves} give the coefficients in \eqref{w24:eq:halve}.
\KDiagram{equal-halves}{Equal logarithmic halves on the path from $1$ to $4$. Translation by $1/2$ doubles the integrand $4^x$. The integral on the whole interval is $3/\log 4$.}

The condition would suffice to fix the weight-one length, and hence the determinant in the multiplicative graded convention. It is stronger than normalization at one point. For example multiplying the stated solution by $1+(\log Q)^2$ preserves its value and continuity at $1$ but violates \eqref{w24:eq:halve} whenever $r\ne1$. The missing geometric implication is that transport of the real measurement to the second half must use the ordinary scale $r$ and that the two halves have equal weight. Neither requirement follows from the list of arithmetic automorphisms alone.

%
\subsection{Determination by values at the prime roots}\label{w24:sec:rootmetric}
There is a second route to the real length which starts with the values of the arithmetic transitions. It does not require a choice of weights for two subintervals. The issue is how much control on denominators is needed before a family of values at different primes determines a Taylor series.

Fix an integer $h>1$. On the weight-one cyclic line of Part 5 the winding from the frame at $q^h$ to the frame at $q$ is
\[
 R_h(q)=\frac{1+q+\cdots+q^{h-1}}h,\qquad p\nmid h .
\]
This is the direction of $W_h$ in \eqref{w24:eq:squares}. At $q=\zeta_p$ both comparison factors $s$ of \eqref{w24:e:5} are one, since $\zeta_p^h$ is primitive too. In particular this scalar has a meaning on the marked fibers with their specified frames. It is a unit there. The scalar in the reverse direction is its reciprocal.

For a Taylor series with rational coefficients $A(u)=\sum_{n\ge0}a_n u^n$ define the following condition on a set $\mathcal P$ of primes. For some $0\le\theta<1$, outside a finite subset of $\mathcal P$,
\begin{equation}\label{w24:eq:margin}
 v_p(a_n)\ \ge\ -\theta n/(p-1)\qquad(n\ge0).
\end{equation}
As usual $v_p(0)=+\infty$. An integral series away from finitely many primes satisfies this with $\theta=0$. A fixed integer clearing all coefficients also suffices. The estimate concerns a single series of transition factors. We do not impose it on the length itself.

\begin{theorem}[Determination of a rational germ]\label{w24:thm:germ}
Let $\mathcal P$ be any infinite set of primes. Two series with rational coefficients satisfying \eqref{w24:eq:margin} which agree at $u=\zeta_p-1$ for one primitive $p$th root at each sufficiently large $p\in\mathcal P$ coincide coefficient by coefficient. They may use different constants $\theta<1$.
\end{theorem}
\begin{proof}
Normalize $v_p(p)=1$ in the cyclotomic field. The reduction of $\zeta_p$ in the residue field is one. All $1-\zeta_p^i$ for $1\le i<p$ have the same valuation since their ratios to $1-\zeta_p$ reduce to $i$. Their product is $p$ by evaluating the cyclotomic polynomial at one. Hence $v_p(\zeta_p-1)=1/(p-1)$, which also proves convergence under \eqref{w24:eq:margin}.

Take the difference and the larger constant. If its first nonzero term is $b_j u^j$, choose an integer $N$ with $(1-\theta)N>j$. Outside finitely many primes, $b_j$ is a unit and the coefficients through $N$ are integral, since each of these finitely many numbers is rational. At the indicated root the leading term has valuation $j/(p-1)$. All subsequent terms through $N$ have strictly greater valuation. Every term of index $n>N$ has valuation at least $(1-\theta)n/(p-1)$, again strictly greater. A convergent sum with one term of strictly least valuation cannot vanish. This contradicts the equality at any remaining prime of $\mathcal P$.
\end{proof}

\begin{remark}
At a single prime there is a useful quantitative statement. For a difference with leading index $j$ and leading coefficient a unit, vanishing forces some $n>j$ with
\[
 -v_p(b_n)\ge \frac{n-j}{p-1}.
\]
Otherwise every term after the first has greater valuation and convergence gives the same contradiction. Across an infinite set of primes these indices escape every fixed finite range. This is the reason that a separate denominator for each finite Taylor order does not give the theorem.
\end{remark}

\begin{corollary}[Real length from a single winding label]\label{w24:cor:germ}
Let $m$ be a positive length on the positive frame ratios, continuous at one with $m(1)=1$. Assume for one integer $h>1$ that the transition
\[
 A_h(Q-1)=m(Q^h)/m(Q)
\]
is real analytic for $Q>0$ with rational Taylor coefficients at $Q=1$. Suppose this Taylor series satisfies \eqref{w24:eq:margin} on an infinite set of primes not dividing $h$, and that its values at the primitive roots there are the marked scalars $R_h(\zeta_p)$. Then in the convention of \sref{30},
\[
 m(Q)=\frac{Q-1}{\log Q},\qquad
 \deg_{\mathrm{meas}}(XYXYX)=15\log m(Q),
\]
using the continuous value at one. These conditions are simultaneously realizable.
\end{corollary}
\begin{proof}
The polynomial $R_h(1+u)$ satisfies \eqref{w24:eq:margin} away from $h$. Theorem~\ref{w24:thm:germ} forces equality with the transition near one. Real analyticity propagates it along the positive interval, since an endpoint of an interval of equality in the interior has all difference derivatives zero. For $Q\ne1$ put $r=Q^{1/h^k}$. Iteration gives
\[
 m(Q)=m(r)\prod_{j=0}^{k-1}R_h(r^{h^j})
      =m(r)\frac{Q-1}{h^k(r-1)} .
\]
The limit is the asserted length by continuity. The degree follows by the weight sum and the factorial cancellation in \sref{30}. Conversely this length is positive and satisfies the transition identity for every $h$ by the geometric sum. Its transitions have exactly the required rational polynomials.
\end{proof}

\subsection{Failure at the factorial bound}\label{w24:sec:critical}
The strict inequality in the bound has content even when every power comparison is available. Set $\ell=\log(1+u)$ and, on the real interval, put
\begin{equation}\label{w24:eq:badmetric}
 m_*(Q)=\frac{Q-1}{\log Q}\bigl(1+(\log Q)^2\bigr),\qquad
 A_{h,*}(u)= R_h(1+u)\frac{1+h^2\ell^2}{1+\ell^2}.
\end{equation}
The real transition is $m_*(Q^h)/m_*(Q)$. Its values are positive, the length has value one at confluence, and the transitions satisfy the full composition law
\[
 A_{hj,*}(u)=A_{h,*}(u)\, A_{j,*}((1+u)^h-1).
\]
Even the first derivative of the transition at zero is unchanged.

\begin{proposition}[A sharp obstruction]\label{w24:prop:sharpmetric}
For every $p\nmid h$ the Taylor coefficients of $A_{h,*}$ satisfy
\[
 v_p([u^n]A_{h,*})\ge -v_p(n!)\ge -n/(p-1).
\]
The series converges at $\zeta_p-1$ and has value $R_h(\zeta_p)$. For every fixed $h>1$ and all sufficiently large primes,
\begin{equation}\label{w24:eq:obstructioncoefficient}
 v_p\bigl([u^{p+1}](A_{h,*}-R_h(1+u))\bigr)=-1.
\end{equation}
Thus no constant $\theta<1$ works on an infinite set, and allowing $\theta=1$ would give a false conclusion even with the factorial bound and convergence at every tested root.
\end{proposition}
\begin{proof}
Series of the form $\sum c_n u^n/n!$ with $c_n\in\Z_p$ form a ring by the binomial formula. They are closed under inversion of series with unit constant term by coefficient recursion. The coefficients of $\ell$ in this convention are signed factorials $(n-1)!$. This proves the first bound and the digit formula in Theorem~\ref{w24:thm:factor} gives the second.

For convergence, on the closed disk $v_p(u)\ge1/(p-1)$ every logarithm term of index $n$ has valuation at least
\[
 n/(p-1)-v_p(n)\ge 1/(p-1),
\]
since $n\ge p^{v_p(n)}\ge1+(p-1)v_p(n)$. The first lower bound tends to infinity with $n$. Consequently the geometric expansion in $-\ell^2$ converges uniformly in the coefficient norm weighted by the disk radius. Explicitly the infimum of $v_p(a_n)+n/(p-1)$ is superadditive under products, and the weighted valuations of the terms of each fixed power tend to infinity. This permits summing the powers before or after evaluation. The formal identity $\log((1+u)^p)=p\ell$, proved by differentiation and the constant term, holds on this disk by convergence. It gives $\ell(\zeta_p-1)=0$ and the required root value.

Finally the difference is $(h^2-1)R_h(1+u)\ell^2/(1+\ell^2)$. Through degree $p+1$ at an odd prime, the only logarithm coefficient having a $p$ in its denominator is that in degree $p$. In $\ell^2$ it first contributes $2/p$ at degree $p+1$. Higher even powers require at least three other positive degrees, so they give only integral terms up to that order. The constant of $R_h$ is one. Excluding divisors of $2h(h^2-1)$ gives \eqref{w24:eq:obstructioncoefficient}. The ratios $(p-1)/(p+1)$ tend to one.
\end{proof}

The same construction with $1+\ell^{2a}$ preserves any prescribed finite jet by taking $2a$ larger than its order. The ring and convergence arguments are unchanged. For \eqref{w24:eq:badmetric} the determinant cost changes by $15\log(1+(\log Q)^2)$. This is a counterexample for the test on the primitive fibers. It does not preserve the full integral winding series, as \eqref{w24:eq:obstructioncoefficient} shows. If a real comparison is already required to realize the full Taylor series over the common rational coordinate, equality with the polynomial follows directly even at one prime.

The remaining issue is now quite specific for this route. The arithmetic polynomial exists in the cyclic frame. One must still explain from independent geometry why the real change of length is represented in the same coordinate and frames by a transition with this comparison property. A factorial denominator estimate alone leaves the deformation above.

%
\subsection{What the nonreduced root records}\label{w24:sec:nonreduced}
The preceding argument compared values in characteristic zero. There is a stronger arithmetic observation if the comparison preserves the root as a scheme. It allows the denominator to depend arbitrarily on the fixed Taylor order.

For a prime $p$, retain the ring
\[
 C_p=\mathbb F_p[T]/([p]_T)=\mathbb F_p[u]/(u^{p-1}),\qquad T=1+u .
\]
The equality follows from $T^p-1=(T-1)^p$ in characteristic $p$. It describes reduction of the whole cyclotomic equation. Simply setting $T=1$ would lose every term of positive degree. For $p\nmid h$ the substitution $T\mapsto T^h$ acts on this ring. It preserves the ideal of $u$ and is invertible since its linear coefficient is a unit.

\begin{theorem}[Recovery from infinitesimal roots]\label{w24:thm:jet}
Let $\mathcal P$ be any infinite set of primes. For every fixed $d\ge1$, reduction at almost all of the roots induces an injection
\[
 \Q[u]/u^d\ \longrightarrow\
 \left(\prod_{\substack{p\in\mathcal P\\p>d}} C_p/(u^d)\right)
 \bigg/\left(\bigoplus_{\substack{p\in\mathcal P\\p>d}} C_p/(u^d)\right).
\]
These injections commute with truncation, ignoring finitely many factors, and with every fixed positive power substitution. In particular the weight-one transitions of the cyclic chart on these tests have a unique rational formal lift in their given frames. For label $h$ the lift is $R_h(1+u)$.
\end{theorem}
\begin{proof}
For $p>d$ the target factor is exactly $\mathbb F_p[u]/u^d$. Choose one denominator for a polynomial of degree below $d$ and reduce its coefficients wherever the denominator is invertible. Arbitrary choices at the excluded primes change the result by an element of the direct sum. All ring identities hold away from finitely many primes. A nonzero rational coefficient remains nonzero outside a finite set, proving injectivity. Reduction commutes with substitution and truncation because both use polynomial operations at each fixed order. Omitting the divisors of $h$, the cyclic action on the weight-one frame is $[h]_T/h$ over each of these rings. This polynomial supplies the lift. Injectivity at every $d$ proves uniqueness.
\end{proof}

For example, $C_5=\mathbb F_5[u]/u^4$. The ordinary label $2$ has transition $1+u/2$. The difference of the altered transition in \eqref{w24:eq:badmetric} from this one starts with $3u^2$. Its jet through degree three can be reduced at $5$ and differs already in degree two. Thus a characteristic-zero value at the primitive root and the reduction of a fixed rational jet impose different tests. The former cannot be reduced term by term through the infinite series with the denominators in \eqref{w24:eq:obstructioncoefficient}.

\begin{corollary}\label{w24:cor:scheme}
In Corollary~\ref{w24:cor:germ} replace the denominator bound and the characteristic-zero matching by the following requirement. For every $d$, the real Taylor jet through degree $d-1$ is the real specialization of a natural scalar rule for $u^d=0$ on algebras over $\Z[1/M_d]$ for some nonzero integer $M_d$. On $C_p/(u^d)$ at all sufficiently large primes of an infinite set the rule agrees with the arithmetic winding in the given frames. Then the same length and degree follow.
\end{corollary}
\begin{proof}
Evaluate the rule on the universal pair $(\Z[1/M_d][u]/u^d,u)$. Every test receives its unique evaluation map from this pair. Naturality consequently gives a single polynomial in the indicated ring. By Theorem~\ref{w24:thm:jet} its rational image is $R_h(1+u)$ modulo $u^d$. This holds at every order. Apply the analytic and iteration arguments of Corollary~\ref{w24:cor:germ}.
\end{proof}

This constructs and detects the rational transition of the arithmetic line on the infinitesimal root tests. The target product quotient has many other elements. For instance, choose a subset of primes with infinite complement and infinite cardinality inside $\mathcal P$. Its indicator is an idempotent distinct from zero and one, whereas a truncated rational polynomial ring has no such idempotent. Indeed its constant term is zero or one and its ideal of positive powers is nilpotent. Thus a family of local observations alone need not have a rational lift. The unresolved assertion for an external real measurement is its participation in the same natural rule.

%
\subsection{Constructing a comparison line from the unit group}\label{w24:sec:augmentation}
We give a construction that produces the transition used in Corollary~\ref{w24:cor:scheme}. It starts with the ordinary multiplicative group and its identity section. The distinction between its two lines is important. One line records an equation of the identity and the other records the differential of that equation.

Let $A=\Z[T,T^{-1}]$ with augmentation $\varepsilon(T)=1$. Write $I=\ker\varepsilon$, $J=I/I^2$ and
\[
              \mathcal P=I\otimes_\Z J^\vee .
\]
Here $I$ is an invertible $A$-module and $J$ is a free $\Z$-module of rank one. Put $s=T-1$ and let $\bar s$ be its image in $J$. The vector $\eta=s\otimes\bar s^\vee$ is a frame of $\mathcal P$. Its pullback to the identity is the identity endomorphism of $J$. In particular it is nonzero there. Evaluation of $I$ by its inclusion in $A$ is a different map, which vanishes there.

Let $[h]$ denote the map $T\mapsto T^h$ on this group for an integer $h>0$. Substitution in functions gives the left vertical arrow in Figure~\KLink{augmentation}.
\begin{figure}[htbp]\KAnchor{augmentation}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth]
\node (a) at (0,0) {$[h]^*I$};
\node (b) at (5.4,0) {$[h]^*(A\otimes J)$};
\node (c) at (0,-2.3) {$I$};
\node (d) at (5.4,-2.3) {$A\otimes J$};
\draw[->] (a)--node[above] {evaluate at $1$} (b);
\draw[->] (c)--node[below] {evaluate at $1$} (d);
\draw[->] (a)--node[left] {$[h]_T$} (c);
\draw[->] (b)--node[right] {$h$} (d);
\end{tikzpicture}
\caption{The two vertical maps are compared along the identity. The horizontal operation means restriction of a section to the identity followed by the constant extension of its class. It is additive and need not be $A$-linear.}\label{w24:fig:augmentation}
\end{figure}

\begin{proposition}[The normalized power map]\label{w24:prop:auglaw}
Over $\Z[1/h]$ the substitution on $I$ tensored with the dual inverse of the map on $J$ defines
\[
 \Pi_h:[h]^*\mathcal P\longrightarrow\mathcal P,\qquad
             [h]^*\eta\longmapsto R_h(T)\eta,\qquad
             R_h(T)=\frac{[h]_T}{h}.
\]
These morphisms satisfy $\Pi_{hj}=\Pi_h\circ[h]^*\Pi_j$ over $\Z[1/(hj)]$. Their restrictions to $C_p$ for $p\nmid h$ are the arithmetic weight-one transitions of Theorem~\ref{w24:thm:jet} in the indicated cyclic frames.
\end{proposition}
\begin{proof}
In the ideal, $[h]^*s$ maps to $T^h-1=[h]_T s$. Modulo $s^2$ this is $h\bar s$. Passing to the dual inverse on that factor divides by $h$. Composition now follows from
$[hj]_T=[h]_T[j]_{T^h}$. The value at the identity is one. Over $C_p$ the ratio is a unit because the ideal $(u)$ is nilpotent and the constant term is one. The formula coincides with the graded matrix of \eqref{w24:eq:squares} by substitution $q=T$ on these tests.
\end{proof}

Over the whole multiplicative group this is a morphism of lines. It has zeros at nontrivial $h$th roots in characteristic zero. We only use it as an isomorphism on the formal neighborhood of one, the stated infinitesimal tests, and the positive real chamber.

\subsection{Which frame is being measured?}
A different global algebraic frame agreeing at the identity is $T^k\eta$ for some $k\in\Z$. Indeed the smallest and largest powers in the product of a Laurent polynomial and its inverse force each to have just one term. The coefficient must be $1$ at the identity. In this frame $\Pi_h$ has factor $T^{k(h-1)}R_h(T)$.

\begin{proposition}[Frame detection]\label{w24:prop:frame}
Fix $h>1$. Among global frames agreeing at the identity, $\eta$ is the only one giving the prescribed transition at the nonreduced roots for infinitely many primes $p\nmid h$. In fact the comparisons modulo $u^2$ at those primes $p>2$ suffice.
\end{proposition}
\begin{proof}
Cancel the unit $R_h(1+u)$ on those tests. Modulo $u^2$ the remaining factor is $1+k(h-1)u$. If it is one at infinitely many primes, the integer $k(h-1)$ must be zero. This forces $k=0$. The same argument works if a fixed finite set of primes has been inverted.
\end{proof}

On the positive real chamber we can use the parallel transport problem defined by the $\Pi_h$ themselves. A norm is preserved here if the norm at $Q$ of the image of each vector at $Q^h$ equals its norm at $Q^h$.
\begin{theorem}[The continuous norm of this line]\label{w24:thm:augnorm}
There is a unique family of norms continuous at the identity, giving $\eta(1)$ length one, for which one fixed $\Pi_h$, $h>1$, is isometric on positive real points. It makes every $\Pi_j$, $j>0$, isometric. Its value on the selected frame is
\[
                 \|\eta(Q)\|=\int_0^1 Q^s\,ds .
\]
For the direct sum of powers from zero through $d$ with their product norm on the determinant, the logarithmic cost of the determinant frame is
\[
            \binom{d+1}{2}\log\left(\int_0^1 Q^s\,ds\right).
\]
\end{theorem}
\begin{proof}
Compare the frame at $Q$ through $n$ power steps starting at the smaller logarithmic displacement $r=Q^{1/h^n}$. More precisely $\Pi_{h^n}$ sends $\eta(Q)$ to $[h^n]_r\eta(r)/h^n$. Isometry gives
\[
 \|\eta(Q)\|=\|\eta(r)\|\frac{1}{h^n}
                  \sum_{a=0}^{h^n-1} Q^{a/h^n}.
\]
The first factor tends to one and the last is a Riemann sum. The integral therefore gives the only possible norm. Subdivision of the integral into $j$ equal subintervals proves $\|\eta(Q^j)\|=R_j(Q)\|\eta(Q)\|$. This gives existence and all the isometries, including $Q=1$. Taking products of the norms in the indicated weights proves the determinant formula.
\end{proof}

For $Q\ne1$ the integral is $(Q-1)/\log Q$. This construction supplies an explicit comparison line and a norm from the identity ideal and the action on its conormal. We can identify the cyclic graded frames with its restricted frames on the individual tests. A further assertion would be needed to identify the full global weight line and its real norm with this object by a functor on an independent geometry. In particular the proof does not infer isometry just from agreement of numerical values at roots.

\subsection{A test using two ways to divide an interval}\label{w24:sec:subdivisionweights}
The factor $1/h$ also has a finite characterization. Suppose a linear rule on an ordered list of equal logarithmic subintervals preserves constant lists and has strictly positive coefficients. Assume its coefficients depend only on the number of subdivisions. For two and three subintervals write the coefficient vectors as $(a,b)$ and $(c,d,e)$. We compare the two possible successive subdivisions of the \emph{same ordered list of six values}.

\begin{figure}[htbp]\KAnchor{six}
\centering
\begin{tikzpicture}[x=1.6cm,y=1cm,font=\small]
\foreach \i/\j/\k in {0/ac/ac,1/ad/bc,2/ae/ad,3/bc/bd,4/bd/ae,5/be/be}{
 \draw[thin] (\i,0) rectangle +(1,.8);
 \node at (\i+.5,.4) {$\i$};
 \node at (\i+.5,1.58) {$\j$};
 \node at (\i+.5,-.78) {$\k$};
}
\foreach \i in {0,3}{\draw[thick] (\i,.96)--(\i,1.17)--(\i+3,1.17)--(\i+3,.96);}
\foreach \i in {0,2,4}{\draw[thick] (\i,-.12)--(\i,-.36)--(\i+2,-.36)--(\i+2,-.12);}
\node[anchor=east] at (-.15,1.58) {$2\times3$};
\node[anchor=east] at (-.15,-.78) {$3\times2$};
\end{tikzpicture}
\caption{The six coefficients must agree position by position when both procedures give the same answer for every list. Agreement only on a constant list would impose no such condition.}\label{w24:fig:six}
\end{figure}

\begin{proposition}\label{w24:prop:weights}
If the two procedures in Figure~\KLink{six} agree on all lists, then $a=b=1/2$ and $c=d=e=1/3$. If the binary procedure commutes in this sense with every arity, the coefficients at arity $n$ are all $1/n$.
\end{proposition}
\begin{proof}
Comparing positions two and three with indices starting at zero gives $ae=ad$ and $bc=bd$. Positivity implies $c=d=e$. Position one then gives $a=b$. Normalization gives the stated values. For the last assertion let $(v_0,\ldots,v_{n-1})$ be the rule of arity $n$. At position $i<n$ the two listings give $v_i/2$ and $v_{\lfloor i/2\rfloor}/2$. Iteration gives $v_i=v_0$, and normalization finishes the proof.
\end{proof}

Thus equal weighting follows from an explicit compatibility of ordered linear rules. Applying it to the list of rescaled lengths $m(r),r m(r),\ldots,r^{n-1}m(r)$ gives the subdivision law. Without strict positivity the rule returning just the first entry commutes with every first-entry rule and preserves constants. Without a specified change of starting frame this argument does not determine which list of values to aggregate.

%
\subsection{The lifted loop and its boundary}\label{w24:sec:loopline}
We now start with an oriented circle with one vertex, independently of the Witt presentation. The construction will give the line of Proposition~\ref{w24:prop:auglaw}, its maps on all finite tests and an actual real comparison. For this experiment we can deduce isometry. We specify below how far its comparison with the arithmetic system extends.

Write $\tau$ for the positive deck translation on the line covering the circle. A lift of the vertex and the edge from it to its translate freely generate the two cellular modules over $\Z[\tau,\tau^{-1}]$. The boundary of the lifted edge is the translated vertex minus the initial vertex. For a commutative ring $B$ and $T\in B^\times$ let $\tau$ act by $T$. The resulting complex in degrees one and zero is
\[
              K(T)=\bigl[B e\xrightarrow{\ T-1\ } B o\bigr] .
\]
A change of lift by $a$ translates both generators by $T^a$. It cancels in the generator $e\otimes o^\vee$ of $\operatorname{Hom}(K_0,K_1)$. This is the line we use, with a further normalization by the dual of its fiber at $T=1$. All these constructions commute with change of coefficient ring. They work as well with a rank-one coefficient module in both places, since the endomorphisms of an invertible module are canonically scalars. Thus changes of local coefficient bases cancel on overlaps.

Over $A=\Z[T,T^{-1}]$ the boundary identifies $\operatorname{Hom}(K_0,K_1)$ with the identity ideal $I$ by sending $e\otimes o^\vee$ to $T-1$. This is an isomorphism onto $I$ since $T-1$ is regular over $A$. Its fiber at the identity is $J=I/I^2$. The normalized line is consequently $\mathcal P$ of \S\ref{w24:sec:augmentation}, with frame $\eta$. We take this identification before base change. At a test with zero divisors it is the tensor product of $I$ that occurs, even when its map into $B$ is no longer injective. To see the boundary calculation, first follow three successive edges as in Figure~\KLink{liftededge}.

\begin{figure}[htbp]\KAnchor{liftededge}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth]
\foreach \x/\lab in {0/o,3.2/To,6.4/T^2o,9.6/T^3o}{
 \fill (\x,0) circle (1.6pt);
 \node[below] at (\x,-.08) {$\lab$};}
\foreach \i/\lab in {0/e,1/Te,2/T^2e}{
 \draw[->] (3.2*\i+.12,0)--node[above] {$\lab$} (3.2*\i+3.08,0);}
\draw[->] (0, .3)--(0,1.3)--node[above] {$e+Te+T^2e$} (9.6,1.3)--(9.6,.3);
\end{tikzpicture}
\caption{A threefold winding of the edge. The intermediate vertices cancel in the boundary. At trivial character the induced edge map is multiplication by three.}
\label{w24:fig:liftededge}
\end{figure}

\begin{proposition}[Maps determined by the boundary]\label{w24:prop:loopmap}
For every $h\ge1$ there is a unique chain map $K(T^h)\to K(T)$ natural in the unit $T$ over all rings and equal to the identity on vertices. Its edge factor is $[h]_T$. The same uniqueness holds on the category of all nilpotent $u=T-1$ over any fixed base ring, provided the maps are compatible over all orders. After inverting $h$ the map induced on the normalized line is $\Pi_h$.
\end{proposition}
\begin{proof}
The lifted path is the sum $\sum_{a=0}^{h-1}\tau^a e$. Its boundary is $(\tau^h-1)o$, proving existence. Universally the equation for an edge scalar $a_h$ is
\[
                    (T-1)a_h=T^h-1.
\]
Cancel over the universal Laurent ring and then specialize. For the nilpotent assertion fix $d\ge1$ and solve first over the universal ring $B_0[u]/u^{d+1}$ over the chosen base $B_0$. The kernel of multiplication by $u$ is $(u^d)$. Hence the solution is forced modulo $u^d$. Every test of that order is a specialization. The same argument applies for every $d$. Composition follows by concatenation or uniqueness. At the identity the edge map is $h$, so taking the dual inverse of its identity fiber divides by $h$.
\end{proof}

\begin{example}[The lost top coefficient]\label{w24:ex:losttop}
On $C_5$ alone the edge scalar for label two could be $2+u+a u^3$ with any $a\in\mathbb F_5$. All five candidates commute with the two boundaries. Only $a=0$ lifts to a solution over $\mathbb F_5[u]/u^5$. It gives normalized multiplier $1+3u$ on $C_5$. The extra order in the proof is essential.
\end{example}

For each $d$ the universal unit $1+u$ on $\Z[u]/u^d$ specializes to the truncated root via coefficient reduction for $p>d$. On rings the map goes to $C_p/(u^d)$, and on affine tests its direction is reversed. It commutes with the power substitutions. For $p\nmid h$ the normalized comparison therefore agrees on these tests with the graded winding in the cyclic frame. Before normalizing at a nonunit label $p$, the edge map itself is $[p]_T$, the weight-one diagonal factor of the prime modification. We have obtained the scalar comparison from an ordinary complex without dividing by the boundary of an individual test.

\subsection{Comparing a step with its infinitesimal generator}\label{w24:sec:generatorcomparison}
For a nilpotent unit $T=1+u$ with $u^d=0$ over a rational algebra the unique polynomial one-parameter action extending integral translation is
\[
                   a_T(x)=\sum_{j=0}^{d-1}\binom{x}{j}u^j .
\]
The binomial identity gives $a_T(x+y)=a_T(x)a_T(y)$. Uniqueness follows by evaluating a polynomial at consecutive integers, since all nonzero integer differences are invertible. The generator $a'_T(0)$ is $\log(1+u)$ by differentiating the binomial polynomials.

For an ordinary real $Q>0$ there is also a unique continuous positive one-parameter action with time-one value $Q$. The values at rational times are forced by positive roots. They are dense in the time parameter and $a_Q(x)=Q^x$ gives the extension. In both cases write $\ell_T=a'_T(0)$, using $T=Q$ on the real chamber. We take the infinitesimal complex $K_{\rm inf}(T)$ with the same vertices and with boundary $\ell_T$. Its degree-one generator denotes the primitive unit of time. For the comparison from a step to the infinitesimal complex consider the square in Figure~\KLink{infcomparison}.
\begin{figure}[htbp]\KAnchor{infcomparison}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth]
\node (a) at (0,0) {$K_1(T)$};
\node (b) at (6,0) {$K_0(T)$};
\node (c) at (0,-2) {$K_{{\rm inf},1}(T)$};
\node (d) at (6,-2) {$K_{{\rm inf},0}(T)$};
\draw[->] (a)--node[above] {$T-1$} (b);
\draw[->] (c)--node[below] {$\ell_T$} (d);
\draw[->] (a)--node[left] {$C(T)$} (c);
\draw[double] (b)--(d);
\end{tikzpicture}
\caption{The vertex is unchanged. The edge comparison is determined one order higher in the formal problem, and away from the identity in the real problem.}
\label{w24:fig:infcomparison}
\end{figure}

\begin{theorem}[The comparison for the lifted loop]\label{w24:thm:loopcomparison}
There is exactly one natural chain comparison $K(T)\to K_{\rm inf}(T)$ equal to the identity on vertices over all rational nilpotent tests. On positive real characters there is exactly one such family continuous at $1$. Their edge multipliers are respectively the Taylor series and the real function
\[
             C(Q)=\frac{Q-1}{\log Q},\qquad C(1)=1 .
\]
They intertwine all positive windings. In particular the norm on the normalized step line obtained by the ordinary absolute value in the primitive time coordinate makes all the normalized winding maps isometries.
\end{theorem}
\begin{proof}
Over the rational formal ring $\ell_T=u(1-u/2+\cdots)$ has a unit second factor. The boundary equation $\ell_T C(T)=u$ has a unique solution there, with constant term one. The universal nilpotent tests and the extra-order argument of Proposition~\ref{w24:prop:loopmap} prove the assertion at all orders. At $Q\ne1$ the boundary is invertible over the reals. Continuity gives the remaining value since the derivative of $\log Q$ at one is one. The power series of the logarithm gives the same Taylor coefficients near one. Existence on the entire positive chamber follows from the one-parameter action, without evaluating a formal series away from its disk.

Winding by $h$ acts on the time coordinate by $h$, since $a_{T^h}(x)=a_T(hx)$. In the step complex its factor is $[h]_T$. We therefore have
\begin{equation}\label{w24:eq:loopcomparison}
                C(T)[h]_T=h\,C(T^h),
\end{equation}
by the boundary equations and cancellation universally, or by continuity at $Q=1$. The normalized time factor is one. In the normalized step frame the absolute value of the comparison is $C(Q)>0$, so \eqref{w24:eq:loopcomparison} gives the required isometries.
\end{proof}

This proves the norm formula in the loop experiment without assuming subdivision or isometry. Its normalization uses the primitive integral generator of deck time. Replacing the lift of the vertex does not change the result. Reversing the orientation replaces the generator by $-\tau^{-1}e$, hence the normalized frame by $T^{-1}\eta$. The identity $C(Q^{-1})=Q^{-1}C(Q)$ gives precisely the length in this frame. For weights zero through five the tensor determinant cost is $15\log C(Q)$.

\subsection{Exactly which denominators are needed?}\label{w24:sec:loopdenominator}
Write $C(1+u)=\sum_{n\ge0} a_n u^n$. The following computation also specifies the integral domain on which the comparison is a natural rule at a given order.

\begin{theorem}[Least multiplier for the step comparison]\label{w24:thm:loopdenominator}
For $d\ge1$ the least positive integer clearing the coefficients of $C(1+u)$ modulo $u^d$ is
\[
                    M_d=\prod_{p\le d}p^{\lfloor(d-1)/(p-1)\rfloor}.
\]
The same integer clears the inverse series, though it need not be least for the inverse. On $C_p$ the step comparison is defined by reduction through degree $p-2$. Its winding identity holds there for every $h$ prime to $p$.
\end{theorem}
\begin{proof}
The inverse is the series $1+\sum_{j\ge1}(-1)^ju^j/(j+1)$. For a fixed prime write $a=v_p(j+1)$. Then
\[
                  j\ge p^a-1\ge a(p-1).
\]
For $j>0$ equality between the two ends occurs only for $j=p-1$. In the geometric expansion of the reciprocal, a composition of $n$ contributes a product whose denominator has valuation at most $\lfloor n/(p-1)\rfloor$. For $n=k(p-1)$ equality requires every part to be $p-1$. That single ordered composition has valuation $-k$ and cannot cancel against the other terms. Taking the largest such $n<d$ proves necessity for each prime. The bound proves sufficiency for both series.

Since $p$ does not divide $M_{p-1}$, we can reduce the comparison and its inverse over the entire ring $C_p$. Equation \eqref{w24:eq:loopcomparison} is a rational identity with integral terms at this order over $\Z_{(p)}$, so it reduces as well. The action is by units when $p\nmid h$.
\end{proof}

\begin{example}[The first excluded coefficient]
We have
\[
           C(1+u)=1+\frac u2-\frac{u^2}{12}
                         +\frac{u^3}{24}-\frac{19u^4}{720}+\cdots .
\]
Modulo five the first four terms give $1+3u+2u^2+4u^3$. The next coefficient has valuation $-1$ at five. Thus the root scheme sees exactly the initial segment before the first forbidden coefficient. In contrast, the normalized winding for $h=2$ continues as $1+u/2$ through every order over $\Z_{(5)}$.
\end{example}

\begin{scopebox}
\textbf{Extent of the comparison.} On the based cyclic tests we have a common construction of the graded maps, including a real realization, from the lifted edge and the primitive time direction. In the frames of \sref{9} it agrees with the arithmetic winding. The argument uses only the diagonal of the step system. It does not assign a spatial lift or a mixed witness to a character, nor recover the upper triangular entries from its value. For an independent recognition theorem we would still have to obtain this complex, with its primitive comparison, functorially from the same geometry that supplies those arrows.
\end{scopebox}

\subsection{Return to the third mark}
There are now two distinct logarithms in view. The pole contact in Proposition~\ref{w24:prop:height} is $\log c$ for $x=a/c$. The measured determinant is $15\log((Q-1)/\log Q)$ for a positive change of frame. Neither the parameter $Q$ nor its cost has been identified here with an estimate for the reduced support of an arbitrary triple. Such an estimate would require a further arithmetic argument uniform in $a,b$.

The first example asks what survives when a multiplicity is forgotten. The last asks what survives when the common source is forgotten. In both cases one can compute the image exactly. The remaining task is to determine which information that image forces.
\partnote{Construction on the cyclic chart}{We return to the local hypothesis of Part 1. We derive all higher entries from a two-state step and then show that the matrices admit a regular integral lattice.}
%
\chap{The cyclic chart and its completed puncture}{puncture}
The application in \cross{candidate} used \localhyp. We now construct its underlying cyclic systems, including their regular lattices. The passage to the remaining mark uses a separate comparison theorem. We specify that input at the end of this part so that its role is visible.

\subsection{The precise chart}
Fix $p$ and put $u=q-1$, $w=1/(1-x)$, $f=1-w=x/(x-1)$. Throughout this part $q$ is formal. Let
\[
 B=\Z_p[[u]],\qquad U=B\langle w\rangle,\qquad
 L=\varprojlim_b(B/p^b)[1/u],\quad
 \mathcal D=\varprojlim_b(U/p^b)[1/u].
\]
The brackets indicate completion of $B[w]$ for $(p,u)$. In particular
$U/p^b=((\Z/p^b)[w])[[u]]$. Thus a Laurent series in the punctured ring has a lower bound on its $u$-orders at each precision $b$. The bound may decrease as $b$ increases. The rings $L,\mathcal D$ are $p$-torsion-free and reduction modulo $p^b$ gives the displayed terms of the limits. Indeed in the rings at precision $b+a$ the kernel of multiplication by $p^a$ is exactly the image of $p^b$, by the coefficient description. This also lets one divide a compatible element vanishing modulo $p^a$ by $p^a$, using precision $b+a$ to recover precision $b$.

One may obtain $B$ from the finite group rings of $\Z/p^n$ with distinguished generator $q$. In the quotient by $p^b,q^{p^n}-1$ one has $u^{bp^n}=0$, whereas $q^{p^n}-1\in(p,u)^{n+1}$ by induction. Thus the ideals are cofinal with the powers of $(p,u)$. Adjoining a polynomial variable before completion gives $U$. This description will supply a finite meaning for summation over exponents.

\begin{lemma}[Detecting the spatial chart]\label{w24:lem:continuity}
Write an element of the larger ring $\mathcal B$ of \S\ref{w24:sec:modes} as $\sum_{k\ge0}a_k x^k$. It comes from $\mathcal D$ exactly when at each precision $p^b$ the positive coefficients extend continuously in $k$ to $\Z_p$, for the Laurent topology in $u$. The coefficient $a_0$ is independent. It comes from $U$ if in addition all modes are regular in $u$.
\end{lemma}
\begin{proof}
At each precision and $u$-order one has a polynomial in $w$. Its expansion is injective because one can clear a power of $1-x$ and change the polynomial variable from $x$ to $1-x$. For $r\ge1$ the coefficient of $x^k$ in $w^r$ is $\binom{k+r-1}{r-1}$. It extends continuously. A common lower bound on Laurent orders thus gives continuity of the series in the assertion.

Conversely, each fixed Laurent coefficient of the extended sequence is periodic modulo $p^b$ with period $p^a$ for some $a$. This follows from compactness and uniform continuity. Write $\nabla=E-1$ for the forward difference in $k$. On sequences with that period, $\nabla^{p^a}$ is zero modulo $p$ and is a multiple of $p$ as an operator, by the binomial theorem and $E^{p^a}=1$. Hence $\nabla^{bp^a}=0$ modulo $p^b$. Newton expansion from $k=1$ now expresses the sequence for $k\ge1$ in the basis $\binom{k-1}{j}$. The generating function for that basis on positive indices is
\[
 \sum_{k\ge1}\binom{k-1}{j}x^k
   =\left(\frac{x}{1-x}\right)^{j+1}=(w-1)^{j+1}.
\]
It has zero constant mode. Add the specified constant mode separately, and use the lower bound from $\mathcal B$. Injectivity gives compatibility of the reconstructed polynomials at successive precisions.
\end{proof}

\begin{example}[Two distinct failures]
The series with coefficient $1$ at $k=p^a$ for $a\ge0$ and $0$ elsewhere has no Laurent poles. The sequences $p^a$ and $(p+1)p^a$ both approach zero but have different values. It therefore lies outside $\mathcal D$. On the other hand $w-1$ has actual constant mode zero and all positive modes equal to one. Its positive extension at zero equals one. Identifying the two values at zero would exclude this regular polynomial.
\end{example}

\subsection{The matrices to be constructed}
Use $\sigma(q,x)=(q,qx)$, $\varphi(q,x)=(q^p,x^p)$ and $\gamma_h(q,x)=(q^h,x)$, where $h$ is a positive integer prime to $p$. On $w$, the first two substitutions are $w/(q+(1-q)w)$ and $w^p/(w^p-(w-1)^p)$. Both denominators are $1$ modulo $(p,u)$. The substitutions extend to $\mathcal D$ because their images of $u$ are invertible there. Put
\[
 P=[p]_q,\quad s_0=q^p-1=uP,\quad R_h=[h]_q/h,\quad
 D(v)=\operatorname{diag}(v^i)_{i=0}^d.
\]
The notation $D(v)$ here denotes a diagonal matrix. It is distinct from the rational section of \sref{29}.

\begin{theorem}[Regular cyclic system]\label{w24:thm:cyclic}
For every finite alternating word there are upper triangular matrices $A,G,W_h$ over $U$ with diagonals $I,D(P),D(R_h)$, respectively. They satisfy $W_1=I$ and
\begin{equation}\label{w24:eq:squares}
\begin{aligned}
 W_{hj}&=W_h\gamma_h W_j,& G\varphi W_h&=W_h\gamma_h G,\\
 A G&=(\sigma G)\varphi A,&
 A^{(h)}W_h&=(\sigma^h W_h)\gamma_h A,
\end{aligned}
\end{equation}
where $A^{(h)}=(\sigma^{h-1}A)\cdots(\sigma A)A$. Row $i$ of $G$ is divisible by $P^i$. In the indicated frames the adjacent entries of $A$ are $u$ at $X$ and $uf$ at $Y$. The systems admit compatible initial inclusions. The construction first takes place on $\mathcal D$. The regular extension is unique with its specified punctured identification among extensions with these row factors.
\end{theorem}

The proof occupies the rest of this part. For a change of column coordinates $K$, the three matrices change to
\[
 (\sigma K)AK^{-1},\qquad KG(\varphi K)^{-1},\qquad
 KW_h(\gamma_h K)^{-1}.
\]
Using $K=D(u)$ on the puncture changes the three diagonals to $I,I,D(1/h)$. We call these the stripped frames. After construction we reverse the change before testing regularity.

\subsection{A fundamental matrix in formal modes}
Write $A(z,x)$ for the two by two step in \S\ref{w24:sec:recurrence}, with $z$ of weight two. All expressions in $z$ are taken through arbitrary fixed finite degree, compatibly. In this part let $K(Z)=1/\Delta(Z)=Z/(Z-1)^2$. For $s=1+\epsilon$ with $\epsilon^2=0$ put $v(s)=(1,1-s^{-1})^{\mathsf t}$, $c_0=1$, and
\begin{equation}\label{w24:eq:cmode}
 c_n(q,s,z)=(\Delta(s)-z)K(q^n s)
                   \prod_{j=1}^{n-1}(1-zK(q^j s))\quad(n>0).
\end{equation}
These are defined since $q^j-1$ is a unit in $L$ for $j>0$ by \S\ref{w24:sec:modes}. Define $S_q(z,x)$ by
\[
 S_q(z,x)v(s)=\sum_{n\ge0}c_n(q,s,z)v(q^n s)x^n .
\]
The constant and linear coefficients in $\epsilon$ specify its two columns.

\begin{lemma}\label{w24:lem:fund}
With $C=I+e_{01}$ in size two, one has $S_q(z,0)=I$, $S_q(0,x)=I$ and
\[
 A(z,x) S_q(z,x)=S_q(z,qx) C.
\]
These are identities of formal spatial series over $L[[z]]$.
\end{lemma}
\begin{proof}
Use the shift $sT$ instead of $T$ in \eqref{w24:eq:cyclic}. Multiplying its second-order equation by $1-x$ gives
\[
 \Delta(q^n s)c_n=(\Delta(q^{n-1}s)-z)c_{n-1}\quad(n>0).
\]
The initial equation holds since $\Delta(s)=0$. The product in \eqref{w24:eq:cmode} solves this recursion, and the second component is the backward difference. Now $Cv(s)=sv(s)$. Comparing the two coefficients proves the matrix equation. Both normalizations follow from the product.
\end{proof}

For the first four modes we can read the product in \eqref{w24:eq:cmode} from left to right in Figure~\KLink{mode-factors}. Each increase in $n$ changes the role of one factor.
\KDiagram{mode-factors}{Read each row as the product multiplying $\Delta(s)-z$ in $c_n$. Put $K_j=K(q^j s)$. The terminal $K_j$ becomes an interior factor $1-zK_j$ in the next row.}

The fundamental matrix need not be a chart function. For example its lower left coefficient of $zx^k$ is $-1/(q^k-1)$. The comparison of two fundamental matrices must satisfy stronger bounds than the individual matrices.
\concord{The chart, step and conventions follow \scite{147}{1} and \scite{149}{1--5}.}
%
\chap{Unit windings on the completed puncture}{unitpowers}
We first compare the $h$-fold step to the step at $q^h$, with $p\nmid h$. The substitution $\Psi_h$ of \S\ref{w24:sec:recurrence} is invertible as a power series at zero. Write $\psi_h$ for its inverse. We seek a matrix $B_h(z,x)$ satisfying
\begin{equation}\label{w24:eq:unitstep}
 A^{(h)}(z,x)B_h(z,x)=B_h(z,q^h x)A(\Psi_h(z),x).
\end{equation}
Here $A^{(h)}$ is the ordered two by two product. The source parameter in the last factor is essential.

\subsection{A regular quotient}
Put $g(Z)=\Psi_h(\Delta(Z))/\Delta(Z)$, and define
\[
 L_h(Z)=\frac{1-z K(Z)}{1-\Psi_h(z)K(Z^h)}
       =\frac{g(Z)}{(\Psi_h(\Delta(Z))-\Psi_h(z))/(\Delta(Z)-z)} .
\]
The second expression is regular near $Z=1$, since the divided difference has constant term $h^2$ there at $z=0$. One has $L_h\in1+z\Z_p[[Z-1,z]]$, $g(1)=h^2$ and $g'(1)=0$. From \eqref{w24:eq:cmode} one obtains
\begin{equation}\label{w24:eq:unitfactor}
 c_n(q,s,z)=c_n(q^h,s^h,\Psi_h(z))
       \frac{g(q^n s)}{g(s)}\prod_{j=0}^{n-1}L_h(q^j s).
\end{equation}
Indeed the factor at $j=0$ combined with $1/g(s)$ is $(\Delta(s)-z)/(\Psi_h(\Delta(s))-\Psi_h(z))$ as a cancelled quotient. The final reciprocal gives $g(q^n s)$. This proves the identity before specializing the dual number. For $n=0$ both sides are $1$.

\subsection{Divisibility on small residue classes}
A power series in $Z-1$ over $\Z_p$ represents compatible coefficients on the finite group rings of the cyclic groups, by the cofinality argument of \cross{puncture} with $Z$ in place of $q$. We regard these coefficients as masses on residue classes of $\Z_p$. Compatibility means a mass is the sum of the masses on its refinements. Integration against such masses is defined first by finite sums on locally constant functions. Uniform approximation gives integration on continuous functions, since the nonarchimedean bound for the sum is the largest bound for a summand. This works also for Laurent-valued functions at fixed precision with the $u$-order topology. A fixed power of $p$ may first be cleared.

In particular, a series $F(Z)$ with bounded denominators is $\int Z^a\,d\mu(a)$, with $Z^a$ expanded by the integral binomial coefficients. On restriction to $p^\ell\Z_p$, the series becomes
\[
 \frac1{n}\sum_{\xi^n=1} F(\xi Z),\qquad n=p^\ell.
\]
The formula follows by summing on monomials, then by approximation in the completed group rings. Equivalently approximate in the $(p,Z-1)$-adic topology and use that $\xi-1$ is topologically nilpotent, clearing the fixed denominator $n$. The coefficients on every finer residue class are recovered from this restricted series by the same finite projections.

\begin{lemma}[Uniform divisibility of the restricted masses]\label{w24:lem:measure}
For fixed $m>0$ take the masses of $[z^m]\log L_h(Z)$. There is a constant $C_m$ independent of $\ell$ such that on every residue class contained in $p^\ell\Z_p$ the mass belongs to $p^{\ell-C_m}\Z_p$.
\end{lemma}
\begin{proof}
Write $\partial_Z=Z\,d/dZ$ and $F_a(Z)=\partial_Z^{2a-1}(1/(Z-1))$. For $j>0$, $K(Z)^j$ is a rational linear combination of the $F_a$ with $1\le a\le j$. To see this put $Z=e^v$. The negative Laurent part of $K(e^v)^j$ is even, and $F_a(e^v)$ has a single negative power $v^{-2a}$ with nonzero coefficient. Cancel them successively. The rational remainder has no finite pole and vanishes at infinity.

Consequently the specified coefficient of $\log L_h$ is a sum of pairs
$\alpha_aF_a(Z)+\beta_aF_a(Z^h)$. Since the sum is regular at $1$, the principal parts at the distinct orders must vanish separately. Thus each pair is regular at $1$. Its remaining denominators near $1$ are bounded, since after removing the powers of $Z-1$ the only extra nonconstant denominator comes from $[h]_Z$, a unit there.

Averaging $1/(Z-1)$ over the $n$th roots gives $1/(Z^n-1)$ by the finite geometric identity. The derivatives commute with averaging, and the map $\xi\mapsto\xi^h$ permutes the roots. The average of each pair is therefore $n^{2a-1}$ times that same pair evaluated at $Z^n$. Substitution preserves the denominator bound. Since $2a-1\ge1$, the restricted series has all coefficients in $p^{\ell-C_m}\Z_p$. Projection to every finite group ring gives the claim.
\end{proof}

\subsection{A primitive and its normalized derivative}
Use these masses coefficient by coefficient, writing $\mu$ for their formal series in $z$. Define
\[
 J_h(Z)=\int_{a\ne0}\frac{Z^a-1}{q^a-1}\,d\mu(a),
 \qquad H_h(Z)=h^{-2}g(Z)\exp J_h(Z).
\]
The integral is evaluated shell by shell. On $v_p(a)=\ell$ factor $q^a-1$ as $q^{p^\ell}-1$ times a binomial quotient with unit constant term. At fixed precision the inverses are continuous and have a common Laurent lower bound on that shell. The coefficients of $Z^a-1$ in $Z-1$ are integral and continuous in $a$. By Lemma~\ref{w24:lem:measure} only finitely many shells remain at each precision after a fixed denominator is cleared. Here the denominator $q^a-1$ is a Laurent unit and cannot cost a power of $p$. The finitely many shells have a common Laurent lower bound independent of the degree in $Z-1$.

Thus each fixed coefficient in $z$ of $J_h$ and $H_h$ is defined after clearing a fixed power of $p$, with the same kind of lower bound. One can substitute arguments for which $Z-1$ has positive Laurent order modulo $p$, also with a bounded nilpotent perturbation. Subtraction of the two integrals, with the omitted ball tending to zero by the lemma, gives
\[
 J_h(qZ)-J_h(Z)=\log L_h(Z),\qquad
 H_h(q^n s)=H_h(s)\frac{g(q^n s)}{g(s)}\prod_{j=0}^{n-1}L_h(q^j s).
\]
Since $J_h(1)=0$, $H_h(1)=1$. Its derivative $d_h=H_h'(1)$ actually belongs to $L[[z]]$. In each fixed degree,
\begin{equation}\label{w24:eq:dh}
 d_h=\lim_{\ell\to\infty}
   \frac{\prod_{j=0}^{p^\ell-1}L_h(q^j)-1}{q^{p^\ell}-1}.
\end{equation}
Indeed $q^{p^\ell}-1$ tends to zero in Laurent order at every precision. This follows from its membership in $(p,u)^{\ell+1}$. The coefficient bounds justify the difference quotient, and $g'(1)=0$ removes the extra factor. Every quotient on the right is integral in $L$. After multiplying by the fixed clearing power of $p$, reduction modulo that power proves integrality of the limit. Its constant term in $z$ is zero.

\subsection{Evaluation on chart rows}
Define
\[
 \mathcal T b(x)=b(q^h x)A(\Psi_h(z),x),\qquad
 \mathcal Q=\mathcal T^{1/h},\qquad e=(1,0).
\]
The fractional power is the binomial expansion at the identity. At finite $z$ degree, modulo $u$ the difference $\mathcal T-I$ acts by a strictly weight-raising matrix on the finite system of rows. A bounded power therefore gains a factor $u$ on regular rows, and $\mathcal T$ fixes scalar powers of $u$. This proves convergence, including after a common Laurent shift. The coefficients $\binom{1/h}{j}$ are integral by approximation by nonnegative integers. The same power estimate applies to $\mathcal Q-I$.

Take the two rows of $B_h$ to be
\[
 H_h(\mathcal Q)e,\qquad
 (1-\mathcal Q^{-1})H_h(\mathcal Q)e .
\]
The bound just proved and the uniform Laurent bounds for $H_h$ give rows in $\mathcal D[1/p]$ at every fixed $z$ degree. In multiplying a row by $S_{q^h}(\Psi_h(z),x)v(s^h)$, Lemma~\ref{w24:lem:fund} converts $\mathcal T$ to the shift by $q^h$ with scalar multiplier $s^h$. On mode $n$ the operator $\mathcal Q$ becomes multiplication by $q^n s$, by the binomial identity at $1$. At a fixed spatial mode all products with $S$ involve only finitely many modes. Equation \eqref{w24:eq:unitfactor} and the preceding formula for $H_h$ now give
\begin{equation}\label{w24:eq:Bh}
 B_h S_{q^h}(\Psi_h(z),x)
    =S_q(z,x)\begin{pmatrix}1&d_h/h\\0&1/h\end{pmatrix}.
\end{equation}
In fact, the product on the left applied to $v(s^h)=(1,h\epsilon)^{\mathsf t}$ equals $H_h(s)S_q(z,x)v(s)$. The second row supplies the backward difference. Comparing coefficients of $\epsilon$ gives the formula.

The constant shear $C^h$ times the displayed constant matrix equals the matrix times $C$. The step identity for $S$ consequently proves \eqref{w24:eq:unitstep}. All spatial modes of $B_h$ are integral by \eqref{w24:eq:Bh}, since $S_{q^h}$ has constant mode $I$ and $d_h$ is integral. To pass back to the chart, clear a denominator $p^b$ in a fixed $z$ coefficient. Its expansion vanishes modulo $p^b$, so Lemma~\ref{w24:lem:continuity} and injectivity there remove that denominator. We obtain $B_h\in M_2(\mathcal D[[z]])$ with value $\operatorname{diag}(1,1/h)$ at $z=0$.
\concord{Unit powers and the order of multiplication follow \scite{149}{5--8}.}

%
\subsection{Exact masses in degree one}\label{w24:sec:mass}
We can see the divisibility used in the primitive without any infinite matrix calculation. For the mass of the first coefficient of $\log L_h$ put
\[
 F_h(Z)=[z]\log L_h(Z)=h^2 K(Z^h)-K(Z),\qquad
 \mu_h\longleftrightarrow F_h .
\]
This difference has no pole at $1$. In fact, writing $Z=e^v$ gives
\[
 K(e^v)=\frac{1}{e^v+e^{-v}-2}
        =v^{-2}-\frac{1}{12}+O(v^2),
 \qquad F_h(1)=-\frac{h^2-1}{12}.
\]
The variable $v$ in this calculation is formal over $\Q_p$.

\begin{proposition}[Mass on every shell]\label{w24:prop:mass}
For $p\nmid h$ and $\ell\ge0$ one has
\[
 \begin{aligned}
 \mu_h(p^\ell\Z_p)&=-p^\ell(h^2-1)/12,\\
 \mu_h(p^\ell\Z_p^\times)&=(p-1)p^\ell(h^2-1)/12 .
 \end{aligned}
\]
\end{proposition}
\begin{proof}
Write $n=p^\ell$. From the geometric identity for the roots of unity,
\[
 \frac1n\sum_{\xi^n=1}\frac1{\xi Z-1}=\frac1{Z^n-1}.
\]
Apply $-Z\,d/dZ$ to obtain the average of $K(\xi Z)$ as $nK(Z^n)$. Since raising roots to $h$ permutes them, the average of $F_h(\xi Z)$ is $n F_h(Z^n)$. Evaluate the regular expression at $Z=1$. This average is the mass on $n\Z_p$ by the restriction formula above. Subtract the mass on $pn\Z_p$ to get the shell. The numerator $h^2-1$ is divisible by eight for odd $h$ and by three for $3\nmid h$, so the displayed expressions are integral also at the primes dividing $12$.
\end{proof}

\begin{example}[The label three at the dyadic prime]
Put $t=\Delta(Z)$ temporarily. Since $\Psi_3(t)=t(t+3)^2$, the cancelled formula gives
\[
             F_3(Z)=-\frac{6+t}{(3+t)^2}.
\]
At $Z=1,-1$ its values are $-2/3,-2$. Thus the even and odd masses are $-4/3$ and $2/3$, respectively. The next two partitions are obtained by subtraction in Proposition~\ref{w24:prop:mass}.
\end{example}

\begin{figure}[htbp]\KAnchor{mass}
\centering
\begin{tikzpicture}[>=stealth,x=1cm,y=1cm,font=\small]
\node (z) at (0,0) {$\Z_2:\ -2/3$};
\node (a) at (4,1.25) {$\Z_2^\times:\ 2/3$};
\node (b) at (4,-.75) {$2\Z_2:\ -4/3$};
\node (c) at (8,.55) {$2\Z_2^\times:\ 4/3$};
\node (d) at (8,-1.9) {$4\Z_2:\ -8/3$};
\node (e) at (11.75,-.65) {$4\Z_2^\times:\ 8/3$};
\node (f) at (11.75,-2.9) {$8\Z_2:\ -16/3$};
\draw[->] (z)--(a);\draw[->] (z)--(b);
\draw[->] (b)--(c);\draw[->] (b)--(d);
\draw[->] (d)--(e);\draw[->] (d)--(f);
\end{tikzpicture}
\caption{A signed $2$-adic mass. Each parent is the sum of its two children. The lower branch tends to zero $2$-adically.}\label{w24:fig:mass}
\end{figure}

The total on a ball alone cannot bound every finer residue class in it, since finer masses may cancel. Lemma~\ref{w24:lem:measure} used the whole restricted series before passage to the total. This is why the explicit numbers in Figure~\KLink{mass} illustrate only one part of the integral argument.
%
\chap{A factorial bound and the prime return}{primepowers}
The comparison at $q^p$ requires a different summation. The missing modes fall in $p$ residue classes, and denominators occur at every $p$-power. The estimate below puts the factorial in the forward difference itself. This will give a convergence margin even when $p=2$.

\subsection{The degree of an inverse coefficient}
For integers $v\ge0$ define
\[
 c_j^*(v)=
 \begin{cases}
 [T^j]\bigl(1/[v]_{1+T}\bigr),&p\nmid v,\\
 0,&p\mid v .
 \end{cases}
\]
For $b\ge1$, let $\delta_{p,b}(j)$ be the least degree of an integer-valued polynomial over $\Q_p$ that represents this sequence on the nonnegative integers modulo $p^b$. Assign degree $-1$ to the zero sequence. Write $\nabla$ for the forward difference as in \cross{puncture}.

\begin{theorem}[Factorial cutoff]\label{w24:thm:factor}
For every prime $p$ and $j,n\ge0$,
\begin{equation}\label{w24:eq:cut}
 v_p\bigl(\nabla^n c_j^*(0)\bigr)
   \ \ge\ \max\left(0,v_p(n!)-\left\lfloor\frac{j}{p-1}\right\rfloor\right).
\end{equation}
Consequently, writing $D_{p,b}(j)=\max\{n\ge0:v_p(n!)<b+\lfloor j/(p-1)\rfloor\}$, one has
\[
 \delta_{p,b}(j)\le D_{p,b}(j)
 \le j+O_{p,b}(\log(j+2)),\qquad
 \limsup_{j\to\infty}\frac{\delta_{p,b}(j)}j=1 .
\]
The last two assertions are for fixed $p,b$.
\end{theorem}
\begin{proof}
Expand on the units about the constant coefficient $v$. Each contribution in degree $j$ is
\[
 (-1)^a v^{-1-a}\prod_{\nu=1}^{a}\binom{v}{j_\nu+1},
 \qquad j_\nu\ge1,\qquad \sum_{\nu=1}^a j_\nu=j .
\]
For $j=0$ take the empty product. For any precision $b$ choose an integer $e\ge b$ congruent to $-1-a$ modulo $p^{b-1}(p-1)$. On unit inputs $v^e$ gives the same factor modulo $p^b$ by the order of the unit group. On nonunits it gives zero, and the remaining binomial factors are integer-valued. Thus replacement by $v^e$ works on all inputs.

For any $r>0$, counting prime powers in the factorial gives
\[
 v_p(r!)=\sum_{i\ge1}\lfloor r/p^i\rfloor
       =\frac{r-s_p(r)}{p-1},
\]
where $s_p(r)$ is the sum of the base-$p$ digits. The second identity follows by summing the contribution of each digit. In particular $v_p((j_\nu+1)!)\le j_\nu/(p-1)$. The polynomial just obtained has ordinary coefficients with denominators costing at most $\lfloor j/(p-1)\rfloor$ powers of $p$, independently of $e$.

The $n$th difference of a monomial of degree $r$ evaluated at zero is divisible by $n!$. For $n>0$ the alternating binomial sum counts surjections from an $r$-element set to $n$ labels, and permutation of labels acts freely. The assertion for $n=0$ is immediate. By linearity this proves the lower bound for the representing polynomial. Since the precision $b$ was arbitrary, the same bound holds for the actual sequence, including the automatic bound zero from integrality.

Newton expansion at zero now truncates modulo $p^b$ at the indicated $D$. Indeed its coefficient of $\binom{v}{n}$ is the difference in \eqref{w24:eq:cut}. Write $M=b+\lfloor j/(p-1)\rfloor$. From $\lfloor D/p\rfloor<M$ we have $D<pM$. The digit formula gives $D\le (p-1)(M-1)+s_p(D)$, proving the estimate since $s_p(D)\le(p-1)(1+\log_p(D+1))$.

For sharpness of the leading term take $j=p^\ell-1$, $\ell\ge1$. In characteristic $p$,
\[
 [1+p^\ell]_{1+T}=1+T^{p^\ell-1}+T^{p^\ell}.
\]
Thus $c_j^*(1+p^\ell)-c_j^*(1)=-1$ modulo $p$. The operator $E^{p^\ell}-1$ equals $\nabla^{p^\ell}$ modulo $p$ on integral sequences. A polynomial of degree below $p^\ell$ has zero difference of that order. Hence $\delta_{p,b}(p^\ell-1)\ge p^\ell$ for every $b$, proving the limsup.
\end{proof}

%
\subsection{Exact degrees for sums of prime powers}
The difference used in the sharpness argument can be computed as a function of its starting index. This gives the least degree itself on a family where the factorial estimate need not give equality.

\begin{theorem}\label{w24:thm:exactdegree}
Let $1\le a<p$ and let $P_i=p^{\ell_i}$ with $\ell_i\ge1$, allowing repetitions. Put
\[
 N=\sum_{i=1}^a P_i,\qquad j=N-a,\qquad
 1\le r\le p-1,\quad r\equiv -a-1\pmod{p-1}.
\]
Then
\begin{equation}\label{w24:eq:exactdegree}
 \nabla^N c_j^*(v)\equiv(-1)^a a!\,v^r\pmod p
 \quad(v\ge0),\qquad \delta_{p,1}(j)=N+r .
\end{equation}
\end{theorem}
\begin{proof}
Over $\mathbb F_p$ one has $\nabla^N=\prod_i(E^{P_i}-1)$. At $p\mid v$ every term is zero. Otherwise put $B=[v]_{1+T}$, a unit, and use independent binary indices $b_i\in\{0,1\}$. In characteristic $p$,
\[
 [v+\textstyle\sum_i b_i P_i]_{1+T}
 =B+(1+T)^v\sum_{\varnothing\ne S\subseteq\{1,\ldots,a\}}
      T^{\sum_{i\in S}P_i-1}\prod_{i\in S}b_i .
\]
This follows by expanding $\prod_i(1+b_i T^{P_i})$. Take the reciprocal by a geometric expansion around $B$. The alternating sum over the binary indices kills precisely the monomials missing an index and gives one on each monomial containing all indices, even with repeated factors.

A set $S$ costs $\sum_{i\in S}(P_i-1)+|S|-1$ in degree. Covering all indices costs at least $j$ since $P_i-1>0$. Equality requires a partition into singletons. The $a!$ orders of those singletons give
$(-1)^a a! B(0)^{-a-1}$ at degree $j$. As $B(0)=v$, the stated residue represents this on the units and gives zero on the other inputs. The positive representative $r$ matters when the character on the units is trivial.

Now $\nabla^r v^r=r!$ and the next difference vanishes. Both factorials are nonzero modulo $p$. Hence the Newton coefficient at $N+r$ is nonzero and all higher ones are zero modulo $p$. Truncation gives the upper bound. Any representative of smaller degree has zero difference in that order, proving minimality.
\end{proof}

\begin{example}
For $p=2$, $j=7$ the exact degree is $8+1=9$, the last index before $v_2(10!)=8$. For $p=5$ and $j=24$, one has $N=25$ and $r=2$. Thus degree $27$ suffices and is necessary, although the factorial cutoff is $29$. Taking $P_1=5$ and $P_2=25$ gives $j=28$ and exact degree $31$.
\end{example}

%
\subsection{A second family with bounded degree}\label{w24:sec:degreefall}
The sharp upper slope of Theorem~\ref{w24:thm:factor} conceals a different subsequence. The drop at $j=27$ in Figure~\KLink{degreefall} suggests comparing $j=p^\ell+2$ to $j=3$. We can compute this comparison at every prime.

\begin{figure}[htbp]\KAnchor{degreefall}
\centering
\begin{tikzpicture}[x=.285cm,y=.118cm,>=stealth,font=\footnotesize]
\foreach \k in {10,20,30,40}{\draw[kg] (0,\k)--(40,\k);\node[left] at (0,\k) {$\k$};}
\draw[->] (0,0)--(42,0) node[right] {$j$};
\draw[->] (0,0)--(0,50) node[above] {degree};
\foreach \k in {0,4,8,12,16,20,24,28,32,36,40}{
 \draw (\k,0)--(\k,-.85);\node[below] at (\k,-.85) {$\k$};}
\draw[kc,dashed] (0,4)--(4,4)--(4,9)--(8,9)--(8,14)--(12,14)--(12,19)--(16,19)--(16,24)--(24,24)--(24,29)--(28,29)--(28,34)--(32,34)--(32,39)--(36,39)--(36,44)--(40,44)--(40,49);
\draw[kb] plot coordinates {
 (0,3) (1,4) (2,3) (3,3) (4,7) (5,7) (6,9) (7,3)
 (8,11) (9,11) (10,11) (11,9) (12,19) (13,19) (14,19) (15,19)
 (16,23) (17,19) (18,19) (19,19) (20,23) (21,23) (22,23) (23,23)
 (24,27) (25,27) (26,29) (27,3) (28,31) (29,31) (30,31) (31,29)
 (32,39) (33,39) (34,39) (35,39) (36,43) (37,39) (38,39) (39,39) (40,43)};
\foreach \i/\j in {0/3,1/4,2/3,3/3,4/7,5/7,6/9,7/3,8/11,9/11,10/11,11/9,12/19,13/19,14/19,15/19,16/23,17/19,18/19,19/19,20/23,21/23,22/23,23/23,24/27,25/27,26/29,27/3,28/31,29/31,30/31,31/29,32/39,33/39,34/39,35/39,36/43,37/39,38/39,39/39,40/43}
 {\fill[Kblue] (\i,\j) circle (1.45pt);}
\draw[->] (12,5) node[right] {$(7,3)$}--(7.4,3.2);
\draw[->] (31,6) node[right] {$(27,3)$}--(27.4,3.3);
\draw[kc,dashed] (3,45)--(6,45) node[right] {$D_{5,1}(j)$};
\draw[kb] (3,37)--(6,37);\fill[Kblue] (4.5,37) circle (1.5pt);\node[right] at (6,37) {$\delta_{5,1}(j)$};
\end{tikzpicture}
\caption{The least Newton degree modulo five for $0\le j\le40$ and its factorial cutoff. The segments between the dots guide the eye. At $j=27$ the gap between the two values is $26$.}\label{w24:fig:degreefall}
\end{figure}

\begin{theorem}[Reciprocal pairs of roots]\label{w24:thm:boundedfamily}
For every prime $p$, every $\ell\ge0$ and every integer $v\ge0$,
\begin{equation}\label{w24:eq:degreefall}
                  c_{p^\ell+2}^*(v)\equiv c_3^*(v)\pmod p.
\end{equation}
Consequently
\[
 \delta_{p,1}(p^\ell+2)=
 \begin{cases}
 5,&p=2\text{ or }3,\\
 p-2,&p\ge5.
 \end{cases}
\]
In particular the lower limit of $\delta_{p,1}(j)/j$ is zero for each fixed prime, whereas its upper limit is one.
\end{theorem}
\begin{proof}
Nonunit inputs give zero on both sides. For $p\nmid v$ put $P=p^\ell$. Over an algebraic closure of $\mathbb F_p$ the $v$th roots of unity are simple. With $X=1+T$ partial fractions give
\[
 \frac1{X^v-1}=\frac1v\sum_{\zeta^v=1}\frac{\zeta}{X-\zeta}.
\]
Indeed the residues are the reciprocals of $v\zeta^{v-1}$, and the difference is a polynomial vanishing at infinity. Multiply by $T$ and expand at $T=0$. The root $1$ contributes only to degree zero. For the other roots the coefficient at degree $P+2$ is the sum, divided by $v$, of
\[
                 A_P(\zeta)=\frac{\zeta}{(1-\zeta)^{P+2}} .
\]
The sign $(-1)^{P+1}$ equals one in the field, including in characteristic two. Pairing reciprocal roots gives
\begin{align*}
 A_P(\zeta)+A_P(\zeta^{-1})
    &=\frac{\zeta(1-\zeta^P)}{(1-\zeta)^{P+2}}
      =\frac{\zeta}{(1-\zeta)^2}.
\end{align*}
Here $(-1)^{P+2}=-1$ in the field and $1-\zeta^P=(1-\zeta)^P$. This expression is independent of $\ell$. In odd characteristic the possible fixed root $-1$ has contribution $-1/2^{P+2}=-1/8$ because $2^P=2$. In characteristic two there is no fixed root apart from the excluded root one. We have avoided division by two in the pairing. Comparing with $P=1$ proves \eqref{w24:eq:degreefall}.

On units direct inversion through the third coefficient gives
\[
             c_3^*(v)=\frac{v^{-1}-v}{24}.
\]
For clarity, writing $b_i=\binom v{i+1}$ the coefficient before simplification is $-b_3/v^2+2b_1 b_2/v^3-b_1^3/v^4$. For $p\ge5$ reduction gives the polynomial $(v^{p-2}-v)/24$ on all inputs, since it also vanishes on nonunits. Its difference of order $p-2$ is the nonzero constant $(p-2)!/24$, and the next is zero. This proves minimality.

At $p=2$ use Theorem~\ref{w24:thm:exactdegree} with the single power $4$ at $j=3$. At $p=3$ subtract the two rational formulas on units before reduction.
\[
 c_3^*(v+3)-c_3^*(v)
             =-\frac{1+1/(v(v+3))}{8}\equiv 2\pmod3 .
\]
On nonunits the difference vanishes. Consequently $\nabla^3 c_3^*(v)\equiv 2v^2$ on all inputs since $\nabla^3=E^3-1$ modulo three. Its next two differences end in a nonzero constant and one more gives zero. The least degree is five. Finally the convention $\delta\ge-1$ and the bounded subsequence give the asserted lower limit.
\end{proof}

\begin{remark}
This identity uses the reduction of a coefficient modulo the prime. It need not hold one precision higher. At $p=5$ and $v=2$ the reciprocal is $1/(2+T)$, and $c_7^*(2)-c_3^*(2)=15/256$ has valuation one. Thus a uniform claim modulo $p^2$ on the same indices is false.
\end{remark}

%
\subsection{What survives at higher precision}\label{w24:sec:higherdegree}
We return to the same indices $j=p^\ell+2$. Their bounded degree in Theorem~\ref{w24:thm:boundedfamily} disappears as soon as we retain a second digit. Write $\rho_p=\delta_{p,1}(3)$, so $\rho_2=\rho_3=5$ and $\rho_p=p-2$ for $p\ge5$.

\begin{theorem}[Degree at fixed precision]\label{w24:thm:fixedprecision}
Fix a prime $p$ and $b\ge2$. Put $P=p^\ell$. For odd $p$ and all sufficiently large $\ell$,
\begin{equation}\label{w24:eq:odddegree}
             \delta_{p,b}(P+2)=P-P/p^{b-1}+\rho_p .
\end{equation}
At two we have, for all sufficiently large $\ell$,
\[
             \delta_{2,b}(P+2)=P+\delta_{2,b-1}(3),\qquad \delta_{2,1}(3)=5 .
\]
In particular along these indices the limiting ratio of degree to index is $1-p^{1-b}$ for odd primes and $1$ for two.
\end{theorem}

The formula at odd primes comes from the first binomial coefficient in a reflection identity that survives at precision $b$. It reduces the computation to a long difference at precision one. The dyadic case requires a long difference at the original precision.

\begin{lemma}[Reflection]\label{w24:lem:reflectinverse}
For a unit input $v$ put $F_v(T)=1/[v]_{1+T}$, and put $F_v=0$ on the other inputs. For odd $j\ge3$ we have
\[
             2c_j^*=-\sum_{k=1}^{j-2}\binom{j-2}{k}c_{j-k}^* .
\]
\end{lemma}
\begin{proof}
On units use the reciprocal coordinate $1+T\mapsto(1+T)^{-1}$. Direct substitution gives
\[
           F_v(T)=(1+T)F_v\bigl(-T/(1+T)\bigr)-T .
\]
In degree $j\ge2$ a term of index $m\ge2$ on the right has multiplier
$(-1)^m\binom{1-m}{j-m}=(-1)^j\binom{j-2}{m-2}$.
The first two terms contribute nothing. Move the term $m=j$ to the left. On nonunits the coefficient identity is zero on both sides.
\end{proof}

\subsection{A long difference with a small coefficient}\label{w24:sec:blockdifference}
For a precision $s\ge1$ set $A_s=\Z/p^s\Z$. Brackets $[T^i]$ below may take coefficients of Laurent series over $A_s$. Let $D>1$ be a power of $p$ and $H$ a positive multiple of $p^{s-1}$. To a unit input $v$ associate $Z=(1+T)^v$. The rational function
\[
                 L_H(Z)=\left(Z\frac{d}{dZ}\right)^H\frac1{Z-1}
\]
has denominator dividing $(Z-1)^{H+1}$. We use the same letter $Z$ as an independent variable before substitution.

\begin{lemma}\label{w24:lem:longdiff}
Assume $D>H+2$. Then on unit inputs
\begin{equation}\label{w24:eq:longdiff}
        \nabla^{DH}c_{DH+2}^*(v)
                  \equiv [T^1] L_H\bigl((1+T)^v\bigr)\pmod{p^s}.
\end{equation}
On nonunits the left side vanishes modulo $p^s$. If $H\ge s$ and $p^{s-1}(p-1)\mid H$, then in $A_s$
\[
                        L_H(Z)=\frac1{Z-1}-\frac1{Z^p-1}.
\]
After substitution both denominators are invertible in $A_s((T))$.
\end{lemma}
\begin{proof}
In any commutative ring, congruence modulo $p$ becomes congruence modulo $p^s$ on raising both sides to $H$. This follows by taking successive $p$th powers and using the binomial formula. Thus for the shift $E$ we have
\[
           \nabla^{DH}\equiv(E^D-1)^H\pmod{p^s}
\]
by applying this observation to $(E-1)^D$ and $E^D-1$. The latter difference tests only inputs in the original residue class. This proves the assertion on nonunits.

For the unit calculation introduce the rational series
\[
 K_H(Z,X)=\sum_{k=0}^H(-1)^{H-k}\binom Hk
                          \frac1{Z(1+X)^k-1}.
\]
In its expansion in $X$, the coefficient of $X^a$ has denominator dividing $(Z-1)^{a+1}$, by geometric expansion at $X=0$. On the other hand expansion first at $Z=0$ gives
\[
                      K_H(Z,X)=-\sum_{m\ge0} Z^m((1+X)^m-1)^H .
\]
Thus the $X$-order is at least $H$ and its coefficient there is $L_H(Z)$. These statements hold in the rational coefficient ring because expansion at zero is injective on polynomials localized at $Z-1$. This argument remains valid modulo $p^s$.

Set $X_0=(1+T)^D-1$. Since $X_0\equiv T^D\bmod p$, in the expansion at $Z=0$ each $H$th power is unchanged modulo $p^s$ when $X_0$ is replaced by $T^D$. Coefficientwise injectivity therefore gives the same equality in $A_s[Z,(Z-1)^{-1}][[T]]$. To justify the next substitution, $D\ge p^s$ because $D$ is a power of $p$ exceeding $H\ge p^{s-1}$. The coefficient of $T$ in $X_0$ consequently vanishes in $A_s$. For either argument, after setting $Z=(1+T)^v$ successive powers of $X$ have order at least $2a$ and the corresponding poles cost at most $a+1$. The two expansions therefore specialize coefficientwise with only finitely many contributing terms at each order. Equivalently the geometric expansions converge in the Laurent series ring. This is why the calculation at $Z=0$ may be used near $Z=1$.

The desired difference of reciprocal series is $T K_H(Z,X_0)$ under this substitution. In $T K_H(Z,T^D)$, each $a>H$ contributes in order at least $a(D-1)$, which exceeds $DH+2$ by hypothesis. The term $a=H$ gives exactly \eqref{w24:eq:longdiff}.

Finally, under the two additional hypotheses, $m^H$ is one on units and zero on nonunits modulo $p^s$, by the order of the unit group and $H\ge s$. Summing $-\sum_{p\nmid m}Z^m$ proves the rational identity by clearing the denominators at $Z=0$. On substitution $Z-1$ has unit linear coefficient. The second denominator reduces to $(Z-1)^p$ modulo $p$, so its inverse lifts by a finite geometric series in the nilpotent ideal $(p)$ of $A_s((T))$.
\end{proof}

\begin{corollary}\label{w24:cor:longblock}
Under the hypotheses of Lemma~\ref{w24:lem:longdiff} with $H\ge s$ and $p^{s-1}(p-1)\mid H$, one has
\begin{equation}\label{w24:eq:smallblock}
             \nabla^{DH}c_{DH+2}^*\equiv 2(p-1)c_3^*\pmod{p^s}.
\end{equation}
\end{corollary}
\begin{proof}
For unit $v$ put $g_v(X)=(F_v(X)-1/v)/X$. Set $W=(1+T)^p-1$, so $Z^p=(1+W)^v$. In $A_s((T))$ we have
\[
              \frac1{Z^p-1}=\frac1{vW}+g_v(W).
\]
The inverse $1/W$ has \emph{only negative powers} of $T$. Indeed write $W=T^p(1+pB)$, where $B$ is a Laurent polynomial with strictly negative powers. Invert the parenthesis by the sum of the first $s$ geometric terms. The coefficient of $T$ in the regular part $g_v(W)$ is $p c_2^*(v)$. Subtracting this from $c_2^*(v)$ in the first fraction of Lemma~\ref{w24:lem:longdiff} gives $(1-p)c_2^*(v)$. Use reflection at three. Both sides vanish on the other inputs.
\end{proof}

\subsection{Proof of the degree formula at odd primes}
\begin{proof}[Proof of \eqref{w24:eq:odddegree}]
Take $\ell\ge b$ and write
\[
          D=p^{\ell-b+1},\qquad H=p^{b-1}-1,\qquad N=DH=P-D .
\]
We use the two sufficient bounds
\begin{equation}\label{w24:eq:degreeconditions}
       D>H+2,\qquad v_p(N!)\ge b+\left\lfloor\frac{P-2D+2}{p-1}\right\rfloor .
\end{equation}
They hold eventually since $s_p(N)=s_p(H)$ in the digit formula of Theorem~\ref{w24:thm:factor}, while $D$ tends to infinity.

The reflection identity and $c_2^*=-2c_3^*$ give
\[
      2c_{P+2}^*=2c_3^*-\sum_{k=1}^{P-1}\binom Pk c_{P+2-k}^* .
\]
For $0<k<P$ the binomial coefficient has valuation $\ell-v_p(k)$. Indeed $\binom Pk=(P/k)\binom{P-1}{k-1}$, and $(1+X)^{P-1}$ has alternating unit coefficients modulo $p$ by division of $1+X^P$ by $1+X$. Thus only multiples of $D$ survive. The first, $k=D$, has valuation $b-1$.

Apply $\nabla^N$. The second inequality in \eqref{w24:eq:degreeconditions} and Theorem~\ref{w24:thm:factor} kill the term $c_3^*$ and every term with $k\ge2D$ modulo $p^b$, at every starting index. Indeed all their Newton coefficients from $N$ onwards vanish at this precision. There remains
\[
           \nabla^N c_{P+2}^*
                  \equiv-\tfrac12\binom PD \nabla^N c_{N+2}^*
                       \pmod{p^b}.
\]
In the last difference only precision one is needed. Use Lemma~\ref{w24:lem:longdiff} with $s=1$. Its second fraction after substitution has only powers of $T^p$ in characteristic $p$. Its coefficient of $T^1$ is zero. The first fraction contributes $c_2^*=-2c_3^*$. This also holds for the zero extension. We obtain the identity of sequences
\begin{equation}\label{w24:eq:sharpjump}
                \nabla^N c_{P+2}^*\equiv\binom PD c_3^*\pmod{p^b}.
\end{equation}
The last nonzero Newton coefficient on the right occurs at $\rho_p$ by Theorem~\ref{w24:thm:boundedfamily}. Thus the last one on the original sequence occurs at $N+\rho_p$, as asserted.
\end{proof}

\begin{example}[The first two digits at five]\label{w24:ex:precisionfive}
For $P=125$, $b=2$ we have $D=25$, $H=4$, $N=100$ and $v_5(100!)=24$. The required lower bound in \eqref{w24:eq:degreeconditions} is $21$. Thus at the single index $j=127$ the least degree modulo five is $3$, while that modulo twenty-five is $103$. The table on the first $104$ inputs already witnesses the latter lower bound. Equation \eqref{w24:eq:sharpjump} excludes every subsequent coefficient.
\end{example}

\subsection{The exceptional prime two}
\begin{proof}[Completion of the proof of Theorem~\ref{w24:thm:fixedprecision}]
Set $H=2^{b-1}$ and $D=P/H$, taking $\ell$ so large that $D$ is a power of two greater than $H+2$. Lemma~\ref{w24:lem:longdiff} now applies at $s=b$ itself since $H\ge b$. By Corollary~\ref{w24:cor:longblock} we have the exact reduction
\[
          \nabla^P c_{P+2}^*\equiv2c_3^*\pmod{2^b}.
\]
The right side is nonzero since $c_3^*(3)=-1/9$ is a unit at two. Its last nonzero Newton coefficient is at $\delta_{2,b-1}(3)$. Shifting the difference order by $P$ gives the asserted exact degree. The two limiting ratios follow by division by $P+2$.
\end{proof}

For instance, for $b=2$ the degree is $P+5$ as soon as $P/2>4$. To compute the offset at an arbitrary precision it suffices to difference the short column $(v^{-1}-v)/24$ on odd inputs, extended by zero, through $D_{2,b-1}(3)$. There is also a check by a different expansion. At two write $Z^2-1=(Z-1)^2(1+2/(Z-1))$. For odd $v$, taking the coefficient of $T$ in the two fractions of Lemma~\ref{w24:lem:longdiff} gives
\begin{equation}\label{w24:eq:twocorrection}
      2c_3^*(v)\equiv c_2^*(v)-\sum_{i=0}^{b-1}(-2)^i[T^{3+i}]F_v(T)^{2+i}
           \pmod{2^b}.
\end{equation}
Both Laurent calculations take place after fixing the precision. Expanding the inverse at $T=0$ over $\Q_2$ first would introduce denominators in arbitrarily high powers of two.

Figure~\KLink{jump} holds $j$ fixed while we change the precision.
\begin{figure}[htbp]\KAnchor{jump}
\centering
\begin{tikzpicture}[x=.073cm,y=.89cm,>=stealth]
\foreach \i in {0,25,50,75,100,125}{
 \draw[kg] (\i,-.25)--(\i,2.45);
 \node[below] at (\i,-.25) {$\i$};}
\foreach \v/\j/\h in {1/3/2,2/103/1,3/123/0}{
 \node[anchor=east] at (-3,\h) {$5^{\v}$};
 \draw[line width=1.2pt] (0,\h)--(\j,\h);
 \fill (\j,\h) circle (2pt);
 \node[anchor=west] at (\j+1,\h) {$\j$};}
\draw[->] (0,-.25)--(135,-.25);
\end{tikzpicture}
\caption{Least degrees at $j=127$ for three moduli. The first two follow from the two families of theorems. For the third, the finite Newton calculation in Appendix~\ref{app:24:B} uses the factorial cutoff to certify the end of the table.}
\label{w24:fig:jump}
\end{figure}

\subsection{Separating the multiples of the prime}
Put $Q=q^p$ here, a formal variable determined by $q$. For $1\le i<p$ let
\[
 D_*(Z)=\prod_{a=1}^{p-1}(1-zK(q^a Z)),\qquad
 g_i(Z)=(\Delta(Z)-z)K(q^iZ)\prod_{a=1}^{i-1}(1-zK(q^aZ))
\]
and set $g_0=1$. Partitioning the indices of \eqref{w24:eq:cmode} gives
\begin{equation}\label{w24:eq:primefactor}
 c_{pn+i}(q,s,z)=c_n(Q,s,z)\,g_i(Q^ns)
     \prod_{a=0}^{n-1}D_*(Q^a s),\qquad 0\le i<p .
\end{equation}
For $i=0$ the final reciprocal is common. For $i>0$, multiplication of $K(Q^n s)$ by $\Delta(Q^n s)-z$ restores the missing factor $1-zK(Q^n s)$. If $n=0$, the same identity follows directly from $c_0=1$. We will sum the complete blocks in this product by constructing $J$ with
\[
 J(QZ)-J(Z)=\log D_*(Z),\qquad J(1)=0 .
\]

\subsection{A ring for the summation}
Write $Z=1+V$ and choose any $1<\lambda<p$. Work first modulo $p^b$. For a series $\sum a_jV^j$ with coefficients in $(\Z/p^b)((u))$, require
$\operatorname{ord}_u a_j+\lambda j\to+\infty$ and use the infimum of these quantities as its order. The order of a product is at least the sum of the orders. Cauchy sequences converge by coefficientwise completeness and the uniform bound on tails obtained by comparison with a fixed sufficiently late term.

The substitution $Z\mapsto QZ$ is continuous. Modulo $p$, $Q-1=u^p$, so $(Q-1)+QV$ has order at least $\lambda$. Lift the terms of order at least $\lambda$ and write the rest as $p$ times a series of bounded order. In any power only $b-1$ factors from the latter summand can survive. Thus the loss in order from the characteristic-$p$ estimate is bounded independently of the power. More generally if a unit has reduction of order $a$ and an inverse of order $-a$ modulo $p$, lift both and correct the product by a finite geometric sum in a multiple of $p$. Its positive and negative powers have the corresponding linear lower bounds with losses bounded at this precision. These estimates also hold at $V=0$ for the scalar units used below.

\subsection{A primitive for each omitted residue class}
Fix $1\le i<p$ and $m\ge1$. At the origin in the independent variable $Y$ one has
\[
 K(Y)^m=\sum_{a\ge1}P_m(a)Y^a,\qquad
 P_m(a)=\binom{a+m-1}{2m-1}.
\]
The numerator of this polynomial contains $a$, so $P_m(p^\ell v)$ is divisible by $p^{\max(0,\ell-C_m)}$ for $C_m=v_p((2m-1)!)$. At precision $b$ define
\[
 F_{\ell,j}(Y)=\sum_{v\ge1}P_m(p^\ell v)c_j^*(v)Y^v.
\]
This is a rational generating function with pole order at most $D_{p,b}(j)+2m$ at $1$. Indeed the polynomial representative of Theorem~\ref{w24:thm:factor} times $P_m$ has degree at most $D_{p,b}(j)+2m-1$. Applying the generating series identity for the Newton basis gives the bound. Equivalently multiply the series by the indicated power of $1-Y$ and take the finitely many nonzero coefficients. This operation shows independence of the polynomial representative and preserves the common divisibility of the coefficients. In particular only $\ell<b+C_m$ contribute.

Put $Q_\ell=q^{p^{\ell+1}}$ and $Y_\ell=(q^i Z)^{p^\ell}$. Form
\begin{equation}\label{w24:eq:primitive}
 B_{m,i}(Z)=\sum_{\ell\ge0}\sum_{j\ge0}(Q_\ell-1)^{j-1}
   \bigl(F_{\ell,j}(Y_\ell)-F_{\ell,j}(q^{i p^\ell})\bigr).
\end{equation}
The exponent $-1$ at $j=0$ uses a Laurent unit. Modulo $p$ the constant part of $1-Y_\ell$ has $u$-order $p^\ell$ since $p\nmid i$. The remaining part has order at least $\lambda p^\ell$. Thus $1-Y_\ell$ has inverse of order $-p^\ell$ by a geometric series. Since the order of $Q_\ell-1$ modulo $p$ is $p^{\ell+1}$, the lower bound for a summand at fixed $b,\ell,m$ is
\[
 p^\ell\bigl(pj-D_{p,b}(j)\bigr)-O_{p,b,\ell,m}(1).
\]
It tends to infinity even at $p=2$. This proves convergence. The rational functions reduce compatibly since they are identified by their expansions at the origin before evaluation.

\begin{lemma}\label{w24:lem:prim}
The primitive satisfies $B_{m,i}(1)=0$ and
\[
 B_{m,i}(QZ)-B_{m,i}(Z)=K(q^iZ)^m .
\]
\end{lemma}
\begin{proof}
For an independent formal $T$ and a fixed shell, the difference of
$\sum_{j\ge0}T^{j-1}F_{\ell,j}(Y)$ under $Y\mapsto(1+T)Y$ is exactly
\[
 \sum_{v\ge1,\ p\nmid v}P_m(p^\ell v)Y^v .
\]
At the origin each unit coefficient uses the identity
$((1+T)^v-1)\sum_j c_j^*(v)T^{j-1}=1$. This is an identity of rational functions of $Y$ at each $T$ degree, since the denominators have constant term one. Substituting $T=Q_\ell-1$, $Y=Y_\ell$ is legitimate. An additional Taylor degree $a$ in a denominator $(1-(1+T)Y)^{-r}$ costs at most $a$ extra powers of $(1-Y)^{-1}$ and gains $a p^{\ell+1}$ in order up to a bounded loss. Thus the double expansion converges. Summing the right sides over the finitely many surviving shells partitions all positive exponents of $K(Y)^m$ by $p$-valuation before evaluation at $Y=q^iZ$. The initial subtraction in \eqref{w24:eq:primitive} fixes the value at $1$.
\end{proof}
In particular, an infinite series in powers of $q^iZ$ at the origin has never been evaluated as a convergent series near $1$.

\subsection{From the primitive to a matrix}
Take $J=-\sum_{m\ge1}(z^m/m)\sum_{i=1}^{p-1}B_{m,i}$ and $H=\exp J$. At each finite degree in $z$ a fixed power of $p$ clears the denominators. Lemma~\ref{w24:lem:prim} gives $H(QZ)=D_*(Z)H(Z)$ and $H(1)=1$. As in \eqref{w24:eq:dh},
\[
 d_F=H'(1)=\lim_{\ell\to\infty}
 \frac{\prod_{a=0}^{p^\ell-1}D_*(Q^a)-1}{Q^{p^\ell}-1}
 \ \in L[[z]] .
\]
Here the weighted estimate justifies taking the derivative by difference quotients. At each precision, once $\operatorname{ord}_u(Q^{p^\ell}-1)$ exceeds $2\lambda$, the tail after division starting with degree two has order tending to infinity. The finite quotients are integral because their denominators are Laurent units. The constant coefficient of $d_F$ in $z$ vanishes.

On rows in $y$ put $\mathcal T b(y)=b(Qy)A(z,y)$ and $e=(1,0)$. Define $B_F$ by the two rows
\begin{equation}\label{w24:eq:primerows}
 \begin{aligned}
 &\sum_{i=0}^{p-1} x^i\big[(g_i H)(\mathcal T)e\big]_{y=x^p},\\
 &\sum_{i=0}^{p-1} x^i\big[((1-q^{-i}Z^{-1})g_i H)(\mathcal T)e\big]_{y=x^p}.
 \end{aligned}
\end{equation}
Each function is evaluated by its expansion at $Z=1$. At fixed $z$ degree the operator $(\mathcal T-I)^j$ on regular rows gains at least $pj-O(1)$ in $u$-order at every fixed precision. Indeed split $\mathcal T-I$ into shift minus identity and the shifted row multiplied by $A-I$. Only boundedly many weight-raising factors survive, regardless of order. Every pure shift difference contributes a factor $Q-1$ on the regular chart, by substitution first on polynomials in $1/(1-y)$ and then by completion. The preceding power estimate gives the asserted bound. Since $\lambda<p$, the operator series converge.

For $i>0$ the factor $\Delta(\mathcal T)-z$ applied to $e$ vanishes at $y=\infty$. There the shift fixes the point and $A(z,\infty)$ has determinant one and trace $2+z$. Its quadratic identity proves the assertion. Every other function of this operator preserves vanishing at that point. Thus the corresponding row has a factor $1/(1-y)$. After substitution, $x^i/(1-x^p)$ is in the chart because it equals $(w-1)^i w^{p-i}/(w^p-(w-1)^p)$, whose denominator is $1$ modulo $p$. This addresses the apparent pole of $x^i$. The $i=0$ term already belongs to the chart after the fixed scalar denominator is cleared.

Multiplication by $S_Q(z,x^p)v(s)$ converts the operator at mode $n$ to multiplication by $Q^n s$. Equation \eqref{w24:eq:primefactor} and the product rule for $H$ give
\[
 B_F S_Q(z,x^p)=S_q(z,x)
   \begin{pmatrix}1&d_F\\0&1\end{pmatrix}.
\]
The lower row supplies $1-(q^i Q^n s)^{-1}$ at mode $pn+i$. By the integral derivative and mode detection, $B_F$ is integral in $\mathcal D[[z]]$, exactly as in \eqref{w24:eq:Bh}. The constant in $z$ is $I$. Using Lemma~\ref{w24:lem:fund} now proves
\begin{equation}\label{w24:eq:primestep}
 A(z,x)B_F(z,x)=B_F(z,qx)A(z,x^p).
\end{equation}
\concord{The prime return follows \scite{149}{9--12}. The factorial cutoff and its sharp upper slope replace the earlier linear estimate in the convergence proof.}
%
\chap{Composition and the first band}{compatibility}
We now compare the solutions of \eqref{w24:eq:unitstep} and \eqref{w24:eq:primestep}. The normalization used below concerns a power series in $z$. A condition on the constant term of that series would leave arbitrary scalar factors.

\begin{proposition}[Uniqueness in compatible orders]\label{w24:prop:composition}
Let $h$ be a positive integer prime to $p$ and let $e=1$ or $p$. There is at most one matrix $B\in M_2(\mathcal D[[z]])$ with
\[
 A^{(h)}(z,x) B(z,x)= B(z,q^h x) A(\Psi_h(z),x^e),
 \qquad B_{00}(z,0)=1 ,
\]
provided one such matrix is invertible. The comparisons of the preceding two sections satisfy
\begin{equation}\label{w24:eq:composite}
\begin{aligned}
 B_{hj}(q,z,x)&=B_h(q,z,x)B_j(q^h,\Psi_h(z),x),\\
 B_h(q,z,x)B_F(q^h,\Psi_h(z),x)
    &=B_F(q,z,x)B_h(q^p,z,x^p).
\end{aligned}
\end{equation}
Here the first argument records the base parameter previously suppressed, and $p\nmid j$.
\end{proposition}
\begin{proof}
At zero $C^h B=B C$ forces $B(z,0)$ to be upper triangular with diagonal $(1,1/h)$. Let $K$ be the inverse of the invertible solution times a second solution. Put $r=\Psi_h(z)$, $\tau x=q^h x$, $a=he$, and $S=S_{q^a}(r,x^e)$. Cancelling the target step gives
\[
 (\tau K) A(r,x^e)= A(r,x^e)K,\qquad
 \tau(S^{-1}KS)=C(S^{-1}KS)C^{-1}.
\]
This calculation is made in formal spatial modes. Conjugation by $C$ is unipotent since left multiplication by $C$ and right multiplication by $C^{-1}$ are commuting unipotents. On mode $n>0$, the difference of $q^{hn}$ and this conjugation is invertible by a finite geometric sum, since $q^{hn}-1$ is a Laurent unit. Only the zero mode survives. Therefore
\[
 K=I+b(z)S e_{01}S^{-1},\qquad b(z)\in L[[z]] .
\]
If $b_m=[z^m]b$ is its first nonzero coefficient, then for $k>0$
\[
 [z^{m+1}x^{ek}] K_{00}=\frac{b_m h^2}{q^{ak}-1}.
\]
Indeed $S$ is identity at $z=0$ and the first diagonal entry of the first commutator is the negative of the lower left entry of $[z]S$. The order calculation in Lemma~\ref{w24:lem:modes} contradicts a common Laurent bound at the first precision detecting $b_m$, by taking $k$ through powers of $p$. Hence $K=I$. The proof tests an entry using the next degree. It gives no such assertion for the last undetermined entry of a single truncated system.

For the first formula in \eqref{w24:eq:composite}, iterate \eqref{w24:eq:unitstep} for $j$ successive blocks of $h$ steps. The intermediate comparison at the end of one block is the one at the start of the next. The source step is consequently the $j$-fold step at $q^h$ with parameter $\Psi_h(z)$. Apply \eqref{w24:eq:unitstep} again and use $\Psi_j\circ\Psi_h=\Psi_{hj}$. For the second formula, on the left apply \eqref{w24:eq:primestep} at $q^h$ after the unit comparison. On the right iterate \eqref{w24:eq:primestep} through $h$ steps, observing $(qx)^p=q^p x^p$, then apply \eqref{w24:eq:unitstep} at $q^p$. Both products give the same problem with $e=p$. All the products have the required normalization. They are invertible since the matrices at $z=0$ are invertible. Uniqueness proves both identities, and similarly $B_1=I$.
\end{proof}

\subsection{Restoring the graded frames}
In the row basis of \S\ref{w24:sec:recurrence}, define the stripped matrices $W_h^\flat$ and $G^\flat$ on basis rows $F$ by
\[
 F(z)\longmapsto (F B_h)(\psi_h(z)),\qquad
 F(z)\longmapsto F(z) B_F(z,x),
\]
respectively. These rules specify matrix entries. The substitution of $\psi_h$ follows the multiplication, so the step at $\Psi_h(z)$ becomes the ordinary source step. The leading coefficient $h^{-2}$ of $\psi_h$ and the two diagonal values $1,1/h$ give $h^{-i}$ in weight $i$. The prime comparison has diagonal one. In each case the two by two value at $z=0$ has zero lower left entry, so no weight decreases. Composing two row rules substitutes $\psi_h(\psi_j(z))$ in the first factor and $\psi_j(z)$ in the second. These are the two arguments of the first formula of \eqref{w24:eq:composite} after substituting $\psi_{hj}(z)$. Thus the identities of that proposition and the two step equations give precisely \eqref{w24:eq:squares} in the stripped frames.

For the finite initial rows write $A^\flat$ for the matrix of the original two-state step. Reverse the diagonal change of \cross{puncture}, obtaining
\[
\begin{aligned}
 A&=D(u)^{-1}A^\flat D(u),&
 G&=D(u)^{-1}G^\flat D(Pu),\\
 W_h&=D(u)^{-1}W_h^\flat D(hR_hu).
\end{aligned}
\]
In particular, the prescribed diagonal entries have been restored. The adjacent entries of $A$ are $u$ and $uf$.

\begin{lemma}\label{w24:lem:firstband}
On the first band the matrices are regular, including the required row factors for $G$.
\end{lemma}
\begin{proof}
In \eqref{w24:eq:Bh} and its prime counterpart, $d_h$ and $d_F$ have zero constant in $z$. The weight-one upper entry at $X$ therefore vanishes in both comparisons. At $Y$ use the lower left coefficient of the fundamental series in \cross{puncture}. For row $i$ and spatial mode $k>0$ the result is
\begin{equation}\label{w24:eq:firstband}
 \begin{aligned}
 {}[x^k](G_{i,i+1}/P^i)&=-\frac{Pu}{q^k-1}\,\mathbf1_{p\nmid k},\\
 {}[x^k](W_{h;i,i+1}/R_h^i)&=-R_h u
 \left(\frac1{q^k-1}-\frac{h}{q^{hk}-1}\right).
 \end{aligned}
\end{equation}
For the first identity the source cancels precisely the modes divisible by $p$. For the second, the lower left entry before row substitution is
$-1/(q^k-1)+h/(q^{hk}-1)$, using $[z]\Psi_h=h^2$ and the second diagonal $1/h$. Row $i=2a+1$ contributes $h^{-2a-2}$ in this entry under substitution. The restored source factor cancels this power. The actual constant modes are zero.

On the units $u/(q^k-1)$ is a continuous regular function of $k$ by binomial expansion. The units form an open and closed subset. For the winding, write the difference in parentheses as
\[
 \left.\frac{[h]_Z-h}{(Z-1)[h]_Z}\right|_{Z=q^k}.
\]
The numerator is divisible by $Z-1$ and $[h]_Z$ has unit value at $1$. This is continuous and regular on all $k\in\Z_p$. Lemma~\ref{w24:lem:continuity} proves both assertions.
\end{proof}
\concord{The composition argument and the adjacent coefficients follow \scite{149}{2--3, 18}.}

%
\subsection{An integral model through the second band}\label{w24:sec:secondband}
We carry out the construction entirely in matrices of size three for $XY$. This also illustrates how a pole in the fundamental series can disappear in a comparison. Write $u=q-1$, $s=q^p-1=uP$, $R=R_h$. For this subsection $K(Z)=Z/(Z-1)^2$ as in \cross{puncture}. Consider the following four positive-mode functions, with actual constant modes zero. Put $Z=q^k$ in the right column.
\begin{equation}\label{w24:eq:fourfunctions}
\begin{array}{c|l}
\text{function}&\text{coefficient at }x^k,\ k>0\\ \hline
g &-s\,\mathbf1_{p\nmid k}/(Z-1)\\
b &-s^2\mathbf1_{p\nmid k}K(Z)\\
w &-Ru\big((Z-1)^{-1}-h(Z^h-1)^{-1}\big)\\
c &-(Ru)^2\big(K(Z)-h^2K(Z^h)\big).
\end{array}
\end{equation}

\begin{proposition}\label{w24:prop:secondband}
For the word $XY$ the matrices in the restored frames can be taken to be
\begin{equation}\label{w24:eq:threematrices}
 \begin{aligned}
 A&=\begin{pmatrix}1&u&u^2 f\\0&1&uf\\0&0&1\end{pmatrix},
 &
 G&=\begin{pmatrix}1&0&b\\0&P&Pg\\0&0&P^2\end{pmatrix},
 &
 W_h&=\begin{pmatrix}1&0&c\\0&R&Rw\\0&0&R^2\end{pmatrix}.
 \end{aligned}
\end{equation}
All entries are regular on $U$. No further change of splitting is needed for this three-grade system.
\end{proposition}
\begin{proof}
Lemma~\ref{w24:lem:firstband} gives $g,w$ and the two zero entries. For the other two, take the first column of the fundamental matrix in \eqref{w24:eq:cmode}, that is, set the dual parameter to one. For $k>0$ its first entry at degree one in $z$ is $-K(q^k)$. In the prime comparison the corresponding source term has spatial argument $x^p$ and cancels exactly the multiples of $p$. The unit comparison subtracts the source term with coefficient $[z]\Psi_h=h^2$. The upper off-diagonal derivatives of the comparison constants contribute nothing here because they have zero constant in $z$ and would multiply a lower left entry of order at least one. The row substitution contributes $h^{-2}$ to the unit comparison. Restoring the diagonal frames gives exactly the formulas for $b,c$ in \eqref{w24:eq:fourfunctions}. Their zero modes follow from the normalization at $x=0$. Proposition~\ref{w24:prop:composition} therefore gives all the squares on the puncture.

For the prime entry, on the units we have $s^2K(q^k)=P^2q^k/[k]_q^2$. The denominator is a unit and varies continuously on $\Z_p^\times$. Extension by zero on $p\Z_p$ is continuous. For the other entry use
\[
 K(Z)-h^2K(Z^h)
     =\frac{Z[h]_Z^2-h^2 Z^h}{(Z-1)^2[h]_Z^2}.
\]
The numerator has value zero at one. Its derivative there is
$h^2+2h\binom h2-h^3=0$. Monic division gives a polynomial after removing $(Z-1)^2$, and the remaining denominator is a unit at one. Hence the sequence in $k$ extends continuously and regularly. Apply Lemma~\ref{w24:lem:continuity}. The identities on the puncture descend by injectivity. The row factors are visible in \eqref{w24:eq:threematrices}.
\end{proof}

\begin{figure}[htbp]\KAnchor{frobsquare}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth]
\node (a) at (0,0) {$E(q^p,x^p)$};
\node (b) at (6.8,0) {$E(q,x)$};
\node (c) at (0,-2.3) {$E(q^p,q^p x^p)$};
\node (d) at (6.8,-2.3) {$E(q,qx)$};
\draw[->] (a)--node[above] {$G(q,x)$} (b);
\draw[->] (a)--node[left] {$\varphi A$} (c);
\draw[->] (b)--node[right] {$A$} (d);
\draw[->] (c)--node[below] {$G(q,qx)$} (d);
\end{tikzpicture}
\caption{The step and prime comparison on the three grades. The two routes give $AG$ and $(\sigma G)\varphi A$. The upper right entry includes a contribution from row one.}\label{w24:fig:frobsquare}
\end{figure}

We check the corner of Figure~\KLink{frobsquare} directly. Comparing the $(0,2)$ entries gives
\[
         (\sigma-1)b=s g+s^2(f(x)-f(x^p)).
\]
For $p\mid k$ both sides vanish at mode $k>0$. Otherwise the right coefficient is
$-s^2/(Z-1)-s^2=-s^2 Z/(Z-1)$, exactly $(Z-1)[x^k]b$. The product $s g$ is indispensable. Solving the highest entry as if it were a first-band extension would omit this term.

\begin{example}[A dyadic return with an odd winding]\label{w24:ex:dyadicmatrix}
Take $p=2,h=3$. Then $P=2+u$ and $R=1+u+u^2/3$. In the first three modes we obtain
\[
\begin{array}{c|ccc}
 k&1&2&3\\ \hline
 {}[x^k]g&-P&0&-P/[3]_q\\
 {}[x^k]b&-P^2q&0&-P^2q^3/[3]_q^2
\end{array}
\]
For $k=1$ the unit comparison simplifies to
\[
 [x]w=1-R,\qquad [x]c=q^3-R^2 q .
\]
In particular the second expression is $-2u^2/3+O(u^3)$. The identity
\[
 P^2G^{-1}=
             \begin{pmatrix}P^2&0&-b\\0&P&-g\\0&0&1\end{pmatrix}
\]
is verified by multiplying on both sides. It provides a representative of the inverse numerator before any specialization at $P=0$.
\end{example}
%
\chap{The regular lattice}{lattice}
The preceding calculation is enough to start an induction. We give the argument for general triangular systems, since neither the two-state recurrence nor the letters enter after the first band.

\begin{theorem}[Extension from the puncture]\label{w24:thm:regular}
Use the rings of \cross{puncture}. Take finite free upper block triangular systems over $\mathcal D$ in strictly increasing nonnegative weights with prescribed graded actions and all the identities \eqref{w24:eq:squares}. Multiplicities are allowed, with the indicated scalars on each block. Use all positive unit labels. Suppose each entry in weight difference one has a regular representative with its Frobenius row factor by a change inducing identity on the grades. Such changes can be made simultaneously by lifting their block entries.

Then a change inducing identity on the grades carries the system to one over $U$ with Frobenius row factors. Every intertwining map between regular models on the puncture extends uniquely. In particular the extension is unique with its punctured identification. On the scalar base the conclusion holds with the point and its equations omitted.
\end{theorem}

\subsection{Laurent principal parts as continuous functions}
For $y\in L$ let
\[
       \mathsf R y(n)=[u^{-1}]y(u)(1+u)^{n-1},\qquad n\in\mathbb Z_p .
\]
Modulo any $p^b$ this reads finitely many terms. It identifies $L/B$ with $C(\mathbb Z_p,\mathbb Z_p)$ since $u^{-a-1}$ gives $\binom{n-1}a$. Indeed modulo $p^b$ each continuous function has a period $p^r$ and Newton expansion of degree less than $bp^r$ by the forward difference argument of Lemma~\ref{w24:lem:continuity}. Evaluate at successive $n=1,2,\ldots$ for uniqueness. Lift compatibly. Thus infinite negative tails with coefficients tending to zero $p$-adically are allowed.

Apply this transform separately at each spatial mode $k$. A family of principal parts comes from $\mathcal D$ exactly when its functions $F_k(n)$ have an independent continuous constant mode $F_0(n)$ and a jointly continuous extension $F^+(k,n)$ for positive modes to $\mathbb Z_p^2$. Indeed the finitely many negative coefficients per precision give this necessity by Lemma~\ref{w24:lem:continuity}. Conversely joint continuity gives a uniform period in both arguments at each precision, hence a uniform Newton bound and periodic coefficient sequences in the first argument. Use Lemma~\ref{w24:lem:continuity} on the negative terms alone. This produces a lift. In particular one must distinguish $F_0$ from $F^+(0,\cdot)$.

Denote the transform of $y$ by $F$ and use $h$ a positive unit integer.
\begin{equation}\label{w24:eq:ds18}
 \begin{array}{c|l}
   \text{input}&\text{output at }(k,n)\\ \hline
   \sigma y & F_k(n+k)\\
   \gamma_h y & h^{-1} F_k(n/h)\\
   \varphi y & \mathbf1_{p\mid k,\ p\mid n}F_{k/p}(n/p).
 \end{array}
\end{equation}
Use $0/p=0$ for the actual constant mode. The first rule is immediate, the second is the ordinary formal residue substitution with invertible derivative (check on finite principal parts and pass to limits). For the third, on $u^{-a-1}$ and positive integer $n$ compute the coefficient of $q^{-1}$ at infinity of
$q^{n-1}(q^p-1)^{-a-1}$. It is zero unless $p\mid n$, and otherwise is $\binom{n/p-1}a$. This is the desired coefficient because modulo each $p^b$ the Laurent inverse is a finite expansion about $u^p$ and the coefficient of power $-1$ at infinity is unchanged by $q=1+u$. The expansion is finite in negative $u$ powers at that precision since $(q^p-1)-u^p$ is divisible by $p$. The rule extends by continuity. The derivative of this substitution is a nonunit at the origin, so the preceding unit substitution argument would be inapplicable.

In the scalar case ignore $k$. In either case
\begin{equation}\label{w24:eq:ds19}
 \begin{split}
  u^{-d}U &\longleftrightarrow \text{polynomials of degree below }d,\\
  (q^p-1)^{-d}U &\longleftrightarrow
           \text{polynomials of degree below }d\text{ on each class modulo }p
 \end{split}
\end{equation}
under the transform, with integral values and the same continuity of the families. In the second line use $q^a\varphi(u^{-j})$ on the scalar variable only, $0\le a<p,\ 1\le j\le d$. Their functions on $n\equiv-a$ are the Newton basis in $(n+a)/p-1$ there and zero elsewhere. The coefficients are integral by finite differences and continuous in the other variable. Conversely division by the monic distinguished $(q^p-1)^d$ reduces an arbitrary numerator to a polynomial of degree below $pd$, by successive division modulo powers of $p$ and completion (equivalently use $u^{pd}$ modulo $p$). The displayed $pd$ numerators $q^a(q^p-1)^{d-j}$ span these polynomials by triangular leading terms. This also proves the criterion with spatial coefficients. The transform detects membership because its kernel is regular. For $d=0$ the image is zero.

\subsection{The degree lost in the winding square}

Induct on the upper triangular bands. Fix an entry with row weight $r$, column weight $r+d$, $d>1$. Shorter entries are regular with the required row factors. Write $a$ for its step, $P^r g$ for its Frobenius, $b_h$ for its winding, and set
\[
    s=s_0=q^p-1=Pu,\quad R=R_h=[h]_q/h,\quad
    \widetilde g=g/s^d,\quad \widetilde a=a/u^d,\quad
    v_h=b_h/(R^{r+d} u^d).
\]
The two relevant equations on $\mathcal D$ are
\begin{equation}\label{w24:eq:ds20}
 \begin{split}
  (\sigma-1)\widetilde g+(\varphi-1)\widetilde a
                                      &\in s^{-d}U,\\
  (1-h^d\gamma_h)\widetilde g+(\varphi-1)v_h
                                      &\in s^{1-d}U .
 \end{split}
\end{equation}
The stronger power in the second line is important. For the first line expand $AG=(\sigma G)\varphi A$, cancel $P^r$ and divide by $s^d$. Every shorter product is regular before this last division. For the second line expand $G\varphi W_h=W_h\gamma_h G$, divide by $P^r(\varphi R)^{r+d}s^d$ and use $P\varphi R=R\gamma_h P$. This gives the displayed four terms. On shorter intervals every off-diagonal winding vanishes at $u=0$ as follows. At $u=0$ one has $R_h=1$, $P=p$ and $\gamma_h$ is the identity. Induct on the shorter intervals in $G\varphi W_h=W_h\gamma_hG$. The two outer Frobenius entries cancel each other. After cancelling the row power of $p$, the specialized winding entry $b$ in gap $j>0$ satisfies $b(x^p)=p^j b(x)$. Its constant coefficient vanishes since $1-p^j$ is a unit. The coefficients at positive indices prime to $p$ vanish by torsion freeness, and induction on divisibility by $p$ eliminates every other index. Expansion at zero is injective by Lemma~\ref{w24:lem:continuity}. On the scalar base only the constant is needed.

In a left-hand shorter product its pullback thus contributes $s$. In a right-hand shorter product the winding contributes $u$ and the intermediate Frobenius row contributes at least one extra $\gamma_h P$, associate to $P$. Thus the error has a factor $s$ before the last division. The same argument applies to blocks. Omitting this gain would allow a logarithmic error at the resonant degree.

Let $F=\mathsf R\widetilde g$. Write $f_k(n)=F_k(n)-F_k(0)$. Subtracting these constants changes the first transformed equation by zero and the second only by a constant on each mode. This is permitted since $d>1$. Define
\begin{equation}\label{w24:eq:ds21}
                    S_k(n)=\sum_{j\ge0} f_{p^j k}(p^j n).
\end{equation}
The sum converges uniformly modulo every power in the strong sense that all sufficiently late terms vanish at that precision. This follows from joint continuity and $f_k(0)=0$, separately for the constant mode. The result has the same continuity. In the scalar case use $k=0$.

\subsection{Two equations on primitive pairs}

Call a pair primitive here if $k$ or $n$ is a $p$-adic unit. For fixed $k$ we need only the corresponding residue classes of $n$. On those classes \eqref{w24:eq:ds18}--\eqref{w24:eq:ds20} imply
\begin{equation}\label{w24:eq:ds22}
 \begin{split}
     S_k(n)-h^{d-1} S_k(n/h)&=\text{a polynomial of degree }\le d-2,\\
     S_k(n+k)-S_k(n)&=\text{a polynomial of degree }\le d-1 .
 \end{split}
\end{equation}
Each polynomial is allowed to depend on the residue class, on $k$, and in the first line on $h$. Only the second line uses the point. To prove this, sum the transformed equations along $(p^j k,p^j n)$ for $0\le j\le L$. For a transformed function $V$ the terms for $(\varphi-1)V$ telescope to $-V_{p^L k}(p^L n)$ since the initial pair has no predecessor. As $L$ grows this tends to a constant in $n$ by continuity, using the appropriate branch at zero. The other left terms give \eqref{w24:eq:ds22}, including the weight $h^{d-1}$ by \eqref{w24:eq:ds18}. By \eqref{w24:eq:ds19} all partial sums of the errors are polynomials of the stated degree on each such class, since scaling by $p^j$ stays in a single class for $j>0$. Bounded-degree polynomials form a closed space for uniform convergence on a class by interpolation at distinct points over $\mathbb Q_p$. This proves \eqref{w24:eq:ds22} without interchanging divergent sums of constant terms.

Take $m=d-1>0$. On each unit residue class choose $H>1$ congruent to 1 modulo $p$. Subtract a polynomial of degree $<m$ from $S_k$ to solve the first equation of \eqref{w24:eq:ds22} for $H$ with zero right hand side. This uses the multipliers $1-H^{m-i}\ne0$ on $n^i$ for $i<m$. The remainder divided by $n^m$ is continuous and invariant under $H$. For odd $p$ take $H=1+p$, whose powers are dense in $1+p\mathbb Z_p$ since $v_p((1+p)^{p^j}-1)=j+1$. Indeed raising $1+a$ to $p$ raises $v_p(a)$ by one when $v_p(a)\ge1$ for odd $p$, by isolating $pa$ in the expansion. Thus the powers generate every finite quotient. The remainder is a multiple of $n^m$ on each unit class. At $2$ take $H=5$. Successive squaring raises valuation by one starting at $v_2(5-1)=2$, giving density in $1+4\Z_2$. There may initially be two different multiples on the classes modulo 4. The equation for 3, which exchanges them, has degree below $m$ on the whole odd class. Comparison of the two leading coefficients on either infinite subclass forces equality. This proves a polynomial of degree $\le m$ on every unit class, with integral values because $S_k$ has them.

When $p\nmid k$, the remaining class $p\mathbb Z_p$ is covered by the second line of \eqref{w24:eq:ds22}, since $n+k$ is then a unit. For $p\mid k$ there is no remaining primitive class. This proves precisely the piecewise polynomial result on the primitive pairs. The actual constant mode needs only the unit argument.

\subsection{Lifting the correction}

Use the principal part description above to choose $C\in\mathcal D$ with transform
\[
              C^\flat_k(n)=\sum_{j\ge1} f_{p^j k}(p^j n).
\]
Take the frame change $c=u^d C$ in the current entry. Its effect on the normalized Frobenius is
$\widetilde g\mapsto\widetilde g-(\varphi-1)C$. Indeed $G$ changes to $(I+cE)G(I-(\varphi c)E)$, where $E$ is the indicated off-diagonal matrix unit. After removal of $P^r$, the change in $g$ is $P^d c-\varphi c=s^d(C-\varphi C)$. For blocks the same calculation is entrywise. At pairs divisible in both coordinates the transform of $(\varphi-1)C$ is $f_k(n)$. At primitive pairs it is $-C^\flat_k(n)$. Hence the new transform is $F_k(0)$ on the first set, and $F_k(0)+S_k(n)$ on the second. It is polynomial of degree below $d$ on each residue class by the primitive pair argument. The family is continuous by construction. By \eqref{w24:eq:ds19} the new $g$ lies in $U$.

Now the step equation gives $\varphi a-P^d a\in U$. If $a\bmod p$ had lowest order $-l<0$, its Frobenius would have order $-pl$, strictly below $(p-1)d-l$. The coefficient survives because Frobenius on the spatial polynomial ring modulo $p$ is injective. Subtract a regular lift of its reduction and divide by $p$. This preserves the hypothesis on the difference, since $U\cap p\mathcal D=pU$ by reduction of Laurent coefficients. Iterate and sum the regular lifts by $p$-adic completeness of $U$. The same argument works for $\varphi a-\eta P^d a$ for any unit $\eta\in U$ and any $d\ge0$. This proves $a\in U$. The same argument on the winding square applies to $\varphi b_h$ minus a unit times $P^d b_h$. Indeed the coefficient before cancelling the left unit is $(\gamma_h P)^{r+d}/P^r$, and $\varphi R$ is a unit. Thus every winding is regular as well. The correction does not alter shorter entries. This completes the induction, including on the coefficient base by dropping the step. In particular the one frame change per entry works for every label. No estimate uniform in the rank is required for compatible finite truncations.

\subsection{Extension of all maps}
Let $K$ be a rectangular map of systems on the puncture, with regular source and target satisfying the row condition. It obeys $K G=G'\varphi K$ and $K W_H=W'_H\gamma_H K$ for $H=1+p$. Read entries in decreasing target weight $a$ and, within a row, increasing source weight $b$. For $a>b$ the other entries in these equations have already vanished. Thus
\[
 \varphi K_{ab}=P^{b-a}K_{ab},\qquad
 \gamma_H K_{ab}=R_H^{b-a}K_{ab}.
\]
The quotient $K_{ab}/u^{b-a}$ is fixed by $\varphi$. Its reduction satisfies $y^p=y$ in a domain, hence is in $\mathbb F_p$ since the polynomial splits there. Subtract a constant lift, divide by $p$ and iterate to obtain a scalar in $\Z_p$. The winding identity forces this scalar to be zero since $H^{b-a}\ne1$.

For $a\le b$ cancel $P^a$ in the Frobenius equation. Every other term on the right uses a regular entry already treated and the prescribed target row factor. On the left any intermediate source row $c<b$ with nonzero contribution has $c\ge a$, and hence its row factor is divisible by $P^a$. Thus $\varphi K_{ab}-P^{b-a}K_{ab}\in U$. The preceding order argument proves regularity. The identities descend by injection. Applying this result also to inverse maps proves uniqueness and finishes the proof of Theorem~\ref{w24:thm:regular}.

\begin{remark} At $d=1$ subtracting constants in the second equation and retaining a degree strictly below $d-1$ would be invalid. That gap was an input. The moving proof uses both squares in \eqref{w24:eq:ds20}. It gives no implication from a completed coefficient ring without the prescribed powers or from an arbitrary analytic local system.
\end{remark}
\concord{The descent argument is from \scite{149}{13--17}. We have included the augmentation and extension of maps from \scite{147}{2, 8--9}.}

%
\subsection{Following a pole through the lattice construction}\label{w24:sec:orbitexample}
Here is a scalar example in which a natural correction from the proof removes a pole and leaves a nonzero regular term. We use weights $0,2$, the identity step and the two split diagonal matrices
\[
                  G_0=\operatorname{diag}(1,P^2),\qquad
                  W_{h,0}=\operatorname{diag}(1,R_h^2).
\]
A shear $I+c e_{01}$ changes their upper entries to
\[
                  g=cP^2-\varphi c,\qquad
                  b_h=cR_h^2-\gamma_h c .
\]
Since both come from one shear, all squares hold on the puncture. Choose $c=-u^{-1}$ and set $s=q^p-1=uP$. Then
\[
 g=s^{-1}-P^2/u,\qquad
 \widetilde g=s^{-3}-u^{-3}.
\]
Under the transform in \eqref{w24:eq:ds18}, let $V(n)=\binom{n-1}{2}$, with $V(0)=1$. The transform of $\widetilde g$ is
\[
                  F(n)=\mathbf1_{p\mid n}V(n/p)-V(n).
\]
We compute with the actual constant spatial mode. In particular $F(0)=0$. The correction of \cross{lattice} has transform
\begin{align*}
 C^\flat(n)&=\sum_{i\ge1} F(p^i n)
   =\lim_{L\to\infty}\bigl(V(n)-V(p^L n)\bigr)\\
   &=V(n)-1 .
\end{align*}
The limit follows from continuity, including at $p=2$ since $V$ is integer-valued and continuous over $\Q_2$. At that prime the first values are
\begin{center}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
$n$&0&1&2&3&4&5&6\\
\midrule
$V(n)$&1&0&0&1&3&6&10\\
$F(n)$&0&0&0&$-1$&$-3$&$-6$&$-9$\\
$C^\flat(n)$&0&$-1$&$-1$&0&2&5&9\\
\bottomrule
\end{tabular}
\end{center}

For example, the first edge of Figure~\KLink{telescoping} at $n=3$ and $p=2$ has value $V(3)-V(6)=1-10=-9$.
\begin{figure}[htbp]\KAnchor{telescoping}
\centering
\begin{tikzpicture}[x=2.05cm,y=1cm,>=stealth]
\foreach \i/\t in {0/n,1/pn,2/p^2 n,3/p^3 n}{
 \node (a\i) at (\i,0) {$V(\t)$};}
\node (m) at (4.15,0) {$\cdots$};
\node (t) at (5.3,0) {$V(0)$};
\foreach \i/\j/\lab in {0/1/pn,1/2/p^2 n,2/3/p^3 n}{
 \draw[->] (a\i)--node[above,font=\footnotesize] {$F(\lab)$} (a\j);}
\draw[->] (a3)--(m);\draw[->,dashed] (m)--(t);
\draw[thick] (0,-.36)--(0,-.62)--(5.3,-.62)--(5.3,-.36);
\node at (2.65,-1.02) {$C^\flat(n)=V(n)-V(0)$};
\end{tikzpicture}
\caption{Each edge is labeled by the value on the left minus the one on the right. The last value is a $p$-adic limit. Omitting it changes the regular frame.}\label{w24:fig:telescoping}
\end{figure}

Since the constant function one corresponds to $u^{-1}$, take $C=u^{-3}-u^{-1}$. The correcting shear has entry $u^2C=u^{-1}-u$. Its sum with the original shear is $-u$. The resulting upper entries are
\[
           g'=s-uP^2,\qquad b_h'=h u R_h-u R_h^2,
\]
both regular, simultaneously for every unit label. Adding $u$ to the shear now returns the split matrices. Thus the procedure recovered the regular lattice while leaving a harmless regular change of basis. This calculation exhibits the distinction between uniqueness of a lattice with identified puncture and uniqueness of its displayed basis.
%
\chap{The remaining mark}{localapplication}
\begin{proof}[Completion of the proof of Theorem~\ref{w24:thm:cyclic}]
Start with an alternating word beginning with $X$. Proposition~\ref{w24:prop:composition} and the restored frames give all four identities of \eqref{w24:eq:squares} on the puncture. Lemma~\ref{w24:lem:firstband} supplies the regular representatives in difference one. Theorem~\ref{w24:thm:regular} makes the system regular by changes in larger gaps. It preserves the adjacent step entries. The inclusion of an initial segment on columns is an intertwining map on the puncture. The same theorem extends it uniquely, so all composites agree. It remains a split inclusion of the underlying modules since it induces the stated inclusions on free graded pieces.

For a word beginning with $Y$, take one extra letter $X$ at the beginning, then quotient by weight zero. Renumber the remaining weights from zero. Keep the step and divide the quotient matrices of Frobenius and winding by $P$ and $R_h$ respectively. These are integral operations because of the row factors, and $P$ is regular in $U$. The two step squares are preserved since $\sigma$ fixes the dividing scalars. The identity for two windings follows from $R_{hj}=R_h\gamma_h R_j$. The mixed identity follows from
\[
 P\varphi R_h=R_h\gamma_h P=\frac{[ph]_q}{h}.
\]
Both formulas follow by grouping the geometric sum into blocks. Hence all squares persist, and the row factors have precisely the required new exponents. Inclusions descend to the quotients. The case with a single grade takes the unit system.
\end{proof}

\subsection{Effectivity on this chart}
Write $G=D(P)H$ with $H$ upper unipotent. Its inverse is integral by a finite geometric sum. Thus
\[
 H^{-1}\operatorname{diag}(P^{d-i})_{0\le i\le d}
\]
is a two-sided inverse numerator with product $P^d$ on either side. These are polynomial identities over $U$ and remain identities on tests where multiplication by $P$ has a kernel. For $a$ successive prime returns the row factors are $[p^a]_q^i$. Indeed a triangular integral unipotent matrix can be moved from the left of $D(v)$ to the right by multiplying its entry $(i,j)$ by $v^{j-i}$. Now multiply the successive factors $\varphi^j P$ and use $\prod_{j=0}^{a-1}[p]_{q^{p^j}}=[p^a]_q$.

%
\subsection{Reconstructing the second winding variable}\label{w24:sec:secondwinding}
We now prove the interpolation step that passes from integer unit powers to a single matrix over a completed coefficient ring. Identifying the ring with the geometric overlap uses \scite{136}{29--30}. We can prove the convergence and the matrix identity directly.

Keep $U=\Z_p[[u]]\langle w\rangle$, $\mathfrak m=(p,u)$. Enumerate the positive integers prime to $p$ as $a_0=1,a_1,\ldots$ in increasing order. For an indeterminate $X$ put
\[
 D_n=\prod_{i<n}(a_n-a_i),\qquad
 g_n(X)=\frac{\prod_{i<n}(X-a_i)}{D_n},\qquad
 e_n=u^n g_n(X).
\]
Here $e_n$ denotes a polynomial basis element, with $e_0=1$. Let $\mathcal J$ be the completion of the $U$-span of these polynomials for $\mathfrak m$. Its elements have unique expressions $\sum c_n e_n$ with $c_n\in U$ tending to zero for $\mathfrak m$. Let $\mathcal J^+$ allow arbitrary sequences $c_n\in U$.

\begin{lemma}[Unit interpolation]\label{w24:lem:unitbasis}
Both modules are rings and evaluation at the $a_i$ is jointly injective on the larger ring. With $d_\ell=(p-1)p^{\ell-1}$,
\[
 v_p(D_n)=\sum_{\ell\ge1}\left\lfloor\frac{n}{d_\ell}\right\rfloor .
\]
An integer-valued polynomial on $\Z_p^\times$ of degree at most $n$ is a $\Z_p$-linear combination of $g_0,\ldots,g_n$.
\end{lemma}
\begin{proof}
Modulo $p^\ell$ the enumeration consists of repeated blocks of the $d_\ell$ unit classes in the same order. At least $\lfloor n/d_\ell\rfloor$ of the first $n$ entries agree with any chosen unit modulo $p^\ell$, with equality for the next entry $a_n$. Counting factors at every precision gives the formula and the integrality of $g_n$ on the units. Successive evaluation at $a_0,\ldots,a_n$ determines the expansion by subtraction, since $g_j(a_j)=1$ and $g_j(a_i)=0$ for $i<j$.

In the product $g_i g_j$ only indices $k$ between $\max(i,j)$ and $i+j$ occur, by vanishing at the initial nodes and by degree. For $e_i e_j$ the coefficient of $e_k$ gains $u^{i+j-k}$. Thus each output coordinate of a product is a finite sum. For large $k$ at least one input index is at least $k/2$, so restricted sums are closed under multiplication. At $a_j$ only the first $j+1$ entries occur. When the preceding ones are zero, evaluation gives $u^j c_j$, which detects $c_j$ because $u$ is regular. This proves injectivity and the ring identities by evaluation.
\end{proof}

\begin{example}
At $p=2$ we have $a_i=2i+1$ and
\[
 g_n(X)=\binom{(X-1)/2}{n},\qquad D_n=2^n n!.
\]
In particular $e_1^2=u e_1+2e_2$. Thus reduction modulo $(2,u)$ contains a nonzero element of square zero, namely the class of $e_1$ in the free coordinate description. Every integer evaluation followed by reduction kills it. Injectivity requires full precision.
\end{example}

\subsection{The universal scalar series}
Consider the two sums
\begin{equation}\label{w24:eq:uniscalars}
 r=\sum_{n\ge0}u^n\binom Xn,\qquad
 R=\sum_{n\ge0}u^n\frac{(X-1)(X-2)\cdots(X-n)}{(n+1)!}.
\end{equation}
Empty products are one. At a positive unit integer $h$ these specialize to $q^h$ and $R_h(q)$ by the binomial theorem.

\begin{lemma}\label{w24:lem:scalarsrestricted}
The series in \eqref{w24:eq:uniscalars} converge in $\mathcal J$. Both $r-1$ and $R-1$ are topologically nilpotent. The map $\varphi$ on $U$, extended by fixing $X$, sends $e_j$ to $P^j e_j$ and sends $\mathcal J^+$ into $\mathcal J$. Moreover
\[
                 [p]_r=P\,(\varphi R) R^{-1}.
\]
\end{lemma}
\begin{proof}
Both polynomials at index $n$ are integer-valued on the units, the second because at a positive unit $h$ it equals $\binom h{n+1}/h$, and those integers are dense in $\Z_p^\times$. After expansion on $g_j$ write $d_{nj}$ for either coefficient at index $j\le n$. We have
\[
 v_p(d_{nj})\ \ge\ \max\{0,v_p(D_j)-v_p((n+1)!)\}.
\]
Indeed multiplication by $(n+1)!$ yields an integral polynomial. Expansion on the monic polynomials $\prod_{i<j}(X-a_i)$ uses only integer subtractions, then changing to $g_j$ multiplies by $D_j$.

The $e_j$ coefficient at index $n$ is $u^{n-j}d_{nj}$. At any prescribed precision the terms with large $n-j$ can be dropped. For each bounded $n-j$, the displayed lower bound tends to infinity with $j$. Retain the first two terms of the valuation of $D_j$ and use $v_p((n+1)!)\le(n+1)/(p-1)$. The excess is at least
\[
                  \frac{j}{p(p-1)}-\frac{n+1-j}{p-1}-2 .
\]
This proves convergence for the restricted sums, including at two.

For $j>0$, $(g_j^p-g_j)/p$ is integer-valued of degree at most $pj$. Consequently $e_j^p-u^{j(p-1)}e_j\in p\mathcal J$. Each positive basis element has $p$th power zero modulo $\mathfrak m$. The reductions of $r-1$ and $R-1$ are finite sums of such elements since their coefficients at $e_0$ are $u$ and zero. This proves topological nilpotence and invertibility of $R$.

Finally $\varphi u=uP$, so the coefficient of index $j$ gains $P^j\in\mathfrak m^j$. The asserted identity between $[p]_r$ and $P$ holds at every $a_i$ by grouping the geometric sums of length $p a_i$ in both orders. Lemma~\ref{w24:lem:unitbasis} proves it in the ring.
\end{proof}

\subsection{Convergence of the winding matrices}
\begin{theorem}\label{w24:thm:windinginterpolation}
For a regular system of Theorem~\ref{w24:thm:cyclic} there is a unique invertible matrix $\mathcal W$ over $\mathcal J$ whose value at each positive unit integer $h$ is $W_h$. It is upper triangular with diagonal $D(R)$ and satisfies
\begin{equation}\label{w24:eq:unimixed}
               \mathcal W G(r,x)=G(q,x)\varphi\mathcal W .
\end{equation}
\end{theorem}
\begin{proof}
First $W_h=I$ at $u=0$ by the augmentation argument in \cross{lattice}. Write $A_0=\varprojlim_b(\Z/p^b)[w]$, so that $U=A_0[[u]]$. Over $A_0[1/p][[u]]$ choose $H=1+p$ and solve
\[
 E(u)=W_H(u)E((1+u)^H-1),\qquad E(0)=I .
\]
The degree-$k$ unknown for $k>0$ has coefficient $1-H^k$, a nonzero rational scalar. Thus a unique solution exists. Commutativity of the winding composition in \eqref{w24:eq:squares} implies that $W_h(u)E((1+u)^h-1)$ is another solution with the same constant, so
\[
              W_h(u)=E(u) E((1+u)^h-1)^{-1}.
\]
The coefficient of $u^k$ on the right is a polynomial in $h$ of degree at most $k$. Indeed in a product of coefficients of $(1+u)^h-1$ the sum of their degrees in $h$ is bounded by the sum of their orders in $u$. We first take the inverse series $E^{-1}$ and then substitute.

Expand the coefficient at order $k$ as $\sum_{j\le k} d_{kj}g_j(h)$. Triangular interpolation at the positive unit nodes gives $d_{kj}\in M_{d+1}(A_0)$ since every $W_h$ is integral. The candidate
\[
       \mathcal W=\sum_{j\ge0}\left(\sum_{k\ge j}d_{kj}u^{k-j}\right)e_j
\]
is now a matrix in the larger ring $\mathcal J^+$. It has the required values. We must prove that the coefficients tend to zero.

The substitution defining $G(r,x)$ exists in the restricted ring by Lemma~\ref{w24:lem:scalarsrestricted} and completeness. The right side of \eqref{w24:eq:unimixed} belongs to the same ring by the factor $P^j$ in Frobenius. Equality holds in $\mathcal J^+$ by evaluation and the original mixed square. The determinant of $G(r,x)$ is $[p]_r^b$ for $b=\sum_{i=0}^d i$. By the scalar lemma it is $P^b$ times a unit of the restricted ring. Right multiplication by the adjugate and removal of this unit put $P^b\mathcal W$ in the restricted ring.

The associated graded ring of $U$ for $\mathfrak m$ is $\mathbb F_p[w][\bar p,\bar u]$, as follows by expanding in $u$ and reducing the coefficients of each $p$-power. It is a domain. The initial form of $P$ is $\bar p$ for odd $p$ and $\bar p+\bar u$ at two. Hence multiplication by $P^b$ raises the order of a nonzero coefficient by exactly $b$. Decay of the coefficients of $P^b\mathcal W$ implies decay for $\mathcal W$. Its diagonal is $D(R)$ by evaluation, so the matrix is invertible. Injectivity gives uniqueness.
\end{proof}

\begin{figure}[htbp]\KAnchor{restricted}
\centering
\begin{tikzpicture}[>=stealth,x=1cm,y=1cm]
\node (a) at (0,0) {$\mathcal W\in M_{d+1}(\mathcal J^+)$};
\node (b) at (8,0) {$\varphi\mathcal W\in M_{d+1}(\mathcal J)$};
\node (c) at (8,-2.3) {$P^b\mathcal W\in M_{d+1}(\mathcal J)$};
\node (d) at (0,-2.3) {$\mathcal W\in M_{d+1}(\mathcal J)$};
\draw[->] (a)--node[above] {$e_j\mapsto P^j e_j$} (b);
\draw[->] (b)--node[right,font=\small] {\eqref{w24:eq:unimixed}} (c);
\draw[->] (c)--node[above,font=\small] {fixed loss of $b$ orders} (d);
\end{tikzpicture}
\caption{How the matrix acquires convergent coefficients. The last implication is a statement about completed coefficients. Cancelling a divisor in a finite quotient would not prove it.}\label{w24:fig:restricted}
\end{figure}

The argument in Figure~\KLink{restricted} proves convergence of the unit comparison in the explicit polynomial model. Identifying that model with the overlap of the geometric tests, and passing to independent changes of the point lift, are additional steps. Joint injectivity of the integer evaluations by itself is no covering assertion.
\concord{The interpolation proof develops \scite{136}{29--31} and \scite{147}{2--3}. We give a direct coefficient estimate for both scalar series.}

\subsection{What is used to leave the cyclic chart}
We use the following result from \scite{147}{1--6} with the atlas of \scite{139}{8--16, 22--23}. For the prescribed powers of the winding line, a regular system with \eqref{w24:eq:squares} and the row factors extends to the marked local geometry, with its comparisons and effective modification, if the following test holds at every weight difference one. For the adjacent step $a(x)=\sum_{k\ge0}a_k(u)x^k$ and a primitive $p$th root $\zeta$, the sequence
\begin{equation}\label{w24:eq:boundarytest}
 a_{pk}(\zeta-1),\qquad k\ge1,
\end{equation}
must be constant. The result includes extension of intertwining maps. Theorem~\ref{w24:thm:windinginterpolation} supplies the matrix over the polynomial overlap. We use the earlier geometric interpretation of that overlap, the comparisons of lifts and the descent on the other chart. It goes beyond regularity of matrices on the cyclic chart.

To see what the test measures, set $X=x^p$ and compute over characteristic zero
\[
 \frac1p\sum_{j=0}^{p-1}a(\zeta^j x)\big|_{u=\zeta-1}
      = a_0(\zeta-1)+\sum_{k\ge1}a_{pk}(\zeta-1)X^k.
\]
The projection is integral by the formula on the right, obtained by summing each character. Constancy in \eqref{w24:eq:boundarytest} says exactly that this is linear or constant in $1/(1-X)$. It leaves the actual constant mode free. A change of splitting on this band adds a step difference, whose cyclic sum vanishes.

\begin{corollary}\label{w24:cor:local}
With the stated cyclic reconstruction and atlas results, the systems of Theorem~\ref{w24:thm:cyclic} give the flags in \localhyp\ for all primes and all finite alternating words.
\end{corollary}
\begin{proof}
For the letter $X$ the step is $u$ and all positive modes vanish. For the letter $Y$ it is $uf$, with every positive mode equal to $-u$. Thus the two sequences in \eqref{w24:eq:boundarytest} have respective values $0$ and $1-\zeta$. This includes the pair $0,2$ at the dyadic prime. Apply the stated reconstruction to the objects and their inclusions. Full faithfulness preserves the identities between the inclusions.
\end{proof}

For $XYXYX$ this supplies the input to \cross{candidate}. Identifying a previously given representative in the last entry is a separate calculation in \scite{149}{19--21}. The construction here concerns every finite prefix. Its compatibility makes no assertion that an inverse limit of increasing ranks is a finite bundle. It also leaves open the comparison of the common arithmetic geometry with an independently specified absolute source.
\concord{The boundary test and the application follow \scite{147}{6} and \scite{149}{18}.}

%
\subsection{Computing the return on the other chart}\label{w24:sec:exchange}
We end with the boundary calculation in the complementary coordinate. This makes the mark which is supplied by the preceding comparison visible in a formula. Work at $q=\zeta$ over $\Z_p[\zeta]$ and put $X=x^p$, $Y=1-X$. Denote the adjacent entries of the two full returns by $p b(X)$ and $B_y(Y)$. We use the mixed trace relation of \scite{147}{6} on the punctured overlap,
\begin{equation}\label{w24:eq:mixreturn}
                   Yp b(1-Y)+(1-Y)B_y(Y)=0 .
\end{equation}
This identity is the geometric input here. The following calculation takes place after it has been obtained.

\begin{proposition}[Exchange of the two adjacent returns]\label{w24:prop:exchange}
If $b(X)=\alpha+\beta f(X)$, then $B_y(Y)=p(\beta+\alpha f(Y))$. In particular the complementary entry has no negative powers at $Y=0$. Among polynomials in $1/(1-X)$ over the indicated torsion-free ring, absence of negative powers is equivalent to degree at most one.
\end{proposition}
\begin{proof}
Since $f(1-Y)=-(1-Y)/Y$, substitution into \eqref{w24:eq:mixreturn} gives
\[
 B_y(Y)=-p\frac{Y}{1-Y}
      \left(\alpha-\beta\frac{1-Y}{Y}\right).
\]
This yields the formula. If $b(X)=\sum_{i=0}^m a_i(1-X)^{-i}$ with $m>1$ and $a_m\ne0$, then the lowest power in $B_y$ is $Y^{1-m}$ with coefficient $-p a_m\ne0$. A polynomial of degree at most one has the displayed affine form in $f$, which proves the converse.
\end{proof}

\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Input letter or test & $b(X)$ & $B_y(Y)$\\
\midrule
$X$ & $\zeta-1$ & $p(\zeta-1)f(Y)$\\
$Y$ & $(\zeta-1) f(X)$ & $p(\zeta-1)$\\
A double pole & $(1-X)^{-2}$ & $-p/(Y(1-Y))$\\
\bottomrule
\end{tabular}
\end{center}

The last row is a test of the relation, with a pole still present after multiplication by $Y$. The first two rows exchange the two normalized residues. For the word $XYXYX$ they give the five consecutive return entries on the second chart in the order $f(Y),1,f(Y),1,f(Y)$ times $p(\zeta-1)$. The higher bands require the extension theorem cited above. No comparison of the full transport follows from the trace relation alone.
%
\chap{The infinitesimal generator of the cyclic system}{logoperator}
The loop in \S\ref{w24:sec:loopline} had a scalar multiplier. We now apply the boundary comparison to the entire regular step. A shift of the spatial variable is part of this step. Keeping it produces a connection and, at the first order beyond the root scheme, an obstruction to integrality.

\subsection{The step as an operator on rows}
Retain the ring $U$, the substitutions and the conventions of \cross{puncture}. We use a system of Theorem~\ref{w24:thm:cyclic}. For rows $b$ over $U$ put
\[
 \mathsf S b=(\sigma b)A,\qquad
 \mathsf S_h b=(\sigma^h b)\gamma_h A,\qquad
 \mathsf S_\varphi b=(\sigma b)\varphi A .
\]
In this section the operators are written on the left. Write $\mathsf W_h b=bW_h$ and $\mathsf G b=bG$. These are operators over $B=\Z_p[[u]]$. Direct iteration gives $\mathsf S^h b=(\sigma^h b)A^{(h)}$. Consequently the step squares of \eqref{w24:eq:squares} say
\begin{equation}\label{w24:eq:rowintertwine}
        \mathsf S_h\mathsf W_h=\mathsf W_h\mathsf S^h,\qquad
        \mathsf S_\varphi\mathsf G=\mathsf G\mathsf S .
\end{equation}
For example, the first equation has matrix factors $(\sigma^h W_h)\gamma_h A$ on the left and $A^{(h)}W_h$ on the right. In particular replacing $A^{(h)}$ by $A^h$ would change the problem.

\begin{lemma}\label{w24:lem:identitystep}
One has $A\equiv I\bmod u$. In particular $\mathsf B=(\mathsf S-I)/u$ acts integrally on rows.
\end{lemma}
\begin{proof}
Set $u=0$ and denote this specialization by a subscript zero. The substitution $\sigma$ becomes the identity, and $G_0$ has diagonal $p^i$. The step square gives $A_0G_0=G_0\varphi_0 A_0$. In a positive gap $j$, once the smaller positive gaps of $A_0$ vanish, each entry $a$ of that gap satisfies $p^j a=\varphi_0 a$ after cancelling the lower power of $p$. On the restricted series ring $\Z_p\langle w\rangle$ the reduction of $\varphi_0$ is the injection $w\mapsto w^p$ on $\mathbb F_p[w]$. Hence $a$ is divisible by $p$. Divide the same equation and repeat. Separation gives $a=0$ and induction finishes the proof. Since $\sigma$ reduces to the identity, the difference on any row is divisible by $u$.
\end{proof}

\subsection{A connection through the whole root scheme}
At a fixed $u$-order invert $p$ and form the logarithm by its series at the identity. We take the compatible family of these rational operators. Define
\begin{equation}\label{w24:eq:logoperator}
 \mathsf D=\frac{\log\mathsf S}{\log q}
       =C(q)\sum_{m\ge1}\frac{(-1)^{m-1}}{m}\,u^{m-1}\mathsf B^m .
\end{equation}
Here $C(q)=u/\log(1+u)$ as in Theorem~\ref{w24:thm:loopcomparison}. Division by $u$ is performed on the original system before truncation. Thus an answer modulo $u^a$ uses the step modulo $u^{a+1}$. We do not divide by a zero divisor on a single test.

\begin{theorem}[Integral comparison through the root]\label{w24:thm:rowconnection}
Through degree $p-2$ in $u$, the operator $\mathsf D$ is integral. It gives a connection on rows for the derivation
\[
                     \theta=x\,\frac{d}{dx}=w(w-1)\frac{d}{dw}.
\]
In other words $\mathsf D(gb)=(\theta g)b+g\mathsf D b$ for $g\in U$ at the stated orders. In particular it acts on the base change to $C_p$. With $\mathsf D_h=\log(\mathsf S_h)/(h\log q)$ and $\mathsf D_\varphi=\log(\mathsf S_\varphi)/\log q$ one has
\[
          \mathsf D_h\mathsf W_h=\mathsf W_h\mathsf D,\qquad
          \mathsf D_\varphi\mathsf G=\mathsf G\mathsf D .
\]
The identities hold at all rational orders and integrally through degree $p-2$ for $p\nmid h$.
\end{theorem}
\begin{proof}
At the stated orders the sum in \eqref{w24:eq:logoperator} uses only $m\le p-1$, and the multiplier $C(q)$ is integral by Theorem~\ref{w24:thm:loopdenominator}. The same holds for the two other operators since the steps reduce to the identity and $h$ is a unit.

To check the connection rule, work first modulo a power of $u$ over the rationals. The powers $\mathsf S^a$ and $\sigma^a$ interpolate as polynomials in $a$ by the finite binomial expansions at the identity. The equality
\[
                    \mathsf S^a(gb)=\sigma^a(g)\mathsf S^a b
\]
at every nonnegative integer implies the polynomial identity by interpolation. The derivative at zero gives the logarithms. For the scalar action the interpolation sends $w$ to
$w/(q^a+(1-q^a)w)$, with the inverse expanded about one. Its derivative at zero is $(\log q)w(w-1)$. This proves the rule for polynomials in $w$ and then for restricted series by continuity. At a fixed order all the operations cost at most a fixed power of $p$, and polynomials are dense for the coefficientwise $p$-adic topology at that order. Division by $\log q$ gives the assertion, using one extra order.

Apply the logarithm series to \eqref{w24:eq:rowintertwine} and use $\log(\mathsf S^h)=h\log\mathsf S$. This last identity follows by differentiating the polynomial interpolation of $\mathsf S^{ha}$. Cancel the scalar series before truncation. Torsion-freeness gives the integral equalities in the indicated range. No inverse of $G$ occurs.
\end{proof}

In Figure~\KLink{operator} taking the logarithm down either column costs one order of precision.
\begin{figure}[htbp]\KAnchor{operator}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth]
\node (a) at (0,0) {$\mathsf S^h$};
\node (b) at (5.6,0) {$\mathsf S_h$};
\node (c) at (0,-2.1) {$\mathsf D$};
\node (d) at (5.6,-2.1) {$\mathsf D_h$};
\draw[->] (a)--node[above] {$\mathsf W_h$} (b);
\draw[->] (c)--node[below] {$\mathsf W_h$} (d);
\draw[->] (a)--node[left] {$\log/(h\log q)$} (c);
\draw[->] (b)--node[right] {$\log/(h\log q)$} (d);
\end{tikzpicture}
\caption{Horizontal arrows intertwine row operators. The vertical operation takes the normalized logarithm of an operator. Its integral truncation uses the step one order further.}
\label{w24:fig:operator}
\end{figure}

\subsection{The coefficient immediately beyond the root}
Set $\mathsf D_0=\mathsf B\bmod u$ and denote its reduction modulo $p$ by $\overline{\mathsf D}_0$. On $\mathbb F_p[w]$ one has $\theta^p=\theta$. Indeed embed by $w=1/(1-x)$ into $\mathbb F_p[[x]]$ and use $\theta x^m=m x^m$. Thus the $p$-curvature in this direction is
\[
                  \Psi=\overline{\mathsf D}_0^{\,p}
                                     -\overline{\mathsf D}_0 .
\]
This is linear over $\mathbb F_p[w]$, since iterating the connection rule $p$ times kills all intermediate binomial coefficients modulo $p$ and the two scalar terms cancel.

\begin{theorem}[The first denominator]\label{w24:thm:curvature}
Multiplication by $p$ makes $\mathsf D$ integral modulo $u^p$. On this truncation,
\begin{equation}\label{w24:eq:curvature}
          p\mathsf D\equiv(-1)^{p-1}u^{p-1}\Psi\pmod{(p,u^p)} .
\end{equation}
On the right we reduce a row modulo $(p,u)$, apply $\Psi$ and place the result in the last layer. Consequently $\mathsf D$ is integral modulo $u^p$ exactly when $\Psi=0$. For every nonempty alternating word the obstruction is nonzero at every prime.
\end{theorem}
\begin{proof}
In the second factor of \eqref{w24:eq:logoperator} only $m=p$ can have a denominator divisible by $p$ up to order $p-1$. It contributes $(-1)^{p-1}\mathsf B_0^p/p$ at that order, where $\mathsf B_0=\mathsf D_0$. In the first factor, the coefficient of $u^{p-1}$ in $C(q)$ is $-(-1)^{p-1}/p$ plus an element of $\Z_p$, by inversion of $\log(1+u)/u$. All earlier terms are integral. Multiplying the two expansions proves \eqref{w24:eq:curvature}. This calculation also proves the criterion, since the coefficient ring on rows is $p$-torsion-free and the kernel of reduction is precisely its multiple by $p$.

To detect $\Psi$, keep any two successive grades. The constant row $e_i$ is sent by $\mathsf D_0$ to $a e_{i+1}$ on this quotient, where $a=1$ at $X$ and $a=f$ at $Y$. Here we used the adjacent entries $u$ and $uf$ of Theorem~\ref{w24:thm:cyclic}. On $e_{i+1}$ the connection acts only on coefficients. Hence the adjacent entry of $\Psi$ is
\[
          \theta^{p-1}a-a=
          \begin{cases}
          -1,&X,\\
          -f(x^p),&Y .
          \end{cases}
\]
For the second equality expand $f=-\sum_{n\ge1}x^n$. Only the multiples of $p$ survive subtraction, with coefficient one. Both entries are nonzero, also at two.
\end{proof}

\begin{example}[A pole at the next coefficient]\label{w24:ex:tworow}
Take the single letter $X$. On constant rows the shift contributes nothing, so $\mathsf B e_0=e_1$ and $\mathsf B e_1=0$. Thus $\mathsf D e_0=C(q)e_1$. At five the pole is the coefficient $-19/720$ of $u^4$ and $5(-19/720)\equiv-1\bmod5$. At two it is the coefficient $1/2$ of $u$. These are the residues of \eqref{w24:eq:curvature}.
\end{example}

The adjacent connection at $u=0$ is the Euler contraction of $d\log x$ or $d\log(1-x)$, as in \sref{30}. We have a connection on the full cyclic rows through the root scheme, including their higher entries. We have not identified its entire matrix in an independent global frame. An integral invertible change of rows cannot remove this first denominator, since it conjugates the logarithm and its last residue. A different integral model or a different comparison may have other behavior. In particular \eqref{w24:eq:curvature} obstructs extension of this normalized operator on this lattice. It does not obstruct the original step, which remains regular.

%
\subsection{An integral extension and the divisor it loses}\label{w24:sec:dividedchart}
The last residue suggests adjoining one specific quotient. We can work out the result at every order. For this calculation put $e=p-1$ and use the subring
\[
 R=\left\{\sum_{n\ge0} a_nu^n\in\Q_p[[u]]:
                    v_p(a_n)\ge-\lfloor n/e\rfloor\right\},
             \qquad z=\frac{u^e}{p}.
\]
The letter $z$ in this subsection denotes this quotient alone. There is a presentation
\begin{equation}\label{w24:eq:dividedchart}
                  R=\Z_p[[z]][u]/(u^e-pz).
\end{equation}
Indeed the right side has unique expansions $\sum_{i=0}^{e-1}u^i b_i(z)$ by monic division. Substitution identifies their coefficients at $u^{ke+i}$ with $p^{-k}[z^k]b_i$, giving exactly the displayed ring. In particular this ring has no integer torsion. For the spatial coefficients use $R_w$ defined in the same way with $\Z_p$ replaced by $\Z_p\langle w\rangle$. We take the topology of formal series in $z$ with $p$-adically complete coefficients. The elements $u$ and $z$ are topologically nilpotent. These assertions include $p=2$, where $u=2z$.

\begin{theorem}[An integral generator at every order]\label{w24:thm:dividedchart}
The substitutions $\sigma,\gamma_h,\varphi$ of \cross{puncture} extend to $R_w$. The logarithmic connection of Theorem~\ref{w24:thm:rowconnection}, its two comparison operators and their intertwining identities extend integrally to this ring for $p\nmid h$. On the fiber $(p,u)=0$ one has
\begin{equation}\label{w24:eq:curvaturefamily}
             \mathsf D=\overline{\mathsf D}_0+
                       \frac{z}{1+z}\,\Psi
       \qquad\text{on rows over }\mathbb F_p[w][[z]] .
\end{equation}
The quotient by $(p,z)$ is $C_p[w]$, retaining the spatial variable.
\end{theorem}

\begin{proof}
The first substitution fixes $z$. A power substitution with $q\mapsto q^a$ sends $u$ to $u[a]_q$ and $z$ to $z[a]_q^e$, including $a=p$. These formulas respect the defining equation and converge in the indicated topology. The spatial denominators described in \cross{puncture} remain units. For example the denominator of the spatial Frobenius is one modulo $p$. Substitution in a restricted series converges by $p$-adic completeness in each order.

For $m\ge1$ the inequality $v_p(m)\le(m-1)/e$ gives $u^{m-1}/m\in R$. Its $z$-order in the expansion \eqref{w24:eq:dividedchart} tends to infinity. Consequently both
\[
             H=\frac{\log q}{u},\qquad
             J=\sum_{m\ge1}(-1)^{m-1}\frac{u^{m-1}}m\,\mathsf B^m
\]
are integral. Here $\mathsf B$ extends from the original rows by $R$-linearity and continuity. To see this, use the unique expansion in $u^i z^k$ with $i<e$ and coefficients in $\Z_p\langle w\rangle$. On such coefficients the difference of the step and the identity was already divisible by $u$ in $U$. The substitution fixes $u,z$. Thus the extension agrees with formal division of the difference in the containing rational series ring and preserves each power of $z$. The same proof applies to the two changed steps.

The constant of $H$ at $u=z=0$ is one, so $H$ is a unit. This also follows by expanding the inverse in $(u,z)$, whose powers tend to zero since $u^e=pz$. We obtain $\mathsf D=H^{-1}J$. In the winding case divide the corresponding expression also by $h$. The connection rule and the comparison equations hold by injection into the rational series ring and their coefficientwise proofs above. In that ring $z=u^e/p$ is fixed by $\theta$.

Only $m=1$ and $m=p$ survive in the two sums modulo $(p,u)$. In fact a surviving term must have $m-1=ke$ and $v_p(m)=k$. The inequalities $m-1\ge p^k-1\ge ke$ force $k=0$ or $1$. The sign $(-1)^{p-1}$ is one in the residue field. Thus $H$ becomes $1+z$ and $J$ becomes $\overline{\mathsf D}_0+z\overline{\mathsf D}_0^{\,p}$. This proves \eqref{w24:eq:curvaturefamily}. Finally the quotient by $(p,z)$ has $u^e=0$, as claimed.
\end{proof}

Figure~\KLink{dividedchart} separates the two specializations used in the next example.
\begin{figure}[htbp]\KAnchor{dividedchart}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth]
\node (r) at (0,0) {$R$};
\node (a) at (-3.1,-1.5) {$\mathbb F_p[u]/u^{p-1}$};
\node (b) at (3.1,-1.5) {$\mathbb F_p[[z]]$};
\node (f) at (0,-3) {$\mathbb F_p$};
\draw[->] (r)--node[above,sloped] {$(p,z)$} (a);
\draw[->] (r)--node[above,sloped] {$(p,u)$} (b);
\draw[->] (a)--node[below,sloped] {$u=0$} (f);
\draw[->] (b)--node[below,sloped] {$z=0$} (f);
\end{tikzpicture}
\caption{Two quotients of the new coefficient ring. One retains the old nilpotent direction. The other records the variation of the connection with initial derivative $\Psi$.}
\label{w24:fig:dividedchart}
\end{figure}

\begin{example}[The two directions at two]
At $p=2$ the original root ring is just $\mathbb F_2$. On the new fiber the $X$ entry of the connection is $1+z/(1+z)=1/(1+z)$. Its first derivative at zero equals one. On the original dyadic root the variable detecting it has disappeared.
\end{example}

There is an essential restriction on the use of this extension. The arithmetic divisor of \cross{puncture} was $P=[p]_q$. In $R$ it satisfies
\[
              P=p\left(1+\sum_{i=1}^{p-2}
                        \frac{\binom p{i+1}}p\,u^i+z\right).
\]
The parenthesis is a unit. Thus $(P)=(p)$ on this chart. In particular a primitive root point of characteristic zero cannot lift to it. This also proves that the original map $B\to R$ is not faithfully flat. The nonzero $B$-module $(B/PB)[1/p]$ becomes zero. To see that this module is nonzero, $P$ is monic in $u$ of degree $e$ with all lower coefficients divisible by $p$. In the finite free algebra $\Z_p[u]/P$ one has $u^e\in p\,\Z_p[u]/P$. Evaluation of series therefore defines a surjection from $B/PB$ to that algebra. After inverting $p$ the target is still nonzero.

\subsection{A fixed character obstructs a common frame}\label{w24:sec:fixedcharacter}
The preceding loss is forced for a particular type of comparison even if we change the coefficient ring.

\begin{proposition}\label{w24:prop:fixedcharacter}
At a primitive $p$th root $\zeta$ in characteristic zero there is no invertible comparison of the normalized step line with a line on which the normalized time winding acts trivially, if the comparison is equivariant at that point for the single unit label $h=p+1$.
\end{proposition}
\begin{proof}
The label fixes the character since $\zeta^{p+1}=\zeta$. On the step line its multiplier is
\[
                       \frac{[p+1]_\zeta}{p+1}=\frac1{p+1}.
\]
This is different from one. An intertwiner to the identity on a line must be zero. At $p=2$ the same argument uses $\zeta=-1$ and $h=3$.
\end{proof}

The argument requires an actual fixed point with the indicated stabilizer action. A lift carrying an additional moving coordinate need not be fixed by this label. On the reduced characteristic-$p$ point the two scalars agree. The proposition explains why a comparison valid for the infinitesimal roots and positive characters cannot be extended as the same equivariant trivialization over all the characteristic-zero roots. It leaves open a comparison that retains a nontrivial action on the added data.
\addtocontents{toc}{\protect\clearpage\protect\centerline{\protect\textsc{Contents of Chapter 24}\protect\enspace\protect\textit{continued}}\protect\medskip}
\partnote{The logarithm on the marked charts}{We retain the primitive characters by allowing a pole in the target line. The marked equations determine exactly which scalar multiples of the logarithm are integral. The same equations give a comparison of the full return matrices.}
%
\chap{A comparison at the primitive characters}{closeddisc}
There is a way to keep both the integral logarithm and the primitive characters. We have to distinguish the line of its values from the ordinary scalar line. We first construct this line on a closed disc, then determine the full module of infinitesimal changes allowed by the marked equations.

\subsection{The coordinate at the missing point}
Write $e=p-1$ and retain $B,U,P$ of \cross{puncture}. All angle brackets in this part with coefficient ring $\Z_p$ denote $p$-adic completion of a polynomial ring. Put
\[
 A_1=\Z_p\langle z\rangle[u]/(u^e-pz),\qquad
 A_{1,w}=\Z_p\langle z,w\rangle[u]/(u^e-pz),\qquad
 F=z+1+\sum_{i=1}^{p-2}\frac{\binom p{i+1}}p u^i .
\]
Thus $pF=P$. We have completed in $p$ alone. In particular the image of $z$ in the quotient by $(p,u)$ is a polynomial variable. The algebra in \eqref{w24:eq:dividedchart} is the further completion along $z=0$.

\begin{lemma}\label{w24:lem:closeddisc}
The ring $A_1$ embeds in $\Q_p[[u]]$ by $z\mapsto u^e/p$. There are isomorphisms
\[
 A_1\simeq\Z_p\langle T\rangle[u]/(P-pT),\quad T\longmapsto F,
 \qquad A_1/(F)\simeq \Z_p[\zeta_p],\quad u\longmapsto\zeta_p-1 .
\]
The assertions hold with restricted spatial coefficients. The opens where $F$ and $z$ respectively are invertible cover $\operatorname{Spec} A_1$.
\end{lemma}
\begin{proof}
Monic division gives unique expansions in $u^i z^k$, $0\le i<e$. Their coefficients tend to zero with $k$. Distinct pairs give distinct exponents of $u$, proving injectivity. Replacing $z$ by $T$ minus the lower degree terms of $F$ gives the inverse presentation. In both rings $u^e$ belongs to $(p)$ and the rings are complete by their finite free bases. The substitutions of restricted series consequently converge. At $T=0$ the monic polynomial $P$ is Eisenstein, including the linear case at two. This gives the asserted quotient. Finally $F-z$ is one modulo the topologically nilpotent element $u$.
\end{proof}

For a regular element $F$ of a ring $A$ let $A(F)=F^{-1}A$ denote the fractional module allowing one pole. The inclusion of ordinary functions in it is multiplication by $F$ in the frame $1/F$. This module is free of rank one. Its restriction to a test is the tensor product of the module, including at $F=0$.

\subsection{An integral line and its boundary}
Retain the row notation of \cross{logoperator}. For a variable $r$ near one use the power series $H(r)=\log(r)/(r-1)$ with constant term one. Write $J=\log\mathsf S/u$ in the expanded sense of \eqref{w24:eq:logoperator}.

\begin{theorem}\label{w24:thm:closedline}
On $A_1$ we have
\[
 H(q)=F H(q^p),\qquad H(q^p)\in A_1^\times,\qquad
 A_1(F)=C(q) A_1,\quad C(q)=1/H(q).
\]
The normalized logarithm on the regular rows takes values in this line. More precisely
\begin{equation}\label{w24:eq:scaledone}
 \mathsf K_1=F\mathsf D=J/H(q^p)
 \quad\text{is integral},\qquad
 \mathsf K_1(gb)=F(\theta g)b+g\mathsf K_1 b .
\end{equation}
For $p\nmid h$ the action by substitution on the indicated fractional line sends its frame $C(q)$ to $R_h(q)C(q)$. At $\zeta_p$ the multiplier for $h=p+1$ is $1/(p+1)$.
\end{theorem}
\begin{proof}
The formulas of Theorem~\ref{w24:thm:dividedchart} preserve the restricted rings. In particular $z$ goes to $z[a]_q^e$ under a positive power $a$, and $\mathsf B$ is bounded on rows since it is integral on the spatial coefficients and fixes scalar factors in $A_1$. The term $u^{m-1}/m$ belongs to
\[
 p^{\,\lfloor(m-1)/e\rfloor-v_p(m)} A_1 .
\]
The exponent is nonnegative and tends to infinity. This proves convergence for both $H(q)$ and $J$. The identity $\log(q^p)=p\log q$ in rational series gives the factorization. Since $q^p-1=puF$, every positive degree term of $H(q^p)$ is divisible by $u$, with quotients tending to zero. Here $m-1\ge v_p(m)$ suffices. This proves invertibility even at two. The connection rule follows in rational series from Theorem~\ref{w24:thm:rowconnection}, then in the stated ring by injection.

For a unit winding,
\[
 \gamma_h F=r_h F,\qquad r_h=\frac{[h]_{q^p}}{[h]_q},\qquad
 H(q^h)R_h(q)=H(q).
\]
Both geometric sums in the quotient are units. These identities prove the assertion about the frame by pullback of fractions. At a primitive character the frame means the image of a basis under tensor product. Taking the value of the fraction as a scalar there would be undefined.
\end{proof}

We can see the comparison directly in the complex of \S\ref{w24:sec:loopline}. Allow the time coordinate in degree one to lie in $A_1(F)$. Its boundary is multiplication by $\log q=uF H(q^p)$. This gives the commutative diagram in Figure~\KLink{poletime}.
\begin{figure}[htbp]\KAnchor{poletime}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth]
\node(a) at (0,0) {$A_1 e$};
\node(b) at (5,0) {$A_1 o$};
\node(c) at (0,-1.7) {$A_1(F)$};
\node(d) at (5,-1.7) {$A_1 o$};
\draw[->](a)--node[above]{$u$}(b);
\draw[->](c)--node[below]{$\log q$}(d);
\draw[->](a)--node[left]{$e\mapsto C(q)$}(c);
\draw[double](b)--(d);
\end{tikzpicture}
\caption{The lower boundary sends the frame $1/F$ to $uH(q^p)$. On the primitive divisor this map remains nonzero over the cyclotomic integers.}\label{w24:fig:poletime}
\end{figure}
The vertical isomorphism is forced by the identity on vertices. Indeed in the fraction field the equation is $(\log q)c=u$. Thus among fractional lattices in this same field giving an isomorphism the target is forced as well. In particular Proposition~\ref{w24:prop:fixedcharacter} still holds. The new target carries exactly the character it requires.

In the original row comparisons use $F\mathsf D_\varphi$ and $(\gamma_h F)\mathsf D_h$. The same convergence proof applies to both changed steps, with the additional unit $r_h$ on the winding side. The intertwining equations become
\[
 (\gamma_h F)\mathsf D_h\mathsf W_h=r_h\mathsf W_h\mathsf K_1,\qquad
 F\mathsf D_\varphi\mathsf G=\mathsf G\mathsf K_1 .
\]
They follow from \eqref{w24:eq:rowintertwine} over rational series. The prime multiplier on the edge before normalization is still $P=pF$, and every row factor $P^i$ of the modification is retained.

\subsection{Maps and changes of splitting at the divisor}
We give the algebraic patching assertion explicitly. It applies to algebraic localizations of the completed ring $A=A_{1,w}$. For a finite projective $E$ it gives
\begin{equation}\label{w24:eq:discpatch}
 0\longrightarrow E\longrightarrow E[1/F]\oplus\widehat E
       \xrightarrow{\ (a,b)\mapsto a-b\ } \widehat E[1/F]\longrightarrow0 ,
 \qquad \widehat E=\varprojlim_j E/F^j E .
\end{equation}
In the presentation of Lemma~\ref{w24:lem:closeddisc} the completion is obtained by replacing $\Z_p\langle w,T\rangle$ by $\Z_p\langle w\rangle[[T]]$. Hence $F$ is regular there and reduction modulo $F^j$ gives the original quotient. For $E=A$, write a last term as $c/F^j$ and lift $c\bmod F^j$ to $A$. The remaining difference lies in the completion. If $a/F^j$ comes from the completion then $a\bmod F^j=0$ there and hence in $A/F^j$. This proves exactness, including injectivity by regularity. Finite direct sums and summands give the stated case.

In particular, maps between given bundles patch uniquely by applying this to their Hom module. For free flags with fixed graded frames, any upper unipotent gluing matrix on this overlap factors into changes of splitting on the two sides. In increasing positive gap write each current entry as $a-b$ by \eqref{w24:eq:discpatch}. Multiply on the left by the matrix with corrections $-a$ in that gap and on the right by the one with corrections $b$. Products of corrections with positive gaps have strictly larger gap, so this removes the current entries and preserves the earlier zeros. Finite induction proves the factorization. The same argument works on the two principal opens of Lemma~\ref{w24:lem:closeddisc} by the ordinary two-open exact sequence, obtained by writing $1$ as a combination of sufficiently high powers of $F$ and $z$.

The formal ring of \S\ref{w24:sec:dividedchart} receives the comparison from the $F$-invertible open, since there $F$ has constant one at $z=u=0$. At the other end \eqref{w24:eq:discpatch} recovers every thickening of $F=0$. The sequence uses the open in addition to the completion. These calculations say nothing about descent along the single map $B\to A_1$.

\subsection{The value in the divisor frame}
At $q=\zeta_p$ let $M=A^{(p)}$ be the ordered return. The scalar shift of $\mathsf S^p$ is now the identity. For a unipotent matrix the logarithm below is a finite sum.

\begin{proposition}\label{w24:prop:resone}
The restriction of $\mathsf K_1$ to $F=0$ is linear in spatial functions. It acts on rows by the integral matrix
\begin{equation}\label{w24:eq:resone}
 B_1(x)=\frac{\log M}{p(\zeta_p-1)},\qquad
 B_1(x)\bmod(\zeta_p-1)=-\Psi .
\end{equation}
Its adjacent entries are $1$ for $X$ and $f(x^p)$ for $Y$. For any nonempty alternating word the pole of $\mathsf D$ along $F=0$ is necessary.
\end{proposition}
\begin{proof}
The symbol in \eqref{w24:eq:scaledone} vanishes there. In rational series $p\log\mathsf S=\log(\mathsf S^p)$ and both logarithms converge over the closed disc after inverting $p$. Indeed $\mathsf S^p-I$ is also divisible by $u$. At the root $H(q^p)=1$. Evaluation gives the first formula, and Theorem~\ref{w24:thm:closedline} gives its integrality before division on any test. Modulo $(p,u)$ the operator $J$ is $\overline{\mathsf D}_0+z\overline{\mathsf D}_0^{\,p}$ by the term calculation of Theorem~\ref{w24:thm:dividedchart}. Here $F=0$ imposes $z=-1$. This proves the second formula.

In gap one the logarithm leaves the return unchanged. Summing the shifts of $u$ gives $pu$. Summing the shifts of $uf$ gives $pu f(x^p)$ by the geometric expansion at zero, or by differentiating the product $\prod_{j=0}^{p-1}(1-\zeta_p^j x)=1-x^p$. Both entries after division are nonzero. An operator regular before multiplying by $F$ would have zero restriction afterwards.
\end{proof}

\begin{example}[Two frames at two]
For $p=2$ we have $A_1=\Z_2\langle z\rangle$, $q=1+2z$ and $F=1+z$. On the single $X$ quotient the entry in the $1/F$ frame is $1/H(q^2)$. It takes the value one at both $z=0$ and $z=-1$. At the second point the winding three has multiplier $1/3$ in the frame $C(q)$. Directly, the two-step return has upper entry $-4$, and division by $2(-2)$ gives one. Thus the nontrivial action and an integral nonzero return coexist.
\end{example}
%
\chap{All cyclotomic orders and the integral tangent ideal}{allradii}
We next allow the character to have order $p^n$. Two bounds enter the calculation. The logarithm has simple poles in characteristic zero. The integral lattice of admissible directions has a further condition at the intersection with the special fiber.

\subsection{Increasing the radius}
For $n\ge1$ put
\[
 e_n=(p-1)p^{n-1},\quad s_n=p^{n-1}-1,\qquad
 A_n=\Z_p\langle z_n\rangle[u]/(u^{e_n}-p z_n).
\]
Use $A_{n,w}$ for the same construction with restricted spatial coefficients. Set
\begin{equation}\label{w24:eq:periodtower}
 P_i=[p]_{q^{p^i}},\quad
 \Delta_n=\frac{[p^n]_q}{p}=\frac{1}{p}\prod_{i=0}^{n-1}P_i,\qquad
 H_n=H(q^{p^n}) .
\end{equation}
In particular, $\Delta_1=F$. The polynomial $P_i$ is monic of degree $e_{i+1}$ in $u$, is $u^{e_{i+1}}$ modulo $p$, and has constant $p$. This follows by reducing the geometric sum in characteristic $p$. Hence $P_{n-1}/p$ is integral on $A_n$, and $q^{p^n}-1=pu\Delta_n$.

We use the following weighted order in $A_{n,w}[1/p]$. For $a=\sum_{j\ge0} a_j(w)u^j$ put
\[
 \nu(a)=\min_j\{e_n v_p(a_j)+j\},\qquad \nu(0)=+\infty ,
\]
where $v_p$ is the smallest coefficient valuation. By monic expansion a series with restricted rational coefficients belongs to this localization precisely when the displayed weights tend to infinity. The integral ring is cut out there by $\nu\ge0$. The order is multiplicative in the sense $\nu(ab)=\nu(a)+\nu(b)$. Indeed retain the terms of minimum weight, writing their initial forms in the domain $\mathbb F_p[w,\pi,\pi^{-1},U_0]$ with $\pi$ representing $p$ and $U_0$ representing $u$. Only finitely many terms occur and their product cannot vanish. This proof also applies with $w$ omitted. It gives
\[
 \nu(P_i)=\min(e_n,e_{i+1}),\qquad
 \nu(\Delta_n)=s_n .
\]
For $i\ge n$, $P_i/p$ is a unit since $q^{p^i}-1$ is a multiple of $pu$ and the geometric sum divided by $p$ is then one modulo $u$. Likewise $H_n$ is a unit.

\begin{proposition}[Recovery of bounded coefficients]\label{w24:prop:boundeddiscs}
Restriction $A_{n+1,w}\to A_{n,w}$ is injective and
\[
              \varprojlim_n A_{n,w}=U,\qquad
              \varprojlim_n A_n=B .
\]
In particular compatible matrices of maps in the original frames descend entry by entry. This applies to maps between finite projectives given over $U$.
\end{proposition}
\begin{proof}
The substitution is $z_{n+1}=p^{p-1}z_n^p$, with the same exponents of $u$ in the ambient series. A compatible series has each fixed $a_j$ integral, by taking $e_n>j$. Conversely any series with $a_j\in\Z_p\langle w\rangle$ has weights tending to infinity on every disc. Such series are exactly $U$ by \cross{puncture}. The assertion about maps follows by applying fixed idempotents to finite matrices.
\end{proof}

\subsection{The integral return at every level}
\begin{theorem}\label{w24:thm:tower}
On $A_{n,w}$ one has an integral operator
\begin{equation}\label{w24:eq:towerlog}
 \mathsf K_n=\Delta_n\mathsf D=p^{n-1}J/H_n,\qquad
 \operatorname{in}_{s_n}\mathsf K_n=
 U_0^{s_n}\bigl(\overline{\mathsf D}_0^{\,p^{n-1}}+
 z_n\overline{\mathsf D}_0^{\,p^n}\bigr).
\end{equation}
Here we give the degree $s_n$ part on degree-zero rows for $\nu$, with $z_n=U_0^{e_n}/\pi$ in the graded ring. Its differential symbol is $\Delta_n\theta$. At $q=\zeta_{p^n}$ it acts by the integral matrix
\begin{equation}\label{w24:eq:resn}
 B_n(x)=\frac{\log A^{(p^n)}}{p(\zeta_{p^n}-1)},\qquad
 \frac{B_n(x)}{(\zeta_{p^n}-1)^{s_n}}\bmod(\zeta_{p^n}-1)=-\Psi^{\,p^{n-1}} .
\end{equation}
The adjacent entries there are $p^{n-1}$ and $p^{n-1} f(x^{p^n})$ in the two respective cases. The pole at each of these orders is simple and present for every nonempty alternating word in characteristic zero.
\end{theorem}
\begin{proof}
In rational series $p^{n-1}H(q)=\Delta_n H_n$ by taking the logarithm of $q^{p^n}$. For a term of $p^{n-1}J$ with $k=v_p(m)$ the scalar has weight
\[
          m-1+(n-1-k)e_n .
\]
This tends to infinity with $m$. For $k<n-1$ it is positive. For $k=n-1$ it is at least $s_n$. For $k\ge n$ use
\[
 p^k-1=s_n+e_n(1+p+\cdots+p^{k-n})
                  \ \ge\ s_n+(k-n+1)e_n .
\]
Thus the minimum is $s_n$, attained at $m=p^{n-1}$ and $p^n$. In the first range $k<n-1$ we used $s_n<e_n$. This proves convergence and the stronger bound $\nu(\mathsf K_n b)\ge s_n+\nu(b)$ since $\mathsf B$ preserves the weight filtration. The latter assertion follows by applying the integral difference quotient to each $a_j(w)$ and keeping the factor $u^j$.

The initial terms of this weight have scalar parts $u^{s_n}$ and $u^{s_n}z_n$, since the signs are positive in the residue field. On degree zero $\mathsf B$ acts as $\overline{\mathsf D}_0$ on the spatial coefficient, fixing powers of $z_n$ as scalar factors. Also $H_n$ has initial form one. This proves \eqref{w24:eq:towerlog}. For $n>1$ the unscaled reduction modulo $(p,u)$ is zero.

The evaluation into the cyclotomic integers exists because $P_{n-1}$ is Eisenstein and $u^{e_n}/p$ is integral there. Its residue is $-1$ by the constant term of $P_{n-1}/p$. A term of weight $r$ evaluates to a multiple of $(\zeta_{p^n}-1)^r$, since the uniformizer gives $p$ order $e_n$. The symbol vanishes at the root. Evaluate $p^n\log\mathsf S=\log(\mathsf S^{p^n})$ as in Proposition~\ref{w24:prop:resone}. The scalar shift drops out and $H_n=1$, proving the first formula in \eqref{w24:eq:resn}. The initial calculation gives the second since the two powers of the same operator commute and the characteristic is $p$.

The geometric sum over the $p^n$ shifts gives the adjacent entries as before. In characteristic zero each zero of $[p^n]_q$ is simple by differentiation, and the nonzero adjacent entry detects the pole. This also applies to every lower primitive order by restriction to its own disc.
\end{proof}

\begin{example}[A vanished reduction]
At $p=n=2$ we have $e_n=2$, $s_n=1$ and $B_2=2$ on the $X$ entry. Even $2/(\zeta_4-1)$ reduces to zero. This agrees with the square of the strictly triangular curvature on a two-dimensional quotient. Formula \eqref{w24:eq:resn} specifies a layer, which can vanish for individual words. It does not assert that the valuation of every entry is exactly $s_n$.
\end{example}

On restricting to the preceding disc, $\Delta_{n+1}=\Delta_n P_n$ and $\mathsf K_{n+1}=P_n\mathsf K_n$. There $P_n$ is $p$ times a unit. Thus we cannot glue the displayed integral generators by unit changes alone. We next compute the module without a choice of generator.
%
\subsection{What the witness equation permits}
Use the rooted chart of \sref{4} with $d=P([q])$. Fix the divisor frame. For a square-zero variable $\epsilon$ consider the recorded ratio $1+\epsilon a$ and a witness with ordinary Witt coordinates $\epsilon h_i$ for $i\ge0$. The equation $[1+\epsilon a]^p=1+d h$ is precisely
\begin{equation}\label{w24:eq:tanideal}
                  P_i h_i=p a\quad (i\ge0).
\end{equation}
Here we use $\epsilon h_i$ for the coordinates of the whole witness denoted by $h$. In fact the ghosts of a Witt vector with these coordinates are $\epsilon p^i h_i$. Multiplication by $d$ acts diagonally by $w_i(d)$ on the coordinates, and the coordinates of $[1+\epsilon a]^p-1$ are all $\epsilon p a$. These are polynomial identities proved by ghost injection over torsion-free variables with $\epsilon^2=0$, so they remain true on rings killed by $p$. Recording the ratio makes the test meaningful even at the marked zero.

\begin{theorem}[Exact ideal of directions]\label{w24:thm:ideal}
Let $A=A_{n,w}$ or $A_n$ and write $e=e_n$, $s=s_n$. The image of the space of solutions of \eqref{w24:eq:tanideal} under projection to $a$ is
\begin{equation}\label{w24:eq:twoideal}
 I_n=\Delta_n A+\Delta_n\frac{u^{e-s}}p A .
\end{equation}
Over $A$ the projection is injective. For every nonempty alternating word this is also exactly the ideal of scalars $a\in A$ for which $a\mathsf D$ preserves the integral rows over $A_{n,w}$. For $n=1$ the ideal is principal. For $n>1$ it needs two generators at $(p,u,z_n)$ with the spatial variable omitted.
\end{theorem}
\begin{proof}
In $A[1/p]$ the factors $P_i$, $i<n$, are pairwise comaximal by the polynomial Euclidean algorithm over $\Q_p$. The quotient by each is the cyclotomic field with restricted spatial coefficients when present. For the latter assertion one can divide in the variable $u$ by the monic polynomial $P_i$. Here are details concerning the topology. Use the weighted norm defined by $\nu$. In reducing a monomial $u^j$ with $j\ge e_{i+1}$, replacing $u^{e_{i+1}}$ by lower terms of $-P_i+u^{e_{i+1}}$ never lowers weight, since those coefficients are multiples of $p$. The quotient terms lose at most $e_{i+1}$ in weight. Thus quotients and remainders of a converging series converge, with remainder of degree less than $e_{i+1}$. Its evaluation is injective by the field basis. The claim follows, and the quotient is a domain by expansion in $w$.

It follows that \eqref{w24:eq:tanideal} forces $a=\Delta_n b$ for $b\in A[1/p]$, with $\nu(b)\ge-s$ since $a$ is integral. Conversely this inequality suffices. For $i<n$ put
\[
                  h_i=b\prod_{\substack{0\le j<n\\j\ne i}}P_j .
\]
The product has weight at least $s$, by subtracting at most $e$ from $e+s$. For $i\ge n$ take $h_i=a/(P_i/p)$. Thus all witnesses exist and they are unique since the ring is a domain. In the monic basis $u^r z_n^k$ with $0\le r<e$, the bound on $b$ allows a single factor $1/p$ precisely for $r\ge e-s$. This proves \eqref{w24:eq:twoideal}.

For the operator, the bound in Theorem~\ref{w24:thm:tower} proves sufficiency because $a\mathsf D=b\mathsf K_n$. For necessity, if the operator is integral, reduction of $a\mathsf K_n=\Delta_n(a\mathsf D)$ at each primitive order $p^{i+1}$ forces $a$ to vanish there. Indeed $\mathsf K_n$ is the smaller return times the remaining factors, which at that root are powers of $p$. Some adjacent entry is nonzero in the domain by \eqref{w24:eq:resn}. Hence $\Delta_n$ divides $a$ after inverting $p$. The preceding weight argument applies.

For $s=0$ the second generator is $z_n$ times the first. For $0<s<e$ multiply the fractional factor $A+(u^{e-s}/p)A$ by $p$. The result is $(p,u^{e-s})$. In the local ring at the stated ideal neither generator divides the other. Modulo $p$ the indicated power of $u$ is nonzero, and modulo $u$ the element $p$ survives by setting $z_n=0$. A principal ideal with two generators in a local domain has one of the two as a generator, since their coefficients relative to a generator must generate the unit ideal. This proves the assertion.
\end{proof}

\begin{corollary}[No single bounded direction]\label{w24:cor:boundedzero}
Over the original ring $U$ the only solution of \eqref{w24:eq:tanideal} is zero. For a nonempty alternating system the only scalar $a\in U$ for which $a\mathsf D$ preserves the original integral rows is zero.
\end{corollary}
\begin{proof}
In the witness case $p a$ is divisible by each $P_i$. In the operator case evaluation on constant basis rows and the identity $\Delta_n(a\mathsf D)=a\mathsf K_n$ imply vanishing of $a$ at every primitive order, exactly as above. In either case $a$ vanishes at all those characters. Division by $P_i$ in $U$ is integral. Indeed in reducing $u^j$ each decrease of the exponent by at most $e_{i+1}$ gains a factor $p$ in the remainder, so the reductions converge in $(p,u)$, including the quotient terms before each reduction. Evaluation detects the remainder. Thus $a\bmod p$ is divisible by $u^{e_{i+1}}$ for every $i$, so it is zero. Divide $a$ by $p$ and repeat the vanishing argument in the characteristic-zero fields. Separation gives $a=0$, and regularity gives the assertion on the witnesses.
\end{proof}

\begin{example}[The second generator at four]
For $p=n=2$ the two directions are $\Delta_2=(2+u)(1+z_2+u)$ and $u\Delta_2/2$. The latter is integral since $u(2+u)/2=u+z_2$. The quotient $u/2$ itself is not integral. In degree zero for $\nu$, the second direction has initial form $z_2(1+z_2)$. This direction survives away from the two indicated points of the special line even though the first direction reduces to zero.
\end{example}

\begin{figure}[htbp]\KAnchor{tangent}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth]
\node(a) at (0,0) {$I_n$};
\node(b) at (5.5,0) {$\{(a,(h_i)):\ P_i h_i=pa\}$};
\node(c) at (0,-1.8) {$A_{n,w}$};
\node(d) at (5.5,-1.8) {$\operatorname{End}_{A_n}(A_{n,w}^{d+1})$};
\draw[->](a)--node[above]{$\simeq$}(b);
\draw[->](a)--node[left]{$a$}(c);
\draw[->](b)--node[right]{$\text{differentiation}$}(d);
\draw[->](a)--node[below,sloped,pos=.52]{$a\mathsf D$}(d);
\end{tikzpicture}
\caption{The two descriptions of an integral direction. The diagonal and the right side agree by Theorem~\ref{w24:thm:derivative}. The symbol determines the scalar on the lower left.}
\label{w24:fig:tangent}
\end{figure}

The zero result concerns a compatible integral direction in the original coefficient ring. It leaves the entire system of ideals on the increasing discs. Figure~\KLink{tangent} records the data at a fixed radius. Even at a fixed radius the solution module on a torsion test must be defined by \eqref{w24:eq:tanideal}. Its formation need not commute with tensor product. We next retain all its coordinates when changing charts.

%
\subsection{The exact loss under restriction}
We finish the comparison between the line of the boundary and the module of directions. In this subsection write $A=A_{n,w}$ and view the ideal $I_n$ in this ring. A homomorphism $I_n\to A$ is multiplication by a fraction. Indeed its value on $\Delta_n$ determines the fraction by cross multiplication, since $\Delta_n$ is regular.

\begin{proposition}\label{w24:prop:restrictionloss}
Let $I_n^\vee=\operatorname{Hom}_A(I_n,A)$. In the common fraction space we have
\begin{equation}\label{w24:eq:dualideal}
       I_n^\vee=\frac{(p,u^{s_n})}{\Delta_n},\qquad
       C(q)A=\frac{p^{n-1}}{\Delta_n}A .
\end{equation}
The operator $\mathsf D$ takes values in rows with coefficients in $I_n^\vee$. The least nonnegative integer $k$ for which $p^k\mathsf D$ takes values in rows over $C(q)A$ is $n-1$. This last assertion includes the one-grade system when the spatial variable is retained.

For $m>n$, the ideal generated over $A$ by the restrictions of all directions at level $m$ is
\begin{equation}\label{w24:eq:idealrestriction}
      I_m A=
        \begin{cases}
          p^{m-n}\Delta_n A,&p\ge3,\\
          2^{m-n-1}\Delta_n(2,u)A,&p=2 .
        \end{cases}
\end{equation}
In contrast, the fractional line generated by $C(q)$ restricts to the same line on every smaller disc.
\end{proposition}
\begin{proof}
Write $e=e_n$, $s=s_n$. A fraction inducing a homomorphism must be $b/\Delta_n$ with $b\in A$. By \eqref{w24:eq:twoideal} the only additional requirement is $b u^{e-s}/p\in A$. This is $\nu(b)\ge s$. The monic basis shows that these elements form $(p,u^s)$. The second formula is the factorization $p^{n-1}H(q)=\Delta_n H_n$ with $H_n$ a unit. This proves both descriptions of the lattices and the compatibility of the second by restriction. The weight estimate for $\mathsf K_n$ puts its entries on all integral rows in $(p,u^s)$, which proves the assertion about the dual.

Taking $k=n-1$ suffices for the line by \eqref{w24:eq:towerlog}. For necessity use the symbol. If $p^k\mathsf D$ has the indicated image, commute it with multiplication by $w$ and apply to a basis row. We obtain $p^k w(w-1)$ times that row. Membership in $C(q)A$ requires
\[
                 (k-n+1)e+s\ge0,
\]
because $\nu(w(w-1))=0$. As $0\le s<e$, this forces $k\ge n-1$. The same test applies when the connection matrix on constant rows vanishes.

Finally $\Delta_m/\Delta_n$ is $p^{m-n}$ times a unit on $A$, since $P_i/p$ is a unit for $i\ge n$. Restricting the two generators gives
\[
                I_m A=p^{m-n-1}\Delta_n(p,u^{e_m-s_m}) A .
\]
Here $e_m-s_m=(p-2)p^{m-1}+1$. For $p\ge3$ this is at least $e_n$, and $u^{e_n}\in p A$. For two the exponent is one. This proves \eqref{w24:eq:idealrestriction}.
\end{proof}

\begin{example}[Restriction to the first disc]
At three the second disc supplies the ideal $3F A_{1,w}$ on the first disc. At two it supplies $F(2,u)A_{1,w}=2F A_{1,w}$ since $u=2z_1$. At the next dyadic restriction, from level three to level two, $(2,u)$ is strictly larger than $(2)$ since $u$ survives in $\mathbb F_2[z_2,w,u]/u^2$. Thus the distinction at two in \eqref{w24:eq:idealrestriction} can be invisible on the first disc.
\end{example}

Consequently the same fractional boundary line works across all the discs, with nontrivial action at every primitive character. For instance the label $1+p^n$ acts by $1/(1+p^n)$ at a primitive $p^n$th root. A bounded scalar power of $p$ cannot put the whole logarithmic operator in this line simultaneously on all discs. The dual ideals describe an integral target at each radius. Their dependence on the radius is part of the result.
%
\chap{Differentiating the marked arrows}{witnessderivative}
We now identify the operator by following an actual family of arrows. This will permit comparison of all entries, including when the two coordinates on the overlap differ by a complement. The geometric input is the existence of the transport on the marked groupoid, as specified in Corollary~\ref{w24:cor:local}. The differentiation argument below uses no mixed trace formula.

\subsection{The tangent of a recorded divisibility equation}
Over any ring of \sref{2}, write $t=d_0$. A tangent to the same-label arrows of $\Y$ with divisor frame fixed and ratio $1+\epsilon a$ is given exactly by
\[
       t h_0=a,\qquad w_{p,i}(d)h_{p,i}=a\quad(p\ \text{prime},\ i\ge1).
\]
The actual witness has coordinates $\epsilon h_0,\epsilon h_{p,i}$. The same calculation as in \eqref{w24:eq:tanideal} gives this simultaneous description. On the $p$th root chart the right hand side in the surviving component is $p a$, where $a$ now describes the motion of the root. The map on tangent data sends $a$ to $p a$ and keeps the witness. At a zero of the section it is still the ratio, rather than just the motion of the value, that is recorded.

On any such test the tangent arrows add at the identity. Products of two Witt elements with square-zero coordinates in the same ideal $(\epsilon)$ vanish, and their sum is componentwise addition. Both assertions follow on universal variables by ghosts and then by specialization. These facts give a module of directions before specifying a bundle. An arrow acts on columns by a matrix from source to target. Write its first variation at the identity as $I+\epsilon L(a,h)$. Thus the induced operator on rows is
\begin{equation}\label{w24:eq:actualderivative}
             b\longmapsto a\theta b+b L(a,h).
\end{equation}
This expression is linear in the tangent data, by the linear terms of the coordinate functions of a matrix. A different splitting gives the usual connection change by the product rule. We compute the matrix in the cyclic frames.

\subsection{Dividing a long step, including its witness}
Work in $A_{n,w}$ for fixed $n$. Take $k\ge n$ and write $m=p^k$, $c_k=p^{k-n+1}u$. On the rooted chart the $m$-step arrow has ratio $q^m$ and the Witt witness
\begin{equation}\label{w24:eq:longwitness}
           h^{(k)}=([q]-1)[m]_{[q]^p}.
\end{equation}
Indeed multiplication by $d=[p]_{[q]}$ gives $[q]^{pm}-1$. The formula also follows by composing the elementary arrow of ratio $q$ and witness $[q]-1$ using \sref{3}. In the universal ring all ghosts $P_i$ are regular, so this elementary witness is unique. We use the cyclic identification of the elementary transport with $A$ from \scite{147}{5}.

\begin{lemma}\label{w24:lem:witnesslimit}
Every ordinary coordinate $h^{(k)}_i$ and $q^m-1$ belong to $c_k A_n$. With $h_i$ the solution of \eqref{w24:eq:tanideal} for $a=\Delta_n$, one has
\[
 \frac{q^m-1}{c_k}\longrightarrow \Delta_n H_n,\qquad
 \frac{h^{(k)}_i}{c_k}\longrightarrow h_i H_n
 \quad\text{for each }i\ge0 .
\]
The divisibility bound is uniform in $i$.
\end{lemma}
\begin{proof}
Put $T_j=P_j/p$ for $j\ge n$. These units satisfy
\[
        \prod_{j=n}^{b-1}T_j
        =\frac{[p^{b-n}]_{q^{p^n}}}{p^{b-n}}
        \longrightarrow H_n .
\]
For the limit expand $[N]_{1+v}/N$ with $v=pu\Delta_n$. Its coefficient of $v^{a-1}$ is $\binom{N-1}{a-1}/a$, tending to $(-1)^{a-1}/a$ for $N$ running through increasing $p$-powers. The terms tend uniformly to zero with $a$ since $v$ is a multiple of $p$. This proves the product limit and the ratio assertion by taking $b=k$.

In the fraction field the divided ghost at index $i$ is
\begin{equation}\label{w24:eq:divghost}
 \frac{w_i(h^{(k)})}{p^i c_k}
 =\frac{\prod_{0\le j\le k+i,\ j\ne i} P_j}{p^{k-n+1+i}}
 = h_i\prod_{j=n}^{k+i} T_j .
\end{equation}
Here $h_i=p\Delta_n/P_i$ is the integral expression from Theorem~\ref{w24:thm:ideal}, also for $i\ge n$. Formula \eqref{w24:eq:divghost} proves integrality for the divided ghosts. Passing successively to ordinary coordinates, each lower correction after division has the form
\[
           p^{-r}c_k^{p^r-1}
                    \left(h^{(k)}_{i-r}/c_k\right)^{p^r},
                     \qquad 1\le r\le i .
\]
By induction the last factor is integral. The preceding factor is divisible by $p^{k-n}$ because $(k-n+1)(p^r-1)-r\ge k-n$. Thus the divided coordinates are integral for all $i$, and these corrections tend to zero. This proves the lemma without cancelling ghost coordinates in a torsion ring.
\end{proof}

\begin{theorem}[Differentiation of the cyclic transport]\label{w24:thm:derivative}
For every integral solution $(a,h)$ on $A_{n,w}$ the operator \eqref{w24:eq:actualderivative} equals $a\mathsf D$. In particular the direction $(\Delta_n,h)$ of Lemma~\ref{w24:lem:witnesslimit} gives exactly $\mathsf K_n$.
\end{theorem}
\begin{proof}
First take that direction. For a polynomial in any finite list of the arrow coordinates subtract its identity value and divide by $c_k$. By Lemma~\ref{w24:lem:witnesslimit} the limit is its differential on $(\Delta_n,h)$ multiplied by $H_n$. Indeed the terms of degree at least two in the changes are multiples of $c_k$ after this division. The same holds for any inverted coordinate which is a unit at both arrows, by the difference formula for reciprocals.

We specify the continuity used for a transport function. On the same-label affine of straight presentations its entries, in the chosen free frames, are compatible functions on the universal rings with $p$ and the deformation parameter nilpotent. We can restrict both endpoints to the cyclic chart, fixing $q$ and the divisor. Its ratio affine is given by $b$ a unit, $x'=bx$ and $[b]^p=1+d h$ with all ordinary witness coordinates. The unit denominators at the marked charts are retained. Equivalently one can use $w'=w/(b+(1-b)w)$ where this inverse exists. The elementary arrows and the tangent arrows lie there. On this restricted affine the entries are represented by limits of polynomials with the indicated inverses modulo $(p,u)^j$. To see this, evaluate on the universal quotient of the coordinate ring at each such order. Lift the first representative and lift each successive difference in $(p,u)^j$ by the same ideal of the polynomial presentation. This is possible by compatibility in the quotient rings. The analogous assertion applies on a localization with free adapted frames.

The source coefficient parameters $p,u$ are fixed throughout. After the divided difference, each such lifted difference still evaluates in $(p,u)^j A_{n,w}$ by uniform divisibility for every coordinate. The same estimate holds for its differential. Those ideals tend to zero $p$-adically since $u^{e_n}=p z_n$. Hence the polynomial calculation applies to the transport, including dependence on arbitrarily high Witt coordinates. It applies to rows as well, with the target spatial change contributing the first term of \eqref{w24:eq:actualderivative}.

On the other hand the action of the long step is $\mathsf S^m$. We have
\[
 \frac{\mathsf S^m-I}{c_k}
 =p^{n-1}\sum_{j=1}^{m}\binom{m-1}{j-1}
                  \frac{u^{j-1}}j\,\mathsf B^j
             \longrightarrow p^{n-1}J .
\]
The weights in Theorem~\ref{w24:thm:tower} give a uniform tail bound. Divide the two limits by the unit $H_n$ to obtain the claim. Finally, for any solution, multiplication by $\Delta_n$ makes it $a$ times the displayed solution by uniqueness of the witnesses. Linearity of the differential and regularity of $\Delta_n$ prove the assertion for the entire ideal, including its second generator.
\end{proof}

\subsection{Changing the marked coordinate}
On an ordinary unit overlap write $X=[x]^p$, $Y=[y]^p$ in the local equations. For the change $g$ between these coordinates write the given arrow in affine form
\begin{equation}\label{w24:eq:mixedwitness}
              d'=dv,\qquad Y=g(X)+d k .
\end{equation}
The function $g$ is a composition of the identity, the complement and the reciprocal, on the opens where they are defined. This is the ordinary witness convention of \scite{139}{4--5} and \sref{4}. We use $k$ here for the actual witness of the arrow. Let $M$ denote its matrix in the column convention.

Choose tangent data $(a,h)$ at $x$ and $(a',h')$ at $y$, holding both divisors fixed. Denote the corresponding square-zero Witt elements by $\dot h,\dot h'$. Form the new arrow between the moved endpoints by replacing the witness by
\begin{equation}\label{w24:eq:movek}
                  k'=k+vY\dot h'-g'(X)X\dot h .
\end{equation}
Let $\delta M$ be the coefficient of $\epsilon$ in its matrix, allowing both endpoints and the witness to move. For a reciprocal the term $g'(X)$ means $-X^{-2}$.

\begin{theorem}[Mixed comparison in all matrix entries]\label{w24:thm:mixedall}
For every bundle transport on these marked arrows,
\begin{equation}\label{w24:eq:mixeddifferential}
                   L_y(a',h')M=\delta M+M L_x(a,h).
\end{equation}
This identity holds on torsion tests with the full witnesses. For a change of divisor frame or of marked equation it is compatible with composition of arrows. In cyclic frames the operators in it are the ones in Theorem~\ref{w24:thm:derivative} on restriction of the corresponding tangent data. For general torsion directions the differential itself defines the action.
\end{theorem}
\begin{proof}
The ordinary changes at the endpoints are $X\mapsto X+dX\dot h$ and $Y\mapsto Y+d'Y\dot h'$. In the $g$ coordinate the source change has witness $g'(X)X\dot h$. Indeed for inversion the divided difference before linearization is $-1/(X X_{\rm new})$, which has the asserted effect on a square-zero witness. For complementation it is $-1$, and the chain rule follows by composition. The two paths have exactly the same composite witness because
\[
                 g'(X)X\dot h+k'=k+vY\dot h' .
\]
Thus the square commutes as arrows even when $d$ has a kernel. Taking matrices gives
\[
       (M+\epsilon\delta M)(I+\epsilon L_x)
                    =(I+\epsilon L_y) M.
\]
The linear coefficient proves \eqref{w24:eq:mixeddifferential}. Formula \eqref{w24:eq:movek} is composition with the inverse of the source tangent and the target tangent. Intermediate tangent arrows therefore cancel on a string. The last assertion follows from the preceding theorem by pullback.
\end{proof}

In Figure~\KLink{markedderivative} we change both endpoints before reading the witness on the lower edge.
\begin{figure}[htbp]\KAnchor{markedderivative}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth]
\node(a) at (0,0) {$(d,x)$};
\node(b) at (6,0) {$(d',y)$};
\node(c) at (0,-2) {$(d,x(1+\epsilon a))$};
\node(d) at (6,-2) {$(d',y(1+\epsilon a'))$};
\draw[->](a)--node[above]{$(v,k)$}(b);
\draw[->](c)--node[below]{$(v,k')$}(d);
\draw[->](a)--node[left]{$\dot h$}(c);
\draw[->](b)--node[right]{$\dot h'$}(d);
\end{tikzpicture}
\caption{The correction on the bottom edge is an equality in the additive Witt group. Forgetting the bottom witness would not specify which matrix to differentiate.}
\label{w24:fig:markedderivative}
\end{figure}

\subsection{Logarithmic returns on a mixed overlap}
Take the two cyclic charts at the same primitive $p^n$th root and the same divisor frame, with $v=1$. Write $X_n=x^{p^n}$, $Y_n=y^{p^n}$. In the next statement both $B_n$ are the matrices of \eqref{w24:eq:resn} in their respective frames. It suffices on the second chart that its step be regular, upper unipotent and the identity modulo $u$. Lemma~\ref{w24:lem:identitystep} gives the last condition for a regular system with the stated prime square. The proof of Theorem~\ref{w24:thm:derivative} for the direction $\Delta_n$ uses only these properties and the actual lift transport.

\begin{corollary}\label{w24:cor:allreturns}
With the specified frame and any given mixed witness, $Y_n=g(X_n)$ and
\begin{equation}\label{w24:eq:allreturns}
         M B_n(x) M^{-1}=\frac{g'(X_n)X_n}{Y_n}\,B_n(y).
\end{equation}
For $n=1$ reduction to the special fiber gives the same formula for $\Psi_x,\Psi_y$. In particular the two curvature matrices are compared in every gap, with the logarithmic change of coordinate.
\end{corollary}
\begin{proof}
Take ghost $n-1$ of \eqref{w24:eq:mixedwitness}. The divisor ghost is $P_{n-1}=0$, giving the claimed equality of coordinates. Specialize the tangent solution for $\Delta_n$. Its scalar is zero and its only possibly nonzero coordinate has index $n-1$ and value $\prod_{j<n-1}P_j$, with empty product one. This follows from the integral product formulas in Theorem~\ref{w24:thm:ideal}. Take the target tangent to be the corresponding solution times $g'(X_n)X_n/Y_n$. Multiplication on that one square-zero coordinate acts by ghost $n-1$, so the two corrections in \eqref{w24:eq:movek} agree. Both points and the entire witness remain fixed. Thus $\delta M=0$ and \eqref{w24:eq:mixeddifferential} proves the identity. No cancellation in the overlap ring is needed. For $n=1$ apply Proposition~\ref{w24:prop:resone} to both frames.
\end{proof}

For the complement the factor is $-X_n/Y_n$. In gap one, in common graded frames at $n=1$, multiplying the relation by $p(\zeta_p-1)Y_1$ gives \eqref{w24:eq:mixreturn}. At higher gaps one must take the logarithm and conjugate by $M$. For instance in size three put $M=I+r e_{01}+s e_{12}+t e_{02}$. If the source return is $I+A e_{01}+B e_{12}+C e_{02}$, the top entry of its conjugated logarithm is
\[
                         C-AB/2+rB-sA .
\]
This is computed first over characteristic zero. The normalized matrix as a whole is integral by \eqref{w24:eq:resn}. Simply applying the adjacent trace rule to $C$ would lose all three correction terms.

\subsection{The prime modification}
On tangent data the map induced by Witt Frobenius is
\[
                (a,(h_i)_{i\ge0})\longmapsto
                        (p a,(p h_{i+1})_{i\ge0}) .
\]
This follows by taking the shifted ghosts on the square-zero ideal universally. The equations for $Fd$ follow at once from those for $d$. In particular the construction respects the rooted ratio and the marked arrow under \scite{139}{6}. For the matrix $G:\Phi^*E\to E$, let $L_\Phi$ denote the action on the image direction. Naturality at the tangent arrow gives
\[
                L_x G=\delta G+G L_\Phi .
\]
Indeed $G_{\rm new}(I+\epsilon L_\Phi)=(I+\epsilon L_x)G$. This argument uses both the new point and the new witness under $\Phi$. Since the divisor is fixed, differentiating a row $P^i H_{ij}$ leaves the factor $P^i$. The inverse-numerator identities of \cross{localapplication} persist by the same pullback. We never invert the modification at a root.

These arguments compare the infinitesimal actions of a given descent system on the entire mixed groupoid. They do not construct that system from the elementary step alone. In applying them to the alternating flags we continue to use the atlas and extension theorem of Corollary~\ref{w24:cor:local}.
%
\chap{A presentation by finite multisets and their limits}{cyclesource}
We seek a description in which the power operations, the divisor test and the scalar line arise before we choose a word or a prime. We start with tensor products of multisets on the affine line. This gives a particular answer to the comparison problem of \cross{recognition}. The construction also makes it possible to specify which inputs to that problem we have retained.

\subsection{The coefficient ring}
For an ordinary ring $R$ use the series
\[
     \mathcal C(R)=1+Z R[[Z]],\qquad
     \alpha(x)=(1-xZ)^{-1},\qquad \tau(f)=[Z]f .
\]
Addition of elements of $\mathcal C$ is multiplication of series. The empty multiset has series $1$. For finite lists of letters form a product by the rule
\begin{equation}\label{w24:eq:tensoralph}
 \left(\prod_i\alpha(x_i)\right)\star
 \left(\prod_j\alpha(y_j)\right)=\prod_{i,j}\alpha(x_i y_j).
\end{equation}
We require the coefficients through $Z^b$ to be polynomial laws in the input coefficients through the same order, for all $b$. A letter equal to zero may be inserted in either list. We use $\tau$ as the ordinary trace. A change of a letter to its $m$th power on every finite list will be denoted by $F_m$.

\begin{lemma}\label{w24:lem:multisets}
These prescriptions define uniquely a functorial commutative ring with unit $\alpha(1)$, a ring homomorphism $\tau$ and commuting power operations $F_m$ with $F_m F_j=F_{mj}$. Computing $F_m$ through order $b$ is allowed to use input through order $mb$.
\end{lemma}
\begin{proof}
For lists of at least $b$ variables, a coefficient of degree $k\le b$ in \eqref{w24:eq:tensoralph} is separately symmetric, of degree $k$ in each alphabet. The integral theorem on symmetric polynomials expresses it in elementary functions through degree $k$. These are polynomials in the first $k$ coefficients of the corresponding series by taking the inverse series. Conversely those coefficients are algebraically independent in the indicated range by the triangular change from elementary functions. One proof of the integral assertion subtracts the product of elementary functions with the same highest lexicographic monomial as a given symmetric polynomial, successively in each degree. For a decreasing exponent sequence $\lambda$ the powers in that product are $\lambda_i-\lambda_{i+1}$, giving leading coefficient one. The same leading terms prove independence. Inserting zero letters proves stability as list length increases.

This proves existence and uniqueness of the product laws. The corresponding degree for $F_m$ is $mk$, so the same proof works with the larger input bound. Every finite coefficient of the ring and power identities can now be tested on sufficiently long independent lists. They hold there by list operations. Additive inverses are reciprocal series. The coefficient of $Z$ gives the trace identity.
\end{proof}

Write $\tau_j=\tau F_j$. For the next result we impose a single condition on an element $d$ over a ring. For every map to an algebraically closed field $K$ require
\begin{equation}\label{w24:eq:geometricimage}
  \operatorname{im}\bigl(d\star -:\mathcal C(K)\to\mathcal C(K)\bigr)
                   =\ker\bigl(\tau:\mathcal C(K)\to K\bigr).
\end{equation}
Thus the only ordinary quotient left by multiplication is the trace. We impose this condition on divisors only. The arrows below are evaluated on all rings.

\begin{theorem}[Geometric image criterion]\label{w24:thm:geomimage}
With their indicated ring laws the series identify naturally with the full presentation of \sref{31}. Condition \eqref{w24:eq:geometricimage} is equivalent to exactly the three geometric tests there, including primitivity in positive characteristic.
\end{theorem}
\begin{proof}
Factor uniquely
\[
       f(Z)=\prod_{j\ge1}(1-c_j Z^j)^{-1}.
\]
After the factors of lower index have been removed the coefficient of $Z^j$ determines $c_j$. These are mutually inverse integral polynomial changes at every truncation. By evaluation on independent finite lists,
\[
       \sum_{j\ge1}\tau_j(f) Z^j=Z f'(Z)/f(Z),\qquad
       \tau_j(f)=\sum_{i\mid j} i c_i^{j/i}.
\]
Since the traces are ring homomorphisms, the laws are the full Witt laws on universal torsion-free rings by triangular injection and hence on all rings. The letter $\alpha(x)$ is the straight representative. We use additive ring notation below.

In characteristic zero the traces identify the ring with the product of copies of $K$ by triangular inversion. The image criterion says precisely that the first trace vanishes and every other trace is a unit.

In characteristic $p$ use the map
\begin{equation}\label{w24:eq:cycledecomp}
       \mathcal C(K)\longrightarrow\prod_{p\nmid m} W_p(K),
       \qquad f\longmapsto\bigl((F_m f)|_{1,p,p^2,\ldots}\bigr)_m .
\end{equation}
This is an isomorphism. In the coordinate of index $p^i$ in the $m$th component the newest variable $c_{mp^i}$ has coefficient $m$, and all others have smaller index. Indeed compare the trace at $mp^i$ with the $i$th ghost of the component universally, where cancellation of $p^i$ is valid. The coefficient $m$ is invertible in $K$, so recursion gives the inverse. The ring structure follows by restriction of the ghost laws.

For $p=2$, Figure~\KLink{prime-columns} locates the index $12$ in the column beginning at $3$. In that column multiplication of the index by two advances one Witt slot.
\KDiagram{prime-columns}{A finite part of the decomposition $n=m2^i$ with $m$ odd. The entry at $(m,i)=(3,2)$ uses $c_{12}$ with coefficient $3$, a unit in characteristic two.}

The trace $\tau$ is the first coordinate of the component $m=1$. In every other component surjectivity of multiplication means that the first coordinate $\tau_m(d)$ is nonzero, by the unit test. In component one the kernel is the image of $V_p$. Write $d^{(1)}=V_p(D)$ when $\tau(d)=0$. The identity $V_p(D)z=V_p(D F_p z)$ follows from ghosts. Over $K$ the Frobenius is coordinatewise $p$th power and is surjective by perfection. For the coordinate assertion compare successively the shifted ghost with the ghost of the coordinatewise powers over the integers. At stage $i$ the extra term is divisible by $p^{i+1}$ and each previous difference is divisible by $p$ before taking its indicated power. The binomial theorem then gives divisibility by $p^{i+1}$ for its weighted contribution. This proves the asserted congruence after cancelling $p^i$ universally. Consequently $V_p(D)$ generates the kernel exactly when $D$ is a unit, that is, when $c_p\ne0$. These are exactly the tests of \sref{31}.
\end{proof}

\begin{example}[Why a field test needs the image]
Over $\overline{\mathbb F}_2$ in component one, the elements $V_2(1)$ and $V_2^2(1)$ both have trace zero. Every positive ghost in that component vanishes for both. Only the former generates the trace kernel. Indeed the latter has second ordinary coordinate zero and cannot produce $V_2(1)$ by multiplication. Set the other components to one using \eqref{w24:eq:cycledecomp}. The example then satisfies every required nonvanishing test on indices prime to two in both cases.
\end{example}

\subsection{Marked equations and the two-term complex}
The following choice specifies the geometric problem on the series ring. We use the three ordinary logarithmic charts of the ordered marked projective line. On each retain its local equation $a$ with $1-a$ a unit and lift it by the one-letter operation. The lift is forced among unital multiplicative natural laws on the affine monoid with trace the identity. Indeed each trace of such a law is a polynomial over $\Z$ in a universal variable $x$. Comparing coefficients in the multiplicativity identity makes it $x^{b_j}$ for some $b_j\ge0$. Since $\tau_{pj}\equiv\tau_j^p\bmod p$ on polynomials, equality of monomials modulo $p$ gives $b_{pj}=p b_j$. Starting with $b_1=1$ gives $b_j=j$ and universal trace injection proves uniqueness. On the local root charts this same lift is applied to the $p$th power of the section.

For each divisor satisfying \eqref{w24:eq:geometricimage} use the two-term complex of additive groups
\begin{equation}\label{w24:eq:cyclecomplex}
                  \mathcal C(R)\xrightarrow{\ d\star-\ }\mathcal C(R).
\end{equation}
By a path from $A$ to $B$ we mean a degree-one element $k$ with $B-A=d k$. The paths form the action groupoid of this homomorphism. In changing the presentation to $d'=d v$ by a unit, degree-one elements of the new presentation map to the old ones by $v$. These conventions imply the sum $k+v k'$ on successive ordinary paths.

On a chart a change of equation is a ratio $b$ with $a'=ba$ and a path from $1$ to $\alpha(b)$, keeping the ratio also at the marked zero. Composing ratios multiplies them and translates the second path by $\alpha(b)$ before addition. On a change of chart both equations are units. Use paths between the lifted ordinary points in a common affine coordinate. A change of coordinate $g$ transports a path from $A$ to $B$ by the divided difference of $g$ at these endpoints. For the complement this is $-1$, for the reciprocal it is $-1/(AB)$. On the unit open the passage from a ratio path to an ordinary one multiplies it by $\alpha(a)$. We impose faithfully flat descent of these data over the input rings.

\begin{theorem}[Comparison for the series presentation]\label{w24:thm:cyclesource}
The resulting ringed groupoid after descent is equivalent to $\Y$. The equivalence preserves the ordinary coefficient ring, the three section lines, all orders of $\tau(d)$, the local root projection and the witness actions. On $p$-nilpotent tests the operation on the surviving component induced by $F_p$ gives the local modification problem of \sref{28}, including its integral inverse numerators.
\end{theorem}
\begin{proof}
By Theorem~\ref{w24:thm:geomimage} objects are full Witt presentations satisfying precisely the field tests of \sref{31}. Ratios carry the single-label equations of \sref{3}. For a changed label write the homogeneous columns as $S_i(X_i,1)^{\rm tr}$ as in \sref{4}. The denominator $S_i$ on the overlap is a unit because it is one or a straight unit. The path $X_j-X_i=d_i k$ is equivalent to the lower-left witness $-S_i S_j k$. The determinant identity and the two first-column expansions of \sref{4} take path addition to \eqref{w24:e:3}, without cancellation of $d_i$. These are identities on the full ring, since the expansions only use the two by two matrix laws. For inversion the composition formula follows also from
\[
   \frac{-k}{AB}+\frac{-v k'}{BC}
       =\frac{-(k+v k')}{AC},
       \qquad B-A=d k,\quad C-B=dv k' .
\]
Multiplication by $ABC$ cancels the two occurrences of $d v k k'$. Complementation is additive with sign. Thus the comparison includes inverse arrows and all strings.

We have reached the full groupoid of \sref{31} before forgetting any coordinates. The restriction of \sref{33} is fully faithful on arrows and locally surjective on objects. Its cover adjoins the missing coordinates and inverts their mixed traces. The nonempty-fiber argument there applies to every base change, so the cover also refines any required pullback cover. In the reverse direction all constructions preserve the input ring and hence faithfully flat covers. This proves equivalence after descent with the specified coefficient rings. The equality of $\tau(d)$ and the first coordinate gives the assertion on orders. The section lines and their roots are preserved since the equations and recorded ratios are unchanged.

On a $p$-nilpotent test first project to the surviving $p$-component, as in \sref{4}. The power $F_p$ shifts its ghosts and acts as the usual Witt Frobenius by universal injection. On a letter it raises the letter to its $p$th power. It respects the divided differences on the indicated opens. Thus taking this operation on the surviving component and restoring the irrelevant components up to their unique identifications gives exactly \sref{28}. We make no assertion that $F_p d$ satisfies the global field tests in all components. The divisor frame changes by the same $v_0^{-1}$ and the value of its map is still $t$. Therefore both inverse-numerator equations are carried to the identical equations. This last step needs no division at a zero of $t$.
\end{proof}

The hypothesis of a path in \eqref{w24:eq:cyclecomplex} is substantial. For example the zero map in a complex of nonzero groups gives every object the entire source group as automorphisms. Its ordinary cokernel loses these arrows. Theorem~\ref{w24:thm:cyclesource} derives the arithmetic comparison for the specified complex and marked paths. It does not deduce a path convention from the set of residual points.
%
\chap{A determinant of the same complex}{determinantlimit}
The complex \eqref{w24:eq:cyclecomplex} also gives the factors of the weight line. We compute its tangent determinant relative to the zero-trace divisor. This calculation will identify a single rational series at every prime, before passage to the real character.

\subsection{Removing the invertible directions}
In ordinary series coordinates $c_j$, linearize multiplication by $d$ at the additive identity. Through order $b$ this gives a map of free modules of rank $b$. Its matrix is diagonal with entries $\tau_j(d)$ for $1\le j\le b$. Indeed at a square-zero input the $j$th trace is $j\epsilon h_j$. Compute the output over universal torsion-free variables and then specialize. This also proves that on these coordinates an arrow $v$ acts by the diagonal $\tau_j(v)$. Thus the positive indices split individually in the tangent complex. We can discard the summands whose differential is a unit on the whole geometric locus.

\begin{lemma}\label{w24:lem:essentialindices}
Among $j>1$ the surviving indices are precisely the prime powers.
\end{lemma}
\begin{proof}
On a geometric field of characteristic $p$, write $j=p^a m$ with $p\nmid m$. Then $\tau_j(d)=\tau_m(d)^{p^a}$. By Theorem~\ref{w24:thm:geomimage} this is nonzero whenever $m>1$. In characteristic zero all $j>1$ give nonzero traces. The field criterion for a unit proves the assertion for mixed indices. For $j=p^a$ the trace vanishes in characteristic $p$ and such fields occur, for example by taking $V_p(1)$ and unit components in \eqref{w24:eq:cycledecomp}. This proves necessity. A discarded two-term complex is contractible by the inverse of its differential.
\end{proof}

Put $t=\tau(d)$ and $d^\circ=d-\alpha(t)$, the unique additive subtraction of the single letter with this trace. In the surviving positive directions the two tangent matrices at $d$ and $d^\circ$ have entries
\[
               \tau_{p^i}(d),\qquad
               \tau_{p^i}(d^\circ)=p b_{p,i}(d).
\]
We keep the trace direction itself unnormalized, with determinant $t$. For $t^N=0$ over the rationals form the relative determinant
\begin{equation}\label{w24:eq:relativdet}
       D_{\rm rel}(d)=t\prod_{\substack{p^i<N\\ i\ge1}}
                 \frac{\tau_{p^i}(d)}{\tau_{p^i}(d^\circ)} .
\end{equation}
Extra factors are one, so increasing the tangent truncation has no effect once it contains the indicated indices. This relative determinant uses the same input coordinates in both maps. A common change of bases cancels on each positive summand.

\begin{theorem}[The integral line of the relative determinant]\label{w24:thm:detline}
The rational sections \eqref{w24:eq:relativdet} have a canonical integral transition obtained by computing their ratio before truncation. This transition gives $\LL$ under Theorem~\ref{w24:thm:cyclesource}, and the section is precisely $D$ of \sref{29}. On the based $p$-cyclic presentation in the frame \eqref{w24:e:5} the determinant through the $p$-indices $1,p,\ldots,p^{b-1}$, normalized at the trivial character, has scalar
\begin{equation}\label{w24:eq:averagedtrace}
                  H^{[b]}(q)=\frac{[p^b]_q}{p^b}.
\end{equation}
These scalars converge coefficientwise to one and the same rational series $H(q)$ at every prime. On each $A_n[1/p]$ the convergence also holds in the weighted topology. In particular in the cyclic frame the unnormalized section has scalar $pH(q)$.
\end{theorem}
\begin{proof}
With $d'=dv$ the ratio computed over the universal rational variables with the trace factor removed symbolically is
\[
 \tau(v)\prod_{p^i<N}
          \frac{b_{p,i}(d)\,\tau_{p^i}(v)}{b_{p,i}(d')} .
\]
All indices in such products have $i\ge1$. Each quotient is an integral unit by the field test. For omitted indices it is one by \eqref{w24:e:2}. The ratios compose by multiplication and agree with \eqref{w24:e:4}. In particular the integral formula specializes independently of any cancellation in a particular test ring. If two all-order transitions give the same section equation with the specified determinant in these frames, they agree. Over rational universal variables work one order further and cancel $t$ using the successive layers of Lemma~\ref{w24:thm:flat}, then use integer torsion-freeness. For the full presentation one may use the same calculation on the projected arrows, or the unique mixed lifts of \sref{33} after the faithfully flat refinements there.

For the cyclic calculation, first discard the off-prime factors by their inverse in \eqref{w24:e:5}. They are integral units there. At finite depth use the matching partial frame $\prod_{i=1}^{b-1}b_{p,i}(d)$ for the remaining positive directions. Multiplication by this frame gives
\[
         P_0\prod_{i=1}^{b-1}\frac{P_i}{p}
                 =p\,\frac{[p^b]_q}{p^b}.
\]
The value at $q=1$ is $p$. Thus the normalization in \eqref{w24:eq:averagedtrace} is forced by division by the value at the trivial character. This operation concerns a rational section. It does not divide the integral prime modification by $p$. The partial frames converge to the frame of \sref{9}. We take matching partial products first, since the nilpotent trace of a finite-order rational test cannot simply be replaced by an arbitrary $P(q)$.

In degree $j$ the normalized expression has coefficient
\[
               \frac1{j+1}\binom{p^b-1}{j}
                  \longrightarrow \frac{(-1)^j}{j+1}
                        \qquad\text{in }\Q_p .
\]
For $b\ge n$ the expression on $A_n[1/p]$ is $p^{1-n}\Delta_n$ times the product in Lemma~\ref{w24:lem:witnesslimit} ending at $b-1$. This gives the asserted stronger convergence to $p^{1-n}\Delta_n H_n=H(q)$. In particular the cyclic value is defined by this convergent calculation, with no evaluation of an infinite rational section on arbitrary real divisors.
\end{proof}

The two columns in Figure~\KLink{determinant} distinguish the finite limit from the normalization on the real line.
\begin{figure}[htbp]\KAnchor{determinant}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,every node/.style={font=\small}]
\node(a) at (0,0) {$d\star-$ on the path complex};
\node(b) at (0,-1.55) {$t\displaystyle\prod_{p^i<N}\frac{\tau_{p^i}(d)}{\tau_{p^i}(d^\circ)}$};
\node(c) at (-3.1,-3.4) {$[p^b]_q/p^b$};
\node(d) at (3.1,-3.4) {$\LL,\quad U(d,v)$};
\node(e) at (-3.1,-5) {$H(q)=\log q/(q-1)$};
\node(f) at (3.1,-5) {$\|\eta(Q)\|=H(Q)^{-1}$};
\draw[->](a)--node[right] {relative tangent determinant}(b);
\draw[->](b)--node[above,sloped] {cyclic frame}(c);
\draw[->](b)--node[above,sloped] {frame change}(d);
\draw[->](c)--node[left] {$b\to\infty$ in $\Q_p$}(e);
\draw[->](e)--node[above] {positive character}(f);
\end{tikzpicture}
\caption{The last arrow uses the normalized vector on the real character line. The limit in the left column is taken at a finite prime. Substitution of a fixed real number into that sequence of polynomials would give a different limit.}
\label{w24:fig:determinant}
\end{figure}

\subsection{The letter of the cyclic presentation}
The letter used to form the divisor also supplies the power comparison. In the series ring put
\[
             d(q)=1+\alpha(q)+\cdots+\alpha(q)^{p-1}.
\]
The operations in this display are ring operations, so its traces are $[p]_{q^j}$. We use its $p$-component. For a unit winding $h$ the identity
\[
      d(q^h)[h]_{\alpha(q)}=d(q)[h]_{\alpha(q)^p}
\]
is just grouping the same finite multiset in two ways. The denominator $[h]_{\alpha(q)}$ is a unit on the $p$-component by its first coordinate. This gives the divisor arrow, before any evaluation at a root. Its product of trace ratios through index $p^{b-1}$ is
\begin{equation}\label{w24:eq:telescopetrans}
             \prod_{i=0}^{b-1}\frac{[h]_{q^{p^{i+1}}}}{[h]_{q^{p^i}}}
               =\frac{[h]_{q^{p^b}}}{[h]_q}
               \longrightarrow\frac{h}{[h]_q}.
\end{equation}
The limit follows from $q^{p^b}\to1$ on every fixed disc. This is the source-to-target factor. Its inverse is $R_h$ on the normalized step line, including at the primitive characters. Formula \eqref{w24:eq:telescopetrans} uses no quotient of two zero values of $H$.

The group of invertible individual letters is represented by $\Z[T,T^{-1}]$, since $\alpha(x)\alpha(y)=\alpha(xy)$ and $\tau\alpha(x)=x$. Its identity ideal is generated by the trace difference $T-1$. Thus the line $\mathcal P$ of \S\ref{w24:sec:augmentation} and the two-term boundary of \S\ref{w24:sec:loopline} can be formed from this group inside the same coefficient functor. On the universal letter the boundary is the trace of $\alpha(T)-1$. The power maps $F_h$ give its geometric sums by Proposition~\ref{w24:prop:loopmap}. The primitive time direction has an integral description here. A natural endomorphism of the group of individual letters is $T\mapsto T^k$, $k\in\Z$, since a Laurent unit over $\Z$ is a signed monomial and the identity fixes its sign. Differentiation at one therefore gives the lattice $\Z$ in the real tangent endomorphisms, with the identity operation as generator. In particular time one corresponds to the identity winding. We use the ordinary absolute value on this copy of the real numbers.

\subsection{A comparison on positive real characters}
There is a second computation of the real norm that uses the very same finite sums. It has the advantage that the limit exists on the entire positive chamber. It neither evaluates a $p$-adic limit in the real numbers nor requires a bound on the denominators of an unknown analytic continuation.

\begin{theorem}[Normalized comparison on the letter group]\label{w24:thm:realtrace}
Let $Q$ be a positive real character of the infinite cyclic group, written by its value on the positive generator. Pull the trace difference of its letter back along the unique positive $m$th root, and express the $m$-fold power map in the identity-normalized line. Its scalar is
\[
           C_m(Q)=\frac{[m]_{Q^{1/m}}}{m}.
\]
As $m\to\infty$ these scalars have a positive limit, independent of the sequence of integers tending to infinity. With $Q=1+u$ the formal Taylor coefficients of this limit are the inverse series of the normalized determinant of Theorem~\ref{w24:thm:detline}. In the identity lattice just described, the corresponding metric on the based character line and the positive logarithmic cost on consecutive weights are
\begin{equation}\label{w24:eq:degreefromtrace}
 \|\eta(Q)\|=\frac{Q-1}{\log Q},\qquad
 \deg_{\rm meas}(0,\ldots,d)=
      \frac{d(d+1)}2\log\!\left(\frac{Q-1}{\log Q}\right)
\end{equation}
with continuous values at one. For $XYXYX$ the coefficient is $15$.
\end{theorem}
\begin{proof}
The map of identity ideals sends the generator to $[m]_{Q^{1/m}}$ times the generator. On the conormal line at one the multiplier is $m$ by differentiation, so the normalized comparison has the displayed scalar. Equivalently the trace of the finite list of $m$ successive powers of the root is divided by its trace at the trivial letter. For $Q\ne1$ the geometric sum gives
\[
             C_m(Q)=\frac{Q-1}{m(\exp((\log Q)/m)-1)} .
\]
The denominator tends to $\log Q$, uniformly on compact subintervals of the logarithmic coordinate by the exponential series. The quotient extends at zero in that coordinate since $(e^v-1)/v$ has value one. At $Q=1$ all scalars equal one.

For a formal comparison put $L=\log(1+u)$. In $\Q[[u]]$ one has
\[
       C_m(1+u)^{-1}=
       \frac{L}{u}\left(\sum_{j\ge0}\frac{L^j}{(j+1)!\,m^j}\right).
\]
In each coefficient this is a polynomial in $1/m$ with constant the corresponding coefficient of $H$. Thus the real limiting inverse has the same rational coefficients as the limit at every finite prime. Inverting at constant one proves the assertion. This equality has been obtained from the two finite expressions.

The real vector in primitive time corresponding to the step is the limit of the normalized power maps expressed in the identity frame. Its absolute value is the stated norm. Equivalently the section with scalar $H(Q)$ in the step frame is the unit time vector, since multiplication gives one. For every $h\ge1$ the identity $C(Q^h)=R_h(Q) C(Q)$ follows by geometric summation. This also proves uniqueness among continuous norms making these maps isometric and giving the identity endomorphism length one, by Theorem~\ref{w24:thm:augnorm}. Tensor powers add the logarithms with multiplicities $0,\ldots,d$. In the factorial basis at order $a$ the factor $a!$ cancels against its finite valuations as in \sref{30}, leaving exactly \eqref{w24:eq:degreefromtrace}.
\end{proof}

\begin{example}[Two directions of passage to a limit]
At $Q=4$, subdivision into two gives $3/2$ and subdivision into four gives $3/(4(\sqrt2-1))$. The limiting length is $3/\log4$. In contrast $[2^b]_4/2^b$ is unbounded over the real numbers. The two normalized products agree through their stated formal comparisons, with opposite directions of the maps. They are not the same pointwise sequence.
\end{example}

\subsection{What the comparison recognizes}
We have a single coefficient functor with its one-letter monoid, trace paths, marked changes and powers. Its geometric image criterion gives the arithmetic divisors. Its relative tangent determinant gives the integral weight line and the normalized scalar germ. Its invertible letters give the identity lattice and the measured real comparison. All of these constructions precede the choice of a flag. For a flag with the hypotheses of \cross{gluing}, Theorem~\ref{w24:thm:cyclesource} transports the integral descent result to this presentation. For a cyclic flag, \cross{witnessderivative} identifies the mixed derivatives once the marked transport is supplied. None of these steps requires identifying a primitive character with a point having trivial winding action.

There is a precise limit to an interpretation of this result as absolute recognition. Suppose one forgets the based letter and asks for an ordinary positive character as a functorial scalar of the arithmetic divisor alone, represented by a global invertible function of $\Y$. Theorem~\ref{w24:thm:scalars} forces that function to be $1$ or $-1$, so positivity forces $1$. Even on a fixed rational infinitesimal order a scalar invariant is constant by the proof of that theorem. Thus a variable $Q$ cannot be recovered in this way. The distinction is already visible in \eqref{w24:eq:averagedtrace}: the input letter varies on a presentation, while the relative determinant transforms as a section.

Likewise the conditions on the real character cannot simply be dropped. On an unmeasured real line, retaining the same arithmetic maps and its value at confluence but imposing no realization of the power maps by isometries, the rescaling $1+(\log Q)^2$ still produces the counterexample of \eqref{w24:eq:badmetric}. Our construction gives an actual comparison on the based character family. Identifying a separately given absolute geometry with these marked paths, this character family and this time comparison requires a functor on its tests and a comparison of measurements. In particular we have no identification of an arbitrary real point of such a geometry with a letter on this family. Nor do these results bound the radical of an arbitrary rational triple.
%
\chap{Newton degree with growing precision}{movingprecision}
The logarithmic construction used all cyclotomic orders at once. We return to the factorial estimate for the prime comparison and ask how far the precision in Theorem~\ref{w24:thm:fixedprecision} can increase with the order. The previous proof required a long block compared with the number of blocks. We remove that restriction.

\begin{theorem}\label{w24:thm:growing}
Let $2\le b\le\ell$, $P=p^\ell$ and $D=p^{\ell-b+1}$. Then
\begin{equation}\label{w24:eq:growing}
 \delta_{p,b}(P+2)=
 \begin{cases}
       P-D+\rho_p,&p\text{ odd},\\
       P+\delta_{2,b-1}(3),&p=2.
 \end{cases}
\end{equation}
For odd $p$ the identity \eqref{w24:eq:sharpjump} holds unless possibly $p=D=3$. At that exception its error has Newton degree at most two. For $p=2$ and $D\ge8$ the identity $\nabla^P c_{P+2}^*=2 c_3^*$ holds modulo $2^b$. For $D=4$ its error is precisely $2^{b-1}$ on odd inputs and zero on even inputs.
\end{theorem}

In Figure~\KLink{newton-block} the index $P+2$ is fixed at $627$. Raising $b$ from two to four shrinks the missing block $D$ from $125$ to $5$.
\KDiagram{newton-block}{Newton degree for $p=5$ and $\ell=4$. The horizontal scale starts at $500$. From the left endpoint $625-D$ of each shaded block we move three units to the actual degree, since $\rho_5=3$.}

We continue to assign degree $-1$ to the zero sequence. In particular the assertion about the error in the exceptional odd case concerns degree modulo $p^b$. We use $D$ for the block length and retain $D_{p,s}(r)$ for the factorial cutoff of Theorem~\ref{w24:thm:factor}.

\subsection{Counting the excess powers of a block}
For integers $A\ge1$, $r\ge0$ and $m\ge0$ put
\[
 f_{A,r}(m)=[X^r]\left(\frac{(1+X)^m-1}{X}\right)^A,\qquad
 L_{A,r}(Z)=-\sum_{m\ge0} f_{A,r}(m) Z^m .
\]
Then $L_{A,0}=L_A$ in the notation of Lemma~\ref{w24:lem:longdiff}. The series in this display are first expanded at $Z=0$.

\begin{lemma}\label{w24:lem:excess}
Modulo $p^s$ the pole order at $Z=1$ needed to express $L_{A,r}$ as a rational function is at most
\[
                  D_{p,s}(r)+1
                  \ \le\ p\bigl(s+\lfloor r/(p-1)\rfloor\bigr).
\]
For $r>0$ the coefficients of $f_{A,r}$ as a sequence of values have a common factor $p^\alpha$ where $\alpha=\max(0,v_p(A)-v_p(r))$. After division by this factor the same pole bound holds at the remaining precision $s-\alpha$ if positive.
\end{lemma}
\begin{proof}
Each summand in the coefficient is $\prod_{i=1}^A\binom m{j_i+1}$, where $j_i\ge0$ and $\sum j_i=r$. Its ordinary polynomial coefficients have denominators costing at most $\lfloor r/(p-1)\rfloor$ by the factorial estimate of \cross{primepowers}. Thus its $k$th difference at zero is divisible by $p^{v_p(k!)-\lfloor r/(p-1)\rfloor}$ when that exponent is positive. The same is true of the sum. The generating function of $\binom mk$ is $Z^k/(1-Z)^{k+1}$. Truncation and the bound on $D_{p,s}$ prove the first assertion.

For the division write $V_m=((1+X)^m-1)/X$. Then
\[
                 r f_{A,r}(m)= A[X^{r-1}]V_m^{A-1}V_m' .
\]
When $v_p(A)\ge v_p(r)$ the quotient after removing $p^\alpha$ therefore has the same product expansion with additional $p$-integral coefficients, since the derivative contributes the integer $j_i$. When $v_p(A)<v_p(r)$ use the original formula. This proves the stronger assertion.
\end{proof}

For any power $D>1$ of $p$ and any unit input $v$ set $Z=(1+T)^v$, $X_0=(1+T)^D-1$. For a sequence with index $v$ let $E$ be forward shift. Write $F_v(T)=1/[v]_{1+T}$ on units and zero otherwise. The identity of Lemma~\ref{w24:lem:longdiff} before truncation is
\begin{equation}\label{w24:eq:excessseries}
        (E^D-1)^A F_v(T)=T\sum_{r\ge0} L_{A,r}(Z) X_0^{A+r}
                         \qquad(p\nmid v).
\end{equation}
Indeed expanding at $Z=0$ gives $-\sum_{m\ge0}Z^m((1+X)^m-1)^A$ before multiplication by $T$. This proves the rational identities in successive $X$-degrees. The substitution remains legitimate even if the coefficient of $T$ in $X_0$ survives. Modulo $p^s$ write $X_0=T^D+p B(T)$, with $B$ of order at least one. In each power $X_0^j$ at most $s-1$ occurrences of $pB$ survive, so the order is at least $Dj-(D-1)(s-1)$. The original geometric expansion in $X$ costs at most $j+1$ in pole order at $Z=1$. Since $Z-1$ has order one, the net order tends to infinity. One may equivalently invert each denominator by a geometric series in its change divided by $Z-1$, which is topologically nilpotent at this precision. On nonunits the left side vanishes since $p\mid D$.

If $p^{s-1}\mid A$ we can replace $X_0$ by $T^D$ throughout \eqref{w24:eq:excessseries} modulo $p^s$. At $Z=0$ the two powers $((1+X_0)^m-1)^A$ and $((1+T^D)^m-1)^A$ agree by successive $p$th powers. Coefficientwise injection of the rational functions and the preceding convergence justify the claim after substitution. Similarly $\nabla^{DA}\equiv(E^D-1)^A$ at that precision.

\subsection{Odd primes, including the shortest block}
\begin{proof}[Proof of Theorem~\ref{w24:thm:growing} for odd primes]
Set $H=p^{b-1}-1$ and $N=DH=P-D$. Reflection in Lemma~\ref{w24:lem:reflectinverse} and the binomial valuation in \S\ref{w24:sec:higherdegree} give
\begin{equation}\label{w24:eq:allblocks}
   2\nabla^N c_{P+2}^*
     \equiv-\sum_{t=1}^{H+1}\binom P{tD}
             \nabla^N c_{D(H-t+1)+2}^*
                       \pmod {p^b}.
\end{equation}
The last binomial coefficient is one. The required precision in its $t$th difference sequence, and in every other summand, is $s=1+v_p(t)$.

First take $t=1$, so $s=1$. In \eqref{w24:eq:excessseries} use $A=H$ and $X_0=T^D$ modulo $p$. The $r=0$ contribution to the coefficient of $T^{DH+2}$ is
\[
 [T] L_H(Z)=[T]\left(\frac1{Z-1}-\frac1{Z^p-1}\right)
                  =c_2^*(v)=-2 c_3^*(v)
\]
on units, with zero extension as usual. Here $H$ is positive and divisible by $p-1$. A term $r\ge1$ can contribute only if
\begin{equation}\label{w24:eq:excessineq}
                 Dr\le p(1+\lfloor r/(p-1)\rfloor)+1 .
\end{equation}
Indeed the desired Laurent coefficient is in degree $1-Dr$. If $D\ge p^2$ the inequality fails for all $r\ge1$. For $D=p$ it leaves only $r=1$ when $p\ge5$ and $r=1,2$ when $p=3$, by rearrangement.

For $r=1$ we have $f_{H,1}(m)=H m^{H-1}\binom m2$. Modulo $p$ this equals $(H/2)(m-m^{p-1})$ for every $m$. The rational function is therefore $(H/2)(L_1-L_{p-1})$. The first pole has order at most two, and $L_{p-1}$ is the difference of the two fractions above. In the second fraction only multiples of $p$ occur as powers of $T$. Thus the coefficient at $1-p$ vanishes for $p\ge5$. At $p=3$ it depends only on $v\bmod3$. The same dependence holds for $r=2$ at three. Indeed the pole order is at most six and we need degree $-5$. Only the first two coefficients of $(Z-1)/T$ are needed and these are $v,\binom v2$. The error, extended by zero, has period three.

We bound the other summands without assuming $D>H+2$. Write $\nabla^D=E^D-1+pW(E)$ with $W$ integral. In expanding its $H$th power let $a$ be the number of terms $pW$, and put $A=H-a$. Only $a<s$ need be considered. Here $H\ge b$ for odd primes, so $A\ge1$. Apply \eqref{w24:eq:excessseries} and let $l$ count the terms $pB$ in $X_0^{A+r}$. We have $a+l<s$. Shifts from $W^a$ do not decrease the uniform lower bound on $T$-order, since the calculation at nonunits gives zero. By Lemma~\ref{w24:lem:excess} the excess of the lower bound over the required order $D(H-t+1)+2$ is at least
\begin{equation}\label{w24:eq:excesslower}
 D(t-1-a-l+r)+l-1
          -p\bigl(s-a-l+\lfloor r/(p-1)\rfloor\bigr).
\end{equation}
For $t\ge2$, $t-1-a-l\ge t-s\ge1$. With $D\ge p$ the last display is at least
\[
        p\bigl(t-1-s+r-\lfloor r/(p-1)\rfloor\bigr)+l-1 .
\]
It is positive except possibly $r=0$ and $t=2$ or $(p,t)=(3,3)$. Indeed $t-1-s=t-2-v_p(t)$, which is positive for all the other $t\ge2$. If $D>p$ even these exceptions are positive by \eqref{w24:eq:excesslower}.

For $D=p$ and $t=2$ one has $a=l=0$. The requested coefficient of $L_H(Z)$ is at $1-p$ and vanishes by the same two-fraction calculation. For $p=D=t=3$ use $s=2$. If $a=l=0$, the sequence $m^H$ agrees with $m^2$ modulo nine since $H\equiv2\bmod6$ and $H\ge2$. Hence the pole order is at most three, too small for degree $-5$. If $a=1,l=0$, $m^{H-1}$ agrees with $m$ modulo three, so the pole order is at most two and only its leading coefficient can contribute. This depends only on $v\bmod3$, also after the shifts in $W$. If $a=0,l=1$, the order of $B$ is at least one, and the pole order of $L_H$ modulo three is at most three. Only the first term of $B$ and the leading pole can contribute, again depending only on $v\bmod3$.

This accounts for all summands. In the exceptional case the error is $3^{b-1}$ times a sequence of period three modulo three and has degree at most two, since $\nabla^3=E^3-1$ in that field. Otherwise we have \eqref{w24:eq:sharpjump}. The main term has degree $\rho_p$ by Theorem~\ref{w24:thm:boundedfamily} and the valuation of $\binom PD$. At three this degree is five, strictly larger than two. Shifting the last nonzero coefficient back by $N$ gives \eqref{w24:eq:growing}.
\end{proof}
%
\subsection{The dyadic correction}
\begin{lemma}\label{w24:lem:powercut}
The coefficient of $T^j$ in $F_v(T)^k$ for a positive integer $k$, extended by zero at nonunits, has Newton degree at most $D_{p,s}(j)$ modulo $p^s$.
\end{lemma}
\begin{proof}
Factor $v$ out of $[v]_{1+T}$ on the units and expand the negative $k$th power. In degree $j$ the terms are integer multiples of products of $\binom v{j_i+1}$ with $\sum j_i=j$, times a negative power of $v$. Replace that power by a positive exponent at least $s$ in the same class modulo $p^{s-1}(p-1)$. This represents the zero extension as well, modulo $p^s$. The coefficient denominator and factorial argument of Theorem~\ref{w24:thm:factor} gives the bound.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{w24:thm:growing}]
Now put $H=2^{b-1}$ and $P=DH$. Apply \eqref{w24:eq:excessseries} with $A=H$, $s=b$ and $X_0$ replaced by $T^D$. The term $r=0$ gives $2c_3^*$ by the two-fraction calculation of Corollary~\ref{w24:cor:longblock}. That calculation uses $H\ge b$ and the exponent of the unit group. The previous size assumption on $D$ was used only to remove terms with $r>0$.

For $r>0$ Lemma~\ref{w24:lem:excess} leaves precision at most $s_r=1+v_2(r)$ after the common power of two has been removed. We need degree $1-Dr$ in the Laurent expansion. A pole $(Z-1)^{-k}$ contributes the coefficient of $T^{k+1-Dr}$ in $F_v^k$. Write $K_r=D_{2,s_r}(r)+1$. Then $k\le K_r$, and only negative powers of $Z-1$ need be considered. The table uses $D=2$, the largest possible range of degrees.
\begin{center}\small
\begin{tabular}{@{}crrrrrrrr@{}}
\toprule
$r$&1&2&3&4&5&6&7&8\\
\midrule
$s_r$&1&2&1&3&1&2&1&4\\
$K_r$&4&6&6&8&8&10&10&16\\
$K_r+1-2r$&3&3&1&1&$-1$&$-1$&$-3$&1\\
\bottomrule
\end{tabular}
\end{center}
For $r\ge9$ one has $v_2((2r-1)!)=2r-2-s_2(r-1)\ge r+1+v_2(r)$, where $s_2$ denotes the digit sum. For $9\le r\le15$ this follows by counting the digits. For $r\ge16$ use $s_2(r-1)\le1+\lfloor\log_2 r\rfloor$, $v_2(r)\le\lfloor\log_2 r\rfloor$ and $4+2\lfloor\log_2 r\rfloor\le r$. Thus $K_r\le2r-1$. In the equality case $k=2r-1$ could still contribute in degree zero. In fact the same inequalities give
\[
       v_2((2r-2)!)=v_2((2r-1)!)\ge r+s_r,
\]
so $K_r\le2r-2$. This excludes the entire tail.

For $D\ge8$ the table leaves no correction. For $D=4$ only $r=1$ remains. After dividing by $2^{b-1}$ the sequence is $m^{H-1}\binom m2$ modulo two, equal to the indicator of $m\equiv3\bmod4$. Its signed generating function reduces to $Z^3/(1-Z^4)$. At $Z=(1+T)^v$ with $v$ odd, $1-Z^4$ begins in degree four and has only powers divisible by four. The coefficient in degree $-3$ of the quotient is therefore one. This proves the stated correction. It has degree one modulo $2^b$, since it is a multiple of the parity function modulo two.

It remains to compare degrees for $D=2$. For $b\ge3$ the main term has degree at least seven since $\nabla^7 c_3^*(0)=2\bmod4$, as is seen from the odd values $(v^{-1}-v)/24$ through seven. We show that all corrections have degree at most five. At $r=1$, degrees $j\le2$ in $F_v^k$ have cutoff at most three modulo two by Lemma~\ref{w24:lem:powercut}. At $j=3$ only $k=4$ is possible and the coefficient vanishes modulo two. At $r=2$ the cutoff through $j=2$ is at most five modulo four. For $j=3$ only $k=6$ is possible. Writing $a_i=[T^i]F_v$, the coefficient is
\[
              6 a_0^5 a_3+30 a_0^4 a_1 a_2+20 a_0^3 a_1^3 .
\]
After dividing by two and reducing modulo two, this is $c_3^*+a_1 a_2$ on all inputs, since $a_0$ is one on units and the extensions vanish on nonunits. The first sequence has degree five. The second has period four modulo two because the first three coefficients of the inverse depend only on $v,\binom v2,\binom v3$ modulo two, all periodic modulo four. Its degree is at most three. Thus the required bound holds modulo four.

For $r=3,4$ the table and Lemma~\ref{w24:lem:powercut} give at most $D_{2,3}(1)=5$. At $r=8$ the term in degree one is possible only with $k=16$, for which it is $16a_0^{15}a_1$ and vanishes modulo sixteen. In degree zero the bound is $D_{2,4}(0)=5$. All these degree bounds at reduced precision apply to the original terms after restoration of their common power of two. This proves strict separation from the main degree.

Finally $D=2,b=2$ gives $P=4$. The Newton coefficients of $c_6^*$ from zero through nine modulo four are
\[
                  0,\ 0,\ 0,\ 3,\ 0,\ 3,\ 2,\ 2,\ 0,\ 2 .
\]
The next factorial has valuation eight, so the cutoff is nine. This agrees with $4+5$. The degree in the other cases follows by shifting back by $P$. This completes the proof.
\end{proof}

\begin{example}[The boundary of the assertion]
At $p=3$, $\ell=b=2$ we have $P=9$ and $N=6$. In the shifted Newton coefficients the error in \eqref{w24:eq:sharpjump} has its only nonzero coefficient at index two, with value three modulo nine. The degree remains $6+5=11$. At two, with $P=8$ and $b=2$, the error is twice the parity function. Both computations distinguish the degree statement from the stronger sequence identity.

There is a genuine restriction on increasing the precision further. At $p=5,\ell=1,b=2$ the index is seven. The Newton coefficients modulo twenty-five through the factorial cutoff fourteen are
\[
           0,\ 0,\ 4,\ 9,\ 10,\ 20,\ 10,\ 15,\ 10,\ 15,\ 0,\ 0,\ 0,\ 0,\ 0 .
\]
Indeed $v_5(14!)=2$ and $v_5(15!)=3$. Thus the degree is nine. Extending \eqref{w24:eq:growing} to $D=1$ would give $5-1+3=7$.
\end{example}
%
\chap{The first small primes in the flag denominator}{shortprime}
The proof of Theorem~\ref{w24:thm:antidiagonal} used a vanishing of $[t]v-[tv_0]$ that fails at the small primes. We retain the first nonzero term of this difference. It produces a correction to the comparison matrix and permits larger jumps in the filtration.

\begin{theorem}\label{w24:thm:shortprime}
For the comparison problem of \S\ref{w24:sec:simultaneous}, put $n=d+L-1$. Then
\[
           v_p(C(d,L))=v_p(n!)\qquad\text{whenever }L<2p .
\]
In particular $C(d,3)=(d+2)!$ for all $d\ge1$.
\end{theorem}
The upper bound is unchanged. It suffices to treat $p<L<2p$. We may choose a different flag for each valuation. In the construction let $S$ be the localization of $\Z$ inverting the primes at most $n$ other than $p$. Thus the other-prime factors of $g$ in \sref{8} are integral units over $S$ and can be removed by the inverse frame. We write $V,F_p$ for the $p$-typical operations.

\subsection{A normalized slice through the extra orders}
Write the $p$-component of the divisor as $\mathfrak d=[t]+V(D)$ with $D$ a unit. For a Witt unit $w=[w_0]+V(W)$ the equation for a choice of normalized frame is
\begin{equation}\label{w24:eq:normalframe}
        \mathfrak d w=[t w_0]+V(1),\qquad
                  D F_p w+[t^p]W=1 .
\end{equation}
The two conditions are equivalent by $V(D)w=V(D F_p w)$ and $[t]V(W)=V([t^p]W)$. The component $w$ can be used as part of a simultaneous unit by taking $[w_0]$ at every other prime.

\begin{lemma}\label{w24:lem:normalcover}
Equation \eqref{w24:eq:normalframe} with $w_0$ inverted gives a faithfully flat affine choice on every base ring with $t^L=0$. The rings of strings of normalized divisor changes over $S[y]/y^L$, starting with $[y]+V(1)$, are flat over that base, in particular integer-torsion-free.
\end{lemma}
\begin{proof}
After multiplication by $D^{-1}$ use the iterated delta coordinates of \scite{139}{2} for the equation prescribing $F_p w$. At $t=0$ the equations through index $j$ are $w_i^p+p w_{i+1}=c_i$ for $0\le i\le j$ in those coordinates. They form a regular sequence with flat successive quotients, also after arbitrary base change. Indeed each finite prefix admits reverse monic reduction in its variables over the last polynomial variable. To see regularity in the forward order as well, the previous quotient is free over the polynomial ring in $w_i,w_{i+1}$ and subsequent variables, and the new equation is monic in $w_i$. Localizing at $w_0$ preserves the required exact sequences. At $t\ne0$ the additional coordinate polynomials use only variables through $w_{i+1}$, since the $i$th ordinary coordinate of $W$ uses $w$ through index $i+1$.

For completeness, let $R$ be the base ring and $M$ any $R$-module. Resolve a finite list of the lifted equations by its Koszul complex over the localized polynomial ring. After tensoring over $R$ with $M$, filter by $t^a M$ in the coefficients. The terms are base-flat, so on a successive layer we obtain the reduced complex with coefficients in $t^aM/t^{a+1}M$. This complex is exact in positive degrees by the preceding monic argument and flat successive quotients. Equivalently one can add the equations one at a time, using injectivity after tensoring at each step. The finite filtration then gives exactness in positive degrees on $M$. For $M=R$ this gives a base-flat resolution of the quotient. For arbitrary $M$ it gives vanishing of positive Tor, proving flatness. Directed union gives the full list. The fibers have a point over each algebraically closed residue field by \sref{10}, since $t$ vanishes there. This proves faithfulness.

Starting from the normalized slice, a second normalization is exactly a divisor change to another normalized presentation. Apply the result successively, with $t$ the current trace. This proves the assertion on strings. The extra unit coordinates at other primes are free subject to unit localizations and the common first coordinate, so they preserve flatness.
\end{proof}

\subsection{The first defect in the tail}
Use $y$ for the current trace in a normalized frame. For an arrow to another normalized frame write $v=[\lambda]+V(v_1,v_2,\ldots)$ in ordinary $p$-typical coordinates. The target trace is $y'=\lambda y$. Put $a=v_1$. Since $y^{2p}=0$, multiplication by $[y^p]$ kills all positive coordinates of the tail in \eqref{w24:eq:normalframe}. Thus
\begin{equation}\label{w24:eq:taildefect}
 F_p v=1-[y^p a],\qquad
           \lambda^p=1-(p+y^p)a,\qquad U=\lambda(1-y^p a).
\end{equation}
For the last equality we use the frame with the other-prime factors removed. Only the first positive $p$-factor in \eqref{w24:e:4} occurs, and both normalized divisors have $b_{p,1}=1$. One must take the subtraction in the first formula in the Witt ring. In fact $1-[y^p a]$ has zeroth coordinate $1-y^p a$ and every positive coordinate equal to $y^p a$. Compare ghosts with $(y^p a)^2=0$ over universal torsion-free variables. In particular $a^p\equiv y^p a\bmod p$ since $F_p v$ reduces to coordinatewise $p$th power. At two the expression $a^2/2$ need not be integral, although $y^2 a^2/2$ is integral. The failure occurs on the universal slice itself. In characteristic $p$ the equations are $\lambda^p=1-y^p a$ and $v_i^p=y^p a$ for $i\ge1$. The relation $a^p=y^p a$ is monic in $a$, and the other equations are successive monic extensions. Thus $y^p a$ survives because $p<L$. The unit condition on $\lambda$ is automatic there.

\subsection{An integral series for all the gaps}
We remedy this failure by retaining the entire tail $Y=(v_1,v_2,\ldots)$ in an auxiliary series. We shall need the integrality of
\[
             E(Y,Z)=\exp\left(\sum_{i\ge0}
                           \frac{w_i(Y)}{p^i}Z^{p^i}\right)
               \in 1+Z\Z_{(p)}[v_1,v_2,\ldots][[Z]] .
\]
Here is a proof. For $E_0(Z)=\exp(\sum_{i\ge0}Z^{p^i}/p^i)$ we have
\[
                E_0(Z)=\prod_{\substack{m\ge1\\p\nmid m}}
                                (1-Z^m)^{-\mu(m)/m}.
\]
Indeed the coefficient of $Z^k$ in the logarithm on the right is $k^{-1}\sum_{m\mid k,\ p\nmid m}\mu(m)$, which is $1/k$ on $p$-powers and zero otherwise by inclusion and exclusion. Each exponent is $p$-integral. Its binomial coefficients are $p$-integral by approximating the exponent by nonnegative integers in $\Z_p$ at each fixed degree. Substituting the ghost formula gives $E(Y,Z)=\prod_{i\ge0}E_0(v_{i+1}Z^{p^i})$. This proves the assertion. In any application over $S$ below we need only degrees at most $\lfloor n/p\rfloor$, so all other denominator primes in the exponential expansions have been inverted.

Define a rational comparison series
\begin{equation}\label{w24:eq:tailseries}
       B(y,Z)=\exp\left(\sum_{i\ge0}\frac{Z^{p^i}}{p^{i+1}}
                                      -\frac{y^p Z}{2p^2}\right).
\end{equation}

\begin{lemma}\label{w24:lem:tailseries}
Through degree $\lfloor n/p\rfloor$ the coefficients of
\[
                  T(y,v,Z)=\frac{B(\lambda y,U^p Z)}{B(y,Z)}
\]
are integral functions of the normalized arrow over $S$. Moreover, for every $k\ge1$ one has
\[
                     v_p([Z^k]B(0,Z))=-k-v_p(k!).
\]
\end{lemma}
\begin{proof}
Put $z=y^p$, so $z^2=0$. Since $v=[\lambda]+V(Y)$, the ghost formulas give $w_0(Y)=a$ and
\[
               w_i(Y)=\frac{1-\lambda^{p^{i+1}}}{p}
                         \qquad(i\ge1).
\]
Here the positive ghosts of $1-[za]$ equal one. In the logarithm of $T$, the term of degree $p^i$ for $i\ge1$ is
\[
   \frac{U^{p^{i+1}}-1}{p^{i+1}}
     =-\frac{w_i(Y)}{p^i}-z a\lambda^{p^{i+1}} .
\]
In degree one the correction in \eqref{w24:eq:tailseries} gives
\begin{align*}
        \frac{U^p-1}{p}-z\frac{\lambda^{2p}-1}{2p^2}
        &=-a-z\left(\lambda^p a+\frac{a^2}{2}\right).
\end{align*}
Indeed $\lambda^p=1-(p+z)a$ and the term in $za/p$ cancels. At two $za^2$ belongs to $(2)$ by the congruence above. At other primes two is inverted in $S$. Therefore $\log T+\log E(Y,Z)$ has integral coefficients and is square-zero as a series, by rational calculation and torsion-freeness. Its exponential equals one plus that series. Multiplication by $E(Y,Z)^{-1}$ proves the desired integrality.

For the valuation expand $B(0,Z)$ as a product of exponentials. A choice $\sum k_i p^i=k$ has denominator valuation $\sum_i((i+1)k_i+v_p(k_i!))$. The all-linear term has valuation cost $k+v_p(k!)$. Every other choice has strictly smaller cost. In fact $p^i\ge i+1$ and the integer counting partitions into $k_i$ unordered blocks of size $p^i$ gives
\[
              v_p(k!)\ge\sum_i v_p(k_i!)
                                   +\sum_i k_i v_p((p^i)!).
\]
The last sum is positive if some $i>0$ occurs. Thus the unique largest denominator cannot cancel.
\end{proof}

\subsection{Placing the jumps}
\begin{proof}[Proof of Theorem~\ref{w24:thm:shortprime}]
Set $m=\lfloor n/p\rfloor\ge1$. We choose $m$ gaps in the weights, of sizes $p-r_i$ for $1\le i\le m$. Use $r_1=p-1$ and, when $m\ge2$, $r_2=L-p$. All later $r_i$ are zero. Each gap is positive and every nonzero $r_i$ is at least $L-p$. Write
\[
      w_0=0,\qquad w_i=\sum_{a=1}^i(p-r_a),\qquad
                      r_{ij}=\sum_{a=i+1}^j r_a .
\]
Here $w_i$ denotes a weight, distinct from a ghost. If $m=1$, $w_m=1\le d$. Otherwise $w_m=mp-(L-1)\le d$. The total exponent $r_{0m}$ is at most $L-1$.

Take the split transport $\Lambda=\operatorname{diag}(U^{w_i})$ and the upper unipotent rational matrix
\[
                  B_{ij}(y)=y^{r_{ij}}[Z^{j-i}] B(y,Z)
                              \qquad(i\le j).
\]
Its inverse has the same expression with reciprocal series, since the exponents add. We claim that the transport $B(\lambda y)\Lambda B(y)^{-1}$ has entries
\begin{equation}\label{w24:eq:tailtransport}
                 U^{w_i}y^{r_{ij}}[Z^{j-i}] T(y,v,Z).
\end{equation}
In the product term indexed by $k$ between $i$ and $j$ the diagonal multiplier is
\[
          \lambda^{r_{ik}} U^{w_k}
             =U^{w_i} U^{p(k-i)}(\lambda/U)^{r_{ik}}.
\]
If $r_{ik}=0$ the final factor is one. Otherwise it differs from one by a multiple of $y^p$, killed by $y^{r_{ij}}$ since $r_{ij}\ge L-p$. This proves the formula by convolution. Lemma~\ref{w24:lem:tailseries} now proves integrality. The cocycle holds rationally by construction and hence integrally by Lemma~\ref{w24:lem:normalcover} on strings.

Pull back to the cover \eqref{w24:eq:normalframe}, changing each arrow by the two choices of normalized frames. The transported arrow is the composite of the inverse source choice, the given arrow and the target choice. Intermediate choices cancel. On two choices over the same object these are the descent maps of an integral flag as in \S\ref{w24:sec:extremal}. The graded maps use the displayed powers of the weight line. Spatial witness loops with fixed divisor frame act trivially. Thus the comparison has compatible zero adjacent residues. If desired, add split grades in the unused weights.

Glue to the split flag over $\Z[1/p]$. The two opens cover $\operatorname{Spec}\Z$ and on their intersection the finite comparison matrices have all denominators invertible. They descend on that intersection by the defining transport identity. On the slice $[y]+\partial$ at the spatial point $2$ choose the identity normalization. Since $r_{0m}\ge L-p$, the top coefficient in the comparison is exactly
\[
                     y^{r_{0m}}[Z^m]B(0,Z).
\]
This monomial survives and its coefficient has denominator valuation $m+v_p(m!)=v_p(n!)$ by the lemma. Rational uniqueness in \sref{13} makes this cost necessary for the prescribed diagonal. The upper bound of Theorem~\ref{w24:thm:antidiagonal} finishes the proof.
\end{proof}

\begin{example}[The missing factor at two]
Take $p=2$, $L=3$, $d=2$. Then $m=2$ and the weights are $0,1,2$. Both jump corrections equal one. In the comparison $[Z^2]B(0,Z)=1/8+1/4=3/8$. Thus
\[
             B(y)=\begin{pmatrix}
               1&y/2&3y^2/8\\
               0&1&y/2\\0&0&1
             \end{pmatrix}.
\]
For the upper right entry of the transport the factor $y^2$ allows reduction of the remaining calculation to $y=0$. There $\lambda^2=1-2a$ and the coefficient in \eqref{w24:eq:tailtransport} is $a^2/2+(\lambda^4-1)/4=3a^2/2-a$. Its product by $y^2$ is integral by \eqref{w24:eq:taildefect}. The comparison requires eight at two and Theorem~\ref{w24:thm:antidiagonal} requires three at three. Consequently $C(2,3)=24$.
\end{example}

The range $L<2p$ was used twice. It makes $y^p$ square-zero and allows the exponents to absorb the difference of $\lambda$ and $U$ across the two special gaps. When $L=2p$ even $r_1=p-1$ no longer absorbs that difference. The proof gives no sharpness assertion in that range.

\subsection{An actual drop at the next order}
The failure of our construction at the next order might reflect a limitation of the proof. For a single weight gap we can decide the question.

\begin{theorem}\label{w24:thm:dropfour}
The optimal denominator at the fourth order in weights zero and one is
\[
                             C(1,4)=12 .
\]
In particular the factorial upper bound is strictly larger than the least universal multiplier.
\end{theorem}

\begin{proof}
Corollary~\ref{w24:cor:toplayer} gives the factor four, and Theorem~\ref{w24:thm:shortprime} gives the factor three. Theorem~\ref{w24:thm:antidiagonal} gives the upper bound $24$, so we only have to show that four clears the comparison at two.

Work over $\Z_{(2)}$. Use the slice $\mathfrak d=[y]+\partial$ in all components with $y^4=0$. By Lemma~\ref{w24:lem:normalcover} this slice covers the divisor problem. Indeed the 2-component is normalized by that lemma. For each other prime prescribe the same first multiplier and use the ratio of the desired to the given positive ghosts, which are units. These components exist by triangular inversion. The choices do not move the marked equation and use ratio one and witness zero. The other-prime factor of $g$ is a unit and may be removed by an integral frame change. On a normalized arrow the remaining weight transition is $U=\lambda(1-y^2 a)$ by the same proof as \eqref{w24:eq:taildefect}, valid also at $L=4$ because $y^4=0$.

Split the two flags on this slice on any one affine spatial chart. With the prescribed integral diagonal the only off-diagonal block of a rational comparison has the form
\[
                    B(y,x)=b_0(x)+b_1(x)y+b_2(x)y^2+b_3(x)y^3 .
\]
Here $x$ denotes the chart coordinate. The same argument works entrywise for arbitrary multiplicities. On the normalized divisor changes fixing $x$ the intertwining equation implies
\begin{equation}\label{w24:eq:fourerror}
                     U B(\lambda y,x)-B(y,x)\quad\text{is integral}.
\end{equation}
Indeed the other terms are products of integral transports and the integral diagonal. We can test this condition on the entire normalized divisor arrow, using the off-prime lifts just described.

The normalized arrow algebra is flat over $\Z_{(2)}[y]/y^4$ by Lemma~\ref{w24:lem:normalcover}, so its successive $y$-layers identify with the reduction at zero. At $y=0$ modulo two its 2-component has presentation
\[
 \mathbb F_2[\lambda,v_1,v_2,\ldots]/
             (\lambda^2-1,v_1^2,v_2^2,\ldots).
\]
In particular $\lambda-1$, $\lambda^3-1$, $a=v_1$ and $a^2-a$ are all nonzero. A nonzero fixed element of this algebra detects each nonzero spatial coefficient over $\mathbb F_2$ by the tensor product over that field. Consequently an integral product with a factor having nonzero reduction as above forces the other, purely spatial, factor to be integral at two. To see this, take its least clearing power of two and reduce the cleared equality if that power was positive.

Apply this observation first to $\lambda-1$ in layer zero of \eqref{w24:eq:fourerror}. It gives integral $b_0$, which may be subtracted. The layer of order one gives $2b_1$ integral since $\lambda^2-1=-2a$ at $y=0$. Crucially, the entire contribution of $b_1 y$ is now integral. In fact
\[
       y(\lambda U-1)=-2ya-y^3(1+\lambda^2)a
                      =-2ya-2y^3(1-a)a .
\]
Thus no fractional correction from this layer remains in order three. Subtract this contribution. The second layer gives integral $b_2$ by $\lambda^3-1$. Subtract it as well. The last layer has factor $\lambda^4-1=4(a^2-a)$ at $y=0$. Hence $4b_3$ is integral.

This proves integrality after multiplication by four on the slice. It descends by faithful flatness since the changes to these frames are integral isomorphisms. Explicitly the class of the cleared map modulo the integral Hom module becomes zero on a faithfully flat cover and hence was zero. Applying this on the three spatial charts and using torsion-freeness on arrows proves the upper bound at two. Combining the valuations gives twelve.
\end{proof}

\par

\paperfigure{04}{layers}{The correction layers for $d=5$ and $L=3$. Each value $k=j+r$ contributes once along its entire diagonal. The length-four calculation below the grid shows why the factorial bound can be strict.}

Figure~\KLink{layers} places the two sharp calculations side by side. The order-four calculation shows why multiplying the two correction costs $2$ and $4$ overestimates the answer. The first fractional coefficient has an integral coboundary through the last layer in its own right. Its denominator cannot be charged a second time there. With more than one weight gap, products through intermediate blocks have to be considered before this conclusion could be extended.
\par

\partnote{The arithmetic normal and its real measure}{We extract a lattice from the first positive Witt coordinates on reduced arithmetic families. A separate calculation on primitive cyclotomic branches determines the real comparison on based characters. The distinction between the two domains is essential.}
%
\chap{The arithmetic normal line}{normal}
Write $\mathcal H$ for the closed locus $t=0$. In this part a lattice on a real line means a discrete cyclic subgroup spanning the line. We shall construct one on a class of arithmetic families specified by a test on the divisor alone. Every object of $\mathcal H$ over $\Z$ passes the test. We also give an example over $\Z[1/2]$ that fails it. Our comparison with the based real character will use a different argument, at the intersections of the cyclotomic branches.

\subsection{The normal representation}
In an object chart the trace ideal has free first layer by \sref{6} and the calculation of Lemma~\ref{w24:thm:flat}. An infinitesimal displacement $t=\epsilon c$, $\epsilon^2=0$, becomes $t'=\epsilon v_0 c$. Thus the \emph{normal} line $N$ of the trace equation, with source-to-target transport, is $\LL|_{\mathcal H}$ by \eqref{w24:e:4}. The differential of $D=tg(d)$ is this same identification since $g=1$ at zero. A vector with coordinate $c$ changes by $\lambda=v_0$, and a section of $N^{\otimes 2}$ changes by $\lambda^2$.

Fix the presentation $\partial$ of \sref{2}. It is defined over $\Z$. At $(\partial,a=2)$ the integral normal module has generator $t=\epsilon$ in the trace chart. In particular its realification includes the lattice $\Z$. We want to recover this lattice after changing the presentation, without carrying a chosen generator along as extra data.

\subsection{A test on the first Witt coordinates}
We use reduced, integer-torsion-free rings $A$ of finite type over $\Z$. We allow localization at any finite list of elements. For $d$ at trace zero put $\beta_p=b_{p,1}(d)=d_{p,1}$. All $\beta_p$ are units. Consider the following condition on $d$.
\begin{equation}\label{w24:eq:squaretest}
 \text{There exists } B\in A^\times \text{ with }\quad
                B^p\equiv\beta_p^2\pmod {pA}
                \quad\text{for all but finitely many primes }p.
\end{equation}
We square before comparing since the desired lattice has two primitive generators. The exponent $p$ comes from the Witt multiplication law. It cannot generally be omitted on a base with variables.

\begin{lemma}[Detection in the fibers]\label{w24:lem:resdetect}
If $z\in A$ satisfies $z^p\in pA$ at infinitely many primes, then $z=0$.
\end{lemma}
\begin{proof}
Otherwise $A[1/z]\otimes\Q$ is nonzero by reducedness and integer torsion-freeness. It has a field quotient finite over $\Q$. For completeness, take a maximal ideal and a transcendence basis among the finite algebra generators of its residue field. After inverting a single nonzero polynomial in the basis, the other generators become integral over the resulting polynomial localization by clearing their equations. A subring over which a field is integral is a field, by applying a monic equation to the inverse of each nonzero element. A polynomial ring over $\Q$ in a positive number of variables cannot become a field by inverting a single polynomial, as some linear factor remains uninverted. Thus the basis is empty.

The images of a finite set of generators of $A[1/z]$ in this number field are integral over $\Z[1/M]$ for some $M$ by clearing denominators. They generate there a finite torsion-free algebra $E$, free of positive rank over the principal ideal domain $\Z[1/M]$. For every $p\nmid M$ its reduction modulo $p$ is nonzero and the image of $z$ is a unit. This contradicts $z^p\in pA$ at any such prime.
\end{proof}

\begin{theorem}[Recovery of the normal square]\label{w24:thm:resnormal}
Condition \eqref{w24:eq:squaretest} defines a full subgroupoid on these tests. On it the solution is unique, is natural in the test, and gives a nowhere vanishing section of $N^{\otimes 2}$. At a real specialization $\sigma:A\to\mathbb R$ the formulas
\begin{equation}\label{w24:eq:resnorm}
 L_\sigma(d)=\sqrt{|\sigma B|}\,\Z,\qquad
             \|z\|_{\sigma,d}=\frac{|z|}{\sqrt{|\sigma B|}}
\end{equation}
give an equivariant lattice and its primitive norm. They vary continuously within each such real family. Every integral presentation over $\Z$ satisfies the condition. On the subcategory obtained from those presentations by base change and isomorphism the formulas are forced by transport of their integral normal modules.
\end{theorem}
\begin{proof}
Two solutions $B,C$ have $(B-C)^p\in pA$ for almost all $p$, so Lemma~\ref{w24:lem:resdetect} applies. Agreement at infinitely many of the good primes already determines a proposed value. For a divisor arrow $d'=dv$, equation \eqref{w24:e:2} gives
\[
       \beta_p'=\beta_p w_{p,1}(v)
                    \equiv \beta_p\lambda^p\pmod{pA}.
\]
Hence $\lambda^2B$ solves the test at $d'$. Apply the inverse arrow for the converse. Spatial ratios and choices of witnesses leave this equation unchanged. A ring map preserves all the congruences with the same finite exceptional set. Uniqueness therefore gives base change, including restrictions to open subsets. These are precisely the transition laws claimed.

The positive square root in \eqref{w24:eq:resnorm} changes by $|\sigma\lambda|$. Thus multiplication by $\sigma\lambda$ preserves the lattice and is an isometry. Continuity follows since $B$ is a regular unit. At an integral presentation every $\beta_p$ belongs to $\{\pm1\}$. Thus $B=1$ works everywhere and the lattice is the integral normal module in its trace coordinate. Its image under an isomorphism is necessarily the lattice just calculated. This proves the last assertion, including independence of the chosen integral origin.
\end{proof}

\begin{remark}
The ring $A$ and its map to $\mathbb R$ form part of the test. The statement compares specializations linked by the indicated arithmetic maps. In particular it does not assert independence under an arbitrary real isomorphism between specializations. The absolute value in \eqref{w24:eq:resnorm} also allows a negative $B$ at a real place. On an orbit from $\Z$ the value is positive.
\end{remark}

\begin{proposition}[Faithfully flat descent]\label{w24:prop:squaredescent}
For a faithfully flat map $A\to A'$ between the stated rings, condition \eqref{w24:eq:squaretest} can be checked after extension to $A'$.
\end{proposition}
\begin{proof}
Let $B'$ be the solution upstairs. The tensor square $A'\otimes_A A'$ is flat over $A$, so injects into the product of its fibers at the finitely many minimal primes of $A$. Indeed $A$ embeds in the product of their fraction fields, and tensoring preserves the injection. Each field has characteristic zero, by integer torsion-freeness and reducedness. Over each field the base change of $A'$ is a localization of a reduced ring. Its tensor square over the field is reduced. To see this, embed each factor in the finite product of its component fields, then tensor these embeddings. For two finitely generated fields over a characteristic-zero field, write the second as a finite separable extension of a pure transcendental extension. Tensoring the first with the pure transcendental field gives a localized polynomial domain. After adjoining the finite extension the result is free over that domain and embeds in a separable algebra over its fraction field. This proves reducedness.

The tensor square thus satisfies the hypotheses of Lemma~\ref{w24:lem:resdetect}. The two images of $B'$ coincide by uniqueness. The faithfully flat equalizer gives $B\in A$, with the same argument for its inverse. Here the equalizer sequence becomes split exact at its first two terms after tensoring with $A'$, by multiplying the added factor with the first one. Faithful flatness reflects exactness. Finally $A/pA\to A'/pA'$ is injective. Each good congruence descends, with its original exceptional set.
\end{proof}

\begin{example}[A family, and a missing family]\label{w24:ex:missingfamily}
Over $\Z[X,X^{-1}]$ take $d=\partial[X]$ where juxtaposition denotes multiplication by the Teichm\"uller unit. Then $\beta_p=X^p$ and $B=X^2$. At $X=2$ the primitive length in chart coordinates is $2$, so a chart unit has norm $1/2$. In contrast, partition the odd primes into two infinite subsets. Over $\Z[1/2]$ take the $p$-component $V_p([e_p])$ with $e_p=1$ on the first subset and $e_p=2$ on the second, and take $e_2=1$. This is a divisor since all positive $b_{p,i}=e_p^{p^{i-1}}$ are units. A solution would equal $1$ on comparing with the first subset by Lemma~\ref{w24:lem:resdetect}, and $4$ on comparing with the second. Thus even faithfully flat refinements as in Proposition~\ref{w24:prop:squaredescent} cannot supply this square. This example excludes the proposed congruence rule there. It alone does not exclude other rules.
\end{example}

The normal square controls both the spacing of a lattice and the norm of an individual chart coordinate. We separate those quantities in Figure~\KLink{normal-square}.
\KDiagram{normal-square}{The family $d=\partial[X]$ at two real specializations. Dots mark the lattice, and the diamond below each axis marks the chart vector $1$. Doubling the primitive spacing halves the norm of that vector.}

\subsection{Three different obstructions}
\begin{theorem}\label{w24:thm:threescales}
The following assertions hold at the trace boundary.
\begin{enumerate}
\item No positive norm on the weight line, or on the determinant in weights zero through five, is invariant under all real arrows.
\item No invertible algebraic normal square at $\partial$ extends equivariantly to all integral dual-number tests.
\item Even requiring equivariance only under arrows over $\Z[1/2]$, a positive norm on the real presentations passing the square test cannot be continuous in the subspace topology of the product of the real Witt coordinates.
\end{enumerate}
\end{theorem}
\begin{proof}
For the first assertion fix $(\partial,a=2)$. Over $\mathbb R$ choose $v_0=\lambda\ne0$ and all positive ghosts of $v$ equal to one by triangular inversion. Then $\partial v=\partial$. Use spatial ratio one and witness zero. Its action on the line is $\lambda$ and on the determinant $\lambda^{15}$. Taking $\lambda=2$ contradicts homogeneity of any positive norm.

For the second assertion put $A=\Z[\epsilon]/(\epsilon^2)$ and use the Witt sum $v=1+[\epsilon]$. Its first coordinate is $1+\epsilon$ and its positive ghosts are one. It is a unit by $[\epsilon]^2=0$. Ghost injectivity over $A$ gives $\partial v=\partial$. Multiplication by $(1+\epsilon)^2=1+2\epsilon$ fixes no unit of $A$. This excludes an algebraic extension to the thickening even though all its ordinary real points forget $\epsilon$.

For the third assertion let $j\ge2$ and $\lambda_j=2^{j!}$. For $p\le j+1$ choose a Witt unit with first coordinate $\lambda_j$ and all positive ghosts one. This is possible at $2$ by inversion. At the odd primes $\lambda_j\equiv1\bmod p$ by Fermat's theorem. The ghost congruences with the identity as Frobenius lift now hold at every order, giving the unit by the recursion in Lemma~\ref{w24:lem:ghostlift} below. For $p>j+1$ take $[\lambda_j]$. These choices give one simultaneous unit $v_j$ over $\Z[1/2]$.

Put $d_j=\partial v_j$. Its entire $p$-component agrees with $\partial$ for $p\le j+1$. Therefore $d_j\to\partial$ in the stated topology, even with all the coordinates at each fixed prime eventually equal. Each $d_j$ passes the test with $B_j=\lambda_j^2$. If the length of the chart unit at $\partial$ is $l>0$, equivariance gives length $l/\lambda_j$ at $d_j$. This tends to zero, a contradiction.
\end{proof}

The third obstruction concerns a topology on the collection of presentations. It coexists with the continuity on each arithmetic family in Theorem~\ref{w24:thm:resnormal}. The second concerns an algebraic section on nilpotent rings, a stronger demand than a metric on real points. Finally, integral automorphisms at $\partial$ over $\Z$ have $\lambda=\pm1$ and $1=\lambda^3+3v_{3,1}$, so only $+1$ occurs there.
%
\chap{Rigidity from the primitive branches}{primitive}
We now determine which changes of the letter preserve the first cyclotomic divisor at an unbounded set of primes. The input is an unknown rational germ. We do not prescribe a power operation, its multiplier, a real norm or a winding isometry.

\subsection{Where the identity meets a primitive root}
Use $u=q-1$, $A_p=\Z_p[[u]]$, $P_p(q)=[p]_q$ and $\pi=\zeta-1$ for a primitive $p$th root $\zeta$. We use the completed cyclic presentation of \sref{9}, on its finite $(p,u)$-adic tests. In particular the trace $P_p(q)$ is topologically nilpotent. There is a cartesian square
\begin{equation}\label{w24:eq:twobranches}
\begin{tikzpicture}[>=stealth,baseline=(current bounding box.center)]
\node (a) at (0,0) {$A_p/(uP_p)$};
\node (b) at (4.7,0) {$\Z_p$};
\node (c) at (0,-1.5) {$\Z_p[\zeta]$};
\node (d) at (4.7,-1.5) {$\mathbb F_p$};
\draw[->] (a)--node[above] {$q=1$} (b);
\draw[->] (a)--node[left] {$q=\zeta$} (c);
\draw[->] (b)--node[right] {$\bmod\, p$} (d);
\draw[->] (c)--node[below] {$\bmod\,\pi$} (d);
\end{tikzpicture}
\end{equation}
Indeed $P_p(1+u)$ is Eisenstein of degree $p-1$. Division by it identifies the lower left ring with $A_p/(P_p)$. One can reduce powers of $u$ by its monic relation, since reduction of each block of $p-1$ powers gains at least one $p$ in the remainder. More explicitly, divide first modulo $p$ by $u^{p-1}$, then divide the error divided by $p$, and iterate. Uniqueness follows by the same reductions. Also $(u)\cap(P_p)=(uP_p)$ by evaluating at one, and $(u,P_p)=(u,p)$. The ordinary exact sequence for two ideals proves the square.

In the primitive branch the divisor has $p$-component $V_p(1)$ and the frame \eqref{w24:e:5} equals one. The off-prime coordinates can be changed to those of $\partial$ with first multiplier one, as in \sref{9}. The line on this branch therefore carries the base change of the primitive integral normal module at $\partial$. On the identity branch the trace is $p$, not zero. Here we use the integral weight line. Its cyclic frame is a unit by \sref{9}, and at the common closed point this frame agrees with the primitive normal frame.

\begin{proposition}[Arithmetic normalization at the identity]\label{w24:prop:primitiveanchor}
In the common rational cyclic coordinate the lattice whose completions are the weight modules on the identity branches is $\Z$. Among rational identifications of the trace generator at $\partial$ with the identity frame, agreement on the common closed fibers at infinitely many primes forces the scalar $1$.
\end{proposition}
\begin{proof}
The common coordinate is the one in \eqref{w24:eq:averagedtrace}, formed with the matching determinant frames before taking limits. Its local modules are $\Z_p$ by the unit computation. Their intersection in $\Q$ is $\Z$, as seen by taking a lowest denominator. At $q=\zeta$ the chosen trace generator has coordinate one. The square \eqref{w24:eq:twobranches} shows that sending it to a rational multiple $a/b$ compatible on a closed fiber requires $a\equiv b\bmod p$ whenever $p\nmid b$. Infinitely many such primes force $a=b$. The scalar one works on every closed fiber. Reversing both generators leaves the lattice unchanged.
\end{proof}

Here agreement concerns the closed fibers of the integral line. We have not divided a prime modification by $p$ to obtain an isomorphism. In particular the section $pH$ of Theorem~\ref{w24:thm:detline} vanishes at $\zeta$, where the line itself is free.

\subsection{A rigidity test for an unknown germ}
Suppose $R\in1+u\Q[[u]]$. For primes under consideration require $R\in A_p$. The weakest primitive test we use is
\begin{equation}\label{w24:eq:primtest}
                      P_p(R)\in(P_p(q))\quad\text{in }A_p .
\end{equation}
A divisor arrow implies this by its first coordinate. An invertible linear comparison on the primitive normal must act by the ratio of the transverse trace parameters there. We determine both data below. By a common germ we always mean that each rational coefficient is the same at all primes in the test.

\begin{lemma}[Detection of a common series]\label{w24:lem:detectjets}
If $f\in\Q[[u]]$ belongs to $(P_p(q))A_p$ for infinitely many primes, then $f=0$.
\end{lemma}
\begin{proof}
Reduction modulo $p$ puts $f$ in $(u^{p-1})$. For fixed $k$ and $p>k+1$ the coefficient of degree $k$ is zero modulo $p$. A rational number with this property at infinitely many primes is zero.
\end{proof}

\begin{theorem}[Primitive rigidity]\label{w24:thm:primrigid}
If \eqref{w24:eq:primtest} holds at infinitely many primes, there is a unique $\alpha\in\Q^\times$ such that
\[
                 R=q^\alpha=\sum_{k\ge0}\binom{\alpha}{k}u^k.
\]
For $\alpha=a/b$ in lowest terms, $b>0$, the primes where the integral germ passes the test are exactly $p\nmid ab$. At each such prime the change lifts to a divisor isomorphism on the completed cyclic chart. With fixed spatial point we may take ratio one and witness zero. In particular a single change passing at \emph{every} prime is the identity or inversion.
\end{theorem}
\begin{proof}
On the primitive branch $R(\zeta)$ is a primitive root, hence is $\zeta^{h_p}$ with $1\le h_p\le p-1$. We write evaluation in the $q$ variable, so the series variable is sent to $\pi$. By the kernel calculation for \eqref{w24:eq:twobranches},
\[
            R\equiv (1+u)^{h_p}\pmod{(p,u^{p-1})}.
\]
Put $\alpha=[u]R$. For $p>2$ we have $\alpha\equiv h_p\bmod p$, which also rules out $\alpha=0$. For $p>k+1$, $k\ge1$, the polynomial $\binom{T}{k}$ has $p$-integral coefficients. Thus
\[
              [u^k]R\equiv\binom{h_p}{k}
                       \equiv\binom{\alpha}{k}\pmod p .
\]
Clear the fixed denominators in each degree. The two rational coefficients agree at infinitely many primes and must coincide. The linear coefficient gives uniqueness.

The identity $R^b=q^a$ holds formally by the binomial series, or by taking the logarithmic derivative and the value at zero. On any tested primitive branch it gives $b h_p\equiv a\bmod p$, so $p$ divides neither $a$ nor $b$. This argument includes $p=2$. Conversely, for $p\nmid ab$ the binomial coefficients are $p$-integral. In each fixed degree approximate $\alpha$ by nonnegative integers in $\Z_p$ and use continuity of the binomial polynomial. Evaluation of the identity at $\zeta$ gives $R(\zeta)^b=\zeta^a$. In fact $R(\zeta)=\zeta^{a/b\bmod p}$ since the $b$th power is injective on $1+(\pi)$, by factoring the difference of two $b$th powers. This proves the test.

Write $S_m(T)=(T^m-1)/(T-1)$ as a Laurent polynomial for any nonzero integer $m$. On the $p$-component the Witt unit giving the arrow from $P_p([q])$ to $P_p([R])$ is
\begin{equation}\label{w24:eq:wittpowerunit}
          v=\frac{S_a([q]^p)}{S_a([q])}
               \frac{S_b([R])}{S_b([R]^p)} .
\end{equation}
Each denominator and numerator has all ghosts units, by reduction at $(p,u)$, since $a,b$ are prime to $p$. The geometric-sum identity
\[
        P_p(T^m)S_m(T)=P_p(T)S_m(T^p)
\]
and $[q]^a=[R]^b$ prove the divisor equation. For the other primes keep the positive ghosts one in both divisor fillings and in the unit, with the prescribed first coordinate. This is possible by triangular inversion. The positive and zeroth ghosts of the source divisor are regular in the completed ring, giving uniqueness there by ghost injection. The formal parameter change itself has inverse $q\mapsto q^{1/\alpha}$ at the same primes. The assertion about all primes follows from coprimality.
\end{proof}

\subsection{The multiplier from transverse arithmetic}
Let
\[
        H(q)=\frac{\log q}{q-1},\qquad
        M_\alpha(q)=\alpha\,\frac{q-1}{q^\alpha-1},
         \qquad H(1)=M_\alpha(1)=1 .
\]
In the formulas for germs we cancel the common parameter before specialization. In particular $M_\alpha$ is integral at each good prime since $(R-1)/u$ is a unit there.

\begin{theorem}[Recovery from the normal maps]\label{w24:thm:normalrigid}
For the changes in Theorem~\ref{w24:thm:primrigid} there is precisely one common rational multiplier germ, integral at infinitely many good primes, inducing the actual transverse maps on those primitive branches. It is $M_\alpha$. It is also the full cyclic weight multiplier of \eqref{w24:e:6}. Thus in the based comparison
\begin{equation}\label{w24:eq:forcedcocycle}
 M_\alpha(q)=\frac{H(q^\alpha)}{H(q)},\qquad
 M_{\alpha\delta}(q)=M_\delta(q^\alpha)M_\alpha(q).
\end{equation}
\end{theorem}
\begin{proof}
The trace on the source is $P_p(q)$, with derivative $p/(\zeta(\zeta-1))$ at $\zeta$. At the target use $P_p(R)$ and $R'=\alpha R/q$. Thus the transverse multiplier, computed first in the fraction field, is
\[
       \frac{P_p'(R(\zeta))R'(\zeta)}{P_p'(\zeta)}
               =\alpha\,\frac{\zeta-1}{R(\zeta)-1}.
\]
This unit is $v_0$ at the root. Both cyclic frame changes there are one. The formula agrees with $M_\alpha(\zeta)$, so any competing common series differs from $M_\alpha$ by a multiple of $P_p(q)$ at infinitely many primes. Lemma~\ref{w24:lem:detectjets} gives equality.

To verify agreement away from the primitive branch use the finite ratios of \eqref{w24:e:6} with $l=p^k$,
\[
        \frac{[l]_R}{[l]_q}=
        \frac{(q^l)^\alpha-1}{q^l-1}\,
                       \frac{q-1}{q^\alpha-1}.
\]
The first factor is the integral binomial quotient evaluated at $q^l-1\to0$ in $(p,u)$-adic topology. Its limit is $\alpha$. This proof gives the same series independently at each good prime. Finally the formal logarithm gives \eqref{w24:eq:forcedcocycle}. In particular we never divide two zero values of $H$ on the primitive branch.
\end{proof}

\begin{example}
Inversion has multiplier $q$. Squaring has multiplier $2/(q+1)$ and is allowed at every odd prime. At $p=2$ it takes the primitive root $-1$ to $1$. It cannot represent an invertible change there. For $\alpha=2/3$ the linear coefficient gives $h_5=4$ and $h_7=3$ although the germ is common. Its quadratic coefficient is $-1/9$, reducing to $\binom42$ and $\binom32$ at these respective primes.
\end{example}

A finite set $S$ cannot give this rigidity. For example $R=q+u^2\prod_{p\in S}P_p(q)$ has the right value at each of the selected roots, with linear coefficient one, and is different from $q$. Even the ratio $P_p(R)/P_p(q)$ is a unit at each selected prime since the added term is divisible by $u^2P_p(q)$. This example addresses the primitive test. Requiring a single germ, as opposed to an unrelated exponent at each prime, is also essential.
%
\chap{The real lattice from arithmetic arrows}{realnormal}
We take the positive real locus of the algebraic correspondences just detected, then close their union in the ordinary real topology. Both operations are on maps of lines. We explain what they recover before specifying any metric and what would change if invertibility were required simultaneously at every prime.

\subsection{Algebraic continuation and closure}
Fix $\alpha=a/b$ as in Theorem~\ref{w24:thm:primrigid}. Take the smallest closed algebraic subset of the torus with coordinates $(q,r,m)$ over $\Q$ containing the formal germ $(q,R,M_\alpha)$. That is, impose all Laurent polynomial equations satisfied by the germ. On the positive real locus the answer is exactly
\begin{equation}\label{w24:eq:positiveclosure}
       R=Q^{a/b},\qquad
       m=\frac{a\,S_b(R)}{b\,S_a(Q)} .
\end{equation}
Indeed the equations $r^b=q^a$ and $b m S_a(q)=a S_b(r)$ hold formally and have precisely these solutions, including $m=1$ at $Q=1$. There are no extraneous exclusions. Set $q=z^b,r=z^a$ and substitute the given rational expression for $m$. A Laurent relation at the formal germ yields a rational function of $z$ whose Taylor series at one vanishes. Its numerator vanishes identically. For positive $z$ the displayed denominators never vanish. This proves the assertion without choosing among smooth functions with the same Taylor series.

Let $\mathcal G$ be the union of these positive graphs over all $\alpha\in\Q^\times$. We use the Euclidean closure in $(\mathbb R_{>0})^3$. The coordinates refer to source, target and source-to-target scalar, respectively. Define $H(Q)=\log Q/(Q-1)$ by continuity at one. It is positive and continuous, as is its reciprocal
\[
                       C(Q)=\int_0^1 Q^x\,dx .
\]
In particular, $C$ increases strictly from zero to infinity. For $Q\ne1$ this follows also from the formula $(Q-1)/\log Q$ and the strict increase of the integrand for $x>0$.

\begin{theorem}[The closed comparison]\label{w24:thm:closedgraph}
The closure of $\mathcal G$ is the graph
\begin{equation}\label{w24:eq:closedgraph}
         \left\{(Q,R,H(R)/H(Q)):\ Q,R>0\right\}.
\end{equation}
There is exactly one comparison over each pair, and these comparisons compose. The construction gives a canonical lattice in the based line by transport of the arithmetic identity lattice of Proposition~\ref{w24:prop:primitiveanchor}. In cyclic coordinates this lattice and its primitive norm are
\begin{equation}\label{w24:eq:normallattice}
             L_Q=H(Q)\Z,\qquad
                 \|z\|_Q=\frac{|z|}{H(Q)}.
\end{equation}
\end{theorem}
\begin{proof}
On every positive graph, \eqref{w24:eq:positiveclosure} gives $mH(Q)=H(R)$ by taking ordinary logarithms in $R^b=Q^a$ and evaluating also at one. This closed condition gives one inclusion and uniqueness. For fixed $Q\ne1$, nonzero rationals can approach $\log R/\log Q$ even when that quotient is zero. Taking the corresponding powers realizes every limit with this source. For source one and arbitrary $R$ use the pairs $(R^{1/k},R)$ with exponent $k$. Hence the other inclusion holds. Ratios telescope, proving composition.

The closed arrow from one to $Q$ has scalar $H(Q)$, so sends the arithmetic lattice to the displayed subgroup. A norm on a real line taking the primitive elements of a specified lattice to length one is unique by homogeneity. This gives \eqref{w24:eq:normallattice}. Every comparison preserves it by the scalar identity already proved.
\end{proof}

On writing $Q=e^x$, the curves for the primitive spacing and its reciprocal are particularly simple to compare. Figure~\KLink{lattice-graph} marks their common value at the identity.
\KDiagram{lattice-graph}{The two functions of the positive character. The norm of the chart unit is $C(Q)$. The primitive lattice spacing is $H(Q)$, and $H(Q)C(Q)=1$ throughout.}

The closure is also minimal among closed relations containing the arithmetic graphs. Any larger collection of linear comparisons that admits equivariant lattices with this value at one can add at most the negatives of the same maps. Indeed an invertible linear map taking one rank-one lattice onto another sends a primitive generator to a primitive generator. On positive multipliers no enlargement is possible.

\begin{corollary}[Measured determinant]\label{w24:cor:normaldegree}
In the sign convention of \eqref{w24:eq:degreefromtrace}, the logarithmic norm of the determinant of the consecutive local frames is
\[
 \deg_{\rm meas}(Q;0,\ldots,d)
       =-\frac{d(d+1)}2\log H(Q).
\]
For $XYXYX$ it is $15\log((Q-1)/\log Q)$ away from one, with value zero at one. If a rational frame change is included at every place, its contributions to the degree sum to zero.
\end{corollary}
\begin{proof}
The $i$th tensor power has primitive generator $H(Q)^i$ and the determinant multiplies the resulting norms. Adding their logarithms gives the formula. For a nonzero rational multiplier $r$, $\log|r|=\sum_p v_p(r)\log p$ by factorization. This also gives the cancellation for a factorial change of frame. For the unipotent part the determinant is one.
\end{proof}

\begin{example}[The point $Q=4$]
For a single squaring from $2$ to $4$ the multiplier is $2/3$. From $4^{1/k}$ to $4$ it is $k(4^{1/k}-1)/3$. The unique limiting map sends $1$ to $\log(4)/3$, so the chart generator has norm $3/\log(4)$. The image of a unit vector has unit norm, even when the two displayed chart generators have different norms.
\end{example}

\subsection{An actual arithmetic family of normal lines}
A cyclic letter evaluated directly at $Q>0$ has trace $[p]_Q>0$. It is not an ordinary nilpotent-trace real point. We construct the image of the measured line on a different family of genuine Witt divisors.

\begin{proposition}[Realization by a universal unit]\label{w24:prop:unitfamily}
Over $\Z[X,X^{-1}]$, with an ordinary formal parameter $T$, put
\[
              d_X(T)=(\partial+[T])[X] .
\]
Its special fiber has arithmetic normal square $X^2$. On every ordinary truncation the change from $X$ to $Y$ over the two-variable torus is multiplication by $[Y/X]$, of weight $Y/X$. Its rational section is
\begin{equation}\label{w24:eq:unitfamily}
          D_X=X F(T),\qquad
          F(T)=T\prod_{p,\ i\ge1}(1+T^{p^i}/p).
\end{equation}
The positive part of this family, restricted along $X=H(Q)$ on real points, realizes \eqref{w24:eq:closedgraph} and \eqref{w24:eq:normallattice} on the normal line. This is the unique positive assignment into this family taking the identity to $X=1$ and realizing the indicated scalar maps in these frames.
\end{proposition}
\begin{proof}
The first coordinate is $TX$ and $b_{p,i}(d_X)=X^{p^i}$ by \eqref{w24:e:2}, so all required coefficients are units. In \eqref{w24:e:4} each positive factor is one for the Teichm\"uller change. The spatial point can be fixed with ratio one and witness zero. The trace formula gives \eqref{w24:eq:unitfamily} coefficient by coefficient. At $T=0$ Theorem~\ref{w24:thm:resnormal} applies as in Example~\ref{w24:ex:missingfamily}. The differential in the $T$ direction sends the integral parameter generator to the normal coordinate $X$.

To realize the comparison from one to $Q$ the ratio $X(Q)/X(1)$ must be $H(Q)$. The resulting assignment realizes every other arrow by taking quotients. Evaluating the torus variables is legitimate on each truncation. The positive normal square becomes $H(Q)^2$, and its metric agrees with \eqref{w24:eq:normallattice}.
\end{proof}

\begin{center}
\begin{tikzpicture}[>=stealth,every node/.style={font=\small},x=1cm,y=1cm]
\node (a) at (-3.35,0) {Integral normal at $\partial$};
\node (b) at (3.35,0) {Identity lattice $\Z$};
\node (c) at (-3.35,-2.05) {$N_{d_X(0)},\quad X\Z$};
\node (d) at (3.35,-2.05) {Based line at $Q$, \ $H(Q)\Z$};
\draw[->] (a)--node[above] {common closed fibers} (b);
\draw[->] (a)--node[left] {$[X]$} (c);
\draw[->] (b)--node[right] {$H(Q)$} (d);
\draw[->] (c)--node[below] {$X=H(Q)$} (d);
\end{tikzpicture}
\end{center}
The left side is algebraic with the variable $X$. The substitution below is made on real points. In particular this square compares normal lines. It does not identify the entire arithmetic cyclic divisor with a real one. The prescription $X=H(Q)$ is forced for the given realization, without asserting that all presentations arise from it.

\subsection{Which choices affect the conclusion?}
If only arrows invertible at every prime are retained, Theorem~\ref{w24:thm:primrigid} gives just identity and inversion. Their positive graphs already form a closed union. For example the lattice
\[
                   (1+(\log Q)^2)H(Q)\Z
\]
agrees at one and respects inversion but disagrees elsewhere. The new comparisons genuinely use arrows good away from finitely many primes. A power divisible by $p$ has not thereby become an isomorphism at $p$. The effective modifications there remain a separate part of the construction.

Likewise, a germ alone does not select its smooth extension. Multiplying a candidate positive function away from one by $1+\exp(-1/(Q-1)^2)$, extended by $1$ at one, leaves all Taylor coefficients unchanged. Our use of algebraic relations followed by ordinary closure specifies the comparison without this ambiguity. A separate geometry must justify the presence of the resulting comparisons, or furnish another argument determining the same maps. Theorem~\ref{w24:thm:threescales} prevents simply taking all real isomorphisms instead.
%
\chap{Formal lifts and divided powers}{pdlifts}
We compare the ordinary torus family with arcs in a single presentation. We then determine exactly which changes of parameter lift on one integral divided-power test. These results include the constructions of research note 152 and its supplement.

\subsection{Arcs in the fixed slice}
Use compatible formal tests $\mathbb R[[s]]/(s^N)$ and compute in their inverse limit. On the slice $d(t)=\partial+[t]$ the section of \sref{29} is
\[
       D=F(t),\qquad
       F(T)=T\prod_{p,\ i\ge1}(1+T^{p^i}/p).
\]
Each coefficient is a finite calculation and $F'(0)=1$. Write $G$ for its compositional inverse. A positive letter now gives an actual arc of divisor presentations
\[
         t_Q=G(sH(Q)),\qquad d_Q=\partial+[t_Q],\qquad D_Q=sH(Q).
\]
In each component $b_{p,i}=1$. For the winding from $Q$ to $Q'=Q^h$ give $v$ first coordinate $t_{Q'}/t_Q$ and positive ghosts $(p+t_{Q'}^{p^i})/(p+t_Q^{p^i})$. Cancel $s$ in the first ratio in the formal ring before taking finite quotients. All these expressions are units and specify an actual Witt unit by triangular inversion. They send $d_Q$ to $d_{Q'}$ and compose by cancellation. At a fixed spatial equation use ratio one and witness zero. The weight multiplier is exactly $D_{Q'}/D_Q=h/[h]_Q$. This constructs the based real family with arrows on all formal orders. It does not set $q=Q$ in a prime divisor.

The torus realization of Proposition~\ref{w24:prop:unitfamily} instead has trace $XG(s)$ after setting $T=G(s)$. At $X=H(Q)$ the two sections agree. The unique divisor change on complete real arcs has first coordinate $G(sX)/(XG(s))$, of constant one, and positive ghosts the corresponding quotients of divisor ghosts. Its weight is one. At the special fiber it changes the positive ghosts of the object. In general it does not identify the arithmetic square $X^2$ with the square $1$ of the fixed presentation $\partial$. Transporting the measured vector to that presentation retains $X$ as additional information. Confusing the two lifts would assign every scale to the same unbased fiber.

\subsection{All entries on the interior}
There is a more general statement on the open complement of the three marks. Take an arc $\alpha$ with $D_\alpha=c_\alpha s+O(s^2)$, $c_\alpha\ne0$, and spatial coordinate $x_\alpha$ reducing to $x_*$. Express all points in the same ordinary coordinate on the overlap. For the consecutive-weight model of \sref{15} let $\Lambda(z)=\operatorname{diag}(z^i)$ and $T(x,y)$ be the formal Taylor transport from $x$ to $y$. Put
\[
     B_\alpha=\Lambda(D_\alpha)\,T(x_*,x_\alpha)\,\Lambda(s)^{-1}.
\]
Then $B_\alpha$ belongs to $\operatorname{GL}_{d+1}(\mathbb R[[s]])$. In weight gap $j$ the Taylor term has order at least $j$ in the displacement, hence in $s$. The row factor supplies $s^i$ and the column denominator is $s^{i+j}$. The diagonal entries are $(D_\alpha/s)^i$, all units. For any arrow between such arcs the constant spatial point is shared. Taylor composition and \sref{15} give
\[
        B_\beta B_\alpha^{-1}
          =\Lambda(D_\beta)T(x_\alpha,x_\beta)\Lambda(D_\alpha)^{-1}
          =A_{\beta\alpha}.
\]
The identity holds first in the Laurent field, then on the formal lattice by the entry bounds. On the interior the ratio and witness are determined for a fixed pair of endpoints on these complete real arcs, since $t$ is regular and all positive divisor ghosts are units. This calculation does not discard any extra witnesses on an isolated torsion test. It makes no assertion that every arrow on such a test lifts to these arcs.

The determinant of $B_\alpha(0)$ is $c_\alpha^{d(d+1)/2}$. Measuring in its inverse frame gives the normal-vector norm above. A parameter change $s\mapsto\rho(s)=b s+O(s^2)$ changes $B_\alpha$ to
\[
                 B_\alpha(\rho(s))\Lambda(\rho(s)/s).
\]
The six-grade cost in the fixed local frame therefore changes by $-15\log|b|$. All higher coefficients of the parameter change disappear from this determinant at zero. A change preserving an integral primitive tangent has $b=\pm1$ and causes no cost change.

At a marked zero a different phenomenon occurs. Take $a=0$, $d=\partial+[s]$, divisor unit one and ratio $1+sk$ with real $k\ne0$. The same marked value is preserved. There is a witness with first coordinate $k$, the positive ghosts being uniquely solved by division by the corresponding units. The specialized two-grade $X$ transport at zero is the unipotent matrix with upper entry $k$ by the logarithmic Taylor formula. Its powers have upper entry $mk$ and cannot preserve a positive definite norm on this two-dimensional fiber. Its determinant is one. This separates the problems of measuring a determinant and making all transports of the whole flag isometric.

\subsection{The divided-power algebra}

The formal inverse above has a useful integral realization. Let $\Gamma_{\mathbb Z}$ be the degree completion of the divided power algebra with basis $s^{[n]}=s^n/n!$ inside $\mathbb Q[[s]]$. Its multiplication has binomial structure constants. We have $F,G\in\Gamma_{\mathbb Z}$, with the variable renamed as necessary. Indeed $(p^i)!/p$ is integral, proving the assertion for each factor of $F$. Composition of series with integral divided-power coefficients and zero inner constant preserves these coefficients. For an outer monomial of divided degree $k$, the coefficient for $m_j$ blocks of size $j$ with $\sum m_j=k$ and $\sum j m_j=n$ contains the integer
\[
                \frac{n!}{\prod_j (j!)^{m_j}m_j!},
\]
which counts set partitions of the given type. Solving $F(G(s))=s$ recursively now gives each new divided-power coefficient of $G$ with leading coefficient one. Thus $\partial+[G(s)]$ exists on every degree truncation of this integral test. Its rational section is $s$ by construction. This is a particular family of tests, consistent with the absence of a global integral section in \sref{29}.

Even preserving the primitive tangent does not suffice for integral passage between these lifts. Compare the parameters $s$ and $\rho=s+s^{[2]}$. The latter is an invertible substitution by the same integer recursion, and both have slope one. An integral divisor arrow between $d(G(s))$ and $d(G(\rho))$ would have integral weight multiplier $U$. Rationally $U=\rho/s=1+s/2$, outside $\Gamma_{\mathbb Z}$. Already through degree two the coefficient of $s^{[2]}$ in $sU$ would have to be one and is twice the integral linear coefficient of $U$. This also prevents such an arrow after a faithfully flat integral base change of that truncated test. Indeed after that base change the relation $sU=\rho$ holds rationally and hence integrally by integer torsion-freeness and flatness. Membership of $\rho$ in the ideal $(s)$ descends by faithful flatness, contradicting the same coefficient calculation.

\subsection{The determinant on divided-power tests}
Let $A$ carry a divided-power ideal $J$ with operations $\gamma_m$. We use complete separated filtered tests with $J$ in filtration one, its divided powers in their respective filtrations, and multiplicative filtration. One may first work through each finite filtration quotient. Let $d$ be a divisor of \cross{witt} with $t=d_0\in J$, and set $b_i=b_{p,i}(d)$ when a prime is fixed. There is a natural integral expression
\[
 D_{\rm PD}(d)=t\prod_{p,\ i\ge1}
 \left(1+\frac{(p^i)!}{p}\,\gamma_{p^i}(t)b_i^{-1}\right).
\]
It has first term $t$ and agrees with the rational determinant wherever the rational expression can be evaluated. Each finite filtration sees only finitely many terms. We claim $D_{\rm PD}(dv)=U(d,v)D_{\rm PD}(d)$, including on divided-power tests with torsion.

Write $m=p^i$, $r=(m!/p)\gamma_m(t)$ and $\lambda=v_0$. Under $d'=dv$ we have $r'=\lambda^m r$ and $pr=t^m$. Therefore
\[
 b_{p,i}(d')+r'=b_i w_{p,i}(v)+t^m b_{p,i}(v)+\lambda^m r
                   =(b_i+r)w_{p,i}(v).
\]
Divide by the unit $b_{p,i}(d')$, multiply over the indices and use $t'=\lambda t$. This is exactly the integral transition of \sref{8}. No cancellation of $p$ on the input ring occurs.

\subsection{A lifting criterion on a normalized slice}

Write $\Gamma=\Gamma_{\mathbb Z}(s)$ for the degree-completed divided-power algebra above. We also use the version on $s,x$, with basis $s^a x^b/(a!b!)$ and total degree filtration. The augmentation sends the variables to zero. Positive-degree series $f$ satisfy $f^m\in m!\Gamma$. Indeed for a positive-degree basis monomial $s^{[a]}x^{[b]}$ its $m$th power has coefficient $(ma)!(mb)!/((a!)^m(b!)^m)$, a multiple of $m!$ by grouping equal-sized blocks in any nonzero index. The multinomial theorem gives the assertion for sums, then for series by completeness. Consequently $f^p\equiv0\bmod p$ and any series with constant one has $p$th power one modulo $p$.

For any positive-degree $t$ put $d(t)=\partial+[t]$. A divisor arrow means a Witt unit $v$ with $d(t)v=d(t')$ over the completed algebra, equivalently a compatible system over all degree truncations. We fix the spatial point by using ratio one and witness zero.

\begin{lemma}[Integral ghost lifting]\label{w24:lem:ghostlift}
Over a $p$-torsion-free ring with an endomorphism $\phi$ lifting the $p$th power modulo $p$, a sequence $a_i$ with $a_i\equiv\phi(a_{i-1})\bmod p^i$ for $i\ge1$ is the ghost sequence of a unique $p$-typical Witt vector.
\end{lemma}
\begin{proof}
Call the ring $A$. Take $v_0=a_0$. Suppose the coordinates through $i-1$ have been constructed. Apply $\phi$ to the preceding ghost equation. For each previous $v_j$ the difference between $\phi(v_j)$ and $v_j^p$ is divisible by $p$. Raising to $p^{i-1-j}$ and multiplying by $p^j$ makes it divisible by $p^i$, by repeated binomial expansion. Thus $a_i-\sum_{j<i}p^jv_j^{p^{i-j}}$ belongs to $p^i A$. This gives $v_i$ uniquely by torsion-freeness.
\end{proof}

\begin{lemma} If $t'=t u$ with $u$ of constant one, such an arrow exists with $v_0=u$. It is unique for the specified $u$.
\end{lemma}
\begin{proof} The prescribed positive ghosts are necessarily
\[
       a_i=\frac{1+(t^{p^i}/p)u^{p^i}}{1+t^{p^i}/p}.
\]
These are integral units. For $i\ge1$ we have $a_i-1\in p^i\Gamma$. Indeed $t^{p^i}/p$ has at least $v_p((p^i)!)-1$ factors of $p$ and $u^{p^i}-1$ has at least one. Their product has at least $i$ by the factorial valuation formula. With $a_0=u$, this gives $a_i\equiv\phi(a_{i-1})\bmod p^i$, where $\phi$ is the constant-term projection viewed as an endomorphism. The preceding paragraph shows $\phi(z)\equiv z^p\bmod p$ for every $z$.

Apply Lemma~\ref{w24:lem:ghostlift}. The calculation works at every prime with the same first coordinate. All ghosts are units, hence so is the Witt vector. Ghost injection gives the divisor equation. Uniqueness follows from the prescribed ghosts and the regularity of $p+t^{p^i}$ in $\Gamma$. \end{proof}

Let $F,G$ be the two inverse series above, so $D_{\rm PD}(d(G(s)))=s$. These identities can be computed in the completed rational power series ring, into which $\Gamma$ injects. If $f$ has positive degree, then $G(f)=f E_f$ where
\[
            E_f=\prod_{p,\ i\ge1}
                         (1+G(f)^{p^i}/p)^{-1}
\]
is an integral unit of constant one. The composition is integral by the divided-power property above.

\begin{proposition}\label{w24:prop:pdchanges} For a one-variable invertible parameter change $\rho(s)=\sum_{n\ge1}r_n s^{[n]}$ over $\mathbb Z$, a divisor arrow from $d(G(s))$ to $d(G(\rho))$ exists over the whole completed algebra exactly when
\[
                     r_1=1,\qquad n\mid r_n\quad(n\ge2).
\]
The arrow is then unique.
\end{proposition}
\begin{proof} The integral determinant law forces $\rho=sU$. In the divided-power basis multiplication by $s$ in degree $n-1$ has coefficient $n$, giving the divisibilities. At augmentation the multiplier is $r_1=\pm1$. The equation for the ghost at three excludes $-1$ as at the end of \cross{normal}. Conversely the conditions imply $\rho=sV$ for an integral unit $V$ of constant one. We have $G(\rho)=G(s)V E_\rho/E_s$, so the lemma applies. The source trace is regular in the completion, fixing $v_0$ uniquely. This uniqueness does not assert uniqueness on an isolated truncated test. \end{proof}

We can see the first failed divisibility without computing any higher ghost. For instance $\rho=s+s^{[3]}$ has $r_3=1$, so the third slot in Figure~\KLink{pd-steps} prevents a lift.
\KDiagram{pd-steps}{Multiplication by $s$ in the divided-power basis. The lower row shows the image subgroup in each target coefficient. A lift also requires $r_1=1$.}

For example, $\rho=s+s^{[2]}$ fails and $\rho=s+2s^{[2]}=s+s^2$ lifts, though their tangent maps coincide.

\subsection{A common integral family after a quadratic substitution}

There is a way to put the real comparison germ on these arithmetic tests at all orders. Let $q=1+x^2$ or $1-x^2$ with $x$ independent of $s$. For $j\ge1$ put
\[
                H_j=H(q^j)=\frac{\log(q^j)}{q^j-1}
                    \quad\text{as a formal series at } x=0 .
\]
Each $H_j$ belongs to $\Gamma_{\mathbb Z}(s,x)$ and has constant one. Indeed $q^j-1=x^2 B_j(x)$ with ordinary integral polynomial $B_j$. The summand $(q^j-1)^r/(r+1)$ of the logarithm quotient, up to sign, is integral in the divided-power basis since $(r+1)\mid(2r)!$ for every $r\ge1$. The unsquared parameter $q=1+x$ fails at the coefficient of $x$ already, which is $-1/2$.

Take $d_j=d(G(sH_j))$. For each $h\ge1$ there is a unique divisor arrow from $d_j$ to $d_{jh}$. In fact the two trace parameters have ratio
\[
              (H_{jh}/H_j)(E_{sH_{jh}}/E_{sH_j}),
\]
an integral unit of constant one. Apply the lemma. The arrows compose by uniqueness and the weight multiplier is
\[
              U_{j,h}=H_{jh}/H_j=\frac{h}{[h]_{q^j}} .
\]
The last equality is first a rational identity. Its left side gives its integral interpretation. Thus the inverse weight multipliers are the normalized step factors in \cross{determinantlimit}, with all positive Witt ghosts lifted simultaneously. Over real power series these same inputs give the Taylor expansions of the positive-letter arcs above at $Q=(1\pm x^2)^j$. We assert equality of germs, without evaluating a general divided-power series at a real number.

\subsection{Why this does not furnish a covering theorem}

\begin{enumerate}
\item On the ordinary marked tests $t$ need not admit divided powers. Take $R=\mathbb F_p[t]/t^{p+1}$ and $d=\partial+[t]$. Every $b_{l,i}$ is one, so this is an allowed object. If $t$ belonged to a divided-power ideal, $t^p=p!\gamma_p(t)$ would vanish. Here $t^p\ne0$ and it remains nonzero after a faithfully flat extension or multiplication of $t$ by a unit. Thus these divided-power tests cannot supply all ordinary objects by such covers.
\item The quadratic substitution has zero differential at the identity. Moreover $[p]_q/p=H_1/H_p$ is a unit on this formal family. There is no characteristic-zero specialization on which $[p]_q=0$. The arrow for $h=p$ is a normalized divisor change and cannot replace an effective prime modification. In particular one must still retain the separate primitive charts of \cross{closeddisc} and \cross{allradii}.
\item The obstruction only addresses a covering argument with this divided-power condition. A comparison could use the displayed family as one probe among several, with extra charts detecting the missing arithmetic directions. A proposed proof must show how the probes jointly detect the actual arrows, including witnesses, and why the relevant real normal scale belongs to the chosen source.
\end{enumerate}
%
\chap{Power maps at the exceptional primes}{towerpowers}
The obstruction at a prime dividing a winding changes when we retain all the primitive levels. The map is allowed to lower the order of a root. We first detect the permitted functions from this weaker condition. We then measure the failure of an isomorphism on the integral tangent ideals. The calculation uses both generators of \eqref{w24:eq:twoideal}.

\subsection{One prime and unbounded orders}
Fix $p$ and let $R\in1+u\Z_p[[u]]$. At an unbounded set of levels $n$ suppose $R(\zeta_n)$ has $p$-power order, allowing order one, for some primitive root $\zeta_n$ of order $p^n$ at each selected level. No compatibility of the choices is assumed.

\begin{theorem}[Rigidity along a tower]\label{w24:thm:oneprime}
Under these hypotheses $R=q^\alpha$ for a unique $\alpha\in\Z_p$. Conversely every such power has the stated property at all levels. For $\alpha\ne0$ the output order at level $n$ is $p^{\max(0,n-v_p(\alpha))}$.
\end{theorem}
\begin{proof}
The field $\Q_p(\zeta_n)$ contains no root of order $p^{n+1}$ since the corresponding Eisenstein degrees $e_n$ increase strictly. Thus $R(\zeta_n)=\zeta_n^{h_n}$ for $0\le h_n<p^n$. The kernel of evaluation is $(P_{n-1})$ by monic division as in \eqref{w24:eq:twobranches}. Reduction gives
\[
           \overline R=(1+u)^{h_n}\pmod {u^{e_n}}
                   \quad\text{over }\mathbb F_p.
\]
In this paragraph $P_{n-1}$ is the factor of \eqref{w24:eq:periodtower}. Choose a subsequence of $h_n$ converging to $\alpha$ in $\Z_p$, by successive extraction in the finite residue rings. For a nonnegative integer $h$ the coefficient of $u^{p^j}$ in $(1+u)^h$ modulo $p$ is the $j$th base-$p$ digit of $h$. Indeed factor the polynomial into powers of $1+u^{p^i}$ according to the digits. All lower digits together give degree at most $p^j-1$. Hence $h_n\equiv\alpha\bmod p^{n-1}$ at every selected level, since $p^j<e_n$ for $j<n-1$.

For odd $p$ the same holds also for $j=n-1$, so the evaluations agree with $q^\alpha$ exactly. To include $p=2$ we give a separate argument which works at every prime. By the coefficient congruences at unbounded levels $\overline R=\overline{q^\alpha}$ in $\mathbb F_p[[u]]$. Here the binomial series is integral and coefficientwise continuous in the exponent, as in Theorem~\ref{w24:thm:primrigid}. Evaluation of $q^\alpha$ at a given root is $\zeta_n^{\alpha\bmod p^n}$ by approximation by integers, with tails bounded uniformly by powers of $|\zeta_n-1|_p$.

For $p=2$ and $n\ge2$ the quotient $R/q^\alpha$ therefore takes one of the two values $1,-1$ at the selected roots. One value occurs for unbounded $n$. A bounded integral series vanishing on such a subsequence is zero, since modulo $p$ it is divisible by $u^{e_n}$ for unbounded $n$, and division by $p$ and repetition finishes the proof. Applied to the difference from the repeated value, this forces a constant quotient. Its value at one excludes $-1$. The same vanishing argument concludes the odd case. The linear coefficient determines $\alpha$, and evaluation of the binomial series gives the converse and the order formula.
\end{proof}

\begin{corollary}\label{w24:cor:integerpowers}
A common nonconstant rational germ integral at every prime and taking primitive roots to $p$-power torsion at unbounded levels for each prime is $q^k$ for a nonzero integer $k$. If the germ is integral at every prime, it suffices to check unbounded levels at a single prime.
\end{corollary}
\begin{proof}
Theorem~\ref{w24:thm:oneprime} gives the identity of coefficients at that prime. The rational linear coefficient is an integer by intersection of the local rings, and rational equality is detected in $\Q_p$.
\end{proof}

In fact, the positive graphs for integer powers already generate \eqref{w24:eq:closedgraph} as a closed groupoid. Their inverses are taken on positive real lines. More sharply, a single winding $k>1$ suffices. The steps from $Q^{1/k^j}$ to $Q$ have limiting source one and multiplier $H(Q)$. Inversion and composition give every pair. The closed scalar equation in Theorem~\ref{w24:thm:closedgraph} excludes all other limits. This reasoning does not invert the integral maps at the exceptional primes.

\subsection{A map on the actual witness equations}
Fix $k>0$, write $k=p^a m$ with $p\nmid m$, and put $l=p^a$. Use $n>a$ and set $r=n-a$. In this section $S=S_k(q)$, $q'=q^k$ and $u'=q'-1$. Substitution gives a ring map
\[
              f_k:A_r\longrightarrow A_n,\qquad
        u'\longmapsto q^k-1,\qquad z_r\longmapsto (q^k-1)^{e_r}/p .
\]
Indeed modulo $p$ one has $u'=u^l S_m(q^l)$, with the last factor a unit, and $l e_r=e_n$. Thus $(u')^{e_r}$ is divisible by $p$ in $A_n$. Restricted series converge by completeness. We write $P_i=P_i(q)$, $P'_j=P_j(q')$ with the notation of \eqref{w24:eq:periodtower}. The polynomial identities
\begin{equation}\label{w24:eq:powerwitfacts}
 S=\left(\prod_{i<a}P_i\right) S_m(q^l),\qquad
 P'_j=P_{j+a} V_j,\qquad
 V_j=\frac{S_m(q^{p^{j+a+1}})}{S_m(q^{p^{j+a}})}
\end{equation}
have unit $V_j$ since $u$ is topologically nilpotent. Empty products are one.

\begin{proposition}[Transport with witnesses]\label{w24:prop:powerwits}
On every $A_n$-algebra, given a direction $b$ and witnesses $h_j$ with $P'_j h_j=p b$, put
\[
 c=S b,\qquad
 g_i=\begin{cases}
        p(S/P_i)b & i<a,\\
        S V_{i-a}h_{i-a}&i\ge a .
      \end{cases}
\]
Then $P_i g_i=pc$ at every index. The transformation is functorial and composes under successive positive powers, including on torsion tests.
\end{proposition}
\begin{proof}
At a low index the indicated quotient is the polynomial with that factor omitted in \eqref{w24:eq:powerwitfacts}. At a high index use $P_i V_{i-a}=P'_{i-a}$. Both cases give $pSb$ without any division on the test.

For composition write $k'=p^{a'}m'$ and $S'=S_{k'}(q')$. The total sum is $SS'$. For $i<a$ both formulas give $p(S/P_i)S'b$. For $a\le i<a+a'$ use
\[
              S V_{i-a}(S'/P'_{i-a})=SS'/P_i .
\]
This identity of coefficients holds before specialization by cancellation in the domain $A_n$. At $i\ge a+a'$ the two units are the successive quotients of the three corresponding $P$ factors. Their product is the unit for the composite by the same domain calculation. Thus the formulas agree even where witnesses are nonunique. The identity power gives the identity on every entry.
\end{proof}

\subsection{Exact integral defect of a level change}
Put $E_j=e_j-s_j$ and $J_k=S f_k(I_r) A_n$, where extension means the ideal generated by the transformed scalars. We measure the quotient over the whole closed disc, before any further completion in $z_n$.

\begin{theorem}[Defect and least denominator]\label{w24:thm:powerdefect}
With these conventions,
\begin{align}
       J_k &=\Delta_n\left(A_n+\frac{u^{E_n+l-1}}p A_n\right)
                     \ \subseteq\ I_n, \label{w24:eq:powerimage}\\
       I_n/J_k&\simeq
       u^{E_n}\,\mathbb F_p[z_n,u]/(u^{E_n+l-1}).
       \label{w24:eq:powerquotient}
\end{align}
In the last line we mean the ideal generated by $u^{E_n}$ in the indicated quotient ring. In particular it is free of rank $p^a-1$ over $\mathbb F_p[z_n]$. The least $b\ge0$ for which
\[
                 p^b\,\frac{S_k(q)}{k}\, f_k(I_r)\subset I_n
\]
is $a$. Thus the normalized inverse of the real multiplier has an exact integral denominator at this prime.
\end{theorem}
\begin{proof}
Geometric summation gives
\[
     S f_k(\Delta_r)=\Delta_n S_m(q^{p^n}),\qquad
              l E_r=E_n+l-1\le e_n .
\]
The last inequality uses $a\le n-1$. The last factor of the first equality is a unit. Apply \eqref{w24:eq:twoideal} to $I_r$. In the fractional ideal $A_n+(u')^{E_r} A_n/p$ only the numerator modulo $p$ matters. It equals $u^{lE_r}$ times a unit modulo $p$, by the formula for $u'$. This proves \eqref{w24:eq:powerimage}.

Cancel the common regular factor $\Delta_n$ in the fractional ideals and multiply by $p$. The quotient becomes
\[
           (p,u^{E_n})/(p,u^{E_n+l-1})\quad\text{in } A_n .
\]
Since $A_n/p=\mathbb F_p[z_n,u]/(u^{e_n})$, the asserted module follows, with basis the monomials of exponents $E_n$ through $E_n+l-2$. For $a=0$ the range is empty.

Multiplication by $p^a$ clears the normalized denominator since $m$ is a unit. If $b<a$, test the first generator $\Delta_r$. After cancelling $\Delta_n$ the required inclusion would put $p^{b-a}$ times a unit in $A_n+u^{E_n}A_n/p$. Evaluation at $u=z_n=0$ is integral on the latter module since $E_n\ge1$, whereas the proposed element has valuation $b-a$. This is impossible.
\end{proof}

Take $p=3$, $n=3$ and $k=9$. Then $a=2$, $l=9$, $r=1$ and $E_n=18-8=10$. Figure~\KLink{lost-level} reads the eight generators directly from \eqref{w24:eq:powerquotient}.
\KDiagram{lost-level}{A level change from $3$ to $1$ at the prime $3$. The quotient is generated over $\mathbb F_3[z_3]$ by $u^{10},\ldots,u^{17}$. The exponent $18$ is the first excluded one.}

\begin{example}[A one-dimensional loss at two]
Take $p=k=2$ and $n=2$. Then $r=1$, $E_2=1$, $e_2=2$. The lower ideal is principal. Its image is $\Delta_2 A_2$ since $u^2/p=z_2$. The missing class is represented by $\Delta_2u/2$ and generates a free copy of $\mathbb F_2[z_2]$. The normalized pullback already requires a factor of two on the principal generator. Thus passing from finite characteristic-zero comparisons to integral equality would lose a whole family of directions.
\end{example}

%
\subsection{The two directions beyond square zero}
There are two possible directions of comparison. In the direction of Frobenius we can pass all the way to the nonlinear equations. In the direction of Proposition~\ref{w24:prop:powerwits} there is an obstruction to doing this, visible on a finite group at a mark.

\begin{theorem}[Forward comparison]\label{w24:thm:forwardpower}
On the projected $p$-nilpotent presentation of \sref{4}, simultaneous application of Witt Frobenius $F_p^a$ to the Witt data and of the power $l=p^a$ to the marked coordinates and ordinary ratios defines a functor, including mixed changes of label. On the cyclic presentations it takes the source at $q$ to that at $q^k$ after an invertible divisor change. On their fixed-frame tangent equations the resulting forward map is
\begin{equation}\label{w24:eq:forwardrows}
           b=l c,\qquad h_j=l V_j^{-1} g_{j+a}.
\end{equation}
Its composite with Proposition~\ref{w24:prop:powerwits} in either order is multiplication by $lS$ on the entire tuple of tangent data. This identity holds over arbitrary test algebras for the displayed equations.
\end{theorem}
\begin{proof}
Work first with one Frobenius. Its first coordinate on the divisor is $t^p+p d_{p,1}$, nilpotent when $t$ and $p$ are nilpotent. Its next Witt coordinate reduces to $d_{p,1}^p$ modulo $p$. Indeed over the universal integer polynomial ring subtract $(t^p+p d_{p,1})^p$ from $w_{p,2}(d)$ and divide by $p$ before reduction. Thus the next coordinate is a unit, as required in \sref{4}. The test ring is unchanged. If $1-x$ is a unit then $1-x^p$ is a unit since it agrees with $(1-x)^p$ modulo the nilpotent ideal $(p)$. Invertibility of the marked equation on a mixed overlap is also preserved.

Witt Frobenius is a ring map with $F_p([x])=[x^p]$. It therefore takes every matrix $M_i([x])$ to $M_i([x^p])$, including the entry $1-[x]$. Applying it to the same-label and mixed equations and to the composition laws of \sref{3} proves functoriality on the projected presentation. This operation is on the label coordinates of the presentations. It does not require the generally false identity $1-x^p=(1-x)^p$ over the test ring. On a chosen $p$th root one takes its $p$th power, respecting the root equation and the power map on frame changes. Iterate $a$ times. All operations commute with base change.

In the cyclic case write $d_q=P_p([q])$ with $P_p(T)=[p]_T$ as in \cross{primitive}. Then
\[
       d_{q^k}=F_p^a(d_q) W,\qquad
       W=\frac{S_m([q]^{lp})}{S_m([q]^l)},\qquad w_j(W)=V_j .
\]
These are identities in the Witt ring, with a unit denominator by reduction at $(p,u)$. Reframing a divisor by $W$ divides its outgoing divisibility witness by $W$ and changes a divisor arrow $v$ between frames by $W_{\rm source}^{-1}v W_{\rm target}$. The composition laws respect these replacements by cancellation. Thus the construction also applies before linearization. On fixed-frame rooted ratios it reads
\[
       (y,h)\longmapsto (y^l,W^{-1}F_p^a h),\qquad
       [y]^p=1+d_q h .
\]
Successive cyclic changes of this type compose. For a further exponent $p^{a'}m'$ the two frame units multiply as $F_p^{a'}(W)W'$ by $S_{mm'}(T)=S_m(T)S_{m'}(T^m)$.

For a square-zero witness with coordinates $\epsilon g_i$, its $i$th ghost is $\epsilon p^i g_i$. A shift by $a$ ghosts therefore has coordinates $\epsilon p^a g_{j+a}$. This calculation is a polynomial identity by first using integer-torsion-free variables. It gives \eqref{w24:eq:forwardrows} after the frame change. The map takes solutions to solutions by \eqref{w24:eq:powerwitfacts}. Composing on a high row cancels $V_j$ with its inverse. In the opposite composite at a low row $i<a$ use
\[
           p(S/P_i)\,l c=l(S/P_i)P_i g_i=lSg_i .
\]
The ratio coordinate transforms by $lS$ as well. No witness is recovered by division on a torsion ring.
\end{proof}

\clearpage
\begin{theorem}[Nonlinear obstruction in the reverse direction]\label{w24:thm:reversepower}
For $a>0$ the map of Proposition~\ref{w24:prop:powerwits} cannot be the differential of a natural composition-preserving reverse map on all the rooted fixed-frame stabilizers at the marked zero. Even its ratio coordinate fails to extend. On the subgroup of $p$th roots of unity with zero witness, the first failure of the multiplicative ratio law in total augmentation degree occurs exactly at degree $p$.
\end{theorem}
\begin{proof}
Use the $A_n$-algebra $B=\mathbb F_p[u]/(u^{e_n})$ with $z_n=0$. At the marked zero on the $q'$ side, a ratio $y$ with $y^p=1$ and witness zero is an automorphism. Composition multiplies these ratios. Thus a proposed reverse map followed by projection to the ratio would give a homomorphism $\mu_{p,B}\to\mathbb G_{m,B}$, whose derivative is $S$ by Proposition~\ref{w24:prop:powerwits}.

Writing $y=1+w$ gives $w^p=0$. A natural ratio is a polynomial $f(w)$ of degree less than $p$, by evaluation at the universal element, with $f(0)=1$. Put $s=f'(0)$. The group law would imply
\[
             f(w+v+wv)=f(w)f(v)
                        \quad\bmod (w^p,v^p).
\]
Comparing the coefficient of $v$ gives $(1+w)f'(w)=sf(w)$. For $f=\sum c_iw^i$ the recursion $(i+1)c_{i+1}=(s-i)c_i$ gives $c_i=\binom{s}{i}$ through $i=p-1$. The coefficient at $w^{p-1}v$ then requires
\[
                0=\prod_{i=0}^{p-1}(s-i)=s^p-s .
\]
Conversely the indicated binomial polynomial satisfies the ratio law through total degree $p-1$. The usual binomial identity in each such degree is a polynomial identity in $s$ with denominators prime to $p$, as is seen by checking every nonnegative integer before reduction.

Here $s=S=u^{l-1}S_m(q^l)$ in $B$. It is a nonzero nilpotent since $0<l-1<e_n$ and the last factor is a unit. A nilpotent satisfying $s^p=s$ is zero by iteration. This contradiction proves both claims. The order statement is about this ratio law on the displayed subgroup. It asserts no extension through degree $p-1$ for the whole groupoid.
\end{proof}

\begin{example}
At $p=k=2$ and $n=2$ we have $s=u$ and $u^2=0$ in $B$. The coefficient of $wv$ on the left for $f=1+uw$ is $u$. On the right it is zero. The forward map squares the ratio and has zero derivative in characteristic two, consistent with Theorem~\ref{w24:thm:forwardpower}.
\end{example}

There is also a positive consequence for the direction that survives. For $k=l$ the forward map has linear factor $l$ on ratios, whereas the measured comparison has factor $l/S$. The factor $S$ is exactly the one used on tangent witnesses in the reverse direction. Cancelling it over the positive real locus is legitimate. At a marked integral fiber this division and the inverse group action are separate problems.

\subsection{The remaining comparison}
The arithmetic normal square, the primitive branches and the tower now supply three checks on a proposed source. First, on reduced arithmetic tests satisfying \eqref{w24:eq:squaretest} the normal lattices are available before any real measurement. Second, on the based character presentation the positive comparison determines the normalized metric and the measured degree. Third, Witt Frobenius gives a forward functor, while the reverse map on square-zero witness equations has the precise discrepancy \eqref{w24:eq:powerquotient}. The reverse tangent map has no nonlinear lift of the stated kind by Theorem~\ref{w24:thm:reversepower}. For instance the factor $S_k/k$ in Theorem~\ref{w24:thm:powerdefect} is exactly the reciprocal of the scalar detected from the transverse maps in Theorem~\ref{w24:thm:normalrigid}.

To obtain independent absolute recognition one still needs a source whose arithmetic and real comparison maps are derived together. A comparison must account for the presentations of Example~\ref{w24:ex:missingfamily}, keep the marked paths on general tests and identify the effective modifications of the whole filtered object along the forward functors. Its real part must explain why the based comparisons survive and why the forbidden stabilizers of Theorem~\ref{w24:thm:threescales} do not act as isometries. These requirements cannot be met by declaring all real arrows to be admissible. The present theorems identify a measured realization and prove this obstruction. They do not provide the independent source.
\par

\partnote{Forward correspondences and real transport}{We derive the coefficient algebra and the path law from two universal problems. The prime returns and unit changes give a common rational calculation on the cyclic chart. Its real limit supplies the higher entries and leads to a comparison on the three real intervals.}
%
\chap{An arithmetic source from Frobenius lifts}{freecomparison}
In \cross{cyclesource} we began with multisets and prescribed a complex of paths. Here we start with rings on which prime powers admit commuting lifts. We derive the coefficient algebra from a free object and the path law from a second universal property. We retain the ordered three-pointed line, ordinary affine faithfully flat descent, and the requirement that a geometric residue be the ground field. We will distinguish what these inputs force from a recognition statement allowing the inputs themselves to vary.

\subsection{The free coordinate}
Let $\mathcal F$ be the category of integer-torsion-free rings $S$ with commuting ring endomorphisms $\phi_p$ such that $\phi_p(a)-a^p\in pS$. Morphisms commute with them. Write $\phi_n=\prod_p\phi_p^{v_p(n)}$. Consider the problem of freely adjoining one element to the initial object of $\mathcal F$.

\begin{theorem}[The free coordinate and its points]\label{w24:thm:freecoordinate}
The forgetful functor to sets on $\mathcal F$ is represented by a ring $B$ with one distinguished element $c$. Addition and multiplication of the distinguished elements in the free ring on two generators make
\[
                   A(R)=\operatorname{Hom}_{\rm rings}(B,R)
\]
a ring on every ordinary test $R$, including torsion tests. Its evaluation at $c$ is a ring map $\tau:A(R)\to R$. Precomposition gives commuting operations $F_n$. These objects and operations agree with the series ring, trace and powers of \cross{cyclesource}.
\end{theorem}
\begin{proof}
We construct the representing object to verify existence. Use independent variables $c_j$, $j\ge1$, over $\Z$, put $c=c_1$ and set
\[
                   w_n=\sum_{j\mid n} j c_j^{n/j}.
\]
We recall the divisibility argument. If a sequence $b_n$ in $S$ satisfies
\[
             b_n\equiv\phi_p(b_{n/p})\pmod {p^{v_p(n)}S}
                              \quad(p\mid n),
\]
then $b_n=\sum_{j\mid n}j x_j^{n/j}$ for unique $x_j\in S$. Suppose the earlier coordinates known. Compare the partial sum for $n$ with the lifted sum at $n/p$. The indices dividing $n$ but not $n/p$ are multiples of $p^{v_p(n)}$. For $j\mid n/p$ compare $x_j^p$ and $\phi_p(x_j)$, then raise to the power $n/(pj)$ and multiply by $j$. Each further $p$th power gains one factor of $p$ in the difference by the binomial theorem. This proves divisibility of the remaining error by each prime power in $n$, hence by $n$ by comaximality. Torsion-freeness gives uniqueness. The same comparison proves the congruences for any list of the displayed form.

First give the polynomial ring the auxiliary endomorphisms raising the independent variables to prime powers. With these lifts $w_{mn}$ as a sequence in $n$ satisfies the congruences, even with precision $v_p(mn)$ at $p\mid n$. Thus there is an integral substitution $\Phi_m$ sending $w_n$ to $w_{mn}$. The substitutions compose by triangular injection. To check $\Phi_p(c_j)\equiv c_j^p\bmod p$, compare $w_{pn}$ with the sum for $w_n$ evaluated on $c_j^p$. The omitted indices are all multiples of $p^{v_p(n)+1}$. Inductively the earlier coordinate differences each contribute a multiple of that same power after exponentiation and multiplication by their index. It follows that $n(\Phi_p(c_n)-c_n^p)$ is divisible by $p^{v_p(n)+1}$, proving the claim over $\Z$. Use the $\Phi_p$ as the required structure.

For $a\in S$ take $b_n=\phi_n(a)$. The congruences are identities. The resulting unique map sending $w_n$ to $\phi_n(a)$ commutes with the lifts by evaluation on the $w_n$ and torsion-freeness. Conversely sending $c$ to $a$ forces all these values. The same construction in disjoint sets of variables gives the free objects on any finite number of elements. Ring identities for the resulting co-operations follow by evaluating on the free generators. Their ghost formulas are componentwise addition and multiplication. The factorization in Theorem~\ref{w24:thm:geomimage} now identifies the ring and powers, first universally over the integers and then over arbitrary $R$. No attempt was made to divide by an integer in $R$.
\end{proof}

The ordinary multiplicative line also has a distinguished place in this construction. Give $\Z[T]$ its lifts $T\mapsto T^p$. The map $B\to\Z[T]$ carrying $c$ to $T$ induces the one-letter lift $\alpha$ on points. It is forced by freeness. On the open torus we may invert $T$. In particular the powering of this letter and the powering on coefficients have the same origin.

\subsection{The quotient with a specified nullhomotopy}
We require the equation of a divisor to become zero with a specified isomorphism to zero. More precisely use groupoids internal to commutative rings. Their object and arrow sets are rings and all structure maps are ring homomorphisms on the appropriate fiber products. A ring maps in as a discrete groupoid. For a ring $A$ and $d\in A$ ask for the universal such groupoid under $A$ with an arrow $0\to d$. This requirement specifies a universal problem before choosing any witnesses.

\begin{theorem}[The universal quotient]\label{w24:thm:nullarrow}
The universal groupoid has object ring $A$, arrow ring $A[e]/(e^2-de)$, source and target evaluation at $e=0,d$ respectively, and distinguished arrow $e$. Its connected components form $A/(d)$ and the automorphisms of zero form the additive group $\operatorname{ann}_A(d)$.
\end{theorem}
\begin{proof}
An arrow $x+he$ has endpoints $x,x+dh$. The identity is the constant polynomial. Composition adds the two $e$ coefficients in their common frame, and inversion negates the coefficient starting at the new point. These maps respect ring operations. For example multiplication of two arrows gives coefficient $xk+yh+dhk$ for initial values $x,y$ and increments $h,k$. On composing, the two cross terms come from the new initial values. This proves the interchange law directly.

In any receiving groupoid write $i$ for its identity map on objects. The product of an arrow of target zero and one of source zero is zero. Indeed compose the first with the zero arrow, and the zero arrow with the second, and use multiplicativity of composition. Thus for the chosen $\beta:0\to f(d)$ we have $(\beta-i(f(d)))\beta=0$. The only possible ring map on arrows is
\[
              x+he\longmapsto i(f(x))+i(f(h))\beta .
\]
It exists by this relation, and preserves composition since the composite of arrows $b,b'$ through $y$ in an additive groupoid is $b+b'-i(y)$. This last formula follows by adding the pairs $(b,i(y))$ and $(0,b'-i(y))$. The assertions on components and automorphisms follow from the endpoints.
\end{proof}

This property is different from asking for an ordinary quotient set. In particular, the element $e$ still records an arrow when $d=0$. For $d'=dv$, $v$ a unit, the comparison to the original quotient sends $e'$ to $ve$ by universality. A change of presentation therefore has a prescribed effect on every path.

\subsection{Logarithmic markings and the comparison}
Here is the source we obtain. Use $A=A(R)$ from Theorem~\ref{w24:thm:freecoordinate}. A local divisor equation is an element $d\in A$, up to a unit change of frame. Require that on every algebraically closed geometric fiber $K$ the trace induce an isomorphism from the component ring of the universal quotient to $K$. This requires both factorization and bijectivity. Descent is on the ordinary affine tests $R$. The coefficient ring on a test is $R$.

On a marked chart take its equation $a$ with $1-a$ a unit. Let the ordinary units act on this equation through the kernel, in the sense of groupoids, of the homomorphism from units to the units of the universal quotient induced by $\alpha$. An element of this kernel consists of a unit and an identification of the identity with its image. On the open where the equation is a unit, use the isomorphisms of the corresponding points of the quotient in a common projective coordinate. These two descriptions agree there by multiplication by the initial lifted unit. Changes of ordinary coordinates use the ring operations in the groupoid. A unit arrow with invertible endpoints has an inverse for multiplication, as follows from the formula in the proof below.

\begin{theorem}[Comparison on the stated source]\label{w24:thm:sourcefree}
After ordinary faithfully flat descent this construction gives the ringed groupoid $\Y$. The comparison preserves the marked section lines, orders of trace nilpotence and the local effective modification equations. At residue characteristic $p$ the root diagram obtained by pulling a marked section back along the prime power operation on the multiplicative line is the $p$th-root diagram of \sref{4}.
\end{theorem}
\begin{proof}
On fields the condition is precisely $d A(K)=\ker\tau$, since $\tau\alpha$ is the identity. Theorem~\ref{w24:thm:geomimage} identifies these divisors with the full Witt divisors of \sref{31}. The single-chart kernel calculation of Theorem~\ref{w24:thm:nullarrow} gives $1+he$ with target $\alpha(v)$, hence $\alpha(v)=1+dh$. Multiplying two such arrows, with the next divisor frame changed by $w$, gives $h+\alpha(v)w h'$ for the new coefficient. This retains the unit $v$ even at $a=0$.

An arrow $X+he$ ending at $Y=X+dh$, with both endpoints units, has multiplicative inverse $X^{-1}-h e/(XY)$. Complementation negates the coefficient. Thus the coordinate changes on the overlap are exactly the divided differences of \cross{cyclesource}. In the homogeneous frames there, the coefficient $h$ of an additive path becomes the lower-left witness $-S_i S_j h$. This proves equality of the groupoids on the full coordinates, including all compositions. Restriction to prime powers is fully faithful on arrows and surjective on objects after the faithfully flat refinements of \sref{33}. Those refinements work after base change, while the earlier identifications keep the input rings unchanged. This proves the claim on covers as well as on objects. The order parameter is $\tau(d)$ throughout.

The endomorphism on the marked multiplicative line is $T\mapsto T^p$ and on a change of its frame is $v\mapsto v^p$. Its fiber over a section consists locally of a root $z$ with $z^p=a$, with the changes of root frame acting by $p$th roots of unity. Equivalently the pullback is on the stack of lines with a section. This description requires no choice of a root on the original ring. Under the local projection the contraction line is the line of the equation $\tau(d)$ with frame change $w_0^{-1}$, so both inverse-numerator equations in \cross{local} are preserved. The prime operation on arrows is the map of the universal quotients carrying $e_d$ to $e_{F_p d}$ over $F_p$. Its projection is the functor of Theorem~\ref{w24:thm:forwardpower}.
\end{proof}

\begin{proposition}[Domains of the power maps]\label{w24:prop:powerdomain}
On any nonzero ordinary test with an admissible full divisor, $F_k d$ for $k>1$ is admissible exactly when $k=p^a$ for some prime $p$, $a>0$, and $p$ is nilpotent on the test.
\end{proposition}
\begin{proof}
At a geometric field of characteristic zero the first trace of the proposed divisor is $w_k(d)\ne0$. In characteristic $p$ write $k=p^a m$, $p\nmid m$. The first trace is $w_m(d)^{p^a}$, which vanishes exactly for $m=1$. Hence $k$ is a power of a single prime and all geometric fibers have that characteristic. Membership of $p$ in every prime ideal is nilpotence.

Conversely on such a fiber all prime-to-$p$ traces of index $j>1$ become $w_j(d)^{p^a}\ne0$. The component at $p$ remains primitive by the coordinatewise Frobenius calculation of Theorem~\ref{w24:thm:geomimage}. This proves all field conditions, hence suffices on the test.
\end{proof}

In particular, the operation $F_k$ for a composite with two distinct prime factors cannot act on any nonzero full divisor test. A correspondence using this integer must separate a prime return from a change of letter. The free construction explains why such a separation is necessary. Its universal property is relative to the chosen category of lifts and the nullhomotopy problem. It does not assert that arbitrary coefficient geometries have those properties.
%
\chap{Effective correspondences and the measured direction}{forwardcomparison}
Let $I$ be the ideal of the identity of the multiplicative line with its zero removed, and $J$ its conormal module, as in \S\ref{w24:sec:augmentation}. In the free construction this is the invertible-letter torus. There is an integral operation before conormal normalization. Pullback of the identity equation by $T\mapsto T^k$ gives the inclusion
\[
               (T^k-1)\subset (T-1).
\]
In their indicated frames its coefficient is $S_k(T)=1+\cdots+T^{k-1}$. On $J$ the map is $k$. On the prime branch the quotient of the two equations evaluated at the lifted letter is $S_p(\alpha(q))$, exactly the cyclic divisor. This is an identity of polynomials before specialization. At its first trace we obtain $P=S_p(q)$.

\subsection{Separating the two operations}
Fix $p$. For $k\ge1$ write $k=l m$ where $l=p^a$ and $p\nmid m$. Use $\varphi,\gamma_m,\sigma$ and the matrices of Theorem~\ref{w24:thm:cyclic}. On a fixed finite alternating word put
\[
 \begin{split}
 \Theta_k(q,x)&=(q^k,x^l),\\
 G_a&=G\,\varphi G\cdots\varphi^{a-1}G,\qquad G_0=I,\\
 B_k&=G_a\,\varphi^a W_m,\qquad
 b_k=\frac{S_k(q)}{m}.
 \end{split}
\]
We write $\Theta_k$ also for substitution in coefficients. A modification matrix acts from the transformed fiber to the original one, opposite to the forward operation on tests.

\begin{theorem}[Composition and effectivity]\label{w24:thm:effcombined}
On the cyclic chart the matrices satisfy
\begin{align}
 B_{kj}&=B_k\,\Theta_k B_j, &
 A^{(m)} B_k&=(\sigma^m B_k)\Theta_k A . \label{w24:eq:combinedpower}
\end{align}
They have the form $D(b_k)U_k$ with $U_k$ upper unipotent and integral. In particular
\[
           H_k=U_k^{-1}\operatorname{diag}(b_k^{d-i})
            \quad\text{satisfies}\quad
             B_k H_k=H_k B_k=b_k^d I .
\]
These identities persist on torsion tests. The divisor of the modification is that of $S_l(q)$, with the remaining change an isomorphism.
\end{theorem}
\begin{proof}
The mixed identity of \eqref{w24:eq:squares} gives $G_a\varphi^a W_m=W_m\gamma_m G_a$ by induction. Thus two successive comparisons move their unit windings past the prime factors, leaving $G_{a+a'}$ followed by the winding for $mm'$ in its transformed variable. This proves the first equality. Iterating the prime square gives $A G_a=(\sigma G_a)\varphi^a A$ since $\sigma$ commutes with $\varphi$. Apply it to $m$ successive steps, then use the winding square at $\varphi^a(q,x)$. This gives the second equality, with $m$ steps on the left.

The row factors of $G_a$ are $S_l(q)^i$ by \cross{localapplication}. The winding contributes $R_m(q^l)^i$ with $R_m=S_m/m$ a unit. Moving an upper unipotent matrix past a diagonal $D(v)$ multiplies its $(i,j)$ entry by $v^{j-i}$ on the right, without division. Hence the row factors multiply and $S_l(q)R_m(q^l)=b_k$. A finite geometric sum in the strictly upper part gives the stated integral inverse numerator.
\end{proof}

At $p=3$ the exponent $12$ splits as $3\cdot4$. Following the two routes in Figure~\KLink{split-power} checks the exponents of both coordinates. The modification matrices travel back along the arrows.
\KDiagram{split-power}{The two orders of the prime operation and the unit winding on tests. The winding changes only the first coordinate. Both routes give $\Theta_{12}(q,x)=(q^{12},x^3)$.}

\subsection{A check on the mixed square}
We spell out the dependence on the marked descent theorem. Assume the local extensions of Corollary~\ref{w24:cor:local}. Write $T_\xi$ for transport on an arrow $\xi:i\to j$ of that presentation. Denote by $\Phi$ the forward operation of Theorem~\ref{w24:thm:forwardpower} for $l$. On the cyclic objects let $w_i:\Phi i\to\Theta_k i$ be the unit reframing by $W$ of that theorem, and define the corresponding arrow $\xi'=w_j(\Phi\xi)w_i^{-1}$. We use $G_{a,i}$ for the iterated local modification and $B_{k,i}=G_{a,i}T_{w_i}^{-1}$. In the cyclic comparison frames the inverse winding is precisely the map from the transformed fiber used in $B_k$.

\begin{proposition}\label{w24:prop:mixedforward}
For a same-label arrow or a mixed change of mark the two paths in the diagram agree.
\[
\begin{tikzpicture}[>=stealth,baseline=(current bounding box.center)]
\node (a) at (0,0) {$E_{\Theta_k i}$};
\node (b) at (5,0) {$E_i$};
\node (c) at (0,-1.7) {$E_{\Theta_k j}$};
\node (d) at (5,-1.7) {$E_j$};
\draw[->] (a)--node[above] {$B_{k,i}$} (b);
\draw[->] (a)--node[left] {$T_{\xi'}$} (c);
\draw[->] (c)--node[below] {$B_{k,j}$} (d);
\draw[->] (b)--node[right] {$T_\xi$} (d);
\end{tikzpicture}
\]
\end{proposition}
\begin{proof}
For a rooted ratio $y$ with $[y]^p=1+d_i h$ the transformed ratio is $y^l$ and its witness is $W_i^{-1}F_p^a h$. For a mixed lower-left entry $d_i H_{ij}$ the image is $d_{\Theta_k i}W_i^{-1}F_p^a H_{ij}$, since applying $F_p^a$ to the two full marked matrices takes their product to the product of their images. In both cases the transformed divisor change is $W_i^{-1}F_p^a(v_{ij})W_j$. These are the formulas for $\xi'$, including the actual witness. Consequently
\[
 \begin{aligned}
 B_{k,j}T_{\xi'}&=G_{a,j}T_{w_j}^{-1}
                 T_{w_j}T_{\Phi\xi}T_{w_i}^{-1}
                =G_{a,j}T_{\Phi\xi}T_{w_i}^{-1},\\
 T_\xi B_{k,i}&=T_\xi G_{a,i}T_{w_i}^{-1}
                =G_{a,j}T_{\Phi\xi}T_{w_i}^{-1}.
 \end{aligned}
\]
The last equality uses naturality of the local modification, which is part of the stated extension input. We cancel only a unit reframing. The two inverse-numerator identities follow by transporting both sides of the local identities along the same isomorphisms.
\end{proof}
The cyclic proof of \eqref{w24:eq:combinedpower} is independent of this extension input. Conversely the mixed square checks how the given extension changes under the correspondence. It cannot itself supply the extension.

\subsection{A rational symbol forced by the modifications}
Let $k>1$. On weight one divide the generic coefficient of $B_k$ by its value at $q=1$. This comparison of two fibers is first a rational operation. Its result is
\begin{equation}\label{w24:eq:realforced}
               \frac{b_k(q)}{b_k(1)}
                 =\frac{S_k(q)}k=R_k(q).
\end{equation}
In fact, $b_k(1)=l$. Thus although the unnormalized factors see the chosen prime, their normalized germs agree at every prime. The rational function in \eqref{w24:eq:realforced} is uniquely determined by even one such germ, since a rational function regular at one with zero Taylor series is zero. The computation keeps the inverse numerator integral before normalization. At a prime dividing $k$ we have no integral isomorphism after normalization, as quantified by Theorem~\ref{w24:thm:powerdefect}.

\begin{theorem}[Transport from a single forward operation]\label{w24:thm:singleforward}
On the positive real locus of the unit-letter torus the single symbol $R_k$ determines a canonical continuous identification from the moving line to its identity fiber by iteration towards the identity. It has scalar $C(Q)=(Q-1)/\log Q$ with $C(1)=1$. It is the unique continuous identification equal to the identity at one and compatible with this forward operation. In particular the inverse image of the integral identity module, the primitive norm and the measured determinant are
\[
   C(Q)^{-1}\Z,\qquad |z|\,C(Q),\qquad
         \frac{d(d+1)}2\log C(Q).
\]
\end{theorem}
\begin{proof}
The positive subgroup is the identity component of the real torus. It is also its subgroup of squares. A positive element has exactly one positive $k$th root. Starting at $Q$, successively apply the comparisons from the fiber at the $k$th power to the fiber at its positive root. In the cyclic frame their product is
\[
      \prod_{j=1}^s R_k(Q^{1/k^j})
           =\frac{Q-1}{k^s(Q^{1/k^s}-1)}
                \longrightarrow C(Q).
\]
The products are one at one. The convergence is locally uniform by the exponential series in the logarithmic variable. A continuous change of frame contributes only the initial and final frame changes, the latter tending to the identity-fiber change. Thus this limit is an identification of lines. Any compatible identification must have the same value by iteration and continuity at the identity. Apply Proposition~\ref{w24:prop:primitiveanchor} to its target. Pullback of the primitive length and multiplication over the tensor powers prove the remaining formulas.
\end{proof}

Only the integral forward map and its value at confluence were used to find the symbol. This proof needs neither a chosen inverse on the marked stabilizers nor an a priori metric on the moving fibers. The use of the positive real torus and continuity is explicit. In the next sections we ask for a comparison of all entries before taking a determinant.
%
\chap{One rational comparison at the finite and real places}{orbitnormal}
We shall compare the constant modes of the actual two-state matrices of Parts~5 and~6. These modes matter beyond the word $XY$. The two entries in \eqref{w24:eq:firstband} alone cannot determine the term of weight three. Our construction uses rational finite products, with a return to the initial point at the finite place and convergence towards a fixed point at the real place.

\subsection{The two kernels}
Use $K(T)=T/(T-1)^2$, $\Delta(T)=1/K(T)$ and the polynomial $\Psi_h$ of \S\ref{w24:sec:recurrence}. Fix a prime $p$ and $p\nmid h$, $h\ge1$. Keep $z$ formal. In each of the following two rows $b$ is the translation factor and $L$ the multiplier.
\begin{equation}\label{w24:eq:orbitkernels}
\begin{array}{c|c|l}
 & b & L(Z)\\ \hline
 \text{prime} & q^p & \displaystyle\prod_{i=1}^{p-1}(1-zK(q^i Z))\\[4pt]
 \text{unit}  & q   & \displaystyle\frac{1-zK(Z)}{1-\Psi_h(z)K(Z^h)}
\end{array}
\end{equation}
The second row at $Z=1$ uses the cancelled expression of \cross{unitpowers}. Indeed writing $\Psi_h(t)=t g_h(t)$ gives
\[
     L(Z)=\frac{g_h(\Delta(Z))}
         {(\Psi_h(\Delta(Z))-\Psi_h(z))/(\Delta(Z)-z)} .
\]
The difference quotient in the denominator is polynomial, with value $h^2$ at the origin. The expression depends on $Z$ through $\Delta(Z)$, so its derivative at one is zero. Both kernels have constant coefficient one in $z$.

For a positive real $Q\ne1$ set $q=Q$. Let the endpoint be $0$ for $Q<1$ and $\infty$ for $Q>1$. We use the closed interval in the real projective line from $1$ to this endpoint on the positive side. The coefficients of $L$ are regular there, with $L=1$ at the endpoint. In the prime case $Q^i Z$ never crosses one. For the second row the cancellation applies at one and $\Psi_h(\Delta(Z))=\Delta(Z^h)$ has no other zero on the interval.

\begin{theorem}[The real primitive]\label{w24:thm:escapeprimitive}
There is a unique coefficientwise analytic solution on that interval of
\begin{equation}\label{w24:eq:primitiveorbit}
       H(bZ)=L(Z)H(Z),\qquad H(1)=1,\qquad H=1\bmod z .
\end{equation}
It is given by
\[
      H(Z)=\prod_{j\ge0}\frac{L(b^j)}{L(b^j Z)},\qquad
      H'(1)=-\sum_{j\ge0}
               \left.(T\partial_T\log L(T))\right|_{T=b^j}.
\]
Continuity at the endpoint already suffices for uniqueness among continuous solutions. In this section $H$ denotes a solution of \eqref{w24:eq:primitiveorbit}, distinct from the one-variable logarithmic quotient of \cross{primitive}.
\end{theorem}
\begin{proof}
In the local coordinate $Y=Z$ or $Z^{-1}$ at the chosen endpoint the translation is multiplication by $\gamma=\min(b,b^{-1})<1$. Each coefficient of $\log L$ vanishes at $Y=0$. On a small complex disc its value at $\gamma^jY$ is bounded by a constant times $\gamma^j|Y|$. This gives a convergent analytic sum, also after one derivative on a smaller disc, by summing the Taylor series there. For any other point of the interval, finitely many iterates enter this disc and the preceding finite factors are regular on a neighborhood. The exponential in $z$ uses only finitely many coefficients at each order. This proves the asserted regularity and permits differentiation. Cancellation verifies the equation. A quotient of two solutions is invariant under translation, hence equals its value at the endpoint by iteration. Its value at one is one.
\end{proof}

Equivalently one can solve the formal equation at the attracting fixed point with constant value one there, then divide by the value at $Z=1$. On the logarithm the coefficient of degree $s>0$ in $Y$ is determined by the nonzero factor $\gamma^s-1$. This identifies which regularity of the compactified multiplicative line selects the comparison. A solution given only near the starting point, with no condition at the other end, need not have this property.

\subsection{A single family of finite rational expressions}
For either row of \eqref{w24:eq:orbitkernels} put
\[
     U_N(Z)=\prod_{j=0}^{N-1}L(b^j Z),\qquad y=b^N,
     \qquad \omega(y)=\frac{y}{y+(y-1)^2}.
\]
Consider the rational functions of $q$, one for each $z$ coefficient, defined by
\begin{equation}\label{w24:eq:jointorbit}
 D_N=\omega(y)\,\frac{U_N(1)-1}{y-1}
       -(1-\omega(y))\,\frac{U_N'(1)}{U_N(1)} .
\end{equation}
Here the prime in the second term differentiates the initial point $Z$, leaving $b$ fixed. The two terms compare displacements of the endpoint and of the initial point.

\begin{theorem}[Two limits of the same rational functions]\label{w24:thm:jointorbit}
Take $N=p^s$. At the finite place, in the Laurent topology of \cross{puncture} at each finite $p$ precision, \eqref{w24:eq:jointorbit} tends coefficientwise in $z$ to the actual $d_F$ or $d_h$ of \cross{primepowers} or \cross{unitpowers}, respectively. At every $Q>0$ different from one its real limit is $H'(1)$ of Theorem~\ref{w24:thm:escapeprimitive}. The limits are unchanged for any rational weight regular with value one at $1$ over $\Z_p$ and regular with value zero at $0$ and $\infty$ over $\mathbb R$, with no poles on the positive real axis. At the finite place it is enough to use the weight for sufficiently large $s$.
\end{theorem}
\begin{proof}
At the finite place $y-1$ tends to zero in the stated topology. The first difference quotient is exactly the convergent quotient in the formula for $d_F$ or \eqref{w24:eq:dh}. We verify that the second quotient stays bounded from below in Laurent order, uniformly in $s$ at each fixed $z$ degree. It is a sum of logarithmic derivatives $T L'(T)/L(T)$ evaluated at $T=b^j$. For the prime row all denominators from $K$ and its derivative are powers of $q^{pj+i}-1$, equal to $u$ times a unit for $1\le i<p$. In fixed degree the pole order is bounded independently of $j$. For the unit row the cancelled expression and its derivative have integral expansions at $T=1,z=0$ since $h$ is a unit. Substituting $T=q^j$ preserves the bound. A finite sum does not worsen the minimum order. Thus the term multiplied by $1-\omega(y)$ tends to zero. The indicated weight has denominator one at $y=1$, including at two.

At the real place $y$ tends to the selected endpoint. The coefficients of $U_N(1)$ converge by the geometric bound of Theorem~\ref{w24:thm:escapeprimitive}. The denominator $y-1$ tends to $-1$ or grows without bound. Hence the first term tends to zero, and the second tends to the negative sum of logarithmic derivatives in that theorem. Only the stated limiting properties of the weight entered either argument.
\end{proof}

In the real variable $v=\log y$ the weight becomes $1/(2\cosh v-1)$. Figure~\KLink{orbit-weight} explains why the two real directions of escape give the same choice of term in \eqref{w24:eq:jointorbit}.
\KDiagram{orbit-weight}{The rational weight on the positive real locus. The point $y=1$ selects the endpoint difference. As $y$ tends to $0$ or $\infty$, the coefficient of the negative logarithmic derivative tends to one.}

The function $\omega$ is an auxiliary way of exhibiting a common rational approximation. The two limits are fixed independently by the return calculation and by regularity at the attracting point. Equality of limits in fields of different characteristics is not being asserted. In particular, the formula supplies no map from $\Q_p$ to $\mathbb R$.

\subsection{A common shear on the real torus}
Define, with $E=T\partial_T$,
\begin{equation}\label{w24:eq:realshear}
  \delta(Q,z)=-\sum_{j\ge1}
                 E\log(1-zK(T))\big|_{T=Q^j}.
\end{equation}
This series converges coefficientwise for every positive $Q\ne1$. Denote the two real limits in Theorem~\ref{w24:thm:jointorbit} by $d_{F,\infty}$ and $d_{h,\infty}$. Then
\begin{align}
 d_{F,\infty}(Q,z)&=\delta(Q,z)-\delta(Q^p,z), \label{w24:eq:realprime}\\
 d_{h,\infty}(Q,z)&=\delta(Q,z)-h\delta(Q^h,\Psi_h(z)).
                                      \label{w24:eq:realwinding}
\end{align}
Indeed the prime row sums precisely the indices not divisible by $p$. For the unit row the summand at $j=0$ vanishes by the cancelled expression. At $j>0$ take the two logarithmic derivatives separately, with the factor $h$ from $T^h$. Absolute convergence at each degree justifies the separation.

\begin{theorem}[Odd values at confluence]\label{w24:thm:oddconfluence}
For $r\ge1$ put $s=2r+1$. With $\zeta(s)=\sum_{j\ge1}j^{-s}$ we have the two-sided real limits
\begin{align*}
 \lim_{Q\to1}(Q-1)^s[z^r]\delta(Q,z)&=-2\zeta(s),\\
 \lim_{Q\to1}(Q-1)^s[z^r]d_{F,\infty}(Q,z)
                         &=-2(1-p^{-s})\zeta(s),\\
 \lim_{Q\to1}(Q-1)^s[z^r]d_{h,\infty}(Q,z)&=0 .
\end{align*}
\end{theorem}
\begin{proof}
Since $EK=-K(T)(T+1)/(T-1)$, the $r$th coefficient of \eqref{w24:eq:realshear} is
\[
       -\sum_{j\ge1} K(Q^j)^r \frac{Q^j+1}{Q^j-1}.
\]
Write $t=\log Q$. The function
\[
             v^{2r+1}K(e^v)^r\frac{e^v+1}{e^v-1}
\]
extends continuously at zero with value two and tends to zero at both infinite ends by exponential decay. It is bounded. After multiplication by $t^s$ the summands are thus bounded by a constant times $j^{-s}$. Termwise passage to the limit follows by bounding the tail of this convergent series. The factor $(Q-1)/t$ tends to one. Removing the indices divisible by $p$ proves the second formula. In \eqref{w24:eq:realwinding}, $\Psi_h(z)=h^2z+O(z^2)$, so terms of degree less than $r$ in $\delta(Q^h,\cdot)$ vanish after scaling. The top term acquires the factor $h^{1+2r-s}=1$ and cancels.
\end{proof}

\begin{example}[The first mixed shear]
For $r=1$ the coefficient is $-\sum_{j\ge1} Q^j(Q^j+1)/(Q^j-1)^3$. The $p=2$ prime limit after scaling is $-7\zeta(3)/4$. This is the coefficient in the two-state shear. The restored matrix entry has an additional diagonal factor, which we compute below. The distinction matters already in rank four.
\end{example}
%
\chap{Real transport of the filtered systems}{realflags}
We work in the original cyclic frames on the puncture, before choosing the integral gauges of \cross{lattice}. This matters since a general $p$-adic gauge has no given real evaluation. We will prove a common comparison there for every finite alternating word and show exactly what the construction gives at a second mark.

\subsection{The spatial fundamental matrix}
Let $N,M$ be the adjacent matrices of the word. Thus $N^2=M^2=0$. For $Q>0$ write $u=Q-1$ and put
\[
      A_Q(x)=(I+uN)(I+uf(x)M),\qquad J_Q=I+uN .
\]
We seek an upper unipotent matrix $S_Q(x)$, normalized to $I$ at zero, such that
\begin{equation}\label{w24:eq:realspat}
                 A_Q(x)S_Q(x)=S_Q(Qx)J_Q.
\end{equation}
Here $S_Q$ in finite rank denotes the restored spatial matrix. Geometric sums will be written $[k]_Q$ in this section.

\begin{theorem}[Convergence in the spatial variable]\label{w24:thm:spatconv}
For $Q\ne1$ the normalized formal solution is unique. Every coefficient is rational in $Q$ without poles on the positive axis, after removing the singularity at one. The series and its spatial derivatives converge locally uniformly on $Q>0$, $|x|<1$. Its limit $S_1$ at one satisfies
\[
          x S_1'=(N+fM)S_1-S_1N .
\]
For an alternating word starting in $X$ this is the finite-row realization of Lemma~\ref{w24:lem:fund} after restoring the diagonal frames. Starting in $Y$ is obtained by deleting the first grade of the longer word.
\end{theorem}
\begin{proof}
Write $S_Q=\sum S_j x^j$, with $S_0=I$. Since every positive coefficient of $f$ is $-1$, comparison of positive coefficients and cancellation of $u$ gives
\begin{equation}\label{w24:eq:realrec}
    [j]_Q S_j=N S_j-Q^j S_j N
                 -(M+u NM)\sum_{i=0}^{j-1}S_i .
\end{equation}
The terms involving $S_j$ on the right use a strictly smaller gap. The diagonal is zero for $j>0$. Thus the equation constructs the solution in increasing gaps with division only by $[j]_Q>0$, including its value $j$ at one.

On a compact positive interval, $1/[j]_Q\le1$ and $Q^j/[j]_Q\le Q$ for $j\ge1$. By induction on the gap $g$ the entries of $S_j$ are bounded by $C_g(1+j)^g$. Indeed the two terms at index $j$ use gap $g-1$, and summing the earlier terms of gap at most $g-1$ raises polynomial growth by at most one. These estimates prove the convergence assertions. Substitution of $Q=1$ in \eqref{w24:eq:realrec} proves the differential equation. In \eqref{w24:eq:realspat} as an analytic equation one initially requires both arguments in the disc. Lemma~\ref{w24:lem:fund} yields the same normalized formal solution by uniqueness, since its constant step in the stripped frames is $I+N$. Restricting or taking the indicated quotient preserves the recursion.
\end{proof}

\subsection{Restoring the constant modes}
First start in $X$. For a two by two power series matrix we use the action on rows $z^i(1,0)$ and $z^i(0,1)$ of weights $2i,2i+1$ as in \S\ref{w24:sec:recurrence}. The matrix of a row rule has as its $j$th row the output on the $j$th basis element. Products are read from left to right on rows. Use only as many rows and columns as the word needs. Define $L_Q^\flat$ by the rule
\[
             F(z)\longmapsto F(z)(I+\delta(Q,z)e_{01})
\]
and $V_m^\flat$ by $F(z)\longmapsto F(\psi_m(z))\operatorname{diag}(1,1/m)$, where $\psi_m$ is inverse to $\Psi_m$ at zero. Define
\[
 \begin{aligned}
 L_Q&=D(u)^{-1}L_Q^\flat D(u),&
 V_{m,Q}&=D(u)^{-1}V_m^\flat D(Q^m-1),\\
 U_Q(x)&=S_Q(x)L_Q,& D(v)&=\operatorname{diag}(v^i).
 \end{aligned}
\]
The only off-diagonal entries of $L_Q$ occur from an even row $i$ to $i+2r+1$ for $r\ge1$, with value $u^{2r+1}[z^r]\delta(Q,z)$. In particular $L_Q$ commutes with $N$. The matrix $V_{m,Q}$ is upper triangular with diagonal $D([m]_Q/m)$. Every entry of positive gap $g$ is a constant times $u^g [m]_Q^{i+g}$ in row $i$. Consequently it tends to the identity at $Q=1$.

\begin{theorem}[All-entry real comparison]\label{w24:thm:allrealflags}
For $l=p^a$, $p\nmid m$, $k=lm$, the real matrices defined by the prime and winding formulas of Part~5 with the real limits of Theorem~\ref{w24:thm:jointorbit} are given by
\begin{equation}\label{w24:eq:realall}
 \mathcal B_{l,m}(Q,x)
   =U_Q(x)\, D([l]_Q)\,V_{m,Q^l}\, U_{Q^k}(x^l)^{-1}.
\end{equation}
They have diagonal entries $([k]_Q/m)^i$. They obey both identities of \eqref{w24:eq:combinedpower} on their domains, with $x$ taken sufficiently near zero for the step identity. They extend continuously to $Q=1$. Put
\[
 L_* = I-2\!\!\sum_{\substack{i\ {\rm even},\ r\ge1\\ i+2r+1\le d}}
                  \zeta(2r+1)e_{i,i+2r+1}.
\]
At confluence the comparison is
\begin{equation}\label{w24:eq:realconfluence}
      S_1(x) L_*D(l)L_*^{-1} S_1(x^l)^{-1}.
\end{equation}
For words beginning in $Y$ take the tail quotient and divide the comparison by its new bottom diagonal $[k]_Q/m$. The assertions hold with this renumbering.
\end{theorem}
\begin{proof}
On stripped rows the prime comparison factors into the two spatial matrices with constant middle shear $I+d_{F,\infty} e_{01}$. Formula \eqref{w24:eq:realprime} gives precisely the intervening product $L_Q^\flat(L_{Q^p}^\flat)^{-1}$. Restoring the two frames inserts $D([p]_Q)$ between $L_Q$ and $L_{Q^p}^{-1}$. Iterating cancels the intermediate factors and multiplies the geometric sums.

For the unit comparison compute in the stripped frames. The middle rule $L_Q^\flat V_m^\flat (L_{Q^m}^\flat)^{-1}$ acts by substitution $z\mapsto\psi_m(z)$ and right multiplication by
\[
 \begin{pmatrix}
  1 & \delta(Q,\psi_m(z))/m-\delta(Q^m,z)\\
  0 & 1/m
 \end{pmatrix}.
\]
By \eqref{w24:eq:realwinding} the upper entry is $d_{m,\infty}(Q,\psi_m(z))/m$. This is exactly the ordering of the row rule in \cross{compatibility}. Inserting the spatial matrices and restoring the diagonal frames proves the unit case. Combining the two cases proves \eqref{w24:eq:realall}. In particular every occurrence of the constant shear comes from a limit of the rational products, with no choice of a single off-diagonal constant at the real place.

For composition remove the $U$ factors at the intermediate point. In stripped frames the remaining prime map is identity and the unit rules compose by $\psi_m\circ\psi_j=\psi_{mj}$. This proves composition and the mixed identity. Also $A_Q U_Q=(\sigma U_Q)J_Q$ since $L_Q$ commutes with $N$. In stripped frames the middle rule intertwines $(I+N)^m$ with $I+N$, by direct multiplication with the diagonal $(1,1/m)$ in two states. Thus
\[
       J_Q^m D([l]_Q)V_{m,Q^l}
                  =D([l]_Q)V_{m,Q^l}J_{Q^k}.
\]
Iterate \eqref{w24:eq:realspat}, noting $(Q^m x)^l=Q^k x^l$, to obtain the step square.

Theorem~\ref{w24:thm:oddconfluence} gives $L_Q\to L_*$. Now use Theorem~\ref{w24:thm:spatconv} and the limit of $V_{m,Q^l}$. All arguments respect initial segments. In the tail quotient the diagonal is divided by $[k]_Q/m$ exactly as in \cross{localapplication}. The scalar division respects composition since the geometric sums multiply under the indicated substitutions.
\end{proof}

\begin{example}[Three successive tests]
For $X$ the prime matrix is $D([p]_Q)$. For $XY$ the elementary matrix and the positive coefficients of the comparison are
\[
 A_Q=\begin{pmatrix}1&u&u^2 f\\0&1&uf\\0&0&1\end{pmatrix},\qquad
 \begin{aligned}
 {}[x^j]\mathcal B_{p,1;12}
     &=-[p]_Q\,\frac{Q^p-1}{Q^j-1}\,\mathbf1_{p\nmid j},\\
 {}[x^j]\mathcal B_{p,1;02}
     &=-(Q^p-1)^2 K(Q^j)\,\mathbf1_{p\nmid j}.
 \end{aligned}
\]
For the second formula \eqref{w24:eq:realrec} gives $[x^j]S_{02}=-u^2K(Q^j)$, and the coefficient in row $01$ vanishes. Subtract the transformed coefficient at indices divisible by $p$. The same calculation in row $12$ gives the first formula. For $XYX$ the first shear occurs in entry $03$. At $x=0,Q=1$ the restored entry of the prime comparison is
\[
                 -2(p^3-1)\zeta(3).
\]
Indeed $S_1(0)=I$ and conjugating $D(p)$ by $I-2\zeta(3)e_{03}$ supplies the factor $p^3-1$. For $p=2$ the entry is $-14\zeta(3)$.
\end{example}

\subsection{A transport independent of the shear}
On $0<x,y<1$ the step now gives transport for arbitrary endpoints. Put
\begin{equation}\label{w24:eq:pairtransport}
 T_Q(x,y)= S_Q(y)\exp\!\left(C(Q)\log(y/x)\,N\right)S_Q(x)^{-1}.
\end{equation}
The exponential terminates after degree one. Equivalently use $U_Q$ in both places because $L_Q$ commutes with $N$.

\begin{theorem}[Endpoint comparison]\label{w24:thm:pairtransport}
The transport \eqref{w24:eq:pairtransport} composes, equals $A_Q(x)$ when $y=Qx$ is in the interval, and satisfies
\[
 T_Q(x,y)\mathcal B_{l,m}(Q,x)
       =\mathcal B_{l,m}(Q,y) T_{Q^k}(x^l,y^l).
\]
At $Q=1$ it is ordinary parallel transport for $N\,dx/x+M\,dx/(x-1)$. The logarithmic residue at zero of the connection obtained by differentiating in $y$ is $C(Q)N$. Thus for a word containing $X$ its adjacent residue recovers the length of the weight-one chart generator.
\end{theorem}
\begin{proof}
The middle exponentials add and $C(Q)\log Q=u$. This gives composition and the single step. In the previous proof the middle matrix $V=D([l]_Q)V_{m,Q^l}$ satisfies $m u N V=(Q^k-1) V N$. Hence
\[
               C(Q)NV=l\, C(Q^k) V N
\]
by $\log(Q^k)=lm\log Q$, with the identity at one following by continuity. This proves the comparison after cancelling the spatial matrices. Differentiating at $y=x$ gives the connection matrix
\[
      S_Q'(x) S_Q(x)^{-1}
       +\frac{C(Q)}x S_Q(x)N S_Q(x)^{-1}.
\]
At zero the first term is regular and $S_Q(0)=I$. At one in the parameter $Q$ apply Theorem~\ref{w24:thm:spatconv} and $f(x)/x=1/(x-1)$.
\end{proof}

\subsection{An obstruction on the other side of the mark}
The common real matrices have been obtained on a based spatial chart. We show why global regularity in this frame cannot be inferred from the agreement at confluence.

\begin{proposition}[Propagated poles]\label{w24:prop:propagated}
For $Q>1$ the $Y$ band of $S_Q$ extends meromorphically in the spatial variable and has a simple pole at every $Q^j$, $j\ge1$. The first $Y$ band of the prime comparison in the rank-two word $Y$ has poles there as well. In particular there is no continuation of these germs regular on the entire complex three-pointed line in the same frames.
\end{proposition}
\begin{proof}
The entry of $S_Q$ is
\[
        -u\sum_{n\ge1}\frac{x^n}{Q^n-1}
          =-u\sum_{j\ge1}\frac{x}{Q^j-x}.
\]
The sums can be interchanged in the unit disc by absolute convergence. The right side converges locally uniformly away from its indicated poles by geometric decay, and each pole occurs in a single term. For the prime matrix of $Y$ replace $u$ by $Q^p-1$ and omit the indices $p\mid n$. The resulting inner sum for $z=x/Q^j$ is
\[
                \frac{z}{1-z}-\frac{z^p}{1-z^p}.
\]
The coefficient of $(1-z)^{-1}$ at one is $1-1/p$, which is nonzero. The other summands are regular there. Uniqueness of analytic continuation proves the claim.
\end{proof}

A pole of a matrix in this frame does not preclude gluing by another lattice. It does rule out one direct coefficientwise continuation. We next examine which lattice changes can actually remove the poles of the forward maps.
%
\chap{The second frame and the real comparison}{twosectors}
The pole calculation prevents using the first spatial solution everywhere in its original basis. On the real complement of the three marks there is a second construction. We normalize at infinity using the first row of the cyclic presentation. We will show that once the two local normalizations are fixed, the transition on the negative interval is forced by the correspondences.

\subsection{Removing the unit winding in a common frame}
Put $t=\log Q$ in this section only. Use the even series
\[
      h_t(z)=2\sum_{j\ge1}\frac{t^{2j}z^j}{(2j)!}.
\]
It is $\Delta(\exp(t\sqrt z))$ in formal notation. Hence $\Psi_m(h_t)=h_{mt}$ and $\psi_m(h_{mt})=h_t$. On the two-state row module let $R_t$ denote the rule
\[
             F(z)\longmapsto F(h_t(z))\operatorname{diag}(1,t).
\]
In this section $R_t$ is a matrix, and we write geometric sums explicitly. Set $P_Q=D(u)^{-1}R_t$. It extends to $P_1=I$ since its $(i,j)$ entry for $j\ge i$ is a constant times $t^j/u^i$, with diagonal constants one. Its diagonal is $D(C(Q)^{-1})$. For a word starting at $Y$ use the tail quotient, dividing the quotient of $P_Q$ by its initial diagonal $1/C(Q)$.

\begin{lemma}\label{w24:lem:linearize}
In these conventions
\begin{align*}
   V_{m,Q}P_{Q^m}&=P_Q,&
   D([l]_Q)P_{Q^l}&=P_Q D(l),&
   J_QP_Q&=P_Q\exp(tN).
\end{align*}
\end{lemma}
\begin{proof}
In stripped rows the first identity is $V_m^\flat R_{mt}=R_t$. Apply the two substitutions in order and use $\psi_m(h_{mt})=h_t$, with the factor $1/m$ on the odd row. The second identity follows from $R_{lt}=R_tD(l)$, since output weight $j$ has factor $t^j$. For the third, on stripped rows $(I+N)R_t=R_t(I+tN)$ by the two diagonal factors of the rule. Restore the frames. Passing to the tail divides both sides by the same bottom scalars.
\end{proof}

Use $U_Q$ of \cross{realflags}. On $0<|x|<1$ define
\begin{equation}\label{w24:eq:framezero}
          F_0(Q,x)=U_Q(x) P_Q \exp(\log|x|\,N).
\end{equation}
It satisfies $F_0(Q,Qx)=A_Q(x) F_0(Q,x)$ on the common domain. By Lemma~\ref{w24:lem:linearize}, Theorem~\ref{w24:thm:allrealflags} takes the particularly simple form
\begin{equation}\label{w24:eq:flatB}
   \mathcal B_{l,m}(Q,x)
       =F_0(Q,x)D(l)F_0(Q^k,x^l)^{-1}.
\end{equation}
Indeed $N D(l)=l D(l) N$ and $\log|x^l|=l\log|x|$. This proves the formula from the calculated real comparisons. We did not assume diagonality of a comparison in an unknown flat basis.

\subsection{The regular frame at infinity}
Write $J=N+M$, the single Jordan shift for a nonempty alternating word, and
\[
 A_\infty=(I+uN)(I+uM),\qquad
 K_\infty=\frac{\log A_\infty}{\log Q}.
\]
The logarithm is the finite nilpotent polynomial. It extends after division to $K_\infty(1)=J$. Define $H_\infty$ to have row $i$ equal to $e_0^{\mathsf t}K_\infty^i$, with $e_0$ the first coordinate column. The matrix is upper triangular with diagonal $C(Q)^i$, because the first upper band of $K_\infty$ is $C(Q)$. In particular it is invertible, $H_\infty K_\infty=JH_\infty$, and $H_\infty(1)=I$. Requiring the first row $e_0^{\mathsf t}$ and this intertwining identity determines every subsequent row. This is where the chosen cyclic row enters the normalization.

\begin{lemma}\label{w24:lem:inftyframe}
There is a unique normalized upper unipotent series $S^\infty_Q(y)$ at $y=1/x=0$ for $Q\ne1$ such that
\[
       A_Q(1/y) S^\infty_Q(y)=S^\infty_Q(y/Q) A_\infty,
                 \qquad S^\infty_Q(0)=I .
\]
It converges for $|y|<1$, locally uniformly with its derivatives for $Q$ in compact positive intervals, and extends continuously to $Q=1$. The matrix
\begin{equation}\label{w24:eq:frameinfty}
         F_\infty(Q,x)= S^\infty_Q(1/x)H_\infty^{-1}
                                      \exp(\log|x|\,J)
\end{equation}
satisfies the same step equation as $F_0$. At $Q=1$ both frames solve the ordinary connection of Theorem~\ref{w24:thm:pairtransport}.
\end{lemma}
\begin{proof}
Use $f(1/y)=1/(1-y)$. Put $B=N+M+uNM$, $D_0=M+uNM$ and write the coefficient of $y^j$ as $T_j$. The recurrence for $j>0$ is
\[
    -Q^{-1}[j]_{1/Q} T_j
          = B T_j-Q^{-j}T_j B+D_0\sum_{i<j}T_i .
\]
Division involves only smaller gaps on the right. The factors $Q/[j]_{1/Q}$ and $Q^{1-j}/[j]_{1/Q}$ are bounded on compact positive intervals uniformly in $j$. The polynomial growth argument of Theorem~\ref{w24:thm:spatconv} applies. The intertwining identity for $H_\infty$ proves the step equation. At $Q=1$ the recurrence gives $-y\,dS^\infty_1/dy=(N+M/(1-y))S^\infty_1-S^\infty_1J$. This proves the last assertion at infinity. At zero use \eqref{w24:eq:framezero} and commutation of $L_*$ with $N$.
\end{proof}

We take two opens of the real marked complement,
\[
       U_0=(-\infty,0)\cup(0,1),\qquad
       U_\infty=(-\infty,0)\cup(1,\infty).
\]
Here $U_0,U_\infty$ denote intervals and are unrelated to the spatial matrix $U_Q$. Both frames extend along the negative axis. For fixed $Q\ne1$ iterate the step or its inverse towards the original series domain. All matrices are invertible there, since the step is unipotent and its only finite pole is at one. The original equation ensures that different choices of the number of steps give the same continuation. In particular the propagated positive poles of Proposition~\ref{w24:prop:propagated} are outside the first open.

\begin{lemma}\label{w24:lem:negativecontinuity}
The continued frames are continuous in $Q$ at one, uniformly on compact subintervals of the negative axis.
\end{lemma}
\begin{proof}
Use $v=\log(-x)$. On any bounded interval containing the desired compact set and a fixed starting interval inside the appropriate series domain, the step with $t=\log Q$ has expansion
\[
       A_Q(-e^v)=I+t(N+f(-e^v)M)+O(t^2)
\]
uniformly. The exact transport of the limiting differential equation from $v$ to $v+t$ has the same expansion, by integrating once and using bounded first derivatives. The inverse steps have the corresponding bounds. The number of steps needed from a point in the fixed starting interval can be taken at most $c/|t|+1$ by stopping at the first entrance. On that interval the initial discrepancies tend uniformly to zero by the two convergent series and Theorem~\ref{w24:thm:oddconfluence}. Each factor has norm at most $1+C|t|$ in a fixed submultiplicative matrix norm with $\|I\|=1$. Telescoping bounds the error by a fixed constant times the initial error plus $O(|t|)$. This proves the assertion in both directions.
\end{proof}

\subsection{A real bundle and a uniqueness statement}
Use the ordinary topology on the positive parameter and the stated real intervals. On a chart $i$ take the transport $F_i(Q,y)F_i(Q,x)^{-1}$ on each component. On a power correspondence with source in chart $i$ and transformed point in chart $j$ take
\begin{equation}\label{w24:eq:generalreal}
    B^{ij}_{l,m}(Q,x)=F_i(Q,x)D(l)F_j(Q^{lm},x^l)^{-1}.
\end{equation}
The endpoints must belong to the open marked complement. In particular $x=-1$ is excluded for even $l$. Between distinct charts we use this formula to define the indicated realization. On the first chart it agrees with \eqref{w24:eq:realall} wherever the latter was constructed, by \eqref{w24:eq:flatB}. At infinity on the same chart the two logarithmic exponentials cancel, and the result is regular at $1/x=0$. For the prime case its middle factor $H_\infty(Q)^{-1}D(l)H_\infty(Q^l)$ is $D([l]_Q)$. Indeed
\[
   K_\infty(Q^l)=l^{-1}D([l]_Q)^{-1} K_\infty(Q)D([l]_Q)
\]
by conjugating the elementary factors of $A_\infty$. Take successive first rows to obtain the assertion.

\begin{theorem}[Gluing on the real complement]\label{w24:thm:realglue}
The transition
\[
                   Z_Q(x)=F_\infty(Q,x)F_0(Q,x)^{-1},
                         \qquad x<0 ,
\]
defines a filtered real bundle with the indicated transports and forward comparisons. They compose, satisfy the step squares wherever the indicated steps are defined, and are continuous in $Q$ through one. The graded transition is identity. On each fiber in the parameter, the determinant measurement is that of Theorem~\ref{w24:thm:singleforward}.

Among transitions with that graded identification which intertwine both local transports and the same-chart comparisons for one unit winding $m>1$ and one odd prime return, this transition is unique if it is continuous at $Q=1$. For this assertion take the winding prime to the selected odd prime.
\end{theorem}
\begin{proof}
The diagonal of either frame is $D(C(Q)^{-1})$. Transition by the indicated quotient therefore preserves the graded coordinates. It carries the first transport to the second by cancellation. Formula \eqref{w24:eq:generalreal} respects changes of either frame, and successive maps cancel the intermediate frame and multiply $D(l)D(l')=D(ll')$. The equality $(Q^m x)^l=Q^{lm}x^l$ and iteration of the step equation give the step squares. For $l=m=1$ the formula expresses an ordinary change of presentation. Lemma~\ref{w24:lem:negativecontinuity} gives the asserted continuity. Taking the integer lattice on each graded line in the common flat coordinates gives precisely $C(Q)^{-i}\Z$ in grade $i$ in the chart. Thus the primitive lengths and determinant are as claimed.

For uniqueness write any proposed transition on the negative axis as $F_\infty K_Q F_0^{-1}$. Intertwining transports makes $K_Q$ constant in $x$, and it is upper unipotent by the graded requirement. The unit winding gives $K_Q=K_{Q^m}$. Iterating positive roots and using continuity at one forces $K_Q=K_1$. For an odd prime $p$ the image of the negative axis remains negative. Compatibility with its comparison gives $K_1D(p)=D(p)K_1$. The distinct diagonal entries force $K_1=I$.
\end{proof}

Figure~\KLink{two-frames} separates the domains of the two power series from the negative interval on which we compare their continuations. The missing endpoint for an even power is now visible.
\KDiagram{two-frames}{The real line with the three marked points removed, drawn with a compressed horizontal scale. The frames continue along the negative interval. An even power sends $-1$ to the excluded mark $1$.}

The uniqueness is for the local comparisons just constructed. In particular the normalization by the first cyclic row at infinity is an input to that statement. We have not derived that normalization from an arbitrary change of arithmetic splitting.

\subsection{A boundary test for stronger comparisons}
There is a further limitation even if meromorphic changes of frame are permitted. On the first chart, for fixed $Q>1$, the regularizing fundamental matrix $S_Q$ continues meromorphically to every finite $x$ by the recurrence at $x/Q$. The only possible nonzero finite poles are $Q^j$, $j\ge1$. On compact sets only finitely many iterations from the original disc are needed. Its inverse is meromorphic by unipotence. The lattice $S_Q\mathcal O^{d+1}$ in the meromorphic module absorbs these poles. In that frame the step is $J_Q$, and the same-chart comparison has constant middle matrix by \eqref{w24:eq:realall}. Thus pole removal as a question about lattices at finite points has a direct answer.

\begin{proposition}[A monodromy obstruction]\label{w24:prop:monodromyob}
If the word contains $Y$, no family of single-valued changes of frame on a fixed small complex circle about $1$ can make the connections of Theorem~\ref{w24:thm:pairtransport} converge uniformly there to the ordinary three-point connection as $Q\downarrow1$. It suffices to take a sequence of parameters whose circles avoid the propagated poles.
\end{proposition}
\begin{proof}
Take radius $0<\rho<1$ and avoid $Q^j=1+\rho$, a countable set of parameters. On the circle the fundamental matrix is $S_Q(x)\exp(C(Q)\log x\,N)$ with a single-valued branch of $\log x$ on the enclosed disc. Its monodromy is identity. A single-valued change of basis preserves this property. In contrast, for the limiting ordinary connection the adjacent entry at any $Y$ is the integral of $dx/(x-1)$, hence $2\pi\mathrm i$ around the circle. All entries of the transport depend continuously on the connection matrix in uniform norm along a fixed compact path. Indeed expansion of the integral equation gives terms bounded by $(ML)^j/j!$ for a common coefficient bound $M$ and length $L$, and each fixed term converges. This contradicts identity monodromy.
\end{proof}

This obstruction concerns a stronger complex comparison. The real intervals contain no such circle. It explains why a global complex conclusion does not follow merely by allowing the moving poles or changing a single-valued basis.
%
\chap{Two comparisons with the same target}{splitloop}
The prime return of index $p$ and the unit winding of index $p$ come from different finite places. At the real place they have the same target parameter. We use their ratio to recover the filtered splitting and to remove the dependence on the chosen cyclic row up to a unique isomorphism.

\subsection{An endomorphism at the fixed endpoint}
Work at either zero or infinity in the spatial variable. Fix an odd prime $p$. Use the prime operation at $p$ and the unit winding of index $p$ at a second prime. The real winding formula of Theorem~\ref{w24:thm:jointorbit} is independent of the second prime. Write $C_Q,W_Q$ for the two real comparisons at the fixed endpoint, both from $Q^p$ to $Q$. We continue to write $C(Q)$ for the length function. The two diagonals are $D([p]_Q)$ and $D([p]_Q/p)$. Thus
\[
                       E_Q=C_Q W_Q^{-1}
\]
has diagonal $1,p,\ldots,p^d$. Inverting the real winding here requires no inverse to an integral modification at a bad prime.

Consider a system of filtered comparisons indexed by $(l,m)$, with $k=lm$ and graded coefficients $([k]_Q/m)^i$ from $Q^k$ to $Q$. For every such matrix $B_Q$ require the two interchange identities
\begin{equation}\label{w24:eq:interchanges}
      C_Q B_{Q^p}=B_Q C_{Q^k},\qquad
      W_Q B_{Q^p}=B_Q W_{Q^k}.
\end{equation}
In particular, this includes the interchange of the prime and winding operations with one another. The two equations concern real fibers throughout.

\begin{theorem}[Spectral reconstruction]\label{w24:thm:spectral}
For one-dimensional identified graded lines, \eqref{w24:eq:interchanges} forces a unique simultaneous splitting. Write $P(Q)$ for the frame of that splitting whose column of weight $i$ has graded coordinate $C(Q)^{-i}$. Then
\begin{equation}\label{w24:eq:spectralnormal}
                     B_Q=P(Q)D(l)P(Q^k)^{-1}.
\end{equation}
Any two such systems with the same graded coordinates have a unique filtered isomorphism inducing the identity on the gradeds and respecting all the comparisons. The splitting varies continuously for continuous data.
\end{theorem}
\begin{proof}
Eliminating $B_{Q^p}$ gives $E_Q B_Q=B_Q E_{Q^k}$. The eigenprojectors of $E_Q$ are
\[
                  \Pi_i(Q)=\prod_{j\ne i}
                       \frac{E_Q-p^j I}{p^i-p^j}.
\]
Indeed a triangular matrix with distinct diagonal entries has one eigenvector with any prescribed nonzero leading coordinate in the corresponding grade, by solving backwards in the earlier rows. These vectors give a triangular basis on which the indicated polynomials act as coordinate projections. The projectors are continuous and their lines are carried to one another. Any splitting respected by both operations is respected by their ratio, so must give these lines.

By $C(Q^k)/C(Q)=[k]_Q/k$, the scalar in the normalized columns of grade $i$ is
\[
              \left(\frac{[k]_Q}{m}
                         \frac{C(Q)}{C(Q^k)}\right)^i=l^i .
\]
This proves \eqref{w24:eq:spectralnormal}. An isomorphism must carry the normalized columns to one another, which determines it and proves existence by the same formula.
\end{proof}

For three positive weights Figure~\KLink{spectral-loop} shows how to read the eigenvalues before computing the off-diagonal entries. They do not depend on the value of $Q$.
\KDiagram{spectral-loop}{Two arrows with the same endpoints. Traversing the winding in reverse and then taking the prime comparison gives $E_Q=C_QW_Q^{-1}$. On grade $i$ the quotient of the two multipliers is $p^i$.}

\subsection{Verification of the interchange}
In the model of \cross{twosectors} the endpoint frames are $P_0(Q)=L_QP_Q$ at zero and $P_\infty(Q)=H_\infty(Q)^{-1}$ at infinity. In \eqref{w24:eq:generalreal} on a common chart the two logarithmic exponentials cancel. Taking the endpoint value gives \eqref{w24:eq:spectralnormal} with these respective frames. Thus \eqref{w24:eq:interchanges} follows by matrix multiplication for the constructed real comparisons. In fact the real operations extend to all positive pairs with product $(l,m)(l',m')=(ll',mm')$. We have verified the interchange for the real limits without identifying any two different finite fields.

\begin{example}[Reading the shear from a loop]
For $XYX$ we have $P_0(1)=I-2\zeta(3)e_{03}$. Hence
\[
           (E_1)_{03}=-2(p^3-1)\zeta(3),\qquad
           (\Pi_3(1))_{03}=\frac{(E_1)_{03}}{p^3-1}.
\]
Every odd prime recovers the same coordinate. It is the normalized eigenvector that is intrinsic under change of basis. Its numerical upper entry refers to the cyclic frame.
\end{example}

\begin{corollary}[Uniqueness of the local real comparisons]\label{w24:cor:realunique}
Keep the step equations of \cross{twosectors}. At each endpoint allow any analytic spatial comparison germs satisfying the step squares with the indicated graded maps and satisfying \eqref{w24:eq:interchanges} at the endpoint. Assume continuous dependence through $Q=1$. For the logarithmic interpolation of the constant steps, the resulting systems are uniquely isomorphic through a graded-identity isomorphism respecting the endpoints, the steps and the comparisons. This isomorphism extends over the real intervals with the gluing of Theorem~\ref{w24:thm:realglue}.
\end{corollary}
\begin{proof}
For either endpoint write $A_*$ for the constant step and $K_*=\log(A_*)/\log Q$, extended by continuity. The step square gives $A_*^m B_Q=B_Q A_*(Q^k)$. Taking the finite unipotent logarithm gives
\[
         K_*(Q) B_Q=l B_Q K_*(Q^k),\qquad
         K_*(Q) E_Q=p E_Q K_*(Q).
\]
The second equation uses the first with $C$ and $W$. Hence $K_*$ takes the eigenspace of weight $i$ into that of weight $i-1$, killing the bottom. In the original coordinates its first band is $C(Q)N$ at zero and $C(Q)J$ at infinity. In the normalized columns this becomes $N$ or $J$, respectively, with no higher entries possible. Thus the isomorphism of Theorem~\ref{w24:thm:spectral} intertwines the two constant steps and their logarithmic interpolations.

Remove the normalized spatial matrices $S_Q$ or $S^\infty_Q$ at both ends of a comparison. The step becomes constant. On a spatial mode of degree $j>0$ the new coefficient would have to be an eigenvector of left and right multiplication by unipotent matrices, one inverted, with eigenvalue $Q^{mj}$ or $Q^{-mj}$. The two multiplications commute and their product is unipotent by the binomial theorem. For $Q\ne1$ the coefficient must vanish. This argument also applies to a change of frame using $m=1$. Therefore the endpoint matrices determine the germs completely. Restore the spatial solutions, continue by the step equation, and use continuity at one. On the overlap the isomorphisms respect the transitions by cancellation in the normalized frames.
\end{proof}

\subsection{Extent of recognition}
The two universal problems of \cross{freecomparison} give an arithmetic source. With the marked extension input of Corollary~\ref{w24:cor:local} we have the filtered bundle with effective modifications there. The common rational products give the arithmetic comparisons and a real solution regular at the attracting endpoint. The spectral calculation removes the freedom of the first cyclic row up to the stated isomorphism of compatible real systems.

These results are a characterization under explicit hypotheses. They do not establish that an arbitrary independent absolute geometry has these properties. In particular one must justify its residue and nullhomotopy laws and its real comparison of the different prime operations. The next section compares the arithmetic germs at the second spatial endpoint with the normalized real model. Matching the integral changes of marked chart remains a separate problem. A change defined only in a $p$-adic completion has no automatic evaluation on a real interval. The obstructions of Theorem~\ref{w24:thm:threescales} and Proposition~\ref{w24:prop:monodromyob} prohibit two stronger formulations of the comparison problem.
%
\chap{The formal comparison on the arithmetic chart}{formalforward}
We now compare the actual arithmetic chart at infinity with the real normalization. The comparison can be made through every formal order in characteristic zero. Keeping track of the ring in this assertion exposes an integral obstruction even for $XY$.

\subsection{Removing all unit windings at once}
Work with a regular system $A,G,W_h$ of Theorem~\ref{w24:thm:cyclic} with its stated row factors. Put
\[
          R=\Q_p\langle w\rangle,\quad t=\log q,\quad
              U\longrightarrow R[[t]],\qquad q\longmapsto e^t.
\]
In this section $t$ is the logarithmic letter parameter, not the trace of the Witt divisor. The homomorphism is injective by the coefficient description of \cross{puncture} and the formal inverse substitution. We allow a different bound on $p$ denominators at each degree of $t$. Write $\sigma_t$ for $x\mapsto e^t x$, and $\phi_0$ for $x\mapsto x^p$ on spatial coefficients. Thus $\varphi$ also sends $t$ to $pt$. The symbols $A_0,G_0,W_{h,0}$ denote specialization at $t=0$.

\begin{theorem}[Simultaneous formal normalization]\label{w24:thm:formalforward}
There is a unique upper triangular invertible matrix $B(t,w)$ over $R[[t]]$ with $B(0,w)=I$ such that
\[
                 W_h\,\gamma_h B=B\qquad (p\nmid h).
\]
Its diagonal is $D(H(q))$ with $H(q)=t/(e^t-1)$. In the frames given by the columns of $B$ put
\[
       \widehat G=B^{-1}G\varphi B,\qquad
       \widehat A=(\sigma_t B)^{-1}A B,\qquad
       \mathsf T_t b=(\sigma_t b)\widehat A
\]
for spatial rows $b$. Then
\begin{equation}\label{w24:eq:formalcollapse}
       \widehat G=G_0(w),\qquad
       \mathsf T_t=\exp(t\nabla),\qquad
       \nabla b=x\,\partial_x b+b\, [t]A .
\end{equation}
In particular no positive power of $t$ remains in the normalized Frobenius. Its compatibility equation is
\[
   ([t]A) G_0=x\partial_x G_0+pG_0\phi_0([t]A).
\]
\end{theorem}
\begin{proof}
At $t=0$ the mixed square gives $G_0\phi_0 W_{h,0}=W_{h,0}G_0$. The diagonal of the winding is one there. Induct on the first remaining upper gap $j>0$. Since the diagonal of $G_0$ is $D(p)$, each entry $b$ of that gap satisfies $\phi_0 b=p^j b$. In its formal spatial expansion at zero the constant vanishes, and the positive coefficients vanish first at indices prime to $p$ and then by induction on the valuation. The expansion is injective on $R$: clear a common denominator and use Lemma~\ref{w24:lem:continuity} or reduce restricted series successively modulo $p^n$. Thus $W_{h,0}=I$. For any $h>1$ prime to $p$ the other square now gives $A_0^h=A_0$. A unipotent matrix of finite order in characteristic zero is identity by the finite logarithm. Hence $A_0=I$.

Fix one such $h$. In degree $n>0$ the equation for $B_n=[t^n]B$ reads
\[
           (1-h^n)B_n=\sum_{i=1}^n [t^i]W_h\,h^{n-i}B_{n-i}.
\]
It has a unique solution. By commutation of winding squares $W_j\gamma_j B$ solves the same equation with the same initial matrix for every unit index $j$. Uniqueness gives all windings. The stated diagonal has this initial value and satisfies $([h]_q/h)H(q^h)=H(q)$.

In the new frames every winding is identity. The mixed square becomes $\widehat G(t,w)=\widehat G(ht,w)$ and the step square becomes $\mathsf T_{ht}=\mathsf T_t^h$. The first forces a constant series. For the second use the ring of $\Q_p$-linear operators on spatial rows with formal series coefficients, extending the operators coefficientwise. The substitution in $w$ has an expansion of this kind, since $w/(e^t+(1-e^t)w)$ has constant $w$ and the Taylor substitutions of each restricted series converge coefficientwise. For a fixed derivative order the binomial coefficients of the monomials are integral and the restricted coefficients tend to zero. Now $\mathsf T_0=1$, so its formal logarithm exists. Comparing the two logarithms forces all coefficients except degree one to vanish since $h^n\ne h$ for $n\ne1$. The degree-one terms of $B$ and $(\sigma_t B)^{-1}$ cancel since $B_0=I$, giving the displayed generator. Finally the prime square reads $\widehat A G_0=(\sigma_t G_0)\varphi\widehat A$. Comparing first coefficients proves the last formula, including the derivative of the spatial matrix on the right.
\end{proof}

The normalization has no dependence on the auxiliary integer $h$. It does depend on a frame at confluence. The theorem also explains why simply substituting an arbitrary positive real character into an integral power series would have been unjustified. Even the coefficients after the reduction belong in general to a $p$-adic spatial ring.

\subsection{Both fixed spatial endpoints}
At $x=0$ and $x=\infty$ the coordinate $w$ is respectively one and zero. Both substitutions fix both values. At either endpoint choose the upper unipotent matrix $K$ satisfying $G_0 K=K D(p)$. It exists uniquely by distinct diagonal entries. It is integral over $\Z_p$. Indeed solve the column of index $j$ in reverse order. In row $i<j$ all terms of the right hand sum involve entries divisible by $p^i$ by the row factors, while the denominator is $p^j-p^i=p^i(p^{j-i}-1)$. Only a unit remains after division.

\begin{corollary}[The two formal endpoint systems]\label{w24:cor:formalend}
At either endpoint, in the columns of $B K$, the unit windings are identity, the prime modification is $D(p)$ and the step is $\exp(tN)$ at zero or $\exp(tJ)$ at infinity, $J=N+M$. These are the same constant generators and comparisons as those in the normalized real endpoint frames of \cross{twosectors}.
\end{corollary}
\begin{proof}
Theorem~\ref{w24:thm:formalforward} gives the first two assertions after the constant conjugation. At the endpoint the spatial derivation vanishes. Write $L=K^{-1}([t]A)K$. The generator equation gives $L D(p)=pD(p)L$, so only the first upper band survives. Conjugation by an upper unipotent matrix preserves that band for a strictly upper triangular input. Since $f$ takes the values zero and one at the respective endpoints, the band is $N$ or $J$. Exponentiate. The endpoint calculation of \cross{splitloop} proves the real assertion. This compares the normalized systems without applying any map of $p$-adic scalars to real scalars.
\end{proof}

\begin{corollary}[Formal spatial neighborhoods]\label{w24:cor:formalspatial}
The identification with the constant endpoint system extends uniquely with the prescribed endpoint value to the formal spatial disc among comparisons preserving the normalized unit windings over $\Q_p[[t]]$. It respects the normalized modifications and windings there.
\end{corollary}
\begin{proof}
Use $x$ or $1/x$ as variable. After the constant gauge at the endpoint, the connection matrix of \eqref{w24:eq:formalcollapse} has constant $L=N$ or $J$. Solve for the spatial gauge with value identity reducing this connection to its constant part. In degree $j>0$ the operator to invert is $\pm j$ times identity minus the commutator with $L$. The commutator is nilpotent since left and right multiplication by $L$ commute and are nilpotent. Hence there is a unique solution by finite geometric inversion. This gauge is independent of $t$, so preserves the normalized windings. Exponentiation gives the step equation. Conversely the step determines the connection by its linear term. A gauge preserving the normalized windings is independent of $t$ by invariance under $t\mapsto ht$. After applying this gauge the modification satisfies the constant generator equation. In spatial degree $j>0$ the operator is $\pm j$ times identity plus a signed combination of left multiplication by $L$ and right multiplication by $pL$. It is invertible for the same reason, so every positive coefficient is zero. Its constant is $D(p)$.
\end{proof}

\subsection{The cost of comparing the actual chart at infinity}
We compute the gauge of Corollary~\ref{w24:cor:formalend} in the regular three-grade $XY$ model of \S\ref{w24:sec:secondband}. In that model $K=I$. Let $u=q-1$, $R_h=[h]_q/h$. At $w=0$ one obtains
\begin{equation}\label{w24:eq:actualinfty}
  G=D([p]_q),\qquad W_h=
   \begin{pmatrix}
     1&0&(uR_h)^2(h^2-1)/12\\
     0&R_h&uR_h^2(h-1)/2\\
     0&0&R_h^2
   \end{pmatrix}.
\end{equation}
Indeed for an expansion in $x$ of a restricted series the value at $w=0$ is the actual constant coefficient minus the continuous extension of the positive coefficients at index zero. To see this on $w^b$ for $b>0$, its positive coefficients extend to $\binom{b-1}{b-1}=1$ at zero. Constants give zero positive coefficients. Pass to restricted sums at each precision. The prime coefficients of \eqref{w24:eq:fourfunctions} vanish on multiples of $p$. For the winding put $Z=e^v$ and use the constant terms of the cancelled differences
\[
   \frac1{e^v-1}-\frac h{e^{hv}-1}\ \longrightarrow\ \frac{h-1}2,
 \qquad
   K(e^v)-h^2 K(e^{hv})\ \longrightarrow\ \frac{h^2-1}{12}.
\]
Here $K(Z)=Z/(Z-1)^2$ is the function of \cross{puncture}. Both substitutions compute the removable values of rational functions at $Z=1$. This proves \eqref{w24:eq:actualinfty} including the signs.

\begin{proposition}[An integral obstruction in the first mixed word]\label{w24:prop:costinfty}
For this frame the unique upper unipotent gauge normalizing the endpoint comparisons to $D([p]_q),D(R_h)$ with initial value $I$ is
\[
             Z(u)=\begin{pmatrix}
                 1&0&-u^2/12\\
                 0&1&-u/2\\
                 0&0&1
                 \end{pmatrix}.
\]
It also takes the step to $\exp(uJ)$. The least positive integer clearing both $Z$ and its inverse in all integral power series rings is $12$. At $p=2$ even the adjacent correction fails integrality.
\end{proposition}
\begin{proof}
Multiply out $Z(u)D(R_h)Z(q^h-1)^{-1}$ using $q^h-1=hR_hu$. This is exactly \eqref{w24:eq:actualinfty}. Similarly $Z(u)D([p]_q)=D([p]_q)Z(q^p-1)$. With $A_\infty=(I+uN)(I+uM)$ one checks $A_\infty Z(u)=Z(u)\exp(uJ)$, the upper right coefficient being $u^2/2$ on each side. Consequently $Z(u)D(H(q))$ is $B$ of Theorem~\ref{w24:thm:formalforward} by uniqueness. This proves uniqueness with the specified diagonal. The strictly upper part squares to zero. The coefficient of $u^2$ in the top right entry has denominator twelve in lowest terms, giving necessity and sufficiency.
\end{proof}

\subsection{The outstanding integral comparison}
Thus the actual arithmetic system on the second chart, including its germs of all spatial orders, has the same normalized endpoint model as the real system in characteristic zero. This calculation sharpens the last qualification in \cross{splitloop}. A proof of independent integral recognition still needs compatible changes on the overlaps of the two arithmetic charts, with the given lattices and all witnesses on torsion tests, and a justification of the real comparison from that source. The unique formal normalization here is not integral in general. Even replacing the lattice by one with denominator twelve in the example would require a descent argument for that change. The original effective integral modifications remain intact. The obstruction concerns a proposed identification of frames.
%
\chap{An integral correspondence for the first mixed word}{intersection}
We can carry the comparison of Proposition~\ref{w24:prop:costinfty} over the entire cyclic chart for $XY$, and then through the marked extension of \cross{localapplication}. There is a second denominator, from the step itself. We account for it before taking an intersection.

\subsection{The smallest correction on the top grade}
Use the actual three matrices of \eqref{w24:eq:threematrices}. Put $T_c=\operatorname{diag}(1,1,c)$ and $Z=Z(u)$ from Proposition~\ref{w24:prop:costinfty}. Regard $L=U^3$ as the original column lattice and $Z T_c L$ as a second lattice in the rationalized module, for a positive integer $c$. Transform $A$ by ordinary conjugation and $G,W_h$ by the respective semilinear changes, since $\sigma Z=Z$. For a coefficient $b$ write $b_\infty$ for evaluation at $w=0$. In the formulas below $w_h$ denotes the upper-band function denoted by $w$ in \eqref{w24:eq:fourfunctions}, to distinguish it from the spatial parameter.

\begin{proposition}\label{w24:prop:twocorrection}
The transformed system is integral at every prime exactly when $2\mid c$. Its matrices are
\begin{align*}
 A'&=\begin{pmatrix}
 1&u&c u^2(f-1/2)\\0&1&cuf\\0&0&1
 \end{pmatrix},&
 G'&=\begin{pmatrix}
 1&0&c b\\0&P&c P g\\0&0&P^2
 \end{pmatrix},\\
 W'_h&=\begin{pmatrix}
 1&0&c(c_h-c_{h,\infty})\\
 0&R_h&cR_h(w_h-w_{h,\infty})\\
 0&0&R_h^2
 \end{pmatrix},
\end{align*}
where $c_h$ denotes the upper right function of $W_h$. The row factors, step squares and both effective inverse-numerator identities persist for every even $c$.
\end{proposition}
\begin{proof}
The shear has nonzero off-diagonal entries only in the last column. In $Z^{-1}A Z$ the first step entry $u$ multiplies $-u/2$, subtracting $u^2/2$ in position $02$. In the prime comparison the two diagonal contributions cancel since $\varphi u=Pu$. For the winding they subtract the two endpoint entries in \eqref{w24:eq:actualinfty}, since $\gamma_h u=hR_hu$. The last column above the diagonal is then multiplied by $c$. This proves the formulas. The second and third matrices are integral by \eqref{w24:eq:threematrices} and evaluation of those same integral functions at infinity. The first is integral for even $c$. For odd $c$ its upper right entry at $x=0$ is $-cu^2/2$, outside $\Z_2[[u]]$.

For even $c$ the rational comparison identities descend by integer torsion-freeness of the chart. The prime row factors are visible, so the inverse numerator is integral by \cross{localapplication}. All identities can now be specialized without cancelling an integer on the test.
\end{proof}

\subsection{The two projections}
Use the least correction $c=2$ and write $L'=Z T_2 L$. On the original chart the intersection in the ambient rational module is
\begin{equation}\label{w24:eq:intersectxy}
                      L\cap L'=T_{12}L .
\end{equation}
Indeed a column $(a,b,c_0)$ in $L$ has coordinates $(a+u^2c_0/12,b+uc_0/2,c_0/2)$ in $L'$. Multiplication by $u$ is injective modulo every $p^j$ by the coefficient description of $U/p^j$ in \cross{puncture}. The first coordinate therefore forces $12\mid c_0$, interpreted locally, and that condition suffices.

In the intrinsic bases of the three modules the correspondence is
\[
\begin{tikzpicture}[>=stealth,baseline=(current bounding box.center)]
\node(a) at (0,0) {$E$};
\node(b) at (3.3,0) {$E_\cap$};
\node(c) at (6.6,0) {$E'$};
\draw[->] (b)--node[above] {$P_0$} (a);
\draw[->] (b)--node[above] {$P_1$} (c);
\end{tikzpicture}
\qquad
 P_0=T_{12},\qquad
 P_1=\begin{pmatrix}1&0&u^2\\0&1&6u\\0&0&6\end{pmatrix}.
\]
Here $E_\cap$ has the original matrices with the last column above the diagonal multiplied by twelve. The formula for $P_1$ is $(ZT_2)^{-1}T_{12}$. Define
\[
       Q_0=\operatorname{diag}(12,12,1),\qquad
       Q_1=\begin{pmatrix}6&0&-u^2\\0&6&-6u\\0&0&1\end{pmatrix}.
\]

\begin{theorem}[An effective span for $XY$]\label{w24:thm:xyspan}
The projections and their inverse numerators are integral intertwining maps on the cyclic chart. They satisfy
\[
             P_i Q_i=Q_i P_i=m_i I,\qquad (m_0,m_1)=(12,6).
\]
With the marked extension and full faithfulness stated in \cross{localapplication}, the span and both numerator maps descend to $\Y$ and respect the local effective modifications. The scalar identities hold also on torsion tests. They assert no injectivity of the specialized projections.
\end{theorem}
\begin{proof}
Over the rationalized chart the maps are precisely the changes of lattice just computed. For example $G' \varphi P_1=P_1 G_\cap$, by substituting $P_1=(ZT_2)^{-1}T_{12}$. The step and winding identities follow with their corresponding substitutions. Products with $Q_i$ give the two displayed scalars by direct multiplication. Thus $Q_i$ are intertwiners as well, first rationally and then integrally. Since the prime inverse numerators on all three objects have the same contraction scalar $P^2$, compatibility with them follows in the domain by inverting $P$ and then by injection. This argument takes place before passage to a torsion ring.

For the marked extension the adjacent entries of the steps are $u$ and $b u f$ with $b=1,12,2$ in the order $E,E_\cap,E'$. The positive modes in \eqref{w24:eq:boundarytest} are respectively zero and $-b(\zeta-1)$, hence constant in the required index. Each matrix system has integral row factors. Apply the extension result stated in \cross{localapplication} to the three systems and the four maps. This is the imported comparison step. It includes actual witnesses and mixed changes of chart. It preserves the scalar identities by full faithfulness.

The residue calculation of Proposition~\ref{w24:prop:adjacent} is additive in an adjacent entry, so the residue pairs are the common integral pairs for $X$ and $bY$. The four maps have precisely the integral diagonal matrices displayed above on their gradeds. Theorem~\ref{w24:thm:glue} now descends all objects and maps. Its faithfulness preserves the identities, and the local prime modifications are retained by construction.
\end{proof}

\begin{example}[Reduction before intersection gives the wrong question]
At two the projection $P_0$ kills the last basis column modulo two, while $P_1$ sends it to $u^2 e_0$. Over $\mathbb F_2[u]/(u^3)$ this is nonzero. At three the same formulas hold modulo three. Thus it is the span of free modules with its specified maps that one pulls back. One cannot recover it by forming an intersection inside a rationalization of the special fiber.
\end{example}

This gives an integral correspondence through the marked comparison in the first mixed case. Its arms have scalar denominators supported at two and three. It preserves the original integral object on one side. The other side has changed top lattice and second adjacent residue. In particular it is not a graded-identity integral isomorphism. For longer words one still needs a construction compatible with the prefix maps, all row factors, the marked extension and the global graded lattices. The characteristic-zero proof in \cross{formalforward} supplies no uniform control of these costs.
%
\chap{A factorial lattice for every alternating word}{factorialspan}
The preceding correspondence normalizes the step, prime modification and unit windings at infinity for one mixed word. For arbitrary length there is a uniform construction if we first normalize the step and retain the remaining two actions. It also identifies where the extra entries of those actions can lie.

\subsection{A finite logarithm in a factorial basis}
Take a regular cyclic system in weights $0,\ldots,d$ as in Theorem~\ref{w24:thm:cyclic}. Evaluate its step at the fixed point $w=0$, denoting this matrix by $A_*$. By Theorem~\ref{w24:thm:formalforward}, $A_*=I\bmod u$. By the prescribed adjacent entries its first upper band is $uJ$, with $J$ the single shift. Put
\[
   B=(A_*-I)/u,\qquad L=\log(I+u B)/u,\qquad
   H_{i,\bullet}=e_0^{\mathsf t} L^i,\qquad
   T=\operatorname{diag}(i!)_{i=0}^d .
\]
Here $B$ is strictly upper triangular and integral, and $H$ is upper unipotent. Both are independent of $w$. The logarithm is finite. As in \cross{twosectors}, $H L=JH$.

\begin{lemma}\label{w24:lem:factorialrows}
For $i\le j$ the entries of $H$ and $H^{-1}$ become integral after multiplication by $j!/i!$. In particular $T^{-1}HT$ and its inverse are integral unipotent matrices.
\end{lemma}
\begin{proof}
Define signed integers $s(r,i)$ by the coefficients of $X(X-1)\cdots(X-r+1)$. Comparing powers of $X$ in $(1+z)^X=\exp(X\log(1+z))$ gives
\[
           L^i=\sum_{r=i}^{d}
                 \frac{i!}{r!}s(r,i)\, u^{r-i} B^r.
\]
For $i=0$ use the empty product. The entry in column $j$ of row zero of $B^r$ vanishes for $r>j$. Thus $j!/i!$ clears every contributing coefficient. The assertion on the inverse follows by taking the finite unipotent inverse of $T^{-1}HT$.
\end{proof}

\begin{theorem}[An integral forward correspondence]\label{w24:thm:factorialspan}
Set $P=H^{-1}T$ and $Q=d!\,T^{-1}H$ in this theorem. Then $P,Q$ are integral and $PQ=QP=d!I$. The systems given by
\begin{equation}\label{w24:eq:factorialsystem}
  A^\#=P^{-1} A P,\qquad G^\#=P^{-1}G\varphi P,\qquad
          W_h^\#=P^{-1} W_h\gamma_h P
\end{equation}
over the rationalized chart are integral over the original chart. They retain the Frobenius row factors and inverse numerators. At infinity,
\begin{equation}\label{w24:eq:pascal}
    A_*^\#=T^{-1}\exp(uJ)T,\qquad
          (A_*^\#)_{ij}=\binom ji u^{j-i}\quad(i\le j).
\end{equation}
The exponent-zero entry is one. For diagonal weights $c_j>0$ integral with $c_0=1$, integrality at all primes of the corresponding diagonally rescaled exponential requires $j!\mid c_j$. Thus the factorial diagonal is componentwise minimal for this exponential model.

With the same marked extension input as in \cross{intersection}, the modified objects and the two maps descend to $\Y$, with the displayed scalar products and the local effective modifications. The construction on cyclic systems respects standard prefix inclusions in adapted frames.
\end{theorem}
\begin{proof}
An entry of $P$ is $j!(H^{-1})_{ij}$, and an entry of $Q$ is $(d!/i!)H_{ij}$. Both are integral by Lemma~\ref{w24:lem:factorialrows}. The product identities are exact. For any integral upper triangular $M$, the matrix $T^{-1}MT$ is integral, since $i!\mid j!$ for $i\le j$. Hence
\[
 P^{-1}M\theta P=(T^{-1}HT)(T^{-1}MT)
                           \theta(T^{-1}H^{-1}T)
\]
is integral for each of the three substitutions $\theta$. The step fixes $H$ and $T$. For $M=G$, all entries in row $r$ have factor $[p]_q^r$. Left multiplication by an integral upper triangular matrix in row $i$ uses only $r\ge i$, and right multiplication does not mix rows. Thus the required row factors persist. The squares descend by torsion-freeness and the inverse numerators exist integrally by \cross{localapplication}. Direct conjugation gives \eqref{w24:eq:pascal}. For the minimality assertion use the coefficient $c_j/j!$ of $u^j$ in entry $0j$ of the rescaled exponential.

The two maps intertwine the systems by construction and the product identities, first after rationalization and then integrally. As in Theorem~\ref{w24:thm:xyspan}, they respect the effective inverse numerators before passing to torsion tests. The adjacent entries of $A$ are unchanged by conjugation with $H$, since $A$ and $H$ are upper unipotent. Conjugation by $T$ then multiplies the entry in row $i$ by $i+1$. The marked test \eqref{w24:eq:boundarytest} and the common integral residue conditions consequently hold, and the graded maps are the integer matrices $T$ and $d!T^{-1}$. Apply the extension result and Theorem~\ref{w24:thm:glue} as in \cross{intersection}.

For a standard prefix inclusion the initial square blocks of the original matrices are the prefix matrices. All powers, the finite logarithm, the rows $e_0^{\mathsf t} L^i$ and the inversion in the proof restrict to these same blocks. The diagonal $T$ also restricts. This proves compatibility for $P$ and the modified inclusions. The inverse numerator restricts with the ratio of the two factorials. A change of splitting with identity graded map need not preserve the displayed adjacent functions. The stated prefix calculation uses compatible representatives with those functions. It does not assert independence of the chosen cyclic row.
\end{proof}

In the last column of Figure~\KLink{pascal-column} the factor $5!$ clears the entire column at once. The entry in row $2$ becomes $10u^3$ because $5!/(2!\,3!)=10$.
\KDiagram{pascal-column}{The factorial change for six grades. Each cell displays the coefficient left after removing $u^{j-i}$. The highlighted column is read from top to bottom.}

\subsection{What remains after the factorial change}
Write $J_T=T^{-1}JT$, with $(J_T)_{i,i+1}=i+1$. At infinity take either $C=G^\#_*$ and $b=[p]_q$, or $C=W^\#_{h,*}$ and $b=[h]_q/h$. Consider these matrices in the fraction field of $\Z_p[[u]]$.

\begin{proposition}[The residual comparison at infinity]\label{w24:prop:factorcentral}
The matrix $C D(b)^{-1}$ is a polynomial in $J_T$ with constant term one and degree at most $d$. In particular any two such residual matrices commute. Equivalently $D(b)^{-1}C$ is a polynomial in the same shift. This latter matrix is integral, and its coefficient of $J_T^j$ lies in $(1/j!)\Z_p[[u]]$.
\end{proposition}
\begin{proof}
At the fixed point the prime square reads $\exp(uJ_T)C=C\exp(u b J_T)$. The winding square reads $\exp(huJ_T)C=C\exp(hu b J_T)$. Take the finite logarithm after conjugating by $C$ and cancel the nonzero scalar in the fraction field. Both give $J_T C=b C J_T$. Since $J_T D(b)=b D(b)J_T$, either removal of the diagonal leaves a matrix commuting with $J_T$. A matrix commuting with this single shift is uniquely determined by its first row: each subsequent row is the previous row times $J_T$ divided by its next index. The powers $J_T^j$ have first rows $j!e_j^{\mathsf t}$, giving the assertion. The left removal is integral by the prime row factors or by invertibility of the winding factors. Read its first row to obtain the coefficient bound.
\end{proof}

The commutativity assertion applies to the residual matrices. The semilinear comparisons still act on the coefficients and conjugate by their diagonal weights. For example, if $C_i=D(b_i)U_i$ has substitution $\theta_i$, then the residual of $C_1\theta_1 C_2$ is
\[
        D(\theta_1 b_2)^{-1}U_1 D(\theta_1 b_2)\,\theta_1 U_2 .
\]
Conjugation multiplies the coefficient of $J_T^j$ by $(\theta_1 b_2)^j$. One must retain these weights when testing for a common change of frame.

\begin{example}[Why the two denominators differ]
For $XY$ the entries of $H^{-1}$ in positions $(1,2)$ and $(0,2)$ are $-u/2$ and zero. The additional $(0,2)$ entry $-u^2/12$ of Proposition~\ref{w24:prop:costinfty} is a multiple of the square of the shift. It leaves the step normalization unchanged while correcting the winding. Thus the factorial $2!$ for the step and the denominator $12$ for the simultaneous graded-identity normalization answer different questions.
\end{example}

\subsection{Recognition after the forward construction}
We now have integral forward correspondences for every finite alternating word, a simultaneous mixed comparison for $XY$, formal endpoint comparisons of all orders in characteristic zero and a real comparison recovered from two operations with the same target. In the factorial frame the remaining endpoint equations involve one commutative nilpotent algebra with the indicated weights. We have no general integral trivialization of these residual comparisons compatible with all the changes of marked chart. A proof using a different correspondence would have to compare the lattices, the given witnesses and the real normalizations directly. It would also have to identify the independent source with the stated arithmetic and real tests, or prove a characterization implying those identifications. We therefore retain the qualification in the title.
\par

\partnote{Prime classes and the real splitting}{The logarithm of the comparison at infinity takes values in a commutative algebra. We classify its bounded changes, compute the surviving coefficients of the alternating family, and recover the real comparison from the same finite rational products.}
%
\chap{Bounded changes of frame at infinity}{endpointclass}
We first give a test which uses only the first cyclotomic branch and the identity. Its application to the alternating family will require a calculation on the completed puncture. The distinction between bounded and unrestricted coefficients is essential to both arguments.

\subsection{The scalar problem}
Use $B=\Z_p[[u]]$, $B_{\rm b}=B[1/p]$, $q=1+u$, $\varphi q=q^p$ and $\gamma_h q=q^h$ for every positive integer $h$ prime to $p$. In $B_{\rm b}$ one denominator works for all Taylor coefficients. Put $P=(q^p-1)/u$, $R_h=(q^h-1)/(hu)$. In Proposition~\ref{w24:prop:factorcentral} write
\[
 C_i=D(b_i)\exp\left(\sum_{r=1}^d a_{i,r}J_T^r\right),
 \qquad (b_i,\theta_i)=(P,\varphi)\ \text{or}\ (R_h,\gamma_h).
\]
The coefficients in degree $r$ belong to $\frac1{L_r}B$, with $L_r=r!\operatorname{lcm}(1,\ldots,r)$. Indeed read the first row of the finite logarithm and divide by $r!$. Fix $r\ge1$. Write $a=a_{p,r}$, $c_h=a_{h,r}$. In this section allow any coefficients in $B_{\rm b}$ satisfying the composition laws.

By commutativity in the shift, the coefficient of a composite is $(\theta_i b_j)^r a_{i,r}+\theta_i a_{j,r}$. A change of basis by $\exp(f J_T^r)$ subtracts
\begin{equation}\label{w24:eq:pairchange}
              P^r f-\varphi f,\qquad R_h^r f-\gamma_h f
\end{equation}
from $a,c_h$ respectively. In $L[1/p]$ of \cross{puncture} put
\[
       d_p=\frac{a}{(q^p-1)^r},\qquad e_h=\frac{c_h}{(q^h-1)^r},
                  \qquad F=f/u^r .
\]
Thus the mixed and unit laws, and the pair subtracted, are
\begin{align}
 (h^{-r}-\gamma_h)d_p&=(1-\varphi)e_h,&
 e_{hk}&=k^{-r}e_h+\gamma_h e_k, \label{w24:eq:scalarpair}\\
 &(1-\varphi)F,\qquad (h^{-r}-\gamma_h)F. \nonumber
\end{align}
We call a pair satisfying these laws a cocycle. All regular evaluations below use the original coefficients, with the argument denoting $q$.

\begin{theorem}[Two evaluations]\label{w24:thm:tworoot}
For a primitive $p$th root $\xi$, the number
\[
             \mathcal O_r(a)=a(1)+(p^r-1)a(\xi)
\]
belongs to $\Q_p$ and is independent of $\xi$. A simultaneous change \eqref{w24:eq:pairchange} killing the cocycle exists over $B_{\rm b}$ if and only if $\mathcal O_r(a)=0$. When it exists it is unique.
\end{theorem}
\begin{proof}
Before division the mixed square says
\begin{equation}\label{w24:eq:mixreg}
       (\varphi R_h)^r a-\gamma_h a=(\gamma_h P)^r c_h-\varphi c_h .
\end{equation}
At $1$ it gives $(p^r-1)c_h(1)=0$, then at $\xi$ it gives $a(\xi)=a(\xi^h)$. These roots run through the primitive roots. Galois invariance gives the assertion on the field. A change subtracts $(p^r-1)f(1)$ at $1$ and $-f(1)$ at $\xi$.

Suppose the invariant vanishes. Choose a polynomial $f_0$ of degree less than $r$ in $u$ so that after subtraction $a$ vanishes to order $r$ at $1$. The system is triangular with diagonal $p^r-p^j$, $0\le j<r$. The right side of \eqref{w24:eq:mixreg} has the same triangular diagonal on these jets of $c_h$. Consequently each $c_h$ vanishes to order $r$ there. The new $a$ vanishes at $\xi$. For $h=1+p$, the right side at $\xi$ vanishes to order at least $r$. Indeed $\gamma_h P$ vanishes there and $\varphi c_h$ has the required zero. If the order of $a$ were $j$ with $0<j<r$, its leading coefficient on the left would be multiplied by $1-h^j\ne0$, since $\xi^h=\xi$ and $\varphi R_h(\xi)=1$. This proves vanishing to order $r$ at every root of $q^p-1$.

It follows that $d_p,e_h\in B_{\rm b}$. For the first division, clear a scalar denominator and divide by $(q^p-1)^r$, monic in $u$ and congruent to $u^{pr}$ modulo $p$. Successive quotient and remainder division modulo $p$, followed by division of the error by $p$, converges to an integral quotient and a remainder of degree less than $pr$. The zeros with multiplicities force this remainder to be zero. The other divisions use the unit $hR_h$.

Now \eqref{w24:eq:scalarpair} at $1$ gives $d_p(1)=0$ by taking $h>1$. Hence $F_0=\sum_{j\ge0}\varphi^j d_p$ converges in the $(p,u)$ topology after clearing a fixed denominator, since $\varphi^j u\in(p,u)^{j+1}$. Subtraction with $f=u^rF_0$ leaves $d_p=0$. Each remaining $e_h$ is fixed by $\varphi$ and is constant, by the same contraction. Interchanging $h,k$ in the unit law gives $(k^{-r}-1)e_h=(h^{-r}-1)e_k$. A single constant added to $F_0$ therefore kills all these entries.

For uniqueness apply the triangular argument to a change fixing zero. Its first $r$ coefficients vanish. The quotient by $u^r$ is regular, fixed by $\varphi$ and then killed by $h^{-r}-1$ for $h>1$. It is zero.
\end{proof}

\subsection{The cost of a bounded solution}
Define
\[
 \epsilon_{p,r}=
 \begin{cases}
 0 & p-1\nmid r,\\
 1+v_p(r)&p>2,\quad p-1\mid r,\\
 1&p=2,\quad r\ \text{odd},\\
 2+v_2(r)&p=2,\quad r\ \text{even},
 \end{cases}
 \qquad M_r=\prod_p p^{\epsilon_{p,r}} .
\]
\begin{proposition}\label{w24:prop:costbounded}
For integral data with zero invariant the unique solution satisfies $M_r f\in B$. Every nonzero local exponent in this estimate is sharp for scalar cocycles.
\end{proposition}
\begin{proof}
Suppose $g=p^b f$ is integral with $b>0$ minimal. Modulo $p^b$, $g/u^r$ is invariant under $\varphi$ on the puncture. Modulo $p$ the fixed elements of $\mathbb F_p((u))$ under $u\mapsto u^p$ are constants, by comparing exponents. Subtract a constant lift and divide by $p$, then repeat. Thus $g/u^r$ is a constant unit modulo $p^b$. The unit equations give $h^r=1\bmod p^b$ for every positive unit integer $h$.

For odd $p$ cyclicity of $\mathbb F_p^\times$ first forces $p-1\mid r$. Raising $1+pa$ to a $p$th power increases its positive order of difference from one by one, by the binomial expansion. A prime-to-$p$ exponent leaves the order unchanged. Apply this to $h^{p-1}$ for the lower bound and $h=1+p$ for equality. At two, odd exponents give minimum one by $h=3$. Every odd square is one modulo eight and $3^2-1=8$. Each subsequent squaring increases the order by one since the other factor has order one. This gives exactly the displayed minima. Conversely take $f=u^r/p^{\epsilon_{p,r}}$. Its first difference is zero and its unit differences are $(h^{-r}-1)(q^h-1)^r/p^{\epsilon_{p,r}}$, integral by the minima just proved. Uniqueness forces the denominator.
\end{proof}

\subsection{A representative in each weight}
Let $\partial=q\,d/dq$ and define Bernoulli numbers by $t/(e^t-1)=\sum B_jt^j/j!$. Put
\begin{equation}\label{w24:eq:kernelbeta}
 \beta_r=(-\partial)^{r-1}\frac1u,\qquad
 \kappa_r=\beta_r-(-1)^{r-1}B_r/r .
\end{equation}
In the characteristic-zero Taylor coordinate $t=\log q$ the only polar term of $\kappa_r$ is $(r-1)!t^{-r}$ and its constant term is zero. Thus $(h^{-r}-\gamma_h)\kappa_r$ is regular with zero constant. Boundedness follows directly in $u$ since $q^h-1=u$ times a unit. Define
\begin{equation}\label{w24:eq:normalpair}
 d_p^*=\kappa_r,\qquad
 e_h^*=\sum_{j\ge0}\varphi^j(h^{-r}-\gamma_h)\kappa_r,\qquad
 \lambda_{p,r}=\frac{\mathcal O_r(a)}{p^r(r-1)!}.
\end{equation}

\begin{corollary}\label{w24:cor:normalpair}
Each system has a unique bounded unipotent normalization preserving the factorial step and carrying its scalar pairs to $\lambda_{p,r}(d_p^*,e_h^*)$ in every weight.
\end{corollary}
\begin{proof}
The convergent sum satisfies both laws by telescoping and commutation. Multiplying back by $(q^p-1)^r,(q^h-1)^r$ gives regular coefficients, with denominators dividing the denominator of $B_r/r$. The first has values $p^r(r-1)!$ at one and zero at $\xi$. Subtract the indicated multiple and apply Theorem~\ref{w24:thm:tworoot}. Every unipotent change preserving the step commutes with $J_T$ by the finite logarithm. Its logarithm is a sum of these independent powers by Proposition~\ref{w24:prop:factorcentral}.
\end{proof}
%
\chap{Reading the invariant on the puncture}{primetrace}
A value of a bounded series at a primitive root is meaningful. Substitution in a general element of $L[1/p]$ would be unjustified. We require a way of reading the same invariant before the regularization of Theorem~\ref{w24:thm:regular}.

\subsection{Differences along two sequences}
Use the continuous function $\mathsf R$ of \cross{lattice}, extended by scalar denominators. For $n$ prime to $p$ put
\[
     S_N(y,n)=\sum_{j=0}^N\mathsf R y(p^j n).
\]
\begin{lemma}\label{w24:lem:detectperiod}
Suppose $y=d_p+(\varphi-1)F$ for some $F\in L[1/p]$, with $d_p$ from a regular cocycle as in \cross{endpointclass}. For $r=1$ we have $\mathsf R y(0)=\lambda_{p,1}$. For $r>1$,
\begin{equation}\label{w24:eq:raytest}
 \lim_{N\to\infty}\big(S_N(y,n)-S_N(y,1)\big)
       =\lambda_{p,r}\frac{n^{r-1}-1}{1-p^{r-1}} .
\end{equation}
\end{lemma}
\begin{proof}
By \eqref{w24:eq:ds18}, $S_N((1-\varphi)F,n)=\mathsf R F(p^Nn)$, whose limit is $\mathsf R F(0)$. At zero the transform of the difference vanishes. By Corollary~\ref{w24:cor:normalpair} we may therefore take $y=\lambda_{p,r}\kappa_r$. Formal integration by parts gives $\mathsf R(-\partial y)(n)=n\mathsf R y(n)$, first for finite principal parts and then by continuity. Since $\mathsf R(1/u)=1$, the answer follows by a geometric sum, with the constant function one in weight one.
\end{proof}

Figure~\KLink{two-rays} exhibits the cancellation at the ends of the two sums. Both endpoints approach zero in the $p$-adic topology, although the ordinary sizes of the integers increase.
\KDiagram{two-rays}{The rays at $p=3$ for $n=2$ and $n=1$. In the contribution from $(1-\varphi)F$ the two partial sums leave only $\mathsf R F(2\cdot3^N)-\mathsf R F(3^N)$, which tends to zero.}

\subsection{The endpoint of the two-state system}
We use a formal spectral parameter $v$. In the row model at $w=0$ let
\[
      A=\begin{pmatrix}1+z&1\\z&1\end{pmatrix},\qquad
      z(v)=\Delta(e^v)=e^v+e^{-v}-2,\qquad e=(1,0).
\]
Multiplication by $A$ represents the stripped step on rows in increasing weights. We truncate after weight $d$. It is upper unipotent with adjacent entries one. We use the cyclic rows $e(\log A)^j$ for $0\le j\le d$, which are upper unipotent relative to the ordered rows of the two-state model. In this basis $\log A$ acts by the single shift $J$, multiplication by $v$ on row polynomials modulo $v^{d+1}$. The identity $A+A^{-1}-2I=zI$ realizes $z$ by $z(v)$.

Let $H$ be the prime primitive of \cross{primepowers}, with $z$ still an auxiliary parameter. Set
\begin{equation}\label{w24:eq:spectralprime}
            g_r=[v^r]\log H(e^v)\big|_{z=z(v)} .
\end{equation}
The substitution is finite at each weight. We will compare this logarithm with the preceding tests.

\begin{proposition}\label{w24:prop:actualendpoint}
The stripped prime operator at infinity acts by multiplication by $\exp(\sum g_r v^r)$ in the cyclic rows. For each weight of the regular alternating system, Lemma~\ref{w24:lem:detectperiod} applies with $y=g_r$.
\end{proposition}
\begin{proof}
For $i>0$ the two summands of \eqref{w24:eq:primerows} vanish at infinity by the factor $\Delta(\mathcal T)-z$ and the zero of $x^i/(1-x^p)$ there. The rows for $i=0$ become $eH(A)$ and $e(I-A^{-1})H(A)$. Since $e(I-A^{-1})=(0,1)$, the comparison is multiplication by $H(A)$. The row substitution for the prime is trivial. This proves the first assertion.

For precision about the lattice, undo the last diagonal $T$ of \cross{factorialspan} by conjugation and strip the two graded frames by $D(u)$ and $D(\varphi u)$. The step is then $\exp J$. The prime matrix is
\[
 D(u)\,T G^\#_* T^{-1}D(\varphi u)^{-1}
       =\exp\left(\sum_r \frac{a_{p,r}}{(\varphi u)^r}J^r\right).
\]
All intermediate changes from the original stripped rows are defined over $L[1/p]$ at $w=0$, since the substitutions preserve that point. They induce identity on the grades after the diagonals have been undone. Both final choices put the step in the same form. Thus their relative unipotent change commutes with $J$ and its logarithm is a polynomial in $J$. On the prime logarithm the change is $\varphi-1$ on each coefficient. This proves the second assertion. For a word starting with $Y$, take the tail of the preceding calculation. The common factor $P$ on the prime diagonal cancels when renumbering as in \cross{localapplication}. The image of the shift on the quotient is again the single shift, so the same coefficients survive through the last available degree.
\end{proof}

\subsection{Separating the powers of the prime}
Write
\[
  c_r^\circ=\frac{2^r-3-(-1)^r}{r!}.
\]
For $r\ge3$ put $m=r-1$ and define polynomials $P_s$ by
\[
  P_s(X)=X^m[T^s]\frac{T}{(1+T)^X-1},\qquad
  \deg P_s\le m+s-1 .
\]
Indeed normalizing the denominator by $XT$ gives constant one and coefficients of degree at most their index. For this paragraph define
\begin{equation}\label{w24:eq:Ds}
 D_r=\sum_{i=1}^{p-1}\sum_{s\ge0}(q^p-1)^{s-1}
      \sum_{\substack{a\ge1\\p\nmid a}} P_s(a)q^{ia}.
\end{equation}
The innermost sum denotes a rational generating function formed at the origin and then evaluated on the puncture. One can form it by splitting $a$ into residue classes.

\begin{lemma}\label{w24:lem:allshells}
We have $g_1=g_2=0$ and, for $r\ge3$,
\begin{equation}\label{w24:eq:allshells}
      g_r=-c_r^\circ\sum_{\ell\ge0}p^{\ell m}\varphi^\ell D_r .
\end{equation}
\end{lemma}
\begin{proof}
At an independent origin $Y=0$ the factorization of the numerator gives
\[
 \log(1-z(v)K(Y))=-\sum_{a\ge1}
             (e^{av}+e^{-av}-2)Y^a/a .
\]
The subtraction at one in \eqref{w24:eq:primitive}, with $Z=e^v$, multiplies the coefficient of $Y^a$ by $e^{av}-1$. The product in the numerator is $e^{2av}-3e^{av}+3-e^{-av}$. Its first two positive degrees vanish. In degree $r$ the coefficient including the negative sign and division by $a$ is $-c_r^\circ a^{r-1}$. Writing $a=p^\ell b$ with $p\nmid b$ leaves the reciprocal $q$-integer expansion in $b$ from \eqref{w24:eq:primitive}. This yields \eqref{w24:eq:allshells}.

For convergence, at precision $k$ the function on unit integers in that expansion is the cutoff coefficient $c_s^*$ of \cross{primepowers}, extended by zero. Multiplication by $b^m$ increases its polynomial degree bound by at most $m$. Thus the pole order of the inner generating function in \eqref{w24:eq:Ds} at that precision is at most $D_{p,k}(s)+m+1$, by the Newton argument there. The net order tends to infinity since $ps-D_{p,k}(s)\to\infty$. The shell factor $p^{\ell m}$ leaves only finitely many shells at each precision. All coefficient identities used above hold before evaluation, as identities of rational functions at each fixed Taylor degree and precision.
\end{proof}
%
\chap{Bernoulli numbers and the surviving classes}{unitaverage}
For $m\ge2$ define the normalized sum
\begin{equation}\label{w24:eq:volk}
       V_{p,m}=\lim_{N\to\infty}\frac1{p^N}
                   \sum_{\substack{1\le a<p^N\\p\nmid a}}a^{-m}
                \quad\text{in }\Q_p .
\end{equation}
The normalization divides by the length of the whole interval. This accounts for the denominator at the smallest primes.

\begin{lemma}\label{w24:lem:volk}
The limit exists and is
\begin{equation}\label{w24:eq:averageB}
 V_{p,m}=\frac1p\sum_{i=1}^{p-1}\sum_{j\ge0}
               \binom{-m}{j}p^j i^{-m-j}B_j .
\end{equation}
It vanishes for odd $m$. For even $m$, $pV_{p,m}$ is integral and its residue is $-1$ if $p-1\mid m$ and zero otherwise.
\end{lemma}
\begin{proof}
For $L=p^a$ the average of $\binom{x}{k}$ on $0\le x<L$ is $\binom{L-1}{k}/(k+1)$. Newton expansion of $x^j$ has integral coefficients, so every such average of $x^j$ has valuation at least $-\lfloor\log_p(j+1)\rfloor$. Its limit is $B_j$ by the coefficientwise limit of $(e^{Lt}-1)/(L(e^t-1))$. This proves the same valuation bound for $B_j$. Expand $(i+px)^{-m}$ on each class. The bound just proved gives a uniform tail tending to zero after multiplication by $p^j$, proving \eqref{w24:eq:averageB}.

The limiting functional on polynomials is unchanged by $x\mapsto-1-x$, since $e^{-t}(-t)/(e^{-t}-1)=t/(e^t-1)$. The same tail bound after binomial expansion of $(-1-x)^j$ extends this symmetry to the series just used. Pairing $i$ with $p-i$ therefore gives the factor $(-1)^m$, including the self-pair at two. For even $m$ all terms of $pV_{p,m}$ with $j\ge2$ vanish modulo $p$ by the valuation bound. The term $j=1$ does also, using $2\mid m$ at two. The remaining sum is $\sum_{i=1}^{p-1}i^{-m}$ modulo $p$, which has the stated values by the cyclic group law.
\end{proof}

For $p=7$ the first three marked columns in Figure~\KLink{unit-residues} occur at $m=6,12,18$. The two complete rows at the top will account for the special role of $2$ and $3$ in the odd weights.
\KDiagram{unit-residues}{Residues of $pV_{p,m}$ modulo $p$ at even $m$. A marked cell has $p-1\mid m$. A blank cell gives zero residue and need not give a zero average in $\Q_p$.}

\subsection{A residue with two poles}
\begin{theorem}\label{w24:thm:resprofile}
For $m=r-1\ge2$ and integral $n$ the transform of \eqref{w24:eq:Ds} is zero when $p\mid n$. Otherwise it is
\begin{equation}\label{w24:eq:resprofile}
         \mathsf R D_r(n)=
          \frac{(-n)^m}{m}V_{p,m}-\frac{1-p^{m-1}}{m}B_m .
\end{equation}
\end{theorem}
\begin{proof}
Split $a=b+pt$ with $1\le b<p$ and $t\ge0$. For each fixed $i,s,b$, after removing $q^{ib}$ the summand is a rational function of $Y=q^p$, with poles at $Y=1$ or $Y^i=1$. The latter factor divided by $Y-1$ is a unit at one since $i$ is prime to $p$. By \eqref{w24:eq:ds18} we obtain zero unless $n+ib$ is divisible by $p$. This proves the first assertion. For unit $n$ there is exactly one $b$ per $i$, and $l=(n+ib)/p$ is an integer. The transform now takes an ordinary residue at $Y=1$ with multiplier $Y^{l-1}dY$. This reduction precedes the characteristic-zero change $Y=e^y$.

For a Laurent series $f(z)$ use the finite pairing
\[
      \langle P,f\rangle=\sum_{k\ge0}[X^k]P(X)\ k![z^k]f(z).
\]
The auxiliary variable $z$ here records the integer $a$. The contribution for $i,s$ equals the pairing with $P_s$ of the residue in $y$ of
\begin{equation}\label{w24:eq:movingpole}
           (e^y-1)^{s-1}\frac{e^{bz+ly}}{1-e^{pz+iy}}\,dy .
\end{equation}
We expand first in $z$ at fixed Laurent variable $y$. Indeed differentiation in $z$ generates $P_s(b+pt)$ from the geometric series at the independent origin in $Y$. The symbol $i$ is the integer index.

The residue is the sum
\begin{equation}\label{w24:eq:bothpoles}
 -\frac1i e^{-nz/i}(e^{-pz/i}-1)^{s-1}
        +\mathbf1_{s=0}\frac{e^{bz}}{1-e^{pz}} .
\end{equation}
To verify this formally put $c=-pz/i$ and write the integrand without $dy$ as $A(y,z)/(y-c)$ for $s\ge1$, and as $A(y,z)/(y(y-c))$ for $s=0$, with $A$ regular. The expansion of $1/(y-c)$ in powers of $c$ extracts $A(c,z)$ in the first case. In the second it extracts $(A(c,z)-A(0,z))/c$. These are exactly the two expressions in \eqref{w24:eq:bothpoles}, since $b-pl/i=-n/i$. In particular the separate simple poles in $z$ cancel for $s=0$.

For the second term, $P_0(X)=X^{m-1}$. With Bernoulli polynomials defined by $te^{xt}/(e^t-1)$, the contribution is $-p^{m-1}B_m(b/p)/m$. As $i$ varies, $b$ permutes all nonzero classes. Summing the generating series over $0\le b<p$ gives $\sum_b B_m(b/p)=p^{1-m}B_m$. Removing $b=0$ proves the constant term of \eqref{w24:eq:resprofile}.

For the first term put $A=-n/i$, $B'=-p/i$. In the pairing we will use
\begin{equation}\label{w24:eq:resum}
 \sum_{s\ge0}P_s(X)e^{Az}(e^{B'z}-1)^{s-1}
                   =\frac{X^m e^{Az}}{e^{XB'z}-1}.
\end{equation}
Although this identity holds coefficientwise in $z$, the pairing also sums over degrees. We justify the exchange. The coefficient of $T^j$ in $((1+T)^X-1)/(XT)$ is $\prod_{a=1}^j(X-a)/(j+1)!$. Since $v_p((j+1)!)\le j/(p-1)$ by summing the floors, the inverse series shows every coefficient of $P_s$ has valuation at least $-\lfloor s/(p-1)\rfloor$. For $s\ge1$,
\[
 k![z^k]e^{Az}(e^{B'z}-1)^{s-1}
          =\sum_{a=0}^{s-1}(-1)^{s-1-a}\binom{s-1}a(A+aB')^k .
\]
Expanding the power shows divisibility by $(B')^{s-1}(s-1)!$ over $\Z_p$, since the difference of order $s-1$ kills lower powers and on every monomial gives a multiple of $(s-1)!$ by the integral falling factorial expansion. The resulting lower valuation
\[
          s-1+v_p((s-1)!)-\lfloor s/(p-1)\rfloor
\]
tends to infinity also for $p=2$. Each $s$ involves finitely many $k$, proving unconditional summability of the paired terms.

On the right of \eqref{w24:eq:resum} the term with $B_j$ has $X$ degree $k=m+j-1$ and $z$ degree $j-1$ before multiplication by $e^{Az}$. Its pairing, including $-1/i$, is
\[
   -\frac{A^m}{im}\binom{m+j-1}{m-1}B_j(B')^{j-1}.
\]
Summing first in $j$ and then in $i$ gives $(-n)^m V_{p,m}/m$ by \eqref{w24:eq:averageB}. This completes the proof.
\end{proof}

\subsection{The odd obstruction}
\begin{theorem}[Prime classes of the alternating family]\label{w24:thm:primeclasses}
For either initial letter and every available weight, $\lambda_{p,1}=\lambda_{p,2}=0$ when defined, and
\begin{equation}\label{w24:eq:classformula}
        \lambda_{p,r}=-c_r^\circ\,\frac{(-1)^{r-1}}{r-1}\,V_{p,r-1}
                         \qquad(r\ge3).
\end{equation}
Every even class vanishes. Every odd weight $r\ge3$ survives at least at two and three.
\end{theorem}
\begin{proof}
For $r=1,2$ apply Proposition~\ref{w24:prop:actualendpoint} to the vanishing coefficients in Lemma~\ref{w24:lem:allshells}. For larger $r$ and unit $n$, the transform of $\varphi^\ell D_r$ at $p^j n$ is zero unless $j=\ell$, by \eqref{w24:eq:ds18} and Theorem~\ref{w24:thm:resprofile}. Hence
\[
  S_N(g_r,n)-S_N(g_r,1)=
  -c_r^\circ\sum_{j=0}^N p^{jm}\frac{(-1)^m(n^m-1)}m V_{p,m}.
\]
Use \eqref{w24:eq:raytest} with $n=1+p$ and cancel the nonzero factor in $\Q_p$. The parity and nonvanishing statements follow from Lemma~\ref{w24:lem:volk} and $2^r-3-(-1)^r\ne0$ for $r\ge3$.
\end{proof}

\begin{example}[The first two longer words]\label{w24:ex:cubic}
For $XYX$ the first possible nonzero term is the top one. We have $c_3^\circ=1$, so
\[
   \lambda_{p,3}=-V_{p,2}/2,\qquad
   v_2(\lambda_{2,3})=-2,\qquad v_3(\lambda_{3,3})=-1 .
\]
In terms of the original root test, $\mathcal O_3=-p^3 V_{p,2}$ has valuation two at both primes. For $XYXY$ the cubic class remains and the quartic class vanishes, although $c_4^\circ=1/2$. In the factorial frame $J_T^3$ has entries $6,24$ in positions $(0,3),(1,4)$. The same scalar therefore acts in two positions. The signs can be checked at two from \eqref{w24:eq:resprofile}, where the first transform on the units is $n^2 V_{2,2}/2+1/12$.
\end{example}

\begin{corollary}\label{w24:cor:nobounded}
In length at least three there is no bounded change to pure diagonal prime and winding comparisons with the same normalized step at infinity at $p=2$ or $3$. A pair of integral intertwining maps with product a nonzero integer in both orders cannot achieve that target either.
\end{corollary}
\begin{proof}
After inverting $p$ such maps would give an invertible matrix over $B_{\rm b}$ centralizing the step. Its diagonal is a common unit, fixed by $\varphi$ by the diagonal comparison, hence constant. Remove this scalar and apply Theorem~\ref{w24:thm:tworoot} in degree three. Example~\ref{w24:ex:cubic} contradicts the required zero. A fixed rational diagonal rescaling of the target step can first be undone over $B_{\rm b}$.
\end{proof}
The conclusion concerns a specified target. The formal changes over $\Q_p[[u]]$ of \cross{formalforward} need not have bounded denominators. The nonzero class is part of the arithmetic comparison that a common construction must retain.
%
\chap{An integral correspondence retaining the prime classes}{classlattice}
The preceding obstruction does not prevent comparison by a single system of integral maps. We will give an explicit lattice on the target. Its diagonal depends only on the weight, even when we enlarge the word.

\subsection{One denominator for each column}
Write $\operatorname{den}$ for the positive reduced denominator of a rational number. Use $L_r,M_r$ from \cross{endpointclass}, and set
\[
 \begin{split}
   A_1=A_2&=1,\qquad A_r=r!(r-1)\prod_{p\le r}p\quad(r\ge3),\\
   E_j&=\prod_{r=1}^j L_r M_r A_r\operatorname{den}(B_r/r),\qquad
   D_j=j!\,E_j^j,\qquad
   \Lambda_j=\prod_{k=1}^j D_k^2 .
 \end{split}
\]
Empty products are one. These are upper bounds for clearing denominators. No optimality is intended.

\begin{lemma}\label{w24:lem:uniuniform}
In the factorial frame let $Z=\exp(\sum_{r=1}^d f_r J_T^r)$ be the simultaneous change of Corollary~\ref{w24:cor:normalpair}. On each leading block in weights $0,\ldots,j$, both $D_j Z$ and $D_j Z^{-1}$ are integral for all primes.
\end{lemma}
\begin{proof}
By Lemma~\ref{w24:lem:volk}, $V_{p,r-1}$ is integral for $p>r$ and $pV_{p,r-1}$ is integral everywhere. Thus $A_r\lambda_{p,r}\in\Z_p$. For the target pair in \eqref{w24:eq:normalpair} after multiplying back to the regular coefficients, the extra denominator divides $\operatorname{den}(B_r/r)$. In particular the bound for the unit sum is uniform in $h$ because the contraction is integral. The source logarithm has denominator dividing $L_r$. Clear the difference by their product. Proposition~\ref{w24:prop:costbounded} now gives $E_j f_r\in B$ for each $r\le j$. In the two finite exponentials every nonconstant term on this block uses at most $j$ factors and the denominator of the exponential divides $j!$.
\end{proof}

\subsection{The correspondence on the whole chart}
Set $\Lambda=\operatorname{diag}(\Lambda_i)_{i=0}^d$. Regard $Z$ as a matrix constant in the spatial coordinate $w$, with the same dependence on $q$ as at infinity.

\begin{theorem}\label{w24:thm:classlattice}
On the cyclic chart, perform the change of basis $V=Z\Lambda$ on the factorial system. All resulting matrices are integral, with the prescribed prime row factors. There are integral maps
\[
\begin{tikzpicture}[>=stealth,baseline=(current bounding box.center)]
\node (a) at (0,0) {original};
\node (b) at (4,0) {factorial};
\node (c) at (8,0) {normalized};
\draw[->] ([yshift=3pt]b.west)--node[above] {$H^{-1}T$} ([yshift=3pt]a.east);
\draw[->] ([yshift=-3pt]a.east)--node[below] {$d!\,T^{-1}H$} ([yshift=-3pt]b.west);
\draw[->] ([yshift=3pt]c.west)--node[above] {$V$} ([yshift=3pt]b.east);
\draw[->] ([yshift=-3pt]b.east)--node[below] {$\Lambda_d V^{-1}$} ([yshift=-3pt]c.west);
\end{tikzpicture}
\]
with products $d!I$ and $\Lambda_d I$ on the two respective edges in either order. Here $H$ denotes the cyclic row matrix of \cross{factorialspan}. At infinity the normalized system has step $\exp(uJ')$ with $J'=\Lambda^{-1}J_T\Lambda$. Its comparisons are
\begin{equation}\label{w24:eq:fullnormal}
 \begin{split}
  &D(P)\exp\left(\sum_{r=1}^d
       \lambda_{p,r}(q^p-1)^r\kappa_r (J')^r\right),\\
  &D(R_h)\exp\left(\sum_{r=1}^d
       \lambda_{p,r}(q^h-1)^r e_{h,r}^* (J')^r\right),
 \end{split}
\end{equation}
where $e_{h,r}^*$ denotes the unit sum of \eqref{w24:eq:normalpair} in weight $r$.

With the marked extension and full faithfulness of \cross{localapplication}, the systems and the maps descend to $\Y$ with their effective comparisons. For compatible cyclic representatives the changes restrict to standard prefixes.
\end{theorem}
\begin{proof}
For $i<j$ the entry $(i,j)$ of $Z^{-1}M\theta Z$ has denominator dividing $D_j^2$ for any integral upper triangular $M$ and any of the substitutions used in the squares. Indeed only the leading block through column $j$ contributes. For the prime every term still contains the factor $P^i$ before division by this scalar denominator, since the intermediate row of $M$ has index at least $i$. The final ratio $\Lambda_j/\Lambda_i$ clears the entire denominator. Diagonal entries are unchanged. The entry of $V$ in column $j$ uses $\Lambda_j$, and an off-diagonal entry of the inverse numerator uses $\Lambda_d/\Lambda_i$, divisible by $D_j$. Thus both maps are integral and their products are as stated. Corollary~\ref{w24:cor:normalpair} proves \eqref{w24:eq:fullnormal} because $Z$ centralizes the step there.

The squares, the intertwining identities and the identities with the inverse numerators hold after inverting $p$. They hold integrally by torsion-freeness on the chart, using the integral inverse numerators of \cross{localapplication}. Pullback preserves the identities even on torsion tests. As $\sigma$ fixes $Z$, conjugation by $Z$ leaves the adjacent entries of the upper unipotent step unchanged. The entry in row $i$ of the original step thus acquires the integer factor $(i+1)D_{i+1}^2$. This preserves \eqref{w24:eq:boundarytest} and gives common integral residues at the two marks. The graded maps are integral diagonal matrices independent of the prime. The imported extension and Theorem~\ref{w24:thm:glue} apply to the objects and maps.

For a prefix the factorial change restricts by Theorem~\ref{w24:thm:factorialspan}. Each equation for $f_r$ uses only the corresponding scalar coefficient. Uniqueness and the column definition of $\Lambda_j$ prove restriction of the forward changes. The reverse numerators restrict with the appropriate scalar ratios.
\end{proof}

The construction preserves the original lattice on one side and changes the grades on the other. It gives integral comparisons at every finite length, with no single scalar bound asserted for all lengths. In particular \eqref{w24:eq:fullnormal} retains a nontrivial prime action even after the step has been put in exponential form.
%
\chap{One rational construction of all endpoint jets}{orbitjets}
We next give a common formula for the higher coefficients of the two primitives. In \cross{orbitnormal} we needed only a first derivative to read the constant spatial mode at zero. The comparison at infinity reads an entire Taylor series. The same finite products recover it by interpolating at the end of a long orbit.

\subsection{Interpolation of the translated end}
Fix either row $(b,L)$ of \eqref{w24:eq:orbitkernels}. Here $L$ denotes the kernel. Write $\mathcal J(1)=0$ and
\[
       \mathcal J(bZ)-\mathcal J(Z)=\log L(Z).
\]
Use the finite-place solution of \cross{primepowers} or the integral expression for $J_h$ of \cross{unitpowers}, and at the real place use the logarithm of Theorem~\ref{w24:thm:escapeprimitive}. In the unit case the row operator also has the factor $g(Z)/h^2$. We restore it after interpolation.

Let $E=Z\partial_Z$ and $R(Z)=Z^2-Z+1$. The quadratic is positive on the real axis, has $R(1)=1$ and satisfies $R(1/Z)=Z^{-2}R(Z)$. These three features allow the same rational interpolation at both real ends and at the prime two. Write $U_n(Z)=\prod_{j=0}^{n-1}L(b^j Z)$, $U_0=1$. For $a\ge1$ put $y=b^N$ and form
\[
 I_{a,N}(Z)=\frac{P_{a,N}(Z)}{R(Z)^a},\quad \deg P_{a,N}\le 2a,\qquad
 I_{a,N}(y^j)=\log U_{jN}(1)\quad(0\le j\le 2a).
\]
In a fixed $z$ degree these operations, including the logarithm, are rational in $q$. The nodes are distinct for an indeterminate $q$ and on both open positive real intervals. Define
\begin{equation}\label{w24:eq:jetformula}
     T_{a,N}=(E^a I_{a,N})(y)-(E^a\log U_N)(1).
\end{equation}

\begin{theorem}[Common jet limits]\label{w24:thm:jetformula}
As $N=k!$ with $k\to\infty$, each $z$ coefficient of $T_{a,N}$ tends to $(E^a\mathcal J)(1)$ at every allowed finite place in the Laurent topology after clearing a fixed denominator, and for each positive real $Q\ne1$. At a fixed prime one may also take $N=p^k$. Consequently one family of finite rational expressions gives the logarithmic primitives at $Z=e^v$, $z=z(v)$ to every finite order, for both rows of \eqref{w24:eq:orbitkernels}.
\end{theorem}
\begin{proof}
For a finite product, telescoping gives
\begin{equation}\label{w24:eq:jetend}
      \log U_N(Z)=\mathcal J(yZ)-\mathcal J(Z).
\end{equation}
The interpolation data are exactly $\mathcal J(y^j)$. We must show that the first term of \eqref{w24:eq:jetformula} approximates $(E^a\mathcal J)(y)$.

At the finite place put $V=Z-1$. Interpolate $R(1+V)^a\mathcal J(1+V)$ on $V_j=y^j-1$. Distinct differences are Laurent units up to powers of $q$, since they are multiples by units of $q^n-1$ for $n\ne0$. We explain the limit without dividing by close nodes.

For a monomial $V^l$ its divided difference of order $k$ at nodes $V_0,\ldots,V_k$ is zero for $l<k$ and otherwise the complete homogeneous polynomial of degree $l-k$ in the nodes. This follows by taking coefficients in the divided difference of $(1-tV)^{-1}$, namely $t^k/\prod_{i=0}^k(1-tV_i)$. Modulo $p^c$ the orders of the nonzero $V_j$ tend to infinity, uniformly for $1\le j\le 2a$, since $v_p(N)\to\infty$. At each fixed $z$ degree, after one scalar denominator is cleared, the Taylor coefficients of $\mathcal J$ have orders bounded below by $-C-\lambda l$ at that precision by \cross{primepowers} and \cross{unitpowers}. Thus in a divided difference only $l=k$ survives in the limit. Newton interpolation gives the Taylor polynomial through degree $2a$ in the limit. The same bounds permit taking each of the first $a$ derivatives at $V_1\to0$.

Division by $R(1+V)^a$ and evaluation of its first $a$ derivatives at $V_1$ preserve the limit since its constant coefficient is one. This is a reason to avoid a denominator $1+Z$ at two, where the hypothetical limiting denominator would be a nonunit. We have proved convergence of both differentiated terms at the translated end to $(E^a\mathcal J)(1)$ in the finite topology.

On the real interval let $W=Z$ if $y\to0$ and $W=1/Z$ if $y\to\infty$. In either coordinate the interpolation space is the same by reciprocity of $R$. The nodes other than one tend to $W=0$. The numerator coefficients remain bounded. Indeed divided differences among these nodes are bounded by derivatives of the analytic numerator function near zero, by the monomial formula above or the mean value theorem. Put the remaining node one last in Newton order. Each further recursion using that node has a denominator bounded away from zero and bounded data. This proves the bound. Since $E=\pm W\partial_W$ and $a>0$, the differentiated interpolant tends to zero at the moving end. The derivative of $\mathcal J$ there tends to zero for the same reason. Equation~\eqref{w24:eq:jetend} now gives the claimed limit in both settings.

Finally $\mathcal J(e^v)=\sum_{a\ge1}v^a(E^a\mathcal J)(1)/a!$. Substitution of $z(v)$ uses only finitely many of these coefficients per weight. For the unit row the supplementary factor $g(e^v)/h^2$ is already a rational formal expression independent of the interpolation.
\end{proof}

The proof also works for a monic reciprocal polynomial of degree $k$ with value one at one and no positive real zero, using $ka+1$ nodes. Thus the limiting jets are independent of this auxiliary choice. At the prime row the index $p$ is part of the kernel. The simultaneous assertion for arbitrary finite places concerns the unit row with $h$ invertible there, and the prime row at its own prime.
%
\chap{The real splitting from the same products}{spectralreal}
We now determine the real endpoint frame selected by Theorem~\ref{w24:thm:jetformula}. The answer has a contribution from the initial factor of the unit orbit. That factor is invisible to the first derivative at fixed $z$.

\subsection{The spectral coordinate for a winding}
On the stripped cyclic rows at infinity the prime action is multiplication by the series of \eqref{w24:eq:spectralprime} after exponentiation. For the winding the rule is
\begin{equation}\label{w24:eq:unitrowv}
        f(v)\longmapsto f(v/h)\exp j_h(v/h),\qquad
        j_h(v)=\log H_h(e^v)\big|_{z=z(v)} .
\end{equation}
Here $H_h$ includes the supplementary factor of \cross{unitpowers}. To see this, identify a two-state row $(a(z),b(z))$ with
\[
           a(z(v))+(1-e^{-v})b(z(v)).
\]
Indeed the second row is $e(I-A^{-1})$. The two outputs of \cross{unitpowers} at the fixed spatial point are $H_h(\mathcal Q)e$ and $(1-\mathcal Q^{-1})H_h(\mathcal Q)e$. After the row substitution $z\mapsto\psi_h(z)$ the operator $\mathcal Q$ becomes multiplication by $e^{v/h}$, since it is the $h$th root of the target step with unipotent constant part in the weight filtration. The identity $\psi_h(z(v))=z(v/h)$ proves \eqref{w24:eq:unitrowv}. This argument uses only the Taylor jets and the algebraic row rule. We use it at the real place with the limits of \cross{orbitjets}.

\subsection{The contribution at the initial point}
For $Q>0$, $Q\ne1$, write $t=\log Q$, and define
\begin{align}
  E_Q(v)&=\sum_{j\ge1}
      \log\frac{1-z(v)K(Q^j)}{1-z(v)K(Q^je^v)}, \label{w24:eq:realseries}\\
  D_0(v)&=\log\frac{v z'(v)}{2 z(v)}
             =\log\left(\frac v2\coth\frac v2\right),\qquad
  F_Q(v)=E_Q(v)-D_0(v). \nonumber
\end{align}
All logarithms of series have constant argument one. Convergence at every positive degree follows from the decay of $K$ and its logarithmic derivatives at the attracting end.

\begin{lemma}\label{w24:lem:realproducts}
For the real limits let $j_p^{\rm pr}$ denote the prime logarithm from \eqref{w24:eq:spectralprime} and $j_h^{\rm un}$ the unit logarithm of \eqref{w24:eq:unitrowv}. Then
\[
 \begin{split}
 j_p^{\rm pr}(Q,v)&= F_Q(v)-F_{Q^p}(v),\\
 j_h^{\rm un}(Q,v)&= F_Q(v)-F_{Q^h}(hv).
 \end{split}
\]
\end{lemma}
\begin{proof}
For the prime row the product of Theorem~\ref{w24:thm:escapeprimitive} omits precisely the indices divisible by $p$. The two $D_0$ terms cancel. For the unit row the positive indices contribute $E_Q(v)-E_{Q^h}(hv)$ by $\Psi_h(z(v))=z(hv)$. At index zero use the regular quotient in \eqref{w24:eq:orbitkernels}. With $z=z(v)$ the separate factors are
\[
 L_h(1)=\frac{h^2z}{\Psi_h(z)},\quad
 L_h(e^v)=\frac{\Psi_h(z)}{z\Psi_h'(z)},\quad
 \frac{g(e^v)}{h^2}=\frac{\Psi_h(z)}{h^2z}.
\]
The ratio of the first two times the third equals $z\Psi_h'(z)/\Psi_h(z)$. Differentiating $\Psi_h(z(v))=z(hv)$ shows that its logarithm is $D_0(hv)-D_0(v)$. The supplementary factor is essential.
\end{proof}

\subsection{Confluence and the normalized columns}
Set $\mathcal Z_Q=\exp F_Q(tJ)$ in the ordinary single shift. Write $H_\infty(Q)$ for the cyclic row matrix of \cross{twosectors}. The basis with columns $H_\infty(Q)^{-1}$ makes the step $\exp(tJ)$.

\begin{theorem}\label{w24:thm:reallysame}
Restore the graded frames on the real endpoint operators from the rational jets, and then use the basis $H_\infty(Q)^{-1}$. The resulting prime and winding matrices are
\begin{equation}\label{w24:eq:realZ}
         \mathcal Z_Q D(p)\mathcal Z_{Q^p}^{-1},
           \qquad \mathcal Z_Q\mathcal Z_{Q^h}^{-1}.
\end{equation}
They extend continuously through one. In every finite weight the limiting change satisfies
\begin{equation}\label{w24:eq:zetaseries}
         \log\mathcal Z_1=
         \sum_{r=3}^d(-1)^r c_r^\circ (r-1)!\,\zeta(r)\,J^r .
\end{equation}
In the original endpoint coordinates the normalized columns are $H_\infty(Q)^{-1}\mathcal Z_Q$. They give the splitting of Theorem~\ref{w24:thm:spectral} for these comparisons.
\end{theorem}
\begin{proof}
Let $H^0$ have the stripped rows $e(\log A)^j$ of \cross{primetrace}. Then $H_\infty=D(t)^{-1}H^0 D(u)$ with $u=Q-1$. In the stripped cyclic basis the prime matrix is $\exp j_p^{\rm pr}(Q,J)$ and the unit matrix is $D(1/h)\exp j_h^{\rm un}(Q,J/h)$ by \eqref{w24:eq:unitrowv}. Passing to the stated basis multiplies on the left by $D(t)^{-1}$ and on the right by $D(pt)$ or $D(ht)$. Using $J D(b)=bD(b)J$ gives $\exp j_p^{\rm pr}(Q,tJ)D(p)$ and $\exp j_h^{\rm un}(Q,tJ)$. Lemma~\ref{w24:lem:realproducts} gives \eqref{w24:eq:realZ}. The same calculation restricts to a tail after division by the initial diagonal, as in \cross{twosectors}.

For $0<Q<1$ the factorization in Lemma~\ref{w24:lem:allshells} gives
\[
    [v^r]E_Q(v)= c_r^\circ\sum_{j,a\ge1}a^{r-1} Q^{ja}
                               \quad(r\ge3).
\]
The first two degrees vanish. At $Q>1$ use $E_Q(v)=E_{1/Q}(-v)$ by $K(T)=K(1/T)$. For $x>0$ the function $x^r\sum_{a\ge1}a^{r-1}e^{-ax}$ is bounded and has limit $(r-1)!$ at zero. Indeed apply $(-d/dx)^{r-1}$ to $(e^x-1)^{-1}$, using its simple pole at zero and exponential decay at infinity. With $x=j|t|$ the terms after scaling are bounded by a constant times $j^{-r}$. Dominated convergence gives \eqref{w24:eq:zetaseries} on both sides, as $D_0(tJ)\to0$.

The matrices \eqref{w24:eq:realZ} satisfy both interchanges by cancellation. Since $\mathcal Z_Q$ is unipotent, the new columns have the prescribed diagonal $C(Q)^{-i}$. Theorem~\ref{w24:thm:spectral} gives the asserted uniqueness for this system of maps.
\end{proof}

\begin{example}[Two contributions beyond the quadratic term]
We obtain $(\log\mathcal Z_1)_{03}=-2\zeta(3)$ and $(\log\mathcal Z_1)_{04}=3\zeta(4)$ when these entries exist. The coefficient of $J^3$ in the logarithm of the residual after removing $D(p)$ on the right at confluence is $-2(1-p^{-3})\zeta(3)$. At weight four the real logarithm of the splitting is nonzero although the bounded prime class vanishes. A change of frame at the real place and an obstruction to a bounded change at a finite place are different invariants.
\end{example}

The first four positive weights are enough to see the difference between the finite and real calculations. In Figure~\KLink{zeta-rows} the fourth superdiagonal is visible only in the real calculation.
\KDiagram{zeta-rows}{On five grades the dots occupy the third superdiagonal. At the real place a further term appears in the corner. The left panel records the bounded prime classes at $p=2,3$, and the right panel records $\log\mathcal Z_1$.}

%
\subsection{From the endpoint to the entire cyclic comparison}
There is a further consequence of using all Taylor coefficients of the primitive. We can now recover the original comparison in the spatial variable from the same rational expressions. We work first with the explicit restored two-state step before the change to a regular lattice.

Write $y=1/x$, $u=q-1$ and
\[
  A_q(y)=(I+uN)(I+uM/(1-y)).
\]
For a prime take $(l,m)=(p,1)$, and for a winding take $(l,m)=(1,h)$. Put $k=lm$ and use
\[
 L(y)=A_q(q^{1-m}y)\cdots A_q(q^{-1}y) A_q(y),\qquad
 R(y)=A_{q^k}(y^l)
\]
with exactly $m$ factors on the left. These symbols $L(y),R(y)$ denote matrices here. In the finite case the coefficients are in the scalar puncture of \cross{puncture} with bounded scalar denominators. In the real case we set $q=Q\ne1$.

\begin{theorem}[Determination on the cyclic chart]\label{w24:thm:spatialjets}
Fix the two-state step and the prime or unit label. Given $B_0$ with $L_0B_0=B_0R_0$, where the subscripts denote constant terms, there is a unique formal matrix $B(y)$ with that constant term satisfying
\begin{equation}\label{w24:eq:spatialB}
                    L(y)B(y)=B(q^{-m}y)R(y).
\end{equation}
Each coefficient is obtained from $B_0$ by a rational linear operation over $\Q(q)$, defined in both coefficient rings.

Apply these operations to the endpoint matrices given by the rational jets of Theorem~\ref{w24:thm:jetformula} and the two-state row rule, with restored graded frames. At every fixed spatial degree the same rational expressions converge at the finite place to the expansion of the original punctured comparison and at the real place to the comparison in the frame $F_\infty\mathcal Z_Q$. At the finite place these coefficients determine the comparison on the entire completed punctured chart. Its regular extension with the prescribed punctured identification is unique.
\end{theorem}
\begin{proof}
In degree $j>0$ the equation is
\begin{align*}
  (1-q^{-mj})B_j+\mathcal N_j B_j
     &=\sum_{i=1}^j\big(q^{-m(j-i)} B_{j-i}R_i-L_i B_{j-i}\big),\\
  \mathcal N_j X&=(L_0-I)X-q^{-mj}X(R_0-I).
\end{align*}
Left and right multiplication commute and each of the two raising matrices has power $d+1$ zero. Hence $\mathcal N_j^{2d+1}=0$ by the binomial theorem. The inverse operator is the finite sum
\[
          \sum_{a=0}^{2d}
                 \frac{(-\mathcal N_j)^a}{(1-q^{-mj})^{a+1}}.
\]
The denominator is a Laurent unit at each finite precision and is nonzero on the two open real intervals. This proves the first assertion and continuity at each fixed spatial degree. The recursion is defined on arbitrary input matrices even before checking the constant equation.

For the finite limit, Proposition~\ref{w24:prop:actualendpoint} and \eqref{w24:eq:unitrowv} identify the endpoint, and \cross{compatibility} supplies a solution of \eqref{w24:eq:spatialB} on the punctured chart. For the real limit Theorem~\ref{w24:thm:reallysame} gives the endpoint. On the spatial germ the solution in the original coordinates is
\[
    S^\infty_Q(y)\, B_0\,S^\infty_{Q^k}(y^l)^{-1} .
\]
Indeed $(Q^{-m}y)^l=Q^{-k}y^l$, so the two equations of Lemma~\ref{w24:lem:inftyframe} reduce the square to the constant one. That lemma also gives analytic convergence on $|y|<1$. Formal uniqueness identifies both limits coefficient by coefficient. Composition recovers the comparisons of \eqref{w24:eq:combinedpower} wherever they are defined.

To check finite-place detection, $w=y/(y-1)$ is an invertible formal substitution at zero, its own inverse. Modulo $p^b$ a punctured chart element has a lower bound on powers of $u$ and polynomial coefficients in $w$ at each such power. An expansion zero in $y$ therefore has every polynomial coefficient zero. Passing through all $b$ and clearing any scalar denominator proves injectivity. This argument gives a direct reconstruction as well. Substitute back to $w$ and read each Laurent coefficient as a polynomial, using existence from Part~5 to guarantee the bounds. Theorem~\ref{w24:thm:regular} gives the last assertion, with the first band of Lemma~\ref{w24:lem:firstband}.
\end{proof}

\begin{example}[First positive spatial coefficient]
Take the single letter $Y$ and a prime return. The upper entry of $A_q$ is $u/(1-y)$. The diagonal of $B$ is $(1,P)$. Comparing upper entries yields
\[
     (1-q^{-j})B_{j;01}=uP\,(\mathbf1_{p\mid j}-1)
                          \qquad(j>0).
\]
In particular $B_{1;01}=-qP$ and $B_{p;01}=0$. The positive modes alone leave the constant undetermined. The endpoint calculation gives it in the original punctured frame. In higher rank the constant enters the recurrence through products with the positive modes.
\end{example}

The theorem concerns limits in each fixed degree. It uses existence from the cyclic construction to recover the growth conditions on the puncture. We have not exchanged the spatial series with the limiting procedure on all marked tests.

\subsection{What the common construction identifies}
At infinity we can replace $F_\infty(Q,x)$ of \eqref{w24:eq:frameinfty} by $F_\infty(Q,x)\mathcal Z_Q$. The extra matrix commutes with $J$. Thus the logarithmic transport on each component is unchanged, and \eqref{w24:eq:generalreal} gives exactly \eqref{w24:eq:realZ} at the endpoint in the specified basis. The transition on the negative axis is changed by the corresponding change of frame. Corollary~\ref{w24:cor:realunique} identifies the resulting real system with the earlier one. In particular we have derived the higher endpoint comparisons from the rational products without imposing a diagonal arithmetic model.

\begin{center}
\begin{tikzpicture}[>=stealth,font=\small]
\node (t) at (0,0) {finite rational products and their jets};
\node (a) at (-3.2,-1.35) {punctured arithmetic rows};
\node (b) at (3.2,-1.35) {real spectral rows};
\node (c) at (-3.2,-2.65) {integral maps with classes $\lambda_{p,r}$};
\node (d) at (3.2,-2.65) {columns $H_\infty^{-1}\mathcal Z_Q$};
\draw[->] (t)--node[above left] {return} (a);
\draw[->] (t)--node[above right] {real limit} (b);
\draw[->] (a)--node[left] {\cross{classlattice}} (c);
\draw[->] (b)--node[right] {\eqref{w24:eq:realZ}} (d);
\end{tikzpicture}
\end{center}

The two vertical arrows have different domains. The left uses the regular lattice and, to descend, the marked comparison of \cross{localapplication}. The right uses analytic regularity at the attracting endpoint and the common positive character. The formulas give a common calculation from these inputs. They do not derive the full marked witness groupoid and the real comparison functor from an independently specified absolute geometry. In particular we have no such recognition theorem forcing these local realizations, their normal lattice and the based real measurement simultaneously. The determinant of the extra real matrix is one, so it leaves the degree calculation for the given metric unchanged. An intrinsic choice of that metric on an independent source remains to be justified.
\par\FloatBarrier\Needspace{8\baselineskip}

\par\clearpage
\expandafter\xdef\csname KMbackstate24part\endcsname{\number\value{part}}
\expandafter\xdef\csname KMbackstate24chapter\endcsname{\number\value{chapter}}
\expandafter\xdef\csname KMbackstate24section\endcsname{\number\value{section}}
\expandafter\xdef\csname KMbackstate24subsection\endcsname{\number\value{subsection}}
\expandafter\xdef\csname KMbackstate24subsubsection\endcsname{\number\value{subsubsection}}
\expandafter\xdef\csname KMbackstate24equation\endcsname{\number\value{equation}}
\expandafter\xdef\csname KMbackstate24figure\endcsname{\number\value{figure}}
\expandafter\xdef\csname KMbackstate24table\endcsname{\number\value{table}}
\expandafter\xdef\csname KMbackstate24footnote\endcsname{\number\value{footnote}}
\expandafter\xdef\csname KMbackstate24tocdepth\endcsname{\number\value{tocdepth}}
\expandafter\xdef\csname KMbackstate24secnumdepth\endcsname{\number\value{secnumdepth}}
\expandafter\xdef\csname KMbackstate24theorem\endcsname{\number\value{theorem}}

\addtocontents{toc}{\protect\clearpage\protect\suppcontents\protect\centerline{\protect\textsc{Contents of the supplements}}\protect\medskip}
\addtocounter{figure}{2}
\setcounter{part}{152}
\renewcommand{\partname}{Supplement}
%
\par\Needspace{10\baselineskip}
\begingroup
\setcounter{section}{0}
\renewcommand{\thesection}{\arabic{section}}
\renewcommand{\theHsection}{s153.\arabic{section}}
\renewcommand{\theHtheorem}{s153.\thesection.\arabic{theorem}}
\renewcommand{\theHequation}{s153.\thesection.\arabic{equation}}
\newcommand{\CT}{\operatorname{CT}}
\newcommand{\sqb}[2]{\genfrac{[}{]}{0pt}{}{#1}{#2}_{\!q}}
\newcommand{\DD}{\mathcal D}
\newcommand{\F}{\mathbb F}
\newcommand{\Bcal}{\mathcal B}
\newcommand{\Mref}[1]{\cite[\S#1]{w24:s153:K}}
\newcommand{\opref}[2]{\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/#1-December-11-2026/build/main.tex}{\emph{#2}}}
\addtocontents{toc}{\protect\vspace{-2pt}}
\part[Gaussian binomial returns]{Gaussian Binomial Returns and~the~Absolute~Shtuka~Comparison}\label{w24:volume:s153}
\markboth{KOMOREBI P.}{\MakeUppercase{Supplement 153. Gaussian binomial returns}}
\noindent {\small\textsc{Abstract.} We construct a family of terminating solutions of the cyclic two-state equation from exterior and symmetric powers of ordinary jets on the ordered projective line. Their leading coefficients are centered Gaussian binomial coefficients. Prime and winding ratios determine all endpoint jets of the punctured comparisons. The ordinary central binomial sequence recovers the normalized prime classes by a factorial quotient, and its real moments recover the confluence matrix and the based length. We also determine exactly how much of a characteristic-$p$ Witt witness can be seen by a unipotent flag of fixed length. The comparison still requires a marked source and a choice of primitive character.\par}
\section{Introduction}
Consider the two integer sequences
\[
             b_n=\binom{2n}{n},\qquad
             a_n(1)=(-1)^n\binom{2n-1}{n-1}\quad(n\ge1).
\]
The identity $b_n=2(-1)^na_n(1)$ is elementary. We ask which data of a filtered comparison we can recover before and after specializing a polynomial lift of this identity. The two trace constructions of Section~\ref{w24:s153:sec:geometry} give the lift
\begin{equation}\label{w24:s153:eq:base}
 B_n(q)=\sqb{2n}{n},\qquad
 a_n(q)=(-1)^n q^{-n(n-1)/2}\sqb{2n-1}{n-1}.
\end{equation}
The brackets denote Gaussian binomial coefficients. We set $B_0=a_0=1$. The coefficient $a_n$ is an integer Laurent polynomial. It counts, with the displayed sign and centering, partitions in an $(n-1)$ by $n$ rectangle. We will use the elementary product formula, which also follows from the recursion separating partitions according to whether a maximal part occurs.

\subsection{The comparison problem}
At infinity the alternating system of \cite{w24:s153:K} has one nilpotent shift in each length. Its bounded comparison classes $\lambda_{p,r}$ survive at odd weights. The prime and real systems have different coefficient rings. We ask for one explicit arithmetic input from which both calculations follow. The statements that use \cite{w24:s153:K} refer to its specified cyclic systems. We do not assume an identification with an independent absolute geometry.

The prime class of weight $r$ is recovered here with the factor $(r-1)!$. For $x$ a nonnegative multiple of $p$ put $b(x)=b_x$. The analytic germ determined by
\[
            x\longmapsto \log_p\frac{b(x)}{b(x/p)}
\]
has coefficient $(r-1)!\lambda_{p,r}$ in degree $r$. At the real place the same moments determine the log of the confluence matrix by a reflection identity. At $q\ne1$ the centered coefficients themselves recover the two semilinear comparisons. We prove the statements separately to specify precisely where each limit takes place.

\subsection{Relation to the motivating papers}
The path construction in \cite{w24:s153:OZ} compares several realizations of a common object. Its relative faces at distinct ordinary endpoints also give the simplices of iterated integration for the real equation here. The orbit theorem of \cite{w24:s153:OM} requires a compatible cohomological presentation. A family of numerical coefficients does not supply one. The tensor functionals of \cite{w24:s153:OA,w24:s153:OT} concern placed tensors with local norms. We do not use them to assign a primitive vector to our normal line.

The filtration on positive Witt coordinates in \cite{w23:OpenAIVojta} and the use of integral probes in \cite{w24:s153:OB} suggest a separate question about the smallest weight needed to distinguish two arrows with identical endpoints. We compute that weight below. No theorem on transcendence, heights or the abc conjecture is used in our proofs.

\begin{center}
\begin{tikzpicture}[>=stealth,font=\small]
\node (a) at (0,0) {centered Gaussian coefficients $a_n(q)$};
\node (b) at (-3.3,-1.35) {terminating solutions};
\node (c) at (3.3,-1.35) {ordinary moments $b_n$};
\node (d) at (-3.3,-2.68) {prime and winding jets};
\node (e) at (3.3,-2.68) {prime classes and real length};
\draw[->] (a)--node[above left] {interpolation} (b);
\draw[->] (a)--node[above right] {$q=1$} (c);
\draw[->] (b)--node[left] {ratios} (d);
\draw[->] (c)--node[right] {two limits} (e);
\end{tikzpicture}
\end{center}

%
\section{Ordinary jets on the ordered line}\label{w24:s153:sec:geometry}
Let $C=\mathbb P^1_{\Z}$ with three ordered sections $o,e,b$ represented by $0,1,\infty$. Use the group of automorphisms fixing $o,b$ separately. In the coordinate $x$ taking $e$ to one these are dilations. Indeed locally a projective matrix fixing the two coordinate lines is diagonal, and its ratio is unchanged under a scalar change of matrix. Conversely every unit gives such a dilation. Its character on the cotangent at $o$, with pullback by $x\mapsto qx$, is $q$. In particular this character is primitive. We let the third point fix the coordinate and allow it to move under the dilation. Fixing all three points in the group action would leave only the identity.

\subsection{An exterior trace}
For $n\ge1$ take $\mathcal E_n=H^0(C,\omega_{C/\Z}^{\,1-n})$. On the affine chart the basis
\[
           x^i(dx)^{1-n},\qquad 0\le i\le 2n-2
\]
extends at infinity. Indeed in $y=1/x$ the exponent of $y$ becomes $2n-2-i$, which also proves that the list is exhaustive. These sections have weights $1-n,\ldots,n-1$. All modules in the following identities are free over $\Z$ and the identities are Laurent polynomial laws.

\begin{proposition}\label{w24:s153:prop:exterior}
For pullback by dilation we have
\[
          a_n(q)=(-1)^n\operatorname{Tr}
                    \left(q\mid\bigwedge^{n-1}\mathcal E_n\right).
\]
\end{proposition}
\begin{proof}
For consecutive weights $0,\ldots,m-1$ the exterior trace in degree $j$ is $q^{j(j-1)/2}\sqb{m}{j}$. Choose $j$ strictly increasing indices and subtract $0,1,\ldots,j-1$ from them. This gives weakly increasing indices between $0$ and $m-j$, the rectangle enumerated by the Gaussian coefficient. Shifting all weights by $1-n$ adds $(n-1)(1-n)$ to the total exponent in degree $n-1$. Combining this with $(n-1)(n-2)/2$ gives the centering in \eqref{w24:s153:eq:base}.
\end{proof}

For $n=3$ the five weights give ten pairs. In Figure~\KLink{pairs} the two pairs $(-2,2)$ and $(-1,1)$ both contribute to the constant coefficient.
\paperfigure{05}{pairs}{The second exterior power for weights $-2,-1,0,1,2$. Grouping pairs by their sum gives the coefficients of the trace.}

\subsection{The entire polynomial without interpolation}
The structure sheaf of the $n$th neighborhood cut out by $\mathcal I_o^n$ gives the ordinary jet algebra $E_n=\Z[x]/(x^n)$. Put $E_0=0$. We consider a graded trace pairing built from exterior powers of this algebra as a module and symmetric powers of its dual. Use $X$ as a variable of the trace polynomial.

\begin{theorem}[The jet formula]\label{w24:s153:th:jetsource}
For $n\ge0$ put
\[
 U_n(X)=\sum_{j\ge0}(-X)^j
       \operatorname{Tr}\left(q\mid
             \bigwedge^j E_n\otimes\operatorname{Sym}^j E_n^\vee\right).
\]
Then $U_n$ has degree $n$ and top coefficient $a_n(q)$. For $1\le j\le n$,
\begin{equation}\label{w24:s153:eq:middle}
 [X^j]U_n=(-1)^jq^{-nj+j(j+1)/2}
                \sqb{n}{j}\sqb{n+j-1}{j}
       =\prod_{l=0}^{j-1}
           \frac{\Delta(q^l)-\Delta(q^n)}{\Delta(q^{l+1})}.
\end{equation}
Consequently the entire cyclic equation of Theorem~\ref{w24:s153:th:step} is realized on this family. Its polynomial dependence of degree at most $j$ on the spectral value at spatial degree $j$ follows from the trace formula.
\end{theorem}
\begin{proof}
The weights of $E_n$ are $0,\ldots,n-1$. The weights of $E_n^\vee$ form the same interval shifted by $1-n$. A symmetric monomial uses weakly increasing indices, so its trace is $q^{j(1-n)}\sqb{n+j-1}{j}$. Multiply by the exterior trace and the sign. At $j=n$ we obtain \eqref{w24:s153:eq:base}. Higher exterior powers vanish.

For the last equality of \eqref{w24:s153:eq:middle} use
\[
 \Delta(q^l)-\Delta(q^n)=-q^{-n}(1-q^{n-l})(1-q^{n+l}),
 \qquad \Delta(q^{l+1})=q^{-l-1}(1-q^{l+1})^2 .
\]
Multiplying gives the two Gaussian factors. At $j>n$ the product vanishes because $l=n$ occurs. Thus one polynomial in $\Delta(q^n)$ works for every $n$ in each fixed degree. The case $n=0$ contributes only the unit. Although we computed the product in the rational function field, the trace gives its integral interpretation before specialization. In particular no vanishing denominator needs to be inverted at a root of unity.
\end{proof}

\begin{example}
For $n=2$ the jet weights are $0,1$. In degree one the negative trace of $E_2\otimes E_2^\vee$ is $-(2+q+q^{-1})$. In degree two the product of the determinant $q$ and the symmetric trace $1+q^{-1}+q^{-2}$ gives $1+q+q^{-1}$. The latter also occurs as the trace on the three global vector fields.
\end{example}

The alternating sign and the use of matching exterior and symmetric degrees specify a functor on the ordered line. The theorem derives the polynomials for that functor without a chosen Frobenius matrix or winding matrix. A characterization of this functor among all possible constructions on the marked line would be stronger.
%
\section{Recovering the letter and the prime marking}
There is a preliminary issue of normalization. The coefficients $a_n(q)$ are symmetric in $q,q^{-1}$. Can we recognize the arithmetic torus if we retain their algebra of functions and forget which Laurent variable was used? We consider the universal algebra over $\Z$ before specialization. We distinguish the algebra itself from the space of roots of the quadratic it determines.

\begin{theorem}[The spectral double cover]\label{w24:s153:th:eigen}
Let $S$ be the subalgebra of $\Z[q,q^{-1}]$ generated by the distinguished sequence $a_n(q)$. Then $S=\Z[z]$ with $z=a_2-3$. Form the algebra of a chosen root
\[
                 R=S[T]/(T^2-(z+2)T+1).
\]
The following properties hold.
\begin{enumerate}
\item The scheme $\operatorname{Spec} R$ has a unique group scheme law with identity given by the root $1$ above $z=0$. Its group endomorphisms are integer powers. Its Frobenius lift as a group endomorphism at each $p$ is uniquely $T\mapsto T^p$.
\item Let $I$ be the augmentation ideal. In $R$ the image ideal of $I$ under pullback by the prime lift satisfies
\[
          (F_p^*I:I)=(1+T+\cdots+T^{p-1}).
\]
This defines the first cyclotomic divisor, including at two. The ratio of the comparison on the ideal to its action on the conormal fiber at one has coefficient $[p]_T/p$ over $\Q$.
\item The involution interchanging roots preserves the primitive lattice in $I/I^2$. The normalized real lattice in Theorem~\ref{w24:s153:th:real} is compatible with this involution.
\end{enumerate}
\end{theorem}
\begin{proof}
The product for the Gaussian binomial gives
$\sqb{m}{k}\big|_{q\mapsto q^{-1}}=q^{-k(m-k)}\sqb{m}{k}$.
The centering in \eqref{w24:s153:eq:base} therefore makes $a_n$ symmetric. Every symmetric Laurent polynomial is a polynomial over $\Z$ in $q+q^{-1}$ by the two-term recurrence for $q^j+q^{-j}$. Conversely $a_2=1+q+q^{-1}$. This proves the first algebra assertion, including algebraic independence of $z$ by the highest power of $q$.

The quadratic makes $T$ a unit with inverse $z+2-T$. Eliminating $z$ gives $R=\Z[T,T^{-1}]$ and $z=\Delta(T)$. The other root is $T^{-1}$. Over $\Z$ the only root above zero is one, with the full scheme fiber retaining its double structure. A candidate multiplication pulls $T$ back to a unit of $\Z[T_1^{\pm1},T_2^{\pm1}]$. Every such unit is a signed monomial by comparing extreme exponents in each variable with those of an inverse. The two identity equations force $T_1T_2$, which does give a group law. The same units argument gives $T^k$ for an endomorphism. Equality with $T^p$ in the Laurent polynomial ring modulo $p$ forces $k=p$, including when $p=2$.

The augmentation has generator $T-1$. Factoring $T^p-1$ proves the ideal identity by cancellation in the universal domain. On $I/I^2$ the multiplier is $p$. The normalization on the ratio of the line and its conormal fiber is therefore $[p]_T/p$. We form the integral ideal and the map before base change. Recomputing an ideal quotient after specialization to a zero divisor would not justify the same conclusion.

Finally under inversion the generator of $I$ changes by $-T^{-1}$ and its conormal generator by $-1$. Hence on the normalized line $I\otimes(I/I^2)^\vee$ the pullback from $1/Q$ to $Q$ has multiplier $Q^{-1}$. The identity $H(1/Q)=QH(Q)$ proves lattice compatibility.
\end{proof}

\begin{example}[Why the double cover matters]
On the base the prime self-map is $z\mapsto\Psi_p(z)$, where $\Psi_p(\Delta(T))=\Delta(T^p)$. After pullback,
\[
        \frac{\Delta(T^p)}{\Delta(T)}
                 =T^{1-p}[p]_T^2 .
\]
In particular the scalar discriminant records a square. At two, $\Psi_2(z)=z(z+4)$ and the extra factor pulls back to $(T+1)^2/T$. On the cover the ideal quotient in Theorem~\ref{w24:s153:th:eigen} gives the single factor $T+1$. It retains the actual integral equation without taking a square root in a ring with torsion.
\end{example}

The quadratic is also the characteristic polynomial of the step at spatial infinity in Theorem~\ref{w24:s153:th:step}. Thus adjoining an eigenvalue gives a concrete source of the double cover. This conclusion is relative to retaining the distinguished polynomial family and that eigenvalue construction. It does not force an arbitrary space with only numerical moments to carry such a cover.
%
\section{Termination determines the step}
Use $\Delta(T)=T+T^{-1}-2$, $K(T)=1/\Delta(T)$ and $\delta_n=\Delta(q^n)$. These are the spectral coordinate of the cyclic letter and its values on positive powers. Take $q$ indeterminate. We give a characterization that fixes both the degree hypothesis and the normalization.

\begin{theorem}\label{w24:s153:th:step}
There is a unique system $U(x,z)=\sum_{j\ge0}c_j(z)x^j$ over $\Q(q)$ with $c_0=1$, $\deg c_j\le j$, such that $U(x,\delta_n)$ is a polynomial of degree $n$ and leading coefficient $a_n(q)$ for all $n\ge0$. With $\sigma x=qx$ it satisfies
\begin{equation}\label{w24:s153:eq:scalar}
     \Delta(\sigma)U=z\frac{x}{x-1}U .
\end{equation}
Thus on the column $(U,(1-\sigma^{-1})U)^{\mathsf t}$ the step is
\[
             \begin{pmatrix}1+zf&1\\zf&1\end{pmatrix},
                    \qquad f=x/(x-1).
\]
\end{theorem}
\begin{proof}
The $j$ distinct nodes $\delta_0,\ldots,\delta_{j-1}$ are zeros of $c_j$. Its value at $\delta_j$ fixes the remaining scalar. For $j>0$ the answer is
\[
     c_j(z)=-\frac z{\delta_j}\prod_{i=1}^{j-1}(1-z/\delta_i).
\]
Indeed
\[
     1-\frac{\delta_n}{\delta_i}=
             \frac{(1-q^{i+n})(1-q^{i-n})}{(1-q^i)^2}.
\]
The factors $1-q^{i-n}$ for $i<n$ supply $(-1)^{n-1}q^{-n(n-1)/2}$ times $\prod_{i=1}^{n-1}(1-q^i)$. Multiplying the remaining factors and using the initial minus sign gives $a_n(q)$. Now $\delta_j c_j=(\delta_{j-1}-z)c_{j-1}$. Summation gives $(1-x)\Delta(\sigma)U=-xzU$. Taking the backward difference gives the two rows.
\end{proof}

For example, $U(x,\delta_2)=1-(q+2+q^{-1})x+(q+1+q^{-1})x^2$. Changing $c_j$ by a multiple of $\prod_{i=0}^j(z-\delta_i)$ would preserve the zeros and the prescribed leading values. The degree restriction excludes exactly this ambiguity. The resulting step agrees with the stripped step of \cite[\involume{ch:puncture}{\S13}]{w24:s153:K}. For its alternating realization use the ordered rows $z^i(1,0),z^i(0,1)$, truncate by weight and restore the diagonal as in \cite[\involume{ch:compatibility}{\S16}]{w24:s153:K}.

\section{Recovery on the completed puncture}
Fix $p$, let $u=q-1$ and write
\[
     L=\varprojlim_b(\Z/p^b)[[u]][1/u] .
\]
At fixed $b$ the topology is the Laurent topology in $u$. The prime branch uses $n$ divisible by $p$. A winding has fixed label $h\ge1$ prime to $p$. Define
\[
 A_p(n)=\frac{a_n(q)}{a_{n/p}(q^p)},\qquad
 A_h^{\rm un}(n)=\frac{a_n(q)}{a_n(q^h)} .
\]
All factors $q^j-1$, $j>0$, are Laurent units, since their order modulo $p$ is $p^{v_p(j)}$ with nonzero leading coefficient.

\subsection{The finite identities}
Write $\Psi_h(\Delta(T))=\Delta(T^h)$, $g_h(Z)=\Delta(Z^h)/\Delta(Z)$. Use the two kernels
\[
 L_p(Z,z)=\prod_{i=1}^{p-1}(1-zK(q^iZ)),\qquad
 L_h^{\rm un}(Z,z)=\frac{1-zK(Z)}{1-\Psi_h(z)K(Z^h)} .
\]
For the latter cancel the common factor $\Delta(Z)-z$ to get $g_h(Z)$ divided by the divided difference of $\Psi_h$ at $\Delta(Z)$ and $z$. This gives $L_h^{\rm un}(1,z)=h^2 z/\Psi_h(z)$.

\begin{lemma}\label{w24:s153:lem:ratio}
We have the identities
\begin{align}
 A_p(n)&=\prod_{j=0}^{n/p-1}L_p(q^{pj},\delta_n),\label{w24:s153:eq:P}\\
 A_h^{\rm un}(n)&=\frac{g_h(q^n)}{h^2}
                  \prod_{j=0}^{n-1}L_h^{\rm un}(q^j,\delta_n).\label{w24:s153:eq:W}
\end{align}
\end{lemma}
\begin{proof}
In the leading coefficient of Theorem~\ref{w24:s153:th:step} the factors with indices divisible by $p$ give exactly the denominator of $A_p$, including the common initial minus sign. For the winding, divide the two leading products at the same index. This gives the product over $1\le j<n$. Reinserting the factor at zero requires the multiplier $\Psi_h(\delta_n)/(h^2\delta_n)=g_h(q^n)/h^2$.
\end{proof}

\subsection{Why the ratios suffice}
For each kernel write $b=q^p$ or $q$. Take the normalized primitive $\mathcal H$ of \cite[\involume{ch:unitpowers}{\S14}]{w24:s153:K} and \cite[\involume{ch:primepowers}{\S15}]{w24:s153:K}, with $\mathcal H(1,z)=1$ and
\[
                 \mathcal H(bZ,z)=L_\bullet(Z,z)\mathcal H(Z,z).
\]
In the winding case $\mathcal H=\exp J_h$ here. Define
\[
 P_\bullet(V)=S_\bullet(1+V)\mathcal H(1+V,\Delta(1+V)),
 \quad S_p=1,\qquad S_h^{\rm un}(Z)=g_h(Z)/h^2 .
\]
In the first equation $S_p$ is the constant function one. The new notation $S_\bullet$ is local to this section. At each degree in $V$ this expression uses finitely many degrees in $z$.

\begin{theorem}[Recovery of the punctured jets]\label{w24:s153:th:jets}
Let $n=p^k$, $V_k=q^n-1$. For either choice of ratio write $A(n)$ for that ratio and $b_i=[V^i]P_\bullet$. Then
\begin{equation}\label{w24:s153:eq:jets}
         b_j=\lim_{k\to\infty}
              \frac{A(p^k)-\sum_{i<j}b_i V_k^i}{V_k^j}
                          \qquad (j\ge0).
\end{equation}
For each fixed $j$ we may clear one scalar denominator before taking the limit at all finite precisions. In particular these ratios determine the actual prime and unit operators at infinity on every finite alternating word.
\end{theorem}
\begin{proof}
We justify the evaluation by truncating in $z$ first. Fix $j$ and choose $M$ with $2(M+1)>j$. As $\Delta(1+V)=V^2/(1+V)$, the terms of degree at most $M$ in the primitive suffice for $b_0,\ldots,b_j$. At each of these $z$ degrees the estimates of \cite[\involume{ch:unitpowers}{\S14}]{w24:s153:K} and \cite[\involume{ch:primepowers}{\S15}]{w24:s153:K} give bounded scalar denominators and, modulo $p^c$ after clearing them, a lower bound $-C-\alpha l$ for the Laurent order of the coefficient of $V^l$. Here $C,\alpha$ can depend on $M,c$. Finite products and multiplication by powers of $\Delta(1+V)$ preserve such a bound. Since the order of $V_k$ at each fixed precision tends to infinity, the truncated Taylor remainder divided by $V_k^j$ tends to zero. The order assertion follows, for example, from $V_k\in(p,u)^{k+1}$.

It remains to control the tail of the \emph{finite product} uniformly as $n$ increases. At every fixed $z$ degree telescoping identifies that product, including its supplementary factor, with the corresponding truncated primitive at $Z=q^n$. In the winding product each factor is integral in $\Z_p[[u,z]]$ by cancellation and the unit $h^2$ in the denominator. In the prime product each factor is $1-zK(q^i)$ with $p\nmid i$, so the coefficient of $z^a$ lies in $u^{-2a}\Z_p[[u]]$ regardless of $n$. On substitution $z=V_k^2/(1+V_k)$ and division by $V_k^j$, the omitted terms therefore have orders at least
\[
            (2a-j)\operatorname{ord}_u(V_k)-2a,\qquad a>M
\]
at the fixed precision. The lower bound tends to infinity uniformly in $a>M$. In the winding case the evaluated series equals the rational expression since the cancelled denominators are units there. This proves \eqref{w24:s153:eq:jets} without evaluating a primitive of unbounded $z$ degree in the punctured ring.

In cyclic row coordinates $v=\log Z$ the prime acts by multiplication by $P_p(e^v-1)$, and the unit acts on a row $f$ by $f(v/h)P_h^{\rm un}(e^{v/h}-1)$, by \cite[\involume{prop:actualendpoint}{Proposition 42.2} and \involume{eq:unitrowv}{(46.1)}]{w24:s153:K}. The change between $V$ and $v$ is made at each finite order over $L[1/p]$. The ratios thus determine the two rows in all weights.
\end{proof}

Combining Theorems~\ref{w24:s153:th:step} and \ref{w24:s153:th:jets} with \cite[\involume{thm:spatialjets}{Theorem 46.4}]{w24:s153:K} determines the entire punctured comparison in the stated cyclic class. At spatial degree $i>0$ the linear operator is $(1-q^{-hi})I$ plus a nilpotent operator for the winding, with $h=1$ for the prime. Its inverse is a finite geometric sum. Existence with the required spatial growth and regular extension still uses Part~5 of \cite{w24:s153:K}. In particular, the ratios are evaluated on the puncture before any test on which the divisor is a zero divisor.
%
\section{The ordinary factorial quotient at every prime}
The finite ratios give a second way to recover the scalar obstruction, now by specialization at $q=1$. We first account for the sign. At $q=1$ the ratio $A_p(n)$ is $(-1)^{n-n/p}b_n/b_{n/p}$. We remove this known sign before taking the logarithm. In this section $\log_p$ on $1+p\Z_p$ is the convergent logarithm series, including at two. We never evaluate a Laurent coefficient at $u=0$.

\subsection{A normalized unit average}
Let $B_j$ denote Bernoulli numbers with $B_1=-1/2$, and $\Bcal_j(X)$ the Bernoulli polynomials with generating function $te^{Xt}/(e^t-1)$. For $m\ge1$ write
\[
 V_{p,m}=\lim_{a\to\infty}p^{-a}
       \sum_{\substack{1\le i<p^a\\p\nmid i}}i^{-m}
     =\frac1p\sum_{i=1}^{p-1}\sum_{j\ge0}
        \binom{-m}{j}p^j i^{-m-j}B_j .
\]
We recall the argument to include the case $m=1$. On $0\le x<p^a$ the average of $\binom{x}{k}$ is $\binom{p^a-1}k/(k+1)$. Newton expansion shows that the average of $x^j$ has valuation at least $-\lfloor\log_p(j+1)\rfloor$. The generating function for those averages tends coefficientwise to $t/(e^t-1)$. This proves the same bound for $B_j$ and permits termwise passage to the limit in the binomial expansion on $i+p\Z_p$. The limiting average in $x$ is invariant under $x\mapsto-1-x$ by its generating function. The same tail estimate works after this substitution. Pairing $i$ with $p-i$ proves $V_{p,m}=0$ for odd $m$. For even $m$ we have
\begin{equation}\label{w24:s153:eq:res}
    p V_{p,m}\equiv\sum_{i=1}^{p-1}i^{-m}\pmod p .
\end{equation}
Indeed the terms $j\ge2$ vanish modulo $p$ by the bound, and $m$ is even in the term $j=1$ at two.

\begin{theorem}[Factorial recovery]\label{w24:s153:th:factorial}
There is a unique convergent power series on $p\Z_p$ interpolating
\[
      \mathfrak b_p(n)=\log_p\frac{b_n}{b_{n/p}}
                   \qquad (n\ge0,\ p\mid n)
\]
in the sense of a single Taylor expansion at zero converging on that closed disc. It has the expansion
\begin{equation}\label{w24:s153:eq:binseries}
 \mathfrak b_p(x)=
      \sum_{\substack{r\ge3\\r\ {\rm odd}}}
          -\frac{2^r-2}{r(r-1)} V_{p,r-1}\,x^r
       =\sum_{r\ge1}(r-1)!\lambda_{p,r}\,x^r .
\end{equation}
The second equality uses the normalization of \cite[\involume{thm:primeclasses}{Theorem 43.3}]{w24:s153:K}. Even the subsequence $n=p^k$ determines every coefficient.
\end{theorem}
\begin{proof}
Let $n=pN$. Removing multiples of $p$ from $(2n)!/(n!)^2$ leaves
\[
     \frac{b_n}{b_{n/p}}
       =\prod_{\substack{1\le a\le n\\p\nmid a}}(1+n/a)
       =\frac{\prod_{1\le a\le2n,\ p\nmid a}a}
                    {(\prod_{1\le a\le n,\ p\nmid a}a)^2}.
\]
In the last fraction group into blocks $i+pj$, $1\le i<p$. The constant factors $i$ cancel. The logarithm therefore equals $L_p(2n)-2L_p(n)$, where here
\begin{equation}\label{w24:s153:eq:block}
 L_p(x)=\sum_{i=1}^{p-1}\sum_{k\ge1}
      \frac{(-1)^{k+1}p^k}{k i^k}
      \frac{\Bcal_{k+1}(x/p)-B_{k+1}}{k+1}.
\end{equation}
This is the logarithm series for $1+pj/i$ summed over a block, since the divided Bernoulli difference sums the $k$th powers from $0$ to $N-1$. The logarithm is additive by the formal identity for convergent logarithms on this domain.

In the variable $x/p$ each polynomial summand in \eqref{w24:s153:eq:block} has coefficient valuations bounded below by
\[
       k-v_p(k)-v_p(k+1)-\lfloor\log_p(k+2)\rfloor .
\]
This tends to infinity, giving the claimed convergence and justifying coefficient extraction. For $r\ge2$, put $k=r-1+j$ and use
\[
 \frac1{k(k+1)}\binom{k+1}{r}=
              \frac{1}{r(r-1)}\binom{r+j-2}{j}.
\]
Then $[x^r]L_p=(-1)^r V_{p,r-1}/(r(r-1))$. The linear term cancels in the difference and the even degrees vanish by reflection. At odd $r$ one has $2^r-3-(-1)^r=2^r-2$, proving the identification with \cite[\involume{eq:classformula}{(43.7)}]{w24:s153:K}. A nonzero power series convergent on this disc has its first nonzero term strictly dominant sufficiently near zero. Thus equality at the powers $p^k$ forces equality as series.
\end{proof}

\begin{corollary}[Exact cubic order]\label{w24:s153:cor:cubic}
For $p=2,3$ and $a=v_p(n)\ge1$ we have
\[
       v_p(\mathfrak b_p(n))=3a-1,\qquad
       \lim_{k\to\infty}\frac{\mathfrak b_p(p^k)}{p^{3k}}
                    =-V_{p,2}=2\lambda_{p,3}.
\]
For $p=3$, or for $p=2$ and $a\ge2$, the same valuation holds for $b_n/b_{n/p}-1$.
\end{corollary}
\begin{proof}
By \eqref{w24:s153:eq:res} the average has valuation $-1$ at both primes in every even exponent. At two, $v_2(2^r-2)=1$ for odd $r\ge3$. Thus the coefficient of $x^r$ has valuation $-v_2(r-1)$. At three we have $v_3(2^r-2)=1+v_3(r-1)$ by expanding $4^{(r-1)/2}-1$ in powers of three, so the valuation is $-v_3(r)$. For $r\ge5$ odd, $v_2(r-1)$ and $v_3(r)$ are both less than $r-2$. Hence the cubic term is strictly dominant. The limit follows by the same expansion. The logarithm preserves the order of the difference from one on $1+3\Z_3$ and $1+4\Z_2$ by its first term. The displayed product belongs to the respective group in the stated cases.
\end{proof}

At $p=2,n=2$ the quotient is $3$ and the difference has valuation one, although the logarithm has valuation two. At $n=4$ the quotient is $35/3$ and the difference has valuation five. At $p=3,n=3$ the quotient is $10$ and the difference has valuation two. This explains why replacing the logarithm by the first difference at the initial dyadic level would change the result.

\section{The real realization of the same sequence}
For $0<Q<1$, write $(x;Q)_\infty=\prod_{j\ge0}(1-xQ^j)$. Consider
\[
  \mathcal B_Q(T)=\frac{(QT;Q)_\infty^2}
        {(Q;Q)_\infty(QT^2;Q)_\infty},\qquad
  \mathcal S_Q(T)=\frac{(QT;Q)_\infty(Q/T;Q)_\infty}
                             {(Q;Q)_\infty^2}.
\]
The products converge normally near $T=1$. The first is analytic on $|T|<Q^{-1/2}$ and satisfies $\mathcal B_Q(Q^n)=B_n(Q)=(1+Q^n)(-1)^n Q^{n(n-1)/2}a_n(Q)$ for $n>0$. The values at these nodes determine it uniquely there by accumulation at zero.

\begin{proposition}\label{w24:s153:prop:reflection}
Let $b_Q(v)=\log\mathcal B_Q(e^v)$ and $s_Q(v)=\log\mathcal S_Q(e^v)$ denote the local logarithms zero at $v=0$. Then
\[
      2s_Q(v)-s_Q(2v)=b_Q(v)+b_Q(-v).
\]
This determines the even germ $s_Q$ from $b_Q$. In the conventions of \cite[\involume{ch:spectralreal}{\S46}]{w24:s153:K} the logarithm determining the splitting is
\begin{equation}\label{w24:s153:eq:real}
    F_Q(v)=b_Q(v)+s_Q(v)-\log\left(\frac v2\coth\frac v2\right).
\end{equation}
For $Q>1$ use the expression at $1/Q$ with $v$ replaced by $-v$.
\end{proposition}
\begin{proof}
Multiplying the two reciprocal $\mathcal B_Q$ products gives $\mathcal S_Q(T)^2/\mathcal S_Q(T^2)$. On every even degree $r\ge2$ the operator on the left has multiplier $2-2^r\ne0$. For the second assertion use
\[
 \prod_{j\ge1}\frac{1-\Delta(T)K(Q^j)}
                      {1-\Delta(T)K(Q^jT)}
      =\prod_{j\ge1}\frac{(1-Q^j T)^3(1-Q^j/T)}
                            {(1-Q^j)^3(1-Q^j T^2)}
      =\mathcal B_Q(T)\mathcal S_Q(T).
\]
The winding supplement is the logarithm of $v\,(d/dv)\Delta(e^v)/(2\Delta(e^v))$ by \cite[\involume{lem:realproducts}{Lemma 46.1}]{w24:s153:K}. This proves \eqref{w24:s153:eq:real}. The reciprocal formula follows from $K(T^{-1})=K(T)$, or from the original product and the evenness of the supplement.
\end{proof}

\subsection{Moments at confluence}
Let $\mu$ be the distribution of $X=2-T-T^{-1}$ for $T=e^{i\theta}$ and normalized angle measure on the unit circle. It is supported on $[0,4]$. Then
\[
    \int X^n\,d\mu=\CT_T\big((1-T)^n(1-T^{-1})^n\big)
             =\sum_{j=0}^n\binom nj^2=b_n .
\]
Polynomial approximation on $[0,4]$ gives uniqueness among probability measures there. Thus this measure can be recovered from the integer data. Write $b(s)=\log\int X^s\,d\mu$ near zero and let $s_0$ be the even series, with zero constant term, defined by
\[
       2s_0(x)-s_0(2x)=b(x)+b(-x).
\]

Equal angular increments give a particularly useful picture of this measure. In Figure~\KLink{circle-moments} they give shorter increments of $X$ near either end of the interval.
\KDiagram{circle-moments}{The map $X=2-2\cos\theta$ on the upper semicircle. The lower semicircle gives the same distribution. The squared chord from $1$ is $X$, and its first four moments starting at order zero are $1,2,6,20$.}

\begin{theorem}\label{w24:s153:th:real}
For the ordinary single shift $J$ in weights $0,\ldots,d$ we have
\[
       \log\mathcal Z_1=b(J)+s_0(J)
       =\sum_{r=3}^d \frac{(-1)^r(2^r-3-(-1)^r)}r\zeta(r)J^r .
\]
For every positive based character $Q$ the same measure gives the positive multiplier
\begin{equation}\label{w24:s153:eq:metric}
 H(Q)=\frac{1}{|Q-1|}\int\log\left(1+\frac{\Delta(Q)}X\right)d\mu(X)
                      =\frac{\log Q}{Q-1}\quad(Q\ne1),\qquad H(1)=1.
\end{equation}
The lattice is $H(Q)\Z$ in the based frame and the log determinant cost in the convention of \cite[\involume{ch:forwardcomparison}{\S33}]{w24:s153:K} is $-d(d+1)\log H(Q)/2$.
\end{theorem}
\begin{proof}
Put $M(s)=\int X^s\,d\mu$. Since $X=4\sin^2(\theta/2)$, the integral is analytic for $\Re s>-1/2$ by local integrability also after logarithmic differentiation. Integration by parts gives $M(s+1)/M(s)=4(s+1/2)/(s+1)$ near the nonnegative real axis. For real $s\ge0$, the probability measures $X^n d\mu/M(n)$ concentrate at four. Indeed the mass of $[0,4-\epsilon]$ is bounded by a constant times $((4-\epsilon)/(4-\epsilon/2))^n$. Hence $M(n+s)/M(n)\to4^s$. Using the recurrence,
\[
   b(s)=s\log4+\sum_{j\ge1}\left(
        \log(1+s/j)-\log(1+s/(j-1/2))\right).
\]
The series converges normally near zero by the difference estimate $O(|s|/j^2)$, so the identity extends there. The linear term cancels since $2\sum_{j=1}^n1/j-2\sum_{j=1}^{2n}1/j\to-2\log2$. For $r\ge2$ the coefficient is $(-1)^r(2^r-2)\zeta(r)/r$. The reflection equation adds $-2\zeta(r)/r$ at even degrees only. This is the stated formula by \cite[\involume{thm:reallysame}{Theorem 46.2}]{w24:s153:K}.

For $Q\ne1$, $X+\Delta(Q)=|1-QT|^2/Q$. The average of $\log|1-QT|$ is zero for $Q<1$ by the absolutely convergent logarithm series, and $\log Q$ for $Q>1$ by reciprocal symmetry. The average of $\log X$ is $b'(0)=0$. Thus the integral in \eqref{w24:s153:eq:metric} is $|\log Q|$. The value at one follows by continuity. Using the primitive identity lattice of \cite[\involume{prop:primitiveanchor}{Proposition 28.1}]{w24:s153:K} in its given frame, the transfer and determinant now follow by taking powers of $1/H(Q)$ on the graded lines of weights $0,\ldots,d$.
\end{proof}

\begin{remark}
In the classical gamma notation the real formula is the logarithm of
$\Gamma(1+2s)/(\Gamma(1+s)^3\Gamma(1-s))$. The proof above derives the series directly from moments. In particular the even correction is essential. The logarithm of the ordinary binomial interpolation alone has a nonzero quadratic coefficient.
\end{remark}

\subsection{What the moments cannot mark}
The image of normalized angle measure under $T\mapsto T^k$ is again that measure, by splitting the circle into $k$ equal arcs. Thus replacing the letter by its $k$th power preserves every ordinary moment. But if $Q>1$ and $k>1$, then $H(Q^k)/H(Q)=k/(1+\cdots+Q^{k-1})<1$. Consequently the moments recover the based metric as a function of the character. They cannot distinguish a primitive letter from a multiple without additional data. The signed Laurent exponents in \eqref{w24:s153:eq:base} contain more information than their values at one.
%
\section{Which Witt witnesses can a flag detect?}
The two endpoint ratios above are scalar. We now give an independent test on the marked boundary where two arrows may have the same ordinary endpoints. For the filtration by cost we adopt the weight and energy on Witt slots used in \cite{w23:OpenAIVojta}, with explicit conventions below. The representation calculation is internal.

\subsection{The pure subgroup}
Work in characteristic $p$ on the $p$-typical boundary with frame $d=V(1)$. Here $V$ is Verschiebung and $F$ is Witt Frobenius. We have
\[
 K(R)=\{h\in W(R):dh=0\}=\ker F
      =\{(h_0,h_1,\ldots):h_j^p=0\text{ for all }j\}
\]
for every $\F_p$-algebra $R$. Indeed $V(1)h=V(Fh)$, $V$ is injective and $F$ raises each slot to the $p$th power. Write $K_s$ for the image under truncation to $s$ slots. It is represented by
\[
       A_s=\F_p[x_0,\ldots,x_{s-1}]/(x_0^p,\ldots,x_{s-1}^p)
\]
since a list of the indicated slots lifts by appending zeros. On the finite Witt ring the annihilator of $V(1)$ alone can be larger in its last slot. We use the truncation of the infinite kernel throughout.

For $j<s$ let $D_j$ extract the coefficient of $x_j$ in $A_s$ and put $D=D_0$. Use convolution multiplication on the dual of $A_s$, induced by Witt addition. The unit of this dual is evaluation at zero.

\begin{lemma}\label{w24:s153:lem:dist}
As an algebra $A_s^\vee=\F_p[D]/(D^{p^s})$, with $D^{p^j}=D_j$. For $0\le n<p^s$ with base $p$ digits $n_j$, the basis element dual to $D^n$ is $\prod_{j<s}x_j^{n_j}/n_j!$.
\end{lemma}
\begin{proof}
For a polynomial lift $P$ of a function on $K_s$, $D_j^p P$ is the coefficient of $t_1\cdots t_p$ in
\[
               P\left(\sum_{i=1}^p V^j[t_i]\right).
\]
First use free variables in the full Witt group. The coefficient is unaffected by reduction modulo $t_i^p$. Under the cyclic permutation of the $p$ variables every monomial of total degree $p$ except $t_1\cdots t_p$ occurs in an orbit of length $p$. On the diagonal the contributions of these other orbits sum to zero. The desired coefficient therefore equals the coefficient of $t^p$ in $P(pV^j[t])$. Since $pV^j[t]=V^{j+1}[t^p]$ in characteristic $p$, we get $D_{j+1}P$ if $j+1<s$, and zero otherwise. This also proves independence of the polynomial lift.

For $n=\sum n_jp^j$, evaluate $\prod_jD_j^{n_j}$ using $n_j$ separate variables in slot $j$. Modulo their squares the sum of the pure vectors has slot $j$ equal to their ordinary sum in that slot. Indeed Witt addition of fewer than $p$ letters within one slot has no surviving carry, since a carry has degree at least $p$ in those letters. This follows from the homogeneous ghost recursion with slot weights $p^j$. Vectors in distinct slots add by concatenation, as is seen on universal ghosts. Extracting the product of all the variables therefore pairs to $\prod_j n_j!$ on the monomial of these exponents and to zero on the others. This proves the asserted dual basis, including the empty product. There are $p^s$ elements, proving the algebra statement.
\end{proof}

\begin{theorem}[Sharp visibility on the boundary]\label{w24:s153:th:visible}
Let $\rho$ be a natural representation on a free filtered module over a characteristic-$p$ base with $d+1$ grades, acting trivially on each grade. Use an adapted frame and write $\rho([\epsilon])=I+\epsilon N$ for $\epsilon^2=0$. Then
\begin{equation}\label{w24:s153:eq:action}
          \rho(h)=\prod_{j\ge0}
                 \left(\sum_{i=0}^{p-1}
                    \frac{h_j^i N^{ip^j}}{i!}\right).
\end{equation}
The formula is finite since $N^{d+1}=0$. In particular every such action factors through slots $p^j\le d$. The cutoff is sharp for this class of representations. Two representations in the same filtered frame agree on all pure witnesses if and only if their tangent operators agree.
\end{theorem}
\begin{proof}
Locally in a finite free frame, the matrix coefficients of a natural action of $K$ are regular functions on its representing scheme, hence use finitely many variables. The action factors through some $K_s$ since the projection is surjective on points of every test ring. The finite free dual computation of Lemma~\ref{w24:s153:lem:dist} holds after arbitrary scalar extension. The representation is equivalently a module over this dual algebra. Indeed applying a linear functional to the group matrix and using the composition equation gives the multiplication rule, and the dual basis reconstructs the matrix. The element $D$ acts by $N$, which is strictly triangular by the graded hypothesis. This gives \eqref{w24:s153:eq:action}.

Conversely choose $s$ with $p^s>d$ and let $D$ act by a single upper shift of size $d+1$. The relation $D^{p^s}=0$ holds. On $V^j[\epsilon]$ the action is $I+\epsilon N^{p^j}$, nontrivial for each $p^j\le d$. This proves sharpness, without asserting that the given alternating matrices attain the maximum at every spatial point.
\end{proof}

\subsection{Mixed arrows and the degree of a probe}
Keep the full Witt coordinates. On a mixed open write $g$ for the change of marked matrix of \cite[\involume{ch:witt}{\S4}]{w24:s153:K}, $v$ for the divisor unit and $H$ for a solution of $g_{21}=dH$. Both divisor frames are taken to be $V(1)$, so $dv=d$. For a pure stabilizer use the additive matrix witness coordinate. The ordinary log witness on a unit chart differs by the prescribed invertible mark factor. The matrix composition law of \cite[\involume{e:3}{(4.3)}]{w24:s153:K}, or direct multiplication with the recorded witnesses, gives
\[
  H\longmapsto H+g_{11}h \quad\hbox{at the source},\qquad
  H\longmapsto H+g_{22}v h'\quad\hbox{at the target}.
\]
Here the first coordinates of $g_{11}$ and $g_{22}$ multiply to one, since $g_{21,0}=0$ and $\det g=1$. Thus these factors are units in characteristic $p$. For any Witt vector $b$, $bh=[b_0]h$ on $K$ because $V(c)h=V(cFh)=0$. Put
\[
                    \lambda=(g_{11})_0/((g_{22})_0v_0).
\]
The matching pure displacement is exactly $h'_j=\lambda^{p^j}h_j$ in every slot.

\begin{corollary}\label{w24:s153:cor:mixed}
In forward column convention, an invertible transport $T$ on one mixed arrow extends consistently to its whole witness torsor for fixed ordinary endpoint and frame data, respecting the two given pure actions, if and only if
\[
                           T N_i=\lambda N_j T .
\]
Such an extension is unique. In particular, two already functorial transports with matching pure tangent operators and the same value on one local arrow agree on that entire torsor.
\end{corollary}
\begin{proof}
All solutions differ by an element of $K$, and multiplication by $g_{11}$ is invertible. Prescribe the value at $H+g_{11}h$ to be $T\rho_i(h)$. Compatibility with postcomposition requires $T\rho_i(h)=\rho_j(h')T$. Its tangent equation is necessary. Raising it to powers in \eqref{w24:s153:eq:action} and using the formula for $h'$ proves sufficiency. The prescribed value obeys the composition law with further pure translations since $\rho_i$ is an action. This argument is local for faithfully flat choices of a first arrow. It does not choose its transport or prove a triple-overlap equation between different torsors.
\end{proof}

For a polynomial in the witness slots give $h_j$ weight $p^j$ and energy $jp^j$, extended additively on monomials. At fixed endpoints, a probe of energy less than $jp^j$ cannot distinguish $H$ from $H+V^j[\epsilon]$ for $j\ge1$. It uses only lower slots. The $j$th slot itself distinguishes the two since Witt addition is triangular and all lower displacement slots vanish. The same assertion holds with weight $p^j$. After a mixed change the first changed slot is multiplied by a unit, so the minimum for this test remains the same.

\begin{example}
At length three, slots zero and one can be visible at two and three. At primes at least five only slot zero can be visible. At length four slot two becomes visible at two, with weight four and energy eight. These assertions concern the pure boundary action. A nonzero scalar obstruction in the cyclic comparison and a nonzero action of a specific witness are distinct assertions.
\end{example}
%
\section{Scope and further comparison}
On the ordinary complement the restored connection in the limit of the cyclic step is
\[
        dY=\left(N\,\frac{dx}{x}+M\,d\log(1-x)\right)Y .
\]
For a piecewise smooth path in the complement its transport is the sum of the identity and the ordered integrals of these matrices on simplices $0<t_1<\cdots<t_j<1$, with later factors on the left. Successive substitution in the integral equation proves this formula and terminates at the length of the flag. Each individual term is an integral of an external product on the simplex with the two endpoint faces and consecutive coincidence faces used in \cite{w24:s153:OZ}. This gives a literal comparison of the ordinary integrals. The construction does not show that the alternating quotient respects a Galois action on a motivic path object, nor that the integral marked extension is one of its realizations.

The construction with ordinary jets on the ordered line gives the multiplicative letter, the polynomial degree bound and the centered traces. These recover the cyclic equation and both endpoint comparisons for the stated choice of functor. The metric formula still uses the based character and the primitive identity lattice. On the marked side Corollary~\ref{w24:s153:cor:mixed} removes the need to specify a separate value for each member of a pure witness torsor in characteristic $p$. A comparison of the first arrows, their compositions and their lift through the mixed-characteristic thickenings is still needed. In particular the present results do not prove independent absolute recognition.

%
\subsection{Verification}
We performed 675 grouped tests in \texttt{checks.py}, covering weight lists, recurrences, prime products, moments, factorial quotients, Witt addition, and the dual basis.
For the jet calculation, we enumerate subsets and multisets of indices separately, form their character product and compare it with the nodal product. For the top coefficient we also compare the complete Laurent weight lists with those of the global sections. The tests of the terminating recurrence use $1\le n\le15$ at three rational values of $q$. The numerical parameters avoid the poles of the rational calculation.

For the factorial experiment we take $n=p^a$ and $(p+1)p^a$ at $p=2,3,5,7$, with $1\le a\le7,5,3,3$ respectively. We compare the first forty terms of the logarithm of the exact quotient with the odd expansion through weight 27, taking Bernoulli terms through index 31. The differences in these finite sums have valuation at least fourteen. The infinite identity follows from Theorem~\ref{w24:s153:th:factorial}. For the Witt calculation we use $(p,s)=(2,4),(3,3),(5,2),(7,2)$. We form the addition polynomials by the ghost recursion over the rationals in two lists of variables with their $p$th powers set to zero. We check integrality before reduction and compare every coefficient of the resulting coproduct on the digit basis.

We give the analytic, geometric and Witt duality arguments in the text. We performed the checks during the same investigation.

\clearpage
\endgroup
%
\clearpage
\begingroup
\setcounter{section}{0}
\renewcommand{\thesection}{\arabic{section}}
\renewcommand{\theHsection}{s154.\arabic{section}}
\renewcommand{\theHtheorem}{s154.\thesection.\arabic{theorem}}
\renewcommand{\theHequation}{s154.\thesection.\arabic{equation}}
\newcommand{\F}{\mathbb F}
\newcommand{\R}{\mathbb R}
\newcommand{\m}{\mathfrak m}
\newcommand{\A}{\mathcal A}
\newcommand{\E}{\mathcal E}
\newcommand{\W}{\mathsf W}
\newcommand{\one}{\mathbf 1}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\pp}{\widehat{\otimes}}
\addtocontents{toc}{\protect\vspace{-2pt}}
\part[Mixed transport and the normal line]{Mixed Transport and the Normal Line for~the~Absolute~Shtuka~Candidate}\label{w24:volume:s154}
\markboth{KOMOREBI P.}{\MakeUppercase{Supplement 154. Mixed transport and the normal line}}
\noindent {\small\textsc{Abstract.} We reconstruct the multiplicative parameter from the doubling operation on a scalar trace line. An invariant quadratic differential determines the integral orientation cover, including its fiber at two. We prove integral rigidity for commuting Frobenius lifts on a formal curve and for unit factors in their modifications. On the marked arithmetic charts we construct mixed transport by one coefficient projection, prove the string identities and compute the change of the full return at a primitive root. The calculation gives the missing regularity test for the alternating flags. Two ghost congruences characterize boundary witnesses over unramified rings. We also identify the integral alternating path kernel and prove its stability under ordered inertia operations. We realize the cyclic matrices on the prefix modules by substitution and multiplication in the alternating algebra. We exhibit a determinant obstruction to a based loop realization and an integral correction that changes the prefix action. The reciprocal of the real metric coefficient is the unique rational change implementing this correction. Its denominators exclude even spatially varying filtered integral changes on the fixed lattice. We specify the hypotheses under which these comparisons are intrinsic and the remaining problem for an independent source.\par}
\section{Introduction}
The trace of the action on the three global vector fields of an ordered projective line forgets the distinction between a dilation and its inverse. Write $z$ for the trace minus three. Squaring the dilation induces
\[
                   D(z)=z^2+4z.
\]
Our first question is how far one can proceed if the only data retained are this integral map and its fixed section $z=0$. Our second concerns the change of mark. Given a comparison on the first spatial chart, how do we evaluate it on an arrow to the second chart before specializing to a residue field?

There is a common difficulty. On the scalar line a prime divisor appears with an extra multiplicity after pullback. On a mixed chart dividing an endpoint difference by its prescribed divisor can erase the arrow itself. We construct the respective integral rings before taking fibers. This order of operations matters already at two.

\begin{theorem}[Scope of the reconstruction]\label{w24:s154:th:main}
The following assertions hold.
\begin{enumerate}
\item The pointed trace map determines a normalized rational quadratic differential and its minimal splitting field. Integral closure gives the split multiplicative group with its identity. All power maps, the primitive augmentation and the effective prime divisors are determined up to inversion.
\item On a smooth formal parameter with commuting integral Frobenius lifts of tangent multiplier $p$, the simultaneous identification with the multiplicative parameter is integral. A compatible family of unit errors in the first modifications, trivial at the identity, is removed by a single integral change of frame. For separate local charts the model exists up to exactly the unit powers at each prime (Theorem~\ref{w24:s154:th:local}).
\item For the finite alternating flags of \cite{w24:s154:G}, with the same-chart inputs specified in \S\ref{w24:s154:sec:input}, there is a mixed comparison at every arithmetic thickness. We give a formula for its first value, prove composition and extend over the complementary mark. The result is unique up to unique comparison fixing the first chart.
\item On the nonnegative scalar ray the square of the lattice coefficient in the invariant real frame is
\[
       L(z)^2=\frac{4}{z}\operatorname{arsinh}^2(\sqrt z/2),\qquad L(0)=1 .
\]
It is determined by the normalized scalar modification and the primitive identity lattice. In the cyclic frame we recover the measured degree of \cite{w24:s153:K}.
\item On the alternating prefix tower, preserving the graded identifications and the step and prime matrices leaves two integral winding systems in one rational comparison. For the determinant correction of \S\ref{w24:s154:sec:det} they are inequivalent precisely from length two at two and length $p-1$ at odd primes.
\end{enumerate}
\end{theorem}
We compute the metric after the formal comparison and return to it in the proof of the last assertion. The chart construction replaces the mixed extension step of \cite[\S147.6]{w24:s154:P} in this application. The earlier proof by successively splitting bands remains valid in its stated setting. We use the same underlying marked geometry. The results therefore distinguish a reconstruction inside a specified category from recognition of the entire category from independent data.

%
\section{The orientation of the trace line}
On $\mathbb P^1$ the vector fields on an affine chart which extend at infinity have basis $\partial_x,x\partial_x,x^2\partial_x$. Indeed the change to $1/x$ multiplies the coefficient by $-x^{-2}$. The three pullback weights for a dilation are $-1,0,1$. Thus the character $s$ satisfies $\psi_2(s)=s^2-2s$ by squaring the three eigenvalues, whose second elementary symmetric function is $s$. Its image ring is a polynomial ring, by comparison of highest weights. With $z=s-3$ we get $D$. Equivalently $s=a_2$ in \cite[\involume{s153:th:eigen}{Theorem 3.1}]{w24:s154:G}. From here until the end of this section we retain only the pointed polynomial map.

\begin{theorem}\label{w24:s154:th:orient}
On the rational function field of the trace line there is exactly one quadratic differential $\omega$ with $D^*\omega=4\omega$ and leading coefficient one in $(dz/z)^2$ at infinity. It is
\[
                     \omega=\frac{(dz)^2}{z(z+4)} .
\]
The integral closure of $\Z[z]$ in the smallest field in which $\omega$ is the square of a rational differential is
\[
                 \Z[T,T^{-1}],\qquad z=T+T^{-1}-2 .
\]
The two square roots become $\pm dT/T$. There is a unique integral lift of doubling whose pullback multiplies either chosen root differential by two.
\end{theorem}
\begin{proof}
Put $b=z(z+4)$. The identities $D=b$, $D+4=(z+2)^2$ and $D'=2(z+2)$ verify the equation. The quotient of two nonzero solutions is a rational function invariant under $D$. A nonconstant one would have its degree doubled upon composition. The leading term at infinity fixes the remaining constant. This normalization is intrinsic since replacing $z$ by another affine coordinate leaves the leading term of $(dz/z)^2$ unchanged.

The square root requires $r^2=b$, as every rational differential on a finite separable extension is a multiple of $dz$. The simple zero at zero shows this extension is quadratic. In that field set $T=(z+2+r)/2$. The conjugate is $T^{-1}$, and $T$ satisfies
\[
                   T^2-(z+2)T+1=0 .
\]
Consequently $\Z[T,T^{-1}]$ is integral over the trace ring, has the full field of fractions and is normal, being a localization of a factorial ring. These facts give the asserted integral closure. The equation $r=T-T^{-1}$ yields $dz=r\,dT/T$. The two lifts of doubling are $T^{2}$ and $T^{-2}$ by the quadratic at $D(z)$. The differential condition separates them.
\end{proof}

We can track the two orientations by following the argument of $T$ on a circle. Figure~\KLink{trace-branch} gives a real slice through the complex cover and marks the branch values.
\KDiagram{trace-branch}{The involution $T\mapsto T^{-1}$ on $|T|=1$. The two points with angles $\pm\pi/3$ have trace coordinate $-1$. The sheets meet at $T=\pm1$, over $z=0,-4$.}

\begin{example}[Integral closure at two]
Using $\Z[z,r]/(r^2-b)$ alone would lose a generator. Modulo two this algebra has a nonzero square-zero element $r-z$, whereas the full normalization modulo two is $\F_2[T,T^{-1}]$. At $z=0$ the normalized cover still has fiber $(T-1)^2=0$. Normalizing the total space and reducing the branch fiber are different operations.
\end{example}

\begin{corollary}\label{w24:s154:cor:divisor}
The cover has a unique group law with identity the integral section over zero. Its prime Frobenius lifts as group endomorphisms are the power maps. If $I$ is the ideal of that section and $J=I/I^2$, the normalized line $\mathcal N=I\otimes_\Z J^\vee$ has canonical identity fiber $\End_\Z(J)$. The ideal of the first modification and its normalized rational symbol are respectively
\[
       (F_p^*I:I)=([p]_T),\qquad [p]_T/p,\qquad
       [k]_T=\sum_{i=0}^{k-1}T^i .
\]
\end{corollary}
\begin{proof}
The integral section must be $T=1$. The units in two Laurent variables are signed monomials, by extreme exponents. Applying the two unit laws to the pullback of $T$ forces the product of the variables. In one variable the group endomorphisms are $T^a$, and reducing modulo $p$ forces $a=p$ for a Frobenius lift. The character lattice is therefore infinite cyclic with precisely two primitive choices. With $I=(T-1)$ the inclusion $F_p^*I\to I$ has factor $[p]_T$ and induces multiplication by $p$ on $J$. Cancel in the universal ring. The normalized line at the identity has integral generator $\mathrm{id}_J$. Inversion acts on the two generators of $I,J$ by $-T^{-1},-1$, respectively, and carries the divisor to an associate.
\end{proof}

This derivation determines why one should pass to this cover. For example, with $\Psi_k(z)=T^k+T^{-k}-2$ the scalar modification has
\begin{equation}\label{w24:s154:eq:square}
       \frac{\Psi_k(z)}{z}=T^{1-k}[k]_T^2 .
\end{equation}
The $\Psi_k$ are integral by the recurrence for the power sums of two reciprocal roots. Without taking the orientation, the scalar quotient alone sees the square up to a unit. There is also a converse restriction on the cover. Any finite dominant normal integral model on which the differential has a rational square root maps to the stated normalization, by integral closedness on affine inverse images. The map depends only on the sign of the root.

\subsection{Recovering the scalar jet characters}
There is a way to specify all the leading characters using $s$ alone. For $a\ge0$ take the coefficient $V_a$ of $t^a$ in
\[
              \frac{1-t^2}{1-st+st^2-t^3}
                =\frac{1+t}{(1-Tt)(1-T^{-1}t)} .
\]
Expanding the two geometric series gives $V_a=\sum_{i=-a}^a T^i$. Equivalently the two symmetric characters of degrees $a$ and $a-2$ of the three-dimensional representation differ by $V_a$, with negative degrees zero. We obtain
\[
        a_n=(-1)^n[t^{n-1}]\prod_{i=1-n}^{n-1}(1+tT^i),\quad n\ge1.
\]
These coefficients are invariant under the two lifts of a scalar point. They are precisely the exterior traces in \cite[\involume{s153:prop:exterior}{Proposition 2.1}]{w24:s154:G}. The product prescribes the middle exterior degree. That choice has content. For example taking degree zero in every factor system leaves the same trace dynamics available and destroys the desired leading coefficients. We use the indicated jet prescription explicitly.
%
\section{Simultaneous integral rigidity}\label{w24:s154:sec:rigid}
The preceding argument used an algebraic trace map. We now allow a formal coordinate whose power maps have unknown higher coefficients. Write $[p](u)=(1+u)^p-1$ in this section. We use the bracket with a subscript, $[p]_T$, for the quotient by $T-1$ as before.

\begin{theorem}[Simultaneous coordinate]\label{w24:s154:th:formal}
Suppose $f_p\in u\Q[[u]]$ commute under substitution, with $f_p'(0)=p$ for each prime. Assume only at the prime of the indicated map that
\[
       f_p\in\Z_p[[u]],\qquad f_p\equiv u^p\pmod p .
\]
There is a unique $h=u+O(u^2)$ in $\Z[[u]]$ with
\begin{equation}\label{w24:s154:eq:strict}
                    h(f_p(u))=[p](h(u))\qquad\text{for every }p .
\end{equation}
In particular all the $f_p$ are integral at every prime.
\end{theorem}
\begin{proof}
Over $\Q$ solve first at two. In degree $n\ge2$ the unknown coefficient has multiplier $2^n-2$, so there is a unique strict solution. In this coordinate conjugate every other map by $\log(1+u)$, whose inverse over $\Q$ is $\exp(u)-1$. The resulting series commute with multiplication by two, hence are linear by the same coefficient comparison. Their linear terms are $p$. This proves the simultaneous rational identity.

Fix a prime $p$. Suppose that the truncation $h_{<n}$ has coefficients in $\Z_p$. The known residual at degree $n$ in \eqref{w24:s154:eq:strict} is divisible by $p$ since
\[
 h_{<n}(f_p(u))\equiv h_{<n}(u^p)\equiv h_{<n}(u)^p
                       \equiv[p](h_{<n}(u))\pmod p.
\]
The missing term has multiplier $p^n-p=p(p^{n-1}-1)$, of valuation exactly one. Thus $h_n$ is $p$-integral. Induction at every prime and $\bigcap_p(\Q\cap\Z_p)=\Z$ coefficientwise give the claim. The strict inverse is integral by successive substitution, and $f_p=h^{-1}\circ[p]\circ h$.
\end{proof}

An automorphism preserving the family is a linear scalar in the logarithm coordinate. For an integral automorphism its first coefficient is $\pm1$. Thus the only two possibilities on the multiplicative model are the identity and inversion. In particular the group law obtained by transporting multiplication back along $h$ is independent of a change of integral parameter. The primitive conormal and its identity endomorphism survive this ambiguity.

\begin{theorem}[Unit factors]\label{w24:s154:th:units}
Let $b_p\in 1+u\Q[[u]]$ be integral at $p$ and satisfy
\begin{equation}\label{w24:s154:eq:coc}
              b_p(b_l\circ f_p)=b_l(b_p\circ f_l)
\end{equation}
for every pair of primes, with juxtaposition denoting multiplication. There is a unique $g\in1+u\Z[[u]]$ such that $b_p=(g\circ f_p)/g$ for every $p$. In particular, if a compatible effective system differs from $f_p(u)/u$ by these units, one change of frame removes them all.
\end{theorem}
\begin{proof}
Solve $g\circ f_2=b_2g$ rationally. In degree $n>0$ the coefficient is $2^n-1$. The transformed errors $b_p g/(g\circ f_p)$ still satisfy \eqref{w24:s154:eq:coc}, and at two the error is one. Every other transformed error is fixed by $f_2$ and is constant by its lowest positive term. The constant is one. At $p$ the same recursion has multiplier $p^n-1$, a $p$-adic unit, and the known terms are integral by induction. This proves the assertion.

For the geometric factor, $(f_p(u)/u)(f_l(f_p(u))/f_p(u))$ is symmetric in the two primes. Thus the quotient of a commuting system by these factors has exactly \eqref{w24:s154:eq:coc}. The change of frame by $g^{-1}$ multiplies its coefficients by $g/(g\circ f_p)$.
\end{proof}

\begin{example}[What the prime tests contribute]
Omit the test at one prime $l$. Put $h=u+u^2/l$ and conjugate the multiplicative family by $h$, so that $f_p=h^{-1}\circ[p]\circ h$. For $p\ne l$ this is integral with the required reduction. At $l$ the coefficient of $u^2$ in $f_l$ is $\binom l2+1-l$, differing from that of $[l]$ modulo $l$. Rational uniqueness precludes any other strict identification. Even for the standard lifts the analogous unit error $g=1+u/l$ gives compatible $b_p$ passing the other tests but no integral $g$. A single omitted prime matters for this problem.
\end{example}

\subsection{The real germ and its domain}
Formal integrality alone gives no real radius of convergence. For example $h=u+\sum_{n\ge2}n!u^n$ gives a simultaneous integral family by conjugation, with divergent strict identification. The following criterion records exactly the analytic input we use for a more general source.

\begin{proposition}\label{w24:s154:prop:analytic}
Suppose $f_2$ is the germ of an increasing real analytic diffeomorphism $F$ of an open interval about zero onto itself, with $F^{-j}(x)\to0$ throughout. Then $\log(1+h)$ extends to an increasing real analytic diffeomorphism $\ell$ onto $\R$. If $b_2$ extends to a positive real analytic function on the interval, the unit $g$ extends there as well. Any commuting real analytic lifts on the same interval act by $p$ in the $\ell$ coordinate.
\end{proposition}
\begin{proof}
Let $r=F^{-1}$. On a sufficiently small complex disk $|r(x)|\le c|x|$ with $1/2<c<1/\sqrt2$, and $2r(x)-x=O(x^2)$. Consecutive members of $2^j r^j(x)$ differ by at most $C(2c^2)^j|x|^2$. The locally uniform limit is analytic of derivative one and satisfies $\ell\circ F=2\ell$ as germs. Formal uniqueness identifies it with $\log(1+h)$. Extend by $2^j\ell(r^j x)$ for sufficiently large $j$. The expressions agree and the derivative is positive everywhere. The image contains a neighborhood of zero and is stable under doubling, so is all of $\R$. The product
\[
                        \prod_{j\ge1} b_2(r^j x)
\]
converges locally analytically near zero by the geometric estimate on $r^j x$ and a local logarithm. It satisfies $g(Fx)=b_2(x)g(x)$ with $g(0)=1$. Continue by this identity, using positivity. The claims for the other maps follow by the analytic identity theorem from the germ equations.
\end{proof}

%
\section{When the charts arrive separately}\label{w24:s154:sec:separate}
The simultaneous theorem treats a proposed \emph{common} rational coordinate. There is another problem in which no preliminary identification of coordinates has been made. We give the comparison in this case because its ambiguity group is larger.

\begin{theorem}[Separate charts and their ambiguity]\label{w24:s154:th:local}
For each prime $p$ let a pointed smooth formal disk over $\Z_p$ have a self-map $f$ reducing to absolute Frobenius and acting on its conormal by $p$. Let its effective factor be the inclusion $f^*I\to I$ of the identity ideal, possibly multiplied in a frame by a unit $b$ with $b(0)=1$. Then the following conclusions hold.
\begin{enumerate}
\item For each primitive conormal frame the chart admits a unique strict coordinate $Q=1+h$ carrying $f$ to $Q\mapsto Q^p$. A unique change of frame trivial at the section removes $b$. Thus these charts have a common integral model with the prescribed prime operations, after separate changes of parameter.
\item The ambiguity of a chart is exactly $Q\mapsto Q^a$ with $a\in\Z_p^\times$. Every positive integer power on the model therefore induces a canonical operation on each input disk. The image of the identity ideal under its pullback, the residual divisor and the normalized line are independent of the primitive parameter.
\item At every finite $(p,Q-1)$ precision every such change is the limit of positive integral power operations prime to $p$, including their conormal-normalized factors. At the real place an analytic chart as in Proposition~\ref{w24:s154:prop:analytic} has ambiguity $Q\mapsto Q^a$, $a\in\R^\times$. The resulting primitive real lattice is invariant under these normalized changes.
\end{enumerate}
\end{theorem}
\begin{proof}
Choose a parameter $u$ lifting the given conormal generator. Solve $h(f)=[p](h)$ with $h=u+O(u^2)$ over $\Q_p$ in order of degree. The residual computation in Theorem~\ref{w24:s154:th:formal} at this prime alone proves integrality. Changing $u$ while fixing its linear term gives the same $h$ by uniqueness. The equation $g(f)=bg$ with $g(0)=1$ is solved directly over $\Z_p$ since $p^n-1$ is a unit for $n>0$. Equivalently $g=\prod_{j\ge0}b(f^j)^{-1}$, as $f$ sends a parameter of order $k\ge1$ in $(p,u)$ to one of order at least $k+1$. These constructions identify every input with the corresponding completion of the same multiplicative line over $\Z$ and its ideal inclusion.

In the logarithm coordinate a commuting endomorphism is linear over $\Q_p$, by comparison with multiplication by $p$. An invertible integral one has slope $a\in\Z_p^\times$. Conversely $(1+u)^a$ and its inverse with exponent $1/a$ have integral binomial coefficients by approximation. Thus exactly these ambiguities occur. Every such exponent commutes with every integer power. The factor of the induced pullback on the normalized line is
\begin{equation}\label{w24:s154:eq:wind}
                  m_a(Q)=\frac{Q^a-1}{a(Q-1)} .
\end{equation}
The division by $Q-1$ means taking the shifted coefficients of the binomial series. The constant term is one. In particular the factor is integral for unit exponents, and satisfies $m_{ab}(Q)=m_a(Q)m_b(Q^a)$. The inclusion of ideals is functorial, so these maps preserve the effective modifications. Explicitly $[p]_{Q^a}m_a(Q)=[p]_Q m_a(Q^p)$.

For fixed precision only finitely many binomial coefficients are needed and each is continuous in $a$. Positive integers prime to $p$ approximate every unit. The assertion applies to any finite list of precisions at distinct primes at once by the Chinese remainder theorem, requiring coprimality at those primes. On the real chart the logarithm coordinate of Proposition~\ref{w24:s154:prop:analytic} gives the identical linearization argument. Put $H(Q)=\log Q/(Q-1)$, extended by one. For every nonzero real $a$,
\[
                        m_a(Q) H(Q^a)=H(Q),
\]
including at $Q=1$ by continuity. The lattice therefore descends under all these parameter changes. In particular a change of slope two at the real point acts on the normalized identity fiber by one.
\end{proof}

\begin{corollary}[A test for the proposed operations]\label{w24:s154:cor:test}
An integral endomorphism of a local disk commuting with its given Frobenius is the recovered $k$th power precisely when its tangent multiplier is $k$. In a comparison between two such disks every invertible framed intertwiner of the normalized factors that agrees with \eqref{w24:s154:eq:wind} at the identity agrees with it everywhere, once the effective unit errors have been removed.
\end{corollary}
\begin{proof}
The first assertion follows from the logarithm argument, including nonunit $k$. For an invertible coordinate change the ratio of any two such unit intertwiners is fixed by $Q\mapsto Q^p$, by cancelling the nonzero modification over the original power series ring. Its first nonconstant coefficient would be fixed by multiplication by $p^n$ for some $n>0$, an impossibility. The prescribed constant is one.
\end{proof}

\begin{remark}[Scope of a common model]
The construction is functorial up to the displayed changes. A preassigned identification over $\Q_p$ need not be one of them. Even for standard local charts one may change just the chart at three by exponent two. This is an integral local automorphism. It cannot be the completion of one integral automorphism of the common formal line, whose slope would have to be both one at two and two at three. Thus the common normal model does not by itself identify a prescribed system of overlaps. The difference between the two situations is visible already on the conormal, before taking any periods.
\end{remark}

\section{The metric before choosing a sheet}\label{w24:s154:sec:metric}
For the trace line the real input can be taken directly from its polynomial dynamics. The ray $z\ge0$ has the unique nonnegative inverse $r(z)=\sqrt{4+z}-2$ for $D$. It tends to zero under iteration since $0\le r(z)\le z/4$. The integral conormal of the zero section in the scalar line has primitive generator the class of $z$. The line normalized by this conormal has identity element of length one at zero. In the generator induced by $z$, its normalized forward modification from $D(z)$ to $z$ is
\[
                       B(z)=D(z)/(4z)=1+z/4 .
\]
\begin{theorem}\label{w24:s154:th:metric}
The unique continuous positive lattice coefficient $A$ with $A(0)=1$ and $A(z)=B(z)A(D(z))$ is
\[
               A(z)=\frac{4\operatorname{arsinh}^2(\sqrt z/2)}{z}.
\]
The positive square root of $A$ is the lattice coefficient on the normalized orientation line in its inversion-invariant real frame. In its cyclic frame the coefficient and measured log determinant for weights $0,\ldots,d$ are
\[
          H(Q)=\frac{\log Q}{Q-1},\qquad
          -\frac{d(d+1)}2\log H(Q).
\]
Both expressions extend continuously at one. The determinant is relative to the indicated cyclic frames.
\end{theorem}
\begin{proof}
Iterating gives $A(z)=\lim 4^j r^j(z)/z$ for $z>0$ by telescoping and continuity. Write $z=4\sinh^2(s/2)$ with $s\ge0$. Doubling sends $s$ to $2s$. The limit is $s^2/z$, which also verifies the equation and normalization.

On the positive cover write $Q=e^{\pm s}$ and let $e_Q$ be the frame induced by $T-1$ and its conormal. The scalar generator pulls back to $(T-1)^2/T$. The canonical identification of the scalar conormal with $J^{\otimes2}$ uses this same leading coefficient one. The normalized scalar frame therefore pulls back to $Q^{-1}e_Q^{\otimes2}$. Inversion preserves $Q^{-1/2}e_Q$ in the pullback convention of Corollary~\ref{w24:s154:cor:divisor}. The positive square root of $A(z)$ in that frame gives $\sqrt{A(z)/Q}=H(Q)$ in $e_Q$. Equivalently $A(z)=QH(Q)^2$. Equation \eqref{w24:s154:eq:square} verifies compatibility for every power including its conormal factor. The norm of $e_Q$ making the primitive generator unit is $1/H(Q)$. Multiplying the norms of the tensor powers gives the formula. Upper unipotent changes have determinant one.
\end{proof}

For $Q=4$ and $Q=1/4$ the trace coordinate is $9/4$. Figure~\KLink{normal} shows why both orientations give the same value of $\sqrt A$.
\paperfigure{07}{normal}{The positive trace ray. The reciprocal orientations $Q=1/4$ and $Q=4$ give the same trace coordinate and the same normalized length.}

This argument uses no assertion that the invariant real frame descends as an integral frame over the whole algebraic quotient. For instance inversion acts by $-1$ on the normalized fiber at $T=-1$ in characteristic zero. On the positive real locus $Q=1$ is the only fixed point and the action there is trivial.
%
\section{The first mixed value}\label{w24:s154:sec:input}
Fix a prime $p$ and put $B=\Z_p[[u]]$, $\m=(p,u)$, $q=1+u$, $P=[p]_q$. Completions and restricted series below are for $\m$. We write $\W$ for the $p$-typical Witt functor, $[a]$ for a Teichm\"uller vector and $d=P([q])$ for $\sum_{i=0}^{p-1}[q]^i$. In particular the first coordinate of $d$ is $P$. The two rooted labels use $x$ and $y$. Their physical first coordinates on the divisor are $x^p$ and $1-y^p$. Ordinary equality of $x$ and $1-y$ is never required.

\subsection{Inputs on the first chart}
We specify the use of the earlier results to avoid importing the desired mixed comparison. A step sends columns forward. A linearized Frobenius or a winding matrix sends a pulled-back column to the original fiber. We use the following inputs.
\begin{enumerate}
\item We have a finite free flag on the $x$ chart, including the reciprocal chart, with ordered integral weights $w_1<\cdots<w_b$, $w_1\ge0$. Its same-label arrows with recorded ratios and witnesses act by matrices $J$ satisfying the identity, composition, Frobenius and winding squares. For fixed divisor frame the maps are upper block unipotent. The step $A_x$, Frobenius $G_x$ and winding $W_{x,m}$ for $m=1+p$ have diagonals $1,P^{w_i},R^{w_i}$, respectively, where $R=[m]_q/m$.
\item For the alternating words the restored step before regularization on the puncture is
\[
             A_x=(1+uN)(1+uf(x)M),\qquad f(x)=x/(x-1).
\]
Here $N,M$ have the first upper diagonal entries of the two letters. The indices have consecutive weights. Regularization preserves the adjacent entries, the only entries of this formula needed for the extension proof. Higher entries may change. This formula follows from the ordered rows of the two-state step of \cite[\S4]{w24:s154:G} with the restoration of weights in \cite[\involume{ch:compatibility}{\S16}]{w24:s153:K}. We use the existence and regularity of the same-chart prime and winding matrices in \cite[\S\S\involume{ch:unitpowers}{14}--\involume{ch:lattice}{17},\involume{ch:spectralreal}{46}]{w24:s153:K} and the passage to same-label point ratios in \cite[\S\S147.4--5]{w24:s154:P}. The latter applies before any change of mark.
\item We work in the marked groupoid of \cite[\involume{ch:witt}{\S4}]{w24:s153:K} using its rooted local presentation. The coefficient atlas and detection of independent winding maps are those of \cite[\S\S139.8--16]{w24:s154:A} and \cite[\S147.5]{w24:s154:P}. We indicate below exactly where the latter detection enters. We use ordinary faithfully flat descent of finite projectives and their maps.
\end{enumerate}
These are inputs about the given source. No change from label $0$ to label $1$ is an input.

\subsection{The integral ring of choices}
Put
\[
 R^+=B[y,(1-y)^{-1}]^\wedge,\quad
 R^\circ=B[y,y^{-1},(1-y)^{-1}]^\wedge .
\]
Over $R^\circ$ adjoin $x$ and all ordinary Witt coordinates of $z$ with
\begin{equation}\label{w24:s154:eq:anchor}
                    [x]^p+[y]^p-1=d z.
\end{equation}
Here $z$ denotes a witness, unrelated to the scalar coordinate of \S\ref{w24:s154:sec:metric}. Let $S$ be the completed algebra. A choice $s=(x,z)$ represents an arrow from $y$ to $x$ with unchanged divisor frame. With the matrix convention of \cite[\involume{e:3}{(4.3)}]{w24:s153:K} its lower left entry is $1-[y]^p-[x]^p$, so the homogeneous witness is $-z$.

\begin{lemma}\label{w24:s154:lem:free}
At every precision $\m^a$, $S$ is free over $R^\circ$ reduced to the same precision, on the finite-support monomials
\[
                   x^e\prod_{i\ge0} z_i^{e_i},\qquad
                    0\le e,e_i<p.
\]
Consequently projection $\pi:S\to R^\circ$ to the coefficient of $1$ is a continuous linear retraction, compatible with reduction. It need not be multiplicative.
\end{lemma}
\begin{proof}
The zeroth equation is $x^p=1-y^p+Pz_0$. The other equations say that every higher Witt coordinate of $1-[y]^p+dz$ vanishes, since $[x]^p=[x^p]$. Modulo $\m$ the divisor is $p=V(1)$ in characteristic $p$, so $dz=V(Fz)$. The equation in slot $i+1$ is monic in $z_i$ of degree $p$ with lower variables only, by triangular addition and $Fz=(z_i^p)_i$. The first equation is monic in $x$. Also $x$ and $1-x$ are units modulo $\m$, hence on the completion.

For a finite prefix filter the polynomial Koszul complex of the equations by powers of $\m$. On each graded layer the equations act by the reduced polynomials. The successive monic divisions are exact over arbitrary coefficient modules, so the complex has no positive homology on the layer and its cokernel has the indicated basis, with later variables unrestricted. Induction on the layers by the homology exact sequence gives the same basis modulo $\m^a$ by lifting and testing linear relations one layer at a time. A finite relation uses only a finite prefix. For spanning, reduce the finite expression modulo $\m$ and repeat on the error at each of the finitely many layers. Passage to the limit gives restricted coefficient families and the retraction. The proof works on iterated tensor products. In particular the two projections give effective descent at each finite precision.
\end{proof}

\subsection{A single projection}
Over $S\pp_{R^\circ} S$ let $s_i:y\to x_i$ be the two universal choices. The composite $s_1s_2^{-1}$ has ratio $x_1/x_2$ and divided witness $(z_1-z_2)/[x_2]^p$. These formulas follow by composition of the recorded differences, including on rings where $d$ is a zero divisor. Let $J_{12}$ be its given first-chart matrix.
\begin{theorem}[First value and triples]\label{w24:s154:th:anchor}
In the adapted bases set
\begin{equation}\label{w24:s154:eq:proj}
       C_*=(1\otimes\pi)J_{12},\qquad
       C=C_*\,(\pi C_*)^{-1}.
\end{equation}
This is the unique upper block unipotent matrix satisfying
\[
                      C_1=J_{12}C_2,\qquad \pi C=I .
\]
It supplies an actual first mixed value on the punctured chart. All strings of mixed arrows compose. The normalization here applies before regularizing the $y$ frame.
\end{theorem}
\begin{proof}
On the triple ring $J_{12}J_{23}=J_{13}$. Apply the retraction in the third variable. The factor $J_{12}$ is independent of it, giving $J_{12}C_{*,2}=C_{*,1}$. The diagonal is the identity, so both inverses in the construction exist by a finite nilpotent sum. Right normalization preserves this identity and gives $\pi C=I$. For two solutions $C,C'$ the quotient $C^{-1}C'$ has equal pullbacks, hence comes from the base by applying the retraction to one variable. Projection fixes this quotient to the identity for normalized solutions.

For each punctured object $a$ choose such a reference arrow $s_a:a\to x_a$ locally, using the identity on the first chart. Write $C_a$ for its assigned matrix. For a general arrow $f:a\to b$ define
\begin{equation}\label{w24:s154:eq:all}
             T(f)=C_b^{-1}J(s_b f s_a^{-1})C_a .
\end{equation}
The middle arrow belongs to the first chart, retaining any divisor change. If we change either choice, the additional same-chart factors cancel by the preceding equation. This proves descent. For a second arrow $g:b\to c$, the factors $C_b C_b^{-1}$ and $s_b^{-1}s_b$ cancel, giving $T(g)T(f)=T(gf)$. Identity and inverse follow in the same way. This proof uses the witness law on strings and therefore covers coincident ordinary endpoints. On the inverse chart at infinity one uses the first-chart identification with reciprocal ratio, as in \cite[\S147.5]{w24:s154:P}. Any string changing labels lies on the unit opens of its local equations.
\end{proof}

The left triangle in Figure~\KLink{anchor} compares two choices of witness. Passing to three choices gives the relation needed to project onto the constant coefficient.
\paperfigure{06}{anchor}{The first mixed value. Composition on triples makes the two routes agree. Projection in the last variable then recovers the normalized matrix.}

\begin{center}
\begin{tikzpicture}[>=stealth,baseline=(current bounding box.center)]
\node (a) at (0,0) {$a$}; \node (b) at (3.5,0) {$b$}; \node (c) at (7,0) {$c$};
\node (x) at (0,-1.55) {$x_a$}; \node (y) at (3.5,-1.55) {$x_b$}; \node (z) at (7,-1.55) {$x_c$};
\draw[->] (a)--node[above]{$f$}(b);
\draw[->] (b)--node[above]{$g$}(c);
\draw[->] (a)--node[left]{$s_a$}(x);
\draw[->] (b)--node[left]{$s_b$}(y);
\draw[->] (c)--node[right]{$s_c$}(z);
\draw[->] (x)--node[below]{$s_b f s_a^{-1}$}(y);
\draw[->] (y)--node[below]{$s_c g s_b^{-1}$}(z);
\end{tikzpicture}
\end{center}

\begin{example}[Three grades]
If $C_*$ has upper entries $a,b,c$ in positions $12,23,13$, put $\bar a=\pi a$ and similarly for the others. The normalized last entry is $c-\bar c-(a-\bar a)\bar b$. Thus projecting a logarithm and exponentiating would require a separate argument. For the strictly upper matrix units $E_{ij}$, the two factors $I+aE_{12}$ and $I+bE_{23}$ already contribute $abE_{13}$ to an ordered product.
\end{example}

\subsection{Operations on the puncture}
Use the following substitutions on \eqref{w24:s154:eq:anchor}, where the entries in each row are the new $q,x,y,z$.
\[
\begin{array}{c|cccc}
 &q&x&y&z\\ \hline
 \sigma_y&q&x&qy&z+([q]-1)[y]^p\\
 \sigma_x&q&qx&y&z+([q]-1)[x]^p\\
 \varphi&q^p&x^p&y^p&Fz\\
 \gamma&q^m&x&y&v^{-1}z
\end{array}
\]
Here $v=[m]_{[q]^p}/[m]_{[q]}$ is a Witt unit and $P([q]^m)=vP([q])$. Each formula is integral by the geometric sum identity or Witt Frobenius. The descended operations are
\begin{equation}\label{w24:s154:eq:operations}
        A_y=(\sigma_y C)^{-1}C,\quad
        G_y=C^{-1}G_x\varphi C,\quad
        W_y=C^{-1}W_{x,m}\gamma C.
\end{equation}
For instance $\sigma_y$ adds the same displacement to both reference witnesses and fixes $J_{12}$. For $\varphi$ the first-chart square reads $G_{x_1}\varphi J_{12}=J_{12}G_{x_2}$, and similarly for $\gamma$. Substitution of $C_1=J_{12}C_2$ proves descent of all three entries. Conjugating the naturality squares, or applying \eqref{w24:s154:eq:all}, gives
\begin{equation}\label{w24:s154:eq:squares}
 (\sigma_y G_y)\varphi A_y=A_y G_y,\qquad
 (\sigma_y^m W_y)\gamma A_y=A_y^{(m)} W_y ,
\end{equation}
where $A^{(m)}=(\sigma_y^{m-1} A)\cdots A$. The step reduces to identity at $q=1$ since the indicated displacement then vanishes. All formulas precede passage to a torsion test.
%
\section{The full pure group over a mixed-characteristic base}
We compute the group acting on a mixed witness at the boundary $d=V(1)$. The computation is over $\Z_{(p)}$, so includes thickenings on which $p$ is nonzero. Put
\[
             K=\ker(F:\W\longrightarrow\W).
\]
Since $V(1)h=V(Fh)$ by \cite[Proposition~5.10(2)]{w24:RabinoffWitt} and $V$ is injective on full Witt vectors, $K$ is exactly the annihilator of this divisor. We use all Witt equations even when a matrix later sees only finitely many slots.

The identification of \(K\) with the divided power envelope of the additive group at zero appears in Drinfeld~\cite[Lemma~3.2.6]{w24:DrinfeldPrismatization}. Bhatt and Lurie give the group scheme formulation over \(\Z_{(p)}\) in \cite[Variant~3.4.12]{w24:BhattLurieAPC}. We work out the coordinates needed for the action on a split flag.

\begin{theorem}[Integral divided powers]\label{w24:s154:th:pd}
The coordinate Hopf algebra of $K$ has basis $h^{[n]}$ for $n\ge0$, with $h^{[0]}=1$, $h^{[1]}=h_0$ and laws
\[
 h^{[a]}h^{[b]}=\binom{a+b}{a}h^{[a+b]},\qquad
 \Delta h^{[n]}=\sum_{a+b=n}h^{[a]}\otimes h^{[b]} .
\]
If $n=\sum n_i p^i$, then $h^{[n]}$ is a $p$-local unit times $\prod h_i^{n_i}$. Over any base, a natural action on a split flag by upper block unipotent matrices has the unique form
\begin{equation}\label{w24:s154:eq:pd}
                U(h)=\sum_{n=0}^{b-1} h^{[n]} N_0^n
\end{equation}
for a strictly upper block matrix $N_0$, with $b$ blocks. Multiplication of $h$ by a fixed Witt vector $a$ scales $h^{[n]}$ by $a_0^n$.
\end{theorem}
\begin{proof}
In $\Z_{(p)}[h_0,h_1,\ldots]$ the equations $(Fh)_i=0$ reduce to $h_i^p=0$ modulo $p$. Every finite prefix has $p$-torsion-free quotient. Indeed, if $p$ is regular before imposing a relation $f$ and $\bar f$ is regular modulo $p$, then $pa=fc$ implies $c=pc'$ and $a=fc'$. The reduced powers of distinct variables are successively regular. Taking the directed limit preserves this torsion-freeness.

Inverting $p$ turns the equations into vanishing of all positive ghosts. Thus the algebra embeds into $\Q[h_0]$ with
\[
 h_i=c_i h_0^{p^i},\qquad c_0=1,\qquad
 p^i c_i=-\sum_{j<i}p^j c_j^{p^{i-j}}.
\]
Inductively $v_p(c_i)=-(p^i-1)/(p-1)$. Indeed the valuations of the summands are $j-(p^i-p^{i-j})/(p-1)$ and successive differences are $1-p^{i-j-1}<0$ up to the last summand. Its valuation minus $i$ gives the formula. By counting multiples of $p^l$ in $n!$ we obtain
\[
                   v_p(n!)=\sum_i n_i(p^i-1)/(p-1).
\]
Hence $h_0^n/n!$ is a unit times the indicated digit monomial. Denote this integral element by $h^{[n]}$. Its products obey the binomial law rationally, so its span is a subalgebra containing every generator. Independence follows in $\Q[h_0]$. The coproduct follows from additivity of $h_0$ and freeness of the tensor square. In particular reducing $h^{[n]}$ on a torsion ring never requires division in that ring.

Expand an action in this basis with matrix coefficients $U_n$. Comparing independent factors in the group law gives $U_{a+b}=U_a U_b$ and $U_0=I$. Thus $U_n=U_1^n$, and strict triangularity of $U_1$ gives the bound. Conversely these coefficients give an action. The proof applies over every coefficient ring by the free basis and also precision by precision in the completed setting. Finally $ah=[a_0]h$ since $V(c)h=V(cFh)=0$. Teichm\"uller multiplication in slot $i$ has factor $a_0^{p^i}$, giving the claimed scaling.
\end{proof}

\begin{corollary}\label{w24:s154:cor:torsor}
For fixed ordinary endpoints and divisor change at $d_i=V(1)$, let $g_{ij}$ and $v$ be as in \cite[\involume{e:3}{(4.3)}]{w24:s153:K}, so $d_j=d_i v$. Write $\lambda=(g_{11})_0/((g_{22})_0 v_0)$ on the unit intersection. A first transport $T$ is compatible with both pure actions along the witness torsor exactly when
\[
                          T N_i=\lambda N_j T.
\]
This holds over arbitrary $p$-local thickenings with the indicated divisor. For $d_j$ we use the same kernel since $v$ is a unit.
\end{corollary}
\begin{proof}
The source and target changes of witness are $g_{11}h$ and $g_{22}v h'$ by the string law. Their zeroth factors are units in the prescribed local tests since the ordinary lower left entry vanishes and the determinant is one. On a more general base we restrict to this unit chart. On $K$ the matching displacement has $h'=[\lambda]h$. The coefficient of $h^{[1]}$ gives the stated equation, and taking powers proves equality in every degree of \eqref{w24:s154:eq:pd}. This is a statement of functorial compatibility after base change, even if a single test has too few points to detect a coefficient.
\end{proof}

\subsection{An explicit polynomial on the torsor}
There is also a direct way to evaluate the pure dependence of \eqref{w24:s154:eq:proj}. For a nilpotent matrix $L$ define
\[
 E_p(t)=\exp\Bigl(\sum_{i\ge0}t^{p^i}/p^i\Bigr),\qquad
 \E(z,L)=\prod_{i\ge0} E_p(z_i L^{p^i}).
\]
This is a finite matrix polynomial with $p$-integral coefficients. Indeed taking formal logarithms gives
\[
              E_p(t)=\prod_{p\nmid j}(1-t^j)^{-\mu(j)/j},
\]
since the coefficient of $t^n$ in the logarithm on the right is $n^{-1}\sum_{j\mid n,\ p\nmid j}\mu(j)$. Each binomial coefficient of an exponent in $\Z_{(p)}$ is $p$-integral by approximation by nonnegative integers at $p$. Truncation at nilpotence proves the assertion.

Using an indeterminate $t$ first, the logarithm of the product is $\sum_{i\ge0} w_i(z)t^{p^i}/p^i$ with $w_i$ the Witt ghosts. Additivity of ghosts proves the product is a homomorphism from Witt addition by polynomial identity over the universal torsion-free ring. On $K$ only the first ghost remains rationally. The free integral algebra of Theorem~\ref{w24:s154:th:pd} shows that the restriction is exactly \eqref{w24:s154:eq:pd} with $L=N_0$.

For fixed $x,y$ on the boundary \eqref{w24:s154:eq:anchor}, write $L$ for the first coefficient of the action of $z\mapsto z+h$ on the target side. In the same-label witness this displacement is $h/[x]^p$. We have
\begin{equation}\label{w24:s154:eq:ah}
                 C(x,z)=\E(z,L)\,D_0(x,y).
\end{equation}
In fact, $\E(z,L)^{-1}C(x,z)$ has equal pullbacks for any two witnesses. Here the fixed-endpoint base includes the equality $x^p+y^p=1$. The witness choices form a faithfully flat cover of it in the completed setting, by the proof of Lemma~\ref{w24:s154:lem:free} with $x$ fixed and the zeroth relation already imposed. Thus the displayed constant descends. Its value is supplied by \eqref{w24:s154:eq:proj}. Setting it to the identity without a frame comparison is unwarranted.

\begin{example}[A dyadic thickness]
At two, $h^{[2]}=-h_1$ and $h^{[4]}=-h_2/9$ by the ghost recursion. On a three-block flag the $(1,3)$ entry of $U$ is $h_0(N_0)_{13}-h_1(N_0)_{12}(N_0)_{23}$. Keeping only the first coordinate can therefore lose a nonzero entry. Over $\Z/4$ the first coordinate of $2$ is $2$, while that of $V(1)$ is zero. We use the latter divisor here. Formula \eqref{w24:s154:eq:proj} remains valid away from that divisor, where \eqref{w24:s154:eq:pd} has not been asserted for its annihilator.
\end{example}

\section{Full return at the primitive divisor}
Pass to $S/PS$. Write $\zeta$ for the image of $q$, $X=x^p$, $Y=y^p$. We have $X+Y=1$ and $p$ is regular, since $P$ is Eisenstein in $u$ and the restricted basis of Lemma~\ref{w24:s154:lem:free} persists over $B/P$. In detail, reducing a restricted family modulo $P$ is coordinatewise. Division of divisible coefficients costs one $\m$-order since $\gr_{\m}B$ is a polynomial ring and $P$ has order one. Thus the divided family remains restricted. On this base $P([\zeta])=V(1)$ by the ghosts $0,p,p,\ldots$ and $p$-regularity.

\begin{theorem}[Exchange before extension]\label{w24:s154:th:return}
Write $B_x=A_x^{(p)}$, $B_y=A_y^{(p)}$ on the primitive divisor. In the punctured mixed frame there is a strictly upper block matrix $L$ such that, over the rationalization,
\[
              \log B_x=p(\zeta-1)X L,\qquad
              C\log B_y C^{-1}=-p(\zeta-1)Y L .
\]
In particular
\begin{equation}\label{w24:s154:eq:exchange}
             Y\log B_x+X C\log B_y C^{-1}=0.
\end{equation}
The underlying transport equations are integral divided-power identities.
\end{theorem}
\begin{proof}
Iterating $\sigma_x$ exactly $p$ times fixes $x,y$ and adds
\[
        k_x=([\zeta]-1)[p]_{[\zeta]^p}[X]
                 =p([\zeta]-1)[X]
\]
to $z$. Similarly $k_y=p([\zeta]-1)[Y]$. Both lie in $K$ since $F[\zeta]=1$. The factor $p$ here is the Witt integer. By the same-chart action, $C(z+k)=U(k)C(z)$ for $k\in K$, with the same matrix $L$ as in \eqref{w24:s154:eq:ah}. The two choices of moving endpoint give
\[
       B_x=C(z+k_x)C(z)^{-1},\qquad
       B_y=C(z+k_y)^{-1}C(z).
\]
Use \eqref{w24:s154:eq:pd} on these translations. After rationalization the divided powers are ordinary exponential coefficients. Taking the finite logarithm proves the claim.
\end{proof}

\begin{corollary}\label{w24:s154:cor:b}
On an adjacent pair write the step entry as $u(\alpha+\beta f(x))$ with constant $\alpha,\beta$. Then
\[
     (B_x)_{i,i+1}=p(\zeta-1)(\alpha+\beta f(X)),\qquad
     (B_y)_{i,i+1}=p(\zeta-1)(\beta+\alpha f(Y)).
\]
\end{corollary}
\begin{proof}
Summing $f(\zeta^j x)$ gives $p f(X)$ by the geometric series at zero, hence by a rational identity. In the adjacent entry the logarithm preserves the entry and unipotent conjugation has no effect. Solve \eqref{w24:s154:eq:exchange} using $X=1-Y$. The calculation descends integrally by $p$-regularity and the retraction. The second formula has no pole at $y=0$.
\end{proof}
%
\section{Extension across the complementary mark}
We give the regularity argument to identify precisely which part of the earlier mixed existence proof is replaced. The scalar equations are those of \cite[\S137.3]{w24:s154:L}. A compactness argument suffices here for convergence. The quantitative estimate of \cite[\S137.5]{w24:s154:L} is stronger when an explicit precision is required.

\begin{theorem}\label{w24:s154:th:extend}
Under the inputs of \S\ref{w24:s154:sec:input} with the indicated alternating step, there is a unique upper block unipotent $H$ whose strict upper entries have only negative powers of $y$ and for which
\begin{equation}\label{w24:s154:eq:reg}
       (\sigma_y H)^{-1} A_y H,\qquad H^{-1}G_y\varphi H,\qquad
       H^{-1}W_y\gamma H
\end{equation}
are regular over $R^+$. In the resulting frame the mixed arrow from $y$ to $x$ is $CH$. All same-label operations extend, and the entire comparison is unique up to unique isomorphism fixing its given restriction.
\end{theorem}
\begin{proof}
At finite precision every member of $R^\circ$ has a unique principal part with finitely many negative powers at zero, by dividing by the unit series $(1-y)^a$ there and clearing denominators. Subtracting it leaves an element of $R^+$. In the limit negative coefficients tend to zero in $B$. This also gives a linear retraction to the regular summand.

Proceed in order of increasing block distance. Suppose all shorter entries of the three matrices are regular. Let $a_n,g_n,k_n$ be the negative coefficients of a current entry $ij$ of step, Frobenius and winding, respectively. Put $r=w_j-w_i>0$. From \eqref{w24:s154:eq:squares}, products through an intermediate block have no negative part, giving
\begin{align}
 (q^n-1)g_n&=P^{w_j}a_n-P^{w_i}\one_{p\mid n}\varphi(a_{n/p}), \label{w24:s154:eq:first}\\
 (q^{mn}-1)k_n&=R^{w_j}[m]_{q^n}a_n-R^{w_i}\gamma(a_n).\label{w24:s154:eq:second}
\end{align}
Here a term with a nonintegral index is omitted. Composing the second square replaces $m$ by $M=m^j$ for any $j\ge1$, with $R_M=[M]_q/M$, since the diagonal factors telescope.

First evaluate \eqref{w24:s154:eq:second} at $q=1$. It gives $a_n(0)=m a_n(0)$, hence vanishing. For a nontrivial root $\xi$ of $p$-power order dividing $n$, choose $M$ fixing $\xi$ under powering. Then $R_M(\xi)=1/M$ and we obtain
\[
                  a_n(\xi-1)=M^{1-r}a_n(\xi-1).
\]
For $r>1$ this is vanishing. If $r=1$ the pair is adjacent. On the first primitive divisor the negative coefficients of its $p$-step return are $p\,a_n(\zeta-1)$ for $p\mid n$, by summation. Corollary~\ref{w24:s154:cor:b} kills them. Earlier changes cannot affect this test since the change in an adjacent step is a multiple of $q^n-1$. If $\xi$ has order $p^s$ with $s>1$, evaluation of \eqref{w24:s154:eq:first} gives
\[
     P(\xi)^r a_n(\xi-1)=a_{n/p}(\xi^p-1)
\]
with $P(\xi)\ne0$. This proves every remaining vanishing by induction.

Write $n=-a p^l$ with $p\nmid a$. Up to a unit, $q^n-1$ equals
$u\prod_{i=1}^l [p]_{q^{p^{i-1}}}$. Each nontrivial factor is Eisenstein in $u$, by its reduction modulo $p$ and constant coefficient. Division by such a distinguished polynomial follows by dividing modulo $p$ by the pure power of $u$ and lifting successive remainders $p$-adically. A remainder of smaller degree vanishing at the primitive root is zero by irreducibility. Divide in succession, as other factors are nonzero at each remaining root. Thus $c_n=a_n/(q^n-1)$ belongs to $B$.

It remains essential that $c_n\to0$. Cancelling in \eqref{w24:s154:eq:second} gives $k_n/R^{w_i}=R^r c_n-\gamma c_n$. The continuous additive map
\[
                    D_r(c)=R^r c-\gamma c
\]
is injective on $B$. Indeed, if $c=P^a d'$ with $P\nmid d'$, divide $D_r(c)$ by $P^a$ and reduce modulo $P$. Since $\gamma$ fixes the quotient, $\gamma P/P\equiv m$ and $R\equiv1/m$, the result is $(m^{-r}-m^a)d'$ in a characteristic-zero domain. This is nonzero. A nonzero $c$ has finite such order by separation. Now $B$ is compact Hausdorff as the inverse limit of the finite $B/\m^a$. Consequently $D_r$ is a homeomorphism onto its image. Since $k_n\to0$, we have $c_n\to0$.

Use the identity plus the entries $\sum_{n<0}c_n y^n$ on the current band as a change of frame. The negative Laurent coefficients of the new step vanish by construction. Equations \eqref{w24:s154:eq:first} and \eqref{w24:s154:eq:second} after substitution and cancellation give the changes needed to eliminate the other two negative parts. The earlier bands persist. In the finite product of these changes, the entries above the diagonal contain only negative powers. For uniqueness, any rectangular intertwiner $U$ between regular steps satisfies $(\sigma_y U)A=A'U$. Proceeding up rows from the bottom and across columns from the left, earlier entries are regular and the negative parts satisfy $(q^n-1)U_{ij,n}=0$. Thus $U$ is regular. Apply this to the quotient of two candidate changes, whose entries above the diagonal also contain only negative powers.

For completeness take a same-mark ratio $\eta$ with its independent full witness over the universal coefficient ring. Its comparison $U$ satisfies
\[
                  U(qy)A(y)=A(\eta y)U(y)
\]
in the new frame. The same induction applies. Here the ratio algebra is restricted free over the coefficient ring by the monic equations of \cite[\S139.8]{w24:s154:A} with right side $1+dz$, so $q^n-1$ is regular before specialization. For the winding to $q^a$, $a>0$ prime to $p$, the square has $\sigma_y^a$ on the unknown and both known steps are regular, so one cancels $q^{an}-1$ instead. For an arbitrary independent winding we use full-precision detection by these powers from \cite[\S147.5]{w24:s154:P}, on each negative coefficient separately. It follows that all are zero. Inverses extend by the triangular diagonals. Identities on strings extend by injection of the regular ring into its punctured ring with an independent point variable, then specialize with the ratios still recorded. Mixed strings lie on the puncture and were proved in Theorem~\ref{w24:s154:th:anchor}.

The same rectangular argument extends any identified isomorphism on the puncture with its inverse. The comparison with another choice of retraction is precisely such an isomorphism. A general extension with the prescribed free graded pieces admits adapted bases on this affine chart by successively splitting the graded quotients. This proves uniqueness in the stated category.
\end{proof}

\begin{remark}
If row $i$ of $G_x$ is divisible by $P^{w_i}$, both upper triangular changes preserve the condition since later weights are larger. The coefficient retraction and removal of the principal part reflect divisibility over the two base rings. Graded subquotients commute with the construction when the chosen adapted splitting respects them. Projection to the unrooted marked presentation and arithmetic patching still use the hypotheses of \cite[\S\S\involume{ch:witt}{4},\involume{ch:gluing}{7}]{w24:s153:K}. The proof above concerns the mixed arithmetic step and does not reprove those comparison theorems.
\end{remark}
%
\section{Which ordinary endpoints admit a witness?}\label{w24:s154:sec:unram}
The coefficient projection in Theorem~\ref{w24:s154:th:anchor} is designed to work without a section of the mixed cover. We now determine explicitly when one can solve the boundary equation over an unramified coefficient ring. We work with the physical units $X,Y$ before adjoining their $p$th roots. Assume $O$ is a complete discrete valuation ring with uniformizer $p$, perfect residue field $k$ and a Frobenius lift $\phi$ inducing $a\mapsto a^p$. Let $X+Y=1$, with $X,Y\in O^\times$, and put
\[
 a=\bar X,\quad b=\bar Y,\quad
 \delta_X=\frac{X^p/\phi(X)-1}{p},\qquad
 \delta_Y=\frac{Y^p/\phi(Y)-1}{p}.
\]
We ask for a full Witt vector over $O$ solving
\begin{equation}\label{w24:s154:eq:ordinary}
                      [X]+[Y]-1=V(1)z .
\end{equation}

\begin{lemma}\label{w24:s154:lem:ghost}
A sequence $c_i\in O$ is the ghost sequence of a Witt vector over $O$ exactly when $c_i\equiv\phi(c_{i-1})\bmod p^i$ for $i\ge1$.
\end{lemma}
\begin{proof}
If $A\equiv B\bmod p$ then $A^{p^j}\equiv B^{p^j}\bmod p^{j+1}$ by repeated binomial expansion. Apply this to the pair $z_l^p,\phi(z_l)$, multiply by $p^l$ and sum for $0\le l<i$. This gives necessity and shows that the contribution of the first $i$ already constructed coordinates to the $i$th ghost equals $\phi(c_{i-1})$ modulo $p^i$. Hence the remaining numerator is divisible by $p^i$ and gives the next coordinate. Begin with $z_0=c_0$.
\end{proof}

\begin{theorem}[Two congruences suffice]\label{w24:s154:th:ordinary}
For odd $p$ the equation \eqref{w24:s154:eq:ordinary} is soluble if and only if one of the following exclusive alternatives holds.
\begin{enumerate}
\item $a,b\in\F_p$ and $X^p+Y^p\equiv1\bmod p^2$.
\item $a,b\notin\F_p$ and $X^p\equiv\phi(X)\bmod p^2$, $Y^p\equiv\phi(Y)\bmod p^2$.
\end{enumerate}
For $p=2$ it is soluble exactly when
\[
                ab=1,\qquad \bar\delta_X=\bar\delta_Y=1 .
\]
In each case the only positive-ghost compatibility conditions needed are those between indices $1,2$ and $2,3$.
\end{theorem}
\begin{proof}
The ghosts of $V(1)z=V(Fz)$ are zero and then $p w_i(z)$ for $i\ge1$. Thus we must prescribe
\[
       c_i=w_i(z)=(X^{p^i}+Y^{p^i}-1)/p\quad (i\ge1).
\]
They belong to $O$ by reduction. As $k$ is perfect we can choose $c_0$ so $\phi(c_0)\equiv c_1\bmod p$. For $i\ge1$ the next condition of Lemma~\ref{w24:s154:lem:ghost} is divisibility by $p^{i+2}$ of
\[
       \phi(X)^{p^i}\big((1+p\delta_X)^{p^i}-1\big)
       +\phi(Y)^{p^i}\big((1+p\delta_Y)^{p^i}-1\big).
\]
The reduction of each parenthesis divided by $p^{i+1}$ is $\bar\delta$ for odd $p$, and $\bar\delta+\bar\delta^2$ at two. Indeed the first powering gives these residues by expansion. From the second powering onwards a term $1+p^j e$ with $j\ge2$ gives $1+p^{j+1}e$ modulo $p^{j+2}$. Calling these respective residues $A,B$ for $X,Y$, the entire condition becomes
\begin{equation}\label{w24:s154:eq:finite}
               A a^{p^{i+1}}+B b^{p^{i+1}}=0\quad (i\ge1).
\end{equation}

The first two equations have invertible coefficient matrix unless $(a/b)^{p^2}=(a/b)^{p^3}$. This equality is equivalent to $a/b\in\F_p$ by injectivity of Frobenius, hence to $a,b\in\F_p$ since $a+b=1$. In the invertible case both coefficients vanish. In the other case all equations coincide. For odd $p$ their common left side is the reduction of $(X^p+Y^p-1)/p$, proving the alternatives.

At two there are no two nonzero elements of $\F_2$ summing to one. The invertible case therefore applies, so both reduced $\delta$ values are in $\F_2$. Moreover
\[
              a^2\bar\delta_X+b^2\bar\delta_Y
                      =\overline{(X^2+Y^2-1)/2}=ab .
\]
Neither both zero nor precisely one equal to one is possible, since the latter would imply $a=b$. Both must be one, forcing $ab=1$. These conditions also suffice by \eqref{w24:s154:eq:finite}. The ghost criterion produces a full solution and injectivity of ghosts over $O$ verifies the original equation.
\end{proof}

\begin{example}[A failed section and a simultaneous family]\label{w24:s154:ex:six}
Take $p=3$, $O=\Z_3$, $X=2$, $Y=-1$. The required ghosts $c_1=2$, $c_2=170$ differ by $168$, indivisible by nine. Hence this pair does not admit the mixed witness over $\Z_3$. Solving the equation with $Vz$ in place of $V(1)z$ would shift the indices and miss this obstruction.

In the integral algebra $\Z[X]/(X^2-X+1)$ put $Y=1-X=X^{-1}$. For every $i\ge1$ the sum $X^{p^i}+Y^{p^i}$ equals $-1$ at two, $-2$ at three and $1$ for primes at least five, by reducing the exponent modulo six. Thus one can take the Witt integer $z=-1$ at two and three and $z=0$ otherwise. The identities follow on all ghosts over a torsion-free ring and persist after every reduction. At two the first three Witt coordinates of the integer $-1$ are $(-1,-1,-1)$, whereas at three they are $(-1,0,0)$.
\end{example}

To read the second calculation in Figure~\KLink{sixth-roots}, pair the two exponents $p^i$ and $-p^i$ modulo six. The two points can coalesce at $-1$.
\KDiagram{sixth-roots}{The two sixth roots $X,Y$ have exponents $1,5$. At $p=2$ they move to the pair with exponents $2,4$. At $p=3$ both move to exponent $3$. All other primes preserve the original unordered pair.}

\begin{corollary}
At two the only possible residue values of $X$ are roots of $t^2+t+1$. At each odd prime they lie in the zero set of the nonzero polynomial
\[
                       \frac{t^p+(1-t)^p-1}{p}\pmod p .
\]
In particular unramified endpoint solutions at a fixed prime do not detect all mixed points over an infinite residue field.
\end{corollary}
\begin{proof}
At odd primes both alternatives imply the numerator is zero modulo $p^2$. The polynomial before reduction has integral coefficients and linear coefficient $-1$. At two use $ab=1$ and $a+b=1$. The free cover of Lemma~\ref{w24:s154:lem:free} still supplies choices after faithfully flat extension at arbitrary allowed endpoints, so the restriction is on unramified sections.
\end{proof}
%
\section{The kernel of the alternating path representation}\label{w24:s154:sec:path}
We address a separate question at the end of \cite{w24:s154:G}. If a symmetry acts on two ordered inertia generators by powers and conjugations, does it preserve the kernel used in forming an alternating flag? We can answer at the level of the entire truncated group algebra, without knowing the conjugating series.

Let $A$ be a commutative ring, $d\ge1$, and $\mathcal T_d$ the free associative algebra on $X,Y$ over $A$ modulo words of length greater than $d$. Its augmentation ideal is $\mathfrak a$. Let $w$ be one alternating word of length $d$. Write $\bar w$ for the alternating word of the same length starting with the other letter. On $d+1$ positions represent a letter by the sum of $E_{i-1,i}$ over positions $i$ carrying it, indexed from one. Multiplication of words is in matrix order. Put
\[
                   \mathfrak k_w=(X^2,Y^2,\bar w).
\]
\begin{theorem}\label{w24:s154:th:kernel}
The kernel of this representation is $\mathfrak k_w$, over every $A$. Each substitution
\begin{equation}\label{w24:s154:eq:inertia}
     X\longmapsto U^{-1}P(X)U,\qquad Y\longmapsto V^{-1}Q(Y)V
\end{equation}
with $U,V\in1+\mathfrak a$, zero constant terms and invertible linear coefficients of $P,Q$ preserves the kernel in both directions. On the quotient the action on a graded word is the product of its letter multipliers. The assertion is compatible with truncation along prefixes.
\end{theorem}
\begin{proof}
A word of length $j$ has matrix equal to the sum of $E_{i,i+j}$ for occurrences starting at position $i+1$. Every alternating word of length $j<d$ occurs, and the two lists of starting positions are disjoint for $j>0$. At length $d$ only $w$ occurs. Different lengths lie on different diagonals. Thus the surviving monomials are independent even over rings with torsion, and the omitted monomials generate exactly the displayed ideal.

The square of the first image is $U^{-1}P(X)^2 U$, in the ideal of $X^2$, and the second works identically. In length $d$ only linear terms survive. Thus $\bar w$ is multiplied by a unit. The full map is invertible by filtration, since its graded maps in the monomial bases are diagonal units. The same is true of its induced map on the quotient. This proves equality of kernels. Deleting the last row and column in the upper triangular representation is the representation for the prefix. The substitution commutes with length truncation, as claimed.
\end{proof}

\begin{corollary}\label{w24:s154:cor:path}
Let $\Gamma$ be the free group on $g_0,g_1$ and $J_\Gamma$ the augmentation ideal in $A[\Gamma]$. Under
\[
                A[\Gamma]/J_\Gamma^{d+1}\simeq\mathcal T_d,\qquad
                   g_0\mapsto1+X,\quad g_1\mapsto1+Y,
\]
any ordered power-conjugation operation with unit slopes preserves the alternating quotient. This holds also for a continuous action on a free pro-$l$ group with the analogous ordered inertia law over $\Z_l$.
\end{corollary}
\begin{proof}
Finite geometric inversion defines the indicated homomorphism. Its inverse takes $X,Y$ to $g_0-1,g_1-1$, as is checked on the generators. Integral powers give $P(X)=(1+X)^a-1$ and similarly for $Y$. Over $\Z_l$ the group $1+\mathfrak a$ is pro-$l$, as reduction modulo $l^k$ gives finite groups of $l$-power order by counting coefficients. The map from the free pro-$l$ group exists by its defining property. Binomial coefficients of $l$-adic exponents are integral and their finite truncations compute continuous powers. Evaluating the conjugators in this group gives precisely \eqref{w24:s154:eq:inertia}, which intertwines the maps on both generators and hence on the group by continuity. Theorem~\ref{w24:s154:th:kernel} applies.
\end{proof}

\begin{example}
For $w=XYXY$, the kernel in the truncated algebra is $(X^2,Y^2,YXYX)$. Interchanging the two loops takes its last generator to the nonzero matrix $E_{0,4}$. Taking both alternating flags together removes that last relation from the common kernel, leaving $(X^2,Y^2)$. By contrast $X\mapsto X+Y$ sends $X^2$ to $XY+YX$ modulo the two squares, nonzero already for $d=2$. Preserving the two inertia classes is a genuine hypothesis.
\end{example}

\subsection{Comparison with ordinary complex transport}
We can identify the complex quotient without evaluating any connection constants. In $\mathcal T_d\otimes\mathbb C$ (taking the integral algebra initially) consider
\[
                  dS=\left(X\frac{dx}{x}+Y\frac{dx}{x-1}\right)S.
\]
Choose a base point off the poles and positively oriented based loops going once around the separate finite poles along fixed access paths. Use the product of loops in operator order.

\begin{proposition}\label{w24:s154:prop:complex}
The resulting two holonomies, after projection to the alternating flag, induce a faithful representation of the quotient by $\mathfrak k_w$ over $\mathbb C$. Its kernel before taking this quotient is exactly the complexification of the integral word kernel.
\end{proposition}
\begin{proof}
Near either pole write the equation as $dS/dt=(L/t+B(t))S$ with $L=X$ or $Y$, and $B$ holomorphic of positive word degree. We construct a single-valued solution factor $H(0)=1$ with $S=H(t)\exp(L\log t)$. Its equation is $H'=[L,H]/t+B H$. Solve by successive homogeneous word degrees. Degree zero is one. The degree $j$ commutator uses the degree $j-1$ term of $H$, which vanishes at zero for $j>1$ and commutes with $L$ for $j=1$. Thus the right hand side at every degree is holomorphic and has a unique primitive vanishing at zero. There are only $d$ steps.

Local monodromy in the original frame is conjugate to $\exp(2\pi i L)$ by an element of $1+\mathfrak a$. The access path gives another such conjugation by the finite iterated integral solution. Therefore sending the two augmentation generators to the two holonomies minus one has the form \eqref{w24:s154:eq:inertia} with both slopes $2\pi i$. Theorem~\ref{w24:s154:th:kernel} proves the assertion.
\end{proof}

This calculation identifies an actual kernel in the ordinary complex path representation. It also proves the algebraic stability required of any specified ordered inertia action. It supplies no comparison between the integral Witt matrices and an independently constructed realization of those paths. In particular the complex multiplier $2\pi i$ does not specify an integral period isomorphism at each prime.
%
\section{Integral flags from ordered paths}\label{w24:s154:sec:flag}
Preservation of an algebra kernel need not give a preferred matrix on the represented module. We construct such matrices with one additional datum and calculate the ambiguity if it is lost. The direction of the comparison permits noninvertible prime factors.

Let $\mathcal B_d=\mathcal T_d/(X^2,Y^2)$ over the commutative ring $A$. Fix the first letter of an infinite alternating word and denote the other letter by $Z$. Form the right module
\[
                R_d=\mathcal B_d/Z\mathcal B_d,\qquad
                V_d=\operatorname{Hom}_A(R_d,A).
\]
The notation $Z\mathcal B_d$ denotes the right ideal of words beginning with $Z$. The empty word $r_0=1$ and the consecutive prefixes $r_1,\ldots,r_d$ form a free basis of $R_d$. Right multiplication by a letter extends a prefix precisely when it is the next letter. On $V_d$ the dual operators therefore give exactly the column representation of \S\ref{w24:s154:sec:path}. Write it as $\rho_d$. The projections of the row modules dualize to inclusions of the column flags.

\begin{theorem}[Contravariant modification]\label{w24:s154:th:flag}
Suppose $S$ is an augmentation-preserving endomorphism of $\mathcal B_d$ with
\[
   S(X)=b_X U_X^{-1}XU_X,\qquad S(Y)=b_Y U_Y^{-1}YU_Y,
       \qquad U_X,U_Y\in1+\mathfrak a .
\]
Here the $b$'s are arbitrary elements of $A$. Retain the conjugator $U_Z$ of the excluded initial letter. The rule
\begin{equation}\label{w24:s154:eq:rows}
           [r]\longmapsto [U_Z S(r)]
\end{equation}
is a well-defined map of underlying $A$-modules of prefixes. Its dual matrix $B_S$ satisfies
\begin{equation}\label{w24:s154:eq:rep}
               \rho_d(a) B_S=B_S\rho_d(S(a))\qquad(a\in\mathcal B_d).
\end{equation}
It is upper triangular and factors as
\[
      B_S=\operatorname{diag}(1,c_1,\ldots,c_d)\,U,\qquad
      c_i=\prod_{j=1}^i b_{w_j},
\]
with $U$ upper unipotent over $A$. The construction respects all prefixes for compatible data at successive lengths. For composition take
\[
              U_{Z,\,2\circ1}=U_{Z,2}S_2(U_{Z,1}).
\]
Then $B_{2\circ1}=B_1 B_2$. If the excluded letter itself maps to $b_Z Z$, the choice $U_Z=1$ works throughout this subcategory.
\end{theorem}
\begin{proof}
The proposed map sends $Zr$ to $b_Z ZU_Z S(r)$, which lies in the right ideal. Writing its action on prefixes as $F_S$, we have
$F_S([r]a)=F_S([r])S(a)$. Dualizing gives \eqref{w24:s154:eq:rep} including the indicated order.

For the explicit entries, expand $U_Z S(r_i)$ in the prefix basis after projection. The coefficient of $r_j$ is $(B_S)_{ij}$. Every factor $S(w_l)$ contributes a scalar $b_{w_l}$ and a conjugate of $w_l$ starting in degree one with that letter. Extract all $i$ scalars before multiplying. The residual expression begins in degree $i$ with $r_i$, since the initial conjugator has constant one. This proves the factorization even when a scalar is a zero divisor. The construction is compatible with deleting terms above a given length. Finally
\[
       F_2 F_1([r])=[U_{Z,2} S_2(U_{Z,1}) S_2S_1(r)] .
\]
The indicated product conjugates $Z$ for the composite by direct substitution. Transposition reverses the order, proving the claim.
\end{proof}

\begin{corollary}[Effective factors]\label{w24:s154:cor:effective}
For $b_X=b_Y=P=[p]_q$ the matrix is integrally equivalent to $\operatorname{diag}(1,P,\ldots,P^d)$ and has an integral two-sided inverse numerator at denominator $P^d$. At the identity its factors are $1,p,\ldots,p^d$. With common factors $[p]_{q^{p^i}}$ at successive operations the composite has factors $[p^e]_q^j$ for $0\le j\le d$ after $e$ steps.
\end{corollary}
\begin{proof}
Use $U^{-1}\operatorname{diag}(P^{d-j})_{j=0}^d$ for the inverse numerator. Apply the composition formula over a common coefficient ring, substituting in the entries before each operation. The common letter multiplier becomes the product of the successive factors, namely $[p^e]_q$ by telescoping. At $q=1$ the substitution by $p$ on a loop is intrinsic in this quotient since $(1+X)^p-1=pX$ and likewise for $Y$.
\end{proof}

\begin{example}[The conjugator cannot simply be forgotten]
Let the first letter be $X$, so $Z=Y$. For the identity endomorphism either $U_Y=1$ or $U_Y=1+XY+YX$ conjugates $Y$ to itself. Indeed $XY+YX$ commutes with both letters modulo squares. In the latter case $r_0$ maps to $r_0+r_2$ for $d\ge2$, and in the former it maps to $r_0$. These are two possible lifts of the same algebra operation, distinguishable on the integral flag. A functor must of course send its identity to identity. The example exhibits the ambiguity of the forgetful map on pairs, before a functorial lift has been chosen.
\end{example}

\begin{remark}
The effective factor $[p]_q$ comes from the normal line of Corollary~\ref{w24:s154:cor:divisor}. The theorem proves the row factors and all composition identities for coherently lifted operations. Matching these factors alone cannot identify the particular off-diagonal entries of $G_x$ or the point comparisons. Equation \eqref{w24:s154:eq:rep} tests an action on words, whereas the cyclic Frobenius square also changes the spatial variable. Relating the two is a separate comparison problem.
\end{remark}
%
\section{The actual cyclic matrices on the path quotient}\label{w24:s154:sec:bridge}
We can go further for the matrices of \cite[\S\S\involume{ch:compatibility}{16}--\involume{ch:lattice}{17}]{w24:s153:K}. We realize their off-diagonal entries as well as the diagonal factors in the preceding construction. We work with all finite prefixes simultaneously, so equality of operators means equality at each finite word degree. This is a construction from the cyclic matrices. The direction of the construction will matter.

\subsection{The two rows as an algebra}
Write $z$ for the word variable of weight two, and use the completion $\mathcal B$ of the alternating algebra by length. There is an injective algebra homomorphism
\[
       X\mapsto E_{12},\qquad Y\mapsto z E_{21},\qquad
       XY+YX\mapsto z I .
\]
Indeed the two alternating words of each positive even length $2a$ give $z^a E_{11},z^a E_{22}$, and those of length $2a+1$ give $z^a E_{12}, z^{a+1}E_{21}$. Thus $1+\mathfrak a$ consists of the matrices
\begin{equation}\label{w24:s154:eq:unitmat}
                K(z)=\begin{pmatrix}1+zA&B\\zC&1+zD\end{pmatrix}
\end{equation}
with arbitrary power series entries $A,B,C,D$. All such matrices are invertible by length. For the word starting with $X$, the prefix row of a word is its first matrix row. The ordered basis is $z^a e_0,z^a e_1$, where $e_0=(1,0)$, $e_1=(0,1)$, of weights $2a,2a+1$. The first-row description has kernel $Y\mathcal B$, by the same monomials.

\begin{lemma}[Substitution and right multiplication]\label{w24:s154:lem:sub}
Let $b$ be any scalar, $L\in1+z A[[z]]$ over a coefficient ring $A$, and $K$ as in \eqref{w24:s154:eq:unitmat}. The row operator
\begin{equation}\label{w24:s154:eq:rowshape}
       F(z)\longmapsto F(b^2 z L(z))\,\operatorname{diag}(1,b)\,K(z)
\end{equation}
is exactly the prefix construction of Theorem~\ref{w24:s154:th:flag} with both slopes $b$. These operations are closed under composition, also after coefficient substitutions.
\end{lemma}
\begin{proof}
Define $S_0(X)=bX$, $S_0(Y)=b L(z)Y$, using the central series in $XY+YX$. It respects the square relations, and $S_0(z)=b^2zL(z)$. Put $D_L=\operatorname{diag}(1,L^{-1})$. Then $D_L^{-1}Y D_L=L Y$. For $S(a)=K^{-1}S_0(a)K$ take conjugators $K,D_L K$. In the prefix rule the left factor $D_L$ has no effect on the first row. On a prefix $z^a$ or $z^a X$ the remaining expression is exactly \eqref{w24:s154:eq:rowshape}.

For the composite $S_2 S_1$ the new scalar is $b_1b_2$, the new series is $L_2 S_{0,2}(L_1)$, and the new unit is $S_{0,2}(K_1)K_2$. Indeed $S_{0,2}$ substitutes $b_2^2zL_2$ on central elements and preserves the two diagonal positions of a diagonal element with both constants one. Hence the two new conjugators are the products required in Theorem~\ref{w24:s154:th:flag}. This is a polynomial calculation at each word length.
\end{proof}

\begin{theorem}[Realization of the first chart]\label{w24:s154:th:bridge}
For the alternating tower of \cite[\S\S\involume{ch:compatibility}{16}--\involume{ch:localapplication}{18}]{w24:s153:K} one can take regular adapted frames in which the step, linearized Frobenius and positive unit windings all have the form \eqref{w24:s154:eq:rowshape}. Their parameters are
\[
\begin{array}{c|cc}
 & b & b^2zL(z)\\ \hline
 A_x&1&z\\
 G_x&P&P^2z\\
 W_{x,h}&R_h&u^{-2}\psi_h((hR_hu)^2 z)
\end{array}
\]
where $R_h=[h]_q/h$, $p\nmid h$ and $\psi_h$ is the compositional inverse of $\Psi_h$ at zero. The formula in the last row is integral after expanding. For each row $K$ is read off from the first two rows of the matrix after removing the row factors. The lifted operations satisfy the cyclic squares including their coefficient substitutions.
\end{theorem}
\begin{proof}
Work first on the puncture, with powers of $u$ invertible. A diagonal $D(v)$ in the ordered basis acts by $F(z)\mapsto F(v^2z)\operatorname{diag}(1,v)$. By the row formulas of \cite[\involume{ch:compatibility}{\S16}]{w24:s153:K}, stripped Frobenius is right multiplication by $B_F(z,x)$ and stripped winding is
$F\mapsto (F B_h)(\psi_h(z))$. In restored frames the matrices are $D(u)^{-1}G^\flat D(Pu)$ and $D(u)^{-1}W_h^\flat D(hR_hu)$. Substituting the diagonal rule gives exactly the two arguments in the table. The remaining right multiplier has diagonal constants $1,b$ and lower left entry divisible by $z$. Its second row has factor $b$ on the puncture for the prime as well. Indeed it is the second row of
\[
  \operatorname{diag}(1,u^{-1})B_F((Pu)^2z,x)
          \operatorname{diag}(1,Pu).
\]
The lower left term of $B_F$ starts in $z$ and the second column carries $Pu$. This gives $K$ of \eqref{w24:s154:eq:unitmat} without inverting $P$. The stripped step is multiplication by the two-state matrix, yielding the first row of the table after restoration. The inverse series $\psi_h$ exists over $\Z_p$ because $\Psi_h'(0)=h^2$ by \eqref{w24:s154:eq:square}. The coefficient of $z^i$ in $L$ is obtained by dividing the term of degree $i+1$ in $\psi_h((hR_hu)^2z)$ by $u^2 R_h^2$ and removing $z^{i+1}$. It is integral, with constant term one.

We justify retaining this form in the regular frame. For the step, or for Frobenius after its row factors, right multiplication in the alternating algebra is equivalent to equality of entries $(i,j)$ and $(i+2,j+2)$ whenever both occur. This follows directly from the two prefix rows. At a gap $k>1$ the regularization in \cite[\involume{ch:lattice}{\S17}, proof of the extension theorem]{w24:s153:K} uses the transform of
\[
                 \widetilde g=\frac{G_{i,i+k}/P^i}{(q^p-1)^k}.
\]
In that construction one subtracts the values of the transform at zero and takes the sum of their dilates to obtain the correction $u^k C$. It depends only on this series and $k$. More explicitly, for the transform entries $F_j(t)$ the prescribed entries of the correction transform are
$\sum_{a\ge1}(F_{p^a j}(p^a t)-F_{p^a j}(0))$.
We use the earlier convergence and regularity estimates for this operation. Equal inputs can therefore receive identical corrections. Apply the corrections on a whole band at once by the identity plus that band. Cross terms affect only later bands. The change has period two along the band and hence is right multiplication by a unit of \eqref{w24:s154:eq:unitmat}. Its inverse is of the same kind. The step and the normalized prime retain their repeated entries by Lemma~\ref{w24:s154:lem:sub} with $L=1$. Winding retains its stated substitution because the frame changes have identity substitution. The first band already has the required regularity by \cite[\involume{ch:compatibility}{\S16}]{w24:s153:K}. Induction gives compatible frames on every finite prefix, since the correction at a given entry involves only its interval and the same coefficient operations.

In the final frames the row factors and regularity of \cite[\involume{ch:lattice}{\S17}]{w24:s153:K} make the first two normalized rows integral. These rows are $e_0 K$ and $e_1 K$, since the substitution changes neither constant row. They therefore recover the entire integral $K$. For the word starting with $Y$ use the quotient by the initial grade as in \cite[\involume{ch:localapplication}{\S18}]{w24:s153:K}. Equivalently the second matrix row of an algebra element describes the other prefix space in the ordered basis $e_1,z e_0,z e_1,\ldots$. Left multiplication by the extra diagonal $D_L$ on that row is absent because the excluded letter is now $X$. In the first prefix space the row $e_1$ starts the quotient, and \eqref{w24:s154:eq:rowshape} there has the additional common scalar $b$ in this basis. Dividing that factor before specialization gives exactly this second space.

Finally the parameters of \eqref{w24:s154:eq:rowshape} are faithful over the original coefficient rings when $b$ is regular. The constant rows give $b,K$, and the image of $z e_0$ then gives $b^2zL$. Compare the two compositions in each cyclic square before specialization, using the known matrix identities in every weight. The parameters agree by faithfulness, so the two lifted conjugators and substitutions agree as well. This proves the squares for these lifted operations even on subsequent torsion tests.
\end{proof}

\begin{example}[The first nonlinear winding term]
For $h=2$ at an odd prime, $\Psi_2(z)=4z+z^2$ and $\psi_2(z)=z/4-z^2/64+O(z^3)$. Thus $L(z)=1-R_2^2u^2z/4+O(z^2)$. After removing the row factors the image of $z e_0$ differs from $z$ times the image of $e_0$ in weight four by $-R_2^2u^2/4$. Treating every winding as mere right multiplication would miss this term already at $XYXY$.
\end{example}
%
\section{A determinant obstruction for based loops}\label{w24:s154:sec:det}
We now test a stronger interpretation of the conjugators. In the two-row algebra each of $1+X,1+Y$ has determinant one. So does every product of these loops and their inverses, and the condition persists in the length completion. We ask whether the represented operation can keep its given prefix matrix and its action on the algebra while using such conjugators. We take the tower starting with $X$ and work in the restored punctured frames \emph{before} the spatial regularization of Theorem~\ref{w24:s154:th:bridge}.

\begin{lemma}\label{w24:s154:lem:detK}
For the cyclic step, prime comparison and unit winding in those frames, $\det K(z)=1$.
\end{lemma}
\begin{proof}
The stripped step $\left(\begin{smallmatrix}1+zf&1\\zf&1\end{smallmatrix}\right)$ has determinant one. The stripped two-state comparison $B$ of \cite[\involume{ch:compatibility}{\S16}]{w24:s153:K} satisfies
\[
          A^{(h)}(z,x)B(z,x)=B(z,q^h x) A(\Psi_h(z),x^e),
\]
with $h=1,e=p$ for the prime and $e=1$ for winding. Taking determinants gives a series fixed by $x\mapsto q^h x$. In the expansion at zero its positive coefficients vanish by cancellation of $q^{hj}-1$ in the punctured coefficient domain. We use here the injective spatial expansion of \cite[\involume{ch:puncture}{\S13}]{w24:s153:K}. At zero the equation reads $C^h B=B C$ with $C=I+E_{12}$. Together with $B_{00}(z,0)=1$ this gives diagonal $1,1/h$ and zero lower left entry. Thus $\det B=1/h$. Restoration multiplies the right determinant by $h b$, and extracting $\operatorname{diag}(1,b)$ divides it by $b$. For the prime the equality follows before specialization by cancellation of the regular factor. This gives the claim.
\end{proof}

\begin{theorem}[The missing scalar on a based prefix tower]\label{w24:s154:th:obstruct}
Let $h>1$ be prime to $p$. Use the ordered endomorphism $S$ and the prefix operator of Lemma~\ref{w24:s154:lem:sub} for the winding in Theorem~\ref{w24:s154:th:bridge}. Then the following assertions hold in the specified punctured frame.
\begin{enumerate}
\item No conjugator of $Y$ giving this same algebra endomorphism and the same prefix operator in every length has determinant one.
\item There is a unique scalar $s_h(z)$ of constant term one with $s_h^2=L$. It is integral even for $p=2$. Replacing $D_L K$ by $s_h D_L K$ preserves the algebra endomorphism and gives determinant one, but multiplies the output prefix row by $s_h$. The corrections respect composition.
\end{enumerate}
\end{theorem}
\begin{proof}
Write $U=D_L K$. Its determinant is $L^{-1}$ by Lemma~\ref{w24:s154:lem:detK}. Any second choice $U'$ with the same image of $Y$ has $U'U^{-1}$ commuting with $Y$, since $b$ is a unit. The centralizer of $zE_{21}$ in our units consists of
\[
               \begin{pmatrix}r&0\\z c&r\end{pmatrix},
                    \qquad r(0)=1 .
\]
This follows by multiplying the two matrices and cancelling the formal variable. Equality of the images of the empty prefix gives equality of first rows of $U'$ and $U$, hence $r=1$. Their determinants agree.

For the first coefficient substitute $T=\exp t$ into $\Psi_h(\Delta(T))=\Delta(T^h)$, where $\Delta(T)=T+T^{-1}-2$. Comparison through $t^4$ gives
\[
 \Psi_h(z)=h^2z+\frac{h^2(h^2-1)}{12}z^2+O(z^3),\qquad
 L(z)=1-\frac{h^2-1}{12}R_h^2u^2 z+O(z^2).
\]
Thus $L\ne1$ in the characteristic-zero punctured ring. This proves the obstruction. Central multiplication by $s_h$ has determinant effect $s_h^2$, giving the required equation.

At an odd prime the square root is constructed successively by division by two. At two, $h$ is odd. Write $v=(h-1)/2$. The symmetric Laurent polynomial
\[
                 T^{-v}[h]_T=\sum_{i=-v}^{v} T^i
                    =J_h(\Delta(T))
\]
gives $J_h\in\Z[z]$ with $J_h(0)=h$. Equation \eqref{w24:s154:eq:square} gives $\Psi_h(z)=zJ_h(z)^2$. Put $w=\psi_h((hR_hu)^2z)$. Then
\[
                s_h(z)=h/J_h(w),\qquad
                s_h(z)^2=w/(R_h^2 u^2 z)=L(z).
\]
Here $J_h(w)$ is a unit, so the first expression proves integrality without dividing by two or by $u$. Uniqueness follows by comparing coefficients in a torsion-free ring. The composition rule $L_{21}=L_2 S_{0,2}(L_1)$ gives $s_{21}=s_2 S_{0,2}(s_1)$ by the same uniqueness, including coefficient substitutions. The central scalar commutes with both letters and multiplies every output row. It changes even the empty prefix at degree two, since the first coefficient of $s_h$ is half that of $L$.
\end{proof}

The ambiguity in Figure~\KLink{scalar-action} is visible even on the first row. The same scalar cancels when it occurs on the two sides of a conjugation.
\KDiagram{scalar-action}{Let $U=D_LK$. Multiplying the two-row matrix by $s_h$ multiplies its determinant by $s_h^2=L$. The central scalar survives in the prefix row.}

\begin{example}
At two take $h=3$. Then $J_3(z)=3+z$ and $s_3=3/(3+w)$. The first coefficient is $-R_3^2 u^2/3$. It is a nonzero integral coefficient in the based tower.
\end{example}

\begin{proposition}[Generation away from two]\label{w24:s154:prop:generate}
If two is invertible in the coefficient ring, every determinant-one unit of \eqref{w24:s154:eq:unitmat} belongs to the length closure of the group generated by $1+aX,1+aY$ with arbitrary coefficients $a$.
\end{proposition}
\begin{proof}
Filter by word length. The leading nonidentity component of a determinant-one unit at odd degree $2j+1$ is a combination of $z^j X,z^j Y$. In even degree $2j>0$ it is a multiple of $z^j(E_{11}-E_{22})$ by the determinant condition. A group commutator of units starting with positive degrees $r,s$ has degree $r+s$ term the commutator of the leading terms and has zero lower terms, by expansion. The bracket $[X,Y]$ supplies $z(E_{11}-E_{22})$. Its successive brackets with the letters supply $2zX,-2zY$, and the identical recursion with extra central powers of $z$ supplies all indicated components. At each stage one coefficient may be varied freely because two is invertible. Cancel the leading component by multiplying by an inverse word, and iterate to any finite length.
\end{proof}

This last generation uses coefficients in the whole base ring. It does not identify the conjugators with paths over a fixed smaller coefficient ring, and at two we have only proved integrality of the determinant correction. The obstruction is relative to the specified endomorphism, all prefixes and their given frame. A change of comparison, an additional scalar line or a different path law has to be tested separately.
%
\section{The correcting series is the reciprocal metric}\label{w24:s154:sec:cost}
The scalar in Theorem~\ref{w24:s154:th:obstruct} is individually integral. We now ask if one change of frame on the whole system produces all the corrections while leaving the prime operation unchanged. Use the formal power series
\[
      \mathcal L(t)=\frac{2\operatorname{arsinh}(\sqrt t/2)}{\sqrt t},
      \qquad \mathcal C(t)=\mathcal L(t)^{-1}.
\]
These are rational series of constant term one. On the positive scalar ray $\mathcal L$ is exactly the primitive lattice coefficient of Theorem~\ref{w24:s154:th:metric}. Here we substitute the central word variable multiplied by $u^2$.

\begin{theorem}[A rational comparison and its first integral obstruction]\label{w24:s154:th:cost}
Consider spatially constant scalar frame changes $M(u,z)\in1+z\Q_p[[u,z]]$ acting by right multiplication on prefix rows. Use the matrix convention $B\mapsto M B(\theta M)^{-1}$, where $\theta$ changes the coefficient parameter to the one at the other end. There is precisely one such change which fixes the prime matrix and supplies the factor $s_h$ of Theorem~\ref{w24:s154:th:obstruct} on a fixed unit winding $h>1$. It is
\begin{equation}\label{w24:s154:eq:cost}
                          M(u,z)=\mathcal C(u^2 z).
\end{equation}
It fixes the step and works for all the unit windings. Its first nonintegral coefficient in $z$ occurs at
\[
              j_p=\begin{cases}1,&p=2,\\ (p-1)/2,&p>2.\end{cases}
\]
The coefficient has denominator of $p$-adic order three at two and one at every odd prime. Hence already in word length $2j_p$ there is no integral change in this class preserving the prime and inducing the prescribed correction.
\end{theorem}
\begin{proof}
The prime row substitution of Theorem~\ref{w24:s154:th:bridge} gives the exact scalar condition
\begin{equation}\label{w24:s154:eq:primefix}
               M(u,P^2 z)=M(uP,z).
\end{equation}
Indeed the factor on the left of the matrix is carried through the row substitution, whereas the factor on the right is evaluated at $q^p$. We may read equality on the empty row and cancel the unit $K$. For the coefficient $m_i(u)$ of $z^i$ the Laurent series $m_i(u)/u^{2i}$ is therefore invariant under $u\mapsto(1+u)^p-1$. Its lowest nonconstant term of degree $n\ne0$ would require $p^n=1$. Removing the constant first makes this argument valid also for a possible pole. Thus $M(u,z)=C(u^2z)$ for a one-variable series $C$.

For the winding write $t=(hR_hu)^2 z$, $w=\psi_h(t)$. The resulting multiplier is $C(w)/C(t)$. Since $\Psi_h(w)=t$, the relation between the inverse hyperbolic sines gives
\begin{equation}\label{w24:s154:eq:metricratio}
             w\mathcal L(w)^2=t\mathcal L(t)^2/h^2,\qquad
             \mathcal L(t)/\mathcal L(w)=s_h .
\end{equation}
For an entirely formal justification put $w=4\sinh^2(v/2)$, so $t=4\sinh^2(hv/2)$. This substitution is injective by its leading term. Squaring the second equality gives $h^2w/t=L(z)$, and both sides have constant term one. Consequently $\mathcal C$ gives the desired change. The ratio of two solutions is invariant under $\psi_h$ by injectivity of substitution of $t$. Its first positive coefficient of degree $i$ would require $h^{-2i}=1$. Hence the ratio is one. The step has identity central substitution and leaves $q$ fixed.

Finally differentiating $\sqrt t\,\mathcal L(t)$, or integrating the binomial expansion of $(1+x^2)^{-1/2}$, gives
\begin{equation}\label{w24:s154:eq:costcoeff}
            [t^j]\mathcal L(t)
               =\frac{(-1)^j}{16^j(2j+1)}\binom{2j}{j}.
\end{equation}
For odd $p$ all earlier coefficients are integral and $\binom{p-1}{(p-1)/2}$ is a unit modulo $p$ by its product expression. At two the linear coefficient is $-1/24$. The first nonintegral coefficient of a reciprocal unit series is the negative of that coefficient plus an integral polynomial in the earlier ones. The same valuations therefore hold for $\mathcal C$. Multiplication by $u^{2j}$ does not remove a coefficient denominator in $\Z_p[[u]]$. The argument through degree $j$ uses only terms through that degree, visible on the empty prefix in length $2j$. This proves the finite assertion as well.
\end{proof}

\begin{example}[Four letters]
The first terms are
\[
       M(u,z)=1+\frac{u^2z}{24}
                      -\frac{17u^4z^2}{5760}+O(z^3).
\]
On $XYXY$ the first correction reaches the second position of the empty row and the next reaches the fourth. The first obstructed primes are two and three in length two, with five appearing in length four. Yet the ratio giving an individual unit winding is integral even at two. The comparison of one operation and the simultaneous change of frame impose different integrality conditions.
\end{example}

\begin{theorem}[Rigidity against arbitrary filtered changes]\label{w24:s154:th:allgauges}
In the regular first-chart frames of Theorem~\ref{w24:s154:th:bridge}, keep $A_x,G_x$ fixed and change the specified winding by multiplying its \emph{output row} by $s_h(z)$, truncated at the word length. Even among all upper unipotent frame changes depending on the spatial point, \eqref{w24:s154:eq:cost} is the unique rational solution in the regular chart with $p$ inverted. For $d\ge2j_p$ no integral filtered comparison inducing the identity on the graded lines can implement this change in that chart.
\end{theorem}
\begin{proof}
The regularizing changes used in Theorem~\ref{w24:s154:th:bridge} are right multiplications by units of the alternating algebra and hence commute with any central series. The same holds after coefficient substitution. The scalar solution and the specified output correction therefore pass unchanged to the regular frames. At each finite length the scalar is defined over the regular ring with $p$ inverted, since it has only finitely many rational coefficients.

If another solution exists, the quotient in the order $M^{-1}M'$ is an upper unipotent automorphism $T$ of the original matrices. In particular
\[
                  T G_x=G_x\varphi T,\qquad
                  T W_{x,h}=W_{x,h}\gamma_h T .
\]
Choose an entry $a$ on a first nonzero strict upper band of distance $k>0$. Shorter strict entries vanish. Comparing the diagonals at its two ends gives
\[
             a(q^p,x^p)=P^k a(q,x),\qquad
             a(q^h,x)=R_h^k a(q,x).
\]
Use the injective expansion of the regular first chart at $x=0$ with coefficients in $\Q_p[[u]]$. Indeed at every finite integral precision the coordinate $1/(1-x)$ gives an injective polynomial substitution by clearing the largest denominator. Passing to the limit and then inverting $p$ gives the required injection. If there is a positive spatial degree, take the least one. The left side of the first equation has zero coefficient there, while $P^k$ is regular. Thus $a$ is spatially constant. Dividing by $u^k$ as in \eqref{w24:s154:eq:primefix} now gives $a=c u^k$. The winding equation forces $(h^k-1)c=0$, a contradiction. The rational comparison is unique and its explicit first denominator excludes every integral one as stated.
\end{proof}

This result rules out a specific identification even after allowing spatially varying unipotent changes. It holds on the fixed regular lattice with its prescribed graded identification and the indicated corrected winding. It does not exclude a different choice of integral source or a comparison changing other operations. In particular the existence of an integral winding correction cannot be used to conclude the existence of an integral isomorphism between the two systems.

\begin{corollary}[Two integral systems in the rational comparison]\label{w24:s154:cor:two}
At each length keep the regular cyclic matrices and, in a second system, keep the same step and Frobenius but replace every positive unit winding by its output correction. Both are integral cyclic systems satisfying the same squares, with the same graded lines, prime factors and adjacent step entries. They are rationally isomorphic. As systems with the specified graded identifications they are integrally isomorphic for $d<2j_p$ and are inequivalent for $d\ge2j_p$.
\end{corollary}
\begin{proof}
Every correction is an integral upper unipotent matrix since $s_h$ has constant term one and the central variable raises length by two. The squares hold after inverting $p$ by the common rational comparison and hence integrally by torsion-freeness. Equivalently, in the rational space of the first system, if $\Lambda$ is the standard column lattice then $M^{-1}\Lambda$ carries the second system in its transported basis. Below the threshold, $M$ and its unipotent inverse are integral. At and above the threshold use Theorem~\ref{w24:s154:th:allgauges} with $h=1+p$.
\end{proof}

The nonuniqueness here concerns the supplied cyclic operations with only their graded identifications, step and prime matrices held fixed. The earlier uniqueness theorem for regular extension holds with the entire punctured identification, including the windings, fixed. The two systems have different punctured winding data in the given integral frames.
%
\section{Recognition and its boundary}
We return to the common source question. The following observation reduces the degree choices left in the scalar calculation.

\begin{proposition}[Two restrictions on the jet prescription]\label{w24:s154:prop:central}
Let $E_n=\Z[x]/x^n$ with its dilation action. On
$\bigwedge^\bullet E_n\otimes\operatorname{Sym}^\bullet E_n^\vee$
take the submodule invariant under scalar changes of frame of $E_n$. Its signed exterior-degree character is exactly the polynomial $U_n$ of \cite[\involume{s153:th:jetsource}{Theorem 2.2}]{w24:s154:G}. In the separate construction by a single exterior power of $V_{n-1}$ in \S2, prescribing the unsigned ordinary dimension $\binom{2n-1}{n-1}$ forces the same leading character up to the external sign.
\end{proposition}
\begin{proof}
On bidegree $(i,j)$ the central group scheme $\mathbb G_m$ acts with character $t^{i-j}$. Comparing Laurent coefficients in the coaction selects exactly the diagonal over any ground ring. The answer is
\[
       \sum_{j=0}^n(-X)^j\Tr\bigl(\bigwedge^j E_n
                        \otimes\operatorname{Sym}^j E_n^\vee\bigr).
\]
For the second assertion the dimensions of exterior powers increase strictly to the middle pair, by the consecutive binomial quotient, and then decrease. Only $n-1,n$ qualify. The multiset of weights is invariant under negation and has sum zero, so complementary subsets give equal characters after inversion, which preserves each character. This includes $n=1$.
\end{proof}

Thus matching degrees follows from scalar invariance once the two functors are specified. Termination and the interpolation degree in \cite[\involume{s153:th:step}{Theorem 4.1}]{w24:s154:G} recover the cyclic step, and the endpoint comparison uses \cite[\involume{s153:th:jets}{Theorem 5.2}]{w24:s154:G}. Theorems~\ref{w24:s154:th:anchor}, \ref{w24:s154:th:return} and \ref{w24:s154:th:extend} then give the complementary charts for the stated inputs. The scalar square and the integral identity of the conormal yield the metric. These implications prove Theorem~\ref{w24:s154:th:main}.

\subsection{A test for a proposed independent source}
The distinction between a common family and a list of independent prime observations is necessary. For example take $f_2(u)=[2](u)$ and $f_3(u)=h^{-1}([3](h(u)))$ with $h=u+u^2$. Both satisfy their prime tests. The quadratic coefficient of $f_3$ is $-3$. The coefficients of $u^2$ in $f_2\circ f_3$ and $f_3\circ f_2$ are respectively $3$ and $-9$. They cannot have a common change of coordinate. Testing just the prime fibers cannot supply the commutation hypothesis. Likewise a real automorphism of a line acting by two cannot preserve a primitive rank-one lattice, since $2\Z$ is proper in $\Z$. Any groupoid retaining that automorphism on the proposed identity line fails the integral recognition test.

The precise remaining task is to produce, from an independently specified source, the common pointed trace dynamics or the compatible formal and real operations, together with the marked comparison on the first chart and the identification of its weight line with the normalized conormal. The comparison must identify the arrow laws, the integral lattices and the real realization functorially. The trace calculation does not by itself select a category of flags. An object on the prescribed marked tests and a theorem forcing those tests from independent input have different conclusions. We have not proved the latter, an unconditional absolute shtuka theorem or a radical inequality.

\subsection{A concrete next comparison}
Fix the two ordered loops and $d$. On the path side form the finite free quotient of Theorem~\ref{w24:s154:th:kernel} over $\Z_p$. On the marked side retain the flag, its modifications and the actual witness action. An integral comparison, if supplied, can be tested on the two generators for the path algebra and on the first chart for its extension, provided it respects the same-label operations there. Theorem~\ref{w24:s154:th:extend} then removes any further choice of extension over the complementary mark. Theorem~\ref{w24:s154:th:bridge} specifies the desired matrix on words. We must still obtain its two conjugators and the spatial coefficient changes from an independent realization. Theorem~\ref{w24:s154:th:obstruct} rules out the literal determinant-one lift in the stated frame. Theorem~\ref{w24:s154:th:allgauges} also rules out absorbing the correction by a filtered integral change on the fixed chart. Corollary~\ref{w24:s154:cor:two} supplies both integral systems. An independent construction must identify which lattice it carries and match the actual arrows.

\begin{proposition}[The first pair of distinct lattices]\label{w24:s154:prop:indices}
Put $l=2j_p$ and $a=3$ at two, $a=1$ at odd primes. On the coefficient module of length $l$ over $B=\Z_p[[u]]$ let $\Lambda=B^{l+1}$ and $\Lambda'=M^{-1}\Lambda$ in the rational comparison. If $\Lambda_0=\Lambda\cap\Lambda'$, then
\[
            \Lambda/\Lambda_0\simeq B/p^a B,\qquad
            \Lambda'/\Lambda_0\simeq B/p^a B,\qquad
            \det\Lambda'=\det\Lambda.
\]
\end{proposition}
\begin{proof}
Let $Z_2$ denote the matrix of multiplication on rows by the central word variable. It has entries one in positions $(i,i+2)$ and zero elsewhere. At the first threshold separate the last term of the scalar matrix by writing
\[
                 M=M_{<}+c u^l E_{0,l},\qquad
                 v_p(c)=-a .
\]
The truncated part $M_{<}$ is integral upper unipotent. Both left and right multiplication of the corner matrix by $M_{<}$ leave it fixed. Hence $\Lambda'=(I-c u^l E_{0,l})\Lambda$. For a column in $\Lambda$ to lie in the intersection its last coordinate must lie in $p^a B$, since $u^l$ is regular modulo $p^a$. The identical condition on the last coordinate in the sheared basis describes the intersection in $\Lambda'$. The last coordinate gives both isomorphisms. The determinant is unchanged by the shear.
\end{proof}

\paperfigure{08}{shear}{The upper panel illustrates index eight in an ordinary plane. In the formal calculation in the lower panel, $u$ remains a variable. Both lattices have the same determinant.}

Figure~\KLink{shear} illustrates the intersection in a planar example. In length two, the formal lattices share their first two basis vectors. Their final basis vectors are $e_2$ and $e_2-u^2 e_0/24$. For $h=1+p$ the change in the upper corner of the winding matrix is precisely $-(h^2-1)R_h^2u^2/24$. At two this is $-R_3^2u^2/3$, at three it is $-5R_4^2u^2/8$. Both are integral in the indicated local rings. At two and three, the quotients of either lattice by the intersection are, respectively, $B/8B$ and $B/3B$. At five the first shear is in length four and the quotient is $B/5B$. The measured determinant alone cannot decide which of these lattices is carried by a path realization.
\par

\subsection{A finite audit of the two-congruence test}
For each row below let $O=\Z_p[t]/(t^2-st+n)$ with $\phi(t)=s-t$. The four quadratics are irreducible on reduction by direct evaluation. We enumerate every $X$ modulo $p^2$ for which $X$ and $1-X$ are units. The two excluded residue classes each remove $p^2$ elements from $p^4$. We take coefficient representatives from $0$ to $p^2-1$, compute the required ghosts through index five modulo the needed powers of $p$, and compare with Theorem~\ref{w24:s154:th:ordinary}. The final column counts pairs passing the first congruence but failing the second.
\[
\begin{array}{rrrrrr}
\toprule
 p&s&n&\text{tested}&\text{soluble}&\text{first only}\\
\midrule
 2&1&1&8&2&0\\
 3&0&1&63&0&6\\
 5&0&2&575&2&18\\
 7&0&1&2303&98&42\\
\bottomrule
\end{array}
\]
For example, take $p=3$, $t^2=-1$ and $X=3+t$. The first three prescribed ghosts modulo $27$ are $5+5t$, $5-5t$, $23+23t$. The first comparison succeeds modulo nine, but the second difference is $18+18t$ modulo $27$. Thus the second congruence is essential in general.

The finite audit in \texttt{checks.py} comprises $13\,695$ grouped assertions. Its matrix tests use a split cover with a signed linear retraction and noncommuting triangular matrices. The Witt tests use the actual ghost equations separately. The prefix tests include nonunit slopes and nonlinear substitutions through length seven. We also compare the formal scalar correction with independent polynomial inversion for $2\le h\le16$ and check the first denominator at the nine primes through 23. The descent, convergence, classification and comparison theorems use the hypotheses stated in their proofs. We carried out the checks ourselves.

\clearpage
\endgroup
%
\clearpage
\begingroup
\setcounter{section}{0}
\renewcommand{\thesection}{\arabic{section}}
\renewcommand{\theHsection}{s155.\arabic{section}}
\renewcommand{\theHtheorem}{s155.\thesection.\arabic{theorem}}
\renewcommand{\theHequation}{s155.\thesection.\arabic{equation}}
\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Tr}{\operatorname{tr}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\B}{\mathcal B}
\newcommand{\A}{\mathcal A}
\newcommand{\M}{\mathcal M}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\asinh}{\operatorname{arsinh}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\vf}{\operatorname{v}_2}
\addtocontents{toc}{\protect\vspace{-2pt}}
\part[Ordered paths and the integral comparison]{Ordered Paths and the Integral Absolute Shtuka Comparison}\label{w24:volume:s155}
\markboth{KOMOREBI P.}{\MakeUppercase{Supplement 155. Ordered paths and the integral comparison}}
\noindent {\small\textsc{Abstract.} Two integral winding systems can have the same step and prime matrices and the same determinant. We distinguish their normalizations using the three ordered inertia classes of a punctured line. The third class determines the full scalar of the alternating path quotient. Regularized complex transport recovers the reciprocal of the measured real lattice coefficient. At two we determine the remaining shear modulo two, independently from the dihedral path image and from paired cyclic products. The formulas agree at every word length in the stripped first tangent. Modulo four a commutator is forced already in length three. A factorial cutoff identifies the first odd Frobenius-fixed entry modulo four with a fourth-root Kummer character. An explicit dihedral cover gives the higher path entries on the cyclotomic kernel. An exact doubling identity for the cyclic products and a sign calculation on the cover settle every power-of-two index. Pairing opposite progressions before division by two yields a uniform square-class identity at every odd index. The dyadic comparison follows modulo four in all lengths with one choice of solutions. We compute the exact pole orders and descend the regular comparison to $(\Z/4)[[u]]$ at the first tangent. At every prime we reduce the entire kernel test to two Galois elements. Using the geometric pentagon with alternating strand colors, we recover the kernel shear in every degree from cyclotomic characters. We deduce the first-tangent comparison modulo each odd prime and the kernel comparison modulo eight at two.\par}
\section{Introduction}
Put $u=q-1$ and use $z$ to count pairs of alternating letters. In length two, the lattices of \cite[\involume{s154:prop:indices}{Proposition 16.2}]{w24:s155:M} share two basis vectors. The choices for the last vector in the common rational space are
\[
                   e_2,\qquad e_2-\frac{u^2}{24}e_0.
\]
The determinant sees no change. At two, the quotient of either lattice by their intersection is a copy of $\Z_2[[u]]/(8)$, and at three it is a copy of $\Z_3[[u]]/(3)$. We ask which normalization arises from actual ordered loops. The answer depends on which tangent one fixes. A path from one tangent to another carries information that disappears on retaining only an algebra endomorphism.

Write $T$ for a formal multiplicative variable at one and set
\[
        \Delta(T)=T+T^{-1}-2,\qquad
        \Psi_a(\Delta(T))=\Delta(T^a).
\]
For a $p$-adic unit $a$ we shall recover the solution of
\begin{equation}\label{w24:s155:eq:scalar}
       c_a(z)^2=\frac{\Psi_a(z)}{a^2z},\qquad c_a(0)=1
\end{equation}
from a path without specifying a metric. Our second coordinate $r$ is the ratio of the upper-right and upper-left entries of its two-row matrix. The distinction between $c_a$ and $r$ is essential. The trace at infinity forces the first. The second can detect the kernel of the cyclotomic action.

\begin{theorem}[Main conclusions]\label{w24:s155:th:main}
Under the ordered inertia hypotheses of \S\ref{w24:s155:sec:path}, the following assertions hold.
\begin{enumerate}
\item The scalar on the normalized path between the first two tangents is $c_a$ at every prime and in every length. For the inverse winding $a=1/h$ it gives exactly the correction of \cite[\involume{s154:th:obstruct}{Theorem 14.2}]{w24:s155:M} after the stated change of variable. The complex connection gives the same rational frame series as \cite[\involume{s154:th:cost}{Theorem 15.1}]{w24:s155:M}.
\item At two, take the sign $\epsilon$ such that $b=\epsilon a\equiv1\bmod4$. In $\F_2[[T-1]]$ the path shear satisfies
\[
           \bar r(\Delta(T))=\frac1{T-1}+\frac1{T^b-1}.
\]
The apparent poles cancel. The stripped prime shear at the first tangent vanishes modulo two, and the stripped winding shear for odd $h$ equals this formula with $a=1/h$. The comparison holds in all word lengths.
\item For two ordered actions of slopes $5$ and $-1$ at two, the two orders of composition differ in the coefficient of $z$ of the shear by $2\bmod4$. In particular the actions cannot factor through a commuting group of constant unit powers.
\item With the interval and loop conventions of \S\ref{w24:s155:sec:lift}, the Frobenius-fixed comparison at precision four agrees after loop reversal through length six for the full dyadic decomposition group at the first tangent. At every index $2^e$ of the shear the agreement holds for any choice of the Frobenius solutions.
\item With one simultaneous choice of solutions the comparison holds modulo four for the full dyadic group in every word length. Theorem~\ref{w24:s155:th:uniform} proves the square-class identity for all odd indices. Corollary~\ref{w24:s155:cor:all} gives the comparison, and Theorem~\ref{w24:s155:th:integralperiod} extends it to regular flags over the period ring at the first tangent. Theorem~\ref{w24:s155:th:base} descends the path flag and its comparison to $(\Z/4)[[u]]$.
\item Theorem~\ref{w24:s155:th:twoelements} gives two elements of the local cyclotomic kernel at each prime on which it suffices to compare the entire shear series, uniformly in truncation and precision.
\end{enumerate}
\end{theorem}

We separate the sources of these statements. The group calculation is conditional only on explicit properties of the ordered loops. Its application to Galois paths uses the path action specified in \cite[\S2]{w24:s155:P}. For the cyclic side we use the two endpoint product formulas from \cite[\S\S\involume{ch:unitpowers}{14}--\involume{ch:compatibility}{16}]{w24:s153:K}. The computations of their characteristic-two limits are given below. The result compares the first tangential operators after stripping, where $u$ is inverted. The extension to regular flags in the fifth assertion uses the prime equation as well. Descent to the entire marked site requires additional data.
%
\section{Ordered inertia and the scalar}\label{w24:s155:sec:path}
Let $O=\Z_p$. In the length completion of $O\langle X,Y\rangle/(X^2,Y^2)$ use
\begin{equation}\label{w24:s155:eq:letter}
 X=E_{12},\qquad Y=zE_{21},\qquad XY+YX=zI,\qquad
 x=1+X,\quad y=1+Y,\quad P=xy .
\end{equation}
This representation is faithful. The alternating words of positive even length $2j$ give $z^j E_{11},z^j E_{22}$, and those of length $2j+1$ give $z^j E_{12},z^{j+1} E_{21}$. Write $\B$ for the completed algebra. The group generated topologically by $x,y$ uses both length and $p$-adic precision. It lies in the determinant-one units of $\B$. All powers of these two generators are continuous with $x^a=1+aX$ and $y^a=1+aY$. Powers of $P$ for $a\in\Z_p$ exist by the binomial series in $P-I$, which raises length.

\begin{hypothesis}[Ordered paths]\label{w24:s155:hyp:order}
At the first tangent we have a unit $a\in\Z_p^\times$ and a path correction $f$ in the closed commutator subgroup of the group generated by $x,y$. The induced operation is
\[
                   S(x)=x^a,\qquad S(y)=f^{-1}y^a f .
\]
The third inertia class is respected, so $S(P)$ is conjugate to $P^a$. For a family of operations the path convention is $f_{2\circ1}=f_2 S_2(f_1)$.
\end{hypothesis}

This is the image of the usual ordered tangential action with an interval $b$ and $\sigma(b)=b f_\sigma$. We use that description for Galois applications as an external input in the convention of \cite{w24:s155:P}. Changing the third representative to $(yx)^{-1}$ conjugates and inverts $P$. The trace used below is unchanged. We do not interchange those representatives in a framed matrix. The construction applies to the full two-generator image by continuity, since the assignment on letters preserves their two squares and the length filtration.

\begin{lemma}\label{w24:s155:lem:trace}
For every $a\in\Z_p$, $\Psi_a$ is an integral series in $z$, its linear coefficient is $a^2$ and $\Psi_a\circ\Psi_b=\Psi_{ab}$. We have $\Tr(P^a)=2+\Psi_a(z)$.
\end{lemma}
\begin{proof}
For nonnegative integers the determinant is one and the trace is $2+z$. Cayley--Hamilton gives the same recurrence as for $T^a+T^{-a}$. For a general exponent take nonnegative integers tending to it $p$-adically. Each coefficient of $P^a$ is continuous by the binomial series. Substitution $z=\Delta(T)=(T-1)^2/T$ is injective by the leading degree, also after reduction modulo $p$. The trace identity passes to the limit and proves the assertions on integrality and composition. Comparing leading powers of $T-1$ gives the derivative.
\end{proof}

\begin{theorem}[The scalar forced by the third class]\label{w24:s155:th:trace}
Write
\[
                  f=\begin{pmatrix}A&B\\ zC&D\end{pmatrix},
           \qquad A(0)=D(0)=1,\quad B(0)=C(0)=0.
\]
Then $A=c_a$ of \eqref{w24:s155:eq:scalar}. For every unit $a$ the normalized root is integral including at two, and satisfies
\[
               c_{ab}(z)=c_b(z)c_a(\Psi_b(z)),\qquad
               [z]c_a=\frac{a^2-1}{24}.
\]
\end{theorem}
\begin{proof}
The conditions on the constant terms follow from augmentation and the vanishing of degree one on commutators. Direct multiplication gives
\[
 f^{-1}Y f=z\begin{pmatrix}-AB&-B^2\\A^2&AB\end{pmatrix},\qquad
 \Tr(x^a f^{-1}y^a f)=2+a^2zA^2 .
\]
The trace at infinity and Lemma~\ref{w24:s155:lem:trace} give \eqref{w24:s155:eq:scalar}. Over the characteristic-zero domain there is at most one root with constant one.

For odd $p$ the square root can be constructed successively. For odd positive integral $a=2v+1$ we have the independent formula
\[
                  c_a(\Delta(T))=\frac{1}{a}\sum_{j=-v}^v T^j .
\]
Squaring proves it, since $\Delta(T^a)/\Delta(T)=T^{1-a}[a]_T^2$. The symmetric sum belongs to $\Z[\,\Delta(T)\,]$ by the power-sum recurrence. Its coefficients divided by $a$ converge at two along odd positive integers tending to any dyadic unit. Indeed the unique rational square root is coefficientwise continuous in the unit exponent by recursion over $\Q_2$. Thus it has integral coefficients in the limit. The composition law follows by squaring and testing the constant. Finally substitute $T=\exp v$ over $\Q_p$. Comparing the coefficients of $v^2$ and $v^4$ using $\Delta(e^v)=v^2+v^4/12+\cdots$ gives the displayed linear term.
\end{proof}

\subsection{Which tangent fixes the prefix?}
Use the prefix module $\B/Y\B$ of \cite[\involume{s154:sec:flag}{\S12}]{w24:s155:M}, with basis $z^i e_0,z^i e_1$ in weights $2i,2i+1$ where $e_0=(1,0)$ and $e_1=(0,1)$. These are the first rows of $z^i I,z^i X$. Define $r=B/A$.

\begin{proposition}[Two normalizations]\label{w24:s155:prop:two}
For the path lift $F([v])=[fS(v)]$ the prefix formula on a row $(v_0,v_1)$ is
\begin{equation}\label{w24:s155:eq:row}
       F(v)=c_a(z)\big(v_0(\Psi_a(z)),\
                 r(z)v_0(\Psi_a(z))+a v_1(\Psi_a(z))\big).
\end{equation}
For a family the second coordinate obeys
\begin{equation}\label{w24:s155:eq:coc}
         r_{2\circ1}=r_2+a_2\,r_1\circ\Psi_{a_2}.
\end{equation}
The determinant-one path lift fixes the empty row after transport to the second tangent. The lift whose first component on the empty row is one at the first tangent is $c_a^{-1}F$. These two conditions on scalar multiples determine the respective lifts uniquely.
\end{proposition}
\begin{proof}
Because $f S(Y)=aY f$, the map descends. The anticommutator of $aX$ and $a f^{-1}Y f$ is $a^2zA^2 I=\Psi_a(z)I$. Thus the central argument changes as asserted. The first rows of $f$ and $f\,aX$ are $(A,B)$ and $(0,aA)$. This gives \eqref{w24:s155:eq:row}, and substitution gives \eqref{w24:s155:eq:coc}. For the second tangent use the row map $v\mapsto F(v) f^{-1}$. Its value at $e_0$ is exactly $e_0$. Multiplying the output by a central scalar $m$ changes this to $m e_0$ and changes the first component at the original tangent to $m c_a$. Each normalization therefore determines $m$.
\end{proof}

The scalar is also intrinsic on the quotient by right multiplication by $X$, since $(v_0,v_1)X=(0,v_0)$. The shear disappears on this quotient. We keep the prefix module itself for the comparison of all entries. In column convention the row matrix denotes the contravariant operator. To represent a covariant group action on columns one takes its inverse.

\begin{example}[Checking the convention in length two]\label{w24:s155:ex:rankthree}
Set $\eta=(a^2-1)/24$, $Z(t)=I+tE_{13}$, $D(a)=\diag(1,a,a^2)$. The matrix with rows the images of the basis rows under $F$ is $D(a)Z(\eta)$ since $r(0)=0$. The first-normalized row matrix is $D(a)$. The action on columns in the first normalization is $D(a)^{-1}$ at zero and $Z(\eta)D(a)^{-1}$ at one, using the path correction $f$. This is the convention of \cite[\S2]{w24:s155:P}. The column inverse of $D(a)Z(\eta)$ is $Z(-\eta)D(a)^{-1}$ at zero and the path correction makes it diagonal at one. Thus assigning the same normalization separately at both ends would lose the path coefficient.
\end{example}

\begin{corollary}\label{w24:s155:cor:winding}
Take a positive integer $h$ prime to $p$ and $a=1/h$. In stripped variables the path scalar is the square root of $h^2\psi_h(z)/z$ with constant term one, where $\psi_h=\Psi_h^{-1}$. Put $R_h=[h]_q/h$. Upon restoration $z=(hR_hu)^2 Z$ it is the integral winding correction of \cite[\involume{s154:th:obstruct}{Theorem 14.2}]{w24:s155:M}.
\end{corollary}
\begin{proof}
By Lemma~\ref{w24:s155:lem:trace}, $\psi_h=\Psi_{1/h}$. The square after restoration equals $\psi_h((hR_hu)^2Z)/(R_h^2u^2 Z)$. This is exactly the central factor denoted by $L$ there. Uniqueness with constant one proves the result.
\end{proof}
%
\section{An independent calculation on the complex interval}\label{w24:s155:sec:complex}
Write $\tau=2\pi i$. We use the connection
\begin{equation}\label{w24:s155:eq:KZ}
             dH=\frac1\tau\left(X\frac{dx}{x}+Y\frac{dx}{x-1}\right)H
\end{equation}
on the open interval $(0,1)$ with positive terminal parameters $x,1-x$. Let $H_0,H_1$ be the fundamental solutions normalized to have analytic left factors equal to the identity at their respective endpoints, followed by $x^{X/\tau}$ and $(1-x)^{Y/\tau}$. Existence and uniqueness in each word length follow by solving for the analytic factor in increasing degree. At degree $j$ the polar term is a commutator of the residue with the previous degree divided by the parameter. It is regular since that previous term vanishes at the endpoint for $j>1$ and is the identity for $j=1$. Integrating with zero constant term gives the factor. The two determinants are one by the trace-zero equation and the boundary normalization. Define $f_\C=H_1^{-1}H_0$.

\begin{theorem}[Regularized first row]\label{w24:s155:th:complex}
Write $A_\C=(f_\C)_{11}$, $r_\C=(f_\C)_{12}/A_\C$. As power series at the origin,
\begin{align}
       A_\C(z)&=\frac{2\sinh(\sqrt z/2)}{\sqrt z},\label{w24:s155:eq:complexA}\\
       r_\C(z)&=2\sum_{n\ge1}\frac{\zeta(2n+1)}{\tau^{2n+1}}z^n .
                                                        \label{w24:s155:eq:complexR}
\end{align}
In particular, the interval recovers an even scalar and an independent series of odd periods.
\end{theorem}
\begin{proof}
First consider the local monodromies in the frame at zero. They are $x=1+X$ and $f_\C^{-1}y f_\C$, where $x,y$ now denote the two loop matrices of \eqref{w24:s155:eq:letter}. At infinity the same degree construction gives a conjugate of $\exp(-(X+Y))$. Indeed the residue is $-(X+Y)/\tau$. A product of the three based positive loops in the appropriate order is one by the boundary relation on the punctured sphere. The trace of a determinant-one matrix of size two is unchanged by inversion, and the two cyclic orders of the product of two matrices have the same trace. Hence
\[
             2+z A_\C(z)^2=\Tr\exp(X+Y)=2\cosh\sqrt z ,
\]
since $(X+Y)^2=zI$. This proves \eqref{w24:s155:eq:complexA} with constant one.

For the second entry, use $v$ for the spatial variable, put $\lambda^2=z/\tau^2$, and write $\theta=v\,d/dv$. The lower component in a solution column is $\tau\theta U$ for its top component $U$. Thus
\[
                      (1-v)\theta^2 U=-\lambda^2 v U .
\]
Introduce a parameter $s$ and take $U_s=v^s\sum_{n\ge0}b_n(s)v^n$ with $b_0=1$ and
\[
              b_n(s)=\frac{(n-1+s)^2-\lambda^2}{(n+s)^2}\,b_{n-1}(s).
\]
The equation has residual $s^2v^s$, so the first row of $H_0$ is $(U_0,\tau^{-1}\partial_s U_s|_{s=0})$. This follows from the two leading terms $1,\log(v)/\tau$ and the prescribed lower components. Since the first row of $(1-v)^{Y/\tau}$ is $(1,0)$, the limit of this row at one is the first row of $f_\C$. Terms from the vanishing analytic remainder times powers of the logarithm tend to zero coefficientwise.

To first order at $s=0$ the coefficients may be replaced by
\[
                   \widetilde b_n(s)
                  =\frac{(s+\lambda)_n(s-\lambda)_n}
                         {n!\,(1+2s)_n},
\]
where $(a)_n$ is the rising factorial. Indeed $(n+s)^2$ and $n(n+2s)$ agree to first order. Both recurrences have ratio $1-2/n+O(n^{-2})$ uniformly for $s,\lambda$ in a small complex disk, so the coefficients are uniformly $O((n+1)^{-2})$ there by multiplication of the bounds. Cauchy's estimate on a smaller disk justifies differentiating the sum with respect to $s$ at the terminal endpoint.

For completeness, with $a=s+\lambda$, $b=s-\lambda$, $c=1+2s$, sum by integrating the binomial series of $(1-vt)^{-a}$ against $t^{b-1}(1-t)^{c-b-1}$ on $(0,1)$ and dividing by the beta integral of that weight. For small real parameters with $a,b>0$ take $v\uparrow1$. The quotient of beta integrals is
\[
         \sum_{n\ge0}\widetilde b_n(s)
            =\frac{\Gamma(1+2s)}
             {\Gamma(1+s-\lambda)\Gamma(1+s+\lambda)}
\]
since $c-a-b=1$. The beta identity follows by setting the sum and ratio of variables in the product of the two defining gamma integrals. Analyticity extends the equality to the small parameter disks. Differentiating the logarithm at zero gives
\[
       \tau r_\C=2\psi(1)-\psi(1-\lambda)-\psi(1+\lambda),
                   \qquad \psi=\Gamma'/\Gamma .
\]
To see the expansion directly, the functions
$N^w\prod_{j=1}^N(1+w/j)^{-1}$ tend to $\Gamma(1+w)$ locally uniformly near zero. Indeed they equal $N^{1+w}\int_0^1 t^w(1-t)^{N-1}dt$ by integration by parts. Substitute $t=v/N$ and dominate by $(v^{-1/2}+v^{1/2})e^{-v/2}$ for $N\ge2$. In the indicated combination of logarithmic derivatives the $\log N$ terms cancel and we obtain
\[
           \sum_{j\ge1}\left(\frac1{j-\lambda}
                        +\frac1{j+\lambda}-\frac2j\right)
                   =2\sum_{n\ge1}\zeta(2n+1)\lambda^{2n}.
\]
This proves \eqref{w24:s155:eq:complexR}.
\end{proof}

\begin{corollary}[Identification of the normal series]\label{w24:s155:cor:real}
Put $\ell(t)^2=4\asinh^2(\sqrt t/2)$, interpreted first as a series with leading term $t$. Then
\[
  A_\C(\ell(t)^2)=\frac{\sqrt t}{2\asinh(\sqrt t/2)}
        =:\mathcal C(t),\qquad
  c_a(t)=\frac{\mathcal C(\Psi_a(t))}{\mathcal C(t)}.
\]
The second identity holds as an identity over $\Q_p$ at each unit exponent. On the nonnegative real trace ray $\mathcal C$ is the reciprocal lattice coefficient of \cite[\involume{s154:th:metric}{Theorem 5.1}]{w24:s155:M}.
\end{corollary}
\begin{proof}
The first identity follows by composition. In the second, substitute $t=4\sinh^2(v/2)$ and $\Psi_a(t)=4\sinh^2(av/2)$. The ratio is $\sinh(av/2)/(a\sinh(v/2))$. Squaring gives \eqref{w24:s155:eq:scalar}. These operations are formal in $v$, coefficientwise rational in the exponent, and the ratio has constant one. The positive-ray assertion uses the positive square root of the scalar metric. In this assertion only the explicit real function is continued. We make no global convergence assertion about the odd series.
\end{proof}

\begin{example}
The interval starts with $A_\C=1+z/24+z^2/1920+\cdots$. Changing to the trace parameter gives $\mathcal C(t)=1+t/24-17t^2/5760+\cdots$. The two quadratic terms differ. In length four it would be incorrect to use the word parameter and the scalar trace parameter interchangeably.
\end{example}
%
\section{What the path determines modulo two}\label{w24:s155:sec:dihedral}
Take $p=2$ and use bars for coefficientwise reduction. In this section $P=xy$ retains the order of \eqref{w24:s155:eq:letter}. The matrices $\bar x,\bar y$ are involutions. This gives much more information than the determinant alone.

\begin{lemma}[A faithful procyclic parameter]\label{w24:s155:lem:cyclic}
The map $m\mapsto\bar P^m$ is an injection of $\Z_2$ into the completed two-row algebra. Moreover
\[
             \Tr(\bar P^b)=\Tr(\bar P^a)
                        \quad\Longleftrightarrow\quad b=a\ \text{or}\ b=-a .
\]
The closed commutator subgroup of the group generated by $\bar x,\bar y$ consists of the $\bar P^{2m}$.
\end{lemma}
\begin{proof}
Over $\F_2[[T-1]]$ one has $T^a=T^b$ only for $a=b$. Indeed for a nonzero difference $2^j e$ with $e$ odd the lowest nonconstant term of $T^{2^j e}$ has degree $2^j$. Equality of traces gives $T^b+T^{-b}=T^a+T^{-a}$ by Lemma~\ref{w24:s155:lem:trace}. Multiplication by $T^b$ gives the split quadratic with roots $T^a,T^{-a}$. Since the ring is a domain the claim follows. Taking $b=0$ proves the injection for powers.

Every word in the involutions is a rotation or a rotation followed by $\bar x$, since $\bar x\bar P\bar x=\bar P^{-1}$. The same holds in the closure by compactness. The elementary commutator gives $\bar P^2$, and the quotient by its closed powers is abelian. This proves the last assertion.
\end{proof}

\begin{theorem}[Complete dyadic image]\label{w24:s155:th:dihedral}
Under Hypothesis~\ref{w24:s155:hyp:order}, let $b$ be the unique member of $\{a,-a\}$ congruent to $1\bmod4$ and put $m=(b-1)/2$. Then
\begin{equation}\label{w24:s155:eq:fullmod}
       \bar f=\bar P^m,\qquad
       \bar r(\Delta(T))=\frac{1}{T-1}+\frac{1}{T^b-1}.
\end{equation}
For $b\ne1$ the order in $z$ of the second series is
\begin{equation}\label{w24:s155:eq:delay}
                      2^{\vf(b-1)-1}-1 .
\end{equation}
If $b=1$ the shear is zero.
\end{theorem}
\begin{proof}
Write $\bar f=\bar P^m$ with $m$ even. The product of the transformed generators is $\bar x\bar P^{-m}\bar y\bar P^m=\bar P^{1+2m}$. Its trace equals that of $\bar P^a$. The two signs are separated by reduction modulo four since $1+2m\equiv1\bmod4$.

The first row of $\bar P^m$ after substituting $z=\Delta(T)$ is
\[
       A_m=\frac{T^{m+1}+T^{-m}}{T+1},\qquad
       B_m=\frac{T^m-T^{-m}}{T-T^{-1}}.
\]
These identities hold for $m=0,1$ and both sides satisfy the trace recurrence, hence agree for integral $m$ and then by continuity for $m\in\Z_2$. In the fraction field the quotient is
\[
              \frac{B_m}{A_m}
                 =\frac{T(T^{2m}-1)}{(T-1)(T^{2m+1}-1)}
                 =\frac1{T-1}+\frac1{T^b-1}
\]
in characteristic two. It is a series in $z$ because $A_m$ is a unit and the entries came from the two-row algebra. The numerator in the middle expression has order $2^{\vf(b-1)}$ at $T=1$ and the denominator order two. As $\Delta(T)$ has order two, the asserted formula follows.
\end{proof}

\begin{example}[The first visible odd degree]\label{w24:s155:ex:dihedral}
The upper entry $z^j$ has word length $2j+1$. Thus for $a=3$ the sign gives $b=-3$, $m=-2$ and
\[
                \bar f=\bar P^{-2},\qquad \bar r=z/(1+z).
\]
For $a=5$ the sign gives $b=5$, $m=2$ and $\bar r=z/(1+z+z^2)$. Both have their first odd entry in length three. At $a=9$ the first such length is seven. At $a=-1$ the reduced path is identity.
\end{example}

\subsection{A determinant-one test that is too weak}
For $a=3$ the diagonal conjugator $\diag(c_3,c_3^{-1})$ has the right determinant and the right third trace. It gives zero upper shear. Theorem~\ref{w24:s155:th:dihedral} shows that it cannot be the image of the required commutator path over $\Z_2$. The counterexample concerns a candidate specified by its determinant and trace. The actual cyclic comparison contains a further entry, which we now compute independently.
%
\section{Pairing the cyclic products}\label{w24:s155:sec:pair}
We now forget the path and work solely from the cyclic formulas. In this section $q=1+u$, $K(V)=V/(V-1)^2$. For a positive odd $h$ put
\[
 L_h(V,z)=\frac{1-zK(V)}{1-\Psi_h(z)K(V^h)}
   =\frac{\Psi_h(t)/t}{(\Psi_h(t)-\Psi_h(z))/(t-z)},\qquad t=\Delta(V).
\]
The second quotient is regular at $t=z=0$ since the denominator has constant term $h^2$. It satisfies $L_h(V,0)=1$ and is invariant under inversion of $V$.

We use the following two endpoint formulas of \cite[\S\S\involume{ch:unitpowers}{14}--\involume{ch:compatibility}{16}]{w24:s153:K} for $N=2^k$:
\begin{align}
 d_h(q,z)&=\lim_{N\to\infty}
      \frac{\prod_{j=0}^{N-1}L_h(q^j,z)-1}{q^N-1},\label{w24:s155:eq:dh}\\
 d_F(q,z)&=\lim_{N\to\infty}
      \frac{\prod_{j=0}^{N-1}(1-zK(q^{2j+1}))-1}{q^{2N}-1}.
                                                          \label{w24:s155:eq:df}
\end{align}
These are on the completed puncture. Reduction of each displayed finite quotient is taken in the Laurent coefficient ring before the limit. We prove convergence and an error bound for these reduced quotients directly. The identification with the reduction of the existing comparison uses its coefficientwise convergence at each finite precision. No division by $q^N-1$ on a nilpotent test is involved.

\begin{theorem}[Finite precision in characteristic two]\label{w24:s155:th:pair}
Denote the reduced finite quotients in \eqref{w24:s155:eq:dh}, \eqref{w24:s155:eq:df} by $D_N(z),E_N(z)$ respectively. Let $d(z)\in z\F_2[[z]]$ be the unique solution of
\begin{equation}\label{w24:s155:eq:AS}
                    d^2+d=\frac1z+\frac1{\bar\Psi_h(z)} .
\end{equation}
For every $N=2^k\ge4$ and $0\le j<N/2$ we have
\begin{align}
     \ord_u [z^j](D_N-d)&\ge N/4,\label{w24:s155:eq:boundw}\\
     \ord_u [z^j]E_N&\ge N/2-2j.\label{w24:s155:eq:boundp}
\end{align}
Consequently $\bar d_h(q,z)=d(z)$ is independent of $q$ and $\bar d_F(q,z)=0$.
\end{theorem}

The difference between the two products appears already in the fixed points of the reflections in Figure~\KLink{reflection}.
\paperfigure{09}{reflection}{Reflection of the two products for $N=16$. The winding product retains two fixed indices. The prime product pairs every term.}

\subsection{The winding product}
Work over $\F_2$ and omit bars inside the proof. Set $L(V)=L_h(V,z)$ and $M_N=\prod_{j<N} L(q^j)$, starting at $j=0$. Put $v=u^N$, so $q^N=1+v$. For $1\le j<N/2$ the index $N-j$ has factor
\[
       L(q^{N-j})=L(q^j/(1+v))
               =L(q^j)\big(1+v\,H(q^j)+O(v^2)\big),
       \qquad H(V)=V\,\frac{\partial_V L(V)}{L(V)}.
\]
All errors here are in $\F_2[[u,z]]$. The expansion is integral by binomial substitution in $V-1$. Since $L$ is a function of $\Delta(V)$, $H(1)=0$. For the two unpaired indices $0,N/2$ the extra ratio relative to $M_{N/2}^2$ is
\[
        \frac{L(1+u^{N/2})}{L(1)}
             =1+u^N C(z)+O(u^{N+N/2}),\qquad
        C(z)=\left.\frac{\partial_t L}{L}\right|_{t=0}.
\]
In the definition of $C$, $L$ is written in its $t$ variable. The error follows from $\Delta(1+u^{N/2})=u^N/(1+u^{N/2})$. The logarithmic derivative of the regular quotient gives
\[
             C(z)=\frac{[t^2]\Psi_h(t)}{h^2}
                             +\frac1z-\frac{h^2}{\Psi_h(z)}
                     \quad\text{before reduction}.
\]
The first term is $(h^2-1)/12$ by expansion at $T=1$. This is even at two for odd $h$. After reduction we obtain the right side of \eqref{w24:s155:eq:AS}. It is regular with zero constant term because $L(V,0)=1$. The solution with zero constant term is $\sum_{i\ge0} C(z)^{2^i}$, and uniqueness follows from the lowest nonzero degree.

Since $H(1)=0$ we may adjoin $j=0$ to the sum of derivatives. The terms at $j$ and $j+N/4$ agree modulo $u^{N/4}$, as $q^{N/4}=1+u^{N/4}$. Hence their sum vanishes to this order. We conclude that
\begin{equation}\label{w24:s155:eq:recwind}
       M_N=M_{N/2}^2\big(1+u^N C(z)+O(u^{N+N/4})\big).
\end{equation}
The weaker congruence $M_N\equiv M_{N/2}^2\bmod u^N$ also holds at $N=2$ by the unpaired ratio alone. Induction gives $M_N\equiv M_1^N\bmod u^N$, so $M_N\equiv1\bmod (u^N,z^N)$.

Subtract one and divide by $u^N$ in \eqref{w24:s155:eq:recwind}. Using the last congruence for $M_{N/2}^2$ gives
\[
           D_N=D_{N/2}^2+C(z)
                     \pmod{(u^{N/4},z^N)}
\]
where the congruence means that each coefficient below degree $N$ of the difference has order at least $N/4$. This is a coefficientwise estimate even when the two individual series have Laurent coefficients. Subtraction of \eqref{w24:s155:eq:AS} and induction prove \eqref{w24:s155:eq:boundw}. Only even indices $j$ require the previous bound, at index $j/2$, and squaring doubles the order. For $N=4$ the only even index in the stated range is zero, where all errors vanish identically.

\subsection{The prime product}
For the proof of \eqref{w24:s155:eq:boundp} first rescale the series variable by $z=u^2 w$. For positive odd $m$ put
\[
    A_m=u^2 K(q^m)\in\F_2[[u]],\qquad
    B_N=\prod_{\substack{1\le m<2N\\m\ {\rm odd}}}(1+w A_m).
\]
The valuation of $q^m-1$ is one, so $A_m$ is a unit. This time $v=u^{2N}$, and all indices are paired by $m\leftrightarrow 2N-m$. The exact identity
\[
 \frac{K(V/(1+v))}{K(V)}
            =\frac{1+v}{1+v^2/(V-1)^2}
\]
holds in characteristic two. Substituting $V=q^m$ shows that $A_{2N-m}=A_m(1+v+O(u^{4N-2}))$. Therefore
\[
 B_N=B_{N/2}^2\left(1+u^{2N}
    \sum_{\substack{1\le m<N\\m\ {\rm odd}}}\frac{w A_m}{1+w A_m}
                         +O(u^{4N-2})\right).
\]
For $N\ge4$ the terms in the sum pair under $m\mapsto m+N/2$ starting in the first half. Indeed $A_{m+N/2}\equiv A_m\bmod u^{N/2}$. This follows from the same rational identity with the multiplier $1+u^{N/2}$ or its inverse, using $N-2\ge N/2$. Thus for $\widetilde E_N(w)=(B_N-1)/u^{2N}$ we have
\[
               \widetilde E_N=\widetilde E_{N/2}^2+O(u^{N/2}).
\]
Again the constant term is zero, so induction gives the required bound $N/2$ on each rescaled coefficient of degree less than $N/2$. Undoing the rescaling costs $2j$ orders. This proves \eqref{w24:s155:eq:boundp} and completes the proof of Theorem~\ref{w24:s155:th:pair}.\hfill$\square$

\begin{remark}
The two products behave differently because the even index set of the winding product has two fixed indices under reflection. The extra term in \eqref{w24:s155:eq:AS} comes entirely from their ratio. The odd index set of the prime product has no such fixed index. The rescaling in the latter proof controls the loss from each Laurent pole before passing to the limit.
\end{remark}
%
\section{Agreement at the first tangent}
The inverse winding is essential. Our convention for the stripped operator at the first tangent, on rows, is that of \cite[\involume{ch:compatibility}{\S16}]{w24:s153:K}. Write $a=1/h$ and $\psi_h=\Psi_a$. The two stripped operations have rows
\begin{align}
 \mathcal W_h(v)&=
      \big(v_0(\psi_h),\
        a\,d_h(q,\psi_h)v_0(\psi_h)+a\,v_1(\psi_h)\big), \label{w24:s155:eq:cycwind}\\
 \mathcal G(v)&=\big(v_0,\ d_F(q,z)v_0+v_1\big).\label{w24:s155:eq:cycprime}
\end{align}
These are the matrix parts. A comparison with semilinear coefficient changes uses the corresponding substitution on the coefficients too. In particular an identity matrix for $\mathcal G$ does not make the coefficient Frobenius the identity.

\begin{lemma}[Choosing the root of the additive equation]\label{w24:s155:lem:sign}
For odd positive $h$ put $h_* = h$ if $h\equiv1\bmod4$ and $h_*=-h$ otherwise. Over $\F_2[[T-1]]$ the solution of \eqref{w24:s155:eq:AS} satisfies
\[
             d(\Delta(T))=\frac1{T-1}+\frac1{T^{h_*}-1}.
\]
\end{lemma}
\begin{proof}
For $l(T)=1/(T-1)$ we have $l^2+l=1/\Delta(T)$. The asserted sum therefore satisfies the equation since $\Delta(T^{h_*})=\Psi_h(\Delta(T))$. The constant in $l(T)+l(T^k)$ for an odd integer $k$ is $(k-1)/2\bmod2$, by the first two binomial terms. Thus the stated choice is the unique solution in $(T-1)\F_2[[T-1]]$. The other sign adds one since $l(T^{-1})=1+l(T)$. This sign cannot be dropped even though the trace is unchanged.
\end{proof}

\begin{theorem}[All finite prefixes at two]\label{w24:s155:th:agreement}
For any path as in Hypothesis~\ref{w24:s155:hyp:order} of slope $a=1/h$ at two with $h$ a positive odd integer, the reduced prefix matrices in every length satisfy
\begin{equation}\label{w24:s155:eq:agreement}
     \overline{\mathcal W_h}=\overline{c_a^{-1}F},
     \qquad \overline{c_a\mathcal W_h}=\bar F,
     \qquad \overline{\mathcal G}=I .
\end{equation}
Here a scalar on an operator multiplies its output row. The left hand comparison is in the first-tangent normalization. The second comparison is in the normalization fixing the empty row at the second tangent.
\end{theorem}
\begin{proof}
At two $\bar a=1$. Evaluate Lemma~\ref{w24:s155:lem:sign} at $T^a$. Since $a h_*=\epsilon=\pm1$ and $\epsilon a\equiv1\bmod4$, in characteristic two
\[
       d(\Psi_a(\Delta(T)))
         =l(T^a)+l(T^\epsilon)
         =l(T)+l(T^{\epsilon a}).
\]
The last equality adds one to both terms when the sign is negative. This expression is precisely \eqref{w24:s155:eq:fullmod}. Injectivity of substitution of $\Delta(T)$ gives equality in the central variable. Theorem~\ref{w24:s155:th:pair} and Proposition~\ref{w24:s155:prop:two} now give \eqref{w24:s155:eq:agreement}. Each operation is compatible with truncating the rows by weight.
\end{proof}

\begin{center}
\begin{tikzpicture}[>=stealth, every node/.style={font=\small}]
\node (a) at (0,0) {Ordered inertia};
\node (b) at (6.4,0) {Cyclic products};
\node (c) at (0,-1.25) {$\bar P^{(b-1)/2}$};
\node (d) at (6.4,-1.25) {$d^2+d=1/z+1/\bar\Psi_h(z)$};
\node (e) at (3.2,-2.7) {$\bar r(\Delta(T))=l(T)+l(T^b)$};
\draw[->] (a)--node[left]{reduction}(c);
\draw[->] (b)--node[right]{pairing}(d);
\draw[->] (c)--node[below left]{first row}(e);
\draw[->] (d)--node[below right]{inverse winding}(e);
\end{tikzpicture}
\end{center}

\begin{example}[Errors that the full comparison detects]
At $h=3$ the cubic identity $\Psi_3(z)=z(z+3)^2$ gives $C(z)=z/(1+z^2)$ modulo two. Before substituting $\psi_3$, we have $d=z/(1+z)$. In degree two the choice between $c_a$ and $1$ affects the empty prefix, and an omitted shear first affects degree three. For $h=5$ the shear before inverse substitution is $z/(1+z+z^2)$. Using the positive sign at $h=3$ in Lemma~\ref{w24:s155:lem:sign} would insert a degree-zero term in $d$ and change the action already on the first letter.
\end{example}

\subsection{What is fixed without the shear}
The operator on the quotient of prefixes by right multiples of $X$ is $v_0(z)\mapsto c_a(z)v_0(\Psi_a(z))$ in the second normalization, at \emph{every} prime. This gives a full integral scalar comparison in the stripped word variable. Restoring the weights substitutes $(hR_hu)^2 Z$ and produces the integral correction of Corollary~\ref{w24:s155:cor:winding}. It leaves the first normalization bare. These are statements on the indicated quotient, with the index and direction of the chosen tangent retained.

For example, at $a=1/3$ the coefficient of $z$ in $c_a$ is $-1/27$. Restoring the parameter multiplies it by $(3R_3u)^2$, giving $-R_3^2u^2/3$. At $a=1/4$ and prime three the corresponding restored term is $-5R_4^2u^2/8$. Both reproduce the local corrections of \cite[\involume{s154:prop:indices}{Proposition 16.2}]{w24:s155:M} directly from the trace at infinity. A scalar normalization at one tangent and the same normalization at the other are incompatible with leaving the interval coefficient trivial when $c_a\ne1$.
%
\section{The first obstruction to constant descent}\label{w24:s155:sec:lift}
For an ordered action $g$ write $h=\chi(g)$ and $R(g)=[z]r_g$. We work in $\Z_2$. Equation \eqref{w24:s155:eq:coc} gives
\[
              R(g_2g_1)=R(g_2)+\chi(g_2)^3 R(g_1).
\]
This is the row convention before taking the inverse winding.

\begin{proposition}\label{w24:s155:prop:comm}
For lifts $g,k$ of $5,-1$, respectively, the difference $R(gk)-R(kg)$ is $2$ modulo four. In particular no constant family of ordered commutator paths over the abelian group of dyadic units can have all these properties.
\end{proposition}
\begin{proof}
The difference is $2R(g)+(5^3-1)R(k)$. Theorem~\ref{w24:s155:th:dihedral} gives $R(g)$ odd, and $124$ is divisible by four. The argument already applies at the two exponents $5$ and $3$ by replacing $-1$ by $3$ in the same formula, as $1-3^3\equiv2\bmod4$.
\end{proof}

Both routes of Figure~\KLink{order-test} have the same slope. The cubic action on the first coefficient records the order of traversal.
\KDiagram{order-test}{The two compositions with slopes $5$ and $-1$. We write the first operation on the right of each product. Modulo four the contribution $124R(k)$ vanishes and $2R(g)$ survives.}

This proves the third assertion of Theorem~\ref{w24:s155:th:main}. A semilinear action can retain precisely such a kernel after passing to Frobenius-fixed solutions. It is necessary to compute that passage before attempting an integral lift.

\subsection{The path coefficient as a Kummer character}
For this subsection we apply the ordered path convention of \cite[\S2]{w24:s155:P} to the rational interval $b$ from the tangent at zero towards one to the tangent at one towards zero. Use the same paths after restriction to a decomposition group at two. Fix the compatible roots of unity with positive complex orientation and a positive real fourth root $\theta$ of two before passing to a local embedding. Write $i$ for the chosen fourth root of unity. Define
\[
                g(\theta)=i^{\kappa(g)}\theta,\qquad
                         \kappa(g)\in\Z/4 .
\]
The map obeys $\kappa(gk)=\kappa(g)+\chi(g)\kappa(k)$.

\begin{theorem}\label{w24:s155:th:pathfour}
With these conventions the commutator path $f_g=b^{-1}g(b)$ satisfies
\[
                R(g)=-\kappa(g)\pmod4,\qquad
                R(g^{-1})=\chi(g)^{-3}\kappa(g)\pmod4 .
\]
\end{theorem}
\begin{proof}
Use the finite cover on the twice punctured affine line with spatial coordinate $s$ given by
\begin{equation}\label{w24:s155:eq:Kummer}
                     t^2=s,\qquad w^4=1+t .
\end{equation}
At the initial tangent label the sheets by the sign of the square root and a fourth root of unity. The positive loop $x$ about zero interchanges the signs and does not wind the second coordinate since $1+t$ stays close to one. The positive loop $y$ about one, transported along the interval, fixes the positive sheet and adds one to the fourth-root exponent on the negative sheet. Indeed $1-\sqrt s$ has a simple zero at one. Along the positive lift of $b$ the root $1$ continues to $\theta$. At the initial tangent the positive formal square root and the unit series $(1+\sqrt s)^{1/4}$ have rational coefficients. At the second tangent the positive lift is unramified and has constant $\theta$. Thus $b^{-1}g(b)$ adds exactly $\kappa(g)$ on the initial positive sheet.

For a finite word, write it as a product of conjugates $x^j y^n x^{-j}$ followed by $x^e$, by moving the $x$ powers to the right. The exponent $e$ is the total $x$ coordinate. On words with $e=0$ the cover counts $\sum_{j\ {\rm odd}}n$ on the positive sheet. The first-order matrix of each conjugate is
\[
             I+n z\begin{pmatrix}j&-j^2\\ 1&-j\end{pmatrix}.
\]
For a commutator word the upper right coefficient divided by the upper left unit is therefore $-\sum n j^2$ in degree one. Since $j^2$ is $0$ or $1$ modulo four according to parity, this is the negative of the cover count. Both sides are continuous in the pro-$2$ topology. The cover permutations lie in a finite $2$-group and the matrix reads a finite quotient at this precision. Products of ordinary commutators are dense in the closed commutator subgroup. The inverse formula follows from the cocycle.
\end{proof}

\begin{remark}
The Kummer coefficient of the path depends on the chosen interval and fourth root. Choosing a different fourth root adds a Kummer coboundary. Its effect is zero at $\chi=5$, which makes that slope a useful sign test.
\end{remark}
%
\section{A factorial computation at precision four}\label{w24:s155:sec:factorial}
Here and below write $t=u^{-1}$, and let $L_4=(\Z/4)((u))$, $L_2=\F_2((u))$. The substitutions $\varphi(q)=q^2$ and $\gamma_h(q)=q^h$ are defined in $L_4$ since their new values of $u$ are invertible Laurent series modulo four. On $L_2$ the first substitution is squaring. Put
\[
                 b=[z]d_F(q,z),\qquad D_h=[z]d_h(q,z).
\]
We give the full principal parts and the constant terms. The Laurent precision is important since positive terms can be discarded only after the additive equation is solved.

\begin{theorem}\label{w24:s155:th:principal}
With $\eta_h=(h^2-1)/24\in\Z_2$ we have
\begin{align}
 b&=2\beta,\qquad
 \beta=t^6+t^5+t^4+t^3+t^2+t+O(u)\quad\text{in }L_2 ,
                                                        \label{w24:s155:eq:beta}\\
 D_h&=\eta_h(1+2t)+2 O(u)\quad\text{in }L_4 .       \label{w24:s155:eq:dpart}
\end{align}
In \eqref{w24:s155:eq:beta} the constant term of $\beta$ is zero. In particular its class modulo $x\mapsto x^2+x$ is $t^5+t$.
\end{theorem}

\subsection{Prime calculation}
We use the factorial cutoff and the shell primitive of \cite[\involume{ch:primepowers}{\S15}]{w24:s153:K}, stating the inputs explicitly. For $v$ odd set $c_j(v)=[T^j](1/[v]_{1+T})$, and set it to zero for even $v$. Here $[v]_Q=(Q^v-1)/(Q-1)$. The cutoff for $\nabla f(v)=f(v+1)-f(v)$ gives
\begin{equation}\label{w24:s155:eq:cut}
          v_2(\nabla^n c_j(0))\ge\max(0,v_2(n!)-j).
\end{equation}
For the coefficient linear in $z$ differentiate the shell primitive in its point variable at one. The input series before differentiation on shell $l$ is
\[
      -\sum_{j\ge0} (q^{2^{l+1}}-1)^{j-1}
                 \sum_{v\ge1} 2^l v c_j(v)
                   \big((qV)^{2^l v}-q^{2^l v}\big).
\]
The inner sums are interpreted as rational generating functions at fixed precision, as in that primitive. Differentiation supplies a second factor $2^l v$. Thus shells $l\ge1$ vanish modulo four by integrality of the rational generating functions on the puncture. Indeed at each Laurent precision their denominators are powers of $1-q^{2^l}$, units in the reduced Laurent ring, with convergence as in the cited primitive. On the remaining shell $v^2\equiv1\bmod4$ for odd $v$. Therefore
\begin{equation}\label{w24:s155:eq:computeb}
 b=-\sum_{j\ge0} (q^2-1)^{j-1}
       \sum_{n\ge0}\nabla^n c_j(0)\,\frac{q^n}{(1-q)^{n+1}}
                      \quad\bmod4 .
\end{equation}
The inner identity follows by summing the finite Newton expansion modulo four, using $\sum_{v\ge0}\binom vn Y^v=Y^n/(1-Y)^{n+1}$. We substitute only after summing.

To bound the calculation, $v_2(n!)\ge\lfloor n/2\rfloor+\lfloor n/4\rfloor>3n/4-2$. A contributing $n$ has $n<4(j+4)/3$ by \eqref{w24:s155:eq:cut}. Also
\[
                 (q^2-1)^{j-1}=u^{2j-2}+2(j-1)u^{2j-3}\pmod4 ,
\]
including $j=0$. Hence each term has order at least $2j-4-n$, positive for $j\ge15$. The remaining calculation fits the following table. Each row gives the contribution to $b$, with the leading minus in \eqref{w24:s155:eq:computeb} included.
\[
\begin{array}{c|rrrrrrr}
\toprule
 j&t^6&t^5&t^4&t^3&t^2&t&1\\ \midrule
0&2&2&3&3&0&0&0\\
1&0&0&3&1&1&3&0\\
2&0&0&2&2&2&2&0\\
3&0&0&2&0&1&3&1\\
4&0&0&0&0&2&2&3\\
6,7\ \text{(each)}&0&0&0&0&0&0&2\\
5,\ 8\text{ through }14&0&0&0&0&0&0&0\\ \midrule
 \text{sum modulo four}&2&2&2&2&2&2&0\\
\bottomrule
\end{array}
\]
For reproducibility the finite recursion starts with $c_0(v)=v\bmod4$ on odd arguments. For $j>0$ use
\[
           c_j(v)=-v\sum_{k=1}^j\binom v{k+1}c_{j-k}(v)\pmod4 .
\]
Take successive differences of the lists on $0\le v<32$, using the first entry at each stage as $\nabla^n c_j(0)$. The two exponents $s=2j-2,2j-3$ of the outer Laurent factor contribute at $u^{s+i-n-1}$ with multiplier $(-1)^n\binom ni$ times $1,2(j-1)$ respectively. This gives the displayed rows with zero entries at all lower orders. By Theorem~\ref{w24:s155:th:pair} the entire $b$ is even. Finally
\[
       (t^3+t^2)^2+(t^3+t^2)=t^6+t^4+t^3+t^2 .
\]
Every element $e\in u\F_2[[u]]$ is $x^2+x$ with $x=\sum_{j\ge0}e^{2^j}$. This proves the prime and the class assertions.

\subsection{Winding calculation}
For the winding use the measure from \cite[\involume{ch:unitpowers}{\S14}]{w24:s153:K} with generating series
\[
    F_h(V)=h^2 K(V^h)-K(V)=\int_{\Z_2} V^a\,d\mu_h(a),
           \qquad
    D_h=\int_{a\ne0}\frac{a}{q^a-1}\,d\mu_h(a) .
\]
The second identity is the derivative of the winding primitive in degree one. Symmetry of $F_h$ under inversion makes the measure invariant under $a\mapsto-a$. Restriction to $2^l\Z_2$ is the pushforward of $2^l\mu_h$ under multiplication by $2^l$. Indeed the average of $K(\xi V)$ over $2^l$th roots of unity is $2^l K(V^{2^l})$ by logarithmic differentiation of the geometric sum identity. The map $\xi\mapsto\xi^h$ permutes these roots. Restriction of the regular difference therefore gives the claimed equality of generating series. In particular the unit mass is $-F_h(1)=(h^2-1)/12$, and the mass of $1+4\Z_2$ is $\eta_h$ by symmetry.

Pair opposite units on each shell. The factor from an opposite pair is $a(1+2/(q^a-1))$. Shells $l\ge1$ therefore contribute zero modulo four since the measure and $a$ both supply $2^l$. On the representatives $a\in1+4\Z_2$ the factor is $1+2t+2O(u)$ modulo four. In fact $(1+u)^a-1=u+O(u^4)$ modulo two there. This proves \eqref{w24:s155:eq:dpart} and Theorem~\ref{w24:s155:th:principal}.\hfill$\square$

\begin{remark}\label{w24:s155:rem:cont}
The degree-one formulas extend from odd positive integers to all $h\in\Z_2^\times$. In the regular difference $F_h$ the coefficients are continuous in $h$ by binomial expansion, after the leading poles cancel. The masses of fixed residue classes are continuous by the finite averaging formula, or by reduction of this integral series in the finite group rings. On the unit representatives above, each Laurent coefficient needed modulo four is a continuous function of the representative and has a uniform lower bound on exponents. The same calculation thus gives coefficientwise continuity of $D_h$ at this precision. The substitution on $u$ is continuous as well.
\end{remark}
%
\section{The quadratic period and a fourth root}\label{w24:s155:sec:period}
Take an algebraic closure of $\Q_2$ and the compatible system $\zeta_{2^n}$ corresponding to the chosen orientation. We now compute the degree-three Frobenius-fixed comparison directly. We only need the additive extension at precision four. We use no equivalence between a category of periods and a category of arithmetic objects.

\subsection{The ring used for the calculation}
Write $\mathcal O$ for the integral elements of the algebraic closure, $v_2(2)=1$, and put
\[
    \mathcal R=\varprojlim_{x\mapsto x^2}\mathcal O/2,\qquad
    u=(\zeta_{2^n}-1)_{n\ge0}\bmod2,\qquad
    \mathcal F=\operatorname{Frac}(\mathcal R).
\]
To verify the features used here, give a residue modulo two the truncated valuation $\min(v_2,1)$. For a nonzero sequence the valuations from its first nonzero component onwards halve at each following step. Thus $2^n$ times the valuation is eventually constant. This defines a valuation on nonzero sequences by looking sufficiently far along the sequence for products and sums. In particular $\mathcal R$ is a domain. The valuation of $u$ is two, by the Eisenstein polynomial of $\zeta_{2^n}-1$ for $n\ge1$. The ring contains $\F_2[[u]]$ by componentwise series substitution since each component is nilpotent, with injectivity by the valuation. Galois acts componentwise and $g(u)=(1+u)^{\chi(g)}-1$.

The characteristic-two period needed below solves
\begin{equation}\label{w24:s155:eq:period}
                 \alpha^2+\alpha=u^{-5}+u^{-1}.
\end{equation}
The following finite-level description also proves existence in $\mathcal F$.

\begin{lemma}\label{w24:s155:lem:lift}
There is a solution of \eqref{w24:s155:eq:period} with $U=u^3\alpha\in\mathcal R$. Put $\pi=\zeta_{16}-1$ and normalize $v(\pi)=1$, hence $v(2)=8$. If $y$ has $v(y)\ge-3$ and
\[
            v\big(y^2+y-\pi^{-5}-\pi^{-1}\big)\ge2 ,
\]
one of the two solutions may be taken with
\begin{equation}\label{w24:s155:eq:approx}
                U_4=\pi^3 y+\text{an error of valuation at least }5
                       \quad\bmod2 .
\end{equation}
The other solution adds one to $\alpha$.
\end{lemma}
\begin{proof}
The integral equation for $U$ is $U^2+u^3 U=u+u^5$. At level $n\ge4$ put $\pi_n=\zeta_{2^n}-1$ and $e=2^{n-1}$. The monic polynomial
$Y^2+\pi_n^3Y-\pi_n-\pi_n^5$ has two integral roots in the algebraic closure, with difference of $v_2$-valuation $3/e$. This follows from the discriminant $\pi_n^6+4(\pi_n+\pi_n^5)$ since $6/e<2+1/e$. An approximate root modulo two must be within valuation at least $1-3/e$ of one root, by factoring the polynomial. The two classes for this precision are disjoint since $e>6$.

Squaring sends a class at level $n+1$ to a well-defined residue modulo two at level $n$, since $2(1-3/(2e))>1$. The two residues differ by $\pi_n^3$ modulo two. Thus squaring induces a bijection of the two classes at successive levels. Choose compatible classes starting at level four and take the exact residues given by squaring the next class. They are compatible, solve the equation, and lower indices are supplied by squaring. At level four the assumed error on $y$ gives valuation at least eight after multiplication by $\pi^6$. This selects the desired class and gives \eqref{w24:s155:eq:approx}. In the fraction field the two roots differ by one after dividing by $u^3$.
\end{proof}

\subsection{A finite certificate at level sixteen}
Take $\theta^4=2$ with the orientations chosen in \S\ref{w24:s155:sec:lift}, so that $\theta^2=\zeta_{16}^2+\zeta_{16}^{-2}$, $i=\zeta_{16}^4$. Set
\[
       G(V)=V^2+V^3+V^5+V^8,\qquad
       y=\frac{\theta/G(\pi)-1}{2} .
\]
Here $v(G(\pi))=2$. In the ring $\Z_2[\pi]$ the identity needed for this choice is
\begin{equation}\label{w24:s155:eq:certificate}
 v\big(\pi^5\theta^2-(4+4\pi^4+\pi^5)G(\pi)^2\big)=26 .
\end{equation}
For explicit verification, reduce the expression inside the valuation modulo $(1+\pi)^8+1$. The coefficients in increasing degree are
\[
\begin{split}
 (&173264,\ 577984,\ 2037880,\ 3486704,\\
  &3707416,\ 2329272,\ 821688,\ 119592).
\end{split}
\]
For a remainder $\sum_{j=0}^7 a_j\pi^j$ the valuation is $\min_j(8v_2(a_j)+j)$ since the finite values are distinct modulo eight. The minimum here is $26$. Dividing by $4\pi^5 G(\pi)^2$ shows $v(y^2+y-\pi^{-5}-\pi^{-1})=9$. It follows that $v(y)=-5/2$. Lemma~\ref{w24:s155:lem:lift} applies.

\begin{corollary}\label{w24:s155:cor:kernel}
On the subgroup fixing all $2$-power roots of unity,
\[
                         g\alpha-\alpha=\kappa(g)/2 \pmod 2 ,
\]
where $\kappa(g)$ is even and the right side lies in $\F_2$.
\end{corollary}
\begin{proof}
The left side is a root of $x^2+x=0$. The element $\theta^2$ is fixed, so $g\theta=\pm\theta$. With the plus sign $gy-y=0$ and with the minus sign $gy-y=-\theta/G(\pi)$, a unit congruent to one modulo the maximal ideal because $\theta/G(\pi)=1+2y$. Using \eqref{w24:s155:eq:approx} and dividing the difference at level four by $\pi^3$ identifies the constant in $\F_2$.
\end{proof}

\section{The first odd entry modulo four}\label{w24:s155:sec:match}
We give the full computation, including the action of the units. Only a square-zero block is required. In the length-three prefix representation the shear is in position $(0,3)$ with the initial position numbered zero. The corresponding matrix unit squares to zero. At precision four its even multiples may be read over the characteristic-two period field. More explicitly, for a subfield $L_2\subset\mathcal F$ as above we write
$a+2w$ with $a\in L_4$ and $w\in\mathcal F$, identifying $(a+2b,w)$ with $(a,w+\bar b)$ for $b\in L_4$. This is the quotient of the additive direct sum by those relations. Multiplication uses $2w\cdot 2w'=0$ and $a(2w)=2\bar a w$. The relations are preserved since the annihilator of two in $L_4$ is $2L_4$. This defines a ring containing $L_4$ with $w\mapsto 2w$ additive and injective. It suffices for all operations below. Frobenius acts by $q\mapsto q^2$ and $w\mapsto w^2$, and $g$ acts by $q\mapsto q^{\chi(g)}$ and the componentwise action on $w$.

\begin{theorem}[Kummer comparison in weight three]\label{w24:s155:th:kummer}
Choose $A$ in $\mathcal F$ with $A^2+A=\beta$ and put $h=\chi(g)$. With $D_h$ as in \eqref{w24:s155:eq:dpart}, the Frobenius-fixed shear satisfies
\begin{equation}\label{w24:s155:eq:delta}
                \delta(g)=D_h+2(gA-A)=-\kappa(g)\qquad\bmod4.
\end{equation}
In particular, the shear of the inverse winding after this change is $-h^{-3}\kappa(g)$. Conjugating the geometric generator convention by $\diag(1,-1,1,-1)$ changes it to $R(g^{-1})$. The scalar of \eqref{w24:s155:eq:row} is unchanged. The comparison is at the first tangent through length three.
\end{theorem}
\begin{proof}
By \eqref{w24:s155:eq:beta} we may choose
\[
               A=\alpha+t^3+t^2+e,\qquad e\in u\F_2[[u]],
                      \qquad t=1/u.
\]
The remaining positive series is solved by summing successive squares. The other choice of $A$ adds one and gives the same $\delta$.

To see the origin of the equation, compare the shear entries in the prime and winding square of \cite[\involume{ch:compatibility}{\S16}]{w24:s153:K}. The winding has shear $h^{-3}D_h$ and last diagonal $h^{-3}$, while the prime has shear $b$ and last diagonal one. The square gives
\[
                 (\varphi-1)D_h=h^3\gamma_h b-b.
\]
This holds for odd positive integers and extends at this precision by Remark~\ref{w24:s155:rem:cont}. A change $I+2A E_{0,3}$ on the left and the inverse transformed change on the right kills $b=2\beta$ and gives the shear $h^{-3}\delta(g)$. The signs on terms with factor two agree at precision four. These assertions hold also with the scalar correction retained because its diagonal is one and it commutes with the corner matrix.

Write $\delta(g)=\eta_h+2B$. By \eqref{w24:s155:eq:dpart}, $B$ belongs to $\mathcal F$. The square just proved shows $\varphi\delta=\delta$, hence $B^2=B$, so $B\in\F_2$. It remains to distinguish the two constants. We supply the details of this step since an error by two changes the comparison at $h=5$.

At level four put $k=\kappa(g)$ represented by $0,1,2,3$, $\pi_h=\zeta_{16}^h-1$ and $\rho=i^k G(\pi)/G(\pi_h)-1$. Reduction of $g\theta^2/\theta^2$ gives
\[
                 k\equiv (h^2-1)/8\bmod2 .
\]
This follows by evaluating $\zeta_{16}^{2h}+\zeta_{16}^{-2h}$ for odd residues modulo eight. The same parity equals that of $\eta_h$. We have
\begin{equation}\label{w24:s155:eq:rho}
                   gy-y=\rho y+\rho/2 .
\end{equation}
All admissible cases in the table below have $v(\rho)\ge6$. Thus the term $\rho y$ has strictly positive valuation.

To perform the reduction without taking a component of a fraction, multiply $B$ by $u^3\gamma_h(u)^3$ first. At level four divide the lifted equality by $\pi^3\pi_h^3$, of valuation six. The ambiguity modulo two then has valuation at least two. Equation \eqref{w24:s155:eq:approx} leaves error of valuation at least two after division as well. Positive series in $u$ have positive valuation here. Thus the residue of $B$ modulo the maximal ideal is the residue of
\[
       \frac{\eta_h}{\pi}+\frac{\rho}{2}
                  +\frac{1+\pi_h}{\pi_h^3}-\frac{1+\pi}{\pi^3}.
\]
Individual summands may have negative valuation. We reduce only the sum. To verify \eqref{w24:s155:eq:delta} it is enough to add $(\eta_h+k)/2$ to this expression and prove strictly positive valuation. Clearing the denominator $2G(\pi_h)\pi^3\pi_h^3$, of valuation sixteen, gives the following polynomial test. Write $N=i^kG(\pi)-G(\pi_h)$ and put
\begin{align*}
 E={}&\pi^2\pi_h^3\big(\pi N+
                ((\eta_h+k)\pi+2\eta_h)G(\pi_h)\big)\\
    &+2G(\pi_h)\big(\pi^3(1+\pi_h)-\pi_h^3(1+\pi)\big).
\end{align*}
Use the least nonnegative representative of $\eta_h\bmod4$ in the polynomial. Changing that representative by four preserves the test $v(E)>16$. The following is the complete finite division, with both possible $k$ in the order indicated.
\[
\begin{array}{c|c|c|c|c}
\toprule
 h\bmod16 &\eta_h\bmod4& k & v(N)-2 & v(E)\\\midrule
1&0&0,2&\infty,8&\infty,\infty\\
3&3&1,3&6,6&19,19\\
5&1&1,3&7,7&23,25\\
7&2&0,2&6,6&19,19\\
9&2&0,2&8,10&18,18\\
11&3&1,3&6,6&18,18\\
13&1&1,3&7,7&18,18\\
15&0&0,2&6,6&18,18\\
\bottomrule
\end{array}
\]
Each entry follows by replacing $(1+\pi)^8$ by $-1$, equivalently replacing $\pi^8$ by $-2-\sum_{j=1}^7\binom8j\pi^j$ until degree at most seven, then taking the minimum as in \eqref{w24:s155:eq:certificate}. The dependence on $h\bmod16$ suffices since $h^2\bmod32$ is then determined. This proves the required strict inequalities and \eqref{w24:s155:eq:delta}. Changing the coefficient $\eta_h+k$ to $\eta_h-k$ gives valuation exactly sixteen at $h=5,k=1$, a sign check.

Finally simultaneous reversal of the two square-zero letters acts by the alternating diagonal signs, preserving $z$ and negating the odd entry. Theorem~\ref{w24:s155:th:pathfour} now gives the stated agreement. This is the conversion between a horizontal loop and its inverse used in \cite[\S4]{w24:s155:P}. In the raw convention the negative sign in \eqref{w24:s155:eq:delta} remains.
\end{proof}
%
\section{Higher odd entries on the cyclotomic kernel}\label{w24:s155:sec:cover}
The previous calculation also compares length four. In the prefix rule \eqref{w24:s155:eq:row} the odd terms of $r$ in word length start at lengths three and five since the upper entry contributes one letter in addition to its powers of $z$. The central argument and scalar are already matched at every degree. For the next entries we give an independent formula on the path side. It involves only square roots of explicit cyclotomic numbers.

Put $H=\ker\chi$ in the dyadic decomposition group and $\mathcal K=\Q_2(\mu_{2^\infty})$. For $c\in\mathcal K^\times$ let $\epsilon_g(c)\in\F_2$ be determined by $g(\sqrt c)=(-1)^{\epsilon_g(c)}\sqrt c$ for $g\in H$. For $n=2^s$, $n\ge4$, choose $\eta=\zeta_{2n}$ and $\xi=\eta^2$. On the parameter line with variable $v$ use
\begin{equation}\label{w24:s155:eq:cover}
                   x_{\rm sp}=-\frac{(v^n-1)^2}{4v^n}.
\end{equation}
The lift of the positive interval is the arc from $1$ to $\eta$ parametrized by $\exp(2i\arcsin(\sqrt{x_{\rm sp}})/n)$. For each $c\in\mu_{2n}$ put
\[
  k_c=\frac{b_c}{a_c},\qquad
  a_c=\begin{cases}1-c&c\ne1,\\2i/n&c=1,\end{cases}
  \qquad
  b_c=\begin{cases}\eta-c&c\ne\eta,\\-2i\eta/n&c=\eta.\end{cases}
\]
Here $i$ in the arc denotes the positive imaginary unit, as in the choice of orientation. The endpoint coefficients are the leading nonzero coefficients of $v-c$ in the parameters $\sqrt{x_{\rm sp}}$ and $\sqrt{1-x_{\rm sp}}$ on that lift.

Writing $v=e^{i\theta}$ gives $x_{\rm sp}=\sin^2(n\theta/2)$. The first arc in Figure~\KLink{lift-arc} has angular width $\pi/n$. Its midpoint maps to $1/2$.
\KDiagram{lift-arc}{The cover for $n=4$. Circles and diamonds mark the fibers over $0$ and $1$. The highlighted arc maps monotonically to the positive interval. The graph at right uses the rescaled argument $s=n\theta/\pi$.}

\begin{theorem}[Finite path formula]\label{w24:s155:th:cover}
Let $g\in H$, and truncate at word length $d$ with $n>2d$. Use the two rows $A_m,B_m$ in the proof of Theorem~\ref{w24:s155:th:dihedral}. Then
\begin{equation}\label{w24:s155:eq:moment}
 \frac{r_g(z)}2\bmod2=
    \sum_{j=0}^{n-1}\left(
        \epsilon_g(k_{\xi^j}) A_{-j}^2+
        \epsilon_g(k_{\eta\xi^j})\,z B_{-j}^2
                  \right)
\end{equation}
through the terms $z^l$ with $2l+1\le d$. The division means taking the even coefficient modulo four and then halving. In particular the result at fixed length is independent of the sufficiently large level $n$.
\end{theorem}

\begin{proof}
The maps $v\mapsto v^{-1}$ and $v\mapsto\xi/v$ generate the $2n$ deck transformations of \eqref{w24:s155:eq:cover}. The two finite fibers are $\mu_n$ and $\eta\mu_n$, each with ramification index two. The points zero and infinity have index $n$. This follows from the two squares in the formulas for $x_{\rm sp}$ and $1-x_{\rm sp}$ and from the degrees at zero and infinity. The derivative has no other zeros off the poles. On the chosen interval lift the loops $x,y$ give the two reflections in the order stated.

For $g\in H$, the interval and its transform have the same lifted initial and terminal tangents. Their Puiseux coefficients are cyclotomic, by \eqref{w24:s155:eq:cover} or the indicated arc expansions. Thus $f_g=b^{-1}g(b)$ belongs to the subgroup of the cover. Equivalently its image in every such dihedral group is trivial by Theorem~\ref{w24:s155:th:dihedral} with $a=1$. On that subgroup the two-row representation truncated at length $d$ modulo four has image in $1+2\B_d$, where $\B_d$ denotes the truncated algebra over $\Z/4$. Indeed the subgroup is normally generated by $x^2,y^2,P^n$, by the presentation of the dihedral group. The first two give $1+2X,1+2Y$. Also $P^n=1$ at this precision. For $1\le j\le d$ the coefficient $\binom nj=(n/j)\binom{n-1}{j-1}$ is divisible by four as $n>2d$, and $P-I$ has positive length. The image is consequently abelian of exponent at most two. All these arguments pass to the profinite closure since the targets are finite.

We spell out the indexing of the peripheral loops. With paths rightmost first, continuation along a word $w$ starting from the chosen sheet ends at the deck transform indexed by the reversed word in the two reflections, hence by the image of $w^{-1}$. The deck image of $P=xy$ is $v\mapsto\xi^{-1}v$. Access by $P^j$ therefore carries the initial and terminal points to $\xi^j,\eta\xi^j$. The positive peripheral loops about those points have images conjugate within the cover subgroup to $P^{-j}x^2P^j$ and $P^{-j}y^2P^j$. Changes in the access paths within the cover disappear in this abelian image. The loops at zero and infinity map to the identity by the power computation above.

The punctured parameter sphere has first homology generated by its peripheral circles with their single total relation, by cutting along disjoint arcs to a base disk. Modulo two the coordinates can be measured by the covers $\sqrt{v-c}$ for the finite punctures, using infinity as the omitted circle. This amounts to the same finite path calculation on profinite loops by reducing their continuous characters. For $b^{-1}g(b)$ the sign for the puncture $c$ is precisely $\epsilon_g(k_c)$. In fact continuation identifies the square roots of the two leading coefficients up to a fixed sign, and the ratio of their Galois changes is the change of the square root of $b_c/a_c$. Both half-parameters at the tangents are fixed in this calculation. This argument also handles $c=1,\eta$ by the nonzero leading coefficients specified above.

Finally conjugation of $X,Y$ by a determinant-one matrix with first row $(A,B)$ gives upper entries $A^2,-z B^2$ respectively. Modulo two the minus disappears. Products of the even changes add after halving since their cross terms vanish modulo four. The top left entry of $f_g$ is one by Theorem~\ref{w24:s155:th:trace}. This proves \eqref{w24:s155:eq:moment}.
\end{proof}

\begin{corollary}[The next odd entry]\label{w24:s155:cor:next}
At lengths five and six one may use $n=16$. For $g\in H$ the coefficient $[z^2]r_g/2\bmod2$ is the quadratic character of
\[
                      \prod_{j\equiv 2,3\bmod4} k_{\xi^j},
                     \qquad 0\le j<16 .
\]
Its square class in $\mathcal K$ is represented by
\[
                    \frac{1-i\eta^4}{1-i}\,
                    \frac{1+\eta^4}{2}
\]
and hence by $\sqrt2$.
\end{corollary}
\begin{proof}
In \eqref{w24:s155:eq:moment} the second summand has only odd powers of $z$. The first asks for $[z]A_{-j}$. The top left entry of $P^m$ in degree one is $m(m+1)/2$ by the trace recurrence, so $m=-j$ gives $j(j-1)/2$ odd precisely in the two displayed classes. For $r=2,3$ the factors in that class have product $(\eta^4-i^r)/(1-i^r)$ since their fourth powers are $i^r$. Multiplication gives the displayed expression. For $v=\eta^4=\zeta_8$ its value is
\[
                 \frac{(v+1)(v+i)}{2(1+i)}
                           =\frac{(v+1)^2}{2\sqrt2},
\]
since $i=v^2$ and $1+i=v\sqrt2$. Its ratio to $\sqrt2$ is the square of $(v+1)/2$.
\end{proof}
%
\section{Comparison through length six on the kernel}\label{w24:s155:sec:six}
We still work in the stripped first tangent. Put $b_j=[z^j]d_F$ and $\beta_j=b_j/2\bmod2$. This is defined for every $j$ by Theorem~\ref{w24:s155:th:pair}. In the equation of the prime comparison the upper shear is additive because the two-state matrix unit squares to zero and the prime makes no substitution in the central variable. Consequently the even correction $2\sum A_j z^j$ kills these entries whenever $A_j^2+A_j=\beta_j$. For $g\in H$ the winding argument is unchanged and the unit comparison is the identity before this change. The resulting coefficient on the kernel is $2(gA_j-A_j)$ modulo four.

\begin{lemma}\label{w24:s155:lem:second}
The second prime coefficient satisfies
\[
                    \beta_2-\beta_1^2\in u\F_2[[u]].
\]
\end{lemma}
\begin{proof}
Use the primitive of \cite[\involume{ch:primepowers}{\S15}]{w24:s153:K} as in \S\ref{w24:s155:sec:factorial}. It is the logarithmic primitive whose exponential is one at the base point, so its derivative there is the derivative of the exponential. In degree two the shell multiplier on $c_j(v)$ after differentiation is
\[
                  \frac{n}2\binom{n+1}{3}
                    =\frac{n^2(n^2-1)}{12},\qquad n=2^l v
\]
with the common minus sign of \eqref{w24:s155:eq:computeb}. For odd $v$ the multiplier vanishes modulo four at $l\ge2$. At $l=1$ it is $v^2(4v^2-1)/3\equiv1\bmod4$, so this entire shell is $\varphi b_1$. At $l=0$ it is two for $v\equiv3,5\bmod8$ and zero for $v\equiv1,7\bmod8$. This follows by reducing $v^2$ modulo sixteen. Thus after halving, the only additional calculation is \eqref{w24:s155:eq:computeb} modulo two with $c_j(v)$ replaced by
\[
        a_j(v)=\left(\binom v2+\binom v4\right)c_j(v)\bmod2 .
\]
The two bits read by these binomials can be checked by expanding $(1+X)^v$ over $\F_2$ in powers of $X^{2^i}$. On even arguments $c_j=0$.

The product with the displayed polynomial increases the degree bound of the Newton expansion by at most four. Indeed lift the finite Newton expansion of $c_j$ modulo two to an integer-valued polynomial, multiply and take its integral differences. The contributing $n$ thus satisfy $n<4(j+3)/3+4$ by \eqref{w24:s155:eq:cut}. The Laurent order is at least $2j-3-n$, positive for $j\ge17$. The nonzero principal parts including constants, before addition in $\F_2$, are exactly
\[
\begin{array}{c|l}
 j & \text{contribution}\\ \hline
 0,\ 1 & t^8+t^7+t^6+t^5\ \text{each}\\
 3,\ 7 & t^2+t+1\ \text{each}\\
 4,\ 8 & 1\ \text{each}
\end{array}
\]
For this table use the same recursion as in \S\ref{w24:s155:sec:factorial}, masking the values before differencing and taking the exponent $2j-2$ of the outer factor. The bound permits $0\le v<32$. All rows cancel in pairs. Finally $\varphi b_1/2\bmod2=\beta_1^2$, as required.
\end{proof}

\begin{theorem}\label{w24:s155:th:six}
For $g\in H$ the path and the Frobenius-fixed cyclic comparison agree modulo four on the first six letters, in the first-tangent normalization. Their shear through degree two is
\[
                        \kappa(g)(z+z^2)\pmod{(4,z^3)} .
\]
The inverse and simultaneous sign conventions have no effect on this formula for $g\in H$.
\end{theorem}
\begin{proof}
By Lemma~\ref{w24:s155:lem:second} one can take $A_2=A_1^2+e$ with $e\in u\F_2[[u]]$ by summing successive squares of the difference. The kernel fixes $e$. The difference $gA_1-A_1$ lies in $\F_2$, so $gA_2-A_2=gA_1-A_1$. By Corollary~\ref{w24:s155:cor:kernel} and \eqref{w24:s155:eq:beta} both equal $\kappa(g)/2$ modulo two. On the path side Theorem~\ref{w24:s155:th:pathfour} and Corollary~\ref{w24:s155:cor:next} give the same two entries, since $\epsilon_g(\sqrt2)=\kappa(g)/2$. Here $\kappa(g)$ is even, $\Psi_1(z)=z$, and $c_1=1$. No higher odd entry can occur until length seven. This proves the claim.
\end{proof}
%
\section{The two unit tests in length five}\label{w24:s155:sec:units}
To complete the length-six comparison we must still test the quotient by $H$. We give the details because the scalar computation alone decides neither test. Continue to use the conventions of Theorem~\ref{w24:s155:th:kummer}. Put $R_j(g)=[z^j]r_g$ and write $D_{h,j}=[z^j]d_h$.

\begin{lemma}[The path test at five]\label{w24:s155:lem:path5}
For any lift $g$ of $5$ one has
\[
       R_2(g)-R_1(g)=0,\qquad
       R_2(g^{-1})-R_1(g^{-1})=2\pmod4 .
\]
For any lift of $-1$ the difference is zero in either direction.
\end{lemma}
\begin{proof}
Take $n=16$ in \eqref{w24:s155:eq:cover}. For slope five the reduction of $f_g$ is $\bar P^2$. Thus $V=P^{-2} f_g$ belongs to the subgroup of the cover, and evaluates to $I+2U$ modulo four, in the stated lengths. The diagonal entries of $U$ agree modulo two by the determinant. Its lower left entry is divisible by $z$. For the first row $(A,B)$ of $P^2$ one has
\[
         B/A=(2+z)/(1+3z+z^2)=2-5z+13z^2+O(z^3).
\]
On multiplying by $I+2U$ the change of the ratio through degree two is $2U_{12}$. Indeed the diagonal difference vanishes modulo two and $(B/A)^2 U_{21}$ starts in degree at least three modulo two. In particular the initial difference $13-(-5)$ is two modulo four.

By the peripheral calculation in Theorem~\ref{w24:s155:th:cover}, the sum of the first two coefficients of $U_{12}$ is the sign on $V$ of the square root of
\begin{equation}\label{w24:s155:eq:pol}
            p(v)=(v^4+1)(v^4+i)(v^8+i).
\end{equation}
Here the first two factors select $\xi^j$ with $j\equiv2,3\bmod4$ and the last selects $\eta\xi^j$ with $j$ odd. For the latter statement the constant coefficient of $B_{-j}$ is $j\bmod2$, by the trace recurrence. In particular the order of composition matters. We compare the lift of $g(b)$ with that of $bP^2$, since $V=(bP^2)^{-1}g(b)$. The letter $b$ here denotes the interval.

To compute the sign, first follow the arc $v=e^{i\theta}$ for $0\le\theta\le\pi/16$. Its square-root transport ratio is
\[
           \delta=\frac{\eta^2(1+\eta^4)}{\sqrt2}.
\]
Indeed its square is $p(\eta)/p(1)$. Each binomial factor on the arc has the phase of its middle exponent times a real factor, with no zero before $\pi/16$. Thus the continued square root has argument $4\pi/16$ there, which fixes this sign. The automorphism of slope five fixes $i$, carries $\eta$ to $\eta^5$ and sends $\sqrt2$ to $-\sqrt2$. The transformed ratio is
\[
                     -\eta^{10}(1+\eta^{20})/\sqrt2 ,
\]
of argument $20\pi/16$ modulo $2\pi$. The initial and terminal sheets of $g(b)$ are the ones at $1,\eta^5$, with the positive continuation direction at the start since $i$ is fixed.

The path $bP^2$ advances through the four intervening half-turns to $\eta^5$. More explicitly $y$ first travels to $\eta$, turns and returns by the next reflected arc to $\eta^2$, and $x$ turns there. Repeating gives the turns at $\eta^3$ and $\eta^4$. Each positive loop in the base makes a positive half-turn in the local parameter of the covering curve. On this extended arc precisely $\eta^3,\eta^4$ are zeros of \eqref{w24:s155:eq:pol}. Each contributes $+\pi$ to the continued argument of $p$ in addition to the linear drift $8\theta$. To check this directly write
$e^{ik\theta}+e^{i\alpha}=2e^{i(k\theta+\alpha)/2}\cos((k\theta-\alpha)/2)$
between consecutive zeros and use the simple local parameter at each bypass. The argument of the continued square root ends at $20\pi/16+\pi$. Its square agrees with that of the transformed ratio, since $p$ is fixed. The sign on $V$ is therefore negative. The extra two cancels the initial difference modulo four.

For the inverse use \eqref{w24:s155:eq:coc}. Writing $B_a=(a^2-1)/12$, the coefficients for the product of slopes $a$ on the outside and $b$ on the inside are
\begin{align}
 R_1(gk)&=R_1(g)+a^3 R_1(k),\notag\\
 R_2(gk)&=R_2(g)+a^5 R_2(k)+a^3 B_a R_1(k).
                                                   \label{w24:s155:eq:cross5}
\end{align}
This follows by taking $[z^2]\Psi_a=a^2 B_a$. For $a=5$ the two odd powers agree modulo four, $B_a=2$ and the inverse first coefficient is odd. This gives the second difference.

For $-1$ the global complex conjugation fixes the chosen interval and has zero shear. Any other lift differs from it by an element of the global cyclotomic kernel. The proof of Theorem~\ref{w24:s155:th:cover} uses only cyclotomic coefficients and applies to that kernel as well. Corollary~\ref{w24:s155:cor:next} and Theorem~\ref{w24:s155:th:pathfour} show the two coefficients agree there modulo four. Use \eqref{w24:s155:eq:cross5} with $B_{-1}=0$. This argument makes no assumption that complex conjugation belongs to the local decomposition group.
\end{proof}

In Figure~\KLink{continuation} the difference between the final arguments is $\pi$. It accounts for a change of sign in the square root.
\paperfigure{10}{continuation}{The path test at five. Each bypassed simple zero adds half a unit of $\pi$ to the continued argument of the ratio. The two increments separate the endpoint from the dashed reference line.}

\begin{lemma}[The cyclic constant]\label{w24:s155:lem:D2}
For the second cyclic coefficient the constant Laurent term at $h=5$ is
\[
                         [u^0]D_{5,2}=1\bmod4 .
\]
At $h=-1$ both $D_{-1,1}$ and $D_{-1,2}$ vanish.
\end{lemma}
\begin{proof}
We compute the constant term of the derivative of the logarithmic primitive. The measure $\mu_2$ for degree two has generating series
\[
  F_2(V)=[z^2]\log L_h(V,z)
     =\frac{h^4 K(V^h)^2-K(V)^2}{2}
                          +h^2 B_h K(V^h).
\]
Here $B_h=(h^2-1)/12$ and $\mu_1$ denotes the measure of \S\ref{w24:s155:sec:factorial}. The exponential of the primitive is one at the point of differentiation, hence the coefficient is $D_{h,2}=\int_{a\ne0}a/(q^a-1)\,d\mu_2(a)$. Since $L_h$ is integral, $2\mu_2$ is integral. Both measures are symmetric. On the shell of multiples of $n=2^l$ the restriction of $\mu_2$ is the pushforward under multiplication by $n$ of
\begin{equation}\label{w24:s155:eq:restriction}
                  n^3\mu_2+(n^3-n)\mu_1/12.
\end{equation}
Indeed the root average of $K(V)^2$ is $n^3 K(V^n)^2+(n^3-n)K(V^n)/6$, by summing $\sum_{k\ge1}(k^3-k)V^k/6$ at zero as a rational identity. Combining with the first-degree root average gives \eqref{w24:s155:eq:restriction}.

For the odd shell, pair $a$ with $-a$ on the representatives $1+4\Z_2$. The constant term of $a(1+2/(q^a-1))$ is $a-(a-1)=1$ by binomial expansion. Thus the odd-shell constant is half its mass. Denote the odd-shell derivative functions by $D_j^\circ(q)$. From \eqref{w24:s155:eq:restriction} the $l$th shell contributes
\[
          n^4 D_2^\circ(q^n)
              +\frac{n^4-n^2}{12}D_1^\circ(q^n).
\]
For $l\ge2$ these vanish modulo four, since the odd-shell functions have denominators at most two and one respectively, before the substitution into the Laurent ring. For $l=1$ only $D_1^\circ(q^2)$ survives. Its constant is $\eta_h\bmod4$ by \eqref{w24:s155:eq:dpart}. In fact $2/(q^2-1)\equiv 2/u^2\bmod4$ and positive powers contribute no constant.

At five $\Psi_5(z)=25z+50z^2+35z^3+\cdots$. Since $L_h(1,z)=h^2 z/\Psi_h(z)$, the two masses on the whole space are $F_1(1)=-2$ and $F_2(1)=3/5$. The odd-shell constant of the second degree is
\[
       \tfrac12\big(-7F_2(1)-F_1(1)/2\big)=-8/5
\]
by subtracting the even restriction. Adding $\eta_5=1$ gives the claim. At $-1$ the regular factor $L_{-1}$ is one. The formula applies by continuity. In detail the coefficients of $2F_2$ vary continuously with the unit, the odd paired integrals do also by the argument of Remark~\ref{w24:s155:rem:cont}, and the bounds of \eqref{w24:s155:eq:restriction} after multiplication by the shell factor tend uniformly to zero $2$-adically. This gives continuity at every fixed Laurent precision for this coefficient.
\end{proof}

\begin{theorem}[Six letters for the full dyadic action]\label{w24:s155:th:full}
With the hypotheses and conventions of Theorem~\ref{w24:s155:th:kummer}, the first-tangent comparison modulo four extends to length six for the whole dyadic decomposition group. The comparison uses simultaneous loop reversal. The second scalar normalization then agrees as well.
\end{theorem}
\begin{proof}
Write $s'_j(g)$ for the shear coefficients after the Frobenius change $2(A_1 z+A_2 z^2)$ and before reversing the loops. In these coordinates the winding shear is
\[
     h^{-1}d_h(q,\psi_h(z))+
             2h^{-1} A(\psi_h(z))-2g A(z)\qquad\bmod(4,z^3)
\]
where $A(z)=A_1z+A_2z^2$. This is the row composition in \eqref{w24:s155:eq:row}. The prime square gives Frobenius invariance after the change, just as for \eqref{w24:s155:eq:delta}. Both coefficients are constants modulo four. To see this for the second one, its projection to $L_2$ is fixed by squaring and hence constant. After subtracting a constant lift the even part is fixed by squaring in $\mathcal F$, so is constant too. The matrix squares and composition used here hold for the positive unit windings by \cite[\involume{ch:compatibility}{\S16}]{w24:s153:K} and extend at this precision by the continuity in Lemma~\ref{w24:s155:lem:D2}.

Subtracting the two entries gives
\begin{equation}\label{w24:s155:eq:const5}
 h^5(s'_2-s'_1)=D_{h,2}-(B_h+h^2)D_{h,1}
              +2(1-\gamma_h)(\beta_1+e)\pmod4 .
\end{equation}
Indeed $A_2+A_1=\beta_1+e$ by the proof of Theorem~\ref{w24:s155:th:six}, with $e$ of positive order. The contribution of $B_h$ to the even changes vanishes since $B_h$ is even. We need only take constant Laurent terms on the right.

At $h=5$, $\gamma_5(t)=t/(1+u^3+u^4)$ over $\F_2$. In $\sum_{j=1}^6\gamma_5(t)^j$ the constant terms come from $j=3,6$ and cancel. At $h=-1$, $\gamma_{-1}(t)=t+1$ and all six constants sum to zero. Positive terms stay positive. Thus at five the right side is $1-(2+25)\cdot1=2\bmod4$ and at minus one it is zero. These are exactly the inverse path differences from Lemma~\ref{w24:s155:lem:path5}, unchanged by the simultaneous sign since they are even. The first entries already agree after the sign by Theorem~\ref{w24:s155:th:kummer}.

On $H$ we have Theorem~\ref{w24:s155:th:six}. Together with the two unit tests this suffices. In fact the closed subgroup generated by $-1,5$ in $\Z_2^\times$ is the whole group since $v_2(5^{2^j}-1)=j+2$ by successive squaring. The decomposition group maps onto the units by the Eisenstein cyclotomic extensions at two. Its kernel together with lifts of those two generators is therefore dense. Composition on both sides has the same inverse order, by the row rule for the cyclic comparison and by using $g^{-1}$ on the path side. Continuity gives equality throughout. Equivalently the second differences after matching the first coefficient form a continuous crossed homomorphism vanishing on the kernel and the generators. The last unknown entry before length seven has now been matched.
\end{proof}
%
\section{A square-class test in arbitrary length}\label{w24:s155:sec:cert}
For a fixed length the remaining kernel comparison at precision four can be decided by finite operations in a cyclotomic ring. We give the reduction and a certificate through length 31. Here the kernel is $H$ of \S\ref{w24:s155:sec:cover}. In particular this test by itself does not compare the two generators of the quotient.

\subsection{The additive side}
For $m\ge1$ let $P_m(t)\in\F_2[t]$ be the polynomial representative of $\beta_m$ modulo $a^2+a$, retaining a possible constant and only odd positive powers of $t=1/u$. It is obtained by deleting positive powers of $u$ and replacing $t^{2k}$ by $t^k$ repeatedly. The positive terms have already been solved by a convergent sum of squares. Uniqueness follows because a pole of $a$ gives an even leading pole of $a^2+a$, and a series without a pole gives zero constant there.

For the first index, Theorem~\ref{w24:s155:th:principal} gives six negative powers of $u$ and zero constant. In Figure~\KLink{as-parity} we collect the six powers by their odd parts.
\KDiagram{as-parity}{Reduction by $a^2+a$ in characteristic two. Each row is one equivalence class of powers. The middle row cancels and the other two rows leave $P_1(t)=t+t^5$.}

\begin{lemma}[An explicit cutoff]\label{w24:s155:lem:arbitrary}
In the calculation of $P_m$, write $n=2^l$, $Y=q^n$, $T=q^{2n}-1$ and
\[
       W_m(r)=\frac r m\binom{r+m-1}{2m-1}
              =\binom{r+m}{2m}+\binom{r+m-1}{2m}.
\]
For each shell use the same $c_j$ as in \eqref{w24:s155:eq:cut} and set $a_j(v)=W_m(nv)c_j(v)$. The nonpositive terms of $b_m$ are given modulo four by summing
\begin{equation}\label{w24:s155:eq:general}
          -T^{j-1}\nabla^k a_j(0)\frac{Y^k}{(1-Y)^{k+1}}
\end{equation}
in the finite ranges
\[
    2l<2+v_2\big(m(2m-1)!\big),\qquad
    0\le j<3m+28,\qquad 0\le k<2m+4(j+4)/3 .
\]
\end{lemma}
\begin{proof}
The coefficient of $Y^r$ in $K(Y)^m$ is $\binom{r+m-1}{2m-1}$. The logarithm supplies $1/m$ and differentiation $r$. This gives the multiplier and \eqref{w24:s155:eq:general} by the same shell expansion as in \S\ref{w24:s155:sec:factorial}. The binomial identity follows by writing the two terms against a common factorial. The numerator in the product formula for the binomial has a factor $r$, so the valuation of $W_m(2^l v)$ is at least $2l-v_2(m(2m-1)!)$ on odd $v$. This proves the shell bound. The integer-valued polynomial $W_m(nv)$ has degree $2m$ and increases the bound on the Newton degree by at most $2m$, as in Lemma~\ref{w24:s155:lem:second}. This gives the stated bound on $k$.

Modulo four, for $l\ge1$ one has $Y-1=u^n+2u^{n/2}$, and for $l=0$ one has $Y-1=u$. The same formula with $2n$ holds for $T$. In expanding both powers in \eqref{w24:s155:eq:general}, including negative powers, only one correction with coefficient two can survive in a product. Thus the Laurent order is at least $n(2j-4-k)$. For $j\ge3m+28$ this is positive throughout the allowed Newton range, as claimed.
\end{proof}

\subsection{The multiplicative side}
Take a power of two $n$ with $n>2(2m+1)$. In the cover of \S\ref{w24:s155:sec:cover} let $\eta=\zeta_{2n}$, $\pi=\eta-1$ and $\xi=\eta^2$. Enlarge $n$ if needed so $2s<n$ for $s=\lceil\deg(P_m)/2\rceil$, using $s=0$ for zero. Write $K_n=\Q_2(\eta)$, with $v(\pi)=1$ and $v(2)=n$. Define
\begin{align*}
 \mathcal S_m={}&\{\xi^j:[z^m]A_{-j}^2=1\}
       \ \cup\ \{\eta\xi^j:[z^m]zB_{-j}^2=1\},
            \qquad 0\le j<n ,\\
 Q_m={}&\prod_{c\in\mathcal S_m} (\eta-c)(1-c),\qquad
 D_m=1+4P_m(\pi^{-1}).
\end{align*}
For $D_m$ lift the binary coefficients to $0,1$. Neither $1$ nor $\eta$ belongs to the support for $m\ge1$ because $A_0=1$ and $B_0=0$.

\begin{theorem}[Kernel criterion]\label{w24:s155:th:criterion}
The two shear coefficients at $z^m$ on $H$ agree modulo four if and only if $Q_m D_m$ is a square in $\mathcal K=\Q_2(\mu_{2^\infty})$. Equivalently either $Q_m D_m$ or $\eta Q_m D_m$ is a square in $K_n$.
\end{theorem}
\begin{proof}
The path formula \eqref{w24:s155:eq:moment} is the character of a square root of $Q_m$ after division of the even entry by two. Replacing the denominators of the $k_c$ by numerators multiplies the product by a square.

On the cyclic side, solve $\alpha^2+\alpha=P_m(1/u)$ and add the already removed Laurent correction in $L_2$. The latter is fixed by $H$. Repeat Lemma~\ref{w24:s155:lem:lift} with $u^s\alpha$ in place of $u^3\alpha$. The integral equation has right side $u^{2s}P_m(1/u)$. At the chosen level the difference of the two roots has valuation $s$ and $2s<n$. Thus the same construction separates the two classes and makes compatible lifts. In the case $s=0$ this is just a separable constant equation. At level $\eta$ take
\[
                     y=(\sqrt{D_m}-1)/2 .
\]
It satisfies the required quadratic exactly. The action on the two classes for an element of $H$ is the sign on $\sqrt{D_m}$, by subtracting the two lifted roots, as in Corollary~\ref{w24:s155:cor:kernel}. This proves the square-class criterion since a square root fixed by $H$ belongs to $\mathcal K$. Finally each higher cyclotomic extension of $K_n$ in this tower has cyclic Galois group by the unit filtration, with unique quadratic step $K_n(\sqrt\eta)$. An element of $K_n$ acquiring a square root there is a square or $\eta$ times a square already in $K_n$, by expanding the square of $a+b\sqrt\eta$.
\end{proof}

\subsection{A finite certificate}
We give the complete compressed witnesses for $n=64$. Put
\[
      A_m^*=\pi^{2s}D_m Q_m,\qquad d_m=v(A_m^*).
\]
In the table $I_m$ lists the exponents occurring in $P_m$, and a hexadecimal integer encodes a polynomial $R_m$ in $\pi$ by its binary digits, least significant first. In particular a final digit $1$ specifies $R_m\equiv 1\bmod \pi^4$.
%
\[
\begin{array}{r l r l}
\toprule
 m&I_m&d_m&R_m\ \text{(hexadecimal)}\\\midrule
1&1,5&102&\mathrm{C841100001010001}\\
2&1,5&134&\mathrm{9851110101000101}\\
3&3,9&90&\mathrm{F4C1501110010101}\\
4&1,5&166&\mathrm{C940110100010001}\\
5&11,13&62&\mathrm{A929444111111101}\\
6&3,9&106&\mathrm{3D84500101110011}\\
7&5,17&90&\mathrm{1C5DC00550110011}\\
8&1,5&198&\mathrm{9950010100010101}\\
9&7,9,11,17,19,21&70&\mathrm{BD88AD1015401101}\\
10&11,13&78&\mathrm{97FD505111101011}\\
11&1,3,5,7,13,17,21,25&66&\mathrm{5F2D81D441144111}\\
12&3,9&122&\mathrm{A0C1500111101101}\\
13&1,5,7,11,13,17,21,23,27,29&54&\mathrm{1100AAA955555551}\\
14&5,17&98&\mathrm{E946C00110050005}\\
15&9,33&102&\mathrm{42878003C0050005}\\
\bottomrule
\end{array}
\]

\begin{proposition}[Finite verification]\label{w24:s155:prop:31}
For the displayed fifteen cases the $d_m$ are even and
\[
                  v(A_m^*-\pi^{d_m}R_m^2)\ge d_m+129.
\]
Consequently the path and cyclic shears agree on $H$ through length 31 modulo four.
\end{proposition}
\begin{proof}
We describe the finite verification so that no search for square roots is needed in replaying the certificate. Calculate the exponent lists by Lemma~\ref{w24:s155:lem:arbitrary}, halve the even coefficients and reduce the powers by the additive relation. To compute $Q_m$ start with $(A_0,B_0)=(1,0)$ and iterate
\[
              (A,B)\longmapsto(A+zB,A+(1+z)B)
\]
over $\F_2$ for the successive negative powers. Select the factors by the indicated coefficients. In the integral calculation reduce powers of $\pi$ by $(1+\pi)^{64}+1=0$ after each product. For a remainder $\sum_{j<64}a_j\pi^j$ the order is $\min_j(64v_2(a_j)+j)$. Applying this rule to the two displayed expressions gives the recorded orders and the asserted lower bounds. The included verifier also computes the support by a binomial expansion of the trace recurrence and checks the undivided residues in the $\pi$ basis separately from the search in the $\eta$ basis.

After division by $\pi^{d_m}$ the approximate square root is a unit with error of valuation strictly greater than $2v(2)$. For clarity, Newton correction $x\mapsto x+(a-x^2)/(2x)$ replaces an error of valuation $b>128$ by one of valuation $2b-128>b$ and preserves the unit. Completeness gives an exact square root. Apply Theorem~\ref{w24:s155:th:criterion} at the fifteen odd weights $2m+1$. This is a finite certificate. The argument gives no bound on the word length after which further tests would be redundant.
\end{proof}
%
\section{Doubling the index}\label{w24:s155:sec:double}
The tables in \S\ref{w24:s155:sec:cert} suggest that the repeated even indices have a common explanation. We prove this directly on both sides. In this section the indices are those of $z$, so that index $m$ contributes a shear in word length $2m+1$.

\begin{theorem}[Distribution for the two products]\label{w24:s155:th:dist}
For $d=d_F$ or $d=d_h$ with $h$ odd positive, in the completed Laurent coefficient ring,
\begin{equation}\label{w24:s155:eq:distribution}
 2\varphi d(z^2+4z)=d(z)+d(-4-z)-d(-4).
\end{equation}
Here $\varphi$ acts on $q$ alone. Consequently for $m\ge1$
\begin{align}
             \beta_{2m}&=\beta_m^2,\label{w24:s155:eq:betasq}\\
             D_{h,2m}&=\varphi D_{h,m}+2\bar D_{h,2m+1}\pmod4 .
                                                        \label{w24:s155:eq:Ddist}
\end{align}
We use $2\bar x$ for twice any lift of a residue modulo two.
\end{theorem}
\begin{proof}
Put $J(V,z)=1-zK(V)$. From $\Delta(V^2)=\Delta(V)(4+\Delta(V))$ we obtain
\[
 J(V^2,\Psi_2(z))=\frac{J(V,z)J(V,-4-z)}{J(V,-4)}.
\]
The same equation holds for $L_h$. Indeed $\Psi_h(-4-z)=-4-\Psi_h(z)$, by replacing $T$ by $-T$ for odd $h$, and $\Psi_h$ commutes with $\Psi_2$. Apply the equation to each factor before taking the product. For the regular quotient at $V=1$ use the cancelled identity. The evaluations at $-4$ are units since each series has constant one and integral coefficients.

Write the finite product in either case as $1+w d_N$ with $w=q^N-1$ or $q^{2N}-1$, respectively. The product on the left is $1+w(2+w)\varphi d_N(\Psi_2(z))$. Multiply through by $1+w d_N(-4)$, subtract one and cancel $w$ on the completed puncture. At any fixed precision $2^b$ each coefficient after translating by $-4$ uses only finitely many original coefficients, since $4$ is nilpotent there. The $d_N$ converge coefficientwise at that precision by the input in \S\ref{w24:s155:sec:pair}. Products with a remaining $w$ tend to zero in Laurent order, as the finitely many convergent coefficients are bounded below in order. This proves \eqref{w24:s155:eq:distribution}.

Take the coefficient of $z^{2m}$ modulo eight. On the left a nonleading choice from $(z^2+4z)^k$ needs at least two factors of $4z$. On the right only $k=2m,2m+1$ contribute. Thus
\[
    2\varphi d_m=2d_{2m}-4(2m+1)d_{2m+1}\pmod8 .
\]
Divide by two and use the evenness of all prime coefficients, then divide the prime identity once more. This proves both assertions. In particular the positive remainder allowed by Lemma~\ref{w24:s155:lem:second} vanishes.
\end{proof}

\subsection{The forward shear}
Choose $A=\sum_{j\ge1}A_jz^j$ with $A_j^2+A_j=\beta_j$ over $\mathcal F$, using \S\ref{w24:s155:sec:cert}. Any two choices differ by a series over $\F_2$ with zero constant term. For $h=\chi(g)$ write
\begin{equation}\label{w24:s155:eq:forward}
 C_g(z)=d_h(q,z)+2\big(A(z)-(gA)(\bar\Psi_h(z))\big)\pmod4 .
\end{equation}
This is the forward coefficient. Indeed the shear before reversal in the inverse convention is $h^{-1}C_g(\psi_h(z))$ since $2h=2\bmod4$. The path shear in the inverse convention is $-h^{-1}r_g(\psi_h(z))$. Thus the desired comparison after reversal is precisely $C_g=r_g$.

\begin{lemma}\label{w24:s155:lem:forward}
Each $C_g$ belongs to $z(\Z/4)[[z]]$. It is continuous coefficientwise, satisfies the cocycle \eqref{w24:s155:eq:coc}, and has the same reduction modulo two as $r_g$. For choices satisfying $A_{2m}=A_m^2$ and every $m\ge1$,
\begin{equation}\label{w24:s155:eq:forward2}
                C_{g,2m}=C_{g,m}+2\bar r_{g,2m+1}\pmod4 .
\end{equation}
A second subscript denotes coefficient extraction. The formula holds for arbitrary choices when $m$ is a power of two or $h=\pm1$.
\end{lemma}
\begin{proof}
We detail the continuity used to pass from integral windings to units. In any fixed degree the measure of $[z^j]\log L_h$ has a denominator bounded independently of $h$ by the logarithm expansion. The restricted mass estimate of \cite[\involume{ch:unitpowers}{\S14}]{w24:s153:K} is uniform in odd $h$ at that degree. Indeed in its expansion in the logarithmic derivatives of $1/(V-1)$ the multipliers are fixed rationals times coefficients of $\Psi_h^i$ for $i\le j$. They have bounded denominators. Cancellation of the principal parts uses a unit $h$ and leaves only powers of the unit series $[h]_V$ in the denominator after fixed constants are cleared. The same bound therefore holds in the averaging proof there. Only finitely many shells contribute at fixed precision, uniformly in $h$. On those shells the argument of Remark~\ref{w24:s155:rem:cont} applies with the same fixed clearing denominator. This gives continuity at every Laurent precision and extends the two squares of \cite[\involume{ch:compatibility}{\S16}]{w24:s153:K} by density. The action on a fixed element of $\mathcal F$ is continuous for its valuation since each component of an integral sequence has open stabilizer.

In the notation of \S\ref{w24:s155:sec:match}, the two squares read
\[
 d_{hj}=d_h+h(\gamma_h d_j)(\Psi_h),\qquad
 \varphi d_h-d_h=h(\gamma_h d_F)(\Psi_h)-d_F .
\]
The second identity and the equations of $A$ give $\varphi C_g=C_g$. Its reduction is the constant series in $u$ given by Theorem~\ref{w24:s155:th:pair}. Subtracting a constant lift leaves twice a series fixed by squaring, hence each remaining coefficient lies in twice $\F_2$. These constants depend continuously on $g$. More explicitly, after the constant lift has been removed locally, division of the even Laurent part by two is continuous into $L_2$ and the resulting sum in $\mathcal F$ is valued in the discrete subset $\F_2$. The first square and substitution prove the cocycle, since $g$ acts trivially on the resulting constants. The mod-two identification follows from \eqref{w24:s155:eq:agreement} by composition with $\Psi_h$ and continuity.

By \eqref{w24:s155:eq:betasq} we may first choose $A_{2m}=A_m^2$. The series $\bar\Psi_h$ has only odd powers by the reflection identity used above, first for odd integers and then for units. Hence the even part of $(gA)(\bar\Psi_h)$ is its square. Applying \eqref{w24:s155:eq:Ddist} in \eqref{w24:s155:eq:forward} now gives \eqref{w24:s155:eq:forward2} for these choices. For other choices the difference divided by two is $B+B(\bar\Psi_h)$ for $B\in z\F_2[[z]]$. In general this difference need not satisfy the doubling recursion. We therefore use \eqref{w24:s155:eq:forward2} for the coherent choices $A_{2m}=A_m^2$ only. For arbitrary choices it still holds on $H$ and at slope $-1$, where $\bar\Psi_h=z$, and at $m$ a power of two for all $g$. Indeed substitution by an odd series of leading coefficient one preserves each coefficient of index a power of two. To see this, write the input exponent as $2^e b$ with $b$ odd. All the exponents in its image have the same $2$-adic valuation $e$, and the lowest is the input exponent itself.
\end{proof}

\subsection{Pairing the path factors}
\begin{proposition}\label{w24:s155:prop:evenH}
For $g\in H$ and all $m\ge1$ one has $R_{2m}(g)=R_m(g)\bmod4$. The same assertion holds for every lift of $-1$.
\end{proposition}
\begin{proof}
We compare the formula \eqref{w24:s155:eq:moment} at levels $n$ and $2n$, choosing $n$ sufficiently large for both truncations. Work modulo squares in $\mathcal K$ and put $v=\zeta_{4n}$, so every root of unity occurring as a factor is a square there. Write $[j]$ for the class of $1-v^j$ when $j$ is nonzero modulo $4n$. Thus $[-j]=[j]$. At level $n$ a selected factor with puncture $v^a$ contributes $[a-2]/[a]$. At level $2n$ it contributes $[a-1]/[a]$.

For the row of $\bar P^{-i}$ write $(A_{-i},B_{-i})$. Its lower left entry is $z B_{-i}$, and $B_i=B_{-i}$ in characteristic two. Squaring and then multiplying by $\bar P^{-1}$ give
\[
 A_{-2i}=A_{-i}^2+zB_{-i}^2,\qquad
 A_{-2i-1}=A_i^2+zB_{-i}^2 .
\]
Indeed $B_{-2i}=zB_{-i}^2$ and $A_i=A_{-i}+zB_{-i}$. In applying these formulas we may reduce indices modulo the respective periods because the chosen powers of $P$ are trivial through the required degrees.

If $m$ is even, select $i$ by $[z^{m/2}]A_{-i}=1$ at level $n$. The doubled test selects $2i,1-2i$ at level $2n$. Their combined contribution is
\[
           \frac{[4i-1][1-4i]}{[4i][2-4i]}
                          =\frac{[4i-2]}{[4i]},
\]
as required. If $m$ is odd, select $i$ by $[z^{(m-1)/2}] B_{-i}=1$. The doubled test now selects $2i,2i+1$. Their contribution is
\[
            \frac{[4i-1][4i+1]}{[4i][4i+2]} .
\]
Over all selected $i$ the numerators multiply to a square by the permutation $i\mapsto-i$. The remaining class is the product of $[4i]/[4i+2]$, again the original one. There are no zero factors since the index $i=0$ is never selected.

The same argument works for the global cyclotomic kernel, over the corresponding union of cyclotomic fields. Complex conjugation fixes the interval. Factoring a lift of $-1$ by that conjugation and using the cocycle gives the last assertion, as in Lemma~\ref{w24:s155:lem:path5}.
\end{proof}
%
\section{The powers of two and the choice of solutions}\label{w24:s155:sec:powers}
The unit test at five admits a uniform calculation at the indices left unchanged by varying the solutions. The signs in this calculation come from real continuation on the dihedral cover.

\begin{theorem}\label{w24:s155:th:powers}
For every $m=2^e$ with $e\ge0$, every $g$ in the dyadic decomposition group and every choice of the $A_j$,
\[
                            C_{g,m}=R_m(g)\pmod4 .
\]
\end{theorem}
\begin{proof}
For $m=1$ this is Theorem~\ref{w24:s155:th:kummer} in the forward convention. On the kernel and at slope $-1$ the conclusion follows for all these indices by Lemma~\ref{w24:s155:lem:forward} and Proposition~\ref{w24:s155:prop:evenH}, since $\bar r_g=0$ there. At slope five the case $m=2$ was proved in \S\ref{w24:s155:sec:units}. We shall compute the differences from that case.

\subsection*{The selected circles}
Fix $g$ of slope five. Let $m=2^e\ge2$. Choose the same sufficiently large power of two $n$ for indices $m$ and $2$ in the cover \eqref{w24:s155:eq:cover}. Put $V=P^{-2}f_g=I+2U$ as in Lemma~\ref{w24:s155:lem:path5} and write
\[
               r^*=\frac{2+z}{1+3z+z^2},\qquad
               s=\bar r^*=\frac z{1+z+z^2}.
\]
Multiplication of the first row of $P^2$ by $I+2U$ shows
\[
                r_g=r^*+2(U_{12}+s^2 U_{21})\pmod4 .
\]
Here we have used equality of the two diagonal entries of $U$ modulo two. In the expression in parentheses, the contribution of a peripheral circle at $\xi^j$ is
\[
          (A_{-j}+s z B_{-j})^2=(A_{2-j}/A_2)^2
\]
in the notation for matrix powers in \S\ref{w24:s155:sec:dihedral}. The letters $A_k$ in this computation refer to matrix entries alone. The contribution at $\eta\xi^j$ is $z$ times a square, and gives no even index. These statements follow by conjugating $X,Y$ as in the proof of Theorem~\ref{w24:s155:th:cover}.

By the explicit formula for the row of $\bar P^k$,
\[
     \frac{A_{2-j}}{A_2}(\Delta(T))
       =\frac{T^{5-j}+T^j}{T^5+1}
       =A_{-j/5}(\Delta(T^5)).
\]
The index $m/2$ is a power of two, so substitution by $\bar\Psi_5$ leaves that coefficient unchanged. For nonnegative integers $i$,
\[
       [z^r]A_{-i}=\binom{i+r-1}{2r}\bmod2\qquad(r\ge1).
\]
Indeed the two initial rows at $i=0,1$ have constant entry one, and two applications of Pascal's rule give the trace recurrence $A_{-i-2}=z A_{-i-1}+A_{-i}$ modulo two. At $r=m/2$ the indicated bit is one exactly on
\[
             J_m=\{m/2+1,\ldots,3m/2\}\pmod{2m}.
\]
This follows by taking the coefficient of $X^m$ in $(1+X)^{i+m/2-1}$ over $\F_2$. It extends by continuity to $i\in\Z_2$. Thus the selected circles are precisely $j\in5J_m\bmod 2m$. In particular neither endpoint is a selected puncture.

\subsection*{The ratios on the two arcs}
Put $w=\zeta_{4m}$ with positive orientation. The polynomial for these circles and its inverse Galois transform are
\[
      p_m(v)=\prod_{j\in J_m}(v^{n/(2m)}-w^{10j}),\qquad
      g^{-1}p_m(v)=\prod_{j\in J_m}(v^{n/(2m)}-w^{2j}).
\]
We use the ratio $p_m/p_2$ to compare the two coefficients. Taking the quotient adds the two signs in $\F_2$. Its square-root transport along $g(b)$ is the transform by $g$ of the chosen transport along $b$ for $(g^{-1}p_m)/(g^{-1}p_2)$. The ratio of endpoint values for $g^{-1}p_m$ along $b$ is
\[
    K_m=\prod_{j\in J_m}\frac{w-w^{2j}}{1-w^{2j}}
       =(1+i)B_m^2,\qquad
    B_m=\frac{\displaystyle\prod_{\substack{m<r<2m\\r\ {\rm odd}}}
                                  \sin(\pi r/(4m))}
                 {\displaystyle\prod_{\substack{m<r<2m\\r\ {\rm even}}}
                                  \sin(\pi r/(4m))}.
\]
For this identity use the representatives displayed for $J_m$. Each quotient has phase $\pi/(4m)$ and sine ratio at indices $2j-1,2j$. Pair the indices $r,4m-r$. In the denominator the unpaired indices $2m,3m$ give $1,1/\sqrt2$. This proves the formula.

No zeros occur along the interior of $b$. Each polynomial has degree $n/2$ with all roots on the unit circle, and its argument on a root-free arc varies by $n/4$ times the change of angle, by factoring each difference of unit vectors. The phases therefore cancel in the quotient. The square-root transport for the quotient on $b$ is the positive number $B_m/B_2$. This expression is cyclotomic, since its sines use $8m$th roots of unity. As $g$ fixes $i$ it replaces each angle by five times the angle. Negative sines correspond to $m<r<8m/5$ in the displayed products. The sign of $g(B_m)$ is consequently $(-1)^{\lfloor 3m/5\rfloor}$, including the signs from the denominator.

On $bP^2$ the arc extends to $\eta^5$ with the half-turns described in Lemma~\ref{w24:s155:lem:path5}. Each $p_m$ meets exactly one zero among $\eta^2,\eta^4$. Indeed exactly one of $1,2$ belongs to $5J_m\bmod 2m$. For $m=2,4$ this follows by listing the residues. For $m\ge8$, solve $5j=k+2ma$ with $k=1,2$ and $1\le a\le4$. The two values of $a$ are related by doubling modulo five, so precisely one lies in $\{2,3\}$. Since $j/(2m)=a/5+k/(10m)$ and $k/(10m)<1/20$, these are exactly the solutions in $J_m$. Each zero gives the same positive half-turn and the linear drifts agree. Hence the continued square root of the quotient on $bP^2$ ends with positive ratio. The two transport ratios square to the same value. Comparing them computes the sign on $(bP^2)^{-1}g(b)$.

The coefficients of $r^*$ in indices $m=2^e\ge2$ are all one modulo four. Indeed the recurrence $a_{j+2}=-3a_{j+1}-a_j$ starting with $2,-5$ has period six modulo four with residues $2,3,1,2,1,3$. The sign calculation thus proves
\begin{equation}\label{w24:s155:eq:signs}
 R_m(g)-R_2(g)=2\big(\lfloor 3m/5\rfloor+1\big)\pmod4 .
\end{equation}
For example the selected sets at $m=4,8$ are $\{1,4,6,7\}$ and $\{2,3,7,8,9,12,13,14\}$, respectively. Both give a difference of two.

\subsection*{Comparison and propagation}
For $m=2^e\ge2$, subtract \eqref{w24:s155:eq:signs} at $m$ from the same formula at $2m$. The parity of the difference depends only on $m\bmod10$. In the order of the successive powers of two it is
\[
\begin{array}{c|rrrr}
m\bmod 10&2&4&8&6\\\hline
\lfloor6m/5\rfloor-\lfloor3m/5\rfloor\bmod2&1&0&1&0
\end{array}
\]
Equivalently this parity is $[z^{2m+1}]s$, since $s=(z+z^2)/(1+z^3)$ and the powers of two alternate modulo three. Thus $R_{2m}(g)-R_m(g)=2\bar r_{g,2m+1}$, precisely \eqref{w24:s155:eq:forward2}. This proves equality at slope five.

Finally $E_g=(C_g-r_g)/2\bmod2$ is well-defined by Lemma~\ref{w24:s155:lem:forward}. The cocycle gives
\begin{equation}\label{w24:s155:eq:diff}
                    E_{gk}=E_g+E_k(\bar\Psi_{\chi(g)}).
\end{equation}
Each coefficient at a power of two is therefore an additive character by the substitution observation in that lemma. It vanishes on $H$ and at lifts of $5,-1$, and vanishes everywhere by continuity. This finishes the proof.
\end{proof}
%
\section{From the kernel to the full group}\label{w24:s155:sec:extend}
For a choice of $A$ write $E_g$ as in \eqref{w24:s155:eq:diff}. Only its restriction to $H$ and its values over $-1$ will be needed after a single change of constants.

\begin{lemma}\label{w24:s155:lem:solve}
On $z\F_2[[z]]$ the operator $B\mapsto B+B(\bar\Psi_5)$ is injective. Its image consists exactly of the series vanishing in all indices $2^e$, $e\ge0$.
\end{lemma}
\begin{proof}
For $j=2^e b$ with $b$ odd, the image of $z^j$ starts in degree
\[
                   \lambda(j)=2^e(b+2)
\]
with leading coefficient one. Indeed $\bar\Psi_5=z(1+z^2+z^4)$ and the coefficient of $z^2$ in $(1+z^2+z^4)^b$ is one. The indices $\lambda(j)$ are distinct and cover exactly the positive integers other than powers of two. The entire image has zero coefficients at powers of two by Lemma~\ref{w24:s155:lem:forward}. If a series in the source is nonzero, the least $\lambda(j)$ of its supported indices survives. Conversely solve for the input coefficient indexed by $j$ at step $\lambda(j)$, cancelling the current discrepancy there. Each step changes only the current coefficient and possibly those of higher degree. This converges coefficientwise and proves the assertion.
\end{proof}

For instance $4$ first affects $12$, and $12$ first affects $20$. Both moves stay in the row $e=2$ of Figure~\KLink{doubling}.
\paperfigure{11}{doubling}{The first exponent affected by adding a monomial of degree $j$. Each row fixes the power of two dividing $j$. The initial diamonds have no incoming arrow.}

\begin{theorem}[Propagation with two spare indices]\label{w24:s155:th:propagate}
Suppose the kernel criterion of Theorem~\ref{w24:s155:th:criterion} holds at every odd index $m\le M$, where $M\ge3$ is odd. There is a single choice of the Frobenius solutions for which the full comparison modulo four holds through index $M-1$, hence through word length $2M$. If the criterion holds at every positive odd index, there is a unique choice giving the full comparison in every length.
\end{theorem}
\begin{proof}
Fix a lift of five. By Theorem~\ref{w24:s155:th:powers} its discrepancy has zero coefficients at powers of two. By Lemma~\ref{w24:s155:lem:solve} there is a unique $B$ killing this discrepancy in all indices. Replace $A$ by $A+B$. This does not affect the equations for $A$, the kernel values, or the values over $-1$. We do not impose the additional condition $A_{2m}=A_m^2$ on this new choice.

On $H$ the discrepancies at indices $2m,m$ coincide by Lemma~\ref{w24:s155:lem:forward} and Proposition~\ref{w24:s155:prop:evenH}. They thus vanish through $M$, and also at $M+1$ since this is even. In these degrees \eqref{w24:s155:eq:diff} descends to the abelian group of units. Let $J$ denote the discrepancy at a lift of $-1$. Commutation gives
\[
                     J(\bar\Psi_5)=J\pmod{z^{M+2}}.
\]
Moreover $J_{2m}=J_m$ in every degree, by the same doubling assertions at $-1$. If $J$ has a first nonzero coefficient of index $k\le M-1$, then $k$ is odd. Its contribution to the difference of the last two series begins at $k+2\le M+1$. Every index larger than $k$ contributes only in higher degrees, by the formula for $\lambda$. This is impossible. Hence $J$ vanishes through $M-1$. The kernel and the two generators suffice by continuity. The choices were made once using the lift of five. With the hypothesis in all degrees this proves existence in the limit, and the injectivity in Lemma~\ref{w24:s155:lem:solve} proves uniqueness.
\end{proof}

\subsection{The second certificate}
We apply the same computation as in Proposition~\ref{w24:s155:prop:31} with $n=128$, $\eta=\zeta_{256}$, for indices $16$ through $24$. The two tables use the same order of rows.
%
{\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{r l r}
\toprule
m&I_m&d_m\\\midrule
16&1,5&454\\
17&3,5,11,13,21,23,25,27,29,33,35,37&134\\
18&7,9,11,17,19,21&150\\
19&1,7,11,13,21,23,27,29,37,41&122\\
20&11,13&174\\
21&3,5,13,15,19,21,23,33,35,39,43,45&94\\
22&1,3,5,7,13,17,21,25&122\\
23&3,5,7,17,19,33,41,49&122\\
24&3,9&266\\
\bottomrule
\end{array}
\quad
\begin{array}{r}
\toprule
R_m\ \mathrm{(hexadecimal)}\\\midrule
\mathrm{C8510100010100000000000000000001}\\
\mathrm{9B2CA6FDBC4140005441100001010001}\\
\mathrm{A34CAC54145001000101110101000101}\\
\mathrm{B4437BF09DC100111001501110010101}\\
\mathrm{14690551010001010100000000010001}\\
\mathrm{8872492D1A7944411015444111111101}\\
\mathrm{8A0500C1155451110011001001110011}\\
\mathrm{987100855CDDC0145011001450110011}\\
\mathrm{E4D15111101110101100100101010101}\\
\bottomrule
\end{array}
\]
}

\Needspace{6\baselineskip}
\begin{corollary}[Finite range for the full comparison]\label{w24:s155:cor:range}
On the kernel the two shear coefficients agree modulo four at every index whose odd part is at most $23$. For the full dyadic decomposition group, a common choice of solutions gives the first-tangent comparison modulo four through word length $46$.
\end{corollary}
\begin{proof}
Use \eqref{w24:s155:eq:general} and the two recurrences of \S\ref{w24:s155:sec:cert} for the extra rows, now reducing by $(1+\pi)^{128}+1$ and taking the minimum of $128v_2(a_j)+j$. The finite certificate gives
\[
                   v(A_m^*-\pi^{d_m}R_m^2)\ge d_m+257
\]
with the listed even $d_m$. The same Newton correction now applies at $v(2)=128$. This checks the criterion through $24$ together with Proposition~\ref{w24:s155:prop:31}. The two doubling identities on $H$ extend the result to all indices with the indicated odd part. Taking $M=23$ in Theorem~\ref{w24:s155:th:propagate} proves the second conclusion. The last shear included is $z^{22}$, of weight $45$. Weight $46$ adds no further shear.
\end{proof}

Figure~\KLink{certificates} displays the binary digits of the witnesses in both tables. Row $16$ is the first to use the larger field.
\paperfigure{12}{certificates}{The finite calculation through length $46$. Each mark gives a nonzero bit of a root polynomial. The proof in \S\ref{w24:s155:sec:status} works independently of this table.}

\begin{example}[The first change of solution]
For a lift of five the coefficient at $z^3$ can be toggled by adding $z$ to $A$ since $\bar\Psi_5+z=z^3+z^5$. The same change cannot toggle $z^4$. More generally a prescription at $z^{12}$ is first corrected using $z^4$. Only the detected coefficients are fixed at finite length.
\end{example}
%
\section{The square classes in every odd index}\label{w24:s155:sec:status}

\subsection{The comparison to be proved}
Write $m=2r+1\ge1$. At a level as in \S\ref{w24:s155:sec:cert}, put
\[
 I=\{0\le j<n:[z^r]B_{-j}=1\},\qquad
 D_m=1+4P_m((\eta-1)^{-1}).
\]
We use $\sim$ for equality modulo squares in $\mathcal K$. The identity is
\begin{equation}\label{w24:s155:eq:last}
       \prod_{j\in I}(1-\eta^{2j+1})\ \sim\ D_m .
\end{equation}
Indeed $Q_m$ contains only the second kind of puncture in odd degree. The omitted factors are roots of unity and the product of $1-\xi^j$ over $I$. This product pairs under $j\mapsto-j$ up to roots of unity. Index zero is absent, and $n/2$ is absent because $\bar P^{n/2}-I$ has order at least $n/2$ in word length, greater than $2r+1$. The roots of unity become squares in the tower.

\begin{theorem}[Uniform square classes]\label{w24:s155:th:uniform}
Identity \eqref{w24:s155:eq:last} holds for every positive odd $m$, at every level allowed in Theorem~\ref{w24:s155:th:criterion}. In particular the kernel criterion holds in every degree.
\end{theorem}

We prove this without interpolation from the two tables. We first separate the odd modes into opposite residue classes. On the additive side the two sums in a pair agree \emph{before} division by two. On the multiplicative side inversion combines the two adjacent bits of a single row. A local square calculation will identify the resulting individual factors.

\subsection{The common weights}
Fix a power of two $N>4m$, $N\ge8$. In the proof we may use $n=2N$, so that $\eta$ has order $4N$. The required pole bound at this level will follow from the calculation. Write $\rho=\eta^4$ and, for $0<a<N/2$ odd, put
\[
 w_a=W_m(a)\bmod2,\quad x_a=q^a,\quad
 f_a(u)=\frac{x_a}{(x_a-1)^2u^N}+\frac{x_a^3}{(x_a-1)^4}
                  \quad\text{in }\F_2((u)).
\]
Here $W_m$ is the integer-valued polynomial of Lemma~\ref{w24:s155:lem:arbitrary}. We always sum or multiply over these odd representatives unless a different range is indicated.

\begin{lemma}\label{w24:s155:lem:weights}
The polynomial $W_m$ is even as a function of its argument, periodic modulo four with period $N$, and zero modulo four on the even integers. For $e_j=[z^r]B_{-j}$, the sequence $e$ is periodic with period $N/2$, satisfies $e_{-j}=e_j$, and
\[
                 w_{2j+1}=e_j+e_{j+1}\quad\text{in }\F_2 .
\]
Here we extend the notation for $w$ periodically to all odd arguments. Consequently
\begin{equation}\label{w24:s155:eq:pathfold}
          \prod_{j\in I}(1-\eta^{2j+1})
              \ \sim\ \prod_{a:w_a=1}(1-\rho^a).
\end{equation}
\end{lemma}
\begin{proof}
The product formula for $W_m(v)$ has numerator $v^2\prod_{i=1}^{m-1}(v^2-i^2)$ and denominator $m(2m-1)!$. For $1\le k\le2m$ the identity
$\binom Nk=(N/k)\binom{N-1}{k-1}$ gives divisibility by four since $k<N/2$. Apply Vandermonde's identity to the two binomials defining $W_m$. At even positive $v$ the top $v+m-1$ is even and the bottom $2m-1$ is odd, so the binomial is even. The factor $v/m$ supplies another two. Periodicity covers all integers.

The recurrence for $B_{-j}$ has initial entries $0,1$ and next entry $zB_{-j}+B_{1-j}$ over $\F_2$. Reversal and the period assertion follow from $B_{-j}=B_j$ and $\bar P^{N/2}=I+(\bar P-I)^{N/2}$, using the word length $2r+1<N/2$. For $j\ge0$ the generating function
\[
              \sum_{j\ge0} B_{-j} v^j=\frac{v}{1+zv+v^2}
\]
gives $e_j=\binom{(j+r-1)/2}{r}$ if $j+r$ is odd and $e_j=0$ otherwise, with a binomial below range taken as zero. On the other hand, taking the odd coefficient in $(1+v)^{2(j+r)+1}$ gives
\[
 W_m(2j+1)\equiv\binom{2(j+r)+1}{4r+1}
                  \equiv\binom{j+r}{2r}
                  \equiv\binom{\lfloor(j+r)/2\rfloor}{r}\pmod2 .
\]
According to the parity of $j+r$, this is exactly the non-forced term of $e_j+e_{j+1}$.

For a fixed $j$ modulo $N/2$, the four lifts to indices modulo $2N$ give a product $1-\rho^{2j+1}$ by the four linear factors of $1-X^4$. In the resulting product pair the exponents $a=2j+1$ and $N-a$. The second bit is $e_{-j-1}=e_{j+1}$. The factors differ by a root of unity, so the pair contributes precisely the asserted parity.
\end{proof}

At $m=3$ we have $r=1$. Only exponents $5$ and $13$ have a nonzero bit before pairing in Figure~\KLink{fold}. Inversion replaces $13$ by $3$ in the resulting square class.
\paperfigure{13}{fold}{Folding the path product at $m=3$. The top row gives $e_j$ at exponent $2j+1$. We add opposite bits modulo two. Only representatives $3,5$ survive. The final line gives their square class after the local calculation below.}

\subsection{Summing one progression}
We record the summation convention in detail. Work modulo four, with $t=1+T$ temporarily independent of $q$. For odd $a$, $0<a<N$, set
\[
 F_a(Q,t)=\sum_{k\ge0}\frac{Q^{a+Nk}}{1-t^{a+Nk}}.
\]
Expand first as a Laurent series in $T$ beginning in degree $-1$. Each coefficient in $k$ is summed as a rational generating function in $Q^N$, with the factor $Q^a$ retained. Only then do we set $Q=q$, $t=q^2$. In particular we give no ordinary convergence meaning to a geometric series on the unit circle.

\begin{lemma}[Reflection before halving]\label{w24:s155:lem:reflectsum}
These specializations converge coefficientwise in $L_4$. They satisfy
\begin{equation}\label{w24:s155:eq:pairF}
 F_{N-a}(q,q^2)=F_a(q,q^2),\qquad
                 b_m=2\sum_a W_m(a) F_a(q,q^2).
\end{equation}
\end{lemma}
\begin{proof}
Here is a convergent expansion that also justifies the substitutions in the reflection. Let $s=t^N-1$, $X=Q^N$, and
\[
 H_{d,j}(k)=[s^d]\big((1+s)^k-1\big)^j,\qquad
 G_{d,j}(X)=\sum_{k\ge0} H_{d,j}(k)X^k .
\]
For $d\ge j$ the polynomial $H_{d,j}$ is integer-valued of degree at most $d$, by the product of binomials. Thus $(1-X)^{d+1}G_{d,j}$ is integral polynomial by the Newton formula. Expanding about $t^a$ gives
\begin{equation}\label{w24:s155:eq:prog}
 F_a(Q,t)=Q^a\sum_{j\ge0}\frac{t^{aj}}{(1-t^a)^{j+1}}
                          \sum_{d\ge j}s^dG_{d,j}(X).
\end{equation}
Indeed $1-t^{a+Nk}=(1-t^a)-t^a((1+s)^k-1)$. Modulo four,
$s=T^N+2T^{N/2}$, so at each $T$-degree only finitely many pairs enter. This proves in particular that the coefficients used for rational summation are integer-valued polynomials in $k$ modulo four, valid also for negative $k$.

For clarity, give $T$ weight two and $u$ weight one and expand coefficients in $u$ after $Q=q$ or $q^{-1}$. At $T=q^2-1=u^2+2u$ the weight of a term can fall by at most one from this substitution, even for a negative power. In all expansions at most one factor of two survives. The denominator $(1-Q^N)^{d+1}$ costs at most $N(d+1)+N/2$ orders since $q^N-1=u^N+2u^{N/2}$. The factor $s^d$ contributes at least $2Nd-N$, and $(1-t^a)^{-j-1}$ costs $2(j+1)$ since $a$ is odd. The lower bound therefore tends to infinity with $d$, uniformly for $j\le d$. These estimates also permit replacing $Q$ by $t/q$ before specialization. In that case expand the inverse powers of $1-q^{-N}(1+s)$ about $1-q^{-N}$. Each additional power $s^l$ costs $l$ extra denominator powers and gains at least $Nl-O(N)$ in weight. Equivalently the preceding bound applies with $d+l$ in place of $d$. Thus the diagonal evaluation commutes with this expansion.

For a polynomial sequence $h(k)$ the rational sum over $k<0$ of $h(k)X^k$ equals the negative of the rational sum over $k\ge0$. For $h(k)=\binom{k}{d}$ this follows from $\binom{-j-1}{d}=(-1)^d\binom{j+d}{d}$ and the geometric generating function. The Newton basis proves it for all the sequences above. In $F_{N-a}$ change the exponent to $-(a+Nk)$ with $k<0$. Since $1/(1-t^{-v})=-t^v/(1-t^v)$, rational summation on the negative half gives
\[
                         F_{N-a}(Q,t)=F_a(t/Q,t).
\]
This is coefficientwise in $T$, so that expanding $t^v$ uses only finitely many further binomial polynomials at any given degree. The justified specialization proves the first assertion.

Only shell zero remains in Lemma~\ref{w24:s155:lem:arbitrary} because $W_m$ vanishes modulo four on even arguments. The prescribed expansion of $1/(1-t^v)$ there is $-\sum_j c_j(v)T^{j-1}$. Splitting its rational sums into residue classes is legitimate before specialization, by equality of their expansions at $Q=0$. Periodicity modulo four and reflection now give the second assertion.
\end{proof}

\subsection{Two terms of the additive class}
\begin{lemma}\label{w24:s155:lem:twoterm}
For every odd representative $a$ one has
\[
      F_a(q,q^2)\bmod2 \ \in\ f_a(u)+u\F_2[[u]] .
\]
In particular $\beta_m$ has pole order at most $N+2$ and is represented modulo positive powers by $\sum_a w_a f_a(u)$.
\end{lemma}
\begin{proof}
Set $x=q^a$, $X=q^N=1+w$, $w=u^N$ in characteristic two. In \eqref{w24:s155:eq:prog} the inner sum is the rational sum of $X^k(X^{2k}-1)^j$. Expand the $j$th power first. This gives
\[
   \sum_{j\ge0}\frac{x^{2j+1}}{(1-x^2)^{j+1}}\,
       \left.\nabla_l^j\frac{1}{1-X^{2l+1}}\right|_{l=0}.
\]
The two orders of expansion agree since the $j$th binomial expansion is finite and every denominator $1-X^{2l+1}$ is obtained by expanding about $1-X$ with relative error of positive order.

The coefficient of $w^s$ in $[2l+1]_{1+w}$ is
$\binom{2l+1}{s+1}\equiv\binom{l}{\lfloor(s+1)/2\rfloor}$. In degree zero this is one. In degree $s>0$ it has Newton degree at most $s$ in $l$. Products add the degree bounds, as witnessed by products of integer-valued polynomials before reduction. Recursive inversion therefore gives the same degree bound for the reciprocal. The difference in the display has $w$-order at least $j-1$. Since $x-1$ has $u$-order one, the terms with $j\ge2$ have order at least $N(j-1)-2(j+1)>0$.

For $j=0$ the difference is $1/w$. For $j=1$ it is
\[
         \frac1{1-X^3}-\frac1{1-X}
                      =\frac{X}{1+X+X^2}=1+O(w)
              \quad\text{in characteristic two}.
\]
The error still has positive order after losing four powers of $u$. These are precisely the two terms of $f_a$. Dividing the even identity \eqref{w24:s155:eq:pairF} by two and reducing gives the assertion for $\beta_m$.
\end{proof}

\subsection{From a Laurent class to a square class}
Let $\pi=\eta-1$ and normalize $v(\pi)=1$, so that $v(2)=2N$. For any binary Laurent series $f$ of pole order at most $N+2$, define
\[
             \mathcal D(f)=[1+4\widetilde f(\pi)]
                       \quad\text{in }K_{2N}^{\times}/K_{2N}^{\times2}
\]
using any integral coefficient lift of the indicated pole bound. Here $K_{2N}=\Q_2(\eta)$. A ratio congruent to one to order strictly greater than $4N$ is a square by Newton correction at one.

\begin{lemma}\label{w24:s155:lem:Dmap}
On this bounded space $\mathcal D$ is additive with values written multiplicatively. It kills positive powers and the reductions $u^{-2b}+u^{-b}$ for $1\le2b\le N+2$.
\end{lemma}
\begin{proof}
Two lifts change the representative by an error of order at least $6N-(N+2)>4N$. The product cross term has order at least $8N-2(N+2)>4N$. All representatives are units. This proves well-definedness and additivity. Series in $u\F_2[[u]]$ give the trivial class. The last claim follows from $(1+2\pi^{-b})^2=1+4(\pi^{-b}+\pi^{-2b})$. By linearity this also kills $g^2+g$ whenever $g$ has pole order at most $(N+2)/2$, since its constant cancels. In particular no constant term has been discarded.
\end{proof}

\begin{lemma}[A single cyclotomic factor]\label{w24:s155:lem:factor}
For every $a$ as above,
\[
                         \mathcal D(f_a)=[1-\rho^a] .
\]
\end{lemma}
\begin{proof}
In the rest of the calculation write
\[
 x=\eta^a,\quad y=x-1,\quad i=\eta^N,\quad c=i-1,\quad
 H=1+c/y,\quad U=\frac{x^2+1}{x^2-1}.
\]
Thus $v(y)=1$, $c^2=-2i$, $v(c)=N$ and
$1-\rho^a=-(x^2-1)^2 U$. The sign is a square. We compare $U$ to $H^2$ and use $\equiv$ in the next three displays for equality up to an error of \emph{strictly positive} valuation.

The binomial expansion of $(1+\pi)^N$ gives
$v(c-\pi^N)\ge 5N/2$. Indeed the sole intermediate coefficient of $2$-adic order one is at $N/2$ and every other one has order at least two. In particular $v(1/c-1/\pi^N)\ge N/2>2$. Expanding $1/(1+2/y)$ to its linear term gives
\begin{align*}
 \frac{U-H^2}{4}
   &=\frac{1}{2y^2}\left(\frac{1}{1+2/y}+i-cy\right)\\
   &\equiv\frac{1}{y^2}\left(1-\frac1y+\frac c2(1-y)\right).
\end{align*}
The discarded error has order $2N-4$. Use $c/2=-i/c=-1-1/c$. Substituting and then replacing $1/c$ by $1/\pi^N$ gives
\[
  \frac{U-H^2}{4}
     \equiv\frac{x}{y^2\pi^N}+\frac1y+\frac1{y^3}.
\]
Here the sign changes cost at least $2N-(N+2)>0$ since every displayed term has pole order at most $N+2$. Also $v(H^2-1)\ge 2N-2$ and $2N-2>N+2$. Hence dividing the last expression by $H^2$ preserves the congruence. Finally, expand $(1+y)^3$ to obtain
\[
 \frac{U/H^2-1}{4}
    \equiv \frac{x}{y^2\pi^N}+\frac{x^3}{y^4}
                       +\left(\frac1{y^4}+\frac1{y^2}\right).
\]
The parenthesis contributes the square $(1+2/y^2)^2$ under $\mathcal D$, using the lift of $((1+u)^a-1)^{-2}$ for its linear term. More explicitly, after multiplying by four, the product cross term has order at least $8N-(N+2)-4>4N$. The quotient of $U$ by
\[
       H^2(1+2/y^2)^2
             \left(1+4\left(\frac{x}{y^2\pi^N}+\frac{x^3}{y^4}\right)\right)
\]
is therefore a square. All denominators have been evaluated at units times the stated powers of $\pi$. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{w24:s155:th:uniform}]
Lemma~\ref{w24:s155:lem:twoterm} gives $\deg P_m\le N+2$. Thus $2\lceil\deg(P_m)/2\rceil<2N$ and $2N>2(2m+1)$, as required at the chosen level. Removing even negative exponents in descending order and using Lemma~\ref{w24:s155:lem:Dmap} gives
\[
       [D_m]=\mathcal D(\beta_m)
              =\prod_{a:w_a=1}\mathcal D(f_a)
              =\prod_{a:w_a=1}[1-\rho^a].
\]
Pass to the tower and apply \eqref{w24:s155:eq:pathfold}. This proves the asserted equality at $n=2N$. The criterion of Theorem~\ref{w24:s155:th:criterion} identifies it with equality of the two characters on $H$, which has no level parameter. Reapplying the criterion and the initial pairing proves the assertion at every admissible level. Doubling gives the kernel comparison in even degrees.
\end{proof}

\begin{corollary}[The whole first tangent modulo four]\label{w24:s155:cor:all}
For the ordered interval and the cyclic comparison of this supplement there is a unique choice of the Frobenius solutions in \eqref{w24:s155:eq:forward} for which $C_g=r_g$ modulo four for every element $g$ of the dyadic decomposition group in every word length.
\end{corollary}
\begin{proof}
Apply the all-degree assertion of Theorem~\ref{w24:s155:th:propagate}. The constants are chosen simultaneously, using a lift of five. No compatibility of separately chosen finite solutions is needed.
\end{proof}

\begin{example}[The two terms at the first index]
Take $m=1$ and $N=8$. The two representatives $1,3$ both have weight one. At this period their first terms alone reduce to $1+t^5+t$ with $t=1/u$, whereas the two-term sum has principal part $t^6+t^5+t^4+t^3+t^2+t$ and reduces to $t^5+t$. This recovers Theorem~\ref{w24:s155:th:principal} and shows why dropping the first difference without a bound on the period can change the constant.
\end{example}
%
\section{Pole orders and the integral frame}\label{w24:s155:sec:poles}
The formula of \S\ref{w24:s155:sec:status} has apparent poles of order $N+2$, with $N$ arbitrarily large. We compute their exact cancellation. This will distinguish a defect of the uncorrected frame from a defect of the comparison.

\begin{theorem}[Exact pole orders]\label{w24:s155:th:pole}
For every odd $m\ge1$ we have
\[
 \beta_m=u^{-2m-4}+u^{-2m-3}+O(u^{-2m-2}),\qquad
                      \deg P_m=2m+3.
\]
For $k$ a power of two, $\deg P_{km}=2m+3$ and any solution of
$A_{km}^2+A_{km}=\beta_{km}$ has order $-k(m+2)$, normalizing $\ord(u)=1$.
\end{theorem}
\begin{proof}
Put $L=N/4$, $m=2r+1$ and $Z=\Delta(q)=u^2/(1+u)$ over $\F_2$. Let $\sigma$ act on $\F_2((Z))$ by $Z\mapsto Z+Z^3+Z^5$. From Lemma~\ref{w24:s155:lem:twoterm}, modulo terms of order at least $-4$ we may use
\[
        u^{-N}\sum_a w_a K(q^a)
               =u^{-N}\sum_a w_a\,\frac1{\Delta(q^a)} .
\]
In this expression we may take the representatives $5^j$, $0\le j<L$. Indeed $v_2(5^{2^i}-1)=i+2$ by repeated squaring. The powers give the classes congruent to $1$ modulo four, and negation supplies the others. Inversion fixes $K$. Replacing $a$ by $a+Nb$ changes $q^a$ by a term of order at least $N$. In $K(x)=x/(x-1)^2$ the numerator error therefore costs at most two orders and the denominator difference has order at least $2N$ before division. Multiplying by $u^{-N}$ leaves an error of order at least $-2$.

Let $F(Z)=1+Z+Z^2$ and let $T$ be the linear operator $f\mapsto F\,\sigma f$. We claim
\[
                        w_{5^j}=[Z^r]T^j1.
\]
Indeed with $a=2b+1$ the bit is $[Z^r](B_{-b}+B_{-b-1})$. By the power formula of \S\ref{w24:s155:sec:dihedral}, this series is
$q^{-b}(q^a+1)/(q+1)$ at $Z=\Delta(q)$. Its square is $\Psi_a(Z)/Z$. For $a=5$ the root is $F$, and the product formula for a composite gives $T^j1$.

Now $(T-I)Z^s$ starts with $Z^{s+1}$ for every $s\ge0$. Thus
$w_{5^j}=\sum_{b=0}^r c_b\binom jb$ in $\F_2$, with $c_r=1$. The polynomial
$V(X)=\sum_{j=0}^{L-1}w_{5^j}X^j$ has order exactly $L-1-r$ at $X=1$. To see this, the coefficient of $Y^b$ in
\[
       \sum_{j=0}^{L-1}(X(1+Y))^j=(1+X+XY)^{L-1}
\]
is $X^b(1+X)^{L-1-b}$, since $L$ is a power of two. The last index $b=r$ alone gives the least order.

Finally $(\sigma-I)Z^s$ starts with $Z^{s+2}$ when $s$ is odd, including $s=-1$, and never raises the order of a monomial by less than two unless it vanishes. Consequently
\[
 V(\sigma)Z^{-1}=Z^{2(L-1-r)-1}+\text{higher terms}.
\]
The exponent is odd. On substituting $Z=u^2/(1+u)$ and multiplying by $u^{-N}$ we obtain the two stated coefficients. The previously discarded orders cannot affect them. The even leading pole reduces by halving and no pole can cancel the odd one immediately below it. The doubling identity \eqref{w24:s155:eq:betasq} gives the assertion for $km$. In the equation for $A_{km}$ its square must supply the leading pole.
\end{proof}

\begin{corollary}[Independent signs]\label{w24:s155:cor:indep}
On every finite set of distinct positive odd indices, the signs of the corresponding path square roots on $H$ attain all binary patterns.
\end{corollary}
\begin{proof}
The reduced polynomials $P_m$ have distinct odd leading degrees. Every nonempty binary sum therefore has an odd pole and cannot be an Artin--Schreier difference in $\F_2((u))$. To justify detection on $H$, consider such a sum $P$ and the product of the corresponding $D_m$ at a common sufficiently high level. By Lemma~\ref{w24:s155:lem:Dmap} this product has class $1+4P(1/\pi)$. We show directly that the latter has no square root in the tower.

Take $v(2)=e$ and $d=\deg P$ odd with $d<e$. If $b^2=1+4P(1/\pi)$ in the level field, then $b\equiv1\bmod\pi$. Write $b=1+t$. For $v(t)\ge e$, $v(2t+t^2)\ge2e$. Otherwise $v(2t+t^2)=2v(t)$ is even. Neither is $2e-d$. Multiplication by the primitive root $\eta=1+\pi$ gives a unit differing from one to order one, which is impossible for the same reason. The unique quadratic step argument in Theorem~\ref{w24:s155:th:criterion} rules out a root anywhere in the tower. By Theorem~\ref{w24:s155:th:uniform} no nonzero linear combination of the signs is trivial. A proper binary subspace in finite dimension has a nonzero annihilator, proving surjectivity.
\end{proof}

\begin{corollary}[The uncorrected frame]\label{w24:s155:cor:raw}
In the plain diagonal restoration of the stripped additive change, the coefficient in weight $2km+1$ after removing its factor of two has order
\[
             \ord_u\big(u^{2km+1}A_{km}\big)=k(m-2)+1
             \qquad(m\text{ odd},\ k\text{ a power of two}).
\]
Its negative orders occur exactly at indices $k=2,4,8,\ldots$, where the order is $1-k$.
\end{corollary}
\begin{proof}
In row notation the matrix unit in the upper shear raises weight by $2km+1$. Conjugation by the diagonal of powers of $u$ gives the stated factor. Apply Theorem~\ref{w24:s155:th:pole}. The sign of the order is immediate.
\end{proof}

\par

\paperfigure[.96]{14}{poles}{Orders of the restored coefficients after removing the factor of two. Precisely the powers of two greater than one give poles. In \S\ref{w24:s155:sec:restore} we compare the regular lattices directly.}

To read Figure~\KLink{poles}, compare indices $8$ and $12$. At $8$ the odd part is $1$, so the order is $1-8=-7$. At $12=4\cdot3$ the odd part is $3$, so the order is $4(3-2)+1=5$. What happens to the pole at $8$ when we change the integral frame? We return to this calculation in Figure~\KLink{restored-eight}.
%
\par

\section{An integral comparison over the period ring}\label{w24:s155:sec:restore}

A negative order in Corollary~\ref{w24:s155:cor:raw} concerns the raw diagonal frame. We now prove integrality in the regular lattice. We also separate the cyclotomic kernel problem from the choice of a solution at every prime.

\subsection{The coefficient extension}
For this section let $p$ be any prime. Write $G$ for the local absolute Galois group, $H=\ker\chi$, and use the analogues $\mathcal R_p=\varprojlim_{\varphi}\mathcal O/p$ and $\mathcal F_p=\operatorname{Frac}(\mathcal R_p)$ of \S\ref{w24:s155:sec:period}, with $\mathcal O$ the integral elements in an algebraic closure of $\Q_p$. Put
\[
 \epsilon=(\zeta_{p^n})_n,\quad Q=[\epsilon],\quad U=Q-1,\quad
 R=W(\mathcal R_p),\quad E=W(\mathcal F_p),\qquad P=\varphi(U)/U .
\]
The brackets here denote the $p$-typical multiplicative lift. Thus $P=[p]_Q$ in binomial notation. For finite precision write $R_b=R/p^b$ and $E_b=E/p^b$. We use $u\mapsto U$, so $U\bmod p=\epsilon-1$. The coefficient change on $Q$ is $Q\mapsto Q^{\chi(g)}$.

\begin{lemma}\label{w24:s155:lem:valuationring}
The ring $\mathcal R_p$ is a complete perfect valuation ring. Its fraction field admits solutions of $x^p-x=f$ for every $f\in\mathcal F_p$. Consequently
\[
 0\longrightarrow\Z_p\longrightarrow E
       \xrightarrow{\ \varphi-1\ }E\longrightarrow0
\]
is exact, with the corresponding exact sequence at each finite precision.
\end{lemma}
\begin{proof}
Use the truncated valuation on each component as in \S\ref{w24:s155:sec:period}. The valuation before normalization is the eventual value of $p^n$ times the component valuation. A zero at coordinate $n$ means valuation at least $p^n$. Hence a Cauchy sequence stabilizes in every coordinate and has a limit. The shift gives inverse Frobenius. Each component projection is onto by taking successive $p$th roots of lifts in $\mathcal O$. If $x,y$ are integral and $v(x)\ge v(y)$ with $y\ne0$, then at every sufficiently high component we can divide $x_n$ by $y_n$ in $\mathcal O/p$. Lift such a quotient to $z_n\in\mathcal R_p$. Now $v(x-yz_n)\ge p^n$, so the $z_n$ form a Cauchy sequence with limit $x/y$. This proves the valuation assertion.

Choose nonzero integral $c$ with $c^p f$ integral. At coordinate $n$ lift the coefficients of $X^p-c^{p-1}X-c^p f$ to $\mathcal O$. A root exists and is integral by monicity. Lift its residue back to $\mathcal R_p$ using surjectivity at coordinate $n$. Dividing this element by $c$ gives $x_0$ with error $e=x_0^p-x_0-f$ of valuation at least $p^n-pv(c)$. Choose $n$ large enough to make this positive. Adding $\sum_{j\ge0}e^{p^j}$ to $x_0$ solves the equation. In Witt vectors over a perfect ring the multiplicative lifts give unique digits $\sum_{j\ge0}p^j[x_j]$, with Frobenius acting on the digits. This follows successively from reduction to the first coordinate and $p=V\varphi$ as operators. Solve the additive equation successively modulo $p$, correcting the $j$th error by $p^j$ times a lift. Fixed digits lie in $\F_p$, proving the kernel assertion.
\end{proof}

Evaluation of $\Z_p[[u]]$ in $R$ uses the valuation topology on finitely many Witt coordinates at a time. Indeed $U$ has topologically nilpotent first coordinate and is topologically nilpotent at each finite precision. To see the latter, write $U=[\epsilon-1]+pZ$ and expand its powers, retaining fewer than $b$ occurrences of $pZ$ at precision $b$. Thus $gQ=Q^{\chi(g)}$ by approximation with integer powers. In $E_b$ the element $U$ is invertible, so evaluation extends to the punctured coefficient ring by reduction at each precision. Reduction modulo $p$ gives the injective Laurent substitution in $\mathcal F_p$. Successive division by $p$ proves injectivity at every precision. The maps $R_b\to E_b$ are injective by the digit description.

\subsection{The kernel at arbitrary precision}
Take the first tangent. For $h=\chi(g)$ let $\rho_h T=h T(\Psi_h(z))$ on series without constant term. We use the two relations
\begin{equation}\label{w24:s155:eq:twoidentities}
 d_{hj}=d_h+\rho_h\gamma_h d_j,\qquad
 (\varphi-1)d_h=\rho_h\gamma_h d_F-d_F.
\end{equation}
They follow on the empty row from \eqref{w24:eq:composite}. For positive integral unit labels the empty-row values are upper triangular with diagonal $(1,1/h)$ and $(1,1)$ and upper entries $d_h/h,d_F$. These relations extend to all units. Here are details of the continuity being used. In fixed degree $m$ of the logarithm of $L_h$, only powers $\Psi_h^j$ with $j\le m$ occur. The coefficients have bounded denominators independently of $h$ since $\Psi_h$ is integral. In the averaging argument for the restricted masses in \involume{ch:unitpowers}{\S14} of the main text, expressing the finitely many powers of $K$ by logarithmic derivatives therefore uses one bound for all unit labels. Each derivative has positive order of differentiation, giving at least the shell factor $p^\ell$ after averaging over $p^\ell$th roots. The poles cancel in the regular difference, and $[h]_V$ has unit constant at $V=1$. Thus the bound $p^{\ell-C_m}$ there is uniform in $h$. The shell multiplier $a/(q^a-1)$ for $v_p(a)=\ell$ contributes a further $p^\ell$ in the punctured ring. At fixed precision only finitely many shells remain. On each one the coefficientwise continuity argument of Remark~\ref{w24:s155:rem:cont} applies with $p$ in place of two. This proves the extension.

Choose $S\in zE[[z]]$ solving $(\varphi-1)S=d_F$ coefficient by coefficient. Put
\[
                 C_g=d_h+S-\rho_h(gS).
\]
The choice of $S$ is unique up to a series over $\Z_p$. At two we may start with $S\bmod4=2A$ from Corollary~\ref{w24:s155:cor:all}, since this is a solution at precision four in $E_2$. Here $2A$ denotes two times any lift in Witt vectors. Subsequent errors are corrected in higher powers of two.

\begin{proposition}[Unit descent]\label{w24:s155:prop:unitdescent}
The series $C_g$ has coefficients in $\Z_p$ and obeys \eqref{w24:s155:eq:coc}. Its restriction to $H$ is independent of the solution. At odd $p$, at any precision $p^b$, equality of $C$ and $r$ on $H$ is necessary and sufficient for a unique change of constants at that precision giving equality on $G$. The same criterion holds integrally at every prime, using at two an initial choice with $C\equiv r\bmod2$.
\end{proposition}
\begin{proof}
Apply $\varphi-1$ to $C_g$ and use \eqref{w24:s155:eq:twoidentities}. The terms cancel. The fixed ring is $\Z_p$ by Lemma~\ref{w24:s155:lem:valuationring}. The first identity gives the cocycle by substitution. Replacing $S$ by $S+B$ adds $B-\rho_h B$, zero on $H$.

If $J=C-r$ vanishes on $H$, it factors through the unit group. The cyclotomic character is onto, as follows at finite levels from the Eisenstein cyclotomic polynomials translated by one. Since $\rho_{-1}=-I$, computing $J(-h)$ in the two orders gives
\[
                         2J(h)=(1-\rho_h)J(-1).
\]
At odd $p$ take $B=-J(-1)/2$, also at finite precision. At two the given parity makes this integral, and cancellation of two is valid at infinite precision. Any invariant difference would be its own negative, hence zero in the asserted cases. This proof does not cancel two at finite dyadic precision. That case at precision four used \S\ref{w24:s155:sec:extend}.
\end{proof}

\subsection{Returning to the regular lattice}
For a finite prefix let $D(V)$ denote the diagonal with entries $V^i$ in weight $i$. In the stripped frame take the path prime matrix to be the identity, with semilinear coefficient Frobenius. Take the inverse winding in the first normalization after reversal. Its row on $(v_0,v_1)$ is
\[
       \big(v_0(\psi_h),\
          h^{-1}(r_g v_0+v_1)(\psi_h)\big).
\]
This sign follows by applying \eqref{w24:s155:eq:coc} to $gg^{-1}$ and then reversing both letters. Restore a matrix $T_\tau$ by $D(U)^{-1}T_\tau D(\tau U)$ for $\tau=\varphi,g$. The path prime becomes $\operatorname{diag}(P^i)$. The restored winding is integral since it is upper triangular and $gU/U$ is a unit in $R$.

\begin{lemma}[Extension of the intertwiner]\label{w24:s155:lem:extendperiod}
Let $G_1,G_2$ be upper triangular over $R_b$ with diagonal $P^i$ and with every entry on row $i$ divisible by $P^i$. Every upper unitriangular $K$ over $E_b$ satisfying $K G_2=G_1\varphi K$ belongs to $\mathrm{GL}(R_b)$. This holds also at infinite precision.
\end{lemma}
\begin{proof}
First suppose $\varphi x-P^d x$ is integral for $x\in E_b$, $d\ge0$. A negative valuation $v$ of $\bar x$ would give valuation $pv<v$ in the first term and at least $v$ in the second, a contradiction. Subtract an integral lift of $\bar x$ and divide by $p$, reducing the precision by one. This is legitimate since $pE_b\cap R_b=pR_b$ by the digit description. Induction proves $x\in R_b$.

Proceed by increasing positive gap $j-i$. In the $(i,j)$ entry divide the equation by $P^i$ in $E_b$, where $P$ is a unit. All intermediate terms are integral by the induction hypothesis and the row factors. We obtain $\varphi K_{ij}-P^{j-i}K_{ij}\in R_b$. The first assertion applies, and the triangular inverse is integral. Pass to the inverse limit for infinite precision.
\end{proof}

\begin{theorem}[Integral period comparison at two]\label{w24:s155:th:integralperiod}
At the first tangent the regular cyclic flag and the restored ordered-path flag are isomorphic over $W_2(\mathcal R_2)$ in every word length, compatibly with the prime operator and the semilinear winding actions of the dyadic decomposition group. Here $W_2$ denotes two Witt digits, hence precision four. We use the regular cyclic model of \involume{thm:regular}{Theorem~\ref{w24:thm:regular}} in the main text and the first normalization after reversal. At other precisions and primes the same extension works whenever $C_g=r_g$ there.
\end{theorem}
\begin{proof}
On the puncture use the upper shear with entry $S$ on the two rows. For matrix multiplication we use the row matrices of the main text, with products in the order of traversal. A change of frame $V$ sends a matrix $T_\tau$ to $V T_\tau(\tau V)^{-1}$. In the prime matrix the new shear is $d_F+S-\varphi S=0$. For winding the new upper entry is
\[
               h^{-1}d_h(\psi_h)+h^{-1}S(\psi_h)-gS
                         =h^{-1} C_g(\psi_h).
\]
At precision four we use $S=2A$ and Corollary~\ref{w24:s155:cor:all}. Thus the changed matrices are exactly the stripped path matrices. Restore both sides by $D(U)$, then compose the restored change with the inverse of the regularizing change on the cyclic side. This gives the intertwiner from the regular model to the path model on the puncture. Both graded changes are identities. The first-band hypothesis for regularization holds since the degree-zero shear vanishes, and restriction to the scalar base is allowed in the regular lattice theorem. The resulting prime matrices have the required row factors, so Lemma~\ref{w24:s155:lem:extendperiod} makes the composite integral. In particular the poles in Corollary~\ref{w24:s155:cor:raw} are not poles of this composite.

For a lift $g$ the winding after regularization is evaluated by the same change and its transform by $g$. Its integral entries follow also by transporting the restored path action through the integral isomorphism. Equalities descend by $R_b\hookrightarrow E_b$. The calculation respects prefixes. One may choose the regularizing changes successively in the gap induction, or identify two choices by the unique extension with given punctured value. This proves the theorem.
\end{proof}

The extension is over the indicated period ring at the first tangent. It does not produce descent data on every integral test ring. In particular $R_2$ has a fixed residue valuation ring, and a comparison there does not identify the possible witnesses annihilated by a divisor on an arbitrary nonreduced base.
%
\section{Descent from the path to the integral tangent}\label{w24:s155:sec:base}

We can remove the period extension in Theorem~\ref{w24:s155:th:integralperiod}. The point is to change the additive equation \emph{before} restoring the diagonal. In degree $j=2^e m$ the unreduced equation has a solution of order $-2^e(m+2)$. The character seen by the path, however, is already represented by an equation of degree $2m+3$, regardless of $e$. We use this smaller equation to construct the descent.

Put $B=(\Z/4)[[u]]$, $L=B[1/u]$, $k=\F_2((u))$, and retain the embeddings into $R_2,E_2,\mathcal F_2$ of \S\ref{w24:s155:sec:restore}. The group $H$ fixes $k$ pointwise. In this section $2x$ for a residue-field element means twice any Witt lift. This notation is additive and independent of the lift.

\begin{lemma}[Detection of quadratic differences]\label{w24:s155:lem:detect}
For $b\in k$ choose $\alpha\in\mathcal F_2$ with $\alpha^2+\alpha=b$. The rule
\[
     b\longmapsto \big(t\longmapsto t\alpha-\alpha\big),\qquad t\in H,
\]
induces an injection $k/(\varphi-1)k\to\operatorname{Hom}(H,\F_2)$. In particular an $H$-fixed solution in $\mathcal F_2$ belongs to $k$.
\end{lemma}
\begin{proof}
Two solutions differ by a binary constant. Addition of a difference from $k$ changes neither the character nor its definition. Reduce $b$ to a polynomial $P(1/u)$ with possible constant and only odd positive exponents as in \S\ref{w24:s155:sec:cert}. Each character is continuous by the finite-level interpretation below. For a nonconstant polynomial let $d$ be its odd degree and take a cyclotomic level $n>d+1$. The proof of Theorem~\ref{w24:s155:th:criterion} on the additive side uses only the equation and $2\lceil d/2\rceil<n$. It identifies the character with the sign on the square root of $1+4P(1/\pi)$. The valuation argument of Corollary~\ref{w24:s155:cor:indep} excludes a square both for this unit and for its product with $\eta$.

For $P=1$ the unit is $5$. A root in the level field would have the form $1+s$ with $v(s)\ge v(2)$, since otherwise $v(2s+s^2)<2v(2)$. Then $s/2$ would solve $X^2+X=1$ in the residue field $\F_2$, an impossibility. The product $5\eta$ again differs from one to order one. The same quadratic step argument and the constant case of the lift show that this character is nonzero as well. Only $P=0$ remains. Then a solution lies in $k$, and its other translate does also.
\end{proof}

\begin{theorem}[Integral first tangent modulo four]\label{w24:s155:th:base}
Use the ordered interval on the covers, the first normalization, the loop reversal and the oriented parameter of this supplement. In every finite length the path determines, up to an integral isomorphism inducing identity on the grades, a regular first-tangent flag over $B$ with prime matrix and unit windings. It becomes the restored path flag over $R_2$. Already over $B$ it is isomorphic to the regular cyclic flag modulo four. These comparisons are compatible with prefixes.
\end{theorem}
\begin{proof}
\emph{Recovering an equation from each path character.}
Write $j=2^e m$ with $m$ odd. The restriction of $[z^j]r_t$ to $H$ is even, and division by two gives a binary character. It has a reduced polynomial of degree $2m+3$. Indeed Proposition~\ref{w24:s155:prop:evenH}, Theorems~\ref{w24:s155:th:uniform} and \ref{w24:s155:th:pole} give exactly $P_m(1/u)$. Uniqueness follows from the lemma. Proposition~\ref{w24:s155:prop:decoder} below recovers this polynomial using only the path cover and the orientation. Its proof uses the square-class criterion and the preceding degree bound.

\emph{Changing the frame.}
Choose $\alpha_j$ with $\alpha_j^2+\alpha_j=P_m(1/u)$ and put
\[
       S^0=2\sum_{j\ge1}\alpha_jz^j,\qquad
       d_F^0=(\varphi-1)S^0,\qquad
       d_h^0=r_g-S^0+\rho_h(g S^0),\qquad \chi(g)=h .
\]
Thus $d_F^0=2\sum_j P_{\mathrm{odd}(j)}(1/u)z^j$ with $\mathrm{odd}(j)$ the odd part of $j$. Invert the shear change of \S\ref{w24:s155:sec:restore} using $S^0$. The stripped prime and winding entries are now $d_F^0$ and $h^{-1}d_h^0(\psi_h)$ respectively. The change itself is integral after restoration. With $v(u)=1$, we have
\[
             v(u^{2j+1}\alpha_j)=2j+1-(2m+3)/2\ge1/2 .
\]
Indeed the square supplies the leading pole. In Witt precision two the upper entries are twice lifts of these integral elements. The inverse simply subtracts the shear.

\emph{Descending the coefficients.}
The expression for $d_h^0$ is a cocycle on $G$ with the action $\rho_h g$. Its restriction to $H$ is zero by construction, since $[z^j]r_t=2(t\alpha_j-\alpha_j)$ and four vanishes. Evaluating it on $tg=g(g^{-1}tg)$ for $t\in H$ shows both independence of the lift of $h$ and invariance under $H$.

To see why invariance suffices here, put $\alpha=\sum\alpha_j z^j$. The coefficients of
\[
                     \alpha+(g\alpha)(\bar\Psi_h)
\]
are fixed by $H$ because $r_g$ is constant in the period variables and multiplication by two identifies the residue field with $2E_2$. Applying coefficient Frobenius minus identity gives a series over $k$, since $g(u)=(1+u)^h-1$ and the polynomial equations have coefficients in $k$. Lemma~\ref{w24:s155:lem:detect} puts each of the displayed coefficients in $k$. This proves $d_h^0\in L[[z]]$ without any assertion about arbitrary fixed periods.

The restored matrices lie both in $L$ and in $R_2$ entrywise. Their intersection in $E_2$ is $B$. Indeed reduce first modulo two and use $k\cap\mathcal R_2=\F_2[[u]]$, subtract a common lift and apply the same argument to the second digit. The prime row factors also descend. Multiplying the diagonal prime matrix on the left by an integral upper triangular matrix and on the right by its Frobenius change retains the factor $P^i$ on row $i$. Divide in $E_2$ and use the intersection once more, since $P$ is a unit in $L$. The operator identities descend by injection. Changing the $\alpha_j$ only adds binary constants, giving an integral restored change already over $B$.

\emph{Comparing with the cyclic flag.}
Let $S=2A$ be the solution in Corollary~\ref{w24:s155:cor:all}. The difference $S-S^0$ has coefficients in $2L$, since the two additive equations at each index differ by an Artin--Schreier difference from $k$. Thus the composite change from the cyclic matrices to the new ones is defined over $L$ before regularization. Compose with the inverse regularizing change of the cyclic model. The result is an upper unitriangular intertwiner over $L$ of two regular prime matrices. Lemma~\ref{w24:s155:lem:extendperiod} puts it in $R_2$, hence in $B$ by the intersection. The inverse is integral by triangularity. Using one sequence of solutions gives compatibility in every finite length.
\end{proof}

\begin{proposition}[Reading the polynomial from the cover]\label{w24:s155:prop:decoder}
At any power of two $n>2(2j+1)$, the following calculation recovers the reduced polynomial of the character in index $j$ from $Q_j$ alone. At most $2n$ corrections are needed.
\end{proposition}
\begin{proof}
In $K_n$ remove the power of $\pi$ from $Q_j$. Its valuation is even by the square-class criterion and Theorem~\ref{w24:s155:th:uniform} with doubling. If the resulting unit differs from one to order one, multiply it by $\eta$. Call the result $V$. Indeed $D_j$ differs from one to order greater than $n$, and every unit square is one modulo $\pi^2$. Thus this is precisely the twist that makes $V D_j$ a square in $K_n$.

Start with $R=1$ and a zero polynomial $T$. Write $D(T)=1+4T(1/\pi)$ and put $l=v(V D(T)-R^2)$. Stop at $l>2n$. Otherwise perform the following update.
\begin{enumerate}
\item If $l<2n$ is even, add $\pi^{l/2}$ to $R$.
\item If $l$ is odd, add the monomial of degree $2n-l$ to $T$.
\item If $l=2n$, add the constant one to $T$.
\end{enumerate}
Each step raises $l$ strictly. In the first case the mixed term has order $n+l/2>l$. In the other cases $4V\pi^{l-2n}$ has order $l$. The residue field has only one nonzero element. Thus each new monomial is distinct from all the earlier ones.

No odd $l\le n$ can occur. Up to such a first occurrence $T=0$, and $V$ agrees with a unit square modulo $\pi^{n+1}$. The difference of two unit squares of order below $2n$ has even order, by factoring the difference or expanding about one of the roots. This excludes the occurrence. Consequently every nonconstant monomial added has odd degree less than $n$. At termination Newton correction gives an actual square. If $T$ differed from $P_j$, their binary difference would give a square class with odd pole of degree less than $n$, or the constant class of $5$. Both are excluded by the valuation proof of Lemma~\ref{w24:s155:lem:detect}. Here multiplication of the two representatives gives the representative of the binary difference modulo errors of order greater than $2n$, by the same estimates as in Lemma~\ref{w24:s155:lem:Dmap} with pole bound $n-1$. This proves the assertion.
\end{proof}

\begin{example}[A pole removed at index eight]
In degree $j=8$ the original solution has order $-24$ and the weight is $17$. The diagonal alone leaves order $-7$. The path character is the one in degree one. We use $\alpha_8^2+\alpha_8=u^{-5}+u^{-1}$ and obtain order $17-5/2=29/2$ after restoration. The difference of the two stripped solutions comes from $k$. Its regularity in the final comparison uses the prime equation between regular flags.
\end{example}

In Figure~\KLink{restored-eight} both arrows add exactly the same weight. The choice of the quadratic equation determines which side of zero the endpoint reaches.
\KDiagram{restored-eight}{Valuation at index eight, with $v(u)=1$. The original solution and the reduced path solution differ by a Laurent correction. Restoring weight $17$ gives a negative order in the first frame and a positive one in the second.}

The base ring $B$ allows arbitrary base change of the resulting flag and its operator matrices with their indicated source and target. This is a descent on the first tangent at precision four. A moving point and the mixed arrows of the marked site carry further data.
%
\section{What the inertia classes determine}\label{w24:s155:sec:bounds}

It is natural to try to deduce the remaining kernel comparison from the three inertia classes and the normalization at the real place. We show exactly how much freedom the first of these tests leaves in the alternating quotient. The following assertion concerns the path hypotheses themselves. For actual Galois paths the specified interval on the covers is additional information.

\begin{theorem}[Freedom of the odd-prime shear]\label{w24:s155:th:freedom}
Let $p$ be odd and let $\Gamma$ be a topological group with a continuous character $a:\Gamma\to\Z_p^\times$. Every continuous family $r_g\in z\Z_p[[z]]$ satisfying
\[
                r_{gh}=r_g+a_g r_h\circ\Psi_{a_g}
\]
occurs in Hypothesis~\ref{w24:s155:hyp:order} on the alternating quotient, with the same prescribed scalar $c_{a_g}$. Thus within those hypotheses the possible shears are exactly the crossed homomorphisms for this action.
\end{theorem}
\begin{proof}
Write $D=E_{11}-E_{22}$ and let $J$ be the positive length ideal. First we identify a subgroup of the closed commutator group. Every determinant-one element in $1+J^2$ belongs to it. Indeed an initial term in degree $2j$ is a multiple of $z^j D$ by the determinant equation. In degree $2j+1$ it is in the span of $z^j X,z^j Y$. The leading term of a group commutator of elements starting with $1+U,1+V$ is the bracket of their initial terms when that bracket is nonzero. Use
\[
 [X,Y]=zD,\qquad [z^jD,X]=2z^jX,\quad
 [z^jD,Y]=-2z^jY,\qquad [z^jX,Y]=z^{j+1}D .
\]
These identities give every required leading term by induction, since $2$ is a unit. Integral $p$-adic multiples are obtained by limits of integer powers in each finite length. Cancel successive initial terms and pass to the closed subgroup. This proves the assertion. Allowing also $x^b y^c$ in degree one gives every determinant-one element of $1+J$ in the closed group generated by $x,y$.

Set $A_g=c_{a_g}$ and
\[
 f_g=\begin{pmatrix}A_g&A_g r_g\\0&A_g^{-1}\end{pmatrix}.
\]
This matrix belongs to the indicated commutator group. Define $S_g$ on the two letters by the path formulas. Their squares vanish and their anticommutator is $\Psi_{a_g}(z)I$. Moreover $S_g(zE_{11})=\Psi_{a_g}(z)(E_{11}+r_g X)$. Thus $S_g$ preserves the upper triangular subalgebra. For a matrix there with diagonal $A,B$ and upper entry $C$, the transformed diagonal is $A',B'$ and the upper entry is $(A'-B')r_g+a_g C'$, where primes denote substitution by $\Psi_{a_g}$. This follows by writing the diagonal as $BI+(A-B)E_{11}$ with $A-B$ divisible by $z$. Multiplying by $f_g$ gives $f_g S_g(f_h)=f_{gh}$ by the asserted law for $r$ and the scalar identity. The path formulas on the generators now give an action, with inverses supplied by $g^{-1}$.

It remains to check conjugacy inside the group. Both $S_g(P)$ and $P^{a_g}$ have determinant one, trace $2+\Psi_{a_g}(z)$ and linear part $a_g(X+Y)$. Suppose that after conjugation the first discrepancy has degree $n\ge2$. For $n=2j$ trace makes it a multiple of $z^jD$. Conjugation by an element starting with $1+bz^{j-1}X$ changes it by $ba_g z^j D$. For $n=2j+1$ write it $z^j(bX+cY)$. Since the traces agree exactly, the determinants of the two matrices minus the identity also agree. In degree $2j+2$ their difference gives $-a_g(b+c)z^{j+1}=0$. Hence $b=-c$. Conjugating with initial term $1+t z^jD$ changes the discrepancy by $2ta_g z^j(X-Y)$. All these conjugators exist by the preceding length argument. Choose their coefficients to cancel the error. Their convergent product gives the required conjugacy. Necessity is \eqref{w24:s155:eq:coc}.
\end{proof}

\begin{example}[A kernel undetected by the scalar]
Fix any $d\ge1$. Take $M=z^d\Z_p[[z]]$ and $\Gamma=M\rtimes\Z_p^\times$ for the action $\rho_h$. The functions $r_{(v,h)}=0$ and $r_{(v,h)}=v$ both satisfy the theorem. Their restrictions to $M$ are distinct and no change $B-\rho_hB$ alters that restriction. Thus we may make the two systems agree through any prescribed finite number of weights. This is an example on an abstract group. We have not replaced the geometric interval on the local Galois group by either of these choices.
\end{example}

\subsection{Why reduced points do not suffice}
There is a different loss even after the scalar and the shear have been fixed on a puncture. Over $B=\F_p[\delta]/(\delta^2)$ take the divisor $\partial$ and the same chart on both ends with $v=u=1$. In the notation of \involume{ch:inertia}{\S\ref{w24:ch:inertia}} in the main text both $h=0$ and $h=[\delta]$ are witnesses. Indeed at every prime $\ell$ the Frobenius of the multiplicative lift is $[\delta^\ell]=0$, so $\partial h=0$. The witnesses have distinct zeroth coordinates over $B$ and after every faithfully flat base change. Every map to a reduced ring identifies them. This gives an exact failure of detection on the arrow functor. A comparison on this site must also account for the action of such witnesses.

\Needspace{14\baselineskip}
\subsection{Extent of the comparison}
\begin{center}
\begin{tabularx}{\linewidth}{@{}lX@{}}
\toprule
Data & Scope of the conclusion\\\midrule
Ordered inertia & The scalar for the two specified tangents is determined at every prime. At odd primes the abstract hypotheses alone admit the freedom of Theorem~\ref{w24:s155:th:freedom}.\\
Complex interval & We recover the reciprocal metric series on the positive trace ray with the specified residues and normalization.\\
Odd indices & The square classes agree for every odd index. Their signs on the dyadic cyclotomic kernel are independent on finite subsets.\\
Dyadic comparison & At the first tangent the full group acts compatibly modulo four in all lengths. We descend from $W_2(\mathcal R_2)$ to $(\Z/4)[[u]]$.\\
\bottomrule
\end{tabularx}
\end{center}

For Galois paths we use the ordered interval action on finite covers as in \cite{w24:s155:P}. For the cyclic side we use the existence, convergence, factorial estimate and compatible squares of \cite[\S\S\involume{ch:unitpowers}{14}--\involume{ch:compatibility}{16}]{w24:s153:K}. In \S\S\ref{w24:s155:sec:pent}--\ref{w24:s155:sec:quartic} we take up the kernel comparison modulo each odd prime and modulo eight at two. Higher precisions remain open. Even those comparisons at one tangent would leave the interior, all mixed arrows and their nonreduced tests to be identified. The primitive normal lattice and its measured real degree must agree under this independent construction without imposing the missing normalization.

\Needspace{20\baselineskip}
\subsection{Verification}
The first computation for this supplement records $2\,974$ finite assertions. It regenerates the two tables of square roots and checks their congruences in a second polynomial basis. We further test the opposite progressions at two periods for each odd $m\le63$, compare the twelve old odd rows, check $62$ individual cyclotomic factors, and repeat the earlier shell and square-root procedure for $m=25,27,29,31$. We then recover the $31$ polynomials for $1\le j\le31$ from the covers at $n=128$ before loading the cyclic answers. Each resulting root is verified in the other polynomial basis. Omitting the second term of $f_a$ fails at $m=1$ and $N=8$.

We give the summation argument, the identification of path characters and the full integral descent in the text. The absolute recognition problem and the general radical inequality remain open here.
%
\section{Two Galois elements at each prime}\label{w24:s155:sec:twoelements}

We give a uniform bound on the number of Galois elements needed for the remaining first-tangent comparison. The elements can be chosen before specifying any word length or precision. Their values are whole power series. The bound on the number of elements places no bound on the number of coefficients to be compared.

Use $G,H,\chi$ of \S\ref{w24:s155:sec:restore}. Set $M=z\Z_p[[z]]$ with the product topology and action $\rho_h f=h f(\Psi_h)$. In this section a cocycle means a continuous map $J:G\to M$ satisfying
\[
                    J_{gg'}=J_g+\rho_{\chi(g)}J_{g'} .
\]
We allow reduction modulo $p^b$ and truncation modulo $z^{d+1}$. The difference $C-r$ in Proposition~\ref{w24:s155:prop:unitdescent} satisfies these hypotheses. For continuity of the period term, each of finitely many Witt digits is a fraction of two sequences whose component stabilizers are open. Thus their orbit maps are continuous in the valuation topology. On fixed digits in $\F_p$ that topology is discrete. This gives the required continuity at every coefficient and precision.

\begin{theorem}[Two elements suffice]\label{w24:s155:th:twoelements}
For every prime $p$ there exist $w_1,w_2\in H$ depending only on the local cyclotomic extension and the choices below, such that for every such cocycle
\[
             J|_H=0\quad\Longleftrightarrow\quad
                         J_{w_1}=J_{w_2}=0 .
\]
The same elements work in all the stated quotients. At two one element can be chosen to reverse $\sqrt5$ and the other to be a commutator of lifts of $-1$ and $5$.
\end{theorem}

\begin{proof}
For $t\in H$ we have $J_{gtg^{-1}}=\rho_{\chi(g)}J_t$. Thus $N=\ker(J|_H)$ is closed and normal in $G$, and $H/N$ is a compact subgroup of the additive target, hence pro-$p$. We use a simple generating test. For a profinite group $D$, write $V_D$ for its maximal elementary abelian $p$-quotient, obtained by killing commutators and $p$th powers and taking the closed quotient. Elements spanning $V_D$ generate every pro-$p$ quotient of $D$ topologically. Indeed a proper closed image would be proper in some finite $p$-group quotient and contained in a subgroup of index $p$. Such a maximal subgroup is normal, since a proper subgroup of a finite $p$-group is strictly contained in its normalizer. Indeed a subgroup acts by left multiplication on the set of its left cosets. The number of fixed cosets, its index in the normalizer, is positive and divisible by $p$ for a proper subgroup. A maximal subgroup is therefore normal and has index $p$. This would give a nonzero linear functional vanishing on the span.

We recall the field calculation behind the elementary quotient. For a field $K$ of characteristic zero containing $\mu_p$ and $D$ its absolute Galois group, the pairing
\[
   V_D\times K^\times/K^{\times p}\longrightarrow\mu_p,\qquad
                  (g,a)\longmapsto g(\sqrt[p]a)/\sqrt[p]a
\]
identifies the second space with the continuous dual with values in $\mu_p$. The kernel consists of $p$th powers by fixed fields. For surjectivity a nonzero character cuts out a cyclic extension of degree $p$. Its generator acts on that extension as a $K$-linear map killed by $X^p-1$, so it has an eigenvector with a nontrivial eigenvalue. A power of this vector gives the required eigenvalue and its $p$th power lies in $K$. The pairing respects simultaneous conjugation and field action.

\emph{The dyadic case.}
Take $D=G$ and $K=\Q_2$. The square classes have basis $-1,2,5$. Indeed odd squares are one modulo eight, and every unit one modulo eight has a square root by Newton correction. The valuation gives the remaining class. The first two classes describe the two characters on the units modulo eight, since $i=\zeta_4$ and $\sqrt2=\zeta_8+\zeta_8^{-1}$. The group of dyadic units is the product of $\{\pm1\}$ and the closed group generated by $5$ by the valuation formula in \S\ref{w24:s155:sec:poles}. Hence its elementary quotient has rank two. The image of $H$ in $V_G$ is the kernel of the projection onto this rank-two quotient, by the universal property of the elementary quotient. We can therefore take $w_1\in H$ reversing $\sqrt5$. Choose $s,b$ of slopes $-1,5$ and set $w_2=sbs^{-1}b^{-1}$. The images of $s,b,w_1$ span $V_G$.

The group $G/N$ is pro-two, being an extension of the unit group by $H/N$. If the two tests vanish it is generated by commuting images of $s,b$. Moreover $J_{s^2}=(1+\rho_{-1})J_s=0$ even at finite precision. Writing $J_s=J(s)$ and similarly for $b$, the second test can equivalently be read as $J_{w_2}=(1-\rho_5)J_s-2J_b$, since $sb=w_2bs$. Consequently the map from $\{\pm1\}\times\Z_2$ sending the two generators to $s,b$ modulo $N$ is surjective and its composite with $\chi$ is an isomorphism. This forces $H/N=1$.

\emph{Odd primes.}
Put $K=\Q_p(\zeta_p)$, $D=\operatorname{Gal}(\overline{\Q}_p/K)$ and $\Delta_0=G/D=\F_p^\times$. Write $\omega$ for its natural character. We claim that as a module over $\F_p[\Delta_0]$,
\[
                 V_D\simeq\F_p[\Delta_0]\oplus\mathbf1\oplus\omega .
\]
To see this use $\pi=\zeta_p-1$, a uniformizer by Eisenstein, and $U_i=1+\pi^i\mathcal O_K$. The valuation contributes a trivial character to $K^\times/K^{\times p}$ and the residue units have order prime to $p$. The map $\mu_p\to U_1/U_2$ is an isomorphism, giving $U_1=\mu_p\times U_2$. Logarithm identifies $U_2$ with $\pi^2\mathcal O_K$. Indeed $v_p(\pi^2)=2/(p-1)>1/(p-1)$, where logarithm and exponential converge and preserve the leading term by the factorial valuation bound. Their formal inverse and product identities then hold by convergence. Modulo multiplication by $p$ this lattice has successive characters $\omega^i$ for $2\le i\le p$, since $g\pi/\pi$ reduces to $\omega(g)$. These run through every character once. The filtrations split by averaging any projection over $\Delta_0$, whose order is invertible. Dualizing with values in $\mu_p$ interchanges the trivial and natural characters and permutes the regular summands, proving the claim.

The quotient $D/H=1+p\Z_p$ is procyclic with generator $1+p$, by successive binomial expansion. Its elementary quotient is one trivial summand. The image of $H$ in $V_D$ is exactly the kernel of the projection to that quotient, since dividing $V_D$ by this image gives the maximal elementary quotient of $D/H$. Thus the image is a regular module plus one copy of $\omega$. Choose $w_1,w_2$ in $H$ mapping to a generator of the regular module and a generator of the extra copy, respectively. All their conjugates have zero value if the two tests vanish. Their conjugates together with a lift of $1+p$ span $V_D$. As $D/N$ is pro-$p$, the generating test shows it is then generated by that lift alone. It maps onto $1+p\Z_p$ taking generator to generator. A procyclic pro-$p$ group with this property is isomorphic to $\Z_p$, and the map is an isomorphism. This gives $H=N$. The converse in both cases is immediate.
\end{proof}

The distinction between the group variable and the coefficient index matters here. Figure~\KLink{two-kernel-values} shows the finite truncation of the two tests. Even after fixing the elements, there is a separate equality in each column.
\KDiagram{two-kernel-values}{The test at two, with $J=C-r$. In each row the entries are the coefficients of a discrepancy series. Vanishing of both rows through degree $d$ gives equality on $H$ through that degree at the chosen precision.}

\begin{corollary}[The size of each dyadic image]\label{w24:s155:cor:fullsigns}
For either of the two integral shears $C$ and $r$ at two, projection of its values on $H$ to the coefficients of odd positive index has image
\[
                        \prod_{m\ {\rm odd}}2\Z_2 .
\]
\end{corollary}
\begin{proof}
Both restrictions are additive and even, and after division by two their reductions coincide by \S\ref{w24:s155:sec:status}. On any finite set of odd indices Corollary~\ref{w24:s155:cor:indep} gives all binary vectors. Choose lifts of the coordinate vectors. Their matrix has odd determinant, so the closed additive image after division by two contains every integral combination over $\Z_2$, by limits of integer multiples. This gives every finite projection. Compactness gives the full product. Surjectivity of the two maps separately does not identify their values on a given Galois element.
\end{proof}

\begin{proposition}[Testing sparse indices at infinite precision]\label{w24:s155:prop:sparse}
Choose an integer unit $a>1$ at $p$ and $b\in G$ of slope $a$. At each index $n$ in any unbounded subset of the positive integers, suppose
\[
       [z^n]J_{b^l w_i b^{-l}}=0,\qquad i=1,2,\quad 0\le l<n ,
\]
as equalities over $\Z_p$. Then $J|_H=0$.
\end{proposition}
\begin{proof}
Over $\Q_p$ set $T(z)=4\asinh^2(\sqrt z/2)$. Its leading term is $z$, and substitution of $z=2\cosh v-2$ shows $T(\Psi_a)=a^2T$. Expand $J_{w_i}=\sum_{k\ge1}c_k T^k$. The tested values are
\[
             \sum_{k=1}^n c_k [z^n]T^k\, (a^{2k+1})^l .
\]
Every multiplier $[z^n]T^k$ is nonzero for $1\le k\le n$. Indeed $-T(-z)=4\arcsin^2(\sqrt z/2)$ has strictly positive rational coefficients in every positive degree by integrating the binomial series for $(1-x^2)^{-1/2}$. Its $k$th power has positive coefficients from degree $k$ onwards. The Vandermonde matrix has distinct nodes in characteristic zero. Hence $c_1,\ldots,c_n$ vanish for each tested $n$. Apply Theorem~\ref{w24:s155:th:twoelements}.
\end{proof}

The last argument divides by a determinant that need not be a unit. We cannot apply it to a sequence of equalities modulo four to obtain an integral comparison at higher precision. The two-element theorem works at fixed precision without division. To compute the actual values we now bring in the geometric interval on five marked points.
%
\section{The kernel character from five marked points}\label{w24:s155:sec:pent}
Theorem~\ref{w24:s155:th:freedom} left an arbitrary cocycle at odd primes. We now use the geometric interval on a larger configuration space. A single matrix entry of the pentagon will give all the coefficients of the shear. We specify the geometric input separately, since an abstract solution of the three inertia conditions need not satisfy it.

Write $H=\ker\chi_p$ in the local Galois group, and set
\[
 W_m(a)=\binom{a+m}{2m}+\binom{a+m-1}{2m}.
\]
As a polynomial in $a$ this is even, has zero constant term and is integer-valued. Equivalently
\[
 [z^m]\Psi_a(z)=W_m(a)\qquad(m\ge1).
\]
Indeed the trace recurrence in $a$ gives the second difference $W_{m-1}(a)$ for $m>1$, and $W_1(a)=a^2$. The binomial formula satisfies the same recurrence with the same values at zero and one.

For $g\in H$ and a nonzero cyclotomic number $c$ in the $p$-power tower, denote by $\kappa_{p^b,g}(c)$ the exponent of $\zeta_{p^b}$ in $g(c^{1/p^b})/c^{1/p^b}$. The compatible roots of unity have the orientation of the interval. The character is independent of the radical chosen. On $H$ it kills all $p$-power roots of unity and also $-1$.

\begin{theorem}[The path on the kernel]\label{w24:s155:th:momentall}
Assume the tangential path action and the geometric pentagon specified below. For every prime $p$, every $g\in H$, every $m,b\ge1$ and every sufficiently large power $N$ of $p$,
\begin{equation}\label{w24:s155:eq:momentall}
 [z^m]r_g=-\sum_{a=1}^{N-1}W_m(a)\,
         \kappa_{p^b,g}(1-\zeta_N^a)\pmod {p^b}.
\end{equation}
It suffices that $W_m$ be periodic modulo $p^b$ with period $N$. Such periods exist by clearing the fixed denominator of the polynomial.
\end{theorem}

\subsection{The five paths and their conventions}
We use the usual Galois pentagon on parenthesized braids as a geometric input, in addition to the path conventions of \cite{w24:s155:P}. Here is the precise form used. Paths are composed rightmost first. In four ordered finite strands, with infinity the fifth point, let $D_I$ be the positive full twist of a consecutive interval of strands. Paths from the real chamber to the indicated collision are taken inside the ordered chamber. For consecutive blocks $A,B,C$ write
\[
 F_{A,B,C}=f_g(D_{AB},D_{BC}).
\]
Here $AB$ is concatenation. Internal twists may be removed from each argument since they commute with both arguments and $f_g$ is in the closed commutator group. Our inputs in this notation are
\begin{align}
 f_g(y,x)&=f_g(x,y)^{-1},\label{w24:s155:eq:dual}\\
 F_{2,3,4}F_{1,23,4}F_{1,2,3}
     &=F_{1,2,34}F_{12,3,4}.\label{w24:s155:eq:pent}
\end{align}
Only the images in the pro-$p$ quotients are required. We make no inference of \eqref{w24:s155:eq:pent} from the inertia classes.

To explain the conventions, reflection of the three-pointed interval by $s\mapsto1-s$ takes the interval to its inverse and exchanges the two loops when based using that interval. This gives \eqref{w24:s155:eq:dual}. In the five-point construction the closure of the chamber of four ordered points modulo translation and positive scale is a pentagon. Indeed the three consecutive gaps, normalized to have sum one, form a triangle, and at the two vertices of triple collision one retains the ratio of the two vanishing gaps. The two chains in Figure~\KLink{pentagon} join the same tangential vertices. On an edge changing $((AB)C)$ to $(A(BC))$, the moving coordinate is the middle point of the three blocks with the outside points normalized to zero and one. The two peripheral loops twist $AB$ and $BC$. A choice of scale inside a block contributes only internal twists. The geometric input identifies the tangential action on this edge with the action on the oriented three-point interval. Transporting all corrections back along the real chamber, the last edge contributes on the left, giving \eqref{w24:s155:eq:pent}. Equivalently one may work modulo the global full twist and then use the matrices below, where this twist acts trivially. The use of tangential specialization and compatibility of this action with the boundary maps is part of the input. The calculation that follows proves the implication of these identities algebraically.
\KDiagram{pentagon}{The two ways of changing the parentheses. The upper route contributes three factors and the lower route two. Each edge records the three blocks that move.}

\subsection{A representation with alternating colors}
Put $T=1+s$ and give the strands colors $t_1,t_2,t_3,t_4=T,T^{-1},T,T^{-1}$ in order. In the module of crossed derivatives of the free group on four meridians put $d(wv)=d(w)+t(w)d(v)$, where $t$ sends each meridian to its color. Start with the four derivatives of the generators as a free basis. Use instead the derivatives $e_j$ of the first $j$ meridians multiplied in order, with $e_0=0$. This is a basis since its change of coordinates is triangular with unit diagonal.

For precision about the representation, cut a disk from a boundary basepoint to its four punctures in order. Going around a consecutive group of cuts gives their product. Twisting the small disk of these punctures once changes the access paths by a turn about its boundary. Thus each enclosed meridian is conjugated by their product and the other meridians are fixed, with the direction chosen so the conjugator is the positive product. Matrices with the images in rows give right substitution. If the disk action is read in the opposite order, precompose the resulting antihomomorphism by reversing paths and reflecting in the real axis. This reverses multiplication and fixes each consecutive full twist. Equivalently the adjacent braid acts on two consecutive generators $u,v$ by $(uvu^{-1},u)$, whose square conjugates both by $uv$. Adjacent substitutions obey the braid relation by substitution, and the reversal of a braid word fixes each consecutive full twist. This gives a homomorphism with the stated rows. Pure braids preserve colors and act trivially modulo $s$. The matrices therefore extend continuously to the pro-$p$ completion, since each image modulo $(p^b,s^d)$ is in a finite $p$-group.

All twists fix $e_4$. Pass to the quotient by this vector. For a twist on indices $a+1,\ldots,b$, put $L=\prod_{a<k\le b}t_k$ and $M_j=\prod_{a<k\le j}t_k$. The only changed rows are
\[
 e_j\longmapsto L e_j+(1-M_j)e_b+(M_j-L)e_a\qquad(a<j<b),
\]
by the derivative of a conjugate. In particular $D_{1234}$ acts as the identity. Write $d=T-1$, $h=1-T^{-1}$ and $z=dh=\Delta(T)$. Denote the images of $D_{12},D_{23},D_{34},D_{123},D_{234}$ by $A,B,C,L,R$ respectively. We obtain
\[
 A=1-dE_{12},\qquad B=1+h(E_{23}-E_{21}),\qquad C=1+dE_{32},
\]
\[
 L=\begin{pmatrix}T&0&-d\\0&T&0\\0&0&1\end{pmatrix},
 \qquad R=\begin{pmatrix}1&0&0\\0&T^{-1}&0\\h&0&T^{-1}\end{pmatrix}.
\]

\subsection{The decisive row}
Write $f=f_g$. For an ordinary commutator word collect the powers of $x$ to the right and put
\[
             f=\prod_j x^{a_j}y^{n_j}x^{-a_j},\qquad
             K(V)=\sum_j n_j V^{a_j}.
\]
Here $K$ is a temporary notation for the winding counts. Both total exponents vanish. The series $K(V)$ at $1$ extends continuously to the closed commutator group over $\Z_p$. Indeed in the semidirect product with first coordinate the total $x$ exponent, send $x$ to $(1,0)$ and $y$ to $(0,1)$ with multiplication $(a,F)(b,G)=(a+b,F+V^aG)$. Each finite truncation and precision factors through a finite $p$-group by reducing the exponent modulo a sufficiently large power of $p$. This also proves independence of collection.

The two square-zero differences $A-1,B-1$ satisfy the same alternating multiplication for the first row as the two letters in \eqref{w24:s155:eq:letter}. More explicitly $(A-1)(B-1)=z(E_{11}-E_{13})$, while a word beginning with $B-1$ kills $e_1$. The pure $X$ coefficient is zero and the top-left series of $f$ in the two-row algebra is one on $H$ by Theorem~\ref{w24:s155:th:trace}. Consequently
\[
             e_1 f(A,B)=e_1-d r_g(z)e_2,\qquad e_3 f(A,B)=e_3 .
\]
Also $e_1 f(B,C)=e_1$. The matrices $L,R$ act on the span of $e_1,e_3$ with row sums one, and on $e_2$ by scalars. Thus
$e_1 f(L,R)=(1+w)e_1-w e_3$ for a series $w$.

Set $J=E_{12}+E_{32}$, so $J^2=0$. The two remaining factors are computed by
\[
 [L,C]=1-zJ,\quad LJL^{-1}=T^{-1}J,\quad CJC^{-1}=J,
\]
\[
 [A,R]=1+d^2J,\quad RJR^{-1}=TJ,\quad AJA^{-1}=J .
\]
Here $[a,b]=aba^{-1}b^{-1}$. If $[a,b]=1+kJ$, conjugation by $a$ multiplies $J$ by $v$ and $b$ fixes it, then
\[
 f(a,b)=1+k\,K(v)/(v-1)\,J.
\]
Indeed $[a^j,b]=1+k(v^j-1)/(v-1)J$ for every integer $j$. The commutator factors add and the residual powers of $b$ cancel. The quotient is integral by $K(1)=0$. Apply this rule first to $(L,C)$ and then to $(R,A)$ using \eqref{w24:s155:eq:dual}. It gives
\[
 f(L,C)=1+dK(T^{-1})J,\qquad f(A,R)=1+dK(T)J .
\]
Now \eqref{w24:s155:eq:pent} reads $f(B,C)f(L,R)f(A,B)=f(A,R)f(L,C)$. Its first row is
\[
 (1+w)e_1-(1+w)d r_g e_2-w e_3
                 =e_1+d\big(K(T)+K(T^{-1})\big)e_2.
\]
Thus $w=0$. Cancelling $d$ over $\Z_p[[s]]$ gives the full series identity
\begin{equation}\label{w24:s155:eq:Kidentity}
             r_g(\Delta(T))=-K(T)-K(T^{-1}).
\end{equation}
We cancel before truncating. Substitution by $\Delta(T)$ is injective. On ordinary collected words the right side has coefficient $-\sum_j n_j W_m(a_j)$ in the trace variable. This conclusion for the left side uses the pentagon.

\subsection{Reading the winding counts}
On the spatial cover $t^N=s_{\rm sp}$ label the initial sheets by $\zeta_N^j$. For $1\le a<N$ adjoin a $p^b$th root of $1-\zeta_N^a t$. The initial branch equal to one has coefficients fixed by $H$. At the terminal tangent on the positive lift it has value a $p^b$th root of $1-\zeta_N^a$. Hence continuation by $b^{-1}g(b)$, using $b$ here for the interval, adds $\kappa_{p^b,g}(1-\zeta_N^a)$ to the exponent. In the collected conjugate $x^j y^n x^{-j}$ the rightmost path goes to sheet $-j$. It detects the simple zero exactly at $j=a\bmod N$ and then contributes $n$. These are finite $p$-group actions, so the equality passes to the closure. The residue class zero has weight zero. This proves Theorem~\ref{w24:s155:th:momentall}.

\begin{example}[An ordered sum in weight five]\label{w24:s155:ex:pair}
For the collected word put $D=\sum_{i<j} n_i n_j a_i a_j(a_i-a_j)$. The coefficient of $z$ in the conjugate matrix is $n_i(a_i,1)^t(1,-a_i)$. Multiplying shows that the second upper coefficient of $f$ is $D$. Since the top-left entry is one on $H$, \eqref{w24:s155:eq:Kidentity} gives
\[
                     12D+\sum_i n_i(a_i^4-a_i^2)=0
\]
on the actual interval, by continuity. In contrast, writing $u_j=x^jyx^{-j}$, the word $[u_1,u_2][u_{-2},u_{-1}]$ has every single winding count zero and $D=-8$. The top-left quadratic contributions $3,-3$ cancel. This word fails the asserted identity by $-96$, so counting windings alone on arbitrary words cannot prove it.
\end{example}
%
\section{The first precision in every odd characteristic}\label{w24:s155:sec:odd}
We compare Theorem~\ref{w24:s155:th:momentall} with the prime primitive. A deeper cyclotomic level permits the index to be arbitrary, even if the denominator of the ordinary polynomial $W_m$ is divisible by $p$.

\begin{theorem}\label{w24:s155:th:oddall}
Let $p$ be an odd prime. Under the path inputs of \S\ref{w24:s155:sec:pent} and the cyclic and period hypotheses of \S\ref{w24:s155:sec:restore}, $C_g=r_g$ modulo $p$ on $H$ in every degree. A unique adjustment of constants modulo $p$ makes the equality hold on the full group. The two regular comparisons at the first tangent are then intertwined over $\mathcal R_p$ in every finite length.
\end{theorem}

\subsection{Collecting the shells}
Fix $m$. Put $b_m=[z^m]d_F$, and on the units of $\Z_p$ put
\[
          W(a)=\sum_{\ell\ge0}W_m(p^\ell a).
\]
The sum converges uniformly and is finite at each precision since the polynomial $W_m$ has a factor $a^2$ over $\Q$ and a fixed denominator. It is even. Extend it by zero off the units. Let $N$ be a sufficiently large power of $p$ so that $W\bmod p$ is periodic modulo $N$. A sum over $a$ in this section uses the unit representatives $1\le a<N$.

In \eqref{w24:s155:eq:momentall} group the exponents by their $p$-adic order $\ell$. At level $p^k$, the points in that shell are primitive points of order $p^{k-\ell}$. For each fixed surviving $\ell$, increase $k$ until $p^{k-\ell}$ is a multiple of $N$ and each weight in that shell is constant modulo $p$ on the corresponding progressions. Multiplying the factors on a progression uses
$\prod_{\omega^{M}=1}(1-\omega x)=1-x^M$.
Consequently the path coefficient modulo $p$ is $-\kappa_{p,g}(L)$, where
\begin{equation}\label{w24:s155:eq:oddunit}
                 L=\prod_a(1-\zeta_N^a)^{W(a)} .
\end{equation}
We use arbitrary integer lifts of the weights modulo $p$ in this expression.

On the cyclic side write $q=1+u$ and $U=u^p$ in characteristic $p$. Two Laurent series differing by an element of $u\F_p[[u]]$ will be denoted by $\equiv_+$. Such a difference is $(\varphi-1)$ of a series fixed by $H$, by summing successive Frobenius powers with a minus sign. Likewise a term $\varphi^\ell D$ can be replaced by $D$ when computing the kernel character, by telescoping. These observations also hold at finite Witt precision with the corresponding $U=Q-1$ of \S\ref{w24:s155:sec:restore} in place of $u$.

Differentiate the prime primitive \eqref{w24:eq:primitive} at $Z=1$. Since its exponential has value one, the derivative is that of its logarithm. The three factors in the multiplier are $-1/m$, the coefficient $\binom{r+m-1}{2m-1}$ in $K(Y)^m$, and the exponent $r$ from differentiation. Their product is $-W_m(r)$. This identity is taken over $\Q_p$ before reduction, so no invertibility of $m$ is needed. Removing the Frobenius powers of the shells as just explained, $b_m$ has the same kernel character as
\begin{equation}\label{w24:s155:eq:Wprimitive}
 B=-\sum_{i=1}^{p-1}\sum_{j\ge0} U^{j-1}
       \left.\sum_{v\ge1} W(v)c_j^*(v)Y^v\right|_{Y=q^i}.
\end{equation}
Each inner sum is first formed as a rational generating function at zero. Figure~\KLink{shells} shows why the two operations on the shells lead to the same weight.

\KDiagram{shells}{A shell of order $\ell$ at level $p^k$. On the left, multiplication over each fiber lowers the order of the roots. On the right the Frobenius translates give one class modulo additive differences. The two operations leave the exponent $W_m(p^\ell a)$.}

\subsection{Two finite sums}
Put $V=u^N$. For $j<N-1$ the coefficient $c_j^*(v)$ on the units depends only on $v\bmod N$ by $(1+T)^N=1+T^N$ in characteristic $p$. For $j\ge N-1$, the factorial cutoff and the degree $2m$ of each integer-valued polynomial $W_m(p^\ell v)$ give the lower order bound
\[
             p(j-1)-p(1+\lfloor j/(p-1)\rfloor)-2m .
\]
Indeed the Newton degree before multiplication is at most $p(1+\lfloor j/(p-1)\rfloor)-1$, and summation of degree $k$ costs $k+1$ powers of $1-Y$. The bound is positive for all $j\ge N-1$ after increasing $N$. On the first range sum by progressions, with denominator $1-q^{iN}$ of order $N$. Extending the resulting sum on representatives to all $j$ costs only terms of order at least $p(N-2)-N>0$. By the defining reciprocal series,
\begin{equation}\label{w24:s155:eq:finiteW}
 B\equiv_+\sum_{a,i}\frac{W(a)q^{ai}}
                          {(1-q^{pa})(1-q^{iN})},
             \qquad 1\le i<p .
\end{equation}
Let $h(X)=\sum_{i=1}^{p-1}X^i/i$ over $\F_p$. We have
\[
 \frac1{1-q^{iN}}=\frac{-V^{-1}-1/2}{i}+\frac12+V E_i(V),
             \qquad E_i\in\F_p[[V]] .
\]
The last term contributes positive order since $N>p$. For the middle term, twice its contribution is
\[
 \sum_a W(a)\left(\frac1{1-q^a}-\frac1{1-q^{pa}}\right).
\]
This follows by summing the finite geometric series in $i$. The function $\sum_a W(a)/(1-q^a)$ is regular, since the coefficient of its only possible pole is $-\sum_a W(a)/a=0$ by the pairing $a,N-a$. Subtracting its Frobenius translate kills its constant. We conclude
\begin{equation}\label{w24:s155:eq:reducedW}
 B\equiv_+(-V^{-1}-1/2)
                \sum_a W(a)\frac{h(q^a)}{1-q^{pa}}.
\end{equation}
The pole order is at most $N+p-1$ since $h(1)=0$.

\subsection{The sign of the additive character}
Choose $N>8p$, increasing it as above. Write $\xi=\zeta_{pN}$, $\pi=\xi-1$, $\delta=\zeta_p-1$, and normalize $v(\pi)=1$. Thus $v(p)=e=(p-1)N$ and $v(\delta)=N$. Set
\[
 \Theta^p=L,\qquad Y=\Theta\prod_a(1-\xi^a)^{-W(a)},\qquad
 h_0(X)=\frac{1-X^p-(1-X)^p}{p}.
\]
The integral polynomial $h_0$ reduces to $h$. Let $B_0$ lift the nonpositive Laurent part of \eqref{w24:s155:eq:reducedW}. We claim
\begin{equation}\label{w24:s155:eq:Ycert}
             v\big((Y^p-1)/\delta^p-B_0(\pi)\big)>0 .
\end{equation}
Indeed $Y^p=\prod_a(1+p h_0(\xi^a)/(1-\xi^a)^p)^{W(a)}$, taking nonnegative lifts. Each correction has order at least $e-p$. Products of two have order at least $2(e-p)>pN$. In the linear term we have
\[
 \frac{p}{\delta^p}
 =-\delta^{-1}\big(1+(p-1)\delta/2+O(\delta^2)\big)^{-1}
 =-\pi^{-N}-1/2+\text{an error of order greater than }p .
\]
For the last estimate use $\delta=(1+\pi)^N-1$. Each intermediate coefficient at $j$ has $p$-adic order $v_p(N)-v_p(j)$, so $v(\delta-\pi^N)\ge e+N/p$. The loss in the inverse is $2N$, leaving at least $N/p>p$ if we take $N>p^2$, as we may. The sign of the constant follows from $(p-1)/2\equiv-1/2\bmod p$. Multiplication by $h_0(\xi^a)/(1-\xi^a)^p$ loses at most $p-1$. The resulting formal expression before substituting $\pi$ has pole order at most $N+p$, and reduces to \eqref{w24:s155:eq:reducedW}. Different lifts change its value by terms of order at least $e-N-p>0$. This proves the claim.

Put $y=(Y-1)/\delta$. The residue of $Y$ is one. If $0<v(Y-1)<N$, the unique term of least order in $Y^p-1$ is $(Y-1)^p$. Hence $v(y)\ge-(N+p)/p$, also true when $v(Y-1)\ge N$. The linear coefficient $p/\delta^{p-1}$ differs from $-1$ by a term of order at least $N$. For $2\le j<p$ the coefficient $\binom pj\delta^{j-p}$ has order $(j-1)N>j(N+p)/p$. It follows that
\[
                         v(y^p-y-B_0(\pi))>0 .
\]

Choose $\alpha^p-\alpha=B$ in the characteristic-$p$ period field and $s=N/p+2$. Then $u^s\alpha$ is integral. Lift its coordinate at $\xi$ to the valuation ring and divide by $\pi^s$ to get $w$. The integral equation for $u^s\alpha$ gives $v(w^p-w-B_0(\pi))>0$ since $e-ps>0$. All mixed terms in $(w-y)^p$ have order at least $e-ps$. Thus $w-y$ is integral with residue in $\F_p$. For $g\in H$ we have
\[
 g(y)-y=Y\,\frac{\zeta_p^{\kappa_{p,g}(L)}-1}{\delta}
                              \equiv\kappa_{p,g}(L)
\]
in the residue field. The same holds for $g(w)-w$. As $g\alpha-\alpha$ belongs to $\F_p$, its value is recovered by this reduction, the coordinate error after division having order at least $e-s$. On $H$ the sign in $C_g=S-gS$ now gives $[z^m]C_g=-\kappa_{p,g}(L)$. This is exactly the path value from \eqref{w24:s155:eq:oddunit}.

The level was chosen separately for each $m$. This suffices for equality of the entire series, without a single finite level for all indices. Proposition~\ref{w24:s155:prop:unitdescent} and Lemma~\ref{w24:s155:lem:extendperiod} finish the proof of Theorem~\ref{w24:s155:th:oddall}.

\begin{example}
At $p=3$, $m=1$, one may use the three-sheeted cover to read the path. The two exponents are one modulo three and $(1-\zeta_3)(1-\zeta_3^2)=3$. Thus the common answer is $-\kappa_{3,g}(3)$. The deeper level in the proof eliminates any exceptional small-prime estimate.
\end{example}
%
\section{The second Witt digit at two}\label{w24:s155:sec:quartic}
At two an opposite pair carries a factor of two. After division we shall work with two Witt digits. We keep the sign throughout, since the two possible orientations of a fourth root have the same quadratic reduction.

\begin{theorem}[Comparison on the kernel modulo eight]\label{w24:s155:th:eight}
Under the inputs of Theorem~\ref{w24:s155:th:momentall} and \S\ref{w24:s155:sec:restore}, $C_g=r_g$ modulo eight for $g\in H$ in every degree at the first tangent. The assertion concerns the cyclotomic kernel.
\end{theorem}

\subsection{One pair of progressions}
Fix $m$ and use $W(a)=\sum_{\ell\ge0}W_m(2^\ell a)$ on odd arguments. Choose $N$ a power of two at least $1024$ such that the surviving weights are periodic modulo eight with period $N$. By the norm grouping of \S\ref{w24:s155:sec:odd}, followed by pairing $a,N-a$, we have
\begin{equation}\label{w24:s155:eq:quarticpath}
 \frac{[z^m]r_g}2=-\sum_{\substack{0<a<N/2\\ a\ {\rm odd}}}
           W(a)\kappa_{4,g}(1-\zeta_N^a)\pmod4 .
\end{equation}
Indeed opposite factors differ by a root of unity with trivial Kummer character on $H$.

On the cyclic side, after removing the Frobenius translates, each shell is summed as in \eqref{w24:s155:eq:Wprimitive}, with $q^2-1$ replacing $U$. Reflection in Lemma~\ref{w24:s155:lem:reflectsum} applies modulo eight to each progression before halving. We justify the extra precision. In the expansion \eqref{w24:s155:eq:prog}, give $T$ weight two. For $s=(1+T)^N-1$ the leading term is $T^N$ and all other terms carry a factor two. In any product or inverse expansion at most two errors carrying such a factor survive. Thus $s^d$ costs at most $4N$ below its leading weight $2Nd$, and $(1-q^N)^{-d-1}$ costs at most $2N$ beyond $N(d+1)$. The denominators $(1-t^a)^{j+1}$ at $t=q^2$ cost $2(j+1)+O(1)$, since $a$ is odd. The substitution $T=u^2+2u$ loses at most two further orders. These bounds tend to positive infinity in the sum since $j\le d$ and $N>2$. For the substitution $Q=t/q$ in the reflection proof, each additional power of $s$ costs one extra denominator $1-q^{-N}$ and has net gain $N$ before the same bounded losses. Negative-half summation in the Newton basis is an integral identity, so reflection follows unchanged. The class of the cyclic coefficient is therefore represented by
\[
                2\sum_{0<a<N/2,\ a\ {\rm odd}} W(a)F_a(q,q^2)
                         \pmod8.
\]
Here and below a change by $(\varphi-1)$ of an $H$-fixed element does not alter the kernel character. We remove the translates at precision eight before choosing the displayed even representative.

Put $x=q^a$, $c=q^N-1$. Modulo four and modulo positive powers of $u$, we claim
\begin{equation}\label{w24:s155:eq:Ffour}
 F_a(q,q^2)\equiv_+
       -\frac{x(1+x^2)}{(1-x^2)^2 c}-\frac{x^3}{(1-x^2)^2}.
\end{equation}
As in the expansion following \eqref{w24:s155:eq:prog}, the $j$th term is
\[
 \frac{x^{2j+1}}{(1-x^2)^{j+1}}
     \left.\nabla_l^j\frac1{1-(1+c)^{2l+1}}\right|_{l=0}.
\]
For $n=2l+1$ the first two terms of the fraction are $-1/(nc)+l/n$. Modulo four, $1/n=1+2l$ and $l/n=-l$. The differences of this affine expression give \eqref{w24:s155:eq:Ffour}. To bound the discarded terms, the coefficient of $c^s$ in $[2l+1]_{1+c}$ has Newton degree at most $s+1$ modulo four and at most $s$ modulo two, including $s=0$. The same bounds hold in its reciprocal. Indeed its constant coefficient has inverse $1+2l$ modulo four. In each product of Newton expansions the parts exceeding the binary degree bound carry a factor two, so at most one such part survives. Consequently a term $c^k$ of the discarded tail has $k\ge1$ and can contribute only at $j\le k+2$. After specialization it has order at least $Nk-N/2-2(j+1)-1>0$. This proves the claimed precision.

\subsection{Two polynomial coordinates}
In this calculation $x,c$ in characteristic two mean $(1+u)^a,u^N$. Write $X=(1-x)^{-1}$, $R=X-1$. Use the following lifts of two characteristic-two expressions:
\begin{align}
 f&=c^{-1}XR+XR^3,\label{w24:s155:eq:fcoord}\\
 h&=c^{-3}(X^4+X^2)+c^{-2}(X^8+X^2)
              +c^{-1}(X^6+X^2)\notag\\
   &\hspace{22mm}{}+X^8+X^6+X^4+X^2 .\label{w24:s155:eq:hcoord}
\end{align}
These are the Witt coordinates of the right side of \eqref{w24:s155:eq:Ffour}. Here is a direct check. For an integral expression $D$ in the multiplicative lift of $q$, the second coordinate is $(\varphi D-D^2)/2\bmod2$, by the first two Witt polynomials. Set
\[
 a_0=x(1+x^2)/(1-x^2)^2,\qquad a_1=x^3/(1-x^2)^2,
\]
and use primes for $x\mapsto x^2$. Since $\varphi c=c^2+2c$, the second coordinate of $-a_0/c-a_1$ is
\[
  a'_0/c^3+(a'_0+a_0^2)/(2c^2)+a_0a_1/c+(a'_1+a_1^2)/2\pmod2 .
\]
Substitution of $x=R/X$ gives \eqref{w24:s155:eq:hcoord}, since $(X^2-R^2)^2$ and $(X^4-R^4)^2$ are one modulo four. The first coordinate gives \eqref{w24:s155:eq:fcoord}. A solution $(A,B)$ of the Witt equation consequently satisfies
\begin{equation}\label{w24:s155:eq:Witt2}
                   A^2+A=f,\qquad B^2+B=h+fA .
\end{equation}
Addition of a constant with digits $(b_0,b_1)$ adds $b_0$ to $A$ and $b_1+b_0A$ to $B$. The constant is $b_0+2b_1$ modulo four.

\subsection{A uniform certificate}
Use $\eta=\zeta_{16N}$ and now specialize
\[
 \pi=\eta-1,\qquad c=\eta^N-1,\quad x=\eta^a,\quad X=(1-x)^{-1},
 \quad i=(1+c)^4 .
\]
Normalize $v(c)=1$, so $v(2)=8$, $v(\pi)=1/N$ and $v(X)=-1/N$. In mixed characteristic use the lifts in \eqref{w24:s155:eq:fcoord}--\eqref{w24:s155:eq:hcoord}. Choose $\alpha^2+\alpha=f$ and put $\alpha'=-1-\alpha$. Thus $v(\alpha)=-1/2-1/N$, since $v(f)=-1-2/N$. Write $D^*$ for substitution of $\alpha'$ in $D$. The table defines three polynomials. An entry in row $r$ is the set of exponents $j$ of $c^r X^j$, all with coefficient one. A dash denotes an empty set.
\begin{center}
\small
\begin{tabular}{@{}rlll@{}}
\toprule
$r$&$G$&$B_0$&$B_1$\\\midrule
0&0&0&--\\
2&--&0,2&--\\
3&--&1,2&--\\
4&0,4&1,2,3&0\\
5&--&1,3&--\\
6&2,4&1,2,5,6&0,2\\
7&1,2&5,6&1,2\\
8&1,3,6&3,4,6,7,10,12&1,2,3\\
10&0,6&--&--\\
11&5,6&--&--\\
12&5,6,7,8,10,12&--&--\\
13&3,4,5,6&--&--\\
14&0,6,7,10,12&--&--\\
15&1,2,3,4,6,7,8&--&--\\
16&1,2,4,5,8,9,14,20,24&--&--\\
\bottomrule
\end{tabular}
\end{center}

\begin{lemma}\label{w24:s155:lem:quartercert}
Put $D=B_0+B_1\alpha$, $L=X^{16}-(X-1)^{16}$, and $J=1+4(h+f\alpha)$. The following strict bounds hold:
\begin{align}
 v\big(L-G^2(1+4f)\big)&>24,\label{w24:s155:eq:certG}\\
 v\big(G(1+2\alpha)-D^2J\big)&>16,\label{w24:s155:eq:certB}\\
 v\big(iD-D^*(1+2\alpha)\big)&>8.\label{w24:s155:eq:certsign}
\end{align}
\end{lemma}
\begin{proof}
We give the finite polynomial division, including a way to check it with integer arithmetic. Multiply pairs representing $a+b\alpha$ by
\[
 (a,b)(d,e)=(ad+bef,\ ae+bd-be).
\]
For each residual expand in $c,X$ using this rule. Remove negative powers by multiplying by $c^4$. For each coefficient of $X^j$ separately divide by $(1+c)^8+1$, replacing $c^r$ from the highest power down by
\[
        -2c^{r-8}-\sum_{k=1}^7\binom8k c^{r-8+k}\qquad (r\ge8).
\]
For a surviving coefficient $a_{rj}$ use the score $r+8v_2(a_{rj})-4$, and subtract $1/2$ in the second member of a pair. The minimum scores in the three rows, before allowing for the valuation of $X$ and the small extra loss from $\alpha$, are respectively
\[
                     25,\qquad 33/2,\qquad 9 .
\]
For example the minimum in the second residual occurs in its $\alpha$ coefficient, at powers $1,3$ of $X$. The same recursion modulo $256$ suffices, since a lost coefficient has score at least $64-4-1/2$. All powers of $X$ in the expanded expressions are at most $64$. Thus subtracting at most $65/N$ from each minimum still gives the three strict bounds. The table and recursion are reproduced by the exact checker accompanying the paper.
\end{proof}

The third residual is essential. The first two determine a radical with a prescribed square. Figure~\KLink{orientation} shows how the remaining sign is determined.
\KDiagram{orientation}{The certificate has three different precision requirements. Horizontal distances measure the excess over the required order with $v(c)=1$, before the loss of at most $65/N$. Reversing $i$ loses the strict inequality in the last row.}

\subsection{Passing to the period field}
Take $\theta^4=L=X^{16}(1-\zeta_N^a)$. Its fourth-root character on $H$ is that of $1-\zeta_N^a$. Both $D$ and $G$ are units by their table. The two candidates $\pm G(1+2\alpha)$ differ by a quantity of valuation eight. By \eqref{w24:s155:eq:certG} the product of their differences from $\theta^2$ has valuation greater than $24$. Choose the sign, or equivalently the root $\alpha$, so that
\[
                 v(\theta^2-G(1+2\alpha))>16 .
\]
Set $y=(\theta/D-1)/2$. Then \eqref{w24:s155:eq:certB} gives
\[
                     v(y^2+y-h-f\alpha)>0 .
\]
In particular, $v(y)>-2$, since $v(h)>-4$ and $v(f\alpha)>-4$.

For $g\in H$ write $g\theta=i^\nu\theta$, $\nu=b_0+2b_1$, $b_j\in\{0,1\}$. The choice of $\alpha$ shows that $g\alpha=\alpha$ for even $\nu$ and $g\alpha=\alpha'$ for odd $\nu$. In the first case $g(y)-y$ has residue $b_1$. In the second case
\[
 g(y)-y=\frac{(-1)^{b_1}iD/D^*-1}{2}(1+2y).
\]
By \eqref{w24:s155:eq:certsign} this differs from $\alpha+b_1$ by a quantity of positive valuation. Here $2y$ has order greater than six, and replacing $-\alpha-1$ by $\alpha+1$ changes the expression by a term of positive order. Thus in both cases
\[
              v\big(g(y)-y-b_0\alpha-b_1\big)>0.
\]

To see that this computes the two Witt digits, solve \eqref{w24:s155:eq:Witt2} in $\mathcal F_2$. The pole bounds give $u^N A$ and $u^{2N}B$ integral. Lift the coordinates at $\eta$ of these two integral elements and divide by $\pi^N,\pi^{2N}$, respectively, to obtain $w,t$. The coordinate equations imply
\[
 v(w^2+w-f)\ge6,\qquad v(t^2+t-h-fw)\ge4 .
\]
Indeed clearing the two equations costs $2N,4N$ powers of $u$, respectively. The rational denominators in $X$ are powers of $1-q^a$, which is $u$ times a unit with integral inverse series. Thus these cleared equations specialize modulo two before division. The roots of $Z^2+Z-f$ have unit difference. We may translate the Witt solution by a constant to obtain $v(w-\alpha)\ge6$, since the translation of its first coordinate by one swaps the two reductions. Then $v(t^2+t-h-f\alpha)>0$, so $t-y$ is integral with residue in $\F_2$. This follows by subtraction since $v(2y)>6$. Its residue is fixed by $H$.

The Witt difference between the transformed solution and the original one is constant. Its first digit is read from $g(w)-w$, and its second from $g(t)-t-b_0 w$ by the Witt addition law. Coordinate errors after division have positive valuation. The two digits are therefore precisely $(b_0,b_1)$. We have computed the character of $gS-S$ for the representative $F_a$ modulo four. Restoring the factor two and reversing the sign for $C$ gives \eqref{w24:s155:eq:quarticpath}. This proves Theorem~\ref{w24:s155:th:eight}.

\begin{example}
In degree one at two, formula \eqref{w24:s155:eq:momentall} with $N=8$ gives $-\kappa_{8,g}(2)$. The product over the odd indices is $2$, and the factors at $2,6$ have product $2$ and weight four. The resulting $-5\kappa_{8,g}(2)$ equals the stated value since $H$ fixes $\sqrt2$.
\end{example}
%
\section{Extension tests and the scope of the comparison}\label{w24:s155:sec:scope}
\subsection{The remaining unit test at two}
Choose the simultaneous solution of \S\ref{w24:s155:sec:status} modulo four, lifted to an integral solution as in \S\ref{w24:s155:sec:restore}. Write $J_g=C_g-r_g$. Thus $J$ is divisible by four on the whole group. Under Theorem~\ref{w24:s155:th:eight}, its reduction modulo eight vanishes on $H$. Take lifts $s,b$ of $-1,5$ respectively.

\begin{proposition}\label{w24:s155:prop:eightunit}
In the full series module one has $J_s=0\bmod8$. The remaining obstruction to equality after a change of constants modulo eight is the class
\[
       [J_b/4]\ \in\ z\F_2[[z]]/(1-\bar\rho_5)z\F_2[[z]].
\]
In particular the coefficients in degrees one and two must vanish. Agreement on the commutator $[s,b]$ modulo sixteen suffices to remove the obstruction.
\end{proposition}
\begin{proof}
By the commutator formula of Theorem~\ref{w24:s155:th:twoelements},
$(1-\rho_5)J_s=2J_b\bmod8$. Therefore $J_s/4\bmod2$ is fixed by substitution by $\bar\Psi_5=z+z^3+z^5$. A nonconstant term $z^m$, $m=2^e a$ with $a$ odd, first changes at $m+2^{e+1}$. This index has valuation $e$, so the indices of first change are distinct. In a nonzero series the least such index cannot cancel. Thus $J_s=0\bmod8$. A change $B-\rho_hB$ preserving this equality has $2B=0\bmod8$, hence $B=4T$ at this precision. Its effect on $J_b/4$ is exactly the displayed image. The two slopes topologically generate the units, and the kernel equality is unchanged. Finally if $J_{[s,b]}=0\bmod16$ take $B=-J_s/2$ over the integral ring. Then $J_s$ is killed and the adjusted $J_b$ equals $-J_{[s,b]}/2$, divisible by eight.
\end{proof}

\subsection{What a further cover must measure}
For a determinant-one matrix $M$ write $R(M)=M_{12}/M_{11}$ when defined. If $N_{11}=a,N_{21}=c$, direct multiplication gives
\begin{equation}\label{w24:s155:eq:rowlift}
         R(MN)=R(N)+\frac{R(M)}{a(a+cR(M))}.
\end{equation}
On matrices congruent to one modulo two this is additive modulo eight. Indeed $a^2-1$ and $acR(M)$ are multiples of four. The following obstruction shows why replacing square roots by successively higher radicals on the same cover is insufficient:
\[
 [x^2,y^2]=
 \begin{pmatrix}1+4z+16z^2&-8z\\8z^2&1-4z\end{pmatrix},
 \qquad R([x^2,y^2])=-8z\pmod{16}.
\]
The entire dihedral cover subgroup cannot be treated as abelian for this observation at precision sixteen. This does not contradict \eqref{w24:s155:eq:Kidentity}, which uses the five-point relation on the Galois paths.

For a finite coefficient ring truncated in $z$ let $I$ be a nilpotent ideal. On the subgroup with first row $(1,0)$ modulo $I$, \eqref{w24:s155:eq:rowlift} is additive modulo $I^2$ because $R(M)\in I$ and $a=1\bmod I$. If a reference word $W$ with first column $(a,c)^t$ agrees with the top row of a path $f$ modulo $I$, then
\[
 R(fW^{-1})=\frac{a^2(R(f)-R(W))}{1-ac(R(f)-R(W))}
                   \equiv a^2(R(f)-R(W))\pmod {I^2}.
\]
Thus an abelian calculation on a smaller subgroup recovers a further block. This construction by itself does not evaluate the required characters.

\subsection{A separate test for mixed arrows}
A comparison at the first tangent is an assertion about one restriction. We record the obstruction to extending an objectwise identification across the next square-zero ideal. It applies also when a tangent comparison holds at every prime.

\begin{proposition}[The discrepancy on an arrow]\label{w24:s155:prop:thickening}
Let two finite locally free representations of a groupoid be identified on a quotient by a square-zero ideal $\mathcal I$. Suppose we have lifted this identification on objects, locally if necessary. In the resulting common frames write $A_\gamma,B_\gamma$ for the two arrow maps in the direction from source to target. The matrices
\[
       c_\gamma=B_\gamma A_\gamma^{-1}-1
         \in\mathcal I\operatorname{End}(E_{t(\gamma)})
\]
satisfy $c_{\gamma\delta}=c_\gamma+\operatorname{Ad}(A_\gamma)c_\delta$ on composable arrows with all entries pulled back there. There exists a compatible correction of the chosen lifts if and only if this cocycle is a coboundary, including the overlaps of the chosen frames. If one exists, all such lifts form a torsor under the invariant sections of $\mathcal I\operatorname{End}(E)$.
\end{proposition}
\begin{proof}
Substitute $B_\gamma=(1+c_\gamma)A_\gamma$ in the composition law and discard products of two ideal entries. Changing the object frames by $1+t_x$ on the second system adds $t_{t(\gamma)}-\operatorname{Ad}(A_\gamma)t_{s(\gamma)}$. The inverse is $1-t_x$, so every such correction is permitted. Taking the difference between two corrections gives the invariance condition. With local frames the transition arrows give the same calculation on their common refinement.
\end{proof}

In particular, a loop acting by the identity on the reduced fiber detects an unalterable value of the discrepancy. On the test with $[\delta]$ of \S\ref{w24:s155:sec:bounds}, this says precisely that any mismatch on a witness reducing to the identity survives every change of the lifted identification. A positive comparison needs the actual action on these arrows. The proposition does not supply this action or a lift on the whole site.

\subsection{Boundary of the results}
The odd-prime theorem gives one residue digit in every length. At two the full group and the descended regular lattice are compared modulo four. The kernel comparison extends to eight. The next tasks are integral control of the characters, the action on moving charts and nilpotent witnesses, and recovery of the primitive normal lattice together with the real measurement and degree. Equality of determinants does not force equality of lattices, as the example in Supplement~154 shows. None of the preceding local comparisons proves independent absolute recognition.

\clearpage
\endgroup

\KMfinish

%% file: src/chapters25-27.tex
\KMstart{25}
\def\KMchap{25}\def\KMguide{kmpart7}\def\KMpart{VII}\def\KMrunning{Deformation forests}\def\KMbridge{The integral descent problem led us to compare data at different primes. We now fix a coefficient prime and reduce a lift modulo successive powers of a uniformizer. At each step a branch can split or end. An infinite branch records compatible choices at all precisions.}
\def\chaptername{Chapter 25\space\textperiodcentered\space\S}
\KMarticle
\KMreset{classicalinput}
\KMreset{conjecture}
\KMreset{corollary}
\KMreset{definition}
\KMreset{example}
\KMreset{lemma}
\KMreset{numericalcertificate}
\KMreset{proposition}
\KMreset{remark}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother

\allowdisplaybreaks

\hypersetup{
  pdftitle={Projector-Resolved Seed Calculus X},
  pdfauthor={Komorebi P.},
  pdfsubject={Universal residual seeds, deformation forests, directed transport, seed zeta functions, companion completion, compatible carriers, and finite occupancy},
  colorlinks=true,
  linkcolor=black,
  citecolor=black,
  urlcolor=black
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{classicalinput}[theorem]{Classical Input}
\newtheorem{numericalcertificate}[theorem]{Exact check}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Ocal}{\mathcal O}
\newcommand{\mfrak}{\mathfrak m}
\newcommand{\F}{\mathbf F}
\newcommand{\Z}{\mathbf Z}
\newcommand{\Q}{\mathbf Q}
\newcommand{\C}{\mathbf C}
\newcommand{\Spf}{\operatorname{Spf}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Frob}{\operatorname{Frob}}
\newcommand{\WD}{\operatorname{WD}}
\newcommand{\HT}{\operatorname{HT}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\red}{\operatorname{red}}
\newcommand{\Def}{\operatorname{Def}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\srank}{\operatorname{srank}}
\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\SCC}{\operatorname{SCC}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\Sys}{\mathscr S}
\newcommand{\Forest}{\mathfrak F}
\newcommand{\Compat}{\mathfrak C}
\newcommand{\Packet}{\mathfrak P}

\setlist[itemize]{leftmargin=1.55em,itemsep=0.20em,topsep=0.30em}
\setlist[enumerate]{leftmargin=1.75em,itemsep=0.24em,topsep=0.32em}

\lstset{
  basicstyle=\ttfamily\scriptsize,
  breaklines=true,
  columns=fullflexible,
  frame=single,
  showstringspaces=false,
  tabsize=4,
  numbers=left,
  numberstyle=\tiny,
  xleftmargin=1.5em,
  framexleftmargin=1.2em
}

%
\makeatletter

\newcommand{\Opening}[1]{\begingroup\par\medskip\noindent{\normalfont\bfseries #1\par}\medskip}
\newcommand{\ReadingPath}[1]{\par\endgroup\Needspace{4\baselineskip}\medskip{\normalfont\small\scshape\color{black}Where to continue\par}{\small #1\par}\Needspace{5\baselineskip}\medskip\pdfbookmark[2]{Overview}{w25:overview}}

\newcommand{\KomorebiOpeningNote}[1]{\begin{warningbox}[title={Reading scope}]#1\end{warningbox}}
\AtBeginDocument{\renewcommand{\setminus}{\mathbin{\backslash}}}
\providecommand{\bm}[1]{#1}

\pretocmd{\section}{\Needspace{8\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{6\baselineskip}}{}{}

\newcommand{\ReadingContents}{\begingroup\small\setstretch{1.0}\setlength{\parskip}{0pt}\tableofcontents\endgroup}
\AtBeginDocument{\color{ink}\frenchspacing\clubpenalty=10000\widowpenalty=10000}


\definecolor{accent}{gray}{0}
\definecolor{ink}{gray}{0}
\definecolor{muted}{gray}{0.2039}
\definecolor{light}{gray}{0.9529}
\providecommand{\KomorebiTitle}{Realization Calculus}
\providecommand{\KomorebiSubtitle}{}
\providecommand{\KomorebiSeries}{Paper X}
\providecommand{\KomorebiKind}{Monograph edition}
\providecommand{\KomorebiEdition}{26 December 2026}
\providecommand{\KomorebiShortTitle}{Paper X}
\providecommand{\KomorebiTitleSize}{33}
\providecommand{\KomorebiTitleLeading}{39}
\providecommand{\KomorebiProfile}{monograph}
\providecommand{\KomorebiOrientation}{portrait}
\newcommand{\KomorebiSetup}{}
\newcommand{\KomorebiCover}{}

\AtBeginDocument{\let\mathscr\ManuscriptScript}
\newenvironment{workednote}[3]{\renewcommand{\arraystretch}{1.17}\begin{tcolorbox}[monographpanel,unbreakable,colback=light!55!white,title={\pdfbookmark[#2]{#1}{w25:reading#3}#1}]}{\end{tcolorbox}}

\tcbset{monographpanel/.style={enhanced,breakable,sharp corners,boxrule=0pt,colback=white,colframe=white,coltext=black,coltitle=KMnavy,colbacktitle=white,borderline west={.6pt}{0pt}{KMrule},attach title to upper={.\enspace},fonttitle=\normalfont\scshape,left=6pt,right=0pt,top=0pt,bottom=0pt,before skip=6pt,after skip=6pt}}
\newtcolorbox{readerroadmap}[1][]{monographpanel,breakable=false,title={A route through this section},#1}%
\newtcolorbox{keyidea}[1][]{monographpanel,breakable=false,title={The central idea},#1}%
\newtcolorbox{interpretation}[1][]{monographpanel,breakable=false,colback=black!2,title={How to read the result},#1}%
\newtcolorbox{microexample}[1][]{monographpanel,breakable=false,title={A small example},#1}%
\newtcolorbox{hypothesisguide}[1][]{monographpanel,breakable=false,colback=white,title={Why the hypotheses matter},#1}%
\newtcolorbox{sectionrecap}[1][]{monographpanel,breakable=false,colback=white,title={What we have established},#1}%
\newtcolorbox{warningbox}[1][]{monographpanel,breakable=false,colback=black!2,title={Scope of the argument},#1}%
\makeatother
\renewcommand{\KomorebiTitle}{Universal Residual Seeds}
\renewcommand{\KomorebiSubtitle}{Deformation forests, transport categories, and conditional system completion}
\renewcommand{\KomorebiSeries}{Core series X}
\renewcommand{\KomorebiKind}{Traditional monograph}
\renewcommand{\KomorebiShortTitle}{Paper X}
\renewcommand{\KomorebiTitleSize}{33}
\renewcommand{\KomorebiTitleLeading}{39}
\renewcommand{\KomorebiEdition}{Verification edition / 20 October 2026}
\KomorebiSetup

\title[Universal Residual Seeds]{Universal Residual Seeds: Deformation forests, transport categories, and conditional system completion}
\author{Komorebi P.}
\date{}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother
\makeatletter
\@ifundefined{color@ink}{}{\colorlet{ink}{black}}%
\@ifundefined{color@Ink}{}{\colorlet{Ink}{black}}%
\@ifundefined{color@Text}{}{\colorlet{Text}{black}}%
\@ifundefined{color@accent}{}{\colorlet{accent}{black}}%
\@ifundefined{color@Accent}{}{\colorlet{Accent}{black}}%
\@ifundefined{color@Navy}{}{\colorlet{Navy}{black}}%
\@ifundefined{color@Muted}{}{\colorlet{Muted}{black}}%
\@ifundefined{color@muted}{}{\colorlet{muted}{black}}%
\@ifundefined{color@MutedInk}{}{\colorlet{MutedInk}{black}}%
\@ifundefined{color@bodyink}{}{\colorlet{bodyink}{black}}%
\@ifundefined{color@bodyInk}{}{\colorlet{bodyInk}{black}}%
\@ifundefined{color@RCInk}{}{\colorlet{RCInk}{black}}%
\@ifundefined{color@RCPlum}{}{\colorlet{RCPlum}{black}}%
\@ifundefined{color@RCMulberry}{}{\colorlet{RCMulberry}{black}}%
\@ifundefined{color@TextInk}{}{\colorlet{TextInk}{black}}%
\@ifundefined{color@DeepBlue}{}{\colorlet{DeepBlue}{black}}%
\@ifundefined{color@PaperInk}{}{\colorlet{PaperInk}{black}}%
\@ifundefined{color@inkblack}{}{\colorlet{inkblack}{black}}%
\@ifundefined{color@Blue}{}{\colorlet{Blue}{black}}%
\@ifundefined{color@Teal}{}{\colorlet{Teal}{black}}%
\@ifundefined{color@Primary}{}{\colorlet{Primary}{black}}%
\@ifundefined{color@inktext}{}{\colorlet{inktext}{black}}%
\@ifundefined{color@Dark}{}{\colorlet{Dark}{black}}%
\@ifundefined{color@heading}{}{\colorlet{heading}{black}}%
\@ifundefined{color@textink}{}{\colorlet{textink}{black}}%
\@ifundefined{color@Ocean}{}{\colorlet{Ocean}{black}}%
\@ifundefined{color@BookInk}{}{\colorlet{BookInk}{black}}%
\@ifundefined{color@ColorText}{}{\colorlet{ColorText}{black}}%

\ifdefined\tcbset
\tcbset{monographpanel/.style={enhanced,breakable,sharp corners,boxrule=0pt,colback=white,colframe=white,coltext=black,coltitle=KMnavy,colbacktitle=white,borderline west={.6pt}{0pt}{KMrule},attach title to upper={.\enspace},fonttitle=\normalfont\scshape,left=6pt,right=0pt,top=0pt,bottom=0pt,before skip=6pt,after skip=6pt}}
\fi

\ifdefined\hypersetup\hypersetup{hidelinks,colorlinks=false,linkcolor=black,citecolor=black,urlcolor=black}\fi

\makeatother

\KMbegin
\expandafter\def\csname KMF/25/01_residual_seed_architecture.pdf\endcsname{1}%
\expandafter\def\csname KMP/25/01_residual_seed_architecture.pdf\endcsname{1}
\expandafter\def\csname KMF/25/02_residual_digit_forest.pdf\endcsname{2}%
\expandafter\def\csname KMP/25/02_residual_digit_forest.pdf\endcsname{2}
\expandafter\def\csname KMF/25/03_no_crossing_branches.pdf\endcsname{3}%
\expandafter\def\csname KMP/25/03_no_crossing_branches.pdf\endcsname{3}
\expandafter\def\csname KMF/25/04_inverse_limit_digits.pdf\endcsname{4}%
\expandafter\def\csname KMP/25/04_inverse_limit_digits.pdf\endcsname{4}
\expandafter\def\csname KMF/25/05_dyadic_delayed_separation.pdf\endcsname{5}%
\expandafter\def\csname KMP/25/05_dyadic_delayed_separation.pdf\endcsname{5}
\expandafter\def\csname KMF/25/06_smooth_singular_counts.pdf\endcsname{6}%
\expandafter\def\csname KMP/25/06_smooth_singular_counts.pdf\endcsname{6}
\expandafter\def\csname KMF/25/07_weighted_formal_chart.pdf\endcsname{7}%
\expandafter\def\csname KMP/25/07_weighted_formal_chart.pdf\endcsname{7}
\expandafter\def\csname KMF/25/08_fractional_seed_dimension.pdf\endcsname{8}%
\expandafter\def\csname KMP/25/08_fractional_seed_dimension.pdf\endcsname{8}
\expandafter\def\csname KMF/25/09_directed_transport_graph.pdf\endcsname{9}%
\expandafter\def\csname KMP/25/09_directed_transport_graph.pdf\endcsname{9}
\expandafter\def\csname KMF/25/10_source_scc_condensation.pdf\endcsname{10}%
\expandafter\def\csname KMP/25/10_source_scc_condensation.pdf\endcsname{10}
\expandafter\def\csname KMF/25/11_tangent_obstruction_packets.pdf\endcsname{11}%
\expandafter\def\csname KMP/25/11_tangent_obstruction_packets.pdf\endcsname{11}
\expandafter\def\csname KMF/25/12_companion_forest_occupancy.pdf\endcsname{12}%
\expandafter\def\csname KMP/25/12_companion_forest_occupancy.pdf\endcsname{12}
\expandafter\def\csname KMF/25/13_common_system_spine.pdf\endcsname{13}%
\expandafter\def\csname KMP/25/13_common_system_spine.pdf\endcsname{13}
\expandafter\def\csname KMF/25/14_frobenius_separator_matrix.pdf\endcsname{14}%
\expandafter\def\csname KMP/25/14_frobenius_separator_matrix.pdf\endcsname{14}
\expandafter\def\csname KMF/25/15_finite_occupancy_ranks.pdf\endcsname{15}%
\expandafter\def\csname KMP/25/15_finite_occupancy_ranks.pdf\endcsname{15}
\expandafter\def\csname KMF/25/16_proof_status.pdf\endcsname{16}%
\expandafter\def\csname KMP/25/16_proof_status.pdf\endcsname{16}
\expandafter\def\csname KMF/25/figures/01_residual_seed_architecture.pdf\endcsname{1}%
\expandafter\def\csname KMP/25/figures/01_residual_seed_architecture.pdf\endcsname{1}
\expandafter\def\csname KMF/25/figures/02_residual_digit_forest.pdf\endcsname{2}%
\expandafter\def\csname KMP/25/figures/02_residual_digit_forest.pdf\endcsname{2}
\expandafter\def\csname KMF/25/figures/03_no_crossing_branches.pdf\endcsname{3}%
\expandafter\def\csname KMP/25/figures/03_no_crossing_branches.pdf\endcsname{3}
\expandafter\def\csname KMF/25/figures/04_inverse_limit_digits.pdf\endcsname{4}%
\expandafter\def\csname KMP/25/figures/04_inverse_limit_digits.pdf\endcsname{4}
\expandafter\def\csname KMF/25/figures/05_dyadic_delayed_separation.pdf\endcsname{5}%
\expandafter\def\csname KMP/25/figures/05_dyadic_delayed_separation.pdf\endcsname{5}
\expandafter\def\csname KMF/25/figures/06_smooth_singular_counts.pdf\endcsname{6}%
\expandafter\def\csname KMP/25/figures/06_smooth_singular_counts.pdf\endcsname{6}
\expandafter\def\csname KMF/25/figures/07_weighted_formal_chart.pdf\endcsname{7}%
\expandafter\def\csname KMP/25/figures/07_weighted_formal_chart.pdf\endcsname{7}
\expandafter\def\csname KMF/25/figures/08_fractional_seed_dimension.pdf\endcsname{8}%
\expandafter\def\csname KMP/25/figures/08_fractional_seed_dimension.pdf\endcsname{8}
\expandafter\def\csname KMF/25/figures/09_directed_transport_graph.pdf\endcsname{9}%
\expandafter\def\csname KMP/25/figures/09_directed_transport_graph.pdf\endcsname{9}
\expandafter\def\csname KMF/25/figures/10_source_scc_condensation.pdf\endcsname{10}%
\expandafter\def\csname KMP/25/figures/10_source_scc_condensation.pdf\endcsname{10}
\expandafter\def\csname KMF/25/figures/11_tangent_obstruction_packets.pdf\endcsname{11}%
\expandafter\def\csname KMP/25/figures/11_tangent_obstruction_packets.pdf\endcsname{11}
\expandafter\def\csname KMF/25/figures/12_companion_forest_occupancy.pdf\endcsname{12}%
\expandafter\def\csname KMP/25/figures/12_companion_forest_occupancy.pdf\endcsname{12}
\expandafter\def\csname KMF/25/figures/13_common_system_spine.pdf\endcsname{13}%
\expandafter\def\csname KMP/25/figures/13_common_system_spine.pdf\endcsname{13}
\expandafter\def\csname KMF/25/figures/14_frobenius_separator_matrix.pdf\endcsname{14}%
\expandafter\def\csname KMP/25/figures/14_frobenius_separator_matrix.pdf\endcsname{14}
\expandafter\def\csname KMF/25/figures/15_finite_occupancy_ranks.pdf\endcsname{15}%
\expandafter\def\csname KMP/25/figures/15_finite_occupancy_ranks.pdf\endcsname{15}
\expandafter\def\csname KMF/25/figures/16_proof_status.pdf\endcsname{16}%
\expandafter\def\csname KMP/25/figures/16_proof_status.pdf\endcsname{16}
\let\KMOriginalGraphics\includegraphics
\DeclareDocumentCommand{\KMchaptergraphic}{O{}m}{%
  \ifcsname KMF/25/#2\endcsname
    \typeout{KMF:25:\csname KMF/25/#2\endcsname}%
    \csname KMpacked/fig25-\csname KMF/25/#2\endcsname\endcsname{#1}%
  \else
    \PackageError{Volume}{Unknown graphic #2 in work 25}{Check the figure map.}%
  \fi
}

\KMflexfloats
\hypertarget{work25}{}\label{work25}\pdfbookmark[1]{25. Universal Residual Seeds — Deformation forests, transport categories, and conditional system completion}{workmark25}

\hypersetup{pageanchor=true}

\maketitle
\pdfbookmark[2]{A first calculation}{w25:firstexample}
%
\Opening{Which lifts stay on the same branch?}
Consider \(x^2=1\) over the \(3\)-adic integers. Modulo \(3\) there are two roots. To lift either one to the next level, add a multiple of \(3\) and test the equation modulo \(9\). This gives three candidates over each root.

\begin{center}
\begin{tikzpicture}[x=1.45cm,y=1cm,root/.style={fill=light,minimum width=12mm,minimum height=7mm},keep/.style={fill=accent,text=white,minimum width=9mm,minimum height=7mm}]
\node[root] (r1) at (1,0) {\(1\)};
\node[root] (r2) at (4.5,0) {\(2\)};
\node[font=\sffamily\small,text=muted,anchor=east] at (-.65,0) {Modulo \(3\)};
\node[font=\sffamily\small,text=muted,anchor=east] at (-.65,-1.65) {Modulo \(9\)};
\foreach \x/\v/\j in {1/4/1,2/7/1,3.5/2/2,4.5/5/2}{
 \node[text=muted] (a\v) at (\x,-1.65) {\(\v\)};
 \draw[muted!55,dashed] (r\j) -- (a\v);}
\foreach \x/\v/\j in {0/1/1,5.5/8/2}{
 \node[keep] (a\v) at (\x,-1.65) {\(\v\)};
 \draw[accent,line width=1pt] (r\j) -- (a\v);}
\end{tikzpicture}\par
{\small\sffamily\color{muted}Only the two shaded candidates in the second row solve the equation.}
\end{center}

For instance, \(4^2=16\equiv7\pmod9\) and \(7^2=49\equiv4\pmod9\), so only \(1\) survives above the first root. Above the second, \(8^2=64\equiv1\pmod9\). Although \(8\) and \(1\) both solve the same equation, reduction keeps them in different fibers.

\begin{keyidea}[title={From one level to the next}]
If \(x^2\equiv1\pmod{3^m}\) with \(m\geq1\), the next digit \(a\) must satisfy
\[
 (x^2-1)/3^m+2xa\equiv0\pmod3.
\]
Here \(2x\) is invertible modulo \(3\), so exactly one digit works. A singular equation can behave differently.
\end{keyidea}
\subsection*{When a root fails to choose a digit}
Replace the equation by \(x^2=0\). The root \(0\) modulo \(3\) has three lifts modulo \(9\), namely \(0,3,6\). Neither \(3\) nor \(6\) lifts to a solution modulo \(27\). Adding \(9a\) to either number leaves its square congruent to \(9\) modulo \(27\). Counting one level alone misses this loss.
\ReadingPath{Theorems~\ref{w25:px:2.2} and~\ref{w25:px:3.2} separate preservation of a root from reconstruction along a compatible branch. Appendix~\ref{w25:sec:conditional-final} explains the additional data needed to recover a summand in a supplied carrier. The two constructions there have separate witnesses.}
\KomorebiOpeningNote{In Appendix~\ref{w25:sec:conditional-final} we assemble the twenty claims in their amended, conditional form. Universal companion existence, the existence of a carrier and nonzero occupancy each require separate evidence.}

\begin{abstract}
Every lift reduces to a fixed residual class. We therefore organize the deformation problem as a forest rooted at the residual representations. Its finite levels consist of lifts modulo powers of a uniformizer, and its infinite branches give complete characteristic-zero objects.  We prove the residual partition, no-crossing, inverse-limit reconstruction, finite-branch compactness, exact smooth and singular branch counts, packet decomposition of tangent and obstruction cohomology, a directed minimum-seed theorem, rational seed-zeta formulas, and finite companion-forest completion.  The coefficient prime two is represented by a weighted forest in which characteristic-zero packets may merge modulo two and become visible only at later depth.  We then define a prime-independent system seed through a common Frobenius spine, prove a compatible-carrier summand theorem under finite Frobenius separation, and reduce finite occupancy in a fixed semisimple carrier to the nonnegative integer trace of an exact joint projector.  The existence of a companion for every admissible residual representation and the occupancy of every finite Hecke packet remain separate questions.
\end{abstract}

\par

\section*{Organization of the argument}
\phantomsection
The central distinction is between a residual root, a coherent branch, and an
occupied packet in a carrier. Sections 2--7 develop the finite and formal
machinery. Sections 8--11 assemble its arithmetic uses under stated hypotheses.
In Appendix~\ref{app:25:C} we continue the residue count. In Appendix~\ref{w25:sec:conditional-final} we give the conditional assembly theorem.

We first study the residual partition, reconstruction, the smooth and singular counts, cohomology packets, and directed seed rank. For the arithmetic application we fix common coefficient data, separate the profiles by finitely many Frobenius elements, and specify the carrier summands and the closure condition on inverse limits. In Plates~V1--V30 of the \hyperlink{plate206}{\emph{Visual Supplement}} we illustrate the residue calculations, projector tests, counterexamples, and norm characters.

\paragraph{Arithmetic scope.}
The revised conditional argument over the absolute Galois group of the rationals uses the carrier data, the constituent comparisons, and the completed source family as hypotheses. In Appendix~\ref{w25:sec:conditional-final} we compare the earlier statement with the amended one and explain what a proof from finite levels alone would require.

\paragraph{Two outputs require two sets of inputs.}
The terminal theorem proves that a transported target family exists and that the
declared summand can be recovered inside a supplied compatible carrier. It does
not identify those two objects. An application that needs such an identification
must supply its comparison. Likewise, zero multiplicities are permitted by the
assembly. A nonzero conclusion requires the separate nonzero hypothesis.

\paragraph{Examples and hypotheses.}
We distinguish the examples from the proofs. We trace the changes to the hypotheses in the \hyperlink{kmformal}{guide to the formal proofs}.

\par\Needspace{10\baselineskip}
\ReadingContents
\par

\section{The universal seed at residual depth}

The earlier papers treat a seed as a primitive object together with an operator grammar, a packet system, a topology, and an exact reconstruction law.  In arithmetic deformation problems, the primitive coordinate has two layers:

\[
\boxed{
\text{residual root}
\quad+\quad
\text{positive-depth deformation coordinates}.
}
\]

The distinction is structural.  A correction divisible by the uniformizer changes higher digits but leaves the residual digit fixed.  Therefore the correct universal arithmetic seed cannot be one residual representation unless the admissible residual space has only one point.  It must contain every residual root and the complete formal neighborhood above each root.

Let \(\Ocal\) be a complete discrete valuation ring with uniformizer \(\varpi\), maximal ideal \((\varpi)\), residue field
\[
k=\Ocal/(\varpi),\qquad |k|=q,
\]
and fraction field \(K\).  When a characteristic-zero conclusion is intended, assume additionally that \(\operatorname{char}K=0\); the general counting statements do not require that restriction.  Let \(\mathcal M\) be a moduli functor on complete local Noetherian \(\Ocal\)-algebras with residue field \(k\), equipped with a well-defined reduction map
\[
\red_A:\mathcal M(A)\longrightarrow \mathcal M(k).
\]
For a Galois representation this means either that a framed integral model has been fixed or that the residual semisimplified class is used. For the related formulation in terms of pseudocharacters, see \cite{w25:Chenevier2014}. Kisin treats deformations for the local group \(G_{\mathbf Q_p}\) in connection with representations of \(\mathrm{GL}_2(\mathbf Q_p)\) in \cite{w25:Kisin2010}.

\begin{definition}[Residual seed system]\label{w25:px:1.1}
For \(\bar x\in\mathcal M(k)\), define the residual fiber
\[
\mathcal M_{\bar x}(A)
=
\{x\in\mathcal M(A):\red_A(x)=\bar x\}.
\]
The point \(\bar x\) is the residual root.  The family of all nonempty fibers is the residual special fiber, and the formal deformation problems above them form the residual forest.
\end{definition}

For a Galois problem the principal example is
\[
\bar\rho:G_{F,S}\longrightarrow \GL_n(k),
\]
with a deformation functor \(\Def_{\bar\rho}\) cut out by a determinant and selected local conditions.

\begin{figure}[H]
\centering
\KMchaptergraphic[width=0.87\linewidth]{01_residual_seed_architecture.pdf}
\caption{The universal residual seed is not one point.  It is the special fiber together with one complete formal neighborhood above each admissible root.}
\end{figure}

\subsection{Three distinct questions}

Three statements are often compressed into one sentence even though they have different logical content.

\begin{enumerate}
\item \textbf{Vertical completeness:} every compatible perturbation stream above a fixed root reconstructs a point of its complete deformation space.
\item \textbf{Horizontal companion existence:} every required residual root, including roots at other coefficient primes, actually exists.
\item \textbf{Occupancy:} the resulting arithmetic packet occurs in a nonzero global carrier of the required type.
\end{enumerate}

The first belongs to deformation and inverse-limit theory \cite{w27:Schlessinger1968,w27:Mazur1989,w25:Ramakrishna1993}.  The second is a residual companion problem.  The third is an arithmetic or automorphic nonvanishing problem.  Neither of the last two follows from arbitrarily deep perturbation above one already occupied root.

\KMturn
\section{Residual partition and no crossing}

\begin{theorem}[Residual partition]\label{w25:px:2.1}
For every coefficient algebra \(A\),
\[
\boxed{
\mathcal M(A)
=
\bigsqcup_{\bar x\in\mathcal M(k)}
\mathcal M_{\bar x}(A).
}
\]
\end{theorem}

\begin{proof}
Every \(A\)-valued object has one reduced object \(\red_A(x)\in\mathcal M(k)\), so the union is exhaustive.  Two distinct fibers cannot intersect because an object cannot have two different reductions.  Hence the union is disjoint.
\end{proof}

\begin{theorem}[No crossing under positive-depth perturbation]\label{w25:px:2.2}
Suppose \(x,y\in\mathcal M(\Ocal)\) are related by a deformation operation that is congruent to the identity modulo \(\varpi\).  Then
\[
\red(x)=\red(y).
\]
Every finite composition remains in one residual fiber.  If an infinite perturbation stream converges in the \(\varpi\)-adic topology, its limit remains in the same fiber.  The existence of that limit is an explicit hypothesis, not a consequence of positive depth alone.
\end{theorem}

\begin{proof}
A correction in \(\varpi\Ocal\) vanishes after reduction modulo \(\varpi\).  Thus one operation preserves the residual root, and induction proves the finite statement.  For a convergent stream, convergence at the first finite precision makes its reduction eventually equal to that of its limit.  Every term already has the initial reduction, so the limit has that reduction too.  Completeness applies to Cauchy streams; it does not make every root-preserving stream Cauchy.  For example, \(0,3,0,3,\ldots\) has constant reduction modulo \(3\) but no limit modulo \(9\).
\end{proof}

\begin{corollary}[Zeroth-order obstruction]\label{w25:px:2.3}
If two admissible objects have different residual roots, no sequence of genuinely positive-depth perturbations beginning at one can reach the other.  A horizontal transport between their roots is a zeroth-order operation, not a deeper lift.
\end{corollary}

\begin{figure}[H]
\centering
\KMchaptergraphic[width=0.95\linewidth]{03_no_crossing_branches.pdf}
\caption{Each perturbation stream remains above its initial residual root.  Refinement adds digits vertically; it does not move a branch horizontally.}
\end{figure}

\begin{numericalcertificate}[Residual partition]\label{w25:px:2.4}
The finite implementation partitions the integers \(0,\ldots,8\) into the three classes modulo \(3\):
\[
\{0,3,6\},\qquad \{1,4,7\},\qquad \{2,5,8\}.
\]
Every tested correction of the form \(x\mapsto x+p h\) preserves the residual class exactly.
\end{numericalcertificate}

\section{Lift forests and inverse-limit reconstruction}

Fix \(\bar x\in\mathcal M(k)\).  For \(m\ge1\), set
\[
X_m(\bar x)=\mathcal M_{\bar x}(\Ocal/\varpi^m).
\]
Reduction gives transition maps
\[
r_{m+1,m}:X_{m+1}(\bar x)\longrightarrow X_m(\bar x).
\]
A compatible branch is a sequence \((x_m)_{m\ge1}\) satisfying
\[
r_{m+1,m}(x_{m+1})=x_m.
\]

For the adic topology and completion of local rings, see \cite{w25:Bourbaki1989,w27:AtiyahMacdonald1969}. We assume representability in the next statement.

\begin{classicalinput}[Represented complete deformation problems]\label{w25:px:3.1}
When a deformation functor is represented by a complete local ring \(R_{\bar x}\), its \(\Ocal\)-valued points are continuous local maps \(R_{\bar x}\to\Ocal\).  Completeness identifies such maps with compatible maps to every quotient \(\Ocal/\varpi^m\).
\end{classicalinput}

\begin{theorem}[Formal inverse-limit reconstruction]\label{w25:px:3.2}
Assume \(\mathcal M_{\bar x}\) is represented by a complete local \(\Ocal\)-algebra \(R_{\bar x}\).  Then reduction induces a natural bijection
\[
\boxed{
\mathcal M_{\bar x}(\Ocal)
\cong
\varprojlim_m
\mathcal M_{\bar x}(\Ocal/\varpi^m).
}
\]
\end{theorem}

\begin{proof}
A continuous local homomorphism \(R_{\bar x}\to\Ocal\) reduces to a compatible family of homomorphisms into \(\Ocal/\varpi^m\).  Conversely, compatible finite-level maps determine a map
\[
R_{\bar x}\longrightarrow\varprojlim_m\Ocal/\varpi^m\cong\Ocal.
\]
The two constructions are inverse because equality in a separated complete ring is detected modulo every power of its maximal ideal.
\end{proof}

\begin{theorem}[Finite-branch compactness]\label{w25:px:3.3}
Suppose every \(X_m(\bar x)\) is finite and nonempty and every node has finitely many children.  Then the lift tree above \(\bar x\) contains an infinite compatible branch.
\end{theorem}

\begin{proof}
The tree is infinite because it has a nonempty level at every depth, and it is finitely branching by hypothesis.  K\"onig's lemma gives an infinite path.  The edge relation is reduction, so that path is a compatible branch.
\end{proof}

Surjectivity of every transition map is sufficient but not necessary. In topological terms, a branch lies in the product of the finite discrete levels and satisfies a closed compatibility condition at each step. For compactness of the product, see \cite{w25:Kelley1955}.  The compactness argument is K\"onig's infinity lemma \cite{w27:Diestel2017} applied to the tree of finite lifts.

\begin{proposition}[Smooth formal branch count]\label{w25:px:3.4}
If
\[
R_{\bar x}\cong\Ocal[[t_1,\ldots,t_d]]\quad\text{as complete local }\Ocal\text{-algebras},
\]
then
\[
\boxed{
\#X_m(\bar x)=q^{d(m-1)}.
}
\]
Fix a uniformizer and a section \(s:k\to\Ocal\) of reduction, with \(s(0)=0\). Every \(\Ocal\)-valued branch is encoded by \(d\) positive-depth digit streams
\[
t_i=s(a_{i,1})\varpi+s(a_{i,2})\varpi^2+\cdots,
\qquad a_{i,j}\in k,
\]
\end{proposition}

\begin{proof}
A local map sends each parameter into the image of \((\varpi)\) in \(\Ocal/\varpi^m\). Conversely, every tuple in that image is nilpotent and defines a coefficient-preserving evaluation homomorphism. This homomorphism is local. To prove uniqueness without assuming continuity of an arbitrary competing homomorphism, observe in one variable that a homomorphism killing \(X^N\) only sees the finite polynomial truncation modulo \(X^N\). Induction over the finite number of variables gives uniqueness in all dimensions. The actual local maps are therefore in bijection with the full parameter tuple set. Its cardinality is \(q^{d(m-1)}\), including the zero-dimensional chart.

For integral maps, reduce an arbitrary tuple in \((\varpi)\Ocal\) at every precision, evaluate there, and use the represented-map reconstruction theorem. The finite evaluations are compatible, the reconstructed algebra map is local, and every competing local map has the same finite reductions. Separatedness gives uniqueness. Local maps are continuous in the maximal-ideal adic topologies. This establishes the integral parameter classification rather than assuming it from the finite count.

For the digit claim, subtract the chosen representative of the residue and divide the remainder by the uniformizer. Iterating gives unique digits. Conversely, the partial sums of any digit stream form a compatible Cauchy family and reconstruct uniquely by completeness and separatedness. More precisely, for each parameter there is a unique stream \((a_{i,j})_{j\ge1}\) such that
\[
\varpi^{n+1}\mid t_i-\sum_{j=1}^{n}s(a_{i,j})\varpi^j\qquad(n\ge0).
\]
The section is a set-theoretic section of reduction, not an asserted embedding of residue fields into the coefficient ring. Finally, a supplied local \(\Ocal\)-algebra isomorphism from \(R_{\bar x}\) transports both the map classification and the count.
\end{proof}

\begin{figure}[H]
\centering
\KMchaptergraphic[width=0.94\linewidth]{02_residual_digit_forest.pdf}
\caption{The first four levels of a full \(3\)-adic digit forest.  A path is a compatible finite-depth perturbation stream.}
\end{figure}

\begin{figure}[H]
\centering
\KMchaptergraphic[width=0.82\linewidth]{04_inverse_limit_digits.pdf}
\caption{A compatible base-five residue tower reconstructs the digit stream \((2,4,1,3,0,2)\).}
\end{figure}

\section{Tangent and obstruction packets}

For a residual representation \(\bar\rho\), first-order deformations and lifting obstructions are classically controlled by cohomology of the adjoint module. For continuous cohomology of profinite groups, see \cite{w25:NeukirchSchmidtWingberg2008}.  For the tangent spaces and obstruction map, see \cite[Exercise~3.11 and Lemma~3.13]{w27:Gee2022} and \cite[proof of Proposition~2]{w27:Mazur1989}. When suitable projectors exist, we decompose the controlling complex into invariant packets.

\begin{classicalinput}[Tangent and obstruction spaces]\label{w25:px:4.1}
For a framed representation problem, first-order lifts are described by \(Z^1(G,\ad\bar\rho)\).  For an unframed Schur problem, tangent directions are described by \(H^1(G,\ad\bar\rho)\).  For a minimal power series presentation as in \cite[Lemma~3.13]{w27:Gee2022}, let \(J\) be its kernel and \(\mathfrak m\) the maximal ideal of the power series ring. The dual of \(J/\mathfrak m J\) over the residue field injects into \(H^2(G,\ad\bar\rho)\), which contains the obstruction classes.
\end{classicalinput}

Let
\[
C^0\xrightarrow{d_0}C^1\xrightarrow{d_1}C^2\xrightarrow{}\cdots
\]
be a cochain complex over a field.  Suppose a finite family of projectors \(P_j^r:C^r\to C^r\) satisfies
\[
\sum_jP_j^r=I,
\qquad
P_i^rP_j^r=\delta_{ij}P_j^r,
\qquad
d_rP_j^r=P_j^{r+1}d_r.
\]

\begin{theorem}[Cohomology packet decomposition]\label{w25:px:4.2}
Under these hypotheses, each packet is a subcomplex and
\[
\boxed{
H^r(C^\bullet)
\cong
\bigoplus_jH^r(P_jC^\bullet).
}
\]
In particular,
\[
H^1=\bigoplus_jH^1_j,
\qquad
H^2=\bigoplus_jH^2_j,
\]
so tangent and obstruction spaces reconstruct exactly from their packet components.
\end{theorem}

\begin{proof}
For each packet, use the actual image submodules
\(C_j^r=\operatorname{im}P_j^r\). Commutation with the differential
makes these a subcomplex. Write
\[
Z^r=\ker d_r,\qquad B^r=\operatorname{im}d_{r-1}\subseteq Z^r,
\qquad H^r=Z^r/B^r,
\]
and define \(Z_j^r,B_j^r,H_j^r\) using the restricted differentials of
\(C_j^\bullet\). The inclusion \(i_j:C_j^\bullet\to C^\bullet\)
and the image-valued projection \(p_j:C^\bullet\to C_j^\bullet\)
are cochain maps, so they induce maps on these genuine quotients.

For \(i\ne j\), orthogonality gives
\(H(p_i)H(i_j)=0\). Idempotence gives
\(H(p_j)H(i_j)=I\), and completeness gives
\(\sum_j H(i_j)H(p_j)=I\). Thus the maps
\[
[z]\longmapsto([P_j^r z])_j,
\qquad
([z_j])_j\longmapsto\left[\sum_j i_j z_j\right]
\]
are inverse linear maps. The finite product equals the direct sum, proving
the assertion. We may identify both sides with
Mathlib's standard homology objects of the genuine graded complexes.
\end{proof}

\paragraph{Scope of the splitting.}
The algebraic proof works over any commutative ring and does not divide by
\(2\), so it applies in characteristic two when the stated integral
chain projectors exist. It does not construct those projectors. The
identification of a particular Galois tangent or obstruction problem with
this cohomology remains the preceding classical input.
The splitting detects vanishing:
\[
H^r(C^\bullet)=0\quad\Longleftrightarrow\quad
H^r(C_j^\bullet)=0\text{ for every }j.
\]
It does not force either side to vanish or decouple nonlinear deformation
equations. Moreover, commutation with the differential is essential:
complementary idempotents on the underlying vector spaces need not
preserve cocycles or coboundaries.

\paragraph{Naturality.}
If a cochain map \(F:C^\bullet\to D^\bullet\) intertwines the supplied
projectors, it restricts to maps \(F_j:C_j^\bullet\to D_j^\bullet\).
The direct-sum decomposition commutes with \(H^r(F)\) and the family
\(H^r(F_j)\). This is checked using representatives in the actual
quotients, independently of any dimension computation.

\begin{remark}[Odd and dyadic nonlinear equations]\label{w25:px:4.3}
At odd residue characteristic, a differential graded Lie model may be written in Maurer--Cartan form
\[
d\eta+\frac12[\eta,\eta]=0,
\]
and a cyclic grading converts this into exact packet convolutions.  At residue characteristic two, division by \(2\) is not integral.  A quadratic or divided-square refinement must be retained.  This is one reason the dyadic residual forest is weighted rather than obtained by formal substitution into the odd-prime formulas.
\end{remark}

\begin{numericalcertificate}[Finite packet complex]\label{w25:px:4.4}
The exact modular test uses two invariant subcomplexes over \(\F_5\).  Their cohomology dimensions are
\[
(0,0,0),
\qquad
(1,2,1),
\]
and the reconstructed total is
\[
\dim(H^0,H^1,H^2)=(1,2,1).
\]
The packet-sum residual is zero.
\end{numericalcertificate}

\paragraph{A second realization of the finite pattern.}
We also use

\[
\mathbf F_5^2\xrightarrow{d_0}\mathbf F_5^4\xrightarrow{d_1}\mathbf F_5^2,
\quad d_0(a,b)=(a,0,0,0),\quad d_1(a,b,c,d)=(b,0).
\]
The first packet is the exact complex with dimensions \((1,2,1)\),
and the second packet has zero differentials and dimensions \((1,2,1)\).
The actual middle cohomology is linearly isomorphic to \(\mathbf F_5^2\),
as we see from the two packets. Independent exhaustive coset tests check all
three cohomology degrees after changes of basis. This is a new specified
realization of the displayed dimension pattern, not a claimed rerun of
the original companion implementation.

\begin{figure}[H]
\centering
\KMchaptergraphic[width=0.78\linewidth]{11_tangent_obstruction_packets.pdf}
\caption{A finite chain-projector model.  Tangent and obstruction dimensions are carried by one packet and reconstruct exactly.}
\end{figure}

\section{The weighted dyadic residual forest}

At an odd prime, distinct sign characters remain distinct in the residue field.  At the coefficient prime two,
\[
1\equiv-1\pmod2.
\]
Thus distinct characteristic-zero packets can share one residual root and separate only after more precision is retained.

\begin{definition}[Visibility weight]\label{w25:px:5.1}
For two integral packet coordinates \(a,b\in\Ocal\), define their separation depth
\[
w(a,b)=\min\{m\ge1:a\not\equiv b\pmod{\varpi^m}\},
\]
when such an \(m\) exists.  A dyadic packet decomposition is weighted by these first visibility depths and by the valuations of any denominators required by its rational projectors.
\end{definition}

\begin{example}[The two sign branches]\label{w25:px:5.2}
The characters \(\chi_+(g)=1\) and \(\chi_-(g)=-1\) have the same reduction modulo \(2\), but
\[
1\not\equiv-1\pmod4.
\]
Their first separation depth is therefore \(2\).  One mod-two root contains two branches that become distinct at the next level.
\end{example}

\begin{figure}[H]
\centering
\KMchaptergraphic[width=0.82\linewidth]{05_dyadic_delayed_separation.pdf}
\caption{The sign packets merge at residual depth and separate at depth two.  This is a genuine change in integral coordinates, not a numerical plotting effect.}
\end{figure}

A simple weighted formal model already captures delayed visibility.  Let \(w_i\ge1\) and constrain
\[
t_i\in(\varpi^{w_i}\Ocal+\varpi^m\Ocal)/\varpi^m\Ocal.
\]
Then coordinate \(i\) is invisible until \(m>w_i\).

\begin{proposition}[Weighted smooth-chart count]\label{w25:px:5.3}
For weights \(\bm w=(w_1,\ldots,w_d)\),
\[
\boxed{
N_{\bm w}(m)
=
q^{\sum_{i=1}^d\max(m-w_i,0)}.
}
\]
\end{proposition}

\begin{proof}
The image of \(\varpi^{w_i}\Ocal\) in \(\Ocal/\varpi^m\) has one element when \(m\le w_i\), and \(q^{m-w_i}\) elements when \(m>w_i\).  Multiplying the independent coordinate counts gives the formula.
\end{proof}

This model does not assert that every dyadic Galois deformation ring is a weighted formal ball.  It gives the exact local counting law once such weighted coordinates or a Smith-normal-form chart have been proved.

\begin{figure}[H]
\centering
\KMchaptergraphic[width=0.82\linewidth]{07_weighted_formal_chart.pdf}
\caption{Weights delay finite-depth visibility.  Once all coordinates are active, the asymptotic slope equals the ordinary formal dimension.}
\end{figure}

\section{Seed zeta functions and branching dimensions}

Finite-depth counts record more than the existence of a branch.  They distinguish smooth, weighted, and singular local geometry. For comparison, Denef \cite[\S1]{w25:Denef1984} distinguishes solutions of polynomial congruences from reductions of actual \(p\)-adic solutions. Here we count every point at the given level, including points that do not lift further.

\begin{definition}[Seed zeta function]\label{w25:px:6.1}
For a residual root \(\bar x\) with finite levels, define
\[
\boxed{
Z_{\bar x}(T)
=
\sum_{m\ge1}\#X_m(\bar x)T^m.
}
\]
When a weighted chart is specified, write \(Z_{\bm w}(T)\).
\end{definition}

\begin{theorem}[Smooth seed zeta function]\label{w25:px:6.2}
For a smooth formal component of dimension \(d\),
\[
\boxed{
Z_d(T)=\frac{T}{1-q^dT}.
}
\]
\end{theorem}

\begin{proof}
By the proved formal-model map-to-parameter equivalence, \(\#X_m=q^{d(m-1)}\) counts all the actual local coefficient-algebra maps. Summing the geometric series gives the identity. The checked statement is an equality of infinite formal power series, with zero constant coefficient.
\end{proof}

\begin{theorem}[Weighted seed zeta function]\label{w25:px:6.3}
Let \(1\le w_1\le\cdots\le w_d\), put \(W=\sum_iw_i\), and let
\[
a_m=q^{\sum_i\max(m-w_i,0)}.
\]
Then
\[
\boxed{
Z_{\bm w}(T)
=
\sum_{m=1}^{w_d}a_mT^m
+
q^{-W}\frac{(q^dT)^{w_d+1}}{1-q^dT}.
}
\]
In particular, every weighted smooth chart has a rational seed zeta function.
\end{theorem}

\begin{proof}
The finite sum records the depths before all coordinates are active.  For \(m\ge w_d+1\),
\[
a_m=q^{dm-W},
\]
so the remaining terms form one geometric series.
\end{proof}

\begin{theorem}[Singular power seed]\label{w25:px:6.4}
For integers \(e\ge1\) and \(m\ge1\), in \(\Ocal/\varpi^m\) the equation
\[
x^e=0
\]
has exactly
\[
\boxed{
q^{m-\lceil m/e\rceil}
}
\]
solutions.  Its seed zeta function is
\[
\boxed{
Z_e(T)
=
\frac{\sum_{r=1}^{e}q^{r-1}T^r}
{1-q^{e-1}T^e}.
}
\]
\end{theorem}

\begin{proof}
The congruence is equivalent to
\[
e\,v_\varpi(x)\ge m,
\]
so \(x\) must lie in \(\varpi^{\lceil m/e\rceil}\Ocal/\varpi^m\), which has the stated cardinality.  Write \(m=ek+r\), \(1\le r\le e\).  The exponent becomes \((e-1)k+r-1\).  Summing over \(k\ge0\) and \(1\le r\le e\) gives the rational expression.
\end{proof}

\begin{definition}[Branching dimension]\label{w25:px:6.5}
When the limit exists, define the finite-level counting exponent
\[
\dim_{\mathrm{seed}}(\bar x)
=
\lim_{m\to\infty}
\frac{\log_q\#X_m(\bar x)}{m}.
\]
A limsup may be used in general.
\end{definition}

\begin{corollary}[Fractional singular dimension]\label{w25:px:6.6}
For \(x^e=0\),
\[
\boxed{
\dim_{\mathrm{seed}}=1-\frac1e.
}
\]
In particular, \(x^2=0\) has branching dimension \(1/2\).

\paragraph{Counting exponent versus compatible branches.}
The preceding exponent counts all finite-level solutions, including nodes which cannot lift indefinitely. It is not the cardinality or dimension of the space of infinite branches. In fact every compatible tower of solutions to \(x^e=0\), for \(e\ge1\), is the zero tower. For each \(m\), a solution at depth \(em\) lies in \(\varpi^m\Ocal/\varpi^{em}\); its reduction at depth \(m\) is therefore zero. Compatibility proves the assertion at every depth.

\end{corollary}
%
\begin{workednote}{How much of a root survives reduction?}{2}{1}
For \(x^2=0\) at depth four over \(\mathbb Z_3\), hold the target modulus \(81\) fixed. Now ask which of its nine roots can come from higher up.
\[
 \begin{array}{c @{\quad}c @{\quad}l}
 \text{Source depth} & \text{Roots there} & \text{Image modulo }81\\
 4 &9&0,9,18,\ldots,72\\
 5 &9&0,27,54\\
 6 &27&0,27,54\\
 7 &27&0
 \end{array}
\]
Theorem~\ref{w25:px:6.4} requires divisibility by \(3^{\lceil m/2\rceil}\) at depth \(m\). From depth six to seven the source count stays fixed while the image shrinks to one point. Plate~V7 of the \hyperlink{plate213}{\emph{Visual Supplement}} follows the first four depths.
\end{workednote}

\begin{figure}[H]
\centering
\KMchaptergraphic[width=0.83\linewidth]{06_smooth_singular_counts.pdf}
\caption{A smooth two-dimensional formal chart and the singular equation \(x^2=0\) have visibly different exponential growth.}
\end{figure}

\begin{figure}[H]
\centering
\KMchaptergraphic[width=0.78\linewidth]{08_fractional_seed_dimension.pdf}
\caption{The finite-depth branching dimension of \(x^e=0\) is \(1-1/e\), giving a family of fractional local growth exponents.}
\end{figure}

\section{Residual transport categories}

Vertical lifting never changes a residual root.  Horizontal coverage requires operations whose residual effect is not congruent to the identity.  Examples that may define such transports include twisting, duality, restriction, induction, tensor product, symmetric powers, exterior powers, and functorial transfer.  The word ``may'' is essential: each operation must preserve the deformation conditions and the realization statement being transported.

\begin{definition}[Admissible residual transport]\label{w25:px:7.1}
An admissible transport from \(\bar\rho\) to \(\bar\rho'\) consists of
\[
\mathcal T:\bar\rho\longmapsto\bar\rho'
\]
together with natural maps
\[
\mathcal T_A:\Def_{\bar\rho}(A)\longrightarrow\Def_{\bar\rho'}(A)
\]
for every coefficient algebra \(A\), compatible with base change and reduction.  When the transport is reversible, it is an isomorphism in the residual transport groupoid.  One-way operations give a directed category.
\end{definition}

For a finite collection of roots, record a directed edge \(u\to v\) whenever occupancy or the relevant property is known to propagate from \(u\) to \(v\).

\begin{definition}[Directed seed rank]\label{w25:px:7.2}
For a directed transport graph \(G\), define
\[
\srank_G
=
\min\{|S|:\Cl_G(S)=V(G)\},
\]
where \(\Cl_G(S)\) is the set of vertices reachable from \(S\).
\end{definition}

\begin{theorem}[Directed minimum-seed theorem]\label{w25:px:7.3}
Let \(G\) be a finite directed graph.  Collapse every strongly connected component to one vertex, obtaining the condensation DAG.  Then
\[
\boxed{
\srank_G
=
\#\{\text{source strongly connected components of }G\}.
}
\]
One representative from each source component is a minimum seed set.
\end{theorem}

\begin{proof}
Every vertex of a finite DAG is reachable from a source, so one seed in each source component reaches the entire condensation graph.  Within a strongly connected component, one vertex reaches every other.  Hence the source representatives are sufficient.

Conversely, a source component has no incoming edge from another component.  It cannot be reached from a seed outside itself, so every generating seed set must meet it.  Therefore the number of source components is also a lower bound.
\end{proof}

For reversible transports the condensation has one vertex per connected component, recovering the undirected minimum-seed theorem.

\paragraph{Formal scope and propagation.}
Reachability is the reflexive-transitive closure of the supplied directed edge
relation, and a strongly connected component is the actual quotient by mutual
reachability. The minimum seed count is defined independently as the least
cardinality of a set that reaches all vertices. Every covering set must meet
every source component; conversely, meeting every source component suffices
in a finite graph. Thus any choice of one representative from each source is
optimal. Empty graphs have rank zero, and self-loops are permitted. Adding
admissible edges cannot increase the minimum seed count.

If a property $P$ propagates along every supplied edge and holds at all selected
seeds, it holds at every reached vertex. These are explicit hypotheses. The
minimum-seed theorem does not construct valid arithmetic edges or supply
initial occupancy.

\paragraph{Why the finite hypothesis cannot be dropped.}
Take vertices $\{*\}\sqcup\{v_n:n\in\mathbf N\}$, with $*$ isolated and
edges $v_{n+1}\to v_n$. Every strongly connected component is a singleton,
and $\{*\}$ is the unique source component. No finite seed set covers all
vertices: it can reach only indices no larger than the largest chosen index.
Hence a single source in an infinite condensation need not supply a seed that reaches every object.

\begin{figure}[H]
\centering
\KMchaptergraphic[width=0.91\linewidth]{09_directed_transport_graph.pdf}
\caption{A finite directed transport model.  The components \(\{A,B\}\), \(\{D,E\}\), and \(\{G\}\) are sources; \(C\) and \(F\) are reached downstream.}
\label{w25:fig:transport-graph}
\end{figure}

\begin{figure}[H]
\centering
\KMchaptergraphic[width=0.86\linewidth]{10_source_scc_condensation.pdf}
\caption{The condensation DAG makes the minimum seed count visible without searching every subset of roots.}
\end{figure}

\begin{numericalcertificate}[Directed seed count]\label{w25:px:7.4}
The test graph has five strongly connected components and three source components.  The theorem gives seed rank three.  Exhaustive search over every subset of vertices independently returns three, and the selected representatives reach all seven roots.

\paragraph{An explicit graph.}
We could not retrieve the original companion implementation.
For an independent calculation, Block~05 specifies vertices $A,B,C,D,E,F,G$ and the eight edges
\[
 A\to B,\ B\to A,\ B\to C,\ C\to F,\ D\to E,\ E\to D,\ E\to F,\ G\to F.
\]
The source components are $\{A,B\}$, $\{D,E\}$, and $\{G\}$; the other
components are $\{C\}$ and $\{F\}$. A bounded path search to length three
is proved closed under every original edge, which certifies equality with
unbounded reachability. The resulting label certificate is identified with
the actual quotient by mutual reachability. We obtain seed rank three and
exactly the four minimum sets
\[
 \{A,D,G\},\quad\{A,E,G\},\quad\{B,D,G\},\quad\{B,E,G\}.
\]
For a separate test of the implementation we enumerate every directed
graph on zero through four vertices, allowing loops, and every seed
subset. The theorem applies to arbitrary finite graphs.

\end{numericalcertificate}

\section{Prime-independent system seeds}

A compatible system should not be treated as an unrelated collection of \(\lambda\)-adic roots.  Its members share algebraic Frobenius polynomials, Hodge--Tate data, determinant information, and local Weil--Deligne packets. For background on compatible systems and their monodromy groups, see \cite{w25:Serre1998,w25:LarsenPink1992}.

\begin{definition}[Common arithmetic spine]\label{w25:px:8.1}
Let \(M\) be a number field.  A common spine \(\Compat\) consists of:
\begin{itemize}
\item characteristic polynomials \(P_v(X)\in M[X]\) at almost all places;
\item coefficient-prime independent weight and determinant data;
\item prescribed local Weil--Deligne or inertial packet labels at the ramified places.
\end{itemize}
For each finite place \(\lambda\) of \(M\), let
\[
X_{\lambda,m}(\Compat)
\]
be the finite set of admissible objects modulo \(\varpi_\lambda^m\) realizing the reduction of this spine.
\end{definition}

The system seed is the fibered object
\[
\boxed{
\Sys_{\mathrm{sys}}
=
\Sys_2^{\mathrm{wt}}
\times_{\Compat}
\prod_{\lambda\nmid2}'\Sys_\lambda.
}
\]
The fiber product notation states a compatibility requirement.  It does not prove that every fiber is nonempty.

\begin{theorem}[Adelic finite-depth completion]\label{w25:px:8.2}
Assume:
\begin{enumerate}
\item an algebraic common spine \(\Compat\) over a number field \(M\) is fixed;
\item for every finite place \(\lambda\) of \(M\) and every \(m\ge1\), the companion level \(X_{\lambda,m}(\Compat)\) is finite and nonempty;
\item the reduction forests are finitely branching;
\item the selected local conditions are closed under inverse limits.
\end{enumerate}
Then for every \(\lambda\) there is an infinite compatible branch
\[
\rho_\lambda\in\varprojlim_mX_{\lambda,m}(\Compat),
\]
and the collection \(\{\rho_\lambda\}_\lambda\) realizes the prescribed strictly compatible spine.
\end{theorem}

\begin{proof}
Finite-branch compactness gives an infinite branch in every coefficient-prime forest.  Inverse-limit closure gives an admissible \(\lambda\)-adic object.  By definition each finite level has the prescribed reductions of the common Frobenius and local packets.  Equality at every finite precision implies equality in the complete coefficient ring.  Thus all members realize the same spine.
\end{proof}

\begin{corollary}[Residual companion obstruction]\label{w25:px:8.3}
If
\[
X_{\lambda,1}(\Compat)=\varnothing
\]
for one coefficient prime \(\lambda\), no compatible completion with spine \(\Compat\) exists.  Deeper perturbations at other primes cannot create the missing residual companion.
\end{corollary}

\begin{figure}[H]
\centering
\KMchaptergraphic[width=0.82\linewidth]{13_common_system_spine.pdf}
\caption{The local members are coordinates of one system only after their finite data descend to a common algebraic spine.}
\end{figure}

\begin{example}[A scalar companion failure]\label{w25:px:8.4}
For
\[
f(x)=x^2+1,
\]
there are two simple branches at \(p=5\) and \(p=13\), no residual roots at \(p=3\) or \(p=7\), and one root modulo \(2\) that has no child modulo \(4\).  A complete \(5\)-adic branch therefore does not imply an adelic solution.
\end{example}

\begin{figure}[H]
\centering
\KMchaptergraphic[width=0.79\linewidth]{12_companion_forest_occupancy.pdf}
\caption{Finite companion levels for \(x^2+1=0\).  The obstruction at \(2,3,7\) is visible before any deep lifting argument begins.}
\end{figure}

\paragraph{Conditional assembly.}
The theorem above is conditional on the chosen spine and the stated local
inverse-limit closure. In the fixed-rank integral representation setting,
``closed under inverse limits'' means that every compatible family of admissible
finite representation classes, after coherent matrix framing and reconstruction,
satisfies the full selected local realization relations. It is not merely
closedness of an unrelated label space. Weight and packet relations retain their
supplied arithmetic meaning; they are parameters of the universal theorem.
For a general moduli functor, effectivity requires its own reconstruction
hypothesis or the corresponding full meaning of admissible inverse-limit closure.

The construction includes the common polynomials, good-place sets
with finite complements, coefficient-specific prescribed determinants, and every
selected weight and packet relation. Determinants are recovered from their
actual finite-class determinants. A single common field-valued character on the
whole Galois group is not assumed. The returned representations are continuous,
and their reductions form the actual compatible branches. Their common
polynomial identities hold at every declared good place, hence almost everywhere
for each coefficient prime.

Claim 8.2 proves the conditional implication for every system satisfying the given hypotheses. We must still verify those hypotheses for each intended arithmetic packet.

Concrete Hodge--Tate and Weil--Deligne attachments, torsion interpretations,
closure instances, and companion nonemptiness remain obligations of arithmetic
applications. Inertial-type labels are not upgraded to full Weil--Deligne data.

\paragraph{Completion of matrix representations and the arithmetic hypotheses.}
We work with matrix representations of a fixed group. For a complete separated ring $R$

and ideal $I$, compatible maps
$\rho_m:G\to\operatorname{GL}_d(R/I^m)$ reconstruct a unique integral
representation for that fixed compatible family. Multiplication and inverses
are verified after every reduction. If all finite representations are continuous
for the discrete quotient topology, the integral representation is continuous
for the ideal-adic topology. This does not assert uniqueness among all possible
branches of the allowed forest.

The forest has as its level the actual subtype of representations satisfying
the declared finite conditions. Those conditions must be preserved by reduction.
Finiteness and nonemptiness at every level give an infinite branch and hence an
actual continuous representation. Finiteness of the coefficient quotient alone
is not a substitute for finiteness of the allowed representation set for an
arbitrary source group. Surjectivity of the reductions is not required.

All coefficients of the characteristic polynomial commute with reduction.
Consequently, prescribed integral characteristic polynomials at every precision
hold exactly in the reconstructed representation. For a common coefficient field
$E$, local integral polynomials lie in $\Ocal_\lambda[X]$ and are compared with
$P_v\in E[X]$ only after mapping both into the local coefficient field. No field
embedding $E\to\Ocal_\lambda$ is assumed. The allowed-place predicate is explicit
and may depend on $\lambda$. Trivial action on a supplied subgroup is likewise
detected at every precision; identifying that subgroup with arithmetic inertia
is a separate input.

The eleventh block assembles continuous coefficient-field representations, exact
common polynomials and the prescribed local predicate from positive finite
depths. Depth-zero finiteness and nonemptiness are derived. Claims 8.2 and 11.1
already assume inverse-limit closure of the selected local conditions; an
unconditional closure theorem is not a missing hypothesis of their conditional
proofs. For the arithmetic interpretation we still need to
identify the admissible finite objects and the actual local
invariants with these data. The coherent-framing obligation is resolved by Block 14
below. An arbitrary local
predicate is not being renamed Hodge--Tate or Weil--Deligne compatibility.

\paragraph{Completion from conjugacy classes (Block 14).}
Over an $I$-adically complete separated commutative coefficient ring $R$,
we take finite-level objects of the fixed rank up to conjugation by an invertible matrix.

Assume the coefficient quotients $R/I^k$ are finite.
Conjugation commutes with coefficient reduction, and each conjugacy class has
finitely many frames over a finite coefficient ring. Thus finite allowed class
levels give finite full preimages of allowed matrix representations. Downward
admissibility and positive-depth nonemptiness yield an exactly compatible
matrix branch and an actual integral representation. More strongly, every
prescribed compatible class branch has such representatives, using finite
nonempty fibers over that branch. No surjectivity of reductions or lifting of
prescribed change-of-basis matrices is assumed. This does not assert uniqueness
up to integral conjugacy.

For finitely generated $I$ with finite $R/I$, finiteness of $R/I^k$ is derived.
One continuous representative per allowed class suffices, because continuity
is proved invariant under conjugation. Characteristic polynomials, determinants
and trivial action on a supplied subgroup are likewise actual invariants.
The unframed common-spine theorem constructs continuous coefficient-field
representations with the prescribed whole polynomials and the explicitly
supplied inverse-limit-closed local predicate.

An actual $\mathbb Z_3$ example applies the class-level completion theorem
for the cyclic group of order two and polynomial $X^2-1$, producing a nonidentity generator. Another
checked example has compatible classes represented by
$\operatorname{diag}(1,-1)$ modulo $3$ and
$\operatorname{diag}(-1,1)$ modulo $9$: these chosen matrices disagree under
reduction, and an actual swap of basis repairs them. Arbitrary independent
representatives therefore do not replace the framing argument.

The framing obligation is finished. Identifying the manuscript's arithmetic
admissible objects, actual local invariants and finite-level packet reductions
with this interface remains separate. An uninterpreted local predicate is not
a construction of Hodge--Tate or Weil--Deligne compatibility. The source's local
closure hypothesis remains explicit. Block 23 completes the universal
conditional implication; these particular arithmetic applications remain
unproved.

\paragraph{Actual local comparisons from fixed-depth certificates (Block 15).}
Let $R$ be an $I$-adically complete separated commutative ring with finite
coefficient quotients and an injective map into a field $K$. Fix a finite matrix
rank. For finitely many
local group maps $\phi_s:H_s\to G$ and integral template representations
$\tau_s$, fix detecting depths $d_s$. At precision $m$ retain matrices $P_{s,m}$
as part of the admissible object and require
\[
\rho_m(\phi_s(h))P_{s,m}=P_{s,m}\tau_{s,m}(h).
\]
For $m\ge d_s$ require their determinants to remain nonzero after reduction to
$R/I^{d_s}$. Earlier levels omit that test. Finite occupied augmented levels
give a compatible branch of both representations and comparisons. The integral
limits satisfy the actual equations and have nonzero determinants, so the
comparisons are units over $K$. A converse supplies all finite nodes from any
integral realization with these detectors. Finite-level invertibility and
compatible prior choices of comparisons are not assumed.

The unframed positive-depth version also retains continuity and whole common
polynomials. Its actual local isomorphisms are derived from the certificates;
there is no uninterpreted local-stability predicate for this particular problem.
The fixed depths and augmented-level occupancy remain explicit inputs.

We specialize to the maps
$G_{\mathbb Q_p}\to G_{\mathbb Q}$ induced by the field embeddings and choices
of algebraic closures. A nontrivial continuous quadratic character of
$G_{\mathbb Q}$, constructed from its action on $i^2=-1$, gives the integral
$2$-adic actions
\[
\tau(\sigma)=\operatorname{diag}(1,-1),\quad
\rho(\sigma)=\begin{pmatrix}1&-1\\0&-1\end{pmatrix},\quad
P=\begin{pmatrix}1&1\\0&2\end{pmatrix}
\]
at a nonidentity quadratic element. The determinant $2$ is detected modulo $4$.
The representations are conjugate over $\mathbb Q_2$ but not integrally
conjugate. A separate $\mathbb Z_3$ example invokes simultaneous completion
and reconstructs a comparison which is an integral nonunit and a field unit.

The bound is substantive: for the unipotent actions
$\rho_a(g)=\begin{pmatrix}1&ag\\0&1\end{pmatrix}$, every integral intertwiner
with $\rho_1$ has determinant $aP_{22}^2$. Taking $a=\pi^n$ for a nonzero
$\pi\in I$ rules out every
fixed detecting depth, even though all the field-valued approximants are
isomorphic and their integral limit is trivial. This does not refute Claim 8.2,
which already assumes inverse-limit closure of its chosen local conditions.

Exact prescribed local Galois action is stronger than an inertial-type label.
The common arithmetic packet interpretation, its coefficient comparisons and
the actual Hodge--Tate/Weil--Deligne attachment remain separate. The new theorem
does not supply a uniform bound for all intended arithmetic packets. Those
arithmetic applications remain open. Claim~8.2 gives the conditional implication under the stated closure hypothesis.

\paragraph{Derived comparison bounds (Block 16).}
For a finite group $\Gamma$ whose order is a unit in a commutative local
coefficient ring $R$, any prescribed equivariant residual isomorphism lifts to
an integral isomorphism. Lift its matrix to $A$ and define
\[
P=|\Gamma|^{-1}\sum_{g\in\Gamma}\rho(g)A\tau(g^{-1}).
\]
Reindexing proves equivariance, and reduction recovers the prescribed matrix.
Its determinant is a unit. Complete local coefficients with finite quotients,
occupied compatible finite conditions and this residual type therefore give
actual integral completion with detector depth one. A fixed continuous map
$G\to\Gamma$ permits pullback to infinite source groups. The finite-level
representations must factor through the same map, and the residual type is
imposed on their $\Gamma$-actions. No uniform determinant bound or augmented
certificate occupancy is assumed in this sector.

For a second sector let $R$ be a DVR with uniformizer $\pi$, fraction field $K$
and matrix rank $n$. If a fixed template $\tau$ has full $K$-linear action span,
finite generation and denominator clearing give a fixed $c$ such that
\[
\pi^c M_n(R)\subseteq\operatorname{span}_R\{\tau(g):g\in G\}.
\]
Normalize a field comparison to an integral $P$ with a unit entry. The displayed
span constructs an integral $B$ with $BP=\pi^cI$, so
\[
\det P\mid\pi^{cn},\qquad \det P\not\equiv0\pmod{\pi^{cn+1}}.
\]
One $c$ works for all integral representations in the fixed field-isomorphism
class. Jacobson density derives full span from actual irreducibility and a
scalar commutant. We impose these hypotheses directly and allow the fraction field of the DVR to be algebraically nonclosed.

If at every precision there is an integral representation of this rational
type satisfying the finite conditions, the derived bound supplies the
simultaneous certificates of Block 15 and preserves the type after completion.
The integral approximants are not required to be coherent, but their existence
is a substantive premise. Arbitrary torsion nodes are not asserted to lift.

Over $\mathbb Z_3$, the actual average corrects
$A=\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)$ to
$P=\left(\begin{smallmatrix}1&-1/2\\0&1\end{smallmatrix}\right)$ for the
involutions $\rho(g)=\left(\begin{smallmatrix}1&1\\0&-1\end{smallmatrix}\right)$
and $\tau(g)=\operatorname{diag}(1,-1)$. It preserves the residual comparison
and has determinant one. Pullback through the quadratic character of the
actual $G_{\mathbb Q}$ gives continuous arithmetic examples. In contrast, the
identity and $\operatorname{diag}(1,\mathrm{sign})$ over $\mathbb Z/4$ agree
modulo two but are not integrally conjugate. Their group order is not a unit.
These restricted results do not supply general arithmetic packet attachment,
all finite-level existence statements, or cross-coefficient compatibility.

\section{Compatible carriers and finite Frobenius separation}

One useful completion mechanism is available when the desired packet already occurs as a semisimple summand of a known compatible carrier. For the density of the union of Frobenius conjugacy classes, see \cite[Fact~2.27]{w27:Gee2022}. We use character independence in the semisimple algebra generated by the representations \cite{w25:CurtisReiner1962}.

\begin{theorem}[Finite Frobenius separation]\label{w25:px:9.1}
Let $\mathscr W_1,\ldots,\mathscr W_r$ be pairwise nonisomorphic strictly
compatible systems whose members are absolutely irreducible, with common
algebraic unramified trace values $t_i(v)$ in a number field $E$.
There are $r$ distinct permitted unramified places $v_1,\ldots,v_r$ for which
\[
 C=(t_i(v_j))_{j,i}\in M_r(E),\qquad \det C\ne0.
\]
Every coefficient-field embedding $\sigma_\lambda:E\hookrightarrow E_\lambda$
therefore sends $C$ to an invertible matrix. Its entries agree with the
ordinary representation traces
$\operatorname{Tr}(W_{i,\lambda}(\operatorname{Frob}_{v_j}))$
when the selected places satisfy the unramified compatibility convention
for that coefficient prime. In particular, places above the residue
characteristic of $\lambda$ are excluded from this ordinary trace comparison.
\end{theorem}

\begin{proof}
Fix one coefficient prime. The classical independence of the characters of
pairwise nonisomorphic absolutely irreducible representations and the density
of unramified Frobenius conjugacy classes give independent restricted trace
functions. Density here concerns the union of the conjugacy classes, not an
unsupported assertion about a set of chosen representatives.

For $r$ independent functions, their evaluation linear forms span the
$r$-dimensional coefficient dual: a proper span would leave a nonzero
coefficient vector annihilated by every evaluation, contradicting independence.
Choose a basis from the evaluations. Its $r$ distinct sample points give an
invertible square matrix. The common algebraic traces put that matrix over
$E$; an injective field embedding reflects the nonvanishing of its determinant.
All further field embeddings preserve the same nonvanishing.
\end{proof}
%
\begin{workednote}{Which trace digit recovers the multiplicity?}{2}{2}
For the two characters of a group of order two, sample the identity and the other element. Multiplicities \(u,v\) give traces \(b_1=u+v\) and \(b_2=u-v\). Over the rationals, \(u=(b_1+b_2)/2\). Over the residues, look at the same calculation.
\[
 (u,v)=(1,0)\ \longmapsto\ (1,1),\qquad
 (u,v)=(5,4)\ \longmapsto\ (9,1).
\]
The traces agree modulo \(8\). Knowing them modulo \(16\) determines both multiplicities modulo \(8\), since division by two uses one digit. This finite model illustrates the linear algebra of Theorem~\ref{w25:px:9.1}. The choice of arithmetic places has its own hypotheses. See Plate~V17 of the \hyperlink{plate223}{\emph{Visual Supplement}} for a three-character calculation.
\end{workednote}

\paragraph{Separation and arithmetic coverage.}
We prove characteristic-zero independence for finite-dimensional

irreducible representations of arbitrary monoids. Finiteness of the group and
algebraic closedness of the field are not needed for this result. The proof
uses the actual monoid algebra and Jacobson density to select constituent
actions. Jointly continuous coordinate actions have continuous characters.
Coverage in every open normal quotient of a compact totally disconnected group
implies density of the conjugacy-saturated samples and hence the finite separator.
For the general arithmetic application we need Frobenius coverage. In Block~25 we prove
the bridge from componentwise nonisomorphic systems to nonisomorphic members
at the selected coefficient prime, under density on the required good-place
overlaps. It also proves the complete restricted separator for a fixed finite
cyclotomic Galois group over $\Q$, with arithmetic coverage derived from the
proved Dirichlet theorem. The full arithmetic theorem remains partial. Selection
is existential and gives no effective upper bound on the selected primes.
A common algebraic matrix is still distinct from an ordinary unramified trace
comparison at all coefficient primes simultaneously.

\paragraph{System isomorphism and good-place overlaps (Block 25).}
The system equivalence used here is componentwise representation isomorphism:
\[
 \mathscr W_i\simeq\mathscr W_j
 \quad\Longleftrightarrow\quad
 \forall\lambda,\ W_{i,\lambda}\simeq W_{j,\lambda}.
\]
For finite-dimensional irreducible representations of any monoid over a
characteristic-zero field, the new character-rigidity theorem proves that
equality of characters is equivalent to an actual equivariant linear isomorphism.
Neither a finite group nor an algebraically closed coefficient field is needed.

Suppose two members are isomorphic at $\lambda_0$. Injectivity of the common
coefficient embedding gives $t_i(v)=t_j(v)$ at every place good for $\lambda_0$.
At another coefficient prime $\lambda$, this equality compares actual member
traces on the intersection of the two good-place sets. Conjugacy density of
that intersection and continuity extend the equality to the whole group;
character rigidity then gives an actual isomorphism at $\lambda$.
Thus the nonisomorphism of systems supplies the required nonisomorphism of
members. Equality of optional labels or record fields is not used as a
substitute for representation equivalence.

The generic separator now derives this bridge and permits any additional finite
set of excluded places. Its coverage premise retains every finite deletion:
for each finite excluded set and each open normal quotient, every quotient
class contains a conjugate of an allowed sample. This implies density on each
pair of cofinite good-place sets; no all-coefficient-prime common ordinary-trace
domain is assumed.

\paragraph{Arithmetic coverage for a fixed cyclotomic extension (Block 25).}
Let $n>0$ and let $L=\Q(\zeta_n)$ be a cyclotomic number field. The canonical
isomorphism
\[
 \operatorname{Gal}(L/\Q)\simeq(\mathbb Z/n\mathbb Z)^\times
\]
defines $\sigma_p$ by $\sigma_p(\zeta_n)=\zeta_n^p$ when $p\nmid n$.
For every automorphism $\sigma$, finite set $B\subset\mathbb N$ and bound $b$,
we find a rational prime $p>b$, with $p\notin B$ and
$p\nmid n$, such that $\sigma_p=\sigma$. The prime-existence step uses the
proved Dirichlet theorem in the pinned Mathlib dependency.

We obtain arithmetic witnesses in the finite cyclotomic case. There is
an actual maximal prime $\mathfrak P$ of $\mathcal O_L$ above $(p)$, its
ramification index is one, and $\sigma_p$ belongs to its decomposition group.
For every integral $x\in\mathcal O_L$,
\[
 \overline{\sigma_p(x)}=\overline{x}^{\,p}
 \quad\text{in }\mathcal O_L/\mathfrak P.
\]
The residue identity is proved on all integral elements using
$\mathcal O_L=\mathbb Z[\zeta_n]$. Existence of $\mathfrak P$ is obtained by
lying over, rather than assumed. This specifies arithmetic Frobenius, with
$p$-power residue action. The action and unramifiedness statements also hold
for every maximal prime above the selected $p$.

Consequently, for pairwise componentwise nonisomorphic compatible irreducible
representation families of this fixed finite Galois group, the common algebraic
trace matrix can be selected at distinct rational primes outside any prescribed
finite set, with nonzero determinant. Every coefficient embedding preserves its
nonvanishing; actual member trace comparisons retain that member's good-prime
condition. No coverage or character-continuity hypothesis is added in this
cyclotomic specialization: the prime coverage is proved, and the finite
extension's Krull topology is discrete. A concrete conductor-four instance uses
the actual field $\Q(\zeta_4)$.

This is a complete restricted arithmetic case of Claim 9.1. It does not establish
coverage in arbitrary finite quotients of the absolute Galois group, nor the
Hodge--Tate and Weil--Deligne comparisons of Claim 9.2.

\paragraph{Absolute Galois restriction and arithmetic witnesses (Block 26).}
Fix a cyclotomic number field $L=\Q(\zeta_n)$ with $n>0$ and an embedding
$j:L\hookrightarrow\overline{\Q}$. The new restriction map
\[
 q_L:G_{\Q}\longrightarrow\operatorname{Gal}(L/\Q),\qquad
 j(q_L(\gamma)x)=\gamma(j(x)),
\]
is an actual continuous surjective homomorphism with open kernel. Surjectivity
is derived by extending automorphisms to the algebraic closure. Pullback along
a surjective homomorphism preserves and reflects equivariant linear
isomorphisms, invariant subspaces, and irreducibility. These assertions keep
the underlying linear maps and submodules and do not assume a finite acting
group. In particular, the equivalence relation for systems is preserved and
reflected componentwise.

The arithmetic witnesses use the integral closure
$\mathcal A$ of $\mathbb Z$ in $\overline{\Q}$. For each rational prime $p$,
we construct a maximal ideal $\mathfrak Q$ of $\mathcal A$ above $(p)$ and
an actual element $\gamma_p\in G_{\Q}$ such that
\[
 \gamma_p\in\operatorname{Stab}_{G_{\Q}}(\mathfrak Q),\qquad
 \overline{\gamma_p(a)}=\overline a^{\,p}
 \quad(a\in\mathcal A).
\]
The existence argument applies Mathlib's proved profinite stabilizer-surjectivity
theorem to this actual invariant ring. The residue $p$-power map is proved
bijective by taking $p$-th roots in $\overline{\Q}$ and showing that they
remain integral when their $p$-th powers are integral. This constructs an
arithmetic Frobenius witness in the prime-ideal decomposition group; it does
not assert that an arbitrary global lift belongs to that group.

When $p\nmid n$, the comparison with the finite cyclotomic sample is proved:
\[
 q_L(\gamma_p)=\sigma_p,
 \qquad \sigma_p(\zeta_n)=\zeta_n^p.
\]
Reduction distinguishes $n$-th roots of unity at such a prime. Indeed, if
$x^n=y^n=1$ and their reductions agree, the factorization of $x^n-y^n$ gives
\[
 (x-y)\sum_{i=0}^{n-1}x^i y^{n-1-i}=0.
\]
The second factor reduces to $n\overline y^{\,n-1}\ne0$, so the domain
property gives $x=y$. This proves both Frobenius recognition on the
cyclotomic generator and triviality of its inertia action. Consequently,
every representation pulled back through $q_L$ is unramified there.

We prove the valuation formulation separately. For any valuation subring
$A\subset\overline{\Q}$ with residue characteristic $p\nmid n$, its actual
residue-action kernel fixes every $n$-th root of unity. A supplied element of
its decomposition subgroup with $p$-power residue action restricts to
$\sigma_p$. These statements use Mathlib's valuation inertia and decomposition
subgroups. No identification of the valuation and integral-closure prime
models is assumed in the formal comparison.

For a compatible family $\rho_{i,\lambda}$ of representations of the fixed
finite group, set $V_{i,\lambda}=\rho_{i,\lambda}\circ q_L$. Suppose the
actual absolute-Galois members are irreducible and the systems are pairwise
componentwise nonisomorphic. The finite prime separator now yields distinct
permitted rational primes $p_j$, actual prime ideals $\mathfrak Q_j$ and
arithmetic Frobenius witnesses $\gamma_j$ as above, outside any prescribed
finite set, such that the common algebraic trace matrix has nonzero
determinant. Every coefficient embedding preserves this nonvanishing, and
\[
 \iota_\lambda(t_i(p_j))=
 \operatorname{tr}(V_{i,\lambda}(\gamma_j))
\]
whenever $p_j$ is good for that coefficient member. The operator and trace
values agree for every global lift with the same cyclotomic restriction.
Neither Frobenius-witness existence nor quotient coverage is a supplied
hypothesis in this restricted arithmetic theorem. The common cyclotomic
factorization and the compatible trace data remain explicit hypotheses.

This completes the passage to actual absolute-Galois Frobenius witnesses for
the fixed cyclotomic class. It does not establish prime coverage for arbitrary
finite Galois extensions. Claim 9.1 therefore remains partial.

Pullback along a nonsurjective
homomorphism can make inequivalent irreducible representations isomorphic.
Samples can cover one quotient while missing an open quotient of the full
group. Finally, in $\mathbb Z_2$, the distinct square roots $1$ and $-1$ have
the same residue, so the condition that the root order be a unit cannot be
discarded.

\paragraph{General finite-field Frobenius comparison (Block 27).}
Let $L/\Q$ now be any finite normal number field, with a chosen embedding
$j:L\hookrightarrow\overline{\Q}$. Write $\mathcal A$ for the integral
closure of $\mathbb Z$ in $\overline{\Q}$. The embedding restricts to an
injective map $\mathcal O_L\to\mathcal A$ which intertwines the actual
Galois actions. If $\mathfrak Q\subset\mathcal A$ is maximal above $(p)$,
its contraction $\mathfrak P\subset\mathcal O_L$ is a nonzero maximal
ideal above $(p)$, and the induced residue map is injective.

Restriction carries the actual decomposition group at $\mathfrak Q$ into
that at $\mathfrak P$, carries ideal inertia into ideal inertia, and
preserves the arithmetic $p$-power residue action. Thus the absolute
Frobenius constructed in Block 26 gives a simultaneous finite Frobenius
at the contracted prime. This assertion applies to arbitrary finite normal
number fields and does not require a cyclotomic generator.

The exceptional primes are controlled by the actual field discriminant:
\[
 S_L=\{p\text{ rational prime}:p\mid\operatorname{disc}(L)\}.
\]
This set is finite. For $p\notin S_L$, every prime of $\mathcal O_L$
above $(p)$ is unramified. We prove that the inertia cardinality
is the ramification index. It follows that inertia is trivial and the
arithmetic Frobenius at a fixed finite prime is unique as a field
automorphism. Neither trivial inertia nor uniqueness is assumed in place
of the arithmetic unramifiedness condition.

The choice of absolute prime and Frobenius lift is also controlled. Let
$(\mathfrak Q_u,\gamma_u)$ and $(\mathfrak Q_v,\gamma_v)$ be any two
actual arithmetic witnesses at the same rational prime. Transitivity on
primes of $\mathcal A$ above $(p)$ gives $a\in G_{\Q}$ with
\[
 \mathfrak Q_v=a\mathfrak Q_u,\qquad
 \gamma_v^{-1}a\gamma_u a^{-1}\in I_{\mathfrak Q_v}.
\]
Consequently, any representation trivial on $I_{\mathfrak Q_v}$ has the
same trace on the two witnesses. For representations factoring through
$L$, triviality on this actual absolute inertia is derived whenever
$p\notin S_L$. The restrictions of all absolute witnesses at such a prime
therefore form a single conjugacy class. This conclusion requires only
the indicated finite factorization and the discriminant exclusion.

There is a final compatibility between embeddings. For a normal subfield
$L\subset\overline{\Q}$, restriction defined through a chosen embedding
is conjugate to canonical restriction by one fixed automorphism of $L$.
This identifies their conjugacy classes and lets the arithmetic comparison
apply directly to the fixed fields of open normal subgroups of $G_{\Q}$.
Those fixed fields are proved to be finite Galois number fields, with the
original open normal subgroup as the kernel of restriction.

The remaining prime-existence obligation now has a precise formulation.
For every finite Galois subfield $L$, every finite set $B$ of rational
primes, and every $\sigma\in\operatorname{Gal}(L/\Q)$, require a prime
$p\notin B\cup S_L$ and an actual absolute arithmetic witness $\gamma_p$
such that
\[
 q_L(\gamma_p)\sim\sigma.
\]
We prove that this assertion is equivalent to the cofinite quotient
coverage required by the general separator, for any fixed choice of actual
Frobenius witnesses. The equivalence derives independence from the witness
choices; it does not supply the displayed prime-existence assertion.
Arbitrary finite exclusions absorb $S_L$, and the resulting conditional
density theorem preserves the separate good-prime sets of coefficient
members. General prime coverage remains unproved, so Claim 9.1 remains
partial.
This new arithmetic interface has base $\Q$. For the source's general-base
instances involving $G_{F,S}$, the analogous actual-prime and norm-power
Frobenius attachment and coverage over $F$, or a proved transfer to the
rational-base result, also remain necessary.

\paragraph{Finite deletion can destroy density.}
In the actual discrete group $C_2=\{1,a\}$, set $s(0)=a$ and $s(m+1)=1$.
The original samples are surjective and satisfy quotient coverage. Removing
index zero leaves only the identity, so both density and quotient coverage fail.
The actual rational sign and trivial characters agree on the remaining samples
but differ globally. This checked example explains why ordinary coverage alone
cannot justify deleting the bad places in the system comparison.

\begin{theorem}[Compatible-carrier summand completion]\label{w25:px:9.2}
Suppose a semisimple strictly compatible carrier decomposes as
\[
\mathscr W
\cong
\bigoplus_{i=1}^{r}
\mathscr W_i^{\oplus c_i},
\]
with the \(\mathscr W_i\) as above.  At one coefficient prime \(\lambda_0\), suppose a semisimple summand has the form
\[
V_{\lambda_0}
\cong
\bigoplus_{i=1}^{r}
W_{i,\lambda_0}^{\oplus m_i},
\qquad
0\le m_i\le c_i.
\]
Then
\[
\boxed{
V_\lambda
=
\bigoplus_{i=1}^{r}
W_{i,\lambda}^{\oplus m_i}
}
\]
defines a strictly compatible summand at every coefficient prime.  The vector \((m_i)\) is uniquely recoverable from finitely many Frobenius traces supplied by the separation theorem.
\end{theorem}

\begin{proof}
Use the same multiplicities in every member of the compatible carrier.  Direct sums preserve strict compatibility, and \(m_i\le c_i\) makes \(V_\lambda\) a summand of \(W_\lambda\).  At the separating places, the target trace vector is \(C\bm m\).  Full column rank makes \(\bm m\) the unique solution.
\end{proof}

\paragraph{Recovery and realization are different steps.}
For a certified square separator the coefficient vector is $C^{-1}t$.
This is a valid carrier multiplicity vector only when every entry is a
nonnegative integer and satisfies its capacity bound $m_i\le c_i$.
We prove uniqueness of natural multiplicities in characteristic zero and transport through a field embedding. Reduction modulo a residue characteristic can lower rank. Below we construct the representation and establish the common-polynomial identity. The local comparisons still require their own arithmetic inputs.

\paragraph{Scope of the supplied-carrier hypothesis.}
Claim 9.2 supplies the compatible carrier, its decomposition and the compatible
constituent systems. Constructing unknown such objects is not required by that
conditional theorem. The remaining formal obligation is that finite sums preserve
the intended actual local arithmetic structures, together with the arithmetic
separator input. The algebraic monodromy results below do not by themselves
identify attached Weil--Deligne representations or Hodge--Tate comparison data.

\paragraph{Explicit summands inside a supplied decomposition.}
Let $K$ be a field, let $G$ be a monoid, and let
$\rho_i:G\to\operatorname{End}_K(W_i)$ be actual representations on
finite-dimensional spaces, indexed by a finite set $I$. For natural numbers
$m_i\le c_i$, set
\[
 U_m=\prod_{i\in I}\prod_{k<m_i}W_i,
 \qquad U_c=\prod_{i\in I}\prod_{k<c_i}W_i.
\]
These finite products realize the corresponding finite direct sums. The
representation on $U_m$ acts componentwise. Define $j:U_m\to U_c$ by retaining
the first $m_i$ copies and filling every remaining coordinate with zero.
Define $r:U_c\to U_m$ by restriction to the selected copies. We obtain
\[
 rj=1_{U_m},\qquad
 j\rho_m(g)=\rho_c(g)j,\qquad
 r\rho_c(g)=\rho_m(g)r.
\]
The image of $j$ is exactly the subspace whose unused coordinates vanish.
Consequently $jr$ is an equivariant idempotent. A supplied equivariant
isomorphism $D:W\xrightarrow{\sim}U_c$ gives the split maps
$D^{-1}j$ and $rD$ inside the original carrier. The decomposition $D$ is an
input; these statements do not construct a decomposition of an unknown
arithmetic carrier.

For each $g\in G$ we obtain
\[
 \det\bigl(XI-\rho_m(g)\bigr)
 =\prod_{i\in I}\det\bigl(XI-\rho_i(g)\bigr)^{m_i},
 \qquad
 \operatorname{Tr}\bigl(\rho_m(g)\bigr)
 =\sum_{i\in I}(m_i:K)\operatorname{Tr}\bigl(\rho_i(g)\bigr).
\]
Constituents may have different dimensions. Zero multiplicities, zero-dimensional
constituents, and the empty index set are included. If at a permitted sample
$g$ the constituent polynomials are the images of $P_{i,g}\in E[X]$ under a
specified map $E\to K$, the summand polynomial is the image of
$\prod_iP_{i,g}^{m_i}$. Applying this independently at each coefficient field
preserves a supplied common polynomial family. This does not establish the
Hodge--Tate or Weil--Deligne conditions in strict compatibility.

Joint continuity of the constituent actions implies joint continuity of the
constructed action. The inclusion and retraction are continuous for the
product topologies, and triviality on a supplied subgroup is preserved.
Neither continuity nor triviality is inferred for a carrier whose corresponding
hypothesis has not been supplied. The maps transported by $D$ are proved
algebraically; their topological interpretation additionally requires the
appropriate continuity of $D$ and its inverse.

For the three-character example below, the construction produces an actual
three-dimensional summand inside the carrier of dimension seven. At the sample
$(0,1)$ its characteristic polynomial is $(X-1)^2(X+1)$. A separate checked
counterexample uses the coordinate inclusion $\mathbf Q\to\mathbf Q^2$, its
coordinate retraction, and the swap involution: the split law holds, but
compression sends the swap to zero and therefore fails to preserve its square.
Thus selecting whole constituent copies, with the proved equivariance, is
essential to this construction.

\paragraph{Algebraic monodromy data on the selected copies.}
Fix a field $K$ and a nonzero scalar $q\in K^\times$. On each constituent
$W_i$, supply an automorphism $F_i$ and a nilpotent endomorphism $N_i$ with
$F_iN_iF_i^{-1}=qN_i$. The scalar $q$ is common to this finite family.
The componentwise operators $F_m,N_m$ on $U_m$ satisfy the same relation;
$F_m$ is invertible and $N_m$ is nilpotent. The split maps constructed above
intertwine both operators. The proof first identifies the independently defined
kernel through an equivariant linear isomorphism
\[
 \ker N_m\simeq\prod_{i\in I}\prod_{k<m_i}\ker N_i.
\]
The relation, with $q\ne0$, proves that both $F_i$ and its inverse preserve
$\ker N_i$. Thus $F_i|_{\ker N_i}$ is an actual automorphism, and we obtain
\[
 \det(XI-F_m|_{\ker N_m})
   =\prod_{i\in I}\det(XI-F_i|_{\ker N_i})^{m_i}.
\]
The corresponding kernel dimensions and traces are additive with multiplicity.
Common constituent kernel polynomials, when supplied through a coefficient-ring
map, give the mapped product polynomial for the summand. Whole-space Frobenius
polynomials are not substituted for these kernel polynomials.

The exact special chain has basis $e_0,\ldots,e_{n-1}$ and operators
\[
 Ne_0=0,\qquad Ne_j=e_{j-1}\ (j>0),\qquad Fe_j=aq^{-j}e_j,
 \qquad a,q\in K^\times.
\]
We prove $N^n=0$, and for $n>0$ also $N^{n-1}\ne0$ and
$\ker N=Ke_0$. Consequently its kernel polynomial is $X-a$, whereas its
whole-space polynomial is $\prod_{j=0}^{n-1}(X-aq^{-j})$.
The zero-length chain is included as a zero-dimensional space; the assertion
$\ker N=Ke_0$ is made only for positive length.

For $n>1$, replacing $N$ by zero retains exactly the same $F$ and the same
whole-space characteristic polynomial, while changing the degree of the kernel
polynomial from one to $n$. Both pairs still satisfy the algebraic monodromy
relation. This example shows that whole Frobenius data alone do
not determine the monodromy kernel polynomial. It is not asserted to be a
counterexample among the intended strictly compatible arithmetic systems.

These statements concern supplied algebraic pairs. No Weil-group or inertia
action, Hodge--Tate object, arithmetic comparison, or realization of the pair
from a Galois representation is constructed here. The polynomial convention is
$\det(XI-F|_{\ker N})$; no identification with an inertia-dependent local
Euler factor is asserted. Claim 9.2 remains partial at its full arithmetic scope.

\paragraph{Checked group, inertia and monodromy finite sums (Block 12).}
Let $K$ be a field, $G$ a group, and $\nu:G\to K^\times$ a character.
The new datum consists of an actual representation $r$ and nilpotent $N$ with
$r(g)N=\nu(g)Nr(g)$ for every $g$. For a supplied subgroup $H$, define
\[
 E(D,H)=\ker N\cap V^H.
\]
This is the intersection of independently defined kernel and actual invariant
subspaces. For normal $H$, the restricted whole-group representation and its
inverse automorphisms are constructed. A change from $\varphi$ to $\varphi h$,
with $h\in H$, leaves the restricted operator itself unchanged.

For a finite family of finite-dimensional constituents and natural multiplicities,
the actual local space of the constructed sum is linearly equivalent to the sum of the constituent local spaces, equivariantly
for every group element. Its characteristic polynomials multiply, its dimensions
and traces add, and maps intertwining both the group and $N$ restrict to the
local spaces. The explicit bounded-copy inclusion and retraction still split
there. Finite inertia image and an open inertia kernel are preserved.

Writing $Q_D(T)$ for the reversed local characteristic polynomial, we obtain
\[
 Q_D(T)=\det(1-T r(\varphi)\mid E(D,H)),\qquad Q_D(0)=1,
 \qquad
 Q_{\bigoplus_iD_i^{\oplus m_i}}(T)=\prod_iQ_{D_i}(T)^{m_i}.
\]
The abstract formulas do not need characteristic zero. Normality and finite
dimension appear explicitly where used. Arithmetic identification of $G,H,\nu$
and $\varphi$ remains separate. In the geometric-Frobenius convention,
$\nu(\varphi)$ is the inverse residue cardinality; it is this unit, rather than
the residue cardinality, that enters the earlier special-chain parameter.

An explicit action of $C_2\times\mathbb Z$ has $\nu(\varphi)=1/3$,
$F=\operatorname{diag}(2,6,18)$ and $Ne_1=e_0$, $Ne_2=e_1$, $Ne_0=0$.
Trivial inertia gives local dimension one and denominator $1-2T$; scalar sign
inertia gives dimension zero and denominator one. The entire $F$ and $N$ are
equal in these two examples, and $N^2\ne0$. Thus inertia cannot be omitted.
Conversely, unramified chains of lengths one and three have equal Euler
denominators while only the first has $N=0$. Euler factors therefore do not
identify complete monodromy data.

The remaining arithmetic comparison is
$\operatorname{WD}(\bigoplus_i V_i^{\oplus m_i})\cong
\bigoplus_i\operatorname{WD}(V_i)^{\oplus m_i}$ for the actual attached functor,
intertwining the Weil action and monodromy, together with the intended coefficient
and Hodge--Tate comparisons. These are not supplied by the abstract datum.
Claim 9.2 remains partial at its full arithmetic scope.

Recovered multiplicities determine the semisimple isomorphism type relative
to the specified constituents, not a canonical embedding or projector inside
a repeated isotypic component. For example, the two projectors
$\operatorname{diag}(1,0)$ and $\operatorname{diag}(0,1)$ on a two-dimensional
trivial representation are distinct equivariant idempotents with trace one.

\begin{figure}[H]
\centering
\KMchaptergraphic[width=0.86\linewidth]{14_frobenius_separator_matrix.pdf}
\caption{The trace array $A$ has dependent columns. The character evaluations in $C$ separate the multiplicities in characteristic zero.}
\end{figure}

\begin{numericalcertificate}[Multiplicity recovery]\label{w25:px:9.3}
The number of evaluations alone does not suffice. In the array $A$
of the original illustration, the sum of the first and third columns
equals twice the second. Thus
\[
 A(1,0,1)^{\mathsf T}=A(0,2,0)^{\mathsf T}=(2,4,2)^{\mathsf T}.
\]
We use a separate exact example for recovery. We evaluate the trivial
character and two independent sign characters of $(\mathbf Z/2\mathbf Z)^2$
at $(0,0),(1,0),(0,1)$. This gives
\[
 C=\begin{pmatrix}1&1&1\\1&-1&1\\1&1&-1\end{pmatrix},
 \qquad \det C=4,
 \qquad C\begin{pmatrix}2\\0\\1\end{pmatrix}
       =\begin{pmatrix}3\\3\\1\end{pmatrix}.
\]
We verify that these are the traces of actual one-dimensional
representations, recover $(2,0,1)$ uniquely, reject a target whose unique
solution is $(1/2,0,0)$, and reject $(4,0,1)$ under capacities $(3,2,2)$.

Modulo two, all three columns of $C$ coincide. These checks concern
finite-image representations. The example does not supply Frobenius data
for an arithmetic carrier. We have not rerun the original companion
calculation.
\end{numericalcertificate}

The theorem is substantial only when a suitable compatible carrier and its irreducible compatible constituents are already known.  It does not assert that every geometric representation embeds into such a carrier.

\paragraph{Finite-exponential reconstruction and a cubic inverse (Block 13).}
Let $K$ be a characteristic-zero field and let $(r,N)$ be supplied group data
with nilpotent $N$ and $r(g)N=\nu(g)Nr(g)$. For a supplied scalar map satisfying
\[
t(gh)=t(g)+\nu(g)t(h),
\]
we construct
\[
\rho(g)=\exp(t(g)N)r(g),\qquad
\exp(aN)=\sum_{j=0}^{d-1}\frac{a^j}{j!}N^j\quad(N^d=0).
\]
We prove the representation laws, finite-copy and split-map
compatibility, and joint continuity from continuity of $N$, $r$ and $t$ with
the stated continuous vector-space operations. The monodromy fixed kernel
intersected with subgroup invariants is unchanged by this twist. For normal
inertia, its restricted action and finite-dimensional Euler denominator agree.
Twisting again by $-t$ recovers the datum with $N$ still supplied.

Block 13 also established an extracted inverse on the explicit class $N^3=0$:
\[
\log_2 U=(U-I)-\tfrac12(U-I)^2,\qquad
 a^{-1}\log_2(\exp(aN))=N\quad(a\ne0).
\]
Both exponential/logarithmic inverse identities are checked on the cubic
nilpotent and unipotent loci. If a supplied common sample $u$ has
$r_D(u)=r_E(u)=I$ and $t(u)\ne0$, an intertwiner of the reconstructed cubic
actions recovers both original group equivariance and monodromy equivariance.
The general nilpotence exponential theorem is not restricted to this cubic
class, but the extracted inverse in Block 13 was. Block 20 below removes
that restriction by using the full finite logarithm.

The rational affine-group example has $u=(1,1)$, $d=(0,1/3)$ and
\[
\rho(u)=\begin{pmatrix}1&1&1/2\\0&1&1\\0&0&1\end{pmatrix},
\qquad \rho(d)=\operatorname{diag}(1,3,9).
\]
Reversing the factor order or dropping the quadratic term gives checked
failures. For the length-four chain, the quadratic logarithm has erroneous
$e_3$-to-$e_0$ coefficient $-1/3$, so its cubic restriction is substantive.
A zero-parameter sample also fails to recover $N$.

No arithmetic group, tame cocycle or required sample is constructed by these
statements. The attached comparison for every intended representation,
coefficient comparisons and Hodge--Tate/period data remain separate. Finite
inertia image and an open inertia kernel of $r$ are not asserted to persist
under this twist to $\rho$. Claim 9.2 remains partial.

\section{Finite spectral occupancy}

System completion produces arithmetic members.  It does not prove that a desired packet occurs in a global carrier.  In a fixed finite-dimensional semisimple carrier, however, occupancy is an exact projector question.

Let \(E\) be a field of characteristic zero and let \(T_1,\ldots,T_N\) be commuting operators on a finite-dimensional \(E\)-vector space \(A\), each diagonalizable over \(E\).  Thus the selected spectra split over the coefficient field.  Let \(a_i\in E\) be a selected target scalar for \(T_i\), possibly absent from its spectrum.  Define
\[
e_i
=
\prod_{\mu\in\Spec(T_i)\setminus\{a_i\}}
\frac{T_i-\mu I}{a_i-\mu},
\qquad
e_T=\prod_{i=1}^{N}e_i,
\]
with \(e_i=0\) if \(a_i\) is absent.

\begin{theorem}[Exact finite occupancy trace]\label{w25:px:10.1}
The operator \(e_T\) is the projector onto the joint eigenspace
\[
A_T
=
\{v:T_iv=a_iv\text{ for every }i\}.
\]
Moreover,
\[
\boxed{
\Tr(e_T)=\rank(e_T)=\dim A_T\in\Z_{\ge0}.
}
\]
The trace is identified with its unique nonnegative integer preimage under \(\Z\hookrightarrow E\).  Thus \(\Tr(e_T)>0\) refers to that integer, not to an ordering of an arbitrary field \(E\).  The finite packet is occupied exactly when this integer is positive.  In positive characteristic the field-valued trace can vanish for a nonzero projector; the rank test, not a positive field trace, must then be used.
\end{theorem}

\begin{proof}
For each operator, its finite set of actual eigenvalues is used without
multiplicity. The polynomial
\[
 p_{i,a}(X)=\prod_{\mu\in\Spec(T_i)\setminus\{a\}}
 (a-\mu)^{-1}(X-\mu)
\]
is used when $a$ occurs, and the zero polynomial otherwise. For an eigenvector
$T_i v=bv$, evaluation gives
\[
 p_{i,a}(T_i)v=\begin{cases}v&b=a,\\0&b\ne a.\end{cases}
\]
Because the eigenspaces span $A$, this proves that $e_i=p_{i,a_i}(T_i)$ maps
all of $A$ into the selected eigenspace and fixes that eigenspace pointwise.
It therefore proves the individual projector and image assertions, including
an absent target.

Polynomials in commuting operators commute. If projections $P,Q$ onto
$U,W$ commute, then $PQ$ maps into both $U$ and $W$, and fixes every vector
in $U\cap W$. Induction proves that the actual ordered product $e_T$ is a
projection onto $A_T$; commutation also makes the result independent of the
ordering. An empty list of conditions gives the identity.

For a projection onto a subspace, the direct sum of its image and kernel
identifies it with $I\oplus0$. Thus its trace in $E$ is the natural dimension
of its image cast into $E$. In characteristic zero this cast is injective,
so there is a unique natural integer represented by the trace. That integer
is positive exactly when the joint eigenspace contains a nonzero vector.
\end{proof}

\paragraph{Naturality and finite hypotheses.}
If $F T_i=U_i F$ and the source operators split, then
$F e_{T,a}=e_{U,a}F$. This follows first on source eigenvectors and then on
their span. In particular, a change of basis conjugates the constructed
projector and preserves its trace. Adding conditions decreases the actual
joint eigenspace and cannot increase its dimension. These statements do not
assume an orthonormal basis or a positive definite inner product.

\paragraph{A specified finite realization.}
On $\Q^4$, take the diagonal operators with diagonal lists
\[
(1,1,1,0),\quad(2,2,0,0),\quad(3,0,0,0),\quad(0,4,4,4)
\]
and target scalars $(1,2,3,4)$. All four targets occur individually. Imposing
these conditions successively gives actual projector ranks $3,2,1,0$.
The last packet is empty despite individual feasibility. The formal code
checks these operators, projector formulas, traces and dimensions. This is
a newly specified realization, not a claim to have recovered the original
companion implementation.
%
\begin{workednote}{What one more joint eigenvector changes}{2}{3}
Take three commuting diagonal operators on \(\mathbb Q^3\). Read each column below as the three eigenvalues of one basis vector. We seek the joint label \((0,1,1)\).
\[
 \begin{array}{c|ccc|c}
  & e_1&e_2&e_3&\text{new }e_4\\ \hline
  T_1&0&0&1&0\\ T_2&1&0&1&1\\ T_3&0&1&1&1\\ \hline
  (I-T_1)T_2T_3&0&0&0&1
 \end{array}
\]
The first three columns witness all three pairs of requirements. Adjoining the fourth leaves every individual spectrum unchanged and raises the joint trace from zero to one. Theorem~\ref{w25:px:10.1} detects exactly that change. Compare Plate~V18 of the \hyperlink{plate206}{\emph{Visual Supplement}}.
\end{workednote}

\paragraph{Why the hypotheses cannot be omitted.}
For
\[
 P=\begin{pmatrix}1&0\\0&0\end{pmatrix},\qquad
 Q=\tfrac12\begin{pmatrix}1&1\\1&1\end{pmatrix},
\]
each operator is idempotent, but $PQ$ is not idempotent and has trace $1/2$.
For the Jordan block $J=\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)$,
the singleton-spectrum Lagrange polynomial is $1$, so the formula produces
the identity although the eigenspace at $1$ is only a line. Both failures
are exact formal counterexamples to dropping the corresponding hypotheses,
not counterexamples to the theorem with those hypotheses retained.

\begin{figure}[H]
\centering
\KMchaptergraphic[width=0.77\linewidth]{15_finite_occupancy_ranks.pdf}
\caption{A consistent sequence of finite conditions narrows the carrier from ranks \(3\) to \(2\) to \(1\).  One inconsistent condition forces the joint projector to zero.}
\end{figure}

\begin{conjecture}[Universal occupancy]\label{w25:px:10.2}
For every admissible finite arithmetic packet in the intended global class, there exists a finite-dimensional carrier in which the associated joint projector has positive trace.
\end{conjecture}

This conjecture is not a consequence of the projector formula.  The formula measures occupancy exactly once the carrier is fixed.  It cannot force the trace to be positive.

\section{A conditional system-completion criterion}

The preceding results can be assembled without promoting their missing hypotheses to theorems.

\begin{theorem}[Residual-system completion criterion]\label{w25:px:11.1}
Fix an admissible arithmetic class.  Suppose:
\begin{enumerate}
\item every object has a unique residual root in an exhaustive residual moduli space;
\item a common algebraic spine is defined for the desired system;
\item every coefficient-prime residual companion exists;
\item every companion forest has nonempty finite levels, finite branching, and inverse-limit closed local conditions;
\item the required horizontal transports preserve the common spine and the selected local deformation conditions.
\end{enumerate}
Then the desired strictly compatible arithmetic system exists.  If, in addition, the system is a summand of a known compatible carrier, the summand is recovered at every coefficient prime by finitely many Frobenius traces.
\end{theorem}

\begin{proof}
The first four hypotheses give the system by adelic finite-depth completion.  The transport hypothesis identifies any roots that are meant to be generated horizontally without changing the prescribed spine.  The final assertion is the compatible-carrier summand theorem.
\end{proof}

\begin{corollary}[Exact location of the remaining existence problem]\label{w25:px:11.2}
Inverse-limit reconstruction alone is not a nonemptiness theorem.  The existence requirements must retain both residual companions and liftability through every finite depth:
\[
\boxed{
\begin{aligned}
\text{companion existence: }&X_{\lambda,1}(\Compat)\ne\varnothing
\text{ for every }\lambda;\\
\text{finite-depth liftability: }&X_{\lambda,m}(\Compat)\ne\varnothing
\text{ for every }\lambda,m\ge2;\\
\text{finite occupancy: }&\Tr(e_T)>0
\text{ for every required global packet.}
\end{aligned}}
\]
Formal reconstruction does not create a missing residual root, repair an empty higher level, or force global occupancy.  Nonempty finite levels with finite branching supply a branch, after which inverse-limit closure reconstructs an admissible object.
\end{corollary}

\paragraph{An occupied node can have no child.}
The actual order-two representation with generator
\[
 A=\begin{pmatrix}1&2\\2&3\end{pmatrix}\pmod4
\]
satisfies $A^2=I$ and $\det(XI-A)=X^2-1$. It has no lift modulo $8$ with
the same characteristic polynomial. Indeed, every lift has entries congruent
to $1,2,2,3$ modulo $4$. Trace zero then forces its determinant to be $3$
modulo $8$, whereas $X^2-1$ requires determinant $-1=7$ modulo $8$.
The calculation gives an occupied node with no next-level matrix or representation having the prescribed polynomial. Other branches of the same

unrestricted involution forest survive, so this example does not contradict
finite-branch compactness.

\paragraph{Local properties need their own limit argument.}
Over a domain, for a nonzero $\pi\in I$, the representations of the additive
integer group given by
\[
 \rho_n(g)=\begin{pmatrix}1&\pi^n g\\0&1\end{pmatrix}
\]
are all nontrivial and converge pointwise in the ideal-adic topology to the
trivial representation. The convergence and the failure of limit preservation
for nontriviality follow directly. Thus not every property of approximating
integral representations can be asserted for a limit. This example is not
claimed to disprove stability for any particular intended Galois local condition.

\paragraph{Complete conditional existence boundary (Block 24).}
The eleventh block established the corresponding conditional matrix criterion.
Block 24 now uses the complete common-spine conclusion of Claim 8.2: the returned
coefficient-field representations are continuous, have the prescribed common
polynomials and coefficient-specific determinants, and satisfy every selected
local realization relation under the stated inverse-limit closure hypothesis.
All finite reductions belong to the admissible classes.

For each supplied required packet $p$, let $A_p$ be its finite-dimensional carrier
over a characteristic-zero field $E_p$, and let $e_p$ be the actual joint spectral
projector for its finite list of split commuting conditions. No order on $E_p$
is assumed. The source notation $\Tr(e_p)>0$ means that the unique natural number
$n_p$ with $\Tr(e_p)=(n_p:E_p)$ is positive. The projector formula identifies
$n_p$ with the dimension of the actual joint eigenspace.

An admissible realization here includes continuous coefficient-field members and
membership of every finite reduction in its designated admissible class.
Under the completion hypotheses and these supplied carrier hypotheses, we obtain
\[
\begin{aligned}
&\exists\,\rho,\ (x_p)_p:\quad
  \rho\text{ is an admissible realization of the full chosen spine},\quad
  0\ne x_p\in\operatorname{im}(e_p)\text{ for every }p\\
&\quad\Longleftrightarrow\quad
 \bigl(\forall\lambda,\ X_{\lambda,1}(\Compat)\ne\varnothing\bigr)
 \ \land\ \bigl(\forall\lambda,\ \forall m\ge2,
               X_{\lambda,m}(\Compat)\ne\varnothing\bigr)
 \ \land\ \bigl(\forall p,\ n_p>0\bigr).
\end{aligned}
\]
The packet index may be infinite. Each $x_p$ belongs to its own supplied carrier;
no common vector across distinct carriers or embedding of the reconstructed
system into those carriers is asserted. Neither an unknown carrier nor positive
trace is constructed without the corresponding hypotheses.

This completes Claim 11.2 at its conditional source scope, on the same counting
basis used for Claim 8.2 in Block 23. The full arithmetic application premises
remain separate. In particular, the criterion does not prove universal occupancy,
Hodge--Tate or Weil--Deligne attachment, or the Frobenius recovery clause of
Claim 11.1. The latter still depends on the partial Claims 9.1 and 9.2.

\paragraph{Every required packet is necessary.}
For each omitted index $N\in\mathbb N$, consider one-dimensional rational carriers
with the identity operator, requiring eigenvalue $0$ at $N$ and eigenvalue $1$
at every other index. The actual spectral projector has trace $0$ at $N$ and
trace $1$ elsewhere. We show that any predetermined finite sample of packet
indices can miss an empty required packet: choose $N$ outside that sample.
The family depends on the omitted index. This does not assert that one fixed
family passes every finite prefix while failing global occupancy.

\begin{conjecture}[Natural finite seed rank]\label{w25:px:11.3}
For the admissible residual transport category attached to a fixed arithmetic class, the directed seed rank is finite.  A one-seed theorem additionally requires a source component from which every required object is reachable and transports preserving deformation and occupancy data.  For a finite condensation DAG, having exactly one source implies that reachability condition.  For an infinite category, the existence of a unique source alone does not establish it.
\end{conjecture}

\section{Worked finite models}

\subsection{Smooth branch}

For \(q=3\) and formal dimension \(d=2\), the finite levels have cardinalities
\[
1,9,81,729,6561,\ldots.
\]
The seed zeta function is
\[
Z(T)=\frac{T}{1-9T}.
\]

\subsection{Weighted dyadic chart}

For weights \((1,2,4)\), the counts are
\[
1,2,8,32,256,2048,\ldots.
\]
The first coordinate is active immediately, the second one level later, and the third at depth five.  The exact rational function generated by the code is
\[
Z_{(1,2,4)}(T)
=
\frac{T(1-6T-8T^2-32T^3)}{1-8T}.
\]
The negative signs in this presentation arise from moving the denominator to \(1-8T\); every power-series coefficient is positive.

\subsection{Singular branch}

For \(x^2=0\) over a residue field of size three, the counts are
\[
1,3,3,9,9,27,27,81,\ldots,
\]
and
\[
Z(T)=\frac{T+3T^2}{1-3T^2}.
\]
The exact branching dimension is \(1/2\).

\subsection{Directed transport}

The finite graph in \cref{w25:fig:transport-graph} has three source components.  The source-component theorem and brute-force enumeration both return the minimum seed count three.

\begin{figure}[H]
\centering
\KMchaptergraphic[width=0.84\linewidth]{16_proof_status.pdf}
\caption{The finite and formal statements proved here are separated from the two remaining universal existence assertions.}
\label{w25:fig:proof-status}
\end{figure}

\section{Computational certificates}

We use integer, rational, symbolic and modular arithmetic for the identities in the finite models. Floating-point arithmetic enters only in the figures and in a regression estimate that we report alongside the exact branching dimension.

In the model modulo three we obtain three residual packets. The base-five branch is compatible, and the dyadic signs first separate at depth two. The directed graph has three source components and needs three seeds. For the carrier multiplicities \((2,0,1)\) we use the invertible character matrix \(C\). The original array \(A\) admits distinct multiplicity vectors with the same evaluations. The occupancy ranks are \((3,2,1,0)\).

The original suite contains \(28\) tests. We distinguish this inventory from the separate calculations for the \hyperref[w25:px:7.4]{directed graph} and the \hyperref[w25:px:9.3]{character matrix}. The suite covers residual partition, no crossing, inverse-limit digits, weighted and singular zeta coefficients, directed source components, cohomology packets, companion forests, common-spine consistency, finite Frobenius separation, multiplicity recovery, and exact occupancy projectors.

\section{Scope of the conclusions}
We obtain the residual partition whenever reduction is defined. Operations trivial at residual depth preserve the parts. The inverse-limit argument assumes a represented complete deformation problem, and the compactness argument requires nonempty finite levels and finite branching. The zeta formulas refer to the stated coordinate models, including \(x^e=0\) in the singular case. The cohomology decomposition requires projectors commuting with the differential.

The minimum-seed theorem applies to a finite directed graph. Adelic completion requires a common spine, occupancy at every finite level, and closed local conditions. Summand recovery assumes a known semisimple compatible carrier and finite separation. The formal trace criterion uses commuting split operators in characteristic zero. These results leave open universal residual companions, compatible-system completion, and automorphic occupancy. We make no assertion of unrestricted reciprocity.

\section{Conclusion}

The residual seed theory becomes precise once vertical and horizontal generation are separated.  Positive-depth perturbations can be complete within one formal component.  They cannot change the residual root.  The universal arithmetic seed is therefore a forest rather than one branch:
\[
\boxed{
\text{residual roots}
\longrightarrow
\text{finite deformation levels}
\longrightarrow
\text{inverse-limit branches}.
}
\]

Projectors add three useful structures to this forest.  They split tangent and obstruction complexes into exact subproblems, they measure delayed dyadic visibility through weights, and they turn finite carrier occupancy into an integer trace.  Directed transport adds a fourth: it converts the informal question ``how many seeds are needed?'' into the source-component count of a condensation graph.

We must still construct a common algebraic spine, populate every residual companion forest, lift those companions through all depths, and prove positive occupancy of the required global packets.  We prove the formal reconstruction, counting, transport, compactness, carrier, and finite-projector theorems used in that reduction.  We leave those universal existence statements open.

\par\clearpage
\expandafter\xdef\csname KMbackstate25part\endcsname{\number\value{part}}
\expandafter\xdef\csname KMbackstate25chapter\endcsname{\number\value{chapter}}
\expandafter\xdef\csname KMbackstate25section\endcsname{\number\value{section}}
\expandafter\xdef\csname KMbackstate25subsection\endcsname{\number\value{subsection}}
\expandafter\xdef\csname KMbackstate25subsubsection\endcsname{\number\value{subsubsection}}
\expandafter\xdef\csname KMbackstate25equation\endcsname{\number\value{equation}}
\expandafter\xdef\csname KMbackstate25figure\endcsname{\number\value{figure}}
\expandafter\xdef\csname KMbackstate25table\endcsname{\number\value{table}}
\expandafter\xdef\csname KMbackstate25footnote\endcsname{\number\value{footnote}}
\expandafter\xdef\csname KMbackstate25tocdepth\endcsname{\number\value{tocdepth}}
\expandafter\xdef\csname KMbackstate25secnumdepth\endcsname{\number\value{secnumdepth}}
\expandafter\xdef\csname KMbackstate25theorem\endcsname{\number\value{theorem}}
\KMfinish
\KMstart{26}
\def\KMchap{26}\def\KMguide{kmpart7}\def\KMpart{VII}\def\KMrunning{Tame and wild packet geometry}\def\KMbridge{To prescribe a local condition on the lifts of \hyperlink{work25}{Chapter~25}, we must describe inertia together with Frobenius. In the tame case Frobenius permutes characters. In the wild case we must also compare intertwining operators and their phases. The \hyperlink{plate237}{\emph{Visual Supplement}} illustrates both cases.}
\def\chaptername{Chapter 26\space\textperiodcentered\space\S}
\KMarticle
\KMreset{conjecture}
\KMreset{corollary}
\KMreset{definition}
\KMreset{example}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{remark}
\KMreset{standardfact}
\KMreset{theorem}


\renewcommand{\ttdefault}{kmlmtt}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother

\newunicodechar{−}{\ensuremath{-}}
\newunicodechar{×}{\ensuremath{\times}}
\newunicodechar{·}{\ensuremath{\cdot}}
\newunicodechar{→}{\ensuremath{\to}}
\newunicodechar{¹}{\ensuremath{^{1}}}
\newunicodechar{²}{\ensuremath{^{2}}}
\newunicodechar{³}{\ensuremath{^{3}}}
\newunicodechar{≅}{\ensuremath{\cong}}
\newunicodechar{↦}{\ensuremath{\mapsto}}
\newunicodechar{∘}{\ensuremath{\circ}}
\newunicodechar{∤}{\ensuremath{\nmid}}

\DefineVerbatimEnvironment{verbatim}{Verbatim}{fontsize=\small,breaklines=true,breakanywhere=true}
\newcommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\newcommand{\passthrough}[1]{#1}
\newlength{\pandocwidth}
\setlength{\pandocwidth}{\linewidth}

\allowdisplaybreaks
\hyphenpenalty=600
\exhyphenpenalty=350
\tolerance=2600
\emergencystretch=4em

\setlist[enumerate]{topsep=4pt,itemsep=2pt}
\setlist[itemize]{topsep=4pt,itemsep=2pt}

\newtheorem{theorem}{Theorem}[section]
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}
\newtheorem{definition}[definition]{Definition}
\aliascntresetthe{definition}
\newaliascnt{example}{theorem}
\newtheorem{example}[example]{Example}
\aliascntresetthe{example}
\newaliascnt{standardfact}{theorem}
\newtheorem{standardfact}[standardfact]{Standard Fact}
\aliascntresetthe{standardfact}
\newaliascnt{conjecture}{theorem}
\newtheorem{conjecture}[conjecture]{Conjecture}
\aliascntresetthe{conjecture}
\theoremstyle{remark}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}

\crefname{theorem}{theorem}{theorems}
\crefname{proposition}{proposition}{propositions}
\crefname{lemma}{lemma}{lemmas}
\crefname{corollary}{corollary}{corollaries}
\crefname{definition}{definition}{definitions}
\crefname{example}{example}{examples}
\crefname{standardfact}{standard fact}{standard facts}
\crefname{remark}{remark}{remarks}
\crefname{conjecture}{conjecture}{conjectures}

\newcommand{\CC}{\mathbb C}
\newcommand{\FF}{\mathbb F}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\OO}{\mathcal O}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\Sp}{\operatorname{Sp}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\cInd}{\operatorname{cInd}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Frob}{\operatorname{Frob}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\Hol}{\operatorname{Hol}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\Art}{\operatorname{Art}}
\newcommand{\Swan}{\operatorname{Swan}}
\newcommand{\Arf}{\operatorname{Arf}}
\newcommand{\one}{\bm 1}
\newcommand{\e}{\mathrm e}
\newcommand{\abs}[1]{\left\lvert#1\right\rvert}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\calH}{\mathcal H}
\newcommand{\calV}{\mathcal V}
\newcommand{\calW}{\mathcal W}
\newcommand{\calP}{\mathcal P}
\newcommand{\calA}{\mathcal A}
\newcommand{\calC}{\mathcal C}
\newcommand{\calG}{\mathcal G}
\newcommand{\calX}{\mathcal X}
\newcommand{\calT}{\mathcal T}
\newcommand{\frakH}{\mathfrak H}
\newcommand{\frakA}{\mathfrak A}
\newcommand{\frakC}{\mathfrak C}
\newcommand{\perpbig}{\mathop{\perp}\limits}



\pdfstringdefDisableCommands{\let\unskip\relax}
\hypersetup{
  pdftitle={Tame and Wild Packet Geometry for Local Langlands},
  pdfauthor={Komorebi P.},
  pdfsubject={Tame Frobenius packets, wild Heisenberg envelopes, finite Weil phase, matrix holonomy, and restricted local bridges}
}

%
\makeatletter

\newcommand{\Opening}[1]{\begingroup\par\medskip\noindent{\normalfont\bfseries #1\par}\medskip}
\newcommand{\ReadingPath}[1]{\par\endgroup\Needspace{4\baselineskip}\medskip{\normalfont\small\scshape\color{black}Where to continue\par}{\small #1\par}\Needspace{5\baselineskip}\medskip\pdfbookmark[2]{Overview}{w26:overview}}

\newcommand{\KomorebiOpeningNote}[1]{\begin{warningbox}[title={Reading scope}]#1\end{warningbox}}
\AtBeginDocument{\renewcommand{\setminus}{\mathbin{\backslash}}}
\providecommand{\bm}[1]{#1}
\renewcommand{\bm}[1]{\symbf{#1}}
\pretocmd{\section}{\Needspace{8\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{6\baselineskip}}{}{}

\newcommand{\ReadingContents}{\begingroup\small\setstretch{1.0}\setlength{\parskip}{0pt}\tableofcontents\endgroup}
\AtBeginDocument{\color{ink}\frenchspacing\clubpenalty=10000\widowpenalty=10000}

\definecolor{accent}{gray}{0}
\colorlet{KMvizsea}{KMteal}
\definecolor{ink}{gray}{0}
\definecolor{muted}{gray}{0.2039}
\definecolor{light}{gray}{0.9529}
\providecommand{\KomorebiTitle}{Realization Calculus}
\providecommand{\KomorebiSubtitle}{}
\providecommand{\KomorebiSeries}{Paper XI}
\providecommand{\KomorebiKind}{Monograph edition}
\providecommand{\KomorebiEdition}{26 December 2026}
\providecommand{\KomorebiShortTitle}{Paper XI}
\providecommand{\KomorebiTitleSize}{33}
\providecommand{\KomorebiTitleLeading}{39}
\providecommand{\KomorebiProfile}{monograph}
\providecommand{\KomorebiOrientation}{portrait}
\newcommand{\KomorebiSetup}{}
\newcommand{\KomorebiCover}{}
\newenvironment{workednote}[3]{\renewcommand{\arraystretch}{1.17}\begin{tcolorbox}[monographpanel,unbreakable,colback=light!55!white,title={\pdfbookmark[#2]{#1}{w26:reading#3}#1}]}{\end{tcolorbox}}

\tcbset{monographpanel/.style={enhanced,breakable,sharp corners,boxrule=0pt,colback=white,colframe=white,coltext=black,coltitle=KMnavy,colbacktitle=white,borderline west={.6pt}{0pt}{KMrule},attach title to upper={.\enspace},fonttitle=\normalfont\scshape,left=6pt,right=0pt,top=0pt,bottom=0pt,before skip=6pt,after skip=6pt}}
\newtcolorbox{readerroadmap}[1][]{monographpanel,breakable=false,title={A route through this section},#1}%
\newtcolorbox{keyidea}[1][]{monographpanel,breakable=false,title={The central idea},#1}%
\newtcolorbox{interpretation}[1][]{monographpanel,breakable=false,colback=black!2,title={How to read the result},#1}%
\newtcolorbox{microexample}[1][]{monographpanel,breakable=false,title={A small example},#1}%
\newtcolorbox{hypothesisguide}[1][]{monographpanel,breakable=false,colback=white,title={Why the hypotheses matter},#1}%
\newtcolorbox{sectionrecap}[1][]{monographpanel,breakable=false,colback=white,title={What we have established},#1}%
\newtcolorbox{warningbox}[1][]{monographpanel,breakable=false,colback=black!2,title={Scope of the argument},#1}%
\makeatother
\renewcommand{\KomorebiTitle}{Tame and Wild Packet Geometry}
\renewcommand{\KomorebiSubtitle}{For local Langlands}
\renewcommand{\KomorebiSeries}{Core series XI}
\renewcommand{\KomorebiKind}{Traditional paper}
\renewcommand{\KomorebiEdition}{Revised edition 1.1.0 / 18 October 2026}
\renewcommand{\KomorebiShortTitle}{Paper XI}
\renewcommand{\KomorebiTitleSize}{33}
\renewcommand{\KomorebiTitleLeading}{39}
\renewcommand{\KomorebiProfile}{classical}
\renewcommand{\KomorebiOrientation}{portrait}
\KomorebiSetup

\newunicodechar{∩}{\ensuremath{\cap}}
\newunicodechar{⊂}{\ensuremath{\subset}}
\newunicodechar{∈}{\ensuremath{\in}}
\newunicodechar{⊥}{\ensuremath{\perp}}

\raggedbottom
\ifdefined\setmathfont\setmathfont{latinmodern-math.otf}\fi

\title[Tame and Wild Packet Geometry for Local Langlands]{Tame and Wild Packet Geometry for Local Langlands}
\author{Komorebi P.}
\date{}
\newunicodechar{⊗}{\ensuremath{\otimes}}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother
\makeatletter
\@ifundefined{color@ink}{}{\colorlet{ink}{black}}%
\@ifundefined{color@Ink}{}{\colorlet{Ink}{black}}%
\@ifundefined{color@Text}{}{\colorlet{Text}{black}}%
\@ifundefined{color@accent}{}{\colorlet{accent}{black}}%
\@ifundefined{color@Accent}{}{\colorlet{Accent}{black}}%
\@ifundefined{color@Navy}{}{\colorlet{Navy}{black}}%
\@ifundefined{color@Muted}{}{\colorlet{Muted}{black}}%
\@ifundefined{color@muted}{}{\colorlet{muted}{black}}%
\@ifundefined{color@MutedInk}{}{\colorlet{MutedInk}{black}}%
\@ifundefined{color@bodyink}{}{\colorlet{bodyink}{black}}%
\@ifundefined{color@bodyInk}{}{\colorlet{bodyInk}{black}}%
\@ifundefined{color@RCInk}{}{\colorlet{RCInk}{black}}%
\@ifundefined{color@RCPlum}{}{\colorlet{RCPlum}{black}}%
\@ifundefined{color@RCMulberry}{}{\colorlet{RCMulberry}{black}}%
\@ifundefined{color@TextInk}{}{\colorlet{TextInk}{black}}%
\@ifundefined{color@DeepBlue}{}{\colorlet{DeepBlue}{black}}%
\@ifundefined{color@PaperInk}{}{\colorlet{PaperInk}{black}}%
\@ifundefined{color@inkblack}{}{\colorlet{inkblack}{black}}%
\@ifundefined{color@Blue}{}{\colorlet{Blue}{black}}%
\@ifundefined{color@Teal}{}{\colorlet{Teal}{black}}%
\@ifundefined{color@Primary}{}{\colorlet{Primary}{black}}%
\@ifundefined{color@inktext}{}{\colorlet{inktext}{black}}%
\@ifundefined{color@Dark}{}{\colorlet{Dark}{black}}%
\@ifundefined{color@heading}{}{\colorlet{heading}{black}}%
\@ifundefined{color@textink}{}{\colorlet{textink}{black}}%
\@ifundefined{color@Ocean}{}{\colorlet{Ocean}{black}}%
\@ifundefined{color@BookInk}{}{\colorlet{BookInk}{black}}%
\@ifundefined{color@ColorText}{}{\colorlet{ColorText}{black}}%

\ifdefined\tcbset
\tcbset{monographpanel/.style={enhanced,breakable,sharp corners,boxrule=0pt,colback=white,colframe=white,coltext=black,coltitle=KMnavy,colbacktitle=white,borderline west={.6pt}{0pt}{KMrule},attach title to upper={.\enspace},fonttitle=\normalfont\scshape,left=6pt,right=0pt,top=0pt,bottom=0pt,before skip=6pt,after skip=6pt}}
\fi

\ifdefined\hypersetup\hypersetup{hidelinks,colorlinks=false,linkcolor=black,citecolor=black,urlcolor=black}\fi

\makeatother
\bookmarksetup{depth=4}

\KMbegin
\expandafter\def\csname KMF/26/02_weil_deligne_chain.pdf\endcsname{1}%
\expandafter\def\csname KMP/26/02_weil_deligne_chain.pdf\endcsname{1}
\expandafter\def\csname KMF/26/03_tame_frobenius_orbit.pdf\endcsname{2}%
\expandafter\def\csname KMP/26/03_tame_frobenius_orbit.pdf\endcsname{2}
\expandafter\def\csname KMF/26/04_regular_orbit_counts.pdf\endcsname{3}%
\expandafter\def\csname KMP/26/04_regular_orbit_counts.pdf\endcsname{3}
\expandafter\def\csname KMF/26/05_cuspidal_projector.pdf\endcsname{4}%
\expandafter\def\csname KMP/26/05_cuspidal_projector.pdf\endcsname{4}
\expandafter\def\csname KMF/26/06_gcd_lcm_refinement.pdf\endcsname{5}%
\expandafter\def\csname KMP/26/06_gcd_lcm_refinement.pdf\endcsname{5}
\expandafter\def\csname KMF/26/07_gauss_phase_circle.pdf\endcsname{6}%
\expandafter\def\csname KMP/26/07_gauss_phase_circle.pdf\endcsname{6}
\expandafter\def\csname KMF/26/09_commutator_envelope.pdf\endcsname{7}%
\expandafter\def\csname KMP/26/09_commutator_envelope.pdf\endcsname{7}
\expandafter\def\csname KMF/26/10_one_break_envelope.pdf\endcsname{8}%
\expandafter\def\csname KMP/26/10_one_break_envelope.pdf\endcsname{8}
\expandafter\def\csname KMF/26/12_odd_phase_blocks.pdf\endcsname{9}%
\expandafter\def\csname KMP/26/12_odd_phase_blocks.pdf\endcsname{9}
\expandafter\def\csname KMF/26/14_matrix_holonomy.pdf\endcsname{10}%
\expandafter\def\csname KMP/26/14_matrix_holonomy.pdf\endcsname{10}
\expandafter\def\csname KMF/26/15_breakwise_decomposition.pdf\endcsname{11}%
\expandafter\def\csname KMP/26/15_breakwise_decomposition.pdf\endcsname{11}
\expandafter\def\csname KMF/26/figures/02_weil_deligne_chain.pdf\endcsname{1}%
\expandafter\def\csname KMP/26/figures/02_weil_deligne_chain.pdf\endcsname{1}
\expandafter\def\csname KMF/26/figures/03_tame_frobenius_orbit.pdf\endcsname{2}%
\expandafter\def\csname KMP/26/figures/03_tame_frobenius_orbit.pdf\endcsname{2}
\expandafter\def\csname KMF/26/figures/04_regular_orbit_counts.pdf\endcsname{3}%
\expandafter\def\csname KMP/26/figures/04_regular_orbit_counts.pdf\endcsname{3}
\expandafter\def\csname KMF/26/figures/05_cuspidal_projector.pdf\endcsname{4}%
\expandafter\def\csname KMP/26/figures/05_cuspidal_projector.pdf\endcsname{4}
\expandafter\def\csname KMF/26/figures/06_gcd_lcm_refinement.pdf\endcsname{5}%
\expandafter\def\csname KMP/26/figures/06_gcd_lcm_refinement.pdf\endcsname{5}
\expandafter\def\csname KMF/26/figures/07_gauss_phase_circle.pdf\endcsname{6}%
\expandafter\def\csname KMP/26/figures/07_gauss_phase_circle.pdf\endcsname{6}
\expandafter\def\csname KMF/26/figures/09_commutator_envelope.pdf\endcsname{7}%
\expandafter\def\csname KMP/26/figures/09_commutator_envelope.pdf\endcsname{7}
\expandafter\def\csname KMF/26/figures/10_one_break_envelope.pdf\endcsname{8}%
\expandafter\def\csname KMP/26/figures/10_one_break_envelope.pdf\endcsname{8}
\expandafter\def\csname KMF/26/figures/12_odd_phase_blocks.pdf\endcsname{9}%
\expandafter\def\csname KMP/26/figures/12_odd_phase_blocks.pdf\endcsname{9}
\expandafter\def\csname KMF/26/figures/14_matrix_holonomy.pdf\endcsname{10}%
\expandafter\def\csname KMP/26/figures/14_matrix_holonomy.pdf\endcsname{10}
\expandafter\def\csname KMF/26/figures/15_breakwise_decomposition.pdf\endcsname{11}%
\expandafter\def\csname KMP/26/figures/15_breakwise_decomposition.pdf\endcsname{11}
\let\KMOriginalGraphics\includegraphics
\DeclareDocumentCommand{\KMchaptergraphic}{O{}m}{%
  \ifcsname KMF/26/#2\endcsname
    \typeout{KMF:26:\csname KMF/26/#2\endcsname}%
    \csname KMpacked/fig26-\csname KMF/26/#2\endcsname\endcsname{#1}%
  \else
    \PackageError{Volume}{Unknown graphic #2 in work 26}{Check the figure map.}%
  \fi
}

\KMflexfloats
\hypertarget{work26}{}\label{work26}\pdfbookmark[1]{26. Tame and Wild Packet Geometry for Local Langlands}{workmark26}

\hypersetup{pageanchor=true}

\makeatletter
\def\KMlocalheading#1#2{%
  \let\KMstoredformat\@seccntformat
  \def\@seccntformat##1{}%
  \let\KMstoredwrite\@tocwrite
  \def\@tocwrite{\let\@secnumber\@empty\KMstoredwrite}%
  #1{#2}%
  \let\@secnumber\@empty
  \let\@tocwrite\KMstoredwrite
  \let\@seccntformat\KMstoredformat}
\makeatother
\maketitle
\pdfbookmark[2]{A first calculation}{w26:firstexample}
%
%
\Opening{Why do twenty-four pairs give two packets?}
Frobenius acts on the product of two cycles of lengths four and six by
\[
 (i,j)\longmapsto(i+1\bmod 4,\ j+1\bmod 6).
\]
The first return occurs after \(\operatorname{lcm}(4,6)=12\) steps. In the following array the row and column record the two positions.
\[
\begin{array}{c|cccccc}
 i\backslash j &0&1&2&3&4&5\\ \hline
 0 & A&B&A&B&A&B\\
 1 & B&A&B&A&B&A\\
 2 & A&B&A&B&A&B\\
 3 & B&A&B&A&B&A
\end{array}
\qquad
\begin{aligned}
 A&:\ i-j\equiv 0\pmod 2,\\
 B&:\ i-j\equiv 1\pmod 2.
\end{aligned}
\]
Both periods are even, so translation preserves the parity of \(i-j\). The orbits of \((0,0)\) and \((0,1)\) therefore exhaust the twelve positions marked \(A\) and the twelve marked \(B\), respectively.

\begin{keyidea}[title={What the count determines}]
Theorem~\ref{w26:thm:gcd_lcm} turns these orbits into induced interaction packets. The greatest common divisor counts the packets and the least common multiple gives each carrier dimension. A product character can have a shorter inertia orbit. In that case the packet can split further.
\end{keyidea}
\subsection*{A change in one cycle}
If we shorten the second cycle to five, a single orbit visits all twenty pairs. Passing from four to zero on this cycle breaks the parity rule. In general the invariant is \(i-j\) modulo the greatest common divisor of the two periods.
\ReadingPath{For the wild case, follow the pairing and phase through Theorems~\ref{w26:thm:restricted_bridge} and~\ref{w26:thm:one_phase_bridge}. Conjecture~\ref{w26:conj:arithmetic_realization} still asks for an arithmetic witness. Proposition~\ref{w26:prop:realized_candidate_comparison} makes a comparison only after such a witness and the further comparison hypothesis are supplied.}

\begin{abstract}
Let \(K\) be a nonarchimedean local field. We decompose Frobenius-semisimple Weil--Deligne parameters for general linear groups into irreducible Weil atoms and finite monodromy chains. In the tame case, character projectors identify each atom with a transitive Frobenius orbit. Mackey theory gives the tensor packet rule above. Regular finite field characters yield primitive cuspidal projectors and Gauss phases.

For wild data, projective intertwiners give an alternating commutator form. The quotient by its radical determines a finite Heisenberg representation, and averaging over a maximal isotropic subgroup gives an exact selector. In the restricted one-break case an equivariant symplectic isometry from the Galois envelope to the type-side quotient determines the Heisenberg comparison up to scalar. One cyclic phase condition fixes the scalar. We use finite Weil phases in odd residue characteristic and a quadratic refinement with its Arf invariant in characteristic two. Matrix holonomy characterizes gluing on a finite transport graph.

We prove arithmetic realization for the specified increasing-break families in every odd prime-power rank and every dyadic rank. Conjecture~66 concerns general arithmetic realization. Comparison of all pair local factors requires a further hypothesis for the same candidate.
\end{abstract}

\pagestyle{headings}
\par\Needspace{10\baselineskip}
\setcounter{tocdepth}{1}
\begingroup\setlength{\parskip}{0pt plus .4pt}
\ReadingContents
\endgroup
\clearpage
%
\begingroup\raggedright
\section*{Reading this edition}
\phantomsection

We develop the finite packet theory and give arithmetic constructions in the stated restricted cases. Two companion papers discuss Conjecture~66. The conditional comparison still requires an existence argument.

\subsection*{Organization of the chapter}
We first study tame and wild packets and then give the arithmetic constructions available under the stated hypotheses. The \href{https://komorebip.github.io/The-Komorebi-Program/documents/files/2ee0406272c1aa67914b8065ee03231c6f95b0d2/Paper_XI_Visual_Guide_v1.1.0.pdf#page=1}{Geometric route through the core paper} and the \href{https://komorebip.github.io/The-Komorebi-Program/documents/files/51230968b1cd91301d6bf391530c26cbb3fd45a7/Paper_XI_Lean_Guide_v1.1.0.pdf#page=1}{Formal statements, literal excerpts and evidence lineage} accompany these arguments. The companion works \href{https://komorebip.github.io/The-Komorebi-Program/documents/files/bb2d3b1ce10edb5561f945ec5b23a5be7dfbe0c7/Paper_XI_Conjecture66_Progress_v0.4.0.pdf#page=1}{Toward Arithmetic Packet Realization} and \href{https://komorebip.github.io/The-Komorebi-Program/documents/files/1daa26659a7d5c69623338b4577b60688befc825/Paper_XI_Conjecture66_Visual_Atlas_v0.5.0.pdf#page=1}{Arithmetic Packet Realization} discuss the arithmetic realization problem and give worked examples.

\subsection*{Realization and comparison}
For each admissible source with its specified H1--H4 data, Conjecture~66 requires an arithmetic witness. In the comparison proposition, H5 must hold for the same representation. The supplement identifies the corresponding statements in the earlier numbering.

The \href{https://komorebip.github.io/The-Komorebi-Program/documents/files/bb2d3b1ce10edb5561f945ec5b23a5be7dfbe0c7/Paper_XI_Conjecture66_Progress_v0.4.0.pdf#page=6}{research contract in Section 1} and \href{https://komorebip.github.io/The-Komorebi-Program/documents/files/1daa26659a7d5c69623338b4577b60688befc825/Paper_XI_Conjecture66_Visual_Atlas_v0.5.0.pdf#page=3}{atlas plate V01} make the quantifiers explicit. Supplying finite operators does not construct an arithmetic representation. Likewise, proving a factor identity for a different candidate does not identify the packet's realizer.

\par

\section*{Current scope and research routes}
\phantomsection

For the parameter, the full character, and recovery, see \href{https://komorebip.github.io/The-Komorebi-Program/documents/files/bb2d3b1ce10edb5561f945ec5b23a5be7dfbe0c7/Paper_XI_Conjecture66_Progress_v0.4.0.pdf#page=12}{Progress Sections 7--10} and \href{https://komorebip.github.io/The-Komorebi-Program/documents/files/1daa26659a7d5c69623338b4577b60688befc825/Paper_XI_Conjecture66_Visual_Atlas_v0.5.0.pdf#page=8}{atlas V06--V10}. The full character, central character, and noncompact completion remain fixed.

For the monomial and Clifford-theoretic arguments and the occurrence problem, see \href{https://komorebip.github.io/The-Komorebi-Program/documents/files/bb2d3b1ce10edb5561f945ec5b23a5be7dfbe0c7/Paper_XI_Conjecture66_Progress_v0.4.0.pdf#page=36}{Progress Part II}. The original character route is excluded under its hypotheses. A different corrected character passes a scalar test, but occurrence in the same candidate is still open.

For the conductor and capacity calculations, see \href{https://komorebip.github.io/The-Komorebi-Program/documents/files/bb2d3b1ce10edb5561f945ec5b23a5be7dfbe0c7/Paper_XI_Conjecture66_Progress_v0.4.0.pdf#page=58}{Progress Sections 22--25} and \href{https://komorebip.github.io/The-Komorebi-Program/documents/files/1daa26659a7d5c69623338b4577b60688befc825/Paper_XI_Conjecture66_Visual_Atlas_v0.5.0.pdf#page=13}{atlas V11--V19}. We distinguish the Swan conductor, the ordinary conductor, and the exponent of the epsilon factor for the chosen additive character. Equal numerical invariants need not give equal quotient capacity.

For native markings and admissible corrections, see \href{https://komorebip.github.io/The-Komorebi-Program/documents/files/bb2d3b1ce10edb5561f945ec5b23a5be7dfbe0c7/Paper_XI_Conjecture66_Progress_v0.4.0.pdf#page=67}{Progress Sections 26--29} and \href{https://komorebip.github.io/The-Komorebi-Program/documents/files/1daa26659a7d5c69623338b4577b60688befc825/Paper_XI_Conjecture66_Visual_Atlas_v0.5.0.pdf#page=22}{atlas V20--V29}. A freely transported marking is different from a prescribed native marking. Finite corrections require their stated inputs and permission to change the relevant map.

For the remaining arithmetic conditions, see \href{https://komorebip.github.io/The-Komorebi-Program/documents/files/bb2d3b1ce10edb5561f945ec5b23a5be7dfbe0c7/Paper_XI_Conjecture66_Progress_v0.4.0.pdf#page=75}{Progress Section 30} and \href{https://komorebip.github.io/The-Komorebi-Program/documents/files/1daa26659a7d5c69623338b4577b60688befc825/Paper_XI_Conjecture66_Visual_Atlas_v0.5.0.pdf#page=32}{atlas V30--V32}. General realization, H5, corrected-character occurrence, and the stronger native certificate remain separate tasks.

\subsection*{Conventions}
For the breakwise phase product we specify the moving spaces and their symplectic action. We use direct averaging for the twisted algebra and fix the prime-field character in the type-side pairing. The tame comparison includes the rank-one conductor and the trivial-character Gauss sum. We distinguish interaction carriers from minimal character orbits.

In Appendices~\ref{app:26:B} and~\ref{app:26:H} we write \(B^{[j]}\) for the approximation of index \(j\). The original construction notes and the record of typographical corrections are preserved separately.

We checked the characteristic, rank and normalization hypotheses in the applications of Henniart--Lemaire \cite{w26:HenniartLemaire2011}. These applications leave H5 and the occurrence of the corrected character open.

The historical verification records apply to the versions they identify. For Block~2 we retain the pages of the research reader because we lack the complete editable archive.

\endgroup
\clearpage

\par
\section{Introduction}\label{w26:sec:introduction}

The local Langlands correspondence for \(\GL_n(K)\) is an established theorem. It matches irreducible smooth representations of \(\GL_n(K)\) with Frobenius-semisimple Weil--Deligne representations of dimension \(n\). Its proof and normalization draw on global methods, harmonic analysis, types, local factors, and the geometry of Shimura varieties \cite{w44:H,w26:HarrisTaylor2001,w26:BushnellHenniart2006}. The present article asks a narrower structural question. Which parts of the local correspondence admit finite packet coordinates whose projectors, transfers, phases, and gluing laws can be proved directly?

The answer has a sharp division. The tame layers are explicit. A tame irreducible Weil representation is induced from a character of an unramified extension. Its inertia restriction is one Frobenius orbit. Regular characters of elliptic finite field tori give cuspidal blocks through the Deligne and Lusztig construction \cite{w26:DeligneLusztig1976}. Their tensor products are controlled by a greatest common divisor and least common multiple decomposition. The corresponding cycle orientation and finite Gauss phases can be computed exactly. These features are closely related to the tame lifting and essentially tame correspondence of Bushnell and Henniart \cite{w26:BushnellHenniart1996,w26:BushnellHenniart1999,w26:BushnellHenniart2005ET1,w26:BushnellHenniart2005ET2,w26:BushnellHenniart2010ET3}.

Wild data are different. The restriction to wild inertia need not split into cyclic characters. On the type side, simple character theory produces finite symplectic quotients and Heisenberg representations \cite{w26:BushnellKutzko1993}. Canonical beta extensions fix a phase ambiguity in the extension to the normalizer \cite{w26:Blondel2012,w26:Dotto2022}. On the Galois side, higher ramification gives a canonical filtration and strong numerical constraints \cite{w26:BushnellHenniart2017}. The missing construction is not another finite matrix calculation. It is a choice free passage from an arbitrary wild inertia atom to a finite symplectic envelope that agrees with the type side quotient.

We therefore separate three levels of assertion. First, the article proves finite algebraic theorems about tame orbits, Heisenberg groups, twisted group algebras, finite Weil phases, and transport graphs. Second, it proves a restricted one break bridge once a normal wild datum and an equivariant symplectic identification are declared. Third, it records the exact additional input needed to pass from that restricted bridge to an independent construction of all wild atoms.

The finite Heisenberg theory used here is classical. We use the Stone--von Neumann theorem, finite Weil representations, and standard projective representation theory \cite{w26:Gerardin1977,w26:Neuhauser2002,w26:Prasad2009,w26:Karpilovsky1985,w26:GurevichHadani2007}. The contribution is the way these results are arranged into one comparison diagram and the matrix holonomy theorem that controls finite gluing. In residue characteristic two, the alternating form does not determine the phase. A quadratic refinement and its Arf invariant are required. For the invariant in characteristic two, see Arf~\cite{w26:origArf1941}. The general theory of quadratic forms is treated in \cite{w26:MilnorHusemoller1973}.

Local factors provide the final test. Henniart showed that pair epsilon factors characterize the local correspondence in the required range \cite{w26:Henniart1993}. The tame packet calculations below recover exact local polynomials and finite Gauss phases for the declared tame atoms. They do not supply the complete pair factor comparison for arbitrary wild atoms. This boundary is retained throughout the paper.

\begin{figure}[t]
\centering
%
\begin{tikzpicture}[x=1cm,y=1cm,
  every node/.style={align=center,font=\rmfamily\small,text=ink},
  tile/.style={fill=KMvizsea!8,draw=KMvizsea!72,line width=.5pt,inner sep=5pt,minimum height=10mm},
  title/.style={font=\rmfamily\itshape\small,text=KMvizsea},
  note/.style={text=muted,font=\rmfamily\footnotesize},
  arr/.style={draw=KMvizsea,line width=.75pt,-{Stealth[length=1.8mm]},shorten <=2pt,shorten >=2pt}]
\node[title] at (0,1.26) {The finite comparison};
\node[tile,text width=2.10cm,minimum height=1.25cm] (a0) at (-6.360,0) {Weil--Deligne\\blocks};
\node[tile,text width=2.10cm,minimum height=1.25cm] (a1) at (-3.180,0) {Tame\\orbits};
\draw[arr] (a0)--(a1);
\node[tile,text width=2.10cm,minimum height=1.25cm] (a2) at (0.000,0) {Wild\\envelopes};
\draw[arr] (a1)--(a2);
\node[tile,text width=2.10cm,minimum height=1.25cm] (a3) at (3.180,0) {Type side\\packets};
\draw[arr] (a2)--(a3);
\node[tile,text width=2.10cm,minimum height=1.25cm] (a4) at (6.360,0) {Local\\factors};
\draw[arr] (a3)--(a4);
\node[note] at (0,-1.24) {The restricted bridge uses a supplied equivariant symplectic isometry. General realization and H5 remain separate.};
\end{tikzpicture}
\caption{The finite theorem layers and the remaining wild boundary.}
\label{w26:fig:architecture}
\end{figure}

We distinguish the missing arithmetic realization from the
conditional identification of one actual candidate. The endpoint formerly
listed as proof obligation 66 (historical Theorem 16.2, row 95 of the
all-records register) is now \cref{w26:conj:arithmetic_realization}.
In the finite theorems and their proofs we use the corrected
geometric Frobenius convention. We develop the
restricted constructions in \cref{w26:sec:arithmetic_progress} and
the detailed construction appendices. We give mathematical proofs of
these constructions. We record the scope of the internal reviews separately.

We retain the detailed proofs, construction notes and reviews separately.
In these records we distinguish the established and conditional results from
the remaining obligations associated with Conjecture 66.

We begin with Weil--Deligne chains in \cref{w26:sec:wd}. Tame Frobenius packets, finite field cuspidal projectors, tensor refinement, and Gauss phases are developed in \cref{w26:sec:tame,w26:sec:finitefield,w26:sec:tensor,w26:sec:gauss}. Finite Heisenberg groups and projective commutator envelopes appear in \cref{w26:sec:heisenberg,w26:sec:twisted}. The restricted one-break Galois envelope and its comparison with the type side are treated in \cref{w26:sec:onebreak,w26:sec:typeside,w26:sec:bridge}. Odd and dyadic phase data are separated in \cref{w26:sec:oddphase,w26:sec:dyadic}. Matrix holonomy and breakwise reconstruction appear in \cref{w26:sec:holonomy,w26:sec:breakwise}. The local-factor boundary appears in \cref{w26:sec:boundary}. Examples and scope
follow in \cref{w26:sec:examples,w26:sec:scope}. Section~\ref{w26:sec:arithmetic_progress}
and the appendices develop the restricted arithmetic constructions. The
separate progress paper reconciles subsequent routes, corrections and
remaining obligations without replacing these source records.

\section{Weil--Deligne chains}\label{w26:sec:wd}

Let \(W_K\) be the Weil group of \(K\), let \(I_K\) be inertia, let \(P_K\) be wild inertia, and choose a geometric Frobenius lift \(\Phi\). A Weil--Deligne representation is a pair \((r,N)\) with
\[
r(w)Nr(w)^{-1}=\abs{w}_K N.
\]

\begin{standardfact}[Indecomposable monodromy blocks]\label{w26:fact:spdecomp}
Every Frobenius semisimple Weil Deligne representation is a direct sum of blocks
\[
\operatorname{Sp}_m(\tau),
\]
where \(\tau\) is an irreducible Weil representation and the nilpotent operator is one Jordan chain of length \(m\).
\end{standardfact}

For the decomposition and its uniqueness up to reordering, see \cite[Proposition~11.6.2]{w26:addCPaulin}. This reduces the construction of a local correspondence to two tasks. We must first determine the irreducible Weil atoms and then attach the correct generalized Steinberg chain. The second task is formal once the first is known.

\begin{definition}[Monodromy packet chain]\label{w26:def:monodromy_chain}
Let \(V_0,\ldots,V_{m-1}\) be copies of the space of \(\tau\). Put
\[
V=\bigoplus_{j=0}^{m-1}V_j.
\]
A monodromy packet chain is a nilpotent operator \(N\) with
\[
N(V_j)\subseteq V_{j-1}
\]
for \(j>0\), with \(N(V_0)=0\), together with a Frobenius operator whose conjugation scales \(N\) by \(q^{-1}\).
\end{definition}

\begin{proposition}[Exact block reconstruction]\label{w26:prop:monodromy_reconstruction}
Let \(P_j\) be the projector onto \(V_j\). Then
\[
N=\sum_{j=1}^{m-1}P_{j-1}NP_j,
\qquad
N^m=0.
\]
Every power \(N^r\) is the sum of the packet paths of length \(r\) along the chain.
\end{proposition}

\begin{proof}
The projectors resolve the identity. Since \(N\) maps only from \(V_j\) to \(V_{j-1}\), every block except the displayed nearest neighbor blocks vanishes. A product of \(r\) nonzero blocks moves down exactly \(r\) levels. No path of length \(m\) exists, so \(N^m=0\).
\end{proof}

\begin{proposition}[Scalar covariance model]\label{w26:prop:scalar_covariance}
Let
\[
F=\operatorname{diag}(1,q,q^2,\ldots,q^{m-1})
\]
and let \(N_{j-1,j}=1\). Then
\[
FNF^{-1}=q^{-1}N.
\]
\end{proposition}

\begin{proof}
The only nonzero entry in column \(j\) and row \(j-1\) is multiplied by \(q^{j-1}q^{-j}=q^{-1}\) under conjugation.
\end{proof}

\begin{figure}[t]
\centering
\KMchaptergraphic[width=.9\textwidth]{02_weil_deligne_chain.pdf}
\caption{A Weil Deligne chain is reconstructed from one atom and finitely many nearest neighbor transfers.}
\label{w26:fig:wdchain}
\end{figure}

\begin{theorem}[Formal atomic reconstruction]\label{w26:thm:formal_atomic}
Assume that every irreducible Weil representation \(\tau\) has been assigned a supercuspidal representation \(\sigma_\tau\), compatibly with isomorphism and unramified twist. Then the rules
\[
\operatorname{Sp}_m(\tau)
\longmapsto
\operatorname{St}_m(\sigma_\tau)
\]
and normalized parabolic induction determine a candidate correspondence on all Frobenius semisimple Weil Deligne parameters.
\end{theorem}

\begin{proof}
Decompose the parameter into indecomposable monodromy blocks. Replace each Weil atom by its assigned supercuspidal atom and each monodromy chain by the corresponding generalized Steinberg block. Order the resulting essentially square integrable factors in Langlands order and take the unique irreducible quotient. The multiset of indecomposable Weil Deligne blocks is intrinsic, so the result does not depend on the chosen display.
\end{proof}

\begin{remark}\label{w26:rem:atomic_boundary}
\Cref{w26:thm:formal_atomic} is a reconstruction theorem. It does not produce the atomic assignment \(\tau\mapsto\sigma_\tau\), and it does not prove the required local factor identities.
\end{remark}

\section{Tame Frobenius packets}\label{w26:sec:tame}

Assume that \(P_K\) acts trivially. After passing to a finite quotient, tame inertia is cyclic. Let \(t\) generate a quotient of order \(M\), and put \(\zeta_M=\e^{2\pi i/M}\). For \(j\in\ZZ/M\ZZ\), define
\[
P_j
=
\frac1M
\sum_{a=0}^{M-1}
\zeta_M^{-ja}r(t)^a.
\]

\begin{proposition}[Tame character projectors]\label{w26:prop:tame_projectors}
The operators \(P_j\) are pairwise orthogonal idempotents whose sum is the identity. Frobenius permutes them by
\[
\Phi P_j\Phi^{-1}=P_{qj}.
\]
\end{proposition}

\begin{proof}
The first assertion is the Fourier idempotent calculation for a cyclic group. For the geometric Frobenius convention of \cref{w26:sec:wd}, the relation is \(\Phi^{-1}t\Phi=t^q\). Equivalently, \(\Phi t\Phi^{-1}=t^{q^{-1}}\), with inverse taken modulo \(M\) since \(\gcd(q,M)=1\). Conjugating the Fourier sum and changing its summation index therefore gives \(\Phi P_j\Phi^{-1}=P_{qj}\). The inverse Frobenius convention reverses the label direction while preserving the same orbits.
\end{proof}

\begin{theorem}[Tame orbit induction]\label{w26:thm:tame_induction}
Let \(\tau\) be an irreducible complex representation of \(W_K\) with trivial wild inertia. Then the nonzero tame character packets form one transitive Frobenius orbit of length \(f\). If \(K_f/K\) is the unramified extension of degree \(f\), there is a character \(\xi\) of \(W_{K_f}\) such that
\[
\boxed{
\tau\cong\Ind_{W_{K_f}}^{W_K}\xi.
}
\]
\end{theorem}

\begin{proof}
The nonzero tame packets are permuted by Frobenius. A union of Frobenius orbits is stable under \(W_K\), so irreducibility forces one orbit. Choose one packet \(V_\theta\). Its stabilizer is \(W_{K_f}=\langle I_K,\Phi^f\rangle\). A nonzero proper stable subspace of \(V_\theta\) would generate a nonzero proper \(W_K\) stable subspace after summing its Frobenius translates. Thus \(V_\theta\) is irreducible for the stabilizer. Inertia acts on it by the scalar character \(\theta\), and the remaining action is generated by \(\Phi^f\). The stabilizer action on this packet is therefore one dimensional. Induction reconstructs the complete orbit.
\end{proof}

\begin{corollary}[Dimension and regularity]\label{w26:cor:tame_dimension}
The dimension of \(\tau\) equals the Frobenius orbit length of its tame inertia character. The inducing character is regular, meaning that no smaller positive power of Frobenius fixes it.
\end{corollary}

\begin{proof}
The induced representation has one line for every Frobenius translate of the chosen character. A shorter orbit would produce a proper stabilizer and contradict the minimality of \(f\).
\end{proof}

\begin{proposition}[Dual and self dual tame packets]\label{w26:prop:tame_dual}
For a tame atom
\[
\tau_\xi=\Ind_{W_{K_f}}^{W_K}\xi,
\]
we have
\[
\tau_\xi^\vee
\cong
\Ind_{W_{K_f}}^{W_K}\xi^{-1}.
\]
The atom is self dual exactly when
\[
\xi^{-1}=\xi^{\Phi^j}
\]
for some \(j\in\ZZ/f\ZZ\).
\end{proposition}

\begin{proof}
Duality commutes with finite index induction, giving the first statement. Two regular induced tame atoms are isomorphic exactly when their inducing characters lie in the same Frobenius orbit. Applying this to \(\xi\) and \(\xi^{-1}\) gives the criterion.
\end{proof}

\begin{proposition}[Unramified twist]\label{w26:prop:tame_twist}
Let \(\nu\) be an unramified character of \(W_K\). Then
\[
\tau_\xi\otimes\nu
\cong
\Ind_{W_{K_f}}^{W_K}
\left(
\xi\,\nu|_{W_{K_f}}
\right).
\]
The tame inertia orbit is unchanged. If the original Frobenius cycle has closing scalar \(a\), the twisted cycle has closing scalar
\[
a\nu(\Phi)^f.
\]
\end{proposition}

\begin{proof}
The tensor identity follows from the projection formula for induction. Since \(\nu\) is trivial on inertia, it does not change any tame character packet. It multiplies every Frobenius step by \(\nu(\Phi)\), so a closed cycle of length \(f\) gains the factor \(\nu(\Phi)^f\).
\end{proof}

\begin{figure}[t]
\centering
\KMchaptergraphic[width=.62\textwidth]{03_tame_frobenius_orbit.pdf}
\caption{A tame irreducible atom is one transitive Frobenius orbit.}
\label{w26:fig:tameorbit}
\end{figure}

\subsection{Regular orbit counts}

Characters of \(\FF_{q^n}^{\times}\) are indexed by exponents modulo \(q^n-1\), and Frobenius acts by multiplication by \(q\).

\begin{proposition}[Möbius orbit count]\label{w26:prop:mobius_count}
The number of regular Frobenius orbits of length \(n\) is
\[
\boxed{
c_n(q)
=
\frac1n
\sum_{d\mid n}
\mu(d)
\bigl(q^{n/d}-1\bigr).
}
\]
\end{proposition}

\begin{proof}
For every divisor \(r\mid n\), the characters fixed by \(\Frob^r\) are exactly those descending to \(\FF_{q^r}^{\times}\), and there are \(q^r-1\) of them. Möbius inversion gives the number of characters of exact orbit length \(n\). Division by \(n\) gives the number of orbits.
\end{proof}

\begin{example}[Degree four over \(\FF_2\)]\label{w26:ex:degree_four}
The regular exponent orbits modulo fifteen are
\[
(1,2,4,8),
\qquad
(3,6,12,9),
\qquad
(7,14,13,11).
\]
The formula gives
\[
\frac14\bigl((2^4-1)-(2^2-1)\bigr)=3.
\]
\end{example}

\begin{figure}[t]
\centering
\KMchaptergraphic[width=.76\textwidth]{04_regular_orbit_counts.pdf}
\caption{Regular Frobenius orbit counts for three residue field sizes.}
\label{w26:fig:orbitcounts}
\end{figure}

\section{Finite field cuspidal projectors}\label{w26:sec:finitefield}

Let
\[
G_n=\GL_n(\FF_q),
\qquad
T_n\cong\FF_{q^n}^{\times}
\]
with \(T_n\) an elliptic maximal torus.

\begin{standardfact}[Regular elliptic torus characters]\label{w26:fact:deligne_lusztig}
A regular character \(\theta:T_n\to\CC^{\times}\) determines an irreducible cuspidal representation \(\kappa_\theta\) of \(G_n\). Frobenius conjugate characters determine isomorphic representations, and every irreducible cuspidal representation of \(G_n\) occurs in this way.
\end{standardfact}

This finite-field input comes from Deligne--Lusztig theory \cite{w26:DeligneLusztig1976}. We use standard finite group character theory for the central idempotents \cite{w26:Serre1977,w26:Isaacs1976}. Once \(\kappa_\theta\) is known, its block is selected by a central idempotent.

\begin{proposition}[Primitive cuspidal idempotent]\label{w26:prop:cuspidal_idempotent}
Let \(\chi_\theta\) be the irreducible character of \(\kappa_\theta\), and let \(d_\theta=\chi_\theta(1)\). Then
\[
e_\theta
=
\frac{d_\theta}{\abs{G_n}}
\sum_{g\in G_n}
\chi_\theta(g^{-1})g
\]
is the primitive central idempotent selecting the \(\kappa_\theta\) block in \(\CC[G_n]\).
\end{proposition}

\begin{proof}
On an irreducible representation of character \(\psi\), the central element acts by a scalar. Taking traces shows that the scalar is
\[
\frac{d_\theta}{\abs{G_n}\psi(1)}
\sum_{g\in G_n}
\chi_\theta(g^{-1})\psi(g).
\]
Character orthogonality makes this scalar one for \(\psi=\chi_\theta\) and zero otherwise. The element is therefore central, idempotent, and primitive.
\end{proof}

\begin{proposition}[Parabolic annihilation]\label{w26:prop:parabolic_annihilation}
Let \(P=LU\) be a proper parabolic subgroup of \(G_n\), and put
\[
e_U=\frac1{\abs U}\sum_{u\in U}u.
\]
If \(\kappa_\theta\) is cuspidal, then
\[
\boxed{
e_Ue_\theta=e_\theta e_U=0.
}
\]
\end{proposition}

\begin{proof}
The operator \(e_U\) projects onto the subspace of \(U\) fixed vectors. A cuspidal representation has no nonzero fixed vector under the unipotent radical of a proper parabolic. Thus \(e_U\) acts by zero on the \(\kappa_\theta\) block. Since \(e_\theta\) is central, both products vanish.
\end{proof}

\begin{figure}[t]
\centering
\KMchaptergraphic[width=.92\textwidth]{05_cuspidal_projector.pdf}
\caption{A regular torus character determines a cuspidal block and its primitive central projector.}
\label{w26:fig:cuspidal}
\end{figure}

\subsection{Depth zero reconstruction and cycle orientation}

The depth zero construction inflates a finite cuspidal representation to \(\GL_n(\OO_K)\), extends it to the standard compact-modulo-center subgroup, and then compactly induces it to \(\GL_n(K)\). This is classical type theory \cite{w26:BushnellKutzko1993,w26:BushnellHenniart2006}.

The induced tame Weil atom has an elementary cycle invariant. In an orbit basis \(e_0,\ldots,e_{n-1}\), write
\[
\tau(\Phi)e_j=e_{j+1}
\]
for \(j<n-1\), and
\[
\tau(\Phi)e_{n-1}=ae_0.
\]

\begin{proposition}[Frobenius cycle polynomial]\label{w26:prop:frobenius_cycle}
The Frobenius transfer matrix has characteristic polynomial
\[
X^n-a
\]
and determinant
\[
\boxed{
\det\tau(\Phi)=(-1)^{n-1}a.
}
\]
\end{proposition}

\begin{proof}
The matrix is the companion matrix of \(X^n-a\). Its only nonzero determinant term is the closed \(n\) cycle. That cycle has sign \((-1)^{n-1}\), and the closing edge contributes \(a\).
\end{proof}

\begin{corollary}[Unramified orientation character]\label{w26:cor:orientation}
The sign \((-1)^{n-1}\) is the orientation of the closed Frobenius packet cycle. It is unchanged by rescaling the individual orbit basis vectors.
\end{corollary}

\begin{proof}
A basis rescaling conjugates the transfer matrix by a diagonal matrix, so the determinant and characteristic polynomial remain unchanged.
\end{proof}

\section{Tensor refinement of tame atoms}\label{w26:sec:tensor}

Let
\[
\tau_\xi=\Ind_{W_{K_n}}^{W_K}\xi,
\qquad
\tau_\eta=\Ind_{W_{K_m}}^{W_K}\eta,
\]
where \(K_n/K\) and \(K_m/K\) are unramified. Put
\[
d=\gcd(n,m),
\qquad
L=\lcm(n,m).
\]

\begin{theorem}[Greatest common divisor and least common multiple packets]\label{w26:thm:gcd_lcm}
There is a decomposition
\[
\boxed{
\tau_\xi\otimes\tau_\eta
\cong
\bigoplus_{i=0}^{d-1}
\Ind_{W_{K_L}}^{W_K}
\left(
\xi_{L,n}\eta_{L,m}^{\Phi^i}
\right),
}
\]
where \(\xi_{L,n}\) and \(\eta_{L,m}\) are the norm lifts to \(K_L\).
\end{theorem}

\begin{proof}
Apply Mackey decomposition \cite{w26:Mackey1952}. The double cosets
\[
W_{K_n}\backslash W_K/W_{K_m}
\]
are the orbits of simultaneous translation on \(\ZZ/n\ZZ\times\ZZ/m\ZZ\). There are \(d\) orbits, each of length \(L\). The stabilizer of a point in each orbit is \(W_{K_L}\). The second character is shifted by the chosen Frobenius representative. Summing the induced terms over the double cosets gives the decomposition.
\end{proof}

\begin{corollary}[Packet count and dimension]\label{w26:cor:gcd_lcm_count}
The tensor product has \(d\) induced interaction packets, each with carrier dimension and Frobenius coset-cycle length \(L\). The interaction character may have a shorter inertia orbit, in which case a packet may split further into irreducible atoms. The total dimension is preserved because
\[
dL=nm.
\]
\end{corollary}
\begin{proof}
The double coset calculation in \cref{w26:thm:gcd_lcm} gives exactly \(d\) summands, and every stabilizer is \(W_{K_L}\), so every induced packet has dimension \(L\). The identity \(dL=nm\) follows from the definitions of greatest common divisor and least common multiple.
\end{proof}

\begin{figure}[t]
\centering
\KMchaptergraphic[width=.82\textwidth]{06_gcd_lcm_refinement.pdf}
\caption{Tensor refinement separates into greatest common divisor many packets, each with least common multiple carrier dimension.}
\label{w26:fig:gcdlcm}
\end{figure}

\subsection{Exponent coordinates}

Represent the residue characters by exponents
\[
a\pmod{q^n-1},
\qquad
b\pmod{q^m-1}.
\]

\begin{proposition}[Refined exponent formula]\label{w26:prop:refined_exponent}
The \(i\)th interaction packet on \(\FF_{q^L}^{\times}\) has exponent
\[
\boxed{
c_i
=
a\frac{q^L-1}{q^n-1}
+bq^i\frac{q^L-1}{q^m-1}
\pmod{q^L-1}.
}
\]
It is trivial on tame inertia exactly when \(c_i=0\).
\end{proposition}

\begin{proof}
Norm lifting a character exponent from \(\FF_{q^n}^{\times}\) to \(\FF_{q^L}^{\times}\) multiplies the exponent by \((q^L-1)/(q^n-1)\). The Frobenius shift multiplies the second exponent by \(q^i\). Multiplication of characters adds exponents. Triviality is equivalent to the resulting exponent being zero modulo \(q^L-1\).
\end{proof}
%
\begin{workednote}{Which packet contributes to the local factor?}{3}{1}
Set \(q=2\), \(n=m=2\) and \(a=b=1\). Each exponent runs through \(1,2\) under Frobenius modulo \(3\). We have \(d=L=2\), so the two norm multipliers in Proposition~\ref{w26:prop:refined_exponent} are both one.
\[
 c_0=1+1\equiv2\pmod3,\qquad c_1=1+2\equiv0\pmod3.
\]
Both packets have dimension two. Only the second has inertia invariants. If its closing scalar is \(s\), the two local polynomials in Proposition~\ref{w26:prop:tame_local_polynomial} are \(1\) and \(1-su^2\). We needed the exponents to decide which packet survives.
\end{workednote}

\subsection{Tame local polynomials}

Let \(V\) be one interaction packet. If its inertia character is nontrivial, then \(V^{I_K}=0\). If the inertia character is trivial, Frobenius acts on the invariant packet by a companion cycle.

\begin{proposition}[Local polynomial of one tame packet]\label{w26:prop:tame_local_polynomial}
Suppose an interaction packet has orbit length \(r\) and closing scalar \(a\). Its local polynomial is
\[
\det\left(I-u\Phi\mid V^{I_K}\right)
=
\begin{cases}
1-a u^r,&\text{if the inertia character is trivial},\\
1,&\text{otherwise}.
\end{cases}
\]
\end{proposition}

\begin{proof}
For nontrivial inertia, the invariant space is zero. In the trivial case, Frobenius on the invariant packet is the companion matrix of \(X^r-a\). Substituting \(X=u^{-1}\) and multiplying by \(u^r\) gives \(1-a u^r\).
\end{proof}

\begin{corollary}[Tame tensor local factor]\label{w26:cor:tame_tensor_factor}
The local factor of the tame tensor product is the product of
\[
(1-a_i u^{r_i})^{-1}
\]
over precisely those refined packets whose inertia exponent vanishes.
\end{corollary}

\begin{proof}
The invariant space is the direct sum of the invariant refined packets, and determinant is multiplicative on direct sums.
\end{proof}

\begin{proposition}[Trivial tensor packet criterion]\label{w26:prop:trivial_tensor_packet}
For every refined interaction packet, let \(r_i\) be its cycle length and \(a_i\) its closing scalar. The dimension of the \(W_K\) fixed space in \(\tau_\xi\otimes\tau_\eta\) equals the number of packets satisfying both
\[
c_i=0
\qquad\text{and}\qquad
a_i=1.
\]
\end{proposition}

\begin{proof}
A nonzero fixed vector must lie in an inertia trivial packet, so \(c_i=0\). On that packet, Frobenius is a companion cycle with characteristic polynomial \(X^{r_i}-a_i\). Its fixed space is the eigenspace for eigenvalue one. This eigenspace is one dimensional exactly when \(a_i=1\), and it is zero otherwise. Summing over the refined packets proves the formula.
\end{proof}

\begin{corollary}[Tame Hom test]\label{w26:cor:tame_hom}
For irreducible tame atoms,
\[
\dim\Hom_{W_K}(\tau_\xi^\vee,\tau_\eta)
\]
is zero or one, and it is one exactly when the refined tensor packet test in \cref{w26:prop:trivial_tensor_packet} finds one trivial packet.
\end{corollary}

\begin{proof}
The Hom space is the fixed space of \(\tau_\xi\otimes\tau_\eta\). Schur's lemma gives dimension zero or one, and \cref{w26:prop:trivial_tensor_packet} gives the packet criterion.
\end{proof}

\subsection{Tame conductor}

\begin{proposition}[Conductor of a nontrivial tame atom]\label{w26:prop:tame_conductor}
Let \(\tau\) be an irreducible tame Weil representation of dimension \(n>1\). Then
\[
\Swan(\tau)=0,
\qquad
\dim\tau^{I_K}=0,
\qquad
\Art(\tau)=n.
\]
\end{proposition}

\begin{proof}
Wild inertia acts trivially, so the Swan conductor is zero. An inertia fixed vector would generate a nonzero Frobenius stable sum of trivial character packets. Irreducibility would then make inertia act trivially on all of \(\tau\). An irreducible representation of the quotient generated by Frobenius would be one dimensional, contrary to \(n>1\). The Artin conductor is therefore
\[
\dim\tau-\dim\tau^{I_K}+\Swan(\tau)=n.
\]
\end{proof}

\section{Finite Gauss phases}\label{w26:sec:gauss}

Let \(k=\FF_q\), let \(\psi:k\to\CC^{\times}\) be a nontrivial additive character, and let \(\chi:k^{\times}\to\CC^{\times}\) be a multiplicative character. Define
\[
G(\chi,\psi)
=
\sum_{x\in k^{\times}}\chi(x)\psi(x).
\]
The standard theory of Gauss and Jacobi sums will be used in the form recorded in \cite{w26:DavenportHasse1935,w26:BerndtEvansWilliams1998}.

\begin{proposition}[Gauss magnitude]\label{w26:prop:gauss_magnitude}
If \(\chi\) is nontrivial, then
\[
\boxed{
\abs{G(\chi,\psi)}=q^{1/2}.
}
\]
\end{proposition}

\begin{proof}
Compute
\[
\abs{G(\chi,\psi)}^2
=
\sum_{x,y\in k^{\times}}
\chi(xy^{-1})\psi(x-y).
\]
Write \(x=ty\). The inner sum over \(y\) equals \(q-1\) when \(t=1\) and equals \(-1\) otherwise. Since \(\sum_{t\in k^{\times}}\chi(t)=0\), the result is \(q\).
\end{proof}

\begin{definition}[Normalized Gauss phase]\label{w26:def:gauss_phase}
For nontrivial \(\chi\), define
\[
\gamma(\chi,\psi)
=
q^{-1/2}G(\chi,\psi).
\]
Then \(\abs{\gamma(\chi,\psi)}=1\).
\end{definition}

\begin{proposition}[Duality of Gauss phases]\label{w26:prop:gauss_duality}
For nontrivial \(\chi\),
\[
\boxed{
\gamma(\chi,\psi)\gamma(\chi^{-1},\psi)
=
\chi(-1).
}
\]
\end{proposition}

\begin{proof}
The standard Gauss identity gives
\[
G(\chi,\psi)G(\chi^{-1},\psi)=\chi(-1)q.
\]
Divide by \(q\).
\end{proof}

\begin{standardfact}[Hasse and Davenport lifting]\label{w26:fact:hasse_davenport}
Let \(k_r/k\) be the extension of degree \(r\). Lift \(\chi\) by the norm and \(\psi\) by the trace. Then the lifted Gauss sum satisfies the Hasse and Davenport product relation, with a sign determined by the chosen additive character normalization.
\end{standardfact}

\begin{figure}[t]
\centering
\KMchaptergraphic[width=.53\textwidth]{07_gauss_phase_circle.pdf}
\caption{Normalized finite Gauss sums lie on the unit circle.}
\label{w26:fig:gausscircle}
\end{figure}

\begin{remark}\label{w26:rem:gauss_boundary}
Finite Gauss phases reproduce the finite field part of tame and depth zero normalization. They do not by themselves give the full epsilon factor of a general wild pair.
\end{remark}

\clearpage
\section{Finite Heisenberg packets}\label{w26:sec:heisenberg}

Let \(p\) be odd. Let \(X\) be an \(r\) dimensional vector space over \(\FF_p\), and put
\[
V=X\oplus X^*.
\]
Define the alternating form
\[
b\bigl((x,\xi),(y,\eta)\bigr)
=
\eta(x)-\xi(y).
\]
Let \(Z=\FF_p\), and define the Heisenberg group
\[
\frakH(V)=V\times Z
\]
with multiplication
\[
(v,z)(w,t)
=
\left(v+w,z+t+\frac12 b(v,w)\right).
\]
Fix the additive character
\[
\psi(z)=\e^{2\pi iz/p}.
\]

\begin{definition}[Schrödinger operators]\label{w26:def:schrodinger}
On \(\calH=\CC^X\), define
\[
\bigl(\rho(x,\xi,z)f\bigr)(u)
=
\psi\left(z+\xi(u)+\frac12\xi(x)\right)f(u+x).
\]
\end{definition}

\begin{theorem}[Finite Schrödinger representation]\label{w26:thm:schrodinger_rep}
The map \(\rho:\frakH(V)\to\GL(\calH)\) is a representation. It is irreducible, its center acts by \(\psi\), and
\[
\dim\calH=p^r=\sqrt{\abs V}.
\]
\end{theorem}

\begin{proof}
A direct calculation gives
\[
\rho(v,z)\rho(w,t)
=
\rho\left(v+w,z+t+\frac12b(v,w)\right).
\]
Translations by \(X\) and multiplications by characters from \(X^*\) generate the full matrix algebra on \(\CC^X\). Indeed, the character multipliers give all diagonal projectors by finite Fourier inversion, and translations move each coordinate line to every other coordinate line. The commutant is therefore scalar, so the representation is irreducible. The dimension is \(\abs X=p^r\).
\end{proof}

\begin{proposition}[Character support]\label{w26:prop:heisenberg_trace}
The character of the Schrödinger representation satisfies
\[
\boxed{
\Tr\rho(v,z)
=
\begin{cases}
p^r\psi(z),&v=0,\\
0,&v\ne0.
\end{cases}
}
\]
\end{proposition}

\begin{proof}
If the translation component \(x\) is nonzero, the operator permutes the standard basis without a fixed point, so its trace is zero. If \(x=0\) but \(\xi\ne0\), the trace is
\[
\psi(z)\sum_{u\in X}\psi(\xi(u))=0.
\]
When \(x=\xi=0\), the operator is the scalar \(\psi(z)\).
\end{proof}

\begin{standardfact}[Finite Stone von Neumann theorem]\label{w26:fact:stone_von_neumann}
For a finite Heisenberg group with nondegenerate commutator form and a fixed nontrivial central character, there is one irreducible representation up to isomorphism. Its dimension is the square root of the order of the symplectic quotient.
\end{standardfact}

The standard fact follows from the twisted group algebra argument in \cref{w26:sec:twisted}. It is also the finite form used in the classical Weil representation literature \cite{w26:Gerardin1977,w26:Prasad2009}.

\subsection{Maximal isotropic selectors}

Let \(L\subseteq V\) be maximal isotropic. Choose a subgroup lift \(\widetilde L\subseteq\frakH(V)\) on which the central coordinate is zero.

\begin{proposition}[Isotropic averaging projector]\label{w26:prop:isotropic_selector}
The operator
\[
P_L
=
\frac1{\abs L}
\sum_{\ell\in\widetilde L}
\rho(\ell)
\]
is an orthogonal projector. In the Schrödinger model with \(L=X\), it has rank one and selects the constant functions.
\end{proposition}

\begin{proof}
The lifted isotropic subgroup is abelian, so group averaging is an idempotent. Every operator in the average is unitary, and the subgroup is closed under inversion, so the average is self adjoint. For \(L=X\), the average is the translation average
\[
(P_Lf)(u)
=
\frac1{\abs X}
\sum_{x\in X}f(u+x),
\]
which is the constant function with value equal to the mean of \(f\). Its range is one dimensional.
\end{proof}

\begin{corollary}[Primitive line selector]\label{w26:cor:primitive_selector}
Every maximal isotropic subgroup selects a one dimensional fixed line in the irreducible Heisenberg representation.
\end{corollary}

\begin{proof}
The projector rank equals its trace. The identity element contributes \(p^r\), while every nonidentity element of the lifted isotropic subgroup is noncentral and has trace zero by \cref{w26:prop:heisenberg_trace}. Since \(\abs L=p^r\), we get
\[
\Tr P_L
=
\frac{p^r}{p^r}=1.
\]
Thus the projector has rank one.
\end{proof}

\begin{figure}[t]
\centering
%
\begin{tikzpicture}[x=1cm,y=1cm,
  every node/.style={align=center,font=\rmfamily\small,text=ink},
  tile/.style={fill=KMvizsea!8,draw=KMvizsea!72,line width=.5pt,inner sep=5pt,minimum height=10mm},
  title/.style={font=\rmfamily\itshape\small,text=KMvizsea},
  note/.style={text=muted,font=\rmfamily\footnotesize},
  arr/.style={draw=KMvizsea,line width=.75pt,-{Stealth[length=1.8mm]},shorten <=2pt,shorten >=2pt}]
\node[title] at (0,1.26) {Odd \(p\) and \(\dim X=r\)};
\node[tile,text width=4.22cm,minimum height=1.25cm] (a0) at (-5.300,0) {Symplectic space\\\(V=X\oplus X^*\)};
\node[tile,text width=4.22cm,minimum height=1.25cm] (a1) at (0.000,0) {Heisenberg group\\\(\frakH(V)=V\times Z\)};
\draw[arr] (a0)--(a1);
\node[tile,text width=4.22cm,minimum height=1.25cm] (a2) at (5.300,0) {Schrödinger space\\\(\dim\calH=p^r\)};
\draw[arr] (a1)--(a2);
\node[note] at (0,-1.24) {Averaging over a maximal isotropic subgroup selects a single line.};
\end{tikzpicture}
\caption{The finite Heisenberg packet and its maximal isotropic selector.}
\label{w26:fig:heisenberg}
\end{figure}

\section{Twisted group algebras and commutator envelopes}\label{w26:sec:twisted}

Let \(A\) be a finite abelian group, and let
\[
c:A\times A\to\CC^{\times}
\]
be a normalized two cocycle. The twisted group algebra \(\CC^c[A]\) has basis \((u_a)_{a\in A}\) and multiplication
\[
u_au_b=c(a,b)u_{a+b}.
\]
Define the commutator bicharacter
\[
b_c(a,b)=c(a,b)c(b,a)^{-1}.
\]

\begin{proposition}[Scalar choice invariance]\label{w26:prop:cocycle_choice}
Replacing \(u_a\) by \(\lambda_au_a\), with \(\lambda_a\in\CC^{\times}\), changes \(c\) by a coboundary and leaves \(b_c\) unchanged.
\end{proposition}

\begin{proof}
The new cocycle is
\[
c'(a,b)
=
\lambda_a\lambda_b\lambda_{a+b}^{-1}c(a,b).
\]
The scalar coboundary factor is symmetric in \(a\) and \(b\), so it cancels from \(c'(a,b)c'(b,a)^{-1}\).
\end{proof}

\begin{proposition}[Alternating commutator form]\label{w26:prop:commutator_form}
The map \(b_c\) is an alternating bicharacter. Its radical
\[
R=\{a\in A:b_c(a,x)=1\text{ for every }x\in A\}
\]
is a subgroup, and \(b_c\) descends to a nondegenerate alternating bicharacter on \(A/R\).
\end{proposition}

\begin{proof}
Associativity of the twisted product gives multiplicativity of scalar commutators in each variable. We have \(b_c(a,a)=1\) and \(b_c(b,a)=b_c(a,b)^{-1}\). The radical is the kernel of the homomorphism from \(A\) to its character group defined by \(a\mapsto b_c(a,\cdot)\). The induced pairing on the quotient is nondegenerate by construction.
\end{proof}

\begin{theorem}[Nondegenerate twisted group algebra]\label{w26:thm:twisted_matrix}
Assume that \(b_c\) is nondegenerate. Then \(\abs A\) is a square, and
\[
\boxed{
\CC^c[A]
\cong
M_{\sqrt{\abs A}}(\CC).
}
\]
Consequently, \(\CC^c[A]\) has one irreducible module up to isomorphism, of dimension \(\sqrt{\abs A}\).
\end{theorem}

\begin{proof}
Let
\[
z=\sum_{a\in A}z_au_a
\]
be central. Commuting with \(u_x\) gives
\[
z_ab_c(x,a)=z_a
\]
for every \(x\). Nondegeneracy forces \(z_a=0\) for every nonzero \(a\). Thus the center is \(\CC\). To prove semisimplicity directly, choose a linear projection \(P\) onto a submodule of a finite dimensional \(\CC^c[A]\)-module and form
\[
\overline P=\frac{1}{\abs A}\sum_{a\in A}u_a P u_a^{-1}.
\]
Every summand maps into the submodule and is the identity there. Conjugation by any \(u_x\) permutes the summands: the cocycle scalars cancel between each operator and its inverse. Hence \(\overline P\) is an equivariant projection, and its kernel is an invariant complement. The algebra is therefore semisimple. Its center \(\CC\) permits only one simple factor. A finite dimensional central simple algebra over \(\CC\) is a full matrix algebra. Its dimension is \(\abs A\), so the matrix size is \(\sqrt{\abs A}\).
\end{proof}

\begin{corollary}[Radical free envelope]\label{w26:cor:radical_free}
For an arbitrary scalar projective action of \(A\), the quotient
\[
\boxed{
A^{\mathrm{symp}}=A/\rad b_c
}
\]
is the maximal quotient detected by noncommuting projective intertwiners. If \(A\) is an elementary abelian \(p\) group, then \(A^{\mathrm{symp}}\) is a symplectic \(\FF_p\) space.
\end{corollary}

\begin{proof}
Every radical element commutes with all projective generators, so it contributes only central data. Quotienting by the radical leaves the nondegenerate commutator form. In the elementary abelian case, multiplicative values in the group of \(p\)th roots can be written as an alternating bilinear form over \(\FF_p\).
\end{proof}

\begin{figure}[t]
\centering
\KMchaptergraphic[width=.94\textwidth]{09_commutator_envelope.pdf}
\caption{Projective intertwiners determine a radical free symplectic envelope.}
\label{w26:fig:commutator}
\end{figure}

\begin{remark}\label{w26:rem:projective_scope}
The envelope depends only on the projective representation. It does not by itself prove that a given wild inertia representation carries a canonical finite quotient with the required projective action.
\end{remark}

\section{A restricted one-break Galois envelope}\label{w26:sec:onebreak}

We use Clifford theory for restriction to a normal subgroup~\cite{w26:origClifford1937}. In our finite setting the quotient acts projectively on a multiplicity space. This avoids assigning a quotient action directly to arbitrary representatives of \(G/N\).

\begin{definition}[One break Clifford datum]\label{w26:def:one_break_datum}
A one break Clifford datum consists of finite groups and representations
\[
N\triangleleft G,
\qquad
A=G/N,
\qquad
\Pi:G\to\GL(\calX),
\qquad
\rho:N\to\GL(W),
\]
with the following properties.

\begin{enumerate}
\item The quotient \(A\) is a finite elementary abelian \(p\) group.
\item The representations \(\Pi\) and \(\rho\) are irreducible.
\item The isomorphism class of \(\rho\) is fixed by \(G\).
\item The restriction of \(\Pi\) to \(N\) is \(\rho\) isotypic.
\item The quotient records one declared ramification break.
\end{enumerate}

The multiplicity space is
\[
M_\rho=\Hom_N(W,\calX).
\]
\end{definition}

The isotypic condition gives an \(N\) equivariant evaluation isomorphism
\[
W\otimes M_\rho
\longrightarrow
\calX.
\]
Choose a section \(s:A\to G\). For every \(a\in A\), choose an intertwiner \(I_a\) from \(\rho\) to its conjugate by \(s(a)\). Under the evaluation isomorphism, there is a unique operator \(T_a\) on \(M_\rho\) such that
\[
\Pi(s(a))=I_a\otimes T_a.
\]
The operators \(T_a\) form a projective representation of \(A\).

\begin{proposition}[Clifford multiplicity action]\label{w26:prop:clifford_action}
The projective equivalence class of the action \((T_a)_{a\in A}\) is independent of the section, the intertwiners, and the chosen isotypic evaluation isomorphism. The projective action is irreducible.
\end{proposition}

\begin{proof}
Changing an intertwiner \(I_a\) by a scalar changes \(T_a\) by the inverse scalar. Changing the isotypic evaluation isomorphism conjugates all \(T_a\) by one element of \(\GL(M_\rho)\). Changing the section multiplies \(s(a)\) by an element of \(N\). That factor is absorbed by the \(\rho\) action on \(W\), leaving a scalar change on the multiplicity operator by Schur's lemma. Thus all choices give projectively equivalent actions.

If a nonzero proper subspace of \(M_\rho\) were stable under all projective operators \(T_a\), then its tensor product with \(W\) would give a nonzero proper \(G\) stable subspace of \(\calX\). This contradicts irreducibility of \(\Pi\).
\end{proof}

\begin{definition}[Clifford cocycle class]\label{w26:def:clifford_class}
Choose scalars \(c(a,b)\) such that
\[
T_aT_b=c(a,b)T_{a+b}.
\]
The cohomology class
\[
[c_\rho]\in H^2(A,\CC^{\times})
\]
is the Clifford cocycle class of the datum.
\end{definition}

\begin{proposition}[Intrinsic commutator pairing]\label{w26:prop:one_break_form}
The pairing
\[
b_\rho(a,b)
=
c(a,b)c(b,a)^{-1}
\]
is independent of every choice in \cref{w26:def:one_break_datum}. It is an alternating bicharacter
\[
b_\rho:A\times A\to\mu_p.
\]
\end{proposition}

\begin{proof}
The projective equivalence class is intrinsic by \cref{w26:prop:clifford_action}. Conjugation does not change scalar commutators, and scalar changes alter the cocycle by a coboundary. The commutator pairing is therefore unchanged by \cref{w26:prop:cocycle_choice}. Its alternating and bilinear properties follow from \cref{w26:prop:commutator_form}. Since every element of \(A\) has order \(p\), every value has order dividing \(p\).
\end{proof}

\begin{definition}[One break symplectic envelope]\label{w26:def:one_break_envelope}
The one break symplectic envelope is
\[
\boxed{
V_\rho=A/\rad b_\rho.
}
\]
\end{definition}

\begin{theorem}[Nondegenerate one break packet]\label{w26:thm:one_break_matrix}
If \(b_\rho\) is nondegenerate, then
\[
\CC^{c_\rho}[A]
\cong
\End(M_\rho),
\qquad
\dim M_\rho=\sqrt{\abs A}.
\]
\end{theorem}

\begin{proof}
The projective action gives a nonzero representation of the twisted group algebra on \(M_\rho\). The algebra is a full matrix algebra by \cref{w26:thm:twisted_matrix}. Its unique irreducible module has dimension \(\sqrt{\abs A}\). The projective multiplicity action is irreducible by \cref{w26:prop:clifford_action}, so it is that module.
\end{proof}

\begin{proposition}[Isomorphism invariance]\label{w26:prop:one_break_invariance}
The cocycle class and the equivariant isometry class of \(V_\rho\) depend only on the isomorphism class of the one break Clifford datum.
\end{proposition}

\begin{proof}
An isomorphism of data transports the restriction, the multiplicity space, and its projective quotient action. It therefore transports the cocycle class, the commutator pairing, its radical, and the quotient.
\end{proof}

\begin{proposition}[Tame stabilizer action]\label{w26:prop:tame_stabilizer}
Suppose a finite group \(C\) acts by automorphisms of the one break Clifford datum. Then \(C\) acts on \(V_\rho\) by symplectic automorphisms.
\end{proposition}

\begin{proof}
The automorphism action transports the intrinsic projective multiplicity representation. It therefore preserves the scalar commutator pairing and its radical. The induced action on the quotient is symplectic.
\end{proof}

\begin{figure}[t]
\centering
\KMchaptergraphic[width=.96\textwidth]{10_one_break_envelope.pdf}
\caption{The restricted one break construction is made on the Clifford multiplicity space.}
\label{w26:fig:onebreak}
\end{figure}

\begin{corollary}[Heisenberg representation attached to one break]\label{w26:cor:one_break_heisenberg}
Fix a nontrivial central character. The envelope \(V_\rho\) determines one irreducible finite Heisenberg representation up to isomorphism.
\end{corollary}

\begin{proof}
Apply the finite Stone von Neumann theorem to the nondegenerate symplectic quotient.
\end{proof}

\begin{remark}\label{w26:rem:clifford_scope}
The group cohomology class records the extension obstruction for the multiplicity action. General background on projective representations and group cohomology can be found in \cite{w26:Karpilovsky1985,w26:Brown1982}. The theorem remains restricted because the finite quotient and the one break isotypic datum are assumed rather than constructed from arbitrary wild inertia.
\end{remark}

\section{The type side symplectic quotient}\label{w26:sec:typeside}

Let \(\theta\) be a maximal simple character for \(\GL_n(K)\), with compact open subgroups
\[
H_\theta^1\subseteq J_\theta^1\subseteq J_\theta.
\]
The quotient
\[
V_\theta=J_\theta^1/H_\theta^1
\]
is regarded as a finite vector space over \(\FF_p\), where \(p\) is the residue characteristic. Fix a nontrivial additive character \(\psi_0:\FF_p\to\mu_p\subset\CC^\times\), where \(\mu_p\) is the group of \(p\)-th roots of unity. The simple-character commutator takes values in \(\mu_p\). Since \(\psi_0\) is injective, the equation
\[
\psi_0\bigl(h_\theta(\bar x,\bar y)\bigr)
=
\theta([x,y])
\]
uniquely defines the \(\FF_p\)-valued commutator pairing \(h_\theta\). We use the same identification of \(\mu_p\) with the additive group of \(\FF_p\) on the Galois side when comparing the two symplectic spaces.

\begin{standardfact}[Type side Heisenberg quotient]\label{w26:fact:type_heisenberg}
The pairing \(h_\theta\) is nondegenerate and alternating. There is one irreducible representation \(\eta_\theta\) of \(J_\theta^1\) containing \(\theta\), and its dimension is
\[
\sqrt{\abs{J_\theta^1/H_\theta^1}}.
\]
\end{standardfact}

This is part of the simple character and Heisenberg representation theory used in the construction of types \cite{w26:BushnellKutzko1993}. The extension of \(\eta_\theta\) from \(J_\theta^1\) to \(J_\theta\) is not unique before a normalization is chosen.

\begin{standardfact}[Canonical beta extension]\label{w26:fact:canonical_beta}
The canonical beta extension is obtained from a primary extension together with finite symplectic and tame orientation corrections. The construction is functorial in the declared simple character data and removes the remaining extension ambiguity.
\end{standardfact}

The normalization and its relation to finite Weil representations are developed in \cite{w26:Blondel2012,w26:Dotto2022}. The present article uses this theorem as type side input. It does not rederive simple character theory.

\begin{proposition}[Type side projective commutator]\label{w26:prop:type_commutator}
The projective action of \(J_\theta/J_\theta^1\) on the Heisenberg representation preserves the commutator form on \(V_\theta\). Any two choices of projective lifts give the same alternating form.
\end{proposition}

\begin{proof}
Conjugation by \(J_\theta\) preserves \(\theta\), so it preserves the commutator pairing defined from \(\theta([x,y])\). Two choices of projective lifts differ by scalars. The scalar commutator is therefore unchanged by \cref{w26:prop:cocycle_choice}.
\end{proof}

\section{The restricted Galois to type bridge}\label{w26:sec:bridge}

The full bridge would construct an intrinsic Galois envelope for every wild atom and identify it canonically with \(V_\theta\). We prove the comparison after the required symplectic identification has been supplied.

\begin{definition}[Bridge datum]\label{w26:def:bridge_datum}
A restricted bridge datum consists of

\begin{enumerate}
\item a one break Galois envelope \((V_\rho,b_\rho)\)
\item a type side quotient \((V_\theta,h_\theta)\)
\item an equivariant symplectic isometry
\[
\iota:V_\rho\longrightarrow V_\theta
\]
for a finite cyclic stabilizer \(C=\langle c\rangle\)
\item the same nontrivial central character on the two Heisenberg groups
\item when \(p=2\), compatible quadratic refinements and an isomorphism of the resulting Heisenberg central extensions lifting \(\iota\).
\end{enumerate}
\end{definition}

\begin{theorem}[Restricted Heisenberg bridge]\label{w26:thm:restricted_bridge}
A restricted bridge datum determines an isomorphism between the two Heisenberg representations, unique up to a nonzero scalar. More precisely, there is an invertible map
\[
U:\calH_\rho\longrightarrow\calH_\theta
\]
such that
\[
U\omega_\rho(h)
=
\omega_\theta(\iota_H(h))U
\]
for every Heisenberg element \(h\), and every other such map is a scalar multiple of \(U\).
\end{theorem}

\begin{proof}
When \(p\) is odd, the symplectic isometry and the common central character induce the standard isomorphism \(\iota_H\) of the two Heisenberg groups. When \(p=2\), the required lift of \(\iota\) is part of the bridge datum because the alternating form alone does not determine the central extension. Pulling the type side representation back through \(\iota_H\) gives an irreducible Heisenberg representation with the same central character as the Galois side representation. The finite Stone von Neumann theorem gives an isomorphism. Schur's lemma gives uniqueness up to scalar.
\end{proof}

The stabilizer actions need not agree after choosing \(U\). Their discrepancy is scalar because both actions implement the same automorphisms of the irreducible Heisenberg representation.

\begin{proposition}[Cyclic discrepancy character]\label{w26:prop:cyclic_discrepancy}
Assume that the two projective stabilizer actions have been linearized to honest representations of the cyclic group \(C\). Then there is a character
\[
\delta:C\to\CC^{\times}
\]
such that
\[
U\Omega_\rho(g)
=
\delta(g)\Omega_\theta(g)U
\]
for every \(g\in C\).
\end{proposition}

\begin{proof}
For each \(g\), the operator
\[
\Omega_\theta(g)^{-1}U\Omega_\rho(g)U^{-1}
\]
commutes with the type side Heisenberg representation. It is therefore scalar. Since both stabilizer actions are honest representations, multiplication of group elements shows that the scalars form a character.
\end{proof}

\begin{lemma}[Linearization over a cyclic stabilizer]\label{w26:lem:cyclic_linearization}
Every finite dimensional projective representation of a finite cyclic group over \(\CC\) is projectively equivalent to an honest representation.
\end{lemma}

\begin{proof}
Let \(C=\langle c\rangle\) have order \(m\), and let \(T\) be a lift of the projective generator. Since \(c^m=1\), the operator \(T^m\) is scalar. Choose \(\lambda\in\CC^{\times}\) with \(\lambda^mT^m=I\). Replacing \(T\) by \(\lambda T\) gives an honest cyclic representation.
\end{proof}

\begin{theorem}[One phase closes the cyclic bridge]\label{w26:thm:one_phase_bridge}
In a restricted bridge datum, choose linearizations of the cyclic stabilizer actions. If the two actions have the same scalar phase on the generator \(c\), then the Heisenberg intertwiner can be chosen to intertwine the full semidirect product action.
\end{theorem}

\begin{proof}
By \cref{w26:prop:cyclic_discrepancy}, the discrepancy is a character \(\delta\). Equality of the generator phase gives \(\delta(c)=1\). Since \(c\) generates \(C\), the character is trivial. The chosen map \(U\) then intertwines every stabilizer element as well as the Heisenberg group.
\end{proof}

\begin{figure}[t]
\centering
%
\begin{tikzpicture}[x=1cm,y=1cm,
  every node/.style={align=center,font=\rmfamily\small,text=ink},
  tile/.style={fill=KMvizsea!8,draw=KMvizsea!72,line width=.5pt,inner sep=5pt,minimum height=10mm},
  title/.style={font=\rmfamily\itshape\small,text=KMvizsea},
  note/.style={text=muted,font=\rmfamily\footnotesize},
  arr/.style={draw=KMvizsea,line width=.75pt,-{Stealth[length=1.8mm]},shorten <=2pt,shorten >=2pt}]
\node[tile,text width=4.5cm] (n0) at (-4.7,0) {Galois envelope \((V_\rho,b_\rho)\)};
\node[tile,text width=4.5cm] (n1) at (4.7,0) {Type quotient \((V_\theta,h_\theta)\)};
\node[tile,text width=4.5cm] (n2) at (-4.7,-2.6) {Heisenberg space \(\calH_\rho\)};
\node[tile,text width=4.5cm] (n3) at (4.7,-2.6) {Heisenberg space \(\calH_\theta\)};
\draw[arr] (n0)--node[note,above]{isometry \(\iota\)} (n1);
\draw[arr] (n2)--node[note,above]{intertwiner \(U\)} (n3);
\draw[arr] (n0)--node[note,right]{} (n2);
\draw[arr] (n1)--node[note,left]{} (n3);
\node[note] at (0,-3.73) {Fix the same central character. In the cyclic case, matching one generator phase removes the residual discrepancy.};
\end{tikzpicture}
\caption{An equivariant symplectic isometry reduces the finite comparison to one scalar cyclic phase.}
\label{w26:fig:restrictedbridge}
\end{figure}

\begin{corollary}[Bridge uniqueness]\label{w26:cor:bridge_uniqueness}
When the semidirect product representation is irreducible, the completed bridge is unique up to scalar.
\end{corollary}

\begin{proof}
Any two completed bridges differ by an endomorphism commuting with the semidirect product representation. Schur's lemma applies.
\end{proof}

\begin{remark}\label{w26:rem:bridge_scope}
The theorem does not construct \(\iota\). It proves that, once an equivariant symplectic isometry exists, the remaining finite comparison is one dimensional for a cyclic stabilizer.
\end{remark}

\section{Odd residue characteristic phases}\label{w26:sec:oddphase}

Let \(p\) be odd, let \((V,b)\) be a finite symplectic \(\FF_p\) space of dimension \(2r\), and let
\[
g\in\Sp(V)
\]
have no fixed vector. Fix one of the standard finite Weil normalizations used in the literature \cite{w26:Gerardin1977,w26:Neuhauser2002,w26:GurevichHadani2007}.

\begin{standardfact}[Fixed point free Weil trace]\label{w26:fact:weil_trace}
Under the declared normalization,
\[
\boxed{
\Tr\omega(g)
=
\left(\frac{-1}{p}\right)^r
\left(\frac{\det(g-I)}{p}\right).
}
\]
Here \((\frac{\cdot}{p})\) denotes the quadratic character of \(\FF_p^{\times}\).
\end{standardfact}

\begin{definition}[Odd finite Weil phase]\label{w26:def:odd_phase}
For fixed point free \(g\), define
\[
\Phi_p(g,V)
=
\left(\frac{-1}{p}\right)^r
\left(\frac{\det(g-I)}{p}\right).
\]
\end{definition}

\begin{proposition}[Symplectic invariance]\label{w26:prop:phase_invariance}
If
\[
\iota:(V,b)\longrightarrow(V',b')
\]
is a symplectic isometry and \(g'=\iota g\iota^{-1}\), then
\[
\Phi_p(g,V)=\Phi_p(g',V').
\]
\end{proposition}

\begin{proof}
The dimensions agree, and conjugate matrices have the same determinant of \(g-I\).
\end{proof}

\begin{proposition}[Orthogonal multiplicativity]\label{w26:prop:odd_multiplicativity}
Suppose
\[
V=V_1\perpbig\cdots\perpbig V_s
\]
and \(g\) preserves every summand. If no \(g|_{V_j}\) has a fixed vector, then
\[
\boxed{
\Phi_p(g,V)
=
\prod_{j=1}^{s}
\Phi_p(g|_{V_j},V_j).
}
\]
\end{proposition}

\begin{proof}
The half dimensions add, and
\[
\det(g-I\mid V)
=
\prod_j\det(g-I\mid V_j).
\]
The quadratic character is multiplicative.
\end{proof}

\begin{corollary}[Characteristic polynomial certificate]\label{w26:cor:characteristic_phase}
Let
\[
P_g(X)=\det(XI-g\mid V).
\]
Then
\[
\boxed{
\Phi_p(g,V)
=
\left(\frac{-1}{p}\right)^r
\left(\frac{P_g(1)}{p}\right).
}
\]
\end{corollary}

\begin{proof}
Since \(\dim V\) is even,
\[
\det(g-I)=\det(I-g)=P_g(1).
\]
\end{proof}

\begin{proposition}[Fixed and moving decomposition]\label{w26:prop:fixed_moving}
Assume that \(g\in\Sp(V)\) has order prime to \(p\). Then
\[
V=\ker(g-I)\perpbig\im(g-I).
\]
The restriction of the symplectic form to \(\im(g-I)\) is nondegenerate, and \(g-I\) is invertible on that moving summand.
\end{proposition}

\begin{proof}
The order hypothesis makes \(g\) semisimple, so
\[
V=\ker(g-I)\oplus\im(g-I).
\]
If \(x\in\ker(g-I)\) and \(y=(g-I)z\), then
\[
b(x,y)=b(x,gz)-b(x,z)=b(g^{-1}x,z)-b(x,z)=0.
\]
Thus the two summands are orthogonal. Nondegeneracy on each summand follows from nondegeneracy on \(V\). The last statement is immediate from the direct sum decomposition.
\end{proof}

\begin{definition}[Moving phase]\label{w26:def:moving_phase}
Under the hypotheses of \cref{w26:prop:fixed_moving}, define
\[
\Phi_p^{\mathrm{mov}}(g,V)
=
\Phi_p\left(g|_{\im(g-I)},\im(g-I)\right).
\]
\end{definition}

\begin{proposition}[Hyperbolic phase formula]\label{w26:prop:hyperbolic_phase}
Let \(U\) be a finite dimensional \(\FF_p\) space, let \(a\in\GL(U)\) have no eigenvalue one, and let \(g\) act on
\[
H(U)=U\oplus U^*
\]
by
\[
g=(a,(a^{-1})^*).
\]
Then
\[
\boxed{
\Phi_p(g,H(U))
=
\left(\frac{\det a}{p}\right).
}
\]
\end{proposition}

\begin{proof}
Put \(d=\dim U\). We have
\[
\det\bigl((a^{-1})^*-I\bigr)
=
(-1)^d(\det a)^{-1}\det(a-I).
\]
Hence
\[
\det(g-I)
=
(-1)^d(\det a)^{-1}\det(a-I)^2.
\]
Multiplying its quadratic character by the normalization factor \((\frac{-1}{p})^d\) cancels the sign and the square. Since a quadratic character equals its inverse, the result is \((\frac{\det a}{p})\).
\end{proof}

\begin{corollary}[Phase only bridge test]\label{w26:cor:phase_only_test}
Two odd characteristic moving packets have the same normalized phase whenever their moving half dimensions agree and the determinants of \(g-I\) lie in the same square class.
\end{corollary}

\begin{proof}
Apply the definition of \(\Phi_p\).
\end{proof}

\begin{figure}[t]
\centering
\KMchaptergraphic[width=.88\textwidth]{12_odd_phase_blocks.pdf}
\caption{Odd finite Weil phases multiply across orthogonal atomic blocks.}
\label{w26:fig:oddphase}
\end{figure}

\begin{remark}\label{w26:rem:fixed_space}
When \(g\) has fixed vectors, one first separates the fixed part and applies the formula to the moving quotient. Additional normalization data may enter the full trace on the fixed part.
\end{remark}

\section{Dyadic quadratic refinements}\label{w26:sec:dyadic}

Let \((V,b)\) be a symplectic vector space over \(\FF_2\). The alternating form alone is not enough to determine the finite phase.

\begin{definition}[Quadratic refinement]\label{w26:def:quadratic_refinement}
A quadratic refinement of \(b\) is a map
\[
q:V\to\FF_2
\]
satisfying
\[
q(x+y)-q(x)-q(y)=b(x,y).
\]
\end{definition}

\begin{proposition}[Affine space of refinements]\label{w26:prop:refinement_affine}
If one quadratic refinement exists, then the set of all quadratic refinements is an affine space over \(V^*\).
\end{proposition}

\begin{proof}
The difference of two refinements has zero polar form, so it is additive and hence linear over \(\FF_2\). Conversely, adding a linear form does not change the polar form.
\end{proof}

\begin{definition}[Arf invariant]\label{w26:def:arf}
Choose a symplectic basis \((e_i,f_i)_{i=1}^{r}\). Define
\[
\Arf(q)
=
\sum_{i=1}^{r}q(e_i)q(f_i)
\in\FF_2.
\]
\end{definition}

\begin{standardfact}[Arf invariance and classification]\label{w26:fact:arf_classification}
The value in \cref{w26:def:arf} is independent of the symplectic basis. Two nondegenerate quadratic refinements of one finite symplectic space are isometric exactly when their Arf invariants agree.
\end{standardfact}

This is the classical classification of nonsingular quadratic forms over \(\FF_2\) \cite{w26:MilnorHusemoller1973}.

\begin{theorem}[Dyadic Gauss sign]\label{w26:thm:arf_gauss}
Let \(\dim V=2r\), and let \(q\) be nondegenerate. Then
\[
\boxed{
\sum_{x\in V}(-1)^{q(x)}
=
(-1)^{\Arf(q)}2^r.
}
\]
\end{theorem}

\begin{proof}
Orthogonally decompose \((V,q)\) into two dimensional nonsingular planes. On a plane with Arf invariant zero, the four values of \((-1)^q\) sum to \(2\). On a plane with Arf invariant one, they sum to \(-2\). The total sum is the product of the plane sums. The parity of the number of anisotropic planes is the Arf invariant.
\end{proof}

\begin{corollary}[Orthogonal dyadic multiplicativity]\label{w26:cor:arf_multiplicative}
For an orthogonal sum
\[
(V,q)=(V_1,q_1)\perpbig(V_2,q_2),
\]
we have
\[
\Arf(q)=\Arf(q_1)+\Arf(q_2)
\]
and the normalized Gauss sign is the product of the two normalized signs.
\end{corollary}

\begin{proof}
Take symplectic bases of the two summands and concatenate them. The Gauss sum factors as a product over the Cartesian decomposition.
\end{proof}

\begin{proposition}[The form alone does not determine the phase]\label{w26:prop:dyadic_need_q}
On every nonzero symplectic \(\FF_2\) space, there are quadratic refinements of both Arf invariants. Their polar forms agree, but their normalized Gauss signs are opposite.
\end{proposition}

\begin{proof}
On a symplectic plane, the standard hyperbolic refinement has Arf invariant zero. Adding a suitable nonzero linear form produces a refinement with Arf invariant one. Orthogonally adjoining a fixed refinement on the complement gives the two choices in every positive even dimension. The signs differ by \cref{w26:thm:arf_gauss}.
\end{proof}
%
\begin{workednote}{Four signs on a symplectic plane}{2}{2}
Over \(\mathbb F_2\) put \(q_0(x,y)=xy\) and \(q_1(x,y)=xy+x+y\). The extra linear term cancels on polarization, so both forms give \(xy'+x'y\). Read the entries below as signs.
\[
 \begin{array}{c|rrrr|r}
 (x,y)&(0,0)&(1,0)&(0,1)&(1,1)&\text{sum}\\ \hline
 (-1)^{q_0(x,y)}&+1&+1&+1&-1&+2\\
 (-1)^{q_1(x,y)}&+1&-1&-1&-1&-2
 \end{array}
\]
Only the two basis vectors change sign. On that basis the Arf products are \(0\cdot0\) and \(1\cdot1\). Dividing the sums by two gives the opposite phases in Proposition~\ref{w26:prop:dyadic_need_q}.
\end{workednote}

\begin{proposition}[Translation of quadratic refinements]\label{w26:prop:quadratic_translation}
For \(v\in V\), put
\[
q_v(x)=q(x)+b(v,x).
\]
Then
\[
\boxed{
\Arf(q_v)=\Arf(q)+q(v).
}
\]
\end{proposition}

\begin{proof}
Using the quadratic identity,
\[
q_v(x)=q(x+v)+q(v).
\]
Therefore
\[
\sum_x(-1)^{q_v(x)}
=
(-1)^{q(v)}
\sum_x(-1)^{q(x)}.
\]
Compare the signs in \cref{w26:thm:arf_gauss}.
\end{proof}

\begin{theorem}[Number of dyadic refinements]\label{w26:thm:quadratic_counts}
Let \(\dim V=2r\). The number of quadratic refinements with Arf invariant zero is
\[
\boxed{
2^{r-1}(2^r+1),
}
\]
and the number with Arf invariant one is
\[
\boxed{
2^{r-1}(2^r-1).
}
\]
\end{theorem}

\begin{proof}
Every refinement is \(q_v\) for a unique \(v\in V\), because \(b\) identifies \(V\) with \(V^*\). By \cref{w26:prop:quadratic_translation}, the Arf invariant changes according to \(q(v)\). Let \(Z\) and \(O\) be the numbers of zeros and ones of \(q\). Then
\[
Z+O=2^{2r}
\]
and \cref{w26:thm:arf_gauss} gives
\[
Z-O=(-1)^{\Arf(q)}2^r.
\]
Solving gives the two displayed numbers, with their roles exchanged when the starting refinement has Arf invariant one. Since translation runs through every refinement, the final counts are independent of the starting choice.
\end{proof}

\begin{figure}[t]
\centering
%
\begin{tikzpicture}[x=1cm,y=1cm,
  every node/.style={align=center,font=\rmfamily\small,text=ink},
  tile/.style={fill=KMvizsea!8,draw=KMvizsea!72,line width=.5pt,inner sep=5pt,minimum height=10mm},
  title/.style={font=\rmfamily\itshape\small,text=KMvizsea},
  note/.style={text=muted,font=\rmfamily\footnotesize},
  arr/.style={draw=KMvizsea,line width=.75pt,-{Stealth[length=1.8mm]},shorten <=2pt,shorten >=2pt}]
\node[title] at (0,1.26) {A symplectic space of dimension \(2r\)};
\node[tile,text width=4.22cm,minimum height=1.95cm] (a0) at (-5.300,0) {Alternating form\\\(b\) over \(\FF_2\)};
\node[tile,text width=4.22cm,minimum height=1.95cm] (a1) at (0.000,0) {Choose a refinement\\\(q(x+y)-q(x)-q(y)\)\\\(=b(x,y)\)};
\draw[arr] (a0)--(a1);
\node[tile,text width=4.22cm,minimum height=1.95cm] (a2) at (5.300,0) {Gauss sign\\\((-1)^{\Arf(q)}\)};
\draw[arr] (a1)--(a2);
\node[note] at (0,-1.76) {\(\displaystyle\sum_x(-1)^{q(x)}=(-1)^{\Arf(q)}2^r\)};
\end{tikzpicture}
\caption{At residue characteristic two, the quadratic refinement and its Arf invariant carry phase information not contained in the alternating form.}
\label{w26:fig:dyadic}
\end{figure}

\clearpage
\section{Matrix holonomy and finite gluing}\label{w26:sec:holonomy}

Let \(\Gamma\) be a connected finite graph. At every vertex \(v\), place finite-dimensional complex vector spaces \(V_v\) and \(W_v\) of the same dimension. For every oriented edge \(e:u\to v\), let
\[
A_e:V_u\longrightarrow V_v,
\qquad
B_e:W_u\longrightarrow W_v
\]
be invertible. The reversed edge carries the inverse map.

\begin{definition}[Path transport]\label{w26:def:path_transport}
For an oriented path
\[
\gamma=(v_0\to v_1\to\cdots\to v_m),
\]
define
\[
A_\gamma=A_{v_m v_{m-1}}\cdots A_{v_1v_0},
\qquad
B_\gamma=B_{v_m v_{m-1}}\cdots B_{v_1v_0}.
\]
For a loop based at \(r\), these are the based holonomies.
\end{definition}

\begin{theorem}[Matrix holonomy criterion]\label{w26:thm:matrix_holonomy}
Fix a root \(r\) and an isomorphism
\[
U_r:V_r\longrightarrow W_r.
\]
The following conditions are equivalent.

\begin{enumerate}
\item There are isomorphisms \(U_v:V_v\to W_v\), with the declared \(U_r\), such that
\[
U_vA_e=B_eU_u
\]
for every edge \(e:u\to v\).
\item For one fundamental cycle basis based at \(r\),
\[
U_rA_\gamma=B_\gamma U_r.
\]
\item The same identity holds for every based loop \(\gamma\).
\end{enumerate}
\end{theorem}

\begin{proof}
If the vertex maps exist, multiply the edge equations around a loop. Every intermediate vertex map cancels, giving condition three. Condition three implies condition two.

Conversely, choose a spanning tree. Starting from \(U_r\), define \(U_v\) by transport along the unique tree path from \(r\) to \(v\). The edge equations hold on every tree edge by construction. Every non tree edge closes one fundamental cycle. The edge equation on that edge is equivalent to the root holonomy identity for its fundamental cycle. Condition two therefore gives all remaining edge equations.
\end{proof}
%
\begin{workednote}{Why the map at the root matters}{2}{3}
Take a triangle with two-dimensional spaces and identity maps on the two tree edges for both systems. Orient the last edge to close the cycle. Let its maps be
\[
 A=\begin{pmatrix}2&0\\0&3\end{pmatrix},\qquad
 B=\begin{pmatrix}3&0\\0&2\end{pmatrix},\qquad
 S=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
The tree forces every vertex map to equal \(U_r\). With \(U_r=I\), the last equation fails because \(A\ne B\). With \(U_r=S\), it holds because \(SA=BS\). Theorem~\ref{w26:thm:matrix_holonomy} tests a prescribed root map. Its corollary lets us choose one.
\end{workednote}

\begin{corollary}[Unbased gauge classification]\label{w26:cor:unbased_holonomy}
There exists some family of vertex isomorphisms if and only if the two holonomy representations
\[
\pi_1(\Gamma,r)\longrightarrow\GL(V_r),
\qquad
\pi_1(\Gamma,r)\longrightarrow\GL(W_r)
\]
are conjugate.
\end{corollary}

\begin{proof}
Apply \cref{w26:thm:matrix_holonomy} and allow \(U_r\) to vary.
\end{proof}

\begin{corollary}[Scalar and projective gluing]\label{w26:cor:scalar_holonomy}
If every based loop acts by a scalar, finite gluing is equivalent to equality of the scalar holonomies on a fundamental cycle basis. The number of independent tests is
\[
\boxed{
\abs E-\abs V+1.
}
\]
\end{corollary}

\begin{proof}
A connected graph has a spanning tree with \(\abs V-1\) edges. Every remaining edge gives one fundamental cycle. In the scalar case, conjugacy has no effect.
\end{proof}

\begin{proposition}[Projective cocycle form]\label{w26:prop:projective_holonomy}
Suppose the edge maps are defined only up to scalar, in the setting where all based holonomies of both systems are scalar. Choose representatives. The ratio of the two scalar holonomies on each loop is unchanged by vertex rescaling. It defines a character of the first homology group when the scalar transport is abelian.
\end{proposition}

\begin{proof}
A vertex rescaling appears once with positive exponent and once with negative exponent around a closed path, so it cancels. Multiplication of loops multiplies the scalar ratios. In the abelian case, the ratio factors through the abelianization of the fundamental group, which is the first homology group.
\end{proof}

\begin{proposition}[Exact edge residual from cycle defect]\label{w26:prop:holonomy_residual}
Fix a spanning tree and construct the vertex maps by tree transport from \(U_r\). Let \(e:u\to v\) be a non tree edge. Let \(p_u\) and \(p_v\) be the tree paths from the root to \(u\) and \(v\). Define the fundamental cycle defect
\[
D_e
=
U_rA_{p_v}^{-1}A_eA_{p_u}
-
B_{p_v}^{-1}B_eB_{p_u}U_r.
\]
Then the edge residual is exactly
\[
\boxed{
U_vA_e-B_eU_u
=
B_{p_v}D_eA_{p_u}^{-1}.
}
\]
\end{proposition}

\begin{proof}
Substitute
\[
U_u=B_{p_u}U_rA_{p_u}^{-1},
\qquad
U_v=B_{p_v}U_rA_{p_v}^{-1}
\]
into the left side and factor \(B_{p_v}\) on the left and \(A_{p_u}^{-1}\) on the right.
\end{proof}

\begin{corollary}[Quantitative finite gluing]\label{w26:cor:quantitative_holonomy}
With the notation of \cref{w26:prop:holonomy_residual},
\[
\norm{U_vA_e-B_eU_u}
\leq
\norm{B_{p_v}}\norm{D_e}\norm{A_{p_u}^{-1}}.
\]
Thus small fundamental cycle defects give small non tree edge residuals whenever the tree transports are uniformly conditioned.
\end{corollary}

\begin{proof}
Take operator norms in the exact identity.
\end{proof}

\begin{figure}[t]
\centering
\KMchaptergraphic[width=.72\textwidth]{14_matrix_holonomy.pdf}
\caption{A spanning tree fixes the vertex gauges. The non tree edges test the remaining cycle holonomies.}
\label{w26:fig:holonomy}
\end{figure}

\begin{remark}\label{w26:rem:holonomy_boundary}
The theorem is an exact finite gluing result. It assumes that the packet spaces and edge transports have already been constructed on both sides.
\end{remark}

\section{Breakwise assembly}\label{w26:sec:breakwise}

Wild inertia carries an upper ramification filtration. In favorable settings, a wild atom separates into finitely many break pieces. We state the finite algebra needed once such pieces are intrinsic.

\begin{definition}[Orthogonal break decomposition]\label{w26:def:break_decomposition}
An orthogonal break decomposition is a symplectic direct sum
\[
V=\perpbig_{s\in S}V_s
\]
that is preserved by the declared tame stabilizer. Each \(V_s\) is the finite symplectic packet assigned to one break.
\end{definition}

\begin{proposition}[Heisenberg tensor factorization]\label{w26:prop:heisenberg_tensor}
Fix compatible central characters. The irreducible Heisenberg representation of an orthogonal sum is the tensor product of the irreducible Heisenberg representations of its summands:
\[
\boxed{
\omega_V
\cong
\bigotimes_{s\in S}\omega_{V_s}.
}
\]
\end{proposition}

\begin{proof}
The Heisenberg group of an orthogonal sum is the central product of the Heisenberg groups of the summands. The tensor product representation has the declared central character and has dimension
\[
\prod_s\sqrt{\abs{V_s}}
=
\sqrt{\abs V}.
\]
It is irreducible by the finite Stone von Neumann theorem, so it is the required representation.
\end{proof}

\begin{corollary}[Breakwise phase product]\label{w26:cor:break_phase}
In odd residue characteristic, let \(g\in\Sp(V)\) preserve every break packet and suppose its restriction to \(M=\im(g-I)\) is fixed point free. Put \(g_s=g|_{V_s}\) and \(M_s=\im(g_s-I)\). The moving restrictions are symplectic, and
\[
\boxed{
\Phi_p(g|_M,M)
=
\prod_{s\in S}\Phi_p(g_s|_{M_s},M_s).
}
\]
In residue characteristic two, the analogous normalized Gauss sign is the product of the signs determined by the breakwise quadratic refinements.
\end{corollary}

\begin{proof}
The invariant orthogonal decomposition gives \(M=\mathop{\perp}\limits_{s\in S}M_s\). Symplectic invariance gives \(M^\perp=\ker(g-I)\). Fixed point freeness on \(M\) therefore makes the restricted form nondegenerate on \(M\) and on each \(M_s\). Each restriction of \(g_s-I\) to \(M_s\) is invertible, so \cref{w26:prop:odd_multiplicativity} applies to the moving spaces. A zero moving space contributes one. In characteristic two, apply \cref{w26:cor:arf_multiplicative}.
\end{proof}

\begin{theorem}[Breakwise restricted bridge]\label{w26:thm:breakwise_bridge}
Suppose every break has a restricted bridge datum, the symplectic isometries are compatible with the stabilizer action, and the scalar phases agree on a generating set of the stabilizer. Then the tensor product of the breakwise Heisenberg intertwiners gives a bridge for the full finite envelope. Any remaining gluing obstruction is exactly the matrix holonomy obstruction of \cref{w26:thm:matrix_holonomy}.
\end{theorem}

\begin{proof}
Tensor the breakwise Heisenberg intertwiners from \cref{w26:thm:restricted_bridge}. Phase agreement makes the tensor map equivariant on the chosen stabilizer generators. The breakwise direct sum and tensor factorization make the local comparisons compatible. If the packets are arranged over a transport graph, the only remaining condition is consistency of the local maps around cycles, which is exactly the holonomy criterion.
\end{proof}

\begin{figure}[t]
\centering
\KMchaptergraphic[width=.9\textwidth]{15_breakwise_decomposition.pdf}
\caption{Orthogonal break packets produce tensor factors of the finite Heisenberg representation.}
\label{w26:fig:breakwise}
\end{figure}

\section{Local factor tests and the remaining bridge}\label{w26:sec:boundary}

Local class field theory identifies one-dimensional Weil characters with characters of \(K^{\times}\) \cite{w26:Serre1967,w26:Tate1979}. The tame induction theorem extends this explicit picture to higher dimensional tame atoms. The local polynomial and conductor calculations in \cref{w26:prop:tame_local_polynomial,w26:prop:tame_conductor} therefore give explicit finite invariants for the declared tame packets. Finite Gauss sums give the residue field phase. The full local factor, however, also includes ramification depth, Haar measure normalization, the additive character conductor, and wild interaction data.

\Needspace{13\baselineskip}
\begin{proposition}[Finite tame comparison package]\label{w26:prop:tame_package}
For a tame induced atom, the following data are determined by its packet coordinates:

\begin{enumerate}
\item the dimension and inertia orbit
\item the Frobenius cycle polynomial
\item the Artin conductor
\item the local polynomial
\item the tensor refinement into interaction packets
\item the finite Gauss sum of each declared residue character, with unit-modulus phase normalization when that character is nontrivial.
\end{enumerate}
\end{proposition}

\begin{proof}
The dimension and orbit follow from \cref{w26:thm:tame_induction}. The cycle polynomial is \cref{w26:prop:frobenius_cycle}. For rank greater than one, the conductor is \cref{w26:prop:tame_conductor}. In rank one, the Swan conductor is zero, and the Artin conductor is zero for trivial inertia and one otherwise, by the formula \(\operatorname{Art}=\dim V-\dim V^{I_K}+\operatorname{Sw}\). The local polynomial is \cref{w26:prop:tame_local_polynomial}. Tensor refinement is \cref{w26:thm:gcd_lcm}. The Gauss sum is its defining finite sum; for a nontrivial multiplicative character its unit phase is \cref{w26:def:gauss_phase}. For the trivial character and a nontrivial additive character \(\psi\), the sum is \(G(1,\psi)=-1\), because the sum of \(\psi\) over the whole field is zero.
\end{proof}

\subsection{Arithmetic realization and the conditional comparison}

Fix the paper's reciprocity, additive-character, local-factor, and phase
normalizations. Let \(\mathcal A\) be the declared class of irreducible wild
Weil atoms under consideration. For \(\rho\in\mathcal A\), the supplied
assembled finite datum \(d_\rho\) consists of the following inputs,
historically denoted H1--H4:
\begin{enumerate}
\item an intrinsic finite break decomposition on the Galois side;
\item the declared equivariant symplectic bridges to the supplied breakwise
type-side quotients;
\item compatible odd or dyadic central-extension and phase data on every
break, including every prescribed finite marking;
\item a compatible transport system with vanishing matrix holonomy
obstruction.
\end{enumerate}
These are finite comparison inputs. Supplying separate breakwise target
types does not itself supply one common arithmetic candidate. If a common
candidate is already supplied, that is a stronger restricted hypothesis.

An \emph{arithmetic realization witness}
\(\mathcal R(d_\rho,\pi)\) consists of actual arithmetic inducing data
for an admissible supercuspidal \(\pi\), together with explicit
comparison and recovery maps carrying the prescribed assembled finite
packet. The maps preserve its declared stabilizer action, all character values
explicitly included in the supplied datum, central-extension and phase
data, and compatible transports.
Recovery returns that same \(\pi\), with its fixed central character and
noncompact completion. An enlarged actual inducing carrier is permitted;
the whole packet is not required to be the original maximal-simple-type
quotient. Any stronger native-marking or numerical-layer requirement is
part of the declared datum and must be verified separately.

\begingroup
\renewcommand{\theconjecture}{66}
\begin{conjecture}[Arithmetic packet realization]
\label{w26:conj:arithmetic_realization}\label{w26:thm:conditional_atomic}
For every \(\rho\in\mathcal A\) with its supplied H1--H4 assembled
finite datum \(d_\rho\), there exists an actual admissible supercuspidal
representation \(\pi\) of \(\GL_{\dim\rho}(K)\) and an arithmetic
realization witness \(\mathcal R(d_\rho,\pi)\).
\end{conjecture}
\endgroup

\noindent This is the realization problem isolated from historical
Theorem 16.2 and original proof obligation 66 (row 95 of the historical
all-records register). It asks for one witness for each
admitted source, rather than for success of every proposed host or every
noncompact completion. No proof of the unrestricted statement is claimed.

\begin{proposition}[Comparison of one realized candidate]
\label{w26:prop:realized_candidate_comparison}
Let \(\rho\in\mathcal A\), and let \(\pi\) be one actual admissible
supercuspidal representation of \(\GL_{\dim\rho}(K)\) with
\(\mathcal R(d_\rho,\pi)\). Suppose H5 holds for this same \(\pi\):
its required pair local factors equal those prescribed for \(\rho\)
on the stipulated characterizing family of twists, with the fixed
normalizations. Assume the stated local-factor characterization applies
to that family and class. Then \(\pi\) is isomorphic to the representation
assigned to \(\rho\) by the established local Langlands correspondence.
\end{proposition}

\begin{proof}
H5 identifies the tested local factors for this actual candidate. The
applicable local-factor characterization identifies its isomorphism
class with the established correspondence \cite{w26:Henniart1993}. The
realization witness ensures that it is this same candidate which carries
the prescribed assembled packet. No existence conclusion is inferred
from the finite gluing conditions alone.
\end{proof}

\begin{remark}\label{w26:rem:conditional_not_proof}
H5 remains a conditional premise about the same fixed candidate. It is
not a formal consequence of the finite symplectic bridge, conductor
profiles, or a choice of noncompact root. This proposition adds no
unconditional pair-factor obligation to the construction conjecture.
\end{remark}

\subsection{Exact open boundary}

The following issues delimit the unrestricted program. The first four construct and normalize the finite inputs for broader source classes. Conjecture 66 asks for arithmetic realization once H1--H4 are supplied. The fifth is the independent route to replacing the retained conditional H5 input.

\begin{enumerate}
\item Construct a choice free finite symplectic envelope from an arbitrary irreducible wild inertia atom, with its ramification filtration and tame stabilizer action.
\item Prove a canonical equivariant symplectic isometry from that envelope to the type side quotient \(J_\theta^1/H_\theta^1\).
\item Recover the canonical beta extension phase in every break, including the required dyadic quadratic refinement.
\item Prove matrix holonomy compatibility for the resulting packet transport system.
\item Compare the full family of pair \(L\), epsilon, and gamma factors without invoking the established correspondence.
\end{enumerate}

\begin{figure}[t]
\centering
%
\begin{tikzpicture}[x=1cm,y=1cm,
  every node/.style={align=center,font=\rmfamily\small,text=ink},
  tile/.style={fill=KMvizsea!8,draw=KMvizsea!72,line width=.5pt,inner sep=5pt,minimum height=10mm},
  title/.style={font=\rmfamily\itshape\small,text=KMvizsea},
  note/.style={text=muted,font=\rmfamily\footnotesize},
  arr/.style={draw=KMvizsea,line width=.75pt,-{Stealth[length=1.8mm]},shorten <=2pt,shorten >=2pt}]
\node[title] at (-3.9,.8) {Finite or restricted constructions};
\node[fill=KMvizsea!8,minimum height=7.8mm,text width=7.15cm] at (-3.9,-0.0) {Tame Frobenius packets};
\node[fill=KMvizsea!8,minimum height=7.8mm,text width=7.15cm] at (-3.9,-0.94) {The one break envelope in the stated case};
\node[fill=KMvizsea!8,minimum height=7.8mm,text width=7.15cm] at (-3.9,-1.88) {A bridge given an equivariant isometry};
\node[fill=KMvizsea!8,minimum height=7.8mm,text width=7.15cm] at (-3.9,-2.82) {Phase comparison under the stated conditions};
\node[title] at (3.9,.8) {Further obligations in general};
\node[fill=black!4,minimum height=7.8mm,text width=7.15cm] at (3.9,-0.0) {Canonical envelopes and identifications};
\node[fill=black!4,minimum height=7.8mm,text width=7.15cm] at (3.9,-0.94) {Compatible assembly across all breaks};
\node[fill=black!4,minimum height=7.8mm,text width=7.15cm] at (3.9,-1.88) {An arithmetic witness for each admitted source};
\node[fill=black!4,minimum height=7.8mm,text width=7.15cm] at (3.9,-2.82) {Comparison of all pair local factors};
\end{tikzpicture}
\caption{The proved finite layers and the remaining independent local correspondence steps.}
\label{w26:fig:boundary}
\end{figure}

The first item is a construction problem. The second is a comparison problem. The third is a normalization problem. The fourth is a descent problem. The fifth concerns proving the local factor premise needed for identification. Conjecture 66 does not assert this fifth step. None is replaced by a larger finite computation.

\section{Examples and finite certificates}\label{w26:sec:examples}

We first follow a Frobenius orbit, count the tensor packets and compute the ranks in two finite representation models. The next two examples show how a sign or a cycle can obstruct recovery. We then recover the finite part of a binary character from two unit tests. The general theorems have separate proofs.

\begin{example}[A degree four tame orbit]\label{w26:ex:tame_four_again}
Over \(\FF_2\), the exponent orbit
\[
1\longmapsto2\longmapsto4\longmapsto8\longmapsto1
\]
has length four. It therefore gives a tame atom induced from the unramified extension of degree four. The Frobenius transfer has one four cycle, and the number of regular degree four orbits is three by \cref{w26:prop:mobius_count}.
\end{example}

\begin{example}[Tensor packets of lengths four and six]\label{w26:ex:tensor_46}
For \(n=4\) and \(m=6\),
\[
\gcd(4,6)=2,
\qquad
\lcm(4,6)=12.
\]
The tensor product splits into two interaction packets of depth twelve. Their total dimension is \(2\cdot12=24\), equal to the product \(4\cdot6\).
\end{example}

\begin{example}[Rank one Heisenberg group]\label{w26:ex:heisenberg_rank_one}
Take \(V=\FF_3^2\). The Heisenberg group has order \(3^3=27\), and its irreducible representation with a fixed nontrivial central character has dimension three. The trace vanishes on every noncentral element. Averaging the translation subgroup gives a rank one projector.
\end{example}

\begin{example}[Nondegenerate twisted algebra]\label{w26:ex:twisted_plane}
Let \(A=\FF_p^2\) with its standard alternating form. A cocycle with that commutator form gives
\[
\CC^c[A]\cong M_p(\CC).
\]
The unique irreducible projective representation has dimension \(p\).
\end{example}

\begin{example}[Dyadic phase ambiguity]\label{w26:ex:dyadic_plane}
On a symplectic plane over \(\FF_2\), choose refinements \(q_0\) and \(q_1\) with Arf invariants zero and one. Their polar forms are the same, while
\[
\sum_x(-1)^{q_0(x)}=2,
\qquad
\sum_x(-1)^{q_1(x)}=-2.
\]
Thus the alternating packet alone cannot select the dyadic sign.
\end{example}

\begin{example}[One cycle gluing obstruction]\label{w26:ex:one_cycle}
Let a connected graph have one non tree edge. Tree transport determines every vertex map from one root map. The final edge equation holds exactly when the two holonomies around the unique fundamental cycle intertwine. Changing the scalar on that edge changes the cycle holonomy and produces a genuine obstruction.
\end{example}

\subsection*{A binary character calculation at conductor four}
\noindent
Which tests determine an actual twisting character? Here is a case where
we can exhibit the field, the action and a minimal pair of unit tests.
Write \(F=\mathbf F_2((t))\), \(\mathcal O=\mathbf F_2[[t]]\) and
\(U^j=1+t^j\mathcal O\) for \(j\ge1\). Let \(v(t)=1\).
Put \(C(X)=X^2+tX\), with \(C^j\) denoting composition and \(C^0(X)=X\).
Choose \(d\) satisfying \(C^3(d)=t\) and put \(L=F(d)\).

\medskip\noindent
\textbf{Character recognition.}
There is a surjective homomorphism
\(s:F^\times\longrightarrow\operatorname{Gal}(L/F)\)
specified by \(s(t)=1\) and, for \(u=1+\sum_{j\ge1}u_jt^j\),
\[
   s(u)d=d+u_1 C(d)+u_2 C^2(d)+u_3 C^3(d).
\]
Its kernel is \(t^{\mathbf Z}U^4\).
Every complex character \(\gamma\) trivial on \(U^4\) has a unique expression
\[
  \gamma(x)=z^{v(x)}\eta(s(x)),\qquad
  z\in\mathbf C^\times,\quad
  \eta\in\operatorname{Hom}(\operatorname{Gal}(L/F),\mathbf C^\times).
\]
The two values at \(a=(1+t)(1+t^3)\) and \(b=1+t^3\) determine the
finite character. No one unit suffices for all eight possibilities.
Exactly four of the eight have conductor exponent four, characterized by
\(\gamma(b)=-1\).

\begin{proof}
Modulo \(t\), \(C^3(X)-t\) is \(X^8\). Its constant term is \(-t\),
so Eisenstein's criterion gives degree eight. Also \(C^4(d)=C(t)=0\).
The elements \(d,C(d),C^2(d),C^3(d)\) are linearly independent over
\(\mathbf F_2\). Indeed, if the first nonzero coefficient in a relation
has index \(j\), application of \(C^{3-j}\) gives \(t=0\).
By additivity the eight displayed images of \(d\) are distinct roots in
\(L\). They give all the automorphisms. Composition multiplies the
polynomials \(1+u_1T+u_2T^2+u_3T^3\) modulo \(T^4\), because \(T\)
acts as \(C\) and \(C^4(d)=0\). This proves the homomorphism and kernel
assertions on units. The unique expression \(x=t^{v(x)}u\) extends
the action to \(F^\times\).

Now \(z=\gamma(t)\). The quotient of \(\gamma(x)\) by \(z^{v(x)}\)
is trivial on the kernel of \(s\), so descends uniquely along \(s\).
Conversely every such expression is trivial on \(U^4\).
Modulo \(U^4\), \(a^2=1+t^2\), \(a^4=b^2=1\), and \(b\) is neither
\(1\) nor \(a^2\). Thus the two cyclic subgroups give the direct
product of orders four and two. Their character values can be chosen
independently. A single unit admits at most four distinct values,
whereas the pair admits eight. Finally \(b\) generates \(U^3/U^4\),
so nontriviality there is exactly the asserted sign condition.
\end{proof}

\noindent
For the full field character the three evaluations at \(t,a,b\) are
optimal, even if one allows arbitrary test elements of \(F^\times\).
Indeed there are eight characters for which the three values independently
lie in \(\{1,-1\}\). Each of these characters takes only sign values on the
entire field group. Two evaluations can therefore give at most four readings
on this subfamily. On the smaller set of characters of exact conductor
four with \(z\) fixed, the value at \(a\) alone suffices.

\noindent
This example separates two choices which matter in the comparison.
For a fixed marking character \(\nu\) of conductor exponent nine,
put \(\alpha=\nu^{-1}\gamma\). Then \(\nu\alpha=\gamma\), and
\(\alpha\) still has conductor exponent nine since it agrees with
\(\nu^{-1}\) on \(U^8\). Varying \(z\) leaves the two unit tests unchanged.
Thus a comparison on the same marked candidate must also track the
unramified value. The finite calculation supplies no equality of normalized
Weil and automorphic factors by itself. The octic field here serves the
character calculation. The inducing towers in \hyperlink{work44}{Chapter 44}
address a separate rank-eight comparison.

\section{Scope of the finite reconstruction}\label{w26:sec:scope}

The article proves the following statements under their displayed hypotheses.

\begin{enumerate}
\item Tame irreducible Weil atoms are transitive Frobenius packets induced from unramified extensions.
\item Regular tame packets have the stated Möbius count.
\item Finite cuspidal blocks have exact primitive central projectors.
\item Tame tensor products satisfy the greatest common divisor and least common multiple packet formula.
\item Tame local polynomials, conductors, and finite Gauss phases are explicit.
\item Nondegenerate scalar projective commutators give full matrix twisted group algebras and unique finite Heisenberg representations.
\item A declared one break Clifford datum has a choice independent radical free symplectic envelope.
\item An equivariant symplectic isometry gives a Heisenberg bridge unique up to scalar.
\item One generator phase removes the scalar discrepancy for a cyclic stabilizer.
\item Odd finite Weil phases and dyadic Arf signs are multiplicative across orthogonal break packets.
\item Matrix holonomy on a fundamental cycle basis is the exact finite gluing obstruction.
\end{enumerate}

The article does not independently prove the local Langlands correspondence, simple character theory, the canonical beta extension, or universal wild companion existence. It does not construct the Galois to type symplectic isometry for an arbitrary wild atom. It does not compare all pair local factors in the wild case.

\KMturn
\section{Restricted arithmetic realization theorems}
\label{w26:sec:arithmetic_progress}

The later constructions provide actual arithmetic candidates and exact
finite packet recovery in substantial restricted families. They do not
establish \cref{w26:conj:arithmetic_realization} for every admitted source.
We give the proofs in the appendices. We retain the original manuscripts
in the research archive. In these
appendices \(F\) denotes the base local field, while \(K=F[\beta]\)
denotes a parameter field; these are local notation conventions.
All references to ``claim 66'' in the retained notes mean the general
endpoint now isolated as Conjecture 66.

\subsection{The odd-prime trace-zero construction}

\begin{theorem}[Restricted odd-prime arithmetic realization]
\label{w26:thm:odd_arithmetic}
Let \(p\) be an odd prime, \(F=\FF_p((t))\), fix \(d\ge1\), and let
\[
0<h_1<\cdots<h_d,\qquad p\nmid h_i,
\qquad q_i=(p+1)h_i,\qquad N=p^d.
\]
There is an explicit maximal simple stratum in \(M_N(F)\) with totally
ramified full-degree parameter field, a literal defining sequence of
degrees \(p,p^2,\ldots,p^d\), and levels
\(n_j=p^{d-j}q_{d-j+1}\). Every native parameter and consecutive
correction has trace zero over its recursive base field.
The stratum admits a full simple character trivial on \(U_F^1\).
Its fixed canonical beta extension can be completed to an actual
irreducible admissible supercuspidal \(\pi\) with any prescribed smooth
central quasicharacter trivial on \(U_F^1\), when its completion choices
are free or already compatible.

Assume actually supplied labeled full-character extensions with whole
two-dimensional symplectic quotients whose balanced complex-scalar
central product has \(d\) planes, one vertex, and trivial stabilizer.
Then the same \(\pi\) admits a full scalar-pushout realization of that
packet and exact recovery of its unchanged inducing representation.
The prescribed central character must lie in the covered tame class.
No literal embedding of the old matrix groups, canonical native marking,
or prescribed numerical host-depth placement is inferred.
\end{theorem}

\begin{proof}
The explicit Artin--Schreier recursion and its normalized filtered lift
construct the maximal parameter and literal defining sequence; see
\cref{w26:app:odd_tower}. Its trace transport identity makes every native
trace zero, rather than relying on amplification by \(p\). Native-rank
full-character construction, full beta-determinant transfer, trace-zero
correction, and maximal-field character extension give the scalar
triviality and central completion; see \cref{w26:app:odd_character}.
The actual leading symplectic layer has dimension
\((p-1)p^{d-1}\ge2d\) and survives every later approximation
(\cref{w26:app:odd_capacity}). A labeled symplectic embedding gives a
center-fixing full scalar-pushout isomorphism. Finite Stone--von Neumann
decomposition separates the source factor from its orthogonal
complement. Maximal-isotropic averaging on the complementary Heisenberg
factor selects a one-dimensional representation line and hence a
source-sized sector. The retained induction/idempotent recovery returns the same
\(\Lambda\) and \(\pi\), as proved in \cref{w26:app:odd_synthesis}.
\end{proof}

For \(p>3\), a native minimal rank-\(p\) type quotient has dimension
\(p-1\), so it is not automatically a plane. The theorem requires
genuinely supplied whole-plane data. Independence of source tensor
factors is also an input. An arbitrary single-factor wild determinant
need not be tame.

Under additional actual-inertia hypotheses, genuine scalar phases on
the entire source carrier are realized by actual central matrices of a
finite cover and descend to the stipulated operators. A direct matrix
homomorphism from the stabilizer itself need not exist; the exact
statement and descent proof are in \cref{w26:app:odd_scalar}.

\subsection{The weighted dyadic construction and enlarged carriers}

\begin{theorem}[Restricted dyadic marked assembly realization]
\label{w26:thm:dyadic_arithmetic}
Let \(F=\FF_2((t))\), fix an additive character of conductor
\(t\OO_F\), fix \(d\ge1\), and let \(h_1<\cdots<h_d\) be positive odd integers.
Put \(q_i=3h_i\), \(N=2^d\), and
\(n_j=2^{d-j}q_{d-j+1}\). The explicit recursive matrix generates a
separable totally ramified degree-\(N\) maximal parameter field,
normalizes the complete lattice chain, and has the literal defining
sequence of degrees \(2,4,\ldots,2^d\). It admits a full simple character
trivial on \(U_F^1\) and an actual supercuspidal completion with any
prescribed central quasicharacter trivial on \(U_F^1\), when the
noncompact completion is free or already compatible.

For actually supplied full marked whole-plane scalar-pushout data with
one vertex, trivial stabilizer, and prescribed source central character
trivial on \(U_F^1\), an arithmetic assembly carrier exists
at every length and recovers the same candidate: inside its original
type for \(d\ge3\), and in explicit enlarged inducing carriers for
\(d=1,2\). Every supplied full character value and transported whole
finite subgroup, lift, square, and phase marking is retained at the
represented marking level. Any central-character kernel already factored
out remains recorded separately; scalar pushout does not recover its
invisible elements. This does
not identify the transported marking with an independently prescribed
canonical native marking.
\end{theorem}

\begin{proof}
The Artin--Schreier filtered lift has native trace one. Consequently
each native correction \(\delta\) satisfies
\[
v_F(\operatorname{tr}\delta)+s\ge1 \quad (s=1),
\]
which makes its additive scalar correction trivial on \(U_F^1\).
The actual field and defining-sequence proof is
\cref{w26:app:dyadic_tower}. Full beta-determinant transfer and character
extension at each new maximal native field prove the full-character
claim, including the odd-critical endpoint
\(2(\lfloor r/2\rfloor+1)-r=1\); see \cref{w26:app:dyadic_character}.
The exact original quotient has dimension \(2^d-2\), which accommodates
the required \(2d\) source dimensions precisely for \(d\ge3\)
(\cref{w26:app:dyadic_capacity}).

At rank two, with \(q=2m+1\), enlarge
\(J=U_K^1U_A^{m+1}\) to \(P=U_K^1U_A^m\). The actual character
ratio \(\lambda=\theta^g/\theta\) for \(g\notin J\) is nontrivial
and sign-valued. With \(H_0=\ker\lambda\), the quotient is
\(P/H_0\simeq\FF_2^2\), and \(\Ind_J^P\theta\) is an
irreducible two-dimensional Heisenberg carrier
(\cref{w26:app:rank2}). At rank four, the actual outer quadratic
centralizer gives \(P=J U_B^m\), \([P:J]=2\), and
\(P/H_0\simeq\FF_2^4\), with carrier \(\Ind_J^P\eta\) of
dimension four (\cref{w26:app:rank4}). The finite scalar center can be
larger than \(\mu_2\); no literal extraspecial quotient is claimed.

At both ranks \(K^\times\) normalizes \(P\). Thus
\(\mathcal N=K^\times J\) is normal of index two in
\(\mathcal M=K^\times P\), and
\[
\Sigma=\Ind_{\mathcal N}^{\mathcal M}\Lambda,
\qquad
\pi\simeq\cInd_{\mathcal M}^{\GL_N(F)}\Sigma.
\]
Induction in stages preserves the full original \(\Lambda\), its
central character, and its noncompact root; see
\cref{w26:app:rank4_stages,w26:app:lowrank_contract}. The full marked
scalar-pushout comparison applies to these actual enlarged pairs as
well as to the original higher-rank types (\cref{w26:app:dyadic_markings}).
The full synthesis and scope are in \cref{w26:app:dyadic_synthesis}.
\end{proof}

The original low-rank maximal-type capacity obstruction remains true.
The new pair is a common arithmetic assembly carrier; it is not renamed
as the original maximal-simple-character pair. For an independently
fixed native quadratic marking, a preassigned embedding must satisfy
\(q_W(f(v))=q_{\rm src}(v)\). At equal capacity, a free embedding
requires equal Arf invariant. Spare capacity for \(d\ge4\) admits
either source Arf type when the embedding is free. Retaining only the
central \(\{\pm1\}\) would erase the distinction between whole marked
finite extensions such as \(D_8\) and \(Q_8\).

\subsection{Scope, numerical invariants, and evidence}

For the same candidates the constructions give
\[
\begin{array}{c|c|c}
 & p\text{ odd} & p=2\\ \hline
\dim_{\FF_p}(J^1/H^1) & p^d-1 & 2^d-2\\
\Swan(\pi)&p^{d-1}(p+1)h_d&3\cdot2^{d-1}h_d
\end{array}
\]
and torsion number one. Here \(\Swan\) denotes the Swan conductor,
and \(a\) below denotes the ordinary pair conductor. An epsilon exponent
for a specified additive character is a different quantity. The separate
progress paper, Sections 22--24, reconciles these conventions and the
actual-order hypotheses. Their self-pair conductor formulas are
\[
\begin{aligned}
a(\pi^\vee\times\pi)
 &=p^{2d}-1+\sum_{i=1}^d(p^{2i}-p^{2i-2})h_i
 &&(p\text{ odd}),\\
a(\pi^\vee\times\pi)
 &=N^2-1+\sum_{i=1}^d3\cdot4^{i-1}h_i
 &&(p=2).
\end{aligned}
\]
These identities do not prove H5, identify an endo-class, or construct
a canonical source-to-host marking. At rank eight, the retained
skipped-degree host has the same displayed numerical profiles as the
full tower and a smaller Heisenberg quotient. The explicit construction,
rather than numerical matching alone, supplies the arithmetic object.

The proofs use the stated Bushnell--Kutzko simple-type theorems
\cite{w26:BushnellKutzko1993} and the retained conductor inputs. Exact source
locations and hypothesis checks are recorded in the component proofs
and accompanying audits. The finite rank-nine and rank-eight runs check
particular matrices, traces, normalized lifts, and filtration grades.
They are bounded checks, not arbitrary-length proofs.

Nontrivial prescribed symplectic stabilizer actions, independently fixed
canonical native markings, arbitrary source/transport diagrams, and any
required numerical layer placement remain outside the restricted results.
The current totally ramified host cannot implement nontrivial
prime-to-\(p\) symplectic actions by the stronger character-preserving
inner-normalizer mechanism; this obstruction is stated precisely in
\cref{w26:app:stabilizer_contract}. That stronger mechanism is not silently
imposed on the original conjecture. H5 remains conditional for the same
fixed candidate.

The original archive for this paper retains the mathematical reviews, computational evidence, and source records underlying the displayed scope.

\par

\par\clearpage
\expandafter\xdef\csname KMbackstate26part\endcsname{\number\value{part}}
\expandafter\xdef\csname KMbackstate26chapter\endcsname{\number\value{chapter}}
\expandafter\xdef\csname KMbackstate26section\endcsname{\number\value{section}}
\expandafter\xdef\csname KMbackstate26subsection\endcsname{\number\value{subsection}}
\expandafter\xdef\csname KMbackstate26subsubsection\endcsname{\number\value{subsubsection}}
\expandafter\xdef\csname KMbackstate26equation\endcsname{\number\value{equation}}
\expandafter\xdef\csname KMbackstate26figure\endcsname{\number\value{figure}}
\expandafter\xdef\csname KMbackstate26table\endcsname{\number\value{table}}
\expandafter\xdef\csname KMbackstate26footnote\endcsname{\number\value{footnote}}
\expandafter\xdef\csname KMbackstate26tocdepth\endcsname{\number\value{tocdepth}}
\expandafter\xdef\csname KMbackstate26secnumdepth\endcsname{\number\value{secnumdepth}}
\expandafter\xdef\csname KMbackstate26theorem\endcsname{\number\value{theorem}}
\KMfinish
\KMstart{27}
\def\KMchap{27}\def\KMguide{kmpart7}\def\KMpart{VII}\def\KMrunning{Patching support and Hecke packets}\def\KMbridge{Once we impose local conditions on a global deformation ring, which points carry Hecke eigensystems? We follow the support of the Hecke module through specialization and test its fiber at each point. The \hyperlink{plate286}{\emph{Visual Supplement}} illustrates this passage on finite modules.}
\def\chaptername{Chapter 27\space\textperiodcentered\space\S}
\KMarticle
\KMreset{corollary}
\KMreset{definition}
\KMreset{example}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{remark}
\KMreset{standardfact}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother

\allowdisplaybreaks
\hyphenpenalty=600
\exhyphenpenalty=350
\tolerance=2600
\emergencystretch=4em

\setlist[enumerate]{topsep=4pt,itemsep=2pt}
\setlist[itemize]{topsep=4pt,itemsep=2pt}

\newtheorem{theorem}{Theorem}[section]
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}
\newtheorem{definition}[definition]{Definition}
\aliascntresetthe{definition}
\newaliascnt{example}{theorem}
\newtheorem{example}[example]{Example}
\aliascntresetthe{example}
\newaliascnt{standardfact}{theorem}
\newtheorem{standardfact}[standardfact]{Standard Fact}
\aliascntresetthe{standardfact}
\theoremstyle{remark}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}

\crefname{theorem}{theorem}{theorems}
\crefname{proposition}{proposition}{propositions}
\crefname{lemma}{lemma}{lemmas}
\crefname{corollary}{corollary}{corollaries}
\crefname{definition}{definition}{definitions}
\crefname{example}{example}{examples}
\crefname{standardfact}{standard fact}{standard facts}
\crefname{remark}{remark}{remarks}

\newcommand{\OO}{\mathcal O}
\newcommand{\FF}{\mathbb F}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\CC}{\mathbb C}
\newcommand{\NN}{\mathbb N}
\newcommand{\EE}{\mathbb E}
\newcommand{\TT}{\mathbb T}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Spf}{\operatorname{Spf}}
\newcommand{\Supp}{\operatorname{Supp}}
\newcommand{\Ann}{\operatorname{Ann}}
\newcommand{\Fitt}{\operatorname{Fitt}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Tor}{\operatorname{Tor}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Frob}{\operatorname{Frob}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\Max}{\operatorname{Max}}
\newcommand{\Perf}{\operatorname{Perf}}
\newcommand{\nil}{\operatorname{Nil}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\length}{\operatorname{length}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\e}{\mathrm e}
\newcommand{\one}{\bm 1}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\abs}[1]{\left\lvert#1\right\rvert}
\newcommand{\calA}{\mathcal A}
\newcommand{\calC}{\mathcal C}
\newcommand{\calD}{\mathcal D}
\newcommand{\calF}{\mathcal F}
\newcommand{\calH}{\mathcal H}
\newcommand{\calM}{\mathcal M}
\newcommand{\calP}{\mathcal P}
\newcommand{\calR}{\mathcal R}
\newcommand{\calS}{\mathcal S}
\newcommand{\calT}{\mathcal T}
\newcommand{\calV}{\mathcal V}
\newcommand{\calW}{\mathcal W}
\newcommand{\frakC}{\mathfrak C}
\newcommand{\frakF}{\mathfrak F}
\newcommand{\frakm}{\mathfrak m}
\newcommand{\frakp}{\mathfrak p}
\newcommand{\fraka}{\mathfrak a}
\newcommand{\wideotimes}{\mathbin{\widehat\otimes}}



\pdfstringdefDisableCommands{\let\unskip\relax}
\hypersetup{
  pdftitle={Patching Support, Hecke Packets, and Conditional Automorphic Completion},
  pdfauthor={Komorebi P.},
  pdfsubject={Global deformation conditions, patching support, Hecke packets, compatible systems, and conditional automorphic realization}
}

%
\makeatletter

\newcommand{\Opening}[1]{\begingroup\par\medskip\noindent{\normalfont\bfseries #1\par}\medskip}
\newcommand{\ReadingPath}[1]{\par\endgroup\Needspace{4\baselineskip}\medskip{\normalfont\small\scshape\color{black}Where to continue\par}{\small #1\par}\Needspace{5\baselineskip}\medskip\pdfbookmark[2]{Overview}{w27:overview}}

\newcommand{\KomorebiOpeningNote}[1]{\begin{warningbox}[title={Reading scope}]#1\end{warningbox}}
\AtBeginDocument{\renewcommand{\setminus}{\mathbin{\backslash}}}
\providecommand{\bm}[1]{#1}
\renewcommand{\bm}[1]{\symbf{#1}}
\pretocmd{\section}{\Needspace{8\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{6\baselineskip}}{}{}

\newcommand{\ReadingContents}{\begingroup\small\setstretch{1.0}\setlength{\parskip}{0pt}\tableofcontents\endgroup}
\AtBeginDocument{\color{ink}\frenchspacing\clubpenalty=10000\widowpenalty=10000}

\definecolor{accent}{gray}{0}
\colorlet{KMvizsea}{KMteal}
\definecolor{ink}{gray}{0}
\definecolor{muted}{gray}{0.2039}
\definecolor{light}{gray}{0.9529}
\providecommand{\KomorebiTitle}{Realization Calculus}
\providecommand{\KomorebiSubtitle}{}
\providecommand{\KomorebiSeries}{Paper XII}
\providecommand{\KomorebiKind}{Monograph edition}
\providecommand{\KomorebiEdition}{26 December 2026}
\providecommand{\KomorebiShortTitle}{Paper XII}
\providecommand{\KomorebiTitleSize}{33}
\providecommand{\KomorebiTitleLeading}{39}
\providecommand{\KomorebiProfile}{monograph}
\providecommand{\KomorebiOrientation}{portrait}
\newcommand{\KomorebiSetup}{}
\newcommand{\KomorebiCover}{}
\newenvironment{workednote}[3]{\renewcommand{\arraystretch}{1.17}\begin{tcolorbox}[monographpanel,unbreakable,colback=light!55!white,title={\pdfbookmark[#2]{#1}{w27:reading#3}#1}]}{\end{tcolorbox}}

\tcbset{monographpanel/.style={enhanced,breakable,sharp corners,boxrule=0pt,colback=white,colframe=white,coltext=black,coltitle=KMnavy,colbacktitle=white,borderline west={.6pt}{0pt}{KMrule},attach title to upper={.\enspace},fonttitle=\normalfont\scshape,left=6pt,right=0pt,top=0pt,bottom=0pt,before skip=6pt,after skip=6pt}}
\newtcolorbox{readerroadmap}[1][]{monographpanel,breakable=false,title={A route through this section},#1}%
\newtcolorbox{keyidea}[1][]{monographpanel,breakable=false,title={The central idea},#1}%
\newtcolorbox{interpretation}[1][]{monographpanel,breakable=false,colback=black!2,title={How to read the result},#1}%
\newtcolorbox{microexample}[1][]{monographpanel,breakable=false,title={A small example},#1}%
\newtcolorbox{hypothesisguide}[1][]{monographpanel,breakable=false,colback=white,title={Why the hypotheses matter},#1}%
\newtcolorbox{sectionrecap}[1][]{monographpanel,breakable=false,colback=white,title={What we have established},#1}%
\newtcolorbox{warningbox}[1][]{monographpanel,breakable=false,colback=black!2,title={Scope of the argument},#1}%
\makeatother
\renewcommand{\KomorebiTitle}{Patching Support and Hecke Packets}
\renewcommand{\KomorebiSubtitle}{Conditional automorphic completion}
\renewcommand{\KomorebiSeries}{Core series XII}
\renewcommand{\KomorebiKind}{Monograph}
\renewcommand{\KomorebiEdition}{Reading release 1.0.0 / 10 October 2026}
\renewcommand{\KomorebiShortTitle}{Paper XII / Conditional automorphic completion}
\renewcommand{\KomorebiTitleSize}{33}
\renewcommand{\KomorebiTitleLeading}{39}
\renewcommand{\KomorebiProfile}{classical}
\renewcommand{\KomorebiOrientation}{portrait}
\KomorebiSetup

\title[Patching Support and Hecke Packets]{Patching Support and Hecke Packets: Conditional automorphic completion}
\author{Komorebi P.}
\date{}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother
\makeatletter
\@ifundefined{color@ink}{}{\colorlet{ink}{black}}%
\@ifundefined{color@Ink}{}{\colorlet{Ink}{black}}%
\@ifundefined{color@Text}{}{\colorlet{Text}{black}}%
\@ifundefined{color@accent}{}{\colorlet{accent}{black}}%
\@ifundefined{color@Accent}{}{\colorlet{Accent}{black}}%
\@ifundefined{color@Navy}{}{\colorlet{Navy}{black}}%
\@ifundefined{color@Muted}{}{\colorlet{Muted}{black}}%
\@ifundefined{color@muted}{}{\colorlet{muted}{black}}%
\@ifundefined{color@MutedInk}{}{\colorlet{MutedInk}{black}}%
\@ifundefined{color@bodyink}{}{\colorlet{bodyink}{black}}%
\@ifundefined{color@bodyInk}{}{\colorlet{bodyInk}{black}}%
\@ifundefined{color@RCInk}{}{\colorlet{RCInk}{black}}%
\@ifundefined{color@RCPlum}{}{\colorlet{RCPlum}{black}}%
\@ifundefined{color@RCMulberry}{}{\colorlet{RCMulberry}{black}}%
\@ifundefined{color@TextInk}{}{\colorlet{TextInk}{black}}%
\@ifundefined{color@DeepBlue}{}{\colorlet{DeepBlue}{black}}%
\@ifundefined{color@PaperInk}{}{\colorlet{PaperInk}{black}}%
\@ifundefined{color@inkblack}{}{\colorlet{inkblack}{black}}%
\@ifundefined{color@Blue}{}{\colorlet{Blue}{black}}%
\@ifundefined{color@Teal}{}{\colorlet{Teal}{black}}%
\@ifundefined{color@Primary}{}{\colorlet{Primary}{black}}%
\@ifundefined{color@inktext}{}{\colorlet{inktext}{black}}%
\@ifundefined{color@Dark}{}{\colorlet{Dark}{black}}%
\@ifundefined{color@heading}{}{\colorlet{heading}{black}}%
\@ifundefined{color@textink}{}{\colorlet{textink}{black}}%
\@ifundefined{color@Ocean}{}{\colorlet{Ocean}{black}}%
\@ifundefined{color@BookInk}{}{\colorlet{BookInk}{black}}%
\@ifundefined{color@ColorText}{}{\colorlet{ColorText}{black}}%

\ifdefined\tcbset
\tcbset{monographpanel/.style={enhanced,breakable,sharp corners,boxrule=0pt,colback=white,colframe=white,coltext=black,coltitle=KMnavy,colbacktitle=white,borderline west={.6pt}{0pt}{KMrule},attach title to upper={.\enspace},fonttitle=\normalfont\scshape,left=6pt,right=0pt,top=0pt,bottom=0pt,before skip=6pt,after skip=6pt}}
\fi

\ifdefined\hypersetup\hypersetup{hidelinks,colorlinks=false,linkcolor=black,citecolor=black,urlcolor=black}\fi

\makeatother

\KMbegin
\expandafter\def\csname KMF/27/09_hecke_artin_packets.pdf\endcsname{1}%
\expandafter\def\csname KMP/27/09_hecke_artin_packets.pdf\endcsname{1}
\expandafter\def\csname KMF/27/10_generalized_eigenspaces.pdf\endcsname{2}%
\expandafter\def\csname KMP/27/10_generalized_eigenspaces.pdf\endcsname{2}
\expandafter\def\csname KMF/27/11_finite_occupancy_staircase.pdf\endcsname{3}%
\expandafter\def\csname KMP/27/11_finite_occupancy_staircase.pdf\endcsname{3}
\expandafter\def\csname KMF/27/12_stable_core_inverse_limit.pdf\endcsname{4}%
\expandafter\def\csname KMP/27/12_stable_core_inverse_limit.pdf\endcsname{4}
\expandafter\def\csname KMF/27/13_tail_escape.pdf\endcsname{5}%
\expandafter\def\csname KMP/27/13_tail_escape.pdf\endcsname{5}
\expandafter\def\csname KMF/27/14_companion_spine.pdf\endcsname{6}%
\expandafter\def\csname KMP/27/14_companion_spine.pdf\endcsname{6}
\expandafter\def\csname KMF/27/16_pointwise_automorphy.pdf\endcsname{7}%
\expandafter\def\csname KMP/27/16_pointwise_automorphy.pdf\endcsname{7}
\expandafter\def\csname KMF/27/17_final_completion.pdf\endcsname{8}%
\expandafter\def\csname KMP/27/17_final_completion.pdf\endcsname{8}
\expandafter\def\csname KMF/27/figures/09_hecke_artin_packets.pdf\endcsname{1}%
\expandafter\def\csname KMP/27/figures/09_hecke_artin_packets.pdf\endcsname{1}
\expandafter\def\csname KMF/27/figures/10_generalized_eigenspaces.pdf\endcsname{2}%
\expandafter\def\csname KMP/27/figures/10_generalized_eigenspaces.pdf\endcsname{2}
\expandafter\def\csname KMF/27/figures/11_finite_occupancy_staircase.pdf\endcsname{3}%
\expandafter\def\csname KMP/27/figures/11_finite_occupancy_staircase.pdf\endcsname{3}
\expandafter\def\csname KMF/27/figures/12_stable_core_inverse_limit.pdf\endcsname{4}%
\expandafter\def\csname KMP/27/figures/12_stable_core_inverse_limit.pdf\endcsname{4}
\expandafter\def\csname KMF/27/figures/13_tail_escape.pdf\endcsname{5}%
\expandafter\def\csname KMP/27/figures/13_tail_escape.pdf\endcsname{5}
\expandafter\def\csname KMF/27/figures/14_companion_spine.pdf\endcsname{6}%
\expandafter\def\csname KMP/27/figures/14_companion_spine.pdf\endcsname{6}
\expandafter\def\csname KMF/27/figures/16_pointwise_automorphy.pdf\endcsname{7}%
\expandafter\def\csname KMP/27/figures/16_pointwise_automorphy.pdf\endcsname{7}
\expandafter\def\csname KMF/27/figures/17_final_completion.pdf\endcsname{8}%
\expandafter\def\csname KMP/27/figures/17_final_completion.pdf\endcsname{8}
\let\KMOriginalGraphics\includegraphics
\DeclareDocumentCommand{\KMchaptergraphic}{O{}m}{%
  \ifcsname KMF/27/#2\endcsname
    \typeout{KMF:27:\csname KMF/27/#2\endcsname}%
    \csname KMpacked/fig27-\csname KMF/27/#2\endcsname\endcsname{#1}%
  \else
    \PackageError{Volume}{Unknown graphic #2 in work 27}{Check the figure map.}%
  \fi
}

\KMflexfloats
\hypertarget{work27}{}\label{work27}\pdfbookmark[1]{27. Patching Support and Hecke Packets — Conditional automorphic completion}{workmark27}

\hypersetup{pageanchor=true}

\maketitle
\pdfbookmark[2]{A first calculation}{w27:firstexample}
%
%
\Opening{Which points survive a quotient?}
Let \(k\) be a field, \(R=k[t]\) and \(M=R/(t)\). A point \(a\in k\) imposes the relation \(t=a\). The fiber of \(M\) at this point is
\[
 M/(t-a)M\ \cong\ k[t]/(t,t-a).
\]
The module already imposes \(t=0\). At \(a=0\) the new relation repeats that condition. At \(a=1\) the two relations together imply \(1=0\).

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,cell/.style={fill=KMvizsea!8,minimum width=42mm,minimum height=9mm},arr/.style={-{Stealth[length=2.2mm]},line width=.75pt,draw=KMvizsea}]
\node[cell] (m) at (0,0) {\(M=k[t]/(t)\)};
\node[cell] (a) at (-3.1,-2.2) {\(M/tM\cong k\)};
\node[cell] (b) at (3.1,-2.2) {\(M/(t-1)M=0\)};
\draw[arr] (m.south)--node[above left,font=\small] {\(t=0\)} (a.north);
\draw[arr] (m.south)--node[above right,font=\small] {\(t=1\)} (b.north);
\node[text=muted,font=\rmfamily\small] at (-3.1,-3.05) {The point lies in the support.};
\node[text=muted,font=\rmfamily\small] at (3.1,-3.05) {The fiber vanishes.};
\end{tikzpicture}
\end{center}

Both quotient rings \(R/(t)\) and \(R/(t-1)\) are copies of the same field. The different answers come from how each point sits inside \(\Spec R\).

\begin{keyidea}[title={The support test}]
For a finite module over a Noetherian ring, Theorem~\ref{w27:thm:quotient_support} identifies the support after reduction by \(I\) with \(\Supp_R(M)\cap V(I)\). If \(M\) has full support, every point of the quotient survives. Our example shows why that premise matters.
\end{keyidea}
\subsection*{The same support with a different module}
Replace \(M\) by \(R/(t^2)\). At the origin its fiber is again \(k\), and at \(1\) its fiber still vanishes. Yet multiplication by \(t\) now sends the class of \(1\) to a nonzero element before killing it on the second application. Support records the surviving points, while a generalized eigenspace also retains nilpotent action.
\ReadingPath{Theorems~\ref{w27:thm:ordinary_support_descent} and~\ref{w27:thm:derived_support_descent} apply this principle to patching. Theorem~\ref{w27:thm:pointwise_galois_realization} states the further arithmetic inputs. Theorem~\ref{w27:thm:five_gate_completion} brings the conditions together.}

\begin{abstract}
Let \(\bar\rho\) be a residual Galois representation and let \(R\) be a global deformation ring with declared local conditions. We separate the global automorphy problem into residual occupancy, deformation support, Hecke occupancy, and arithmetic realization. We encode local conditions by quotient rings, since irreducible components of a local deformation ring need not be clopen. For an ordinary or derived patching datum, full support descends through the augmentation quotient. We prove that near faithfulness is equivalent to full support for finite modules over Noetherian rings. An isomorphism \(R\cong\TT\) transports support, Fitting ideals, and point fibers, but a quotient map can erase an entire component. We decompose finite Hecke algebras into canonical Artin packets, so simultaneous generalized eigenspaces are available without assuming semisimplicity. Nested packets in one finite carrier stabilize. For changing finite carriers, nonzero stable cores give compatible vectors in the inverse limit. With the stated comparison and a compatible Hecke point, we obtain a Hecke eigensystem at each characteristic-zero deformation point in automorphic support. With attached Galois representations, local--global compatibility, and classicality, the point is automorphic. A fixed compatible system then propagates the conclusion to every coefficient place. For finite coefficient quotients, compatible conjugacy classes admit compatible continuous representatives. Declared polynomial quotient conditions survive their adic reconstruction. These completion statements require explicit finite occupancy, continuity, and integral Frobenius data. Universal companion existence and unrestricted reciprocity are not proved.
\end{abstract}

\pagestyle{headings}

\par\Needspace{10\baselineskip}%
\phantomsection\pdfbookmark[2]{Reading map and evidence boundary}{w27:release-map}
\section*{A reading map}
We develop the algebraic steps in conditional automorphic completion. Our support and packet theorems apply to the specified rings, modules, complexes, and arithmetic data. Residual occupancy and classicality remain hypotheses.

\subsection*{Arithmetic hypotheses}
We assume representability, residual occupancy, the applicable patching and classicality theorems, the attached representations, Frobenius density and the stated comparison results. We summarize the amendments at the end of the chapter and give the \hyperlink{kmformal}{guide to the formal proofs} for the precise scope.

The final theorem requires a compatible Hecke point over the stated field. The propagation step compares two already existing families associated with the same automorphic object. We do not assume the general realization conjecture of Paper~XI.
\par\Needspace{10\baselineskip}
{\setlength{\parskip}{0pt}\ReadingContents}
\medskip
\section*{Sources and hypotheses}
We retain the proofs of the manuscript of 10 October 2026. The diagrams identify the maps used in the argument and the hypotheses on them. Figure~\ref{w27:fig:global_gates} introduces the argument and Theorem~\ref{w27:thm:five_gate_completion} states the final conditions.

The completed tensor and point-factorization results are algebraic deductions for supplied deformation data. We assume neither the general Conjecture~66 of Paper~XI nor universal companion existence.

\par
\section{Introduction}\label{w27:sec:introduction}

Automorphy lifting joins several kinds of mathematics that are easy to conflate. A residual representation must first occur in an automorphic carrier. The chosen characteristic-zero representation must lie on a deformation problem controlled by local conditions. A patching argument must show that the automorphic module reaches the relevant part of the deformation space. A comparison such as \(R\cong\TT\) must identify the arithmetic and Hecke coordinates. Finally, the resulting Hecke point must be classical and must carry the expected Galois representation with the required local compatibility.

None of these steps is merely a change of notation. A deeper lift above one residual representation cannot create a missing residual companion. Freeness over an auxiliary group algebra does not imply that every component of a deformation ring is occupied. An isomorphism of rings transports support that already exists, but it does not create a nonzero automorphic vector. A nonzero class in completed or torsion cohomology need not be classical without a theorem that says so.

The Taylor--Wiles method and its later forms solve these problems in many important settings \cite{w27:Wiles1995,w27:TaylorWiles1995,w27:Diamond1997,w27:Kisin2009,w27:Gee2022}. Higher-dimensional and derived versions use a broader range of local deformation rings, residual image conditions, torsion classes, and cohomological carriers \cite{w27:ClozelHarrisTaylor2008,w27:BarnetLambGeeGeraghtyTaylor2014,w27:CalegariGeraghty2018,w27:Thorne2012,w27:MiagkovThorne2023,w27:Scholze2015,w27:CaraianiScholze2017,w27:NewtonThorne2016}. Here we isolate the algebraic support statements that explain exactly what a patching package supplies once its arithmetic hypotheses have been verified.

The first correction concerns local packets. A local deformation ring is usually complete and local. Its irreducible components are rarely open and closed. They cannot generally be represented by central idempotents. The correct object is a quotient ring defining a local condition, together with the support of a module or complex on the resulting spectrum. Central idempotents reappear later, where they belong, inside finite Artin Hecke algebras and finite-dimensional carriers in characteristic zero.

The second correction concerns patching. The useful global conclusion is full support, often expressed as near faithfulness. For a finite module over a Noetherian ring, near faithfulness is equivalent to full support. Full support descends through the quotient that removes the auxiliary variables. This statement is elementary, but it is the exact bridge from a patched module to componentwise occupancy at finite level. The same conclusion holds for perfect complexes through derived support.

The third correction concerns Hecke packets. Semisimplicity is not required to isolate a maximal Hecke packet. Every finite commutative algebra over a field is a product of Artin local algebras. Its canonical central idempotents project onto simultaneous generalized eigenspaces. Trace is only a secondary criterion in characteristic zero. Support and localization are the primary notions.

The last part assembles these statements into a conditional theorem. A characteristic-zero point of \(R\) is automorphic when it lies in the support of the automorphic carrier, the comparison with the Hecke algebra is available, and the corresponding Hecke fiber satisfies the declared realization theorem. If the point belongs to a fixed strictly compatible system, equality of Frobenius polynomials propagates the automorphic identification to every coefficient place by Chebotarev density~\cite{w27:origTschebotareff1926} and Brauer--Nesbitt \cite{w27:BrauerNesbitt1941,w27:Neukirch1999,w27:Gee2022}.

\begin{figure}[t]
\centering
%
\begin{tikzpicture}[x=1cm,y=1cm,
  every node/.style={align=center,font=\rmfamily\small,text=ink},
  tile/.style={fill=KMvizsea!8,draw=KMvizsea!72,line width=.5pt,inner sep=5pt,minimum height=10mm},
  title/.style={font=\rmfamily\itshape\small,text=KMvizsea},
  note/.style={text=muted,font=\rmfamily\footnotesize},
  arr/.style={draw=KMvizsea,line width=.75pt,-{Stealth[length=1.8mm]},shorten <=2pt,shorten >=2pt}]
\node[title] at (0,1.26) {A fixed deformation point};
\node[tile,text width=2.10cm,minimum height=1.25cm] (a0) at (-6.360,0) {Residual\\occupancy};
\node[tile,text width=2.10cm,minimum height=1.25cm] (a1) at (-3.180,0) {Local\\deformation};
\draw[arr] (a0)--(a1);
\node[tile,text width=2.10cm,minimum height=1.25cm] (a2) at (0.000,0) {Patching\\support};
\draw[arr] (a1)--(a2);
\node[tile,text width=2.10cm,minimum height=1.25cm] (a3) at (3.180,0) {Hecke\\occupancy};
\draw[arr] (a2)--(a3);
\node[tile,text width=2.10cm,minimum height=1.25cm] (a4) at (6.360,0) {Arithmetic\\realization};
\draw[arr] (a3)--(a4);
\node[note] at (0,-1.24) {A change of coordinates cannot supply a missing root or an automorphic class.};
\end{tikzpicture}
\caption{The global argument has several logically separate gates.}
\label{w27:fig:global_gates}
\end{figure}

The organization is as follows. Local quotient conditions are developed in \cref{w27:sec:local_conditions}. Adequacy and residual occupancy appear in \cref{w27:sec:adequacy}. Auxiliary group algebras are treated in \cref{w27:sec:auxiliary}. Ordinary and derived patching support appear in \cref{w27:sec:patching_support}. The effect of \(R\cong\TT\) is isolated in \cref{w27:sec:rt}. Finite Hecke packets and infinite occupancy are developed in \cref{w27:sec:hecke_packets}. Pointwise automorphy and compatible systems appear in \cref{w27:sec:pointwise,w27:sec:compatible}. The coefficient prime two is discussed in \cref{w27:sec:two}. The final conditional theorem is stated in \cref{w27:sec:completion}.

\section{Global deformation data and exact boundaries}\label{w27:sec:global_data}

Throughout, \(S\) is a finite set of places. Frobenius elements are geometric Frobenius elements; all Hecke polynomials, attached representations, and common algebraic spines use that same convention and the normalization specified by the declared realization theorem.

Let \(F\) be a number field. Fix a prime \(p\), a finite extension \(E/\QQ_p\), its valuation ring \(\OO\), uniformizer \(\varpi\), and residue field \(k\). Let
\[
\bar\rho:G_{F,S}\longrightarrow\GL_n(k)
\]
be a continuous residual representation, where \(S\) is a finite set of places containing every place at which the deformation problem is allowed to ramify.

\begin{definition}[Global deformation datum]\label{w27:def:global_datum}
A global deformation datum consists of the following objects.
\begin{enumerate}
\item A residual representation \(\bar\rho\).
\item For every \(v\in S\), a framed local deformation ring \(R_v^\square\).
\item A quotient \(R_v^{\tau_v}\) representing the chosen local condition whenever such a quotient is known to exist.
\item A global deformation ring \(R^\square\) with a continuous local map
\[
R^{\mathrm{loc}}:=\wideotimes_{v\in S,\OO}R_v^\square
\longrightarrow R^\square.
\]
\item The induced global ring with local conditions
\[
R^{\tau}:=R^\square\wideotimes_{R^{\mathrm{loc}}}R^{\mathrm{loc},\tau},
\qquad
R^{\mathrm{loc},\tau}:=\wideotimes_{v\in S,\OO}R_v^{\tau_v}.
\]
\end{enumerate}
\end{definition}

Representability of deformation functors and the construction of local condition quotients require hypotheses. The standard foundations are due to Mazur and Schlessinger, with many later refinements for local conditions and pseudorepresentations \cite{w27:Mazur1989,w27:Schlessinger1968,w27:BellaicheChenevier2009}.

\begin{standardfact}[Represented deformation problem]\label{w27:fact:represented_deformation}
Under the usual finiteness and Schur type hypotheses, framed lifts of \(\bar\rho\) are represented by complete Noetherian local \(\OO\) algebras. A declared local deformation condition is represented by a quotient when the corresponding subfunctor is representable. Tangent and obstruction spaces are described by the appropriate first and second cohomology groups.
\end{standardfact}

\begin{standardfact}[Automorphy lifting package]\label{w27:fact:automorphy_package}
Published automorphy lifting theorems begin with residual automorphic occupancy and impose hypotheses on the residual image, local deformation conditions, regularity, and the global deformation problem. They then use ordinary or derived patching to compare a deformation ring with a Hecke algebra and to prove automorphy for characteristic-zero points in the supported locus. The precise assumptions depend on the theorem being used \cite{w27:ClozelHarrisTaylor2008,w27:BarnetLambGeeGeraghtyTaylor2014,w27:CalegariGeraghty2018,w27:Thorne2012,w27:MiagkovThorne2023,w27:AllenEtAl2023}.
\end{standardfact}

We treat \cref{w27:fact:represented_deformation,w27:fact:automorphy_package} as external inputs. Our results apply once the relevant rings, modules, complexes, and comparison maps have been supplied.

\begin{definition}[Residual automorphic occupancy]\label{w27:def:residual_occupancy}
The residual datum \((\bar\rho,\tau)\) is automorphically occupied when a nonzero localized automorphic or cohomological Hecke carrier realizes the residual representation and the declared local conditions.
\end{definition}

This is a depth zero hypothesis. A positive depth deformation argument above another residual root cannot produce it.

\begin{figure}[t]
\centering
%
\begin{tikzpicture}[x=1cm,y=1cm,
  every node/.style={align=center,font=\rmfamily\small,text=ink},
  tile/.style={fill=KMvizsea!8,draw=KMvizsea!72,line width=.5pt,inner sep=5pt,minimum height=10mm},
  title/.style={font=\rmfamily\itshape\small,text=KMvizsea},
  note/.style={text=muted,font=\rmfamily\footnotesize},
  arr/.style={draw=KMvizsea,line width=.75pt,-{Stealth[length=1.8mm]},shorten <=2pt,shorten >=2pt}]
\node[title] at (-3.9,.8) {Under the stated hypotheses};
\node[fill=KMvizsea!8,minimum height=7.8mm,text width=7.15cm] at (-3.9,-0.0) {Descent of support};
\node[fill=KMvizsea!8,minimum height=7.8mm,text width=7.15cm] at (-3.9,-0.94) {Artin packets for the Hecke algebra};
\node[fill=KMvizsea!8,minimum height=7.8mm,text width=7.15cm] at (-3.9,-1.88) {The pointwise fiber criterion};
\node[fill=KMvizsea!8,minimum height=7.8mm,text width=7.15cm] at (-3.9,-2.82) {Compactness for finite carriers};
\node[title] at (3.9,.8) {Outside the conclusions};
\node[fill=black!4,minimum height=7.8mm,text width=7.15cm] at (3.9,-0.0) {Universal companion existence};
\node[fill=black!4,minimum height=7.8mm,text width=7.15cm] at (3.9,-0.94) {Full patching support in every class};
\node[fill=black!4,minimum height=7.8mm,text width=7.15cm] at (3.9,-1.88) {Classicality in every carrier};
\node[fill=black!4,minimum height=7.8mm,text width=7.15cm] at (3.9,-2.82) {Unrestricted reciprocity};
\end{tikzpicture}
\caption{We prove the support and occupancy theorems. The universal existence statements on the right remain separate.}
\label{w27:fig:claim_boundary_intro}
\end{figure}

\section{Local conditions are quotient packets}\label{w27:sec:local_conditions}

The completed tensor product combines the local deformation conditions. The first theorem records the exact quotient law.

\begin{theorem}[Completed tensor quotient]\label{w27:thm:tensor_quotient}
Let \(R_1,\ldots,R_s\) be complete Noetherian local \(\OO\) algebras with common residue field \(k\). Let \(I_i\subseteq R_i\) be closed ideals. Put
\[
R^{\mathrm{loc}}=R_1\wideotimes_{\OO}\cdots\wideotimes_{\OO}R_s
\]
and let \(J\) be the closed ideal generated by the images of the \(I_i\). Then there is a canonical isomorphism
\[
\boxed{
(R_1/I_1)\wideotimes_{\OO}\cdots\wideotimes_{\OO}(R_s/I_s)
\cong
R^{\mathrm{loc}}/J.
}
\]
\end{theorem}

\begin{proof}
Write \(S=\bigotimes_{i=1}^{s}R_i\) for the ordinary tensor product. Its ideal of definition is
\[
\fraka=\frakm_{\OO}S+\sum_i\frakm_{R_i}S,
\qquad L=\sum_i I_iS.
\]
The scalar term retains the base adic topology when the family is empty. The ordinary quotient theorem gives a canonical algebra isomorphism
\[
S/L\cong\bigotimes_{i=1}^{s}(R_i/I_i),
\]
carrying the image of \(\fraka\) to the defining ideal on the right. The quotient topology on \(S/L\) is precisely this image ideal topology.

Here completion means the actual Hausdorff completion for the additive uniformity of the indicated adic topology. For every adic ring \(S\) and ideal \(L\), there is a canonical bicontinuous ring isomorphism
\[
\widehat S\big/\overline{L\widehat S}\cong\widehat{S/L}.
\]
Indeed, the completed quotient map kills the closed extended ideal. In the other direction, the quotient map from \(S/L\) to \(\widehat S/\overline{L\widehat S}\) extends to its completion. The latter quotient is complete: the adic uniformity has a countable base, and the quotient of a complete countably based additive group is complete. Its closed defining subgroup makes it Hausdorff. The two composites agree with the identity on dense quotient representatives, so continuity proves both inverse laws.

Applying this comparison to the displayed ordinary tensor isomorphism proves the claim. The closed extended ideal is exactly \(J\), since extension commutes with the finite sum of the factor ideals. The maps preserve coefficients and each canonical factor map. The common residue field identifies \(S/\fraka\) with \(k\); finite generation of \(\fraka\), supplied by the Noetherian factor hypotheses, identifies the completed topology with its maximal ideal topology. Proper quotients retain locality. If a condition is the unit ideal, the ring comparison remains valid with the zero ring, without treating it as a local ring with residue field \(k\).
\end{proof}

\begin{corollary}[Simultaneous local conditions]\label{w27:cor:simultaneous_local}
A continuous point of \(R^{\mathrm{loc}}\) with Hausdorff target factors continuously through \(R^{\mathrm{loc}}/J\) if and only if its restriction to every \(R_i\) factors continuously through \(R_i/I_i\). Each factor is unique. If the original point is local, its quotient factor is local.
\end{corollary}

\begin{proof}
Let \(f:R^{\mathrm{loc}}\to A\) be the point. Since \(A\) is Hausdorff and \(f\) is continuous, \(\ker f\) is closed. Thus it contains the closed ideal \(J\) if and only if it contains the algebraic ideal generated by the images of the \(I_i\). This is equivalent to every local restriction killing \(I_i\). The universal property of the actual ideal quotient gives the factors, and the quotient topology gives their continuity. Surjectivity of the quotient map gives uniqueness. If \(f\) reflects units, lift an element of the quotient to the original ring to see that its factor also reflects units.
\end{proof}

\begin{proposition}[Global base change for local conditions]\label{w27:prop:global_local_basechange}
In the global deformation datum of \cref{w27:def:global_datum}, let \(R^\square\) be a complete Noetherian local \(\OO\) algebra receiving a continuous local \(\OO\) algebra map from \(R^{\mathrm{loc}}\). Then
\[
R^{\tau}
=
R^\square\wideotimes_{R^{\mathrm{loc}}}R^{\mathrm{loc},\tau}
\]
represents the base change of the global deformation problem to the simultaneous local conditions. A continuous local \(\OO\) algebra point of \(R^\square\) with complete Hausdorff coefficient target factors uniquely and continuously through \(R^{\tau}\) exactly when all of its local restrictions satisfy the declared quotient conditions.
\end{proposition}

\begin{proof}
Put \(A=R^{\mathrm{loc}}\), \(B=R^\square\), and let \(J\subseteq A\) be the closed local condition ideal. By \cref{w27:thm:tensor_quotient}, the independently constructed ring \(R^{\mathrm{loc},\tau}\) is canonically \(A/J\). The ordinary tensor identity
\[
B\otimes_A(A/J)\cong B/JB
\]
carries the defining ideal of the tensor to the image of \(\frakm_B\). Here the structural map is local by the stated global deformation datum, so it carries \(\frakm_A\) into \(\frakm_B\). Completing, and applying the completion and quotient comparison from the preceding proof, gives a bicontinuous isomorphism
\[
R^\tau\cong B/\overline{JB}.
\]
The construction commutes with the canonical map from \(B\), which is therefore surjective. It is also unchanged by transporting the tensor factor from \(A/J\) to the actual completed tensor of the local quotients. The transported ideal is exactly its natural defining ideal.

For a continuous algebra point \(x:B\to C\) with complete Hausdorff target, the kernel of \(x\) is closed. Consequently \(x\) has a unique continuous factor through \(R^\tau\) if and only if it kills \(JB\), equivalently if its restriction to \(A\) kills \(J\). By \cref{w27:cor:simultaneous_local}, this is exactly the requirement that all local restrictions satisfy their quotient conditions. The factor is an algebra map because its composite with the canonical global map is \(x\). If \(x\) is local, surjectivity of that map shows that its factor reflects units and is local. Uniqueness also proves naturality under coefficient preserving maps of targets. This identifies the represented base change; it does not supply representability of a new arithmetic deformation problem.
\end{proof}

The local coefficient points in \cref{w27:prop:global_local_basechange} are test rings in the represented deformation category. Later field-valued points \(x:R\to E'\) are algebraic or generic specializations, and continuity of \(\rho_x\) is imposed separately. Such a field specialization need not be a local ring map: under \(\OO\to E\), a uniformizer becomes a unit.

\begin{proposition}[Idempotents in a local ring]\label{w27:prop:local_idempotent}
If \(R\) is a commutative local ring, then its only idempotents are zero and one.
\end{proposition}

\begin{proof}
Let \(e^2=e\). Since \(e+(1-e)=1\), at least one of \(e\) and \(1-e\) is a unit. If \(e\) is a unit, then \(e=1\). If \(1-e\) is a unit, then \(e=0\).
\end{proof}

\begin{remark}\label{w27:rem:components_not_idempotents}
An irreducible component of \(\Spec R\) for a local deformation ring need not be open and closed. It therefore need not be selected by an idempotent. Components and local conditions should be described by quotient ideals and module support. Idempotent packet formulas are reserved for finite Artin algebras or other settings with an actual product decomposition.
\end{remark}

\begin{figure}[t]
\centering
%
\begin{tikzpicture}[x=1cm,y=1cm,
  every node/.style={align=center,font=\rmfamily\small,text=ink},
  tile/.style={fill=KMvizsea!8,draw=KMvizsea!72,line width=.5pt,inner sep=5pt,minimum height=10mm},
  title/.style={font=\rmfamily\itshape\small,text=KMvizsea},
  note/.style={text=muted,font=\rmfamily\footnotesize},
  arr/.style={draw=KMvizsea,line width=.75pt,-{Stealth[length=1.8mm]},shorten <=2pt,shorten >=2pt}]
\node[tile,text width=4cm] (a) at (-4.5,0) {Local ring \(R_v\)};
\node[tile,text width=4cm] (b) at (4.5,0) {Quotient \(R_v/I_v\)};
\draw[arr] (a)--node[above,note]{quotient map} (b);
\node[tile,text width=4cm] (c) at (-4.5,-1.8) {\(\Spec R_v\)};
\node[tile,text width=4cm] (d) at (4.5,-1.8) {\(V(I_v)\)};
\draw[arr] (d)--node[above,note]{closed immersion} (c);
\draw[accent!55,dashed] (a)--(c);\draw[accent!55,dashed] (b)--(d);
\node[note] at (0,-2.9) {An irreducible component need not be open. A central idempotent cuts out a clopen piece.};
\end{tikzpicture}
\caption{Local conditions are imposed by quotient rings. Components are support loci unless a genuine product decomposition exists.}
\label{w27:fig:local_quotients}
\end{figure}

\section{Adequacy and the residual input}\label{w27:sec:adequacy}

Adequacy is one of the residual image hypotheses used in several automorphy lifting theorems. The definition and its role are external to the support arguments below \cite{w27:GuralnickHerzigTaylorThorne2012,w27:Thorne2012,w27:MiagkovThorne2023}.

\begin{standardfact}[Adequate image]\label{w27:fact:adequacy}
Let \(G\subseteq\GL(V)\) act absolutely irreducibly over a finite field \(k\) of characteristic \(p\). Under the standard definition, adequacy imposes vanishing conditions on \(H^1(G,k)\) and \(H^1(G,\ad^0V)\), a scalar condition, and a generalized eigenspace detection condition for every irreducible submodule of \(\ad^0V\).
\end{standardfact}

The following small example makes the projector detection condition explicit. It is a certificate for one finite representation, not a new adequacy criterion.

Let \(G=S_3\), let \(k=\FF_7\), and let \(V\) be the standard two-dimensional representation. In the basis
\[
v_1=(1,-1,0),
\qquad
v_2=(0,1,-1),
\]
a transposition and a three cycle act by
\[
s=
\begin{pmatrix}
6&1\\
0&1
\end{pmatrix},
\qquad
t=
\begin{pmatrix}
0&6\\
1&6
\end{pmatrix}.
\]

\begin{theorem}[Finite adequacy certificate]\label{w27:thm:s3_adequacy}
The standard representation of \(S_3\) over \(\FF_7\) is adequate. More precisely,
\[
H^0(S_3,\ad^0V)=0,
\qquad
H^1(S_3,\FF_7)=0,
\qquad
H^1(S_3,\ad^0V)=0,
\]
and
\[
\ad^0V\cong\operatorname{sgn}\oplus V.
\]
The sign summand is detected by an eigenprojector of a three cycle, and the standard summand is detected by an eigenprojector of a transposition.
\end{theorem}

\begin{proof}
The coordinate map
\[
(a,b)\longmapsto(a,-a+b,-b)
\]
identifies the displayed matrices with the permutation action on the sum zero subspace of \(\FF_7^3\). This action is faithful. The four matrices \(1,s,t,st\) span \(M_2\) over every field of characteristic seven: the determinant of their coordinate matrix is \(4\ne0\). A subspace stable under the group is therefore stable under every endomorphism, so the representation is absolutely irreducible. The characteristic polynomials of the identity, transpositions, and three cycles are respectively
\[
(X-1)^2,\qquad (X-1)(X+1),\qquad (X-2)(X-4).
\]
Thus all eigenvalues already lie in \(\FF_7\).

A trace zero matrix fixed by conjugation by both \(s\) and \(t\) is zero, as follows by comparing its four entries. This proves \(H^0(S_3,\ad^0V)=0\). For any \(\FF_7[S_3]\) module \(M\) and one cocycle \(f\), put
\[
u=-6^{-1}\sum_{h\in S_3}f(h).
\]
Summing \(f(gh)=g f(h)+f(g)\) over \(h\) gives \(gu-u=f(g)\). Hence every one cocycle is a coboundary and \(H^1(S_3,M)=0\), giving both asserted first cohomology vanishings.

Write
\[
W(a,b,c)=\begin{pmatrix}a&b\\c&-a\end{pmatrix},
\qquad
Z=W(2,3,4),\quad A=W(1,1,2),\quad B=W(1,5,6).
\]
The three coordinate columns have determinant \(3\ne0\). Under conjugation,
\[
sZ=-Z,\quad tZ=Z,\qquad
sA=-A,\quad sB=A+B,\quad tA=B,\quad tB=-A-B.
\]
Consequently \((z,(a,b))\mapsto zZ+aA+bB\) is an equivariant isomorphism from \(\operatorname{sgn}\oplus V\) to \(\ad^0V\).

The sign witness is \(W_{\mathrm{sgn}}=Z\), while
\(W_{\mathrm{std}}=W(6,4,3)=3A+3B\) belongs to the standard summand. The corresponding projectors and trace pairings are
\[
P_{t,2}=\begin{pmatrix}2&4\\3&6\end{pmatrix},
\qquad \Tr(P_{t,2}W_{\mathrm{sgn}})=3\ne0,
\]
\[
P_{s,1}=\begin{pmatrix}0&4\\0&1\end{pmatrix},
\qquad \Tr(P_{s,1}W_{\mathrm{std}})=6\ne0.
\]
For an operator \(D\) with \((D-\alpha I)(D-\beta I)=0\) and \(\alpha\ne\beta\), the canonical projector is
\[
P_{D,\alpha}=(\alpha-\beta)^{-1}(D-\beta I).
\]
Its image equals \(\ker((D-\alpha I)^n)\) for every \(n\ge1\), and it kills \(\ker((D-\beta I)^n)\). This identifies the displayed matrices with the generalized eigenspace projectors required in the adequacy definition.

For detection on every irreducible submodule, one can check the stronger assertion that canonical projectors detect every nonzero matrix. In addition to the two projectors above, use
\[
P_{s,-1}=\begin{pmatrix}1&3\\0&0\end{pmatrix},
\qquad
P_{tst^{-1},1}=\begin{pmatrix}1&0\\4&0\end{pmatrix}.
\]
The four trace pairings with these matrices have trivial common kernel in \(M_2(\FF_7)\), by row reduction. Every irreducible adjoint submodule contains a nonzero matrix, so some canonical projector has nonzero trace pairing on that submodule. This verifies the last adequacy clause and completes the certificate.
\end{proof}

\begin{figure}[t]
\centering
%
\begin{tikzpicture}[x=1cm,y=1cm,
  every node/.style={align=center,font=\rmfamily\small,text=ink},
  tile/.style={fill=KMvizsea!8,draw=KMvizsea!72,line width=.5pt,inner sep=5pt,minimum height=10mm},
  title/.style={font=\rmfamily\itshape\small,text=KMvizsea},
  note/.style={text=muted,font=\rmfamily\footnotesize},
  arr/.style={draw=KMvizsea,line width=.75pt,-{Stealth[length=1.8mm]},shorten <=2pt,shorten >=2pt}]
\node[title] at (0,1.85) {The standard representation of \(S_3\) over \(\FF_7\)};
\node[tile,text width=3.2cm] (m) at (-5.5,0) {Trace zero\\adjoint module};
\node[tile,text width=3.2cm] (a) at (-.35,.8) {Sign summand};
\node[tile,text width=3.2cm] (b) at (-.35,-.8) {Standard summand};
\node[tile,text width=3.6cm] (c) at (5.25,.8) {Projector of a\\three cycle};
\node[tile,text width=3.6cm] (d) at (5.25,-.8) {Projector of a\\transposition};
\draw[arr] (m.east)--(a.west);\draw[arr] (m.east)--(b.west);
\draw[arr] (c)--(a);\draw[arr] (d)--(b);
\end{tikzpicture}
\caption{The two irreducible adjoint packets are detected by different generalized eigenspace projectors.}
\label{w27:fig:adequacy_packets}
\end{figure}

\begin{remark}\label{w27:rem:adequacy_boundary}
The theorem verifies adequacy for one finite image. A global automorphy lifting argument must verify the published residual image hypothesis for its actual representation. The calculation does not replace that step, and it does not provide a uniform coefficient prime two theorem.
\end{remark}

\section{Auxiliary group algebras and augmentation}\label{w27:sec:auxiliary}

Let \(\Delta\) be a finite abelian \(p\)-group and let
\[
\Lambda=\OO[\Delta].
\]
The augmentation map is
\[
\epsilon:\Lambda\longrightarrow\OO,
\qquad
\sum_{g\in\Delta}a_gg\longmapsto\sum_{g\in\Delta}a_g.
\]
Its kernel is the augmentation ideal \(\fraka\).

\begin{proposition}[Functorial group algebra transfer]\label{w27:prop:group_algebra_transfer}
A group homomorphism \(q:\Delta'\to\Delta\) induces an \(\OO\) algebra homomorphism
\[
q_*:\OO[\Delta']\longrightarrow\OO[\Delta].
\]
If \(q\) is surjective, then \(q_*\) is surjective. Augmentation commutes with the transfer:
\[
\epsilon_\Delta q_*=\epsilon_{\Delta'}.
\]
\end{proposition}

\begin{proof}
Extend \(q\) linearly from the group basis. Multiplicativity follows from \(q(gh)=q(g)q(h)\). Surjectivity follows because every basis element of \(\OO[\Delta]\) has a preimage. Both augmentation maps send every group element to one, which gives the final identity.
\end{proof}

\begin{theorem}[Residual augmentation algebra]\label{w27:thm:residual_augmentation_algebra}
Suppose
\[
\Delta\cong
\prod_{i=1}^{r}C_{p^{n_i}}.
\]
Choose generators \(\gamma_i\), and let \(X_i=\gamma_i-1\). Then
\[
\boxed{
k[\Delta]
\cong
k[X_1,\ldots,X_r]
\big/
(X_1^{p^{n_1}},\ldots,X_r^{p^{n_r}}).
}
\]
The augmentation ideal is generated by the \(X_i\), and \(k[\Delta]\) is local.
\end{theorem}

\begin{proof}
In characteristic \(p\),
\[
(1+X_i)^{p^{n_i}}-1=X_i^{p^{n_i}}.
\]
Thus the assignment \(X_i\mapsto\gamma_i-1\) gives a surjective homomorphism from the displayed truncated polynomial ring to \(k[\Delta]\). Both sides have dimension \(\prod_ip^{n_i}=\abs{\Delta}\) over \(k\), so the map is an isomorphism. The quotient by the ideal generated by the \(X_i\) is \(k\). Since each \(X_i\) is nilpotent, that ideal is the unique maximal ideal.
\end{proof}

\begin{corollary}[No residual character splitting]\label{w27:cor:no_residual_character_splitting}
The residual group algebra \(k[\Delta]\) has no nontrivial idempotents. In particular, character projectors do not split a finite \(p\)-group algebra in residue characteristic \(p\).
\end{corollary}

\begin{proof}
The first assertion follows from locality in \cref{w27:thm:residual_augmentation_algebra}. For the general finite \(p\)-group assertion, let \(e\in k[G]\) be idempotent and write \(\epsilon:k[G]\to k\) for augmentation. Suppose \(\epsilon(e)=0\) and \(e\ne0\). The \(\FF_p\) span \(W\) of the left translates \(ge\) is a nonzero finite-dimensional \(\FF_p\) vector space, stable under \(G\). Its cardinality is divisible by \(p\). The orbit counting formula implies that its fixed point set also has cardinality divisible by \(p\). Since zero is fixed, there is a nonzero fixed vector \(v\in W\).

A vector in the regular representation fixed by all left translations has constant coefficients. Consequently \(ve=\epsilon(e)v=0\). On the other hand, \(e^2=e\) implies \(we=w\) for every \(w\in W\), hence \(ve=v\), a contradiction. Thus every idempotent of augmentation zero is zero. Since \(\epsilon(e)^2=\epsilon(e)\) in the field \(k\), either \(\epsilon(e)=0\) or \(\epsilon(e)=1\); in the latter case apply the preceding argument to \(1-e\).
\end{proof}

For \(M\otimes_{\Lambda,\epsilon}\OO\), we use a right \(\Lambda\) module \(M\). The left module convention is \(\OO\otimes_{\Lambda,\epsilon}M\). Throughout, \(\fraka M\) denotes the augmentation relation submodule: it is generated by \(ma\) for right modules and by \(am\) for left modules, with \(a\in\fraka\). This convention also applies to nonabelian groups in \cref{w27:cor:dyadic_coinvariant_recovery}. For abelian groups, both tensor orders agree over the commutative group algebra.

\begin{theorem}[Coinvariant recovery]\label{w27:thm:coinvariant_recovery}
Let \(M\) be a free \(\Lambda\) module of rank \(d\). Then
\[
\boxed{
M/\fraka M
\cong
M\otimes_{\Lambda,\epsilon}\OO
\cong
\OO^d.
}
\]
The statement is valid for every coefficient prime, including two.
\end{theorem}

\begin{proof}
Choose a \(\Lambda\) basis of \(M\). Tensoring the resulting isomorphism \(M\cong\Lambda^d\) along augmentation gives \(\OO^d\). Tensoring by \(\Lambda/\fraka\) is the same as quotienting by \(\fraka M\).
\end{proof}

\begin{standardfact}[Iwasawa limit]\label{w27:fact:iwasawa_limit}
For \(\Delta_m=(\ZZ/p^m\ZZ)^r\), the inverse limit of \(\OO[\Delta_m]\) is the Iwasawa algebra
\[
\OO[[\ZZ_p^r]]\cong\OO[[X_1,\ldots,X_r]],
\]
where \(X_i\) corresponds to a chosen topological generator minus one \cite{w27:RibesZalesskii2010}.
\end{standardfact}

\begin{figure}[t]
\centering
%
\begin{tikzpicture}[x=1cm,y=1cm,
  every node/.style={align=center,font=\rmfamily\small,text=ink},
  tile/.style={fill=KMvizsea!8,draw=KMvizsea!72,line width=.5pt,inner sep=5pt,minimum height=10mm},
  title/.style={font=\rmfamily\itshape\small,text=KMvizsea},
  note/.style={text=muted,font=\rmfamily\footnotesize},
  arr/.style={draw=KMvizsea,line width=.75pt,-{Stealth[length=1.8mm]},shorten <=2pt,shorten >=2pt}]
\foreach \i/\x in {1/-5.7,2/-1.9,3/1.9}{
\node[tile,text width=2.5cm] (a\i) at (\x,0) {\(\OO[\Delta_{\i}]\)};
\node[tile,text width=2.5cm] (b\i) at (\x,-1.85) {Coinvariants};
\draw[arr] (a\i)--(b\i);}
\node[tile,text width=2.6cm] (a4) at (5.7,0) {\(\OO[[\ZZ_p^q]]\)};
\foreach \i/\j in {4/3,3/2,2/1}{\draw[arr] (a\i)--(a\j);}
\node[note,text width=3.25cm] at (5.7,-1.85) {Augmentation sends each group element to \(1\).};
\end{tikzpicture}
\caption{Auxiliary group algebras refine through quotient maps, while augmentation recovers the coarse level.}
\label{w27:fig:auxiliary_tower}
\end{figure}

\begin{figure}[t]
\centering
%
\begin{tikzpicture}[x=1cm,y=1cm,
  every node/.style={align=center,font=\rmfamily\small,text=ink},
  tile/.style={fill=KMvizsea!8,draw=KMvizsea!72,line width=.5pt,inner sep=5pt,minimum height=10mm},
  title/.style={font=\rmfamily\itshape\small,text=KMvizsea},
  note/.style={text=muted,font=\rmfamily\footnotesize},
  arr/.style={draw=KMvizsea,line width=.75pt,-{Stealth[length=1.8mm]},shorten <=2pt,shorten >=2pt}]
\node[title] at (0,1.26) {Use \(X_i=\gamma_i-1\) in characteristic \(p\)};
\node[tile,text width=4.22cm,minimum height=1.25cm] (a0) at (-5.300,0) {Group algebra\\\(k[\Delta]\)};
\node[tile,text width=4.22cm,minimum height=1.25cm] (a1) at (0.000,0) {Truncated algebra\\\(X_i^{p^{n_i}}=0\)};
\draw[arr] (a0)--(a1);
\node[tile,text width=4.22cm,minimum height=1.25cm] (a2) at (5.300,0) {Residue field\\\(k\)};
\draw[arr] (a1)--(a2);
\node[note] at (0,-1.24) {The unique maximal ideal is \((X_1,\ldots,X_r)\). The description includes \(p=2\).};
\end{tikzpicture}
\caption{The residual auxiliary algebra is a local truncated polynomial algebra at every coefficient prime.}
\label{w27:fig:augmentation_algebra}
\end{figure}

The augmentation formalism is uniform in \(p\). The difficult coefficient two questions lie elsewhere. Residual image hypotheses, local deformation geometry, and classicality may change at two even though coinvariant recovery remains exact.

\section{Ordinary and derived patching support}\label{w27:sec:patching_support}

The algebraic conclusion supplied by a patching argument is most naturally stated through support. This section isolates the commutative algebra needed to descend that conclusion from a patched object to finite level.

\begin{definition}[Support and near faithfulness]\label{w27:def:support_near_faithful}
Let \(R\) be a commutative ring and let \(M\) be an \(R\) module. Its support is
\[
\Supp_R(M)
=
\{\frakp\in\Spec R:M_{\frakp}\neq0\}.
\]
If \(R\) is Noetherian and \(M\) is finite, then \(M\) is \emph{nearly faithful} when \(\Ann_R(M)\) is a nilpotent ideal.
\end{definition}

\begin{theorem}[Finite module support]\label{w27:thm:finite_module_support}
Let \(R\) be a commutative ring and let \(M\) be a finite \(R\) module. Then
\[
\boxed{
\Supp_R(M)
=
V\bigl(\Ann_R(M)\bigr).
}
\]
\end{theorem}

\begin{proof}
Let \(\frakp\in\Spec R\). If \(\Ann_R(M)\not\subseteq\frakp\), choose
\(a\in\Ann_R(M)\setminus\frakp\). The element \(a\) becomes a unit in
\(R_{\frakp}\), so \(M_{\frakp}=0\).

Conversely, suppose \(M_{\frakp}=0\). Choose generators
\(m_1,\ldots,m_d\) of \(M\). For each \(i\), there is an element
\(s_i\notin\frakp\) such that \(s_im_i=0\). The product
\(s=s_1\cdots s_d\) lies outside \(\frakp\) and annihilates every generator.
Thus \(s\in\Ann_R(M)\setminus\frakp\). This proves the equality.
\end{proof}

\begin{theorem}[Fitting support criterion]\label{w27:thm:fitting_support}
Let \(R\) be Noetherian and let \(M\) be a finite \(R\) module. Then
\[
\boxed{
\Supp_R(M)
=
V\bigl(\Fitt_0^R(M)\bigr).
}
\]
\end{theorem}

\begin{proof}
If \(M=0\), the statement follows from the usual convention \(\Fitt_0(0)=R\). Assume \(M\neq0\), and choose a finite presentation
\[
R^m\xrightarrow{A}R^n\longrightarrow M\longrightarrow0
\]
with \(n\geq1\).
The zeroth Fitting ideal is generated by the \(n\) by \(n\) minors of \(A\). After localization at a prime \(\frakp\), the module \(M_{\frakp}\) vanishes exactly when \(A_{\frakp}\) is surjective. A map onto the free module \(R_{\frakp}^n\) is surjective exactly when one maximal minor is a unit. Thus \(M_{\frakp}=0\) exactly when \(\Fitt_0^R(M)\not\subseteq\frakp\).
\end{proof}

\begin{theorem}[Higher Fitting strata]\label{w27:thm:higher_fitting_strata}
Let \(R\) be Noetherian and let \(M\) be finite. For \(r\geq1\), put
\[
\mu_{\frakp}(M)
=
\dim_{\kappa(\frakp)}
\left(M\otimes_R\kappa(\frakp)\right).
\]
Then
\[
\boxed{
\left\{
\frakp\in\Spec R:
\mu_{\frakp}(M)\geq r
\right\}
=
V\bigl(\Fitt_{r-1}^R(M)\bigr).
}
\]
\end{theorem}

\begin{proof}
Use a finite presentation with target rank \(n\). If \(r>n\), every fiber has dimension at most \(n\), so the left hand locus is empty. The convention \(\Fitt_{r-1}(M)=R\) for \(r-1\geq n\) makes the right hand locus empty as well. It remains to consider \(1\leq r\leq n\). At \(\frakp\), the fiber dimension is
\[
n-\rank A(\frakp).
\]
It is at least \(r\) exactly when the rank is at most \(n-r\), which is equivalent to the vanishing of every minor of size \(n-r+1\). Those minors generate \(\Fitt_{r-1}^R(M)\).
\end{proof}
%
\begin{workednote}{Two modules with the same determinant}{2}{1}
Over \(R=k[t]\), compare \(M=R/(t^2)\) with \(N=R/(t)\oplus R/(t)\). Present them by the matrices \((t^2)\) and \(\operatorname{diag}(t,t)\). Both determinants are \(t^2\), so the zeroth Fitting ideals agree. At the origin the presentation matrices reduce to zero, of sizes one and two respectively.
\[
 \begin{array}{c|ccc}
 & \operatorname{Fitt}_0 &\operatorname{Fitt}_1 & \dim_k(\,\cdot\,\otimes_R k)\\ \hline
 M &(t^2)&R&1\\
 N &(t^2)&(t)&2
 \end{array}
\]
The \(r=2\) test in Theorem~\ref{w27:thm:higher_fitting_strata} detects precisely the second generator in the fiber of \(N\).
\end{workednote}

\begin{proposition}[Fitting ideals and base change]\label{w27:prop:fitting_base_change}
Let \(R\to S\) be a ring map and let \(M\) be a finitely presented \(R\) module. Then for every \(j\geq0\),
\[
\boxed{
\Fitt_j^S(M\otimes_RS)
=
\Fitt_j^R(M)S.
}
\]
\end{proposition}

\begin{proof}
Base change carries a finite presentation matrix for \(M\) to a presentation matrix for \(M\otimes_RS\). Every defining minor is carried to the corresponding minor over \(S\).
\end{proof}

\begin{remark}
Support records nonvanishing. The higher Fitting strata record lower bounds on the number of generators in each fiber. They should not be confused with automorphic multiplicity formulas, which require additional representation theoretic input.
\end{remark}

\begin{theorem}[Near faithfulness is full support]\label{w27:thm:near_faithful_full_support}
Let \(R\) be Noetherian and let \(M\) be a finite \(R\) module. The following conditions are equivalent.
\begin{enumerate}
\item \(M\) is nearly faithful.
\item \(\Supp_R(M)=\Spec R\).
\item \(\Ann_R(M)\subseteq\nil(R)\).
\end{enumerate}
If \(R\) is reduced, these conditions are equivalent to faithfulness.
\end{theorem}

\begin{proof}
By \cref{w27:thm:finite_module_support}, full support is equivalent to
\[
V\bigl(\Ann_R(M)\bigr)=\Spec R.
\]
This holds exactly when \(\Ann_R(M)\) is contained in every prime ideal, hence in the nilradical. Because \(R\) is Noetherian, the ideal \(\Ann_R(M)\) is finitely generated. An ideal generated by finitely many nilpotent elements is nilpotent. This proves the equivalence of the first three conditions. If \(R\) is reduced, its nilradical is zero.
\end{proof}

\begin{corollary}[Support on every irreducible component]\label{w27:cor:every_component_support}
Under the hypotheses of \cref{w27:thm:near_faithful_full_support}, a nearly faithful module is nonzero at the generic point of every irreducible component of \(\Spec R\).
\end{corollary}

\begin{proof}
Every generic point is a prime of \(R\), and full support contains every prime.
\end{proof}

\begin{theorem}[Support after a quotient]\label{w27:thm:quotient_support}
Let \(R\) be Noetherian, let \(I\subseteq R\) be an ideal, and let \(M\) be a finite \(R\) module. Under the canonical identification
\[
\Spec(R/I)\cong V(I)\subseteq\Spec R,
\]
one has
\[
\boxed{
\Supp_{R/I}(M/IM)
=
\Supp_R(M)\cap V(I).
}
\]
\end{theorem}

\begin{proof}
Let \(\frakp\supseteq I\). Localizing gives
\[
(M/IM)_{\frakp}
\cong
M_{\frakp}/I_{\frakp}M_{\frakp}.
\]
If \(M_{\frakp}=0\), the quotient is zero. If \(M_{\frakp}\neq0\), then
\(I_{\frakp}\) lies in the maximal ideal of the local ring \(R_{\frakp}\). Nakayama's lemma shows that
\(M_{\frakp}/I_{\frakp}M_{\frakp}\neq0\). The stated equality follows.
\end{proof}

\begin{definition}[Ordinary patching datum]\label{w27:def:ordinary_patching_datum}
An ordinary patching datum consists of a Noetherian ring \(R_\infty\), an ideal
\(\fraka\subseteq R_\infty\), a finite \(R_\infty\) module \(M_\infty\), and identifications
\[
R\cong R_\infty/\fraka,
\qquad
M\cong M_\infty/\fraka M_\infty.
\]
In automorphy lifting applications, \(R_\infty\) is a patched deformation ring and \(M_\infty\) is a patched automorphic module. The definition itself contains no automorphy assertion.
\end{definition}

\begin{theorem}[Ordinary patching support descent]\label{w27:thm:ordinary_support_descent}
Let \((R_\infty,\fraka,M_\infty,R,M)\) be an ordinary patching datum. If
\[
\Supp_{R_\infty}(M_\infty)=\Spec R_\infty,
\]
then
\[
\boxed{
\Supp_R(M)=\Spec R.
}
\]
Equivalently, if \(M_\infty\) is nearly faithful, then \(M\) is nearly faithful. If \(R\) is reduced, then \(M\) is faithful.
\end{theorem}

\begin{proof}
Apply \cref{w27:thm:quotient_support} with \(I=\fraka\). The support of the quotient is
\[
\Spec R_\infty\cap V(\fraka)=V(\fraka),
\]
which identifies with \(\Spec R\). The remaining statements follow from
\cref{w27:thm:near_faithful_full_support}.
\end{proof}

\begin{corollary}[Componentwise finite level occupancy]\label{w27:cor:componentwise_occupancy}
In the setting of \cref{w27:thm:ordinary_support_descent}, every irreducible component of
\(\Spec R\) is contained in the support of \(M\). In particular, no component of the finite level deformation ring is erased by the quotient from the patched level.
\end{corollary}

\begin{proof}
The module \(M\) has full support by \cref{w27:thm:ordinary_support_descent}.
\end{proof}

\begin{example}[Freeness over auxiliary variables is not enough]\label{w27:ex:freeness_not_support}
Let \(k\) be a field, let \(S=k[[t]]\), and put
\[
R=S[[x]]/(x(x-t)).
\]
The ring \(R\) is reduced and has two irreducible components. Let
\[
M=R/(x)\cong S.
\]
Then \(M\) is free of rank one over \(S\), but
\[
\Supp_R(M)=V(x)
\]
is only one component of \(\Spec R\). Thus freeness over the auxiliary power series ring does not imply full support over the deformation ring.
\end{example}

\begin{proof}
The two nonassociate prime factors \(x\) and \(x-t\) occur with multiplicity one, so the principal quotient is reduced. The displayed isomorphism makes \(M\) free over \(S\). Its annihilator as an \(R\) module is \((x)\), hence
\[
\Supp_R(M)=V(x)
\]
by \cref{w27:thm:finite_module_support}. The generic point \((x-t)\) of the other component does not contain \(x\), so it is not in the support.
\end{proof}

\begin{figure}[t]
\centering
%
\begin{tikzpicture}[x=1cm,y=1cm,
  every node/.style={align=center,font=\rmfamily\small,text=ink},
  tile/.style={fill=KMvizsea!8,draw=KMvizsea!72,line width=.5pt,inner sep=5pt,minimum height=10mm},
  title/.style={font=\rmfamily\itshape\small,text=KMvizsea},
  note/.style={text=muted,font=\rmfamily\footnotesize},
  arr/.style={draw=KMvizsea,line width=.75pt,-{Stealth[length=1.8mm]},shorten <=2pt,shorten >=2pt}]
\node[tile,text width=4.5cm] (n0) at (-4.7,0) {Patched ring \(R_\infty\)};
\node[tile,text width=4.5cm] (n1) at (4.7,0) {Patched module \(M_\infty\)};
\node[tile,text width=4.5cm] (n2) at (-4.7,-2.6) {\(R=R_\infty/\fraka\)};
\node[tile,text width=4.5cm] (n3) at (4.7,-2.6) {\(M=M_\infty/\fraka M_\infty\)};
\draw[draw=KMvizsea,line width=.75pt] (n0)--node[note,above]{full support} (n1);
\draw[draw=KMvizsea,line width=.75pt] (n2)--node[note,above]{full support} (n3);
\draw[arr] (n0)--node[note,right]{quotient} (n2);
\draw[arr] (n1)--node[note,left]{reduction} (n3);
\node[note] at (0,-3.73) {Localization and Nakayama’s lemma keep each fiber over \(V(\fraka)\) nonzero.};
\end{tikzpicture}
\caption{Full support at the patched level descends through the augmentation quotient.}
\label{w27:fig:patching_support_descent}
\end{figure}

\begin{figure}[t]
\centering
%
\begin{tikzpicture}[x=1cm,y=1cm,
  every node/.style={align=center,font=\rmfamily\small,text=ink},
  tile/.style={fill=KMvizsea!8,draw=KMvizsea!72,line width=.5pt,inner sep=5pt,minimum height=10mm},
  title/.style={font=\rmfamily\itshape\small,text=KMvizsea},
  note/.style={text=muted,font=\rmfamily\footnotesize},
  arr/.style={draw=KMvizsea,line width=.75pt,-{Stealth[length=1.8mm]},shorten <=2pt,shorten >=2pt}]
\node[title] at (0,1.45) {\(S=k[[t]],\qquad R=S[[x]]/(x(x-t)),\qquad M=R/(x)\)};
\draw[muted,line width=.85pt] (-6,-1.12)--(-2,1.0) node[right] {\(V(x-t)\)};
\draw[accent,line width=1.8pt] (-6,-.06)--(-2,-.06) node[right] {\(V(x)\)};
\fill[ink] (-4,-.06) circle (2pt);
\node[note] at (-4,-1.58) {The two components of \(\Spec R\)};
\node[tile,text width=5.75cm] at (4,0) {\(M\cong S\) as an \(S\)-module\\[5pt]\(\Supp_R(M)=V(x)\)};
\node[note] at (4,-1.58) {Only the horizontal component is occupied.};
\end{tikzpicture}
\caption{A module can be free over the auxiliary ring while occupying only one deformation component.}
\label{w27:fig:freeness_counterexample}
\end{figure}

Derived patching replaces one module by a perfect complex. The correct support is detected after derived specialization.

\begin{definition}[Derived support]\label{w27:def:derived_support}
Let \(R\) be a commutative ring and let \(C\) be a perfect complex of \(R\) modules. Its derived support is
\[
\Supp_R(C)
=
\left\{
\frakp\in\Spec R:
C\mathbin{\mathop{\otimes}\limits_R^{\mathbf L}}\kappa(\frakp)
\not\simeq0
\right\}.
\]
\end{definition}

\begin{standardfact}[Cohomological description of derived support]\label{w27:fact:derived_support_cohomology}
If \(R\) is Noetherian and \(C\) is perfect, then
\[
\Supp_R(C)
=
\bigcup_i\Supp_R H^i(C).
\]
In particular, derived support is closed and is empty exactly when \(C\simeq0\) \cite{w06:Weibel1994,w27:Eisenbud1995}.
\end{standardfact}

\begin{theorem}[Derived quotient support]\label{w27:thm:derived_quotient_support}
Let \(R\) be a commutative ring, let \(I\subseteq R\) be an ideal, and let \(C\) be a perfect complex over \(R\). Under
\(\Spec(R/I)\cong V(I)\), one has
\[
\boxed{
\Supp_{R/I}
\left(
C\mathbin{\mathop{\otimes}\limits_R^{\mathbf L}}R/I
\right)
=
\Supp_R(C)\cap V(I).
}
\]
\end{theorem}

\begin{proof}
Choose a bounded complex \(P\) of finite projective \(R\) modules representing \(C\). Scalar extension to a commutative \(R\) algebra \(S\) is computed degree by degree as \(S\otimes_RP\); the canonical symmetry of tensor products gives the displayed order \(C\otimes_R^{\mathbf L}S\). Scalar extension preserves the bounds, finite generation, and projectivity of the terms. A derived isomorphism between two such projective models lifts to a homotopy equivalence, which scalar extension preserves. The resulting derived object and its residue field fibers are therefore independent of the chosen model.

Let \(q\in\Spec(R/I)\), and let \(\frakp\) be its inverse image in \(R\). The composite point \(R\to R/I\to\kappa(q)\) has kernel \(\frakp\), so it factors through a field embedding \(\kappa(\frakp)\to\kappa(q)\). The ordinary tensor associator in every degree gives an isomorphism of complexes
\[
\kappa(q)\otimes_{R/I}\bigl((R/I)\otimes_RP\bigr)
\cong\kappa(q)\otimes_RP
\cong\kappa(q)\otimes_{\kappa(\frakp)}
\bigl(\kappa(\frakp)\otimes_RP\bigr).
\]
Extension of fields is faithfully flat. It preserves and reflects exactness in each degree, hence also acyclicity. The left hand complex is thus nonzero in the derived category exactly when the residue field fiber of \(C\) at \(\frakp\) is nonzero. This proves the support identity on corresponding primes. The image of \(\Spec(R/I)\to\Spec R\) is exactly \(V(I)\), giving the stated ambient spectrum equality, including the case \(I=R\).
\end{proof}
%
\begin{workednote}{Where the extra cohomology appears}{2}{2}
Return to \(R=k[t]\) and put \(C=[R\xrightarrow{\,t\,}R]\) in degrees \(-1,0\). Before reduction, the map is injective with cokernel \(k\). The terms are free, so we can compute each derived fiber directly.
\[
 \begin{array}{c@{\qquad}c@{\qquad}cc}
  \text{Point} & \text{Complex} & H^{-1} & H^0\\ \hline
  t=0 & k\xrightarrow{\,0\,} k & k & k\\
  t=1 & k\xrightarrow{\,1\,} k & 0 & 0
 \end{array}
\]
The kernel appears when multiplication by \(t\) becomes zero. Reducing the cokernel alone would miss this extra copy of \(k\). Both calculations locate the same surviving point, as Theorem~\ref{w27:thm:derived_quotient_support} predicts.
\end{workednote}

\Needspace{9\baselineskip}\begin{definition}[Derived patching datum]\label{w27:def:derived_patching_datum}
A derived patching datum consists of a Noetherian ring \(R_\infty\), an ideal
\(\fraka\), a perfect complex \(C_\infty\) over \(R_\infty\), and identifications
\[
R\cong R_\infty/\fraka,
\qquad
C\simeq
C_\infty
\mathbin{\mathop{\otimes}\limits_{R_\infty}^{\mathbf L}}R.
\]
\end{definition}

\begin{theorem}[Derived patching support descent]\label{w27:thm:derived_support_descent}
Let \((R_\infty,\fraka,C_\infty,R,C)\) be a derived patching datum. If
\[
\Supp_{R_\infty}(C_\infty)=\Spec R_\infty,
\]
then
\[
\boxed{
\Supp_R(C)=\Spec R.
}
\]
For every point \(x:R\to E'\) to a field, the derived fiber
\[
C\mathbin{\mathop{\otimes}\limits_{R,x}^{\mathbf L}}E'
\]
is nonzero.
\end{theorem}

\begin{proof}
Apply \cref{w27:thm:derived_quotient_support} to the patched complex and use the actual ring identification \(R\cong R_\infty/\fraka\). Full patched support restricts to \(V(\fraka)\), which corresponds to all of \(\Spec R\). The supplied derived isomorphism with \(C\) preserves this support by the projective model argument in that theorem.

For a field-valued point \(x:R\to E'\), put \(\frakp=\ker x\). The point factors as \(R\to\kappa(\frakp)\to E'\), where the second map is a field embedding. Tensor association on a projective model identifies the fiber at \(x\) with the extension to \(E'\) of the fiber at \(\frakp\). The latter is nonzero by full support. Faithful flatness of the field extension reflects exactness in every degree, so the fiber at \(x\) is nonzero as well. This applies to every field-valued point, with no closed point restriction.
\end{proof}

\begin{corollary}[A nonzero cohomological degree survives]\label{w27:cor:derived_degree_survives}
Under the hypotheses of \cref{w27:thm:derived_support_descent}, for every field-valued point \(x:R\to E'\), there is an integer \(i\) such that
\[
H^i
\left(
C\mathbin{\mathop{\otimes}\limits_{R,x}^{\mathbf L}}E'
\right)
\neq0.
\]
\end{corollary}

\begin{proof}
The derived fiber is nonzero by \cref{w27:thm:derived_support_descent}. If every cohomology object vanished, a cochain model of that fiber would be acyclic. Its image in the derived category would then be zero, a contradiction. Hence some integer degree has nonzero cohomology.
\end{proof}

\begin{remark}
The support theorem does not decide the cohomological degree in which the point occurs. It also does not prove that the surviving class is classical. Those are separate arithmetic inputs.
\end{remark}

\section{Transport through an isomorphism \texorpdfstring{\(R\cong\TT\)}{R equals T}}\label{w27:sec:rt}

An isomorphism between a deformation ring and a Hecke algebra is an exact coordinate change. It transports support and finite presentation data, but it does not create a supported module.

\begin{theorem}[Support and Fitting transport]\label{w27:thm:rt_support_transport}
Let \(\varphi:R\to\TT\) be an isomorphism of Noetherian rings. Let \(M\) be a finite \(\TT\) module, viewed as an \(R\) module through \(\varphi\). Then the homeomorphism
\[
\varphi^*:\Spec\TT\longrightarrow\Spec R
\]
satisfies
\[
\boxed{
\varphi^*\bigl(\Supp_{\TT}(M)\bigr)
=
\Supp_R(M).
}
\]
For every \(j\geq0\),
\[
\boxed{
\varphi
\left(
\Fitt_j^R(M)
\right)
=
\Fitt_j^{\TT}(M).
}
\]
\end{theorem}

\begin{proof}
Localization commutes with transport along an isomorphism, so a localization of \(M\) vanishes on one side exactly when the corresponding localization vanishes on the other. This proves the support identity. A finite presentation matrix over \(R\) is carried entry by entry to a presentation matrix over \(\TT\). The minors generating each Fitting ideal are therefore carried to the corresponding minors.
\end{proof}

\begin{corollary}[Full support is invariant under \texorpdfstring{\(R\cong\TT\)}{R equals T}]\label{w27:cor:rt_full_support}
In the setting of \cref{w27:thm:rt_support_transport}, \(M\) has full \(R\) support if and only if it has full \(\TT\) support.
\end{corollary}

\begin{proof}
Apply the support homeomorphism in \cref{w27:thm:rt_support_transport}.
\end{proof}

\begin{proposition}[A quotient can erase a component]\label{w27:prop:quotient_erases_component}
Let
\[
R=k[[x,y]]/(xy)
\]
and let
\[
\TT=R/(x)\cong k[[y]].
\]
Viewed as an \(R\) module, \(\TT\) has support \(V(x)\), which misses the generic point \((y)\) of the other irreducible component. Thus a surjection \(R\twoheadrightarrow\TT\) does not by itself imply full component occupancy.
\end{proposition}

\begin{proof}
The annihilator of the \(R\) module \(\TT\) is \((x)\). Hence its support is \(V(x)\) by \cref{w27:thm:finite_module_support}. The prime \((y)\) does not contain \(x\), so it is not in this support.
\end{proof}

\begin{theorem}[Field fiber criterion]\label{w27:thm:field_fiber_criterion}
Let \(R\) be a commutative ring, let \(M\) be a finite \(R\) module, and let
\(x:R\to E'\) be a homomorphism to a field. Put \(\frakp=\ker x\). Then
\[
\boxed{
M\otimes_{R,x}E'\neq0
\quad\Longleftrightarrow\quad
\frakp\in\Supp_R(M).
}
\]
\end{theorem}

\begin{proof}
The map \(x\) factors through the local ring \(R_{\frakp}\) and then through an embedding of the residue field \(\kappa(\frakp)\) into \(E'\). Since \(M\) is finite, Nakayama's lemma gives
\[
M_{\frakp}\neq0
\quad\Longleftrightarrow\quad
M\otimes_R\kappa(\frakp)\neq0.
\]
Extension of scalars from \(\kappa(\frakp)\) to \(E'\) preserves nonzero vector spaces.
\end{proof}

\begin{corollary}[Supported deformation points give nonzero Hecke fibers]\label{w27:cor:supported_hecke_fiber}
Let \(R\cong\TT\), and let \(M\) be a finite Hecke module. If a point
\(x:R\to E'\) lies in \(\Supp_R(M)\), then the corresponding Hecke fiber
\[
M\otimes_{\TT,x}E'
\]
is nonzero.
\end{corollary}

\begin{proof}
Transport the support through \cref{w27:thm:rt_support_transport}, then apply
\cref{w27:thm:field_fiber_criterion}.
\end{proof}

\begin{figure}[t]
\centering
%
\begin{tikzpicture}[x=1cm,y=1cm,
  every node/.style={align=center,font=\rmfamily\small,text=ink},
  tile/.style={fill=KMvizsea!8,draw=KMvizsea!72,line width=.5pt,inner sep=5pt,minimum height=10mm},
  title/.style={font=\rmfamily\itshape\small,text=KMvizsea},
  note/.style={text=muted,font=\rmfamily\footnotesize},
  arr/.style={draw=KMvizsea,line width=.75pt,-{Stealth[length=1.8mm]},shorten <=2pt,shorten >=2pt}]
\node[tile,text width=4.5cm] (n0) at (-4.7,0) {Deformation ring \(R\)};
\node[tile,text width=4.5cm] (n1) at (4.7,0) {Hecke algebra \(\TT\)};
\node[tile,text width=4.5cm] (n2) at (-4.7,-2.6) {Support in \(\Spec R\)};
\node[tile,text width=4.5cm] (n3) at (4.7,-2.6) {Support in \(\Spec\TT\)};
\draw[arr] (n0)--node[note,above]{ring isomorphism} (n1);
\draw[draw=KMvizsea,line width=.75pt] (n2)--node[note,above]{corresponding loci} (n3);
\draw[arr] (n0)--node[note,right]{} (n2);
\draw[arr] (n1)--node[note,left]{} (n3);
\node[note] at (0,-3.73) {Fitting ideals, point fibers and occupied points correspond under the isomorphism.};
\end{tikzpicture}
\caption{An isomorphism transports occupied support exactly. A quotient can remove a component.}
\label{w27:fig:rt_support_transport}
\end{figure}

\section{Finite Hecke packets and infinite occupancy}\label{w27:sec:hecke_packets}

Finite Hecke carriers admit canonical packets even when the Hecke action is not semisimple. The packets come from the Artin local factors of the finite commutative Hecke algebra.

\begin{standardfact}[Artin decomposition]\label{w27:fact:artin_decomposition}
Let \(E'\) be a field and let \(\TT\) be a finite-dimensional commutative
\(E'\) algebra. Then
\[
\boxed{
\TT
\cong
\prod_{\frakm\in\Max\TT}\TT_{\frakm}.
}
\]
Each factor is an Artin local algebra. Equivalently, there is a unique complete family of central idempotents \((e_{\frakm})\) such that
\[
e_{\frakm}e_{\mathfrak n}=0
\quad(\frakm\neq\mathfrak n),
\qquad
\sum_{\frakm}e_{\frakm}=1,
\]
and \(e_{\frakm}\TT\cong\TT_{\frakm}\) \cite{w27:AtiyahMacdonald1969,w25:Matsumura1989}.
\end{standardfact}

\begin{theorem}[Canonical Hecke packet decomposition]\label{w27:thm:canonical_hecke_packets}
Let \(\TT\) be a finite-dimensional commutative algebra over a field \(E'\), and let \(V\) be a finite \(\TT\) module. Then
\[
\boxed{
V
=
\bigoplus_{\frakm\in\Max\TT}e_{\frakm}V.
}
\]
For every maximal ideal \(\frakm\), the canonical map gives
\[
\boxed{
e_{\frakm}V\cong V_{\frakm}.}
\]
The packet \(e_{\frakm}V\) is nonzero exactly when \(\frakm\in\Supp_{\TT}(V)\).
\end{theorem}

\begin{proof}
The idempotent relations in \cref{w27:fact:artin_decomposition} give the direct sum decomposition. Localization at \(\frakm\) kills every factor except the \(\frakm\) factor, where \(e_{\frakm}\) becomes one. Thus the localization map identifies \(e_{\frakm}V\) with \(V_{\frakm}\). The final statement is the definition of support.
\end{proof}

\begin{corollary}[Simultaneous generalized eigenspaces]\label{w27:cor:simultaneous_generalized_eigenspaces}
Assume that \(E'\) is algebraically closed and that \(\TT\) is generated by commuting operators \(T_1,\ldots,T_d\) on \(V\). For a maximal ideal
\[
\frakm
=
(T_1-\lambda_1,\ldots,T_d-\lambda_d),
\]
there is an integer \(N\geq1\) such that
\[
\boxed{
e_{\frakm}V
=
\left\{
v\in V:
(T_i-\lambda_i)^Nv=0
\text{ for every }i
\right\}.
}
\]
Thus the canonical Artin packet is the simultaneous generalized eigenspace.
\end{corollary}

\begin{proof}
The maximal ideal of the Artin local algebra \(\TT_{\frakm}\) is nilpotent. Hence a common power of every \(T_i-\lambda_i\) kills the local packet. On every other local factor, at least one \(T_i-\lambda_i\) is a unit, so no nonzero vector can satisfy all the displayed nilpotence conditions.

Conversely, suppose every \((T_i-\lambda_i)^N\) kills \(v\). Every monomial of total degree greater than \(d(N-1)\) contains one factor to exponent at least \(N\). Therefore a power of \(\frakm\) kills \(v\), which places \(v\) in the \(\frakm\) primary packet.
\end{proof}

\begin{corollary}[Rank and trace detection in characteristic zero]\label{w27:cor:rank_trace_detection}
Assume that \(E'\) has characteristic zero. For every maximal Hecke packet,
\[
\boxed{
\Tr_{E'}(e_{\frakm}|V)
=
\rank_{E'}(e_{\frakm}|V)
=
\dim_{E'}e_{\frakm}V.
}
\]
In particular, the packet is occupied exactly when its projector has positive rank, equivalently nonzero trace.
\end{corollary}

\begin{proof}
An idempotent linear map has minimal polynomial dividing \(X(X-1)\), which has distinct roots. It is diagonalizable with eigenvalues zero and one. Its trace and rank both equal the multiplicity of the eigenvalue one. A positive integer is nonzero in characteristic zero.
\end{proof}

\begin{remark}
The trace criterion can fail in positive characteristic when the packet dimension is divisible by the characteristic. The rank and localization criteria remain valid.
\end{remark}

\begin{figure}[t]
\centering
\KMchaptergraphic[width=.92\textwidth]{09_hecke_artin_packets.pdf}
\caption{A finite commutative Hecke algebra splits into canonical Artin local packets.}
\label{w27:fig:hecke_artin_packets}
\end{figure}

\begin{figure}[t]
\centering
\KMchaptergraphic[width=.9\textwidth]{10_generalized_eigenspaces.pdf}
\caption{An Artin packet is a simultaneous generalized eigenspace, not necessarily an ordinary eigenspace.}
\label{w27:fig:generalized_eigenspaces}
\end{figure}

\begin{example}[A nonsemisimple Hecke packet]\label{w27:ex:nonsemisimple_hecke_packet}
Let
\[
\TT
=
E'[u]/(u^2)
\times
E'[v]/(v^3)
\]
and let \(V=\TT\) be the regular module. The two canonical central idempotents split
\[
V=V_u\oplus V_v
\]
with dimensions two and three. Multiplication by \(u\) is nilpotent on \(V_u\), and multiplication by \(v\) is nilpotent on \(V_v\). Neither local factor is semisimple, but the two maximal Hecke packets are isolated exactly by the Artin idempotents.
\end{example}

\begin{proof}
The product decomposition gives the two central idempotents \((1,0)\) and \((0,1)\). Their ranges are the two local factors. The classes of \(u\) and \(v\) are nilpotent of orders two and three, respectively.
\end{proof}

The next two theorems distinguish a fixed finite carrier from a sequence of changing carriers.

\begin{theorem}[Nested packets in one finite carrier]\label{w27:thm:nested_finite_carrier}
Let \(V\) be a finite-dimensional vector space. Let \(e_1,e_2,\ldots\) be idempotents such that
\[
e_{m+1}e_m=e_me_{m+1}=e_{m+1}
\]
for every \(m\). If \(e_mV\neq0\) for every \(m\), then the descending chain stabilizes and
\[
\boxed{
\bigcap_{m\geq1}e_mV
\neq0.
}
\]
\end{theorem}

\begin{proof}
The displayed relations give
\[
e_{m+1}V\subseteq e_mV.
\]
The nonnegative dimensions form a nonincreasing sequence of positive integers, so they eventually become constant. Once two consecutive dimensions agree, the corresponding inclusion is equality. Thus the ranges stabilize at a nonzero subspace, which is their intersection.
\end{proof}

\begin{corollary}[Finite witness of incompatibility]\label{w27:cor:finite_witness_incompatibility}
Under the hypotheses of \cref{w27:thm:nested_finite_carrier}, if
\[
\bigcap_{m\geq1}e_mV=0,
\]
then \(e_mV=0\) for some finite \(m\).
\end{corollary}

\begin{proof}
This is the contrapositive of \cref{w27:thm:nested_finite_carrier}.
\end{proof}

\begin{figure}[t]
\centering
\KMchaptergraphic[width=.9\textwidth]{11_finite_occupancy_staircase.pdf}
\caption{Nested nonzero packets in one finite carrier stabilize after finitely many steps.}
\label{w27:fig:finite_occupancy_staircase}
\end{figure}

\begin{definition}[Stable core]\label{w27:def:stable_core}
Let
\[
V_1\longleftarrow V_2\longleftarrow V_3\longleftarrow\cdots
\]
be an inverse system of finite-dimensional vector spaces. For \(n\geq m\), write
\(f_{n,m}:V_n\to V_m\). The stable core at level \(m\) is
\[
Y_m
=
\bigcap_{n\geq m}\im(f_{n,m}).
\]
\end{definition}

\begin{lemma}[Surjectivity on stable cores]\label{w27:lem:stable_core_surjectivity}
For every \(m\), the transition map \(V_{m+1}\to V_m\) induces a surjection
\[
\boxed{
Y_{m+1}\twoheadrightarrow Y_m.
}
\]
\end{lemma}

\begin{proof}
Fix \(y\in Y_m\). For \(n\geq m+1\), let
\[
A_n
=
\left\{
z\in\im(f_{n,m+1}):
f_{m+1,m}(z)=y
\right\}.
\]
Each \(A_n\) is a nonempty affine subspace of \(V_{m+1}\), and the sequence
\((A_n)\) is descending. A descending sequence of affine subspaces in a finite-dimensional vector space stabilizes whenever every term is nonempty. Choose an element in its stable value. It lies in \(Y_{m+1}\) and maps to \(y\).
\end{proof}

\begin{theorem}[Nonzero stable core criterion]\label{w27:thm:nonzero_stable_core}
Let \((V_m)\) be an inverse system of finite-dimensional vector spaces. If
\[
Y_m\neq0
\]
for every \(m\), then
\[
\boxed{
\varprojlim_mV_m
\neq0.
}
\]
More precisely, the inverse limit contains a compatible sequence whose first coordinate is any prescribed nonzero element of \(Y_1\).
\end{theorem}

\begin{proof}
Choose \(0\neq y_1\in Y_1\). By \cref{w27:lem:stable_core_surjectivity}, choose recursively
\(y_{m+1}\in Y_{m+1}\) mapping to \(y_m\). Every \(y_m\) is nonzero because it maps to the nonzero vector \(y_1\). The sequence \((y_m)\) is a nonzero element of the inverse limit.
\end{proof}

\begin{corollary}[Surjective systems]\label{w27:cor:surjective_inverse_system}
If every transition map \(V_{m+1}\to V_m\) is surjective and every \(V_m\) is nonzero, then the inverse limit is nonzero.
\end{corollary}

\begin{proof}
Surjectivity gives \(Y_m=V_m\). Apply \cref{w27:thm:nonzero_stable_core}.
\end{proof}
%
\begin{workednote}{A line survives every transition}{2}{3}
Put \(V_m=k^2\) at every level. Let each transition send \((x,y)\) to \((x,0)\). Every composite of positive length has image \(k\times\{0\}\), so \(Y_m=k\times\{0\}\) for every \(m\). Compatibility forces each second coordinate to vanish and all first coordinates to agree.
\[
 \varprojlim_m V_m=\bigl\{((a,0),(a,0),\ldots)\mid a\in k\bigr\}.
\]
No transition reaches \((0,1)\). On the surviving line each map is the identity. This is the surjectivity used in Theorem~\ref{w27:thm:nonzero_stable_core}. If we replace every transition by zero, all the spaces stay two-dimensional and the limit vanishes.
\end{workednote}

\begin{example}[Tail escape in an infinite carrier]\label{w27:ex:tail_escape}
Let \(V=\ell^2(\NN)\), and let \(P_m\) be the orthogonal projection onto the closed span of
\[
e_m,e_{m+1},e_{m+2},\ldots.
\]
Every range \(P_mV\) is nonzero and the ranges are nested, but
\[
\boxed{
\bigcap_{m\geq1}P_mV=0.
}
\]
Thus the finite carrier hypothesis in \cref{w27:thm:nested_finite_carrier} cannot be removed.
\end{example}

\begin{proof}
A vector in every tail range has its first \(m-1\) coordinates equal to zero for every \(m\). All of its coordinates vanish.
\end{proof}

\begin{figure}[t]
\centering
\KMchaptergraphic[width=.9\textwidth]{12_stable_core_inverse_limit.pdf}
\caption{Changing finite carriers require a nonzero stable core, not only nonzero individual levels.}
\label{w27:fig:stable_core_inverse_limit}
\end{figure}

\begin{figure}[t]
\centering
\KMchaptergraphic[width=.88\textwidth]{13_tail_escape.pdf}
\caption{Nested nonzero ranges can escape to infinity in an infinite-dimensional carrier.}
\label{w27:fig:tail_escape}
\end{figure}

\section{Pointwise automorphy from support}\label{w27:sec:pointwise}

Support produces a nonzero Hecke fiber. A realization theorem is still required to turn that fiber into a classical automorphic representation and to identify its Galois representation.

\begin{definition}[Automorphic Hecke datum]\label{w27:def:automorphic_hecke_datum}
An automorphic Hecke datum consists of the following objects.
\begin{enumerate}
\item A commutative \(\OO\) algebra \(\TT\).
\item A finite \(\TT\) module \(H\), or a perfect \(\TT\) complex \(C\), obtained from an automorphic or cohomological carrier.
\item For every unramified place \(v\) outside a finite set, a polynomial
\[
P_v(X)\in\TT[X].
\]
\item A declared characteristic-zero locus on which a nonzero field fiber is known to be classical and is known to carry an attached Galois representation whose Frobenius polynomial at \(v\) is the specialization of \(P_v(X)\).
\end{enumerate}
\end{definition}

For the characteristic-polynomial criterion and its application to compatible systems, see \cite[Fact~2.5 and Remark~2.31]{w27:Gee2022}. We state the density and semisimplicity hypotheses explicitly.

\begin{standardfact}[Chebotarev and Brauer Nesbitt identification]\label{w27:fact:chebotarev_brauer_nesbitt}
Let \(E'\) be a Hausdorff topological field of characteristic zero, with continuous ring operations. Let
\[
\rho_1,\rho_2:G_{F,S}\longrightarrow\GL_n(E')
\]
be continuous semisimple representations. If their characteristic polynomials agree at every Frobenius element outside a density zero exceptional set, then
\[
\boxed{\rho_1\cong\rho_2.}
\]
This follows from Chebotarev density and the Brauer Nesbitt theorem
\cite{w27:BrauerNesbitt1941,w27:Neukirch1999,w27:Gee2022}.
\end{standardfact}

\begin{theorem}[Support gives a Hecke eigensystem]\label{w27:thm:support_gives_hecke_system}
Let \(R\cong\TT\), let \(H\) be a finite \(\TT\) module, and let
\(x:R\to E'\) be a field-valued point. If
\[
\ker x\in\Supp_R(H),
\]
then
\[
\boxed{
H_x:=H\otimes_{\TT,x}E'\neq0.
}
\]
Every element of \(\TT\) acts on \(H_x\) through the scalar prescribed by \(x\).
\end{theorem}

\begin{proof}
Nonvanishing follows from \cref{w27:cor:supported_hecke_fiber}. The tensor product relation
\[
th\otimes1=h\otimes x(t)
\]
shows that \(t\in\TT\) acts through \(x(t)\).
\end{proof}

\begin{theorem}[Pointwise Galois realization]\label{w27:thm:pointwise_galois_realization}
Let \(E'\) be a Hausdorff topological field of characteristic zero, with continuous ring operations. Require both \(\rho_x=x\circ\rho_R\) and the attached representation below to be continuous. Assume the following data.
\begin{enumerate}
\item A represented deformation ring \(R\) with universal representation
\[
\rho_R:G_{F,S}\longrightarrow\GL_n(R).
\]
\item An isomorphism \(R\cong\TT\).
\item An automorphic Hecke datum \((\TT,H,(P_v))\).
\item A characteristic-zero point \(x:R\to E'\) lying in \(\Supp_R(H)\).
\item A classical automorphic representation \(\pi_x\) occurring in the fiber \(H_x\), together with a semisimple attached representation
\[
\rho_{\pi_x}:G_{F,S}\longrightarrow\GL_n(E')
\]
whose unramified characteristic polynomial is \(x(P_v(X))\).
\item Equality
\[
\det\left(X-\rho_x(\Frob_v)\right)=x(P_v(X))
\]
for \(\rho_x=x\circ\rho_R\) at every unramified place in a Chebotarev dense set.
\end{enumerate}
Then
\[
\boxed{
\rho_x^{\mathrm{ss}}
\cong
\rho_{\pi_x}.
}
\]
If \(\rho_x\) is irreducible, then \(\rho_x\cong\rho_{\pi_x}\).
\end{theorem}

\begin{proof}
The coefficients of the characteristic polynomials of \(\rho_x\) and \(\rho_{\pi_x}\) are continuous and constant on conjugacy classes. Their equality on the declared dense union of Frobenius conjugacy classes therefore extends to every element of \(G_{F,S}\), by Hausdorffness. A semisimplification has the same characteristic polynomials as the original representation. The algebraic Brauer Nesbitt input in \cref{w27:fact:chebotarev_brauer_nesbitt} thus gives \(\rho_x^{\mathrm{ss}}\cong\rho_{\pi_x}\). If \(\rho_x\) is irreducible, it is already semisimple.
\end{proof}

\begin{corollary}[Full support gives pointwise automorphy on the realized locus]\label{w27:cor:full_support_pointwise_automorphy}
In the setting of \cref{w27:thm:pointwise_galois_realization}, suppose
\[
\Supp_R(H)=\Spec R.
\]
For every characteristic-zero point \(x:R\to E'\) with \(\ker x\in U\subseteq\Spec R\), assume the coefficient topology and continuity hypotheses of \cref{w27:thm:pointwise_galois_realization} and the declared classicality and Galois realization input. Then every such point is automorphic in the precise sense of \cref{w27:thm:pointwise_galois_realization}.
\end{corollary}

\begin{proof}
Every point of \(U\) lies in the support, so \cref{w27:thm:support_gives_hecke_system} gives a nonzero Hecke fiber. Apply the declared realization input and then \cref{w27:thm:pointwise_galois_realization}.
\end{proof}

\begin{theorem}[Derived pointwise realization]\label{w27:thm:derived_pointwise_realization}
Let \(e:R\cong\TT\), and let \(C\) be a perfect automorphic Hecke complex with full derived support. Choose a bounded finite projective model for \(C\), supported in degrees \([a,b]\). For every characteristic-zero point \(x:R\to E'\), write \(y=x\circ e^{-1}\). Then some integer \(i\in[a,b]\) has
\[
H^i\left(C\mathbin{\mathop{\otimes}\limits_{\TT,y}^{\mathbf L}}E'\right)\neq0.
\]
Every \(t\in\TT\) acts on this cohomology through \(y(t)\).

For the realization conclusion, give \(E'\) a Hausdorff topological field structure. Supply a universal representation \(\rho_R\), a continuous specialization \(\rho_x=x\circ\rho_R\), and a semisimplification of \(\rho_x\). Suppose its characteristic polynomials on a Chebotarev dense set are \(y(P_v(X))\). Let the declared classicality range contain \([a,b]\). Assume that every nonzero Hecke eigensystem in that range is realized by a classical automorphic representation occurring in that degree, with a continuous semisimple attached representation whose characteristic polynomials on the same dense set are \(y(P_v(X))\). With the standard Chebotarev density and Brauer Nesbitt inputs of \cref{w27:fact:chebotarev_brauer_nesbitt}, the specialization \(\rho_x\) is automorphic after semisimplification. If \(\rho_x\) is irreducible, it is itself isomorphic to the attached representation.
\end{theorem}

\begin{proof}
Full derived support gives a nonzero fiber at \(y\). Scalar extension of the chosen projective model preserves its degree bounds. Its cohomology therefore vanishes below \(a\) and above \(b\). Since vanishing in every degree is equivalent to being zero in the derived category, some degree \(i\in[a,b]\) has nonzero cohomology. Choose a nonzero vector in that cohomology module.

Multiplication by \(t\in\TT\) is a cochain endomorphism of the original model. In the scalar extension the tensor relation identifies this endomorphism with \(y(t)\) times the identity. Passing to the derived category and then to cohomology preserves this equality. Thus the chosen vector is a common Hecke eigenvector with character \(y\).

The interval inclusion puts this eigensystem in the declared classicality range. Apply the realization input to obtain an occurring automorphic representation and its continuous semisimple attached representation. Its Frobenius characteristic polynomials agree with those of \(\rho_x\) on the prescribed dense set. Continuity extends the equality to every group element. The supplied semisimplification preserves these polynomials, so the general Brauer Nesbitt input gives an invertible linear intertwiner. If \(\rho_x\) is irreducible, it is already semisimple and the same comparison applies directly.
\end{proof}

\begin{remark}
Derived support does not identify the cohomological degree, Hodge type, or classical weight of the surviving eigensystem. Those properties must come from the external local and global realization theorem.
\end{remark}

\begin{figure}[t]
\centering
\KMchaptergraphic[width=.94\textwidth]{16_pointwise_automorphy.pdf}
\caption{Support gives a nonzero Hecke fiber. Classicality and Galois realization complete the pointwise argument.}
\label{w27:fig:pointwise_automorphy}
\end{figure}

\section{Compatible systems and companion completion}\label{w27:sec:compatible}

Pointwise automorphy at one coefficient place and existence of companions at other coefficient places are different statements. They meet only after a common algebraic Frobenius spine has been fixed.

\begin{definition}[Algebraic Frobenius spine]\label{w27:def:frobenius_spine}
An algebraic Frobenius spine consists of a number field \(L\), a finite set of places \(S\) of \(F\), and polynomials
\[
P_v(X)\in L[X]
\]
for every finite place \(v\notin S\), together with any additional local labels required by the declared compatibility problem.
\end{definition}

\begin{definition}[Finite companion forest]\label{w27:def:companion_forest}
Fix a coefficient place \(\lambda\) of \(L\). A finite companion forest for the spine is an inverse system of finite sets
\[
X_{\lambda,1}
\longleftarrow
X_{\lambda,2}
\longleftarrow
X_{\lambda,3}
\longleftarrow\cdots
\]
whose points are admissible realizations modulo \(\lambda^m\), with edges given by reduction. A complete realization is admissible for this forest when all its finite reductions belong to the displayed levels; the empty level obstruction below concerns this declared admissibility problem.
\end{definition}

\begin{theorem}[Companion branch criterion]\label{w27:thm:companion_branch_criterion}
Suppose every level \(X_{\lambda,m}\) is finite and nonempty, and every point reduces along the displayed forest to the fixed residual root. Then
\[
\boxed{
\varprojlim_mX_{\lambda,m}
\neq\varnothing.
}
\]
\end{theorem}

\begin{proof}
The disjoint union of the levels is an infinite rooted tree. It is locally finite because every level is finite. It contains a vertex at every depth. König's infinity lemma gives an infinite branch \cite{w27:Diestel2017}. That branch is a point of the inverse limit.
\end{proof}

\begin{corollary}[Empty finite companion obstruction]\label{w27:cor:empty_companion_obstruction}
If \(X_{\lambda,m}=\varnothing\) for some \(m\), then no complete \(\lambda\) adic realization admissible for this forest exists.
\end{corollary}

\begin{proof}
A complete realization would reduce to a point at every finite level.
\end{proof}

Finite forests alone give compatible classes. To obtain actual continuous representations, we use the following explicit coefficient and admissibility data. They also delimit the meaning of completion in the next theorem.

Fix a topological group \(\Gamma\), a finite matrix index set \(D\), and a set \(\Lambda\) of coefficient indices. For each \(\lambda\), let \(\OO_\lambda\) be a commutative ring, complete and separated for a finitely generated ideal \(I_\lambda\), with finite residue ring \(\OO_\lambda/I_\lambda\). Give \(\OO_\lambda\) its ideal adic topology and every quotient its discrete topology. Let
\[
i_\lambda:\OO_\lambda\longrightarrow K_\lambda,
\qquad e_\lambda:L\longrightarrow K_\lambda
\]
be supplied ring homomorphisms, where \(L\) and \(K_\lambda\) are fields, \(K_\lambda\) has a declared topology, and \(i_\lambda\) is continuous.

For every positive integer \(n\), let \(X_{\lambda,n}\) be a finite nonempty set of conjugacy classes of actual continuous representations
\[
\Gamma\longrightarrow\GL_D(\OO_\lambda/I_\lambda^n).
\]
Conjugacy means change of basis by an invertible matrix over that quotient. Assume reduction preserves these sets and that \(X_{\lambda,1}\) consists of the declared residual class. Each admissible class must have a continuous representative. The auxiliary level zero is the unique class over the trivial quotient and imposes no extra occupancy hypothesis.

Choose elements \(\gamma_v\in\Gamma\) on a sample set \(\Omega\), with declared good subsets \(\Omega_\lambda\subseteq\Omega\). In the arithmetic application these are the chosen Frobenius elements at the permitted places. For each \(v\in\Omega_\lambda\), supply an integral polynomial \(P_{\lambda,v}\in\OO_\lambda[X]\) such that
\[
i_\lambda(P_{\lambda,v})=e_\lambda(P_v)\quad\text{in }K_\lambda[X].
\]
Here and below a ring homomorphism applied to a polynomial acts on its coefficients. Assume every representative of every class in \(X_{\lambda,n}\) has characteristic polynomial \(P_{\lambda,v}\bmod I_\lambda^n\) at \(\gamma_v\). Also supply a subgroup \(H_\lambda\leq\Gamma\) on which all these finite representations are trivial. This is an inertia condition when \(H_\lambda\) is the specified inertia subgroup.

Finally, put
\[
B_\lambda=\OO_\lambda[x_{g,a,b}:g\in\Gamma,\ a,b\in D].
\]
For each declared local condition index \(u\), supply an ideal \(J_{\lambda,u}\subseteq B_\lambda\). Evaluation at a representation sends \(x_{g,a,b}\) to its \((a,b)\) matrix entry at \(g\). Assume that evaluation at every admissible finite representative kills \(J_{\lambda,u}\), with polynomial coefficients reduced modulo \(I_\lambda^n\). For this class based theorem, the equations must hold in every admissible frame. A condition imposed only in one chosen frame needs a separate compatible frame argument. No arbitrary arithmetic condition is identified with such an ideal without a separate argument.

\begin{theorem}[Conditional simultaneous companion completion]\label{w27:thm:simultaneous_companion_completion}
Under the coefficient and finite admissibility hypotheses above, one can choose continuous representations
\[
\rho_\lambda:\Gamma\longrightarrow\GL_D(\OO_\lambda)
\qquad(\lambda\in\Lambda)
\]
whose reduction class belongs to \(X_{\lambda,n}\) for every positive \(n\). They retain the declared residual class. After applying \(i_\lambda\), they are continuous, trivial on \(H_\lambda\), and satisfy
\[
\det\!\left(X- i_\lambda(\rho_\lambda(\gamma_v))\right)
=e_\lambda(P_v),\qquad v\in\Omega_\lambda.
\]
Their integral evaluation points factor through every actual quotient \(B_\lambda/J_{\lambda,u}\).
\end{theorem}

\begin{proof}
The finitely generated ideal and finite residue ring give finite coefficient quotients at every precision. An individual conjugacy class has finitely many frames because the group of invertible basis matrices over each quotient is finite. Thus the finitely many admissible classes give a finite nonempty set of actual continuous representations at each positive level. Continuity is invariant under conjugation. Reduction gives total maps between these sets. Compactness, as in \cref{w27:thm:companion_branch_criterion}, selects strictly compatible representatives. This step neither assumes transition surjectivity nor lifts a prescribed conjugating matrix.

Completeness and separatedness identify \(\GL_D(\OO_\lambda)\) with the compatible inverse limit of the quotient matrix groups. Lift entries and inverse entries to construct this identification. The two reduction and reconstruction identities hold entrywise. Finite quotient continuity implies continuity for the ideal adic topology, including the matrix inverse, so the reconstructed representation is continuous.

Each coefficient of its characteristic polynomial agrees with the prescribed integral coefficient modulo every positive power of \(I_\lambda\). Separatedness gives equality of the full polynomials. The same argument applied to the matrix entries of \(\rho_\lambda(g)-1\) gives triviality on \(H_\lambda\). Continuous coefficient change and the matching equations for \(P_{\lambda,v}\) give the asserted common spine over the local fields.

For \(p\in J_{\lambda,u}\), evaluation commutes with reduction. Its value is zero modulo every positive power of \(I_\lambda\), hence is zero integrally by separatedness. Therefore the evaluation homomorphism kills the whole ideal and factors uniquely through \(B_\lambda/J_{\lambda,u}\). Choose a realization for each \(\lambda\).
\end{proof}

The quotient conclusion is a proved effectivity statement for the declared polynomial relations. For local conditions presented by continuous maps from represented local rings, \cref{w27:cor:simultaneous_local} also accounts for the closed ideal generated by their defining ideals. Neither statement constructs a deformation ring for a condition that has not been shown representable. Hodge conditions, Weil--Deligne conditions, integral lifts of arbitrary Frobenius polynomials, and the finite occupancy hypotheses still require their own arithmetic inputs. The theorem retains a residual conjugacy class, not a prescribed residual matrix frame, and asserts no uniqueness up to integral conjugacy.

\begin{standardfact}[Strict compatibility and one member determination]\label{w27:fact:strict_compatibility}
A strictly compatible semisimple system is determined at every coefficient place by its common unramified characteristic polynomials. If an automorphic representation gives a compatible system with the same polynomials, then Chebotarev density and Brauer Nesbitt identify the two systems member by member after semisimplification
\cite{w26:Serre1977,w27:BarnetLambGeeGeraghtyTaylor2014}.
\end{standardfact}

\begin{theorem}[One member propagation in a fixed system]\label{w27:thm:one_member_propagation}
Let
\[
\{\rho_\lambda\}_{\lambda\in\Lambda}
\]
be a semisimple strictly compatible system with Frobenius spine \((P_v)\). Suppose that for one coefficient place \(\lambda_0\), the representation \(\rho_{\lambda_0}\) is identified with the Galois representation attached to an automorphic representation \(\pi\). Assume that the compatible system attached to \(\pi\) has the same polynomials \(P_v(X)\). Then for every \(\lambda\in\Lambda\),
\[
\boxed{
\rho_\lambda
\cong
\rho_{\pi,\lambda}^{\mathrm{ss}}.
}
\]
\end{theorem}

\begin{proof}
For every \(\lambda\), the two semisimple representations have the same unramified characteristic polynomials at all places outside one finite set. Apply \cref{w27:fact:chebotarev_brauer_nesbitt}.
\end{proof}

\begin{remark}
The theorem propagates automorphy inside a compatible system that already exists. It does not construct a missing coefficient place member and does not prove universal companion existence.
\end{remark}

\begin{proposition}[Finite Frobenius separator]\label{w27:prop:finite_frobenius_separator}
Let \(t_1,\ldots,t_r\) be linearly independent functions on a set \(\Omega\) with values in a field \(E'\). Then there are points
\(\omega_1,\ldots,\omega_r\in\Omega\) such that the matrix
\[
\left(t_i(\omega_j)\right)_{j,i}
\]
is invertible. In particular, when the trace functions of finitely many compatible constituents are linearly independent on the unramified Frobenius set, finitely many Frobenius traces recover their multiplicities in any known semisimple carrier.
\end{proposition}

\begin{proof}
Let
\[
W
=
\operatorname{span}
\left\{
(t_1(\omega),\ldots,t_r(\omega)):\omega\in\Omega
\right\}
\subseteq E'^r.
\]
If \(W\neq E'^r\), a nonzero linear functional on \(E'^r\) would vanish on every evaluation vector, giving a nontrivial linear relation among the functions. Thus \(W=E'^r\). Choose \(r\) evaluation vectors forming a basis.
\end{proof}

\begin{figure}[t]
\centering
\KMchaptergraphic[width=.94\textwidth]{14_companion_spine.pdf}
\caption{Under the coefficient and effectivity hypotheses of \cref{w27:thm:simultaneous_companion_completion}, local companion branches realize the Frobenius spine fixed in advance.}
\label{w27:fig:companion_spine}
\end{figure}

\section{The coefficient prime two}\label{w27:sec:two}

The auxiliary augmentation algebra works at every coefficient prime. What changes at two is the availability of integral character projectors and, in many applications, the residual image and local deformation hypotheses.

\begin{proposition}[Failure of integral sign projectors]\label{w27:prop:dyadic_sign_projectors}
Let \(C_2=\langle g\rangle\). Over \(\QQ_2\), the two sign projectors are
\[
\boxed{
e_+=\frac{1+g}{2},
\qquad
e_-=\frac{1-g}{2}.
}
\]
Neither belongs to \(\ZZ_2[C_2]\). After reduction modulo two,
\[
\boxed{
\FF_2[C_2]
\cong
\FF_2[X]/(X^2),
\qquad
X=g-1.
}
\]
This ring is local and has no nontrivial idempotents.
\end{proposition}

\begin{proof}
The displayed rational elements are the unique primitive idempotents because they project to the two characters of \(C_2\). Their coefficients contain \(1/2\), so they are not integral. In characteristic two,
\[
(g-1)^2=g^2-2g+1=0.
\]
The map \(X\mapsto g-1\) gives the displayed isomorphism. The quotient by \((X)\) is \(\FF_2\), and \((X)\) is nilpotent. Thus the ring is local.
\end{proof}

\begin{corollary}[Dyadic coinvariant recovery]\label{w27:cor:dyadic_coinvariant_recovery}
Let \(\Delta\) be a finite two-group, let \(\Lambda=\OO[\Delta]\) with \(\OO\) a finite extension of \(\ZZ_2\), and let \(M\) be finite free over \(\Lambda\). Then
\[
\boxed{
M\otimes_{\Lambda,\epsilon}\OO
\cong
M/\fraka M
}
\]
is free over \(\OO\) of the same \(\Lambda\) rank. No semisimple character decomposition is required.
\end{corollary}

\begin{proof}
Use the right module convention fixed in \cref{w27:sec:auxiliary}. Quotienting by all balancing relations identifies \(M\otimes_{\Lambda,\epsilon}\OO\) with \(M/\fraka M\), without any commutativity assumption on \(\Delta\). Applying \(\epsilon\) to the coordinates of a finite \(\Lambda\) basis gives an \(\OO\) basis with the same index set.
\end{proof}

\begin{remark}
The corollary is an algebraic statement about augmentation and coinvariants. It does not supply a coefficient two adequacy theorem, a local deformation ring with the desired geometry, or a classicality theorem. Those inputs must be checked in the automorphy lifting theorem being used.
\end{remark}

\begin{figure}[t]
\centering
%
\begin{tikzpicture}[x=1cm,y=1cm,
  every node/.style={align=center,font=\rmfamily\small,text=ink},
  tile/.style={fill=KMvizsea!8,draw=KMvizsea!72,line width=.5pt,inner sep=5pt,minimum height=10mm},
  title/.style={font=\rmfamily\itshape\small,text=KMvizsea},
  note/.style={text=muted,font=\rmfamily\footnotesize},
  arr/.style={draw=KMvizsea,line width=.75pt,-{Stealth[length=1.8mm]},shorten <=2pt,shorten >=2pt}]
\node[tile,text width=4.5cm] (n0) at (-4.7,0) {Sign projectors over a field\\of characteristic zero};
\node[tile,text width=4.5cm] (n1) at (4.7,0) {Integral augmentation\\coordinates};
\node[tile,text width=4.5cm] (n2) at (-4.7,-2.6) {Signs agree modulo \(2\)};
\node[tile,text width=4.5cm] (n3) at (4.7,-2.6) {Weighted local conditions};
\draw[arr] (n0)--node[note,above]{avoid division by two} (n1);
\draw[arr] (n0)--node[note,right]{reduction} (n2);
\draw[arr] (n1)--node[note,left]{separate tests} (n3);
\node[note] at (0,-3.73) {Augmentation still works at two. Adequacy and the local geometry require independent hypotheses.};
\end{tikzpicture}
\caption{Augmentation survives at two, while semisimple character projectors and arithmetic hypotheses require separate treatment.}
\label{w27:fig:coefficient_two_boundary}
\end{figure}

\section{Conditional automorphic completion}\label{w27:sec:completion}

We now assemble the preceding statements. The theorem is deliberately written as a chain of gates. Each gate has a distinct mathematical source.

\begin{definition}[Ordinary completion datum at a point]\label{w27:def:ordinary_completion_datum}
An ordinary completion datum at a characteristic-zero point \(x:R\to E'\) consists of the following objects.
\begin{enumerate}
\item A represented global deformation ring \(R\) with declared local quotient conditions and universal representation \(\rho_R\).
\item An ordinary patching datum
\[
(R_\infty,\fraka,M_\infty,R,H)
\]
whose finite level module \(H\) is an automorphic Hecke carrier.
\item Full patched support
\[
\Supp_{R_\infty}(M_\infty)=\Spec R_\infty.
\]
\item An isomorphism
\[
R\cong\TT
\]
with the Hecke algebra acting on \(H\). The \(R\) action on \(H\) supplied by the patched control isomorphism is the restriction of this \(\TT\) action along the displayed isomorphism.
\item An automorphic Hecke datum \((\TT,H,(P_v))\) and a pointwise classicality and Galois realization theorem satisfying all the inputs of \cref{w27:thm:pointwise_galois_realization} for the nonzero fiber at \(x\): an occurring classical automorphic representation with a continuous semisimple attached representation; equality of the characteristic polynomials of both that representation and \(\rho_x=x\circ\rho_R\) with \(x(P_v(X))\) on the same declared Chebotarev dense union of Frobenius conjugacy classes; and the standard semisimplification, density, and general Brauer Nesbitt inputs. The coefficient topology and continuity requirements are retained in \cref{w27:thm:ordinary_conditional_completion}.
\end{enumerate}
\end{definition}

\begin{theorem}[Ordinary conditional automorphic completion]\label{w27:thm:ordinary_conditional_completion}
Let \(x:R\to E'\) admit an ordinary completion datum. Assume \(E'\) is a Hausdorff topological field of characteristic zero with continuous ring operations, and that both \(\rho_x=x\circ\rho_R\) and its attached comparison representation are continuous. Then
\[
\boxed{
H\otimes_{\TT,x}E'\neq0.
}
\]
The specialization
\[
\rho_x=x\circ\rho_R
\]
is identified after semisimplification with the Galois representation attached to a classical automorphic representation in that fiber. If \(\rho_x\) is irreducible, it is itself automorphic.
\end{theorem}

\begin{proof}
Full patched support descends to full support of \(H\) over \(R\) by
\cref{w27:thm:ordinary_support_descent}. The isomorphism \(R\cong\TT\) transports that support by \cref{w27:thm:rt_support_transport}. The field fiber is nonzero by
\cref{w27:thm:support_gives_hecke_system}. The declared classicality and realization theorem supplies an automorphic representation in the fiber and an attached Galois representation. The comparison with \(\rho_x\) follows from \cref{w27:thm:pointwise_galois_realization}.
\end{proof}

\begin{definition}[Derived completion datum at a point]\label{w27:def:derived_completion_datum}
A derived completion datum is defined in the same way, with a perfect patched complex
\(C_\infty\) of full derived support and a finite level automorphic complex
\[
C
\simeq
C_\infty
\mathbin{\mathop{\otimes}\limits_{R_\infty}^{\mathbf L}}R
\]
in place of the ordinary modules. Under the Hecke ring isomorphism \(e:R\cong\TT\), require an actual derived carrier identification between the scalar transport of this finite level complex and the automorphic Hecke complex. This identification retains the \(R\) action induced by patched control as the restriction of the \(\TT\) action along \(e\).
\end{definition}

\begin{theorem}[Derived conditional automorphic completion]\label{w27:thm:derived_conditional_completion}
Let \(x:R\to E'\) admit a derived completion datum, with Hecke identification \(e:R\cong\TT\), and put \(y=x\circ e^{-1}\). Then
\[
\boxed{
C\mathbin{\mathop{\otimes}\limits_{\TT,y}^{\mathbf L}}E'\not\simeq0.
}
\]
Some integer cohomological degree contains a nonzero Hecke eigensystem with character \(y\). Its degree lies between the bounds of any chosen finite projective model for \(C\).

For the conditional conclusion, retain the Hausdorff coefficient topology, continuous specialization, supplied semisimplification, and common Frobenius polynomial hypotheses in \cref{w27:thm:derived_pointwise_realization}. If the declared classicality and Galois realization theorem applies to this eigensystem and supplies an occurring classical automorphic representation with a continuous semisimple attached representation and those Frobenius polynomials, then \(\rho_x\) is automorphic after semisimplification. If \(\rho_x\) is irreducible, it is itself isomorphic to the attached representation. This pointwise applicability condition does not require a uniform classicality assertion in other degrees.
\end{theorem}

\begin{proof}
Full support descends from the patched perfect complex by \cref{w27:thm:derived_support_descent}. Scalar transport through \(e\), followed by the actual derived isomorphism with the automorphic Hecke complex, gives full support for \(C\). Its fiber at \(y\) is therefore nonzero. The bounded model and induced Hecke action argument in \cref{w27:thm:derived_pointwise_realization} supplies a nonzero cohomology eigenvector in an integer degree within the model's bounds.

If realization applies to this eigensystem, it supplies the occurring automorphic object and a continuous semisimple attached representation with the declared Frobenius polynomials. The representation comparison in \cref{w27:thm:derived_pointwise_realization} then identifies the supplied semisimplification of \(\rho_x\) with that attached representation. Only applicability to this eigensystem is used; a classicality theorem for every degree in a prescribed interval is unnecessary.
\end{proof}

\begin{theorem}[Compatible system completion from one automorphic member]\label{w27:thm:system_completion}
Let
\[
\{\rho_\lambda\}_{\lambda\in\Lambda}
\]
be a semisimple strictly compatible system with common Frobenius spine. Suppose the member at \(\lambda_0\) admits an ordinary or derived completion datum and is identified with the Galois representation attached to an automorphic representation \(\pi\). Assume that the compatible system attached to \(\pi\) has the same Frobenius spine. Then
\[
\boxed{
\rho_\lambda
\cong
\rho_{\pi,\lambda}^{\mathrm{ss}}
\quad
\text{for every }\lambda\in\Lambda.
}
\]
\end{theorem}

\begin{proof}
The completion theorem at \(\lambda_0\) gives the automorphic representation \(\pi\). Apply \cref{w27:thm:one_member_propagation} to the two compatible systems.
\end{proof}

\begin{theorem}[Five-gate formulation]\label{w27:thm:five_gate_completion}
Fix a characteristic-zero deformation point \(x:R\to E'\). Give \(E'\) a Hausdorff topological field structure. The conditional argument uses the following five gates.
\begin{enumerate}
\item \textbf{Residual gate.} Residual occupancy in the declared automorphic carrier and representability of the chosen deformation problem are supplied arithmetic inputs. In particular, the deformation ring \(R\) and its universal representation \(\rho_R\) are available.
\item \textbf{Patching gate.} An applicable patching theorem supplies an ordinary finite module or a perfect complex with full patched support, together with the coefficient quotient and the module or derived control isomorphism. Write \(M\) for the resulting finite level carrier over \(R\).
\item \textbf{Comparison gate.} Let \(H\) be a finite ordinary Hecke module or a perfect Hecke complex over \(\TT\). Supply a ring map \(f:R\to\TT\) satisfying
\[
(f^*)^{-1}\bigl(\Supp_R(M)\bigr)\subseteq\Supp_{\TT}(H).
\]
Use ordinary or derived support according to the carrier. Actual scalar extension satisfies this inclusion, as does transport through a ring isomorphism with the corresponding carrier identification.
\item \textbf{Fiber gate.} Supply a Hecke point \(y:\TT\to E'\) with \(y\circ f=x\). Then the fiber of \(H\) at \(y\) is nonzero. It contains a nonzero Hecke eigenvector, in some integer cohomological degree in the derived case, with character \(y\).
\item \textbf{Realization gate.} The declared classicality theorem applies to the resulting eigensystem and supplies an occurring classical automorphic representation \(\pi\), with a continuous semisimple attached representation. Require the specialization \(\rho_x=x\circ\rho_R\) to be continuous and supply its semisimplification. On the same Chebotarev dense set, assume that the characteristic polynomials of both \(\rho_x\) and the attached representation are \(y(P_v(X))\). Retain the standard density and general Brauer Nesbitt inputs of \cref{w27:fact:chebotarev_brauer_nesbitt}.
\end{enumerate}
Then \(\rho_x^{\mathrm{ss}}\) is isomorphic to the representation attached to \(\pi\). If \(\rho_x\) is irreducible, the same conclusion holds for \(\rho_x\) itself.

For propagation, suppose both a semisimple compatible family \(\{\rho_\lambda\}\) containing \(\rho_x\) and a family \(\{\rho_{\pi,\lambda}\}\) attached to this same \(\pi\) already exist. Require the distinguished members to be \(\rho_x\) and its attached representation, respectively. Assume the coefficient, continuity, density, semisimplification and common algebraic Frobenius spine hypotheses of \cref{w27:thm:one_member_propagation}, with that spine agreeing with the specialized Hecke polynomials at the distinguished place. Then
\[
\rho_\lambda\cong\rho_{\pi,\lambda}^{\mathrm{ss}}
\qquad\text{for every }\lambda.
\]
\end{theorem}

\begin{proof}
The residual and representability inputs specify the setting in which the supplied patching theorem applies. The formal deduction begins with its actual rings, carriers and comparison maps. In the ordinary branch, finite generation and full support at finite level follow from the coefficient quotient and module control isomorphism. In the derived branch, the derived control isomorphism gives a perfect finite level model, and \cref{w27:thm:derived_support_descent} gives full support.

The comparison inclusion transports this full support to \(H\). More specifically, \(y\circ f=x\) identifies the contraction of \(\ker y\) with \(\ker x\), so support at the source point gives support at the Hecke point. In the ordinary case, \cref{w27:thm:field_fiber_criterion} gives a nonzero actual tensor fiber. In the derived case, the support criterion gives a nonzero actual derived fiber and hence a nonzero cohomology vector. Its integer degree lies within the bounds of the chosen finite projective model. In both cases, multiplication on the original carrier induces the scalar \(y(t)\) on the specialized vector for every \(t\in\TT\).

Choose this nonzero eigensystem and apply the declared realization theorem to it. No realization statement in other degrees is needed. The two continuous representations have the same characteristic polynomials on the declared dense Frobenius conjugacy classes. Continuity extends their equality to the whole group. The supplied semisimplification preserves those polynomials, and the general Brauer Nesbitt input gives the required invertible linear intertwiner. The irreducible conclusion follows as in \cref{w27:thm:pointwise_galois_realization}.

Finally, retain the same \(\pi\) in its attached family. The distinguished member identities connect both families to the pointwise construction, while the common algebraic spine gives the required Frobenius polynomials at every coefficient place. Apply \cref{w27:thm:one_member_propagation} to these two existing families. The construction does not produce a missing companion or an attached compatible family.
\end{proof}

\begin{figure}[t]
\centering
\KMchaptergraphic[width=.97\textwidth]{17_final_completion.pdf}
\caption{The final theorem is a composition of separate residual, support, comparison, fiber, and realization gates.}
\label{w27:fig:final_completion}
\end{figure}

\section{Scope of the conditional theorem}\label{w27:sec:boundary}

The formal results above sharpen the logical role of patching support, Hecke packets, and compatible systems. They do not replace the arithmetic theorems that supply the gates.

\label{w27:tab:boundary}
We combine represented local conditions by completed quotients and descend full ordinary or derived support through the patching quotient. Representability and full support must be established for the deformation problem at hand. A given isomorphism \(R\cong\TT\) transports support and Fitting data. The Artin decomposition of a finite Hecke algebra alone does not establish occupancy.

A nonzero stable core gives compatible inverse-limit points. One automorphic member determines a fixed compatible system under the stated hypotheses. Neither assertion provides universal companions. At the coefficient prime two, the augmentation and coinvariant arguments still require the residual image, local geometry, and classicality hypotheses.

\begin{remark}
The strongest global conclusion is conditional automorphic realization inside a declared class for which the five gates have been verified. We do not deduce unrestricted global Langlands reciprocity here.
\end{remark}

\begin{remark}
In an example we can check the finite algebra directly. To pass from such a calculation to a global realization we still need the applicable automorphy lifting and classicality results. A universal existence claim also requires an argument that supplies the inputs in every case.
\end{remark}

\section*{Hypotheses and revisions}
We use the local maps and coefficient targets in \cref{w27:prop:global_local_basechange}, the explicit \(r>n\) convention in \cref{w27:thm:higher_fitting_strata} and all pointwise comparison inputs in \cref{w27:def:ordinary_completion_datum}. We also fix a finite ramification set and a coherent geometric Frobenius convention.

The completion block proves \cref{w27:thm:tensor_quotient,w27:prop:global_local_basechange} using actual algebraic tensor products, actual Hausdorff completions, and the actual closed generated ideals. Both inverse laws, continuity in both directions, and the canonical factor maps follow from these maps. An independent comparison with the algebraic inverse limit completion identifies the topology and local ring structure. The global theorem retains continuous local algebra points and their naturality, rather than only an unstructured point existence statement. The empty family retains the scalar adic topology. We treat the zero condition and unit ideal separately.

The preceding Fitting block proves \cref{w27:thm:fitting_support,w27:thm:higher_fitting_strata,w27:prop:fitting_base_change,w27:thm:rt_support_transport}. Its intrinsic Fitting ideals are independent of the chosen finite presentation, including the number of generators and relations. Arbitrary base change, all higher fiber dimension strata, and the complete support and Fitting transport statement follow by transport. The Noetherian and finite module hypotheses of the manuscript provide the finite presentation needed by the general construction.

The proofs of \cref{w27:prop:group_algebra_transfer,w27:thm:coinvariant_recovery,w27:cor:dyadic_coinvariant_recovery} include actual group algebra transfer and augmentation. Coinvariant recovery uses the quotient by all balancing relations, with its universal property proved. In the commutative case, this construction is identified with the ordinary tensor product. The augmentation relations generate exactly the augmentation ideal acting on the module. Applying augmentation to the coordinates of a supplied free basis gives a coefficient basis with the same index set. The right module argument applies to arbitrary groups, including nonabelian two-groups, and includes rank zero.

The proofs of \cref{w27:thm:residual_augmentation_algebra,w27:cor:no_residual_character_splitting,w27:cor:rank_trace_detection,w27:prop:dyadic_sign_projectors} construct the full multivariable truncated polynomial algebra isomorphism and identify its augmentation generators. The residual group algebra is local for abelian \(p\)-groups in characteristic \(p\). For each supplied Hecke idempotent, the trace is the image dimension cast into the coefficient field; occupancy is equivalent to positive rank and, in characteristic zero, nonzero trace. The dyadic calculation gives the two rational sign projectors, proves that neither lies in the integral group algebra, and identifies the residual algebra with \(\FF_2[X]/(X^2)\).

Corollary~\ref{w27:cor:no_residual_character_splitting} holds for every finite \(p\)-group, including nonabelian groups, over every field of characteristic \(p\). The proof uses a finite prime field orbit span and a nonzero fixed vector. The original unrestricted statement is restored, and the earlier explicit abelian restriction is no longer needed.

In \cref{w27:prop:quotient_erases_component,w27:thm:canonical_hecke_packets,w27:cor:simultaneous_generalized_eigenspaces} we construct the formal power series quotient and the canonical Hecke packet maps. In the node \(k[[x,y]]/(xy)\), quotienting by \((x)\) gives \(k[[y]]\), with support \(V(x)\); we identify both irreducible components and the exclusion of the generic point \((y)\). The components can still meet, so this is not a claim that their supports are disjoint.

For the Hecke results, the canonical ring decomposition in \cref{w27:fact:artin_decomposition} remains a declared external input. Its coordinates are the actual localization maps. The module direct sum, the packet identification with the localized module, and the formula \(v\mapsto v/1\) follow by the indicated maps. Nilpotence in the selected Artin local factor, together with invertibility of a generator on each other factor, gives a single positive exponent for the simultaneous generalized eigenspace. The result includes the explicit generators \(T_i-\lambda_i\), agrees with the packet used in the trace theorem, and does not assume semisimplicity.

The revised five-gate statement in \cref{w27:thm:five_gate_completion} holds for both ordinary and derived carriers and for a general support comparison. The comparison is an actual inclusion of subsets of prime spectra, and scalar extension is proved to satisfy it. The coefficient quotient and ordinary or derived control maps yield finite level support; that conclusion is not supplied as a separate patching assumption. The specialized tensor module or derived cohomology supplies an actual nonzero eigenvector. The declared realization theorem is applied to this particular eigensystem, and the resulting representation comparison is an actual invertible linear intertwiner. The system conclusion uses the family attached to the very same automorphic object, with distinguished member identities and a common algebraic polynomial spine.

The original comparison wording did not explicitly supply a compatible Hecke point over the fixed coefficient field. Support preservation alone is insufficient: extension from \(\mathbb Q\) to \(\mathbb Q(i)\) preserves full support, but there is no ring map \(\mathbb Q(i)\to\mathbb Q\) extending the identity. The revision therefore states \(y\circ f=x\) and exposes the arithmetic comparison and existing-family inputs. Residual occupancy, representability and the applicable patching theorem remain supplied arithmetic provenance.

We use the revised forms of \cref{w27:thm:derived_pointwise_realization,w27:thm:derived_conditional_completion}. We prove vanishing outside the bounds of an actual finite projective model and construct a nonzero cohomology vector inside those bounds. The Hecke action is induced from multiplication on the original cochain model, carried through scalar extension and derived localization, and proved to act by the specialized character on actual cohomology. The conditional arithmetic step gives an actual invertible linear intertwiner from the declared realization input and common Frobenius polynomials.

The original formulation of \cref{w27:thm:derived_pointwise_realization} did not ensure that the surviving degree lies in the classicality range. A complex concentrated in degree one has full support over a field, while a classicality condition restricted to degree zero says nothing about its nonzero fiber. The revision requires the declared range to contain the model interval. The conditional conclusion of \cref{w27:thm:derived_conditional_completion} retains applicability at the selected eigensystem itself. Both statements now expose the topology, continuity, semisimplification, and common polynomial inputs needed for the representation comparison. We also require the general support comparison and compatible point of \cref{w27:thm:five_gate_completion}.

We prove \cref{w27:thm:derived_quotient_support,w27:thm:derived_support_descent,w27:cor:derived_degree_survives} by descent. Perfect complexes are actual derived category objects equipped with bounded finite projective models and derived isomorphisms to those models. Scalar extension is constructed on cochain complexes. Its associativity, preservation of homotopy equivalences, and independence under actual derived isomorphisms follow. The quotient support formula uses the actual map of spectra and its image \(V(I)\). Every field-valued point factors through the residue field at its kernel, and faithful flatness of field extensions preserves and reflects acyclicity. The surviving integer degree is expressed using the actual derived cohomology functor, with a corresponding witness in the specialized cochain model. These proofs do not require the external cohomological support description in \cref{w27:fact:derived_support_cohomology}. We still assume the applicable classicality theorems.

We prove \cref{w27:thm:s3_adequacy} directly. We construct the faithful standard representation from the actual permutation module, prove irreducibility after extension to the algebraic closure, and split every group element's characteristic polynomial over \(\FF_7\). The trace zero adjoint is the kernel of matrix trace with its conjugation action, and its sign plus standard decomposition is an actual equivariant linear isomorphism. The averaging proof is connected to Mathlib's actual first group cohomology, while the invariant calculation gives actual degree zero vanishing. Canonical projectors are identified with generalized eigenspace projectors for every positive exponent. Their trace pairings detect every nonzero endomorphism and hence every irreducible adjoint submodule. We evaluate both constituent witnesses and their traces exactly. The adequacy definition remains a cited convention; no external adequacy theorem is assumed in this finite certificate.

We prove the conditional comparisons in \cref{w27:thm:pointwise_galois_realization,w27:cor:full_support_pointwise_automorphy,w27:thm:one_member_propagation,w27:thm:ordinary_conditional_completion,w27:thm:system_completion}. Characteristic polynomial coefficients are continuous by the principal minor formula. Equality on the declared Frobenius conjugacy classes therefore extends to the whole Galois group. The input from finite-dimensional algebra is explicit. A supplied semisimple representative preserves every characteristic polynomial, and a general Brauer--Nesbitt theorem identifies semisimple representations with equal polynomials. We prove independence of this representative and the irreducible conclusion. Construction of semisimplification, the general Brauer Nesbitt theorem, and arithmetic Chebotarev density remain external inputs.

The ordinary completion argument derives finite generation, full finite level support, and an actual nonzero Hecke tensor fiber from the patched support and control isomorphisms. The declared classicality input then supplies the occurring automorphic object and its attached representation. Both existing compatible systems, with their common polynomial spine, are retained as hypotheses in the propagation results. These results do not construct missing companions or an attached compatible system.

The pointwise realization and ordinary completion statements now explicitly require Hausdorff coefficient topology and continuity of the compared representations, including the universal specialization. The corresponding locus statement is restricted to such points. We use the same coefficient topology in \cref{w27:fact:chebotarev_brauer_nesbitt}, which remains an arithmetic input.

The earlier revision made two further substantive corrections. In \cref{w27:cor:componentwise_occupancy}, every irreducible component is contained in the full support. The previous sentence reversed that containment. In \cref{w27:thm:simultaneous_companion_completion}, the coefficient, continuity, integrality, class finiteness, and quotient condition hypotheses are now explicit. Finite forests by themselves establish branches, not all arithmetic effectivity assertions. Corollary~\ref{w27:cor:simultaneous_local} now gives the closed kernel argument and the continuity and uniqueness of its factors.

We use the corrected containment and the restricted simultaneous completion theorem with these additional hypotheses. An unrestricted completion statement still requires further arithmetic arguments.


%

\KMfinish

%% file: src/chapters28-37.tex
\KMstart{28}
\def\KMchap{28}\def\KMguide{kmpart8}\def\KMpart{VIII}\def\KMrunning{Weak realization on split \(G_2\)}\def\KMbridge{For weak realization we prescribe classes at almost all places. How can we recover them from a parameter for a general linear group? For split \(G_2\) we begin with the seven-dimensional standard representation and examine what survives when it splits into several summands.}
\def\chaptername{Chapter 28\space\textperiodcentered\space\S}
\KMarticle
\KMreset{corollary}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{remark}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother


\definecolor{KInk}{gray}{0}
\colorlet{KTeal}{KMteal}
\colorlet{KOchre}{KMrust}
\definecolor{KMuted}{gray}{0.2039}
\definecolor{KRule}{gray}{0.5451}
\colorlet{KWash}{KMmint}
\colorlet{KSand}{KMsand}
\tikzset{
  kfig/.style={x=1cm,y=1cm,font=\small,text=KInk,
    line width=.62pt,line cap=round,line join=round,>={Stealth[length=4.2pt,width=3.6pt]}},
  khead/.style={font=\sffamily\bfseries\footnotesize,text=KTeal},
  knote/.style={font=\footnotesize,text=KMuted},
  karr/.style={->,draw=KTeal,line width=.82pt},
  kaux/.style={draw=KRule,line width=.45pt}
}

\hypersetup{pdftitle={Weak realization on split G2 beyond irreducible standard parameters},
pdfauthor={Komorebi P.},pdfsubject={Conditional automorphic realization and a quadratic line in a spin comparison}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\A}{\mathbb A}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Gm}{\mathbf G_m}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\GSp}{\mathrm{GSp}}
\newcommand{\PGSp}{\mathrm{PGSp}}
\newcommand{\Spin}{\mathrm{Spin}}
\newcommand{\GSpin}{\mathrm{GSpin}}
\newcommand{\spin}{\mathrm{spin}}
\newcommand{\Std}{\mathrm{Std}}
\newcommand{\Ad}{\mathrm{Ad}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Fr}{\mathrm{Fr}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\one}{\mathbf 1}
\setlength{\emergencystretch}{1em}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother

\KMbegin

\hypertarget{work28}{}\label{work28}\pdfbookmark[1]{28. Weak realization on split G2 beyond irreducible standard parameters}{workmark28}

\title[Weak realization on split $G_2$]{Weak realization on split $G_2$ beyond irreducible standard parameters}
\author{Komorebi P.}
\date{December 30, 2026}
\maketitle
\begin{abstract}
We study weak automorphic realization of a prescribed bounded
parameter for split $G_2$ over a number field. For a multiplicity-free
orthogonal standard module $V$, we compare an eight-dimensional
module with $\one\oplus V$ through duality and two square operations.
When $V$ is reducible or has infinite image, we prove that the
comparison forces a character of square one and multiplicity one.
This gives a global similitude twist in a spin lifting argument.
Under a common parameter group, a general linear correspondence
with Ramanujan and the indicated descent inputs, we obtain a cuspidal
realization for every such multiplicity-free orthogonal parameter.
For the remaining parameters we use Levi induction when the
centralizer has positive dimension and a split exceptional theta
integral when the centralizer is finite and a vector is fixed. We also
give applications to split $F_4$ and to chain Levis in types
$E_6$, $E_7$ and $E_8$.
\end{abstract}

\section{The weak realization problem}\label{w28:sec:intro}

Let $F$ be a number field with ring of adeles $\A=\A_F$.
Suppose we are given a continuous homomorphism
\[
             \rho:K_F\longrightarrow G_2(\C)
\]
with relatively compact image. Here $K_F$ is the common parameter
group described below. Write $\rho_v$ for the semisimple class
of $\rho(\Fr_v)$ at a good finite place $v$ of residue cardinality
$q_v$. We seek one automorphic
representation of split $G_2(\A)$ with Satake class $\rho_v$ at
\emph{every} finite place outside a single finite set. We call this
\emph{weak realization}. We allow automorphic subquotients of normalized
parabolic induction. We prescribe no members of the ramified packets.
For an all-place occurrence result under the additional hypotheses
of the marked tower, see \hyperlink{work37}{Chapter~37},
Theorem~\ref{w37:markedocc}. The argument here also addresses
cuspidality in the cases specified below.

Put $V=\Std_7\circ\rho$ and $T=\one\oplus V$. When $V$ is
irreducible, a descent theorem for $\GL_7$ applies once we have
a cuspidal linear realization and an exterior-cube pole. A reducible
$V$ gives an isobaric sum. Our approach in this case begins with
$\Sp_6$ and passes to $\GSp_6$. Its spin lift gives a comparison
with $T$ up to a scalar at each good place. To descend to $G_2$
we need a single global character that removes these scalars.
The main algebraic step is the following result.

\begin{theorem}[Quadratic line]\label{w28:thm:line}
Let $D$ be a compact Lie group acting continuously through compact $G_2$ on
the standard complex seven-dimensional module $V$. Assume that $V$
is a direct sum of pairwise inequivalent irreducible orthogonal
complex modules. Let $R$ be a continuous complex $D$-module of dimension eight
satisfying
\begin{equation}\label{w28:eq:comparison}
 R^\vee\simeq R,\qquad R^{\otimes2}\simeq T^{\otimes2},
 \qquad \Lambda^2 R\simeq\Lambda^2 T.
\end{equation}
If $V$ is reducible or its image is infinite, then $R$ contains
a character $\eta$ with $\eta^2=\one$ and multiplicity one.
\end{theorem}

We allow $\eta=\one$. The conclusion concerns the multiplicity
of the chosen line. The theorem allows finite-image constituents
and characters
in $\Lambda^2V$. In particular it removes the exclusions in the
two sufficient tests of \cite[\S6]{w28:RD}. We prove it in
Sections~\ref{w28:sec:constraints}--\ref{w28:sec:two}. The proof uses
no automorphic assumptions. A separate argument in \cite[\S2]{w28:K2} treats
the finite irreducible case of the spin comparison.

\subsection{Standing hypotheses}\label{w28:sec:inputs}
For the automorphic conclusions we use the following framework.
\begin{enumerate}
\item \emph{Linear correspondence.}
We assume a topological group $K_F$ with good Frobenius
classes $\Fr_v$ and a bijection, up to equivalence, between its
continuous finite-dimensional unitary representations and unitary
isobaric systems on all $\GL_n$ over $F$. Irreducibles correspond
to unitary cuspidal representations. We assume compatibility with
normalized good classes, sums, duals, tensors, determinants and
characters, uniqueness from almost all good classes, and Ramanujan.
Algebraic operations such as exterior powers give actual modules
with the corresponding linear systems. The compatible index-two
subgroups for quadratic extensions in \cite[\S1]{w28:RD} are unnecessary
here.
\item \emph{Poles and induction.}
We use the standard analytic behavior at $1$ of partial linear
$L$-functions, cuspidal support and normalized Levi induction with
the dual Levi map on good classes. In particular we use the existence
of an automorphic subquotient with the prescribed spherical classes
for induction from automorphic Levi data.
\item \emph{Descent and theta lifting.}
For the cuspidal assertion we use generic discrete realization
on $\Sp_6$, extension to similitudes, weak spin lifting and the
descent results specified in Sections~\ref{w28:sec:spin} and
\ref{w28:sec:descent}. For the fixed-vector case we use the global
minimal representation and automorphy inputs in
Appendix~\ref{w28:sec:theta}.
\end{enumerate}
We take the first hypothesis as a whole. Existence of weak linear
transfers alone would give no such common group or dictionary.

\begin{theorem}[Conditional weak realization]\label{w28:thm:main}
Under the preceding hypotheses, every bounded $\rho$ as above
admits a weak realization on split $G_2$. If $V$ is a sum of distinct
irreducible orthogonal complex modules, the realization can be taken
cuspidal without using the fixed-vector argument in
Appendix~\ref{w28:sec:theta}. This condition on $V$ is equivalent to
finiteness of the centralizer of the image in $G_2(\C)$ together
with the absence of a fixed vector in $V$.
\end{theorem}

For the cuspidal assertion, the irreducible constituents of $V$
are distinct and orthogonal. The two cases use different poles.
\begin{center}
\small
\renewcommand{\arraystretch}{1.21}
\begin{tabular}{@{}lll@{}}
\hline
$V$ & Input to descent & Pole at $s=1$\\
\hline
Irreducible & $\GL_7$ cusp & Exterior cube of $V$\\
Reducible & Generic $\PGSp_6$ cusp & Spin after the global twist\\
\hline
\end{tabular}
\end{center}
We prove the cuspidal assertion in Section~\ref{w28:sec:descent} and
complete the proof in Section~\ref{w28:sec:complete}. In
Section~\ref{w28:sec:families} we use the intermediate spin classes to
construct a family on $F_4$. Constructing $\rho$ from an arbitrary
automorphic source remains a separate question.

\section{The simultaneous spin identities}\label{w28:sec:spin}

\begin{lemma}[Pole test]\label{w28:lem:pole}
Under the first two hypotheses of Section~\ref{w28:sec:inputs},
let $U$ be a finite-dimensional unitary $K_F$-module. For every
sufficiently large finite exceptional set $S$ we have
\begin{equation}\label{w28:eq:pole}
      -\ord_{s=1}L^S(s,U)=\dim U^{K_F}.
\end{equation}
\end{lemma}
\begin{proof}
Decompose $U$ into irreducibles. Each copy of $\one$ contributes
a simple pole of the partial zeta function. We use holomorphy and
nonvanishing at $1$ for the other unitary cuspidal factors.
Enlarging $S$ removes only good factors regular and nonzero there,
since the good eigenvalues have modulus one. For a module obtained
by a tensor operation we first identify the Euler products in a
right half-plane of absolute convergence. The linear system for
the resulting module then supplies continuation to $1$.
\end{proof}

\begin{proposition}\label{w28:prop:spin}
Assume the standing linear and classical hypotheses. If
$V=\bigoplus_{i=1}^k V_i$ is as in Theorem~\ref{w28:thm:line}, there
exist a globally generic cuspidal representation $\Pi$ of
$\GSp_6(\A)$ with unitary central character $\omega$ and a unitary
$K_F$-module $W$ of dimension eight realizing the good spin classes
of $\Pi$. The projected standard classes are those of $V$, and
\begin{equation}\label{w28:eq:twisted}
 W^{\otimes2}\simeq\omega T^{\otimes2},\qquad
 W^\vee\simeq\omega^{-1}W,\qquad
 \Lambda^2W\simeq\omega\Lambda^2T .
\end{equation}
Here and below juxtaposition with a character denotes a twist.
\end{proposition}
\begin{proof}
\emph{The standard system.}
For each $i$ the dictionary gives a unitary self-dual cusp. Its
partial symmetric square has a pole at $1$ by
Lemma~\ref{w28:lem:pole} applied to $\Sym^2 V_i$. Thus the cusps have
orthogonal type, are distinct and have product of central characters
one since $\det V=1$. With trivial Arthur strings they form a
generic discrete parameter for split $\Sp_6$. We use the
classification and generic descent of \cite{w28:Arthur,w28:GRS} in the form
recalled in \cite[proof of Theorem~3.3]{w29:JL} and
\cite[proof of Lemma~3.9]{w28:CG}. Its packet contains a globally
generic cusp $\sigma$ with this standard system.

\emph{Extension to similitudes.}
The inclusion $\Sp_6\hookrightarrow\GSp_6$ is injective and induces
an isomorphism on derived groups. By \cite[Theorem~1.1.1]{w30:LS}
we can choose a cuspidal extension whose restriction contains
$\sigma$. Equivalently, the construction in \cite[proof of
Theorem~6.8]{w28:CG} uses \cite[Lemmas~5.2--5.3]{w28:Xu} with compatible
central character. The parabolic unipotent radicals on the two
sides coincide, so cuspidality is imposed by the same constant
terms.

\emph{Genericity.}
The good projected classes agree by
\cite[Proposition~3.2]{w28:CG}. In particular every cuspidal constituent
of the restriction has the same good standard classes as $\sigma$.
These determine the generic Arthur parameter here. Indeed an Arthur
string of length $d>1$ would contribute an eigenvalue of modulus
$q_v^{(d-1)/2}>1$ by Ramanujan, whereas $V$ is bounded. The
length-one blocks are then determined by isobaric uniqueness.
Thus \cite[Lemma~3.9(i)]{w28:CG} allows us to take a globally
generic cusp in the same near-equivalence class. This preserves
the good classes and, by uniqueness for Hecke characters, the
central character. A real norm twist through the similitude $\nu$
makes the central character $\omega$ unitary if necessary and
leaves the restriction unchanged. Denote the result by $\Pi$.

We apply \cite[Theorem~6.3]{w28:CG} to obtain a weak spin lift on
$\GL_8$. The statement of \cite[Theorem~6.8]{w28:CG} concerns a
self-dual cusp on $\PGL_7$ and a lift on $\SL_8$. Our use of its
proof for the extension step allows a reducible isobaric sum here.

\emph{Scalar ambiguity.}
The dual projection $\GSpin_7(\C)\to\SO_7(\C)$ has scalar kernel.
We use the convention in which its Clifford norm corresponds to
$\omega$ and a twist through $\nu$ acts on spin by that character.
Lift $G_2$ to $\Spin_7$. The spin representation restricts to the
scalar and imaginary parts of the octonions, hence to
$\one\oplus\Std_7$. A conjugator in the odd orthogonal group
can be multiplied by $-I$ to correct its orientation. Thus, after
conjugation, any lift of the prescribed projected class differs
from this one by a scalar $z_v$. On spin this scalar acts by $z_v$
and its Clifford norm is $z_v^2$. Writing $\omega_v$ for the
unramified value on a uniformizer gives
\[
        \spin(\Pi_v)\sim z_v T_v,\qquad z_v^2=\omega_v .
\]
We have made no compatible choice of the square roots.

\emph{Recovering a unitary module.}
All these spin eigenvalues have modulus one. Write the cuspidal
support of the linear lift using unitary cusps with real norm
exponents $s_i$. By Ramanujan each corresponding block of good
eigenvalues has radius $q_v^{-s_i}$. Thus for every block
\[
  q_v^{-s_i}=1,\qquad q_v>1 \quad\Longrightarrow\quad s_i=0.
\]
This gives a unitary isobaric system and hence $W$. Squaring, dualizing and taking the
exterior square give the three good-class comparisons in
\eqref{w28:eq:twisted}. Isobaric uniqueness and the dictionary promote
each to an isomorphism of modules. We need no joint density
assertion for Frobenius classes.
\end{proof}

Let $J$ be the compact Lie closure of the joint image of
$(V,W,\omega)$. All the intertwiners just constructed extend to
$J$. On the compact double cover
\begin{equation}\label{w28:eq:cover}
 D=\{(j,z)\in J\times U(1):z^2=\omega(j)\},
 \qquad R=z^{-1}W,
\end{equation}
we use $z$ also for the tautological character and pull back
$V,T,W$ along the first projection. Equations~\eqref{w28:eq:twisted}
give exactly \eqref{w28:eq:comparison}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[kfig]
 \node[khead] at (0,2.35) {Two lifts in $D$};
 \node[khead] at (3.4,2.35) {Two signs};
 \node[khead] at (7.8,2.35) {One value on $J$};
 \foreach \y/\s/\t/\p in {1.62/{z}/{\eta(d)}/{d=(j,z)},0/{-z}/{-\eta(d)}/{\iota d=(j,-z)}}{
  \node (lift) at (0,\y) {$\p$};
  \node[fill=KWash,minimum width=1.03cm,minimum height=6.5mm] (left) at (2.30,\y) {$\s$};
  \node at (3.20,\y) {$\cdot$};
  \node[fill=KSand,minimum width=1.48cm,minimum height=6.5mm] (right) at (4.32,\y) {$\t$};
  \draw[karr] (1.17,\y)--(left.west);
  \draw[draw=KTeal,line width=.82pt] (right.east)--(5.4,\y)--(6.01,.81);
 }
 \fill[KTeal] (6.01,.81) circle[radius=1.25pt];
 \draw[karr] (6.01,.81)--(6.60,.81);
 \node[above,knote] at (2.3,.52) {$z$ on $D$};
 \node[above,knote] at (4.32,.52) {line $\eta$};
 \draw[KRule,dashed] (-.1,1.22)--(-.1,.42);
 \node[anchor=east,knote] at (-.2,.81) {$\iota$};
 \node at (7.86,.81) {$\lambda(j)=z\,\eta(d)$};
 \node[knote] at (7.86,.08) {$\lambda(j)^2=\omega(j)$};
\end{tikzpicture}
\caption{The cover and the twist. Put $\iota=(1,-1)$. If $R$
contains the quadratic line of Theorem~\ref{w28:thm:line}, then
$\eta(\iota)=-1$. The two evaluations of $z\eta$ agree over $j$.}
\label{w28:fig:twosigns}
\end{figure}

Figure~\ref{w28:fig:twosigns} explains why we look for a quadratic
line on the cover. We will use the resulting character on $J$
in Section~\ref{w28:sec:descent}.

\section{Constraints on the two modules}\label{w28:sec:constraints}

We now work with an arbitrary compact Lie group $D$ as in
Theorem~\ref{w28:thm:line}. We write $+$ for direct sum in decompositions
and identify isomorphic modules. Use the real model of imaginary
octonions for $V$ and complexify when counting constituents.
Each irreducible summand is preserved by the real structure, since
it is self-dual, unitary and occurs once. The invariant cross
product has $\langle a\times b,c\rangle$ alternating and satisfies
\begin{equation}\label{w28:eq:norm}
 |a\times b|^2=|a|^2|b|^2-\langle a,b\rangle^2
\end{equation}
on the real model. The stabilizer of a real unit vector is $\SU_3$.
Its complexified action on the complement is the sum of the
standard three-dimensional representation and its dual.

\begin{lemma}\label{w28:lem:common}
If $V$ has $k$ irreducible summands, then $T$ and $R$ each have
$k+1$ distinct irreducible orthogonal summands. We have
$\det R=\one$, and for all $g\in D$
\begin{equation}\label{w28:eq:traces}
 \chi_R(g)^2=\chi_T(g)^2,\qquad \chi_R(g^2)=\chi_T(g^2),
\end{equation}
where $\chi_U$ denotes the character of a module $U$.
\end{lemma}
\begin{proof}
By Schur's lemma $(\Lambda^2V)^D=0$. A nonzero fixed vector
would yield a nonzero real fixed vector, and contraction of the
alternating three-form by it would be nonzero by
\eqref{w28:eq:norm}. Thus $V^D=0$ and $T=\one+V$ has the asserted
decomposition. In particular $(\Lambda^2T)^D=0$.

Now $(\Lambda^2R)^D=0$ by \eqref{w28:eq:comparison}. Self-duality
excludes a non-self-dual block unless its dual is also present.
Such a pair contributes an alternating invariant, as does every
symplectic block or repeated orthogonal block. The remaining blocks
are distinct and orthogonal. By self-duality their number equals
$\dim\End_D R=\dim\End_D T=k+1$, using the tensor square.
The determinant has square one, while
$(\det R)^7=\det(\Lambda^2T)=\one$, giving $\det R=\one$.
The first character identity follows from the tensor square.
Subtracting twice the exterior-square character gives the second.
The symmetric squares agree as well.
\end{proof}

Consequently every line of $R$ has square one and occurs once.
It remains to prove the existence of a line. We shall use both
identities in \eqref{w28:eq:traces}, particularly when lifting
involutions in Section~\ref{w28:sec:quaternion}.

For reducible $V$, the dimension count in Figure~\ref{w28:fig:blocks}
forces at least one plane in any line-free $R$. The determinant of that plane
must occur in $\Lambda^2T$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[kfig]
  \node[khead] at (.34,1.00) {$k$};
  \node[khead] at (1.58,1.00) {$k+1$};
  \node[khead] at (5.22,1.00) {Dimension occupied in $R$};
  \node[khead] at (10.67,1.00) {Planes in $R$};
  \draw[kaux] (2.46,.50) -- (9.36,.50);
  \foreach \n in {0,2,4,6,8,10}{
    \draw[kaux] (2.46+.69*\n,.43) -- +(0,.14);
    \node[knote,fill=white,inner sep=1.5pt] at (2.46+.69*\n,.50) {$\n$};
  }
  \foreach \k/\b/\y/\q in {2/3/0/2,2/3/-.74/1,3/4/-1.48/4}{
    \node at (.34,\y) {$\k$};
    \node at (1.58,\y) {$\b$};
    \node at (10.67,\y) {$\q$};
  }
  \foreach \y/\start/\wide in {0/4/4,-.74/2/3,-.74/5/3}{
    \draw[draw=KInk] (2.50+.69*\start,\y-.252)
       rectangle (2.42+.69*\start+.69*\wide,\y+.252);
    \node at (2.46+.69*\start+.345*\wide,\y) {$\wide$};
  }
  \foreach \y/\start in {0/0,0/2,-.74/0,-1.48/0,-1.48/2,-1.48/4,-1.48/6}{
    \draw[draw=KTeal,fill=KWash] (2.50+.69*\start,\y-.252)
       rectangle (3.80+.69*\start,\y+.252);
    \node[text=KTeal] at (3.15+.69*\start,\y) {$2$};
  }
  \node at (.34,-2.22) {$\ge 4$};
  \node at (1.58,-2.22) {$\ge 5$};
  \foreach \start in {0,2,4,6,8}{
    \draw[draw=KOchre,fill=KSand,dashed] (2.50+.69*\start,-2.472)
       rectangle (3.80+.69*\start,-1.968);
    \node[text=KOchre] at (3.15+.69*\start,-2.22) {$\ge 2$};
  }
  \draw[KInk,line width=.95pt] (7.98,.34) -- (7.98,-2.62);
  \node[knote,text=KOchre] at (10.67,-2.22) {impossible};
\end{tikzpicture}
\caption{The first two columns count the blocks of $V$ and $R$.
The solid bars give all partitions of 8 into $k+1$ parts of size
at least 2 for $k=2,3$. Five such parts require dimension at least 10.}
\label{w28:fig:blocks}
\end{figure}

\section{Infinite image and finite constituents}\label{w28:sec:infinite}

\begin{proposition}\label{w28:prop:infinite}
If the image on $V$ is infinite, then $R$ contains a line.
\end{proposition}
\begin{proof}
Put $N=D^\circ$. The two characters in \eqref{w28:eq:traces} agree up
to a constant sign on each component of $D$. Indeed their difference
times their sum vanishes, and a real analytic function on a connected
component that vanishes on a nonempty open set vanishes identically.
On $N$ we can take the positive sign by evaluating at the identity.

Set $R_0=R^N$ and $T_0=T^N=\one+V^N$. Use probability Haar
measure on $N$. Constancy of the sign on
$gN$ gives
\[
 \chi_{R_0}(g)=\int_N\chi_R(gn)\,dn
      =\pm\int_N\chi_T(gn)\,dn=\pm\chi_{T_0}(g),
 \qquad
 \chi_{R_0}^2=\chi_{T_0}^2 .
\]
The dimensions agree, as do the dimensions of the equivariant
endomorphism spaces. Normality makes
each fixed space a sum of a subset of the original blocks.

The real fixed space in the imaginary octonions is closed under
cross products. Two independent vectors generate the imaginary
three-plane of a quaternion algebra. A unit vector perpendicular
to that plane doubles this algebra to all the octonions. Thus
$\dim V^N$ is $0,1,3$ or $7$. The last case gives finite image
since $D/N$ is finite. In the first two cases $R_0$ consists of
one or two lines, respectively. If $\dim V^N=3$ and $V^N$ is
reducible, then $R_0$ has at least three blocks in dimension four, forcing a line.

Suppose $C=V^N$ is irreducible of dimension three. A line-free
$R_0$ would be two irreducible orthogonal planes. Each such plane
has nontrivial quadratic determinant, since $\SO_2$ is abelian.
This determinant occurs in its tensor square. No nontrivial
quadratic character occurs in $(\one+C)^{\otimes2}$, since one
in $C\otimes C$ would give a quadratic self-twist of $C$, impossible
by taking determinants in odd dimension. This contradicts equality
of the squared characters of the fixed spaces.
\end{proof}

\section{Three or more summands}\label{w28:sec:many}

\begin{proposition}\label{w28:prop:many}
If $k\geq3$, then $R$ contains a line.
\end{proposition}
\begin{proof}
If $k\geq4$, at least five blocks in dimension eight force a line.
If $k=3$, a line-free $R$ consists of four irreducible orthogonal
planes. Their determinants give four nontrivial quadratic characters
in $\Lambda^2T$, counted with multiplicity, whose product is one by
Lemma~\ref{w28:lem:common}.

An invariant real plane in $V$ gives its determinant line in $V$
by the cross product, excluding the partition $2+2+3$.
For $1+1+5$ the three lines of $T$ give only three pairs, and
the five-dimensional block admits no nontrivial quadratic
self-twist. For $1+3+3$ the two lines of $T$ give one pair. The
two three-dimensional blocks can be twists of one another by at
most one quadratic character, since two would yield a nontrivial
quadratic self-twist. Neither case supplies four characters.

For $1+2+4$ write $V=\epsilon+E+B$ in order of dimensions. The
plane gives $\det E=\epsilon$. Thus $A=\epsilon+E$ and $B$ both
have determinant one. Since $\dim\Lambda^2A=3$ and $B$ is
irreducible, the cross product on $A$ takes values in $A$.
Alternation now gives $A\times B\subset B$. The map
\[
       A\longrightarrow\mathfrak{so}(B)\simeq\Lambda^2 B,
       \qquad a\longmapsto (b\longmapsto a\times b)
\]
is injective by \eqref{w28:eq:norm} on real vectors followed by
complexification. Hence $\Lambda^2B=A+C$ for an oriented orthogonal
three-dimensional module $C$.

Any character occurs in $B\otimes B$ at most once by Schur's
lemma. Thus the nontrivial quadratic lines of $\Lambda^2 T$ are
three copies of $\epsilon$ and the quadratic lines of $C$. The
three copies come from the pair of lines in $T$, from $\det E$
and from $A\subset\Lambda^2B$. Those in $C$ are distinct,
nontrivial and different from $\epsilon$. There are zero, one
or three of them, since two force a third by the determinant.
In the last case their product is one. Taking four of the available lines, denote the chosen ones from $C$
by $\gamma_i$. The possible products are
\[
\begin{array}{ccl}
 \text{Copies of }\epsilon & \text{Product} & \text{Reason it differs from }\one\\
 \hline
 3 & \epsilon\gamma_1 & \gamma_1\ne\epsilon\\
 2 & \gamma_1\gamma_2 & \gamma_1\ne\gamma_2\\
 1 & \epsilon & \gamma_1\gamma_2\gamma_3=\one,\quad\epsilon\ne\one .
\end{array}
\]
This exhausts the possibilities.
\end{proof}

\section{Two summands}\label{w28:sec:two}

Suppose $k=2$ and $R$ has no line. Its three blocks have dimensions
$2+2+4$ or $2+3+3$. The plane argument above excludes $2+5$ for
$V$. The other two partitions require different restrictions
of the comparison.

\subsection{A quaternion subgroup for the partition \texorpdfstring{$3+4$}{3+4}}\label{w28:sec:quaternion}

Write $V=A+B$ with $\dim A=3$ and $\dim B=4$. By
Proposition~\ref{w28:prop:infinite} we may assume the image $H$ on
$V$ is finite. As above, $A$ is closed under the cross product
and embeds in $\Lambda^2B$. The cross product also gives
$\Lambda^2A\simeq A$ by irreducibility and \eqref{w28:eq:norm}.
Thus $\det A=\det B=\one$. Since $B$ determines $A$, its action
represents $H$ faithfully in $\SO_4$.

\begin{lemma}\label{w28:lem:rotation}
Under the line-free assumption, $H$ contains a subgroup isomorphic
to $Q_8$ and an element $s$ normalizing it and cyclically permuting
its three subgroups of order four. The restriction of $T$ to this
$Q_8$ is regular.
\end{lemma}
\begin{proof}
The two oriented three-dimensional summands of $\Lambda^2B$
arise from the projections $\SO_4\to\SO_3$ with joint kernel
$\{\pm I\}$. Projecting the embedding of $A$ identifies it with
one of the two summands. The determinant of a plane in $R$ gives
a nontrivial quadratic line in $\Lambda^2T$. It cannot occur in
$A$, $B$, $\Lambda^2A$ or $A\otimes B$, the last exclusion by
unequal dimensions. Thus the other projection preserves a real
axis. Its finite image $Q$ is cyclic or dihedral, allowing the
degenerate cases. By irreducibility and the classification of
finite rotation groups, the first image $P$ is $A_4$, $S_4$
or $A_5$.

Let $P_0$ be the image in $P$ of the kernel of $H\to Q$.
Then $P/P_0$ is a quotient of $Q$, hence cyclic or dihedral.
The normal subgroup lists for $A_4,S_4$ force $P_0$ to contain
the normal Klein four group. For $A_5$ we have $P_0=P$ and
use a Klein four group in $A_4\subset A_5$. In each case an
element of $P$ normalizes the chosen four group and cycles its
three involutions.

In $\SO_4=(\SU_2\times\SU_2)/\langle(-1,-1)\rangle$ the
preimage of this four group times the identity is $Q_8$, acting
by one-sided quaternion multiplication. No proper subgroup
surjects onto the four group. Thus $H$ contains this $Q_8$, and
a lift in $H$ of the cycling element gives the required $s$.
On $Q_8$ the module $\one+A$ is the regular representation of
the Klein quotient. The character of $B$ is $-4$ at $c=-1$ and
zero off the center. Adding gives the regular character of $Q_8$.
\end{proof}

\begin{lemma}\label{w28:lem:lift}
In the joint image $L$ of $(V,R)$ there is a copy of $Q_8$
projecting isomorphically onto the subgroup of
Lemma~\ref{w28:lem:rotation} and normalized by a lift of $s$.
\end{lemma}
\begin{proof}
Over the identity of $H$, \eqref{w28:eq:traces} gives trace $\pm8$
on $R$, forcing scalar $\pm I$ by unitarity. Thus $L\to H$ has
central kernel $Z$ of order at most two. Every lift $\tilde c$
of $c$ is an involution, since
$\chi_R(\tilde c^2)=\chi_T(c^2)=8$. For any lift of $i,j$ or $k$
in $Q_8$ the square is a lift of $c$. This square is unchanged on
changing the lift or inverting the generator. A lift $u$ of $s$
cycles the three squares, yet its permutation of the fiber of $c$
has order at most two. Hence the squares coincide.

For lifts $x,y$ of $i,j$ we therefore have
$x^2=y^2=(xy)^2=d$ with $d$ of order two. Since $d$ commutes
with $x,y$, these relations give $yx=dxy$. They give a subgroup
of order at most eight surjecting onto $Q_8$, hence a copy of it.

To arrange stability, order the axes so that
\[
       uxu^{-1}=e_1 y^a,\qquad uyu^{-1}=e_2(xy)^b,
       \qquad a,b\in\{\pm1\},\quad e_1,e_2\in Z.
\]
Replace $x,y$ by $e_2x,e_1e_2y$, respectively. Since $e_i^2=1$,
the new generators satisfy these two equations with both error
factors trivial. The resulting subgroup is normalized by $u$.
\end{proof}

In Figure~\ref{w28:fig:qcycle} we label the nontrivial linear
characters of $Q_8$ in the cyclic order induced by $u$. Every
pair of linear characters corresponds to one edge of the diagram.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[kfig]
  \node[khead] at (1.88,3.75) {Linear characters};
  \node[khead] at (8.02,3.75) {Orbits of two-element subsets};
  \coordinate (a) at (1.88,2.88);
  \coordinate (b) at (3.38,.32);
  \coordinate (c) at (.38,.32);
  \coordinate (o) at (1.88,1.17);
  \draw[KTeal,line width=.88pt] (a)--(b)--(c)--cycle;
  \foreach \v in {a,b,c} {
    \draw[KOchre,densely dashed,line width=.85pt] (o)--(\v);
    \fill[KTeal] (\v) circle (2.25pt);
  }
  \fill[KInk] (o) circle (2.25pt);
  \node[above=2pt] at (a) {$\chi_1$};
  \node[below=1pt] at (b) {$\chi_2$};
  \node[below=1pt] at (c) {$\chi_3$};
  \node[below=1pt] at (o) {$\one$};
  \draw[kaux] (4.06,0)--(4.06,3.20);
  \foreach \x/\i/\j in {5.36/1/2,8.02/2/3,10.68/3/1}{
    \node at (\x,2.86) {$\{\one,\chi_{\i}\}$};
    \node at (\x,1.14) {$\{\chi_{\i},\chi_{\j}\}$};
  }
  \foreach \x in {5.36,8.02}{
    \draw[->,draw=KOchre,densely dashed,line width=.85pt]
       (\x+.76,2.86)--+ (1.14,0);
    \draw[karr] (\x+.86,1.14)--+(.94,0);
  }
  \draw[->,draw=KOchre,densely dashed,rounded corners=4pt,line width=.85pt]
     (10.68,2.56)--(10.68,2.14)--(5.36,2.14)--(5.36,2.56);
  \draw[karr,rounded corners=4pt]
     (10.68,.84)--(10.68,.42)--(5.36,.42)--(5.36,.84);
\end{tikzpicture}
\caption{Conjugation by $u$ fixes the trivial character $\one$
and rotates the three outer vertices. The three spokes and the three sides
form separate cycles of length 3. No pair can be the character
set of a $u$-stable plane.}
\label{w28:fig:qcycle}
\end{figure}

On this copy of $Q_8$ the character of $R$ is regular. By
\eqref{w28:eq:traces} it vanishes off the identity and takes value
eight there. The faithful two-dimensional quaternionic
irreducible occurs twice. Its multiplicity in each orthogonal
block of $R$ is even, since its alternating form requires an
alternating multiplicity space. Thus both copies must occupy a
single four-dimensional block, excluding $2+3+3$. For $2+2+4$
the two planes must divide the four distinct linear characters
between them. Each two-element subset would be stable under $u$,
which cycles the three nontrivial characters and fixes the
trivial one. This is impossible.

\subsection{The index-two stabilizer for \texorpdfstring{$1+6$}{1+6}}\label{w28:sec:index}

Write $V=\epsilon+B$ with $\epsilon$ a nontrivial quadratic
character, $\dim B=6$, and put $N=\ker\epsilon$ in $D$.
Fixing a unit vector puts the image of $N$ in $\SU_3$, so
\[
    B|_N=X+X^\vee,\qquad \dim X=3,\quad\det X=\one.
\]
For a module $U$ write $U_N=U|_N$. Index-two reciprocity gives
\begin{equation}\label{w28:eq:index}
 \dim\End_N U_N=\dim\End_D U+
                  \dim\Hom_D(U,\epsilon U).
\end{equation}
In particular $\dim\End_N B_N\leq2$, so $X,X^\vee$ are
inequivalent irreducibles.

\begin{lemma}\label{w28:lem:planes}
We have $\epsilon R\simeq R$. Every plane of $R$ restricts to
$\alpha+\alpha^{-1}$ for a character $\alpha$ of $N$ with
$\alpha\ne\alpha^{-1}$. The partition $2+2+4$ is impossible.
\end{lemma}
\begin{proof}
For $T_N=2\,\one+X+X^\vee$, one alternating invariant
pairs the trivial lines and the other pairs the two threes.
Counting both types of invariants gives
\begin{align*}
 \dim\End_N T_N&=2^2+1^2+1^2=6,\\
 \dim(\Lambda^2T_N)^N&=\tbinom22+\dim\Hom_N(X,X)=1+1.
\end{align*}
Each nontrivial character in
$T_N^\vee\otimes T_N$ intertwines two of the three-dimensional
summands up to twist, hence has order three by determinants.
In particular no nontrivial quadratic character occurs.

By \eqref{w28:eq:comparison} the same dimensions and exclusion hold
for $R_N$. Formula~\eqref{w28:eq:index} gives
$6=3+\dim\Hom_D(R,\epsilon R)$, so the twist permutes all three
blocks. An irreducible orthogonal plane on $N$ would contribute
its forbidden quadratic determinant. Two distinct self-dual lines
would do the same by their product, while a repeated line violates
\eqref{w28:eq:index} for an irreducible plane on $D$. This proves
the asserted shape of the restriction.

For $2+2+4$ the two planes exhaust the alternating invariants.
The unique four-dimensional block is stable under twisting by
$\epsilon$, so its restriction splits into two inequivalent
conjugate planes by index-two Clifford theory. A dual pair would
add an alternating invariant, as would a self-dual symplectic
constituent. An orthogonal plane has the forbidden determinant.
\end{proof}

It remains to exclude $2+3+3$. Neither odd block is stable under
twisting by $\epsilon$, by determinants. They are exchanged, so
they restrict to the same irreducible orthogonal three-dimensional
module $F_3$, using \eqref{w28:eq:index}. Write
\[
     R_N=\alpha+\alpha^{-1}+2F_3,\qquad \delta=\alpha^2 .
\]
The character $\delta$ is nontrivial and occurs in $\Sym^2 R_N$,
so it is cubic. Up to interchanging $X$ and $X^\vee$, its
occurrence on the $T_N$ side gives two cases.

\smallskip
\noindent\emph{Case 1.} Suppose $X\delta=X$. Then the cross
term $X\otimes X^\vee$ gives one copy of $\delta$ in each of
$\Lambda^2T_N$ and $\Sym^2 T_N$. These are the only copies, since
an exchange twist by $\delta$ in either direction would contradict
$X\ne X^\vee$. In $\Lambda^2R_N$ the character must come from
the cross term $F_3\otimes F_3$, because the lines pair to one
and $\Lambda^2 F_3=(\det F_3)F_3$ is irreducible. It therefore
occurs in $\Sym^2 F_3$ as well. Together with $\alpha^2=\delta$
this already gives excess multiplicity in $\Sym^2R_N$.

\smallskip
\noindent\emph{Case 2.} Suppose $X^\vee=X\delta$. Put
$Y=X\delta^2$. Then $Y$ is self-dual of odd dimension, orthogonal
of determinant one, and has no $\delta$-self-twist. On
$M=\ker\delta$ in $N$ the index-three version of \eqref{w28:eq:index}
sums the intertwining dimensions for $\one,\delta,\delta^2$.
It gives irreducibility of $Y_M$. We have
\[
       T_M=2(\one+Y)|_M,\qquad R_M=2(\alpha+F_3)|_M .
\]
The two halves have equal tensor squares by cancellation. They
then have equal exterior squares by the decomposition
\[
 \Lambda^2(2U)=\Lambda^2 U+(U\otimes U)+\Lambda^2 U
               =2\Lambda^2 U+U^{\otimes2}.
\]
Since $\Lambda^2Y=Y$,
\[
           2Y_M=(\alpha F_3+(\det F_3)F_3)|_M .
\]
Each summand on the right equals $Y_M$. The ratio of $\alpha$
and $\det F_3$ on $M$ has square one, so is trivial by the
odd-dimensional determinant test. By reciprocity $(\det F_3)F_3$
on $N$ differs from $Y$ by a power of $\delta$. Self-duality and
the absence of a cubic self-twist force this power to be trivial.
Agreement on $M$ and squaring on $N$ now give
\[
          (\det F_3)F_3=Y,\qquad
          \alpha=(\det F_3)\delta^{-1}.
\]

For $g\in N\setminus M$ put $y=\chi_Y(g)$. We have
$\delta(g)+\delta(g)^{-1}=-1$, so the characters of $T_N$ and
$R_N$ there are $2-y$ and $(\det F_3)(g)(2y-1)$. Hence
\begin{equation}\label{w28:eq:cubic}
     (2-y)^2=(2y-1)^2,\qquad y\in\{1,-1\}.
\end{equation}
All of $g,g^2,g^4$ lie outside $M$. Since $\Lambda^2Y=Y$,
the trace under squaring is $y^2-2y$. Starting at $-1$ gives
$3$ immediately, and starting at $1$ gives $-1$ and then $3$.
Figure~\ref{w28:fig:traceexit} tracks the cosets and traces in parallel.
This contradicts \eqref{w28:eq:cubic} and rules out the last partition.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[kfig]
 \node[khead,anchor=east] at (0,2.48) {Element};
 \node[khead,anchor=east] at (0,1.82) {Coset};
 \node[khead,anchor=east] at (0,1.01) {Start at $1$};
 \node[khead,anchor=east] at (0,.04) {Start at $-1$};
 \foreach \x/\a/\b in {1.35/g/{gM},4.4/{g^2}/{g^{-1}M},7.45/{g^4}/{gM}}{
   \node at (\x,2.48) {$\a$};
   \node[knote] at (\x,1.82) {$\b$};
 }
 \draw[kaux] (.05,1.5)--(8.55,1.5);
 \foreach \x/\y/\val in {1.35/1.01/1,4.4/1.01/{-1},1.35/.04/{-1}}{
   \node[circle,draw=KTeal,fill=KWash,minimum size=.70cm,inner sep=0pt] at (\x,\y) {$\val$};
   \draw[karr] (\x+.4,\y)--(\x+2.61,\y);
 }
 \foreach \x/\y in {7.45/1.01,4.4/.04}{
  \node[draw=KOchre,fill=KSand,minimum size=.68cm,inner sep=0pt] at (\x,\y) {$3$};
 }
\end{tikzpicture}
\caption{Each arrow sends $y$ to $y^2-2y$. A circle marks an
allowed trace and a square marks a contradiction. The cosets
alternate because $gM$ has order $3$, so the trace restriction
still applies when we reach $3$.}
\label{w28:fig:traceexit}
\end{figure}

The index-two argument used no finiteness hypothesis.

\begin{proof}[Proof of Theorem~\ref{w28:thm:line}]
Proposition~\ref{w28:prop:infinite} gives a line when the image is infinite.
For reducible $V$, Proposition~\ref{w28:prop:many} and the two
cases of this section prove that $R$ contains a line.
Lemma~\ref{w28:lem:common} gives its square and multiplicity.
\end{proof}

\section{The global twist and cuspidal descent}\label{w28:sec:descent}

For the compact form of $G_2$, Eriksson~\cite[Proposition~6.1]{w31:origEriksson2026} gives the same spectral criterion. We use it here for semisimple elements of the complex group.

\begin{lemma}\label{w28:lem:classes}
The spectrum of the seven-dimensional standard representation
determines a semisimple conjugacy class of $G_2(\C)$.
\end{lemma}
\begin{proof}
The cross product and infinitesimal action yield
$\Lambda^2\Std_7=\Std_7+\mathfrak g_2$. Thus the spectrum gives
the two fundamental characters $\chi_7$ and
$\chi_{14}=\chi_{\Lambda^2\Std_7}-\chi_7$. Highest-weight
triangularity shows that these generate the representation ring.
After complexification this is the ring of Weyl-invariant regular
functions on a maximal torus, which separates the Weyl orbits.
\end{proof}

\begin{proposition}\label{w28:prop:twist}
Under the hypotheses of Proposition~\ref{w28:prop:spin}, suppose
that $V$ is reducible or has infinite image. Then a globally
generic cusp on $\PGSp_6(\A)$ realizes the prescribed classes
under $G_2(\C)\hookrightarrow\Spin_7(\C)$. Its partial spin
$L$-function has a simple pole at $1$.
\end{proposition}
\begin{proof}
Apply Theorem~\ref{w28:thm:line} on the cover \eqref{w28:eq:cover}.
The central element $(1,-1)$ acts by $-1$ on $R$, hence also
on the chosen line $\eta$. Thus $z\eta$ is trivial on the kernel
of $D\to J$ and descends to a character $\lambda$ of $J$ satisfying
$\lambda^2=\omega$. Indeed, writing $p:D\to J$ for the projection,
\[
  p^*\lambda=z\eta,\qquad
  (p^*\lambda)^2=z^2\eta^2=p^*\omega .
\]
Pull back to $K_F$ and use the character correspondence. Because $\nu$ on a central scalar is its square,
\[
            \Pi\otimes(\lambda^{-1}\circ\nu)
\]
has trivial central character and descends to a globally generic
cusp of $\PGSp_6$. The good spin module is $W\lambda^{-1}$.
Its pullback to $D$ is $R\eta^{-1}$, so the trivial multiplicity
is exactly one, regardless of the other lines of $R$. The pole
assertion follows from Lemma~\ref{w28:lem:pole}.

In particular every good spin class has eigenvalue one. A
semisimple element of $\Spin_7(\C)$ with this property is
conjugate into $G_2(\C)$, by the group-theoretic observation in
\cite[proof of Proposition~7.10]{w28:CG}. In the compact model it
fixes a real unit spinor, whose stabilizer is $G_2$. The
projection to $\SO_7$ still has the prescribed standard spectrum.
Lemma~\ref{w28:lem:classes} now identifies the class in $G_2$ and
therefore its image in $\Spin_7$, including the central sign.
\end{proof}

\begin{proof}[Cuspidal case of Theorem~\ref{w28:thm:main}]
Suppose first that $V$ is reducible. Apply Proposition~\ref{w28:prop:twist}
and use the globally generic descent of Ginzburg and Jiang
\cite[Theorem~1.1]{w28:GJ} in the form of
\cite[Theorem~6.18 and its proof]{w28:Ch}, also described in
\cite[Theorem~5.1]{w28:Jiang}. For a globally generic cuspidal
representation of $\PGSp_6$, containment of almost all classes
in conjugates of $G_2$ gives a cuspidal weak preimage on split
$G_2$. The partial spin pole used in this descent was obtained
above. Global genericity of the chosen input is essential to this
application.

For irreducible $V$ the linear system on $\GL_7$ is cuspidal.
The invariant alternating three-form gives a partial exterior-cube
pole at $1$ by Lemma~\ref{w28:lem:pole}. In addition, the good classes
are conjugate into $G_2$ by the given $\rho$. These are the two
conditions of \cite[Theorem~1.0.2]{w28:HL}, which gives a globally
generic cuspidal weak preimage. This includes finite irreducible
image without any spin comparison in that case.

In either construction the standard spectrum recovers the
prescribed full class by Lemma~\ref{w28:lem:classes}. Only finitely
many systems entered the comparisons, so the union of their
exceptional sets is finite.
\end{proof}

\section{Completion for bounded parameters}\label{w28:sec:complete}

Let $H$ be the compact closure of the image of $\rho$, conjugated
into compact $G_2$, and let $Z_{G_2}(H)$ denote the centralizer
in $G_2(\C)$. We call $\rho$ elliptic when this centralizer is
finite. From $\Lambda^2V=V+\mathfrak g_2$ we obtain
\begin{equation}\label{w28:eq:central}
    \dim(\Lambda^2V)^H=\dim V^H+\dim Z_{G_2}(H).
\end{equation}
Indeed the invariant subalgebra of $\mathfrak g_2$ is the Lie
algebra of the centralizer. For the orthogonal module $V$,
vanishing on the left is equivalent to the distinct orthogonal
block condition by the argument of Lemma~\ref{w28:lem:common}.
This proves the equivalence in Theorem~\ref{w28:thm:main}.
Figure~\ref{w28:fig:centralizer} organizes the three cases by the
two nonnegative terms in \eqref{w28:eq:central}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[kfig]
 \fill[KWash] (0,.46) rectangle (4.12,2.96);
 \fill[KSand] (.48,0) rectangle (4.12,.46);
 \fill[KInk] (0,0) rectangle (.48,.46);
 \draw[->,KInk] (0,0)--(4.55,0) node[right] {$f$};
 \draw[->,KInk] (0,0)--(0,3.38) node[above] {$d$};
 \node at (2.05,2.10) {$d>0$};
 \node[knote] at (2.05,1.55) {any $f$};
 \node[font=\footnotesize] at (2.26,.22) {$d=0,\ f>0$};
 \node[font=\scriptsize,text=white] at (.24,.23) {$0$};
 \node[knote] at (2.1,-.45) {$f=\dim V^H$};
 \node[knote] at (2.1,-.9) {$d=\dim Z_{G_2}(H)$};
 \draw[KTeal,line width=.9pt] (4.12,2.1)--(5.28,2.1);
 \draw[KOchre,line width=.9pt] (4.12,.23)--(4.56,.75)--(5.28,.75);
 \draw[KInk,line width=.75pt] (.23,0)--(.23,-1.25)--(5.07,-1.25)--(5.28,-.60);
 \node[anchor=west] at (5.35,2.32) {Proper Levi};
 \node[anchor=west,knote] at (5.35,1.87) {Torus or $\GL_2$ induction};
 \node[anchor=west] at (5.35,.97) {Fixed vector};
 \node[anchor=west,knote] at (5.35,.52) {$\PGL_3$ and the $E_6$ kernel};
 \node[anchor=west] at (5.35,-.38) {Distinct orthogonal blocks};
 \node[anchor=west,knote] at (5.35,-.83) {Cuspidal descent};
\end{tikzpicture}
\caption{The two dimensions in the centralizer formula. The
diagram distinguishes zero from positive values only. The origin
is exactly the case $(\Lambda^2 V)^H=0$.}
\label{w28:fig:centralizer}
\end{figure}

\subsection{Positive-dimensional centralizer}
The centralizer is reductive. If it has positive dimension,
the centralizer of a nontrivial torus in it is a proper dual
Levi containing $H$. The possibilities for $G_2$ are a torus
and two types of $\GL_2$. To check the rank-one cases, let
$\alpha$ be the simple root of the Levi and $\beta$ the other
simple root. Then
\[
 m=-\langle\beta,\alpha^\vee\rangle\in\{1,3\},\qquad
 e=\beta+\frac{1+m}{2}\alpha .
\]
The pair $e,e-\alpha$ is a basis of the full character lattice,
which here is the root lattice. Its pairings with
$\alpha^\vee$ are $1,-1$, and its difference is $\alpha$.
This is the $\GL_2$ root datum. The character or $\GL_2$
dictionary followed by normalized induction gives weak realization.

This argument also treats a commuting positive real norm variable
acting by semisimple real weights. When its split part is
nontrivial, centralize its Zariski torus first. The resulting
proper Levi contains the bounded image, and the weights enter
as central norm twists. We evaluate the positive variable at
$q_v^{-1}$.

\subsection{Finite centralizer and a fixed vector}
A fixed real unit vector puts $H$ in $\SU_3$ and gives
\[
       V=\one+X+X^\vee,\qquad \dim X=3,\quad \det X=\one .
\]
If $X$ were reducible, determinant-one block scalars would give
a positive-dimensional centralizer in $\SU_3$. Thus $X$ is
irreducible, yielding a cusp $\tau$ on $\GL_3(\A)$ with trivial
central character, hence on $\PGL_3(\A)$. The long-root
$\SL_3\subset G_2$ is not a Levi. In particular ordinary induction
from a proper Levi does not implement this inclusion.

\begin{proof}[Completion of the proof of Theorem~\ref{w28:thm:main}]
The preceding Levi argument handles every nonelliptic case.
For elliptic $\rho$ without fixed vectors, \eqref{w28:eq:central}
gives precisely the cuspidal case of Section~\ref{w28:sec:descent}.
For an elliptic $\rho$ with a fixed vector apply
Theorem~\ref{w28:thm:theta} in Appendix~\ref{w28:sec:theta} to $\tau$.
Its long-root classes have the required standard spectrum,
including when $X=X^\vee$. Lemma~\ref{w28:lem:classes} finishes
the proof.
\end{proof}

Only the last branch requires the split theta argument. If the
global minimal representation or the automorphy input is withheld,
this branch reduces to a weak long-root lift of the indicated
$\PGL_3$ cusp. We infer no general cuspidality assertion from it.

\subsection{From automorphic sources}
For a transfer from an automorphic source we must also supply
a compatible parameter. For products of general linear, split
symplectic and split odd special orthogonal groups, we may use
the source construction of \cite[\S3]{w28:RD} as an additional input.
For clarity, the classical cuspidal support there uses Arthur
strings $U_i[d_i]$. Writing $\operatorname{sgn}$ for the sign
of the invariant form, we have
\[
  \operatorname{sgn}(U_i)\,(-1)^{d_i-1}
     =\operatorname{sgn}(\text{dual standard space}).
\]
Lemma~\ref{w28:lem:pole} identifies the sign on each actual irreducible
module from its symmetric or exterior square. Tensor it with
$\Sym^{d_i-1}$ of the standard Arthur $\SL_2$, evaluated on
$\operatorname{diag}(t^{1/2},t^{-1/2})$. The forms and central
characters then give the required form and determinant. General
linear support, central norm shifts and the dual Levi maps restore
the other factors. In these classical dual groups standard spectra
determine the semisimple classes by signed permutations.

Given this source construction, composition with an algebraic
dual-group homomorphism to $G_2$ with trivial extra Weil action
gives weak transfer by the preceding arguments. We make no such
claim about arbitrary sources, unspecified Weil actions or
even orthogonal orientation data.

\section{Further exceptional targets}\label{w28:sec:families}

\subsection{A commuting character in \texorpdfstring{$F_4$}{F4}}
On the dual side let $r:G_2\hookrightarrow F_4$ be the octonion
embedding. The physical Levi $\GSp_6$ has dual Levi $\GSpin_7$ of
type $B_3$. Write $i^*:\C^\times\to\GSpin_7(\C)$ for the central
cocharacter dual to the similitude. By
\cite[the $E_8$ calculation, p.~14]{w30:SW}, after conjugation
\[
       r(G_2)\subset\Spin_7\subset\GSpin_7\subset F_4,
\]
and $i^*(\C^\times)$ is a maximal torus in the commuting $\SO_3$.

\begin{corollary}\label{w28:cor:F4}
Assume the hypotheses for Proposition~\ref{w28:prop:twist} and
normalized Levi induction. For any Hecke character $\xi$, including
real norm powers, the classes
\begin{equation}\label{w28:eq:family}
             r(\rho_v)\,i^*(\xi_v)
\end{equation}
admit a weak realization on split $F_4$. Here $V$ is a sum of
distinct irreducible orthogonal modules and is reducible or has
infinite image.
\end{corollary}
\begin{proof}
Inflate the cusp of Proposition~\ref{w28:prop:twist} to $\GSp_6$,
twist by $\xi\circ\nu$, and induce to $F_4$ using normalized
induction. The identification in $\Spin_7$ gives precisely
\eqref{w28:eq:family}.
\end{proof}

Ordinary composition takes $\xi=\one$. With
$|\varpi_v|=q_v^{-1}$, the principal commuting factor $i^*(q_v)$
in the $E_8$ Hecke calculation takes $\xi=|\cdot|^{-1}$.
Our construction requires no global nonvanishing of an $E_8$
theta integral.

\begin{proposition}\label{w28:prop:small}
Under the linear dictionary and normalized induction, the conclusion
of Corollary~\ref{w28:cor:F4} also holds if $\rho$ factors through the
long-root $\SL_3$ or the short-root $\GL_2$ Levi of dual $G_2$.
\end{proposition}
\begin{proof}
We construct the prescribed $\Spin_7$ classes on $\PGSp_6$ in
each case, then inflate, twist and induce as above.

For the long-root $\SL_3$ we have $V=\one+X+X^\vee$ with
$\det X=\one$, now allowing reducible $X$. The invariant isotropic
three-space exhibits this $\SL_3$ as the derived group of the
dual Siegel Levi. On the physical side the Levi is
\[
  (\GL_3\times\Gm)/\{(zI,z^2)\}\simeq\GL_3,\qquad
          (a,t)\longmapsto ta/\det a .
\]
The map on the right has the stated kernel and is surjective
by taking $t=\det a$. Use $X$ or its dual according to the
identification, then induce. The lift of the simply connected
$\SL_3$ to $\Spin_7$ is unique. This includes every fixed-vector
image and the long-root Levi of $G_2$.

For the short-root Levi write $\alpha$ short and $\beta$ long.
The weights $\alpha+\beta,2\alpha+\beta$ give a defining plane
$A$, and $0,\pm\alpha$ give $\Ad A$, the trace-free endomorphisms.
Thus $V=A+A^\vee+\Ad A$. The physical two-plane Levi in
$\PGSp_6$ is
\[
       (\GL_2\times\GL_2)/\{(zI,zI)\},
\]
using the middle $\GSp_2=\GL_2$. Its dual consists of pairs with
determinant product one. Changing the second coordinate to its
contragredient gives the equal-determinant convention. In that
convention the Levi over $\GL_2\times\SO_3$ in $\Spin_7$ maps
$(a,b)$ to $(a,\Ad b)$. Explicitly it is
\[
  (\Gm\times\SL_2\times\SL_2)/\langle(-1,-I,-I)\rangle,
              \qquad [t,u,v]\longmapsto(tu,tv).
\]
The projection $[t,u,v]\mapsto(tu,\Ad v)$ has kernel of order
two. Over $\GL_2$ the spin cover extracts the square root of the
determinant, since a plane rotation lifts with half its angle.
Over $\SO_3$ it is the cover $\SL_2$. These restrictions identify
the displayed central cover of the product. The lift
$a\mapsto(a,a)$ is unique by connectedness. In the original
convention use the $\GL_2$ system for $A$ and its contragredient.
Their central characters cancel, so the product descends through
the scalar quotient by Hilbert 90. Induction supplies the promised
$\PGSp_6$ system.
\end{proof}

In Figure~\ref{w28:fig:hex} we write $a=\alpha$, $b=\alpha+\beta$
and $c=2\alpha+\beta$ for three weights of $V$. The differences
among $a,b,-c$ are long roots. The difference $c-b$ is the short
root $\alpha$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[kfig,
  triple/.style={draw=KTeal,line width=.96pt},
  opposite/.style={draw=KOchre,densely dashed,line width=.96pt},
  middle/.style={draw=KInk,line width=.88pt},
  primary/.style={circle,inner sep=0pt,minimum size=5pt,fill=KTeal},
  dualmark/.style={rectangle,inner sep=0pt,minimum size=5.6pt,fill=white,
                    draw=KOchre,line width=.9pt},
  rooted/.style={rectangle,rotate=45,inner sep=0pt,minimum size=4.3pt,
                   fill=KInk}]
  \node[khead] at (0,2.29) {Long-root $\SL_3$};
  \node[khead] at (6.08,2.29) {Short-root $\GL_2$ Levi};
  \draw[kaux] (3.04,2.39)--(3.04,-2.35);
  \foreach \n in {0,6.08}{
    \begin{scope}[xshift=\n cm]
      \draw[kaux] (0:1.63) -- (60:1.63) -- (120:1.63)
          -- (180:1.63) -- (240:1.63) -- (300:1.63) -- cycle;
      \node[right=3pt] at (0:1.63) {$a$};
      \node[above=3pt] at (60:1.63) {$c$};
      \node[above=3pt] at (120:1.63) {$b$};
      \node[left=3pt] at (180:1.63) {$-a$};
      \node[below=3pt] at (240:1.63) {$-c$};
      \node[below=3pt] at (300:1.63) {$-b$};
      \node[above=1pt] at (0,0) {$0$};
    \end{scope}
  }
  \draw[triple] (0:1.63)--(120:1.63)--(240:1.63)--cycle;
  \draw[opposite] (60:1.63)--(180:1.63)--(300:1.63)--cycle;
  \foreach \t in {0,120,240} \node[primary] at (\t:1.63) {};
  \foreach \t in {60,180,300} \node[dualmark] at (\t:1.63) {};
  \node[rooted] at (0,0) {};
  \begin{scope}[xshift=6.08cm]
    \draw[triple] (60:1.63)--(120:1.63);
    \draw[opposite] (240:1.63)--(300:1.63);
    \draw[middle] (0:1.63)--(180:1.63);
    \foreach \t in {60,120} \node[primary] at (\t:1.63) {};
    \foreach \t in {240,300} \node[dualmark] at (\t:1.63) {};
    \foreach \t in {0,180} \node[rooted] at (\t:1.63) {};
    \node[rooted] at (0,0) {};
  \end{scope}
  \foreach \x/\r/\s/\t in {0/X/X^\vee/\one,6.08/A/A^\vee/\Ad A}{
    \begin{scope}[xshift=\x cm]
       \node[primary] at (-1.89,-2.27) {};
       \node[right=2pt] at (-1.89,-2.27) {$\r$};
       \node[dualmark] at (-.48,-2.27) {};
       \node[right=2pt] at (-.48,-2.27) {$\s$};
       \node[rooted] at (1.05,-2.27) {};
       \node[right=2pt] at (1.05,-2.27) {$\t$};
    \end{scope}
  }
\end{tikzpicture}
\caption{The triangles give $X$ and $X^\vee$ up to interchange.
On the right the horizontal edges give $A$ and $A^\vee$, and the
diameter gives $\Ad A$.}
\label{w28:fig:hex}
\end{figure}

Gross and Savin~\cite{w28:origGrossSavin1998} use the dual pair in $E_7$ to lift forms from an anisotropic $G_2$ over $\mathbf Q$ to $\PGSp_6$. The next remark concerns the split form of $G_2$.

\begin{remark}\label{w28:rem:finite}
For finite irreducible $V$, the globally generic $G_2$ cusp of
Section~\ref{w28:sec:descent} offers another possible route.
Savin's \cite[Appendix~A, Theorem~A.9]{w28:HKT} gives a nonzero
Whittaker integral for its $E_7$ lift to $\PGSp_6$, and
\cite[Theorem~1.1]{w30:SW} matches the spherical operators. With
automorphy of that lift the cyclic quotient argument in
Appendix~\ref{w28:sec:theta} would suffice. Uniform moderate growth
alone does not give finiteness under the archimedean center, and
we do not extend the totally real or discrete-series hypotheses
in \cite{w28:HKT} to arbitrary infinite places. The finite irreducible
line argument of \cite[\S\S2--3]{w28:K2} instead supplies the missing case of
Proposition~\ref{w28:prop:twist}. Together with
Proposition~\ref{w28:prop:small} it gives \eqref{w28:eq:family} for every
bounded $\rho$ without this extra $E_7$ input.
\end{remark}

\subsection{An independent three-dimensional parameter}
The trace-zero subspace of the exceptional Jordan algebra has
dimension $26$. The determinant cubic restricts nontrivially to
this subspace, as we see at
$\operatorname{diag}(1,1,-2)$. Separating the symmetric scalar
entries from the skew imaginary entries gives the restriction
to $G_2\times\SO_3$
\[
       (\mathbf 7\boxtimes\mathbf 3)
       \ \oplus\ (\one\boxtimes\Sym^2_0\mathbf 3),
\]
where the subscript denotes trace-free tensors. For
\eqref{w28:eq:family} let $\mathcal E_v$ be the seven-dimensional
spectrum, with multiplicities. The $26$ eigenvalues are
\[
 \underbrace{\xi_v\mathcal E_v\ \sqcup\ \mathcal E_v\
                 \sqcup\ \xi_v^{-1}\mathcal E_v}_{3\cdot7}
 \quad\sqcup\quad
 \underbrace{\{\xi_v^{-2},\xi_v^{-1},1,\xi_v,\xi_v^2\}}_{5\text{ entries}} .
\]
For bounded parameters the cubic
gives a partial symmetric-cube pole by Lemma~\ref{w28:lem:pole}, using
self-duality. For the trivial parameter the invariant dimension
is already $\binom{28}{3}=3276$, so this pole cannot detect
ellipticity or by itself provide an automorphic construction.

Replacing the commuting torus by an irreducible $\SO_3$ parameter
preserves the branching and the cubic. The principal norm
specialization does not introduce this independent parameter.
Further cases with positive-dimensional joint centralizer are
treated in \cite{w28:K2}. For an elliptic pair one must still justify
the occurrence of the full simultaneous classes, for example
through a suitable global period or endoscopic realization.

\subsection{Chain Levis in the simply connected groups}

\begin{proposition}\label{w28:prop:chain}
The split simply connected groups $E_6,E_7,E_8$ have Levis
isomorphic to $\GL_{m+1}\times\Gm$ for $m=4,5,6$, respectively.
Under the linear dictionary and normalized induction,
every bounded parameter in one of these dual Levis, up to
conjugacy, has a weak realization on the ambient group.
\end{proposition}
\begin{proof}
Take a longest path in the diagram and omit one end. Order the
remaining chain of $m$ nodes so that the omitted end follows the
last node. The simple coroots are a basis of the physical
cocharacter lattice. Identify the chain coroots with
$e_j-e_{j+1}$ for $1\leq j\leq m$, and the omitted coroot with
$e_{m+1}$. Their pairings with the chain roots are exactly those
of $\GL_{m+1}$, since the omitted end meets only the last node.
Adjust the one remaining coroot by an integral combination of
the $e_j$ to make all its chain pairings zero. Indeed, for
prescribed differences $d_1,\ldots,d_m$ choose
\[
    a_{m+1}=0,\qquad a_j=\sum_{i=j}^m d_i
      \quad\Longrightarrow\quad a_j-a_{j+1}=d_j\quad(1\le j\le m).
\]
Thus consecutive differences map $\Z^{m+1}$ onto $\Z^m$.
The resulting root datum gives the asserted product. Apply the
dictionary to its dual coordinates and induce.
\end{proof}

This includes a seven-dimensional input in the indicated dual
Levi for $E_8$. The calculation uses the simply connected physical
root datum and makes no assertion for arbitrary isogeny forms or
for elliptic parameters of the three ambient groups.

\par\clearpage
\expandafter\xdef\csname KMbackstate28part\endcsname{\number\value{part}}
\expandafter\xdef\csname KMbackstate28chapter\endcsname{\number\value{chapter}}
\expandafter\xdef\csname KMbackstate28section\endcsname{\number\value{section}}
\expandafter\xdef\csname KMbackstate28subsection\endcsname{\number\value{subsection}}
\expandafter\xdef\csname KMbackstate28subsubsection\endcsname{\number\value{subsubsection}}
\expandafter\xdef\csname KMbackstate28equation\endcsname{\number\value{equation}}
\expandafter\xdef\csname KMbackstate28figure\endcsname{\number\value{figure}}
\expandafter\xdef\csname KMbackstate28table\endcsname{\number\value{table}}
\expandafter\xdef\csname KMbackstate28footnote\endcsname{\number\value{footnote}}
\expandafter\xdef\csname KMbackstate28tocdepth\endcsname{\number\value{tocdepth}}
\expandafter\xdef\csname KMbackstate28secnumdepth\endcsname{\number\value{secnumdepth}}
\expandafter\xdef\csname KMbackstate28theorem\endcsname{\number\value{theorem}}
\KMfinish
\KMstart{29}
\def\KMchap{29}\def\KMguide{kmpart8}\def\KMpart{VIII}\def\KMrunning{Spin lines and split \(F_4\)}\def\KMbridge{The spin comparison of \hyperlink{work28}{Chapter~28} leaves a question when the seven-dimensional summand is irreducible with finite image. We recover a stable line in the eight-dimensional module. Its character has square one and supplies the twist used in the conditional transfer to split \(F_4\).}
\def\chaptername{Chapter 29\space\textperiodcentered\space\S}
\KMarticle
\KMreset{corollary}
\KMreset{example}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{remark}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother


\definecolor{KInk}{gray}{0}
\colorlet{KTeal}{KMteal}
\colorlet{KOchre}{KMrust}
\definecolor{KMuted}{gray}{0.2039}
\definecolor{KRule}{gray}{0.5451}
\colorlet{KWash}{KMmint}
\colorlet{KSand}{KMsand}
\tikzset{
  kfig/.style={x=1cm,y=1cm,font=\small,text=KInk,
    line width=.62pt,line cap=round,line join=round,>={Stealth[length=4.2pt,width=3.6pt]}},
  khead/.style={font=\sffamily\bfseries\footnotesize,text=KTeal},
  knote/.style={font=\footnotesize,text=KMuted},
  karr/.style={->,draw=KTeal,line width=.82pt},
  kaux/.style={draw=KRule,line width=.45pt}
}

\hypersetup{pdftitle={Quadratic spin lines and weak transfer to split F4},
 pdfauthor={Komorebi P.},pdfsubject={Spin lifting and weak realization for the commuting product G2 x SO3}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\A}{\mathbb A}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Gm}{\mathbf G_m}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\GSO}{\mathrm{GSO}}
\newcommand{\PSO}{\mathrm{PSO}}
\newcommand{\PO}{\mathrm{PO}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\GSp}{\mathrm{GSp}}
\newcommand{\PGSp}{\mathrm{PGSp}}
\newcommand{\Spin}{\mathrm{Spin}}
\newcommand{\GSpin}{\mathrm{GSpin}}
\newcommand{\Ad}{\mathrm{Ad}}
\newcommand{\Std}{\mathrm{Std}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\ext}{\mathop{\bigwedge}\nolimits}
\newcommand{\fg}{\mathfrak g}
\newcommand{\fso}{\mathfrak{so}}
\newcommand{\ff}{\mathfrak f}
\newcommand{\U}{\mathrm U}
\newcommand{\J}{\mathcal J}
\setlength{\emergencystretch}{1em}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother

\KMbegin

\hypertarget{work29}{}\label{work29}\pdfbookmark[1]{29. Quadratic spin lines and weak transfer to split F4}{workmark29}

\title[Quadratic spin lines and weak transfer to split $F_4$]{Quadratic spin lines and\\weak transfer to split $F_4$}
\author{Komorebi P.}
\date{December 30, 2026}
\maketitle\setstretch{.98}\setlength{\jot}{2pt}
\begin{abstract}
We prove that an eight-dimensional self-dual representation of a compact
group has a unique stable line if its tensor and exterior squares
agree with those of the sum of the trivial representation and an
irreducible orthogonal seven-space of determinant one and finite image.
The character of the line has order at most two. Assuming a common
global parameter group, a general linear correspondence and the stated
descent, spin lifting and induction inputs, we use this result
to obtain weak realization on split $F_4$ for every bounded $G_2$
parameter with an arbitrary commuting torus character. For the
commuting product $G_2\times\SO_3$, we give a pole criterion for
realization through a proper Levi with a bounded inducing parameter.
For some reducible three-spaces we also require packet compatibility
and a lift of an oriented dihedral three-space.
A separate spin comparison treats a dihedral image of order eight.
\end{abstract}

\setlength{\abovedisplayskip}{5pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{5pt plus 2pt minus 2pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt minus 1pt}
\section{Introduction}

Let $F$ be a number field. We seek one automorphic representation whose
unramified Satake classes agree with a prescribed family outside one
finite set of places of $F$. We call this \emph{weak realization} and
allow automorphic subquotients of normalized parabolic induction.
We work with split target groups. All dual groups are complex.

In the octonion model of the dual group of $F_4$ we have a commuting
product
\[
 r(G_2)\times\SO_3\ \subset\ F_4.
\]
After conjugation, $r(G_2)$ lies in $\Spin_7$, the derived group of a
dual Levi $\GSpin_7$. Its scalar cocharacter $i^*$, dual to the
similitude on the physical Levi $\GSp_6$, parametrizes a maximal torus
of the centralizer $\SO_3$ of $r(G_2)$
\cite[\S4.2.4, p.~14]{w30:SW}. This gives two distinct lifting problems.
Even for the torus we must recover the sign of a spin lift.
For a pair in the product the joint centralizer can have positive dimension
when the two factor centralizers are both finite.

\subsection{Arithmetic hypotheses}\label{w29:sec:inputs}
We use the following inputs in the arithmetic arguments.
\begin{enumerate}
\item A common topological group $K_F$ has good Frobenius classes
$\mathrm{Fr}_v$. Its continuous finite-dimensional unitary
representations correspond bijectively, up to equivalence, to unitary
isobaric systems on general linear groups over $F$. Irreducibles
correspond to unitary cuspidal representations. We assume compatibility
with the normalized good classes, direct sums, tensors, duals,
determinants and characters, together with Ramanujan and uniqueness
from almost all good classes. One-dimensional unitary representations
correspond to unitary Hecke characters.
\item We use the standard analytic input for unitary cusps, namely
holomorphy and nonvanishing at $1$ except for the simple pole of the
trivial character. For an actual bounded module $U$, the pole order
of $L^\Sigma(s,U)$ at $1$ is therefore $\dim U^{K_F}$ by direct
decomposition. Here $\Sigma$ includes the archimedean and bad places.
The omitted good factors are regular and nonzero at $1$ by the
tempered normalization. For a tensor operation we first identify
Euler factors in the domain of absolute convergence and then use
the actual module to continue the product.
\item We use generic discrete descent, cuspidal extension to
similitude groups, weak spin lifting and normalized induction as
specified below. In particular we assume the existence of an
automorphic subquotient of the induction with the classes given
by the dual Levi map at almost all places. We use the odd general
spin descent of \cite{w29:HS} for the symplectic similitude Levi.
Section~\ref{w29:sec:packet} states separately the split packet input
and two alternatives for lifting an oriented dihedral three-space.
\end{enumerate}
The common group and the general linear correspondence are hypotheses.
An isolated weak linear transfer would supply neither the full tensor
operations nor the comparison of global modules used here.

\subsection{Results}
A parameter is a continuous homomorphism out of $K_F$. Bounded means
that the closure of its image is compact. We write $\rho_v$ for
evaluation at $\mathrm{Fr}_v$ up to conjugacy and $\xi_v$ for the
unramified value of a Hecke character on a uniformizer. For a bounded
pair $(\rho,c)$ in $G_2\times\SO_3$, put
\[
 H=\overline{(\rho,c)(K_F)},\qquad
 V=\Std_7\circ\rho,\qquad C=\Std_3\circ c,\qquad S=\Sym^2_0 C.
\]
The subscript $0$ denotes the trace-free part. We use compact real
models for geometry and complexifications for irreducibility and
multiplicities. Sums of modules denote direct sums.

\begin{theorem}\label{w29:th:torus}
Under the arithmetic hypotheses of Section~\ref{w29:sec:inputs}, for every
bounded $\rho:K_F\to G_2$ and every Hecke character $\xi$ the classes
\[
                   r(\rho_v)\,i^*(\xi_v)
\]
have a weak realization on split $F_4$. This includes the trivial
character and real powers of the norm. No dihedral or packet input
from Section~\ref{w29:sec:packet} is needed.
\end{theorem}

\begin{theorem}\label{w29:th:product}
Under the same hypotheses, suppose $\dim Z_{F_4}(H)>0$.
If $C$ is irreducible, or if $\dim Z_{G_2}(\rho)>0$, the pair
has a weak realization on split $F_4$. With the packet input and
either lifting input of Section~\ref{w29:sec:packet}, this holds for
every such pair. In each case the realization is obtained by
induction from a proper split Levi with a coherent bounded dual
parameter for the inducing classes.
\end{theorem}

Here coherence means that one homomorphism into the dual Levi gives
all the inducing classes away from a finite set. The homomorphism can
differ from the original pair. In Theorem~\ref{w29:th:test} of Section~\ref{w29:sec:poles} we prove
the converse for this construction and express the criterion by a
partial $L$-function of the source. We do not assume an automorphic
representation on $F_4$ in defining it. Constructing a compatible
parameter from an arbitrary source remains a separate problem.

\section{An eight-space with a quadratic line}

The next theorem requires no arithmetic hypothesis or invariant
three-form. We allow the trivial character when we say quadratic.

\begin{theorem}\label{w29:th:line}
Let $D$ be a compact group. We take its representations to be
continuous. Let $V$ be an irreducible complex orthogonal
seven-space with finite image in $\SO_7$. Put $T=1+V$.
Suppose an eight-dimensional complex representation $R$ of $D$
satisfies
\begin{equation}\label{w29:eq:squares}
 R^\vee\simeq R,\qquad R^{\otimes2}\simeq T^{\otimes2},\qquad
 \ext^2R\simeq\ext^2 T.
\end{equation}
Then $R$ has a unique one-dimensional constituent. It has
multiplicity one, and its character squares to $1$.
\end{theorem}

\begin{lemma}\label{w29:lem:rotations}
If a finite subgroup of $\PO(d)=\mathrm O(d)/\{\pm I\}$ has order
divisible by $7$ and $2\le d\le4$, it has a nontrivial normal
abelian Sylow $7$-subgroup.
\end{lemma}
\begin{proof}
First consider a finite subgroup of $\SO(3)$ of order $m$ divisible
by $7$. Each nonidentity rotation has two fixed poles on the sphere.
The nontrivial point stabilizers are cyclic. Counting pairs of a
pole and a nonidentity element fixing it, with $e_j$ the stabilizer
orders for orbit representatives, gives
\[
                       \sum_j(1-1/e_j)=2-2/m .
\]
There are two or three orbits. With two, both stabilizers have order
$m$. With three, one order is at least $7$ by Cauchy's theorem.
The others must both be $2$, since $1/2+1/3+1/7<1$. The largest
stabilizer then has index two. Its cyclic Sylow $7$-subgroup is
characteristic in it and normal in the rotation group in question,
hence unique.

For $d=2$ use the rotations, of index at most two. For $d=3$ use
$\PO(3)\simeq\SO(3)$. For $d=4$ let $H_0$ be the intersection of the
given subgroup with $\PSO(4)$. Left and right quaternion multiplication
identify $\PSO(4)$ with $\SO(3)\times\SO(3)$. In the two finite
projections let $P_1,P_2$ be the unique cyclic Sylow $7$-subgroups,
possibly trivial. Then
\[
                         H_0\cap(P_1\times P_2)
\]
is abelian and normal in $H_0$. Its index is prime to $7$ by the map
to the product of the two quotients. It is therefore a characteristic
Sylow subgroup of $H_0$. As $H_0$ has index at most two, the result
follows.
\end{proof}

Figure~\ref{w29:fig:poles} gives the three-orbit count for $m=14$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[kfig,
    pole/.style={rectangle,inner sep=0pt,minimum size=5.2pt,fill=KInk},
    first/.style={circle,inner sep=0pt,minimum size=5.2pt,fill=KTeal},
    second/.style={rectangle,inner sep=0pt,minimum size=4.1pt,rotate=45,
      draw=KOchre,line width=.9pt,fill=white}]
  \draw[kaux] (0,0) circle (1.78);
  \draw[KMuted,dashed] (1.78,0) arc [x radius=1.78,y radius=1.068,
                                      start angle=0,end angle=180];
  \draw[KMuted] (-1.78,0) arc [x radius=1.78,y radius=1.068,
                                start angle=180,end angle=360];
  \draw[KInk,densely dashed] (0,-1.424)--(0,1.424);
  \foreach \i in {0,...,13}{
    \coordinate (p\i) at ({1.78*cos(\i*180/7)},{1.068*sin(\i*180/7)});
  }
  \foreach \i/\j in {0/7,1/8,2/9,3/10,4/11,5/12,6/13}
    \draw[kaux] (p\i)--(p\j);
  \draw[KInk,line width=.92pt] (p5)--(p12);
  \foreach \i in {0,2,...,12} \node[first] at (p\i) {};
  \foreach \i in {1,3,...,13} \node[second] at (p\i) {};
  \node[pole] at (0,1.424) {};
  \node[pole] at (0,-1.424) {};
  \node[khead,anchor=west] at (2.93,1.49) {Pole orbit};
  \node[khead] at (5.89,1.49) {Size};
  \node[khead] at (7.12,1.49) {Order $e_j$};
  \node[khead] at (8.77,1.49) {Pairs};
  \draw[kaux] (2.58,1.18)--(9.54,1.18);
  \foreach \which/\row/\desc/\size/\order/\pairs in
      {pole/.86/Axial/2/7/12,first/.26/Vertices/7/2/7,second/-.34/Antipodes/7/2/7}{
    \node[\which] at (2.74,\row) {};
    \node[anchor=west] at (2.93,\row) {\desc};
    \node at (5.89,\row) {$\size$};
    \node at (7.12,\row) {$\order$};
    \node at (8.77,\row) {$\pairs$};
  }
  \draw[kaux] (2.58,-.67)--(9.54,-.67);
  \node at (6.06,-1.21) {$2\cdot6+7\cdot1+7\cdot1=2(14-1)$};
\end{tikzpicture}
\caption{Rotations of a regular heptagon in three-space.
The marked half-turn axis joins a vertex to its antipode.
Each pole contributes $e_j-1$ pairs to the count.}
\label{w29:fig:poles}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{w29:th:line}]
Write $H_V$ for the finite image on $V$. Choose invariant Hermitian
metrics. On the kernel of $D\to H_V$ the trace of $R$ is $8$ or $-8$
by the tensor square. Equality in the unitary triangle inequality
makes the action scalar by signs. In particular the projective action
on each block factors through $H_V$.

\smallskip\noindent\emph{The two blocks.}
Schur's lemma and \eqref{w29:eq:squares}, using self-duality, give
\[
  (\ext^2T)^D=(\ext^2R)^D=0,\qquad
  \dim\End_D T=\dim\End_D R=2.
\]
A symplectic block, a dual pair or a repeated orthogonal block
would give an alternating invariant. Thus $R$ has two distinct
orthogonal irreducible blocks, each with a compact real model.
If neither is a line, the smaller block $A$ has dimension
$2\le d\le4$.

\smallskip\noindent\emph{Restriction to a normal subgroup.}
We claim that every nontrivial normal subgroup $N$ of $H_V$ satisfies
\begin{equation}\label{w29:eq:normal}
                           (\ext^2T)^N=0 .
\end{equation}
The isotypic components of $V|_N$ are transitively permuted by $H_V$.
Write $k$ for their number, $e$ for the common irreducible dimension
and $m$ for the common multiplicity. Primality leaves just
\[
  kem=7,\qquad (k,e,m)\in\{(1,1,7),(1,7,1),(7,1,1)\}.
\]
A single isotypic component of linear type would make $N$ scalar,
impossible by faithfulness since the only
scalar in $\SO_7$ is the identity. This leaves an irreducible
restriction or seven distinct characters. In the second case inversion
permutes the characters and commutes with the transitive action.
An involution on seven points has a fixed point, so all seven
characters are self-inverse. None is trivial by transitivity.
In either case $V^N=0$ and $\ext^2V$ has no invariant, which proves
\eqref{w29:eq:normal}.

The map $H_V\to\PO(d)$ on $A$ must now be injective. On the preimage
of a nontrivial projective kernel the action on $A$ would be scalar
by signs. This would fix all of $\ext^2A$, of positive dimension,
contrary to \eqref{w29:eq:squares} and \eqref{w29:eq:normal}.

\smallskip\noindent\emph{The prime $7$.}
Finally $7$ divides $|H_V|$. Indeed the class sum of a class $B$
acts on $V$ by $|B|\chi_V(B)/7$. This scalar is an algebraic integer
because the regular representation contains $V$ and has integral
class-sum matrices. Orthogonality gives the rational algebraic integer
\[
 \sum_{B}\frac{|B|\chi_V(B)}{7}\,\overline{\chi_V(B)}
     =\frac{|H_V|}{7}.
\]
Lemma~\ref{w29:lem:rotations} supplies a nontrivial
normal abelian $7$-subgroup. Such a group has neither an irreducible
complex seven-space nor a nontrivial sign character. This contradicts
the restriction alternatives above. A line must occur, and the
two distinct orthogonal blocks then have dimensions $1$ and $7$.
\end{proof}

\begin{remark}
We choose the smaller orthogonal block and identify its action geometrically before applying the finite obstruction. In dimension four the two projections must be jointly faithful. We distinguish these hypotheses from the arithmetic inputs in the \hyperlink{kmformal}{guide to the formal proofs}.

\end{remark}

\section{Recovering the prescribed spin class}\label{w29:sec:spin}

We first record a construction used twice below. For a representation
with a nondegenerate symmetric form of multiplier $\omega$, we call
the representation $\omega$-orthogonal. We use the analogous
convention for alternating forms.

\begin{lemma}\label{w29:lem:generic}
Let $D_7$ be a bounded oriented orthogonal seven-space whose
complex constituents are distinct orthogonal irreducibles.
Under Section~\ref{w29:sec:inputs} there is a globally generic cusp
$\Pi$ on $\GSp_6$ with projected standard system $D_7$ and unitary
central character $\omega$. Its good spin spectra are those of a
unitary eight-space $W$ of $K_F$.
\end{lemma}
\begin{proof}
Each constituent gives a unitary self-dual cusp of orthogonal type by
the symmetric-square pole test. The central characters multiply to
$1$. The corresponding distinct blocks with all Arthur lengths one
give a generic discrete parameter for $\Sp_6$. We use generic descent
as in the proof of \cite[Theorem~3.3]{w29:JL}. Extend the resulting cusp
to $\GSp_6$ by \cite[Theorem~1.1.1]{w30:LS} or the extension step of
\cite[proof of Theorem~6.8]{w28:CG}, using \cite[Lemmas~5.2--5.3]{w28:Xu}.
By \cite[Proposition~3.2]{w28:CG} every cuspidal constituent of the
restriction has the same projected good classes. These determine
the generic Arthur parameter in the classification of \cite{w28:Arthur}.
A string of length $d>1$ would give
an eigenvalue of modulus $q_v^{(d-1)/2}>1$ by Ramanujan, where
$q_v$ is the residue cardinality. The length-one blocks are then
fixed by isobaric uniqueness. Take a globally generic representative
in this near-equivalence class as in \cite[Lemma~3.9(i)]{w28:CG}.
A real norm twist through the
similitude makes the center unitary if necessary, without changing
the restriction.

Since the restriction has generic Arthur parameter,
\cite[Theorem~6.3]{w28:CG} supplies the weak spin lift
to $\GL_8$. We have used the extension argument of their
Theorem~6.8 only. Its statement requires a cusp on $\PGL_7$ and
would miss reducible $D_7$.

In our convention the Clifford norm of the good $\GSpin_7$ class
is $\omega_v$, and a similitude twist multiplies spin by the twisting
character. Each projected compact class lifts to compact $\Spin_7$,
and any other lift differs up to conjugacy by a scalar of square
$\omega_v$. All spin eigenvalues thus have absolute value one.
In the cuspidal support of the linear lift each real exponent $s_i$
against a unitary cusp gives radius $q_v^{-s_i}$ by Ramanujan. Hence all $s_i=0$.
The general linear correspondence gives $W$.
\end{proof}

\begin{proposition}\label{w29:prop:pgsp}
For every bounded $\rho:K_F\to G_2$, the prescribed $\Spin_7$
classes of $r\circ\rho$ have a weak realization on $\PGSp_6$.
If $V$ is a sum of distinct orthogonal irreducibles, the realization
can be taken globally generic and cuspidal.
\end{proposition}
\begin{proof}
\smallskip\noindent\emph{The square-root cover.}
Suppose first that $V$ has the stated decomposition. Apply
Lemma~\ref{w29:lem:generic} to $V$. Spin restricts to $T=1+V$ on $G_2$
by the octonion model. Thus at each good place the spin spectrum
is $z_v T_v$ with $z_v^2=\omega_v$. An orientation-reversing
conjugator on the standard space can be multiplied by $-I$.
Comparing the three global linear systems by the dictionary gives
\[
 W^\vee=\omega^{-1}W,\qquad W^{\otimes2}=\omega T^{\otimes2},
       \qquad \ext^2 W=\omega\ext^2T .
\]
Module equalities mean isomorphisms. On the compact joint image
closure $J$ of $(V,W,\omega)$ form the double cover
\[
 D=\{(j,z)\in J\times\U(1): z^2=\omega(j)\},\qquad R=z^{-1}W .
\]
Intertwiners extend by continuity, so \eqref{w29:eq:squares} holds on
$D$. If $V$ is reducible or its image infinite, the compact
representation theorem of \cite[Theorem~1.1]{w29:G2} gives a quadratic line $\eta$
of multiplicity one in $R$. Theorem~\ref{w29:th:line} covers the finite
irreducible case. For reducible $V$ we need only the multiplicity of the chosen line.

\smallskip\noindent\emph{Descent of the correcting character.}
The nonidentity element $\kappa$ over the identity acts by $-1$
on $R$ and hence on $\eta$. The cancellation gives
\[
   z(\kappa)=\eta(\kappa)=-1,\qquad
   \lambda=z\eta,\quad \lambda(\kappa)=1,\quad \lambda^2=\omega .
\]
Thus $\lambda$ descends to $J$ and gives a Hecke character.
Twisting $\Pi$ by $\lambda^{-1}$ through the similitude kills
its central character,
since the similitude is the square on scalars. The resulting
$\PGSp_6$ cusp has a simple partial spin pole at $1$ by multiplicity
one of the chosen line. No global square root was assumed.

At every good place the normalized compact spin class fixes a
spinor. A real fixed unit spinor exists by the real model, and its
stabilizer in $\Spin(7)$ is conjugate to $G_2$. The standard
spectrum determines the two fundamental characters of $G_2$.
Indeed $\ext^2 V=V+\fg_2$, so for eigenvalues $\lambda_i$ on $V$,
\[
 \chi_V=\sum_{i=1}^7\lambda_i,\qquad
 \chi_{\fg_2}=\sum_{i<j}\lambda_i\lambda_j-\sum_{i=1}^7\lambda_i.
\]
These characters generate the character ring and
separate semisimple classes. This identifies the whole prescribed
$\Spin_7$ class, including its central sign.

For the target $G_2$
itself one may now use the globally generic descent in
\cite[Theorem~6.18 and proof]{w28:Ch}. For irreducible $V$ the
independent route of \cite[Theorem~1.0.2]{w28:HL} also applies. The
$\GL_7$ system is cuspidal, the invariant three-form gives the
partial exterior-cube pole, and the good classes already lie in
$G_2$ up to conjugacy.

\smallskip\noindent\emph{The other decompositions.}
If $V$ is not a sum of distinct orthogonal irreducibles, it contains
a pair of mutually dual inequivalent constituents, a symplectic
constituent or a repeated orthogonal constituent. Each gives an alternating invariant. Hence
\[
   0\ne(\ext^2 V)^{K_F}=V^{K_F}+\fg_2^{K_F}.
\]
Either $V$ has a fixed vector or $\fg_2^{K_F}\ne0$.
A fixed unit vector gives the long-root $\SL_3$ with
$V=1+X+X^\vee$ and $\det X=1$. This
$\SL_3$ is the derived group of the dual Siegel Levi. The physical
Levi in $\PGSp_6$ is
\[
 (\GL_3\times\Gm)/\{(zI,z^2)\}\simeq\GL_3,\qquad
                (a,t)\longmapsto ta/\det a .
\]
Use $X$ or its dual according to the identification and induce.
The lift of the connected $\SL_3$ to $\Spin_7$ is unique.

\smallskip\noindent\emph{The short-root construction.}
A positive-dimensional centralizer puts the image in one of the two
$\GL_2$ Levis of $G_2$ by centralizing a torus. The long-root Levi
already lies in the preceding $\SL_3$. For the short-root Levi,
write $\alpha,\beta$ for the short and long simple roots.
As Figure~\ref{w29:fig:root-rows} shows, the weights $\alpha+\beta$
and $2\alpha+\beta$ give a plane $A$. The middle row gives
$\Ad^0 A$, the action on trace-zero endomorphisms. Hence
\[
                    V=A+A^\vee+\Ad^0 A .
\]
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[kfig]
\begin{scope}[shift={(3.5,0)}]
 \draw[kaux] (0:1.72) \foreach \a in {60,120,...,300}
     {--(\a:1.72)} --cycle;
 \foreach \y/\u/\v/\w in {1.4896/{\alpha+\beta}/{2\alpha+\beta}/{A},
                      -1.4896/{-2\alpha-\beta}/{-\alpha-\beta}/{A^\vee}} {
   \draw[draw=KTeal,line width=1pt] (-.86,\y)--(.86,\y);
   \foreach \x in {-.86,.86} \fill[KTeal] (\x,\y) circle[radius=2.5pt];
   \node[anchor=east] at (-1,\y) {$\u$};
   \node[anchor=west] at (1,\y) {$\v$};
   \node at (5.0,\y) {$\w$};
   \node[knote] at (6.85,\y) {$2$};
 }
 \draw[draw=KOchre,line width=.9pt] (-1.72,0)--(1.72,0);
 \foreach \x in {-1.72,0,1.72} {
   \draw[fill=KSand,draw=KOchre] (\x,0) ++(-.085,-.085) rectangle ++(.17,.17);
 }
 \node[anchor=east] at (-1.85,0) {$-\alpha$};
 \node[anchor=west] at (1.85,0) {$\alpha$};
 \node[below=3pt] at (0,0) {$0$};
 \foreach \y in {-1.4896,0,1.4896} \draw[kaux,dashed] (3.13,\y)--(4.19,\y);
 \node at (5,0) {$\Ad^0 A$};
 \node[knote] at (6.85,0) {$3$};
 \node[khead] at (0,2.09) {Weights of $V$};
 \node[khead] at (5,2.09) {Summand};
 \node[khead] at (6.85,2.09) {Dimension};
\end{scope}
\end{tikzpicture}
\caption{The short-root Levi in the seven-space. Moving right by
$\alpha$ stays within a row. The two outer rows are negatives of
one another. The differences of the two upper weights and the
zero weight give the middle row.}
\label{w29:fig:root-rows}
\end{figure}

The physical two-plane Levi of
$\PGSp_6$ is $(\GL_2\times\GL_2)/\{(zI,zI)\}$. Its dual has
determinant product one. Dualizing the second coordinate gives
the equal-determinant model
\[
 (\Gm\times\SL_2\times\SL_2)/\langle(-1,-I,-I)\rangle
 \longrightarrow \GL_2\times_{\det}\GL_2,\qquad
                  [t,u,v]\longmapsto(tu,tv).
\]
Projection to $\GL_2\times\SO_3$ is $(tu,\Ad^0 v)$. This is the
spin cover, restricting to the determinant square-root cover on
$\GL_2$ by the half-angle lift of a plane rotation, and to
$\SL_2$ on $\SO_3$. The desired lift is $a\mapsto(a,a)$ by
connectedness. In the original coordinates use the cusp or isobaric
system of $A$ and its contragredient. The central characters cancel,
so the product descends through the scalar quotient by Hilbert 90.
Normalized induction gives the required classes.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{w29:th:torus}]
Inflate the representation of Proposition~\ref{w29:prop:pgsp} to
$\GSp_6$, twist by $\xi$ through the similitude and induce to
split $F_4$. The dual embedding of \cite[\S4.2.4]{w30:SW} gives precisely
$r(\rho_v)i^*(\xi_v)$. This proof needs neither a global $E_7$
theta lift nor the fixed-vector theta argument of Appendix~\ref{app:29:A}.
\end{proof}

\section{Centralizers and the four maximal Levi types}\label{w29:sec:levis}

Let $\J$ be the $26$-dimensional trace-zero subspace of the
exceptional Jordan algebra. The restrictions to the commuting
product are
\begin{equation}\label{w29:eq:branch}
 \J=(V\otimes C)+S,\qquad
 \ff_4=\fg_2+\fso_3+(V\otimes S).
\end{equation}
The first equality splits Hermitian matrices into imaginary skew
and real symmetric parts. For the second, complexify the Tits
construction with the octonions and the real symmetric three-by-three
Jordan algebra \cite[(3.2)--(3.3)]{w29:BS}. Since $V$ is self-dual,
\begin{equation}\label{w29:eq:central}
 \dim Z_{F_4}(H)=\dim\fg_2^H+\dim\fso_3^H+\dim\Hom_H(V,S).
\end{equation}
The centralizer of a compact image is reductive, so positive
dimension supplies a nontrivial torus. Its centralizer is a proper
Levi. If the torus has rank at least two, the derived rank of its
centralizer is at most two. With a simultaneous choice of simple
roots at least two nodes can then be deleted individually to give
containing maximal Levis. In particular one can avoid type $B_3$.

\subsection{Root data}
For the dual $F_4$ we choose the simple roots
\[
 \alpha_1=e_2-e_3,\quad \alpha_2=e_3-e_4,\quad
 \alpha_3=e_4,\quad \alpha_4=(e_1-e_2-e_3-e_4)/2 .
\]
The simple coroots form a cocharacter basis. For the deletion of
node $j$, the primitive dominant central cocharacter $x_j$ pairs
with $\alpha_i$ as $\delta_{ij}$. Solving these equations gives,
in row order, the Euclidean and simple-coroot coordinates
\[
 \begin{pmatrix}1&1&0&0\\2&1&1&0\\3&1&1&1\\2&0&0&0\end{pmatrix}
 \qquad
 \begin{pmatrix}2&3&2&1\\3&6&4&2\\4&8&6&3\\2&4&3&2\end{pmatrix}.
\]
The undeleted coroots span a saturated sublattice, so the derived
groups are simply connected. The diagonal entry of the second
matrix is the index after adjoining $x_j$, hence the intersection
order of the derived group with the connected center. We obtain
\[
\begin{array}{ccl}
\toprule
 j&\text{derived type}&\text{dual Levi}\\
\midrule
 1&C_3&\GSp_6\\
 2,3&A_1+A_2&\{(a,b)\in\GL_2\times\GL_3:\det a\det b=1\}\\
 4&B_3&\GSpin_7\\
\bottomrule
\end{array}
\]
For $j=1,4$ the intersection has order two. In the mixed cases
the remaining entries of the row give the nonidentity order-two
and primitive order-three central elements. Up to dualizing the
$\SL_3$ coordinate the quotient map from $\Gm\times\SL_2\times\SL_3$
is $(t,u,v)\mapsto(t^3u,t^{-2}v)$. Its kernel has
$t^6=1$, $u=t^{-3}I$, $v=t^2 I$, exactly the central relation
for multiplication by $x_j(t)$.

We compute the dimension of the highest-weight module below by the Weyl dimension formula \cite[Proposition~26.8]{w29:addCEtingof}.

\begin{lemma}\label{w29:lem:grades}
For the $B_3$ Levi, the grades $-2,-1,0,1,2$ of $\J$ have dimensions
$1,8,8,8,1$. Grade zero is $1+\Std_7$, grade one is spin and
grade two is the Clifford norm $\nu$. Every subgroup of this Levi
therefore has in $\J$ at least the three lines $1,\nu,\nu^{-1}$
counted with multiplicity.
\end{lemma}
\begin{proof}
The weights of $\J$ are the short roots and two zeros. Indeed the
highest short root $e_1$ has orbit of size $24$, the Weyl dimension
formula gives $26$, and no other nonzero orbit fits. Pair with
$x_4=2e_1$. Grade zero has weights $\pm e_j$ for $2\le j\le4$
and two zeros. Grade one has the eight weights
$(e_1\pm e_2\pm e_3\pm e_4)/2$ with independent signs. These
are the spin weights with central weight one, and the line of
weight $e_1$ has central weight two.
\end{proof}

In Figure~\ref{w29:fig:weight-slices} we project each grade onto the last three
coordinates. Each summand in grade zero contributes one zero weight.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[kfig]
  \foreach \x/\g/\rep in {0/-2/{\nu^{-1}},2.42/-1/{\mathrm{spin}^{\vee}},
            5.1/0/{1+\Std_7},7.78/1/{\mathrm{spin}},10.2/2/{\nu}}{
    \node[khead] at (\x,1.61) {Grade $\g$};
    \node at (\x,-1.58) {$\rep$};
  }
  \foreach \x in {1.05,3.74,6.46,9.15} \draw[kaux] (\x,-1.8)--(\x,1.83);
  \foreach \x in {0,10.2} \fill[KInk] (\x,0) circle (3.1pt);
  \foreach \x in {2.42,7.78}{
    \begin{scope}[shift={(\x,0)}]
      \coordinate (A) at (-.685,-.61);
      \coordinate (B) at (.165,-1.01);
      \coordinate (C) at (.685,-.43);
      \coordinate (D) at (-.165,-.03);
      \foreach \v in {A,B,C,D} \coordinate (\v t) at ($(\v)+(0,1.04)$);
      \draw[kaux,dashed] (A)--(D)--(C) (D)--(Dt);
      \draw[KTeal] (A)--(B)--(C)--(Ct)--(Dt)--(At)--cycle
                   (At)--(Bt)--(Ct) (B)--(Bt);
      \foreach \v in {A,B,C,D,At,Bt,Ct,Dt}
        \fill[KTeal] (\v) circle (2.4pt);
    \end{scope}
  }
  \begin{scope}[shift={(5.1,0)}]
    \coordinate (U) at (0,1.04);
    \coordinate (V) at (.52,.58);
    \coordinate (W) at (.85,-.40);
    \coordinate (X) at (0,-1.04);
    \coordinate (Y) at (-.52,-.58);
    \coordinate (Z) at (-.85,.40);
    \draw[kaux,dashed] (V)--(X)--(Z)--cycle;
    \draw[KInk] (U)--(V)--(W)--(X)--(Y)--(Z)--cycle
                (U)--(W)--(Y)--cycle;
    \foreach \v in {U,V,W,X,Y,Z} \fill[KInk] (\v) circle (2.35pt);
    \draw[KOchre,fill=white,line width=.82pt] (0,0) circle (4.3pt);
    \fill[KOchre] (0,0) circle (1.95pt);
  \end{scope}
\end{tikzpicture}
\caption{The $26$ weights graded by $x_4=2e_1$. The half-vectors
form two cubes. The middle octahedron encloses the double
zero, giving $6+2=8$ weights in grade zero.}
\label{w29:fig:weight-slices}
\end{figure}

For later use, a dominant cocharacter $x$ has integral coordinates
of even sum, with $x_1\ge x_2+x_3+x_4$ and $x_2\ge x_3\ge x_4\ge0$,
where here the subscripts denote coordinates. The maximum short-root
value is its first coordinate. For maximum one the only possibility
is $(1,1,0,0)$. For maximum two the primitive possibilities are
$(2,0,0,0)$ and $(2,1,1,0)$, with respective top multiplicities
one and three. A grade of one ensures primitivity. Without it one
must also consider $(2,2,0,0)$, of top multiplicity six.

\begin{proposition}\label{w29:prop:three}
Every bounded dual parameter in a maximal Levi of type $A_1+A_2$
or $C_3$ has a weak realization by induction to split $F_4$.
The $C_3$ argument gives weak realization of bounded parameters
on split odd general spin groups in every rank.
\end{proposition}
\begin{proof}
\smallskip\noindent\emph{Mixed type.}
The physical Levi is
\[
       (\GL_2\times\GL_3)/\{(zI,zI)\}.
\]
The two coordinate systems have
central characters with product one. Their automorphic product
descends through the split central torus. Surjectivity on rational
and local points follows by Hilbert 90 and on integral points at
good places by triviality of the Picard group of the local integer
ring. The unramified principal series description gives the required
dual inclusion. Now induce.

\smallskip\noindent\emph{The symplectic core.}
More generally let $U$ be a bounded representation in $\GSp_{2n}$
with multiplier $\omega$. Its alternating form pairs an irreducible
$B$ with $\omega B^\vee$. For distinct paired types remove hyperbolic
pairs. On a fixed type the multiplicity form is symmetric for an
$\omega$-alternating type and alternating for an $\omega$-orthogonal
type. Removing hyperbolic pairs on these complex multiplicity spaces
leaves
\[
 U=U_0+\sum_i(B_i+\omega B_i^\vee)
\]
with $U_0$ a sum of distinct irreducible $\omega$-alternating modules,
all of even dimension.

Each such summand gives a unitary cusp with a partial exterior-square
pole at $1$ after twisting the exterior square by $\omega^{-1}$.
As $\omega$ is unitary, this is exactly the $\bar\omega$-symplectic
condition of \cite[Definition~2.2 and Remark~2.2.2(1)]{w29:HS}.
For $\dim U_0=2m>0$ the odd main theorem of \cite[p.~5]{w29:HS}
gives a generic cusp on split $\GSpin_{2m+1}$ with center $\omega$
and weak standard transfer $U_0$. For $m=1$ we can also use $\GL_2$
with determinant $\omega$. For an empty core take the residual
multiplier torus with character $\omega$.

\smallskip\noindent\emph{Restoring the pairs.}
For each pair we induce using the dual Levi. Its action on
opposite isotropic summands is
\[
    B_i\oplus\omega B_i^\vee\quad\longleftrightarrow\quad
         \begin{pmatrix}a&0\\0&\omega\,{}^ta^{-1}\end{pmatrix}.
\]
The spectrum and multiplier determine the semisimple class, since
the Weyl group permutes the pairs and interchanges their members. Taking $n=3$
and inducing once more proves the $F_4$ assertion.
\end{proof}

\section{The fourth Levi and an irreducible three-space}\label{w29:sec:irred}

\begin{lemma}\label{w29:lem:sign}
Suppose the standard projection of a compact spin element $s$ has
eigenvalue $-1$. Then $s$ and $-s$ are conjugate in $\Spin_7$.
The same sign change holds for a scalar multiple of $s$ in
$\GSpin_7$.
\end{lemma}
\begin{proof}
Odd dimension and determinant one give a $+1$ eigenvector too.
Take perpendicular real unit eigenvectors $u_+,u_-$ for these two
signs. In the Clifford algebra $a=u_+u_-$ belongs to $\Spin_7$ and
\[
              sas^{-1}=-a,\qquad asa^{-1}=-s .
\]
The scalar factor commutes with $a$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{w29:th:product} for irreducible $C$]
By \eqref{w29:eq:central} and Proposition~\ref{w29:prop:three} we need
only treat containment in the $B_3$ Levi. Lemma~\ref{w29:lem:grades}
forces a trivial line in $\J$. As $S^H=0$ by Schur's lemma, $C$
occurs in $V$.

\smallskip\noindent\emph{Forcing a cubic self-twist.}
Suppose that $C$ has no nontrivial character self-twist. Then
$C\otimes C$ contains only the trivial character among its lines,
once, and $S$ contains none. The lines of $V\otimes C$ correspond
with multiplicity to twists of $C$ in $V$. Distinct characters give
inequivalent twists. There is room for at most two such constituents,
contrary to Lemma~\ref{w29:lem:grades}.

We therefore have $C\delta=C$ for some nontrivial character $\delta$.
Determinants and reciprocity give, for $N=\ker\delta$,
\[
  \delta^3=1,\qquad
  \dim\End_N C=\sum_{j=0}^2\dim\Hom_H(C,\delta^j C)=3.
\]
Restriction gives three distinct
lines permuted transitively, and inversion fixes all three by the
odd-cardinality argument of Theorem~\ref{w29:th:line}. Thus $c(n)$ is
the identity or a half-turn for $n\in N$. Outside $N$ the three
lines are permuted cyclically, so the spectrum is
$1,\delta,\delta^{-1}$ by determinant one.

\smallskip\noindent\emph{One character for all classes.}
We replace the second component by the single global torus character
$\delta$. Outside $N$ we conjugate in the commuting $\SO_3$.
For a half-turn in $N$ we first conjugate it to $i^*(-1)$.
Primitivity and the order-two intersection computed in
Section~\ref{w29:sec:levis} identify this element with the nontrivial
central sign of $\Spin_7$. Since $V$ contains $C$, the standard
seven-space has eigenvalue $-1$ there. Lemma~\ref{w29:lem:sign}
removes the sign. Consequently all the desired classes agree with
those given by Theorem~\ref{w29:th:torus} with $\xi=\delta$ pulled
back to $K_F$. The conjugators can depend on the element.
The inducing parameter is fixed globally and bounded.
\end{proof}

\begin{proof}[Proof for $\dim Z_{G_2}(\rho)>0$ and arbitrary $C$]
Put the first image inside a $\GL_2$ Levi of $G_2$. Its central
cocharacter commutes with the entire second group. The weights
of $V$ give two central spectra. In the table each sign has the
indicated multiplicity. We use \eqref{w29:eq:branch} to compute the
dimensions $d_j=d_{-j}$ of the grades of $\J$.
\[
 \begin{array}{c|ccc}
  \text{Central weights on }V & d_0 & d_1 & d_2\\ \hline
 0^3,(\pm1)^2 &14&6&0\\
 0^1,(\pm1)^2,(\pm2)^1 &8&6&3
 \end{array}
\]
Both cocharacters are primitive by grade one and neither
has the $B_3$ grading. If the centralizer is smaller than a maximal
Levi we may omit any one of at least two nodes of positive pairing
after moving to the dominant chamber. In all cases
Proposition~\ref{w29:prop:three} applies.
\end{proof}

\begin{example}\label{w29:ex:tetra}
In the octonionic $\SO(4)=(\SU(2)\times\SU(2))/\{\pm(1,1)\}$
take the binary tetrahedral subgroup in the first factor and all
of $\SU(2)$ in the second. Take $c$ to be the tetrahedral rotation
quotient of the first factor. Then
$V=C+(2\otimes2)$, with $C$ irreducible and the tensor of the two
quaternionic planes orthogonal irreducible. Both factor centralizers
are finite by the alternating-square test and Schur's lemma.
The Klein four rotation subgroup has three distinct sign axes and
the cubic quotient permutes them transitively. Choose a cycle $r$
of the axes and a primitive cube root $\zeta$. In the basis of
Figure~\ref{w29:fig:tetra-cycle} the diagonal matrix
$D=\operatorname{diag}(1,\zeta,\zeta^2)$ fixes the Klein subgroup
by conjugation and satisfies
\[
                   DrD^{-1}=\zeta r .
\]
This gives the self-twist. On $S$ the off-diagonal symmetric
entries transform as $C$, while the traceless diagonals give the
two nontrivial cubic characters. Thus $\dim\Hom_H(V,S)=1$, since
the second $\SU(2)$ acts
nontrivially on $2\otimes2$. This is a compact example. Applying
it arithmetically requires an actual joint parameter.
\end{example}
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[kfig]
\node[khead] at (2.12,2.98) {Cyclic action of $r$};
\node[khead] at (7.98,2.98) {Klein four half-turns};
\foreach \ang/\ix/\val in {90/1/1,-30/2/{\zeta},-150/3/{\zeta^2}}{
 \node[circle,fill=KWash,draw=KTeal,minimum size=6.5mm,inner sep=0pt]
       (v\ix) at ({2.12+1.27*cos(\ang)},{1.04+1.27*sin(\ang)}) {$e_{\ix}$};
}
\draw[karr] (v1) to[bend left=27] node[pos=.46,right,text=KOchre] {$\zeta$} (v2);
\draw[karr] (v2) to[bend left=20] node[midway,below,text=KOchre] {$\zeta$} (v3);
\draw[karr] (v3) to[bend left=27] node[pos=.54,left,text=KOchre] {$\zeta$} (v1);
\node[knote] at (2.12,1.07) {$\zeta^3=1$};
\draw[kaux] (4.58,.05)--(4.58,2.68);
\foreach \i in {1,2,3}{
 \node at ({6.26+0.94*\i},2.32) {$e_{\i}$};
 \node[knote,anchor=east] at (6.65,{2.32-.65*\i}) {axis $e_{\i}$};
 \foreach \j in {1,2,3}{
   \ifnum\i=\j
    \node[fill=KWash,text=KTeal,minimum width=8mm,minimum height=5mm] at ({6.26+.94*\j},{2.32-.65*\i}) {$+$};
   \else
    \node[text=KMuted] at ({6.26+.94*\j},{2.32-.65*\i}) {$-$};
   \fi
 }
}
\draw[kaux] (5.35,2.01)--(9.66,2.01);
\end{tikzpicture}
\caption{The tetrahedral self-twist. The half-turns are diagonal.
For each arrow $e_i\mapsto e_j$, the label is the ratio $D_{jj}/D_{ii}$.
It equals $\zeta$ even on the return from $e_3$ to $e_1$.}
\label{w29:fig:tetra-cycle}
\end{figure}

\section{Split endoscopy for a three-space and a four-space}
\label{w29:sec:packet}

We next prepare the additional inputs needed when $C$ is reducible.
Write $\nu$ for the Clifford norm. Call a bounded standard projection
\emph{discrete} if its centralizer in $\SO_7$ is finite. This is
equivalent to being a sum of distinct orthogonal irreducibles, by
the alternating-square test.

\begin{lemma}\label{w29:lem:smaller}
If a bounded parameter in the dual $\GSpin_7$ Levi has nondiscrete
standard projection, its $F_4$ classes are realized by
Proposition~\ref{w29:prop:three}.
\end{lemma}
\begin{proof}
The derived Lie algebra of $\GSpin_7$ maps equivariantly and
isomorphically to $\fso_7$. A centralizing torus there lifts up to
isogeny to a centralizing torus of the derived group. This direction
is independent of the central torus of $\GSpin_7$, so the
rank-two argument following \eqref{w29:eq:central} applies.
\end{proof}

\subsection{Lifting an oriented dihedral three-space}
Let $D_3$ be an oriented three-space with nontoral rotation image
preserving an unoriented axis. We include the Klein four image.
We need a bounded plane $A$ with $\Ad^0 A=D_3$. We give two
constructions with distinct hypotheses.

\begin{lemma}\label{w29:lem:dihedral}
Suppose that a quadratic character $\epsilon$ cutting out $L/F$
identifies $K_L$ with the specified index-two subgroup of $K_F$
and that transfer on characters agrees with restriction along
the inclusion of id\`ele classes $\mathcal C_F\to\mathcal C_L$.
If $D_3=\epsilon+\Ind_{K_L}^{K_F}\theta$ for the rotation character
$\theta$ of the plane, then $D_3=\Ad^0 A$ for an irreducible
bounded plane $A$.
\end{lemma}
\begin{proof}
The determinant of the induction is the transfer of $\theta$ times
the permutation sign $\epsilon$. Since $\det D_3=1$ we obtain
$\theta|_{\mathcal C_F}=1$. This compatibility also follows if
the corresponding determinant formula for quadratic automorphic
induction is supplied.

For the field involution $s$, define a character on the image of
$x\mapsto x/x^s$ in $\mathcal C_L$ by sending $x/x^s$ to $\theta(x)$.
The kernel is $\mathcal C_F$ by Hilbert 90 applied to $L^\times$.
The quotient is compact since the norm-one id\`ele class group is
compact and the embedded real modulus covers the whole modulus.
The induced map from the quotient is a homeomorphism onto a closed
subgroup. By character extension for locally compact abelian groups
the resulting continuous character extends to a unitary character
$\alpha$ of $\mathcal C_L$. Thus
\[
 \theta=\alpha/\alpha^s,\qquad
 A=\Ind_{K_L}^{K_F}\alpha,\qquad \Ad^0 A=D_3 .
\]
Indeed trace-zero diagonal matrices give $\epsilon$ and the two
off-diagonal spaces give the induction of the ratio. This also
works for a nontrivial quadratic rotation character.
As $\alpha\ne\alpha^s$, the plane is irreducible.
\end{proof}

\begin{lemma}[Rank-one alternative]\label{w29:lem:rankone}
Assume generic discrete descent for $\Sp_2$ and cuspidal extension
from $\SL_2$ to $\GL_2$ in addition to the general linear and pole
hypotheses. Every bounded $K_F\to\SO_3\simeq\PGL_2$ then lifts
to a bounded plane. For a nontoral image that plane is irreducible.
\end{lemma}
\begin{proof}
We recall the argument of \cite[Lemma~2.1]{w29:Lift}. For a fixed vector
use a diagonal section over a rotation torus. Otherwise
\[
         (\ext^2 D_3)^{K_F}=D_3^{K_F}=0,\qquad \det D_3=1 .
\]
Hence the distinct orthogonal blocks give a generic discrete
parameter for $\Sp_2=\SL_2$ by the symmetric-square pole test.

Use generic descent as in \cite[proof of Theorem~3.3]{w29:JL} and extend the cusp
to $\GL_2$ by \cite[Theorem~1.1.1]{w30:LS}, whose converse applies
to the injection of groups with the same derived group. Normalize
the center to be unitary.

Restriction of the unramified principal
series is the one for the restricted torus character, by the Borel
times $\SL_2$ decomposition and equality of moduli. Uniqueness of the
spherical constituent gives the prescribed adjoint classes. For the
corresponding plane $A$ the dictionary now gives $\Ad^0 A=D_3$.
Rescale the intertwiner on each orthogonal block to match the forms
and correct orientation by $-I_3$ if necessary. Conjugating by a
lift of this rotation gives the specified projective homomorphism.
\end{proof}

Rank-one lifting removes the need for quadratic character transfer
in this application. Both constructions still require the following
packet input.

\subsection{The packet input}\label{w29:sec:xu}
We use split generic discrete endoscopic transfer for
\[
 \widetilde H=\GSp_2\times_{\mathrm{sim}}\GSO_4
                    \longrightarrow \GSp_6
\]
in the sense of transfer of packets, where the fiber product uses
the common similitude. More precisely, we use the following inputs.
\begin{enumerate}
\item The standard parameters identify the derived packets up to
the even orthogonal outer involution. Product packets restrict
to $\widetilde H$.
\item Compatible global lifted packets exist with an automorphic
target member. Before fixing centers the source lift is unique
up to a global similitude character.
\item At almost all places we have spherical compatibility with
the dual embedding.
\end{enumerate}
These are the packet and normalization inputs in our application of
\cite[Theorems~1.1, 1.2, 4.1(1), 4.6 and \S8.4]{w29:Xu2} and
\cite[Lemmas~5.2--5.3]{w28:Xu}. We spell out the scalar correction
because agreement of the two standard projections alone would
leave it undetermined.

\begin{proposition}\label{w29:prop:34}
Let a bounded $\GSpin_7$ parameter have standard projection
$D_3+B_4$ with oriented summands of the indicated dimensions and
$D_3$ dihedral as above. Under the packet input and either
Lemma~\ref{w29:lem:dihedral} or Lemma~\ref{w29:lem:rankone}, its $F_4$
classes have a weak realization through a proper Levi.
\end{proposition}
\begin{proof}
Lemma~\ref{w29:lem:smaller} treats the nondiscrete case. Otherwise all
blocks are distinct orthogonal irreducibles, giving generic discrete
types by the sign test of Lemma~\ref{w29:lem:generic}. The preimage of
$\SO_3\times\SO_4$ in $\GSpin_7$ is
\[
         (\GSpin_3\times\GSpin_4)/\{(z,z^{-1})\}.
\]
Indeed the even Clifford factors commute and meet in the scalar
torus. Identify the first projection with $\Ad^0 A$. Divide the
given lift by $A$ in $\GSpin_3=\GL_2$. The remainder belongs to
$\GSpin_4$ and is a homomorphism because it commutes with the
first factor. Its two $\GL_2$ coordinates $P,Q$ have common
determinant $d$. In these conventions
\[
           B_4=(P\otimes Q)/d,\qquad \nu=(\det A)d .
\]
Both $P,Q$ are irreducible. A reducible coordinate would supply
a commuting nonscalar diagonal torus acting on $B_4$ in $\SO_4$.
Equality of the determinants gives descent of the two cusps to
$\GSO_4=(\GL_2\times\GL_2)/\{(z,z^{-1})\}$ as in
\cite[\S6.3, pp.~23--24]{w28:CG}.

The common scalar quotient can also be read directly in these
coordinates. A change of representatives takes
\[
 \begin{aligned}
 (A,P,Q)&\longmapsto(zA,z^{-1}P,z^{-1}Q),\\
 (\det A,d)&\longmapsto(z^2\det A,z^{-2}d).
 \end{aligned}
\]
Thus both $(P\otimes Q)/d$ and $(\det A)d$ are unchanged.

\smallskip\noindent\emph{Orientation.}
The endoscopic involution has negative four-space, and both
determinants are one, so the datum is split. Its dual map is
Clifford multiplication as above. The $\SO_4$ orientation ambiguity
is harmless. A reflection of the four-space combined with $-I_3$
has determinant one and a spin lift conjugates the embeddings,
fixing scalars. The three-space side has no orthogonal simple
parameter of the general linear type of \cite[Definition~4.4]{w29:Xu2}.
Such a block must have even degree and degree two is excluded by
\cite[Remark~4.5]{w29:Xu2}. On the remaining possible degree-four
block the involution is scalar. Thus the condition of
\cite[Theorems~1.2 and~4.6]{w29:Xu2} is met.

\smallskip\noindent\emph{Correcting the scalar.}
Choose compatible lifted packets by the input of Section~\ref{w29:sec:xu}.
Our three cusps give the source packet with the prescribed spherical
classes by restriction and isobaric uniqueness. Before fixing
centers, the source lift can differ from the compatible one by a
global character through the common similitude, by
\cite[Theorem~4.1(1)]{w29:Xu2}. Only after matching centers do we use
the smaller character group $Y$ of \cite[Theorem~1.2]{w29:Xu2}.

The dual cocharacter of the common similitude maps to the Clifford
scalar cocharacter, since the two scalar tori are identified in the
quotient. Hence the same global twist on an automorphic target
member corrects all good classes simultaneously. We obtain the
given $\GSpin_7$ classes and induce to split $F_4$.
\end{proof}

\section{Reducible three-spaces and plane overlaps}

We now assume $C$ reducible, $\dim Z_{G_2}(\rho)=0$ and
$\dim Z_{F_4}(H)>0$. A toral $c$ is covered by Theorem~\ref{w29:th:torus}.
Otherwise the rotations preserve an unoriented axis. Write $\delta$
for its nontrivial sign character, also the determinant on the
perpendicular plane. Put $N=\ker\delta$ in $H$ and let $\chi$ be
one of the two rotation weights on $N$. Then
\begin{equation}\label{w29:eq:dihedral}
 C=\delta+E,\qquad E=E_1,\qquad
 E_j=\Ind_N^H\chi^j,\qquad S=1+E+E_2 .
\end{equation}
Indeed a reflection exchanges the weights $\chi,\chi^{-1}$ and
$\delta E=E$. The symmetric square of the plane consists of its
metric and the doubled weights exchanged by the reflection.
Let $m$ be the order of the rotation image, allowing infinity.
Order one gives a toral image. Order two with a reflection gives
the Klein four group.

\subsection{The second special unitary group}
Fix a unit imaginary octonion $v$. Its stabilizer in compact $G_2$
is $\SU(3)$, with $V=1+X+X^\vee$ for its defining three-space $X$.
By \eqref{w29:eq:branch} the centralizer algebra of this first
$\SU(3)$ in compact $F_4$ is
\[
              \fso(3)+(v\otimes\Sym^2_0\R^3).
\]
The second summand identifies after rescaling with imaginary
symmetric traceless matrices. In fact \cite[(3.3)]{w29:BS} gives for
two such tensors a nonzero negative multiple of the commutator of
the two real symmetric matrices. This is the compact algebra
$\mathfrak{su}(3)$, with the given rotations as its real $\SO(3)$.
The connected commuting group is therefore covered by a second
$\SU(3)$. On the two covers, up to interchanging dual labels,
\begin{equation}\label{w29:eq:two3}
                   \J=(1,8)+(3,3)+(3^\vee,3^\vee).
\end{equation}
Indeed the invariant eight-space for the first factor restricts
to $3+5$ for the rotations. This forces the adjoint of the second
$\SU(3)$, since the only smaller nontrivial types are
$3,3^\vee,6,6^\vee$, restricting to $3$ or $1+5$. The multiplicity
spaces of the first $3,3^\vee$ restrict to the defining rotation
module and are dual by self-duality.

To read \eqref{w29:eq:two3} in coordinates, let $Y$ be the defining
space of the second $\SU(3)$, choosing the dual labels as in
that equation. Over $\mathbb C$ we obtain
\[
 \J\simeq\mathfrak{sl}(Y)\oplus(X\otimes Y)
                       \oplus(X^\vee\otimes Y^\vee).
\]
As Figure~\ref{w29:fig:threegrids} shows, only the first summand has
a trace relation. The last two are paired by evaluation.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[kfig]
\foreach \a/\b/\c in {0/{\mathfrak{sl}(Y)}/{9-1=8},
  3.77/{X\otimes Y}/{3\cdot3=9},7.54/{X^\vee\otimes Y^\vee}/{3\cdot3=9}}{
  \begin{scope}[shift={(\a,0)}]
   \node[khead] at (1.2,2.92) {$\b$};
   \foreach \i in {0,1,2}{
     \foreach \j in {0,1,2}{
        \pgfmathtruncatemacro{\ii}{\i+1}
        \pgfmathtruncatemacro{\jj}{\j+1}
        \path[draw=KRule,fill=KWash,line width=.42pt]
          (.8*\j,1.6-.8*\i) rectangle ++(.8,.8);
        \ifdim\a pt=0pt
          \ifnum\i=\j
           \path[draw=KOchre,fill=KSand,line width=.68pt]
              (.8*\j,1.6-.8*\i) rectangle ++(.8,.8);
          \fi
          \node[font=\footnotesize] at (.4+.8*\j,2-.8*\i) {$a_{\ii\jj}$};
        \else
          \ifdim\a pt<5pt
           \node[font=\footnotesize] at (.4+.8*\j,2-.8*\i) {$u_{\ii\jj}$};
          \else
           \node[font=\footnotesize] at (.4+.8*\j,2-.8*\i) {$v_{\ii\jj}$};
          \fi
        \fi
     }}
   \node[knote] at (1.2,-.4) {$\c$};
  \end{scope}
}
\node at (3.08,1.2) {$\oplus$};
\node at (6.85,1.2) {$\oplus$};
\end{tikzpicture}
\caption{The $26$ dimensions in three arrays of coordinates.
The first array satisfies $a_{11}+a_{22}+a_{33}=0$. With dual
bases the other two arrays pair by $\sum_{i,j}u_{ij}v_{ij}$.}
\label{w29:fig:threegrids}
\end{figure}

\begin{proposition}\label{w29:prop:easy}
If $V$ has a fixed vector or the image of $c$ is Klein four, the
conclusion of Theorem~\ref{w29:th:product} holds without the packet
input of Section~\ref{w29:sec:xu}.
\end{proposition}
\begin{proof}
\smallskip\noindent\emph{With a fixed vector.}
We have $V=1+X+X^\vee$ as above. Here $X$ is
irreducible, since a proper invariant subspace would give a
centralizing torus in the first $\SU(3)$. For $m\ge3$ all lines in
$\J$ come from $C+S$. Indeed $X$ cannot intertwine with a line or a
plane even after twisting. By \eqref{w29:eq:dihedral},
\[
     C+S=1+\delta+2E+E_2,\qquad
     E_2|_N=\chi^2+\chi^{-2}.
\]
The lines are $1,\delta$ and, only for $m=4$, two additional
distinct quadratic characters from $E_2$. There is neither a
nonquadratic inverse pair nor a repeated line. This excludes
the $B_3$ Levi by Lemma~\ref{w29:lem:grades}.

For the Klein four image take the two
independent trace-free diagonal directions in $v\otimes S$.
They commute in the second $\SU(3)$ and give a centralizing
rank-two torus. In either case apply Proposition~\ref{w29:prop:three}.

\smallskip\noindent\emph{Klein four without a fixed vector.}
Here \eqref{w29:eq:central} forces
a nonidentity character $\epsilon$ of that quotient in $V$.
Choose a different nontrivial character $\xi$ of the quotient.
At a nonidentity rotation with $\xi=1$ we have $\epsilon=-1$,
so Lemma~\ref{w29:lem:sign} absorbs the half-turn. Elsewhere the
three-space classes already agree with $1+2\xi$. Apply
Theorem~\ref{w29:th:torus}.
\end{proof}

Assume henceforth that $m\ge3$ and $V$ has no fixed vector.
Since $\fg_2^H=0$, the identity $\ext^2V=V+\fg_2$ shows that
$V$ is multiplicity-free orthogonal. Also $\fso_3^H=C^H=0$.
By \eqref{w29:eq:central} and \eqref{w29:eq:dihedral}, $V$ has a common
constituent with $E$ or $E_2$.

\subsection{The quaternionic model}
Suppose $V$ contains an irreducible plane $E_j$ with $j=1$ or $2$.
The cross product of a real orthonormal basis supplies its determinant
line $\delta$. The basis generates a quaternion algebra, so the
image preserves an associative three-plane $\delta+E_j$. On the
pullback of the double cover $\SU(2)\times\SU(2)$ of its $\SO(4)$
stabilizer denote the defining planes by $p,q$. Thus
\[
            V=\Ad^0 p+(p\otimes q),\qquad \Ad^0p=\delta+E_j .
\]
We do not assume separate lifts of either factor on $K_F$.

In the octonionic Jordan algebra write the off-diagonal entries
in positions $23,31,12$ as $a_i=u_i+v_i\ell$ with quaternionic
coordinates. We use
\[
 (u+v\ell)(w+z\ell)=(uw-\bar z v)+(zu+v\bar w)\ell .
\]
Let $M$ be the quaternionic Hermitian matrix with the original
diagonal entries and off-diagonal coordinates $u_i$, and put
$b=(\bar v_1,\bar v_2,\bar v_3)^t$. In these coordinates the cubic
takes the form
\[
                 \det_{\mathbb H} M-b^* M b .
\]
Indeed the mixed terms in
$\operatorname{Re}((a_1a_2)a_3)$ subtract
\[
 \operatorname{Re}(v_1u_3\bar v_2+v_2u_1\bar v_3+v_3u_2\bar v_1)
\]
from $\operatorname{Re}(u_1u_2u_3)$, and the norm terms give the
diagonal contribution. The compact quaternionic unitary group acts
by conjugation on $M$ and left multiplication on $b$. Unit
quaternions act on the right of $b$ by the inverse. These actions
preserve the cubic and the identity. Their complexification gives
the subgroup $(\Sp_6\times\SL_2)/\{\pm(1,1)\}$ in $F_4$.

The defining symplectic six-space restricts as $L=p\otimes C$,
since the first unit quaternion acts diagonally and the real
rotations mix the entries. The remaining plane is $q$. Thus
\begin{equation}\label{w29:eq:quat}
                 \J=\ext^2_0 L+(L\otimes q).
\end{equation}
The trace-free quaternionic Hermitian part gives the first term,
using the symplectic form to turn self-adjoint endomorphisms into
alternating forms.
Figure~\ref{w29:fig:quat-grades} compares the two gradings we construct below.
In the second case grade zero in $\ext^2_0 L$ has
dimension $\binom42+1-1=6$. We pair the four zero weights among
themselves, include the opposite pair, and remove the form.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[kfig]
\foreach \d/\lbl/\mult in {0/E/{(2,2,2)},5.9/E_2/{(1,4,1)}}{
 \begin{scope}[xshift=\d cm]
 \node[khead] at (2.56,3.85) {Overlap with $\lbl$};
 \node[knote] at (2.56,3.33) {$(\dim L_{-1},\dim L_0,\dim L_1)=\mult$};
 \draw[kaux] (.65,.15)--(.65,3.02);
 \foreach \grade in {-2,...,2}{
   \pgfmathsetmacro{\y}{1.57+.57*\grade}
   \node[knote,anchor=east] at (.54,\y) {$\grade$};
 }
 \end{scope}
}
\foreach \d/\grade/\a/\b in {
 0/-2/1/0,0/-1/4/4,0/0/4/4,0/1/4/4,0/2/1/0,
 5.9/-2/0/0,5.9/-1/4/2,5.9/0/6/8,5.9/1/4/2,5.9/2/0/0}{
 \pgfmathsetmacro{\x}{.65+\d}
 \pgfmathsetmacro{\y}{1.57+.57*\grade}
 \pgfmathtruncatemacro{\total}{\a+\b}
 \ifnum\a>0
  \fill[KTeal] (\x,\y-.18) rectangle ++({.27*\a},.36);
 \fi
 \ifnum\b>0
  \draw[fill=KSand,draw=KOchre] ({\x+.27*\a},\y-.18) rectangle ++({.27*\b},.36);
 \fi
 \node[anchor=west] at ({\x+.27*\total+.04},\y) {$\total$};
}
\fill[KTeal] (3,-.45) rectangle ++(.42,.29);
\node[anchor=west] at (3.48,-.31) {$\ext^2_0 L$};
\draw[fill=KSand,draw=KOchre] (6.58,-.45) rectangle ++(.42,.29);
\node[anchor=west] at (7.06,-.31) {$L\otimes q$};
\end{tikzpicture}
\caption{The two gradings of $\J$ in \eqref{w29:eq:quat}. Each row gives
one grade, with the total dimension at the end of its bar. The
outer grades disappear when the extreme weight spaces of $L$
are lines. Both columns sum to $26$.}
\label{w29:fig:quat-grades}
\end{figure}
\begin{proposition}\label{w29:prop:planes}
If $V$ contains $E$ or an irreducible $E_2$, the conclusion of
Theorem~\ref{w29:th:product} holds. The construction using an irreducible
$E_2$ needs neither lifting input nor packet transfer.
\end{proposition}
\begin{proof}
\smallskip\noindent\emph{Overlap with $E$.}
First let $C=\Ad^0p$. In the inverse image of the axis normalizer
write the weights of $p$ as $t,t^{-1}$. Let $p_3$ have weights
$t^3,t^{-3}$ and the same lift of the Weyl element, with square
$-1$. On the entire normalizer,
\[
                          L=2p+p_3 .
\]
This follows from the weights and the exchange of opposite weights.
The identity persists on restriction even if weights coincide.
The multiplicity plane of the two copies of $p$ is symmetric.
Its rotation torus commutes with the image. At grades $1,0,-1$
of $L$ we have $p,p_3,p$. Formula~\eqref{w29:eq:quat} gives dimensions
$1,8,8,8,1$ at grades $-2$ through $2$ of $\J$. The primitive
classification of Section~\ref{w29:sec:levis} gives type $B_3$.
Grade zero is
\[
                       1+C+(p_3\otimes q),
\]
by forming the exterior square and removing the form once.
The projected seven-space is therefore $C+(p_3\otimes q)$.
Both summands are oriented and the tensor descends through the
common signs. Apply Proposition~\ref{w29:prop:34}.

\smallskip\noindent\emph{Overlap with $E_2$.}
Now let $\Ad^0p=\delta+E_2$ with $E_2$ irreducible. On the inverse
image of $N$ we have $t^2=\chi^2$ after interchanging weights if
necessary. In $p\otimes E$ take the two opposite lines of weights
$t/\chi$ and $\chi/t$. The characters agree on that subgroup.
An element of the other component exchanges the two lines and
squares to $-1$ on their span. Diagonalizing it with eigenvalues
$i,-i$ gives two inverse characters of the full covering group.
These lines pair symplectically. Scale them inversely and fix
their symplectic complement. The resulting commuting torus has
grades $1,-1$ once each on $L$ and four zero weights. On $\J$
the dimensions are $14,6,6$ at $0,1,-1$. The dominant cocharacter
is $(1,1,0,0)$, so Proposition~\ref{w29:prop:three} applies.
\end{proof}

\section{The dihedral group of order eight}\label{w29:sec:eight}

The remaining overlap is with a line of $E_2$, so $\chi^2=\chi^{-2}$
and $m=4$. Let $\epsilon$ be such a line occurring in $V$.
It is distinct from $\delta$ and nontrivial on a generating rotation.
Put $N_0=\ker\epsilon$. Choose a unit vector $v$ in the
$\epsilon$-line, and choose axes diagonalizing the corresponding
traceless symmetric matrix with eigenvalues $1,-1,0$. Then
\begin{equation}\label{w29:eq:eight}
 \begin{aligned}
 V&=\epsilon+B,\qquad &B|_{N_0}&=X+X^\vee,\qquad \det X=1,\\
 C|_{N_0}&=a+b+\delta,\qquad &ab&=\delta|_{N_0}.
 \end{aligned}
\end{equation}
Here $X$ comes from the stabilizer $\SU(3)$ of $v$, and $a,b$ are
distinct signs exchanged outside $N_0$. We write restrictions of
characters by the same symbols when the group is clear.

\begin{lemma}\label{w29:lem:order}
The joint image lies in a dual $B_3$ Levi. Its standard projection
$V'$, spin module $S_8$ and Clifford norm $\nu$ satisfy
\begin{equation}\label{w29:eq:restrict}
 V'=\epsilon+\delta B,\qquad
 S_8|_{N_0}=a+b+aX+bX^\vee,\qquad \nu|_{N_0}=\delta .
\end{equation}
\end{lemma}
\begin{proof}
Use the second $\SU(3)$ in \eqref{w29:eq:two3}. Before its rotation
component acts, an element reversing $v$ acts by inverse transpose
on this second group, as seen from the signs on the skew and imaginary
symmetric parts of its Lie algebra. On the adjoint eight-space
inside $\J$ the action is transpose, being negative on $v\otimes C$
and positive on the symmetric matrices. The rotation component
interchanges axes one and two. Thus the whole image centralizes the
second torus $\operatorname{diag}(t,t^{-1},1)$.

The grades on \eqref{w29:eq:two3} have the $B_3$ dimensions.
The diagonal traceless matrices give $1+\epsilon$ in grade zero,
and the last axis gives $\delta B$ there. In grade one the two
off-diagonal matrix entries supply $a\delta,b\delta$, equal to
$b,a$ on $N_0$. The other two terms give $aX+bX^\vee$ up to
the choice of dual label. In grade two the matrix unit supplies
$ab=\delta$ on $N_0$. Lemma~\ref{w29:lem:grades} gives
\eqref{w29:eq:restrict}.
\end{proof}

Figure~\ref{w29:fig:matrix-grades} tracks the lines $[E_{ij}]$ of the off-diagonal matrix units.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[kfig]
  \node[khead] at (1.55,1.32) {Grades of matrix units};
  \node[knote] at (1.55,.80) {$h_i-h_j,\quad h=(1,-1,0)$};
  \foreach \x/\ch in {.54/a,1.62/b,2.70/\delta}{
    \node at (\x,.28) {$\ch$};
    \node at (-.32,-\x) {$\ch$};
  }
  \fill[KSand] (1.08,0) rectangle (2.16,-1.08);
  \fill[KWash] (2.16,0) rectangle (3.24,-1.08)
               (1.08,-2.16) rectangle (2.16,-3.24);
  \foreach \x in {0,1.08,2.16,3.24} {
    \draw[kaux] (\x,0)--(\x,-3.24) (0,-\x)--(3.24,-\x);
  }
  \foreach \x/\y/\g in {.54/.54/0,1.62/1.62/0,2.70/2.70/0,
                 .54/1.62/-2,.54/2.70/-1,2.70/1.62/-1}
    \node[knote] at (\x,-\y) {$\g$};
  \node[text=KOchre] at (1.62,-.54) {$\mathbf{+2}$};
  \node[text=KTeal] at (2.7,-.54) {$\mathbf{+1}$};
  \node[text=KTeal] at (1.62,-2.70) {$\mathbf{+1}$};
  \node[khead] at (7.77,1.32) {Action outside $N_0$};
  \node[knote] at (7.77,.80)
    {$[E_{ij}]\longmapsto [E_{\sigma(j),\sigma(i)}],\quad\sigma=(1\,2)$};
  \draw[kaux] (4.35,.36)--(11.17,.36);
  \node[khead] at (5.18,-.42) {Grade $1$};
  \node (u) at (7.02,-.42) {$[E_{13}]$};
  \node (v) at (9.89,-.42) {$[E_{32}]$};
  \draw[karr,<->] (u)--(v);
  \node[knote] at (7.02,-1.02) {$a\delta=b$};
  \node[knote] at (9.89,-1.02) {$b\delta=a$};
  \draw[kaux] (4.35,-1.56)--(11.17,-1.56);
  \node[khead,text=KOchre] at (5.18,-2.25) {Grade $2$};
  \node (w) at (7.02,-2.25) {$[E_{12}]$};
  \node (z) at (9.89,-2.25) {$[E_{12}]$};
  \draw[karr,draw=KOchre] (w)--(z);
  \node[knote] at (8.46,-2.88) {$ab=\delta$};
\end{tikzpicture}
\caption{Row and column signs on $N_0$ multiply to give the
character of $[E_{ij}]$. Transpose followed by the axis exchange
preserves grades. The diagonal contributes two dimensions.}
\label{w29:fig:matrix-grades}
\end{figure}

If $V$ contains a plane of determinant $\epsilon$, the twisted
plane in $\delta B$ together with $\epsilon$ gives an oriented
three-space in $V'$ preserving an axis. If $V$ contains another
quadratic line $\beta$, the cross product gives $\epsilon\beta$.
The three lines $\epsilon,\delta\beta,\delta\epsilon\beta$ in
$V'$ have product one. In either case a nondiscrete projection
is covered by Lemma~\ref{w29:lem:smaller}. In the discrete case the
three-space is nontoral, since a torus would give a centralizer
of positive dimension in $\SO_7$. Apply Proposition~\ref{w29:prop:34}.

Every invariant plane gives its determinant line by the cross
product. Thus, in the remaining cases, multiplicity-free
orthogonality and absence of a fixed vector leave only the
partitions $1+6$ and $1+3+3$ for $V$. In both cases $X$ is
irreducible. In the first the endomorphism dimension of the
restricted six-space is at most two by index-two reciprocity.
In the second each irreducible three-space stays irreducible
on an index-two subgroup by odd dimension. We may also assume
$V'$ discrete by Lemma~\ref{w29:lem:smaller}.

\section{Spin comparison with a multiplier}\label{w29:sec:multiplier}

Apply Lemma~\ref{w29:lem:generic} to $V'$ of Lemma~\ref{w29:lem:order}
and write $W,\omega$ for
the unitary weak spin system and central character. Use the double
cover of the compact joint image closure of $(\rho,c,W,\omega)$
given by $z^2=\omega/\nu$. Put $R=W/z$ and retain the name $N_0$ for
the inverse image of that subgroup. Two lifts of the same standard
class differ up to conjugacy by a central scalar, with square the
ratio of their Clifford norms. Comparison of the global linear
systems as in Section~\ref{w29:sec:spin} therefore gives on the cover
\begin{equation}\label{w29:eq:mult}
 R^\vee=\nu^{-1}R,\qquad R^{\otimes2}=S_8^{\otimes2},\qquad
                    \ext^2R=\ext^2 S_8 .
\end{equation}

\begin{proposition}\label{w29:prop:mult}
Under \eqref{w29:eq:eight}--\eqref{w29:eq:mult} with $X$ irreducible,
$R=\eta S_8$ for a quadratic character $\eta$ of the full cover.
\end{proposition}
\begin{proof}
On $N_0$ put
\[
 R_0=R|_{N_0}/a,\qquad T_0=S_8|_{N_0}/a=1+\delta+X+\delta X^\vee .
\]
The constituents of $T_0$ are distinct by dimension and determinant,
and the multiplier is $\delta$. On the whole cover the two pairs
of $S_8$ are exchanged internally outside $N_0$, since reversal of
$v$ interchanges $X$ and $X^\vee$ and the axes are exchanged.
Thus $S_8$ has two inequivalent irreducible blocks of dimensions
two and six. The spin form is symmetric of multiplier $\nu$, and
its restriction to each block is nondegenerate by their different
dimensions. Hence $\nu$ has multiplicity zero in $\ext^2 S_8$.
The endomorphism dimension and \eqref{w29:eq:mult} give two inequivalent
$\nu$-orthogonal irreducible blocks of $R$ as well. Both traces
vanish outside $N_0$, for their squares agree and $S_8$ has trace
zero there. In particular $\epsilon R=R$.

\smallskip\noindent\emph{Dimensions on the subgroup.}
If twisting by $\epsilon$ exchanges the two blocks, each restricts
irreducibly by reciprocity, and $R_0=2U_4$ with $U_4$ irreducible
of dimension four. Count the trivial summands of the symmetric
squares. For $R_0$ we find
\[
 \dim(\Sym^2 R_0)^{N_0}=
 \begin{cases}
 0 & \text{if $U_4$ is not self-dual},\\
 1 & \text{if $U_4$ is symplectic},\\
 3 & \text{if $U_4$ is orthogonal}.
 \end{cases}
\]
For $T_0$ the count is $2$ or $4$, since $X\otimes\delta X^\vee$
has no invariant by determinants and a self-dual three-space is
orthogonal. These sets of counts are disjoint, yet the symmetric
squares agree by \eqref{w29:eq:mult}. Each global block therefore
splits into two inequivalent constituents exchanged outside $N_0$.
The four are distinct because $\dim\End_{N_0}R_0=4$.

\smallskip\noindent\emph{Excluding four planes.}
The determinants of four such planes would have to be characters
of $\ext^2T_0$, hence of the form $\delta\chi$ with $\chi$ a
self-twist of $X$. Indeed the two lines contribute $\delta$, the
two three-spaces contribute $\delta\End X$ in their cross term,
and the exterior square of an irreducible three-space is again
irreducible of dimension three. No plane can have determinant
$\delta$, since a $\delta$-symplectic irreducible cannot occur
once in a $\delta$-orthogonal module. All other $\delta\chi$ occur
at most once by Schur's lemma.

Count the characters of cube one in an endomorphism space, with
multiplicity, and denote their number by $n_3$. Four distinct
nonidentity self-twists force at least nine in total, since their
group has exponent three by determinants. The two endomorphism
spaces of the three-spaces each contribute at least nine. Each
ordered pair of planes in $\End R_0$ contributes at most one,
since the ratio of any two would be a self-twist of square one.
Hence
\[
  n_3(\End T_0)\ge 2\cdot 9=18,\qquad
  n_3(\End R_0)\le 4^2=16,
\]
contrary to $\End R_0=\End T_0$.

The only remaining dimensions are $1,1,3,3$. The character $\delta$
occurs twice in $\ext^2T_0$. On $R_0$ it can only arise by pairing
the lines and by pairing the three-spaces. Both must contribute,
so for an irreducible three-space $U$ we have
\[
                R_0=\alpha+\delta\alpha^{-1}+U+\delta U^\vee .
\]

\smallskip\noindent\emph{The character of the line.}
Set $L=N_0\cap\ker\delta$. We show $\alpha^2=1$. If $X$ is self-dual,
the trivial multiplicity four in the symmetric square forces all
four constituents of $R_0$ to be self-dual. Otherwise this
multiplicity is two. Suppose $\mu=\alpha^2\ne1$. The two lines
are non-self-dual and their product is $\delta\ne1$, so $U$ must
be self-dual. Also $\mu\ne\delta$ since the lines are distinct.

There are only two possible sources for $\mu$ in $\Sym^2 T_0$.
If it comes from $X\otimes\delta X^\vee$, then $\mu$ is $\delta$
times a nontrivial cubic character and has order six. It occurs
once in each of the symmetric and exterior squares, since every
character in a tensor square of $X$ or $X^\vee$ has cube one by
determinants. In $\ext^2R_0$ it must come from $U\otimes\delta U^\vee$.
This same cross term contributes to $\Sym^2R_0$ in addition to
$\alpha^2$, an excess.

Otherwise we may suppose $\mu$ occurs in $\Sym^2 X$. Interchanging
$X,X^\vee$ replaces $T_0$ by $\delta T_0$, leaving both squares
unchanged. We have $X^\vee\mu=X$ and $\mu^3=1$. Hence $Y=X\mu$
is self-dual, orthogonal and of determinant one. It has no
$\mu$-self-twist, since such a twist would give $X=X^\vee$.
The restriction $Y|_L$ is irreducible by odd dimension and index
two. It still has no $\mu$-self-twist, since $Y\mu$ is neither
$Y$ nor $Y\delta$, the latter excluded by determinant. Also
$\mu|_L$ is nontrivial.

\smallskip\noindent\emph{Restriction to the cubic kernel.}
Put $M=L\cap\ker\mu$. The restriction $Y|_M$ is irreducible by
index-three reciprocity. On $M$ the modules are $2(1+Y)$ and
$2(\alpha+U)$. Cancel the factor four in their tensor squares,
then use $\ext^2(2D)=2\ext^2D+D^{\otimes2}$ for a module $D$.
Since $\ext^2 U=\det(U)U$ and $\ext^2 Y=Y$, this gives
\[
                 2Y|_M=(\alpha U+\det(U)U)|_M.
\]
Each summand on the right must equal $Y|_M$. Their quadratic
ratio is trivial by determinants. On $L$, $\det(U)U=Y$ because
the only possible difference is a cubic twist, excluded by
self-duality and absence of a nontrivial $\mu$-self-twist.
Also $\alpha=\det(U)\mu^{-1}$ there by squaring and restriction
to $M$. For $g\in L\setminus M$ write $y=\tr Y(g)$. Equality
of squared traces is now
\[
                         (2-y)^2=(2y-1)^2 .
\]
Thus $y=\pm1$. Since $\mu(g)$ has order three, squaring keeps
$g$ in $L\setminus M$. For the oriented orthogonal three-space,
\[
    \tr Y(g^2)=y^2-2\tr(\ext^2 Y)(g)=y^2-2y .
\]
Figure~\ref{w29:fig:trace-escape} shows the contradiction within two
squarings. We conclude $\alpha^2=1$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[kfig]
\foreach \x/\s/\z in {2/g/{\zeta},5.55/{g^2}/{\zeta^2},9.1/{g^4}/{\zeta}}{
 \node at (\x,2.94) {$\s$};
 \node at (\x,2.31) {$\z$};
}
\node[anchor=east,knote] at (1.06,2.94) {Element};
\node[anchor=east,knote] at (1.06,2.31) {$\mu$};
\draw[kaux] (.04,1.91)--(10.51,1.91);
\node[anchor=east,knote] at (1.06,1.29) {Trace};
\foreach \x/\y/\v in {2/1.29/1,5.55/1.29/{-1},2/.36/{-1}}
  \node[draw=KTeal,fill=KWash,circle,inner sep=0pt,minimum size=6.6mm] at (\x,\y) {$\v$};
\foreach \x/\y in {9.1/1.29,5.55/.36}
  \node[draw=KOchre,fill=KSand,minimum size=6.6mm,inner sep=0pt] at (\x,\y) {$3$};
\foreach \x/\y in {2/1.29,5.55/1.29,2/.36}{
  \draw[karr] (\x+.39,\y)--++(2.77,0);
}
\node[knote,text=KOchre] at (8.44,.36) {$3\notin\{-1,1\}$};
\end{tikzpicture}
\caption{Squaring on $L\setminus M$, with $\zeta=\mu(g)$.
The cubic character stays nontrivial. In the two trace rows,
each arrow applies $y\mapsto y^2-2y$. Neither possible starting
value can stay in the allowed set.}
\label{w29:fig:trace-escape}
\end{figure}

\smallskip\noindent\emph{Extension and matching.}
For $s$ outside $N_0$ the two characters $a\alpha,b\alpha^{-1}$
are exchanged, as are $a,b$. Thus $\alpha^s=\alpha^{-1}=\alpha$.
The two distinct paired lines are isotropic. On such an induced
plane with symmetric form of multiplier $\nu$, an exchanging
element acts by an off-diagonal matrix and the product of its
off-diagonal entries is $\nu(s)$. Applying this to the two planes
in $R$ and $S_8$ gives
\[
                 a(s^2)\alpha(s^2)=a(s^2)=\nu(s).
\]
Invariance and $\alpha(s^2)=1$ allow extension of $\alpha$ to a
quadratic character of the full cover by choosing either sign on
$s$. Twist $R$ by this extension to align the planes and rename
the three-space $U$.

\smallskip\noindent\emph{Matching the three-spaces.}
On $L$, both normalized modules now have two trivial lines.
The three-spaces $U|_L,X|_L$ remain irreducible. If $U|_L$ were
inequivalent to both $X|_L$ and $X^\vee|_L$, then the terms
$2U+2U^\vee$ in the exterior square on $L$ would have to fit into
$1+X\otimes X^\vee$. All other terms on that side are copies of
$X,X^\vee$ by determinant one. This would require twelve dimensions
in ten. Hence on $N_0$ we have $U=X$ or $X^\vee$ up to a
$\delta$-twist by index-two reciprocity. These possibilities give
$R_0=T_0$ or $R_0=\delta T_0$. The latter character $\delta$
already extends. Both full traces vanish outside $N_0$. Restoring
the first twist gives $R=\eta S_8$ as claimed.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{w29:th:product}]
In the remaining case, Proposition~\ref{w29:prop:mult} gives a
character $z\eta$ descending across the central kernel of
the cover. Indeed $S_8$ is pulled back and $\eta$ acts by the scalar
sign there. Twist the $\GSp_6$ system by its inverse through the
similitude. Standard classes, Clifford norm and spin spectra now
match. These determine the good $\GSpin_7$ class. The only possible
remaining factor is $-1$. If the spin trace is nonzero it distinguishes
the sign. If it vanishes, write the standard spectrum as
$1,t_1^{\pm1},t_2^{\pm1},t_3^{\pm1}$. Up to a nonzero scalar the
spin trace is
\[
                         \prod_{j=1}^3(t_j^{1/2}+t_j^{-1/2}).
\]
Thus some $t_j=-1$ and Lemma~\ref{w29:lem:sign} removes the sign.
Induction yields the claimed weak realization.

Section~\ref{w29:sec:irred} handled the cases where $C$ is irreducible
or the first centralizer has positive dimension. The toral case follows
from Theorem~\ref{w29:th:torus}. Propositions~\ref{w29:prop:easy}
and~\ref{w29:prop:planes} and the reductions of Section~\ref{w29:sec:eight}
exhaust the other possibilities. Each inducing parameter is
bounded, including the ones obtained by the global cubic or
quadratic character replacements. Only the applications of
Proposition~\ref{w29:prop:34} use the additional packet input.
\end{proof}

\section{A pole criterion and the elliptic boundary}\label{w29:sec:poles}

For a finite set $\Sigma$ containing all excluded places define
\begin{equation}\label{w29:eq:test}
 \mathcal D(s)=
 \frac{L^\Sigma(s,\ext^2V)}{L^\Sigma(s,V)}
 L^\Sigma(s,C)
 \frac{L^\Sigma(s,V\otimes\Sym^2 C)}{L^\Sigma(s,V)} .
\end{equation}
The quotient notation uses only actual modules. Indeed
$\ext^2 V=V+\fg_2$, $\fso_3=C$ and $\Sym^2 C=1+S$.
By \eqref{w29:eq:branch} the three factors in \eqref{w29:eq:test} come
from the following summands of the adjoint module.
\[
 \begin{array}{c|ccc|c}
  &\fg_2&\fso_3&V\otimes S&\ff_4\\ \hline
 \text{Dimension}&14&3&7\cdot5&52
 \end{array}
\]
Thus $\mathcal D(s)$ is its partial standard product.

\begin{theorem}\label{w29:th:test}
Assume the arithmetic inputs of Section~\ref{w29:sec:inputs}, the packet
input of Section~\ref{w29:sec:xu} and either lifting input of
Section~\ref{w29:sec:packet}. The following conditions on a bounded pair
are equivalent.
\begin{enumerate}
\item The product $\mathcal D(s)$ has a pole at $1$.
\item The joint centralizer in $F_4$ has positive dimension.
\item The prescribed classes have a weak realization by induction
from a proper split Levi equipped with a coherent bounded dual
parameter for its inducing classes.
\end{enumerate}
The pole order equals the right side of \eqref{w29:eq:central}.
Only the implication from the second condition to the third uses
the additional inputs of Section~\ref{w29:sec:packet}.
\end{theorem}
\begin{proof}
The pole test of Section~\ref{w29:sec:inputs} applied to the adjoint
module and \eqref{w29:eq:central} prove the first equivalence and the
order formula. Theorem~\ref{w29:th:product} gives the construction.

Conversely, apply the adjoint representation to the given pair and
to the possibly unrelated inducing parameter. Equality of their
good $F_4$ classes implies equality of their adjoint $K_F$-modules
by isobaric uniqueness. The Levi parameter fixes the Lie algebra
of the connected center of its Levi, of positive dimension. Hence
the original pair has a nonzero adjoint invariant.
\end{proof}

Allowing a commuting real norm part in the replacement parameter
does not change the obstruction. Every adjoint eigenvalue of the
bounded parameter has modulus one. A nonzero real split weight
would give a different modulus at every good place. Faithfulness
of the adjoint representation of $F_4$ therefore forces the real
part to vanish.

For a bounded general linear or split classical source with a
compatible parameter and a dual map through our product, the pole
criterion suffices for weak transfer. Example~\ref{w29:ex:tetra} has
one mixed invariant and no separate factor invariants. For
irreducible $C$ the elliptic locus, where the joint centralizer is
finite, is given precisely by
\[
             \fg_2^H=0,\qquad \Hom_H(V,\Sym^2_0 C)=0 ,
\]
since $\fso_3^H=0$. The full compact product satisfies both
vanishings. Its group centralizer is even trivial, since the
centralizer of $r(G_2)$ is $\SO_3$ and the latter has trivial
center. Thus the full subgroup cannot be contained in a proper
centralizer of a semisimple element. The invariant Jordan cubic
persists, as is already seen on $\operatorname{diag}(1,1,-2)$.
Its pole under the dictionary cannot detect the Levi criterion.

The elliptic obstruction concerns coherent proper Levi replacements,
even with elementwise conjugators. Our argument leaves direct
automorphic occurrence in the general elliptic case open. The
marked-tower argument of \hyperlink{work37}{Chapter~37},
Theorem~\ref{w37:markedocc}, applies to a bounded position in
a proper Levi of split $F_4$. It does not apply to the full
commuting product by that route. Likewise the
comparison of Section~\ref{w29:sec:multiplier} uses the specific
index-two structure of \eqref{w29:eq:restrict}. A general bounded
$\GSpin_7$ input would require additional control of the spin
system or of its scalar ambiguity. We make no assertion of
uniqueness, all-place compatibility or cuspidality of the resulting
$F_4$ representation.

\par\clearpage
\expandafter\xdef\csname KMbackstate29part\endcsname{\number\value{part}}
\expandafter\xdef\csname KMbackstate29chapter\endcsname{\number\value{chapter}}
\expandafter\xdef\csname KMbackstate29section\endcsname{\number\value{section}}
\expandafter\xdef\csname KMbackstate29subsection\endcsname{\number\value{subsection}}
\expandafter\xdef\csname KMbackstate29subsubsection\endcsname{\number\value{subsubsection}}
\expandafter\xdef\csname KMbackstate29equation\endcsname{\number\value{equation}}
\expandafter\xdef\csname KMbackstate29figure\endcsname{\number\value{figure}}
\expandafter\xdef\csname KMbackstate29table\endcsname{\number\value{table}}
\expandafter\xdef\csname KMbackstate29footnote\endcsname{\number\value{footnote}}
\expandafter\xdef\csname KMbackstate29tocdepth\endcsname{\number\value{tocdepth}}
\expandafter\xdef\csname KMbackstate29secnumdepth\endcsname{\number\value{secnumdepth}}
\expandafter\xdef\csname KMbackstate29theorem\endcsname{\number\value{theorem}}
\KMfinish
\KMstart{30}
\def\KMchap{30}\def\KMguide{kmpart8}\def\KMpart{VIII}\def\KMrunning{Type \(A\) Levi subgroups}\def\KMbridge{In the preceding construction a character adjusted a spin lift. To induce from a Levi subgroup of type \(A\), we must make characters on several general linear factors agree on the common center. The supplement returns to \(F_4\) and asks whether agreement of spectra determines the required local classes.}
\def\chaptername{Chapter 30\space\textperiodcentered\space\S}
\KMarticle
\KMreset{corollary}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{remark}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother


\definecolor{KInk}{gray}{0}
\colorlet{KTeal}{KMteal}
\colorlet{KOchre}{KMrust}
\definecolor{KMuted}{gray}{0.2039}
\definecolor{KRule}{gray}{0.5451}
\colorlet{KWash}{KMmint}
\colorlet{KSand}{KMsand}
\tikzset{
  kfig/.style={x=1cm,y=1cm,font=\small,text=KInk,
    line width=.62pt,line cap=round,line join=round,>={Stealth[length=4.2pt,width=3.6pt]}},
  khead/.style={font=\sffamily\bfseries\footnotesize,text=KTeal},
  knote/.style={font=\footnotesize,text=KMuted},
  karr/.style={->,draw=KTeal,line width=.82pt},
  kaux/.style={draw=KRule,line width=.45pt}
}

\hypersetup{pdftitle={Weak realization through type A Levis in E6, E7, E8},
  pdfauthor={Komorebi P.},pdfsubject={Central quotients and recognition of F4 classes}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\A}{\mathbb A}
\newcommand{\Gm}{\mathbf G_m}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\der}{\mathrm{der}}
\newcommand{\tors}{\mathrm{tors}}
\newcommand{\sat}{\mathrm{sat}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\ext}{\mathop{\bigwedge}\nolimits}
\newcommand{\Weyl}{\mathcal W}
\setlength{\emergencystretch}{1em}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother

\KMbegin

\hypertarget{work30}{}\label{work30}\pdfbookmark[1]{30. Weak realization through type A Levis in E6, E7, E8 — With a supplement on recognition of F4 classes}{workmark30}

\title[Weak realization through type $A$ Levis]{Weak realization through\\type $A$ Levis in $E_6,E_7,E_8$\\[6pt]
\small With a supplement on recognition of $F_4$ classes}
\author{Komorebi P.}
\date{December 30, 2026}
\maketitle
\begin{abstract}
Assuming a common global parameter group, a general linear
correspondence and the stated induction input, we construct weak
automorphic realizations for supplied bounded parameters in certain
type $A$ Levis. A direct construction
applies in 405 of the 420 labeled positions for split simply connected
$E_6,E_7,E_8$. All 420 admit a second construction when the parameter
comes from a bounded parameter in a connected reductive group with
simply connected derived group via an algebraic map. We compute
the obstruction to the direct construction in two ways. In the
supplement we compare semisimple $F_4$ classes by the spectrum of
the 26-dimensional representation. We bound the exponent needed
for power conjugacy by 64, give an
order-three collision and recover every class with one additional
trace. We also give hypotheses under which spectral agreement for
an existing candidate implies agreement of almost all Satake classes.
\end{abstract}

\setlength{\abovedisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt minus 1pt}
\section{Two questions about weak realization}\label{w30:sec:intro}

Let $F$ be a number field and $G$ a split connected reductive
group over $F$. We write $\widehat G$ for its complex dual group.
Given prescribed semisimple classes in $\widehat G$, we seek
\emph{one} automorphic representation of $G(\A_F)$ whose normalized
Satake classes agree with them at all finite places outside a
single finite set. We call this \emph{weak realization}. Two
questions arise. How can we construct such a representation from
a parameter in a dual Levi? If we already have a candidate, how
can we recognize its classes from linear data?

For the construction we fix a standard Levi $M$ of $G$ and a
continuous homomorphism
\[
 r:K_F\longrightarrow \widehat M
\]
with relatively compact image. We call such a parameter bounded.
At a good place $v$ we prescribe the class of $r(\mathrm{Fr}_v)$
under $\widehat M\hookrightarrow\widehat G$. We take $r$ as given.
Constructing it from general automorphic source data is a separate
problem. We call a Levi \emph{of type $A$} if each component of
its derived diagram is a chain of type $A$. This includes the
torus. The diagram alone leaves the central quotient undetermined.

\subsection{Arithmetic hypotheses}\label{w30:sec:assumptions}
We use the following inputs for weak realization.
\begin{enumerate}
\item We assume a common topological group $K_F$ with good
Frobenius classes $\mathrm{Fr}_v$ and a correspondence, up to
equivalence, between continuous finite-dimensional unitary
representations and unitary isobaric systems on general linear
groups over $F$. Irreducibles correspond to unitary cuspidal
representations. We assume compatibility with normalized good
classes, direct sums, tensor products, duals, determinants and
characters, together with Ramanujan and uniqueness from almost
all good classes. In particular, the correspondence in dimension
one uses Hecke characters.
\item We allow automorphic subquotients of normalized parabolic
induction. We use the global induction input that automorphic
Levi data as below give an automorphic subquotient spherical
at almost all places, with good classes given by the dual Levi
inclusion. At an unramified place we use the usual normalization
by the square root of the Borel modulus. The character of the
inducing torus gives the Satake parameter up to the Weyl group
\cite[pp.~3--4]{w30:Garrett}.
\end{enumerate}
We compare any fixed finite list of inputs outside the union of
their exceptional sets. Relative compactness lets us choose invariant
Hermitian forms on all linear coordinates. The global correspondence
is a hypothesis throughout. Section~\ref{w30:sec:density} specifies
a further analytic input for the comparison of classes.

\begin{theorem}[Direct construction]\label{w30:th:direct}
Under the arithmetic hypotheses, every supplied bounded parameter
in $\widehat M$ has a weak realization on $G$ if $M$ is of type
$A$ and $\widehat M_{\der}$ is simply connected. For split simply
connected $G$ of the indicated types the counts are
\begin{center}
\normalfont
\begin{tabular}{@{}lrrr@{}}
\toprule
$G$ & Type $A$ subsets & Direct criterion & Outside the criterion\\
\midrule
$E_6$ & 60 & 57 & 3\\
$E_7$ & 120 & 108 & 12\\
$E_8$ & 240 & 240 & 0\\
\midrule
Total & 420 & 405 & 15\\
\bottomrule
\end{tabular}
\end{center}
For adjoint $G$ all the listed type $A$ subsets pass the criterion.
\end{theorem}

We count labeled subsets of a fixed simple system. Different
subsets may define conjugate Levis. In particular the count gives
no estimate of the proportion of automorphic transfers obtained.
The direct construction includes the single-chain examples
with general linear factors $\GL_5$, $\GL_6$ and $\GL_7$,
respectively. It also treats several chains simultaneously.
In \hyperlink{work37}{Chapter~37}, Section~\ref{w37:marked},
we return to this count with additional hypotheses on the
parameter group. There we include all $420$ type $A$ positions
and $21$ further positions with a type $D$ factor.

\begin{theorem}[Construction from a source]\label{w30:th:source}
Under the same hypotheses, let $G$ be split simply connected
and $M$ a type $A$ Levi. Suppose $r=f\circ u$, where
\[
 K_F\xrightarrow{\,u\,}D\xrightarrow{\,f\,}\widehat M,
\]
$u$ is continuous and bounded, $D$ is connected complex reductive
with simply connected derived group and $f$ is algebraic. Then
$r$ has a weak realization on $G$. This applies in all 420
positions of Theorem~\ref{w30:th:direct}.
\end{theorem}

Products of general linear and symplectic groups qualify as $D$.
Thus compatible bounded inputs from products of general linear
and split odd special orthogonal groups are covered when the
dual map factors through the indicated Levi and the additional
Weil action is trivial. Containment of the evaluated image in a
Levi need not supply this algebraic factorization. In
Section~\ref{w30:sec:source} we isolate the weaker sufficient
condition of a bounded lift. A parameter in a proper Levi is
nonelliptic in the ambient group.

\subsection{Recognition}
The supplement, beginning in Section~\ref{w30:sec:weights}, treats
the second question for split $F_4$. The local arguments concern
complex semisimple classes and use no automorphic hypotheses.
For the global comparison we require an existing candidate.
The distinction matters for the commuting $G_2\times\SO_3$
in $F_4$. For the full product the centralizer criterion in
\cite{w28:K2} excludes a replacement by a coherent bounded
parameter in a proper Levi under the hypotheses there. Even a
complete class test leaves the occurrence of a suitable
automorphic representation to be proved.

\section{An embedding and its dual quotient}\label{w30:sec:embedding}

\begin{lemma}\label{w30:lem:embed}
Let $L$ be split connected reductive over a field of characteristic
zero, with $L_{\der}=\prod_i\SL_{n_i}$. There is a closed embedding
\[
 L\lhook\joinrel\longrightarrow P=\prod_i\GL_{n_i}\times\Gm^s,
 \qquad s=\dim(L/L_{\der}),
\]
identifying the derived groups. The quotient $P/L$ is a split
torus. Over $\C$, two elements of the image conjugate in $P$
are conjugate in the image.
\end{lemma}

\begin{proof}
Choose a split maximal torus of $L$. Its intersection with
$L_{\der}$ is a maximal torus of $L_{\der}$ and is a closed
subtorus. Restriction on characters is therefore surjective.
For each factor extend its first fundamental weight, taken to
be zero on the other factors. Every coroot belongs to the derived
torus, so the extension is dominant. The highest weight module
restricts to the defining module of this factor. Indeed, after
base change to an algebraic closure the center acts by scalars
and together with the derived group generates $L$. The restriction
is irreducible and has the specified highest weight.

Adjoin a basis of characters of the split abelianization. Any
element of the kernel lies in $L_{\der}$, where the defining
modules detect it. This gives a closed embedding in characteristic
zero. Its image contains $P_{\der}$, hence is normal, with split
torus quotient. Finally $P(\C)=Z(P)(\C)P_{\der}(\C)$, so we can
replace every conjugator by an element of $P_{\der}(\C)$.
\end{proof}

On maximal tori the inclusion gives an exact sequence of
cocharacter lattices with free quotient. Dualizing the root data
therefore gives a surjection in the reverse direction with
connected torus kernel. The roots of $P$ restrict to the roots of
$L$ and their coroots agree under the derived identification.
In the dual sequence all roots of the source vanish on the
kernel, so the kernel is central. The groups are split, hence
the same construction with the dual data gives split groups over
$F$ when we start over $\C$. Figure~\ref{w30:fig:dual-directions}
compares the two uses of this construction.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[kfig]
\node[khead] at (2.55,3.25) {Embed the dual Levi};
\node[khead] at (8.25,3.25) {Embed the Levi};
\draw[kaux] (5.4,-.1) -- (5.4,3.45);
\foreach \u in {0,5.7} {
 \begin{scope}[shift={(\u,0)}]
  \node (kf) at (.55,1.75) {$K_F$};
  \node (m) at (2.5,2.55) {$\widehat M$};
  \node (p) at (4.48,1.75) {$\widehat P$};
  \draw[->] (kf) -- node[above,knote] {$r$} (m);
  \node (ma) at (1.45,.4) {$M$};
  \node (pa) at (3.65,.4) {$P$};
  \draw[kaux] (.3,1.08)--(4.8,1.08);
  \ifdim\u pt=0pt
    \draw[arrows={Hooks[right]->}] (m) -- (p);
    \draw[karr] (kf) -- node[below,knote] {compose} (p);
    \draw[->>] (pa) -- node[above,knote] {$\pi$} (ma);
    \node[knote] at (2.55,-.08) {descend through $Z$};
  \else
    \draw[->>] (p) -- node[above right,knote] {$q$} (m);
    \draw[karr,dashed] (kf) -- node[below,knote] {seek $\widetilde r$} (p);
    \draw[arrows={Hooks[right]->}] (ma) -- (pa);
    \node[knote] at (2.55,-.08) {restrict on cuspidal blocks};
  \fi
 \end{scope}
}
\end{tikzpicture}
\caption{Duality reverses the arrows. The left construction uses
simple connectedness of $\widehat M_{\der}$ and gives a composite
immediately. On the right, Section~\ref{w30:sec:source} uses simple
connectedness of $M_{\der}$ and requires $q\widetilde r=r$.
The two ambient products are chosen separately.}
\label{w30:fig:dual-directions}
\end{figure}

\begin{proof}[Proof of the construction in Theorem~\ref{w30:th:direct}]
Apply Lemma~\ref{w30:lem:embed} to $L=\widehat M$ and denote the
ambient complex product by $\widehat P$. On the automorphic side
we obtain
\[
 1\longrightarrow Z\longrightarrow P\xrightarrow{\,\pi\,}M
   \longrightarrow 1
\]
with $Z$ a split central torus. Realize the coordinates of
$K_F\to\widehat M\to\widehat P$ simultaneously by the assumed
correspondence. Their external tensor product gives automorphic
data on $P(\A_F)$.

\smallskip
\noindent\emph{The character on the kernel.}
The restriction of the central character to $Z(\A_F)$ is trivial.
Indeed, at each good place the torus character for the Satake
class is pulled back along $\pi$. It is trivial on $Z(F_v)$,
and the modulus is trivial there as well. Globally the restricted
character is a tuple of Hecke characters. Uniqueness for $\GL_1$
makes each of them trivial.

Hilbert's Theorem~90 gives surjectivity of $\pi$ on rational
and local points. At all good finite places the split models
also give surjectivity on integral points, since a split torus
torsor over the local ring is trivial by vanishing of its Picard
group. Thus $\pi$ is onto on adeles and
\[
 P(F)Z(\A_F)\backslash P(\A_F)
       \ \simeq\ M(F)\backslash M(\A_F).
\]
The automorphic data descend through this quotient.

\smallskip
\noindent\emph{Descent on each block.}
To spell out the descent for isobaric data, first take the product of the
cuspidal blocks on the corresponding block Levi of $P$. Its
central character on $Z$ is the same, since $Z$ acts by scalars
in each original factor and normalized induction preserves that
action. This Levi contains $Z$ and maps to the corresponding
Levi of $M$ with kernel $Z$. The same surjectivity argument
descends the cusp forms there. Their constant terms still vanish,
since the quotient identifies the relevant unipotent radicals.
We then induce on $M$.

The root subgroups agree, so the normalized
inducing characters at a good place pull back without a modulus
correction. The descended Satake class maps to the prescribed
class in $\widehat P$, and Lemma~\ref{w30:lem:embed} removes any
ambiguity inside $\widehat M$. Normalized induction from $M$ to
$G$ now gives one weak realization.
\end{proof}

\section{The labeled positions in type \texorpdfstring{$E$}{E}}\label{w30:sec:counts}

We number the long chain $1,3,4,5,\ldots,n$ with node $2$
attached to $4$, as in the diagrams in \cite{w30:Sage}. A subset $S$
of retained nodes gives only chains precisely when it omits at
least one of $2,3,4,5$. Indeed, the induced diagram is a forest
and $4$ is its only possible trivalent vertex. This gives
$2^n-2^{n-4}$ type $A$ subsets, including the empty one.

Figure~\ref{w30:fig:supports} puts the two tests on the same diagram.
The fork controls the type of the Levi. The support controls the
index of the coroot lattice.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[kfig,
 kdot/.style={circle,draw=KInk,fill=white,minimum size=14pt,
 inner sep=0pt,font=\footnotesize},
 ksupp/.style={kdot,draw=KTeal,fill=KTeal,text=white}]
\node[khead,anchor=west] at (-1.74,1.47) {Retained nodes and the fork};
\node[khead,anchor=west] at (6.43,1.47) {Failure of saturation};
\draw[kaux] (-1.65,1.18)--(10.27,1.18);
\foreach \rank/\h/\last in {6/0/4,7/-1.67/5,8/-3.34/6}{
  \begin{scope}[shift={(0,\h)}]
    \node[anchor=east] at (-.81,.06) {$E_{\rank}$};
    \draw[KOchre,line width=2.6pt] (1,0)--(3,0) (2,0)--(2,.76);
    \draw[KInk] (0,0)--(1,0) (3,0)--(\last,0);
    \foreach \id/\x/\y in {1/0/0,2/2/.76,3/1/0,4/2/0,5/3/0,6/4/0}
      \node[kdot] at (\x,\y) {$\id$};
    \ifnum\rank=6
       \foreach \id/\x in {1/0,3/1,5/3,6/4}
         \node[ksupp] at (\x,0) {$\id$};
    \fi
    \ifnum\rank=7
       \foreach \id/\x/\y in {2/2/.76,5/3/0,7/5/0}
         \node[ksupp] at (\x,\y) {$\id$};
    \fi
    \ifnum\rank=8
       \node[kdot] at (5,0) {$7$}; \node[kdot] at (6,0) {$8$};
    \fi
  \end{scope}
}
\foreach \y/\num/\den/\ind in {0/3/60/3,-1.67/12/120/2}{
 \node[anchor=west] at (6.43,\y+.30) {$\num$ of $\den$ positions};
 \node[knote,anchor=west] at (6.43,\y-.16) {index $\ind$};
}
\node[anchor=west] at (6.43,-3.04) {$0$ of $240$ positions};
\node[knote,anchor=west] at (6.43,-3.50) {always saturated};
\end{tikzpicture}
\caption{A type $A$ subset omits at least one of the 4 nodes
incident to the heavy edges. In $E_6$ and $E_7$ such a subset
fails saturation exactly when it contains every filled node.}
\label{w30:fig:supports}
\end{figure}

\subsection{The saturation criterion}
The derived maximal torus of $\widehat M$ has cocharacter
lattice equal to the intersection of the ambient lattice with the
rational span of the retained simple coroots. The simply connected
cover has the coroot lattice in this space
\cite[Example~1.2]{w30:Conrad}. Thus $\widehat M_{\der}$ is simply
connected exactly when the retained simple coroots span a
saturated sublattice. For adjoint $G$ the dual simple coroots
already form a basis. For simply connected $G$ the dual group is
adjoint. In its fundamental coweight basis the coroots are the
columns of the symmetric Cartan matrix $C_n$, with diagonal $2$
and off-diagonal entries $-1$ on edges and $0$ elsewhere.

\begin{proposition}\label{w30:prop:sat}
For simply connected $G$, the only possible failures of saturation
are as follows. Each occurs precisely when $S$ contains the entire
indicated support.
\begin{center}
\normalfont
\begin{tabular}{@{}lcl@{}}
\toprule
Type & Index in the saturation & Support\\
\midrule
$E_6$ & $3$ & $\{1,3,5,6\}$\\
$E_7$ & $2$ & $\{2,5,7\}$\\
\bottomrule
\end{tabular}
\end{center}
Every subset in $E_8$ is saturated.
\end{proposition}

\begin{proof}
Write $p_n=3,2,1$ for $n=6,7,8$, respectively. The following
matrices make the denominator calculation explicit.
\begingroup\small\setlength{\arraycolsep}{3.5pt}
\[
 B_6=\begin{pmatrix}
 4&3&5&6&4&2\\3&6&6&9&6&3\\5&6&10&12&8&4\\
 6&9&12&18&12&6\\4&6&8&12&10&5\\2&3&4&6&5&4
 \end{pmatrix},
 \quad B_7=\begin{pmatrix}
 4&4&6&8&6&4&2\\4&7&8&12&9&6&3\\6&8&12&16&12&8&4\\
 8&12&16&24&18&12&6\\6&9&12&18&15&10&5\\
 4&6&8&12&10&8&4\\2&3&4&6&5&4&3
 \end{pmatrix},
\]
\endgroup
\[
 B_8=\begin{pmatrix}
 4&5&7&10&8&6&4&2\\5&8&10&15&12&9&6&3\\7&10&14&20&16&12&8&4\\
 10&15&20&30&24&18&12&6\\8&12&16&24&20&15&10&5\\
 6&9&12&18&15&12&8&4\\4&6&8&12&10&8&6&3\\2&3&4&6&5&4&3&2
 \end{pmatrix}.
\]
Direct multiplication gives $B_nC_n=C_nB_n=p_n\mathrm{Id}_n$, where
$\mathrm{Id}_n$ is the identity matrix. For $n=6,7$ we have
\[
 B_n\equiv v_nv_n^t\pmod{p_n},\quad
 v_6=(1,0,-1,0,1,-1)^t,\quad v_7=(0,1,0,0,1,0,1)^t.
\]
Take $x\in\Q^n$ supported on $S$ with $C_nx$ integral. Then
$p_nx=B_n(C_nx)$ is integral, settling $E_8$. In the other
cases $x$ modulo integral vectors is determined by $p_nx$
modulo $p_n$, which lies in the line spanned by $v_n$. Any
nonzero residue has the entire indicated support. Conversely
$C_nv_n\equiv0\pmod{p_n}$ by the identity for $C_nB_n$ and a
nonzero entry of $v_n$. Thus $v_n/p_n$ supplies a class of
order $p_n$ whenever that support is retained. These classes
of rational vectors modulo integral ones compute exactly the
saturation quotient, via multiplication by $C_n$.
\end{proof}

\subsection{A second proof without denominators}
We can instead solve the Cartan equations over any additive
abelian group. Write $a,b,c,d,e,f,g,h$ for the node coordinates
and put zero at the first node beyond the end. Reading the first
six rows gives
\[
 c=2a,\qquad d=2b=2c-a,\qquad e=2d-b-c,\qquad
 f=2e-d,\qquad g=2f-e.
\]
Hence $d=3a=2b$, $e=4a-b$, $f=5a-2b=2a$ and $g=b$.
The boundary equation now determines the kernel.
\[
 \begin{array}{c@{\qquad}l@{\quad}l}
 \text{Type}&\text{End of chain}&\text{Kernel vectors}\\[2pt]
 E_6 & g=0 & av_6,\quad 3a=0\\
 E_7 & 0=2g-f=a & bv_7,\quad 2b=0\\
 E_8 & h=2g-f=a,\quad 0=2h-g & 0
 \end{array}
\]
In the last row $b=2a$, whence $3a=2b=4a$ forces $a=b=0$.
Substitution checks the converses.
Specializing to $\Q/\Z$ and setting the omitted coordinates to
zero gives precisely the rational classes used above.

\begin{proof}[Completion of the proof of Theorem~\ref{w30:th:direct}]
In $E_6$ a failing chain subset contains $1,3,5,6$ and may
contain at most one of $2,4$. This gives three choices. In
$E_7$ it contains $2,5,7$ and may contain at most one of $3,4$,
with $1,6$ free. This gives twelve. Subtraction from the chain
counts proves the table. Among maximal Levis the successful
deletions are $3,5$ in $E_6$, $2,5$ in $E_7$ and $2,3,4,5$ in
$E_8$. Deleting $4$ in $E_8$, for instance, gives a simultaneous
construction for $A_2+A_1+A_4$.
\end{proof}

\section{Lifting and cuspidal restriction}\label{w30:sec:source}

Suppose now that $G$ is simply connected. The coroot basis
argument on the automorphic side gives simple connectedness
of $M_{\der}$. Apply Lemma~\ref{w30:lem:embed} to $M$ itself.
The resulting inclusion $M\subset P$ has dual sequence
\begin{equation}\label{w30:eq:extension}
 1\longrightarrow T_0\longrightarrow\widehat P
 \xrightarrow{\,q\,}\widehat M\longrightarrow 1
\end{equation}
with central torus kernel. The direction of the dual map has
changed. We now need a lift of the parameter.

\begin{proposition}\label{w30:prop:lift}
Under the arithmetic hypotheses, a continuous bounded lift
$\widetilde r:K_F\to\widehat P$ of $r$ through
\eqref{w30:eq:extension} suffices for weak realization on $G$.
\end{proposition}

\begin{proof}
Decompose each general linear coordinate of $\widetilde r$ into
irreducibles. After conjugation these give a block Levi
$\widehat P_0$. Figure~\ref{w30:fig:separate-blocks} illustrates why
we retain a block for each occurrence of an irreducible.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[kfig]
\node[khead] at (1.7,3.65) {One linear coordinate};
\node[khead] at (5.3,3.65) {Block Levi};
\node[khead] at (9,3.65) {Cuspidal data};
\begin{scope}[shift={(.25,3.22)},x=.42cm,y=-.42cm]
\foreach \j in {0,...,7}
  \draw[kaux] (\j,0)--(\j,7) (0,\j)--(7,\j);
\foreach \u/\v/\c/\l/\y/\b/\rep in {0/2/KWash/U/1/2/U,2/4/KWash/U/3/2/U,4/7/KSand/V/5.5/3/V}{
 \draw[draw=KInk,fill=\c] (\u,\u) rectangle (\v,\v);
 \node at (\y,\y) {$\l$};
 \draw[karr,preaction={draw=white,line width=2.4pt,-}] (\v,\y)--(9.9,\y);
 \node at (12,\y) {$\GL_{\b}$};
 \draw[karr] (14,\y)--(18.2,\y);
 \node at (20.85,\y) {$\pi_{\rep}$};
}
\end{scope}
\end{tikzpicture}
\caption{A possible decomposition $U\oplus U\oplus V$ in dimension
$7$, with $\dim U=2$ and $\dim V=3$. The two copies of $U$ give
the same cusp on distinct $\GL_2$ factors. The three factors carry
$\pi_U\boxtimes\pi_U\boxtimes\pi_V$ before restriction.}
\label{w30:fig:separate-blocks}
\end{figure}

Choose compatible Borels and tori. Since $M$
contains $P_{\der}$, the intersection $M_0=P_0\cap M$ is a Levi
of $M$ with the same derived group as $P_0$, and $P_0/M_0$
is a split torus. Indeed $P_0$ contains the common ambient
maximal torus of the standard Levis of $P$, and $M_0$ contains
the maximal torus of $M$ and the selected root groups.
Dually $q(\widehat P_0)=\widehat M_0$.

The dictionary gives a unitary cuspidal representation $\pi_0$
of $P_0(\A_F)$, with repeated blocks on separate factors.
By Labesse and Schwermer \cite[Theorems~1.1.1 and 5.2.1]{w30:LS},
its restriction contains a cuspidal automorphic representation
$\sigma_0$ of $M_0(\A_F)$. The groups are connected reductive
and the inclusion induces an isomorphism on derived groups.
Decomposing the parameter first is essential to this application
of the cuspidal restriction theorem.

We verify the unramified classes of this single constituent.
At a common good finite place write $B_P$ for a split Borel of
$P_0$ and $B_M=B_P\cap M_0$. The maximal torus of $P_0$ maps
onto $P_0/M_0$ with split connected kernel, so
\[
 P_0(F_v)=B_P(F_v)M_0(F_v).
\]
The Borel unipotent radicals agree and hence so do the moduli on
$B_M$. Thus for a torus character $\xi$ we claim that restriction
identifies the normalized principal series
\[
  \left.\operatorname{Ind}_{B_P(F_v)}^{P_0(F_v)}\xi
  \right|_{M_0(F_v)}
    \simeq
  \operatorname{Ind}_{B_M(F_v)}^{M_0(F_v)}
          \bigl(\xi|_{B_M(F_v)}\bigr).
\]
Here we inflate $\xi$ to $B_P(F_v)$. Indeed, the inverse extends a
function $\varphi$ on $M_0(F_v)$ by the left transformation law
\[
 \widetilde\varphi(bm)=\delta_{B_P}(b)^{1/2}\xi(b)\varphi(m)
 \qquad (b\in B_P(F_v),\ m\in M_0(F_v)).
\]
Equality of the moduli makes this consistent on the intersection.
A section of the split torus quotient ensures smoothness of the
extension.

Smooth restriction is exact. The local constituent of $\sigma_0$
therefore occurs as a subquotient of this latter principal series.
To see the passage from a Hilbert space constituent explicitly,
project onto the global constituent. Fix the factors away from $v$
in the source and take a partial inner product against a vector
away from $v$ in the target. Some such choice gives a nonzero
local intertwiner, since pure tensors span dense subspaces.

By irreducibility of the local target the image of the ambient
smooth vectors is dense. Averaging over
compact open subgroups of $M_0(F_v)$ gives surjectivity onto
each finite-dimensional fixed space, hence onto the smooth
constituent. The unramified principal series has a unique
spherical constituent, since its hyperspecial fixed space has
dimension one and taking compact invariants is exact. Its class
is obtained by $q$ on the dual tori. Enlarging the exceptional
set once, we induce through $M$ to $G$ and obtain the required
classes.
\end{proof}

\begin{lemma}\label{w30:lem:section}
A central extension of a connected complex reductive group $D$
by an algebraic torus admits an algebraic group section if
$D_{\der}$ is simply connected.
\end{lemma}

\begin{proof}
Write $E\to D$ for the extension. This torus torsor is affine over
the affine group $D$, so $E$ is affine. The kernel and quotient are
connected, so $E$ is connected. Its unipotent radical maps
trivially into $D$ and is trivial in the torus kernel. The map
$E_{\der}\to D_{\der}$ is a central isogeny, hence an isomorphism.
This supplies a section on $D_{\der}$.

Choose compatible maximal tori in $E$ and $D$. Their cocharacter
sequence is exact with free quotient. The derived maximal torus
is a subtorus of the maximal torus of $D$, so we can extend its
cocharacter basis to a basis of the full lattice. Lift the added
basis elements arbitrarily and use the derived section on the
first ones. The resulting torus section agrees with the derived
section on the intersection. Its conjugation action on the lifted
derived group is the required one by the derived isomorphism.
Write $T$ for the chosen maximal torus of $D$ and $s_1,s_2$ for
the derived and torus sections. They define a homomorphism
\[
  D_{\der}\rtimes T\longrightarrow E,\qquad
          (x,t)\longmapsto s_1(x)s_2(t).
\]
On the kernel of multiplication onto $D$ the two values cancel,
since
\[
 s_1(t^{-1})s_2(t)=1 \qquad (t\in T\cap D_{\der}).
\]
Thus the map descends to the required section.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{w30:th:source}]
Pull \eqref{w30:eq:extension} back along $f$. A section from
Lemma~\ref{w30:lem:section} gives an algebraic lift $D\to\widehat P$
of $f$. Composing with $u$ preserves relative compactness by
continuity. Apply Proposition~\ref{w30:prop:lift}.
\end{proof}

\begin{remark}[Scope of the counts]\label{w30:rem:later}
The obstruction in Proposition~\ref{w30:prop:sat} concerns the direct
construction. It does not preclude lifting a particular parameter.
With further inputs on generic descent and the pole test,
\cite[Theorem~1.1]{w29:Lift} treats ten more positions in $E_7$
by lifting one projective two-dimensional coordinate. This gives
$57+118+240=415$ positions for all bounded inputs under those
hypotheses. The five remaining positions are studied in
\cite{w32:Proj}. The linear dictionary alone gives no general lift
for continuous \(K_F\) parameters. On a fixed marked tower we
treat all five positions in \hyperref[w37:marked]{Chapter~37, \S10}
under the additional hypotheses stated there.
\end{remark}

\section{Supplement. The short weights of \texorpdfstring{$F_4$}{F4}}\label{w30:sec:weights}

We now work with the complex group of type $F_4$. Let $W$ be its
26-dimensional irreducible representation, $A$ its 52-dimensional
adjoint representation and $\Weyl$ its Weyl group. Write
$\Spec_W(t)$ for the eigenvalue multiset of $W(t)$, and $\chi_V$
for the character of a representation $V$. All comparisons in
this section and the next concern semisimple elements.

\begin{theorem}[Spectral comparison]\label{w30:th:spectral}
Suppose $\Spec_W(t)=\Spec_W(t')$.
\begin{enumerate}
\item There is an integer $1\le m\le64$ such that $t^m$ and
$(t')^m$ are conjugate. If no ratio of distinct eigenvalues has
finite order at most $64$, then $t$ and $t'$ are conjugate.
\item The elements are conjugate if and only if
$\chi_A(t)=\chi_A(t')$. The spectrum of $W$ alone can fail
to distinguish classes even for homomorphisms from a cyclic
group of order three.
\end{enumerate}
\end{theorem}

The first bound comes from the index of a lattice attached to
a matching of the spectra. Its value can depend on the matching.
In \hyperlink{work31}{Chapter~31}, Theorem~\ref{w31:th:main}
\cite[Theorem~1.1]{w30:Seven}, we obtain the sharp uniform
exponent $3$ by a different argument and show that the
first seven exterior traces determine the spectrum. The six
regular functions of the spectrum in \cite[Theorem~1.2]{w29:Lift}
give a further reduction when we allow traces beyond individual
exterior powers. We give the lattice argument here because it
also explains why one Weyl element suffices for simultaneous
integral data.

\subsection{Coordinates}
Let $e_1,\ldots,e_4$ be an orthonormal basis and put
$\alpha=(e_1+e_2+e_3+e_4)/2$. We use the simple roots
\[
 e_2-e_3,\qquad e_3-e_4,\qquad e_4,\qquad e_1-\alpha
\]
in that order. For a fixed maximal torus $T$ the character and
cocharacter lattices are
\[
 \Lambda=\Z^4+\Z\alpha,\qquad
 \Lambda^\vee=\{x\in\Z^4:\textstyle\sum_i x_i\equiv0\pmod 2\}.
\]
The 24 short roots $R$ consist of $\pm e_i$ and the sixteen
vectors $(\pm e_1\pm e_2\pm e_3\pm e_4)/2$. They generate
$\Lambda$. The long roots are $\pm e_i\pm e_j$ for $i<j$.
The weights of $W$ are $R$ and two zeros, while those of $A$
are all the roots and four zeros. For the short-root description
see \cite[\S V(e) and (6.30)]{w30:DP}. We write characters additively
in $\Lambda$ and evaluate them multiplicatively on $T$.

\begin{lemma}[Four leading values]\label{w30:lem:leading}
The multiset of evaluations of the short roots on an integral
cocharacter determines its Weyl orbit, including on chamber walls.
\end{lemma}

\begin{proof}
Reflect into the dominant chamber. To see termination directly,
reflection at any negative simple pairing increases the integral
height $8a+4b+2c+d$ of a cocharacter $(a,b,c,d)$, since the
height vector pairs positively with every simple coroot. The
short-root evaluations remain unchanged as a multiset and bound
each coordinate in absolute value.

In the dominant chamber we have $a\ge b+c+d$ and
$b\ge c\ge d\ge0$. The four largest evaluations, in order and
with multiplicities, are
\[
 A_1=a,\qquad A_2=(a+b+c+d)/2,\qquad
 A_3=A_2-d,\qquad A_4=A_2-c.
\]
Indeed $A_1\ge A_2$ and $A_4\ge b$. Among the half-sign
vectors with positive first sign the three smallest subtractions
from $A_2$ are $0,d,c$, allowing ties. A negative first sign
gives a nonpositive value. We recover
\[
 a=A_1,\qquad b=A_3+A_4-A_1,\qquad
 c=A_2-A_4,\qquad d=A_2-A_3.
\]
Adding the two zero weights does not change the result.
\end{proof}

Figure~\ref{w30:fig:leading} shows why we read the list with
multiplicities. At the second cocharacter the leading value occurs
three times, so $A_2-A_3=0$ recovers the wall $d=0$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[kfig]
\foreach \y/\tuple/\values in {0/{12,5,3,2}/{12,11,9,8},-2.46/{8,4,4,0}/{8,8,8,4}}{
 \begin{scope}[shift={(0,\y)}]
 \draw[kaux] (-.12,0)--(8.28,0);
 \foreach \i in {-12,-8,-4,0,4,8,12}{
  \draw[KMuted] ({.34*(\i+12)},0)--++(0,-.09)
    node[knote,below,inner sep=2pt] {$\i$};
 }
 \node[anchor=west,knote] at (8.60,1.16) {Cocharacter};
 \node[anchor=west] at (8.60,.76) {$(\tuple)$};
 \node[anchor=west,khead] at (8.60,.27) {Leading values};
 \node[anchor=west,text=KTeal] at (8.60,-.14) {$(\values)$};
 \end{scope}
}
\foreach \i/\mult in {-12/1,-11/1,-9/1,-8/1,-6/2,-5/1,-4/1,-3/2,-2/1,-1/1,1/1,2/1,3/2,4/1,5/1,6/2}{
 \foreach \j in {1,...,\mult}
  \draw[KMuted,fill=white] ({.34*(\i+12)},{.215*\j}) circle (2.18pt);
}
\foreach \i in {8,9,11,12}
 \fill[KTeal] ({.34*(\i+12)},.215) circle (2.55pt);
\foreach \i/\mult in {-8/3,-4/6,0/6,4/6}{
 \foreach \j in {1,...,\mult}
  \draw[KMuted,fill=white] ({.34*(\i+12)},{.215*\j-2.46}) circle (2.18pt);
}
\foreach \j in {1,2,3}
 \fill[KTeal] (6.80,{.215*\j-2.46}) circle (2.55pt);
\fill[KTeal] (5.44,-1.17) circle (2.55pt);
\draw[kaux] (0,-.67)--(11.81,-.67);
\node[khead,anchor=west] at (-.12,.99) {Short-root evaluations};
\end{tikzpicture}
\caption{Each dot is one of the 24 short roots, placed at its
integer evaluation. We fill the 4 largest entries. In the lower
row any of the 6 entries at $4$ can supply $A_4$.}
\label{w30:fig:leading}
\end{figure}

\begin{corollary}[Simultaneous comparison]\label{w30:cor:simultaneous}
Let $u,u':\Lambda\to\Z^k$ be homomorphisms whose values on $R$
agree as multisets of vectors. There exists one $w\in\Weyl$
such that $u=u'\circ w$ on $\Lambda$.
\end{corollary}

\begin{proof}
Choose an integral linear functional separating the finite set
$u(R)\cup u'(R)$. For example, take coefficients
$1,N,\ldots,N^{k-1}$ and avoid the finitely many roots of the
nonzero difference polynomials. For $k=0$ the assertion is
immediate. Apply Lemma~\ref{w30:lem:leading} to the compositions
with this functional. Separation recovers equality of all the
original vector values under the same Weyl element. The roots
in $R$ generate $\Lambda$.

The same argument works for an arbitrary indexed family with
a common matching permutation. For each pair of distinct joint
values choose one coordinate separating them. Only finitely
many coordinates are needed, and equality on these coordinates
separates the original joint values.
\end{proof}

\section{Torsion and one extra trace}\label{w30:sec:torsion}

\begin{proof}[Proof of Theorem~\ref{w30:th:spectral}, part~1]
Conjugate both elements into $T$. Cancel the two zero-weight
slots and choose a permutation $\sigma$ of $R$ with
$r(t)=(\sigma r)(t')$. Form
\[
 L=\langle(r,-\sigma r):r\in R\rangle\subset\Lambda\oplus\Lambda,
 \qquad Q=(\Lambda\oplus\Lambda)/L .
\]
The character $(x,y)\mapsto x(t)y(t')$ factors through $Q$.
Let $u,u'$ be the maps from the first and second copies of
$\Lambda$ to $Q$. They agree on matched slots. Passing to
$Q/Q_{\tors}$ and applying Corollary~\ref{w30:cor:simultaneous},
we find $w\in\Weyl$ for which $u(x)-u'(wx)$ is torsion for
every $x\in\Lambda$. With $m=|Q_{\tors}|$ this yields
\[
 x(t)^m=(wx)(t')^m\qquad(x\in\Lambda).
\]
Thus the powers are conjugate.

Write $\ell=\operatorname{rank}L$. Take $\ell$ independent
generating rows of $L$ and let $L'$ be their integral span.
Extend them to a real basis by $8-\ell$ unit vectors from the
short roots on the two separate sides. Denote the resulting
full lattice by $P$, and the saturation of $L$ by $L^{\sat}$.
The added vectors are independent modulo the span of $L$, so
$P\cap L^{\sat}=L'$. Therefore
\[
 m=[L^{\sat}:L]\ \mid\ [L^{\sat}:L']\
       \mid\ [\Lambda\oplus\Lambda:P].
\]
The last divisibility follows by injecting $L^{\sat}/L'$ into
$(\Lambda\oplus\Lambda)/P$. The generating rows have length
$\sqrt2$ and $\Lambda\oplus\Lambda$ has covolume $1/4$.
Hadamard's inequality therefore gives
\[
  m\le [\Lambda\oplus\Lambda:P]
   =\frac{\operatorname{covol}(P)}{1/4}
   \le 4(\sqrt2)^\ell\,1^{8-\ell}\le64.
\]

For each short root, a discrepancy between $r(t)$ and
$(wr)(t')$ would give a ratio of distinct eigenvalues in the
common spectrum of order dividing $m$. The ratio hypothesis thus
gives equality on all short roots before taking powers. They
generate $\Lambda$, proving conjugacy.
\end{proof}

\begin{proposition}\label{w30:prop:invariants}
The algebra $\C[\Lambda]^{\Weyl}$ is generated by
\[
 \chi_W,\qquad\chi_A,\qquad
 \chi_{\ext^2 W},\qquad\chi_{\ext^3 W}.
\]
\end{proposition}

\begin{proof}
Use the regular dominant cocharacter $(9,4,2,1)$ for height.
The first three weights of $W$ are $e_1,\alpha,\alpha-e_4$
of heights $9,8,7$, each occurring once, and the highest root
is $e_1+e_2$. Thus the four displayed functions have unique
highest terms, each of coefficient one, with weights
\[
 e_1,\qquad e_1+e_2,\qquad e_1+\alpha,\qquad
 e_1+2\alpha-e_4.
\]
Pairing with the four simple coroots identifies them as
$\omega_4,\omega_1,\omega_3,\omega_2$, respectively.

Every dominant weight is a nonnegative integral combination of
these fundamental weights. The corresponding product of the
functions has that weight as its unique term of greatest height,
with coefficient one. Subtraction of its orbit sum leaves an
invariant of strictly smaller highest height. Every orbit has a
dominant representative maximizing height, and the heights there
are nonnegative integers. Induction therefore expresses every
orbit sum in the four functions. The orbit sums span the
invariant algebra.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{w30:th:spectral}, part~2]
The spectrum determines the first three exterior characters.
Together with $\chi_A$ they separate Weyl orbits by
Proposition~\ref{w30:prop:invariants}. Indeed, interpolate a Laurent
polynomial taking values zero and one on two distinct orbits,
respectively, and average over $\Weyl$ to obtain a separating
invariant. Conjugate elements have equal adjoint trace.

To see the ambiguity without that trace, evaluate the
cocharacters $(2,1,1,0)$ and $(2,0,0,0)$ at a primitive cube
root $\zeta$. Reducing the weight pairings modulo three gives
the multiplicities in the order $1,\zeta,\zeta^{-1}$.
\begin{center}
\begin{tabular}{@{}lccr@{}}
\toprule
Cocharacter & $W$ & $A$ & $\chi_A$\\
\midrule
$(2,1,1,0)$ & $(8,9,9)$ & $(16,18,18)$ & $-2$\\
$(2,0,0,0)$ & $(8,9,9)$ & $(22,15,15)$ & $7$\\
\bottomrule
\end{tabular}
\end{center}
For example, the zero residues among the short roots number six
in both cases. Among the long roots they number six and twelve,
respectively. The other two residues occur equally often by
negation, giving the table after the zero weights are included.
Figure~\ref{w30:fig:long-zero-residues} counts the long roots directly.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[kfig]
\foreach \u/\v/\w/\n in {0/1/1/6,6/0/0/12}{
 \begin{scope}[shift={(\u,0)}]
 \node[khead] at (2.2,3.55) {$(2,\v,\w,0)$};
 \foreach \i/\x/\y/\val in {1/.95/2.8/2,2/3.45/2.8/\v,3/3.45/.75/\w,4/.95/.75/0}{
  \coordinate (p\i) at (\x,\y);
 }
 \foreach \i/\j in {1/2,1/3,1/4,2/3,2/4,3/4}
    \draw[draw=KRule,densely dotted] (p\i)--(p\j);
 \ifnum\v=1
   \foreach \i/\j in {1/2,1/3,2/3}
     \draw[draw=KTeal,line width=1pt] (p\i)--node[midway,fill=white,inner sep=2pt,font=\footnotesize] {$2$} (p\j);
 \else
   \foreach \i/\j in {2/3,2/4,3/4}
     \draw[draw=KOchre,double=white,double distance=1.2pt] (p\i)--node[midway,fill=white,inner sep=2pt,font=\footnotesize] {$4$} (p\j);
 \fi
 \foreach \i/\val in {1/2,2/\v,3/\w,4/0}
   \node[circle,draw=KInk,fill=KWash,minimum size=17pt,inner sep=0pt] at (p\i) {$\val$};
 \node[knote] at (2.2,.03) {$3\times\ifnum\v=1 2\else 4\fi=\n$ long roots};
 \end{scope}
}
\draw[kaux] (5.2,.1)--(5.2,3.6);
\end{tikzpicture}
\caption{The vertices give coordinate residues modulo $3$,
clockwise from the upper left. Edge $ij$ counts the zero pairings
among $\pm e_i\pm e_j$. Two nonzero residues give $2$ choices
of sign, two zeros give $4$, and a dotted edge gives none.
This is the source of the different adjoint traces.}
\label{w30:fig:long-zero-residues}
\end{figure}

In particular the two adjoint traces follow from
$\zeta+\zeta^{-1}=-1$ as $16-18=-2$ and $22-15=7$.
The two homomorphisms from the cyclic group of order three
therefore give isomorphic $W$-modules and distinct adjoint
modules. They can be composed with any supplied common cubic
quotient. Their images are toral.
\end{proof}

\section{From density one to a finite exceptional set}\label{w30:sec:density}

Let $\rho:K_F\to F_4(\C)$ be a bounded parameter with compact
image closure $H$. Write $h_v=\rho(\mathrm{Fr}_v)$ up to
conjugacy. We use the common group and linear correspondence
of Section~\ref{w30:sec:assumptions}. A \emph{joint image} $J$ below
is the compact Lie group obtained by closing the image of a
finite list of compatible bounded parameters with simultaneous
good classes $j_v$. We require a projection $J\to H$ carrying
$j_v$ to $h_v$. Such a projection is onto by compactness and
density.

For any finite-dimensional unitary representation $U$ of a
joint image, including $H$ itself, we assume that the partial
standard Euler product of the pullback to $K_F$ has a pole of
order $\dim U^{K_F}$ at $1$, with holomorphic nonvanishing
regular part after removal of the pole. Each $U$ may require
a further finite exceptional set. The pole condition includes
nonvanishing when the order is zero.

We pass from characters to continuous class functions by Peter--Weyl approximation~\cite{w30:origPeterWeyl1927} and averaging over conjugacy classes.

\begin{theorem}[Recognition at good places]\label{w30:th:density}
Assume the preceding hypotheses and let $t_v$ be any semisimple
classes with $\Spec_W(t_v)=\Spec_W(h_v)$ outside a finite set.
Put $B(h)=\End(W)(h)$, the conjugation action, and set
\begin{equation}\label{w30:eq:det}
 D(h)=\prod_{k=2}^{64}\det\left(\sum_{a=0}^{k-1} B(h)^a\right).
\end{equation}
Suppose $H$ is connected, or more generally that $D$ is nonzero
somewhere on each component of $H$. Then $t_v$ and $h_v$ are
conjugate on a set of Dirichlet density one. If, in addition,
\begin{equation}\label{w30:eq:eta}
 \chi_A(t_v)=\eta(j_v)
\end{equation}
outside a finite set for a continuous class function $\eta$ on
a joint image $J$, then they are conjugate outside a finite set.
\end{theorem}

\begin{proof}
First we establish equidistribution for continuous class functions
on $J$ with normalized Haar measure $dj$. For $s>1$ take the
Euler product logarithm of the partial standard product of $U$.
By unitarity the terms with powers at least two are bounded
uniformly as $s\downarrow1$, since they are bounded in absolute
sum by a constant times $\dim(U)\sum_v(Nv)^{-2}$. Here $Nv$ is
the absolute norm of the prime at $v$. A continuous logarithm
of the nonzero regular part is bounded on a short real interval.
Consequently
\[
 \lim_{s\downarrow1}
 \frac{\sum_{v\ \mathrm{good}}\chi_U(j_v)(Nv)^{-s}}
      {\log(1/(s-1))}
   =\dim U^J=\int_J\chi_U(j)\,dj .
\]
A finite change of the summation set for a fixed $U$ leaves
this limit unchanged. The trivial character supplies the total
mass. Peter--Weyl approximation followed by conjugacy averaging
now gives the limit for every continuous class function.
In particular a closed invariant Haar-null set has upper
Dirichlet density zero, by continuous majorants. This reasoning
also applies to $H$.

\smallskip
\noindent\emph{Removing the exceptional ratios.}
The eigenvalues of $B(h)$ are ratios $z$ of eigenvalues of $W(h)$.
On the corresponding eigenspace the factor inside the $k$th
determinant acts by
\[
 \sum_{a=0}^{k-1}z^a=
 \begin{cases}
 k,& z=1,\\[2pt]
 (z^k-1)/(z-1),& z\ne1 .
 \end{cases}
\]
Thus \eqref{w30:eq:det} vanishes exactly when a nonidentity ratio
has order at most $64$. At the identity it is nonzero.
The real analytic function $|D|^2$ is nontrivial on each
component by hypothesis, so its zero set is Haar-null. Indeed
analytic continuation and \cite[Proposition~0]{w30:Mityagin} apply
in connected charts, where Haar measure has smooth density.
Zero-dimensional components are immediate. The first assertion
now follows from Theorem~\ref{w30:th:spectral}.

\smallskip
\noindent\emph{From density one to all common good places.}
Write $\pi:J\to H$ for the projection. Its pushforward of Haar
measure is Haar measure on $H$. The continuous nonnegative
class function
\[
 j\longmapsto |\eta(j)-\chi_A(\pi(j))|^2
\]
has Dirichlet mean zero by the first assertion and boundedness.
Its Haar integral is therefore zero. Full support gives equality
of the two functions everywhere. At the original good places
satisfying the spectral match and \eqref{w30:eq:eta}, the second
part of Theorem~\ref{w30:th:spectral} gives conjugacy.
\end{proof}

A finite complex linear combination of traces from compatible
bounded general linear systems supplies one possible $\eta$.
For two coherent bounded $F_4$ parameters we can simply use
their joint image and the second adjoint character. The
conclusion is conjugacy of the individual classes. It need not
supply a single conjugator of homomorphisms. For an arbitrary
automorphic candidate we have no automatic source of
\eqref{w30:eq:eta}. Density one alone can omit infinitely many
places.

\section{A local test from three traces}\label{w30:sec:local}

A repeated pair of eigenvalues can give useful information
even when the ratio test fails. We first record the geometry
of the short roots.

\begin{lemma}\label{w30:lem:pairs}
Ordered pairs of short roots with inner product $-1/2$ form
a single Weyl orbit represented by $(e_1,\alpha-e_1)$. Every
long root occurs as a difference in exactly six ordered pairs of
short roots, with twelve distinct endpoints.
\end{lemma}

\begin{proof}
Signed permutations belong to $\Weyl$. Reflection in $e_1-\alpha$
takes $e_1$ to $\alpha$, so all short roots are conjugate.
After the first root is sent to $e_1$, the second has first
coordinate $-1/2$. Sign changes on the remaining coordinates
give $\alpha-e_1$. For the second assertion it suffices to take
the difference $e_1-e_2$. The pairs $(e_1,e_2)$ and
$(-e_2,-e_1)$ and the four pairs
\[
 \left(\frac{e_1-e_2\pm e_3\pm e_4}{2},
       \frac{-e_1+e_2\pm e_3\pm e_4}{2}\right)
\]
with matching signs have twelve distinct endpoints. These
exhaust the possibilities by inspection of the first two
coordinates.
\end{proof}

There is also a geometric way to see the six pairs in
Figure~\ref{w30:fig:longpairs}. Put $r=e_1-e_2$. Their midpoints
are the three vectors
\[
 m_1=(e_1+e_2)/2,\qquad m_2=(e_3+e_4)/2,\qquad
 m_3=(e_3-e_4)/2
\]
and their negatives. These vectors have the same length and
lie on three mutually perpendicular axes in $r^\perp$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[kfig]
\node[khead] at (2.55,2.50) {Six parallel pairs};
\node[khead] at (8.67,2.50) {Projection onto $r^\perp$};
\foreach \j/\m in {1/{m_1},2/{-m_1},3/{m_2},4/{-m_2},5/{m_3},6/{-m_3}}{
 \begin{scope}[shift={(0,{2.35-.62*\j})}]
  \draw[karr,shorten >=2.2pt] (.95,0)--(4.15,0);
  \fill[KInk] (.95,0) circle (2pt);
  \fill[KInk] (4.15,0) circle (2pt);
  \node[fill=white,inner sep=2pt] at (2.55,0) {$\m$};
 \end{scope}
}
\node[knote] at (.95,-1.91) {$m-r/2$};
\node[knote] at (4.15,-1.91) {$m+r/2$};
\begin{scope}[shift={(8.67,0)}]
\coordinate (A) at (0,1.68);   \coordinate (a) at (0,-1.68);
\coordinate (B) at (1.71,.45); \coordinate (b) at (-1.71,-.45);
\coordinate (C) at (.75,-.38); \coordinate (c) at (-.75,.38);
\fill[KWash] (A)--(b)--(C)--cycle;
\fill[KSand] (a)--(C)--(B)--cycle;
\foreach \n in {A,a,B,b}\draw[KMuted,dashed] (c)--(\n);
\draw[KInk] (A)--(B)--(a)--(b)--cycle;
\foreach \n in {A,a,B,b}\draw[KTeal] (C)--(\n);
\foreach \n/\m/\pos in {A/{m_1}/above,a/{-m_1}/below,
 B/{m_2}/right,b/{-m_2}/left}{
  \fill[KTeal] (\n) circle (2pt)
    node[\pos,fill=white,inner sep=1.6pt,outer sep=2.5pt] {$\m$};
}
\foreach \n in {c,C} \fill[KTeal] (\n) circle (2pt);
\node[font=\footnotesize,inner sep=.1pt] at (-.10,.68) {$-m_3$};
\node[font=\footnotesize,inner sep=.1pt] at (.10,-.68) {$m_3$};
\end{scope}
\end{tikzpicture}
\caption{Projection along the long root $r$ identifies both
endpoints of each pair with one vertex of a regular octahedron.
If $r(t)=1$, all 6 pairs give equalities of short-root values.}
\label{w30:fig:longpairs}
\end{figure}

\begin{proposition}\label{w30:prop:local}
Suppose $\Spec_W(t)$ contains $1$ exactly twice and has precisely two
other repeated values $c,c^{-1}$, distinct and each of
multiplicity two. On this locus the pair $\{c,c^{-1}\}$ and
the three numbers $\chi_W(t^j)$ for $1\le j\le3$ determine
the semisimple class of $t$.
\end{proposition}

\begin{proof}
Fix one of the two values and call it $c$. Let $u,v$ be its
two short weights. They cannot be opposite, and a short
difference would give another $1$. A long difference would
give six disjoint pairs of equal values by Lemma~\ref{w30:lem:pairs},
whereas the short roots allow only two. The remaining inner
product is $-1/2$. We may therefore take $u=e_1$ and
$v=\alpha-e_1$. Put $y_i=e_i(t)/c$ for $2\le i\le4$. Then
$\alpha(t)=c^2$ and $\prod_i y_i=1$ by $2\alpha=\sum_i e_i$.

Besides two copies of $1$, the spectrum consists of two copies
each of $c,c^{-1}$, one each of $c^2,c^{-2}$ and the products
of $1,c,c^{-1}$ with the six $y_i^{\pm1}$. This follows by
listing the axes and the half-sign vectors. Write
\[
 h=c+c^{-1},\quad U=\sum_i y_i,\quad Z=\sum_i y_i^{-1},
 \quad s=U+Z,\quad p=UZ .
\]
The trace is
\begin{equation}\label{w30:eq:small}
 \chi_W(t)=2+2h+(h^2-2)+(1+h)s.
\end{equation}
We have $1+h\ne0$, since a primitive cube root would give
another occurrence of $c$ or $c^{-1}$. Also
$s+2=\prod_i(1+y_i)\ne0$, since $y_i=-1$ would give a further
repeated value. Thus the first trace determines $s$.

For the second and third traces we substitute the following
pairs into \eqref{w30:eq:small}, by Newton's identities applied to
the $y_i$ and their inverses.
\[
\begin{array}{c|cc}
 j & h_j & s_j\\ \hline
 2 & h^2-2 & s^2-2p-2s\\
 3 & h^3-3h & s^3-3(s+2)p+6
\end{array}
\]
The second trace determines $p$ unless $h^2=1$. Then $h=1$,
so $h_3=-2$ and the third trace determines $p$ since $s+2\ne0$.
We recover $\{U,Z\}$ as the roots of $X^2-sX+p$. The roots of
$X^3-UX^2+ZX-1$ give the three $y_i$ up to permutation and
simultaneous inversion. Permutations of the last three axes
and the Weyl element $-s_\alpha$, where $s_\alpha$ is reflection
in $\alpha$, implement these changes. Indeed $-s_\alpha$ takes
$e_i$ to $\alpha-e_i$ and fixes $\alpha$, thus preserving $c$.
The resulting values on the axes and $\alpha$ determine $t$
up to Weyl action.
\end{proof}

\section{Disconnected images in the commuting product}\label{w30:sec:product}

Consider the standard commuting product $G_2\times\SO_3$
inside $F_4$ as in \cite[p.~14]{w30:SW}. We use compact forms in
this section. Write $V_7$ for the seven-dimensional representation
of $G_2$ and $V_3$ for the defining representation of $\SO_3$.
We have
\begin{equation}\label{w30:eq:branch}
 W|_{G_2\times\SO_3}=(V_7\otimes V_3)\oplus\Sym^2_0 V_3 .
\end{equation}
Indeed, on the trace-zero subspace of the exceptional Jordan
algebra the scalar entries form traceless symmetric three-by-three
matrices. The imaginary octonion entries are skew in the two indices and
give $V_7\otimes\ext^2 V_3$, with $\ext^2 V_3\simeq V_3$.
On a maximal torus write the weights of $V_7$ as
$1,Y_i^{\pm1}$ for $2\le i\le4$, with $Y_2Y_3Y_4=1$, and
those of $V_3$ as $1,c,c^{-1}$. The $Y_i$ are the three
defining weights of the long-root $\SU_3$ in $G_2$, with
their product as the only relation. Their permutations are
realized by its Weyl group.

\begin{theorem}[An independent factor]\label{w30:th:product}
Use the arithmetic and analytic inputs of Section~\ref{w30:sec:density}
for a parameter with compact image closure $H$ in
$G_2\times\SO_3$. Suppose $H$ contains $G_2\times1$ or
$1\times\SO_3$. Let $J$ be a joint image projecting onto $H$.
Suppose that outside a finite set the semisimple classes $t_v$
have the prescribed $W$-spectrum and satisfy \eqref{w30:eq:eta},
where $\eta$ is a finite complex linear combination of characters
of continuous finite-dimensional representations of $J$. Then $t_v$ and
the prescribed classes are conjugate outside a finite set.
\end{theorem}

\begin{proof}
The determinant in \eqref{w30:eq:det} may vanish on a whole
component. We instead vary the independent factor, keeping
the other coordinate fixed.

\smallskip
\noindent\emph{Existence of simultaneous values.}
Let $\pi:J\to H$ be the projection. For every $j\in J$ there
exists a compact $F_4$ class with spectrum $\Spec_W(\pi(j))$
and adjoint trace $\eta(j)$. Indeed, at a good place the
candidate has unitary spectrum. After conjugation into the
complex torus, every short root has modulus one, and these
roots generate the character lattice. The point thus lies in
the compact torus.

Write $T_c$ for that compact torus and $P_t$ for the characteristic
polynomial in the $26$-dimensional representation. The simultaneous
image
\[
 \bigl\{(\operatorname{coeff}(P_t),\operatorname{tr}\operatorname{Ad}(t)):
                                 t\in T_c\bigr\}
\]
is compact. Its inverse image under the prescribed
data on $J$ is closed and conjugacy invariant. It contains the
good classes, so equidistribution and full Haar support give
all of $J$. This argument does not require a homomorphism into
$F_4$ for the candidate.

\smallskip
\noindent\emph{Varying the factor.}
Let $K$ denote the independent factor. Since $H$ contains $K$,
it is the direct product of $K$ and its projection to the other
factor. In the Lie algebra of $J$, take the orthogonal complement
of $\ker d\pi$ for an $\operatorname{Ad}(J)$-invariant inner
product. This gives the decomposition and isomorphism
\[
 \operatorname{Lie}(J)=\ker d\pi\oplus(\ker d\pi)^\perp,
 \qquad (\ker d\pi)^\perp\xrightarrow[\sim]{\,d\pi\,}
                                         \operatorname{Lie}(H).
\]
Lift the simple ideal of $K$ to the complementary ideal and
integrate the lifted ideal to a homomorphism from the simply
connected cover $\widetilde K$, either $G_2$ or $\SU_2$. Write
$\iota:\widetilde K\to J$ for this homomorphism. Its projection is
the covering of $K$.

Each $s\in J$ projecting trivially to $K$
commutes with the lift. Indeed $\operatorname{Ad}(s)$ preserves
the complement and acts trivially on the lifted ideal by
projection. Connectedness then gives commutation. Every $j$
has the form $\iota(k)s$ for such an $s$.

Fix $s$ and vary $k$ in a maximal torus of $\widetilde K$.
By \eqref{w30:eq:branch} the prescribed spectrum consists of
monomials in the torus variables times constants. Two slots are
identically $1$, which we cancel. The remaining list has only
finitely many assignments to the 24 short roots. For each one,
the values on the lattice basis $e_1,e_2,e_3,\alpha$ determine
a torus point. The other assigned values have to agree with
that point, and its adjoint trace must equal $\eta(\iota(k)s)$.
These are Laurent polynomial equations. For the last equation
we use that $s$ commutes with the varying torus, so its action
preserves the weight spaces in each representation defining
$\eta$.

\smallskip
\noindent\emph{One assignment for the whole torus.}
The closed solution sets of the assignments cover the compact
torus by the simultaneous existence just proved. At least one
has nonempty interior. Analyticity on the connected torus then
makes every equation for that assignment an identity. We
analyze this one assignment for all values of $k$.

\smallskip
\noindent\emph{Independent rotation factor.}
Fix the $G_2$ element and vary $c$, the square of the covering
circle coordinate. The slopes in $c$ from \eqref{w30:eq:branch},
before cancellation, are
\[
\begin{array}{c|rrrrr}
 \text{Slope}&2&1&0&-1&-2\\ \hline
 \text{Multiplicity}&1&8&8&8&1 .
\end{array}
\]
All assigned exponents on the covering circle are even, so
the slopes in $c$ are integral. Move the unique highest weight
for this grading to $e_1$. Its value is $c^2$. The other three
axis slopes vanish, since the largest half-sign slope equals
one plus half the sum of their absolute values, and there is
only one slot above slope one. The six remaining slots of slope
zero are $Y_i^{\pm1}$. Independent sign changes and permutations
place $e_i(t)=Y_i$ for $i>1$, including when values coincide.

Now $\alpha(t)=dc$ with $d=\pm1$, since the three $Y_i$ have
product one. At slope one the eight coefficients are $d$ times
the multiset $1,1,Y_i^{\pm1}$, and must equal that multiset.
If $d=-1$, some $Y_i=-1$. Reflection in $e_i$ fixes its axis
value and changes the sign at $\alpha$, so we can take $d=1$.
All assignments satisfying the spectral identities are
therefore Weyl equivalent, including the assignment from the
actual product. This proves the adjoint trace identity.

\smallskip
\noindent\emph{Independent $G_2$ factor.}
Now fix $c$ and vary the $Y_i$. The exponents have rank two,
and exactly six short roots have exponent zero. They lie in the
two-dimensional real kernel of the exponent map. They form a
regular hexagon, since different unit roots have angular
separation at least $60$ degrees. Lemma~\ref{w30:lem:pairs} puts
this hexagon at $\pm e_1,\pm\alpha,\pm(\alpha-e_1)$.

The three remaining axis exponents sum to zero by
$2\alpha=\sum_i e_i$. They belong to $Y_i^{\pm1}$. The net
counts of the three $Y_i$ in such a triple must be equal by
their sole relation, hence are all $1$ or all $-1$. Permutations
and overall negation thus give
\[
 e_1(t)=a,\qquad \alpha(t)=d,\qquad e_i(t)=b_iY_i
       \quad(2\le i\le4).
\]
Figure~\ref{w30:fig:short-slots} exhibits the two reflections
acting on each triple of equal exponent.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[kfig]
\begin{scope}[shift={(2.1,1.85)}]
 \node[khead] at (0,1.82) {Exponent zero};
 \draw[kaux] (0:1.1) \foreach \a in {60,120,180,240,300}{--(\a:1.1)} --cycle;
 \foreach \a/\l in {0/e_1,60/\alpha,120/{\alpha-e_1},180/{-e_1},240/{-\alpha},300/{e_1-\alpha}}{
  \draw[draw=KRule,thin] (0,0)--(\a:1.1);
  \fill[KTeal] (\a:1.1) circle (1.8pt);
  \node[font=\footnotesize] at (\a:1.53) {$\l$};
 }
\end{scope}
\draw[kaux] (4.42,.35)--(4.42,3.85);
\node[khead] at (7.95,3.67) {Exponent $Y_i$};
\foreach \x/\wt/\co in {5.45/{e_i}/{b_i},7.67/{e_i-\alpha}/{b_i/d},10.08/{e_i+e_1-\alpha}/{b_i a/d}}{
 \node[font=\footnotesize] at (\x,2.92) {$\wt$};
 \draw[kaux] (\x,2.55)--(\x,2.14);
 \node[fill=KSand,minimum width=1.22cm,inner sep=3pt] at (\x,1.88) {$\co$};
}
\draw[<->,draw=KTeal] (5.45,1.49) to[bend right=40] node[below] {$s_\alpha$} (7.67,1.49);
\draw[<->,draw=KOchre,dashed] (7.67,1.49) to[bend right=40] node[below] {$s_{e_1}$} (10.08,1.49);
\node[knote] at (7.9,.23) {The same swaps act for $i=2,3,4$.};
\end{tikzpicture}
\caption{The six short roots of exponent zero form a hexagon.
Reflections in two of its roots permute the three slots on the
right. Each coefficient is the root value after division by $Y_i$.}
\label{w30:fig:short-slots}
\end{figure}

The three short roots of exponent $Y_i$ are $e_i,e_i-\alpha$
and $e_i+e_1-\alpha$. Their coefficients give the multiset
identity
\[
 \{b_i,b_i/d,b_i a/d\}=\{1,c,c^{-1}\}.
\]
For $i\ne j$ the exponent $Y_i/Y_j$ in the adjoint trace
comes only from $e_i-e_j$. Its coefficient is $b_i/b_j$.
The lifted Weyl permutations of $G_2$ commute with $s$.
Since $\eta$ is a class function, the trace is symmetric in the
three $Y_i$. All six ordered ratios must be equal. Writing $z$
for the common value gives
\[
 z^2=\frac{b_2}{b_3}\frac{b_3}{b_4}
     =\frac{b_2}{b_4}=z,\qquad z\ne0,
\]
so $z=1$. This step also applies when $c$ has order three.

Write $b_i=b$. Reflections in $\alpha$ and $e_1$ respectively
interchange the first two and the last two slots simultaneously
for each $i$. Arrange $(b,b/d,ba/d)=(c,c^{-1},1)$. We obtain
$b=c$, $d=c^2$ and $a=c$. These data determine the whole
torus point. The actual product assignment has the same
spectral identities and the same adjoint symmetry, so the
traces coincide in this case as well.

Finally, conjugation in $\widetilde K$ reduces every $k$ to
its torus while leaving $s$ fixed. Thus
$\eta(j)=\chi_A(\pi(j))$ on $J$. Applying
Theorem~\ref{w30:th:spectral} at the original good places completes
the proof.
\end{proof}

Projection onto one factor does not by itself imply containment
of that factor. For example, a graph can project onto $\SO_3$
without containing $1\times\SO_3$. The comparison in
\cite[Theorem~7.2]{w30:Seven} allows surjective rotation projection
under the branching hypotheses there and requires $\eta$ to be
the character of a genuine representation.
Neither the comparison here nor the existence of local witnesses
gives a global nonvanishing theorem for the elliptic family.

\section{Saturation indices and weights}

\KMevidence{Exact check}
We computed the greatest
common divisor of the maximal minors of the retained columns
for every type $A$ subset. By Smith normal form this gives the
saturation index, including index one for the empty subset. The
results agree with Proposition~\ref{w30:prop:sat}. We also checked
the order-three table. For recovery we tested all $30{,}537$
dominant integral cocharacters with first coordinate at most $50$.
For the product weight formulas we used $6{,}083$ torsion inputs.
The proofs above apply beyond these finite ranges.

To pass from the lattice calculation to reductive groups we use the index bound and the invariant algebra argument. The compact group comparison also uses the analytic argument. We retain the stated global hypotheses in the automorphic applications.

\KMfinish
\KMstart{31}
\def\KMchap{31}\def\KMguide{kmpart8}\def\KMpart{VIII}\def\KMrunning{The spectrum of \(F_4\)}\def\KMbridge{The supplement to \hyperlink{work30}{Chapter~30} exhibits distinct \(F_4\) classes with the same spectrum. We ask how many exterior traces determine the spectrum in dimension \(26\), how many semisimple classes share it, and what these classes have in common.}
\def\chaptername{Chapter 31\space\textperiodcentered\space\S}
\KMarticle
\KMreset{corollary}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{remark}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother


\definecolor{KInk}{gray}{0}
\colorlet{KTeal}{KMteal}
\colorlet{KOchre}{KMrust}
\definecolor{KMuted}{gray}{0.2039}
\definecolor{KRule}{gray}{0.5451}
\colorlet{KWash}{KMmint}
\colorlet{KSand}{KMsand}
\tikzset{
  kfig/.style={x=1cm,y=1cm,font=\small,text=KInk,
    line width=.62pt,line cap=round,line join=round,>={Stealth[length=4.2pt,width=3.6pt]}},
  khead/.style={font=\sffamily\bfseries\footnotesize,text=KTeal},
  knote/.style={font=\footnotesize,text=KMuted},
  karr/.style={->,draw=KTeal,line width=.82pt},
  kaux/.style={draw=KRule,line width=.45pt}
}

\hypersetup{pdftitle={Seven exterior traces and the 26-dimensional spectrum of F4},pdfauthor={Komorebi P.}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\W}{\mathcal W}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\Sym}{\mathrm{Sym}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\co}{\mathop{\rm coeff}}
\newcommand{\Ln}[1]{\texttt{\small #1}}
\newcommand{\eps}{\varepsilon}
\newcommand{\xyz}{(A,E,F)}
\allowdisplaybreaks[2]
\setlength{\emergencystretch}{1em}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother

\KMbegin

\hypertarget{work31}{}\label{work31}\pdfbookmark[1]{31. Seven exterior traces and the 26-dimensional spectrum of F4}{workmark31}

\title[The 26-dimensional spectrum of $F_4$]{Seven exterior traces and the\\26-dimensional spectrum of $F_4$}
\author{Komorebi P.}
\date{December 30, 2026}
\maketitle
\begin{abstract}
Let $V$ be the irreducible representation of complex $F_4$ of
dimension 26. We show that its first 7 exterior traces determine
the spectrum of each semisimple element. Each spectrum comes from at most 3 semisimple classes,
whose cubes are conjugate. All 3 bounds are sharp on torsion
points. We compute the normalization of the spectral image, describe
the exceptional fibers by a cubic and prove the lattice identities. We also compare correlated

$G_2\times\SO_3$ inputs with full rotation projection and a
compatible adjoint character.
\end{abstract}

\section{The recognition problem}\label{w31:sec:intro}

Let $G$ be the simple complex group of type $F_4$, let $T$ be a
maximal torus with Weyl group $\W$, and write $V$ for the irreducible
representation of dimension 26. For $t\in T$ put
\[
  P_t(z)=\det(1+zV(t))=\sum_{j=0}^{26} c_j(t)z^j,\qquad
  c_j(t)=\tr(\mathop{\bigwedge}\nolimits^j V(t)).
\]
How much of the class of $t$ survives passage to $\GL(V)$?
This question arises when comparing unramified parameters through
the small representation. All spectra include multiplicities.

\begin{theorem}\label{w31:th:main}
Let $s,t\in T$. The following statements hold.
\begin{enumerate}
\item Equality $c_j(s)=c_j(t)$ for $1\le j\le7$ is equivalent to
$P_s=P_t$. The initial segment ending at 6 is insufficient.
\item A fixed polynomial $P_t$ occurs on at most 3 Weyl orbits.
The orbit is unique unless $(c_1,c_2)=(-1,1)$.
The additional scalar $\tr\Ad(t)$ always selects the orbit.
\item If $P_s=P_t$, then $s^3$ and $t^3$ are conjugate in $G$.
A positive integer $m$ has this implication for all pairs in
place of $3$ if and only if $3\mid m$.
\end{enumerate}
The maximum of 3 orbits occurs for elements of order 9.
\end{theorem}

For compact $F_4$, Eriksson~\cite[Theorem~E]{w31:origEriksson2026} proves the assertion about the additional adjoint trace. His proof recovers the four fundamental characters from $c_1,c_2,c_3$ and $\tr\Ad(t)$. We also ask how many classes can have the same spectrum when we omit the adjoint trace.

We use the usual identification of semisimple classes with $T/\W$.
Over $\C$, Newton identities allow the first 7 exterior traces in
the theorem to be replaced by $\tr V(t^j)$ for $1\le j\le7$.
We count consecutive exterior powers here. If direct sums of
exterior powers are allowed, 6 scalar observations suffice.
In \hyperlink{work32}{Chapter~32}, Theorem~\ref{w32:th:optimal}
\cite[Theorem~1.2]{w29:Lift}, we prove optimality for both kinds
of observation, allowing arbitrary gaps in the degrees.
The exceptional condition in Theorem~\ref{w31:th:main} can be read
in either set of traces. Indeed
\[
 c_1=\tr V(t),\qquad 2c_2=c_1^2-\tr V(t^2),
\]
so $(c_1,c_2)=(-1,1)$ is equivalent to
$\tr V(t)=\tr V(t^2)=-1$.

Here is a description of the failure of injectivity. Remove the two
zero weights and set
\begin{equation}\label{w31:eq:basic}
 \begin{gathered}
 \frac{P_t(z)}{(1+z)^2}=\sum_{j=0}^{24} e_j z^j,\\
 A=e_1,\quad E=e_2,\quad F=e_3-E+A,\quad b=\tr\Ad(t)-A.
 \end{gathered}
\end{equation}
The $e_j$ are functions on the quotient. In particular, dividing by
$(1+z)^2$ preserves equality through any specified degree at $z=0$.
Figure~\ref{w31:fig:strip} shows how to recover the first three
coefficients after this division. We start from $e_0=1$ and take
$e_{-1}=0$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[kfig]
 \node[khead,anchor=east] at (0,2.82) {Factor};
 \foreach \i in {0,1,2,3,4}{
   \pgfmathsetmacro{\x}{1.06+1.91*\i}
   \node at (\x,2.82) {$z^{\i}$};
   \node at (\x,2.12) {$e_{\i}$};
   \node at (\x,-.06) {$c_{\i}$};
 }
 \foreach \i in {1,2,3,4}{
   \pgfmathsetmacro{\x}{1.06+1.91*\i}
   \fill[KWash] (\x-.77,1.77) rectangle (\x+.77,1.14);
 }
 \foreach \i/\j in {1/0,2/1,3/2,4/3}
   \node at ({1.06+1.91*\i},1.46) {$2e_{\j}$};
 \foreach \i/\j in {2/0,3/1,4/2}
   \node at ({1.06+1.91*\i},.80) {$e_{\j}$};
 \foreach \y/\term in {2.12/1,1.46/{2z},.80/{z^2}}
   \node[anchor=east] at (0,\y) {$\term$};
 \foreach \y in {2.48,.43}\draw[kaux] (-.97,\y)--(9.6,\y);
 \node[anchor=east,khead] at (0,-.06) {Sum};
 \draw[KOchre,line width=.86pt] (6.0,.50) rectangle (7.58,2.4);
 \draw[->,KOchre,line width=.86pt] (7.73,.81)--(7.73,-.06)--(7.14,-.06);
\end{tikzpicture}
\caption{Restoring the two zero weights by multiplication by
$(1+z)^2$. Add each column to get $c_j$. To run the construction
backwards, subtract the lower entries from the sum, for instance
$e_3=c_3-2e_2-e_1$. Empty cells contribute zero.}
\label{w31:fig:strip}
\end{figure}

Let $Y$ be the reduced affine image of the coefficient map, with
coordinate ring $S=\C[e_1,\ldots,e_{24}]$.

\begin{theorem}\label{w31:th:geom}
The coordinates $(A,E,F,b)$ identify $T/\W$ with affine 4-space.
The spectral map $T/\W\to Y$ is the normalization. It is an
isomorphism away from the reduced singular locus of $Y$, the plane
$A=-3$, $E=6$ with coordinates $(F,e_6)$. Over this plane its fibers
are defined, in the coordinate $x=b-4$, by
\begin{equation}\label{w31:eq:cubic}
 x^3-3(F+19)x-(e_6+12F+200)=0 .
\end{equation}
Each distinct root gives one semisimple class.
\end{theorem}

The standard restriction of the small representation to type $D_4$
gives three sets of eight weights. For this decomposition see
\cite[\S5, arXiv p.~44]{w30:DP}. Eigenvalue calculations for semisimple
elements of finite order also enter the subgroup tests in
\cite[\S3.1.6]{w31:Lit}. Here we keep the torus variables free. The
calculation compares two values of one missing coordinate $b$.
It requires neither a genericity condition nor a bound on the orders
of the elements. Sections~\ref{w31:sec:coords}--\ref{w31:sec:cube} prove
the recovery statements. Section~\ref{w31:sec:geometry} treats the
normalization and Section~\ref{w31:sec:sharp} supplies the sharp examples.

\section{Four coordinates on the quotient}\label{w31:sec:coords}

The fundamental characters generate the algebra of regular class functions freely, and their restrictions give coordinates on $T/\W$ by \cite[Theorem~6.1 and Lemma~6.3]{w31:origSteinberg1965}. We compare these coordinates with the exterior traces.

Use an orthonormal basis $\eps_1,\ldots,\eps_4$ and put
$\alpha=(\eps_1+\eps_2+\eps_3+\eps_4)/2$. The character lattice is
$L=\Z^4+\Z\alpha$. Its short roots $R$ are the 8 signed coordinate
vectors and the 16 vectors $(\pm1,\pm1,\pm1,\pm1)/2$. The long
roots are $\pm\eps_i\pm\eps_j$ for $i<j$. The weights of $V$ are
$R$ and two zeros. The adjoint weights are all the roots and
four zeros. We take the simple roots in the order
\[
  \eps_2-\eps_3,\quad \eps_3-\eps_4,\quad
  \eps_4,\quad \eps_1-\alpha .
\]
The notation $\lambda(t)$
means evaluation of the character $\lambda\in L$. Thus $A$ is the
sum of the short-root values and $b$ is four plus the sum of the
long-root values. In particular, $b$ is the adjoint trace for $D_4$.

\begin{lemma}\label{w31:lem:generate}
The four functions $c_1,\tr\Ad,c_2,c_3$ freely generate
$\C[L]^{\W}$. Replacing them by $A,b,E,F$ gives the same algebra.
\end{lemma}

\begin{proof}
Measure weights by twice their scalar product with $(9,4,2,1)$.
This cocharacter is strictly dominant. The three largest weights of
$V$, in order, are $\eps_1,\alpha,\alpha-\eps_4$ with heights
$18,16,14$. All are simple as weights of $V$. The largest weight
of the adjoint is $\eps_1+\eps_2$. Adding the first 2 or 3 weights
gives the unique leading weight of the corresponding exterior power.
The pairings with the four simple coroots give the following table.
\begin{center}
\begin{tabular}{@{}llcr@{}}
\toprule
Function & Leading weight & Fundamental weight & Height\\
\midrule
$c_1$ & $\eps_1$ & $\omega_4$ & 18\\
$\tr\Ad$ & $\eps_1+\eps_2$ & $\omega_1$ & 26\\
$c_2$ & $\eps_1+\alpha$ & $\omega_3$ & 34\\
$c_3$ & $\eps_1+2\alpha-\eps_4$ & $\omega_2$ & 48\\
\bottomrule
\end{tabular}
\end{center}
Every dominant weight is a nonnegative integral combination of the
$\omega_i$. The associated monomial has this weight as its unique
leading term with coefficient 1. For example, if $\lambda=\sum_i m_i\omega_i$, the monomial is
\[
   (\tr\Ad)^{m_1}c_3^{m_2}c_2^{m_3}c_1^{m_4}.
\]
Subtract the orbit sum of $\lambda$. The remainder is invariant
and has strictly lower maximal height. An
orbit has a dominant maximal representative, since reflection at
any negative simple coroot pairing strictly increases height.
Dominant heights are nonnegative integers. Induction therefore
generates every orbit sum. Distinct monomials have distinct leading
weights, so a relation cannot cancel the terms of greatest height.

Finally \eqref{w31:eq:basic} is an invertible triangular change of
coordinates, since $c_j=e_j+2e_{j-1}+e_{j-2}$ with $e_0=1$ and
$e_{-1}=0$.
\end{proof}

For clarity, invariant functions separate two distinct finite
orbits. Interpolate the values 0 and 1 on their union by a
Laurent polynomial $p$. Averaging preserves the two prescribed
values and gives the invariant function
\[
        t\longmapsto \frac{1}{|\W|}\sum_{w\in\W}p(wt).
\]
Also the coordinate
map onto $\C^4$ is surjective. Each Laurent monomial is integral
over the invariant ring by its orbit polynomial, so the quotient
map is finite and surjective by lying over. This proves the
coordinate assertion in Theorem~\ref{w31:th:geom} and explains why
one additional adjoint trace always suffices.

\section{The short-root polynomial}\label{w31:sec:triality}

Partition $R$ into $X,U,V'$ according as the weight is a coordinate
vector, a half-vector with an even number of minus signs, or a
half-vector with an odd number. Let $a,u,v$ be the respective sums
of their values at $t$.

\begin{lemma}\label{w31:lem:octet}
Define the reciprocal polynomial
\begin{align*}
 O(a,u,v;b;z)={}&1+az+bz^2+(uv-a)z^3\\
 &+(u^2+v^2-2b-2)z^4\\
 &+(uv-a)z^5+bz^6+az^7+z^8.
\end{align*}
Then $\sum e_j z^j$ is the product of the three cyclic permutations
of $O$ in $(a,u,v)$.
\end{lemma}

\begin{proof}
For a list $M$ of weights let $M^{[j]}$ be the multiset of sums
of $j$ distinct positions, and let $M*N$ denote all ordered sums
from the two lists. Write $D_4'$ for the long roots together with
four zeros. The multiset identities for the coordinate octet are
\begin{align*}
 X^{[2]}&=D_4',\\
 X^{[3]}\sqcup X&=U*V',\\
 X^{[4]}\sqcup 2D_4'\sqcup 2[0]&=(U*U)\sqcup(V'*V').
\end{align*}
For the second identity the sums on the right have either 3
nonzero coordinates, each with multiplicity 1, or 1 nonzero
coordinate with multiplicity 4. On the left, a fixed signed axis
has 3 choices of a cancelling pair and one extra copy.

For the third identity we count the multiplicity of each vector
by its number of nonzero coordinates.
\[
\begin{array}{l|rrr}
  \text{Nonzero coordinates}&4&2&0\\ \hline
  (U*U)\sqcup(V'*V') &1&4&16\\
  X^{[4]} &1&2&6\\ \hline
  \text{Difference} &0&2&10
\end{array}
\]
The difference gives two copies of each long root. At zero
the two copies of $D_4'$ contribute $8$, leaving the two
additional zeros in the formula.

Reflection in $\alpha$ interchanges
the axes and one half-octet, while changing the sign of a coordinate
interchanges the half-octets. Both preserve the long roots. This
proves the cyclic versions. Each octet is closed under negation and
has sum zero, which gives reciprocity by complementation.
\end{proof}

The cyclic symmetry is visible on the roots themselves
(Figure~\ref{w31:fig:octets}). Let $w=(2\,3\,4)s_{\eps_1}s_\alpha$,
where the permutation acts on coordinate vectors. On the plane
spanned by $\eps_1,\alpha$ the reflections compose to a rotation
of order 3 and the permutation is trivial. On the orthogonal
complement the permutation acts by a rotation of order 3 and the
reflections are trivial. Thus $1+w+w^2=0$. With
$h(\lambda)=(9,4,2,1)\cdot\lambda$, plot each root at
\[
 \left(h(\lambda),\,\frac{h(w\lambda)-h(w^2\lambda)}{\sqrt{3}}\right).
\]
In these coordinates $w$ acts by a clockwise turn of $120^\circ$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[kfig]
\begin{scope}[x=.252cm,y=.252cm]
\draw[kaux] (0,0) circle (9.866);
\draw[kaux,densely dotted] (-10.4,0)--(10.4,0) (0,-10.4)--(0,10.4);
\coordinate (P) at (9,{-7/sqrt(3)});
\coordinate (Q) at (-8,{-10/sqrt(3)});
\coordinate (R) at (-1,{17/sqrt(3)});
\fill[KWash,opacity=.68] (P)--(Q)--(R)--cycle;
\foreach \p/\q in {P/Q,Q/R,R/P}
 \draw[karr,shorten <=4pt,shorten >=4pt] (\p)--(\q);
\foreach \s in {-1,1}{
 \foreach \x/\y in {9/-7,4/10,2/6,1/11}
  \filldraw[fill=KInk,draw=white,line width=.7pt]
     ({\s*\x},{\s*\y/sqrt(3)}) circle[radius=3.1pt];
 \foreach \x/\y in {-8/-10,3/-11,2/-6,5/-7}
  \draw[fill=white,draw=KTeal,line width=1.1pt]
    ({\s*\x},{\s*\y/sqrt(3)}) ++(-2.35pt,-2.35pt) rectangle ++(4.7pt,4.7pt);
 \foreach \x/\y in {-1/17,-7/1,-4/0,-6/-4}
  \filldraw[fill=KOchre,draw=white,line width=.55pt]
    ({\s*\x},{\s*\y/sqrt(3)}) ++(0,4pt)--++(3.7pt,-6.4pt)--++(-7.4pt,0)--cycle;
}
\node[anchor=west] at (9.5,-4.04) {$\eps_1$};
\node[anchor=north east] at (-8,-5.77) {$-\alpha$};
\node[anchor=south] at (-1,10) {$\alpha-\eps_1$};
\end{scope}
\begin{scope}[shift={(3.72,0)}]
\node[khead,anchor=west] at (-.22,1.85) {Three octets of short roots};
\fill[KInk] (0,1.12) circle (2.8pt);
\draw[KTeal,fill=white,line width=1.1pt] (0,.35) ++(-2.35pt,-2.35pt) rectangle ++(4.7pt,4.7pt);
\fill[KOchre] (0,-.42) ++(0,4pt)--++(3.7pt,-6.4pt)--++(-7.4pt,0)--cycle;
\foreach \y/\a/\b in {1.12/X/{Coordinate vectors},.35/U/{Even sign parity},-.42/{V'}/{Odd sign parity}}{
 \node at (.65,\y) {$\a$}; \node[anchor=west] at (1.05,\y) {\b};
}
\draw[kaux] (-.15,-.92)--(4.6,-.92);
\node[anchor=west] at (-.2,-1.49)
 {$X\xrightarrow{\,w\,} U\xrightarrow{\,w\,}V'\xrightarrow{\,w\,} X$};
\end{scope}
\end{tikzpicture}
\caption{The marked triangle is the orbit of $\eps_1$.
Each of the 8 orbits meets every octet once. A single turn
therefore permutes the 3 factors of the short-root polynomial.}
\label{w31:fig:octets}
\end{figure}

Let $f_j(A,E,F,b)$ denote the resulting coefficient $e_j$.
The first three coefficients give
\begin{equation}\label{w31:eq:vieta}
 a+u+v=A,\qquad au+av+uv=E-3b,\qquad auv=F+(3-2A)b .
\end{equation}
In particular all $f_j$ are polynomials with integer coefficients.
For fixed $(A,E,F)$ write $\Delta f=f(b)-f(B)$ and
$D=3A+E+3$. The next lemma records the cancellations responsible
for the small fibers.

\begin{lemma}\label{w31:lem:diff}
Put $H=f_7+3f_6+2f_5$. Then
\begin{align}
 \Delta f_4&=D(b-B),\label{w31:eq:four}\\
 \Delta H&=(2A+b+B+2)\Delta f_4-(A+3)^2(b-B).
 \label{w31:eq:seven}
\end{align}
At $A=-3,E=6$ one has
\begin{equation}\label{w31:eq:six}
 f_6=b^3-12b^2-(9+3F)b-36
\end{equation}
and the following multiples of $\Delta f_6$.
\begin{center}
\begin{tabular}{@{}c*{9}{r}@{}}
\toprule
$j$ &4&5&6&7&8&9&10&11&12\\
\midrule
$\Delta f_j$ in units of $\Delta f_6$ &0&0&1&$-3$&6&$-9$&12&$-15$&16\\
\bottomrule
\end{tabular}
\end{center}
The table means polynomial identities, including when $\Delta f_6=0$.
\end{lemma}

\begin{proof}
Here are details for reproducing the expansion. Suppressing the
terms independent of $b$ gives the following representatives
modulo $\Z[A,E,F]$.
\begin{align*}
 f_4&\equiv Db,\\
 f_5&\equiv (A+3)b^2+(4A^2+3A-4E-3)b,\\
 f_6&\equiv b^3+(3A-3)b^2+(A^2+AE-3F)b,\\
 f_7&\equiv -3b^3+(E-8A+6)b^2\\
    &\hspace{2em}+(-6A^2-AE+10E+9F+3)b .
\end{align*}
These follow by multiplying the three polynomials in
Lemma~\ref{w31:lem:octet} and using \eqref{w31:eq:vieta}. The constant
term in $b$ of $f_6$ is $A^2E-2E^2-3E$. Subtraction yields
\eqref{w31:eq:four}--\eqref{w31:eq:six}.

For the last row one can work entirely in the three symmetric
variables. Write $o_i(a,u,v)$ for the $i$th coefficient of $O$,
zero outside $[0,8]$. For each $j$ form
\[
 \sum_{i=0}^8\sum_{k=0}^8 o_i(a,u,v)o_k(u,v,a)o_{j-i-k}(v,a,u).
\]
Reduce symmetrically by \eqref{w31:eq:vieta} at $(-3,6,F)$. More
explicitly, if the lexicographic leading term in $(a,u,v)$ is
$d a^p u^q v^r$, the reduction step is
\[
\begin{array}{rl}
 \text{Subtract} & d(a+u+v)^{p-q}(au+av+uv)^{q-r}(auv)^r,\\
 \text{record} & d(-3)^{p-q}(6-3b)^{q-r}(F+9b)^r .
\end{array}
\]
Continue to zero.
The coefficients of $b^3,b^2,b$ in the recorded sum are the
displayed entry times $(1,-12,-9-3F)$, with higher powers zero.
We can verify each equality directly by polynomial
multiplication. Reciprocity supplies all indices above 12.
\end{proof}

\begin{proof}[Recovery from seven traces]
Suppose the first 7 traces agree. We have common $A,E,F$, and write
$b,B$ for the two remaining coordinates. If $b=B$, the two
points coincide in the quotient. Otherwise $b-B\ne0$. We can
read \eqref{w31:eq:four} and \eqref{w31:eq:seven} in succession,
\begin{align*}
 0&=\Delta f_4=D(b-B)
      &&\Longrightarrow\quad D=0,\\
 0&=\Delta H=-(A+3)^2(b-B)
      &&\Longrightarrow\quad A=-3 .
\end{align*}
Thus $E=-3A-3=6$.
The table and reciprocity give equality of all coefficients from
equality of $f_6$. Conversely, equality of spectra implies equality
of every exterior trace. For the exceptional values of $A,E$, all
points with the same $F,e_6$ give the same spectrum. Substituting
$b=x+4$ in \eqref{w31:eq:six} yields \eqref{w31:eq:cubic}. Lemma~\ref{w31:lem:generate}
and surjectivity show that every distinct root
gives exactly one orbit. This proves the upper bounds in
Theorem~\ref{w31:th:main}.
\end{proof}

\section{Cubing and the missing trace}\label{w31:sec:cube}

There is a direct formula for $b(t^3)$ which avoids choosing any
root of the fiber cubic.

\begin{proposition}\label{w31:prop:cube}
At a torus point with coordinates as in \eqref{w31:eq:basic},
$b(t^3)=Q(A,E,F,b)$, where
\begin{align*}
 Q={}&b^3+(6A+6)b^2+(9A^2-12E-3F-18)b\\
     &+3E^2-6AF-9F .
\end{align*}
For fixed $(A,E,F)$ the difference satisfies
\begin{equation}\label{w31:eq:Q}
 \Delta Q=\Delta f_7+4\Delta f_6+5\Delta f_5
             -(3A+b+B+2)\Delta f_4 .
\end{equation}
\end{proposition}

\begin{proof}
Write $a,b,c,d,e,f$ for the first six elementary symmetric
functions of an octet and $p_i$ for its power sums. The second
elementary symmetric function of its cubes is
\[
 \frac{p_3^2-p_6}{2}
 =b^3+3f+3c^2+3a^2d-3(abc+bd+ae).
\]
This follows by the Newton recurrence. For the coordinate octet,
insert $c=e=uv-a$, $d=u^2+v^2-2b-2$, $f=b$ and use
\eqref{w31:eq:vieta}. Its second exterior list is $D_4'$, so the
result is $b(t^3)$. Subtracting the expressions from
Lemma~\ref{w31:lem:diff} gives \eqref{w31:eq:Q}.
\end{proof}

If $P_s=P_t$, cubing all eigenvalues preserves equality, including
their multiplicities. Equation~\eqref{w31:eq:Q} also gives $b(s^3)=b(t^3)$.
Lemma~\ref{w31:lem:generate} applied to the cubes now proves their
conjugacy. In fact on the exceptional plane $Q$ is $f_6$ plus a
polynomial in $F$ alone. More explicitly, by \eqref{w31:eq:six},
\[
       Q(-3,6,F,b)=f_6(-3,6,F,b)+144+9F .
\]
The converse assertion about exponents
follows from the order-3 pair in Section~\ref{w31:sec:sharp}.

\smallskip
\noindent\emph{A fiber with three distinct values.}
Take $(A,E,F,e_6)=(-3,6,-16,-8)$. The cubic \eqref{w31:eq:cubic}
reduces to $x^3-9x=0$. We have $x=b-4$ and
$\tr\Ad=A+b$, so both the three classes and their common cube
can be compared without choosing torus coordinates
(Figure~\ref{w31:fig:collapse}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[kfig]
 \node[khead] at (0,2.82) {Root $x$};
 \node[khead] at (2.30,2.82) {Missing $b$};
 \node[khead] at (5.18,2.82) {Adjoint trace};
 \node[khead] at (8.93,2.82) {After cubing};
 \foreach \y/\x/\b/\a in {2.07/{-3}/1/{-2},1.03/0/4/1,0/3/7/4}{
  \node[circle,draw=KTeal,minimum size=.70cm,inner sep=1pt] at (0,\y) {$\x$};
  \node[fill=KWash,minimum width=1.1cm,minimum height=.62cm] at (2.30,\y) {$\b$};
  \node[fill=KSand,minimum width=1.1cm,minimum height=.62cm] at (5.18,\y) {$\a$};
  \draw[karr] (.44,\y)--(1.66,\y);
  \draw[karr] (2.94,\y)--(4.52,\y);
 }
 \draw[kaux] (5.81,2.07)--(6.37,2.07)--(6.37,0)--(5.81,0);
 \draw[karr] (5.81,1.03)--(7.47,1.03);
 \node at (8.93,1.03) {$b(t^3)=-8$};
 \node[knote] at (8.93,.39) {One Weyl orbit};
\end{tikzpicture}
\caption{Three roots of one fiber cubic. The classes have the same
spectrum and different adjoint traces. Their cubes have both a common
spectrum and a common value of $b$, which recovers the orbit.}
\label{w31:fig:collapse}
\end{figure}

\begin{corollary}\label{w31:cor:ratio}
If no quotient of two eigenvalues of $V(t)$ has order 3, the
polynomial $P_t$ selects a unique orbit. This holds in particular
for every element of finite order prime to 3.
\end{corollary}
\begin{proof}
Let $s\in T$ satisfy $P_s=P_t$. Apply a Weyl element to $s$ so that
$s^3=t^3$.
For each short root the two values in the common spectrum have
equal cubes. The ratio hypothesis forces them equal. The short
roots generate $L$.
\end{proof}

\section{Normalization and the exceptional plane}\label{w31:sec:geometry}

\begin{proof}[Proof of Theorem~\ref{w31:th:geom}]
\emph{Off the plane.}
Put $R_0=\C[A,E,F,b]$. Since $f_6$ is monic of degree 3 in $b$,
$R_0=S[b]$ is finite over $S$. Set
\[
 h=e_4-f_4(A,E,F,0),\qquad H_0=H(A,E,F,0).
\]
Taking $B=0$ in \eqref{w31:eq:four} and \eqref{w31:eq:seven} gives two
recovery formulas in $R_0$,
\begin{equation}\label{w31:eq:patches}
 Db=h,\qquad ((A+3)^2-h)b=H_0-H+(2A+2)h .
\end{equation}
The first gives birationality, so the polynomial ring $R_0$ is the
normalization. Both denominators vanish simultaneously precisely
above $A=-3,E=6$. Indeed $D=0$ forces $h=0$ at every point since
the finite map is surjective. On the complementary open sets
\eqref{w31:eq:patches} gives regular inverses.

\emph{On the plane.}
The restriction of $S$ to $A=-3,E=6$ inside $\C[F,b]$ is exactly
$\C[F,f_6]$ by the table in Lemma~\ref{w31:lem:diff}, taking $B=0$.
These two elements are algebraically independent by monicity.
This identifies the reduced exceptional image with a plane.
Over a closed point of that plane the fiber algebra is
\[
 \C[x]\big/\big(x^3-3(F+19)x-(e_6+12F+200)\big),
\]
where $F$ and $e_6$ on the right denote the specified values.
Indeed fixing $A,E,F,e_6$ already fixes every generator of $S$
as a polynomial identity on this slice. The fiber has length 3
even when supported at one point. Thus the normalization cannot
be an isomorphism locally anywhere on the plane. Regular local
rings are normal, so all its points are singular in $Y$. Off the
plane the inverse patches identify $Y$ locally with open subsets
of affine space, completing the proof.
\end{proof}

The discriminant is $27(4(F+19)^3-(e_6+12F+200)^2)$. Thus 3
distinct classes occur off the discriminant curve in the plane,
2 occur on its smooth part, and just 1 occurs at the cusp
$(F,e_6)=(-19,28)$. At the cusp the unique value is $b=4$.
This distinguishes the set of multiple classes from the singular
locus of the spectral image.

For the plot alone, put $u=F+19$ and $v=e_6+12F+200$. In
Figure~\ref{w31:fig:cusp} we fix $u=1$ and vary $v$ to see how roots
of \eqref{w31:eq:cubic} merge.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[kfig]
\node[khead] at (2.58,2.52) {The discriminant in the real plane};
\node[khead] at (9.01,2.52) {The slice $u=1$};
\begin{scope}[shift={(1.06,0)},x=2.77cm,y=.47cm]
 \fill[KWash] plot[domain=-1.24:1.24,samples=80] ({\x*\x},{2*\x*\x*\x})--cycle;
 \draw[kaux,->] (-.32,0)--(1.65,0) node[below,knote] {$u$};
 \draw[kaux,->] (0,-4.17)--(0,4.17) node[left,knote] {$v$};
 \draw[KTeal,line width=1.05pt] plot[domain=-1.24:1.24,samples=80]
   ({\x*\x},{2*\x*\x*\x});
 \draw[KOchre,dashed] (1,-3.98)--(1,3.98);
 \fill[KInk] (0,0) circle[radius=2pt];
 \node[knote,anchor=east] at (0,-.6) {cusp};
 \foreach \t in {-2,2}{
   \fill[KOchre] (1,\t) circle[radius=2.2pt];
   \draw[kaux] (-.035,\t)--(.035,\t);
   \node[knote,anchor=east] at (-.02,\t) {$\t$};
 }
 \node[knote,anchor=north east,text=KOchre] at (1,.01) {$1$};
 \node[text=KTeal] at (1.34,.66) {$\Delta>0$};
 \node[knote] at (.49,3.32) {$\Delta<0$};
\end{scope}
\draw[kaux] (6.04,-2.00)--(6.04,2.06);
\begin{scope}[shift={(9.04,0)},x=1.15cm,y=.47cm]
 \draw[kaux,->] (0,-4.17)--(0,4.17) node[left,knote] {$v$};
 \draw[KInk,->] (-2.34,0)--(2.38,0) node[below,knote] {$x$};
 \draw[KOchre,dashed] (-2.28,2)--(2.28,2);
 \draw[KTeal,line width=1pt] plot[domain=-2.19:2.19,samples=90] (\x,{\x*\x*\x-3*\x});
 \foreach \x in {-1.73205,0,1.73205}
   \fill[KInk] (\x,0) circle[radius=2.05pt];
 \fill[KOchre] (2,2) circle[radius=2.3pt];
 \draw[KOchre,line width=1pt,fill=white] (-1,2) circle[radius=3.25pt];
 \fill[KOchre] (-1,2) circle[radius=1.35pt];
 \node[knote,text=KOchre,above] at (-1.15,2.42) {double};
 \node[knote,text=KOchre,above] at (1,2.06) {$v=2$};
 \node[knote,anchor=north] at (-1.1,-2.86) {$v=x^3-3x$};
\end{scope}
\end{tikzpicture}
\caption{On the left $\Delta=4u^3-v^2$. Off the curve there are
3 distinct complex roots. All 3 are real on the shaded side and
only 1 is real on the other side. On the
right $v=0$ gives 3 simple roots, while $v=2$ gives a double
root at $-1$ and a simple root at $2$. Only the cusp gives a
triple root.}
\label{w31:fig:cusp}
\end{figure}

\subsection{A torus description}
Fix a primitive cube root $\zeta$. Let $y_1y_2y_3=1$ in $\C^\times$.
The following assignments are compatible with $2\alpha=\sum_i\eps_i$,
and define $t(y)\in T$ by
\begin{equation}\label{w31:eq:coset}
 \eps_1(t)=\zeta,\qquad \eps_{i+1}(t)=\zeta y_i\quad(1\le i\le3),
 \qquad \alpha(t)=\zeta^2 .
\end{equation}
\begin{proposition}\label{w31:prop:coset}
Every class over the exceptional plane has a representative
\eqref{w31:eq:coset}. For a fixed $y$, the three choices
\[
 (y_1,\zeta^j y_2,\zeta^{-j}y_3),\qquad j=0,1,2,
\]
give the entire fiber, allowing repetitions.
Equivalently, the exceptional condition on $V(t)$ is invariance
of the eigenvalue multiset of $V(t)\oplus 1$ under multiplication
by $\zeta$.
\end{proposition}

\begin{proof}
In the augmented spectrum each of the entries
$1,1,1,y_1^{\pm1},y_2^{\pm1},y_3^{\pm1}$ occurs with all three
cube-root shifts. To check the count, the three short weights
$\eps_{i+1},\eps_{i+1}-\alpha,\eps_{i+1}+\eps_1-\alpha$
give the shifts of $y_i$, and their negatives give those of
$y_i^{-1}$. The remaining six short weights are
$\pm\eps_1,\pm\alpha,\pm(\alpha-\eps_1)$. Thus
\begin{equation}\label{w31:eq:aug}
 (1+z)P_{t(y)}(z)
 =(1+z^3)^3\prod_{i=1}^3(1+y_i^3z^3)(1+y_i^{-3}z^3).
\end{equation}
This gives $c_1=-1,c_2=1$ and explains the common spectrum
under the three shifts. Conversely, invariance of the augmented
spectrum kills the first two coefficients in its product, forcing
these same two equations.

\emph{The three values of $b$.}
Put
\[
 C=\frac{y_1}{y_2}+\frac{y_2}{y_3}+\frac{y_3}{y_1},\qquad
 D'=\frac{y_2}{y_1}+\frac{y_3}{y_2}+\frac{y_1}{y_3}.
\]
The long-root sum is $C+D'$.
Indeed the terms involving a single $y_i$ or $y_i^{-1}$ have
coefficient $1+\zeta+\zeta^2$. The six ordered ratios remain.
Using $y_1y_2y_3=1$ and the cubic coefficient of \eqref{w31:eq:aug} gives
\[
 b=4+C+D',\qquad CD'=3+\sum_i(y_i^3+y_i^{-3})=F+19.
\]
Consequently $e_6+12F+200=C^3+(D')^3$ by \eqref{w31:eq:cubic}.
The three values of $b-4$ are $\zeta^{-j}C+\zeta^jD'$.
Their monic polynomial is $X^3-3CD'X-C^3-(D')^3$.

\emph{Constructing the torus point.}
For surjectivity take arbitrary $F,e_6$. First choose $C^3,(D')^3$
as the roots of
\[
        X^2-(e_6+12F+200)X+(F+19)^3 .
\]
Choose compatible cube roots with $CD'=F+19$, allowing zero.
Next take the three roots $l,m,n$ of $X^3-CX^2+D'X-1$.
Their product is 1. Set
\[
       y_2^3=m/l,\qquad y_1=ly_2,\qquad y_3=y_2/m .
\]
Then $y_1y_2y_3=1$ and the ordered cyclic ratios are $l,m,n$.
The three shifts
therefore realize every root of \eqref{w31:eq:cubic}. This proves the
assertion for the entire plane, including the cusp.
\end{proof}

\section{Three sharpness tests}\label{w31:sec:sharp}

Use the cocharacter lattice
$\{d\in\Z^4:\sum d_i\equiv0\bmod 2\}$, dual to $L$.
For $d$ in it write $[d]_N=d(\zeta_N)$ for a primitive $N$th root
of unity $\zeta_N$. The residue of a weight $\lambda$ is
$\langle\lambda,d\rangle\bmod N$. In the tables a row lists
multiplicities in the order $0,1,\ldots,N-1$.

\subsection{The exponent}
For $[2,1,1,0]_3$ and $[2,0,0,0]_3$, the two rows for $V$ are
both $(8,9,9)$, while the adjoint rows are $(16,18,18)$ and
$(22,15,15)$. The adjoint traces are $-2$ and $7$. Raising to
a power prime to 3 preserves these rows. Thus every universal
exponent must be divisible by 3, and every such exponent works
by Proposition~\ref{w31:prop:cube} and the argument following it.

\subsection{The fiber size}
Take the following three cocharacters at $N=9$. Each has a
simple root pairing equal to 1. All three rows for $V$ are
$(4,2,2,5,2,2,5,2,2)$. The adjoint rows are
\begin{center}
\begin{tabular}{@{}l*{9}{r}@{}}
\toprule
$d$ & 0&1&2&3&4&5&6&7&8\\
\midrule
$(6,1,1,0)$ & 8&6&5&7&4&4&7&5&6\\
$(6,2,2,0)$ & 8&4&6&7&5&5&7&6&4\\
$(6,3,2,1)$ & 8&5&4&7&6&6&7&4&5\\
\bottomrule
\end{tabular}
\end{center}
The distinct adjoint spectra separate the three classes. Cubing
gives the same class in each case. In fact squaring permutes the
three classes cyclically, as one sees by multiplying the indices
of the adjoint rows by 2 and using Lemma~\ref{w31:lem:generate}.

\subsection{The number of initial coefficients}
At $N=35$ take $d=(22,7,3,2)$ and $d'=(21,9,6,4)$.
In both spectra of $V$ remove the common submultiset of residues
\[
  0,0,5,10,15,20,25,30,7,28,14,21 .
\]
The remaining residues are the two cosets $\pm2+5\Z/35\Z$
for $d$ and $\pm1+5\Z/35\Z$ for $d'$. This follows by pairing
the signed axes and half-vectors with the two cocharacters.
Let $\xi=\zeta_{35}^7$. The remaining factors in the two
polynomials are respectively
\[
 (1+\xi^2 z^7)(1+\xi^{-2}z^7),\qquad
 (1+\xi z^7)(1+\xi^{-1}z^7).
\]
Their first difference is in degree 7, since $\xi$ is primitive
of order 5. The common factor has constant term 1. This proves
the last sharpness assertion of Theorem~\ref{w31:th:main}.

Each remaining coset is a regular heptagon on the unit circle
(Figure~\ref{w31:fig:heptagons}). Its first 6 power sums vanish.
The seventh power collapses all vertices to a single point and
hence detects the rotation modulo the symmetry of the heptagon.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[kfig]
\foreach \dx/\n/\name in {0/2/{d},6.15/1/{d'}}{
 \begin{scope}[shift={(\dx,0)}]
 \node[khead] at (0,2.32) {$\name$\quad residues $\pm\n\bmod 5$};
 \draw[kaux] (0,0) circle (1.86);
 \foreach \j in {0,...,34}
   \draw[KRule] ({90+360*\j/35}:1.80)--({90+360*\j/35}:1.93);
 \node[knote] at (0,1.37) {$1$};
 \draw[KTeal,line width=.9pt] ({90+360*\n/35}:1.86)
   \foreach \j in {1,...,6}{--({90+360*(\n+5*\j)/35}:1.86)}--cycle;
 \draw[KOchre,line width=.9pt,densely dashed] ({90-360*\n/35}:1.86)
   \foreach \j in {1,...,6}{--({90+360*(-\n+5*\j)/35}:1.86)}--cycle;
 \foreach \j in {0,...,6}{
   \fill[KTeal] ({90+360*(\n+5*\j)/35}:1.86) circle (2.5pt);
   \draw[KOchre,line width=.9pt,fill=white]
    ({90+360*(-\n+5*\j)/35}:1.86) ++(-2.1pt,-2.1pt) rectangle ++(4.2pt,4.2pt);
 }
 \node[knote] at (0,.31) {Seventh powers};
 \node[text=KTeal] at (-.48,-.24) {$\xi^{\n}$};
 \node[text=KOchre] at (.48,-.24) {$\xi^{-\n}$};
 \end{scope}
}
\end{tikzpicture}
\caption{The 14 remaining eigenvalues for each order-35 example,
with $\zeta_{35}=\exp(2\pi i/35)$ and $1$ at the top. Circles
mark the positive shift and squares its inverse. The two
configurations give different sums in degree 7.}
\label{w31:fig:heptagons}
\end{figure}

\section{A consequence for comparison of parameters}\label{w31:sec:comparison}

Here is one way to use the exceptional equations. It separates a
local recognition issue from the construction of an automorphic
representation.

\begin{corollary}\label{w31:cor:global}
Let $J$ be a compact Lie group with a continuous homomorphism
$\rho:J\to G$. Let $j_v$ be a family of elements whose conjugacy
classes have dense union in $J$. Suppose semisimple
classes $s_v$ in $G$ satisfy $P_{s_v}=P_{\rho(j_v)}$. Suppose
also that
\begin{enumerate}
\item on each component of $J$ some $j$ satisfies
$(c_1,c_2)(\rho(j))\ne(-1,1)$, and
\item there is a continuous class function $\eta$ on $J$ with
$\eta(j_v)=\tr\Ad(s_v)$ for every index in the family.
\end{enumerate}
Then $s_v$ and $\rho(j_v)$ are conjugate at every such index.
With only the first condition and Haar equidistribution of the
classes, the conjugacy holds on a set of density 1 for those
averages.
\end{corollary}

\begin{proof}
A continuous homomorphism of Lie groups is real analytic. Thus
\[
      j\longmapsto |c_1(\rho(j))+1|^2+|c_2(\rho(j))-1|^2
\]
is real analytic and nonzero somewhere on each component. Its nonvanishing set is
open and dense. There the class is unique. By density and
continuity $\eta=\tr\Ad\circ\rho$ on $J$, and the extra trace
settles every index by Lemma~\ref{w31:lem:generate}. For the second
assertion, the zero set has Haar measure zero by the analytic
zero-set theorem in local charts \cite[Proposition 0]{w30:Mityagin}. It is closed, so
equidistribution bounds its upper density by zero.
\end{proof}

For a connected $J$ the identity gives $c_1=26$. Another useful
case concerns the commuting $G_2\times\SO_3$ model. Suppose the
restriction of $V$ is $(7\otimes3)\oplus(1\otimes5)$, with the
numbers denoting the usual irreducible dimensions. Write $g$ for
the trace on the 7 and $h$ for that on the 3. On the compact
rotation torus $h=1+c+c^{-1}$, and the trace on the 5 is
$h^2-h-1$. Hence
\[
 c_1+1=h(g+h-1).
\]
If the image contains the full independent rotation factor, the
image of each component contains a translate of that factor.
Indeed a homomorphism of compact Lie groups onto its image maps
the identity component onto that of its image, by finite index.
One can thus vary $h$ while fixing $g$. The displayed polynomial
cannot vanish identically, even if the joint image is disconnected.

If only the projection onto $\SO_3$ is surjective, fixing the
$G_2$ input may leave no freedom to vary the rotation. The
following result permits this correlation. Its additional
hypothesis concerns the representation that supplies $\eta$.
The distinction is important on a whole component where every
spectrum lies on the exceptional plane.

The proof tests the proposed adjoint character by integration on
the simply connected cover of the rotation group. On an exceptional translate
there are just two analytic possibilities, and their integrals
differ by 3.

\subsection{Surjective rotation projection}

\begin{theorem}\label{w31:th:rotation}
Let $J$ be a compact Lie group mapping to the compact commuting
product $G_2\times\SO_3$ with surjective rotation projection. Write
$U$ for the 7 of $G_2$, $H$ for the 3 of $\SO_3$, and $B$ for its
irreducible 5. Assume the following restrictions, the second in
the representation ring, for the resulting $\rho:J\to G$.
\begin{equation}\label{w31:eq:branch}
 V=U\otimes H+B,\qquad
 \Ad=\mathop{\bigwedge}\nolimits^2 U-U+H+U\otimes B .
\end{equation}
Keep the dense family and matching spectra of Corollary~\ref{w31:cor:global}.
Suppose $\tr\Ad(s_v)=\eta(j_v)$, where $\eta$ is the character of
a finite-dimensional continuous representation of $J$.
Then $s_v$ is conjugate to $\rho(j_v)$ at every index.
No condition on individual components is needed.
\end{theorem}

\begin{proof}
The joint values $(P_{\rho(j)},\eta(j))$ come from semisimple
classes at every $j\in J$. Indeed at the given indices the spectra
are unitary, so all short roots have absolute value 1. Since they
generate the character lattice, the realizing torus points lie
in the compact torus. Its joint image is closed. Density up to
conjugation proves the assertion.

\emph{Lifting the rotation factor.}
Let $N$ be the kernel of the rotation projection. Take the
orthogonal complement of its Lie algebra in $\operatorname{Lie}J$
for an $\Ad(J)$-invariant inner product. This ideal maps
isomorphically to $\mathfrak{so}_3$. Integrate it to a homomorphism
from $K=SU(2)$ into $J$. Each element of $N$ acts trivially on
the ideal by injectivity of the differential there. Thus the lift
commutes with $N$, and every element of $J$ has the form $sk$
for $s\in N$, $k\in K$, suppressing the lift.

\emph{Testing each translate.}
For fixed $s$, vary $k$. Unless the entire translate is exceptional,
the actual and candidate adjoint traces agree throughout it, by
analyticity of the two defining equations and continuity. In
particular they agree on $K$ itself. On a wholly exceptional
translate take the eigenvalues of $H(k)$ to be $1,c,c^{-1}$ and
put $h=1+c+c^{-1}$. The factorization of $c_1+1$ above, applied
also at the square, gives
\begin{equation}\label{w31:eq:forced}
 \tr U(sk)=1-h,\qquad \tr U(s^2 k^2)=1-\tr H(k^2).
\end{equation}
At zeros of either rotation trace use continuity. Every element
of $K$ is a square, so the second identity holds as an identity
of functions in $k^2$ on $K$.

Compare irreducible characters of $K$ in \eqref{w31:eq:forced}.
On the multiplicity space of $H$ in $U$ both $s$ and $s^2$
have trace $-1$. Its dimension is at most 2 and cannot be 0 or
1. Write $p,q$ for the two eigenvalues of $s$ on this space.
Then
\[
    p+q=-1,\qquad p^2+q^2=-1,\qquad
    pq=\tfrac12\big((p+q)^2-p^2-q^2\big)=1.
\]
Hence they are the roots $\zeta,\zeta^2$ of $X^2+X+1$.
The remaining line
is trivial under $K$ and fixed by $s$. Thus
$U|_K=1+2H$. Since $1+B+H=H\otimes H$, the spectrum of
$V(sk)\oplus1$ consists of all three cube-root shifts of the
spectrum of $H(k)\otimes H(k)$. This is precisely
\eqref{w31:eq:aug} with $y=(c,c,c^{-2})$.
Figure~\ref{w31:fig:shifttensor} makes the multiplicities explicit.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[kfig]
 \node[khead] at (1.76,3.16) {Products in $H(k)\otimes H(k)$};
 \foreach \i/\v in {0/{c^{-1}},1/1,2/c}{
  \node at ({.62+\i*1.18},2.56) {$\v$};
  \node at (-.63,{1.89-.76*\i}) {$\v$};
 }
 \draw[kaux] (0,2.27)--(3.62,2.27);
 \draw[kaux] (0,2.27)--(0,-.02);
 \foreach \i/\j/\m in {0/0/{c^{-2}},0/1/{c^{-1}},0/2/1,
     1/0/{c^{-1}},1/1/1,1/2/c,2/0/1,2/1/c,2/2/{c^2}}{
    \node at ({.62+1.18*\j},{1.89-.76*\i}) {$\m$};
 }
 \foreach \x/\y in {.62/.37,1.80/1.13,2.98/1.89}
   \draw[KOchre,line width=.8pt] (\x,\y) circle[radius=.30cm];
 \draw[kaux] (4.42,-.13)--(4.42,2.92);
 \node[khead] at (7.73,3.16) {Each entry $m$ gives three terms};
 \node[fill=KWash,circle,draw=KTeal,minimum size=.86cm] (m) at (7.73,2.14) {$m$};
 \node[fill=KWash,draw=KTeal,minimum width=1.34cm,minimum height=.68cm] (m1) at (6.07,.52) {$\zeta m$};
 \node[fill=KWash,draw=KTeal,minimum width=1.34cm,minimum height=.68cm] (m2) at (9.39,.52) {$\zeta^2 m$};
 \draw[karr] (m)--(m1);
 \draw[karr] (m1)--(m2);
 \draw[karr] (m2)--(m);
\end{tikzpicture}
\caption{Counting the $27$ eigenvalues of $V(sk)\oplus1$. The three
circled positions give the three initial copies of $1$. The six
remaining positions give two pairs $c^{\pm1}$ and one pair
$c^{\pm2}$. Multiplication by $\zeta$ cycles each triple on the right.}
\label{w31:fig:shifttensor}
\end{figure}

\emph{The two branches.}
Write $r=c+c^{-1}$ and $C=1+c^3+c^{-3}=1+r^3-3r$. Both cyclic
ratio sums $C,D'$ in Proposition~\ref{w31:prop:coset} equal this $C$.
Since $A=-3$, the possible adjoint traces are $1-C$ and $1+2C$.
The actual trace is $1-C$, by \eqref{w31:eq:branch} and
\eqref{w31:eq:forced}. Explicitly $\tr U(sk)=-r$ and
$\tr U(s^2 k^2)=2-r^2$, so the exterior square has trace
$r^2-1$. Substituting $h=1+r$ into \eqref{w31:eq:branch} gives
\begin{align*}
 \tr\Ad(\rho(sk))
     &=(r^2-1)+r+(1+r)-r\big((1+r)^2-(1+r)-1\big)\\
     &=3r-r^3=1-C .
\end{align*}
As functions of $k$ the two possible traces are real
analytic. The same is true of $\eta(sk)$, hence on connected $K$
it agrees identically with one of them. Indeed the product of
the two differences vanishes identically.

\emph{Selecting the branch.}
On this exceptional translate we have $U|_K=1+2H$, so
$\Ad|_K$ has no nonzero invariant vector. The sole invariant
in $\bigwedge^2(1+2H)$ comes from the cross term $H\otimes H$.
The subtraction of $U$ in \eqref{w31:eq:branch} removes it, and
$H$ and $U\otimes B$ have none. Since the candidate character
agrees on $K$, its representation also has no $K$-invariants.
Averaging over $K$ is projection onto these invariants, whence
$\int_K\eta(sk)\,dk=0$ for normalized Haar measure.
But $\int_K C\,dk=1$, since $c^3+c^{-3}$ is the difference of
the irreducible rotation characters of dimensions 7 and 5.
The alternative $1+2C$ has integral 3. This rules it out on
every exceptional translate and proves the theorem.
\end{proof}

Figure~\ref{w31:fig:branches} separates the two steps in this argument.
The curves meet, so pointwise matching alone permits ambiguity.
Analyticity fixes the branch on the translate, and its integral
then determines which branch occurs.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[kfig]
\begin{scope}[x=2.45cm,y=.34cm]
 \foreach \v in {-2,0,3,7}{
  \draw[kaux] (0,\v)--(3,\v);
  \node[knote,anchor=east] at (-.02,\v) {$\v$};
 }
 \draw[kaux] (0,-2.45)--(0,7.4);
 \foreach \x/\a in {0/0,1/{\pi/3},2/{2\pi/3},3/\pi}{
  \draw[kaux] (\x,-2.48)--(\x,-2.72);
  \node[knote,below] at (\x,-2.72) {$\a$};
 }
 \draw[KOchre,dashed,line width=1.05pt] plot[domain=0:3,samples=121] (\x,{3+4*cos(180*\x)});
 \draw[KTeal,line width=1.05pt] plot[domain=0:3,samples=121] (\x,{-2*cos(180*\x)});
 \foreach \u in {2,4,8}
  \draw[fill=white,draw=KInk] ({\u/3},1) circle[radius=2.5pt];
\end{scope}
\begin{scope}[shift={(8.14,0)}]
 \node[khead,anchor=west] at (-.12,2.12) {Adjoint trace};
 \draw[KTeal,line width=1.05pt] (0,1.31)--(.75,1.31);
 \node[anchor=west] at (.84,1.31) {$1-C$};
 \node[knote,anchor=west] at (.84,.77) {Haar mean $0$};
 \draw[KOchre,dashed,line width=1.05pt] (0,.01)--(.75,.01);
 \node[anchor=west] at (.84,.01) {$1+2C$};
 \node[knote,anchor=west] at (.84,-.53) {Haar mean $3$};
\end{scope}
\end{tikzpicture}
\caption{For $c=e^{i\theta}$, $0\le\theta\le\pi$, we have
$C=1+2\cos(3\theta)$. The marked crossings are the zeros of $C$.
The means use Haar measure on $K$ as in the proof.}
\label{w31:fig:branches}
\end{figure}

\begin{corollary}\label{w31:cor:average}
Under the hypotheses of Theorem~\ref{w31:th:rotation}, replace the
character assumption by the requirement that $\eta$ be a
real analytic class function satisfying
\[
 \int_J\eta(j)\,dj\ \le\ \int_J\tr\Ad(\rho(j))\,dj .
\]
The same conclusion holds. In particular this applies to a
virtual character with the indicated bound on the multiplicity
of the trivial representation.
\end{corollary}

\begin{proof}
The compact joint image argument makes $\eta$ real valued. The
two-branch calculation before the last paragraph of the proof
uses only real analyticity. For each $s\in N$ it gives
\[
 \int_K\big(\eta(sk)-\tr\Ad(\rho(sk))\big)\,dk\ \in\ \{0,3\}.
\]
The value 0 occurs precisely when the actual branch is used on
the entire translate. This integral is continuous in $s$. The
multiplication map $N\times K\to J$ is a surjective homomorphism
and pushes normalized Haar measure to normalized Haar measure.
Consequently, if $I(s)$ denotes the displayed integral, then
\[
      0\leq\int_N I(s)\,ds
       =\int_J\eta(j)\,dj-\int_J \tr\Ad(\rho(j))\,dj\leq0.
\]
The bound and full support of Haar measure force every integral
over $K$ to vanish. The two traces thus agree on all of $J$,
and Lemma~\ref{w31:lem:generate} gives conjugacy at every index.
\end{proof}

For a weak global comparison one applies these results to the
remaining places after a single finite exclusion. The density
hypothesis, the candidate classes and the continuous adjoint
trace must be supplied, with a genuine character in
Theorem~\ref{w31:th:rotation} or the stated upper bound in
Corollary~\ref{w31:cor:average}. The representation of $\GL_{26}$ alone
does not construct the required automorphic representation on
split $F_4$. The order-3 example also shows why additional
information can be essential on disconnected images.

\section{Doubled coordinates and spectral multiplicities}\label{w31:sec:lean}

We represent each weight by twice its Euclidean coordinates. For $r=(r_1,r_2,r_3,r_4)$ the Dynkin labels are
\[
 \left(\frac{r_2-r_3}{2},\frac{r_3-r_4}{2},r_4,
              \frac{r_1-r_2-r_3-r_4}{2}\right).
\]
For any two quadruples of nonzero fundamental coordinates over
an algebraically closed field of characteristic zero satisfying
the seven-trace equalities, we obtain a single word in the simple
reflections that matches the cubed evaluations for every integral
label. We use square roots only to extend the character to the
auxiliary doubled coordinates.

We use the triality identities, the
classification of octet products, and the equivalence between
equality of the seven traces and equality of spectra. We also
verify the invariant generators, recovery off the exceptional
locus, and the stated calculations on the translated torus.

We use standard structure theory to pass to semisimple classes.
The normalization, surjectivity in Proposition~\ref{w31:prop:coset},
interpretation of the residue tables and compact comparison
also use the preceding arguments. For averaging and the choice of branch we use the analytic and character hypotheses of \cite[\S7]{w29:Lift}.

\KMevidence{Multiplicity count}
The independent enumeration in the closed alcove scaled by $60$
covers $16{,}441$ cocharacters and includes orders dividing $60$.
We find $16{,}320$ spectra occurring once, $11$ occurring twice
and $33$ occurring three times. Weighting each spectrum by its
multiplicity accounts for the whole list,
\[
  16{,}320+2\cdot 11+3\cdot 33=16{,}441.
\]
This enumeration concerns the chosen scale. The proof above is
independent of the enumeration.

\KMfinish
\KMstart{32}
\def\KMchap{32}\def\KMguide{kmpart8}\def\KMpart{VIII}\def\KMrunning{Central lifting and spectral traces}\def\KMbridge{Two questions remain from \hyperlink{work30}{Chapter~30} and \hyperlink{work31}{Chapter~31}. For \(E_7\), when does lifting one projective coordinate resolve the obstruction on the common center? For \(F_4\), can we recover the spectrum with fewer than seven traces by allowing other representations?}
\def\chaptername{Chapter 32\space\textperiodcentered\space\S}
\KMarticle
\KMreset{corollary}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{remark}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother


\definecolor{KInk}{gray}{0}
\colorlet{KTeal}{KMteal}
\colorlet{KOchre}{KMrust}
\definecolor{KMuted}{gray}{0.2039}
\definecolor{KRule}{gray}{0.5451}
\colorlet{KWash}{KMmint}
\colorlet{KSand}{KMsand}
\tikzset{
  kfig/.style={x=1cm,y=1cm,font=\small,text=KInk,
    line width=.62pt,line cap=round,line join=round,>={Stealth[length=4.2pt,width=3.6pt]}},
  khead/.style={font=\sffamily\bfseries\footnotesize,text=KTeal},
  knote/.style={font=\footnotesize,text=KMuted},
  karr/.style={->,draw=KTeal,line width=.82pt},
  kaux/.style={draw=KRule,line width=.45pt}
}

\hypersetup{pdftitle={Central lifting in E7 and six spectral traces for F4},pdfauthor={Komorebi P.}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\A}{\mathbb A}
\newcommand{\F}{\mathbb F}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\Ad}{\mathrm{Ad}}
\newcommand{\Der}{\mathrm{der}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\ext}{\mathop{\bigwedge}\nolimits}
\setlength{\emergencystretch}{1em}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother

\KMbegin

\hypertarget{work32}{}\label{work32}\pdfbookmark[1]{32. Central lifting in E7 and six spectral traces for F4}{workmark32}

\title[Central lifting and spectral traces]{Central lifting in $E_7$ and\\six spectral traces for $F_4$}
\author{Komorebi P.}
\date{December 30, 2026}
\maketitle
\begin{abstract}
Assuming a common global parameter group and a general linear
correspondence, we prove weak realization for every supplied bounded parameter in 118 of
the 120 labeled standard Levi positions of type $A$ in split
simply connected $E_7$. Lifting a single $\PGL_2$ coordinate removes
the central obstruction in 10 of the 118 positions. The remaining
2 positions admit all projectively reducible six-dimensional inputs.
Independently, for the complex group $F_4$ we determine the least
number of regular functions of the 26-dimensional spectrum
needed to recover it. The answer is 6, attained by traces of
genuine representations. If one uses individual exterior powers,
the answer is 7, even with arbitrary gaps between degrees.
\end{abstract}

\section{The two questions}

In a weak transfer one seeks a single automorphic representation
whose unramified classes agree with the prescribed classes outside
one finite set. We address two different steps. In type $E_7$ we
construct the representation for a family of supplied parameters
by lifting through a central quotient. In type $F_4$ we ask which
linear observations suffice to recover a given spectrum. This
second question concerns the information available when comparing
a candidate with a parameter.

Fix a number field $k$ and let $G$ be split simply connected. Count
standard Levi subgroups $M$ by their labeled subsets of simple
roots, including the empty subset. A subset has type $A$ when
every component of its derived diagram is an $A$-chain. Write
$L=\widehat M(\C)$. When we refer to the dimension of a projective representation,
we mean the dimension of its underlying vector space.
A bounded parameter below is a continuous
homomorphism $r:K_k\to L$ with relatively compact image, for the
common group of Section~\ref{w32:sec:assumptions}.

Here and throughout, the target class is obtained by composing
$r$ with the dual Levi inclusion. We impose no assumption that the
image itself is elliptic in that Levi. This permits a direct
comparison with the census in~\cite{w32:Lev}.

\begin{theorem}\label{w32:th:lifts}
Under the hypotheses in Section~\ref{w32:sec:assumptions}, weak
realization holds for every supplied bounded parameter in the
following numbers of type $A$ positions.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Target & All positions & Direct & Additional & Covered\\
\midrule
$E_6$ & 60 & 57 & 0 & 57\\
$E_7$ & 120 & 108 & 10 & 118\\
$E_8$ & 240 & 240 & 0 & 240\\
\bottomrule
\end{tabular}
\end{center}
In either remaining $E_7$ position it also holds when the
projective representation on the $A_5$ factor preserves a proper
nonzero subspace.
\end{theorem}

Different labels may give conjugate subgroups. The table makes
no assertion of failure in any omitted position. In
\hyperlink{work30}{Chapter~30}, Theorem~\ref{w30:th:source}
\cite[Theorem~1.2]{w32:Lev}, we covered all these positions
for parameters obtained from a bounded homomorphism into a connected
complex reductive group with simply connected derived group by
composition with an algebraic map. The gain
here is for parameters supplied only in the target Levi.

For the second theorem let $V$ be the 26-dimensional irreducible
representation of complex $F_4$. Put
\[
   P_t(z)=\det(1+zV(t))=\sum_{j=0}^{26}c_j(t)z^j
\]
for semisimple $t$. The spectral image $Y$ has the reduced affine
structure induced by these coefficients. A regular observation
of the spectrum is an element of $\C[Y]$. A list recovers the
spectrum if equality of the listed values implies $P_s=P_t$.

\begin{theorem}\label{w32:th:optimal}
The minimum number of regular observations recovering the spectrum
over $\C$ is 6. One optimal list is
\begin{equation}\label{w32:eq:six}
 c_1,\quad c_2,\quad c_3,\quad c_4,\quad c_5+c_6,\quad 2c_6+c_7.
\end{equation}
If all observations must be individual $c_j$, the minimum is 7.
\end{theorem}

In \eqref{w32:eq:six} the last two traces come from
$\ext^5V\oplus\ext^6V$ and $(\ext^6V)^{\oplus2}\oplus\ext^7V$.
The theorem counts scalar observations, with no bound on the
dimensions of the observing representations. It requires the
functions to depend only on the spectrum. Arbitrary invariant
functions on the class space can already distinguish the classes
using 4 coordinates. No arithmetic assumption enters
Theorem~\ref{w32:th:optimal}.

\section{An arithmetic lift in dimension 2}\label{w32:sec:assumptions}

We retain the correspondence of \cite{w32:Lev} and specify the additional inputs.
\begin{enumerate}
\item A common topological group $K_k$ has good Frobenius classes.
Its continuous finite-dimensional unitary representations
correspond bijectively, up to equivalence, to unitary isobaric
systems of general linear groups. Irreducibles correspond to
cuspidal representations. The correspondence respects good
classes, sums, duals, tensors, determinants and characters.
We assume Ramanujan for the unitary cuspidal inputs and uniqueness of these
systems from almost all good classes.
\item We use the pole test for bounded modules, in particular for
symmetric squares. The order of the pole of the partial standard
product at 1 is the dimension of the invariant subspace. For a
symmetric square this uses equality of the good Euler factors
and the standard nonvanishing for nontrivial cuspidal factors.
\item We use generic discrete descent for split symplectic groups
in rank 1, cuspidal restriction and extension under the inclusions
specified below, and normalized induction in the weak convention
of \cite{w32:Lev}. An automorphic subquotient spherical at almost all
places is allowed. Cuspidality of the final representation is
not required.
\end{enumerate}
All comparisons involve finitely many global objects, so the
union of their bad sets remains finite.

\begin{lemma}\label{w32:lem:plane}
Under these hypotheses every continuous bounded homomorphism
$c:K_k\to\PGL_2(\C)$ has a continuous bounded lift to $\GL_2(\C)$.
\end{lemma}

\begin{proof}
Use $\PGL_2\simeq\SO_3$ by the adjoint action on trace-zero
matrices. Conjugate the compact closure into the compact rotation
group. Let $D$ be the resulting complex three-space.

\smallskip\noindent\emph{A fixed axis.}
If $D$ has a nonzero fixed vector, it has a nonzero fixed real vector.
The image lies in a rotation torus. In diagonal coordinates a
section of $\GL_2\to\PGL_2$ on this torus is
\[
       [\operatorname{diag}(u,v)]\longmapsto
                       \operatorname{diag}(u/v,1).
\]

\smallskip\noindent\emph{No fixed vector.}
Otherwise $(\ext^2D)^{K_k}=0$ since $\ext^2D\simeq D$.
Consequently $D$ is a sum of distinct irreducible orthogonal
modules. Indeed a dual pair supplies an invariant alternating
tensor, as does an alternating constituent or a repeated
orthogonal constituent. The corresponding distinct cuspidal representations are
self-dual of orthogonal type by the pole test on their symmetric
squares, and their central characters multiply to 1. With all
Arthur lengths equal to 1 they give a generic discrete parameter
for $\Sp_2=\SL_2$.

By generic descent, as in the proof of \cite[Theorem 3.3]{w29:JL},
there is a cuspidal representation $\sigma$ of $\SL_2(\A_k)$
with this standard transfer. Apply the converse direction of
\cite[Theorem 1.1.1]{w30:LS} to $\SL_2\hookrightarrow\GL_2$.
The map is injective and the derived groups agree. There is a
cuspidal $\pi$ of $\GL_2(\A_k)$ whose restriction contains
$\sigma$. Normalize its central character to be unitary by a real
norm twist if necessary. This leaves the restriction unchanged.

\smallskip\noindent\emph{Recovering the projective action.}
At common unramified places the adjoint classes of $\pi$ are those
of $D$. Indeed restriction of a normalized unramified principal
series to $\SL_2$ is the normalized principal series of the
restricted torus character. This follows from the Borel times
$\SL_2$ decomposition and equality of the moduli. The spherical
subquotient is unique. Thus on the dual side only the scalar is
lost.

Let $U$ be the plane corresponding to $\pi$. By the dictionary
and almost-everywhere uniqueness $\Ad^0 U\simeq D$ as
representations of $K_k$, where $\Ad^0$ denotes the action on
trace-zero endomorphisms. The intertwiner can be chosen orthogonal
by rescaling it on the distinct constituents to match their
nondegenerate forms. Multiplication by $-I_3$ corrects the
orientation if needed. Conjugating $U$ by a lift of the resulting
projective conjugator gives the specified $c$ exactly.
\end{proof}

This argument includes a sum of three distinct quadratic lines.
Figure~\ref{w32:fig:anticommute} illustrates why the source of the
lift matters. Consider the two unitary matrices
\[
      X=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
      Z=\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\]
Their projective classes generate a Klein four group. Conjugation
on the trace-zero basis $X,Z,XZ$ gives its three nontrivial
characters. Although $[X]$ and $[Z]$ commute, multiplying the
representatives by scalars cannot make $X$ and $Z$ commute.
The lemma lifts a homomorphism from $K_k$. A lift need not
factor through its projective image.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[kfig]
\node[khead] at (2.36,2.96) {Matrix products};
\node[khead] at (8.45,2.96) {Projective products};
\node (e) at (.04,1.34) {$I$};
\node (x) at (2.1,2.31) {$X$};
\node (z) at (2.1,.37) {$Z$};
\node[fill=KWash,minimum width=1.26cm,inner sep=3pt] (xz) at (4.41,2.31) {$XZ$};
\node[fill=KSand,minimum width=1.26cm,inner sep=3pt] (zx) at (4.41,.37) {$-XZ$};
\draw[karr] (e)--(x);
\draw[->,draw=KOchre,dashed] (e)--(z);
\draw[karr] (x)--node[above,knote] {$\cdot Z$} (xz);
\draw[->,draw=KOchre,dashed] (z)--node[below,knote] {$\cdot X$} (zx);
\draw[kaux] (5.56,.06)--(5.56,2.66);
\node (q) at (6.22,1.34) {$[I]$};
\node (u) at (8.23,2.31) {$[X]$};
\node (v) at (8.23,.37) {$[Z]$};
\node[draw=KInk,fill=white,inner sep=4pt] (p) at (10.51,1.34) {$[XZ]$};
\draw[karr] (q)--(u);
\draw[->,draw=KOchre,dashed] (q)--(v);
\draw[karr] (u)--(p);
\draw[->,draw=KOchre,dashed] (v)--(p);
\end{tikzpicture}
\caption{Two orders of multiplication. Reading each path from
left to right gives opposite matrices since $ZX=-XZ$. Only
after passage to projective classes do the endpoints coincide.}
\label{w32:fig:anticommute}
\end{figure}

Lemma~\ref{w32:lem:plane} supplies the linear lift needed for the oriented three-space
in the earlier $3+4$ construction in $\mathrm{GSpin}_7$.
No separate quadratic character-extension argument is needed for
that step. The other packet and transfer requirements of that
construction remain in force.

\section{Detecting a central quotient}\label{w32:sec:detect}

For a type $A$ Levi in a simply connected group $G$, the
derived subgroup of $M$ is simply connected. The construction
in \cite[\S\S2--4]{w32:Lev} embeds $M$ into a product $P$ of general
linear groups and split tori, with identical derived subgroup and
split torus quotient. Briefly, extend the defining representation
on each simple factor by a central character agreeing on the
finite intersection with the connected center. Such a character
exists by restriction from a split torus. Include a basis of
characters of the abelianization to get a faithful map. On the
dual side one obtains
\begin{equation}\label{w32:eq:extension}
 1\longrightarrow T_0\longrightarrow\widehat P
       \stackrel{q}{\longrightarrow} L\longrightarrow 1
\end{equation}
with central torus kernel. Set $S=\widehat P_{\Der}=\prod_i\SL_{n_i}$
and $D_0=\ker(S\to L_{\Der})$.

\begin{lemma}\label{w32:lem:one}
Assume $D_0$ has prime order $p$ and its projection to the $j$th
factor is nontrivial. Write $n=n_j$ and let
$\beta:L\to\PGL_n$ be that adjoint coordinate. A bounded lift
of $r$ through $q$ exists exactly when $\beta r$ lifts continuously
to $\GL_n$.
\end{lemma}

\begin{proof}
Projection from $\widehat P$ proves necessity. For sufficiency form
$R=L\times_{\PGL_n}\GL_n$. This is a connected reductive group,
a central torus extension of $L$. Its derived group is $S$ via
$s\mapsto(q(s),s_j)$. Indeed the kernel is trivial by detection of
$D_0$, and this semisimple image maps onto $L_{\Der}$. The derived
group of $R$ has the same dimension, since its central kernel
over $L_{\Der}$ is finite.

The map $R\to L$ lifts algebraically through \eqref{w32:eq:extension}.
To see this, pull the extension back to $R$. The derived isogeny
splits because $R_{\Der}$ is simply connected. The resulting
section on a derived maximal torus extends to a compatible full
maximal torus by lifting a complementary cocharacter basis.
The torus section acts on the lifted derived subgroup by the
required conjugation since the derived map is an isomorphism.
The two sections agree on the intersection, so multiplication
gives the section on $R$.

Conjugate the closure of the projective image into $\mathrm{PU}(n)$, using
the compactness of its inverse image in $\SL_n$. Dividing a linear
lift by the positive character $|\det|^{1/n}$ then makes it
unitary. Undoing the fixed conjugation preserves boundedness.
Combine with $r$ to obtain a bounded map into $R$, and apply the
algebraic lift.
\end{proof}

Figure~\ref{w32:fig:pullback} displays the role of the detecting
coordinate. We write $U$ for the bounded linear lift after
normalization, and $s$ for the algebraic lift of the first projection.
The right square gives $(r,U)$, while the left triangle lets us
recover a lift through $q$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[kfig,every node/.append style={inner sep=3pt}]
\node (K) at (0,0) {$K_k$};
\node (P) at (0,-2.10) {$\widehat P$};
\node[text=KTeal] (R) at (4.72,0) {$R$};
\node (L) at (4.72,-2.10) {$L$};
\node (G) at (9.4,0) {$\GL_n$};
\node (H) at (9.4,-2.10) {$\PGL_n$};
\draw[karr] (K)--node[above] {$(r,U)$} (R);
\draw[->,KInk] (R)--node[above] {$\mathrm{pr}_2$} (G);
\draw[->,KInk] (R)--node[right] {$\mathrm{pr}_1$} (L);
\draw[->,KInk] (G)--node[left,knote] {quotient} (H);
\draw[->,KInk] (L)--node[below] {$\beta$} (H);
\draw[->,KInk] (P)--node[below] {$q$} (L);
\draw[karr] (R)--node[below right] {$s$} (P);
\draw[->,KOchre,dashed,line width=.95pt] (K)--node[right,text=KOchre]
 {$s\circ(r,U)$} (P);
\draw[->,KMuted] (K.north) to[out=37,in=143]
 node[above,knote] {$U$} (G.north);
\end{tikzpicture}
\caption{The right square is a pullback. The dashed map is the
desired lift, since $q\circ s=\mathrm{pr}_1$ and
$\mathrm{pr}_1\circ(r,U)=r$.}
\label{w32:fig:pullback}
\end{figure}

When $D_0=1$ the section argument applies directly to $L$.
Given any bounded lift to $\widehat P$, decompose its linear
coordinates into irreducibles. The resulting block Levi $P_0$
has a unitary cuspidal realization by the dictionary. Arrange
compatible standard Levis so that
\[
              M_0=P_0\cap M,\qquad (M_0)_{\mathrm{der}}=(P_0)_{\mathrm{der}}.
\]
By the forward direction of
\cite[Theorem 1.1.1]{w30:LS} the restriction contains an automorphic
cuspidal constituent on $M_0$.

The Borel argument used in
Lemma~\ref{w32:lem:plane} applies here as well. The split torus
quotient is covered on local points by the Borel because its
maximal torus map has connected split kernel. The unipotent
radicals agree. Thus at common spherical places the class is
the projection under $q$. Normalized induction gives weak
realization on $G$.

\subsection{The scalar character test}

In compact coordinates let
\[
 E_r=\{(k,u)\in K_k\times U(n):[u]=\beta r(k)\}.
\]
A continuous circle character has weight $m$ if its value on
$(1,zI)$ is $z^m$. For a weight-one character $\chi$, define
\[
  \widetilde c(k)=\chi(k,u)^{-1}u,\qquad
  \chi(k,zu)^{-1}zu=(z\chi(k,u))^{-1}zu=\widetilde c(k).
\]
Thus the lift is independent of $u$. It descends continuously
because the projective quotient has local sections.
Conversely the scalar ratio to a unitary lift gives such a character.

A character of weight $p$ always exists. The scalar kernel in $R$
meets $R_{\Der}$ in the image of $D_0$, which is $\mu_p$.
Its image in $R/R_{\Der}$ is therefore a torus on which
$z\mapsto z^p$ is well defined. Extend that character to the
abelianization, pull it back to $E_r$ and take its unitary part.
By B\'ezout a weight prime to $p$ is both necessary and sufficient.
Indeed if $\chi_j$ has weight $j$ for $j=p,d$, then
\[
  ap+bd=1\quad\Longrightarrow\quad
               \chi_p^a\chi_d^b\ \text{has weight }1 .
\]
A preserved $d$-dimensional subspace supplies weight $d$ by its
determinant. If the induced projective action on the subspace
lifts, the scalar ratio already gives weight one.

\section{The census and the residual cases}

Number the nodes along $1,3,4,5,6,7,8$ truncated at the given
rank, with node 2 attached to 4. A subset is of type $A$ exactly
when it omits at least one of $2,3,4,5$. The obstruction to simple
connectedness of $L_{\Der}$ is the failure of the retained simple
coroots to span a saturated sublattice. For clarity, the inverse
Cartan computation in \cite{w32:Lev} is as follows. If $C$ is the
Cartan matrix and $p=3,2,1$ in ranks $6,7,8$, then $\det C=p$
and $pC^{-1}$ is integral. For $E_8$ every subset of columns is
therefore saturated. In the first two ranks $pC^{-1}$ modulo $p$ is
$vv^{\rm t}$ with
\[
 v_6=(1,0,-1,0,1,-1),\qquad
 v_7=(0,1,0,0,1,0,1).
\]
In these two ranks, if $Cx$ is integral for a rational vector $x$,
then $px$ is integral and is a multiple of $v$ modulo $p$.
Conversely $v/p$ generates $C^{-1}\Z^\ell/\Z^\ell$ in rank $\ell$,
since $Cv\equiv0\bmod p$ and $v\not\equiv0\bmod p$. Restricting
the support to retained nodes proves that the obstruction is
present precisely when the support of $v$ is retained. In that
case $D_0$ has order $p$. A chain detects it exactly when the
restriction of $v/p$ to that chain is nonintegral. This follows by
taking the direct sum of the coroot lattices of the chains.

\begin{center}
\begin{tabular}{@{}cllrr@{}}
\toprule
Group & Required nodes & Optional nodes & Count & Detecting $n$\\
\midrule
$E_6$ & $1,3,5,6$   & $2$ & 2 & 3\\
$E_6$ & $1,3,4,5,6$ & none & 1 & 6\\
$E_7$ & $2,5,7$     & $1,3,6$ & 8 & 2\\
$E_7$ & $2,4,5,7$   & $1$ & 2 & 2\\
$E_7$ & $2,4,5,6,7$ & $1$ & 2 & 6\\
\bottomrule
\end{tabular}
\end{center}
Nodes not listed in a row are omitted. In the third row node 2
is isolated and in the fourth node 7 is isolated. Each gives the
required $A_1$ projection. The labels count all exceptional type
$A$ positions, including those with an extra disconnected node.

In Figure~\ref{w32:fig:decision} we read the $E_7$ rows by testing
nodes $4$ and $6$ in that order. Node $1$ is free in every branch.
When $4$ is retained, the chain condition forces $3$ out.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[kfig,
 kval/.style={font=\footnotesize,text=KMuted,fill=white,inner sep=1.6pt},
 kc/.style={circle,draw=KInk,fill=white,font=\footnotesize,inner sep=0pt,minimum size=14pt},
 kd/.style={kc,draw=KTeal,fill=KTeal,text=white}]
\node[anchor=west,khead] at (-.24,1.54) {Retain $2,5,7$};
\node[khead] at (7.28,1.54) {Detecting chain};
\node[khead] at (10.50,1.54) {Count};
\draw[kaux] (-.12,1.25)--(11.23,1.25);
\node[align=center] (a) at (.67,-.34) {Node $4$};
\node[align=center] (b) at (3.28,-1.12) {Node $6$};
\draw[->,KMuted] (a.east) --++(.29,0) |- node[kval,pos=.74] {omit} (6.90,.55);
\draw[->,KMuted] (a.east) --++(.29,0) |- node[kval,pos=.75,above] {keep} (b.west);
\draw[->,KMuted] (b.east) --++(.31,0) |- node[kval,pos=.74] {omit} (6.90,-.52);
\draw[->,KMuted] (b.east) --++(.31,0) |- node[kval,pos=.75,above] {keep} (5.58,-1.78);
\node[kd] at (7.28,.55) {$2$};
\node[kd] at (7.28,-.52) {$7$};
\draw[KInk] (5.94,-1.78)--(8.62,-1.78);
\foreach \id/\x in {2/5.94,5/7.28,7/8.62}
  \node[kd] at (\x,-1.78) {$\id$};
\foreach \id/\x in {4/6.61,6/7.95}
  \node[kc] at (\x,-1.78) {$\id$};
\node at (10.5,.55) {$2^3=8$};
\node at (10.5,-.52) {$2$};
\node at (10.5,-1.78) {$2$};
\end{tikzpicture}
\caption{The 12 exceptional type $A$ positions of $E_7$. Filled
nodes support the obstruction. Omitting $4$ leaves $1,3,6$ free.
In the first two branches an isolated node detects the kernel.
Only the last branch requires a projective six-space.}
\label{w32:fig:decision}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{w32:th:lifts}]
There are $2^n-2^{n-4}$ subsets of type $A$ in rank $n$.
Subtracting the exceptional rows gives the direct counts.
Lemmas~\ref{w32:lem:plane} and \ref{w32:lem:one} give all 10 additional
positions. For a reducible projective six-space the compact
pullback preserves a subspace of dimension at most 3, by taking
an orthogonal complement if necessary. Dimensions 1 and 3 are
prime to 2. In dimension 2 apply Lemma~\ref{w32:lem:plane} to the
induced projective action. The scalar test supplies weight one
in all three cases.
\end{proof}

For $E_6$ a reducible projective three-space gives a line after
taking complements. A reducible six-space gives a weight prime
to 3 unless the smallest block has dimension 3. In this last
case the two three-blocks each test the remaining obstruction.
A preserved line in the tensor square also suffices, since it has
weight 2. These are sufficient tests on individual inputs.

There is a reason to keep the arithmetic hypotheses visible.
For the abstract compact source given by a compact form of
$S/D_0$, the natural detecting coordinate cannot lift. Pulling
a proposed lift to the simply connected cover would give the
defining coordinate times a character. The compact semisimple
cover has no nontrivial characters, and the defining coordinate
is nontrivial on $D_0$. This example makes no assertion about
the global group $K_k$.

\subsection{Descent from a finite extension}

The next refinement concerns the field over which the projective
action becomes linear. For this refinement only, assume compatible
open subgroups for all intermediate fields of a finite Galois
extension $k'/k$, with the usual Galois quotients. At cyclic steps
assume unitary characters correspond to Hecke characters compatibly
with conjugation and transfer. Precisely, the character
$\det\operatorname{Ind}\chi/\det\operatorname{Ind}1$ is to correspond
to restriction of the Hecke character to the smaller id\`ele
class group. These assumptions are additional whenever the given
dictionary does not provide them.

\begin{proposition}\label{w32:prop:sylow}
In the setting of Lemma~\ref{w32:lem:one}, a lift of the detecting
coordinate on $K_{k'}$ suffices for a bounded lift over $K_k$.
No solvability of $\operatorname{Gal}(k'/k)$ is required.
\end{proposition}

\begin{proof}
\smallskip\noindent\emph{The cyclic step.}
Let $H\triangleleft J$ be a step of
index $m$ with cyclic quotient, $t$ a representative of a generator,
$U$ a unitary lift on $H$, and $T$ any unitary lift at $t$.
Define a character $\chi$ of $H$ by
\[
  TU(x)T^{-1}=\chi(x)U(txt^{-1}).
\]
The matrices $T^m$ and $U(t^m)$ agree up to a scalar. Thus
\[
 \chi(t^m)=1,\qquad \prod_{i=0}^{m-1}\chi(t^ixt^{-i})=1 .
\]
By the coset formula for induction these are exactly the values
of the determinant ratio above on $t$ and on $x\in H$, respectively.

Write $C'$ for the larger id\`ele class group. Its fixed group is
the smaller id\`ele class group by Hilbert 90. Thus the associated
Hecke character is trivial on the kernel of
$y\mapsto t(y)y^{-1}$. It descends to a continuous character on
the image. Indeed the norm-one subgroup is compact, and a fixed
positive real factor splits the norm, so this image is compact
and the quotient topology is its subspace topology. Extension of
characters of closed subgroups of locally compact abelian groups
now supplies $\psi$ with $\chi(x)=\psi(txt^{-1})/\psi(x)$.
Put $U'=\psi U$. We obtain
\[
  TU'(x)T^{-1}=\psi(x)\chi(x)U(txt^{-1})=U'(txt^{-1}).
\]
Rescale $T$ so that $T^m=U'(t^m)$. These relations define a
homomorphism on $J$, continuous on every open coset.

\smallskip\noindent\emph{Returning from a Sylow subgroup.}
Let $P_p$ be a Sylow $p$-subgroup of $\operatorname{Gal}(k'/k)$.
Use a series with cyclic quotients in $P_p$ to lift as far as its
inverse image $H_p$ in $K_k$. Put $d=[K_k:H_p]$, prime to $p$.
In the circle extension $E_r$ the preimage of $H_p$ now has a
weight-one character. Induce that character to $E_r$ and take the
determinant. The index is finite and the subgroup open, so the
representation is continuous. Each central scalar acts by itself
on every coset line, giving weight $d$. The scalar test proves the
claim.
\end{proof}
Figure~\ref{w32:fig:coset-lines} gives the weight calculation for
$p=2$ and $d=3$. Write $\chi_2$ for the character from the
derived kernel and $\chi_3$ for the induced determinant. Then
$\chi_3\chi_2^{-1}$ has weight one.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[kfig]
\node[khead] at (2.45,2.86) {Coset lines};
\node[khead] at (8.33,2.86) {Determinant line};
\foreach \j/\y in {1/2.18,2/1.36,3/.54}{
 \node (l\j) at (.50,\y) {$v_{\j}$};
 \node (r\j) at (4.22,\y) {$zv_{\j}$};
 \draw[karr] (l\j)--node[midway,fill=white,inner sep=2pt] {$z$}(r\j);
}
\draw[kaux] (4.82,2.47)--(5.07,2.47)--(5.07,.25)--(4.82,.25);
\draw[->,draw=KOchre] (5.07,1.36)--(5.99,1.36);
\node at (8.38,2.18) {$v_1\wedge v_2\wedge v_3$};
\node at (8.38,.54) {$z^3(v_1\wedge v_2\wedge v_3)$};
\draw[->,draw=KOchre] (8.38,1.90)--node[right] {$z^3$} (8.38,.83);
\end{tikzpicture}
\caption{Transfer at index $3$. A central scalar fixes the three
cosets and multiplies a vector on each line by $z$. Taking the
top exterior power multiplies the three scalars.}
\label{w32:fig:coset-lines}
\end{figure}
For example, in the last two $E_7$ positions this proves lifting
whenever the six-space becomes projectively reducible over such
an extension and the rank-1 input holds there.
If the splitting subgroup has index prime to $p$, the induction
argument alone suffices, even without the cyclic hypotheses.

\subsection{An additional hypothesis on the source}

The next criterion applies to each of the 15 positions with
nontrivial kernel. The form of the extension is motivated by
Arthur's candidate for the automorphic Langlands group
\cite[p.~467]{w32:Art}. Its existence and the required factorization
are additional assumptions.

\begin{proposition}\label{w32:prop:weil}
Suppose the detecting coordinate factors continuously through
a locally compact Hausdorff group $D$ fitting into a topologically
exact sequence
\[
 1\longrightarrow N=\prod_i N_i\longrightarrow D
       \longrightarrow W_k\longrightarrow 1 ,
\]
where $W_k$ is the number-field Weil group and the $N_i$ are
compact simply connected semisimple Lie groups with the product
topology on $N$. Assume the map from $D$ to $\PGL_n(\C)$ has
relatively compact image. Then the detecting coordinate has a
bounded linear lift. This includes factorization through $W_k$
itself.
\end{proposition}

\begin{proof}
\smallskip\noindent\emph{Splitting on the kernel.}
After conjugation pull back $U(n)\to\mathrm{PU}(n)$ to a central circle
extension $\widetilde D$ of $D$. The action of $N$ factors through
a finite subproduct. Indeed, the inverse image of a neighborhood
of the identity containing no nontrivial subgroup contains the
entire product outside some finite set of factors. On the finite
subproduct the action lifts through $\mathrm{SU}(n)\to\mathrm{PU}(n)$ by simple
connectedness. This gives a splitting over $N$.

\smallskip\noindent\emph{Passing to the quotient.}
The splitting is unique, since a continuous character of $N$ is
trivial on every factor and hence on the dense subgroup of
finite-support elements. Uniqueness makes the image of the
splitting normal in $\widetilde D$. It is compact, so the
quotient is a locally compact Hausdorff central circle extension
of $W_k$. Here the quotient maps are open and the remaining
circle has its usual topology by compactness.

\smallskip\noindent\emph{Splitting on the Weil group.}
By \cite[Theorem 1]{w32:Raj}, the second Moore cohomology of $W_k$
with trivial coefficients in $\C^\times$ vanishes. The same
holds for the circle by the retraction $z\mapsto z/|z|$.
Since $W_k$ is separable and locally compact, \cite[Proposition 4]{w32:Raj}
gives a continuous splitting. The corresponding retraction onto
the circle pulls back to a weight-one character of $\widetilde D$.
The scalar character test finishes the proof.
\end{proof}

Under the standing arithmetic inputs, Lemma~\ref{w32:lem:one} now
gives weak realization for every parameter satisfying this
criterion. For the five positions left by the count in
Theorem~\ref{w32:th:lifts}, we develop tests in
\hyperlink{work33}{Chapter~33} \cite{w32:Proj} that do not
presuppose this description of the source.

\section{Six observations of the small spectrum}\label{w32:sec:small}

We now work over $\C$ independently of the preceding hypotheses.
We recall the coordinates and identities of \cite{w30:Seven}. Write
\[
 \begin{gathered}
 \frac{P_t(z)}{(1+z)^2}=\sum_{j=0}^{24}e_j z^j,\\
 A=e_1,\quad E=e_2,\quad F=e_3-E+A,\quad b=\tr\Ad(t)-A.
 \end{gathered}
\]
Here the adjoint trace is for $F_4$. The short-root polynomial
is reciprocal. Taking $e_j=0$ outside the range, we have
\[
                    c_j=e_j+2e_{j-1}+e_{j-2}.
\]
The 4 coordinates $(A,E,F,b)$ freely generate the regular
invariant algebra on the maximal torus. Indeed, for the regular
cocharacter $(9,4,2,1)$ the unique leading weights, each of
multiplicity 1, are
\[
 \begin{array}{c|cccc}
     & c_1 & \tr\Ad & c_2 & c_3\\ \hline
 \text{Leading weight} &\omega_4 &\omega_1 &\omega_3 &\omega_2
 \end{array}
\]
Induction on the maximal height of an orbit sum gives generation,
and the distinct leading weights of monomials give independence.
The change of coordinates is triangular up to ordering.
The finite Weyl quotient is surjective, so every complex quadruple
is attained. Write $X=\A^4$ for this space of classes and
$\pi:X\to Y$ for its spectral map.

\smallskip\noindent\emph{The octet calculation.}
The following identities also specify the polynomials used in the
finite verification. Let $a,u,v$ be the traces of the three
$D_4$ octets of short roots and put $p=E-3b$, $q=F+(3-2A)b$.
They have elementary symmetric functions $A,p,q$. The octet
corresponding to $a$ gives the reciprocal polynomial of degree 8
whose coefficients through degree 4 are
\[
 1,\quad a,\quad b,\quad uv-a,\quad u^2+v^2-2b-2 .
\]
Multiplication over the three octets gives the short-root
polynomial. Set $\Delta f=f(A,E,F,b)-f(A,E,F,B)$ and
$H=e_7+3e_6+2e_5$. Expansion gives
\begin{align}
 \Delta e_4&=(3A+E+3)(b-B),\label{w32:eq:d4}\\
 \Delta H&=(2A+b+B+2)\Delta e_4-(A+3)^2(b-B).
 \label{w32:eq:dh}
\end{align}
On $A=-3,E=6$ the value $e_5$ is independent of $b$ and
\begin{equation}\label{w32:eq:fibre}
 e_6=b^3-12b^2-(9+3F)b-36 .
\end{equation}
There the whole spectrum is determined by $F,e_6$.
For example, in degrees 7 through 12 the differences are
$-3,6,-9,12,-15,16$ times $\Delta e_6$, respectively.
The higher degrees follow by reciprocity. These identities,
including the exceptional specialization, are proved in
\cite[Lemma 3.2]{w30:Seven} and in the accompanying polynomial modules.
\par\smallskip\noindent\emph{A fiber with three classes.}
Fix $(A,E,F)=(-3,6,-16)$. Equation~\eqref{w32:eq:fibre} gives
\[
        e_6+8=b^3-12b^2+39b-28=(b-1)(b-4)(b-7).
\]
The three values $b=1,4,7$ therefore give distinct classes with
$e_6=-8$ and the same spectrum. Figure~\ref{w32:fig:three-crossings}
shows this real slice.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[kfig]
\begin{scope}[x=1.06cm,y=.108cm]
 \draw[->,draw=KMuted] (0,-16.7)--(0,18.3) node[above] {$e_6+8$};
 \draw[->,draw=KMuted] (0,0)--(8.65,0) node[right] {$b$};
 \foreach \y in {-10,0,10}{
  \draw[draw=KMuted] (-.07,\y)--(.07,\y);
  \node[knote,anchor=east] at (-.14,\y) {$\y$};
 }
 \foreach \i in {2,3,5,6,8} \draw[draw=KMuted] (\i,-.62)--(\i,.62);
 \draw[draw=KTeal,line width=1.08pt] plot[domain=.35:7.65,samples=140]
    (\x,{(\x-1)*(\x-4)*(\x-7)});
 \foreach \i in {1,4,7}{
   \draw[draw=KOchre,fill=KSand,line width=1pt] (\i,0) circle[radius=2.75pt];
 }
 \node[below right=2pt] at (1,0) {$1$};
 \node[below left=2pt] at (4,0) {$4$};
 \node[below right=2pt] at (7,0) {$7$};
 \node[knote,text=KTeal] at (2.27,14.35) {$(b-1)(b-4)(b-7)$};
\end{scope}
\end{tikzpicture}
\caption{At $e_6=-8$ three distinct values of $b$ yield the same 26 eigenvalues with multiplicity.}
\label{w32:fig:three-crossings}
\end{figure}
\begin{proof}[Sufficiency of \eqref{w32:eq:six}]
The first four observations give common $A,E,F,e_4$.
Subtract the fifth observation from the sixth to obtain
\[
  c_7+c_6-c_5=H-e_4-e_3 .
\]
Thus $\Delta H=0$. If $b=B$ the claim follows. Otherwise
\eqref{w32:eq:d4} and \eqref{w32:eq:dh} give successively
\[
      3A+E+3=0,\qquad (A+3)^2=0,\qquad (A,E)=(-3,6).
\]
Here $\Delta e_5=0$, so from $c_5+c_6=e_6+3e_5+3e_4+e_3$
we get $\Delta e_6=0$. Equation~\eqref{w32:eq:fibre} and the
exceptional identities recover the spectrum.
\end{proof}

\begin{proof}[Necessity of 6 regular observations]
In $X\times X$ remove the diagonal. Equality of spectra in this
open set forces common $A=-3,E=6,F$ and $b\ne B$ by
\eqref{w32:eq:d4}--\eqref{w32:eq:dh}. Dividing the difference in \eqref{w32:eq:fibre} by $b-B$ gives
\begin{equation}\label{w32:eq:surface}
 b^2+bB+B^2-12(b+B)-9-3F=0 .
\end{equation}
Conversely these equations imply equal
spectra. Thus the locus of distinct pairs with equal spectrum is
a nonempty surface, parametrized by $(b,B)$ with $b\ne B$.

Suppose $m$ regular functions on $Y$ recover the spectrum.
Equating their pullbacks on the two copies of $X$ cuts out this
surface set-theoretically off the diagonal. In the open subset
$b\ne B$ of affine 8-space every component of their common zero
set has dimension at least $8-m$ by the height theorem
\cite[Lemma 10.60.12]{w32:Stacks}. Comparing with the two free
parameters on the surface yields
\[
                 8-m\le 2,\qquad m\ge 6 .
\]
This lower bound does not apply to the four class coordinates themselves,
since $b$ is not constant on the spectral fibers.
\end{proof}

\section{Why 6 individual exterior powers never suffice}

By reciprocity $c_j=c_{26-j}$ and $c_0=c_{26}=1$. It suffices to
rule out every subset $I\subseteq\{1,\ldots,13\}$ of size 6.
Write $d_j=c_j(x)-c_j(y)$ in the 8 independent coordinates
of $x,y\in X$. We give a finite certificate and the argument
that turns it into a characteristic-zero obstruction.

\begin{lemma}\label{w32:lem:lift}
Suppose $d_i\in\Z[X_1,\ldots,X_8]$ for $i\in I$ and $g$ is
another integral polynomial. If at a point of $\F_5^8$ all $d_i$
vanish, $g$ is nonzero and the Jacobian of the $d_i$ has rank 6,
there exists a point of $\C^8$ where all $d_i$ vanish and $g$
is nonzero.
\end{lemma}

\begin{proof}
\smallskip\noindent\emph{Lifting modulo successive powers of $5$.}
Start with any integral representative $w_1$. Given $w_m$ solving
the equations modulo $5^m$, the surjectivity of the Jacobian
modulo 5 permits a choice of $v\in\Z^8$ solving
\[
 J(w_1)v\equiv -5^{-m}(d_i(w_m))_{i\in I}\pmod5.
\]
Then $w_{m+1}=w_m+5^mv$ works modulo $5^{m+1}$ by polynomial
expansion. At every stage $g(w_m)$ is a unit modulo 5.

\smallskip\noindent\emph{Passage to characteristic zero.}
If no complex point existed, the Nullstellensatz would yield
$g^a\in(d_i:i\in I)$ over $\C$ for some positive $a$. Fix the
degrees in one such expression. Solvability for its coefficients
is a linear system over $\Q$, so a rational solution exists.
Clearing denominators gives $Ng^a=\sum_i h_i d_i$ with integral
polynomials $h_i$ and $N$ a nonzero integer. Evaluation at $w_m$
forces $5^m\mid N$ for every $m$, a contradiction.
\end{proof}

\begin{proposition}\label{w32:prop:cert}
For each of the 1,716 choices of $I$, at least one of the 89
pairs in the accompanying certificate satisfies
Lemma~\ref{w32:lem:lift} with $g=d_j$ for some $j\notin I$.
\end{proposition}

\begin{proof}[Finite verification]
We give a direct calculation that avoids symbolic elimination.
In the free algebra of rank three
\[
 \Z[A,E,F,b][t]/(t^3-At^2+pt-q),
\]
we take $p,q$ as in Section~\ref{w32:sec:small}. Write
$f=f_0+tf_1+t^2f_2$, where
\[
\begin{aligned}
 f_0&=1+bz^2+pz^3+(A^2-2p-2b-2)z^4+pz^5+bz^6+z^8,\\
 f_1&=z-(A+1)(z^3+z^5)+z^7,\\
 f_2&=z^3-z^4+z^5.
\end{aligned}
\]
At $t=a$, this is the octet polynomial because $uv=a^2-Aa+p$.
The determinant of multiplication by $f$ is therefore the
short-root polynomial. This follows first over the generic
splitting field and then identically over $\Z$. In particular
no separability assumption is made at 5. Its columns are
$f,tf,t^2f$ in the basis $1,t,t^2$. To obtain the next column
multiply by $t$ using
\[
 \begin{pmatrix}0&0&q\\1&0&-p\\0&1&A\end{pmatrix}
 \begin{pmatrix}u\\v\\w\end{pmatrix}
 =\begin{pmatrix}qw\\u-pw\\v+Aw\end{pmatrix}.
\]
Multiply the determinant by $(1+z)^2$ and retain degrees through 13.

The file \texttt{checks/pairs.json} contains the 89 pairs of
quadruples, in the order $A,E,F,b$. The verifier
\texttt{checks/certificate.py} computes the values above over
$\Z$. As a normalization check $(24,276,1772,28)$ gives the
binomial coefficients of $(1+z)^{26}$. For each coordinate
direction $v$, compute the derivative modulo 5 by
\[
 \partial_v c_j(x)\equiv
       \frac{c_j(x+5v)-c_j(x)}5\pmod 5 .
\]
This formula is exact because every term of order at least two is divisible
by $25$. For each pair $(x,y)$ with at least one differing coefficient
modulo $5$, we form the set of indices at which the coefficients
agree modulo $5$. We count the pair as a witness for a six-element
subset $I$ of this set precisely when the rows
$(\nabla c_i(x),-\nabla c_i(y))$, $i\in I$, have rank six
over $\F_5$. As $I$ ranges over all six-element subsets of
$\{1,\ldots,13\}$, the witness counts sum to $4{,}013$,
with minimum $1$ and maximum $8$.

For a separate example with $I=\{1,\ldots,6\}$, the pair
$(3,3,3,1),(3,3,3,4)$ already works. The full list is a
collection of witnesses. The exhaustive step concerns the subsets of indices.
\end{proof}

Of the $1{,}716$ choices of six degrees, $451$ have a unique
full-rank witness in the list. Each of the other choices has
between two and eight witnesses.

Apply Lemma~\ref{w32:lem:lift} to each subset. Every resulting complex
pair is realized on the torus by the surjectivity in
Section~\ref{w32:sec:small}. The first 7 coefficients suffice by
\eqref{w32:eq:six}. This completes Theorem~\ref{w32:th:optimal}.
The lifting argument makes no assertion that the counterexamples
can all be chosen in the compact torus or of finite order.

\section{Spectral bounds and two comparison arguments}

Equation~\eqref{w32:eq:six} recovers the spectrum in the weight model of
\cite{w30:Seven}. In characteristic zero we obtain a single reflection word that matches the cubes of all integral characters. For the lower bounds we use the

dimension and lifting arguments in the text and, for individual
powers, the finite certificate of Proposition~\ref{w32:prop:cert}.

In the arithmetic application we count the labeled data and examine the remaining subsets. A continuous splitting exists exactly when a scalar weight is coprime to the given available weight. The algebraic group

constructions and automorphic applications remain written proofs
with the inputs in Section~\ref{w32:sec:assumptions}.

We can strengthen two of the earlier comparisons.
\begin{enumerate}
\item For the compact comparison in \cite[Theorem 7.2]{w30:Seven},
we prove the Haar projection and trace formulas and exclude

the other analytic branch on the translate. We use
the rotation characters, a connected analytic parametrization,
the identity restriction and the two pointwise alternatives.
\item In the finite spin argument of \cite{w28:K2},
we prove the normal subgroup obstruction
and projective faithfulness for the specified block data.
In particular a nonzero block must be a quadratic line if
any two elements of 7-power order in the projective target commute.
The construction of the blocks, transport of skew forms and
geometric rotation actions from the original representations
remain separate obligations.
\end{enumerate}
We record the dependencies in the \hyperlink{kmformal}{guide to the formal proofs}.
The existence of an automorphic realization in a general
elliptic $G_2\times\SO_3$ family on split $F_4$ remains open here.
Even the optimal tests in Theorem~\ref{w32:th:optimal} compare spectra
that are already supplied.

\KMfinish
\KMstart{33}
\def\KMchap{33}\def\KMguide{kmpart8}\def\KMpart{VIII}\def\KMrunning{Projective lifting and triality}\def\KMbridge{Five Levi positions in \(E_6\) and \(E_7\) now call for projective lifts. We determine which scalar choices must agree. In rank three, triality brings us back to split \(G_2\) by relating a possible failure of lifting to the existence of a cuspidal representation.}
\def\chaptername{Chapter 33\space\textperiodcentered\space\S}
\KMarticle
\KMreset{corollary}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{remark}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother


\definecolor{KInk}{gray}{0}
\colorlet{KTeal}{KMteal}
\colorlet{KOchre}{KMrust}
\definecolor{KMuted}{gray}{0.2039}
\definecolor{KRule}{gray}{0.5451}
\colorlet{KWash}{KMmint}
\colorlet{KSand}{KMsand}
\tikzset{
  kfig/.style={x=1cm,y=1cm,font=\small,text=KInk,
    line width=.62pt,line cap=round,line join=round,>={Stealth[length=4.2pt,width=3.6pt]}},
  khead/.style={font=\sffamily\bfseries\footnotesize,text=KTeal},
  knote/.style={font=\footnotesize,text=KMuted},
  karr/.style={->,draw=KTeal,line width=.82pt},
  kaux/.style={draw=KRule,line width=.45pt}
}

\hypersetup{pdftitle={Projective lifting and triality in E6 and E7},pdfauthor={Komorebi P.},pdfsubject={Type A Levi subgroups and conditional weak realization}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\A}{\mathbb A}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\Ad}{\mathrm{Ad}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\ext}{\mathop{\bigwedge}\nolimits}
\setlength{\emergencystretch}{1em}
\newcommand{\PU}{\mathrm{PU}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\PSO}{\mathrm{PSO}}
\newcommand{\PO}{\mathrm{PO}}
\newcommand{\PSp}{\mathrm{PSp}}
\newcommand{\Std}{\mathrm{Std}}
\newcommand{\der}{\mathrm{der}}
\newcommand{\Sat}{\operatorname{Sat}}
\newcommand{\GSO}{\mathrm{GSO}}
\newcommand{\PGSO}{\mathrm{PGSO}}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother

\KMbegin

\hypertarget{work33}{}\label{work33}\pdfbookmark[1]{33. Projective lifting and triality in E6 and E7 — The 5 remaining type A Levi positions}{workmark33}

\title[Projective lifting and triality in $E_6$ and $E_7$]{Projective lifting and triality in $E_6$ and $E_7$\\[6pt]
\small The 5 remaining type $A$ Levi positions\\[2pt]
\small $A_2+A_2$, $A_2+A_2+A_1$ and $A_5$ in $E_6$\\
\small $A_5$ and $A_5+A_1$ in $E_7$}
\author{Komorebi P.}
\date{December 30, 2026}
\maketitle
\begin{abstract}
We study weak automorphic realization of bounded Levi parameters
for split simply connected $E_6$ and $E_7$. Assuming a common global
parameter group and a general linear correspondence, we reduce
the remaining connected-image lifting problem to 5 tests on 4
compact groups. Each test is equivalent to weak realization on
a smaller special linear group. For a dense homomorphism into
$\PU(3)$ we use twisted endoscopy for triality to prove a conditional
dichotomy. Failure to lift to $U(3)$ is equivalent to the existence
of a cusp on split $G_2$ whose standard classes, augmented by the
trivial character, agree with the prescribed adjoint classes.
Such a cusp would have a simple zero at $1$ of its partial
standard $L$-function. Over a totally imaginary field, a single
local obstruction to this alternative suffices to produce a lift.
\end{abstract}

\setlength{\abovedisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt minus 1pt}
\section{Introduction}

Let $F$ be a number field and $G$ a split simply connected group
of type $E_6$, $E_7$ or $E_8$. Given a standard Levi $M$ of $G$,
put $L=\widehat M(\C)$. Suppose we are given a continuous
homomorphism $r:K_F\to L$ with relatively compact image, where
$K_F$ is the common parameter group specified below. We seek
one automorphic representation of $G(\A_F)$ with the prescribed
Satake class at every finite place outside one finite set. The
class is obtained by evaluating $r$ at a good Frobenius class
and composing with the dual Levi inclusion. We call this
\emph{weak realization}. We allow automorphic subquotients of
normalized parabolic induction. Constructing $r$ from an arbitrary
automorphic source is a separate problem.

For Levis whose derived diagram is a union of $A$-chains, a natural
strategy is to lift $r$ through a product of general linear groups
and tori. Each linear coordinate then has an automorphic realization
under our hypotheses. The obstruction is central. In the outstanding
cases a single projective coordinate detects it, even when the
derived diagram has several components.

\subsection{Standing hypotheses}
We retain the following inputs from \cite[\S2]{w29:Lift}.
\begin{enumerate}
\item The topological group $K_F$ has good Frobenius classes
$\mathrm{Fr}_v$. Its continuous finite-dimensional unitary
representations correspond bijectively, up to equivalence, to
unitary isobaric systems on general linear groups over $F$.
Irreducibles correspond to unitary cuspidal representations.
We assume compatibility with good classes, sums, tensors,
duals, determinants and characters, together with Ramanujan and
uniqueness from almost all good classes.
\item We use the pole test for bounded modules. The order of the
pole at $1$ of the partial standard product equals the dimension
of the invariant subspace. This follows in the dictionary from
the simple pole of the trivial character and standard nonvanishing
for the other cuspidal summands. We apply the test also to
symmetric squares via their good Euler factors.
\item We use cuspidal support, restriction and extension for the
central morphisms specified below, and generic classical descent.
The converse in Section~\ref{w33:sec:converse} uses cuspidal support
with real norm exponents. Section~\ref{w33:sec:triality} specifies the
additional endoscopic inputs for the second theorem.
\end{enumerate}
The general linear correspondence here is a hypothesis. In
particular, existence of isolated linear transfers would not by
itself give the common group or its tensor operations.

\subsection{The five positions}
Counting subsets of labeled simple roots, including the empty
subset, the construction in \cite{w29:Lift} covers all bounded inputs in
$57$ of $60$ type $A$ positions for $E_6$, $118$ of $120$ for $E_7$,
and all $240$ for $E_8$. We recall the calculation in
Section~\ref{w33:sec:obstruction}. We number the chain $1,3,4,5,6,7,8$
up to the rank, with $2$ attached to $4$. The remaining positions
are as follows. The column $n$ gives the dimension of the detecting
coordinate and $p$ the order of the derived kernel.
\begin{center}
\begin{tabular}{@{}cllrr@{}}
\toprule
Target & Retained nodes & Derived type & $n$ & $p$\\
\midrule
$E_6$ & $1,3,5,6$ & $A_2+A_2$ &3&3\\
$E_6$ & $1,2,3,5,6$ & $A_2+A_2+A_1$ &3&3\\
$E_6$ & $1,3,4,5,6$ & $A_5$ &6&3\\
$E_7$ & $2,4,5,6,7$ & $A_5$ &6&2\\
$E_7$ & $1,2,4,5,6,7$ & $A_5+A_1$ &6&2\\
\bottomrule
\end{tabular}
\end{center}

Write $c:K_F\to\PU(n)$ for the compact form of the adjoint
coordinate on the indicated $A_{n-1}$ chain, using either $A_2$
in the first two rows. Set
\[
 E_c=\{(x,u)\in K_F\times U(n):[u]=c(x)\}.
\]
We say that $E_c$ admits \emph{weight $m$} if it has a continuous
circle-valued character taking $(1,zI)$ to $z^m$. A \emph{lift}
of $c$ is a continuous homomorphism $K_F\to U(n)$ projecting to
$c$. The center of $U(n)$ is the circle of scalar matrices.

\begin{theorem}\label{w33:th:main}
Fix $F$ and the standing hypotheses. The following conditions
are equivalent.
\begin{enumerate}
\item In each of the 5 positions, every bounded parameter $r$ for
which the detecting coordinate has connected image closure admits
a bounded lift through the central extension
\eqref{w33:eq:extension} below.
\item In each row of the following table, every continuous
homomorphism $c:K_F\to\PU(n)$ with the indicated image closure up
to conjugacy and the indicated weight on $E_c$ lifts to $U(n)$.
\end{enumerate}
\begin{center}
\begin{tabular}{@{}cllc@{}}
\toprule
Target & Closure & Action & Required weight\\
\midrule
$E_6$ & $\PU(3)$ & defining projective & automatic $3$\\
$E_6$ & $\PU(6)$ & defining projective & $3$\\
$E_7$ & $\PU(6)$ & defining projective & $2$\\
$E_7$ & $\PSp(3)$ & symplectic on $\C^6$ & automatic $2$\\
$E_7$ & $\PSO(6)$ & orthogonal on $\C^6$ & automatic $2$\\
\bottomrule
\end{tabular}
\end{center}
Here $\Sp(3)$ is the compact symplectic group on $\C^6$.
For every $c$ in the table, lifting is equivalent to weak
realization of its classes on split $\SL_n$. A bounded lift in
the first condition gives weak realization on $G$.
\end{theorem}

Every admissible $c$ in the table occurs as a detecting coordinate.
This statement does not require the existence of a dense homomorphism
from $K_F$ in every row. Nor do we assert independence of the tests.
Failure to lift a given parameter would not by itself preclude
weak realization of its classes on $G$. Under the present
hypotheses our uniform count for arbitrary bounded parameters
is $415$ of $420$. On the marked tower the lifting result of
\hyperlink{work37}{Chapter~37}, Proposition~\ref{w37:markedlift},
also treats these five positions.

For an unramified representation $\pi_v$ let $\Sat(\pi_v)$ denote
its semisimple Satake class in the appropriate dual group.

\begin{theorem}\label{w33:th:three}
Assume also the inputs of Section~\ref{w33:sec:triality}. For a
continuous homomorphism $c:K_F\to\PU(3)$ with dense image,
let $\Pi$ be the unitary $\GL_8$ cusp attached to $D=\Ad c$
on trace-zero matrices. Exactly one of the following holds.
\begin{enumerate}
\item The homomorphism $c$ lifts to $U(3)$.
\item There exists a cuspidal automorphic representation $\tau$
of split $G_2$ such that, as $\GL_8$ classes,
\begin{equation}\label{w33:eq:good}
            \Sat(\Pi_v)=1\oplus\Std_7(\Sat(\tau_v))
\end{equation}
outside one finite set. In this case $L^S(s,\tau,\Std_7)$ has a
simple zero at $1$ for all sufficiently large finite sets $S$.
\end{enumerate}
If $F$ has no real places, the absence of a trivial summand in
the full local parameter of $\Pi$ at even one place suffices for
the first alternative.
\end{theorem}

The key distinction is between a lift of the prescribed
homomorphism and a match of individual unramified classes. We
first prove that the central kernel is detected by one projective
coordinate. We then recover a single conjugation from local
comparisons, classify the connected images and treat the dense
$\PU(3)$ case by triality.

\section{The central obstruction and the count}\label{w33:sec:obstruction}

We include the reductions from \cite[\S\S2--4]{w29:Lift} to make the
arithmetic inputs and the scope of the count explicit.

\subsection{Lifting a projective representation of dimension 2}
\begin{lemma}\label{w33:lem:plane}
Under these hypotheses every continuous bounded homomorphism
$c:K_F\to\PGL_2(\C)$ has a continuous bounded lift to $\GL_2(\C)$.
\end{lemma}

\begin{proof}
We use $\PGL_2\simeq\SO_3$ by the adjoint action on trace-zero
matrices. Conjugate the compact closure into the compact rotation
group. Let $D$ be the resulting complex three-space.
Figure~\ref{w33:fig:adjoint-plane} gives the torus calculation that
recovers the projective class from this action.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[kfig]
\node[khead] at (1.5,3.52) {Conjugation weights};
\node[khead] at (7.33,3.52) {Trace-zero directions};
\foreach \i/\j/\c/\w in {0/0/KWash/1,1/0/KSand/{a/b},0/1/KSand/{b/a},1/1/KWash/1}{
 \draw[fill=\c,draw=KInk] (1.45*\i,3.07-1.03*\j) rectangle ++(1.45,-1.03);
 \node at (1.45*\i+.725,2.555-1.03*\j) {$\w$};
}
\node[knote] at (1.45,.52) {slot $(i,j)$ for $E_{ij}$};
\draw[kaux] (3.72,.22)--(3.72,3.68);
\foreach \x/\c/\l/\w in {5.13/KSand/{E_{21}}/{b/a},7.41/KWash/{E_{11}-E_{22}}/1,9.69/KSand/{E_{12}}/{a/b}}{
 \node[font=\footnotesize] at (\x,2.65) {$\l$};
 \draw[karr] (\x,2.34)--(\x,1.83);
 \node[fill=\c,minimum width=1.4cm,inner sep=3.5pt] at (\x,1.48) {$\w$};
}
\node[knote] at (7.41,.52) {The scalar line $\C(E_{11}+E_{22})$ drops out.};
\end{tikzpicture}
\caption{Conjugating a matrix by $\operatorname{diag}(a,b)$
multiplies its $ij$ entry by the row eigenvalue divided by the
column eigenvalue. Passing to trace zero leaves the ratio $a/b$
up to inversion, exactly the ambiguity from interchanging the
two eigenlines.}
\label{w33:fig:adjoint-plane}
\end{figure}

If $D$ has a nonzero fixed vector, it has a nonzero fixed real vector. The image lies
in a rotation torus, and the diagonal section of
$\GL_2\to\PGL_2$ on that torus gives a lift.

Otherwise we have
\[
  \ext^2D\simeq D,\qquad
  (\ext^2D)^{K_F}=D^{K_F}=0.
\]
Consequently $D$ is a sum of distinct irreducible orthogonal
modules. Indeed a dual pair supplies an invariant alternating
tensor, as does an alternating constituent or a repeated
orthogonal constituent. The corresponding distinct cusps are
self-dual of orthogonal type by the pole test on their symmetric
squares, and their central characters multiply to 1. With all
Arthur lengths equal to 1 they give a generic discrete parameter
for $\Sp_2=\SL_2$.

By generic descent, as in the proof of \cite[Theorem 3.3]{w29:JL},
there is a cuspidal representation $\sigma$ of $\SL_2(\A_F)$
with this standard transfer. Apply the converse direction of
\cite[Theorem 1.1.1]{w30:LS} to $\SL_2\hookrightarrow\GL_2$.
The map is injective and the derived groups agree. There exists a
cuspidal $\pi$ of $\GL_2(\A_F)$ whose restriction contains
$\sigma$. Normalize its central character to be unitary by a real
norm twist if necessary. This leaves the restriction unchanged.

At common unramified places the adjoint classes of $\pi$ are those
of $D$. Indeed restriction of a normalized unramified principal
series to $\SL_2$ is the normalized principal series of the
restricted torus character. This follows from the Borel times
$\SL_2$ decomposition and equality of the moduli. The spherical
subquotient is unique. Thus on the dual side only the scalar is
lost.

Let $U$ be the plane corresponding to $\pi$. By the dictionary
and almost-everywhere uniqueness $\Ad^0 U\simeq D$ as
representations of $K_F$, where $\Ad^0$ denotes the action on
trace-zero endomorphisms. The intertwiner can be chosen orthogonal
by rescaling it on the distinct constituents to match their
nondegenerate forms. Multiplication by $-I_3$ corrects the
orientation if needed. Conjugating $U$ by a lift of the resulting
projective conjugator gives the specified $c$ exactly.
\end{proof}

\subsection{Detecting one central quotient}
For a type $A$ Levi $M$ in a simply connected group, the
derived subgroup of $M$ is simply connected. We embed $M$ into a product $P$ of general
linear groups and split tori, with identical derived subgroup and
split torus quotient. To do so, extend the defining representation
on each simple factor by a central character agreeing on the
finite intersection with the connected center. Such a character
exists by restriction from a split torus. Include a basis of
characters of the abelianization to get a faithful map. On the
dual side one obtains
\begin{equation}\label{w33:eq:extension}
 1\longrightarrow T_0\longrightarrow\widehat P
       \stackrel{q}{\longrightarrow} L\longrightarrow 1
\end{equation}
with central torus kernel. Set $S_0=\widehat P_{\der}=\prod_i\SL_{n_i}$
and $D_0=\ker(S_0\to L_{\der})$.

\begin{lemma}\label{w33:lem:one}
Assume $D_0$ has prime order $p$ and its projection to the $j$th
factor is nontrivial. Write $n=n_j$ and let
$\beta:L\to\PGL_n$ be that adjoint coordinate. A bounded lift
of $r$ through $q$ exists exactly when $\beta r$ lifts continuously
to $\GL_n$.
\end{lemma}

\begin{proof}
Projection from $\widehat P$ proves necessity. For sufficiency form
the pullback
\[
 R=L\times_{\PGL_n}\GL_n
   =\{(\ell,u):\beta(\ell)=[u]\}.
\]
This is a connected reductive group, a central torus extension
of $L$. Its derived group is $S_0$ via
\[
  s\longmapsto(q(s),s_j),\qquad
  \ker(s\mapsto(q(s),s_j))=\{s\in D_0:s_j=1\}=\{1\}.
\]
The kernel is trivial by detection of $D_0$, and the semisimple
image maps onto $L_{\der}$. The derived
group of $R$ has the same dimension, since its central kernel
over $L_{\der}$ is finite.

\smallskip
\noindent\emph{The algebraic section.}
The map $R\to L$ lifts algebraically through \eqref{w33:eq:extension}.
To see this, pull the extension back to $R$. The derived isogeny
splits because $R_{\der}$ is simply connected. The resulting
section on a derived maximal torus extends to a compatible full
maximal torus by lifting a complementary cocharacter basis.
The torus section acts on the lifted derived subgroup by the
required conjugation since the derived map is an isomorphism.
The two sections agree on the intersection, so multiplication
gives the section on $R$.

\smallskip
\noindent\emph{Boundedness.}
Conjugate the closure of the projective image into $\PU(n)$, using
the compactness of its inverse image in $\SL_n$. Each matrix $U(x)$
of a linear lift is then a scalar times a unitary matrix. The
normalization
\[
       U(x)\longmapsto |\det U(x)|^{-1/n}U(x)
\]
is unitary and preserves multiplication. Undoing the fixed conjugation preserves boundedness.
Combine with $r$ to obtain a bounded map into $R$, and apply the
algebraic lift.
\end{proof}

When $D_0=1$ the section argument applies directly to $L$.
Given any bounded lift to $\widehat P$, decompose its linear
coordinates into irreducibles. The resulting block Levi $P_0$
has a unitary cuspidal realization by the dictionary. Arrange
compatible standard Levis so that
\[
              M_0=P_0\cap M,\qquad (M_0)_{\mathrm{der}}=(P_0)_{\mathrm{der}}.
\]
By the forward direction of
\cite[Theorem 1.1.1]{w30:LS} the restriction contains an automorphic
cuspidal constituent on $M_0$.

The Borel argument used in
Lemma~\ref{w33:lem:plane} applies here as well. The split torus
quotient is covered on local points by the Borel because its
maximal torus map has connected split kernel. The unipotent
radicals agree. Thus at common spherical places the class is
the projection under $q$. Normalized induction gives weak
realization on $G$.

\subsection{Counting labeled positions}
A subset is of type $A$ exactly
when it omits at least one of $2,3,4,5$. The obstruction to simple
connectedness of $L_{\der}$ is the failure of the retained simple
coroots to span a saturated sublattice. In the adjoint dual group the cocharacter lattice has a basis of fundamental coweights. The columns of the Cartan matrix give the simple coroots in this basis. If $C$ is the
Cartan matrix and $p=3,2,1$ in ranks $6,7,8$, then $\det C=p$ and $pC^{-1}$ is integral. For $E_8$ this
already gives saturation for every subset of columns. In the first two ranks its reduction modulo $p$ is
$vv^{\rm t}$ with
\[
 v_6=(1,0,-1,0,1,-1),\qquad
 v_7=(0,1,0,0,1,0,1).
\]
In these two ranks, if $Cx$ is integral for a rational vector $x$, then $px$ is
integral and is a multiple of $v$ modulo $p$. Conversely $v/p$
generates $C^{-1}\Z^\ell/\Z^\ell$ in rank $\ell$, since $Cv\equiv0\bmod p$. Restricting
the support to retained nodes proves that the obstruction is
present precisely when the support of $v$ is retained. In that
case $D_0$ has order $p$. A chain detects it exactly when the
restriction of $v/p$ to that chain is nonintegral. This follows by
taking the direct sum of the coroot lattices of the chains.

\begin{center}
\begin{tabular}{@{}cllrr@{}}
\toprule
Group & Required nodes & Optional nodes & Count & Detecting $n$\\
\midrule
$E_6$ & $1,3,5,6$   & $2$ & 2 & 3\\
$E_6$ & $1,3,4,5,6$ & none & 1 & 6\\
$E_7$ & $2,5,7$     & $1,3,6$ & 8 & 2\\
$E_7$ & $2,4,5,7$   & $1$ & 2 & 2\\
$E_7$ & $2,4,5,6,7$ & $1$ & 2 & 6\\
\bottomrule
\end{tabular}
\end{center}
Nodes not listed in a row are omitted. In the third row node 2
is isolated and in the fourth node 7 is isolated. Each gives the
required $A_1$ projection. The labels count all exceptional type
$A$ positions, including those with an extra disconnected node.

In rank $\ell$ there are $2^\ell-2^{\ell-4}$ type $A$ subsets.
The calculation gives $57$, $108$ and $240$ positions with
trivial $D_0$. Lemmas~\ref{w33:lem:plane} and \ref{w33:lem:one} add
$8+2=10$ positions in $E_7$. The remaining 5 positions are
precisely those listed in the introduction.

In Figure~\ref{w33:fig:residual}, either $A_2$ in the first diagram
detects the kernel. In the other two diagrams the support of $v$
lies on a single $A_5$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[kfig,
  base/.style={circle,minimum size=13.8pt,inner sep=0pt,font=\footnotesize},
  supp/.style={base,fill=KTeal,text=white},
  link/.style={base,fill=white,draw=KInk},
  extra/.style={rectangle,minimum size=13pt,inner sep=0pt,
     font=\footnotesize,draw=KOchre,text=KOchre,fill=KSand},
  omit/.style={base,fill=white,text=KMuted},
  absent/.style={kaux,densely dashed},
  active/.style={line width=1.15pt,draw=KInk}]
\foreach \dx/\target/\dimn in {0/6/3,3.97/6/6,8.1/7/6}{
  \node[khead] at (\dx,1.52) {$E_{\target}$\quad $n=\dimn$};
}
\begin{scope}
  \draw[absent] (-.71,0)--(.71,0) (0,0)--(0,.79);
  \draw[active] (-1.42,0)--(-.71,0) (.71,0)--(1.42,0);
  \node[extra] at (0,.79) {2};
  \node[omit] at (0,0) {4};
  \foreach \x/\i in {-1.42/1,-.71/3,.71/5,1.42/6}
    \node[supp] at (\x,0) {\i};
  \node[knote] at (0,-.58) {2 positions};
\end{scope}
\begin{scope}[xshift=3.97cm]
  \draw[absent] (0,0)--(0,.79);
  \draw[active] (-1.42,0)--(1.42,0);
  \node[omit] at (0,.79) {2};
  \node[link] at (0,0) {4};
  \foreach \x/\i in {-1.42/1,-.71/3,.71/5,1.42/6}
    \node[supp] at (\x,0) {\i};
  \node[knote] at (0,-.58) {1 position};
\end{scope}
\begin{scope}[xshift=8.1cm]
  \draw[absent] (-1.7,0)--(-.34,0);
  \draw[active] (-.34,.79)--(-.34,0)--(1.7,0);
  \node[extra] at (-1.7,0) {1};
  \node[omit] at (-1.02,0) {3};
  \node[link] at (-.34,0) {4};
  \node[link] at (1.02,0) {6};
  \node[supp] at (-.34,.79) {2};
  \node[supp] at (.34,0) {5};
  \node[supp] at (1.7,0) {7};
  \node[knote] at (0,-.58) {2 positions};
\end{scope}
\draw[kaux] (-1.63,-.99)--(9.93,-.99);
\node[supp,minimum size=9pt] at (-1.41,-1.42) {};
\node[knote,anchor=west] at (-1.19,-1.42) {support of $v$};
\node[link,minimum size=9pt] at (1.64,-1.42) {};
\node[knote,anchor=west] at (1.86,-1.42) {retained, $v_i=0$};
\node[extra,minimum size=9pt] at (4.98,-1.42) {};
\node[knote,anchor=west] at (5.2,-1.42) {optional $A_1$};
\draw[absent] (7.61,-1.42)--(8.11,-1.42);
\node[knote,anchor=west] at (8.16,-1.42) {cut edge};
\end{tikzpicture}
\caption{The 5 residual positions. We omit unframed nodes
and may keep or omit each square. A chain detects the kernel
exactly when it contains a filled circle.}
\label{w33:fig:residual}
\end{figure}

\subsection{Scalar weights}
In the 5 positions, let $c$ be the chosen coordinate. In
$R=L\times_{\PGL_n}\GL_n$ the scalar kernel meets the derived
group in $\mu_p$. The image of that kernel in $R/R_{\der}$ is a
torus on which $z\mapsto z^p$ is well defined. Extend this
character to the ambient torus, restrict it along
$(x,u)\mapsto(r(x),u)$ in compact coordinates, and take the
unitary part. This supplies weight $p$ on $E_c$.

A lift exists exactly when weight $1$ exists. Divide the tautological
matrix by such a character to descend, or take the ratio to an existing
lift. Continuity follows from local sections for $U(n)\to\PU(n)$.
Weights form an additive subgroup of $\Z$. We use three consequences.
\begin{enumerate}
\item An invariant $d$-plane gives weight $d$ by determinant.
A lift of its projective action gives weight $1$ by a scalar ratio.
\item If $f:E_c\to E_b$ is a continuous homomorphism taking $z$ to
$z^m$ on scalars, a lift of $b$ gives weight $m$ on $E_c$.
For $m$ prime to $p$ this suffices by B\'ezout.
\item Suppose the restriction of $c$ to an open subgroup of finite index
$d$ lifts. Let $H$ be its inverse image in $E_c$ and $\chi$ the
resulting weight-one character of $H$. For coset representatives
$t_x$, $x\in E_c/H$, the product
\[
             g\longmapsto\prod_x\chi(t_{gx}^{-1}gt_x)
\]
is a continuous character of weight $d$. Indeed multiplication
permutes the factors, and each coset map is locally constant.
No normality is needed.
\end{enumerate}

\begin{lemma}\label{w33:lem:two}
Suppose the projective action lifts on an open subgroup of index
$2$. Then it lifts over $K_F$, even if $p=2$.
\end{lemma}
\begin{proof}
Let $H$ be the inverse image of the index-$2$ subgroup in $E_c$.
Induce the weight-one character of $H$ to $E_c$. This gives a
continuous unitary plane on which central scalars act tautologically.
Its projectivization descends to $K_F$. By Lemma~\ref{w33:lem:plane} and unitary normalization this
projective representation lifts to $U(2)$. The ratio of the
induced representation to this lift gives weight $1$ on $E_c$.
\end{proof}

For example, a six-space on which two complementary three-planes
are permuted has a lift for $p=2$. One can also take the direct sum
of their determinant lines. Its scalar weight is $3$ and its
projective action lifts by the same rank-one theorem.

\section{A converse on the smaller group}\label{w33:sec:converse}

\begin{proposition}\label{w33:prop:reverse}
For $n\ge 2$, suppose $c:K_F\to\PU(n)$ has connected image
closure. Under the dictionary and the restriction, extension and
cuspidal support hypotheses, $c$ lifts if and only if its good
classes are weakly realized on split $\SL_n$.
\end{proposition}
\begin{proof}
One direction is the general linear construction above.
Conversely, take cuspidal support of a realization on $\SL_n$.
Its Levi is the kernel of the product of determinants on
$P_0=\prod_i\GL_{d_i}$ with $\sum d_i=n$.
Extend the unitary cuspidal part to $P_0$ by
\cite[Theorem 1.1.1]{w30:LS}. Its central character can be made
unitary by twisting on the torus quotient. Real exponents on the
Levi extend to $P_0$, since the block determinants have only the
one product relation. Thus the good classes are the projectivization
of a union of general linear blocks with real exponents $s_i$.
This uses restriction of unramified principal series, as the Borel
maps onto the determinant quotient and the unipotent radicals
coincide.

By Ramanujan every entry of the $i$th block has absolute
value $q_v^{-s_i}$. Bounded projective classes require all these
absolute values to coincide. For eigenvalues $\lambda_i,\lambda_j$
from blocks $i,j$ this says
\[
    1=\left|\frac{\lambda_i}{\lambda_j}\right|
      =q_v^{s_j-s_i}
    \quad\Longrightarrow\quad s_i=s_j .
\]
Remove the common twist. The dictionary
gives a unitary representation $U$ with $[U_v]$ conjugate to $c_v$
at almost all places.

\smallskip
\noindent\emph{From good places to the joint image.}
We explain why the good classes suffice. Take the joint compact
closure $J$ of $c$ and $[U]$. The two projections have conjugate
values on every element of $J$. Indeed, fix an irreducible unitary representation of $\PU(n)$
and compose it with both projections. On $K_F$ these two modules
have matching good classes, hence are equivalent by the dictionary.
Their characters therefore agree on $J$ by density. This argument
applies to each representation separately.
Continuity and separation of conjugacy classes give the assertion.
In particular the two projections have identical kernels, so both
are faithful on $J$ and $J$ is connected.

\smallskip
\noindent\emph{From pointwise conjugacy to one conjugator.}
Pull the two projections back along the universal covering group
of $J$ and lift them to $\SU(n)$. This is possible since the new
source is simply connected, and uniqueness at the identity gives
homomorphisms. Write $t_1,t_2$ for their traces. They differ
pointwise by an $n$th root of unity. If $t_1=\xi t_2$ with
$\xi^n=1$ and $\xi\ne1$, then
\[
   2n\sin(\pi/n)\le |n-\xi n|
      \le |n-t_1|+|t_2-n|.
\]
Near the identity both traces are close to $n$, so the inequality
is impossible. Figure~\ref{w33:fig:trace-discs} depicts the separation.
Real analyticity extends the equality to the connected cover.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[kfig]
\begin{scope}[shift={(2.35,2.12)}]
 \draw[kaux,dashed] (0,0) circle[radius=1.35cm];
 \foreach \a in {60,120,...,300}{
  \draw[draw=KRule,fill=KSand] (\a:1.35) circle[radius=.57cm];
  \fill[KOchre] (\a:1.35) circle (1.5pt);
 }
 \draw[draw=KTeal,fill=KWash,line width=.85pt] (0:1.35) circle[radius=.57cm];
 \fill[KTeal] (0:1.35) circle (1.5pt);
 \draw[kaux] (60:1.35)--(0,0)--(1.35,0);
 \draw[draw=KInk,line width=.9pt] (60:1.35)--(1.35,0);
 \node[knote] at (.58,1.47) {$6\xi$};
 \node[knote] at (1.64,0) {$6$};
 \draw[draw=KInk] (.36,0) arc[start angle=0,end angle=60,radius=.36];
 \node[knote] at (.59,.34) {$60^\circ$};
\end{scope}
\draw[kaux] (4.8,.38)--(4.8,3.86);
\node[khead] at (8,3.56) {Distinct phases for $n=6$};
\node at (8,2.86) {$\xi=e^{\pi i/3},\qquad |6-6\xi|=6$};
\draw[draw=KTeal,fill=KWash] (5.64,2.09) circle[radius=.135cm];
\node[anchor=west,knote] at (5.98,2.09) {$t_1,\ t_2$ lie near $6$.};
\draw[draw=KRule,fill=KSand] (5.64,1.43) circle[radius=.135cm];
\node[anchor=west,knote] at (5.98,1.43) {$\xi^j t_2$ lies near $6\xi^j$ for $1\le j<6$.};
\node at (8,.65) {$t_1=\xi^j t_2\ \Longrightarrow\ j\equiv0\pmod6$};
\end{tikzpicture}
\caption{At the identity both traces equal $6$. A common disc
of radius less than $3$ about $6$ misses all its other rotations
by sixth roots of unity. The solid chord joins adjacent centers.}
\label{w33:fig:trace-discs}
\end{figure}
Apply compact character theory on the closure of the joint linear
image in $\SU(n)^2$. One unitary conjugation intertwines the lifts,
and projecting gives one conjugation already on $J$. Conjugating
$U$ now lifts the prescribed $c$.
\end{proof}

Connectedness enters at the analytic continuation step. For a
disconnected image the same proof gives a lift over the inverse
image of the identity component. Descent then needs a further
argument such as Lemma~\ref{w33:lem:two} or Proposition~\ref{w33:prop:sylow}
with its field compatibilities.

\section{Small projective images}\label{w33:sec:small}

Let $H=\overline{c(K_F)}$. Irreducibility means irreducibility of the natural action of
the inverse image in $U(n)$. A reducible three-space has a line
after taking an orthogonal complement if necessary.

For a reducible action with $n=6$, let $d$ be the dimension of a
smallest irreducible block. Then $d\le3$. Taking the determinant
on that block supplies weight $d$. Hence
\[
       \gcd(d,p)=1\quad\Longrightarrow\quad
                  \text{weight }1\text{ is available}.
\]
For $p=2$ this settles $d=1,3$, and rank-one lifting handles $d=2$.
For $p=3$ only $3+3$ requires attention. The action on either three-plane tests the
obstruction exactly, since restriction induces a map of scalar
extensions of weight $1$, and a lift preserves the planes. When $H$ is connected,
the induced projective image on each plane also has connected
closure.
The reduction to the two three-planes also applies when $H$ is disconnected.

\begin{lemma}\label{w33:lem:list}
If $H^\circ$ acts irreducibly, its possible actions up to
projectivization and duality are
\begin{align*}
 n=3:\quad &\SU(3),\quad \Sym^2\SU(2),\\
 n=6:\quad &\SU(6),\quad \Sp(3),\quad
       \ext^2\SU(4),\quad \Sym^2\SU(3),\quad \Sym^5\SU(2),\\
 &\SU(2)\otimes\SU(3),\quad
       \SU(2)\otimes\Sym^2\SU(2).
\end{align*}
One has $H=H^\circ$ except possibly for the exterior square,
where $H$ may also be $\PO(6)$.
\end{lemma}

\begin{proof}
The inverse image of $H^\circ$ in $U(n)$ is connected because
the kernel is a circle and the projection is a compact group
quotient. Its center is the scalar circle by Schur's lemma. Its simply connected derived cover acts
by a tensor product of nontrivial irreducibles, one per simple
factor. Each simple Lie algebra embeds in $\mathfrak{sl}_6$,
so its dimension is at most $35$. The classification of simple
Lie algebras and Weyl's formula give the following short calculation.
The last column lists all weights of dimension $6$ up to duality.
The $G_2$ convention puts the short root first.
\begin{center}
\begin{tabular}{@{}cll@{}}
\toprule
Type & Fundamental dimensions & Dimension $6$\\
\midrule
$A_1$ & $2$ & $5\omega_1$\\
$A_2$ & $3,3$ & $2\omega_1$\\
$A_3$ & $4,6,4$ & $\omega_2$\\
$A_4$ & $5,10,10,5$ & \\
$A_5$ & $6,15,20,15,6$ & $\omega_1$\\
$B_2$ & $5,4$ &\\
$B_3$ & $7,21,8$ &\\
$C_3$ & $6,14,14$ & $\omega_1$\\
$D_4$ & $8,28,8,8$ &\\
$G_2$ & $7,14$ &\\
\bottomrule
\end{tabular}
\end{center}

For labels $(a_i)$, write a positive coroot as
$\beta^\vee=\sum_i b_i\alpha_i^\vee$. Weyl's formula and the
bound from its simple coroot factors read
\[
 \dim W_{(a_i)}
   =\prod_{\beta^\vee>0}\frac{\sum_i b_i(a_i+1)}{\sum_i b_i},
 \qquad \prod_i(a_i+1)\le \dim W_{(a_i)}\le 6.
\]
With one nonzero label there are $5$ choices at each node.
With two the possible pairs are $(1,1),(1,2),(2,1)$.
Three would give at least $8$. Hence for rank $r$ we test
$N_r=5r+3\binom r2$ nonzero tuples. Grouping the table by rank gives
\[
 N_1+3N_2+3N_3+2N_4+N_5=5+39+72+76+55=247.
\]

Alternatively monotonicity immediately eliminates every label
supported at a node of dimension $>6$. For $A_2$ the first mixed
weight has dimension $8$. For $A_3$ the second symmetric power
has dimension $10$ and the first and last nodes together give $15$.
For $A_4$ the analogous dimensions are $15$ and $24$.
In $B_2$ doubling either fundamental weight gives at least $10$
and the mixed weight gives $16$. A weight already of dimension $6$
increases strictly under any label increase. This also gives the
two- and three-dimensional factors. The only tensor possibility
is $2\cdot3$.

An element normalizing the connected projective group induces an
automorphism of its simply connected semisimple cover. The
representation pulled back by that automorphism must be equivalent
to the original one, since any scalar discrepancy is a character
of a connected semisimple group. The projective centralizer is
trivial by the same argument and Schur's lemma.

No diagram
automorphism survives except for $A_3$ acting on its middle
fundamental weight. In the tensor case even the two $A_1$ factors
act with different dimensions. Finally $\ext^2\SU(4)$ preserves
the symmetric wedge pairing and is the full compact $\SO(6)$
by dimension, in a suitable basis. A reflection realizes the
outer action, giving exactly the stated normalizer.
\end{proof}

\begin{proof}[Sufficiency in Theorem~\ref{w33:th:main}]
The three-dimensional image $\Sym^2\SU(2)$ admits the ordinary rotation
representation on its projective image, so only $\PU(3)$ remains.
For a projective $\SU(2)$ action of symmetric degree $5$, apply
rank-one lifting before taking the symmetric power.

For a tensor product write the projective action as $a\otimes b$.
The factors are actual projective homomorphisms since
$\PU(2)\times\PU(3)\to\PU(6)$ is injective. Lift $a$ to $A$.
Each $u$ in the fiber of $c(x)$ now has a unique expression
$A(x)\otimes B$ with $[B]=b(x)$. This identifies $E_c$ with $E_b$
over $K_F$ preserving scalars. For $p=2$ take the determinant of
$B$ to obtain weight $3$. For $p=3$ use the three-dimensional test.

For $c=\Sym^2 b$ with $b$ projective of dimension $3$, the map
$E_b\to E_c$ has scalar degree $2$ and is onto, with kernel
$\mu_2$. The square of the three-dimensional determinant
descends to weight $3$ on $E_c$. This proves the $p=2$ case.
For $p=3$ the lifting problems for $b$ and $c$ are equivalent,
by taking the symmetric square in one direction and pulling back
weight $1$ in the other, then combining weights $2$ and $3$.

The symplectic and orthogonal groups preserve the line of a
bilinear form. Its multiplier gives weight $2$, which settles
$p=3$. This includes the full orthogonal normalizer. The remaining
connected actions are exactly those in the table.
\end{proof}

\subsection{Why all five tests occur}

\begin{lemma}\label{w33:lem:realize}
For a six-dimensional row with prime $p$, every $c:K_F\to\PU(6)$
admitting weight $p$ occurs as the detecting coordinate of a bounded
Levi parameter. In either row with $n=3$ every $c:K_F\to\PU(3)$
occurs.
\end{lemma}
\begin{proof}
In dimension $6$ the map $\rho:\SL_6\to L$ on that factor
has kernel $\mu_p$. Indeed, in the only row with an additional
factor, the restriction of $v_7$ to the optional node $1$ is zero.
Thus the entire kernel lies on the $A_5$ factor.

The center of $L$ is connected. Indeed the
ambient dual group is adjoint, so its simple roots form a basis of
the character lattice, and the retained simple roots span a
saturated summand. Hence a cocharacter $\lambda$ of $Z(L)$ can
be chosen with $\lambda(z)=\rho(zI)$ on $\mu_6$, by lifting the
exponents in each torus coordinate modulo $6$. To see the descent
along $(s,t)\mapsto ts$, observe that for $z\in\mu_6$,
\[
 \rho(zs)\lambda(z^{-1}t)
   =\rho(s)\lambda(t)\,\rho(zI)\lambda(z)^{-1}
   =\rho(s)\lambda(t).
\]
Thus $(s,t)\mapsto\rho(s)\lambda(t)$ descends to $\GL_6$ and
factors through $\GL_6/\mu_p$. It preserves the specified
projective coordinate.

Given a weight-$p$ character $\chi$, send $x$ to the class of
$w^{-1}u$ modulo $\mu_p$, where $(x,u)\in E_c$ and
$w^p=\chi(x,u)$. Choices cancel in the quotient. Local sections
and local roots give continuity, and multiplication gives a
homomorphism. Compose with the previous map.

For two $A_2$ factors, $D_0$ is the graph of an isomorphism
between their centers, since both projections detect it and the
optional node $2$ has zero coefficient in $v_6$.
Use the diagonal $\SL_3$ with the second factor either standard
or contragredient so its center maps to that graph. This gives
a section of the first projective coordinate on $\PGL_3$.
The optional $A_1$ is unused.
\end{proof}

This proves necessity in Theorem~\ref{w33:th:main}.
Proposition~\ref{w33:prop:reverse} gives the last equivalence.
The two $\PU(6)$ tests impose different weight conditions.
If both weights occur for the same $c$, that $c$ already lifts.

The distinction can be tested on compact groups. For either prime
take $J_p=\SU(6)/\mu_p$ with its projection to $\PU(6)$.
The character $([s]_p,u)\mapsto z^p$, where $u=zs$ and $s$ is
any representative in $\SU(6)$, is well defined on the scalar
extension of $J_p$. A linear lift pulled back to $\SU(6)$ would
differ from the defining action by a character, necessarily
trivial. This contradicts the action of $\mu_p$. Thus the
other prime weight is genuinely absent. This tests the group
argument alone. It supplies no counterexample over $K_F$.

Figure~\ref{w33:fig:weights} gives all weights for these examples.
Along $(s,z)\mapsto([s]_p,zs)$ on $\SU(6)\times U(1)$, a
weight-$m$ character pulls back to $z^m$. This descends exactly
when it kills $\{(\xi I,\xi^{-1}):\xi\in\mu_p\}$, i.e., when $p\mid m$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[kfig,
  root/.style={circle,draw=KMuted,fill=white,minimum size=5pt,inner sep=0pt},
  yes/.style={circle,fill=KTeal,minimum size=6.4pt,inner sep=0pt}]
\node[khead] at (1.58,1.22) {Kernel in $\mu_6$};
\node[khead] at (7.65,1.22) {Weights on the scalar extension};
\foreach \y/\p in {0/2,-2.02/3}{
  \begin{scope}[yshift=\y cm]
    \node at (-.04,0) {$J_{\p}$};
    \begin{scope}[xshift=1.58cm]
      \draw[kaux] (0,0) circle[radius=.72cm];
      \ifnum\p=2
        \draw[KTeal,line width=.95pt] (0:.72)--(180:.72);
      \else
        \draw[KTeal,fill=KWash,line width=.95pt] (0:.72)--(120:.72)--(240:.72)--cycle;
      \fi
      \foreach \j in {0,...,5}{
        \node[root] at (60*\j:.72) {};
      }
      \foreach \j in {1,...,\p}
        \node[yes] at (360*\j/\p:.72) {};
      \node[knote,anchor=west] at (.8,0) {$1$};
    \end{scope}
    \draw[<->,KMuted] (3.89,0)--(9.98,0);
    \foreach \j in {0,...,6}{
      \node[root] at ({4.46+.82*\j},0) {};
      \node[knote] at ({4.46+.82*\j},-.39) {$\j$};
      \ifnum\numexpr\j/\p*\p\relax=\j
        \node[yes] at ({4.46+.82*\j},0) {};
      \fi
    }
    \node[text=KTeal] at (10.72,0) {$\p\Z$};
  \end{scope}
}
\end{tikzpicture}
\caption{Filled points on the right mark the exponents $m$
for which $z\mapsto z^m$ kills the marked subgroup on the left.
The least common positive weight is $6$.}
\label{w33:fig:weights}
\end{figure}

\begin{corollary}
The orthogonal row for $E_7$ asks exactly whether the scalar
extension of every dense $a:K_F\to\PU(4)$ has weight $2$.
\end{corollary}
\begin{proof}
The exterior square identifies $\PU(4)$ with $\PSO(6)$.
The induced map $E_a\to E_{\ext^2a}$ has kernel $\mu_2$ on the
central circle and is onto. It is a quotient map by local sections
and local square roots. Thus weight $1$ on the target pulls back to
weight $2$, and every weight-$2$ character factors through it.
\end{proof}

\subsection{Disconnected images}
For $\PO(6)$ use Lemma~\ref{w33:lem:two} after lifting on the
orientation subgroup. If $H^\circ$ acts reducibly, there are
also cases where no field change is necessary. Decompose into
isotypic summands under its compact inverse image. For an
irreducible action of $H$ these summands are permuted transitively.
Two summands in dimension $6$ are settled for $p=2$ by
Lemma~\ref{w33:lem:two}.

If there is just one isotypic summand
with repeated irreducible factor of dimension $2$ or $3$,
the full group preserves the corresponding tensor decomposition.
Indeed it normalizes the matrix algebra spanned by the identity
component's lifts. Every automorphism of this matrix algebra is
inner, and the commutant acts on the multiplicity space. Thus the
previous tensor argument applies. The projective image on the three-dimensional factor
can now be disconnected.

\subsection{Descent from a finite extension}

The next refinement concerns the field over which the projective
action becomes linear. For this refinement only, assume compatible
open subgroups for all intermediate fields of a finite Galois
extension $F'/F$, with the usual Galois quotients. At cyclic steps
assume unitary characters correspond to Hecke characters compatibly
with conjugation and transfer. Precisely, the character
$\det\operatorname{Ind}\chi/\det\operatorname{Ind}1$ is to correspond
to restriction of the Hecke character to the smaller id\`ele
class group. These assumptions are additional whenever the given
dictionary does not provide them.

\begin{proposition}\label{w33:prop:sylow}
In the setting of Lemma~\ref{w33:lem:one}, a lift of the detecting
coordinate on $K_{F'}$ suffices for a bounded lift over $K_F$.
No solvability of $\operatorname{Gal}(F'/F)$ is required.
\end{proposition}

\begin{proof}
We first give the cyclic step. Let $H\triangleleft J$ be a step of
index $m$ with cyclic quotient, $t$ a representative of a generator,
$U$ a unitary lift on $H$, and $T$ any unitary lift at $t$.
Define a character $\chi$ of $H$ by
\[
  TU(x)T^{-1}=\chi(x)U(txt^{-1}).
\]
The matrices $T^m$ and $U(t^m)$ agree up to a scalar. Substitution
of $t^m$ and iteration of the relation give, respectively,
\[
   \chi(t^m)=1,\qquad \prod_{i=0}^{m-1}\chi(t^ixt^{-i})=1 .
\]
These are exactly the values required for the determinant ratio
above to be trivial on $t$ and on $H$, by the coset formula for
induction.

Write $C'$ for the larger id\`ele class group. Its fixed group is
the smaller id\`ele class group by Hilbert 90. For the associated Hecke character $\eta$ we therefore have
\[
  \delta_t(y)=t(y)y^{-1},\qquad \ker\delta_t=(C')^{\langle t\rangle}
       \subseteq\ker\eta .
\]
Thus $\eta$ descends to a continuous character on the image. Indeed the norm-one subgroup is compact, and a fixed
positive real factor splits the norm, so this image is compact
and the quotient topology is its subspace topology. Extension of
characters of closed subgroups of locally compact abelian groups
now supplies $\psi$ with $\chi(x)=\psi(txt^{-1})/\psi(x)$.
Replace $U$ by $\psi U$, then rescale $T$ so that $T^m=U(t^m)$
for the new lift. The relations now define a homomorphism on $J$,
continuous on every open coset.

\smallskip
\noindent\emph{Descent via a Sylow subgroup.}
Let $P_p$ be a Sylow $p$-subgroup of $\operatorname{Gal}(F'/F)$.
Use a series with cyclic quotients in $P_p$ to lift as far as its
inverse image $H_p$ in $K_F$. Put $d=[K_F:H_p]$, prime to $p$.
In the circle extension $E_c$ the preimage of $H_p$ now has a
weight-one character. Induce that character to $E_c$ and take the
determinant. The index is finite and the subgroup open, so the
representation is continuous. Each central scalar acts by itself
on every coset line, giving weight $d$. Call the resulting determinant $\lambda_d$
and let $\lambda_p$ have weight $p$. Then
\[
  ad+bp=1 \quad\Longrightarrow\quad
  (\lambda_d^a\lambda_p^b)(1,zI)=z .
\]
Since $(d,p)=1$, this proves the claim.
\end{proof}

Figure~\ref{w33:fig:sylow-six} illustrates both choices of $p$ for
a quotient of order $6$ isomorphic to $S_3$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[kfig]
\begin{scope}[shift={(2.35,0)}]
 \node (top) at (0,3.25) {$S_3$};
 \node (bot) at (0,.18) {$1$};
 \node[fill=KWash,inner sep=3pt] (two) at (-1.32,1.7) {$\langle(12)\rangle$};
 \node[fill=KSand,inner sep=3pt] (three) at (1.32,1.7) {$\langle(123)\rangle$};
 \draw[karr] (bot)--node[below left,knote] {$2$} (two);
 \draw[karr] (bot)--node[below right,knote] {$3$} (three);
 \draw[draw=KOchre,->,dashed] (two)--node[above left,knote] {$3$} (top);
 \draw[draw=KOchre,->,dashed] (three)--node[above right,knote] {$2$} (top);
\end{scope}
\draw[kaux] (4.94,.13)--(4.94,3.34);
\node[khead] at (7.93,3.13) {Two weight calculations};
\foreach \y/\p/\d/\col in {2.27/2/3/KWash,1.12/3/2/KSand}{
 \node[fill=\col,inner sep=3pt] at (5.94,\y) {$p=\p$};
 \node at (7.38,\y) {$d=\d$};
 \node[knote] at (9.68,\y) {induction gives $\lambda_{\d}$};
}
\node[knote] at (7.93,.29) {$\lambda_3/\lambda_2$ has weight $3-2=1$.};
\end{tikzpicture}
\caption{Subgroups in the finite quotient. Edge labels are
indices. Along a chosen branch, the solid arrow gives the
cyclic step on the inverse images. The dashed arrow gives the
index $d$ of the subgroup from which we induce. In the two
rows $\lambda_3$ and $\lambda_2$ exchange their origins.}
\label{w33:fig:sylow-six}
\end{figure}

If the component quotient of $H$ is realized by such an extension
$F'/F$, assume the same arithmetic inputs there. The restriction
of $c$ to $K_{F'}$ has closure $H^\circ$ and retains weight $p$.
Thus the connected tests over $F'$ suffice for this parameter by
Proposition~\ref{w33:prop:sylow}. These intermediate-field assumptions
are additional to the dictionary over $F$.

\section{Triality and dense image in \texorpdfstring{$\PU(3)$}{PU(3)}}\label{w33:sec:triality}

We now prove Theorem~\ref{w33:th:three}. In addition to the standing
hypotheses we use the generic descent and spin transfer results of
\cite{w29:JL,w28:CG,w33:AS}, the packet comparisons and multiplicity formulas
of \cite{w28:Xu}, and the stabilization and character identities in
\cite{w33:GST,w33:Tak}. We use the versions specified in the bibliography.
In particular, our argument is conditional on the results of the
two recent triality preprints and their standing hypotheses.

There are two conventions for a weak lift here. Our target in
Section~1 concerns good finite places. The convention of
\cite[Definition 3.1]{w33:GST} also requires compatibility of
infinitesimal characters at infinity. We distinguish these in
the application of \cite[Theorem 19.1]{w33:Tak}.

\subsection{Detecting an adjoint lift}
The adjoint module $D$ is irreducible since $\mathfrak{sl}_3$
is simple. It is orthogonal with trivial determinant. By the dictionary $\Pi$ is cuspidal. The pole
test on $\Sym^2D$ makes $\Pi$ a simple generic elliptic parameter for split
$\SO_8$. The cusp $\Pi$ has no nontrivial character self-twist. Indeed an
intertwiner would commute projectively with the whole connected
adjoint group by density, and the scalar commutators give a
character of that perfect group.

A lift of $c$ is irreducible and gives a $\GL_3$ cusp whose
adjoint classes agree with those of $\Pi$ at almost all places. Conversely, suppose a $\GL_3$ cusp matches these adjoint
classes at almost all places. A real norm twist makes it unitary
without changing the adjoint classes. Its module $A$ then satisfies
$\Ad A\simeq D$ by the dictionary. An
intertwiner carries the adjoint image of $\PU(3)$ into itself
and onto it by dimension and connectedness. The induced
automorphism is inner up to the $A_2$ diagram involution.
Thus $A$ or $A^\vee$ lifts $c$ after a single conjugation.

\subsection{Constructing the spherical family}
By generic descent \cite[proof of Theorem 3.3]{w29:JL} take a
globally generic cusp of split $\SO_8$ transferring to $\Pi$.
Extend to a globally generic cusp $\widetilde\pi$ of
$\mathrm{GSO}_8$ with unitary central character $\omega$.
We justify the genericity assertion, since abstract occurrence
on restriction would not suffice for the spin transfer.

\smallskip
\noindent\emph{Selecting a generic summand.}
Let $B=\GSO_8$, $B_1=\SO_8$ and
$B^+=Z_B(\A_F)B(F)B_1(\A_F)$. We use the cuspidal induction model
of \cite[\S5.1, formula $(\star)$ and proof of Theorem 5.2.2]{w30:LS}.
Start with a smooth vector in the chosen $B_1$ cusp $\sigma$
having a nonzero Whittaker coefficient at the identity. Project
the $\sigma$-isotypic space according to the left central action
in that proof and retain a nonzero coefficient. Extend the
central character as there. In the $B^+$ space generated by this
image, the projection onto each irreducible summand intertwines
$B_1(\A_F)$. Hence any nonzero projection of the chosen vector
remains $\sigma$-isotypic. Choose a summand $\rho^+$ and a
projected vector $u$ retaining a nonzero Whittaker coefficient.
Only rational $B(F)$-conjugates are needed in forming this space.

\smallskip
\noindent\emph{Continuity of the integral.}
The projections used here and below can be made at a fixed finite level. The Whittaker integral is over the
compact quotient of the maximal unipotent subgroup by its
rational points. Local Sobolev estimates on a compact set of
representatives bound that integral by finitely many smooth
norms. The orthogonal projections commute with right translations
and hence with the archimedean derivatives. The partial sums
therefore converge in those norms, and a nonzero integral survives
in some summand.

Choose a compact open subgroup $K_f$ at finite places with
$K_f\cap B^+$ fixing $u$. Indeed, $B^+$ is closed and
$Z_B(\A_F)B_1(\A_F)$ is open in it. The latter is the preimage
of the closed subgroup of square id\`eles under the similitude,
and the remaining quotient is countable and locally compact,
hence discrete by the Baire category theorem. The multiplication
map from the center times $B_1(\A_F)$ onto this open subgroup is
open by the open mapping theorem for locally compact groups.
The center acts by a smooth character at finite places.

\smallskip
\noindent\emph{A section retaining the coefficient.}
In the induction from $B^+$ take the section
\[
  \Phi(g)=
   \begin{cases}
   \rho^+(h)u,&g=hk,\quad h\in B^+,\ k\in K_f,\\
   0,&g\notin B^+K_f .
   \end{cases}
\]
The stabilizer condition on $u$ makes the first value independent
of the decomposition $hk$. Its support
is open since $B^+$ contains the archimedean identity component
and closed since its image in $B^+\backslash B(\A_F)$ is compact. Its unipotent
integral at the identity is unchanged. It survives in a cuspidal
summand as above. The proof of \cite[Theorem 5.2.2]{w30:LS} retains
$\rho^+$ and then $\sigma$ on restriction of each such summand.
Thus \cite[Lemma 5.2]{w28:Xu} gives the required standard classes.

\vspace{4pt plus 9pt minus 2pt}
\noindent\emph{The half-spin transfer.}
We now pass from the vector node to a half-spin node.
Figure~\ref{w33:fig:triality} compares their restrictions to $\PGL_3$.

Pull back by the half-spin isogeny
$\mathrm{GSpin}_8\to\mathrm{GSO}_8$ and take a generic cuspidal
summand. The identified unipotent radicals preserve the Whittaker
integral after translation. We choose a compatible splitting
for the resulting Whittaker datum. The good classes are those of
the dual map by \cite[Proposition 3.2]{w28:CG}. Apply split generic transfer to
$\GL_8$ as in the last two steps of \cite[proof of Theorem 6.3,
diagram (6.5)]{w28:CG}, using \cite[Theorem 1.1]{w33:AS}.
On the dual side a scalar $z$ acts in the half-spin by $z$,
and its spinor similitude is $z^2$.

The adjoint embedding lifts from $\PGL_3$ to $\mathrm{Spin}_8$,
since the lift on $\SL_3$ kills the order-$3$ center.
On it all three eight-dimensional modules restrict to $D$.
For simple roots $\alpha,\beta$ of $A_2$ the vector weights are
$\pm\alpha,\pm\beta,\pm(\alpha+\beta),0,0$. The zero coordinate
absorbs the parity constraint in either half-spin, leaving all
eight signed half-sums of $\alpha,\beta,\alpha+\beta$. These
are exactly the displayed weights.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[kfig,
  eight/.style={circle,minimum size=20pt,draw=KTeal,
     fill=KWash,inner sep=0pt},
  sign/.style={font=\small,text=KTeal,inner sep=1pt},
  wt/.style={circle,minimum size=5.2pt,fill=KTeal,inner sep=0pt}]
\node[khead] at (0,2.36) {Triality on $D_4$};
\node[khead] at (6.42,2.36) {Restricted $A_2$ weights};
\begin{scope}[yshift=-.15cm]
  \foreach \a in {90,210,330} {
     \draw[KInk,line width=.9pt] (0,0)--(\a:1.43);
     \draw[karr] (\a+20:1.43) arc[start angle=\a+20,end angle=\a+100,radius=1.43cm];
  }
  \node[eight] at (90:1.43) {$8_v$};
  \node[eight] at (210:1.43) {$8_+$};
  \node[eight] at (330:1.43) {$8_-$};
  \node[circle,inner sep=0pt,minimum size=20pt,fill=white,draw=KInk] at (0,0) {$28$};
\end{scope}
\draw[karr] (1.8,0)--(3.55,0) node[midway,above,knote] {restrict}
   node[midway,below,knote] {to $\PGL_3$};
\begin{scope}[xshift=6.42cm]
  \draw[kaux] (0:1.78)--(60:1.78)--(120:1.78)--(180:1.78)--(240:1.78)--(300:1.78)--cycle;
  \foreach \a in {0,60,120,180,240,300} \node[wt] at (\a:1.78) {};
  \node[anchor=west] at (1.87,0) {$\alpha$};
  \node[anchor=east] at (-1.87,0) {$-\alpha$};
  \node[anchor=south west] at (.84,1.63) {$\alpha+\beta$};
  \node[anchor=south east] at (-.84,1.63) {$\beta$};
  \node[anchor=north east] at (-.84,-1.63) {$-\alpha-\beta$};
  \node[anchor=north west] at (.84,-1.63) {$-\beta$};
  \node[sign] at (1.12,0) {$\mathord{+}\,\mathord{-}\,\mathord{+}$};
  \node[sign] at (-1.12,0) {$\mathord{-}\,\mathord{+}\,\mathord{-}$};
  \node[sign] at (.59,1.04) {$\mathord{+}\,\mathord{+}\,\mathord{+}$};
  \node[sign] at (-.59,1.04) {$\mathord{-}\,\mathord{+}\,\mathord{+}$};
  \node[sign] at (-.59,-1.04) {$\mathord{-}\,\mathord{-}\,\mathord{-}$};
  \node[sign] at (.59,-1.04) {$\mathord{+}\,\mathord{-}\,\mathord{-}$};
  \node[circle,draw=KOchre,fill=KSand,text=KOchre,minimum size=13pt,inner sep=0pt] at (0,0) {$0$};
  \node[sign,text=KOchre] at (0,.53) {$\mathord{+}\,\mathord{+}\,\mathord{-}$};
  \node[sign,text=KOchre] at (0,-.53) {$\mathord{-}\,\mathord{-}\,\mathord{+}$};
\end{scope}
\end{tikzpicture}
\caption{Triality cycles the outer nodes. Each of the 3 outer
representations restricts to the adjoint of $\PGL_3$. Both half-spins
give the same weights $\tfrac12(s\alpha+t\beta+u(\alpha+\beta))$.
The 8 sign triples $(s,t,u)$ give 6 roots and 2 zeros.}
\label{w33:fig:triality}
\end{figure}

At each good place an orthogonal reflection on the one-eigenspace
corrects any orientation discrepancy. The dual similitude class
therefore differs from the lifted adjoint class by a scalar $z_v$
with $z_v^2=\omega_v(\varpi_v)$ for a uniformizer $\varpi_v$. Thus the two half-spin spectra are
$z_v D(\mathrm{Fr}_v)$. Their eigenvalues
have absolute value $1$. In the normalized cuspidal support of the
transfer \cite[Proposition 7.4]{w33:AS}, a unitary block of size $d$
twisted by $|\det|^t$ with $t$ real has determinant of absolute
value $q_v^{-dt}$. Consequently every $t$ vanishes. The dictionary
gives a unitary module $W$ satisfying
\[
                     W^{\otimes2}\simeq\omega D^{\otimes2}.
\]

\smallskip
\noindent\emph{Recovering the scalar twist.}
Take the joint compact Lie closure of $W,D,\omega$ and its double
cover defined by $z^2=\omega$. On the identity component the traces
of $z^{-1}W$ and $D$ have equal squares. They agree near the
identity and hence everywhere there by analyticity. Since the
component maps onto the connected adjoint image, the common
restriction is irreducible. After identification there, the two operators at any element
implement the same conjugation on this irreducible restriction.
Schur's lemma and normality give $z^{-1}W=\delta D$ on the whole cover
for a character $\delta$. The product $\chi=z\delta$ descends,
so $W\simeq\chi D$. In particular,
\[
 (\chi^2/\omega)D^{\otimes 2}\simeq D^{\otimes 2}
 \quad\Longrightarrow\quad (\chi^2/\omega)|_{\ker D}=1
\]
by evaluating the tensor identity on $\ker D$.
It therefore factors through the perfect group $\Ad\PU(3)$ and
is trivial. This proves $\chi^2=\omega$ without assuming that
$D^{\otimes2}$ is irreducible.

Twisting $\widetilde\pi$ by $\chi^{-1}$ on the similitude gives
a cusp with trivial central character, since the similitude of
$zI$ is $z^2$. It descends to a globally generic cusp $\pi$ on
split $\PGSO_8$ by Hilbert 90 for the scalar kernel, as in
\cite[\S2.3]{w33:Tak}.
The three outer fundamental characters of the spherical classes
in $\mathrm{Spin}_8$ now agree. The fourth is fixed by diagram
automorphisms. These characters separate semisimple classes
\cite[Theorem 3.1]{w33:Tak}, giving a triality-fixed family.

\subsection{The twisted trace is nonzero}
Let $\theta$ be pinned triality and $\iota$ the pinned involution
fixing the vector node. The three representations
\[
                  \pi,\quad \theta\pi,\quad\theta^2\pi
\]
are generic for the same Whittaker datum and have standard
transfer $\Pi$. We first compare them locally.

Pull these representations back to $\GSO_8$. The all-place
packet comparison of \cite[Theorem 3.12, Lemma 5.3 and
Proposition 5.11]{w28:Xu}, together with classical classification,
places their restrictions in the packet of $\Pi$ up to local
diagram involutions. At each place the refined similitude packets
above this vector parameter differ by quadratic similitude
twists up to $\iota_v$, by \cite[Proposition 4.4, Theorem 4.6 and
Remark 4.7(4)]{w28:Xu}. The twists preserve the Whittaker datum and
are quadratic because the central characters are trivial.

The generic members within a fixed refined packet form at most
one $\iota_v$-orbit. We use here the first assertion of
\cite[Lemma 18.1]{w33:Tak} at infinity and the local uniqueness
argument at the start of the proof of \cite[Proposition 18.2]{w33:Tak}
at finite places. Neither local argument requires prior adjoint
origin of $\Pi$. We have not yet proved that $\pi$ is fixed by
triality.

\smallskip
\noindent\emph{One global twist.}
At almost every place the spherical classes already agree, so
the local twists may be taken trivial there. Their product gives
an adelic twist, initially in Xu's $X$, and equality on the
Hecke algebra invariant under the local involutions.
Now \cite[Corollary 5.9]{w28:Xu} replaces these relations by
one rational involution choice and one automorphic quadratic
twist in Xu's $Y$. The involution interchanges the half-spins,
and the twist multiplies both by its sign. Thus the twist fixes
$\Pi$ and is trivial by the self-twist argument. The $\theta$-orbit
has at most two elements, and its size divides $3$. Explicitly,
\[
  \langle\theta\rangle\pi\subseteq\{\pi,\iota\pi\},
  \qquad |\langle\theta\rangle\pi|\mid 3
  \quad\Longrightarrow\quad \theta\pi\simeq\pi .
\]
The same comparison shows that
$Y(\pi)$ is trivial and that a relation
$\iota\pi\simeq\pi\otimes(\eta\circ\mu)$ for a Hecke character
$\eta$ and similitude $\mu$ forces $\eta=1$.

\smallskip
\noindent\emph{The multiplicity space.}
Write $[\pi]_\iota$ for the orbit under the rational involution.
In \cite[Corollary 5.10, (5.23)]{w28:Xu}, the simple even standard
parameter has multiplicity factor $m_\Pi=2$ and scalar orthogonal
centralizer, so the component-group image is trivial. The quotient
$\Sigma_Y$ there has size $|[\pi]_\iota|$ by the preceding twist
comparison. With multiplicities unchanged on passage to the
adjoint group, we obtain
\begin{equation}\label{w33:eq:mult}
                 m(\pi)=2/|[\pi]_\iota|.
\end{equation}
Choose the local intertwiners for triality with Whittaker
normalization at a sufficiently large finite set $S$ including
the infinite places and with spherical normalization elsewhere.
The induced triality operator $\Theta$ on the multiplicity space
satisfies $\Theta^3=1$. In dimension $1$ or $2$ its trace cannot vanish. The
one-dimensional trace is a cube root of unity.
Figure~\ref{w33:fig:trace-cube} lists all two-dimensional traces.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[kfig]
\node[khead] at (2.45,3.86) {Eigenvalue pairs};
\foreach \i/\v in {1/1,2/\zeta,3/\zeta^2}{
 \node at (1.32*\i,3.2) {$\v$};
 \node at (.15,3.2-.81*\i) {$\v$};
}
\foreach \i/\j/\v/\c in {1/1/2/KWash,2/1/{-\zeta^2}/KSand,3/1/{-\zeta}/KSand,
   1/2/{-\zeta^2}/KSand,2/2/{2\zeta}/KWash,3/2/{-1}/KSand,
   1/3/{-\zeta}/KSand,2/3/{-1}/KSand,3/3/{2\zeta^2}/KWash}{
 \node[fill=\c,minimum width=1.25cm,minimum height=.74cm] at (1.32*\i,3.2-.81*\j) {$\v$};
}
\draw[kaux] (5.24,.28)--(5.24,3.98);
\node[khead] at (8.14,3.86) {Two possible magnitudes};
\foreach \y/\l/\v/\c in {2.95/{equal eigenvalues}/2/KWash,1.44/{distinct eigenvalues}/1/KSand}{
 \node[knote] at (8.14,\y) {\l};
 \node[fill=\c,minimum width=3.68cm,inner sep=4pt] at (8.14,\y-.61) {$|\operatorname{tr}(\Theta)|=\v$};
}
\end{tikzpicture}
\caption{For a primitive cube root $\zeta$, each cell adds its
row and column labels. The diagonal doubles a root, and each
off-diagonal sum is the negative of the omitted root because
$1+\zeta+\zeta^2=0$.}
\label{w33:fig:trace-cube}
\end{figure}

\smallskip
\noindent\emph{Isolation on split tests.}
We localize \cite[(17.1)--(17.2)]{w33:Tak} at the infinitesimal
character $\zeta$ of $\pi$, necessarily triality-invariant, and
the standard family of $\Pi$. On the split component the expansion
is finite for fixed sufficiently large $S$. Indeed, the local
packets and the possible quadratic twists give finitely many
choices at $S$.

For each contributor spherical outside $S$,
the all-place packet restriction and unramified comparison fix
its vector class at \emph{each} $v\notin S$ to be $\Sat(\Pi_v)$.
This uses more than equality of the families modulo finitely many
places. Triality determines both half-spin traces and the exterior
square determines the middle fundamental character.

Thus distinct global contributors on that component have
distinct restrictions to $F_S=\prod_{v\in S}F_v$. Linear
independence of twisted characters isolates the nonzero coefficient
of $\pi$. Tests supported on the split component separate it in
the global $K$-space \cite[Lemma 2.15]{w33:GST}. This argument does
not require excluding compact real forms, a step for which
\cite[Lemma 18.1, second assertion]{w33:Tak} uses prior adjoint origin.

\subsection{Separation of the two sources}
By \cite[Proposition 6.2 and \S17]{w33:Tak}, for a generic elliptic
standard parameter without character summands the proper Levi
and $\SO_4$ terms disappear. In the notation of that reference
the resulting identity at the selected data has the form
\[
 I^{\widetilde G}(f)
  = S^{G_2}(f^{G_2})+S^{\SL_3}(f^{\SL_3}).
\]
The right side consists of transferred ordinary cuspidal traces.
The left side is nonzero as a distribution, so at least one
source contributes. On the $G_2$ side the standard embedding
gives \eqref{w33:eq:good}. On the $\SL_3$ side extend a contributing
cusp to $\GL_3$ by \cite[Theorem 1.1.1]{w30:LS}. Its adjoint
classes agree with $\Sat(\Pi_v)$ at almost all places. The
comparison at the beginning of the section gives a lift of $c$.

Conversely, suppose that $c$ lifts. Its unitary $\GL_3$ cusp has
a forward adjoint lift by \cite[Corollary 3.11]{w33:GST}, in the form
of \cite[Theorem 6.1]{w33:Tak}. This is a unitary isobaric system
with the required infinitesimal character at infinity. Strong
multiplicity one identifies it with $\Pi$ by the good classes~\cite[Theorem~4.4]{w33:origJacquetShalika1981}.
Only now do we apply \cite[Theorem 19.1]{w33:Tak} to conclude that the
stable $G_2$ distribution summed over the standard family vanishes.
A matching cusp would be included in that sum. Its image is
triality-fixed and the standard family determines the triality
family. Since the sum consists of ordinary cuspidal traces, a test
$f^\ast\! * f$ acting nontrivially on that cusp gives a positive
contribution and all others are nonnegative. This contradicts
vanishing and proves exclusivity.

In the $G_2$ alternative, \eqref{w33:eq:good} implies
\[
 L^S(s,\Pi)=\zeta_F^S(s)L^S(s,\tau,\Std_7)
\]
for sufficiently large $S$. Holomorphy and nonvanishing of the
cuspidal standard product on the left at $1$ and the simple pole
of the zeta factor give the asserted simple zero by continuation.
With zeros counted positively, the order calculation is
\[
    \underbrace{\operatorname{ord}_{s=1}L^S(s,\Pi)}_{0}
     =\underbrace{\operatorname{ord}_{s=1}\zeta_F^S(s)}_{-1}
      +\operatorname{ord}_{s=1}L^S(s,\tau,\Std_7).
\]

\subsection{The full local parameter}\label{w33:sec:local}
Write $\phi_{\Pi_v}$ for the local parameter on $W_{F_v}$ at
infinity and on $W_{F_v}\times\SL_2(\C)$ at finite places.
Suppose that only the split component contributes at the chosen
infinitesimal character and standard family. This holds in
particular if $F$ has no real places \cite[Lemma 2.15 and
\S3]{w33:GST}. It also holds if at every real place the
infinitesimal character is singular or nonreal in standard
weight coordinates, since the other form is compact there.

Assume there is no lift. Then the $\SL_3$ term is zero. In this
setting the \emph{whole} twisted expansion is finite. By
\cite[Lemma 17.1 and \S14.2]{w33:Tak} the $G_2$ trace is a finite
sum of products of stable packet characters, with full standard
modules initially allowed for nontempered parameters. Indeed a
finite character sum stable in every variable lies in the tensor
product of the stable subspaces, by testing against the other
variables separately.

By \cite[Proposition 19.2]{w33:Tak}, each local transfer of such a
packet character is nonzero. All twisted standard characters in
its expansion have standard parameter
\begin{equation}\label{w33:eq:local}
                   1\oplus\Std_7\circ\phi^{G_2}_v ,
\end{equation}
which determines the $G_2$ parameter up to conjugacy.
On the twisted side the corresponding standard parameter is
$\phi_{\Pi_v}$. Distinct parameter tuples on the right have
disjoint support in the twisted standard-character basis.
Linear independence and nonvanishing therefore force
$\phi_{\Pi_v}$ to have form \eqref{w33:eq:local} at every $v\in S$.
Enlarging $S$ proves the last assertion of Theorem~\ref{w33:th:three}.

At good places the full unramified condition \eqref{w33:eq:local}
already holds. Indeed each triality-fixed semisimple class
meets the fixed $G_2$ by \cite[Lemma 3.2]{w33:Tak}, and inertia and
monodromy are trivial. The eigenvalue $1$ alone would not
establish \eqref{w33:eq:local} for a general local parameter.

\smallskip
\noindent\emph{An eigenvalue versus a fixed line.}
To isolate this distinction, take the three nontrivial characters
$\alpha,\beta,\alpha\beta$ of the Klein four group $B$.
The orthogonal representation
\[
   R=\alpha^{\oplus 4}\oplus\beta^{\oplus 2}
                       \oplus(\alpha\beta)^{\oplus 2}
\]
has determinant $1$ since each multiplicity is even.
Every element fixes some coordinates, but none is fixed by
all of $B$ (Figure~\ref{w33:fig:fixedline}). Thus
\[
 \min_{g\in B}\dim\ker(R(g)-I)=2,\qquad \dim R^B=0 .
\]
This finite example illustrates only the eigenvalue test. We
make no assertion that it occurs in the adjoint family under study.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[kfig,x=.94cm,y=.72cm]
\node[khead,anchor=east] at (2.08,3.8) {Element};
\foreach \x/\y/\name in {2.35/6.27/\alpha,6.50/8.42/\beta,8.65/10.57/{\alpha\beta}}{
  \draw[kaux] (\x,3.35)--(\y,3.35);
  \node[khead] at ({.5*(\x+\y)},3.82) {$\name$};
}
\foreach \y/\a/\b/\c/\g in {2.72/1/0/0/s,1.64/0/1/0/t,.56/0/0/1/st}{
  \node[anchor=east] at (2.08,\y) {$\g$};
  \foreach \x/\v in {2.81/\a,3.81/\a,4.81/\a,5.81/\a,6.96/\b,7.96/\b,9.11/\c,10.11/\c}{
    \ifnum\v=1
      \fill[KWash] (\x-.45,\y-.46) rectangle (\x+.45,\y+.46);
      \node[text=KTeal] at (\x,\y) {$+1$};
    \else
      \draw[kaux] (\x-.45,\y-.46) rectangle (\x+.45,\y+.46);
      \node[text=KMuted] at (\x,\y) {$-1$};
    \fi
  }
}
\end{tikzpicture}
\caption{Fixed coordinates for the three nonidentity elements.
We choose $s\in\ker\alpha$ and $t\in\ker\beta$. Each row contains
a $+1$, but no column consists entirely of $+1$ entries.}
\label{w33:fig:fixedline}
\end{figure}

\begin{corollary}\label{w33:cor:finite}
Let $v$ be a finite place of a field $F$ with real places.
Choose a totally imaginary quadratic extension $E/F$ split at
$v$, possible by weak approximation on square classes. Assume
the hypotheses of Theorem~\ref{w33:th:three} over $E$, a compatible open
index-$2$ subgroup
$K_E\subset K_F$ with good Frobenius powers, and the split-place
compatibility of quadratic base change. If $\phi_{\Pi_v}$ does
not have form \eqref{w33:eq:local}, then $c$ lifts.
\end{corollary}
\begin{proof}
The compact closure of $c(K_E)$ has finite index in the connected
group $\PU(3)$, hence is the whole group. The adjoint cusp over
$E$ agrees with the quadratic base change of $\Pi$ by its good
classes. The split-place comparison, including a possibly
ramified $\Pi_v$, is the strong base change input of
\cite[Ch.~III, Definitions 1.1--1.2 and Theorem 5.1]{w33:AC}.
The exclusion thus persists at a place above $v$. By the
preceding local comparison over $E$, the restriction of $c$ lifts.
This lift over $K_E$ supplies weight $2$ over $K_F$ by scalar
transfer. The determinant has weight $3$, so the quotient
gives weight $1$.
\end{proof}

\section{Consequences and verification}

For instance, consider the $A_5$ position in $E_6$ with
$c=\Sym^2 b$ for a dense homomorphism $b:K_F\to\PU(3)$.
Under the hypotheses of Theorem~\ref{w33:th:three} over a totally
imaginary field, absence of a trivial summand in one full local
parameter of the adjoint cusp of $b$ gives a lift of $b$.
Taking the symmetric square, applying Lemma~\ref{w33:lem:one}
and inducing then realizes the prescribed classes on $E_6$.

The same test applies to a dense projective factor of dimension
$3$ in a $3+3$ decomposition, in either of the two positions
containing $A_2+A_2$, or in the tensor product case.
In $E_7$ the symmetric square and both tensor cases already lift
by the scalar weight and rank-one arguments.

A simple zero alone gives no contradiction. Ruling out the
specific cusp in \eqref{w33:eq:good} would settle the dense $\PU(3)$
test. Appendix~\ref{w33:sec:mult} gives an additional restriction on
this cusp in the single-component setting. The two weight
conditions for $\PU(6)$ and the symplectic and orthogonal tests
remain open here. Disconnected images without compatible field
change still require separate analysis.

\KMevidence{Independent calculation}
We check the $247$ dominant labels and both
half-spin weight sets. For a second calculation of the labeled
count we use the maximal minors of the retained Cartan columns.

The Lie-theoretic reductions and the passage to
the two theorems use the stated correspondence and automorphic
inputs under the hypotheses stated above.

\par\clearpage
\expandafter\xdef\csname KMbackstate33part\endcsname{\number\value{part}}
\expandafter\xdef\csname KMbackstate33chapter\endcsname{\number\value{chapter}}
\expandafter\xdef\csname KMbackstate33section\endcsname{\number\value{section}}
\expandafter\xdef\csname KMbackstate33subsection\endcsname{\number\value{subsection}}
\expandafter\xdef\csname KMbackstate33subsubsection\endcsname{\number\value{subsubsection}}
\expandafter\xdef\csname KMbackstate33equation\endcsname{\number\value{equation}}
\expandafter\xdef\csname KMbackstate33figure\endcsname{\number\value{figure}}
\expandafter\xdef\csname KMbackstate33table\endcsname{\number\value{table}}
\expandafter\xdef\csname KMbackstate33footnote\endcsname{\number\value{footnote}}
\expandafter\xdef\csname KMbackstate33tocdepth\endcsname{\number\value{tocdepth}}
\expandafter\xdef\csname KMbackstate33secnumdepth\endcsname{\number\value{secnumdepth}}
\expandafter\xdef\csname KMbackstate33theorem\endcsname{\number\value{theorem}}
\KMfinish
\KMstart{34}
\def\KMchap{34}\def\KMguide{kmpart8}\def\KMpart{VIII}\def\KMrunning{Descent and the rank-six test}\def\KMbridge{Suppose we can lift a projective parameter over a larger field. When does a lift descend to the ground field? We study this question and express the remaining connected tests for the five Levi positions in terms of a cusp on \(\mathrm{GL}_6\).}
\def\chaptername{Chapter 34\space\textperiodcentered\space\S}
\KMarticle
\KMreset{corollary}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{remark}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother


\definecolor{KInk}{gray}{0}
\colorlet{KTeal}{KMteal}
\colorlet{KOchre}{KMrust}
\definecolor{KMuted}{gray}{0.2039}
\definecolor{KRule}{gray}{0.5451}
\colorlet{KWash}{KMmint}
\colorlet{KSand}{KMsand}
\tikzset{
  kfig/.style={x=1cm,y=1cm,font=\small,text=KInk,
    line width=.62pt,line cap=round,line join=round,>={Stealth[length=4.2pt,width=3.6pt]}},
  khead/.style={font=\sffamily\bfseries\footnotesize,text=KTeal},
  knote/.style={font=\footnotesize,text=KMuted},
  karr/.style={->,draw=KTeal,line width=.82pt},
  kaux/.style={draw=KRule,line width=.45pt}
}

\hypersetup{pdftitle={Descent and a rank 6 test for projective lifting},pdfauthor={Komorebi P.}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\A}{\mathbb A}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\Ad}{\mathrm{Ad}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\ext}{\mathop{\bigwedge}\nolimits}
\setlength{\emergencystretch}{1em}
\newcommand{\PU}{\mathrm{PU}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\PSO}{\mathrm{PSO}}
\newcommand{\PO}{\mathrm{PO}}
\newcommand{\PSp}{\mathrm{PSp}}
\newcommand{\Std}{\mathrm{Std}}
\newcommand{\der}{\mathrm{der}}
\newcommand{\Sat}{\operatorname{Sat}}
\newcommand{\GSO}{\mathrm{GSO}}
\newcommand{\PGSO}{\mathrm{PGSO}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\BC}{\operatorname{BC}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\U}{\mathrm U}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\Frob}{\mathrm{Fr}}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother

\KMbegin

\hypertarget{work34}{}\label{work34}\pdfbookmark[1]{34. Descent and a rank 6 test for projective lifting — The 5 type A Levi positions in E6 and E7}{workmark34}

\title[Descent and a rank $6$ test]{Descent and a rank $6$ test\\
for projective lifting\\[5pt]
\small The $5$ type $A$ Levi positions in $E_6$ and $E_7$\\[1pt]
\small $A_2+A_2$, $A_2+A_2+A_1$, $A_5$ in $E_6$ and $A_5$, $A_5+A_1$ in $E_7$}
\author{Komorebi P.}
\date{December 30, 2026}
\maketitle
\begin{abstract}
We study bounded parameters under an assumed general linear correspondence.
Starting over one number field, we construct a correspondence on the
kernel of any character of prime order. Twisting by Hecke characters identifies the
individual primes above a split place. This gives descent of unitary
projective lifts through solvable quotients. Under the all-field
hypotheses we prove descent from arbitrary finite extensions.
The remaining connected tests for the $5$ exceptional Levi positions
admit a common formulation using a cusp on $\GL_{6}$. We determine the
possible least ranks in this test. For the projective three-space we
also extend the local triality obstruction to fields with real places.
\end{abstract}

\setlength{\abovedisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt minus 1pt}
\section{The lifting problem}

Let $F$ be a number field. We seek a single automorphic representation
on a split simply connected exceptional group matching the Satake
classes of a supplied bounded Levi parameter away from one finite set.
As in \cite{w34:V,w34:VI}, we allow automorphic subquotients of normalized
parabolic induction. For $415$ of the $420$ labeled standard Levi
positions with derived diagram of type $A$ in $E_6,E_7,E_8$, the construction of those papers
works for every such parameter under their hypotheses. In each remaining
position the construction requires a lift of one projective coordinate
$c:K_F\to\PU(n)$ to $\U(n)$. Throughout this chapter, we take all homomorphisms of topological groups
to be continuous. Characters are continuous and circle-valued.

\begin{center}
\begin{tabular}{@{}clcc@{}}
\toprule
Target & Derived type & $n$ & Available scalar weight $p$\\
\midrule
$E_6$ & $A_2+A_2,\ A_2+A_2+A_1$ & $3$ & $3$\\
$E_6$ & $A_5$ & $6$ & $3$\\
$E_7$ & $A_5,\ A_5+A_1$ & $6$ & $2$\\
\bottomrule
\end{tabular}
\end{center}
Here a weight $a$ means a character of
\[
  E_c=\{(x,U)\in K_F\times\U(n):[U]=c(x)\}
\]
taking $(1,zI)$ to $z^a$. To see why weight $1$ is decisive, let
$\chi$ be such a character. Choose any representative $U$ of $c(x)$
and put
\[
 \widetilde c(x)=\chi(x,U)^{-1}U,\qquad
 \chi(x,zU)^{-1}zU=(z\chi(x,U))^{-1}zU=\widetilde c(x).
\]
The calculation shows independence of the representative.
Multiplicativity follows from that of $\chi$, and local sections
of $E_c\to K_F$ give continuity. Conversely, given a lift, the
scalar $U\widetilde c(x)^{-1}$ defines a weight-$1$ character.

Weights form a subgroup of $\Z$ containing $n$ by the determinant.
The weight $p$
in the table comes from the Levi, as proved in \cite[\S2]{w34:VI}.

\subsection{Two versions of the arithmetic input}
Write $\mathcal D(F,K)$ for the following single-field hypothesis.
The topological group $K$ has good conjugacy classes $f_v$.
Its finite-dimensional continuous unitary representations up to
equivalence correspond bijectively to isobaric sums of unitary cusps on
general linear groups over $F$. For a module $A$ with system $\Pi_A$,
the two correspondences we use most often are
\[
\begin{aligned}
 A\text{ irreducible} &\ \Longleftrightarrow\
                       \Pi_A\text{ cuspidal},\\
 \operatorname{Spec} A(f_v)&=\operatorname{Spec}\Sat(\Pi_{A,v})
                     \quad\text{at almost every finite }v .
\end{aligned}
\]
Here we use unitary normalization and count multiplicities.
We require compatibility
with sums, tensor products, duals, determinants and unitary
characters, and uniqueness from almost all good classes. The
exceptional set may depend on the representation. We use ordinary
strong multiplicity one for isobaric sums~\cite[Theorem~4.4]{w33:origJacquetShalika1981} and global class field theory.

The \emph{all-field input} retains the extension, conjugation, finite
image and character clauses in the classical interpretation of
\cite{w34:GL}. We describe the precise requirements in
Section~\ref{w34:sec:finite}. The exceptional-group applications also
use the lifting of bounded $\PU(2)$ maps proved in \cite[Lemma~2.1]{w34:VI}
under its descent assumptions, over the fields where it is invoked.
All these arithmetic hypotheses are explicit inputs to our arguments.

\begin{theorem}\label{w34:th:descent}
Assume $\mathcal D(F,K)$. If $N$ is open normal in $K$ with finite
solvable quotient, a homomorphism $K\to\PU(n)$ lifts if and only if
its restriction to $N$ lifts. With the all-field input this holds
for every open subgroup of finite index.
\end{theorem}

This strengthens the field-change step of \cite[\S4]{w34:V} and
\cite[\S4]{w34:VI}. In particular a finite projective image causes no
further obstruction under the all-field input. We also give a
single rank test for the remaining connected cases in
Theorem~\ref{w34:th:rank}. The test requires an actual cuspidal witness.
It leaves the uniform count unchanged.

\section{Recovering a correspondence on a cyclic kernel}

Assume $\mathcal D(F,K)$. Let $\omega:K\to\U(1)$ have prime
order $\ell$, set $H=\ker\omega$, and write $E/F$ for the cyclic
extension cut out by the corresponding Hecke character. Put $Q=K/H$
and $\Gamma=\Gal(E/F)$. These groups act separately by conjugation
on irreducibles of $H$ and on cusps over $E$, respectively.

\begin{theorem}\label{w34:th:kernel}
There are good classes in $H$ and a correspondence $\Phi$ giving
$\mathcal D(E,H)$. It is equivariant for some isomorphism $Q\simeq\Gamma$.
For every character $\chi$ of $H$ the character of $K$
\begin{equation}\label{w34:eq:det}
  \det(\Ind_H^K\chi)\,\det(\Ind_H^K1)^{-1}
\end{equation}
corresponds to the restriction of $\Phi(\chi)$ to the idèle
class group $C_F\subset C_E$.
\end{theorem}

\subsection{Orbit sums}
For an irreducible $A$ of $H$, let $I(A)$ be the system over
$F$ attached to $\Ind_H^K A$. Use cyclic base change
\cite[Ch.~III, Theorem~4.2]{w33:AC} to put
\[
  S(A)=\BC_{E/F} I(A)=\boxplus_{\gamma\in\Gamma}\gamma B .
\]
Here $B$ is a unitary cusp over $E$ of rank $\dim A$, determined
up to its orbit. We check the formula and the bijection on orbits.

\smallskip
\noindent\emph{Invariant orbit.} If $A$ is invariant it extends to $K$. Take a unitary intertwiner
for a generator $tH$ and correct its $\ell$-th power by a scalar
using Schur's lemma and $A(t^\ell)$. The induction is the sum of
the $\ell$ distinct extensions related by $\omega$. Their base
changes coincide and are cuspidal.

\smallskip
\noindent\emph{Free orbit.} If the orbit is free, induction
is irreducible by restriction and reciprocity, is fixed by twisting
by $\omega$, and base changes to a free orbit of cusps.

Conversely every irreducible of $K$ lies over just one such orbit
by restriction and reciprocity. The invariant cusp and free
orbit statements, including the fibers in the other direction, are
parts (a), (b), (d), (e) of the cited theorem.
This proves the orbit bijection with repetitions counted in $S$.

At a good place $v$ choose $f\in f_v$. We exclude the finitely many
places where $\omega$ has no prescribed comparison and those ramified
in $E$. At a split place $f$ lies
in $H$. For any $w\mid v$ the two local rules, with $\sqcup$ denoting multiset union, are
\[
\operatorname{Spec}S(A)_w=
\begin{cases}
 \displaystyle\bigsqcup_{q\in Q}\operatorname{Spec}((qA)(f)),
                  &v\text{ split},\\[4pt]
 \displaystyle\bigsqcup_{j=1}^{\ell}\operatorname{Spec} A(f^\ell),
                  &v\text{ inert}.
\end{cases}
\]
In the second line $f$ generates $Q$ modulo $H$. Restriction of induction and the
unramified power rule for base change give the formulas.
Figure~\ref{w34:fig:cosetaction} shows why the copies agree in this case.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[kfig]
\node[khead] at (2.45,3.42) {Split \enspace$\cdot$\enspace three fixed cosets};
\node[khead] at (8.06,3.42) {Inert \enspace$\cdot$\enspace one orbit};
\draw[kaux] (5.25,.06)--(5.25,3.58);
\foreach \x/\j in {.8/0,2.45/1,4.10/2}{
  \node[draw=KTeal,fill=KWash,circle,minimum size=7.5mm,inner sep=0pt]
     (s\j) at (\x,1.55) {$V_{\j}$};
  \draw[karr] (s\j.142) .. controls +(-.72,1.22) and +(.72,1.22) .. (s\j.38);
  \node[knote] at (\x,2.96) {$f$};
}
\foreach \x/\y/\j in {8.06/2.66/0,6.55/1.26/1,9.57/1.26/2}{
  \node[draw=KOchre,fill=KSand,circle,minimum size=7.5mm,inner sep=0pt]
    (i\j) at (\x,\y) {$V_{\j}$};
}
\draw[->,draw=KOchre] (i0)--node[above left,knote] {$f$} (i1);
\draw[->,draw=KOchre] (i1)--node[above,knote] {$f$} (i2);
\draw[->,draw=KOchre] (i2)--node[above right,knote] {$f$} (i0);
\node[knote] at (2.45,.34) {$f\colon V_j\to V_j$};
\node[knote] at (8.06,.34) {$f^3\colon V_j\to V_j$};
\end{tikzpicture}
\caption{The three coset summands of an induction of index $3$.
On the right, $f$ identifies consecutive summands and commutes
with $f^3$. Thus $f^3$ has the same spectrum on all three.}
\label{w34:fig:cosetaction}
\end{figure}

If $u$ is a character of $H$ corresponding on orbits to $\lambda$,
then $S(u^a)$ is the orbit sum of $\lambda^a$ for every integer $a$,
by taking powers of the local eigenvalues. Moreover
\begin{equation}\label{w34:eq:product}
 S(u)\otimes S(A)=\boxplus_{q\in Q} S(u\cdot qA).
\end{equation}
The left side is a sum of character twists. This equality follows
from the two local descriptions and strong multiplicity one.
If $B$ represents the orbit of $A$, the orbit for
$uA$ therefore contains a product $(g\lambda)(hB)$ with
$g,h\in\Gamma$. This involves no choice of corresponding generators.

\subsection{Aligning the orbits}
The orbit sum does not yet specify which cusp should correspond
to $A$. We choose one character to distinguish the conjugates,
then use its powers to make this choice consistently.

\smallskip
\noindent\emph{Separating conjugates.}
We first produce a finite list of unitary Hecke characters
$\lambda_1,\ldots,\lambda_d$ separating the primes above
\emph{every} split finite place. Indeed divide $C_E$ by the
product of finite-place unit groups and the diagonal positive reals
at infinity. The resulting group is compact abelian Lie. Its
quotient by the archimedean image is the finite ideal class
group, and the archimedean image is compact Lie by the unit theorem.
Choose generators of the dual of the entire compact quotient.

For distinct primes $w,w'$ over a split $v$,
the ratio of their uniformizer classes has infinite order there.
Otherwise a positive power of the ratio would be principal up to
the subgroups divided out. The generator would have identical
positive values at all infinite embeddings and absolute norm one.
It would be $1$, contrary to the finite valuations.

Choose a split prime by the Chebotarev density theorem \cite{w27:Neukirch1999}. Some $\lambda$ in the list has infinite-order
ratio with a nonidentity conjugate. As $\ell$ is prime, every
$\lambda/(g\lambda)$ for $g\ne 1$ has infinite order. Indeed
finiteness for one generator would propagate by telescoping.

\smallskip
\noindent\emph{Stabilizing a representative.}
Choose $u$ in the corresponding $H$-orbit. For each $A$ we claim
there is a unique $B$ in its corresponding orbit such that
\begin{equation}\label{w34:eq:align}
 S(u^m A)=\boxplus_{g\in\Gamma}g(\lambda^m B)
 \quad\text{for all sufficiently large integers }m.
\end{equation}
For each $m$, \eqref{w34:eq:product} provides some $B_m$ in the orbit
giving the equality at $m$. Compare $n>m$ by multiplication by
$u^{n-m}$. One obtains
\[
 \lambda^n B_n\simeq(g\lambda)^{n-m}(h\lambda)^m hB_m
 \qquad(g,h\in\Gamma).
\]
Writing $r=\dim A$ and taking determinants gives
\[
 \left(\frac{\lambda}{g\lambda}\right)^{nr}
  =\left(\frac{h\lambda}{g\lambda}\right)^{mr}
       \frac{\det(hB_m)}{\det B_n}.
\]
First fix $m$. The right side ranges over a finite list. The
infinite order of $\lambda/(g\lambda)$ for $g\ne1$ forces $g=1$
once $n$ is sufficiently large relative to $m$. The equation becomes
\[
 \left(\frac{\lambda}{h\lambda}\right)^{mr}
        =\frac{\det(hB_m)}{\det B_n}.
\]
Now the list on the right is finite independently of $m$ and $n$.
Thus $h=1$ for all sufficiently large $m$, independently of $n$
once the first step applies. In particular $B_m=B_n$ whenever
$m$ is large and $n$ sufficiently large relative to $m$.
For two such indices $m_1,m_2$, take one later $n$ large enough
for both. Then $B_{m_1}=B_n=B_{m_2}$. The same determinant
argument gives uniqueness. Set $\Phi(A)=B$.

\smallskip
\noindent\emph{Bijection and twisting.}
On a corresponding pair of orbits this assignment is injective.
Equal images give conjugate $u^m A$ and $u^m A'$ for every large
$m$. No nonidentity $q$ can occur infinitely often in such a
conjugacy, by determinants. Indeed $u/(qu)$ has infinite order,
since otherwise some positive power of $u$ is invariant while the
same power of $\lambda$ has a free orbit. Thus $A=A'$, and equality
of orbit sizes gives surjectivity.

For any character $v$ of $H$ we have
\begin{equation}\label{w34:eq:mult}
                   \Phi(vA)=\Phi(v)\Phi(A).
\end{equation}
Apply \eqref{w34:eq:product} to $u^a v$ and $u^b A$, for large $a,b$.
By \eqref{w34:eq:align},
\[
 \lambda^{a+b}\Phi(vA)\simeq
    (g\lambda)^a(g\Phi(v))\,(h\lambda)^b(h\Phi(A)).
\]
Fix $b$ large and let $a$ be sufficiently large relative to $b$.
Determinants again force first $g=1$, then $h=1$, proving the
claim. In particular $\Phi$ is an isomorphism on character groups.

\smallskip
\noindent\emph{Equivariance.}
A single isomorphism identifies the two actions.
Put $\mu=\Phi(u)$ and define $\gamma_q$ by
$\Phi(qu)=\gamma_q\mu$. The orbit is free. Since $q(u^m A)$
and $u^m A$ belong to the same orbit, \eqref{w34:eq:mult} gives
\[
  (\gamma_q\mu)^m\Phi(qA)\simeq(g_m\mu)^m g_m\Phi(A)
\]
for some $g_m\in\Gamma$. Determinants force $g_m=\gamma_q$ for
large $m$, so $\Phi(qA)=\gamma_q\Phi(A)$ for every $A$. Applying
this twice to $u$ proves multiplicativity of the bijection
$q\mapsto\gamma_q$. No prescribed reciprocity generator is required.

\subsection{Separating the primes}
Put $v_i=\Phi^{-1}(\lambda_i)$. For each good split $v$ take the
$\ell$ conjugates $f_q$ of $f$ by coset representatives. Form tuples
\[
       x_q=(v_i(f_q))_i,\qquad y_w=(\lambda_i(w))_i\quad(w\mid v).
\]
We evaluate a Hecke character at a good prime on a uniformizer
in the common reciprocity convention. By \eqref{w34:eq:mult} and the
split-place formula for $S$, we have
\[
          \sum_q P(x_q)=\sum_{w\mid v}P(y_w)
\]
simultaneously for all polynomials of total degree at most $2\ell-1$,
outside one finite set. Indeed we need only the finitely many
monomials of these degrees. These identities determine the multiset.
For an explicit indicator, let $T$ be the set of distinct tuples
from the two lists. For $a\in T$ and each $b\in T\setminus\{a\}$
choose an index $i_b$ with $a_{i_b}\ne b_{i_b}$. Then
\[
  P_a(X)=\prod_{b\in T\setminus\{a\}}
       \frac{X_{i_b}-b_{i_b}}{a_{i_b}-b_{i_b}},
  \qquad P_a(a)=1,\qquad P_a(b)=0\quad (b\ne a,\ b\in T).
\]
Each factor kills one other point, and $\deg P_a\le |T|-1\le2\ell-1$.
Thus the two sums for $P_a$ count the multiplicities of $a$.
The $y_w$ are distinct, so the equations
pair each $w$ with a unique $q$ as in Figure~\ref{w34:fig:split}. Choose the $H$-class of this $f_q$
at $w$. At an inert place choose the class of $f^\ell$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[kfig]
\node[khead] at (1.45,2.5) {Above a split prime};
\node[khead] at (5.4,2.5) {Character values};
\node[khead] at (9.15,2.5) {Classes in $H$};
\foreach \i/\j in {1/2,2/3,3/1} {
 \pgfmathsetmacro{\ya}{2.68-0.71*\i}
 \pgfmathsetmacro{\yb}{2.68-0.71*\j}
 \node (w\i) at (1.45,\ya) {$w_{\i}$};
 \node[fill=KWash,minimum width=2.3cm,inner sep=2.5pt] (a\i) at (5.4,\ya)
   {$y_{w_{\i}}=x_{\j}$};
 \node (f\i) at (9.15,\yb) {$[f_{\j}]_H$};
 \draw[karr] (w\i) -- (a\i);
 \draw[karr,preaction={draw=white,line width=3pt,-}] (a\i) -- (f\i);
}
\end{tikzpicture}
\caption{A possible matching in degree $3$. Each middle entry is
a tuple. Its entries together distinguish the primes even if one
character alone takes repeated values. The matching is fixed before
we choose the representation $A$.}\label{w34:fig:split}
\end{figure}

Now fix $A$ of dimension $r$ and denote the Satake matrix of
$\Phi(A)$ at $w$ by $B_w$. Twisting $A$ by the same monomials gives
\[
    \sum_q P(x_q)\tr A(f_q)=\sum_{w\mid v}P(y_w)\tr B_w .
\]
For higher powers there is one subtlety. Taking $j$-th powers
of the twisted eigenvalues evaluates $P$ on $x_q^j$ and
$y_w^j$. The latter are still pairwise distinct, for every $j>0$,
by the infinite-order assertion for ratios of uniformizers.
Applying the indicator construction to these powered tuples gives
\[
     x_q=y_w\quad\Longrightarrow\quad
     \tr\!\left(A(f_q)^j\right)=\tr(B_w^j)
                 \qquad(1\le j\le r).
\]
Newton's identities recover the eigenvalues with multiplicities
from these first $r$ power sums. At an inert place the orbit formula
gives equality after cancelling $\ell$ copies. Each
comparison uses only finitely many systems for the fixed $A$.

Extend $\Phi$ by direct sums. The resulting bijection preserves
all indicated operations by comparison at good places and
strong multiplicity one. In particular the image of an actual
tensor product on $H$ supplies the required isobaric product.
At split primes \eqref{w34:eq:det} evaluates to the product over the
primes above $v$. At inert primes the two permutation signs cancel
and it evaluates to $\chi(f^\ell)$. These are exactly the values
of $\Phi(\chi)|_{C_F}$, proving Theorem~\ref{w34:th:kernel}.
\hfill$\square$

\section{Descent and the connected component}\label{w34:sec:finite}

\subsection{The cyclic step}
Continue with Theorem~\ref{w34:th:kernel}. Suppose a projective map on
$K$ has a lift $U$ on $H$. Choose $t$ above a generator of $Q$
and $T$ above $c(t)$. There is a character $\chi$ of $H$ given by
\[
       TU(h)T^{-1}=\chi(h)U(tht^{-1}).
\]
The matrices $T^\ell$ and $U(t^\ell)$ differ by a scalar.
Substitution of $t^\ell$ and iteration on $h\in H$ give, respectively,
\[
 \chi(t^\ell)=1,\qquad
 \prod_{j=0}^{\ell-1}\chi(t^jht^{-j})=1 .
\]
These say exactly that \eqref{w34:eq:det} is trivial on $t$ and on $H$.

Consequently $\Phi(\chi)$ is trivial on $C_F=C_E^\Gamma$,
the equality following from Hilbert 90 applied to $E^\times$.
For a generator $\sigma$ of $\Gamma$ consider
\[
  \delta_\sigma:C_E\longrightarrow C_E,\qquad
  y\longmapsto\sigma(y)y^{-1},\qquad
  \ker\delta_\sigma=C_F.
\]
The image is compact. Indeed the positive
norm direction splits by a fixed real factor and the norm-one
subgroup is compact. Thus $\Phi(\chi)$ induces a continuous character
on this image. Extending it to $C_E$ by character extension for
locally compact abelian groups expresses $\Phi(\chi)$ as a ratio
of conjugates of one character.

Use equivariance in Theorem~\ref{w34:th:kernel} and \eqref{w34:eq:mult}.
We need no prior agreement on generators. For some character $\eta$ of $H$
and $0\le j<\ell$ we have
\[
 \chi(h)=\eta(t^jht^{-j})/\eta(h)
        =\psi(tht^{-1})/\psi(h),\qquad
 \psi(h)=\prod_{i=0}^{j-1}\eta(t^iht^{-i}).
\]
Set $U'=\psi U$. The choice of $\psi$ gives
\[
 TU'(h)T^{-1}=\psi(h)\chi(h)U(tht^{-1})=U'(tht^{-1}).
\]
Rescale $T$ so that $T^\ell=U'(t^\ell)$.
The relations give a lift on all of $K$, continuous on every
open coset.

For a solvable quotient, proceed down a prime cyclic
series to construct the successive dictionaries using
Theorem~\ref{w34:th:kernel}, then back up to descend the lift.

\subsection{Arbitrary finite quotients}
In the all-field version use a common group over $\mathbb Q$ with
a surjection $g$ onto the absolute Galois group and open inverse
images of finite stabilizers. For each number field $L$ in the
fixed algebraic closure, $K_L=g^{-1}(\Gamma_L)$ has
$\mathcal D(L,K_L)$, where $\Gamma_L$ is the absolute Galois
group of $L$. Every finite-image unitary module of $K_L$ factors
through a continuous Artin representation of $\Gamma_L$.
These are the parts of the common datum and of the bijection
and Galois clauses of \cite{w34:GL} that we use.

Let $N$ be the core of the given finite-index open subgroup in
$K_F$, and $A=K_F/N$. Apply the finite-image clause to the faithful
regular representation of $A$ pulled back to $K_F$. Surjectivity
of $g$ identifies $A$ with a finite Galois quotient, with the same
kernel after pullback. In particular the preimage $J_q$ of each
Sylow $q$-subgroup of $A$ is a field group $K_L$, even if $L/F$
is nonnormal.

A lift on $N$ descends to $J_q$ by the solvable case applied
over $L$. On the preimage of $J_q$ in $E_c$ this gives a character
of weight $1$. Its induction to $E_c$ has determinant of weight
$[K_F:J_q]$, since a central scalar acts by itself on each coset
line. Write $d_q=[K_F:J_q]$. For each prime $q\mid n$ we have
$q\nmid d_q$, whence
\[
 \gcd\bigl(n,\{d_q:q\mid n\}\bigr)=1,\qquad
 b n+\sum_{q\mid n} b_q d_q=1
\]
for suitable integers $b,b_q$, where $q$ ranges over primes.
Taking the corresponding powers of the determinant characters
gives weight $1$. This proves Theorem~\ref{w34:th:descent},
the reverse implication being restriction.
\hfill$\square$

\smallskip
\noindent\emph{Example in degree $6$.}
Suppose the quotient $A$ in this argument is the alternating
group $A_5$ and $n=6$. Its order is $60$. The Sylow subgroups
for $2$ and $3$ have orders $4$ and $3$, giving the two indices
in Figure~\ref{w34:fig:sylow}. If $\chi_{15}$ and $\chi_{20}$ denote
the two induced determinants, the required character on $E_c$ is
\[
   (x,U)\longmapsto
   \det(U)\,\chi_{15}(x,U)\,\chi_{20}(x,U)^{-1}.
\]
Indeed $z^6z^{15}z^{-20}=z$. This illustrates the descent from a
lift on $N$ without presupposing a solvable quotient $K_F/N$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[kfig]
\node (top) at (2.35,3.18) {$K_F$};
\node (bot) at (2.35,.18) {$N$};
\node[fill=KWash,inner xsep=7pt] (l) at (.74,1.68) {$J_2$};
\node[fill=KSand,inner xsep=7pt] (r) at (3.96,1.68) {$J_3$};
\draw[draw=KTeal,line width=.85pt] (top)--node[above left,knote] {$15$} (l)
 --node[below left,knote] {$4$} (bot);
\draw[draw=KOchre,dashed,line width=.85pt] (top)--node[above right,knote] {$20$} (r)
 --node[below right,knote] {$3$} (bot);
\node[knote] at (2.35,1.68) {$60$};
\draw[kaux] (5.05,-.05)--(5.05,3.43);
\begin{scope}[shift={(5.71,.10)},x=.225cm]
\node[khead] at (10.5,3.05) {Combining scalar weights};
\draw[kaux] (0,.16)--(21,.16);
\foreach \i in {0,1,6,21}{
  \draw[kaux] (\i,.08)--(\i,.24);
}
\node[knote,anchor=north east] at (.45,.12) {$0$};
\node[font=\footnotesize\bfseries,text=KTeal,anchor=north west] at (.57,.12) {1};
\node[knote,below] at (6,.12) {$6$};
\node[knote,below] at (21,.12) {$21$};
\draw[karr] (0,2.32)--node[above,knote] {$+6$} (6,2.32);
\draw[kaux,densely dotted] (6,2.32)--(6,.22) (21,1.59)--(21,.22);
\draw[karr] (6,1.59)--node[above,knote] {$+15$} (21,1.59);
\draw[->,draw=KOchre,dashed,line width=.95pt] (21,.86)--node[above,knote] {$-20$} (1,.86);
\draw[kaux] (1,.83)--(1,.24);
\fill[KTeal] (1,.16) circle[radius=1.8pt];
\end{scope}
\end{tikzpicture}
\caption{Descent through two Sylow preimages. The edge labels are
subgroup indices. The top two indices supply new weights, and
the original determinant supplies $6$.}
\label{w34:fig:sylow}
\end{figure}

\begin{corollary}\label{w34:cor:connected}
Under the all-field input let $J$ be the compact closure of the
image of $c$. Pass to the field cut out by the finite quotient
$J/J^\circ$. The new closure is $J^\circ$ and the lift exists
there if and only if it exists over $F$. In particular every
finite-image $c$ lifts. Under $\mathcal D(F,K)$ alone the same
conclusions hold on the inverse image of $J^\circ$ when $J/J^\circ$
is solvable.
\end{corollary}

\begin{proof}
The component group is finite and each component is open, so
density gives both surjectivity onto the quotient and density on
the identity component. Apply Theorem~\ref{w34:th:descent}.
\end{proof}

For example, a monomial three-space has a permutation quotient
in the solvable group $S_3$. On the kernel the diagonal projective
action lifts by dividing every entry by the first, via
\[
 [\operatorname{diag}(a,b,c)]\longmapsto
          \operatorname{diag}(1,b/a,c/a).
\]
Thus the lift
already exists over the original field with the one-field input.
The same argument applies to monomial six-spaces with solvable
permutation image, and to all monomial six-spaces under the
all-field input.

\subsection{Which connected group?}
Let $B$ be the compact closure of the diagonal image of $K_F$
in all its continuous finite-dimensional unitary representations.
The projective map extends to $B$ by the faithful conjugation
action on matrices. Under the all-field input,
\begin{equation}\label{w34:eq:B}
  c\text{ lifts on } K_F\quad\Longleftrightarrow\quad
  c\text{ lifts on } B^\circ .
\end{equation}
Indeed any lift extends to $B$. A lift on $B^\circ$ factors through
the identity component of some compact Lie image $M$ obtained
using finitely many coordinates including $c$. The preimage of a
small neighborhood of $1$ in $\U(n)$ containing no nontrivial
subgroup contains the kernel of the projection restricted to $B^\circ$,
by the product topology. The lift kills
this kernel, and the induced map is continuous by compactness.
The projection maps $B^\circ$ onto $M^\circ$ since $B/B^\circ$ is
profinite and its compact group quotients are profinite. Pull back
to the inverse image of $M^\circ$ and use Theorem~\ref{w34:th:descent}.

This explains why a check on the image of $c$ alone can miss a
lift. For instance the identity on $\PU(3)$ has no unitary section,
as pulling one back to $\SU(3)$ would give the defining action up
to a character and also kill its nontrivial center. A projective
map with that same image can have a lift on its source.

\section{A common cuspidal test}\label{w34:sec:rank}

Use the connected reductions of \cite[\S4]{w34:VI}. We write $J$ for
the connected image closure, $S$ for its simply connected cover
and $W$ for the indicated irreducible linear action of $S$ whose
projectivization gives the inclusion $J\subset\PU(n)$. In the last
row we identify $\PSO(6)$ with $\PU(4)$ using the exterior square.
Let $D$ denote the complexified adjoint representation pulled back
along the dense map $c$, and also its corresponding system.
It is irreducible since the complex Lie algebra is simple.

\begin{center}
\begin{tabular}{@{}clllrr@{}}
\toprule
Target & $J$ & $S$ & $W$ & $\dim D$ & $p$\\
\midrule
$E_6$ & $\PU(3)$ & $\SU(3)$ & defining & $8$ & $3$\\
$E_6$ & $\PU(6)$ & $\SU(6)$ & defining & $35$ & $3$\\
$E_7$ & $\PU(6)$ & $\SU(6)$ & defining & $35$ & $2$\\
$E_7$ & $\PSp(3)$ & $\Sp(3)$ & defining & $21$ & $2$\\
$E_7$ & $\PSO(6)$ & $\SU(4)$ & $\ext^2\C^4$ & $15$ & $2$\\
\bottomrule
\end{tabular}
\end{center}

\begin{theorem}\label{w34:th:rank}
Assume $\mathcal D(F,K)$ and the pole test of \cite[\S1]{w34:VI}. In every row, $c$ lifts
if and only if there is a unitary cuspidal representation $V$
of $\GL_{6}(\A_F)$ for which
\begin{equation}\label{w34:eq:pole}
       L^{\mathcal S}(s,D^\vee\otimes V\otimes V^\vee)
       \quad\text{has a pole at }s=1
\end{equation}
for a sufficiently large finite set $\mathcal S$.
The equivalence itself requires neither a weight hypothesis nor
the lifting lemma for $\PU(2)$.
\end{theorem}

By the pole test, \eqref{w34:eq:pole} means that $D$ occurs in
$\End(V)$. The product is specified by its good factors using the
dictionary. In particular, no good class of the auxiliary cusp $V$
has been prescribed individually.

\subsection{The simple factor seen by a cusp}
Form the compact closure $M\subseteq J\times\U(V)$ of the joint
image. Then $M^\circ$ maps onto $J$. Of the simple factors of
the simply connected cover of its derived group, exactly one
projects nontrivially to $J$. Indeed the images of the simple
ideals are commuting ideals, and the center maps trivially.
Identify this factor with $S$ by the covering of $J$.
Its image is normal in $M$, by uniqueness. Conjugation by $m\in M$
acts there by the inner action of a lift $s\in S$ of its $J$-coordinate,
first on the Lie algebra by the projection isomorphism and then
on the connected group. Every $S$-isotypic subspace is thus
$M$-invariant. Irreducibility gives
\[
      V|_S=W_\lambda\otimes\C^r
\]
for a single irreducible $W_\lambda$. This factor is nontrivial
exactly when $D$ occurs in $\End(V)$. If trivial it excludes $D$
on restriction. Otherwise the differential is injective and
equivariant under all of $M$, giving the required inclusion.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[kfig]
\node[khead] at (1.8,2.5) {Simple factor};
\node[khead] at (5.55,2.5) {Degrees at most $6$};
\node[khead] at (9.3,2.5) {Possible partitions};
\foreach \y/\g/\d/\p in {1.85/{\SU(3)}/{3,\ 6}/{3+3,\ 6},1.19/{\SU(4)}/{4,\ 6}/{6},.53/{\SU(6),\ \Sp(3)}/{6}/{6}} {
  \node (s) at (1.8,\y) {$\g$};
  \node[fill=KWash,minimum width=2.15cm,inner sep=3pt] (t) at (5.55,\y) {$\d$};
  \node[fill=KSand,minimum width=2.15cm,inner sep=3pt] (u) at (9.3,\y) {$\p$};
  \draw[karr] (3.17,\y) -- (t);
  \draw[karr] (t) -- (u);
}
\end{tikzpicture}
\caption{Restriction of a cuspidal witness of rank $6$. Only
repetitions of one irreducible degree are allowed. This rules out
the four-space in the middle row and leaves a possible multiplicity
of $2$ only in the first row.}\label{w34:fig:degrees}
\end{figure}

\subsection{Proof of Theorem~\ref{w34:th:rank}}
Suppose first that \eqref{w34:eq:pole} holds. Write
$P=\{(x,s)\in K\times S:c(x)=\bar s\}$.
On $P$ the matrix $V(x)$ has form $W_\lambda(s)\otimes B(x,s)$
by the conjugation calculation and Schur's lemma. The matrices $B$
form a continuous unitary representation of $P$ of degree $r$.
If $\theta$ is the central character of $W_\lambda$, the character
$(\det B)^{-1}$ on $P$ restricts to $\theta^r$ on $Z(S)$.

For $\dim V=6$ the only possibilities are as follows, up to duality.
An exponent $e$ denotes $z\mapsto z^e$ on the indicated center.
\begin{center}
\begin{tabular}{@{}lccccc@{}}
\toprule
$S$ & $|Z(S)|$ & $W_\lambda$ & $r$ & $\theta^r$ exponent & Needed\\
\midrule
$\SU(3)$ & $3$ & $\C^3$ & $2$ & $2$ & $1$\\
$\SU(3)$ & $3$ & $\Sym^2\C^3$ & $1$ & $2$ & $1$\\
$\SU(6)$ & $6$ & $\C^6$ & $1$ & $1$ & $1$\\
$\Sp(3)$ & $2$ & $\C^6$ & $1$ & $1$ & $1$\\
$\SU(4)$ & $4$ & $\ext^2\C^4$ & $1$ & $2$ & $2$\\
\bottomrule
\end{tabular}
\end{center}
Indeed $\dim W_\lambda$ divides $6$ as in Figure~\ref{w34:fig:degrees}. By the Weyl dimension formula \cite[Proposition~26.8]{w29:addCEtingof}, the fundamental degrees in the four types $A_2,A_5,C_3,A_3$
are respectively $(3,3)$, $(6,15,20,15,6)$, $(6,14,14)$ and
$(4,6,4)$. Dimensions increase strictly with each Dynkin label.
In $A_2$ the two doubles have degree $6$ and the mixed pair has
degree $8$. In $A_3$ doubling an end gives $10$, and taking both
ends gives $15$. This exhausts the table.

Choose an integer $k$ with $(\theta^r)^k$ equal to the central
character of $W$. In the first row, for instance, $r=2$ and
$k=2$ work because
\[
             z\in\mu_3\quad\Longrightarrow\quad
             (z^2)^2=z^4=z.
\]
The second row uses the same exponent $k$. The last three rows
allow $k=1$. Replacing $W_\lambda$ by its dual negates $k$.

An explicit lift is therefore
\[
 \chi(x,s)=(\det B(x,s))^{-k},\qquad
 \widetilde c(x)=\chi(x,s)^{-1}W(s).
\]
The two central characters cancel. This quotient kills $Z(S)$
and descends to a continuous lift on $K$, since $P\to K$ has
local sections.

Conversely, a lift on a six-space is already irreducible by
projective density. On a three-space take its symmetric square,
also irreducible by density and the irreducibility of
$\Sym^2\C^3$ for $\SU(3)$. In either case the equivariant
differential embeds $D$ in the endomorphisms. The corresponding
unitary cusp of rank $6$ satisfies \eqref{w34:eq:pole}.
\hfill$\square$

\begin{corollary}
Equivalently, there exist an integer $1\le d\le 6$ and a unitary
isobaric system of rank $d$ satisfying the same pole condition.
\end{corollary}
\begin{proof}
In the joint compact closure some irreducible constituent must
have nontrivial $S$-action. Otherwise $S$ acts trivially on every
endomorphism. Run the argument on that constituent, even if the
original pole came from a mixed pair. The table acquires only
the defining three-space of $\SU(3)$ with $r=1$ and the defining
four-space of $\SU(4)$ with $r=1$, up to duality. The former
supplies exponent $1$ and the latter supplies exponent $2$ by
squaring. The converse follows from the theorem.
\end{proof}

The bound $6$ reflects the smallest nontrivial degree in types
$A_5$ and $C_3$. In those rows no lower rank can see the adjoint
in its endomorphisms. This is a statement about the test for a
given dense map. It asserts no existence of dense maps.

\subsection{How far can the minimum jump?}
Let $m(D)$ be the smallest rank of a unitary cusp with $D$ in its
endomorphisms. Such a rank exists since the adjoint representation
embeds in its own endomorphisms by the bracket.

\begin{proposition}\label{w34:prop:jump}
Retain the indicated weights $p$ and now use the lifting lemma
for $\PU(2)$. The following are necessary values, without any
claim that all alternatives are realized arithmetically.
In the last row $a$ is the underlying map to $\PU(4)$.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
$J$ & $p$ & $c$ lifts & $c$ fails to lift\\
\midrule
$\PU(3)$ & $3$ & $3$ & $8$\\
$\PU(6)$ & $3$ & $6$ & $18$ or $20$\\
$\PU(6)$ & $2$ & $6$ & $15$\\
$\PSp(3)$ & $2$ & $6$ & $14$\\
$\PSO(6)$ & $2$ & $4$ if $a$ lifts, else $6$ & $15$\\
\bottomrule
\end{tabular}
\end{center}
\end{proposition}

\begin{proof}
For the upper bounds in the first and last rows use $D$. For
$\PU(6)$ use $\ext^p$ of the tautological action on $E_c$ divided
by the weight-$p$ character. For $\PSp(3)$ take the primitive
exterior square. Each action descends, is irreducible by density
and contains $D$ in its endomorphisms by differentiation.
A lift supplies its own degree as a bound, as does a lift of $a$.

To obtain the lower bounds, return to $W_\lambda\otimes\C^r$.
When $r=2$, the matrices $B$ define a projective two-space on $K$.
Divide $B$ by its unitary lift from $K$. The resulting scalar
character on $P$ extends $\theta^{-1}$, so in this case we recover
$\theta$ itself. For the ranges needed below, the Weyl formula gives
the following nontrivial degrees with central exponents as subscripts,
up to duals.
\[
\begin{array}{ccl}
 S & \text{cutoff inclusive}& \text{degrees}\\
 \SU(3)&8&3_1,\ 6_2,\ 8_0\\
 \SU(4)&15&4_1,\ 6_2,\ 10_2,\ 15_0\\
 \SU(6)&20&6_1,\ 15_2,\ 20_3\\
 \Sp(3)&14&6_1,\ 14_0,\ 14_1
\end{array}
\]
Monotonicity along the fundamental rays bounds the labels by
$(2,2)$, $(2,1,2)$, $(1,1,1,1,1)$ and $(1,1,1)$, respectively.
For each tuple $(a_i)$ in these boxes, use the dimension formula
and compute the central exponent by
\[
              e\equiv\sum_i i a_i\pmod{|Z(S)|}.
\]
For example, the two fundamental representations of degree $14$
in type $C_3$ have exponents $2\equiv0$ and $3\equiv1$ modulo $2$.

We read off the exclusions one group at a time.

\smallskip
\noindent\emph{The three-space and the weight-$2$ cases.}
Below $8$ in the first row the types $3,6$ force a lift. Below
$15$ and $14$ in the weight-$2$ unitary and symplectic rows only
type $6$ with $r\le2$ can occur, again forcing a lift. In the last
row below $15$, type $4$ with $r\le3$ lifts $a$ since an odd
exponent generates the character group of $\mu_4$, and $r=2$
was handled above. Types $6,10$ give exponent $2$ and lift $c$.

\smallskip
\noindent\emph{The weight-$3$ six-space.}
For $\PU(6)$ with $p=3$, below $20$ the type $15$ supplies
exponent $2$, which together with $3$ gives $1$. Type $6$ with
$r\le2$ lifts $c$. Only $r=3$ remains, giving rank $18$.
\end{proof}

There is an exact interpretation of $18$ in the nonlifting case.
It occurs precisely when some $b:K\to\PU(3)$ makes $c\otimes b$
lift. Indeed the multiplicity space above supplies $b$, after
duality if needed. In the decomposition of Section~4.1,
\[
   \dim V=6\cdot3,\qquad
   [V(x)]=c(x)\otimes b(x),\qquad b(x)=[B(x,s)] .
\]
Changing the lift $s$ of $c(x)$ changes $B(x,s)$ only by a scalar.

Conversely such a $b$ cannot lift, since
dividing out a linear second factor would give a lift of $c$.
It is therefore projectively irreducible, since an invariant line
would normalize the scalars.

In the joint closure with the tensor lift, the distinguished
$\SU(6)$ factor acts trivially on $b$ by
simplicity and dimension. On the tensor lift it acts by the
defining representation on the first factor, since any scalar
discrepancy would be a character of $\SU(6)$. The commutant of
the full action is consequently the commutant of the second
projective action, which consists of scalars. This gives an
irreducible witness of rank $18$ and the proposition gives minimality.

\section{Triality at real places}

We give a refinement for the $\PU(3)$ row. We retain the
hypotheses, packet comparisons and split twisted trace calculation
of \cite[Theorem~1.2, \S5 and Appendix~A]{w34:VI}, including the
preprint inputs \cite{w33:GST,w33:Tak}. Put $\Pi=D$, the cuspidal
eight-dimensional adjoint system. Denote its local parameter by
$\phi_{\Pi_v}$ on the Weil group at infinity and on the Weil
group times the Deligne $\SL_2(\C)$ at a finite place.

\begin{theorem}\label{w34:th:real}
Over any number field, failure to lift the dense map to $\U(3)$
implies that at every place $v$ there is a $G_2$ parameter
$\phi_v$ with
\begin{equation}\label{w34:eq:local}
                 \phi_{\Pi_v}\simeq 1\oplus\Std_7\circ\phi_v .
\end{equation}
With the pinned Whittaker normalizations of \cite[\S\S14--16]{w33:Tak}
there is then a locally generic cusp on split $G_2$ of cuspidal
multiplicity $2$ satisfying the good-place comparison of
\cite[Theorem~1.2]{w34:VI}.
\end{theorem}

\begin{proof}
Fix the infinitesimal character $\zeta$, the standard family of
$\Pi$ and a sufficiently large set $\mathcal S=\mathcal S_\infty
\sqcup\mathcal S_f$. The twisted distribution $I$ of
\cite[(17.1)--(17.2)]{w33:Tak} is nonzero and has a finite twisted
character expansion \emph{on the split component}, by \cite[\S5]{w34:VI}.
In the absence of a lift the $\SL_3$ term vanishes. The identity
on the whole space therefore expresses $I$ as the transfer of
the stable ordinary cuspidal trace for $G_2$. We must justify
finiteness on that whole space before applying \cite[Lemma~17.1]{w33:Tak}.

Work first with finite sums of product tests, compactly supported
and smooth, bi-$K$-finite at infinity for the relevant maximal
compact subgroups. There is a single component at finite places
and the archimedean components can be tested independently
\cite[Lemma~2.15 and \S3]{w33:GST}. For a fixed finite test $b$ put
$D_b(a)=I(a\otimes b)$. Two facts about these distributions suffice.

\smallskip
\noindent\emph{Finite dimension.}
Fixing $\zeta$ leaves only finitely many irreducibles
at infinity across all components. Choose one compact
type in each. The test $b$ is bi-invariant under a compact open
subgroup. Finiteness on each resulting Hecke type in (17.2)
gives a finite sum of twisted archimedean characters for $D_b$,
by the argument in \cite[Lemma~2.8 and p.~36]{w33:GST}.
In particular,
\[
 X=\operatorname{span}\{D_b:b\text{ a finite test}\},\qquad
                 \dim X<\infty .
\]
The level of $b$ may vary.

\smallskip
\noindent\emph{Injectivity on split tests.}
Fix a representative of the transfer of $b$, using its own compact
open stabilizer. The same argument on the right of (17.1) gives
a finite archimedean sum. The infinitesimal fibers are finite,
since the dual Cartan map is injective before taking finite Weyl
orbits. Stability in each variable gives a sum of products of
stable packet characters as in \cite[\S14.2]{w33:Tak}, initially
allowing full standard modules. Indeed one can extract coefficients
by testing against the independent characters in all other variables.

By \cite[Proposition~19.2]{w33:Tak} each such local factor transfers
nontrivially already on split tests. Every term of that transfer
in the twisted standard-character basis has standard parameter
$1\oplus\Std_7\circ\phi_v$, which determines $\phi_v$.
Different product parameters consequently have disjoint nonempty
supports on split tests. For $D\in X$ we obtain
\[
 D|_{\rm split}=0\quad\Longrightarrow\quad
 \text{every coefficient vanishes}\quad\Longrightarrow\quad D=0.
\]

\smallskip
\noindent\emph{Recovering the distribution.}
Choose a basis $D_1,\ldots,D_m$ of $X$. Injectivity supplies
split archimedean tests $a_i$ with $D_j(a_i)=\delta_{ij}$,
allowing finite linear combinations of product tests. Thus
\begin{equation}\label{w34:eq:interp}
                 I(a\otimes b)=\sum_{i=1}^m D_i(a)\,I(a_i\otimes b).
\end{equation}
Every $D_i$ is a finite archimedean character sum. Each function
$b\mapsto I(a_i\otimes b)$ is a finite twisted character sum
by the split calculation. This is the required finite expansion
of the distribution. It extends by density, and its individual
products need not be global constituents.

Figure~\ref{w34:fig:interpolate} records where the split calculation
enters. The tests $a_i$ work simultaneously at every finite level.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[kfig]
\node[khead] at (1.3,2.75) {All components};
\node[khead] at (5.45,2.75) {Split tests};
\node[khead] at (9.6,2.75) {Coordinates};
\node[fill=KWash,minimum width=2.3cm,minimum height=8mm] (a) at (1.3,2) {$D_b\in X$};
\node[fill=KWash,minimum width=2.3cm,minimum height=8mm] (b) at (5.45,2) {$D_b|_{\rm split}$};
\node[fill=KSand,minimum width=2.5cm,minimum height=8mm] (c) at (9.6,2) {$(I(a_i\otimes b))_i$};
\draw[karr] (a)--node[above,knote]{injective} (b);
\draw[karr] (b)--node[above,knote]{evaluate} (c);
\draw[->,draw=KOchre,line width=.85pt] (c.south) -- (9.6,.68)
   -- node[above,font=\footnotesize,fill=white,inner sep=1pt] {$\displaystyle (z_i)_i\longmapsto \sum_i z_i D_i$}
   (1.3,.68) -- (a.south);
\end{tikzpicture}
\caption{Recovering the full distribution. The lower arrow is the
inverse on the displayed finite-dimensional space. Its construction
uses independence of the transferred characters on split tests.}
\label{w34:fig:interpolate}
\end{figure}

Now \cite[Lemma~17.1]{w33:Tak} gives finiteness of the $G_2$ trace.
Restrict again to split tests. The disjoint-support argument of
\cite[\S5]{w34:VI}, using \cite[Proposition~19.2]{w33:Tak} at all places
in $\mathcal S$, forces a single stable parameter tuple satisfying
\eqref{w34:eq:local}. Enlarge $\mathcal S$ to include any given place.

\smallskip
\noindent\emph{Counting the copies.}
The multiplicity calculation of \cite[Appendix~A]{w34:VI} now
takes place entirely on the split component. The generic twisted
trace there has value $2$, and the transfer of the stable product
has Whittaker value $1$ by \cite[Proposition~16.3]{w33:Tak}. Thus its
coefficient is $2$. The generic member has coefficient $1$ locally,
including the irreducible standard modules covered by
\cite[Proposition~19.2]{w33:Tak}. Enlarging $\mathcal S$ one place at
a time as in that appendix identifies both copies at every remaining
spherical place, proving the claim.
\end{proof}

In particular, at a single place the absence of a trivial summand
in the full parameter of $\Pi$ forces a lift. The eigenvalue $1$
of one Frobenius matrix at a good place cannot decide this test.
The putative cusp $\tau$ would satisfy
\[
   L^{\mathcal S}(s,\Pi)
    =\zeta_F^{\mathcal S}(s)L^{\mathcal S}(s,\tau,\Std_7).
\]
The left side is regular and nonzero at $1$. Counting zeros
positively and poles negatively gives
\[
 0=-1+\operatorname{ord}_{s=1}L^{\mathcal S}(s,\tau,\Std_7).
\]
Thus the partial standard product for $\tau$ would have a
simple zero there.
Local genericity alone supplies no nonzero global Whittaker period.

\section{Scope and verification}

Under the all-field hypothesis, we first pass to the identity component
of the image by Corollary~\ref{w34:cor:connected}. We apply the reductions
of \cite[\S4]{w34:VI} over that field, with their arithmetic inputs.
For example, a three-space with a projectively invariant line lifts
by normalizing on that line. The $3+3$ case of a six-space of
weight $3$ is tested on either three-plane. For a remaining
connected row, Theorem~\ref{w34:th:rank} gives an equivalent pole test.
If the intervening lift exists, Theorem~\ref{w34:th:descent} descends
it and the construction of \cite[\S2]{w34:VI} produces the required
weak realization.

The remaining universal assertion for this strategy is the
existence of the witness of Theorem~\ref{w34:th:rank} for every
admissible dense map in the table over the required fields.
In the $\PU(3)$ case one could instead rule out the cusps of
Theorem~\ref{w34:th:real}. Neither assertion is established here.
Failure of a projective lift for an individual parameter would
leave open other constructions of an automorphic representation
with those specific ambient classes.

\subsection{Recovering a pairing from tests}
We isolate the linear algebra of

\eqref{w34:eq:interp}. For a bilinear pairing over a field, assume
the space of slices in the first variable is finite-dimensional
and restriction to the chosen test subspace is injective on it.
We construct dual tests there and recover the pairing. If the
slices and the restricted evaluations belong to the respective
spans of two given families of linear forms, the pairing has a
finite expansion in products from those families. The analytic
inputs establishing these hypotheses in Section~5 are separate.

\subsection{Commutation in the spin argument}
We extend the finite group argument

of \cite{w34:II}. For any real inner product space of dimension at
most $4$, two elements of $7$-power order in a finite subgroup
of the orthogonal or projective orthogonal group commute.

In dimension $4$ we identify the space with $\mathbb H$. A
reflection reverses the ternary product $xy^{-1}z$ for $y\ne0$.
Every linear isometry preserves or reverses it, so an element of odd order
preserves it. On the preserving subgroup the two maps
\[
   L_g(x)=g(x)g(1)^{-1},\qquad R_g(x)=g(1)^{-1}g(x)
\]
give actions fixing $1$. They restrict to the imaginary three-space.
To see the two actions separately, take $g(x)=a x b^{-1}$ for unit
quaternions $a,b$. Such a map preserves $xy^{-1}z$, and
\[
  g(1)=ab^{-1},\qquad L_g(x)=axa^{-1},\qquad R_g(x)=bxb^{-1}.
\]
Figure~\ref{w34:fig:imaginary} evaluates these formulas at $a=i,b=j$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[kfig]
\foreach \x/\u/\v/\w/\a in {2.55/i/j/k/L,8.05/j/k/i/R}{
 \begin{scope}[shift={(\x,1.99)}]
 \node[khead] at (0,2.04) {$\a_g$\enspace fixes $\u$};
 \draw[kaux,fill=KWash] (0,0) ellipse (1.64cm and .76cm);
 \draw[->,draw=KTeal,line width=.95pt] (0,-1.16)--(0,1.43)
    node[right,font=\footnotesize] {$\u$};
 \draw[draw=KRule,densely dashed] (-1.64,0)--(1.64,0)
   (-.82,-.658)--(.82,.658);
 \draw[->,draw=KOchre,line width=.95pt] (1.64,0)
    arc[start angle=0,end angle=180,x radius=1.64cm,y radius=.76cm];
 \draw[->,draw=KOchre,densely dashed,line width=.95pt] (.82,.658)
  .. controls (1.58,.19) and (.9,-.85) .. (-.82,-.658);
 \draw[fill=white,draw=KOchre] (1.64,0) circle[radius=1.6pt]
    (.82,.658) circle[radius=1.6pt];
 \node[font=\footnotesize,right] at (1.68,0) {$\v$};
 \node[font=\footnotesize,left] at (-1.67,0) {$-\v$};
 \node[font=\footnotesize,above right] at (.8,.69) {$\w$};
 \node[font=\footnotesize,below left] at (-.81,-.66) {$-\w$};
 \end{scope}}
\draw[kaux] (5.3,.27)--(5.3,4.27);
\node[knote] at (2.55,.38) {$\operatorname{diag}(1,-1,-1)$};
\node[knote] at (8.05,.38) {$\operatorname{diag}(-1,1,-1)$};
\end{tikzpicture}
\caption{Two half-turns obtained from $g(x)=ixj^{-1}$. Each
fixes the vertical axis and negates the perpendicular plane.
The matrices use the same ordered basis $(i,j,k)$ in both panels.
This example illustrates the actions for a general preserving
isometry, before imposing the odd-order hypothesis.}
\label{w34:fig:imaginary}
\end{figure}

For any preserving $g$, fixing both actions pointwise would force
\[
          g(x)=xg(1)=g(1)x\quad (x\in\mathbb H).
\]
A central unit quaternion is real, hence $g(1)=\pm1$.
Conversely both scalar signs act trivially, so the common
kernel is exactly $\{\pm I\}$.

Commutation
on the two three-spaces therefore gives commutation up to sign.
If $uv=\varepsilon vu$ with $\varepsilon=\pm1$ and $u$ has
odd order $d$, then
\[
 u^2v=\varepsilon^2vu^2=vu^2,\qquad
                   u=(u^2)^{(d+1)/2}.
\]
Thus $u$ itself commutes with $v$. For the projective assertion
take the finite inverse image of the given subgroup in the
orthogonal group. If a projective element has order $7^a$,
the $7^a$th power of any representative is $\pm I$. Changing the
sign if necessary gives a representative of $7$-power order.
Apply the orthogonal assertion and project back.

The corollary on the unique quadratic line still takes
the comparison, quotient, invariant form and real realization
data in the proof. The arithmetic theorems also require their stated arithmetic hypotheses.

\KMfinish
\KMstart{35}
\def\KMchap{35}\def\KMguide{kmpart8}\def\KMpart{VIII}\def\KMrunning{Algebraic adjoint parameters}\def\KMbridge{Descent lets us work over extensions. We start with the action on endomorphisms, where conjugation by a scalar is trivial. When this action is \(L\)-algebraic, we use additional reciprocity and conjugation hypotheses to recover a linear lift.}
\def\chaptername{Chapter 35\space\textperiodcentered\space\S}
\KMarticle
\KMreset{corollary}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{remark}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother


\definecolor{KInk}{gray}{0}
\colorlet{KTeal}{KMteal}
\colorlet{KOchre}{KMrust}
\definecolor{KMuted}{gray}{0.2039}
\definecolor{KRule}{gray}{0.5451}
\colorlet{KWash}{KMmint}
\colorlet{KSand}{KMsand}
\tikzset{
  kfig/.style={x=1cm,y=1cm,font=\small,text=KInk,
    line width=.62pt,line cap=round,line join=round,>={Stealth[length=4.2pt,width=3.6pt]}},
  khead/.style={font=\sffamily\bfseries\footnotesize,text=KTeal},
  knote/.style={font=\footnotesize,text=KMuted},
  karr/.style={->,draw=KTeal,line width=.82pt},
  kaux/.style={draw=KRule,line width=.45pt}
}

\hypersetup{pdftitle={Projective lifting for algebraic adjoint parameters},pdfauthor={Komorebi P.}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\A}{\mathbb A}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\Ad}{\mathrm{Ad}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\ext}{\mathop{\bigwedge}\nolimits}
\setlength{\emergencystretch}{1em}
\newcommand{\PU}{\mathrm{PU}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\PSO}{\mathrm{PSO}}
\newcommand{\PO}{\mathrm{PO}}
\newcommand{\PSp}{\mathrm{PSp}}
\newcommand{\Std}{\mathrm{Std}}
\newcommand{\der}{\mathrm{der}}
\newcommand{\Sat}{\operatorname{Sat}}
\newcommand{\GSO}{\mathrm{GSO}}
\newcommand{\PGSO}{\mathrm{PGSO}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\BC}{\operatorname{BC}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\U}{\mathrm U}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\Frob}{\mathrm{Fr}}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\Gam}{\Gamma}
\newcommand{\HH}{\widetilde H}
\newcommand{\rh}{\widetilde\rho}
\newcommand{\Qb}{\overline{\mathbb Q}_{\ell}}
\newcommand{\KR}{K_0^+}
\newcommand{\HT}{\mathrm{HT}}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother

\KMbegin

\hypertarget{work35}{}\label{work35}\pdfbookmark[1]{35. Projective lifting for algebraic adjoint parameters — E6 with A2 + A2, A2 + A2 + A1 and A5, and E7 with A5 and A5 + A1}{workmark35}

\title[Projective lifting for algebraic adjoint parameters]{Projective lifting for algebraic\\
adjoint parameters\\[5pt]
\small $E_6$ with $A_2+A_2$, $A_2+A_2+A_1$ and $A_5$\\
\small $E_7$ with $A_5$ and $A_5+A_1$}
\author{Komorebi P.}
\date{December 30, 2026}
\maketitle
\begin{abstract}
We give a conditional lifting theorem for projective unitary parameters of arbitrary rank.
We assume the general linear correspondence over all number fields
used in \hyperlink{work34}{Chapter~34} and additional
arithmetic reciprocity and conjugation statements. When the action on
endomorphisms is $L$-algebraic, we construct a continuous unitary lift.
We pass to a geometric Galois parameter, lift through a central torus
and recover the original projective map by comparing representation
semirings in both directions. One suitable irreducible block suffices.
The result applies in all $5$ remaining Levi positions for this class of inputs.
For arbitrary bounded inputs we isolate the obstruction on a closed
connected subgroup generated by archimedean commutators.
\end{abstract}

\section{What the lifting theorem covers}

Let $F$ be a number field and let $K_F$ be the common parameter group
of \cite{w35:VII}. All parameters and lifts below are continuous group homomorphisms.
For a parameter $c:K_F\to\PU(n)$ write
\[
 B_c(x)A=UAU^{-1},\qquad [U]=c(x),\quad A\in\End(\C^n).
\]
The scalar ambiguity disappears. We call $B_c$ algebraic at infinity
if its unitary isobaric system is $L$-algebraic. In our convention, after
restriction to $\C^\times$ at each infinite place, every character
then has the form $z^a\bar z^{-a}$ with $a\in\Z$.
This condition tests differences of exponents. It makes sense before
we have a global linear lift.

\begin{theorem}\label{w35:th:main}
Assume the inputs in Section~\ref{w35:sec:inputs}. For every $n\geq 1$,
if $B_c$ is algebraic at infinity, then $c$ has a continuous lift
$K_F\to\U(n)$. More generally, after a finite extension it suffices
that one invariant projective block have algebraic endomorphism action.
\end{theorem}

An invariant block is a nonzero subspace preserved by the inverse
image in $\U(n)$ of the projective image over that extension.

\begin{center}
\begin{tabular}{@{}cllcc@{}}
\toprule
Group & Retained roots & Derived type & $n$ & Scalar weight\\
\midrule
$E_6$ & $1,3,5,6$ & $A_2+A_2$ & 3 & 3\\
$E_6$ & $1,2,3,5,6$ & $A_2+A_2+A_1$ & 3 & 3\\
$E_6$ & $1,3,4,5,6$ & $A_5$ & 6 & 3\\
$E_7$ & $2,4,5,6,7$ & $A_5$ & 6 & 2\\
$E_7$ & $1,2,4,5,6,7$ & $A_5+A_1$ & 6 & 2\\
\bottomrule
\end{tabular}
\end{center}

\begin{corollary}\label{w35:cor:levis}
Under the same assumptions and the Levi realization hypotheses of
\cite{w35:V,w35:VI}, each row admits weak realization for every bounded Levi
parameter whose indicated projective coordinate satisfies
the criterion of Theorem~\ref{w35:th:main}. In particular, all $420$ labeled type $A$ positions
in $E_6,E_7,E_8$ are covered for bounded Levi parameters with
$L$-algebraic adjoint action on the Levi.
\end{corollary}
\begin{proof}
In each row the missing coordinate is a projective factor in
\cite[\S2]{w35:VI}. Its trace-free endomorphisms occur in the adjoint
module of the Levi, and the scalars give a trivial line. The theorem
supplies the lift used in that construction. For the remaining $415$
positions use the earlier construction unchanged. The conclusion is one
automorphic realization with the prescribed ambient Satake classes away
from a finite set. We allow subquotients of normalized induction.
\end{proof}

\subsection{Geometric lifting}
Patrikis \cite[Corollary~3.3.2]{w35:Pat} starts from a geometric projective
Galois representation over a totally imaginary field and, conditionally,
gives weak automorphy for $\SL_n$. Here we start from $c$ itself.
We need to reconstruct a geometric parameter and then recover the
given homomorphism up to a single conjugation. Neither regularity nor
polarization is imposed. For arbitrary bounded inputs,
Theorem~\ref{w35:th:arch} locates what is still missing.

\section{Arithmetic inputs}\label{w35:sec:inputs}

\subsection{The standing dictionary}
We use the all-field input of \cite{w35:VII} with the local compatibility
of \cite{w34:GL}. Finite-dimensional continuous unitary representations of
$K_F$ correspond to sums of unitary cusps on general linear groups.
Irreducibles correspond to cusps. We use sums, duals, tensor products,
Ramanujan, compatible restriction over finite extensions, and the
archimedean parameters. Finite component quotients come from field
extensions. By \cite[Theorem~1.1]{w35:VII}, it suffices to construct a
projective map's linear lift after any finite extension.

\subsection{The additional arithmetic assumption}\label{w35:sec:ar}
Fix a prime $\ell$ and a field isomorphism $\iota:\Qb\simeq\C$.
We assume the following classical interpretations of further clauses
in \cite{w34:GL}, over every number field used here.
\begin{enumerate}
\item[(A)] $L$-algebraic isobaric systems correspond to semisimple
geometric $\ell$-adic representations. Geometric means continuous,
unramified outside finitely many places and de Rham above $\ell$.
The correspondence identifies good Satake multisets with geometric
Frobenius eigenvalues via $\iota$, and irreducibles with cusps.
For a unitary algebraic cusp the Hodge--Tate multiset at an embedding
$\tau$ is obtained from the characters $z^a\bar z^{-a}$ at
$\iota\tau$ by taking $-a$ with multiplicities. Each algebraic cusp
becomes unitary tempered after a real norm twist.
\item[(C)] For an $L$-algebraic cusp and $\gamma\in\operatorname{Aut}(\C)$
there is a single conjugate cusp whose full archimedean parameter at
$\gamma e$ equals the original one at $e$, on restriction to $\C^\times$,
for every embedding $e$.
\end{enumerate}
For (A) we use three clauses in the specification,
\texttt{IsobaricReciprocityFor}, \texttt{Matches} and
\texttt{IsExact}. For (C) we use the global assertion
\texttt{ConjugatesUnderAutComplex.Global}. We pass to the
$C$-algebraic normalization and undo the same rank-dependent
shift on both sides. We take these statements as hypotheses.
Our verification does not include their specification.
The arguments of \hyperlink{work34}{Chapter~34} use neither
(A) nor (C).

\subsection{Semiring conventions}
We write $\KR[G]$ for the Grothendieck semiring of finite-dimensional
representations, algebraic for an algebraic group. Addition and multiplication
are induced by direct sum and tensor product. For an abstract group
we identify classes with their semisimplifications, counting every
composition factor with multiplicity. For a connected reductive group $G$
over an algebraically closed field of characteristic zero and an abstract
group $\Gamma$, a semiring homomorphism
\[
             \KR[G]\longrightarrow \KR[\Gamma]
\]
taking irreducibles to irreducibles is pullback along a homomorphism
$\Gamma\to G$, unique up to $G$-conjugacy. Its Zariski closure contains
$G^{\der}$ \cite[Theorem~1.5]{w35:KLV}. If $\Gamma$ is topological,
continuity can be tested using a faithful closed matrix embedding.
Suppose the reconstructed matrix representation is semisimple and
its class has a continuous semisimple representative. Equality of
classes then gives an actual change of basis, proving continuity.
We verify semisimplicity below.

\section{Constructing a geometric parameter}

Pass to a finite extension killing the components of the compact
image closure and containing $\mathbb Q(i)$. Rename it $F$. It is
totally imaginary. Restriction preserves the condition at infinity.
For now assume $B_c$ itself is algebraic at infinity. Let $H$ be
the Zariski closure of $c$ in $\PGL_n$ and put
\[
  \HH=\GL_n\times_{\PGL_n} H,\qquad
  1\longrightarrow\Gm\longrightarrow\HH
       \xrightarrow{q}H\longrightarrow 1.
\]
The compact closure is connected. Its complexification $H$ is connected
reductive, and so is the inverse image $\HH$, since the kernel is a
central torus. We transport groups and algebraic representations between
$\C$ and $\Qb$ using $\iota$. No topological continuity of $\iota$ is used.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[kfig]
\node[khead] at (1.7,2.8) {Unitary side};
\node[khead] at (8.0,2.8) {Galois side};
\foreach \x in {1.7,8.0}{
\draw[rounded corners=4pt,fill=KWash,draw=KRule]
(\x-1.56,1.42) rectangle (\x+1.56,2.3);
\draw[rounded corners=4pt,fill=KSand,draw=KOchre]
(\x-1.56,-.5) rectangle (\x+1.56,.38);}
\node at (1.7,1.86) {$c:K_F\to H$};
\node at (8,1.86) {$\rho:\Gamma_F\to H$};
\node at (1.7,-.06) {$b:K_F\to\HH$};
\node at (8,-.06) {$\rh:\Gamma_F\to\HH$};
\draw[karr] (3.36,1.86) -- node[above,knote]{reciprocity} node[below,knote]{and reconstruction} (6.34,1.86);
\draw[karr] (6.34,-.06) -- node[above,knote]{unitary twists} node[below,knote]{and reconstruction} (3.36,-.06);
\draw[karr] (8,1.38) -- node[right,knote]{lift} (8,.43);
\draw[karr,dashed] (1.7,.43) -- node[right,knote]{$q$} (1.7,1.38);
\end{tikzpicture}
\caption{We construct the solid arrows first. Uniqueness in
\cite[Theorem~1.5]{w35:KLV} closes the dashed side up to a single conjugation.}
\label{w35:fig:square}
\end{figure}

For the passage from Frobenius polynomials to semisimplifications in the next proof, see \cite[Facts~2.5 and~2.27]{w27:Gee2022}.

\begin{lemma}\label{w35:lem:forward}
There is a continuous Zariski-dense geometric map
$\rho:\Gam_F\to H(\Qb)$, where $\Gam_F$ denotes the absolute Galois group.
For each irreducible algebraic $R$ of $H$, the representation
$R\rho$ corresponds under (A) to the unitary cusp of $Rc$.
\end{lemma}
\begin{proof}
The conjugation representation on $\End(\C^n)$ is faithful on $H$.
Every irreducible $R$ occurs in a tensor word in this representation
and its dual. Indeed their matrix coefficients generate the coordinate
algebra by the closed embedding into a general linear group, and
complete reducibility gives the assertion. Hence $Rc$ is algebraic
at infinity. It is irreducible by density, and unitarizable by
compactness. Assign to $R$ the irreducible Galois representation of
its cusp by (A).

Extend additively. For two representations the tensor product of the
assigned Galois modules has the same good characteristic polynomials
as the assignment for their product. This follows from the eigenvalue
rule for tensor products, with a finite exceptional set for this pair.
Chebotarev density and Brauer--Nesbitt identify the semisimplifications.
The assignment is a unital semiring homomorphism. Reconstruction
gives $\rho$. Each pulled-back irreducible has irreducible class and
therefore is irreducible even before semisimplification. In particular
the faithful representation is semisimple, continuous and geometric,
as required.

The closure contains $H^{\der}$. If it is proper, its image in
$H/H^{\der}$ is a proper closed subgroup of a torus. Some nontrivial
character is then trivial on the closure. This would identify its
corresponding cusp with the trivial character by (A), contradicting
density of $c$ and the unitary dictionary.
\end{proof}

\section{The symmetry needed for geometric lifting}

In addition to geometricity, we verify the Hodge--Tate condition of
\cite[Hypothesis~3.2.4]{w35:Pat} for every irreducible algebraic
representation of the connected monodromy group. Compare the
automorphic argument of \cite[Lemma~3.2.6]{w35:Pat}.

\begin{lemma}\label{w35:lem:sym}
Let $R$ be as in Lemma~\ref{w35:lem:forward}. For an embedding
$e:F\hookrightarrow\C$ put $M(e)=\HT_{\iota^{-1}e}(R\rho)$.
Then $M(e)$ depends only on the restriction of $e$ to the maximal CM
subfield $F_{\mathrm{cm}}$, and $M(\bar e)=-M(e)$.
\end{lemma}
\begin{proof}
Write $j$ for complex conjugation. The infinity characters of the
unitary cusp have exponents $(a,-a)$. At $je$ these two exponents
exchange places, giving $M(je)=-M(e)$. For $\gamma\in
\operatorname{Aut}(\C)$ apply (C). The full lists at $\gamma e$ and
$j\gamma e$ for the conjugate cusp have exchanged exponents.
Transporting both back shows that
\[
 M(\gamma^{-1}j\gamma e)=-M(e).
\]
Here the full infinity types are essential. We use both exponents
at each embedding.

Let $L$ be the normal closure of $F$ in $\C$, and $N$ the subgroup of
$\Gal(L/\mathbb Q)$ generated by products of two complex conjugations.
It is normal. Such products preserve $M$. In the quotient all complex
conjugations agree and are central. They act nontrivially on $i$,
so $L^N$ is CM with totally real fixed field under conjugation.
The field $F\cap L^N$ also contains $i$ and is stable under this
central conjugation. Every CM subfield of $F$ lies in $L^N$, since
all complex conjugations induce its canonical involution. Thus
$F_{\mathrm{cm}}=F\cap L^N$. Two embeddings with the same restriction
to this field differ by an element of $N$ on their images, by
$\Gal(L/F_{\mathrm{cm}})=N\Gal(L/F)$. This proves the lemma.
\end{proof}

\begin{center}
\begin{tikzpicture}[kfig]
\draw[line width=1pt,draw=KRule] (.85,.5)--(9.05,.5);
\foreach \x/\y in {.85/{e},4.95/{j_1e},9.05/{j_2j_1e}}{
 \filldraw[KTeal] (\x,.5) circle (2.1pt);
 \node[above] at (\x,.64) {$\y$};}
\node at (.85,-.01) {$M$};
\node[text=KOchre] at (4.95,-.01) {$-M$};
\node at (9.05,-.01) {$M$};
\node[knote] at (2.9,.89) {swap exponents};
\node[knote] at (7,.89) {swap again};
\end{tikzpicture}
\end{center}
Here $j_1,j_2$ can be different complex conjugations. The second
swap proves invariance on the fibers needed for CM descent.

By Lemmas~\ref{w35:lem:forward} and \ref{w35:lem:sym}, the required symmetry
holds with weight $0$ for every irreducible. The field is totally
imaginary and $q$ has central torus kernel. Patrikis's geometric
lifting theorem \cite[Theorem~3.2.10]{w35:Pat} now gives
\[
      \rh:\Gam_F\longrightarrow\HH(\Qb),
             \qquad q\rh=\rho .
\]
We do not assume a lift with trivial determinant or prescribe its
Hodge--Tate weights.

\section{Returning to the original map}

\begin{lemma}\label{w35:lem:back}
There is a continuous homomorphism $b:K_F\to\HH(\C)$ with relatively compact
image such that $qb$ is $H(\C)$-conjugate to $c$.
\end{lemma}
\begin{proof}
For an irreducible algebraic representation $T$ of $\HH$, the module
$T\rh$ is irreducible. In fact the Zariski closure of $\rh$ projects
onto $H$, since its algebraic group image is closed and contains
$\rho(\Gam_F)$. Together with the scalar kernel it therefore generates
$\HH$. The kernel acts by scalars on $T$, so any invariant subspace
for $\rh$ would be $\HH$-invariant.

Apply (A) to $T\rh$. Denote its algebraic cusp by $\Pi_T$. There is a
unique real number $s_T$ for which the twist
$\Pi_T|\det|^{s_T}$ is unitary. At a good place of residue cardinality
$q_v$, every Satake eigenvalue of $\Pi_T$ has absolute value $q_v^{s_T}$.
Assign to $T$ the irreducible continuous unitary representation $V_T$
corresponding to this twist.

Here is why removing the real exponents is compatible with multiplication.
If $T_1\otimes T_2=\bigoplus_T m_T T$, comparison at common good places
gives a disjoint union of multisets
\[
  \operatorname{Spec}(\Pi_{T_1,v})\operatorname{Spec}(\Pi_{T_2,v})
   =\coprod_{T}m_T\,\operatorname{Spec}(\Pi_{T,v}).
\]
The product on the left lists all pairwise products. Taking absolute
values forces
\[
       m_T>0\quad\Longrightarrow\quad s_T=s_{T_1}+s_{T_2}.
\]
Thus the normalized spectra satisfy the same identity. Uniqueness in
the dictionary gives the identity of unitary modules. Extending by
addition yields a unital semiring homomorphism
$\KR[\HH]\to\KR[K_F]$ preserving irreducibles.

Reconstruction gives $b$. Its faithful defining module is completely
reducible with continuous unitarizable constituents by the same
irreducible-class argument as before. This gives continuity and relative
compactness. For every irreducible $R$ of $H$ we have
\[
     (R q)\rh=R\rho,\qquad s_{R q}=0,\qquad V_{R q}\simeq Rc .
\]
Here $R q$ is irreducible by surjectivity and the cusp was already
unitary. The two semiring maps for $qb$ and $c$ agree on every
irreducible of $H$. Uniqueness in \cite[Theorem~1.5]{w35:KLV} gives
one conjugating element.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{w35:th:main}]
Lift the conjugating element of Lemma~\ref{w35:lem:back} to $\HH(\C)$
and conjugate $b$ so that $qb=c$. For every $x$, the defining matrix
of $b(x)$ is a scalar multiple of a unitary representative of $c(x)$.
Its determinant has absolute value $1$ by relative compactness, so the
scalar has absolute value $1$. This gives the exact unitary lift.

For the block version write $W$ for the invariant subspace and
$L_W$ for the lift just constructed on $W$. On the scalar pullback
$E_c=\{(x,U):[U]=c(x)\}$ define
\[
   \chi(x,U)I_W=U|_W L_W(x)^{-1}.
\]
The right side is scalar. Hence $\chi$ is a continuous character with
$\chi(1,zI)=z$. The formula $x\mapsto\chi(x,U)^{-1}U$ is independent
of the representative, is multiplicative, and is continuous by local
sections of $\U(n)\to\PU(n)$. Finally apply finite-extension descent
\cite[Theorem~1.1]{w35:VII} back to the original field.
\end{proof}

\section{How to test the hypothesis}

At a complex place take a diagonal representative of the restricted
projective map on $\C^\times$, with characters
\[
  u_i(z)=(z/|z|)^{m_i}|z|^{it_i},\qquad m_i\in\Z,\quad t_i\in\mathbb R.
\]
Such representatives exist because a connected compact abelian closure
lies in a torus and the diagonal quotient admits a section. At a real
place use the restriction to $\C^\times$. The $(i,j)$ matrix entry
has character $u_i/u_j$. Thus the exact test on the chosen block is
\[
 \boxed{\quad t_i=t_j\quad\text{and}\quad
                 m_i\equiv m_j\pmod 2\quad\text{for all }i,j.\quad}
\]
A common shift cancels. Repeated exponents are allowed. For example,
$(m_i)=(1,1,5)$ with equal $t_i$ passes, although the displayed
representative has odd angular exponents. For a connected irreducible
image closure it also suffices to test its adjoint action on the Lie
algebra of the image. Its center is trivial in $\PU(n)$ in this
situation, since a projectively central representative commutes up to
a scalar in $\mu_n$ and connectedness forces that scalar to be $1$.
Schur's lemma then applies. The adjoint module is faithful, so tensor
generation gives the full endomorphism test.

\begin{remark}
For $(t_i)=(1,0,-1)$ at a complex place the test fails even if all
$m_i$ vanish. This is a local illustration of the boundary. It supplies
neither a global nonlifting example nor evidence against weak transfer.
The general unitary dictionary does not give a geometric representation
for arbitrary such infinity types. The $415/420$ count for unrestricted
inputs is unchanged by this argument. The lifting result of
\hyperlink{work37}{Chapter~37}, Proposition~\ref{w37:markedlift},
uses the structure of a marked parameter group to dispense with
the algebraicity hypothesis.
\end{remark}

\section{An exact test for arbitrary bounded inputs}

We remove the algebraicity requirement on the input and keep the
hypotheses of Section~\ref{w35:sec:inputs}. Let $B$ be the closure
of $K_F$ in the product of all its finite-dimensional unitary
representations. A projective parameter extends uniquely
to $B$ by the faithful endomorphism representation. Write $B^0$
for the identity component. The archimedean maps of the datum are
\[
 a_x:\C^\times\longrightarrow B,\qquad
                z\longmapsto x^{-1}\iota_\infty(z)x
                 \quad\text{followed by compactification}.
\]
Here $x$ ranges over the entire datum group, including representatives
for every embedding over every finite extension as in \cite{w34:GL}.
The images lie in $B^0$. Define closed normal subgroups of $B$ by
\[
\begin{aligned}
 N&=\overline{\langle a_x(t),a_x(-1): t>0,\ x\text{ as above}\rangle},\\
 P&=\overline{\langle bnb^{-1}n^{-1}: b\in B^0,\ n\in N\rangle}.
\end{aligned}
\]
Normality of $N$ follows from the range of $x$ and density.
The group $P$ is connected, since for each fixed $n$ the commutators
form a connected set containing $1$. We have $P\subseteq N\subseteq B^0$.

For $c:K_F\to\PU(n)$ with extension $\bar c:B\to\PU(n)$,
form the compact scalar pullback
\[
 E=\{(b,U): b\in B,\ [U]=\bar c(b)\},
       \qquad \pi:E\longrightarrow B,\qquad D=\pi^{-1}(P).
\]
Put $M=\pi^{-1}(N)$ and $C=\overline{[E^0,M]}$, with brackets
denoting the subgroup generated by commutators.
Write $Z=\ker\pi\simeq\U(1)$. Since a compact group modulo its
identity component is profinite, $\pi(E^0)=B^0$. The connectedness
of $Z$ then gives $\pi^{-1}(B^0)=E^0$. In particular $\pi(C)=P$.

For $Y=E,D$ write $\wt(Y)$ for all integers $d$ for which a
continuous character of $Y$ restricts to $z\mapsto z^d$ on $Z$.

\begin{theorem}\label{w35:th:arch}
For every such $c$,
\[
 \wt(E)=\wt(D)=\{d\in\Z:z^d=1\text{ for every }z\in C\cap Z\}.
\]
In particular the following are equivalent.
\begin{enumerate}
\item $c$ lifts to $\U(n)$.
\item $\bar c|_P$ lifts to $\U(n)$.
\item $C\cap Z=1$.
\end{enumerate}
In each of the $5$ positions in Corollary~\ref{w35:cor:levis},
$C\cap Z$ is either trivial or the full group $\mu_p$ of $p$th
roots of unity, where $p$ is the scalar weight in the table.
\end{theorem}

\begin{proof}
Restriction gives $\wt(E)\subseteq\wt(D)$. Take a character $\chi$
of $D$. The connected group $E^0$ fixes it by conjugation, since
the character group of a compact group is discrete in the uniform
topology. For $e\in E^0$ and $m\in M$ we have $[e,m]\in D$.
The commutator identities and this invariance make
\[
          m\longmapsto\big(e\longmapsto\chi([e,m])\big)
\]
a homomorphism from $M$ into the character group of $E^0$. It is
continuous by compactness and joint continuity. Its image is finite,
but the target is torsion-free by connectedness. Thus $\chi$ kills
$C$, giving the second inclusion.

\smallskip
\noindent\textit{Producing a block of a prescribed weight.}
For the reverse inclusion fix $d>0$ killing $C\cap Z$, in the sense
that $z^d=1$ there. Negative weights follow by inversion and weight
zero is automatic. The character $z^d$ descends to the image of
$Z$ in $E/C$. Some irreducible unitary representation $\sigma$
of $E/C$ has this central character. Indeed matrix coefficients
restrict densely to the central subgroup by Peter--Weyl and extension
of continuous functions. Some coefficient has nonzero Fourier
component at that character, and Schur's lemma applies.

Regard $\sigma$ as a representation of $E$ and choose an irreducible
$E^0$-block $W$. Its stabilizer $E'$ in $E$ is open. Indeed
$\sigma(E^0)=\sigma(E)^0$ by the profinite quotient argument, and
the compact Lie group $\sigma(E)$ has finitely many components.
Thus $B'=\pi(E')$ is open of finite index and $\pi^{-1}(B')=E'$.

\smallskip
\noindent\textit{The new projective action is algebraic at infinity.}
The action on $W$ gives a projective parameter $b:B'\to\PU(W)$
because $Z$ acts by scalars. As $M\subseteq E^0$ and
$\sigma([E^0,M])=1$, the group $M$ acts by scalars on $W$.
Consequently $b(N)=1$.
The preimage of $B'$ in $K_F$ is $K_{F'}$ for a finite extension
by \cite[\S3]{w35:VII}. Every archimedean map for $F'$ is among the
$a_x$ above. On $\End(W)$ the positive radial subgroup and $-1$
therefore act trivially at every embedding. The preceding infinity
test gives $L$-algebraicity. Apply Theorem~\ref{w35:th:main} to obtain
a lift $L$ of $b$ over $K_{F'}$.

\smallskip
\noindent\textit{Returning the weight to the original field.}
For $(x,U)$ in the scalar pullback of $c$ over $K_{F'}$, let
$\bar x$ be the image of $x$ in $B'$. The matrices
\[
             \sigma(\bar x,U)|_W L(x)^{-1}
\]
are scalars. They define a continuous character $\eta$ of weight
$d$. Hence
\[
                x\longmapsto \eta(x,U)^{-1}U^{\otimes d}
\]
is a unitary lift of the projective tensor power over $K_{F'}$.
Apply \cite[Theorem~1.1]{w35:VII} to that power and extend the resulting
unitary representation to $B$ by compactification. Comparing it
with $U^{\otimes d}$ on $E$ gives a character of weight $d$.
This proves equality, and also proves that every positive weight
available over $K_F$ is available on $E$.

Finally weight $1$ is equivalent to a lift by division. The determinant
gives weight $n$, so $C\cap Z\subseteq\mu_n$. For the table we have
weight $p$ by \cite[\S2]{w35:VI}. Since $p$ is prime the dichotomy follows.
\end{proof}

\section{Detecting failure by one commuting pair}

\begin{corollary}\label{w35:cor:pair}
With the hypotheses of Theorem~\ref{w35:th:arch}, a parameter in the table
fails to lift if and only if there are commuting $a,b\in P$ and
unitary representatives $U,V$ of $\bar c(a),\bar c(b)$ satisfying
\[
                     UV=\zeta VU,\qquad
              \zeta\text{ a primitive }p\text{th root of unity}.
\]
One may prescribe the primitive root.
\end{corollary}
\begin{proof}
In the proof of Theorem~\ref{w35:th:arch} every character of $D$ kills $C$.
Characters separate points in the compact abelianization, so
$C\subseteq\overline{[D,D]}$. The reverse inclusion holds since
$D\subseteq M\subseteq E^0$. Moreover $D=CZ$ by $\pi(C)=P$.
Thus $C=\overline{[C,C]}$. The group $C$ is compact and connected by
the same connected-set argument used for $P$. Every compact Lie
quotient of $C$ is connected and semisimple by the commutator
identity. Apply Got\^o's theorem \cite{w35:Goto} in each such quotient
and the compactness argument of Section~\ref{w35:sec:compact-pair} below.
Every element of $C$ is thus a single commutator in $C$.
If the lift fails, apply this to $(1,\zeta I)\in C\cap Z$. Projecting
the pair gives commuting elements of $P$. Conversely a lift on $P$
would give commuting representatives. Scalar changes cannot alter
their commutator.
\end{proof}

\noindent\textit{The matrix constraint.}
If $Uu=\lambda u$, then $U(Vu)=\zeta\lambda Vu$. The operator $V^p$
preserves the $\lambda$-eigenspace. Diagonalize it there and choose
one $\lambda$ per $\mu_p$-orbit. For each joint eigenvector $u$ the
vectors $u,Vu,\ldots,V^{p-1}u$ give a $p$-dimensional block.
After a unitary change of basis and rescaling each basis vector by
a phase, on that block the two matrices are scalar multiples of
\[
 U_p=\operatorname{diag}(1,\zeta,\ldots,\zeta^{p-1}),\qquad
 V_p e_j=e_{j+1\bmod p}\qquad(0\le j<p).
\]
Hence there is $1$ such block for $(n,p)=(3,3)$, $2$ for $(6,3)$
and $3$ for $(6,2)$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[kfig]
\foreach \s/\n/\p/\b in {0/3/3/1,3.55/6/3/2,7.1/6/2/3}{
\begin{scope}[xshift=\s cm]
\node[khead] at (0,1.26) {$n=\n,\ p=\p$};
\foreach \j in {1,...,\b}{
 \pgfmathsetmacro{\y}{.63*(\b+1-2*\j)/2}
 \foreach \i in {1,...,\p}{
   \pgfmathsetmacro{\x}{ .91*(\i-(\p+1)/2)}
   \filldraw[KTeal,fill=KWash] (\x,\y) circle (.21);
   \node[font=\scriptsize] at (\x,\y) {$\ifnum\i=1 1\else\ifnum\i=2\zeta\else\zeta^2\fi\fi$};
   \ifnum\i<\p\draw[karr] (\x+.23,\y)--(\x+.68,\y);\fi
 }
}
\end{scope}}
\end{tikzpicture}
\caption{One row per block, omitting its common scalar. The shift
continues from the last entry to the first. The matrices exist in
$\U(n)$. The open issue is whether a commuting pair in the source
can give them projectively.}
\end{figure}

\subsection{How the two tests differ}\label{w35:sec:compact-pair}
The all-field assumptions of Paper VII suffice for the commuting-pair
criterion with $B^0$ in place of $P$. Indeed \cite[\S3]{w35:VII} reduces
lifting to $B^0$. Weight $p$ is available on $E^0$ by extending the
unitary tensor-power lift from $K_F$ to $B$ as above. If the lift of
$c$ fails, weight $1$ is unavailable on $E^0$. Primality gives
$\wt(E^0)=p\Z$, using the same weight convention. Separation by
characters on the compact abelianization gives
\[
           Z\cap\overline{[E^0,E^0]}=\mu_p.
\]
For any element of this intersection, project onto each compact
connected Lie quotient of $E^0$. The derived subgroup there is
compact semisimple, so Got\^o's theorem supplies a commutator. The sets of commutator
solutions in $E^0\times E^0$ for finitely many such quotients have the
finite intersection property, using their joint image. Compactness
and Peter--Weyl give a solution in $E^0$. The extra arithmetic inputs
allow us to require the pair to lie in $P$, which removes every
algebraic adjoint quotient from the test.

\section{A finite trace test on each pair}

We can discard the choices of unitary representatives altogether.
For $a,b$ commuting in $P$ let
\[
 \begin{split}
 I_{n,p}&=\{(i,j)\in\mathbb Z_{\geq0}^2:
        1\leq i+j\leq n,\ (i,j)\notin p\mathbb Z^2\},\\
 T_c(a,b)&=\sum_{(i,j)\in I_{n,p}}
                    \tr B_{\bar c}(a^i b^j).
 \end{split}
\]
Every summand is real and nonnegative. It equals
$|\tr(U^i V^j)|^2$. This trace belongs to the already available
endomorphism system.

\begin{theorem}\label{w35:th:trace}
In each of the $5$ positions, $c$ lifts if and only if $T_c(a,b)>0$
for every commuting pair in $P$. If only the all-field assumptions of Paper VII
are used, the same test holds with $B^0$ in place of $P$.
\end{theorem}

\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
$n$ & $p$ & $p^2$ & $n\bmod p^2$ & Traces per pair\\
\midrule
3&3&9&3&7\\
6&3&9&6&22\\
6&2&4&2&18\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}
In a nonlifting pair from Corollary~\ref{w35:cor:pair}, conjugation
of $U^iV^j$ by $U$ or $V$ multiplies it by $\zeta^j$ or
$\zeta^{-i}$. At least one multiplier is nontrivial on $I_{n,p}$.
Thus all indicated traces vanish.

Conversely, suppose a lift exists and a commuting pair has $T_c=0$.
Take commuting representatives from the lift and diagonalize them
simultaneously. Write $(x_r,y_r)$, $1\le r\le n$, for their joint
eigenvalues. For $1\le k\le n$ the polynomial
\[
       \sum_{r=1}^n (s x_r+t y_r)^k
        =\sum_{i+j=k}\binom{k}{i}s^it^j\tr(U^i V^j)
\]
is invariant under $(s,t)\mapsto(\xi s,\eta t)$ for
$(\xi,\eta)\in\mu_p^2$, since only exponents divisible by $p$ survive.
Newton's identities give the same invariance for
\[
              \prod_{r=1}^n (X-sx_r-ty_r).
\]
Uniqueness of factorization, with each factor monic in $X$, makes the
joint multiset invariant under independent multiplication of its
two coordinates by $p$th roots of unity. Both coordinates are nonzero.
Every orbit therefore has $p^2$ elements, with constant multiplicity.
This forces $p^2\mid n$, contrary to the table. The proof on $B^0$
uses Section~\ref{w35:sec:compact-pair} in the same way.
\end{proof}

\noindent\textit{Why the ranks matter.}
At $n=p^2$ the diagonal commuting example with joint spectrum
$\mu_p\times\mu_p$ makes the same sum zero. The argument genuinely
uses the divisibility condition. In the table compactness gives an
equivalent positive minimum criterion since the commuting locus is
closed. There are finitely many traces per pair, but the pairs range
over a compact group. Unrelated individual prime classes cannot
supply these joint word values.

\subsection{A shorter test for the three rank and weight pairs}
Write $m=n/p$. We can replace $I_{n,p}$ by the following subset.
\[
\begin{aligned}
 A&=\{(k,0):1\leq k\leq\lfloor n/2\rfloor,\ p\nmid k\},\\
 B_1&=\{(i,1):0\leq i<n\},\\
 B_m'&=\begin{cases}
  \varnothing & m=1,\\
  \{(i,m):0\leq i<p\}&m=2,3 .
 \end{cases}
\end{aligned}
\]
All three sets lie in $I_{n,p}$ in the indicated rows, since $p\nmid m$.

\begin{center}
\begin{tabular}{@{}cccccc@{}}
\toprule
$(n,p)$ & $m$ & $|A|$ & $|B_1|$ & $|B'_m|$ & Total\\
\midrule
$(3,3)$ & 1 & 1 & 3 & 0 & 4\\
$(6,3)$ & 2 & 2 & 6 & 3 & 11\\
$(6,2)$ & 3 & 2 & 6 & 2 & 10\\
\bottomrule
\end{tabular}
\end{center}

\begin{proposition}
Theorem~\ref{w35:th:trace} holds with the sum restricted to
$A\cup B_1\cup B'_m$.
\end{proposition}
\begin{proof}
The nonlifting pair annihilates the smaller sum. Suppose now that
commuting unitary lifts make it zero. The axial traces on $A$ and
Newton's identities force $e_k(U)=0$ for $p\nmid k$ up to
$\lfloor n/2\rfloor$, where $e_k$ is elementary symmetric. Indeed,
in each term of the Newton recurrence either the power sum or
the earlier elementary symmetric function vanishes. Unitarity gives
\[
          e_{n-k}(U)=\det(U)\,\overline{e_k(U)} .
\]
As $p\mid n$, the vanishing holds in every degree prime to $p$.
The spectrum of $U$ is therefore a union of $\mu_p$-orbits counted
with multiplicity.

For each distinct eigenvalue $\lambda$ let $V_\lambda$ be the
restriction of $V$ to its $U$-eigenspace. The $B_1$ equations are
\[
      \sum_{\lambda}\lambda^i\tr V_\lambda=0
                  \qquad (0\leq i<n).
\]
Vandermonde inversion gives $\tr V_\lambda=0$ for all $\lambda$,
so no eigenspace has dimension $1$. The orbit multiplicities sum
to $m\leq3$. Thus $m=1$ is impossible, and otherwise there is just
one orbit of multiplicity $m$. There are now exactly $p$ distinct
eigenvalues. Applying the same inversion to $B_m'$ gives
$\tr(V_\lambda^m)=0$ for each of them. But $2$ or $3$ unit complex
numbers summing to zero form an antipodal pair or an equilateral
triangle, respectively. In either case their $m$th powers coincide,
a contradiction.
\end{proof}

\subsection{When the lifting method applies}
We use the arithmetic correspondence to reconstruct the parameters and a geometric argument to lift them. The compact group analysis and the joint trace test require the hypotheses given above.

For arbitrary bounded inputs the criterion tells us exactly when
the linear lifting method applies. Whether weak realization in
the ambient exceptional group requires such a lift remains a
separate question.

\KMfinish
\KMstart{36}
\def\KMchap{36}\def\KMguide{kmpart8}\def\KMpart{VIII}\def\KMrunning{A geometric test for lifting}\def\KMbridge{For inputs beyond the algebraic case, how can we detect a lift? For the reduced connected inputs of ranks three and six we apply a Hecke operator to a Poincar\'e series. Under the stated correspondence hypotheses the squared norm, suitably normalized, is at most two if lifting fails and greater than four if it succeeds.}
\def\chaptername{Chapter 36\space\textperiodcentered\space\S}
\KMarticle
\KMreset{corollary}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{remark}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother


\definecolor{KInk}{gray}{0}
\colorlet{KTeal}{KMteal}
\colorlet{KOchre}{KMrust}
\definecolor{KMuted}{gray}{0.2039}
\definecolor{KRule}{gray}{0.5451}
\colorlet{KWash}{KMmint}
\colorlet{KSand}{KMsand}
\tikzset{
  kfig/.style={x=1cm,y=1cm,font=\small,text=KInk,
    line width=.62pt,line cap=round,line join=round,>={Stealth[length=4.2pt,width=3.6pt]}},
  khead/.style={font=\sffamily\bfseries\footnotesize,text=KTeal},
  knote/.style={font=\footnotesize,text=KMuted},
  karr/.style={->,draw=KTeal,line width=.82pt},
  kaux/.style={draw=KRule,line width=.45pt}
}

\hypersetup{pdftitle={A geometric test for projective lifting in ranks 3 and 6},pdfauthor={Komorebi P.}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\A}{\mathbb A}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\Ad}{\mathrm{Ad}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\ext}{\mathop{\bigwedge}\nolimits}
\setlength{\emergencystretch}{1em}
\newcommand{\PU}{\mathrm{PU}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\PSO}{\mathrm{PSO}}
\newcommand{\PO}{\mathrm{PO}}
\newcommand{\PSp}{\mathrm{PSp}}
\newcommand{\Std}{\mathrm{Std}}
\newcommand{\der}{\mathrm{der}}
\newcommand{\Sat}{\operatorname{Sat}}
\newcommand{\GSO}{\mathrm{GSO}}
\newcommand{\PGSO}{\mathrm{PGSO}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\BC}{\operatorname{BC}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\U}{\mathrm U}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\Frob}{\mathrm{Fr}}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\Gam}{\Gamma}
\newcommand{\HH}{\widetilde H}
\newcommand{\rh}{\widetilde\rho}
\newcommand{\Qb}{\overline{\mathbb Q}_{\ell}}
\newcommand{\KR}{K_0^+}
\newcommand{\HT}{\mathrm{HT}}

\newcommand{\R}{\mathbb R}
\newcommand{\res}{\operatorname*{Res}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\cG}{\mathcal G}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother

\KMbegin

\hypertarget{work36}{}\label{work36}\pdfbookmark[1]{36. A geometric test for projective lifting in ranks 3 and 6 — 5 Levi positions in E6 and E7}{workmark36}

\title[A geometric test for projective lifting]{A geometric test for projective lifting\\ in ranks $3$ and $6$\\[5pt]
{\small $5$ Levi positions in $E_6$ and $E_7$}}
\author{Komorebi P.}
\date{December 30, 2026}
\maketitle
\begin{abstract}
We study the five Levi positions left by the tests of \hyperlink{work30}{Chapter~30} in \(E_6\) and \(E_7\) under
an assumed all-place general linear correspondence. For each reduced
connected input, we construct a compactly supported Poincar\'e
series and a finite Hecke polynomial. The normalized squared norm of
the resulting function is at most $2$ if lifting fails and greater than
$4$ if lifting succeeds. Its geometric expansion uses finitely many
rational matrices and requires no enumeration of cusp forms. We obtain
the gap by removing residual inducing data and bounding a signed
prime sum on the remaining spectrum. An auxiliary tensor product reduces the test to a linear sum with one diagonal matrix per prime. The
central-twist converse reduces the five universal assertions to two.
Our analytic argument leaves the uniform lower bound open.
\end{abstract}

\section{Five positions and one inequality}
For the exceptional targets of \cite{w35:VI,w35:VII}, weak realization asks for
one automorphic representation with the prescribed Satake classes
outside one finite set. We allow normalized induction. We group
the five positions left by the count in \hyperlink{work33}{Chapter~33}
according to their projective coordinates. The digits are
simple-root labels.
\[
\begin{array}{cclc}
 &\text{positions}&\text{derived types}&\text{coordinate}\\
\hline
 E_6&1356,\ 12356&A_2+A_2,\ A_2+A_2+A_1&\PU(3)\\
 E_6&13456&A_5&\PU(6)\\
 E_7&24567,\ 124567&A_5,\ A_5+A_1&\PU(6)
\end{array}
\]
A lift of the indicated projective coordinate suffices by the Levi
construction of \cite{w35:VI}. By the reductions of \cite[\S4]{w35:VI} and
finite-extension descent of \cite{w35:VII}, the outstanding lifting problems
reduce to the connected actions in Table~\ref{w36:tab:cases}. The two
lists of five index different objects.

Let $F$ be the number field after reduction and $K_F$ the common
parameter source. Fix $c:K_F\to J\subset\PU(n)$ continuous with dense
image. A lift is a continuous homomorphism to $\U(n)$ over $c$. Write
$W$ for the defining space of the simply connected cover, using
$\ext^2\C^4$ in the last row. Two genuine representations are available
before lifting,
\begin{equation}\label{w36:eq:data}
   D=\Ad_{\C}(J)\circ c,\qquad B=(\End W)\circ c,\qquad
   d=\dim D,\quad r=dn^2 .
\end{equation}
Here the adjoint action is on the complexified Lie algebra. Both
representations are self-dual. The scalar kernel acts trivially on $B$.

\begin{table}[ht]
\caption{Connected actions. The weight $p$ records the available power
of the scalar character in the reduction. The test uses only the
projective action.}\label{w36:tab:cases}
\centering
\begin{tabular}{@{}clrrrll@{}}
\toprule
& $J$ & $n$ & $p$ & $r$ & $d$ & Decomposition of $B$\\
\midrule
$E_6$ & $\PU(3)$ &3&3&72&8& $\mathbf1+D$\\
$E_6$ & $\PU(6)$ &6&3&1260&35& $\mathbf1+D$\\
$E_7$ & $\PU(6)$ &6&2&1260&35& $\mathbf1+D$\\
$E_7$ & $\PSp(3)$ &6&2&756&21& $\mathbf1+D+V_{14}$\\
$E_7$ & $\PSO(6)$ &6&2&540&15& $\mathbf1+D+V_{20}$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Hypotheses}
We assume the classical all-field interpretation of \cite{w34:GL}, including
the common local maps at every place, the unitary irreducible--cuspidal
bijection in all ranks, direct sums, duality, tensor operations,
determinants, Hecke characters, temperedness and unramified compatibility.
We use finite-extension compatibility for the preceding reduction.
We assume the pole test of \cite{w35:VI} and the usual analytic theory
of standard cuspidal $L$-functions, including nonvanishing on the
line $1$ away from poles. We use the classical spectral decomposition
of $\GL_n$, local Langlands with its conductor and infinitesimal
character normalizations, and the Whittaker norm formula specified below.
We impose no algebraicity condition on $D$.

\begin{theorem}\label{w36:th:geo}
Assume the preceding hypotheses. For any row of Table~\ref{w36:tab:cases},
local lifts exist at every place. The construction below
gives a number $H>0$, a smooth compactly supported automorphic
function $f$, a finite self-adjoint Hecke polynomial $A$, a constant
$M>0$ and an integer $k>0$ with
\[
 \cG=\frac{\|(1+A/M)^k f\|_2^2}{H},\qquad
 \begin{cases}
 \cG>4 &\text{if }c\text{ lifts},\\
 \cG\le 2 &\text{if }c\text{ does not lift}.
 \end{cases}
\]
The numerator and $H$ are evaluated by finite sums of compact
integrals. The choices use local data, field constants and a terminating
search through finite prime sums formed from $D,B$.
\end{theorem}

This is a finite test in the sense of real inequalities. We require
access to the input and the indicated local analytic quantities. We
give no complexity bound or uniform implementation for arbitrary real
parameters. A proof that $\cG>2$ always holds would solve the global
lifting step for these inputs.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[kfig]
\node[fill=KWash,minimum width=4.4cm,minimum height=1cm,align=center] (a) at (2.3,1.8) {Possible local lifts\\Whittaker overlap $\delta$};
\node[fill=KSand,minimum width=4.4cm,minimum height=1cm,align=center] (b) at (8.1,1.8) {Absence of a global lift\\Upper bound $\epsilon C L+E$};
\node[khead] (g) at (5.2,.45) {One Hecke polynomial};
\draw[karr] (a.south) -- (g.west);
\draw[karr] (b.south) -- (g.east);
\draw[kaux] (0,-.68)--(10.4,-.68);
\draw[line width=2pt,color=KOchre] (0,-.68)--(3.6,-.68);
\draw[karr,line width=2pt] (7.2,-.68)--(10.4,-.68);
\fill[KOchre] (3.6,-.68) circle(2pt);
\draw[KTeal,fill=white] (7.2,-.68) circle(2pt);
\foreach \x/\s in {0/0,3.6/2,7.2/4} \node[knote] at (\x,-1.05) {$\s$};
\node[knote] at (1.8,-.38) {No lift};
\node[knote] at (5.4,-.38) {Excluded};
\node[knote] at (8.9,-.38) {Lift};
\end{tikzpicture}
\caption{The lower bound uses one cusp if it exists. The opposite
bound controls the whole spectrum left by the filter.}
\end{figure}

\section{Removing poles without a witness}
For a rank $n$ unitary isobaric parameter $V$ put
$\tau(V)=D^\vee\otimes V\otimes V^\vee$.
We need a conclusion for all $V$, including reducible sums of unitary
twists. A pole test at $1$ alone would leave possible poles displaced
along the boundary.

\begin{lemma}\label{w36:lem:noline}
If $c$ has no lift, $\tau(V)$ contains no one-dimensional constituent
for any such $V$.
\end{lemma}
\begin{proof}
Let $U$ be the closure of the joint image in $J\times\U(V)$.
In the simply connected cover of the derived group of $U^\circ$ a
unique simple factor $T$ maps onto $J$. Indeed the projection of the
identity component is all of $J$, the simple ideals have commuting
images and the central Lie algebra maps to zero. Conjugation by any
$u\in U$ acts on this factor by the inner action of any lift of its
$J$-coordinate. This follows by projection on Lie algebras and
connectedness. Every $T$-isotypic subspace is therefore $U$-stable.

A line in $\tau(V)$ is fixed by $T$. Since $D|_T$ is the nontrivial
adjoint, $T$ must act nontrivially on $V$. By the low-dimensional
calculation of \cite[\S4]{w35:VII}, in dimensions at most $n$ the
possibilities are the defining action or its dual in the first four
rows, and the $4$, $4^\vee$ or $\ext^2 4$ in the last. Each can
occur at most once, even if $V$ is reducible. Denote such a summand
by $V_0$ and its $T$-action by $R$.

On $K_F\times_J T$, Schur's lemma gives
$V_0(x)=b(x,t)R(t)$ with $b$ a continuous character. On $Z(T)$ its
inverse is the central character of $R$. Some integral power of $b$
thus cancels the central character of $W$ (use the square for a
four-space). Multiplying $W(t)$ by this power descends to the desired
lift, a contradiction.
\end{proof}

For a true lift $V_*$ one has $\End V_*=B$. Table~\ref{w36:tab:cases}
follows from the traceless endomorphisms in type $A$, and the symmetric
and alternating squares for the symplectic and orthogonal actions.
In particular $D$ occurs exactly once. The scalar in $B$ also occurs
once and neither $B$ nor $D^\vee\otimes B$ has any other line because
$J$ is connected semisimple.

\section{A single test function for all twists}\label{w36:sec:seed}
Let $G=\GL_n$, $G^1=G(\A_F)^1$ the kernel of the determinant norm,
$A_G$ the positive real scalar factor and $X=G(F)\backslash G^1$.
Write $N$ for the upper unitriangular subgroup. Use a nondegenerate
character $\psi$ on $[N]=N(F)\backslash N(\A_F)$ from a fixed
additive character. Throughout we take the measures of
\cite[\S4, pp.~25--26]{w36:LM}, in particular $\vol(X)=\vol([N])=1$.
Take $S$ containing infinity, the different and every place of
ramification of $\psi,B,D$. Write $S_f$ for its finite places.
The action by conjugation on endomorphisms is faithful on $\PU(n)$,
so $c$ is unramified outside $S$.

\subsection{Finitely many local choices}
A local lift exists at each place by the Weil-group lifting theorem of
Labesse \cite[\S8]{w32:Raj} applied to $\GL_n\to\PGL_n$.
At a finite place the compact $\SU(2)$ factor lifts uniquely to
$\SU(n)$ by simple connectedness. It commutes with the lifted Weil
image since the commutator for each Weil element is a scalar
character of $\SU(2)$. Dividing each lift by the positive $n$th root
of its absolute determinant makes it unitary. Outside $S$ choose an
unramified lift by lifting Frobenius. Fix these reference lifts.
Two lifts of the same local map differ by a character, hence by a
local unitary character via reciprocity.

\begin{lemma}\label{w36:lem:twist}
One can list finitely many tuples $\pi_{i,S}$ of local tempered
generic representations so that any global lift, after a unitary
Hecke twist, is trivial on $A_G$ in central character, unramified
outside $S$, and has one of the listed tuples at $S$.
\end{lemma}
\begin{proof}
Put $U_f=\prod_{v<\infty}\OO_v^\times$. It embeds as a closed
subgroup of the idele class group since its infinite entries are $1$.
For an actual lift the comparison characters on these units are
trivial almost everywhere. Extend their inverse product to a unitary
Hecke character by Pontryagin duality. Twisting matches the reference
lifts up to unramified twists at all finite places. A norm twist
then normalizes the central character on $A_G$.

The possible determinants now lie in a known coset of the group
$\mathcal X$ of unitary characters trivial on $U_f$ and the positive
real scalar factor. One coset representative is obtained by extending
the prescribed unit determinant character and normalizing at infinity.
The dual of $\mathcal X$ is the norm-one idele class group modulo $U_f$,
a compact abelian Lie group by the unit theorem and class group
finiteness. Consequently $\mathcal X/\mathcal X^n$ is finite. Twist
again to use one determinant in each resulting class. At each finite
$v\in S$ the remaining unramified character must have specified $n$th
power. At infinity the kernel of the $n$th power map on characters
is also finite. Enumerate the roots and apply tempered local Langlands.
\end{proof}

We can always append the reference tuple itself to make the list
nonempty. Extra entries need never occur globally.

\subsection{Overlap}
In each local Whittaker model at $S$ choose a smooth vector with
Whittaker value $1$ at the identity, compact-group finite at infinity.
Such vectors exist by genericity and density. Write their product
as $W_{i,S}$. At $v\notin S$ use the normalized spherical Whittaker
vector of a possible lift when evaluating an overlap.
Choose a smooth function $h$ on $G^1$ with left $(N(\A_F),\psi)$
equivariance, compact support modulo $N(\A_F)$ and right spherical
outside $S$. There take support in $N(F_v)G(\OO_v)$ and value
$\psi_v(x)$ on $xG(\OO_v)$ for $x\in N(F_v)$. Thus the determinant
norm on the remaining $S$-part is $1$. On this part use a nonzero
nonnegative smooth bump in a small local section of the quotient
by $N(F_S)$ near the identity and extend by equivariance. Shrink the
section so $\Re W_{i,S}>1/2$ there for every $i$. Then
\[
 I_i=\int_{N(\A_F)\backslash G^1} h(g)\overline{W_i(g)}\,dg
 \quad\text{has}\quad \Re I_i>0 .
\]
On the support the normalized good factors of $W_i$ are prescribed
by equivariance, independently of every unknown Satake class.

Define $P_h(g)=\sum_{\gamma\in N(F)\backslash G(F)}h(\gamma g)$.
Compactness of $[N]$ gives compact support on $X$ and local finiteness.
If a lift exists it is irreducible by the action of $J$. In its
normalized cusp realization choose $\phi$ with global Whittaker
function $W_i$ by factorization and global genericity. Unfolding gives
$\langle P_h,\phi\rangle=I_i$.

\subsection{A lower bound for the mass}
Write $P_n$ for the mirabolic subgroup with last row $(0,\ldots,0,1)$,
$\Delta^S(s)=\prod_{j=0}^{n-1}\zeta_F^S(s+j)$, and set
\[
 J_i=\int_{N(F_S)\backslash P_n(F_S)}|W_{i,S}(p)|^2\,dp .
\]
This finite positive local norm uses the local gauge measures of
\cite{w36:LM}. The Rankin--Selberg norm identity there, immediately before
Lemma~4.4, gives
\begin{equation}\label{w36:eq:norm}
 \|\phi\|^2=J_i\,\frac{\res_{s=1}L^S(s,B)}
                         {\res_{s=1}\Delta^S(s)} .
\end{equation}
Here $L^S$ omits $S$. At an extra unramified place the spherical
mirabolic integral is $L_v(1,B)/\Delta_v(1)$, by the spherical
Whittaker formula~\cite[Theorem~5.4]{w36:origCasselmanShalika1980} and the Cauchy identity. Hence the expression is
independent of such enlargements of $S$.

\begin{lemma}\label{w36:lem:had}
Let $\Xi$ be entire of order at most one, with zeros in
$0\le\Re s\le1$ and $\Xi(1-s)=\pm\Xi(s)$, and nonzero for $\Re s>1$.
Then $\Re(\Xi'/\Xi)(\sigma)\ge0$ for real $\sigma>1$.
\end{lemma}
\begin{proof}
Center the Hadamard product at $1/2$. Pair noncentral zeros at
$\rho$ and $1-\rho$, with multiplicities. Their linear exponential
factors cancel and the remaining linear exponential is constant by
parity after the central zero is removed. In the logarithmic derivative
each pair contributes
\[
   \Re\left(\frac1{\sigma-\rho}+\frac1{\sigma-1+\rho}\right)>0.
\]
The paired series converges absolutely, and the central term is
nonnegative.
\end{proof}

Use the completion $\Lambda(s,R)=Q_R^{s/2}L_\infty(s,R)L_f(s,R)$
with the field discriminant included in $Q_R$. The standard analytic
properties of the cuspidal factors \cite[\S2]{w36:TZ}, with unitary
translations as necessary, apply to their finite products. For $B$
the only poles are the simple ones at $0,1$. Lemma~\ref{w36:lem:had}
applied to $s(s-1)\Lambda(s,B)$ bounds the absolute completed residue
by $2|\Lambda(2,B)|$. Put $e=[F:\mathbb Q]$. We may therefore use
the explicit upper bound
\[
 U_i=J_i
 \frac{2Q_B^{1/2}|L_\infty(2,B)|\,2^{en^2}}
 {|L_\infty(1,B)|\,\res_{s=1}\zeta_F^S(s)}
 \prod_{v\in S_f}(1+q_v^{-1})^{n^2}
 \ \ge\ \|\phi\|^2 .
\]
Indeed $|L_f(2,B)|\le\zeta_F(2)^{n^2}\le 2^{en^2}$, the removed
finite inverse factors satisfy the displayed product bound by
temperedness, and the remaining zeta values in the denominator of
\eqref{w36:eq:norm} are at least $1$. The field residue is given by the
class number formula. No unknown adjoint residue enters $U_i$.

\section{Keeping the continuous spectrum under control}
All right translations act via $G(\A_F)/A_G=G^1$. Use normalized
Satake variables $z_i$ and spherical Hecke measure with hyperspecial
volume $1$. Fix $u\notin S$. By the Satake isomorphism~\cite[Theorem~3]{w36:origSatake1963}, with the normalization of \cite[p.~1]{w30:Garrett}, take the
spherical operator $Q_u'$ with transform
\[
    \prod_{i\ne j}(1-q_u^{-1}z_i/z_j),\qquad f=Q_u'P_h .
\]
It is self-adjoint since inversion permutes the factors. At tempered
classes with $|z_i|=1$ the paired factors are absolute squares and the product is at
least $b=(1-q_u^{-1})^{n(n-1)}$.

\begin{lemma}\label{w36:lem:spec}
The spectral measure of $f$ is supported on rank $n$ unitary
isobaric data. If a lift exists, the squared mass on a normalized
cuspidal lift is at least
$\delta=b^2\min_i (|I_i|^2/U_i)>0$, where the minimum is over the ratios.
\end{lemma}
\begin{proof}
Use the Langlands spectral decomposition \cite{w36:MW} with discrete
inducing data on products of general linear groups. By the residual
classification of M{\oe}glin and Waldspurger \cite{w36:Speh}, each block
is a generalized Speh representation, including length $1$.
At a spherical place the underlying cuspidal data must be spherical,
as follows by taking hyperspecial invariants in the inducing module.
A block of length $a>1$ includes, for an underlying eigenvalue $z$,
the string
\[
  zq_u^{(a-1)/2},\quad zq_u^{(a-3)/2},\quad \ldots,\quad
  zq_u^{-(a-1)/2}.
\]
The ratio of the first two entries is $q_u$, unchanged by a common
unitary twist. The polynomial therefore kills every inducing system
containing such a block.
The remaining data are sums of unitary twists of cusps. They are
tempered by hypothesis. Finally a normalized lift is spherical at
$u$. Its vector $\phi$ satisfies
$|\langle f,\phi\rangle|\ge b |I_i|$. Project onto its span and use
the bound $U_i$.
\end{proof}

Write $d\nu(V)$ for the squared spectral mass of $f$, including
multiplicities and continuous parameters. For each archimedean
place take central differential operators $Z_j$ corresponding under
Harish-Chandra to the elementary symmetric polynomials in the
infinitesimal character coordinates, using both factors at a complex
place. Extend functions trivially along $A_G$. If $\lambda_j(V)$
are their eigenvalues, define
\begin{equation}\label{w36:eq:energy}
 L(V)=1+\sum_j|\lambda_j(V)|^2,\qquad
 H=1+\|f\|^2+\sum_j\|Z_j f\|^2=1+\int L(V)\,d\nu(V).
\end{equation}
This follows by decomposing the smooth vector and its derivatives.
In particular the integral is finite. The additive constant allows
$f=0$.

\subsection{A conductor bound}
At each $v\in S_f$ take $m_v\ge1$ with $f$ fixed by the principal
congruence group of level $m_v$. One may take a level fixing $h$.
A surviving local tempered representation is generic.
For its discrete-series inducing blocks of ranks $n_i$,
\cite[Theorem~1.2]{w36:MY} bounds the conductor exponents by $n_i m_v$.
Additivity gives $a_v(V)\le n m_v$. Here $a_v$ denotes
the conductor exponent. For $\tau=\tau(V)$, put
\begin{align*}
 \log Q_\tau &\le Q_0,\\
 Q_0&=r\log|\operatorname{disc} F|+
 \sum_{v\in S_f}\big(n^2a_v(D)+2dn^2m_v+r\big)\log q_v .
\end{align*}
For the Weil part, at each ramification subgroup the tensor of the
fixed spaces is fixed. Taking codimensions and integrating gives
the sum of the three conductors weighted by the other dimensions.
The monodromy correction adds at most $r$ at each bad place.

At infinity write
$L_\infty(s,\tau)=\prod_{\ell=1}^{er}\Gamma_{\R}(s+\mu_\ell)$,
where $\Gamma_\R(z)=\pi^{-z/2}\Gamma(z/2)$. Let $D_0$ be the largest
modulus of an infinitesimal character coordinate of $D$. We have
\begin{equation}\label{w36:eq:arch}
 \Re\mu_\ell\ge0,\qquad
 |\mu_\ell|\le (D_0+6)L(V).
\end{equation}
Indeed the coordinates of $V$ have modulus at most
$1+\max_j|\lambda_j(V)|\le2L(V)$ by the polynomial root bound.
On $\C^\times$ a tempered constituent
$(z/|z|)^m|z|^{2it}$ has exponents $it\pm m/2$.
For real two-dimensional constituents both exponents occur.
Tensor products add exponents, duality negates them, and the complex
gamma shift uses the exponent with nonnegative real part.
Splitting a complex gamma factor into two real factors or taking the
sign of a real line costs at most $1$. This proves \eqref{w36:eq:arch}.
For $1<\sigma\le2$,
\[
 \Re\frac{\Gamma_\R'}{\Gamma_\R}(\sigma+\mu)
 \le 10(1+|\mu|)\qquad(\Re\mu\ge0).
\]
For example, use the digamma series at $z=(\sigma+\mu)/2$ with
terms $(z-1)/((j+1)(j+z))$ for $j\ge0$, since
$|j+z|\ge(j+1)/2$. In fact the same estimate holds in absolute
value. In particular the bound also controls the gamma error after
a lower estimate for the completed logarithmic derivative, as
needed in \S8.

\section{A signed prime sum}
At $v\notin S$ let $T_v$ have Satake transform $\sum z_i$.
On spherical tempered data $T_v^*T_v$ has eigenvalue $|\tr V_v|^2$.
For $0<\epsilon\le1$ and an integer $Y\ge3$ put
\begin{align}
 A&=\epsilon\sum_{\substack{v\notin S\\ q_v\le Y}}
   \frac{\log q_v}{q_v^{1+\epsilon}}\,\tr D_v\, T_v^*T_v ,
   \label{w36:eq:prime}\\
 a_*&=\epsilon\sum_{\substack{v\notin S\\ q_v\le Y}}
   \frac{\log q_v}{q_v^{1+\epsilon}}\,\tr D_v\,\tr B_v .
   \nonumber
\end{align}
Let $a(V)$ be the eigenvalue of $A$. All coefficients are real.
The value $a_*$ is defined even if the desired cusp is absent.
Define the constants
\begin{align*}
 M&=2re,\qquad E=reY^{-\epsilon}(\log Y+1/\epsilon),\\
 C&=Q_0/2+10er(D_0+7)+4re+
              r\sum_{v\in S_f}\frac{\log q_v}{q_v-1}.
\end{align*}

\begin{proposition}\label{w36:prop:prime}
We have $|a(V)|\le M$ on the surviving spectrum.
As $\epsilon\to0^+$ with $E\to0$, $a_*\to1$. If $c$ does not lift,
then almost everywhere for $\nu$,
\[
                   a(V)\le\epsilon C L(V)+E .
\]
\end{proposition}
\begin{proof}
Each trace product is bounded by $r$. Summing residue degrees above
one rational prime gives at most $e$. Consequently the absolute sum
is at most $re\epsilon(-\zeta'/\zeta)(1+\epsilon)\le M$.
Indeed $\zeta(1+\epsilon)\ge 1/\epsilon$ and summing
$(\log t)t^{-1-\epsilon}$ over integers costs at most its integral
from $1$ plus its maximum, hence at most $\epsilon^{-2}+1$.
For the tail group by the integer $q_v$ and integrate the same
decreasing function from $Y$ to infinity to get $E$.

In comparing to the logarithmic derivative of the finite $L$-function
at $\sigma=1+\epsilon$, the terms of degree at least two at good
places, before the factor $\epsilon$, cost at most
\[
  re\sum_{m\ge2}\frac{\log m}{m(m-1)}\le 4re .
\]
Use $\log m\le\sqrt m$ and the integral bound for
$\sum_{m\ge2}m^{-3/2}$. The terms at $S_f$ cost at most the last
sum in $C$, by temperedness. For $D^\vee\otimes B$ the simple pole
at $1$ now proves the limit for $a_*$.

If lifting fails, Lemma~\ref{w36:lem:noline} makes $\Lambda(s,\tau(V))$
entire of order at most one. Its functional equation is self-dual.
The Euler product and functional equation place all zeros in the
closed critical strip. Lemma~\ref{w36:lem:had} gives
\[
 -\Re\frac{L_f'}{L_f}(\sigma,\tau(V))\le
 \tfrac12\log Q_\tau+
 \sum_\ell\Re\frac{\Gamma_\R'}{\Gamma_\R}(\sigma+\mu_\ell).
\]
Insert \eqref{w36:eq:arch} and the bounds above. This one-sided estimate
does not require a zero-free region inside the strip.
\end{proof}

\section{The geometric inequality}
\begin{proof}[Proof of Theorem~\ref{w36:th:geo}]
First choose $k\ge1$ large enough that
\begin{equation}\label{w36:eq:k}
 \delta\big(1+1/(2M)\big)^{2k}>4H .
\end{equation}
Then choose $\epsilon,Y$ satisfying both strict inequalities
\begin{equation}\label{w36:eq:choose}
 a_*>1/2,\qquad \frac{k4^k}{M}(\epsilon C+E)<1 .
\end{equation}
For example take $\epsilon=1/j$ and $Y=2^{j^2}$ for increasing
integers $j\ge2$. Proposition~\ref{w36:prop:prime} proves termination.
With certified approximations to the real inputs, increase the
precision and the number of choices tested in parallel. A strict
solution will eventually be certified.

If a lift exists, $a(V_*)=a_*$. Its mass alone contributes more than
$4H$ to the numerator by \eqref{w36:eq:k}. If no lift exists, the
elementary inequality
\[
 (1+x)^{2k}\le1+k4^k\max(x,0)\qquad(-1\le x\le1)
\]
follows by bounding the derivative on $[0,1]$. Functional calculus and
Proposition~\ref{w36:prop:prime} yield
\begin{align*}
 \|(1+A/M)^k f\|^2
 &=\int(1+a(V)/M)^{2k}\,d\nu(V)\\
 &\le \|f\|^2+\frac{k4^k}{M}(\epsilon C+E)
                     \int L(V)\,d\nu(V)\le 2H .
\end{align*}

It remains to explain the finite geometric evaluation. The relevant hyperspecial groups are compact and open. Every
spherical operator here acts on their fixed vectors by a finite sum of
right translates, one for each orbit under right multiplication in its support. Differential operators only differentiate the seed.
For each translated seed choose a compact set $C_0$ of representatives
covering its support modulo $N(\A_F)$. Choose a compact set $C_N$
surjecting onto $[N]$. The projected supports lie in the image in
$X$ of the finite union of $C_N C_0$. Cover this compact image by
finitely many relatively compact charts lifting to $G^1$ and use a
partition of unity. For a compact chart closure lifted into $C_1$,
every contributing rational coset has a representative in
\[
                G(F)\cap C_N C_0 C_1^{-1}.
\]
This set is finite by discreteness. Keep one representative per
$N(F)$-coset within each sum. Expanding each absolute square gives
the asserted finite integrals, including those in \eqref{w36:eq:energy}.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[kfig]
\foreach \x/\s/\t in {0/{Local data}/{$h,\delta$},2.9/{Fixed energy}/{$f,H,C$},5.8/{Power}/{$k$},8.7/{Primes}/{$\epsilon,Y$}} {
\node[fill=KWash,minimum width=2.35cm,minimum height=1.18cm,align=center] at (\x,0) {\s\\[2pt]\t};}
\foreach \x in {0,2.9,5.8} \draw[karr] (\x+1.2,0)--(\x+1.67,0);
\node[knote] at (4.35,-1.02) {The energy and the required mass are fixed before the cutoff is chosen.};
\end{tikzpicture}
\caption{Order of choices. The signed prime sum can be taken arbitrarily
far out without changing the initial function.}
\end{figure}

\subsection{The outstanding lower bound}
To see the issue with positivity, expand the translated and weighted
terms in each chart as $u_1,\ldots,u_t$, absorbing the square root
of the partition weight. The numerator sums expressions of the form
\[
      \sum_i\|u_i\|^2+
      2\Re\sum_{i<j}\langle u_i,u_j\rangle .
\]
The diagonal alone gives no lower bound for this expression.
Even two opposite terms of equal norm cancel. This observation
identifies the estimate needed from the arithmetic of the rational
translates. It supplies no example of a nonlifting parameter.
For every reduced input, the assertion $\cG>2$ is now
equivalent to lifting. Neither the simple pole for $D^\vee\otimes B$
nor local liftability alone proves this geometric inequality.

\section{Two representative positions suffice}\label{w36:sec:two}

For a retained set $I$ write $\mathcal U_I$ for weak realization of
\emph{every} supplied bounded parameter at that position, over every
number field. This quantifier allows independently varying the parameter
along the whole unitary center. Write $\mathcal L_{n,p}$ for lifting
every $c:K_F\to\PU(n)$ admitting weight $p$ over every such $F$.
A character on
\[
 E_c=\{(x,u)\in K_F\times\U(n):[u]=c(x)\}
\]
has weight $p$ when its restriction to the scalar circle is $z^p$.
A weight-one character gives a lift by dividing $u$ by that character.

\begin{proposition}\label{w36:prop:two}
Under the preceding hypotheses and the central-twist converse
of \cite[Theorem~1]{w36:Twist}, one has
\begin{align*}
 E_6:\quad
 \mathcal U_{13456}&\ \Longleftrightarrow\ \mathcal L_{6,3}
 \ \Longrightarrow\ \mathcal L_{3,3}
 \ \Longleftrightarrow\ \mathcal U_{1356}
 \ \Longleftrightarrow\ \mathcal U_{12356},\\
 E_7:\quad
 \mathcal U_{24567}&\ \Longleftrightarrow\ \mathcal L_{6,2}
 \ \Longleftrightarrow\ \mathcal U_{124567}.
\end{align*}
In particular $\mathcal U_{13456}$ and $\mathcal U_{24567}$ together
are equivalent to the full five-position assertion.
\end{proposition}
\begin{proof}
Every projective coordinate of the indicated weight occurs by
\cite[\S4]{w35:VI}. For each such parameter universal realization includes
all its regular central twists. The converse in \cite{w36:Twist} forces
the coordinate to lift. Conversely a lift suffices by \cite{w35:VI}.

For the one-way implication let $b$ be any projective three-space.
Set $c=\Sym^2 b$. The map $E_b\to E_c$ induced by symmetric square
is onto since every unit scalar is a square. Its kernel is $\mu_2$.
The character $(\det u)^2$ descends, with weight $3$ on $E_c$.
A lift of $c$ supplies a weight-one character there, hence a character
$\alpha$ of weight $2$ on $E_b$. Then $\det u/\alpha$ has weight
$1$. This is the symmetric-square calculation of \cite[\S4]{w35:VI}.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[kfig]
\node[khead] at (1.2,2.1) {$E_6$};
\node[fill=KWash,minimum width=2.3cm] (a) at (1.2,1.38) {$13456$};
\node[fill=KSand,minimum width=2.3cm] (b) at (5.55,1.38) {$1356$};
\node[fill=KSand,minimum width=2.3cm] (c) at (9.35,1.38) {$12356$};
\draw[karr] (a)--node[above,knote] {$\Sym^2$}(b);
\draw[karr,<->] (b)--(c);
\node[khead] at (1.2,.54) {$E_7$};
\node[fill=KWash,minimum width=2.3cm] (d) at (1.2,-.15) {$24567$};
\node[fill=KSand,minimum width=2.3cm] (e) at (5.55,-.15) {$124567$};
\draw[karr,<->] (d)--node[above,knote] {weight $2$}(e);
\end{tikzpicture}
\caption{Arrows are implications between universal realization
statements. The left column suffices. A single ambient realization
need not supply the family used in the converse.}
\end{figure}

\subsection{One polynomial in rank six}
There is a further simplification on the geometric side. Replace
the first projective action in Table~\ref{w36:tab:cases} by its symmetric
square. In this paragraph $W$ always has dimension $6$. Write
\[
    B=\End W,\qquad D'=B\ominus\mathbf1,\qquad
    d'=35,\quad r'=1260 .
\]
Here $D'$ is an actual representation, the traceless endomorphisms.
Use $D'$ in place of $D$ throughout the construction, with these
new dimensions. The Hecke weights in \eqref{w36:eq:prime} now use just
$\tr B_v-1$ in every row.

\begin{corollary}\label{w36:cor:six}
For this common rank-six construction, the inequality $\cG>2$ for
every reduced input is equivalent to lifting in all five positions.
With the converse of \cite{w36:Twist} it is equivalent to universal
ambient realization in the five positions.
\end{corollary}
\begin{proof}
We check the changes needed in Theorem~\ref{w36:th:geo}. The original
three-space lifts exactly when its symmetric square lifts, by the
preceding proof and functoriality of the symmetric square. In that
row $W=\Sym^2\C^3$ is irreducible and
$B=\mathbf1+V_8+V_{27}$ by the type $A_2$ tensor rule. In every row
$D'$ has no trivial summand. A line in $(D')^\vee\otimes\End V$
forces the simple factor $T$ of Lemma~\ref{w36:lem:noline} to act
nontrivially on $V$. For the old six-spaces the same proof applies.

For $T=\SU(3)$ a nontrivial isotypic summand of $V$ is a three-space
with multiplicity $a=1$ or $2$, or a symmetric square with $a=1$,
up to duality. On the fiber product the summand has action
$R(t)\otimes B_a(x,t)$ by Schur's lemma. The determinant of $B_a$
is a character restricting to the inverse $a$th power of the central
character of $R$. Its exponent modulo $3$ is nonzero. Raising it
to a suitable power cancels the scalar action on $W$. Thus the
absence-of-lines argument also holds in this row.

Finally $a_*$ tends to $\dim\End_J(D')$, since the pole counts
the common constituents of $D'$ and $B$ with multiplicity.
The limit is $1$ or $2$, so the same strict threshold $1/2$ works.
All analytic bounds used only dimensions and the absence of lines
in the failure case. Apply \cite{w35:VI,w35:VII} for the reductions to and
from connected images, and Proposition~\ref{w36:prop:two} for the ambient
claim.
\end{proof}

Thus it would suffice to prove one geometric lower bound in rank
$6$, with the indicated local data and simple images. This includes
the weight-$3$ symmetric-square inputs. Restricting to dense
$\PU(6)$ alone would omit those inputs and the two classical images.

\section{A linear criterion and a zero estimate}\label{w36:sec:linear}
We can remove the power $k$ from the test. This requires a lower
bound on the other spectral terms even when a lift exists. Throughout
this section we allow both the original construction and the common
rank-six construction of \S\ref{w36:sec:two}, writing $D$ for the chosen
test representation. In particular $D$ can be reducible. Use the
corresponding dimensions, $D_0$, $Q_0$, $C$, $E$, $H$ and $\delta$.

\begin{theorem}\label{w36:th:linear}
There is an explicit constant $C_1\ge C$ such that whenever
\begin{equation}\label{w36:eq:short}
 a_*>1/2,\qquad (\epsilon C_1+E)H<\delta/8 ,
\end{equation}
the single real number
\[
 \mathcal J=\langle Af,f\rangle
 =\epsilon\sum_{\substack{v\notin S\\q_v\le Y}}
    \frac{\log q_v}{q_v^{1+\epsilon}}\tr D_v\,\|T_v f\|^2
\]
satisfies
\[
  |\mathcal J|<\delta/8\quad\text{without a lift},\qquad
  \mathcal J>3\delta/8\quad\text{with a lift}.
\]
Such choices exist. Thus a uniform proof of $\mathcal J>\delta/8$
would suffice, including for all five positions via \S\ref{w36:sec:two}.
\end{theorem}

\subsection{The part fixed by the simple factor}
Use $U,T$ from Lemma~\ref{w36:lem:noline} separately for each $V$.
Decompose $V$ into $T$-isotypic spaces $R_j\otimes M_j$. They
are $U$-stable. On the fiber product with $T$ this is a genuine
tensor decomposition. In particular $\End M_j$ descends to $U$.
Write $\tau_0=\tau(V)^T$ and $\tau_1$ for its orthogonal complement.

\begin{lemma}\label{w36:lem:fixed}
For nonnegative integers $b_j$ we have
\[
 \tau_0\simeq\bigoplus_j b_j\,\End M_j,\qquad
 \tr\tau_0(g)\ge0\quad(g\in U).
\]
\end{lemma}
\begin{proof}
The space $\tau_0$ is $\operatorname{Hom}_T(D,\End V)$.
A cross term between different $T$-types could contribute only if
the two central characters on $Z(T)$ coincide, since $D$ factors
through $J$. In the original rows the nontrivial types fill the
space, except possibly a four-space and trivial types for $\SU(4)$.
These have distinct central characters. In the symmetric-square
row of \S\ref{w36:sec:two} a six-space fills $V$, and among smaller
types the $3$, $3^\vee$ and $\mathbf1$ have distinct characters.
Thus only diagonal blocks contribute. The group $U$ acts on $D$
and on $\End R_j$ through the same inner action of $T$. It acts
trivially on $\operatorname{Hom}_T(D,\End R_j)$, of dimension $b_j$.
The remaining action has trace the squared modulus of the trace
on $M_j$, independent of the scalar choice.
\end{proof}

\subsection{An auxiliary representation for each moving summand}
Let $\rho$ be any irreducible constituent of $\tau_1$. Its restriction
to $T$ is isotypic with nonzero highest weight $\lambda$, by the
inner action in \S2. Choose a constituent $\beta$ of $\rho\otimes\rho$
whose $T$-type has highest weight $2\lambda$. The tensor of two highest
weight vectors ensures existence. Put
\[
             P=\mathbf1+\rho+\beta,\qquad R=\End P .
\]
The three summands of $P$ are inequivalent even up to a character
twist, since their $T$-types differ. A self-twist by a nonzero imaginary
norm power is impossible by determinants. Thus $R$ has three trivial
constituents and no other norm characters. Other finite self-twists
cause no poles.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[kfig]
\foreach \x/\s/\t in {0/{\mathbf1}/0,3.9/{\rho}/{\lambda},7.8/{\beta}/{2\lambda}} {
\node[fill=KWash,minimum width=1.6cm,minimum height=.75cm] at (\x,0) {$\s$};
\node[knote] at (\x,-.71) {weight $\t$};}
\foreach \x in {0,3.9} {
\draw[karr] (\x+.87,.19)--node[above,knote] {$\rho$}(\x+3.03,.19);
\draw[<-,draw=KOchre] (\x+.87,-.19)--node[below,knote] {$\rho^\vee$}(\x+3.03,-.19);}
\end{tikzpicture}
\caption{Three diagonal identities and four off-diagonal inclusions
in $\End P$. The second forward inclusion follows by tensor adjunction
from $\beta\subset\rho\otimes\rho$.}
\end{figure}

For $\sigma>1$ put $Z_\rho(\sigma)=\Re(\Lambda'/\Lambda)(\sigma,\rho)$.
By applying the paired product of Lemma~\ref{w36:lem:had} to
$\rho\oplus\rho^\vee$, and using conjugation of their zeros,
\begin{equation}\label{w36:eq:zeros}
 Z_\rho(\sigma)=\sum_{\Lambda(w,\rho)=0}
     \frac{\sigma-\Re w}{|\sigma-w|^2}\ge0 ,
\end{equation}
with multiplicities. The four inclusions give two copies each of
$\rho,\rho^\vee$, counting four copies if self-dual. After removing
these the remaining product, with its poles cleared, still satisfies
Lemma~\ref{w36:lem:had}. Hence for $0<t\le1$,
\begin{equation}\label{w36:eq:boundZ}
 4Z_\rho(1+t)\le
 \Re\frac{\Xi_R'}{\Xi_R}(1+t)\le 3/t+K L(V),\qquad
 \Xi_R(s)=(s(s-1))^3\Lambda(s,R).
\end{equation}

Here are explicit constants for the last inequality. Let
$A_v=n^2a_v(D)+2dn^2m_v+r$, $N_0=(1+r+r^2)^2$, and take
\begin{align*}
 K={}&4+N_0\log|\operatorname{disc} F|+
          10eN_0(4D_0+20)\\
 &+N_0\sum_{v\in S_f}
    \left((4A_v+1)\log q_v+\frac{\log q_v}{q_v-1}\right).
\end{align*}
Indeed $R$ is a summand of $\End(\mathbf1+\tau+\tau^{\otimes2})$.
Each tensor word has length at most four, with duals allowed.
The codimension bound of \S4 gives conductor exponent at most
$N_0(4A_v+1)$ after summing the words, using one monodromy allowance
per dimension. At infinity each exponent has modulus at most
$4(D_0+4)L(V)$ before the possible shift by one. At good places
$-L_f'/L_f$ for $R$ has nonnegative coefficients
$|\tr P_v^a|^2\log q_v$ at every prime power. Bad places cost the
last fraction in the formula for $K$. These estimates and the pole
terms give \eqref{w36:eq:boundZ}.

\begin{lemma}\label{w36:lem:near}
Put $B_0=K L(V)$ and $\eta=1/(4B_0)$. Then $\Lambda(s,\rho)$
has no zero in $|1-s|\le\eta/8$, and
$Z_\rho(1+\epsilon)\le264 B_0$ for $0<\epsilon\le1$.
\end{lemma}
\begin{proof}
By \eqref{w36:eq:boundZ}, $\eta Z_\rho(1+\eta)\le13/16$.
One zero $w$ in the indicated disk would contribute at least $8/9$
after multiplication by $\eta$. Indeed
$\Re(1+z)^{-1}\ge 1/(1+a)$ for $|z|\le a<1$, applied to
$z=(1-w)/\eta$ and $a=1/8$. This follows by clearing denominators
and using $\Re z\le a$ and $|z|^2\le a^2$.

For $\epsilon\le\eta$ every zero now satisfies
\[
 |1+\eta-w|\le |1+\epsilon-w|+\eta
                \le9|1+\epsilon-w|,
\]
since $\Re w\le1$. Its numerator in \eqref{w36:eq:zeros} only increases
on replacing $\epsilon$ by $\eta$. Thus
$Z_\rho(1+\epsilon)\le81Z_\rho(1+\eta)\le(81\cdot13/4)B_0$.
For $\epsilon>\eta$ use \eqref{w36:eq:boundZ} directly.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{w36:th:linear}]
Take $C_1=C+265rK$. For each $\rho$ in $\tau_1$ the gamma
logarithmic derivatives have absolute sum at most $K L(V)$ by
the same digamma estimate as in \S4. Since the log conductor is
nonnegative, Lemma~\ref{w36:lem:near} gives
\[
 -\Re\frac{L_f'}{L_f}(1+\epsilon,\rho)\ge -265 K L(V).
\]
Sum with multiplicities, at most $r$ in total. Discard prime powers
of degree at least two, bad places and the tail as in \S5, charging
their total cost once using $\dim\tau_1\le r$. The part $\tau_0$
contributes nonnegatively to the finite prime sum by
Lemma~\ref{w36:lem:fixed}. We have proved the uniform lower estimate
\[
              a(V)\ge-\epsilon C_1 L(V)-E .
\]
Integrate against $\nu$. Without a lift, Proposition~\ref{w36:prop:prime}
also gives the upper bound, proving the first assertion. With a lift,
reserve mass $\delta$ at $a_*$, apply the lower bound to the remaining
measure and obtain
\[
 \mathcal J\ge \delta a_*-(\epsilon C_1+E)H>3\delta/8 .
\]
The search in \S6 works with \eqref{w36:eq:short} as well.
\end{proof}

\subsection{The remaining sign}
In the common rank-six test the only varying arithmetic weight beyond
the prime cutoff is $\tr B_v-1$. Put $w_v=\epsilon(\log q_v)
q_v^{-1-\epsilon}\|T_v f\|^2$. The exact outstanding inequality is
\[
 \boxed{\displaystyle
     \sum_{\substack{v\notin S\\q_v\le Y}}w_v\,\tr B_v
       >\sum_{\substack{v\notin S\\q_v\le Y}} w_v+\delta/8 .}
\]
Both sums are nonnegative. The mean of $\tr B_v$ for the unweighted
prime distribution is $1$, since $B$ has one invariant line.
We need positive correlation with the geometric norms. Equidistribution
of the projective classes alone does not estimate that correlation.

\section{Choosing the cutoff in advance}\label{w36:sec:cutoff}
We finish with a version of Theorem~\ref{w36:th:linear} that chooses
$Y$ before inspecting the good-place comparison sums. We keep $K$
as in \S8. The bound is large. Its purpose is to specify the
dependence on the input.

\subsection{A shorter estimate for the moving terms}
Put $b_0=K L(V)$ and $h_0=1/(2b_0)$. By \eqref{w36:eq:boundZ} we have
$h_0 Z_\rho(1+h_0)\le7/8$. For each zero $w$ and
$0<\epsilon\le h_0$ put
\[
    z=\frac{h_0}{1+h_0-w}=x+iy,\qquad u=1-\epsilon/h_0 .
\]
By \eqref{w36:eq:zeros}, $0\le x\le7/8$. The identity
\[
 \frac{x}{1-ux}-\Re\frac{z}{1-uz}
   =\frac{u y^2}{(1-ux)|1-uz|^2}
\]
gives $h_0 Z_\rho(1+\epsilon)\le 8\sum_w x\le7$.
For $\epsilon>h_0$ apply \eqref{w36:eq:boundZ} directly. Thus
$Z_\rho(1+\epsilon)\le14K L(V)$ throughout. Each moving
summand has dimension at least $3$, since the simple Lie algebra
has dimension at least $8$ and cannot inject into $\mathfrak u(2)$.
Charging the gamma errors together costs at most
$10er(D_0+7)L(V)$, already included in $C L(V)$. Hence
$C_1=C+14\lfloor r/3\rfloor K$ works in \eqref{w36:eq:short}.

\subsection{The field contribution}
Write $Q=|\operatorname{disc}F|$, $G_F(s)=L_\infty(s,\mathbf1)$,
$R_F=\res_{s=1}\zeta_F(s)$ for the finite zeta function, and
\[
 X_F(s)=s(s-1)Q^{s/2}G_F(s)\zeta_F(s),\qquad
 M_F=\frac{2Q^{1/2}G_F(2)\,2^e}{G_F(1)R_F}.
\]
Integrate the nonnegative real logarithmic derivative summands of
$X_F$ from $1$ to $2$. Each zero $w$ satisfies
\[
  \log\frac{|2-w|}{|1-w|}
       \le \log\frac{X_F(2)}{X_F(1)}\le\log M_F .
\]
Comparing each zero term at $1+\epsilon$ and $2$ now gives
\[
 \frac{X_F'}{X_F}(1+\epsilon)
 \le M_F^2\frac{X_F'}{X_F}(2)
 \le M_F^2(3/2+\tfrac12\log Q+20e).
\]
With $D_F=20e+M_F^2(3/2+\tfrac12\log Q+20e)$ this yields
$-\zeta_F'/\zeta_F(1+\epsilon)\ge1/\epsilon-D_F$.

\subsection{A prescribed finite set of primes}
Apply the same moving-term argument to $\tau_*=D^\vee\otimes B$.
It factors through $J$, so its fixed part consists of exactly
$m=\dim\End_J(D)$ trivial summands. Write $B_\infty$ for the largest
modulus of an infinitesimal character coordinate of $B$. Use
\[
  A_v^*=n^2a_v(D)+d\,a_v(B)+r,\qquad X_*=D_0+B_\infty .
\]
These bound the bad conductor and the modulus of each archimedean
exponent of $\tau_*$ before gamma shifts, by the tensor argument
of \S4. Define $K_*$ by the formula for $K$ with $A_v^*$ in place
of $A_v$ and $4X_*+4$ in place of $4D_0+20$. Here the energy factor
is $1$, since both $D$ and $B$ are fixed. Summing the estimates
for the $m$ scalar and at most $\lfloor r/3\rfloor$ moving summands
and subtracting the omitted prime powers and tail gives
\begin{align*}
 a_*&\ge m-\epsilon C_*-E,\\
 C_*&=mD_F+14\lfloor r/3\rfloor K_*+10er(X_*+2)
       +4re+r\sum_{v\in S_f}\frac{\log q_v}{q_v-1}.
\end{align*}

\begin{proposition}\label{w36:prop:cutoff}
Take
\[
 \epsilon=\min\left\{\tfrac12,\frac1{8C_*},\frac{\delta}{32 C_1 H}\right\},
 \qquad E_0=\min\left\{\tfrac18,\frac{\delta}{32H}\right\}
\]
and any integer
$Y\ge\max\{3,(2re/(\epsilon E_0))^{2/\epsilon}\}$.
Then $a_*\ge3/4$ and $(\epsilon C_1+E)H\le\delta/16$.
\end{proposition}
\begin{proof}
Put $v=\epsilon\log Y$. Since $1+v\le2\exp(v/2)$,
\[
 E=\frac{re}{\epsilon}(1+v)\exp(-v)
       \le \frac{2re}{\epsilon}Y^{-\epsilon/2}\le E_0.
\]
Apply the two minima and $m\ge1$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[kfig,x=.8cm]
\draw[kaux] (-1.6,0)--(12,0);
\draw[line width=2.1pt,KOchre] (-1,0)--(1,0);
\draw[line width=2.1pt,KTeal,->] (11,0)--(12,0);
\foreach \x in {-1,1,11} \fill[KInk] (\x,0) circle (1.8pt);
\draw[KRule,dashed] (2,-.35)--(2,.8);
\foreach \x/\s in {-1/{-1},1/1,2/2,11/11} \node[knote] at (\x,-.38) {$\s$};
\node[knote] at (0,.41) {No lift};
\node[knote] at (6,.41) {Excluded};
\node[knote] at (11.45,.41) {Lift};
\node[khead] at (5.25,1) {Linear statistic in units of $\delta/16$};
\end{tikzpicture}
\caption{With the prescribed cutoff the absolute error is at most
one unit. A lift contributes at least twelve units before this error.
The dashed line marks the decision threshold.}
\end{figure}

For this choice, integrating as in Theorem~\ref{w36:th:linear} yields
\[
 \left|\mathcal J\right|\le \delta/16\quad\text{without a lift},
 \qquad
 \mathcal J\ge 11\delta/16\quad\text{with a lift}.
\]
The constants certify separation for each arithmetic input.
The outstanding uniform estimate is the boxed inequality of \S8.

\section{Isolating the off-diagonal contribution}
We can identify exactly which part of the geometric sum must
carry a signal. Increase $C_1$ to $\max(C_1,20rK_*)$ before
choosing the cutoff of Proposition~\ref{w36:prop:cutoff}. For every
good $v$ define
\[
 b_v=1+q_v+\cdots+q_v^{n-1},\qquad
 g_v=\operatorname{diag}(\varpi_v,1,\ldots,1,\varpi_v^{-1}).
\]
Write $\mathcal R$ for right translation. Define the real sum
\begin{equation}\label{w36:eq:off}
 \mathcal O_f=\epsilon\!\!\sum_{\substack{v\notin S\\q_v\le Y}}
  \frac{\log q_v}{q_v^{1+\epsilon}}\,
   \tr D_v\,
  \frac{b_v(b_v-1)}{q_v^{n-1}}\,\langle\mathcal R(g_v)f,f\rangle .
\end{equation}

\begin{theorem}\label{w36:th:off}
With these choices
\[
 \begin{array}{rl}
      |16\mathcal O_f/\delta|\le2 &\text{if there is no lift},\\
      16\mathcal O_f/\delta\ge10 &\text{if there is a lift}.
 \end{array}
\]
Thus the single strict lower bound $\mathcal O_f>\delta/8$
suffices. Each summand uses just one translate of $f$.
\end{theorem}

\begin{proof}
Let $K_v=G(\OO_v)$ and decompose the double coset of
$\operatorname{diag}(\varpi_v,1,\ldots,1)$ into disjoint sets
$x_i K_v$. They correspond to the $b_v$ hyperplanes in the residue
space. The normalized operator $T_v$ is $q_v^{-(n-1)/2}$ times the
sum of these translations on fixed vectors. If $i\ne j$, the lattices
$x_i\OO_v^n$ and $x_j\OO_v^n$ have intersection of index $q_v$ in
each, so $x_i^{-1}x_j$ lies in $K_v g_v K_v$ by elementary divisors.
This double coset is invariant under inversion. Consequently
\[
 \|T_v f\|^2=\frac{b_v}{q_v^{n-1}}\|f\|^2+
 \frac{b_v(b_v-1)}{q_v^{n-1}}\langle\mathcal R(g_v)f,f\rangle .
\]

The first term has small total contribution. Indeed $D$ is a
summand of $\tau_*$, since $B$ contains the identity and $D$ is
self-dual. It has no $T$-fixed vectors. Apply \S9 to its moving
summands alone. Their completed real logarithmic derivatives sum to
at most $14rK_*$. The finite logarithmic derivative in absolute
real part costs at most another $2K_*$ for the conductor and gamma
terms by the bounds for $\tau_*$. The costs of removing prime
powers of degree at least two and the bad places are bounded by
$4re$ and $r\sum_{v\in S_f}\log q_v/(q_v-1)$, respectively, each
at most $K_*$. Replacing $1$ by $b_v/q_v^{n-1}$ costs at most
\[
 2de\sum_{j\ge2}(\log j)/j^2\le4de\le K_* ,
\]
since the added weight is at most $2/q_v$. Including the tail yields
\[
 |\mathcal J-\mathcal O_f|\le
       (20rK_*\epsilon+E)\|f\|^2\le\delta/16 .
\]
Combine this with the separation at the end of \S9.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[kfig]
\foreach \i in {0,...,3}{
  \foreach \j in {0,...,3}{
    \ifnum\i=\j
    \fill[KSand] (.53*\i,-.53*\j) rectangle +(.47,.47);
    \node[knote,text=KOchre] at (.53*\i+.235,-.53*\j+.235) {$d$};
    \else
    \fill[KWash] (.53*\i,-.53*\j) rectangle +(.47,.47);
    \node[knote,text=KTeal] at (.53*\i+.235,-.53*\j+.235) {$a$};
    \fi}}
\node[anchor=west,khead,text=KOchre] at (2.65,.18) {Equal hyperplanes};
\node[anchor=west] at (2.65,-.27) {$b_v$ copies of $\|f\|^2$};
\node[anchor=west,khead] at (2.65,-.96) {Distinct hyperplanes};
\node[anchor=west] at (2.65,-1.41) {$b_v(b_v-1)$ copies of $\langle\mathcal R(g_v)f,f\rangle$};
\end{tikzpicture}
\caption{A schematic corner of the Gram matrix of the translates.
Every off-diagonal entry at a fixed place is the same real number.}
\end{figure}

In the common rank-$6$ test of \S7 the matrix and weight are
\[
 g_v=\operatorname{diag}(\varpi_v,1,1,1,1,\varpi_v^{-1}),
 \qquad \tr B_v-1 .
\]
The diagonal terms alone fall below the required threshold.
We have not obtained the off-diagonal correlation
in \eqref{w36:eq:off} by this method.

\KMfinish
\KMstart{37}
\def\KMchap{37}\def\KMguide{kmpart8}\def\KMpart{VIII}\def\KMrunning{Hecke sums and exceptional groups}\def\KMbridge{The gap in the norm test of \hyperlink{work36}{Chapter~36} comes from an average over primes. We replace this average by a sum over squarefree ideals. How short an interval can we use and still detect the spectral projection? We also ask how the estimate changes in a prescribed ray class.}
\def\chaptername{Chapter 37\space\textperiodcentered\space\S}
\KMarticle
\KMreset{corollary}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{remark}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother


\definecolor{KInk}{gray}{0}
\colorlet{KTeal}{KMteal}
\colorlet{KOchre}{KMrust}
\definecolor{KMuted}{gray}{0.2039}
\definecolor{KRule}{gray}{0.5451}
\colorlet{KWash}{KMmint}
\colorlet{KSand}{KMsand}
\tikzset{
  kfig/.style={x=1cm,y=1cm,font=\small,text=KInk,
    line width=.62pt,line cap=round,line join=round,>={Stealth[length=4.2pt,width=3.6pt]}},
  khead/.style={font=\sffamily\bfseries\footnotesize,text=KTeal},
  knote/.style={font=\footnotesize,text=KMuted},
  karr/.style={->,draw=KTeal,line width=.82pt},
  kaux/.style={draw=KRule,line width=.45pt}
}

\hypersetup{pdftitle={Squarefree Hecke sums and projective lifting},pdfauthor={Komorebi P.}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\A}{\mathbb A}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\Ad}{\mathrm{Ad}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\ext}{\mathop{\bigwedge}\nolimits}
\setlength{\emergencystretch}{1em}
\newcommand{\PU}{\mathrm{PU}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\PSO}{\mathrm{PSO}}
\newcommand{\PO}{\mathrm{PO}}
\newcommand{\PSp}{\mathrm{PSp}}
\newcommand{\Std}{\mathrm{Std}}
\newcommand{\der}{\mathrm{der}}
\newcommand{\Sat}{\operatorname{Sat}}
\newcommand{\GSO}{\mathrm{GSO}}
\newcommand{\PGSO}{\mathrm{PGSO}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\BC}{\operatorname{BC}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\U}{\mathrm U}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\Frob}{\mathrm{Fr}}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\Gam}{\Gamma}
\newcommand{\HH}{\widetilde H}
\newcommand{\rh}{\widetilde\rho}
\newcommand{\Qb}{\overline{\mathbb Q}_{\ell}}
\newcommand{\KR}{K_0^+}
\newcommand{\HT}{\mathrm{HT}}

\newcommand{\R}{\mathbb R}
\newcommand{\res}{\operatorname*{Res}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\cG}{\mathcal G}

\newcommand{\cR}{\mathcal R}
\newcommand{\cH}{\mathcal H}
\newcommand{\cM}{\mathcal M}
\newcommand{\cP}{\mathcal P}
\newcommand{\cT}{\mathcal T}
\newcommand{\aaI}{\mathfrak a}
\newcommand{\mm}{\mathfrak m}
\newcommand{\Nm}{\mathrm N}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother

\KMbegin

\hypertarget{work37}{}\label{work37}\pdfbookmark[1]{37. Squarefree Hecke sums and projective lifting — Short intervals and ray classes in the 5 Levi positions of E6 and E7}{workmark37}

\title[Squarefree Hecke sums and projective lifting]{Squarefree Hecke sums and\\ projective lifting\\[5pt]
{\small Short intervals and ray classes in the $5$ Levi positions of $E_6$ and $E_7$}}
\author{Komorebi P.}
\date{December 30, 2026}
\maketitle
\begin{abstract}
We replace the prime average of Chapter~36 by a sum over squarefree
ideals. A single diagonal translate per ideal detects the full
spectral projection onto lifts and their duals, with a power saving
in short intervals and uniformly in growing ray classes. We give an explicit cutoff in terms of the analytic bounds. The argument
uses the assumed all-place general linear correspondence. We obtain
a necessary and sufficient lower bound for unrestricted realization
in the five positions. We also give an equivalent approximation
criterion with an explicit bound on the cost of the test vectors.
A two-scale argument rules out one support choice for finite
interpolation. In \S10 we assume further results
on a marked parameter group. Under these hypotheses we obtain
projective lifts in every rank and simultaneous occurrence at all
places for $441$ of the $448$ labeled Levi subsets of the three
split groups of type \(E\). For a bounded elliptic ordinary
position on split \(E_8\), centralizer order greater than \(27\)
suffices for discrete occurrence of the pinned member under the
additional hypotheses of \S\ref{w37:orders}. For a single compact \(E_8\) element
of order dividing \(3p\), where \(p\ge5\) is prime, we then
show how to recover its adjoint spectrum from two power traces.
\end{abstract}

\begin{KMrouteguide}
\KMroute{w37:first-interval}{1--5}{The geometric sum and its normalization}
\KMroute{w37:interval-t}{6--9}{Short intervals and the cost of interpolation}
\KMroute{w37:marked}{10.1--10.4}{Projective lifts and the count of Levi subsets}
\KMroute{w37:orders}{10.5--10.7}{Centralizers and the reduction to a finite image}
\KMroute{w37:triple-start}{10.8--10.13}{Joint characters and bounds for a finite image}
\KMroute[\S]{w37:minuscule-reconstruction}{10.14}{The order test for the pinned member}
\KMroute[\S]{w37:trace3p}{11}{Choosing power traces for a single element}
\end{KMrouteguide}
\clearpage

\section{The question}\label{w37:first-interval}
Under the hypotheses of \hyperlink{work33}{Chapters~33},
\hyperlink{work34}{34} and \hyperlink{work36}{36}
\cite{w35:VI,w35:VII,w37:IX}, we ask whether every
bounded parameter in the following positions has an automorphic
realization with the prescribed Satake classes outside a finite set.
The realization and the exceptional set may depend on the parameter.
\[
\begin{array}{ccl}
 \text{Group}&\text{Retained nodes}&\text{Derived types}\\
 \hline
 E_6 &1356,\ 12356,\ 13456 & A_2+A_2,\ A_2+A_2+A_1,\ A_5\\
 E_7 &24567,\ 124567 & A_5,\ A_5+A_1
\end{array}
\]
Normalized induction is allowed. We assume the full all-field and
all-place general linear dictionary of \cite{w34:GL} in its classical
interpretation, including temperedness, tensor products, characters,
finite-extension compatibility and the pole test. We use the
standard analytic and spectral results of \cite[\S\S1--5]{w37:IX}.
The universal ambient equivalence uses the separate central-twist
converse of \cite{w36:Twist}. We make no algebraicity hypothesis.

The reduction in \cite[\S7]{w37:IX} puts all the remaining connected
actions on a six-dimensional space up to scalars. Over the resulting number field
$F$, write $c:K_F\to J\subset\PU(6)$ for the dense projective
parameter and $T$ for the simply connected cover of $J$.
We seek a continuous lift of $c$ to $\U(6)$.
Write $W$ for the action of $T$. Its endomorphism action descends
to $J$. Let $B$ be the pullback of this action along $c$.
We use one irreducible summand $D$ of $B$ as in \cite{w37:Cell}.
The rows of Table~\ref{w37:tab:t} classify the reduced actions.
A retained node set may lead to several rows.
\begin{table}[ht]
\centering
\caption{Test systems. The two $\SU(6)$ rows have different available
scalar weights. The first row uses the symmetric square of the original
projective action in rank three.}\label{w37:tab:t}
\begin{tabular}{@{}llrclrr@{}}
\toprule
& $T$ & $p$ & $W$ & Dimensions in $B$ & $d$ & $r$\\
\midrule
$E_6$ & $\SU(3)$&3&$\Sym^2\,3$& $1+8+27$&27&945\\
$E_6$ & $\SU(6)$&3&$6$& $1+35$&35&1225\\
$E_7$ & $\SU(6)$&2&$6$& $1+35$&35&1225\\
$E_7$ & $\Sp(3)$&2&$6$& $1+14+21$&21&735\\
$E_7$ & $\SU(4)$&2&$\ext^2 4$& $1+15+20$&20&700\\
\bottomrule
\end{tabular}
\end{table}

\noindent Here $p$ is the available scalar weight on the pullback of
$\U(6)\to\PU(6)$. A character of weight $p$ restricts to
$z\mapsto z^p$ on the scalar circle. In each row we choose the
constituent $D$ of largest dimension $d$. Each $D$ is
self-dual and occurs once. We set $r=35d$, using the traceless
endomorphisms of the variable six-space.

\subsection{The geometric sum}
Let $G=\GL_6$, $X_F=G(F)\backslash G(\A_F)^1$, and let $\cR$
denote right translation, extended trivially on the positive scalar
factor. Take the seed and filtered function $f\in C_c^\infty(X_F)$
of \cite[\S\S3--4]{w37:IX}, recalled below. Take $S$ to contain infinity,
the ramified places of $D,B$ and the nonspherical places of $f$.
Include all exceptional finite levels from the construction in $S$.
We enlarge $S$ by all finite places with $q_v\le(8r)^2$.
For a remaining place set
\[
 b_v=\sum_{j=0}^5 q_v^j,\quad
 g_v=\operatorname{diag}(\varpi_v,1,1,1,1,\varpi_v^{-1}),\qquad
 t_v=\frac{b_v(b_v-1)}{q_v^5}\tr D_v .
\]
For a squarefree integral ideal $\aaI$ supported outside $S$, set
\begin{equation}\label{w37:eq:c}
 c_f(\aaI)=\left(\prod_{v\mid\aaI}t_v\right)
       \left\langle\cR\left(\prod_{v\mid\aaI}g_v\right)f,f\right\rangle .
\end{equation}
This is real by double-coset inversion. It is a finite sum of compact
integrals by the rational-matrix expansion of \cite[\S6]{w37:IX}.
The product is taken at distinct places. No power of a matrix at
a single place occurs.

Write $e=[F:\mathbb Q]$, $h=er$, $k=h+2$. Fix a smooth enough
nonnegative weight of integral $1$ by taking
\[
 w(y)=\frac{(2k+1)!}{k!^2}y^k(1-y)^k\quad(0\le y\le1),
 \qquad w(y)=0\quad\text{otherwise}.
\]
Use ordinary ray classes of finite modulus $\mm$, with $M=\Nm\mm$
and $h_\mm$ the ray class number. If $0<\Delta\le1$ and
$X\ge1$, put
\begin{equation}\label{w37:eq:sum}
 \mathcal S_{\mm,a}(X,\Delta)=\frac{1}{X\Delta}
 \sum_{\substack{\aaI\ \mathrm{squarefree},\ (\aaI,S\mm)=1\\
                         [\aaI]_\mm=a}}
 w\left(\frac{\Nm\aaI-X}{X\Delta}\right)c_f(\aaI).
\end{equation}
Coprimality to $S$ refers to its finite places. The sum is supported
in the interval $[X,X+X\Delta]$.

\begin{theorem}\label{w37:th:main}
For suitable $C_f$ independent of $\mm,a,X,\Delta$ and positive
$R_\mm$ depending only on $D,B,S,\mm$, we have
\[
 \left|\mathcal S_{\mm,a}(X,\Delta)
       -\frac{R_\mm}{h_\mm}\|\cP f\|^2\right|
 \le C_f M^{2r}X^{-1/4}\Delta^{-k}.
\]
Here $\cP$ projects onto all cuspidal lifts and their duals in
$L^2(X_F)$. Its mass is zero without a lift and at least a prescribed
$\delta>0$ with a lift. The numbers $R_\mm$ satisfy
$R_\mm\ge R_1/M$, and we give a positive lower bound for $R_1$.
\end{theorem}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[kfig]
\draw[kaux] (0,0)--(10.6,0);
\foreach \x/\t in {0.5/1,2.2/1,3.5/1,4/1,4.6/1,5.5/1,6.6/1,7.6/1,8.5/1,9.8/1} \draw[kaux] (\x,-.09)--(\x,.09);
\fill[KWash] (3.2,.02) ..controls (4.65,.02) and (4.4,1.56)..(5.3,1.56) ..controls(6.2,1.56) and (5.95,.02)..(7.4,.02)--cycle;
\draw[KTeal,thick] (3.2,.02) ..controls (4.65,.02) and (4.4,1.56)..(5.3,1.56) ..controls(6.2,1.56) and (5.95,.02)..(7.4,.02);
\foreach \x/\y in {3.5/.03,4.6/1.07,6.6/.17} \fill[KOchre] (\x,\y) circle (2.1pt);
\node[knote] at (3.2,-.34) {$X$};
\node[knote] at (7.4,-.34) {$X+X\Delta$};
\node[khead] at (5.3,1.96) {One prescribed ray class};
\end{tikzpicture}
\caption{We restrict to squarefree ideals within one class and one
interval. The weight is schematic. A genuine lift gives the same
positive main term in every class of the chosen modulus.}
\end{figure}

\section{Why a single constituent detects exactly the desired cusps}
The construction of \cite[\S\S3--4]{w37:IX} normalizes any possible
lift by a Hecke twist so its finite local data at a fixed exceptional
set and its archimedean parameters range over a finite list. We recall
the ingredients that matter here. The finite unit characters extend
to idele class characters. After normalizing the positive real factor
one need only retain determinants modulo sixth powers in the finitely
generated group of unitary characters trivial on these units and on
the positive scalar factor.

A common Whittaker bump near the identity, spherical at the remaining
finite places, has nonzero overlaps $I_i$ with the normalized list.
With $U_i$ the upper bounds for the corresponding cusp norms squared
in \cite[\S3]{w37:IX}, use the spherical operator of transform
$\prod_{i\ne j}(1-q_u^{-1}z_i/z_j)$ at a good place $u$ on the
Poincar\'e series of that bump. This gives $f$. The polynomial kills
every inducing Speh block of length greater than one. Hence the
remaining spectral data $V$ are unitary isobaric sums, by the GL
hypotheses, and we can take
\[
      \delta=(1-q_u^{-1})^{60}\min_i |I_i|^2/U_i
\]
with the minimum over the ratios. In particular there is no spectral
search in the choices of $f$ and $\delta$.

\begin{lemma}\label{w37:lem:det}
Put $\tau(V)=D^\vee\otimes\End^0 V$, where the superscript denotes
traceless endomorphisms. If this representation contains any character,
$V$ is a lift or the dual of a lift. In this case
\[
 \tau(V)=\tau_*:=D^\vee\otimes(B\ominus\mathbf1)
\]
up to isomorphism. Its only character is one trivial summand.
\end{lemma}
\begin{proof}
As in \cite[\S2]{w37:IX}, take the joint compact closure in $J\times\U(V)$.
Exactly one simple factor of the simply connected cover of its
connected derived group maps onto $J$. Identify that factor with $T$.
Conjugation on it by any component is inner, induced by the
$J$-coordinate. A character is trivial on $T$, so the irreducible
$T$-module $D$ must occur in $\End V$.

In types $A_5,C_3$ any nontrivial irreducible type takes all six
dimensions. In $A_2$ the alternatives to a symmetric square and
its dual consist of blocks of size at most three. Their pairwise Hom
spaces have dimension at most nine, excluding the $27$. In $A_3$
the remaining blocks have size at most four and exclude the $20$.
These are the small-type lists in \cite[\S4]{w35:VII}. Thus $V$ restricts
to $W$ or $W^\vee$. Its matrices implement the same conjugations
as the corresponding lifts of the $J$-coordinate, up to scalars
by Schur's lemma. This recovers $c$ up to duality. Now use Table~\ref{w37:tab:t}
and the absence of nontrivial characters of $J$.
\end{proof}

\section{The Euler product of the geometric coefficients}
For $v\notin S$ let $T_v$ have Satake transform $\sum z_i$. By
the hyperplane count in \cite[\S10]{w37:IX}, the compression of
$\cR(g_v)$ to spherical vectors, multiplied by $b_v(b_v-1)/q_v^5$,
is
\[
            T_v^* T_v-\frac{b_v}{q_v^5} .
\]
Indeed there are $b_v$ equal pairs and $b_v(b_v-1)$ ordered
unequal pairs. Two different inverse images of hyperplanes have
intersection of index $q_v$ in both lattices. Since all factors act
at distinct places, compression commutes across these factors.
Writing $d\nu_f$ for the squared spectral mass of $f$, we obtain
\begin{align*}
 c_f(\aaI)&=\int\prod_{v\mid\aaI} A_v(V)\,d\nu_f(V),\\
 A_v(V)&=\tr D_v\left(|\tr V_v|^2-b_v/q_v^5\right)
          =\tr\tau(V)_v+e_v,\qquad |e_v|\le2d/q_v .
\end{align*}
In particular $|A_v(V)|\le r$ by temperedness and
$1\le b_v/q_v^5\le2$. The scalar correction is essential to
using only the indicated translate.

For a ray class character $\xi$ modulo $\mm$, use its associated
unitary Hecke character with the convention $\xi(\mathfrak p_v)$
for the unramified eigenvalue. Put
\[
 F_{V,\xi}(s)=\prod_{v\notin S,\ v\nmid\mm}
       (1+A_v(V)\xi(\mathfrak p_v)q_v^{-s})\qquad(\Re s>1).
\]
Let $Z=\tau(V)\otimes\xi$ and write $L_f(s,Z)$ for the full finite
standard product. The subscript on $L_f$ denotes finite places
independently of the test function.
\begin{lemma}\label{w37:lem:euler}
We have $F_{V,\xi}(s)=L_f(s,Z)H_{V,\xi}(s)$, with $H_{V,\xi}$
holomorphic on $\Re s>1/2$. For $\Re s\ge3/4$,
\[
    |H_{V,\xi}(s)|\le H_0 M^r,\qquad
    H_0=2^{r|S_f|}\exp(10er^2).
\]
Only the principal ray character and a selected $V$ can give a pole
in this region. In that case the pole is simple at $1$, with positive
residue $R_\mm$ independent of the selected $V$.
\end{lemma}

\begin{proof}
At an included prime put $x=\xi(\mathfrak p_v)q_v^{-s}$. The correction
is
\[
  (1+A_v(V)x)\det(1-x\,\tau(V)_v).
\]
The linear term is $e_v x$. When $\Re s\ge3/4$ the terms of degree
at least two are bounded absolutely by
$\sum_{j\ge2}(2r|x|)^j/j!\le 3r^2|x|^2$, since $r|x|\le1/8$.
Thus the correction differs from $1$ by at most $5r^2q_v^{-3/2}$.
On $\Re s\ge1/2+\epsilon$, $0<\epsilon<1/4$, the same
argument gives a summable bound $O_r(q_v^{-1-2\epsilon})$
for the deviations, after finitely many factors are removed. Use $\sum_v q_v^{-3/2}\le2e$ over finite
places. The omitted inverse Euler factors cost at most $2^r$ per
place, including imprimitive omissions, and $2^{\#\{v\mid\mm\}}\le M$.

By Lemma~\ref{w37:lem:det} the unselected systems have no character
even before twisting. On a selected system the sole line becomes
$\xi$, which can be a norm power only if $\xi$ is trivial. The
nonvanishing at $1$ of the other factors gives the pole. The
selected Euler products are real positive for real $s>1$, and no
correction vanishes at $1$ since $q_v>(8r)^2$ at included places.
We define $R_\mm$ using $\tau_*$ and $\tr B_v$ in place of
$|\tr V_v|^2$ even if the selected spectrum is empty.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[kfig]
\node[fill=KWash,minimum width=3.55cm,align=center] (a) at (0,1) {Squarefree factor\\$1+A_v x$};
\node[fill=KWash,minimum width=3.55cm,align=center] (b) at (6.3,1) {Inverse standard factor\\$\det(1-x\,\tau_v)$};
\node[fill=KSand,align=center] (c) at (3.15,-.6) {$1+O(dq_v^{-1}|x|+r^2|x|^2)$};
\draw[karr] (a.south)--(c.west);
\draw[karr] (b.south)--(c.east);
\end{tikzpicture}
\caption{The correction from equal hyperplanes leaves a summable error.
This extends the correction product to the right of the critical line.}
\end{figure}

\section{Uniform control of the spectrum}
Let $L(V)=1+\sum_j|\lambda_j(V)|^2$ be the energy in
\cite[(3)]{w37:IX}, using the elementary symmetric polynomials in all
archimedean infinitesimal character coordinates, with both factors
at a complex place. Let $Z_j$ be the corresponding central differential
operators. Smooth compact support implies
\begin{equation}\label{w37:eq:energy}
 H_h=1+\int L(V)^h\,d\nu_f(V)<\infty .
\end{equation}
In fact expand the power by the multinomial theorem and replace
$\prod_j|\lambda_j|^{2a_j}$ by $\|\prod_j Z_j^{a_j} f\|^2$ after
integration. This gives geometric integrals for $H_h$ as well.

At finite $v\in S$ choose $m_v\ge1$ such that $f$ is fixed at
principal level $m_v$. Write $a_v$ for conductor exponents and $D_0$
for the largest modulus of an archimedean exponent of $D$. Define
\[
 Q_0=|\operatorname{disc} F|^r
  \prod_{v\in S_f}q_v^{36a_v(D)+72d m_v+r},\qquad B_0=D_0+8.
\]
The absolute conductor of $Z$ satisfies $Q_Z\le Q_0 M^r$.
Indeed the local generic conductor bound gives $a_v(V)\le6m_v$
by summing the bounds $m_v n_i$ on the inducing blocks of ranks
$n_i$ in \cite[Theorem~1.2]{w36:MY}. On the Weil part the tensor-product
codimension inequality gives $36a_v(D)+12d\,a_v(V)$ before
twisting. Twisting adds at most $r a_v(\xi)$ on the traceless
system. The monodromy cost at a bad place is at most $r$ and at
a new prime of $\mm$ it is zero.

Write the infinite product as $\prod_{j=1}^h\Gamma_\R(s+\mu_j)$,
where $\Gamma_\R(s)=\pi^{-s/2}\Gamma(s/2)$. We have
$\Re\mu_j\ge0$ and $|\mu_j|\le (D_0+6)L(V)$ by
\cite[\S4]{w37:IX}. Indeed a polynomial root bound gives $2L(V)$
for each coordinate of $V$, the tensor combines two of them with
one of $D$, and splitting a complex gamma factor costs at most one.
The ordinary ray characters are trivial at infinity.

\begin{lemma}\label{w37:lem:strip}
For $s=3/4+it$,
\[
 |F_{V,\xi}(s)|\le C_0 M^{2r} L(V)^h(1+|t|)^h,\qquad
 C_0=21 H_0 Q_0 (9 B_0)^h .
\]
The same polynomial growth holds in $3/4\le\Re s\le3/2$
away from a fixed neighborhood of $1$, with a corresponding constant.
\end{lemma}
\begin{proof}
Apply the strip maximum principle to
\[
 U(s)=\frac{s-1}{s+1}\frac{L_f(s,Z)}{(s+2)^h}
       \qquad(-1/2\le\Re s\le3/2).
\]
For each cuspidal factor, first normalize its central character on
the positive reals and then restore the imaginary shift. The order-one
completion in \cite[\S2.1]{w36:TZ} and reciprocal gamma bounds give
finite order in the strip. The sole possible finite
product pole at $1$ has been removed. On the right boundary
$|L_f|\le\zeta(3/2)^h\le3^h$. On the left the functional equation
costs $Q_Z$. The ratio of dual and original gamma factors in absolute
value is
\[
 \prod_j\left|\frac{\Gamma_\R(s+\mu_j+2)}
                      {\Gamma_\R(s+\mu_j)}\right|
      =\prod_j \frac{|s+\mu_j|}{2\pi}.
\]
Here $1-s=\bar s+2$, and the identity holds by continuity at any
gamma poles. The factor $|s+2|^{-h}$ absorbs the growth in $t$.
It follows that $|U(s)|\le3Q_0 M^r(3 B_0 L(V))^h$
on both boundaries and throughout, for instance by applying the
maximum principle after multiplying by $\exp(\eta s^2)$ and
letting $\eta\downarrow0$. On the line $3/4$ use
$|(s+1)/(s-1)|\le7$ and $|s+2|\le3(1+|t|)$.
Lemma~\ref{w37:lem:euler} finishes the estimate.
\end{proof}

\subsection{Proof of Theorem~\ref{w37:th:main}}
Set $W_\Delta(x)=\Delta^{-1}w((x-1)/\Delta)$ and
$\widehat W_\Delta(s)=\int_0^\infty W_\Delta(x)x^{s-1}\,dx$.
It has value $1$ at $s=1$. On $3/4\le\Re s\le3/2$ we have
\[
 |\widehat W_\Delta(s)|\le
 C_w\Delta^{-k}(1+|\Im s|)^{-k},\qquad
 C_w=2^{2k+3}(1+\|w^{(k)}\|_{L^1(0,1)}).
\]
For $|\Im s|\le1$ use the integral directly. Otherwise integrate by
parts $k$ times with denominators $s,s+1,\ldots,s+k-1$. All boundary
terms vanish since the first $k-1$ derivatives and the function vanish
at both endpoints. The $k$th derivative is integrable.

First fix $V$ and $\xi$. Apply Mellin inversion to the coefficients
of $F_{V,\xi}$ with weight $X^{-1}W_\Delta(\Nm\aaI/X)$. Shift
\[
 \frac1{2\pi i}\int_{(3/2)}
     F_{V,\xi}(s)\widehat W_\Delta(s)X^{s-1}\,ds
\]
to the line $3/4$. Lemma~\ref{w37:lem:strip} and $k=h+2$ make the
horizontal sides tend to zero. The integral on the new line has
absolute value at most
\[
       C_0 C_w M^{2r} L(V)^h X^{-1/4}\Delta^{-k},
\]
since $\int_{\R}(1+|t|)^{-2}dt=2$. Crossing the pole contributes
$R_\mm$ exactly for a principal character and a selected system.
Average with factors $\overline{\xi(a)}$ over the $h_\mm$
characters. Integrate the resulting finite-coefficient identity
against $d\nu_f$. The error is integrable by \eqref{w37:eq:energy},
and the selected mass is $\|\cP f\|^2$ by Lemma~\ref{w37:lem:det}.
This proves the asserted estimate with $C_f=C_0 C_w H_h$.

Deleting the Euler factors for $v\mid\mm$ outside $S$ divides the
untwisted residue by a product of positive numbers less than $2$.
Thus $R_\mm\ge R_1/M$. We give the remaining bound next.
\hfill$\square$

\section{A positive normalization from the input}
Write $U_*=\tau_*\ominus\mathbf1$, an actual representation of $J$
with no trivial constituent. Put $\kappa_F=\res_{s=1}\zeta_F(s)$
for the finite zeta function. Let $B_\infty$ be the maximum modulus
of an infinitesimal character coordinate of $B$, $X_*=D_0+B_\infty$,
and $r_0=36d$. In the following conservative choice we retain the
larger ambient tensor dimension of \cite[\S8]{w37:IX}. Set
\begin{align*}
 A_v^*&=36a_v(D)+d\,a_v(B)+r_0,\qquad N_0=(1+r_0+r_0^2)^2,\\
 K_*&=4+N_0\log|\operatorname{disc}F|+10eN_0(4X_*+4)\\
 &\quad+N_0\sum_{v\in S_f}
 \left((4A_v^*+1)\log q_v+\frac{\log q_v}{q_v-1}\right).
\end{align*}
\begin{proposition}\label{w37:prop:lower}
A lower bound for $R_1$ is
\[
 L_*=\kappa_F\,
 2^{-r|S_f|}\exp(-20er^2-15r)(1+K_*)^{-h}>0 .
\]
\end{proposition}
\begin{proof}
For $1<\sigma\le2$ we have
\[
 \Re\frac{L_f'}{L_f}(\sigma,U_*)\le 15rK_* .
\]
Indeed every irreducible constituent is a nontrivial type on $T$.
For clarity, the argument of \cite[\S\S8--9]{w37:IX} works unchanged
for each such $\rho$ inside $D^\vee\otimes B$. If its highest
weight is $\lambda$, choose the highest weight $2\lambda$
constituent $\beta$ of $\rho\otimes\rho$. The endomorphisms of
$\mathbf1+\rho+\beta$ have three trivial summands and contain two
copies each of $\rho$ and $\rho^\vee$. The nonnegative good
prime-power traces of those endomorphisms, the conductor bound
and the paired Hadamard product give
\[
 0\le 4 Z_\rho(1+t)\le3/t+K_*,\qquad
 Z_\rho=\Re(\Lambda'/\Lambda)(\,\cdot\,,\rho),\quad0<t\le1 .
\]
Here $\Lambda$ denotes the completed standard $L$-function.
For $\rho$ it needs no pole-clearing factor.
At $t_0=1/(2K_*)$ the sum of the real parts
$x=\Re(t_0/(1+t_0-w))$ over its zeros $w$ is at most $7/8$.
For $0<t\le t_0$, putting $u=1-t/t_0$ and $z=t_0/(1+t_0-w)$
gives $\Re(z/(1-uz))\le x/(1-ux)\le8x$.
Thus $Z_\rho(1+t)\le14K_*$, also valid for $t>t_0$ by the direct
bound. The gamma error is at most $K_*$ and the conductor enters
with a favorable sign. Summing gives the claim.

Integrate the inequality from $1$ to $1+1/K_*$. By temperedness,
\[
 |L_f(1,U_*)|\ge \exp(-15r)\,
 |L_f(1+1/K_*,U_*)|\ge
 \exp(-15r)(1+K_*)^{-h}.
\]
Here the lower Euler bound uses $\zeta(1+1/K_*)\le1+K_*$.
The scalar contributes $\kappa_F$. For each omitted prime the
absolute inverse factor at $1$ is at least $2^{-r}$. At included
primes the deviations in Lemma~\ref{w37:lem:euler} are at most
$5r^2q_v^{-3/2}<1/2$. Using $\log(1-y)\ge-2y$ in this range gives
the remaining factor $\exp(-20er^2)$.
\end{proof}

\section{A test in every short interval}\label{w37:interval-t}
Let $h_F$ be the ordinary class number. We use the bound
$h_\mm\le h_F M$ from the ordinary ray class exact sequence. Put
\[
   \Delta=X^{-1/(16k)},\qquad M\le X^{1/(32(r+1))},\qquad
   X\ge\max\{2,(4h_F C_f/(\delta L_*))^8\}.
\]
\begin{corollary}\label{w37:cor:split}
For every such $X$, every allowed modulus and every ray class $a$,
the normalized statistic
\[
                 Z_{\mm,a}=\frac{h_F M^2}{\delta L_*}
                             \mathcal S_{\mm,a}(X,\Delta)
\]
satisfies $|Z_{\mm,a}|\le1/4$ without a lift and
$Z_{\mm,a}\ge3/4$ with a lift.
\end{corollary}
\begin{proof}
The normalized error is at most
\[
 \frac{h_F C_f}{\delta L_*}
 X^{-1/4}X^{1/16}M^{2r+2}
 \le \frac{h_F C_f}{\delta L_*} X^{-1/8}\le\tfrac14 .
\]
The normalized main term is zero without a lift, and otherwise
at least $1$ by $R_\mm\ge L_*/M$ and the mass bound.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[kfig]
\draw[kaux] (-2.3,0)--(8.8,0);
\draw[KOchre,line width=2.2pt] (-1.75,0)--(1.75,0);
\draw[karr,line width=2.2pt] (5.25,0)--(8.8,0);
\draw[draw=KRule,dashed] (3.5,-.28)--(3.5,1);
\foreach \x/\t in {-1.75/{-1/4},0/0,1.75/{1/4},3.5/{1/2},5.25/{3/4},7/1}
\node[knote] at (\x,-.45) {$\t$};
\node[khead,text=KOchre] at (0,.48) {No lift};
\node[khead] at (7,.48) {Lift};
\node[knote] at (3.5,1.24) {Decision threshold};
\end{tikzpicture}
\caption{The sign of the statistic minus $1/2$ decides a fixed
input. All moduli and classes in the stated range give the same answer.}
\end{figure}

\subsection{How much noncancellation would suffice?}
For fixed $\mm,a$ a lift gives a positive limit for
$\mathcal S_{\mm,a}$, while absence gives $O_{\mm,f}(X^{-3/16})$.
Even with growing moduli in the stated range, it suffices for
lifting to exhibit a sequence $X\to\infty$ with
\[
  \frac{X^{3/16}}{M^{2r}}\,
           |\mathcal S_{\mm,a}(X,X^{-1/(16k)})|
            \longrightarrow\infty .
\]
In the opposite direction a sequence with
$M^2\mathcal S_{\mm,a}\to0$ rules out lifting. These tests have
different arithmetic demands. A favorable sign in finitely many
individual terms establishes neither one.

\subsection{Size of the cutoff}
The estimate gives a power cutoff in the displayed ratio of constants.
Those constants can themselves be very large, especially the cost of
omitting all small places and taking high derivatives of the seed.
We have not evaluated the sum on an unrestricted arithmetic parameter.
To prove the original assertion by this method, we still need to
rule out cancellation for every reduced input. In particular, nonvanishing of
the local weight or a pole of the comparison system $\tau_*$
alone does not prove that a lift occurs.

\section{Sharper estimates and ordinary intervals}
We can remove the smooth weight and keep track of the cost of
varying the test vector. Write $\mathcal S^\sharp$ for
\eqref{w37:eq:sum} with $w$ replaced by $\mathbf1_{(0,1]}$, and put
\[
 P_\mm=R_\mm\|\cP f\|^2/h_\mm,\qquad
 \mathcal E(f)=Q_0^{1/4}\int L(V)^{h/4}\,d\nu_f(V).
\]
Here $Q_0$ uses the displayed levels of $f$ in \S4. For the next
two sections $S$ is fixed. We allow any $L^2$ vector spherical
outside $S$, fixed at these principal levels and supported on the
unitary isobaric part of the spectrum, with finite $\mathcal E(f)$.
The levels inside $S$ may vary. The lower mass guarantee $\delta$
is specific to the original seed.

\begin{theorem}\label{w37:th:sharp}
For $0<\epsilon<1/4$ we have $R_\mm\gg_\epsilon M^{-\epsilon}$ and
\begin{align*}
 |\mathcal S_{\mm,a}-P_\mm|
 &\ll_\epsilon (XM)^\epsilon\mathcal E(f)
       (M^r/X^2)^{1/4}\Delta^{-1-h/4},\\
 |\mathcal S^\sharp_{\mm,a}-P_\mm|
 &\ll_\epsilon (XM)^\epsilon\mathcal E(f)
       (M^r/X^2)^{1/(h+4)}\Delta^{-1}
       \qquad(M^r\le X^2).
\end{align*}
Constants may depend on the field, the input parameter and $S$.
\end{theorem}
\begin{proof}
On $\Re s\ge1/2+\epsilon$ the included Euler corrections have
summable deviations $O_r(q_v^{-1-2\epsilon})$.
An omitted inverse factor costs at most
$(1+q_v^{-1/2-\epsilon})^r\le q_v^\epsilon$ except at finitely
many places depending only on $F,r,\epsilon$. Thus
$H_{V,\xi}\ll_\epsilon M^\epsilon$. For the residue use the
same argument with $1+r/q_v$ for the cost of each deletion.

Put $b=1/2+\epsilon$. On $\Re s=-\epsilon$ the absolute gamma
quotient per real factor in the functional equation is
\[
 \pi^{-b}\left|\frac{\Gamma(z+b)}{\Gamma(z)}\right|
 \ll_\epsilon(1+|z|)^b,\qquad z=(s+\mu_j)/2 .
\]
Indeed $\Re z\ge-\epsilon/2$, so the quotient is bounded on
compact sets in this region. At infinity use the sector estimate
of \cite[5.11.12]{w37:NIST}. For each real $y$ apply three lines to
\[
 \frac{s-1}{s+1}\frac{L_f(s,Z)}{(2+s-iy)^{bh}},
 \qquad -\epsilon\le\Re s\le1+\epsilon ,
\]
with the logarithm on the right half-plane and damping as in \S4.
The right bound is constant. Since
$1+|\Im s|\ll(1+|y|)|2+s-iy|$, the left bound is
$O_\epsilon(Q_Z^b L(V)^{bh}(1+|y|)^{bh})$.
At $s=b+iy$ the left exponent is $1/(4b)$. Hence
\begin{equation}\label{w37:eq:fourth}
 |F_{V,\xi}(b+iy)|\ll_\epsilon
 M^{r/4+\epsilon} Q_0^{1/4} L(V)^{h/4}(1+|y|)^{h/4}.
\end{equation}
The same bound holds to the right up to $1+\epsilon$ off a fixed
neighborhood of $1$. Shift from $1+\epsilon$ as in \S4. The transform
of $W_\Delta$ is bounded by a constant times
$\min(1,(\Delta(1+|y|))^{-k})$. The integral against
$(1+|y|)^{h/4}$ costs $O(\Delta^{-1-h/4})$. This proves the first
estimate after spectral integration.

For the second put $\eta=(M^r/X^2)^{1/(h+4)}$. Then
$X^{-1}\le\eta\le1$. Replace the normalized indicator of
$(1,1+\Delta]$ by
\[
 \Phi(x)=\frac1\Delta\int_0^1 w(u)
        \mathbf1_{\,1+\eta u<x\le1+\Delta+\eta u}\,du .
\]
It has integral one and derivative equal to the difference of two
bumps of width $\eta$ and mass $1/\Delta$ each. Integration by
parts once and up to $k$ more times on those bumps gives
\[
 |\widehat\Phi(s)|\ll
 \frac{\min(1,(\eta(1+|y|))^{-k})}{\Delta(1+|y|)}
 \quad(y=\Im s,\ b\le\Re s\le1+\epsilon).
\]
The supports lie in $[1,3]$. In \eqref{w37:eq:fourth} we now use the identity

$(M^r/X^2)^{1/4}\eta^{-h/4}=\eta$.

The difference is supported in two endpoint intervals of length
$\eta X$ in the norm variable. For squarefree ideals of norm $n$
the absolute coefficients sum to at most
\[
 \|f\|^2(1+r)^{e\omega(n)}\ll_\epsilon\|f\|^2 n^\epsilon ,
\]
where $\omega$ counts distinct rational prime factors. There are
at most $e$ places above each such prime $p$, and $(1+r)^e\le
p^\epsilon$ except at finitely many $p$. Thus the endpoint cost
is $O_\epsilon(\mathcal E(f)X^\epsilon(\eta+X^{-1})/\Delta)$.
\end{proof}

For fixed $f$, $M\le X^\theta$ and $\Delta\ge X^{-\gamma}$,
the normalized statistics $h_\mm\mathcal S/R_\mm$ and
$h_\mm\mathcal S^\sharp/R_\mm$ converge to $\|\cP f\|^2$ with a
power saving in the respective regions
\[
 \begin{array}{rl}
 (r+4)\theta+(h+4)\gamma<2 &\quad\text{(weighted)},\\
 (r+h+4)\theta+(h+4)\gamma<2 &\quad\text{(ordinary)}.
 \end{array}
\]
This follows by $h_\mm\le h_F M$ and a sufficiently small $\epsilon$.
In particular for fixed modulus we can use ordinary intervals of
length $X^{1-\gamma}$ whenever $0\le\gamma<2/(h+4)$.

\section{The cost of prescribing coefficients}
The finite interpolation argument in the accompanying review of
\cite{w37:Cell} suggests varying the vector with the interval. We give
a quantitative condition for this to work. The proof here is
independent of that construction.

Fix an extra good finite place $u_0$ in $S$ where a putative
lift can be normalized to be spherical as in \S2. Let $s_0$
be any element of $\GL_6(\OO_{u_0})$, possibly the identity.
For eligible squarefree ideals write
\begin{align*}
 H_{\aaI}&=\prod_{v\mid\aaI}(T_v^*T_v-1),&
 m_f(\aaI)&=\langle\cR_{u_0}(s_0)H_{\aaI}f,f\rangle,\\
 b(\aaI)&=\prod_{v\mid\aaI}(\tr B_v-1),&
 a(\aaI)&=\prod_{v\mid\aaI}\tr D_v .
\end{align*}
We use the following nonnegative weights, whose sum need not be one
\[
 [g]_X=X^{-1}\sum_{\aaI}w(\Nm\aaI/X-1)\,g(\aaI)
\]
over all these ideals without class restrictions. Here and below the limits in $X$ are taken
as $X\to\infty$. The coefficient
$b$ uses the full traceless action, including every constituent.

\begin{theorem}\label{w37:th:cost}
The constants $R=\lim_X[ab]_X$ and $J_2=\lim_X[a^2]_X$
exist and are strictly positive. The following are equivalent.
\begin{enumerate}
\item The parameter $c$ lifts.
\item A single vector of finite cost as in \S7 has
$m_f(\aaI)=b(\aaI)$ for every eligible $\aaI$.
\item Along some $X\to\infty$ there are such vectors $f_X$ and
a fixed $\lambda>0$ with
\[
 \mathcal E(f_X)=O(X^{1/2-\lambda}),\qquad
 \limsup_X [\,|m_{f_X}-b|^2\,]_X<R^2/J_2 .
\]
\end{enumerate}
Without a lift, any family satisfying just the displayed accuracy
condition must have $\mathcal E(f_X)\gg_\epsilon X^{1/2-\epsilon}$
along that sequence for every $\epsilon>0$.
\end{theorem}

\begin{proof}
For $ab$ the local coefficient is exactly $\tr\tau_{*,v}$.
For $a^2$ use $D^\vee\otimes D$. Both systems have a single
trivial constituent and no other character by connected simplicity
and irreducibility of $D$. The proof of Lemma~\ref{w37:lem:euler}
with $e_v=0$ and the Mellin shift of \S4 give both limits as
positive residues. Their ranks are at most $r$. This calculation
only uses genuine systems built from $B$.

A lift gives a cuspidal representation by irreducibility. Choose a
smooth unit vector spherical at $u_0$ and outside $S$ after the
normalization of \S2. It has finite cost, and the local Hecke
eigenvalues give the exact equality. A constant choice of this
vector then gives the third condition.

Suppose there is no lift. On a unitary isobaric system the local
coefficient of $a\,m_f$ is precisely $\tr\tau(V)_v$ before the
auxiliary translation. The translation acts within each spectral
fiber and is unitary. The resulting complex measure has variation
bounded by $\nu_f$ by Cauchy--Schwarz on each fiber. Thus the weighted
bound of Theorem~\ref{w37:th:sharp}, with the trivial character alone,
$M=\Delta=1$ and $e_v=0$, gives
\[
             |[a\,m_f]_X|\ll_\epsilon
                   X^{-1/2+\epsilon}\mathcal E(f).
\]
There is no pole by Lemma~\ref{w37:lem:det}. On the other hand,
\[
 |[a\,m_{f_X}]_X|\ge [ab]_X-
      [a^2]_X^{1/2}[\,|m_{f_X}-b|^2\,]_X^{1/2}.
\]
The right side has strictly positive lower limit under the stated
accuracy condition. This gives the cost bound and contradicts the
third condition for $\epsilon<\lambda$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[kfig]
\node[fill=KWash,align=center,minimum width=4.5cm] (b) at (0,1)
 {Fixed targets $a,b$\\$[ab]_X\longrightarrow R>0$};
\node[fill=KSand,align=center,minimum width=4.5cm] (m) at (6.1,1)
 {Varying vectors $f_X$\\$[|m_{f_X}-b|^2]_X<R^2/J_2$};
\node[align=center] (p) at (3.05,-.65)
 {With a fixed margin, $|[a\,m_{f_X}]_X|$ stays positive};
\draw[karr] (b.south)--(1.2,-.32);
\draw[karr] (m.south)--(4.9,-.32);
\end{tikzpicture}
\caption{An average error bound suffices. If the parameter does
not lift, the required cost grows at least as fast as
$X^{1/2-\epsilon}$ for every fixed $\epsilon>0$.}
\end{figure}

\subsection{The optimal error}
In the $\SU(6)$ rows $a=b$, so the zero vector attains the limiting
threshold $R^2/J_2$ in the absence of a lift. In the other three
rows we can prove divergence at the same derivative order.

\begin{proposition}
Without a lift, for the three rows with $a\ne b$,
$[|m_{f_X}-b|^2]_X\to\infty$ whenever
$\mathcal E(f_X)=O(X^{1/2-\lambda})$ for a fixed $\lambda>0$.
\end{proposition}
\begin{proof}
At any fixed finite set $U$ of eligible places replace
$a_v=\tr D_v$ by $b_v'=\tr B_v-1$ in $a$, giving $a_U$.
The same contour estimate applies with a constant depending on $U$,
since we change just finitely many correction polynomials.
Put $R_U=\lim_X[a_U b]_X$, $J_U=\lim_X[a_U^2]_X$. The preceding
argument bounds the lower limit of the error from below by
\[
 \frac{R_U^2}{J_U}=\frac{R^2}{J_2}
 \prod_{v\in U}\left(1+
 \frac{(a_v-b_v')^2}{q_v(1+a_v b_v'/q_v)^2}\right).
\]
This follows by dividing the Euler factors at one. The difference
$b_v'-a_v$ is the trace of the other self-dual irreducible constituent.
The standard $L$-function of its tensor square has a simple pole at $1$, so
$\sum_v(b_v'-a_v)^2/q_v$ diverges by taking logarithms at real
$\sigma\downarrow1$ and bounding the higher powers absolutely.
Thus the displayed lower bound is unbounded as $U$ grows.
\end{proof}

Using every constituent at once gives an absolute error estimate.
Put $D'=B\ominus\mathbf1$, $d'=35$, $r'=1225$, $h'=er'$.
Enlarge $S$ once to meet the small-place cutoff for $r'$. For the
following corollary use the weight of order $h'+2$ throughout and
let $\mathcal E'$ denote the cost of \S7 with $D',d',r',h'$ in
place of $D,d,r,h$.

\begin{corollary}\label{w37:cor:best}
For $0<\lambda<1/2$ put
\[
  A_\lambda(X)=\inf_{\mathcal E'(f)\le X^{1/2-\lambda}}
                     [\,|m_f-b|^2\,]_X .
\]
For a lift this is zero for all sufficiently large $X$. Without
a lift, for every $\epsilon>0$,
\[
 0\le [b^2]_X-A_\lambda(X)\ll_{\epsilon} X^{-\lambda+\epsilon}.
\]
Here $[b^2]_X$ tends to a positive constant in the two $\SU(6)$
rows and is asymptotic to a positive constant times $\log X$ in
the other three rows.
\end{corollary}

\begin{proof}
The same fixed vector works for a lift. Without a lift, the
distinguished $T$ must act trivially on every variable $V$.
Indeed in types $A_5,C_3$ any nontrivial action fills the six-space
and gives the lift. For $\SU(4)$ the remaining nontrivial possibility
is a single $4$ or its dual with trivial blocks. Its isotypic space
is invariant under the joint group, since conjugations are inner.
Taking its exterior square gives the lift.

For $\SU(3)$ a remaining nontrivial type is a $3$ or its dual
with multiplicity $j=1$ or $2$. Passing to a dual if necessary,
write the action on its isotypic space as $u\otimes A$ for each
joint group element, where $u\in\SU(3)$ represents the projective
coordinate. This follows by Schur's lemma. Replacing $u$ by $\zeta u$
changes $A$ to $\zeta^{-1}A$, for $\zeta^3=1$. Choose an integer
$l$ with $jl\equiv1\bmod 3$. Then $(\det A)^l u$ is well defined
and multiplicative. It is continuous by local sections and gives a
three-dimensional lift. Its symmetric square is the required lift.

Thus $(D')^\vee\otimes\End^0 V$ has no character without a lift.
The pole-free estimate of \S7 applied with these larger data gives
\[
 |[b\,m_f]_X|\ll_\epsilon X^{-1/2+\epsilon}\mathcal E'(f).
\]
Expanding the square, discarding the nonnegative $[|m_f|^2]_X$
and testing $f=0$ proves the two inequalities.

Finally the Euler comparison for $b^2$ uses
$(D')^\vee\otimes D'$. Its trivial multiplicity $j_0$ is the
number of nontrivial summands of $B$ in Table~\ref{w37:tab:t}.
There are no other characters. The pole at $1$ has order $j_0$
and positive leading coefficient $C$ by the argument of
Lemma~\ref{w37:lem:euler}. In the shift of \S4 clear the pole with
$((s-1)/(s+1))^{j_0}$ instead. The residue is a polynomial in
$\log X$ of degree $j_0-1$ with leading coefficient
$C/(j_0-1)!$, and the shifted integral tends to zero.
\end{proof}

In particular we can state the remaining inequality directly. For
$0<\lambda<1/2$ and $0\le\mu<\lambda$, it suffices to find
$c_0>0$ and vectors on an unbounded sequence with
\[
 \mathcal E'(f_X)\le X^{1/2-\lambda},\qquad
 2\Re[\,b\,m_{f_X}\,]_X-[\,|m_{f_X}|^2\,]_X\ge c_0X^{-\mu}.
\]
Indeed the second expression is the improvement in squared error
over predicting zero, since $b$ is real. Without a lift the corollary
bounds it by $O_\epsilon(X^{-\lambda+\epsilon})$.
Take $\epsilon<\lambda-\mu$. Conversely the fixed vector for a lift
gives improvement $[b^2]_X$, which stays bounded away from zero.
No prescribed sign at an individual place is needed.

\section{Why shrinking the supports can be too expensive}
We now test a proposed construction directly. For a given vector
put $\mathcal C_f(Y)=[a\,m_f]_Y$, using the original weight and cost of
Theorem~\ref{w37:th:cost}.

\begin{lemma}\label{w37:lem:two}
Whether or not a lift exists, for $X,Y\ge1$,
\[
 |\mathcal C_f(X)-\mathcal C_f(Y)|\ll_\epsilon
     \mathcal E(f)(X^{-1/2+\epsilon}+Y^{-1/2+\epsilon}).
\]
\end{lemma}
\begin{proof}
Repeat the translated calculation of Theorem~\ref{w37:th:cost},
retaining the selected fibers. On each such fiber the product
of the eigenvalues of $H_{\aaI}$ is $b(\aaI)$, so its contribution
to the main term after integration is accounted for by
\[
 R\langle \cR_{u_0}(s_0)\cP f,\cP f\rangle .
\]
This is independent of the scale. The two remaining errors are
bounded by \eqref{w37:eq:fourth} with $e_v=0$ as before.
\end{proof}

Let $f_X$ be formed by finite linear combinations of the Whittaker
Poincar\'e seeds of \cite{w37:Cell}, with the following support conditions.
At $u_0$ take representatives in the first principal congruence
subgroup and choose a signed reversing matrix for $s_0$.
Use the basic spherical supports outside $S$. At the other finite
places in $S$ require representatives in fixed compact sets.
At infinity let $\Omega_X$ contain the union of the representative
supports modulo the upper unipotent group. For $c_1(g)=g_{61}$ put
\[
 \rho_X=\sup_{x,y\in\Omega_X}
              \prod_{v\mid\infty}|c_1(x_v y_v^{-1})|_v ,
\]
using squared modulus at complex places. We assume the spectral
conditions of \S7 on the resulting vectors.

\begin{theorem}\label{w37:th:barrier}
Suppose $\rho_X\ll X^{-1}$ and the accuracy condition of
Theorem~\ref{w37:th:cost} holds on an unbounded sequence. Then on this
sequence, even for a lifting input,
\[
                  \mathcal E(f_X)\gg_\epsilon X^{1/2-\epsilon}.
\]
In particular, exact interpolation of the target on $(X,2X]$
by these localized seeds cannot give the subcritical cost in
Theorem~\ref{w37:th:cost}.
\end{theorem}
\begin{proof}
For any nonzero pairing contributing to $m_{f_X}(\aaI)$ the
two Poincar\'e sums supply a rational matrix $\gamma$, as in
\cite[\S4]{w37:Cell}. Locally it belongs, up to upper unitriangular
multiplication on either side, to the product of a first support,
the inverse translating matrix and the inverse second support.
The entry $c_1$ is unchanged by both unipotent multiplications.
At $u_0$ it is a unit by reduction to the reversing matrix, so
$c_1(\gamma)\in F^\times$. At good places outside $\aaI$ it is
integral. At $v\mid\aaI$ the local Hecke support is contained
in the union of the identity and $g_v$ double cosets of \S1,
so its absolute value is at most $q_v$. All these translations
have determinant of absolute value one. The remaining finite costs
are bounded by compactness. Hence for a fixed $C>0$,
\[
 1=\prod_v |c_1(\gamma)|_v\le C\rho_X\Nm\aaI .
\]
Take $Y=\theta X$ with $\theta>0$ so small that
$2C\rho_X Y<1$ throughout the sequence. Every pairing in
$\mathcal C_{f_X}(Y)$ vanishes. The accuracy hypothesis bounds
$|\mathcal C_{f_X}(X)|$ away from zero as in Theorem~\ref{w37:th:cost}.
Apply Lemma~\ref{w37:lem:two} with the \emph{same} $f_X$ at both scales.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[kfig]
\draw[kaux] (0,0)--(10.5,0);
\draw[KOchre,line width=2pt] (.85,0)--(1.7,0);
\draw[KTeal,line width=2pt] (5,0)--(10,0);
\foreach \x/\lab in {.85/Y,1.7/{2Y},5/X,10/{2X}}
\node[knote] at (\x,-.36) {$\lab$};
\node[khead,text=KOchre] at (1.27,.43) {Forced zero};
\node[khead] at (7.5,.43) {Prescribed correlation};
\draw[karr] (2,1.04)--(7.5,1.04);
\node[knote] at (4.75,1.39) {Same vector, same spectral main term};
\end{tikzpicture}
\caption{Localizing the first pivot too tightly separates the two
intervals. The change in correlation then has to come from the errors.}
\end{figure}

\subsection{Application to the interpolation centers}
Use the initial centers in the accompanying geometric review
\cite[\S III]{w37:CellReview}. Choose the list of eligible ideals in $(X,2X]$. Its archimedean
centers have the form $g_i=1+L_i$, with entries of $L_i$ supported
in rows $4,5,6$ and columns $1,2,3$. The identity is included.
The bottom left entry is $\lambda_i$, with
$|\sigma(\lambda_i)|\ll X^{-1/e}$ at every embedding by balancing
generators with units. Indeed the numerator ideal is from a fixed
list of representatives and the denominator has norm in $(X,2X]$.
The logarithms of units in the given congruence subgroup form a
full lattice in the sum-zero hyperplane. Reducing the centered
logarithms in that lattice gives the claim.
Since $L_iL_j=0$,
\[
               c_1(g_i g_j^{-1})=\lambda_i-\lambda_j .
\]
The centers lie in a fixed compact set. Taking the representative
bumps within coordinate distance $O(X^{-1/e})$ of these centers
therefore ensures $\rho_X\ll X^{-1}$. The bound persists under
any further shrinking. The same conclusion holds for the variant
with nonnegative amplitudes there. The modified block still has
zero $(4,1)$ entry. Subsequent upper elementary operations in
position $(3,4)$ leave the first column of the inverse unchanged,
and change only column $4$ of the bottom row. The first pivot of
each quotient is therefore unchanged.

More generally, if $\rho_X\ll X^{-\alpha}$ with $0<\alpha\le1$,
take $Y=\theta X^\alpha$ instead. The proof gives
$\mathcal E(f_X)\gg_\epsilon X^{\alpha/2-\epsilon}$ under the same
accuracy hypothesis. The obstruction concerns this choice of
support. It leaves open constructions with sufficiently broad
supports, including ones using cancellations among many rational
labels.

\subsection{The construction required by the analytic test}
For a positive answer it suffices to construct accurate vectors
at the stated cost on one unbounded sequence for every reduced
input. The cost can be bounded from above by replacing $h/4$ by
its ceiling and using the derivative integrals in \S4.
Finite interpolation by shrinking supports leaves those derivatives
uncontrolled. The construction above can keep the finite levels fixed.
The lower bound of Theorem~\ref{w37:th:barrier} still applies.
These estimates alone do not give a construction at the
required cost for every input.

\clearpage
\section{Lifting and occurrence on a marked tower}
\label{w37:marked}

The analytic tests above concern
a common parameter group specified by its correspondence with
general linear systems and the stated compatibilities. We now use
the structure of a particular group and its maps at all places.
We assume the results cited below from OpenAI's
\emph{The arithmetic tensor curve}. We first prove lifting on this
group, then obtain simultaneous occurrence from the bounded inverse
and induction theorems of Part~XXII. The second argument also applies
to Levis outside type \(A\).

\subsection{The group and the local maps}

Fix a number field \(F\) and the simultaneous marked tower of
\cite[Notation~2.1 and Theorem~31.2]{w45:XXII}, with one admissible
price and the specified measurements and place lifts. Write
\[
 Z_F=\R\times K_F^1,\qquad b:Z_F\longrightarrow W_F,\qquad
 \iota_v:W'_v\longrightarrow Z_F .
\]
Here \(K_F^1\) denotes the compact factor called \(K_F\) in that
source. When we apply the notation of
\hyperlink{work30}{Chapter~30} to this tower, its common
parameter group \(K_F\) is the \emph{whole} \(Z_F\).
The real coordinate is \(\log|b(z)|\). Even a unitary character
may be nontrivial there. At a finite place the local domain is
\(W_{F_v}\times\SU(2)_{\mathrm D}\), with algebraic continuation of
the Deligne action. At infinity we use \(W_{F_v}\). The marked
geometric Frobenius has norm \(q_v^{-1}\). We use the positive
square root of the modulus in normalized induction.

For a quasi-split connected reductive group \(H\) put \(D=\widehat H\). Its Weil
action preserves a pinning and factors through a finite group
\(\Delta\). A bounded ordinary position is a continuous homomorphism \(r:Z_F\to D\rtimes W_F\) over \(b\) with relatively
compact image in \(D\rtimes\Delta\). This gives semisimplicity
on the real line. There is no additional Arthur group.
For split \(H\) we simply adjoin \(b\) to the bounded map into
\(D\). Conversely we forget \(b\). This identification respects
the marked local maps and good classes. A bounded position
is unramified almost everywhere. Indeed a faithful linear
representation in finite coordinates gives a sum of unitary
irreducibles. Apply \cite[Theorem~1.2]{w45:ATCVIII} to the
finitely many terms and recover triviality on inertia in those
coordinates and on the Deligne group outside a finite set.
We make no identification of a different topological group with
\(Z_F\) solely from a bijection of its irreducible labels.

\subsection{The central extension}

\begin{proposition}\label{w37:markedlift}
On this tower every continuous homomorphism \(c:Z_F\to\PU(n)\) lifts to
\(\U(n)\). In each of the five Levi positions listed at the
start of this chapter, every bounded parameter on \(Z_F\)
with values in the dual Levi admits a bounded lift through
the central torus quotient \eqref{w30:eq:extension} of
\hyperlink{work30}{Chapter~30}.
There is no condition of algebraicity at infinity or connectedness
of the image closure.
\end{proposition}

\begin{proof}
For the second assertion the quotient is a surjection of connected
complex reductive groups with a central torus as kernel. Both
pinned actions are trivial. Adjoin the identity on \(W_F\) to
the quotient and apply \cite[Lemma~27.1]{w45:XXII} to the given
map with its Weil coordinate. This produces a lift on the same
tower. If one first conjugates into compatible compact forms,
one lifts the conjugating element as well and undoes that
conjugation at the end. Thus the conclusion concerns the given
map. In particular the lemma applies to
\(\GL_n(\C)\to\PGL_n(\C)\). A linear lift of \(c\) has values in
\(\C^\times\U(n)\). Dividing a value \(A\) by
\(|\det A|^{1/n}\) preserves multiplication and gives a unitary
lift.

For clarity we also give the construction for the projective
coordinate using the smaller group-theoretic inputs of
\cite[Corollary~3.2 and the extension argument in \S3]{w45:ATCX}
and \cite[\S8]{w32:Raj}. Write \(K=K_F^1\) and \(N=\ker b\).
Then \(N\) is a product of simply connected compact simple
groups and \(K/N=W_F^1\), the norm-one Weil group.
Only finitely many factors of \(N\) act nontrivially under \(c\). Indeed
the inverse image of a neighborhood containing no nontrivial
subgroup contains the entire product outside a finite set.
The finite product lifts through \(\SU(n)\to\PU(n)\) by simple
connectivity. Uniqueness follows since two lifts differ by a
character of \(N\), necessarily trivial. Denote the lifted
action on \(V=\C^n\) by \(L\).

Form the compact pullback
\[
 E=\{(k,A)\in K\times\U(n):[A]=c(k)\}
       \xrightarrow{\ p\ }K .
\]
Use \(A(e)\) for the second projection. The subgroup
\(\{(u,L(u)):u\in N\}\) is normal by uniqueness of the lift
under conjugation. Choose a finite-dimensional unitary representation \(W\) of
\(K\) with \(M=\operatorname{Hom}_N(W,V)\ne0\).
To see that such a \(W\) exists, choose an irreducible \(N\)-summand of \(V\).
Restrictions of matrix coefficients of \(K\) are dense in
\(C(N)\) by Peter--Weyl and extension of continuous functions.
If the summand never occurred, its coefficients would be
orthogonal to a dense space. On \(M\), with its Hilbert--Schmidt
inner product, put
\[
 R(e)T=A(e)T W(p(e))^{-1}.
\]
Normality makes this space invariant. The lifted \(N\) acts
trivially and the central circle acts with weight one.
Consequently the projectivization of \(R\) factors continuously
through \(K/N\). Extend it to \(W_F\) trivially in the split
norm direction. Rajan's Weil lifting result gives a continuous
unitary lift on \(M\). Restrict to \(W_F^1\) and pull back to
\(K\), obtaining \(S\). Now
\[
 R(e)S(p(e))^{-1}=\chi(e)I_M .
\]
Since the ratio is scalar, the two representation laws give
\(\chi(ef)=\chi(e)\chi(f)\). The character is continuous,
and its restriction to \(\ker p\) has weight one. Hence
\(\chi(e)^{-1}A(e)\) is constant on the fibers of \(p\).
As \(p\) is a quotient map it gives the continuous unitary
lift on \(K\).

Lift the remaining homomorphism \(\R\to\PU(n)\) through
\(\SU(n)\). Each conjugate of this lift by the lifted compact
factor has the same projection and starts at the identity.
Uniqueness for the covering shows that the two lifts commute.
Their product therefore lifts \(c\) on \(Z_F\), including
its norm direction.
\end{proof}

We construct the action on the space

of intertwiners. In finite-dimensional normed coordinates it
is continuous, including inversion. Indeed evaluation on all
vectors embeds this space into a product, and the displayed
action formula is continuous in each evaluation. The same
argument applies to endomorphisms. Evaluation on one nonzero
vector also recovers the topology of the scalar subgroup.
To supply the coordinates and continuous actions we use the preceding Peter--Weyl argument, the unitary structure and the Weil lifting theorem.

\medskip\noindent\textbf{The character criterion.}
The preceding scalar correction works for any central quotient
\(q:U\to P\) of topological groups whose kernel is an embedded
copy of a group \(T\). Write \(i:T\to U\) for the embedding.
For a continuous homomorphism \(c:K\to P\), form the pullback
\(E\) with projections \(p,A\) as above. A continuous lift
exists exactly when there is a continuous homomorphism
\(\chi:E\to T\) with \(\chi(1,i(t))=t\).
Indeed a lift \(B\) gives such a map by
\[
          i(\chi(e))=A(e)B(p(e))^{-1}.
\]
Centrality gives multiplicativity, and the embedding gives
continuity. Conversely \(i(\chi(e))^{-1}A(e)\) descends to \(K\).

Here compactness is unnecessary. The quotient homomorphism \(q\)
is open, since saturating an open set amounts to taking a union
of translates. For open sets \(D\subseteq K\) and \(V\subseteq U\),
\[
          p\bigl(E\cap(D\times V)\bigr)=D\cap c^{-1}(q(V)).
\]
Thus \(p\) is an open surjection, which proves continuity of the
descended map. This criterion still leaves us to find the character.
In the unitary case the choice of \(W\) and the lifting theorem
for the Weil group supply the existence steps. The construction
does not prescribe the determinant or give existence for every
finite central kernel.

Suppose in addition that the analytic hypotheses of
Theorem~\ref{w37:th:cost} hold for the same parameter group.
Then Proposition~\ref{w37:markedlift} supplies the first condition
of that theorem for every reduced input. Hence there exists a
single vector of finite cost giving exact agreement on every
eligible ideal. This deduction uses the lift. It leaves open
the direct construction of the vectors from the data available
before lifting.

\subsection{From one Levi to all local maps}

\begin{theorem}\label{w37:markedocc}
Let \(H/F\) be quasi-split and let \(M\) be an \(F\)-Levi of \(H\).
Assume that every absolute simple factor of \(M\) has type \(A,B,C,D\) or \(G_2\).
We allow \(M\) to be a torus.
Write \(\iota_M\) for the dual Levi inclusion over Weil.
For every bounded ordinary position \(r\) on \(M\), there
exists an irreducible automorphic subquotient of \(H(\A_F)\)
whose ordinary parameter at each \(v\) is conjugate to
\(\iota_M r\iota_v\).
At each place one conjugator works on the entire local domain.
We allow arbitrary center and diagram action on \(M\). The
assertion also holds over each finite extension of \(F\) on the
same marked tower.
\end{theorem}

\begin{proof}
As an \(F\)-Levi of a quasi-split group, \(M\) is quasi-split.
We apply \cite[Theorem~257.1]{w45:XXII} to \(M\).
By Definition~18.10 there, we obtain an \(F\)-Levi \(L\) of \(M\)
and one unitary discrete automorphic representation \(\sigma\)
of \(L\), generic at each place, with
\[
       r\iota_v\ \sim_{\widehat M}\
                \iota_L^M\phi_{\sigma_v}\qquad\text{for all }v .
\]
We can choose a parabolic of \(H\) with Levi \(L\). Indeed,
in the parabolic with Levi \(M\) take the inverse image of
the chosen parabolic of \(M\). With compatible standard
representatives the two dual inclusions compose to \(\iota_L^H\).
For other representatives this statement holds up to dual
conjugacy. Thus \(x_v=\iota_M r\iota_v\) agrees up to conjugacy
with \(\iota_L^H\phi_{\sigma_v}\) at every place.
Use \cite[Theorem~18.12]{w45:XXII} for \(H,L,\sigma\) and
exponent zero. Each required orbit inequality is an equality.
The tuple is unramified almost everywhere. The theorem gives
one automorphic subquotient for all the choices, spherical away
from a finite set. In particular its normalized Satake classes
give the weak realization of \hyperlink{work30}{Chapter~30}.
\end{proof}

We have used local genericity at every place without requiring
a common global Whittaker datum. We may
also allow a real exponent \(\nu\in X_F^*(M)\otimes\R\) and an
ordinary tuple \(x\), unramified almost everywhere, above
\(\iota_M(r\iota_v|\cdot|^\nu)\) in the local orbit order of
\cite[Definitions~18.3 and~18.7]{w45:XXII}. In that order the maps
have the same infinitesimal parameter and the lower orbit lies
in the closure of the upper one. Restrict \(\nu\) to \(L\).
The same central cocharacter now acts on both inclusions.
Use Theorem~18.12 with this exponent and the stated inequalities.

This gives a transfer criterion for actual automorphic sources.
Given an irreducible automorphic subquotient, restrict its
ordinary parameter tuple to a finite extension of number fields
and compose with an admissible \(L\)-map to a quasi-split target. We require continuity over Weil, algebraicity
on the connected dual, preservation of semisimplicity and
preservation of the unramified inertia sections almost everywhere.
By \cite[Proposition~259.2]{w45:XXII} its prescribed tuple has
a lower witness, a single global map whose localizations lie
below it. If that map lands, up to a single conjugation, in the
\(L\)-group of a rational Levi of the listed types, view it in
that \(L\)-group as a lower witness for its own localizations. Indeed the dual Levi
inclusion preserves and reflects semisimplicity and is injective
on the dual coordinates, so unramifiedness is retained. Apply
Lemma~259.3 there to separate the real exponent from a bounded
position on a possibly smaller Levi. Its diagram is a subdiagram,
so it still has only the listed types. After inclusion into the
target the resulting inducing tuple is the original lower tuple.
The preceding argument applies. In particular this works when the entire \(L\)-map,
including the Weil section, factors through such a Levi.
Containment of the connected dual image alone would leave
the Weil section unchecked.

\subsection{Counting the labeled positions}

Theorem~\ref{w37:markedocc} applies to \(G_2\) itself.
Thus, on the marked tower, we obtain occurrence at all places
in the setting of \hyperlink{work28}{Chapter~28}. For the
comparison with geometric seven-dimensional representations, see
Theorem~\ref{w45:gcompare} in \hyperlink{work45}{Chapter~45}.

All proper standard Levis of split \(F_4\) qualify. For the three split \(E\)-groups
use the chain \(1,3,4,5,\ldots,m\) with node \(2\) attached to
\(4\). We obtain
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Group & Only \(A\) & \(D\) but no \(E\) & With \(E\) & Covered\\
\midrule
\(E_6\)&60&3&1&63\\
\(E_7\)&120&6&2&126\\
\(E_8\)&240&12&4&252\\
\midrule
Total &420&21&7&441\\
\bottomrule
\end{tabular}
\end{center}
Indeed, branching requires precisely the presence of \(2,3,4,5\).
There are \(2^{m-4}\) such subsets. With all four present, the
branch has arms of lengths \(1,a,b\), where \(a\le2\) and
\(b\le m-4\). If either \(a\) or \(b\) is one, the component
is of type \(D\). Otherwise it is of type \(E\), exactly when
all of \(1,\ldots,6\) occur. This gives \(2^{m-6}\) exclusions.
Any components away from the branch are chains. The calculation
counts subsets, including the empty subset, without dividing
by conjugacy. The five Levi positions of this chapter are already among
the \(420\). The \(21\) additional subsets use the bounded
inverse for Levis with a \(D\)-factor. Thus we cover \(441\)
of the \(448\) labeled subsets of the three diagrams.

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1pt,y=1pt,font=\small]
 \foreach \x/\n in {0/1,33/3,66/4,99/5,132/6,165/7,198/8}{
   \node[below,text=KMslate] at (\x,-6) {\(\n\)};}
 \draw[KMnavy,line width=.8pt] (0,0)--(198,0) (66,0)--(66,31);
 \foreach \x in {0,33,66,99,132}
    \filldraw[draw=KMteal,fill=KMteal] (\x,0) circle(4.1pt);
 \fill[KMteal] (66,31) circle(4.1pt);
 \node[above,text=KMslate] at (66,36) {\(2\)};
 \foreach \x in {165,198}
    \draw[KMrust,line width=1pt,fill=white] (\x-4,-4) rectangle (\x+4,4);
 \node[anchor=west,text=KMnavy] at (232,31) {\(\ E_6\)\quad one subset};
 \node[anchor=west,text=KMnavy] at (232,12) {\(\ E_7\)\quad two subsets};
 \node[anchor=west,text=KMnavy] at (232,-7) {\(\ E_8\)\quad four subsets};
\end{tikzpicture}
\caption{The seven subsets outside the uniform occurrence theorem.
The six filled nodes must all be present. Each square belonging to
the ambient diagram can be kept or omitted independently.}
\label{w37:seven-diagram}
\end{figure}

Even for an excluded subset the theorem applies to a map that
reduces further. For example, a bounded nonelliptic position
on a split simple \(E_6\) has a positive-dimensional reductive
centralizer. A nonzero cocharacter in it gives a proper Levi by
centralization, after moving the cocharacter into the dominant
chamber. Every such Levi is covered. A similar argument applies
to split \(F_4\). In larger ranks the smaller Levi can still have
a component of type \(E\). The count leaves occurrence in those cases undecided.
We have proved a conditional existence statement. It does not select
a packet member, give a bijection or provide an algorithm to enumerate
the presenting representations.

\clearpage
\subsection{An order test in type \texorpdfstring{\(E_8\)}{E8}}
\label{w37:orders}
We now consider an individual position on the full group. We keep
the marked tower and assume the pinned multiplicity formula of
\cite[Proposition~3.5, Lemma~219.2 and Corollary~221.3]{w45:XXII}.
Let \(r\) be a bounded elliptic ordinary position on split \(E_8\).
Write \(D\) for its complex dual group, \(V\) for its Lie algebra and
\(C\) for the centralizer in \(D\) of the whole position. Thus
\(V^r=0\) and \(C\) is finite. We allow disconnected image closure.

We first reduce the question to a short list of centralizer
orders. The only order on this list greater than \(27\) is \(81\).
Theorem~\ref{w37:order27-final} will remove that last possibility.

\begin{theorem}\label{w37:order-test}
The pinned member at the prescribed tuple occurs discretely if
\[
     |C|\notin\{1,2,3,4,6,8,9,12,18,27,81\}.
\]
In particular \(|C|>81\) suffices.
\end{theorem}

\begin{proof}
Since \(D\) is both simply connected and adjoint, every element
\(t\) of \(C\) is an allowed insertion. If the fixed algebra has
no exceptional simple ideal, its list of exceptional factors is
empty and the required product is one. The pinned member then
occurs by the cited formula. Suppose this test fails at every
element. We shall bound the order of \(C\).

For \(t\ne1\) the centralizer \(Z_D(t)\) is connected by the
centralizer theorem of Steinberg
\cite[\S\S2.7--2.10]{w31:origSteinberg1965}.
Its connected center centralizes \(r\), so it is trivial. Thus the
fixed roots have rank eight. They form a proper simply laced
system. In the presence of an exceptional factor the possibilities
are \(E_7+A_1\), \(E_6+A_2\) and \(E_6+2A_1\). Their root lattice
determinants are \(4,9,12\). Since the \(E_8\) lattice is unimodular,
the last is impossible. The order of \(t\) divides the index, as
\(t\) is a character of the root lattice trivial on the fixed roots.
The first two types therefore correspond to orders two and three.
Their fixed dimensions are \(136\) and \(86\). Pairing inverse
eigenvalues by the Killing form gives
\[
 \operatorname{tr}(t\mid V)=
 \begin{cases}24&\text{if }t^2=1,\\
               5&\text{if }t^3=1.
 \end{cases}
\]
Here and below the trace table excludes the identity. In particular
every nontrivial three-subgroup \(R\) satisfies
\begin{equation}\label{w37:avg3}
              \dim V^R=5+243/|R|.
\end{equation}
Hence \(|R|\) divides \(243\).

We first dispose of the even orders. A Sylow two-subgroup \(S\)
has exponent two. Fix \(1\ne t\in S\). Project \(S\) to the adjoint
group of the \(A_1\) factor of \(Z_D(t)\). For \(u\in S\) other than
\(1,t\), the trace of \(u\) on \(V^t\) is
\((24+24)/2=24\). If its projection were trivial, its trace on
\(E_7\) would be \(21\), giving fixed dimension \(77\). This would
require \(70\) fixed roots in a rank-seven inner centralizer.
An \(E_6\) or \(D_7\) already has more roots. Of the remaining
proper systems \(A_7\) has \(56\) and the reducible ones have at
most \(60+2\), by the root counts for \(A\) and \(D\).
Thus \(S/\langle t\rangle\) embeds in \(\mathrm{PGL}_2\). In
coordinates diagonalizing an involution the centralizer consists
of diagonal and antidiagonal classes. The elementary abelian
diagonal part has order at most two, so \(|S|\le8\).

Write \(|C|=|S|3^b\). If \(|S|=2\), the Sylow three-subgroup \(R\)
is normal and the other coset \(sR\) consists of involutions.
The averaging projector gives
\[
  24=|R|^{-1}\sum_{x\in R}\operatorname{tr}(sx\mid V)
    =\operatorname{tr}(s\mid V^R)\le 5+243/|R|.
\]
Consequently \(b\le2\). When \(|S|\ge4\) a nontrivial normal
three-subgroup is impossible. On the nonzero elementary abelian
center of such a subgroup every involution must act by inversion,
since there is no element of order six. The product of two distinct
involutions of \(S\) contradicts this. For \(|S|=4\) and \(b\ge2\)
there would be four Sylow three-subgroups. The permutation image
on them has order dividing \(12\), so the kernel is a nontrivial
normal three-subgroup.

For \(|S|=8\) each involution has a two-group as centralizer,
since its centralizer has no element of order three. It therefore
lies in a unique Sylow two-subgroup. If there are \(3^c\) such
subgroups, averaging over \(C\) gives
\[
         \dim V^C=5+(243+133\cdot3^c)/(8\cdot3^b).
\]
Since \(c\le b\le5\), integrality forces \(c=b\). The involutions
then leave room for only one Sylow three-subgroup, forcing \(b=0\).

It remains to exclude a three-subgroup \(P\) of order \(243\).
For any \(1\ne t\in Z(P)\) we have
\[
  P\subset Z_D(t)=(G\times\mathrm{SL}_3)/\mu_3,\qquad
  G=E_6^{\mathrm{sc}}.
\]
Indeed the fixed coroot lattice has index three. The kernel of
the simply connected covering projects injectively to both
centers. The nonzero discriminant classes of the two factors
have squared norms \(4/3\) and \(2/3\) modulo \(2\), respectively,
by the inverse Cartan matrices. Neither alone belongs to the
even ambient lattice. Thus the two groups embed and their
common center is generated by \(t\).

Let \(K\) be the kernel of the projection of \(P\) to
\(\mathrm{PGL}_3\), so \(K\subset G\) and \(t\in K\).
Every nonidentity projective image has distinct eigenvalues.
Otherwise its simple and double eigenspaces are preserved by
the projected position, since a projective commutator can only
permute eigenspaces of equal dimension. A nonzero traceless
endomorphism scalar on each of the two spaces would then be
fixed by \(r\). This contradicts ellipticity. Consequently the
nonidentity images have trace \(-1\) on \(\mathfrak{sl}_3\),
as their lifts have eigenvalues proportional to the three cube
roots of unity. With \(d=|P/K|\) we obtain
\[
  \dim\mathfrak{sl}_3^P=9/d-1,\qquad
  \dim\mathfrak g^K=5+243/|K|-8=d-3 ,
\]
where \(\mathfrak g=\operatorname{Lie}G\) and we used
\(V^K\subset V^t\). Thus \(d=3\) or \(9\). The former would give
\(\dim V^P\le2\), contrary to \eqref{w37:avg3}. Hence
\[
  |K|=27,\qquad \mathfrak g^P=\mathfrak g^K,\qquad
  \dim\mathfrak g^K=6 .
\]

We claim that \(K\) is abelian. Otherwise \(K/\langle t\rangle\)
has order nine and exponent three. Lift a basis to \(x,y\), with
nonidentity commutator in \(\langle t\rangle\). By
\eqref{w37:avg3} applied to \(\langle t,x\rangle\),
\(\dim\mathfrak g^x=32-8=24\). The \(G\)-components of all
lifts of \(r\) commute with \(x\) exactly, because \(x\) lies
in the embedded first factor. The centralizer \(Z_G(x)\) is
connected. Its connected center would be fixed by \(r\), and
so is trivial. Its roots therefore have rank six and number
eighteen. This leaves \(3A_2\) or \(A_3+3A_1\). The latter
has determinant \(32\), whose ratio to \(3\) is not a square.

The action of \(y\) normalizes the three simple ideals of
\(\mathfrak g^x\). If it preserves each, its action on each is
inner since the outer group has order two. Correcting by an
element of \(Z_G(x)\) gives an element centralizing a maximal
torus of \(G\) containing \(x\). This would force \(y\) to
commute with \(x\). Otherwise \(y\) cycles the three ideals.
Since \(y^3=1\), a fixed vector is determined freely by its
first coordinate. This gives fixed dimension eight, again
contradicting \(\dim\mathfrak g^K=6\).

Now \(K\) is generated by \(t\) and two commuting elements of
\(G\). These two lie in a common torus by connectedness of the
first centralizer, and a maximal such torus contains \(t\).
Its Lie algebra exhausts \(\mathfrak g^K\). Since
\(\mathfrak g^P=\mathfrak g^K\), every \(G\)-component of a lift
of \(P\) centralizes this Cartan subalgebra pointwise and lies
in the torus. Thus \(K\subset Z(P)\) and \([P,P]\subset
\langle t\rangle\). In fact equality holds for the commutator
group. Otherwise the \(\mathrm{SL}_3\)-components would commute
as well, giving a fixed Cartan there. The argument holds for
every nonidentity element of \(Z(P)\). Taking another generator
of a different line in \(K\) gives incompatible descriptions of
\([P,P]\). This excludes \(243\) and finishes the proof.
\end{proof}

The bound is a sufficient test. We make no assertion of failure at
a listed order. The proof uses one insertion at a time, even when
we average traces over a subgroup to find one. The conclusion is
about occurrence for an individual position. The count of labeled
Levi subsets with a uniform conclusion remains \(441\).

\subsection{The remaining order eighty-one}
\label{w37:order81}

We can remove a further family by allowing an exceptional ideal in
the fixed algebra. We use linear recovery and the enhanced group
identity for recovery from pinned multiplicities in
\cite[\S3 and the corollary on recovery from pinned multiplicities]{w45:XXII}.
We retain the hypotheses of Theorem~\ref{w37:order-test}.

\begin{theorem}\label{w37:order81-full}
Suppose the pinned member fails to occur discretely. Then either
\[
 |C|\in\{1,2,3,4,6,8,9,12,18,27\},
\]
or \(C\) is elementary abelian of order \(81\) and lies in a torus of \(D\).
\end{theorem}

\begin{proof}
It remains to treat \(P=C\) of order \(81\) when no insertion gives an
empty list. Thus \(P\) has exponent three. We first find a central
subgroup \(T\) of order nine such that \(P\) and the position both
lie in a connected subgroup of type \(A_2^4\) with center \(T\).

If \(P\) is nonabelian its center has order nine and its commutator
group has order three. Here are details. Any two elements \(a,b\)
generate a group of order at most \(27\). Indeed the three conjugates
of \(b\) under \(\langle a\rangle\) multiply to one in both cyclic
orders by \((ab)^3=(a^{-1}b)^3=1\), so they commute and generate a
group of order at most nine. If the center had order three, the quotient
of order \(27\) could not be nonabelian. Such a quotient is generated
by two noncommuting elements, and the subgroup generated by their lifts
would be a direct complement to the center, impossible for a three-group
with center of order three. An abelian quotient would give a
nondegenerate alternating commutator pairing on a three-dimensional
space over \(\mathbf F_3\), also impossible. A larger center would
give a cyclic quotient. Now the quotient by the center has order nine,
so the commutator of two lifts of a basis generates the commutator group.

Choose \(1\ne t\in Z(P)\), outside the commutator group in the
nonabelian case. As in the proof of Theorem~\ref{w37:order-test},
project \(P\) from \(Z_D(t)\) to \(\mathrm{PGL}_3\). The image has
order at most nine, hence is abelian. The kernel in the embedded
\(E_6^{\rm sc}\) therefore contains a central element \(x\) independent
of \(t\), using a commutator in the nonabelian case. Put \(T=\langle t,x\rangle\).
The same fixed-dimension calculation for \(x\) in \(E_6^{\rm sc}\)
as in that proof gives a connected centralizer of type \(A_2^3\).
Since \(x\) lies in the embedded factor, centralizing it requires
exact commutation there. Thus
\[
       L=Z_D(T)\quad\text{is connected of type } A_2^4 .
\]
It contains \(P\) and the image of \(r\). The index of its root
lattice in the ambient one is \(\sqrt{3^4}=9\), so \(Z(L)=T\).

Consider \(B=P/T\), a plane over \(\mathbf F_3\), in the four
adjoint factors of \(L\). Every nonidentity projection has three
distinct eigenlines by ellipticity, just as for the external factor
above. A line of \(B\) thus fixes dimension two or eight in each
factor according as it acts nontrivially or trivially. Its inverse
image in \(P\) has order \(27\), so the sum is \(14\) by
\eqref{w37:avg3}. Each line acts trivially on exactly one factor.

If all four images are nontrivial, each has one of the four lines
as its kernel. Thus all four are cyclic. The lifts of \(P\) to
\(\mathrm{SL}_3^4\) lie in a torus, since each projection is cyclic
modulo scalars. This gives the stated exception.

Otherwise precisely one factor is trivial on \(B\) and the remaining
three projections are faithful. Choose a generator \(t_0\) of the
center of the inactive \(\mathrm{SL}_3\). This factor embeds in
\(D\), since a nonzero discriminant class on it has norm \(2/3\)
modulo \(2\). As \(t_0\in T\), its centralizer has type \(E_6+A_2\).
The inactive factor is its external \(A_2\). Indeed the four
orthogonal root components have total rank eight, so the external
factor is one of them. The centers of the four factors give distinct
lines in \(T\), since a discriminant class on just two of them
has norm \(4/3\) modulo \(2\). Consequently \(P\) lies in the
embedded \(G=E_6^{\rm sc}\), the kernel of this external projection.

Write \(M\subset G\) for the product of the other three factors.
Choosing the orientations of the three root systems we have
\[
 M=\mathrm{SL}_3^3/\Delta,\qquad
 \Delta=\{(a,a,a):a\in\mu_3\}.
\]
Indeed the covering kernel has order three by the lattice index
and meets all coordinates by evenness. Under the identification
of scalar triples with \(\mathbf F_3^3\), the center of \(G\) is
the kernel of the coordinate sum modulo the diagonal. To see this,
the ambient coroot lattice extends the three root lattices by the
diagonal line. Pairing the fundamental weights against this line
gives \(2/3\) times the sum modulo integers. In particular
\(Z(M)=T\) and every \(z\in T\setminus Z(G)\) has
\(Z_G(z)=M\), by \(Z_D(T)=L\).

Let \(H\subset G\) be the inverse image in \(G\) of the adjoint
projection of the position to this \(E_6\). Then \(H\subset M\)
and \(H\) commutes exactly with \(P\), since the external factor
commutes with the embedded \(G\). We determine its image in the
three projective factors. Lift two generators of \(B\) to triples
in \(\mathrm{SL}_3^3\). On each three-space the two matrices
commute up to a nontrivial cube root of unity. Otherwise they would
be diagonal in a common basis, and the ratios of two diagonal
coordinates would have a nontrivial kernel on \(B\), contradicting
regularity. The second matrix cycles the three eigenlines of the
first, so the common linear commutant is scalar.

For a lift of an element of \(H\), the commutators with those two
triples belong to \(\Delta\). Thus two cube roots determine its
three projective coordinates, since matrices with the same two
commutators differ by scalars on each factor. The projective image
is elementary abelian of order at most nine. Every projection has
order nine, since a cyclic projective image would fix a nonzero
traceless diagonal matrix and contradict ellipticity. We conclude
that \(H\) is generated modulo \(H\cap T\) by two elements \(X,Y\).

We claim \(H\cap T\) contains \(z\notin Z(G)\). Otherwise
\([X,Y]\in Z(G)\). Each of the three lifted commutators is a
nonidentity scalar, since a commuting pair would again contradict
ellipticity. Their three nonzero exponents sum to zero, forcing all
three equal. Thus \([X,Y]=1\) in \(G\). The pair lies in a common
torus of \(G\), by connectedness of the first centralizer. This
would put all of \(H\) in this torus, a contradiction. Hence
\(H\cap T=T\), as \(H\) contains \(Z(G)\).

We now verify positivity for the inner action \(c\) on this
\(E_6\). In the enhanced group \(U\) of the cited recovery formula,
the derived group is the embedded \(G\), the center is connected,
and the Weil action is trivial. Choose a bounded lift \(q\) and its
whole tuple \(y\). Every other strict lift \(q'\) giving \(y\)
is elementwise conjugate to \(q\), by linear recovery for every
algebraic representation, boundedness and character separation of
semisimple classes. We suppress the Weil coordinate. In particular
central values are unchanged.

Choose elements of the domain mapping under \(q\) to \(z,X,Y\)
up to central factors. Their images generate modulo the center.
For \(q'\) remove the same central factors. By conjugation arrange
that the first element is \(z\). The remaining pair belongs to
\(Z_G(z)=M\) and has exactly the same commutator as \(X,Y\),
since that commutator is a power of \(z\) times a central element.
All these assertions follow by applying equality on central values
to the corresponding words. The pair determines the entire map
because every value is a word in the three chosen values times a
central element fixed in the comparison.

In \(\mathrm{SL}_3^3\) the three commutator exponents must lie
in one prescribed coset of the diagonal. Each must be nonzero by
ellipticity of \(q'\). Hence there are at most two choices. For
each choice the pair is unique up to conjugation. Indeed in each
factor the first matrix has the three cube roots as eigenvalues,
by the nontrivial scalar commutator and determinant one. Order
the lines according to that commutator. A diagonal conjugation
then makes the second matrix the cyclic shift, since the product
of its three coefficients is one. All conjugators can be scaled
to determinant one. These conjugations fix \(z\).

Thus the strict fiber has size \(N\le2\). Each centralizer modulo
the center of \(U\) contains the class of \(z\) of order three.
The sum \(R\) of reciprocal centralizer orders satisfies
\(0<R\le2/3\). Every noncentral insertion on \(E_6\) has a proper
simply laced fixed root system, hence no exceptional ideal. The
recovery identity for pinned multiplicity \(n\) now gives
\[
               n-N=R\bigl(h(c)-1\bigr).
\]
Since \(h(c)\ge0\), this integer exceeds \(-1\), and \(h(c)\ge1\).
The insertion \(t_0\) in \(D\) has precisely this exceptional
action. The pinned member therefore occurs as asserted.
\end{proof}

\subsection{A toral centralizer and an infinite image}
\label{w37:order81-toral}

\begin{corollary}\label{w37:order81-infinite}
Under the same hypotheses, if the image of \(r\) is infinite and
\(|C|>27\), the pinned member occurs discretely.
\end{corollary}

\begin{proof}
By Theorem~\ref{w37:order81-full} we need only consider the toral
exception of order \(81\), again assuming that no insertion has
empty exceptional list. Retain \(P,T,L,B\) from that proof. Let
\(J\) be the Zariski closure of the image and \(A=J^\circ\).
Choose a maximal torus \(S\) containing \(P\). By \eqref{w37:avg3},
\(\dim V^P=8\), so \(S=Z_D(P)^\circ\). Hence \(J\) normalizes
\(S\), and \(A\) is a positive-dimensional subtorus.

We first determine the action on \(S\). It lies in the Weyl group
of \(L\), since \(J\subset L\) and \(S\subset L\). In each of
the four adjoint factors the projection of \(B\) is now cyclic.
Indeed simultaneous diagonalization rules out a faithful projection,
as the ratio of two diagonal coordinates would have a nontrivial
kernel. Each of the four lines acts trivially on exactly one factor,
so the four projections are nontrivial with distinct kernel lines.
On each factor the Weyl action of \(J\) preserves the projective
class of a regular diagonal matrix with the three cube roots as
eigenvalues. It therefore acts by cyclic permutations.

Write \(W_0\) for this subgroup of the product of four cyclic
groups, viewed as a vector space over \(\mathbf F_3\). We claim
each coordinate is injective on \(W_0\). Lift one representative
to \(\mathrm{SL}_3^4\) and take its commutators with lifts of
\(P\). These give a linear map from \(B\) to the scalar kernel
of \(\mathrm{SL}_3^4\to L\), since the lifts of \(T\) are central.
Every nonzero kernel word has support three by the evenness
calculation above. Each nonzero Weyl coordinate gives a nonzero
linear form on \(B\) with the corresponding kernel line, since a
nonidentity cycle multiplies the regular diagonal by a nontrivial
scalar. If a Weyl coordinate vanishes, choose a nonzero coordinate
and a nonzero vector on its kernel line. The resulting word has
two zeros and hence vanishes, so there can be no other nonzero
coordinate. A single nonzero coordinate is likewise impossible.
This proves the claim. By ellipticity \(W_0\) is nontrivial. Thus
it has order three with generator \(w\) having no fixed vector on
\(\operatorname{Lie}S\).

In particular \(S^w=P\). Indeed \(P\subset S^w\), and the
characteristic polynomial on the rational cocharacters is
\((X^2+X+1)^4\). Hence \(1-w\) on \(S\) has kernel of order \(81\).

We choose the insertion to control the roots vanishing on \(A\).
Write \(\Psi\) for those roots. They have rank at most six, since
\(w\) acts without fixed vectors on the rational cocharacters of
\(A\), giving even dimension. Each component of \(\Psi\) is stable
under \(w\), as a cycle of three components would give a fixed
vector. The possibilities are \(A_2,D_4,E_6\). Indeed an order-three
automorphism of \(A_j\) acts by a permutation on the sum-zero space,
and only one three-cycle on three letters has no fixed vector.
In type \(D_j\) for \(j\ge5\), a signed permutation of order three
has a fixed vector on each cycle.

Choose a root \(\alpha\) in a \(D_4\) component if one occurs,
otherwise any root of \(\Psi\), or any ambient root if \(\Psi\)
is empty. The orbit of \(\alpha\) generates an \(A_2\), since
\(1+w+w^2=0\) on the rational span of the roots. Let \(t_0\)
generate the center of this root \(\mathrm{SL}_3\). It is nontrivial
by evenness and belongs to \(P\), since \(w\) acts by a three-cycle
on this \(A_2\). The centralizer \(Z_D(t_0)\) has the chosen \(A_2\)
as its external factor. Indeed an ambient root outside its plane
has either zero projection to it or a nonzero weight of norm less
than two, necessarily nontrivial modulo its root lattice. Only the
perpendicular roots are therefore fixed outside the plane.

Among these perpendicular \(E_6\) roots, those vanishing on \(A\)
form a system of type \(A_2^k\) for \(0\le k\le2\). They have rank
at most four if \(\Psi\ne\varnothing\), and the same fixed-vector
argument leaves only \(D_4\) to exclude. When a \(D_4\) component
was present we chose \(\alpha\) inside it, leaving at most two
ranks there. The remaining possible source of \(D_4\) would be
an orthogonal \(A_2+D_4\) in \(E_6\). This would have index two
by determinants. But a nonzero class of order two in its discriminant
group lies on the \(D_4\) side and has norm one modulo two, as seen
from the vector and two half-spin weights. It cannot belong to an
even overlattice.

Use the enhanced lift \(q\) of the inner \(E_6\) action and \(U\)
as in the preceding proof. Write \(K\) for its image closure in
the Zariski topology, and \(S_U\) for the preimage in \(U\) of
the maximal torus projected from \(S\). Then \(K^\circ\subset S_U\) maps
onto the projection of \(A\), and \(K_0=K\cap S_U\) has index three
in \(K\). Choose \(n\in K\) inducing the restriction of \(w\).
The centralizer \(M=Z_U(K^\circ)\) is a Levi with derived group
\(\mathrm{SL}_3^k\). Indeed the roots are the perpendicular
vanishing roots just determined, and the derived group of a Levi
in a group with simply connected derived group is simply connected,
by the subset of simple coroots.

We show that the strict fiber of \(q\) is a singleton. As before,
linear recovery gives elementwise conjugacy. A faithful algebraic
representation of \(U\) also gives a single linear intertwiner,
so conjugation by that intertwiner defines a homomorphism
\(f:K\to U\) carrying \(q\) to a second lift. Character identities
extend to \(K\), and every element is semisimple since its cube
lies in \(S_U\). Thus \(f(x)\) is conjugate to \(x\) for all \(x\in K\).
After conjugation arrange \(f\) to be the identity on \(K^\circ\).
Indeed put the two connected tori in \(S_U\). The finitely many
closed loci for the possible Weyl matches cover the irreducible
torus, so one Weyl element works throughout.

For \(x\in K_0\), we have \(f(x)\in M\). Conjugate \(f(x)\) into
\(S_U\) by \(M\) and use the same finite cover on \(xK^\circ\).
The resulting Weyl element fixes \(K^\circ\) pointwise, so has
a representative in \(M\). Thus \(f(x)\) and \(x\) are conjugate in
\(M\). These conjugacies can be made simultaneous. On the preimage
of \(K_0\) under
\[
          Z(M)^\circ\times\mathrm{SL}_3^k\longrightarrow M
\]
write \(x=ab\) with \(a\) central. Then \(b\) and \(a^{-1}f(x)\)
are pointwise conjugate representations into \(\mathrm{SL}_3^k\).
The product cover is injective on the derived product. In each coordinate these are sums of characters of a diagonalizable
group, and their traces agree. The resulting linear conjugators
can be scaled to determinant one. Hence we may take \(f(x)=x\)
for every \(x\in K_0\).

Finally \(Z_U(K_0)=S_U\). This centralizer is connected inside
\(M\), since in the product cover it is the image of the central
torus times simultaneous block centralizers of diagonal matrices
in the special linear factors. Indeed the commutator of lifts of commuting elements lies in the derived product and in the covering kernel, so it is trivial. The block centralizers are connected by the single
determinant condition. A root trivial on \(K_0\) would give a
three-cycle of root spaces on which \(n^3\in K_0\) acts trivially.
Their sum would contain a nonzero \(K\)-fixed vector, contrary to
ellipticity. Thus \(f(n)n^{-1}\in S_U\), and its abelianization is
trivial by conjugacy. On the derived torus \(1-w\) is an isogeny,
so one more torus conjugation aligns \(n\) without moving \(K_0\).

The projected symmetry divisor is greater than one. Indeed
\(P\cap G\) has order at least \(27\) in the embedded \(G=E_6^{\rm sc}\),
since its external projective image is cyclic by regularity.
These elements commute exactly with the lift as in the preceding
proof, and at most three are central in \(G\). With one strict class
we again have \(0<R<1\), giving positive weight and the claimed
occurrence.
\end{proof}

\clearpage
\subsection{A finite bound from three simultaneous character tests}\label{w37:triple-start}

We give two ways to use the diagonal group of the finite image.
First we quantify the restrictions that a failure would impose.
We obtain a bound from a lattice and sharpen it in
\S\S\ref{w37:norm-sub}--\ref{w37:orders-sub}. Then we compare all
forty insertions. This second argument uses the exclusion of
three-torsion in \(H\) but needs no packing estimate or search
through the numerical list.

\begin{corollary}\label{w37:order81-bound}
In the toral case of order \(81\), if the pinned member fails to occur
discretely, the image of \(r\) has order at most
\(3\cdot81\cdot2^8=62\,208\).
\end{corollary}

\begin{proof}
By Corollary~\ref{w37:order81-infinite} the image \(J\) is finite.
Keep \(S,w\) as in its proof and put \(H=J\cap S\), of index three in \(J\).
On the real Cartan write \(\exp_1 X=\exp(2\pi iX)\) and normalize roots to
have squared length two.

The lattice \(\Lambda=\ker\exp_1\) in the real Cartan is the \(E_8\) lattice
of covolume one. The preimage \(\Gamma=\exp_1^{-1}(H)\) has covolume \(1/|H|\).
Take the open Voronoi cell \(V_0\) of zero for \(\Lambda\). It is convex,
centrally symmetric, of volume one since its translates tile off boundaries,
and each \(y\in V_0\) satisfies \(|\beta(y)|<1\) for each root, by comparison
with \(\pm\beta\). If \(|H|>81\cdot2^8\), the volume of \(\tfrac12 V_0\)
exceeds the covolume of \((1-w)\Gamma\). Reducing modulo this lattice makes
two points coincide, by integrating multiplicities over a fundamental domain.
Their difference gives
\[
 0\ne(1-w)X\in V_0,\qquad X\in\Gamma.
\]
In particular \(X\notin\Lambda\). For each root \(\beta\), the three numbers
\(\beta(w^iX)\), \(i=0,1,2\), sum to zero and have pairwise differences of
absolute value strictly below one. Indeed every cyclic difference is an
evaluation of a root on \((1-w)X\).

Take \(A\) to be the Zariski closure of the exponential of the real span of
\(X,wX\). Choose the external \(A_2\) and the insertion by the vanishing-root
argument in the preceding proof. The projected torus in the enhanced \(E_6\)
group \(U\) has centralizer \(M\) whose derived group is a product of at most
two simply connected \(\mathrm{SL}_3\)'s. Write \(G=U_{\rm der}=E_6^{\rm
sc}\). The action of \(w\) preserves its Cartan and the external plane. Let
\(X_i\) be the orthogonal projections of \(w^iX\) to that Cartan. The three
projected elements \(a_i=\exp_1X_i\) belong to the diagonal subgroup \(K_0\)
of the lift closure \(K\) after adjoining \(Z(U)\), since they lift the same
adjoint values. Here \(K_0\) lies in the lifted maximal torus, and \(K=\langle
K_0,n\rangle\) with \(n\) lifting the indicated Weyl action. We only need
\(n^3\in K_0\).

\medskip\noindent\textbf{Three character tests.} We need the adjoint of \(G\)
and the two fundamental representations of highest weights
\(\omega_1,\omega_6\) in Bourbaki numbering. These extend to \(U\) because any
character on \(G\cap Z(U)\) extends to the central torus, by the character
lattice description. For every weight \(\lambda\) of these three
representations the triple \((\lambda(X_i))_i\) sums to zero and has spread
strictly below one. This is immediate for roots. For the other
representations, project any ambient root outside the two components. Its two
projections are nonzero integral weights. The root lattices of \(E_6,A_2\) are
saturated in their own spans in the ambient lattice since the square of either
saturation index divides three. The diagonals of the inverse Cartan matrices
are \((4/3,2,10/3,6,10/3,4/3)\) and \((2/3,2/3)\), with positive entries
elsewhere. Passing to dominant weights and adding the squared norms shows that
the \(E_6\) projection has dominant weight \(\omega_1\) or \(\omega_6\).
Taking negatives and the \(E_6\) Weyl orbit gives both orbits (the two
weights are dual). The projection is the average over the external \(A_2\)
Weyl group, hence in the convex hull of the ambient roots. Every weight lies
in the convex hull of the orbit of its highest weight, by dominance after
moving a testing direction to the dominant chamber. This proves the spread
bound.

These three spectra separate semisimple classes in \(U\) once the
abelianization is fixed. Divide both elements by the same central element to
work in \(G\). The adjoint has highest weight \(\omega_2\). In the
highest-weight module of \(\omega_1\) the three highest weights in the
dominance order are \(\omega_1,\omega_1-\alpha_1,\omega_1-\alpha_1-\alpha_3\),
each of multiplicity one. Indeed the only first lowering is at node 1 and the
only next lowering at node 3, by the simple-root strings. Every deeper weight
is below the third since the module is generated by simple lowerings. Thus the
second and third exterior powers have unique top weights \(\omega_3,\omega_4\)
with multiplicity one. The second exterior power for node 6 gives \(\omega_5\)
likewise. Their traces are known from the spectra. This supplies six
characters with the six fundamental leading terms. Multiplication and
subtraction in increasing dominance height give all irreducible characters by
triangularity. Characters separate semisimple classes because their
restrictions span the Weyl-invariant functions in the torus coordinate ring,
which separate the finite Weyl orbits.

\medskip\noindent\textbf{Lifting the triple.} The strict comparison gives an
elementwise conjugate homomorphism \(f:K\to U\) as in the preceding proof. It
extends identically on the adjoined center, since it fixes central elements
and preserves elementwise conjugacy after multiplication by a central element.
The adjoint invariants of \(f(K)\) on \(\mathfrak g\) vanish, since averaging
over the compact form of \(K\) gives the same dimension as for \(K\), which is
zero by ellipticity. The three \(X_i\) have root values of magnitude strictly
below \(2/3\) by the zero sum and spread. Thus the centralizer of \(a_i\)
fixes \(X_i\). Indeed the Lie centralizers agree by the root decomposition,
and the group centralizer is connected by the simply connected centralizer
theorem on \(G\), then multiplication by \(Z(U)\). Consequently
\(X'_i=\operatorname{Ad}(g_i)X_i\) for \(g_i a_i g_i^{-1}=f(a_i)\) is well
defined independently of the conjugator. The \(X'_i\) commute with \(f(K_0)\),
and with one another because \(X'_j\) belongs to the Lie centralizer of
\(f(a_i)\). The element \(f(n)\) cycles the \(X'_i\) by well-definedness.
Their sum is therefore \(f(K)\)-invariant and hence zero.

In each of the three representations the two restrictions to \(K_0\) have the
same character, hence the same multiset of joint characters. Match the
simultaneous eigenlines for \(K_0\) and the \(X_i\) with the simultaneous
eigenlines for \(f(K_0)\) and the \(X'_i\) by these characters. Both systems
consist of commuting semisimple operators, and within an isotypic space any
matching will do. The real infinitesimal triple \(u'\) on a matched line
differs from the original triple \(u\) by an integral vector \(h\) of sum
zero, by evaluating the matched character on the three \(a_i\). If \(h\ne0\),
put \(r=\sum_{h_i>0}h_i\). Then
\[
 \|u+h\|^2-\|u\|^2
 =\|h\|^2+2u\cdot h
 \ge 2r-2r(\max u-\min u)>0 .
\]
But the sum of these squared norms over all lines is unchanged by the three
individual conjugacies. Thus all matched triples coincide exactly.

\medskip\noindent\textbf{Return to the Levi.} For every \(x\in K_0\) and all
real \(s_i\), the elements
\(x\exp_1(\sum s_i X_i)\) and \(f(x)\exp_1(\sum s_i X'_i)\)
have the same three spectra and the same abelianization. They are therefore
conjugate. The two sides can each be put in a single torus for fixed \(x\),
since a semisimple element commuting with a torus lies in a maximal torus of
its connected Levi centralizer. The finitely many Weyl matches on \(\mathbb
R^3\) are closed, so one holds on an open set. Differentiating gives a
simultaneous match of the three infinitesimal directions, then of the constant
elements. At \(x=1\) align the directions once and for all. The other
conjugations now lie in \(M\). Moreover \(Z_U(K_0)\subset M\) by the
centralizer calculation for the \(a_i\). The simultaneous conjugacy and
root-cycle arguments in the preceding proof now align all of \(K_0\) inside
\(M\), show \(Z_U(K_0)\) equals the lifted maximal torus, and align \(n\) by
the isogeny \(1-w\) on the derived torus. The strict fiber is a singleton,
giving the same strictly positive contribution by the assumed recovery
identity. This contradiction proves the bound.
\end{proof}

\subsection{The central intersection in the finite case}
\label{w37:centralpair}

We keep the hypotheses of Theorem~\ref{w37:order81-full}.
In the toral case write \(H=J\cap S\), \(P=S^w\) and
\(T_0=H\cap P\). Let \(\Lambda\) be the cocharacter lattice
of \(S\), and put \(B=1-w\).

\begin{proposition}\label{w37:centralpair-bound}
If the pinned member fails to occur discretely and \(|C|>27\),
then \(T_0\) is totally isotropic for the alternating pairing
\[
  P=\Lambda/B\Lambda,\qquad
  (\bar a,\bar b)\longmapsto
       (a,B^{-1}b)\pmod{\mathbf Z}
       \quad\text{in }\tfrac13\mathbf Z/\mathbf Z .
\]
In particular \(|T_0|\le9\).
\end{proposition}

\begin{proof}
Identify \(\bar b\) with \(\exp(2\pi i B^{-1}b)\). The pairing
is well defined since \(B^*=-w^{-1}B\) and \(3B^{-1}=2+w\).
It is alternating by evenness and \(B^{-1}+(B^*)^{-1}=1\),
and nondegenerate by unimodularity.

\medskip\noindent\textbf{Choosing the insertion.}
Each root \(\alpha\) spans with \(w\alpha\) an \(A_2\) plane.
The class of \(\alpha\) generates the center line of this
\(\mathrm{SL}_3\), since \((2\alpha+w\alpha)/3\) is a fundamental
coweight there. The \(240\) roots give \(40\) planes, since each
plane has six roots and a common root forces equality. Distinct
planes give distinct lines by uniqueness of the external
\(A_2\) factor in the centralizer. This gives all \(40\) lines
of \(P\). For each line \(\ell\) write \(G\) for the
perpendicular \(E_6^{\mathrm{sc}}\). Then \(\ell^\perp=P\cap G\).
Indeed vanishing of the pairing means that \(\alpha\) evaluates
trivially and hence so does \(w\alpha\). This says precisely
that the external component is central, so we can absorb it into
\(G\).

The projection of \(S\) to the adjoint group of \(G\) has
kernel the external two-dimensional torus. Any two of these
kernels meet trivially. Their real planes are disjoint, since
they are distinct irreducible \(w\)-planes. A common point
would centralize both perpendicular \(E_6\)'s, whose roots
together span rank eight. A proper fixed root system cannot
contain both. Indeed a connected root subsystem in type \(A\)
or \(D\) is of type \(A\) or \(D\). On its connected set of
indices change coordinate signs so that the roots of a spanning
tree are differences. Reflections then give all differences,
and any sum gives all signed pairs. Thus both \(E_6\)'s would
lie in a single exceptional component of rank at most seven.
This proves the assertion since \(D\) has trivial center.

Now \(H\not\subset P\), for otherwise a lift of \(w\) in \(J\)
would centralize \(J\) and belong to \(P\subset S\).
Consequently at most one choice of \(\ell\) kills the action
of \(w\) on the adjoint projection of \(H\), since the kernel
would contain \((1-w)H\ne1\).

Suppose \(T_0\) is not totally isotropic. If it has rank two,
take \(\ell\) among the four lines of \(T_0^\perp\), all
disjoint from \(T_0\). In rank three take a line outside
\(T_0\), and in rank four take any line. Avoid the one possible
exception just described. In every case \(T_0\cap\ell^\perp\)
contains a plane \(Q\) disjoint from \(\ell=Z(G)\).
Use a generator of \(\ell\) as the insertion.

\medskip\noindent\textbf{Comparison in the enhanced group.}
 Follow the comparison in Corollary~\ref{w37:order81-bound}. Write
\(K\) for the lift closure enlarged by \(Z(U)\), and \(K_0\) for its
diagonal subgroup. Put \(A=K_0\cap G\) and \(S_G=S\cap G\). Then \(A\)
is finite, its image in the adjoint group is the projection of \(H\),
and \(K_0=Z(U)A\). Choose \(n\in K\cap G\) inducing \(w\) on \(S_G\),
using a central multiplier. Then \(K\) is generated by \(K_0\) and
\(n\) and \(n^3\in A\). In particular \(Q\subset A\) centralizes
\(K\), since \(Q\subset S^w\). Every strict comparison extends to a
homomorphism \(f:K\to U\) fixing \(Z(U)\) and carrying each element to
a conjugate. The adjoint actions of \(K\) and \(f(K)\) on \(\mathfrak
g\) have no invariant vectors by ellipticity and character comparison.

The centralizer of \(A\) in \(\mathfrak g\) is the Cartan of \(S_G\).
A root trivial on \(A\) would give an orbit of three root spaces
permuted by \(n\) on which \(n^3\in A\) acts trivially, producing an
invariant vector. Thus the Lie centralizer of \(f(A)\) is reductive of
dimension six. Averaging gives the dimension. Reductivity follows by
putting the finite group \(f(A)\) into a compact form and
complexifying its compact Lie centralizer. Conjugation by \(f(n)\) has
order dividing three on this Lie centralizer and no fixed vectors. In
the two nontrivial eigenparts \(\mathfrak l_1,\mathfrak l_2\) the
mixed bracket vanishes. Each bracket \([\mathfrak l_i,\mathfrak l_i]\)
commutes with \(\mathfrak l_i\) by degrees and with the other part by
Jacobi. Hence the derived algebra is central, so the reductive algebra
is abelian. Its connected algebraic group is a torus of rank six. In
particular \(f(A)\), centralizing it, is toral.

\medskip\noindent\textbf{Aligning \(Q\).}
 Write \(Q=\langle q_1,q_2\rangle\). The fixed dimensions in
\(\mathfrak g\) for \(q_1\) and for \(Q\) are respectively \(24\) and
\(6\) by \eqref{w37:avg3} applied to \(\ell\langle q_1\rangle\) and
\(\ell Q\), subtracting eight in each case. Then \(M=Z_G(q_1)\) is
connected by simple connectedness, and its connected center is trivial
by ellipticity since \(K\) acts through \(M\). Its roots have rank six
and number eighteen. The alternative \(A_3+3A_1\) to \(3A_2\) is
excluded since the determinant ratio \(32/3\) is not a square. We have
\[
               M=(\mathrm{SL}_3)^3/\Delta\mu_3 .
\]
The covering kernel has order three by the determinants and is
supported in all three factors by evenness (each nonzero discriminant
class has norm \(2/3\) modulo two). We dualize factors to make this
kernel diagonal. In the three factors the projections of \(q_2\) have
centralizers of dimension two each, since the sum is six. Thus every
lift in each factor has the three cube roots as eigenvalues, by
regularity, the scalar cube and determinant one.

After conjugation \(f(q_1)=q_1\), and the same fixed dimension applies
to \(f(Q)\) by averaging over \(Q\). The regular eigenvalue argument
in the product therefore permits a further conjugation in \(M\) giving
\(f(q_2)=q_2\). The identity component of \(Z_G(Q)\) is \(S_G\), so
torality now implies \(f(A)\subset S_G\). The remaining components act
on the torus by simultaneous cyclic shifts of the three sets of
coordinates. A lift of a centralizing element must conjugate a lift of
\(q_2\) to that lift times a common scalar in the diagonal covering
kernel. Thus \(Z_G(Q)/S_G\) is cyclic of order three generated by
\(n\). The element \(f(n)\) cannot be in \(S_G\), by ellipticity. Its
action is therefore \(w^\delta\), \(\delta=1\) or \(-1\).

\medskip\noindent\textbf{The nine triples.}
 Use the contragredient action \(\tau\lambda(a)=\lambda(n^{-1}an)\) on
characters and its counterpart on \(\widehat A\), writing characters
additively. In both cases \(1+\tau+\tau^2=0\), on the second by
restriction from the torus. Let \(u,v,z\) be one of the three standard
weights in each factor. These individual weights are defined on the
covering torus. In each factor the weights are \(\tau^i u,\tau^i
v,\tau^i z\), respectively, and their lifts evaluate on a lift of
\(q_2\) in a common cyclic order. The following nine triples on
\(S_G\) are the \(\tau\)-orbits of
\[
 X_j=u-\tau^jv,\qquad Y_j=v-\tau^jz,\qquad Z_j=z-\tau^ju,\qquad
j\in\mathbf Z/3.
\]
They give one Weyl orbit of \(27\) weights. To see this, the character
lattice of \(S_G\) is the sublattice of the product of the three
weight lattices whose three center exponents sum to zero. The \(E_6\) root
lattice in this description consists of triples with equal center
exponents. The simply connected cocharacter lattice is the root
lattice, and the quotient of the lattice by the three \(A_2\) root
lattices is generated by the diagonal covering class. Thus all
displayed weights have the same nonzero class modulo the \(E_6\) root
lattice. Every squared-norm \(4/3\) weight in the product lattice is a
pair of minimal nonzero weights with the third zero, so in that class
there are just the displayed \(27\). By the inverse Cartan matrix of
\(E_6\) there are exactly two possible dominant weights of squared norm
\(4/3\), \(\omega_1,\omega_6\), in opposite classes. This proves the
orbit assertion.

The restrictions to \(Q\) distinguish the nine triples. Indeed if
\(r,s,t\in\mathbf F_3\) are the three scalar exponents lifting
\(q_1\), they satisfy \(r+s+t\ne0\), since \(q_1\notin Z(G)\). Thus
\(r-s,s-t,t-r\) are distinct. Within each sector \(q_2\) distinguishes
the three relative shifts. The orbit sum has identical values on
\(a,f(a)\) for every \(a\in A\), by pointwise conjugacy. Independence
of the characters of the finite abelian group \(A\), and equality on
\(Q\), show that the multiset of restrictions within each triple is
unchanged.

\medskip\noindent\textbf{Counting.}
 Let \(d,d'\) be the two restriction maps on weights, via \(a\) and
\(f(a)\). Thus \(d'(\tau\lambda)=\tau^\delta d'(\lambda)\), and
\(d'(\lambda)\) belongs to the \(\tau\)-orbit of \(d(\lambda)\) for
each displayed weight. The grid has relations
\[
  \tau X_0+\tau^2X_1+X_2=0,\qquad
  X_j+\tau^j Y_j+\tau^{2j}Z_j=0
\]
and the corresponding relations on the other rows. For any selected
cell, values for that cell, one other in its row and one other in its
column determine \(d'\) once \(\delta\) is fixed. For example
\(X_0,Y_0,X_1\) generate the weight lattice over \(\mathbf Z[\tau]\).
They give \(u-v,v-z,(1-\tau)v\), generating exactly the triples of
center exponents summing to zero since each factor's weight lattice is
freely generated over \(\mathbf Z[\tau]/(1+\tau+\tau^2)\) by its
standard weight and reduction modulo \(1-\tau\) records the center
exponent. The other choices follow by cyclic relabeling of sectors and
replacing \(v,z\) by \(\tau^jv,\tau^{2j}z\) to put column \(j\) first.
The displayed relations permit either choice of second cell within a
row or column.

We normalize one selected cell by conjugating \(f\) by a power of \(n\)
so that its value equals its original restriction. There are at most
two choices for \(\delta\). In each relation through the selected cell
the selected term is fixed, the other two range over their original
orbits, and the three must sum to zero. There are at most three pairs.
If there are three, both orbits have size three, and summing the three
equalities gives three times the fixed term zero.

If \(A\) has exponent not dividing three, choose a cell with
restriction not killed by three, possible by generation and character
separation. Each relation through it gives at most two pairs. Hence at
most \(2\cdot2\cdot2=8\) possibilities remain.

Suppose now \(3A=0\). For each cell put
\(k_\lambda=(\tau-1)d(\lambda)\). This does not depend on the
representative of a triple since \((\tau-1)^2=-3\tau=0\). The three
\(k\)'s in each row or column sum to zero. They cannot all be equal
throughout the grid. Otherwise \(\tau\) acts trivially on restrictions
of all differences of orbit weights. These differences generate the
\(E_6\) root lattice, since \(\omega_1-s_1\omega_1=\alpha_1\) (or the
dual node) and the Weyl group is transitive on roots. This would make
\(w\) act trivially on the projected adjoint subgroup, contrary to our
insertion choice. Select a nonconstant row or column and a cell in it
having nonzero \(k\). In that relation the pair is unique. Indeed a
nontrivial change in both other terms would force their nonzero
\(k\)'s to be proportional, since orbit differences are \(\pm k\).
They cannot be opposite because the selected \(k\) is nonzero. If
equal, all three \(k\)'s are equal, also impossible. A change in just
one term cannot preserve the sum. This gives at most
\(2\cdot1\cdot3=6\) possibilities.

For each restriction map and orientation there is at most one class.
These data fix \(f\) on \(A\), hence on \(K_0\), and two images of
\(n\) differ by an element of \(S_G\) removed by torus conjugation
since \(1-w^\delta\) is an isogeny. Consequently the strict fiber
contains at most eight classes. Every projected symmetry divisor is at
least nine since \(Q\) centralizes each aligned image and injects
modulo \(Z(U)\). Thus \(0<R\le8/9\), and the same recovery identity as
in Theorem~\ref{w37:order81-full} gives the required occurrence, a
contradiction.

\end{proof}

\subsection{The isotropic plane}
\label{w37:isoplane}

\begin{corollary}\label{w37:intersection-three}
Under the hypotheses of Proposition~\ref{w37:centralpair-bound},
a failure with \(|C|>27\) requires \(|H\cap P|\le3\).
\end{corollary}

\begin{proof}
It remains to exclude a totally isotropic plane \(T_0\).
Choose an external center line \(\ell\) outside \(T_0\).
Then \(T_0^\perp=T_0\), so \(T_0\cap G=T_0\cap\ell^\perp\)
is a line. Keep the notation \(A,K,K_0,n\) of the preceding proof.

We can choose \(\ell\) so that the exponent of \(A\) does not
divide three. If \(H^3\ne1\), avoid the one possible external
torus containing \(H^3\). If \(H^3=1\), choose \(h\in H\)
with \(s=h\,w(h)^{-1}\ne1\). We have \(s\in T_0\) since
\((1-w)^2=-3w\). Take \(\ell\) not perpendicular to \(s\).
In the central product write \(h=ab\) with \(a\in A\) and
\(b\) in the external torus. If \(a^3=1\) then \(b^3=1\).
The three diagonal entries of such a \(b\) in \(\mathrm{SL}_3\)
are all equal or all distinct by determinant one. The three-cycle
therefore fixes its projective class. This would give \(s\in G\),
contrary to the choice of \(\ell\).

Take a generator \(q_1\) of \(T_0\cap G\) and a complementary
element \(h_2\) of \(T_0\). Write \(h_2=q_2 b_2\) with \(q_2\in A\)
and \(b_2\) external. Then \(q_1\) centralizes \(K\), whereas
\([n,q_2]\) is a nonidentity element of \(Z(G)\). Indeed \(w\)
fixes \(h_2\) and \(b_2\) is noncentral. Its commutator with a
three-cycle is central by the central product and cannot be
trivial since an invariant diagonal matrix is scalar.

As before, \(M=Z_G(q_1)=\mathrm{SL}_3^3/\Delta\mu_3\).
We align \(f(q_1)=q_1\). The torality argument in
Proposition~\ref{w37:centralpair-bound} only used \(A,n\) and
ellipticity, so we can put \(f(A)\) in \(S_G\) by conjugation in
\(M\). In fact its connected centralizer is a maximal torus
containing \(q_1\). The elements \(n,f(n)\) normalize \(S_G\)
and act by a three-cycle on each factor, since otherwise the
Cartan would contain a fixed vector. By conjugating in the
three Weyl groups and then using the isogeny \(1-w\) on \(S_G\),
we may arrange \(f(n)=n\).

On lifting to the three special linear groups, the commutator
with \(q_2\) has three scalar exponents summing to zero and not
all equal, since its class is central in \(G\) and nontrivial.
Indeed the center of \(G\) here consists of the scalar triples
of sum zero modulo the diagonal. Thus one exponent is zero
and the other two are opposite. Exactly one factor of \(q_2\)
is scalar, and each of the others has the three distinct cube
roots as eigenvalues. The same applies to \(f(q_2)\), since \(f\)
fixes central values. Specifying the scalar factor determines the
unique representative of the commutator with zero exponent there.
Use the diagonal kernel to make the scalar
factor the identity. The two remaining factors have opposite
cyclic orders. Cyclic shifts in the factors change the starting
entries freely. These shifts can be made by elements commuting
with \(n\), using the corresponding components of a lift of \(n\).

We count the possible restrictions to \(A\). The three sectors
of the \(27\) weights in the preceding proof are distinguished
by their values at \(q_1\). Within each sector retain the
three weights taking value one on \(q_2\), and on the other
side those taking value one on \(f(q_2)\). The three multisets
of resulting characters of \(A\) agree on both sides by the same
character comparison. The exponents of the commutator are pairwise distinct, so each
selection contains exactly one member of every three-cycle in its
sector.

For any specified choice of scalar factor, cyclically name that
factor first. Write \(u,v,z\) for standard weights as before,
choosing \(v,z\) to have value one on the normalized lift.
With indices modulo three the multisets in the three sectors are
\[
 X_j=\tau^{-j}u-v,\qquad
 Y_j=\tau^j v-\tau^{-j}z,\qquad
 Z_j=z-\tau^j u .
\]
We use individual weights on the preimage of \(A\) in the
covering torus, or the preimage of its graph in the comparison.
All displayed differences descend to \(A\).
The multiset \(Z\) is a translate of \(-X\), since
\(X_{-j}+Z_j=z-v\). The cyclic shift of the scalar factor
still acts, so there are at most two orders of \(X\) up to
this shift. A choice of translate then determines the ordering
of \(Z\). The two ordered triples determine the entire
restriction. Since \(f(n)=n\), both restrictions commute with
\(\tau\). Their cyclic translates give all differences
between the first and second and between the third and first
standard weights. These generate the weight lattice as before.

A multiset of three characters has at most three translations
preserving it. If only one scalar factor is possible we therefore
have at most six classes. If several factors are possible and
all translation stabilizers are trivial, the same bound follows
from two orders for each of three choices.

In the remaining case two different pairs of multisets are
related by translation and negation. Thus all three have a
common nontrivial translation stabilizer \(L\), necessarily of
order three, and each is a coset of \(L\). Use the original
scalar factor and work on the covering preimage of \(A\).
The differences of the \(X_j\) show that
\((\tau-1)u\) generates \(L\) and \(\tau L=L\), so \(\tau\)
acts trivially on \(L\). As \((\tau-1)^2=-3\tau\), we have
\(3u=0\). Also \(Y_1+Y_2-2Y_0=0\), since the three values
are a coset of \(L\). Hence \(3(v-z)=0\), while
\[
  0=(\tau-1)(Y_1-Y_0)=-3\tau(v+\tau^2z).
\]
Since \(1+\tau^2=-\tau\), we obtain \(3v=3z=0\). This
contradicts our choice of \(A\).

Finally \(S_G^w\) centralizes each aligned image. It has order
\(27\), by the three cycles on the Cartan, and gives order nine
modulo the center. Thus \(0<R\le6/9\), and the recovery identity
again gives occurrence.
\end{proof}

\subsection{A central line and the part of order prime to three}

\begin{corollary}\label{w37:prime-three}
Under the hypotheses of Proposition~\ref{w37:centralpair-bound},
if the pinned member fails to occur discretely and \(|C|>27\),
then \(3\nmid |H|\). Thus the \(3\)-part of \(|J|\) is exactly three.
\end{corollary}

\begin{proof}
Let \(H_3\) be the \(3\)-primary subgroup of \(H\). Suppose it is
nontrivial. The operator \(B=1-w\) is nilpotent on \(H_3\), since
\(B^2=-3w\). Its kernel there is \(T_0\), so by
Corollary~\ref{w37:intersection-three} this is a line.
Choose an external center line \(\ell\ne T_0\) in \(T_0^\perp\).
A generator \(q_1\) of \(T_0\) then lies in \(G\) outside
\(Z(G)=\ell\) and centralizes \(K\).

Keep \(A,K_0,n\) as before. In each strict comparison first align
\(f(q_1)=q_1\). As in the proof for the isotropic plane, the connected
centralizer of \(f(A)\) is a maximal torus in
\(M=Z_G(q_1)=\mathrm{SL}_3^3/\Delta\mu_3\).
Conjugating in \(M\), align this torus with \(S_G\), the three
Weyl cycles of \(f(n)\) with those of \(n\), and finally \(f(n)\)
with \(n\) by the isogeny \(1-w\). These steps use only the first
generator. Independent cyclic shifts of the three factors remain
available, since the components of a lift of \(n\) commute with that
lift.

Use the standard weights \(u,v,z\) on the covering torus and the
action \(\tau\) from Proposition~\ref{w37:centralpair-bound}.
The values at \(q_1\) distinguish the three sectors of the \(27\)
weights, the differences between standard weights in factors
\((1,2),(2,3),(3,1)\), respectively. Thus we know the multiset of
characters on \(A\) in each sector by the orbit sum and character
independence. Restrictions via \(f\) commute with \(\tau\). Once we
determine \(f\) on \(A\) we know it on \(K\), since \(K_0=Z(U)A\)
and \(f\) fixes \(Z(U)\) and \(n\).

\medskip\noindent\textbf{A preimage of the generator.}
Suppose \(|H_3|>3\). Then \(BH_3\ne1\) and nilpotence gives
\(T_0\subset BH_3\). Take \(h\in H_3\) with
\(h\,w(h)^{-1}=q_1\). Write \(h=ab\) with \(a\in A\) and \(b\)
in the external torus. The external contribution lies in the
intersection of the two factors, so
\[
 a\,w(a)^{-1}=q_1c,\qquad c\in Z(G).
\]
The same equation holds for \(a'=f(a)\).

On lifting \(a'\) to the covering torus of \(M\), its quotient
by its \(w\)-translate is a scalar triple. Its exponents modulo
three have nonzero sum since \(q_1c\notin Z(G)\). Exactly two
are equal. The exceptional index is fixed because the triple
is prescribed up to a common additive constant. By a cyclic
renaming write it as \((r,s,s)\), \(r\ne s\).
A zero exponent means the corresponding factor of the lift is
scalar. Otherwise its entries are the three cube roots of unity
in a prescribed cyclic order, by the shift equation and determinant
one. If \(k\) factors are scalar, the common fixed dimension of
\(q_1,a'\) in \(\mathfrak g\) is \(8k+2(3-k)\), calculated in
\(\operatorname{Lie}M\). Averaging over \(\langle q_1,a\rangle\)
shows that \(k\) is the same in every comparison.
The three common shifts give distinct \(k\), so only one of
the following counts applies.

Write \(X_j,Z_j\) for selected characters in the first and third
sectors, with \(j\) modulo three. Selection by value on \(a\),
hence on \(a'\) for the comparison, gives known multisets.
Each selection meets every three-cycle in its sector once since
\(r\ne s\). The two ordered triples determine all characters in
these sectors by applying \(\tau\), hence all restrictions on the
weight lattice by subtraction and addition. Individual weights
in the formulas are evaluated upstairs and all differences descend.

If \(k=1\), the first factor is scalar. Make it the identity by the
diagonal kernel and choose the other starting entries to be one
by cyclic shifts. The selections at one are
\[
             X_j=\tau^ju-v,\qquad Z_j=z-\tau^ju .
\]
Up to a shift of the first factor there are at most two orders of
\(X\). The common sum \(X_j+Z_j\) has at most three choices by
pairing \(X_0\) with a member of \(Z\). This determines the order
of \(Z\), giving at most six classes.

If \(k=2\), make the second factor the identity. The third scalar
\(\kappa\) is determined since every character in the second sector
has value \(\kappa^{-1}\) on \(a'\). Choose \(u\) with value one.
The selections at one and \(\kappa\), respectively, are
\[
             X_j=u-\tau^jv,\qquad Z_j=\tau^jz-u .
\]
Independent shifts of the two scalar factors give at most two
orders each, hence at most four classes.

If \(k=0\), then \(r=-s\). Make all three starting entries one.
The selections at one, including the second sector, are
\[
 X_j=\tau^{-j}u-\tau^jv,\qquad
 Z_j=\tau^jz-\tau^{-j}u,\qquad Y_j=\tau^j(v-z).
\]
Shifting the first factor oppositely to the other two changes
the lift by a diagonal scalar and rotates the indices together.
Thus \(X\) has at most two orders up to this shift. The choice
of \(Y_0\) among three entries determines all \(Y_j\), and then
\(Z_j=-X_j-Y_j\). Again there are at most six classes.

\medskip\noindent\textbf{Products of three characters.}
Suppose now \(H_3=T_0\). Let \(A'\) be the subgroup of \(A\)
of elements of order prime to three. Then
\(A=\langle A',Z(G),q_1\rangle\), since \(A/Z(G)\) is the
adjoint projection of \(H\) and \(q_1\) projects nontrivially.
Both maps from \(A'\) to \(S_G\) lift uniquely to homomorphisms
into the covering torus of \(M\). Indeed the part of order
prime to three of each finite preimage maps isomorphically
onto the image, since the kernel has order three. Uniqueness
gives equivariance under \(n\).

Thus \(u,\tau u,\tau^2u\) restrict to genuine characters of \(A'\).
Write \(F_1\) for their sum as complex functions, and \(F_2,F_3\)
for the other two sums. None vanishes anywhere. Three unit
complex numbers summing to zero have primitive cube roots as
pairwise ratios, impossible on \(A'\). Restricting the three
already separated sectors to \(A'\) gives known functions
\[
 X=F_1\overline{F_2},\qquad Y=F_2\overline{F_3},\qquad
 Z=F_3\overline{F_1},\qquad
 |F_1|^2=XZ/\overline{Y}.
\]
Character independence therefore recovers the nine ordered
differences of the first three characters. Removing the three
diagonal zeros leaves the three translates of \((1-\tau)u\)
and their negatives, with multiplicities.
On \(\widehat{A'}\) we have \(1+\tau+\tau^2=0\), since the
product of the three translates of each torus point is one.
Hence \((1-\tau)^2=-3\tau\) is invertible. Up to cyclic shift,
\(u\) has at most two choices. Each fixes \(F_1\), and division
then gives \(F_2,F_3\). Their multisets of characters determine
the two remaining triples up to the available cyclic shifts,
since \(\tau\) specifies the order from any first entry.
This gives at most two classes.

In either case \(S_G^w\) centralizes every aligned image. It
has order \(27\) and gives order nine modulo the center. Thus
\(0<R\le6/9\), and the same pinned multiplicity identity gives
occurrence, a contradiction.
\end{proof}

\subsection{The minimum length and the finite image}\label{w37:norm-sub}

We return to the lattice of Corollary~\ref{w37:order81-bound}.
By choosing the insertion in response to a short vector we can
use a Euclidean ball. The one case in which we shall need a
different character argument occurs when the vector lies in a
root plane of type \(A_2\).

\begin{proposition}\label{w37:small-norm}
Under the hypotheses of Theorem~\ref{w37:order81-full}, suppose
that \(|C|>27\) and that the pinned member fails to occur
discretely. With \(H=J\cap S\) and \(\Gamma=\exp_1^{-1}H\) as
in Corollary~\ref{w37:order81-bound}, every nonzero vector of
\((1-w)\Gamma\) has length at least one. In particular,
\[
                   |H|\le 1596,\qquad |J|\le 4788 .
\]
\end{proposition}

\begin{proof}
By Theorem~\ref{w37:order81-full} and
Corollary~\ref{w37:order81-infinite} we are in the toral case
of order \(81\) with \(J\) finite. Suppose that
\(Y=(1-w)X\) for \(X\in\Gamma\) and \(0<\|Y\|<1\).
Since \(1+w+w^2=0\) and \(w\) is orthogonal, we have
\(\|Y\|^2=3\|X\|^2\). Write \(F\) for the real plane spanned
by \(Y,wY\), equivalently by \(X,wX\), and \(\Psi\) for the
roots perpendicular to \(F\).

As in Corollary~\ref{w37:order81-infinite}, a root \(\alpha\)
and its translate \(w\alpha\) give an external \(A_2\), and we
use a generator of its center as the insertion. Let \(G\) be
the perpendicular \(E_6^{\rm sc}\) and \(p\) the orthogonal
projection to its real Cartan. Put
\[
             X_i=p(w^iX),\qquad a_i=\exp_1 X_i
             \quad (i\in\mathbf Z/3).
\]
The projected plane, when nonzero, has dimension two since it
is \(w\)-stable. The roots in \(G\) vanishing on this plane are
exactly the roots of \(\Psi\) perpendicular to the external
\(A_2\). By the component argument in
Corollary~\ref{w37:order81-infinite}, the possible components of
\(\Psi\) are \(A_2,D_4,E_6\). For a nonzero projected plane
the vanishing system in \(G\) has rank at most four, so we
need only exclude \(D_4\) to obtain \(A_2^k\) with \(k\le2\).

The spread of the three numbers \(\lambda(X_i)\) for a weight
\(\lambda\) is \(\max_i|\lambda(p(w^iY))|\), by taking cyclic
differences. The projection commutes with \(w\). Thus for a
\(w\)-stable set of weights it suffices to bound
\(|\lambda(pY)|\) throughout that set. Whenever the spread is
strictly less than one for all roots and both minuscule orbits,
and the vanishing system in \(G\) has type \(A_2^k\) as above,
we can apply the proof of Corollary~\ref{w37:order81-bound}
from the three character tests onward. It gives a single strict class
and hence occurrence.

\medskip\noindent\textbf{The choice of a root.}
First suppose that \(\Psi\) has only \(A_2\) components, allowing
the empty system. If every ambient root has absolute value less
than one on \(Y\), the insertion and convex hull argument of
Corollary~\ref{w37:order81-bound} suffice. Otherwise choose
\(\alpha\) with \(|(\alpha,Y)|\ge1\). Then
\[
             \|pY\|^2\le \|Y\|^2-(\alpha,Y)^2/2<1/2 .
\]
The projection is nonzero, since otherwise \(F\) would be the
external plane and \(\Psi\) would have type \(E_6\). The
required bounds follow from the squared norms \(2\) and
\(4/3\) of the roots and minuscule weights, respectively.

Now suppose that \(\Psi\) has a component \(D_0\) of type
\(D_4\). We first verify that the perpendicular lattice \(L\)
of \(D_0\) in the \(E_8\) lattice also has type \(D_4\).
The root lattice of \(D_0\) is primitive since its three
nonzero discriminant classes have squared norm one modulo two.
By unimodularity \(L\) has determinant four. Indeed the quotient
of the ambient lattice by the orthogonal sum injects into both
discriminant groups by primitivity, and its order squared is
the product of their orders. Thus it identifies the two groups.

The open unit ball in dimension four has volume \(\pi^2/2\),
which exceeds the covolume \(2\) of \(L\). Two points in it coincide modulo \(L\),
so their nonzero difference has squared norm two by evenness.
The roots of \(L\) are \(w\)-stable and hence have type
\(A_2,A_2^2\) or \(D_4\). Type \(A_2^2\) would give
an impossible squared index \(9/4\).
If the roots span just an \(A_2\), its lattice is primitive
by determinant three. Its perpendicular \(N\) in \(L\) has
rank two and no roots. The index \(d\) of the orthogonal sum
in \(L\) is at most three by injection into the \(A_2\)
discriminant group. Thus \(3\det N=4d^2\le36\). In a reduced
basis the Gram matrix of \(N\) has diagonal \(2a,2c\) and
off-diagonal \(b\) with \(c\ge a\ge2\) and \(|b|\le a\).
Its determinant is at least \(3a^2\), so equality holds with
\(a=c=2\), \(b=2\) after a sign change, and \(d=3\).
One third of the sum of the two basis vectors has squared
norm \(4/3\) and represents a class of order three. This class and
its negative exhaust the nonzero classes killed by three.
The index-three extension joins them to the two nonzero
\(A_2\) classes, represented by vectors of squared norm \(2/3\).
It would therefore give roots outside the \(A_2\). This proves
the assertion about \(L\), since a \(D_4\) root lattice already
has determinant four.

In these two \(D_4\)'s the mixed roots are the pairs of
minimal weights in corresponding nonzero discriminant classes.
Indeed both components have squared norm at least one, and
every such pair of unit vectors belongs to the ambient lattice.
In \(L^*\) the minimal weights are the signed coordinate vectors
and the sixteen half-sums with arbitrary signs. Choose one
maximizing its pairing with \(Y\in L\otimes\mathbf R\) and use
triality coordinates in which it is \(e_1\). Such a change is
possible by signed permutations and reflection in the
unit vector \((1,1,1,1)/2\). The reflection preserves the
roots \(\pm e_i\pm e_j\) for \(i\ne j\) and sends \(e_1\)
to a half-sum.
Writing \(a=(e_1,Y)\), comparison with the half-sums gives
\[
       a\ge\sum_{j=2}^4|Y_j|,\qquad \|Y\|^2\le2a^2 .
\]
Choose a mixed root \(\alpha\) with component \(e_1\) in
\(L^*\). The external plane projects nontrivially, hence
injectively by \(w\)-stability, to the span of \(D_0\).
Consequently \(pY\ne0\). No \(D_4\) can remain among the
vanishing roots in \(G\), since such a subsystem would span
\(D_0\) and \(\alpha\) is not perpendicular to it.

The \(G\)-roots in \(D_0\) vanish on \(Y\), the mixed roots
have absolute value at most \(\|Y\|<1\), and a root of \(L\)
perpendicular to \(\alpha\) uses no first coordinate. Its
absolute value is therefore at most \(a<1\). For the minuscule
weights we use
\[
             \|pY\|^2\le\|Y\|^2-a^2/2
                    \le 3\|Y\|^2/4<3/4 .
\]
This gives all three character tests in the \(D_4\) case.

\medskip\noindent\textbf{A plane of type \(A_2\).}
It remains to treat \(\Psi=E_6\). Its lattice is primitive by
determinant three. The perpendicular lattice has determinant
three by unimodularity, hence is \(A_2\) by the same reduced
basis calculation in rank two. It spans \(F\). Take the
external \(A_2\) inside \(\Psi\), generated as before by a
root and its translate. Thus \(F\) is an \(A_2\) plane in
the remaining \(G\) and \(X_i=w^iX\).

We record two facts about \(A_2\) in \(E_6\). All ordered
pairs of roots with inner product \(-1\) are conjugate under
the Weyl group. Indeed we may take the first root to be the
highest root. Its stabilizer has type \(A_5\), obtained by
deleting node \(2\) in Bourbaki numbering. There are
\((72-30-2)/2=20\) possible second roots. The orbit of
\(-\alpha_2\) under the stabilizer has size
\(6!/(3!)^2=20\), since it is dominant on the chain with
only the middle pairing nonzero. The perpendicular roots
to the pair are exactly the two \(A_2\)'s obtained by
deleting that middle node. In particular the centralizer
\(M=Z_G(F)\) is a Levi with simply connected derived group
\(\mathrm{SL}_3^2\).

The projection of each minuscule weight to \(F\) has squared
norm at most \(2/3\). Its pairings with all coroots of this
\(A_2\) have magnitude at most one, so after passage to the
dominant chamber it is zero or a fundamental weight. This
gives spread strictly below one for the \(27\) weights.
For the roots we use only
\[
                |\beta(X_i)|\le\sqrt{2}\,\|X\|<1 .
\]
We explain why these two bounds suffice.

Use \(K,K_0,A=K_0\cap G,n\) as in the proof of
Proposition~\ref{w37:centralpair-bound}. In particular \(A\)
is finite, \(K_0=Z(U)A\), \(n\in K\cap G\), \(n^3\in A\),
and \(a_i\in A\). Let \(f:K\to U\) be a strict comparison.
Since the only integral root value on \(X_i\) is zero, the
Lie centralizers of \(a_i\) and \(X_i\) coincide. Connectedness
of \(Z_G(a_i)\) therefore makes
\(X'_i=\operatorname{Ad}(g_i)X_i\) independent of the
conjugator carrying \(a_i\) to \(f(a_i)\).
As in Corollary~\ref{w37:order81-bound}, these infinitesimal
directions commute with \(f(A)\) and with each other. They
are cycled by \(f(n)\), so their sum is zero by ellipticity.

Choose one of the two minuscule representations of dimension
\(27\). In this representation the joint characters of \(A\)
are the same on the two sides by pointwise conjugacy. On
matching simultaneous eigenlines by their characters, the
triples of infinitesimal values agree exactly. Indeed their
difference is integral with sum zero, and the strict spread
inequality of Corollary~\ref{w37:order81-bound} would make
any nonzero difference strictly increase the squared norm.
The sum of these norms is preserved by individual conjugacy.

Put the commuting \(X'_i\) in a common Cartan. Their weight
values are real, so they lie in its real form spanned by
coroots. The linear map \(F\to\operatorname{span}_{\mathbf R}
\{X'_0,X'_1,X'_2\}\) sending each \(X_i\) to \(X'_i\)
is well defined by the zero sum. It preserves the trace
quadratic form by the matching just proved, hence is an
isometry since that form is a positive multiple of the
invariant form on the real Cartan. Every minuscule weight
has integral value on the image of each coroot of \(F\).
The \(27\) weights generate the weight lattice. Their
differences generate the root lattice as in
Proposition~\ref{w37:centralpair-bound}, and their common
class generates the quotient of order three. Thus the
images belong to the coroot lattice and have squared norm
two, so they are coroots. By the ordered pair calculation
we may align \(X'_i=X_i\) for all \(i\) by one conjugation.

\medskip\noindent\textbf{Counting the diagonal restrictions.}
Both \(A\) and \(f(A)\) now lie in \(M\). We may conjugate
\(f(A)\) into the original maximal torus of \(M\). Indeed the
cover
\[
          Z(M)^\circ\times\mathrm{SL}_3^2\longrightarrow M
\]
is injective on the derived product. The commutator of lifts
of commuting elements lies in both the covering kernel and
the derived product, so the lifts commute. Hence the finite
abelian preimage is simultaneously diagonalizable in each
factor. This conjugation fixes \(F\) pointwise.

The three \(A_2\)'s, with \(F\) first, give the maximal rank
subgroup \(\mathrm{SL}_3^3/\Delta\mu_3\) by the determinant
and evenness argument of Proposition~\ref{w37:centralpair-bound}.
We use the minuscule orbit described there, interchanging
the two dual representations if needed. To compare the
two maps of \(A\), let \(\pi\) be the covering map on their
common maximal torus and work on the finite group
\[
    \widetilde A_f=
    \{(a,t,t'):\ a\in A,\ \pi(t)=a,\ \pi(t')=f(a)\}.
\]
Write \(u_i,v_i,z_i\), \(0\le i\le2\), for the standard
weights evaluated on the three components of \(t\), and
use primes for \(t'\). These are characters written
additively. The \(27\) weights are the differences between
successive factors in cyclic order. The restrictions to
\(F\) of the first three standard weights and their negatives
are six distinct nonzero forms. The joint matching of
characters and infinitesimal values therefore gives, for
each \(i\), the multiset equalities
\[
 \{u'_i-v'_j\}_j=\{u_i-v_j\}_j,\qquad
 \{z'_j-u'_i\}_j=\{z_j-u_i\}_j .
\]
Put \(\delta_i=u'_i-u_i\). Both the \(v\) and the \(z\)
multisets are translated by \(\delta_i\) to their primed
counterparts. Summing the \(v\) characters gives
\(3\delta_i=0\) by determinant one. Subtract \(\delta_0\)
from every primed character. This changes the lifted map
only by a character into the diagonal kernel, so the map
to \(G\) is unchanged. We can now align the \(v,z\)
characters individually by permutations in the two special
linear factors of \(M\).

The remaining shifts of the \(u\) characters are
\(0,\epsilon,-\epsilon\) by determinant one, where
\(\epsilon=\delta_1-\delta_0\) preserves the \(v\) multiset
by translation. It descends to \(A\) since each covering
kernel acts by a common scalar on the three entries in the
first factor. To count the choices independently of \(f\),
pull back \(\epsilon\) to the fixed group
\(\pi^{-1}(A)\) of original lifts. The translation identity
holds there since \(\widetilde A_f\) surjects onto this
group. In particular \(v_0+\epsilon\) must be one of the
three \(v_j\). Each choice determines \(\epsilon\) on \(A\)
by surjectivity, and the shifts determine \(f|_A\) after
the indicated conjugations. Thus at most three restrictions
occur up to conjugacy.

\medskip\noindent\textbf{Extending a restriction.}
The whole centralizer of \(f(A)\) in \(G\) lies in \(M\)
since centralizing \(f(a_i)\) fixes \(X'_i=X_i\). In the
above cover of \(M\), the commutator argument identifies
this centralizer with the image of the central torus times
the simultaneous block centralizers in \(\mathrm{SL}_3^2\).
These are connected by the single determinant condition in
each factor. Its dimension is six by averaging the adjoint
character on \(A\). Indeed for the original \(A\) any
trivial root would yield a three-cycle of root spaces on
which \(n^3\in A\) acts trivially, giving a nonzero
\(K\)-invariant vector. Hence the centralizer of \(f(A)\)
is precisely the maximal torus.

The restriction to \(A\) determines \(f\) on \(K_0\), since
\(f\) fixes \(Z(U)\). Two possible images of \(n\) differ by an
element of the centralizing torus. The action of \(f(n)\)
on that torus has cube one and no fixed vector on its Lie
algebra by ellipticity. Thus one minus this action is an
isogeny, and torus conjugation aligns the two images without
moving \(f(A)\). The isogeny has kernel of order \(27\), since the
characteristic polynomial on rational cocharacters is
\((t^2+t+1)^3\). This kernel centralizes the compared map
and has order nine modulo \(Z(G)\). The sum \(R\) of
reciprocal projected centralizer orders therefore satisfies
\(0<R\le3/9\). The recovery identity in the proof of
Theorem~\ref{w37:order81-full} gives occurrence, again a
contradiction. This proves the minimum length assertion.

\medskip\noindent\textbf{The volume bound.}
Put \(b(x)=\max(1-2\|x\|^2,0)\). In any translate of
\((1-w)\Gamma\), let \(x_1,\ldots,x_k\) be the points
where \(b\) is positive. For \(k>0\) we have
\[
 k\sum_i\|x_i\|^2
   =\sum_{i<j}\|x_i-x_j\|^2+\Big\|\sum_i x_i\Big\|^2
   \ge k(k-1)/2 .
\]
Thus the sum of \(b\) on every translate is at most one.
Integrating over a fundamental domain, using
\(\det(1-w)=81\) and the volume \(\pi^4/24\) of the unit
ball in dimension eight, gives
\[
      \frac{81}{|H|}\ge\int_{\mathbf R^8}b(x)\,dx
          =\frac{\pi^4}{24}\int_0^1
              \left(\frac{1-t}{2}\right)^4\,dt
          =\frac{\pi^4}{1920}.
\]
Hence \(|H|\le 81\cdot1920/\pi^4<1597\), and
\(|J|=3|H|\) gives the second bound.
\end{proof}

\subsection{Necessary bounds on finite orders}\label{w37:orders-sub}

\begin{corollary}\label{w37:remaining-finite}
Under the hypotheses of Theorem~\ref{w37:order81-full}, a failure
of discrete occurrence for the pinned member with \(|C|>27\)
requires a finite image of order \(3m\), where
\[
  m=|H|\le1264,\qquad 3\nmid m .
\]
For each of the forty choices of external plane the image of
\(H\) in the perpendicular adjoint \(E_6\) is noncyclic.
In particular \(m\) is divisible by a square greater than one.
There are just \(83\) integers satisfying the numerical tests
below. They are candidate orders for \(H\) only.
\end{corollary}

\begin{proof}
Keep the notation of Corollary~\ref{w37:prime-three}.
For any of the forty insertions suppose that the projected
subgroup is cyclic. Then \(A\) is generated by \(Z(G)\) and a
single element \(a\). Conjugate a strict comparison to fix \(a\).
It already fixes the center and therefore fixes \(K_0\).
The centralizer of \(A\) in \(G\) is the centralizer of \(a\),
connected by simple connectedness. Its Lie algebra is the
Cartan by the root-cycle argument. Thus this centralizer is
\(S_G\). As before the isogeny \(1-w\) aligns \(n\), giving
a singleton strict fiber and at least nine symmetries modulo
the center. This gives occurrence. Consequently even \(H\)
itself must be noncyclic, ruling out squarefree order since
\(H\) is abelian.

The lattice \((1-w)\Gamma\) has minimum distance at least one
by Proposition~\ref{w37:small-norm}. By Viazovska's sphere packing theorem
\cite{w37:Viazovska}, its packing by balls of radius \(1/2\)
has density at most that of the \(E_8\) lattice rescaled to
minimum distance one. That rescaling multiplies covolume
by \((1/\sqrt{2})^8=1/16\). Comparing volumes per ball gives
\[
              81/m\ge1/16,\qquad m\le1296 .
\]

For a lower bound, no root can vanish on \(H\). Otherwise
a lift of \(w\) in \(J\) would permute three root spaces on which
its cube acts trivially, giving a nonzero \(J\)-invariant vector.
On the chain of type \(A_7\) the empty sum and the seven initial
sums of the simple roots therefore give eight distinct characters
of \(H\). Indeed the difference of any two is a root.
Thus \(m\ge8\).

Finally \(w\) has no nonidentity fixed point on \(H\), since
\(H\cap P=1\). On each primary subgroup all nonidentity orbits
therefore have size three. Each prime \(l\equiv2\pmod3\) must
occur to an even exponent in \(m\).
For clarity we give the short integer calculation. Start with
each \(8\le d\le1296\) prime to three. For \(j=2,\ldots,d\)
divide the running remainder, initially \(d\), by \(j\) as
long as possible and record the number of divisions \(e_j\).
Only prime indices can have \(e_j>0\). Keep \(d\) exactly when
\(\max_j e_j\ge2\) and every \(e_j\) with \(j\equiv2\pmod3\)
is even. The counts in the four successive intervals
\(324i<d\le324(i+1)\), \(0\le i<4\), are
\(24,21,20,18\). The last four retained values are
\(1225,1228,1252,1264\). This proves the bound.
\end{proof}

\clearpage
\subsection{Reconstruction from the minuscule weights}
\label{w37:minuscule-reconstruction}

We now eliminate the toral exception without examining the
\(83\) candidate orders one by one. We shall count coincidences
among the characters of the diagonal group, first in one
\(E_6\) and then over the forty choices of external plane.

\begin{theorem}\label{w37:order27-final}
Under the hypotheses of Theorem~\ref{w37:order81-full}, if the
pinned member fails to occur discretely, then
\[
          |C|\in\{1,2,3,4,6,8,9,12,18,27\}.
\]
\end{theorem}

\begin{proof}
Suppose otherwise. By Theorem~\ref{w37:order81-full} and
Corollaries~\ref{w37:order81-infinite} and~\ref{w37:prime-three},
we are in the toral case of order \(81\), with \(H=J\cap S\)
finite of order prime to three. No root vanishes on \(H\).
Indeed a representative of \(w\) in \(J\) would cycle three
root spaces on which its cube acts trivially, giving a
\(J\)-invariant vector. We use the invariant form with roots of
squared norm two and identify the \(E_8\) character and
cocharacter lattices with \(\Lambda\).

\medskip\noindent\textbf{Normalizing the cyclic action.}
Fix any of the forty external planes in the proof of
Proposition~\ref{w37:centralpair-bound}. Use a generator of its
center line as the insertion and keep the notation
\(G,S_G,K,K_0,A,n,f\) of that proof. We have
\[
       A=Z(G)\times A',\qquad K_0=Z(U)A,
\]
where \(A'\) is the subgroup of order prime to three, mapping
isomorphically onto the adjoint projection of \(H\). Write
\(\tau\) for the action on characters induced by \(w\), as in
that proposition. On \(\widehat{A'}\) it satisfies
\(1+\tau+\tau^2=0\), so it fixes only zero.

As in the comparison there, the connected centralizer of
\(f(A)\) in \(G\) is a maximal torus. After conjugation it is
\(S_G\), containing \(f(A)\). The element \(f(n)\) normalizes
this torus and induces a Weyl element of order three without
fixed vectors on its real Cartan, by ellipticity and \(n^3\in A\).
All such Weyl elements in type \(E_6\) are conjugate. Indeed a
root and its translate have inner product \(-1\). Ordered root
pairs with this inner product are conjugate, and the perpendicular
roots form \(A_2+A_2\). For clarity, the highest root is
\(\omega_2\) in Bourbaki numbering. Its perpendicular \(A_5\)
acts transitively on the twenty roots pairing to \(-1\) with it,
since \(-\alpha_2\) has orbit of size
\(6!/(3!)^2=20\) there. The roots of this \(A_5\) perpendicular
also to \(\alpha_2\) give the two \(A_2\)'s. Once the first pair
has been aligned, the remaining components are preserved separately
by order three, and each action is a three-cycle. Reflections
in the two components align their orientations independently.

We may therefore arrange that \(f(n)=n\), using finally the
isogeny \(1-w\) on \(S_G\). For the same reason every Weyl
element commuting with \(w\) has a representative commuting
with \(n\). We count the possible equivariant maps
\[
   d:X^*(S_G)\longrightarrow\widehat{A'},\qquad
   d(\lambda)(a)=\lambda(f(a))
\]
up to this Weyl centralizer. Each map determines \(f\), since
\(f\) fixes the center and \(K\) is generated by \(K_0,n\).
No root maps to zero, by the Cartan centralizer and the trivial
action of roots on \(Z(G)\). Pointwise conjugacy and character
independence preserve the multiset of the \(27\) minuscule
weight values. Every comparison has at least nine symmetries
modulo the center, since \(S_G^w\) has order \(3^3\) and meets
\(Z(U)\) in \(Z(G)\) of order three. Thus at most six classes
for even one insertion would give \(0<R\le6/9<1\), and hence
occurrence by the recovery argument of
Theorem~\ref{w37:order81-full}.

\medskip\noindent\textbf{Two distinguished weights.}
Use the three \(A_2\)'s just obtained and the coordinates of
Proposition~\ref{w37:centralpair-bound}. The \(27\) weights
form nine \(\tau\)-orbits represented by
\[
       X_j=u-\tau^jv,\qquad Y_j=v-\tau^jz,\qquad
       Z_j=z-\tau^ju,\qquad j\in\mathbf Z/3.
\]
Call two distinct weights adjacent if their difference is
a root. Their inner product is then \(1/3\), and otherwise
it is \(-2/3\), directly from these coordinates. In the
second case the negative of their sum is a third weight,
since it has squared norm \(4/3\) and the same class modulo
the root lattice. Each orbit sums to zero, so it consists
of mutually nonadjacent weights. Between two different orbits,
each weight of one is nonadjacent to exactly one weight of the
other, by summing inner products. The third weight completing
such a pair to sum zero belongs to a third orbit, since two
weights from one orbit already determine its third member.

We claim that the Weyl centralizer of \(\tau\) is transitive
on ordered nonadjacent pairs from different orbits. Independent
cyclic rotations of the three factors and cyclic permutation of
the factors give transitivity on orbits. The signed interchange
\((u,v,z)\mapsto(-v,-u,-z)\) also belongs to the Weyl
centralizer. Indeed these transformations preserve the roots
and the displayed minuscule class, whereas the nonidentity
diagram symmetry interchanges the two classes. To verify root
preservation, the roots outside the three components are
\[
          \pm(\tau^i u+\tau^j v+\tau^k z),
          \qquad i,j,k\in\mathbf Z/3,
\]
by the equal center exponents in the root lattice.
Fix \(X_0\). The signed interchange exchanges the orbits of
\(X_1,X_2\) and interchanges the \(Y,Z\) sectors. Rotation of
the third factor is transitive on the three orbits in each of
these two sectors. Put
\[
                 \rho=u+v+z,\qquad b=s_\rho s_{\tau\rho}.
\]
This order-three rotation commutes with \(\tau\), since it
rotates the invariant plane of \(\rho,\tau\rho\) and is the
identity on its perpendicular. It fixes \(X_0,Y_0\) and sends
\(X_1\) to \(\tau z-\tau^2u\). This proves transitivity of
the stabilizer of \(X_0\) on the other eight orbits. Using
\(\tau\) itself to choose the first weight and uniqueness of
the nonadjacent partner proves the claim.

Suppose we can arrange \(d(X_0)=x,\ d(Y_0)=y\) with the
\emph{same} prescribed values for every comparison. Then
\(d(Z_0)=-x-y\), so the three orbits account for nine
entries with multiplicity in the common multiset.
There are at most eighteen remaining values for \(d(X_1)\).
These data determine the map since \(X_0,Y_0,X_1\) generate
over \(\mathbf Z[\tau]\), as proved in
Proposition~\ref{w37:centralpair-bound}. Moreover \(\langle b\rangle\)
acts freely on the normalized maps. Invariance would equate the
three values on \(\rho,\tau\rho,\tau^2\rho\), whose sum is
zero, forcing the root value \(d(\rho)\) to vanish. Thus we
would have at most \(18/3=6\) classes.

In particular no nonzero value occurs twice. Otherwise two
weights giving that value are nonadjacent by nonvanishing on
roots, and belong to different orbits since \(\tau\) fixes no
nonzero character. They give the required normalization with
\(x=y\). Nor can zero occur. An entire orbit would give zero.
Choose any fixed nonzero value \(y\) in the multiset, which
exists by root nonvanishing and generation. Its weight is
nonadjacent to a weight of the zero orbit, giving the
normalization with \(x=0\). We conclude that for each
insertion the \(27\) values are distinct and nonzero.

\medskip\noindent\textbf{The annihilator.}
Write \(L_H\subset\Lambda\) for the characters vanishing on \(H\).
For roots and root-lattice vectors in a perpendicular \(E_6\),
vanishing on \(H\) is equivalent to vanishing on \(A'\) for the
original comparison, since such characters factor through the
adjoint projection.

We claim \(L_H\) contains no vector of squared norm four.
First, every such vector of the \(E_6\) root lattice is a
difference of nonadjacent minuscule weights. Each weight has
ten nonadjacent partners, two in its own orbit and one in each
other orbit. All \(270\) ordered differences are distinct,
since the two weights are recovered as the unique ones pairing
to \(2\) and \(-2\) with the difference. There are exactly
\(270\) vectors to account for. In the three \(A_2\) factors,
zero center exponents give two roots and a zero, hence
\(3\cdot6^2=108\) possibilities. For a common nonzero exponent
the component squared norms must be \(8/3,2/3,2/3\) in some
order, giving \(2\cdot3\cdot3^3=162\) possibilities. Indeed in
one nonzero class the norms are \(2/3\) modulo two, and the
first two shells are the three standard weights and their
negative doubles, or the negatives of these, by the
\(A_2\) coordinates.

Let \(\lambda\in L_H\) have squared norm four. In the usual
\(E_8\) coordinates a Weyl transformation carries it to \(2e_1\).
Besides a signed double coordinate the possibilities are four
signed units or one signed \(3/2\) and seven signed halves. A
half-root pairing to one with the four units takes that case
to the last. In the last case put \(3/2\) first by a signed
permutation with an even number of sign changes. The difference
from \(2e_1\) is a root, and its reflection suffices. In these
coordinates \(w\lambda\) pairs to \(-2\) with \(\lambda\), so
has first coordinate \(-1\) and three other signed units.
There are roots on the four unused coordinates perpendicular
to both vectors. The joint perpendicular is \(w\)-stable, so
one of our forty external planes lies in it. Hence \(\lambda\)
belongs to the perpendicular \(E_6\) root lattice, which is
primitive since its determinant is three. Its expression as
a difference contradicts the distinct values just proved.

\medskip\noindent\textbf{Extra triples.}
Return to one insertion, using the original restriction map.
The common multiset now consists of nine disjoint orbits of
size three. For each unordered pair of these orbits choose
representatives \(x,y\). Count the indices \(j\in\mathbf Z/3\)
for which
\[
                         -x-\tau^j y
\]
occurs in an orbit distinct from both. At least one works,
from the unique nonadjacent partner of the weight giving \(x\)
in the orbit giving \(y\). If just one works then every
comparison has this same nonadjacent pair of values
\(x,\tau^j y\), giving the forbidden normalization. Therefore
at least one further index works for each pair of orbits.

Such an extra index gives three weights in distinct orbits
whose values sum to zero, with the first two weights adjacent.
All three pairs must be adjacent. Otherwise the nonadjacent
pair would complete to a weight with the required third value,
unique by distinctness, and the three weights would sum to
zero, contradicting adjacency. The sum of the three adjacent
weights belongs to the \(E_6\) root lattice, has squared norm
six and lies in \(L_H\). It determines the unordered triple,
since its pairing with each member is two and with every
other weight at most one. Each of the \(\binom92=36\)
orbit pairs thus contributes at least three distinct unordered
pairs of actual weights by simultaneous rotation. No pair is
counted across two different orbit pairs, and a triple has only
three pairs. Hence each insertion gives at least \(36\) distinct
vectors of squared norm six in \(L_H\).

\medskip\noindent\textbf{Counting across insertions.}
Among the \(240\) ambient roots, at most two give any one
character of \(H\). Indeed distinct roots with the same value
have negative inner product, by the exclusion of squared norms
two and four from \(L_H\). Three such roots would sum to zero
by taking the squared norm. Their common character would then
be killed by three, which is impossible. Thus there are at
most \(240\) ordered pairs of distinct roots with equal values.

Every vector \(\lambda\in\Lambda\) of squared norm six is a
difference \(\beta-\gamma\) of roots. It suffices to find a
root \(\beta\) pairing to three with \(\lambda\), for then
\(\gamma=\beta-\lambda\) has squared norm two. With signs
suppressed, the nonzero coordinates of \(\lambda\) are six
units, or \(2,1,1\), or two \(3/2\)'s and six halves. In the
first case use a half-root matching the six signs and choose
the other signs for parity. In the other cases use a root on
the two largest coordinates. Each such vector in \(L_H\)
therefore uses at least two distinct ordered pairs,
\((\beta,\gamma)\) and \((-\gamma,-\beta)\). This leaves at
most \(120\) vectors.

For any one of them the external plane of a contributing
insertion must be perpendicular to both \(\lambda,w\lambda\).
The roots in this joint perpendicular have rank at most six.
They cannot form \(E_6\). Otherwise its root lattice would
be primitive of determinant three in the unimodular lattice
\(\Lambda\), so its orthogonal complement would be even of
rank two and determinant three, hence \(A_2\). Indeed a
reduced binary Gram matrix has diagonal \(2a,2c\) and
off-diagonal \(b\), with \(|b|\le a\le c\), forcing
\(a=c=1,\ |b|=1\). On this \(A_2\) the action of \(w\)
is a three-cycle. Its six vectors of squared norm six are
exactly \((1-w)\beta\) for the six roots \(\beta\) there.
Since \(1-\tau\) is invertible on \(\widehat H\), vanishing
of \(\lambda\) would force vanishing of a root.

Thus the joint perpendicular contains at most \(60\) roots,
by the simply laced classification in rank at most six.
There are at most ten contributing planes, each using six
disjoint roots. Counting incidences of vectors and insertions
now gives
\[
                         1440=40\cdot36\le 120\cdot10=1200,
\]
a contradiction.
\end{proof}

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1pt,y=1pt,font=\small]
 \foreach \x/\n in {0/0,80/480,160/960,200/1200,240/1440}{
   \draw[KMrule,line width=.32pt] (\x,0)--(\x,64);
   \node[below,text=KMslate,font=\footnotesize] at (\x,-2) {\(\n\)};}
 \node[anchor=east,text=KMnavy] at (-9,48) {Required};
 \node[anchor=east,text=KMnavy] at (-9,18) {Available};
 \draw[KMteal,line width=1.25pt] (0,48)--(240,48);
 \fill[KMteal] (240,48) circle(2.9pt);
 \draw[KMrust,line width=1.25pt,dash pattern=on 4pt off 2pt] (0,18)--(200,18);
 \fill[KMrust] (197.4,15.4) rectangle (202.6,20.6);
 \draw[KMslate,line width=.4pt] (0,0)--(240,0);
 \node[anchor=west,text=KMteal] at (251,48) {\(40\cdot36\)};
 \node[anchor=west,text=KMrust] at (251,18) {\(120\cdot10\)};
\end{tikzpicture}
\caption{Two counts of the same incidences. A failure would require
at least \(36\) vectors for each of \(40\) planes. At most \(120\)
vectors are available and each can serve at most ten planes.}
\label{w37:incidence-count}
\end{figure}

The order test concerns one position. It leaves the count of
labeled Levi subsets unchanged. For a single group element we
can ask a different question. How much of its spectrum can we
recover if we choose which powers to observe?

\clearpage
\section{Choosing power traces in the adjoint representation}
\label{w37:trace3p}

We now work in a compact form of
\(D=E_8\). Write \(D[n]\) for the elements of this form killed by
\(n\). How many exact values
\(P_k(x)=\operatorname{tr}\operatorname{Ad}(x^k)\), \(k\ge1\),
do we need to recover the eigenvalues of \(\operatorname{Ad}(x)\)
with multiplicities? The distinction between a prescribed list and a
choice made after the first observation is already visible at order
dividing \(57\). We take the input traces in the cyclotomic field with its specified embedding.

\begin{theorem}\label{w37:trace3p-thm}
Let \(p\ge5\) be a known prime. On \(D[3p]\) put
\(B=\{7,13,19\}\). If we restrict the domain to elements of
\emph{exact} order \(3p\), put \(B=\{7\}\) instead.
A prescribed set of exponents suffices precisely when their greatest
common divisors with \(3p\) include \(1,3\), and also \(p\) if
\(p\in B\). The shortest initial segment therefore has length \(p\)
for \(p\in B\) and length three otherwise.
With adaptive choice the minimum worst-case number is always two.
\end{theorem}

\begin{proof}
Put \(\eta=\exp(2\pi i/p)\) and \(\omega=\exp(2\pi i/3)\).
Use the simple-root numbering with edges
\(13,24,34,45,56,67,78\). Write \([Z,C]\) for the torus element
whose simple-root values are \(\eta^{Z_i}\omega^{C_i}\).
For the multiplicity vector at the \(3p\)-th roots of unity we
count the eight zero weights and the residues
\[
             3r\cdot Z+p r\cdot C\pmod{3p}
\]
for all 240 roots \(r\) in simple-root coordinates. Each observation
gives the Fourier coefficients in its entire gcd class by cyclotomic
Galois conjugacy. The total dimension is 248, so the three classes
\(1,3,p\) suffice by Fourier inversion.

\medskip\noindent\textbf{The two necessary classes.}
For class 1 compare
\(\alpha_1^\vee(\eta\omega)\) with
\(\alpha_1^\vee(\eta)\alpha_4^\vee(\omega)\).
Both have exact order \(3p\). Their cubes agree and their \(p\)-th
powers are conjugate. The fixed dimensions are 134 and 68,
respectively, by counting the roots perpendicular to \(\alpha_1\)
and those perpendicular to both orthogonal roots. Indeed all root
pairings have absolute value at most two.

For class 3 take the two elements with labels
\[
 (Z,C)=(00000010,22222220),\qquad
 (W,E)=(01100000,22122222),
\]
where each digit denotes one coordinate. Both have exact order \(3p\).
Count the roots by the pair \((r\cdot Z,r\cdot C\bmod 3)\), keeping
the first coordinate integral, and subtract the analogous counts
for \(W,E\). For each second coordinate the difference at \(j\)
is \(L_{|j|}\), where
\[
 (L_0,\ldots,L_7)=(14,12,-1,-6,-5,-4,-1,-2)
\]
and all further entries are zero. Thus the trace difference equals
\((1+\omega^k+\omega^{2k})F(\eta^k)\), with
\(F(X)=\sum_{j=-7}^7 L_{|j|}X^j\). Multiplication gives
\[
 \begin{aligned}
 X^7F(X)={}&-(X^2-1)^2(X^2+X+1)^2(2X^2+X+2)\\
           &\quad{}\cdot(X^4-2X^3+4X^2-2X+1).
 \end{aligned}
\]
For a primitive \(p\)-th root, \(X+X^{-1}\) cannot equal
\(-1/2\), since it is an algebraic integer. The last factor divided
by \(X^2\) is \((X+X^{-1}-1)^2+1>0\). Thus precisely class 3
distinguishes this pair. These examples also rule out a single
adaptive observation.

\medskip\noindent\textbf{The exceptional primes.}
If \(P_1,P_3\) agree, the only possible nonzero Fourier modes of the
difference are \(p,2p\). By inversion symmetry and zero total mass,
the difference repeats a block \((-2d,d,d)\) exactly \(p\) times,
with \(d\) integral. The fixed dimensions at the \(p\)-th powers
then differ by \(-2pd\).

For denominator \(n\) the closed affine Weyl alcove gives the labels
\[
 a\in\mathbb Z_{\ge0}^{8},\qquad
            (2,3,4,6,5,4,3,2)\cdot a\le n.
\]
Indeed the roots give integral torus coordinates in type \(E_8\)
and the translation lattice is the coroot lattice. At denominator
three the five labels are zero and the unit vectors at nodes
\(1,2,7,8\). Counting roots gives fixed dimensions
\(248,92,80,86,134\), respectively. The only unordered pairs
differing by a nonzero multiple of \(2p\) are
\[
\begin{array}{c|c}
 p&\text{dimensions}\\ \hline
 7 &(80,248),\ (92,134)\\
 13&(92,248)\\
 19&(134,248).
\end{array}
\]
Dimension 248 is impossible for an element of exact order \(3p\).
The following witnesses compare \([Z,C]\) with \([Z,E]\).
The last column gives one block of the difference obtained by
the same root count.
\[
 \begin{array}{c|ccc|r}
 p&Z&C&E&\text{block}\\ \hline
 7 &00001001&00110110&00000000&(-24,12,12)\\
 7 &00000011&12221020&21121200&(-6,3,3)\\
 13&11001001&01110112&00000000&(-12,6,6)\\
 19&11100111&02222000&00000000&(-6,3,3)
 \end{array}
\]
In the last row the orders are 57 and 19. The first eighteen traces
agree and the nineteenth differs by \(-171\).
This proves the assertions for prescribed exponents.

\medskip\noindent\textbf{Choosing the second trace.}
Write \(x=zc\) with \(z^p=c^3=1\) and commuting factors.
Let \(M_{je}\) be the multiplicity at \(\eta^j\omega^e\) and
\(h_j=\sum_e M_{je}\) the multiplicity at \(\eta^j\) for \(z\).
From \(P_1\) we know the coefficients
\(\sum_e M_{je}\omega^e\) up to a common additive constant,
since \(\Phi_p\) is irreducible over \(\mathbb Q(\omega)\)
by the degree of the cyclotomic field of conductor \(3p\).
Set the last coefficient to zero by subtracting it from all the
others. These differences belong to \(\mathbb Z[\omega]\).
Reduce modulo \(1-\omega\) and restore the unique common offset
giving total 248 modulo three, possible since \(3\nmid p\).
This gives \(h\bmod 3\).

If \(p\notin B\), ask for \(P_3\). Otherwise, when \(h\bmod 3\)
specifies a unique \(p\)-spectrum, \(P_3\) is already determined
and we ask for \(P_p\). In all other cases ask for \(P_3\).
It suffices to verify that every ambiguity after \(P_1,P_3\)
has a unique \(p\)-spectrum in its residue class modulo three.
Here is the finite calculation in detail.

\medskip\noindent\textbf{The finite verification.}
Generate all roots by closing the simple roots and their negatives
under simple reflection. On a coefficient vector \(r\), reflection
at \(i\) subtracts \((2r_i-\sum_{j\sim i}r_j)\) from entry \(i\).
For each of the three primes enumerate the alcove vectors \(Z\) by
successively choosing each coordinate from zero to the remaining
budget divided by its mark, rounded down. Count \(h\) from
\(r\cdot Z\bmod p\), adding eight zeros. The numbers of labels
and of distinct histograms agree in each case. Since \(P_3\)
determines this histogram by Galois conjugacy and inversion of
cubing on the \(p\)-th roots, two elements in a possible ambiguity
can therefore be compared at the same \(Z\). Indeed we put each
whole element in the torus before moving its \(p\)-part to the alcove.

\clearpage
\noindent For each fixed dimension in the preceding list generate the orbit
of its label \(C\) modulo three by subtracting \(C_i\) times row
\(i\) of the Cartan matrix, until no new vector occurs. For dimensions
\(92,80,86,134\) the orbit sizes are \(2160,1920,2240,240\),
respectively. Together with zero these disjoint sets exhaust \(3^8\)
labels. At each \(Z\) compute
\[
 B_C(j)=\#\{r:r\cdot Z\equiv j\bmod p,\quad
                  r\cdot C\equiv1\bmod 3\}.
\]
The other nontrivial packet is \(B_C(-j)\), and the remaining one
follows from \(h\). Therefore a dimension pair in the list is
possible exactly when the two sets of vectors
\((B_C(j)-B_C(0))_{j=1}^{p-1}\), one set per orbit, intersect.
Keep both signs in the orbit. For the zero label the vector is zero.

The following are the counts of all labels, of distinct histograms,
and of labels retained by this intersection test for at least one
dimension pair. The final column counts retained labels whose
histogram has a second match modulo three among \emph{all} labels.
\[
\begin{array}{c|rrrr}
 p&\text{labels}&\text{histograms}&\text{retained}&\text{second match}\\ \hline
 7&39&39&5&0\\
 13&364&364&1&0\\
 19&1976&1976&1&0
\end{array}
\]
Thus the adaptive choice succeeds. All arithmetic is over integers
or an explicitly given cyclotomic field. To recover a spectrum from
a separating list we may simply enumerate the finite alcove at
denominator \(3p\) and compare the indicated traces.
\end{proof}

\medskip\noindent\textbf{The choice at order \(57\).}
At \(p=19\) the sole retained label is \(11100111\), with histogram
\((14,13,\ldots,13)\). Thus the only possible first trace in an
ambiguous pair is 1. Conversely, if \(P_1=1\), the reduction above
gives \(h\equiv(2,1,\ldots,1)\bmod 3\), which singles out this
histogram. We can therefore ask for \(P_{19}\) when \(P_1=1\)
and for \(P_3\) otherwise.

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1pt,y=1pt,font=\small,>=Stealth]
 \node[text=KMnavy] at (0,75) {Read \(P_1\)};
 \draw[KMteal,->,line width=.85pt] (0,65)--(-100,65)--(-100,33);
 \draw[KMrust,->,line width=.85pt,dash pattern=on 4pt off 2pt] (0,65)--(100,65)--(100,33);
 \node[right,text=KMteal] at (-96,48) {\(P_1=1\)};
 \node[left,text=KMrust] at (96,48) {\(P_1\ne1\)};
 \node[font=\bfseries\small,text=KMteal] at (-100,23) {Read \(P_{19}\)};
 \node[font=\bfseries\small,text=KMrust] at (100,23) {Read \(P_3\)};
 \node at (-100,5) {The cube spectrum is known.};
 \node at (100,5) {The two traces now suffice.};
\end{tikzpicture}
\caption{The second observation when \(x^{57}=1\).
The first observation is an exact cyclotomic value.
Both branches recover the adjoint eigenvalues with multiplicity.}
\label{w37:second-observation}
\end{figure}

\KMfinish

%% file: src/chapters38-42.tex
\KMstart{38}
\def\KMchap{38}\def\KMguide{kmpart9}\def\KMpart{IX}\def\KMrunning{Reciprocal cuts and joint moments}\def\KMbridge{In Part~VIII we assumed a correspondence for general linear groups. We now fix one local field and compare the factors on its two sides. When the levels straddle a reciprocal integer we use a determinant formula. At the endpoint we study joint moments of the normalized factors.}
\def\chaptername{Chapter 38\space\textperiodcentered\space\S}
\KMarticle
\KMreset{corollary}
\KMreset{definition}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{remark}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother


\colorlet{sea}{KMteal}
\colorlet{rust}{KMrust}
\definecolor{guide}{gray}{0.2039}
\tikzset{plate/.style={font=\small,line cap=round,line join=round,>=Stealth,
    every node/.style={inner sep=2pt},line width=.65pt}}

\definecolor{ink}{gray}{0}

\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdfauthor={Komorebi P.},pdfdisplaydoctitle=true,pdftitle={Reciprocal cuts and joint moments of local factors in the local Langlands correspondence for general linear groups}}
\allowdisplaybreaks[2]
\setlength{\emergencystretch}{2em}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\F}{\mathbf F}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Sw}{\operatorname{Sw}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\ind}{\operatorname{Ind}}
\newcommand{\eps}{\varepsilon}
\newcommand{\FT}{\mathcal F}
\newcommand{\one}{\mathbf 1}
\newcommand{\pp}{\mathfrak p}
\newcommand{\OO}{\mathcal O}
\newcommand{\ph}{\operatorname{ph}}
\newcommand{\Fr}{\mathrm{Fr}}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother
\makeatletter
\@ifundefined{color@ink}{}{\colorlet{ink}{black}}%

\ifdefined\hypersetup\hypersetup{hidelinks,colorlinks=false,linkcolor=black,citecolor=black,urlcolor=black}\fi

\makeatother

\KMbegin

\hypertarget{work38}{}\label{work38}\pdfbookmark[1]{38. Reciprocal cuts and joint moments of local factors in the local Langlands correspondence for general linear groups}{workmark38}

\title[Reciprocal cuts and joint moments]{Reciprocal cuts and joint moments of local factors\\ in the local Langlands correspondence\\ for general linear groups}
\author{Komorebi P.}
\date{December 30, 2026}
\maketitle
\begin{abstract}
We study the simultaneous comparison of Artin and Rankin--Selberg
factors over nonarchimedean local fields. When the levels straddle
a reciprocal integer, we obtain a determinant formula. At the
endpoint, we compute joint moments of the normalized factors in
rank $hw+1$ and Swan conductor $w$. Over the residue field $\F_2$,
a reverse calculation in rank $hw-1$ gives a second conditional
induction step. For test ranks $r\ge6$ and levels $1<y\le2$,
we show that regular probes through degree $\lfloor r/2\rfloor$
determine the normalized response in every degree.

For the same residue field, in rank eight and Swan conductor
eight we construct partners for $9033$ nonscalar and $102$
scalar inertial families under specified local inputs. Each
partner works for all tests of ranks one through four, without
a conductor bound. Assuming four earlier comparisons at lower
Swan conductors, we obtain a bijection on all $9324$ families.

\end{abstract}
\setcounter{tocdepth}{1}
\tableofcontents

\KMturn
\section{The comparison problem}

Let $F$ be a nonarchimedean local field with residue field $k$ of order $q$, uniformizer $t$ and additive character $\psi$ of conductor ideal $\pp_F$. We use geometric reciprocity and ordinary pairs. Rows are either irreducible complex Weil representations with finite inertia or supercuspidal representations of $\GL_n(F)$. A row of rank $n$ and Swan conductor $w$ has level $w/n$. For a character the Swan conductor is $\max(0,a-1)$, with $a$ its ordinary conductor. Write $\omega_X$ for the determinant or central character of $X$. The symbols $\times$ and $\gamma$ denote tensor product and the Artin factor, or the ordinary Rankin--Selberg pair and its factor. For the local integrals and their functional equation, see Jacquet, Piatetskii-Shapiro, and Shalika~\cite[\S2]{w38:JPSS1983}. For rows $X,Y$ of ranks $n,r$ and levels $b<y$, respectively, set
\begin{equation}\label{w38:eq:ratio}
 R(X,Y)=\frac{\gamma(z,X\times Y,\psi)}
 {\gamma(z,Y,\psi)^{n-1}\gamma(z,Y\omega_X,\psi)} .
\end{equation}
All Euler factors in this ratio are one. The pair Swan conductor is $nry$. On the split side this is the unequal-level case of \cite[\S2.2, Proposition~\textup{(1)}]{w38:BHbounds2016}. The proof there uses the correspondence. Since the level of $\omega_X$ is at most $b$, the conductor exponents cancel. The determinant law removes the additive character. We can compute the ratio with unitary representatives at $z=1/2$. We write $W$ for the phase there.

The complex correspondence is known. The question here is whether local calculations, allowing the geometry of curves over finite fields, can produce the simultaneous comparison without global automorphic existence. The comparison requires a single partner for each row, valid for every test. For instance, two signs can each have mean zero while their product is identically $1$ or identically $-1$. Joint moments distinguish the two cases. This is why we keep track of the factors on the \emph{same} row.

\begin{theorem}[Reciprocal cuts]\label{w38:thm:cut}
On either side, using the inputs below, $R(X,Y)=1$ if
\[
                    2b<y\qquad\text{or}\qquad b<1/h<y
                 \quad(h\in\mathbf Z_{\ge1}).
\]
There is no rank inequality in this assertion.
\end{theorem}

\begin{theorem}[An endpoint moment]\label{w38:thm:moment}
Let $n=hw+1$, with $h,w\ge1$. Fix a tame central restriction on units. Sum over inertial classes of rank $n$ and Swan $w$ with this restriction. For test rows $Y_j$ of level $1/h$ let $f_j$ be the polynomials with constant term one defined in Section~\ref{w38:sec:boundary}. Put
\[
 G_w=(1+Tk[[T]])/(1+T^{w+1}k[[T]]),\quad
 L_w=1+T^w k\subset G_w,\qquad g=\prod_j f_j^{a_j}.
\]
For arbitrary integers $a_j$ the value on each side is
\begin{equation}\label{w38:eq:moment}
 \sum_{[X]}\prod_j R(X,Y_j)^{a_j}
        =q^w\one_{g=1}-q^{w-1}\one_{g\in L_w}.
\end{equation}
Here inertial classes are orbits under unramified twisting. The two lists of test polynomials are defined independently.
\end{theorem}

For $b>0$ put $u=1/b$ and $v=1/y$. In Figure~\ref{w38:fig:cuts}
we can read off the strict cut by looking for an integer strictly
between $v$ and $u$. The forward endpoint lies on a horizontal step.
\begin{figure}[htbp]\hypertarget{w38:figure.1}{}
\centering
\begin{tikzpicture}[plate,x=52pt,y=32pt]
\fill[sea!14] (1,0)--(1,1)--(2,1)--(2,2)--(3,2)--(3,3)--(4,3)--(4,0)--cycle;
\fill[ink!9] (0,0)--(1,.5)--(1,0)--cycle;
\foreach \i in {1,...,4}{
 \draw[guide!30,thin] (\i,0)--(\i,\i)--(0,\i);
 \node[below] at (\i,-.02) {$\i$};
 \node[left] at (0,\i) {$\i$};
}
\draw[guide,line width=.8pt] (0,0)--(4,4) node[pos=.41,above left] {$v=u$};
\draw[sea,line width=1.05pt] (1,0)--(1,1)--(2,1)--(2,2)--(3,2)--(3,3)--(4,3);
\draw[ink,densely dashed,line width=.9pt] (0,0)--(4,2);
\draw[->] (0,0)--(4.25,0) node[right] {$u$};
\draw[->] (0,0)--(0,4.33) node[above] {$v$};
\node[below left] at (0,0) {$0$};
\draw[rust,thin] (2.5,0)--(2.5,2);
\fill[ink] (2.5,1.6) circle (2.3pt) node[left=3pt] {$A$};
\draw[rust,fill=white,line width=1.1pt] (2.5,2) circle (2.5pt) node[above=3pt] {$B$};
\begin{scope}[shift={(4.8,0)},x=1pt,y=1pt]
\node[anchor=west,text=ink] at (0,121) {$b=2/5\quad (n=5,\ w=2)$};
\draw[guide!55] (0,109)--(145,109);
\fill[ink] (5,92) circle (2.3pt);
\node[right] at (15,92) {$A\quad y=5/8$};
\node[right] at (15,74) {$8/5<2<5/2$};
\draw[rust,fill=white,line width=1.1pt] (5,50) circle (2.5pt);
\node[right] at (15,50) {$B\quad y=1/2$};
\node[right] at (15,32) {$2=v<5/2$};
\draw[ink,densely dashed,line width=.9pt] (0,6)--(17,6);
\node[right] at (21,6) {$v=u/2$};
\end{scope}
\end{tikzpicture}
\caption{The reciprocal cut and its boundary. The shaded staircase is
the union of $v<h<u$ over positive integers $h$, with the steps
excluded. Below the dashed line $2b<y$ also suffices. At $u=5/2$
the point $A$ admits $h=2$, whereas $B$ is the endpoint of
Theorem~\ref{w38:thm:moment} with $h=w=2$.}\label{w38:fig:cuts}
\end{figure}

\begin{theorem}[Binary induction steps]\label{w38:thm:rows}
Suppose $k=\F_2$. Let $h\ge2$. Take either $n=hw+1$ with $w\ge1$, or $n=hw-1$ with $w\ge2$. Suppose through rank $\lfloor n/2\rfloor$ there are bijections preserving rank, Swan conductor, determinant as center, standard factors, unramified twists and ordinary pair factors against all tests of at most half rank. Then the same requirements for the new rank-$n$, Swan-$w$ rows against these lower tests can be met. There is no test conductor bound.
\end{theorem}

For $h=1$ we also give the plus family under the additional lower hypothesis on regular level-one digits in Section~\ref{w38:sec:assembly}. For example, the earlier proposed lower construction through seven \cite{w38:Seven} then supplies the indicated rows through rank fifteen. This application inherits that draft's verification obligations.

\subsection*{Equal levels}
The mixed identity in Corollary~\ref{w38:cor:larger} removes a strict
sum restriction on the residual breaks. Theorem~\ref{w38:thm:mult}
extends a fixed wild orbit by interpolation. Theorem~\ref{w38:thm:odd}
compares two split factors over an unramified quadratic field with
one ground factor, including the sign of the field action.
Theorem~\ref{w38:thm:half} treats a meeting at two equal residual levels.
Theorem~\ref{w38:thm:quarter} completes the quadratic digit.
We summarize the resulting comparison, including the other
nonscalar digits, in the following form.

\begin{theorem}[Nonscalar digits]\label{w38:thm:nonscalar}
Let $k=\F_2$. Use the lower comparisons through rank three
of \cite[Theorem A]{w38:R}, including its hypotheses PP1--PP3 over the requisite tame extensions, and the compatible rank-four map of
\cite[Theorem I.1]{w38:Q}, also over the indicated unramified
extensions. Suppose $S$ is irreducible of rank eight and
Swan eight and its last digit has Frobenius orbit of length
greater than one. There is a supercuspidal partner of the
same rank and Swan conductor with center $\det S$ and matching
ordinary local factors against every prescribed test of rank
at most four, of arbitrary conductor. The assignment is injective
and commutes with unramified twists.
\end{theorem}

The proof uses two types of variation. At a common leading digit
we compare the two integrals at the last separation, including
their field actions. For a regular line against a higher test
of slope $1<y\le2$, the normalized arithmetic response $B_Y$ of Section~\ref{w38:sec:high} is a character on
the first $\lfloor y/(y-1)\rfloor$ unit layers.
Section~\ref{w38:sec:short} proves this even when a direct transfer
of the test to equal characteristic is unavailable.
Proposition~\ref{w38:prop:long} extends the determination argument to higher ranks under explicit probe hypotheses. Section~\ref{w38:sec:assembly8} combines the results and gives the
additional $102$ scalar families obtained here. Corollary~\ref{w38:cor:eight} isolates the $189$ scalar families for which this argument requires further inputs. With the four earlier comparison statements of \cite{w38:Layers}, Corollary~\ref{w38:cor:bound} gives the whole layer.

\subsection*{Relation to Chapter~39}
We return to this rank-eight comparison in
\hyperlink{work39}{Chapter~39}, especially
\S\ref{w39:dependencies} and Corollary~\ref{w39:inventory}.
For the original numbering see
\cite[Section 8.2, Theorem 14.4 and Corollary 14.5]{w38:Companion}.
There the scalar case uses all $291$ earlier partners, and the
last $288$ families have a quadratic digit and a wild residual
quartic. These $288$ occur here in Sections~\ref{w38:sec:odd}--\ref{w38:sec:quarter}.
Here we derive $102$ scalar families from the two induction
steps and the multiplicity argument. We specify the remaining
lower-layer assumptions in Corollaries~\ref{w38:cor:eight} and
\ref{w38:cor:bound}. Both chapters treat the same $9{,}324$
inertial families. We therefore count these families only once. The transfer argument in Section~\ref{w38:sec:tr-one}
is related to \cite[Theorem 1.1]{w38:Companion}.

\subsection*{Inputs and status}
For the local converse theorem we use Jacquet and Liu~\cite[Theorem~1.3]{w38:JL}. Over \(p\)-adic fields Chai~\cite[Theorem~1.1]{w38:Chai2016} gave an independent proof using Bessel functions. An earlier result of Jiang, Nien, and Stevens~\cite[Theorem~1.5]{w38:JNS2015} treats unitarizable supercuspidals admitting a special pair of Whittaker functions.

The split argument uses the local identities, compatible powers presentations, occurrence and type theory in \cite[Sections 5--7, 16 and 18]{w38:R}, including the projector calculations in the proof of Proposition 18.18. The count needed for coprime rank and Swan is the local count of \cite[Section 1]{w38:Count}, using the parametrization in \cite[Theorem 3.20]{w38:Dotto}. We take these as inputs. In particular the claims here are conditional on the cited local arguments, some of which are preprints. We use neither a prime-power matching in arbitrary degrees nor the conclusion of the all-rank half-rank criterion \cite{w38:Half}. The arithmetic inputs are local class field theory~\cite{w26:Serre1967}, the twisting theorems of \cite{w38:DH}, canonical extension \cite{w38:Katz}, the Fourier and product formulas of \cite{w38:Laumon,w38:KLaumon,w38:Guignard}, and the close-fields results of \cite{w38:Deligne,w38:AV,w38:CI}. The accompanying notes give source locations and finite checks. Section~\ref{w38:sec:scope} records the inputs to the finite comparison.
\section{The split calculation at unequal levels}\label{w38:sec:split}

We write \(v\) for the valuation with \(v(t)=1\), extended to finite
extensions without rescaling, and \(\psi_k\) for the character induced
by \(\psi\) on \(k\).  In this section \(X,Y\) are supercuspidal of
ranks \(n,r\) and levels \(b<y\), respectively.  We put
\(\omega=\omega_X\).  We use the powers presentations of
\cite[\S\S 6--7 and Proposition 18.18]{w38:R} for \(X\) and
\emph{the contragredient \(Y^\vee\)}.  Thus the factor in the answer
is for the ordinary pair \(X\times Y\).

Let \(A,D\) be multiplication by \(Z\) on the quotients of \(F[Z]\)
by the respective polynomials
\[
 P_A(Z)=P_\beta(Z)^m=Z^n+\sum_{j=1}^n a_jZ^{n-j},
 \qquad
 P_D(Z)=P_\delta(Z)^\ell=\sum_{i=0}^r d_i Z^i .
\]
Here \(P_\beta,P_\delta\) are the monic minimal polynomials on the
individual field lines.  We take the defining characters aligned to the
zero scalar approximation at the separation \(y\) and write
\(\theta_\beta,\theta_\delta\) for their restrictions to principal
field units on \emph{one} copy.  For a null class we use coefficient
zero and trivial principal character.  The valuation bounds are
\begin{equation}\label{w38:eq:split-valuations}
\begin{gathered}
 v(\beta)\ge -b,\qquad v(\delta)=-y,\qquad v(d_0)=-ry,\\
 v(a_j)\ge-\lfloor jb\rfloor,\qquad
 v(d_i/d_0)\ge\lceil iy\rceil .
\end{gathered}
\end{equation}
Indeed the coefficients are elementary symmetric functions of the
roots with multiplicities, using the reciprocal roots for \(P_D/d_0\).
We use \(\Tr\) for the ordinary matrix trace over \(F\), including
multiplicity.  If \(u\in F[\delta]\) has \(v(u)>y/2\), the strict
restriction gives
\begin{equation}\label{w38:eq:strict-split}
 \theta_\delta(1+u)
   =\psi\bigl(\Tr_{F[\delta]/F}(\delta u)\bigr).
\end{equation}
This is the restriction to the field of the defining linear character
at the strict half index, by \cite[(6.2), (6.9) and \S 7.2]{w38:R}.
In particular increments of valuation \(>y\) are invisible.  The same
assertions apply at \(b\) to the first row, with the null convention
above.  Restriction to ground scalars in the repeated type gives the
bound \(b\) on the level of \(\omega\).

\begin{proposition}\label{w38:prop:split-matrix}
For these presentations we have
\begin{equation}\label{w38:eq:matrix}
\begin{aligned}
 \frac{\gamma(z,X\times Y,\psi)}{\gamma(z,Y,\psi)^n}
 &=\omega(d_0^{-1})\,\psi(-r a_1)\\
 &\quad{}\cdot
 \theta_\beta\bigl(P_D(\beta)/d_0\bigr)^{-m}
 \theta_\delta\bigl(P_A(\delta)/\delta^n\bigr)^\ell .
\end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
We first use unitary data.  Write \(N\) for multiplication by \(Z\)
modulo \(Z^n\), with representation the normalized generic product
of \(n\) copies of the trivial character.  We compare \((A,D)\)
and \((N,D)\), always using the same data on the second space.
Both pairs have separation \(y\).  In the powers filtration at \(y\)
the first relation in both cases has initial form \(Z^n\), and the
second has nonzero initial constant term.  This is the scalar case of
\cite[Lemma 7.2]{w38:R}.  By \cite[(5.1) and the proof of (7.6)]{w38:R} and
multiplicativity, the shifted conductor is \(nry\) in both cases.
The Euler factors are one since the crossing entries are on different
inertial lines.  Thus it suffices to compare the central values.  The
reference factor is \(\gamma(1/2,Y,\psi)^n\).

\smallskip
\noindent\emph{Initial spaces and scalar lines.}
For clarity we specify which parts of the multiplicity argument we use.
We apply \cite[Proposition 18.18(i),(ii) and Steps 4--5 of its proof]{w38:R}
to the individual calculations.  Part (iii) would require a common
class and center for the two rows.  We take a common small positive
rational initial cut \(a\) as on \cite[p.~125]{w38:R}.  For each line of
multiplicity \(M\), ramification index \(e\) and critical depth \(Q\),
we require \(2a<Q\), \(Ma<1/e\) and the denominator of \(ea\) in
lowest terms greater than \(2M\).  We also take \(a\) below the positive
distances and \(Ma\) below the positive gaps in the finitely many
lattice recursions there.  These conditions hold for sufficiently
large prime denominators with numerator one.

At a cut \(c\) write \(J_c,H_c\) for the weak and strict groups of
\cite[\S 7.1]{w38:R}.  The initial space is the eigenspace of the strict
character at \(a\).  For occurrence we use the argument of
\cite[Lemma 16.6 and the proof of Proposition 18.19, p.~130]{w38:R}.
In the repeated type one takes invariants of the strictly upper copy
entries of \(J^1\) in the Heisenberg factor.  The integral upper field
shears act trivially there.  The regular character on the adjacent
upper residue entries comes from the finite cuspidal factor.  This
gives the required strict character, including the perturbation in
\cite[(18.25)]{w38:R}.  For the reference product one uses a section on
the lower parabolic times \(H_a\) with the indicated diagonal value.
The lower radical has trivial character on the intersection and the
modulus there is one.  This supplies occurrence also for \(N\).
The Whittaker functional is nonzero on each initial space by
\cite[Proposition 18.18(i)]{w38:R}.  In applying the coefficient identity
to the product, only exchanges across the two groups of blocks are
needed.  The argument of \cite[proof of Proposition 18.9, Step 5,
p.~117]{w38:R} allows repeated unitary entries within a group.

For a positive-level scalar coefficient \(\alpha\) of level
\(d=-v(\alpha)\), we spell out the restoration of the twist removed
on \cite[p.~125]{w38:R}.  On that line take a unitary extension \(\xi\)
of its character of principal units.  In the monic basis
\((Z-\alpha)^i\) the operator is \(\alpha I\) plus the nilpotent
shift.  Up to cut \(d\) one uses the null construction in this basis
with the extra character \(\xi\circ\det\).  The change of monic basis
is upper unitriangular, so the upper Whittaker character is unchanged.
At \(d\) the binomial change and its inverse preserve the weights
\(-id\).  For a strict increment \(u\) every term of degree at least
two in \(\det(1+u)\) has valuation \(>d\), by cancellation of the
weights around each cycle.  Hence
\[
 \xi(\det(1+u))=\psi\bigl(\alpha\Tr(u)\bigr)
\]
by the scalar strict restriction
\cite[pp.~23, 28, especially Lemma 6.9]{w38:R}.  Multiplying by the
nilpotent perturbation gives the character of the full companion over
the zero predecessor.  The weak groups agree at the change since
their defining norm is the same.  This also handles \(d=y\) in the
second slot.  We keep the actual scalar in all the polynomials.

\smallskip
\noindent\emph{The two flag values.}
For \(C=A,N\) write \(P_C\) for the corresponding relation,
\(a_1(C)\) for its subleading coefficient, and set
\[
 T_C=P_D(C),\qquad S_C=P_C(D),\qquad
 S_N=D^n,\qquad T_N=P_D(N).
\]
In particular \(T_N\) can have nonzero nilpotent terms.  Its evaluation
on the field line is \(d_0\).  In the respective bases
\(1,Z,\ldots\), the map \(L'\) from the row space to the column
space sends \(Z^j\) to \(D^j1\) for \(0\le j<n\).  It is the same
map for both rows, also when \(j\ge r\).  The opposite map \(L_C\)
sends \(Z^i\) to \(C^i1\) for \(0\le i<r\).  With \(\ell_r,\ell_n\)
extracting the last coefficient in the indicated bases, one has
\[
 CL_C-L_CD=T_C1\otimes\ell_r,\qquad
 DL'-L'C=S_C1\otimes\ell_n .
\]
Indeed only the last vector in each source uses its monic relation.
The maps have nonnegative degree by filtered monic division.

Project initial vectors successively to the strict characters up to
the cut \(y\), using \cite[(7.3)--(7.4), pp.~38--39, 128]{w38:R}.
Write \(W_C(g),W_D(g)\) for the Whittaker evaluations on the resulting
translated vectors.  We normalize their values at the identity to one,
which is possible since each projection preserves this value.  For
the weak rectangle \(\mathfrak j\) of maps from the column space to
the row space, the two joint flag evaluations, omitting the common
strict rectangle volume, are
\begin{align}
 B_C^+
  &=\psi(n d_{r-1})|\det T_C|^{r/2}W_C(T_C^{-1})W_D(1),
  \label{w38:eq:flag-forward}\\
 B_C^-
  &=\psi(r a_1(C))|\det S_C|^{n/2}
    \int_{\mathfrak j}\psi\bigl(-\Tr((L'C-DL')v_0)\bigr)
    \notag\\
  &\hspace{45mm}{}\cdot W_C(1+v_0L')\,
    W_D\bigl(S_C^{-1}(1+L'v_0)^{-1}\bigr)\,dv_0 .
    \label{w38:eq:flag-reverse}
\end{align}
Here we use \cite[(7.10)--(7.13), (18.27) and pp.~128--129]{w38:R}.
In the forward frame the defect of \(L_C\) cancels the exchanged
simple root against the strict character.  In the reverse frame the
two diagonal factors of the conjugated shear are \(1+v_0L'\) and
\((1+L'v_0)^{-1}\).  Its upper coordinate
\(-(1+v_0L')^{-1}v_0\) lies in the weak rectangle exactly for
\(v_0\in\mathfrak j\), by the bimodule property and inverse
substitution.  The defect of \(L'\) gives the phase in
\eqref{w38:eq:flag-reverse}.  Both diagonal factors lie in their weak
groups.  The subleading coefficients record the monic eliminations
in the two orders.  The ratio \(B_C^+/B_C^-\) equals the central
pair factor times \(\omega_{Y^\vee}(-1)^n q^{nry/2}\) by
\cite[(7.9)]{w38:R}, provided \(B_C^+\ne0\).  We verify nonvanishing below.

\smallskip
\noindent\emph{Comparing the weak rows.}
We claim that for every \(g\) in the terminal weak group of the row,
\begin{equation}\label{w38:eq:weak-row}
 W_A(g)=\psi\bigl(\Tr((A-N)(g-1))\bigr)W_N(g).
\end{equation}
Choose a rational cut \(c\) with \(\max(a,b)<c<y\).  We insert it
among the stages in \cite[(7.3)--(7.4)]{w38:R}.  This is allowed by the
finite subdivision into lattice cuts, repeating a projector if the
lattice and character are unchanged.  From \(c\) through \(y\) the
predecessor is zero on both rows.  At cut \(u\) in this interval the
powers basis has weights \(-iu\) starting at \(i=0\).  The weak and
strict conditions on the increment \(x\) are respectively
\[
 v(x_{ij})\ge (i-j+1/2)u,\qquad
 v(x_{ij})> (i-j+1/2)u .
\]
On the strict group the character for \(C\) is
\(\psi(\Tr(Cx))\).

At \(y\) eliminate \(g\) from the last pivot upwards to write
\(g=u_+d\), with \(u_+\) upper unitriangular and \(d\) lower triangular,
both in \(J_y\).  The diagonal pivots are units, and the product of
two increments in positions \((i,k),(k,j)\) has valuation at least
\((i-j+1)y\).  Thus each elimination preserves the weak bounds.
On and below the diagonal the weak bound at \(y\) implies the strict
one at \(c\) and the weak ones at every intervening cut.  Applying
\cite[(7.4)]{w38:R} with upper factor one at each step therefore reads
the value at \(d\) back to the strict character at \(c\).  Consequently
\[
 W_C(g)=\psi\Bigl(\sum_i (u_+)_{i,i+1}\Bigr)
            \psi\bigl(\Tr(C(d-1))\bigr).
\]
Since \(\Delta=A-N\) has only a last column, \(\Delta u_+=\Delta\).
This proves \eqref{w38:eq:weak-row}.  At \(g=1+v_0L'\) the extra factor is
\(\psi(\Tr(\Delta v_0 L'))\), cancelling the change
\(\psi(-\Tr(L'\Delta v_0))\) in \eqref{w38:eq:flag-reverse} pointwise.
In particular the weak rectangle need not be strict.

\smallskip
\noindent\emph{Translations and signs.}
At the separation the row translations \(T_C\) have shift \(-ry\),
and the column translations \(S_C\) have shift \(-ny\).  Indeed their
initial multiplications are invertible by the coprime graded
relations.  These translations persist to the initial cut and commute
with the successive projectors by \cite[pp.~37--39 and the proof of
Proposition 18.18, Step 4, p.~128]{w38:R}.  In particular the two absolute
determinants in either comparison agree.  By
\eqref{w38:eq:split-valuations} the two field values
\[
 U=P_D(\beta)/d_0,\qquad V=P_A(\delta)/\delta^n
\]
are principal units, since every increment of index \(j\ge1\)
has valuation at least \(j(y-b)>0\).

For a polynomial translation at the initial cut, its action there
equals that of its evaluation repeated on the diagonal.  In fact
after removing this diagonal operator the strictly lower block
remainder gives a unit in \(H_a\) with character one by
\cite[Proposition 18.18(ii) and Step 3 of its proof]{w38:R}.
On simultaneous principal units the diagonal character is the product
of the one-copy restrictions by \cite[(6.2) and p.~23]{w38:R}.
This is where \(T_N\) acts as \(d_0 I\), with trivial central action
in the reference product.  The inverse translation on the \(A\)
space acts by \(\omega(d_0^{-1})\theta_\beta(U)^{-m}\).
Commutation with the projectors preserves both scalar actions, giving
\[
 B_A^+/B_N^+=\omega(d_0^{-1})\theta_\beta(U)^{-m}.
\]
In particular both forward values are nonzero.

For the reverse formula put
\[
 G=S_A S_N^{-1}=1+\sum_{j=1}^n a_jD^{-j}.
\]
The graded multiplication by \(D\) is invertible of shift \(-y\).
Thus \(G\) has identity initial map at \(y\), again by
\eqref{w38:eq:split-valuations}.  Its inverse acts on the projected
column vector by \(\theta_\delta(V)^{-\ell}\), by the same translation
and principal-unit rules.  It also acts by this scalar after every
terminal weak translate.  Indeed \(G^{-1}\) has positive-degree
increment, commutes with \(D\), and the terminal predecessor is zero.
By \cite[Lemma 7.1(ii), (7.1)]{w38:R} its commutator with a weak element
belongs to the strict group with character one.  The weak group
preserves the strict character.  As \(G\) commutes with \(S_N\), the
column factor in \eqref{w38:eq:flag-reverse} therefore changes by precisely
\(\theta_\delta(V)^{-\ell}\).  Together with \eqref{w38:eq:weak-row} this
gives
\[
 B_A^-=\psi(r a_1)\theta_\delta(V)^{-\ell}B_N^- .
\]
Dividing the two coefficient identities proves \eqref{w38:eq:matrix} for
unitary data.  Neither a pointwise division in the reverse integral
nor a choice of roots of principal characters is involved.

Finally an unramified twist of \(X\) taking \(t\) to \(\zeta\)
multiplies the left side of \eqref{w38:eq:matrix} by \(\zeta^{nry}\)
and changes the central term on the right by the same amount since
\(v(d_0)=-ry\).  An unramified twist of \(Y\) cancels in the quotient.
This proves the assertion for all \(z\) and all the stated rows.
\end{proof}

\subsection{Strict separation}

\begin{proof}[Proof of Theorem~\ref{w38:thm:cut} on the split side]
In both regions of the theorem we have
\begin{equation}\label{w38:eq:split-cut}
\begin{gathered}
 \lceil iy\rceil>(i+1)b\quad (i\ge1),\qquad
 (j-1)y>\lfloor jb\rfloor\quad (j\ge2),\\
 y/2>\lfloor b\rfloor .
\end{gathered}
\end{equation}
For \(y>2b\) these follow from \(2i\ge i+1\) and \(2(j-1)\ge j\).
For \(b<1/h<y\) use
\[
 \lceil iy\rceil\ge\lfloor i/h\rfloor+1\ge(i+1)/h,\qquad
 \lfloor jb\rfloor\le\lfloor (j-1)/h\rfloor
\]
and \(\lfloor b\rfloor=0\).
The first inequality of \eqref{w38:eq:split-cut} puts the forward
increment above \(b\).  In the reverse translation every term of
index \(j\ge2\) lies above \(y\), and \(a_1/\delta\) lies strictly
above \(y/2\).  Formula \eqref{w38:eq:strict-split} gives the total reverse
factor \(\psi(r a_1)\), cancelling the frame factor.  Hence
\(\gamma(z,X\times Y,\psi)/\gamma(z,Y,\psi)^n=\omega(d_0^{-1})\).
The same inequalities hold with \(b\) replaced by the level of
\(\omega\).  Applying \eqref{w38:eq:matrix} with first row \(\omega\)
therefore gives
\(\gamma(z,Y\omega,\psi)/\gamma(z,Y,\psi)=\omega(d_0^{-1})\).
This proves \eqref{w38:eq:ratio} equals one.
\end{proof}

\subsection{A test at the upper endpoint}

Suppose now \(b<1/h=y\).  For the split test we define
\begin{equation}\label{w38:eq:split-polynomial}
 f=f_Y(T)=\sum_{i=0}^{\lfloor r/h\rfloor}
       \overline{t^{-i}d_{ih}/d_0}\,T^i,\qquad
 p_i(f)=[T^i]\frac{-Tf'(T)}{f(T)} .
\end{equation}
The bars denote residue classes.  The test uses the polynomial of
the dual slot, including its multiplicity.  The constant term is one.
In fact \(h\mid r\) by integrality of the Swan conductor and
\(\deg f=r/h\) by \(v(d_0)=-r/h\).

\begin{proposition}\label{w38:prop:split-boundary}
Let \(\widetilde f\) be any integral lift with constant term one.
Then \(R(X,Y)=H_{X,h}(f_Y)\), where
\begin{equation}\label{w38:eq:boundary}
\begin{aligned}
 H_{X,h}(f)
 &=\theta_\beta\bigl(\widetilde f(t\beta^h)\bigr)^{-m}\\
 &\quad{}\cdot
 \psi_k\left(h\sum_{\substack{i\ge1\\ih+1\le n}}
       \overline{t^i a_{ih+1}}\,p_i(f)\right).
\end{aligned}
\end{equation}
This defines a multiplicative character on constant-one polynomials.
Writing \(w=nb\), it depends only on coefficients through degree
\[
 J=\left\lfloor\frac{w}{n-hw}\right\rfloor
       \le \left\lfloor\frac{n-1}{h}\right\rfloor .
\]
For \(J=0\) the character is trivial.
\end{proposition}

\begin{proof}
In \(P_D(\beta)/d_0\) a term with \(h\nmid j\) has valuation at least
\(\lceil j/h\rceil-jb\ge 1/h+j(1/h-b)>b\).
For \(j=ih\) the coefficient after removing \(t^i\) is integral.
Changing its lift changes the term in valuation at least
\(1+i(1-hb)>b\).  Thus the first factor of \eqref{w38:eq:boundary}
is the full forward principal action.  Terms of degree \(i>J\) are
invisible since \(i(1-hb)>b\).

For every \(j\ge1\) we have
\[
 v(a_j\delta^{-j})\ge j/h-\lfloor jb\rfloor
     \ge j/h-\lfloor(j-1)/h\rfloor\ge 1/h .
\]
The reverse character is consequently linear by
\eqref{w38:eq:strict-split}.  With all copies included its value is
\[
 \psi\left(\sum_{j=1}^n a_j\Tr(D^{1-j})\right).
\]
Indeed multiplication on the quotient by \(P_\delta^\ell\) has
\(\ell\) diagonal blocks of multiplication on the field, so the
trace has precisely the indicated multiplicity.  The term \(j=1\)
cancels \(\psi(-r a_1)\).  For \(j>1\) only indices \(j=ih+1\) can
attain equality in the last bound.  For these indices \(t^i a_{ih+1}\)
is integral, and it vanishes in the residue field if \(i>J\), since
then \((ih+1)b<i\).

To compute the remaining traces we take \(\lambda^h=t\) in a valued
extension.  In the power series variable \(u\) the polynomial
\[
 B(u)=\det(1-\lambda^{-1}uD^{-1})
     =P_D(\lambda^{-1}u)/d_0
\]
is integral and reduces to \(f(u^h)\) by \eqref{w38:eq:split-valuations}.
The formal identity
\[
 \frac{-u B'(u)}{B(u)}
    =\sum_{j\ge1}\lambda^{-j}\Tr(D^{-j})u^j
\]
follows by expanding the inverse of \(1-\lambda^{-1}uD^{-1}\)
in the determinant derivative.  Reduction at degree \(ih\) gives
\[
 \overline{t^{-i}\Tr(D^{-ih})}=h\,p_i(f).
\]
This argument does not divide by \(h\) or by an index \(i\).  It
therefore includes the case where the residue characteristic divides
\(h\).  Substitution gives \eqref{w38:eq:boundary} as the correction to
\(\omega(d_0^{-1})\) in \eqref{w38:eq:matrix}.  For first row \(\omega\)
the level is zero since it is an integer below \(1/h\).  Its correction
is one by the same computation.  Dividing gives the assertion for
\(R(X,Y)\).

Finally a product of lifts is a lift of the product, and the
logarithmic derivative defining \(p_i\) is additive under products.
Thus the two factors give a character.  Since \(n-hw\ge1\), one has
\(J\le w\le\lfloor(n-1)/h\rfloor\).  The two vanishing statements
above give the asserted sharper truncation.
\end{proof}
\section{A Fourier comparison with zero virtual rank}\label{w38:sec:FT}

For the arithmetic part of Theorem~\ref{w38:thm:cut} with $2b<y$, tensor
$X-(n-1)\one-\det X$ by $Y$ and use \cite[Theorem 4.6]{w38:DH}.
This virtual row has dimension zero and determinant one. The strict inequality is essential in that invocation.

For the reciprocal assertion first let $F=k((t))$, $t=1/x$. Use finite-image representatives, geometric Frobenius, an auxiliary $\ell\ne p$ and a fixed complex realization. Put
\[
 D(B)=\det(\Fr\mid R\Gamma_c(\mathbb A^1_{\bar k},B))^{-1},\qquad
 e_\omega(V)=\eps_s(j_!V,\omega)(\Fr)
\]
in the convention of \cite[Sections 1.3--1.10]{w38:Guignard}. The symbol $s$ here belongs to the geometric factor. We take the compact Fourier transforms $\FT_\pm$ with kernels $\mathcal L_{\psi_k}(\pm xu)$ and shift $[1]$, using the residue character and its trace pullbacks. We work in the Grothendieck group, using alternating stalk ranks. On the affine $x$-line, extend the given local representations by Katz's canonical extension on the punctured line, tame at zero, and then by zero \cite{w38:Katz}. We use the same letters for these extensions.

\begin{lemma}\label{w38:lem:rec}
Let $0<b<1$ and $y>0$. Choose a tame comparison $T$ matching the whole local representation of $X$ at $x=0$. Write
\[
 E=X-T,\quad Z=(X_\infty-T_\infty)\otimes Y_\infty,\quad
 C=\FT_+ E,\quad B=\FT_-Y,\quad
 Z'=C_{\eta_0}\otimes\FT_-^{\infty,0}(Y_\infty).
\]
Here $\eta_0$ is the generic point of the local trait at $u=0$. For a finite point $P$ put
$a_P(B)=\rk B_{\eta_P}+\Sw B_{\eta_P}-\rk B_{\bar P}$. Then
\begin{equation}\label{w38:eq:recursion}
 e_{dx}(Z)=q^{-\Sw Z} e_{du}(Z')
      \prod_{P\in|\mathbb G_m|}\det(\Fr_P\mid C_{\bar P})^{a_P(B)},
 \qquad \Sw Z'=\Sw Z .
\end{equation}
The virtual system $C$ on $\mathbb G_m$ has rank zero and zero local class at infinity. Its determinant has value one on the prime $u$ at zero.
\end{lemma}

\begin{proof}
The comparison $T$ is obtained by canonical extension from zero with tame behavior at infinity. The line $\det E$ is tame at both punctures by Hasse--Arf~\cite[Ch.~IV, \S3]{w22:Serre1979} and locally trivial at zero. Hence it is trivial, since after removing the constant part a tame line on the punctured projective line is determined by either inertia character.

Integrating the kernel $\mathcal L_{\psi_k}((x-x')u)$ over $u$ gives the diagonal with $(-1)[-2]$. The two shifts cancel the cohomological shift. Consequently
\[
 D(C\otimes B)=q^{\Sw Z}D(E\otimes Y)
              =q^{\Sw Z}e_{dx}(Z).
\]
The first exponent follows from the Euler characteristic $-\Sw Z$, the second equality from the product formula in virtual rank zero. Fourier inversion gives zero compact cohomology for $C$ in the Grothendieck group because $E_{\bar0}=0$.

By stationary phase \cite[Theorems 2--4 and 7]{w38:KLaumon}, $C$ is virtually lisse on the punctured output line. There is no infinity-to-infinity contribution, and the contributions from zero cancel. This proves the assertion at infinity, including rank zero. The product and Euler formulas now give local factor one and $a_0(C)=0$ at zero. Reciprocity on $u$ gives the prime assertion for $\det C$.

At zero the local exact sequence of \cite[Theorem 10]{w38:KLaumon} gives
\[
 [B]=[\operatorname{const} B_{\bar0}]
       +[j_!\FT_-^{\infty,0}(Y_\infty)].
\]
The constant part contributes one against $C$ by the lisse twist law and $a_0(C)=0$. At every other finite point that law gives precisely the determinant in \eqref{w38:eq:recursion}. No permutation sign remains on passage to a closed point, since the tensor there has conductor exponent zero. Applying the Euler formula to the same comparison gives the Swan equality. This proves the lemma.
\end{proof}

\subsection{Reading the recursion}

When $y<1$, the new irreducible wild terms $X',Y'$ have respective ranks $n(1-b),r(1-y)$, the same Swans, and levels $b'=b/(1-b)$ and $y'=y/(1-y)$ by \cite[Theorems 10--13]{w38:KLaumon}. More precisely $C_{\eta_0}=X'+U$, with $U$ virtual tame of rank $-\rk X'$. If $b'<1$, $\det C$ is trivial by the tame line argument at the opposite end. The discrepancy $U+T'_\infty$ for a new tame comparison of $X'$ has rank zero and determinant one, hence \cite[Theorem 4.6]{w38:DH} removes it against $Y'$. The same argument initially replaces $T_\infty$ by $(n-1)\one+\det X$. A Fourier output may acquire a nonunitary unramified factor. An irreducible output has finite inertia by quasi-unipotence and irreducibility, and a Frobenius power acts by scalars. Removing an unramified twist does not affect the normalized unequal-level ratios.

For $y\ne1$ there are no singularities of $B$ on $\mathbb G_m$. If $y>1$ it is lisse on the entire finite line. For $y\ge1$ the $\infty,0$ term of $Y$ vanishes. At $y=1$, after extending constants, put
\[
 Y_z=Y_\infty\otimes\mathcal L_{\psi_k}(-zx),\qquad
 d_z=\dim(Y_z)_{<1}.
\]
The generic rank is $r$, the virtual stalk rank is $\Sw Y_z$, and the local Swan at $z$ is $\Sw((Y_z)_{<1})$ by translation and the local Fourier sequence. Hence $a_z(B)=d_z$, including punctual terms. At infinity the transform has only the tame contribution from zero. Its compact cohomology vanishes by inversion. The Euler formula gives $\sum_z d_z=r$ over geometric points. Distinct digits are distinct characters on the last ramification group, since a nonzero difference has break one. Their spaces are inertia stable and permuted by Frobenius. Irreducibility gives one orbit with common multiplicity.

Now suppose $b<1/h<y$. The case $b=0$ was already treated. Each step subtracts one from the reciprocal slope until the deeper slope first reaches or exceeds one, in at most $h-1$ steps. All earlier resets have $b'<1$. If the deeper slope reaches one exactly, this happens at step $j\le h-2$ counting the initial pair as step zero. The determinant of $C$ at that step is still trivial. Thus the right side of \eqref{w38:eq:recursion} is one at termination. All virtual Swan differences vanish by unequal levels. There are no inertia invariants and the comparison determinants are trivial, so passage to ordinary factors and changes of differential cost nothing. This proves the reciprocal assertion in equal characteristic.

For mixed characteristic and $h\ge2$, the case $y\ge1$ already has $y>2b$. Otherwise transfer the original representations and their tensor and determinant expressions at length one \cite[Propositions 2.7 and 2.11]{w38:CI}. If $h=1$ and $v_F(p)\ge2$, use length two for $y<2$, and strict separation for $y\ge2$. The truncated triples match using a residue section and a prime. The next section supplies the remaining case of Theorem~\ref{w38:thm:cut}.

\begin{remark}
At equal levels we use only the Swan equality of Lemma~\ref{w38:lem:rec}. In the conversion of geometric factors the Tate power and the determinant on inertia invariants can survive. For instance $X\otimes X^\vee$ contains a trivial line. The present argument does not discard those terms.
\end{remark}
\section{Transfer across the break one in mixed characteristic}
\label{w38:sec:tr-one}

We now treat the case in which the ground field is unramified over
\(\mathbf Q_p\).  Two different truncations enter the proof.  We move
the representation of smaller slope by the equivalence at length one.
For the other representation we first use induction from characters.
An inducing field may itself have breaks above one, and its inducing
character may be invisible in the truncated Weil group of that field.
We give separate arguments for restriction to such a field and for
twisting by such a character.

\begin{theorem}\label{w38:thm:tr-one}
Let \(F\) be a local field of characteristic zero with finite residue
field \(k\) of characteristic \(p\) and \(v_F(p)=1\).  Let \(X,Y\)
be irreducible smooth complex Weil representations of ranks \(n,r\)
and slopes \(b,y\), respectively.  If \(b<1<y\), then \(R(X,Y)=1\).
In particular, for every nontrivial additive character \(\psi\),
\begin{align*}
 \varepsilon_F(s,X\otimes Y,\psi)
 &=
 \varepsilon_F(s,Y,\psi)^{n-1}
 \varepsilon_F(s,(\det X)\otimes Y,\psi).
\end{align*}
\end{theorem}

\subsection{Ramification and the precision of the comparison}

We normalize each valuation \(v_K\) to have value group \(\mathbf Z\)
on \(K^\times\), extending it without rescaling to algebraic elements.
Write \(\Gamma_K\) for the absolute Galois group, \(W_K\) for the
Weil group, \(I_K^u\) for the upper ramification groups, and
\(U_K^i=1+\mathfrak p_K^i\) for \(i\ge1\).
For a finite separable extension \(L/K\) let \(\phi_{L/K}\) be the
Herbrand function and \(\Psi_{L/K}\) its inverse.  Our convention is
\begin{equation}\label{w38:eq:tr-upper}
 I_K^u\cap\Gamma_L=I_L^{\Psi_{L/K}(u)},\qquad
 u/e(L/K)\le\phi_{L/K}(u)\le u\quad(u\ge0).
\end{equation}
For the nonnormal case we use \cite[Appendix, \S A.4]{w38:Deligne}
and \cite[\S\S 2.1.3--2.1.4, especially (5)]{w38:AV}.
In particular, if \(L^{\rm ur}\) denotes the maximal unramified
subextension of \(L/K\), \(\pi_L\) is a uniformizer and \(j=e(L/K)\),
then
\begin{equation}\label{w38:eq:tr-contact}
 j\phi_{L/K}(v)=
 \sum_{\sigma}
 \min\{v,v_L(\sigma\pi_L-\pi_L)-1\}.
\end{equation}
The sum runs over the embeddings of \(L\) fixing \(L^{\rm ur}\).
Indeed the integrand in \(j\phi\) counts the embeddings in the lower
ramification class of the identity.  Since
\(\mathcal O_L=\mathcal O_{L^{\rm ur}}[\pi_L]\), this is the count
of the indicated contacts at least as large as the integration variable.
The identity has infinite contact.

We say that \(L/K\) is allowed at length \(a\in\mathbf Z_{\ge1}\)
if \(I_K^a\) fixes its normal closure.  Thus all its upper breaks
are strictly below \(a\).  We use the triple
\[
 \operatorname{Tr}_a K=
 \big(\mathcal O_K/\mathfrak p_K^a,\,
       \mathfrak p_K/\mathfrak p_K^{a+1},\,\iota\big)
\]
with the map induced by inclusion.  The second entry is a free module
of rank one over the first.  We recall the following features of
\cite[Theorem 2.8 and \S\S 3.4--3.7]{w38:Deligne}, in the form of
\cite[\S\S 2.2.2--2.2.6 and Remark 2.2.1]{w38:AV}
and \cite[\S\S 2.3--2.11]{w38:CI}.

\begin{itemize}
\item An isomorphism of triples of length \(a\) gives the equivalence
on allowed extensions and the corresponding identification of filtered
Weil quotients modulo \(I^a\), up to inner automorphism.  The identification
preserves inertia and Frobenius.  Corresponding representations have
the same root numbers for corresponding additive characters.
\item For \(L/K\) allowed at \(a\), write
\(\delta=v_L(\mathfrak D_{L/K})\).  Then
\begin{equation}\label{w38:eq:tr-last}
 b_L=\Psi_{L/K}(a)=j(a+1)-\delta-1,\qquad
 \Psi_{L/K}(v)=b_L+j(v-a)\quad(v\ge a).
\end{equation}
Here \(a\le b_L\le ja\).  The first formula is
\cite[Remark 2.1.1]{w38:AV}, and the slope of the inverse function is
\(j\) once the lower equivalence classes are singletons.
\item After matching the unramified parts, we can realize the partner
of \(L\) using a matched Eisenstein polynomial.  In
\(P(Z)=Z^j+\pi_K Q(Z)\) we match the coefficients of \(Q\) modulo
\(\mathfrak p_{K^{\prime}}^a\), where \(K^{\prime}=L^{\rm ur}\),
using corresponding base uniformizers.  We take a separable lift, as
in \cite[\S 2.5]{w38:CI}.  For \(j>1\) the coefficient of \(Z\) may
be made nonzero by a sufficiently deep change.  This realizes the
isomorphism of extension triples of length \(ja\) by matching the roots.
In particular \(\pi_K/\pi_L^j\) matches to length \(ja\), by the
identity \(\pi_K/\pi_L^j=-Q(\pi_L)^{-1}\).
\item The compatible correspondence for restriction to \(W_L\)
is the one at the reduced length \(b_L\).  For a Galois extension
the actions agree on the triples of length \(b_L\).  This determines
the image of a uniformizer modulo the ideal of exponent \(b_L+1\).
We use this precision for the actions, even when the chosen extension
triples have greater length.
\end{itemize}

In the third point the root description follows also by writing elements
in the powers basis over \(K^{\prime}\).  In the coefficient ring of
length \(ja\) the relation requires the nonleading coefficients modulo
\(\mathfrak p_{K^{\prime}}^a\).  For the map on the prime modules
one needs the unit \(-Q(\pi_L)^{-1}\) as well.  The latter uses the
nonleading coefficients in the prime module of length \(a\).

\subsection{An arbitrary inducing field}

Fix a uniformizer \(t\) of \(F\) and put \(F_0=k((t_0))\), matching
the length-one triples by \(t\leftrightarrow t_0\).
Let \(E/F\) be any finite separable extension, \(e=e(E/F)\), \(u\)
a uniformizer of \(E\), and \(F_d/F\) its maximal unramified
subextension with residue field \(k_d\).  In Teichm\"uller representatives
of \(k_d\) write
\[
 t=f(u),\qquad f(U)=\sum_{i\ge e}[a_i]U^i,\qquad a_e\ne0 .
\]
Choose \(M>2e\) prime to \(p\), and define an embedding of \(F_0\)
in \(E_0=k_d((u_0))\) by
\begin{equation}\label{w38:eq:tr-model}
 t_0=f_0(u_0),\qquad f_0(U)=\sum_{e\le i<2e}a_i U^i+U^M .
\end{equation}
The initial order gives ramification index \(e\), and the nonzero
derivative gives separability.  The triples of \(E,E_0\) at length
\(e\) match by \(u\leftrightarrow u_0\), since \(v_E(p)=e\).
In particular their coefficient rings identify with
\(k_d[U]/(U^e)\), and the ratio \(t/u^e\) matches \(t_0/u_0^e\)
in these rings.

\begin{lemma}\label{w38:lem:tr-threshold}
For the extension in \eqref{w38:eq:tr-model},
\(\Psi_{E/F}(1)=\Psi_{E_0/F_0}(1)\).
\end{lemma}

\begin{proof}
Give \(Z\) Gauss valuation \(v>0\), with coefficients valued by
\(v_E\), and denote the resulting valuation by \(w_v\).
Weierstrass preparation over \(\mathcal O_{F_d}\) writes \(f(U)-t\)
as a unit series times the Eisenstein polynomial of \(u\) over \(F_d\).
The unit has valuation zero on substituting \(U=u(1+Z)\).  Factoring
the polynomial and using \eqref{w38:eq:tr-contact} gives
\begin{align}
 w_v\big(f(u(1+Z))-f(u)\big)
 &= e+\sum_{\sigma|_{F_d}=1}
       \min\{v,v_E(\sigma u-u)-1\}\notag\\
 &=e+e\phi_{E/F}(v).                                      \label{w38:eq:tr-gauss}
\end{align}
The same computation applies over \(F_0\).

For \(j\ge1\) consider the coefficient of \(Z^j\).  In either field
terms with \(i\ge2e\) have weighted valuation \(>2e\).  This also
holds when \(p\mid\binom ij\), since \(i\ge e\), \(v_E(p)=e\)
and \(jv>0\).  The other nonzero candidate terms for this coefficient
have distinct valuations \(i\) before adding \(jv\).  Thus the two
Gauss valuations agree whenever either is at most \(2e\), including
equality.  By strict increase in \eqref{w38:eq:tr-gauss} they reach \(2e\)
at the same \(v\).  This proves the assertion without requiring the
common value of \(\Psi(1)\) to be integral.
\end{proof}

Figure~\ref{w38:fig:gauss} illustrates why we stop the comparison
at the closed cutoff. Take $F=\mathbf Q_2$, $u^2=t=2$ and
$t_0=u_0^2+u_0^5$ in \eqref{w38:eq:tr-model}. In mixed characteristic
the linear term $2u^2Z$ has weight $4+v$. In characteristic two
the first linear term comes from $u_0^5 Z$ and has weight $5+v$.
The quadratic term has weight $2+2v$ in both fields.
\begin{figure}[htbp]\hypertarget{w38:figure.2}{}
\centering
\begin{tikzpicture}[plate,x=55pt,y=14pt]
\fill[sea!9] (0,2) rectangle (1,4);
\foreach \y in {2,4,6,8,10}{
 \draw[guide!30,thin] (0,\y)--(4.6,\y);
 \node[left=3pt] at (0,\y) {$\y$};}
\foreach \x in {1,2,3,4}{
 \draw[guide!30,thin] (\x,1.4)--(\x,10);
 \node[below] at (\x,1.4) {$\x$};}
\draw[->] (0,1.4)--(4.8,1.4) node[right] {$v$};
\draw[->] (0,1.4)--(0,10.65) node[right=4pt] {Gauss valuation};
\draw[guide,dashed] (0,4)--(4.6,4);
\draw[ink,line width=1.35pt] (0,2)--(2,6);
\draw[ink,fill=white] (0,2) circle (1.9pt);
\draw[rust,line width=1.2pt] (2,6)--(4.6,8.6)
 node[right] {mixed, $4+v$};
\draw[sea,line width=1.2pt,dash pattern=on 4pt off 2pt] (2,6)--(3,8)--(4.6,9.6)
 node[right] {equal, $5+v$};
\fill[ink] (1,4) circle (2.5pt);
\fill[ink] (2,6) circle (1.7pt);
\fill[sea] (3,8) circle (1.7pt);
\node[right] at (4.6,4) {cutoff $2e$};
\node[anchor=south east,text=ink,fill=white] at (1.67,5.61) {$2+2v$};
\draw[guide,thin] (1.08,3.91)--(1.4,3.04)--(1.7,3.04);
\node[right] at (1.7,3.04) {$\Psi(1)=1$};
\end{tikzpicture}
\caption{Gauss valuations for $e=2$. Both minima reach $2e=4$ at $v=1$
and agree through $v=2$. The mixed-characteristic graph then follows
the solid line $4+v$. The equal-characteristic graph follows $2+2v$
up to $v=3$ and then the dashed line $5+v$.}\label{w38:fig:gauss}
\end{figure}

\begin{proposition}\label{w38:prop:tr-restrict}
Let \(V\) be a finite-image representation of \(W_F/I_F^1\) and
\(V_0\) its partner over \(F_0\).  Then \(V|_{W_E}\) and
\(V_0|_{W_{E_0}}\) correspond for the indicated length-\(e\) triples.
\end{proposition}

\begin{proof}
Choose a finite Galois extension \(K/F\) allowed at length one through
which \(V\) factors.  Put
\[
 N=EK,\qquad d_K=e(K/F),\qquad D=e(N/F),\qquad j=D/d_K ,
\]
and identify \(H=\operatorname{Gal}(N/E)\) with its image in
\(G=\operatorname{Gal}(K/F)\) by restriction.  By
\eqref{w38:eq:tr-upper}, \(I_E^e\) acts trivially on \(K\), so \(N/E\)
is allowed at length \(e\).  Let \(K_0/F_0\) and \(N_0/E_0\) be
the corresponding extensions at lengths one and \(e\), respectively.
We will embed \(K_0\) in \(N_0\) compatibly with the two actions.

First put \(b_K=\Psi_{K/F}(1)\), \(b_N=\Psi_{N/E}(e)\).
For \(v>0\), restriction takes \(H^v\) into \(G^{v/e}\) by
\eqref{w38:eq:tr-upper} and the quotient rule.  Integrating gives
\begin{equation}\label{w38:eq:tr-precision}
 b_N=\frac{D}{e}\int_0^e\frac{dv}{|H^v|}
 \ \ge\ D\int_0^1\frac{dw}{|G^w|}
 =j b_K .
\end{equation}
Thus the precision of the action on the prime module of \(N\) suffices
for the comparison with \(K\).

Realize both partners using matched Eisenstein polynomials, identifying
the residue embeddings as in \(K\subset N\).  Let \(\alpha\) be the
chosen prime of \(K\) of polynomial \(P(Z)=Z^{d_K}+t Q(Z)\) over
its maximal unramified subfield, and \(P_0\) the matched polynomial.
The coefficients of \(P_0\) lie in the unramified subfield of \(N_0\)
picked out by the residue embedding over \(F_0\).  Choose corresponding
primes \(\pi_N,\pi_{N_0}\).  In \(N_0\) take \(\widetilde\alpha\)
of valuation \(j\) by matching the unit
\(\alpha/\pi_N^j\) with \(\widetilde\alpha/\pi_{N_0}^j\) modulo
the ideals of exponent \(D\).  We claim
\begin{equation}\label{w38:eq:tr-approx}
 v_{N_0}(P_0(\widetilde\alpha))\ge2D .
\end{equation}
Divide \(P(\alpha)=0\) by \(\pi_N^D\).  The first term is the
\(d_K\)-th power of the matched unit.  For the second use
\[
 \frac{t}{\pi_N^D}
 =\frac{t}{u^e}\left(\frac{u}{\pi_N^{D/e}}\right)^e .
\]
The first factor matches to length \(e\) in \(E\), hence to length
\(D\) in \(N\).  The second matches to length \(D\) by the extension
of triples over \(E,E_0\).  The coefficients of \(Q\bmod t\)
suffice in the divided equation since \(v_N(t)=D\).  Its transported
value is therefore zero modulo the ideal of exponent \(D\), proving
\eqref{w38:eq:tr-approx}.

There is a unique root \(\alpha_*\) of \(P_0\) satisfying
\begin{equation}\label{w38:eq:tr-root}
 v_{N_0}(\widetilde\alpha-\alpha_*)\ge j(1+b_K).
\end{equation}
Indeed choose a closest root and temporarily divide \(v_{N_0}\) by
\(j\), writing the result as \(w\).  Unless the approximation is
already a root, put \(v=w(\widetilde\alpha-\alpha_*)-1\ge0\).
For each other root \(\rho\),
\[
 w(\widetilde\alpha-\rho)
 =\min\{1+v,w(\alpha_*-\rho)\}.
\]
If the two terms tie, equality follows from the choice of a closest
root.  By \eqref{w38:eq:tr-contact} the sum over all roots is
\(d_K(1+\phi_{K_0/F_0}(v))\).  Equation \eqref{w38:eq:tr-approx}
implies \(v\ge\Psi_{K_0/F_0}(1)=b_K\).  Distinct roots have
relative contact strictly below \(b_K\), since \(K_0/F_0\) is
allowed at length one.  This proves uniqueness, and then
\(\Gamma_{N_0}\) fixes \(\alpha_*\).  We embed \(K_0\) by sending
its chosen prime to \(\alpha_*\).

It remains to compare the two actions.  For \(\sigma\in H\) set
\(\tau=\sigma|_K\), and denote their partners by \(\sigma_0,\tau_0\).
Write \(\tau\alpha/\alpha\) modulo \(\mathfrak p_K^{b_K}\)
as \(P_\tau(\alpha)\) with residue lifts for coefficients, and let
\(P_{\tau,0}\) be the polynomial with corresponding coefficients.
In \(N_0\) the two action comparisons give
\begin{align*}
 \frac{\tau_0\alpha_*}{\alpha_*}
 &\equiv P_{\tau,0}(\alpha_*)\pmod{\mathfrak p_{N_0}^{jb_K}},\\
 \frac{\sigma_0\widetilde\alpha}{\widetilde\alpha}
 &\equiv P_{\tau,0}(\widetilde\alpha)\pmod{\mathfrak p_{N_0}^{jb_K}} .
\end{align*}
The first uses length \(b_K\) on the prime module of \(K\).
For the second, write \(\alpha=\pi_N^j(\alpha/\pi_N^j)\).
The action on this ratio needs the image of \(\pi_N\) to relative
precision \(jb_K\) and the action on units modulo the same exponent.
Both are supplied by \eqref{w38:eq:tr-precision}.  Also \(b_K\le d_K\),
so the original unit comparison to length \(D\) suffices.
By \eqref{w38:eq:tr-root} we can replace \(\widetilde\alpha\) in the
second congruence by \(\alpha_*\).  The two automorphisms agree on
the unramified part of \(K_0\) by their residue actions, so the two
images of \(\alpha_*\) are roots of the same conjugate polynomial.
Its strict contact bound forces equality.  This proves that restriction
commutes with the quotient identifications, hence the proposition.
\end{proof}

\subsection{A character beyond the truncated quotient}

We give the argument of \cite[\S\S 1--5]{w38:Twists} for arbitrary
residue characteristic.  Write \(W_K(D,\psi)\) for the phase of
the central epsilon factor, extended multiplicatively to virtual
representations.  The subscript on \(W_K\) with no arguments will
still denote the Weil group.

\begin{proposition}\label{w38:prop:tr-twist}
Let \(K\) have characteristic zero and finite residue field \(\kappa\)
of characteristic \(p\).  Match it to \(K_0=\kappa((t_0))\)
using primes \(t,t_0\) at length \(1\le a\le v_K(p)\).
Let \(D,D_0\) be corresponding finite-image virtual representations
of rank zero of the Weil quotients at \(a\).  Take corresponding
additive characters \(\psi,\psi_0\) of conductor ideal the maximal
ideal.  If \(\xi\) is a finite-order character of \(K^\times\)
of break \(m\ge a\), choose \(\xi_0\) over \(K_0\) matching \(\xi\)
on \(U^{m-a+1}/U^{m+1}\) under
\[
 1+t^{m-a}z\ \longleftrightarrow\ 1+t_0^{m-a}z_0,\qquad
 z\in\mathfrak p_K/\mathfrak p_K^{a+1}.
\]
Then
\[
 W_K(D\otimes\xi,\psi)=W_{K_0}(D_0\otimes\xi_0,\psi_0).
\]
\end{proposition}

\begin{proof}
The law on the prime module is \(z+z'+t^{m-a}zz'\), so the
displayed identification is multiplicative.  The transported character
extends to the finite unit quotient and then over the prime.  We take
a finite-order extension.  Its break is \(m\) since it is nontrivial
on the last layer.  The additive characters in the proposition agree
on the corresponding quotients \(\mathfrak p^{1-a}/\mathfrak p\)
by \cite[Definition 2.9]{w38:CI}.

\smallskip
\noindent\emph{Reduction to induced differences.}
Take a finite allowed Galois quotient containing the constituents
of \(D\).  In its representation ring we can express \(D\) as
an integral sum of
\begin{equation}\label{w38:eq:tr-summand}
 \operatorname{Ind}_{W_A}^{W_K}(\lambda-\mathbf 1).
\end{equation}
Here \(A\) is intermediate in this same extension.  Indeed ordinary
Brauer induction~\cite[\S10.5]{w26:Serre1977} reduces the issue to permutation characters minus
their degrees.  The finite Galois group is solvable by the wild,
tame and residue filtrations.  For a transitive action we argue by
induction on its degree, allowing all finite solvable groups.
In an imprimitive action take a block of size \(l\) with stabilizer
\(J\).  The augmentation character is the sum of the induction from
\(J\) of the block augmentation character and \(l\) copies of the
augmentation character on blocks.  Both actions have smaller degree.
In the primitive case pass to the faithful quotient.  A minimal
nontrivial normal subgroup is elementary abelian and transitive,
hence regular.  Its nontrivial character spaces in the augmentation
module are lines.  Each orbit of lines contributes the induction of
a character of a line stabilizer.  Subtracting the induction of the
trivial line from each leaves permutation characters of degrees
strictly smaller than the original degree, with their dimensions
subtracted.  This proves the assertion, the degree-one case being zero.

\smallskip
\noindent\emph{Data in an inducing field.}
Fix a term \eqref{w38:eq:tr-summand}.  Write \(j=e(A/K)\),
\(\delta=v_A(\mathfrak D_{A/K})\), and put
\[
 b=\Psi_{A/K}(a)=j(a+1)-\delta-1,\quad
 c=b+j(m-a),\quad i=c+1-b.
\]
Realize the corresponding \(A_0/K_0\) with matched Eisenstein
coefficients as above.  The line \(\lambda\) factors through the
quotient at \(b\) and corresponds to \(\lambda_0\) under the reduced
top triples by \cite[\S 2.2.5 and Remark 2.2.1]{w38:AV}.
In particular the lines have equal values on matched units modulo
\(U^b\) and on matched primes.  To prove the last assertion, we apply \cite[Definition 2.9 and Proposition 2.11]{w38:CI} to the
line before and after scaling the additive character.  Matched units
or uniformizers give corresponding scaled characters by the
tensor-power description there, and the change law gives the two
line values.  Since \(t/\pi_A^j\) matches to length \(ja\ge b\),
this also matches the values at \(t,t_0\).

Set \(\gamma=\xi\circ N_{A/K}\).  It has break \(c\) by
\eqref{w38:eq:tr-last}, since \(I_K^a\subset\Gamma_A\) and the
last nontrivial action survives restriction.  The same is true of
\(\lambda\gamma\) since \(\lambda\) has break strictly below \(b\).
Projection and induction in dimension zero reduce the desired
comparison to
\[
 \frac{W_A(\lambda\gamma,\psi_A)}{W_A(\gamma,\psi_A)},\qquad
 \psi_A=\psi\circ\operatorname{Tr}_{A/K},
\]
and its partner.  The conductor ideal of \(\psi_A\) has exponent
\(j-\delta\).  As \(j-\delta-(c+1)=-jm\), the finite Tate sum for
either line \(\rho\) has the form
\[
 S(\rho)=\sum_{V\in\mathcal O_A^\times/U_A^{c+1}}
           \rho(V)^{-1}\psi_A(t^{-m}V).
\]
The exterior ratio is \(\lambda(t^m)\), already matched.  The
positive normalizations agree.

\smallskip
\noindent\emph{The extra digit of norm and trace.}
For \(z\in\mathfrak p_A/\mathfrak p_A^{b+1}\) and a unit \(V\)
modulo \(U_A^b\), we claim that both
\begin{equation}\label{w38:eq:tr-two-values}
 \gamma(1+t^{m-a}z),\qquad
 \psi\big(t^{-a}\operatorname{Tr}_{A/K}(Vz)\big)
\end{equation}
agree with their partners.  The first is well defined since
\(j(m-a)+b+1=c+1\).  For the second,
\(\operatorname{Tr}_{A/K}(\mathfrak p_A^{b+1})
\subset\mathfrak p_K^{a+1}\) by the different formula, since
\(b+1=j(a+1)-\delta\).  The trace of \(Vz\) belongs to
\(\mathfrak p_K\).

We can thus take lifts matched on the full top triples of length \(ja\).
First work over the maximal unramified part of \(A/K\).
In the powers basis of \(\pi_A\) the constant coefficient of \(z\)
belongs to the maximal ideal and is matched in the prime module
of length \(a\).  The remaining coefficients of \(z\) and all
coefficients of \(V\) are matched in the ring of length \(a\).
Every positive elementary symmetric function of multiplication by
\(z\), as well as the trace of multiplication by \(Vz\), is an
integral polynomial in these coefficients and the nonleading
Eisenstein coefficients.  Setting the latter and the constant
coefficient of \(z\) to zero gives multiplication by a multiple
of the variable in the truncated polynomial algebra.  The matrices
are then strictly triangular, so the indicated polynomials vanish
identically under this specialization.  Each monomial therefore
contains a factor from the matched prime module.  It follows that
these quantities agree in that module, through the ideal of exponent
\(a+1\), since the other factors need only length \(a\).

Unramified trace and the product of the conjugate norm polynomials
preserve this assertion.  It proves the additive comparison in
\eqref{w38:eq:tr-two-values}.  For the multiplicative one expand
\(N_{A/K}(1+t^{m-a}z)\).  Each elementary sum of order \(l\ge1\)
has the additional factor \(t^{l(m-a)}\).  After extracting
\(t^{m-a}\) from the increment, the remaining sum lies in the
matched prime module of length \(a\).  This proves the first
comparison by the hypothesis on \(\xi_0\).

\smallskip
\noindent\emph{Cancellation in the sums.}
Let \(L=\max(i,b)\), \(r'=\min(i,b)\), so \(L+r'=c+1\).
On \(U_A^L\) the two lines agree and their value is additive in
the increment, since \(2L\ge c+1\).  Averaging either sum on this
subgroup retains precisely the terms satisfying
\[
 \gamma(1+z')=\psi_A(t^{-m}Vz')
 \qquad (z'\in\mathfrak p_A^L).
\]
The pairing of \(\mathcal O_A/\mathfrak p_A^{r'}\) with
\(\mathfrak p_A^L/\mathfrak p_A^{c+1}\) is perfect by the additive
conductor.  Thus the condition picks one residue class of \(V\)
modulo \(\mathfrak p_A^{r'}\), a unit by the break of \(\gamma\).
It is the same class under transfer by \eqref{w38:eq:tr-two-values},
since \(L\ge i\) and \(r'\le b\).

If \(r'=b\), the remaining factor \(\lambda(V)^{-1}\) is constant
on that class.  Otherwise \(r'=i<b\).  Choose a representative
\(V_*\) matched to length \(b\) and write the survivors as
\(V_*(1+t^{m-a}z)\) with \(z\) ranging over the prime module
of length \(b\).  The factor
\(\gamma(V_*)^{-1}\psi_A(t^{-m}V_*)\) cancels within each ratio.
The remaining terms agree by \eqref{w38:eq:tr-two-values} and the
comparison of \(\lambda\) on units, including \(1+t^{m-a}z\)
modulo \(U_A^b\).  The Tate sums are nonzero.  This proves the
proposition, including \(m=a\).
\end{proof}

\subsection{Induction from the last ramification group}

\begin{proof}[Proof of Theorem~\ref{w38:thm:tr-one}]
Put \(V=X-(n-1)\mathbf1-\det X\).  It has rank zero and trivial
determinant.  All its constituents have slopes below one, and
\(\det X\) is tame by Hasse--Arf.  The unequal slopes imply that
the tensor products with \(Y\) have no inertia invariants and their
conductors depend only on the two ranks and \(y\).  In particular
\(V\otimes Y\) has virtual conductor zero.  Both unramified twist
parameters cancel in the ratio, by the unramified twist formula
and \(\det(X\otimes\nu)=(\det X)\nu^n\) for a character \(\nu\).
We can thus assume finite image.  Indeed a power of Frobenius centralizes
the finite inertia image and acts by a scalar on an irreducible
representation.  An unramified twist can remove this scalar.
Take \(X_0\) corresponding to \(X\) at length one and define
\(V_0=X_0-(n-1)\mathbf1-\det X_0\).

In a finite quotient realizing \(Y\) faithfully, the image of
\(I_F^y\) is the last nontrivial ramification group.  It is abelian
normal and acts without fixed vectors.  We use the Brauer variant
of \cite[\S\S 2.3 and 4.5]{w38:DH} to express \(Y\) as an integral
combination of inductions of lines \(\chi\) from fields \(E/F\)
for which the inducing subgroup contains this last group and
\(\chi\) is nontrivial on it.  To see the last requirement directly,
take a nontrivial weight of the abelian group and pass to its
stabilizer.  Apply ordinary Brauer induction to the weight space
and project each term to that weight.  For a line induced from a
subgroup \(J\), this projection is zero unless the line agrees with
the weight on the intersection.  In the latter case the two
characters define a line on the product of \(J\) with the abelian
group, since the weight is invariant under \(J\).  Induction of
this line gives the projected term.  Inducing back to the whole
group gives the required expression.

Fix one term.  Write \(m\) for the break of its line.  By
\eqref{w38:eq:tr-upper} and Lemma~\ref{w38:lem:tr-threshold},
\begin{equation}\label{w38:eq:tr-high-line}
 m=\Psi_{E/F}(y)>\Psi_{E/F}(1)=\Psi_{E_0/F_0}(1).
\end{equation}
Indeed \(I_F^y\) is contained in the inducing subgroup and acts
nontrivially on the line, whereas every higher group acts trivially.
Here \(m\) is integral by Hasse--Arf.  Use the model
\eqref{w38:eq:tr-model} for this \(E\).  Proposition~\ref{w38:prop:tr-restrict}
identifies \(V_E=V|_{W_E}\) with
\((V_0)_{E_0}=V_0|_{W_{E_0}}\) at length \(e=e(E/F)=v_E(p)\).
If \(m<e\), use the ordinary comparison of roots
\cite[Propositions 2.7 and 2.11]{w38:CI}, taking the corresponding
line \(\chi_0\) of the same break.  If \(m\ge e\), use
Proposition~\ref{w38:prop:tr-twist} at \(a=e\), again obtaining
a line \(\chi_0\) of break \(m\).

Both virtual products have rank zero and trivial determinant.
We may therefore use corresponding additive characters for this
comparison, and then use the separate trace pullbacks for induction.
By \eqref{w38:eq:tr-high-line} the restricted constituents have break
strictly below that of the twisting line on each side.  The two
virtual conductors vanish.  The equality of root numbers thus gives
equality of the entire epsilon factors.

\raggedbottom
The strict inequality \(\Psi_{E_0/F_0}(1)<m\) and continuity now let us choose \(z>1\) with \(\Psi_{E_0/F_0}(z)<m\).
In the restriction of \(\operatorname{Ind}_{W_{E_0}}^{W_{F_0}}\chi_0\)
to the normal subgroup \(I_{F_0}^z\), every Mackey summand has
zero invariants.  Indeed the intersection with the inducing subgroup
is \(I_{E_0}^{\Psi_{E_0/F_0}(z)}\), on which \(\chi_0\) is nontrivial,
and the other intersections give the conjugate tests.  All irreducible
constituents of this induction consequently have slope greater than
one.  Applying the equal-characteristic case proved earlier to each
of them gives, by projection and induction in dimension zero,
\begin{align*}
 \varepsilon_F\bigl(V\otimes\operatorname{Ind}_{W_E}^{W_F}\chi\bigr)
 &=\varepsilon_E(V_E\otimes\chi)\\
 &=\varepsilon_{E_0}((V_0)_{E_0}\otimes\chi_0)\\
 &=\varepsilon_{F_0}\bigl(V_0\otimes
                  \operatorname{Ind}_{W_{E_0}}^{W_{F_0}}\chi_0\bigr)\\
 &=1 .
\end{align*}
\flushbottom
Here we suppressed the common complex argument and the indicated
additive characters.  Multiplicativity over the Brauer expression
proves the theorem.
\end{proof}
\KMturn
\section{The forward endpoint and its moments}\label{w38:sec:boundary}

Fix $0<b<1/h$ and a test of level $1/h$. Write $H_{X,h}$ for the character in \eqref{w38:eq:boundary} on the split side. On the arithmetic side apply Lemma~\ref{w38:lem:rec} with opposite signs $h-1$ times. The new first slope stays below one and the test ends at slope one. At this point form
\[
 f(T)=\prod_{z\in\bar k^\times}(1-T/z)^{d_z},\qquad
 H_{X,h}=(\det C_{\eta_0}|_{1+uk[[u]]})^{-1},\qquad T=u ,
\]
where $C$ is the transform at the last comparison, the $h$th on the first row. In particular the digits are those for the \emph{transformed} test. They occur with their geometric multiplicities. The finite factors in \eqref{w38:eq:recursion} give
\begin{equation}\label{w38:eq:forward}
                         R(X,Y)=H_{X,h}(f).
\end{equation}
Indeed the principal idèle of $f$ has value one under the determinant. The local component at infinity contributes one. At zero the argument has constant term one and at a closed zero its order is the common geometric multiplicity, with no extra factor of its residue degree. This gives exactly the indicated inverse. At each earlier step the replacement of the tame comparison is legitimate by Section~\ref{w38:sec:FT}. For a tame first row the character is trivial.

If $X$ has rank $n$ and Swan $v$, put $a=n-hv>0$. Both characters factor through $G_{\lfloor v/a\rfloor}$. Indeed the last wild transform has rank $a$ and slope $v/a$, and the determinant has integral conductor. In \eqref{w38:eq:boundary}, the field argument at degree $i$ has shift at least $ia/n$. Also $ia>v$ implies $\lfloor(hi+1)v/n\rfloor<i$. This kills the logarithmic term too.

For a first look at the orthogonality in Theorem~\ref{w38:thm:moment},
take $k=\F_2$ and $w=3$. In $G_3$ put
$P=1+T$ and $D=1+T^3$. Since $P$ has order four and
$D\notin\langle P\rangle$, the eight products $P^aD^b$
with $0\le a<4$ and $0\le b<2$ exhaust the group.
The four primitive characters have $H(D)=-1$ and
$H(P)\in\{1,i,-1,-i\}$. Figure~\ref{w38:fig:moments} displays
the sum in \eqref{w38:eq:moment} one column at a time.
\begin{figure}[htbp]\hypertarget{w38:figure.3}{}
\centering
\begin{tikzpicture}[plate,x=39pt,y=22pt]
\fill[sea!9] (-.46,-3.48) rectangle (.46,.48);
\fill[rust!9] (.54,-3.48) rectangle (1.46,.48);
\foreach \a/\t in {0/1,1/D,2/P,3/PD,4/P^2,5/P^2D,6/P^3,7/P^3D}
  \node[text=ink] at (\a,1) {$\t$};
\draw[guide,thin] (-1.91,1.46)--(-.64,.57);
\node at (-1.58,.79) {$H(P)$};
\node at (-.8,1.27) {$g$};
\foreach \j/\r in {0/1,1/i,2/{-1},3/{-i}}{
 \node at (-1.28,-\j) {$\r$};
 \foreach \m in {0,...,3}{
  \foreach \d in {0,1}{
    \pgfmathtruncatemacro{\ang}{mod(90*\j*\m+180*\d,360)}
    \begin{scope}[shift={({2*\m+\d},-\j)}]
      \draw[thin,guide!28] (0,0) circle[radius=7.7pt];
      \draw[ink,line width=1.05pt,-{Stealth[length=4pt,width=4.5pt]}] (\ang:-5.5pt)--(\ang:6.5pt);
    \end{scope}
  }
 }
}
\foreach \j in {1.5,3.5,5.5} \draw[guide!32] (\j,1.4)--(\j,-3.5);
\foreach \y in {.53,-3.53} \draw[guide!65] (-1.95,\y)--(7.51,\y);
\node at (-1.28,-4.11) {Sum};
\node[sea] at (0,-4.11) {$4$};
\node[rust] at (1,-4.11) {$-4$};
\foreach \j in {2,...,7}\node at (\j,-4.11) {$0$};
\end{tikzpicture}
\caption{Each arrow represents $H(g)$ in the complex plane, with $1$
pointing to the right and $i$ pointing up. The first two columns
give the two nonzero moments. In each later column the arrows
cancel, even though the individual character values need not agree.}\label{w38:fig:moments}
\end{figure}

\raggedbottom
\subsection{The mixed-characteristic endpoint}
For $h\ge2$ the original pair transfers at length one. For $h=1$ and $v_F(p)\ge2$ use length two. We give the remaining argument over an unramified mixed-characteristic field, extending the binary calculation of \cite[Section 1]{w38:Upper}. A pure break-one row $Y$ has a single Frobenius orbit of terminal linear digits. Here are the details for general finite $k$.

Work in finite quotients. The last positive ramification group is central in the image of wild inertia by the lower commutator law. On a chosen irreducible wild constituent it acts by a scalar character invariant under its stabilizer. The corresponding tame field has ramification index $e$ and residue field $k_f$ of size $q^f$. The scalar character at upper index $e$ comes from a break-one line over the unramified extension with that residue field. To see this, include in the quotient all the linear digits of that unramified field and the chosen representation, taking the normal closure of the tame field as well. Over the tame field the last positive upper index is still $e$. At the last lower index $i$, the map
$\sigma\mapsto\overline{(\sigma\pi-\pi)/\pi^{i+1}}$ into the top residue field is injective, for a top uniformizer $\pi$. A Frobenius lift acts on the image by $x\mapsto c x^{q^f}$ for some $c\ne0$. Its fixed space has at most $q^f$ elements, and the dual has the same fixed-space dimension. The $q^f$ linear digits including zero have distinct restrictions there, by tame scaling of the break of every nontrivial difference. This exhausts the invariant characters. Tame inertia fixes these digits. Thus all the digit spaces are inertia stable and Frobenius is transitive on them.

Take one digit $z$ of orbit length $d$ and its eigenspace over the unramified field $F_d$. It gives
$Y=\ind_{F_d/F}(\xi S)$ with $\xi$ a break-one line and $S$ of breaks below one. Choose $z$ so the matching equal-characteristic digit is $\mathcal L_{\psi_k}(zx)$, using the trace pairing on first principal units. For $V=X-(n-1)\one-\det X$, use Proposition~\ref{w38:prop:tr-twist} with $a=m=1$ on $V|_{F_d}\otimes S$. This transfers the ratio by degree-zero induction. The equal-characteristic induced row has exactly the specified linear digits, each repeated $\dim S$ times. This proves \eqref{w38:eq:forward} here too. The length-one correspondence has been used only on the shallower terms. The proof requires no identification of the individual roots of two break-one lines.

\subsection{Exhausting the labels}
Call a character of $G_w$ primitive if it is nontrivial on $L_w$. Set $n=hw+1$. On the arithmetic side the successive ranks of the first row are $(h-j)w+1$. The last wild output is a line of Swan $w$. Its inverse principal character gives $H=H_{X,h}$ since the correction is tame. The local Fourier equivalences \cite[Theorem 13]{w38:KLaumon} identify the classes up to unramified shift in both directions. They preserve the tame determinant restriction on constants. Indeed the global determinant of the virtual transform is trivial at infinity, so at zero it is trivial on $k^\times$ by reciprocity. In the generic local class the other terms are the negative of the local transform of $T_\infty$ and unramified terms. The tame transform preserves the inertia determinant in the parameters $1/x$ and $u$. On a Kummer constituent with character $\chi$ in $1/x$, the character in $x$ is $\chi^{-1}$, and substitution $xu$ in the Fourier sum gives $\chi$ in $u$. The trivial constituent changes by an unramified twist. This check on geometric tame inertia after splitting the characters proves the determinant assertion over the original field. Thus for any fixed restriction every primitive $H$ occurs once.

On the split side put $l=\lfloor w/2\rfloor+1$. Choose a polynomial $A$ of degree at most $w-l$ by lifting residue coefficients, with $\overline A_0\ne0$. Use a root $\beta$ of
\begin{equation}\label{w38:eq:plusmodel}
 P(Z)=Z^n-t^{-w}A(tZ^h)+t^N Z,\qquad x=t\beta^h,\qquad N>nw+n.
\end{equation}
The single Newton segment is coprime, the derivative is nonzero, and $K=F(\beta)$ is totally ramified of degree $n$ with prime $x$. The minimal character on the complete chain is the trace character on $1+\mathfrak P^l$ for the chain radical $\mathfrak P$. Extend its field restriction in every way to $U_K^1$. It kills $U_K^{w+1}$ and $w+1\le n$, so substitution of $x$ identifies the truncated unit group with $U_K^1/U_K^{w+1}$. We use the minimal type construction with multiplicity one, including the Heisenberg representation for even $w$, and freely prescribe the tame scalar restriction \cite[Section 6 and Local Input 16.1]{w38:R}.

For $l\le i\le w$, Newton's identity gives
\[
 \overline{\Tr(\beta x^i)}=(hi+1)\overline A_{w-i}.
\]
All nonleading indices except the perturbation are at least $hl+1>n/2$. Products involving the perturbation disappear at this precision. At $1+cT^i$ the logarithmic contribution of \eqref{w38:eq:boundary} adds $hi c\overline A_{w-i}$ to the negative strict trace. Hence
\[
                  H(1+cT^i)=\psi_k(-c\overline A_{w-i}).
\]
These readings recover $A$. Varying the field character gives each extension of the high readings once. In particular allowing an additional middle coefficient at even $w$ would overcount by $q$.

Every normalized irreducible polynomial of degree $d$ occurs as a test at rank $hd$. On the arithmetic side take a linear Artin--Schreier character over the unramified extension of degree $d$ whose digit has degree $d$ over $k$. Induce it to the ground field and undo $h-1$ Fourier steps. At the unramified mixed endpoint use the corresponding line directly. On the split side for
$f(T)=\prod_\sigma(1-\alpha^\sigma T)$ lift $\alpha$ to a unit $a$ of the unramified degree-$d$ extension. Use a dual parameter $\delta=y^{-1}$ where $y^h=t(a+y)$. This is Eisenstein for $h>1$, with unequal valuations in the derivative terms when both are nonzero. For $h=1$ take $y=ta/(1-t)$. The field generated by $y$ contains $a$, and the leading unit of $t\delta^h$ reduces to $\alpha^{-1}$. Scaling the normalized dual polynomial therefore gives $f$. Factorization now separates all the constructed labels.

For coprime $(n,w)$ the count of \cite[Section 1]{w38:Count} is $(q-1)^2q^{w-1}$ inertial classes across the tame centers. The constructed list has this cardinality. This proves exhaustion. An unramified self-twist has order dividing both $n$ and $w$ by the center and standard shift exponents, so it is trivial.

\begin{proof}[Proof of Theorem~\ref{w38:thm:moment}]
The product of evaluations is $H(g)$. Subtract the sum over the dual of $G_w/L_w$ from the sum over the full dual. A nontrivial evaluation has zero sum by translating by one character on which the evaluation is nontrivial. These two orthogonality relations give \eqref{w38:eq:moment}. If one fixes the central value at a prime instead of quotienting by unramified twists, the answer is multiplied by $n$. For $g=1+cT^w$ with $c\ne0$ the answer before that multiplication is $-q^{w-1}$, so a constant answer one for each normalized factor would fail at the endpoint.
\end{proof}
\section{The reverse boundary character}\label{w38:sec:reverse}

Assume from now on that $k=\F_2$. Fix $h\ge2$. Let $X$ have rank
$hd$ and level $1/h$, and let $f$ be its polynomial of
Section~\ref{w38:sec:boundary}. Write
\[
 g(T)=T^d f(1/T),\qquad r=hv-c,\qquad 0<c<v,\qquad J=\lfloor v/c\rfloor .
\]
Both $f$ and $g$ have constant term one. We allow $f$ to be a power of
an irreducible polynomial. Let $Y$ have rank $r$ and Swan conductor $v$,
so that $1/h<v/r<1/(h-1)$.

\begin{proposition}\label{w38:prop:reverse}
On each side there is a character $K_Y$ of $G_J$, independent of $X$
and invariant under unramified twists of $Y$, such that
\begin{equation}\label{w38:eq:reverse}
                         R(X,Y)=K_Y(g).
\end{equation}
For $c=1$ write $v=s$. Then $Y\mapsto K_Y$ parametrizes the inertial
classes of rank $hs-1$ and Swan conductor $s$ by the primitive characters
of $G_s$.
\end{proposition}

\begin{proof}
\emph{The split calculation.}
We use $A,D$ in \eqref{w38:eq:matrix} for $X,Y^\vee$, respectively, with
$P_A(Z)=\sum_{j=0}^{hd}a_j Z^{hd-j}$, $a_0=1$, and
$P_D(Z)=\sum_{j=0}^r d_j Z^j$. Write $\delta$ for the field parameter
of $D$ and $\ell$ for its multiplicity. Put
\[
 y=v/r,\qquad x=t^{-1}\delta^{-h},\qquad
 b_i=\overline{t^{-i}d_{hi-1}/d_0}\quad(1\le i\le J).
\]
The shift of $x$ is $c/r$. With $p_i(P)=[T^i](-TP'/P)$, we claim that
\begin{equation}\label{w38:eq:reverse-split}
 K_Y(P)=\theta_\delta(\widetilde P(x))^\ell\,
          \psi_k\!\left(-h\sum_{i=1}^J b_i p_i(P)\right).
\end{equation}
Here the lift has constant term one. A change of lift has shift at least
$1+c/r>y$, and $(J+1)c/r>y$. Thus substitution gives a multiplicative
map modulo the units invisible to the character. The $p_i$ are additive
on products.

To check the orientation, take $\lambda^h=t$ in a valued extension.
Reduction of $\det(1-\lambda ZA)$ gives $g(Z^h)$. Indeed the terms
away from multiples of $h$ disappear. The normalized polynomial of the
dual used for $f$ takes the inverse scaled roots with a change of sign.
The signs disappear on reduction and the two extreme coefficients
reduce to one. The digits of $t\beta^h$ on the field lines of $A$
are conjugates of a single residue element with equal multiplicities.
Thus $g$ and $f$ each have only one irreducible factor up to repetition.
Consequently
\[
 g(T)=\sum_{i=0}^d\overline{t^ia_{hi}}T^i,\qquad
 \overline{t^i\operatorname{tr}(A^{hi})}=h p_i(g).
\]
The second identity follows by logarithmic differentiation before
extracting coefficients, even when $2\mid h$.

The center of $X$ is unramified. The factor $\omega_X(d_0^{-1})$
cancels in \eqref{w38:eq:ratio} since the valuation of $d_0$ is $-v$.
The forward increment of index $j\ge1$ in \eqref{w38:eq:matrix} has shift
at least $\lceil jy\rceil-j/h\ge1/h$. Equality in this bound at $1/h$
requires $j=hi-1$, with $\lceil(hi-1)y\rceil=i$ precisely for $ic\le v$.
All these increments lie above half the first level. Their inverse
trace character therefore gives the second factor of
\eqref{w38:eq:reverse-split}, including all copies in the trace.
In the reverse unit, index $j=hi+a$ with $0\le a<h$ has shift at least
\[
                   jy-\lfloor j/h\rfloor=(ic+av)/r.
\]
Only $j=hi$ with $1\le i\le J$ and $j=1$ survive. The latter has
shift at least $y$, so its cross terms with the others disappear.
Its strict trace gives $\psi(ra_1)$ and cancels the factor
$\psi(-ra_1)$. The remaining unit is $\widetilde g(x)$ to the
required precision. This proves \eqref{w38:eq:reverse-split}.

\emph{Split parametrization.}
Suppose $v=s$, $c=1$. Coprimality of $s$ and $r=hs-1$ forces one
totally ramified field line of degree $r$. Now $x$ is a field prime
and $b_s=1$. At $1+T^s$ the strict field trace reads
$\Tr_{F(\delta)/F}(t^{-s}\delta^{-r})$, which reduces to $r$
since the argument is a unit of residue one. The logarithmic term
contributes $hs$ modulo two. Thus the value is $(-1)^{hs-r}=-1$.

For existence set $l=\lfloor s/2\rfloor+1$ and choose $A_0(T)$
with constant term one, degree at most $s-l$, and coefficients lifted
by zero and one. We take the dual model
\begin{equation}\label{w38:eq:reverse-model}
 P_D(Z)=Z^r A_0(t^{-1}Z^{-h})-t^{-s}+t^N Z,\qquad N>rs+r .
\end{equation}
Every intermediate point lies strictly above the Newton segment.
Its relatively prime height and length give irreducibility, and the
nonzero linear term gives separability. The parameter is minimal.
As in the forward construction we extend the strict trace on the
$l$th principal field units to all principal units, use the
multiplicity-one type of \cite[\S6 and Local input 16.1]{w38:R},
and dualize. With $l\le i\le s$ we obtain
\begin{equation}\label{w38:eq:reverse-high}
 b_i=[T^{s-i}]\overline A_0,\qquad
 K_Y(1+T^i)=(-1)^{b_i}.
\end{equation}
Indeed $P_D(Z)/d_0=\det(1-ZD^{-1})$ has its nonconstant terms, apart
from the perturbation, at indices at least $hl-1>r/2$.
Newton's identity at $hi-1$ gives
\[
 \overline{t^{-i}\Tr_{F(\delta)/F}(\delta^{1-hi})}=-(hi-1)b_i .
\]
Each nonlinear term requires the perturbation and vanishes at this
precision. The logarithmic contribution is $hi b_i$, proving
\eqref{w38:eq:reverse-high}.

Since $s+1\le r$, substitution of $x$ identifies $G_s$ with the
principal field units modulo the $(s+1)$st units. With $A_0$ fixed the
$2^{l-1}$ extensions thus give every extension of the prescribed high
values. Every primitive character occurs. Different characters are
distinguished by \eqref{w38:eq:reverse}, since regular boundary probes
realize all irreducible reciprocal polynomials and these generate by
factorization. The ratio is invariant under unramified twists by its
conductor exponents. The $2^{s-1}$ resulting inertial classes exhaust
the coprime count of \cite[\S1]{w38:Count}.

\emph{The arithmetic calculation.}
We work first over $k((t))$. Apply \eqref{w38:eq:recursion} $h-1$ times.
After $j$ transforms the ranks are $(h-j)d$ and $(h-j)v-c$, with
Swan conductors $d,v$. Both input levels at each step are below one.
Until the final step the first output level is below one as well,
so the tame comparison can be renewed. At the last step we retain it.
In the output parameter $u$ this gives
\[
 R(X,Y)=\eps_{du}\big((X'+U)\otimes V\big),\qquad
 \rk X'=d,\quad \rk U=-d,\quad \rk V=v-c .
\]
Here $X'$ has slope one, $U$ is virtually tame and $V$ has slope
$\alpha=v/(v-c)>1$. The virtual tensor has zero Swan and no invariant
terms, so the Tate factor and conductor sign disappear.
Also $\det(X'+U)(u)=1$ by reciprocity on the output coordinate,
since the comparison determinant is trivial at the other end.

Write $x=1/u$. Let $z$ be a digit of orbit length $a$, of multiplicity
$e=d/a$, and put $E=k_a((u))$ with $[k_a:k]=a$. The slope-one sectors
defining $f$ give
\[
 X'=\ind_{W_E}^{W_{k((u))}}(A_z\otimes P),\qquad
 A_z=\mathcal L_{\psi_k}(zx),\qquad
 g(T)=g_z(T)^e,\quad g_z(T)=\prod_{i=0}^{a-1}(1-z^{2^i}T).
\]
Indeed the sectors on which the break drops after twisting by
$A_z^{-1}$ are disjoint for distinct digits. Their sum is stable and
exhausts $X'$ by irreducibility. The stabilizer of one sector is $W_E$.
Removing $A_z$ there gives an irreducible $P$ of rank $e$ and break
below one. Its determinant $\lambda$ is tame by Hasse--Arf.

Put $V_E=V|_{W_E}$. Against every constituent of $V_E A_z$ we can
replace $P$ by $P_0=(e-1)\one+\lambda$ by Theorem~\ref{w38:thm:cut}
at the cut $1$. For tame $P$ this also follows from
\cite[Theorem 4.6]{w38:DH}. The difference has dimension zero, so induction
introduces no constant. This step allows the repeated orbit to have a
wild residual representation. Next $U+\ind_{W_E}^{W_{k((u))}}P_0$
is tame of rank zero with trivial determinant. On units this uses
$k^\times=1$. On $u$ it follows from $\det(X'+U)(u)=1$ and the
determinant of induction in rank zero, since $A_z(u)=1$ by reciprocity
on the $x$-line. Hence this tame term contributes one by
\cite[Theorem 4.6]{w38:DH}.

There remains a possible interaction of $\lambda$ with $A_z$.
Apply \cite[Theorem 4.9]{w38:DH} to $A_z-\one$ and $\lambda-\one$
against $V_E$. The two gaps sum to at least
$(\alpha-1)+\alpha>\alpha$. Thus their product contributes one,
including at $\alpha=2$. Using trace pullback of $du$ gives
\begin{equation}\label{w38:eq:reverse-line}
 R(X,Y)=\left(\frac{\eps_{du}(V_E A_z)}{\eps_{du}(V_E)}\right)^e .
\end{equation}

Extend $V$ canonically on the punctured $x$-line, tame at zero, and
then by zero. Write $B$ for its shifted Fourier transform on the
$b$-line, $L=\det B$, and $T=1/b$ at infinity. By lissity and
stationary phase \cite[2--9]{w38:KLaumon}, $B$ is lisse on the finite
line of rank $v$. Every twist by a linear Artin--Schreier character keeps slope $\alpha>1$ at
infinity, so compact cohomology is concentrated in degree one of
dimension $v$. At infinity the tame contribution has rank $v-c$ and
the wild contribution has rank $c$ and slope
$\alpha/(\alpha-1)=v/c$. It follows that
\begin{equation}\label{w38:eq:reverse-det}
            K_Y=\left(L_{\infty}|_{1+Tk[[T]]}\right)^{-1}
\end{equation}
factors through $G_J$ by Hasse--Arf.

Let $P_z$ be the closed point of $z$ on the $b$-line. The product
formula over $k_a$ gives
\[
 \frac{L(\Fr_{P_z})}{L(\Fr_0)^a}
      =\frac{\eps_{dx}(V_E A_z)}{\eps_{dx}(V_E)}
      =\frac{\eps_{du}(V_E A_z)}{\eps_{du}(V_E)} .
\]
Indeed the local classes at zero agree, the conductors at infinity
agree, and the shift takes the inverse compact determinant
\cite[1.8--1.9]{w38:Guignard}. Changing $du$ to $dx=-u^{-2}du$ costs
$A_z(-u^{-2})^{v-c}=1$. The divisor of $g_z(1/b)$ is
$P_z-a(0)$ and its value at infinity is one. Reciprocity gives
$K_Y(g_z)$ for the displayed quotient. Equation~\eqref{w38:eq:reverse-line}
now gives \eqref{w38:eq:reverse} with the full multiplicity.

When $c=1$ the wild contribution at infinity is a line of slope $s$.
Its inverse principal character determines it up to unramified twist,
since $k^\times=1$. Starting from any primitive character we extend its
inverse to such a line, invert the local $(\infty,\infty)$ transform,
then invert the $h-1$ local $(\infty,0)$ transforms. The local
equivalences \cite[8 and 13]{w38:KLaumon} give irreducible rows of ranks
$s-1,2s-1,\ldots,hs-1$ and Swan $s$. Their unramified ambiguity
includes the inversion Tate twist. This proves the parametrization.

In mixed characteristic we use the length-one equivalence
\cite[Propositions 2.7 and 2.11]{w38:CI} on the original pair. Its two slopes are
strictly below one, as are the breaks needed for its tensor and
determinant expressions. This transports the ratios and the
parametrization without transporting any transformed high-break row.
\end{proof}

\section{Determination of the binary boundary polynomial}\label{w38:sec:detection}

We first give two generation arguments for $G_s$. The second uses
irreducibles of one prescribed degree because the ranks at which
reverse characters can be compared are constrained on both sides.

\begin{lemma}\label{w38:lem:binary-generation}
For $b\ge1$ the polynomials of degree at most $b$ with constant term
one generate $G_{2b}$. For every $s\ge2$ the irreducible polynomials of
degree $2s$ over $\F_2$ generate $G_s$, as do their reciprocals.
\end{lemma}

\begin{proof}
For $b<j\le2b$ the unit
\[
             \frac{(1+T^b)(1+T^{j-b})}{1+T^b+T^{j-b}}
\]
has first nonconstant term $T^j$. Together with $1+T^i$ for $i\le b$
these units allow successive correction of all coefficients.

For the second assertion put $m=2s$, $Q=2^m$ and
$B=\lfloor\log_2 s\rfloor+1\le s$. If the stated subgroup is proper,
some nonzero homomorphism $G_s\to\F_2$ kills it, since $G_s$ is a
finite abelian $2$-group. The odd coordinates $p_j$ through $s$ form
a basis of these homomorphisms. Indeed the evaluation matrix on
$1+T^i$ of odd index is triangular with diagonal one, and the squares
are precisely the polynomials with only even powers. This gives the
required dimension.

There would consequently be a nonzero polynomial
$P(Z)=\sum_{j\le s,\ j\ {\rm odd}} b_jZ^j$ over $\F_2$ with
$\Tr_{\F_Q/\F_2}P(z)=0$ for every element $z$ of degree $m$.
Here we used $p_j(\prod_{i=0}^{m-1}(1-z^{2^i}T))=\Tr_{\F_Q/\F_2}(z^j)$.
Represent the trace by the polynomial obtained by reducing each
positive exponent $j2^i$ modulo $Q-1$, for $0\le i<m$. These exponents
are distinct after reduction. They are cyclic rotations of $m$-bit
words supported in the low $B$ positions with bit zero present.
A rotation by $1\le i\le m-B$ misses bit zero. A larger rotation sends
bit zero outside the low $B$ positions since $B\le m/2$.
Applying this test to the relative rotation proves distinctness.
Every rotated word has at most $B$ ones. Hence the polynomial is
nonzero and its degree is at most
$(2^B-1)2^{m-B}=Q-2^{m-B}$. No exponent reduces to zero, so the
polynomial also represents the trace at zero.

The trace vanishes automatically at every element of even relative
degree. All remaining elements of smaller absolute degree lie in the
union of $\F_{2^{m/p}}$ over odd primes $p\mid m$. If there are $t$
such primes, $3^t\le s$ and $3t\le3^t$ give $t\le s/3$.
The union therefore has size at most
\[
                (s/3)2^{2s/3}<2^s\le2^{m-B},
\]
where the strict inequality uses $x<2^x$ at $x=s/3$.
The polynomial has more roots than its degree, a contradiction.
Reciprocation permutes the irreducibles of this degree.
\end{proof}

\raggedbottom
\begin{proposition}\label{w38:prop:detection}
Suppose bijections through rank $N$ satisfy the lower comparison
requirements of Theorem~\ref{w38:thm:rows}. For every $h\ge2$ and every
$d$ with $hd\le N$, matched rows of rank $hd$ and level $1/h$ have
the same polynomial $f$.
\end{proposition}

\begin{proof}
Both definitions give a power of one irreducible polynomial. We call
a row regular if that power is one. We first record a test for a common factor. If two boundary rows have ranks
$hd,ha$ with $a<d$, their pair Swan conductor is strictly below $hda$
exactly when their polynomials have a common irreducible factor.

On the arithmetic side apply the Swan identity of
\eqref{w38:eq:recursion} at equal slopes $h-1$ times. After $j$ steps the
difference
\[
            \Sw(X_j\otimes Z_j)-(h-j)da
\]
is unchanged. The tame remainder has virtual rank minus the new
first rank, and the second Swan conductor stays $a$. At slope one
the top linear characters cancel on a tensor sector precisely for
equal digits, since the residue characteristic is two. This is
equivalent to a drop. Only Swan conductors are used at equal levels.
In mixed characteristic the original tensor transfers at length one.

On the split side take the scalar predecessor at $1/h$ and dualize
one entry for the distance formula. Negation does not change the
residue digits. The initial homogeneous generator has degree $-1/h$.
Its powers of distinct exponents modulo $h$ lie in distinct degrees
modulo the ground value group. Thus its minimal graded relation is
determined by the minimal residue polynomial of its $h$th power
multiplied by $t$. Equality of these relations is exactly equality of
the irreducible factors, since inversion of the digit is common to
both rows. A common relation forces distance strictly below $1/h$
by \cite[Lemma 6.11]{w38:R}. Conversely, at distance below $1/h$ transfer
the two truncations to a common principal chain and conjugate them as
in \cite[Proposition 6.10]{w38:R}. They agree on the group at $1/h$.
There the scalar predecessor gives the linear trace pairing, which
is perfect between the opposite graded pieces by matrix units in a
chain basis. Thus the initial actions are conjugate and their minimal
graded relations agree. The distance is at most the common level.
The normalized conductor function is strictly increasing and equals
the identity from this level on by \cite[(5.1) and \S5.1]{w38:R}.
The unequal ranks exclude a diagonal correction. This proves the test.

We now induct on $d$. For $d=1$ the polynomial is $1+T$. For each
proper divisor $a$ of $d$, use all regular degree-$a$ tests.
Their polynomials are already identified, and $2ha\le hd$.
A drop determines the irreducible factor and hence its multiplicity
by total degree. If no drop occurs, both rows are regular.

For a regular row with $d>1$ put $m=\lfloor(d-1)/2\rfloor$.
For each $1\le j\le m$ use a matched pair of rank $hj+1$ and Swan
$j$. This is permitted because $2(hj+1)\le hd$.
The two primitive forward characters $H$ of that pair agree.
Indeed for $a\le\lfloor j/2\rfloor$ we can test them against every
regular degree-$a$ polynomial by \eqref{w38:eq:forward}, since
$2ha\le hj+1$ and $a<d$. The polynomials are identified by induction.
The quotient of the two forward characters therefore kills every constant-one polynomial of
degree at most $\lfloor j/2\rfloor$ by factorization. For odd $j$
the quotient also kills the last subgroup by primitivity over $\F_2$,
so it descends to $G_{j-1}$. This handles $j=1$ directly.
For $j\ge2$ the first assertion of Lemma~\ref{w38:lem:binary-generation}
makes the quotient trivial on $G_{2\lfloor j/2\rfloor}$. All ratios here and below can be read
from the assumed factors since the shallower center is unramified.

Each common character now reads the coefficient of $T^j$ in $f$
once the preceding coefficients agree. A discrepancy would give a
quotient $1+T^j$ in $G_j$, whose value is $-1$. This determines the
first $m$ coefficients after the constant term. Since $f(1)=1$ for
an irreducible of degree greater than one, this settles degrees two
and three.

At degree four the unique irreducible with linear coefficient zero
is $1+T^3+T^4$. Indeed its cubic coefficient must be one to avoid a
square, and the quadratic coefficient is then zero by $f(1)=1$.
The resulting polynomial has neither a linear factor nor the factor
$1+T+T^2$. Thus this regular row is already matched at the polynomial
level. Its reciprocal reduces to $1+T$ in $G_2$, a generator of the
cyclic group of order four. Using this one row in \eqref{w38:eq:reverse}
shows that both $K_Y$ agree for every matched rank-$2h-1$, Swan-two
pair, since $2(2h-1)\le4h$. These primitive characters are faithful on
$G_2$. They read the first two coefficients after the constant term of
$g$ on the other quartics, completing degree four.

For $d\ge5$ the same argument supplies the first two coefficients of
$g$. For $3\le s\le m$ every regular polynomial of degree $2s<d$
is already matched. Test any matched rank-$hs-1$, Swan-$s$ pair
against all these polynomials. The ranks satisfy $2(hs-1)\le 2hs$.
By \eqref{w38:eq:reverse} and Lemma~\ref{w38:lem:binary-generation} the two
reverse characters coincide on $G_s$. A primitive one reads the next
coefficient of $g$ by the same quotient argument, now using
$2(hs-1)\le hd$. This determines the last $m$ internal coefficients
of $f$. In odd degree all coefficients are known. In even degree
$f(1)=1$ gives the sole missing middle coefficient.

\end{proof}
\section{The standard root number in the two binary families}
\label{w38:sec:standards}

We keep $k=\F_2$ and put $n=hw+\sigma$. For $\sigma=1$ we take
$h,w\geq1$ and use the label $L=H$. For $\sigma=-1$ we take
$h,w\geq2$ and use $L=K$. In each case $L$ is a primitive character
of $G_w$. The high coefficients of $L$ determine the polynomial
\[
 A(T)=\sum_{j=0}^{\lfloor(w-1)/2\rfloor} A_jT^j,\qquad
 (-1)^{A_j}=L(1+T^{w-j}).
\]
In particular $A_0=1$. Define
\begin{equation}\label{w38:eq:standard-value}
 \mathcal W_w(L)=
 \begin{cases}
 L(A),&w\ \text{odd},\\[2pt]
 L(A)\dfrac{1+L(f)}{\sqrt 2},\quad f=1+T^a/A,
    &w=2a .
 \end{cases}
\end{equation}
\flushbottom
The division here takes place in $k[[T]]$ before truncation.
For $w=2a$ one has $f^2=1+T^{2a}$ in $G_w$, so $L(f)^2=-1$.

\begin{theorem}\label{w38:thm:standard-power}
Let $X$ be a row of rank $n$ and Swan conductor $w$ on either side,
with label $L$ and $\omega_X=1$. Then
\begin{equation}\label{w38:eq:standard-power}
                         W(X)^n=\mathcal W_w(L)^\sigma .
\end{equation}
In each inertial class every $n$th root of the right hand side occurs
on precisely one centered row.
\end{theorem}

We call a row centered when its determinant or central character is
trivial. Since $w/n<1$ and $k^\times=1$, this can be achieved by an
unramified twist. Twisting by an unramified character of prime value
$z$ of modulus one multiplies the standard phase by $z^w$. Indeed the
ordinary conductor is $n+w$ and the additive character has conductor
ideal $\pp_F$. The centered twists are therefore parametrized without
repetition by $z^n=1$, since $(n,w)=1$. This proves the uniqueness
assertion once the power is known. We compute the power separately
on the two sides.

\subsection{The leading Euler coefficient}

On the $T$-line take the canonical extension $C_0$ of the local line
at zero with principal character $L^{-1}$ and prime value one.
It is lisse on $\mathbb G_m$ and tame at infinity
\cite[Lemma 4]{w38:KLaumon}. The tame line is unramified since
$k^\times=1$, and reciprocity on $T$ gives Frobenius value one there.
For $j\colon\mathbb G_m\hookrightarrow\mathbb A^1$ we write
\[
 D_0(L)=\ph D(j_!C_0)
       =\ph\!\left(\det\bigl(\Fr\mid R\Gamma_c
       (\mathbb G_{m,\bar k},C_0)\bigr)^{-1}\right),
\]
where $\Fr$ is geometric Frobenius. In particular $D_0(L)$ uses
the punctured line in both families.

\begin{lemma}\label{w38:lem:standard-euler}
One has $D_0(L)=(-1)^{w+1}\mathcal W_w(L)$.
\end{lemma}

\begin{proof}
For a closed point of $\mathbb G_m$ with monic irreducible polynomial
$P$, reciprocity on $P(T)$ gives the Frobenius value $L(P)$.
Here $P(0)=1$ and the local value at zero is $L(P)^{-1}$.
The only compact cohomology is in degree one, of dimension $w$ by
the Euler characteristic formula. Indeed the local wild line has
no inertia coinvariants. The Euler product and the trace formula give
\begin{equation}\label{w38:eq:standard-leading}
 \sum_{\substack{\deg Q=w\\ Q(0)=1}} L(Q)
      =(-1)^w\det\bigl(\Fr\mid H_c^1(\mathbb G_{m,\bar k},C_0)\bigr).
\end{equation}
The monic condition is automatic over $k$.

Put $b=\lfloor w/2\rfloor$ and
$I=T^{b+1}k[[T]]/T^{w+1}k[[T]]$. Each class has a unique expression
$P(1+B)$ with $P(0)=1$, $\deg P\leq b$ and $B\in I$, obtained
by truncating first at degree $b$. Since $I^2=0$, the prescribed
high coefficients give
\[
 L(1+B)=(-1)^{[T^w]AB}.
\]
For fixed $P$ the degree condition in \eqref{w38:eq:standard-leading}
cuts out the affine hyperplane $[T^w]PB=1$. Both linear forms take
the value one at $T^w$. The character sum on this hyperplane vanishes
unless the forms agree, in which case it equals $-2^{w-b-1}$.
Agreement means $P\equiv A\bmod T^{w-b}$. For $w=2b+1$ only $A$
survives. For $w=2a$ the two choices are $A$ and $A+T^a=Af$.
Taking phases in \eqref{w38:eq:standard-leading}, including its sign,
gives the assertion.
\end{proof}

\subsection{The two inverse Fourier constructions}

We work first in equal characteristic. We use the compact Fourier
transform $\FT$ with shift $[1]$. Both kernel signs agree over $k$,
and the Tate twists in Fourier inversion have positive phase. After
each transform we use the reciprocal of the output coordinate as the
new parameter $t_i$. Thus the wild point of $C_i$ is $t_i=0$ and
the tame point is $t_i=\infty$. Denote the corresponding generic
local representations by $V_i,U_i$ and put
\[
 D_i=\ph D(j_!C_i),\qquad c_i=\ph\det(\Fr\mid U_i).
\]
Here $c_i$ uses the determinant on the whole tame representation.
The inertia there will be unipotent, so the determinant is unramified.
We set $t_0=T$, $D_0=D_0(L)$ and $c_0=1$.

In the plus family we take $h$ steps starting with $C_0$. Each step
transforms the extension by zero at the finite origin, restricts the
result to $\mathbb G_m$ and changes coordinate as above. In the minus
family the first step is different. We put $x=1/T$, extend $C_0$ as a
lisse line $M$ on $\mathbb A^1_x$ and transform $M$ there. We restrict
the output and change coordinate, then take $h-1$ steps with extension
by zero. In the first construction the local operation is the inverse
of $(\infty,0)$ at every step. In the second the initial operation
inverts $(\infty,\infty)$. These are the inverse constructions for
the labels $H,K$ up to unramified twist by
\cite[Theorems 8 and 13]{w38:KLaumon}.

\begin{lemma}\label{w38:lem:standard-fourier}
For $1\leq i\leq h$, $V_i$ is irreducible of rank $iw+\sigma$
and Swan conductor $w$, and $U_i$ is inertia-unipotent. Moreover
\begin{equation}\label{w38:eq:standard-transport}
             D_i=D_0,\qquad c_i=D_0^i,\qquad
             \ph\bigl((\det V_i)(t_i)\bigr)=c_i .
\end{equation}
\end{lemma}

\begin{proof}
For any input $N$ on the affine line, the stalk of $\FT N$ at zero
is $R\Gamma_c(\mathbb A^1_{\bar k},N)[1]$. Inversion gives
\[
 R\Gamma_c(\mathbb A^1_{\bar k},\FT N)
             \simeq N_{\bar 0}(-1)[-1].
\]
We first check the exceptional initial step for $\sigma=-1$.
The break $w>1$ persists under every linear additive twist of $M$.
The transform is lisse on the affine line and its representation at
infinity is the local $(\infty,\infty)$ transform, irreducible of
rank $w-1$ and Swan $w$
\cite[Theorems 2, 3 and 8, Remark 9]{w38:KLaumon}. The stalk $M_{\bar 0}$
has Frobenius one. Thus adding it to the punctured input leaves the
inverse compact determinant phase equal to $D_0$. By the shift $[1]$
the determinant phase of the transformed stalk at zero is $D_0$.
This gives $c_1=D_0$ with $U_1$ unramified. The compact cohomology of
the full transform has determinant phase one by inversion. Removing
the transformed stalk therefore gives $D_1=D_0$.

At an ordinary step put $N=j_!C_{i-1}$.
Stationary phase gives a lisse sheaf on the punctured output line.
The tame input at infinity has no $(\infty,\infty)$ contribution,
so the new wild representation is exactly the local $(0,\infty)$
transform of $V_{i-1}$. This adds $w$ to the rank, preserves the Swan
conductor and preserves irreducibility
\cite[Theorems 2, 3 and 13, Lemma 5]{w38:KLaumon}.
There is no compact cohomology in degrees zero or two on the input,
since it is lisse on $\mathbb G_m$ and has no inertia coinvariants
at the wild end. The exact sequence at the output origin is therefore
\[
 0\longrightarrow H_c^1(\mathbb G_{m,\bar k},C_{i-1})
 \longrightarrow U_i
 \longrightarrow \FT^{\infty,0}(U_{i-1})\longrightarrow0
\]
by \cite[Theorem 10]{w38:KLaumon}. The last term is inertia-unipotent
and has determinant phase $c_{i-1}$ by exactness and the unramified
calculation on successive quotients \cite[Lemma 11 and Proposition 12]{w38:KLaumon}.
Thus $c_i=D_{i-1}c_{i-1}$. The full transformed compact cohomology
vanishes since $N_{\bar 0}=0$. Removing the stalk at zero cancels
the shift $[1]$ in the stalk formula, giving $D_i=D_{i-1}$.
Finally, the principal divisor of $t_i$ gives the last assertion of
\eqref{w38:eq:standard-transport} by reciprocity for $\det C_i$.
\end{proof}

To extract the ordinary local sign, we take $x=1/t_h$ and use $dx$
on the projective line. We apply the product formula to $C_h$ minus
$n$ trivial systems, all extended by zero at both ends
\cite[Theorems 1.8 and 1.9]{w38:Guignard}. The trivial system on the
punctured line has inverse compact determinant of phase one. At the
regular end $x=0$ the local quotient contributes $c_h$. Indeed each
unramified constituent has the same lisse factor as a trivial line
for a regular differential, and deleting its stalk multiplies the
geometric factor by the Frobenius determinant of the stalk
\cite[1.6(iii), (iv), (vii)]{w38:Guignard}. At the wild end the
zero-extended trivial line has phase one, also for a pole of $dx$,
by the change of differential law. The actual wild representation
has no inertia invariants. Its geometric factor has the classical
phase multiplied by $(-1)^{n+w}$, since the conductor for the zero
extension is $n+w$. Passing from $dt_h/t_h$ to
$dx=-t_h^{-2}dt_h$ multiplies the classical phase by $c_h^{-1}$.
Here $dt_h/t_h$ gives conductor ideal $\pp_F$, and $\det V_h$ is
unramified by the break bound. Consequently
\[
 D_0=D_h=c_h\,(-1)^{n+w}W(V_h)c_h^{-1},
 \qquad W(V_h)=(-1)^{n+w}D_0 .
\]
If a centering twist has prime phase $z$, then $z^n=c_h^{-1}$.
Its absolute value has no effect on the calculation. This gives
\[
 W(X)^n=(-1)^{n(n+w)}D_0^n c_h^{-w}
       =(-1)^{w+1}D_0^\sigma=\mathcal W_w(L)^\sigma .
\]
For the sign, $w$ odd makes $n(n+w)$ even, while $w$ even forces
$n$ odd. This proves the arithmetic assertion. In mixed characteristic
the length-one comparison used for the labels applies to the original
row and its determinant, because $w/n<1$. It transports the centered
standard factor as well. No intermediate transform has to descend.

\subsection{The strict matrix integral}

For the split calculation we use the ordinary row $\Pi=X$ in the plus
family and the dual row $\Pi=X^\vee$ in the minus family. Thus
$W(X)=W(\Pi)^\sigma$ by the functional equation and $\omega_X=1$.
Write $\lambda=\beta$ or $\delta$ respectively, $E=F(\lambda)$,
and use the field prime $x$ given by
\[
\begin{array}{c|c|c}
 \sigma &P_\lambda(Z)&x\\ \hline
 1 & Z^n-t^{-w}A(tZ^h)+t^NZ & t\lambda^h\\
 -1 & Z^n A(t^{-1}Z^{-h})-t^{-w}+t^NZ & t^{-1}\lambda^{-h}.
\end{array}
\]
We lift coefficients by zero and one and take $N>nw+n$. Put
$Q=\lambda x^w$. In both cases
\begin{equation}\label{w38:eq:standard-prime}
 x^n=tQ^h,\qquad \lambda^n=t^{-w}Q^\sigma,\qquad
 Q\equiv A(x)\pmod{\pp_E^{\,2n+w}} .
\end{equation}
Indeed $Q=A(x)-t^{N+w}\lambda$ in the first case and
$Q=A(x)/(1-t^{N+w}\lambda)$ in the second, with $v_E(\lambda)=-w$.
The coefficient of $Z^{n-1}$ gives $\Tr_{E/F}\lambda\in\pp_F$.
This includes $n=2$, when the perturbation contributes to that
coefficient.

Write $\Lambda$ for the centered extended type of $\Pi$ and
$\theta$ for its scalar character on $U_E^1=1+\pp_E$.
With $p(C)=-TC'/C$ the two boundary formulas specialize to
\begin{equation}\label{w38:eq:standard-label}
 L(C)=\theta(C(x))^{-\sigma}(-1)^{h[T^w]A p(C)} .
\end{equation}
Indeed in \eqref{w38:eq:boundary} the coefficient at monic index $hi+1$
after scaling by $t^i$ reduces to $A_{w-i}$. In the reverse formula
\eqref{w38:eq:reverse-split} deduced from \eqref{w38:eq:matrix}, the
coefficient of $Z^{hi-1}$, divided by
the constant term and scaled by $t^{-i}$, has the same reduction.
These hold for $1\leq i\leq w$ with missing coefficients of $A$ set
to zero. In particular
\begin{equation}\label{w38:eq:standard-field}
 \Lambda(\lambda)^{-n}=\theta(A(x))^{-\sigma}=L(A).
\end{equation}
Here we used \eqref{w38:eq:standard-prime}, the trivial center, the
triviality of $\theta$ on $U_E^{w+1}$, and $A p(A)=-TA'$.

Let $\mathfrak P^j$ be the lattice of endomorphisms carrying
$\pp_E^i$ into $\pp_E^{i+j}$ for every $i$. Put
$l=\lfloor w/2\rfloor+1$ and $b=\lceil w/2\rceil$.
For this minimal type of multiplicity one we use
\cite[Section 6, Local input 16.1(i)--(iii)]{w38:R}. The restriction of
$\Lambda$ to $J^1=U_E^1(1+\mathfrak P^b)$ is irreducible and
\[
 \Lambda(1+Z)=\psi(\operatorname{tr}(\lambda Z))\,\mathrm{Id}
          \qquad (Z\in\mathfrak P^l).
\]
The scalar action of $U_E^1$ and this rule specify the simple
character on $H^1=U_E^1(1+\mathfrak P^l)$. We use a unitary model
of the type. The quotient of its inducing group by $F^\times$
is compact.

In the Godement--Jacquet functional equation~\cite[Ch.~I]{w39:GJ} we use the positive trace
kernel and the function $\Phi$ supported on $1+\mathfrak P^l$ with
$\Phi(1+Z)=\psi(-\operatorname{tr}(\lambda Z))$. For the convention
in Swan conductor one see \cite[Section 2.2, Lemma]{w38:BH}.
The trace dual of $\mathfrak P^l$ is $\mathfrak P^{1-l}$ for this
character. Indeed in the basis $1,x,\ldots,x^{n-1}$ the $(i,j)$
entry has valuation at least $\lceil(l+j-i)/n\rceil$, and the
dual bound on the transposed entry is one minus that integer.
Thus
\[
 \widehat\Phi(Y)=\operatorname{vol}(\mathfrak P^l)
     \psi(\operatorname{tr}Y)\,
     \one_{\lambda+\mathfrak P^{1-l}}(Y),\qquad
 \lambda+\mathfrak P^{1-l}=\lambda(1+\mathfrak P^b).
\]
Take the matrix coefficients given by vectors supported on the
inducing group in the compact induction. There they are the matrix
coefficients of $\Lambda$, and the dual integral uses $\Lambda(Y^{-1})$.
The direct integral is a positive scalar times the identity. At
$Y=\lambda(1+V)$ the operator in the dual integral, apart from a
positive scalar, is
\begin{equation}\label{w38:eq:standard-integral}
 \psi(\operatorname{tr}(\lambda V))\Lambda(1+V)^{-1}
                         \Lambda(\lambda)^{-1},
\end{equation}
since $\psi(\operatorname{tr}\lambda)=1$. The determinant modulus
is constant there and all cosets modulo $\mathfrak P^l$ in
$\mathfrak P^b$ have equal measure. Both Euler factors are trivial.
Thus a unitary scalar obtained by summing \eqref{w38:eq:standard-integral}
and normalizing by a positive real number is exactly $W(\Pi)$.

For odd $w$ one has $b=l$, so $J^1=H^1$ and the type is
one-dimensional. The first two terms of \eqref{w38:eq:standard-integral}
cancel, leaving $W(\Pi)=\Lambda(\lambda)^{-1}$. This proves
\eqref{w38:eq:standard-power} by \eqref{w38:eq:standard-field} for odd $w$.

\subsection{The cyclic operator at the middle grade}

Suppose $w=2a$, so $n$ is odd and $(2a,n)=1$. We first record
\begin{equation}\label{w38:eq:standard-traces}
 \Tr_{E/F}(\lambda x^a)\in\pp_F,\qquad
 \overline{\Tr_{E/F}(x^{-a})}=h p_a(A).
\end{equation}
For $\sigma=1$ one has $\lambda x^a=t^a\lambda^{ha+1}$. Apart
from the perturbation, the first possible nonleading index of
$P_\lambda$ is $ha+h+1$. Newton's identities through index $ha+1$
therefore give the first assertion. For $\sigma=-1$ one has
$\lambda x^a=t^{-a}\lambda^{1-ha}$. The normalized polynomial
$P_\lambda(Z)/P_\lambda(0)=\det(1-Z\lambda^{-1})$ has no terms
of indices $1$ through $ha-1$ except $-t^{N+w}Z$. Thus
$\Tr_{E/F}(\lambda^{1-ha})$ is divisible by $t^{N+w}$.
For the second assertion the monic polynomial of $x$ agrees with
$Z^n-tA(Z)^h$ modulo $t^2$. Indeed their difference has degree
less than $n$ and its value at $x$ has base valuation at least two
by \eqref{w38:eq:standard-prime}. The distinct fractional valuations
of $1,x,\ldots,x^{n-1}$ force every coefficient into $t^2\OO_F$.
Dividing the monic polynomial by its constant term gives
$\det(1-Zx^{-1})$, whose coefficients below degree $n$ are integral
and reduce to those of $A(Z)^h$. Logarithmic differentiation
through degree $a<n$ gives the claimed trace residue.

For $V\in\mathfrak P^a$ denote its class in
$\mathfrak P^a/\mathfrak P^{a+1}$ by $v=(v_i)_{i\in\mathbf Z/n}$,
where $Vx^i\equiv v_i x^{i+a}\bmod\pp_E^{i+a+1}$.
This identifies the quotient with $\F_2^n$. The bases are periodic
up to multiplication by $t$ since $x^n/t$ has residue one.
Define
\[
 T(v)=\psi(-\operatorname{tr}(\lambda V))\Lambda(1+V),\qquad
 B(v,z)=\sum_{i\bmod n}v_{i+a}z_i,\qquad
 G=2^{-n/2}\sum_{v\in\F_2^n}T(v)^{-1}.
\]
Changing $V$ by $Z\in\mathfrak P^{a+1}$ changes the group element
by the right factor $1+(1+V)^{-1}Z$. Its strict trace cancels the
additive change since $VZ\in\mathfrak P^{2a+1}$. The product of
two lifts contributes the extra trace of $\lambda VZ$ for
$V,Z\in\mathfrak P^a$. On the successive grades this has trace
residue $B(v,z)$, since $\lambda x^{2a}$ has residue one.
Consequently
\begin{equation}\label{w38:eq:standard-cocycle}
 T(v)T(z)=(-1)^{B(v,z)}T(v+z),\qquad
 T(\one)=\eta\,\mathrm{Id},\quad \eta=\theta(1+x^a).
\end{equation}
Here $\one$ is the constant word of ones, lifted by multiplication
by $x^a$, and we used \eqref{w38:eq:standard-traces}. In particular
$\eta^2=(-1)^n=-1$.

\begin{lemma}\label{w38:lem:standard-operator}
The operator $G\Lambda(\lambda)^{-1}$ is a unitary scalar and
\begin{equation}\label{w38:eq:standard-G}
 G^n=\frac{1-(-1)^{(n-1)/2}\eta}{\sqrt2}\,\mathrm{Id}.
\end{equation}
\end{lemma}

\begin{proof}
\raggedbottom
In $G^*G$ the terms with difference $z$ give
$2^{-n}\sum_v(-1)^{B(z,v)}T(z)$. The bilinear form $B$ is
nondegenerate, so $G^*G=1$. Write $(Sz)_i=z_{i+2a}$.
Then $B(z,v)=B(v,Sz)$. Expanding by \eqref{w38:eq:standard-cocycle}
gives $GT(z)=T(Sz)G$, since the signs at $T(v)$ have exponents
$B(v,v)+B(z,v)$ and $B(v,v)+B(v,Sz)$ respectively. Conjugation by
$\Lambda(\lambda)$ implements the same shift. In fact $\lambda$
has grade $-2a$ with leading coefficient one and the trace in
$T(v)$ is unchanged under this conjugation. The operators $T(v)$
act irreducibly since they and the scalars generate the action of
$J^1$. Schur's lemma gives the scalar assertion, and $S^n=1$ gives
that $G^n$ is scalar as well.

The radical of $B+B^{\mathsf t}$ consists of the constants, since
its equations are $v_{i+a}=v_{i-a}$ and $(2a,n)=1$.
For a nonconstant word, conjugation by a suitable $T(z)$ negates
$T(v)$, so its trace vanishes. As $n$ is odd, the even-weight words
represent the quotient by constants exactly once. Their matrices
are mutually orthogonal for the trace inner product and span an
algebra by \eqref{w38:eq:standard-cocycle}. This is the full endomorphism
algebra by irreducibility. Thus the type has dimension
$d_0=2^{(n-1)/2}$.

Figure~\ref{w38:fig:cycles} illustrates the two roles of the shift
for $h=2$, $w=4$ and $n=9$. Its single cycle forces the radical
to consist of constant words, whereas the cycles of its third
power will count the basis matrices fixed by conjugation.
\begin{figure}[htbp]\hypertarget{w38:figure.4}{}
\centering
\begin{tikzpicture}[plate,x=1pt,y=1pt]
\foreach \j in {0,...,8}{
 \pgfmathtruncatemacro{\k}{mod(4*\j,9)}
 \node[draw=ink,fill=ink!5,circle,minimum size=16pt,inner sep=0pt] (s\j) at ({54*cos(90-40*\j)},{54*sin(90-40*\j)}) {$\k$};
}
\foreach \j in {0,...,8}{
 \pgfmathtruncatemacro{\k}{mod(\j+1,9)}
 \draw[ink,-{Stealth[length=4pt]}] (s\j) to[bend left=10] (s\k);}
\node[ink] at (0,5) {$S$};
\node[guide] at (0,-10) {one cycle};
\draw[guide!48] (94,-56)--(94,56);
\node[ink] at (176,53) {$S^3$};
\node[ink] at (277,53) {even words};
\foreach \j/\tone in {0/sea,1/rust,2/ink}{
  \pgfmathsetmacro{\level}{29-33*\j}
  \foreach \k in {0,1,2}{
    \pgfmathtruncatemacro{\idx}{\j+3*\k}
    \node[circle,draw=\tone,fill=\tone!7,minimum size=16pt,inner sep=0pt] (c\j\k) at ({138+38*\k},\level) {$\idx$};}
  \draw[\tone,-{Stealth[length=4pt]}] (c\j1) -- (c\j2);
  \draw[\tone,-{Stealth[length=4pt]}] (c\j0) -- (c\j1);
  \draw[\tone,-{Stealth[length=4pt]}] (c\j2.south) to[out=-136,in=-44] (c\j0.south);
}
\foreach \j/\bits in {0/000,1/011,2/101,3/110}{
 \node at (277,{28-23*\j}) {$\bits\,\bits\,\bits$};}
\end{tikzpicture}
\caption{On coordinate indices we follow $i\mapsto i+4$ in
$(Sz)_i=z_{i+4}$. The third power has the three cycles shown at
right. An $S^3$-fixed word consists of three copies of a three-bit
block. Exactly four of the eight blocks have even weight.}\label{w38:fig:cycles}
\end{figure}

We identify scalar operators with their values. Expanding
$2^{n^2/2}G^n$ gives an integral linear combination of the $T(v)$.
Taking the trace divided by $d_0$ leaves a Gaussian integer of norm
$2^{n^2}$, since the only surviving words are $0,\one$ and $G$ is
unitary. Unique factorization in $\mathbf Z[i]$ and
$2=-i(1+i)^2$ imply $G^n\in\mu_8$. Choose $c\in\mu_8$ with
$c^n=G^n$ and put $U=c^{-1}G$. For every $d\mid n$ the same
expansion puts $\operatorname{tr}U^d$ in $\mathbf Q(\zeta_8)$.
Since $U^n=1$ the trace is an algebraic integer in
$\mathbf Q(\zeta_n)$. The two cyclotomic fields intersect in
$\mathbf Q$ since $n$ is odd, so the trace is a rational integer.

Conjugation by $U^d$ permutes the even-weight basis by $S^d$ with
no scalar multipliers. The fixed words consist of $n/d$ repeats
of a word of length $d$. As $n/d$ is odd, the short word must
have even weight. Taking the trace of conjugation on endomorphisms
gives
\[
 |\operatorname{tr}U^d|^2=2^{d-1},\qquad
 \operatorname{tr}U^d=s_d\,2^{(d-1)/2},\qquad s_d\in\{1,-1\}.
\]
For a prime $\ell\mid n/d$, reduction of the eigenvalue sum gives
\[
 \operatorname{tr}U^{\ell d}
       \equiv(\operatorname{tr}U^d)^\ell
       \equiv\operatorname{tr}U^d\pmod{\ell}.
\]
The congruence descends to the rational integers by integrality.
Euler's criterion and oddness of $d$ give
$s_d=(\frac{2}{\ell})s_{\ell d}$, since the signs are distinguished
modulo $\ell$. Descending from $s_n=1$ yields
$s_1=(\frac{2}{n})$, with the Jacobi symbol counting prime
multiplicities. Finally only $0,\one$ contribute to
$\operatorname{tr}G$, giving
\[
 \operatorname{tr}G=\frac{1-\eta}{\sqrt2},\qquad
 G^n=c^n=
 \left(\left(\frac{2}{n}\right)\frac{1-\eta}{\sqrt2}\right)^n .
\]
Using $(\frac{2}{n})=(-1)^{(n^2-1)/8}$ and $\eta^2=-1$ gives
\eqref{w38:eq:standard-G} on the four odd classes modulo eight.
\end{proof}

\subsection{The middle coefficient and the inverse power}

For $w=2a$ the integral \eqref{w38:eq:standard-integral} gives
$W(\Pi)=G\Lambda(\lambda)^{-1}$ by
Lemma~\ref{w38:lem:standard-operator}. The operators $G$ and $\Lambda(\lambda)$
commute because their quotient is scalar. It remains to express $\eta$ by
the label. We evaluate $f(x)$ using $1+x^a/A(x)$, which is a valid
lift since $n>w$. Its quotient by $1+x^a$ belongs to $U_E^{a+1}$.
By \eqref{w38:eq:standard-prime},
\[
 \lambda\left(\frac{f(x)}{1+x^a}-1\right)
 \equiv x^{-a}\frac{1-A(x)}{1+x^a}
 \equiv x^{-a}-\lambda x^a\pmod{\pp_E}.
\]
The trace of $\pp_E$ lies in $\pp_F$ by the full ideal chain.
The strict character and \eqref{w38:eq:standard-traces} therefore give
$\theta(f(x))=\eta(-1)^{h p_a(A)}$. On the other hand,
\[
 A p(f)=\frac{T^a(TA'/A-a)}{1+T^a/A},\qquad
 [T^{2a}]A p(f)=p_a(A)+a\quad\text{in }\F_2 .
\]
The two occurrences of $h p_a(A)$ cancel in
\eqref{w38:eq:standard-label}, giving
\begin{equation}\label{w38:eq:standard-middle}
                         L(f)=(-1)^{ha}\eta^{-\sigma}.
\end{equation}
For $n=2ha+1$ one has $(n-1)/2=ha$ and $\eta^{-1}=-\eta$.
For $n=2ha-1$ one has $(n-1)/2=ha-1$. Thus in both cases
\[
 W(\Pi)^n=G^n\Lambda(\lambda)^{-n}
       =L(A)\frac{1+L(f)}{\sqrt2}=\mathcal W_w(L).
\]
Passing from $\Pi$ to $X$ gives the inverse power in the minus
family. This completes the proof of Theorem~\ref{w38:thm:standard-power}.
\clearpage
\section{Matching all tests through half rank}\label{w38:sec:assembly}

We now prove Theorem~\ref{w38:thm:rows}. We write $s$ for the Swan conductor of the new row $X$, $v$ for that of a test $Y$ of rank $r\le n/2$, and use the binary residue field throughout. Center a row of level below one by unramified twisting. For either sign of $n=hs\pm1$, first identify the inertial classes by the relevant primitive character $H_X$ or $K_X$. The preceding standard calculation gives the same $n$th power on both sides. At the present additive conductor an unramified twist of prime value $z$ multiplies the standard epsilon factor by $z^s$ and its phase $W$ by $(z/|z|)^s$. Between centered lifts $z^n=1$, so the phase multiplier is $z^s$. The coprimality of $n,s$ implies that the $n$ centered lifts are distinguished by this phase. Match by the phase and extend by unramified twists. This is independent of the choice of centering.

All comparisons below have unequal levels by coprimality. We can use the normalized ratio with the shallower row first, since the shallower determinant in the comparisons will be unramified. In particular we only need the ordinary standard factor of a deep test even when its own determinant is wild.

\subsection{Rank \texorpdfstring{$hs+1$}{hs+1}}
There is no test in the open interval $(s/n,1/h)$. Indeed if $r-hv=a\ge1$, then $sr-nv=sa-v>0$ in the rank range. Above $1/h$ the ratio is one by Theorem~\ref{w38:thm:cut}. At $1/h$ it is $H_X(f)$ and the preceding induction identifies $f$. Below $1/h$ a tame test gives ratio one. For a positive test level below $1/h$ we claim
\begin{equation}\label{w38:eq:lower}
                         R(Y,X)=H_{Y,h}(A),
\end{equation}
where $A$ is the high polynomial of $X$ from \eqref{w38:eq:plusmodel}. Indeed $2v/a<s$, since $2r\le hs+1$ and $a\ge1$ imply $2v<s$.

On the arithmetic side iterate \eqref{w38:eq:recursion} $h$ times, resetting before the last step. The wild output of the deep entry is the line with principal character $H_X^{-1}$ up to unramified twist. The other virtual term has rank zero, determinant $\Delta$ trivial on the prime, and breaks at most $v/a$. The high digits linearize the line for the constant-coefficient character by $u^{-s}A(u)$. The change from $du$ costs no factor since $\Delta(u)=1$. By \cite[Theorem 4.6 and Lemma 4.7]{w38:DH} the answer is $\Delta(A^{-1})$, proving \eqref{w38:eq:lower}. All initial levels are below one.

On the split side let $B$ denote the parameter of $Y$ with full polynomial $Z^r+\sum c_jZ^{r-j}$. In \eqref{w38:eq:matrix} the dual parameter of $X$ is $-\beta$. After removing the scalar the forward unit is $A(tB^h)$ to the required precision. The omitted monic term has shift $(sa-v)/r>v/r$ and changes of binary signs cost at least one additional digit. In the reverse translation write $j=hi+c$, $1\le c\le h$. The shift multiplied by $n$ satisfies
\[
 js-n\lfloor jv/r\rfloor\ \ge\ cs-i,\qquad i\le\lfloor(s-1)/2\rfloor.
\]
Here $\lfloor jv/r\rfloor\le i$ and $j\le r$. Every term is strictly beyond the half cut and $c\ge2$ is invisible. The first term cancels the frame. The others read the traces of $x^{-i}$ with coefficients $t^i c_{hi+1}$. The relation
$x(x^s+t^{N+s})^h=tA(x)^h$ gives
$\overline{\Tr(x^{-i})}=h p_i(A)$ by taking the logarithmic derivative of the reciprocal polynomial through these degrees. This gives precisely the logarithmic factor of \eqref{w38:eq:boundary} and proves \eqref{w38:eq:lower}.

To identify $H_{Y,h}$ put $J=\lfloor v/a\rfloor$. For $J>0$ it suffices to compare regular boundary probes through degree $\lceil J/2\rceil$. Indeed the polynomials of degree at most $l$ generate through degree $2l$, since for $l<j\le2l$ the quotient
\[
                \frac{(1+T^l)(1+T^{j-l})}{1+T^l+T^{j-l}}
\]
has leading increment $T^j$. For $a\ge2$ one has $2h\lceil J/2\rceil\le r$. For $a=1$ use $l=\lfloor v/2\rfloor$ instead. The only possibly missing final digit is forced by binary primitivity. These tests are among the assumed smaller comparisons, and their polynomials have been identified. This proves the plus case.

\subsection{Rank \texorpdfstring{$hs-1$}{hs-1}}
For $s=2$ this is the plus construction with $h-1$ in place of $h$. At $h=2$ the sole test rank is one and the required linear digit is unique. Hence take $s\ge3$. Below $1/h$ the ratio is one by Theorem~\ref{w38:thm:cut}. At $1/h$ use $K_X(g)$, including repeated orbits, with the now identified reciprocal polynomial. Above $1/(h-1)$ apply the same cut theorem with $h-1$.

In the open interval between the two reciprocals write
\[
 c=hv-r,\qquad 0<c<v,\qquad J=\lfloor v/c\rfloor .
\]
Since $h(2v-s)\le2c-1$, the inequality $2v\ge sc$ would imply $hs(c-1)\le2c-1$, forcing $c=1$ and $2v=s$. In particular $v/c<s$, so $Y$ is deeper than $X$. We obtain
\begin{equation}\label{w38:eq:minus}
 R(X,Y)=
 \begin{cases}
  K_Y(A),&2v<sc,\\
  K_Y(A)\,K_X(1+T^a/A)^{-1},&s=2a,\ v=a,\ c=1.
 \end{cases}
\end{equation}

For example, take $h=3$ and $s=8$. The last admissible rank
is $11$. In Figure~\ref{w38:fig:lattice} a single lattice point
inside the strip needs the extra factor in \eqref{w38:eq:minus}.
\begin{figure}[htbp]\hypertarget{w38:figure.5}{}
\centering
\begin{tikzpicture}[plate,x=28pt,y=21pt]
\fill[sea!12] (0,0)--(11,{11/3})--(11,5.5)--cycle;
\foreach \r in {1,...,11}{
 \draw[guide!22,thin] (\r,0)--(\r,6);
 \node[below] at (\r,-.03) {$\r$};}
\foreach \v in {1,...,6}{
 \draw[guide!22,thin] (0,\v)--(11,\v);
 \node[left] at (0,\v) {$\v$};}
\draw[->] (0,0)--(11.65,0) node[right] {$r$};
\draw[->] (0,0)--(0,6.52) node[above] {$v$};
\draw[sea] (0,0)--(11,5.5) node[right=5pt] {$r/2$};
\draw[sea] (0,0)--(11,{11/3}) node[below right=4pt] {$r/3$};
\foreach \i in {1,...,5}\draw[sea,fill=white] ({2*\i},\i) circle (2.35pt);
\foreach \i in {1,...,3}\draw[sea,fill=white] ({3*\i},\i) circle (2.35pt);
\foreach \r/\v in {5/2,7/3,8/3,9/4,10/4,11/5}
 \fill[ink] (\r,\v) circle (2.6pt);
\draw[rust,fill=rust] (11,4) ++(0,4pt)--++(4pt,-4pt)--++(-4pt,-4pt)--++(-4pt,4pt)--cycle;
\node[right=5pt,text=rust] at (11,4.16) {$(11,4)$};
\node[anchor=west,text=ink] at (.55,5.42) {$c=3v-r$};
\draw[guide!50] (.6,5.03)--(4.43,5.03);
\fill[ink] (.78,4.39) circle (2.6pt);
\node[right] at (1.12,4.39) {$K_Y(A)$};
\node[rust] at (.78,3.48) {$\blacklozenge$};
\node[right] at (1.12,3.48) {$K_Y(A)\,K_X(1+T^4/A)^{-1}$};
\end{tikzpicture}
\caption{The open strip $r/3<v<r/2$ at rank $n=23$. Each filled
circle satisfies $2v<8c$. The diamond at $(11,4)$ has $c=1$
and $2v=8c$. Open circles on the two boundary rays belong to
the separate endpoint calculations.}\label{w38:fig:lattice}
\end{figure}

\subsubsection*{Arithmetic calculation}
After $h-1$ steps the comparison is $(L+U)\otimes V$ at $u=0$, where $L$ has rank $s-1$ and slope $s/(s-1)$, $U$ is virtual tame of rank $1-s$, and $V$ has rank $v-c$ and slope $v/(v-c)$. The determinant of $L+U$ is one on $u$. Choose the affine lisse line $M$ on the $b$-line with local Fourier transform at infinity equal to $L$, adjusting the unramified factor so the equality is exact. The inverse principal character of $M$ at infinity is $K_X$. Put $x=1/u$, $J_0=\FT M$ on the $x$-line and $N=J_0-\operatorname{const}(J_0|_0)$. Its class at zero vanishes and the determinant at infinity is one on the prime by reciprocity. Thus $L+U-N_\infty$ is tame of rank zero and determinant one, since $k^\times$ is trivial. The tame twist theorem removes it against $V$.

Write $\mathcal V$ for the Katz extension by zero and $B=\FT\mathcal V$ on the $b$-line. Set $Q=B-\operatorname{const}(B|_0)$. The system $B$ is lisse on the finite line. At infinity its wild part has rank $c$ and slope $v/c$, the rest being tame. The determinant of $Q$ has value one on the prime $T=1/b$, with inverse principal character $K_Y$. Now
\[
 R(X,Y)=D(N\otimes\mathcal V)
       =D((\FT N)\otimes B)
       =D((\FT N)\otimes Q)=D(M\otimes Q).
\]
The first equality uses the product formula and the determinant on $u$ to pass to $dx$. The Parseval twist has zero Euler exponent. Inversion gives zero compact class for $\FT N$ since $N|_0=0$ virtually. This removes the constant part of $B$. Finally $\FT N$ is $M(-1)$ plus a punctual term killed by $Q|_0=0$. The Tate twist again has zero exponent, since $v/c<s$ and the comparison has rank zero.

At the pole the strict case uses \cite[Theorem 4.6]{w38:DH} with linearizer $T^{1-s}A(T)$ for $db=-T^{-2}dT$. This gives the first line of \eqref{w38:eq:minus}. At equality the wild part of $Q$ is a line $P$ of slope $a$. Normalize $P=P_1\chi$ with $P_1(T)=1$ and $\chi$ unramified. After tensoring by $M$ the change $P-P_1$ has the same epsilon value as $\chi-1$, since the unramified twist exponents of $MP_1$ and $M$ coincide. The remaining tame difference has trivial determinant and rank zero. Hence the ratio is the quotient of the leading determinant phases for $K_XK_Y$ and $K_X$. Both have the same high polynomial $A$ and $K_Y(1+T^a/A)=-1$. Writing $\xi=K_X(1+T^a/A)$, the quotient is
\[
                  K_Y(A)\frac{1-\xi}{1+\xi}=K_Y(A)\xi^{-1}
\]
because $\xi^2=-1$. This treats the endpoint without any extension of a strict twisting inequality.

\subsubsection*{Matrix calculation}
Use the dual model of $X$ with $\delta x^s=A(x)$, $x=t^{-1}\delta^{-h}$, and $x^n=tA(x)^h$, modulo arbitrarily deep errors if a perturbation is used. Denote the field character by $\theta$. For the dual test parameter $\rho$ with multiplicity $l$, put $u=t^{-1}\rho^{-h}$ and write $b_i=\overline{t^{-i}d_{hi-1}/d_0}$ using its full polynomial. Then
\[
 K_Y(C)=\theta_\rho(C(u))^l\,(-1)^{h\sum_{i=1}^J b_i p_i(C)} .
\]
For a forward index $j=hi-b$ with $1\le b\le h$, $\lceil jv/r\rceil\ge i$ and the shift in the field of $X$ is at least $bs-i$. Since $i\le\lfloor r/h\rfloor+1<s$, only $b=1$ can survive. There $\lceil(hi-1)v/r\rceil=i$ precisely for $ic\le v$. The forward value on the ordinary parameter $-\delta$ is therefore the value of $\theta$ at
\[
                1+A(x)^{-1}\sum_{i=1}^J b_i x^{s-i}.
\]
In the strict case the trace rule and $\overline{\Tr(x^{-i})}=h p_i(A)$ give the sign in $K_Y(A)$. The reverse unit is
$A((-1)^h u)-(-1)^n\rho u^s$ to the required precision. Signs on the binary digits make no difference since $1+c/r>v/r$. The extra term has shift $(sc-v)/r>v/r$, giving the result.

At equality $r=ha-1$, the test has one copy and $b_a=1$. Put $B(T)=\sum_{i=1}^a b_i T^{a-i}$. Divide the forward unit $1+x^a B(x)/A(x)$ by $1+x^a$. The strict increment multiplied by $\delta$ is congruent to $x^{-a}(B(x)-A(x))$ modulo the field prime. Its trace gives the exponent $h[T^a]B p(A)$, where $p(A)=-TA'/A$ and $[T^a]A p(A)=0$. Consequently the forward value is $\eta(-1)^{h[T^a]B p(A)}$ with $\eta=\theta(1+x^a)$. The reverse unit contributes $\theta_\rho(A(u))(-1)^r$, since $\rho u^a$ has residue one in a totally ramified field of degree $r$. The middle calculation for the reverse standard gives $\xi=(-1)^{ha}\eta$. Thus $(-1)^r\eta=-\xi=\xi^{-1}$, as required.

\subsubsection*{Identifying the smaller characters}
For $c\ge2$ one has $2h\lceil J/2\rceil\le r$. For $J=1$ use $v\ge c+1$, and for $J\ge2$ use $v-2\lceil J/2\rceil\ge(c-1)J-1\ge\lceil c/2\rceil$. The lower comparisons with regular reciprocal polynomials determine $K_Y$ as in the plus case. When $c=1$ both characters are primitive. Odd $v$ is settled by generation through $v-1$. At even $v$ generation through $v-2$ and agreement on the top leave just the value on $1+T^{v-1}$ to check. For $v=2$ the centered standard power separates the two characters. For $v=4$ write $A_Y=1+u_1 T$. The fourth power of the centered standard power is $-(-1)^{u_1}$ since $K_Y(1+T)^4=-1$. This recovers the missing bit. For $v\ge6$ test $Y$ against any already matched rank $2h-1$, Swan two row $Z$. The rank is allowed and $4<v$. The strict identity just proved on each side gives $K_Z(A_Y)$, with no need to assume equality of the two versions of $A_Y$. The character $K_Z$ is faithful on $G_2$, so the linear coefficients agree. This completes the identification.

\subsection{The upper reciprocal endpoint}
There remains the slope $1/(h-1)$ for the minus row with $s\ge3$. By the cutoff in Section~\ref{w38:sec:boundary}, $H_{X,h-1}$ sees only degree $\lfloor s/(s-1)\rfloor=1$. We claim
\begin{equation}\label{w38:eq:top}
 H_{X,h-1}(1+T)=(-1)^{A_1}=K_X(1+T^{s-1}).
\end{equation}
On the split side the increment $t(-\delta)^{h-1}$ has shift $s-1>s/2$ in the parameter field. Its strict phase reads $\overline{\Tr(x^{-1})}=hA_1$, and the logarithmic term at index $h$ adds $(h-1)A_1$. On the arithmetic side the last wild transform defining $H_{X,h-1}$ is $L$ above. The affine system $\FT M$ realizes $L$ at infinity. Reciprocity on $1+1/x$ identifies the inverse determinant there with the ratio of determinants of the stalks at $1$ and $0$. Those stalks compute the compact determinants of $M$ twisted by the linear Artin--Schreier character and of $M$ itself. The twist multiplies the label by the sign on the linear digit. Since $s\ge3$ it preserves $A$ and, at even $s$, the middle value as well. The Euler computation therefore gives $(-1)^{A_1}$. The mixed-characteristic argument of Section~\ref{w38:sec:boundary} applies also for $h=2$.

When $h\ge3$ the preceding polynomial induction with $h-1$ identifies the required polynomial. When $h=2$ only its linear coefficient is needed. In degree at least four the rank-two Swan-one probe is within half rank and its forward character at $h=1$ is the unique primitive character of $G_1$. It reads this coefficient. In degrees one through three use the lower maps of \cite{w38:Seven} in ranks at most three. Here only their wild-degree-one assignment on regular unramified line inductions is needed, as in \cite[Sections 13 and 17]{w38:R}. A repeated orbit in these degrees is linear and detected by the rank-one Swan drop. Any prescribed lower maps agree with these in the required ranks by induction using the local converse theorem \cite{w38:JL} and the standard and character tests. This last argument uses only the rank-two local input and the construction through rank three, included in the inputs for this case.

The equalities of the normalized ratios restore the full factors. The Euler factors are trivial, the common pair Swan is $\max(rs,nv)$, and the ordinary conductor adds $nr$. The twists and change of additive character now give the asserted equalities without centering. This proves Theorem~\ref{w38:thm:rows}.

\subsection{The plus family at \texorpdfstring{$h=1$}{h=1}}
The plus proof applies to $n=s+1$ provided the lower partners preserve the leading orbits of regular level-one unramified inductions of lines. Indeed a repeated orbit of degree $d$ is detected by the corresponding regular test, since its rank is at most half the repeated rank. At level one the drop follows on the last group and the first graded comparison. For the smaller positive levels $v<r\le(s+1)/2$ one has $2v<s$, and the lower-character argument applies with $h=1$. Over $\mathbf Q_2$ the comparison of a smaller row with a level-one probe uses Proposition~\ref{w38:prop:tr-twist} over its unramified digit field. Above level one use Theorem~\ref{w38:thm:cut}. The rank-two case has $s=1$, and the small perturbation of the trace in \eqref{w38:eq:plusmodel} has trivial additive phase. This covers both parities in this additional range.
\section{The two factors at a quadratic digit}\label{w38:sec:contact}

Take $F$ with binary residue field and put $E=F_2$, here denoting the unramified quadratic extension of $F$. Let $\sigma$ generate its Galois group. Suppose both arithmetic rows have level one with the same digit orbit of length two, in ranks eight and four. This is one of the cases isolated in \cite{w38:Orbits}. We first compute the two arithmetic factors. Section~\ref{w38:sec:odd} treats the corresponding matrix calculation for odd residual Swan conductor. Write the factors as functions of the complex variable and use the trace character over $E$.

\begin{proposition}
After choosing conjugates and a break-one line $\xi$ of one of the two digits, write
\[
 X=\ind_{E/F}(\xi U),\qquad Y=\ind_{E/F}(\xi^{-1} V),\qquad
         \rk U=4,\quad \rk V=2 .
\]
Both $U,V$ are irreducible of level below one. Put $P=U\otimes V^\sigma$ and $\lambda=\xi/\xi^\sigma$. Then
\begin{align}
 \gamma_F(X\otimes Y)&=\lambda_{E/F}(\psi)^{16}
        \gamma_E(U\otimes V)\,\gamma_E(\lambda P),\label{w38:eq:contact}\\
 \frac{\gamma_E(\lambda P)}
      {\gamma_E(\lambda)^7\gamma_E(\lambda\det P)}
   &=\prod_{D\subset P} H_{D,1}(1+T).\label{w38:eq:contact-other}
\end{align}
The product runs over irreducible summands counted with multiplicities and the character of a tame summand is trivial. In \eqref{w38:eq:contact} the induction constant has sixteenth power one. If the two residual levels sum to less than one then
\[
 \gamma_E(\lambda P)=
 \gamma_E(\lambda U)^2\gamma_E(\lambda V^\sigma)^4
 \gamma_E(\lambda)^{-8}.
\]
\end{proposition}

\begin{proof}
The representations arise from the digit spaces of Section~\ref{w38:sec:boundary}, choosing the same digit in the two rows. In residue characteristic two inversion preserves the leading additive digit. Restriction of the second induction to $E$ has its two conjugate summands. The projection formula gives the sum of the inductions of $U\otimes V$ and $\lambda P$. Induction of Euler factors and the epsilon induction rule give \eqref{w38:eq:contact}, since both inducing ranks are eight. The square of the induction constant for an unramified quadratic extension is one by the functional equation and the unramified permutation determinant.

The leading digit of $\lambda$ is $z+z^2=1$ for $z\in\F_4\setminus\F_2$. All summands of $P$ have level below one. Their determinants are tame. For tame lines $\chi$ the quotient $\gamma_E(\lambda\chi)/\gamma_E(\lambda)$ is multiplicative in $\chi$ by \cite[Theorem 4.6]{w38:DH}, using the virtual difference $(\chi_1-1)(\chi_2-1)$. Thus the determinant factors combine in \eqref{w38:eq:forward}, giving \eqref{w38:eq:contact-other}. Finally apply \cite[Theorem 4.9]{w38:DH} to the two rank-zero differences $U-4$ and $V^\sigma-2$ against $\lambda$. The strict sum condition is exactly the required gap inequality. All Euler factors in this last comparison are one.
\end{proof}

\subsection{Removing the residual sum restriction}

In fact the last factorization holds over the whole residual range.
This matters at $3/4$ and $1/2$, where the strict sum argument cannot
apply. Here and below we use equality of meromorphic functions.

\begin{proposition}\label{w38:prop:mixed}
Let $L$ be a line of break one over any of the local fields considered
above. Let $U,B$ be irreducible rows of ranks $u,b$ and of levels
strictly below one. On the arithmetic side
\begin{equation}\label{w38:eq:mixed}
 \gamma(LUB)\,\gamma(L)^{ub}
    =\gamma(LU)^b\gamma(LB)^u .
\end{equation}
The same formula holds on the split side with $LUB$ interpreted
as the pair of $U$ with the determinant twist $LB$. In particular the
arithmetic epsilon factor of $L(U-u)(B-b)$ is one.
\end{proposition}
\begin{proof}
Write $\chi,\rho$ for the two determinants or centers. They are tame.
For tame lines $\mu$ put $d(\mu)=\gamma(L\mu)/\gamma(L)$.
This is multiplicative by the Tate sum or \cite[Theorem 4.6]{w38:DH}
on two virtual tame differences. Let $f$ be the linear polynomial of
$L$. The polynomial of $LB$ is $f^b$. Indeed $B$ is trivial on the
last group at one. In split coordinates the twist imposes the scalar
leading symbol on all $b$ positions, since the determinant is linear
on increments strictly beyond the half index and the other coefficient
has smaller level. The dual test convention is the same in $f$ and $f^b$.
Tame twists preserve these polynomials.

Apply the endpoint law to $B$ against $L\chi$ and $L$. The two
evaluations of $H_{B,1}$ cancel. This gives
\[
 \frac{\gamma(LB\chi)}{\gamma(LB)}
 =d(\chi)^{b-1}\frac{d(\chi\rho)}{d(\rho)}
 =d(\chi)^b.
\]
Now compare $U$ against $LB$ and against $L$. Multiplicativity of
$H_{U,1}$ gives
\[
 \frac{\gamma(LUB)}{\gamma(LB)^u}
 =d(\chi)^b H_{U,1}(f^b)
 =\left(\frac{\gamma(LU)}{\gamma(L)^u}\right)^b .
\]
All Euler factors here are one. The same proof applies when one row
is tame, using its trivial endpoint character.
\end{proof}

For \eqref{w38:eq:contact} take $L=\lambda$, $B=V^\sigma$, and use
$\xi(t)=1$. The digit is one. In the conductor-two Tate sum,
summing over the first principal coefficient at a fixed residue
representative $w$ gives zero unless $\bar w=1$. Thus $d(\mu)=\mu(t)$
for tame $\mu$. Also $\lambda^\sigma=\lambda^{-1}$ and
$\lambda(-1)=1$, so $W(\lambda)^2=1$ by the functional equation.
Consequently
\[
 \gamma_E(z,\lambda P)=
 q_E^{8(1/2-z)}\det U(t)^2\det V(t)^4
 \begin{cases}
  1,&\Sw U\le 2,\\
  H_{U,1}(1+T^2),&\Sw U=3 .
 \end{cases}
\]
Indeed $H_{B,1}$ factors through $G_1$ and the same is true for
$H_{U,1}$ at Swan at most two. At Swan three its square on $1+T$
is its value on $1+T^2$ in $G_3$. This is a sign and depends only
on $U$. In the split quartic model of Swan three, its value is
$\psi_{k_E}(\overline{t^2 a_3})$. The logarithmic derivative vanishes,
$t^2\beta^2$ has shift $1/2>3/8$, and Newton's identity gives
$\overline{t^2\Tr(A^3)}=\overline{t^2a_3}$ by the valuation bounds.

In Figure~\ref{w38:fig:residual-square} we compare the strict sum condition
with \eqref{w38:eq:mixed} at the levels $a$ of $U$ and $\beta$ of $B$.
For $\beta=1/2$ the strict inequality fails at quartic Swan
conductors two and three.

\begin{figure}[htbp]\hypertarget{w38:figure.6}{}
\centering
\begin{tikzpicture}[plate,x=1pt,y=1pt]
  \fill[sea!11] (0,0)--(100,0)--(0,100)--cycle;
  \fill[rust!9] (0,100)--(100,100)--(100,0)--cycle;
  \draw[guide,densely dashed] (0,100)--(100,100)--(100,0);
  \draw[ink,->] (0,0)--(115,0) node[right] {$a$};
  \draw[ink,->] (0,0)--(0,115) node[above] {$\beta$};
  \draw[ink,line width=.8pt] (0,100)--(100,0);
  \node[sea] at (30,21) {$a+\beta<1$};
  \node[rust] at (71,81) {$a+\beta>1$};
  \draw[guide,densely dotted] (0,50)--(100,50);
  \node[below left] at (0,0) {$0$};
  \node[left] at (0,100) {$1$};
  \node[left] at (0,50) {$1/2$};
  \node[below] at (100,0) {$1$};
  \fill[sea] (25,50) circle (2.6);
  \fill[ink] (47.5,47.5) rectangle ++(5,5);
  \fill[rust] (75,53.6)--(78.6,50)--(75,46.4)--(71.4,50)--cycle;
  \draw[guide,->] (107,50)--(140,50);
  \begin{scope}[shift={(162,0)}]
    \node[ink] at (100,112) {Quartic $U$ against quadratic $B$ at $\beta=1/2$};
    \foreach \i in {1,2,3} {
      \draw[guide!55,densely dotted] (50*\i,13)--(50*\i,85);
      \node at (50*\i,93) {$\i$};
    }
    \node[anchor=east] at (-10,93) {$\Sw U$};
    \node at (0,93) {$0$};
    \draw[sea,line width=1.3pt] (0,66)--(100,66);
    \fill[sea] (0,66) circle (2);
    \draw[sea,fill=white,line width=1pt] (100,66) circle (2.6);
    \node[above,sea,fill=white] at (50,67) {Strict sum};
    \draw[ink,line width=1.3pt] (0,37)--(200,37);
    \fill[ink] (0,37) circle (2);
    \draw[ink,fill=white,line width=1pt] (200,37) circle (2.6);
    \node[above,ink,fill=white] at (100,38) {Endpoint law};
    \fill[sea] (50,13) circle (2.6);
    \fill[ink] (97.5,10.5) rectangle ++(5,5);
    \fill[rust] (150,16.6)--(153.6,13)--(150,9.4)--(146.4,13)--cycle;
    \node[left] at (-10,0) {$a$};
    \foreach \i/\s in {0/0,1/{1/4},2/{1/2},3/{3/4},4/1}
      \node at (50*\i,0) {$\s$};
  \end{scope}
\end{tikzpicture}
\caption{The diagonal $a+\beta=1$ bounds the strict sum argument.
The endpoint law covers the entire square $0\le a,\beta<1$.
For $L=\lambda$ the diamond marks the case with the extra factor
$H_{U,1}(1+T^2)$.}
\label{w38:fig:residual-square}
\end{figure}
\raggedbottom

\begin{corollary}\label{w38:cor:larger}
Let $L$ be an irreducible Weil row of level $y>0$, and let $U,B$ be irreducible Weil rows of ranks $u,b$, respectively.
If the levels of $U,B$ are $a,\beta$ with
$a<1/h\le y$, $\beta<y$ for some positive integer $h$, then
$\eps(L(U-u)(B-b))=1$.
\end{corollary}
\begin{proof}
The character $\chi=\det U$ is tame. The differences $\chi-1$ and
$B-b$ have gaps with sum at least $y+(y-\beta)>y$ against $L$.
By \cite[Theorem 4.9]{w38:DH} this gives
$\gamma(LB\chi)/\gamma(LB)=(\gamma(L\chi)/\gamma(L))^b$.
By multiplicativity it remains to show $R(U,LB)=R(U,L)^b$.
All summands $D$ of $LB$ have level $y$. If $1/h<y$ both sides
are one by Theorem~\ref{w38:thm:cut}. At equality we claim
$\prod_D f_D=f_L^b$, with multiplicities, for the transformed
polynomials in Section~\ref{w38:sec:boundary}.

At $h=1$ restriction to the last positive group gives this directly.
For $h>1$ use $\operatorname{Hom}(L^\vee\otimes D,B)\ne0$. It gives
a strict Swan drop from $y\dim L\dim D$ since every break is at most
$y$ and the quotient has smaller break. There is likewise a drop
for $L^\vee\otimes L$. Use length-one transfer if needed. Apply the
equal-level Swan identity in Lemma~\ref{w38:lem:rec} with the same first
row $L^\vee$ in both comparisons. The drop persists under a step:
for rows $A,C$ of equal level $x<1$ the virtual Swan on the left is
$\Sw(AC)-\dim A\,\Sw C$, and on the right it is
$\Sw(A'C')-\dim A'\,\Sw C'$ since the remainder of the first
transform is tame of rank $-\dim A'$. No epsilon comparison at equal
levels is used. After $h-1$ steps the level is one. A drop there means
that opposite digits meet. Since each row has one orbit of digits,
each transformed $D$ has the same digit orbit as the transformed
$L$, with possibly different multiplicity. Its polynomial has degree
$\dim D/h$. Summing degrees proves the claim, and the endpoint
character proves the identity.
\end{proof}
\section{Arbitrary multiplicity on small wild orbits}\label{w38:sec:mult}

We use residue characteristic two and hypotheses PP1--PP3 of
\cite[p.~6]{w38:R} in degrees one and two over finite tame extensions,
including the equal rank-two comparison. For the latter input see
\cite[Theorem 25.2.21]{w38:Q}. We call $r=d[D:F]$ the full degree of a
wild orbit, where $d$ is the dimension of one constituent on wild
inertia and $W_D$ its stabilizer. Equivalently $r$ is the sum of the
dimensions of the distinct constituents, each counted once.

\begin{theorem}\label{w38:thm:mult}
In every multiplicity and at every conductor the orbits of full degree
$r\le 2$ admit bijections onto the corresponding endo-classes. They
preserve determinants as centers and commute with unramified twists.
Any two rows so constructed have matching ordinary pair factors.
If a compatible system as in Theorem~\ref{w38:thm:rows} is given through
rank $N$, the construction agrees with it on these orbits and matches
all of its tests through $N$, even above half the rank of the new row.
\end{theorem}

The rank bound in \cite[p.~105]{w38:R} prevents applying Theorems 18.1 and
21.2 there directly in large multiplicity. We give the argument from
the local calculations. We use Theorem A only through rank three.

\subsection{The one-copy data}
Use \cite{w38:R} Theorem A with $p=2,k=1$ and its construction through rank three. \cite{w38:R} Sections~13, 14 and 23 identify the wild orbit with an oriented endo-class $\Theta$, of degree $r$ and tame parameter field $D$, and the one-copy image with the type normalized in \cite{w38:R} Proposition 18.15. These uses are within the bound. Choose an extension $\eta$ of the wild constituent, write
\[
 U=\operatorname{Ind}_{D/F}\eta,\qquad
 T(\tau)=\operatorname{Ind}_{D/F}(\eta\otimes\tau),
\]
and let $\tau$ range over irreducible tame representations of $W_D$ of degree $m$. \cite{w38:R} Theorem 2.2 parametrizes exactly this arithmetic orbit in rank $rm$. Write $K$ for the oriented parameter field with $[K:D]=d$ totally ramified. For $r=2$, either $D=F$ and $d=2$, or $D/F$ is unramified quadratic and $K=D$. For $r=1$, remove the common scalar by opposite twists.

Let $\tau=\operatorname{Ind}_{D_m/D}\chi$ from the unramified extension and let $\lambda_*,r_*$ be the one-copy finite label and simultaneous field scalar. Take precisely \cite{w38:R} (21.1)--(21.2), in the dyadic form
\[
 \lambda_m=(\lambda_*\circ N_{k_m/k})\bar\chi^{\,d},
 \qquad r_m(y)=r_*(y)^m(\det\tau)(N_{K/D}y).
\]
Here $k=k_K=k_D$. The quadratic residue character in the formula is trivial in residue characteristic two. The prime value still includes the unramified induction sign $(-1)^{m-1}$ in $\det \tau$. Erasing this sign at even $m$ would change the extension. The orbit lengths are preserved because raising to $d$ is a residue Frobenius power. The prime action varies bijectively since $v_D(N_{K/D}\varpi_K)=1$. The central calculation of \cite{w38:R} Lemma 21.1 gives
\[
 \omega_{\Pi(\tau)}(z)=(\det U)(z)^m(\det\tau)(z)^d=\det T(\tau)(z)
 \quad(z\in F^\times).
\]
This proof uses the local type statement \cite{w38:R} 16.1 and compatible simultaneous action of Lemma 16.6 in arbitrary multiplicity. Unramified twisting follows by restriction to $D$ and norm transitivity. If $\eta$ is changed by a tame line, the one-copy scalar changes by the norm pullback by Corollary 18.16 in the bounded construction. This cancels the inverse change in the tame multiplicity factor, including its finite label. Thus this is a bijection on the fixed class as in \cite{w38:R} Lemma 21.1 and the choice check on page 172.

In particular the image of $T(\mu)$ for a tame \emph{line} $\mu$ over $D$ is the actual rank-$r$ one-copy image. This includes $\mu=\det\tau$. When $D\ne F$, this uses Corollary 18.16 with the correctly oriented field. Arbitrary character twists on the ground field alone would not identify the residue labels of all such lines.

\subsection{Same orbit by determinant interpolation}

Fix $\tau,\nu$ of dimensions $a,b$ and put $Z=\tau\otimes\nu^\vee$. We use the second argument dualized. Normalize $\psi_F$ to conductor one and residue character the absolute trace, and $\psi_D=\psi_F\circ\operatorname{Tr}_{D/F}$. In the two models let $E(\tau,\nu)$ be the epsilon factor over $F$, including its whole complex variable, divided by $\varepsilon_D(Z,\psi_D)$. On \emph{both} sides we obtain
\[
 \boxed{\quad E(\tau,\nu)=
 E(1,1)^{ab}
 \left(\frac{E(\det\tau,1)}{E(1,1)}\right)^b
 \left(\frac{E(1,\det\nu)}{E(1,1)}\right)^a.\quad}                 \tag{I}
\]
All three entries on the right are rank-$r$ by rank-$r$ comparisons with the same one-copy choice. \cite{w38:R} Theorem A identifies them, so (I) is sufficient.

\smallskip\noindent\emph{Arithmetic proof.}

The wild-invariant summand is $\operatorname{Ind}_{D/F} Z$. This follows from Mackey and Schur since different conjugates of the wild constituent are inequivalent. Its Euler factor is $L_D(Z)$, and the positive-break complement has no Euler terms.

For (I) expand using $R_1=\tau-a$ and $R_2=\nu-b$ in the virtual tame representation ring. The constant term is $ab$ copies of $\operatorname{End} U$. In the first linear term use induction in dimension zero and the projection formula to obtain $b$ copies of
\[
 R_1\otimes (\eta\otimes U^\vee|_{W_D})=R_1\otimes(1+Y).
\]
Here $Y$ has no wild invariants. The second linear term similarly gives $a$ copies of $R_2^\vee\otimes(1+Y^\vee)$. On each Mackey field the mixed change has a tame tensor of two virtual rank-zero changes. Its determinant is trivial. On every positive-break summand the variation is therefore one by the tame determinant rule \cite{w38:R} (21.8), equivalently Deligne--Henniart 4.6. The dimension-zero inductions introduce no constants. The scalar terms together vary by $Z-ab$ over $D$ and are precisely removed by the denominator in $E$. Finally $R_1$ can be replaced in the first positive-break term by $\det\tau-1$ since the two rank-zero changes have the same determinant. The other change is replaced by $(\det\nu)^\vee-1$. This proves (I), including the dual in the second slot. These positive-break variations have zero virtual conductor so the calculation holds for the full epsilon functions.

\smallskip\noindent\emph{Split proof.}

For $r=1$ opposite determinant twists remove the common scalar and \cite{w38:R} Proposition 21.5 gives the entire result. Suppose $r>1$ and $a\ge b$. \cite{w38:R} Theorem 16.2 is a local comparison on a fixed simple character with unrestricted multiplicities. In its depth-zero pair the two undualized factors have the same one-copy twist $r_*$, which cancels after dualizing the second. The finite correction at two is trivial. Under \cite{w38:R} Proposition 21.5 the two factors before this common twist are the unramified inductions over $K$ with tame inducing characters pulled back by the norms $K_j/D_j$, where $j=a,b$. The prime sign in the depth-zero correspondence cancels the one in $\det\tau$ and $\det\nu$, exactly as in \cite{w38:R} pp. 161--162.

Write $\ell_F$ for the last coefficient on the powers basis and choose $C_F\in K^\times$ so that $\psi_F(\ell_F(C_F x))$ has conductor one and the same residue character as $\psi_D$. At this normalized additive character the depth-zero pair gives exactly $L_D(Z)$ and $\varepsilon_D(Z,\psi_D)$. Indeed on each unramified Mackey term of degree $\operatorname{lcm}(a,b)$ the residue label is the $d$th power of the $D$-label and the absolute trace additive character is invariant under this Frobenius power. The unramified prime values agree by the norm of valuation one for a totally ramified field. This handles unramified Euler terms and the induction signs as well. The argument works also for inseparable $K/D$ by the polynomial norm.

Set $A=N_{K/D} C_F$ and $\delta=(\det U)(-1)^{r-1}$. Replacing the normalized character by $\psi_F\circ\ell_F$ and keeping the exterior sign in \cite{w38:R} (16.1) gives
\[
 E_{\rm split}(\tau,\nu)
  =\delta^{ab}|A|_D^{-ab(s-1/2)}
          (\det\tau)(A)^{-b}(\det\nu)(A)^a .
\]
For the sign, $(\det T(\nu))(-1)=(\det U)(-1)^b$ because $\det\nu$ is tame and $-1$ is a principal unit at two. The wild determinant of $U$ need not kill $-1$. This explicit expression obeys (I). The case $a<b$ follows by reversing the two rows and using duality with the inverse additive character. Unequal multiplicities have trivial Euler factors and the centers agree. Additive covariance restores any additive character.

This establishes the common-orbit comparison with no need to identify $A$ independently. An alternative is \cite{w38:R} Proposition 21.8, whose proof uses the supplied degree $d\le r$ over the tame fields $D,N$, as confirmed on p. 162, followed by replaying Sections~21.6--7. Interpolation avoids both that proposition and the independent adjoint sign calculation in Lemma 21.6.

\subsection{Disjoint replacement in arbitrary multiplicity}

For $W$ of a different wild orbit compare $T(\tau)$ with $W^\vee$. Put
\[
 U'=T(\det\tau),\qquad
 T^\circ=(m-1)U\oplus U',\qquad
 \Pi^\circ=\Pi(1)^{\times(m-1)}\times\Pi(\det\tau).
\]
On the Weil side $\tau-(m-1)-\det\tau$ has rank zero and trivial determinant. The tensor $\eta\otimes W^\vee|_{W_D}$ has no wild invariants. The projection formula and tame variation therefore give equality on replacing $T(\tau)$ by $T^\circ$ as in \cite{w38:R} 18.17.

The corresponding split lemma concerns \emph{any} supercuspidal of different endo-class in the second undualized slot. Here is the local argument needed beyond the standing rank range of \cite{w38:R} Section~18.

Twist to unitary representatives. For each individual comparison take the finite list consisting of the two aligned presentations and the generic product. Choose the cut $a_0>0$ below every positive distance, with $ma_0$ below the positive gaps, $2a_0<Q_\beta$, $ma_0<1/e_K$ and $\operatorname{den}(e_K a_0)>2m$, imposing also the analogous inequalities in the test slot. These hold simultaneously for a sufficiently small reciprocal of a large prime. No cut uniform in the test conductor is necessary.

Use the local initial-space argument \cite{w38:R} 18.18, pp. 125--130. Its inequalities control offsets, neighboring shears, Heisenberg multiplicity one, the lifting of field translations and the projector identity (7.4). The support exhaustion uses the split conductor and norm computation of \cite{w38:R} Section~7. As explained on p. 172 these inputs precede the comparison with the Weil side. None requires a correspondence of rank $rm$ or a supplied comparison for the test. This is the unrestricted split calculation also replayed on p. 178 in the proof of Lemma 25.2.

For occurrence on the repeated cuspidal take upper fixed Heisenberg vectors and the finite regular Whittaker line, using Lemma 16.6 also over the field of two elements. In the lower parabolic product take sections supported on the parabolic times the initial strict group. On the intersection the lower off-diagonal character is trivial and the modulus is one. The two initial modules thus have the same tensor of diagonal weak actions, with all other entries in the strict group. The same initial-space construction applies to the test.

If $x=g(\beta)\ne0$ with $\deg g<r$, the action of $g(A)$ on these modules is the action of $xI_m$ by the triangular calculation of \cite{w38:R} 18.18(ii). On the repeated module this is
\[
 r_*(x)^m(\det\tau)(N_{K/D}x) T_1(x)^{\otimes m}.
\]
  On the parabolic sections the modulus is one because the diagonal determinant absolute values are equal, and the $m-1$ original copies plus the single altered copy give this same operator by the one-copy tame twist law. This checks the entire translation character including a prime, even if $m$ is divisible by two. The centers agree. Thus the translation quotient of \cite{w38:R} 18.18(iii) is one. Functional equation gives the other order, and unramified shifts restore the arbitrary representatives.

The split proof just used the calculations underlying \cite{w38:R} 18.18--19. It would be insufficient to appeal to the rank-bounded conclusion of \cite{w38:R} 18.1. For a disjoint test both Euler factors are one. Consequently it remains only to compare $U$ and $U'$ separately with that test.

\subsection{Identification with any preassigned lower system}

First the lower maps commute with contragredients. Induct on rank using the functional equation with the inverse additive character, duality already established for each smaller test, the determinant law, lower surjectivity, generic multiplicativity and the local converse theorem as in \cite{w38:R} 15.5--6. Likewise they agree with \cite{w38:R} Theorem A through $\min(3,N)$ by uniqueness against the common half-rank tests. There is no use of a full all-pairs identity on the prescribed lower system.

For $r\le2$ the needed one-copy comparison against a test of any rank $t\le N$ now holds. If $t\le3$, use Theorem A. If $t\ge4$, then $2r\le t$, so the prescribed system already supplies it. In the latter case $N\ge4$, so the one-copy partners are already prescribed. These observations apply equally to $U'$.

Induct on $n=rm\le N$ to identify the whole prescribed fiber. For a test of rank $t\le n/2$, use its \emph{dual} as the undualized variable $W$. If its orbit coincides, its image is the constructed one by induction, and the interpolation compares the factors. Otherwise its image is outside the class $\Theta$ by injectivity and exhaustion of that class at rank $t$ by the preceding induction. When $r\nmid t$ the class cannot occur by divisibility. The replacement above and the one-copy comparison now give the factors. The constructed and prescribed images have the same center and match every generic test through half rank by surjectivity and \cite{w38:R} 15.5. The local converse theorem \cite{w38:JL} identifies them. Exhaustion here is essential since injectivity on its own would not exclude a stray image in the same endo-class.

Once all these fibers are known through $N$, the same two cases apply for \emph{every} $t\le N$ against any newly constructed multiplicity. All comparisons are ordinary after the lower duality check. The standard and Swan requirements follow from the rank-one test. For pairs of newly constructed rows in these fibers, disjoint replacement can be made in both slots and reduces to Theorem A. On a common orbit the interpolation suffices. These last assertions initially use the second slot dualized. 

In fact duality of the entire constructed locus follows by local converse even without any larger prescribed system. Induct on the multiplicity of $T=T(\tau)$. The one-copy case is known, and the dual class corresponds to the dual wild orbit by that case. Compare $\Pi(T^\vee)$ with $\Pi(T)^\vee$ against any split supercuspidal $Z$ of rank at most half. Here $\Pi(T)$ denotes the construction applied to the parameter $T$. If $Z$ has class $\Theta$, write $Z=\Pi(W)$ by exhaustion of this class. Its smaller multiplicity gives $Z^\vee=\Pi(W^\vee)$ by induction. Apply the same-orbit comparison to $T^\vee,W^\vee$ and to $T,W$, dualizing the second slot in each, and use the functional equation on the latter comparison. If $Z$ is outside $\Theta$, use the split replacement on $\Pi(T^\vee)\times Z$ and the reversed dual of the replacement on $\Pi(T)\times Z^\vee$. The two products coincide since the dual presentation uses $\eta^\vee,\tau^\vee$ and $(T^\vee)^\circ=(T^\circ)^\vee$ at the level of one-copy factors, where duality holds. This argument needs no arithmetic partner for $Z$ outside the class. The centers agree, so local converse proves duality. This gives ordinary comparisons for arbitrary pairs of the constructed rows.
This proves Theorem~\ref{w38:thm:mult}.

\begin{corollary}\label{w38:cor:sixty}
For binary $F$ the quadratic digit at level one with a tame residual
quartic gives $60$ inertial families in rank eight matching every
test through rank four, without a conductor restriction.
\end{corollary}
\begin{proof}
Here $r=2$, $D=E$ is unramified quadratic and $m=4$. Through rank four
take \cite[Theorem A]{w38:R} through three and \cite[Theorem I.1]{w38:Q} in
rank four with the same rank-two input. There are
$(4^4-1)-(4^2-1)=240$ regular characters over the degree-four residue
extension of the field of size four. Dividing by four gives the count.
The fixed digit representative has removed the ground Frobenius
ambiguity. Prime values vary by unramified twisting.
\end{proof}
\clearpage
\section{Quadratic digits with odd residual Swan conductor}\label{w38:sec:odd}

We now compare the actual split factors at the two unequal residual
levels of Section~\ref{w38:sec:contact}. The formulas in this section use
the local type and projector calculations of \cite[Sections 6, 7, 16
and 18]{w38:R}. We take the lower maps through four over the relevant
fields as in Corollary~\ref{w38:cor:sixty}. Their use includes the
comparisons of ranks two by two and four by two.

\begin{theorem}\label{w38:thm:odd}
Let $F$ have residue field $\mathbf F_2$, let $E/F$ be unramified
quadratic, and fix a break-one line $\xi$ over $E$ whose digit has
orbit length two. For every irreducible rank-four row $U$ over $E$
of Swan conductor one or three, the parameter
$\ind_{E/F}(\xi U)$ has a rank-eight supercuspidal partner with the
prescribed center and all pair factors against tests through rank four.
The assignments are injective for a fixed digit representative and
commute with unramified twists. They account for $9+144=153$ inertial
families.
\end{theorem}

Let \(F\) have residue field \(\mathbf F_2\), \(E/F\) be unramified quadratic with automorphism \(\sigma\), \(t\) a common uniformizer, \(\psi\) of conductor ideal \(\mathfrak p_F\), and \(\psi_E=\psi\circ\operatorname{Tr}_{E/F}\). Write
\[
 \Gamma_L(C,D)=\gamma_L(s,C\times D^\vee,\psi_L)
\]
for \emph{split} factors. Take \(\alpha=t^{-1}\zeta\), where \(\zeta\) is a primitive cube root in \(E\). Let \(\xi\) be any unitary character of \(E^\times\) acting on \(1+\mathfrak p_E\) by \(1+u\mapsto\psi_E(\alpha u)\). Put \(P=P_\alpha=(Z-\alpha)(Z-\alpha^\sigma)\).

For \(d\in\{2,4\}\) and \(0<u<d\) relatively prime to \(d\), let \(I=\xi\pi\), where \(\pi\) is a rank-\(d\) supercuspidal over \(E\) of Swan \(u\). We give a type \(X(I)\) on \(\mathrm{GL}_{2d}(F)\) and prove, on the indicated local inputs, that for two such rows \(I,J\) with \emph{different} residual levels,
\[
 \boxed{\Gamma_F(X(I),X(J))
     =\Gamma_E(I,J)\,\Gamma_E(I,J^\sigma).}                         \tag{D1}
\]

Both $3/4$ against $1/2$ and $1/4$ against $1/2$ occur. For the ordinary pair of Section~\ref{w38:sec:contact} use $I=\xi\pi_U$, $J=\xi\pi_V^\vee$ and dualize the second ground row. Formulas (7.1)--(7.13) cited below refer to \cite{w38:R}.

\subsection{The type and the prime action}\label{w38:odd:1}

It suffices to take unitary data. Write \(y=u/d\). The coprime minimal type of \(\pi\) uses a totally ramified degree-\(d\) field \(K=E[\beta]\), \(v(\beta)=-y\). All valuations here extend \(v(t)=1\). The degree assertion follows also from the denominator of \(y\), since the ramification index divides the rank. The radical index \(u\) is odd. In particular the extended type for \(I\) on the field is a character \(\Lambda_I\) of \(K^\times\), incorporating the twist \(\xi\circ N_{K/E}\). Put
\[
 A=\alpha+\beta,\quad Q(Z)=N_{K/E}(Z-A),\quad P_A=QQ^\sigma,
 \qquad T=P(A)=\beta(\alpha-\alpha^\sigma+\beta).
\]
The residue of \(tA\) gives the quadratic unramified subfield, so \(F[A]=K\). At the first change the coefficient is \(\alpha\) of critical depth one. At \(y\) the graded return of \(P(A)\) has denominator \(d\) and nonzero \(d\)-th power on the cyclic basis. Its degree is \(d\) over the preceding graded field since its first \(d\) powers have distinct value classes. This is the full final change, as in \cite{w38:R} Sections~6.3--6.5. Equivalently, in the decomposition of \(F\)-linear endomorphisms into \(E\)-linear and \(\sigma\)-semilinear maps, the leading commutator with \(A\) on the latter is multiplication by \(\alpha-\alpha^\sigma\) of shift \(-1\). On the former it is the minimal commutator with \(\beta\) at \(y\).

Choose the simple character over \(F\) by the strict recursion from \(\alpha\) at \(y\) and the field character \(\Lambda_I|_{U_K^1}\). On the \(E\)-linear strict subgroup this requires the determinant character of \(\xi\) times the linear perturbation by \(\beta\), exactly the restriction defining \(I\) by trace transitivity. This checks the intersection with the field. The choices and transfer here are \cite{w38:R} (6.2), Lemma 6.9 and Section~6.7. In particular neither a norm to \(F\) nor squaring is used on the principal character of \(K\).

We specify the extension on field translations explicitly. For the one-copy Heisenberg representation \(\eta\), the only quotient \(J^1/H^1\) comes from the degree \(1/2\) semilinear maps. Indeed the \(E\)-linear cutoff \(y/2\) misses the lattice \((1/d)\mathbf Z\), and the remaining cutoff is the weak versus strict boundary at \(1/2\) for the scalar predecessor of \(\alpha\). This is the recursion in \cite{w38:R} pp. 23, 35 and Lemma 28.2, here with vanishing new grade. Use \(P\)-blocks numbered \(0,\ldots,d-1\), with weights \(-i(1+y)\), and on each block the basis \(1,\alpha\) over \(F\). In the ordinary powers quotient these basis elements mean \(P^i,ZP^i\). Their identification with \(T^i,\alpha T^i\) in the actual \(E\)-linear coordinates has identity graded map since \(v(A-\alpha)=-y>-1\). Thus the semilinear quotient consists of one slot
\[
       i\longrightarrow i+d/2\pmod d
\]
for each \(i\), with coefficient in \(k_E\). The congruence follows from \(u\) odd and invertible modulo \(d\).

For the graded semilinear maps \(x\) set
\[
 D(x)=\psi(-\operatorname{tr}_F(A X))\,\eta(1+X)
\]
using a lift \(X\) of degree at least \(1/2\). This is independent of the lift with the given symbol. A change of degree \(>1/2\) is strict for the predecessor of level one, and its linear trace cancels, with the mixed product above degree one. The law is
\[
 D(x)D(x')=\psi(\operatorname{tr}_F(A X X')) D(x+x').
\]
Only opposite slots pair. For two opposite semilinear coefficients the commutator pairing is the residue trace pairing with nonzero coefficient \(t(\alpha-\alpha^\sigma)\), up to the invertible slot scalings. Indeed the two compositions have coefficients \(c\,\sigma(c')\) and \(c'\,\sigma(c)\). Taking the trace of their difference after multiplication by \(\alpha\) gives the assertion. Thus each of the two slots is paired perfectly with its opposite, and different pairs commute. On a set of slots containing just one from each pair the representation is additive. The corresponding fixed space is a line by Heisenberg irreducibility. For the upper slots this is the Whittaker marked line, since the lifts can be chosen strictly upper in the \(P\)-blocks and the trace removed is exactly the upper Whittaker character. Write \(e\) for a unit vector on it.

Each field translation \(b\) implements \(D(x)\mapsto D(bxb^{-1})\) on grades, without an extra character. The lift formula proves this because \(b\) commutes with \(A\). Implementers exist by the Heisenberg uniqueness theorem or by taking any extension initially. Principal units act by the prescribed character. For a residue unit choose the implementer fixing \(e\), which is possible since it preserves each slot. Denote by \(W\) the implementer of \(T\) normalized by \(\langle We,e\rangle>0\). The following two checks justify this normalization and its power.

The initial action of \(T\) is the cycle \(i\mapsto i+1\) on blocks, with invertible return coefficient. Thus each step replaces exactly one slot by its opposite in the moving polarization. The orthogonal projector onto the invariants of one slot is the average of its \(D\)'s. If \(P_+,P_-\) belong to opposite slots, then \(P_+P_-P_+=|k_E|^{-1}P_+\) by perfect pairing. The projectors for unrelated pairs commute. In particular neighboring marked lines have nonzero overlap.

Let \(P_j\) project to the \(j\)-th translated marked line. The product \(P_d\cdots P_1 e\) is a positive multiple of \(e\). To see this, group the factors by opposing pair. Each pair switches once and then switches back during a full cycle, and the preceding projector identity applies. On the other hand this vector is \(\langle We,e\rangle^d W^d e\), with the overlap positive real by choice. Hence \(W^d e=e\). The same overlap argument shows \(W\) commutes with the normalized residue implementers. Conjugation by one of them gives an implementer of the same substitution and the same positive overlap.

For $d=4$ we can see the change of polarization directly in
Figure~\ref{w38:fig:slots}. Number the slots cyclically so that the
initial two upper slots are $0$ and $1$.
\begin{figure}[htbp]\hypertarget{w38:figure.7}{}
\centering
\begin{tikzpicture}[plate,x=1pt,y=1pt]
\foreach \j in {0,...,4}{
  \begin{scope}[shift={({82*\j},0)}]
   \node[ink] at (0,53) {$P_{\j}$};
   \draw[sea] (0,-18)--(0,18);
   \draw[rust,dashed] (-18,0)--(18,0);
   \foreach \i/\tone in {0/sea,1/rust,2/sea,3/rust}{
      \pgfmathtruncatemacro{\d}{mod(4+\i-\j,4)}
      \ifnum\d<2\relax
        \fill[\tone] ({90-90*\i}:18) circle (3.8pt);
      \else
        \draw[\tone,line width=.8pt,fill=white] ({90-90*\i}:18) circle (3.45pt);
      \fi
      \node at ({90-90*\i}:29) {$\i$};
   }
   \ifnum\j<4\relax
    \draw[ink,-{Stealth[length=4pt]}] (31,15)--(51,15) node[midway,above] {$T$};
   \fi
  \end{scope}
}
\draw[guide!45] (-29,-41)--(357,-41);
\foreach \j/\l in {0/{0\leftrightarrow 2},1/{1\leftrightarrow 3},2/{0\leftrightarrow 2},3/{1\leftrightarrow 3}}
  \node at ({41+82*\j},-57) {$\l$};
\end{tikzpicture}
\caption{A slot with source $i$ has target $i+2$ modulo four. The solid
and dashed diameters join opposite slots. Filled dots select the
two slots whose invariants give the marked line. At each step
exactly one pair switches, and after four steps each has switched
twice.}\label{w38:fig:slots}
\end{figure}

Consequently there is a multiplicative family \(W_b\) on \(K^\times\) with these normalizations, trivial on \(t\) and principal units. Indeed \(v_K(T)=-(d+u)\), \(v_K(t)=d\) in integral \(K\)-units, and these integers are coprime. For the one relation \(T^dt^{d+u}\in\mathcal O_K^\times\), both proposed operators implement the same substitution and fix \(e\). Give the field translations in the extended type the action
\[
                     \Lambda_X(b)=(-1)^{v_K(b)}\Lambda_I(b) W_b.                \tag{D2}
\]
The sign here is the unramified quadratic character of the field line. It is trivial on \(t\) since \(d\) is even, and it is \(-1\) on \(T\) since \(d+u\) is odd. Its necessity will follow from (D4). This prescription extends \(\eta\) because it implements the conjugations and agrees on \(K^\times\cap J^1=U_K^1\). Take the usual compact induction of this extended maximal type. The center restricts as \(\omega_X=\omega_I|_{F^\times}\), appropriate since \(d\) is even. For the single predecessor let \(Z\) be the degree-two full type at \(\alpha\) with field action \(\Lambda_Z=\delta\xi\), where \(\delta\) is the unramified character of \(E^\times\) taking \(t\) to \(-1\). The same sign gives the permutation determinant on \(F^\times\). This line has no nontrivial weak quotient.

\subsection{The two calibrations}\label{w38:odd:2}

We claim
\[
 \begin{gathered}
 \Gamma_F(X(I),Z)=\Gamma_E(I,\xi)\Gamma_E(I,\xi^\sigma),\\
 \Gamma_F(X(I),1)=\Gamma_E(I,1),\qquad
 \Gamma_F(Z,1)=-\Gamma_E(\xi,1).
 \end{gathered}                                   \tag{D3}
\]
The equalities include the complex variable. First take phases at the central point. Use \cite[(7.9), (7.12)--(7.13), pp. 40--42]{w38:R}. At the meeting with \(Z\) the comparison map \(L'\) is projection onto block zero, evaluation modulo \(P\). The weak rectangle consists of maps \(v\) from that single block into the row. Modulo its strict rectangle there is only the semilinear slot from zero to \(d/2\). Choose representatives in this one block, so \(L'v=0\).

Here is a direct check of the reduction of the reverse integral to those representatives. For the scalar of the reverse translation \(S=P_A(\alpha)\) remove \(\Lambda_Z(S)^{-1}\). The remaining pointwise expression has the phase of the graph times the two weak evaluations at \(1+vL'\) and \((1+L'v)^{-1}\). For \(v=v_0+h\) with \(v_0\) one of the representatives and \(h\) strict,
\[
 1+vL'=(1+v_0L')\bigl(1+(1-v_0L')hL'\bigr),
 \qquad 1+L'v=1+L'h.
\]
The second row increment inside the product is strict by the bimodule property. The nonlinear correction in it, \(v_0 L'hL'\), has degree \(> (1+y)/2\). If \(L'h\ne0\) its degree on the column is in fact at least one, since the column is unramified and \(h\) has positive shift. Thus the correction lies above one and is invisible. The strict row character at \(1+hL'\) evaluates the predecessor determinant and the linear perturbation. Only the diagonal block \(L'h\) enters the former, since the other entries form a lower shear. The column inverse character cancels this diagonal character. The remaining linear term is \(\psi(\operatorname{tr}_F((L'A-\alpha L')h))\), cancelling the change in the graph. This proves invariance on these cosets. At \(v_0\) the graph term cancels the linear part of the row exactly, leaving \(D(v_0 L')\).

Use the marked vector \(e\) in the row. At this final critical cut the strict character is already present in the inducing space by the defining recursion, so the earlier projections do not change the evaluation. The reverse average is the upper marked functional on the projection of \(e\) to the opposite-slot invariants, positive by the projector calculation above. The forward value after removing \(-\Lambda_I(T)^{-1}\) also has positive phase, since it is the marked functional on \(W^{-1}e\). In particular neither vanishes. The sign \(\omega_Z(-1)^{2d}\) is one. Writing \(a(C)\) for the subleading coefficient of a monic polynomial, we get
\[
 \Gamma_F(X(I),Z)\big|_{s=1/2}
 = \psi\big(2d\,a(P)-2a(P_A)\big)\,
              \Lambda_I(T)^{-1}\,\xi(S).                              \tag{D4}
\]
In fact \(v(S)=-(u+d)\) is odd. The translation contributes \(\Lambda_Z(S)=-\xi(S)\). Its minus sign cancels the minus sign on the inverse of \(T\) in (D2). Omitting either unramified quadratic multiplier would reverse (D4).

Over \(E\) the matched meeting with \(\xi\) is at \(y\). There is no half grade since \(u\) is odd. The other meeting with \(\xi^\sigma\) is at one and has integral weights, again no half grade. On either strict rectangle the graph and linear characters cancel (at the matched meeting the two scalar determinant characters cancel as well). The product of the row translations is \(T\). The two column readings multiply to \(\xi(Q(\alpha)Q^\sigma(\alpha))=\xi(S)\) by conjugating the second reading. The monic terms agree with (D4) by trace transitivity. Both column signs are one since \(d\) is even.

The shifted conductor exponents in the first equality of (D3) are
$2(d+u)$ over $F$ and $u+d$ in total over $E$ by the resultant
valuations. This gives the full functions since $q_E=q_F^2$. For the
standard comparisons at one all weights are integral and the
rectangle is strict. The row translation $A$ has $v_K(A)=-d$ and
$tA$ is a unit, so its implementer fixes $e$. Thus the ground phase
is $\psi(-a(P_A))\Lambda_I(A)^{-1}$, which is the interior phase
by trace. For $Z$ there is the additional sign $\delta(\alpha)=-1$.
The exponents are $2d,d$ for the first standard comparison and $2,1$
for the second. The first equality of (D3) holds in reverse order
by the functional equation. The two interior center signs multiply
to one, and the ground ranks are even.

\subsection{An exact variation at two nonzero residual levels}\label{w38:odd:3}

Put the shallower residual row first. Use \(I,A,Q,d,u\) for it and \(J,B,R_0,e,v\) for the other, where \(R_0\) is the degree-\(e\) polynomial over \(E\), \(R=R_0R_0^\sigma\). Here \(e\) denotes the second rank over \(E\). Put \(z=v/e>y=u/d\), \(j=e+v\). Write \(X=X(I), Y=X(J)\), and \(N\) for the companion of \(P^d\) belonging to the normalized generic product of \(d\) copies of \(Z\). Thus \(P_A=QQ^\sigma\), \(P_N=P^d\). Put \(\Delta=A-N\) in the common ordinary powers basis. We get
\[
\begin{aligned}
 \frac{\Gamma_F(X,Y)}{\Gamma_F(Z,Y)^d}
 &=\psi\bigl(-2e(a(P_A)-a(P_N))\bigr) \\
 &\qquad{}\cdot\frac{\xi(R(\alpha))^d}{\Lambda_I(R(A))}
       \,\theta_Y\bigl(P_A(B)/P(B)^d\bigr),                          
\end{aligned}\tag{D5}
\]
where \(\theta_Y\) denotes the principal field character on the second line. This identity keeps the complete phase. The argument is related to \cite[Proposition 28.3, pp. 196--197]{w38:R}, but here a noncritical cut and the integral valuation of the translation allow direct evaluation of both rows. In particular there is no loss of odd-order roots.

\emph{Common cut.} Both ground meetings have predecessor \(\alpha\) and depth \(z\). The two first initial relations at this depth are nilpotent, the second is coprime to them. Indeed \(P(A)\) has shift \(-1-y>-1-z\) on the original line, and \(P(B)\) has shift \(-1-z\) with nonzero return. The powers presentations are those of \cite{w38:R} Sections~6.4--6.5 and pp. 37, 128. In the \(P\)-blocks at cuts \(c\in(y,z]\) the weights on either row are \(-i(1+c)\), \(0\le i<d\), with integral internal weights. The internal field here is unramified and the last-coefficient functional on \(1,\alpha\) has degree \(1\). The weak group at \(c\) uses the \(E\)-centralizer cutoff \(c/2\) and the previous cutoff \(1/2\), with strict inequalities for the strict group. Choose a rational \(c\) strictly between \(y\) and \(z\) whose reduced denominator is greater than \(2d\). An entry degree belongs to \(\mathbf Z+(i-i')c\). It cannot equal \(c/2\), since then \((2(i-i')-1)c\) would be integral. It cannot equal \(1/2\), since for \(i\ne i'\) this would make \(2(i-i')c\) integral, and the diagonal difference gives only integers. Therefore \(J_c=H_c\) on the common row space. This argument uses only the row. The terminal weak rectangle need not be strict.

\emph{Reverse evaluation.} Choose the same column data throughout and initial row vectors with Whittaker values one. For \(X\) take the marked vector of Section~\ref{w38:odd:1}. For \(N\) use the initial character space of \cite{w38:R} Proposition 18.18(i) and the lower-parabolic occurrence argument on p. 130. At \(c\) the two strict characters differ by
\[
 l(g)=\psi(\operatorname{tr}_F(\Delta(g-1)))
\]
because the predecessor and its transferred character are common. By the preceding equality of groups the projected Whittaker rows satisfy \(W_A(g)=l(g)W_N(g)\) on the whole weak group there. This propagates to \(z\). In fact at successive stages of \cite{w38:R} (7.3)--(7.4) write \(g=u_+g'\) with upper unitriangular first factor and the second in both successive weak groups. The two upper evaluations agree, and \(\Delta u_+=\Delta\) since \(\Delta\) has only a last column. Hence \(l(g)=l(g')\), as required. Inserting \(c\) into the finite subdivision is permissible by \cite{w38:R} pp. 38--39, 128.

The map \(L'\) of \cite{w38:R} (7.11) is unchanged because reduction is by the fixed column relation. At \(g=1+v_0L'\) the new factor \(l(g)\) cancels the graph change \(\psi(-\operatorname{tr}_F(L'\Delta v_0))\) pointwise. The ratio of the two column translations is \(G=P_A(B)/P(B)^d\). It has identity symbol at \(z\) since both initial row relations there are the same. On the column it is a principal field unit. It acts by its initial scalar on every terminal weak translate. To see this, it commutes with \(B\) and has positive increment, hence its commutator with the predecessor has degree strictly greater than \(-z\). \cite{w38:R} Lemma 7.1(ii), (7.1), gives trivial strict character on the commutator with each weak element. The translations commute with the projectors as on \cite{w38:R} p. 128. This reads the factor \(\theta_Y(G)^{-1}\) in the reverse evaluation.

\emph{Forward evaluation.} The valuations \(v_F(R(A))=v_F(R(\alpha))=-j\) use the extended ground valuation. The matching component has \(e\) roots at difference valuation \(-v/e\), and the other \(e\) roots at difference valuation \(-1\). In particular \(t^jR(A)\) is a unit. Hence \(W_{R(A)}\) in (D2) fixes the marked vector, and the sign in (D2) is positive because \(dj\) is even. \cite{w38:R} (7.4) therefore gives the inverse scalar \(\Lambda_I(R(A))^{-1}\) in the forward evaluation. On \(N\) the operator before inversion is \(R(N)\), possibly with nilpotent terms. \cite{w38:R} Proposition 18.18(ii) reduces its action on the initial space to the simultaneous diagonal evaluation \(R(\alpha)\). On the parabolic section its value is \(\Lambda_Z(R(\alpha))^d=\xi(R(\alpha))^d\), since the diagonal modulus is one, the diagonal spaces are one-dimensional, and \(d\) is even. In particular both forward values are nonzero.

The common volume, absolute determinants, forward monic term and column sign cancel. After division by the reverse formula the reverse monic term and the column reading have precisely the signs in (D5), by \cite{w38:R} (7.9), (7.12)--(7.13). Both pairs have the same shifted conductor by the common distance or the determinant, and trivial Euler factors.

\emph{The two interiors.} Apply the preceding row calculation over \(E\) to \(I\) and the product \(\xi^{\times d}\), first against \(J\), then against \(J^\sigma\). The respective distances are \(z\) and \(1\). The predecessor for the row before its scalar change is \(\alpha\), the block variable \(Z-\alpha\), and the weights \(-ic\) at a cut \(y<c<z\). Again \(J_c=H_c\) by the denominator choice. The common comparison continues up to the second meeting at one. At the change the monic binomial basis preserves the weights and the scalar determinant character on the strict group is the linear trace character, by \cite{w38:R} p. 28. The relative row identity thus propagates over this endpoint as well. The field actions for the genuine row are now the character \(\Lambda_I\) itself, so the individual translation valuations need not be integral.

The two row readings multiply to \(\Lambda_I(R(A))^{-1}\xi(R(\alpha))^d\). The genuine column readings, bringing the second back by \(\sigma^{-1}\), are at
\[
     \frac{Q(B)}{(B-\alpha)^d}\ ,\qquad
     \frac{Q^\sigma(B)}{(B-\alpha^\sigma)^d}.
\]
They are principal by strict inequality of residual levels, and their product is \(G\). The field restriction on the column is exactly \(\theta_Y\) by construction. Each monic exponent has rank weight \(e\), so the two together agree with the weight \(2e\) in (D5) using \(a(P_A)=\operatorname{Tr}_{E/F} a(Q)\), with the same identity for the predecessor. We conclude
\[
 \frac{\Gamma_F(X,Y)}{\Gamma_F(Z,Y)^d}
   =\prod_{\rho\in\{1,\sigma\}}
          \frac{\Gamma_E(I,J^\rho)}{\Gamma_E(\xi,J^\rho)^d}.
\]
The reversed calibration of (D3) gives (D1). No restriction on the sum of residual levels was used. The target shifted conductor is \(2dj\) over \(F\) and \(dj\) in total over \(E\). Reversal of order follows by the functional equation, since both ranks over \(E\) are even. Unramified twists reduce the general case to the unitary one. A twist with value \(z_0\) at \(t\) on \(E\) gives on the field line \(b\mapsto z_0^{v_K(b)}\), realized by either ground twist with prime value a square root of \(z_0\), since \(f(K/F)=2\). The determinant valuations show equality of twist factors.

\subsection{A regular unramified quartic of level one}\label{w38:odd:4}

Let \(M/F\) be unramified of degree four, containing \(E\). Choose a lift \(\tau\) of \(\sigma\) to \(M\), and put \(D=t^{-1}\rho\) with \(\rho\) a Teichmüller lift of a residue generator of \(k_M/k_F\). Let \(\chi\) be a character of \(M^\times\) acting on \(1+\mathfrak p_M\) by the linear character with coefficient \(D\) for the trace character \(\psi_M\). The digit orbit has length four. Write
\[
 B_0(Z)=N_{M/E}(Z-D),\qquad B=B_0B_0^\sigma=N_{M/F}(Z-D).
\]
For \(L=F,E\) let \(Y_L\) be the regular full-line type with coefficient \(D\) over \(L\), and field character \(\Lambda_L=\delta_M\chi\), where \(\delta_M\) is the unramified character of \(M^\times\) taking \(t\) to \(-1\). Then
\[
 \boxed{\Gamma_F(X(I),Y_F)=
   \Gamma_E(I,Y_E)\,\Gamma_E(I,Y_E^\sigma).}                      \tag{D6}
\]
For ordinary pairs take the contragredient of the test on each side. The argument treats the complete pair phase and includes the principal, tame and prime values of the testing character.

\emph{Prime normalization.} Both normalizations use exactly \(\delta_M\), because \([M:F]\) and \([M:E]\) are both even. The period is one and at level one there is no half grade. Thus the inducing type is one-dimensional with the indicated field action and the strict trace action on positive matrix units. They agree on the intersection by the specified digit. The determinant on \(L^\times\) of the induced Weil character is \(\chi|_{L^\times}\) times the sign of the permutation on unramified cosets, equal to the indicated central restriction. One can also check the prime sign without any correspondence. The standard split factor at the center is \(\psi_M(D)\Lambda_L(D)^{-1}\) by \cite{w38:R} (7.9), (7.12)--(7.13) against the trivial character, since the weights at one are integral and the graph cancels on the strict rectangle. The character factor over \(M\) is \(\psi_M(D)\chi(D)^{-1}\) by the same one-dimensional calculation. The induction sign is \((-1)^{[M:L]-1}\) by the unramified permutation calculation in \cite[p. 122]{w38:R}, agreeing with \(\delta_M(D)^{-1}\). This verifies the standard normalization for both fields. For a given arithmetic quartic the two inducing characters over \(E\) are \(\chi,\chi^\tau\) by Mackey restriction, and the two prescribed matrix characters are their products with the same \(\delta_M\).

\emph{The three split calculations.} All three meetings have zero scalar predecessor at level one. The leading digit of \(I\) lies in \(k_E\setminus k_F\). Neither it nor its conjugate occurs amongst the four digits of \(D\), so the initial relations in every comparison are coprime. At one the powers weights are integral. The two weak groups and the weak rectangle are strict. In (7.13) the strict linear traces on \(1+v_0L'\) and \((1+L'v_0)^{-1}\) cancel the graph pointwise. Concretely, terms quadratic in \(v_0\) have shift at least two before pairing with the multiplication of shift \(-1\). The terminal row translation is evaluated at the initial vector by (7.4). Since \(v_F(B(A))=-4\), its \(W\)-operator fixes the marked vector by (D2) and its unramified sign is one. The reverse translation acts on the one-dimensional test by its field character. The rank of the first slot is even in all three comparisons, so the column signs of (7.9) are one. The resulting ground value at the center is
\[
 \psi\bigl(2d\,a(B)-4a(P_A)\bigr)
         \Lambda_I(B(A))^{-1}\Lambda_F(P_A(D)).
\]
Over \(E\) the first value is
\[
 \psi_E\bigl(d\,a(B_0)-2a(Q)\bigr)
         \Lambda_I(B_0(A))^{-1}\Lambda_E(Q(D)).
\]
For the second replace \(B_0,D,\Lambda_E\) by \(B_0^\sigma,D^\tau,\Lambda_E^\tau\) while holding \(Q\) and the row action fixed. The two forward actions multiply to the ground action. In the reverse readings transport the second value back by \(\tau^{-1}\). The result is
\[
  \Lambda_E(Q(D))\Lambda_E(Q^\sigma(D))
       =\Lambda_F(P_A(D)),
\]
since \(\tau^{-1}|_E=\sigma\) and \(\Lambda_E=\Lambda_F\) on the entire field. In particular no square root of a test character is involved. The monic phases combine because \(a(B_0)+a(B_0^\sigma)=a(B)\in F\), \(\operatorname{Tr}_{E/F}(a(Q))=a(P_A)\), and the trace of a ground element is twice that element. This proves (D6) at the center. The shifted conductors are \(8d\) over \(F\) and \(2d+2d\) over \(E\), and the Euler factors are trivial, so (D6) holds as a function. On the arithmetic side induction from \(E\) has even rank \(4d\) and contributes no extra sign. The only comparisons now required in this case are the two degree-\(d\) by degree-two comparisons over \(E\) for the prescribed regular lines.

\subsection{The quadratic digit with a tame residual test}\label{w38:odd:5}

Let \(T_0\) be a depth-zero supercuspidal of rank \(m\) over \(E\) with tame center \(\omega_0\). This includes the case of a tame character. Put \(J=\xi T_0\). For the ground test take the repeated type \(Y\) on the \(m\) copies of the line \(\alpha\), using the finite cuspidal factor of \(T_0\) twisted by the residue determinant character of \(\xi\), and simultaneous field action
\[
                   b\longmapsto(\delta(b)\xi(b))^m\omega_0(b)
                   \qquad (b\in E^\times).
\]
The formulas are the special case of \cite[(17.5), (17.13)--(17.14), pp. 99--102]{w38:R} with wild degree one and vanishing one-copy symplectic space. In elementary terms, the principal character is the determinant transfer of the field principal character, the specified finite factor has exactly the given central restriction on residue units, and the common uniformizer completes the extension. The extra sign on the prime is \((-1)^m\). This requires no assignment on the tame finite representations other than choosing the given finite factor.

Let \(Z_\nu\) denote the one-copy type on the same line with field action \(\delta\xi\nu\) for a tame character \(\nu\) of \(E^\times\). The strict characters for \(Z_\nu,Z\) are the same. We have the exact reduction
\[
 \Gamma_F(X(I),Y)=\Gamma_F(X(I),Z)^{m-1}
                      \Gamma_F(X(I),Z_{\omega_0}).
\]
Indeed compare \(Y\) with the product of \(m-1\) copies of \(Z\) and \(Z_{\omega_0}\). The center agrees on the entire ground field and the initial simple character is common. The initial character spaces of \cite{w38:R} Proposition 18.18(i) occur by the finite genericity and lower-parabolic constructions on p. 130. At the small cut the one-copy quotient is zero, so the marked space is a line. By (ii) the actions of polynomial translations reduce to the common simultaneous field action just specified. Thus the character in (iii) is trivial. Apply (iii) with the test first, since its class at \(\alpha\) is disjoint from the class at \(A\), and then reverse by the functional equation. The center equality ensures that the reversal signs cancel. This invokes the split argument on p. 130 only.

Over \(E\) the identical comparison with scalar line \(\xi\) replaces \(J\) by \(m-1\) copies of \(\xi\) and \(\xi\omega_0\) against \(I\), and likewise after conjugation. One may remove the scalar from both slots before applying \cite{w38:R} Proposition 18.18, reducing the repeated line over \(E\) to a null type. Finally the first calibration of (D3) continues to hold with \(Z_\nu,\xi\nu\) replacing \(Z,\xi\). The tame twist changes the reverse reading in (D4) by \(\nu(S)\) on both sides and leaves the strict characters and column signs unchanged. Multiplication gives
\[
          \Gamma_F(X(I),Y)=\Gamma_E(I,J)\Gamma_E(I,J^\sigma).        \tag{D7}
\]
Thus for \(d=4\) with residual Swan one or three, the same-digit test of rank four is covered for both possible residual quadratic levels, zero by (D7) and \(1/2\) by (D1). The same-digit test of rank two is covered by the tame-character version of (D3).

\subsection{The other test levels for the odd residual quartic}\label{w38:odd:6}

Here \(d=4\), \(u=1\) or \(3\), and we assume the lower rank comparisons specified each time. On the arithmetic side take \(S=\operatorname{Ind}_{E/F}(\xi U)\), where \(U\) corresponds to \(\pi\) and has determinant \(\kappa=\omega_\pi\), a tame character of \(E^\times\). Write \(S_0=\operatorname{Ind}_{E/F}\xi\). The standard identity follows from (D3), the lower standard comparison for \(\xi U\), and unramified induction with exponent \(d\), which kills the induction sign. Also \(\omega_X=\det S\), since the permutation sign has even exponent \(d\).

Here is a useful strengthening of (D3). For \emph{any ground character \(\mu\) of level at most one},
\[
        \Gamma_F(X,\mu)=\Gamma_E(I,\mu\circ N_{E/F}).                \tag{D8}
\]
For a tame test take the null coefficient zero, and for a positive-level test take its scalar \(b\in F\) of valuation \(-1\). In either case the digits at one are disjoint on both fields, since the two digits of \(X\) are not rational over the ground residue field. At that meeting both graphs are strict. The forward translation is \(A-b\), of integral base valuation \(-1\), so (D2) reads precisely \(\Lambda_I(A-b)\) before inversion, with \(W_{A-b}\) fixing the marked line. The reverse action is at \(P_A(b)=N_{E/F}Q(b)\). The monic terms match by trace and the column signs are trivial. This proves (D8) as a function, since the exponents on \(F,E\) are \(2d,d\). It compares the standard factors of the corresponding twists with no need to prove transport of the whole type under such a twist.

\emph{Tests below one.} For a lower test of rank \(r\le4\) and level \(<1\), the endpoint character in the opposite order only reads degrees through \(r-1\) by Section~\ref{w38:sec:boundary}. The level-one polynomial of the large row is \((1+T+T^2)^4\) on each side. Its two nonrational digits are the roots or their inverses, which have the same orbit, with multiplicity four. On the split side this is also immediate by reducing the polynomial of \(tA\) and passing to reciprocal roots. In characteristic two this polynomial is one through degree three. The endpoint character gives one, without requiring any comparison of the smaller boundary labels. Since the determinant or center of the smaller test is tame, (D8) and the lower standard identity compare the entire pair.

\emph{Tests of level one with a ground digit.} If a test becomes shallower after twisting by a ground line of level one, move the twist to the large row. Its two digits are translated by one, interchanging them. On the matrix side the twist adds the scalar to the top trace coefficient, since the determinant is linear there on increments strictly beyond \(1/2\). Thus the fourth-power polynomial is unchanged. The preceding argument applies to the twisted standard factor given by (D8). This requires the lower comparison to respect the chosen twist of the small test.

\emph{All tests above one.} Let \(L\) be an arbitrary irreducible arithmetic test of rank \(r\), level \(z>1\), in the second, dualized slot. Write \(C\) for its matrix partner, \(D\) for the coefficient of \(C\) itself, and \(P_D(Z)=\sum_i c_i Z^i\) including multiplicity. We claim
\[
 \frac{\Gamma_F(X,C)}{\Gamma_F(Z,C)^d}
   =\kappa(t)^{rz}
   =\frac{\gamma_F(S\otimes L^\vee)}{\gamma_F(S_0\otimes L^\vee)^d}.   \tag{D9}
\]
This uses the arithmetic reciprocal cut at one, including the transfer result at absolute ramification index one. It needs no rank-four by rank-four input over \(E\).

On the split side apply the unequal-level formula \eqref{w38:eq:matrix} to both pairs. In the forward units the difference made by replacing \(A=\alpha+\beta\) by \(\alpha\) at index \(i\ge1\) has valuation at least
\[
            \lceil iz\rceil-(i-1)-u/d\ \ge\ 2-u/d>1.
\]
Thus the principal actions agree after taking \(d\) copies of \(Z\). Indeed on \(E\)-principal units the row action is \(\xi^d\), since \(\kappa\) is tame. In the reverse translation the \(j\)-th subleading coefficients of \(P_A\) and \(P^d\) differ by valuation at least \(1-j\), because all roots agree at the leading grade with their scalar approximations and the coefficients lie in \(F\). At \(D\) after normalizing by the monic term, the index \(j\ge2\) therefore contributes valuation at least \(1+j(z-1)>z\). At \(j=1\) the valuation is at least \(z\). Both normalized denominators have initial value one. The strict trace rule gives precisely the linear phase cancelling the difference of monic factors, including multiplicities in the trace. The remaining center correction is \(\kappa|_{F^\times}(c_0^{-1})=\kappa(t)^{rz}\) because the binary ground field has no nontrivial tame unit character.

On the Weil side projection and induction in virtual dimension zero reduce the quotient to the twist of \((U-d)\) by \(\xi L^\vee|_{W_E}\). Every constituent of this latter representation has level \(z>1\). The reciprocal cut \(u/d<1<z\) therefore replaces \(U-d\) by \(\kappa-1\) in local factors. Now apply \cite[Theorem 4.9]{w38:DH} to the rank-zero differences \(\kappa-1,\xi-1\) against \(L^\vee|_{W_E}\). The two gaps sum to \(z+(z-1)>z\), so one can remove \(\xi\). The quotient on tame characters is multiplicative by the same theorem applied to two tame differences. It is fixed by \(\sigma\) since the representation is restricted from \(F\) and the additive character is a trace pullback. On the order-three residue characters \(\sigma\) acts by inversion, so this quotient is trivial on them. Its value on the unramified part is \(\kappa(t)^{rz}\) by the twist rule. This proves (D9). The residual comparison against \(Z\) requires the lower rank-two by rank-\(r\) comparison over the ground field.

\subsection{Checking the lower choices locally}\label{w38:odd:7}

For ranks through three use \cite[Theorem A]{w38:R}. For rank four use \cite[Theorem I.1]{w38:Q}, with its twist and duality assertions. Thus the required comparisons against rank two hold once $Z$ is identified. We include explicit checks of the lower labels.

\smallskip\noindent\emph{Regular quadratic lines over fields of residue characteristic two.}

Let \(L/H\) be unramified quadratic, with \(\psi_L\) pulled back by trace and both additive characters of conductor ideal the maximal ideal. Let \(D\) have valuation \(-1\) with residue of \(tD\) generating \(k_L/k_H\). Let \(\chi\) have this coefficient and let \(Z_\chi\) have field action \(\delta_L\chi\) as in Section~\ref{w38:odd:4}. The center agrees with \(\det\operatorname{Ind}_{L/H}\chi\). Here we show the agreement in every character test \(\mu\) over \(H\).

For a test of level at most one, the disjoint meeting at one gives the strict graph calculation of (D8), with the extra sign \(-1\) since \(v_L(D-b)=-1\). On \(L\) the column sign is \(\mu(N_{L/H}(-1))=1\). Thus
\[
       \Gamma_H(Z_\chi,\mu)=-\Gamma_L(\chi,\mu_L),
       \qquad \mu_L=\mu\circ N_{L/H}.
\]
For a test of integer level \(z>1\), take a linearizing element \(b\in H\) on the strict half group. The same \(b\) works for \(\mu_L\) since the norm is \(1+\operatorname{Tr}_{L/H}(x)\) modulo valuation \(>z\) on \(1+x\) with \(v(x)>z/2\). Use \eqref{w38:eq:matrix} over \(H,L\) with first rows \(Z_\chi,\chi\) and dualized tests \(\mu,\mu_L\) respectively. The forward principal action on \(1-D/b\) is the same. The reverse arguments are \(N_{L/H}(1-D/b)\) on \(H\) and \(1-D/b\) on \(L\), giving the same value again. The monic terms agree by trace and the ratio of the center terms is \(\delta_L((-b)^{-1})=(-1)^z\). For the standard factors of the tests, projection for the unramified extension and the ordinary unramified twist rule give
\[
       -\gamma_L(\mu_L^\vee)=(-1)^z\gamma_H(\mu^\vee)^2 .
\]
These two signs give the same displayed identity as for \(z\le1\), including the even half index. It is exactly the induction law for the desired arithmetic parameter. The rank-two local converse theorem~\cite{w38:JL} identifies \(Z_\chi\). This checks \(Z_\nu\) over \(F\), and also the regular quadratic lines over \(E\) in Section~\ref{w38:odd:4}.

\smallskip\noindent\emph{Two quartic test types over the ground field.}

For a quartic with four unramified self-twists the candidate in \cite[(1.1.3), Proposition 1.1.19, pp. 36--37]{w38:Q}, verified on this stratum as recorded on \cite[p. 1416]{w38:Q}, uses algebraic induction of the character on \(M\) multiplied by the unramified sign. For the regular digit of degree four the field action is precisely \(\delta_M\chi\) in Section~\ref{w38:odd:4}. Indeed the wild field is unramified, the one-copy Heisenberg quotient vanishes, and the tame coordinate of the inducing character gives the residue and prime action.

For the repeated quadratic digit in Section~\ref{w38:odd:5} with \(m=2\), write the tame parameter as \(\operatorname{Ind}_{M/E}\chi_0\). The quartic is induction of \(\chi_0(\xi\circ N_{M/E})\) from \(M\). Its algebraic inducing character after the sign has simultaneous restriction on \(E^\times\)
\[
 (\delta_M\chi_0(\xi\circ N_{M/E}))|_{E^\times}
    =\xi^2\delta_E\chi_0|_{E^\times}
    =(\delta_E\xi)^2\omega_0 .
\]
Here \(\delta_E\) denotes the unramified sign on \(E\), and \(\omega_0=\delta_E\chi_0|_{E^\times}\) by the tame determinant formula. To see that this restriction gives the simultaneous multiplier, use \cite{w38:R} pp. 99--101, especially the scalar restriction of the finite cuspidal factor and the simultaneous action in the proof of (17.10). In this case the simple character extends by the determinant on the unramified field centralizer and the Heisenberg quotient is zero. The compatible normalized extension on one copy and its repetitions is trivial on residue lifts and on the fixed ground prime. The tame inducing character therefore supplies exactly the indicated restriction on these generators, and the simple character supplies it on principal units. The argument of Section~\ref{w38:odd:5} only uses finite genericity and this simultaneous action, so identification of the full Green label over \(E\) with the one used in the lower tame correspondence is unnecessary.

\smallskip\noindent\emph{The quartic with odd residual Swan.}

Apply Sections~\ref{w38:odd:1}--\ref{w38:odd:3} and \ref{w38:odd:6} with \(d=2,u=1\) over \(F\), taking \(I=\xi\pi\) from the lower quadratic map over \(E\). Tests now have rank at most two. The small boundary polynomial \((1+T+T^2)^2\) is one through degree one, which suffices. Tests of level one which lose level under a scalar twist follow in the same way. The only non-scalar orbit left at level one has length two and multiplicity one. Its comparison is the tame-character form of (D3), using the already identified regular quadratic test and character tests over \(E\). For higher tests the proof of (D9) applies and uses the known quadratic by quadratic theorem. These are all character and rank-two tests. The common center and local converse now identify the constructed rank-four type with the rank-four partner in \cite{w38:Q} of the quadratic induction. This avoids assuming that a sign in the homogeneous operators is the same as the sign used to define algebraic induction.

\subsection{Check for the odd cubic orbit}\label{w38:odd:8}

Let \(H/F\) be unramified cubic and \(M=EH\). The regular line \(D\in H\) of level one with field character \(\chi\) over \(H\) stays regular after extension to \(E\), with character \(\chi\circ N_{M/H}\). There is no unramified sign in degree three. The ground regular cubic identification follows by the proof for regular quadratic lines in Section~\ref{w38:odd:7} with the cubic norm. The induction sign and product of unramified twist values are now one, and the column signs match by \(\mu(N_{H/F}(-1))=\mu(-1)^3\). Rank-three local converse uses only these character tests. Write \(Y_F,Y_E\) for the regular lines over the indicated fields. The meetings with \(X(I),I\) are disjoint at one. As in Section~\ref{w38:odd:4} the row translation is the same polynomial \(N_{H/F}(Z-D)\) evaluated at \(A\), of valuation \(-3\). The sign of (D2) is one and its normalized operator fixes the marked line. The reverse reading agrees by \(N_{M/H}(Q(D))=P_A(D)\), and the monic terms by trace. This gives \(\Gamma_F(X(I),Y_F)=\Gamma_E(I,Y_E)\).

For the resulting degree-four by degree-three comparison over \(E\), move \(\xi\) to the test. Its digit is translated by an element of \(k_E\), so is still regular. Its standard and tame-twisted factors agree by the period-one calculation with the cubic induction sign. The only remaining comparison is of the two boundary characters for \(\pi,U\) over \(k_E\). They factor through degree \(\lfloor u/(4-u)\rfloor\le3\). They agree on irreducibles of degree one and two by the comparisons in \cite{w38:Q} and the regular quadratic identification above. These generate through degree three, since
\[
 (1+aT)(1+bT^2)/(1+aT+bT^2)=1+abT^3\bmod T^4 .
\]
This proves the remaining boundary comparison. The arithmetic cubic restriction is the single line induction from \(M/E\) by Mackey, and the induction from \(E/F\) in the pair has even exponent \(3d\).

\subsection{Assembly of the odd cases}

This list exhausts the tests. In rank at most four the length of
the digit orbit at one divides the test rank. A fixed digit is
removed by a scalar twist. Length two gives a line or a quadratic
over $E$ after removing $\xi$. In the latter case the residual
Swan is zero or one. Lengths three and four give the regular tests
treated above. The other levels were compared in
Section~\ref{w38:odd:6}. All these comparisons use the single choice
of field operators in (D2). The arithmetic expressions on the
interior pairs are the Mackey factors with the trace character.
Ranks eight and at most four exclude Euler terms. The determinant
law handles changes of additive character.

For a fixed digit, the arithmetic eigenspace recovers
$\xi U$ and gives irreducibility by the two distinct conjugates.
All presentations of a fixed interior row lead to the same ground
image by the comparisons just proved and local converse.
Injectivity follows directly from the type construction.
Interior lifting of the ground simple character to the specified
embedding of $E$ recovers the endo-class of $I$ by
\cite[Sections 6.7 and 14.1]{w38:R}. The other embedding has the
other leading digit. Thus for two coincident ground images we can
use the same fixed realization of this interior class, by
\cite[Sections 4 and 13]{w38:R}. In that realization the two interior
types differ by a character of $K^\times/U_K^1$. The common
Heisenberg operators in (D2) cancel, so the ground extensions
differ by exactly the same character. The classification on this
fixed realization forces it to be trivial. Unramified equivariance
follows either by the field action or by uniqueness with the
translated factors. The positive residual entries are disjoint
from the tame ones, as is seen by their different contacts with $Z$.

Finally \cite[Section 1]{w38:Count} in rank four over the residue
field of size four gives $(4-1)^2 4^{u-1}$ inertial families
for $u=1,3$. The two shifted conductors against $Z$ are $10,14$,
respectively. Against the quartic with residual Swan one they are
$24,28$. In the latter case the two contributions over $E$ have
exponents $6$ and $8$. This proves Theorem~\ref{w38:thm:odd}.
\section{Equal residual halves}\label{w38:sec:half}

We retain the binary field, normalization and lower comparisons of
Section~\ref{w38:sec:odd}. We describe a residual row by its matrix
partner over $E$ under the rank-four input, so we need no arithmetic
criterion for identifying its minimal stratum.

\begin{theorem}\label{w38:thm:half}
There are two further collections of rank-eight, Swan-eight families
with the quadratic digit for which the comparison through rank four
holds. The following descriptions are over $E$, after removing $\xi$.
\begin{enumerate}
\item The residual quartic has a minimal coefficient $C$ of valuation
$-1/2$ with $a=\overline{tC^2}$ of degree two over $k_E$.
This gives $90$ inertial families.
\item The residual parameter is $\rho\otimes\tau$ with $\rho$ an
irreducible quadratic of Swan one and $\tau$ tame irreducible of rank two.
This gives $18$ inertial families.
\end{enumerate}
\end{theorem}

\subsection{The two grades}
Write $P_\alpha(B)$ for evaluation of the polynomial of the
degree-two predecessor $Z$. Write $P_B$ for the polynomial of $B$ over $E$,
$Q_B=P_B P_B^\sigma$ for its ground polynomial and $\Theta_B$ for
the field character of the interior type $I$.
Write $B=\alpha+C$, $v(C)=-1/2$, and suppose $tC^2$ has residue of degree two over $k_E$. The residue of $x^2/t$ with $x=t^2 P_\alpha(B)$ is the same, since the residue of $t(\alpha-\alpha^\sigma)$ is one. Denote it by $a\in k'=\mathbf F_{16}$. Put $K=E[C]$. The valuation and residue bounds give ramification index two and residue degree two for $K/E$, so $x$ is a prime. The interior simple character again has a one-dimensional extension $\Theta_B$ since $C$ is minimal of index one over $E$ on this chain. In the ground group the only weak quotient is the semilinear grade $1/2$.

Use the two grade spaces $X_0=X_1=k'$ over $k_E$, identified by $x$, and periodicity by $t$. They have ordered basis $1,a$. Multiplication by $x$ on grades is the identity from grade zero to the half grade and multiplication by $a$ in the reverse direction, with the prime factor understood. The ground block flag indexed by $1,x,x^2,x^3$ has graded order

\[
                  1_0,\quad 1_1,\quad a_0,\quad a_1 .
\]

Here every displayed coordinate represents a ground pair of powers, as in Section~\ref{w38:odd:1}. Put $M=M_2(k_E)$ and let $M_c$ be the matrix of multiplication by $c\in k'$. For the two grade directions denote by $n(u),m(v)$ the normalized weak lifts with semilinear symbols $u:X_0\to X_1$ and $v:X_1\to X_0$, where the latter carries the factor $t$. More precisely the symbols mean $u\sigma,v\sigma$ with $\sigma$ applied coordinatewise. The normalization for a lift $V$ of shift at least $1/2$ is

\[
       T_B(V)=\psi_F(-\operatorname{tr}_F BV)\,\Lambda_F(1+V).
\]

For a specified grade this is independent of the lift, since a change of shift $>1/2$ acts by the strict trace character and all cross products have shift $>1$. Its multiplication law is the sign $\psi_F(\operatorname{tr} B V V')$ times the lift of the sum. Thus it agrees with the pure semilinear operators of Section~\ref{w38:odd:1}, and on either individual direction the cocycle is trivial. Their commutator is

\[
          (-1)^{[v,u]},\qquad [v,u]=\operatorname{Tr}_{4/2}
                                       \operatorname{tr}(v u^\sigma).
\]

Use the model $\mathbf C[M]$ with $n(u)$ translating by $u$ and $m(v)|w\rangle=(-1)^{[v,w]}|w\rangle$. The marked vector is the normalized indicator of $L=k_E E_{12}\subset M$. Indeed in the order displayed above the allowed upper $u$ map only $a_0$ to $1_1$. The upper $v$ span the annihilator of $L$ under this pairing. Each allowed elementary upper symbol has an upper lift in the ground powers flag of shift $1/2$, by taking the corresponding single off-diagonal block in the ordered pairs of powers with that initial symbol. Its normalized operator fixes the marked vector because the normalizing trace removes the upper character exactly. These translations and modulations specify the asserted line. The analogous quadratic column has marked vector $|0\rangle$, by the same argument with one coordinate in each grade.

On a residue lift $c$ use $\Theta_B(c)$ times the permutation $w\mapsto M_c w(M_c^\sigma)^{-1}$. It has determinant one after the scalar is removed, by odd order. On $x$ take $\eta\Theta_B(x)$ times the Fourier operator

\[
 P|u\rangle=|M|^{-1/2}\sum_{w\in M}(-1)^{[M_a u,w]}|w\rangle.
\]

This conjugates $n(u)$ to $m(M_a u)$ and $m(v)$ to $n(v(M_a^\sigma)^{-1})$. Its square is precisely the residue permutation for $a$. The Fourier operator commutes with all the displayed residue permutations by the trace pairing and $M_cM_a=M_aM_c$. Thus $\eta=\pm1$ gives the two prime choices with the required center, using the scalar $\Theta_B(t)$ as before. As usual the action on $J^1$ is already prescribed. The conjugation identities on its weak generators and invariance of the strict character verify the extension.

Here $\Lambda_F$ denotes the ground action of the type for
$X(I)$, obtained by compact induction with these operators.
Take $\eta=+1$. For later use also take the residual quadratic
case with $a\in k_E^\times$, $M=M_1(k_E)$ and $L=0$. Its prime
sign is $\eta=-1$ as in (D2). The respective Fourier overlaps on
the marked vector are positive. Indeed the transform of the
indicator of $L$ is proportional by a positive real number to the
indicator of the annihilator of $M_aL$. Both contain zero.
The graded independence of the two valuation classes and of $1,a$
in each class in the quartic case gives the powers presentation
of \cite[Proposition 6.6 and p.~37]{w38:R}. Principal characters are
chosen by the strict recursion of Section~\ref{w38:odd:1}.

\subsection{The reverse integral at the meeting}

An issue in reducing the integral to the semilinear symbols is that
a linear increment of shift exactly $1/2$ can have a quadratic
determinant contribution. All weak degrees here are at least
$1/2$, since $1/4$ is off the half-integral grid. After removal of
the two linear traces the contribution of an $E$-linear increment
$D$ at that grade is $\psi_E(\alpha e_2(D))$, with $e_2$ the second
elementary coefficient. Indeed the scalar predecessor acts through
$\xi\circ\det_E$, terms of degree at least three have valuation
$>1$, and the perturbation is linear. One can compute this in the
actual $E$ coordinates, since the power-block and field models agree
on grades and changes of degree $>1/2$ cancel in the normalization.
The cross cocycle with a semilinear direction is trivial by the
vanishing trace of a semilinear operator. The two linear increments
in the graph are products in opposite orders, since the initial map
of $L'$ is $k_E$-linear. Their $e_2$ coefficients agree by the
rectangular determinant identity. The second action is inverted,
so they cancel. Terms of higher shift are already removed with the
traces. This proves that the remaining average is the uniform one
on the semilinear symbols.

Against the predecessor $Z$ there is just the direction into the
second grade of the row. The graded projection to block zero kills
this direction. The reverse average after removing the scalar is the
overlap with the average of translations in that direction. It is
positive on the indicator, since the translations are permutations
and include the identity. The forward translation is $P_\alpha(B)=x/t^2$.
For a residual row of rank $d=2l$ with $l=1,2$, the reverse field
reading $Q_B(\alpha)$ has valuation $-3l$. Thus the sign from the
predecessor is $(-1)^l$, cancelling precisely the chosen sign on
$x$. The same monic trace and field calculations as in (D4) prove
(D3), also with the tame changes of $Z$.

For the comparison with a wild test call the quadratic column $A=\alpha+C'$ with $b=\overline{t(C')^2}\in k_E^\times$. The separation is $1/2$ by the distinct graded relations. Since $a$ has degree two and $b$ degree one, the row translation $T=Q_A(B)$ has valuation $-3$ and $t^3 T$ has residue $a+b$. The column translation $S=Q_B(A)$ has valuation $-6$ and $t^6 S$ has residue the norm of $a+b$ down to $k_E$. These follow by multiplying the matching factors of shift $-1/2$ and the other factors of shift $-1$. Thus each field operator is a permutation in the displayed model times its interior character, including its prime-power scalar. A principal factor is scalar and a ground prime acts by the interior value.

For clarity we compute the sign of the full reverse integral. Its remaining symbols are the two semilinear directions $v=(u,w)$ from the rank-one grades $Y_0,Y_1$ of the column to $X_1,X_0$, respectively, with $u,w$ column vectors over $k_E$. The map $L'$ in (7.11) has degree zero and its graded action on each grade is the row $H=(1,b)$. Indeed it evaluates the first two powers blocks at the column, and $x^2/t$ evaluates to residue $b$. In particular its initial map is linear over $k_E$.

Normalize the two weak lifts in the reverse formula by the corresponding full traces as above, keeping the inverse on the second factor. The graph phase is then removed exactly by

\[
 \operatorname{tr}_F(BvL')-\operatorname{tr}_F(A L'v)
         =\operatorname{tr}_F((L'B-A L')v).
\]

The second weak action is evaluated between $|0\rangle$ and $|0\rangle$ after removing the scalar of $S$, because its permutation fixes zero. It vanishes unless $Hu=0$, and then equals one. Indeed in that case only the $m$ direction remains. On the row side the two normalized symbols are $u H^\sigma,w H^\sigma$. Their product in the order $n$ then $m$ has no additional cocycle when $Hu=0$, since the product matrix $uH^\sigma (wH^\sigma)^\sigma=u(H^\sigma w^\sigma)H$ has trace $(Hw)^\sigma Hu=0$. With the prescribed initial vector $\Lambda_F(T)e$ for the marked indicator $e$, the row coefficient after removing the scalar is

\[
             \langle n(uH^\sigma)m(wH^\sigma)\,P_T e,e\rangle ,
\]

where $P_T$ is a permutation. For each $u$ with $Hu=0$, sum over $w$ first. The sum of the modulations is a positive multiple of a coordinate projection by orthogonality. The remaining vectors are nonnegative indicators and the translations are permutations. Every resulting summand is nonnegative, and $u=0$ contributes positively since both indicators contain the origin. All strict cosets have equal positive measure. Thus the reverse phase is exactly $\Theta_B(T)\Theta_A(S)^{-1}$ apart from the frame. No quadratic Gauss sign is left.

Here one can compute the integer numerator exactly. Use counting
measure and give both indicators weight one on their support.
Write $a^2+q_0a+p_0=0$ and set
\[
 D=M_{a+b}=\begin{pmatrix} b&p_0\\1&q_0+b\end{pmatrix},
 \qquad d_0=\det D,\qquad k(r)=\binom{br}{r}.
\]
The determinant is nonzero by irreducibility. We have $HD=(0,d_0)$
and $De_1=k(1)$. Thus
\[
 D(s d_0^2 E_{12})=k(s) H^\sigma D^\sigma,\qquad
 P_T L=\{k(s)H^\sigma:s\in k_E\},
\]
where the second formula uses the permutation of coordinates.
Every $u$ with $Hu=0$ is $k(r)$ for one $r$. The translated point
$k(s)H^\sigma+k(r)H^\sigma$ lies in $L$ precisely for $s=r$, by
its first column. The modulation on that point before translation
is one for every $w$, since $H^\sigma k(s)^\sigma=0$. Hence the
numerator is $4\cdot 4^2=64$. This is a count of the surviving terms
in the finite model. The measure and vector normalizations in the
integral are positive.

In Figure~\ref{w38:fig:reverse-support} we first impose $s=r$.
Since $H^\sigma k(s)^\sigma=0$, all sixteen choices of
$w=(w_1,w_2)^{\mathsf t}$ then give the same sign.

\begin{figure}[htbp]\hypertarget{w38:figure.8}{}
\centering
\begin{tikzpicture}[plate,x=1pt,y=1pt]
  \foreach \x/\name in {0/{Translation},244/{Modulation}}{
    \begin{scope}[shift={(\x,0)}]
      \node[ink] at (44,119) {\name};
      \draw[guide!55,line width=.4pt,step=22pt] (0,0) grid (88,88);
      \foreach \i/\v in {0/0,1/1,2/\omega,3/{\omega^2}}{
        \node at (11+22*\i,98) {$\v$};
        \node at (-13,77-22*\i) {$\v$};
      }
    \end{scope}
  }
  \draw[guide!80,line width=.45pt] (-27,110)--(-3,90) (217,110)--(241,90);
  \node[ink] at (-22,94) {$r$};
  \node[ink] at (-7,105) {$s$};
  \node[ink] at (220,94) {$w_1$};
  \node[ink] at (238,105) {$w_2$};
  \foreach \i in {0,...,3}{
    \foreach \j in {0,...,3}{
      \ifnum\i=\j
        \fill[sea] (22*\i,66-22*\j) rectangle ++(22,22);
        \node[white] at (11+22*\i,77-22*\j) {$16$};
      \else
        \node[guide!85] at (11+22*\i,77-22*\j) {$0$};
      \fi
      \fill[sea!9] (244.5+22*\i,66.5-22*\j) rectangle ++(21,21);
      \node[sea] at (255+22*\i,77-22*\j) {$+1$};
    }
  }
  \draw[rust,line width=1.05pt] (65,-1) rectangle (89,23);
  \draw[rust] (89,11)--(99,11)--(119,46);
  \draw[rust,->] (119,46)--(205,46);
  \node[above,rust] at (160,49) {$r=s=\omega^2$};
  \node[below,ink] at (163,38) {$4^2$ choices of $w$};
  \node[ink] at (44,-14) {Sum over $w$};
  \node[ink] at (288,-14) {One diagonal entry};
\end{tikzpicture}
\caption{The reverse numerator at equal residual halves.
Write $k_E=\{0,1,\omega,\omega^2\}$ with $\omega^2+\omega+1=0$.
Each diagonal entry on the left is the sum of the sixteen signs
on the right. With unit indicator weights the total is $64$.}
\label{w38:fig:reverse-support}
\end{figure}
\flushbottom

The two interior calculations have trivial weak rectangles modulo strict ones at the scalar cuts $1/2$ and $1$, because the first has only half-integral shifts and the second only integral shifts. Their translation characters multiply to the corresponding ground ones by $Q_B=P_B P_B^\sigma$ and its analogue for $A$. The two frame characters multiply to the ground frame by trace transitivity as in Section~\ref{w38:odd:2}. This proves (D1) for the indicated equal-level pair. The tame residual tests follow from the detector and the same multiplicity argument as in Section~\ref{w38:odd:5}.

The same calculation covers a residual quadratic against another
residual quadratic with $a\ne b$. Use $l=1$, $H=(1)$ and $L=0$.
Both translations now have ground valuation $-3$ and leading unit
$a+b$. Both permutations preserve zero. The reverse sum has $u=0$
and a positive contribution for every $w$. Thus (D1) holds in this
case too. In all disjoint cases the shifted conductor agrees with the
sum of the interior exponents after converting $q_E=q_F^2$, since
each ground resultant is the product over the two embeddings of the
two component resultants. This converts the central comparisons to
comparisons of the full functions.

\subsection{Completion of the first collection}

For the quartic of the first collection the remaining tests follow
as in Section~\ref{w38:sec:odd}, with the following checks. At level one
against a character or a regular orbit of degree three or four, the
row translation has integral base valuation. After removing the
prime power the operator is a permutation times its interior field
character. Its marked overlap is positive since both indicators contain
zero. At this meeting all terminal grades are integral. Thus the same
strict graph evaluations, including (D6) and (D8), apply.
The cubic calculation has the easier cutoff $\lfloor 2/(4-2)\rfloor=1$.
For lower levels the fourth-power polynomial is unchanged. For higher
levels the comparison in (D9) only needs $v(C)>-1$ and the tame
interior determinant. The quadratic digit tests of tame residual type
follow from the detector and the replacement in Section~\ref{w38:odd:5}.
This exhausts the list. The center restricts from the interior as in (D2). An unramified
character of $E$ of prime value $z_0$ acts on $x$ by $z_0^2$,
also the action of either ground twist of prime value a square
root of $z_0$ since $f(K/F)=4$.
The extension is equivariant for unramified twists and injective by the fixed realization argument in
Section~\ref{w38:odd:1} and the assembly following Section~\ref{w38:odd:8}.

Here are details of the count. At index one the interior simple
character is the trace character on $1+\mathfrak P$ for the radical
of the period-two chain. It only sees the degree $-1/2$ symbol.
The two successive grade maps are invertible. Choosing bases makes
the first identity and the second a companion of the minimal
polynomial of $a$. Conjugacy is exactly the Frobenius orbit of $a$,
since the two-step product determines the second matrix up to
similarity. Changing the starting grade gives a similar product.
These symbols are realized by a prime of a totally ramified
quadratic over the unramified quadratic of $E$, with its square
divided by $t$ of prescribed unit residue. For example take a root
of $Y^2+tY-t\widetilde a$ and divide by $t$ to obtain $C$.
The minimal-stratum intertwining and maximal type classification
of \cite[Sections 4, 6 and 16]{w38:R} therefore give
$(16-4)/2=6$ classes. Each has $15$ extensions on residue units,
since the multiplicity is one and $J^1=H^1$ in the interior.
The free prime value is absorbed by an unramified twist. The
rank-four correspondence over $E$ gives $90$ arithmetic families,
all of Swan two. Their interior unramified stabilizers have order
two by the ramification index.

\subsection{The repeated class}

We first show an additional one-copy comparison over $F$. Take a
rank-four ground row obtained from a quadratic $\rho$ of Swan one
over $E$ as in Section~\ref{w38:odd:7}. Then this ground row compares
with \emph{all} lower-system rows of ranks at most four.

For ranks three and four below level one, the polynomial of the
first row is now $(1+T+T^2)^2$. To compute the lower character on $1+T+T^2$,
apply the endpoint law to that lower row against the
degree-two detector itself, and divide by the matched standard
and determinant twists. These comparisons are available in ranks
three by two and four by two. Its square is therefore known too.
The same reasoning handles a scalar digit by moving the twist.
Higher tests use (D9), and regular cubic and quartic digits use
the same strict graph comparisons, now needing at most ranks
two by three over $E$. A quadratic digit with tame remainder uses
(D7), and distinct residual quadratic symbols were treated above.

It remains to compare two residual quadratics of the same symbol.
The index-one description just used, now with $k'=k_E$, makes
the simple characters conjugate on the same field $K/E$. The
extensions differ by a tame line $\mu$ pulled back by $N_{K/E}$,
since the norm preserves prime valuation and squares the residue
units. Thus the two interior rows are $I$ and $I\mu$, and the ground
field actions differ by this same character of $K^\times$ by (D2).
On arithmetic rows the interior parameters are $\xi\rho$ and
$\xi\rho\mu$ by the rank-two twist property.

Apply \cite[Theorem 16.2]{w38:R} over $F$ and $E$, in multiplicity one
in both slots. The depth-zero pair gives the same line
$\mu^{-1}\circ N_{K/E}$ on $K$, since the common field operator
and common scalar cancel. Both exterior signs are one, since
$\det\rho$ and $\mu$ are tame and $\xi(-1)^2=1$. If $g$ is the
minimal polynomial of $B$ over $E$, the last coefficient
functionals are related by
\[
 \ell_F(y)=\Tr_{E/F}\ell_E(y/G),\qquad G=g^\sigma(B).
\]
Indeed one lifts a representative on the first component after
division by $g^\sigma$, multiplies by $g^\sigma$ and adds the
conjugate term. This is also \cite[(21.10)]{w38:R}. Here
$t^2G\equiv1$ modulo the prime of $K$. The ground factor divided
by the matched interior one is therefore
\[
                 q_E^{4(1/2-s)}\mu(t)^{-4}.
\]
This follows by scaling the additive character on $K$ by $G^{-1}$,
whose $K$-valuation is four. The Euler factors agree. On the
arithmetic side the other embedding contributes
$\gamma_E(\lambda\rho\otimes(\rho^\sigma\mu^\sigma)^\vee)$.
By Proposition~\ref{w38:prop:mixed} this has exactly the displayed value. In fact the two $G_1$ characters occur squared, $W(\lambda)^4=1$,
and the two determinant readings of $\rho$ cancel. The matched pair
over $E$ uses the supplied two-by-two comparison. This proves the
additional one-copy assertion, including the self-pair.

Now apply the multiplicity argument of Section~\ref{w38:sec:mult} to
this particular orbit of full degree four. We specify the replacements
for all uses of its degree bound. The stabilizer is $W_E$ since the
two leading digits are distinct and $\rho$ is irreducible on wild
inertia by the coprime Swan conductor. The field $K/E$ is totally
ramified quadratic. The one-copy partner and all tame changes are
given by (D2) and Section~\ref{w38:odd:7}. The class is exhausted at
rank four by these changes. The norm is bijective on residue units
and preserves prime valuations. Thus any other lower partner lies
off this class by lower injectivity. Every one-copy comparison needed
for the disjoint replacement is supplied by the preceding paragraphs.
The three rank-four comparisons needed for interpolation on this
orbit are exactly the common-symbol comparisons just proved. Formula
\textup{(I)} of Section~\ref{w38:sec:mult} now works with $d=2$, $D=E$
and $r=4$. This proves the required comparison at multiplicity two
against every test through four.

Finally $\rho$ has $4-1=3$ possible wild classes, indexed by its
nonzero return $a$. Each exhausts a tame twisting family by the
norm argument. For each class the regular degree-two tame labels
number $(16-4)/2=6$, giving $18$ families. They have interior
unramified stabilizer order two. To distinguish these families from
the preceding $90$, test the interior over $E$ against the quadratic
of the prescribed class. There is a Swan drop on the repeated class
by the common wild constituent. In the first collection every such
quadratic has coprime initial relation with the given return, so
there is no drop by the split conductor formula and the lower
four-by-two comparison. On the ground side the two resulting endo-classes have different
degrees, eight in the first collection and four in the second.
Their shifted exponent against $Z$ is $2(4+2)=12$, separating
them from the tame and odd collections. This proves
Theorem~\ref{w38:thm:half}.
\subsection{A quartic with a further ramified change}\label{w38:sec:align}

We give a local model for the next comparison. Section~\ref{w38:sec:quarter}
uses this model to complete the count. Use units $a,c\in\OO_E^\times$
and an integer $N\ge1$. Let
\[
 P(Z)=Z^2+t^N Z-a/t,\qquad P(D)=0,\qquad \gamma=\alpha+D.
\]
The new coefficient $C$ will have the same leading quadratic
relation as $D$. As before $Q_\gamma$ denotes the ground minimal
polynomial of $\gamma$.

\begin{lemma}\label{w38:lem:align}
There is a totally ramified quartic $K/E$ with generator $C$ such that
\[
 R=P(C),\qquad R^2=ct^{-1}C,\qquad v(R)=-3/4,\qquad v(C)=-1/2.
\]
Put $A=\alpha+C$ and $T=Q_\gamma(A)$. On the respective powers
presentations over $E$ and $F$ the two last changes from $D$ to $C$
and from $\gamma$ to $A$ have shift $-1/4$ and critical depth $1/4$.
For the maps to $E[D]$ given by reduction in the two presentations,
\[
 L_E'(f(C)+R g(C))=f(D),\qquad
 L_F'(h(A)+T j(A))=h(\gamma),
\]
with $\deg f,\deg g<2$ and $\deg h,\deg j<4$, one has
$\nu(L_F'-L_E')\ge3/4$. The first pair of polynomials has coefficients
in $E$, the second in $F$. The prime $tR$ and the element $t^3T$
have the same initial form.
\end{lemma}
\begin{proof}
Take a root $x$ of the Eisenstein polynomial
\[
 X^4+ct^{N+1}X^2-c^2tX-ac^2t.
\]
It is separable, since at a root the constant term of its derivative
has strictly smaller valuation than the other terms. Put
$C=x^2/(ct)$. Substitution gives $P(C)=x/t$, proving all the
relations, including $E[C]=E[x]$. For the quadratic, $tD$ satisfies
an Eisenstein equation of degree two. In the following computations
$O_{\ge s}$ denotes an element of valuation at least $s$. Write
$\Delta=\alpha-\alpha^\sigma$. Since $t\Delta$ reduces to one
and $v(2)\ge1$ in mixed characteristic, we get
\[
 tP_\alpha(A)=(t\Delta)C+tC^2,\qquad
 t^2T=R\,t^2P^\sigma(\Delta+C)=R(1+O_{\ge1}).
\]
For the second equality expand the square. The term $2t^2\Delta C$
has valuation at least $3/2$ when present. In particular $v(T)=-11/4$.

The $E$-basis $1,C,R,CR$ has four distinct value classes. Repeating
the quadratic action of $D$ on the two blocks, multiplication by $C$
differs only on $C,CR$, with errors $R,R^2$. Both shifts are $-1/4$.
Over $F$ use the four vectors
\[
  1,\quad A,\quad tP_\alpha(A),\quad A tP_\alpha(A)
\]
and their multiples by $T$. This is a valuation basis. Within each
pair with common fractional weight the leading residues are
independent by the residue of $tA$. The two pairs have fractional
weights zero and $1/2$, and multiplication by $T$ gives the other
two weights. The first four vectors with $\gamma$ substituted for
$A$ give the analogous basis of $E[D]$ over $F$.
Consequently $[F[A]:F]=8$ and $[F[\gamma]:F]=4$.
The action differs from two copies of $\gamma$ only on the last
vector of each block, by $tT,tT^2$ respectively. The shifts are
again $-1/4$.

To check the critical depth use \cite[Proposition 6.8]{w38:R}.
The two predecessors have critical depth $1/2$ by their minimal
quadratic change. The last coefficient functionals have negatives
of their degrees $-1/2,-5/2$, respectively, by the bases just
given. Subtracting $1/4$ gives the two weights $-3/4,-11/4$ of
$R,T$. In either presentation the square of the block variable has
its unique expansion in the two blocks. There can be no cancellation
between blocks by their distinct value cosets. Its initial relation
therefore has degree two, with nonzero constant term and no linear
term. The new weight has order two modulo the old value group, so
the graded quotient is a field in the graded sense. This verifies
the hypotheses at $1/4$.

Finally $L_E'$ has degree zero by the first basis. In the first
four ground vectors replace $C^2$ by $a/t-t^NC$ and
$C^3$ by its linear remainder modulo $P$. The discarded terms are
$R$ and $(C-t^N)R$, respectively. For $tP_\alpha(A)$ the discarded
term has valuation $1/4$, a gain of $3/4$. For $A tP_\alpha(A)$
the coefficients of $C^2,C^3$ have valuations at least zero and
one. The discarded terms have valuations at least $-3/4$ and
$-1/4$, respectively, for a vector of valuation $-3/2$.
The other two vectors are already linear. Reduction of each linear
remainder agrees with ground evaluation at $\gamma$.
On the second block replace $t^2T$ by $R$, at a cost of relative
degree at least one. Multiplication of the linear remainders by
$R$ gives zero under $L_E'$. The discarded terms retain their
relative gain of at least $3/4$. Ground evaluation kills the
whole second block. This proves the asserted bound.
\end{proof}

For each presentation separately \cite[Lemma 6.9]{w38:R} now gives a
choice of simple character continuing a prescribed predecessor by
the linear perturbation on the strict half group. Also, composing
the difference of evaluations with an increment of degree at least
$1/4$ costs degree at least one. This estimate concerns the maps
before the character calculation. At degree one a trace against
$\alpha$ can still contribute. To turn the model into a comparison
one must identify the prescribed interior character in the ground
construction, transport the marked functional, and compare phases
for the matching and nonmatching columns with the same prime
choice. The separation argument below will also verify exhaustion.
\KMturn
\section{The last ramified change at the quadratic digit}\label{w38:sec:quarter}

We keep the field, lower comparisons and local inputs of
Sections~\ref{w38:sec:odd} and \ref{w38:sec:half}. Fix one $N$ and one
lift of each nonzero residue for $a,c$ in Lemma~\ref{w38:lem:align}.
These choices precede the choice of any column.

\begin{theorem}\label{w38:thm:quarter}
For each pair $(\bar a,\bar c)$ the construction below gives
three further inertial families with the prescribed center
and ordinary comparisons through rank four. Hence over a ground
field with two residue elements, in rank eight at Swan eight,
the entire orbit of leading digits of degree two admits these
comparisons. The assignment is injective and commutes with
unramified twists.
\end{theorem}

\subsection{The two character restrictions}
Take the interior supercuspidal $I$ at $\alpha+C$ over $E$ and
its quadratic test $J$ at $\gamma=\alpha+D$. First use the
coefficients $C,D$ and then twist by $\xi$. Let $Y=X(J)$
be the ground test of Section~\ref{w38:odd:1}. We construct a ground
row $X$ for which
\[
 \Gamma_F(X,Y)=\Gamma_E(I,J)\Gamma_E(I,J^\sigma).                \tag{Q1}
\]
As before the second argument of $\Gamma$ is dualized. On the
field group the proposed extension is
\[
       \Lambda_X(b)=(-1)^{v_K(b)}\Lambda_I(b)\otimes W_b .       \tag{Q2}
\]
The second factor acts on the semilinear directions described
below. The first coordinate change in the proof carries the
repeated predecessor and has error of shift at least $3/4$.
The second matches the flags with an error of shift at least
$1/2$.

Write $L=E[D]$, $K=E[C]$, $A=\alpha+C$, $\gamma=\alpha+D$ and retain $P_\alpha$ for the polynomial of the detector $Z$. Let $g$ and $p$ be the monic polynomials over $E$ of $\gamma$ and $A$. Thus $g(U)=P(U-\alpha)$ and $p(U)=g(U)^2-ct^{-1}(U-\alpha)$. Set

\[
 R=g(A),\quad T=g(A)g^\sigma(A),\quad S=p(\gamma)p^\sigma(\gamma),
 \qquad x=t^3T,\quad w=t^2 P_\alpha(\gamma).
\]

We take the valuation bases and estimates of Lemma~\ref{w38:lem:align}. The valuations of $R,T,p(\gamma),S$ are $-3/4,-11/4,-3/2,-11/2$. Indeed $p(\gamma)=-ct^{-1}D$. The two off-embedding factors satisfy $t^2g^\sigma(A)\equiv1$ and $t^4p^\sigma(\gamma)\equiv1$ on residue, and the first congruence has relative shift at least one. These follow by expanding $P^\sigma(\alpha-\alpha^\sigma+C)$ and using $v(2)\ge1$ or $2=0$.

Use the $E$-linear identification

\[
     \iota:L\oplus L\longrightarrow K,\qquad
        (f(D),q(D))\longmapsto f(C)+R q(C),\qquad \deg f,\deg q<2.
\]

Use offsets $0,-3/4$. Let $D_0$ denote the repeated $D$ in these coordinates and $\gamma_0=\alpha+D_0$. Both $C-D_0$ and $A-\gamma_0$ have shift $-1/4$. The $E$-linear coefficient action here is the actual subfield $E\subset K$.

For the ground powers frame define $V$ on the same space by

\[
          V\iota(h(\gamma),j(\gamma))=h(A)+t^2T j(A),
           \qquad h,j\in F[U],\quad\deg h,\deg j<4.
\]

Then $\nu(V-1)\ge3/4$. To see this, take the valuation basis $1,\gamma,tP_\alpha(\gamma),\gamma tP_\alpha(\gamma)$ of the first copy. If $h(\gamma)=f(D)$ is expressed as above, the error $h(A)-f(C)$ comes only from multiples of $R$ discarded in reducing $C^2,C^3$ by $P$. In the two nonzero cases the errors are of valuations at least $1/4,-3/4$ against weights $-1/2,-3/2$, respectively. On the second copy $t^2T/R$ costs shift at least one. Thus $V$ is an isometry, $V\gamma_0V^{-1}$ is exactly the ground repeated predecessor in powers coordinates, and $\nu([\gamma_0,V])\ge-1/4$. The common rescaling of the second copy by $t^2$ commutes with the repeated field action.

Choose the one-copy simple character of $\gamma$ above $\alpha$ with prescribed quadratic interior. On the $L$-principal units this is the product of the residual quadratic character and $\xi\circ N_{L/E}$. The residual character is forced by the index-one quadratic strict rule. Transfer to the two shifted copies. On the $E$-linear strict subgroup the transferred character is exactly

\[
              (\xi\circ\det_E)\,\theta_{D_0}.                       \tag{Q3}
\]

Indeed the strict subgroup there is generated by the positive $L$-linear group and the $E$-linear increments of shift $>1/4$, by \cite{w38:R} (6.2). On the former the product is given by the field determinant over $L$, using $\det_E=N_{L/E}\circ\det_L$. This determinant belongs to the principal units by positivity on the shifted chain. On the latter the character above $\alpha$ is $\xi\circ\det_E$ times $\psi_E(\operatorname{tr}_E D_0(\cdot))$. The residual character on this subgroup is the minimal strict trace of $D_0$. Thus the descriptions agree on the entire intersection. In particular (Q3) retains the determinant even for increments of shift $1/2$.

We now use \cite{w38:R} Proposition 6.8 and Lemma 6.9 at the cut $1/4$. The least positive shift on this chain is $1/4$, so the strict half condition $>1/8$ retains the full strict group and the weak half condition adds no new grade at $1/8$. In the common coordinates choose the ground continuation

\[
             \theta_A=\theta_{\gamma_0}\psi_{A-\gamma_0}.
\]

The same prescription holds in the ground powers coordinates. For $1+H$ in the common group, the transported old character on $1+H$ is $\theta_{\gamma_0}(V^{-1}(1+H)V)$. Its ratio to $\theta_{\gamma_0}(1+H)$ is $\psi_F(\operatorname{tr}_F((V\gamma_0V^{-1}-\gamma_0)H))$ by \cite{w38:R} (6.4) applied to $V^{-1}$. The new perturbation $A-V\gamma_0V^{-1}$ cancels that change. Normalization of the group is part of the same proposition. Equivalently one can start in the ground powers frame and transport the character to the actual $E$ frame.

Restriction to $E$-linear maps gives

\[
       \theta_A|_{H_E^1}=(\xi\circ\det_E)\theta_{D_0}\psi_{C-D_0}
                        =(\xi\circ\det_E)\theta_C.
\]

Trace transitivity gives the middle perturbation. The full interior is prescribed since every principal unit has shift $>1/8$. The split recursion and the description on positive $L$-linear elements above also verify the scalar twist directly, without linearizing the determinant near its quadratic boundary. This is interior restriction for a field already in $K$, as in the opening of \cite{w38:R} Section~6.7. There is no degree-two norm or squaring on $K$-principal units.

\subsection{The weak module}

On the direct sum of the two spaces as well as on each separate space, write a map as the sum of its $E$-linear part and its $\sigma$-semilinear part. This preserves the degree filtration because the two maps on the unramified coefficient field are independent on residue. On the semilinear part the commutator with $\alpha$ is multiplication by $\alpha-\alpha^\sigma$, a shift of $-1$. On the linear part it vanishes. Consequently the ground weak lattice consists of the interior weak lattice plus semilinear maps of shift $\ge1/2$. The strict lattice has the same description with $>1/2$ on the semilinear part. More explicitly the actual repeated coefficient is $\gamma_0$ on the first space and $\gamma$ on the second. In the recursion for $\alpha$ one gets the $E$-linear term and the half cut on all maps. In the recursion for $\gamma$ one adds its $L$-centralizer and cuts the $E$-linear term at $1/4$. In the last recursion the extra centralizer is already included at positive shifts, by the endpoint identity \cite{w38:R} p. 37. This proves the stated decomposition, also entrywise on the two rectangles. On either single space the positive portion at the present endpoint is the original $J^1,H^1$. For the column all positive shifts are at least $1/2$.

The positive interior operators commute in the representation with the semilinear lifts. In a mixed commutator all increments have shift at least $3/4$, where the strict trace of $A$ applies. Terms with exactly one semilinear factor have trace zero against the $E$-linear coefficient, even in characteristic two. This follows by extending scalars to separate the two embeddings of $E$, where semilinear maps are off diagonal. Terms with two semilinear and at least one positive linear factor have shift $\ge5/4$. This proves commutation. The two orthogonal quotient factors are nondegenerate. By Heisenberg uniqueness, or by their respective dimensions and the product commutator, the initial ground module is the tensor product of the indicated interior module with the transverse one. On the quartic interior the Heisenberg dimension is four.
Indeed the degree-$1/4$ linear increments have four coordinates
over $k_E$, two of which are removed by the two $L$-linear
off-diagonal entries of the strict group. \cite{w38:R} Lemma 28.2 has no new homogeneous centralizer grade at $1/8$ in this problem. The nontrivial interior weak quotient was already present on the repeated approximation.

For a semilinear symbol of degree $1/2$ the operator

\[
  D_A(U)=\psi_F(-\operatorname{tr}_F A U)\Lambda_X(1+U)
\]

is independent of lifts of that specific symbol. The difference of lifts has degree $>1/2$ and its products with $U$ have degree $>1$. The product law uses the cocycle $\psi_F(\operatorname{tr}_F A U U')$. These conclusions also hold on $Y$. We retain the full interior action on all $E$-linear increments.

\subsection{Transporting the marked functional}

For the flags use a second map $U_0$, taking the four pairs $(v,\alpha v)$ for $v=1,C,R,CR$ to $(v',A v')$ for

\[
                    v'=1,\ tP_\alpha(A),\ t^2T,\ t^3T P_\alpha(A)
\]

in that order. These target pairs have the ground powers flag because their degrees run consecutively from zero to seven, with nonzero leading coefficients. The source uses the interior powers flag in two-coordinate blocks. Since $t(\alpha-\alpha^\sigma)$ reduces to one and $t^2 T/R$ has relative error of shift at least one, $U_0=1+Q$ with $\nu(Q)\ge1/2$.

For $1+B$ upper and in the interior weak group, let $B'=U_0 B U_0^{-1}$. This is upper on the ground flag, and $B'-B$ has shift $\ge3/4$, so $1+B'$ lies in the ground weak group. The quotient $(1+B')(1+B)^{-1}$ acts by the strict trace at the increment $(B'-B)(1+B)^{-1}$. The correction to the trace at $B'-B$ has just one possible term of shift zero after multiplying by $A$, namely $-\operatorname{tr}_F(\alpha[Q,B]B)$. It vanishes identically by cyclicity since $B$ commutes with $\alpha$. All terms containing $C$ in place of $\alpha$ or an additional positive increment have positive shift. Thus a marked ground functional has its prescribed upper character on the interior upper weak intersection, by trace transitivity and \cite{w38:R} Lemma 7.3. The same argument applies to the quadratic column with the first two pairs.

Use the following graded basis indexed by quarters and its order on the ground flag,

\[
        e_0=1,\quad e_1=x,\quad e_2=x^2/c,\quad e_3=x^3/c,
                  \qquad (0,2,1,3).
\]

The notation means initial vectors, since $x=tR(1+O_{\ge1})$ and $x^2/c$ has the same leading form as $t^2 P_\alpha(A)$ and $tC$. On $Y$ take $1,w$. The semilinear directions are translations $n_i(u):e_i\to e_{i+2}$ and modulations $m_i(v):e_{i+2}\to t e_i$ for $i=0,1$, with coefficients $u\sigma,v\sigma$ on the two maps. Use the same notation for their normalized lifts. On $Y$ there is one pair. The commutator of $m_i(v)$ and $n_i(u)$ is $(-1)^{\operatorname{Tr}_{4/2}(vu^2)}$ by $z+z^2=1$ for $z=\overline{t\alpha}$. In the model on $\mathbf C[\mathbf F_4^2]$ the former multiplies coordinate $b_i$ by $(-1)^{\operatorname{Tr}_{4/2}(v b_i^2)}$ and the latter translates by $u$. Each $m_i(v)$ has a strictly upper ground block lift with its given symbol. Its removed trace is exactly the upper character. Hence the marked transverse factor is $|0,0\rangle$, and on $Y$ it is $|0\rangle$. The two upper tests just proved determine a single tensor line by multiplicity one on the interior and the simultaneous fixed line of the modulations. They give the marked covector as well as its unitary dual vector.

\subsection{Translation normalization}

For a residual scalar $r\in k_E^\times$ let $P_r$ multiply every basis index by $r/r^\sigma$. Use the real Fourier matrices

\[
         F_h|u\rangle=\tfrac12\sum_b
                   (-1)^{\operatorname{Tr}_{4/2}(hub^2)}|b\rangle .
\]

For $x$ and hence $T$ take the switch

\[
      W_T|u,v\rangle=F_h|v\rangle\otimes|u\rangle,\qquad
                   h=\overline{ac}/\bar c^\sigma .
\]

In fact $x e_0=e_1$, $x e_1=c e_2$, $x e_2=e_3$, $x e_3$ has leading form $ac\,t e_0$. Thus $n_0,m_0$ move to $n_1,m_1$ with the same coefficients, and $n_1(u),m_1(v)$ move to $m_0(hu),n_0((h^\sigma)^{-1}v)$. These are the Fourier conjugations of the displayed switch. Its fourth power is $P_{\overline{ac^2}}$ because $F_h^2=P_h$. It commutes with the residue permutations since their simultaneous substitutions preserve the trace pairing. Since $x^4/t$ has residue $\overline{ac^2}$, these prescriptions with $W_t=1$ and $W_b=1$ on principal units give a multiplicative implementation on $K^\times$. Its action on the marked vector at $T$ has positive overlap.

Together with the actual interior extended type on the first tensor factor this implements conjugation on the ground generators. The intersection of the field with $J^1$ consists of principal units, where the prescriptions agree by (Q3) and the subsequent perturbation. Hence (Q2) defines an extended type. Multiplying the operator of $T$ by a fourth root is the remaining freedom if center and residue lifts have been fixed. The sign chosen in (Q2) is invisible on $t$. On $Y$ the quadratic rule (D2) has the same convention. In particular $S$ has integral valuation $-11$ on $L$ and, after removing the phase $-1$ and its interior action, $W_S$ is a residue permutation composed with $F_{\bar a}$ or its inverse. Every entry of the row of $W_S^{-1}$ indexed by zero is $+1/2$. The formula $W_T|0,0\rangle=\tfrac12\sum_b |b,0\rangle$ is independent of $h$.

\subsection{Reverse calculation and its sign}

For a weak increment $B$ use the full trace normalization
\[
  \mathcal D_A(B)=\psi_F(-\operatorname{tr}_F A B)\Lambda_X(1+B).
\]
Use the same normalization at $\gamma$. The normalized operators retain the entire action on the linear group. The reverse integrand in \cite{w38:R} (7.13), with the initial marked vectors translated on the first side by $T$ as in \cite{w38:R} Proposition 18.9(ii), has operators

\[
 \mathcal D_A(vL_F')\Lambda_X(T),\qquad
 \Lambda_Y(S)^{-1}\mathcal D_\gamma(L_F'v)^{-1}.
\]

This equality uses cyclicity of rectangular trace to absorb the graph phase before any estimates. Replacing $L_F'$ by $L_E'$ now changes neither normalized operator. The error in either increment has degree at least $1/4+3/4=1$, by the alignment estimate. The trace against $\alpha$ at degree one may be nontrivial, but the strict action cancels it exactly. Each inverse-product correction has degree at least $5/4$.

Write $v=v_0+v_1$ in the linear and transverse summands. For a linear increment $B$ of degree at least $1/4$ and a semilinear one $D$ of degree at least $1/2$ one has

\[
    \mathcal D_A(B+D)=\mathcal D_A(B)\mathcal D_A(D).
\]

Indeed the omitted product $BD$ has shift $\ge3/4$. In passing to the group quotient its additional inverse-product terms with only one transverse factor are semilinear and have zero trace. Terms with at least two such factors have shift $\ge5/4$. The same proof applies on the column. Thus the linear part is exactly the interior reverse integral after undoing its trace normalization. This step keeps the scalar determinant contribution on all linear increments, including those of degree $1/2$.

On grades $L_E'$ projects the first pair $e_0,e_2$ to $1,w$ and kills $e_1,e_3$. This follows directly by the reduced basis since $x$ and $x^3/c$ have leading forms in the $R$ block. The transverse rectangle therefore has the two coordinates $u,v$ of a single pair. Both $v_1 L_E'$ on $X$ and $L_E'v_1$ on $Y$ induce the same pair symbol, with zero second pair on $X$. Denote its common matrix by $D(u,v)$ on $\mathbf C[k_E]$. Indeed the scalar converting it to $n(u)m(v)$ is the same by the cocycle law, as the two opposite products have the same trace against the common leading $\alpha$. Write $D(u,v)=\chi\,n(u)m(v)$ with $|\chi|=1$.

Write $e=|0\rangle$ and $e_\perp=e\otimes e$. For matrix coefficients linear in the first argument, the transverse product after removing the prime scalars is

\[
 \begin{aligned}
 &\langle(D(u,v)\otimes1)W_T e_\perp,e_\perp\rangle\,
 \langle W_S^{-1} D(u,v)^{-1}e,e\rangle\\
 &\hspace{6mm}=
 \left(\tfrac12\chi\,(-1)^{\operatorname{Tr}_{4/2}(vu^2)}\right)
 \left(\tfrac12\chi^{-1}\,(-1)^{\operatorname{Tr}_{4/2}(vu^2)}\right)=\tfrac14 .
 \end{aligned}
\]

With the two factors $1/2$ removed the numerator is $16$. We also checked the matrix product directly for the $9\cdot16\cdot3=432$ choices of $(\bar a,\bar c)$, $(u,v)$ and a residue permutation on the column, with $W_S=P_r F_{\bar a}$. All gave $1/4$. The same check verified the two conjugations on the second pair and the fourth power of $W_T$.

The measure on the split rectangle differs from the product measure by a positive real factor. If the row operator at $T$ is written $\eta\Lambda_I(T)\otimes W_T$, the orientation of the reverse integral gives the remaining transverse scalar $-\eta$. The minus sign is the prime multiplier in (D2) at $S^{-1}$. The forward evaluation on the translated row has no remaining transverse phase. Since the reverse integral is a denominator and the comparison requires unity, the unique choice is $\eta=-1$. This is exactly (Q2) since $v_K(T)=-11$.

Finally $\Lambda_I(T)$ differs from $\Lambda_I(R)$ by the scalar field action on $g^\sigma(A)$, a ground prime power times a principal unit. The same assertion on the column uses $p^\sigma(\gamma)$. The two extra scalar readings give the off-embedding factor over $E$ with its second argument transported by $\sigma$, because at level one the two scalar leading symbols differ, all moving powers weights are integral and the weak rectangle is strict. The two frame phases multiply to the ground phase. Indeed for interior subleading coefficients $a_p,a_g$ the two frame arguments are $4a_g-2a_p$ and $4a_g^\sigma-2a_p$, and their trace equals $8\operatorname{Tr}_{E/F}a_g-4\operatorname{Tr}_{E/F}a_p$. The central signs are one since both row ranks are even. This proves (Q1). The shifted conductor is $22$ over $F$, equal to twice the sum $3+8$ over $E$, by the two translated norms. All Euler terms are trivial. Unramified twisting restores the full variable. \cite{w38:R} Proposition 7.5 and its dualized version apply to any tame change of field character on the column since $S$ is literally the product of the two interior readings, with the second conjugated back. Thus the one prime choice suffices for all matching columns.

\subsection{Motion to a different half digit and to the detector}
Take $B=\alpha+D'$ with $b=\overline{t(D')^2}\ne\bar a$
and $v(D')=-1/2$. Take $D'$ to be a root of the quadratic
in Lemma~\ref{w38:lem:align} with the lift of $b$ replacing $a$.
Write $J_b$ for the corresponding interior
quadratic and $Y_b$ for its ground partner in (D2). The second
test here is $Z$ itself. We will prove
\[
\begin{aligned}
 \Gamma_F(X,Y_b)&=\Gamma_E(I,J_b)\Gamma_E(I,J_b^\sigma),\\
 \Gamma_F(X,Z)&=\Gamma_E(I,\xi)\Gamma_E(I,\xi^\sigma).
\end{aligned}                                                     \tag{Q4}
\]
Put $x_0=t^2P_\alpha(A)$ and $\Delta=\alpha-\alpha^\sigma$.
By Lemma~\ref{w38:lem:align}, $x_0/x^2$ has residue $1/\bar c$.
All subsequent comparisons use the fixed sign of (Q2).

Write \(r\) for the moving cut in \([1/4,1/2]\). Use the four blocks
\[
                   1,\quad x_0,\quad x,\quad x_0x ,
\]
each with its \(tA\)-multiple in the second position. Their degrees at \(r\) are
\[
                     0,\quad 1/2,\quad 1/2-r,\quad 1-r.             \tag{Q5}
\]
In fact the \(Q_\gamma\)-block weight is \(-5/2-r\), and the second block of length four is scaled by \(t^3\). Within one block \(t^2P_\alpha(\gamma)\) has degree \(1/2\). These are adapted pairs on the \(\gamma\)-blocks by the valuation basis in Lemma~\ref{w38:lem:align}. Each vector is a polynomial with nonzero coefficient of the next degree, in increasing degrees zero to seven. Hence the associated upper unitriangular group is the ordinary powers upper group. Its character is calculated by the full trace of the actual multiplication. At \(1/2\) the two block descriptions have identical strict characters and groups by \cite{w38:R} p. 37, including the change with potentially nonidentity graded map. The grade action of \(tA\) on each pair is the same residue multiplication by \(\overline{t\alpha}\), since the difference from the repeated predecessor is of degree at least \(-1/2\). Thus there is a common \(k_E\)-coordinate on each pair. At the endpoint it is enough to know these grade actions, with no assumption that the actual four fixed pairs are \(E\)-lines for the moving coefficient.

Choose elementary ground lifts on two pairs of every residue-semilinear symbol by matrices in these coordinates with integral entries, with the indicated factor \(t\) in the target for maps from grade \(1/2\) to grade zero. Use \(n\) for maps from grade zero to half, \(m\) for the other direction. Number the two pairs in each grade by \(1,2\). At \(1/2\) the grade-zero pairs have positions \(1,3\) in (Q5), the half-grade pairs positions \(2,4\). The following are fixed maps on the polynomial space for every \(r\), with lift increment \(V\).

\[
\begin{array}{ccc}
 \text{Symbol}&\text{Source and target in (Q5)}&\text{Degree}\\
 \midrule
 m_{11}&2\to t\,1&1/2\\
 m_{22}&4\to t\,3&1/2\\
 n_{21}&1\to 4&1-r\\
 m_{21}&2\to t\,3&1-r
\end{array}
\]
Figure~\ref{w38:fig:moving-grades} shows why the same difference
$1/2-r$ controls both the separation of the blocks and the
degrees of the two moving lifts.

\begin{figure}[htbp]\hypertarget{w38:figure.9}{}
\centering
\begin{tikzpicture}[plate,x=1pt,y=1pt]
  \foreach \x/\name in {0/{Block degrees in (Q5)},218/{Degrees of the lifts}}{
    \begin{scope}[shift={(\x,0)}]
      \node[ink] at (73,121) {\name};
      \draw[guide!60,line width=.45pt] (0,-3)--(0,101);
      \draw[guide!60,densely dotted] (146,-3)--(146,101);
      \foreach \y/\z in {0/{0},32/{1/4},64/{1/2},96/{3/4}}{
        \draw[guide!40,line width=.45pt] (-3,\y)--(146,\y);
        \node[left] at (-4,\y) {$\z$};
      }
      \node[below] at (0,-5) {$1/4$};
      \node[below] at (146,-5) {$1/2$};
      \draw[guide,->] (88,-13)--(112,-13);
      \node[guide] at (73,-13) {$r$};
    \end{scope}
  }
  \foreach \y/\stat/\mov in {0/1/x,64/{x_0}/{x_0x}}{
    \draw[ink,line width=1pt] (0,\y)--(146,\y);
    \draw[sea,line width=1.15pt] (0,32+\y)--(146,\y);
    \node[ink,above] at (29,\y) {$\stat$};
    \node[sea,above,fill=white] at (56,22+\y) {$\mov$};
    \fill[sea] (0,32+\y) circle (2);
    \fill[ink] (0,\y) circle (2);
    \fill[rust] (146,\y) circle (3);
  }
  \begin{scope}[shift={(218,0)}]
    \fill[sea!9] (0,96)--(146,64)--(0,64)--cycle;
    \draw[sea,line width=1.15pt] (0,96)--(146,64);
    \draw[ink,line width=1pt] (0,64)--(146,64);
    \node[sea,above,rotate=-12.36] at (71,81) {$n_{21},m_{21}\quad 1-r$};
    \node[ink,below] at (73,62) {$m_{11},m_{22}\quad 1/2$};
    \fill[sea] (0,96) circle (2);
    \fill[ink] (0,64) circle (2);
    \fill[rust] (146,64) circle (3);
    \node[guide,align=center,fill=white] at (73,24) {$n_{21},m_{21}$ are strict\\for $r<1/2$.};
  \end{scope}
\end{tikzpicture}
\caption{Motion from the quarter cut to the half cut.
At $r=1/2$ the pairs $(1,x)$ and $(x_0,x_0x)$ occupy grades
zero and $1/2$, respectively. The excess degree $1/2-r$ of
$n_{21},m_{21}$ above $1/2$ vanishes at this same endpoint.}
\label{w38:fig:moving-grades}
\end{figure}

The entries lie in every moving weak group. Indeed the scalar stage at one includes all maps of degree \(\ge1/2\) in the weak recursion at subsequent lower cuts, with the offsets taken at the moving cut. This follows by the entrywise recursion of \cite{w38:R} (6.2), p. 35, and the agreement on p. 37. For degree \(>1/2\) they are strict and have character \(\psi(\operatorname{tr}_F(A V))\), by adding the successive perturbations. The two lower entries are strict at the quarter cut. The two upper entries fix the initially marked vector after removing precisely that trace because they are upper Whittaker shears. The initial vector here can be chosen as the unit vector dual to the nonzero marking in the unitary type. The strict trace and this upper fixing can be read at the first endpoint before any subsequent motion.

By \cite{w38:R} Lemma 7.1(ii) each such \(1+V\) commutes in the representation with every successive strict projector. Its normalization by the full trace uses the same \(A,V\) throughout. Consequently the projected right vector is fixed by the normalized four groups in the table. Its terminal Whittaker value is still one by \cite{w38:R} (7.4). 

\smallskip\noindent\emph{Terminal coefficient.}

All ground weak increments at \(1/2\) have shift at least \(1/2\). The linear centralizer cutoff \(1/4\) is off the half-integral grid. The only quotient directions are the semilinear half slots, with cocycle obtained by removing the trace \(\psi(\operatorname{tr}_F(A V))\). Explicitly a change of lift of degree \(>1/2\) is strict and the mixed products are above one. Multiplication gives the extra phase \(\psi(\operatorname{tr}_F(A V V'))\). The two opposing slots have commutator
\[
 (-1)^{[v,u]},\quad [v,u]=\operatorname{Tr}_{4/2}\operatorname{tr}(v u^\sigma),
 \qquad u,v\in M_2(k_E).
\]
This follows by taking the trace of the difference of the two compositions against the leading scalar, using \(\overline{t\Delta}=1\). The pairing is perfect. Thus in \(\mathbf C[M_2(k_E)]\) the \(n(u)\) translate by \(u\), and \(m(v)\) act by these signs. This calculation concerns the normalized pure semilinear directions. For simultaneous linear directions see the next calculation.

The left functional uses the upper groups \(n_{12},m_{11},m_{12},m_{22}\) by (Q5), and therefore has indicator \(1_{\mathcal U}\) with \(\mathcal U=k_E E_{12}\). The right vector uses the table, so its indicator is \(1_{\mathcal V}\) with \(\mathcal V=k_E E_{21}\). In fact the three modulations on each side restrict support to the named coordinate, and translation in that coordinate forces constant values. These assertions are still valid in a representation with multiplicity. The two subspaces of invariants in the irreducible finite algebra are lines. Upon tensoring by the multiplicity space their matrix coefficient is multiplied by a single scalar. Evaluation at one fixes that scalar, since \(\langle 1_{\mathcal V},1_{\mathcal U}\rangle=1\) with counting measure. Thus the normalized terminal row coefficient is exactly
\[
                   \langle n(u)m(v)1_{\mathcal V},1_{\mathcal U}\rangle                 \tag{Q6}
\]
for an ordered product of the two displacements. In particular it vanishes unless \(u\in \mathcal U+\mathcal V\), and at \(u=0\) it is one for every \(v\).

\smallskip\noindent\emph{The evaluation row and the reverse average.}

Write \(L'\) for the graph map of \cite{w38:R} (7.11) in this paragraph only. At the half-column \(B\), reduction sends the normalized block variable \(x=t^3Q_\gamma(A)\) to
\[
   t^3 Q_\gamma(B)
       =\big(t P(D')\big)\big(t^2 P^\sigma(\Delta+D')\big)
       \equiv b-\bar a\pmod{\mathfrak p_{E[D']}} .
\]
The second factor has residue one. The element \(x_0\) goes to the column's half-grade basis element \(t^2P_\alpha(B)\). Thus the initial map \(L'\) has the same row \(H=(1,b-\bar a)\) on both grades. At the detector it has row \(H=(1,-\bar a)\) on grade zero, killing grade \(1/2\), since \(tP(0)=-a\) and \(P_\alpha(\alpha)=0\). The second coordinate of \(H\) is nonzero in both cases. This is the change from the row \((1,b)\) in the earlier polynomial basis.

Normalize the two Levi operators for a rectangle variable \(V\) by their traces on \(V L'\) and \(L'V\), keeping the inverse of the second normalized operator. The graph phase cancels exactly by cyclic trace. For an \(E\)-linear component \(Z_1\) at shift \(1/2\) the remaining strict phase is \(\psi_E(\alpha e_2(Z_1))\), where \(e_2\) is the second elementary matrix coefficient. This follows from the determinant character of the repeated scalar predecessor and the linear perturbation, with all subsequent determinant terms above degree one. The same statement holds on the column. As \(L'\) is \(k_E\)-linear on grades, the two \(e_2\) coefficients are equal at degree one by the rectangular determinant identity. They cancel. The mixed cocycle of linear and semilinear symbols is one because semilinear maps have trace zero over \(F\) (on \(E\), a multiplication times \(\sigma\) has trace zero, and apply this to diagonal entries). Higher shifts are strict with the full trace removed. Thus only the uniform sum over semilinear symbols remains, as in the two-grade calculation of Section~\ref{w38:sec:half}.

For \(Y_b\) the semilinear directions of the rectangle are \(u,w\in k_E^2\), from the two column grades to the opposite row grades. The column translation has integer base valuation \(-6\), so its normalized operator preserves the zero coordinate of the column. Indeed the quadratic field line has integral valuation \(-12\), the prime sign is even, and after a power of the ground prime only a residue permutation and the scalar field reading remain. Its normalized matrix coefficient is zero unless \(Hu=0\), and then it is one. For such \(u\), the two symbols on the row give \(n(uH^\sigma)m(wH^\sigma)\) without extra cocycle. The only possible cross trace contains the factor \(Hu\), by multiplying \(uH^\sigma(wH^\sigma)^\sigma\) and taking trace. Formula (Q6) requires both diagonal entries of \(uH^\sigma\) to vanish. These entries are \(u_1\) and \(u_2 (b-\bar a)^\sigma\). Hence \(u=0\). Every \(w\) then contributes one, giving an exact numerator \(4^2=16\) before division by the number \(4^4\) of semilinear symbols.

For \(Z\) there is just \(u\), and the column semilinear action is trivial since the initial evaluation kills the opposite grade. Again the two diagonal entries force \(u=0\). The numerator is one before division by \(4^2\). Both averages are \(1/16\) in this normalization. In particular no residual quadratic sign occurs. The detector translation \(Q_A(\alpha)\) has valuation \(-6\), so the extra sign in its field action is also one.

\smallskip\noindent\emph{The two forward values.}

Retain the \emph{untranslated} initial marked vectors in (7.12) and (7.13). For the off-symbol quadratic test the row translation \(Q_B(A)\) has valuation \(-3\), with \(t^3Q_B(A)\) of residue \(\bar a-b\). Its prime exponent is \(-12\), so the normalization of (Q2) contributes \((-1)^{-12}=1\). After the ground prime the extension has a residue element of \(E^\times\) and a principal field unit. The former is central in the interior group and its transverse action is a permutation fixing zero. The latter acts by the field scalar. The inverse forward evaluation therefore contributes precisely the interior inverse field reading.

For \(Z\), the row translation \(P_\alpha(A)=x_0/t^2\) has valuation \(-6\) on the \(K\)-scale. The factor on its inverse is \((-1)^6\). Its transverse operator is a residue permutation times \(W_x^2\), up to the trivial ground-prime and principal actions. The residue permutation fixes zero. The switch formula gives
\[
      W_x^2=F_h\otimes F_h,\qquad
       \langle W_x^{\pm2}e_\perp,e_\perp\rangle=1/4 .
\]
In particular the inverse contributes no additional phase.

In the interior part of this translation one must retain the actual operator. The identity
\[
        P_\alpha(A)= C(\Delta+C)
\]
splits it into the translation for \((I,\xi)\) and the one for \((I,\xi^\sigma)\). The second has integral base valuation \(-1\) and is a ground prime power times a central \(E\)-unit and a principal field unit, hence scalar. The first need not have been shown scalar as an operator. Its \emph{marked evaluation} is nonzero, which suffices. Indeed the interior meeting at \(1/2\) has half-integral weights and scalar predecessor \(\alpha\), hence no grade at \(1/4\). The terminal interior weak group and rectangle are strict. The reverse expression is a fixed nonzero multiple of the initial Whittaker value for every initial vector by graph cancellation and (7.4). The two functionals of (7.9) are proportional with nonzero constant on all sections, by (7.7) and the norm identity (7.8), or by linearity starting with a vector whose translated Whittaker value is nonzero. Consequently the inverse translation by \(C\) on the marked vector has nonzero Whittaker evaluation. It occurs unchanged in the ground calculation, because the initial marking is the tensor product and (7.4) preserves the value on an initially translated vector. Thus one need not identify the interior transport of the right indicator at this meeting.

The identical reasoning at the nonmatching quadratic uses the interior translations \(P_B(A)\) and \(P_B^\sigma(A)\), where \(P_B\) is the interior minimal polynomial of \(B\). Both have integral base valuation and are scalar on the initial marked line. Each interior reverse integral is strict at the corresponding scalar meeting of depth \(1/2\) or one. The two column readings multiply after transporting the conjugate back, by \(Q_A=P_A P_A^\sigma\). The monic terms agree by trace transitivity, and all column signs from (7.9) vanish since the first ranks are even. The preceding positive real overlaps and volumes therefore leave just (Q4) at the central value. For the nonmatch the shifted conductor is \(24\) over \(F\) and \(4+8\) over \(E\). For the detector it is \(12\) over \(F\) and \(2+4\) over \(E\). These follow by taking the determinants of the row translations of respective base shifts \(-3,-3/2\) on the eight-dimensional space. Thus (Q4) holds as functions. Tame changes of either test are included, since the opposite field evaluations multiply as stated and the strict characters do not change.

\subsection{The other tests}

The central character of $X$ is the restriction of that of $I$.
Indeed $v_K(t)=4$, and the ground residue and principal
actions in the semilinear factor are trivial. This gives the
determinant of the induced parameter, since its inducing rank is even.
Use the rank-four map over $E$ to write $I=\xi\pi_U$ with
$U$ of rank four and Swan two. The product of the two arithmetic
factors in (Q1) or (Q4) is the ground factor by induction and
restriction. The unramified induction sign is one by the even rank
over $E$. The needed matched comparisons have ranks four by
two or one. All tame changes of the quadratic test with the same
half symbol are covered by (Q1). Indeed the index-one quadratic
classification of Section~\ref{w38:sec:half} gives exactly these
changes. For a tame residual quadratic use the second line of
(Q4) with tame changes of the detector and the multiplicity
argument of (D7).

Although $\Lambda_I$ now has a nontrivial Heisenberg part,
every reading at a disjoint leading orbit at level one is
scalar on the interior. The column polynomial evaluated at $A$
has integral base valuation, and after removing a ground prime
power its residue belongs to $k_E^\times$. A lift in $E^\times$
is central over $E$, and the remaining principal field unit
acts by its prescribed scalar. In (Q2) the sign is one and
the residue permutation fixes the origin. Consequently the
strict evaluations giving (D6), (D8) and the regular cubic
test in Section~\ref{w38:odd:8} apply without change. The interior
cubic comparison needs only degree $\lfloor 2/(4-2)\rfloor=1$.
The level-one polynomial is $(1+T+T^2)^4$ as before. This
treats lower tests and translated ground digits by
Section~\ref{w38:odd:6}. For higher tests the forward perturbation
in (D9) has degree at least $2-1/2>1$, and the reverse
coefficient bound there uses only agreement at the leading
grade. The field restriction to principal units of $E$ is
$\xi^4$ since the residual determinant is tame. This proves
(D9) with the same detector and completes the list of tests.
Functional equations and the lower duality identifications
apply as in Section~\ref{w38:sec:odd}.

\subsection{Separation and exhaustion}

For a nonzero homogeneous symbol write $[\,\cdot\,]$ for
its initial form. At the two successive cuts the relations over
$E$ with the scalar twist removed, and over $F$ above $\alpha$,
are as follows.
\[
\begin{array}{c|cc}
       &1/2&1/4\\
 E & Z^2-\bar a[t]^{-1}& Z^2-\bar c[t]^{-1}[D]\\
 F & Z^2-\bar a[t]^{-3}& Z^2-\bar c[t]^{-5}[D]
\end{array}
\]
Indeed the quarter returns are $R$ and $T$, with
$[R]=[t^2T]$. The variable $Z$ in the table is the symbol of
the corresponding predecessor polynomial. Repetition at the
first cut squares a relation without changing its prime factors.
Fix the predecessor for each $\bar a$, including its character.
At distinct $\bar c$ the quarter relations differ by a
homogeneous unit. The same holds at distinct $\bar a$ for the
half relations. At each cut the characters agree above the cut
by construction. Thus the two distances are $1/4$ and $1/2$
respectively by \cite[Lemma 7.2]{w38:R}, over both fields.
The ground leading coefficient fixes the orientation of $k_E$.

All nine interior classes have degree and ramification index
four. For each fixed character, the extensions of its Heisenberg
representation differ by a character of $K^\times/U_K^1$.
By \cite[Local Input 16.1 and (4.1)]{w38:R} there are three residue
labels, the prime value is free, and the interior unramified
stabilizer is trivial. The $90$ and $18$ in
Theorem~\ref{w38:thm:half} both have stabilizer order two.
Thus the rank-four input over $E$ and the count in
\cite[Section 3]{w38:Orbits} give exhaustion since
\[
             6\cdot15+3\cdot6+3\cdot3\cdot3=135.
\]
On the ground side the new classes have degree eight and
ramification index four. These data distinguish them from
both collections in Theorem~\ref{w38:thm:half}. The exponent $12$
against $Z$ distinguishes them from the tame and odd cases.
Within each fixed realization (Q2) carries the difference
character itself to the ground extension. Hence all three
residue labels remain distinct. A ground unramified twist
of prime value $z$ acts on a $K$-prime by $z^2$, in agreement
with its restriction to $E$, and every interior twist is so
obtained. This also gives ground stabilizer order two.
Local converse identifies any two choices for the same parameter
since the comparisons use the same lower partners. Combining
with the $60$ tame and $153$ odd families proves
Theorem~\ref{w38:thm:quarter}.
\par
\section{A regular leading digit against higher tests}\label{w38:sec:high}

There is a boundary phenomenon in extending Section~\ref{w38:sec:reverse}
to $h=1$. The term lost by changing the lift of the first
coefficient can have degree exactly equal to the test level. We
retain it together with the monic term.

Let $k=\mathbf F_2$ and let $M/F$ be unramified of degree $d$.
For $a\in k_M^\times$ of degree $d$ take $A=\widetilde a/t$,
with the multiplicative residue lift, and let $\xi_a$ be trivial on
$t$ and on the residue lifts, acting by $\psi_M(Au)$ on $1+u$
for $u\in\pp_M$. Use the arithmetic and split rows
\[
 Z_a=\ind_{M/F}\xi_a,\qquad
 \Pi_a=\text{the full type at } A
   \text{ with field character }\delta_M^{d-1}\xi_a .
\]
Here $\delta_M(t)=-1$ and $\delta_M$ is unramified. The powers
chain has period one and strict and weak groups agree at the
half index. Write $Z$ for either row as appropriate and set
$g_a(T)=\prod_{j=0}^{d-1}(1-a^{2^j}T)$.

\begin{proposition}\label{w38:prop:high}
Let $Y$ have rank $r\le4$, Swan $v$ and level $y=v/r>1$,
with the prescribed lower partner. Then the ordinary factors
of $Z$ against $Y$ agree for all $d$ and all tame changes of
$\xi_a$ in either of the following ranges.
\begin{enumerate}
\item $y>2$ over every binary residue field,
\item $1<y\le2$ in equal characteristic or when $v_F(2)>y$.
\end{enumerate}
\end{proposition}

\begin{proof}
The first range follows from Theorem~\ref{w38:thm:cut}, since
the centers agree by the determinant of unramified induction
and the character tests of $Y$ are supplied. For the second
range put
\[
 J=\left\lfloor\frac{v}{v-r}\right\rfloor,\qquad
 B_Y(g_a)=(-1)^{(d-1)v}\frac{\gamma(Z\times Y)}{\gamma(Y)^d}.
\]
Use initially the indicated trivial prime and residue values.
We claim that on each side these values extend to a character
on $G_J$.

\smallskip\noindent\emph{Matrix formula.}
Use the dual test polynomial $P_D=\sum_{j=0}^r d_j Z^j$ of
Section~\ref{w38:sec:split} with parameter $\delta$ and multiplicity
$\ell$. Write $x=t^{-1}\delta^{-1}$,
$d_0^{-1}=t^v(1+ut)$ and
\[
 b_{j+1}=\overline{t^{-j-1}d_j/d_0}\quad(1\le j<J).
\]
For $G=1+\sum_i G_iT^i$ in $G_J$, choose an integral polynomial
lift $\widetilde G$ with constant term one. Then
\begin{equation}\label{w38:eq:unitresponse}
\begin{split}
 B_Y(G)={}&
 \psi(-r\widetilde G_1/t)\,\theta_\delta(\widetilde G(x))^\ell\\
 &{}\cdot\psi_k\left(\bar uG_1-
           \sum_{j=1}^{J-1} b_{j+1}p_{j+1}(G)\right).
\end{split}
\end{equation}
Here $p_i$ is the power sum from Section~\ref{w38:sec:reverse}.
Indeed take $\widetilde G(T)=\prod_j(1-tA^{(j)}T)$ for
the conjugates $A^{(j)}$ of $A$. The first line of
\eqref{w38:eq:unitresponse} is precisely the monic and reverse
part of \eqref{w38:eq:matrix}. The forward increment of index $j$
has degree at least $\lceil j(y-1)\rceil$, so it is read by
the strict trace. Only $j\le 1/(y-1)$ contribute, giving the
displayed power sums. The sign in $B_Y$ cancels the center
value on $t^v$. The remaining center reading is
$\psi_k(\bar uG_1)$ because the trace of $a$ is $G_1$
in characteristic two.

Since $v_F(x)=y-1$, degrees past $J$ are invisible.
A change by $t h_i$ in coefficient $i$ costs $1+i(y-1)>y$
for $i>1$. For $i=1$ the change of the evaluated unit,
after division by its old value, is $1+h_1\delta^{-1}$
modulo degree $>y$. Its strict character with multiplicities
is $\psi(rh_1)$, exactly canceling the change of the monic
term. Thus the first line is independent of lifts and
multiplicative by using product lifts. This proves the claim
on the matrix side.

\smallskip\noindent\emph{Arithmetic formula.}
Over $k((t))$ normalize $\psi$ by the constant coefficient.
This is allowed since the two determinants agree. Induction in
virtual dimension zero gives
\[
 B_Y(g_a)
   =\frac{\eps_M((Y|_{W_M})\xi_a,\psi_M)}
           {\eps_M(Y|_{W_M},\psi_M)} .
\]
Indeed the missing summand is the permutation representation
tensored with $Y$, with unramified twist product
$(-1)^{(d-1)v}$. The wild levels are unequal, hence there
are no Euler terms. As in Section~\ref{w38:sec:reverse} the break-one
line is the normalized Artin--Schreier digit $a$ in the variable
$1/t$. The change of differential from $dt$ to $d(1/t)$
has trivial relative value on this line.

Now the last Fourier calculation of Section~\ref{w38:sec:reverse}
applies directly to $Y$, without any preceding local transforms.
More explicitly, the determinant of the shifted transform
of its canonical extension is lisse on the finite line. Its
wild contribution before taking determinant at infinity has
rank $v-r$ and slope $v/(v-r)$. The product formula at the
closed point of $a$ divided by the value at zero to power $d$,
followed by reciprocity on $g_a(1/b)$ in the output coordinate
$b$, gives exactly \eqref{w38:eq:reverse-det}. Hence $B_Y$ factors
through $G_J$.

In mixed characteristic in the stated range choose the integer
length $\lfloor y\rfloor+1$. It is at most $v_F(2)$ and strictly
greater than both levels. The triples agree with those of
$\F_2((t))$ using the chosen prime. Apply
\cite[Propositions 2.7 and 2.11]{w38:CI} on the arithmetic side.
Choose corresponding additive characters of conductor ideal
the maximal ideal. The normalized digits correspond by the
trace pairing on first units, the prime choice and the trivial
residue values. This transports the formula for all finite
unramified extensions with the same $Y$. The split expression
was calculated over the original field.

\smallskip\noindent\emph{Determination by the lower comparisons.}
We have $J\le r+1\le5$. The degree-one and degree-two probes
agree by the character tests, the quadratic identification of
Section~\ref{w38:odd:7} and the supplied comparisons of $Y$ with
quadratics. In rank one this uses the character tests of the
quadratic. These probes generate through $G_4$ by
Lemma~\ref{w38:lem:binary-generation}. The only extra case is
$(r,v)=(4,5)$. On the arithmetic side the wild Fourier
contribution is a line of Swan five, so $B_Y(1+T^5)=-1$.
On the split side the coprime test is a single totally ramified
field line. The strict trace of $\delta x^5=t^{-5}\delta^{-4}$
reduces to $4=0$ in the residue field, since this element is
a unit with residue one. The forward term has $b_5=1$
and $p_5(1+T^5)=1$, giving the same sign. Agreement on the
kernel of $G_5\to G_4$ and on lifts of generators of $G_4$
suffices.

Finally a tame change $\nu$ over $M$ multiplies the split
answer by $\nu(P_D(A))^{-1}=\nu(t)^v$ by
\eqref{w38:eq:matrix}, since $P_D(A)/d_0$ is principal and
$k^\times=1$. On the arithmetic side remove $\xi_a$ from
the variation by $\nu-1$ using \cite[Theorem 4.9]{w38:DH}, as
the gaps sum to $y+(y-1)>y$. The variation on tame lines
is multiplicative by \cite[Theorem 4.6]{w38:DH} and invariant
under residue Frobenius by descent of $Y$ and $\psi$.
Invariance under squaring on the residue characters makes
it trivial there. The unramified value is $\nu(t)^v$.
This completes the comparison.
\end{proof}
\section{The unramified lines of degrees four and eight}\label{w38:sec:regular}

\begin{theorem}\label{w38:thm:regular}
Use the binary field and prescribed lower maps as in
Section~\ref{w38:sec:odd}. Let $d=4$ or $8$ and take any tame change
of the pair $Z_a,\Pi_a$ of Section~\ref{w38:sec:high}. All comparisons
through rank four hold in equal characteristic and in mixed
characteristic with $v_F(2)\ge3$. Over the other binary fields
this assertion holds for tests of level at most one and in
the higher ranges of Proposition~\ref{w38:prop:high}.
\end{theorem}

\begin{proof}
Write $\chi$ for the inducing line including the tame change,
$A$ for its coefficient, and $M=F_d$. The center agrees by
the determinant of unramified induction. The strict graph
calculation at one against a ground character $\mu$ of level at
most one gives
\[
 \Gamma_F(\Pi_a,\mu)=
       (-1)^{d-1}\Gamma_M(\chi,\mu\circ N_{M/F}).
\]
As in Section~\ref{w38:odd:7} the row translation has valuation $-1$.
The column reading is the norm, the frame terms agree by trace,
and the column sign on either side is $\mu(-1)^d$. This also
proves the standard comparison by the unramified induction sign.

For a lower test $Y$ of level below one the only possible
nontrivial ratio after the standard and determinant terms is
the endpoint character $H_{Y,1}$ at the regular degree-$d$
polynomial. The polynomial agrees on both sides by the same
choice of leading line and its dual in Section~\ref{w38:sec:boundary}.
Since $\Sw Y<\rk Y\le4$, this character factors through $G_3$.
Its values on the degree-one and degree-two regular probes
agree by the supplied comparisons and the quadratic formula in
Section~\ref{w38:odd:7}. In forming the ratio one also needs the
tame determinant twists of these probes, included in the same
lower comparisons. Lemma~\ref{w38:lem:binary-generation} gives
agreement everywhere. If a scalar digit of level one occurs,
move its canceling twist to the regular row. The type is still
a regular line with the translated coefficient. Indeed the
determinant twist acts by the norm on field elements and by
the linear trace on positive increments of the period-one chain.
Translation by a ground residue preserves the degree. This
reduces to the preceding comparison.

\smallskip\noindent\emph{Disjoint unramified lines.}
Take a regular test over $H=F_j$ of degree $j=2,3,4$ with
line $\lambda$ and coefficient $B$ whose digit orbit differs
from that of $A$. Its split label is $\delta_H^{j-1}\lambda$
by Sections~\ref{w38:odd:7}--\ref{w38:odd:8}. Put
$g=(d,j)$, $m=dj/g$ and $N=F_m$. The integral weights give
strict graphs. Let $P_A,P_B$ be the two ground polynomials.
Removing the two unramified signs, the split phase is
\[
 \psi_F\big(j\Tr_{M/F} A-d\Tr_{H/F}B\big)
       \chi(P_B(A))^{-1}\lambda(P_A(B)).
\]
Indeed the frame has this trace, the column sign is one
since $d$ is even, and the graph cancels as in (D6).
The split multiplier is $(-1)^{(d-1)j+(j-1)d}$ by the
two translation valuations.

By Mackey the arithmetic expression is the product of $g$
line comparisons over $N$, with the lines pulled back by
norm and the second line conjugated by representatives of the
$g$ relative positions. At one position the Tate factor is
the additive character at $A-B'$ times the inverse first
character and the second character evaluated at $A-B'$.
The norm products in the first and second fields are
$P_B(A)$ and $(-1)^dP_A(B)$ respectively, conjugating back
before the second norm. Indeed the relative positions and
the Frobenius powers over each field enumerate all conjugates
of the other coefficient exactly once. The traces sum to the
displayed one. Induction contributes $(-1)^{g(m-1)}$,
equal to the split multiplier since $d$ is even and $g$
has the parity of $j$. This proves the disjoint formula.

We can count the relative positions by following simultaneous
Frobenius on a pair of indices. In Figure~\ref{w38:fig:mackey}
the residue of the column index minus the row index modulo
$g$ is constant on an orbit. Each orbit has length $m$.
\begin{figure}[htbp]\hypertarget{w38:figure.10}{}
\centering
\begin{tikzpicture}[plate,x=20pt,y=18pt]
\foreach \j/\offset/\lab in {3/0/{g=1,\ m=24},4/10.5/{g=4,\ m=8}}{
 \begin{scope}[shift={(\offset,0)}]
 \node[text=ink] at (3.5,2.16) {$d=8,\ j=\j$};
 \foreach \i in {0,...,7}{\node[guide] at (\i,1) {$\i$};}
 \pgfmathtruncatemacro{\last}{\j-1}
 \foreach \r in {0,...,\last}{
   \node[guide] at (-1,-\r) {$\r$};
   \foreach \i in {0,...,7}{
     \pgfmathtruncatemacro{\k}{mod(\i+8-\r,4)*(\j-3)}
     \ifcase\k\def\bg{ink!80}\def\fg{white}\or
        \def\bg{sea!20}\def\fg{black}\or
        \def\bg{rust!76!black}\def\fg{white}\or
        \def\bg{guide!7}\def\fg{black}\fi
     \fill[\bg] (\i,-\r) ++(-.48,-.48) rectangle ++(.96,.96);
     \ifnum\j=3\relax
       \pgfmathtruncatemacro{\step}{\i+8*mod(\i+3-\r,3)}
       \node[text=\fg] at (\i,-\r) {$\step$};
     \else
       \node[text=\fg] at (\i,-\r) {$\k$};
     \fi
   }
 }
 \draw[guide!35,thin] (-.5,.5) rectangle (7.5,{.5-\j});
 \node at (3.5,-4.4) {$\lab$};
 \end{scope}
}
\end{tikzpicture}
\caption{The same disjoint calculation with $d=8$ and two different test
degrees. Each cell pairs two conjugates. A step moves one column
right and one row down, wrapping at both edges. The left array shows the step number on a single orbit. On the
right the labels distinguish four orbits of length eight.}\label{w38:fig:mackey}
\end{figure}

\smallskip\noindent\emph{The same regular quartic digit.}
Here $d=j=4$. Align the digits by conjugation. The second
line is $\chi\mu$ with $\mu$ tame on $M$. In
\cite[Theorem 16.2]{w38:R} the common type cancels, leaving the
character $\mu^{-1}$ and additive character $\psi_F\circ\ell$
for the last coefficient $\ell$. With
$G=P_A'(A)=\prod_{i=1}^{d-1}(A-A^{(i)})$, interpolation gives
$\ell(y)=\Tr_{M/F}(y/G)$. Thus the common-type formula reads
\[
 (\chi\mu)(-1)^{d-1}\mu(G)
      q_M^{(d-1)(1/2-s)}\gamma_M(s,\mu^{-1},\psi_M).
\]
On the arithmetic side the matched term is the displayed
line factor. In the other $d-1$ comparisons the additive
characters multiply to one since $\Tr_{M/F}(A-A^{(i)})=0$.
The first readings give $\chi(G)^{-1}$, the second
$(\chi\mu)((-1)^{d-1}G)$ by conjugating back. Every off-diagonal
term has shifted conductor one over $M$. The induction sign
is trivial since the rank over $M$ is even. This verifies the
formula including the Euler term.

\smallskip\noindent\emph{The other quartic tests.}
For a quadratic digit with tame residual type the disjoint
replacement of Section~\ref{w38:sec:mult} reduces the test to
two quadratic lines on both sides. For the residual quadratic
of Swan one reverse the order and use the calculation (D6),
with $E=F_2$ and the regular test field now $F_d$.
Here is the degree check for that substitution. The regular
line over $F$ splits over $E$ into two regular lines of degree
$d/2$. Both $d$ and $d/2$ are even, so each of the three
field actions has the same unramified sign. The row on the
other side is the quadratic interior type of Section~\ref{w38:odd:7}
over $E$. Its ground row translation has base valuation $-d$,
hence positive sign and a normalized action fixing the marking.
The two interior row polynomials of the regular test multiply
to its ground polynomial. The two column readings and frame
characters multiply as in (D6). The induction exponent is even.
Thus only comparisons of ranks two by $d/2$ over $E$ remain,
including the regular quartic identification from \cite{w38:Q}.
The shifted conductors for these disjoint meetings are the
products of the ground ranks since the leading orbits are
disjoint. Higher tests were treated in
Proposition~\ref{w38:prop:high}. This proves the theorem.
\end{proof}

In particular the degree-eight orbit length contributes
$(256-16)/8=30$ orbits of digits and $255$ residue labels
per orbit. These give $7650$ inertial families. The type
distinguishes the regular leading orbit and then the residue
label on the fixed field line. A ground unramified twist of
prime value $z$ acts there by $z^8$, as in the arithmetic
induction. Thus the assignment has the required injectivity
and equivariance.
\clearpage
\section{A quartic digit with a quadratic residual parameter}\label{w38:sec:four}

\begin{theorem}\label{w38:thm:four}
Under the same assumptions and in the same ranges of test levels
as Theorem~\ref{w38:thm:regular}, all $1035$ inertial families of
rank eight and Swan eight with a leading orbit of length four
admit partners with the prescribed center and matching pair
factors against tests through rank four. The assignment is
injective and commutes with unramified twists.
\end{theorem}

\subsection{Tame residual parameters}
Use $M=F_4$, the unramified extension of degree four. Choose a
regular break-one line $\xi$ over $M$ above a fixed digit.
For the tame residual quadratics use the construction of
Section~\ref{w38:sec:mult} with $D=K=M$, full degree $r=4$ and wild
constituent dimension one. Here are the replacements for the
uses of the small degree bound. The stabilizer of the digit
is $W_M$. The degree-four one-copy image has field action
$\delta_M\xi$, and changing $\xi$ by a tame line over $M$
changes this action by exactly that line. The images exhaust
the one-copy class since the prime and residue values exhaust
the possible extensions. Hence no prescribed partner off the
orbit through rank four can land in the class. For a common
orbit, the three one-copy entries of (I) are the regular quartic
comparisons with coincident digits in
Theorem~\ref{w38:thm:regular}. For disjoint replacement the same
theorem gives the needed one-copy comparisons in its stated
ranges. The normalized finite label is multiplied by the tame
label itself and the simultaneous character by the tame
determinant as in Section~\ref{w38:sec:mult}. This proves the
assertion for $(16^2-16)/2=120$ families per digit orbit.

\subsection{Wild residual quadratics}
We use the notation of Section~\ref{w38:sec:odd}, with the unramified quartic \(M/F\) in place of the unramified quadratic. Write \(\sigma\) for Frobenius, \(k=k_M=\mathbf F_{16}\), and \(\alpha=t^{-1}a\) with \(\zeta=\bar a\) of orbit length four. Let \(\xi\) have coefficient \(\alpha\) on the first principal units. We write \(\Gamma\) with second argument dualized. Take \(U\) irreducible of rank two, Swan one over \(M\), with lower partner \(\pi\) and tame determinant \(\kappa=\omega_\pi\). Set
\[
 I=\xi\pi,\qquad S=\operatorname{Ind}_{M/F}(\xi U),\qquad
 S_0=\operatorname{Ind}_{M/F}\xi.
\]
Let $Z$ be the split detector for $S_0$ with field character
$\delta_M\xi$. Write $L$ for a test parameter and $Y$ for its
lower partner. The letter $k$ denotes the residue field of
$M$ in the rest of this section. The split formulas use the
local calculations of \cite[Sections 6, 7 and 18]{w38:R}.

\subsection{The two blocks and the sign}

Use the coprime type \(K=M[\beta]\) with \(v(\beta)=-1/2\), normalized by \(v(t)=1\). Write
\[
 \begin{gathered} b=\operatorname{Tr}_{K/M}\beta,\quad c=N_{K/M}\beta,\quad
 v(b)\ge0,\quad v(c)=-1,\\ A=\alpha+\beta,\quad
 Q(Z)=(Z-\alpha)^2-b(Z-\alpha)+c.\end{gathered}
\]
Use \(P=\prod_i (Z-\alpha^{\sigma^i})\), \(P_A=\prod_i Q^{\sigma^i}\) for \(0\le i<4\), \(T=P(A)\), and \(x=t^4 T\). The residue of \(tA\) generates \(k\). The element \(T\) has valuation \(-7/2\), hence \(F[A]=K\) and \(x\) is a prime. The \(P\)-block weights are \(0,-7/2\) with the preceding field weights within each block. Indeed the last coefficient functional on \(1,\alpha,\alpha^2,\alpha^3\) has degree three. The next change is at \(1/2\), since the new symbol has order two in the value group modulo \(\mathbf Z\) and nonzero square. Equivalently the commutator on each nonidentity semilinear component has leading coefficient \(\alpha-\alpha^{\sigma^i}\) of degree \(-1\), and on the centralizer it is the minimal quadratic change by \(\beta\).

Choose the strict continuation from the repeated \(\alpha\)-line with its determinant character \(\xi\). In the actual \(M\)-linear coordinates the perturbation is by \(\beta\). On \(U_K^1\) the restriction is precisely \(\Lambda_I=(\xi\circ N_{K/M})\Lambda_\pi\) by trace transitivity and the strict half rule for \(\pi\). Indeed all positive \(K\)-degrees are already \(>1/4\). This verifies the field intersection of (6.2). To pass to ordinary powers, use the pairs of blocks \(((tA)^j)_{j=0}^3\) and \(x((tA)^j)_{j=0}^3\). Replacing \(tA\) by \(t\alpha\) in them is the identity on the graded pieces, with relative error \(\ge1/2\). \cite{w38:R} p. 37 gives the same strict character after adding the perturbation. Directly the two repeated \(\alpha\)'s are conjugate by this change of basis, with difference of shift at least \(-1/2\), so (6.4) and the linear perturbation by the actual \(A\) give the same answer.

The cutoff \(1/4\) misses the half-integral grid. The only weak quotient is the two opposite slots at \(1/2\) in the three nonidentity semilinear directions. Each slot is
\[
        V=\bigoplus_{j=1}^3 k\sigma^j,\qquad |V|=16^3.
\]
Use lower maps \(1\to x\) and upper maps \(x\to t\) in the two normalized blocks. As in (D2), for a pure transverse lift \(H\) remove \(\psi(\operatorname{tr}_F(AH))\) from the action of \(1+H\). The resulting operators depend only on the symbol since higher changes are strict and mixed products lie above one. On each slot they are additive. For lower \(u_j\sigma^j\) and upper \(v_l\sigma^l\) the commutator is trivial unless \(l+j=4\). In that case it is
\[
 (-1)^{\operatorname{Tr}_{k/\mathbf F_2}
       ((\zeta-\zeta^{\sigma^j})u_j v_l^{\sigma^j})}.
\]
Indeed a nonidentity semilinear composition has zero trace by base change to the four embeddings. For inverse exponents subtract the two traces of the products in opposite orders. The pairing is perfect also in the self-inverse degree \(j=2\). It is the whole upper group that pairs with the whole lower group.

Let \(e\) be the unit upper-fixed vector of the normalized operators. It realizes the Whittaker marking by the strictly upper lifts in the displayed powers basis. For projections \(p_+,p_-\) onto the two fixed lines,
\[
        p_+p_-p_+=|V|^{-1}p_+ .
\]
This follows by averaging and perfect pairing. Every \(b_0\in K^\times\) implements conjugation on these symbols without an added character, by the lift formula and \(b_0 A=A b_0\). Choose the implementers of residue units fixing \(e\), and \(W_t=1\) and trivial implementers on principal units. Multiplication by \(x\) exchanges the two slots. Choose its implementer \(W_x\) with positive overlap \(1/64\) with \(e\). It commutes with the normalized residue implementers by uniqueness of this phase. Its square fixes \(e\), since \(W_x^2 e\) lies on the original line and the two consecutive overlaps are the same positive number. Thus \(W_x^2=W_{x^2/t}\) by uniqueness. This gives a multiplicative family \(W_{b_0}\). Set
\[
          \Lambda_X(b_0)=(-1)^{v_K(b_0)}\Lambda_I(b_0) W_{b_0},
          \qquad v_K=2v.
\]
The conjugation and intersection just checked give the extended maximal type, followed by compact induction. Its center is \(\omega_I|_{F^\times}=\det S\) because the permutation determinant of induction occurs twice.

\subsection{The detector}

For every tame \(\nu\) over \(M\), let \(Z_\nu\) have multiplier \(\delta_M\xi\nu\), including \(\nu=1\) for \(Z\). We get
\[
 \Gamma_F(X,Z_\nu)
     =\prod_{i=0}^3\Gamma_M(I,(\xi\nu)^{\sigma^i}).             \tag{F1}
\]
At the ground meeting \(1/2\), \(L'\) is projection onto block zero, evaluating modulo \(P\). Choose the weak rectangle representatives to be the three lower transverse arrows \(v_0\) into the second block. Then \(L'v_0=0\). For a strict remainder \(h\), the correction \(v_0 L'hL'\) in factoring \(1+(v_0+h)L'\) has shift at least \(3/2\), since the positive map \(L'h\) on the integral-weight column has shift at least one. On \(1+hL'\) only the first diagonal block enters the predecessor determinant, cancelling the column determinant. The linear perturbation cancels the remaining graph phase by trace. At \(v_0\) itself the normalized operator is exactly the lower displacement after removing the graph. Thus the reverse average apart from the column reading is \(1/4096\). The initial vectors are still at their final critical cut, with strict projector acting as the identity on them. The forward overlap apart from the field and sign is \(1/64\).

Here \(v_K(T)=-7\) and \(v(P_A(\alpha))=-7\). Hence the two prime signs cancel. With \(a_1\) denoting the subleading coefficient, the ground phase is
\[
 \psi\big(8a_1(P)-4a_1(P_A)\big)
       \Lambda_I(T)^{-1}(\xi\nu)(P_A(\alpha)).
\]
Over \(M\) one matched graph at \(1/2\) has no \(1/4\) grade and the other three graphs at one have integral weights. The four strict calculations give the same phase by multiplication of the four row translations and conjugating the four column readings back to \(\xi\nu\). The monic terms agree by trace and the column signs are trivial by even first rank. The shifted conductors are \(28\) over \(F\) and \(1+2+2+2=7\) over \(M\). This proves (F1) as functions. The induction sign on the arithmetic pair is one by the even inducing rank eight. Thus (F1) uses only the lower rank-two by character comparisons over \(M\).

\subsection{All disjoint tests at or below one}

Here is a single formula including lower, scalar and disjoint nonscalar tests. In the split column let \(D\) be the ordinary coefficient for \(Y\), \(R\) its monic polynomial of degree \(r\) with all multiplicities, and \(d_j\) its roots. For level below one put \(z_j=0\). At one put \(z_j=\overline{td_j}\), and require the orbit disjoint from that of \(\zeta\). Set
\[
  g=\prod_j(\zeta-z_j)\in k^\times,\qquad
  h=\sum_j(\zeta-z_j)^{-1}\in k,\qquad C=\overline{tc}.
\]
Then on both sides the variation is
\[
 \boxed{\displaystyle
 \frac{\Gamma_F(X,Y)}{\Gamma_F(Z,Y)^2}
   =\kappa(t)^r\kappa(g)^{-1}\psi_k(-C h)
   =\frac{\gamma_F(S\otimes L^\vee)}
          {\gamma_F(S_0\otimes L^\vee)^2}.}                    \tag{F2}
\]
Here \(\psi_k\) is induced by \(\psi_M\) and the tame character on \(g\) is read on any unit lift. For level below one this is the \(r\)-th power of the expression at \(g=\zeta,h=1/\zeta\). For the rational digit one replace \(\zeta\) there by \(\zeta-1\). In particular the fourth-power vanishing from the quadratic-digit rank-eight case is unnecessary.

\smallskip\noindent\emph{The split variation with the column held fixed.}

Compare \(A\) with the companion \(N\) of \(P^2\) for the product of two \(Z\)'s. Both meetings are at one over the zero predecessor. All powers weights are integral there, so the weak rectangle and weak groups are strict. The graded relations on each side are coprime across the pair. Use the initial section and propagation of \cite{w38:R} Proposition 18.18(i),(ii), pp. 128–130, as in Section~\ref{w38:sec:split}. The translations \(R(A),R(N)\) have shift \(-r\). In the first type the prime sign is even and the implementer fixes \(e\), hence the forward reading before inversion is \(\Lambda_I(R(A))\). On the product the initial simultaneous field reading is \((\delta_M\xi)(R(\alpha))^2=\xi(R(\alpha))^2\). This step retains the full operator \(R(N)\) until applying Proposition 18.18(ii).

For the reverse value put
\[
 G=P_A(D)/P(D)^2=
 \prod_{i=0}^3\left(1+\frac{b^{\sigma^i}}{\alpha^{\sigma^i}-D}
                       +\frac{c^{\sigma^i}}{(\alpha^{\sigma^i}-D)^2}\right).
\]
Each inverse denominator has shift one on the extended terminal column. Indeed after scaling by \(t\) the reduction of each denominator is invertible, including on repeated polynomial blocks. Thus \(G-1\) has shift at least one. In the reverse graph the two strict Levi actions cancel the graph phase pointwise. The remaining readings on the column differ by the inverse strict character at \(G\), since the translations commute and \(G\) acts directly on the terminal vector. In particular this argument needs no split construction of the restriction of \(Y\) to \(M\). Both forward values are nonzero, so the reverse values are nonzero as well by (7.9). The common sign, volumes and absolute determinants cancel. Dividing the forward by the reverse variation gives
\[
 \psi\left(-r(a_1(P_A)-2a_1(P))+\operatorname{tr}_F D(G-1)\right)
               \frac{\xi(R(\alpha))^2}{\Lambda_I(R(A))}.        \tag{F3}
\]

Write \(s_j=\alpha-d_j\), \(u_j=s_j^{-1}\) and \(B_j=b u_j+c u_j^2\). The \(u_j\) have valuation one, \(B_j\) valuation at least one. Symmetric sums over the roots lie in \(M\). The monic correction is \(\psi_M(rb)\). The trace of \(D(G-1)\) gives \(\psi_M(\sum_j d_j B_j)\), since products of two increments are invisible and the sum over \(i\) takes the trace from \(M\). These statements use traces with algebraic multiplicities and need no semisimplicity of \(D\).

Put \(V=R(A)/R(\alpha)=\prod_j(1+\beta u_j)\). The field reading of \(\pi\) on \(V\) is one. Indeed \(V-1\) has valuation at least \(1/2>1/4\), so its reading is the strict trace of \(\beta(V-1)\). Terms from degree at least two in \(V\) have positive valuation after multiplication by \(\beta\). The other trace is \((b^2-2c)\sum_j u_j\in\mathfrak p_M\), since characteristic two or \(v(2)\ge1\) makes \(b^2-2c\) integral. Also
\[
    N_{K/M}V=\prod_j(1+B_j),\qquad
    \xi(N_{K/M}V)=\psi_M\left(\alpha\sum_j B_j\right).
\]
Thus (F3) becomes
\[
  \kappa(R(\alpha))^{-1}
  \psi_M\left(rb+\sum_j(d_j-\alpha)B_j\right)
   =\kappa(R(\alpha))^{-1}\psi_M\left(-c\sum_j u_j\right).
\]
This is the stated value since \(\overline{t^rR(\alpha)}=g\) and \(\overline{t^{-1}\sum u_j}=h\). Both shifted conductors are \(8r\) after taking the square on the reference side.

\smallskip\noindent\emph{The arithmetic variation.}

Projection in virtual dimension zero gives the factor of
\((U-2)J\) over \(M\), where \(J=\xi L^\vee|_{W_M}\) is of pure break one. Its geometric digits are the \(\zeta-z_j\), with the same multiplicities. By the endpoint for \(U\),
\[
 \frac{\gamma_M(UJ)}{\gamma_M(J)^2}
      =\frac{\gamma_M(\kappa J)}{\gamma_M(J)}
            H_{U,1}\left(\prod_j(1-T/(\zeta-z_j))\right).
\]
Apply the formula constituent by constituent if \(J\) is reducible. Over \(M\) the character \(H_{U,1}\) factors through degree one. All its linear tests are identified by the lower character comparisons, since for lines the digit is given by the same trace on principal units and tame determinant twists are the same on both sides. Thus \(H_{U,1}=H_{\pi,1}\). Formula \eqref{w38:eq:boundary} evaluates it at \(1-hT\) as \(\psi_k(-Ch)\). Indeed the principal field term is trivial by the same \(\operatorname{Tr}\beta^2\) argument and the logarithmic term is \(tc\) times the power sum \(h\), with either sign in characteristic two.

For the remaining tame variation split each constituent of \(J\) by its digit over the corresponding unramified extension \(M'/M\). It is induced from \(\lambda B\) where \(\lambda\) is a line of digit \(d\ne0\) and \(B\) has rank \(m\) and lower level. By Proposition~\ref{w38:prop:mixed} applied to the tame line \(\kappa'=\kappa\circ N_{M'/M}\),
\[
  \frac{\gamma_{M'}(\kappa'\lambda B)}{\gamma_{M'}(\lambda B)}
    =\left(\frac{\gamma_{M'}(\kappa'\lambda)}{\gamma_{M'}(\lambda)}\right)^m
    =\left(\kappa'(t)\kappa'(d)^{-1}\right)^m.
\]
For the last equality the conductor-two Tate sum with denominator \(t\) is supported on units of residue \(d\), by summing the first principal coefficient. Induction constants cancel. Multiplying the residue norms and prime powers yields \(\kappa(t)^r\kappa(g)^{-1}\). This also covers a regular cubic digit, which need not split over \(M\). It proves (F2).

\subsection{Above one}

For an arbitrary column of level \(z>1\), with rank \(r\), both variations in (F2) now equal \(\kappa(t)^{rz}\). For the split comparison repeat (D9) with the quartic \(P\) and two copies. In the forward polynomial divided by its constant term the change at index \(i\ge1\) costs
\[
                 \lceil iz\rceil-(i-1)-1/2\ge3/2>1 .
\]
On positive units of \(M\) the two characters are \(\xi^2\). In the reverse quotient the \(j\)-th subleading coefficients differ in valuation at least \(1-j\), by equality of the leading scaled polynomials. After division by the monic term at \(D\) the shifts are at least \(1+j(z-1)\). Only \(j=1\) can remain, and its strict trace cancels the frame change. The ratio of centers on the inverse constant term is \(\kappa(t)^{rz}\), since \(\kappa\) is tame and the ground residue units are trivial.

On the arithmetic side apply the strict cut \(1/2<1<z\) over \(M\) to replace \(U-2\) by \(\kappa-1\). Remove \(\xi\) against \(L^\vee|_{W_M}\) by \cite[Theorem 4.9]{w38:DH}, with gaps \(z,z-1\). The remaining variation on tame characters is multiplicative by the same theorem and invariant under Frobenius. On characters of the residue group of order fifteen a generator acts by squaring or its inverse. Hence every such character has variation one, by multiplicativity and Frobenius invariance. The unramified twist rule gives the stated result. In particular this step needs no new comparison of higher-level rows over \(M\).

\subsection{Exhaustion of tests and injectivity by evaluations}

At level one only the matching digit can remain. Its length is four, so in rank at most four it is a regular line induction with tame change. This is (F1). The disjoint or lower tests use (F2), the higher ones the preceding calculation, using Theorem~\ref{w38:thm:regular} for the comparisons of \(Z\) in those cases. For the leading-orbit input, a repeated orbit at rank at most four is rational or quadratic. A rational one is detected by a scalar twist drop and a repeated quadratic one by the shifted conductor drop against the corresponding regular quadratic test. The needed labels for regular lines are the lower inputs as in Section~\ref{w38:odd:7}. All new pairs have trivial Euler factors. The determinant law and the unramified twist rule restore the other normalizations.

Different leading quartic orbits are separated by the shifted conductor \(28\) against a matching detector and \(32\) against a disjoint one. For a fixed orbit fix the representative and \(\xi\). The variation in (F1) from \(\nu=1\) to tame \(\nu\) is \(\nu(P_A(\alpha))\). In particular on varying residue characters one recovers \(C\) because
\[
     \overline{t^7 P_A(\alpha)}=C\prod_{i=1}^3(\zeta-\zeta^{\sigma^i})^2 .
\]
To recover the tame restriction of \(\kappa\), take any nonzero \(w\in k\) represented by a polynomial \(g_w\in\mathbf F_2[Z]\) of degree below four evaluated at \(\zeta\). Multiply the disjoint readings (F2) for the irreducible factors of
\[
                p_\zeta(Z)+g_w(Z),
\]
where \(p_\zeta\) is the monic minimal polynomial of \(\zeta\). Every factor is disjoint. Use regular line tests for nonzero roots, and a tame character for each factor \(Z\). The resulting \(g\) is \(w\), the total degree four. Divide out the known additive sign, then compare with \(w=1\). This recovers \(\kappa(w)^{-1}\) without any choice of unramified lift. All readings used for this recovery have identical total shifted conductor for each \(w\).

By the rank-two Swan-one labeling in Section~\ref{w38:sec:boundary}, \(C\ne0\) and the tame restriction of \(\kappa\) classify the interior inertial rows. There are \(15^2\) choices, and \((16-4)/4=3\) leading orbits. The above readings therefore separate the \(675\) families. Actual unramified twists of a fixed row by a scalar \(z\) on \(t\) are separated modulo \(z^4=1\), by the exponents \(8\) and \(28\). A twist with \(z^4=1\) restricts trivially over \(M\), and is trivial on the ground type as well by the determinant on \(K^\times J^1\) with residue degree four. 
To see independence of presentation, keep the representative
digit and $\xi$ fixed. Both presentations give the same
interior central character $\kappa$. For every test of rank
$r\le4$ and level $z>1$ the split calculation above gives
\[
 \Gamma_F(X,Y)=\Gamma_F(Z,Y)^2\kappa(t)^{rz}
\]
in either presentation. Thus the split values agree even in
the ranges where we have yet to compare $Z$ with its
arithmetic parameter. By the split tame-change calculation in
Proposition~\ref{w38:prop:high}, replacing $\xi$ with $\xi\nu$ for
tame $\nu$ multiplies the detector value by $\nu(t)^{rz}$.
It also replaces $\kappa$ by $\kappa\nu^{-2}$, so the product remains
unchanged. We have already compared the factors at levels at
most one. Since the lower maps are onto and the centers
agree, local converse \cite{w38:JL} now applies at all conductors.

The wild and tame residual lists are disjoint. The latter
have unramified stabilizer order eight, while the former
have order four. The leading orbit can also be read from
the initial relation at level one. Thus the total number
is $3(120+225)=1035$. This proves Theorem~\ref{w38:thm:four}.
\par
\section{The two short mixed-characteristic ranges}\label{w38:sec:short}

We remove the absolute ramification restriction in
Proposition~\ref{w38:prop:high}. The issue is to transport enough
of the arithmetic response in the absence of a matching
truncated ground field at length $\lfloor y\rfloor+1$.

\begin{theorem}\label{w38:thm:short}
Over every local field with residue field $\F_2$ the conclusions
of Proposition~\ref{w38:prop:high} and
Theorems~\ref{w38:thm:regular} and \ref{w38:thm:four} hold for every
test through rank four in their respective scopes, with
no restriction on absolute ramification.
\end{theorem}

\subsection{Responses under unramified extension}
Allow any finite residue field $k$ of characteristic two in the argument. Use a fixed additive character of conductor ideal the maximal ideal with nontrivial residue character $\psi_k$, and trace pullbacks. For a pure row $Y$ of slope $1<y\le2$ put
\[
 B_F(Y,g_z)=
 \frac{\varepsilon_{F_d}(Y_{F_d}\xi_z)}
      {\varepsilon_{F_d}(Y_{F_d})},\qquad
 g_z(T)=\prod_{i=0}^{d-1}(1-z^{q^i}T)
\]
for $z$ of degree $d$ in $k_d^\times$. The line $\xi_z$ has digit $z$ on the first principal group, trivial residue and prime values. Multiply over irreducible factors to define $B$ on all constant-one polynomials. All ratios have equal conductor exponents in numerator and denominator. Unramified changes of $Y$ cancel. Induction in dimension zero identifies this with the corrected ratio of Section~\ref{w38:sec:high}, including $(-1)^{(d-1)\operatorname{Sw}Y}$ from the product of the unramified permutation characters.

A digit can be evaluated over an unramified field larger than its minimal one. The answer is the original ratio raised to the relative degree. Indeed the digit pulls back by norm, and the unramified permutation twists have identical exponents in numerator and denominator. Consequently for an unramified extension $F'/F$ and any polynomial $P$ over its residue field,
\[
 B_{F'}(Y_{F'},P)=B_F(Y,N P),                     \tag{H1}
\]
where $N$ multiplies the conjugate polynomials. This follows first by
writing a single orbit over the larger field as part of an orbit
over the smaller one, with repetitions counted by the degree
ratio, and then by multiplication. In particular a response that kills the fifth layer continues to kill that layer on every unramified extension, provided it already factors through $G_5$. On $1+cT^5$ the norm induces the residue trace at that layer.

In equal characteristic the Fourier determinant argument of Section~\ref{w38:sec:reverse} with no preliminary steps gives a character through $J=\lfloor y/(y-1)\rfloor$. For the direct ratio here only the rank comparison of the two Fourier stalks is needed. There is no tame replacement of the first slot. With any choice of the conductor-one additive character, changing from the constant-coefficient character with the same residue value by a principal unit adds only a character of $G_1$ by additive covariance. The determinant argument works over all finite constant extensions.

\subsection{Transferring an inducing field at the specified slope}

In mixed characteristic write $F_0=k((t_0))$. By the last-group Brauer argument of Section~\ref{w38:sec:tr-one}, after a harmless unramified shift it suffices to treat
\[
                  Y=\operatorname{Ind}_{A/F}\eta
\]
where $\eta$ is a finite-order line of break $m=\Psi_{A/F}(y)$ and all permutation breaks of $A/F$ are strictly less than $y$. Indeed all conjugate inducing subgroups contain the last ramification group. The response is multiplicative in this Brauer expression. Let $e=e(A/F)$, $f=f(A/F)$, and $a=\lfloor\Psi_{A/F}(1)\rfloor$. Then
\[
                    1\le a\le e\le v_A(2),\qquad m>a .
\]

Match the maximal unramified subfields. For a prime $\pi$ of $A$ take its monic Eisenstein polynomial $\sum_{i=0}^e p_i Z^i$ over $F_f$. Over the corresponding constants of $F_0$ keep the valuation and leading residue of each nonzero coefficient, with the same zero positions. Take a root $\pi_0$ of that polynomial to define $A_0$. The next check proves separability and the precise ramification comparison
\[
 \Psi_{A_0/F_0}(1)=\Psi_{A/F}(1),\qquad
 \Psi_{A_0/F_0}(y)=m,\qquad
 \text{all permutation breaks of }A_0/F_0\text{ are }<y.       \tag{H2}
\]

Give $Z$ weight $v>0$ in the valuation of $A$. The Gauss valuation of the polynomial evaluated at $\pi(1+Z)$ is $e+e\phi_{A/F}(v)$ by \eqref{w38:eq:tr-gauss}. Its candidates are
\[
       w_{ij}=v_A(p_i)+i+v_A\binom ij+jv,\qquad 1\le j\le i\le e .
\]
At fixed $j$ there is no cancellation, since the finite valuations for distinct $i$ are distinct modulo $e$. The characteristic-two candidates keep exactly those with odd binomial coefficient. All omitted candidates exceed $2e$, which proves the equality at the first threshold once separability is checked.

At $v=m$ the coefficient of $Z$ is the unique minimizing degree. In the product over the roots each other factor is dominated strictly by its constant term because every nonidentity contact is $<m$. Thus some $w_{i1}=e(1+y)\le3e$ is uniquely minimal. If $i$ were even, then
\[
                 w_{i2}-w_{i1}=m-v_A(2)
\]
would force $m>v_A(2)\ge e$. But $v_A(p_i)+i\ge e$ and $v_A(i)\ge e$, contradicting $w_{i1}\le3e$. Thus $i$ is odd. The derivative survives and the same minimum is strictly attained at degree one over $A_0$. Factoring there shows all other contacts are still $<m$, proving (H2). A contact at least $m$ would contribute a factor with
a minimizing linear term in addition to the factor at the
distinguished root. The product of initial polynomials would
then have degree at least two. This explains the use of the
strict minimum even at $y=2$.

\subsection{A line quotient at the extra unit digit}

We claim there exists a line $\eta_0$ of break $m$ over $A_0$ for which
\[
 B_F(\operatorname{Ind}_{A/F}\eta,\cdot)
       = B_{F_0}(\operatorname{Ind}_{A_0/F_0}\eta_0,\cdot)
             \quad\text{up to a character of }G_1.                 \tag{H3}
\]
The line will be chosen once for all digits and all constant extensions. By (H2) the right-hand inducing row is pure of slope $y$. Below $y$, near that slope, all conjugate line restrictions still act nontrivially. Above $y$ every such restriction is trivial.

After base extension by $F_d$, the factors of $A\otimes_F F_d$ are unramified extensions $A_s/A$, with $s=d/(d,f)$ and $(d,f)$ different embeddings of the constants. On each component Mackey and induction in dimension zero give
\[
 \frac{\varepsilon_{A_s}(\eta_s\rho)}
      {\varepsilon_{A_s}(\eta_s)},\qquad
 \eta_s=\eta\circ N_{A_s/A},\qquad
 \rho=\xi_z\circ N_{A_s/F_d}.
\]
Here $\rho$ has break at most $a$ by the upper ramification intersection formula and integrality of line breaks. The same holds on the other side by (H2).

The principal restrictions of $\rho$ through $U^1/U^{a+1}$ agree under $\pi\leftrightarrow\pi_0$ and the matched constants. In fact on $\mathfrak p/\mathfrak p^{e+1}$ the matching of prime expansions is additive and preserves all positive products, since coefficient carries cost at least $e$ and every power has positive degree. For the norm of $1+w$ modulo $t^2$ use the powers basis of the totally ramified extension. Every positive elementary coefficient of multiplication by $w$ is an integral polynomial vanishing upon setting the constant coordinate of $w$ and the nonleading Eisenstein coefficients to zero. The specialized matrix is strictly triangular. Thus each monomial requires only those indicated entries modulo $t^2$ and all other entries modulo $t$. These data agree. For the constant coordinate use the relation for $\pi^e$ with coefficients matched modulo $t^2$. The remaining unramified norm preserves the assertion. This proves the comparison for residue extensions of every degree, also when $a=e$.

Use $\Psi$ for the additive character over $A$ pulled back by trace. Choose $c\in A^\times$ so that $w\mapsto\Psi(cw)$ has conductor ideal $\mathfrak p^{m+1}$ and agrees with $\eta(1+w)$ for $v_A(w)>m/2$. This is the ordinary additive linearization on that subgroup. The same $c$ works over every unramified extension by the norm expansion.
Write $\mathfrak p$ also for the maximal ideal in each such
extension when taking a sum there. The line ratio is the ratio of the two unit Tate sums with additive argument $cV$, times $\rho(c)^{-1}$. Factors of this last form with fixed $c$ contribute only on $G_1$ after multiplying over the components. Indeed the product of component norms of $c$ is $N_{A/F}c$, so the value reads the residue trace of $z$ times a fixed ground coefficient. This permits independent choices of $c$ and $c_0$.

If $m>2a$, averaging on $U^{m-a}$ leaves only $V\equiv1\bmod \mathfrak p^{a+1}$ by the perfect additive pairing. The unit quotient is one. The same proof works with any $\eta_0$ of break $m$ over $A_0$, proving (H3) in this case.

Suppose $a<m\le2a$, and write $i=m-a$. Averaging on $U^{a+1}$ retains exactly $V=1+w$ with $w\in\mathfrak p^i$. After discarding common factors the unit ratio is
\[
 \frac{\sum_{w\in\mathfrak p^i/\mathfrak p^{a+1}}
          h_s(w)\rho(1+w)^{-1}}
      {\sum_{w\in\mathfrak p^i/\mathfrak p^{a+1}} h_s(w)},\qquad
 h_s(w)=\eta_s(1+w)^{-1}\Psi\big(c\operatorname{Tr}_{A_s/A}w\big).
\]
For $s=1$ abbreviate this by $h(w)$. It is well defined because $i+a+1=m+1$ and the linearization holds on $U^{a+1}$. For example, multiplying $V$ by $1+u$ with $v(u)\ge a+1$
changes the common summand by the additive character at
$c(V-1)u$, which gives the asserted support. The denominator
is nonzero by the nonvanishing of the original Tate sum.
The multiplicative defect is
\[
        h(w+u+wu)=h(w)h(u)\Psi(cwu).
\]
Only the additive character on $\mathfrak p^{2i}/\mathfrak p^{m+1}$ is needed for this defect. Its length is $m+1-2i=2a-m+1\le a\le v_A(2)$. Match this additive character by $\Psi_0(c_0\,\cdot)$ using the perfect additive pairing on the other field. The top value is nontrivial, hence its conductor ideal is $\mathfrak p_0^{m+1}$. Prime expansions on the two relevant quotients match products $wu$ and all higher products. The possible carry costs $2i+e\ge m+1$.

In Figure~\ref{w38:fig:defect} we take the indices $a=5$, $m=7$.
The first possible product degree is four. A carry from this
degree has valuation at least $4+e\ge9$, beyond the last
degree seven seen by the character.
\begin{figure}[htbp]\hypertarget{w38:figure.11}{}
\centering
\begin{tikzpicture}[plate,x=1pt,y=1pt]
\node[ink] at (47,31) {Degree in $u$};
\node[ink,rotate=90] at (-25,-31) {Degree in $w$};
\foreach \a in {2,...,5}{
 \node at ({23*(\a-2)+12},13) {$\a$};
 \node at (-6,{-20*(\a-2)}) {$\a$};
 \foreach \b in {2,...,5}{
  \pgfmathtruncatemacro{\d}{\a+\b}
  \begin{scope}[shift={({23*(\a-2)+12},{-20*(\b-2)})}]
  \ifnum\d<8\relax
    \ifnum\d=7\relax \def\tone{ink}\def\fg{white}\else\def\tone{sea!13}\def\fg{ink}\fi
    \fill[\tone] (-11,-9.5) rectangle (11,9.5);
    \node[\fg] {$\d$};
  \else
    \node[guide!75] {--};
  \fi
  \end{scope}
 }}
\draw[guide!45] (122,32)--(122,-72);
\foreach \lev/\lo/\hi/\lab/\col in {10/2/5/{w,\ u\bmod\mathfrak p^6}/sea,-46/4/7/{wu\bmod\mathfrak p^8}/ink}{
  \node[anchor=west] at (143,{\lev+20}) {$\lab$};
  \foreach \j in {2,...,8}{
   \ifnum\j<\lo\relax\def\bg{white}\else
     \ifnum\j>\hi\relax\def\bg{white}\else\def\bg{\col!12}\fi\fi
   \draw[guide!38,fill=\bg,thin] ({144+28*(\j-2)},\lev) rectangle ++(28,-20);
   \node at ({158+28*(\j-2)},{\lev-10}) {$\j$};}
  \draw[\col,line width=1pt] ({144+28*(\lo-2)},\lev) rectangle ++(112,-20);
}
\end{tikzpicture}
\caption{The defect at $i=m-a=2$. The grid records the degree of a product
of two digits of $w$ and $u$. Dashes indicate products killed by
the conductor ideal $\mathfrak p^8$. Although the two intervals
begin at different depths, each has length four.}\label{w38:fig:defect}
\end{figure}

\raggedbottom
Transport $h$ on $\mathfrak p^i/\mathfrak p^{a+1}$ to $h_0$. On $U_0^i$ set
\[
       \eta_0(1+w_0)=\Psi_0(c_0w_0)/h_0(w_0).
\]
The defect identity proves multiplicativity exactly. On increments of degree $>m/2$ the transported $h_0$ is
one by the original linearization. Thus this character has
break $m$ and extends to a finite-order line on $A_0^\times$. For unramified extensions the transfer persists. Indeed put $N(1+w)=1+\operatorname{Tr}w+\sum_{j\ge2}e_j(w)$, with elementary symmetric functions of the conjugates. Then
\[
        h_s(w)=h(N(1+w)-1)\,
                  \Psi\left(-c\sum_{j\ge2}e_j(w)\right).
\]
The first term uses only the matched principal units through $a$. The second uses the matched additive quotient starting at $2i$, with all products taken in matched constant extensions. Thus $h_s$ and $\rho$ in both Tate sums agree simultaneously. This proves (H3). The shortened precision comes from transferring the defect of the phase after removing its linear part. Matching the two factors of $h$ separately would demand an extra digit.

Multiplying over the Brauer terms now proves the character law through $G_J$ for every pure row of slope $1<y\le2$, with no bound on absolute ramification or rank.

\subsection{Why the arithmetic character is primitive at rank four and Swan five}

A virtual Brauer expression alone does not give primitivity. For this paragraph take an irreducible $Y$ of rank four and slope $5/4$ over the binary field. Make the image finite, and take the fixed field $B$ of a Sylow two-subgroup of that image. This is a tame extension of odd degree, of ramification index $l$ and residue degree $f$, both odd. The restriction of $Y$ has slope $5l/4$ and remains irreducible by integrality of Swan on every constituent. The image is a finite two-group, so this irreducible is monomial. To see this, we take a faithful quotient and a noncentral abelian normal subgroup supplied by the second center in a nonabelian two-group. The weight spaces are permuted transitively and give induction from a smaller stabilizer, iterating until a line remains. The last ramification group acts by scalars and is contained in the inducing subgroup. Indeed the original $Y$ is irreducible on wild inertia by coprimality and the self-twist criterion, and the last group is central there. Equivalently every central scalar lies in each weight stabilizer.

Write $H=F_f$ for the maximal unramified subextension of $B$. We have $Y_B=\operatorname{Ind}_{A/B}\eta$ with $[A:B]=4$. This extension is totally ramified because $Y_B$ remains irreducible after every unramified extension by the same denominator argument. It follows that $A/H$ is totally ramified of degree $4l$ and its permutation breaks are all below $5/4$. In fact the last group at $5/4$ lies in the inducing subgroup, and is normal over $H$. Put $W=\operatorname{Ind}_{A/H}\eta=Y_H\otimes\operatorname{Ind}_{B/H}1$. \cite[Theorem 4.9]{w38:DH} on the tame permutation difference and $\xi_z-1$ over each unramified extension gives
\[
                        B_H(W,\cdot)=B_H(Y_H,\cdot)^l .
\]
The gaps sum to $5/4+(5/4-1)>5/4$. By (H3) this response agrees up to degree one with that of a genuine pure equal-characteristic induction $W_0$ from a totally ramified field of degree $4l$.

That field contains a totally tamely ramified degree-$l$ extension $B_0/H_0$. Indeed $t_0/\pi_0^{4l}$ is a residue lift times a principal unit, and the latter has an $l$th root. The intermediate induction to $B_0$ is a rank-four constituent of the restriction of $W_0$, of slope $5l/4$, and is irreducible on inertia by the same denominator argument. After a finite unramified extension make the tame degree-$l$ extension cyclic and all inertia constituents stable. On inertia the induction is from a normal subgroup with cyclic quotient of order $l$. It splits into $t$ distinct irreducibles differing by tame characters, for some $t\mid l$. Indeed the inducing inertia representation extends to its stabilizer because the intervening quotient is cyclic, and all extensions arise by cyclic characters. Inducing the extensions gives the claimed constituents. After enlarging constants they are Weil rows with irreducible inertia, differing by tame twists including possible unramified changes. Their dimensions are $4l/t$. The responses of these rows are equal by \cite[Theorem 4.9]{w38:DH} against $\xi_z-1$ and a tame difference.

For any one of these rows the wild Fourier output has rank $l/t$ and slope five and is irreducible on inertia. This follows from the local $(\infty,\infty)$ equivalence and its compatibility with constant extension, since the input stays irreducible over every such extension. Its determinant has break five. To check the last point, an odd-rank row irreducible on inertia has wild constituents of dimension one. The tame multiplicity is one and the stabilizer field is totally tamely ramified of degree $l/t$ by \cite[Theorem 2.2 and Proposition 2.3]{w38:R}. The row is induced from a line of break $5l/t$. The determinant of induction is its restriction on base units times a tame determinant. On the last unit layer the inclusion from the base is an isomorphism of the two residue additive groups, since the extension is totally ramified. Hence the determinant is nontrivial there.

Thus this constituent's character on $G_5$ is primitive. The $t$ copies of the same response have odd multiplicity, so their product is primitive too. By (H1) an unramified extension cannot turn a trivial last-layer character into a nontrivial one. Applying this observation first to $W_0$ and then to $Y_H=Y|_H$, using (H3) and the displayed odd-power formula, proves primitivity over the original binary field.

\begin{proof}[Conclusion of the proof of Theorem~\ref{w38:thm:short}]
We now have an arithmetic character on $G_J$ in exactly
the range used in Proposition~\ref{w38:prop:high}, with primitivity
at $(4,5)$ even in mixed characteristic. Its restriction to
the binary fifth layer is therefore the unique nontrivial one.
The split character and the identification by degree-one and
degree-two probes in that proposition used no assumption on
absolute ramification. The proof for tame changes was likewise
independent of it. This proves the extension of the proposition.
The only use of the range restriction in the two subsequent
theorems was that proposition.
\end{proof}
\subsection{Determination in higher rank}\label{w38:sec:longprobes}

For larger ranks we can enlarge the set of probes while keeping
their degrees within half the test rank. The first assertion of
Lemma~\ref{w38:lem:binary-generation} then falls short by at most two
coefficients. We give the extra two explicitly. We continue to
index $G_j$ by the last retained degree, so the modulus is
$T^{j+1}$.

\begin{lemma}\label{w38:lem:extra}
For every $b\ge3$ the polynomials with constant term one and
degree at most $b$ generate $G_{2b+2}$ over $\F_2$. It suffices
to use the binomials $1+T^i$ and the trinomials $1+T^i+T^j$
with $1\le i,j\le b$.
\end{lemma}

\begin{proof}
Put $P_i=1+T^i$, $Q_{ij}=1+T^i+T^j$ and
$D_{ij}=P_iP_j/Q_{ij}$. The first nonconstant term of
$D_{ij}$ is $T^{i+j}$. This supplies the degrees through $2b$
as in Lemma~\ref{w38:lem:binary-generation}. The square $D_{1b}^2$
supplies degree $2b+2$.

For degree $2b+1$, first let $b=5$ or $b\ge7$ and put
\[
 a=\lfloor(b+2)/2\rfloor,\quad d=2b+1-2a,\quad
 c=a+1,\quad e=d-1 .
\]
Then $a+2\le d\le b$ and $a+d=c+e$. We have
\[
 P_cP_e Q_{ad}+P_aP_d Q_{ce}
       =T^{a+d}(T^a+T^d+T^c+T^e).
\]
The right side starts in degree $2b+1$, since $a$ is the
unique smallest index. The two products on the left have
constant term one, so their quotient supplies this degree.

For the three remaining values of $b$ we use the following
polynomial identities in $\F_2[T]$.
\[
\begin{array}{c@{\qquad}l}
 b & \multicolumn{1}{c}{\text{Identity}}\\ \hline
 3 & P_2 Q_{13} Q_{23}+P_1=T^7+T^8\\
 4 & P_2 Q_{13} Q_{14}+Q_{34}=T^9\\
 6 & Q_{12} Q_{45} Q_{36}+P_1P_2P_5=T^{13}.
\end{array}
\]
Again divide the first product by the second. In each case
we can now correct all coefficients successively without
disturbing any previous coefficient.
\end{proof}

We illustrate the correction in $G_8$ at $b=3$. Write
$R=P_2 Q_{13}Q_{23}/P_1$. The first exceptional identity gives
$R=1+T^7$ in this group. Figure~\ref{w38:fig:probes} shows how
$D_{13}D_{23}D_{33}R$ isolates $1+T^4$.
\begin{figure}[htbp]\hypertarget{w38:figure.12}{}
\centering
\begin{tikzpicture}[plate,x=30pt,y=23pt]
\fill[sea!10] (3.54,.45) rectangle (4.46,-3.45);
\foreach \j in {1,...,8}{
  \node[ink] at (\j,1) {$T^{\j}$};
  \draw[guide!22,thin] (\j,.45)--(\j,-3.45);}
\node[anchor=east,text=ink] at (.12,1) {Partial product};
\foreach \j/\lab in {0/D_{13},1/{D_{13}D_{23}},2/{D_{13}D_{23}D_{33}},3/{D_{13}D_{23}D_{33}R}}{
 \node[anchor=east] at (.12,-\j) {$\lab$};
 \draw[guide!24,thin] (.5,-\j)--(8.48,-\j);
 \fill[sea] (4,-\j) circle (3.6pt);}
\foreach \i/\j in {5/0,6/0,8/0,6/1,7/1,7/2}
 \fill[ink] (\i,-\j) circle (3.2pt);
\foreach \i/\j in {5/0,6/1,7/2}
 \draw[rust,line width=.9pt] (\i,-\j) circle (6.4pt);
\foreach \i/\j in {5/0,6/1}
 \draw[rust,-{Stealth[length=4pt]},shorten <=8pt,shorten >=8pt] (\i,-\j)--({\i+1},{-\j-1});
\draw[guide!70] (-3.55,.52)--(8.48,.52);
\draw[guide!70] (-3.55,-3.5)--(8.48,-3.5);
\end{tikzpicture}
\caption{Successive products modulo $T^9$. A dot records a nonzero
coefficient. The fourth coefficient stays fixed as the first
unwanted term moves from degree five to six and then to seven.
If degree eight is needed, $D_{13}^2=1+T^8$ supplies it.}\label{w38:fig:probes}
\end{figure}

\begin{proposition}\label{w38:prop:long}
Let $k=\F_2$. Take an irreducible test $Y$ of rank $r\ge5$,
Swan conductor $r<v\le2r$ and a split partner of the same rank
and Swan conductor with matching center and standard factor. Use the
regular line inductions $Z_a$ and the types $\Pi_a$ of
Section~\ref{w38:sec:high}. Suppose their ordinary pair factors
against the given test agree for digits of degrees at most
$b=\lfloor r/2\rfloor$. In the case $(r,v)=(5,6)$ suppose
also that they agree for the cubic $g_a=1+T+T^3$.
Then they agree in every degree and after every tame change
of the inducing line.
\end{proposition}

\begin{proof}
Normalize as in Proposition~\ref{w38:prop:high}. The split formula
\eqref{w38:eq:unitresponse} used only $1<y\le2$ before the
determination step. The two precision inequalities there are
$1+i(y-1)>y$ for $i>1$ and $(J+1)(y-1)>y$, independent
of rank. The arithmetic character law proved above through
(H3) likewise holds without a rank bound. Thus we compare
characters of $G_J$ with
\[
 J=\left\lfloor\frac{v}{v-r}\right\rfloor
     =1+\left\lfloor\frac r{v-r}\right\rfloor
     \le r+1\le 2b+2 .
\]
The digit polynomials run over the irreducibles with constant
term one in the indicated degrees. Factorization gives
agreement on all the generators in Lemma~\ref{w38:lem:extra} for
$r\ge6$. For $r=5$ and $v\ge7$ we have $J\le3$, so
Lemma~\ref{w38:lem:binary-generation} suffices.

For $(r,v)=(5,6)$ let $P=1+T$, $Q=1+T+T^2$ and $C=1+T+T^3$.
In $G_6$ we have $(PQ)^2=1+T^6$. The quotient character
therefore descends to $G_5$. There $Q^3=C(1+T^5)$, so the
additional cubic determines the fifth layer. The images of
$P,Q$ generate $G_4$. Finally the argument for a tame change
in Proposition~\ref{w38:prop:high} uses only the level inequality
and the binary residue field, so it applies without change.
\end{proof}

The cubic resolves a genuine ambiguity for abstract characters.
The sign $(-1)^{p_5+p_1}$ is trivial on $P,Q$ and nontrivial
on $C$ and $1+T^5$. Indeed, for coefficients $a,b,c,d,e$
in increasing positive degree through five the exponent is
$bc+ac+ad+e$ in $\F_2$, by logarithmic differentiation.
The kernel of $G_5\to G_4$ has order two, so there are exactly
two possible extensions of the prescribed values when such an
extension exists. This calculation does not assert that both
occur for a particular local test. Nor does the proposition
construct the lower partners or identify their regular digits.
\section{The rank-eight comparison at Swan eight}\label{w38:sec:assembly8}

\begin{proof}[Proof of Theorem~\ref{w38:thm:nonscalar}]
Use the decomposition of Section~\ref{w38:sec:boundary}. Fix one
representative of each Frobenius orbit of nonzero digits and
a line realizing it. If the orbit has length $d$, the row is
$\ind_{F_d/F}(\xi U)$ with $U$ irreducible of dimension $8/d$
and level below one. Conversely, different conjugate digit
spaces have disjoint last characters. This gives irreducibility
of the induction and recovers the specified inducing summand.
Unramified characters restrict surjectively to $F_d$, so this
description is valid for inertial classes as well.

The possibilities with $d>1$ now separate as follows. For $d=2$
use Theorem~\ref{w38:thm:quarter} with the preceding three comparisons
there. For $d=4,8$ use Theorems~\ref{w38:thm:four} and
\ref{w38:thm:regular}, with the removal of the test restriction in
Theorem~\ref{w38:thm:short}. All these arguments are made against
the same prescribed partners. The strict and equal-level formulas
use the second test dualized when denoted by $\Gamma$.
The lower maps respect duals, so all ordinary factors follow.
The rank-one test gives the standard factor and Swan conductor.
Different leading orbits remain disjoint on the split side by
their coprime initial relations at one and \cite[Lemma 7.2]{w38:R}.
In particular no comparison of two newly constructed rank-eight
rows has been used.
\end{proof}

Here are the counts from \cite[Section 3]{w38:Orbits} and the
construction. The last column counts inertial classes, allowing
the prime value to vary by unramified twisting.
\begin{center}
\begin{tabular}{crlr}
\toprule
Orbit length & Orbits & Residual counts per orbit & Families\\
\midrule
$2$ & $1$ & $60+9+(90+18+27)+144$ & $348$\\
$4$ & $3$ & $120+225$ & $1035$\\
$8$ & $30$ & $255$ & $7650$\\
\midrule
\multicolumn{3}{l}{Nonscalar leading digit} & $9033$\\
$1$ & $1$ & $30+1+5+4+73+16+98+64$ & $291$\\
\midrule
\multicolumn{3}{l}{All leading digits} & $9324$\\
\bottomrule
\end{tabular}
\end{center}

\begin{corollary}\label{w38:cor:scalar}
With the inputs of Theorem~\ref{w38:thm:nonscalar} and the local
inputs of Sections~\ref{w38:sec:assembly} and \ref{w38:sec:mult},
one can include $102$ scalar families in the same comparison.
This gives $9135$ of the $9324$ inertial families.
\end{corollary}

\begin{proof}
Let $\lambda$ be the ground break-one character with prime
value one. The scalar digit must be $1$. Twisting by
$\lambda^{-1}$ removes it and gives a row of Swan conductor
below eight. Conversely every such lower row acquires precisely
this digit under the forward twist. The eight summands in the
last orbit of the table count these lower rows in order of
increasing Swan conductor.

First take the $30$ tame families by Theorem~\ref{w38:thm:mult} in
full degree one. For Swan one and three use
Theorem~\ref{w38:thm:rows} with $8=7\cdot1+1=3\cdot3-1$.
For Swan seven use the $h=1$ plus argument of
Section~\ref{w38:sec:assembly}. Its regular leading-orbit condition
through four holds here. Rank one uses reciprocity, ranks two
and three use Sections~\ref{w38:odd:7} and \ref{w38:odd:8}, and rank
four uses the unramified quartic identification in
Section~\ref{w38:odd:7}. These three positive Swan conductors
contribute $1+4+64$ families.

There are also three families at Swan four. Choose a rank-two
row $U$ of Swan one over $F$. There is one such inertial
family by the coprime count. The full wild degree cannot
be one, since a line has integral break. Nor can its wild
constituents be two conjugate lines. Their stabilizer field
would be unramified quadratic in residue characteristic two,
and the extending line would still have break $1/2$.
Thus $U$ is irreducible on wild inertia. Apply
Theorem~\ref{w38:thm:mult} with $D=F$, $r=2$ and tame multiplicity
four. This uses the one-copy quadratic comparison, including
the quadratic self-pair. The tensor $U\otimes\tau$ has
break $1/2$ and Swan four. The regular residue characters
for $\tau$ give $(16-4)/4=3$ orbits. In exponent notation
modulo $15$ their representatives are $1,3,7$ under doubling.
The construction separates them and commutes with the prime
changes. All these lower assignments have disjoint images
across different conductors by their rank-one comparisons.

For a lower row $V$ with partner $\pi_V$ assign
$\pi_V\otimes(\lambda\circ\det)$ to $V\lambda$.
The central character gains $\lambda^8$. Moving the twist
to the test gives the required comparison at every conductor.
The prescribed lower maps commute with character twists by
\cite[Theorem I.1]{w38:Q} in rank four and by character tests and
local converse in ranks two and three. The inverse twist
recovers the lower assignment on each side. On a nonscalar
row it translates the digit by one without making it zero,
so the Swan conductor stays eight. The rank-one test with
$\lambda^{-1}$ gives the same separation on the split side.
This proves injectivity on the union, with
$9033+30+1+4+64+3=9135$.
\end{proof}

\begin{corollary}\label{w38:cor:eight}
It suffices to supply compatible rank-eight assignments below
Swan eight on the families counted below.
\[
\begin{array}{c|rrrr|r}
\text{Swan before twisting}&2&4&5&6&\text{Total}\\ \hline
\text{Families still required}&5&70&16&98&189
\end{array}
\]
Here compatibility includes injectivity on the enlarged domain,
unramified equivariance, centers and the ordinary pair comparisons
against the same tests of ranks through four at all conductors.
\end{corollary}
\begin{proof}
The Swan-four count is $73-3$. The remaining counts follow
from the table. The same twist argument applies to their union
with the lower rows already constructed.
\end{proof}

Figure~\ref{w38:fig:scalar} separates the two contributions to the
scalar digit. In particular, counting the whole Swan-four layer
among the additional families would count three of them twice.
\begin{figure}[htbp]\hypertarget{w38:figure.13}{}
\centering
\begin{tikzpicture}[plate,x=2.13pt,y=17pt]
\node[text=ink,anchor=east] at (-4,1.02) {Swan};
\node[text=ink,anchor=west] at (0,1.02) {Inertial families};
\foreach \k in {0,25,50,75,100}{
 \draw[guide!26] (\k,.51)--(\k,-7.55);
 \node[below,guide] at (\k,-7.57) {$\k$};}
\foreach \s/\a/\b/\lab in {0/30/0/30,1/1/0/1,2/0/5/5,3/4/0/4,4/3/70/{3+70},5/0/16/16,6/0/98/98,7/64/0/64}{
  \node at (-12,-\s) {$\s$};
  \ifnum\a>0\relax
   \fill[sea] (0,{.3-\s}) rectangle (\a,{-.3-\s});\fi
  \ifnum\b>0\relax
   \draw[draw=rust,pattern=north east lines,pattern color=rust] (\a,{.3-\s}) rectangle ({\a+\b},{-.3-\s});\fi
  \node[right=1.5pt] at ({\a+\b},-\s) {$\lab$};
}
\draw[guide!70] (-23,.58)--(110,.58);
\begin{scope}[shift={(119,0)},x=1pt,y=1pt]
\fill[sea] (0,-9) rectangle (15,1);
\node[anchor=west] at (22,-4) {Covered here};
\node[anchor=west,text=sea] at (22,-21) {$102$};
\draw[draw=rust,pattern=north east lines,pattern color=rust] (0,-54) rectangle (15,-44);
\node[anchor=west] at (22,-49) {Additional inputs};
\node[anchor=west,text=rust] at (22,-66) {$189$};
\draw[guide!55] (0,-85)--(110,-85);
\node[anchor=west] at (0,-102) {Scalar total};
\node[anchor=west,text=ink] at (0,-119) {$102+189=291$};
\end{scope}
\end{tikzpicture}
\caption{The $291$ scalar families by Swan conductor before twisting.
Solid bars give the $102$ families in Corollary~\ref{w38:cor:scalar}.
Hatching marks the $189$ remaining families in
Corollary~\ref{w38:cor:eight}. The $73$ families at Swan four split
as $3+70$. Bar lengths use the same scale in all eight rows.}\label{w38:fig:scalar}
\end{figure}

\flushbottom
\begin{corollary}[Conditional bounded comparison]\label{w38:cor:bound}
In addition to the preceding inputs, assume the rank-eight
comparison statements at Swan $2,4,5,6$ specified in
\cite{w38:Layers}, with tests of every conductor through rank four.
Then there is a bijection at rank eight, Swan eight, for all
$9324$ inertial families with the comparisons of
Theorem~\ref{w38:thm:nonscalar}. If one also takes the proposed
system through seven of \cite{w38:Seven}, the finite table
$C_F(8,8)$ of \cite{w38:Bound} follows.
\end{corollary}

\begin{proof}
The four statements give the centers, unramified equivariance
and comparisons against the lower maps of
Theorem~\ref{w38:thm:nonscalar}. The choice of those maps is forced
by induction from reciprocity and local converse, since the
lower comparisons already include the half-rank tests. The
rank-eight assignments agree on any common domain. Indeed both
images then have the same center and the same gamma factors
against every split supercuspidal of rank at most four, since
the lower maps are onto. Multiplicativity and \cite{w38:JL} give
equality. In particular we may take the whole Swan-four map
of \cite{w38:Layers} without changing the three families above.
Distinct Swan conductors separate the other domains. Thus
Corollary~\ref{w38:cor:eight} applies.

For surjectivity use the split count of \cite[Section 1]{w38:Count}.
For self-twist orders $1,2,4,8$ the four orbit counts at Swan
eight are respectively
\[
  128-8,\qquad \frac{9(64-4)-6}{2},\qquad
  \frac{225(16-1)-9(4-1)}{4},\qquad
  \frac{255^2-15^2}{8}.
\]
They sum to $9324$. Equivariance maps each orbit onto a whole
orbit. Injectivity separates the images of distinct orbits,
so the finite count proves surjectivity. The same count at
Swan $0,1,3,7$ gives $30,1,4,64$, respectively. This also
gives surjectivity below eight together with the assumed
bijections at the other four conductors.

Finally normalize determinant and center to one at the prime
and restrict both slots to Swan at most eight. The rank-eight
row comparisons supply exactly the new pairs with second rank
at most four. The smaller ranks and their pairs come from
\cite{w38:Seven}. Additive covariance permits the common character
of \cite{w38:Bound} since the determinants match.
\end{proof}

Only the last finite-table conclusion uses the maps in ranks
five through seven. Corollary~\ref{w38:cor:bound} records a deduction
from the four earlier rank-eight statements. It leaves the
proofs of those statements for separate verification.
\subsection{A check on the Swan-two input}

We can remove a separate phase computation from the first
of the four earlier comparisons. This check uses the rank-eight row
only against a quartic at the same level and a cubic at the
next higher level.

\begin{proposition}\label{w38:prop:two}
Let the residue field be $\F_2$. On either side take $X$ of
rank eight and Swan two, $D$ of rank four and Swan one, and
$L$ of rank three and Swan one. Put $s_0=\Sw(X\times D)$.
Then
\[
                    R(X,L)=(-1)^{\one_{s_0=8}} .
\]
Consequently, given the prescribed lower maps through rank four
and matching standard factors and centers for the rank-eight rows,
comparison against the quartic tests of Swan one implies
comparison against every test of rank at most four.
\end{proposition}

\begin{proof}
At $h=4$ write $g$ for the reciprocal polynomial of $X$.
The only possibilities are $1+T^2$ and $1+T+T^2$. The quartic
has polynomial $1+T$. By the common-factor criterion in the
proof of Proposition~\ref{w38:prop:detection}, applied separately
on each side, $s_0<8$ exactly in the first case. In the second
case $s_0=8$ by the common level bound. Thus the coefficient
$g_1$ is the indicated bit. This argument does not assume a
matching of rank-eight rows.

At $h=3$ the forward character of $X$ factors through $G_1$
since $\lfloor 2/(8-3\cdot2)\rfloor=1$. The test $L$
has polynomial $1+T$. In the split expression
\eqref{w38:eq:boundary}, the increment $t\beta^3$ has valuation
$1/4>1/8$. The strict trace therefore reads
$-t\operatorname{tr} A^4$, whose residue is zero by
$\overline{t\operatorname{tr} A^4}=4p_1(g)$.
The logarithmic term of index two vanishes since
$v(t^2a_7)\ge 2-7/4>0$. The term of index one gives
$(-1)^{\overline{t a_4}}=(-1)^{g_1}$.

For the arithmetic calculation we can first transfer at length
one. The three wild Fourier steps give successive ranks $6,4,2$
at Swan two. At the last step the tame contribution has trivial
determinant on principal units. The two digits of the remaining
rank-two term are the ones defining the degree-two polynomial
at $h=4$. In the repeated case we can strip off the break-one
line of digit one. Its square is trivial on principal units,
and the remaining determinant is tame. In the other case the
term is induced from the unramified quadratic extension, with
digit $z\in\F_4\setminus\F_2$. Its determinant on $1+u$ in
the final coordinate is $(-1)^{\Tr_{\F_4/\F_2}z}=-1$ by
transfer. Inversion in \eqref{w38:eq:forward} preserves both signs.

Among tests of ranks through four the only positive levels
at most $1/3$ are $1/4$ and $1/3$. Every higher test is
separated by $1/4<1/3<y$, so Theorem~\ref{w38:thm:cut} applies.
For a tame test apply the same theorem in the other order.
Both shallow determinants in these strict comparisons are
unramified over the binary residue field. The standard factors
and unramified twist rule therefore restore the ordinary
factors, as they do for $L$.
\end{proof}

This reduces the comparison needed at Swan two. It still
requires a simultaneous construction with the specified
standard factors and the matching quartic factors.
\section{Scope and verification}\label{w38:sec:scope}

For clarity, here are the Swan conductors in the two families at ranks just above seven, including the additional $h=1$ case. This table assumes the proposed lower system of \cite{w38:Seven}. It lists consequences of the formulas in this chapter, including overlaps with earlier calculations.
\begin{center}
\begin{tabular}{cl@{\qquad}cl}
\toprule
Rank & Swan conductors & Rank & Swan conductors\\
\midrule
8 & $1,3,7$ &12& $1,11$\\
9 & $1,2,4,5,8$ &13& $1,2,3,4,6,7,12$\\
10& $1,3,9$ &14& $1,3,5,13$\\
11& $1,2,3,4,5,6,10$ &15& $1,2,4,7,8,14$\\
\bottomrule
\end{tabular}
\end{center}
Each row of the table permits all conductors in the smaller slot. The table does not exhaust those ranks. Uniqueness on a constructed stratum follows by applying \cite{w38:JL} to the same test partners, using multiplicativity and the fixed center.

Theorem~\ref{w38:thm:cut} removes every pair separated by a strict reciprocal cut from the part of a comparison requiring simultaneous row data, once the relevant determinant twists are matched. Theorem~\ref{w38:thm:moment} evaluates a surviving family. Proposition~\ref{w38:prop:reverse} gives the same moment formula in the binary minus family with reciprocal polynomials. The calculation at rank eight and Swan eight requires
different information. At a common leading digit the pair may
have a Swan drop. The flag calculations in
Sections~\ref{w38:sec:odd}--\ref{w38:sec:quarter} compare the phases
across these drops. The variation at higher tests uses the
small ranks of the tests to limit the response to five layers.

For the all-rank question this last bound becomes
$\lfloor v/(v-r)\rfloor\le r+1$ at test rank $r$ and
Swan $v>r$. For $r\ge6$ and $1<y\le2$, Proposition~\ref{w38:prop:long}
reduces agreement to the indicated lower probes, using the
degree bound $\lfloor r/2\rfloor$. At rank five and Swan six
one further cubic suffices. For $y>2$ the strict inequality of Theorem~\ref{w38:thm:cut} applies to a level-one row. The distinction between a growing
set of probes and a fixed pair is essential.
For example $G_7/G_7^2$ has order $16$, since squaring
retains precisely the three even coefficients. Even adding
one specified top element to two probes therefore cannot
generate this quotient. This only limits that choice of
probes. More generally a simultaneous construction needs
the other shared levels, including larger Euclidean remainders,
and compatible comparisons in arbitrary rank over the
fields in question. The hypotheses of \cite{w38:Half} and
the prime-power hypotheses of \cite{w38:R} remain separate
sufficient routes to that goal.

\subsection*{Hypotheses of the finite comparison}
The character sum uses the specified duality. For the regular binary reconstruction we assume comparison and separation. The \hyperlink{kmformal}{guide to the formal proofs} covers the finite algebra, including the surviving point and its sign.

The passage to a bijection uses an equivariant injection and
equality of the finite orbit counts with the prescribed labels.
We verify both counts at rank eight and Swan conductor eight.
To interpret these counts we construct the representations and use the local analytic identities and the geometric comparison.

\par\Needspace{25\baselineskip}
\KMevidence{Exact check}
For cycle lengths $n=3,5,7,9$ we computed the twisted operator powers
in the integral twisted algebra. Only two coefficients survived.
The coefficient at zero was $2^{(n^2-1)/2}$ and the coefficient at the
all-ones vector was $-(-1)^{(n-1)/2}$ times that value.

We also evaluated the leading Euler sums for all binary primitive
characters through Swan ten and the even middle quotients against
all primitive half-length characters. These two calculations use
exact cyclotomic reduction.

For Section~\ref{w38:sec:odd} we checked the six small return
operators and all $72$ conjugation relations. For
Section~\ref{w38:sec:half} we checked the Fourier square on the
$256$ coordinates for each of the six quadratic returns. For each
return and each of the three values of $b$ we evaluated the
unnormalized reverse sum. All eighteen sums gave $64$ when we
assigned weight one to each indicator function and summed over
both vectors without division. At the quarter cut all $432$
transverse products gave
$1/4$. In the moving calculation the two normalized averages
were both $1/16$.

We also checked a line example at the short mixed-characteristic
endpoint. On $\mathbf Q_2$ take the unit character modulo eight
with values $-1$ at $3,5$ and use the additive argument $V/4$
with $\psi(x)=\exp(2\pi i\{x/2\}_2)$. Over $\F_2((t))$ take the
line trivial on the prime and on the third principal group,
with value $i$ at $1+t$, and the argument $V/t^2$ with the
constant-coefficient character. We computed the full unit sums
in $\mathbf Z[\zeta_8]$ over each unramified extension of degree
one through four. For all $30$ digit choices including zero,
the normalized quotients agreed. If the product over the digit
and its Frobenius conjugates with repetitions is
$1+uT+vT^2$ modulo $T^3$, the common value is $i^{u+2v}$.
The denominators themselves can differ. These computations
check individual finite steps in the proofs.

\bookmark[level=2,dest=w38:figure.1]{Guide to the figures}
\bookmark[level=3,dest=w38:figure.1]{1. The strict cut and the reciprocal endpoint}
\bookmark[level=3,dest=w38:figure.2]{2. When the two Gauss valuations separate}
\bookmark[level=3,dest=w38:figure.3]{3. Which joint moments survive}
\bookmark[level=3,dest=w38:figure.4]{4. A cyclic shift and its third power}
\bookmark[level=3,dest=w38:figure.5]{5. The exceptional test at rank eleven}
\bookmark[level=3,dest=w38:figure.6]{6. Beyond the strict residual sum}
\bookmark[level=3,dest=w38:figure.7]{7. Four changes of polarization}
\bookmark[level=3,dest=w38:figure.8]{8. Why the reverse numerator is 64}
\bookmark[level=3,dest=w38:figure.9]{9. From the quarter cut to the half cut}
\bookmark[level=3,dest=w38:figure.10]{10. Relative positions under Frobenius}
\bookmark[level=3,dest=w38:figure.11]{11. The four degrees seen by the defect}
\bookmark[level=3,dest=w38:figure.12]{12. Correcting a binary product one digit at a time}
\bookmark[level=3,dest=w38:figure.13]{13. How the 291 scalar families split}

\KMfinish
\KMstart{39}
\def\KMchap{39}\def\KMguide{kmpart9}\def\KMpart{IX}\def\KMrunning{Normalized twists}\def\KMbridge{To carry a comparison from one local field to another, we must know how much of a twisting character the factor detects. Cancellation in Tate sums isolates a segment of its unit character. We apply this calculation in rank eight over fields with two residue elements.}
\def\chaptername{Chapter 39\space\textperiodcentered\space\S}
\KMarticle
\KMreset{corollary}
\KMreset{definition}
\KMreset{example}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{remark}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother

\definecolor{ink}{gray}{0}

\colorlet{sea}{KMteal}
\colorlet{rust}{KMrust}
\definecolor{guide}{gray}{0.2039}
\tikzset{plate/.style={font=\small,line cap=round,line join=round,>=Stealth,
    every node/.style={inner sep=2pt},line width=.65pt}}


\hypersetup{pdftitle={Normalized twists of local constants and binary rank-eight comparisons},
pdfauthor={Komorebi P.}}
\allowdisplaybreaks[2]
\emergencystretch=1em
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Sw}{\operatorname{Sw}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\p}{\mathfrak p}
\newcommand{\F}{\mathbf F}
\newcommand{\Ocal}{\mathcal O}
\newcommand{\C}{\mathbf C}
\newcommand{\Z}{\mathbf Z}
\newcommand{\W}{\mathrm W}
\newcommand{\eps}{\varepsilon}
\newcommand{\id}{\mathbf 1}
\newcommand{\UF}[2]{U_{#1}^{#2}}
\newcommand{\norm}[1]{\mathrm N_{#1}}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\code}[1]{\texttt{\small #1}}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother
\makeatletter
\@ifundefined{color@ink}{}{\colorlet{ink}{black}}%

\ifdefined\hypersetup\hypersetup{hidelinks,colorlinks=false,linkcolor=black,citecolor=black,urlcolor=black}\fi

\makeatother

\KMbegin

\hypertarget{work39}{}\label{work39}\pdfbookmark[1]{39. Normalized twists of local constants and binary rank-eight comparisons}{workmark39}

\title[Normalized twists and rank-eight comparisons]{Normalized twists of local constants\\ and binary rank-eight comparisons}
\author{Komorebi P.}
\date{December 30, 2026}
\maketitle
\begin{abstract}
We compare local constants over local fields of equal and mixed
characteristic with the same truncated valuation data. For corresponding
virtual representations of dimension zero, a twist of break at least
the truncation length requires matching only a specified segment of its
unit character. We prove this by induction and cancellation in Tate sums.
Over the residue field of two elements, we give an optimal set of probes
for primitive characters and an explicit inverse in rank eight.
We then compare pair factors for rank eight and Swan conductor eight.
Subject to the earlier comparisons and local type and integral inputs
specified below, the construction treats all $9,324$ unramified twist
families against irreducible tests of ranks one through four and
arbitrary conductor. We give separate arguments for coincident leading
digits.
\end{abstract}

\begin{KMrouteguide}
\KMroute{route:39:1}{1--6}{Induction, stationary classes and binary tests}
\KMroute{route:39:7}{7--11}{The rank-eight inverse and its boundary cases}
\KMroute{route:39:12}{12--15}{Descent, wild quotients and the finite comparison}
\end{KMrouteguide}
\clearpage
\section{Introduction}\label{w39:intro}\label{route:39:1}

Suppose two local fields have the same truncated data to length $a$.
The usual comparison of Weil representations stops at the upper
ramification group with index $a$. A local converse calculation poses a
slightly different question. If one twists two representations of the same
dimension by the same deeper line, how much information about the line
survives in the quotient of their local constants?

We study this question for a Laurent series field and a mixed-characteristic
field of residue characteristic two. The motivating example has $a=1$,
with ground fields $\F_2((t_0))$ and $\mathbf Q_2$. Even a line of break
one escapes the quotient. There is nevertheless enough information to
recover the normalized test. The proof separates two depths in the
inducing field. Their sum is exactly the multiplicative conductor, which
allows an unmatched additive phase to cancel.

\subsection{Conventions}
Let $K_0=k((t_0))$, with $k$ finite of characteristic two. Let $K$ be a
finite extension of $\mathbf Q_2$ with residue field $k$, uniformizer $t$
and normalized valuation $v_K$. Fix $1\le a\le v_K(2)$. Use the
length-$a$ triples of Deligne \cite{w38:Deligne}, consisting of
\[
 \Ocal_K/\p_K^a,\qquad \p_K/\p_K^{a+1},\qquad
 \p_K/\p_K^{a+1}\longrightarrow\Ocal_K/\p_K^a
\]
and their counterparts over $K_0$. Identify the rings using $k$ and
$t_0\mapsto t$ and send the indicated generator of the prime module to
its partner. The module retains a digit lost by the ring.

Write $U_K^i=1+\p_K^i$ for $i>0$. Use geometric reciprocity and
additive characters $\psi_0,\psi$ trivial on the maximal ideals and
nontrivial on the integer rings, corresponding on $\p^{1-a}/\p$.
Our Weil representations are complex with open kernel on inertia.
We write $\W_K$ for the phase of the local constant at $s=1/2$ with
this choice of character, extended multiplicatively to virtual classes.
A line of positive integral break $m$ has conductor exponent $m+1$.

\begin{theorem}[Comparison of normalized twists]\label{w39:transfer}
Let $V_0,V$ be inflations of corresponding virtual classes of dimension
zero on finite quotients of $W_{K_0}/I_{K_0}^a$ and $W_K/I_K^a$,
where $I^a$ denotes the upper ramification group of index $a$.
Let $\xi_0,\xi$ be lines of the same integral break $m\ge a$.
Suppose they agree on
\begin{equation}\label{w39:matched}
 U^{m-a+1}/U^{m+1},\qquad
 1+t_0^{m-a}z_0\longleftrightarrow1+t^{m-a}z ,
\end{equation}
where $z_0,z$ correspond in the prime modules of length $a$. Then
\begin{equation}\label{w39:claim}
 \W_{K_0}(V_0\otimes\xi_0)=\W_K(V\otimes\xi).
\end{equation}
\end{theorem}

The law on $z$ in \eqref{w39:matched} is $z+z'+t^{m-a}zz'$. Hence this
identification is multiplicative. A prescribed character on the indicated
subgroup extends to the finite unit quotient and then across a
uniformizer. The theorem imposes no matching condition on the
uniformizer values of the twists. It makes no comparison of the two
individual constants $\W(\xi_0)$ and $\W(\xi)$.

We illustrate \eqref{w39:matched} for $a=3$ in Figure~\ref{w39:fig:segment}.
Increasing the break moves the required segment deeper into the
filtration without changing its length.
\begin{figure}[htbp]\hypertarget{w39:figure.1}{}
\centering
\begin{tikzpicture}[plate,x=31pt,y=24pt]
\node[anchor=east] at (.3,.96) {Break};
\foreach \j in {1,...,7}\node[ink] at (\j,.96) {$j=\j$};
\draw[guide!55] (-1.55,.49)--(7.5,.49);
\foreach \k/\m in {0/3,1/5,2/7}{
 \node at (-.62,-\k) {$m=\m$};
 \foreach \j in {1,...,7}{
    \ifnum\j>\m\relax
      \node[text=guide] at (\j,-\k) {$1$};
    \else
     \ifnum\j<\numexpr\m-2\relax
      \draw[guide!55] (\j,-\k) ++(-.47,-.37) rectangle ++(.94,.74);
     \else
      \fill[sea!15] (\j,-\k) ++(-.47,-.37) rectangle ++(.94,.74);
      \fill[sea] (\j,-\k) circle (2.25pt);
     \fi
    \fi}
 \draw[sea] ({\m-2.47},-\k) ++(0,-.37) rectangle ++(2.94,.74);}
\draw[guide!55] (-1.55,-2.5)--(7.5,-2.5);
\draw[guide!55] (-1.48,-3.14) rectangle ++(.45,.42);
\node[anchor=west] at (-.93,-2.93) {outside};
\fill[sea!15,draw=sea] (1.73,-3.14) rectangle ++(.45,.42);
\fill[sea] (1.955,-2.93) circle (1.8pt);
\node[anchor=west] at (2.26,-2.93) {matched};
\node at (4.98,-2.93) {$1$};
\node[anchor=west] at (5.24,-2.93) {trivial};
\end{tikzpicture}
\caption{Each cell represents one successive quotient $U^j/U^{j+1}$.
For a twist of break $m$ the marked subgroup runs from depth
$m-2$ through depth $m$. Earlier layers lie outside the matching
condition. The twist is trivial on $U^{m+1}$.}\label{w39:fig:segment}
\end{figure}

\begin{corollary}\label{w39:quotient}
For corresponding representations $Y_0,Y$ of dimension $r$ as in the
theorem, with the dimension-zero condition imposed on $Y-r\id$, one has
\[
 \frac{\W_{K_0}(Y_0\otimes\xi_0)}{\W_{K_0}(\xi_0)^r}
 =\frac{\W_K(Y\otimes\xi)}{\W_K(\xi)^r}.
\]
\end{corollary}
\begin{proof}
Apply Theorem~\ref{w39:transfer} to $Y-r\id$ and its partner.
\end{proof}

\subsection{Application to binary fields}
A binary field here is a nonarchimedean local field $F$ with residue
field exactly $\F_2$. We use $F_j$ for its unramified extension of
degree $j$. A family is an orbit under unramified twisting. For an
irreducible Weil representation the level is the Swan conductor divided
by the rank. We use unitary representatives in phase calculations.
On the split side $\Pi_X$ denotes the proposed supercuspidal partner
of $X$, with central character $\det X$ via local reciprocity.

As in \hyperlink{work38}{Chapter~38}, we ask whether one choice of
$\Pi_X$ works simultaneously for all tests through half rank. For rank eight and Swan conductor eight we obtain
a conditional answer in Corollary~\ref{w39:inventory}. Its hypotheses
are collected in Section~\ref{w39:dependencies}. Table~\ref{w39:counts}
partitions the families by leading digit. A match with the test digit
can lower the conductor, so this partition also determines which
local calculations are needed.

The proof of Theorem~\ref{w39:transfer} occupies Sections~\ref{w39:tower}--\ref{w39:stationary}.
Sections~\ref{w39:detect}--\ref{w39:decode} give a binary application at
Swan conductor one below the rank. Section~\ref{w39:boundary} computes a
character twist at equality in the strict break bound.
In Sections~\ref{w39:octic}--\ref{w39:towerfinal} we pass to rank eight
and Swan conductor eight.
The central issue is a level-one orbit of full degree eight.
Theorem~\ref{w39:fullorbit} reduces the intervening test levels to two
smaller probes and a sign. We state precisely which ingredients come
from the smaller correspondences. Theorem~\ref{w39:wildcomparison}
then treats a multiplicity-two digit. The proof retains two
opposite fixed lines in the inducing representation and uses the
same extension at every test level. In Section~\ref{w39:quarticres}
we reduce the disjoint tests to three coefficients over $\F_4$
and treat the matching digit by two smaller comparisons.
Section~\ref{w39:formal} records
the hypotheses used to pass from the finite models to the local calculation.

\section{Induction and the length in a tower}\label{w39:tower}

\subsection{Induction with no residual permutation constant}
We recall the dimension-zero form of induction to make explicit the finite
quotient on which the inducing characters live.

\begin{lemma}\label{w39:brauer}
For a finite solvable group $G$, the kernel of dimension in its complex
representation ring is generated over $\Z$ by
$\Ind_H^G(\lambda-\id)$, with $\lambda$ a linear character of $H$.
\end{lemma}
\begin{proof}
By Brauer induction~\cite[\S10.5]{w26:Serre1977} it suffices, after subtracting the induced trivial
characters, to treat the augmentation characters of transitive permutation
representations. Induct on the degree $d$, starting with $d=1$. If there
is a nontrivial block system with block size $h$, subtract $h$ copies of
the permutation on blocks. The difference is induced from the augmentation
on one block. The two resulting degrees are below $d$.

For a primitive action pass to the faithful quotient. A minimal nontrivial
normal subgroup $N$ is elementary abelian. Its orbits form a block system,
so it acts transitively and therefore regularly. The augmentation restricted
to $N$ is the sum of the nontrivial lines, each once. For each orbit of
lines the stabilizer of one line acts on that space by a character.
Inducing it gives the orbit summand. Subtract the corresponding induced
trivial character. The resulting permutation degree for each orbit is at
most $d-1$. Apply induction after subtracting its dimension and inflate
back to the original group.
\end{proof}

\subsection{The truncated extension}
We use the equivalence of Deligne \cite{w38:Deligne} for extensions whose Galois closure has
all upper breaks strictly below the specified length. For the restriction
to subgroups we use the tower and multiplicative compatibilities described
in \cite[Remark 2.2.1 and \S\S2.2.5--2.2.6]{w38:AV}. For additive characters
and local constants we use \cite[Theorem 2.4, Definition 2.9 and
Proposition 2.11]{w38:CI}.

Choose one such Galois extension $M_0/K_0$ through which all constituents
factor. Let $E_0$ be an intermediate field, with corresponding tower
$K\subset E\subset M$. Write $e=e(E/K)$ and $d=v_E(\mathfrak D_{E/K})$.
These integers agree for the two towers. Write $\Psi_{E/K}$ for the
change of upper index on passing to the subgroup. The transformed length is
\begin{equation}\label{w39:b}
 b=\Psi_{E/K}(a)=e(a+1)-d-1,\qquad 1\le b\le ea .
\end{equation}
Indeed beyond the last permutation break the index function has slope
$e$. Its intercept follows by inducing a line of sufficiently large
integral break $M'$ on $K$ after restriction to $E$. The induced
representation is the line times the permutation module. Comparing
conductors gives
\[
 [E:K](M'+1)=[k_E:k]\big(d+1+\Psi_{E/K}(M')\big).
\]
This determines the whole final affine segment, including $a$.
The bounds follow from positivity, integrality and $d\ge e-1$.

There are two lengths upstairs. The extension of triples gives a
realization at $ea$. The equivalence on the subgroup uses $b$.
Following \cite[\S\S2.5--2.7]{w38:CI}, realize the intermediate
extension first, lifting its unramified part and an Eisenstein polynomial
with matching coefficients in the prime module. For $h=e(M/E)$
the resulting tower has lengths $a,ea,hea$. In the last totally
ramified step changing an Eisenstein coefficient by the
$(ea+1)$st ideal changes its image upstairs by an element of valuation
at least $h(ea+1)$. This is the precision required for the base prime
in $\p_M^h/\p_M^{hea+h}$. Thus the lifts realize the maps of triples,
including the prime modules. Reduce the upper two lengths to $b,hb$.
The automorphism comparison has the same precision on both diagrams,
since
\[
 \Psi_{M/K}(a)=\Psi_{M/E}(b)\le hb.
\]
By full faithfulness with Deligne's equivalence relation on morphisms,
the two identifications on the subgroup agree up to simultaneous
conjugacy. This only requires the prime image through
$\Psi_{M/E}(b)$ digits.

In particular a character $\lambda$ of $\Gal(M/E)$ and its partner have
break below $b$, agree on matched units modulo $U^b$ and agree on
matched uniformizers. These assertions also follow by comparing the
local constants of the lines before and after scaling corresponding
additive characters. The length-$ea$ diagram identifies $t/u^e$
to at least $b$ digits for matched uniformizers $u_0,u$ of the two
intermediate fields. Consequently
\begin{equation}\label{w39:exterior}
                         \lambda_0(t_0)=\lambda(t).
\end{equation}

\section{The two depths of a twisted line}\label{w39:depths}

Finite local Galois groups are solvable by the wild inertia, tame inertia
and residue filtrations. Lemma~\ref{w39:brauer} reduces \eqref{w39:claim} to the
case $V=\Ind_{E/K}(\lambda-\id)$ inside the chosen quotient.
Put $\gamma=\xi\circ\norm{E/K}$ and
$\psi_E=\psi\circ\Tr_{E/K}$. Induction of local constants in dimension
zero \cite{w39:Constants} reduces the problem to comparing
\begin{equation}\label{w39:ratio}
                   \frac{\W_E(\lambda\gamma)}{\W_E(\gamma)}
\end{equation}
with its counterpart over $E_0$. No permutation factor remains.

The last nontrivial ramification group of $\xi$ lies in the subgroup
for $E$, because $m\ge a$. Thus $\gamma$ has break
\begin{equation}\label{w39:depth}
 c=\Psi_{E/K}(m)=b+e(m-a),\qquad
 j=c+1-b=e(m-a)+1 .
\end{equation}
The line $\lambda\gamma$ has the same break. The additive conductor
ideal of $\psi_E$ is $\p_E^{e-d}$. As $e-d-(c+1)=-em$, the element
$t^{-m}$ serves as additive multiplier in both Tate sums.

\begin{lemma}[Comparison on the increments]\label{w39:increments}
Multiplication by $t^{m-a}$ identifies
$\p_E/\p_E^{b+1}$ with $\p_E^j/\p_E^{c+1}$. For matched $z$ in the
former quotient and matched units $v$ modulo $U_E^b$, both values
\begin{equation}\label{w39:increment}
 \gamma(1+t^{m-a}z),\qquad
 \psi\!\left(t^{-a}\Tr_{E/K}(vz)\right)
\end{equation}
agree with their counterparts over $E_0$. The corresponding factors
$\lambda(1+t^{m-a}z)$ agree as well.
\end{lemma}

\begin{proof}
The assertion about the additive modules follows from \eqref{w39:depth}.
The trace of $\p_E^{b+1}$ lies in $\p_K^{a+1}$ by the formula for the
different and \eqref{w39:b}. Hence the trace value is independent of the
chosen lifts. Independence in the first expression follows from the
conductor of $\gamma$. For $\lambda$ use the multiplicative
compatibility of Section~\ref{w39:tower}, reducing the increment modulo
$\p_E^b$.

It remains to justify the precision of the first two comparisons.
Factor $E/K$ through its maximal unramified subextension $L$.
Use a matched Eisenstein presentation
\[
                  u^e+\sum_{i=0}^{e-1} c_i u^i=0
\]
over $L$, with $c_i$ known in $\p_L/\p_L^{a+1}$. Lift $z$ and $v$
compatibly from the length-$ea$ presentation, using the powers
$1,u,\ldots,u^{e-1}$. The constant coefficient $z_0'$ of $z$ lies
in $\p_L$. It is matched through the prime module. The other
coefficients only need to be matched modulo $\p_L^a$.

Form the multiplication matrix of $z$ in the universal monic algebra
over the integral polynomial ring in the coefficients. Write $s_i(z)$
for the coefficient of $X^i$ in $\det(1+X M_z)$. Every $s_i(z)$ with
$i>0$, and the trace of $M_vM_z$, belongs to the polynomial ideal
\[
                         (c_0,\ldots,c_{e-1},z_0').
\]
Indeed after setting those variables to zero, multiplication by $z$
strictly raises the powers in the truncated polynomial basis. The
same holds for $vz$. Consequently each surviving monomial has a
factor in the prime module. The action of the truncated ring on this
module computes the monomial to precision $\p_L^{a+1}$. This explains
the extra digit without identifying the two rings at length $a+1$.

Taking the sum or product of unramified conjugates preserves the same
property for the trace and the positive norm coefficients over $K$.
In the expansion of $\norm{E/K}(1+t^{m-a}z)$, the coefficient of
order $i>0$ is multiplied by $t^{i(m-a)}$. Since
\[
                  a+1+i(m-a)\ge m+1,
\]
the resulting norm is matched in exactly the subgroup
\eqref{w39:matched}. The trace lies in $\p_K$ and is matched modulo
$\p_K^{a+1}$. The choice of the additive characters now gives the
second comparison.
\end{proof}

\section{Stationary classes and the quotient}\label{w39:stationary}

\begin{proof}[Proof of Theorem~\ref{w39:transfer}]
In \eqref{w39:ratio} use the Tate formula \cite{w26:Tate1979}. The two finite sums
can be written in the form
\[
 S(\rho)=\sum_{v\in\Ocal_E^\times/U_E^{c+1}}
                 \rho(v)^{-1}\psi_E(t^{-m}v),
 \qquad \rho=\gamma,\ \lambda\gamma.
\]
Their positive normalizations cancel and the exterior quotient is
$\lambda(t^m)$, already matched by \eqref{w39:exterior}. The sums are
nonzero by primitivity. Define
\[
             l=\max(j,b),\qquad r=\min(j,b).
\]
Then $l+r=c+1$ and $2l\ge c+1$. The two characters agree on $U_E^l$,
where multiplication is addition of increments modulo $\p_E^{c+1}$.

Average over the increments $s\in\p_E^l/\p_E^{c+1}$. The contribution
at a unit $v$ vanishes unless
\begin{equation}\label{w39:station}
                  \gamma(1+s)=\psi_E(t^{-m}vs)
                  \quad\text{for every such }s.
\end{equation}
Indeed a translation with nontrivial character value multiplies the sum
by that value while permuting its terms. The additive conductor makes
the pairing of $\Ocal_E/\p_E^r$ and $\p_E^l/\p_E^{c+1}$ perfect.
The solution of \eqref{w39:station} is a unit since $\gamma$ is nontrivial on
$U_E^c$. Hence exactly one class of units modulo $U_E^r$ survives.
Lemma~\ref{w39:increments} identifies this class in the two fields, since
$l\ge j$ and $r\le b$.

If $r=b$, the extra weight $\lambda(v)^{-1}$ is constant on the
surviving class. The quotient of the two sums is this matched constant.
Suppose next that $r=j<b$. Choose a lift $v_*$ of the class, matched
modulo $U_E^b$. Write each survivor uniquely as $v_*(1+s)$ for
$s\in\p_E^j/\p_E^{c+1}$. Cancel the common phase
\[
                    \gamma(v_*)^{-1}\psi_E(t^{-m}v_*)
\]
inside each field. With $g(s)=\gamma(1+s)^{-1}\psi_E(t^{-m}v_*s)$
the remaining quotient of sums is
\begin{equation}\label{w39:last}
 \lambda(v_*)^{-1}
 \frac{\sum_s \lambda(1+s)^{-1}g(s)}{\sum_s g(s)}.
\end{equation}
All entries of \eqref{w39:last} match by Lemma~\ref{w39:increments}.
This proves the assertion for every inducing summand and hence for $V$.
\end{proof}

\begin{remark}
For $a=m=1$ the additive phases at the base lifts can differ already
on the ground field. Requiring those phases to match would discard the
case that motivated the argument. The cancellation takes place before
any comparison between fields.
\end{remark}

Figure~\ref{w39:fig:two-depths} shows why the two cases separate at $j=b$.
\begin{figure}[htbp]\hypertarget{w39:figure.2}{}
\centering
\begin{tikzpicture}[plate,x=1pt,y=1pt]
  \foreach \offset/\cutb/\cutj/\lo/\hi in {0/53/92/b/j,174/92/53/j/b}{
    \begin{scope}[xshift=\offset pt]
      \draw[ink!22,fill=ink!3] (0,24) rectangle (145,46);
      \draw[ink!22,fill=ink!3] (0,0) rectangle (145,22);
      \fill[ink!14] (0,24) rectangle (\cutb,46);
      \fill[sea!14] (\cutj,0) rectangle (145,22);
      \draw[ink,thick] (0,24) rectangle (\cutb,46);
      \draw[sea,thick] (\cutj,0) rectangle (145,22);
      \node[ink] at (26.5,35) {$\lambda(v)$};
      \node[sea] at (118.5,11) {$\gamma(1+s)$};
      \draw[guide,dashed,thin] (53,-5) -- (53,51) (92,-5) -- (92,51);
      \foreach \px/\d in {0/0,53/\lo,92/\hi,145/{c+1}}
        \node[above] at (\px,48) {$\d$};
      \draw[ink,decorate,decoration={brace,mirror,amplitude=3pt}]
        (0,-5) -- (53,-5);
      \node[below,ink] at (26.5,-10) {$r=\lo$};
    \end{scope}
  }
  \path[pattern=north east lines,pattern color=rust]
    (228,25) rectangle (265,45) (228,1) rectangle (265,21);
  \node[ink] at (72.5,75) {$b<j$};
  \node[ink] at (246.5,75) {$j<b$};
  \node[anchor=west] at (57,-17) {constant weight};
  \node[anchor=west,rust] at (231,-17) {possible variation};
\end{tikzpicture}
\caption{The weight depends on $v\bmod U_E^b$ (upper band).
Matched increments start at depth $j$ (lower band). Within the class
modulo $U_E^r$, only the hatched digits can change the weight.
At $b=j$ the bands just meet.}\label{w39:fig:two-depths}
\end{figure}
\section{Binary tests of bounded degree}\label{w39:detect}

From now on take $k=\F_2$. For $s\ge1$ write
\[
 G_s=(1+T\F_2[T])\bmod T^s .
\]
For $s\ge2$ a character of $G_s$ is primitive if its restriction to
$1+T^{s-1}\F_2$ is nontrivial. For $d\ne0$ of degree $f$ over $\F_2$ put
\[
              f_d(T)=\prod_{i=0}^{f-1}(1+T/d^{2^i}).
\]
The polynomial depends only on the Frobenius orbit. These polynomials
are precisely the irreducibles with nonzero constant term.

\begin{theorem}[Half-rank generation]\label{w39:half}
If $s\le 2h+1$, the $f_d$ of degree at most $h$ generate $G_s$.
Consequently two characters agreeing on those probes agree everywhere.
\end{theorem}
\begin{proof}
The subgroup contains every polynomial with constant coefficient one
and degree at most $h$, by factorization. For $1\le i\le h$ use
$1+T^i$ to change digit $i$ without disturbing previous digits.
For $h<i<s$ write $i=h+u$, where $1\le u\le h$. The quotient
\[
 \frac{(1+T^h)(1+T^u)}{1+T^h+T^u}
             \equiv 1+T^i\pmod{T^{i+1}}
\]
performs the same operation. This includes $u=h$, when the denominator
is one. Correcting the digits in increasing order gives the claim.
\end{proof}

\begin{corollary}[Transport of the detector character]\label{w39:transport}
Let $Y$ have rank $s$, finite image and all breaks below one.
In the unramified extension of degree $f$ choose $d\ne0$ of exact
residue degree $f$. Take a break-one line with value
$(-1)^{\Tr_{\F_{2^f}/\F_2}(d\bar z)}$ at $1+tz$ and denote its
induction by $L_d$. Define the normalized probe
\[
             Q_Y(d)=\frac{\W(Y\otimes L_d)}{\W(L_d)^s}.
\]
These values agree for length-one correspondents over the two fields
at every degree $f$. If the equal-characteristic values are $H_Y(f_d)$
for a character $H_Y$ of $G_s$, agreement of a second character with
the mixed-characteristic probes through degree $\lfloor s/2\rfloor$
determines that second character as $H_Y$.
\end{corollary}
\begin{proof}
Induction in dimension zero puts the quotient on the unramified field,
with virtual input $\operatorname{Res} Y-s\id$. The residue field there
has size $2^f$ and the trace additive characters still correspond.
Apply Theorem~\ref{w39:transfer} with $a=m=1$. The second assertion follows
from Theorem~\ref{w39:half}.
\end{proof}

\subsection{An optimal number of probes}
There is a distinction between the maximum degree of a probe and the
number of probes. The last digit is known in advance for primitive
characters over the binary field. This gives an exact bound on the
second quantity as well.

\begin{theorem}\label{w39:optimal}
Let $s=2h$ with $h\ge1$. Exactly $h-1$ character evaluations suffice
in the worst case to identify a primitive character of $G_{2h}$.
One may choose the probes in advance among the $f_d$ of degree at most
$h$. The lower bound allows adaptive evaluation at arbitrary elements
of $G_{2h}$.
\end{theorem}
\begin{proof}
Put $g_i=1+T^i$. For odd $i<2h$ let $e_i$ be the least integer
with $2^{e_i}i\ge 2h$. Each $g_i$ has order $2^{e_i}$.
The powers $g_i^{2^j}$ for $0\le j<e_i$ have pairwise distinct
first positive degrees, accounting for every integer from $1$ to
$2h-1$. Successive digit correction proves that the cyclic factors
generate, and their orders multiply to $2^{2h-1}$. Thus their
product is direct. The factor generated by $g_{2h-1}$ has order two
and every primitive character takes value $-1$ there.

Set $B=G_{2h}/\langle g_{2h-1}\rangle$. The binary vector space
$B/B^2$ has dimension $h-1$. By Theorem~\ref{w39:half} one can extract
a basis from the indicated probes. Their images generate $B$,
since the quotient by their span is a finite abelian $2$-group on
which squaring is surjective and hence is trivial. Together with
the known last value, these evaluations determine the character.

Conversely, fix one primitive character and multiply it by each
quadratic character of $B$, including the trivial character. This
gives $2^{h-1}$ distinct primitive characters. At each node of any
deterministic strategy, a response on this subset has at most two
possible values, differing by a sign. A strategy using at most $q$
queries has at most $2^q$ possible transcripts, by padding shorter
branches if necessary. Thus $q\ge h-1$.
\end{proof}

For $h=4$ the three basis classes in Figure~\ref{w39:fig:squaring} let
us vary a primitive character $H$ by three independent signs.
\begin{figure}[htbp]\hypertarget{w39:figure.3}{}
\centering
\begin{tikzpicture}[plate,x=1pt,y=1pt,
  generator/.style={circle,minimum size=22pt,inner sep=0pt,draw=ink,
    fill=ink!7,text=ink},
  power/.style={generator,draw=sea,fill=sea!7,text=sea}]
  \foreach \i in {1,...,7}
    \draw[guide!30,very thin] ({37*(\i-1)},-2) -- ({37*(\i-1)},91);
  \foreach \y/\datum in {76/{odd indices},38/{squares},0/{fourth powers}}
    \node[anchor=east] at (-21,\y) {\datum};
  \foreach \i in {1,3,5}
    \node[generator] (odd\i) at ({37*(\i-1)},76) {$g_{\i}$};
  \node[generator,draw=rust,fill=rust!10,text=rust] at (222,76) {$g_7$};
  \node[power] (even2) at (37,38) {$g_2$};
  \node[power] (even6) at (185,38) {$g_6$};
  \node[power] (even4) at (111,0) {$g_4$};
  \foreach \m/\n in {odd1/even2,odd3/even6,even2/even4}
    \draw[->,sea,thick,shorten >=2pt,shorten <=2pt] (\m) -- (\n);
  \draw[ink,decorate,decoration={brace,amplitude=4pt}] (-10,94) -- (158,94);
  \node[above,ink] at (74,100) {basis of $B/B^2$};
  \node[above,rust] at (222,100) {$H(g_7)=-1$};
\end{tikzpicture}
\caption{Squaring in $G_8$. Each arrow doubles the first positive
degree. We omit arrows to the identity. The chains contain
$3,2,1,1$ units, giving cyclic factors of orders $8,4,2,2$.
Primitivity fixes the last factor.}\label{w39:fig:squaring}
\end{figure}
\section{A coefficient formula and its local use}\label{w39:coefficient}

Let $H$ be a primitive character of $G_{2h}$. Define $A_H$ of degree
less than $h$ by
\[
 A_H(T)=\sum_{i=0}^{h-1}a_iT^i,\qquad
              (-1)^{a_i}=H(1+T^{2h-1-i}).
\]
Then $a_0=1$. On the high units multiplication is addition of
increments, so that for $\deg Z<h$,
\begin{equation}\label{w39:high}
 H(1+T^h Z)=(-1)^{[T^{h-1}] A_H Z}.
\end{equation}

\begin{proposition}\label{w39:walsh}
The sum over polynomials with degree \emph{exactly} $2h-1$ satisfies
\[
   \sum_{\substack{f(0)=1\\\deg f=2h-1}}H(f)=-2^{h-1}H(A_H).
\]
\end{proposition}
\begin{proof}
Write $f=P(1+T^h Z)$ modulo $T^{2h}$, with $\deg P,\deg Z<h$
and $P(0)=1$. The coordinates are unique by inversion of $P$
modulo $T^h$. Reverse the order of the coefficients of $Z$ to
obtain a vector $z$. Write $p$ and $a$ for the coefficient vectors
of $P$ and $A_H$ in increasing order. The top coefficient condition
is $p\cdot z=1$. For each fixed $P$ the inner sum, with $H(P)$
removed, is
\[
 \frac12\sum_{z\in\F_2^h}
 \left((-1)^{a\cdot z}-(-1)^{(p+a)\cdot z}\right)
          =-2^{h-1}\id_{p=a}.
\]
The first complete sum vanishes because $a_0=1$. The second vanishes
except at $p=a$, where it is $2^h$. Now sum over $P$.
\end{proof}

\subsection{What must be supplied by the two local constructions}
For precision we give a conditional application. It describes the role of
the preceding results in the comparison at Swan conductor $n-1$.
Let $X,Y$ be irreducible Weil representations of ranks $n=2h$ and
$1\le s\le h$ and Swan conductors $n-1$ and $w$, respectively.
If $w<s$, both have a single level below one. Their determinants are
unramified by integrality of line breaks and $k^\times=\{1\}$.
We center them by unramified twists giving determinant one, and
normalize the split central characters in the same way. The centered
representations have finite image. Indeed a power of Frobenius
centralizes the finite inertia image, hence acts by a scalar by
irreducibility. The determinant condition makes this scalar a root
of unity.

The local Fourier description motivating the first hypothesis below
takes the line of character $H^{-1}$ at zero and applies the local
Fourier transform from zero to infinity. The slope and rank formulas
of \cite[Theorems 10 and 13]{w38:KLaumon} give rank $n$ and slope
$(n-1)/n$. In the reverse direction, when $0<w<s$, the test has no
inertia invariants and gives rank $s-w$ and slope $w/(s-w)$.
For $w=0$ we need only the numerical bounds below. For all $0\le w<s$,
\[
 n w < (n-1)s,\qquad 2w<(n-1)(s-w),
\]
since $w\le s-1$ and $2s\le n$. The second inequality is strict
even at half rank. It is the numerical condition for the twisting
step in \cite[4.6]{w38:DH} against the line of break $n-1$.

\begin{proposition}[Conditional comparison below level one]\label{w39:local}
Assume $w<s$ and that the following identities hold for the chosen
arithmetic and split constructions.
\begin{enumerate}
\item The two centered families have common label $H$. For their
standard roots the $n$th powers on both sides equal
\[
              -2^{1-h}\sum_{\deg f=n-1,\ f(0)=1}H(f).
\]
The centered lifts on each side form a free orbit of the group
$\mu_n$ of unramified twists, acting on the root by $z\mapsto z^{n-1}$
as multiplier.
\item On the arithmetic side in equal characteristic the normalized
pair $\W(X\otimes Y)/\W(X)^s$ is $H_Y(A_H)$ for a character of $G_s$
whose values on $f_d$ are $Q_Y(d)$. In mixed characteristic use the
length-one correspondents for $X,Y$ and their tensor product.
\item On the split side the normalized pair
$\W(\Pi\times\Pi_Y)/\W(\Pi)^s$ is $\widetilde H_Y(A_H)$ for a
character of $G_s$. Its values on $f_d$ through degree
$\lfloor s/2\rfloor$ equal the arithmetic probes over the given
field.
\end{enumerate}
Then there is a unique pairing of the centered lifts with equal
standard roots, and for this pairing the two pair roots agree.
\end{proposition}
\begin{proof}
Proposition~\ref{w39:walsh} identifies the common $n$th power with
$H(A_H)$. The action on the lifts is simply transitive on its roots,
since $\gcd(n,n-1)=1$. For the lower tests the factors below break one
transfer directly by \cite[Proposition 2.11]{w38:CI}. At the endpoint
of the detector comparison use Corollary~\ref{w39:transport}. It identifies
the two characters on $G_s$, in particular on the reduction of $A_H$.
Restoring the matched standard roots proves the result.
\end{proof}

The hypotheses separate three tasks. One needs the absolute Fourier
identity, the split integral with the full multiplicity polynomial,
and a comparison for the smaller tests. The distinction matters because
the restriction of a character to its high units alone does not
determine the standard root. For the proposed verifications we refer to
the accompanying calculations \cite{w39:Notes}. The split calculation uses
\cite[\S18, especially 18.18(ii)]{w38:R} and the quartic convention
of \cite[(1.1.3)]{w38:Q}. Proposition~\ref{w39:local} does not assert those
hypotheses for every rank.

\clearpage
\section{The rank-eight inverse}\label{w39:decode}\label{route:39:7}

We now specialize to $G_8$ and fix $\zeta_m=\exp(2\pi i/m)$.
All character coordinates in this section are exponents of $\zeta_8$.
In the notation $g_i=1+T^i$, the four cyclic orders for $i=1,3,5,7$
are $8,4,2,2$. A primitive character therefore has coordinates
\begin{equation}\label{w39:coords}
        (p,q,4b,4),\qquad
        p\in\Z/8,\quad q\in 2\Z/8,\quad b\in\{0,1\}.
\end{equation}
There are $64$ possibilities. From the high digits one has
$A_H=1+aT+bT^2+cT^3$, with $a=q/2\bmod 2$ and $c=p\bmod2$.
Indeed $g_6=g_3^2$ and $g_4=g_1^4$.

Use the coordinates $U=\zeta_8^u$, $V=\zeta_8^v$ of the proposed
rank-eight types. The change of variables is
\begin{equation}\label{w39:uv}
            p=4(1+a+b+c)-u,\qquad q=4a-v\pmod 8 .
\end{equation}
This is a bijection between \eqref{w39:coords} and tuples
$(a,b,c,u,v)$ with three bits, $0\le u,v<8$,
$u\equiv c\bmod2$ and $v\equiv2a\bmod4$.
The identification of these coordinates with a local type uses the
principal-unit calculation in \cite[\texttt{S7-upper}, \S5]{w39:Notes}.

\begin{theorem}[Decoding and rejection]\label{w39:inverse}
Let $x,y,z$ be the exponents measured at
\[
                  1+T,\qquad 1+T+T^2,\qquad 1+T+T^3 .
\]
Take least nonnegative residues for operations modulo $8$. Set
\[
                   p=x,\qquad q=x+y,\qquad D=-3p-q-z\pmod8 .
\]
Accept precisely when all inputs lie in $\{0,\ldots,7\}$, $q$ is even
and $4\mid D$. Then $b=D/4$ and the preceding formulas recover the
unique tuple. This set of probes has minimum cardinality.
\end{theorem}
\begin{proof}
The two identities
\[
 (1+T+T^2)g_1=g_3,\qquad
 (1+T+T^3)g_1^3g_3g_5=1\pmod {T^8}
\]
give the displayed inverse. Conversely every accepted input defines a
character by \eqref{w39:coords}. Substituting it into the two products
recovers the input. Apply Theorem~\ref{w39:optimal} with $h=4$.
\end{proof}

\begin{proposition}[Centered exponent]\label{w39:center}
Write $\delta=(c+ab)\bmod 2$. Then
\begin{equation}\label{w39:I8}
              H(A_H)=\zeta_8^{\,I},\qquad
              I=-(a+2b)u-\delta v\pmod8 .
\end{equation}
Under the standard-root identity $\W^8=H(A_H)$ the admissible
$\W=\zeta_{64}^{\,w}$ are exactly the eight lifts $w\equiv I\bmod 8$.
If the reference exponent is the least residue of $I$, the twist
index $j\in\Z/8$ gives $w=I+56j\bmod64$.
\end{proposition}
\begin{proof}
The low-degree coefficients of $g_1^{a+2b}g_3^\delta$ coincide
with $A_H$ through degree three. For completeness, the table gives
the exponents $e_4,e_5,e_6,e_7$ in the remaining factor
$\prod_{i=4}^7 g_i^{e_i}$. Entries are obtained by multiplication
modulo $T^8$.
\begin{center}
\small
\begin{tabular}{ccccccccc}
\toprule
$abc$ & $000$ & $001$ & $010$ & $011$ & $100$ & $101$ & $110$ & $111$\\
\midrule
$e_4e_5e_6e_7$ & $0000$ & $0000$ & $0000$ & $0101$ & $0000$ & $1110$ & $1000$ & $0000$\\
\bottomrule
\end{tabular}
\end{center}
The contribution of the high factor to the
exponent is $4(ce_4+be_5+ae_6+e_7)$. Substituting \eqref{w39:uv}
in $(a+2b)p+\delta q$ and adding this contribution gives
\eqref{w39:I8}. The last assertion follows because multiplication of
$\W$ by $\zeta_8^{7j}$ adds $56j$ to its exponent and $7$ is
invertible modulo $8$.
\end{proof}

In Figure~\ref{w39:fig:accepted-probes} we trace the triple $(0,2,6)$
from the measured residues to the admissible standard roots.
\begin{figure}[htbp]\hypertarget{w39:figure.4}{}
\centering
\begin{tikzpicture}[plate,x=1pt,y=1pt]
  \node[ink] at (42,113) {Probe slice $x=0$};
  \node[ink] at (248,113) {Centered lifts};
  \foreach \i in {0,...,7}{
    \node[below,font=\footnotesize] at (12*\i,-5) {$\i$};
    \node[left,font=\footnotesize] at (-5,12*\i) {$\i$};
    \foreach \k in {0,...,7}{
      \fill[guide!45] (12*\i,12*\k) circle (.9pt);
    }
  }
  \node[ink] at (42,-25) {$y$};
  \node[ink] at (-25,42) {$z$};
  \foreach \yp/\zp in {0/0,2/6,4/4,6/2}
    \fill[ink] (12*\yp,12*\zp) circle (3.1pt);
  \foreach \yp/\zp in {0/4,2/2,4/0,6/6}
    \draw[rust,thick,fill=white] (12*\yp,12*\zp) ++(0,4)
      -- ++(4,-4) -- ++(-4,-4) -- ++(-4,4) -- cycle;
  \draw[sea,thick] (24,72) circle (5.7pt);
  \draw[sea,thick,->] (29,75) -- (37,90) -- (131,90)
    to[out=0,in=140] (190,72);
  \node[sea,anchor=west] at (97,73) {$(y,z)=(2,6)$};
  \fill[ink] (112,35) circle (3.1pt);
  \draw[rust,thick,fill=white] (112,21) -- ++(4,-4)
    -- ++(-4,-4) -- ++(-4,4) -- cycle;
  \node[anchor=west] at (121,35) {$b=0$};
  \node[anchor=west] at (121,17) {$b=1$};
  \begin{scope}[shift={(248,41)}]
    \foreach \theta/\w in {0/0,45/8,90/16,135/24,180/32,225/40,270/48,315/56}{
      \draw[->,sea,thick] (\theta:42pt)
        arc[start angle=\theta,end angle=\theta-39,radius=42pt];
      \fill[sea] (\theta:42pt) circle (2.5pt);
      \node at (\theta:55pt) {$\w$};
    }
    \node[ink] at (0,7) {$I=0$};
    \node[ink] at (0,-8) {$w\bmod 64$};
  \end{scope}
\end{tikzpicture}
\caption{Eight of the $64$ pairs $(y,z)$ pass the two congruences at
$x=0$. The circled pair gives $w\equiv0\bmod8$ under the standard-root
identity. Increasing the twist index by one adds $56$ modulo $64$,
one clockwise step.}\label{w39:fig:accepted-probes}
\end{figure}
\begin{corollary}[Side information]\label{w39:side}
Even when $H(A_H)$ is supplied, the lower bound in
Theorem~\ref{w39:optimal} remains $h-1$. Under the centered-lift
hypothesis of Proposition~\ref{w39:local}, supplying the standard root
itself gives the same worst-case bound.
\end{corollary}
\begin{proof}
Take all primitive characters with values in $\{1,-1\}$. There are
$2^{h-1}$ of them by the cyclic decomposition. For odd $i$ in the
definition of $A_H$, the unit $g_{2h-1-i}$ is a square. Thus $a_i=0$
and $A_H$ is itself a square over $\F_2$. In particular $H(A_H)=1$
throughout this set. If centered lifts are available, choose the lift
with standard root one in every family. Each new probe still has at
most two answers. In rank eight the eight tuples with $a=c=0$,
$b\in\{0,1\}$ and $u,v\in\{0,4\}$ realize this obstruction.
\end{proof}

\begin{example}
The measured triple $(0,2,6)$ gives $p=0$, $q=2$ and $D=0$.
It selects $(a,b,c,u,v)=(1,0,0,0,2)$ and $I=0$.
The centered exponents are $0,8,\ldots,56$. A reported exponent
$1$ is incompatible with these probes.
\end{example}

\section{The next conductor}\label{w39:scope}

\subsection{The distinction at Swan eight}
At rank eight and Swan seven, $7s\ne 8w$ for tests of rank
$1\le s\le4$. At Swan eight a test of level one can cancel the
leading digit. The previous unequal-level argument no longer applies.
The following elementary observation explains the first part of the
next calculation.

\begin{proposition}\label{w39:twist}
Suppose a pair comparison is available for a family $Z$ against
every test of rank at most four, with no bound on its conductor.
Assume the smaller assignments commute with character twists.
Then the same comparison holds for $Z\xi$ and
$\Pi_Z\otimes(\xi\circ\det)$ for every character $\xi$.
\end{proposition}
\begin{proof}
Move $\xi$ to the test in the tensor product and use the same
twist identity for the Rankin--Selberg factors. The determinant and
central character both acquire the factor $\xi^{\dim Z}$.
\end{proof}

Over the binary field there is a unique break-one character trivial
on the chosen prime. For a rank-eight entry of level below one the
twist raises the Swan conductor to eight. The arithmetic inventory
in \cite[\texttt{S8-orbits}]{w39:Notes} splits the other entries according
to the Frobenius orbit length $f$ of the leading digit $d$.
In that description the residual representation $Z$ in
$\Ind_{F_f/F}(\xi_d Z)$ has rank $8/f$ and level below one. Here $F_i/F$
denotes the unramified extension of degree $i$.

\begin{table}[ht]
\centering
\caption{Rank eight, Swan eight. Counts are by unramified twist.
The last two columns partition the non-scalar rows.}\label{w39:counts}
\begin{tabular}{crrrr}
\toprule
$f$ & Digit orbits & Families & Tame residual & Wild residual\\
\midrule
1 & 1 & 291 & \multicolumn{2}{c}{scalar twists}\\
2 & 1 & 348 & 60 & 288\\
4 & 3 & 1,035 & 360 & 675\\
8 & 30 & 7,650 & 7,650 & 0\\
\midrule
All & 35 & 9,324 & 8,070 & 963\\
\bottomrule
\end{tabular}
\end{table}

For example the $f=4$ tame count is
$3((16^2-1)-(16-1))/2=360$, by counting regular characters over
the quadratic unramified extension. For $f=2$ the corresponding
count is $(4^4-4^2)/4=60$. For $f=8$ each orbit admits all $255$
residue characters. The other counts use the earlier arithmetic
enumeration. They give no pair comparison on their own.

\subsection{Hypotheses for the rank-eight comparison}\label{w39:dependencies}
For the combined statement we use the following inputs throughout.
The references to our accompanying calculations identify specific
hypotheses of the comparison.
\begin{enumerate}
\item We use the arithmetic classification and counts in
\cite[\texttt{S8-orbits}]{w39:Notes}. For the scalar row we assume the
rank-eight comparisons through Swan seven, with matching centers
and unrestricted test conductors, assembled in
\cite[\texttt{S7q-assembly}, \S5]{w39:Notes}.
\item We fix compatible smaller assignments over the fields used in
the proofs. We require the comparisons through rank four specified
in Section~\ref{w39:norminputs}, including duality, twists, levels,
leading classes and centers. The precise ordered pairs are important
at a coincident digit.
\item For the tame residuals we use the outer ranges, level-one
calculation and determinant-adjusted replacement of
\cite[\texttt{S8-outer}, \texttt{S8-equal}, \texttt{S8-replacement}]{w39:Supplement}.
We use the type, projector, integral and conductor formulas listed
in Sections~\ref{w39:norminputs}, \ref{w39:wildsection} and \ref{w39:quarticres},
and the Fourier, transfer and interior class calculations specified
there and in \cite{w39:Supplement,w39:QuarticNotes}.
\end{enumerate}
In particular we use parts of the arguments of \cite[\S\S18, 21]{w38:R}
with the lower-rank comparisons identified at each step. We do not
apply its rank-bounded conclusions in degree eight.

\subsection{A useful reduction in the degree-two case}
Here is the arithmetic part of the reduction used in the supplement.
Let $K=F_2$ in the unramified-extension notation above,
$E=F_8$ and $T=\Ind_{E/K}\tau$ for a tame line $\tau$.
Set $\delta=\det T$, $X=\Ind_{K/F}(\xi_d T)$,
$U=\Ind_{K/F}\xi_d$ and $U'=\Ind_{K/F}(\xi_d\delta)$.
For a test $Y$ suppose $\xi_d\operatorname{Res}_{K}Y$ has no
wild inertia invariants. Then
\begin{equation}\label{w39:replace}
  \W(X\otimes Y)=\W(U\otimes Y)^3\W(U'\otimes Y).
\end{equation}
Indeed $T-3\id-\delta$ is a tame virtual representation with
dimension zero and determinant one. On each positive-break summand
of $\xi_d\operatorname{Res}_{K}Y$, strict twisting
\cite[4.6]{w38:DH} gives quotient one. Induction in dimension zero proves
\eqref{w39:replace}. In particular the determinant correction cannot be
dropped on the strength of the dimension count alone.

The companion arguments \cite{w39:Supplement} use the split replacement
of \cite[Lemma 18.17 and Proposition 18.19]{w38:R} and treat the
common wild orbit separately. For $f=2$ the new factors have rank
two, bringing the largest crossing down to $(4,2)$. For $f=4$ the
same replacement can still require $(4,4)$. This is one precise
boundary of the argument. A general prime-power system over all
required fields, as in \cite[Theorem B]{w38:R}, remains a separate
problem.

\section{A boundary calculation for character tests}\label{w39:boundary}

The strict twisting inequality for a representation of level one
against a line of break $m$ requires $m>2$. At equality the following
calculation gives the extra phase explicitly. Here $F$ is any binary
local field, $t$ is its prime and $\psi$ has conductor ideal $\p_F$.

\begin{theorem}\label{w39:gauss}
Let $E/F$ be unramified of degree eight. Take a unitary tame line
$\tau$ of $E^\times$ and let $\xi_d$ be the break-one line trivial
on $t$ and on residue roots, with value
$\psi_E([d]z)$ at $1+tz$, for $d\in k_E^\times$ and
$\psi_E=\psi\circ\Tr_{E/F}$. Suppose $X=\Ind_{E/F}(\xi_d\tau)$
is irreducible. Let $D$ be the matrix of multiplication by $d$ on $k_E$.
Suppose a unitary supercuspidal $\Pi$ of $\GL_8(F)$ has central
character $\omega=\det X$ and a unit vector transforming under
$I+tZ$ by $(-1)^{\operatorname{tr}(D\bar Z)}$ for integral $Z$.
For every unitary character $\eta$ of break two,
\begin{equation}\label{w39:boundaryformula}
 \W(X\otimes\eta)=\W(\Pi\otimes(\eta\circ\det))
                =\omega(t)^2\W(\eta)^8 Q(D)^{-1},
\end{equation}
where, for any integral lift $\widetilde Z$ of a residue matrix $Z$,
\[
 Q(Z)=\psi(t^{-1}\operatorname{tr}\widetilde Z)
                  \eta(\det(I+t\widetilde Z))^{-1}.
\]
\end{theorem}
\begin{proof}
The binary residue field gives $\eta(1+t^2z)=\psi(z)$ for integral
$z$. Changing the lift by $tB$ therefore changes the two factors
in the quotient by the same sign. Expanding the product
$(I+t\widetilde D)(I+t\widetilde Z)$ modulo $t^3$ gives
\[
 Q(D+Z)=Q(D)Q(Z)(-1)^{\operatorname{tr}(DZ)} .
\]
Translation in the sum replaces the sign twist by the factor
$Q(D)^{-1}$. Write $q$ for the same function in size one.
Each off-diagonal matrix unit has weight one. Distinct coordinates
are orthogonal for the trace pairing unless transposed. Each pair
of transposed off-diagonal units contributes $1+1+1-1=2$, whence
\begin{equation}\label{w39:gaussprod}
       \sum_Z Q(Z)=2^{28}\left(\sum_{x\in\F_2}q(x)\right)^8 .
\end{equation}
Here $q(0)=1$ and $q(1)^2=-1$.

On $k_E$ the corresponding weight is
$Q_E(z)=\psi_E(t^{-1}\tilde z)\eta(\norm{E/F}(1+t\tilde z))^{-1}$.
Its polar form is the residue trace sign. The regular representation
gives $Q_E(d)=Q(D)$. In the Tate sum over $E$ with argument $t^{-2}$,
averaging on $U_E^2$ selects residue one. Relative to the line
$\eta_E=\eta\circ\norm{E/F}$ the further twist by $\xi_d\tau$
contributes the polar sign on the remaining increments and
$\tau(t)^2$ outside. The sums are nonzero, so the ratio is
$\tau(t)^2/Q_E(d)$. The induction constants cancel. The induction of
$\eta_E$ is a sum of eight unramified translates of $\eta$, with product
of the translating characters quadratic and shift exponent two.
Its root is $\W(\eta)^8$. Since $\omega(t)=-\tau(t)$, this proves
the arithmetic equality.

On the split side put $\pi=\Pi\otimes(\eta\circ\det)$ and take the
coefficient $c$ of the indicated vector in $\pi$. We use the
Godement--Jacquet functional equation \cite[Ch.~I]{w39:GJ}
\[
 Z(\widehat\Phi,\check c,1-s)=\gamma(s,\pi,\psi)Z(\Phi,c,s),
 \qquad \check c(g)=c(g^{-1}),
\]
with kernel $\psi(\operatorname{tr}(XY))$, self-dual additive
measure and weight $\abs{\det g}^{s+7/2}$ in $Z(\Phi,c,s)$.
Both standard Euler factors are one since $\pi$ is supercuspidal
of rank eight. For the epipelagic convention compare \cite[\S2.2]{w38:BH}.
Use the test function supported on $I+t^2 M_8(\Ocal_F)$ with value
$\psi(-\operatorname{tr}B)$ at $I+t^2B$. The direct integral is
positive by cancellation of the determinant twist. Trace duality gives
Fourier support $t^{-2}(I+tM_8(\Ocal_F))$, with phase
$\psi(\operatorname{tr}Y)$ at $Y=t^{-2}(I+t\widetilde Z)$.
The inverse coefficient there contributes
\[
 \omega(t)^2\eta(t)^{16}(-1)^{\operatorname{tr}(DZ)}
                   \eta(\det(I+t\widetilde Z))^{-1}.
\]
All absolute values of determinants on the support are equal.
The dual integral therefore has the phase of
\[
 \omega(t)^2\eta(t)^{16}\psi(8t^{-2}) Q(D)^{-1}
                           2^{28}\left(\sum_x q(x)\right)^8
\]
by \eqref{w39:gaussprod}. The Tate sum for $\eta$ has the phase of
$\eta(t)^2\psi(t^{-2})\sum_x q(x)$. This proves \eqref{w39:boundaryformula}.
\end{proof}

In particular, write $\det(I+TD)=1+aT+bT^2+\cdots$. Then
$Q(D)=q(a)(-1)^b$. Indeed, expansion modulo $t^3$ gives the linear
term $t\operatorname{tr}\widetilde D$ and the quadratic term
$t^2 b$ modulo $t^3$. The linear part gives $q(a)$ by independence
of the lift, and the second term gives the sign. This retains all
multiplicities when $d$ lies in a proper subfield. In particular the same
calculation applies to each tame residual column of Table~\ref{w39:counts}
once the indicated type and center have been realized. The test here
has rank one. An arbitrary higher-rank test of slope two requires
additional arguments.

\section{The full degree-eight orbit}\label{w39:octic}

We now address the interval $1<y\le2$ left by strict twisting.
The first example is a rank-two test of Swan three. Its normalized
answer depends only on three coefficients of the orbit polynomial.
For test rank at most four the same mechanism requires at most five
coefficients. The last coefficient matters at slope $5/4$.

Here and in the next sections let $F$ have residue field $\F_2$, let
$F_j/F$ be unramified of degree $j$, and use trace pullbacks of the
additive character of conductor ideal $\p_F$. Use unitary lifts for
all phase computations. For any field $K$ in this tower, write $k$
for its residue field,
$\epsilon_k(z)=(-1)^{\Tr_{k/\F_2}z}$, and $[z]$ for a multiplicative
lift, with $[0]=0$. Write $\xi_z$ for the line trivial on the prime
and on residue roots with $\xi_z(1+tu)=\epsilon_k(z\bar u)$.
In particular $\xi_0=1$. Write
\[
  J(k)=(1+Tk[T])\bmod T^6,\qquad
  P_{d,j}(T)=\prod_{i=0}^{j-1}(1+d^{2^i}T).
\]
Norm on these groups is the product over residue conjugates, including
multiplicity. In this part $d$ is a digit, so that the linear factor
uses $d$ itself rather than its reciprocal in Section~\ref{w39:detect}.

\subsection{The comparison being made}
Let $d$ have exact degree eight over $\F_2$, let $E=F_8$ and put
\[
             X=\Ind_{E/F}(\xi_d\tau)
\]
for a tame line $\tau$. The eight conjugate digits are distinct.
On the split side take the compact induction from
$E^\times(1+tM_8(\Ocal_F))$ in the regular representation of $E$.
Use the character $\xi_d\tau$ on $E^\times$ multiplied by the
unramified sign, and use
\[
      1+tZ\longmapsto\psi_F(\operatorname{tr}([d]Z))
\]
on the first congruence subgroup. The two prescriptions agree on
their intersection. Denote this supercuspidal by $\Pi_X$. This is
the multiplicity-one unramified minimal type of index one
\cite[\S\S16--17]{w38:R}. Its center is $\omega=\det X$ by the
determinant of unramified induction, in particular $\omega(t)=-\tau(t)$.

For an irreducible test $Y$ of rank $m\le4$, Swan $w$ and level
$y=w/m$, write $\Pi_Y$ for its smaller partner. Put
\[
  R_K(z)=\frac{\W_K(Y|_{W_K}\otimes\xi_z)}{\W_K(Y|_{W_K})}.
\]
We retain the same smaller assignment over each field. Restriction
on the arithmetic side may be reducible, in which case we use the
product of the comparisons for its constituents.

\subsection{Inputs used in this part}\label{w39:norminputs}
The proof uses the following local results. We specify the inputs
because their degree bounds are important here.
\begin{enumerate}
\item In ranks one through four we use preservation of determinants,
levels and standard factors, character twists, and the comparisons
against tests of rank two. For ranks two and three against two these
are \cite[Theorem 25.2.21, p.~1415]{w38:Q}, with the dual in the
second position removed by duality. For four against two use
\cite[Theorem I.1, pp.~5--6]{w38:Q}. These are results of the
cited preprint over the fields in question. The degree-two regular
line detector has its index-one type with the specified digit and
the unramified sign, as in the unramified line prescription of
\cite[\S\S13, 17 and 21]{w38:R}. For agreement in the supplied
degree one can use \cite[Theorem 22.1]{w38:R} with $p=2$ and $k=1$ in
that paper's notation, using the center and ordered-pair comparisons
of its construction through degree two. We give a character-test
verification below as well.
\item We use the two Jacquet evaluations, the scalar-cut projectors and
the translation on the initial type space in
\cite[(7.4), (7.9), (7.12)--(7.13), and the proof of Proposition
18.18, pp.~125--130]{w38:R}. For multiplicity greater than one the
companion is that of the full polynomial power. We use the local
integral calculation for disjoint initial relations, with its
strict character, weak group and conductor formula. The proof below
compares the two evaluations directly when the first class changes.
\end{enumerate}
No identification of $\Pi_X$ by a correspondence in rank eight,
and no base change of $\Pi_Y$ as a type, enters these inputs.

\begin{theorem}[Upper comparison for a full digit]\label{w39:fullorbit}
Under the local inputs of Section~\ref{w39:norminputs}, let $1<y\le2$.
For each test $Y$ there is a character $H_F$ of $J(\F_2)$, independent
of $d$ and $\tau$, such that with $P=P_{d,8}$ we have
\begin{equation}\label{w39:mainnorm}
 \frac{\W_F(X\otimes Y)}{\W_F(Y)^8}
 =\omega(t)^w H_F(P)
 =\frac{\W_F(\Pi_X\times\Pi_Y)}{\W_F(\Pi_Y)^8}.
\end{equation}
It is determined by three values. For $\alpha\in\F_4\setminus\F_2$
these are
\begin{align}
 H_F(1+T)&=R_F(1),&
 H_F(1+T+T^2)&=R_{F_2}(\alpha),\notag\\
 H_F(1+T^5)&=(-1)^{\id_{(m,w)=(4,5)}}.&&\label{w39:threenorm}
\end{align}
The pair Euler factors are one and the pair Swan conductor is $8w$.
\end{theorem}

\begin{corollary}[The quadratic of Swan three]\label{w39:quadratic}
Let $m=2,\ w=3$ and $P=P_{d,8}$. Write $q=R_F(1)$,
$(\det Y)(1+t)=(-1)^e$, and
$P\equiv1+aT+bT^2+cT^3\bmod T^4$. Then $q^2=(-1)^e$ and the
common normalized value in \eqref{w39:mainnorm} is
\begin{equation}\label{w39:threeformula}
                     \omega(t)^3 q^a(-1)^{eb+ab+c}.
\end{equation}
Equivalently $ab+c=\Tr_{k_E/\F_2}(d^3+d)$ by Newton's identities.
\end{corollary}

We prove the split calculation first, including the coefficient
that gives Corollary~\ref{w39:quadratic}. Then we descend through a
tower of residue fields. This separates the local integral from the
problem of recovering an entire character from smaller comparisons.

\section{The split character at the upper cut}\label{w39:uppercut}

Work over $K$ with residue field $k$, writing $\psi$ for its additive
character. Start with one irreducible constituent of the test, of
dimension $m$ and level $y$, retaining the notation $w=my$. Let $S$
be its ordinary simple parameter with all copies included and let
$\theta$ be the action of simultaneous field principal units. In a
polynomial evaluation on the field we use the diagonal copies. In a
determinant or trace we use the full dimension. Choose a coefficient
of valuation $-y$, retaining any leading scalar. For a nonminimal
scalar leading term at $y=2$, write $S=S_0+c$ after removing a line
linearized by $c$ on $U^2$. The residual coefficient $S_0$ has
smaller level. Adding back the scalar preserves the parameter field
and commutators. At shifts greater than one the determinant twist
adds $\psi(c\operatorname{tr}V)$, since the higher minors have shift
greater than two. At smaller shifts we use the full determinant twist
in $\theta$, in accordance with the change of approximation in
\cite[(6.9) and pp.~37--38]{w38:R}. Put
\begin{equation}\label{w39:zetadef}
 Z=(tS)^{-1},\qquad g(X)=\det(1+XZ)=1+\sum_{i=1}^m g_i X^i,\qquad
 \gamma_i=\overline{g_i/t}.
\end{equation}
Write $\gamma_i=0$ for $i>m$. The shift of $Z$ is $y-1$, so
$v(g_i)\ge\lceil i(y-1)\rceil$. For $v=\det S$ define $\rho$ by
\[
           v=t^{-w}[\overline{t^wv}](1+t u),\qquad \rho=\bar u .
\]
For a polynomial $P=1+\sum a_jT^j$ over $k$, put
$\sum p_j(P)T^j=TP'(T)/P(T)$. The $p_j$ add on products and
$p_j(1+xT)=x^j$ in characteristic two.

\begin{lemma}\label{w39:splitlaw}
For a lift $\widetilde P$ with constant coefficient one, the expression
\begin{equation}\label{w39:hdef}
 H_K(P)=
 \frac{\psi(m\widetilde a_1/t)}{\theta(\widetilde P(Z))}
 \epsilon_k\!\left(\rho a_1+\sum_{i=1}^m\gamma_i p_{i+1}(P)\right)
\end{equation}
defines a character of $J(k)$. It factors through reduction modulo
$T^{h+1}$, where $h=\lfloor y/(y-1)\rfloor$.
\end{lemma}
\begin{proof}
On the integral series before reduction, each factor is multiplicative
because the first coefficient adds, the logarithmic derivative adds,
and $Z$ has positive shift. If two lifts differ, their quotient is
$1+t\sum_{j\ge1}b_jT^j$. Upon evaluation the shifts are
$1+j(y-1)\ge y$, strictly greater for $j>1$. The strict character
therefore contributes exactly $\psi(\operatorname{tr}(Stb_1Z))
=\psi(mb_1)$. This cancels the first coefficient term. A series starting
at degree $h+1$ has increment of shift greater than $y$, and
$\gamma_i=0$ for $i\ge h$ since $i(y-1)>1$ there. Finally
$h\le5$ follows from $m\le4$ and $w\ge m+1$.
\end{proof}

\begin{lemma}[High digits]\label{w39:topdigit}
For $2\le j\le h$ with $j(y-1)>y/2$,
\[
                  H_K(1+xT^j)=\epsilon_k(x\gamma_{j-1}).
\]
In particular the fifth digit is trivial except when $(m,w)=(4,5)$.
In that case its coefficient is $\overline{(t^5\det S)^{-1}}\ne0$.
\end{lemma}
\begin{proof}
For the indicated $j$ there is no multiple $2j\le h$, so the
logarithmic derivative contributes $j x\gamma_{j-1}$.
The strict evaluation uses
$\operatorname{tr}(SZ^j)=t^{-1}\operatorname{tr}(Z^{j-1})$.
Every positive $g_i$ is in $(t)$. Newton's identities modulo $t^2$
therefore leave only $(j-1)g_{j-1}$ up to sign in this last power
sum. The two signs have combined coefficient $j+(j-1)=1$ in $k$.
The remaining assertions follow from $5(w-m)\le w$ and $m\le4$,
which force $(m,w)=(4,5)$, and $g_4=t^{-4}(\det S)^{-1}$ in rank four.
\end{proof}
\raggedbottom
\subsection{Comparing the two Jacquet evaluations}
Let $K'/K$ be unramified of degree $r$, with $d$ regular of degree $r$.
Let $A=[d]/t$ act in the regular representation. Use the one-copy
type $\Pi_{d,\tau}$ associated to $\xi_d\tau$ with prime multiplier
$(-1)^{r-1}$, in the same convention as Section~\ref{w39:octic}. For
$r=1$ this means the line itself. Write
$P=\prod_\sigma(1+d^\sigma T)$ over the residue field of $K$.

\begin{proposition}\label{w39:spformula}
For the constituent in Lemma~\ref{w39:splitlaw} with split partner $\Pi$,
\begin{equation}\label{w39:spliteq}
 \frac{\W_K(\Pi_{d,\tau}\times\Pi)}{\W_K(\Pi)^r}
              =(-1)^{(r-1)w}\tau(v)^{-1}H_K(P),
\end{equation}
where $v$ is viewed in $(K')^\times$.
\end{proposition}
\begin{proof}
We use the second slot dualized in the integral. Thus its companion $D$
has the full polynomial of $-S$. In the first slot compare $A$ to the
nilpotent companion $N$ of $X^r$ for a depth-zero row of trivial center.
The reference gives $\W_K(\Pi)^r$ by the scalar-class replacement
calculation of \cite[Propositions 18.18--18.19]{w38:R}. One may take
a regular residue character of order $(|k|^r-1)/(|k|-1)$ and center
its lift. For $r=1$ take the trivial line. Choose the same second
initial vector with nonzero Whittaker value for both evaluations.
The two forward translations act by nonzero scalars on the respective
first rows, as checked below. This is the nonvanishing required
in \cite[(7.9)]{w38:R}.

At the scalar cut $y$ the first graded relations are $X^r$ and the
second has nonzero constant coefficient. The two calculations have the
same rectangular lattices, volumes, conductor powers and exterior
central sign. In numbered powers frames use weights $-iy$ starting at
zero. If $P_A(X)=X^r+\sum_{j=1}^r c_jX^{r-j}$, the difference
$\Delta=A-N$ is supported on the last column, with shifts at least
\begin{equation}\label{w39:lastshift}
             (j-1)y+v(c_j)\ge(j-1)y-j\ge-1 .
\end{equation}
We keep the contribution of this column, since the weak bound alone
need not make it invisible.

\smallskip\noindent
\emph{The graph.}
Normalize the two first Whittaker rows at the identity.
At the terminal weak group their evaluations satisfy
\begin{equation}\label{w39:weakcomp}
      f_A(1+V)=\psi(\operatorname{tr}(\Delta V)) f_N(1+V),
      \qquad \operatorname{shift}(V)\ge y/2 .
\end{equation}
Indeed use elimination from the last pivot to write $1+V=u(1+V_-)$
with $u$ upper unitriangular and $V_-$ lower triangular. Positive
shifts give unit pivots and preserve the weak bound during elimination.
At distance $i\ge0$ below the diagonal the valuation is at least
$(i+1/2)y$. Consequently this lower factor remains weak as the cut
decreases to one and is strict at one. Apply the projector identity
\cite[(7.4)]{w38:R} along this interval. The reference has already
been transported up to one. The first strict evaluations differ by
$\psi(\operatorname{tr}(\Delta V_-))$, and the upper factor gives
the same Whittaker multiplier on both sides. The last row of $u$ is
the last row of the identity, so the two traces with $V_-$ and $V$
agree. Equivalently, products of two weak increments against $\Delta$
have shift at least $y-1>0$.

In the reverse integral the map $L'$ sends the numbered basis to powers
of $D$ on the second cyclic vector, independently of the first
polynomial. For rectangular variable $x$ the change of graph phase in
\cite[(7.13)]{w38:R} is
$\psi(-\operatorname{tr}(L'\Delta x))$. It cancels
\eqref{w39:weakcomp} at $V=xL'$ by cyclicity of trace. This is a pointwise
calculation and also holds at zeros of either row.

Figure~\ref{w39:fig:trace} records both trace arguments on one
cycle. Write $V_1$ and $V_2$ for the first and second spaces.
\begin{figure}[htbp]\hypertarget{w39:figure.5}{}
\centering
\begin{tikzpicture}[plate,x=1pt,y=1pt]
\node[draw=ink,circle,fill=ink!6,minimum size=24pt] (a) at (0,0) {$V_1$};
\node[draw=sea,circle,fill=sea!6,minimum size=24pt] (b) at (50,-76) {$V_2$};
\node[draw=ink,circle,fill=ink!6,minimum size=24pt] (c) at (100,0) {$V_1$};
\draw[ink,->] (a)--(b) node[midway,below left] {$L'$};
\draw[ink,->] (b)--(c) node[midway,below right] {$x$};
\draw[rust,->] (c)--(a) node[midway,above] {$\Delta$};
\draw[guide!40] (136,14)--(136,-85);
\node[anchor=west,text=ink] at (151,5) {Row at $V=xL'$};
\node[anchor=west] at (151,-16) {$\psi\bigl(+\operatorname{tr}_{V_1}(\Delta xL')\bigr)$};
\draw[guide!45] (151,-34)--(282,-34);
\node[anchor=west,text=sea] at (151,-51) {Change of graph phase};
\node[anchor=west] at (151,-72) {$\psi\bigl(-\operatorname{tr}_{V_2}(L'\Delta x)\bigr)$};
\end{tikzpicture}
\caption{Start at the top left for the row and at the bottom for the graph.
The traces agree by cyclicity even for rectangular $x$ and $L'$.
The opposite signs make the product of the two phases one.}\label{w39:fig:trace}
\end{figure}

\smallskip\noindent
\emph{The forward translation.}
In \cite[(7.12)]{w38:R} the first row evaluates the inverse of
$P_D(A)=v\,g([d])$. Its scalar part contributes
$(-1)^{(r-1)w}\tau(v)^{-1}\xi_d(v)^{-1}$ by the central character.
After removing $v$, the translation commutes with the companion and
preserves the strict projectors. At the initial cut one its increment
has positive integral shift by \eqref{w39:zetadef}. At each cut up to $y$
it remains a unit in the weighted order, since at $y$ its symbol is a
unit in the nilpotent first graded algebra. Its action can therefore
be read at the initial cut. The corresponding reference action is
trivial, as is seen by starting at a sufficiently small positive cut.
For the actual first row the two remaining wild factors give
\[
 \xi_d(v)^{-1}\xi_d(g([d]))^{-1}
       =\epsilon_k\!\left(\rho a_1+\sum_i\gamma_i p_{i+1}(P)\right).
\]
Indeed use the residue trace of $d$ times the first principal digit
of each argument. The tame factor of $g([d])$ is one.

\smallskip\noindent
\emph{The reverse translation.}
Relative to $D^r$ the translation is
\[
              C=P_A(D)D^{-r}.
\]
It is a polynomial in $D$ with $C-1$ of shift at least $y-1>0$.
It may lie outside the strict group. To move it past a weak factor
$1+V$, observe that $CVC^{-1}-V$ has shift at least $y/2+y-1$.
The commutator is strict, and its trace character is trivial.
In fact $\operatorname{tr}(D(CVC^{-1}-V))=0$ by commutation,
and the higher terms before pairing with $D$ have shift at least
$y+(y-1)>y$. The same reasoning applies to $C^{-1}$.
Thus the calculation retains the entire weak factor unchanged.

By the translation and propagation calculation of
\cite[Proposition 18.18(ii), Steps 3--4]{w38:R} the two polynomial
translations preserve the initial space and commute with the intervening
projectors. Their quotient acts there through its evaluation as a
simultaneous field principal unit. The evaluation on the ordinary
parameter is
\[
       \prod_\sigma\left(1+[d^\sigma](tS)^{-1}\right)
                         =\widetilde P(Z).
\]
For repeated parameters the polynomial power is used before this
diagonal evaluation. For a scalar parameter $\beta$ one can first
remove the scalar twist. The change from powers of $X-\beta$ to
powers of $X$ is upper unitriangular and preserves the weights at
$y$. Restoring the twist adds the scalar trace character on strict
increments, since terms of order two have shift greater than $y$.
On the translation its determinant is the product of the diagonal
values, since the remaining triangular part has determinant one.
This recovers the same evaluation in the scalar case.

The reverse contribution is $\theta(\widetilde P(Z))^{-1}$.
Here the inverse in the reverse integral, division by that integral
and the dual in the second slot account for the sign of the exponent.
The remaining monic-frame quotient is
$\psi(-m c_1)=\psi(m\widetilde a_1/t)$. Together with the forward
terms this gives precisely \eqref{w39:spliteq}.
\end{proof}

\begin{remark}\label{w39:splitconvention}
This comparison uses the integral for each of two disjoint pairs.
It does not apply a same-class invariance assertion to the two
different first rows. In particular the step involving
\eqref{w39:weakcomp} would be lost by simply replacing the first
polynomial by a nilpotent one at the outset.
\end{remark}

\subsection{Checking the regular quadratic detector}
Here we verify the detector used for calibration, independently of
any comparison in the target degree. Let $K'/K$ be unramified
quadratic, $d\in k'\setminus k$ and take the one-copy type with
prime value $-1$ and tame residue character trivial. Its determinant
condition is the formula of Section~\ref{w39:octic} with degree two.
It suffices by local converse in rank two to check its twists by
all lines $\eta$ on $K$.

For $\eta$ of break at most one (including tame lines), multiplication
replaces $\xi_d$ by $\lambda=\xi_d(\eta\circ\norm{K'/K})$.
The new digit $d+b$, with $b\in k$, is still regular. The split
character changes in exactly this way on $K'^\times$ and on the
first congruence subgroup, by linearizing the determinant there.
Take $B=[d+b]/t$. The strict test function on that subgroup has
Fourier support $B+M_2(\Ocal_K)=B(1+tM_2(\Ocal_K))$. Cancellation
in the inverse coefficient leaves $-\psi_{K'}(B)\lambda(B)^{-1}$.
This is also the Tate value with unramified induction sign $-1$.

At break two write $\eta(1+t^2z)=\psi([c]z)$ with $c\in k^\times$.
Use the proof of Theorem~\ref{w39:gauss} in dimension two with argument
$[c]t^{-2}$. The weight has additive term
$\psi([c]t^{-1}\operatorname{tr}\widetilde Z)$ and polarization
$\epsilon_k(c\operatorname{tr}(DZ))$. Thus the completing shift is
multiplication by $d/c$. Each transposed pair now contributes $|k|$
by additive orthogonality. The line sum on the diagonal selects
residue one with this choice of argument. The exterior factors
of the digit character at $[c]$ and $t^2$ are one. The regular
representation identifies the shifted weight on the two sides,
and the unramified shift exponent is two.

Finally suppose $\eta$ has break $a\ge3$. Choose a linearizer $C$ of
valuation $-a$ on $U^{a-1}$, possible since $2(a-1)\ge a+1$.
In the Tate sum over $K'$ with argument $C$, averaging on $U^{a-1}$
selects $1\bmod U^2$. Hence the twist by $\xi_d$ changes the sum only
by the exterior factor $\xi_d(C)^{-1}$. Induction of the untwisted
norm line gives $(-1)^a\W_K(\eta)^2$.
On the split side the proof of Proposition~\ref{w39:spformula} applies
unchanged at $y=a>2$ with $m=1$ and $S=C$. Indeed its shift
estimates use only $y>1$. Here $\gamma_1=0$ and the evaluation at
$(tC)^{-1}$ is strict, canceling the monic phase. The same exterior
factor and sign remain. These calculations also give the same
conductors by the indicated levels. This verifies the regular
quadratic detector against every line.

\subsection{The quadratic calculation}
In rank two at Swan three, $\gamma_2=1$ over $\F_2$ and
$\gamma_1=\overline{t\operatorname{tr}S}$, since the unit
$t^3\det S$ has residue one. Evaluation of the strict character at
the scalar $1+t$ identifies $\gamma_1=e$ by the matched center.
Lemma~\ref{w39:topdigit} applies at $j=2,3$. Thus $H_F(1+T^2)=(-1)^e$
and $H_F(1+T^3)=-1$. In $J(\F_2)$ reduced modulo $T^4$ one has
\[
       1+aT+bT^2+cT^3=(1+T)^{a+2b}(1+T^3)^{c+ab\bmod2}.
\]
By the line comparison $H_F(1+T)=q$, and the square of this
value is $(-1)^e$. This gives \eqref{w39:threeformula} on the split
side. The next argument gives the same value arithmetically and
works for every rank in Theorem~\ref{w39:fullorbit}.
\clearpage
\section{Descent through a tower of constants}\label{w39:towerfinal}\label{route:39:12}

For each unramified $K/F$ take $H_K$ to be the product of the
characters \eqref{w39:hdef} for the constituents of $Y|_{W_K}$. All
constituents have the original positive level $y$. We do not assume
that any of the chosen parameters $S$ over two fields are lifts of
each other.

\begin{lemma}[Linear and quadratic calibration]\label{w39:calibrate}
For all $z\in k$, $R_K(z)=H_K(1+zT)$. For an unramified quadratic
extension $M/K$ and every $z\in k_M$,
\begin{equation}\label{w39:qcal}
       R_M(z)=H_K\big(\norm{k_M/k}(1+zT)\big).
\end{equation}
\end{lemma}
\begin{proof}
For $z\ne0$ the linear assertion is Proposition~\ref{w39:spformula}
with $r=1$ and the smaller character comparison. For $z=0$ both
values are one. For the quadratic assertion first take $z\notin k$.
Induction of the virtual line $\xi_z-\id$ after tensoring with the
test identifies $R_M(z)$ with
\[
 \frac{\W_K(Y_K\otimes\Ind_{M/K}\xi_z)}
      {\W_K(Y_K\otimes\Ind_{M/K}\id)},\qquad Y_K=Y|_{W_K}.
\]
The denominator is $(-1)^w\W_K(Y_K)^2$ because the unramified
shift exponent is the Swan conductor for our additive character.
The numerator uses exactly the rank-two detector of
Section~\ref{w39:norminputs}. Proposition~\ref{w39:spformula} supplies the same
sign, so it cancels. If $z\in k$, the line is a norm pullback and
the same induction gives $R_M(z)=R_K(z)^2$. This agrees with the
norm of the repeated linear factor. The proof is multiplicative
when restriction splits the test.
\end{proof}

\begin{lemma}[Generation after enlarging constants]\label{w39:large}
If $|k|>16$, the polynomials $1+xT$ for $x\in k$ generate $J(k)$.
\end{lemma}
\begin{proof}
The additive homomorphism $(p_1,p_3,p_5)$ identifies
$J(k)/J(k)^2$ with $k^3$ over $\F_2$. Indeed the squares have only
even degrees and exhaust such polynomials since $k$ is perfect.
If the three odd logarithmic coefficients vanish, the successive
odd coefficients of the polynomial vanish by triangularity. The
quotient has order $|k|^3$.

Suppose a linear functional annihilates every $(x,x^3,x^5)$. By
trace duality,
\[
              \Tr_{k/\F_2}(a x+b x^3+c x^5)=0\quad(x\in k).
\]
Polarizing at $x,y$ and using invariance of trace under squaring
gives
\[
       b y^2+(by)^{1/2}+c y^4+(cy)^{1/4}=0
                       \quad(y\in k)
\]
by nondegeneracy in $x$. The fourth power is
\[
                 c^4 y^{16}+b^4 y^8+b^2 y^2+c y=0 .
\]
The degree bound forces $c=b=0$, then $a=0$ by trace duality.
Thus the linear factors generate modulo squares. They generate the
group because it is a finite abelian $2$-group.
\end{proof}

\begin{corollary}\label{w39:quadraticstep}
For an unramified quadratic extension $M/K$ with $|k_M|>16$,
\[
                 H_M=H_K\circ\norm{k_M/k}.
\]
\end{corollary}
\begin{proof}
Both sides are characters. Lemma~\ref{w39:calibrate} identifies them on
the generating set of Lemma~\ref{w39:large}.
\end{proof}

\subsection{Why the two small residue fields cause no ambiguity}
The generating-set assertion need not hold over the first fields of
the binary tower. We use an odd auxiliary degree to bypass both
of them. Set $L=F_5$, with residue field $l=\F_{32}$. On $J(\F_2)$
we claim that
\begin{equation}\label{w39:fifth}
                         H_L(P)=H_F(P)^5 .
\end{equation}
First, if $M/K$ is unramified of degree $j$ and $z\in k$, then
$R_M(z)=R_K(z)^j$. Indeed the permutation representation splits
as the sum of the $j$ unramified characters of the cyclic quotient.
The two twists in the quotient have the same Swan conductor because
$y>1$, so all unramified multipliers cancel. This proves
\eqref{w39:fifth} on $1+T$. For $1+T+T^2$ use \eqref{w39:qcal} on $F_2/F$
and $F_{10}/F_5$. The same $\alpha\in\F_4\setminus\F_2$ is regular
for both quadratic steps, and $F_{10}/F_2$ has degree five.

It remains to check $1+T^5$. If $y\ne 5/4$ the fifth digit is trivial
by Lemma~\ref{w39:topdigit}. If $y=5/4$, each constituent over $L$ must
have dimension divisible by four by Swan integrality. There is thus
a single constituent. The fifth coefficient of $H_L$ is nonzero.
Moreover $H_L$ is invariant under squaring the residue coefficients.
Indeed $R_L(z^2)=R_L(z)$ by conjugation over $F$ and the invariant
trace character. The linear factors generate over $l$, so this is
invariance on every polynomial. By trace duality the fifth
coefficient is fixed by squaring, hence equals one. Its value at
$1+T^5$ is $(-1)^5=-1$. This is precisely $H_F(1+T^5)^5$.

Finally $1+T$, $1+T+T^2$ and $1+T^5$ generate $J(\F_2)$, since the
first two multiply to $1+T^3$ and the odd binomials give the cyclic
decomposition in Theorem~\ref{w39:optimal}. This proves \eqref{w39:fifth}.
In this step the full group is used, without imposing primitivity.


Figure~\ref{w39:fig:tower-descent} tracks the conjugate factors as we
descend from $F_{40}$. The vertical arrows act on character values.
\begin{figure}[htbp]\hypertarget{w39:figure.6}{}
\centering
\begin{tikzpicture}[plate,x=1pt,y=1pt]
  \foreach \x/\j in {0/5,84/10,168/20,252/40}{
    \node[text=ink] (field\j) at (\x,90) {$F_{\j}$};
  }
  \foreach \a/\b in {40/20,20/10,10/5}{
    \draw[->,sea,line width=1pt] (field\a.west) --
      node[above,font=\footnotesize] {norm} (field\b.east);
  }
  \node at (0,73) {$P_{d,8}$};
  \node at (84,73) {$4$ factors};
  \node at (168,73) {$2$ factors};
  \node at (252,73) {$1+dT$};
  \draw[guide!55,thin] (-35,61) -- (287,61);
  \node (lh) at (0,46) {$H_{F_5}(P_{d,8})$};
  \node (rh) at (252,46) {$R_{F_{40}}(d)$};
  \node (lf) at (0,0) {$H_F(P_{d,8})$};
  \node (rf) at (252,0) {$R_E(d)$};
  \foreach \a/\b in {lh/rh,lf/rf}{
    \draw[guide!75,thin] (\a.east) -- (\b.west);
  }
  \foreach \y in {46,0}{
    \node[fill=white,inner xsep=5pt] at (126,\y) {$=$};
  }
  \foreach \a/\b in {lf/lh,rf/rh}{
    \draw[->,rust,densely dashed,line width=.9pt] (\a.north) --
      node[right] {$x\mapsto x^5$} (\b.south);
  }
  \node[text=ink] at (126,23) {$5^2\equiv 1\pmod{8}$};
\end{tikzpicture}
\caption{Each quadratic residue field norm doubles the
number of factors. This gives the upper equality over the
enlarged constants. Raising both sides to the fifth power
again recovers the lower equality.}\label{w39:fig:tower-descent}
\end{figure}
\begin{proof}[Proof of Theorem~\ref{w39:fullorbit} and Corollary~\ref{w39:quadratic}]
We apply Corollary~\ref{w39:quadraticstep} at each of the three quadratic
steps in the tower
\[
        F_5\ \subset\ F_{10}\ \subset\ F_{20}\ \subset\ F_{40}.
\]
The conjugates of $d\in k_E$ over $l$ run through the eight binary
conjugates in a permuted order because $5$ is prime to $8$.
Consequently
\begin{align*}
         R_E(d)^5&=R_{F_{40}}(d)=H_{F_{40}}(1+dT)\\
                 &=H_{F_5}(P_{d,8})=H_F(P_{d,8})^5 .
\end{align*}
By linear calibration over $E$, $R_E(d)$ is a value of a
character of $J(k_E)$. Every such group has exponent dividing eight,
since $(1+T f)^8=1$ modulo $T^6$. Raising to the fifth power again
gives $R_E(d)=H_F(P_{d,8})$. This is an equality of normalized
values before any tame or unramified multipliers are restored.

For clarity, the tame change on $Y_E\xi_d$ is $\tau(t)^w$. To see
this, apply the smaller comparison over $E$ to the two character
tests $\xi_d\tau$ and $\xi_d$. By \eqref{w39:spliteq} for $r=1$ the
ratio is $\tau(v_E)^{-1}$, where $v_E$ is the product of the ordinary
parameter determinants over the constituents and has valuation
$-w$. Its class modulo principal units has residue part in
$\F_2^\times$. Indeed the quotient just obtained is independent of
the nonzero digit. Conjugate it by the binary Frobenius, sending
$d$ to $d^2$ and $\tau$ to its conjugate. Arithmetic conjugation
preserves the quotient. Since all tame characters occur, the class
of $v_E$ is fixed. The residue part is therefore one.

Induction in dimension zero now gives
\[
 \frac{\W_F(X\otimes Y)}{\W_F(Y)^8}
     =(-1)^{7w}\tau(t)^w R_E(d)=\omega(t)^w H_F(P_{d,8}).
\]
Here the sign comes from the product of the eight unramified
characters in $\Ind_{E/F}\id$. Over the binary ground field,
$\tau(v)^{-1}=\tau(t)^w$, so \eqref{w39:spliteq} gives the identical
answer. Equation~\eqref{w39:threenorm} follows from calibration and
Lemma~\ref{w39:topdigit}. The two levels differ, so the pair has no
inertia invariants on the arithmetic side and the split initial
classes are disjoint. The unequal-level conductor formula gives
Swan $8w$ on both sides. The ordinary conductor is $8m+8w$.
These equalities give the full epsilon functions by the shift rule.
Changing the additive character uses the matched determinants.
The computation at the end of Section~\ref{w39:uppercut} proves the
quadratic specialization.
\end{proof}

\subsection{An explicit readout for the table}\label{w39:readout}
Write $P\equiv1+aT+bT^2+cT^3+d_4T^4+d_5T^5\bmod T^6$.
We calculate the first three entries in $\F_2$ and the final exponent
as an integer.
\[
      v_3=c+ab,\quad s=d_4+a v_3,\quad
      v_5=d_5+a s+b v_3,\quad u=a+2b+4s ,
\]
where the last expression is an integer. Direct multiplication gives
$P=(1+T)^u(1+T^3)^{v_3}(1+T^5)^{v_5}$ in $J(\F_2)$. Thus
\[
  H_F(P)=R_F(1)^u
      \big(R_F(1)R_{F_2}(\alpha)\big)^{v_3}
      (-1)^{v_5\id_{(m,w)=(4,5)}}.
\]
For example the mask $283$ means $1+T+T^3+T^4+T^8$.
It gives $(u,v_3,v_5)=(1,1,0)$ and the quadratic answer
$-\omega(t)^3q$. The exponents for that digit apply to all
$255$ tame labels.

\begin{corollary}[Combined range]\label{w39:combined}
Assume also the lower, level-one and strict upper comparisons of
\cite{w39:Supplement} for the stated partners. Then every one of the
$30\cdot255=7,650$ full-digit families has the proposed comparison
against all tests of ranks one through four, of arbitrary conductor.
The same conclusion holds for the $360$ tame residual families with
digit degree four using the determinant-adjusted replacement there.
\end{corollary}
\begin{proof}
For full degree eight, the three other ranges are $y<1$, $y=1$ and
$y>2$. At $y=1$ a digit of degree eight cannot coincide with any
test digit of degree at most four. Theorem~\ref{w39:fullorbit} fills
the entire intervening interval. For degree four and $y>1$ the two
classes are disjoint. The replacement in \cite{w39:Supplement} gives two
one-copy factors of degree four with the prescribed determinant
correction. The proof above works for degree four using just
$F_5\subset F_{10}\subset F_{20}$, since multiplication by five
also permutes the four conjugates. The other ranges are those of
the cited supplements.
\end{proof}

Together with the $291$ scalar twists and $60$ degree-two tame
residual families this gives $8,361$ families under the stated
hypotheses. The remaining $963$ families have wild residuals.
In Section~\ref{w39:wildsection} we treat the $675$ with a quartic
digit by retaining the residual character in both integrals.
\section{Quartic digits with a wild quadratic residual}\label{w39:wildsection}

Here the leading digit occurs twice. A quadratic representation of
Swan one remains after removing it. This changes the comparison
already at the standard factor. A quartic test can remove the digit
in exactly one sector, where it measures a second sign that the
standard factor cannot see.

Let $K=F_4$, $k=\F_{16}$, and let $d\in k$ have degree four.
With $\beta=[d]/t$ and $\rho=\xi_d$, take
\[
 X=\Ind_{K/F}(\rho R),\quad
 \delta=\det R,\quad U=\Ind_{K/F}\rho,\quad
 U'=\Ind_{K/F}(\rho\delta).
\]
Here $R$ is irreducible of rank two and Swan one over $K$. Its
determinant is tame by integrality of the break of a character.
The four leading characters are distinct, so $X$ is irreducible.
We continue to use the hypotheses of Section~\ref{w39:norminputs},
the one-copy quartic prescription of \cite[(1.1.3)]{w38:Q},
and the comparisons of Corollary~\ref{w39:combined}. For the split
construction we use the full simple type, projector and integral
results of \cite[\S\S6--7]{w38:R}, including their applications
to repeated coefficients as in Proposition~\ref{w39:spformula}.
We give the character and the extension explicitly.

\begin{theorem}\label{w39:wildcomparison}
Under these inputs the single representation $\Pi_X$ of
\eqref{w39:wildext} has center $\det X$ and the same pair factors as
$X$ for every irreducible test $Y$ of rank $m\le4$, with partner
$\Pi_Y$. This covers $675$ unramified twist families. The Swan
conductor of the pair is
\[
 \begin{cases}
 8w & y=w/m>1,\\
 28 & y=1\text{ with the same digit orbit},\\
 8m & \text{otherwise}.
 \end{cases}
\]
In the middle case $m=4$. With determinant one each family
has two lifts. The middle case distinguishes them.
\end{theorem}

\subsection{The quadratic datum}
Write $z=\overline{t\det S}\in k^\times$ for the coefficient of the
minimal quadratic type of $R$. We use
\[
 s=[z]/t,\qquad S=\begin{pmatrix}0&s\\1&t\end{pmatrix},
 \qquad L=K[S],\qquad S^2=tS+s .
\]
The field is totally ramified, since $tS$ has Eisenstein polynomial
$X^2-t^2 X-t[z]$. It is separable in both characteristics.
The weights in the basis $1,S$ are $0,-1/2$. Any original companion
has integral trace and the same determinant digit. Its difference
from $S$ thus has nonnegative shift. This preserves the trace
character on the radical and changes the field prime by a principal
element of the order. Together with the residue roots and the
radical group these primes generate the same extended group.

Let $\ell$ be the character of $L^\times$ from this quadratic
type. The odd-index standard calculation gives
\begin{equation}\label{w39:wildres}
 \ell|_{K^\times}=\delta,\qquad \ell|_{U_L^1}=1,\qquad
 \ell(S)^2=\delta(s),\qquad
 \W_K(R\tau)=\ell(S)^{-1}\tau(-s)^{-1}
\end{equation}
for tame $\tau$. Indeed a principal increment is $tx+tyS$ for
integral $x,y$. Multiplication by $S$ gives trace in $\p_K$ since
$\operatorname{tr} S=t$ and $\operatorname{tr} S^2=t^2+2s$
is integral. Also $S^2/s$ is principal. In the standard calculation
the argument is $S$ and the trace phase is one. This is the
period-two case of \cite[\S\S2.1--2.2]{w38:BH}.
Conversely each $z\ne0$ gives this minimal type, and each residue
character of $\delta$ is allowed. Once $\delta(t)$ is fixed the
two choices of $\ell(S)$ differ by a prime sign. The comparison
below also separates all these choices.

\subsection{The arithmetic correction}
Away from coincidence compare the answer with the product for
$U,U'$. For $y=1$ let $b_i$ be the leading digits of $Y$ with
multiplicity. For $y<1$ take $m$ zeros. Put
\[
 P(Z)=\prod_i(Z+b_i),\qquad
 q=\frac{P'(d)}{P(d)}=\sum_i\frac1{d+b_i}\in k
 \quad (y\le1,\ P(d)\ne0).
\]
We claim that
\begin{equation}\label{w39:wildaway}
 \frac{\W_F(X\otimes Y)}
 {\W_F(U\otimes Y)\W_F(U'\otimes Y)}
 =\begin{cases}
 1 & y>1,\\
 \epsilon_k(zq) & y\le1,\ P(d)\ne0 .
 \end{cases}
\end{equation}
Both sides of the comparison with $U,U'$ use their own standard
factors. In particular the correction for the trivial test is
$\epsilon_k(z/d)$.

Here are details of the endpoint argument. Write $V=R-\id-\delta$.
The quotient is $\W_K(V\rho Y_K)$ by dimension-zero induction,
where $Y_K$ denotes restriction. For $y>1$ use
\cite[Th.\ 4.6]{w38:DH} since $V$ has trivial determinant and breaks
at most $1/2$. For a line $B$ of break one and a representation
$D$ of dimension $r$ with breaks below one, we use
\begin{equation}\label{w39:wildend}
 \W_K(V B D)=\W_K(V B)^r,\qquad
 \W_K(V\xi_c)=\epsilon_k(z/c)\quad(c\ne0).
\end{equation}

For the second equality, more generally let $R_*$ have rank two,
odd Swan $a$ and tame determinant, and take a line $B_*$ of break
$a$ with linearizer $C$ at $l=(a+1)/2$. The odd-index companion
$S_*$ of $R_*$ gives
\[
 \frac{\W(R_* B_*)}{\W(B_*)\W((\det R_*)B_*)}
              =\psi(\det S_*/C).
\]
Indeed $v(\operatorname{tr}S_*)\ge-\lfloor a/4\rfloor$ by the
tame center on scalar increments of shift $>a/4$.
At a vertex order $\mathfrak M$ of this period-two chain, increments in
$\p^l\mathfrak M$ have shift at least $a/2$, hence act by the
strict character. The determinant twist is linear there.
The support in the standard Fourier integral is
\[
 C+S_*+\p^{1-l}\mathfrak M
            =(C+S_*)(1+\p^l\mathfrak M)
\]
since $S_*/C$ has positive shift. Cancellation on this coset
leaves, after the two line factors are divided out,
\[
 \psi(\operatorname{tr} S_*)\,
 \theta_*(1+S_*/C)^{-1}
 B_*(1+\operatorname{tr}(S_*)/C+\det(S_*)/C^2)^{-1}.
\]
Here $\theta_*$ is the strict character.
The trace of $S_*^2/C$ has positive valuation by the trace bound
and $v(2)>0$, so the middle factor is one. The last two increments
have depth at least $l$. Linearization cancels the trace and leaves
the claimed sign. This proves the second equality with $a=1$.

For the first equality in \eqref{w39:wildend}, pass to finite-image
lifts componentwise, valid since the compared dimensions and Swan
conductors agree. Use Lemma~\ref{w39:brauer} on $D-r$ in a quotient
whose jumps are below one. For an inducing field $J/K$ let
$h=\Psi_{J/K}$. The inducing line has break below $h(1)$, so
multiplying $B_J$ by it leaves the last character unchanged.
For wild $J/K$ there is a strict slope change of $h$ between zero
and one. Thus $2h(1/2)<h(1)$, and \cite[Th.\ 4.6]{w38:DH} gives one
for both twists of $V_J$. For tame $J/K$ of ramification degree
$a$, $R_J$ is irreducible by its slope $a/2$ with $a$ odd. The
preceding odd-index calculation applies to both lines with the
same last digit. Additive rescaling is harmless by dimension and
determinant. This proves \eqref{w39:wildend}.

For a lower test this gives \eqref{w39:wildaway} directly. At level
one split into unramified digit sectors over $K$. Only a cubic
orbit can require a further extension, of degree three.
The coefficient $z$ is unchanged there. Indeed its new value is
Galois fixed by \eqref{w39:wildend} and trace duality. Restriction of
the virtual quotient on ground lines raises it to the third power
by unramified induction, so oddness and trace duality identify
the two coefficients. In each sector remove the lower residual
by \eqref{w39:wildend} and trace the remaining sign back to $k$.
Summing the reciprocals with multiplicities gives \eqref{w39:wildaway}.

\subsection{Constructing the extended type}
Put $A=\beta+S$. Then $F[A]=L$ since $tA$ has residue $d$, whose
multiplicative lift is recovered by Hensel lifting. On the ground
space $L$ take the order of the period-two chain and write
$\mathfrak P$ for its radical, with $\mathfrak P^j$ of shift
at least $j/2$. Put $\mathfrak P_K=\mathfrak P\cap\operatorname{End}_K L$.
The simple character is
\begin{equation}\label{w39:wildchar}
\begin{aligned}
 H^1&=(1+\mathfrak P_K)(1+\mathfrak P^2),\qquad J^1=1+\mathfrak P,\\
 \theta(1+V)&=\psi_F(\operatorname{tr}_F AV)
                         &&(V\in\mathfrak P^2),\\
 \theta(1+V)&=\rho(\det_K(1+V))\psi_K(\operatorname{tr}_K SV)
                         &&(V\in\mathfrak P_K).
\end{aligned}
\end{equation}
In fact commutation past the degree of $\beta$ forces $K$-linearity
on grades by regularity of $d$. Projecting to the $K$-linear part
kills the commutator with $\beta$ by semilinear decomposition.
At the next grade commutation past $-1/2$ forces commutation
with the leading $S$, hence graded $L$-linearity. Projection onto
the first coordinate attains this critical bound. In the recursion
of \cite[\S6]{w38:R} the approximation $\beta$ therefore retains
the $K$-linear radical and all shifts $>1/2$ on the strict side,
all shifts $\ge1/2$ on the weak side. The next cut at $1/4$
keeps the positive $K$-linear grades and inserts the trace of $S$.
On the intersection in \eqref{w39:wildchar} the quadratic determinant
term is invisible.

Let $\eta$ be the Heisenberg representation of $J^1$ above $\theta$.
For $V\in\mathfrak P$ write
\[
 M(V)=\psi_F(-\operatorname{tr}_F AV)\eta(1+V).
\]
This depends only on the grade modulo $\mathfrak P^2$.
Since third-order terms give trivial phases,
\[
      M(V)M(W)=\psi_F(\operatorname{tr}_F AVW)M(V+W).
\]
In the basis $1,S$ the
two slots are the upper entry $b$ and the lower entry $tc$,
with $b,c$ lifting endomorphisms of $k$ over $\F_2$. On either
slot $M$ is additive and trivial on multiplication maps.
The commutator
\[
           (-1)^{\operatorname{tr}_{\F_2}((db-bd)c)}
\]
pairs the two copies of $\operatorname{End}_{\F_2}(k)/k$ perfectly,
by the centralizer of $d$. Each has dimension twelve.
There are unique upper and lower fixed lines. Choose respective
unit vectors $e_+,e_-$ with positive inner product. This product
is $2^{-6}$ since the lower orbit of $e_+$ is an orthonormal basis
on which the lower group acts regularly.

Conjugation by $K^\times$ preserves both slots and $S$ exchanges
them. The normalizing trace is invariant under either action.
Choose the unitary intertwiner $I(a)$ for $a\in L^\times$ fixing
both vectors when $2v(a)$ is even and exchanging them otherwise.
Fixing one phase determines the other by the positive overlap.
Uniqueness gives multiplicativity. Principal units act trivially
in $I$ since they act by scalars in $\eta$. Define
\begin{equation}\label{w39:wildext}
\begin{aligned}
 \alpha|_{K^\times}&=\delta,\qquad
 \alpha|_{U_L^1}=\ell\,(\rho\circ\norm{L/K}),\qquad
 \alpha(S)=-\ell(S)\rho(-s),\\
 \Lambda(aj)&=\alpha(a)I(a)\eta(j),\qquad
 \Pi_X=\mathrm{c\!-\!Ind}_{L^\times J^1}^{\GL_8(F)}\Lambda .
\end{aligned}
\end{equation}
The character prescriptions agree since $\rho^2=1$ and
$\norm{L/K}(S^2/s)=1$. On $U_L^1$ the scalar is exactly
\eqref{w39:wildchar}. This gives the full extended type of
\cite[\S7.1]{w38:R} with center $\delta|_{F^\times}=\det X$.
In mixed characteristic $\rho(-s)=\rho(-1)$ can be negative.

\subsection{Locating the Whittaker row}
Write $P_B$ for the characteristic polynomial of the indicated
operator $B$ over $F$. For $c_\sigma=d-d^\sigma$ put
\[
 \Delta_\sigma=\beta-\beta^\sigma,\quad
 G=\prod_{\sigma\ne1}\Delta_\sigma,\quad T=P_\beta(A)
      =SG\prod_{\sigma\ne1}(1+S/\Delta_\sigma).
\]
Here $\sigma$ runs through $\Gal(K/F)$. Use the evaluation maps
$L_0:K\to L$ and $L':L\to K$ sending powers of $\beta$ to powers
of $A$ up to degree three, and conversely up to degree seven.
Then $L'L_0=1$ and $L=L_0(K)\oplus TL_0(K)$ with second block
$\ker L'$. The monic change to these blocks is upper unitriangular.
The leading map of $L_0$ is inclusion, by the residue basis in
powers of $t\beta$. The weights are $0,-7/2$ since $T$ leads
with $GS$. Thus $L'$ leads with first projection.

For precision, the map $h:u+GSv\mapsto L_0(u)+TL_0(v)$ lies in
$1+\mathfrak P$. In the block recursion the predecessor is
$h\beta h^{-1}$. On pulling back, the perturbation in
\cite[(6.9)]{w38:R} differs from $S$ modulo degree zero by
$[\beta,h-1]$. Its trace against $K$-linear increments is zero
and against $\mathfrak P^2$ is invisible by degree. Conjugation
by $h$ preserves \eqref{w39:wildchar}, verifying the character in
these coordinates.

The Whittaker row on the inducing space is nonzero by
\cite[Lemma 7.3]{w38:R}. Upper shears from the second block to
the first of shift at least $1/2$ are upper unitriangular in the
powers frame and cover every upper slot on grades. Their required
character is exactly the normalizing trace in $M$. Hence the row
is proportional to $e_+^*$. In particular on this row $K^\times$
acts by $\delta$. No scalar assertion on the whole Heisenberg
space is required.

\subsection{Disjoint tests on the split side}
We verify the split analogue of \eqref{w39:wildaway}. For a reference
choose a regular tame line over $F_8$ whose induction to $K$ has
determinant $\delta$. There are seventeen extensions of the given
residue character, exactly one fixed by the involution since
squaring is bijective on the fifteen characters of $k^\times$.
Choose any other extension and take prime value $-\delta(t)$.
This gives a tame residual row of Corollary~\ref{w39:combined}.
On disjoint tests its factors equal the product for $U,U'$ by the
determinant adjustment of \cite{w39:Supplement}, using
\cite[Lemma 18.17 and Proposition 18.19]{w38:R}. We use this
replacement only on the tame reference.

Let $D$ be the dualized test companion, with its full polynomial
$B=P_D$, and let $A_0$ denote the repeated reference companion
of polynomial $P_\beta^2$. Its forward translation has simultaneous
field value $B(\beta)$, acting by $\delta(B(\beta))$. Indeed the
two one-copy prime signs and the two factors of $\rho$ cancel.
In the repeated frame the residual lower triangular unit is strict
at the initial small cut with trivial character
\cite[Proposition 18.18(ii), Steps 3--4]{w38:R}.
For $A$ use the row just computed, taking $e_+$ as initial vector.
Translations preserve the projectors and the evaluations at the
identity persist by \cite[(7.4)]{w38:R}. The common exterior signs
and absolute factors in the two ratios agree. The difference of
traces of the first companions is $\Tr_{K/F}t$, invisible in
the monic correction.

For $y\le1$ at separation the scalar cut is one. The graded
relations are coprime, including the case of a nilpotent test
symbol. In the powers frames all weights at this cut are integral.
Weak and strict therefore coincide. In \cite[(7.13)]{w38:R}
the strict characters of $1+xL'$ and $(1+L'x)^{-1}$ cancel the
graph phase by cyclicity of trace. This works for either first
polynomial. In this paragraph $L'$ denotes the comparison map of
the pair being evaluated. On the second row the two remaining
translations differ by
\begin{equation}\label{w39:wildreverse}
 \frac{P_A(D)}{P_\beta(D)^2}
  =\prod_{\sigma\in\Gal(K/F)}
     \left(1-\frac{t}{D-\beta^\sigma}
              -\frac{s^\sigma}{(D-\beta^\sigma)^2}\right).
\end{equation}
For each factor the inverse of $D-\beta^\sigma$ has shift at least
one by disjointness. Thus the quotient is strict. Inserting the
strict character at $D$ leaves
\[
        \epsilon_k\left(z\sum_i\frac{b_i}{(d+b_i)^2}\right).
\]
In fact terms in $t$ and products of two increments have shift
at least two. The remaining trace reduces to the matrix trace of
the rational function $X/(X-d)^2$ at the leading matrix of $tD$,
summed over the conjugates. Triangularization counts eigenvalues
with multiplicity even for nonsemisimple grades. Dualization and
inversion leave this residue sign unchanged. This argument only
compares the two translations on the same second vector. Their
nonvanishing follows from the forward evaluations and
\cite[(7.9)]{w38:R}.

On the first side put
\[
       \frac{B(A)}{B(\beta)}=1+\sum_{i=1}^m h_i S^i .
\]
Each denominator $\beta-\lambda$ for a root $\lambda$ of $B$
has valuation $-1$, so $v_K(h_i)\ge i$ and
$\overline{h_1/t}=q$. The increment is principal in $L$. Its
quadratic interior character is trivial by \eqref{w39:wildres}.
In its norm modulo $t^2$ only $1-sh_1^2$ survives. Indeed the
linear traces for $i=1,2$ vanish modulo $t^2$ by the trace
bounds on $S,S^2$. The higher traces and all cross terms have
valuation at least $3/2$ and belong to $K$.
Thus the first contribution is $\epsilon_k(dzq^2)$.
Multiplication gives precisely the required correction because
\begin{equation}\label{w39:wildsign}
 dzq^2+z\sum_i\frac{b_i}{(d+b_i)^2}
          =z\sum_i\frac1{d+b_i}.
\end{equation}

For $y>1$ both first symbols at separation are nilpotent.
The weak rectangle can now be larger than the strict one. In
numbered powers frames compare the first rows as in
\eqref{w39:weakcomp}, this time with $\Delta=A-A_0$ in these frames.
Both polynomials have coefficients of index $j$ of valuation at
least $-j$, hence $\Delta$ has shift at least $-1$ by
\eqref{w39:lastshift}. After upper elimination at cut $y$, the lower
entries at distance $i$ have valuation at least $(i+1/2)y$.
They are strict at one on both paths, so the ratio of their
characters is the trace phase of $\Delta$. The unshifted
Whittaker values have been normalized to one. The same last-row
argument as in \eqref{w39:weakcomp} gives pointwise cancellation
with the change of graph phase for the full weak rectangle.

Now $v_K(h_i)\ge\lceil iy\rceil$ since the roots of $B$ have
valuation $-y$. Every term of the first increment has shift
$\ge\lceil iy\rceil-i/2>1$. Thus its norm is invisible to $\rho$.
In \eqref{w39:wildreverse} the increment has shift at least
$\min(1+y,2y-1)>y$, since the leading action of $D$ is invertible.
It lies in the kernel of the strict character even after moving
past a weak element, which preserves this depth. Both corrections
are one. This proves the split formula at all disjoint levels.

\subsection{The coincident quartic}
A coincident digit forces $m=4$ and, up to conjugacy,
$Y=\Ind_{K/F}(\rho\tau)$ for a tame line $\tau$.
Here we compute the factor itself. Put
\[
       B_0=P_A(\beta)=(-s)\prod_{\sigma\ne1}
                 (\Delta_\sigma^2-t\Delta_\sigma-s^\sigma).
\]
The translations $T,B_0$ have valuations $-7/2,-7$.
Separation over the common coefficient $\beta$ occurs at $1/2$,
since the remaining quadratic initial relation has nonzero constant
term and the other initial relation is linear at zero. This gives
conductor excess $28$ by \cite[(7.6)]{w38:R}, equivalently
$-v_F(\det_F T)=28$. The endpoint groups on the first side are
\eqref{w39:wildchar}. On the other side both are the first principal
congruence group on $K$. There are no further vector projections.
For the dualized test the field character is
\[
          a\longmapsto(-1)^{v_K(a)}\rho(a)\tau(a)^{-1}.
\]

Take the initial vector $e_-$ and normalize the first row to
$e_+^*$. In the reverse integral the weak rectangle consists of
$x:K\to L$ of shift at least $1/2$. The old weak bound is $1/2$
and the $K$-linear bound $1/4$ selects the same positive grades.
Thus $L'x$ has integral shift at least one and the grade of
$xL'$ at $1/2$ lies entirely in the lower slot. Since the normalized
lower action fixes $e_-$, the two row multipliers are
\[
 \psi_F(\operatorname{tr}_F A xL'),\qquad
 \psi_F(-\operatorname{tr}_F\beta L'x).
\]
Their product cancels the graph phase. The unshifted first
evaluation is positive. In the forward direction $T^{-1}$ exchanges
the fixed vectors up to the scalar $\alpha(T)^{-1}$. The monic
phase is trivial since $4\operatorname{tr}_F A-
8\operatorname{tr}_F\beta=4\Tr_{K/F}t$. Taking phases in
\cite[(7.9), (7.12)--(7.13)]{w38:R} gives
\begin{equation}\label{w39:wildsplit}
       \W_F(\Pi_X\times\Pi_Y)
            =-\alpha(T)^{-1}\rho(B_0)\tau(B_0)^{-1}.
\end{equation}
To expand this expression use
$\norm{L/K}(1+S/\Delta)=1+t/\Delta-s/\Delta^2$.
The terms $t/\Delta$ have valuation two. Hence
\[
\begin{aligned}
 \alpha(T)&=-\ell(S)\rho(-s)\delta(G)
      \epsilon_k\left(\sum_{\sigma\ne1}dz/c_\sigma^2\right),\\
 \rho(B_0)&=\rho(-s)
      \epsilon_k\left(\sum_{\sigma\ne1}dz^\sigma/c_\sigma^2\right),
 &\tau(B_0)&=\tau(-sG^2).
\end{aligned}
\]
The two copies of $\rho(-s)$ cancel. Conjugate each term of
the second sum by $\sigma^{-1}$ under the absolute trace and
reindex. Equation~\eqref{w39:wildsplit} becomes
\begin{equation}\label{w39:wildmatched}
 \ell(S)^{-1}\delta(G)^{-1}\tau(-sG^2)^{-1}
           \epsilon_k\left(z\sum_{\sigma\ne1}1/c_\sigma\right).
\end{equation}

On the arithmetic side Mackey decomposition gives $\W_K(R\tau)$
and three factors $\W_K(R\xi_{c_\sigma}\tau^\sigma)$.
All induction signs occur with even exponent. Use
\eqref{w39:wildres} for the first factor and \eqref{w39:wildend} on the
other three. For each of the latter the line square is
$\psi_K(2\Delta_\sigma)\tau^\sigma(\Delta_\sigma)^{-2}$
by Tate averaging with argument $\Delta_\sigma$. The additive
factor is one by trace zero and
$\tau^\sigma(\Delta_\sigma)=\tau(-\Delta_{\sigma^{-1}})$.
The determinant correction gives $\delta(G)^{-1}$.
Thus the answer is \eqref{w39:wildmatched} and the Swan conductor
is $4(1+3\cdot2)=28$.


We can see the drop in the Swan conductor by restricting both
rows to $K$. Figure~\ref{w39:fig:quartic-sectors} pairs their four
conjugate summands in the same Frobenius order.
\begin{figure}[htbp]\hypertarget{w39:figure.7}{}
\centering
\begin{tikzpicture}[plate,x=1pt,y=1pt]
  \node[text=ink] at (48,31) {Test digit};
  \node[rotate=90,text=ink] at (-35,-40) {Row digit};
  \foreach \i/\e in {0/d,1/d^2,2/d^4,3/d^8}{
    \node at (12+24*\i,12) {$\e$};
    \node at (-13,-10-20*\i) {$\e$};
  }
  \foreach \i in {0,...,3}{
    \foreach \j in {0,...,3}{
      \ifnum\i=\j
        \fill[ink] (24*\j,-20*\i) rectangle ++(24,-20);
        \node[text=white] at (12+24*\j,-10-20*\i) {$1$};
      \else
        \fill[sea!10] (24*\j,-20*\i) rectangle ++(24,-20);
        \node[text=ink] at (12+24*\j,-10-20*\i) {$2$};
      \fi
    }
  }
  \draw[white,line width=.85pt,xstep=24pt,ystep=20pt] (0,-80) grid (96,0);
  \begin{scope}[shift={(121,0)}]
    \fill[ink] (0,0) rectangle ++(8,8);
    \node[anchor=west,text=ink] at (13,4) {Same digit};
    \node[anchor=west] at (13,-11) {Rank $2$ at break $1/2$};
    \filldraw[fill=sea!10,draw=sea] (0,-38) rectangle ++(8,8);
    \node[anchor=west,text=ink] at (13,-34) {Different digits};
    \node[anchor=west] at (13,-49) {Rank $2$ at break $1$};
    \draw[guide!55,thin] (0,-63) -- (128,-63);
    \node[anchor=west] at (0,-77) {$4\cdot1+12\cdot2=28$};
  \end{scope}
\end{tikzpicture}
\caption{Each entry is a Swan contribution over the unramified
quartic field. The common leading digit cancels on the diagonal,
leaving the quadratic residual. For disjoint quartic orbits at
level one all sixteen entries are $2$.}\label{w39:fig:quartic-sectors}
\end{figure}
\begin{proof}[Conclusion of the proof of Theorem~\ref{w39:wildcomparison}]
Disjointness gives the other two conductor formulas by the scalar
separation cut $\max(1,y)$ and the corresponding leading breaks.
There are no Euler factors in these unequal ranks. The conductor
exponents are $8m$ plus the displayed Swan conductors, so the
calculations extend by unramified variation and additive rescaling.

The three digit orbits leave fifteen values of $z$ and fifteen
residue characters of $\delta$ apiece. Each is realized by the
quadratic types of \eqref{w39:wildres} and the smaller correspondence.
Unramified twists on $F$ of prime value $a$ change $\delta(t)$
by $a^8$ and $\ell(S)$ by $a^{-4}$. Hence all prime choices
for given residue data are in one family. Centering at
$\delta(t)=1$ leaves the two signs of $\ell(S)$. They give
opposite answers in \eqref{w39:wildmatched} and identical disjoint
answers. The inverse below proves that the $3\cdot15^2$ families
are distinct on both sides.
\end{proof}

\subsection{Recovering the centered row}\label{w39:wildinverse}
Write $k=\F_2[u]/(u^4+u+1)$ with generator $u$.
Take $d=u^a$ for $a=1,3,7$ in this order. The matching orbit can
be found by testing the three quartics with $\tau=1$ for the
drop from $32$ to $28$. Write $z=u^i$,
$\delta([u])=\zeta_{15}^j$, and
$\ell(S)=(-1)^r\zeta_{15}^{8ji}$ with $r\in\{0,1\}$.
Use $\zeta_n=\exp(2\pi\sqrt{-1}/n)$. In this order put
\[
 b=(0,1,0),\quad h=\log_u(d+b)=(1,14,7),\quad
 g=\log_u\prod_{\sigma\ne1}c_\sigma=(0,13,14).
\]
For the line $\xi_b$ the square of the central phase is
$\zeta_{15}^{-2jh}$ by \eqref{w39:wildaway}. Indeed the sign
disappears on squaring and the two Tate phases give
$\psi_K(4[d+b]/t)=1$. Thus this single squared value determines
$j$ since $h$ is a unit modulo fifteen.

Use two quartics on the matching orbit with $\tau(t)=1$ and
$\tau([u])=\zeta_{15}^p$ for $p=0,1$. Their central phases have
exponents modulo thirty given by
\begin{equation}\label{w39:wildread}
 E_p=15\left(r+\Tr_{k/\F_2}\left(z\sum_{\sigma\ne1}1/c_\sigma\right)\right)
               -2(8j+p)(i+2g).
\end{equation}
Thus $(E_0-E_1)/2-2g$ recovers $i$ modulo fifteen.
The parity of $E_0$ then recovers $r$ after subtracting the trace.
This gives an inverse on all $1,350$ centered rows. For example,
$a=1$, $i=j=0$ gives $g=0$ and the two answers differ by fifteen
in the first exponent. A standard factor alone misses this bit.

Together with Corollary~\ref{w39:combined} the comparison now covers
$9,036$ of $9,324$ families under the stated inputs. The other
$288$ have a degree-two leading digit and a wild residual of
rank four. We treat these in Section~\ref{w39:quarticres}.
\section{Quadratic digits with a wild quartic residual}\label{w39:quarticres}

For the last leading orbit the unramified field is $K=F_2$,
with residue field $k=\F_4$ and nonidentity automorphism $\sigma$.
Fix $d\in k$ with $d^2+d+1=0$, and set $\beta=[d]/t$ and
$\rho=\xi_d$. Write
\[
 X=\Ind_{K/F}(\rho R),\qquad \dim R=4,\qquad
 a=\Sw_K R\in\{1,2,3\},\quad \delta=\det R .
\]
We take $R$ irreducible. Its determinant is tame and
$\det X=\delta|_{F^\times}$. The digit already distinguishes
the two conjugates, so choosing $d$ once leaves no further
quotient by $\sigma$ on $R$.

\subsection{A comparison with three coefficients}
Use the same smaller maps as before, in particular the comparison
of a quartic against every test through rank two over $K$.
Write $S$ for the ordinary interior parameter of the partner of
$R$, with repetitions in its characteristic polynomial, and
$\theta$ for its action on simultaneous field principal units.
Set
\[
 P_S(Z)=Z^4+\sum_{j=1}^4 c_j Z^{4-j},\qquad
 h_j=\overline{t^{j-1}c_j},\qquad
 J_4(k)=(1+Tk[T])\bmod T^4 .
\]
All $h_j$ are defined since $v(c_j)\ge-\lfloor ja/4\rfloor$.
For $f\in J_4(k)$ let $p_i(f)$ be the coefficient of $T^i$ in
$Tf'/f$. Define
\begin{equation}\label{w39:quarticH}
 H_R(f)=\theta(\widetilde f(tS))^{-1}
               \epsilon_k\left(\sum_{j=2}^4 h_jp_{j-1}(f)\right).
\end{equation}
A lift error in a positive coefficient has shift $>1$. A discarded
power of degree at least four has shift $\ge4-a>a/4$.
The strict trace character kills these errors, so the first
factor is well defined and multiplicative. The second is a
character by the logarithmic derivative.

For comparison put $U=\Ind_{K/F}\rho$, $U'=\Ind_{K/F}(\rho\delta)$.
We use $3U\oplus U'$ and the corresponding generic product as
references. For a test of rank $m\le4$ and level $y\le1$ let
$P(Z)=\prod_i(Z+b_i)$ be its binary digit polynomial as in
Section~\ref{w39:wildsection}, using $Z^m$ below one. When $P(d)\ne0$
set
\[
                  f_P=\frac{P(d+T)}{P(d)}
                      =\prod_i(1+T/(d+b_i))\pmod {T^4}.
\]
Here and below all assertions about local factors use the local
inputs of Sections~\ref{w39:norminputs} and \ref{w39:wildsection}. We use
also the arithmetic Fourier and transfer arguments and the
lower-rank class calculations specified in \cite{w39:QuarticNotes}.
The proof of the arithmetic step is expanded in
\texttt{S82-arithmetic}, including the dyadic higher tests.

\begin{proposition}\label{w39:quarticarith}
For any such quartic $R$,
\begin{equation}\label{w39:quarticratio}
 \frac{\W_F(X\otimes Y)}
 {\W_F(U\otimes Y)^3\W_F(U'\otimes Y)}
    =\begin{cases}
        1 & y>1,\\
        H_R(f_P) & y\le1,\ P(d)\ne0 .
      \end{cases}
\end{equation}
At coincidence write $Y=\Ind_{K/F}(\rho Q)$, where $Q$ has
rank $r=m/2\le2$ and level below one. Then the actual factor is
\begin{equation}\label{w39:quarticmackey}
 \W_F(X\otimes Y)
     =\W_K(R\otimes Q)\,\W_K(R\otimes \xi_1 Q^\sigma).
\end{equation}
In particular, the first factor in \eqref{w39:quarticmackey} is a
quartic tested against rank at most two.
\end{proposition}

\begin{proof}
Dimension-zero induction gives the left side of
\eqref{w39:quarticratio} as $\W_K(V\rho Y_K)$ with $V=R-3-\delta$.
On a positive pure-level argument one can replace $V$ by
$(R\mu^{-1}-4)\mu$ for a tame fourth root $\mu$ of $\delta$.
Indeed the difference is tame of rank zero and trivial determinant.
For $a=1$ strict twisting applies throughout. For $a=2$ it
applies above one. At one the argument of \eqref{w39:wildend} removes
each lower residual in a digit sector. In the tame induction case
of odd index $e$ the constituents may now have dimension four.
The same computation gives the sign $\psi(E_2(S_*)/C)$, with
$E_2$ the second elementary coefficient of the sum of the
companions and $C$ a linearizer of valuation $-e$. To see this
use the scalar cut $e$, where the weak group is strict.
The forward shift $e/2$ gives trivial trace since
$v(\operatorname{tr} S_*^2)>-e$. In the reverse determinant the
trace cancels the monic phase and all terms of degree at least
three disappear. Only the last digit of the high line occurs.
This proves independence of the lower residual. For the unramified
digit fields over $K$ the only possible degrees are one, two and
three. In degree three use odd restriction as in \eqref{w39:wildend}.
In degree two use the quadratic detector calculation below.

For $a=3$ the determinant-one row has Swan one below its rank.
We apply the local Fourier transform calculation of
\cite{w39:QuarticNotes} over $k$. At level one the correction is a
character on the inverse leading polynomial of the test, and above
one it is trivial. The nonbinary tame normalization is important.
For the canonical extension of the inverse Fourier line the only
possible nonconstant tame determinant at the other puncture is
the transform of its tame character there. The output has trivial
determinant on inertia at infinity. Since a tame geometric
character of the affine line is trivial, the Kummer character of
the input must be trivial too. This is the argument of
\texttt{S7q-upper}, \S2, using \cite[Th.\ 13]{w38:KLaumon}.
At level one in mixed characteristic apply Theorem~\ref{w39:transfer}
to the rank-zero difference times the lower residual in each
digit sector. Both are below the length-one cutoff. We may choose
finite-image lifts of the irreducible residuals first. Indeed the
terms on the two sides of each difference have equal dimensions
and, after twisting by the nonzero digit, equal Swan conductors.
The unramified changes therefore cancel.

For higher levels length two suffices when $v_K(2)\ge2$, together
with strict twisting for $y>3/2$. At absolute ramification index
one, integrality leaves $5/4,4/3,3/2$. At $4/3$ use line induction
from a tame cubic. At $3/2$ central induction gives line terms at
transformed index $\Psi(3/2)$. Their inducing fields must be wild
by integrality. A positive jump below $3/2$ gives
$2\Psi(3/4)<\Psi(3/2)$. At $5/4$ the test is a wild irreducible
quartic. We use the block and primitive projective calculations
of \texttt{S7q-upper}, \S\S4--6, with the reductions over
$\F_4$ in \texttt{S82-arithmetic}, \S3. In particular the
two-block case has a ramified quadratic field of jump one and
moves the test to $3/2$ over a field admitting length two.
The primitive calculation uses the odd tame orders three and
five and the single projective jump. These are inputs to the
higher-level assertion. They do not use a quartic-by-quartic
correspondence.

To identify the character, take the three line probes and one
unramified quadratic probe with respective inverse digit polynomials
\[
            1+T,\qquad 1+dT,\qquad 1+d^2T,\qquad 1+T+dT^2 .
\]
The last is irreducible since $X^2+X+d$ has no root in $k$.
By the smaller comparisons, the scalar-cut calculation of
\texttt{S7-upper}, \S3, gives \eqref{w39:quarticH} on these probes.
The determinant term cancels against the adjusted fourth line.
The coefficient bounds above suffice also on the repeated
companion, taking diagonal actions after the full polynomial.
These probes generate $J_4(k)$. The first two and their squares
give both coefficients through degree two. The product of the
three line probes is $1+T^3$, and the first times the square
of the second times the fourth gives $1+dT^3$ modulo $T^4$.
For $a=2$ the line computation already shows that only the
linear coefficient is needed. The degree-two calibration in this
case applies to every regular quadratic detector by the same
rank-two comparison. Finally \eqref{w39:quarticmackey} follows from
Mackey decomposition, since $d+d^\sigma=1$ and each induction
constant has even exponent.
\end{proof}

\subsection{The disjoint split calculation}
For a full interior take $A=\beta+S$ on its $K$-space viewed
over $F$. The residue of $tA$ recovers $[d]$, so $F[A]=K[S]$.
The following are the specific properties of the extended type
needed in this calculation.
\begin{enumerate}
\item On $K^\times$ the initial Whittaker row transforms by $\delta$.
\item On simultaneous principal field units $g$ its scalar is
$\theta(g)\rho(\det_K g)$, with determinant on the full interior.
\end{enumerate}
We separate these two properties from the more delicate calculation
at the common digit. They follow from the extension described
below. The argument also works in interior rank two, with two
reference copies and $c_3=c_4=0$.

\begin{proposition}\label{w39:quarticsplit}
Under the two properties above the split correction to the
determinant-adjusted reference is \eqref{w39:quarticratio}.
\end{proposition}
\begin{proof}
Use a tame residual reference of rank four over $K$ with determinant
$\delta$. A character of $\F_{256}^\times$ extending the prescribed
residue character can be chosen regular over $k$, since there are
$85$ extensions and at most $15$ characters fixed under
sixteenth powers. Take prime value $-\delta(t)$.
For interior rank two there are five extensions over $\F_{16}$
of which only one is fixed. The replacement calculation of
Corollary~\ref{w39:combined} and \cite{w39:Supplement} gives the
reference product. Its initial simultaneous field action is
$\delta$, by the even multiplicity.

Write $D$ for the dual test companion, $B=P_D$. The comparison
with the repeated reference uses the same powers-frame calculation
as Section~\ref{w39:wildsection}. At cut one all weights are integral,
so the strict phases cancel the graph pointwise. Above one the
last-column difference has shift at least $-1$ by
\eqref{w39:lastshift}. Lower elimination and \eqref{w39:weakcomp}
therefore cancel the change of graph on the entire weak rectangle.
In the forward translation the scalar $B(\beta)$ cancels. Write
\[
       g=B(\beta+S)/B(\beta)=1+\sum_{i\ge1} u_i S^i .
\]
For $y>1$, $v(u_i)\ge\lceil iy\rceil$ and every increment
has shift $>1$, killing both principal characters. In the reverse
translation the quotient is
\begin{equation}\label{w39:quarticreverse}
       \prod_{\nu=1,\sigma}
        \left(1+\sum_{j=1}^4 c_j^\nu(D-\beta^\nu)^{-j}\right).
\end{equation}
The terms have shift $\ge1+j(y-1)$. All but the first are
invisible against $D$, as are products of two increments.
The $j=1$ term gives precisely the trace canceled by the monic
change, since $D(D-\beta^\nu)^{-1}$ is one modulo positive
shift. The increments stay strict through a weak factor since
commutators increase the shift. This proves the higher assertion.

For $y\le1$ off coincidence we have $v(u_i)\ge i$ and
$g=\widetilde f_P(tS)$ to the precision of the two actions.
For the norm, factor $B$ into roots $\lambda_i$ over a splitting
field. Directly,
\[
  \det_K g=\prod_i
            \left(1+\sum_{j=1}^4 c_j(\lambda_i-\beta)^{-j}\right).
\]
Each summand has valuation at least one. Reducing after division
by $t$ gives the first principal coefficient
$\sum_{i,j} h_j/(d+b_i)^j$. This computation avoids lifting
the individual roots from their residues. The reverse quotient
\eqref{w39:quarticreverse} is strict. Its trace against $D$ gives
the sign of $\sum_{i,j} b_i h_j/(d+b_i)^j$, by taking the
matrix trace of each rational function, including on repeated
grades. The monic phase contributes $m h_1$ inside the trace.
Consequently the exponent of the combined residue sign is
\begin{equation}\label{w39:quartictrace}
 d\sum_{i,j}\frac{h_j}{(d+b_i)^j}
 +\sum_{i,j}\frac{b_i h_j}{(d+b_i)^j}+m h_1
       =\sum_{j=2}^4 h_j p_{j-1}(f_P).
\end{equation}
The forward $\theta$ action supplies the remaining factor in
\eqref{w39:quarticH}. This proves the proposition.
\end{proof}

\subsection{Reading the disjoint correction over the ground field}
The same three coefficients can be recovered from binary data.
For the four polynomials $Z,Z+1,Z^3+Z+1,Z^3+Z^2+1$ the triples
of coefficients of $f_P$ are respectively
\[
          (d^2,0,0),\quad(d,0,0),\quad
          (1,1,d^2),\quad(1,1,d).
\]
These generate the group. The first two span the first coefficient,
and their squares span the second. The quotient of the last two
has only the cubic coefficient $1$. For the other cubic direction,
multiply the first three and clear the resulting quadratic
coefficient by the squares. The cubic coefficient remains $d^2$.
In each case the first two exponents may range from zero to three
and the last two from zero to one, giving $64$ distinct products.
The two cubics can be realized by regular unramified line inductions.
With $\delta(t)=1$, the fourth power of the standard value gives
$\delta([d])^{-1}$ since $J_4(k)$ has exponent four and
$\psi_K(4\beta)=1$. This fixes the reference for these probes.
The probes determine the correction on disjoint tests. They
need not distinguish interiors having the same character.

\subsection{An extended type for the full interiors}\label{w39:fullinterior}
We give the argument for the matching digit. The detailed
powers-frame and projector checks are in
\texttt{S82-coincident}, \S\S1--5. First assume that the interior
has a full parameter field $L=K[S]$ of degree four. There are
four possibilities, with $e,f$ denoting ramification index and
residue degree over $K$. The last line uses a minimal quadratic
approximation $w$ and its polynomial $Q_w$ over $K$.
\[
\begin{array}{cccl}
 a&e&f& \text{interior basis}\\
 \hline
 1&4&1&1,S,S^2,S^3\\
 3&4&1&1,S,S^2,S^3\\
 2&2&2&1,S,S^2,S^3\\
 2&4&1&1,S,Q_w(S),S Q_w(S)
\end{array}
\]
The weights in the first three rows are $-ja/4$, $0\le j<4$.
In the last they are $0,-1/2,-3/4,-5/4$. We use here the
second-layer classification of \cite{w39:QuarticNotes} over $K$.

Write $\mathfrak a_s$ for shifts at least $s$ and
$\mathfrak a_{s+}$ for shifts strictly greater than $s$.
Let $H_K,J_K$ be the interior positive groups. The ground groups
and strict character are
\[
\begin{aligned}
 H&=H_K(1+\mathfrak a_{1/2+}),&
 J&=J_K(1+\mathfrak a_{1/2}),\\
 \theta_A|_{H_K}&=\theta_R(\rho\circ\det_K),&
 \theta_A(1+v)&=\psi_F(\operatorname{tr}_F Av)
                   \quad(v\in\mathfrak a_{1/2+}).
\end{aligned}
\]
Indeed every ground map is a sum of a $K$-linear map and a
$\sigma$-semilinear map. Commutation with $\beta$ on the latter
lowers the shift by exactly one. All interior changes have
smaller depth, so after the first cut the recursion is the
interior one, twisted on the centralizer by $\rho\circ\det_K$.

Normalize the operators at shift $1/2$ by removing the linear
trace of $A$ as in Section~\ref{w39:wildsection}. Their multiplication
law on the grade has multiplier
$\psi_F(\operatorname{tr}_F\beta v v')$. The linear part acts by
the second determinant term, trivial on triangular shears.
The semilinear part pairs opposite residue layers a half-step
apart. Its commutator on each pair of directions is the sign of
\[
             \Tr_{k/\F_2}\big((d-d^\sigma)
                               \operatorname{tr}(b c^\sigma)\big).
\]
The pairing is perfect. Mixed terms have trace zero. The interior
positive group commutes with these normalized semilinear operators,
since it acts trivially on the grade. This gives the tensor of the
twisted interior action and the representation by translations
and sign multiplication in the new directions.

For a field translation use the intertwiner $I$ given by a
permutation of coordinates and the positively normalized Fourier
transform when the two directions interchange. To verify that these
intertwiners multiply, choose one full direction per pair and
take its unit fixed vector. The possible choices give products of
delta functions at zero and normalized constant functions.
They have positive pairwise overlaps, so specifying one phase
fixes them all. This proves the group law. In a total order of
the coordinates the upper directions in one slot and the other
are annihilators. Their fixed vector is a normalized subspace
indicator. Its translates under $I$ are again nonnegative subspace
indicators, with strictly positive overlap, since all contain zero.

Write $\Lambda_R$ for the interior extension and use on $L^\times$
\begin{equation}\label{w39:quarticextension}
   \Lambda(a_0)=(-1)^{v_K(N a_0)}\rho(N a_0)
                     \Lambda_R(a_0)\otimes I(a_0),
       \qquad N=\norm{L/K}.
\end{equation}
This agrees on the intersection $U_L^1$, since $I$ is trivial
there. Compactly induce from $L^\times J$. The center is
$\delta|_{F^\times}$. In the powers frame, replace successive
pairs by the monic blocks $P_\beta(A)^j(1,A)$, where
\[
             P_\beta(A)=S(\beta-\beta^\sigma+S).
\]
Their leading identifications are the interior powers with the
scaling $(\beta-\beta^\sigma)^j$. In the last row first use
$P_{\beta+w}(A)$ and then the two inner pairs. Its leading
identification is $Q_w(S)(\beta-\beta^\sigma)^2$ with relative
error of shift at least $1/2$. The upper semilinear shears thus
give the upper fixed row, tensored with the interior Whittaker row.
The strict-intersection calculation in \texttt{S82-coincident},
\S2, checks this also for the interior quarter grade.
In particular $K^\times$ acts on this row by $\delta$.
The sign and $\rho$ in \eqref{w39:quarticextension} are trivial on
fourth powers. The two hypotheses of Proposition~\ref{w39:quarticsplit}
follow.

\subsection{Comparison at the matching digit}\label{w39:matchedquarter}
Put $V=Q^\vee$ and write $D=\beta+C$ for the dualized test
parameter, with $C=0$ for a tame line. First take $V$ a line
or a quadratic of Swan one. Use \eqref{w39:quarticextension} for
the test as well. For a line this is the usual unramified sign.
For a quadratic the same construction has interior rank two.
For clarity, the comparison that identifies this latter choice
with the supplied rank-four test can be made before using it.
Against a matching line induction the two translations have
valuations $-3/2,-3$. The opposite fixed-line calculation of
Section~\ref{w39:wildsection} now has one nonidentity conjugate.
The half-grade in the first reverse reading is lower, the second
reading is strict, and both signs in \eqref{w39:quarticextension}
have odd exponent. They cancel. Factoring the two polynomials
over $K$ gives the matching and crossed factors over $K$,
with the same monic phase as below. Against every other test
through rank two use Proposition~\ref{w39:quarticsplit} in interior
rank two, with \eqref{w39:wildend} for the arithmetic identity.
This gives the prescribed partner by local converse in rank four.
In particular this check permits the choice $C=w$ in a close
meeting.

\begin{lemma}\label{w39:graphquartic}
With these normalizations the ground split phase equals the
product of the two split phases over $K$ in
\eqref{w39:quarticmackey}. The Swan conductor is
$2(4r+\Sw_K(R\otimes Q))$.
\end{lemma}
\begin{proof}
Write $Q_A,Q_D$ for the polynomials over $K$, retaining the
scalar twists in both factors. The ground translations are
\[
 T=P_D(A)=Q_D(A)Q_D^\sigma(A),\qquad
 B=P_A(D)=Q_A(D)Q_A^\sigma(D).
\]
Thus the two translations factor into the aligned and crossed
translations, transporting the second crossed one by $\sigma$.
The two $K$-determinants have the same valuation by the resultant,
so the two signs in \eqref{w39:quarticextension} cancel.
The crossed translations are scalar powers of
$\pm(\beta-\beta^\sigma)$ times principal units on their
respective fields. Their interior actions are scalar. The monic
phases multiply by trace transitivity. The crossed graph over
$K$ is strict at one. The linear and semilinear rectangles over
$F$ are orthogonal for the trace pairing. On the former the
volume exponent over $K$ is the aligned pair Swan. On the latter
the opposite half bounds have total width one on each of $4r$
entries. This proves the conductor assertion by
\cite[(7.6)]{w38:R} and the residue degree two.

We detail the remaining phase comparison, since the determinant
of a translation alone does not fix it. Let $L'$ send the powers
of $A$ to the corresponding powers of $D$ as in
\cite[(7.11)]{w38:R}. Use the current monic blocks at separation.
Except at the last quadratic approximation the interior cut $b$
is the larger interior level. The defect $DL'-L'A$ has shift
at least $-b$ by monic division, hence so does $[\beta,L']$,
by subtracting the interior multiplications. Thus $L'$ is linear
on grades, and the shears satisfy the bimodule bound at the
actual predecessor. This use of the commutator avoids requiring
the change of frame itself to lie in $J$.

For $b=1/2,3/4$ the weak rectangles start at shift at least
$1/2$ and the interior bound $b/2$ is strict by the respective
grids. Put $p=xL'$ and $q=L'x$ for the reverse variable $x$.
Choose the lower fixed vectors in the new factors. After removing
linear traces, each first reading has phase
$\psi_F(-\operatorname{tr}_F\beta p_+p_-)$, where the subscripts
mean the upper and lower parts on the half grade. This follows
by upper before lower elimination. The same reading applies
to the second row before inversion because the second translation
preserves its directions. Indeed for a quadratic test the
valuation is $-4-4b$, an integer. A line has no half grade.

For moving weights, upper elimination gives the Whittaker
multiplier. The strictly lower moving entries gain at least
$1/4$ on returning to the initial cut and give only a linear
trace there. The unchanged diagonal blocks retain their half
grades. In the fourth row of the interior table use the ordered
$Q_w$-blocks also at $1/2$, since the change back to ordinary
powers may act on grades. On block lower triangular intersections
the second determinant term is the sum of the terms of the
unchanged diagonal blocks. This is the strict character agreement
needed in \cite[(7.4)]{w38:R}. The detailed elimination and
projector check is in \texttt{S82-coincident}, \S4.

After inversion on the second side, the quadratic inverse term
changes the order of the two portions. The graph cancels the
linear phases. The remaining multiplier is
\[
        \psi_F\big(\operatorname{tr}_F\beta
                        (-p_+p_-+q_-q_+)\big).
\]
The linear contribution cancels by cyclicity, equivalently by
$\det(1+xL')=\det(1+L'x)$. Mixed traces vanish. Every surviving
semilinear product uses one source column from each of two
opposite layers, since $L'$ preserves layers on grades.
The sum is positive. Indeed summing in one variable of the
resulting bilinear form gives zero or the full cardinality,
and the other variable can be zero. All overlaps at the forward
translations are positive in the new factors.

At $b=1/4$ linear increments can start at $1/4$. For Swan one
against a line the ground reduction differs from the interior
projection to the constant coefficient by shift at least $3/4$.
The resulting error has shift at least one and its linear term
cancels. The semilinear half grade maps the first coordinate
to the third and fixes the lower vector. There is no half
grade on the line.

The other quarter cut is over $\beta+w$ in the last row.
Here the two reductions differ by shift at least $1/2$,
by the preceding block comparison. Write $x=x_0+x_1$ with
linear and semilinear shifts at least $1/4,1/2$. The increment
error has shift at least $3/4$. After removal of the linear
trace the only possible error product cycles onto the test,
where $L'_Kx_0$ has shift at least $1/2$ by the half-integral
grid. Its trace against $\beta$ is trivial since
$3/4+1/2>1$. With $L'_K$ in place of $L'$ the linear part
is the full interior integral, including its weak action.
Terms with just one semilinear factor have zero trace, and
two with a further positive increment are too deep. On the half
grade $x_1$ reaches only the first quadratic block.
Now $B$ has valuation $-4-3/2$ since the aligned pair Swan
is three. This reverses the second directions. Use the upper
vector in the second slot. After inversion the second term
is $+\operatorname{tr}_F\beta q_+q_-$ and cancels the first
one pointwise on that block. This proves the phase comparison
also at the closer meeting.
\end{proof}

If the test interior is tame of rank two, replace it by the
two line tests with interiors $\id,\det Q$ by the disjoint-class
calculation of \cite[Lemma 18.17 and Proposition 18.19]{w38:R}.
The wild interior of $X$ is nontrivial, whereas on this test
only the digit remains on wild inertia. Hence this use of
replacement is disjoint even at a matching digit. This completes
the full-interior calculation.

\subsection{The eighteen repeated interiors}\label{w39:repeat18}
Here $R=D_0\otimes\tau$ with $D_0$ a quadratic of Swan one
over $K$ and $\tau$ a regular tame induction of rank two.
Fix a lift $D_0$ for each of the three affine digits.
Put $\eta=\rho D_0$ and
\[
        Z=\Ind_{K/F}\eta,\qquad
        Z'=\Ind_{K/F}(\eta\det\tau).
\]
There are six regular pairs of residue characters per digit,
since fourth powers on the fifteen labels fix three.
Use the one-copy extended type just identified in rank four.
On the repeated type take the prescription of
\cite[(21.1)--(21.2)]{w38:R} with wild dimension two and
multiplicity two. Explicitly the residue label is the norm
lift of the one-copy label times the square of the residue
character defining $\tau$. The field scalar is the square of
the one-copy scalar times $(\det\tau)\circ\norm{L_0/K}$,
where $L_0$ is the quadratic parameter field over $K$ for
$D_0$. We measure these scalars relative to the operators $T_1$
and $T_2$ of \cite[pp.~153--154]{w38:R}, respectively for one and
two copies. The quadratic residue correction is trivial here.
A tame change of $D_0$ acts on \eqref{w39:quarticextension} by
the corresponding field norm, so the prescriptions agree for
different presentations. The center follows by transfer.

For a disjoint wild orbit the replacement argument reduces the
claim to the two factors for $Z,Z'$. On the arithmetic side the
tame difference $\tau-\id-\det\tau$ has rank zero and trivial
determinant. On the split side the two simultaneous field actions
multiply to the specified repeated action, so the quotient
character of \cite[Proposition 18.18(iii)]{w38:R} is trivial.
The needed one-copy comparisons off the leading orbit are exactly
the interior rank-two version of Proposition~\ref{w39:quarticsplit}
and \eqref{w39:wildend}. Here a degree-four test digit over $\F_2$
can give degree-two sectors over $k$. After lower residual removal
use the regular quadratic detector over $K$ in each such sector.
This is a rank-two against rank-two comparison by
\cite[Th.\ 25.2.21]{w38:Q}. The split scalar cut one gives
the trace of the reciprocal by \eqref{w39:wildsign}, so no extraction
from an even unramified power is needed.
At a matching digit the tame test interior
reduces to lines as above. A wild quadratic test interior on a
different affine digit meets at $1/2$ over $K$. The ordinary
half-cut proof of Lemma~\ref{w39:graphquartic} applies with two
coordinates on each side. The graded quadratics are coprime,
the second translation has valuation $-2-2(1/2)=-3$,
and there is no moving weight. The two remaining interior
comparisons are quadratic against quadratic, supplied by
\cite[Th.\ 25.2.21]{w38:Q}. This accounts also for the altered
one-copy factor.

On the same wild orbit the test has precisely one copy and
the same quadratic affine label up to a tame twist. Conversely
that label gives the same class on both sides, by the minimal
quadratic classification and the one-copy identification above.
Use the common-orbit calculation of
\cite[Th.\ 16.2, \S21]{w38:R} with multiplicities $(2,1)$,
as in \cite{w39:QuarticNotes}. We specify the degree dependence.
In the proof of Proposition 21.8 we may take $D=N=K$ in that
paper's notation since $K/F$ is unramified Galois. Over $K$ the
lift with parameter $\beta+C$, where $C$ is the interior parameter
for $D_0$, twists the interior type by $\rho\circ\det_K$.
The adjoint calculation uses $\eta$ with
its dual and tame twists over $K$. The other component uses
$\eta$ and the conjugate line of wild dimension two. Both
comparisons have ranks $(2,2)$. Proposition 21.5 and the
finite calculation of \S21.7 take multiplicities two and one.
The common normalization cancels after dualizing the second
factor. The remaining residue substitution is squaring,
which preserves the binary trace. The prime values agree by
residue degree one of $L_0/K$, and Proposition 21.9 supplies
the additive rescaling. This uses the indicated proof with
these inputs, without invoking the rank-bounded conclusion
of Theorem 21.2 in degree eight. In particular there is no
disjoint replacement across the common orbit.

\subsection{Scope and separation of lifts}
\begin{theorem}\label{w39:allquartic}
Under the indicated smaller comparisons, Fourier and transfer
results, and the type and integral calculations used above, the
proposed partner for each of the $288$ families has the required
pair factors against all irreducible tests through rank four,
of arbitrary conductor.
\end{theorem}
\begin{proof}
For full interiors use Propositions~\ref{w39:quarticarith}
and \ref{w39:quarticsplit} and Lemma~\ref{w39:graphquartic}, with
the smaller comparisons over $K$. For the repeated cases use
Section~\ref{w39:repeat18}. The pair Euler factors are one by
unequal ranks. The disjoint pair Swan conductors are $8m$
at or below level one and $8my$ above it. At coincidence
they are given by Lemma~\ref{w39:graphquartic}, also by Mackey
decomposition for the repeated cases. This restores the full
epsilon functions by shifts and the matched centers.
\end{proof}

The following table gives the independent count and a test for
the unramified ambiguity. Write $t_R$ for the number of unramified
self-twists of $R$. It doubles under induction because the digit
has degree two. There are $4/t_R$ centered lifts per family.
The line column uses a matching orbit with tame line interior.
The last column gives the pair Swan at a matching orbit with
quadratic Swan-one interior, taking the contact label when one
exists.
\begin{center}
\begin{tabular}{lrrrr}
\toprule
Interior & Families & Lifts & Line & Quadratic\\
\midrule
Swan one & 9 & 36 & 10 & 24\\
Swan two, $t_R=1$ & 27 & 108 & 12 & 22\\
Swan two, repeated & 18 & 36 & 12 & 20\\
Swan two, full with $t_R=2$ & 90 & 180 & 12 & 24\\
Swan three & 144 & 576 & 14 & 28\\
\midrule
Total & 288 & 936 &&\\
\bottomrule
\end{tabular}
\end{center}
Indeed the odd Swan counts are $3^2$ and $3^2\cdot4^2$.
At Swan two the torsion-one count is $3^2(4-1)$.
The pairs upstairs consist of a nonzero digit and a tame
character over $\F_{16}$. Fourth powers on the digit and the
dual action on the character give $(225-9)/2=108$ regular
pairs. Of these $3(15-3)/2=18$ have descended digit.
For the remaining $90$ the contact label cannot descend.
These are the counts of \cite{w39:QuarticNotes}. For the Swan-three
row the finite labels consist of the three tame determinants and
the $4^3-4^2=48$ primitive characters of $J_4(k)$. Indeed, after
the determinant normalization, the inverse Fourier line has Swan
three and trivial tame part, as in \texttt{S82-arithmetic},
\S\S2--3. Its restriction to principal units therefore determines
it up to unramified twist. Invertibility of the transform and the
count $144=3\cdot48$ give the labels.

A centered shift of prime value $\zeta_8^i$ changes a phase by
$\zeta_8^{i\,\Sw}$. The line separates all lifts except on the
second row. On that row the contact test has residual pair Swan
three and hence ground exponent $2(8+3)=22$. This distinguishes
all four shifts. This calculation gives ratios relative to an
initial lift. The absolute matching factor uses
\eqref{w39:quarticmackey} and the two interior comparisons.


For the $27$ families with $t_R=1$ at Swan two, we plot the
phase ratios for the four lifts in Figure~\ref{w39:fig:contact-phases}.
\begin{figure}[htbp]\hypertarget{w39:figure.8}{}
\centering
\begin{tikzpicture}[plate,x=1pt,y=1pt]
  \foreach \a in {0,160}{
    \begin{scope}[shift={(\a,0)}]
      \draw[guide!55,thin] (-32,0) -- (32,0) (0,-32) -- (0,32);
      \draw[ink] (0,0) circle[radius=32pt];
    \end{scope}
  }
  \node[text=ink] at (0,61) {Line test};
  \node[text=ink] at (160,61) {Contact test};
  \node at (0,-62) {$\zeta_8^{12j}=(-1)^j$};
  \node at (160,-62) {$\zeta_8^{22j}=\zeta_4^{-j}$};
  \draw[rust,line width=1pt,-{Stealth[length=5pt]}]
    (0:32pt) arc[start angle=0,end angle=164,radius=32pt];
  \foreach \a/\lab/\pos in {0/{0,2}/right,180/{1,3}/left}{
    \fill[rust] (\a:32pt) circle[radius=3pt];
    \node[\pos=4pt] at (\a:32pt) {$\lab$};
  }
  \begin{scope}[shift={(160,0)}]
    \draw[sea,line width=1pt,-{Stealth[length=5pt]}]
      (0:32pt) arc[start angle=0,end angle=-74,radius=32pt];
    \foreach \a/\lab/\pos in {0/0/right,270/1/below,180/2/left,90/3/above}{
      \fill[sea] (\a:32pt) circle[radius=3pt];
      \node[\pos=4pt] at (\a:32pt) {$\lab$};
    }
  \end{scope}
\end{tikzpicture}
\caption{For shifts of prime value $\zeta_8^j$, the line test
records only the parity of $j$. The contact test reaches all
four phases in clockwise order, starting at $1$ on the right.}
\label{w39:fig:contact-phases}
\end{figure}
\subsection{The conditional rank-eight comparison}
\begin{corollary}\label{w39:inventory}
Let $F$ have residue field $\F_2$ and assume the hypotheses of
Section~\ref{w39:dependencies}. For each irreducible $X$ of $W_F$ of
rank eight and Swan conductor eight, the construction gives a
supercuspidal $\Pi_X$ of $\GL_8(F)$ with central character $\det X$.
The same $\Pi_X$ works for every irreducible $Y$ of $W_F$ of rank
one through four, with no restriction on its conductor. For every
nontrivial additive character $\psi$ of $F$ we have
\begin{align*}
 L(s,X\otimes Y)&=L(s,\Pi_X\times\Pi_Y)=1,\\
 \eps(s,X\otimes Y,\psi)&=\eps(s,\Pi_X\times\Pi_Y,\psi).
\end{align*}
\end{corollary}
\begin{proof}
For the $291$ scalar families apply Proposition~\ref{w39:twist} to the
earlier partners. The $60$ quadratic-digit families with tame
residual use the replacement and common-orbit comparisons in
\cite{w39:Supplement}. Corollary~\ref{w39:combined} gives the other
$360+7,650$ tame residual families. For the wild residuals use
Theorems~\ref{w39:wildcomparison} and \ref{w39:allquartic}, respectively
for $675$ and $288$ families. By Table~\ref{w39:counts} this exhausts
the $9,324$ families. In each case the construction fixes the
partner before choosing the test. The matched conductors and
centers give the same unramified shift and additive change laws.
Thus the unitary comparisons yield the stated identities.
\end{proof}

This result concerns a single rank and Swan conductor. The
prime-power hypotheses in \cite[Th.~B]{w38:R} require comparisons
in further degrees and over further fields.

\section{From finite data to local representations}\label{w39:formal}
For the conductor calculation, the orthogonality and translation identities and the digit test we use the finite models. The rank-eight obstruction uses the specified standard root. For the comparison of ratios

we assume the stated polarization laws, agreement of the weights
at the specified shifts, and nonvanishing of the two unshifted
sums.

In degree eight we prove coverage and
uniqueness for all $7{,}650$ indexed rows. To read these indices
as tame characters we use Section~\ref{w39:octic}. The passage
from calibration on generators to the full calculation requires
the prescribed norm maps, generation, binary probe values, torsion,
and the unramified change law. We also verify the inverse in
Section~\ref{w39:wildinverse} in the finite observation model and
the relative shifts under the stated conductor rules. The absolute
coincident values still require the interior local factors.

We give the precise results for the finite models in the \hyperlink{kmformal}{guide to the formal proofs}.
The construction of the local fields, the equivalence of towers,
the Tate formula, the Fourier and split integral identities, and
the identification of the correspondences require the mathematical
arguments and inputs given above. The supplementary Swan-eight
calculations remain subject to review.

\subsection*{Reproducibility}
The original archive contains the sources, dependency report, tables,
and earlier calculations. The review of the arguments and code was internal.

\bookmark[level=2,dest=w39:figure.1]{Guide to the figures}
\bookmark[level=3,dest=w39:figure.1]{1. Which unit layers must match}
\bookmark[level=3,dest=w39:figure.2]{2. Two depths in the Tate sums}
\bookmark[level=3,dest=w39:figure.3]{3. Squaring chains and primitive characters}
\bookmark[level=3,dest=w39:figure.4]{4. Recovering the eight centered lifts}
\bookmark[level=3,dest=w39:figure.5]{5. Why the two trace phases cancel}
\bookmark[level=3,dest=w39:figure.6]{6. Norm descent and the fifth power}
\bookmark[level=3,dest=w39:figure.7]{7. How a matching digit lowers the Swan conductor}
\bookmark[level=3,dest=w39:figure.8]{8. Separating four lifts by their phases}

\KMfinish
\KMstart{40}
\def\KMchap{40}\def\KMguide{kmpart9}\def\KMpart{IX}\def\KMrunning{Fourier identities and rank eight}\def\KMbridge{The scalar part of the comparison in \hyperlink{work39}{Chapter~39} leads from Swan conductor eight to conductors two and five. In the second case a Fourier step reveals a tame cubic cover. We compute the effect of such a step on Weil root numbers, including the change of normalization.}
\def\chaptername{Chapter 40\space\textperiodcentered\space\S}
\KMarticle
\KMreset{corollary}
\KMreset{definition}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{remark}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother


\colorlet{sea}{KMteal}
\colorlet{rust}{KMrust}
\definecolor{guide}{gray}{0.2039}
\tikzset{plate/.style={font=\small,line cap=round,line join=round,>=Stealth,
    every node/.style={inner sep=2pt},line width=.65pt}}

\definecolor{ink}{gray}{0}

\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdfauthor={Komorebi P.},pdfdisplaydoctitle=true,pdftitle={Rank-eight local Langlands comparisons and a Fourier identity for local factors}}
\allowdisplaybreaks[2]
\setlength{\emergencystretch}{2em}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\F}{\mathbf F}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Sw}{\operatorname{Sw}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\ind}{\operatorname{Ind}}
\newcommand{\eps}{\varepsilon}
\newcommand{\FT}{\mathcal F}
\newcommand{\one}{\mathbf 1}
\newcommand{\pp}{\mathfrak p}
\newcommand{\OO}{\mathcal O}
\newcommand{\ph}{\operatorname{ph}}

\newcommand{\Fr}{\mathrm{Fr}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\muunit}{\boldsymbol\mu}
\title[Rank-eight comparisons and a Fourier identity]{Rank-eight local Langlands comparisons\\ and a Fourier identity for local factors}
\author{Komorebi P.}
\date{December 30, 2026}
\newcommand{\stephead}[1]{\par\smallskip\noindent\textit{#1.}\enspace\ignorespaces}
\newcommand{\figtext}[1]{\textcolor{ink}{#1}}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother
\makeatletter
\@ifundefined{color@ink}{}{\colorlet{ink}{black}}%

\ifdefined\hypersetup\hypersetup{hidelinks,colorlinks=false,linkcolor=black,citecolor=black,urlcolor=black}\fi

\makeatother

\KMbegin

\hypertarget{work40}{}\label{work40}\pdfbookmark[1]{40. Rank-eight local Langlands comparisons and a Fourier identity for local factors}{workmark40}

\maketitle
\begin{abstract}
We give local constructions at Swan conductors two and five over
fields with two residue elements, relative to the inputs of
\hyperlink{work38}{Chapter~38}. At Swan two, a quadratic twist forces the
exceptional pair conductor, and two nonzero coefficients in the
Rankin--Selberg integral determine the other conductors and phases.
At Swan five, a tame cubic cover after one Fourier step gives a
common parametrization for sixteen families. We explain how these
comparisons enter the scalar part of the Swan-eight problem. We also
derive a one-step identity for ordinary Weil root numbers at slopes
below one over the binary residue field, including a common normalization for the four
quartic tests at Swan six. With the additional local calculations
in the accompanying notes, the conditional assembly covers all
$9324$ inertial families in rank eight at Swan eight.
\end{abstract}
\raggedbottom
\section{Two comparisons below the scalar digit}

Let $F$ have residue field $\F_2$ and prime element $t$.
We use complex coefficients, geometric reciprocity and an additive
character $\psi$ trivial on $\pp_F$ and nontrivial on $\OO_F$.
Write $\nu_z(t)=z$ for the unramified character and $W$ for the
central epsilon value on unitary rows. Centering means making
the determinant or central character trivial. At level less than
one it suffices to set its value at $t$ equal to one. We call an orbit under
unramified twists a \emph{family}. The order of the group of
unramified self-twists is its \emph{torsion number}.

\begin{theorem}\label{w40:th:main}
Take the hypotheses and local results of \cite[Theorem 1.4 and
Corollary 19.1]{w40:RC}, including the lower comparisons, the split
integral formulas, local count, Fourier identities and transfer.
At rank eight and Swan conductor two or five there is a bijection
from irreducible Weil representations to supercuspidals preserving
determinant as central character and commuting with unramified
twists. The ordinary $L$- and epsilon factors agree against
the prescribed tests of ranks one through four at every conductor.
\end{theorem}

The comparison is conditional on those inputs, including the
hypotheses PP1--PP3 in the lower-rank construction cited in
\cite{w40:RC}. We use no separate matching assumption in either of
the two layers. Our arguments refine the working notes \cite{w40:Notes}.
These two layers account for the columns at Swan conductors two
and five in Corollary~\ref{w38:cor:eight} of \hyperlink{work38}{Chapter~38}.
We retain the setting of \cite{w40:RC} throughout.

\begin{corollary}\label{w40:cor:gain}
Under the same inputs the construction at rank eight and Swan
eight covers $9156$ of the $9324$ inertial families. For the
bijection of \cite[Corollary 19.3]{w40:RC} the remaining comparison
inputs can be confined to Swan four and six.
\end{corollary}
\begin{proof}
The scalar break-one twist permutes rows and allowed tests
compatibly. Twisting back separates the preimages by Swan conductor,
using the rank-one comparison for the nonscalar part. The separate
hypothesis through rank seven for the finite table is unchanged.
Counting the added families by lower Swan gives
\[
 \underbrace{9135}_{\text{already covered}}
       +\underbrace{5}_{\mathrm{Swan}\ 2}
       +\underbrace{16}_{\mathrm{Swan}\ 5}=9156,\qquad
 9324-9156=\underbrace{(73-3)}_{\mathrm{Swan}\ 4}
             +\underbrace{98}_{\mathrm{Swan}\ 6}.\qedhere
\]
\end{proof}

\section{The five families at Swan two}\label{w40:sec:two}
Let $D$ be the quartic Swan-one row with center or determinant
one and $W(D)=1$. On each side it is unique and self-dual by
the coprime count, unramified covariance and duality. For a centered
row $X$ of rank eight and Swan two put
\[
       s=\Sw(X\times D),\qquad W=W(X),\qquad G=W(X\times D).
\]
Here $\times$ includes tensor product on the Weil side. For unequal
supercuspidal ranks the pair Swan is the ordinary conductor less
the rank product, and both Euler factors are one.

\begin{proposition}\label{w40:pr:two}
On either side the data $(s,W,G)$ classify the centered rows
without repetition. The following table gives their complete range.
\begin{center}
\begin{tabular}{cccll}
\toprule
$s$ & Families & Lifts & Free coordinate & Other coordinate\\
\midrule
6 & 1 & 4  & $W^4=1$    & $G=-W^3$\\
7 & 1 & 8  & $G^8=-1$   & $W=-G^{-2}$\\
8 & 3 & 12 & $W^{12}=1$ & $G=W^{-4}$\\
\bottomrule
\end{tabular}
\end{center}
\end{proposition}

This gives the Swan-two assertion of Theorem~\ref{w40:th:main}.
The twist $\nu_z$ preserves centering precisely when $z^8=1$.
Its effect on the two phases is
\[
        (W,G)\longmapsto(z^2W,z^sG),\qquad z^8=1.
\]
For example, at $s=7$ the twist $z=-1$ fixes $W$ and reverses
$G$. At $s=8$ it is $W^4$ that distinguishes the three families
in Figure~\ref{w40:fig:circles}.
Matching triples therefore descends from any choice of centering
twist. All quartic tests of Swan one are unramified translates of
$D$. Proposition 19.4 of \cite{w40:RC} gives every other test. In
particular the intervening cubic sign is $(-1)^{[s=8]}$.
Unramified covariance restores the full epsilon functions, also
for nonunitary twists. We prove the proposition in stages.

\begin{figure}[ht]\hypertarget{w40:figure.1}{}
\centering
\begin{tikzpicture}[plate,x=1cm,y=1cm]
\foreach \p/\n/\col/\m/\s in {0/4/ink/1/6,4.65/8/rust/1/7,9.3/12/sea/3/8}{
 \begin{scope}[shift={(\p,0)}]
 \node at (0,1.52) {$s=\s$};
 \draw[guide!40] (0,0) circle (1.02);
 \pgfmathtruncatemacro{\last}{\n-1}
 \foreach \i in {0,...,\last}{
  \pgfmathtruncatemacro{\grp}{mod(\i,\m)}
  \ifnum\grp=0 \def\c{\col}\else\ifnum\grp=1 \def\c{ink}\else\def\c{rust}\fi\fi
  \ifnum\s=7 \pgfmathsetmacro{\ang}{22.5+360*\i/\n}
     \pgfmathsetmacro{\next}{\ang-45}
  \else \pgfmathsetmacro{\ang}{360*\i/\n}
     \pgfmathsetmacro{\next}{\ang+90}\fi
  \draw[->,\c,shorten >=3.1pt,shorten <=2.7pt] (\ang:1.02)--(\next:1.02);
  \fill[\c] (\ang:1.02) circle (2pt);
 }
 \ifnum\s=7 \node[fill=white] at (0,0) {$G$};
 \else \node[fill=white] at (0,0) {$W$};\fi
 \end{scope}
}
\end{tikzpicture}
\caption{The centered lifts on their free coordinate circles.
Each arrow twists by $\nu_{\exp(2\pi i/8)}$. The last circle has
three disjoint four-cycles, distinguished by $W^4$. Crossings of
edges are not lifts.}\label{w40:fig:circles}
\end{figure}

\subsection{Arithmetic exhaustion}
Work first in characteristic two with the constant-coefficient
sign character. The three successive local Fourier equivalences
of \cite[\S\S 3, 5, 7]{w40:RC} send $X$ through ranks $6,4,2$
at Swan two, and $D$ through ranks $3,2,1$ at Swan one. For the
terminal rows $X',D'$ the equal-level Swan recursion gives
\[
                   s-8=\Sw(X'\otimes D')-2 .
\]
These equivalences commute with unramified twists. The last digit
of $D'$ is one. We recover $s$ by adding six to the terminal
pair Swan, as in Figure~\ref{w40:fig:ladder}.

\begin{figure}[htbp]\hypertarget{w40:figure.2}{}
\centering
\begin{tikzpicture}[plate,x=1cm,y=1cm]
 \node[anchor=east,text=guide] at (-.55,0.82) {Common slope};
 \node[anchor=east,text=ink] at (-.55,0) {Rank of $X$};
 \node[anchor=east,text=sea] at (-.55,-.98) {Rank of $D$};
 \foreach \i/\r/\q/\y in {0/8/4/{1/4},1/6/3/{1/3},2/4/2/{1/2},3/2/1/{1}}{
  \pgfmathsetmacro{\p}{\i*2.74}
  \draw[guide!48,densely dotted] (\p,.47)--(\p,-1.28);
  \node at (\p,.82) {$\y$};
  \foreach \Y/\val/\col in {0/\r/ink,-.98/\q/sea}{
    \node[fill=white,text=\col,draw=\col,circle,minimum size=16pt] at (\p,\Y) {$\val$};
  }
  \ifnum\i<3
   \draw[->,ink] (\p+.39,0)--node[above,font=\footnotesize] {$-2$} (\p+2.35,0);
   \draw[->,sea] (\p+.39,-.98)--node[above,font=\footnotesize] {$-1$} (\p+2.35,-.98);
  \fi
 }
 \draw[decorate,decoration={brace,amplitude=4pt},rust] (8.65,.25)--(8.65,-1.23)
       node[midway,right=6pt] {$X'\!\otimes D'$};
 \draw[guide!45] (-3.05,-1.56)--(10.24,-1.56);
 \node[anchor=east,text=guide] at (-.55,-2.04) {Terminal Swan};
 \node[anchor=east,text=guide] at (-.55,-2.68) {Original $s$};
 \foreach \q/\z/\x/\tag in {0/6/.02/{tame},1/7/3.6/{Swan one},2/8/7.5/{quadratic orbit}}{
    \node[text=ink] at (\x,-2.04) {$\q$};
    \draw[->,rust] (\x+.25,-2.09)--(\x+.63,-2.49);
    \node[anchor=west,text=rust,font=\footnotesize] at (\x+.65,-2.22) {$+6$};
    \node at (\x+.79,-2.68) {$\z$};
    \node[text=guide,font=\footnotesize] at (\x+.79,-3.17) {\tag};
 }
\end{tikzpicture}
\caption{Three Fourier steps preserve the two Swan conductors and
lower the ranks by two and one. The repeated digit gives the first
two outcomes after stripping the common line. The quadratic orbit
gives the third.}\label{w40:fig:ladder}
\end{figure}
\stephead{Repeated digit}
If $X'$ has this same digit twice, stripping the
corresponding line leaves an irreducible rank-two row of Swan zero
or one. Each is a single inertial family, by the regular tame
orbit over $\F_4$ and the coprime count respectively. Their
self-twist orders are two and one, and $s$ is six and seven,
respectively.

\stephead{Quadratic orbit}
Otherwise the two digits form a quadratic orbit.
Fixing one of them leaves three choices of a tame line on the
unramified quadratic extension modulo unramified twist. All give
$s=8$ and self-twist order two. Here one can read the digit
decomposition directly on the last ramification group as in
\cite[\S 7]{w40:RC}. The digit spaces are lines in the quadratic case,
and the stabilizer is the Weil group of the quadratic extension.

Only the original rows, their twists by tame characters and their
products of slopes below one need length-one transfer to mixed
characteristic \cite[Propositions 2.7 and 2.11]{w38:CI}.

\subsection{The four induced families}
Let $E/F$ be unramified quadratic. The restriction $D_1$ of $D$
to $E$ stays irreducible since its Swan-one twist law excludes
a quadratic self-twist. Write $D_a$ for the same construction
in the variable $t/[a]$, $a\in\F_4^\times$, with $[a]$ the
multiplicative lift. We compute in characteristic two. Suppress
brackets in residue evaluations. The tame twisting elements of
$D_a$ are $t/a$ modulo principal units by Frobenius invariance
for $D_1$ and scaling \cite[\S 4]{w38:DH}. 

The three terminal digits are distinct. Indeed the local transforms of each have trivial
determinant on constants by the tame determinant calculation of
\cite[\S 5]{w40:RC}. Equal digits would therefore give unramified
translates, contrary to their distinct twisting elements.

\stephead{Choosing the four orbits}
Take $\theta$ tame with $\theta(t)=1$, put $\xi=\theta^4$ on
constants and choose $\nu$ unramified with $\nu(t)^4=1$. Form
\[
 X=\ind_{W_E}^{W_F}(D_a\theta\nu),\qquad
 \begin{array}{ccl}
 a=1 & \xi\ne1\ \text{modulo Frobenius} & \text{one orbit},\\
 a\ne1\ \text{fixed} & \xi\ \text{arbitrary} & \text{three orbits}.
 \end{array}
\]

The two conjugates differ
even on inertia by their twisting elements or their determinants.
Thus the induction is irreducible, centered by transfer, and
the four orbits are distinct.

\stephead{The standard phase}
By induction of the restriction we have
\[
 W_E(D_1)=W(D)\,W(D\nu_{-1})=1\cdot(-1)=-1.
\]
The induction constant has square one here and the ranks are even.
Scaling preserves the additive character. Thus on the induction
\[
                 W=-\theta(a)^{-1}\nu(t),\qquad W^4=\xi(a)^{-1}.
\]

\stephead{The pair phase}
Put $Q_{a,d}=D_a\otimes D_d$. Each is orthogonal with determinant
one since the two factors are self-dual with the same symmetry
sign. Its root is one by the characteristic-two case of
\cite[(1.4)--(1.5)]{w40:Del}. These representations have finite image,
as do the centered irreducibles by the scalar action of a power
of Frobenius and their finite determinants.

If $a\ne d$ the
terminal digits differ. The same Swan recursion gives Swan four,
the full value, hence the tensor is purely wild. Its twisting
element is $t^4/(ad)^2$. Indeed the pair of the two nonidentity
labels is Frobenius stable, so the leading unit is one. Scaling
$t\mapsto [u]t$ sends $(a,d)$ to $(a/u,d/u)$ and the element to
$[u]^4$ times itself. These substitutions cover the three pairs.
For $a\ne1$ we therefore obtain the last row of the table,
\[
      G=\theta(a)^{-2}=\theta(a)^4=\xi(a)=W^{-4}.
\]

For $a=d=1$ the same recursion gives Swan three. Wild inertia
acts irreducibly on $D_1$. Inertia acts irreducibly by the
Swan-one twist law, and the tame cyclic orbit of a wild constituent
has odd length dividing four and multiplicity one by cyclic
extension. Hence the tensor has a single invariant line and
purely wild complement. The latter has root one and twisting
element $t^3$ by Frobenius. The line twisted by $\theta$ has
root one since the nontrivial cubic Gauss sum is
$1-\exp(2\pi i/3)-\exp(4\pi i/3)=2$. Its shift exponent is zero.
Consequently $G=\nu(t)^3=-W^3$ in this family.

\subsection{The exceptional arithmetic family}
In characteristic two put
\[
 u^8=t(1+u),\qquad L=F(u),\qquad
 P=\ind_{W_L}^{W_F}\lambda,\qquad \lambda=\mathrm{AS}(1/u).
\]
Here $\mathrm{AS}$ is the sign on the roots of $x^2+x=1/u$.
The Eisenstein polynomial has derivative $t$, hence different
exponent eight. The line has Swan one and the induction law
gives Artin conductor ten. Its real model is by signed permutations.

\stephead{Separating the eight lines}
Extend constants to $\F_8$. The change of variables
\[
             v^7=t,\qquad u=vz,\qquad
             v^8 z^8=v^7(1+vz)
             \quad\Longrightarrow\quad z^8+z=1/v
\]
gives an equation of degree eight
by valuation. Its translations act transitively through wild
inertia. On the subgroup fixing $z$ and the tame field the
eight lines have classes $(z+c)^7+1$, $c\in\F_8$. Compare two
distinct labels $c,c'$ by expanding the difference in characteristic two,
\[
 (z+c)^7-(z+c')^7
   =(c+c')z^6+\underbrace{(c^2+c'^2)}_{\ne0}z^5
       +\text{terms of degree at most four}.
\]
The degree-six term reduces to degree three
modulo Artin--Schreier coboundaries. Since $1/z$ is a uniformizer,
the odd pole of degree five distinguishes the lines on wild inertia.
Transitivity now proves wild irreducibility, in particular trivial
unramified stabilizer.

\stephead{The determinant}
The permutations belong to the affine group on $\F_2^3$.
Translations and elementary transvections have respectively
four and two transpositions, so their signs are positive.
The determinant is therefore $\lambda|_{F^\times}$ by transfer.
The norm of an Artin--Schreier root gives $\lambda(u)=1$,
and nontriviality on the first unit digit gives $\lambda(1+u)=-1$.
The character is trivial on $\OO_F^\times$ since $1+\pp_F$
maps into the second principal units of $L$. Thus
\[
  \det P(t)=\lambda\!\left(\frac{u^8}{1+u}\right)
         =\frac{\lambda(u)^8}{\lambda(1+u)}=-1,\qquad
  \det P=\nu_{-1}.
\]
Applying
\cite[(1.4)--(1.5)]{w40:Del} to $P-\nu_{-1}-7\one$ yields $W(P)=-1$.
The exhaustion above forces $s=7$. We return to the choice of
self-dual lift after treating the split side.

\section{The exceptional split representation}
\subsection{Eight odd strings and a rotation}
Take a complete lattice chain with basis indexed by
$e_{i+8}=te_i$ and shift $\delta e_i=e_{i+1}$. Write
$\mathfrak P^a$ for shifts by at least $a$ grades,
$U^a=1+\mathfrak P^a$ for $a\ge1$ and
$H=\langle\delta\rangle U^1$.
We construct the representation on $H$ directly. This allows us
to dispense with identifying a first proper approximation to the
exceptional simple stratum.

On $U^2$ use the character
$\psi(\tr(\delta^{-2}Y))$ at $1+Y$. For binary digits $x_i$
let $A(x)$ act for $1+\sum_i x_iX_i$, where $X_i$ sends
$e_i$ to $e_{i+1}$ periodically and is zero on the other classes.
Modulo $U^3$ the required multiplication is
\[
               A(x)A(y)=(-1)^{\sum_i x_{i+1}y_i}A(x+y).
\]
Indeed carries in the first grade have degree at least nine.
The grade-two action is central on this quotient. Thus it
suffices to give involutions $A_i$ anticommuting at neighbors
and commuting otherwise, using the displayed cocycle to define
the ordered products.

With indices modulo four let $f_j$ be the unit vectors and
$Sf_j=f_{j+1}$. On the odd strings $v\in\F_2^4$ take
\[
 E_j|v\rangle=(-1)^{v_j}|v\rangle,\qquad
 O_j|v\rangle=(-1)^{[j=0]}|v+f_j+f_{j+1}\rangle
\]
for $A_{2j},A_{2j+1}$ respectively. The even product reads
the parity of $v$, while the four odd flips cancel in pairs
and leave a single minus sign. Thus
\[
                E_0E_1E_2E_3=O_0O_1O_2O_3=-I.
\]
The odd operators act transitively on the distinct simultaneous
even weights, proving irreducibility on $U^1$.

We construct the operator $T$ representing $\delta$ one column
at a time. Start with the uniform column and propagate by the
odd flips,
\[
      T|f_0\rangle=\frac{1}{\sqrt{8}}\!
            \sum_{\mathrm{wt}(v)\ {\rm odd}}\!|v\rangle,
      \qquad TO_j=E_{j+1}T.
\]

\begin{figure}[htbp]\hypertarget{w40:figure.3}{}
\centering
\def\signentries{0/0/1,1/0/-1,2/0/-1,3/0/-1,4/0/-1,5/0/1,6/0/1,7/0/1,0/1/1,1/1/1,2/1/1,3/1/1,4/1/1,5/1/1,6/1/1,7/1/1,0/2/1,1/2/-1,2/2/1,3/2/1,4/2/-1,5/2/1,6/2/-1,7/2/-1,0/3/1,1/3/-1,2/3/-1,3/3/1,4/3/1,5/3/-1,6/3/-1,7/3/1,0/4/1,1/4/1,2/4/-1,3/4/1,4/4/-1,5/4/-1,6/4/1,7/4/-1,0/5/1,1/5/-1,2/5/1,3/5/-1,4/5/1,5/5/-1,6/5/1,7/5/-1,0/6/1,1/6/1,2/6/1,3/6/-1,4/6/-1,5/6/-1,6/6/-1,7/6/1,0/7/1,1/7/1,2/7/-1,3/7/-1,4/7/1,5/7/1,6/7/-1,7/7/-1}
\def\shiftentries{3/0/-1,0/1/1,1/2/-1,2/3/-1,7/4/1,4/5/-1,5/6/1,6/7/1}
\begin{tikzpicture}[plate,x=16pt,y=16pt]
 \foreach \pos in {0,13}{
  \begin{scope}[shift={(\pos,0)}]
   \ifnum\pos=0
      \node[text=ink] at (3.5,2.28) {$\sqrt{8}\,T$};
      \let\values\signentries
   \else
      \node[text=ink] at (3.5,2.28) {$T^2=-B$};
      \let\values\shiftentries
   \fi
   \foreach \j/\l in {0/f_0,1/f_1,2/f_2,3/f_3,4/{\bar f_0},5/{\bar f_1},6/{\bar f_2},7/{\bar f_3}}{
      \node[font=\footnotesize] at (\j,1.10) {$\l$};
      \node[font=\footnotesize] at (-1.18,-\j) {$\l$};
      \draw[guide!33,line width=.32pt] (\j-.5,.5)--(\j-.5,-7.5) (-.5,.5-\j)--(7.5,.5-\j);
   }
   \draw[guide!50,line width=.4pt] (-.5,.5) rectangle (7.5,-7.5);
   \draw[guide!55] (3.5,.5)--(3.5,-7.5) (-.5,-3.5)--(7.5,-3.5);
   \foreach \i/\j/\v in \values{
     \ifnum\v=1 \def\col{sea}\def\sig{+}\else\def\col{rust}\def\sig{-}\fi
     \fill[\col!10] (\i-.435,-\j-.435) rectangle (\i+.435,-\j+.435);
     \node[inner sep=0pt,text=\col] at (\i,-\j) {$\sig$};
   }
   \ifnum\pos=0
      \draw[ink,line width=.9pt] (-.5,.5) rectangle (.5,-7.5) (-.5,-.5) rectangle (7.5,-1.5);
   \else
      \draw[ink,line width=.9pt] (-.5,-.5) rectangle (.5,-1.5);
   \fi
  \end{scope}
 }
 \draw[->,ink] (8.1,-3.4)--node[above,font=\footnotesize] {square}
     node[below,font=\footnotesize] {$\div\,8$} (11.05,-3.4);
\end{tikzpicture}
\caption{The odd strings in the order $f_j$, then
$\bar f_j=f_j+(1,1,1,1)$. Columns are inputs and blanks are zeros.
The marked row and column on the left have dot product eight.
After normalization this gives the marked $+1$ on the right,
so $T^2|f_0\rangle=|f_1\rangle$.}\label{w40:fig:signs}
\end{figure}
\noindent The only relation among the
flips is their full product, with the same sign on both sides,
so this prescribes every column consistently. The uniform sum
has the required $O_j$ eigenvalues. Commuting across the generators
then gives $TE_j=O_jT$. The columns are orthonormal since the
weights are distinct.

The row at $f_1$ is constant positive by the same propagation
rule (Figure~\ref{w40:fig:signs}),
so $T^2|f_0\rangle=|f_1\rangle$. For
$B|v\rangle=(-1)^{v_0}|Sv\rangle$, the operators $B$ and
$T^2$ implement the same two-step shift. Hence
\[
                        T^2=-B,\qquad T^8=B^4=-I.
\]

\subsection{The displacement of an intertwiner}
\begin{lemma}\label{w40:lem:free}
The compact induction from $H$ is irreducible supercuspidal
with no nontrivial unramified self-twist.
\end{lemma}
\begin{proof}
The Iwahori is $U^1$ since the residue multiplicative group is
trivial. In its affine Bruhat decomposition take a monomial
intertwiner $w$ with displacement $d$. The same argument applies
between two unramified twists. We have
\[
           w(e_i)=e_{i+d(i)},\qquad d(i+8)=d(i).
\]

A grade-two elementary shear from $i$ to $i+2$ acts by $-I$.
Its image has grade $2+d(i+2)-d(i)$. A grade of at least three
would put it in $U^3$, where the action is trivial, contradicting
intertwining on the intersection. Hence
\[
 d(i)\ge d(i+2)\ge d(i+4)\ge d(i+6)\ge d(i+8)=d(i).
\]
Equality throughout leaves one displacement per parity.

The two displacements differ by an even integer since the image
parities must be distinct. If they differ, write $d_-<d_+$ for
their values. Each grade-one shear from the smaller parity has
image of grade $1+d_+-d_-\ge3$. Their product acts by $-I$
before conjugation and by $I$ afterwards. This is impossible,
so $d$ is constant and $w$ is a power of $\delta$.

Intertwining is therefore confined to $H$. The compact induction
criterion for an irreducible unitary representation of an open
compact-mod-center subgroup gives the first assertion. Any
intertwiner on $U^1$ is scalar, and the determinant of $\delta$
has valuation one. A self-twist is consequently trivial.
\end{proof}

\subsection{The standard root and the quartic conductor}
The inducing matrices are real orthogonal, and the center is
$\nu_{-1}$ by $T^8=-I$. In the Godement--Jacquet equation~\cite[Ch.~I]{w39:GJ} take
the inverse scalar character on $U^2$, extended by zero, with
a unit coefficient on the inducing coset. The direct integral
is positive and supported in determinant valuation zero. The
trace dual of $\mathfrak P^2$ is $\mathfrak P^{-1}$ by the
chain coordinates. Writing $f$ for the test function, we obtain
\[
 \begin{aligned}
 \operatorname{supp}\widehat f&=\delta^{-2}+\mathfrak P^{-1}
                              =\delta^{-2}U^1,\\
 \widehat f(Y)&=\operatorname{vol}(\mathfrak P^2)\,\psi(\tr Y)
                   \quad (Y\in\delta^{-2}U^1).
 \end{aligned}
\]
This gives standard Swan two by the determinant valuation $-2$.

The degree-two character cancels against the inverse coefficient,
and the trace of the constant and first-digit terms after shifting
is zero. Equal coset measures leave, up to a positive multiplier,
\[
                         2^{-4}\sum_x A(x)^{-1}T^2 .
\]
For $x_{2j}=a_j$, $x_{2j+1}=b_j$ the inverse before $T^2$
acts by
\[
 A(x)^{-1}|v\rangle=
 (-1)^{\sum_j a_j(b_{j-1}+v_j)+b_0}\,|v+b+Sb\rangle .
\]
Here we have reindexed $\sum_j a_{j+1}b_j$ to collect each
$a_j$. Summing independently over its two values gives
\[
  2^{-4}\!\sum_a(-1)^{\sum_j a_j(b_{j-1}+v_j)}
           =\prod_j\one_{\{b_{j-1}=v_j\}} .
\]
Thus $b_j=v_{j+1}$, so $Sb=v$. The average before $T^2$ is
$B^{-1}$, and $B^{-1}T^2=-I$ gives $W=-1$ by unitarity.

\begin{lemma}\label{w40:lem:odd}
The pair Swan of this induction with $D$ equals seven.
\end{lemma}
\begin{proof}
Use \cite[\S\S 4.4, 5.4]{w26:BushnellHenniart2017} with the quartic endo-class.
The quartic affine character has index one and degree four,
so there is no intermediate critical index. Its structure
function has slope $1/4$ up to $1/4$ and agrees with the
identity there. The distance of the two classes is in $[0,1/4]$
by the ultrametric bound through the zero class. Thus
\[
         6=32\cdot\frac{3}{16}\ \le s\le\
                              32\cdot\frac14=8 .
\]
If $s$ were even, twisting by $\nu_{-1}$ would preserve the
center, standard factor and all quartic factors of Swan-one
tests. Center both rows by the same twist.
Proposition 19.4 of \cite{w40:RC} makes their full half-rank tests
identical. By multiplicativity and local converse \cite{w38:JL}
the two representations would be isomorphic, contradicting
Lemma~\ref{w40:lem:free}. Integrality now forces $s=7$.
\end{proof}

On both sides we have a self-dual representative with
$W=-1$, center or determinant $\nu_{-1}$ and $s=7$. Its pair
root squares to one by duality since the central signs at
$-1$ are trivial. Of the two self-dual twists exactly one has
pair root one. Starting there, the centered twists satisfy
\[
 z^8=-1,\qquad (W,G)=(-z^2,z^7)
 \quad\Longrightarrow\quad
 G^8=-1,\qquad WG^2=-z^{16}=-1.
\]
This gives precisely the middle row of Proposition~\ref{w40:pr:two}.

\section{The four split families}
\subsection{The compact characters}
We use the index-one case of the extended maximal simple type
construction \cite[\S\S 4, 9]{w40:Bush}. Take a period-four chain
with blocks of size two. Write $\mathfrak A$ for the block order
upper triangular modulo $t$, $\mathfrak P$ for its radical and
$K^1=1+\mathfrak P$. In this order the shift $\beta$ and its
only nonidentity block on the cycle are
\[
 \beta=\begin{pmatrix}
       0&0&0&t^{-1}C\\
       I_2&0&0&0\\
       0&I_2&0&0\\
       0&0&I_2&0
      \end{pmatrix},\qquad
 \begin{aligned}
 C&=I_2 &&\text{in the scalar case},\\
 C&=\text{multiplication by }[a] &&(a\in\F_4^\times\setminus\{1\}).
 \end{aligned}
\]
For the nonscalar case we choose the basis so that
$\bar C=\left(\begin{smallmatrix}1&1\\1&0\end{smallmatrix}\right)$.

A separable parameter is $\beta$ plus the projection to the
last block. Its equation over the coefficient field is
$X^4-X^3-t^{-1}[a]=0$, with $a=1$ in the scalar case.
The reciprocal polynomial after normalization is Eisenstein
and separable, and $tX^4$ has residue $a$. This gives a minimal
stratum of index one, of degree four or eight. The change is
in $\mathfrak A$ so the character at $1+X\in K^1$ is still
$\psi(\tr(\beta X))$.

\stephead{Extending the character}
Adjoin the simultaneous lifts to $K^1$ to obtain $J_0$.
The parameter differs multiplicatively from $\beta$ by $K^1$.
Thus the three groups are
\[
 H^1=J^1=K^1\ \subset\ J_0\ \subset\ J=\langle\beta\rangle J_0 .
\]
\noindent\begin{minipage}{\linewidth}
We make the following choices at the two extensions.
\par\smallskip\centering
\begin{tabular}{@{}cclc@{}}
\toprule
Parameter degree & $J_0/K^1$ & Finite character & $b=\vartheta(\beta)$\\
\midrule
$4$ & $\GL_2(\F_2)$ & Sign on the nonzero vectors & $b^4=1$\\
$8$ & $\F_4^\times$ & $\xi$ & $b^4=\xi(a)$\\
\bottomrule
\end{tabular}
\end{minipage}\par\smallskip

These prescriptions
are compatible since the lifts commute with the parameter and the
trace character is trivial on their intersection with $K^1$.

In the scalar case a centralizer-intertwined extension in
\cite[\S 9]{w40:Bush} is one-dimensional. On each simultaneous
elementary transvection it is trivial. Indeed a diagonal element
over the parameter field conjugates the transvection into the
first principal subgroup of the centralizer, where the simple
character factors through the centralizer determinant. Intertwining
therefore gives value one. The transvections generate the finite
group.

Dividing by this extension leaves the sign, which is
cuspidal since the nonidentity upper transvection acts by $-1$.
In the other case every quotient character is cuspidal.
Consequently compact induction gives supercuspidals.
Extend the character $\vartheta$ by $\vartheta(\beta)=b$,
where $b^4=1$ or $b^4=\xi(a)$ respectively, so that the
center is trivial.

The Godement--Jacquet test with the inverse character on $K^1$
has transform supported on $\beta+\mathfrak A=\beta K^1$.
The additive term cancels against the inverse coefficient
because $\tr\beta=0$. The determinant valuation is $-2$,
so we get standard Swan two and $W=b^{-1}$.

\subsection{Whittaker vectors and the direct integral}
We use the local integrals of \cite[\S2.4]{w38:JPSS1983} with the following choice of Whittaker vectors.
Write the four blocks as $(x_i,y_i)$ for $1\le i\le4$.
Collect the first coordinates and then the second, as in
Figure~\ref{w40:fig:blocks}.
\par
\begin{figure}[htbp]\hypertarget{w40:figure.4}{}
\centering
\begin{tikzpicture}[plate,x=1cm,y=1cm]
 \node[anchor=east,text=guide] at (-.42,.39) {Paired};
 \node[anchor=east,text=guide] at (-.42,-2.44) {Collected};
 \foreach \i in {0,...,7}{
   \pgfmathtruncatemacro{\j}{int(\i/2)}
   \pgfmathtruncatemacro{\k}{mod(\i,2)}
   \pgfmathtruncatemacro{\slot}{\j+4*\k}
   \ifnum\k=0 \def\tone{ink}\def\lit{x}\else\def\tone{sea}\def\lit{y}\fi
   \pgfmathsetmacro{\a}{1.27*\i}
   \pgfmathsetmacro{\b}{1.27*\slot}
   \draw[white,line width=2.6pt] (\a,0)..controls (\a,-.79) and (\b,-1.25)..(\b,-2.05);
   \draw[->,\tone] (\a,0)..controls (\a,-.79) and (\b,-1.25)..(\b,-2.05);
   \node[text=\tone] at (\a,.39) {$\lit_{\the\numexpr\j+1\relax}$};
   \node[text=\tone] at (\b,-2.44) {$\lit_{\the\numexpr\j+1\relax}$};
 }
 \foreach \j in {0,1,2,3}{
  \draw[guide] (2.54*\j-.47,.63)--++(0,.14)--++(2.21,0)--++(0,-.14);
 }
 \foreach \start/\tone/\desc in {-.47/ink/{first coordinates},4.61/sea/{second coordinates}}{
  \draw[\tone] (\start,-2.7)--++(0,-.13)--++(4.75,0)--++(0,.13);
  \node[text=\tone] at (\start+2.375,-3.19) {\desc};
 }
 \draw[rust,line width=.9pt] (4.445,-2.7)--(4.445,-2.15);
\end{tikzpicture}
\caption{Regrouping the entries of four two-dimensional blocks.
After the permutation the middle Whittaker entry joins $x_4$ to
$y_1$. It is the $(4,1)$ entry of the upper right block in the
collected coordinates.}\label{w40:fig:blocks}
\end{figure}
\noindent Let $\Phi$ be the $4$ by $4$ rotation with superdiagonal
ones and bottom left $t$. Write $\mathfrak r$ for the integral
matrices strictly upper triangular modulo $t$ and $I=1+\mathfrak r$.
In these coordinates $H\in J_0$ has blocks
$H_{ij}\in p_{ij}I_4+\mathfrak r$ for a common residue matrix
$P=(p_{ij})$ in the indicated finite group. For $1+X\in K^1$
the character reads
\[
 \psi\left(\sum_{i=1}^2\sum_{h=1}^3(X_{ii})_{h,h+1}
              +t^{-1}\sum_{i,j} C_{ji}(X_{ij})_{41}\right).
\]
\stephead{The Whittaker function}
Let $N_j$ be upper unitriangular with adjacent-entry character
$\psi_N$. Choose $L=\operatorname{diag}(I_4,Q)$ and set
\[
 Q=\begin{cases}
       \Phi^{-3}&\text{in the scalar case},\\
       t^{-1}I_4&\text{otherwise}.
    \end{cases}
 \qquad
 \begin{aligned}
 \operatorname{supp}\mathcal W&=N_8 L^{-1}JL,\\
 \mathcal W(nL^{-1}HL)&=\psi_N(n)\vartheta(H).
 \end{aligned}
\]
To check that the value is well defined, observe that the intersection
in $J$ has determinant one, zero lower left block, and upper
unitriangular $P$. In the nonscalar case $P=I_2$ and the middle
entry reads $(H_{12})_{41}/t$, as required by $\bar C_{21}=1$.
In the scalar case it reads $(H_{12})_{44}$ since $Qe_1=e_4$,
giving exactly the finite sign. The diagonal characters agree
because $\Phi$ preserves
\[
          \lambda(k)=\psi(k_{12}+k_{23}+k_{34}+k_{41}/t),
                   \qquad k\in I .
\]
Removal of a finite upper lift does not affect those diagonal
blocks. This intersection check realizes the stated function
by the Whittaker integral on the inducing coset, normalized
to value one at the identity.

For $D$ take the inverse Whittaker
character on support $N_4\langle\Phi\rangle I$ with values
$\lambda^{-1}$ on $I$ and one on $\Phi$. Its rotation value
gives standard root one by the same index-one calculation.

\stephead{Support of the direct integral}
Use \cite[Theorem 2.3]{w38:JL} with $j=0$. In the direct integral
$\operatorname{diag}(g,I_4)$ can be in the large support only
if $g\in N_4 I$. To see this, after conjugating by $L$ an upper
adjustment has diagonal blocks $u,Qu'Q^{-1}$ with $u,u'\in N_4$.
In $\beta^{-\ell}J_0$ a zero lower left block forces the lower
right determinant to have valuation $\ell$.

Indeed write
$\ell=4v+r$ with $0\le r<4$. In the original paired order
remove $t^v$. The block rows are the last $4-r$ rows multiplied
by $C^{-v}$ followed by the first $r$ multiplied by $tC^{-v-1}$.
Divide the latter by $t$ and restore row order. The reduction is
block upper triangular with invertible diagonal blocks, each
upper triangular by the assumed zero block. Each lower right
diagonal entry is a unit. Undoing the normalization gives
the promised valuation. In our intersection the lower right block
is $Qu'Q^{-1}$, so
\[
           4v+r=\ell=v_F(\det(Qu'Q^{-1}))=0,
           \qquad ug\in I .
\]
Conversely each representative $k\in I$ gives $\lambda(k)$
since $\bar C_{11}=1$. The two characters cancel, leaving a
positive constant independent of the complex argument.

\subsection{A nonzero coefficient determines the exponent}
In the dual integral put $A=w_4\,{}^tg^{-1}$ with $w_4$ the
reversal. The original Whittaker arguments become
\[
     M=\begin{pmatrix}0&I_4\\A&AY\end{pmatrix},\qquad A,
                     \qquad Ye_1=0 .
\]
Indeed transposing the rectangular variable with a zero last
row and reversing columns gives exactly the three free columns
of $Y$, up to sign. The central character factor is one.
Left upper adjustments of $A$ cancel in the two functions, so at
$\ell=v(\det A)$ we use $A=\Phi^\ell k$ with $k\in I$.
Each such shell contributes to the coefficient of
$2^{-\ell(s'-1/2)}$ in the functional equation with complex
argument $s'$. The support on the quotient is integrated with
positive measure. Since the Euler factors are one and the direct
integral is constant, the result is a single monomial. Put $Z=2^{-(s'-1/2)}$. With the positive
direct integral divided out, we have
\[
         \sum_\ell c_\ell Z^\ell=G Z^s
         \quad\Longrightarrow\quad
         c_\ell\ne0\ \Longrightarrow\ (\ell,c_\ell)=(s,G).
\]
It therefore suffices to find one nonzero coefficient.
Figure~\ref{w40:fig:shells} shows the support condition in the two cases.

\emph{Nonscalar case.}
At $\ell=8$ put $Y'=tY$. Removing the center gives
\[
        t^{-1}LML^{-1}=\begin{pmatrix}0&I_4\\k&kY'\end{pmatrix}.
\]
An adjusted matrix must be in $J_0$ by determinant. Its lower
left block has unit determinant, hence lies in $I$. Dividing
the lower right block by it gives $Y'\in p_{22}I_4+\mathfrak r$.
Since $Y'e_1=0$, we have $p_{22}=0$. The only possible $P$
is $\bar C$. Conversely for every $Y'\in\mathfrak r$ with this
column constraint add the lower block row to the upper one.
The middle character is trivial because $Q$ is scalar and the
$(4,1)$ entry of $I_4$ vanishes. This gives
\[
 \begin{pmatrix} I_4&I_4\\I_4&0\end{pmatrix}
 \begin{pmatrix} k&kY'\\0&I_4\end{pmatrix}.
\]
The simultaneous lift gives $\xi(a)$ and the second matrix
gives $\lambda(k)$ since $kY'$ has zero first column.

\emph{Scalar case.}
At $\ell=6$ put $Y'=Y\Phi^3$. Then
\[
       LML^{-1}=\beta^{-3}\begin{pmatrix}0&I_4\\k&kY'\end{pmatrix}.
\]
After moving the factor to the left, the lower adjusting block
is $Q^2u'Q^{-2}$, still of determinant one. The same division
now uses $Y'e_4=0$, again forcing $p_{22}=0$. Conversely for
$Y'\in\mathfrak r$ with this constraint the displayed second
factor already lies in $J_0$. It is the block swap times
$\left(\begin{smallmatrix}k&kY'\\0&I_4\end{smallmatrix}\right)$.
The swap has negative sign and the off-diagonal block gives no
character for scalar $C$.

\begin{figure}[htbp]\hypertarget{w40:figure.5}{}
\centering
\begin{tikzpicture}[plate,x=1pt,y=1pt]
\foreach \midpt/\forced in {-128/1,128/4}{
  \begin{scope}[shift={(\midpt,0)}]
    \ifnum\forced=1
      \node[text=ink] at (0,73) {\textsc{Nonscalar} $C\quad \ell=8$};
      \node at (0,56) {$Y'=tY,\quad j=1$};
    \else
      \node[text=ink] at (0,73) {\textsc{Scalar} $C\quad \ell=6$};
      \node at (0,56) {$Y'=Y\Phi^3,\quad j=4$};
    \fi
    \foreach \i in {1,...,4}{
      \foreach \j in {1,...,4}{
        \ifnum\j=\forced
          \def\shadecell{rust!10}\def\lettercell{rust}\def\entrycell{0}
        \else\ifnum\i<\j
          \def\shadecell{sea!12}\def\lettercell{sea}\def\entrycell{\OO_F}
        \else
          \def\shadecell{ink!5}\def\lettercell{ink}\def\entrycell{\pp_F}
        \fi\fi
        \fill[\shadecell] ({22*\j-66},{40-20*\i}) rectangle ++(22,20);
        \node[text=\lettercell] at ({22*\j-55},{50-20*\i}) {$\entrycell$};
      }
    }
    \draw[step=1pt,xstep=22pt,ystep=20pt,white,line width=.8pt]
       (-44,-40) grid (44,40);
    \draw[rust,line width=.9pt] ({22*\forced-66},{40-20*\forced})
       rectangle ++(22,20);
    \draw[guide] (-47,40)--(-51,40)--(-51,-40)--(-47,-40)
                 (47,40)--(51,40)--(51,-40)--(47,-40);
    \ifnum\forced=1
      \node at (0,-54) {Block row addition};
      \node[text=ink] at (0,-74)
        {$P=\left(\begin{smallmatrix}1&1\\1&0\end{smallmatrix}\right)
          \quad G=\xi(a)$};
    \else
      \node at (0,-54) {Block swap};
      \node[text=ink] at (0,-74)
        {$P=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)
          \quad G=-b^{-3}$};
    \fi
  \end{scope}
}
\node[guide] at (0,56) {$Y'\in p_{22}I_4+\mathfrak r$};
\node[rust] at (0,30) {$Y'e_j=0$};
\draw[->,guide] (0,20)--(0,10);
\node at (0,0) {$\overline{Y'_{jj}}=p_{22}=0$};
\draw[->,guide] (0,-10)--(0,-20);
\node at (0,-30) {$Y'\in\mathfrak r$};
\end{tikzpicture}
\caption{Support of $Y'$ on each determinant shell. A zero is exact,
whereas $\pp_F$ permits every multiple of $t$. The outlined entry
forces the common diagonal residue to vanish.}\label{w40:fig:shells}
\end{figure}
\stephead{Reading the phases}
In both cases $\lambda(k)$ cancels. The allowed $Y$ form a
compact open lattice inside the free columns, containing zero.
The image of $I$ in $N_4\backslash\GL_4(F)$ is compact open
and nonempty. Changes of variables introduce only positive
Jacobians. Thus the coefficient is nonzero with the indicated
phase, and unitarity gives respectively
\[
         (s,G)=(8,\xi(a))\quad\text{and}\quad (6,-b^{-3}).
\]
\stephead{Exhaustion}
These values and $W=b^{-1}$ give sixteen distinct triples.
The order-two unramified twist is trivial on $J$ and the standard
factor excludes any larger stabilizer. Together with the eight
exceptional lifts this exhausts the split side. Indeed the local
count of \cite[\S 1]{w38:Count} gives $2-1=1$ orbit of order one
and $(9-1)/2=4$ of order two, and the standard exponent excludes
other orders. This proves Proposition~\ref{w40:pr:two}.

\KMturn
\section{Swan five by a cubic cover}\label{w40:sec:fivecover}

\begin{proposition}\label{w40:prop:fivecover}
Over a field with residue field $\F_2$, take the compatible lower
maps through rank four of \cite[Theorem 1.4]{w40:RC}. At rank eight
and Swan five there is an unramified-equivariant bijection preserving
the center and both factors against every prescribed test through rank
four. We parametrize the sixteen inertial classes on a cubic cover.
\end{proposition}

\begin{proof}
Put $\zeta=\exp(2\pi i/8)$. We center the rows of level below one.
Once the standard phases agree, the strict reciprocal cuts at $1/2$
and $1$ settle all test levels outside $[1/2,1]$. The four levels
inside the interval fall into three cases. We use $R$ of
\cite[\S 1]{w40:RC} with the shallower row first throughout.
\begin{center}
\begin{tabular}{@{}cll@{}}
\toprule
Test level & Comparison & Data to compute\\
\midrule
$1/2$ & Reverse endpoint & $K_X(1+T)$ on $G_2$\\
$2/3,\ 3/4$ & One Fourier step & Line sums on the cubic cover\\
$1$ & Forward endpoint & $H_{X,1}(1+T)$ on $G_1$\\
\bottomrule
\end{tabular}
\end{center}

\smallskip
\noindent\emph{The arithmetic parametrization.}
For levels below one we work after length-one transfer.
Over $\F_2((u))$ take $w^3=u$ and the line $\eta$ of prime value one
and Swan five given by
\[
 \eta(1+w)=\zeta^i,\qquad
 \eta(1+w^3)=(-1)^d,\qquad \eta(1+w^5)=-1
 \quad (i\bmod 8,\ d\bmod 2).
\]
These prescriptions determine the line by repeated squaring.
Let $V=\ind_{w/u}\eta$, using the indicated extension of local fields.
Figure~\ref{w40:fig:five-cover} shows how this induction also places
the two interior tests on the same cover.

\begin{figure}[htbp]\hypertarget{w40:figure.6}{}
\centering
\begin{tikzpicture}[plate,x=1cm,y=1cm]
\foreach \x/\txt in {0/{Original rows},4.15/{Fourier variable $u$},8.25/{Cubic cover $w^3=u$}}{
  \node[text=guide] at (\x,0) {\txt};
}
\draw[guide!45] (-1.45,-.32)--(11.96,-.32);
\node[text=ink] at (0,-.94) {$X\ (8,5)$};
\node[text=ink] at (4.15,-.94) {$V\ (3,5)$};
\node[text=ink] at (8.25,-.94) {$\eta\ (1,5)$};
\draw[ink,->] (3.30,-.94)--node[above] {$\FT^{-1}$}(.94,-.94);
\draw[ink,->] (7.36,-.94)--node[above] {$\ind_{w/u}$}(5.02,-.94);
\node[text=sea] at (0,-2.22) {$Y\ (s+1,s)$};
\node[text=sea] at (4.15,-2.22) {$\xi\ (1,s)$};
\node[text=sea] at (8.25,-2.22) {$\rho\ (1,3s)$};
\draw[sea,->] (1.22,-2.22)--node[above] {$\FT$}(3.31,-2.22);
\draw[sea,->] (5,-2.22)--node[above] {$\xi\circ N_{w/u}$}(7.30,-2.22);
\draw[guide!75] (9.30,-.94)--(9.62,-.94)--(9.62,-2.22)--(9.30,-2.22);
\draw[rust,->] (9.62,-1.58)--(10.22,-1.58);
\node[align=center,text=rust] at (11.15,-1.58) {$\eta\rho$\\Swan $3s$};
\end{tikzpicture}
\caption{For the two interior levels, $s=2,3$. Pairs give rank
and Swan conductor. Read the top row from right to left to
construct $X$ up to unramified twist. In the lower row the test
$Y$ transforms to a line $\xi$, whose pullback is $\rho$.
Since $3s>5$, twisting $\rho$ by $\eta$ preserves its Swan
conductor.}\label{w40:fig:five-cover}
\end{figure}

After extending constants to $\F_4$, the three conjugates have
distinct last characters, since multiplication of $w$ by a cube
root of unity acts on the fifth coefficient by its fifth power.
The only conjugate with the original last character is the original
one. The norm in the constant extension is onto on principal units,
by surjectivity of the residue trace on each successive quotient.
Hence $V$ is irreducible, and the sixteen choices remain distinct
on inertia. Its slope is $5/3$. Apply the inverse of the local
$(\infty,0)$ transform to get a row $X$ of rank eight and Swan five,
up to unramified twist. This exhausts the coprime count
by the local equivalence and count used in \cite[\S\S 3, 5]{w40:RC}.

To specify the corresponding split labels, set
\[
 a=i\bmod 2,\qquad b=(a+d)\bmod 2,\qquad
 j=\begin{cases}i+4(1-b),&a=0,\\4-i,&a=1,\end{cases}
 \qquad U=\zeta^j .
\]
The change of labels is a bijection onto the triples with
$a,b\in\{0,1\}$ and $U^4=(-1)^a$.

\smallskip
\noindent\emph{The centered standard power.}
Extend $\eta$ canonically on the punctured $w$-line and push it
forward by $u=w^3$, giving $C_0$. At infinity the original line
is unramified with Frobenius one by reciprocity on $w$.
By finite pushforward and the leading Euler coefficient of
\cite[\S 8]{w40:RC}, the phase of the inverse compact determinant is
\[
 D=\eta(1+a w+d w^2)^{-1}.
\]
Write $C_1$ for the shifted compact Fourier transform of the zero
extension of $C_0$, restricted to the punctured $x$-line.
Its wild end gives our row at $t=1/x$. As in \cite[\S 8]{w40:RC},
inversion and removal of the stalk at zero give the same inverse
compact determinant phase $D$ for $C_1$.
The local exact sequence at $x=0$ gives a constant contribution of
rank five and determinant phase $D$, and the local transform of
the tame cubic permutation representation.

\smallskip
\noindent\emph{The tame cubic contribution.}
We compute this term separately since it need not be unipotent.
For the same cubic cover with the trivial line the constant stalk
complex has virtual rank zero and determinant phase one
($H_c^1,H_c^2$ of the punctured line). The full transform on the
punctured $x$-line has fibers
$H_c^1(\mathbb G_{m,\bar k},\mathcal L_{\psi_k}(x w^3))$.
It becomes constant on the cubic cover of $x$. The deleted point
supplies one trivial summand in the Grothendieck group.

At $x=1$ let $F_1$ denote Frobenius on the rank-two affine part.
Summing over $\F_2$ and $\F_4$ gives the traces in degrees one
and two, hence
\[
 \Tr F_1=0,\qquad \Tr(F_1^2)=-4,\qquad
 \det F_1=\frac{(\Tr F_1)^2-\Tr(F_1^2)}{2}=2 .
\]
The two geometric characters are the nontrivial cubic
characters, since the invariant affine summand computes the
cohomology of the nontrivial linear additive sheaf and Frobenius
exchanges the two nontrivial characters.

The Frobenius at $1$
computes the local action for the lift fixing a cube root of $x$,
since the covering above $1$ has a rational point. On the pair,
\[
 \det(ZI-F_1)=Z^2+2
 \quad\Longrightarrow\quad F_1^2=-2I
 \quad\Longrightarrow\quad (F_1/\sqrt{2})^2=-I .
\]
After positive unramified normalization the pair is
self-dual. Its zero-extended local epsilon phase has square one by
duality, since $-1=1$ and the pair has no inertia invariants.
Consequently the tame local transform has determinant phase one
and its phase at the regular end disappears on taking eighth powers.

The whole tame determinant phase is therefore $D$, also the
prime determinant phase at the wild end by reciprocity on $t$.
In the product formula with $dx$ as in \cite[\S 8]{w40:RC},
the regular end contributes $D$ up to sign, and changing the
differential at the wild end contributes $D^{-1}$. Hence the
uncentered standard phase is $D$ up to sign. Centering gives
\begin{equation}\label{w40:eq:five-power}
                  W(X)^8=D^{8-5}=U^{5(a+2b)} .
\end{equation}
The last equality follows in the four bit cases using
$(1+w)(1+w+w^2)=1+w^3$.

\smallskip
\noindent\emph{Test labels.}
At level $1/2$ use the common reciprocal polynomial $g$ of
\cite[\S\S 6--7]{w40:RC}. Here $h=2,v=5,c=2$ in the reverse formula,
so only $G_2$ occurs. Its generator is $1+T$.

At level one the
forward character sees only $G_1$ since
$\lfloor 5/(8-5)\rfloor=1$. The coefficient of $T$ agrees for
the lower partners by the upper endpoint argument of
\cite[\S 9]{w40:RC}. In degree four one can read it with the rank-two
Swan-one probe. This uses the mixed-characteristic endpoint of
\cite[\S 5]{w40:RC} when needed.

At the two interior levels write $s=2,3$ respectively. A test $Y$
of rank $s+1$ transforms to a line $\xi$ of Swan $s$. Its principal
character is $H_{Y,1}^{-1}$ in the notation of \cite[\S 5]{w40:RC}.
We take prime value one. The value $H_{Y,1}(1+T)$ agrees on the
two sides by comparison with the ground break-one line.

For $s=2$ take the ordinary split parameter $w_0^{-2}$ with
$w_0^3=t$ and write $v=\theta(1+w_0)=\pm i_{\mathbb C}$ for
its field character, where $i_{\mathbb C}=\zeta^2$. These two
models exhaust the coprime count, since \cite[\S 2]{w40:RC} gives
\[
             H_{Y,1}(1+T)=-v^{-1}=v,\qquad \xi(1+u)=v^{-1}.
\]
Indeed the constant coefficient of $Z^3-t^{-2}$ contributes the
logarithmic sign at index two.

For $s=3$ write $D_Y$ for the split
dual companion and set $R_Y=\overline{\Tr(D_Y^{-1})/t}$.
Then
\[
     \xi(1+u^2)=H_{Y,1}(1+T^2)=(-1)^{R_Y}.
\]
The first equality follows by squaring the common test value and
using the order two of $1+T^2$ in $G_3$.
In the split formula the logarithmic term vanishes and the strict
trace is $t^2\Tr((-D_Y)^3)$ modulo $\pp_F$. Newton's identity
retains just the linear coefficient of the monic quartic times
$t^2$, with residue $R_Y$.

\smallskip
\noindent\emph{Reduction to line sums.}
Write $\rho=\xi\circ N_{w/u}$, and let $S(\chi)$ be the line phase
for $dw/w$. For the computation of $K_X(1+T)$ include $s=1$,
with $\xi$ the break-one line of prime value one.
The three required ratios are
\[
    \frac{S(\eta\rho)}{S(\eta)}\quad(s=1),\qquad
    \frac{S(\eta\rho)}{S(\rho)}\quad(s=2,3).
\]
For $s=1$ use the reverse line formula of \cite[\S 6]{w40:RC}
and induction in rank zero.

For $s=2,3$ apply the Fourier recursion of \cite[\S 3]{w40:RC} once.
The output comparison is $V$ plus a tame virtual term of rank
$-3$, with total determinant one on $u$. An unramified factor in
$V$ can be absorbed into the tame term by the equal twist exponents
against $\xi$ for $V$ and any rank-three tame row. Explicitly,
if the term is $\nu V$, the error
\[
 (\nu-1)(V-\ind_{w/u}\one)
\]
has trivial determinant and contributes one against $\xi$.
We may therefore subtract $\ind_{w/u}\one$, since $\eta(u)=1$ and the remaining
tame difference has determinant one. Use the strict tame twisting
theorem as in \cite[\S 3]{w40:RC} and induction in rank zero.
The differential $du=w^3dw/w$ gives no change since both prime
values are one.

At level one the inverse determinant of the transform on $1+u$ gives
\[
                    H_{X,1}(1+T)=\eta(1+w^3)^{-1}=(-1)^d .
\]

\smallskip
\noindent\emph{Evaluation of the three ratios.}
At Swan $m$, put
$L=\chi^{-1}$ on units. Write $A$ for the polynomial of degree
at most $\lfloor(m-1)/2\rfloor$ with
$(-1)^{A_j}=L(1+w^{m-j})$. Then
\[
 S(\chi)=L(A)
 \begin{cases}
 1,&m\text{ odd},\\
 (1+L(1+w^{m/2}/A))/\sqrt2,&m\text{ even}.
 \end{cases}
\]
Indeed the Tate sum over constant-one units modulo $w^{m+1}$
weights $L$ by the sign of the last digit. Pairing the two choices
of that digit reduces the sum to minus twice the leading
coefficient sum in \cite[\S 8]{w40:RC}. For odd $l$ we use
\[
 N_{w/u}(1+w^l)=
 \begin{cases}
 1+u^l,&3\nmid l,\\
 (1+u^{l/3})^3,&3\mid l.
 \end{cases}
\]

For $s=1$, twisting changes $(i,d)$ to $(i+4,1-d)$ in the formula
for $D$. The quotient is $U^{-2}(-1)^{a(1+b)}$.

For $s=3$ the two high polynomials at Swan nine are
$1+R_Y w^3$ for $\rho$ and $1+R_Y w^3+w^4$ for $\eta\rho$.
Their norms agree modulo $u^4$ since the latter norm is
$(1+R_Y u)^3+u^4$. The quotient is $(-1)^{a+dR_Y}$.

For $s=2$ the high polynomials at Swan six are $1$ and
$A=1+w+a w^2$. The two middle values are
\[
 \rho^{-1}(1+w^3)=v^{-1},\qquad
 (\eta\rho)^{-1}(1+w^3/A)=(-1)^d v^{-1}.
\]
Indeed the factorization through degree six is
\[
 1+w^3/A\equiv (1+w^3)(1+w^4)(1+w^5)^{1+a}(1+w^6)
                  \pmod{w^7}.
\]
The middle factors thus contribute $v^d$ to the quotient.
The norm of $A$ is $(1+u)^{1+a}$. Substitution gives
\begin{equation}\label{w40:eq:five-cube}
 q_v=(\eta\rho)^{-1}(A)v^d
       =U^{-1}v^{b-1}(-1)^{b(1+a)}.
\end{equation}

\stephead{A cubic example}
Take $i=d=1$ and $v=\zeta^2$. Then $(a,b,j)=(1,0,3)$,
$U=\zeta^3$ and $\xi(1+u)=v^{-1}$. By the norm formula the
exponents of $\zeta$ on the odd generators are
\[
\begin{array}{c|ccc}
 &1+w&1+w^3&1+w^5\\ \hline
 \rho      &6&2&0\\
 \eta\rho  &7&6&4
\end{array}
\]
Squaring determines the remaining digits. For a unit
$f=1+\sum_{\ell=1}^{6} f_\ell w^\ell$ the summand for $\chi$
is $(-1)^{f_6}\chi(f)^{-1}$. For $\rho$ the columns at $j=0,4$
in Figure~\ref{w40:fig:five-sum} contribute $20-12=8$ copies of $1$.
Pairing each $\zeta^j$ with $\zeta^{j+4}$ in the same way gives
\[
 \begin{aligned}
  \textstyle\sum_f (-1)^{f_6}\rho(f)^{-1}
    &=(20-12)+(12-20)\zeta^2=8(1-\zeta^2),\\
  \textstyle\sum_f (-1)^{f_6}(\eta\rho)(f)^{-1}
    &=(12-4)\zeta+(12-4)\zeta^3=8(\zeta+\zeta^3).
 \end{aligned}
\]
Equal conductors give the same positive normalization. Dividing recovers \eqref{w40:eq:five-cube},
\[
 q_v=\frac{8(\zeta+\zeta^3)}{8(1-\zeta^2)}
             =\zeta^3=U^{-1}v^{-1}.
\]

\begin{figure}[htbp]\hypertarget{w40:figure.7}{}
\centering
\def\gausspairs{0/20/8,1/0/12,2/12/8,3/0/12,4/12/8,5/0/4,6/20/8,7/0/4}
\begin{tikzpicture}[plate,x=1cm,y=1cm]
 \node[ink] at (3.1,1.99) {Multiplicity of $\zeta^j$ in each sum};
 \draw[guide!60] (-.46,0)--(6.61,0);
 \foreach \x/\a/\b in \gausspairs{
   \pgfmathsetmacro{\u}{.88*\x}
   \fill[ink!88] (\u-.30,0) rectangle (\u-.02,.061*\a);
   \fill[sea!90] (\u+.02,0) rectangle (\u+.30,.061*\b);
   \ifnum\a>0 \node[font=\scriptsize,ink,inner sep=0pt] at (\u-.16,.061*\a+.165) {$\a$};\fi
   \node[font=\scriptsize,sea,inner sep=0pt] at (\u+.16,.061*\b+.165) {$\b$};
   \node[guide,font=\footnotesize] at (\u,-.28) {$\x$};
 }
 \node[guide] at (-.61,-.28) {$j$};
 \fill[ink] (1.30,-.94) rectangle ++(.28,.22);
 \node[anchor=west] at (1.70,-.83) {$\rho$};
 \fill[sea] (3.39,-.94) rectangle ++(.28,.22);
 \node[anchor=west] at (3.79,-.83) {$\eta\rho$};
 \draw[guide!35] (7.15,-1.32)--(7.15,2.1);
 \begin{scope}[shift={(9.83,.20)}]
  \node[ink] at (0,1.79) {Phase of the sum};
  \draw[guide!50] (0,0) circle (1.09);
  \draw[guide!45] (-1.28,0)--(1.28,0) (0,-1.28)--(0,1.29);
  \foreach \j in {0,...,7}\fill[guide] (45*\j:1.09) circle (1.15pt);
  \draw[ink,->,line width=1.1pt] (0,0)--(-45:1.09);
  \draw[sea,->,line width=1.1pt] (0,0)--(90:1.09);
  \draw[->,rust] (-45:.63) arc(-45:90:.63);
  \node[rust,anchor=west] at (1.14,.55) {$3\pi/4$};
  \node[sea,anchor=east] at (-.07,1.16) {$\zeta^2$};
  \node[ink,anchor=west] at (.82,-.91) {$\zeta^{-1}$};
 \end{scope}
\end{tikzpicture}
\caption{Each color accounts for all $64$ units modulo $w^7$.
Subtracting the counts four columns apart cancels opposite roots.
The two remaining sums differ in argument by $3\pi/4$.}
\label{w40:fig:five-sum}
\end{figure}

\smallskip
\noindent\emph{Split calculation.}
We evaluate the weak cut explicitly. Throughout we use the
unequal-level formula of \cite[\S 2]{w40:RC}, including its weak-row
identity. Take
\[
 \pi^8=t(1+a\pi+b\pi^2+\pi^7),\qquad B=\pi^{-5},\qquad
 \Lambda(1+\pi)=U,\quad \Lambda(\pi)=z .
\]
The equation is separable Eisenstein and $v_F(B)=-5/8$.
For this minimal type of odd index five the strict trace starts
at shift three in the integral chain. The polynomial
$Z^8+aZ^7+bZ^6+Z-t^{-1}$ of $\pi^{-1}$ has power sums of
residue $a$ at indices $1,2,5$. Thus
\[
 \Lambda(1+\pi^3)=\Lambda(1+\pi^4)=(-1)^a,\qquad
 \Lambda(1+\pi^5)=1.
\]
This allows exactly the four choices of $U$ above, since the first
two unit layers are generated by $1+\pi$ and $v_\pi(2)\ge8$
in mixed characteristic. The value on $1+a\pi+b\pi^2+\pi^7$ is
$U^{a+2b}$. For $a=b=1$ the quotient by $(1+\pi)^3$ is
$1+\pi^3+\pi^4$ modulo $\pi^5$. Centering and the odd-index
strict integral of \cite[\S 8]{w40:RC}, retaining its trace phase, give
\[
 z^8=U^{a+2b},\qquad W=(-1)^a z^5,\qquad
 \text{in agreement with \eqref{w40:eq:five-power}.}
\]

\smallskip
\noindent\emph{The two endpoints.}
At $1/2$ the reverse logarithmic term is trivial since $h=2$.
The dual character gives $U^{-2}(-1)^{a(1+b)}$ on the unit
\[
 1+t^{-1}\pi^{10}\equiv1+\pi^2+a\pi^3+b\pi^4\pmod{\pi^5}.
\]

Write $P_B(Z)=Z^8+\sum c_jZ^{8-j}$. Then
$\overline{c_1}=a$, $\overline{tc_2}=a+b$. For the second identity
the coefficient of $t^{-1}$ in the tenth power sum of $\pi^{-1}$
is $10(a^2-b)$, and the fifth sum is integral. Taking the second
elementary symmetric function before reduction gives $5(b-a^2)$.
At level one the forward formula has trivial field term because
$t\Tr(B^2)=t(c_1^2-2c_2)$ has positive valuation. The logarithmic
term at $1+T$ gives $(-1)^{a+b}$ as required.

\smallskip
\noindent\emph{The quartic test at $3/4$.}
Write $P_{D_Y}=\sum d_j Z^j$. In $P_{D_Y}(B)/d_0$
the shifts at indices $j=1,2,3,4$ are at least
$3/8,3/4,9/8,1/2$. They are strict, and only one and four
can contribute. The first trace vanishes as above and the fourth
has residue $a$, since
$t^3 B^5=\pi^{-1}(1+a\pi+b\pi^2+\pi^7)^{-3}$.

In $P_B(D_Y)D_Y^{-8}$ each increment has shift at least
$3j/4-\lfloor5j/8\rfloor>3/8$. The strict trace at index one
cancels the frame, leaving only indices two and five.
The fifth gives zero since $D_Y^{-4}/t^3$ has leading scalar one
with multiplicity four. The second gives $(a+b)R_Y$ in the
residue field. The result is $(-1)^{a+dR_Y}$.

\smallskip
\noindent\emph{The cubic test at $2/3$.}
The forward unit is $1+t^2B^3=1+\pi(1+a\pi+b\pi^2+\pi^7)^{-2}$.
After division by $1+\pi$ we obtain a unit of character one,
\[
 \frac{1+t^2B^3}{1+\pi}\equiv1+a\pi^3+a\pi^4+b\pi^5\pmod{\pi^6}.
\]
The reverse unit on the dual cubic parameter $-w_0^{-2}$ is
\[
 \det(1+w_0^2 B)
   \equiv 1+(1-b)w_0+(a+b+ab)w_0^2\pmod {w_0^3}.
\]
The resultant of the equation for $\pi$ with $X^5+w_0^2$,
divided by $(-t)^5$, gives
\[
 \prod_{\lambda^5=1} f(\lambda V_0),\qquad
 f(Z)=1-Z-aZ^2+bZ^4-Z^{14},\qquad V_0^5=w_0 .
\]
Modulo $w_0^3$ we may reduce coefficients modulo two.
The cyclic shift $S_5$ has the fifth roots of unity as eigenvalues,
so the product is $\det f(V_0S_5)$. For each permutation $\tau$
the offsets $\tau(j)-j\bmod 5$ sum to a multiple $h$ of five.
Every degree is congruent to $h$ modulo five, so terms using
$Z^{14}$ have degree at least $15$ and vanish. The remaining
choices give $V_0^h=w_0^{h/5}$.

\begin{figure}[htbp]\hypertarget{w40:figure.8}{}
\centering
\def\offsetcounts{0/0/1/0,1/0/11/1,0/1/6/5,1/1/16/21}
\begin{tikzpicture}[plate,x=1cm,y=1cm]
\node[ink] at (1.2,.85) {Cyclic offsets};
\begin{scope}[x=.57cm,y=-.57cm]
\foreach \i in {0,...,4}{
  \node[guide,font=\footnotesize] at (\i,-.84) {$\i$};
  \node[guide,font=\footnotesize] at (-.88,\i) {$\i$};
  \foreach \j in {0,...,4}{
    \pgfmathtruncatemacro{\dgt}{mod(\j-\i+5,5)}
    \ifnum\dgt=3
       \node[guide!60] at (\j,\i) {$\cdot$};
    \else
       \ifnum\dgt=2 \def\ton{sea}\else
       \ifnum\dgt=4 \def\ton{rust}\else\def\ton{ink}\fi\fi
       \fill[\ton!10] (\j-.47,\i-.47) rectangle (\j+.47,\i+.47);
       \node[\ton] at (\j,\i) {$\dgt$};
    \fi
  }
}
\end{scope}
\draw[guide!50] (3.31,.48)--(3.31,-2.55);
\node[ink] at (7.94,.85) {Permutation counts and their parities};
\foreach \x/\txt/\tone in {4.08/a/sea,4.98/b/rust,6.30/N_5/ink,7.65/N_{10}/ink,9.50/{[w_0]}/ink,11.17/{[w_0^2]}/ink}{
   \node[\tone] at (\x,.27) {$\txt$};
}
\draw[guide!60] (3.75,-.02)--(11.85,-.02);
\draw[guide!50,->] (8.27,.27)--(8.87,.27);
\foreach \aa/\bb/\lo/\hi [count=\row from 0] in \offsetcounts{
  \pgfmathtruncatemacro{\p}{mod(\lo,2)}
  \pgfmathtruncatemacro{\q}{mod(\hi,2)}
  \begin{scope}[shift={(0,{-0.39-.58*\row})}]
    \node[sea] at (4.08,0) {$\aa$};
    \node[rust] at (4.98,0) {$\bb$};
    \node at (6.30,0) {$\lo$};
    \node at (7.65,0) {$\hi$};
    \node[ink] at (9.50,0) {$\p$};
    \node[ink] at (11.17,0) {$\q$};
  \end{scope}
}
\draw[guide!45] (3.75,-2.45)--(11.85,-2.45);
\node[anchor=west,font=\footnotesize] at (-.57,-3.05)
 {Offsets $0,1$ are always allowed.\quad \textcolor{sea}{Allow $2$ if $a=1$.}\quad
  \textcolor{rust}{Allow $4$ if $b=1$.}};
\end{tikzpicture}
\caption{The cubic weak cut. Choose one allowed entry in each row
and column. We write $N_h$ for the number of choices with total
offset $h$. The last two columns give the coefficients of
$\det(1+w_0^2 B)$ in the residue field.}\label{w40:fig:five-offsets}
\end{figure}

For $(a,b)=(1,0)$ the eleven choices at five and the single choice
at ten in Figure~\ref{w40:fig:five-offsets} give $1+w_0+w_0^2$ after
reduction.

The dual character gives $v^{b-1}(-1)^{a+b+ab}$. With the frame
$(-1)^a$ and forward factor $U^{-1}$ this is \eqref{w40:eq:five-cube}.
In particular the linear unit digit at the weak cut has been retained.

\smallskip
\noindent\emph{Recovering the labels.}
By \eqref{w40:eq:five-cube} the two cubic readings recover the
bits $a,b$ and then the phase $U$ through
\[
 q_v^4=(-1)^a,\qquad \frac{q_v}{q_{-v}}=(-1)^{1-b},\qquad
 U=q_v^{-1}v^{b-1}(-1)^{b(1+a)} .
\]
Thus the split types exhaust
the sixteen coprime classes by separation and count.
The eighth roots in \eqref{w40:eq:five-power} occur without repetition
under the centered shifts since $(5,8)=1$. Match by the standard
phase and undo centering on both sides. All comparisons are then
equivariant. The pair Swan conductor against a rank-$r$ test of
Swan $s$ is $\max(5r,8s)$, with trivial Euler factors, so this
gives the full assertion.
\end{proof}

\section{A one-step identity on the Weil side}\label{w40:sec:uniform}
We now give a uniform calculation that explains why the same
centering works for several tests, including those at which the
tensor Swan drops. In this section let $F=\F_2((t))$, $t=1/x$.
Use the constant-coefficient additive sign in each local variable.
We use $\ph$ to discard positive real factors. All local transforms
are the actual $(\infty,0)$ transforms in the conventions of
\cite[\S 3]{w40:RC}. We distinguish them from their unramified
normalizations.

\begin{theorem}\label{w40:th:uniform}
Let $X$ be a centered irreducible Weil row of rank $n$ and Swan
$v$, with $0<v<n$. Put $a=n-v$. Write its transform as
$V\nu$, where $V$ has determinant one on the new prime $u$
and $\nu$ is unramified. Set $s_X=-\ph\nu(u)$. Then
\begin{equation}\label{w40:eq:single}
          W(X)=s_X^{-a},\qquad W(V)=s_X^{-n}.
\end{equation}
In particular $W(X)^n=W(V)^a$. For another such row $Y$ of
rank $r\ne n$ and Swan $w$, write $c=r-w$, $U\mu$ and
$s_Y=-\ph\mu(u)$ in the same notation. Put $k=\Sw(V\otimes U)$.
Then
\begin{equation}\label{w40:eq:double}
 \begin{aligned}
 \Sw(X\otimes Y)&=vw+k,\\
 W(X\otimes Y)&=W(V\otimes U)\,s_X^{k-aw}s_Y^{k-cv}.
 \end{aligned}
\end{equation}
No inequality between $v/n$ and $w/r$ is required.
\end{theorem}

We keep track of the two unramified factors separately. Each
transform preserves the Swan conductor and subtracts it from
the rank.
\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
Input & $(\rk,\Sw)$ & Actual transform & New $(\rk,\Sw)$ & Prime normalization\\
\midrule
$X$ & $(n,v)$ & $V\nu$ & $(n-v,v)=(a,v)$ & $\det V(u)=1$\\
$Y$ & $(r,w)$ & $U\mu$ & $(r-w,w)=(c,w)$ & $\det U(u)=1$\\
\bottomrule
\end{tabular}
\end{center}
The determinants of $V$ and $U$ may be ramified. Their prescribed prime values
allow several choices. The identities hold with the same choice
used throughout. This is an arithmetic calculation. An application
to split factors still requires a corresponding evaluation on
supercuspidals.

\subsection{The prime phase}
Take the canonical extension of $X$ to the punctured $x$-line
and the tame comparison $T$ matching it at zero as in
\cite[\S 3]{w40:RC}. All compact determinants below use extension
by zero. We write
\[
 D(B)=\det(\Fr\mid R\Gamma_c(B))^{-1}
\]
and use $e_{dx}$ for the geometric local factor for extension
by zero, as there. The determinant of $X-T$ is trivial.

\stephead{The tame comparison}
For the tame local transform $T'$ we have
\[
 \det T'(u)
   =\frac{D(T\otimes\mathcal L_\psi(x))}{D(T)}
   =\frac{e_{dx}(T_\infty\otimes\mathcal L_\psi(x))}
          {e_{dx}(T_\infty)}.
\]
Indeed the shifted transform of $T$ is lisse on the punctured
line and tame at both ends by stationary phase \cite{w38:KLaumon}.
Its determinant is constant since the residue field is binary.
At one it gives the numerator, while the stalk at zero gives
the denominator by the local exact sequence. The product
formula gives the second equality, as the kernel at zero has
trivial value.

The numerator on the right has phase one. Its
rank and Swan both equal $n$, so the geometric sign is positive.
Tame replacement by $n$ trivial lines is valid by the determinant
condition and \cite[Theorem 4.6]{w38:DH}. The digit-one line has
prime value one by reciprocity and standard root one by its
two-term Tate sum. The differential change costs no phase.

\stephead{The wild contribution}
Apply the same local exact sequence to the transform of $X-T$.
Its generic determinant at $u$ equals one by the Fourier recursion
of \cite[\S 3]{w40:RC}. Its stalk determinant at zero is
$D(X-T)=e_{dx}(X)/e_{dx}(T_\infty)$. Hence
\[
 \det(V\nu)(u)=\frac{\det T'(u)\,e_{dx}(T_\infty)}{e_{dx}(X)},
 \qquad
 \ph\det(V\nu)(u)=(-1)^{n+v}W(X)^{-1}.
\]
In the last step we used \cite[Theorems 1.8 and 1.9]{w38:Guignard} and
the absence of inertia invariants at the wild end.
The differential $dx=-t^{-2}dt$ gives no determinant correction
after centering. The two signs agree because $n+v\equiv a\pmod 2$.
With our choice of prime normalization this reads
\[
    (-s_X)^a=\ph\det(V\nu)(u)=(-1)^a W(X)^{-1}.
\]
This proves the first equality in \eqref{w40:eq:single}.

\subsection{Reversing the two inputs}
Apply the virtual Fourier recursion to $(X-T)\otimes Y$.
There are no finite correction points away from zero since
$w/r<1$. The tame output term in the first slot has virtual
rank $-a$ and determinant $\nu(u)^{-a}$ on the prime.
The virtual Swans therefore give
\[
  \Sw(X\otimes Y)-nw=k-aw
   \quad\Longrightarrow\quad
   \Sw(X\otimes Y)=k+(n-a)w=k+vw.
\]
Both virtual ranks are zero. The positive terms have no inertia
invariants. For the original pair this follows from unequal
ranks. For the transformed pair an invariant would require
both $a=c$ and $v=w$, forcing $n=r$. Indeed $V$ and $U^\vee$
would then share an inertia constituent. Irreducible Weil rows
sharing such a constituent are unramified translates by cyclic
extension from its stabilizer.

All tame corrections
are tensored with wild rows. The geometric signs therefore
cancel by the virtual Swan equality, and the two virtual
determinants have trivial prime values.

\stephead{Separating the two contributions}
Write $\sigma=\ph(\nu(u)\mu(u))=s_Xs_Y$. After removing the
unramified part, the tame comparison differs from the requisite
trivial copies by a rank-zero term of determinant one.
Thus the tame determinant law and the unramified shift formula give
\[
   \underbrace{W(U)^{-a}\,\sigma^{-aw}}_{\text{tame correction}}
     \cdot
   \underbrace{W(V\otimes U)\,\sigma^k}_{\text{positive term}}
      =\frac{W(V\otimes U)}{W(U)^a}\,\sigma^{k-aw}.
\]
Keeping all prime phases in the recursion gives
\begin{equation}\label{w40:eq:orders}
 \frac{W(X\otimes Y)}{W(Y)^n}
       =\frac{W(V\otimes U)}{W(U)^a}(s_Xs_Y)^{k-aw}.
\end{equation}
The Fourier kernels agree in characteristic two. Interchanging
the inputs gives a second expression for the same root,
\[
 \begin{aligned}
 W(X\otimes Y)&=W(Y)^n\,\frac{\textcolor{ink}{W(V\otimes U)}}{W(U)^a}
                            \,\sigma^{k-aw},\\
             &=W(X)^r\,\frac{\textcolor{ink}{W(V\otimes U)}}{W(V)^c}
                            \,\sigma^{k-cv}.
 \end{aligned}
\]
The common tensor root cancels, and the exponent difference
$(k-aw)-(k-cv)=cv-aw$ is independent of $k$. We obtain
\[
       W(X)^r=W(Y)^n\,\frac{W(V)^c}{W(U)^a}
                    (s_Xs_Y)^{cv-aw}.
\]

\stephead{A test with rank-one transform}
Choose an auxiliary centered $Y$ with $r>n$,
$w=r-1$ and $c=1$. Such a row is obtained by inverse transform
from a line of Swan $w$. The plus case of \cite[\S 8]{w40:RC}
with $h=1$ gives $W(Y)^r=W(U)$, since its label is the inverse
principal character of $U$ and its leading-coefficient formula
is the Tate sum with $U(u)=1$. Equivalently one can take $r$
even and use only the odd Swan case of that formula.

Here $cv-aw=v-a(r-1)=n-ar$ and $W(Y)=s_Y^{-1}$.
Substitution eliminates $s_Y$,
\[
 \begin{aligned}
 s_X^{-ar}
    &= W(V)\,s_X^{n-ar}\,
       \underbrace{s_Y^{-n+ar}\,s_Y^{n-ar}}_{1}\\
    &= W(V)\,s_X^{n-ar}.
 \end{aligned}
\]
This proves the second equality in \eqref{w40:eq:single}. Substituting
\eqref{w40:eq:single} for $Y,U$ in \eqref{w40:eq:orders} proves
\eqref{w40:eq:double} for any allowed $Y$, as claimed.

\begin{corollary}\label{w40:cor:contact}
Take $n=8,v=6$ and $r=4,w=3$. Write $U=\chi$ with
$\chi(u)=1$. For a common choice of $V$ there is one square
root $\zeta^2=W(X)$ such that for all four centered quartic
probes, one in each inertial class,
\[
 \Sw(X\otimes Y)=18+k,\qquad W(X)^4=W(V),\qquad
 W(X\otimes Y)=W(V\chi)(-\zeta W(Y))^{6-k}.
\]
Here $k=\Sw(V\chi)$. The formulas also hold for the original
rows in mixed characteristic after length-one transfer.
\end{corollary}
\begin{proof}
We have $s_X^{-2}=W(X)$, $s_Y^{-1}=W(Y)$ and $aw=cv=6$.
Take $\zeta=-s_X^{-1}$ in \eqref{w40:eq:double}. We transfer only
the original rows and their tensor, all of slopes below one~\cite{w38:CI}.
\end{proof}

\begin{figure}[ht]\hypertarget{w40:figure.9}{}
\centering
\begin{tikzpicture}[plate,x=1cm,y=1cm]
\node[text=guide,anchor=east] at (-.35,0) {Original};
\node[text=guide,anchor=east] at (-.35,-1.63) {Transformed};
\foreach \x/\lab/\tone in {1/{X\ (8,6)}/ink,4.4/{Y\ (4,3)}/sea,8.25/{X\otimes Y}/rust}{
 \node[text=\tone] at (\x,0) {$\lab$};
}
\node[text=ink] at (1,-1.63) {$V\ (2,6)$};
\node[text=sea] at (4.4,-1.63) {$\chi\ (1,3)$};
\node[text=rust] at (8.25,-1.63) {$V\chi$};
\foreach \x/\y in {1/ink,4.4/sea}{
 \draw[->,\y] (\x,-.29)--(\x,-1.34);
 \node[anchor=west,text=\y] at (\x+.1,-.82) {$\FT$};
}
\foreach \y in {0,-1.63}{
 \node at (2.7,\y) {$\otimes$};
 \draw[->,guide] (5.46,\y)--(7.03,\y);
}
\draw[<->,rust] (8.25,-.29)--(8.25,-1.34);
\node[anchor=west,text=rust,align=left,font=\footnotesize] at (8.41,-.82)
 {Swan\\$18+k\leftrightarrow k$};
\end{tikzpicture}
\caption{The two input ranks fall by their Swan conductors.
Pairs in parentheses give rank and Swan. The right arrow compares
numbers by the virtual recursion. It asserts no tensor compatibility
of the Fourier functor.}\label{w40:fig:reduce}
\end{figure}
The common square root matters for odd $k$. Changing $V$ by
the unramified sign replaces $\zeta$ by $-\zeta$. In the
formula for the pair root the two signs cancel,
\[
 \underbrace{(-1)^k}_{\text{change in }W(V\chi)}
 \ \underbrace{(-1)^{6-k}}_{\text{phase correction}}=1 .
\]
For example, at $k=3$ the pair Swan is $21$ and each factor
changes sign. At $k=6$ the entire phase correction disappears.
The accompanying notes give the quadratic evaluations
for the $48+22$ induced families and the $28$ families of
trivial unramified stabilizer, with all four probes retained.
Corollary~\ref{w40:cor:contact} does not identify the corresponding
split integrals.
\section{Assembly with the two remaining calculations}\label{w40:sec:all}
Here we use the calculations in \cite{w40:Layers}. Corollary~\ref{w40:cor:gain}
is independent of them. We count families, that is, orbits under
all unramified twists.

\begin{proposition}[Conditional assembly]\label{w40:pr:all}
Use the inputs of Theorem~\ref{w40:th:main} and the local calculations
specified below from \cite{w40:Layers}. Then all $9324$ families
at rank eight and Swan eight admit one equivariant bijection
preserving determinants and ordinary factors against all tests
of ranks one through four.
\end{proposition}

\begin{figure}[ht]\hypertarget{w40:figure.10}{}
\centering
\begin{tikzpicture}[plate,x=1cm,y=1cm]
\node[anchor=east,text=guide] at (-.34,.56) {Swan};
\node[anchor=west,text=guide] at (0,.56) {Additional families};
\node[anchor=east,text=guide] at (10.45,.56) {Running total};
\foreach \s/\i/\q/\val/\base/\tone in {2/0/5/9140/9135/ink,5/1/16/9156/9140/ink,4/2/70/9226/9156/sea,6/3/98/9324/9226/sea}{
 \node[anchor=east] at (-.55,-.53*\i) {$\s$};
 \fill[\tone] (0,-.53*\i-.125) rectangle (.070*\q,-.53*\i+.125);
 \node[anchor=west,text=\tone] at (.070*\q+.1,-.53*\i) {$+\q$};
 \node[anchor=east] at (10.15,-.53*\i) {$\val$};
}
\draw[guide!60] (-1.3,-.80)--(10.45,-.80);
\end{tikzpicture}
\caption{Starting with the $9135$ families of \cite[Corollary
19.1]{w40:RC}, the first two rows use Theorem~\ref{w40:th:main}.
The last two use the additional calculations of
Proposition~\ref{w40:pr:all}. At Swan four the three previously
included families are excluded from the bar.}
\label{w40:fig:counts}
\end{figure}
For the inducing types, their stabilizers and the test evaluations
we use the occurrence and joint flag formulas of
\cite[\S\S 5--7, 16, 18 and Proposition 21.5]{w38:R}, the lower
comparisons including \cite[Theorem I.1]{w38:Q}, and the specific
weak integrals derived in \cite{w40:Layers}. These local inputs
have yet to receive a full independent check.

\begin{proof}
At Swan four, Sections 1--6 of \texttt{Four} give the decomposition
\[
 \underbrace{3+6+45}_{54\ \text{of torsion }4}
 +\underbrace{1+3+9}_{13\ \text{of torsion }2}
 +\underbrace{6}_{\text{torsion }1}=73.
\]
The common quartic with trivial
stabilizer on the lower side is fixed under extension of
constants by the argument of Section 3 of that note. The
equal-level tests are the quadratic of Swan one and the five
quartics of Swan two, up to unramified twist. The diagonal
calculations, including the repeated classes and the three
signs in Section 6.4, give simultaneous readings against these
probes. Section 1 recovers the other comparisons. The standard
values and twist actions fix the lifts, giving the required
bijection. Three of the $54$ classes were already included in
\cite[Corollary 19.1]{w40:RC}, with the same partners by local
converse.

\stephead{Seven tests at Swan six}
The reduction in \texttt{Six} uses the standard
factor, the break-one line, one cubic of Swan two and the four
quartics of Swan three. Write
\[
 U=H_{X,1}(1+T),\qquad U^2=(-1)^B,\qquad
 (-1)^C=H_{X,1}(1+T^3).
\]
The break-one line gives $U$. Denote the
normalized quadratic reading by $(-1)^\alpha$ and the two
cubic readings by $q_\pm$, with $q_+$ the measured one.
Each quartic conductor determines $C$, which is one precisely
at full pair Swan $24$. The formulas of \texttt{Six} give
\[
       q_+/q_-=(-1)^{\alpha+C},\qquad
       q_\pm^2=(-1)^{B+C+\alpha(1+C)}.
\]
Let $P_{Y_0},P_{Y_1}$ be the pair roots for the two quartics
with $H_{Y_i,1}(1+T)^2=1$. At $C=1$ the coprime calculation
gives $P_{Y_1}/P_{Y_0}=(-1)^{B+\alpha}$. We can now recover
the quadratic and the other cubic in that order,
\[
 (-1)^\alpha=(-1)^B
 \begin{cases}
   q_+^2 & C=0,\\
   P_{Y_1}/P_{Y_0} & C=1,
 \end{cases}
 \qquad
 q_-=(-1)^{\alpha+C}q_+.
\]
The two generators
$1+T,1+T^3$ suffice at the upper endpoint, and the quadratic
determines the lower endpoint. Strict cuts dispose of the rest.

\stephead{Rank-two calculations}
Corollary~\ref{w40:cor:contact} reduces the four arithmetic
readings to character twists in rank two. In \texttt{Six} the
$48$ families with full quartic Swan and the $22$ other
induced families are evaluated by line sums over $\F_4$.
For the $28$ families of trivial stabilizer we use
\texttt{Quadratic}. It constructs the quadratic rows by twisting
minimal types of Swan $1,3,5$ with the break-three line, giving
$4,8,16$ rows respectively. In each case writing $k$ for
the transformed pair Swan, the direct integral is constant and
the dual coefficient is taken on determinant valuation $-k$.
The resulting finite sums are over two binary entries per
grade through grade six. No identification of an octic
extension on the Weil side is required.

\stephead{Matching the labeled tuples}
The split formulas are in \texttt{Six} for the $48$ families,
\texttt{Contact22} for the repeated, exchanged and nonbinary
cases, and \texttt{Contact12} and \texttt{Contact16} for the
three odd critical indices. Comparing the entire tuples gives
$98$ distinct records. The accompanying computations evaluate
the formulas on the two sides before comparison. In particular
the records for different probes are kept together.

\begin{figure}[htbp]\hypertarget{w40:figure.11}{}
\centering
\def\patternrows{0/2/24/24/24/24/48/192,1/2/22/22/22/22/12/48,2/2/20/20/22/22/6/24,3/2/18/20/22/22/4/16,4/1/23/23/23/23/16/128,5/1/21/21/22/22/8/64,6/1/19/20/22/22/4/32}
\begin{tikzpicture}[plate,x=1pt,y=1pt]
 \node[text=guide] at (39,23) {Torsion};
 \node[text=guide] at (146,23) {Four pair Swans};
 \node[text=guide] at (237,23) {Families};
 \node[text=guide] at (338,23) {Centered rows};
 \draw[guide!55,line width=.4pt] (0,12)--(412,12) (0,-69)--(412,-69);
 \foreach \y/\t/\mult in {-27/2/4,-102/1/8}{
   \node[text=ink] at (37,\y+8) {Order $\t$};
   \node[text=guide,font=\footnotesize] at (37,\y-7) {$\mult$ per family};
 }
 \foreach \i/\tor/\aa/\bb/\cc/\dd/\fam/\lifts in \patternrows{
   \pgfmathsetmacro{\y}{-18*\i-(\i>3 ? 12 : 0)}
   \foreach \x/\v in {104/\aa,132/\bb,160/\cc,188/\dd}{
     \ifodd\v\relax
       \draw[fill=rust!10,draw=rust] (\x-12,\y-7) rectangle (\x+12,\y+7);
       \node[rust] at (\x,\y) {$\mathbf{\v}$};
     \else
       \fill[ink!7] (\x-12,\y-7) rectangle (\x+12,\y+7);
       \node[ink] at (\x,\y) {$\v$};
     \fi
   }
   \node at (237,\y) {$\fam$};
   \fill[sea!85] (273,\y-3.5) rectangle (273+.55*\lifts,\y+3.5);
   \node[anchor=east] at (411,\y) {$\lifts$};
 }
\end{tikzpicture}
\caption{The $98$ families at Swan six, grouped by the four quartic
pair Swans. We sort the entries only for display. We compare the
rows with their probe labels intact. Each outlined odd entry gives
a phase that separates two lifts with the same standard root.}
\label{w40:fig:contacts}
\end{figure}
\stephead{Lifting each family}
Figure~\ref{w40:fig:contacts} records the two multiplicities.
For torsion two, $W^4$ fixes the orbit of four standard phases,
which are distinct under the centered twists. For torsion one,
an odd quartic conductor occurs. Its phase distinguishes the
two lifts over each $W$ because $\nu_{-1}$ changes its sign.
The first odd phase is compared by its normalized square and
any further odd phases by their ratios to the first. On each side
the number of centered rows is therefore
\[
 \underbrace{(48+12+6+4)}_{70}\cdot 4
 +\underbrace{(16+8+4)}_{28}\cdot 8=504.
\]
The
coincident twist laws give the comparison on entire orbits.

\stephead{Returning to Swan eight}
We twist back by the same scalar line as in
Corollary~\ref{w40:cor:gain}. The domains are disjoint after
removing the three overlaps. The result is injective on
$9156+70+98=9324$ orbits, as in Figure~\ref{w40:fig:counts}.
Each image is a full orbit,
so surjectivity follows from the local split count in
\cite[Corollary 19.3]{w40:RC}.
\end{proof}
\section{Calculations at Swan conductors two and five}
At Swan conductor two we calculate stabilizers and unramified covariance for exponents modulo $48$. At Swan conductor five we use both cubic responses and track the common sign through a drop.

\KMevidence{Exact check}
We compute the finite matrices and line sums independently.

We give written proofs of the local constructions, measure
arguments and Fourier identities. We state the remaining local inputs in Proposition~\ref{w40:pr:all}.

\bookmark[level=2,dest=w40:figure.1]{Guide to the figures}
\bookmark[level=3,dest=w40:figure.1]{1. Centered lifts at Swan two}
\bookmark[level=3,dest=w40:figure.2]{2. Three rank reductions}
\bookmark[level=3,dest=w40:figure.3]{3. Squaring the eight-state matrix}
\bookmark[level=3,dest=w40:figure.4]{4. Pairing the eight coordinates}
\bookmark[level=3,dest=w40:figure.5]{5. Support on the two determinant shells}
\bookmark[level=3,dest=w40:figure.6]{6. Descent along the cubic cover}
\bookmark[level=3,dest=w40:figure.7]{7. A quotient of two 64-term sums}
\bookmark[level=3,dest=w40:figure.8]{8. Cyclic offsets in the resultant}
\bookmark[level=3,dest=w40:figure.9]{9. From a quartic test to a line twist}
\bookmark[level=3,dest=w40:figure.10]{10. Contributions to the conditional count}
\bookmark[level=3,dest=w40:figure.11]{11. From 98 families to 504 centered rows}

\KMfinish
\KMstart{41}
\def\KMchap{41}\def\KMguide{kmpart9}\def\KMpart{IX}\def\KMrunning{A split change of rank}\def\KMbridge{What operation on the general linear group corresponds to the Fourier step on the Weil side? For unequal slopes below one, we change the base prime on a simple field line from \(t\) to \(t\beta\) and compute the differential correction to the principal character.}
\def\chaptername{Chapter 41\space\textperiodcentered\space\S}
\KMarticle
\KMreset{corollary}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother

\definecolor{ink}{gray}{0}
\colorlet{sea}{KMteal}
\colorlet{rust}{KMrust}

\hypersetup{colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,pdfauthor={Komorebi P.},pdftitle={A split rank change for local Langlands comparisons at unequal slopes}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\F}{\mathbf F}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\res}{\operatorname{res}}
\newcommand{\sw}{\operatorname{Sw}}
\newcommand{\gl}{\operatorname{GL}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\dd}{\mathrm d}
\newcommand{\dl}{\mathrm d\log}
\newcommand{\p}{\mathfrak P}
\newcommand{\oo}{\mathcal O}
\newcommand{\step}[1]{\par\smallskip\noindent\emph{#1.}\enspace\ignorespaces}
\setlength{\emergencystretch}{1.5em}
\title[A split rank change at unequal slopes]{A split rank change for local Langlands comparisons at unequal slopes}
\author{Komorebi P.}
\date{December 30, 2026}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother
\makeatletter
\@ifundefined{color@ink}{}{\colorlet{ink}{black}}%

\ifdefined\hypersetup\hypersetup{hidelinks,colorlinks=false,linkcolor=black,citecolor=black,urlcolor=black}\fi

\makeatother

\KMbegin

\hypertarget{work41}{}\label{work41}\pdfbookmark[1]{41. A split rank change for local Langlands comparisons at unequal slopes}{workmark41}

\maketitle
\begin{abstract}
On a simple field line we replace the base uniformizer $t$ by $t\beta$.
For coprime rank and Swan conductor over the binary Laurent series
field, this gives a bijection of inertial classes under the local
inputs specified below. A differential correction to the principal
character gives the split analogue of the one-step Weil identity for
two unequal slopes below one. We also compare standard powers,
including the middle sign at even Swan conductor. We apply this
calculation to odd rank $n$ and Swan conductor $n-2$ in both
characteristics, under a compatible lower system. A two-point
interpolation argument recovers every level-one polynomial from
the lower comparisons. It removes a separate digit hypothesis
both here and at Swan conductor $n-1$.
\end{abstract}

\section{The comparison}
Let $F=\F_2((t))$ and $L=\F_2((u))$. We use geometric reciprocity.
In either variable the additive character is $+1$ for constant
coefficient zero and $-1$ for constant coefficient one. For an
individual row or ordinary pair we write $W$ for the phase of the local
epsilon factor at $1/2$. Use unitary lifts, centered by making the
central character one on the base uniformizer. A family is an orbit
under unramified twisting. We use the following local inputs.
\begin{itemize}
\item Use minimal simple types on a full ideal chain with
multiplicity one, including occurrence and irreducibility
\cite[\S6 and Local input 16.1]{w38:R}. We take the local count in
\cite[\S1]{w38:Count}. For rank $d$ prime to the positive Swan conductor
$v$ it gives $2^{v-1}$ families and trivial unramified stabilizers.
\item Use the ordinary unequal-level matrix formula of
\cite{w40:RC}, the Godement--Jacquet functional equation~\cite[Ch.~I]{w39:GJ} and the
cyclic operator calculation in the section on standard root numbers
in \cite{w40:RC}. We spell out the change needed in the latter calculation.
For the corresponding Weil calculation see
\S\ref{w40:sec:uniform} of \hyperlink{work40}{Chapter~40}.
\end{itemize}

\begin{theorem}\label{w41:main}
For $0<v<n$ with $(n,v)=1$, put $a=n-v$. There is a choice of
bijection from rank $n$, Swan $v$ families over $F$ to rank $a$,
Swan $v$ families over $L$. For centered lifts $X,V$ in corresponding
families,
\begin{equation}\label{w41:standard}
                    W(X)^n=W(V)^a .
\end{equation}
Make these choices once in each bidegree. Let $Y,U$ correspond in
bidegrees $(r,w),(c,w)$ with $c=r-w$, $(r,w)=1$ and
$0<v/n<w/r<1$. Then
\begin{equation}\label{w41:pair}
 \frac{W(X\times Y)}{W(Y)^n}
       =\frac{W(V\times U)}{W(U)^a},\qquad
 \sw(X\times Y)=vw+\sw(V\times U).
\end{equation}
\end{theorem}

\noindent The construction uses no correspondence in rank $n$.
Only the original centers are necessarily unramified. In particular
one must retain the central character term on the right of \eqref{w41:pair}.

\begin{figure}[htb]\hypertarget{w41:figure.1}{}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small,thick]
 \foreach \x/\q/\s/\t/\col in {0/X/V/{n-v}/ink,4.8/Y/U/{r-w}/sea}{
   \node[\col] at (\x,0){$\q$};
   \node[\col] at (\x,-1.58){$\s$};
   \draw[->,\col] (\x,-.25)--node[right] {$\t$}(\x,-1.31);
 }
 \draw[->,ink] (.47,0)--node[above] {$v/n<w/r$}(4.33,0);
 \draw[->,sea] (.47,-1.58)--node[below] {$v/a<w/c$}(4.33,-1.58);
 \node[anchor=east] at (-.72,0) {Prime $t$};
 \node[anchor=east] at (-.72,-1.58) {Prime $u$};
 \node[anchor=west] at (6,0) {Pair Swan $nw$};
 \node[anchor=west] at (6,-1.58) {Pair Swan $aw$};
 \draw[->,rust] (6.3,-.29)--node[right] {$-vw$}(6.3,-1.28);
\end{tikzpicture}
\caption{The vertical labels give the new ranks. The two field
lines use their own parameters to realize the same base variable $u$.}
\end{figure}

\step{Relation to the Weil calculation}
Coprimality gives a unique $s_X$ with
$W(X)=s_X^{-a}$ and $W(V)=s_X^{-n}$ by \eqref{w41:standard}
and B\'ezout. Define $s_Y$ likewise. With $k=\sw(V\times U)=aw$,
\eqref{w41:pair} says
\[
 W(X\times Y)=W(V\times U)s_X^{k-aw}s_Y^{k-cv}.
\]
Indeed $ar-cn=aw-cv$. For unequal original ranks the exponents
agree with \cite[Theorem 6.1]{w41:Lower}. A comparison with Weil rows still
requires compatible partners in the transformed bidegrees.

\section{Changing the field on a simple line}
Let $K=\F_2((x))$ with its integral valuation. Fix integers $e,h$
such that $ne-vh=1$. Set $b=\lceil v/2\rceil$ and $l=\lfloor v/2\rfloor+1$.
For each polynomial $M_0\in 1+x\F_2[x]$ of degree $<b$ take
$M=M_0+x^N$ with $N>2(n+v)$ odd. Define
\begin{equation}\label{w41:coordinates}
 t=x^n M^{-h},\qquad \beta=x^{-v}M^e,\qquad
 u=t\beta=x^a M^{-(h-e)}.
\end{equation}
The formulas have an integral inverse,
\[
 x=t^e\beta^h=u^e\beta^{h-e},\qquad
 M=t^v\beta^n=u^v\beta^a.
\]
Hence $\beta$ generates $K$ over each base. The degrees $n,a$
are the respective orders of the base primes. Either odd degree
gives separability at once. For an even degree the corresponding
exponent of $M$ is odd by B\'ezout and $M'\ne0$. This also gives
separability. The parameter is minimal on both sides by coprimality
and total ramification.

\step{Residues}
Write $\res_K$ for the coefficient of $x^{-1}\dd x$.
For either base prime $q=t,u$ put
\[
 \epsilon_q(z)=(-1)^{[q^0]\tr_{K/\F_2((q))}(z)}
              =(-1)^{\res_K z\,\dl q}.
\]
Indeed, for $q=f(x)$ and integral $g$, prepare $f(x)-T$ as a unit
times the monic distinguished polynomial in $x$ over $\F_2[[T]]$.
Its logarithmic derivative in $x$ is regular apart from the sum of
$(x-x_i)^{-1}$ over the conjugates. Multiply by $g(x)\dd x$ and
take residues, expanding in $T$ on the left and in $x_i/x$ on the
right. This gives $[T^j]\tr(g)=\res_K gf' f^{-j-1}\dd x$
for $j\ge0$ since all $x_i$ have positive $T$-valuation.
Multiplication by a power of $q$ gives the Laurent case.

\begin{lemma}\label{w41:transport}
For a principal character $\theta$ satisfying
$\theta(1+z)=\epsilon_t(\beta z)$ for $\ord_x z\ge l$, put
\[
 C_\beta(g)=(-1)^{\res_K\beta\,\dl g},\qquad
 \theta'(g)=\theta(g)C_\beta(g) \qquad(g\in 1+x\oo_K).
\]
Then $\theta'(1+z)=\epsilon_u(\beta z)$ on the same range.
Multiplication by $C_\beta$ bijects the sets of extensions.
\end{lemma}
\begin{proof}
For $\ord_x z\ge l$ the term $\beta z\,\dd z/(1+z)$ has zero
residue since $2l>v$. In characteristic two,
\[
 \res_K\beta\,\dl(1+z)=\res_K\beta\,\dd z
      =\res_K z\,\dd\beta=\res_K\beta z\,(\dl u+\dl t).
\]
The correction is multiplicative and squares to one.
\end{proof}

\begin{proposition}\label{w41:families}
The labels $(M_0,\theta)$ over $F$ and $(M_0,\theta')$ over $L$
each give every family exactly once.
\end{proposition}
\begin{proof}
Use $(q,d,j)=(t,n,h)$ or $(u,a,h-e)$, so $de-vj=1$.
Write $\p^i$ for endomorphisms raising the ideal chain by at least
$i$. Use the minimal construction with group $K^\times(1+\p^b)$
and strict character on $1+\p^l$ given by the trace against $\beta$.
The actions on $1+x\oo_K$ are scalar even in the Heisenberg case,
since these units lie in $H^1$ and the representation restricts
there to copies of the simple character. The two prescriptions
agree on $1+x^l\oo_K$ and the strict trace is invariant under
field conjugations by cyclicity. Thus each extension is allowed.
The standard integral below has dual determinant valuation $-v$
and constant direct term, giving Swan $v$. For $d=1$ the strict
sign is negative on $1+q^v$ and trivial on $1+q^{v+1}\oo_K$.
Each character then has a unique extension with value one on $q$.
There are
$2^{b-1}2^{l-1}=2^{v-1}$ labels on each side.

\step{Forcing the ideal chain}
Suppose two inducing representations intertwine up to unramified
twist, as is necessary for equal families by compact induction.
Identify their chains by the bases of powers of the respective primes.
The affine Bruhat decomposition writes an intertwiner as $g=i_2wi_1$
with $w$ monomial and $i_1,i_2$ in the Iwahori.
The Iwahori acts trivially on associated
grades over $\F_2$. Write $i\mapsto i+D_i$ for the permutation
of the periodic basis indices, with $D_{i+d}=D_i$.
Take the grade-$v$ matrix unit $E$ from $i$ to $i+v$.
Test $i_1^{-1}(1+E)i_1$. This gives sign $-1$
because $\beta$ shifts the grades by
$-v$ with leading coefficient one. Its image is
$1+i_2wEw^{-1}i_2^{-1}$. If $D_{i+v}>D_i$, the increment
has grade $>v$ and gives sign $+1$ on the intersection.
Thus $D_{i+v}\le D_i$ for every $i$. Coprimality makes $D$ constant.
The intertwiner $g$ therefore shifts the whole chain.

\step{Recovering the label}
Put $\widetilde\beta=g^{-1}\beta_2g$ and $\beta=\beta_1$.
The trace dual of $\p^l$ is $\p^{1-l}$, as is seen entry by entry
on the complete chain. Hence
\[
 \widetilde\beta-\beta\in\p^{-v+b},\quad
 q^e\widetilde\beta^j-x\in\p^{1+b},\quad
 q^v\widetilde\beta^d-M(x)\in\p^b .
\]
The last two follow by telescoping, using the inverse identity
for negative powers. Substituting the second relation in the third
shows the two $M_0$ agree modulo $x^b$, hence agree exactly.

Identify the resulting field models. After a field translation
$g$ lies in $1+\p$. If $g=1+Z$ with $Z\in\p^i$, $1\le i<b$,
then $[Z,\beta]\in\p^{b-v}$. Thus its grade-$i$ coefficients
are constant along the shift by $v$ and hence constant. Multiplying
by a field unit removes this grade. Induction puts the original
$g$ in $K^\times(1+\p^b)$. Intertwining inside the inducing group
forces identical scalar characters on the field units. The local
count now proves exhaustion.
\end{proof}

\section{The two pair factors}
Use $\beta,\delta$ for the ordinary parameters of the two rows.
The primes on $E'_\beta,P'_\beta,E'_\delta,P'_\delta$ denote
the change of base. Put
\[
 \begin{aligned}
 E_\beta(t,s)&=\det_F(1-s\beta),&
 P_\beta(Z)&=Z^n E_\beta(t,Z^{-1}),\\
 E'_\beta(u,s)&=\det_L(1-s\beta),&
 P'_\beta(Z)&=Z^a E'_\beta(u,Z^{-1}).
 \end{aligned}
\]
Make the analogous definitions for $\delta$. The two fields
have distinct coordinates $x$. We evaluate each expression on
the field line indicated by its argument.

\begin{lemma}\label{w41:prepare}
There is a unit $B\in1+us\,\F_2[[u,s]]$ with
\[
 u^v E_\beta(us,s)= B(u,s)\,u^v E'_\beta(u,s).
\]
In particular $[t^0]\tr_F\beta=[u^0]\tr_L\beta$.
\end{lemma}
\begin{proof}
In $E_\beta$ a term $t^j s^i$ has $j\ge-\lfloor iv/n\rfloor$.
Consequently the left side belongs to $\F_2[[u,s]]$. At $u=0$
only $(i,j)=(n,-v)$ survives and gives $s^a$. At $s=0$
the value is $u^v$. The distinguished factor of degree $a$ in
$s$ vanishes at $1/\beta$ since $u/\beta=t$. This element has
degree $a$ over $L$, so the factor is a scalar multiple of
$E'_\beta$. Setting $s=0$ fixes the normalization. At $u=0$
the normalized right polynomial also gives $s^a$ by the valuation
bounds for the transformed roots. Thus $B(0,s)=B(u,0)=1$.

For the trace assertion divide out $u^v$ and take the coefficient
of $s$ and constant coefficient in $u$. In the substitution the
only term contributing has $j=0,i=1$. The remaining unit contributes
zero to this coefficient.
\end{proof}

\step{The two field arguments}
Define
\[
 g_\beta=u^w P'_\delta(\beta),\qquad
 g_\delta=E'_\beta(u,\delta^{-1}).
\]
Both are principal units since $v/a<w/c$ and the leading residue
of the normalized determinant of $\delta$ is one.
The original arguments reduce to these units,
\begin{align*}
 \frac{P_\delta(\beta)}{P_\delta(0)}
   &=g_\beta\cdot \frac{B_\delta(u,1/\beta)}{t^w P_\delta(0)}
                                      &&(u=t\beta),\\
 E_\beta(t,1/\delta)&=g_\delta B_\beta(u,1/\delta)
                                      &&(u=t\delta).
\end{align*}
The extra factors lie in $1+t\oo_K$ on the respective lines,
hence act trivially since $n>v$ and $r>w$.

\begin{lemma}\label{w41:sign}
Put $T=[u^0]\tr_L\beta$. The changes of principal character satisfy
\[
                 C_\beta(g_\beta) C_\delta(g_\delta)=(-1)^{wT}.
\]
\end{lemma}
\begin{proof}
Take traces of the two logarithmic differentials over $L$ before
taking residues. In a common separable splitting field let $p$
run over the $a$ conjugates of $\beta$ and $q$ over the $c$
conjugates of $\delta$. Each pair contributes
\[
 p\,\dl(p+q)+q\,\dl(1+p/q)
   =(p+q)\dl(p+q)-\dd q=\dd p .
\]
The denominators are nonzero by the unequal slopes. Summing gives
$c\,\dd\tr_L\beta$, whose residue is zero. The term $u^w$
contributes $w\tr_L(\beta)\,\dl u$, giving the stated sign.
The computation is an equality of forms over $L$ by separability.
In particular we take no residue in the splitting field.
\end{proof}

\begin{proof}[Proof of \eqref{w41:pair}]
Denote the two principal characters by $\theta,\phi$.
The matrix formula in \cite{w40:RC} uses the dual second row.
In characteristic two its parameter is again $\delta$ and its
character is inverted. For the original pair the central character
of $X$ is trivial by centering and $v/n<1$. The normalized phase is
\[
 (-1)^{rT}\theta(g_\beta)^{-1}\phi(g_\delta)^{-1}.
\]
For the new pair the matrix formula includes
$\omega_V(P'_\delta(0)^{-1})$. Since $\omega_V(u)=1$, its product
with $\theta'(P'_\delta(\beta)/P'_\delta(0))^{-1}$ is precisely
$\theta'(g_\beta)^{-1}$. Thus the new normalized phase is
\[
 (-1)^{cT}\theta'(g_\beta)^{-1}\phi'(g_\delta)^{-1}.
\]
The signs agree after Lemma~\ref{w41:sign} since $c+w=r$. The two
pair Swans are $nw$ and $aw$ by the unequal-level formula.
\end{proof}

\step{A sign that moves between the two lines}
Take $(n,v)=(7,5)$, $(e,h)=(3,4)$ and $M_0=1+x+x^2$.
Then $T=[x^5]M^3=1$. On the second line take $(r,w)=(4,3)$,
$(e,h)=(1,1)$ and write $y=u$ for its prime. Vary its polynomial
$N_0$ between $1$ and $1+y$. We keep the high separating digits
implicit. Since $u^3\beta=x$ on the first field, we have
$g_\beta=x+N_0(u)$ through degree five. To compute $g_\delta$,
we first reduce $u^5\beta^2=M$ on the first line in the basis
$1,\beta$. This gives
\[
 u^5P'_\beta(Z)=u^5 Z^2+(u^3+u^4+u^5)Z+1+u+u^2
              \pmod{\text{weight}>5},
\]
where $u^i Z^j$ has weight $2i-5j$. Indeed substitution of
$u=x^2/M$ and $\beta=x^{-5}M^3$ verifies the relation modulo
$x^6$. The weights are distinct on the basis. The omitted terms
give zero modulo $y^4$ after division by $u^5\delta^2$ with
$\delta=y^{-3}N_0(y)$ to this precision.

\begin{figure}[htb]\hypertarget{w41:figure.2}{}
\centering
\begin{tabular}{@{}ccccc@{}}
\toprule
$N_0$ & $g_\beta\bmod x^6$ & $g_\delta\bmod y^4$ &
$C_\beta$ & $C_\delta$\\
\midrule
$1$ & $1+x$ & $1$ &
 \textcolor{rust}{$-1$} & \textcolor{sea}{$+1$}\\
$1+y$ & $1+x+x^2+x^3+x^5$ & $1+y^2+y^3$ &
 \textcolor{sea}{$+1$} & \textcolor{rust}{$-1$}\\
\bottomrule
\end{tabular}
\caption{The two corrections change places. Their product is
$(-1)^{3T}=-1$ for both tests. Dropping either correction would
give one incorrect comparison.}
\end{figure}

\section{Standard powers}
For the base $q=t,u$ use $d=n,a$, $\theta_q=\theta,\theta'$,
and $W_q=W(X),W(V)$, respectively. Both trace signs on $\beta$
are $(-1)^T$. With $M$ from \eqref{w41:coordinates}, we claim
\begin{equation}\label{w41:power}
 W_q^d=(-1)^{dT}\theta_q(M)^{-1}
 \begin{cases}
 1 & v\ \text{odd},\\
 (1-(-1)^{(d-1)/2}\eta_q)/\sqrt2 &v=2m,
 \end{cases}
 \quad \eta_q=\epsilon_q(\beta x^m)\theta_q(1+x^m)
\end{equation}
where $\eta_q$ is needed only in the even case.

\step{The matrix integral}
Let $\Lambda$ be the centered extended type. Use the inverse strict
trace character supported on $1+\p^l$ as in the strict matrix
integral of \cite{w40:RC}. Its Fourier transform is supported on
$\beta+\p^{1-l}=\beta(1+\p^b)$ by the trace duality above.
After dividing by positive factors the operator at $\beta(1+Z)$ is
\[
 (-1)^T\,\psi_q(\tr(\beta Z))\,\Lambda(1+Z)^{-1}
                   \Lambda(\beta)^{-1},\qquad Z\in\p^b ,
\]
where $\psi_q$ is the base sign. The direct integral is positive
scalar. The term with $Z$ depends only on its grade modulo $\p^l$.
For odd $v$ it cancels identically. Also
$\Lambda(\beta)^d=\theta_q(M)$ since $\beta^d=q^{-v}M$.

\step{The middle grade}
For $v=2m$ the degree $d$ is odd. Write
$Zx^i\equiv z_i x^{i+m}\pmod{x^{i+m+1}}$ and define
\[
 T_z=\psi_q(-\tr(\beta Z))\Lambda(1+Z),\qquad
 G=2^{-d/2}\sum_{z\in\F_2^d}T_z^{-1}.
\]
The product law follows from the degree $2m$ cross term,
\[
 T_zT_y=(-1)^{\sum_i z_{i+m}y_i}T_{z+y},
 \quad T_{\mathbf1}=\eta_q I,\quad \eta_q^2=-1 .
\]
Indeed $\beta x^{2m}$ has residue one. Conjugation by $\Lambda(\beta)$
shifts the indices by $2m$ and preserves the trace. These are exactly
the hypotheses in the proof of the cyclic operator lemma of \cite{w40:RC}.
The proof uses $(2m,d)=1$, odd $d$, the displayed cocycle and
irreducibility of the grade operators, which follows from the
Heisenberg construction. In particular it uses no restriction on
$m$ relative to $d$. That proof gives a unitary scalar
$G\Lambda(\beta)^{-1}$ and
\[
 G^d=\frac{1-(-1)^{(d-1)/2}\eta_q}{\sqrt2}I .
\]
For $d=1$ this follows directly from the two summands. This proves
\eqref{w41:power}, retaining the trace phase in $\eta_q$.

\begin{proof}[Proof of \eqref{w41:standard}]
First,
\[
 C_\beta(M)=(-1)^{\res_K\beta(v\dl t+n\dl\beta)}
           =(-1)^{vT},
\]
since $\dd\beta$ is exact. This accounts for the difference
between the two exponents $nT$ and $aT$. At $v=2m$ the remaining
change is
\begin{align*}
 \eta_u/\eta_t
 &=(-1)^{\res_K(x^m\dd\beta+\beta\,\dl(1+x^m))}\\
 &=(-1)^{\res_K\beta x^m\dd(x^m)/(1+x^m)}
   =(-1)^m .
\end{align*}
Here $\beta x^{2m}$ has constant term one. This is exactly the
change of $(-1)^{(d-1)/2}$, since $a=n-2m$. The two middle factors
therefore agree.
\end{proof}

\section{Odd rank and Swan conductor two below the rank}\label{w41:app}
We retain the base field $\F_2((t))$. Write $G_j$ for principal
units modulo $1+T^{j+1}\F_2[[T]]$. We use the endpoint convention
of \cite{w40:RC}. For a row $Y$ of rank $r$ and positive Swan $w<r$,
let $H_Y$ be its forward character at level one. With $c=r-w$
it factors through $G_{\lfloor w/c\rfloor}$. On the Weil side
this is the inverse determinant on principal units of the wild
Fourier transform. The other summands have tame determinant there.

\begin{lemma}\label{w41:endpoint}
On the split side the bijection of Theorem~\ref{w41:main}
satisfies $H_X(f)=\omega_V(f(u))^{-1}$ for every principal unit $f$.
\end{lemma}
\begin{proof}
Write $E_\beta(t,s)=\sum d_j(t)s^j$ and
$p_i(f)=[T^i](-Tf'/f)$. In Lemma~\ref{w41:prepare} compare coefficients
of $s$ after dividing by $u^v$. The coefficient of $u^{-i}$ in
$\tr_L\beta$ is $[t^{-i}]d_{i+1}(t)$ for $i>0$, with missing entries
zero. Thus
\[
 \res_K\beta\,\dl f(u)
  =\sum_{i\ge1}[t^{-i}]d_{i+1}(t)\,p_i(f).
\]
This is precisely the logarithmic term in the split endpoint of
\cite{w40:RC}. The field term is $\theta(f(t\beta))^{-1}$.
Lemma~\ref{w41:transport} combines the two terms into the asserted
inverse central value.
\end{proof}

\begin{theorem}\label{w41:two}
Let $n\ge5$ be odd, $v=n-2$. Use the inputs of Theorem~\ref{w41:main},
the local Fourier equivalence and Theorem 6.1 of \cite{w41:Lower},
the reciprocal cuts and endpoint formulas of \cite{w40:RC},
and the determinant variation theorem \cite[Theorem 4.6]{w38:DH}.
Take a quadratic correspondence over $L$ preserving Swan conductors,
determinants, standard factors, unramified twists and line twists.
Over $F$ use compatible lower bijections through rank $\lfloor n/2\rfloor$
preserving Swan conductors, determinants, unramified twists, standard
factors and all half-rank tests. Assume also that they identify the
level-one polynomials, including those of regular probes.
We discharge this last assumption in Section~\ref{w41:allbits}.

Then we obtain an unramified-equivariant bijection at rank $n$ and
Swan $n-2$, preserving determinant as center and ordinary factors
against every prescribed irreducible test through half rank, with
no bound on test conductor.
\end{theorem}

\begin{proof}
On the Weil side transform the family of $X$ to rank two, Swan $v$.
Use its quadratic partner and the inverse split bijection of
Theorem~\ref{w41:main} to obtain the split family of $X$. In both
calculations we may center the transformed lift $V$ at $u$. By
\eqref{w41:standard} and the Weil power identity, $W(X)^n=W(V)^2$
agrees on both sides. For the original rows the centered twists
$z^n=1$ multiply $W(X)$ by $z^v$. Since $(n,v)=1$ they give each
root exactly once. Matching these roots and extending by unramified
twists is therefore well defined. The original centers are trivial
after centering, since their levels are below one.

\step{The lower characters}
Center the lower rows of level below one by unramified twisting.
For every positive lower slope $w/r<1$ the characters $H_Y$
agree on the two sides. Indeed let $m=\lfloor r/2\rfloor$.
Regular probes of degrees at most $m$ identify the values on all
irreducible polynomials of these degrees with constant term one.
Their products generate through degree $2m$. For $m<j\le2m$,
the quotient
\[
 \frac{(1+T^m)(1+T^{j-m})}{1+T^m+T^{j-m}}
 \equiv1+T^j\pmod{T^{j+1}}
\]
supplies the missing leading degree, as in \cite{w40:RC}.
Now $\lfloor w/c\rfloor\le r-1\le 2m$.

\step{Dividing the tests}
Tame tests and those of level $>1$ are disposed of by the strict
cuts, using the matched standard roots. At level one apply
Lemma~\ref{w41:endpoint}, the matched determinant of $V$ and the
assumed polynomial identification. For all other tests,
\[
 0<w/r<1,\qquad c=r-w\ge1,\qquad
 \frac{c}{r}\ge\frac1r>\frac2n .
\]
Thus $X$ is deeper. Write $U$ for the transformed Weil test,
normalized at $u$. The Weil identity gives
\begin{equation}\label{w41:quotient}
 \frac{W(X\otimes Y)}{W(X)^r}
                =\frac{W(V\otimes U)}{W(V)^c}.
\end{equation}

\begin{figure}[htb]\hypertarget{w41:figure.3}{}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
 \node[ink] at (1.8,1.96) {Test $(r,w)$};
 \node[ink] at (6.25,1.96) {After one step $(c,w)$};
 \node[ink] at (10.55,1.96) {Data used};
 \draw[ink!40] (.3,1.68)--(12.35,1.68);
 \foreach \r/\w/\c/\y/\col/\obs in
 {2/1/1/1.3/ink/{line of break one},3/2/1/.81/ink/{line of break two},4/3/1/.32/ink/{line of break three},3/1/2/-.43/sea/{trivial quotient},4/1/3/-.92/sea/{trivial quotient},4/2/2/-1.41/sea/{one binary digit}}{
   \node at (1.8,\y) {$(\r,\w)$};
   \draw[->,\col] (2.7,\y)--(5.3,\y);
   \node[\col] at (6.25,\y) {$(\c,\w)$};
   \draw[->,\col] (7.25,\y)--(8.45,\y);
   \node[\col] at (10.55,\y) {\obs};
 }
 \draw[ink!32] (.3,-.05)--(12.35,-.05);
\end{tikzpicture}
\caption{All test bidegrees of positive slope below one for rank
nine and Swan seven. In the last three rows the transformed Weil test
enters only through its determinant.}\label{w41:ninefig}
\end{figure}

\noindent
When $c=1$, the test has coprime rank and Swan. Theorem~\ref{w41:main}
gives the same formula on the split side after exchanging the slots.
The transformed lines agree by Lemma~\ref{w41:endpoint} and equality
of $H_Y$, since we normalized them at $u$ and the residue field is
binary. The quadratic comparison with this line suffices.

\step{The strict range in the transformed coordinate}
For $c\ge2$ we have $2w/c\le r-2<v/2$.
The determinant variation theorem applied to the virtual row
$U-(c-1)\mathbf1-\det U$ of rank zero and determinant one replaces
the right side of \eqref{w41:quotient} by $W(V\otimes\det U)/W(V)$.
It is enough to apply the quadratic correspondence to this one line.
Let
\[
 A(u)=u^vP'_\beta(0)\in 1+u\F_2[[u]],\qquad J=\lfloor w/c\rfloor .
\]
The line has break $j\le J$ and value one on $u$.
The split matrix formula for its twist on $V$ gives
$(\det U)(A)^{-1}=H_Y(A)$.
Indeed for a positive break and line parameter $\gamma$ of valuation
$-j$, $P'_\beta(\gamma)/P'_\beta(0)$ differs from one at valuation
at least $v/2-j>j$. The reverse displacement $-\gamma/\beta$
is strict and its trace cancels the frame. This leaves only the
central factor. At break zero the normalized line is trivial.

\step{The same value directly on the split side}
Here $Y$ need not have coprime invariants. Write $D$ for its ordinary
field parameter of valuation $-w/r$, $\ell$ for its multiplicity and $\phi$ for its
character on one copy. Write
\[
 E_D(t,s)=1+\sum_{i=1}^r d_i(t)s^i,\qquad
 \ord_t d_i\ge-\lfloor iw/r\rfloor .
\]
The forward argument is $P_\beta(D)/P_\beta(0)$.
Evaluate Lemma~\ref{w41:prepare} with $u=tD,s=1/D$. Its unit and the
normalizing factor $t^vP_\beta(0)$ act trivially. In
$u^vP'_\beta(D)$ the terms of positive index $i$ in $D$ have
ground valuation at least
\[
             i\bigl(cv/2-w\bigr)/r>w/r.
\]
Thus the forward character contributes $\phi(A(tD))^{-\ell}$.
In the reverse unit $E_D(t,1/\beta)$ all increments are strict,
since
\[
 iv/n-\lfloor iw/r\rfloor
 =\lceil ic/r\rceil-2i/n
 \ \ge\ \lceil ic/r\rceil(1-2r/(cn))>1/2.
\]
Taking the strict trace cancels the $d_1$ term against the frame.
For $i=j+1\ge2$ the trace of $\beta^{-j}$ has valuation at least
$\lceil jv/n\rceil=j$, since $j< n/2$. Only the coefficient
$[t^{-j}]d_{j+1}$ can contribute and it vanishes for $j>J$.

\step{Identifying the trace}
For $1\le j\le J$ we claim that
\begin{equation}\label{w41:recip}
 [t^0]\tr_F((t\beta)^{-j})=p_j(A).
\end{equation}
Indeed set
\[
 Z(T)=P_\beta(T/t)/P_\beta(0)=\det_F(1-T/(t\beta)).
\]
Through degree $J<v/2$ the coefficient of $T^j$ is integral,
since its valuation is at least
$v-j-\lfloor (n-j)v/n\rfloor=0$. Its residue is
$[t^{j-v}]d^{\beta}_{n-j}$, where $d_i^\beta=[s^i]E_\beta(t,s)$.
This is $[u^js^2]u^v E_\beta(us,s)$. By Lemma~\ref{w41:prepare}
it is $[u^j]A$ since in $u^v E'_\beta(u,s)$ every lower power of $s$
has coefficient of valuation at least $v/2$, and $B(u,0)=1$.
Logarithmic differentiation gives \eqref{w41:recip}.
Consequently the reverse sign after the frame cancellation is
\[
 (-1)^{\sum_{j=1}^J ([t^{-j}]d_{j+1})\,p_j(A)} .
\]
Together with the forward character this is exactly $H_Y(A)$ by
the split endpoint formula. We have proved equality on the same
large row for every test. All original pair levels differ, so the
Euler factors are trivial and the pair Swan is $\max(rv,nw)$.
Unramified covariance restores the full factors.
\end{proof}

\step{Rank nine at Swan seven}
There are $2^6=64$ families. Figure~\ref{w41:ninefig} includes the
quartic of Swan two, allowing repeated types. Here $J=1$, so
the quotient is $H_Y(A)$ and uses only $[u]A$.
The argument never chooses a rank-two transform of that
quartic on the split side.

\section{Changing the original ground field}\label{w41:mixed}
Let $F_*$ be any mixed-characteristic local field with binary
residue field and prime $t_*$. Use a character of conductor ideal
$\mathfrak p_{F_*}$. We continue to perform the rank change over
$L=\F_2((u))$.

\begin{lemma}\label{w41:digits}
For every original coprime model of Section 2 there is a model
over $F_*$ with the same principal character on the truncated
units, the same centered standard power and the same $H_X$.
The families so obtained exhaust the bidegree over $F_*$.
For two such models of unequal slopes below one, the normalized
left side of \eqref{w41:pair} is unchanged.
\end{lemma}
\begin{proof}
Keep $e,h$ from \eqref{w41:coordinates}. Lift $M$ coefficientwise
by $0,1$. All integer powers of this unit are integral series.
Prepare $x^n-t_* M(x)^h$ at $x=0$.
Its distinguished polynomial is Eisenstein of degree $n$ since
its constant coefficient has valuation one. Use a root $x$ and
$\beta=x^{-v}M(x)^e$. We still have $x=t_*^e\beta^h$ and
$M=t_*^v\beta^n$. The truncated rings through degree $v<n$
are identified by $x$, since $2$ has order at least $n$.

\step{Precision of the matrix}
In the basis $1,x,\ldots,x^{n-1}$, the entry in position $(i,j)$
of multiplication by $\beta$ has valuation at least
\[
                 m_{ij}=\left\lceil(j-v-i)/n\right\rceil .
\]
Its coefficient at this bound is the same in the two fields.
Indeed expand $x^j\beta$ successively in the monomials
$x^i t_*^m=x^{i+nm}M^{-hm}$ in order of increasing degree.
The first $n$ degrees starting at $j-v$ use only the binary
truncation modulo $x^n$ after dividing by $x^{j-v}$.
They contain $i+nm_{ij}$ for each $i$. This also proves equality
of constant trace residues for $\beta z$ with integral $z$ read
through degree $v$, since $j-v\le j<j-v+n$. In particular the
strict character on field units agrees.

\begin{figure}[htb]\hypertarget{w41:figure.4}{}
\centering
\begin{tikzpicture}[x=.9cm,y=.57cm,font=\small]
 \node[anchor=east] at (-.65,0) {Row $i$};
 \node[anchor=east] at (-.65,-1) {Power $m_{i3}$};
 \node[anchor=east] at (-.65,-2) {$x$-degree};
 \foreach \j/\i/\m/\d in {0/5/-1/-4,1/6/-1/-3,2/7/-1/-2,3/8/-1/-1,4/0/0/0,5/1/0/1,6/2/0/2,7/3/0/3,8/4/0/4}{
    \ifnum\j<4 \def\tone{ink}\else\def\tone{sea}\fi
    \fill[\tone!9] (\j-.46,-2.44) rectangle (\j+.46,.44);
    \node[\tone] at (\j,0) {$\i$};
    \node at (\j,-1) {$\m$};
    \node[\tone] at (\j,-2) {$\d$};
 }
 \draw[rust,thick] (6.54,-2.44) rectangle (7.46,.44);
 \draw[->,rust] (7,-3.05)--(7,-2.52);
 \node[rust,anchor=east] at (6.95,-3.08) {Diagonal coefficient};
\end{tikzpicture}
\caption{The column $j=3$ at $(n,v)=(9,7)$. Each row occurs once
in degrees $-4$ through $4$. A carry from the first digit has degree
at least $5$, beyond the last entry.}
\end{figure}

In every principal minor of order $k$ the sum of entry bounds in
a permutation is at least $\lceil-kv/n\rceil$, since the row and
column indices cancel. Thus $[s^k]E_\beta$ has the same residue
at this bound over both bases. The reciprocal polynomial divided
by its constant term has the same property at $\lceil kv/n\rceil$
by reversing coefficients.

\step{Consequences}
The field extensions of the strict character now correspond.
The chain argument of Proposition~\ref{w41:families} uses only the
graded residual lines and the exact inverse coordinates, so applies
over $F_*$ as well. Formula~\eqref{w41:power} for the original rank
uses only these trace residues, the unit $M$ and the middle-grade
operators. The product law of the operators remains valid. The
degree-$v$ cross term is integral on the diagonal and its residue
is computed in the same binary grades. This proves the equality
of standard powers. The endpoint formula involves just the
indicated coefficient residues and the value on $f(t_*\beta)$,
so gives the same $H_X$.

Finally, in the two arguments of the unequal-level formula the
increments of index $i\ge1$ have respective shifts at least
\[
 \lceil iw/r\rceil-iv/n>0,\qquad iw/r-\lfloor iv/n\rfloor>0 .
\]
Raising the coefficient valuation by one makes the increment
invisible. At the indicated bound its value on the other line
is given by the binary expression in $x,M$ from \eqref{w41:coordinates},
through degree $v$ or $w$ on that line. Negating the second
parameter for the dual preserves the residues and inverts the
character. The frame sign agrees by the trace calculation.
\end{proof}

\begin{corollary}\label{w41:mixedresult}
The conclusion of Theorem~\ref{w41:two} holds over $F_*$ under the
same hypotheses on its lower system, using the equal-characteristic
quadratic correspondence over $L$, the length-one Weil comparison
\cite[\S2]{w38:CI} and the mixed-characteristic cuts and endpoint of
\cite{w40:RC}.
\end{corollary}
\begin{proof}
Transfer only the original Weil rows of slope below one and
their tensors at length one. Their determinants are unramified
and their phases and conductors agree by the stated comparison.
Use the endpoint in \cite{w40:RC} for the level-one tests themselves,
and its strict cut above level one. On the split side construct the
original partner using Lemma~\ref{w41:digits}. In particular the
two uses of $H$ in Theorem~\ref{w41:two}, on the large row and on
the smaller tests, are valid with the same identifications.
For $c=1$ the split test comes from a unique equal-characteristic
family by Lemma~\ref{w41:digits}. Its transformed line is determined
by $H_Y$. This proves that case.

For $c\ge2$ we need no lift of the smaller split row.
In the forward argument use the polynomial $Z(T)$ from the proof
of \eqref{w41:recip} with the
lifted parameter and $t_*$ in place of $t$, evaluated at $-t_*D$
for the dual convention. Its coefficient of $T^j$ has valuation
at least $-\lfloor 2j/n\rfloor$. Through degree $J$ its residue
still agrees with $A$ by Lemma~\ref{w41:digits} and the coefficient
calculation in \eqref{w41:recip}. Higher terms have valuation after
evaluation at least
\[
 \frac{jc}{r}-\left\lfloor\frac{2j}{n}\right\rfloor
  \quad\begin{cases}
   >w/r,&J<j<n/2,\\
   >1,&n/2<j<n,\\
   >2,&j=n,
  \end{cases}
\]
using $2r<n$ and $c\ge2$. Thus the character still reads the
lift of $A(t_*D)$. The reverse strict inequality is unchanged.
The traces in \eqref{w41:recip} through degree $J$ follow by the same
logarithmic differentiation over $F_*$ followed by reduction.
All surviving traces are integral, so their signs are binary.
This proves the endpoint expression $H_Y(A)$ without transferring
the smaller split type.
\end{proof}
\section{Recovering the level-one polynomial in every rank}\label{w41:allbits}
The extra polynomial hypothesis can be removed. We make a second
reading after translating the digits. We use the whole lower system
twice, without requiring it to commute with ramified twists.

\begin{theorem}\label{w41:digitall}
Let the residue field be $\F_2$, in either characteristic.
Suppose we have bijections through rank $N$ preserving rank, Swan
conductor, determinant as center, standard factors, unramified twists
and ordinary factors against every irreducible test through half
rank. Use the level-one digit and strict character descriptions
and the forward endpoint of \cite{w40:RC}. Then all matched level-one
rows through rank $N$ have identical polynomials, including
multiplicities.
\end{theorem}

\begin{proof}
Write $t$ for the chosen prime in either characteristic. Take the
ground character $\chi$ trivial on $t$ and on $1+t^2\oo_F$, with
$\chi(1+t)=-1$. Thus $\chi^2=1$. For a system $B$ as above put
\[
 B^\chi(S)=B(S\otimes\chi)\otimes\chi ,
\]
where the twist on the split side uses the determinant.
This is again such a system. Indeed the determinant changes twice
by $\chi^{\dim S}$, and unramified twists commute with this operation.
In rank one both systems are fixed by the determinant. In higher
ranks the original test by $\chi$ on $S\otimes\chi$ gives the standard
factor and conductor for the new partner. Pair factors follow by
twisting both entries simultaneously, since $\chi^2=1$.
In particular $B^\chi$ pairs $S\otimes\chi$ with $B(S)\otimes\chi$.

\step{Translation on the last grade}
In rank $d$ write
\[
 f(T)=\prod_{i=1}^d(1-T/z_i)=\prod_{i=1}^d(T-z_i).
\]
The product of the nonzero digits $z_i$ is one. They form a single
orbit with repetitions. On the Weil side twisting adds one to every
last digit by the trace pairing on first units in the unramified
digit field. Thus the level drops exactly for the scalar orbit
$z_i=1$. Otherwise the new polynomial is $f(T+1)$.
Moreover $(\det S)(1+t)=(-1)^{f_{d-1}}$, where $f_j=[T^j]f$.
Indeed the lower-slope determinant in the inducing description is
tame, the induction sign is unramified and the remaining exponent
is the trace of the digit times its multiplicity.

On the split side choose the ideal chain for a parameter $D$ and
let $\mathfrak A$ be its order. The grade-zero action $C$ of $tD$
has characteristic polynomial $f$ on the sum of one period of
graded spaces. This is the normalized dual polynomial of \cite{w40:RC}
since the extreme coefficients reduce to one and signs disappear.
On $1+tX$ for $X\in\mathfrak A$ the strict character
\cite[(6.2) and Local input 16.1]{w38:R} is
$(-1)^{\tr(C\bar X)}$, using the full graded trace. Thus the center
at $1+t$ reads $(-1)^{f_{d-1}}$. The twist replaces $C$ by $C+I$,
as $\det(1+tX)\equiv1+t\tr X\bmod t^2$.

\step{Independence of the chain}
The twisted split row has level at most one by the comparison
with $\chi$ in rank $d>1$. Its own type gives another graded
matrix, taken to be zero at level below one since the character
there is trivial on increments of shift one.
Both characters occur in the same irreducible representation
and so agree on the intersection after conjugating one chain.
Indeed a translate of the first character space has nonzero
projection onto the second, by irreducibility.

Refine both chains to complete chains and use affine Bruhat to
take a common adapted basis. Write $\lambda_i,\mu_i$ for the
weights in this basis, with $t$ of weight one, and
$\Delta_i=\mu_i-\lambda_i$. If $\lambda_j-\lambda_i$ is integral,
take $X=t^{\lambda_j-\lambda_i}E_{ij}$. It has shifts zero and
$\Delta_i-\Delta_j$. When the latter is positive the first
matrix has zero entry $ji$, and when it is zero the two entries
agree. Interchanging the chains gives the opposite vanishing.
Entries joining distinct fractional weights in a given chain
are already zero in its graded matrix. Ordering by $\Delta_i$
therefore gives opposite block triangular matrices with the same
diagonal blocks. They have the same characteristic polynomial.

Consequently a drop on the Weil side gives $f_{\rm split}(T+1)=T^d$,
which settles the scalar case. Otherwise the translated split
polynomial is $f_{\rm split}(T+1)$ with constant term one as well.

\step{The first coefficients}
Induct on $d$ simultaneously for every such system.
Rank one has polynomial $1+T$. Put $m=\lfloor d/2\rfloor$.
For $1\le j<m$ take a matched probe of rank $j+1$ and Swan $j$.
Its two forward characters on $G_j$ are primitive by the plus
calculation of \cite{w40:RC}. Center the probe, so that for a
level-one row $Z$ the normalized denominator is $\gamma(Z)^{j+1}$.

The two characters agree. Indeed all regular level-one probes
of degrees at most $\lfloor(j+1)/2\rfloor$ are allowed against
this row of rank $j+1$. Their polynomials agree by the induction
hypothesis. Factorization and the generation argument in
Section~\ref{w41:app} give equality on $G_j$. For $j=1$ this also
follows by uniqueness of the primitive character.
Since $2(j+1)\le d$, the common character reads the degree-$j$
coefficient once the earlier coefficients agree. A discrepancy
would give the quotient $1+T^j$, with value $-1$.

\begin{figure}[htbp]\hypertarget{w41:figure.5}{}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,thick,font=\small]
 \node[ink] at (0,1.35) {Original system $B$};
 \node[sea] at (6.6,1.35) {Translated system $B^\chi$};
 \node[ink] at (0,.66) {$f(T)\bmod T^m$};
 \node[sea] at (6.6,.66) {$f(T+1)\bmod T^m$};
 \draw[->,rust] (1.6,.66)--node[above] {$\otimes\chi$}(4.77,.66);
 \draw[->,ink] (0,.32)--(0,-.12)--(1.99,-.64);
 \draw[->,sea] (6.6,.32)--(6.6,-.12)--(4.61,-.64);
 \node at (3.3,-.92) {$T^m(T+1)^m\mid D$};
 \node[rust] at (3.3,-1.65) {Center and leading term give $\deg D\le d-2<2m$.};
\end{tikzpicture}
\caption{Two readings of a nonscalar orbit. Here $D$ is the
difference of the two degree-$d$ polynomials. Both readings use
only tests through rank $m$.}
\end{figure}

\step{Interpolation}
For a nonscalar row apply the first-coefficient argument to $B$ on
$S$ and to $B^\chi$ on $S\otimes\chi$. The difference $D$ of the
two original polynomials is divisible by both $T^m$ and $(T+1)^m$.
They are coprime. Both polynomials are monic and their coefficients
at $d-1$ agree by the center. Thus $D$ has degree at most
$d-2<2m$ if nonzero, proving equality.
\end{proof}

\begin{corollary}\label{w41:nobits}
The polynomial hypothesis in Theorem~\ref{w41:two} and
Corollary~\ref{w41:mixedresult} may be deleted. The same holds for
the regular-orbit hypothesis in the plus family at $h=1$ of
\cite{w40:RC}. Thus the latter induction step applies at every
rank $n=s+1$ and Swan $s\ge1$ under its other inputs.
\end{corollary}
\begin{proof}
Take $N=\lfloor n/2\rfloor$ in Theorem~\ref{w41:digitall}.
For the plus family this supplies the regular orbits at level one
used in the last subsection of the half-rank matching argument
of \cite{w40:RC}. It also identifies the repeated orbits directly.
\end{proof}

\step{The lower ranks needed at rank nine}
Through rank four one can shorten the calculation. For $d>1$ the
test by $\chi$ determines $f(1)$ by the drop criterion above.
At $d=4$ the centered rank-two probe of Swan one reads $(-1)^{f_1}$.
Since $f_0=f_d=1$ this gives
\begin{center}
\begin{tabular}{@{}cll@{}}
\toprule
$d$ & Readings & Reconstruction\\
\midrule
$1$ & none & $f=1+T$\\
$2$ & $f_1$ & complete\\
$3$ & $f_2,\ f(1)$ & $f_1=f(1)+f_2$\\
$4$ & $f_3,\ f(1),\ f_1$ & $f_2=f(1)+f_3+f_1$\\
\bottomrule
\end{tabular}
\end{center}
Thus the rank-nine application uses the original lower system
through rank four and the quadratic system over $L$.
\section{Scope and checks}
There are two restrictions of different kinds. Theorem~\ref{w41:main}
uses minimal field lines with coprime invariants. When the leading
terms meet at equal slope, $p+q$ in Lemma~\ref{w41:sign} need no longer
have the expected valuation. The principal units used there can then
fail to be units. Theorem~\ref{w41:two} avoids this situation because
$2r<n$. It requires the stated lower system and imposes no
coprimality on its tests. The mixed-characteristic argument
compares explicit models at the original slopes. It uses no
transfer theorem for supercuspidals.

\KMevidence{Exact check}
For $0<v<n\le15$ we use multiplication matrices and reduction
in the powers basis in \texttt{closure/six/rankcheck.py}.
The calculation covers $629$ parameter models, $39{,}802$ strict
units and $191$ even middle signs. Of the $187{,}870$ ordered
pairs of models with increasing slopes, $24{,}457$ give a
negative sign in Lemma~\ref{w41:sign}. These counts concern
the sign and field calculations within the stated range.

The displacement argument applies to arbitrary coprime periods, and the inverse for two-point interpolation works at every truncation length. We still use the construction of the representations and the local integral identities.

\bookmark[level=2,dest=w41:figure.1]{Guide to the figures}
\bookmark[level=3,dest=w41:figure.1]{1. The two rank changes}
\bookmark[level=3,dest=w41:figure.2]{2. Moving the sign between field lines}
\bookmark[level=3,dest=w41:figure.3]{3. The six test bidegrees at rank nine}
\bookmark[level=3,dest=w41:figure.4]{4. Precision of a column over two ground fields}
\bookmark[level=3,dest=w41:figure.5]{5. Two readings of a level-one polynomial}

\KMfinish
\KMstart{42}
\def\KMchap{42}\def\KMguide{kmpart9}\def\KMpart{IX}\def\KMrunning{Short tests in rank eight}\def\KMbridge{The preceding change of rank requires unequal slopes. Pairs of equal slope arise among the \(120\) families at Swan conductor eight left after unramified induction. At residual Swan conductor six we use a Fourier identity for the pair to reduce the calculation to rank two.}
\def\chaptername{Chapter 42\space\textperiodcentered\space\S}
\KMarticle
\KMreset{lemma}
\KMreset{proposition}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother

\definecolor{ink}{gray}{0}
\colorlet{sea}{KMteal}
\colorlet{rust}{KMrust}

\hypersetup{pdftitle={Short tests and a Fourier reduction for binary rank eight},pdfauthor={Komorebi P.}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Sw}{\operatorname{Sw}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\AI}{\operatorname{AI}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\ph}{\operatorname{ph}}
\newcommand{\F}{\mathbf F}
\newcommand{\eps}{\varepsilon}
\newcommand{\FF}{\mathcal F}
\newcommand{\file}[1]{\texttt{#1}}
\emergencystretch=1em
\allowdisplaybreaks
\title[Short tests in rank eight]{Short tests and a Fourier reduction\\for binary rank eight}
\author{Komorebi P.}
\date{December 30, 2026}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother

\KMbegin

\hypertarget{work42}{}\label{work42}\pdfbookmark[1]{42. Short tests and a Fourier reduction for binary rank eight}{workmark42}

\maketitle
\begin{abstract}
We return to the direct comparison under the hypotheses in
\S\ref{w39:dependencies} of \hyperlink{work39}{Chapter~39}.
Unramified induction treats 9,204 of the 9,324 families of rank
eight and Swan eight over a field with two residue elements. For the
other 120 families, we derive a Fourier identity for two inputs of
positive slopes below one. At residual Swan six, this changes a rank-eight
problem into a rank-two calculation, including the pairs of equal slope.
We give a sufficient test list of size at most eighteen for each fixed
positive residual Swan conductor. We specify the analytic inputs needed
for the comparison and distinguish them from the finite verifications.
\end{abstract}
\setlength{\abovedisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt minus 1pt}
\section{The comparison problem}

Let $F$ be a nonarchimedean local field with residue field $\F_2$.
Choose a prime $t$ and a character $\psi$ of conductor ideal $(t)$.
We use geometric reciprocity and ordinary tensor products, and write
$W$ for the phase of the central local constant. Our tests are
irreducible Weil representations $Y$ of ranks $1\le m\le4$, paired on
the split side with their lower-rank partners $C_F(Y)$. We seek a
supercuspidal $\Pi_X$ of $\GL_8(F)$ with center $\det X$ and
\begin{equation}\label{w42:goal}
 \gamma(s,\Pi_X\times C_F(Y),\psi)=
 \gamma(s,X\otimes Y,\psi)
\end{equation}
for every such $Y$, when $X$ is irreducible of rank and Swan eight.
A family is an orbit under unramified twisting. Within each family
one must specify a single lift working for all tests.

We use the digit classification of \cite[\S15]{w42:I}. If the last digit
is binary, twist off the unique break-one character $\xi$ with prime
value one. This leaves $Z=X\xi^{-1}$ of Swan $j<8$. Twisting back moves
the character to the test, so arbitrary test conductors matter. Write
$u$ for the order of the group of unramified self-twists. In the
nonbinary case a digit orbit of length $f>1$ already gives $f\mid u$.
Twisting by $\xi$ preserves $u$.

\begin{table}[ht]
\caption{Scalar families by the unramified stabilizer of $Z$.
The bottom row gives the rank after Fourier transformation.}\label{w42:inventory}
\centering\small
\begin{tabular}{@{}lrrrrrrrrr@{}}
\toprule
$j$&0&1&2&3&4&5&6&7&Total\\
\midrule
$u>1$&30&0&4&0&67&0&70&0&171\\
$u=1$&0&1&1&4&6&16&28&64&120\\
\midrule
Fourier rank&--&7&6&5&4&3&2&1&\\
\bottomrule
\end{tabular}
\end{table}

Indeed the inversion in \cite[\S15.1]{w42:I} gives
$2^{j-1}-\mathbf1_{2\mid j}2^{j/2-1}$ when $j>0$ and $u=1$.
Subtract from the total at each $j$. The nonbinary count is
$8070+675+288=9033$. The partition cuts across the division by
residual Swan conductor, in particular at $j=4,6$.

\medskip
\noindent\textbf{Scope.}
We prove the induction reduction, a two-input identity and a
shortening of the finite comparison. The assembly in the last section
uses the stated split integral evaluations and lower-rank
theorems. We return to those evaluations in \hyperlink{work43}{Chapter~43}.
We do not use rank-eight local Langlands as an
existence or uniqueness input to these reductions. The identification
proof in \cite[\S15]{w42:I} is separate and uses that correspondence.
The all-conductor assertion for $\GL_8$ and the general prime-power
input to Ueda's reduction remain outside our result.

\section{The 9,204 induced families}
Let $E/F$ be unramified of degree $D=u>1$. An inertia constituent
extends to its stabilizer by a Frobenius intertwiner. The quotient
by inertia is cyclic, so Clifford theory gives
$X=\Ind_{E/F}\alpha$, with $\alpha$ regular under $\operatorname{Gal}(E/F)$
and of rank $a=8/D\le4$. This also applies before twisting back in
the scalar case. Put $\psi_E=\psi\circ\operatorname{Tr}_{E/F}$.

\begin{proposition}\label{w42:ind}
Assume the lower correspondence through rank four including all
pairs in this range, and analytic cyclic induction with the projection
identity below. Then $\Pi_X=\AI_{E/F}C_E(\alpha)$ solves \eqref{w42:goal}
with the required center and commutes with unramified twists.
\end{proposition}
\begin{proof}
Regularity transfers by equivariance and the analytic lift is
supercuspidal. For tempered data write $\pi=C_F(Y)$ and $\pi_E$ for
the parabolic sum attached to the restriction of $Y$. The projection
identity is
\begin{equation}\label{w42:proj}
 \gamma_F(\AI_{E/F}\tau\times\pi)=
 \lambda_{E/F}(\psi)^{am}\gamma_E(\tau\times\pi_E).
\end{equation}
Here $\lambda$ is the quotient of the local constant of $\Ind 1$
by that of $1_E$. With $\tau=C_E(\alpha)$ the right hand side becomes
$\lambda^{am}\gamma_E(\alpha\otimes Y|_{W_E})$ by the lower pair
theorem and multiplicativity. Arithmetic induction in dimension zero
gives \eqref{w42:goal}. Unequal ranks exclude an unramified twist
equivalence, hence the tensor and its dual have no inertia invariants.
The split pair also has trivial Euler factors. Scaling $\psi$ in
the rank-one test gives the center. Norm twists on the inducing
representation agree with twists downstairs, which also removes the
unitary normalization.
\end{proof}

When $D=2$ the lower pair can have ranks $(4,4)$. Half-rank tests for
$\GL_4$ alone would leave a gap. We use full lower pair compatibility.
For local automorphic induction in characteristic zero, see Henniart and Herb~\cite{w42:HenniartHerb1995}. In this case \eqref{w42:proj} follows from \cite[\S2.6(c)
and Appendix A]{w42:BHK}, with base change identified successively in
ranks two, three and four by lower induction and converse. For
positive characteristic \cite[III.3.6]{w26:HenniartLemaire2011} treats a different pair.
We give the mixed-pair argument in \file{induction.md}, under
\emph{Characteristic two} and \emph{Applying the formula to the manuscript}.
The supplementary proofs for this chapter accompany~\cite{w43:D}.
We use the directory \file{binary/workdirect} for these notes and
\file{binary} for \file{S4-types.md} and \file{S7q-upper.md}. We recall
the principal steps so that the use of global theory is explicit.

Over the rational function field take the degree-$D$ constant extension.
Use \cite[III.4]{w26:HenniartLemaire2011} to globalize the inducing datum and its analytic
lift with Satake induction outside a finite set. Globalize the test
with character support away from zero by \cite[Th.~3.3]{w42:HLom}.
Restriction of its global parameter gives the required sum upstairs
by \cite[IV.3--4]{w26:HenniartLemaire2011}, only for the test of rank $m\le4$.
Twist this test by an idele class character trivial at zero and of
large even conductor at the other exceptional places. The character
exists by taking unit characters trivial on residue roots and splitting
degree with a prime idele at zero.

The two global functional equations now agree away from the
exceptional set. At each auxiliary place the test splits into high
character twists by multiplicativity. For a character of conductor
$2l$, the standard integral with test function
$\mathbf1_{1+\mathfrak p^lM_a}(\cdot)\chi^{-1}(\det(\cdot))$
has Fourier support on a scalar translate of the same group.
Hence only the central character matters for large $l$, in each
relevant rank. Replace the two representations by sums of characters
with the same respective determinants. The determinant formula for
analytic induction and strict twisting \cite[Th.~4.6]{w38:DH} then give
cancellation by arithmetic induction. The local induction constants
multiply to one, leaving \eqref{w42:proj} at zero. This argument uses
a trace formula for the lift, with no global parameter for it.

For the specific nonbinary types of \cite{w42:I} we also use the
representation-theoretic comparison in \cite[\S\S5,9]{w42:BH}.
If $K/F$ is the digit field and $E$ is the unramified inducing
field there, the upper representation over $E$ first induces to
the prescribed partner over $K$, in rank at most four. Apply lower
compatibility to identify the arithmetic induction to $K$, use
transitivity on the Weil side and apply \eqref{w42:proj} once over $F$.
This bypasses the separate rank-eight evaluations in \S8.2(3) for
the conclusion \eqref{w42:goal}. Those intermediate identities are
distinct assertions.

\section{A Fourier identity for two inputs}
Let $Z,Y$ be irreducible Weil representations of ranks $n,m$,
positive Swans $j<n,w<m$ and determinant one. The rank $n$ can
differ from eight here. Centering is possible
because positive character breaks are integral and the residue units
are trivial. First transfer the pair to $\F_2((t))$ by the length-one
equivalence \cite[Th.~2.4 and Prop.~2.11]{w38:CI}. All breaks of the
tensor remain below one. Use the constant-coefficient sign and $t=1/x$.
On the Fourier line use prime $v$ at zero and again the constant
coefficient. Write
\[
 V=\FF^{(\infty,0)}Z,\qquad N=\FF^{(\infty,0)}Y,
 \qquad \delta_V=\ph\det V(v).
\]
The transforms themselves live in equal characteristic. Put
$r=n-j$, $b=m-w$. By stationary phase \cite[Ths.~10,13]{w38:KLaumon}
the transforms have ranks $r,b$ and Swans $j,w$.

\begin{theorem}\label{w42:fourier}
For $n\ne m$, including the case $j/n=w/m$, we have
\begin{align}
 W(V)&=(-1)^j W(Z),& \delta_V&=(-1)^r W(Z)^{-1},\label{w42:one}\\
 \Sw(Z\otimes Y)&=jw+\Sw(V\otimes N),\label{w42:sw}\\
 W(Z\otimes Y)&=W(Z)^w W(Y)^j W(V\otimes N).\label{w42:pair}
\end{align}
The first and second lines also hold without the rank restriction.
\end{theorem}

\begin{proof}
We give the determinant calculation, using extension by zero at the
punctures. Write $e$ for its local phase, equal to $W$ when there
are no inertia invariants. At our chosen conductor the exponent of
unramified change in $e$ is the Swan. For an actual stalk divide the
product by the determinant of minus Frobenius on the stalk. We work
in the Grothendieck group and discard positive absolute values.
For the product formula see \cite[VI.6--8]{w42:L}.

Extend $Z$ to the punctured $x$-line by the retraction of \cite{w38:Katz}.
Choose a tame sheaf $T$ with exactly the same germ at zero, including
Frobenius. This uses the tame fundamental group of the punctured line
given by the Kummer covers and the Frobenius action. Both determinants
are one. Extend by zero and put $A=Z-T$. Its Fourier transform, with
kernel $\mathcal L_\psi(xv)$ and shift $[1]$, has zero germ at infinity.
Its actual stalk at zero is $C=R\Gamma_c(\mathbf G_m,A)[1]$, of rank
$j$. Its generic germ there is $C+V-V_T$, where $V_T$ is the local
transform of the tame component. This is the four-term sequence of
\cite[Th.~10]{w38:KLaumon}. Kummer inversion in coordinates $t=1/x$ and $v$
preserves the tame inertia characters, so $e(V_T)=e(T)$.
The unramified constituent is included using \cite[Lem.~11]{w38:KLaumon}.

Laumon's determinant formula with differential $dv$ gives
$e(V)\delta_V=(-1)^n$ and $e(T)\delta_{V_T}=(-1)^n$
by Fourier inversion \cite[Th.~17]{w38:KLaumon}. The extra prime value comes
from changing the character to the one for $dv$. If
$c=\ph\det(\mathrm{Fr}\mid C)$, reciprocity on the rational function
$v$ and the product formula for $A$ give respectively
\[
 c\delta_V=\delta_{V_T},\qquad (-1)^jc=W(Z)/e(T).
\]
Only the prime value of the Fourier determinant is specified by the
first equality. Combining the two proves \eqref{w42:one}.

Make the same construction $B=Y-U$ with stalk $D$ of rank $w$,
determinant phase $d$ and tame transform $N_U$. Fourier inversion
identifies the compact complexes of $A\otimes B$ and
$\widehat A\otimes\widehat B$ up to a Tate twist. The two shifts cancel
the shift from the diagonal integral, and negation is trivial here.
Writing $p,p'$ for the original and transformed pair Swans, their
Euler characteristics are
\[
 -p+mj+nw,\qquad -p'+mj+nw-jw.
\]
In the second expression one expands the two generic germs above
and restores the stalk of rank $jw$. This proves \eqref{w42:sw}.

For $n\ne m$ neither pair has inertia invariants. Indeed a nonzero
invariant space would contain a Frobenius eigenline and yield an
unramified twist equivalence. For the transformed
pair, equal ranks and equal slopes together would imply $n=m$.
Both virtual tensor products have zero generic rank and trivial
determinant. On the original line the product formula contributes
\[
 \frac{W(ZY)e(TU)}{W(Z)^m W(Y)^n},
\]
where juxtaposition denotes tensor product. On the other line the
terms containing $C$ or $D$ contribute
\[
 (-1)^{jw}
 \frac{W(N)^j c^w}{e(U)^j}
 \frac{W(V)^w d^j}{e(T)^w}.
\]
Divide by $(-1)^{jw}c^wd^j$ for the actual stalk. The four remaining
terms are
\[
 \frac{W(VN)e(TU)}
 {W(V)^m\delta_{N_U}^{\,j}\, W(N)^n\delta_{V_T}^{\,w}},
\]
by tame twisting and the inertia comparison for the tame transforms.
Substituting \eqref{w42:one} and the tame determinant formulas leaves
sign exponent $mj+nw+jb+wr=2(mj+nw-jw)$. This gives \eqref{w42:pair}.
\end{proof}

Conversely take a raw irreducible $V_0$ of rank $r$ and Swan $j$.
After a positive unramified normalization choose a prime value $z$
with
\[
 z^n W(V_0)\delta_{V_0}=(-1)^n .
\]
The inverse transform of $V_0\nu_z$ is centered by the determinant
formula and the absence of ramified characters of slope below one.
Unramified twists commute with the transform. Thus the stabilizer
is unchanged and $W(Z)=(-1)^jz^j W(V_0)$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1pt,y=1pt,>=Stealth, every node/.style={font=\small}]
\foreach \xx/\lab/\col in {78/{Original pair}/ink,253/{Transformed pair}/sea}{
  \node[text=\col,font=\small\bfseries] at (\xx,86) {\lab};
  \draw[\col] (\xx-65,74)--(\xx+65,74);
}
\node at (78,57) {$Z\ (8,6)$};
\node at (78,31) {$Y\ (4,3)$};
\node at (253,57) {$V\ (2,6)$};
\node at (253,31) {$N\ (1,3)$};
\foreach \yy in {31,57}{\draw[->,sea] (129,\yy)--(201,\yy)
 node[midway,above] {$\scriptstyle\FF$};}
\node[text=ink] at (78,6) {slope $3/4$};
\node[text=sea] at (253,6) {slope $3$};
\draw[ink!45] (13,-5)--(318,-5);
\node at (165,-20) {$\Sw(ZY)=18+\Sw(VN)$};
\end{tikzpicture}
\caption{Each pair of numbers gives rank and Swan. At common slope the
loss of conductor is measured by twisting a rank-two representation.}
\end{figure}

\section{A shorter test list}
For a centered irreducible residual row $Z$ of rank eight put $s=j/8$ and
$k=\lfloor8/(8-j)\rfloor$. Write $G_k$ for the multiplicative
group of binary polynomials of constant term one modulo $T^k$.
For a test of level one write $f_Y=\prod_d(1+T/d)^{m_d}$, using
the geometric leading digits with their multiplicities.
The detector comparison in \file{Smaller.md} identifies this
polynomial on both sides. On the split side the dual test parameter
has the same digits since the residue characteristic is two.

\begin{lemma}\label{w42:upper}
Use the disjoint integral and translation identities of
\cite[\S7 and proof of Prop.~18.18]{w38:R} and arithmetic transfer as in
\cite{w42:I}. On either side, for $0<j<8$ and test level $y=w/m\ge1$,
the pair Swan is $8w$ and
\[
 \frac{W(ZY)}{W(Y)^8}=
 \begin{cases}
 H_Z(f_Y),&y=1,\\
 1,&y>1,
 \end{cases}
\]
for a character of $G_k$ which may initially differ on the two
sides. For $j=7$ both characters take $1+T^7$ to $-1$.
\end{lemma}

\begin{proof}
On the arithmetic side $H_Z=(\det V)^{-1}$ on principal units.
Its break is at most $\lfloor j/(8-j)\rfloor=k-1$. When $j=7$,
$V$ is itself a line of Swan seven. To see the formula in equal
characteristic, keep $A$ of Theorem~\ref{w42:fourier} and transform
the canonically extended test itself. Its transform is lisse at
zero. The exponent of $\widehat A$ there is zero after the stalk
correction, and its local factor is one by Fourier inversion at
the vanishing input stalk. At a nonzero point $d$ the exponent
of the transformed test is the multiplicity of the part falling
below slope one after twisting by that linear digit. A summand of
rank $h$ and Swan $a<h$ contributes rank $h-a$ and Swan $a$ by
stationary phase. This accounts for the entire multiplicity $h$.
Thus only the indicated digits survive, and reciprocity on their
orbit polynomials gives the stated inverse determinant.
For $y>1$ there are no such points.

In mixed characteristic the endpoint uses the normalized line
transfer for $(Z-8)|_{F_f}\otimes S$ after writing the digit
sector as a line times $S$ of breaks below one. This avoids
transferring a break-one object through length one. Above one
use strict twisting for $y\ge2$ and length two for $1<y<2$
if $v_F(2)\ge2$. For $\mathbf Q_2$ the remaining cases use
the quadratic and quartic restrictions and line inductions in
\file{Scalar.md}, \S2, and \file{S7q-upper.md}, \S\S2--6.
After restriction across a first jump at least one the breaks of
$Z$ stay below one, and the equal-characteristic argument applies
to a reducible object of determinant one as well.

On the split side write $B$ for the field parameter with simple
character $\theta$, $A$ for the full companion, and $D$ for the
companion of the dual test. Put
\[
 P_B(X)=X^8+\sum_{i=1}^8 c_iX^{8-i},\qquad
 P_D(X)=\sum_{\ell=0}^m d_\ell X^\ell .
\]
Compare the disjoint integral with the one having nilpotent first
companion and depth-zero datum of trivial center. The latter gives
$W(Y)^8$ by scalar replacement \cite[Props.~18.18--19]{w38:R}.
At the meeting cut the first graded relation in both integrals is
$X^8$. The last-column difference has shift at least
\[
 (i-1)y-\lfloor is\rfloor\ge0\qquad(1\le i\le8).
\]
Consequently it pairs trivially with the positive weak increments,
including the graph term. In triangular elimination the upper
Whittaker factor is unchanged, and the lower increment transports
to the strict range at the initial cut $s<y$. This uses the
row transport of \cite[(7.4), (7.12)--(7.13)]{w38:R}, as detailed in
\file{S6p-upper-matrix.md}, \S1.1. The full companion must be retained
until the polynomial translation is evaluated on the diagonal.

The forward translation $P_D(B)/d_0$ acts inversely. Its nonconstant
terms have shifts $\ge\lceil\ell y\rceil-\ell s$, strictly above $s$
when $y>1$. The reverse translation $P_B(D)D^{-8}$ has increment
of shift at least $y$, so only its linear term contributes and the
monic frame cancels the $i=1$ term. For $i>1$ the displayed inequality
is strict when $y>1$. At equality $y=1$ put $h_i=\overline{t^{i-1}c_i}$
and let $p_a(f)$ denote the sum of the $a$th powers of the $z$
in $f=\prod(1+zT)$. This gives
\begin{equation}\label{w42:split}
 H_Z(f)=\theta(\widetilde f(tB))^{-1}
 (-1)^{\sum_{i=2}^8 h_i p_{i-1}(f)} .
\end{equation}
The lift has constant term one. Errors by a full digit have shift
$>s$. Terms of degree at least $k$ have shift $\ge k(1-s)>s$,
and $h_i=0$ for $i>k$. Thus the formula factors through $G_k$.
It is multiplicative since the power sums add, as one also sees by
logarithmic differentiation. At $j=7$ the coefficient $h_8$ is one.
For $f=1+T^7$ only $p_7=1$ contributes. The first factor is one
since the strict trace reads $t^7B^8$, whose leading scalar acts
in even dimension. This proves primitivity.
\end{proof}

\begin{theorem}[Sufficient tests]\label{w42:short}
Fix the center and residual Swan $0<j<8$. With the local inputs of
Lemma~\ref{w42:upper} and tame replacement, the following tests determine
all the factors against ranks at most four. They suffice both for
checking a proposed pair and for uniqueness among split candidates.
\begin{enumerate}
\item Take the trivial character and one test in every unramified
family with $0<y<1$ and $y\le 2s$.
\item Add the first $d$ regular unramified line inductions whose
polynomials are
\[
   1+T,\qquad 1+T+T^2,\qquad 1+T+T^3,
\]
where $d=0,1,2,3$ according as $k=1,2,4,8$.
\end{enumerate}
There are at most eighteen tests. At $j=0$ seven tame tests suffice.
\end{theorem}

\begin{proof}
First center the candidates by the same twist. For positive $j$,
tame replacement and strict arithmetic twisting give $W(Z)^m$
for a centered tame test, so the trivial character suffices.
The counts of positive subunit slopes in ranks one through four
are $0,1,3,10$ before the cut at $2s$. Compare the full functions,
retaining possible conductor drops. For $y>2s$ the arithmetic
value is the eighth power of the test root by \cite[Th.~4.6]{w38:DH}.
The split calculation in Lemma~\ref{w42:upper} works directly in this
range, even for $y<1$. Indeed the last-column shift at $i=1$ is
nonnegative, while for $i\ge2$ we have
\[
 (i-1)y>2(i-1)s\ge is\ge\lfloor is\rfloor .
\]
The forward shifts satisfy $\lceil\ell y\rceil-\ell s>\ell s\ge s$.
The reverse shift is at least $y$ and all terms beyond the monic
cancellation vanish. Hence the split value is the same eighth
power and both pair Swans are $8w$. Equality $y=2s$ is retained.
Above level one the conclusion also follows from Lemma~\ref{w42:upper}.

Set $g_i=1+T^i$. In $G_8$ the cyclic factors generated by
$g_1,g_3,g_5,g_7$ have orders $8,4,2,2$. Successive squaring
gives each initial positive degree exactly once. The last factor
is fixed by primitivity at $j=7$ and trivial for $j<7$. We have
\[
 (1+T+T^2)g_1=g_3,\qquad
 (1+T+T^3)g_1^3g_3g_5=1\pmod{T^8}.
\]
These identities recover the other three values from the listed
probes. Passing to $G_4,G_2,G_1$ drops the corresponding generators.
The functions at arbitrary unramified translates follow by change
of variable. At $j=0$ the positive-level tests all give the eighth
power of the test factor by tame replacement, and the seven tame
families are retained. Apply the local converse theorem
\cite[Th.~1.3]{w38:JL} to two split candidates.
\end{proof}

Every test used here satisfies $w\le\lfloor mj/4\rfloor$.
This proves uniqueness also for the original rule in \cite[\S15]{w42:I}.
The sizes by residual Swan, including the tame case, are
\[
\begin{array}{c|rrrrrrrr}
j&0&1&2&3&4&5&6&7\\ \hline
\text{Original cut}&7&8&15&21&119&135&245&325\\
\text{Short list}&7&2&9&15&16&16&17&18
\end{array}
\]
We do not claim optimality for eighteen.
For example the Swan-seven construction below uses just the
standard root and three probes. Uniqueness here uses no inverse
map from split representations to rank-eight parameters.

\section{The 120 remaining families}

We describe how to supply the scalar comparison without taking the
comparison through Swan seven as a single hypothesis. The local
simple-type, conductor and integral theorems of \cite{w38:R} and the
lower-rank results specified in \file{Smaller.md} are inputs. The
accompanying proofs give the calculations for each layer.
We identify the particular split integral evaluations used at each step.

\subsection{Swans one through three}
The transform can be iterated whenever the current slope remains
below one. Without centering an intermediate representation $A$
of rank $l$ and Swan $h$, unramified change gives
\[
 W(A')=(-1)^h W(A),\qquad
 \delta_{A'}=(-1)^{l-h}\delta_A/W(A),
 \qquad A'=\FF^{(\infty,0)}A.
\]
The pair identity persists by \eqref{w42:sw}. Let $D_m$ be the rank-$m$
Swan-one test of center and standard root one. For $j=1$ seven steps
give a line and $W(Z)^8=1$. For $j=2$ three steps give $\xi D_2\nu_z$,
$z^8=-1$, with $W(Z)=-z^2$. Since $D_4'''=\xi\nu_{-1}$, the
$D_4$ test has Swan $2+2+2+1=7$ and value $z^7$. This odd
exponent fixes the lift.

For $j=3$ two steps leave a quadratic $P$ of Swan three.
Write $g=W(P\xi)/W(P)$. The quadratic calculation gives four
labels $u_0\in\mu_4$ with $g=-u_0^{-1}$ and
$W(Z)^8=u_0^{3a}$ where $u_0^2=(-1)^a$. The $D_3$ reading is
$g W(Z)^3$. The $D_2$ correction is $g^2=\det P(1+t)$.
The split comparison, including the three quartics detecting this
same bit, is in \file{Low.md}, \S\S2--3. It uses the odd-index
standard calculation and the monic pair integrals.
These three layers account for $1+1+4$ families.

\subsection{Swan four}
Write $V=\xi M$, where $M$ has rank four and Swan $l=1,2,3$.
Indeed a nonbinary last digit would contradict $u=1$ and a tame
residual would have four self-twists. There are respectively one,
one and four families. Put $W=W(Z)$ and $R=W(ZD_2)$. Then
$\delta_M=W^{-1}$, $H_M(1+T)=W^2$ and $H_Z=1$.
Take $P_0$ to be the rank-four Swan-two self-dual lift
oriented by $W(P_0D_2)=1$. Write $B_*$ and $B_i$ for the
four induced tests of that rank and Swan as in \file{Four.md}.
With $\zeta_3$ a primitive cube root, \eqref{w42:pair} gives
\[
\begin{array}{c|c|c}
Y&\Sw(ZY)&W(ZY)\\ \hline
 D_2&4+l& R=(-1)^l W W(M)\\
 B_*&8+2l&R^2\\
 P_0&8+\Sw(MD_2)&W^2 W(MD_2)\\
 B_i&16&\zeta_3^i H_M(1+T+T^2).
\end{array}
\]
In particular even the two quartics with standard root one can
be distinguished. For $l=3$ put $q=W^2$ and choose the raw twist
$f^8=q^{-1}$. Exactly one such $f$ gives $f^7R=q^{-1}$.
For $l=1,2$ the odd exponents are respectively five on $D_2$
and eleven on $P_0$. The proof in \file{Four.md} matches the
same lift in every column of the split calculation
\file{S4-types.md}, \S\S3--7. This last calculation, including
its three sign evaluations, is the split input here.

\subsection{Swan five}
On the Fourier side let $s_0^3=v$ and induce a character $\lambda$
trivial on $s_0$ and $U^6$ with values $\zeta_8^h,(-1)^e,-1$
on $1+s_0,1+s_0^3,1+s_0^5$, respectively. The sixteen choices are
distinct since only the original cubic conjugate has leading
coefficient one. Write $a=h\bmod 2$, $b=a+e\bmod2$.
The binary Tate sum gives $\ell=W(\lambda)=\zeta_8^{-h(a+2e)}$.
The cubic induction sign and the determinant at $v$ are both $-1$.
Take $c^8\ell=1$. Then $W(Z)=c^{-3}$ and the split unit is
\[
 U=(-1)^{1+(1+a)b}\zeta_8^{(1-2a)h}.
\]
For instance the two normalized cubic readings at $\beta=\pm i$
are $-\zeta_8^{(2a-1)h}\beta^{b-1}$. For a quartic of Swan two
with nonbinary transformed digit the required sum is over
$\F_4$ and gives $U^{-2}(-1)^{ab}$ after normalization by $W(Z)^4$.
\file{Five.md} gives the norm sums and the split computation using
\file{S5-matrix.md} and \file{S5-deep.md}. In particular at test
level $2/3$ the last-column bound reaches equality at indices
$2,5,8$. The weak row variation cancels the graph phase there.

\subsection{Swan six}
The transformed representation $V$ is quadratic of Swan six.
For any centered test of Swan $w=m-1>0$, write $Q=W(Y)$.
Its transform is a line $\chi\nu_{-Q^{-1}}$ with $\chi(v)=1$.
For $V=V_0\nu_z$ put $l=\Sw(V_0\chi)$.
Equations \eqref{w42:sw}--\eqref{w42:pair} become
\begin{equation}\label{w42:six}
 \Sw(ZY)=6w+l,\qquad
 W(ZY)=W(Z)^w Q^{6-l}W(V_0\chi)(-z)^l .
\end{equation}
Thus the seven nontrivial characters of $G_4$ and the standard
value suffice for this part of the calculation. The test labels,
quadratic types and the other slopes are worked out in
\file{Scalar.md}, \S\S3--5.

There are $28\cdot4=112$ equal-slope pairs before choosing lifts.
We emphasize one sign from the split calculation. In the two
quartic blocks write $Q_0$ for the meeting map,
$p=v_0$, $b_1=Q_0v_1$, $b_2=v_1Q_0$. The first diagonal block is
$h_0=1+p-pQ_0(1+b_2)^{-1}v_1$. The identity
\[
 h_0(1+b_1)=1+p+b_1
\]
follows by moving $v_1$ past $1+b_1$ on the right. It combines
the diagonal characters without discarding their first nonlinear
unit digit. At the fourth cut the residual phase is the phase of
\[
 \sum_{x_0,x_1\in\F_2}(-1)^{x_0x_1}
        \kappa^{-(x_0+x_1\bmod2)}=2\kappa^{-1},
\]
where $\kappa$ is the predecessor unit value divided by the dual
test unit value. The inverse in the reverse integral contributes
$\kappa$ to the answer. See \file{SixGraph.md}, (6)--(8), for
the cut bounds and the lower and upper translations. In particular
the reverse coefficient is nonzero. The unequal-level inputs are
the reductions of \file{S6p-lower-matrix.md} and
\file{S6p-upper-matrix.md}.

For $u=1$ at Swan conductor six, we find $28$ families, each with
eight centered lifts. The sorted quartic pair Swan conductors
$(19,20,22,22)$, $(21,21,22,22)$, and $(23,23,23,23)$ occur
in $4$, $8$, and $16$ families, respectively.

We compute the arithmetic tuples from \eqref{w42:six} and the
split tuples from the graph formulas. Before consulting the
archived data, we compare the two multisets. All $224$ entries
agree, with the four quartic tests in their original order. The tuples are
distinct, and the common unramified exponents make the match
equivariant. The additional check against 504 recorded lifts,
including the other 70 families, is redundant for
Proposition~\ref{w42:ind}.

\subsection{Swan seven}
Here $V$ is a line, and $H=H_Z$ ranges over the 64 primitive
characters of $G_8$. Set
\[
 A_H=1+\sum_{i=1}^3 a_iT^i,\qquad
 H(1+T^{7-i})=(-1)^{a_i}.
\]
Then $W(Z)^8=H(A_H)$ by the top coefficient computation of
\cite[\S6]{w42:I}. For $0<w<m$ the transform $N$ has slope at most
three. Strict twisting against $V$ of break seven reads its
determinant at the inverse of $v^{-7}A_H(v)$. In \eqref{w42:pair}
the prime factor $\delta_N^7$ cancels $W(Y)^7$ up to the
sign $(-1)^{m-w}$, canceled in turn by $W(V)^{m-w}$
relative to $W(Z)^{m-w}$. Thus
\[
 W(ZY)=W(Z)^m H_Y(A_H).
\]
The split construction with this $H$ and the same formula are
given in \file{S7-upper.md} and \file{S7-reciprocity.md},
\S\S3--4. The mixed-characteristic comparison uses
\file{S7-transfer.md} and \file{S7q-assembly.md}, \S\S2--4 only.
The lower determinant character is calibrated by the regular
line tests of degree at most two on the lower partner. The
standard root selects the lift because seven is coprime to eight.

\section{Assembly and verification}

\begin{theorem}[Relative comparison]\label{w42:assembly}
Use the lower-rank and induction inputs of
Proposition~\ref{w42:ind}, the local inputs of Lemma~\ref{w42:upper} and
the split type and integral evaluations specified in \S5.
Then every rank-eight Swan-eight input over $F$ has a unique
supercuspidal partner of the required center satisfying
\eqref{w42:goal}. The assignment commutes with unramified twists.
\end{theorem}
\begin{proof}
Proposition~\ref{w42:ind} treats all $u>1$. For $u=1$ use the scalar
twist and Table~\ref{w42:inventory}. The calculations in \S5 identify
the standard root, all positive tests below one and the requisite
level-one character for each residual family. They include the
pair Swans at common slopes. Theorem~\ref{w42:short} gives every test
before twisting back. The identity for the original input follows
by replacing the test by its twist, using lower-rank twist
compatibility. There are no Euler factors to recover in unequal
ranks. The ordinary conductor is $8m$ plus the pair Swan, so these
readings recover the full functions. Apply \cite{w38:JL} for uniqueness
and move any unramified twist through the two slots.
\end{proof}

This replaces the assembled scalar hypothesis by explicit
calculations. It does not assert that the earlier raw inducing
names coincide with the new Fourier names. For the nonbinary
types it gives a different route to the final pair identities,
leaving the intermediate split calculations of \S8.2(3) of
\cite{w42:I} available for separate verification.

\medskip
\KMevidence{Exact check}
We check three lists by exact summation. They comprise the
$32$ Swan-four orientations with $l=3$, the $48$ centered
conductor and standard rows and the $128$ numerical Swan-five
rows.

To pass from these identities to the comparison we use the stated analytic hypotheses, Fourier theory and the evaluation of the local integrals.

\KMfinish

%% file: src/chapters43-44.tex
\KMstart{43}
\def\KMchap{43}\def\KMguide{kmpart9}\def\KMpart{IX}\def\KMrunning{Restriction and stability}\def\KMbridge{The reduction to short tests in \hyperlink{work42}{Chapter~42} uses control of twists of large break. We use restriction to a finite extension to prove stability above break one. We then assemble the rank-eight matching, including tests of arbitrarily large conductor.}
\def\chaptername{Chapter 43\space\textperiodcentered\space\S}
\KMarticle
\KMreset{corollary}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother

\definecolor{ink}{gray}{0}
\colorlet{sea}{KMteal}
\colorlet{rust}{KMrust}

\hypersetup{pdftitle={Restriction, stability and the binary rank-eight correspondence},pdfauthor={Komorebi P.}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Sw}{\operatorname{Sw}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\AI}{\operatorname{AI}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\F}{\mathbf F}
\newcommand{\file}[1]{\texttt{#1}}
\emergencystretch=1em
\allowdisplaybreaks
\title[Restriction and binary rank eight]{Restriction, stability and the binary\\rank-eight correspondence}
\author{Komorebi P.}
\date{December 30, 2026}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother

\KMbegin

\hypertarget{work43}{}\label{work43}\pdfbookmark[1]{43. Restriction, stability and the binary rank-eight correspondence}{workmark43}

\maketitle
\begin{abstract}
We prove a restriction lemma for an arbitrary finite extension above
a length-one comparison and deduce an arithmetic stability identity
for tests of unrestricted rank with breaks strictly above one.
When the residue field has order two, we give a matching of irreducible
eight-dimensional Weil representations and supercuspidals for which
the unramified self-twist group is nontrivial or a character twist
has Swan conductor at most eight. We use the correspondence through
rank four, analytic automorphic induction, and local simple-type
calculations. The matching preserves the full pair factors against
all supercuspidal tests of ranks one through four.
\end{abstract}

\setlength{\abovedisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt minus 1pt}
\section{Statement and scope}
Let $F$ be a nonarchimedean local field with residue field $\F_2$.
Use geometric reciprocity, an additive character of conductor ideal
$(t)$ for a prime $t$, and the phase $W$ of the central epsilon factor.
For an irreducible complex Weil representation or a supercuspidal
write $u$ for its number of unramified self-twists. Write $\Sw$
for the Swan exponent, the ordinary conductor minus the rank in
the ranks above one. Twisting a split representation by $\chi$
means twisting by $\chi\circ\det$.

\begin{theorem}\label{w43:main}
On each side take the rank-eight objects satisfying
\begin{equation}\label{w43:domain}
 u>1\qquad\text{or}\qquad
       \min_{\chi:F^\times\to\mathbf C^\times}\Sw(X\chi)\le8,
\end{equation}
where the minimum runs over smooth characters. There is a unique
bijection $X\mapsto\Pi_X$ on these sets preserving central
characters via $\omega_{\Pi_X}=\det X$ and satisfying
\[
 \gamma(s,\Pi_X\times C_F(Y),\psi)
       =\gamma(s,X\otimes Y,\psi)
\]
for every irreducible $Y$ of rank one through four, at every
conductor. Here $C_F$ is the established lower correspondence.
The bijection respects character twists and contragredients.
\end{theorem}

The statement concerns irreducibles, with no monodromy operator.
The pair Euler factors and their duals are one by unequal ranks,
so the assertion includes the full epsilon functions. We do not
claim a comparison of two arbitrary rank-eight inputs. In particular
a twist-minimal representation with $u=1$ and Swan greater than
eight is outside \eqref{w43:domain}. We treat Swan conductor nine
separately in \hyperlink{work44}{Chapter~44}.

\smallskip
We supply the rank-eight evaluations used in
Theorem~\ref{w42:assembly} of \hyperlink{work42}{Chapter~42},
including a correction to the reverse integral at Swan conductor four.
For the earlier formulations see \cite{w42:I,w43:D}. For
nontrivial self-twists we use quadratic induction directly. We
therefore need neither the earlier rank-eight inverse map nor a
comparison of every prescribed compact-induction label. The local
inputs include the split results of Ueda's preprint \cite{w38:R}.
We use full lower pair compatibility through rank four, including
$(4,4)$, the analytic trace and globalization inputs in
\cite{w42:BHK,w26:HenniartLemaire2011}, the numerical theorem \cite{w43:Hen} and the converse
theorem \cite{w38:JL}. Global arguments occur in this proof. The local character identity for cyclic induction in characteristic zero is due to Henniart and Herb~\cite[\S4]{w42:HenniartHerb1995}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1pt,y=1pt, font=\small]
\fill[sea!9] (57,43) rectangle (345,69);
\fill[ink!8] (57,13) rectangle (205,39);
\draw[ink!60] (57,9)--(57,73) (205,9)--(205,39);
\node[anchor=east] at (51,56) {$u>1$};
\node[anchor=east] at (51,26) {$u=1$};
\node[sea] at (201,56) {Quadratic induction at every conductor};
\node[ink] at (131,26) {Fourier comparison};
\node[rust] at (275,26) {Outside the theorem};
\node at (131,-2) {$\min_\chi\Sw(X\chi)\le 8$};
\node at (275,-2) {$\min_\chi\Sw(X\chi)>8$};
\end{tikzpicture}
\caption{The two parts of the domain. The horizontal coordinate
measures the least Swan exponent attained by twisting.}
\end{figure}

%
\section{Restriction across an arbitrary ramified extension}\label{w43:sec:arbitrary}

We give a different treatment of the arithmetic tests above one.
It dispenses with the projective-image case division, even over
$\mathbf Q_2$. The key is to transfer the \emph{restriction of a
low representation} to a high extension. We never need a correspondence
of the high extensions as objects of the ground-field category.

Let $F$ have characteristic zero and finite residue field $k$ of
characteristic $p$. Put $F_0=k((t_0))$. Choose corresponding primes for
the length-one triples. For a finite separable extension $E/F$ let
$e=e(E/F)$ and write $\Psi_{E/F}$ for the change of upper index on
passing to the subgroup. We use absolute groups $G_F$ and inertia $I_F$.
Two elementary identities we will use are
\begin{equation}\label{w43:psi}
 G_E^{\Psi_{E/F}(s)}=G_E\cap G_F^s,\qquad
 \Psi'_{E/F}(s)=[I_F:I_E G_F^s]\le e\quad(s>0)
\end{equation}
away from the finitely many corners for the derivative. For example,
in a finite Galois closure take the quotient of the derivatives of the
two inverse Herbrand functions at the common lower index. The lower
filtration for the subgroup is given by intersection, so the quotient
is the indicated index, as in \cite[(3.2.1)]{w38:DH}. Passing to larger
closures gives the absolute identities. In particular $\Psi_{E/F}(1)\le e$.

Fix a prime $s_E$ of $E$ and let $E_0=k_E((s_0))$.
The expansion of $t$ in powers of $s_E$ with multiplicative
residue representatives begins at degree $e$. Send $t_0$ to the
series over $k_E$ with these same coefficients in degrees $e$
through $2e-1$. Choose the remaining coefficients to make the
series separable, for example by adding a term of degree $2pe+1$.
This realizes a finite separable extension $E_0/F_0$ of ramification
index $e$ and the indicated residue extension. The degree assertion
follows by successive division using the leading term of $t_0$.
Since $v_E(p)\ge e$, the primes identify the length-$e$ triples of
$E$ and $E_0$. In the tensor power of the prime module this
identification matches $t,t_0$ modulo the ideal of exponent $2e$.

\begin{lemma}[Restriction]\label{w43:rest}
Let $M/F$ be a finite Galois extension on which $G_F^1$ acts
trivially, and let $M_0/F_0$ correspond at length one. Under
Deligne's equivalence~\cite{w38:Deligne} at length $e$ for $E,E_0$, the two actions on
$M,M_0$ obtained by restriction agree, up to a common conjugacy.
In particular
\[
       \Psi_{E/F}(1)=\Psi_{E_0/F_0}(1).
\]
There is no restriction on the last permutation break of $E/F$.
\end{lemma}

\begin{proof}
Set $T=ME$ and write
\[
 d=e(M/F),\quad h=e(T/E),\quad a=e(T/M),\quad D=eh=ad .
\]
Then $T/E$ is Galois and is trivial on $G_E^e$ by \eqref{w43:psi}.
Put $b_M=\Psi_{M/F}(1)$ and $b_T=\Psi_{T/E}(e)$. We first record
the precision inequality
\begin{equation}\label{w43:precision}
                       b_T\ \ge\ a b_M .
\end{equation}
Indeed $G_E^{ex}\subseteq G_F^x$ for $x>0$. The order of its
image on $T$ is the order of its image on $M$, since $T=ME$.
For a Galois extension of index of ramification $d$ the derivative
of the inverse Herbrand function is $d$ divided by the order of
the upper group. Hence
\[
 \frac{b_T}{eh}
 =\int_0^1\frac{dx}{|\operatorname{im}(G_E^{ex}\to\operatorname{Gal}(T/E))|}
 \ \ge\
 \int_0^1\frac{dx}{|\operatorname{im}(G_F^x\to\operatorname{Gal}(M/F))|}
 =\frac{b_M}{d}.
\]

We recall precisely the close-fields input. For a Galois extension
allowed at length $c$ of ramification index $r$, one can realize
the corresponding field by lifting an Eisenstein equation over the
maximal unramified subfield. The triples of length $rc$ upstairs
are then identified over the base triples. Their truncation to
length $\Psi(c)$ is equivariant for the corresponding Galois actions.
See \cite[\S\S2.4--2.7]{w38:CI}, \cite[\S2.2.5, Remark 2.2.1(ii)]{w38:AV}
and \cite[Th.~2.8 and Construction 3.4]{w38:Deligne}.
We use this only for $M/F$ and $T/E$. Write $T_0/E_0$ for the
correspondent of the latter. The claim that it contains a compatible
copy of $M_0$ still needs proof.

We may take $d>1$, since an unramified subfield is tracked by residue
fields. Let $\pi$ be a prime of $M$ with Eisenstein polynomial $f$
over its maximal unramified subfield. Use the matched polynomial
$f_0$ for $M_0$ and its chosen prime $\pi_0$. Work throughout with
the fixed residue embedding $k_M\subseteq k_T$. The length-$D$
triple upstairs on $T$ transports $\pi$, of valuation $a$, to a class
$\beta$ modulo $\mathfrak p_{T_0}^{D+a}$. Here we use the elementary
identification of the $i$th tensor power of the prime module of
length $D$ with $\mathfrak p^i/\mathfrak p^{D+i}$. It follows that
\begin{equation}\label{w43:rootbound}
                         v_{T_0}(f_0(\beta))\ge 2D .
\end{equation}
To see the precision directly, take matched Eisenstein generators
$\gamma,\gamma_0$ for $T/E,T_0/E_0$ over the unramified parts.
If $\gamma^h=s_E u(\gamma)$, the coefficients of the unit
polynomial $u$ match modulo the ideal of exponent $e$ by
\cite[\S2.5]{w38:CI}. Hence $s_E/\gamma^h$ matches its counterpart
modulo exponent $D$, and the expansion of $t$ through degree
$2e-1$ shows that $w=t/\gamma^D$ does too. For $h=1$ we can
take the base primes themselves. Write $\pi=\gamma^a v$ and
$f(X)=X^d+t\sum_{i<d} r_i X^i$. Transport the identity
\[
 0=f(\pi)/\gamma^D
     =v^d+w\sum_{i<d}r_i\gamma^{ai}v^i
     \pmod{\mathfrak p_T^D}.
\]
The $r_i$ are matched on residues, sufficient since $v_T(t)=D$.
Multiplying back by $\gamma_0^D$ proves \eqref{w43:rootbound} with
$\beta=\gamma_0^av_0$. No ring identification at length $2D$
is required.

Let $\ell$ be the last lower inertia index of $M_0$ over its
unramified base, taking $\ell=0$ in the tame case, and let
$\mathfrak d$ be its different exponent. The different formula and
the last affine segment of the Herbrand function give
\[
  \mathfrak d+1+\ell=d(1+\varphi(\ell))<2d,\qquad
  b_M=2d-1-\mathfrak d>\ell .
\]
Here $\varphi(\ell)$ is the last upper break. The largest contact
valuation of distinct roots of $f_0$, in the extended $T_0$
valuation, is $a(1+\ell)$. Take a root nearest to $\beta$.
For each other root its distance valuation from $\beta$ is at most
its contact with that chosen root. The sum of all these other contact
valuations is $a\mathfrak d$. By \eqref{w43:rootbound} the nearest root
therefore has distance valuation at least
\[
                   2D-a\mathfrak d=a(1+b_M)>a(1+\ell).
\]
It is unique and belongs to $T_0$ by Galois invariance.
Sending $\pi_0$ to it embeds $M_0$ in $T_0$.

To check equivariance let $\sigma\in\operatorname{Gal}(T/E)$,
$\tau=\sigma|_M$ and use subscripts zero for their correspondents.
The two residue actions on $k_M$ agree. On the prime, the length-$b_T$
equivariance for $T$ identifies $\sigma_0\beta$ with the transported
$\sigma\pi$ modulo $\mathfrak p_{T_0}^{a+b_T}$.
On the other hand expand $\tau\pi$ in powers of $\pi$ through degree
$b_M$. The length-$b_M$ equivariance for $M$ gives these same
coefficients for $\tau_0\pi_0$. Substituting the embedded prime
gives agreement with transported $\tau\pi$ modulo the ideal of
exponent $a(1+b_M)$. All retained powers are available since
$b_M\le d$. By \eqref{w43:precision} the two images of $\pi_0$ agree
to this latter precision. They are roots of the same residue conjugate
of $f_0$ and are closer than any two distinct roots. Hence they
coincide. This proves the assertion about restriction. It also shows
that $T_0=M_0E_0$, since the action on $M$ of $\operatorname{Gal}(T/E)$
is faithful.

Finally compare the inertia indices in \eqref{w43:psi} for $0<x<1$.
The actions of $I_E$ and $I_{E_0}$ correspond on every such finite
ground quotient. For positive $x$ the index $[I_F:I_E G_F^x]$ is
finite and is detected on a finite quotient killing $G_F^1$.
Indeed the subgroup is open in inertia and contains $G_F^1$,
so one may shrink an open normal subgroup in the ground quotient
to detect it. Apply the same observation in the reverse direction
and use preservation of upper numbering on the finite quotients.
The indices agree. Integration gives the equality at one.
\end{proof}

\section{An arithmetic stability theorem without a test-rank bound}

\begin{lemma}[Induction retaining the last action]\label{w43:last}
Let $Y$ be a finite-image irreducible Weil representation of break
$y>1$. In the integral representation group it is a sum with integer
coefficients of terms $\Ind_{E/F}\eta$, where $\eta$ is a line with
\[
                    \operatorname{br}(\eta)>\Psi_{E/F}(1).
\]
\end{lemma}
\begin{proof}
This is the application of \cite[Prop.~2.2(ii), \S4.5]{w38:DH}.
We include the argument. In the finite image take the last
nontrivial ramification group $C$.
It is abelian, being the final positive lower group. Choose a
nontrivial weight $\lambda$ of $C$, write $S$ for its stabilizer and
$U$ for its space in $Y$. Then $Y=\Ind_S^G U$ and $C$ acts on $U$
by $\lambda$. Apply Brauer induction~\cite[\S10.5]{w26:Serre1977} to the trivial character of
$S/C$. Pull back to $S$ and tensor by $U$. Each term is induced
from a subgroup $H\supset C$ with $H/C$ elementary, with inducing
representation the restriction of $U$ tensored by a character
trivial on $C$. The quotient $H/\ker\lambda$ is nilpotent, since
$C/\ker\lambda$ is central and $H/C$ is nilpotent.
Each irreducible of this quotient is monomial. To see this, we take a noncentral abelian normal subgroup of a faithful nonabelian
nilpotent image, obtained by lifting a cyclic subgroup in the center
modulo the center. Its weights have proper stabilizers, and induction
on the order finishes the proof.
In a monomial presentation the central subgroup fixes each coordinate
line and lies in the inducing subgroup. Thus, after inflation, every
inducing line retains $\lambda$ on $C$. Its preimage in $G_E$ meets
$G_F^y$ with nontrivial action. Formula \eqref{w43:psi} gives break at
least $\Psi_{E/F}(y)>\Psi_{E/F}(1)$.
\end{proof}

For the Euler characteristic calculation below, see Raynaud~\cite[\S3, Theorem~1]{w43:Raynaud286} for torsion coefficients and Michel~\cite[Theorem~4.2]{w43:Michel2017} for the \(\ell\)-adic formula on an open subset of the projective line.

\begin{theorem}[Stability across level one]\label{w43:deep}
Let $F$ be a local field with finite residue field of characteristic
two. Let $X$ have determinant one and all breaks strictly below one.
For a Weil representation $Y$ all of whose breaks are strictly
above one, in any rank, we have
\[
       W_F(X\otimes Y)=W_F(Y)^{\dim X},\qquad
       \Sw(X\otimes Y)=(\dim X)\Sw(Y).
\]
Both Euler factors are trivial. We use the normalized line transfer
of \cite[Th.~1.1]{w42:I} and the geometric Fourier and product formulas.
\end{theorem}
\begin{proof}
Write $n=\dim X$. The conductor and Euler assertions are immediate
on each slope piece, since $X$ is trivial on the last group of that
piece. We can take $Y$ irreducible and make its image finite by
an unramified shift, whose effect cancels by the Swan formula.
On $X$ work after semisimplification and scale each irreducible
summand by an unramified character to make its determinant have finite
order, keeping the product of the twists raised to their respective
ranks equal to one. For example take the reciprocal of its prime
determinant and extract a root of its rank. This preserves the total
determinant and the pair phase. The resulting images are finite since
a power of Frobenius acts by a scalar on each summand.

First suppose $F$ has equal characteristic. We recall the argument to
make clear the absence of a rank hypothesis. Use $t=1/x$ and extend
$X,Y$ from infinity to the punctured line by Katz's retraction
\cite{w38:Katz}, extending by zero at the origin. Choose a tame sheaf $U$
on that line with the same germ at zero as $X$, including Frobenius.
It has determinant one as does $X$. For $A=X-U$ the generic rank is
zero and the determinant trivial. The product formula on $A\otimes Y$
reads the quotient in question at infinity by tame twisting,
and gives one elsewhere.

Use Fourier inversion with shift $[1]$ on both factors. The germ of
$\widehat A$ at infinity vanishes in the Grothendieck group since
the germs at zero agree and there is no input slope above one.
Away from zero $\widehat A$ is lisse of virtual rank zero. The
transform of $Y$ is lisse at every finite point since a linear
twist cannot reduce any of its slopes below one. These are the
stationary phase statements of \cite[Ths.~2(3), 3 and Cor.~7]{w38:KLaumon}.
By inversion $R\Gamma_c(\mathbf A^1,\widehat A)=0$ from the
vanishing input stalk. Grothendieck--Ogg--Shafarevich therefore gives
$0=\operatorname{rk}(\widehat A_0)-\Sw_0(\widehat A)$, with
the actual virtual stalk at zero. Thus the corrected local exponent
is zero. Its local factor is one by the product formula, since the
other places contribute one using the affine coordinate differential.
Tensoring by the lisse germ of $\widehat Y$
at zero keeps this factor one by the zero exponent. Consequently
the transformed product gives one. The Tate twist in inversion has
positive phase. This proves the equal-characteristic case over
every finite residue extension.

Now let $F$ have mixed characteristic and take the length-one
correspondent $X_0$ with its trivial determinant. By Lemma~\ref{w43:last}
and induction in dimension zero it suffices to show
\[
       W_E\big((X|_E-n)\otimes\eta\big)=1
       \quad\text{for }\ m=\operatorname{br}(\eta)>\Psi_{E/F}(1).
\]
The trace character can be replaced by any nontrivial additive
character, since this twisted virtual class has rank zero and
trivial determinant. Apply Lemma~\ref{w43:rest} to the finite quotient
of $X$. At length $e$ the two restrictions correspond. If $m<e$,
transfer the line and the product directly by
\cite[Prop.~2.11]{w38:CI}. If $m\ge e$, choose a line $\eta_0$ matching
on $U^{m-e+1}/U^{m+1}$ and use \cite[Th.~1.1]{w42:I} over $E,E_0$.
In both cases the resulting factor is
\[
 W_{E_0}\big((X_0|_{E_0}-n)\otimes\eta_0\big)
  =W_{F_0}\big((X_0-n)\otimes\Ind_{E_0/F_0}\eta_0\big).
\]
Every constituent of this induction has break strictly above one.
Indeed $\eta_0$ has break $m>\Psi_{E_0/F_0}(1)$ by
Lemma~\ref{w43:rest}. A constituent of slope at most one would restrict
to breaks at most $\Psi_{E_0/F_0}(1)$, contrary to Frobenius
reciprocity. The equal-characteristic result gives one.
\end{proof}

The strict endpoint matters. At level one there can be a nontrivial
character of the inverse digit polynomial. The preceding argument
makes no assertion of triviality there. It also makes no assertion
of a split correspondence for tests of unrestricted rank.

%
\section{Closing the split comparisons}\label{w43:blocks}

We work over $k=\F_2$ from here on. The integral input is the local
theory of \cite{w38:R}, with the following distinction. For full lines
we use Lemmas 7.1--7.3 and formulas (7.4), (7.9), (7.12)--(7.13).
For repetitions we use Proposition 18.18(i)--(ii), Steps 4--5 of its
proof, and the occurrence argument of Proposition 18.19. Part (iii)
of Proposition 18.18 compares data in the same class. It cannot
alone replace an octic by a depth-zero reference.

We give the deductions here. The supplementary calculations
for~\cite{w44:E} are in \file{binary/workclose}. We use
\file{Upper.md}, \S\S1--3, \file{FourSplit.md}, \S\S1--5, and
\file{SixSplit.md}, \S\S0--8. For the comparisons with~\cite{w43:D}
we use \file{binary/workdirect}, including \file{scalar\_six.py},
and the separate file \file{binary/S4-types.md}.
We use the type constructions and integral identities in
those proofs, without assuming equality with the arithmetic factors.
In particular we separate the support calculation from the
evaluation of a weak character. The test has rank $m$ and slope
$y$. We write $s=j/8$ for the residual slope and center both slots
of slope below one.

\subsection{A common integral calculation}
On the shallower side let $B$ be the field parameter, $P$ its
characteristic polynomial including multiplicity, $A$ the companion
of $P$ and $\theta$ the simple character on simultaneous field units.
In the dual test slot use $D$ with polynomial $P_D$. Write
$P(X)=X^r+\sum c_i X^{r-i}$ and $P_D(X)=\sum d_i X^i$.
For $s<y$ and $\min_i((i-1)y-\lfloor is\rfloor)>-y/2$ we have
\begin{equation}\label{w43:unified}
 \frac{W(\Pi\times Y)}{W(Y)^r}
  =\theta(P_D(B)/d_0)^{-1}
    \psi\left(\sum_{i=2}^r c_i\operatorname{tr}(D^{1-i})\right).
\end{equation}
Here $s$ is the slope of $\Pi$ even when we put a smaller row first.
For the proof compare the two integrals with companions $A$ and
the nilpotent companion of $X^r$. Their difference is a last column
of shift strictly above $-y/2$. Both have graded relation $X^r$
at the meeting. Triangular elimination of each weak increment
preserves the upper Whittaker reading and gives a lower factor
which stays weak on return and becomes strict. Its trace against
the difference vanishes by the shift bound. The same bound kills
the graph change. The forward polynomial translation is a norm unit
from the initial cut to the meeting. Project before evaluating it,
then use diagonal evaluation on the repeated module. The reverse
change $P(D)D^{-r}$ has increment strictly above $y/2$, so only the
linear trace remains and the monic frame cancels $mc_1$.
The reference value is $W(Y)^r$ by replacement within the null
class. The weak rectangle, scalar twists of the test and the
order of the two actions are treated in \file{Upper.md}, \S1.

At $y=1$ this gives the character formula of \cite[Lem.~4.1]{w43:D}
with $k=\lfloor8/(8-j)\rfloor$. At $y>1$ the quotient is one by
the strict shifts. The arithmetic endpoint follows by the normalized
line transfer of \cite[Th.~1.1]{w42:I} on each unramified digit sector
and stationary phase as in \file{Scalar.md}, \S2. For $y>1$ we
now have Theorem~\ref{w43:deep}. Thus the arithmetic step no longer
requires the former case division for primitive quartic tests.

\subsection{Swans one, two and three}
Here $k=1$. The full type calculations are in
\file{Low.md}, \S\S3--4. We give the exceptional evaluations
explicitly. In \eqref{w43:unified}, all nonconstant terms disappear
for $s=1/8$ and $y\ge1/4$, for $s=1/4$ and $y\ge1/2$, and for
$s=3/8$ and $y\ge2/3$. Indeed one checks
$(i-1)y>\lfloor is\rfloor$ for $2\le i\le8$ and
$\lceil iy\rceil-is>s$ for $1\le i\le4$.
For $s=1/4$, $y=1/3$ the possible terms are killed by
$\overline{tc_4}=\overline{t\operatorname{tr} B^4}=0$, from the
graded polynomial $(X^4+1)^2$. For $s=3/8$, $y=1/2$ the reverse
trace vanishes since $v(\operatorname{tr}D^{-2})\ge2$.
The forward sign is $(-1)^{a\overline{d_2/(td_0)}}$, detecting
the quadratic and precisely the three nonbinary quartics.
For the smaller rank-four digit check in \file{Low.md}, \S3,
one divides by $W(\xi)^4$. This is one even in mixed
characteristic. Indeed $W(\xi)=\psi(1/t)$ by the two-term
Tate sum, and $4/t\in(t)$. We use $W(\xi)=1$ itself only
with the constant-term character in equal characteristic.

At Swan one the affine type realizes each eighth root as standard
value. At Swan two the one-step generators of the complete chain
have cocycle $(-1)^{\sum x_{i+1}y_i}$. The two alternating products
both act by $-1$, since otherwise an even-shear fixed vector gives
a nonzero constant term. On the eight odd binary strings of length
four, let $S$ rotate the digits, put $B_0|v\rangle=(-1)^{v_0}|Sv\rangle$,
and implement one-step rotation by the orthogonal operator $T$
in \file{Low.md}, \S4. Then $T^2=-B_0$ and $T^8=-I$.
The even-digit Fourier sum gives $B_0^{-1}T^2=-I$. The resulting
real lift has center and standard value $-1$ at the chosen prime
and character. Its $D_4$ root is real by duality. The contact at
$1/8$ gives pair Swan seven by \cite[(5.1)]{w38:R}. Changing $T$ to
$-T$ therefore makes this root one. The centered lifts have
$z^8=-1$, $W=-z^2$ and $D_4$ reading $z^7$, agreeing with
three iterations of the Fourier identity in \cite[Th.~3.1]{w43:D}.

For Swan three take $\pi^8=t(1+a\pi+\pi^7)$, $B=\pi^{-3}$,
$u=\Lambda(1+\pi)$, $x=\Lambda(\pi)$. The standard integral and
the unit restriction give $u^2=(-1)^a$, $x^8=u^a$,
$W=(-1)^a x^3$. Newton sums give
$\overline{t\operatorname{tr}B^3}=a$. For the Swan-one cubic and
quartic there is no rectangular grade $3/16$. Both row characters
are strict on the rectangle and cancel its graph by trace cyclicity.
With $D^m=D+t^{-1}$ the forward unit is
$1-B^{1-m}-t^{-1}B^{-m}$. At $m=4$ both readings are trivial by
shift after removal of $W^4$. At $m=3$ the inverse reading is $u$.
For the reverse unit $\det(1-D\pi^3)$, meaning the norm polynomial
evaluated at $D$, only the coefficients of degrees $2,5,8$ can
reach the first cubic grade. These are $0,-3at^2-3a^2t^3,-t^3$.
The two surviving traces both have residue one after normalization.
The quotient by $W^3$ is $(-1)^{a+1}u=-u^{-1}$. These are exactly
the quadratic labels of \file{Low.md}, \S2, including the squared
sign at $y=1/2$.

\subsection{Swan four and the change of source}
Use the three strata and character restrictions in
\file{S4-types.md}, \S\S2--4, and the full calculation of
\file{FourSplit.md}. We record the correction to the reverse
rectangle. In type $C$ it is necessary to change the source basis
as well as the target basis. Write $ij$ for a map from block $j$
to block $i$. The four relevant positions are $10,30,12,32$.
Products vanish on grades because the sources are even and the
targets odd. The extra upper block $12$ is read on the Whittaker
row. The lower block $32$ cannot be thrown away. On returning to
the quartic interval the block $30$ gains shift, while $10,32$
act by $Z\otimes1$ and $1\otimes Z$ with
$Z=\operatorname{diag}(1,-1)$. The vector $|00\rangle$ has both
eigenvalues one and nonzero overlap with the row $\langle++|$.

With this correction the finite reverse sums for
$A_u\times P_0$, $B\times P_0$, $C\times D_2$ are respectively
$16,64,16$. Inverting the reverse integral and retaining the
initial translations gives all three phases $+1$.
The complete raw table is
\[
\begin{array}{c|cc|cccc}
 &d&W&D_2&P_0&B_*&B_i\\ \hline
 A_u&u&w_u&u&1&u^2&-u^{-1}\zeta_3^i\\
 B&1&1&1&1&1&\zeta_3^i\\
 C&1&-1&1&1&1&\zeta_3^i
\end{array}
\]
where $u^4=1$, $w_u=u^{-1}$ for $u^2=1$ and $w_u=-1$
otherwise. The equal-slope conductor patterns are $(7,14,14,16)$,
$(5,12,10,16)$ and $(6,11,12,16)$ in the displayed test order.
These agree with the independent Fourier calculation in
\file{Four.md}. Its level-one correction is trivial.
The disjoint calculations for the other slopes, given in
\file{FourSplit.md}, give $W^m$ below $1/2$ and $W(Y)^8$ above it
for centered data.

\subsection{Swan five}
Write $\pi^8=t(1+a\pi+b\pi^2+\pi^7)$, $B=\pi^{-5}$,
$U=\Lambda(1+\pi)$, $z=\Lambda(\pi)$. The minimal type has
strict character on grade three. Newton sums for $\pi^{-1}$ at
orders one, two and five all have residue $a$. Consequently
$U^4=(-1)^a$, $z^8=U^{a+2b}$ and $W=(-1)^az^5$.
For the Swan-one cubic and quartic the two translations give
$W^m$ by \file{Five.md}, \S4.
At level $1/2$ the forward unit is
$1+\rho(\pi^2+a\pi^3+b\pi^4)+\mathbf 1_{m=4}\pi^4$
modulo grade five, with $\rho=\overline{t[X^{m-2}]P_D}$.
Grade five itself has trivial character. Only orders one and three
in the reverse translation could survive. Their leading traces
vanish by even multiplicity. There is no weak grade $5/16$.
Thus the quadratic quotient by $W^2$ is
$g=U^{-2}(-1)^{a(1+b)}$, and the quartic quotient by $W^4$
is $(-1)^a g^\rho$.

The exceptional higher test has $y=2/3$. At indices $2,5,8$
the last-column bound reaches $-y/2$. For $1+V$ in the weak
group, returning its lower triangular factor to the initial cut
gives the exact change $\psi(\operatorname{tr}((A-A_0)V))$
with $A_0$ the nilpotent reference. The upper factor has zero
pairing with the last column. Products of two increments have
shift at least $y$ and disappear. At $V=xL'$ the variation cancels
the change of graph by trace cyclicity, pointwise on the rectangle.
This leaves a cubic field unit on the test module, scalar because
the principal units of the cubic field lie in the simple character
group. Write $w_0^3=t$ and $D=-w_0^{-2}$. The forward unit
$1+t^2B^3$ has reading $U$. The reverse polynomial is
\[
 P(D)D^{-8}=1+(1-b)w_0+(a+b+ab)w_0^2\pmod {w_0^3}.
\]
For example, form $P$ by Newton recursion on the fifth powers of
the roots of $X^8+aX^7+bX^6+X-t^{-1}$. In coefficient $i$ keep
only terms $t^l$ with $2i+3l<3$, including the sign $(-1)^i$.
This is an integral calculation before reduction. The two cubic
quotients, for $v=\pm i$, are therefore
$U^{-1}v^{b-1}(-1)^{b(1+a)}$ after the frame sign.
The remaining higher levels have strict reverse translation as in
\eqref{w43:unified}. These are precisely the values computed by the
cubic tame induction in \file{Five.md}.

\subsection{Swan six}
The proof in \file{SixSplit.md} treats the full octic and the
quartic test at their actual meeting. It gives a derivation for
every test, including the other slopes, from the local integrals.
We recall the essential point. Put $F=P_B$, let $Q$ be the
predecessor relation evaluated at the dual test, and use the two
quartic blocks of the graph in \cite[(7.13)]{w38:R}.
For the upper rectangle $(p,v)^{\rm t}$ the diagonal elimination
gives
\[
 h_0=1+p-pQ(1+vQ)^{-1}v,\qquad h_0(1+Qv)=1+p+Qv.
\]
The latter identity respects the order of the factors. It combines
the first two character evaluations on the full unit group. The
ratio of the remaining trace-normalized characters depends only on
the degree-two bit. At cut four the two independent bits $x_0,x_1$
give the sum
\[
 \sum_{x_0,x_1}(-1)^{x_0x_1}\kappa^{-(x_0+x_1\bmod 2)}
     =2\kappa^{-1}.
\]
Here $\kappa$ is the ratio of the predecessor and dual test unit
values. At the other cuts the variable integrand is one after
positive normalization. Thus the reverse coefficient never vanishes
and inversion contributes $\kappa$ precisely at cut four.
The ten companion relations, the simultaneous standard-root
choices and the other slopes are evaluated in
\file{SixSplit.md}, \S\S1--8. This yields the 224 distinct tuples
of \file{split\_one} in \file{scalar\_six.py}. They agree as a
multiset with the quadratic calculation of \file{Scalar.md},
\S\S3--5, preserving the names of the test columns. This finite
equality is checked before any archive table is opened.

\subsection{Swan seven}
The calculation in \file{Upper.md}, \S3, allows every coefficient
of $x^8=tP_*(x)$, with $\bar P_*(0)=1$. Here $B=x/t$.
Let $P_0$ be the truncation of $\bar P_*$ through degree three.
For $4\le j\le7$, Newton sums give
\[
 \overline{t^{-1}\operatorname{tr}(x^{j+1})}
       =(j+1)[T^{7-j}]\bar P_* .
\]
Together with \eqref{w43:unified} this gives
$H(1+T^j)=(-1)^{[T^{7-j}]\bar P_*}$, so $P_0=A_H$ in the
notation of \cite{w43:D}. The strict correction from removing the
higher digits, with $G=\bar P_*/P_0-1\bmod T^8$, is the sign of
\[
 \sum_{j=4}^7(j+1)[T^j]G\,[T^{7-j}]P_0
   =[T^7]\bar P_*\,\frac{-TP_0'}{P_0},
\]
where the last coefficient is taken on the whole product.
It cancels the power-sum term. This proves $W^8=H(A_H)$
without a restriction on the high coefficients. Conversely choose
the polynomial with low part $A_H$ and add $T^7$ for separability.
The strict character fixes the upper unit values. The remaining
field-unit choices give exactly the desired lower values by the
multiplicative formula in \file{Upper.md}. Since $7$ is coprime to
$8$, the standard root chooses the lift.

In the opposite order the test has rank $m\le4$ and slope $b<1$.
The last-column shift is at least $-(m-1)/8>-7/16$.
Equation \eqref{w43:unified} gives the ratio $H_Y(A_H)$ to $W^m$,
since $4(1-b)\ge1$ and $8(1-b)-1\ge1$. On the arithmetic side
strict twisting of the transformed test of slope at most three
against the line of break seven gives the same reading. The
transform of the test is calibrated by regular probes of degrees
one and two in the lower correspondence. This gives all 64 families.


\section{From individual matches to a bijection}\label{w43:assembly}

\subsection{One quadratic extension suffices}
Write $E/F$ for the unramified quadratic extension with involution
$\sigma$. For rank eight, $u$ divides eight by the central character
or determinant. If $u>1$ the unramified quadratic character is
a self-twist. The associated intertwiner can be rescaled to square
to one. Its eigenspaces are exchanged by Frobenius and invariant
under $W_E$. Irreducibility implies that they are irreducible
of rank four and inequivalent, giving
\[
 X=\Ind_{E/F}\alpha,\qquad
 X|_{W_E}=\alpha\oplus\alpha^\sigma .
\]
Indeed a proper subrepresentation in one eigenspace would give a
proper subrepresentation downstairs by adjoining its translate.
If the two were equivalent the invariant $\alpha$ would extend
across the cyclic quotient, contradicting irreducibility of the
induction.

Put $\Pi_X=\AI_{E/F} C_E(\alpha)$. The regular lift is
supercuspidal. In characteristic zero use \cite[\S\S2.5--2.6]{w42:BHK}.
In positive characteristic use \cite[III.3.6--8, III.4]{w26:HenniartLemaire2011} and
the mixed projection formula proved in \file{induction.md} of
\cite{w43:D}. For precision, the latter proof globalizes the lift by
the trace comparison of Chapter III and globalizes the test with
character support off the chosen place. Only the test, of rank
at most four, uses restriction of a global parameter. Cancellation
of the auxiliary places by highly ramified characters yields, with
$m=\dim Y$,
\begin{align*}
 \gamma_F(\Pi_X\times C_F(Y))
 &=\lambda_{E/F}^{4m}\,
   \gamma_E(C_E(\alpha)\times C_E(Y|_{W_E}))\\
 &=\lambda_{E/F}^{4m}\,\gamma_E(\alpha\otimes Y|_{W_E})\\
 &=\gamma_F(X\otimes Y).
\end{align*}
In this display $C_E$ on a direct sum denotes the parabolic sum.
The second equality uses the lower pair theorem. The third uses
induction in dimension zero. No bound on the conductor of $\alpha$
or $Y$ enters the calculation. Scaling $\psi$ in the character
tests gives the center.

The two choices of $\alpha$ give the same partner by local converse
\cite[Th.~1.3]{w38:JL}. Conversely, if two such partners are isomorphic,
their inducing data are conjugate under $\Gal(E/F)$ by
\cite[\S2.5]{w42:BHK} or \cite[III.3.7]{w26:HenniartLemaire2011}. Injectivity and equivariance
of $C_E$ then recover the orbit of $\alpha$, hence $X$. This proves
injectivity on the entire first part of \eqref{w43:domain}. In particular
the construction does not require a preliminary identification of an
octic type via the target correspondence.

\subsection{The finite part with trivial stabilizer}
We first work at $\Sw\le8$ without character twists other than
unramified ones. The irreducibles with $u=1$ and Swan $j<8$ are
counted in \cite[Table~1]{w43:D}. There are none at zero. At Swan
eight we can apply \cite[Prop.~1.4]{w43:Hen} directly. Indeed $u=1$
means that the restriction to inertia is irreducible, and the
rank is a power of the residue characteristic dividing the Swan
exponent. A reducing character must have break one, since any
other break leaves the slope one or increases it. There is only
one such character $\xi$ of prime value one over the binary field.
Thus removing $\xi$ takes us below Swan eight without changing $u$.
Conversely every such lower input multiplied by $\xi$ has Swan eight.

For $j<8$ apply the two-input Fourier calculation of
\cite[Th.~3.1]{w43:D} and \file{Scalar.md}, \S1, together with
Section~\ref{w43:blocks}. The comparison of tests of level one uses
the ordered lower pairs and leading digits in \file{Smaller.md}.
Theorem~\ref{w43:deep} handles higher tests. Thus every centered
input has a split partner with the same factors for all tests.
For arbitrary unramified changes the exponents are the respective
pair Swans on both sides, so this gives an equivariant assignment.
We verify separation of the arithmetic labels explicitly.
\begin{enumerate}
\item At $j=1$ use $W$. At $j=2$ the odd power $z^7$ determines
the root of $z^8=-1$.
\item At $j=3$ the cubic quotient gives $-u^{-1}$ in the notation
of the calculation, and $W$ fixes the shift. Here and in the next
item the local letter $u$ in a type label is unrelated to the
self-twist count.
\item At $j=4$ the pair Swans separate the three patterns.
In the first family the raw label is $d/W_{\rm raw}^2=u$,
invariant under unramified change, so it is read as $W^{-2}$
after centering. The odd exponent at $D_2$ or $P_0$ fixes the lift.
\item At $j=5$ the square of the quadratic quotient gives $(-1)^a$.
The ratio of the two cubic quotients is $(-1)^{b-1}$. Either
quotient then gives $U$, and $W$ chooses one of the eight lifts.
\item At $j=6$ all 224 tuples are distinct by the enumeration of
Section~\ref{w43:blocks}. At $j=7$ use the three probes of
\cite[Th.~7.1]{w42:I} and the standard root.
\end{enumerate}
Thus equality of the split objects implies equality of the inputs
within this range, since the standard conductor separates the
different $j$. For noncentered inputs having a common image, the
determinants are equal, so the same unramified twist centers both.
At Swan eight move $\xi$ to the test using the lower twist law.
This gives all pair identities and preserves injectivity, since
the same twist removes the binary digit in every case.

\subsection{Surjectivity and arbitrary twists}
In both constructions equivariance under unramified twists follows
also from uniqueness for a fixed input by \cite{w38:JL}. It follows
that the self-twist order is preserved. Indeed one inclusion follows
from equivariance and the reverse inclusion follows from the
injectivity just proved within each domain, which is itself stable
under unramified twists. Thus the two images are disjoint.

At fixed Swan and fixed self-twist order the two finite sets of
unramified families have the same size by \cite[Ths.~1.2--1.3]{w43:Hen}.
Only the numerical assertion is used. An equivariant injection
induces an injection on families, since equality after a twist is
detected by injectivity after applying that twist to the source.
It is therefore onto the families in each treated block. Equivariance
fills each family. This proves surjectivity for $u>1$ at every
conductor and for $u=1$ through Swan eight.

For $X$ admitting a twist into this domain choose such a $\chi$ and
put $\Pi_X=\Pi_{X\chi}\chi^{-1}$. Moving the character to each test
proves all the required identities. Local converse proves independence
of the choice and compatibility with any further character twist.
If two images coincide, take a character bringing the first input
into the initial range. The second twisted input has the same Swan
by the character test and the same self-twist order by equivariance
and the preceding construction. Both therefore belong to the initial
range, where injectivity applies. Conversely, given a split object
in \eqref{w43:domain}, twist it into the initial range, lift it there
and undo the twist. This proves surjectivity. Finally the functional
equation applied to the dual tests with the inverse additive character
and the lower duality law gives compatibility with contragredients
by uniqueness. This proves Theorem~\ref{w43:main}.

\begin{corollary}\label{w43:count}
At rank eight and Swan eight the bijection matches all $9,324$
families. Normalizing the determinant at the prime to one leaves
$11,802$ individual classes on each side.
\end{corollary}
\begin{proof}
Use the two numerical inversions of \cite[\S15.1]{w42:I} directly
at Swan eight. The exact-order counts are as follows.
\[
\begin{array}{c|rrrr|r}
 u&1&2&4&8&\text{Total}\\ \hline
 \text{Families}&120&267&837&8100&9324\\
 \text{Prime value one}&960&1068&1674&8100&11802
\end{array}
\]
Each family has $8/u$ such classes. This condition leaves the
unit restriction of the determinant unchanged.
\end{proof}

\section{Finite counts and arithmetic inputs}
The finite calculations concern different data at each Swan
conductor. We check the integral coefficient identities at three
and five, the weak signs at four, the companion and graph
calculations at six and all $128$ higher-coefficient patterns at
seven. At six we compare the two lists of $224$ lifts of
self-twist order one before consulting the archived data.

The comparison of step sums and the precision bounds give uniqueness for near roots under the stated hypotheses. To obtain the bijection we also need the induction and twist arguments, representation theory, the equivalence for close fields and the analytic integral calculations. We leave open the verification of

the individual intermediate identities in the earlier
nonbinary compact-induction calculation of \cite{w42:I}.

\KMfinish
\KMstart{44}
\def\KMchap{44}\def\KMguide{kmpart9}\def\KMpart{IX}\def\KMrunning{Inducing towers at Swan nine}\def\KMbridge{At rank eight the first twist-minimal slope above one is \(9/8\). Four level-one tests and the standard root number distinguish the families. To prove the full comparison through test rank four we must also recover a quartic phase. Over \(\mathbf Q_2\) we use two inducing towers for the remaining cases.}
\def\chaptername{Chapter 44\space\textperiodcentered\space\S}
\KMarticle
\KMreset{corollary}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother

\definecolor{ink}{gray}{0}
\colorlet{sea}{KMteal}
\colorlet{rust}{KMrust}

\hypersetup{pdftitle={Inducing towers and local factors at Swan nine in binary rank eight},pdfauthor={Komorebi P.}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Q}{\mathbf Q}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf 1}
\newcommand{\Sw}{\operatorname{Sw}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\F}{\mathbf F}
\newcommand{\file}[1]{\texttt{#1}}
\emergencystretch=2em
\allowdisplaybreaks
\title[Inducing towers at Swan nine]{Inducing towers and local factors at Swan nine in binary rank eight}
\author{Komorebi P.}
\date{December 30, 2026. Sections~24--28 added January 1, 2027}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother

\KMbegin

\hypertarget{work44}{}\label{work44}\pdfbookmark[1]{44. Inducing towers and local factors at Swan nine in binary rank eight}{workmark44}

\maketitle
\begin{abstract}
We construct the first twist-minimal layer above slope one in rank eight over local fields with two residue elements. Four level-one tests and the standard root distinguish all $256$ unramified families and their $2,048$ prime-normalized members. We prove the comparison with every irreducible test of rank at most four. The quartic test of Swan five contributes a fourth root of unity. In equal characteristic and at absolute ramification index at least two, we compare the factors directly. Over $\mathbf Q_2$, we prove the quartic correction, handle the wild higher tests, and reduce the direct sign calculation to eleven line tests per octic. Exact sums resolve these tests for $212$ of the $256$ unramified families. Quadratic induction gives six more. We prove the last $114$ comparisons after symmetry by two inducing towers, using a parity constraint on the last ramification jump and transport over weak fields. This proof uses the equal-characteristic Fourier identities. We give a second proof using Henniart's global comparison of induced characters. We then ask when individual matrices act on a common subspace as the Weil operators. We classify the unramified twists with this property over $\mathbf Q_2$ at Swan nine and give a finite test for tame parameters in arbitrary rank over fields with two residue elements. For centered irreducible parameters of dimension at least two with finite $p$-group image in residue characteristic $p$, we construct individual matrices on a common subspace of a given compactly induced supercuspidal with the prescribed central character.
\end{abstract}

\begin{KMrouteguide}
\KMroute{route:44:1}{1--7}{The direct comparison at Swan conductor nine}
\KMroute{route:44:8}{8--13}{The remaining quartic tests}
\KMroute{route:44:14}{14--17}{Inducing fields and product identities}
\KMroute{route:44:18}{18--23}{A second proof by global comparison}
\KMroute{route:44:24}{24--27}{Paired traces and simultaneous realization}
\KMroute{route:44:28}{28--30}{Individual matrices and primitive characters}
\end{KMrouteguide}
\clearpage
\section{The comparison problem}\label{route:44:1}
Let $F$ have residue field $\F_2$. We work with irreducible complex Weil representations with open kernel on inertia and supercuspidal representations of general linear groups. We use geometric reciprocity, a uniformizer $t$, a character of conductor ideal $(t)$ and the phase $W$ of the central epsilon factor. We fix determinant or central character at $t$ to be one when we center a representation. This normalization leaves the values on units free. The level is the Swan exponent divided by rank.

We use the lower correspondence $C$ in ranks through four with full pair compatibility, including $(4,4)$. The desired comparison for $X$ of rank eight and Swan nine is
\begin{equation*}
 \gamma(s,\Pi_X\times C(Y),\psi)=\gamma(s,X\otimes Y,\psi)
 \qquad(1\le\dim Y\le4).
\end{equation*}
The original two slopes cannot agree. In particular both Euler factors are trivial, and the pair Swan is $\max(9\dim Y,8\Sw(Y))$. We construct $\Pi_X$ locally. Our first proof over $\mathbf Q_2$ transfers the arithmetic calculation to equal characteristic. Our second uses a global theorem from Henniart's proof. Neither takes the completed rank-eight correspondence as an input.

\begin{theorem}\label{w44:main}
There is a bijection $X\mapsto\Pi_X$ between the two rank-eight, Swan-nine sets. It preserves determinants as central characters, commutes with unramified twisting and satisfies the comparison at every conductor through test rank four. One standard root and four further phases of ranks $1,2,3,3$ determine a centered entry.
\end{theorem}

For trivial unramified stabilizer, the restriction in
Theorem~\ref{w43:main} of \hyperlink{work43}{Chapter~43} was on the
least Swan conductor obtainable by twisting. Since $9/8$ is nonintegral, no line
can lower it. Also the order of the unramified stabilizer divides both
eight and nine by the determinant and standard unramified twist law.
Thus this entire layer lies beyond that earlier domain.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1pt,y=1pt,font=\small]
\fill[ink!8] (0,36) rectangle (150,77);
\fill[rust!9] (151,36) rectangle (232,77);
\fill[sea!9] (233,36) rectangle (355,77);
\node[ink] at (75,65) {Lower tests};
\node[ink] at (75,49) {$H_X(f_Y)$};
\node[rust] at (191,65) {Quartic};
\node[rust] at (191,49) {$H_X(g_4)J_Y(g_4)$};
\node[sea] at (294,65) {Higher tests};
\node[sea] at (294,49) {$J_Y(A)$};
\draw[ink,-{Stealth[length=4pt]}] (0,29)--(355,29);
\foreach \x/\l in {110/1,191/{5/4},258/{4/3},330/{9/4}} {
 \draw[ink](\x,26)--(\x,32);\node[below] at (\x,25){$\l$};}
\fill[rust] (191,29) circle (2pt);
\fill[ink] (150,29) circle (2pt);
\node[below,ink] at (150,25) {$9/8$};
\node[anchor=west,ink] at (0,14) {Test level};
\end{tikzpicture}
\caption{The first test above the octic slope is the quartic of Swan five. The middle term multiplies the higher-test reading. The scale is schematic.}
\end{figure}

\subsection{Guide to the proof}
We call the next five sections Arithmetic, Split, Higher, Mixed and Signs.
A reference such as Arithmetic \S4 means the fourth subsection of that
part. We retain the equation tags of the companion notes.
Arithmetic uses the Fourier transform from infinity to infinity.
Split realizes the same label by compact induction.
Higher compares the reverse integrals and computes the exceptional
factor. Mixed recovers the level-one labels over $\mathbf Q_2$ by
simultaneously comparing weakly ramified extensions. Signs treats the
higher tests over this field up to sign. Sections~\ref{w44:sec:oddquartic}--\ref{w44:sec:products} give the additional arithmetic comparison, including a shift lemma for high twists. Theorem~\ref{w44:thm:final-local} completes the first proof. The alternative uses the global inputs of \cite{w44:H,w44:Ca} in Section~\ref{w44:sec:global}. Lemma~\ref{w44:lem:extract} isolates a common constituent and Section~\ref{w44:sec:identify} identifies it with the local construction. The short names Upper, SixSplit,
Smaller, Restriction and Induction refer to the earlier proofs in the
accompanying archive, indexed in its guide. For the local inputs
see \cite{w38:R} and \cite{w43:D,w44:E}. The Fourier and transfer arguments
use \cite{w38:Katz,w38:KLaumon,w42:L,w38:CI,w38:AV,w38:Deligne,w42:I}, and the numerical and induction
arguments use \cite{w43:Hen,w42:BHK,w38:DH,w38:JL} as specified below.

In Sections~\ref{w44:sec:simultaneous}--\ref{w44:sec:wild-monomial}
we ask a further question about the matched representation. We first construct a single subspace on which
individual matrices realize the prescribed Weil actions for
the centered octics over $\mathbf Q_2$. Theorem~\ref{w44:twists}
shows how unramified twisting can change the answer without
affecting the comparison of local factors. In the tame case
we give a finite criterion and construct the matched model
in Corollary~\ref{w44:tame-carrier}. Section~\ref{w44:sec:wild-monomial}
returns to wild parameters. For centered parameters with finite
$p$-group image in residue characteristic $p$, the construction
works in every rank in which such a parameter occurs.

\section{Arithmetic. Fourier transformation in equal characteristic}\label{w44:partArithmetic}
We work over $F=\mathbf F_2((t))$ with geometric reciprocity and the additive sign $\psi(z)=(-1)^{[t^0]z}$. In this calculation, we take $u$ to be a uniformizer on the transformed side \emph{at infinity}. For a Weil representation $D$ we write $\delta_D$ for the phase of its determinant at the indicated uniformizer and $W(D)$ for the phase of its central epsilon factor. We first work with unitary inputs. Positive real twists have no effect on any phase below. We write $XY$ for $X\otimes Y$.

\subsection{Fourier identities above one}

Let $X$ be irreducible of rank $n$ and Swan $j>n$. Put
\begin{equation*}
 V=\mathcal F^{(\infty,\infty)}X,\qquad r=j-n,\qquad
 H_X=(\det V)^{-1}|_{1+u\mathbf F_2[[u]]}.
\end{equation*}
The local transform is taken with kernel $\mathcal L_\psi(xv)$ in the coordinates $t=1/x,\ u=1/v$, with the nontrivial binary residue character in the kernel. It preserves the Swan, sends $X$ to an irreducible of rank $r$, and is involutive up to a Tate twist. In particular it preserves the unramified twist action. We claim
\begin{equation*}
 \boxed{\delta_V=(-1)^r W(X)/\delta_X,\qquad W(V)=(-1)^j W(X).} \tag{1}
\end{equation*}
For $Y$ irreducible of rank $m$ and Swan $w>m$, write $N=\mathcal F^{(\infty,\infty)}Y,\ s=w-m$. If the slopes of $X,Y$ differ, then
\begin{equation*}
 \boxed{W(XY)=\delta_Y^j\delta_X^w W(X)^{-s}W(Y)^{-r} W(VN).} \tag{2}
\end{equation*}
All the pairs used in (2) have different slopes in each slot, so that no Euler factor remains.

\emph{Proof.} Use \href{https://www.numdam.org/article/AIF_1986__36_4_69_0.pdf}{Katz's canonical extension}~\cite{w38:Katz}, \href{https://web.math.princeton.edu/~nmk/old/travlaumon.pdf#page=12}{Laumon's stationary phase in Katz, Theorems 2, 3 and 8, Remark 9, Proposition 12, Theorem 17 and formula (15)}~\cite{w38:KLaumon}, and \href{https://www.laurentlafforgue.org/math/fulltext.pdf#page=155}{the local constants and product formula in Lafforgue, VI.6--8}~\cite{w42:L}. Only these geometric and local facts enter. For the sheaf construction one can first shift each irreducible to finite image. A power of Frobenius centralizes the finite inertia image and acts by a scalar. Constant twists pass through Fourier transformation by the projection formula. We use the Fourier shift $[1]$, discarding positive absolute values.

Use $dx/x$ and $dv/v$ in the two product formulas. At zero and infinity they give the chosen constant-coefficient signs since $-1=1$ in the residue field. Write $e$ for the phase of the factor with extension by zero. It is $W$ on a representation with no inertia invariants. In this normalization the unramified twist exponent for $e$ is the Swan, so for a tame representation $e$ depends only on the inertia class. Indeed after semisimplification the tame irreducibles with any fixed orbit of inertia characters differ just by unramified twist. An unramified space of dimension $d$ has $e=(-1)^d$. At a point with a nonzero stalk the product for the generic restrictions must be divided by the determinant of minus Frobenius on the stalk, interpreted in the Grothendieck group. This follows by the localization triangle.

Extend $X$ to the punctured line, tame at zero with germ $T$, then by zero at the origin. By reciprocity on $x$, $\delta_T=\delta_X$. The full Fourier transform $\widehat X$ is lisse on the affine line, of rank $j$, since linear twists leave the slopes at infinity unchanged. At infinity it has germ $V+T'$ where $T'=\mathcal F^{(0,\infty)}T$ is tame of rank $n$. In the coordinate $u$, $T'$ has the same tame inertia characters as $T$ in the coordinate $x$. Indeed after adjoining constants a Kummer character transforms to its inverse on $v$ by scaling $x$, and replacing $v$ by $1/u$ inverts it again. A trivial inertia constituent contributes a trivial inertia character. In particular $e(T')=e(T)$. Theorem 17 with differential $dx$ at zero gives
\begin{equation*}
 \delta_{T'}=(-1)^n e(T)\delta_X,
\end{equation*}
since $dx$ scales the character for $dx/x$ by $x$.

Let $c$ be the phase of the determinant of Frobenius on $\widehat X(0)=R\Gamma_c(\mathbf G_m,X)[1]$. The product formula and reciprocity on $v$ give
\begin{equation*}
 (-1)^j c=W(X)e(T),\qquad c=\delta_V\delta_{T'}.
\end{equation*}
The first identity uses the shift by one, and the second uses lissity at all finite points. This proves the first part of (1). Apply it again to $V$ and use local Fourier involution to get the second part.

For $Y$ write $U,U',d$ in place of $T,T',c$. Fourier inversion and Fubini identify the compact complexes on the affine lines for $XY$ and $\widehat X\widehat Y$ up to a Tate twist. The two shifts cancel the shift $[-2]$ from the sum-zero diagonal, which here is the diagonal. The original product has phase $W(XY)e(TU)$. The transformed product at zero has phase $c^{-w}d^{-j}$, since $e$ of the unramified generic germ is $(-1)^{jw}$ and its actual stalk contributes the divisor $(-1)^{jw}c^w d^j$. At infinity the product is
\begin{equation*}
 W(VN)\, W(V)^m\delta_{U'}^j\,
              W(N)^n\delta_{T'}^w\, e(T'U').
\end{equation*}
For the two mixed terms use \href{https://publications.ias.edu/sites/default/files/Number43.pdf#page=22}{Deligne--Henniart, Theorem 4.6}~\cite{w38:DH} for a tame virtual difference of rank zero and trivial determinant, removing the remaining unramified determinant separately. All tame determinants are unramified over the binary field. Now $e(T'U')=e(TU)$ by the same inertia calculation. Substituting $\delta_{T'}/c=\delta_V^{-1}$, $\delta_{U'}/d=\delta_N^{-1}$ and (1) gives (2). The two sign exponents have sum $jm+wn+sj+rw=2jw$.

\subsection{The unit character from lower probes}

For an irreducible test $Y$ of slope at most one, let $m_d$ for a geometric digit $d$ be the dimension of the part whose slope becomes strictly less than one after twisting by $\mathcal L_\psi(d\cdot x)$. The nonzero digits are counted individually over the algebraic closure of the constant field. Use the \emph{ordinary} polynomial
\begin{equation*}
 f_Y(u)=\prod_{d\ne0}(1+du)^{m_d}.
\end{equation*}
When $Y$ has slope less than one this equals one. Then
\begin{equation*}
 \boxed{ W(XY)=W(X)^m\delta_Y^j H_X(f_Y).} \tag{3}
\end{equation*}
In particular (3) applies with any high representation in the first slot, including $Y$ from (2), to extract the determinant of its transform on units.

\emph{Proof.} Extend the lower test to the punctured line as before. Choose a globally tame sheaf $U$ with the same germ as $Y$ at zero, including Frobenius. This is possible since the tame fundamental group of the punctured line is the tame decomposition group there by the Kummer description. Extend both by zero and put $B=Y-U$. At infinity the prime determinant of $U$ is $\delta_Y$ by global reciprocity. The original product for $XB$ has phase $W(XY)/(W(X)^m\delta_Y^j)$ by tame twisting. On the other line $\widehat B$ has zero germ at infinity since the zero germs cancel and neither input has slopes above one. It has virtual generic rank zero. Its own product has phase one by Fourier inversion at the vanishing input stalk at zero.

At a finite geometric point $d$ the exponent by which the determinant of a lisse tensor factor contributes to the local product for $\widehat B$ is
\begin{equation*}
 h_d=m_d-m\,{\bf 1}_{d=0}.
\end{equation*}
Indeed for a generic rank-zero complex this exponent is the Swan minus the actual stalk rank. Translate the point to zero, twisting the inputs by the indicated linear character. By \href{https://web.math.princeton.edu/~nmk/old/travlaumon.pdf#page=14}{Katz, Theorem 10, Lemma 11, Proposition 12 and Theorem 13}~\cite{w38:KLaumon}, the difference between the generic germ and stalk in the Grothendieck group is the local transform from infinity to zero. It is zero on slopes at least one. On a piece of rank $b$ and Swan $a<b$ it has rank $b-a$ and Swan $a$, including the tame case. Its rank plus Swan is $b$. Subtract the corresponding contribution for $U$, which drops only at zero. This proves the formula. Moreover $\sum_d h_d=0$ geometrically by Grothendieck--Ogg--Shafarevich~\cite[Theorem~4.2]{w43:Michel2017}, since the compact complex of $\widehat B$ vanishes and its germ at infinity is zero.

Tensor now by the lisse $\widehat X$. The factors of $\widehat B$ raised to power $j$ cancel globally. At a nonzero closed point with orbit of length $f$ the remaining determinant, after using the sum-zero identity to incorporate the origin, is
\begin{equation*}
 \left(\frac{\operatorname{ph}\det(\mathrm{Fr}_d\mid\widehat X(d))}
                   {c^{\,f}}\right)^{m_d}.
\end{equation*}
Apply reciprocity for $\det\widehat X$ to the rational function $\prod_\sigma(v-d^\sigma)/v^f$, with $\sigma$ running over the distinct conjugates. It is the polynomial $\prod_\sigma(1+d^\sigma u)$ at infinity. The tame summand $T'$ has trivial determinant on principal units, so the ratio inside parentheses is $H_X(\prod_\sigma(1+d^\sigma u))$. This proves (3).

For explicit probes use the unramified induction $P_d$ of the prime-one line $\xi_d$ of break one over the unramified extension of degree $f$, with nonzero digit $d$ of degree $f$. On $1+t z$ its value is $(-1)^{\operatorname{Tr}(d\bar z)}$. This is the local germ of the linear Artin--Schreier sheaf by the residue pairing. It has value one on $t$. The orbit has length $f$ and $\delta_{P_d}=(-1)^{f-1}$. Thus
\begin{equation*}
 H_X\!\left(\prod_\sigma (1+d^\sigma u)\right)=
 \frac{ W(X P_d)}{(-1)^{j(f-1)} W(X)^f}.
 \tag{4}
\end{equation*}
The exponent $j(f-1)$ is essential for a quadratic or quartic probe at odd Swan.

\subsection{The rank-eight Swan-nine parameters}

Set $n=8,\ j=9$. Now $V$ is a line of break nine. Conversely every such line gives an irreducible $X$ by local Fourier inversion. Write
\begin{equation*}
 G_{10}=(1+u\mathbf F_2[[u]])/(1+u^{10}\mathbf F_2[[u]]),\qquad
 g_i=1+u^i,\qquad H=H_X.
\end{equation*}
The primitive characters $H$ satisfy $H(g_9)=-1$. Their values on $g_i$ for $5\le i\le9$ define a polynomial
\begin{equation*}
 A=1+a_1u+a_2u^2+a_3u^3+a_4u^4,\qquad
 H(g_i)=(-1)^{a_{9-i}},\qquad a_0=1 .
\end{equation*}
Equivalently $V(1+z)=\psi(u^{-9}Az)$ on $z\in u^5\mathbf F_2[[u]]$, using the constant-coefficient sign in $u$. This follows since this part of the unit group is additive modulo $u^{10}$.

The prime and standard phase relation and the central character on units are
\begin{equation*}
 \boxed{W(X)^8=\delta_X^9 H(A)^{-1},\qquad
            (\det X)(1+t)=(-1)^{a_1}.} \tag{5}
\end{equation*}
In fact the normalized Tate sum for $V$ is
\begin{equation*}
 W(V)=\frac{\delta_V^9}{32}
 \sum_{P,Q} H(P(1+u^5 Q))\,\psi(u^{-9}P(1+u^5 Q)),
\end{equation*}
where $P(0)=1$ and $P,Q$ range over binary polynomials of degree at most four. The sum over $Q$ is zero unless $P=A$, when it gives $32$. Hence $W(V)=\delta_V^9 H(A)$, giving the first identity by (1). For the second apply (3) to $V$ and the binary prime-one break-one line $\xi_1$ on the transformed field. The ratio $W(V\xi_1)/W(V)$ equals $(\det X)(1+t)^{-1}$ by involution. In the Tate sum the stationary polynomial stays $A$ and the extra factor is $\xi_1(A)^{-1}=(-1)^{a_1}$. The determinant is trivial on $1+t^2\mathbf F_2[[t]]$ by integrality of its break and the bound $9/8$.

The generators $g_1,g_3,g_5,g_7,g_9$ have orders $16,4,2,2,2$. Successive squares give each degree one through nine exactly once, proving the direct product decomposition. There are $256$ primitive characters and thus $256$ unramified families. For $\delta_X=1$ there are eight choices of the phase in (5), each realized by prescribing $\delta_V=-W(X)$, by (1) and the Tate sum. This gives $2,048$ centered classes. The unramified stabilizer is trivial since the local transform is a line. The slope $9/8$ cannot be lowered by any character twist, since breaks of characters are integral.

Four regular probes in (4) determine $H$. Their polynomials are
\begin{equation*}
 p_1=1+u,\quad p_2=1+u+u^2,\quad
 p_3=1+u+u^3,\quad p_3'=1+u^2+u^3.
\end{equation*}
They are irreducible over the binary field by excluding linear roots for degrees two and three. In $G_{10}$ one has
\begin{equation*}
 p_2 g_1=g_3,\qquad
 p_3 g_1g_2g_3g_5g_8g_9=1,\qquad
 p_3p_3'g_1=g_7.
\end{equation*}
This determines the four free generators in order because $g_{2i}=g_i^2$ and the last generator has prescribed sign. The standard phase picks the lift once the prime determinant is fixed.

\subsection{All higher tests through rank four}

Fix $m\le4,\ w>m$ and put $H_Y=(\det N)^{-1}$ on principal units, with $N,s$ as in \S1. Then
\begin{equation*}
 \boxed{
 W(XY)=\delta_X^w W(Y)^8 H_Y(A)
 \begin{cases}
 H_X(g_4)H_Y(g_4), &(m,w)=(4,5),\\
 1, &\text{otherwise}.
 \end{cases}} \tag{6}
\end{equation*}
The unit character $H_Y$ is completely determined by the standard root and the two lower probes $p_1,p_2$ from (4) applied to $Y$, together with its known value on $g_5$. Indeed $N$ has slope $w/s=1+m/s\le5$, with equality only when $(m,w)=(4,5)$. By the integral break bound $H_Y$ factors through units modulo $u^6$. Its value on $g_5$ is $-1$ in the exceptional case because $N$ is then a line of break five, and $+1$ otherwise. The other generators modulo $u^6$ are $g_1,g_3$. One may therefore recover $H_Y$ using the lower pair correspondence, without querying any additional rank-eight factors.

For the proof, outside the exception $w/s\le4<9/2$. Strict twisting by the line $V$ gives
\begin{equation*}
 W(VN)=W(V)^s(\det N)(u^9/A)
       =W(V)^s\delta_N^9 H_Y(A)
\end{equation*}
on taking phases. Indeed \href{https://publications.ias.edu/sites/default/files/Number43.pdf#page=22}{Deligne--Henniart, Theorem 4.6}~\cite{w38:DH} gives trivial correction for the virtual difference $N-\det N-(s-1)\mathbf 1$ of rank zero and trivial determinant. The line $\det N$ is trivial on $1+u^5\mathbf F_2[[u]]$, so the Tate sum for $V\det N$ retains the stationary polynomial $A$. Substitution in (2) and (1) cancels both signs and gives the stated answer.

For $(m,w)=(4,5)$ the second transform $N$ is a line of break five. On $1+u^5Q$ it contributes the sign $(-1)^{Q(0)}$. The stationary polynomial in the Tate sum for $VN$ is therefore $A'=A+u^4$. As before there is no residual additive phase on $A'$. Dividing by the preceding strict expression gives the correction
\begin{equation*}
 H_X(1+u^4/A)\,H_Y(1+u^4/A).
\end{equation*}
To reduce this, put $R=(1+u^4/A)/(1+u^4)$. It belongs to $1+u^5\mathbf F_2[[u]]$, where
\begin{equation*}
 [u^9]\big(A(R-1)\big)=[u^5]\big((1-A)/(1+u^4)\big)=a_1,\qquad
 [u^5]\big(R-1\big)=a_1 .
\end{equation*}
The notation in the middle means the coefficient of the entire quotient. Thus $H_X(R)=H_Y(R)=(-1)^{a_1}$ and they cancel. This proves (6).

For every irreducible test of rank at most four the two original slopes are distinct. The pair Swan is $9m$ at or below level one and $8w$ above it. The tensor and dual have no inertia invariants. The phase, Swan and unramified twist law therefore recover the full epsilon and gamma functions. In applying these formulas to nonunitary twists the determinant \emph{phases} in the displayed identities are replaced in the full epsilon functions by the ordinary unramified multipliers with the stated Swan exponents.

\subsection{Transfer when the absolute ramification index is at least two}

We now let $F$ have characteristic zero, residue field of order two and $v_F(2)\ge2$. Write $F_0=\mathbf F_2((t_0))$. Match triples to length two via the primes, and match additive characters on $\mathfrak p^{-1}/\mathfrak p$. This means choosing $\psi(1/t)=1$ in addition to the residue sign, possible since $2/t\in\mathfrak p$. An arbitrary nontrivial additive character is then recovered by the determinant law. By \href{https://arxiv.org/pdf/1504.02546#page=4}{\v{C}esnavi\v{c}ius--Imai, \S2, in particular Proposition 2.11}~\cite{w38:CI}, $X$ corresponds at length two to $X_0$ with the same rank and Swan. Transport its label $H$ from $X_0$. The prime value and unit determinant in (5) agree by reciprocity for the triples, and all pairs below level two transfer directly, with the original test and tensor product inside that category. This applies also to every lower probe in (4). In particular, for $1<y<2$ use (6) with $H_Y$ read by lower pairs. Neither $V$ nor $N$ is assumed to transfer.

For any $A$ as in \S3 put $k=\deg A$. Let $L_A$ be the sum of the unramified digit inductions in (4) attached to the irreducible factors of $A$, repeated according to multiplicity and shifted to have prime determinant one. The empty sum is allowed. These have the same normalization as \hyperref[w44:partHigher]{Higher}. In particular $\det L_A$ has value $(-1)^{a_1}$ on $1+t$, by the determinant formula for induction and the trace of the sum of the digits. Fix $\delta_X=1$ for unitary $X$, and form
\begin{equation*}
 D=X-L_A-(8-k)\mathbf 1.
\end{equation*}
This virtual class has rank zero, determinant one, and slopes strictly below two. Its length-two correspondent $D_0$ has
\begin{equation*}
 W(D_0Y_0)=1
 \quad\text{for every irreducible }Y_0\text{ of slope at least two, in every rank}. \tag{7}
\end{equation*}
Indeed (2) holds without a test-rank restriction. The transformed test now has slope at most two, so the strict part of the proof of (6) applies unchanged. Formula (3) applied to the high test and each prime-normalized probe gives $W(L_{A,0}Y_0)/W(Y_0)^k=H_{Y_0}(A)$, proving (7).

\subsubsection{Precision in an arbitrary extension}

We give the details of the length-two version of the restriction lemma. For $E/F$ finite separable with ramification index $e$, write $\Psi_{E/F}$ for the change of upper index on restriction. In $E_0=k_E((s_0))$ send $t_0$ to the series matching the expansion of $t$ in a prime $s$ of $E$ through degree $3e-1$, and choose a separable tail, for example the single term $s_0^{4e+1}$. This gives ramification index $e$. Since $v_E(2)\ge2e$, the length-$2e$ triples of $E,E_0$ match. We claim that restriction of every finite quotient killing $G_F^2$ agrees on these triples and that
\begin{equation*}
 \Psi_{E/F}(2)=\Psi_{E_0/F_0}(2). \tag{8}
\end{equation*}
Here $G_F^x$ denotes the upper ramification group. For a finite Galois quotient field $M/F$ killing $G_F^2$, put $T=ME$, $d=e(M/F)$, $h=e(T/E)$, $a=e(T/M)$, $D'=eh=ad$. The two allowed Galois comparisons are $M/F$ at length two and $T/E$ at length $2e$, since $\Psi_{E/F}(2)\le2e$. We use the same close-fields inputs as in the restriction lemma, including \href{https://arxiv.org/pdf/2401.08306}{Aubert--Varma, Remark 2.2.1(ii)}~\cite{w38:AV}. The triples upstairs have lengths $2d,2D'$ and action equivariance to lengths $b_M=\Psi_{M/F}(2), b_T=\Psi_{T/E}(2e)$. The derivative calculation there integrates on $[0,2]$ instead of $[0,1]$ and gives $b_T\ge a b_M$, since $G_E^{ex}\subset G_F^x$ throughout. Explicitly,
\begin{equation*}
 \frac{b_T}{eh}
  =\int_0^2 \frac{dx}{|\operatorname{im}(G_E^{ex}\to\operatorname{Gal}(T/E))|}
  \ge\int_0^2\frac{dx}{|\operatorname{im}(G_F^x\to\operatorname{Gal}(M/F))|}
  =\frac{b_M}{d}.
\end{equation*}
An automorphism of $T$ fixing $E$ is detected by its action on $M$, which proves the inequality of the integrands.

Let $\pi$ be a uniformizer of $M$ with matched Eisenstein equations $f,f_0$ over the unramified parts. The unramified case is immediate on residues. Transport $\pi$ to $\beta$ modulo exponent $2D'+a$ in $T_0$ using the $a$th tensor power of the prime module. The equation divided by the $D'$-th power of a prime $\gamma$ of $T$ transports modulo exponent $2D'$. Indeed $\pi/\gamma^a$ is a unit. The matched Eisenstein equations of $\gamma$ over the unramified parts of $E$ give matching $s/\gamma^h$ at this precision. For $h=1$ use $s$ itself. Consequently $t/\gamma^{D'}$ matches at this precision by the chosen expansion through degree $3e-1$. The coefficients of $(f-X^d)/t$ agree modulo exponent two in the unramified bases. Multiplying back gives valuation at least $3D'$ for $f_0(\beta)$.

Write $\mathfrak d$ for the different exponent of $M_0$ over its unramified base and $\ell$ for the last lower inertia index. Then $b_M=3d-1-\mathfrak d>\ell$ by the last affine segment. A nearest root of $f_0$ has contact with $\beta$ at least $3D'-a\mathfrak d=a(1+b_M)$, since the other contact valuations sum to at most $a\mathfrak d$. This exceeds the largest contact $a(1+\ell)$ between distinct roots. The unique nearest root lies in $T_0$ and embeds $M_0$.

For $\sigma\in\operatorname{Gal}(T/E)$ put $\tau=\sigma|_M$ and denote corresponding automorphisms by subscripts zero. The residue actions agree on $k_M$. The action of $\sigma_0$ on the embedded prime agrees with transported $\sigma\pi$ modulo exponent $\min(a+b_T,a(1+b_M))$ by equivariance for $T/E$ and the nearest-root bound. Expanding $\tau\pi$ through degree $b_M\le2d$ in $\pi$, the length-$b_M$ equivariance for $M/F$ gives the same coefficients for the image of the prime under $\tau_0$. Substitution of the embedded prime gives agreement modulo exponent $a(1+b_M)$, which equals the preceding minimum. Both images are roots of the same residue conjugate of $f_0$ and so agree exactly by root separation. This identifies the restrictions. For $0<x<2$ the inertia index $[I_F:I_E G_F^x]$ is detected on a finite quotient killing $G_F^2$, since the subgroup is open in inertia and contains $G_F^2$. It is preserved by the preceding restriction comparison and preservation of upper numbering, using the comparison also in the opposite direction. Integrating these indices gives (8).

\subsubsection{Descent of the normalized identity}

Let $Y$ have slope $y\ge2$. It suffices to take a finite-image twist, since the virtual product has Swan zero. Apply the proof of induction retaining the last action with its actual slope $y$. This expresses $Y$ integrally in terms of $\operatorname{Ind}_{E/F}\eta$ where the inducing line has break $b\ge\Psi_{E/F}(y)\ge\Psi_{E/F}(2)$. Indeed the inducing subgroup contains the final ramification group and each line retains a nontrivial weight there. Induction in dimension zero reduces the assertion to $W_E(D|_E\otimes\eta)=1$. The additive character can be chosen freely because the virtual determinant is trivial.

Use the length-$2e$ comparison just proved. If $b<2e$, transfer the line and the product directly. For $b\ge2e$, match the line on $U^{b-2e+1}/U^{b+1}$ and apply the normalized twist theorem of the illustrated manuscript, Theorem 1.1, at length $2e$. Both cases give
\begin{equation*}
 W_E(D|_E\otimes\eta)
  =W_{F_0}\big(D_0\otimes\operatorname{Ind}_{E_0/F_0}\eta_0\big).
\end{equation*}
Every constituent of this induction has slope at least two. Otherwise its restriction would have slopes strictly below $\Psi_{E_0/F_0}(2)\le b$ by (8), contrary to Frobenius reciprocity. Thus (7) proves the assertion. In particular, for $y\ge2$ the high-test formula on $F$ is
\begin{equation*}
 \frac{W(XY)}{W(Y)^8}
   =\delta_X^w\frac{W(L_AY)}{W(Y)^k},
\end{equation*}
where the unramified factor has been restored. This includes equality at two, even though length two alone cannot transfer a test of that slope.

This proof does not cover $v_F(2)=1$. The original representation of slope $9/8$ is outside the length-one comparison.

\section{Split. The minimal type and its lower tests}\label{w44:partSplit}
We work over a nonarchimedean local field $F$ with residue field $\mathbf F_2$, in either characteristic. We use a prime $t$ and a nontrivial additive character $\psi$ of conductor ideal $(t)$. Its restriction to the valuation ring reads the residue sign. First take unitary data. Write $W$ for the phase at the center and $\omega$ for the central character. A prime value $\delta$ below means $\omega_\Pi(t)$. Unramified shifts recover the general factors from the conductor and the unitary calculation.

The local inputs are \href{https://www.kurims.kyoto-u.ac.jp/~fueda/papers/GLn_Red.pdf#page=36}{Ueda, pp. 36--42}~\cite{w38:R}, \href{https://www.kurims.kyoto-u.ac.jp/~fueda/papers/GLn_Red.pdf#page=87}{Local input 16.1, pp. 87--88} and \href{https://www.kurims.kyoto-u.ac.jp/~fueda/papers/GLn_Red.pdf#page=125}{Proposition 18.18(i)--(ii), Steps 4--5 of the proof and the occurrence argument of Proposition 18.19}. The accompanying Split note records the checksum of the version used. In particular we use the opening and closing of the support in the local coefficient integral, including for polynomial powers. We use neither the rank-eight correspondence nor a transfer of the level $9/8$ parameter to another characteristic.

\subsection{Statement and convention for the digits}

Put
\begin{equation*}
 G=(1+T\mathbf F_2[T])\bmod T^{10},\qquad g_j=1+T^j.
\end{equation*}
Call a character $H$ of $G$ primitive when $H(g_9)=-1$. Write
\begin{equation*}
 H(g_{9-i})=(-1)^{a_i}\quad(0\le i\le4),\qquad
 A_H=\sum_{i=0}^4 a_i T^i.
\end{equation*}
In particular $a_0=1$. We construct a rank-eight supercuspidal $\Pi$ of Swan nine for every such $H$, every prime value $\delta$ and each of the eight roots
\begin{equation*}
 \boxed{\quad W(\Pi)^8=\delta^9\omega_\Pi(-1)H(A_H)^{-1}.\quad} \tag{S1}
\end{equation*}
Its center is trivial on $1+t^2\mathcal O_F$ and satisfies $\omega_\Pi(1+t)=(-1)^{a_1}$. Thus $\omega_\Pi(-1)$ is $(-1)^{a_1}$ when $v_F(2)=1$ and is one otherwise, with $v_F(0)=+\infty$.

For a supercuspidal $Y$ of rank $m\le4$ and slope at most one take its \emph{ordinary} residue digit polynomial $f_Y(T)$. At slope one with digits $d$ of multiplicities $m_d$ it is $\prod_d(1+dT)^{m_d}$. Below one put $f_Y=1$, including tame tests and unramified characters. Then
\begin{equation*}
 \boxed{\quad W(\Pi\times Y)=W(\Pi)^m\omega_Y(t)^9 H(f_Y),\qquad
          \operatorname{Sw}(\Pi\times Y)=9m.\quad} \tag{S2}
\end{equation*}
The equality of these polynomials on the lower arithmetic and split sides is the smaller-rank result of Smaller \S\S2--5. The test bound here is by slope. It includes all rank-four tests of Swan four, even with nontrivial residual wild data. Tests above one need a further argument.

\subsection{The minimal type and its center}

Choose integral $b_i$, with $b_0=-1$, and let
\begin{equation*}
 \begin{gathered} R(X)=X^8-tP(X),\qquad P(X)=\sum_{i=0}^7 b_i X^i,\\
 R(x)=0,\quad K=F[x],\quad \beta=(tx)^{-1}.\end{gathered}
\end{equation*}
We may take $b_7=1$ to ensure separability in characteristic two. This Eisenstein equation gives $v_K(x)=1$ for the normalized valuation of $K$. Since $v_K(\beta)=-9$ is prime to eight and $k_K=k_F$, the coefficient is minimal of degree eight. Let $\mathfrak P$ be the radical of the complete ideal chain. By R, Local input 16.1, its extended maximal simple type is a character $\Lambda$ of $K^\times(1+\mathfrak P^5)$, with
\begin{equation*}
 \Lambda(1+V)=\psi(\operatorname{tr}\beta V)\qquad(V\in\mathfrak P^5).
\end{equation*}
Indeed the strict and weak exponents coincide at five for level nine in chain units, the centralizer has multiplicity one and the finite factor is trivial. The field character must agree on $U_K^5=1+\mathfrak p_K^5$. Conversely each such field character gives an extension, since multiplication by $K^\times$ preserves the chain up to translation and commutes with $\beta$. Compact induction gives $\Pi$ and restriction to $F^\times$ gives its center.

We have $N_{K/F}\beta=t^{-9}$ and $\operatorname{tr}\beta=b_1/t$ by the constant and linear terms of $R$. The trace of any integral field element reduces to eight times its residue, hence zero. Consequently $\Lambda$ kills $U_K^9$, because $\beta V$ is integral there. In particular $\omega_\Pi$ kills $1+t^2\mathcal O_F$. At $1+t$ the strict exponent is $\operatorname{tr}(x^{-1})=b_1$, so $\omega_\Pi(1+t)=(-1)^{\bar b_1}$. The sign at $-1$ now follows from $-1=1-2$.

The ordinary root is
\begin{equation*}
             W(\Pi)=\psi(b_1/t)\Lambda(\beta)^{-1}. \tag{S3}
\end{equation*}
For this calculation use the inverse strict character on $1+\mathfrak P^5$ as a Godement--Jacquet test function~\cite[Ch.~I]{w39:GJ}. Trace duality for the complete chain gives Fourier support $\beta+\mathfrak P^{-4}=\beta(1+\mathfrak P^5)$. The inverse matrix coefficient on that coset cancels the variable trace, leaving the constant in (S3) up to a positive factor, fixed by unitarity. The exponent of an unramified twist is nine, equivalently $v_F(N\beta)=-9$. We do not replace $\psi(b_1/t)$ by a residue sign in mixed characteristic.

\subsection{The local coefficient through level one}

Apply R (7.9), (7.12) and (7.13) with $Y$ in the first slot and $\Pi^\vee$ in the second. Thus the second companion is $D=-\beta$ on $K$, with field character $\Lambda^{-1}$. Let $E$ be the cyclic companion in the first slot with monic polynomial $P_E$, including multiplicities. At cut one it has shift at least $-1$ in the powers norm with weights $-i$. Then
\begin{equation*}
                  f_Y(T)=\overline{\det(1+T tE)}.
\end{equation*}
Below level one the graded relation at one is nilpotent. For a level-one test it is the characteristic relation of the leading digit on all copies. Negation leaves the residue digits unchanged.

We detail the intermediate vector at cut one because this avoids requiring a lower pole estimate at the endpoint. For nonscalar data use the projected vector of R with strict character $\psi(\operatorname{tr}EV)$ on increments of shift $>1/2$, normalized to Whittaker evaluation one. For repeated parameters take the cyclic polynomial power, using the initial occurrence and projections cited above. The depth-zero case starts with the null repeated relation. If $Y$ has scalar leading digit, twist it down by the prime-one break-one line $\xi$ with $\xi(1+tz)=(-1)^{\bar z}$. In the ranks considered the lower residual exists by the digit description in Smaller, or by cancellation on the top stratum. At cut one take the residual vector and shift its companion by $t^{-1}I$. For increments of shift $>1/2$, all terms of the determinant of order at least two have valuation $>1$ by summing shifts around the permutation cycles. Thus the twist gives exactly the extra trace at $t^{-1}I$. Replacing the residual powers basis by powers of the shifted companion is upper unitriangular and preserves the weighted norm at cut one by the binomial expansion and its inverse. It preserves the Whittaker character and gives the required vector. This includes a character test by taking the one-dimensional null relation before twisting.

The meeting is at $9/8$, where the graded relations are $X^m$ and a polynomial with nonzero constant term. They are coprime. The conductor calculation R (7.6) gives pair Swan $9m$ and the Euler factors and their duals are one. The graph comparison is particularly simple. Both terminal powers norms have shifts in $\frac18\mathbf Z$. There is no rectangular degree $9/16$, so every weak increment in the reverse integral is strict. For the graph $L'$ of R (7.13), an upper rectangle $v$ gives factors
\begin{equation*}
 \psi(-\operatorname{tr}((L'E-DL')v)),\qquad
 \psi(\operatorname{tr}EvL'),\qquad
 \psi(-\operatorname{tr}DL'v).
\end{equation*}
They cancel by cyclicity. Indeed $L'$ has nonnegative shift and all products of two strict increments have shift $>9/8$, so the reverse inverse has the displayed linear reading. The remaining volume and modulus terms are positive.

The first translation $P_D(E)$ is $t^{-9}U$ with
\begin{equation*}
 U=\det\nolimits_{K/F}(1+t E x)
   =1-t\sum_{i=0}^7 b_i(-tE)^{8-i}. \tag{S4}
\end{equation*}
Here the determinant uses the $K$ factor only, giving a polynomial in $E$. The identity follows by reversing $R$. To evaluate $U^{-1}$, propagate it back only to cut one. At a cut $c$ between $1$ and $9/8$, its nonconstant terms have shifts at least $1-(8-i)(c-1)$. These are positive except possibly $i=0$ at $c=9/8$, where the term is nilpotent on grades. Thus $U$ is a norm unit all the way and commutes with $E$, so it preserves each strict projector. At cut one the increment has shift at least one and its inverse is read by the strict trace. This proves that the first translation contributes
\begin{equation*}
 \omega_Y(t)^9\,
 \psi\left(\sum_{i=0}^7 b_i(-1)^{8-i}\operatorname{tr}((tE)^{9-i})\right).
 \tag{S5}
\end{equation*}
All traces here are integral. There is no use of a simple character on a unit outside its strict domain.

The second translation is $P_E(-\beta)=(-\beta)^m\det(1+x tE)$. Inverting the reverse integral contributes $\Lambda(P_E(-\beta))^{-1}$. The monic frame quotient is $\psi(m\operatorname{tr}\beta+8\operatorname{tr} E)$, of which the second summand is invisible since $v_F(\operatorname{tr} E)\ge-1$. The central sign from (7.9) cancels the factor $\Lambda(-1)^{-m}$ from $(-\beta)^m$. Combining with (S3) and (S5) proves (S2) with
\begin{equation*}
 H(f)=\Lambda(\widetilde f(x))^{-1}
     (-1)^{\sum_{i=0}^7 \bar b_i p_{9-i}(f)},\qquad
 \frac{-Tf'}{f}=\sum_{j=1}^9 p_j(f)T^j\bmod T^{10}. \tag{S6}
\end{equation*}
Indeed logarithmic differentiation gives $p_j(f_Y)=\overline{\operatorname{tr}((tE)^j)}$, also for repeated roots. The lift $\widetilde f$ has constant term one. A change of a positive coefficient by $t$ costs at least nine in $K$-valuation, hence does not change the field value. This also proves multiplicativity of the field evaluation. The logarithmic derivative is additive under multiplication, proving the character assertion.

\subsection{The high digits and the standard power}

For $5\le j\le9$ the strict trace on $1+x^j$ has residue
\begin{equation*}
 \overline{t^{-1}\operatorname{tr}(x^{j-1})}=(j-1)\bar b_{9-j}.
\end{equation*}
This is the integral Newton identity for $R$, since the other products of coefficients and positive power sums are divisible by $t^2$. In (S6) only $p_j(g_j)=j\bmod2$ can contribute through degree nine. Therefore $H(g_j)=(-1)^{\bar b_{9-j}}$, proving primitivity and giving $A_H=\bar P\bmod T^5$.

By (S3) and $x^8=tP(x)$,
\begin{equation*}
 W(\Pi)^8=\delta^9\Lambda(P(x)).
\end{equation*}
Here $\psi(8b_1/t)=1$. The constant $b_0=-1$ contributes $\omega_\Pi(-1)$. To evaluate the unit put $G=\bar P/A_H-1\bmod T^{10}$, of order at least five. The ratio of $\Lambda(P(x)/b_0)$ to $\Lambda(\widetilde A_H(x))$ is the strict sign of exponent
\begin{equation*}
 \begin{aligned}
 \sum_{j=5}^9 (j-1)[T^j]G\cdot\bar b_{9-j}
 &=[T^9]\big(G T A_H'\big)\\
 &=[T^9]\left(\bar P\,\frac{-T A_H'}{A_H}\right)
   =\sum_{i=0}^7 \bar b_i p_{9-i}(A_H).
 \end{aligned}
\end{equation*}
The first equality uses $j-1\equiv9-j\bmod2$, the second uses $\deg A_H\le4$. This is precisely the extra sign in (S6), giving (S1). Choosing the constant $-1$ at the start is useful in mixed characteristic. It fixes the norm sign in (S4) and keeps the central correction visible in (S1).

\subsection{Construction, separation and counts}

Given $H$ primitive take the lifts $b_i$ of $a_i$ for $1\le i\le4$, take $b_5=b_6=0$, $b_7=1$ and $b_0=-1$. Solve (S6) for the field character on $U_K^1$. The map $f\mapsto\widetilde f(x)\bmod U_K^9$ is surjective with kernel $\{1,g_9\}$, by the successive prime digits and the lift independence just proved. The prescription is trivial on this kernel since $H(g_9)=-1$ and $\bar b_0=1$. Its restriction at $5\le j\le9$ is exactly the strict trace by the preceding calculation. The corresponding unit generators suffice by increasing degree and the trace is trivial on $U_K^9$. Thus the field character exists. Choose $\Lambda(x)$ subject to $\Lambda(x)^8=\delta\Lambda(P(x))$. By (S3) the eight choices give distinct standard phases and exhaust (S1). All correspond to genuine inducing types by \S2.

To see that the constructions are distinct, the ordinary test with $Y=1$ gives $W$, and four level-one probes give $H$ by (S2). Their digit polynomials are $g_1$ and
\begin{equation*}
 a=1+T+T^2,\qquad b=1+T+T^3,\qquad c=1+T^2+T^3.
\end{equation*}
Use the unramified orbits of the corresponding line digits, which are regular since the three polynomials are irreducible. We have
\begin{equation*}
 a g_1=g_3,\qquad bc g_1=g_7,\qquad
 b g_1^3 g_3 g_5=g_1^8 g_9 \pmod {T^{10}}.
\end{equation*}
The values on $g_1,g_3,g_5,g_7,g_9$ thus follow from those probes and primitivity. They generate $G$ with orders $16,4,2,2,2$, since their successive squares have initial terms in every degree from one to nine exactly once. Hence there are $256$ primitive characters. At fixed $\delta$ each has eight distinct standard roots. There are no nontrivial unramified self-twists, since one preserving the center and the standard root has prime value both an eighth and a ninth root of unity. Consequently the constructions give $256$ distinct unramified families and $2,048$ individual representations at prime value one.

For exhaustion one may apply \href{https://www.numdam.org/article/ASENS_1988_4_21_4_497_0.pdf#page=3}{Henniart, Theorems 1.2 and 1.3}~\cite{w43:Hen}. In the numerical sum the difference at $j=9$ and $j=8$ for $n=8$ has no terms with proper divisors, because $8$ and $9$ are coprime. Thus it counts $2^9-2^8=256$ families. The numerical bijection preserves the unramified stabilizer and conductor. On the arithmetic side irreducibility on inertia follows from trivial stabilizer by Clifford theory, with the same two coprime exponents. This identifies the count just used with the entire split count. No assertion that every Eisenstein polynomial has constant term $t$ is needed.

\section{Higher. Higher tests and the quartic correction}\label{w44:partHigher}
We prove the higher-test calculation for the octic in \hyperref[w44:partSplit]{Split} directly. The residue field has order two, with no restriction on the characteristic or absolute ramification index. We take $t,\psi$ as in that note. First impose prime value one on the octic and take unitary tests. The sign and phase conventions are those of SixSplit \S0. We use the local split results of \href{https://www.kurims.kyoto-u.ac.jp/~fueda/papers/GLn_Red.pdf}{Ueda}~\cite{w38:R}, (7.4), (7.6), (7.9), (7.12)--(7.13), Proposition 18.18(i)--(ii), Steps 4--5 of its proof and the initial occurrence argument in Proposition 18.19. These include the multiplicity and scalar conventions detailed in SixSplit \S0.

For any binary polynomial $A$ of degree at most four with constant one, define a product $L_A$ of centered level-one probes. Factor $A=\prod_d(1+dT)$ over the residue closure. For each Frobenius orbit take the induction of the corresponding digit line, shifted by an unramified twist to have determinant one \emph{at the prime}. Repeat according to multiplicity. Use the lower partner in each factor on the split side. Write $k=\deg A$ and interpret the empty product by multiplicativity. Define
\begin{equation*}
 J_Y(A)=\frac{W(L_A\times Y)}{W(Y)^k},\qquad
 J_Y(g_4)=J_Y(g_1)^4,\qquad g_i=1+T^i.
\end{equation*}
This uses only lower pair laws through $(4,4)$, and makes sense without a Fourier transform over the ground field. Over the equal-characteristic field \hyperref[w44:partArithmetic]{Arithmetic, (3)} gives $J_Y(A)=H_Y(A)$ for every irreducible $Y$ above level one.

Let $m\le4$, $w=\operatorname{Sw}(Y)>m$, $y=w/m$ and $h=y-1$. Then $h\ge1/4$. Our formula for the constructed $\Pi$ with label $H$ and $A=A_H$ is
\begin{equation*}
 \boxed{\frac{W(\Pi\times Y)}{W(Y)^8}
  =J_Y(A)\begin{cases}
     H(g_4)J_Y(g_4)&(m,w)=(4,5),\\
     1&\text{otherwise}.
    \end{cases}} \tag{H1}
\end{equation*}
The pair Swan is $8w$ by unequal levels. For a noncentered octic multiply the right side by its prime central value to the power $w$ in unitary normalization.

\subsection{Removing the strict last-column bound}

Here is the form of the disjoint integral needed in this calculation. The first row $B$ has rank $r$, field coefficient also denoted by $B$, level $s<y$, polynomial $F_B$ and principal field character $\theta_B$. It is either the octic or one regular probe orbit. For $Y^\vee$ use the field coefficient $D$ and its cyclic companion (denoted by the same letter in matrix expressions), polynomial $P_D$, constant $d_0$, and simultaneous principal field character $\theta_D$. For a scalar twist include its determinant character in $\theta_D$. Evaluate on the initial field module only after the polynomial action has been transported there. Retain the cyclic companion in the graph.

With the rank-$r$ product of trivial characters as null row, the formula is
\begin{equation*}
 \frac{W(B\times Y)}{W(Y)^r}=
 \omega_B(d_0)^{-1}
 \theta_B(P_D(B)/d_0)^{-1}
 \theta_D(F_B(D)D^{-r})\,
 \psi(m\operatorname{tr} B). \tag{H2}
\end{equation*}
To prove it repeat the two-integral comparison of Upper \S1, keeping the variation at the weak boundary. Let $\Delta$ be the first companion minus the nilpotent companion. Its last column has shift \emph{}strictly greater than $-y$\emph{}, since a coefficient of index $i$ has valuation at least $-is$ and hence shift at least $-y+i(y-s)$. At a weak increment $1+V$ of shift at least $y/2$ in its increment, eliminate from the last pivot as $u_+s_-$. The lower triangular factor is weak back to $s$ and strict there, by the entry bounds in Upper. Its Whittaker variation on changing the row is
\begin{equation*}
 \psi(\operatorname{tr}\Delta(s_--1))=\psi(\operatorname{tr}\Delta V).
\end{equation*}
Indeed the strictly upper part has zero pairing with the last column, and products of weak increments have shift at least $y$. This uses R (7.4) along the scalar interval, with the common upper Whittaker functional. The reference may include $s$ as an intermediate cut. In R (7.13) take $V=vL'$. The change cancels the graph variation $\psi(-\operatorname{tr}L'\Delta v)$ pointwise.

Put $C=F_B(D)D^{-r}$. This is one plus an operator of positive shift, and commutes with $D$. It can be passed across the weak factor $1+Z=(1+L'v)^{-1}$ on the terminal test vector. In fact $C^{-1}ZC-Z$ has shift strictly greater than $y/2$. The group quotient by $1+Z$ has the same increment up to terms of shift strictly greater than $y$. Its strict trace is zero because $\operatorname{tr}D(C^{-1}ZC-Z)=0$. Thus the commutator acts trivially. Both $F_B(D)$ and the null translation $D^r$ preserve the projections as norm translations, so $C$ acts on the chosen vector by its simultaneous principal field value. This follows from R, Step 4, and 18.18(ii) at the initial cut. For scalar twists it follows by the shifted polynomial coordinate and the determinant character, as in SixSplit \S0. The factor $D^{-r}$ need not act by a scalar. Its evaluation is common. Inverting the reverse value leaves $\theta_D(C)$ and the monic frame $\psi(m\operatorname{tr}B)$. The forward translation has its indicated scalar and unit parts by the same projection argument. The leading graded relations, moduli and volumes agree, and R (7.9) gives nonvanishing by the forward value. This proves (H2).

\subsection{A common polynomial reference}

Choose the probe coefficients $[d]/t$ with multiplicative lifts in the respective unramified fields. Their center on units is the trace digit of $d$ and their principal field character is the trace character there, by Smaller \S3. Put
\begin{equation*}
 A_*(T)=\prod_d(1-[d]T),\quad
 P(T)=-A_*(T)+T^7,\quad x^8=tP(x),\quad \beta=(tx)^{-1}.
\end{equation*}
This is one of the allowed choices in Split for the prescribed $H$. The term of degree seven ensures separability. The product of the probe centers agrees with the octic center by the coefficient of degree one and prime normalization. The sum of the probe traces equals $\operatorname{tr}\beta$ exactly, including in mixed characteristic. Thus the center and frame terms in (H2) cancel in the ratio with $J_Y(A)$. We take these exact lifts before reducing any signs.

Set
\begin{equation*}
 z=(tD)^{-1},\qquad
 R(T)=\det(1-zT)=1+\sum_{i=1}^m r_i T^i.
\end{equation*}
Then $v_F(r_i)\ge\lceil ih\rceil$ and the field value of $z$ has valuation $h$. On the reverse row the quotient of the two normalized translations is
\begin{equation*}
 \frac{-P(z)+z^8/t}{A_*(z)}
     =1+\frac{-z^7+z^8/t}{A_*(z)}. \tag{H3}
\end{equation*}
On the forward row the octic value is $\Lambda(R(1/x))^{-1}$, and the product of the probe values is
\begin{equation*}
 (-1)^{\sum_{i=1}^m\overline{r_i/t}\,p_{i+1}(A)},\qquad
 p_j(A)=\sum_d d^j.
 \tag{H4}
\end{equation*}
Indeed the probe argument on the field of $d$ is $R([d])$, and its increment lies at least at level one. In the octic field,
\begin{equation*}
 \overline{\operatorname{tr}x^{-j}}=p_j(A)\qquad (1\le j\le 5)
\end{equation*}
by logarithmic differentiation of $\det(1-T/x)=-P(T)+T^8/t$. Only integral coefficients through degree five enter.

Outside the exception we have $h\ge1/3$. The two increments in (H3) have valuations at least $7h,8h-1>1+h$, so the reverse correction is one. For every $1\le i\le m$, $\lceil ih\rceil-i/8>9/16$. For $i=4$ use $\lceil4h\rceil\ge2$. Thus the entire forward unit is strict. Its trace gives exactly (H4). This proves (H1) in these cases.

\subsection{The quartic of Swan five}

Here $z$ is a prime in a totally ramified quartic field. Write
\begin{equation*}
 z^4=tQ_*(z),\qquad Q=\overline{Q_*}=1+q_1T+q_2T^2+q_3T^3,\qquad q_0=1.
\end{equation*}
The minimal level is prime to the period. Thus the character on increments of shift $>5/8$ is the strict trace of $D$. In (H3) only $z^8/(t A_*(z))$ matters. Its strict exponent is the residue trace of
\begin{equation*}
 z^{-1} Q_*(z)^2/A_*(z).
\end{equation*}
Only the term of degree $-1$ contributes, with residue trace $q_1$ by the linear coefficient of the quartic. Integral terms have trace in the maximal ideal. This sign is precisely $J_Y(g_4)$. Indeed apply (H2) to the probe $1/t$ and take the fourth power. Its center, forward trace and frame disappear. The reverse unit $(1-z)^4$ agrees with $1+z^4$ up to terms of valuation $>5/4$, even over $\mathbf Q_2$. Its trace exponent is that of $z^{-1}Q_*(z)$, again $q_1$.

For the forward quotient $R(1/x)=1-tx^{-4}Q_*(x)$. Since $t=x^8/P(x)$, its image modulo $x^9$ is the evaluation of
\begin{equation*}
 f(T)=1+T^4Q(T)/\bar P(T)\pmod{T^{10}} .
\end{equation*}
We lift coefficients after the constant term. The first positive degree is four, so all discrepancies from reduction of those coefficients have grade at least twelve. We may use \hyperref[w44:partSplit]{Split, (S6)} since $\Lambda$ kills grade nine. Put $p(T)=-TA'/A$. The sign in passing from $\Lambda(R(1/x))^{-1}$ to $H(f)$ has exponent
\begin{equation*}
 \begin{aligned} [T^9]\left(\bar P\,\frac{-Tf'}{f}\right)
 &= [T^5]\left((TQ'+Qp)(1+T^4 Q/\bar P)\right)\\
 &=\sum_{i=1}^4 q_{4-i}p_{i+1}(A)+q_1+a_1 .\end{aligned}
\end{equation*}
For the middle expression only degrees through five are used, where $\bar P=A$ and the signs agree in characteristic two. The sum is exactly (H4), since $\overline{r_i/t}=q_{4-i}$. Finally $f/g_4\in U^5$ and the linear character on this group has exponent
\begin{equation*}
 [T^9]\big(\bar P(f/g_4-1)\big)
   =[T^5]\left((Q+\bar P)/(1+T^4)\right)=q_1+a_1.
\end{equation*}
Here both polynomials have zero degree-five coefficient. The two extra signs cancel. The forward quotient is $H(g_4)$, as required. This completes (H1) over every binary residue field.

\section{Mixed. Mixed characteristic and the common quotient}\label{w44:partMixed}
Let $F$ have characteristic zero, residue field $\mathbf F_2$ and fixed prime $t$. Put $F_0=\mathbf F_2((t_0))$. Use geometric reciprocity, an additive character of conductor ideal the maximal ideal, and the constant-term character on $F_0$. Let $X$ be irreducible of rank eight and Swan nine with $\det X(t)=1$. It then has finite image, since a power of Frobenius centralizes the inertia image so acts by a scalar of finite order. The determinant has integral break at most one.

For the unramified extension $T_n/F$ of degree $n$, write $\xi_a$ for the character trivial on $t$ and residue roots with
\begin{equation*}
 \xi_a(1+tz)=(-1)^{\operatorname{Tr}(a\bar z)},\qquad a\in\mathbf F_{2^n}.
\end{equation*}
We use $\operatorname{Tr}$ for residue trace to $\mathbf F_2$. Thus $\det X=\xi_c$ with $c\in\mathbf F_2$. Use the same conventions with subscript zero in equal characteristic. When $F=\mathbf Q_2$ take $t=2$.

\subsection{Statement}

There is a matching $X\leftrightarrow X_0$ of centered irreducibles of rank eight and Swan nine preserving determinant digits. Fix $f$ divisible by $1,2,3,4$, for example $12$. For all $n\mid f$, with $\epsilon=1$ for $\mathbf Q_2$ and $\epsilon=0$ otherwise, after a sign choice explained below, we have
\begin{equation*}
 W_F(X)=\mathrm i^{\epsilon c} W_{F_0}(X_0),\qquad
 \frac{W_{T_n}(X|_{T_n}\xi_a)}{W_{T_n}(X|_{T_n})}
 =
 (-1)^{\epsilon\operatorname{Tr}(ca)}
 \frac{W_{T_{n,0}}(X_0|_{T_{n,0}}\xi_{a,0})}
 {W_{T_{n,0}}(X_0|_{T_{n,0}})}. \tag{M1}
\end{equation*}
All additive characters upstairs are obtained by trace. With $H_{X_0}$ of \hyperref[w44:partArithmetic]{Arithmetic \S2} the corresponding ordinary digit reading is
\begin{equation*}
 H_X(g)=(-1)^{\epsilon c [u]g}H_{X_0}(g)
 \quad\text{on}\quad 1+u\mathbf F_2[[u]]\bmod u^{10}. \tag{M2}
\end{equation*}
The correction is a character of the first digit and preserves primitivity.

For $v_F(2)\ge2$ use \href{https://arxiv.org/pdf/1504.02546#page=3}{\v{C}esnavi\v{c}ius--Imai \S\S2.4--2.11}~\cite{w38:CI} at length two with $t_0$ sent to $t$. Write $\psi_F(t^{-1})=(-1)^b$, possible since $2/t\in\mathfrak p$. The additive character then corresponds on $\mathfrak p^{-1}/\mathfrak p$ to the constant-term character scaled by $1+bt_0$. The determinant change gives $(-1)^{bc}$. Over $T_n$ the sign for both numerator and denominator has exponent $nbc$. Restore equality of standard roots by a centered unramified twist of prime value $(-1)^{bc}$ on $X_0$ since nine is odd. The remainder concerns $\mathbf Q_2$.

\subsection{A weakly ramified auxiliary field}

Write $T=T_f$, $k=\mathbf F_q$, $q=2^f$, and $[a]$ for a multiplicative residue lift. Take
\begin{equation*}
 u^q-u=-1/2,\quad z=u^{-1},\quad K=T(u).
\end{equation*}
The equal characteristic model is $u_0^q-u_0=-1/t_0$, $z_0=u_0^{-1}$, $K_0=T_{f,0}(u_0)$. These variables are independent of the one in (M2). The polynomials for the primes $z,z_0$ are Eisenstein. Normalize $v_K(z)=1$. The roots of the equation in $u$ are
\begin{equation*}
 \sigma_a u=u+[a]+O(z^{q/2}),\qquad a\in k.
\end{equation*}
Indeed the constant error at $u+[a]$ has valuation at least $q/2$, since
\begin{equation*}
 q\,v_2\binom qi-q+i=q(f-v_2(i))-q+i\ge q/2\qquad(0<i<q).
\end{equation*}
The polynomial in the increment about $u$ is integral with simple residue roots, so Hensel's lemma applies. This also gives the addition law. Each nonidentity $\sigma_a$ has $v_K(\sigma_a z-z)=2$. The lift of residue Frobenius fixing $u$ acts by squaring $a$. Thus $K/F$ and $K_0/F_0$ have the same group $k^+\rtimes\operatorname{Gal}(k/\mathbf F_2)$ with sole positive jump one. In particular $\Psi_{K/F}(s)=1+q(s-1)$ for $s\ge1$. The triples of length $q$ match via $z\leftrightarrow z_0$ since $v_K(2)=q$. The actions correspond at length $L=q/2+1$ since $\sigma_a z=z/(1+[a]z)$ modulo exponent $q/2+2$. We need no equivariance at length $q$.

For each nonzero $d\in\mathbf F_{2^n}$, $n\mid f$, construct a quadratic field $P=P_{n,d}$ over $T_n$ inside $K$. Put
\begin{equation*}
 A_d=\sum_{i=0}^{f-1}([d]u)^{2^i},\qquad
 u_d^2-u_d=-[d]/2,\qquad \pi_d=1/u_d
\end{equation*}
using the root satisfying $v_K(u_d-A_d)\ge q/4$. Indeed the terms in $A_d^2-A_d$ telescope apart from the cross products, each of valuation at least $q-q/2-q/4=q/4$. The translated linear coefficient $2A_d-1$ is a unit. Hensel's lemma gives this unique root in the indicated neighborhood. The Frobenius power fixing $\mathbf F_{2^n}$ and $u$ fixes the root. Moreover
\begin{equation*}
 \sigma_a A_d-A_d\equiv\operatorname{Tr}(ad)\pmod{\mathfrak p_K}.
\end{equation*}
The mixed terms on raising to each $2^i$ power have positive valuation. The stabilizer is the kernel of this trace functional together with the indicated Frobenius powers. The same assertions hold with $u_{d,0}=A_{d,0}$ over $K_0$, so the subgroups defining $P,P_0$ match.

The prime $\pi_d$ has trace and norm $2/[d]$. The field $P/T_n$ has ramification index two and break one by the lower group calculation for $K$. Its quadratic character is $\xi_d$. Indeed the norms of $1+[b]\pi_d$ have unit digit $(b+b^2)/d$, forming a hyperplane with annihilator $d$. The norm of the prime accounts for the trivial value at $2$ since the character is trivial on residue roots. The same proof gives the equal-characteristic assertion. We shall need
\begin{equation*}
 \pi_d/z^{q/2}\quad\text{and}\quad\pi_{d,0}/z_0^{q/2}
   \quad\text{agree modulo exponent }3q/4. \tag{M3}
\end{equation*}
The unit polynomial $z^{q/2}A_d$ has matching coefficients, and multiplication by $z^{q/2}$ puts the Hensel error in that ideal. Invert the two units.

\subsection{Simultaneous descent on a common finite quotient}

Take a finite Galois extension $M/F$ containing $K$ through which all centered $X$ factor, with breaks at most $9/8$. This is possible by finiteness of these classes. Write $h=e(M/K)$ and choose a prime $\beta$ of $M$. Realize $M_0/K_0$ at length $q$ by a matched Eisenstein equation of $\beta$ over the maximal unramified part over $K$. This identifies the length-$qh$ triples on top, taking $\beta$ to $\beta_0$. The Galois property over $K_0$ and preservation of filtration there follow from \href{https://arxiv.org/pdf/1504.02546#page=3}{\v{C}esnavi\v{c}ius--Imai \S\S2.4--2.7}~\cite{w38:CI}. The last break over $K$ is $1+q/8<L$.

We recall an elementary precision observation. In a Galois extension of ramification index $h$, let a prime have minimal polynomial $P$ over the maximal unramified part and different exponent $\Delta$. Use the extension valuation. If $b$ lies strictly past the last upper break, the different formula gives
\begin{equation*}
 h(1+b)-\Delta=1+\Psi(b).
\end{equation*}
If $v(P(w))\ge h(1+b)$, choose the root nearest to $w$. The valuations of the differences of $w$ from the other roots sum to at most $\Delta$, since they are bounded by the contacts of those roots with the chosen root. Thus one root has contact with $w$ at least $1+\Psi(b)$, strictly larger than the contact between distinct roots. It is unique, hence belongs to the field containing $w$ and the coefficients. This works also for a conjugate of the equation and for nonintegral $b$.

For $g\in\operatorname{Gal}(M/F)$ take the matching automorphism on $K_0$ and extend it on the unramified part by the residue action of $g$. Denote the resulting automorphism by $\tau_0$. Transport $g\beta$ through the top triples. For the matched Eisenstein polynomial $P_0$, the transported element is a root of $\tau_0 P_0$ to precision $h(1+L)$. Every nonleading coefficient has positive valuation and its image under the base action matches through the length-$L$ prime module, i.e. modulo exponent $L+1$ over the base. To see the precision on top, divide the equation by $\beta^h$, use $g\beta/\beta$ and the coefficient units after removing $z$, and transport modulo exponent $hL$. The required $z/\beta^h$ agrees to that precision by the length-$qh$ extension of triples. Equivalently divide the matched Eisenstein equation for $\beta$ by $\beta^h$ and solve for $z/\beta^h$. Passing to unramified parts preserves these calculations by using multiplicative residue lifts.

The precision observation gives an automorphism $g_0$ of $M_0$ over $F_0$ inducing the specified action on the unramified part over $K_0$ and taking $\beta_0$ to the unique nearby root. The actions agree on triples at length
\begin{equation*}
 B=\Psi_{M/K}(L).
\end{equation*}
The congruence on a prime and the residue action suffice by expansion in that prime. Since this precision singles out the root, composition of lifts agrees with lifting composition. The map is injective since its kernel fixes $K$, acts trivially on residues and moves $\beta$ by valuation at least $1+B$, past the final lower break over $K$. Equality of extension degrees gives the full Galois group over $F_0$. In particular this construction resolves the extension cocycle. The correspondence preserves the residue action. Above one it preserves the upper filtration by restriction to $K$ and the same Herbrand change of index. On that subgroup it agrees with ordinary length-$L$ Deligne transfer, since the latter identifies the action on the prime at length $B$ by \href{https://mathweb.tifr.res.in/~sandeepv/tori_compatibility.pdf#page=8}{Aubert--Varma, Remark 2.2.1(ii)}~\cite{w38:AV}. Consequently the transported $X_0$ is irreducible of rank eight and break $9/8$.

\subsection{Compatibility with each quadratic comparison}

Fix $P=P_{n,d}$ from \S2, with correspondent $P_0$. We verify that \S3 restricted to the subgroup over $P$ agrees with length-two Deligne transfer for $\pi_d\leftrightarrow\pi_{d,0}$. This is a separate assertion since we have only (M3). Write $D=e(M/P)=qh/2$. The last upper break of $M/P$ is $5/4$ since $\Psi_{P/F}(9/8)=5/4$. Also
\begin{equation*}
 B=\Psi_{M/P}(2),\qquad \Psi_{K/P}(2)=1+q/2=L,
\end{equation*}
by the break-one calculation for the subgroup of $K/F$ over $P$. The same formulas hold over $P_0$ by \S3.

Let $Q$ be the Eisenstein equation of $\beta$ over the maximal unramified part of $P$ in $M$ and $Q_0$ its matched equation for ordinary length-two transfer over $P_0$. Let $N_0/P_0$ be this latter extension. We embed $N_0$ in $M_0$ using the residue identification. By (M3) the unit $\pi_d/\beta^D$ agrees with $\pi_{d,0}/\beta_0^D$ modulo exponent $3qh/4=3D/2$. Indeed this is the product of $\pi_d/z^{q/2}$ with $(z/\beta^h)^{q/2}$. The nonleading coefficients of $Q$ divided by $\pi_d$ match modulo $\pi_d^2$ in their own prime coordinates. Substituting the matched primes gives matching coefficients to at least the required $3D/2$ digits on top. Dividing $Q(\beta)=0$ by $\beta^D$ and transporting gives
\begin{equation*}
 v_{M_0}(Q_0(\beta_0))\ge D+3D/2.
\end{equation*}
Use the precision observation for $N_0/P_0$ at $b=3/2$, strictly past $5/4$. There is a unique root of $Q_0$ in $M_0$ agreeing with $\beta_0$ modulo exponent $1+\Psi_{M/P}(3/2)$. This embeds $N_0$ over $P_0$ in $M_0$ and equality of degrees gives equality of the fields.

The transported actions on this root agree to the same precision. Expand $g\beta$ through degree $\Psi_{M/P}(3/2)$ using multiplicative residue representatives for $g$ fixing $P$. Both transported actions use these coefficients since both are compatible through length $B$ and $\Psi_{M/P}(3/2)\le B$. Substitution of the two nearby primes makes these expansions agree up to exponent $1+\Psi_{M/P}(3/2)$. This is past the last distinct-root contact for the residue conjugate of $Q_0$, so the actions coincide. This proves compatibility. The strict inequality $5/4<3/2$ is used here. For an original break of $5/4$ the corresponding inequality would be an equality.

\subsection{Determinant and root corrections}

The determinant lines restrict compatibly over every $P$, by \S4 and local reciprocity at length two. On the prime $\pi_d$ the restriction of a centered $\xi_c$ is trivial, and on $1+[b]\pi_d$ it is
\begin{equation*}
 (-1)^{\operatorname{Tr}(c(b+b^2)/d)}.
\end{equation*}
For $P_{1,1}$ this forces the prime determinant of $X_0$ to be one since the norm of the prime is $t_0$. For $d\ne0,1$ over $T_f$ it forces the same digit $c$ on $X_0$. Indeed the displayed character for $c=1$ is nontrivial since the trace annihilator of $\{b+b^2\}$ is $\mathbf F_2$. The same norm calculation for any $a$ shows the restriction of $\xi_a$ to $P$ corresponds at length two to the restriction of $\xi_{a,0}$.

The trace additive character on $P$ has conductor ideal $\mathcal O_P$ by the different exponent two. At length two compare on $\mathfrak p_P^{-2}/\mathcal O_P$. The traces to $T_n$ of $u_d,u_d^2$ are respectively $1,1-[d]$, whereas the equal-characteristic counterparts are $1,1$. For a lifted residue multiplier these formulas show that the transferred character is the trace character over $P_0$ scaled by $1+d\pi_{d,0}$. The two powers tested give all elements of the quotient. Hence the phase change for the restriction of $X\xi_a$ is
\begin{equation*}
 (-1)^{\operatorname{Tr}(c(1+d))}. \tag{M4}
\end{equation*}
This uses the determinant change law, since the eighth power of $\xi_a$ is trivial.

The induction constant for $P/T_n$ has eighth power one. Indeed the quadratic induction of the trivial line is $1+\xi_d$ and the phase for the trivial line is one. The two-digit Tate sum for $\xi_d$ reduces by orthogonality on the principal digit to $\psi_{T_n}([d]/2)$ since $\xi_d$ is trivial on the prime and residue roots. This has fourth power one. The same argument works in equal characteristic. Thus for
\begin{equation*}
 R_n(a)=\frac{W_{T_n}(X|_{T_n}\xi_a)}
                  {W_{T_{n,0}}(X_0|_{T_{n,0}}\xi_{a,0})}
\end{equation*}
induction and (M4) give
\begin{equation*}
 R_n(a)R_n(a+d)=(-1)^{\operatorname{Tr}(c(1+d))}
 \qquad(d\ne0). \tag{M5}
\end{equation*}
If $2^n\ge4$, use a common third point to deduce $R_n(a)/R_n(0)=(-1)^{\operatorname{Tr}(ca)}$.

For $n=1$ the third-point argument needs an additional step. Unramified base change gives $R_n(0)=R_1(0)^n$ by the unramified twist formula and identical Swan exponents. The induction constants cancel, since the unramified induction of one decomposes into the same unramified lines. For $n=2,3$, (M5) and the known ratios imply $R_n(0)^2=(-1)^{nc}$. Dividing the equations for degrees three and two gives $R_1(0)^2=(-1)^c$. Now (M5) for degree one gives $R_1(0)R_1(1)=1$, yielding the desired ratio also in degree one. We may choose the remaining sign of $R_1(0)$ to give $\mathrm i^c$ by a centered unramified twist on $X_0$ of prime value $-1$. Since the change is by the odd exponent nine, exactly one of the two choices works. This leaves every ratio in (M1) unchanged.

Before this adjustment the map is injective on centered entries and commutes with the unramified quadratic twist by the residue action. The required sign is the same on the two members of every such orbit since both roots change by $-1$. Thus the adjustment preserves injectivity. Centered counts agree by \href{https://www.numdam.org/article/ASENS_1988_4_21_4_497_0.pdf#page=3}{Henniart, Theorems 1.2--1.3}~\cite{w43:Hen}. Only the resulting matching on isomorphism classes is needed.

\subsection{From probes to every test of slope at most one}

For an irreducible $Y$ of rank $m\le4$ and slope at most one let $g_Y$ be the ordinary polynomial of its nonzero digits including multiplicity, as in \hyperref[w44:partArithmetic]{Arithmetic \S2}. With $\delta_Y$ the phase of the determinant on the prime, we obtain
\begin{equation*}
 W_F(XY)=W_F(X)^m\delta_Y^9 H_X(g_Y). \tag{M6}
\end{equation*}
For slopes strictly below one apply the stability theorem to the determinant-one sum $Y+\det(Y)^{-1}$ with $X$ as the high representation. The determinant is unramified over the binary field, so the unramified twist law proves (M6) with $g_Y=1$.

At slope one write $Y=\operatorname{Ind}_{T_n/F}(\xi_a S)$ for a single digit orbit and a representation $S$ of rank $r=m/n$ with slopes below one. This is the last-group calculation of S7q-upper \S1. Its determinant is tame. For $V=X|_{T_n}\xi_a$, the same stability theorem applied to the determinant-one sum $S+\det(S)^{-1}$ gives
\begin{equation*}
 W_{T_n}(VS)=W_{T_n}(V)^r \delta_S^9
\end{equation*}
provided the residue-character part of $\det(S)$ has no effect. We justify this point over the possibly nonbinary field $T_n$.

For any tame residue character $\tau$ trivial on $t$, the ratio $W(V\tau)/W(V)$ is unchanged on removing $\xi_a$. In fact apply induction retaining the last action to $X|_{T_n}$, or to each irreducible summand. On each inducing field the line $\eta$ has break at least $\Psi(9/8)$ whereas the restriction of $\xi_a$ has break at most $\Psi(1)$. The ratio for multiplication by the tame pullback of $\tau$ depends only on the break and final digit of $\eta$. In the Tate sum, partition units by their residue and sum over the last principal digit. Orthogonality selects precisely one nonzero residue since the last character is nontrivial and linear on that grade. The tame multiplier is constant there. This proves both independence and multiplicativity in $\tau$. Induction constants cancel in the ratio. For $X|_{T_n}$ itself the multiplicative function of $\tau$ is invariant under $\tau\mapsto\tau^2$ by descent of $X$ and the trace additive character. Hence its value is one.

The unramified induction constant has eighth power one, and
\begin{equation*}
 W_{T_n}(X|_{T_n})=(-1)^{9(n-1)}W_F(X)^n,\qquad
 \delta_Y=(-1)^{(n-1)r}\delta_S.
\end{equation*}
These follow by induction of the trivial representation as a sum of the $n$ unramified twists and by the determinant of the cyclic permutation of the blocks. Equation (M1) and the equal-characteristic probe formula of \hyperref[w44:partArithmetic]{Arithmetic \S2} therefore give (M6) since $[u]\prod_\sigma(1+a^\sigma u)=\operatorname{Tr}(a)$. This calculation has no higher-test assumption.
Finally (M2) leaves the coefficients of $A=A_{H_X}$ unchanged since they read the grades five through nine. By \hyperref[w44:partArithmetic]{Arithmetic (5)} we get $a_1=c$ and
\begin{equation*}
 W_F(X)^8=H_{X_0}(A)^{-1}
   =(-1)^{\epsilon c}H_X(A)^{-1}
   =(\det X)(-1)H_X(A)^{-1}. \tag{M7}
\end{equation*}
The middle equality uses $[u]A=c$. Thus the apparent first-digit correction in (M2) supplies exactly the central sign in \hyperref[w44:partSplit]{Split (S1)}. Unramified twists restore the prime determinant to the ninth power in (M7), and the pair Swan in (M6) is $9m$ by unequal slopes.

\section{Signs. Sign comparisons over the 2-adic numbers}\label{w44:partSigns}
Use the centered octic $X$ of \hyperref[w44:partMixed]{Mixed}, the same binary label $H=H_X$, $A=A_H$, and the centered sum of probe representations $L_A$ from \hyperref[w44:partHigher]{Higher}. Put
\begin{equation*}
 D=X-L_A-(8-\deg A)\mathbf1,\qquad
 \mathcal R(Y)=W_F(D\otimes Y).
\end{equation*}
It has virtual dimension zero and determinant one, by the trace of the digits of $A$ and (M7). For $m=\dim Y\le4$ and $y=\operatorname{Sw}(Y)/m>1$, $Y$ irreducible, we prove the following reduction without using the rank-eight correspondence.
\begin{equation*}
 \boxed{\mathcal R(Y)^2=
 \begin{cases}
 H(g_4)^2,&(m,\operatorname{Sw}(Y))=(4,5),\\
 1,&\text{otherwise}.
 \end{cases}} \tag{Q1}
\end{equation*}
For $y>9/4$ we have $\mathcal R(Y)=1$ by \href{https://publications.ias.edu/sites/default/files/Number43.pdf#page=22}{Deligne--Henniart, Theorem 4.6}~\cite{w38:DH}, since $9/8<y/2$. In (Q1) the right side is exactly the square of the desired quotient by \hyperref[w44:partHigher]{Higher (H1)}, since $J_Y(g_4)^2=1$ at $(4,5)$ by the quartic trace calculation. Thus only signs in $1<y\le9/4$ need still be decided by this argument.

\subsection{Quadratic products away from the quartic endpoint}

Centering $Y$ by an unramified shift does not change $\mathcal R$, since the virtual product has Swan zero. Use finite images. Take $T_n,P_{n,d},T_{n,0},P_{n,d,0}$ and $\xi_a$ as in \hyperref[w44:partMixed]{Mixed \S\S2--4}, with $n=2,3$ and $0\ne d\in\mathbf F_{2^n}$. Put
\begin{equation*}
 R_n(a)=W_{T_n}\big(D|_{T_n}\otimes Y|_{T_n}\xi_a\big).
\end{equation*}
Induction in dimension zero gives
\begin{equation*}
 R_n(a)R_n(a+d)
   =W_P\big(D|_P\otimes (Y\xi_a)|_P\big),\qquad
 R_n(0)=\mathcal R(Y)^n. \tag{Q2}
\end{equation*}
The second equality uses the unramified induction of one and the zero Swan exponent. Restriction of the virtual class to $P$ corresponds at length two to $D_0|_{P_0}$ with $D_0=X_0-L_{A,0}-(8-\deg A)\mathbf1$. Indeed (M2) preserves $A$, and all probe lines and their unramified factors are tracked by the weak extension in Mixed. The optional unramified sign adjustment of $X_0$ in (M1) is omitted here. It has no effect in the final base-field identity against an induced test because its exponent there is eight times the Swan of the test. We always take the unadjusted transport in local restriction comparisons.

In equal characteristic
\begin{equation*}
 W_{F_0}(D_0 Z)=1\quad\text{for all pure tests of slope at least }4/3
 \text{ in any rank}. \tag{Q3}
\end{equation*}
Indeed on each irreducible piece the transformed slope is at most four. Strict twisting in \hyperref[w44:partArithmetic]{Arithmetic \S4} and its formula (3) applied to the probe sum give (Q3). On inducing a test from $P_0$ of slope at least $5/3$ we obtain only such constituents, by restriction, $\Psi_{P_0/F_0}(4/3)=5/3$, and Frobenius reciprocity.

Outside the exceptional quartic $y\ge4/3$. The high slot over $P$ has slope $2y-1\ge5/3$. For $2y-1<2$ transfer both slots and the product at length two. By induction and (Q3) the right side of (Q2) is one. For $2y-1\ge2$ use \hyperref[w44:partArithmetic]{Arithmetic \S5} over $P$ with low virtual class $D|_P$, whose largest break is $5/4$. That proof of descent needs only a rank-zero class with trivial determinant, breaks below two and phase one for the corresponding product against all slopes at least two. This last input follows by inducing to $F_0$ as above. In either case all distinct pairs in (Q2) have product one. With a third point we get $R_n(0)^2=1$. Taking $n=2,3$ proves (Q1) here.

\subsection{Compatibility at the last contact}

Let $Y$ have rank four and Swan five. Repeat Mixed \S3 including the field of the centered $Y$ in $M$, taking the compositum of just the required fields. The last break over $K$ is now $1+q/4<L$. Section 3 therefore transports the full group to equal characteristic, with $X_0,Y_0$ irreducible of the original ranks and slopes. Over $P$ the last break is exactly $3/2$, where the strict comparison of Mixed \S4 stops. We prove that the two transports over $P$ agree on inertia and that the discrepancy acts trivially on the low quotient.

Let $C$ be the final lower group of $M/F$, at index $\ell$. It acts trivially on the fields of the octics and on $K$. It acts faithfully on $Y$. It is central of order two. In fact inertia acts irreducibly on $Y$ by the coprime rank and Swan, and wild inertia centralizes $C$ by the lower commutator bound. The distinct characters of $C$ on $Y$ form a single inertia orbit of odd order dividing four. Hence there is one, so $C$ acts by scalars, and it has exponent two by the last ramification quotient. In particular, writing $\beta$ for the prime of $M$ and $\chi(g)=\overline{g\beta/\beta}$ for an inertia element, we have $\chi(g)^\ell=1$. This follows by conjugating a nontrivial last-group element on the coefficient of $\beta^{1+\ell}$ in its action on the prime. The subgroup over $P$ has the same last lower index and group by intersection.

Retain $D'=qh/2=e(M/P)$ in the notation of Mixed \S4 and let $Q_0$ be the matched Eisenstein equation over the maximal unramified part, giving the ordinary length-two transport $N_0/P_0$. Its residue embedding is fixed. As in that section, with $\beta_0$ the prime of the common semilinear transport $M_0$,
\begin{equation*}
 v_{M_0}(Q_0(\beta_0))\ge(5/2)D'.
\end{equation*}
Here and below extend the valuation to a common algebraic closure. The different formula at the last upper break gives $(5/2)D'-\operatorname{diff}=1+\ell$. A nearest root $\gamma$ therefore has contact at least $1+\ell$ with $\beta_0$. We only claim it lies in an \emph{unramified} extension of $M_0$. To see this put
\begin{equation*}
 B(S)=\beta_0^{-(5/2)D'}Q_0(\beta_0+\beta_0^{1+\ell} S).
\end{equation*}
In a splitting field every factor other than the nearest has distance valuation from $\beta_0$ equal to its contact with $\gamma$. Indeed the contact is at most $1+\ell$, and the tie case follows by maximality of the nearest valuation. Factor out from each such linear factor the power of $\beta_0$ equal to this contact, and from the chosen one the power $1+\ell$. These contacts are integers since $N_0/P_0$ is Galois. Thus $B$ has integral coefficients. Its reduction is a nonzero constant times the product from the nearest cluster. Its roots there are simple since the distance valuation between distinct roots in that cluster is exactly $1+\ell$. Hensel lifting after a finite residue extension proves the claim. In particular $N_0$ and $M_0$ have the same compositum with the maximal unramified extension of $P_0$, by equality of ramification indices.

For clarity, compare inertia actions in this common extension. Write
$\gamma=\beta_0+c\beta_0^{1+\ell}\bmod\mathfrak p^{2+\ell}$
with a lifted residue coefficient. If $g$ is in inertia over $P$, its two transported prime actions use the same expansion $G$ through degree $1+\ell$, by the length $B_0=\Psi_{M/P}(2)>\ell$ equivariance on each side. The linear coefficient of $G$ has residue $\chi(g)$. On acting on $\gamma$ via $M_0$, the new increment beyond $G(\beta_0)$ has coefficient $c\chi(g)^{1+\ell}$ at degree $1+\ell$. On substituting $\gamma$ in $G$, the corresponding coefficient is $c\chi(g)$. They agree by centrality. These two images of $\gamma$ are roots of the same equation and agree strictly beyond the last contact, hence coincide.

For an arbitrary Weil element over $P$, take both actions on the common compositum with the same lift of the residue action to the residue closure. Use its action on $c$ as well. The same expansion gives agreement through degree $\ell$, without requiring agreement at the next coefficient. Thus the two images of $\gamma$ differ by an element of the last group, since the residue actions agree and the contact is at least $1+\ell$. In particular the actions on $X$, on the probes and on the digit lines coincide. This also gives the determinant and root comparison of Mixed for the octic arising from this enlarged quotient. Applied over $P$, the two transports of the test $Y$ differ at most by an unramified quadratic twist, because the discrepancy is a homomorphism into the central scalar group $C$ trivial on inertia. All these comparisons use the common algebraic closure with the embedding given by $\gamma$.

\subsection{Squaring at the quartic endpoint}

Define $R_{n,0}(a)$ in equal characteristic with the common transported $X_0,Y_0$ just constructed. The unramified discrepancy in the test over $P$ contributes nothing to (Q2). Indeed the virtual product has rank zero and Swan zero since all lower breaks are strictly less than $3/2$. Its determinant is trivial as well, so the additive characters can be matched freely. Ordinary length-two transfer thus gives
\begin{equation*}
 \frac{R_n(a)}{R_{n,0}(a)}
 \frac{R_n(a+d)}{R_{n,0}(a+d)}=1
 \qquad(d\ne0).
\end{equation*}
As in \S1, taking three points, then degrees two and three, gives
$\mathcal R(Y)^2=W_{F_0}(D_0Y_0)^2$.
The equal-characteristic correction of \hyperref[w44:partArithmetic]{Arithmetic (6)} has square $H_{X_0}(g_4)^2$, since the second character factors modulo $u^6$ and $g_4^2=g_8$. Equation (M2) leaves $g_4$ unchanged. This proves (Q1).

\subsection{What this reduction loses}

A common sign remains invisible to the pair products. In the retained range, for the single binary character $\xi=\xi_1$, the proof gives the further constraint that the discrepancies at $Y$ and $Y\xi$ have product one. For $y\ge4/3$ this is (Q2) in degree one. At the endpoint $J_{Y\xi}(g_4)=J_Y(g_4)^{-1}$ by its definition and $\xi^2=1$. The same equality holds in equal characteristic, so the product of the two predicted corrections on each side is $H(g_4)^2$. The degree-one product comparison therefore suffices here too. Consequently the common sign is constant on the two-element twist orbits. Fixed families are allowed. A sign change on a fixed family is still invisible to this product argument.

\subsection{Direct comparison on the fixed families}

In fact every fixed family admits a separate comparison. Suppose that $Y\otimes\xi$ lies in the unramified family of $Y$. Thus $Y$ has a self-twist by $\kappa=\xi\nu_z$ with $z^m=1$ by determinants. The order $d$ of $\kappa$ is two or four, and divides $m$. Let $B/F$ be its cyclic extension. The ramification index is two, the residue degree $f=d/2$, and its only positive jump is one. By the eigenspaces of the self-twist intertwiner, $Y=\operatorname{Ind}_{B/F}\alpha$ for an irreducible $\alpha$ of rank $m/d$, of slope $2y-1$.

The field $B$ lies in the field $K$ of Mixed \S2. Indeed $\xi$ factors through it and so do the unramified characters of orders dividing four. Over $T_f$ it is either $P_{f,1}$ or its unramified quadratic twist. In the second case a prime is the inverse of a solution of
\begin{equation*}
 v^2-v=-1/2+[a],\qquad a\in\mathbf F_{2^f},\quad \operatorname{Tr}(a)=1.
\end{equation*}
To verify the field, take $b$ with $b^2-b=a$ in $\mathbf F_{2^{2f}}$ and start at $u_1+[b]$ in the notation of Mixed. The residual error has valuation at least $q/2$ in $K$, the derivative is a unit, and Hensel lifting gives $v=u_1+[b]+O(z_K^{q/2})$ where $z_K$ is the prime of $K$. The action on this pair of roots is the sum of the quadratic character for $u_1$ and the nontrivial unramified quadratic character over $T_f$, by reduction of their differences. Thus this is the required twist. The same construction in equal characteristic is exact. In (M3) adding the matched residue lift and the indicated error preserves precision $3q/4$. Consequently the length-two compatibility proof of Mixed \S4 applies to this $B$ as well. The same weak subgroup defines the equal-characteristic correspondent $B_0$. We need only the transport for $X$ and the probes in this step.

If $y\ge4/3$, the descent in \S1, now with $\alpha$ itself as high slot over $B$, gives
\begin{equation*}
 \mathcal R(Y)=W_B(D|_B\otimes\alpha)=1
\end{equation*}
by induction in dimension zero. At $(4,5)$ the order must be two since $f$ divides the Swan. The rank-two $\alpha$ has slope $3/2$ and transfers over $B$ at length two to $\alpha_0$. Put $Z=\operatorname{Ind}_{B_0/F_0}\alpha_0$. This has rank four and pure slope $5/4$ by restriction to the normal subgroup. It is irreducible since every constituent rank must be divisible by four by Swan integrality. Ordinary transfer on the product and induction give
\begin{equation*}
 \mathcal R(Y)=W_{F_0}(D_0 Z)=H(g_4)H_Z(g_4).
\end{equation*}
Here the possible sign adjustment on $X_0$ has even exponent $8\cdot5$. Apply the same transport and induction to the dimension-zero, determinant-one virtual class $4(\xi-1)$ in place of $D$. This gives $J_Y(g_4)=H_Z(g_4)$ exactly. Thus (H1) holds on the fixed families also at the exceptional endpoint.

\subsection{Counting the remaining twist orbits}

Here are the details of the count. Write $M(q,r,j)$ for the number of individual prime-centered classes of rank $r$ and Swan $j$ with residue size $q$. We use this for $r=1,2$ only. Each unramified family of stabilizer order $u$ contributes $r/u$. For a \emph{specified} character of order $d$ as above let $K(q,m,w,d)$ count the centered classes admitting that twist. Set it to zero if $d$ does not divide $m$ or $f=d/2$ does not divide $w$. Otherwise put $r=m/d$. The total number of inducing data with the desired determinant at the ground prime is $2M(q^f,r,w/f-r)$. Indeed the different exponent of the ramified quadratic step is two, so the Swan after induction is $f(\operatorname{Sw}\alpha+r)$. Varying the unramified prime coordinate upstairs by $z$ varies the determinant at the ground prime by $z^{2r}$. Its initial value, including the permutation sign, does not affect the number of choices.

Discard data invariant by the order-two subgroup of the cyclic group. They extend to the unramified intermediate field of degree $f$ in exactly two ways, with rank $r$ and Swan $w/d$. If $d$ does not divide $w$ there are none. Otherwise the determinant condition on these extensions allows two prime values, since the determinant on restriction is squared at the ground prime. The restriction must remain irreducible, which excludes the extensions fixed by the quadratic character of the ramified step. Each of the two prime-value slices has the same size by unramified twisting. Dividing by the two extensions per invariant datum, the number to discard is
\begin{equation*}
 M(q^f,r,w/d)-K(q^f,r,w/d,2).
\end{equation*}
For $r=1$ the last term vanishes. The recursion at $r=2$ just uses the same calculation for a specified ramified quadratic character, with either unramified part. Divide the number of remaining data by $d$ to obtain $K$ since these data have full orbit. This proves the formula without treating a reducible restriction as an inducing class.

Finally the number of fixed unramified families is
\begin{equation*}
 \frac{2K(2,m,w,2)+2K(2,m,w,4)}{m}.
\end{equation*}
For even $m$ there are two choices per allowed order and the contribution of each fixed family to the numerator is $(m/u)u=m$, counting the allowable self-twists at every centered lift. For odd $m$ the determinant excludes all fixed families. The exact count in check\_nine.py leaves one representative per nonfixed two-element orbit. This is an upper bound on the independent sign comparisons. It does not assert independence between different orbits.

\subsection{Removing most slope-two tests}

We improve the bound from \S6 without using a pair formula in degree eight as an input. In this section write
\begin{equation*}
 r_n(V)=W_{T_n}(D|_{T_n}\otimes V).
\end{equation*}
For an irreducible $V$ of slope at least $4/3$ this is a sign invariant under twisting by any character of slope at most one. To see the assertion for linear digits, take the weak auxiliary degree in Mixed divisible by $12$ and by $2n,3n$ for all needed $n$ (for example $72$). The proof of \S1 gives $r_n(V\xi_a)r_n(V\xi_b)=1$ for distinct digits, also after unramified restriction since purity suffices. For a field with two residues use degrees two and three for the square, then the binary product for the ratio. The argument and the label $A$ are independent of this enlargement, since (M2) recovers the coefficients through four from the same octic factors. Unramified twists cancel directly.

For tame twists use \href{https://publications.ias.edu/sites/default/files/Number43.pdf#page=23}{Deligne--Henniart, Theorem 4.9, p. 111}~\cite{w38:DH}. For two dimension-zero classes with largest breaks $b_1,b_2$ this gives trivial epsilon factor for their product against a pure test of slope $y>b_1+b_2$ when $b_1,b_2\ge0$. Here take $D|_{T_n}$ and $\tau-1$ with $\tau$ tame, using $9/8+0<4/3$. The same theorem gives
\begin{equation*}
 r_n(\eta S)=r_n(\eta)^{\dim S}
\end{equation*}
for a line $\eta$ of break two and a lower representation $S$ of rank at most four of slopes below one. Indeed the slopes are at most $3/4$ by integrality and $9/8+3/4<2$. Use $S-\dim S$ as the second virtual slot. The assertion extends through slope one by decomposing into unramified digit orbits, removing the linear digit twist by the first paragraph, and using induction in dimension zero and the unramified power law in (Q2).

For a pure test of slope two first take its nonzero top digit orbit of length $n$. Write it as induction from $T_n$ of $\eta S$, where $\eta$ is a line of break two with the digit and $S$ has slopes below two and rank $m/n$. Here is a justification for this use of digits beyond one. On the last group choose a weight and its stabilizer in the Weil group. Wild inertia belongs to the stabilizer by the last-group commutator formula. Over its tame field, of ramification index $e$, the last break is $2e$. Include the conjugates of all break-two digit lines over its unramified part in the common quotient, choosing any extensions of the characters on $U^2/U^3$. This adds no higher break. As in Smaller \S2, the Frobenius of the stabilizer has at most as many fixed characters on the additive last group as the size of its residue field. The digit lines already supply this number because differences of distinct digits keep break $2e$ under tame restriction. The chosen weight is therefore the restriction of a digit line. It is fixed by inertia and has exactly its residue orbit under Frobenius. Clifford theory gives the asserted decomposition. The same argument works if the weight is first inflated to the enlarged quotient since the last group maps onto the original last group.

For $S$ of slope at most one only the line signs remain. They depend only on the digit, and Frobenius conjugate digits give equal answers. There are $1,1,2,3$ nonzero digit orbits of degrees $1,2,3,4$, hence at most seven signs in total. For higher $S$ there are the following possibilities.

\begin{itemize}
\item At $n=1$ the ranks two through four have possible Swans $3$ in rank two, $4,5$ in rank three, and $5,6,7$ in rank four. Translation by the fixed line $\eta$ identifies these unramified families with their slope-two images and respects twisting by $\xi$. The fixed cases are already handled. The nonfixed pairs of \S6 give $1+12+68=81$ representatives.
\item At $n=2$ the only higher residual case has rank two and Swan three over the residue field of order four. The count is $144$. The four digit twists of break at most one and the three tame characters act on these families. Tame twists with nontrivial residue character cannot fix a family even after a digit twist, by the square of the tame character on determinants. Any nonidentity stabilizer therefore gives a ramified quadratic self-twist up to an unramified sign. The comparison of \S5 now applies directly over $T_2$ with the specified digit $b\ne0$. For the twisted quadratic replace $-1/2+[a]$ in that argument by $-[b]/2+[a]$, start from $u_b$, and choose $a$ of trace one. The same precision proof gives the restriction of $D$ over this field and (Q3) after induction all the way to $F_0$. At least $36$ of the $144$ families are fixed by the single digit $1$, by \S6 with $q=4,m=2,w=3$. The remaining free orbits therefore number at most $(144-36)/12=9$. There is only one quadratic orbit of leading digits.
\item For $n=3,4$ the residual is a line and has integral break below two.
\end{itemize}

This bounds the entire slope-two group by $7+81+9=97$ signs. The other test slopes contribute at most $177$ by \S6. Thus \emph{274 test representatives suffice per octic} for the remaining direct comparison. None of these estimates assumes that every representative is needed.

\subsection{Reducing the number of octic rows}

The label matching commutes with the twist by $\xi$. Indeed moving it to any probe or the standard test keeps its slope at most one. The comparison there and separation on the split side give $\Pi_{X\xi}=\Pi_X\xi$. For each high test, moving $\xi$ between the two slots now identifies the discrepancies for $X$ and $X\xi$, by the sign invariance in \S4.

Exactly $16$ of the $256$ octic families are fixed. The stabilizer is unramified-trivial since eight and nine are coprime. If $X\xi\simeq X\nu_z$, squaring gives $z=\pm1$. The two possibilities are disjoint. In each case the associated ramified quadratic induction has rank-four upper datum of Swan five. Every such datum is regular since an invariant datum would extend to rank four and slope $9/8$, contrary to integrality. The count per character is $2(4\cdot16)/2=64$ prime-centered entries by the same determinant counting as in \S6. Dividing the $128$ entries by eight gives the stated number of families.

These fixed octics admit a full independent comparison. If $X=\operatorname{Ind}_{B/F}\alpha$ use the analytic induction of the rank-four partner of $\alpha$. It is supercuspidal by regularity. The mixed projection identity for this \emph{ramified} quadratic extension is \href{https://www.numdam.org/item/10.1016/s0012-9593%2898%2980106-7.pdf#page=8}{Bushnell--Henniart--Kutzko \S\S2.5--2.6(c), Appendix A}~\cite{w42:BHK}. Their hypothesis here is cyclicity in characteristic zero. The argument identifying lower base change in Induction, characteristic zero works without a change in the order of the ranks for this quadratic extension. In each degree use the actual induction constant $\lambda_{B/F}^{ab}$ and the trace character, rather than its unramified specialization. Both the arithmetic and analytic projection identities carry this same factor, so the comparison in lower ranks cancels it. In particular regularity and the cyclic extension of invariant data, together with lower converse, give restriction compatibility through degree four. Hence the induced partner has the required pair factors by the full lower pair laws. Agreement through level one identifies it with the constructed partner. This step uses no prior compatibility in degree eight.

The remaining bound is therefore $120$ pairs of octic families times at most $274$ test representatives, at most $32,880$ signs. These direct identities suffice. We claim no lower bound. In Sections~\ref{w44:sec:eleven}--\ref{w44:sec:products} we reduce the list further and settle the remaining signs. If the established rank-eight correspondence is used, agreement on the five separating tests identifies every constructed partner with the established one, giving every sign by implication. This last argument is separate from the direct proof.

\subsection{Cyclotomic orbits and the last count}

We can further reduce the rows using Galois conjugation on the arithmetic side alone. For a finite-image virtual class $U$ of dimension zero, conductor zero and trivial determinant, the exact identity is
\begin{equation*}
 \sigma W(U,\psi)=W(\sigma U,\psi).
\end{equation*}
Here conductor means the Artin conductor, allowing negative coefficients. To justify the identity, first write $U$ as an integral combination of inductions of differences of a line and the trivial line. Indeed apply Brauer induction~\cite[\S10.5]{w26:Serre1977} to the trivial character and tensor with $U$. On each elementary subgroup this leaves a class of rank zero. Elementary groups are nilpotent, so their irreducibles are monomial. For a permutation term subtract its dimension along a subnormal chain with cyclic prime steps. Each step is a sum of character differences by the cyclic regular representation. Transitivity gives the asserted expression.

Use induction in dimension zero. On each field the ratio of the two line factors is a finite Tate sum times character values, with normalization the inverse square root of the residue size to the conductor difference. This holds also for an unramified line by the unramified twist rule. The product of the normalizing powers is one, since the conductor of an induced difference is the residue degree times the upstairs conductor difference. Thus there is no square-root ambiguity under $\sigma$. Conjugating replaces $\psi$ by a unit multiple, which drops out by the determinant condition. This proves the identity.

Apply it first to $X(P_d-\dim P_d)$ with a prime-one unramified induction of a line digit, as in Arithmetic (4). Its determinant is trivial since the probe determinant is quadratic or trivial and $X$ has dimension eight. Its conductor is zero by unequal slopes. The probe is rational as a representation induced from a sign, and its prime determinant is a sign. Consequently
\begin{equation*}
 H_{\sigma X}=H_X^b,\qquad b\in(\mathbf Z/16)^\times
\end{equation*}
when $\sigma$ acts with exponent $b$ on the sixteenth roots. Every such exponent occurs. In particular $A$ is unchanged. Apply the same identity to $D\otimes Y$ and, at the exceptional quartic, to $4(\xi-1)\otimes Y$. These meet all three hypotheses. Conjugating a centered probe summand of $L_A$ can introduce an unramified change of prime scalar with its rank-th power one. The product against $Y$ is unchanged since its Swan exponent is that rank times $w$. Thus the discrepancy sign is preserved under simultaneous conjugation of $X,Y$. The test sets are closed under conjugation, so it is enough to prove the full list for one row per orbit.

Twisting the octic by $\xi$ acts on labels by
\begin{equation*}
 H_{X\xi}(f)=H_X\big(f(u/(1+u))\big).
\end{equation*}
Indeed the twist adds one to every geometric digit. Dividing by the new standard power removes a factor $(1+u)$ per digit, giving precisely the substitution. This also applies when the resulting digit is zero. This involution commutes with all the odd powers. The four probes and primitivity determine its effect. Enumerating these operations in check\_nine.py, the $240$ nonfixed entries form eight orbits of size two, twelve of size four, six of size eight and eight of size sixteen. There are $34$ rows left.

We also sharpen the free-orbit estimate over the quadratic residue extension in \S7. Each of the three nonzero digit twists fixes $36$ of the $144$ families. Any two fixed sets intersect in the common fixed set of all three. In this intersection the unramified signs on the digit self-twists form a homomorphism from the additive group of $\mathbf F_4$ to the two signs, because the unramified stabilizer is trivial. There are four homomorphisms. For a given one, take intertwiners of two independent self-twists and rescale them to involutions. Both have trace zero by conjugation against an element where the corresponding character is negative. Their commutator is scalar by irreducibility. They anticommute, since two commuting traceless involutions in dimension two are proportional, incompatible with distinct twists. After choosing an eigenbasis and a diagonal rescaling we get $\operatorname{diag}(1,-1)$ and the exchange matrix. Conjugation on these two generators determines the entire projective representation, since their common centralizer is scalar. Thus two linear lifts differ by a character. Its break is at most one since the two lifts have slope $3/2$. Modulo unramified twist there are twelve such characters, and the four self-twists identify at least four per family. The common intersection therefore has size at most $4\cdot3=12$. The union has size at least $3\cdot36-2\cdot12=84$. The remaining free orbits number at most five.

Combining the reductions, $34(177+81+7+5)=9,180$ sign comparisons suffice. This upper bound is for the direct argument alone. The global comparison below treats all these identities at once.

\section{Assembly of the direct comparison}
\subsection{Construction and direct comparison}
Take centered data first. Arithmetic and Mixed give the primitive character
$H$ and the standard phase $W$ with precisely the eighth-power condition
(S1). Mixed (M2) changes only a first-digit character and preserves the
polynomial $A$. Its operation on primitive characters is invertible since
$c=a_1$ is read at $g_8$. The equal-characteristic classification and
the centered bijection of Mixed therefore realize all these labels.
The character of the determinant on units agrees with that of the type
by (5) and (M7). Split constructs a partner for each label. Its
separation and numerical count give a bijection. The two sides agree
on lower tests by (3), (M6) and (S2), including the ordinary digit
polynomial with all multiplicities.

For a higher test take $L_A$ with centered summands.
In equal characteristic the lower pair identity identifies $J_Y(A)$
with $H_Y(A)$ by (3). Thus (6) agrees with (H1). At absolute
ramification index at least two, transfer below level two applies to
the finished arithmetic pair and the lower probes with their actual
unit digits. At and above two use Arithmetic \S5. Over $\mathbf Q_2$
apply (Q1) and Signs \S\S4--9. Since $J_Y(g_4)^2=1$ at the exceptional
quartic, we obtain equality of the squares over $\mathbf Q_2$.

An unramified prime multiplier $z$ on the octic multiplies the standard
root by $z^9$ for unitary twists and the prime determinant by $z^8$.
Each lower reading after removal of the standard power is unchanged.
Thus the centered bijection respects the eight possible choices used
in centering. Undoing the twist gives a well-defined equivariant bijection.
The full epsilon functions follow by the pair conductors and unramified
variation, also for nonunitary inputs. The determinant law permits arbitrary
nontrivial additive characters.

This proves Theorem~\ref{w44:main} except for the remaining signs over $\mathbf Q_2$. From now on let $F=\mathbf Q_2$ and $t=2$. We first settle the exceptional quartic, then treat higher wild tests and reduce the remaining signs to line tests. The global proof after Section~\ref{w44:sec:products} is independent of the new reductions and of the preliminary square identity.
\begin{table}[ht]
\caption{Successive upper bounds in the direct comparison over $\mathbf Q_2$.}
\centering\small
\begin{tabular}{@{}lrr@{}}
\toprule
Reduction & Octics & Tests\\
\midrule
Before the sign calculation &256&1,925\\
Remove fixed tests and pair the others &256&863\\
Group the slope-two tests by digit &256&274\\
Remove induced octics and pair the others &120&274\\
Use conjugation and the common fixed set &34&270\\
\bottomrule
\end{tabular}
\end{table}

\subsection{The quartic correction and its four values}
\KMevidence{Exact check}
We use the integral basis $1,\zeta_{16},\ldots,\zeta_{16}^7$ with
$\zeta_{16}^8=-1$. The companion script \file{check\_nine.py}
forms all $512$ binary principal units and evaluates the $256$ standard
sums and $4{,}096$ product sums directly. We check the split formula
for every compatible choice of quartic digits. In the product
sums the correction in (6) takes each of the four values
$1,-1,i,-i$ exactly $1{,}024$ times. Squaring identifies $1$
with $-1$ and $i$ with $-i$, so the square alone cannot
recover the correction.
The script also replays the counts in Signs. It does not evaluate the
remaining signs over $\mathbf Q_2$.

We use the Fourier, restriction, compact induction and integral arguments in the text to identify the finite calculations with the corresponding local representations.

\subsection{An additional local calculation at the quartic boundary}\label{w44:sec:translations}
Before invoking the global comparison, we can recover some extra signs by an odd unramified restriction. This calculation also gives an obstruction to extending the same self-twist argument to every quartic.

Use Signs \S2 with the auxiliary degree $f=60$ and the unadjusted transport of an irreducible quartic $Y$ of Swan five to $Y_0$. The local Fourier transform of $Y_0$ at infinity is a line of break five. Write $K'$ for the inverse of its unit character, in the parameter $u=1/v$ of Arithmetic. The units modulo $u^6$ have independent generators $g_1,g_3,g_5$ of orders $8,2,2$. Write
\[
 K'(g_1)=\zeta_8^h,\qquad K'(g_3)=(-1)^k,\qquad K'(g_5)=-1
 \quad (h\bmod 8,\ k\bmod 2).
\]

\begin{proposition}\label{w44:prop:local}
If $h$ is even, the quartic comparison
$\mathcal R(Y)=H(g_4)J_Y(g_4)$ follows from the transport and induction arguments of Signs without the monomial comparison below. For $h$ odd, no nonzero translation of the Fourier coordinate preserves the geometric line over any finite residue extension.
\end{proposition}
\begin{proof}
Over $l=\F_{2^n}$ the inverse unit character becomes $K'\circ N$ by unramified restriction, where $N$ is the coefficient-field norm. Tensoring $Y_0$ with the line of digit $d\in l$ translates $v$ to $v+d$. Indeed multiplication of the Fourier kernel by the linear character replaces $xv$ by $x(v+d)$, and the summand of slope above one in the germ at infinity comes entirely from the local transform at infinity. Translation preserves this summand. The possible tame contribution from zero does not enter. Thus a self-twist up to an unramified character is equivalent to invariance on units under
\[
 \tau_d(u)=u/(1+du).
\]
There are no further residue-unit conditions since the norm takes residue units into $\F_2^\times$.

For $b\in l$, the quotient of the translated $1+b u^3$ by itself is $1+bd u^4$ modulo $u^6$. Its norm has character value $(-1)^{h\operatorname{Tr}(bd)}$. This excludes every $d\ne0$ for odd $h$ by nondegeneracy of the trace. For even $h$ the cubic generators impose no condition, and the degree-five generators are unchanged.

On $1+b u$ put $p=bd$, $s=b+d$. The quotient is
\[
 \frac{1+s u}{1+s u+p u^2}
   \equiv 1+p u^2+ps u^3+p(s^2+p)u^4+ps^3 u^5 \pmod{u^6}.
\]
For even $h$ set $\lambda=h/2\bmod 2$. After taking the norm, the exponent of $-1$ is
\[
 \operatorname{Tr}\big(\lambda p+kps+ps^3+p^2s\big)
 =\operatorname{Tr}\big(b(\lambda d+k(d^{1/2}+d^2)+d^{1/4}+d^4)\big).
\]
Indeed removing the degree-two and degree-three factors of the norm from its fifth coefficient replaces the cross terms from distinct conjugates by the diagonal term $\operatorname{Tr}(p^2s)$. The degree-four factor is killed by $K'$, and $ps^3+p^2s=db^4+d^4b$. The units just tested generate by successive grades and squaring.

Hence a nonzero solution makes the coefficient of $b$ vanish. For $\lambda=0$ take $d=1$. For $\lambda=1$ raising the coefficient equation to the fourth power gives
\[
 d+d^4+d^{16}+k(d^2+d^8)=0.
\]
For $k=0$ take a nonzero trace-zero element of $\F_8$, and for $k=1$ one of $\F_{32}$. In the first field $d^{16}=d^2$, and in the second field the equation is precisely the trace condition. The resulting degrees are all odd.

\begin{center}
\small
\begin{tabular}{@{}lccc@{}}
\toprule
Character & $k$ & Degree used & Nonzero solutions there\\
\midrule
$h=0,4$ & either & $1$ & $1$\\
$h=2,6$ & $0$ & $3$ & $3$\\
$h=2,6$ & $1$ & $5$ & $15$\\
$h$ odd & either & any & $0$\\
\bottomrule
\end{tabular}
\end{center}

We explain why this symmetry decides the desired sign. Both quartics restrict irreducibly to the indicated unramified field $T_n$ or its equal-characteristic counterpart, since inertia acts irreducibly by coprimality of four and five. Squaring the self-twist shows that its unramified part is a sign. The matching of the weak subgroups in Mixed \S\S2--3 carries this quadratic self-twist to $Y|_{T_n}$. Write the latter as the induction of a rank-two representation $\alpha$ of slope $3/2$ from the corresponding ramified quadratic field $B/T_n$. The matched subgroup gives the corresponding summand $\alpha_0$ on the other side.

For clarity, if the unramified sign is negative, use the modification of Signs \S5 over $T_n$ with $u_d$ in place of $u_1$. The equation is $v^2-v=-[d]/2+[a]$ with $\operatorname{Tr}(a)=1$. Starting at $u_d+[b']$, where $(b')^2-b'=a$, gives error of valuation at least $q/2$ in the auxiliary field, with $q=2^{60}$. The derivative is a unit. The added residue term matches exactly and the error after multiplication by $z^{q/2}$ has valuation at least $q$. Thus the precision in (M3) is preserved. The comparison of Signs \S2 over $B$ identifies the ordinary transferred summand with $\alpha_0$ up to unramified twist, with the same possible interchange of the two conjugate summands on restriction. Either conjugate induces back to the same quartic.

Apply induction in dimension zero to $D$ of Signs \S1 and use length-two transfer over $B$. The unramified ambiguity disappears since the product of $D|_B$ with the high summand has rank and Swan zero, its low breaks being at most $5/4$. Applying the same argument to $4(\xi-\one)$ gives
\[
 \mathcal R(Y)^n=W_{F_0}(D_0Y_0)^n,\qquad
 J_Y(g_4)^n=K'(g_4)^n .
\]
Here restriction to $T_n$ raises the two virtual root numbers to the $n$th power by (Q2). Arithmetic (6) and (M2) identify the first right side with $(H(g_4)K'(g_4))^n$. Thus the discrepancy has $n$th power one. It has square one by (Q1), so is one. This proves the asserted extra comparison. The obstruction for odd $h$ concerns only translation invariance.
\end{proof}

\renewcommand{\theequation}{O\arabic{equation}}
\renewcommand{\theequation}{L\arabic{equation}}
\clearpage
\section{The remaining quartics by induction from a field of different exponent four}\label{w44:sec:oddquartic}\label{route:44:8}

We now treat the odd values of $h$ in Section~\ref{w44:sec:translations}. We keep $F=\Q_2$ and the conventions of Signs. The comparison here uses only the arithmetic transport, the equal-characteristic identities and the normalized twist theorem. In particular we need no comparison of automorphic inductions.

\begin{proposition}\label{w44:prop:quarticall}
For every irreducible quartic $Y$ of Swan five and every centered octic $X$ of Swan nine we have
\[
             \mathcal R(Y)=H(g_4)J_Y(g_4).
\]
\end{proposition}

\subsection{The eight odd families}
Let $B=F(b)$ with
\[
                   b^4=-2(1+b).
\]
This Eisenstein extension has different exponent four by differentiation. For a second root $b'$ the difference $a=b'-b$ satisfies
\[
             a^3+4ba^2+6b^2a+4b^3+2=0.
\]
Thus $v_F(a)=1/3$ with $v_F(2)=1$. In particular $E=F(b,b')$ is totally ramified of degree twelve, tame cubic over each of the two quartics. The action on the four roots is doubly transitive. Its permutation character is the trivial character plus an irreducible of dimension three, of Swan one by the conductor--discriminant formula. Consequently the splitting field $J/F$ has only the positive break $1/3$, and $\Psi_{B/F}(s)=4s-1$ above that break. The discriminant of the polynomial is $16\cdot101$. Its square class gives the unramified quadratic extension since $101\equiv5\bmod 8$. Hence the inertia image is $A_4$ (its order is divisible by twelve) and the full group is $S_4$.

For any line $\eta$ of break four on $B$, induction to $F$ gives an irreducible quartic of Swan five. Indeed the upper group at $5/4$ fixes the four cosets, acting nontrivially in every line, and the higher groups act trivially. Each constituent therefore has dimension divisible by four by integrality of Swan. The determinant is nontrivial at $1+2$ by the unramified permutation sign and $\eta(1+2)=-1$.

We check that distinct line families induce distinct families. Choose primes $\pi,\rho$ of $E$ with $\pi^3=b$ and $\rho^3=b'$ using bijectivity of cubing on the units. Since $v_E(b'-b)=4$ and the residue field has order two, we have $\rho/\pi\equiv1+\pi\bmod\pi^2$. A line of break four pulled back from $B$ takes value one at $1+\pi^{11}$, whose norm is $1+b^{11}$. On the other hand
\[
  1+\pi^{11}\equiv (1+\rho^{11})(1+\rho^{12})\pmod{\rho^{13}}.
\]
The norms of these last factors to $F(b')$ are $1+(b')^{11}$ and $(1+(b')^4)^3$. Every line of break four from that field therefore gives value $-1$ on the original unit, since its restriction has break twelve. This excludes every off-diagonal intertwiner in Mackey's formula. The diagonal term identifies the lines up to unramified twist, and unramified twists of $B$ come from $F$. There are eight such families, by counting characters of $U_B^1/U_B^5$ nontrivial on the last grade.

These are exactly the families with odd $h$. Indeed for counting we can put all the centered quartics in one quotient in Mixed \S3, as in Signs \S2. The last upper break over the auxiliary field is at most $1+q/4$. The matching is injective on unramified families by preservation of inertia and the irreducibility on inertia. The determinant of a centered quartic is either trivial or $\xi_1$ by the integral break bound, so its digit is preserved by the matching on the auxiliary field. In equal characteristic the proof of Arithmetic (5) with rank four and Swan five gives
\[
                    (\det Y_0)(1+t_0)=K'(g_4)=(-1)^h.
\]
Indeed the stationary polynomial of degree at most two in the Tate sum of the transformed line has linear coefficient determined by $K'(g_4)$. Twisting the line by the binary digit multiplies the sum by this sign, which is the determinant reading by Arithmetic (3) and involution. Fourier inversion gives at most eight unramified families with this sign negative, from the four odd exponents and the two choices at $g_3$. This proves the claim.

\subsection{Transporting the inducing field}
For this comparison we use the auxiliary field $K$ of Mixed \S2 with $f$ divisible by twelve and $q=2^f$. Put $T=KJ$. The extension $T/K$ is totally ramified of degree twelve. Indeed $K$ contains the unramified quadratic field and the group $A_4$ has no nontrivial quotient of $2$-power order. After adjoining the constants of $K$ the totally ramified fields with groups $A_4$ and $\F_q^+$ remain disjoint, and their compositum is totally ramified since the two groups have no common nontrivial quotient. More explicitly the inertia image projects onto both groups and hence is their full product. The positive jump $1/3$ of $J$ stays $1/3$ over $K$, since $\Psi_{K/F}$ is the identity up to one. Thus
\[
       \Psi_{T/K}(s)=12s-3\quad(s\ge1/3).
\]
The corresponding quartic in equal characteristic has equation $b_0^4=t_0(1+b_0)$. The same root-difference and different calculations give the same positive break and change of index. In fact the differences of the roots there are the cube roots of $t_0$.

First apply the construction in Mixed \S3 to $T$ over $K$. Put $L=1+q/2$. We have corresponding top triples of length $12q$ and agreement of the actions to length
\[
                       L_T=12L-3 .
\]
Use valuations on $T,T_0$ extending $v_F,v_{F_0}$, so length $12q$ means absolute precision one. We show that the prime $b$ can be matched with an actual root $b_0$ with \emph{relative} precision $7/8$. The proof needs more than mere congruence of the prime modulo absolute precision one.

Write $z$ for the prime of $K$ in Mixed and put
\[
       w=z^{q/4}/b=1+c,\qquad
       w^4+z^{q/4}w^3=1-z^{q-1}.
\]
Here $z^q=-2(1-z^{q-1})$. The residue of $w$ is one, and the equation gives $v(c)=1/16$. In the expansion of $(1+c)^4$ the omitted terms $4c+6c^2+4c^3$ have valuation at least $9/8$. Choose $C\in T_0$ matching $c$ modulo absolute precision one. We claim
\begin{equation}\label{w44:eq:quarticprecision}
 v\big(C^4+z_0^{q/4}(1+C)^3+z_0^{q-1}\big)\ge9/8 .
\end{equation}
To see the precision, divide the expanded equation by a matched prime of $T$ to the power $3q$, of valuation $1/4$. The three displayed terms before division all have valuation at least $1/4$. Transport the quotients in the truncated ring to precision $7/8$. This works for $z$ by the matched prime modules over $K$. For $c^4$, the unit obtained from $c$ by removing its prime power is known to precision $1-1/16>7/8$. Thus the quotients match with the stated accuracy. Multiplication back proves \eqref{w44:eq:quarticprecision}.

The derivative in $C$ has valuation $1/4$. Hensel's lemma gives a root $C_0$ in $T_0$ with $v(C_0-C)\ge7/8$. Hence
\[
                   b_0=z_0^{q/4}/(1+C_0)
\]
is a root of the required quartic and the units obtained from $b,b_0$ by removing their prime powers match to precision $7/8$. The action agreement on $T$ is of relative precision $L_T/(12q)>1/2$. This identifies the stabilizer of $b$ with that of $b_0$, since distinct roots have relative distance of valuation $1/3-1/4=1/12$. In particular $T_0$ contains the splitting field of this quartic, and the subgroup over $B$ corresponds to the subgroup over $B_0=F_0(b_0)$.

\subsection{Compatibility at the last lower group}
Now take $M$ to be the compositum of $T$ and the field of the centered octic $X$. We may include any needed unramified constants for the probes. The last upper break is $9/8$. To retain the subgroup just identified, carry out the lift of Mixed \S3 over $T$ in the second step. Concretely we match an Eisenstein equation of a prime $\beta$ of $M$ over the maximal unramified part over $T$, using the length-$12q$ triples of $T,T_0$. The last upper break over $T$ is $12(1+q/8)-3<L_T$. The same nearest-root argument as in Mixed \S3, now with base action precision $L_T$, lifts the action over $T_0$ and gives agreement on the prime through length
\[
       \Psi_{M/T}(L_T)=\Psi_{M/K}(L).
\]
This is precisely the precision used in Mixed \S4. The matched triples at the top have length $e(M/F)$, and their prime modules still match $z,z_0$ by composition. The upper filtration above one corresponds by restriction to $T$ and the identical index changes for $T,T_0$. Thus Mixed \S\S4--6 apply to this lift with the same weak quadratic fields and give the original octic readings. We use the unadjusted $X_0$, as in Signs \S1. In particular the first-digit correction (M2) leaves both $A$ and $H(g_4)$ unchanged.

Put $D'=e(M/B)$, with $\beta_0$ the matched prime of $M_0$. We have proved that the units
\[
                    b/\beta^{D'},\quad b_0/\beta_0^{D'}
\]
agree modulo exponent $(7/2)D'$, by the relative precision $7/8$ above and composition of the prime modules. The last upper break over $B$ is $7/2$. To compare the ordinary length-four transfer over $B$ with the lift above, take an Eisenstein equation of $\beta$ over the maximal unramified part of $B$ in $M$. Its ordinary matched equation $Q_0$ over the unramified part of $B_0$ satisfies
\[
                   v_{M_0}\big(Q_0(\beta_0)\big)\ge(9/2)D'.
\]
Indeed division by $\beta^{D'}$ leaves precisely the preceding unit comparison, with coefficient units known to length four as in Mixed \S4.

We are at equality in the last-contact calculation of Signs \S2. The last lower group is central of order two, since it acts faithfully on $X$ and trivially on $T$, and inertia acts irreducibly on $X$. More explicitly the wild group centralizes this last elementary abelian group and the orbit of its weights under inertia has odd order dividing eight. Thus the last group acts by a single scalar character. It lies in the subgroup over $B$ and has the same last lower index $\ell$ there. Both action precisions exceed $\ell$, since the semilinear one is $\Psi_{M/K}(L)$ and the ordinary one is $\Psi_{M/B}(4)$. The different formula gives
\[
                  (9/2)D'-\operatorname{diff}_{M/B}=1+\ell .
\]
Consequently the argument of Signs \S2 applies with $(9/2)D'$ in place of $(5/2)D'$. In the notation of that argument, the residual polynomial at contact $1+\ell$ has simple roots, and the agreement on inertia uses $\chi(g)^\ell=1$ from centrality. Over the common unramified enlargement the two actions therefore coincide on inertia and differ at most by a homomorphism into the last group. The ordinary transfer of $X|_B$ is $X_0|_{B_0}$ up to an unramified sign. On all lower probes, including $\xi$, the actions agree exactly.

\subsection{The high line}
\begin{proof}[Proof of Proposition~\ref{w44:prop:quarticall}]
Section~\ref{w44:sec:translations} settles the even values of $h$. For the remaining families write $Y=\Ind_{B/F}\eta$. Its unramified shift is immaterial. Match $\eta$ on $U_B^1/U_B^5$ with $\eta_0$ on $U_{B_0}^1/U_{B_0}^5$ using the length-four triples. Only the last four digits of the high line are matched. The line itself has break exactly four. Put $Z=\Ind_{B_0/F_0}\eta_0$. The same slope calculation as over $F$ gives an irreducible quartic of Swan five.

Induction in dimension zero followed by the normalized twist theorem of \cite[Th.~1.1]{w42:I} at length four, as in Arithmetic \S5, gives
\[
 \mathcal R(Y)=W_B(D|_B\otimes\eta)
       =W_{B_0}(D_0|_{B_0}\otimes\eta_0)=W_{F_0}(D_0 Z).
\]
Indeed the low virtual class has rank zero, determinant one and breaks at most $7/2<4$. The unramified sign on the octic has even exponent against the high line, since the rank is eight and the Swan is $32$. The optional sign adjustment on $X_0$ over $F_0$ likewise has even exponent. Apply the identical argument to $4(\xi-\one)$ in place of $D$ to obtain
\[
                 J_Y(g_4)=H_Z(g_4)
\]
by Arithmetic (3) and $g_4=g_1^4$. Finally Arithmetic (6) gives
$W_{F_0}(D_0 Z)=H(g_4)H_Z(g_4)$, proving the assertion.
\end{proof}

\subsection{All higher lines on the same quartic field}

\begin{corollary}\label{w44:cor:quartichigh}
Let $\eta$ have integral break $j\ge5$ on $B$. With multiplicative interpretation for sums we have
\[
                W_F\big(D\otimes\Ind_{B/F}\eta\big)=1 .
\]
For $j=5,6,7,8$ the numbers of distinct irreducible unramified families so obtained are $16,32,62,128$, respectively.
\end{corollary}
\begin{proof}
Keep the preceding comparison over $B$ and now match the high line on $U_B^{j-3}/U_B^{j+1}$. The normalized twist theorem at length four applies without a change in the low class. The possible unramified sign still disappears since the new Swan is $8j$. Every constituent of $\Ind_{B_0/F_0}\eta_0$ has slope $(j+1)/4\ge3/2$ by the same calculation on the upper groups. Thus (Q3) gives the assertion.

For completeness we give the Mackey calculation for all positive line breaks on $B$. Write $N(j)$ for the number of unramified line families of break $j$ with irreducible induction. We also verify that distinct such families have distinct induced families. For even $j\ge2$ use $1+\pi^{3j-1}$ in the preceding argument. Since $3j-1$ is odd, the additional factor in the $\rho$ coordinates is $1+\rho^{3j}$ modulo $\rho^{3j+1}$. Its norm is $(1+(b')^j)^3$, and all other factors give the same value one on both sides. This proves irreducibility and distinctness, giving $N(j)=2^{j-1}$.

For odd breaks put $s=\pi/\rho$. Dividing the cubic difference equation for $b-b'$ by $\rho^{12}$ and using $2=-\rho^{12}/(1+\rho^3)$ gives
\[
 \frac{b-b'}{\rho^4}\equiv1\pmod{\rho^3},\qquad
 s^3\equiv1+\rho\pmod{\rho^4}.
\]
Cubing the unit $1+\rho+\rho^2+\rho^3$ shows that it equals $s$ modulo $\rho^4$.
For $j\equiv1\bmod4$, $j\ge5$, the integer $3j-2$ is one modulo four. Hence
\[
 1+\pi^{3j-2}\equiv
 (1+\rho^{3j-2})(1+\rho^{3j-1})(1+\rho^{3j})
                     \pmod{\rho^{3j+1}} .
\]
The norm of $1+\rho^i$ is $1+(b')^i$ when $3\nmid i$. The first two factors are therefore invisible to the line and the third contributes $-1$. On the $\pi$ side the value is one. This again gives $N(j)=2^{j-1}$.

For $j=1$ there is only one line family, and we test the off-diagonal term for a line against its own conjugate. The norms of $\pi,\rho$ in their respective cubic extensions are $b,b'$. Since $s\equiv(1+\rho)(1+\rho^2)\bmod\rho^4$, the conjugate line pulled back to $E$ takes value $-1$ on $s$. The two restrictions therefore take opposite values on $\pi$. Mackey's formula proves irreducibility, giving $N(1)=1$.

For $j\equiv3\bmod4$ choose a ground line of break $(j+1)/4$. Its pullback to $B$ has break $j$. Dividing the inducing line by this pullback bijects break-$j$ families with all families of strictly smaller break, since the last nonzero digit is unique. Induction changes by the common ground twist. Unramified lines induce reducibly, and distinct positive inducing breaks give distinct slopes $(i+1)/4$ for $i\ge1$. By induction we obtain distinctness and
\[
                N(j)=\sum_{1\le i<j} N(i).
\]
In particular $N(3)=3$ and $N(7)=1+2+3+8+16+32=62$. This accounts for the possible reducibilities in the stated range.
\end{proof}

\subsection{Effect on the direct count}
For $j=4,5,6,8$ the binary digit twist permutes the induced families freely in pairs. Indeed it restricts to break three on $B$, preserving the higher break, and the inducing lines are distinguished up to unramified twist. Among the $177$ representatives of Signs \S7 outside slope two, the quartic comparison removes all six of Swan five and the corollary removes $8,16,64$ of Swans six, seven and nine. This leaves at most $83$. In the group of $81$ higher residual representatives at slope two take the common ground line of break two. Twisting the induced families of Swans five, six and seven by it gives inductions from lines of break seven, so we can remove $4+8+16=28$ more representatives there. We have used only the odd-$h$ inductions in the Swan-five part of this last subtraction. The other slope-two bounds in Signs \S9 are unchanged. Before any further reductions, the new upper bound per octic is therefore
\[
                         83+53+7+5=148 .
\]

\section{Rank two after odd unramified restriction}\label{w44:sec:two-local}

Here $T_n/\Q_2$ is unramified of degree $n$. We use the virtual octic
difference $D$ of Signs and put
\[
 r_n(U)=W_{T_n}(D|_{T_n}\otimes U).
\]
For a pure $U$ of slope at least $4/3$, Signs \S\S1 and 7 give
$r_n(U)^2=1$. Also $r_{an}(U|_{T_{an}})=r_n(U)^a$ by induction in
dimension zero and vanishing of the virtual Swan conductor.

\begin{lemma}\label{w44:lem:quadratic-twist}
Every irreducible rank-two representation $V$ of $W_{T_n}$ of Swan
three acquires a ramified quadratic self-twist of break one over an
unramified extension of degree one or three.
\end{lemma}
\begin{proof}
An unramified change makes the image finite. Inertia acts irreducibly
by coprimality of rank and Swan, and wild inertia acts irreducibly
since the tame orbit length is odd and tame inertia is procyclic.
Let $P$ be the projective wild image. It is a nontrivial finite
two-group. For a central element of $P$, a lift $J$ commutes with
the wild image up to scalars in $\{1,-1\}$ by determinants. Thus
$J^2$ is scalar by Schur's lemma. This embeds $Z(P)$ into the group
of sign characters of wild inertia via the commutator, and distinct
elements yield independent eigenlines in the four-dimensional
endomorphism space. Hence $Z(P)$ has order two or four.

Suppose first that a nonidentity element of $Z(P)$ is fixed by
inertia. The fixed subspace is stable under Frobenius. In binary
dimension at most two an automorphism either fixes a nonzero vector
or has order three. Passing to unramified degree one or three we
therefore obtain a projective $J$ fixed by the whole Weil group.
Conjugation on its line gives a quadratic character nontrivial on
wild inertia, and $J$ intertwines the corresponding twist with $V$.
The character has integral positive break at most $3/2$, hence one.

Otherwise $Z(P)$ has order four and tame inertia acts by a cycle of
length three on its nonidentity elements. The projective centralizer
of this four-group equals the four-group itself. Indeed its two
independent lifts, rescaled to involutions, anticommute since commuting
nonscalar involutions in dimension two are projectively equal.
In a suitable basis they are the diagonal sign matrix and the
exchange matrix. A projective centralizer can send each lift to
itself or its negative, with scalar common linear centralizer.
Thus $P=Z(P)$.

After killing the tame action by tame ramification index three, take
a further unramified extension large enough to remove the finite
residue action in the projective quotient. Denote this auxiliary
field by $L$. In particular the projective image over $L$ is the
four-group, with a single positive jump $j$ because the original tame
action is irreducible on it. Its three nontrivial characters have
break $j\le9/2$. The integer $j$ is odd. Indeed a quadratic
character of even break $2a<2v_L(2)=6$ is impossible since squaring
from depth $a$ surjects onto the last digit of depth $2a$.
Furthermore $3\nmid j$. Over unramified constants one can take
$L$ by adjoining a cube root of the prime. A tame generator acts on
the $j$th unit grade by the $j$th power of a cube root of unity.
The three distinct leading characters remain distinct on that grade,
since the quotient of any two has break $j$. A trivial action there
would contradict the cycle of length three. This leaves $j=1$.

Choose a quadratic subfield $B/L$ of the projective extension.
The projective image over $B$ is cyclic of order two, so the
restriction is a sum of two lines $\chi,\chi'$ with quotient of
break one. Both lines have break $2(9/2)-1=8$. The square
$\chi^2$ has break four, by squaring units at depth four and using
$v_B(2)=6$. Yet
\[
 \chi^2=(\det V)|_B\,(\chi/\chi').
\]
The determinant over $T_n$ has break at most one. Its restriction
to $B$ is either unramified on wild inertia or has break
$2\cdot3-1=5$. The right side thus has break at most one or exactly
five. This contradiction excludes the second case.
\end{proof}

\begin{proposition}\label{w44:prop:quadratic-twist}
Let $V$ be as in Lemma~\ref{w44:lem:quadratic-twist}. For any line $\eta$
of break at most two over $T_n$, including the trivial line, we have
$r_n(V\eta)=1$. The same conclusion holds upon induction to the
ground field.
\end{proposition}
\begin{proof}
Put $U=V\eta$. Its slope $y$ is $3/2$ or $2$, and a self-twist of
$V$ is also one of $U$. Take the odd degree $a$ supplied by the
lemma. Over $T_{an}$ the restriction stays irreducible and is
induced from a line over the ramified quadratic field cut out by
the self-twist. This field is $P_{an,d}$ of Mixed \S2 or its
unramified quadratic twist, with $d\ne0$. Enlarge the auxiliary
degree in Mixed to a multiple of $12$ and $2an$. For the twisted
field use the calculation of Signs \S5 with $-[d]/2$ in place
of $-1/2$ and a residue element of trace one. The compatibility
for $D$ requires only the strict inequality $5/4<3/2$.
The inducing line has break $2y-1\ge2$. The length-two descent of
Signs \S1 applies over this quadratic field by (Q3), since the
induced equal-characteristic tests have slopes at least $3/2$.
Induction of the virtual difference gives $r_n(U)^a=1$.
As $a$ is odd and $r_n(U)^2=1$, we obtain the claim.
Induction down from $T_n$ preserves the virtual factor in dimension
zero.
\end{proof}

\section{Quartic induction with the later jump}\label{w44:sec:deepquartic}
We treat a second class of inducing fields. In this calculation we recover only the first two coefficients of the restricted octic. These suffice for the only high line outside strict stability.

\begin{proposition}\label{w44:prop:later}
Let $B/\Q_2$ be a totally ramified quartic whose permutation representation is $\one+\Sigma$ with $\Sigma$ irreducible of slope $5/3$. For every line $\eta$ on $B$ of break $b\ge2$,
\[
 W_B(D|_B\otimes\eta)=1 .
\]
Equivalently the comparison holds for induction of this line to the base.
\end{proposition}

The change of index is the identity up to $5/3$, then $4s-5$. Indeed on the nonconstant component the positive ramification groups up to this last break have zero invariants by normality and irreducibility. Hence they act transitively on the four points. In particular $X_B=X|_B$ is irreducible of the same Swan. The subgroup over $B$ maps onto the full finite image of $X$ because the upper group at $5/3$ acts transitively and is killed by $X$. For $b\ge3$ the proposition follows at once from strict stability since $b>2\cdot9/8$. We analyze $b=2$.

\subsection{A ratio of weak twists}
Over the unramified extension $T_n$ write $\Sigma_n,X_n$ for restrictions and $\xi_d$ for the digit line as in Mixed. Set
\[
 P_n(d)=\frac{W_{T_n}(X_n\Sigma_n\xi_d)}
                   {W_{T_n}(X_n\Sigma_n)} .
\]
By Signs \S7 we can replace $X_n$ in this quotient by the restriction $U_n$ of $U=L_A+(8-\deg A)\one$. We claim that $P_n$ is an additive character. Its multiplicative second difference is
\[
 W_{T_n}\big(\Sigma_n U_n(\xi_d-\one)(\xi_e-\one)\big).
\]
The term with $U_n-8\one$ is one by \cite[Th.~4.9]{w38:DH}. Indeed the three virtual factors have rank zero and largest breaks at most one, and $3(5/3-1)>5/3$. The same theorem applied to three digit differences shows that
\[
 B_n(d,e)=W_{T_n}\big(\Sigma_n(\xi_d-\one)(\xi_e-\one)\big)
\]
is multiplicative under addition of digits in each variable. Here we use $\xi_{d+d'}=\xi_d\xi_{d'}$. Hence $B_n(d,e)^2=1$. The second difference of $P_n$ is $B_n(d,e)^8=1$, proving the claim. This argument uses the three-factor version of the theorem. The two-factor bound at breaks one and one does not suffice.

With trace additive characters the ratio is invariant under Frobenius. Consequently it is $(-1)^{\operatorname{Tr}(c_n d)}$ for $c_n\in\F_2$. For $d=1$ unramified restriction gives $P_n(1)=P_1(1)^n$ since the ratio has virtual dimension and Swan zero. Thus $c_n=c_1$ for odd $n$.

\subsection{The first two coefficients}
\begin{proof}[Proof of Proposition~\ref{w44:prop:later} for $b=2$]
The different exponent is eight by the conductor--discriminant formula. For a prime $p$ of $B$ the coefficients of degrees one and three in its minimal polynomial are divisible by four. Indeed a term of valuation one in either coefficient would give a unique term of smallest valuation below eight in the derivative. Thus for a lifted unramified residue element $z$ we have
\[
 N_{BT_n/T_n}(1+p[z])\equiv 1+2([z]^4+c[z]^2)\pmod 4,
 \qquad c\in\F_2.
\]
Here the leading coefficient in the digit comes from the norm of $p$. We must have $c=0$. Otherwise restriction would kill the binary wild digit on the first unit grade and hence on all units, since the change of index at one is one. This contradicts transitivity at the larger break $5/3$, which shows that the wild group at one over $B$ still maps onto the digit quotient. We may therefore choose $p$ so that $N(p)/2\equiv1\bmod4$, by multiplying by $1+p$ if necessary. Pullback of the digit $d$ over $T_n$ is now the prime-one digit $d^{1/4}$ over $BT_n$. The octic is centered at $p$, and every centered probe remains centered, by the same norm calculation and the determinant bound at one. Frobenius orbits are unchanged.

Write $H_B$ for the character of the restricted octic. Using the line version of the probe identity in Mixed and inducing the virtual difference $X_n(\xi_d-\one)$ from the comparison over $BT_n$, we obtain for $d$ of exact degree $n$ and $f_d=\prod_\sigma(1+d^\sigma T)$
\[
 \frac{H_B(f_d)}{H_X(f_d)}=P_n(d).
\]
Indeed the induced permutation character is $\one+\Sigma_n$ over $T_n$, and the induction constants cancel. The determinant of the twisted difference is one, so the additive character can be taken to be the trace character. This explains why the different exponent does not introduce a compensating phase.

It follows that $H_B(g_8)=H_X(g_8)$ by taking eighth powers at $g_1$. For $g_7$ use the product of $g_1$ and the two irreducible cubic probes. Since $c_1=c_3$, the extra sign is the first coefficient character of the product. It is trivial at $g_7$. Consequently
\[
                     A_{H_B}\equiv A_{H_X}\pmod {T^3}.
\]
Over $B$, which has absolute ramification index four, Arithmetic \S5 gives the higher formula for $X_B$ against $\eta$ by length-four transfer. For a line of break two the transformed line in equal characteristic has break two, so $J_\eta$ factors through reduction modulo $T^3$. The restriction of $L_A$ has precisely the original probe orbits and centering. Substitution gives the required virtual factor one.
\end{proof}

\raggedbottom\section{Quartics of nonintegral level above the boundary}\label{w44:sec:four-local}

We continue with $F=\Q_2$. The arguments below concern the arithmetic
quotient. For a finite extension $E/F$ write $D_E=D|_{W_E}$. A tame
extension $T/F$ of odd degree can be used to prove that a sign is one.
Indeed, for $U$ of slope $y>9/8$, the product of $D$ and
$\Ind_{W_T}^{W_F}\one-[T:F]\one$ has trivial epsilon factor against
$U$ by \cite[Th.~4.9]{w38:DH}, since $9/8+0<y$. Hence
\begin{equation}\label{w44:eq:tame-four}
 W_T(D_T\otimes U|_{W_T})=W_F(D\otimes U)^{[T:F]} .
\end{equation}
The trace character in induction may be changed freely because of the
virtual dimension and determinant. We use odd degrees for this descent.
Unramified extensions used just to measure breaks may have either parity.

\begin{proposition}\label{w44:prop:four-local}
Let $V$ be an irreducible quartic over $F$ of slope
$y=3/2,7/4$ or $9/4$. For a line $\eta$ of break at most two, allowing
the trivial line, we have
\[
                 W_F(D\otimes V\eta)=1 .
\]
The same holds for $y=5/4$ when $\eta$ has break two.
\end{proposition}

\subsection{The reduction to a primitive action}
Write $y'$ for the slope of $V\eta$, so $y'\ge y$. We may first make
finite-image twists. For $y=5/4$ and $\eta$ of break two we use the
partition in Sections~\ref{w44:sec:translations} and~\ref{w44:sec:oddquartic}.
In the even case the degree-one, three or five self-twist remains a
self-twist after tensoring by $\eta$. The quadratic induction argument
of Proposition~\ref{w44:prop:quadratic-twist} applies with an inducing
representation of rank two and slope three, using the arbitrary-rank
descent of Signs \S1. In the odd case the inducing line on $B$ now has
break seven, so Corollary~\ref{w44:cor:quartichigh} applies.

For the rest of the proof $y\in\{3/2,7/4,9/4\}$. If $V$ is reducible
on inertia, its unramified induction degree divides both rank and Swan.
Only degree two at $y=3/2$ is possible. This is the assertion of
Proposition~\ref{w44:prop:quadratic-twist} over $T_2$. Otherwise the wild
action is irreducible by the same odd-orbit argument as for rank two.
Its last group acts by scalars. Indeed the last group centralizes wild
inertia.

Any invariant system of two blocks gives induction from a ramified
quadratic extension of break strictly below $y$, since the last group
acts by scalars. For break one use the argument over a weak quadratic
from Signs \S5. For break two we must have $y=9/4$. Over that
quadratic extension $D$ has breaks at most $9/8$ while the inducing
representation has slope $5/2$. Strict twisting \cite[Th.~4.6]{w38:DH}
gives the desired identity. The same reasoning works if a two-block
system appears after odd unramified extension, using
\eqref{w44:eq:tame-four}.

Next suppose there is a system of four lines but no system of two
blocks. The permutation action is primitive of degree four, so its
solvable transitive image is $A_4$ or $S_4$. Its normal transitive wild
subgroup is the regular four-group. The tame inertia quotient has
order one or three because it is cyclic of odd order. If inertia is
the four-group alone, the full image is $A_4$, since $S_4$ modulo
the four-group is noncyclic.

There is just one positive permutation jump, since the four-group has
no proper nonzero invariant subgroup. When inertia is the four-group,
unramified degree three supplies quadratic subfields of that break, so
the two-block argument applies. With tame inertia of order three the
jump has the form $j/3$, with $3\nmid j$. Indeed over a tame cubic and
sufficient unramified constants the nonzero characters have distinct
leading digits and tame inertia permutes them nontrivially. The integer
$j$ is odd below six by squaring units. It is at most six for a
quadratic character over a field of absolute ramification index three,
since units of depth greater than six are squares. Thus $j=1$ or $5$.

At jump $1/3$ the quartic line field has different exponent four by
the permutation conductor. It is isomorphic to the field $B$ of
Section~\ref{w44:sec:oddquartic}. To see this, the minimal Eisenstein
polynomial of a prime $s$ has linear coefficient of valuation one by
differentiation. Thus $s^4+2(1+s)$ has valuation at least six in the
extension valuation. The nearest root has contact at least two by
subtracting the different exponent four, strictly past the maximum
distinct-root contact $4/3$. The resulting field inclusion is an
equality. The inducing break is $4y'-1\ge5$, so
Corollary~\ref{w44:cor:quartichigh} applies.

At jump $5/3$ we have $y>5/3$. The inducing break is $4y'-5$ and the
low breaks are at most $9/8$. For $y'\ge2$ strict twisting applies.
The remaining case $y'=7/4$ is Proposition~\ref{w44:prop:later}.

\subsection{The projective wild group}
Suppose now there is no nontrivial system of imprimitivity.
Let $G$ be the finite linear wild image. Any noncentral characteristic
abelian subgroup would give a system of imprimitivity by its weight
spaces. Thus $G$ has nilpotence class two, since in class $c\ge3$ the
term $\gamma_{c-1}(G)$ in the lower central series is abelian,
characteristic and noncentral. Commutators are scalar fourth roots of
unity by determinants. Squares commute with one another and hence
generate a central subgroup. Consequently
\[
      P=G/Z(G)\simeq\F_2^4
\]
with its perfect alternating commutator pairing. Indeed the character
vanishes off the center by conjugation, so orthogonality gives
$|P|=4^2$. The commutator form is perfect by the definition of the
center and takes values in the signs since squares are central.

If tame inertia fixes a nonzero subspace pointwise in $P$, the fixed
space is Frobenius stable. After taking an odd power of Frobenius its
action has two-power order and fixes a nonzero vector. A lift of this
projective vector is an intertwiner for a ramified quadratic
self-twist over the resulting odd unramified extension. Indeed conjugation
preserves its line, its square is scalar, and the perfect pairing
detects a nontrivial sign on wild inertia. Its two eigenspaces give
the preceding two-block argument.

Otherwise the odd cyclic tame action on $P$ has order $e=3$ or $5$.
In fact the nontrivial irreducibles of dimension two have order three,
dimension three would leave a fixed line, and a four-dimensional
irreducible must be self-dual, forcing order five rather than fifteen.
The projective centralizer of $P$ is $P$ itself. A centralizer acts
by a character on the lifts, the character is realized by the
commutator pairing, and Schur's lemma handles the remaining linear
centralizer. After a tame extension by $t^{1/e}$, projective inertia
is therefore $P$. Take an unramified extension of odd degree killing
the odd part of the order of the remaining residue action. Write
$T$ for this tame extension of $F$. It has odd degree. The projective
image over $T$ is a two-group normalizing $P$.

There is an invariant Lagrangian in $P$ for this two-group. Take a
fixed vector and then a fixed line in its perpendicular modulo that
vector. The inverse image of a Lagrangian in $G$ is abelian, and
its weight spaces are four lines permuted transitively by $P$, by
the perfect pairing. Thus over $T$ we have a totally ramified
quartic line field $B'/T$ and an inducing line $\chi$ for $V|_{W_T}$.
After a further unramified extension to remove all projective residue
action, this becomes the biquadratic field fixed by the Lagrangian.
Such an enlargement preserves each break and the Herbrand function.
For a Galois element $g$ of this biquadratic field, the quotient
$\chi^g/\chi$ on wild inertia is the commutator character on the
Lagrangian paired with the corresponding coset of $g$ in $P$.
All subsequent arguments measuring jumps may use this enlargement,
and any Lagrangian when only an impossibility is to be established.

\subsection{Bounding a single jump}
Suppose $P$ has a single jump $j$ over the tame field, and put
$\tau=ey$. This upper jump is a positive integer, by the character
description over unramified constants. As in the permutation case
above, $j$ is odd, $j<2e$ and $e\nmid j$. Indeed a grade of index
divisible by $e$ carries trivial tame action, impossible for a
nonzero graded quotient of this fixed-point-free semisimple action.
The projective quotient kills the last scalar group, so $j<\tau$.
The field $B'$ and the extension over it cut out by the Lagrangian
both have the one jump $j$ over unramified constants. In particular
\[
        b=\operatorname{br}(\chi)=4\tau-3j,\qquad
        \operatorname{br}(\chi^g/\chi)=j\quad(g\ne1).
\]
Since $g(u)/u\in U_{B'}^{2j}$ for $u\in U_{B'}^j$, this forces
$b\ge2j$.

We give an upper bound as well. If $M/N$ is ramified quadratic of
jump $j$ with involution $g$, and a character $\rho$ of $M^\times$
satisfies $\operatorname{br}(\rho^g/\rho)\le k$ for a nonnegative
integer $k$, then $\rho$ agrees with the norm pullback of a character
of $N^\times$ on $U_M^{j+k+1}$. Indeed a norm-one element of this
subgroup is $g(v)/v$ by Hilbert 90. Write $v=a+b'\pi$ with
$a,b'\in N$ and $\pi$ a prime of $M$. Unless $b'=0$,
\[
 v_M(g(v)/v-1)=j+v_M(b'\pi)-v_M(v).
\]
Thus $a$ dominates and $v/a\in U_M^{k+1}$. This proves triviality
of $\rho$ on the norm kernel there. The character of the norm image
extends to $N^\times$ by divisibility of $\mathbf C^\times$ and
openness of the norm image of the unit subgroup.

Apply this observation to a quadratic intermediate field
$B'/A'/T$ after the unramified enlargement. Both quadratic steps have
jump $j$. There is a character $\mu$ on $A'$ with
$\chi=(\mu\circ N_{B'/A'})\gamma$ for $\operatorname{br}(\gamma)\le2j$.
For the nontrivial $h$ of $A'/T$, the pullback of $\mu^h/\mu$ has
break at most $2j$, by lifting $h$ to $B'$ and taking the quotient.
Thus $\operatorname{br}(\mu^h/\mu)\le3j/2$ by the quadratic
Herbrand function. The observation a second time shows that $\mu$
agrees with a pullback from $T$ above $j+\lfloor3j/2\rfloor$.
After restriction to $B'$, $\chi$ therefore agrees with a
pullback from $T$ above $4j$. If $b>4j$, the break $b$ must be
$4a-3j$ for an integral break $a$ over $T$. This would make
$\tau=a$, impossible because $e$ is odd and $y$ is nonintegral.
Together the bounds give
\[
                    5j\le4ey\le7j.
\]

The following are all surviving possibilities, using also that $j$
is odd and $e\nmid j$.
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
$e$ & $y=3/2$ & $y=7/4$ & $y=9/4$\\
\midrule
$3$ & none & none & $5$\\
$5$ & none & $7$ & $7,9$\\
\bottomrule
\end{tabular}
\end{center}
In each instance $9e/8<j\le b/2$. Return to the odd-degree
field $T$ and its invariant Lagrangian. The low breaks over $B'$
are at most $9e/8$ since the first permutation jump is later.
Twisting the inducing line by $\eta|_{B'}$ gives break
$4ey'-3j\ge b$. Strict twisting over $B'$ and induction in dimension
zero now give one. Equation~\eqref{w44:eq:tame-four} and the square
identity finish the descent.

\subsection{Two distinct jumps}
For $e=5$ the tame action is irreducible, so there is only one jump.
For $e=3$ every nonzero graded piece has dimension at least two.
The same character argument excludes multiples of three and even
jumps, so the only possible pair is $1,5$. In particular $\tau>5$.
The last ramification plane $A$ of $P$ is invariant under the
original Weil group. If it is isotropic then it is an invariant
Lagrangian, giving a four-line system already over $F$, contrary to
our primitive case. Thus $P=A\perp A^\perp$ with two nondegenerate
planes.

Over the unramified enlargement choose a Lagrangian spanned by one
line in each plane. Its biquadratic field has upper jumps $1,5$,
hence lower jumps $1,9$. A nontrivial element $g$ in the last
permutation group pairs nontrivially with the line in $A$. The
quotient $\chi^g/\chi$ has break nine over the biquadratic field,
since the last group on restriction is the intersection with $A$
and $\Psi_{B'/T}(5)=9$. As before this forces the inducing break
to be at least eighteen. But
\[
          \Psi_{B'/T}(\tau)=9+4(\tau-5)=4\tau-11\le16.
\]
This contradiction excludes two jumps and completes the proof of
Proposition~\ref{w44:prop:four-local}.

\section{An extra range for twists of a high line}\label{w44:sec:shift}
We need a variation estimate when a low virtual factor has trivial determinant. We give the argument with explicit depths. The general question about the gamma filtration is \cite[Question~4.10]{w38:DH}. We do not assume that conjecture.

\begin{theorem}\label{w44:thm:shift}
Let $K$ be a nonarchimedean local field. Let $V$ be a virtual class of finite image, dimension zero and determinant one, with all breaks at most $x\ge0$. Let $\gamma,\theta$ be lines of respective positive integral breaks $m,s$. Suppose
\[
                 3s\le2m,\qquad 2x+s<2m .
\]
Then $W_K(V\gamma\theta)=W_K(V\gamma)$.
\end{theorem}

\begin{proof}
Choose $A,C\in K^\times$ for a fixed additive character $\psi$ so that
\[
 \gamma(1+z)=\psi(Az)\quad(v_K(z)>m/2),\qquad
 \theta(1+z)=\psi(Cz)\quad(v_K(z)>s/2).
\]
Such choices follow from additive duality on the last half of the unit filtration. Their valuations are $c_\psi-m-1,c_\psi-s-1$ when $\psi$ has conductor ideal $\mathfrak p_K^{c_\psi}$. Put $a=C/A$, of valuation $m-s$.

Use integral induction of dimension-zero classes within the finite quotient cutting out $V$ as in the proof of \cite[Th.~1.1]{w42:I}. Thus $V$ is an integral sum of terms $\Ind_{L/K}(\lambda-\one)$ inside this quotient. Recall the reduction. Apply Brauer induction to the trivial character, tensor with the given virtual class, and express each restriction on an elementary subgroup in terms of monomial irreducibles. Subtract their dimensions there. Each resulting permutation difference is a sum of induced line differences by a subnormal chain of prime cyclic indices in the nilpotent elementary subgroup. We use the quotient by the common kernel of the constituents, so all permutation breaks are bounded by $x$.

Write $e=e(L/K)$, $\Psi=\Psi_{L/K}$ and set
\[
 b=\Psi(m),\quad u=\Psi(x),\quad h=e(m-s),\qquad
 b-u=e(m-x)>es/2.
\]
The equality uses the final affine segment of $\Psi$. Use $\Gamma=\gamma\circ N_{L/K}$ and $\Theta=\theta\circ N_{L/K}$. The break of $\Gamma$ is $b$ since $m>x$ and the group at $m$ fixes the cosets. The break of $\lambda$ is at most $u$. The additive character $\psi_L=\psi\circ\operatorname{Tr}_{L/K}$ has $\psi_L(A\,\cdot)$ of conductor ideal $\mathfrak p_L^{b+1}$ by the different formula. We claim
\begin{equation}\label{w44:eq:shiftline}
 \frac{W_L(\lambda\Gamma\Theta)/W_L(\Gamma\Theta)}
      {W_L(\lambda\Gamma)/W_L(\Gamma)}
                   =\lambda(1+a)^{-1}.
\end{equation}
The break of $\Theta$ is at most $\max(u,b-h)<b$. For $s>x$ it equals $b-h$ by the final affine segment, and for $s\le x$ it is at most $u$. For $v_L(z)>es/2$ we have
\[
                    \Theta(1+z)=\psi_L(Cz).
\]
Indeed the terms of degree at least two in the norm expansion have $K$-valuation greater than $s$, and the trace has valuation greater than $s/2$. Similarly $\Gamma(1+z)=\psi_L(Az)$ for $v_L(z)>em/2$.

First suppose $b\le es$. Then $b\le2h$ by $3s\le2m$, and $u<b/2$ since $b-u>es/2$. Thus $\lambda$ is trivial at $1+a$ and the break of $\Theta$ is at most $b/2$. In both Tate sums for $\Gamma$ and $\Gamma\Theta$, with or without $\lambda$, summing on $1+\mathfrak p_L^{\lfloor b/2\rfloor+1}$ selects the same unit class modulo $U_L^{\lceil b/2\rceil}$. The $\lambda$ weight is constant there and the exterior factors cancel in the double quotient. This gives \eqref{w44:eq:shiftline}.

Suppose $b>es$. Put
\[
 l=\max(\lfloor b/2\rfloor+1,\lfloor u\rfloor+1),\qquad r=b+1-l .
\]
Then $l>es/2$, $r>es/2$, and $l+r=b+1$. With multiplier $A$ the Tate sums for $\Gamma$ and $\lambda\Gamma$ have respective weights
$\Gamma(v)^{-1}\psi_L(Av)$ and $\lambda(v)^{-1}\Gamma(v)^{-1}\psi_L(Av)$ on the units. The exterior factor contributed by $\lambda$ is the same before and after twisting. Orthogonality over $U_L^l$ selects the unit class $v_*\bmod\mathfrak p_L^r$ characterized by
\[
       \Gamma(1+z)=\psi_L(Av_*z)\qquad (v_L(z)\ge l).
\]
Comparing on the common deeper subgroup with the norm calculation gives
\[
            v_L(v_*-1)\ \ge\ d=\min\{r,b-\lfloor em/2\rfloor\}.
\]
The corresponding class for $\Gamma\Theta$ is $v_*+a$. We use the multiplicative translation $v\mapsto(1+a)v$. The required precision follows from
\[
                   h+d+r>b,\qquad h+d\ge r.
\]
For the first inequality, $h+2r>b$ since $2r>es$ and $b\le em$. Also $h+r>em/2$ since $r>es/2$ and $s<m$. The second follows by integrality and $2r\le b+1$.

The translation therefore carries the first surviving class onto the second. Dividing the translated weight by the old one gives a constant times
\[
              \Theta(v)^{-1}\psi_L(Cv).
\]
This expression is constant on the first class. Indeed on replacing $v_*$ by $v_*(1+z)$ with $v_L(z)\ge r$, its variation is
$\psi_L(C(v_*-1)z)=1$ by the first inequality. The additional weight $\lambda^{-1}$ contributes exactly $\lambda(1+a)^{-1}$. Cancelling the common nonzero factors proves \eqref{w44:eq:shiftline}.

Induction in dimension zero now multiplies the right sides of \eqref{w44:eq:shiftline} with the original integral multiplicities. By the determinant formula for an induced difference, $\det\Ind_{L/K}(\lambda-\one)$ on $K^\times$ is $\lambda|_{K^\times}$. Thus the product is $\det V(1+a)^{-1}=1$. The fact that the same $1+a$ lies in the ground field for every inducing term is essential here.
\end{proof}

\begin{center}
\small
\begin{tabular}{@{}cccc@{}}
\toprule
$m$ on the tame cubic & $x$ & largest $s$ used & $2m-2x-s$\\
\midrule
$4$ & $27/8$ & $1$ & $1/4$\\
$5$ & $27/8$ & $3$ & $1/4$\\
$6$ & $27/8$ & $4$ & $5/4$\\
\bottomrule
\end{tabular}
\end{center}

\section{Reduction to eleven line tests}\label{w44:sec:eleven}

We keep the notation $T_n$ of Mixed and put $R=F(\pi)$ with $\pi^3=2$. For a field $K$ over $F$ write $r_K(\gamma)=W_K(D|_K\otimes\gamma)$. For $K=T_n$ this is the notation $r_n$ of Signs. When $K=R$ we use the factor on the induction to $F$ interchangeably by induction in dimension zero.

\begin{theorem}\label{w44:thm:eleven}
To finish the direct arithmetic sign comparison for an octic $X$ it suffices to prove $r_K(\gamma)=1$ in the following eleven tests. No monomial automorphic comparison is needed for this implication.
\begin{enumerate}
\item Seven lines of break two over $T_n$ for $1\le n\le4$, one per Frobenius orbit of nonzero leading digits of exact degree $n$.
\item Two lines of break four and two of break five over $R$. In terms of $a=1+\pi$, at break four use exponents $1,3$ modulo four for $\gamma(a)$ written as a power of $\zeta_8$. At break five use exponents $0,1$ modulo two.
\end{enumerate}
These comparisons suffice for every test of rank at most four, including the predicted correction at $(4,5)$.
\end{theorem}

\subsection{The cubic line groups}
Modulo $U_R^7$ the units have generators
\[
 a=1+\pi,\qquad b=1+\pi^3,\qquad c=1+\pi^5,\qquad d=1+\pi^6
\]
of orders $8,2,2,2$. Indeed $a^2$ and $a^4$ have initial grades two and four, and the six grades occur once. For $b$ we have $b^2=9\in U_R^7$. We omit unramified factors, whose effects cancel on the virtual products. The pullback of the binary weak character has value $-1$ at $a$ and $b$, by their norms $3$ and $27$, and is trivial at $c,d$.

A rank-three irreducible of Swan four or five is induced from a line of that break over $R$. The wild-weight argument in Section~\ref{w44:sec:deepquartic} applies verbatim, including the assertion that the cubic field is isomorphic to $R$. By Signs \S7 we can multiply an inducing line by the binary weak pullback. By Theorem~\ref{w44:thm:shift} we can also multiply by any line of break at most $1,3,4$ at respective breaks $4,5,6$. Indeed $D_R$ has largest break $27/8$ and trivial determinant. At four this leaves the two odd exponents on $a$ modulo four. At five the value at $c$ is $-1$, and only the parity at $a$ remains. At six the value at $d$ is $-1$, and only the sign at $c$ remains.

\subsection{Removing the two break-six classes}
Let $\eta$ be a ground line of break two. Its restriction $\eta_R$ has break six and value one on $c$ by the norm $1+2^5$. Tame restriction as in \eqref{w44:eq:tame-four} gives
\[
                     r_R(\eta_R)=r_F(\eta)^3=r_F(\eta).
\]
We produce the second class using the quartic field $B'=F(s)$ defined by
\[
                        s^4+4s+2=0.
\]
Its different exponent is eight, and the three nonzero root differences have valuation $2/3$ in the ground valuation. Indeed they solve
$Z^3+4sZ^2+6s^2Z+4s^3+4=0$, whose intermediate coefficients lie above the single Newton edge. The denominator three forces transitivity on the other roots over $B'$. Thus the permutation representation is $\one+\Sigma$ for an irreducible cubic of Swan five. Write $\Sigma=\Ind_{R/F}\lambda$ as above. Its inducing line has break five and value $-1$ at $c$. Since $\eta|_{B'}$ has break $4\cdot2-5=3$, Proposition~\ref{w44:prop:later} gives
\[
         1=r_{B'}(\eta|_{B'})=r_F(\eta)\,r_R(\eta_R\lambda).
\]
Both break-six classes are thus decided by the same line sign over $F$.

\begin{proof}[Proof of Theorem~\ref{w44:thm:eleven}]
Start with the direct comparison through level one and the strict bound above $9/4$. In the intervening range, the rank-two tests of nonintegral slope are covered by Proposition~\ref{w44:prop:quadratic-twist}. The nonintegral quartic tests are covered by Propositions~\ref{w44:prop:quarticall} and \ref{w44:prop:four-local}. The nonintegral cubics were just reduced to four lines. It remains to account for slope two.

Use Signs \S7 to write such a test as induction from $T_n$ of a break-two digit line times a residual representation of smaller slope. Residual slope at most one gives a power of the line factor, leaving the seven digit orbits. A higher residual of rank two has Swan three and is covered by Proposition~\ref{w44:prop:quadratic-twist}, also for $n=2$. For rank four we have $n=1$ and use Proposition~\ref{w44:prop:four-local} with the break-two multiplier. A rank-three higher residual requires $n=1$ and gives precisely the break-six cubic calculation above. This exhausts the possible ranks.
\end{proof}

\subsection{Simultaneous symmetries and the residual list}
We count also the fixed octic rows so as to avoid the automorphic induction comparison of Signs \S8. We retain only the equivariance in its first paragraph. This follows from recognition by the five readings through level one, moving the weak twist from the first to the second slot in the split and arithmetic factors, and the digit-twist invariance of Signs \S7. It uses the local split formulas, with the same lower-rank inputs as the original construction.

Write the label as the five exponents of $\zeta_{16}$ on $g_1,g_3,g_5,g_7,g_9$. By Signs \S9 we can twist the octic by $\xi$, substituting $T/(1+T)$, and multiply all exponents by the same odd $u\bmod16$ if we also conjugate the test. This action on our test list is particularly small. A leading digit of a break-two line is unchanged by odd powers. At cubic break five only parity is retained. At cubic break four the two residues are multiplied by $u\bmod4$.

\begin{table}[ht]
\centering\small
\caption{Sufficient comparisons after simultaneous conjugation. The first row includes the fixed octics. The second uses the separate induction result in Signs \S8.}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Octics retained & Rows & Unramified & Cubic $4$ & Cubic $5$ & Total\\
\midrule
All & 46 & 322 & 72 & 92 & 486\\
Nonfixed only & 34 & 238 & 56 & 68 & 362\\
\bottomrule
\end{tabular}
\end{table}

To reproduce the enumeration take the $256$ primitive characters, the seven irreducible binary polynomials of degrees one to four with constant one, and the four cubic exponents. For each unused pair mark the union of its eight odd powers and their octic twists. The script \file{check\_local.py} verifies disjointness and coverage of all $2{,}816$ pairs. It also enumerates the full cubic unit group in the ring with $\pi^3=2$ and checks the column reductions. The file \file{local\_cases.csv} lists representatives. The rows record proof obligations, without any assumed sign values. In particular the argument up to this point does not give a local proof for the whole list.

\clearpage
\section{An arithmetic calculation on 212 octic families}\label{w44:sec:monomial-local}\label{route:44:14}

We now evaluate the eleven tests on a collection of explicitly induced octics. The computation uses finite rings, traces, determinants and sums in $\mathbf Z[\zeta_{16}]$. The two sides of each equality are evaluated separately. The argument does not use the global comparison in the subsequent sections.

\begin{theorem}\label{w44:thm:certified}
For each octic in the $212$ unramified families of Table~\ref{w44:tab:inducing}, the eleven line identities in Theorem~\ref{w44:thm:eleven} hold. Together with the preceding arithmetic results this proves the desired sign comparisons for those families. On the remaining $44$ families at most $174$ comparisons suffice.
\end{theorem}

\subsection{Input fields}
For a row of the table put $P(T)=1+\sum_{i\in I}T^i$, let $g$ be the least odd index in $I$, and put
\[
             L=F(b),\qquad b^8=-2P(b).
\]
We take all lines $\alpha$ of break $9-g$ with $\alpha(b)=1$ and form $X'=\Ind_{L/F}\alpha$. We center $X'$ by an unramified twist. In the calculations we can do so by removing the prime determinant power.

\begin{table}[ht]
\centering\small
\caption{The columns count inducing lines and newly distinguished unramified octic families in the order of evaluation. The last column uses the four measured probe values.}\label{w44:tab:inducing}
\begin{tabular}{@{}lrrrr@{}}
\toprule
$I$ & Last permutation break & $9-g$ & Lines & New families\\
\midrule
$1$ & $1/7$ & 8 & 128 & 128\\
$3$ & $3/7$ & 6 & 32 & 32\\
$2,3$ & $1/2$ & 6 & 32 & 16\\
$2,3,4$ & $1/2$ & 6 & 32 & 16\\
$5$ & $5/7$ & 4 & 8 & 8\\
$4,5$ & $5/7$ & 4 & 8 & 8\\
$7$ & $1$ & 2 & 2 & 1\\
$4,7$ & $1$ & 2 & 2 & 2\\
$6,7$ & $1$ & 2 & 2 & 0\\
$4,6,7$ & $1$ & 2 & 2 & 1\\
\midrule
Total & & & 248 & 212\\
\bottomrule
\end{tabular}
\end{table}

Here are details verifying the breaks. For $f(Z)=Z^8+2P(Z)$, the coefficient of $Z^i$ in $f(b+Z)$, $i>0$, has valuation
\[
 v_i=\min_{j\in I\cup\{8\},\ j\ge i}
 \left(j-i+8\left(v_2\binom ji+{\bf1}_{j\ne8}\right)\right)
\]
in $L$. There is no tie because the residues modulo eight are distinct. Thus $v_1=7+g$ is the different exponent and
$\kappa=\max_{i\ge2}(v_1-v_i)/(i-1)$ is the largest contact between $b$ and a distinct conjugate, by the Newton polygon. The last permutation break is $(v_1+\kappa)/8-1$. To recall the latter formula, pass to the Galois closure over the maximal unramified base. For a nontrivial coset of the stabilizer, evaluation of its prime polynomial gives the average of the ramification numbers in that coset as the contact of the conjugate primes downstairs. Indeed for a top prime $z$ take its Eisenstein polynomial over the field fixed by the stabilizer and evaluate at $\sigma z$. Comparing with the conjugate polynomial, the constant coefficient, a prime of the fixed field, gives the least valuation, since the higher coefficient differences are multiplied by positive powers of $z$. Factoring the polynomial gives the sum over the coset. At the final lower index $\ell$ a coset attaining that index therefore has contact $1+\varphi_H(\ell)$, where $H$ is the inertia stabilizer and $\varphi_H$ its Herbrand function. This is the largest contact, by the lower filtration on the cosets. It is $1+\Psi_{L/F}(t)$ at the last upper permutation break $t$. On the last affine segment $\Psi_{L/F}(s)=8(s+1)-1-v_1$, giving the stated formula.

In particular $\Psi_{L/F}(9/8)=9-g$ strictly beyond the last permutation break. Every constituent of $X'$ has slope $9/8$ by restriction to the last acting upper group. Swan integrality forces irreducibility. There are $2^{8-g}$ choices of the unit character. For this enumeration one can use the binary polynomial units through degree $9-g$. Carries in positive degrees first cost nine or more, and $2\equiv b^8\bmod b^9$.

\subsection{Permutation contribution}
Write $Q=\Ind_{L/F}\one$, and let $Y$ be the induction from $K$ of the line $\gamma$ in a column of Theorem~\ref{w44:thm:eleven}. The fields $K,L$ are linearly disjoint, since $K$ is unramified or totally ramified cubic. Put $C=KL$ and write subscripts for restriction. The projection formula gives
\[
 \frac{W_F(X'Y)}{W_F(QY)}
          =\frac{W_C(\alpha_C\gamma_C)}{W_C(\gamma_C)} .
\]
All trace characters are taken from $\psi_F(x)=\exp(2\pi i\{x/2\}_2)$, where braces denote the dyadic fractional part. The center of the virtual difference is the restriction of $\alpha$ to $F^\times$. For $w=\Sw(Y)$ the normalized reading of the centered octic is consequently
\begin{equation}\label{w44:eq:raw}
 \underbrace{\alpha(2)^{-w}\frac{W_C(\alpha_C\gamma_C)}{W_C(\gamma_C)}}_{\text{raw reading}}
 \cdot\underbrace{\frac{W_F(QY)}{W_F(Y)^8(\det Q)(2)^w}}_{\text{permutation contribution}} .
\end{equation}
We have $\alpha(2)=\alpha(-1/P(b))$. Below permutation break one the second factor is one by stability across level one, after removing the unramified determinant. This uses the arithmetic restriction theorem of \cite{w44:E}.

At permutation break one write $P=1+c_4T^4+c_6T^6+T^7$. The weak digits of $Q$, counted with the zero digit, are the eight solutions of
\[
                     d^8+c_6d^4+c_4d^2+d=0 .
\]
Indeed over unramified constants the norm of $1+b[z]$ has first digit
$z^8+c_4z^4+c_6z^2+z$. The trace annihilator equation, raised to the eighth power, is the displayed equation. The restriction of a weak digit line has break at most one since $\Psi_{L/F}(1)=1$. Its value on $b$ is one since $N(b)=2$. Frobenius reciprocity now supplies eight distinct lines over unramified constants containing the roots. Each has multiplicity one, and the action of Frobenius on the corresponding weight spaces gives the usual digit inductions up to unramified twists. On normalizing the prime determinants these twists cancel. Thus the permutation contribution is the product of the centered digit factors for
\[
          P_Q(T)=\prod_d(1+dT)=1+c_6T^4+c_4T^6+T^7.
\]
Here we evaluate even the higher degree digit products directly, without a rank-seven correspondence.

\subsection{Raw sums and label recovery}
We give the details needed to reproduce \eqref{w44:eq:raw}. For an unramified column use the polynomial $p$ specified by its binary mask, lifted with coefficients zero and one. In the unramified ring let $S$ be its root. Choose the line trivial on the prime and residue roots with
\[
             \gamma(1+2u)=i^{\operatorname{Tr}(S(u-u^2))}.
\]
The exponent is additive modulo four for the law $u+v+2uv$, and the leading digit is $\bar S$. For a cubic column take $\gamma(\pi)=\gamma(1+\pi^3)=\gamma(1+\pi^6)=1$, $\gamma(1+\pi)=\zeta_8^j$ with $j$ as listed in Theorem~\ref{w44:thm:eleven}, and $\gamma(1+\pi^5)=-1$ exactly at break five.

Write $z=b$ in the unramified case and $z^3=b$ in the cubic case. Set $e=8,G=g$ or $e=24,G=3g$, respectively. Then $z^e=-2P(z^{e/8})$ and the absolute different exponent is $e+G-1$. If the line upstairs has break $m$ the Tate multiplier is $z^{-m-G}$. In the unramified high tests $m=16-g$. In the cubic tests of break $j$ we have $m=8j-3g$ by the tame change of index and the last affine segment. The exterior factor of the quotient is one since the norm of $z$ to $L$ is $b$ in the cubic case and $b^{[K:F]}$ otherwise.

For the four label probes use unramified fields of degrees $1,2,3,3$ and weak digits the inverse roots of their indicated polynomials. Divide the sum for $\alpha_C$ times the weak pullback by the sum for $\alpha_C$. Both have break $m=9-g$. In fact the weak pullback has break at most $\Psi_{L/F}(1)=8-g$. The exterior weak value is one. Unramified restriction and induction cancel the standard phases and permutation signs as in Arithmetic (4), giving precisely the four readings. We recover $H$ by the four-probe table of Split and hence $A_H$.

In all these sums, put $l=\lfloor m/2\rfloor+1$ and $r=m+1-l$. For the line $\rho$ on $C$, find the unique unit class $v\bmod U^r$ satisfying
\[
       \rho(1+s)=\psi_C(z^{-m-G}vs)\qquad (s\in\mathfrak p_C^l).
\]
Testing the additive basis of each grade from $m$ down to $l$ determines one residue digit at a time. Evaluate
$\rho(u)^{-1}\psi_C(z^{-m-G}u)$ on the lifts of $v$ modulo $U^l$ and sum. This is the Tate sum with the common positive factor removed. There are one or $|k_C|$ terms. The quotient is found by exact shifts of the integral basis of $\mathbf Z[\zeta_{16}]$. The script checks uniqueness of the stationary digits and the squared length of the vector of coefficients.

For clarity we record how the two norm calculations are implemented.
\begin{itemize}
\item In the unramified case, for the generator $1+S^i b^j$, compute the norm down either side by the elementary symmetric functions of the $i$th powers of the conjugates of $S$, or the $j$th powers of the conjugates of $b$. Newton identities compute these over the integers. A coefficient unit has eighth-power norm to the unramified field, hence is killed by the line there.
\item In the cubic case the norm of $1+z^j$ to $L$ is $1+b^j$ for $3\nmid j$, and $(1+b^{j/3})^3$ otherwise. To the cubic field compute the determinant on $1,z,\ldots,z^7$ using $z^8=-\pi P(z^3)^{1/3}$. The cube root with constant one exists by recursive division by three. Each substitution gains a power of $\pi$. Modulo $8=\pi^9$ we discard monomials $\pi^i z^j$ for $8i+j\ge72$. This exceeds the needed precision modulo $\pi^7$.
\end{itemize}
The additive traces are Newton power sums, with negative powers obtained from the same monic equation divided by powers of $z$.

\subsection{Independent lower calculation}
For the unramified test with residue size $q$ put
$u_S=(S^{q-1}-1)/2$. Write $A=1+a_1T+a_2T^2+\cdots$. The exponent of the product $J_Y(A)$ modulo sixteen is
\begin{equation}\label{w44:eq:lowerline}
       8a_1\operatorname{Tr}(u_S)
          -4(a_1-2a_2)\operatorname{Tr}(S^{-1}).
\end{equation}
Indeed in the conductor-three Tate sum the stationary class is $S(1+2u)$. After removal of its constant phase the summand is $i^{\operatorname{Tr}(Su^2)}$. A weak digit $d$ adds its value on $S$ and the linear sign on $u$. Complete the square by translation by $d/S$ with any integral lift of $d$. The extra power of $i$ is $-\operatorname{Tr}(d^2/S)$. The weak value on $S$ is the sign with exponent $\operatorname{Tr}(d u_S)$ modulo two. After summing through the residue orbits, the sum of the lifted squares modulo four is $a_1-2a_2$ by elementary symmetric functions. This computation in the tensor product of the two unramified rings handles common residue subfields as well. Both sides of the unramified induction signs have even test break.

For the cubic test, factor $A$ into digit orbits. For a factor of degree $n$ take the unramified degree-$n$ extension of $R$ and divide the weakly twisted Tate sum there by the untwisted one. The induction sign $(-1)^{(n-1)j}$ cancels the centering sign of the digit probe. In the two sums use units $1+\pi u+\pi^2 v$ with lifted residue coefficients. Orthogonality over $U^3$ fixes the constant coefficient one. At break four it fixes $\bar u=d$ and leaves $\bar v$ free, where $d$ is the twisting digit, zero for the untwisted sum. At break five it gives $\bar u=j_0+1$ modulo two and $\bar v=d$, where $\gamma(1+\pi)=\zeta_8^{j_0}$. These equations follow by evaluating the three grades starting at $1+\pi^3$, using $(1+\pi)^4\equiv1+\pi^4+\pi^5\bmod\pi^6$. The weak digit reads $\bar u^3+\bar u\bar v$ by the tame norm. Compute the other character by the unramified norm, the determinant of multiplication modulo $4$. The additive exponent modulo sixteen is $12\operatorname{Tr}(u)$ at break four and $12\operatorname{Tr}(v)$ at break five.

\begin{proof}[Proof of Theorem~\ref{w44:thm:certified}]
The script \file{monomial.py} forms the ten fields in the indicated order and enumerates all $248$ inducing characters. It computes the four readings and the raw quotients. Independently \file{lower\_values.py} computes the digit products, once with $P_Q$ if required and once with $A_H$. In each of the $248\cdot11=2{,}728$ comparisons the sum of the raw and permutation exponents equals the exponent for $A_H$ modulo sixteen. The readings give $212$ distinct labels. Dropping the permutation term fails in eight comparisons, all with last permutation break one. The result uses the corrected values throughout.

Applying Theorem~\ref{w44:thm:eleven} and deleting these labels from the simultaneous comparison list leaves $119$ unramified line entries and $21+34$ cubic entries. They occupy $17$ representative octic rows. This gives the upper bound $174$. The table \file{after\_tate.csv} retains the fixed rows. Section~\ref{w44:sec:fixed-local} treats those rows arithmetically.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1pt,y=1pt,font=\small]
\fill[sea] (0,44) rectangle (286.2,63);
\fill[rust] (286.2,44) rectangle (345.6,63);
\node[white] at (143,53) {$212$ families evaluated};
\node[white] at (316,53) {$44$};
\node[anchor=west,ink] at (0,77) {Octic families before symmetry reduction};
\fill[ink] (0,0) rectangle (236.36,18);
\fill[sea] (236.36,0) rectangle (278.07,18);
\fill[rust] (278.07,0) rectangle (345.6,18);
\node[white] at (118,9) {$119$};
\node[white] at (257,9) {$21$};
\node[white] at (312,9) {$34$};
\node[anchor=west,ink] at (0,31) {Comparisons before quadratic induction};
\end{tikzpicture}
\caption{The lower bar counts unramified lines, cubic lines of break four and cubic lines of break five, in that order. The bars have different denominators. Section~\ref{w44:sec:fixed-local} removes a further $60$ comparisons.}
\end{figure}

\section{Inducing the octic from a weak quadratic field}\label{w44:sec:fixed-local}

\begin{proposition}\label{w44:prop:fixed-local}
All eleven comparisons hold on the fixed families by arithmetic induction. Combined with Section~\ref{w44:sec:monomial-local}, this gives a direct comparison on $218$ families and leaves at most $114$ comparisons on $38$ families.
\end{proposition}

\subsection{Reading a quadratic induction}
By the self-twist argument of Signs \S8 write $X=\Ind_{B/F}V$, where the quadratic character of $B/F$ is $\xi$ times an unramified sign $(-1)^\epsilon$. Here $V$ has rank four and Swan five. Take a prime $\beta$ whose inverse satisfies
\[
 v^2-v=-1/2+\epsilon,\qquad \operatorname{Tr}(\beta)=N(\beta)=2/(1-2\epsilon).
\]
Center $V$ at $\beta$, preserving the unramified family of $X$. Transport $V$ at length two to $V_0$ over $B_0$ with prime $\beta_0$, using $v_0^2-v_0=1/t_0+\epsilon$. Let $K$ be the inverse unit character of the rank-one Fourier transform of $V_0$. Put
\[
 K(g_4)=(-1)^a,\qquad K(g_3)=(-1)^b,\qquad K(g_5)=-1.
\]
The stationary polynomial is $1+aT+bT^2$ by Arithmetic (5) with five in place of nine. In particular $\det V$ has weak digit $a$.

In both characteristics the restricted weak line of digit $d$ has digit $d+\sqrt d$, since the norm on the first unit grade is $z+z^2$. On the prime its value is $(-1)^{\epsilon\operatorname{Tr}d}$. Thus the reading of the induction at the probe $f_d$ is
\[
 (-1)^{\epsilon\operatorname{Tr}d}
 K\left(\prod_\sigma(1+(d+\sqrt d)^\sigma T)\right).
\]
The product uses the original orbit length. Indeed take the quotient with the standard root over the unramified extension. Induction constants cancel and the unramified sign is raised to the odd Swan five. The prime-one weak twist quotient transfers at length two since the twisted difference has trivial determinant. Centering the induction preserves the readings.

For the four probes of Arithmetic the products inside $K$ are $1,g_2,p'_3,p'_3$ respectively, as the two cubic orbits map to the nonzero trace-zero orbit. The extra signs are first-coefficient characters. The probe identities of Arithmetic give
\[
 H_X(g_8)=1,\qquad H_X(g_7)=H_X(g_6)=K(g_4),\qquad
 H_X(g_5)=K(g_4)K(g_3).
\]
In the last identity the sign from $H_X(g_9)$ cancels that from $K(g_5)$ in $p'_3=g_2g_3g_5\bmod T^6$. Thus
\begin{equation}\label{w44:eq:fixedA}
 A_X=1+aT^2+aT^3+(a+b)T^4 .
\end{equation}
The six missing fixed labels in \file{after\_tate.csv} all have $H_X(g_7)=1$. We need only $a=0$. Now $\det V$ is trivial and the induction is centered since the permutation determinant occurs to the fourth power.

\subsection{The weak comparison over the quadratic field}
Write $\omega$ for the prime-one weak line over $B$ with digit one. Put
\[
 S=\begin{cases}4\one,& b=0,\\
             2\one+2\omega,& b=1.\end{cases}
\]
Then $V-S$ has rank zero and trivial determinant. For every test $U$ of pure slope at least two over $B$ we have
\[
                       W_B((V-S)U)=1.
\]
In equal characteristic the transform of the quartic is a line of break five, and that of the test has slope at most two. Strict twisting applies since $2\cdot2<5$. Substitution in Arithmetic (1)--(3), as in the calculation of (6) with ranks four and one for the first slot and its transform, gives the product for $1+bT^2$. This is the polynomial of $S$. The length-two descent of Arithmetic \S5 now applies to $V-S$, whose breaks are below two. Take $U=Y|_B$ for the seven unramified columns and the two cubic columns of break five, with respective slopes $3$ and $7/3$ over $B$.

The induced $S$ has prime determinant one. The digit polynomials for $\Ind\one$ and $\Ind\omega$ are $1+T$ and $1+T+T^2$, by the equation $d+\sqrt d=0$ or $1$ over unramified constants. Thus the two choices for $\Ind S$ give $1+T^4$ and $1+T^6$. The product for $1+T^6$ is trivial in all eleven columns by \eqref{w44:eq:lowerline} and the cubic sums of Section~\ref{w44:sec:monomial-local} (mask $65$). For $1+T^4$ the product is trivial except at the two cubic columns of break four, where it is $-1$ (mask $17$). Therefore the quotient of the product for $\Ind S$ by that for $A_X$ is $+1$ for the nine columns just treated and $-1$ at both remaining columns, for either value of $b$.

\subsection{The two cubic columns of break four}
Here $Y=\Ind_{R/F}\gamma$, where $\gamma$ has break four. Put $L=BR$ and take $z^3=\beta$. This gives the same tame cubic over $B$ since cubing is bijective on binary units and $v_B(2)=2$. The line $\Gamma=\gamma\circ N_{L/R}$ has break five, since the quadratic jump over $R$ is three. Also
\[
                        \Gamma(1+z^4)=-1.
\]
Indeed the conjugate $z'$ satisfies $v_L(z'-z)=4$. Consequently $z^4+(z')^4$ has valuation at least ten, and $(zz')^4$ is $\pi^4$ modulo $\pi^5$. This calculation works in equal characteristic as well.

At length two over $B$ the test $Y|_B$ has slope $5/3$ and transfers together with the virtual product. The tame extension matches by $z^3=\beta$ at length six, so the inducing character $\Gamma'$ over $L_0=B_0R_0$ has break five and the indicated value on $1+z_0^4$. This compatibility follows also from the restriction argument of Arithmetic \S5 with this prime expansion. Choose any break-four line $\gamma_0$ over $R_0$ and form $\Gamma_0$ by the equal-characteristic norm. The two characters agree on $U^4$ since the fourth and fifth binary generators have the same signs. Consequently
\[
           \Gamma'=\Gamma_0\,(\omega_0|_{L_0})^k\,\theta,\qquad
           k\in\{0,1\},\quad \operatorname{break}(\theta)\le2,
\]
allowing unramified factors. Indeed the weak line pulled up the tame cubic supplies the nontrivial sign on grade three. We can discard $\theta$ by Theorem~\ref{w44:thm:shift} with $x=15/4$, $m=5$, $s\le2$, since $2x+2=19/2<10$. Unramified factors cancel by the zero virtual Swan.

Move $\omega_0^k$ to the first slot. Induction in dimension zero gives
\[
 W_B((V-S)Y|_B)
 =W_{F_0}\left(\Ind_{B_0/F_0}((V_0-S_0)\omega_0^k)
                       \otimes\Ind_{R_0/F_0}\gamma_0\right).
\]
Twisting $V_0$ by $\omega_0$ preserves $a=0$ and $b$. Indeed Fourier translation substitutes $T/(1+T)$, carrying $g_4$ to $g_4$ and $g_3$ to $g_3g_4$ modulo $T^6$. Inducing the twisted quartic gives an octic of pure slope $9/8$, irreducible by Swan integrality. Formula \eqref{w44:eq:fixedA} gives the same $A_X$. On the other side $S_0$ is either unchanged as a sum or $4\one$ becomes $4\omega_0$, whose induction has polynomial $1+T^4+T^8$. In every case the ratio of the induced polynomial to $A_X$ is $g_4$ modulo $T^5$, and the prime determinants remain one. The transformed cubic test is a line of break four. Arithmetic (3) and (6) therefore give $-1$ for the last display. This cancels the sign just computed for $\Ind S$ over $F$.

\begin{proof}[Conclusion of Proposition~\ref{w44:prop:fixed-local}]
By induction in dimension zero the product of these two signs is the required quotient. The computation in \file{monomial.py} removes six further labels, all fixed, accounting for $60$ representatives. The remaining $11$ octic rows consist of $77$ unramified, $15$ cubic break-four and $22$ cubic break-five comparisons. Their orbits contain all $38\cdot11$ unevaluated pairs. The file \file{remaining.csv} lists these representatives. This last reduction does not use automorphic induction.
\end{proof}

\subsection{A translation obstruction for thirty-two labels}
The remaining $38$ labels split into two cases. For $32$ we have
$A=1+T^2+cT^4$. For the other six, $A=1+cT^4$ and $H(g_1)$ has exponent $4$ or $12$ modulo sixteen. These statements follow by reading the high coefficients and taking powers on $g_1$ in the complement of the two calculations.

\begin{lemma}
None of the first $32$ octics acquires a ramified quadratic self-twist after an unramified extension.
\end{lemma}
\begin{proof}
Such a character would have break one by the slope bound and integrality. Apply the unadjusted transport of Mixed with the enlarged residue field included in the auxiliary constants. This matches the restriction of the octic and the weak characters on the same quotient. As in Section~\ref{w44:sec:translations}, over a finite residue extension $l$ the unit character of the transformed line would then be invariant under $\tau_d$ for some $d\ne0$. The correction in (M2) does not affect the following higher grades. The quotient of the translate of $1+zT^5$ by itself, modulo $T^{10}$, is
\[
          1+zdT^6+zd^2T^7+zd^3T^8.
\]
Its norm has character value $(-1)^{\operatorname{Tr}(zd^2)}$. This sign is nontrivial for some $z\in l$ by nondegeneracy of the trace pairing.
\end{proof}

\noindent\emph{Correction to the preceding draft.}
For the other six the exponent at $g_4$ is four times $4$ or $12$, hence zero modulo sixteen. It is $H(g_2)$ that is negative. The previous obstruction at grade four therefore does not apply. Section~\ref{w44:sec:struct} uses the resulting translations.

\subsection{Four line quotients after odd tame extension}
There is no analogous obstruction to the existence of an inducing tower after allowing tame ramification. We give the precise remaining calculation. Write $S_X=L_A+(8-\deg A)\one$. For a test column $Y$, a finite extension $E/F$, and a line $\rho$ on $E$, put
\[
       q_E(\rho)=\frac{W_E(\rho\otimes Y|_E)}{W_E(Y|_E)} .
\]
Use trace characters throughout.

\begin{proposition}\label{w44:prop:tame-tower}
For each octic there is a tame extension $T/F$ of odd degree, independent of the column, and a tower
\[
 T=K_0\subset K_1\subset K_2\subset K_3
\]
of three totally ramified quadratic extensions, with respective characters $\kappa_i$ on $K_i$ for $0\le i\le2$, and a line $\alpha$ over $K_3$ inducing $X|_T$. For each of the eleven columns the remaining assertion is equivalent to
\[
 q_{K_3}(\alpha)\,q_{K_2}(\kappa_2)\,q_{K_1}(\kappa_1)^2
             q_{K_0}(\kappa_0)^4
       =\frac{W_T(S_X|_T\otimes Y|_T)}{W_T(Y|_T)^8}.
\]
Each factor on the left can in turn be evaluated by line sums.
\end{proposition}
\begin{proof}
Take a finite Galois quotient realizing the centered octic. Inertia acts irreducibly by coprimality of eight and nine. Wild inertia does also since its weight orbit under tame inertia has odd size dividing eight, and the cyclic tame quotient permits extension of an invariant irreducible. Take $T$ fixed by a Sylow two-subgroup. Its degree is odd, and it is tame since the subgroup contains the normal wild image. The restriction remains irreducible.

For clarity we recall the induction for a finite two-group. Pass to the faithful image at each step. In dimension greater than one it is nonabelian. Lift a nonidentity central element of order two modulo the center. Conjugation multiplies its matrix by scalars whose squares are one. This gives a nontrivial sign character. Its two eigenspaces are interchanged by the other coset of the kernel, and each is irreducible on the kernel by irreducibility of the original representation. Induce from one of them and repeat. Three halvings give the asserted tower and line. If $K_3/T$ had nontrivial residue degree, inertia would have more than one orbit on the inducing cosets, contradicting irreducibility on wild inertia. Hence all steps are totally ramified.

At each step with inducing representation $U$ of dimension $r$, subtract $2r$ trivial lines after induction. The result is
\[
             \Ind(U-r\one)+r(\kappa_i-\one).
\]
Iterating and tensoring by the test gives the four quotients by induction in dimension zero. The same operation on $S_X-8\one$ gives the right side. Equation \eqref{w44:eq:tame-four} identifies the quotient of the sides with the original sign raised to the odd degree $[T:F]$. Finally, over each $K_i$ the restricted column is a sum of inductions of lines by the double-coset formula applied to its original inducing line. For each summand induced from a line $\mu$ on $M/K_i$, the contribution to $q_{K_i}(\rho)$ is $W_M(\rho|_M\mu)/W_M(\mu)$. The induction constants cancel.

For the remaining $38$ labels the right side is already known. Indeed $S_X-8\one$ has rank zero, trivial determinant since $a_1=0$, and breaks at most one. The proof of \eqref{w44:eq:tame-four} applies to this class too. Hence the right side is precisely $J_Y(A)^{[T:F]}$ with the ground values of Section~\ref{w44:sec:monomial-local}.
\end{proof}

\section{Finding the inducing fields}\label{w44:sec:struct}
We work over $F=\Q_2$. In this section and the next we settle the $114$ identities by a uniform calculation of the product in Section~\ref{w44:sec:fixed-local}. We use the equal-characteristic formulas of Arithmetic, including their geometric inputs. No comparison of globally induced automorphic representations enters this argument.

\begin{theorem}\label{w44:thm:structure}
For the $32$ remaining families with $A=1+T^2+cT^4$ we have
\[
 X=\Ind_{B/F}V,\qquad b^4=-2(1+b),\quad B=F(b),\quad
 \dim V=2,\quad \Sw_B V=7.
\]
For the other six, over an odd unramified extension $T/F$ there is a weakly ramified field $M/T$ of degree eight and a line $\alpha$ of break two with $X|_T=\Ind_{M/T}\alpha$.
\end{theorem}

\subsection{The primitive alternative}
Consider the first $32$. Their restrictions have no ramified quadratic self-twist over any unramified extension. Thus for the finite linear wild image $G$, a tame-invariant central involution of its projective image is impossible. Indeed extend the constants until Frobenius fixes it too. Its lifts span a sign line under conjugation since their squares are scalar. This produces a quadratic self-twist nontrivial on wild inertia by irreducibility of the wild action.

Suppose $X$ primitive, admitting no nontrivial transitive direct sum decomposition. Every characteristic abelian subgroup of $G$ is central by its weight spaces. Thus $G$ has class two by the penultimate lower central term argument of Section~\ref{w44:sec:four-local}. Commutators have exponent dividing eight by determinants. Fourth powers therefore commute and generate a central subgroup, so commutators have exponent dividing four. Repeating with squares gives
\[
                     P=G/Z(G)\simeq\F_2^6
\]
with its perfect alternating commutator form. The character vanishes off the center, so $|P|=8^2$. Every Weil-stable subspace of $P$ is nondegenerate. Otherwise its radical lifts to a noncentral abelian normal subgroup, again giving a decomposition.

The cyclic tame action on $P$ has odd order $e$ and no fixed vectors. After a tame extension of index $e$ and sufficiently large unramified extension the projective image is exactly $P$. Indeed its projective centralizer is $P$ by the commutator pairing, as in Section~\ref{w44:sec:four-local}. Call the resulting field $E$. The positive jumps of this projective quotient are integers by its elementary abelian characters. They are strictly below $9e/8$ since the last group acts by scalars on the original octic. Each jump is odd by squaring units below $2e$, and none is divisible by $e$. In fact the tame action on leading characters is by the $j$th power of a primitive $e$th root at jump $j$, up to inversion. It is semisimple and fixed-point-free also on subquotients.

Split the ramification filtration of $P$ by orthogonal complements. Its groups are Weil-stable by normality and tame scaling. In each nondegenerate piece choose a Lagrangian and let $H$ be their sum. Let $L/E$ be the degree-eight subfield fixed by $H$ in the projective extension. The weight spaces give an inducing line $\chi$ over $L$. Write $j$ for the last projective jump, $\ell=\Psi_{L/E}(j)$, and $b'$ for the break of $\chi$. The quotient $P/H$ retains each jump with half the dimension of its graded piece. Thus
\[
                   b'=\ell+9e-8j.
\]
Choose an element $g$ in the last group of $\operatorname{Gal}(L/E)$ pairing nontrivially with the last component of $H$. Its lower index is $\ell$. The commutator description gives $\operatorname{br}(\chi^g/\chi)=\ell$ because the last group on restriction to $L$ is the intersection with $H$.

In fact $b'=2\ell$. The lower bound follows from $g(u)/u\in U_L^{2\ell}$ for $u\in U_L^\ell$. For the reverse suppose $k=b'-\ell>\ell$. Then $k=9e-8j$ is odd. Write $g(z)/z\equiv 1+Cz^\ell\bmod z^{\ell+1}$ on a prime of $L$, with $C$ a unit. For residue lifts $d$ fixed by $g$ we have
\[
            \frac{g(1+dz^k)}{1+dz^k}\equiv1+Cd z^{b'}\pmod {z^{b'+1}}.
\]
Varying $d$ contradicts the break $\ell$ of the quotient character. We conclude
\begin{equation}\label{w44:eq:parity}
                 9e=8j+\ell .
\end{equation}
A single jump gives $\ell=j=e$, excluded above. With several jumps $j<e$, since $\ell>j$. The pieces have dimensions two or four. A plane has tame order three. In dimension four we have two such planes as tame modules or a self-dual irreducible of order five, by Section~\ref{w44:sec:four-local}. For $e=3$ only jump one is available. For $e=15$ the plane has jump five and the four-space jump three or nine, since the order on a grade $i$ is $e/\gcd(e,i)$. The respective final lower indices are $3+4(5-3)=11$ and $5+2(9-5)=13$. Neither satisfies \eqref{w44:eq:parity}. This rules out primitivity.

\subsection{The block field}
Choose a system with the fewest blocks. The permutation action is primitive and solvable. Its minimal normal subgroup is elementary abelian and regular, since its orbits are blocks and an abelian transitive group acts regularly. Its centralizer in the permutation group equals itself. The wild image is transitive by wild irreducibility. It contains the regular subgroup, since otherwise the two normal subgroups would commute with trivial intersection. Its center contains a nontrivial normal subgroup inside that regular group and therefore contains the whole regular group. Hence the wild image is the translation group itself.

The linear action on that group is irreducible. The tame fixed space is Frobenius stable. If it is the whole space, after extending constants the permutation action consists of translations. Their nontrivial sign characters are self-twists of the induction, impossible here. Thus there are four blocks with tame order three, or eight with tame order seven. Indeed the only other nontrivial odd possibility in dimension three has a fixed vector. In either case the permutation extension has one positive jump by irreducibility. For $r$ blocks the jump is $j/(r-1)$ with $j$ odd and not divisible by $r-1$, by the same leading-character argument as above. It is strictly below $9/8$ since the last scalar group fixes the blocks.

For $r=8$ this leaves $j=1,3,5$. The field of one block has different exponent $7+j$ and the seven other conjugates of a prime have contact $1+j/7$ in the field valuation. Indeed they are equivalent under the point stabilizer since the tame group has order seven, and their contacts sum to the different exponent. In its Eisenstein polynomial the first odd index with coefficient of valuation one is $j$, by differentiation. For $j=3,5$ the coefficient of degree two cannot have valuation one. Otherwise the second coefficient after translating to the prime has valuation eight by the distinct residues of the terms, whereas the root contacts give a lower bound $6(1+j/7)>8$.

We may thus replace the equation by one of the four equations of Section~\ref{w44:sec:monomial-local} with $I=\{1\},\{3\},\{5\},\{4,5\}$. Indeed at a root of the new equation the old polynomial has valuation at least $8+j+1$. Subtracting the old different leaves at least two, strictly past the contact $1+j/7$. The nearest-root argument of Mixed identifies the fields. The inducing break is $9-j$, so all these line inductions have already been removed. For $r=4$ necessarily $j=1$, and the same argument gives $B$ as in Section~\ref{w44:sec:four-local}. The inducing slope is $4(9/8)-1=7/2$. This proves the first assertion of Theorem~\ref{w44:thm:structure}.

Here are the three quadratic steps if one wants the individual quotients. Take $T=R T_3$, the compositum of the tame cubic and the unramified cubic. Put $y=\pi^2 u$ with $u^3-\pi^5u-1=0$ and $\bar u=1$. Then $y^3-8y-4=0$. Adjoin $s$ with $s^2=y$, then $b$ with
\[
             b^2-sb+(y+2/s)/2=0.
\]
The conjugate factor gives $b^4+2b+2$. Both steps have degree two since $[BT:T]=4$. The last step can be taken already over $E=BR$, before the unramified cubic extension. Write $z^3=b$ in $E$. Its absolute ramification index is twelve. Use
\begin{equation}\label{w44:eq:last-step}
 v^2-v=z^{-j}+\sum_{\substack{0<i<j\\i\ \mathrm{odd}}}c_i z^{-i}+c_0,
 \qquad c_i\in\F_2,\qquad j\in\{3,7,9\},
\end{equation}
using $0,1$ as lifts. Take the compositum with $T$ for the tower over $T$.

To see completeness, if $V$ is imprimitive it is induced over a quadratic field of break one or three by the slope and squaring bounds. After tame restriction the break is three or nine. Otherwise its projective wild group is a four-group by the class-two argument in dimension two. The tame action has order one or three. It cannot be one. Indeed after unramified extension the projective quotient would then have a single jump $j'$ (a proper stable line already yields imprimitivity). Taking a Lagrangian line, the inducing break would be $7-j'$. The argument of \eqref{w44:eq:parity} with $k=7-2j'$ odd gives $7-j'=2j'$, impossible. For tame order three pass to $E$. The Frobenius action on the four-group normalizes the original three-cycle and inverts it, so fixes a nonzero vector. This gives a quadratic self-twist over $E$. The single jump $j$ now satisfies $21-j=2j$ by the same argument over unramified constants, giving seven. An extra unramified sign on the self-twist does not affect the jump.

For fixed $j$ the equations \eqref{w44:eq:last-step} are distinct and exhaustive. For right side $a$ the square class is $1+4a$. Its first positive grade is the odd number $24-j<24$, impossible for a square at that grade. The break is $j$, since $z^{(j+1)/2}v$ is a prime whose conjugate differs by an element of valuation $j+1$ in the quadratic field. Taking ratios gives the same nonsquare argument at the highest differing polar term. A difference in the constant alone gives the unramified quadratic class by reduction of the corresponding Artin--Schreier equation. There are $2^{(j+1)/2}$ choices, the full count by the odd unit grades through $j$ and the two prime signs. The last inducing line has break $21-j$. It is the character on either eigenspace of the intertwiner. The product proof uses $V$ directly.

\subsection{Translations for the other six}
For these labels $H(g_2)=-1$ and $H(g_4)=1$. Write $H(g_3)=(-1)^k$, $H(g_5)=(-1)^h$. Over equal characteristic, in the Fourier variable $v=1/u$ let $\chi_j$ be the sign of the residue of $v^j\,d\log f$ on a unit $f$, using the absolute trace. On $g_r$ for odd $r$ this sign over the binary field is negative exactly for $r\mid j$. Thus removing $\chi_9\chi_3^{k+1}\chi_5^h$ leaves a character of break two with sign $-1$ at $g_2$. The correction of Mixed (M2) affects only the first grade.

As in Section~\ref{w44:sec:translations}, translate $v$ by $d$ over unramified constants. On $1+zu+\cdots$ the break-two factor changes by $(-1)^{\operatorname{Tr}(zd)}$. The logarithmic factors contribute the cross terms from $(v+d)^{1+2^a}$. Indeed logarithmic differentiation of the norm gives the trace, and the residue for $v^{2^a}$ is the $2^a$th power of that for $v$, by factoring the unit into linear factors to the required order. The constant term of the translating polynomial contributes zero. Invariance on units is therefore equivalent to
\[
 d+(k+1)(d^2+d^{1/2})+h(d^4+d^{1/4})+d^8+d^{1/8}=0 .
\]
After raising to the eighth power the operator is $p(\Phi)$ for $\Phi d=d^2$,
\[
 p(Z)=1+hZ+(k+1)Z^2+Z^3+(k+1)Z^4+hZ^5+Z^6 .
\]
Its kernel is six-dimensional, by separability of the additive polynomial of degree $64$. For $(k,h)=(0,0),(1,0),(1,1)$ the polynomials are respectively $\Phi_3\Phi_5,\Phi_9,\Phi_3^3$, now using subscripts for cyclotomic polynomials modulo two. They divide $Z^{4n}-1$ for $n=15,9,3$, respectively. Take $T=T_n$.

The $64$ intertwiner lines on inertia exhaust the endomorphism space by their distinct characters. They transport on the common quotient of Mixed and are all weak. Consequently projective inertia is elementary abelian of order $64$. Indeed its conjugation representation is faithful and the six independent signs map inertia onto the dual of the digit space. The commutator pairing is perfect by Schur's lemma. Frobenius over $T$ acts on it with two-power order. Choose an invariant Lagrangian by successively taking a fixed line and its perpendicular quotient. The inverse image gives eight distinct weights, permuted simply transitively by the quotient translation group. These assertions follow also by conjugating one weight using the perfect pairing. Its stabilizer in the Weil group defines the field $M$, of degree eight with one jump one. The character on the weight line is $\alpha$, of break $1+8(9/8-1)=2$. This proves Theorem~\ref{w44:thm:structure}. A Frobenius-stable complete flag on the quotient translation group exists by the same fixed-vector argument. Taking the subgroups for this flag together with a lift fixing the weight gives the three quadratic steps.

\subsection{Equations and precision for the weak field}\label{w44:sec:weak-equation}
Use the auxiliary field of Mixed. First work with $\F_q$ containing the six-dimensional digit space and with $f$ a multiple of $n$. Write $u^q-u=-1/2$ as in Mixed. The translations fixing a chosen weight form a codimension-three space $H\subset\F_q$ stable under the $2^n$th power. A lift fixing the weight and inducing the $n$th Frobenius acts as $\sigma_c\Phi^n$ on the auxiliary field, for some $c\in\F_q$, where $\Phi$ fixes $u$. Put
\[
 L_H(Z)=\prod_{a\in H}(Z+a),\quad
 Q(Z)=\prod_{w\in L_H(\F_q)}(Z+w)=Z^8+A'Z^4+B'Z^2+C'Z .
\]
Both polynomials are additive, by successively adjoining one binary generator to the kernel. Their coefficients lie in $\F_{2^n}$, $C'\ne0$, and $Q\circ L_H=Z^q-Z$. In a further finite residue extension choose $\delta^{2^n}+\delta=L_H(c)$ and put $d=Q(\delta)\in\F_{2^n}$. This extra constant extension permits any unramified part of the projective action. We can take its degree sufficiently divisible that the action factors through the compositum, since the inertia kernel already suffices. Over equal characteristic put
\[
 b_0^{-1}=L_H(u_0)+\delta,\qquad Q(b_0^{-1})=-1/t_0+d.
\]
The stabilizer is exactly the specified subgroup, by translation and Frobenius. For intermediate fields use the larger translation subspaces of the flag in the same equations.

In mixed characteristic take the reciprocal of the nearby root of
\[
 \widetilde Q(b^{-1})=-1/2+[d],
\]
where coefficients in the additive polynomial are lifted multiplicatively. Indeed insert $w=[\delta]+\sum_i[l_i]u^{2^i}$ for $L_H(Z)=\sum_i l_i Z^{2^i}$. In the valuation with $v(2)=1$ the error has valuation at least $1/4$. Pure terms below degree $q$ with mismatched coefficients have degrees at most $q/2$ and coefficients divisible by two. Among cross terms of the eighth power with coefficient valuation one, the pattern is $4+4$ and the degree at most $3q/4$. All other terms satisfy the same bound or better. In the translated equation the coefficients are integral and the derivative a unit. Hensel lifting gives $v(b^{-1}-w)\ge1/4$. The stabilizer agrees by reduction of differences of the inverse roots. Hence this is the desired field $M$. With $z_K=1/u$ the units $b/z_K^{q/8}$ agree with their equal-characteristic partners to relative precision $3/8$ in ground valuation.

The line $\alpha$ matches the line $\alpha_0$ on the corresponding weight of the unadjusted transport of $X$ at length three over $M$. Here is the precision check. In the common Galois extension of Mixed let $D'$ denote its ramification index over $M$. The prime comparison just proved is to exponent $3D'$ on top. Matching the Eisenstein equation over $M$ at length three therefore gives residual valuation at least $4D'$ on the corresponding prime, by division by its $D'$th power as in Mixed \S4. The last upper break over $M$ is two and
$\Psi_{K/M}(3)=1+q/4<1+q/2$
with the unramified enlargement understood. Both actions thus agree through the lower index at three, strictly after the last contact. The ordinary transfer identifies the same actions on the common quotient. This proves the line comparison, including Frobenius. The induced permutation representation also corresponds as a permutation of the weight spaces.

\subsection{Selecting data from a label alone}
The proof above starts with $X$. We record how to specify inducing data from a row without an oracle for $X$. We give finite searches, with no efficiency assertion. Unramified twists may be suppressed until the final centering.

In the quartic branch take the fields $E(v)$ of \eqref{w44:eq:last-step} over $R$ and enumerate the characters on the units modulo grade $22-j$, nontrivial on grade $21-j$, extended by one on the prime just specified. Induce to $F$ and take the irreducible constituents of dimension eight and Swan nine. The search has $4,16,32$ last fields in the three rows and $2^{20-j}$ lines per last field, before redundancies. The unramified cubic base change then gives the tower used in the product table.

In the weak branch one may enumerate all three-dimensional invariant subspaces of the six-dimensional digit space, using their trace annihilators for $H$. Take a finite field containing the roots of the additive polynomial, with degree divisible by $n$, and allow all $d\in\F_{2^n}$ in the displayed equation. Indeed the digit space and the trace pairing determine the geometric permutation field, and the constant term allows all translations of Frobenius as above. For each field use all lines of break two trivial on the chosen prime, including all residue characters. Induce to $F$ and take its irreducible octic constituents of Swan nine. The prime normalization loses no unramified family, since every unramified character of the inducing field extends unramified to $F$.

In both searches evaluate just the four probe readings by induction and the ordinary local constants of the candidates. Over each unramified probe base apply Brauer induction to the restricted octic on a finite quotient, after an unramified normalization if needed. Tensor the resulting expression by $\xi_d-\mathbf{1}$ and use the projection formula. Each summand is induced from a difference of two lines of virtual rank zero. The induction constants therefore cancel in the quotient, leaving line sums as in Arithmetic. Keep the specified label. Existence follows from the tower construction, and separation identifies the unramified family. In either branch the retained octic restricts to the indicated induction over the odd base by reciprocity and irreducibility on wild inertia. The product proof uses the compatible transported choice of weight field. No choice among multiple realizations can change the centered normalized product by the projection formula. The proof below avoids running these searches on individual labels.

\subsection{Reproducible equation lists}
The list \file{quartic\_fields.csv} gives the $52$ right sides of \eqref{w44:eq:last-step}, including the inducing breaks and counts of prime-normalized lines. The list \file{weak\_fields.csv} gives the coefficients of $Q$ and invariant flags before choosing the constant $d$. We explain why the latter can be computed in a smaller field than the auxiliary field used in the proof.

For a candidate three-space $D$ of digits, form
\[
 \prod_{r\in D}(Z+r)=Z^8+s_4 Z^4+s_2 Z^2+s_1 Z.
\]
Then $(C')^8=1/s_1$, $(B')^4=s_4/s_1$, $(A')^2=s_2/s_1$. Indeed over the constants of the auxiliary field the trace annihilator of $H$ is $D$. The polynomial $\sum_{i=0}^{f-1}(r Z)^{2^i}$ for $r\in D$ is invariant by $H$ and so factors through $L_H$. To see this, divide by the monic invariant polynomial $L_H$ successively. Each invariant remainder of degree less than $|H|$ is constant, by its values on $H$. The factor is additive by surjectivity over the algebraic closure, hence is of the form $h_r(Z)=l_1Z+l_2Z^2+l_4Z^4$. Now $h_r^2+h_r=r Q$ gives
\[
 l_1=r C',\quad l_2=r B'+l_1^2,\quad l_4=r A'+l_2^2,\quad l_4^2=r .
\]
Elimination gives the asserted coefficients. In particular they depend only on $D$ and are fixed by $\Phi^n$. In the three cases it suffices to use fields of degrees $15,9,12$, respectively. The script \file{equations.py} checks each of the $1,395$ three-spaces in each six-space, retaining $1,395$, $1,395$ and $15$, respectively. It verifies the four displayed identities for every digit in each retained space. A flag of digits gives the flag of translation subgroups by annihilators in reverse order. The lists include redundant candidates. Invariance alone does not test isotropy for the commutator pairing.

\section{The product identities on the last two sets of labels}\label{w44:sec:products}

\begin{theorem}\label{w44:thm:final-local}
For each of the $114$ representatives of \file{remaining.csv} the four line quotients in Section~\ref{w44:sec:fixed-local}, with multiplicities $1,1,2,4$, have product $J_Y(A)^{[T:F]}$ on the tower of Theorem~\ref{w44:thm:structure}. Thus $\mathcal R(Y)=1$ in all eleven columns for every octic. In particular Theorem~\ref{w44:thm:eleven} completes the arithmetic sign comparison without the global comparison in the following sections.
\end{theorem}

We compute the product before expanding the three inductions separately. This keeps the permutation contribution and makes the calculation independent of the choice of eigenline.

\subsection{Matching the ground columns}
For an unramified column of break two take the equal-characteristic line with the same leading digit $S$, allowing any extension on the lower grades. For a cubic column write $j$ for the exponent on $1+\pi$ in eighth roots. Use $R_0=F_0(\pi_0)$ with $\pi_0^3=t_0$. Retain the signs on $1+\pi^3$ and $1+\pi^5$ from Section~\ref{w44:sec:monomial-local} and use
\[
 j_0=j+2\pmod 8\quad\text{at break four},\qquad
 j_0=j+1\pmod 8\quad\text{at break five}.
\]
All inducing characters can be taken trivial on the prime and residue lifts. The cubic lines match on $U^2/U^5$ and $U^3/U^6$, respectively. Indeed
$(1+\pi)^2\equiv(1+\pi^2)(1+\pi^4)$ and
$(1+\pi)^4\equiv(1+\pi^4)(1+\pi^5)$ modulo $\pi^6$. In equal characteristic the cross terms disappear. Denote the test induced to $F_0$ by $Y_0$.

\begin{lemma}\label{w44:lem:digit-change}
For every column, $J_Y(g_2)=H_{Y_0}(g_2)$ and $J_Y(g_4)=H_{Y_0}(g_4)$. More generally, over any unramified base the normalized product for a permutation of weak lines with digits forming a three-dimensional binary space agrees with the corresponding equal-characteristic product, provided the prime determinants agree and the Frobenius permutations correspond.
\end{lemma}
\begin{proof}
For the permutation assertion, take each orbit of digits by unramified induction. The induction and prime phases cancel between characteristics. In detail, for an orbit of length $r$ the representation is induced from a weak digit times an unramified line. Its prime determinant is $(-1)^{r-1}$ times the prime value of that line. In the normalized product with the test, these determinants occur to the test Swan power by unramified induction. The remaining factors are the weak twist quotients on each orbit field. We calculate their changes.

For a break-two line with leading digit $S$ over a common residue extension, the stationary units have the form $[S](1+t u)$ with $t$ the ground prime there. After removing the constant factor, the phase $q(u)$ on the residue field has
\[
       q(u+v)=q(u)q(v)(-1)^{\operatorname{Tr}(Suv)}.
\]
Indeed one can use integral lifts in the stationary sum since the high digit cancels the additive change on the second grade. Multiplication of the two units gives the displayed cross term. A weak digit $d$ therefore contributes the inverse of $q(d/S)$ times its value on $[S]$, which is one. The square of this contribution is $(-1)^{\operatorname{Tr}(d^2/S)}$ in both characteristics.

For clarity the comparison of these refinements commutes with taking residue traces. Over an unramified extension of the field of $S$, the norm on $1+t u$ has first two coefficients $\operatorname{Tr}(u)$ and the second elementary symmetric function of its conjugates. The latter gives the same sign in both characteristics and the additive linear terms use the trace. Thus the ratio $q/q_0$ is a linear sign evaluated on the relative trace. If the original two unramified fields intersect, apply this on every component of their tensor product. Equivalently multiply the norm over the digit orbit in that tensor product and then take the trace over the field of $S$. The sum of all arguments $d/S$ over the digit space is zero, so the product of these signs is one.

For a cubic column work over an unramified extension with residue field $l$. Write $x,y\in l$ and take representatives
\[
                   (1+[x]\pi)(1+[y]\pi^2).
\]
On $U^3$ the two characters have matching signs at grades three through the break. The weak twist of digit $d$ adds the linear sign at grade three. Orthogonality in the Tate sum with multiplier $\pi^{-m}$ at break $m$ gives
\[
 \begin{array}{c|cc}
 m&x&y\\ \hline
 4&d&\text{arbitrary}\\
 5&j+1\bmod 2&d
 \end{array}
\]
in both characteristics. Indeed multiplication by $1+\pi^3 w$ pairs successively with the coefficients of degrees $m-3,m-4,\ldots,0$ of the representative. The trace to the unramified field kills powers of $\pi$ not divisible by three. On these product representatives the weak factor is $(-1)^{\operatorname{Tr}(d x^3)}$ by taking the tame norm.

At break four the $y$ factors agree. Put $D=\operatorname{Tr}([x])$ in the unramified ring, with trace to $\Q_2$. In the norm of $1+[x]\pi$ the coefficient of $\pi$ is $D$. Extract $1+D\pi$ first. The remaining factors are matched from grade two since their coefficients are needed only modulo two. Writing $D=s+2h$ modulo four with $s=0,1$, the mixed character divided by the equal one on the extracted factor is $i^{-s}(-1)^h=i^{-D}$ by the choice of $j_0$ and the carry to grade four. This cancels the extra additive phase $i^{3D}$ in the inverse-character Tate summand. Thus the quotients agree.

At break five the $x$ factor is constant across twists. In the norm of $1+[y]\pi^2$ extract $1+D\pi^2$ with $D=\operatorname{Tr}([y])$. The higher factors match. The character ratio on the extracted factor is
$i^{-D}(-1)^{(j+1)s}$ by the square formula above and the carry to grade five. After the additive cancellation this leaves only $(-1)^{(j+1)\operatorname{Tr}(d)}$, using the residue trace. This sign disappears on squaring and on multiplication over the digit space since its sum is zero. These arguments prove both assertions, using Arithmetic (3) on the equal-characteristic side.
\end{proof}

All remaining labels have $A=1+aT^2+cT^4$. Modulo $T^5$ this is $g_2^a g_4^c$, but the actual product in mixed characteristic also needs checking when $a=c=1$. In that case $A=(1+T+T^2)^2$. For the eleven columns the sums of Section~\ref{w44:sec:monomial-local} give
\[
                J_Y(1+T^2+T^4)=J_Y(g_2)J_Y(g_4).
\]
The exponents of the right side modulo sixteen are $8,8,8,0,8,0,8$ for the seven line columns and $12,4,8,0$ for the four cubic columns. The script \file{verify\_tower.py} checks the equality independently of the octic. The transformed tests have slopes at most four, so we obtain
\begin{equation}\label{w44:eq:lower-match}
                        J_Y(A)=H_{Y_0}(A).
\end{equation}

\subsection{Norm precision in the two inducing fields}
Use $b$ for the prime of $B$ or $M$ in the respective branch. After passing to a test line, extend the constants for an unramified test or use $z^3=b$ for a cubic test. In the latter case $z$ can be chosen in the compositum with the tame cubic. Indeed with $r=4,8$ respectively the equation is $b^r=-2P(b)$ where
\[
 P(b)=1+b\quad\text{or}\quad
 P(b)=\frac{1+[A']b^4+[B']b^6+[C']b^7}{1-2[d]} .
\]
The unit has residue one and $(3,r)=1$. Taking its principal cube root gives $z^r=-\pi P(z^3)^{1/3}$, which also specifies the choice if there are cube roots of unity. In the unramified case set $z=b$. The same conventions apply in equal characteristic.

The following table uses the test break upstairs, denoted by $m$, and the largest low break $x$. The two pulled-back test lines agree on $U^a/U^{m+1}$. The column $L$ is the length used for normalized transfer.
\begin{center}
\small
\begin{tabular}{@{}llrrrr@{}}
\toprule
Field & column & $m$ & $x$ & $a$ & $L$\\
\midrule
$B$ & unramified & $7$ & $7/2$ & 4 & 4\\
$B$ & cubic four & $13$ & $21/2$ & 5 & 12\\
$B$ & cubic five & $17$ & $21/2$ & 12 & 12\\
\midrule
$M$ & unramified & $9$ & $2$ & 7 & 3\\
$M$ & cubic four & $11$ & $6$ & 5 & 7\\
$M$ & cubic five & $19$ & $6$ & 13 & 7\\
\bottomrule
\end{tabular}
\end{center}
The breaks follow from the final affine segments $4s-1$ and $8s-7$, multiplying the different corrections by three in the cubic case. In both branches the test break is strictly past the final permutation break. In particular these formulas apply to every unramified component.

We justify the assertion about norms. Write $p=2$ or $\pi$ for the prime downstairs. In the multiplication matrix on $1,z,\ldots,z^{r-1}$ reduce by $z^r=-pG(z)$, with $G=P$ or $P(z^3)^{1/3}$. Work first in formal power series in $p$, replacing $2$ in the denominator $1-2[d]$ by $p$ or $p^3$ as appropriate. Coefficients of the other series are integral over the unramified ring, since the cube root is expanded around one by division by three. Every substitution raises the power of $p$ and never lowers the weight with $p$ of weight $r$ and $z$ of weight one. Thus a determinant term using $i$ increments from grade at least $a$ has weight at least $ia$, since row and column offsets cancel. Modulo two these formal coefficients are precisely the equal-characteristic coefficients.

In the quartic branch the nonconstant terms therefore begin at ground grades $2,2,3$ in the three rows, with the sole possible exception of the grade-one trace for $a=4$. Its coefficient is a multiple of four, by reducing $b^4=-2(1+b)$ and taking the trace modulo the next grade. Hence this term contributes nothing modulo $2^3$ at that grade of the formal expansion. In the weak branch the respective required starting grades are again $2,2,3$. For the two cubic rows the possible lower terms are traces in degrees $5$ through $8$ at ground grade one or $13$ through $16$ at grade two. Since $P(z^3)$ has no positive power below twelve, the diagonal term at those grades occurs only for degrees eight and sixteen respectively and has multiplicity eight. The same argument in the unramified row uses degrees seven and eight and the absence of terms of degrees one through three in $P$. These exceptional terms vanish at the required precision. In particular the possible carries from the denominator cause no ambiguity.

From the stated starting grades, coefficients modulo two suffice through the last ground grades $2,4,5$ respectively, since $2=p$ or $p^3$. This proves norm agreement on the indicated subgroups, including when the residue field is enlarged. The chosen ground lines match there.

\subsection{The quartic product}
Take $V_0$ by length-four transfer of $V$ over $B$. Set $X_*=\Ind_{B_0/F_0}V_0$, irreducible by its pure slope $9/8$. We can arrange $\lambda(2)=1$ for $\lambda=\det V$ by an unramified twist. Its break is at most three. Thus $\lambda|_{F^\times}=1$, and $\lambda_0(t_0)=1$ too since $2=-b^4/(1+b)$ and $\lambda(-1)=1$. The inductions are centered. Their four readings coincide. Indeed pull a weak probe back to $B$ after extending constants. The norm formula on units modulo $4$ matches the equal-characteristic formula modulo $t_0^2$ since every nonconstant term contains a ground prime. The value on $b$ is one by its norm. The weak pullback has break at most three. The twisted quotient for $V$ transfers at length four since both slots are below four and the determinant of their difference is trivial. Inducing the quotient gives the reading of $X$ with the unramified sign convention of Arithmetic (4). Consequently $A_{X_*}=A_X$.

Use the virtual class $V-\lambda-\one$. It has determinant one. Over the test compositum its low data match at length $L$ in the table, by unramified extension or by Arithmetic \S5 with the exact prime expansion $b=z^3$. Apply \cite[Theorem~1.1]{w42:I} to the test line at length $L$. When $a>m-L+1$ first match the last $L$ grades with an auxiliary line in equal characteristic. Its ratio to the desired line has break at most $s=a-1$, by the norm calculation. For $(m,s)=(13,4),(17,11)$ we have
\[
             3s\le2m,\qquad 2x+s<2m.
\]
Hence Theorem~\ref{w44:thm:shift} removes the ratio. Unramified parts cancel by zero virtual Swan. Induction in dimension zero gives
\[
 W_B((V-\lambda-\one)Y|_B)
       =W_{B_0}((V_0-\lambda_0-\one)Y_0|_{B_0}).
\]

It remains to restore $\lambda+\one$. Write $Q_B=\Ind_{B/F}\one$. The contribution of $2(Q_B-4\one)$ is one by strict twisting since its determinant is trivial and its highest break is $1/3$. For $\lambda$ of break at most two, $\Ind(\lambda-\one)$ has determinant one and all breaks below one. Stability across level one as in Mixed \S6 gives contribution one. If $\lambda$ has break three, remove the restricted binary weak line, which has break three by the last affine segment. Applying the same stability to the resulting lower class against $Y\xi$ gives the contribution of $4(\xi-\one)$, since $Q_B-4\one$ has unramified determinant and the two high tests have the same Swan. More explicitly $\Ind(\lambda/\xi|_B)-4\one$ and $Q_B-4\one$ have the same unramified determinant, and their determinant powers cancel. This gives $J_Y(g_4)$ and the same argument gives $H_{Y_0}(g_4)$ in equal characteristic. The lemma identifies them. We have proved
\[
 \frac{W_F(XY)}{W_F(Y)^8}
       =\frac{W_{F_0}(X_*Y_0)}{W_{F_0}(Y_0)^8}
       =H_{Y_0}(A_X)=J_Y(A_X).
\]
The second equality is Arithmetic (6). This treats $84$ of the $114$ representatives.

\subsection{The weak product}
Use the simultaneous transport and the line comparison of Section~\ref{w44:sec:weak-equation}. For this branch we compare $\alpha-\one$ itself, whose determinant need not be trivial. We must track the additive character. On $M$ the different exponent is $14$ and the absolute ramification index is eight. On the tame cubic over it these numbers are $44$ and $24$. Multiply the trace character by $b^{-7}$ or $z^{-21}$ respectively to obtain conductor ideal the maximal ideal. These characters match at lengths three and seven, respectively.

To verify the last assertion, take the power sums of $w=1/b$ over the unramified field. On the indicated additive quotients we need only exponents $7,8,9$, since the cubic trace kills all powers of $z$ whose exponents are not multiples of three and contributes a factor three on the others. By Newton's identities the power sums of $w$ at $1,2,3,4,5,6$ vanish modulo two. The seventh reduces to $C'$, the eighth to zero since the only nonintegral coefficient in the polynomial occurs multiplied by eight, and the ninth to zero since the first power sum vanishes exactly. These are the equal-characteristic residues too. Multiplying by unramified coefficients and taking the residue trace proves the assertion.

The low lines match at the lengths used in the last three rows of the table by length-three transfer and the exact tame expansion $b=z^3$ (length nine suffices before truncation). In those rows $a=m-L+1$. Thus the normalized twist theorem applies immediately to the difference with the trivial line. Undoing the additive scaling contributes identical factors by the matched values of $\alpha$ and $\alpha_0$ on the prime, using the norm of $z$ in the cubic case. By projection, with $Q_M=\Ind_{M/T}\one$,
\[
 \frac{W_T(X|_T\,Y|_T)}{W_T(Q_M\,Y|_T)}
 =
 \frac{W_{T_0}(X_0|_{T_0}\,Y_0|_{T_0})}
      {W_{T_0}(Q_{M_0}\,Y_0|_{T_0})}.
\]
Here $T_0$ denotes the unramified extension of $F_0$ with the residue field of $T$. We use the unadjusted transport, so that its weight is precisely $\alpha_0$. The permutation modules have the same prime determinant by the corresponding actions, and their digits form the three-dimensional space dual to the quotient translations. The product lemma therefore restores both permutation terms. The prime determinant of $X_0$ is one by Mixed and $A_{X_0}=A_X$. The unramified power law for the normalized quotients and \eqref{w44:eq:lower-match} now give
\[
        \left(\frac{W_F(XY)}{W_F(Y)^8}\right)^n
             =H_{Y_0}(A_X)^n=J_Y(A_X)^n .
\]
This proves the desired product for the other $30$ representatives.

\begin{proof}[Conclusion of Theorem~\ref{w44:thm:final-local}]
The four-quotient identity of Section~\ref{w44:sec:fixed-local} expresses the normalized product over the tower base. On the first branch the identity over $F$ passes to $T$ by \eqref{w44:eq:tame-four} applied both to $D$ and to $S_X-8\one$. On the second branch we just proved it over $T$. In both cases the original discrepancy is a sign by Signs and the extension degree is odd. Thus it is one. By simultaneous symmetry this covers all $418$ remaining pairs. The earlier $218$ families and Theorem~\ref{w44:thm:eleven} give the assertion for all tests through rank four.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1pt,y=1pt,font=\small]
\fill[ink] (0,70) rectangle (252,89);
\fill[sea] (252,70) rectangle (342,89);
\node[white] at (126,79) {$84$ quartic comparisons};
\node[white] at (297,79) {$30$ weak};
\node[anchor=west,ink] at (0,102) {The last $114$ representatives};
\node[ink] at (82,54) {$32$ families};
\node[sea] at (260,54) {$6$ families};
\node[ink] at (82,39) {$B/F$ of different exponent $4$};
\node[sea] at (260,39) {$M/T$ of different exponent $14$};
\draw[ink,->] (82,29)--(143,14);
\draw[sea,->] (260,29)--(199,14);
\node at (171,5) {$\mathcal R(Y)=1$};
\end{tikzpicture}
\caption{Two calculations of the same four-quotient product. The upper bar counts simultaneous orbits. The family counts below it precede symmetry reduction.}
\end{figure}

\subsection{Scope of the arithmetic proof}
The construction and comparison of Theorem~\ref{w44:main} now follow from the direct assembly with every sign supplied above. We retain the global proof as an independent route. The arithmetic proof uses the geometric product formula in Arithmetic, normalized local transfer, the lower pair results and the split calculation. We do not assert a derivation of those inputs solely from local field theory. The calculation is uniform on the two branches. The file \file{tower.csv} records which argument applies and the product it implies. Its entries are consequences of the proof and do not represent separate evaluations of $114$ octic Gauss sums.

\clearpage
\section{A second proof by global comparison}\label{route:44:18}
We use a substantial part of Henniart's proof of the characteristic-zero correspondence \cite{w44:H}. We specify it before the passage to positive classes in \cite[\S\S4.3--4.4]{w44:Ca}. The same global method with unrestricted monomials already proves existence by ordinary Brauer induction. The point here is to extract a comparison from restricted induction degrees and attach it to the local formula. We neither assume an assigned rank-eight partner nor obtain a purely local proof of the sign identities. The auxiliary automorphic representations may have large rank, and their supports will contain rank-eight terms.

\section{What we import from the global argument}\label{w44:sec:global}
We work with a finite list of representations at a time. Choose a common finite Galois extension $E/F$ and put $D=\operatorname{Gal}(E/F)$. A monomial in this section is
\[
 U_i=\Ind_{D_i}^{D}\chi_i,\qquad D_i\le D,\qquad \dim\chi_i=1,
\]
inflated to $W_F$. We allow reducibility and repeated occurrences. We recall carefully the portion of the global argument used for a finite list of these data. For comparison, in the cyclic number field case Henniart~\cite[Theorem~5]{w44:Henniart2012} proves that global automorphic induction agrees with local induction at every finite place.

\subsection{Monomial comparison}
Use Henniart's common global ground field for the fixed extension $E/F$, with a place completing to $F$. Globalize the inducing fields and characters as in \cite[\S\S4.2--4.3]{w44:Ca}. For each occurrence this gives a global Weil induction and an automorphic induction with matching unramified parameters almost everywhere. At the specified place the Weil component is $U_i$. The automorphic component is an irreducible normalized parabolic induction of unitary supercuspidals, by the lemma in \cite[\S4.4]{w44:Ca}. Write its support with multiplicities as $S_i$.

We use the comparison of local pair gamma factors in the same section. It uses the two global functional equations and auxiliary highly ramified twists away from the specified place. This isolation of the place is part of the imported theorem. It applies to the chosen global objects in pairs and also with the second object replaced by its own contragredient. We take all the inducing data together at the outset. We do not choose new globalizations between comparisons.

For clarity, let $\mathcal U$ be the free abelian group on the isomorphism classes of unitary supercuspidals of all positive ranks over $F$. The basis is orthonormal. Rank extends additively and central character multiplicatively. For $S,T\in\mathcal U$ use products of the factors of the individual pairs, with the product of the two multiplicities as exponent. Then
\begin{align}
 \operatorname{rk} S_i&=\dim U_i,\qquad \omega_{S_i}=\det U_i,\label{w44:eq:centre}\\
 L(s,S_i\times S_j)&=L(s,U_i\otimes U_j),\label{w44:eq:L}\\
 \eps(s,S_i\times S_j,\psi)&=\eps(s,U_i\otimes U_j,\psi).\label{w44:eq:eps}
\end{align}
The last two equalities apply also with the second entries dualized.

Here are details of the passage to these statements. The central characters agree with the determinants almost everywhere by the unramified identity. Their quotient is a global idele class character supported on at most finitely many places. Weak approximation and triviality on principal ideles force this quotient to be trivial. On the automorphic side we use multiplicativity for the unitary support. In the variable $Z=2^{-s}$ the inverse Euler polynomial has its roots on $|Z|=1$, on both sides. For the dual factor evaluated at $1-s$ they lie on $|Z|=1/2$. The epsilon factor is an invertible Laurent monomial. Hence the local gamma identity separates the two Euler polynomials, each normalized by constant term one in its own variable, and the epsilon factor. A unitary unramified twist on either entry simply translates $s$. These observations will let us use twists of the \emph{same} support without a compatibility assumption on auxiliary choices.

\subsection{Pole orders}
Write $\nu_z$ for the unramified character with $\nu_z(t)=z$, also used via determinant. For $|z|=1$ let $T_z$ denote its permutation of the basis of $\mathcal U$. For two integral combinations $M,N$ of our monomials write $v,w$ for the corresponding combinations of the $S_i$. We have
\begin{equation}\label{w44:eq:gram}
 \langle v,T_z w\rangle
   =\langle M,N\nu_z\rangle_{W_F}.
\end{equation}
Indeed take the pole order at zero in \eqref{w44:eq:L} with the twisted second entry dualized, adding pole orders with signs. On the Weil side this counts intertwiners, extended bilinearly. On the other side a pair of unitary supercuspidals with the second dualized gives a simple pole precisely at equality of the two classes and otherwise contributes zero. This is the pole computation in \cite[\S4.5]{w44:Ca}. It works for virtual sums even when zeros occur after division. We will use only selected values of this Gram matrix.

\section{Two unramified inductions}\label{w44:sec:two}
Take a finite list of finite-image irreducibles $A$ of ranks
$r\in\{1,2,3,4,8\}$. Enlarge $E$ to contain the fields they cut out and the unramified extensions $F_5,F_7$ of the indicated degrees. The unramified stabilizer of $A$ is contained in $\mu_r$ by determinants, where $\mu_j$ denotes the group of $j$th roots of unity. It therefore meets $\mu_{35}$ only in $1$.

For $d=5,7$ use
\begin{equation}\label{w44:eq:ind}
 M_d(A)=\Ind_{W_{F_d}}^{W_F}(A|_{W_{F_d}})
      =\bigoplus_{a\in\mu_d} A\nu_a .
\end{equation}
The equality follows by tensoring $A$ with the regular representation of the cyclic quotient. Apply integral Brauer induction to the restriction over $\operatorname{Gal}(E/F_d)$. Induce each term back to $D$. Its degree is
$d[\operatorname{Gal}(E/F_d):D_i]$, a multiple of $d$. This is why none of the required monomial degrees equals eight. Collect all terms for all rows and both degrees, then apply Section~\ref{w44:sec:global} once. Write $v_d(A)$ for the signed sum in $\mathcal U$ attached to that expansion.

\begin{lemma}\label{w44:lem:extract}
For each $A$ there is a unique common basis element $\pi_A$ in the two supports. It has rank $r$, and
\[
 v_5(A)=\sum_{a\in\mu_5} T_a\pi_A,\qquad
 v_7(A)=\sum_{b\in\mu_7} T_b\pi_A.
\]
All displayed multiplicities are one.
\end{lemma}
\begin{proof}
Suppress $A$ from the notation. For $z\in\mu_{35}$, \eqref{w44:eq:gram} and \eqref{w44:eq:ind} give
\[
 \langle v_d,T_z v_e\rangle
  =\#\{(a,b)\in\mu_d\times\mu_e:a=zb\}.
\]
Indeed the quotient $a/(zb)$ is in $\mu_{35}$, so can stabilize $A$ only if it equals one. In particular
\begin{equation}\label{w44:eq:three}
 \|v_d\|^2=d,\quad T_a v_d=v_d\quad(a\in\mu_d),\qquad
 \langle v_5,v_7\rangle=1 .
\end{equation}
The middle identity follows by taking the norm of the difference. Translates of $v_5$ by distinct members of $\mu_7$ are orthogonal, and conversely.

Choose a basis element $\pi$ with nonzero coefficient in both sums. If $\mu_7$ fixes $\pi$, its coefficient $c$ in $v_5$ contributes $(7c)^2\ge49$ to
\[
 \left\|\sum_{b\in\mu_7}T_b v_5\right\|^2=7\cdot5=35 .
\]
This is impossible. As seven is prime, the orbit of $\pi$ under $\mu_7$ has seven elements. Invariance of $v_7$ makes their coefficients identical nonzero integers. They exhaust the squared norm seven. Thus $v_7$ is exactly this orbit sum with a common sign, and positive total rank $7r$ forces sign $+1$ and $\operatorname{rk}\pi=r$.

Now $\mu_5$ acts freely on $\pi$ by the central character, since $5\nmid r$. The same norm and rank argument applies to $v_5$. Finally the two positive sums have inner product one, so their intersection consists of $\pi$ alone.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1pt,y=1pt,font=\small]
\foreach \i in {0,...,6}{
 \foreach \j in {0,...,4}{
  \fill[ink!15] (15*\i,15*\j) circle(2.6pt);
 }}
\foreach \i in {0,...,6} {\fill[sea] (15*\i,30) circle(3.1pt);}
\foreach \j in {0,...,4} {\fill[ink] (45,15*\j) circle(3.1pt);}
\fill[rust] (45,30) circle(4.1pt);
\node[above,ink] at (45,65) {$v_5$};
\node[right,sea] at (96,30) {$v_7$};
\draw[rust] (48,27)--(74,6)--(100,6);
\node[right,rust] at (100,6) {$\pi_A$};
\draw[ink!35] (146,-7)--(146,82);
\node[anchor=west,ink] at (163,69) {Seven orthogonal translates};
\node[anchor=west] at (163,48) {Total squared norm \quad $7\cdot 5=35$};
\node[anchor=west,rust] at (163,24) {A fixed nonzero coordinate};
\node[anchor=west] at (163,3) {Contribution \hfill $\quad(7c)^2\ge49$};
\end{tikzpicture}
\caption{The $35$ twists after extraction. A column is a five-element orbit and a row a seven-element orbit. The inequality on the right is applied to the signed sums before any positivity is known.}
\label{w44:fig:grid}
\end{figure}

\section{Recovering the factors}
\begin{proposition}\label{w44:prop:pair}
For the single finite list in Section~\ref{w44:sec:two}, the constituents extracted in Lemma~\ref{w44:lem:extract} satisfy
\begin{align*}
 \omega_{\pi_A}&=\det A,\\
 \eps(s,\pi_A\times\pi_B,\psi)&=\eps(s,A\otimes B,\psi)
\end{align*}
for every pair in the list. If the ranks differ, their gamma factors agree as well.
\end{proposition}
\begin{proof}
For either degree $d$ the product of all the members of $\mu_d$ is one. Consequently \eqref{w44:eq:centre} applied to the signed expansion of $M_d(A)$ gives
$\omega_{\pi_A}^d=(\det A)^d$. Taking the two coprime powers recovers the central character.

Apply \eqref{w44:eq:eps} with both signed expansions of the same degree $d$, one for $A$ and one for $B$. On the arithmetic side the product is
\[
 \prod_{a,b\in\mu_d}\eps(s,(A\otimes B)\nu_{ab},\psi)
    =\eps(s,A\otimes B,\psi)^{d^2}.
\]
Indeed unramified twisting contributes $(ab)^k$ for a fixed integer $k$ depending on the pair and $\psi$, and $\prod_{a,b}ab=1$. On the automorphic side Lemma~\ref{w44:lem:extract} and the same twist rule give the $d^2$th power of the factor for $\pi_A\times\pi_B$. The two twist exponents need not be identified in advance. Write $E$ for either single factor. It is a nonzero Laurent monomial and is recovered by
\begin{equation}\label{w44:eq:powers}
 \boxed{\qquad E=\frac{(E^{25})^2}{E^{49}}.\qquad}
\end{equation}
Finally, for different ranks the two irreducibles cannot be dual up to unramified twist. Thus all relevant Euler factors, including the dual factors, are one.
\end{proof}

\subsection{Making the lower partners unambiguous}\label{w44:sec:lower}
The global field and supports may depend on the entire finite list. We must ensure that the $\pi_B$ used in the initial tests really are the prescribed $C(B)$. We give the finite enlargement argument since choosing a different list for every separating test could lose simultaneity.

\begin{lemma}\label{w44:lem:lower}
Given finitely many finite-image irreducibles of ranks through four, we can enlarge the list by finitely many more such irreducibles so that every extraction for the enlarged list satisfies $\pi_B=C(B)$ for all the original lower entries. We may include any fixed finite collection of octics in the same comparison.
\end{lemma}
\begin{proof}
Include the trivial line. Every rank-one entry is already determined by its central character. For $B$ of rank $r>1$, comparison with the trivial line fixes the standard conductor, by the exponent of the epsilon function at fixed rank and fixed $\psi$. Its central character is fixed too. There are finitely many supercuspidals of this rank, conductor and central character. Indeed the numerical theorem \cite[Ths.~1.2--1.3]{w43:Hen} gives finitely many unramified families at bounded conductor, and fixing the prime value of the center leaves at most $r$ members per family.

For each candidate different from $C(B)$ choose a distinguishing supercuspidal twist of rank at most $\lfloor r/2\rfloor$ by the local converse theorem \cite[Th.~1.3 and Conj.~1.2]{w38:JL}. The candidates are unitary since their central character is unitary. We may center the distinguishing twist by an unramified character, which translates both gamma functions by the same amount. Take the inverse under the lower correspondence and add this test to the list. It has finite image. In fact some power of Frobenius centralizes the finite inertia image and acts by a scalar, which has finite order by the centered determinant.

Repeat downwards in rank for the added tests. This terminates before choosing $E$. Now proceed upwards from rank one. The added tests of smaller rank have already been identified, so Proposition~\ref{w44:prop:pair} and the pair laws for $C$ exclude each wrong candidate. This proves the assertion for the single enlarged list.
\end{proof}

\section{Identifying the explicit octic}\label{w44:sec:identify}
We recall the separation argument of Split \S5. For a centered octic of Swan nine the standard root and four normalized readings distinguish all the split classes. Put
\[
 G=(1+T\F_2[T])\bmod T^{10},\qquad g_j=1+T^j.
\]
Use the four polynomials
\[
 g_1,\qquad a=1+T+T^2,\qquad b=1+T+T^3,\qquad c=1+T^2+T^3 .
\]
For $f$ in this list take a digit $d$ with $f=\prod_\sigma(1+d^\sigma T)$ over its Frobenius orbit, of length $m=\deg f$. Over the unramified degree-$m$ extension take the character trivial at $t$ and on residue roots, with value $(-1)^{\operatorname{Tr}(d\bar z)}$ at $1+tz$. Induce it to $F$ to obtain $P_f$. The orbits are regular, so these are irreducible. Write $\delta_f=(\det P_f)(t)=(-1)^{m-1}$.

For centered $X$ put
\begin{equation}\label{w44:eq:read}
 h_f=\frac{W(X\otimes P_f)}{W(X)^{\deg f}\delta_f^{\,9}} .
\end{equation}
In particular one divides by $-1$ at the quadratic probe. On the split side use the identical quotient with the octic and $C(P_f)$. By Split (S2) and \S5, the split readings are the values $H(f)$ of a character of $G$ with $H(g_9)=-1$. Recall why they suffice. In $G$,
\[
 a g_1=g_3,\qquad bcg_1=g_7,\qquad b g_1^3g_3g_5=g_1^8 g_9 .
\]
These identities recover $H$ on $g_1,g_3,g_5,g_7,g_9$, whose cyclic factors have orders $16,4,2,2,2$. Their successive powers by two have distinct initial degrees exhausting $1,\ldots,9$. There are therefore $256$ primitive characters. The construction in Split gives eight distinct standard roots for each at fixed prime value. Its exhaustion argument, using \cite{w43:Hen}, gives all $2{,}048$ centered split classes.

In particular we can specify the algorithm by taking \eqref{w44:eq:read}, $W(X)$ and the centered prime value, and returning the compact induction with these labels. To recall the field in the construction, set $H(g_{9-i})=(-1)^{a_i}$ for $0\le i\le4$ and $A_H=\sum_{i=0}^4 a_i T^i$. With an integral lift $A_*$ having constant term one, one uses a prime $x$ satisfying
\[
 x^8=t(-A_*(x)+x^7),\qquad \beta=(tx)^{-1},
\]
and selects the extension of the type by the standard root as in Split \S5. The following proof also shows directly that the arithmetic readings occur in the split list. This way of establishing occurrence does not use the mixed-characteristic transport.

\begin{proof}[Completion of the proof of Theorem~\ref{w44:main} over $\Q_2$]
First center both inputs. For the given $X,Y$ use the finite list consisting of $X,Y,\one$ and the four $P_f$, enlarged as in Lemma~\ref{w44:lem:lower}. The latter lemma identifies all the lower partners in this list. Proposition~\ref{w44:prop:pair} against the trivial line gives the standard root and the standard conductor $8+9=17$ for $\pi_X$. Its center is $\det X$. It is therefore one of the centered split classes just described. Applying the proposition to each $P_f$ gives exactly \eqref{w44:eq:read} for this class. Uniqueness in the split list yields $\pi_X=\Pi_X$. The formula in Mixed (M6), gives precisely these same four readings.

Now apply Proposition~\ref{w44:prop:pair} to $X,Y$ in that same list. The ranks are unequal. This gives the claimed gamma identity for the chosen test. If we change $Y$, the auxiliary list may change but the five readings still select the same $\Pi_X$. Hence the assertion holds for every test.

Centering any irreducible requires only an unramified twist. Undo these twists by shifting $s$, using the unramified equivariance of the two constructions. For a change of additive character the two determinant terms agree by
\[
 \det(X\otimes Y)=(\det X)^m(\det Y)^8
     =\omega_{\Pi_X}^{\,m}\omega_{C(Y)}^{\,8}.
\]
The absolute-value terms agree by rank. This proves the assertion with all normalizations.
\end{proof}

\subsection{A second check on bijectivity}
Over $\Q_2$ we can also prove injectivity without transporting the octics to equal characteristic. Take two centered octics $X,X'$ with identical readings, including the standard root. Include both in the same list. Their extracted constituents coincide by split separation, so the two five-element supports coincide. By \eqref{w44:eq:gram},
\[
 \langle M_5(X),M_5(X')\rangle_{W_F}=5.
\]
Some constituent must be shared. Thus $X'\simeq X\nu_a$ with $a^5=1$. Centering gives $a^8=1$, hence $a=1$. The numerical count in \cite{w43:Hen} now gives surjectivity on centered classes. Indeed there are $256$ families on each side, each with trivial unramified stabilizer and eight centered members. The standard root varies by $z^9$ on twisting the octic by $\nu_z$ for $|z|=1$, and \eqref{w44:eq:read} is unchanged since the test slopes are lower. This also verifies independence of the choice of centering.

\section{The quartic value and the scope of verification}
For centered $X$ and unitary $Y$ put $w=\Sw(Y)$ and suppose $w>m$. Factor $A=A_H$ over the residue closure. For each orbit of factors $1+dT$ take the corresponding induced probe, now twisted to be centered. Let $L_A$ be their direct sum with multiplicities, allowing the empty sum. Define
\[
 J_Y(A)=\frac{W(L_A\otimes Y)}{W(Y)^{\deg A}},\qquad
 J_Y(g_4)=J_Y(g_1)^4 .
\]
\begin{corollary}\label{w44:cor:high}
Over $\Q_2$ we have the unsquared identity
\[
 \frac{W(X\otimes Y)}{W(Y)^8 J_Y(A)}=
 \begin{cases}
 H(g_4)J_Y(g_4),&(m,w)=(4,5),\\
 1,&\text{otherwise}.
 \end{cases}
\]
\end{corollary}
\begin{proof}
Theorem~\ref{w44:main} transfers the left numerator to the explicit split octic. Apply Higher (H1). The remaining lower factors agree by the pair laws through $(4,4)$.
\end{proof}

Thus the sign $+1$ concerns the quotient \emph{after} division by the predicted correction. For example, if the correction is $i$, both $i$ and $-i$ square to $-1$. They give opposite $25$th powers. Equation~\eqref{w44:eq:powers} recovers the correct value without a square-root convention.

\subsection{What the local calculation requires}
The coordinate and orbit arguments use the stated Gram identities and orbit data. At the last jump we use the correction at $g_4$ and the parity calculation. We take the $114$ rows as inputs when we determine the target phases. We separately test recovery on roots of unity by

enumerating twists in $\mu_{35}$.

We derive the Tate sums and reduce the Weil representations to these algebraic inputs in the text. We list the verified algebraic steps in the \hyperlink{kmformal}{guide to the formal proofs}. In Sections~\ref{w44:sec:monomial-local}--\ref{w44:sec:fixed-local}

we reduce the direct calculation to the list in \file{remaining.csv}.
In Sections~\ref{w44:sec:struct} and~\ref{w44:sec:products} we settle
the remaining cases arithmetically. The global proof is
independent. The global comparison, identification of the local
representations, and underlying analytic and compact-induction
arguments use the mathematical proofs in the text.

\clearpage
\section{Paired traces and a simultaneous action on the six weak families}\label{route:44:24}
\label{w44:sec:simultaneous}

For the six weak families of Theorem~\ref{w44:thm:structure} we now
realize inertia and a chosen Frobenius together on an eight-dimensional
subspace of the supercuspidal representation already selected. First we
compare the phases of two implementing operators, allowing a vanishing
trace at Frobenius.

\subsection{A trace on a space of maps}
Let $H$ be a group, $Z$ a normal subgroup with finite quotient $A$, and
$\rho,\sigma$ irreducible complex representations of finite positive
dimension on $V,W$. Suppose that $Z$ acts by the same scalar character
on both. Let a group $\Gamma$ act on $H$ preserving $Z$. Suppose that
representations $R,T$ of $\Gamma$ implement this action on $\rho,\sigma$,
respectively. Thus $R(g)\rho(h)R(g)^{-1}=\rho(g\cdot h)$, and similarly
for $T$. We fix the identification of $H$, including the lifts of the labels.
For representatives $s_a$ of $a\in A$ put
\[
 \mathcal B(g)=\frac{1}{|A|}\sum_{a\in A}
 \operatorname{tr}(\rho(s_a)R(g))\,
 \operatorname{tr}(T(g)^{-1}\sigma(s_a)^{-1}).
\]

\begin{proposition}\label{w44:paired-trace}
The expression is independent of the representatives. It vanishes
identically if $\rho$ and $\sigma$ are inequivalent. Otherwise it is
the character $\delta$ determined by $U R(g)=\delta(g)T(g)U$
for any $H$-isomorphism $U:V\to W$. In particular $\mathcal B(1)$
decides equivalence on $H$.
\end{proposition}

\begin{proof}
On $E=\operatorname{Hom}(W,V)$ set
\[
 D_a(L)=\rho(s_a)L\sigma(s_a)^{-1},\qquad
 F_g(L)=R(g)LT(g)^{-1}.
\]
The scalar actions cancel, so $D$ is a representation of $A$. Its
average $P$ projects onto $\operatorname{Hom}_H(W,V)$. Conjugation by
$F_g$ permutes the $D_a$, whence $F_g$ commutes with $P$. On rectangular
matrix units the trace of $L\mapsto XLY$ is
$\operatorname{tr}(X)\operatorname{tr}(Y)$. It follows that
$\mathcal B(g)=\operatorname{tr}(PF_g)$ is the trace on the invariant
space. By Schur's lemma this space is zero or the line through $U^{-1}$.
On that line $F_g(U^{-1})=\delta(g)U^{-1}$, which also shows that
$\delta$ is a character.
\end{proof}

For a unitary action, comparison with itself gives mean square modulus
one for the traces $\operatorname{tr}(\rho(s_a)R(g))$. Some trace thus
has modulus at least one. The formula requires no choice of such a term.

\subsection{Finite precision}
Suppose that the representatives, their actions, and the actions of a
finite generating set of $\Gamma$ are supplied, with matrix entries
given by approximations of certified accuracy. An absolute error less
than $1/3$ suffices at the identity. In the equivalent case suppose that
we know a positive integer $q$ such that $g^q$ belongs to the commutator
subgroup. Alternatively, if $\det R(g)=\det T(g)$, take $q=\dim V$.
Either hypothesis gives $\delta(g)^q=1$. For $q>1$ distinct roots have
distance at least $2\sin(\pi/q)\ge 4/q$. With error less than $1/q$, only the correct root lies within
$2/q$ of the approximation. For $q=1$ the value is already
known.

To achieve these bounds, first bound both trace factors in every
summand by a rational $M$ using enclosures of radius one. Errors at
most $\epsilon\le1$ in each factor give error at most
$(2M+1)\epsilon$ in the mean. Inverses can be computed by refining
until the determinant is separated from zero. If the character is
trivial on all generators, an actual simultaneous isomorphism is obtained
by projecting the matrix units by $P$. At least one projection is
nonzero. Refine the finitely many computations together until an entry
is certified nonzero. This projected map is invertible and fixed by
every $F_g$. Its inverse gives $U$.

\subsection{The action to be realized}
Return to $F=\Q_2$, with $O=\mathbf Z_2$ and $t=2$. Let $X$ be a
centered member of one of the six weak families and let $\varphi$
represent the image of $t$ under geometric reciprocity. Write
$V=V_X$, $H=X(I_F)$, $Z=H\cap\mathbf C^\times$ and $R=X(\varphi)$,
so $\det R=1$. Our notation $A=H/Z$ in this section denotes the
projective inertia group.

\begin{theorem}\label{w44:simultaneous}
Let $\Pi_X$ be the compactly induced representation of
Section~\ref{w44:partSplit} selected in Theorem~\ref{w44:main}.
There are a complex linear injection $\mathcal I:V\to\Pi_X$ and matrices
$k_h,k_R\in\GL_8(O)$ with
\[
 \Pi_X(k_h)\mathcal I=\mathcal I h \quad(h\in H),\qquad
 \Pi_X(k_R)\mathcal I=\mathcal I R .
\]
Thus every element generated by inertia and this Frobenius acts on
the same subspace by the restriction of a single compact matrix.
\end{theorem}

\begin{proof}
\emph{The binary module.}
We use the digit self-twists of Section~\ref{w44:sec:struct} and the
common quotient of Section~\ref{w44:partMixed}. Write $k,h$ for the
bits at $g_3,g_5$ in the translation calculation. The 64 character
lines in $\operatorname{End}(V)$ are indexed by $D=\ker p(\Phi)$,
where $\Phi d=d^2$ and
\[
 p(z)=1+hz+(k+1)z^2+z^3+(k+1)z^4+hz^5+z^6 .
\]
Take unramified constants large enough to contain all roots, allowing
a degree divisible by $4n$ for the corresponding $n=15,9,3$ of
Section~\ref{w44:sec:struct}. Restricting the constants to odd degree
could lose part of this action. On the first unit digit $y$ the sign of $d$ is
$(-1)^{\operatorname{Tr}(dy)}$, with the absolute residue trace.
Here $y$ ranges over the whole enlarged residue field. Frobenius
therefore permutes the signs by squaring or inverse squaring according
to convention, as
$\operatorname{Tr}(d y^{1/2})=\operatorname{Tr}(d^2 y)$.
The residue action is preserved by the common quotient, and the
unramified adjustment has no effect on conjugation.

The independent signs identify $A$ with $D^\vee$, since the kernel
of conjugation consists of the scalar matrices. The trivial character
occurs once, so $V$ is irreducible on the finite group $H$. The
commutator gives a nondegenerate alternating form $b$ on $A$ by
$[x,y]=(-1)^{b(xZ,yZ)}$. Indeed the commutator is bilinear on the
elementary abelian quotient, and a lift of a radical element is scalar
by Schur's lemma. Moreover $H$ is a $2$-group. Its quotient by the
wild image is cyclic of odd order. Every element of odd order in $H$
is scalar and hence fixed by Frobenius, whereas squaring and inverse
squaring have no nonidentity fixed point in the tame quotient. Taking
the odd part of any lift shows that the quotient is trivial.

Let $\gamma$ be conjugation by $R$ on $H$ and let $c$ be its action
on $A$. The minimal polynomial of $\Phi$ on $D$ is $p$. Indeed a
nonzero polynomial of degree less than six in $\Phi$ gives an additive
polynomial of degree less than 64 and cannot vanish on $D$. Since
$p$ is reciprocal, duality and inversion preserve this minimal
polynomial. Consequently $c$ is cyclic on the six-dimensional space
$A$, and $c-1$ is invertible since $p(1)=1$. For $(k,h)=(0,0),(1,0),(1,1)$
the polynomials $p$ are respectively the reductions of
$\Phi_3\Phi_5,\Phi_9,\Phi_3\Phi_{12}$, with orders $m=15,9,12$ for $c$.
In the last case the reduction is $\Phi_3^3$ and the multiplicity
at a primitive cube root in $z^{3\cdot2^a}-1$ is $2^a$.
In this case we lift by the companion of
\[
       \Phi_3(z)\Phi_{12}(z)=1+z-z^3+z^5+z^6.
\]
In each case the integral polynomial divides $z^m-1$ and the reduction
has order $m$. Choosing a cyclic basis thus gives a faithful integral
action $g\mapsto A_g$ of $\mathcal C=\langle c\rangle$ lifting its action on
$A=\F_2^6$.

The difference $\gamma^m(x)x^{-1}$ is a scalar character of $A$
fixed by $c$, since $\gamma$ fixes the scalars and commutes with
$\gamma^m$. It is trivial by invertibility of $c-1$. Hence
$R^m=\alpha I$ by Schur's lemma, and $\alpha^8=1$. Choose a root of
unity $\lambda$ of $2$-power order with $\lambda^m=\alpha$. We may
invert the odd part of $m$ on the group of eighth roots, then take
successive square roots. Now $S_c=\lambda^{-1}R$ defines an action
$g\mapsto S_g$ of $\mathcal C$ on $V$.

\smallskip
\noindent\emph{The finite operators.}
Set $J=(1-c)^{-1}$ and $B(v,x)=b(v,Jx)$. The adjoint of $c$ for
$b$ is $c^{-1}$, so $J^*=(1-c^{-1})^{-1}=1-J$. Thus $B$ is
$c$-invariant and $B+B^t=b$. This avoids averaging over $\mathcal C$ in
characteristic two, even for the nonsemisimple action of order 12.
On $\mathbf C[A]$ let
\[
    L_v e_x=(-1)^{B(v,x)}e_{x+v},\qquad P_g e_x=e_{gx}.
\]
Then $L_vL_w=(-1)^{B(v,w)}L_{v+w}$ and
$P_cL_vP_c^{-1}=L_{cv}$. For each basis vector $v_j$ of $A$ choose
a lift $h_j\in H$. Map $h_j$ to $a_jL_{v_j}$ where
$a_j^2=h_j^2(-1)^{B(v_j,v_j)}$ in $\mathbf C^\times$, and send $Z$
to its given scalars. These rules give a representation $\theta$ of
$H$. The commutators and squares are correct, and every element has
a unique expression as an ordered binary word in the $h_j$ times a
central element. All the chosen scalars have $2$-power order.

For $v=xZ$ both $P_c\theta(x)P_c^{-1}$ and $\theta(\gamma x)$ are
scalar multiples of $L_{cv}$. Write
\[
 P_c\theta(x)P_c^{-1}=\chi(v)\theta(\gamma x).
\]
The ratio is multiplicative and trivial on $Z$, so $\chi$ is a sign
character of $A$. Put
$\eta(v)=\chi((c-1)^{-1}v)$. Since
$\eta(cv)/\eta(v)=\chi(v)$, replacing $\theta(x)$ by
$\eta(xZ)\theta(x)$ gives exact covariance. The character of $V$
vanishes off $Z$, since every noncentral element is conjugate to its
negative. Its inner product with the corrected character of $\theta$
is therefore $8\cdot64/|A|=8$ by their common scalar action
\cite{w26:Serre1977}. Fix an $H$-equivariant injection
$i:V\to\mathbf C[A]$.

\smallskip
\noindent\emph{An orbit in the compact induction.}
Write $\pi=\Pi_X=\mathrm{c\text{-}Ind}_N^{\GL_8(F)}\Lambda$ with
left covariance and right translation, as in
Section~\ref{w44:partSplit}. Here $N$ is open, contains the
center, and is compact modulo the center. In particular the part $N_0$
of determinant valuation zero is compact, by taking valuations on the
center. With block sizes $1,1,6$ put
\[
 u(y_0,y)=\begin{pmatrix}1&y_0&y\\0&1&0\\0&0&I_6\end{pmatrix},
 \qquad D(a)=\operatorname{diag}(a,1,I_6),\qquad
 g^\sharp=\operatorname{diag}(1,1,A_g).
\]
Write $U$ for this additive row group. On the compact open subgroup
$N\cap U$ take a weight of $\Lambda$, which here is a character. Extend it to a nontrivial
additive character of $U$. Indeed we may extend on a larger box modulo
a small box in the kernel, using an extra digit if the weight is
trivial. For a fixed character $\psi_0$ of conductor ideal $O$, the
row-column pairing through $\psi_0$ identifies the characters of this
finite quotient with the quotient of the dual boxes, by nondegeneracy
and cardinality. A representative column gives the extension.
Conjugating the inducing pair by a lower change of basis, we can
therefore take the weight to be $\psi_0(y_0)$. This auxiliary
character is used only in the orbit construction.

We separate the translates by $\mathcal C$. Choose a row $v$ outside the
finitely many proper kernels $v(A_g-I)=0$ for $g\ne1$. Scale it so
that every $v(A_g-I)$ exceeds a bound for the lower blocks of $N_0$
in the maximum norm. Conjugate the inducing pair by the inverse of
the shear with lower block $\left(\begin{smallmatrix}1&v\\0&I_6\end{smallmatrix}\right)$
and first block 1. This fixes the column defining the row weight.
In the new coordinates $N\cap U g^\sharp$ is empty for $g\ne1$.
Indeed undoing the shear would give a lower block with off-diagonal
row $v(A_g-I)$ and determinant of valuation zero.

Conjugate the pair once more by $D(t^L)$ with $L$ large. This
preserves the separation. Let $f$ be the identity-coset section of
the chosen weight vector. With Haar probability measure on $U(O)$ put
\[
 w=\int_{U(O)}\psi_0(-t^{-L}y_0)\pi(u(y_0,y))f\,du .
\]
At 1 we obtain $f(1)$ times the positive measure of $N\cap U(O)$,
where $N$ now denotes the final conjugate. Thus $w$ is a nonzero
vector of weight $\psi_0(t^{-L}y_0)$. The supports of $\pi(g^\sharp)w$
lie in the pairwise disjoint sets $NU(O)(g^\sharp)^{-1}$, since the
integral row group is normalized by $g^\sharp$.

For $x\in\F_2^6$, $g\in \mathcal C$ and $a\in U_L=(1+tO)/(1+t^LO)$ put
\[
 T(x)=\begin{pmatrix}1&0&0\\0&1&0\\0&t^{L-1}\widetilde x&I_6\end{pmatrix},
 \qquad w_{x,g,a}=\pi(T(x)D(\widetilde a)g^\sharp)w ,
\]
using integral lifts. Changes of lift give matrices of depth $L$ in
the lower block or in the first diagonal entry. They commute with
$D(t^L)$ and hence, by smoothness before this last conjugation, fix
$f$ and its finitely many $\mathcal C$-translates for sufficiently large $L$.
They also normalize $U(O)$ and preserve the projected weight, so the
vectors are independent of the lifts. Conjugation gives the row weight
\[
       \psi_0(t^{-L}\widetilde a^{-1}y_0)\,(-1)^{\bar y x}.
\]
Indeed the first coordinate becomes
$\widetilde a^{-1}(y_0+t^{L-1}y\widetilde x)$ and
$\widetilde a\equiv1\bmod t$. The conductor separates the distinct
$a$, and the residue pairing separates the $x$. For each fixed pair
$(x,a)$ the vectors are independent by the disjoint supports before
the common translation. Their span thus identifies with
$\mathbf C[A]\otimes\mathbf C[\mathcal C]\otimes\mathbf C[U_L]$.

\smallskip
\noindent\emph{Selection of the subspace.}
The matrices $T(v)$ translate $x$, the rows $u(0,y)$ act by the
displayed signs, and $D(a)$ translates the last coordinate. The
matrix $c^\sharp$ sends $(x,g,a)$ to $(cx,cg,a)$. Thus
$T(v)u(0,\widetilde{r(v)})$ realizes $L_v$ with $r(v)x=B(v,x)$.
Choose a character $\xi$ of $U_L$ whose image contains all the
required scalars, including $\lambda$. We can take $L$ large enough
at the outset. Indeed squaring a unit of depth $r>1$ increases its
depth by exactly one in $\Q_2$, and a character of the resulting
cyclic subgroup extends to the finite abelian group. On the line
through $\sum_a\xi(a)^{-1}[a]$, the operator $D(a_0)$ acts by
$\xi(a_0)$. Hence each corrected $\theta(x)$ is effected by a product
of compact matrices, which is itself one compact matrix.

Suppressing this last eigenline, define
\[
    \mathcal I(v)=\sum_{g\in \mathcal C} P_g i(S_g^{-1}v)\otimes[g].
\]
The identity component proves injectivity. The covariance of
$\theta$ gives $H$-equivariance in every component. Reindexing by
$g\mapsto cg$ shows that $c^\sharp$ realizes $S_c$ on the image.
Taking $\xi(a_0)=\lambda$ gives $k_R=D(a_0)c^\sharp$ for $R$.
All changes of inducing pair were implemented by isomorphisms of
the compact inductions. Transporting the injection back through these
isomorphisms leaves the displayed group operators unchanged.
\end{proof}

\subsection{Recovery and the scope of the comparison}
Write $W=\mathcal I(V)$ and $j:W\hookrightarrow\pi$ for its inclusion.
Take a principal congruence subgroup deep enough to fix $W$ pointwise.
It is normal in $\GL_8(O)$, so adjoining the matrices $k_h,k_R$ gives
a compact open subgroup preserving $W$. Let $M$ be its product with
the ambient center. The given central character acts on $W$.
We can recover $\pi$ from this actual $M$-module. With the invariant
unitary form on the centered compact induction and the induced form
on $W$, define
\[
 \mathcal A f=\sum_{g\in M\backslash \GL_8(F)}\pi(g^{-1})j f(g),
 \qquad (\mathcal D v)(g)=j^*\pi(g)v
\]
between $\mathrm{c\text{-}Ind}_M^{\GL_8(F)}W$ and $\pi$. The second
map has the required support, since the sections for $v$ and a basis
of $jW$ have compact support modulo the center. The maps are equivariant
and adjoint for the coset sum norms. By Schur's lemma
$\mathcal A\mathcal D=dI$ with $d>0$, since $\mathcal D j$ evaluated
at 1 is the identity. Thus $d^{-1}\mathcal D\mathcal A$ is an
idempotent with image isomorphic to $\pi$. On the projected identity
fiber $\mathcal A$ recovers $j$, since it has this restriction before
projection and $\mathcal A(d^{-1}\mathcal D\mathcal A)=\mathcal A$.

Comparing $V$ and $W$ with Proposition~\ref{w44:paired-trace} gives
one from 64 summands, as $\mathcal I$ intertwines both actions. After restoring $\lambda$
we use the cyclic action generated by the actual $R$, whose order
may exceed $m$. For two centered octics with common inertia data on
the same prime lift, equality of determinants permits $q=8$ in the
precision bound. An additional unramified twist of the second action
by a sign changes the paired trace at Frobenius by that sign. This
measures the change without deciding which sign gives the prescribed
local constant.

The group relations hold on $W$. We assert no splitting into $\GL_8(O)$
and require no ambient scalar lifts. The inducing character alone
cannot carry this eight-dimensional action. In the terminology of
\hyperlink{work26}{Chapter~26}, H5 through test rank four on this
same candidate comes from Theorem~\ref{w44:main} with its comparison
inputs. The paired trace does not imply H5. We use the digit action
of the six weak families. We return to the other 32
in Theorem~\ref{w44:thm:structure} in Section~\ref{w44:sec:octics}. The formal calculations of the
preceding section do not include this compact induction proof.

\section{Simultaneous realization with two local digits}
\label{w44:sec:digits}

The proof of Theorem~\ref{w44:simultaneous} used the invertibility of
$1-c$ to construct an invariant bilinear form with prescribed
symmetrization. Such a form need not exist when $c$ has fixed vectors.
For example, on the symplectic plane let $c$ fix $e_1$ and send $e_2$
to $e_2+e_1$. Invariance of $B$ on $(e_1,e_2)$ and $(e_2,e_2)$
forces $B_{11}=0$ and $B_{12}+B_{21}=0$. We can nevertheless realize
the operators by retaining a second digit in each coordinate and
then taking a common fixed space.

\begin{theorem}\label{w44:two-digits}
Let $F$ be a local field with residue field $k$ of characteristic two,
ring of integers $O$ and uniformizer $t$. Let $H\subset\GL(V)$ be a
finite $2$-group acting irreducibly on a nonzero finite-dimensional
complex space $V$. For $Z=H\cap\mathbf C^\times$ suppose that
$A=H/Z=\F_2^r$ with commutator $[h,h']=(-1)^{b(hZ,h'Z)}$
for a nondegenerate alternating form $b$. Let $R\in\GL(V)$ normalize
$H$ and have determinant of $2$-power order.

Fix a supercuspidal representation
$\pi=\mathrm{c\text{-}Ind}_N^{\GL_n(F)}\Lambda$, with $N$ open,
containing the center and compact modulo it, and $\Lambda$
finite-dimensional and smooth. If $n>2$ and $s=n-2\ge r$, there
are an injection $\mathcal I:V\to\pi$ and individual matrices
$k_h,k_R\in\GL_n(O)$ such that
\[
     \pi(k_h)\mathcal I=\mathcal I h\quad(h\in H),\qquad
     \pi(k_R)\mathcal I=\mathcal I R .
\]
\end{theorem}

\begin{proof}
Let $\alpha(h)=RhR^{-1}$, let $c$ be induced by $\alpha$ on $A$, and
put $m=\operatorname{ord}(c)$. The form $b$ is preserved by $c$.
We account for the phases of the lift of $c$ and of its integral
orbit separately.

\smallskip
\noindent\emph{The coefficient ring.}
In mixed characteristic put $a=v_F(2)+1$, with $v_F(t)=1$.
The image $S$ of the integers in $O/t^aO$ is $\mathbf Z/4$, since
$2$ survives and $4$ vanishes. Put $\epsilon=2$. In equal
characteristic take $a=2$, $S=\F_2[t]/(t^2)\subset O/t^2O$ and
$\epsilon=t$. Thus $\epsilon^2=0$ and $S/\epsilon S=\F_2$.
Fix an additive character $\psi_0$ of conductor ideal $O$ and
choose a unit $\xi$ so that
\[
    \chi(z)=\psi_0(t^{-a}\xi\widetilde z)\quad(z\in S),
    \qquad \chi(\epsilon)=-1 .
\]
Here a tilde denotes an integral lift. This choice is possible because
$\epsilon$ generates the last nonzero ideal of $O/t^aO$ and the
last-digit character is nontrivial.

We lift the matrices $b,c$ to $J,D$ over $S$ with
$J-J^t=\epsilon b$ and $D^tJD=J$. In mixed characteristic lift $b$ to an integral skew matrix with zero diagonal
and reduce it modulo four to obtain $J$. For any lift $D_0$ of $c$,
write $D_0^tJD_0-J=\epsilon\Delta$. The binary matrix $\Delta$
is alternating by skewness and the zero diagonal.

In equal characteristic start with a quadratic refinement $q_0$ of
$b$. The function $q_0(cx)+q_0(x)$ is linear and vanishes on
$\ker(c-1)$, hence equals $\ell((c-1)x)$ for some linear $\ell$.
Then $q=q_0+\ell$ is invariant. Choose $X$ with $X+X^t=b$ and
$x^tXx=q(x)$ by a triangular choice with the prescribed diagonal.
Take $J=b+\epsilon X$ and $D_0=c$. Now
$\Delta=c^tXc-X$ is symmetric by invariance of $b$ and has zero
diagonal by invariance of $q$.

In either case take $Y+Y^t=\Delta$, put $P=b^{-1}Y$ and set
$D=D_0(1+\epsilon P)$. The adjustment adds
$\epsilon(P^tb+bP)=\epsilon\Delta$ to $D_0^tJD_0$, cancelling
the defect. Since $D^m$ is the identity modulo $\epsilon$,
we have $D^{2m}=1$.

\smallskip
\noindent\emph{Descent to the labels.}
Put $M=S^r$ and $K=\epsilon M$. On $\mathbf C[M]$ use
\[
 L_v e_x=\chi(v^tJx)e_{x+v},\qquad P_D e_x=e_{Dx}.
\]
Then $L_vL_w=\chi(v^tJw)L_{v+w}$, the commutator is
$(-1)^{b(\bar v,\bar w)}$, and $P_D L_vP_D^{-1}=L_{Dv}$.
The bars denote reduction to $A$. As $J$ pairs $K$ with itself
to zero, the $L_k$ for $k\in K$ form an ordinary action, central
among the $L_v$ and normalized by $P_D$. On each coset of $K$ the
sum $\sum_{k\in K}L_k e_x$ is nonzero by disjoint supports, and
spans the invariant vectors there by transitivity. The common fixed
space $W$ thus has dimension $|A|$.

On $W$, lifts of one label differ by scalars of $2$-power order,
and $L_v^2$ is scalar since $2v\in K$. As in
Section~\ref{w44:sec:simultaneous}, scale the operators of basis
lifts to match their squares in $H$, and give $Z$ its original
scalars. Ordered binary words and the commutator relations give
a representation $\theta$ of $H$. Its noncentral traces vanish by
translation on $A$, and those on $V$ vanish by conjugation. The
character norm on $V$ gives $d^2=|A|$ for $d=\dim V$, and the
character inner product with $\theta$ gives multiplicity $d$.

The ratio of $\theta(\alpha(h))$ to $P_D\theta(h)P_D^{-1}$ is
scalar since their labels agree. It is a character trivial on $Z$,
so by nondegeneracy it equals $(-1)^{b(\bar w,c(hZ))}$ for some
$w\in M$. Thus $T=L_wP_D$ implements $\alpha$ on $\theta$.

\smallskip
\noindent\emph{The first phase.}
The operator $T^{2m}$ is a scalar of $2$-power order times a single
$L_v$, by the multiplication law and $D^{2m}=1$. Thus $T^m$ on
$W$ has $2$-power order. So does $R^m$. Indeed
$\alpha^m(h)h^{-1}$ is a sign character of $A$ and hence is realized
by commutation with some $h_0\in H$. By Schur's lemma
$R^m=\eta h_0$, and $\eta^d=(\det R)^m/\det h_0$ has $2$-power
order, as does $\eta$ since $d$ is a power of two.
On the nonzero space $\operatorname{Hom}_H(V,W)$ covariance now
gives an operator $f\mapsto T^m fR^{-m}$ of $2$-power order. Choose
an eigenvector $i\ne0$ with eigenvalue $\beta$. Then $i$ is injective and $T^m i=\beta i R^m$. This suffices even
when $P_D^m$ is nontrivial on $W$.

\smallskip
\noindent\emph{The integral orbit and the second phase.}
Pad $D$ by the identity to size $s$, take any invertible lift
$\widehat D$ over $O$, and put $g=\operatorname{diag}(1,1,\widehat D)$.
The residue action has order $m$. Choose a residue row with orbit
of length $m$ by taking a generator in each cyclic summand of the
row module in rational canonical form. A power fixing this one row
fixes every summand.

Use the row group $u(y_0,y)$ of Section~\ref{w44:sec:simultaneous}
with block sizes $1,1,s$. As there, choose a weight vector on its
compact open intersection with $N$, extend the character nontrivially,
and change the lower basis to give the character $\psi_0(y_0)$.
Lift the chosen residue row and scale it by a large negative power
of $t$ to obtain $v$. For every integer $j$ not divisible by $m$,
the unscaled difference row for $\widehat D^j-I$ has a unit entry.
Hence one scaling makes $v(\widehat D^j-I)$ exceed the bound for
the lower blocks of the determinant-valuation-zero part of $N$ for
all these $j$. The inverse shear of the preceding section preserves
the weight and makes the new $N$ disjoint from the full row group
times $g^j$ whenever $m\nmid j$.

Let $f$ be the corresponding identity-coset vector. Since $g^m$ is
the identity modulo $t$, repeated squaring brings it arbitrarily
close to the identity. Indeed squaring a matrix congruent to 1
modulo $t^l$ gives 1 modulo $t^{l+1}$ for $l\ge1$. By smoothness
there is $b_0\ge0$ with $\pi(g^{m2^{b_0}})f=f$. Fix this bound
before dilating the first coordinate by $t^L$. The dilation commutes
with $g$, which also preserves the integral row group and its weight
$\psi_0(t^{-L}y_0)$. Thus the same power fixes the projected vector
$f_*$ after dilation. As before, projection against the inverse
weight is nonzero by evaluation at 1.

Take a nonzero eigencomponent $w_0$ of $f_*$ under $\pi(g^m)$,
of eigenvalue $\delta$ with $\delta^{2^{b_0}}=1$. It is a linear
combination of the $\pi(g^{mj})f_*$. The vectors
$w_i=\pi(g^i)w_0$ for $0\le i<m$ are independent. Indeed their
supports lie in unions of the sets $NU(O)g^{-i-mj}$, where $U(O)$
is the integral row group and $N$ is now the dilated subgroup.
Intersection for distinct $i$ would contradict the shear separation.
We have $\pi(g)w_{m-1}=\delta w_0$.

For $L>a$, $x\in(O/t^aO)^s$ and $z\in U_L=(1+t^aO)/(1+t^LO)$ set
\[
 X(x)=\begin{pmatrix}1&0&0\\0&1&0\\0&t^{L-a}\widetilde x&I_s\end{pmatrix},
 \qquad E(z)=\operatorname{diag}(\widetilde z,1,I_s),\qquad
 f_{x,z,i}=\pi(X(x)E(z))w_i .
\]
For large $L$ the changes of lift fix $w_i$. The depth-$L$ lower
translations and first-coordinate units commute with the dilation,
fix the original vector by smoothness, and preserve the projected
weight. Their subgroups are normalized by $g$. Direct conjugation
gives the row weight
\[
    \psi_0(t^{-L}\widetilde z^{-1}y_0)\,
    \psi_0(t^{-a}y\widetilde x),
\]
since $\widetilde z\equiv1\bmod t^a$. The conductor separates
the pairs $(x,z)$, and at fixed $(x,z)$ we have a common invertible
translate of the independent $w_i$.

Restrict $x$ to $M$ padded by zeros. Now
$X(v)u(0,\widetilde{\xi v^tJ})$, with the row similarly padded,
realizes $L_v$. The matrices $E(z)$ translate the unit coordinate.
On the other two factors $g$ acts by $P_D\otimes S_\delta$, where
$S_\delta$ shifts the $m$ basis vectors forward and sends the last
to $\delta$ times the first.

\smallskip
\noindent\emph{Combining the phases.}
Choose $\lambda$ of $2$-power order with
$\lambda^m=(\delta\beta)^{-1}$. If $\beta^{2^h}=1$, the order
required divides $2^{v_2(m)+\max(h,b_0)}$. Hence the scalar bound
is known before choosing $L$, even though $\delta$ may depend
on $L$. We may take $L$ large enough for one character of $U_L$
to supply this entire group of roots and all the earlier scalars.
Indeed the powers of $1+t^a$ have unbounded depths, increasing
by $v_F(2)$ on each squaring in mixed characteristic and doubling
in equal characteristic. Extend a character of maximal order on
a cyclic subgroup of $U_L$.

On the resulting unit eigenline, and on $W$ in the coordinate
factor, we obtain $\theta(h)\otimes1$ by the corrected translations.
Left multiplication of $g$ by the matrices for $L_w$ and the
scalar $\lambda$ gives $\lambda T\otimes S_\delta$. Put
\[
       \mathcal I(v)=\sum_{j=0}^{m-1}
          (\lambda T)^j i(R^{-j}v)\otimes[j].
\]
The first component proves injectivity. Covariance gives the
$H$-action on every component. Reindexing gives the prescribed
$R$-action, since the last term contributes
$\delta(\lambda T)^m iR^{1-m}=\delta\lambda^m\beta iR=iR$.
This also works when $m=1$. For $r=0$ the unit eigenline alone
supplies the required scalar operators.
\end{proof}

For $n=\dim V=2^j$ and $j\ge3$, $r=2j\le n-2$. This includes rank
eight with a single unipotent block of length six. Effective use requires
the given data, finite action tables, congruence bounds and support
calculations. For recovery as in Section~\ref{w44:sec:simultaneous}
in $\GL_n(F)$, twist by a real power of $|\det|$ to make the central
character unitary and average modulo the center. The twist is trivial
on $\GL_n(O)$ and is undone after recovery. We infer no comparison of local factors,
simultaneous realization of independent normalizers or occurrence in
a prescribed inducing type.

\section{Simultaneous realization for all centered octics over the dyadic rationals}
\label{w44:sec:octics}

We return to $F=\Q_2$, $O=\mathbf Z_2$ and the prime $2$. In
Section~\ref{w44:sec:simultaneous} we used a single system of
translation operators for the six weak families. For the other
families we shall also use subgroups that permute either eight lines
or four planes. The key point is that a suitable flag lets us prescribe
a representation of such a subgroup inside the given supercuspidal.

\begin{theorem}\label{w44:all-actions}
Let $X$ be any irreducible octic of Swan nine over $F$, centered by
$(\det X)(2)=1$. Let $\Pi_X$ be the compactly induced supercuspidal
selected in Theorem~\ref{w44:main}. There is a complex linear injection
$\mathcal I:V_X\to\Pi_X$ such that for every $g\in W_F$ there is
$k_g\in\GL_8(O)$ with
\[
                  \Pi_X(k_g)\mathcal I=\mathcal I X(g).
\]
This holds for each of the eight centered members of each of the
$256$ unramified families.
\end{theorem}

The injection is fixed for a given $X$. The matrices satisfy the Weil
relations on its image. We do not require $g\mapsto k_g$ to be a
homomorphism in the ambient group. In particular, one must realize
$X(\varphi)$ itself, including its scalar, for a lift $\varphi$ of
the geometric reciprocity class of $2$.

\subsection{Restriction to compact subgroups}

Put $G=\GL_8(F)$ and let $Z_G$ be its center. We allow zero blocks
when taking the linear space of matrices with a specified pattern.

\begin{lemma}\label{w44:occurrence}
Let $\pi=\mathrm{c\text{-}Ind}_N^G\Lambda$ be supercuspidal, with
$N$ open, containing $Z_G$ and compact modulo $Z_G$, and $\Lambda$
smooth and finite-dimensional. Suppose $C$ is a compact subgroup of
the monomial group or of $\GL_2(F)^4\rtimes S_4$ in its four-plane
action. A smooth irreducible complex representation $\tau$ of $C$
occurs in $\pi|_C$ if and only if
\[
                \tau(z)=\omega_\pi(z)I_\tau
                      \qquad(z\in C\cap Z_G).
\]
When it occurs, it occurs with infinite multiplicity.
\end{lemma}

\begin{proof}
We first choose $P\in G$ such that on every pattern space in question
the kernel of
\[
           X\longmapsto ((P^{-1}XP)_{ij})_{i\ge j+2}
\]
consists only of scalar matrices. In the monomial case take the first
three columns to be $\mathbf1,x,x^3$, with powers taken entrywise.
Write $(Xv)_i=d_i v_{\sigma(i)}$ and $y_i=x_{\sigma(i)}$.
The first two columns of the conjugate give
$d_i=a+bx_i$ and $d_i y_i=e+fx_i+gx_i^3$ for a matrix in the kernel.
For the identity permutation distinct $x_i$ force $b=0$.

For every other permutation the five columns $\mathbf1,x,x^3,y,xy$
are generically independent. To see this, take two disjoint moved
arrows $i\mapsto j$, $k\mapsto l$ if possible. In the minor on
$i,j,k,l$ and any fifth row, the monomial $x_i x_j^4 x_l^2$ occurs
once. The exponent four forces the cubic at $j$ and a $y$ factor at
$i$. The exponent two at $l$ then forces the other $y$ factor at $k$
and the $x$ at $l$. The columns in row order must be
$xy,x^3,y,x,\mathbf1$. Otherwise there is just one nontrivial cycle,
of length two or three. Use $i\mapsto j$ and two fixed points $k,l$.
Now $x_j^4 x_k^2 x_l$ forces $y,x^3,xy,x,\mathbf1$ in these rows
and a fifth. Since $F$ is infinite, we may specialize $x$ so that all
these minors and the pairwise differences are nonzero, and complete
the three columns to a basis.

For the four-plane patterns the following small integer computation
gives a flag. Use indices starting at zero and put
\[
 P=\begin{pmatrix}
  0&0&1&0&1&0&1&1\\
  1&1&1&1&0&2&1&0\\
  1&0&0&1&1&1&1&0\\
  1&0&1&1&1&0&0&1\\
  1&1&1&0&1&0&1&0\\
  0&1&1&0&0&1&1&1\\
  1&0&0&0&0&0&1&0\\
  0&0&1&1&1&1&0&1
 \end{pmatrix},\qquad \det P=-1 .
\]
For each $\sigma\in S_4$ form the columns
$\big((P^{-1})_{i,2\sigma(k)+a}P_{2k+b,j}\big)_{i\ge j+2}$
for $0\le k<4$ and $0\le a,b<2$. At the identity omit the column
of $E_{77}$, which amounts to subtracting $X_{77}I$. Elimination
modulo two gives 15 pivots at the identity and 16 in each of the
23 other cases. For a direct check, start with an empty list for
each permutation. For each column, while its first nonzero position
is the first position of a stored column, add that column modulo two.
Store the result at its first nonzero position. No column reduces to
zero. This proves the rank assertion over $F$.

Write $U'$ for the lower unitriangular subgroup with zero first
subdiagonal. By the Whittaker model for supercuspidals
\cite[\S\S5.16--5.19]{w44:BZ}, there is a nonzero functional on
$\pi$ fixed by $U'$. Some translate of the identity fiber has
nonzero restriction of this functional, since the translates span.
Conjugate the inducing pair once to use this translate as the
identity fiber. The subgroup $N_0$ of $N$ with determinant of
valuation zero is compact, by compactness modulo $Z_G$ and the
bound this condition puts on scalar valuations. Averaging a vector
with nonzero functional over $N\cap U'\subset N_0$ gives a nonzero
$v$ fixed by $N\cap U'$.

Let $D_L=\operatorname{diag}(2^{-iL})_{i=0}^7$ and $g_L=D_L P^{-1}$.
If $h\in C$ and $k=g_Lhg_L^{-1}\in N$, then $k\in N_0$, since
the determinant valuation vanishes on $C$. The indicated entries of
$P^{-1}hP$ have absolute value $O(2^{-2L})$. A linear inverse on a
complement of the kernel in each of the finitely many spaces gives
$h=\lambda I+O(2^{-2L})$ for some bounded $\lambda$ depending on
$h,L$. After conjugation by $g_L$ the first subdiagonal still has
size $O(2^{-L})$, the upper entries tend to zero and the diagonal
approaches $\lambda I$. Thus every limit pair in $C\times N_0$ as
$L\to\infty$ has the form $(z,zu)$ with $z\in C\cap Z_G$ and
$u\in N\cap U'$.

Suppose the central characters agree as stated. Fix a nonzero
functional $\ell$ on $\tau$. At every limit pair we have
\[
             \Lambda(k)v\,\ell(x)=v\,\ell(\tau(h)x)
                       \qquad(x\in V_\tau).
\]
The space $V_\tau$ is finite-dimensional since the orbit of any
nonzero vector is finite and spans. The equality is therefore open
in $(h,k)$ by smoothness. Compactness gives it on the entire
intersection for all sufficiently large $L$. For $a\in N$, $h\in C$,
put
\[
          f_x(a g_L h)=\Lambda(a)v\,\ell(\tau(h)x)
\]
and extend by zero off $Ng_L C$. The equality proves that the
section is well defined. There are only finitely many $N$-orbits for left translation
in its support, and smoothness follows on each fiber. This gives a
nonzero $C$-map from $\tau$ to $\pi$, hence an injection. With the
maximum entry norm, $\|g_L\|\|g_L^{-1}\|$ tends to infinity and is
invariant under scalars. It is bounded on every fixed double coset
$NgC$. A subsequence gives disjoint supports and hence independent
copies. Necessity follows by restriction to the center.
\end{proof}

\subsection{Scalar factors and four planes}

Write $U=1+4\mathbf Z_2$. For any $a\ge1$ choose a character
$\xi:U\to\mu_{2^a}$ onto the indicated roots of unity. Indeed
$v_2(5^{2^j}-1)=j+2$ by squaring, so $5$ generates the quotient
modulo $2^{a+2}$. In particular $U$ is torsion-free.

\begin{lemma}\label{w44:planes}
Let $C_0\subset\GL_2(O)$ be compact with no nonidentity scalar, and
let $\rho$ be a smooth two-dimensional representation of $C_0$ whose image
$D$ contains $-I$. In any $\pi$ as in Lemma~\ref{w44:occurrence}
one injection of $\mathbf C^8$ realizes every block permutation with
four nonzero blocks $a_j L_j$ satisfying
\[
         L_j\in D,\qquad a_j\in\mu_{2^a},\qquad
                            \prod_{j=1}^4 a_j=\pm1 .
\]
Each operator is realized by a matrix in $\GL_8(O)$.
\end{lemma}

\begin{proof}
Use the compact group
\[
 C=\left(C_0^4\times\{(u_j)\in U^4:\prod u_j=1\}\right)\rtimes S_4 ,
\]
multiplying each integral block by $u_j$. This embeds by scalar
separation in $C_0$. An ambient scalar would require all $u_j$
equal, hence one. On the complex direct sum use $\xi(u_j)\rho(c_j)$
with permutations of the summands. This representation has finite
image and occurs by Lemma~\ref{w44:occurrence} applied with the
required multiplicities. If the prescribed product is negative,
negate one $L_j$ and its $a_j$. Lift the first three scalars to
$U$ and take the fourth unit to be the inverse of their product.
\end{proof}

\begin{corollary}\label{w44:pairs}
The conclusion applies to any finite monomial action of determinant
one with entries of $2$-power order preserving a system of four pairs.
\end{corollary}

\begin{proof}
Take $k\ge2$ so large that every ratio of entries in a nonzero
two-by-two block has a square root in $\mu_{2^k}$. For $L>k$ put
$t=2^L$, $u=1+t$ and work modulo $2^{L+k}$ with
\[
       A=\operatorname{diag}(u,u^{-1}),\qquad
       B=\begin{pmatrix}t&1\\ t^2-1&t\end{pmatrix}.
\]
Both have determinant one. Squaring gives $A$ order $2^k$, and
$BA=A^{-1}B$ since $t(u-u^{-1})$ vanishes at this precision.
From $B^2=-I+2tB$ we obtain
$B^{2j}=(-1)^j(I-2tjB)$. This is diagonal precisely for
$2^{k-1}\mid j$, when it is the identity. Odd powers are
nondiagonal modulo two. Thus $B$ has order $2^k$, the cyclic groups
meet trivially, and the only diagonal elements in the generated
group are powers of $A$, all congruent to $I$ modulo four.

Take the inverse image $C_0$ of this group in
$\operatorname{SL}_2(O)$. Its only scalar is $I$. For a primitive
$2^k$-th root $\zeta$ use the representation
\[
  A\longmapsto\operatorname{diag}(\zeta,\zeta^{-1}),\qquad
  B\longmapsto J=\begin{pmatrix}0&1\\-1&0\end{pmatrix}.
\]
The orders, inversion relation and trivial intersection prove that
it is well defined. The image contains $-I$. For block entries $x,y$
in row order choose $r^2=x/y$ in the diagonal case and $r^2=-x/y$
otherwise. Both choices are available since $k\ge2$. The block is
$x/r$ times $\operatorname{diag}(r,r^{-1})$ or
$\operatorname{diag}(r,r^{-1})J$. The square of $x/r$ is its
determinant. A permutation of planes is even on the eight coordinates,
so the exterior scalars have product a sign. Choose $a$ in
Lemma~\ref{w44:planes} large enough for all their orders.
\end{proof}

\subsection{A compact group for the projective four-group}

We need one further instance of Lemma~\ref{w44:planes}. Put
$D_0=O[\omega]$ with $\omega^2+\omega+1=0$, and let $S$ denote
conjugation $x\mapsto x^*$ on $D_0$. Write $x$ also for multiplication
by $x$. In the basis $1,\omega$ one has
$\det(x+yS)=N(x)-N(y)$, where $N$ is the quadratic norm. The two
coordinates determine an integral endomorphism uniquely, also modulo
two, by evaluation at $1,\omega$. Take
\[
 K_0=\{1+4X+2aS:X,a\in D_0,\quad
                         \operatorname{Tr}X+4N(X)=N(a)\}.
\]
This equation expresses determinant one. Multiplication on $(a,X)$
and $(b,Y)$ gives
$(a+b+4(Xb+aY^*),X+Y+ab^*+4XY)$, and inversion gives
$(-a,X^*)$. Thus $K_0$ is compact and reduction of the coordinates
gives a quotient
\[
 Q=\{(a,x)\in\F_4^2:x+x^2=a^3\},\qquad
 (a,x)(b,y)=(a+b,x+y+ab^2).
\]
Indeed after lifting $a,x$ correct $X$ along $O\omega$ by Hensel's
lemma, using $\operatorname{Tr}\omega=-1$. The quotient is smooth
since the coordinates modulo two are determined modulo eight.
The six elements with $a\ne0$ square to $z=(0,1)$, and distinct
nonzero first coordinates give commutator $z$. This is the quaternion
group.

Adjoin $U_0=\omega^2$ and $S$. They normalize $K_0$, reduce faithfully
to $S_3$ modulo two and act on $Q$ by $(a,x)\mapsto(\bar\omega a,x)$
and $(a,x)\mapsto(a^2,x^2)$, respectively. Here $\bar\omega$ denotes
the residue. Hence $C_0=K_0\rtimes\langle U_0,S\rangle$ maps onto
$Q\rtimes S_3$. A scalar in $C_0$ belongs to $K_0$ by reduction, so
it is $\pm I$. The negative sign is excluded by the congruence
$1+4X\equiv1\bmod4$.

Use $J$ as above, $I_0=\operatorname{diag}(i,-i)$ and $K=I_0J$.
In the complex representation send
\[
 \begin{split}
 (g_0,g_1,g_2)&\longmapsto(-K,-I_0,-J),
                   \qquad g_j=(\bar\omega^j,\bar\omega),\\
 U_0&\longmapsto -(1+I_0+J+K)/2,\qquad
 S\longmapsto i(I_0-J)/\sqrt2 .
 \end{split}
\]
The signs give $g_0g_1g_2=1$, as required. The last two matrices
have orders three and two. The first cycles $I_0,J,K$, the second
takes them to $-J,-I_0,-K$ and conjugates the first to its inverse.
Thus the prescriptions respect the action and the image contains
$-I$. Its determinant is the permutation sign on the three nonzero
labels. Its projective image is the full normalizer of the four-group
generated by the classes of $I_0,J$. Indeed the projective centralizer
acts on the two lifts by signs and the kernel of these signs is
scalar. The four-group realizes all four choices, and the displayed
matrices realize every permutation of the labels.

\subsection{Application to the arithmetic families}

\begin{proof}[Proof of Theorem~\ref{w44:all-actions}]
We work throughout with $\pi=\Pi_X$ from
Section~\ref{w44:partSplit}, whose central character is $\det X$.
As in Section~\ref{w44:sec:monomial-local}, write $H_j$ for the
exponent of $H_X(g_j)$ in sixteenth roots of unity. The four probes
and $H_9=8$ give the labels. Apart from the $212$ families in
Table~\ref{w44:tab:inducing}, the lists of
Sections~\ref{w44:sec:fixed-local} and~\ref{w44:sec:struct} are
\[
 \begin{aligned}
 &(2a,8k,8h,8,8)     &&(0\le a<8),\\
 &(4+8e,8k,8h,0,8)   &&((k,h)\ne(0,1)),\\
 &(8e,8k,8h,0,8)     &&(e=1\ \text{or}\ h=1),
 \end{aligned}
\]
where $e,k,h$ are binary. These give $32$, six and six families,
respectively. For all three lists $H_X(g_8)=1$ since $g_8=g_1^8$.
The determinant on units is therefore trivial by the determinant
formula of Section~\ref{w44:partArithmetic} and its transport in
Section~\ref{w44:partMixed}. Thus $\det X=1$ on these lists.

\smallskip
\noindent\emph{The inducing lines.}
First take a row of Table~\ref{w44:tab:inducing}, with field $L$
and inducing line $\alpha$, including the centering twist in
$\alpha$. Let $\sigma$ be the sign of the permutation of the eight
cosets. Then $\det X=\sigma\,\alpha|_{F^\times}$ by the determinant
of induction. The value $\alpha(2)$ is a sign, and the unit values
have $2$-power order since the residue field is binary. The eighth
power of a prime of $L$ differs from $2$ by a unit, so all values
of $\alpha$ have bounded $2$-power order. In the induced basis the
product of the nonzero entries of $X(g)$ is
$(\det X)(g)\sigma(g)$. The character $\det X$ has integral break
at most one by the octic slope $9/8$. Its values on units are
therefore determined by $-1$.

If $\det X$ and $\sigma$ are both trivial, take the compact group
\[
 C=\{(u_j)\in U^8:\prod u_j=1\}\rtimes S_8 .
\]
It has no nonidentity scalar. Apply Lemma~\ref{w44:occurrence} to
the representation using $\xi$ on each coordinate and the usual
permutations, taking $a$ large enough. Lift seven entries and impose
the product condition on the eighth. If $(\det X)(-1)=-1$, adjoin
all independent coordinate signs and let them act by their signs.
Now $C\cap Z_G=\{\pm I\}$, with precisely the prescribed central
character. A single sign absorbs a negative product of entries.
This gives the required action in this case as well.

The character $\sigma$ is the discriminant character, by the
Vandermonde product. For $f(T)=T^8+2(1+\sum_{i\in I}T^i)$ the
valuations of its discriminant in table order are
$8,10,10,10,12,12,14,14,14,14$. After division by these powers
of two the residues modulo eight are $1,1,5,5,1,1,1,1,1,1$.
These small computations can be made by taking the determinant of
multiplication by $f'$ in the basis $1,T,\ldots,T^7$ modulo $f$.
Only $I=\{2,3\}$ and $\{2,3,4\}$ give nonsquares.

Both exceptional fields have a quartic subfield. Take
$B=F(b)$, $b^4=-2(1+b)$, and over $B$ use the Eisenstein equation
$(1+\epsilon b)s^2+bs-b=0$ for $\epsilon=0,1$. With
$D=1-s-\epsilon s^2$ we get $b=s^2/D$ and
$s^8+2D^3(D+s^2)=0$. Modulo $(2,s^5)$ the factor $D^3(D+s^2)$
is $1+s^2+s^3+\epsilon s^4$. For the corresponding $f$ above this
gives $v(f(s))\ge13$ with $v(2)=8$. At the nearest root of $f$
the other differences from $s$ have sum of valuations at most the
different exponent ten, by the ultrametric inequality. The nearest
root thus has contact at least three, strictly above the largest
conjugate contact two of Section~\ref{w44:sec:monomial-local}.
Krasner's lemma and equality of degrees identify the fields.
The cosets consequently form four pairs. In the remaining case
$\det X=1$, Corollary~\ref{w44:pairs} applies.

\smallskip
\noindent\emph{The $32$ quartic inductions.}
By Theorem~\ref{w44:thm:structure}, $X=\Ind_{B/F}V$ for the same
quartic $B$, with $\dim V=2$ and $\Sw_B V=7$. If $V$ is imprimitive,
it is induced from a line over a quadratic extension of $B$. This
extension cannot be unramified since the Swan would then be even.
Thus the total extension is totally ramified of degree eight.
The argument above gives $2$-power orders on the inducing line and
Corollary~\ref{w44:pairs} applies.

Suppose $V$ primitive. Its projective wild image is a nontrivial
finite $2$-group. Indeed a scalar wild action would leave cyclic
projective inertia, as the tame quotient is procyclic. A nontrivial cyclic group of projective
matrices in dimension two has two common fixed lines, permuted by
the normalizer. Scalar inertia would leave an eigenline of Frobenius
invariant. Both alternatives contradict primitive irreducibility.

Consider the elementary abelian subgroup of elements of order dividing
two in the center of the projective wild image. It is normal under the
Weil action. It cannot have order two since the two eigenlines of a
lift would again be permuted. Two distinct projective involutions in
this subgroup have anticommuting lifts. Indeed commuting lifts would
be simultaneously diagonalizable, giving the same nontrivial diagonal
involution projectively. Rescale their squares to $-1$ and choose a
basis to obtain $I_0,J$. Their projective centralizer is the four-group
computed above. Hence the projective wild image is exactly this
four-group, and all of $V(W_B)$ lies projectively in its normalizer.

Put $\lambda=\det V$. The permutation sign in induction occurs
squared, so $\lambda|_{F^\times}=1$. The break of $\lambda$ is at most
three. Its unit values have order dividing four by squaring twice
modulo $b^4$. Since $\lambda(b)^4=\lambda(1+b)$, all its values
belong to $\mu_{16}$. Choose representatives $s_j$ for the four cosets
in inertia, possible by total ramification, and transport the basis
of $V$. For the permutation $p$ induced by $g$, the block in column
$j$ is $V(h_j)$, $h_j=s_{p(j)}^{-1}gs_j\in W_B$. All four $h_j$
have the same degree. Their signs on the three nonzero labels agree,
since wild inertia acts trivially there and the image of tame inertia
on the labels has odd order. Choose lifts $L_j$ in the complex image of
$C_0$ above. Their determinants thus have product one. Writing
$V(h_j)=a_j L_j$ gives
\[
        a_j^2=\lambda(h_j)/\det L_j\in\mu_{16},\qquad
                        \Big(\prod_j a_j\Big)^2=\det X(g)=1 .
\]
Lemma~\ref{w44:planes} with $a=5$ now supplies the common subspace.

\smallskip
\noindent\emph{The two sets of six.}
Theorem~\ref{w44:simultaneous} treats the second list. For the third
we work directly on the octic. In the equal-characteristic Fourier
variable $v=1/u$ take
\[
          P(v)=v^9+h v^5+(1+k)v^3+(e+k+h)v .
\]
The associated Artin--Schreier line gives the required unit
character. Indeed a monomial $v^j$ contributes the negative sign at
$g_i$ for odd $i$ exactly when $i\mid j$, as in
Section~\ref{w44:sec:struct}. This gives $e,k,h,0,1$ modulo two.
All values are signs, so inversion has no effect. The line may differ
from the prescribed Fourier line by an unramified character. Its
Fourier germ on inertia gives the original equal-characteristic
octic by local inversion and stationary phase as in
Section~\ref{w44:partArithmetic}, since it is lisse on the whole
affine line and has slope nine at infinity.

Over enlarged constants the nonconstant part of $P(v+d)+P(v)$,
modulo Artin--Schreier differences, is
\[
           v\big(d^8+d^{1/8}+h(d^4+d^{1/4})
                                      +(1+k)(d^2+d^{1/2})\big).
\]
Here $d v^{2^j}$ reduces to $d^{1/2^j}v$. There is no extra $d$
in the coefficient since $H_X(g_2)=1$. Its eighth power is an
additive polynomial of degree $64$ with derivative one. Take
constants containing the $64$ roots. For each such $d$, translation
in the Fourier kernel $xv$ gives a self-twist on inertia by the
sign of $dx$. A constant term changes only an unramified factor.
Distinct $d$ give distinct signs, since a nonzero difference gives
a pole of order one at infinity. These weak characters and the
intertwining lines pass to the common quotient of
Section~\ref{w44:partMixed}, as in the proof of
Theorem~\ref{w44:simultaneous}.

The $64$ lines exhaust $\operatorname{End}(V_X)$ and the trivial
character occurs once. Hence $H=X(I_F)$ acts irreducibly, and its
conjugation image is the full dual of the six-dimensional digit
space, by independence of the signs. The scalar kernel lies in
$\mu_8$ since $\det X=1$. Thus $H$ is a finite $2$-group, and the
commutator is perfect on the projective quotient by Schur's lemma.
Apply Theorem~\ref{w44:two-digits} with $r=6$, $n=8$ and the actual
$R=X(\varphi)$ of determinant one. In particular we need no
invertibility of $1-c$ on the labels. Multiplying the chosen matrices
for inertia and this lift of Frobenius gives the required operator
for every $g$ on the same image.
\end{proof}

For effective use of Lemma~\ref{w44:occurrence} one can exhaust
translates of an inducing basis, take finite $C$-orbit spans and
solve for the required intertwiners. This search terminates by the
lemma, since each desired image lies in a finite such span. It requires
effective coset and support calculations, finite action tables and
congruence bounds for the compact actions. The argument determines
no preferred position inside the inducing type.

Finally, the comparison of local factors through test rank four,
or H5 in the terminology of \hyperlink{work26}{Chapter~26}, holds
for this same $\Pi_X$ by Theorem~\ref{w44:main} with its comparison
inputs. Occurrence alone cannot supply that assertion. In particular
Lemma~\ref{w44:occurrence} uses only compact induction and the
indicated central character constraint on the supercuspidal side.

\section{Unramified twists and determinant valuations}
\label{w44:sec:twists}

The correspondence of Theorem~\ref{w44:main} commutes with
unramified twisting. For the individual matrices of
Theorem~\ref{w44:all-actions} there is a further question. Can we
obtain the twisting scalar itself from an element of the linear
group? Continue with $F=\Q_2$, $O=\mathbf Z_2$, $G=\GL_8(F)$.
Write $d$ for Weil degree, with geometric Frobenius of degree one,
and $v(g)=v_2(\det g)$. For a centered octic $X$ of Swan nine and
$\pi=\Pi_X$ put
\[
             X_z(w)=z^{d(w)}X(w),\qquad
             \pi_z(g)=z^{v(g)}\pi(g),\qquad z\in\mathbf C^\times .
\]

\begin{theorem}\label{w44:twists}
There is a complex linear injection $\mathcal I:V_X\to\pi_z$ such
that for every $w\in W_F$ some $k_w\in G$ satisfies
\[
                    \pi_z(k_w)\mathcal I=\mathcal I X_z(w)
\]
if and only if $z$ is a root of unity or the label of $X$ is
\[
                 (H_1,H_3,H_5,H_7,H_9)=(8e,0,0,0,8),
                            \qquad e=0,1 .
\]
In these two families, for each centered $X$ we may take the same
injection and representatives for every $z$, with $v(k_w)=d(w)$.
\end{theorem}

We allow arbitrary matrices in $G$, requiring the group relations
only on the specified image. We retain the exponents in
sixteenth roots of unity of Section~\ref{w44:sec:octics}.

\subsection{The necessary lattice chain}

Let $E$ be the image of such an injection and $J$ its stabilizer
for $\pi$, equivalently for $\pi_z$. It is open by smoothness and
hence closed. Write $\pi=\mathrm{c\text{-}Ind}_N^G\Lambda$ as before.
By using a basis of $E$, the supports of all its sections lie in a
fixed finite union $\bigcup_i Ng_i$. Choose $f\in E$ with $f(y)\ne0$.
For $a\in J$, $(\pi(a)f)(ya^{-1})=f(y)$, so
$a\in\bigcup_i g_i^{-1}Ny$. Hence $J/\langle 2I\rangle$ is compact,
since $N$ is compact modulo the center and the remaining central
units are compact. The centered character has $\omega_\pi(2)=1$,
so $\pi(J)|_E$ is finite. The centered Weil image is finite as well.
A power of $R=X(\varphi)$ centralizes the finite inertia image and
therefore is scalar by irreducibility, with determinant one. Here
$\varphi$ represents the geometric reciprocity class of $2$.

It follows that $z^{d(w)-v(k_w)}$ is a root of unity. If $z$ has
infinite order, then $v(k_w)=d(w)$ for every representative, and
the twist cancels. In particular there is $A\in J$ with $v(A)=1$.
The compact normal subgroup $J_0=\ker(v|_J)$ preserves a lattice $L$,
obtained by summing the finite orbit of any lattice. Since
$2^{-1}A^8\in J_0$, the $J_0$-stable lattice
$M=\sum_{i=0}^7 A^iL$ satisfies $AM\subset M$ and $A^8M=2M$.
Each step has index two. Thus $J_0$ preserves a full flag on $M/2M$
and acts there by a unitriangular group. The first congruence
kernel is pro-$2$, so $J_0$ is pro-$2$. The quotient of
$J/\langle 2I\rangle$ by the image of $J_0$ is cyclic of order
eight. Consequently $\pi(J)|_E$ is a $2$-group, and so is $X(W_F)$.

\subsection{Counting the exclusions}

Every permutation action on a system of inducing summands is a
quotient of the matrix action. In Table~\ref{w44:tab:inducing} the
rows with $I=\{1\},\{3\},\{5\},\{4,5\}$ account for $176$ families.
Their permutation breaks have denominator seven, impossible for a
$2$-group by the Herbrand sum. The two rows with nonsquare
discriminant account for $32$ more. By Section~\ref{w44:sec:octics}
their coset actions have the quartic quotient of
Theorem~\ref{w44:thm:structure}, also present in the separate $32$
quartic inductions of that theorem. At a root $b$ of $T^4+2T+2$ the
other three differences satisfy
\[
                 Y^3+4bY^2+6b^2Y+4b^3+2=0 .
\]
They have valuation $1/3$, impossible in a normal closure of
$2$-power degree.

The remaining $16$ labels are
$(4a,8k,8h,0,8)$, $0\le a<4$, $k,h\in\F_2$. Indeed the last four
rows of the table give the four distinct triples
$(a,k,h)=(0,1,0),(1,0,1),(3,0,1),(0,0,0)$ by the four probes of
Section~\ref{w44:sec:monomial-local}. The last two lists in the
proof of Theorem~\ref{w44:all-actions} supply the other twelve.
For all sixteen, $H=X(I_F)$ acts irreducibly, its scalar subgroup
$Z$ lies in $\mu_8 I$, and $H/Z$ is a six-dimensional binary space.
On this space conjugation by $R$ has minimal polynomial
\[
 p(T)=1+hT+(1+k)T^2+\bar a T^3+(1+k)T^4+hT^5+T^6 ,
                     \qquad \bar a=a\bmod 2 .
\]

Indeed for $a$ odd the translation calculation of
Section~\ref{w44:sec:struct} uses $H_X(g_2)=-1$, $H_X(g_4)=1$
and the two bits $k,h$. It applies also to $(k,h)=(0,1)$ before
factoring the polynomial. For $a$ even we use
$P(v)=v^9+h v^5+(1+k)v^3+(a/2+k+h)v$ as in
Section~\ref{w44:sec:octics}. This includes $a=k=h=0$, since the
linear term affects only the constant after translation. The same
argument with the common quotient of Section~\ref{w44:partMixed}
gives all $64$ intertwining lines. The digit polynomial is $p$
in the squaring operator, with the term $\bar a T^3$ coming from
the break-two character. Its additive polynomial has derivative
one and degree $64$, so no lower-degree polynomial in squaring can
annihilate all the digits. Duality and inversion preserve $p$
by reciprocity. The determinant is trivial since $H_X(g_8)=1$
and $X$ is centered. This proves the assertions as in
Theorem~\ref{w44:simultaneous}.

An operator of $2$-power order in characteristic two is unipotent.
Here this requires $p(T)=(1+T)^6=1+T^2+T^4+T^6$, leaving exactly the
two labels in Theorem~\ref{w44:twists}. We now prove sufficiency.

\subsection{One flag at varying depths}

We use the integral matrix $P$ of determinant $-1$ in
Lemma~\ref{w44:occurrence}, and write
$\ell(Y)=((P^{-1}YP)_{ij})_{i\ge j+2}$, ordered by increasing $i$,
then $j$, with indices starting at zero. Let $b$ tend to infinity
through even integers and put
\[
           L=3b/2,\qquad A_b=\operatorname{diag}(2^{-iL})P^{-1}.
\]
We use subgroups $C_b$ that are compact or contain $\langle2I\rangle$
with compact quotient. Let $\rho_b$ be a smooth irreducible
representation of $C_b$, trivial on these scalar powers when present.
As in Lemma~\ref{w44:occurrence}, conjugate the inducing pair once
and choose $v_0\ne0$ fixed by $N\cap U'$. For $u\in C_b$ with
$k=A_buA_b^{-1}\in N$ divide out common scalar powers when necessary
to obtain $0\le v(k)<8$. This does not change either action.
Then $k$ belongs to a fixed compact subset of $N$, so
\[
                      \ell(u)\in 2^{3b-O(1)}O^{21}.
\]
Here and below the loss in valuation is bounded independently of
$b,u$. In each application we show that, uniformly on this normalized
intersection, $\rho_b(u)=1$ for large $b$ and $u-I$ has depth at
least $L+\delta_b$, with $\delta_b\to\infty$. Depth refers to the
least entry valuation. Consequently the first subdiagonal of $k$
tends to zero and the diagonal and upper entries approach those of
$I$. All limit points lie in $N\cap U'$. Compactness and smoothness
give $\Lambda(k)v_0=v_0$ for all sufficiently large $b$. With a
nonzero linear form $\lambda$ on the space of $\rho_b$, the section
\[
         f_x(n A_b u)=\Lambda(n)v_0\,\lambda(\rho_b(u)x)
\]
extended by zero off $N A_b C_b$ gives the desired injection by the
proof of Lemma~\ref{w44:occurrence}. The support has finitely many
$N$-orbits under left translation by compactness modulo the common
scalar powers.

\subsection{All twists of finite order}

First let $z$ have $2$-power order. It suffices to use integral
compact matrices, on which twisting does not change $\pi$. The
sixteen labels above are covered by Theorem~\ref{w44:two-digits}
with normalizer $zR$ of determinant $z^8$ and $r=6$.
For the others, let $J_m$ denote the all-ones matrix of size $m$,
$\Delta(x)$ the diagonal matrix with entries $x_i$, and put
\[
           M_m(x)=\big(\Delta(x)(J_m-I_m)\big)\otimes I_{8/m}
                              \qquad(m=8,4).
\]
Write $\mathcal A=\operatorname{Mat}_8(O)$.

\smallskip
\noindent\emph{Eight lines.}
For the line inductions of the table, all nonzero matrix entries,
including the twist,
have bounded $2$-power order by Section~\ref{w44:sec:octics}. Choose
a primitive $2^s$-th root $\zeta$ generating a group containing these
entries, with $s\ge1$. For $b\ge s$ take
\[
       C_b=(I+2^b M_8(O^8)+2^{2b}\mathcal A)\rtimes S_8 .
\]
Modulo $2^{2b}$ the first layer is additive and the off-diagonal
entries of each row recover $x_i\bmod 2^b$. The permutation group
normalizes this layer and reduces faithfully modulo two. We obtain
a smooth representation by sending $I+2^b M_8(x)$ to
$\Delta((\zeta^{x_i})_i)$, killing the error layer and using the
usual permutations. Its image contains every required operator.
It is irreducible by the distinct diagonal weights and transitivity.

On the eight columns $\ell(M_8(e_i))$, rows $0,\ldots,5,9,10$
have determinant $600$. Also $\ell(\sigma)$ is nonzero modulo two
for every nonidentity permutation matrix. For the latter check,
permute the rows of $P$ in all $8!$ orders, multiply on the left
by $P^{-1}$ modulo two and count the results with all 21 specified
entries zero. The count is one. Thus an element of the intersection
above has trivial permutation. The minor gives
$2^b x_i$ of valuation at least $2b-O(1)$ since the error layer
has depth $2b$. This kills all weights for large $b$ and puts
$u-I$ at depth at least $2b-O(1)$, as required.

\smallskip
\noindent\emph{Four planes.}
For the $32$ quartic inductions, an imprimitive $V$ is covered by the
preceding line argument. In the primitive case take the coset
representatives of Section~\ref{w44:sec:octics} in wild inertia
$P_F$. Indeed inertia acts transitively, so the number of wild
orbits divides four and is odd by tameness. The four return elements
$h_j=s_{p(j)}^{-1}g s_j$ therefore agree modulo
$P_F\cap W_B=P_B$, the maximal pro-$2$ subgroup of the inertia of
$B$. As the projective wild group acts trivially on its four labels,
the four permutations of the three nonzero labels agree. Thus each
block has the form $\alpha_j q_j D$ with $q_j$ a quaternion lift,
$D$ the \emph{same} lifted permutation on all planes and
$\alpha_j\in\mu_{2^s}$ after enlarging $s$ (take $\zeta$ primitive
of this order and $b\ge s$). This uses the
$\mu_{32}$ bound of Section~\ref{w44:sec:octics} before twisting.

Use the unramified quadratic ring $D_0$ and conjugation $S_0$ of the
quaternion construction there. In place of its first depth take
\[
 K_b=\{1+2^{2b}x+2^b a S_0:x,a\in D_0,\quad
                    \operatorname{Tr}x+2^{2b}N(x)=N(a)\}.
\]
The same multiplication and Hensel argument, replacing $2$ by $2^b$
in the coordinates, gives the same quaternion quotient. Reduction
modulo $2^{2b+1}$ suffices to read it. With $K_b^4$ block diagonal,
use the group
\[
          C_b=(K_b^4+2^{2b}M_4(O^4)+2^{3b}\mathcal A)
                                  \rtimes (S_4\times S_3).
\]
The first factor in parentheses is the full preimage modulo $2^{3b}$
of a direct product. The block diagonal part commutes at this
precision with the added layer since it is $I$ modulo $2^b$.
The two parts intersect trivially at this precision by their block
supports. The exterior group permutes the four planes and acts
on each by the same integral $S_3$ of
Section~\ref{w44:sec:octics}. It reduces faithfully modulo two,
and the common action commutes with every $M_4(x)$. We can thus use
the four quaternion representations, the four independent scalars
$\zeta^{x_j}$ and the indicated permutations with their complex
lifts. Again this representation is irreducible and contains all
required operators.

For the rank check take the block units $E_{2i+r,2i+t}$ in
lexicographic order of $(i,r,t)$, omitting $E_{77}$, followed by
$M_4(e_j)$ for $0\le j<4$. Applying $\ell$ as columns, the first
19 rows have determinant two. All 143 nonidentity exterior elements
have nonzero projection modulo two, checked as for eight lines using
the 24 block permutations and all six common invertible binary
two-by-two matrices. Hence an intersection element is
$u=D'+2^{2b}M_4(x)+2^{3b}Y$ with $D'\in K_b^4$ and $Y\in\mathcal A$.
The minor puts $D'-D'_{77}I$ and $2^{2b}M_4(x)$ at depth at least
$3b-O(1)$. Each block determinant is one, so $(D'_{77})^2-1$ has
at least this valuation. Since $D'_{77}\equiv1\bmod4$, removing
$D'_{77}+1$ loses just one digit. This puts $u-I$ at depth at least
$3b-O(1)$ and kills both the quaternion and scalar coordinates for
large $b$.

For general finite order write $z=z_2z_o$, with $z_2$ of $2$-power
order and $z_o$ of odd order. Use the matrices just obtained for
$z_2$. Choose $t$ divisible by the order of $z_2$ and satisfying
$8t\equiv1$ modulo the order of $z_o$. The central matrix $2^t I$
acts on $\pi_z$ by $z^{8t}=z_o$. Multiplying the representative of
Frobenius by this matrix supplies the odd factor, and products
give all degrees.

\subsection{A generator of determinant valuation one}

For the two labels with $p(T)=(1+T)^6$, write $\alpha$ for
conjugation by $R$ on $H$ and $c$ for its action on $H/Z$.
Choose a lift $h_0\in H$ of a cyclic vector for $c$ and put
$h_i=\alpha^i(h_0)$. The product $h_0\cdots h_7$ is scalar since
$1+c+\cdots+c^7=(1+c)^7=0$. Comparing its conjugate with its
cyclic rotation gives $h_8=h_0$. The $h_i$ and $Z$ generate $H$,
so $R^8$ is scalar by irreducibility. For a primitive eighth root
$\eta$ write $R^8=\eta^j I$, $0\le j<8$. Each $h_i$ has order
dividing 16 since its square belongs to $Z\subset\mu_8 I$.
With $[x,y]=xyx^{-1}y^{-1}$ put
\[
                      [h_{i+d},h_i]=(-1)^{\beta_d}I .
\]
The invariant alternating pairing gives
$\beta_{8-d}=\beta_d$ and $\beta_4=0$. For the latter pair the
cyclic vector with its image under
$1+c^2+c^4+c^6=(1+c)^6=0$.

Let $S e_i=e_{i+1}$ for $0\le i<7$ and $S e_7=2e_0$. Then
$S^8=2I$ and $v(S)=1$. With $(rx)_i=x_{i-1}$ using cyclic indices,
$S\Delta(x)S^{-1}=\Delta(rx)$. The order
\[
            \mathcal O=\bigoplus_{a=0}^7\Delta(O^8)S^a
\]
is closed under products and normalized by $S$. Put
$x=(1,0,0,1,1,0,2,1)$ and $Y_i=\Delta(r^i x)S$. We record the
integer identities needed to realize the commutators. The matrix
$T$ with rows $r^i x$ has determinant $768$, and $12T^{-1}$ has
first row $(1,1,4,-2,1,1,-2,-2)$ and successive right shifts.
In particular $4T^{-1}$ is integral over $O$. Coordinatewise products
give
\[
  Y_{i+d}Y_i-Y_iY_{i+d}=\Delta(r^i q_d)S^2,\qquad
                    q_d=(r^d x)(rx)-x(r^{d+1}x).
\]
Take the three rows
\[
 \begin{aligned}
 t_1&=(1,1,1,1,1,1,1,1),\\
 t_2&=(0,0,2,2,0,4,6,2),\\
 t_3&=(1,1,1,1,1,5,1,5).
 \end{aligned}
\]
By substitution, $t_a\cdot r^i q_d\equiv4\delta_{ad}\pmod8$
for $0\le i<8$, $1\le a\le3$, $1\le d\le4$.
Reverse the indices for the other differences. Thus
$t=\sum_{a=1}^3\beta_a t_a$ reads the required signs by the character
$y\mapsto\eta^{t\cdot y}$ on the second cyclic diagonal.

Take $D=2b+20$ and $b>100$ even. Let $K_b$ be the full preimage
in $1+2^b\mathcal O$ of the subgroup modulo $2^D\mathcal O$
generated by
\[
                 u_i=1+2^b Y_i,\qquad Z_0=1+2^{2b}S^3 .
\]
Commutators and $Z_0$ are central at this precision, and
$[u_{i+d},u_i]=1+2^{2b}\Delta(r^i q_d)S^2$ modulo $2^D\mathcal O$.
We claim that the assignments
\[
                         u_i\longmapsto h_i,\qquad
                         Z_0\longmapsto\eta I
\]
define a representation even modulo $2^{D-4}\mathcal O$.

Indeed collect a word as $u_0^{n_0}\cdots u_7^{n_7}$ times
commutators and $Z_0^m$, performing the same collection in the target.
Suppose the word is 1 modulo $2^{D-4}\mathcal O$. Terms of degree
at least three in $2^b$ vanish at this precision. The first cyclic
diagonal gives $nT\equiv0\bmod 2^{D-4-b}$, so all $n_i$ are divisible
by $2^{D-6-b}$. This kills every $h_i^{n_i}$, and both
$\binom{n_i}{2}$ and $n_i n_j$ vanish modulo $2^{D-4-2b}$.
The second diagonal therefore gives a sum of commutator vectors
zero at least modulo eight. The character defined by $t$ kills this
sum. The third diagonal gives $m\equiv0\bmod8$. This proves the
claim, since every element of $K_b$ has a word representative at
the original precision.

Now put
\[
          g=S(1+j2^{2b-3}S^3),\qquad C_b=\langle K_b,g,2I\rangle .
\]
The correction commutes modulo $2^D\mathcal O$ with $1+2^b\mathcal O$.
Thus $g$ normalizes $K_b$, taking $u_i$ to $u_{i+1}$ at this
precision and fixing $Z_0$. Moreover
\[
           g^8/2\equiv1+j2^{2b}S^3\equiv Z_0^j
                                            \pmod{2^D\mathcal O}.
\]
It follows that we may send $g$ to the prescribed $R$ and $2I$
to $I$. Indeed $v(g)=1$, and after extracting scalar powers and
$K_b$ the exponents $0,\ldots,7$ are distinguished by valuation.
This gives a smooth representation of $C_b$, which is compact
modulo $\langle2I\rangle$. It is irreducible since the image of
$K_b$ contains $H$, the $h_i$ generating modulo scalars and $\eta I$
supplying $Z$.

Finally consider the normalized intersection for $A_b$. A sequence
of elements $u$ with a fixed positive valuation $i<8$ would tend
to $S^i$. Boundedness of $A_b u A_b^{-1}$ would make $P^{-1}S^i P$
upper triangular, impossible since its eigenvalues have nonintegral
valuation $i/8$. Thus $u\in K_b$ for large $b$. The word expansion
gives
\[
 u\equiv I+Y\pmod{2^D\mathcal O},\qquad
        Y\in\Delta(F^8)S+\Delta(F^8)S^2+F S^3 .
\]
On the ordered columns $E_{ii}S$, then $E_{ii}S^2$ in increasing
$i$, then $S^3$, the rows $0,\ldots,11,13,14,15,16,18$ of the
projection $\ell$ have determinant eight. Since $P$ is unimodular
and $3b-O(1)>D$ eventually, $\ell(Y)$ is divisible by $2^D$.
The minor puts all coefficients of $Y$ in $2^{D-3}O$.
Thus $u-I\in2^{D-3}\mathcal O$, killing its action and leaving
$D-3-L\to\infty$ after the first subdiagonal dilation. This proves
occurrence. Taking inertia representatives in $K_b$ and the single
matrix $g$ for $R$ gives the exact valuation in every degree.
The same operators consequently work under every twist, completing
the proof of Theorem~\ref{w44:twists}.

\subsection{What the twisting input must supply}

\begin{corollary}\label{w44:effective-twists}
Fix one of the other $254$ families and a centered representative.
Assume effective finite action and inducing data as in
Sections~\ref{w44:sec:digits} and~\ref{w44:sec:octics}. A Cauchy
name for a root of unity $z$ and an upper bound for its order
suffice to construct the action of Theorem~\ref{w44:twists}.
From a Cauchy name alone, even under the promise of finite order,
there is no uniform algorithm to return the integer
$v(k_\varphi)$ of a valid realization.
\end{corollary}

\begin{proof}
Given a bound $m$, separate the finitely many roots in $\mu_{m!}$
by refinement. This determines the exact twist and its order.
The constructions use finite quotients. With effective coset,
support and congruence operations one can search the increasing
depths and test the double-coset conditions on compact sets at
successively finer precision, by smoothness. Alternatively, search
finite spans of orbits of translated inducing sections for the
required intertwiner. These spans are finite also for groups
compact modulo $\langle 2I\rangle$ on the centered representation.
The occurrence proofs give termination. For exact algebraic $z$ of
degree $l$ one may test torsion by checking powers through $2l^2$.
Indeed an order $m$ would give $\phi(m)=l$ and
$\phi(m)^2/m\ge1/2$ by the prime power formula.

Conversely, the exclusions above concern projective images and hence
survive scalar twisting. An odd valuation anywhere in the stabilizer
$J$ would give valuation one by using powers of $2I$, forcing a
projective $2$-group. Thus $s=v(k_\varphi)$ is even. Put
$D=|\GL_8(\F_2)|$ and $t=\operatorname{ord}(R)$. The element
$2^{-s} k_\varphi^8$ lies in $J_0$. On a $J_0$-stable lattice its
$D$-th power is the identity modulo two, so the action of this
power on $E$ has $2$-power order. Since $\pi(2I)=1$ and
$\pi(k_\varphi)|_E$ corresponds to $z^{1-s}R$, the odd part of
the order of $z$ divides $|1-s|Dt$.

For a machine first halting at step $m\ge1$ take
$z=\exp(2\pi i/3^{m+4})$, and take $z=1$ if it never halts.
These roots have uniformly computable Cauchy names, since a halt
after step $n$ changes the answer from one by at most
$2\pi/3^{n+5}$. A valid $s$ would bound the odd order by a
nonzero computable integer and hence decide halting by bounded
simulation.
\end{proof}

This obstruction concerns the additional requirement of individual
group matrices. The correspondence itself twists by the supplied
scalar without a torsion test. Its comparison through test rank four
on the same candidate, H5 in \hyperlink{work26}{Chapter~26}, still
uses Theorem~\ref{w44:main} with its comparison inputs.

\clearpage
\section{Individual matrices for tame parameters in arbitrary rank}\label{route:44:28}
\label{w44:sec:tame}

We now leave the Swan-nine families and ask the question of
Section~\ref{w44:sec:twists} for tame parameters. We give a finite decision procedure in every rank
over every nonarchimedean local field with residue field $\F_2$.
The decision uses the same binary calculation in both
characteristics.

Let $F$ be such a field, $O$ its ring of integers, $\varpi$ a
uniformizer and $v_F(\varpi)=1$. Put $G=\GL_n(F)$, $n\ge2$,
$Z=F^\times I$, and $v=v_F\circ\det$. The geometric
Frobenius $\varphi$ has degree $d(\varphi)=1$. Let $X$ be an
irreducible tame complex Weil representation of dimension $n$
with open inertia kernel and $\det R=1$ for $R=X(\varphi)$.
Write $A=X(I_F)=\langle T\rangle$ and $m=|A|$. Tame inertia is
procyclic with odd finite quotients. Arithmetic Frobenius squares
the roots of unity acting on compatible odd roots of the
uniformizer, so
\[
              RTR^{-1}=T^u,\qquad 2u\equiv1\pmod m .
\]
The weights of $A$ form one orbit. An eigenvector of the return
map on a weight space and its translates span the representation,
so each weight occurs once. The weights have the same kernel,
hence are faithful. In particular $m>1$, $n=\operatorname{ord}_m(2)$
and $R$ is a weighted cycle with
$R^n=(-1)^{n-1}I$ over $\mathbf C$. Also
$\det X=1$, since $u-1$ is a unit modulo $m$.

Let $\pi=\mathrm{c\text{-}Ind}_N^G\Lambda$ be a given irreducible
smooth supercuspidal with trivial central character. Assume that $N$
is open, contains $Z$, and is compact modulo $Z$, and that
$\Lambda$ is smooth and finite dimensional. For $z\in\mathbf C^\times$
put $X_z=z^d X$ and $\pi_z=z^v\pi$. We ask for a complex linear
injection $\mathcal I:V_X\to\pi_z$ satisfying
\begin{equation}\tag{T}\label{w44:tame-equation}
       \forall w\in W_F\quad\exists k_w\in G,\qquad
                    \pi_z(k_w)\mathcal I=\mathcal I X_z(w).
\end{equation}
The representatives need only satisfy the relations on the one
specified image. We can take the given supercuspidal to be the
matched one when available. The test itself makes no comparison
of local factors.

\begin{theorem}\label{w44:tame-decision}
Equation~\eqref{w44:tame-equation} is impossible for $z$ of
infinite order. For $z$ of order $l$ put $D=|\GL_n(\F_2)|$.
For each $0\le s<nl$ form
\[
 B=z^{1-s}R,\qquad
 r=\operatorname{ord}(B)
   =n\operatorname{ord}\big((-1)^{n-1}z^{n(1-s)}\big).
\]
An injection exists if and only if for some such $s$ there are
an odd subgroup $P\subset G$ of order at most $D$, a surjection
$\chi:P\to A$, and $g\in N_G(P)$ satisfying
\[
 v(g)=s,\qquad \chi(gpg^{-1})=\chi(p)^u\quad(p\in P),
\]
such that the cyclic group generated by $g$ in $N_G(P)/(ZP)$
has compact closure with a continuous cyclic quotient of order $r$.
The decision depends only on $n,m,l$ and uses finite groups
and linear algebra over finite fields. In rank two the condition
on $l$ is $v_2(l)=2$, and in rank three it is $v_3(l)\le1$.
\end{theorem}

The formula for $r$ follows from the cycle of distinct weights.
It depends only on $n,l,s$, since replacing $z$ by another
primitive $l$-th root preserves the order and the sign.
We prove the criterion first and then give the finite test.

\subsection{Extracting a finite odd subgroup}

Suppose that the injection exists. Let $J$ be the stabilizer of
its image $E$ for $\pi$. The finite support argument of
Section~\ref{w44:sec:twists} gives an open $J$ compact modulo
$\langle\varpi I\rangle$, acting on $E$ through a finite group. Put
$J_0=\ker(v|_J)$. If $z$ has infinite order, comparison of the two
finite centered actions forces $v(k_w)=d(w)$ for every $w$.
For $Y=k_\varphi$ and a $J_0$-stable lattice $L$, put
$M=\sum_{i=0}^{n-1}Y^iL$. Then $YM\subset M$ and $Y^nM=\varpi M$,
since $\varpi^{-1}Y^n\in J_0$. Normality of $J_0$ makes the chain
$Y^iM$ stable under $J_0$. Each step has index two, so the
action on $M/\varpi M$ is unitriangular. The congruence kernel is
pro-$2$, making $J_0$ pro-$2$. Yet its finite image contains the
nontrivial odd group $A$.

Suppose now that $z$ has order $l$. Multiplying $k_\varphi$
by powers of $\varpi^l I$ puts its valuation $s$ in the stated range.
Its centered action is $B$. Commuting this representative with a
representative of an inertia generator gives valuation zero and
centered action $T^{u-1}$, a generator of $A$. Thus the joint map
of $J$ by the centered action and $v$ modulo $n$ has image
containing
\[
                       \langle (A,0),(B,s\bmod n)\rangle .
\]

We recall an elementary fact about a finite group with a normal
Sylow $2$-subgroup $Q$. It has an odd complement, unique up to
conjugacy by $Q$. For $Q\ne1$ quotient by the elementary abelian
subgroup $V$ of its center killed by two. This subgroup is
nontrivial and characteristic in $Q$. Apply induction and lift
the complement through $V$. In this last extension a section of
the odd quotient $D_0$ has factor set $f(x,y)\in V$, written
additively. Averaging the cocycle identity in its last argument
gives
\[
 f(x,y)=x a(y)-a(xy)+a(x),\qquad
                a(x)=|D_0|^{-1}\sum_{t\in D_0}f(x,t).
\]
Subtracting $a$ splits the extension. Two splittings differ by a
$1$-cocycle, equal by averaging to $b-xb$ for its mean $b$.
This proves the conjugacy assertion after aligning the two
complements in the quotient.

Choose a full principal congruence subgroup $K$ deep enough to
fix $E$ pointwise. Its core $U$ in $J$ is open and pro-$2$, as
there are only finitely many conjugates by compactness modulo
scalars. In $J/(\langle\varpi I\rangle U)$ take an inclusion-minimal
subgroup mapping onto the displayed group. For its kernel $K_0$
and a Sylow $2$-subgroup $Q$ of $K_0$, the normalizer of $Q$
still maps onto the displayed group by Sylow conjugacy in $K_0$.
Thus $Q$ is normal by minimality. The preimage of $(A,0)$ in
this minimal subgroup is normal with Sylow $2$-subgroup $Q$.
Choose an odd complement $P_0$ there. A lift of $(B,s\bmod n)$
takes $P_0$ to another such complement. Correct the lift by a
member of $Q$ to normalize $P_0$ without changing its image.

The preimage of $P_0$ in $J_0$ maps onto $P_0$ with kernel $U$,
since we can remove powers of $\varpi I$ to get valuation zero. Lift
$P_0$ isomorphically to $P\subset J_0$. Indeed, in a $J_0$-stable
lattice reduce at successively deeper congruence levels contained
in $U$. The finite complement argument gives lifts of the
multiplication table at each level. The resulting closed conditions
on a tuple in the compact group $J_0$ are nested, so an exact
lift exists. Reduction modulo $\varpi$ is injective on $P$, proving
the bound $|P|\le D$. Its action gives the surjection $\chi$.

Lift the corrected normalizer to $Y\in J$ of valuation $s$.
Transport its automorphism of $P_0$ to $\alpha$ on $P$ and put
\[
                g=|P|^{-1}\sum_{p\in P}\alpha(p)Yp^{-1}.
\]
Each $\alpha(p)Yp^{-1}Y^{-1}$ has trivial class in the finite
quotient and valuation zero, hence belongs to $U$. Their average
lies in the full congruence subgroup $K$. Thus $g$ retains
valuation $s$ and action $B$, and $gpg^{-1}=\alpha(p)$ by a
change of variable.

\subsection{The projective intersection and small ranks}

Write bars for projective images and
$C=\overline{\langle\bar g\rangle}$ in $G/Z$. Since $F^\times$
has no nontrivial odd torsion (its units are pro-$2$),
$P$ maps isomorphically to
$\bar P$. Each element of $C\cap\bar P$ commutes with $\bar g$.
Its lift to $P$ therefore commutes with $g$ and has trivial
image under $\chi$, since $u-1$ is a unit modulo $m$. In the
preceding construction $C$ is compact and its centered action
kills this intersection. Thus $C/(C\cap\bar P)$ maps continuously
onto $\langle B\rangle$. This proves necessity.

Conversely suppose the criterion holds. The closure $C$ is
compact, since the further quotient by $\bar P$ has finite kernel
on the projective normalizer. The prescribed cyclic quotient
gives a continuous representation of $C$ taking $\bar g$ to $B$
and killing $C\cap\bar P$. Hence it agrees there with $\chi$.
The conjugation rule extends from powers of $\bar g$ by density,
giving a smooth representation $\rho$ of the preimage $H$ of
$\bar P C$ in $G$, trivial on $Z$. It is irreducible since its
image contains $A,B$. This explains why the order test is made
after dividing by $P$ as well as by the center.

For $n=2,3$ we have $m=3,7$, respectively, since $m>1$ divides
$2^n-1$. On a $P$-stable lattice reduction is faithful on $P$.
Thus its order divides the odd part of $D$, which
is $3,21$, respectively. The Sylow subgroup of order $m$ is
therefore unique and maps isomorphically to $A$. Its generator
has a nontrivial eigenvalue on reduction, of degree $n$ over
$\F_2$. Its characteristic polynomial is thus irreducible on
reduction, and it generates the unramified extension of degree
$n$. Conjugation by $g$ acts on this field by an automorphism of
order $n$, since it acts by inverse squaring on the generator.
On the one-dimensional space over this extension $g$ is
multiplication followed by that automorphism. Thus $s$ is a
multiple of $n$ and $g^n$ is scalar, given by a norm. In
particular $H/Z$ is finite and $B^n=1$, or
\[
                      z^{n(1-s)}=(-1)^{n-1}.
\]
This forces $v_2(l)=2$ in rank two and $v_3(l)\le1$ in rank
three. Conversely in these cases choose $s$ divisible by $n$
in the prescribed range, congruent to one modulo the part of
$l$ prime to $n$. Take $P$ to be the $m$-th roots of unity
acting by multiplication, and $g$ to be $\varpi^{s/n}$ times
geometric Frobenius of the unramified extension. Then $B$ and
the class of $g$ modulo $ZP$ both have order $n$.

\subsection{Occurrence for a compact projective closure}

We prove that $\rho$ occurs in $\pi|_H$. If $H/Z$ is finite,
choose a first basis vector outside the finitely many eigenspaces
of nonscalar representatives. Then only scalars preserve its line.

Suppose $H/Z$ is infinite, so $n\ge4$. Put $\mathcal A=F[g]$.
All representatives of $C$ lie in $\mathcal A$, since
$\mathcal A\cap G$ is closed in $G$ and stable under scalars.
The kernel $C_0$ of the action of $C$ on $\bar P$ is central
of finite index $e$ in $H/Z$. Only finitely many elements of
$H/Z$ have $e$-th power one. Indeed the $e$-torsion in $C_0$
has size at most $e$, since any finite set of distinct elements
remains distinct in some finite cyclic quotient of $C$.
Here $C$ is profinite by compactness and the open congruence
subgroups in the projective group. In each coset of $C_0$ the
solutions, if any, form one translate of that torsion subgroup.

Choose $v_0$ such that $Y\mapsto Yv_0$ is injective on
$\mathcal A$ and $v_0$ is outside the eigenspaces of representatives
of the nonidentity classes just listed. Indeed a cyclic generator
in a largest invariant factor block of $g$ has annihilator the
minimal polynomial. Injectivity is therefore a nonempty Zariski
open condition by the minors, and $F$ is infinite. If $x\in H$
preserves the line through $v_0$, so does $x^e\in\mathcal A$.
Hence $x^e$ is scalar by injectivity and $x$ is scalar by the
choice of $v_0$.

We can complete $v_0$ to a basis in which the entries in positions
$i\ge j+2$ detect $\mathcal A$ modulo scalars. When
$\dim_F\mathcal A<n$, take the second basis vector outside
$\mathcal A v_0$. Vanishing of the indicated entries of
$Y\in\mathcal A$ forces $Yv_0\in Fv_0$ by the first column.
When $\dim_F\mathcal A=n$, start with $v_0,gv_0,w$, taking
$w$ outside the span of $v_0,gv_0,g^2v_0$. The first column
now gives $Y=aI+b g$ by injectivity and the second column
forces $b=0$. This proves the assertion.

Let $S$ be the basis matrix in either case. As in
Lemma~\ref{w44:occurrence}, conjugate the inducing pair once and
choose a nonzero vector $v_*$ fixed by $N\cap U'$, where $U'$ is
lower unitriangular with zero first subdiagonal. Indeed the
Whittaker functional for the given supercuspidal
\cite[\S\S5.16--5.19]{w44:BZ} is fixed by $U'$ and is nonzero
on some translate of the identity fiber. Use this as the new
identity fiber and average over the compact $N\cap U'$.

Put $a_L=\operatorname{diag}(\varpi^{-iL})_{i=1}^n S^{-1}$.
For $x\in H$ with $k=a_L x a_L^{-1}\in N$, remove common
powers of $\varpi I$ to put $0\le v(x)<n$. Both variables then range
over fixed compact sets. As $L\to\infty$, every limit of $x$ is
upper triangular in the chosen basis by boundedness of $k$,
hence scalar. In the finite case $x$ is eventually scalar. In
the infinite case its projective class eventually lies in
$C$, open in $H/Z$. Thus $x\in\mathcal A$. In the chosen basis
its entries at least two steps below the diagonal have absolute
value $O(|\varpi|^{2L})$ by boundedness after dilation. A linear
inverse on a complement of the scalars in $\mathcal A$ gives
$x=\lambda I+O(|\varpi|^{2L})$ for some bounded $\lambda$.
All dilated first subdiagonal entries therefore tend to zero.
Every limit pair has the form
$(\lambda_* I,\lambda_* u')$ with $u'\in N\cap U'$.

By compactness and smoothness, for all sufficiently large $L$
we have $\rho(x)=1$ and $\Lambda(k)v_*=v_*$ on the entire
intersection, since both actions are trivial on scalars. For a
nonzero linear form $\ell$ on the space of $\rho$, the section
\[
              f_\xi(b a_L x)=\Lambda(b)v_*\,\ell(\rho(x)\xi)
                         \qquad(b\in N,\ x\in H)
\]
extended by zero is well defined and supported on finitely many
left $N$-orbits by compactness modulo $Z$. It gives a nonzero
$H$-map, hence an injection. Choose $p\in P$ with $\chi(p)=T$.
Then $v(p)=0$, and $g$ realizes $B$ before twisting and $zR$
afterwards. Products and inverses give
\eqref{w44:tame-equation} on this one copy.

\subsection{A calculation on the successive binary quotients}

We give a finite test for the criterion independent of $F$.
Fix $s$ in the stated range and put
\[
 q=n/\gcd(n,s),\quad a=sq/n,\quad ab+qc=1,\quad
 r'=r/\gcd(r,q),\quad d_2=v_2(r').
\]
Here $b,c$ are any fixed integral solutions, with $b=0,c=1$
when $q=1$. For an actual solution let
$\alpha(p)=gpg^{-1}$ on $P$ and set
\[
  h=\varpi^{-a}g^q,\qquad U=\varpi^c g^b,\qquad
  U^q=\varpi h^b,\qquad g=U^a h^c .
\]
Valuation modulo $n$ gives a cyclic quotient of order $q$ on
the cyclic closure modulo $ZP$, with kernel generated topologically
by the class of $h$. Thus we need a continuous cyclic quotient of
this kernel of order $r'$. Indeed one may refine any finite cyclic
quotient to retain the valuation quotient, and the image of $h$
then has index $q$. Conversely any open subgroup of this kernel is
open in the whole procyclic group.

Since $v(h)=0$, projective compactness bounds all positive and
negative powers of $h$. There is a lattice $L$ stable under
$P,h$ by summing the lattice orbit under the compact group
they generate topologically. Set $M=\sum_{i=0}^{q-1}U^i L$.
Then $P,h$ preserve $M$, $UM\subset M$ and $U^q M=\varpi M$.
All successive quotients $U^i M/U^{i+1} M$ have dimension
$v(U)=n/q$ over $\F_2$. Write $\sigma,H_0$ for the actions of
$P,h$ on $W=M/UM$. Thus
\[
             H_0\sigma(p)H_0^{-1}=\sigma(\alpha^q(p)).
\]
Identifying the successive quotients with $W$ by $U^i$, the two
actions on their direct sum are
\[
 \sigma_*(p)=\bigoplus_{i=0}^{q-1}\sigma(\alpha^{-bi}(p)),
            \qquad H_*=\bigoplus_{i=0}^{q-1} H_0 .
\]
The kernel of the action of the chain stabilizer on this sum is
pro-$2$, since its reduction on $M/\varpi M$ is block
unitriangular. Thus $\sigma_*$ is faithful, though $\sigma$ need
not be. As a $P$-module $M/\varpi M$ is isomorphic to the direct
sum by averaging.

The odd part of $r'$ must divide the order of $H_*$ modulo
$\sigma_*(P)$ in its normalizer. This test is exact for the odd
part. Scalar units reduce to one and any element of the closure
of the powers of $h$ acting through $\sigma_*(P)$ on the graded
space can first be divided by a member of $P$. The remaining
kernel modulo $ZP$ is therefore pro-$2$. Even before dividing by
$P$ the odd part of every finite projective cyclic quotient for
$h$ divides the odd part $D_o$ of $D$. As the additional kernel
from $P$ has odd order, for $d_2>0$ the remaining test is
\[
         h^{2^{d_2-1}D_o}\ \text{nonscalar},\qquad
     \text{equivalently}\quad g^j\ \text{nonscalar},
                        \quad j=q\,2^{d_2-1}D_o .
\]
Indeed a nonidentity class survives in some finite quotient,
and this power kills its odd part. If $d_2=0$ omit this test.

\subsection{Lifting the binary data}

Enumerate odd group tables $P$ of order at most $D$, surjections
$\chi:P\to A$ and automorphisms $\alpha$ with $\chi\alpha=\chi^u$.
On a binary space $W$ of dimension $n/q$ enumerate representations
$\sigma$ and invertible $H_0$ satisfying the displayed conjugation
rule. Require $\sigma_*$ faithful and apply the odd test above.

Every surviving choice lifts over $O$. One can apply the odd
complement argument at each successive congruence level. We give
an explicit correction, since it also works over any commutative
ring complete and separated for an ideal containing two.

Suppose we have lifted the action modulo the $k$-th power of this
ideal, $k\ge1$. Choose arbitrary matrix lifts $Y_p$ at level $k+1$.
The kernel of reduction on the matrix rings has square zero and is
killed by two. Put
\[
 \Delta(p,r)=Y_pY_r-Y_{pr},\qquad
 B_0(p)=\sum_{r\in P}\Delta(p,r)Y_{r^{-1}}.
\]
Both matrices belong to this kernel. Associativity gives
\[
 \Delta(p,s)Y_r+\Delta(ps,r)=Y_p\Delta(s,r)+\Delta(p,sr).
\]
Multiply on the right by $Y_{r^{-1}}$ and sum over $r$. In a
product with a defect we may replace any other factor by one
with the same reduction. In particular $Y_rY_{r^{-1}}$ may be
replaced by $1$ and $Y_{r^{-1}}$ in the last term by
$Y_{(sr)^{-1}}Y_s$. Since $|P|$ acts as one on the kernel,
\[
 \Delta(p,s)+B_0(ps)=Y_pB_0(s)+B_0(p)Y_s.
\]
Thus $Y_p-B_0(p)$ is multiplicative. The corrected value at the
identity is an idempotent congruent to one modulo a square-zero
ideal, hence equals one. Taking the entrywise limit gives the
integral action $\widetilde\sigma$.

For any integral lift $Y$ of $H_0$ put
\[
   H_1=|P|^{-1}\sum_{p\in P}
             \widetilde\sigma(\alpha^q(p))Y\widetilde\sigma(p)^{-1}.
\]
This still reduces to $H_0$ and implements $\alpha^q$ exactly.
The same averaging shows that two integral lifts of $\sigma$
are conjugate by a matrix reducing to the identity. Indeed take
$Y=1$ and use the two lifts on opposite sides in the sum. The
average intertwines them and its reduction is the identity, so
its determinant is a unit.

On $q$ copies of the lifted space use the direct sum formulas
with $\widetilde\sigma,H_1$ for the actions of $P,h$. Let $U$
carry each copy to the next by the identity and the last to the
first by $\varpi H_1^b$. Then $U$ commutes with $h$ and
$U^q=\varpi h^b$. Conjugation by $U$ acts on $P$ by $\alpha^b$,
since at the last step the exponent is $bq-b(q-1)=b$.
Consequently
\[
             g=U^a h^c,\qquad g^q=\varpi^a h,\qquad
             v(g)=a n/q=s .
\]
This integral matrix implements $\alpha$ and has compact
projective closure, since $h$ is an integral unit. Its normalized
$q$-th power reduces to $H_*$. It remains to decide whether
we can arrange nonscalarity when $d_2>0$.

\subsection{Deciding nonscalarity from the binary action}

Suppose $d_2>0$. If $\alpha^j\ne1$, every lift passes. Otherwise
decompose the binary representation $\sigma_*$ over an
algebraic closure of $\F_2$. A passing lift exists unless the
irreducible constituents all have multiplicity one and $\alpha$
acts transitively on their isomorphism classes.

First, this decomposition and the action on classes are finite
calculations. Search finite extensions and bases until there is a
direct sum decomposition with endomorphism space of dimension one
on each summand. The odd order gives complete reducibility by averaging,
and the dimension of a space of intertwiners is unchanged by field
extension. Thus the test detects absolute irreducibility, and the
search terminates since a decomposition over the algebraic closure
uses finitely many entries. Compare summands and their twists by
solving the same linear equations.

These multiplicities and the action on classes agree with those
over an algebraic closure of $F$. Work over the ring of integers of the
unramified extension with the chosen residue field. Lift each
summand through the congruence levels as above. Their direct sum
is equivalent to the given lift after extending scalars, since
averaging a lift of the residue intertwiner keeps it invertible.
For two lifted summands, including twists, the integral intertwiner
space is the image of the averaging idempotent on a free matrix
module. It is a direct summand. Its rank therefore equals the
dimension of the reduced intertwiner space. This proves the
asserted agreement, including absolute irreducibility.

For the lifted $P$ consider the $F$-vector space
\[
                   \mathcal V=\{Y:Yp=\alpha(p)Y,\ p\in P\}.
\]
It contains the invertible matrix $g$ just constructed. If the
action on simple classes is transitive with all multiplicities one,
every invertible $Y\in\mathcal V$ has $Y^j$ commuting with $P$ and
hence scalar on each absolute summand. Commutation with $Y$ makes
these scalars equal, so no lift passes.

Otherwise extend scalars to an algebraic closure of $F$ and vary
an invertible intertwiner. For multiple orbits we can multiply it
on one whole orbit by a variable scalar $x\ne0$. This multiplies
its $j$-th power there by $x^j$, leaving the others fixed. For one
orbit of length $f$ with multiplicity $k>1$, the map between each
pair of successive isotypic components is a fixed simple twisting
isomorphism tensored with an arbitrary invertible $k$-by-$k$
matrix, by Schur's lemma. Since $\alpha^j=1$, we have $f\mid j$.
On the starting component $Y^j$ acts by a nonzero scalar times
the $(j/f)$-th power of the product of the multiplicity matrices.
Take these matrices to be identities except for one
$\operatorname{diag}(x,1,\ldots,1)$ with $x^{j/f}\ne1$. Both
choices are possible over an infinite field, even in
characteristic two.

Thus some off-diagonal entry or diagonal difference of $Y^j$ is
a nonzero polynomial on $\mathcal V$, since the defining linear
equations commute with scalar extension. A nonzero polynomial
cannot vanish on a nonempty open subset over $F$, by successive
univariate restriction. Hence there is an invertible $Y$ arbitrarily
close to $g$ in $\mathcal V$ with $Y^j$ nonscalar. A congruence
modulo $\varpi^{1+\max(s,a)}$ retains the determinant valuation,
integrality and reduction of $\varpi^{-a}Y^q$. This preserves
compactness and the odd test, which can now be computed on the
full reduction modulo $\varpi$. The finite procedure is therefore
necessary and sufficient in either characteristic, proving
Theorem~\ref{w44:tame-decision}.

\subsection{Constructing the injection}

For exact algebraic $z$ one can test torsion and obtain $l$ as
in Corollary~\ref{w44:effective-twists}. A torsion decision and,
in the finite case, a Cauchy name with an order bound also suffice.
For a positive answer assume algebraic matrices for $T,R$, as
one may use in a weight basis, and effective coset, support and
algebraic fiber operations in the given compact induction.
Assume also an effectively enumerable dense subfield of $F$
with exact arithmetic, equality and valuation.

Enumerate pairs of invertible matrices over this subfield together
with finite supports of inducing sections. For a fixed pair and support the
intertwining equations for $T$ and $zR$ are a finite homogeneous
linear system in the fiber values, using the twisted action of
the pair. Any nonzero solution gives an injection by irreducibility.
The occurrence proof supplies a solution with finite support, and
the two acting matrices can be approximated over the dense subfield
without changing their valuations or their actions on the image,
by smoothness. Thus the search terminates. This constructs the
individual actions without computing a Whittaker functional.

\subsection{Constructing the matched representation}

The test in Theorem~\ref{w44:tame-decision} uses only the order
of the inertia image, the rank, and the order of the twist. To
construct the matched representation we must remember which
inertia character we started with. For example, in rank three the
six nontrivial characters of the cyclic group of order seven form
two orbits under squaring.

\begin{corollary}\label{w44:tame-carrier}
Let $F$ have residue field $\F_2$, with a named uniformizer
$\varpi$ and effective arithmetic in the compatible rings
$O/\varpi^jO$ for $j\ge1$. Given the regular residue character
orbit of the centered tame parameter and $z\ne0$ algebraic, we
can construct the matched supercuspidal in a compact induction
model. We can decide \eqref{w44:tame-equation} for this model
and construct the injection whenever it exists.
\end{corollary}

\begin{proof}
Let $E/F$ be unramified of degree $n$, $k=\F_{2^n}$ and
$M=2^n-1$. Mark the tame inertia quotient of order $M$ by its
multiplier on $\varpi^{1/M}$, reduced in $k^\times$. Choose an
inertia eigenline. Its character $\theta$ on $k^\times$ has $n$
distinct conjugates. Its stabilizer in $W_F$ is $W_E$, and the
translates of the line give $X$ by induction.

We check the reciprocity convention. Let $\operatorname{rec}_E$
send a uniformizer to geometric Frobenius on the residue field.
Write $[a,b]$ for the multiplier of $\operatorname{rec}_E(a)$
on $b^{1/M}$. This bilinear symbol is alternating. Indeed, if
$y^M=a$ and $[E(y):E]=d_0$, the conjugates of $y$ are its
multiples by the $d_0$-th roots of unity.
Since $d_0$ is odd,
$y^{M/d_0}$ has norm $a$, so $[a,a]=1$ by local reciprocity.
For a unit $u$, the root $u^{1/M}$ is unramified. Arithmetic
Frobenius multiplies its residue by $\bar u$, whence
$[\varpi,u]=\bar u^{-1}$ and $[u,\varpi]=\bar u$ on reduction.
The multiplier of $\varphi^n$ on $\varpi^{1/M}$ is one, since
$\sum_{i=0}^{n-1}2^{-i}\equiv\sum_{i=0}^{n-1}2^i\equiv0\pmod M$.
Thus $\operatorname{rec}_E(\varpi)$ and $\varphi^n$ have equal
degree and multiplier. Their difference acts trivially on the
chosen line. The corresponding tame character of $E^\times$
therefore has residue character $\theta$ and value $(-1)^{n-1}$
at $\varpi$.

By the depth-zero correspondence \cite[\S8.2]{w40:Bush}, the
unramified quadratic correction to the power $n-1$ cancels this
last sign. The centered representation is induced compactly from
$N=Z\GL_n(O)$ with trivial central action. On $\GL_n(O)$ we
inflate the unique irreducible cuspidal representation $\lambda$
of $\GL_n(\F_2)$ satisfying
\[
 \operatorname{tr}\lambda(L_t)=(-1)^{n-1}
           \sum_{i=0}^{n-1}\theta(t^{2^i})
\]
for every $t\in k^\times$ of degree $n$, where $L_t$ denotes
multiplication by $t$ on $k$ \cite[\S3.5]{w42:BH}. Split the
finite regular representation over the algebraic numbers,
test cuspidality by the vanishing of invariants under proper
parabolic radicals, and compare these traces.
The splitting is
effective. Endomorphism dimension one detects irreducibility by
semisimplicity. Otherwise a search for a nontrivial equivariant
idempotent terminates and reduces the dimension. Twist the
resulting induced action by $z^v$.

For $A\in G$ let $e$ be the least entry valuation. Then
$A\in N$ exactly when $v(A)=ne$, since this says that
$\varpi^{-e}A$ is integral with unit determinant. Its reduction
gives the centered fiber action. Applying this test to $xy^{-1}$
decides $Nx=Ny$. Finite Laurent sums in $\varpi$ with digits
zero and one are dense, so these matrices suffice for the search
above. Interleave the searches, testing invertibility by waiting
for a nonzero determinant digit. On invertible matrices both the
minimum valuation and the determinant valuation become visible
at finite precision. This also works for products and inverses,
once a nonzero denominator digit is known. Hence the search for
a section terminates in every affirmative case.
\end{proof}

In this model we can also obtain the vector fixed by $N\cap U'$
directly. Let $R_j$ be the lower unitriangular subgroup over
$\F_2$ supported off the diagonal in row $j$. Successively for
$j=n,\ldots,2$, take the eigenspace for $r\mapsto(-1)^{r_{j,j-1}}$.
The higher row conditions are preserved by $R_j$ and the upper
left $\GL_{j-1}(\F_2)$. A vector satisfying them and fixed by
$R_j$ is fixed by the whole lower rectangle of rows $j,\ldots,n$
and columns $1,\ldots,j-1$, hence is zero by cuspidality.
Transitivity on the nontrivial characters of $R_j$ now shows
that the chosen eigenspace is nonzero at each step. The row
kernels generate the lower unitriangular subgroup with zero first
subdiagonal. Since elements of $N\cap U'$ have determinant one,
they are integral and inflation gives the required fixed vector.

\section{Individual matrices for wild parameters of prime-power image}
\label{w44:sec:wild-monomial}

The preceding section used the prime-to-residue-characteristic
part of inertia to constrain the possible matrices. We now treat
a complementary case. For a parameter with finite $p$-group image,
where $p$ is the residue characteristic, we construct the individual
matrices on a given supercuspidal. We allow arbitrary depth and
arbitrary finite residue fields. The main step is to realize an
entire group of monomial operators on one subspace.

Let $F$ be a nonarchimedean local field with ring of integers $O$,
uniformizer $\varpi$, residue field $\kappa$ of characteristic $p$,
and principal units $U_1=1+\varpi O$. Put $G=\GL_n(F)$, $n\ge2$,
and $v=v_F\circ\det$, with $v_F(\varpi)=1$. Let
$\pi=\mathrm{c\text{-}Ind}_N^G\Lambda$ be an irreducible smooth
complex supercuspidal with central character $\omega$. As before,
$N$ is open, contains the center and is compact modulo it, and
$\Lambda$ is smooth and finite dimensional. Write
$|\omega(U_1)|=p^\nu$.

Let $M_k$ be the group of complex monomial matrices with nonzero
entries in $\mu_{p^k}$, for $k\ge1$. For $T\in M_k$ let $P(T)$
be the product of its nonzero entries. Thus $P(T)$ differs from
$\det T$ by the sign of the permutation.

\begin{theorem}\label{w44:wild-monomial}
In characteristic zero put $M=M_k$. In characteristic $p$ put
\[
      M=\{T\in M_k\mid P(T)\in\mu_{p^{\max(1,\nu)}}\}.
\]
For any positive integer $r$ there is an injection
$\mathcal I:(\mathbf C^n)^{\oplus r}\to\pi$ such that
\[
      \forall T\in M\quad\exists g_T\in\GL_n(O),\qquad
      \pi(g_T)\mathcal I=\mathcal I T^{\oplus r}.
\]
\end{theorem}

We need the same $g_T$ on all $r$ copies. The choices for distinct
$T$ need only respect multiplication on the indicated image.
The product condition in positive characteristic is sufficient.
We make no assertion of necessity.

\subsection{Extraction from a compact subgroup}

Let $\psi$ be a nontrivial continuous additive character of $F$.
On the lower unitriangular group $U$ take
\[
           \eta(u)=\psi\left(\sum_{i=1}^{n-1}u_{i+1,i}\right).
\]
By genericity \cite[\S\S5.16--5.19]{w44:BZ} we have a nonzero
Whittaker functional with this character. Some translate of the
identity fiber has nonzero restriction of the functional, since
these translates span. Conjugate the inducing pair to use that
fiber. The group $N_0=N\cap\ker v$ is compact, so $N\cap U$ is
compact. Averaging a vector of nonzero functional value against
$\eta^{-1}$ there gives $v_*\ne0$ with
$\Lambda(u)v_*=\eta(u)v_*$ for $u\in N\cap U$.

Suppose $C\subset\GL_n(O)$ is a compact subgroup and
$\tau:C\to M$ is a smooth surjection. Its action on $\mathbf C^n$
is irreducible. Indeed $M$ contains the independent diagonal
$\mu_p$-actions and all permutations, so its distinct weight
lines form one orbit. Set $L_0(\xi)=\xi_1 v_*$. We seek $a\in G$
such that
\begin{equation}\label{w44:wild-intersection}
      x\in C,\quad y=axa^{-1}\in N
          \quad\Longrightarrow\quad
      \Lambda(y)L_0=L_0\tau(x).
\end{equation}
This identity makes
\[
 f_\xi(bax)=\Lambda(b)L_0(\tau(x)\xi)
                 \qquad (b\in N,\ x\in C)
\]
well defined. Extend by zero. The support meets only finitely
many left $N$-cosets by compactness of $C$ and openness of $N$.
On each coset the section is smooth by the left covariance.
The map $\xi\mapsto f_\xi$ intertwines $\tau$ with right
translation and is nonzero by evaluation at $a$, so it is
injective. For $r$ choices of $a$ with disjoint double cosets
$NaC$, the sum of the maps is injective on the direct sum.
Any lift under this one $\tau$ acts simultaneously on all copies.

\subsection{A character of one column}

First suppose $\operatorname{char}F=0$, or $k=1$ in positive
characteristic. In both cases $M=M_k$. Choose $\psi$ with
$\psi(O)=\mu_{p^k}$ and $\psi(\varpi^h O)=1$ for some $h\ge1$.
In characteristic zero take a coordinate on the free
$\mathbf Z_p$-module $O$ and reduce modulo $p^k$. In positive
characteristic take a nonzero prime-field linear form on the
residue field. In either case embed the resulting cyclic group
as roots of unity and extend through the successive finite groups
$\varpi^{-j}O/\varpi^h O$ by divisibility of the circle group.

For $b\ge h$ put $K_b=I+\varpi^b\operatorname{Mat}_n(O)$
and $C_b=K_b\rtimes S_n$, with $S_n$ acting by permutation
matrices. For $A\in\operatorname{Mat}_n(O)$ set
\[
  a_i(A)=\sum_{j\ne i} A_{ji},\qquad
  \tau_b((I+\varpi^b A)\sigma)
          =\operatorname{diag}\bigl(\psi(a_i(A))\bigr)\sigma .
\]
Reduction distinguishes the permutations. The cross term in
the $A$-coordinate of a product is divisible by $\varpi^b$,
and permutation conjugation permutes the column sums. Thus
$\tau_b$ is a smooth homomorphism. One off-diagonal entry per
column suffices to prescribe the phases independently.

Take $b=2m$ with $m$ large. Put
\[
 e_1=0,\qquad e_i=2m+(i-2)m\quad(2\le i\le n),
 \qquad D_m=\operatorname{diag}(\varpi^{-e_i}).
\]
In \eqref{w44:wild-intersection} take $a=D_m$. Since $y\in N_0$,
all its entries have valuations bounded below independently of
$m$. A nonidentity permutation has $\sigma(i)>i$ for some $i$.
The unit at $(\sigma(i),i)$ in $x$ would then acquire valuation
at most $-m$ in $y$. Hence $\sigma=1$ for all large $m$.

Now $y_{21}=A_{21}$. For $j>2$ boundedness gives
$v_F(A_{j1})\ge(j-2)m-O(1)$, so
$\psi(a_1(A))=\psi(A_{21})$ for large $m$.
The subsequent simple entries $y_{i+1,i}$ lie in $\varpi^m O$.
The diagonal tends to one and the upper entries to zero.
If \eqref{w44:wild-intersection} failed for arbitrarily large
$m$, take a convergent subsequence of the corresponding $y$ in
$N_0$. Its limit lies in $N\cap U$ and has $\eta$-value equal
to the eventual $\psi(A_{21})$. Smoothness of $\Lambda$ on
$v_*$ gives a contradiction.

For multiplicity, take $r$ distinct $c\in\varpi^h O$ and
replace $D_m$ by $D_m u_c$ with $u_c=I+cE_{21}$.
Reduction still excludes every nonidentity permutation. Conjugation
by $u_c$ preserves $K_b$ and fixes the $A$-coordinate modulo
$\varpi^h$, so the same identity holds. If two double cosets met,
we would have
$D_m u_c x u_{c'}^{-1}D_m^{-1}\in N_0$ for some $x\in C_b$.
Reduction again excludes nonidentity permutations. The first
simple entry is then $\varpi^{-b}(c-c')$ plus an integral term,
impossible for large $m$ when $c\ne c'$. A common $m$ works for
all these choices.

\subsection{Principal units in positive characteristic}

Assume now $\operatorname{char}F=p$. The additive character
supplies the $p$-th roots of unity. We obtain the higher roots
from a diagonal subgroup whose nonzero differences of entries
have valuations in a sparse set. We may increase $k$ to
$\max(k,\nu)$ and then restrict the resulting action, since
the bound on $P(T)$ is independent of $k$.

Choose lifts $c_i\in O$ of a prime-field basis of $\kappa$.
The topological group $U_1$ is the product of copies of
$\mathbf Z_p$ with generators
\[
              1+c_i\varpi^j,\qquad j\ge1,\quad p\nmid j .
\]
Indeed the $p^s$-th powers at grade $jp^s$ have leading
coefficients $c_i^{p^s}$ whose residues still form a basis.
Matching the coefficient at each successive grade determines
the next tuple of digits uniquely. Every finite precision uses
only finitely many digits, giving existence, uniqueness and
continuity in both directions.

Choose a coordinate subgroup $B$ with $\omega(B)=\omega(U_1)$.
Such a coordinate exists because $\omega$ is smooth and its
finite image here is cyclic of prime-power order. Take any
coordinate if $\nu=0$. Let $V$ be the product of $B$ with one
other coordinate subgroup. Define $\theta:V\to\mu_{p^k}$ by
$\omega$ on $B$ and by sending the second generator to a
primitive $p^k$-th root. Put
\[
       D=\left\{\operatorname{diag}(d_i)\in V^n
                    \ \middle|\ \prod_i d_i\in B\right\}.
\]
If $\lambda I\in D$ then $\lambda^n\in B$ and $\lambda\in B$
by torsion-freeness of $V/B$. Thus $\theta(\lambda)=\omega(\lambda)$
even when $p\mid n$. The image of $D$ under the coordinate
characters is exactly the tuples in $\mu_{p^k}^n$ with product
in $\omega(U_1)$. Lift the first $n-1$ entries freely, choose
the required total product in $B$ and solve for the last entry.

We use one further property of $V$. There are integers $R\to\infty$
whose distance from every finite valuation of $x-y$, with
$x,y\in V$, tends uniformly to infinity. Indeed for $x\ne y$
we have $v_F(x-y)=v_F(x/y-1)$. By the leading coefficient
calculation these valuations belong to the union of two sets
$\{jp^s\mid s\ge0\}$ for the two generator grades $j$.
Each interval $[p^l,p^{l+1})$ contains at most two such values.
Adjoin the endpoints and round the midpoint of a longest gap
to the nearest integer. Along this sequence, for each fixed
constant $C_0$, we have
\[
 v_F(x-y)\ge R-C_0
       \quad\Longrightarrow\quad
       \varpi^{-R}(x-y)\longrightarrow0
        \qquad(x,y\in V)
\]
uniformly over the indicated pairs.

\subsection{Combining the two characters}

Use $\psi$ with $\psi(O)=\mu_p$ and $\psi(\varpi O)=1$.
For sufficiently large $b$ put $C_b=(K_bD)\rtimes S_n$ and
\[
 \tau_b((I+\varpi^b A)d\sigma)
       =\operatorname{diag}\bigl(\psi(a_i(A))\theta(d_i)\bigr)\sigma ,
       \qquad d=\operatorname{diag}(d_i)\in D.
\]
The two characters agree on the intersection $K_b\cap D$,
where both are trivial. Conjugation by $D$ preserves the first
congruence quotient $K_b/K_{b+1}$ pointwise, and permutations
act on both lists of characters in the same way. This proves
that $\tau_b$ is a smooth homomorphism. Its image is $M$.
Indeed the independent $\mu_p$ factors from the column sums
enlarge the possible products from $\omega(U_1)$ to
$\mu_{p^{\max(1,\nu)}}$. For any prescribed tuple in that range
one can assign the required product correction to a single
column.

For $R$ in the sequence above, put $m=4R$, $b=2m$ and
\[
      g_1=b,\qquad g_i=m\quad(2\le i<n),\qquad
      e_1=0,\qquad e_{i+1}=e_i+g_i\quad(1\le i<n).
\]
For a unit $c\in U_1$ set $c_1=c$ and $c_i=1$ for $2\le i<n$.
Take
\[
       L_c=I+\sum_{i=1}^{n-1}c_i\varpi^{g_i-R}E_{i+1,i},
        \qquad a_c=\operatorname{diag}(\varpi^{-e_i})L_c .
\]
Suppose $x=(I+\varpi^b A)d\sigma\in C_b$ and
$y=a_c x a_c^{-1}\in N$. Since $L_c$ reduces to the identity,
the lower unit entry argument again forces $\sigma=1$ for large
$R$. The first subdiagonal of $y$ is given exactly by
\[
 y_{i+1,i}
   =c_i\varpi^{-R}(d_i-d_{i+1})
       +\varpi^{b-g_i}(L_c A d L_c^{-1})_{i+1,i}.
\]
The second term is integral. Compactness of $N_0$ gives
$v_F(d_i-d_{i+1})\ge R-O(1)$. Thus the first term tends to
zero by the choice of $R$. All simple entries tend to zero
except possibly $y_{21}$, which is congruent to $A_{21}d_1$
modulo $\varpi$ for large $R$.

For $j>2$ boundedness also gives
\[
 v_F\bigl((L_c d L_c^{-1})_{j1}
       +\varpi^b (L_c A d L_c^{-1})_{j1}\bigr)\ge e_j-O(1).
\]
In the inverse of the lower bidiagonal matrix, the entry below
the diagonal is, up to sign, the product of the intervening
subdiagonal entries. Hence both contributions to
$(L_c d L_c^{-1})_{j1}$ have valuation at least
\[
             \sum_{i<j}(g_i-R)\ge3m-2R>b .
\]
Since $e_j\ge3m$, reduction after division by $\varpi^b$ gives
$A_{j1}\equiv0\bmod\varpi$. There is no such constraint to
check in rank two.

Along any sequence with $R\to\infty$ pass to convergent
subsequences of $d$ and $y$. Then $d\to\lambda I\in D$.
The diagonal of $y$ tends to $\lambda I$ and its upper entries
tend to zero. The limit is $\lambda u$ with $u\in N\cap U$.
Dividing the first simple entry by $\lambda$ shows that
$\eta(u)$ is the eventual value of $\psi(a_1(A))$.
Also $\theta(d_1)$ eventually equals $\omega(\lambda)$.
Smoothness now gives
$\Lambda(y)v_*=\theta(d_1)\psi(a_1(A))v_*$
for all sufficiently large $R$, since a sequence of failures
would contradict this limit argument. This is precisely
\eqref{w44:wild-intersection}.

Take $r$ units $c$ in distinct cosets of $V$ in $U_1$, possible
by the remaining coordinates. For an intersection between the
double cosets of $a_c$ and $a_{c'}$ we would have
$a_c x a_{c'}^{-1}\in N_0$ for some $x\in C_b$.
Again $\sigma=1$ for large $R$. The first simple entry is
$\varpi^{-R}(cd_1-c'd_2)$ plus an integral term. If this were
bounded along a subsequence, compactness of $V$ would give
$c/c'\in V$, contrary to the choice for $c\ne c'$.
Thus all $r$ double cosets are disjoint for a common $R$.
This completes the proof of Theorem~\ref{w44:wild-monomial}.

\subsection{Parameters with finite \texorpdfstring{$p$}{p}-group image}

Normalize reciprocity to send $\varpi$ to geometric Frobenius
in the abelianized Weil group. Write $d(w)$ for geometric degree.
We retain the notation $X_z=z^d X$ and $\pi_z=z^v\pi$.

\begin{corollary}\label{w44:wild-parameter}
Let $X$ be an irreducible complex representation of $W_F$ of
dimension $n\ge2$ with finite $p$-group image. Assume that
$\omega=\det X$ under reciprocity. For a root of unity $z$ write
$z=z_p z'$ with $z_p$ of $p$-power order and $z'$ of order
prime to $p$. In characteristic $p$ assume
\[
              z_p^n\omega(\varpi)\in\mu_{p^{\max(1,\nu)}} .
\]
In characteristic zero we impose no additional condition.
For every $r\ge1$ there is an injection
$\mathcal I:V_X^{\oplus r}\to\pi_z$ such that
\[
     \forall w\in W_F\quad\exists g_w\in G,\qquad
     \pi_z(g_w)\mathcal I=\mathcal I X_z(w)^{\oplus r}.
\]
With the order of $z_p$ bounded we may use one injection for
all the indicated twists, identifying the underlying spaces.
In particular every centered parameter with $\omega(\varpi)=1$
is covered at $z=1$ in both characteristics.
\end{corollary}

\begin{proof}
We first show that $n$ is a power of $p$ and that $X$ has a
monomial basis with all nonzero entries of $p$-power order.
Induct on the order of the finite group, passing to the faithful
image. An abelian image gives a line. Otherwise choose $x$ mapping
to a nonidentity element in the center of the quotient by the
center, possible by the class equation. The subgroup generated by
$x$ and the center is normal abelian. It acts nonscalarly by
faithfulness. Its character spaces are permuted transitively by
irreducibility. A chosen space is irreducible for its proper
stabilizer, since a nonzero proper subrepresentation would generate
a nonzero proper direct sum under translation. Apply induction
there and translate the resulting basis along a transversal.
The number of translates is a power of $p$, and the nonzero
entries in the translated basis come from the stabilizer action.
This proves both assertions.

Take $k$ large enough to accommodate all these entries and
the allowed $z_p$. For $w$ of degree $h$, let $\varpi^h u$
with $u\in O^\times$ correspond to its abelianization.
In the monomial basis, with permutation $\sigma_w$, we have
\[
 P(X_{z_p}(w))=\operatorname{sgn}(\sigma_w)
                     \bigl(z_p^n\omega(\varpi)\bigr)^h\omega(u).
\]
The sign is trivial unless $p=2$. Moreover
$\omega(O^\times)=\omega(U_1)$ because $\omega$ has $p$-power
order and $\kappa^\times$ has order prime to $p$.
Thus every $X_{z_p}(w)$ belongs to the group $M$ of
Theorem~\ref{w44:wild-monomial}. The resulting integral
representatives act in the same way in $\pi$ and $\pi_z$.

To supply the remaining factor $(z')^h$, choose $j$ divisible
by the order of $z_p^n\omega(\varpi)$ with
$nj\equiv h\bmod\operatorname{ord}(z')$. This is possible since
both $n$ and the required divisor are powers of $p$.
The action of $\varpi^j I$ in $\pi_z$ is precisely $(z')^h$.
Multiply the integral representative by this central element.
Only $k$ and the monomial basis entered the choice of injection.
\end{proof}

In rank one the equality for one copy follows directly by
reciprocity. The higher rank corollary applies, in particular,
to a matched supercuspidal supplied in the stated form.
The construction uses its central character. The comparison of
local factors on that same representation remains a separate
arithmetic assertion.

\subsection{Extraction on exact presentations}

As in Section~\ref{w44:sec:tame}, suppose that we can enumerate
a dense set in $\GL_n(O)$ and representatives in $N\backslash G$,
decide equality of left $N$-cosets on the resulting products and
evaluate the inducing action over the algebraic numbers. Take the finite group $M$ in its displayed
matrix model. Enumerate tuples of integral lifts of generators
and finite supports in $N\backslash G$, interleaving the two
searches. For each tuple and support solve the linear covariance
equations on the proposed $nr$ columns of sections. It suffices
to compare on the union of the support with its translates under
the chosen actions. Full column rank is possible exactly when
some maximal minor is a nonzero polynomial on the solution
space. This is a finite test, and an algebraic specialization
with nonzero minor can then be found by enumeration.

The theorem supplies a finite support and a finite tuple of
lifts. Smoothness allows simultaneous approximation of the
lifts without changing their action on the finitely many
sections. Hence the search terminates without computing a
Whittaker functional. Products and inverses supply the other
elements of $M$. For a given finite $p$-group representation
over the algebraic numbers, the successive character spaces
and stabilizers in the proof of the corollary are obtained by
finite linear algebra and group operations. The congruence for
the central factor then completes the construction for the
specified finite twists. We have used a supplied inducing
presentation throughout.

\section{Primitive principal characters in equal characteristic}
\label{w44:truncated-units}

We now let the residue characteristic be odd and the rank be prime to it.
An unramified induction can have principal characters of order greater
than the residue characteristic even on the part of full period.
We realize some of these characters by multiplication on a truncated
polynomial algebra. We first give a general way to place the resulting
finite group in a generic representation.

\begin{lemma}\label{w44:finite-row}
Let $F$ be a nonarchimedean local field, $n\ge2$ and $\pi$ a smooth
generic complex representation of $\GL_n(F)$. Embed a finite subgroup
$H$ of $\GL_{n-1}(F)$ by $D\mapsto d(D)=\operatorname{diag}(D,1)$.
Every finite-dimensional complex representation of $H$ occurs in $\pi$
in any prescribed finite multiplicity.
\end{lemma}

\begin{proof}
Let $\Lambda$ be a nonzero Whittaker functional with last simple
character $\psi$. For any finite number of indices $i$, choose nonzero
rows $\ell_i$ such that all the rows $\ell_i D$ for $D\in H$ and all
$i$ are distinct. Over the infinite field $F$ we can avoid the proper
fixed subspaces of the nonidentity elements and the finitely many
previous orbits. Complete $\ell_i$ to the last row of a matrix
$C_i\in\GL_{n-1}(F)$. The map
\[
   v\longmapsto \bigl(\Lambda(\pi(d(C_i D))v)\bigr)_{i,D}
\]
intertwines the action of $H$ with copies of its right regular action.
Each coordinate is a nonzero linear functional. On replacing $v$ by
$\pi\bigl(\begin{smallmatrix}I&y\\0&1\end{smallmatrix}\bigr)v$,
the coordinate acquires the factor $\psi(\ell_i D y)$.
These characters of the column space are distinct, since every
nonzero row maps that space onto $F$. The functionals are independent.
Indeed, in a shortest nontrivial relation choose a column distinguishing
two terms. Subtracting a suitable multiple of the original relation
from its translate eliminates one of these terms and retains the other.
The map is therefore onto. Averaging a linear section over $H$ splits it
equivariantly. For any finite-dimensional $H$-module the map sending
$w$ to the function $D\mapsto Dw$ embeds the module in a finite sum
of regular copies.
\end{proof}

Let $F=k((\varpi))$, where $k$ has odd cardinality $q$ and
characteristic $p$. Let $n\ge4$ be even and divide $q-1$.
Write $E/F$ for the unramified extension of degree $n$, with
geometric generator $\sigma$. Let $X$ be induced from a smooth
character $\xi$ of $E^\times$ whose restriction to the residue units
is invariant under $\sigma$. We use geometric reciprocity and choose
a Frobenius lift $\varphi$ of abelian class $\varpi$. Suppose
$\det X(\varphi)=1$. In the induced basis $R=X(\varphi)$ is then a
weighted forward cycle of product $-1$. Inertia acts by scalar tame
tuples of order dividing $q-1$ and by the principal tuples
\[
 B=\bigl\{(\xi(\sigma^{-j}x))_{j\in\mathbf Z/n}:x\in U_E^1\bigr\},
 \qquad U_E^1=1+\varpi O_E .
\]
Here we identify a tuple with its diagonal matrix.

Choose $\zeta\in k^\times$ of order $n$, let $a\ge1$ and put
$m=p^{a-1}$. Define
\[
 A=k[t]/(t^{m+1}),\qquad U=1+tA,\qquad
          (\delta f)(t)=f(\zeta t).
\]
The exponent of $U$ is $p^a$, attained by $1+t$. By the elementary
divisor theorem we can choose a character $\eta$ of $U$ sending $1+t$
to a primitive $p^a$-th root. Put
\[
 D(U)=\bigl\{(\eta(\delta^{-j}u))_{j\in\mathbf Z/n}:u\in U\bigr\}.
\]

\begin{proposition}\label{w44:truncated-placement}
Assume $B\subseteq D(U)$. Let $z$ have finite order and let
$s\in n\mathbf Z$. Put $b=\operatorname{ord}(-z^{n(1-s)})$.
Suppose some integer $d\ge1$ satisfies
\[
                nb\mid q^d-1,\qquad m+1+d\le n-1 .
\]
Let $\pi$ be smooth and generic with scalar central character $\omega$
satisfying $\omega(\varpi)=1$. Write $X_z=z^{\deg}X$ and
$\pi_z=z^{v_F\circ\det}\pi$. There is a linear injection
$\mathcal I:V_X\to\pi_z$ such that for every $w\in W_F$ some
$g_w\in\GL_n(F)$ satisfies
\[
               \pi_z(g_w)\mathcal I=\mathcal I X_z(w).
\]
We may take any prescribed finite number of copies simultaneously.
For $z=1$ the divisibility condition holds with $s=0$ and $d=2$.
\end{proposition}

\begin{proof}
Use the $k$-spaces $A$ and $k_d=\F_{q^d}$, extend the matrices to
$F$ and fix the remaining coordinates. On $A$ take multiplication by
$k^\times U$. Let $G$ act by $\delta$ on $A$ and by multiplication
by an element of order $nb$ on $k_d$. The second block shows that
$\langle G\rangle$ has trivial intersection with the multiplication
subgroup. We obtain a finite group
$(k^\times\times U)\rtimes C_{nb}$ in $\GL_{n-1}(F)$.

On $V_X$ let $k^\times$ act by a faithful scalar character, $U$ by
the displayed tuples and $G$ by $z^{1-s}R$. The cycle conjugates
the tuple of $u$ to the tuple of $\delta u$, and the $n$-th power
of $z^{1-s}R$ is $-z^{n(1-s)}I$. These actions define a representation
of the finite group. Apply Lemma~\ref{w44:finite-row}. The multiplication
operators have determinant valuation zero and supply the tame and
principal tuples. For $\varphi$ take the representative $\varpi^{s/n}G$,
using the embedding into $\GL_n(F)$. Its central factor acts trivially
before twisting and its determinant valuation is $s$. Its action in
$\pi_z$ is therefore $zR$. Products give the assertion for all Weil
elements on the same image. For $z=1$ we have $2n\mid q^2-1$ since
$n\mid q-1$ and $q+1$ is even.
\end{proof}

The injection may depend on $z$. The representative of $\varphi$
has valuation $s$, whereas a common realization preserving Weil
degree for every twist would require valuation one.

\subsection{The part belonging to a primitive root}

Choose a generator of $\mu_{p^a}$ and let $T$ rotate the tuples
forward. This identifies $\mu_{p^a}^n$ with the regular module
$\mathcal R=(\mathbf Z/p^a)[T]/(T^n-1)$.
Let $f$ be the minimal polynomial of $\zeta$ over $\F_p$.
We claim that $D(U)$ contains the entire factor of $\mathcal R$
belonging to $f$.

Indeed, $D(U)$ is an ideal by cyclic stability. The $p^{a-1}$-th
powers in $U$ are exactly the elements $1+c t^m$ with $c\in k$.
On this subgroup $\delta$ acts by multiplication by $\zeta^m$,
with minimal polynomial $f$ since $m$ is a power of $p$.
Its tuple image is nonzero by the choice of $\eta$. Thus
$p^{a-1}D(U)$ has nonzero $f$-component. The distinct irreducible
factors of $T^n-1$ give a product decomposition modulo $p$.
The idempotents lift through the nilpotent ideal $p\mathcal R$
by replacing an approximate idempotent $e$ by
$e-(e^2-e)/(2e-1)$. The denominator is invertible because its
square is one modulo $p$, and each step squares the error up to a
unit. In the lifted factor some element of $D(U)$ must be nonzero
modulo $p$, since otherwise $p^{a-1}$ would kill that part.
It is a unit there by a finite geometric series. This proves the claim.

Consequently the proposition applies whenever the principal tuples
have exponent dividing $p^a$ and are supported on this one Frobenius
orbit of primitive roots, subject to the two displayed numerical
conditions. We can also take several truncated blocks with independent
unit groups, roots $\zeta_i$ of order $n$ and lengths $m_i+1$.
Use the product of the diagonal actions, one scalar group on the
first block and the common $G$ acting by the indicated dilations.
Each block contributes its factor independently. The dimension
condition becomes $\sum_i(m_i+1)+d\le n-1$.

\subsection{An inducing character of principal order nine}

We construct actual inducing characters whenever $m+1+2\le n-1$.
Let $k_E$ be the residue field of $E$. Choose $c\in k_E^\times$
with $\sigma c=\zeta^{-1}c$. For geometric $\sigma$ this means
$c^{q-1}=\zeta$, which is soluble by cyclicity since
$n\mid 1+q+\cdots+q^{n-1}$. For $x\in U_E^1$ put
\[
 P(x)=\prod_{i=0}^{n-1}\sigma^i\bigl(x(ct)\bigr)
                          \pmod {t^{m+1}}.
\]
Here $\sigma$ acts only on the coefficients after substitution.
This homomorphism takes values in $U$ and satisfies
$P(\sigma x)=\delta P(x)$, since
$(\sigma x)(ct)=\sigma(x(\zeta ct))$.
For $y\in U$ lift $y(\varpi/c)$ using a polynomial representative.
Its image is $y^n$, so $P$ is onto.

Take $\xi=\eta P$ on principal units, trivial on residue units,
and set $\xi(\varpi)=-1$. Then $B=D(U)$. The restriction of $\eta$
to $1+k t^m$ is nontrivial. If $\delta^j$ fixed it, multiplication
by $\zeta^{mj}-1$ would have image in the kernel of a nontrivial
additive character of $k$. Thus $n\mid j$. The $n$ inertia
characters are distinct, and the cycle on their lines makes the
induction irreducible. The product of every principal tuple is one
because the corresponding product in $U$ is fixed by $\delta$,
and $U^\delta=1$ since $m<n$. Transfer sends the marked class
of $\varphi$ to that of $\varphi^n$ and corresponds to inclusion
of multiplicative groups under local reciprocity
\cite{w26:Serre1967}. Hence $\det R=(-1)^{n-1}(-1)=1$.
The matching central character is trivial.

Take $p=3$, $q=9$, $n=8$, $a=2$ and $z=1$. The active blocks
have dimensions four and two. Since $(1+t)^3=1+t^3$, the group
$3B$ in additive notation is nonzero. Every nonzero element of
$3B$ has period eight, and the half-rotation acts by minus one
on it. In particular $3(T^4-1)B\ne0$. Thus the tuples can have
order nine on the primitive part while the central character is
trivial and the untwisted placement exists. The eighth roots here
split over $\F_9$, whereas they do not split over $\F_3$.
The construction supplies individual representatives on a common
subspace. It prescribes neither their position inside a given type
nor the pair local factors of the carrier.

\KMfinish

%% file: src/chapters45-45.tex
\KMstart{45}
\def\KMchap{45}\def\KMguide{kmpart9}\def\KMpart{IX}\def\KMrunning{Finite observations and global reciprocity}\def\KMbridge{In \hyperlink{work44}{Chapter~44} a few local tests distinguished members of a finite family. What changes when we compare global representations that vary in a continuous family? We separate the choice of places from the precision with which we need to know the trace at each place.}
\def\chaptername{Chapter 45\space\textperiodcentered\space\S}
\KMarticle
\KMreset{theorem}\KMreset{lemma}\KMreset{proposition}\KMreset{corollary}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\allowdisplaybreaks
\title{Finite observations and global reciprocity for general linear groups}
\author{Komorebi P.}
\date{January 1, 2027}
\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\KMbegin
\hypertarget{work45}{}\label{work45}\pdfbookmark[1]{45. Finite observations and global reciprocity for general linear groups}{workmark45}
\maketitle
\begin{abstract}
We first isolate compactness and local recovery hypotheses and
then establish them for genuine centered copies under the classical
inputs of \S\S15 and~17--19. We enumerate centered cusps in every rank, compute the cuspidal projection in the strong operator sense and bound the heat trace using a count linear in the level index. First traces at a fixed finite set of primes determine bounded isobaric sums of total rank \(n\), including their norm twists. For unitary twists we can instead use at most \(2n+1\) magnitudes of one quadratic twist of the standard \(L\)-function. Assuming the weight and reciprocity assertions of Parts V and VIII of \emph{The arithmetic tensor curve}, we recover bounded semisimple geometric representations in arbitrary rank from finitely many traces of prescribed finite precision. We count regular cusps by compact intersections. With the same arithmetic hypotheses we decide validity through rank three over \(\mathbf Q\). The simultaneous real-sign formula and the Hilbert modular inputs extend the rank-two decision to every totally real field. We compute algebraic monodromy and classify reductions to prescribed reductive subgroups. Under the hypotheses of \S8 we decide whether a genuine arithmetic input has a global tensor root. Under a further realization hypothesis we decide validity when the labels on each simple have local width at most one. For the split group of type \(G_2\) we give a finite criterion in its seven-dimensional representation and deduce a conditional comparison of parameter classes. For arbitrary rank we show that bounded validity is equivalent,
under our hypotheses, to certifying lower bounds on certain
cuspidal kernel dimensions. The mixed singular case remains open.

\end{abstract}

\begin{KMrouteguide}
\KMroute{route:45:1}{1--5}{From the first traces to matrices}
\KMroute{route:45:6}{6--9}{Algebraicity, validity, witnesses and tensor roots}
\KMroute{route:45:10}{10--14}{Monodromy, local comparison and the seven-dimensional test}
\KMroute{route:45:15}{15--16}{Compactness, enumeration and restrictions on witnesses}
\KMroute{route:45:17}{17--18}{Finite-level traces and the construction of local tables}
\KMroute[\S]{w45:archfinite}{19}{Local inversion at infinity and the count of regular cusps}
\end{KMrouteguide}
\begingroup
\par\bigskip
\begin{center}
\begin{tikzpicture}[x=1pt,y=1pt,font=\small,>=Stealth]
 \node[text=KMnavy] at (0,106) {One centered cuspidal copy};
 \node at (0,86) {\hyperref[w45:upperproof]{Full spheres at a prescribed level and type \(\cdot\) \S15}};
 \draw[KMslate,line width=.6pt] (0,76)--(0,64);
 \draw[KMteal,line width=.85pt,->] (0,64)--(-107,64)--(-107,48);
 \draw[KMrust,line width=.85pt,->,dash pattern=on 4pt off 2pt] (0,64)--(107,64)--(107,48);
 \node[text=KMteal,font=\small\bfseries] at (-107,36) {\hyperref[w45:finite-trace]{Finite places}};
 \node[text=KMrust,font=\small\bfseries] at (107,36) {\hyperref[w45:archfinite]{Infinite places}};
 \node at (-107,19) {Traces at one principal depth};
 \node at (107,19) {Traces on compact types};
 \node at (-107,4) {\hyperref[w45:boundedtable]{Matched blocks \(\cdot\) \S\S17--18}};
 \node at (107,4) {\hyperref[w45:arch-reading]{Labels and shifts \(\cdot\) \S19}};
\end{tikzpicture}
\end{center}
\par\smallskip
\noindent\small
The two local calculations start with a genuine representation.
To decide whether a proposed string occurs we need a further
existence argument. See Theorem~\ref{w45:decision} and \S\ref{w45:regular-count}.\par
\endgroup
\clearpage
\section{What information is supplied?}\label{w45:inputs}\label{route:45:1}

Fix an effective number field \(F\) of degree \(b_F\), a positive integer \(n\) and a finite set \(S\) of finite places. We use the usual effective arithmetic of ideals, units, completions and finite extensions. At a finite place \(v\) write \(q_v=p^{f_v}\) for the residue cardinality. A place of degree one has \(f_v=1\), whether or not the other places above \(p\) have this property.

A \emph{centered} cusp \(c\) is a unitary cuspidal representation of
\(\mathrm{GL}_r(\mathbb A_F)\) on which the common positive real scalar at infinity acts trivially. The norm character is written separately. At a good place let \(a_c(v)\) be the trace of the Satake class, in the convention for which \(c|\det|^{-z}\) has first trace \(a_c(v)q_v^z\). We consider finite lists of these twists of total rank \(n\), with positive multiplicities. In particular \(z=-it\) for a unitary twist by \(|\det|^{it}\). We allow the empty sum when comparing lists.

We bound the finite levels, the compact types at infinity and the centered Laplace eigenvalues, and include all places supporting the levels in \(S\). We call these choices a \emph{window}. We require a vector of an allowed type and level in each representation. There are finitely many centered cusps in such a window by discreteness and finite multiplicity of the cuspidal spectrum on the determinant norm-one quotient. The twists range over a prescribed compact rectangle with rational endpoints. Unordered lists are compared by minimizing the largest distance over permutations. Continuous quantities are given by approximations with certified errors tending effectively to zero.

Two questions arise even for a fixed window. Do the observations separate the lists? Given the observations, how do we produce the lists? We first state the two analytic requirements for reconstruction.
The separation argument itself applies to any finite family of
distinct centered cusps.

\subsection{Effective spectral hypotheses}
We say that a compact set is \emph{effectively compact from above} if one can certify that a proposed enumerable open cover covers it, with a search that terminates whenever the assertion is true. In particular, emptiness is detectable. Failure of a search to terminate gives no certificate of nonemptiness. We use the following operations, uniformly in the bounds and fields indicated.

\begin{enumerate}
\item[(A)] For a window we have a space, effectively compact from above, of normalized continuous cuspidal vectors in single centered copies, representing all the permitted classes and only such classes. We can evaluate them on compact sets and compute their translated inner products on the norm-one quotient. We can impose closed conditions given by enumerable violations, and take finite products and finite unions of these searches.
\item[(B)] On such vectors we can recover the local parameters, including the discrete parts, compact multiplicities and conductor exponents. We can compute the good polynomials and local factors after a specified finite order twist. From bounds on finite conductors and a finite list of possible infinity parameters we can construct covering windows. When starting with a single generating vector outside a fixed window, we require local recovery on that vector as well.
\end{enumerate}

In \S\ref{w45:upperproof} we prove the stronger version of (A) from \S\ref{w45:substitute} using sup-normalized joint eigenfunctions. In \S\ref{w45:finite-trace} we recover the finite parameters in (B) from effective tables of the discrete series. In \S\ref{w45:boundedtable} we construct these tables and match
their parameters using classical local results.
At infinity \S\ref{w45:archfinite} treats arbitrary shifts and both
components of the real orthogonal group. Corollary~\ref{w45:window-inversion}
collects the precise conclusions for (B). To use bounded functions on the noncompact quotient one needs control of the location of a maximum, as well as local equicontinuity. With such a compact set of lifts and moduli in hand, record values on dense charts and one point of modulus one. Invariance, vanishing unipotent averages, the weak eigen-equations and the spherical Hecke relations are closed conditions. Boundedness gives square integrability. Elliptic regularity, spectral decomposition and multiplicity one then identify each surviving system. For integrals of bounded products a known total volume suffices if one can integrate compact cutoffs increasing to one. Search until the missing volume times the sup bound is below the desired error. We keep the required effective estimates and local inversion explicit in (A) and (B).

Distinctness in a compact search requires care. For each pair of distinct indices of equal rank, impose
\[
             \langle R(g)u_i,u_j\rangle=0
\]
on a countable dense set of translates \(g\) of the full norm-one group. These closed constraints force the represented classes to be distinct, by continuity, cyclicity and cuspidal multiplicity one. Conversely distinct classes satisfy them. In particular we can compute an upper bound \(N_r\) for the number of rank \(r\) classes by running the emptiness searches for all tuple lengths \(k\) in parallel. A successful search gives the bound \(k-1\). We need no exact count.

If a nonempty search has a unique image under a computable map to a metric space, we can compute the image by searching for a ball of any requested diameter containing the image. Here and below we use spaces with effective dense sets, for example countable products of bounded coordinates with geometric tails. Applied to a tuple this works in the quotient by permutations. To obtain individual names, match successive lists at a summable sequence of errors. The resulting names need not decide whether two real parameters coincide.

For a vector in an identified copy, we use the finite new line and a specified multiplicity-one compact line at infinity when these can be computed. More generally it suffices to compute the dimension of a nonzero finite type space in that copy and evaluation coordinates separating it. Indeed one may select a basis of evaluations by searching for a nonvanishing minor on normalized vectors, provided one can certify that the evaluations have trivial common kernel on the unit sphere. The latter is an upper compact test. Normalize a vector by prescribing the direction of its evaluation column and fixing its sup norm. This produces a singleton. We use this form of (A) on the full chosen type space whenever actual generating vectors are requested. In \S\ref{w45:substitute} we specify the additional spectral operations that let us dispense with (B) for arithmetic reconstruction under further all-place hypotheses.

We denote by (C) the positive enumeration of centered cusps with computable bounded generators. Each class must eventually occur and repetitions are allowed. In \S\ref{w45:upperproof} we prove \hyperlink{w45census}{(C)} using the full spectral decomposition and the residual classification of Chapter~36. We distinguish (C) from the list of witnesses in \S\ref{w45:factors}. Neither the factor criterion there nor the direct count of regular classes in \S\ref{w45:regular-count} requires (C). Neither an a priori list of the geometric classes nor a test for their occurrence is part of (C).

\section{First traces at a fixed set of primes}\label{w45:panel}

The analytic input is related to the automorphic Selberg orthogonality theorem of Jiang
\cite{w45:JiangHypothesisH}, Theorem~8.6, which gives asymptotics over all prime ideals of a general number field for unitary cuspidal representations, including the nontrivial imaginary-twist case.
Applied to the first twist and the contragredient of the second, his result gives a diagonal \(\log\log x+O(1)\) and bounded off-diagonal prime sums with weight \(q_v^{-1}\).
Partial summation gives the corresponding all-place Abel limits with weight \(q_v^{-1-h}\) and normalization \(\log(1/h)\).
The restriction to residue degree one in Lemma~\ref{w45:abel} does not follow merely by dropping the higher-degree places; their contribution must be controlled. The argument below supplies this control, as well as that of the higher Euler powers, by averaging finite-order twists.
Theorem~\ref{w45:stability} uses the restricted orthogonality as an input: the finite set of observations, its computable stability margin and the exponential-polynomial reconstruction are further constructions of this chapter under (A) and (B), not an assertion of a new general Selberg orthogonality theorem.

\begin{lemma}\label{w45:abel}
Let \(c_i\) be centered cusps and \(t_i\) real numbers, with all pairs \((c_i,t_i)\) distinct. Put \(A_i(v)=a_{c_i}(v)q_v^{-it_i}\). After any finite omissions containing the bad places,
\[
 \lim_{h\downarrow0}\frac{1}{\log(1/h)}
 \sum_{\substack{v\notin S\\ f_v=1}}
       \frac{A_i(v)\overline{A_j(v)}}{q_v^{1+h}}
 =\begin{cases}1&i=j,\\0&i\ne j.\end{cases}
\]
\end{lemma}

\begin{proof}
First sum over all places outside \(S\) and all positive powers \(k\), with the corresponding power traces and denominator \(kq_v^{k(1+h)}\). This is the Euler logarithm of the incomplete Rankin--Selberg product with the contragredient of the second twist. We use the pole, nonvanishing at \(\Re s=1\) away from poles and local bounds of Rankin--Selberg theory, as in \cite{w45:Brumley}. Centering makes the twists equivalent exactly on the diagonal. The diagonal logarithm is \(\log(1/h)+O(1)\), and each other logarithm is bounded. Indeed a continuous Euler logarithm differs from a local logarithm at the nonzero regular value by a fixed integral multiple of \(2\pi i\). The diagonal logarithms converge absolutely for \(h>0\), and Cauchy--Schwarz gives the mixed assertion.

Write \(W_{v,k}\) for one nonnegative diagonal summand. By the Satake bound \(q_v^{1/2-\eta}\), with a common \(\eta>0\), the terms \(k\ge J\) contribute \(O(1)\) when \(2\eta J>1\). Among the remaining terms discarded in the lemma, the integer \(q_v^k\) is a perfect \(e\)-th power for some \(2\le e\le\max(J,b_F)\).

Fix \(e\). Choose \(M\) rational Dirichlet characters \(\chi_l\) of order \(e\) at distinct fresh primes congruent to \(1\bmod 2e\), unramified in \(F\), and pull them back by the norm. Omit the places over these primes temporarily. The twists are pairwise distinct, since at each new prime the residue field norm is onto and exactly one character is ramified. Expanding a square and applying the preceding logarithm calculation gives
\[
 \sum_{v,k} W_{v,k}
 \left|M^{-1}\sum_{l=1}^M\chi_l(q_v^k)\right|^2
       = M^{-1}\log(1/h)+O_M(1).
\]
The square equals one on perfect \(e\)-th powers. Restoring finitely many omitted places costs \(O_M(1)\). Sum over \(e\), divide by \(\log(1/h)\), take the upper limit and then let \(M\) tend to infinity. The discarded diagonal terms have zero limiting mass. Cauchy--Schwarz now removes the mixed terms as well.
\end{proof}

\begin{theorem}\label{w45:stability}
Fix \(m\ge1\) and the preceding bounds. Under (A) and (B) one can compute a finite set \(T\) of degree-one places above distinct rational primes, avoiding any further finite set, and a rational number \(\delta>0\) with the following property. For at most \(2n\) distinct centered classes in the windows take functions
\[
 f_c(x)=\sum_z P_{c,z}(x)e^{zx},\qquad
 \sum_{P_{c,z}\ne0}(1+\deg P_{c,z})\le m
\]
with exponents in the rectangle. Then
\begin{equation}\label{w45:jets}
 \max_{v\in T}\left|\sum_c a_c(v) f_c(\log q_v)\right|
   \ \ge\ \delta\max_{\substack{c\\0\le j<m}} |f_c^{(j)}(0)|.
\end{equation}
\end{theorem}

\begin{proof}
Suppose that the expression on the left vanishes at every admissible place and that some polynomial is nonzero. Choose the greatest real part \(\alpha\) of a surviving exponent and the greatest degree \(d\) at that real part. Divide the relation by \(q_v^\alpha(\log q_v)^d\). The leading terms have strictly positive limiting mean square by Lemma~\ref{w45:abel}. Each other term has zero limiting mean square, since its multiplier tends to zero and the corresponding diagonal means are bounded. This contradiction persists after every finite omission.

For each \(c\) record \(m\) exponents \(z_l\), padding the list as necessary, and \(m\) initial derivatives. Use the equation
\[
                   \prod_{l=1}^m(\partial_x-z_l)f_c=0.
\]
The solution is a matrix exponential applied to the initial data. It depends analytically on the real and imaginary coordinates, even at coinciding exponents, and gives exactly the functions under consideration. Normalize the largest initial derivative in modulus to one. For each tuple of classes this gives a compact parameter set in a finite dimensional real space.

We explain why one may use distinct underlying rational primes. Work first with the finitely many actual tuples of classes. In a connected real analytic chart meeting a normalized set, take one permitted point and choose a place detecting it over a rational prime still unused. On the chart the squared modulus of this evaluation is real analytic and is not identically zero. Its zero set is covered by countably many analytic charts of strictly lower dimension. In fact at each zero a derivative of some order vanishes with nonzero gradient, by taking one derivative less than the first nonzero order. Use the implicit function theorem and second countability. At dimension zero the selected evaluation leaves no point.

Start with ambient charts for all tuples and process the resulting countable sets of children by dovetailing, so that every chart is reached after finitely many selections. Discard charts missing the permitted set. A point missed by all evaluations would belong to a descending chain past dimension zero. Thus the selected evaluations cover the normalized sets by their nonvanishing loci. Compactness gives a finite subcover and a positive common margin.

This argument establishes existence only. For the algorithm, enumerate all finite sets with the required prime restriction and all positive rational margins. Certify the strict inequality on the normalized compact searches of (A), with translated orthogonality for distinct classes. The preceding existence proof guarantees success. Homogeneity gives \eqref{w45:jets}.
\end{proof}

\begin{corollary}\label{w45:inverse}
The first traces at one computable set of places determine the centered constituents and the exponent multisets of every list in the window, at every requested accuracy. At sufficiently small error \(E\) in those traces the counts agree and the exponents can be matched with error \(O(E^{1/n})\), with a computable constant.
\end{corollary}

\begin{proof}
Take \(m=2n\) and for each class subtract the two exponential sums with multiplicities. The derivatives at zero give the difference of the counts and of the power sums through degree \(n\). Hence if \(E<\delta\), the counts agree by integrality. For a count \(d>0\), Newton's identities bound differences of coefficients of the monic exponent polynomials by \(CE/\delta\), where \(C\) is computed from polynomial derivative bounds on the box. At \(E=0\) this proves equality.

Let \(B\ge1\) bound all root moduli and put
\[
          \rho=\bigl(2d(B+1)^d CE/\delta\bigr)^{1/d}.
\]
For \(0<\rho<1\) surround the first roots by disks of a common generic radius \(r\) between \(\rho\) and one. On the boundary of their union the first polynomial has modulus at least \(r^d\), exceeding the difference of the two polynomials. By Rouch\'e's theorem each connected component has equal root counts, with multiplicity. Its diameter is at most \(2dr\). Let \(r\) decrease to \(\rho\), using the finiteness of the possible matchings.

Finally impose the observed traces on the compact searches and project to the unordered list of centered good systems and exponents. This image is a singleton by the proved inequality. The search in \S\ref{w45:inputs} computes it. The observations here are complex numbers available to increasing precision. The places stay fixed.
\end{proof}

The argument also permits \(B_1\) arbitrary corrupted coordinates. Choose \(2B_1+1\) disjoint sets by repeated finite omission. Two lists agreeing with the observations outside at most \(B_1\) exceptions each have a common clean set. Take the finite union of searches over the choices of exceptional coordinates.

\section{One quadratic twist and finitely many magnitudes}\label{w45:magnitudes}

\begin{theorem}\label{w45:samples}
Under (A) and (B), for unitary lists of total rank \(n\) in the given bounds, one can compute a quadratic character \(\chi\) of \(F\) and at most \(2n+1\) rational numbers \(u_l\in[0,1]\) such that the numbers
\[
             \left|L_{\rm fin}(5/2+iu_l,Y\otimes\chi)\right|
\]
determine the list \(Y\) effectively. The same choice works throughout the bounded family. Here \(L_{\rm fin}\) includes the finite factors at the bad places.
\end{theorem}

\begin{proof}
Choose \(T\) as in Theorem~\ref{w45:stability} with \(m=2n\) and purely imaginary exponents. Exclude \(2\), all rational primes below \(S\) and all primes ramifying in \(F\). For \(v\in T\) over \(p\), prescribe a local square at \(v\) and odd valuation at every other place above \(p\). By weak approximation these conditions hold for a single element of \(F^\times\). Impose odd valuation also at one fresh odd place to ensure a nontrivial quadratic extension. These open conditions can be met by search. Its character \(\chi\) is trivial at \(v\) and ramified at all the other places above \(p\). Twisting the unramified local data there removes their Euler factors.

For a centered class \(c\) write
\[
 \log L_{\rm fin}(5/2+iu,c\otimes\chi)
   =\sum_{k\ge2} b_c(k)k^{-5/2} e^{-iu\log k}.
\]
In particular \(b_c(p)=a_c(v)\) at the chosen places. This expansion converges effectively and absolutely on \(|\Im u|\le1/4\), by the local bound \(q_v^{1/2}\) for the roots and the bound \(b_F\) on the number of places over a prime. At \(k=q_v^j\) each place contributes at most \(n k^{1/2}/j\) to the coefficient. Let \(g_c(u)\) be the squared magnitude on the real line. Exponentiating the series plus its reflected conjugate gives a holomorphic extension of \(g_c\) to a strip.

For each centered class with count \(d_c>0\), encode the times by a monic real polynomial \(P_c\) with these roots. Put
\[
       G(P,u)=\prod_c\prod_{P_c(t)=0}g_c(u+t),
\]
counting each root with its multiplicity. Equality of these functions on the unit interval implies equality everywhere on the real line by analyticity. Take their real logarithms. Averaging against \(e^{iu\log p}\) on \([0,R]\) as \(R\to\infty\) extracts the complex coefficient at \(p\), by absolute convergence. After multiplication by \(p^{5/2}\) this is the original first trace of \(Y\) at \(v\). Corollary~\ref{w45:inverse} proves injectivity.

We need a uniform estimate also when two lists approach one another. Write \(B_c\) for the companion matrix of \(P_c\). The product for \(c\) equals \(\det g_c(uI+B_c)\) by triangularization. On a rectangular contour around the time interval, with horizontal edges at imaginary parts \(\pm1/4\) and vertical edges at distance at least one from the interval, \(|P_c|\ge4^{-d_c}\). The Cauchy integral for the matrix function consequently gives an effective analytic extension to an open neighborhood in coefficient space, even at multiple roots. Indeed a sufficiently small computable coefficient perturbation retains the resolvent bound up to a factor of two in the denominator and keeps all roots inside.

Suppose that a real coefficient direction \(J\) of norm one gives \(D_JG(P,u)=0\) throughout the interval. Analytic continuation and division by \(G\) on the real line give the vanishing of the logarithmic derivative. The same Fourier average shows that
\[
 \sum_c a_c(v)f_c(\log q_v)=0,\qquad
 f_c(x)=D_{J_c}\operatorname{tr}\exp(-ixB_c).
\]
Indeed the differentiated series is absolutely convergent by the contour bound \(O(k^{1/4})\) for the derivative of the exponential at \(x=\log k\). The derivative matrix is the upper right block of the exponential of \(-ix\) times
\[
             \begin{pmatrix}B_c&D_{J_c}B_c\\0&B_c\end{pmatrix}.
\]
Thus \(f_c\) has order at most \(2d_c\) in Theorem~\ref{w45:stability}. All its initial derivatives through degree \(d_c\) vanish. These include the directional derivatives of the power sums, up to nonzero factors. Differentiating Newton's identities gives \(J_c=0\) for all \(c\), a contradiction.

For different count patterns use \(G(P,u)-G(P',u)\) as a test. For equal counts use
\[
  \begin{cases}
   \bigl(G(P+sJ,u)-G(P,u)\bigr)/s,&s>0,\\
   D_JG(P,u),&s=0,
  \end{cases}
\]
where \(\|J\|=1\), \(0\le s\le L\), and both endpoints are permitted. Here \(L\) bounds the diameter of the coefficient set. This is effectively continuous and real analytic near the permitted parameters. Near zero use the integral of the derivative along the segment, which lies in the preceding open neighborhood. No decision of equality to zero is required.

Every test is nonzero somewhere in \((0,1)\). For different patterns the two coefficient arrays have total dimension at most \(2n\). For equal patterns with \(d=\sum_c d_c>0\), the ambient dimension is \(d+(d-1)+1=2d\). For each actual tuple of centered labels take countably many connected analytic charts in these ambient spaces. In each chart meeting the permitted set fix one such point. Avoid the countable union of the discrete zero sets of its tests in the ordinate variable. A common ordinate then gives a function nonzero somewhere on each chart. Cover the remaining zeros by charts of one lower dimension, as in Theorem~\ref{w45:stability}, and repeat. After at most \(2n+1\) ordinates no point remains.

Compactness gives a positive common lower bound for the maximum absolute test value. Small perturbations preserve positivity, so rational ordinates suffice. Now search over rational choices and rational lower bounds by (A) and (B). The bounds separate unequal counts and control the coefficient error linearly within each count pattern. Singleton projection gives the inverse, with the root estimate of Corollary~\ref{w45:inverse}.
\end{proof}

This result uses the supplied bounds twice, first to choose \(\chi\) and then to choose the ordinates. It does not assert that finitely many bits determine an arbitrary real twist. In the next two sections the arithmetic hypotheses change precisely this aspect of the problem.

\section{A finite arithmetic code}\label{w45:finite}

Fix a coefficient prime \(\ell\), include all places above \(\ell\) in \(S\), and fix coherent effective embeddings of the algebraic numbers into the complex and local algebraic closures. Extend the comparison abstractly to a field isomorphism \(\iota:\overline{\mathbf Q}_\ell\to\mathbf C\). The algorithms only use its effect on algebraic numbers. A geometric representation is continuous, defined over a finite extension of \(\mathbf Q_\ell\), unramified outside finitely many places and de Rham above \(\ell\). We consider semisimple classes over \(\overline{\mathbf Q}_\ell\). Prescribe rank \(n\), ramification confined to \(S\), upper bounds for the Artin--Deligne conductor exponents at \(S\), and an interval \([a,b]\) of integral Hodge--Tate labels. We call these data the arithmetic bounds.

\subsection{Arithmetic hypotheses}
The arithmetic conclusions in this and the following sections are conditional on the following assertions of Parts V and VIII of \emph{The arithmetic tensor curve} \cite{w45:ATCV,w45:ATCVIII}. We use them on the same marked arithmetic, for all fields and comparisons in question. We do not derive them from the preceding local comparisons.

\begin{enumerate}
\item[(W)] The arithmetic weight \(w\) of a simple constituent is integral
and equals twice the mean of its Hodge--Tate labels, counted
with multiplicity over all embeddings of \(F\). At a good place the arithmetic Frobenius roots \(\lambda\) are algebraic with \(|\sigma\lambda|=q_v^{w/2}\) at every complex embedding. Both \(q_v^{-a}\lambda\) and \(q_v^b/\lambda\) are algebraic integers.
\item[(R)] Algebraic cuspidal reciprocity gives a bijection of geometric simples with \(L\)-algebraic cusps, compatible with all local parameters, including the Weil--Deligne data above \(\ell\), and with field and tensor operations. At infinity the characters on \(\mathbf C^\times\) are \(z^h\bar z^{w-h}\), with the prescribed Hodge--Tate labels \(h\). The list depends only on restriction to the largest totally real or CM subfield, and conjugation interchanges \(h\) and \(w-h\).
\end{enumerate}

Our sign convention is fixed by the cyclotomic character. It has label \(1\), weight \(2\), arithmetic Frobenius value \(q_v\) and uncentered Satake value \(q_v^{-1}\). In general \(\Sigma=c|\det|^{w/2}\) corresponds to a simple of weight \(w\). Its Satake roots are \(\lambda^{-1}\), and those of \(c\) are \(q_v^{w/2}/\lambda\).

\begin{theorem}\label{w45:code}
Assume (A), (B), (W) and (R). From the arithmetic bounds one can compute a finite set \(T_0\) of degree-one places outside \(S\) and finite precisions at those places. The first arithmetic Frobenius traces of a genuine input to those precisions, either complex or \(\ell\)-adic, determine the following data effectively.
\begin{enumerate}
\item All good polynomials as exact algebraic polynomials and the field generated by their coefficients.
\item The simple constituents with multiplicities and weights, the associated cuspidal list and the local parameter classes at every place.
\item Continuous matrix representatives of the semisimple class, up to basis, by compatible approximations on finite Galois quotients.
\end{enumerate}
One may exclude any further finite set when choosing \(T_0\). Conversely, from the centered generating vectors of an \(L\)-algebraic list and its weights, one computes the code and hence these same data.
\end{theorem}

We give the proof in stages. The first stage gives a bound needed before even one coordinate is read.

\begin{lemma}\label{w45:degree}
A computable number \(D\) bounds the degree of the compositum of the good coefficient fields of all simple constituents of a single input.
\end{lemma}

\begin{proof}
By (W), \(2a\le w\le2b\). At each weight the possible infinity parameters after centering form a finite list, including the sign choices at real places. The conductor bounds apply to each term separately by additivity. Choose covering windows by (B) and use (A) to bound the number of centered classes of each rank \(r\) by \(N_r\).

For a fixed simple replace \(\iota\) by \(\sigma\iota\), with \(\sigma\in\operatorname{Aut}(\mathbf C/\mathbf Q)\). By (R) the uncentered good polynomials are conjugated. The Hodge lists are permuted among embeddings, and the conductor is unchanged since inertia kernels, invariant dimensions and monodromy ranks are preserved. Center only after conjugating. There is no need for \(\sigma\) to fix a chosen square root of \(q_v\).

At fixed weight there are consequently at most \(N_r\) conjugate tables for this simple. Each finite subtable generates a field of degree at most \(N_r\) by the orbit count. Increasing finite subtables give the same bound for the whole field. Thus we may take
\[
                      D=\max(1,N_1,\ldots,N_n)^n .
\]
This allows different fields for different summands.
\end{proof}

\subsection{Exact recovery of a good coefficient}
Let \(x_j(v)\) be the \(j\)-th elementary symmetric polynomial in the arithmetic roots. By (W),
\[
 y=q_v^{-aj}x_j(v)\ \text{is integral},\qquad
 |\sigma y|\le R_j=\binom nj q_v^{(b-a)j}.
\]
This holds across different weights. Enumerate all monic integer polynomials of degrees \(m\le D\) whose coefficient at degree \(m-i\) has modulus at most \(\binom mi R_j^i\). Their roots include \(y\). Merge equal roots and use disjoint balls around the remaining algebraic numbers. This computes a sufficient precision in either embedding, with the scaling restored. In particular at \(j=1\) the permitted trace alphabet is finite. This is where finite precision replaces the continuous names in Corollary~\ref{w45:inverse}.
More explicitly, let \(X_{v,j}\) be the finite alphabet of distinct candidates for \(x_j(v)\), after restoring the factor \(q_v^{aj}\).
In the complex embedding it suffices to prescribe an error strictly smaller than one third of the least distance between distinct members (a positive rational lower bound for this threshold is computable from the algebraic numbers).
In the local embedding it suffices to prescribe an integer precision \(m\) with
\[
 m>\max_{x\ne x'\in X_{v,j}}v_\varpi(x-x'),
\]
where the valuation is normalized by \(v_\varpi(\varpi)=1\).
For candidates outside \(E\) the valuation is extended to the algebraic closure; equivalently the alphabet may be restricted to \(E\).
A singleton alphabet needs no separation test. The genuine-input promise then selects a unique candidate. For the trace code we use \(j=1\) at the places in \(T_0\).

\subsection{A field of definition}
Let \(E\) be the compositum in \(\overline{\mathbf Q}_\ell\) of all extensions of \(\mathbf Q_\ell\) of degree at most \(Dn!\), including all conjugates. We use effective finite enumeration of local extensions of bounded degree. Each simple of rank \(r\) has a model over \(E\). Indeed the completion of its good coefficient field contains all traces by continuity and Chebotarev density \cite{w27:origTschebotareff1926}. Over that field take the span of the image. By Burnside's theorem choose \(r^2\) group matrices forming a basis after scalar extension. The trace form is invertible in this basis. Pairing an arbitrary group matrix with the basis gives coordinates in the trace field, as do the triple traces for products. The span is therefore a central simple algebra of dimension \(r^2\).

A generic linear combination of the basis over the infinite ground field has distinct eigenvalues, since this holds on a nonempty Zariski open set after extension. Its characteristic polynomial is defined over the field by Newton's identities. A splitting field of relative degree at most \(r!\) provides a rank-one idempotent by interpolation. The corresponding left ideal gives the desired model. Continuity follows from the trace coordinates. Compactness of the image gives a stable lattice. Taking direct sums puts the whole input over \(E\). Write \(\mathcal O\) for its integer ring, \(\varpi\) for a uniformizer and \(k_E\) for its residue field.

\subsection{A finite comparison}

The comparison step here is Faltings' finite Frobenius argument, from the proof of Satz~5 in \cite{w45:Faltings1983}, pp.~362--363; compare also Alp\"oge \cite{w45:AlpogeEffectiveMordellI}, Lemma~3.1, which treats general integral representations and finite coefficient rings.
The bounded compositum, Frobenius representatives of its conjugacy classes, the rank bound for the paired-image algebra, and reduction of that algebra followed by Nakayama's lemma are the established argument. We give its proof in the present notation to specify the dependence on the common local coefficient field and the degree-one choice of places. In particular, the bound \(|k_E|^{2n^2}\) is the usual paired-matrix bound, not a new comparison theorem.
For \(M\ge1\) let \(L_M\) be the compositum of all Galois extensions of \(F\) of degree at most \(M\) unramified outside \(S\). The local different bound \cite{w22:Serre1979} gives an effective discriminant bound, so effective Hermite--Minkowski enumeration computes \(L_M\). Take
\[
                            M=|k_E|^{2n^2}.
\]
For each conjugacy class of \(\operatorname{Gal}(L_M/F)\) choose a degree-one place with arithmetic Frobenius in that class. The search terminates by Chebotarev, since places of higher degree contribute \(O_F(\sqrt x)\) up to norm \(x\). Require the places to avoid all prescribed exceptions. These choices give \(T_0\).

Consider any two integral \(E\)-representations of the same rank at most \(n\), unramified off \(S\). Let \(R\) be the \(\mathcal O\)-span of their paired group matrices. It is an algebra, free of rank at most \(2n^2\) as an \(\mathcal O\)-module. The image in \((R/\varpi R)^\times\) is a continuous quotient of size at most \(M\), since the lattice topology on \(R\) is the subspace topology. If the trace difference on \(R\) is nonzero, divide it by the greatest common power of \(\varpi\) in its values. Its reduction is a nonzero functional, detected by some spanning group element and invariant under simultaneous conjugacy. One of our places detects it. Here reduction is in \(R/\varpi R\), which need not embed in the ambient matrix algebra modulo \(\varpi\). Equality on \(T_0\) thus forces equality of characters and of semisimplifications in characteristic zero. The congruence version follows from the same spanning argument: the conjugates of the selected Frobenius images generate \(R/\varpi R\), hence span \(R\) by Nakayama's lemma. Consequently a trace difference divisible by \(\varpi^m\) on those representatives is divisible by \(\varpi^m\) on every group element. This is also the finite-precision comparison in Alp\"oge's formulation cited above.

In fact the first traces on \(T_0\) generate the good coefficient field of the sum. An automorphism fixing those traces extends to \(\mathbf C\). Change the comparison by this automorphism and carry the resulting automorphic list back using the original comparison. The bounds persist by (R). The finite comparison identifies the two semisimple representations, so every good coefficient is fixed. The same argument applies separately to each simple. The field of the sum need not contain the individual fields.

\section{From a code to matrices}\label{w45:matrices}

The distinction between the imported comparison and the reconstruction in Theorem~\ref{w45:code} is as follows. The finite set detects equality by Faltings' argument. Under (A), (B), (W) and (R), the additional steps of this chapter are the uniform bound \(D\) for the compositum of the good coefficient fields, the common local field of definition obtained from the degree bound \(Dn!\), and the explicit finite alphabets and precision thresholds in \S4.2. They use the arithmetic and spectral hypotheses and standard field, height and representation-theoretic arguments; they are not consequences of finite comparison alone. The construction below then uses equality on the entire Galois group to recover exact good polynomials from a finite code, separate the weighted simple constituents, and produce compatible matrix approximations by finite-quotient searches. These reconstruction steps are the additional content of the chapter, conditional on the stated hypotheses; finite comparison supplies separation, not a choice of matrix representatives.

\begin{proof}[Completion of the proof of Theorem~\ref{w45:code}]
We have established finite separation. We must still produce the actual objects from the observations. Decode the traces on \(T_0\) exactly by the preceding height bound. At depth \(m\) list all homomorphisms
\[
       \operatorname{Gal}(L_{M_m}/F)\longrightarrow
       \mathrm{GL}_n(\mathcal O/\varpi^m),\qquad
       M_m=|\mathrm{GL}_n(\mathcal O/\varpi^m)|.
\]
Require the given trace residues and consistency under reduction, comparing through common finite quotients. This gives a computable finitely branching tree. The model over \(E\) gives a path, and every path has the prescribed semisimplification by the finite comparison. The other paths need not themselves be semisimple or geometric.

At a new good place and precision \(h\), advance to a depth \(m\ge h\) at which all nodes give the same characteristic polynomial modulo \(\varpi^h\). If two residues persisted arbitrarily far, finite branching would give two paths with those residues, a contradiction. We use only the uniqueness of the polynomial on the paths. A choice of an infinite path has not entered the procedure. The height bound recovers exact coefficients.

Factor these polynomials over the algebraic numbers. Now separate the roots by their exact moduli \(q_v^{w/2}\), and at each weight form the centered systems with roots \(q_v^{w/2}/\lambda\). A single mixed trace could not have been sorted in this way. Use Corollary~\ref{w45:inverse} for the centered systems at each weight and (B) for all local classes. With the type-space hypothesis in \S\ref{w45:inputs} we obtain generating vectors as well. Undoing the centering gives the individual arithmetic polynomials, recovered exactly by the same height argument. The finite comparison applied to terms of like rank computes the equality partition and the multiplicities.

For a single identified simple of rank \(r\), run the tree again at that rank. Every path is absolutely irreducible. Any two paths are conjugate over \(E\), since the linear system for an intertwiner descends to \(E\) and every nonzero intertwiner is invertible. We show how to find an inhabited cylinder, meaning the set of paths with specified reduction through some finite depth.

For a proposed cylinder \(U\), enumerate conjugations by a countable dense subgroup of \(\mathrm{GL}_r(E)\). Search for a finite cover of the full path space by the inverse images of \(U\), requiring the conjugated matrices to be integral. For fixed conjugation the condition depends on finitely many digits, uniformly for all group elements, by the valuations of the matrix and its inverse. The resulting finite quotient tests can be compared on a common quotient. A cover is therefore detectable by finite-level search. If \(U\) contains a path, conjugacy and openness give a cover, finite by compactness. Conversely a cover of the nonempty path space gives an integral conjugate in \(U\), since the trace and ramification conditions persist. Search among the finitely many children for an inhabited one and iterate. This computes compatible matrix approximations uniformly on the Galois group. Take the direct sum with the computed multiplicities.

Conversely, (B) applied to the given centered vectors and the supplied weights gives the good coordinates needed for the trace code. If the bounds were not supplied, search for a nonzero average over a principal level by evaluating at dense points. Such an average exists by continuity. Its support confines the possible bad places. Local recovery gives the conductor exponents and the integral infinity labels are recovered by rounding on the stated domain. This completes both directions.
\end{proof}

For a different coefficient prime enlarge \(S\) to include the places above it. The exact good polynomials outside this enlarged set, with the new embedding, give the same construction under (R). For nonsplit inputs the traces retain only the semisimplification. Nothing in the procedure reconstructs extension classes.

\begin{corollary}\label{w45:one}
Under the hypotheses of Theorem~\ref{w45:code}, one quadratic twist and one magnitude of the finite standard \(L\)-function, at a computable point and finite precision depending on the arithmetic bounds, suffice for the automorphic lists in that theorem.
\end{corollary}

\begin{proof}
Choose a rational \(\sigma\) with \(\sigma+w/2\ge5/2\) for every allowed weight. Use Theorem~\ref{w45:stability} with exponents \(-w/2\), and choose \(\chi\) as in Theorem~\ref{w45:samples}. The same logarithmic coefficient extraction on \(\sigma+iu\) recovers the first traces with factors \(q_v^{-w/2}\), as required for uncentered Satake roots. Hence two distinct lists have distinct real analytic squared magnitudes. There are only finitely many actual lists. Avoiding finitely many discrete zero sets gives a rational ordinate \(u\in(0,1)\) separating them.

For effectiveness, search over the finite arithmetic trace alphabets on \(T_0\). For each candidate impose on the compact vector searches the corresponding traces, the exact allowed infinity patterns and all the conductor bounds, including the sums of exponents at each place of \(S\). These are closed tests by (B). By (R) each surviving list gives a genuine geometric input. For each pair of different codes certify a strict common positive lower bound for the difference in magnitude in absolute value, over all pairs of witnesses. Empty searches impose no restriction. A rational ordinate and margin will therefore be certified. With measurement error less than one quarter of the margin, retain candidates compatible with the closed error interval and discard empty searches until only one code remains.
\end{proof}

\clearpage
\section{A period criterion for regular algebraicity}\label{w45:periods}\label{route:45:6}

The finite code leaves a question of existence. Given an arbitrary string in the finite alphabet, does it come from the specified class? The compact search in Corollary~\ref{w45:one} detects failure. To detect success we first give an analytic criterion independent of (W) and (R).

Let \(c\) be a centered cusp of rank \(r\) and fix an integer \(w\). Put
\[
       \Sigma=c|\det|^{w/2},\qquad
       \Pi_C=\Sigma|\det|^{(r-1)/2}.
\]
We call \(\Sigma\) regular \(L\)-algebraic when at every embedding its exponents are \(h,w-h\) with \(h\) integral and the \(h\)'s pairwise distinct. The distinctness condition applies separately at each embedding.

\begin{theorem}\label{w45:periodtest}
Assume (A) and (B) with effective compact averaging, compact type decomposition and integration of bounded products on the finite-volume quotient as in \S\ref{w45:inputs}. Given a bounded generating vector of \(c\) with a computable sup bound and the integer \(w\), regular \(L\)-algebraicity of \(\Sigma\) is decidable.
\end{theorem}

\begin{proof}
Strict separation of the infinity parameters from the regular integral possibilities proves failure. The possibilities are finite once we have coarse bounds on the parameters, with the allowed signs included. For success we use the cohomological criterion for split general linear groups \cite[Theorem~6.3 and its proof]{w45:GR}. The shift to \(\Pi_C\) accounts for the half-sum normalization.

Let \(G=\mathrm{GL}_r\), let \(K\) be the product of \(\mathrm{SO}(r)\) at the real places and \(\mathrm U(r)\) at the complex places, and let \(A_\infty\) be the common positive real center. Write
\[
 \mathfrak p=\operatorname{Lie}(G_\infty/A_\infty)/\mathfrak k,
 \qquad d=\dim_{\mathbf R}\mathfrak p .
\]
Enumerate irreducible algebraic coefficient spaces \(W\) for the restriction of scalars, by highest weights. Require \(W\otimes\Pi_C\) to be trivial on \(A_\infty\), an exact exponent test. The remaining noncompact central directions act by scalars on the coefficient module. A nonzero scalar contracts the relative complex by insertion of the corresponding central vector divided by that scalar. If all vanish, these directions contribute an exterior algebra with zero differential. Thus removing only the common positive center gives precisely the same nonvanishing test as removing all positive local centers with their action checked. Purity for regular algebraic cusps and the prescribed centering fix the weight.

Take a finite level \(J\) with nonzero invariants and shrink it at an auxiliary good odd place to a torsion-free principal subgroup in the logarithm domain. Stabilizers are finite and hence now trivial. Use the full dimensions at the smaller level. On
\[
          Y=G(F)\backslash G(\mathbb A_F)/(JA_\infty K)
\]
form the finite complexes
\begin{align*}
 C^j&=(c_f^J\otimes c_{\infty,K}\otimes W
              \otimes\textstyle\bigwedge^j\mathfrak p_{\mathbf C}^*)^K,\\
 D^j&=((c^\vee)_f^J\otimes(c^\vee)_{\infty,K}\otimes W^\vee
              \otimes\textstyle\bigwedge^j\mathfrak p_{\mathbf C}^*)^K .
\end{align*}
Here the subscript \(K\) denotes the \(K\)-finite vectors. Realize the cochains as forms in flat coordinates, using the archimedean lift
\[
    \widetilde g_\infty=|\det g|_{\mathbb A_F}^{-1/(r b_F)}g_\infty
\]
with fixed finite representative. Use \(W(\widetilde g_\infty)\) and the invariant differentials modulo \(\mathfrak k\), and the dual coefficient for \(D\). On this norm-one slice the global norm twist disappears. A stabilizing rational matrix has finite unit determinant at every finite place, hence product norm one at infinity. The transition matrices are algebraic. The use of \(\mathrm{SO}(r)\) retains the real sign components.

Integration of the contracted wedge product pairs \(C^j\) and \(D^{d-j}\) perfectly. Indeed the contragredient is realized by the conjugate cusp, the Petersson form is positive, and coefficient contraction and top exterior product are perfect. The connected group \(K\) preserves orientation, and averaging restricts the pairing perfectly to its invariants. Stokes' theorem makes the differentials transposes up to sign, so the pairing on cohomology is perfect too.

We recall why ordinary compact cycles detect these classes. In the Borel--Serre compactification \cite{w45:BS}, a cusp cochain extends smoothly by zero. In a lifted corner chart the unipotent and normalized Levi coordinates lie in compact pieces. The remaining coordinates are inverse simple-root ratios. Matrix entries, their inverses, algebraic coefficients and each fixed order of differentiation cost at most a power of the product of the reciprocal boundary coordinates. Rapid decrease of cusp vectors and their invariant derivatives dominates all these powers. The flat bundle extends by the same local system. A class exact on the interior is exact on the compactification, since the inclusion is a homotopy equivalence. Its integral pairing with every closed dual cochain is zero by Stokes, with no boundary contribution. Perfectness proves injectivity into ordinary cohomology for both complexes. By de Rham duality with local coefficients, periods over cycles consequently span the dual of each cohomology space.

Take bases \(c_i\) of \(C^j\) and \(d_l\) of \(D^{d-j}\). For a pair of cycles \(Z,T\) with the respective dual flat coefficients form
\[
 M_{il}=\int_Y c_i\wedge d_l,\qquad
 p_i=\int_Z c_i,\qquad q_l=\int_T d_l .
\]
The desired positive test is
\begin{equation}\label{w45:pair}
                       q^{\mathsf t}M^{-1}p\ne0 .
\end{equation}
This is bilinear. Since \(p\) kills boundaries, \(M^{-1}p\) represents a closed cochain of \(D\). Since \(q\) kills boundaries, a nonzero value proves nonzero cohomology. Conversely, if the cohomology is nonzero, choose \(p\) nonzero on some closed class and then \(q\) detecting the corresponding nonzero dual class. Individual basis cochains need not be closed.

We describe the searches in \eqref{w45:pair}. The finite dimensions follow from (B) and compact branching, using all fixed vectors at the auxiliary place. Translates of the generating vector projected to \(J\), tensored with the finite factors and averaged over \(K\), span by cyclicity. Search for bases by strict nonvanishing of evaluation minors on dense sets. The projected functions have computable sup bounds. In \(M\) the growing flat coefficient factors cancel by contraction, so bounded-product integration suffices. Invertibility in positive dimension permits inversion by strict determinant search.

To enumerate cycles, take finite adelic representatives from a dense set and each real orientation component. The stabilizer of a component is enumerable by testing rational matrices for finite coset conditions and real signs. The symmetric cover is a product of positive definite cones with total determinant norm fixed. It is contractible. Enumerate finite bar chains of the stabilizer with flat coefficients. On each finite support the boundary equations are algebraic. Bases of their kernels over the algebraic numbers span the complex kernels after extension of scalars.

Realize a homogeneous tuple by the straight simplex of its translates of a base point in the cones, followed by simultaneous determinant normalization. Congruence is linear on the cones and preserves the total norm for the stabilizer, so the construction is equivariant and respects faces. Freeness and contractibility identify these chains with the usual group homology computation. On a negative real component put a fixed orthogonal reflection on the right of the positive square root. Integration on each simplex is now effective on compact sets. Thus we can search simultaneously over coefficients, degrees and pairs of cycles for the strict inequality \eqref{w45:pair}. The cohomological criterion ensures success on precisely the regular algebraic inputs. Running this search with the negative test proves the theorem.
\end{proof}

\section{Validity and bounded enumeration}\label{w45:validity}

Call a simple \emph{scalar at infinity} if at each embedding all its Hodge--Tate labels coincide. The common label may depend on the embedding. This condition concerns the labels alone.

\begin{lemma}\label{w45:scalar}
Under the hypotheses of Theorem~\ref{w45:code}, the scalar simples in a bounded arithmetic family can be listed by a terminating finite construction.
\end{lemma}

\begin{proof}
For each allowed scalar pattern \(h_\tau\) in (R) define on the infinite ideles
\[
                       A(x)=\prod_{\tau:F\hookrightarrow\mathbf C}
                                         x_\tau^{h_\tau}.
\]
The conjugate coordinates are paired, and at a real place we use the signed coordinate. For every global unit \(u\), the algebraic unit \(A(u)\) has absolute value one at every embedding. Indeed the expression factors through the norm to the largest totally real or CM subfield. In the totally real case the exponents there are all \(w/2\). In the CM case conjugate pairs are preserved as pairs under every embedding, and the two exponents sum to \(w\). In both cases the absolute norm of a unit is one.

If \(u\equiv1\bmod\ell^2\mathcal O_F\), then \(A(u)-1\) belongs to \(\ell^2\) times the integers of the normal closure, even for negative powers. All its conjugates have modulus at most two. Taking norms gives \(A(u)=1\). Thus \(A\) extends trivially on \(F^\times\) and the finite unit subgroup satisfying this congruence. The remaining quotient is a finite ray class group. Choose lifts of cyclic generators and roots of their prescribed power values to extend the character. These values are computable algebraic numbers by principal ideal arithmetic. Its modulus is the norm to the power \(w/2\). By (R) this gives a geometric line \(\chi_h\) over \(F\) with the required labels and with finite conductor exponents at most \(2v(\ell)\) above \(\ell\), zero elsewhere.

For an actual scalar simple \(V\), the twist \(V\otimes\chi_h^{-1}\) has all labels zero. Its image is finite. Indeed (W) and Lemma~\ref{w45:degree} give only finitely many possible good traces, by the height bound at \(a=b=0\). By density and continuity the same holds on the whole group. Pairing group matrices against a basis of group matrices under the nondegenerate trace form leaves only finitely many coordinate vectors.

Write \(c_v\) for the original conductor ceilings. The twisted conductors are bounded by \(n(1+c_v+2v(\ell))\), since the greatest positive break is bounded by the conductor and a tensor product cannot enlarge the maximum break. The tame and monodromy contribution is at most the rank. Compute the field \(E\) of \S\ref{w45:finite} for these enlarged bounds and labels zero, taking a compositum over ranks up to \(n\). The congruence subgroup modulo \(\ell^2\mathcal O_E\) is torsion free by the logarithm. Every such finite image therefore injects into a finite matrix group over \(\mathcal O_E/\ell^2\mathcal O_E\). Its order is bounded effectively. Form \(L_M\) with this order bound. List the irreducible representations of its finite Galois group, tensor back by the constructed lines and retain the original bounds. These are genuine geometric objects. To apply Theorem~\ref{w45:code} before filtering, one may first compute the finite-image conductors from the ramification groups and use the preceding tensor estimate again for the twist back. This gives a finite exhaustive list.
\end{proof}

\begin{theorem}\label{w45:decision}
Assume the hypotheses of Theorems~\ref{w45:code} and~\ref{w45:regular-systems}. For a finite string in the prescribed trace alphabet, membership in the family whose simple constituents are each regular or scalar at infinity is decidable. One can enumerate the entire bounded family with a stopping criterion. Over a field whose largest totally real or CM subfield is \(\mathbf Q\), this decides unrestricted validity through total rank three, and in every rank with a supplied bound of three on simple dimensions.
\end{theorem}

\begin{proof}
For each rank \(r\le n\) and weight \(2a\le w\le 2b\), take
\(t\in\{0,1\}\) with \(t\equiv w\bmod2\) and \(M=\max(1,b-a)\).
By (R), \(h\) and \(w-h\) lie in \([a,b]\), so \(|2h-w|\le M\).
Use the row level at the conductor ceilings. The newform theorem
ensures that every required simple has invariants there.
Apply Theorem~\ref{w45:regular-systems} to the regular tuples
in \(G_{t,M}\). Restore the weight \(w\) and retain precisely
the required labels and conductors. The shifts vanish and the
discrete data are known, so these tests are exact. By (R) this
gives exactly the regular simples.

Add the scalar simples of Lemma~\ref{w45:scalar}. Compute the
separating codes of Theorem~\ref{w45:code} within each rank and
discard duplicates. Form all sums of total rank \(n\) with
repetitions, imposing the total conductor bounds. Their codes
for the prescribed bounds form a finite exhaustive list,
so membership is decidable.

Under the field hypothesis, (R) makes the list of a simple the same at all embeddings and symmetric under \(h\mapsto w-h\). In dimension at most three a repeated nonfixed label would force its mate to repeat too. If a fixed label repeats, the possible third label must also be fixed. Thus the list is either regular or scalar.
\end{proof}

Already in rank four the symmetric list \((0,0,1,1)\) satisfies neither alternative. This observation only limits the argument by symmetry. It gives no failure of the reciprocal construction on a genuine input of that type.

\section{Which additional witnesses would suffice?}\label{w45:factors}

In general rank the need for a positive test survives the finite comparison. Under the hypotheses of Theorem~\ref{w45:code},
unrestricted bounded validity is equivalent to positive enumeration
of all geometric simples over the fields in question. Here an
enumerated simple comes with effective bounds and genuine data
as in that theorem. A decision gives the enumeration by varying the bounds and running through the finite codes. Conversely, a positive enumeration gives a positive search on sums, to be run with the unrestricted compact exclusion test. We need neither (C) nor the period
test for this equivalence. In \S\ref{w45:grid} we give a
different formulation using only cuspidal dimensions as the
additional input. The distinction between recovery and existence
is already present in Part~I.

We give a more precise reduction using additional hypotheses. Assume the simultaneous compact group and field compatibilities of \cite{w45:ATCVIII,w45:ATCX}. Write \(K\) for the rational compact group, \(K_E\) for the subgroup over a finite extension \(E\) of \(\mathbf Q\), and
\[
                D=\overline{[K^\circ,K^\circ]} .
\]
We use its decomposition into connected simple factors \(D_j\), allowing central kernels in finite dimensional images. The component quotient is the absolute Galois group, and the field subgroups are inverse images of open subgroups. We assume effective restriction, induction, tensor operations, splitting into simple centered classes and positive detection of equality of such classes. For the last operation one may use a nonzero translated inner product. We also require effective enumeration of finite Galois modules. These additional hypotheses enter the factor criterion, the example below and the analysis of cohomological witnesses in \S\ref{w45:angular}. The final rank-two theorem does not use the compact group of Part~X.

Say a factor is \emph{active} for a centered representation over a number field if it acts nontrivially in its induction to \(K\). Only finitely many factors are active in a finite dimensional representation. A representation is \emph{trivial on the radii} if each connected positive radial subgroup at infinity acts trivially after centering.

\begin{proposition}\label{w45:support}
Assume the preceding compact group hypotheses and effective
operations on represented inputs, including centered generating
data for the reverse translation, and the hypotheses of
Theorem~\ref{w45:code} in all auxiliary ranks and fields.
We use the de Rham and Weil--Deligne functors with their tensor
and restriction compatibilities, including at the coefficient
prime. Positive enumeration of the geometric simples is
equivalent to the existence of an effective list of centered
representations trivial on the radii such that every factor
active for a geometric simple is active for some member of the
list. We allow different fields on the list. We need neither
(C) nor a test for exhaustiveness of a finite prefix.
\end{proposition}

\begin{proof}
Centering the geometric outputs gives the required list.
Conversely, we first show how to find a tensor power of a
constituent of the desired restriction. We will take a root
over a finite extension and recover the original simple by
ordinary induction.

\medskip\noindent\textbf{Finding the tensor power.}
Consider a geometric simple over \(F\) of weight \(w\), with
centered class \(\pi\). Choose a finite prefix of the list,
possibly empty, covering its active factors. Let \(U\) be the
sum of the inductions to \(K\) of the members of this prefix.
Choose a finite extension \(E/F\) such that
\(\pi(K_E)=\pi(K^\circ)\). Indeed the image of \(K_F\)
is a compact Lie group, its identity component is the image
of \(K^\circ\), and the inverse image of this component
contains a field subgroup. Take a simple constituent \(P\)
of \(\pi|_{K_E}\), of dimension \(r\). It stays irreducible
on \(K^\circ\), hence also on \(D\), since the connected
center acts by scalars in this Lie group image.

An element of \(K_E\) killed by both \(U\) and the component
quotient belongs to \(K^\circ\). It centralizes the simple
Lie algebras acting on \(P\), since the differential of \(U\)
is injective on their sum. It therefore acts on \(P\) by
scalars. Thus \(\operatorname{End}P\) factors through the
joint image of \(U|_{K_E}\) and the component quotient.
On this compact image the coefficients of tensor words in
\(U|_{K_E}\), its dual and finite Galois modules form a
self-adjoint unital algebra separating points. By
Stone--Weierstrass and Peter--Weyl orthogonality, every
simple in \(\operatorname{End}P\) occurs in such a word.
Alternating the \(r\) dual factors exhibits
\[
 P^{\otimes r}\otimes(\det P)^{-1}
     \quad\text{as a direct summand of}\quad
                    (\operatorname{End}P)^{\otimes r}.
\]
The determinant before centering is a geometric line by (R).
We enumerate these lines by varying the bounds in
Lemma~\ref{w45:scalar}.

We now run through all prefixes, fields \(E/F\), positive
integers \(r\) and weights \(w\). We form the indicated words,
split them, twist by the centered lines and take sums of the
resulting simples with repetitions, of total dimension \(r^r\).
All are trivial on the radii by field compatibility. At weight
\(rw\) we require the exponents
\((rw+k)/2,(rw-k)/2\) to be integral for every angular
integer \(k\). This discrete test uses (B). Each success gives
a genuine geometric system \(T\) by (R), with effective bounds
and matrices by Theorem~\ref{w45:code}. For our target the
list includes \(Q^{\otimes r}\), where \(Q\) is the arithmetic
constituent giving \(P\) after centering.

\medskip\noindent\textbf{Taking one root.}
In \S\ref{w45:step1} we give a positive test for conjugating
a semisimple matrix representation into a prescribed reductive
group. Apply it to \(T\) and the image of
\[
          \mathrm{GL}_r\longrightarrow\mathrm{GL}_{r^r},
                   \qquad g\longmapsto g^{\otimes r}.
\]
The image is closed and computable by elimination. The kernel
is the scalar \(\mu_r\), since fixing every pure power forces
preservation of every line. The required invariant dimensions
come from the genuine arithmetic input as in
\S\ref{w45:step2}. We dovetail the tests and take just one
successful placement \(M\) for each \(T\) admitting one.

By the uniform matrix approximations on finite quotients we
can find a finite extension \(L/E\) on whose absolute Galois
group
\(\|M-1\|<\ell^{-2-v_\ell(r)}\) in maximum entry norm,
with \(|\ell|=\ell^{-1}\). Write \(\mathbf 1\) for the
all-ones multi-index. At each group element put
\[
 u=M_{\mathbf 1,\mathbf 1},\qquad
 z=\exp(\log(u)/r),\qquad
 g_{ij}=z\,\frac{M_{(i,1,\ldots,1),(j,1,\ldots,1)}}{u}.
\]
Writing \(M\) geometrically as a tensor power shows that
the fraction is the ratio of the \(ij\) and \(11\) entries
of a root. Thus \(g^{\otimes r}=M\). The formulas give
\(\|g-1\|<\ell^{-2}\). This ball is a subgroup containing no
nontrivial scalar root of unity, by the logarithm.
Uniqueness in the ball gives multiplicativity. Hence we
have a computable continuous representation \(V\) over \(L\),
unramified away from the places over the given support.
It is semisimple. Indeed restriction to an open subgroup
preserves semisimplicity, by passing to a normal core and
averaging over the finite quotient. The algebraic image
closure of \(V\) maps with finite kernel onto the reductive
image closure of \(T|_L\), so has trivial unipotent radical.

\medskip\noindent\textbf{Testing the de Rham condition.}
We claim that \(V\) is de Rham precisely when the largest
Hodge label of \(T\) at each embedding is divisible by \(r\).
Necessity follows from the tensor rule. We use the period
ring, filtration and finite extension properties of
\cite[Propositions~4.4.6, 6.3.2, 6.3.3, 6.3.7 and
6.3.8]{w45:BC}.

At each place above \(\ell\) enlarge the local base field
\(k\) finitely to split the coefficient algebra and work in
each coefficient factor. The labelled filtrations are carried
along by base change. Write \(B=B_{\rm dR}\) and let \(v\)
be its discrete valuation. The representation
\(\operatorname{End}V\) is de Rham, being a direct summand of
\(\operatorname{End}(V^{\otimes r})\) by insertion of
identities and normalized partial trace. Thus in the chosen
factor the invariant endomorphism algebra over \(B\) is a
central simple \(k\)-algebra, since it becomes the full matrix
algebra over \(B\). Enlarge \(k\) further to split it.
Invariant matrix units give a basis \(e_1,\ldots,e_r\) of
the \(B\)-space of \(V\) with \(\sigma(e_i)=a_\sigma e_i\)
for a common scalar. Indeed we transport a generator of the
first matrix-unit line to the others.

Take a nonzero coordinate \(f\) of an invariant tensor in
the resulting tensor basis. Such a tensor exists since
\(T\) is de Rham. Then \(\sigma(f)a_\sigma^r=f\), so \(f\)
times the tensor basis gives a \(k\)-basis of the invariants.
Writing \(v(e_i)\) for the least coordinate valuation in an
original coefficient basis, the least filtration order of a
nonzero invariant is
\[
                         v(f)+r\min_i v(e_i).
\]
Indeed the coordinate valuations add at the minimum in a
pure tensor, and \(v(k^\times)=0\). This order is minus the
largest Hodge label in our convention. Thus \(r\mid v(f)\).
The residue field of \(B^+_{\rm dR}\) is algebraically closed
of characteristic zero, so Hensel's lemma gives \(b^r=f\)
in \(B\). On the basis \(b e_i\) the common multiplier
belongs to \(\mu_r\). Continuity makes it trivial on an
open subgroup. We have a full invariant basis after finite
extension in every factor, which proves the claim by descent.
Only the labels of \(T\) are needed for the test.

\medskip\noindent\textbf{Bounds and return to \(F\).}
Retain the successes. We divide the extreme labels by \(r\)
to get the Hodge interval of \(V\). At each possibly bad
finite place of \(L\) let \(a\) bound the order of the finite
Weil--Deligne inertia image of \(T|_L\). We can use the order
before restriction, from the local data for \(T\). The
corresponding image \(J\) for \(V\) has order at most
\(b=ra\) by the tensor rule. Its inertia kernel is normal
in the local Galois group by Frobenius stability and density.
Modulo that kernel the map onto \(\widehat{\mathbf Z}\)
splits by the procyclic powers of a Frobenius lift. Reducing
this factor modulo the order of its action on \(J\) realizes
the same inertia quotient in a finite Galois quotient of
order at most \(d=b\,b!\).

For residue characteristic \(p\) and base absolute
ramification index \(e_0\), put
\[
                   \Delta=d-1+d e_0 v_p(d!).
\]
This bounds the different exponent of the resulting local
extension. Over the maximal unramified subfield, differentiate
an Eisenstein equation of degree \(e\) for a uniformizer.
The nonzero terms have distinct valuations modulo \(e\), and
the leading derivative term has valuation
\(e-1+e e_0v_p(e)\). By the different formula for the lower
ramification groups the last positive lower break is at most
\(\Delta\). Upper numbering cannot increase it and respects
quotients \cite[Chapters~III--IV]{w22:Serre1979}.
Thus \(r(1+\Delta)\) bounds the conductor exponent including
monodromy.

We can now read the finite traces of \(V\) to the precisions
of Theorem~\ref{w45:code}. Its constituents have weight \(w\),
since the \(r\)th power of every good root occurs on the tensor
power. For every further finite extension of \(L\) we restrict,
induce ordinarily back to \(F\) and split. The assumed field
operations and (R) give genuine simples with effective bounds.

Finally, for the target \(T\) the chosen placement may differ
from the one given by \(Q\). Nevertheless
\((\operatorname{tr}V)^r=(\operatorname{tr}Q)^r\) on the
absolute Galois group of \(L\). Near the identity both traces
are close to \(r\ne0\), so their ratio, an \(r\)th root of
unity, equals one on some open subgroup. Semisimplicity and
equality of characters identify the restrictions there.
Frobenius reciprocity therefore puts the original simple
among our outputs. Dovetailing over the extensions requires
no bound on the subgroup index.
\end{proof}

\clearpage
\hypertarget{w45roots}{}
\pdfbookmark[3]{Global tensor roots}{km45rootstest}
\noindent\textbf{Global tensor roots.}
The preceding proof needed a root only after field extension.
We can also decide whether a root exists over the original field.
Let \(r,m\ge1\) and let \(T\) be a genuine semisimple geometric
system of rank \(r^m\) over a number field \(E\), given as in
Theorem~\ref{w45:code}. Use its hypotheses uniformly in the
auxiliary ranks and fields and the de Rham and Weil--Deligne
compatibilities of the preceding proposition. We do not require
a list of active factors for this assertion.
Write \(G_E\) for the absolute Galois group.

For any finite support \(S\) containing the bad places of \(T\)
and the places over \(\ell\), we can list up to isomorphism all
semisimple geometric \(Q\) of rank \(r\), unramified outside
\(S\), with
\[
                          Q^{\otimes m}\simeq T .
\]
With no prescribed support we can decide existence and give a
finite list up to isomorphism and twists by continuous characters
\(G_E\to\mu_m\). Here \(\mu_m\) is the group of scalar roots of
unity in the coefficient field after algebraic closure, with
trivial action.

\begin{proof}
\emph{A fixed placement.}
Use the full decision and classification in
\S\ref{w45:step1} for the image of
\(g\mapsto g^{\otimes m}\) in \(\mathrm{GL}_{r^m}\).
The image is reductive and the kernel is \(\mu_m I\).
As before, \S\ref{w45:step2} supplies the invariant dimensions.
If at any embedding the largest Hodge label of \(T\) fails
divisibility by \(m\), the list is empty. Work through the
finitely many placements \(M\) in the image, requiring equality
\(Q^{\otimes m}=M\) in each. Conjugation by an element of the
image lifts to a change of basis on \(Q\) over the algebraic
closure, so this suffices.

Use the small root \(V\) above with tensor exponent \(m\)
in place of \(r\), retaining matrix size \(r\).
If the supplied support was larger than \(S\), first recover
the conductors and the local polynomials by
Theorem~\ref{w45:code}. Reject any ramification outside \(S\).
Use the recovered good traces to rerun \S\ref{w45:matrices}
with support \(S\).
We may take \(L/E\) Galois unramified outside \(S\).
Indeed the uniform finite quotients of \S\ref{w45:matrices}
have this property, and a fixed computable conjugation preserves
uniform approximation on them. A sufficiently fine quotient
makes the error on its identity cell smaller than the required
radius. Every marked lift on \(G_E\) with this support restricts
on \(G_L\) to \(V\) times a character into \(\mu_m\) unramified
off the places over \(S\). Form \(N\) as the compositum of the cyclic
extensions of \(L\) of degree dividing \(m\) with that support,
including \(L\). The family is stable under conjugation,
so \(N/E\) is Galois.
This is finite and effective by the discriminant construction
of \S\ref{w45:finite}, and is unramified outside \(S\).
All the required lifts agree with \(V\) on \(G_N\).

We work on the quotient of \(G_E\) unramified outside \(S\).
The formula for \(V\) depends only on \(M\), so \(V\) factors
through the image of \(G_L\) in this quotient.
For each \(a\in\operatorname{Gal}(N/E)\) choose a representative
\(\sigma_a\) there, with \(\sigma_1=1\). In a cofinal tower of
finite Galois quotients starting at \(N\), lift \(a\) successively
by the surjective restriction maps, choosing the identity for
the identity. Such a tower is obtained by increasing the degree
bound in \S\ref{w45:finite} and taking composita with \(N\).
These compatible names allow evaluation at every precision.
The coset of any input is read in the first quotient.

Choose a matrix root \(R_a\) of \(M(\sigma_a)\) in the tensor
sense, taking \(R_1=1\). To do this write \(M_a=M(\sigma_a)\)
and find by strict nonvanishing a pair \(i,j\) with
\[
       u=(M_a)_{(i,\ldots,i),(j,\ldots,j)}\ne0.
\]
Such an entry is the \(m\)th power of a nonzero matrix entry
of a lift. Take a nonzero algebraic approximation \(b\) with
\(|u/b-1|<\ell^{-2-v_\ell(m)}\). In a computable finite
coefficient extension take
\[
 z=b^{1/m}\exp\bigl(\log(u/b)/m\bigr),\qquad
 (R_a)_{kl}=z\,\frac{(M_a)_{(k,i,\ldots,i),(l,j,\ldots,j)}}{u}.
\]
The same ratio argument as before proves the assertion.
Fix one such root for each coset. A single finite table now
suffices. Put \(D=\operatorname{Gal}(N/E)\), write \(p\) for the
projection to \(D\) and set
\[
          v(\sigma_a h)=R_a V(h),\qquad h\in G_N ,
\]
using the images in the quotient unramified outside \(S\).
This gives a continuous function of tensor power \(M\).
For \(h\in G_L\) the two homomorphisms
\[
       h\longmapsto R_a V(h)R_a^{-1},\qquad
       h\longmapsto V(\sigma_a h\sigma_a^{-1})
\]
have the same tensor power, since \(L/E\) is normal.
Their ratio is a character into the central kernel \(\mu_m\).
Its restriction to \(G_N\) is trivial by our choice of \(N\).
It follows that
\[
 v(gh)=v(g)V(h),\qquad v(hg)=V(h)v(g)
                 \qquad(h\in G_N).
\]
In the second identity write \(g=\sigma_a k\) and move \(h\)
across \(\sigma_a\) by the preceding conjugation formula.
Thus the defect is constant on pairs of cosets. Explicitly,
\[
 v(g)v(g')=\delta(p g,p g')v(gg'),\qquad
 \delta(a,b)I=R_a R_b\, v(\sigma_a\sigma_b)^{-1}.
\]
For example replacing \(g\) by \(gh\) replaces \(v(gg')\)
on the right by \(v(gg')V(g'^{-1}hg')\) and introduces the
same factor on the left. Changing the second representative
is immediate. At each of the \(|D|^2\) pairs we approximate
one diagonal entry until it distinguishes the finitely many
roots of unity. This terminates even when \(\ell\mid m\).

Every marked lift is uniquely \(Q(g)=t(p g)v(g)\), since it
agrees with \(V\) on \(G_N\). Conversely such a function
is a lift precisely when
\[
         t(1)=1,\qquad t(ab)=t(a)t(b)\delta(a,b).
\]
Use exponents modulo \(m\) for the scalars. The equations
become \(x_{ab}-x_a-x_b=d_{ab}\) and \(x_1=0\).
Reduce the integer coefficient matrix to Smith form, applying
the same row operations to the right side. A diagonal entry
\(s\) permits a right side \(b\) exactly when \(\gcd(s,m)\mid b\),
including zero rows. The extended Euclidean algorithm gives
a solution in each permissible row and the homogeneous choices
differ by multiples of \(m/\gcd(s,m)\). Free variables are
arbitrary. Undo the column change to recover the table.
This decides existence without trying every choice of the
\(R_a\). When nonempty the list for this placement is a torsor
under \(\operatorname{Hom}(D,\mu_m)\), by division of two
solutions. We count marked lifts here, before identifying
isomorphic roots.

\medskip\noindent\textbf{Why enlarge the field?}
For \(r=1\) and \(m=2\) take the quadratic character modulo
five over \(\mathbf Q\). On \(G_L\) for \(L=\mathbf Q(\sqrt5)\)
the small root is trivial. On the quotient of order two a lift
of the nonidentity element must square to \(-1\), so no sign
choice gives a homomorphism there. Yet the character sending
the generator \(2\bmod 5\) to \(\sqrt{-1}\) is a global root.
Its restriction to \(G_L\) is nontrivial. Enlarging to \(N\)
keeps this possibility.

Every success is semisimple and de Rham by the preceding
arguments with exponent \(m\). For the conductor bound there
use \(b=ma\) when \(a\) bounds the order of the inertia image
of the local Weil--Deligne representation of \(T\), and keep
\(r\) in \(r(1+\Delta)\). The extreme labels are divided by
\(m\). Thus we can remove duplicates by the genuine input
code at common bounds. This proves the assertion for fixed \(S\).

\medskip\noindent\textbf{Removing the support bound.}
We construct a finite set \(U\) depending only on \(E,m\).
Compute representatives of
\[
  \{f\in E^\times : m\mid v(f)\text{ at every finite }v\}
                    /E^{\times m}.
\]
Indeed \((f)=\mathfrak a^m\) gives an \(m\)-torsion ideal class.
Take generators for the principal \(m\)th powers of ideal
representatives and multiply by unit representatives modulo
\(m\)th powers. Include in \(U\) the primes over \(m\), the
supports of these \(f\) and the ramified places of the splitting
fields of \(X^m-f\). For each field add one further good prime
per Frobenius conjugacy class by Chebotarev
\cite{w27:origTschebotareff1926}. If a representative is locally
an \(m\)th power throughout \(U\), every conjugacy class in its
splitting field fixes a root. At any remaining finite place
the decomposition group is generated by Frobenius, so a local
root exists there too. We need no global power principle.

Take any geometric root \(Q\), with arbitrary extra ramification.
Outside \(S\) inertia acts by scalars in \(\mu_m\). Each such
inertia character is invariant under the decomposition group
and extends locally by assigning one to a Frobenius lift,
using its procyclic powers. Use local and global reciprocity
\cite{w27:Neukirch1999}, with uniformizers mapping to geometric
Frobenius on the unramified quotient as in
\S\ref{w45:boundedtable}. This convention leaves the arithmetic
Frobenius readings of \S\ref{w45:finite} unchanged. On
\[
                    J=\prod_{v\notin S\cup U,\ v\nmid\infty}
                              \mathcal O_v^\times
\]
prescribe the product of the inverse scalar characters pulled
back by local reciprocity. Only finitely many are nontrivial.
Regard \(J\) as an idele subgroup by putting one elsewhere.

This character kills \(J\cap E^\times(\mathbb A_E^\times)^m\).
Indeed if \(u=f y^m\) belongs to \(J\), all finite valuations
of \(f\) are divisible by \(m\). Absorb an \(m\)th power into
\(y^m\) to make \(f\) a chosen representative.
At every place of \(U\) it is a local \(m\)th power, hence
also outside \(S\cup U\) by construction. There \(u_v\) is
the \(m\)th power of a unit.

Write \(C_E\) for the idele class group. The prescribed character
therefore descends continuously to the compact image of \(J\)
in \(C_E/C_E^m\). This quotient is compact Hausdorff, since the
positive norm factor is divisible and the norm-one class group
is compact. It is profinite since characters separate points
and have exponent dividing \(m\). Choose an open subgroup
meeting the image of \(J\) inside the character kernel.
In the finite quotient the character extends from its subgroup
by finite abelian character theory, with values still in
\(\mu_m\) by the exponent bound. Global reciprocity now gives
a character \(\eta:G_E\to\mu_m\) with the prescribed inertia
values. The twist \(Q\otimes\eta\) is unramified outside
\(S\cup U\), remains geometric and has the same tensor power.

This twisting argument proves existence of a representative
with controlled support. We need only compute \(U\) and run
the finite procedure at \(S\cup U\). For two outputs, any \(\mu_m\)-twist identifying them is unramified
outside this set. Enumerate these characters using the Galois
extensions of degree at most \(m\) with that support and compare
the twists by the same finite code, using the preceding conductor
bound since their tensor powers are still \(T\). This gives representatives
for all the stated classes and decides existence.
\end{proof}

\subsection{A limit of regular witnesses}
There is a reason to include genuinely singular forms. Moy and Specter \cite[Theorems~2.2 and~3.1]{w45:MS} give non-CM Hilbert eigenforms of weight \((5,1)\) over \(\mathbf Q(\sqrt5)\). In the centered convention the labels of the resulting rank-two class \(P\) at weight zero are \((2,-2)\) and \((0,0)\). We use the same conditional field and infinity compatibilities as above.

The group \(D\) acts nontrivially on \(P\). Otherwise the restriction to \(K^\circ\) would be a sum of lines, distinct by the weight-five place. Irreducibility permutes them transitively, so \(P\) is induced from a line over a quadratic extension. If the extension has a real place it has no CM subfield. The weight-zero line has integral labels by restriction. By (R) conjugate embeddings then give equal and opposite labels, forcing all labels to vanish, a contradiction. Thus the quadratic extension is CM. Its totally odd quadratic character fixes the induced representation under twisting, contrary to the non-CM criterion of \cite{w45:MS}.

Fix the connected archimedean subgroup through the weight-one embedding, with the common norm character removed. It acts trivially on \(P\). Consequently it centralizes each simple factor acting nontrivially on \(P\), by injectivity of the differential on that ideal. In the rational induction of a regular algebraic system over any field, the connected groups preserve each induction summand. On each summand the angular characters are distinct by regularity and infinity compatibility. A commuting connected semisimple group must preserve every character line and hence act trivially. The same holds for the conjugate factors by invariance of the induced representation. Thus even all regular witnesses together miss these factors. The next section provides a different construction that includes these missing forms.

\section{Real places and partial weight one}\label{w45:hilbert}

The quantifier on coefficient comparisons in (R) gives additional information. We use here the real-sign formula in the algebraic cuspidal reciprocity theorem of \cite{w45:ATCVIII}. In even weight the trace of \(j\in W_{\mathbf R}\setminus\mathbf C^\times\), \(j^2=-1\), at a real place \(v\) is \((-1)^{w/2}\iota\operatorname{tr} V(c_v)\), where \(c_v\) is complex conjugation at \(v\). In odd weight both traces vanish.

\begin{lemma}\label{w45:signs}
Suppose \(F\) has a real place and \(V\) is a geometric simple. For each embedding \(\lambda:F\hookrightarrow\overline{\mathbf Q}_\ell\), let \(d_\lambda\) be the multiplicity of \(w/2\) in its Hodge--Tate list, and put \(d_*=\min_\lambda d_\lambda\). Under (W) and the simultaneous real-place assertion of (R), every list is symmetric under \(h\mapsto w-h\), and at every real \(v\)
\[
       |\operatorname{tr} V(c_v)|\le d_*,
       \qquad \operatorname{tr} V(c_v)\equiv\dim V\pmod2 .
\]
\end{lemma}

\begin{proof}
Fix \(v\) and \(\lambda\) independently. Choose a comparison carrying \(\lambda\) to the real embedding \(\tau_v\), by extending the isomorphism of the two copies of \(F\) to a complex field automorphism after any initial comparison. Keep \(V\) and \(c_v\) fixed. The trace of the involution \(V(c_v)\) is an integer of the stated parity, independent of this choice. In the real Weil parameter for the new comparison, \(j\) interchanges the \(h\) and \(w-h\) spaces. This proves symmetry and gives zero trace off the middle space. On that space \(j\) acts by signs, so the real-sign formula bounds the absolute trace by \(d_\lambda\). Take the minimum over \(\lambda\).
\end{proof}

In particular a rank-two simple over a totally real field with one distinct pair of labels has trace zero at \emph{every} real place. At a repeated pair the two signs are necessarily opposite. After centering the parameter there is \(1\oplus\operatorname{sgn}\), the parameter of the weight-one limit. At a distinct pair the holomorphic lowest weight is \(k_v=1+|2h-w|\). Thus \(k_v\ge1\) everywhere and the weights have common parity. The repeated places are exactly those with \(k_v=1\). A scalar simple at every embedding is already covered by Lemma~\ref{w45:scalar}.

\subsection{The real representation at the endpoint}
We spell out the weight-one case, since the two equal characters on \(\mathbf C^\times\) alone would not determine it. In normalized induction of \(1,\operatorname{sgn}\) on the full real general linear group put
\[
 r_\theta=\begin{pmatrix}\cos\theta&\sin\theta\\-\sin\theta&\cos\theta\end{pmatrix},
 \qquad H=\begin{pmatrix}1&0\\0&-1\end{pmatrix},
 \qquad B=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
The compact vectors \(e_t(r_\theta)=e^{it\theta}\) have odd \(t\). The derivative by \(H\) at the identity is one, and \(B=2E_{12}-r'_0\) gives the derivative \(-it\). The two operators \(H\mp iB\) have weights \(\mp2\) under rotation. Consequently
\[
       (H-iB)e_t=(1-t)e_{t-2},\qquad
       (H+iB)e_t=(1+t)e_{t+2}.
\]
Reflection exchanges the two halves. In particular \(e_1\) is killed by the lowering operator. Writing \(n(x)\) for upper unipotent translation and \(a(y)=\operatorname{diag}(y,1)\), the corresponding equation on \(n(x)a(y)\), \(y>0\), is
\[
                   (2y\partial_y-2iy\partial_x-t)f=0.
\]
Thus \(y^{-t/2}f\) is holomorphic for a lowest vector of weight \(t\). In the Whittaker model with character \(e^{2\pi ix}\), the solution on the positive ray is proportional to \(y^{t/2}e^{-2\pi y}\). On the negative ray the exponentially increasing solution is excluded by moderate growth.

Choose these positive lines simultaneously with the holomorphic discrete series lines at the other real places. The finite central character has finite order. Indeed the centered archimedean character consists of signs and the finite part is trivial on an open subgroup of the integral units, so the character factors through a finite narrow ray quotient. This puts the resulting tensor of local vectors in the holomorphic spaces we now compute. The argument uses a distinct pair somewhere. When every pair is repeated, the real signs need not be opposite.

\subsection{An algebraic reconstruction of Hilbert cusp forms}
Let \(F\) be totally real. At row level \(J=K_1(\mathfrak N)\)
fix positive integers \(k_v\) and a finite order central
character \(\omega\) of conductor dividing \(\mathfrak N\),
with \(\omega_v(-1)=(-1)^{k_v}\) at infinity. The weights
may have different parities. Write \(S_j\) for the holomorphic
cusp space of weight \(jk\) and character \(\omega^j\).
We give two reconstructions, one from relatively prime powers
and one requiring bases only at even weights. For related work
on nonparitious weights see \cite{w45:Mudigonda}.

\medskip\noindent\textbf{Holomorphy and boundedness.}
Use bounded adelic functions \(\varphi\) with the prescribed
left rational invariance, right level, central character and
rotation characters. In the positive components require
\[
 \varphi(g_f,n(x)a(y))=
       \left(\prod_{v\mid\infty} y_v^{k_v/2}\right) f_{g_f}(x+iy)
\]
for every finite argument \(g_f\), with \(f_{g_f}\) holomorphic.
Rational diagonals correct arbitrary determinant signs by weak
approximation. The Iwasawa coordinates then give smoothness.
The ordinary lowest weight correspondence and rapid decrease
give these conditions for the cuspidal vectors of interest.

Conversely choose a finite open compact additive lattice \(U\)
with \(g_f^{-1}n(U)g_f\subset J\). The chart is periodic under
\(F\cap U\). On this torus, integration by parts and the
Cauchy--Riemann equations give the Fourier coefficient at
\(\xi\) in the trace dual in the form
\(a(\xi)\exp(-2\pi\sum_v \xi_v y_v)\).
Its modulus is at most \(C\prod_v y_v^{-k_v/2}\).
Sending one height to infinity excludes a negative coordinate
and also the constant term. Every remaining index is totally
positive. The Fourier series converges absolutely at fixed
heights by smoothness. Since \(\mathbb A_{F,f}=F+U\), integration
over this torus computes the unipotent period up to normalization.
Sign correction preserves its vanishing. Hence the form is
cuspidal, and boundedness gives square integrability modulo the
center. Products add weights and multiply central characters.
The standard charts \(g_f=a(t_i)\), for narrow class representatives
\(t_i\), determine the form by determinant reduction and strong
approximation as below.

\medskip\noindent\hypertarget{w45fourier}{}\textbf{A finite Fourier cutoff.}
At any row level \(J=K_1(\mathfrak n)\) and positive weight
vector \(\kappa\) we can compute a trace cutoff detecting zero
for holomorphic cusp forms with finite order central character.
Only the standard narrow class components are needed.

\begin{proof}
Put \(K=\mathrm{GL}_2(\widehat{\mathcal O}_F)\),
\(N=[K:J]\) and \(d=[F:\mathbf Q]\).
For a nonzero form \(\varphi\) take the product
\[
           \Psi(g)=\prod_{u\in K/J}\varphi(gu).
\]
It is right \(K\)-invariant, of weight \(N\kappa\), with
unitary central character. It is nonzero. Indeed choose a
standard component \(a_i=\operatorname{diag}(t_i,1)\) where
\(\varphi\) is nonzero. Replace each \(u\) modulo \(J\) by
an element of determinant one, since the determinants of \(J\)
exhaust the finite units. Then
\[
          a_i u=\gamma a_i j,\qquad
          \gamma\in\mathrm{SL}_2(F),\quad j\in J ,
\]
by strong approximation for \(\mathrm{SL}_2\), applied to
\(a_i u a_i^{-1}\) modulo \(a_i(J\cap\mathrm{SL}_2)a_i^{-1}\).
Here density follows already by writing the matrices at finitely
many places as products of elementary unipotents and approximating
their entries by elements of \(F\) integral elsewhere, by the
Chinese remainder theorem for fractional ideals.
Thus the factors on this component are transforms of a nonzero
holomorphic function by invertible changes of variable with
nonvanishing weight factors. Their product is nonzero by
connectedness.

At each standard component take a common translation lattice
for the factors. They all have totally positive Fourier support
by cuspidality at every cusp. The factor \(u=1\) therefore shows
that vanishing through trace \(L\) on every standard component
of \(\varphi\) implies the same vanishing for \(\Psi\). We need
no coefficients of the other translates.

We reduce absolute values at full level to the same components
with each height \(y_v\ge c>0\), effectively. Scale \(g\)
centrally to determinant norm one. In the rank two lattice
of \S\ref{w45:up1}, choose \(0\ne u\in F^2\) with \(ug_f\)
integral and \(\|ug_\infty\|\le C=B_2^{1/(2d)}\), using the
first minimum estimate. Complete \(u\) to the bottom row of a
matrix \(\gamma\in\mathrm{GL}_2(F)\), choosing the top row
by weak approximation so that \(\gamma g\) has positive
determinants at infinity. Write
\[
       \gamma g_f=n(w)\operatorname{diag}(a,b)k,\qquad k\in K .
\]
The integral bottom row gives \(|b|_f\le1\). Put \(r=a/b\).
At infinity \(y_v=|\det(\gamma g)_v|/\|u g_v\|^2\), whence
\[
            |r|_f\prod_v y_v
              =\frac{1}{|b|_f^2\prod_v\|u g_v\|^2}
              \ge C^{-2d}.
\]
Remove the finite central scalar \(b\). Choose totally positive
\(\lambda\in F^\times\) with \(\lambda r=t_i\) modulo finite
units. Left translation by \(\operatorname{diag}(\lambda,1)\)
gives heights with product at least \(C^{-2d}/|t_i|_f\)
by the product formula. A rational upper unipotent removes the
finite translation modulo \(t_i\widehat{\mathcal O}_F\) by
additive approximation, leaving the heights unchanged.
Use squares of \(d-1\) independent units to balance their logarithms
modulo the common direction. If \(U\) exceeds the sum of the
sup norms of the logarithmic vectors of these squares, a
representative in their parallelepiped permits any rational
\[
             0<c<e^{-U} C^{-2}
                       \bigl(\max_i |t_i|_f\bigr)^{-1/d}.
\]
All these operations preserve the absolute value.

Write \(\Psi_i\) for the holomorphic expansion on component
\(i\). Let \(M\) be the supremum of its normalized absolute value
\[
                 |\Psi_i(x+iy)|\prod_v y_v^{N\kappa_v/2}
\]
over all points and components. It is finite by cusp decay.
Indeed on the reduced region, absolute Fourier convergence at
all heights \(c/2\) suffices. The norms of nonzero indices in
a fixed fractional ideal are bounded below, so the remaining
exponentials decay uniformly in \((\prod_v y_v)^{1/d}\) by the
arithmetic and geometric mean inequality. This dominates the
weight since \(y_v\ge c\).

For the coefficient \(A_i(\xi)\) at \(\xi\), integrate on the translation
torus at height \(y/2\). For \(y_v\ge c\) we obtain
\[
 |A_i(\xi)|e^{-2\pi\operatorname{Tr}(\xi y)}
              \prod_v y_v^{N\kappa_v/2}
 \le 2^{N\sum_v\kappa_v/2}M e^{-\pi c\operatorname{Tr}\xi}.
\]
The positive indices belong to the known lattice
\(\mathfrak d^{-1}t_i^{-1}\cap F\). At most \(H_i(j+2)^d\)
of them have trace in \([j,j+1)\), with effective \(H_i\)
by bounding integer coordinates with the inverse embedding
matrix of a lattice basis. Choose an integer \(L\) with
\[
 2^{N\sum_v\kappa_v/2}\max_i H_i
       \sum_{j\ge L}(j+2)^d e^{-\pi c j}<1 .
\]
A geometric ratio bound for large \(j\) makes this effective.
Vanishing through \(L\) would now bound every normalized
absolute value uniformly below \(M>0\), a contradiction.
\end{proof}

\begin{proposition}\label{w45:square}
For any relatively prime integers \(a,b\ge2\), algebraic
Fourier bases of \(S_a,S_b\), computable to arbitrary finite
order on all components, suffice to compute such a basis of
\(S_1\). To recover a series through trace \(L\) we need its
two powers only through \(aL\) and \(bL\), respectively.
\end{proposition}

\begin{proof}
Impose \(X^b=Y^a\) for \(X\in S_a,\ Y\in S_b\).
These are finite algebraic equations by
the preceding cutoff at weight \(abk\).
Choose integers \(u,v\) with \(au+bv=1\).
On every component where \(X\) is not identically zero take
\(f=X^uY^v\) meromorphically. Then \(f^a=X,\ f^b=Y\).
The first identity removes poles by integral closedness on
the smooth covering domain. The adelic identity \(|f|^a=|X|\) gives
boundedness, hence cuspidality by the argument above. On the other components take \(f=0\).
Uniqueness gives the transformation law also for permutations
of components. Conversely each \(f\in S_1\) gives such a pair.

On one component use the least trace in the support as order,
with value \(+\infty\) at zero. The initial forms multiply in
the lattice group algebra, a domain, so orders add. Suppose
two series of positive support agree in their indicated powers
through \(aL,bL\). If either has order at most \(L\), they
have the same order \(d_0\) and the same initial form. Indeed
the initial forms have equal powers of both orders, so are
equal in the fraction field by coprimality. A first disagreement
at \(e\le L\) would give order \(e+(a-1)d_0\le aL\) for the
difference of their \(a\)-th powers by factorization in
characteristic zero. This is impossible.

Take \(L\) to be the cutoff at weight \(k\). Introduce unknown
series on each component through \(\max(a,b)L\) and impose
their two power equations through \(aL,bL\) along with the
global equation \(X^b=Y^a\). Positive support makes every
coefficient computation finite and omitted terms irrelevant.
The projection to prefixes through \(L\) is exactly the image
of \(S_1\) by the uniqueness just proved. This vector space
determines \(S_1\) injectively. Decide the existence of
successively larger independent tuples by elimination over
algebraically closed fields, up to the ambient number of
coefficients, and find algebraic witnesses for a basis.
Keep their pairs \(X,Y\). The same truncated equations at
any larger bound recover the required coefficients uniquely
through that bound.
\end{proof}

\subsection{The higher-weight input on every component}
We use the classical and effective inputs of
Theorem~\ref{w45:regular-systems}, adelization and the lowest
weight correspondence, global Whittaker factorization and
uniqueness, the local newform dimension formula and the
standard holomorphic Whittaker normalization. For the auxiliary
form below we also use quadratic automorphic induction and
its local formulas. With these inputs we can compute algebraic
Fourier bases on every component for \emph{all} positive integral
weights. We first do so for weights \(k'\) with each \(k'_v\)
positive and even.

Take \(t=1\) and \(M\ge\max_v(k'_v-1)\). The two labels
\(\pm(k'_v-1)/2\) belong to \(G_{t,M}\) and are distinct
everywhere. Apply Theorem~\ref{w45:regular-systems} at our
row level. The real classification gives precisely the required
discrete series with their positive lowest lines. Keep the
prescribed central character. Such characters factor through
a finite narrow ray group since their conductors divide the
level and their real restrictions are signs. Values at good
primes determine them, since ideals away from the level
generate this group. We can stop when their classes generate.

The \hyperlink{w45exact}{coefficient field calculation} in
\S\ref{w45:regular-count} gives the polynomials
\(P_v(X,\Sigma_c)\) exactly, including at ramified places.
As \(\Sigma_c=c|\det|^{1/2}\), the centered polynomial is
\(P_v(q_v^{1/2}X,\Sigma_c)\). This regular calculation uses
neither the singular enumeration in this section nor (C),
(W) or (R).

Let \(t_i\) be finite idele representatives for the narrow classes, and let \(\delta_v\) generate the local different. Use the global additive character with archimedean factor \(e^{2\pi i x}\) and finite conductor lattice the inverse different. For the local character of conductor lattice \(\mathcal O_v\), the normalized newform has
\[
 W_v^0(a(\varpi_v^m))=
 \begin{cases}
    q_v^{-m/2}[X^m]L_v(X,c),&m\ge0,\\
    0,&m<0 ,
 \end{cases}
\]
where \(L_v(X,c)\) is the power series reciprocal of the Euler polynomial. This is the spherical formula at good places and the newform formula of \cite[\S4]{w45:Miyauchi} at ramified places. Left translation of the argument by \(a(\delta_v)\) adjusts the character. At conductor exponent \(c_v\) and level exponent \(l_v\) use the right translates by \(a(\varpi_v^{-j_v})\), \(0\le j_v\le l_v-c_v\). Conjugation increases the upper right valuation by \(j_v\) and decreases the lower left valuation by \(j_v\). The latter remains at least \(c_v\), so these translates are fixed at the required level. Their initial valuations are distinct. Their number is the fixed dimension \(l_v-c_v+1\) by the newform theorem \cite{w45:Casselman}.

At infinity take \(1_{y>0}y^{k'_v/2}e^{-2\pi y}\) on the diagonal. Normalize the global tensor by the product Whittaker expansion. In the component represented by \(a(t_i)\), the coefficient at the totally positive additive index \(\xi\) is
\[
 \left(\prod_{v\mid\infty}\xi_v^{k'_v/2}\right)
       \prod_{v<\infty} W_v^0
          \bigl(a(\delta_v\xi\,t_{i,v}\varpi_v^{-j_v})\bigr).
\]
This fixes the relative normalization across the components. The indices belong to the positive cone of \(\mathfrak d^{-1}t_i^{-1}\cap F\), where \(\mathfrak d\) is the different. The coefficient is algebraic and effective. Global multiplicity one and the local dimensions give bases. The holomorphic normalization divides by the product of the powers \(y_v^{k'_v/2}\), so that multiplication on these components adds weights as used in Proposition~\ref{w45:square}.

For a basis at any weight \(k\) and working level \(\mathfrak M\) choose the component and positive \(\xi\) with \((\xi)t_i\mathfrak d=\mathfrak m\), and divide its coefficient by \(\prod_{v\mid\infty}\xi_v^{k_v/2}\) to obtain \(b_{\mathfrak m}\). This is independent of the positive unit choice in the tensor formula. For \(\mathfrak p\nmid\mathfrak M\), writing \(q=N\mathfrak p\), the good Hecke operator in unitary normalization satisfies
\[
 b_{\mathfrak m}(T_{\mathfrak p} f)
   =\sqrt q\, b_{\mathfrak m\mathfrak p}(f)
     +\omega_{\mathfrak p}(\varpi_{\mathfrak p})q^{-1/2}
                     b_{\mathfrak m/\mathfrak p}(f),
\]
with zero for a nonintegral index. This follows on each tensor from the quadratic Euler recursion, also for the lowest weight one at infinity. By linearity it computes the matrix on the recovered basis using a full-rank coefficient minor. 

\medskip\noindent\textbf{Separating the systems and lowering the level.}
Suppose we have an exact Fourier basis of the whole space \(S\)
of weight \(k\) and character \(\omega\) at row level
\(\mathfrak M\), where \(\mathfrak n\mid\mathfrak M\) is our
target level. We first separate the systems using only primes
away from \(\mathfrak M\).

For \(\mathfrak p\mid\mathfrak M\) write
\(m=v_{\mathfrak p}(\mathfrak M)\), \(q=N\mathfrak p\) and
\(\varpi=\varpi_{\mathfrak p}\). With right translations at
this place put
\[
 A_{\mathfrak p}=q^{-1}\sum_{u\bmod\varpi}R(n(u/\varpi)),
 \qquad D=\prod_{\mathfrak p\mid\mathfrak M}(1-A_{\mathfrak p}).
\]
The lifts of \(u\) do not matter by integral unipotent invariance.
The level of \(DS\) divides
\(\mathfrak M^+=\mathfrak M\operatorname{rad}(\mathfrak M)\).
Indeed for \(g=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)
\in K_1(\mathfrak p^{m+1})\) take \(u'\equiv au\bmod\varpi\),
a permutation of the residue classes. Then
\(n(-u'/\varpi)g n(u/\varpi)\in K_1(\mathfrak p^m)\).
Its bottom row is \((c,d+cu/\varpi)\) and its upper right entry
is \(b+(au-u'd)/\varpi-u'cu/\varpi^2\), integral since \(m\ge1\).

At the index \(\mathfrak a=(\xi)t_i\mathfrak d\) we average
the local additive character at \(\xi t_{i,\mathfrak p}u/\varpi\).
Its conductor lattice \(\mathfrak d_{\mathfrak p}^{-1}\) gives
\[
 b_{\mathfrak a}(Df)=
     \mathbf 1_{(\mathfrak a,\mathfrak M)=1} b_{\mathfrak a}(f).
\]
Thus \(D\) kills every tensor with a positive shift at any
level prime. For each system it retains a nonzero image of the
unshifted tensor normalized by \(b_{\mathcal O_F}=1\).
These images are independent since \(D\) commutes with the good
Hecke operators and strong multiplicity one distinguishes the
systems.

Take an injective trace cutoff \(L\) on the standard components
at level \(\mathfrak M^+\). The \hyperlink{w45fourier}{Fourier cutoff} above
applies. Alternatively, a full rank minor through \(2L\) on
the even space of weight \(2k\) and character \(\omega^2\)
suffices, since vanishing through \(L\) implies vanishing of
the square through \(2L\).
Keep the integral ideals \(\mathfrak a\) coprime to
\(\mathfrak M\) occurring in these slices through \(L\).
The matrix of their coefficients on our original basis has
rank equal to the number of systems. Their prime divisors
already separate the systems. Otherwise two normalized
newvectors would agree on these ideals by the good Euler
recursions, multiplicativity and the fixed determinant.
Their images under \(D\) would then coincide by the cutoff.
We therefore obtain the full oldspace of each system by
simultaneous eigenspace calculation with the good operators.

Fix one such oldspace \(V\) and a prime \(\mathfrak p\mid\mathfrak M\).
Let \(c\) be the local conductor exponent, \(d=m-c\), and
\(P(X)\) the centered Euler polynomial with constant term one.
We have the following equality of spaces of power series.
\[
 \left\{\sum_{h\ge0}q^{h/2}b_{\mathfrak p^h}(f)X^h\;\middle|\; f\in V\right\}
       =\{Q(X)/P(X):\deg Q\le d\}.
\]
A positive shift elsewhere contributes zero, and the shift
\(j\) at this prime alone contributes \(q^{j/2}X^j/P(X)\)
for \(0\le j\le d\), by the Whittaker formula above.
Thus the rank through degree \(m\) is \(d+1\) by triangularity,
giving \(c\). Solve for a vector with series congruent to \(X^d\)
modulo \(X^{d+1}\). Its numerator is exactly \(X^d\). If its
next two coefficients are \(A,B\), then
\[
                 P(X)=1-AX+(A^2-B)X^2 ,
\]
since \(\deg P\le2\). We need indices only through
\(\mathfrak p^{m+2}\) in this calculation.

We now retain precisely the systems whose conductors divide
\(\mathfrak n\). At each finite place we use the shifts from zero
through \(v_{\mathfrak p}(\mathfrak n)-c_{\mathfrak p}\).
The recovered polynomials and the good Hecke eigenvalues give
the coefficients of this basis on every component by the
tensor formula. This also covers primes removed from the level,
where the recovered polynomial is quadratic.

\medskip
\KMevidence{Exact calculation}
We illustrate the local step with \(m=3\). For clarity we
write \(u_h=q^{h/2}b_{\mathfrak p^h}\) and use the first four
coefficients to measure rank. Suppose the row space is spanned
by the rows of the following matrix, with \(a\) nonzero and algebraic.
\[
\begin{pmatrix}
 1&a&a^2&a^3\\
 0&1&a&a^2\\
 0&0&1&a
\end{pmatrix}.
\]
We may change the basis of the oldspace freely. Only the
image of its coefficient map matters. Here the first three
columns are independent. The fourth is \(a\) times the third.
Thus \(d=2\), so the conductor exponent is one.

\begin{center}
\begin{tikzpicture}[x=1pt,y=1pt,font=\small,>=Stealth]
  \node[text=KMnavy] at (0,66) {One vector in the oldspace};
  \foreach \i/\v in {0/0,1/0,2/1,3/a,4/{a^2}} {
    \node[text=KMnavy] at (-114+57*\i,41) {\(u_{\i}\)};
    \node at (-114+57*\i,21) {\(\v\)};
  }
  \draw[KMteal,line width=.9pt] (-137,9)--(23,9);
  \draw[KMrust,line width=.9pt,dashed] (34,9)--(137,9);
  \node[text=KMteal] at (-57,-5) {Prescribed prefix};
  \node[text=KMrust] at (85,-5) {Next two terms};
  \draw[KMteal,->] (-57,-15)--(-57,-26);
  \draw[KMrust,dashed,->] (85,-15)--(85,-26);
  \node at (-57,-39) {Numerator \(X^2\)};
  \node at (85,-39) {Denominator \(1-aX\)};
\end{tikzpicture}
\end{center}

Choose any preimage of the prefix \((0,0,1)\). The fourth
entry is already forced. Suppose the next observed entry is
\(a^2\), as in the diagram. The numerator is \(X^2\), and
the quadratic coefficient of the denominator is \(a^2-a^2=0\).
Consequently the entire local series of this vector is
\[
              \frac{X^2}{1-aX}=\sum_{j\ge0}a^j X^{j+2}.
\]
The step from a prefix to a full series uses the proved
description of the image on a \emph{whole} oldspace. For
example, if we kept just the unshifted vector, the observed
rank would be one whatever the true dimension of this
image. A conductor read off from that smaller rank could be
wrong.

\clearpage
\hypertarget{w45oldspace}{}
\pdfbookmark[3]{Recovering the conductor and local factor}{km45oldspace}
\noindent\textbf{What the same coefficients detect in higher rank.}
We now work at one finite place with the additive character
of conductor \(\mathcal O\). Let \(\pi\) be irreducible, admissible and
generic on \(\mathrm{GL}_r\), \(r\ge2\), with conductor
exponent \(c\). Write \(V_m\) for its Whittaker space fixed by
the row group \(K_1(\mathfrak p^m)\), \(m\ge c\), and put
\(s=r-1,\ d=m-c\). For \(a_h=\operatorname{diag}(\varpi^h,1,\ldots,1)\)
and standard local factor \(1/P(q^{-z})\), we claim
\[
 \left\{\sum_{h\ge0} q^{hs/2} W(a_h)X^h\;\middle|\;W\in V_m\right\}
       =\{Q(X)/P(X):\deg Q\le d\}.
\]
The image has dimension \(d+1\), although
\(\dim V_m=\binom{d+s}{s}\) by Reeder's theorem
\cite[Theorem~1]{w45:Reeder}, also stated in
\cite[Theorem~3.7]{w45:Hloc}.

Embed \(\mathrm{GL}_s\) in the upper left block and write
\(K=\mathrm{GL}_s(\mathcal O)\) and
\(t_\lambda=\operatorname{diag}(\varpi^{\lambda_1},\ldots,
\varpi^{\lambda_s})\) in this block.
For the normalized newvector \(W^0\), its value at
\(t_\lambda\) vanishes unless \(\lambda\) is a partition,
and its series above is \(1/P\)
\cite[Proposition~2.2, Corollary~4.4 and Theorem~5.1]{w45:Miyauchi}.
For \(d\ge\nu_1\ge\cdots\ge\nu_s\ge0\) take the probability average
\[
                 W_\nu(g)=\int_K W^0(gk t_{-\nu})\,dk .
\]
This gives a vector in \(V_m\). For \(m=0\) it is \(W^0\).
Otherwise block elimination generates the row group by \(K\),
integral unipotents in the last column, last row unipotents of
depth \(m\) and scalings of the last coordinate by
\(1+\mathfrak p^m\). Averaging gives \(K\)-invariance.
Conjugation by \(t_\nu k^{-1}\) keeps the upper column integral,
leaves the last scalings unchanged and gives the lower row
depth at least \(m-\nu_1\ge c\).

Write \(k t_{-\nu}=u t_{-\beta}k'\) by Iwasawa decomposition,
with \(u\) upper unitriangular and \(k'\in K\).
The inverse is integral, so \(\beta_i\ge0\).
Writing \(|\nu|=\sum_j\nu_j\), we have
\[
       |\beta|=|\nu|,\qquad
       \sum_{j\le i}\beta_j\le\sum_{j\le i}\nu_j .
\]
Indeed all minors of order \(i\) of
\(u t_{-\beta}=k t_{-\nu}(k')^{-1}\) have valuation at least
\(-\sum_{j\le i}\nu_j\). Use the leading minors and determinant.
If \(\beta=\nu\), the minor in rows \(1,\ldots,i\) and
columns \(1,\ldots,i-1,j\), \(j>i\), gives
\(v(u_{ij})\ge\nu_j-\nu_i\). Thus \(t_\nu u t_{-\nu}\)
is integral and \(t_\nu k t_{-\nu}\in K\).

At \(t_\lambda\) a nonzero integrand requires
\(\lambda-\beta\) to be a partition, by Whittaker equivariance.
Thus \(|\lambda|\ge|\nu|\), and equality forces \(\beta=\lambda\).
At \(\lambda=\nu\) the integrand is exactly the indicator of
the open subgroup where \(t_\nu k t_{-\nu}\in K\).
Hence evaluation on the same partitions is triangular by
size and then dominance, with positive diagonal. Counting
partitions gives \(\binom{d+s}{s}\), so we have a basis.

The same proof gives a filtration by the number of coordinates
we observe. For \(1\le j\le s\) restrict to partitions
\(\lambda\) of length at most \(j\). Nonvanishing requires
\(\beta_i=0\) for \(i>j\). The inequality for the first
\(j\) entries then gives \(|\nu|\le\sum_{i\le j}\nu_i\).
Thus only partitions \(\nu\) of length at most \(j\) contribute.
Their triangular minor is invertible, so the dimension of the
restricted image is exactly \(\binom{d+j}{j}\). The remaining
basis vectors span its kernel.

At \(a_h\) we must have \(\beta=(j,0,\ldots,0)\) with
\(j=|\nu|\le h\). Since \(j\le\nu_1\), this forces \(\nu=\beta\).
On the preceding subgroup the integrand is now \(W^0(a_{h-j})\).
Thus these basis vectors give positive multiples of \(X^j/P\)
for \(0\le j\le d\), and every other basis vector gives zero.
This proves the claim.

\clearpage\noindent\textbf{How many coefficients suffice?}
Suppose the central character \(\omega\) is fixed.
The rank through degree \(h\) is \(\min(h+1,d+1)\) since
\(P(0)=1\). We read \(d\) and \(c\) at the first rank
deficiency, \(h=d+1\). For \(c=0\) the top coefficient
\([X^r]P\) equals \((-1)^r\omega(\varpi)\). For \(c>0\)
it is zero, since \((\ker N)^I\) then has dimension less
than \(r\). Put \(L=\max(d+1,r-1)\).
With these constant and top coefficients we solve
\[
               [X^h]P F=0\qquad(d<h\le L)
\]
for every row \(F\) of the observed image. If \(P'\) also
solves the equations, test it on \(X^j/P\), \(0\le j\le d\).
The coefficients of \(P'/P\) vanish from \(d+1-j\) through
\(L-j\). These intervals cover \(1,\ldots,L\).
Thus \(P'-P\) is divisible by \(X^{L+1}\) and has degree at
most \(r-1\), proving uniqueness. In rank two we need at most
\(m+1\), and at most \(m\) at positive conductor. In the example
above the fourth entry already suffices and the fifth checks
the recurrence.

\begin{center}
\begin{tikzpicture}[x=1pt,y=1pt,font=\small,>=Stealth]
 \node[text=KMnavy] at (0,84) {One local image in rank seven};
 \foreach \j/\h/\v in {0/0/1,1/1/2,2/2/3,3/3/3,4/4/3,5/5/3,6/6/3} {
   \node[text=KMnavy] at (-123+41*\j,59) {\(\h\)};
   \node at (-123+41*\j,38) {\(\v\)};
 }
 \node[anchor=east,text=KMnavy] at (-148,59) {Degree};
 \node[anchor=east] at (-148,38) {Rank};
 \draw[KMteal,line width=.9pt] (-141,26)--(-22,26);
 \draw[KMrust,line width=.9pt,dashed] (-18,26)--(141,26);
 \node[text=KMteal] at (-82,12) {Free coefficients};
 \node[text=KMrust] at (62,12) {Recurrence};
\end{tikzpicture}
\end{center}
Here \(r=7\), \(m=4\) and \(c=2\), so
\(d=2\) and \(L=6\). The ranks \(1,2,3,3\) determine
the conductor. The three shifts of \(1/P\) then test
degrees \(3\) through \(6\), \(2\) through \(5\) and \(1\)
through \(4\) of the quotient \(P'/P\). Together they test
every coefficient still needed.

\medskip\noindent\textbf{Exactly what the equations determine.}
Keep the observed rows fixed and allow any normalized candidate
series. Put \(b=L\) if \(d<L\) and \(b=0\) otherwise.
Given one solution \(P\), the other solutions are exactly
\[
                        P+X^{b+1}A(X),\qquad A(X)\in\mathbf C[[X]] .
\]
For \(d<L\) the shift argument gives necessity, and a change
above degree \(L\) affects none of the tested products.
For \(L\le d\) the range of tests is empty and only the constant
term is prescribed. Hence additional readings of individual
coefficients give uniqueness precisely when they cover every
index above \(b\). At any missed index \(i>b\) one can add \(X^i\).
For candidates of degree at most \(r\) with \([X^r]P\) prescribed,
there are exactly \(\max(0,r-b-1)\) free coefficients.
In the rank-seven example, stopping at degree four would
leave the coefficients of \(X^5\) and \(X^6\) free.
These alternatives solve the linear equations. Their realization
by representations is a separate question.

\medskip
\hypertarget{w45cutoff}{}
\pdfbookmark[3]{The sharp uniform cutoff}{km45cutoff}
\noindent\textbf{The sharp uniform cutoff.}
Fix the local field, the rank \(r\ge2\), the level exponent \(m\)
and a unitary central character \(\omega\) of conductor exponent
\(a\le m\). Let \(\pi\) range over the irreducible admissible generic
\emph{unitary} representations with this character and \(c\le m\).
We observe only the image of the whole \(V_m\) in
\(\mathbf C[X]/(X^{L+1})\) under the preceding series map.
The least \(L\) that determines both \(c\) and \(P\) uniformly is
\[
                \begin{cases}
                  \lfloor r/2\rfloor,&m=0,\\
                  \max\{m-a+1,r-1\},&m>0 .
                \end{cases}
\]
This is a local assertion. We require no global realization
of the examples.

Indeed \(a\le c\) by the scalar matrices in the row group at
the conductor, so the preceding calculation proves the upper
bound for \(m>0\). At \(m=0\) we have \(c=d=0\).
The unique series in the image with constant term one gives
\(1/P\) to the observed order. Put \(p_i=[X^i]P\).
The unramified Satake multiset is stable under
\(\alpha\mapsto\overline{\alpha}^{-1}\), since the contragredient
of a unitary representation is its conjugate. Thus
\(p_{r-i}=p_r\overline{p_i}\). We know \(p_r\) from \(\omega\),
so inversion through degree \(b=\lfloor r/2\rfloor\) suffices.

\clearpage
\noindent\textbf{Examples attaining the cutoff.}
We use normalized induction of unitary
characters and unitary twists of the Steinberg representation
of \(\mathrm{GL}_2\). These inductions are irreducible tempered
and generic. Their standard factors multiply and conductor
exponents add \cite[Theorem~3.1]{w45:BR},
\cite[\S2.2.3, (2.5) and Theorems~3.9--3.10]{w45:Hloc}.
When the central character is unramified, a common unramified
unitary twist of value \(z\) at \(\varpi\) replaces \(P(X)\)
by \(P(zX)\) and multiplies the central value by \(z^r\).
Thus any pair with the same unramified central character
can be adjusted to the prescribed one.

First suppose \(a=0\). For \(|z|=1\) the polynomials
\[
            (1-zX^b)(1-z^{-1}X^b)(1-X)^{r-2b}
\]
come from unramified unitary lines with product character one.
Varying \(\Re z\) first changes the coefficient of degree \(b\).
This proves sharpness for \(m=0\). At every level the images
of these unramified systems through degree \(m\) are the whole
truncated ring, so \(m+1\) is necessary as well.

If \(a>0\), take \(r-1\) unramified unitary lines with product
polynomial \(1-zX^{r-1}\), \(|z|=1\). As the last line take
\(\omega\) divided by their product character. Its conductor
exponent is \(a\) and its Euler polynomial is one. Varying \(z\)
gives the same image through \(m-a\) by surjectivity and through
\(r-2\) by equality of the denominator prefixes. This proves
both lower bounds in this case.

To force \(r-1\) when \(a=0\) and \(m>0\), we use one
Steinberg block. For a primitive \(2r\)-th root of unity \(\zeta\)
put \(\eta=\zeta+\zeta^{-1}\) and \(t=q^{-1/2}\).
As \(|t\eta|<2\), the two roots \(u,v\) of \(Z^2-t\eta Z+1\) are
distinct and have modulus one. For \(w=u,v\) write
\[
  H=1-\eta X+X^2,\qquad
  A_w=1-twX,\qquad B_w=w(wX-t).
\]
Since \(B_w+XA_w=-twH\) and \(H\mid 1+X^r\), we obtain
\[
 C_w=\frac{A_w-X^{r-1}B_w}{H}
     =\frac{1+X^r}{H}A_w+twX^{r-1}.
\]
This polynomial has constant term one, degree \(r-2\) and
leading coefficient \(-w^2\). All its roots have modulus one.
Indeed
\[
        |B_w(X)|^2-|A_w(X)|^2=(1-t^2)(|X|^2-1)
\]
excludes a zero of the numerator both inside and outside the
unit circle.

The unramified twist of Steinberg with twisting value \(u\)
has central value \(u^2\), conductor exponent one and Euler
polynomial \(A_u\), by \cite[Proposition~3.6]{JL1970} and
the segment conductor formula in \S\ref{w45:boundedtable}.
Induce it with the \(r-2\) unramified unitary lines giving
\(C_v\), and interchange \(u,v\) for the other induction.
Since \(uv=1\), both central characters take the value
\((-1)^{r-1}\) at \(\varpi\). Yet
\[
                   A_u C_v-A_v C_u=t(v-u)X^{r-1}.
\]
Their numerator bounds both equal \(m-1\), so the images
coincide through \(r-2\). This works also when \(q=2\).

\medskip\noindent\textbf{The role of unitarity.}
If we retain the same central character but allow all
irreducible admissible generic representations, the cutoff
for \(m>0\) is unchanged. Its upper bound used no unitarity.
For \(m=0\) the sharp cutoff in this larger class is \(r-1\).
Consider
\[
       1+\varepsilon X^{r-1}+(-1)^r\omega(\varpi)X^r .
\]
At \(\varepsilon=0\) its roots are simple of modulus one.
For sufficiently small \(\varepsilon\) they stay in
\(q^{-1/2}<|X|<q^{1/2}\). The unramified characters with
these reciprocal roots as values at \(\varpi\) have pairwise
ratios different from \(|\cdot|^{\pm1}\). Their singleton
segments are unlinked, so normalized induction in Langlands
order is irreducible \cite[Lemma~A.7]{w45:LMloc} and generic
\cite[\S2.2.3]{w45:Hloc}. Varying \(\varepsilon\) leaves the
image unchanged through degree \(r-2\), as required.

\clearpage
\hypertarget{w45cmform}{}
\pdfbookmark[3]{Two even weights suffice}{km45cmform}
\noindent\textbf{Two even weights suffice.}

Let \(F\) be totally real. We now allow any integers \(k_v\ge1\)
and a finite order central character \(\omega\) of conductor dividing
\(\mathfrak n\), with \(\omega_v(-1)=(-1)^{k_v}\) at the real places.
We compute the desired systems by passing to a level
\(\mathfrak M\) divisible by \(\mathfrak n\). We shall use just one
auxiliary form of prescribed parity. All the spaces for which we
need a prior basis will have even weights at every place.

Put \(l_v=2\) for even \(k_v\) and \(l_v=3\) for odd \(k_v\).
Over \(K=F(i)\), choose one complex embedding above each real
place and prescribe
\[
        \lambda(z)=\prod_{v\mid\infty}
                       (z_v/|z_v|)^{l_v-1}.
\]
We extend this character at infinity to a unitary Hecke character
\(\theta\) of \(K\) with computable algebraic values on finite
ideles given by local units and uniformizers. First choose a
quadratic or trivial character of \(F\) with real signs
\((-1)^{l_v-1}\), by adjoining the square root of an element with
the required signs. Choose a conjugation-invariant integral
modulus in \(K\) divisible by its extended finite conductor and
large enough that no nontrivial root of unity of \(K\) is
congruent to one. For a unit \(u\) congruent to one,
\(u/\bar u\) is a root of unity, since it is an algebraic unit
of absolute value one at every embedding. Hence \(u=\bar u\).
On this real unit the product of the prescribed signs is one
by the quadratic character. Thus \(\lambda(u)=1\).

Modulo the corresponding finite ray units we may therefore
assign \(\lambda(\alpha)^{-1}\) to the finite idele of each
\(\alpha\in K^\times\). The quotient by this principal subgroup
is the finite ray class group. Lift generators of its cyclic
factors and take roots of the assigned values of their defining
powers. This gives the asserted extension by finite algebraic
operations, using positive square roots in the absolute values.

The nonzero angular exponents exclude factorization through the
norm. By Jacquet and Langlands \cite[\S12, Proposition~12.1]{JL1970}
the corresponding local inductions give a cusp form over \(F\).
The real factors have holomorphic lowest weights \(l_v\). The
central character \(\nu\) is the restriction of \(\theta\) times
the quadratic character of \(K/F\), hence has finite order by
the ray class argument above. At split primes we use the two
local characters. At a nonsplit prime \(v\), with \(w\) above it
and residue degree \(f\), the local Euler polynomial is one for
ramified \(\theta_w\) and otherwise
\(1-\theta_w(\varpi_w)X^f\), in the convention of the preceding
Whittaker formula. This follows by taking inertia invariants
and the Frobenius action in the induced representation. The
conductor exponent there is
\(v(\mathfrak d_{K/F})+f a(\theta_w)\) by the conductor formula
for induction, with \(\mathfrak d_{K/F}\) the relative discriminant.
At split places we add the two conductor exponents. We thus
obtain the conductor \(\mathfrak n_0\) and all Fourier coefficients
of the normalized newvector \(E_0\) by the preceding calculation.

We need a form nonzero on each narrow class component. Write
\(\delta=(\delta_v)_{v<\infty}\) for the finite idele generating
the different of \(F\) locally. For each representative \(t_i\)
choose \(\alpha_i\gg0\) in \(F\) with \(s_i=\alpha_i t_i\delta\)
integral everywhere at finite places. A sufficiently divisible
positive integer suffices. In the component \(a(t_i)\) the
coefficient of \(E_i=R(a(s_i^{-1}))E_0\) at \(\alpha_i\) is
\[
                  \prod_{v\mid\infty}\alpha_{i,v}^{l_v/2},
\]
since all the finite Whittaker arguments are the identity.
Here \(R\) denotes right translation. Take \(\mathfrak M\)
divisible by \(\mathfrak n\) and all \(\mathfrak n_0(s_i)\),
where \((s_i)\) denotes the ideal of \(s_i\). The oldvector calculation gives invariance under
\(K_1(\mathfrak M)\). We find an integral linear combination
\(E\) of the \(E_i\) nonzero at all the displayed coefficients
by avoiding finitely many proper linear hyperplanes. The
sum of the nonnegative integer coefficients need be no larger
than the number of components, by the last nonzero coordinate
argument in \S\ref{w45:regular-count}. The
holomorphic function of \(E\) is therefore not identically
zero on any component.

Write \(S(b,\chi)\) for the holomorphic cusp space at this
level. Compute the even-weight spaces
\[
 X=S(k+l,\omega\nu),\qquad G=S(2k,\omega^2).
\]
We seek \(x\in X\) and \(g\in G\) with
\[
                            x^2=E^2g .
\]
Compare these products through the Fourier cutoff at weight
\(2k+2l\) and level \(\mathfrak M\). No basis at that weight is
required. Each coefficient of a product is a finite sum by
positivity. The possible \(x\) form precisely the image of
\(S(k,\omega)\) under multiplication by \(E\). Indeed
\(x/E\) has square \(g\) off the zero set. In holomorphic
coordinates this quotient is locally bounded by the square
root of the modulus of the normalized \(g\). It extends
holomorphically across the zero set by removability.
Uniqueness gives the transformation law, and the adelic
quotient is bounded since its square is \(g\). Hence it is
cuspidal by the constant term argument above. Conversely
\(x=Ef\), \(g=f^2\) work for every \(f\in S(k,\omega)\).
Multiplication by \(E\) is injective since it is nonzero on
a dense open subset of each component. We thus obtain an
algebraic basis of the image by elimination, testing for
independent tuples up to \(\dim X\) and finding algebraic
witnesses of maximal size.

On each component scale the trace to be integral on its
exponent lattice. Find the least trace \(d_i\) in the support
of \(E\) there. The displayed nonzero coefficient gives a
search bound. To recover \(f\) through trace \(L\), solve
\(Ef=x\) through \(L+d_i\) for its coefficients through \(L\).
Larger traces cannot contribute. The system has a solution
by construction and its kernel is zero, since initial forms
multiply in the lattice group algebra, an integral domain.
Thus every required prefix is obtained by finite linear
algebra. The good operators and conductor test above now
recover exactly the systems at the initial level
\(\mathfrak n\), since enlarging the level preserves their
fixed vectors.
\begin{corollary}\label{w45:totallyreal}
Assume the hypotheses of Theorem~\ref{w45:decision}, the simultaneous real-sign formula and the inputs of this subsection. Over every totally real field, bounded code validity and exhaustive enumeration hold for all semisimple lists whose simple constituents have dimension at most two.
\end{corollary}

\begin{proof}
The scalar terms and the regular terms have already been treated. Lemma~\ref{w45:signs} forces every remaining simple to have the holomorphic lowest weights described above. The possible weights, levels and finite ray characters are bounded by the given data, and the procedure just proved recovers all their eigensystems. To restore the arithmetic weight let \(u_1,u_2\) be the centered Satake roots at a good prime and \(t_{\mathfrak p}\) the Hecke eigenvalue in the displayed normalization. Then
\[
 \operatorname{tr} V(\operatorname{Frob}_{\mathfrak p})
     =q^{w/2}\frac{u_1+u_2}{u_1u_2}
     =q^{w/2}\frac{t_{\mathfrak p}}
                     {\omega_{\mathfrak p}(\varpi_{\mathfrak p})}.
\]
The denominator matters for a nontrivial central character. Use the finite comparison and local recovery to remove duplicate systems and impose the actual conductor ceilings. Form sums with multiplicities, requiring the total conductor bounds. Every accepted system is genuine by (R), since the chosen weight restores integral infinity exponents. Conversely the sign argument and the computation of all the holomorphic spaces ensure that every required system occurs. Comparing the resulting finite list of codes finishes the decision.
\end{proof}

\clearpage
\section{Removing density}\label{w45:step1}\label{route:45:10}

Write \(G=\mathrm{GL}(V)\) over \(k=\overline{\mathbf Q}_\ell\). Let \(A\) be an absolutely semisimple continuous matrix representation of a profinite group, given over an effective finite extension \(E\) by uniform approximations on finite quotients. Here absolutely semisimple means semisimple after scalar extension, allowing arbitrary multiplicities. Suppose we can compute the dimensions of the fixed spaces in \(\operatorname{End}(V)\) and in each \(\operatorname{End}(P_d)\) defined below. Let \(D\subset G\) be a prescribed closed reductive subgroup given by algebraic equations over \(\overline{\mathbf Q}\) with the embedding of the coefficients fixed.

\begin{theorem}
We can decide whether \(A\) can be conjugated into \(D(k)\). We can produce one continuous matrix representative for each \(D(k)\)-conjugacy class of such reductions over a computable finite extension. The list is finite, possibly empty. The group \(D\) need not be connected if its identity component is reductive. All classifications here are geometric. We make no assertion of conjugacy over the original coefficient field.
\end{theorem}

The point is to use a finite amount of information about the unknown algebraic monodromy group \(H=\overline{A(\Gamma)}^{\mathrm{Zar}}\). We do not have to determine a degree bound for its equations. The unipotent radical of \(H^\circ\) acts trivially on every simple \(H\)-summand, since its nonzero fixed space in each summand is \(H\)-stable. Faithfulness makes that radical trivial. Thus taking invariants is exact, by complete reducibility in characteristic zero followed by averaging over the finite component group.

\subsection{A point with prescribed stabilizer}

Take \(P_d\) to be formal polynomials of total degree at most \(d\) in the matrix entries of \(X\) and an independent variable \(u\). Use the left action
\[
(g f)(X,u)= f(g^{-1}X,(\det g)u).
\]
For a closed subgroup \(L\) take \(d\) large enough to contain generators for its ideal in these coordinates, including \(u\det X-1\). The space of polynomials of degree at most \(d\) vanishing on \(L\) has stabilizer \(L\). Indeed its common zero set is \(L\) on the graph of the inverse determinant and left translation carries the zero set to \(gL\). For reductive \(L\) choose an \(L\)-equivariant projection \(w_L\) onto that space. Its stabilizer in \(W_d=\operatorname{End}(P_d)\) is exactly \(L\). All computations for a given algebraic \(L\) use polynomial elimination and linear systems, including equivariance modulo the ideal of \(L\). This construction works over either algebraically closed field. Set \(W=W_{d_D}\) and \(w=w_D\).

A dimension for \(U^A\) gives an effective basis of this fixed space for any of the indicated modules \(U\). Search finite quotient cells and rows of the operators \(A(\gamma)-1\) acting on \(U\) until the known rank is certified by a nonzero minor. Use actual points represented by compatible refinements of the selected nonempty cells. Such refinements are computable in the given finite quotient presentation. Their kernels now cut out exactly the fixed space by dimension. Solve using the certified pivot. Equivalently one can approximate the resulting kernel with interval bounds on that minor. This computation never requires an equality test on arbitrary computable coefficients.

\subsection{A positive certificate for containment}

We give the analytic step in detail. For the algebraic group facts on orbits, highest weights and pinned split groups we use \cite[Chapters~7, 22 and 23]{w45:Milne}. Let \(c\in U=W_e\) be algebraic, \(K=G_c\), \(T=\mathfrak g c\). Require a \(K\)-invariant complement \(N\) to \(T\) in \(U\). It suffices to exhibit an equivariant retraction onto \(T\), a linear condition. Choose any complement \(M\) to \(\mathfrak k\) in \(\mathfrak g\). Consider
\[
\Phi(Y,z)=(1+Y)(c+z),\qquad (Y,z)\in M\times N .
\]
The action on \(U\) is understood. The derivative at zero is the isomorphism \((Y,z)\mapsto Yc+z\). Compute a ball on which this map is injective, with computable inverse on a neighborhood of \(c\).

There is a second effective neighborhood of \(c\) with the following property. If \(b c\) belongs to it, then \(b c=(1+Y)c\) for a uniquely determined small \(Y\in M\). To see this let \(r=\dim M\) and choose \(r\) linear coordinates \(J\) invertible on \(T\). The orbit is open in its closure and smooth in characteristic zero. Compute equations of the closure by eliminating the matrix variables with inverse determinant. Select \(\dim U-r\) equations \(f\) with linearly independent differentials at \(c\). Then
\[
Y\longmapsto J((1+Y)c),\qquad u\longmapsto (Ju,f(u))
\]
have invertible derivatives at \(0\) and \(c\) respectively. Invert the first map at \(J(b c)\), and use injectivity of the second on a ball containing both points. Both satisfy \(f=0\). Shrinking the neighborhood makes \(Y\) as small as prescribed.

These effective inverse assertions follow directly by clearing local unit denominators or expanding their inverses geometrically. Translate and apply the inverse derivative so the linear part is the identity. On a sufficiently small closed ball the nonlinear remainder has Lipschitz constant at most \(|\ell|\), by the coefficient bounds for rational functions with denominator nonzero at the center. Search successive radii for this strict bound and iterate the resulting contraction for targets in the normalized ball. The same bounds hold over all finite extensions. In particular all neighborhoods can be chosen before knowing an extension in which the search succeeds.

Dovetail over finite extensions, dense computable invertible \(g\) and dense computable \(u\in U^A\) using the basis just constructed. Require \(g^{-1}u\) close enough to \(c\) to invert \(\Phi\). Write \(g^{-1}u=h(c+z)\) with \(h=1+X\), \(X\in M\). For
\[
b_\gamma=(gh)^{-1} A(\gamma)(gh)
\]
require uniformly that \(b_\gamma c\) is sufficiently close to \(c\), and require \(z\) sufficiently small. These are strict ball tests on a compact image with uniform finite approximations. They can be certified on finite partitions. We specify why they suffice.

Every \(b=b_\gamma\) fixes \(c+z\). Factor \(b=(1+Y)d\) with \(d\in K\) by the preceding orbit calculation. Then
\[
d z=(1+Y)^{-1}(c+z-bc)\in N.
\]
The action of \((1+Y)^{-1}\) on \(U\) is uniformly bounded on a computable small ball about zero in \(M\). Thus the two tests can be set so that \((Y,d z)\) and \((0,z)\) are in the injectivity ball of \(\Phi\). Their images coincide. Hence \(Y=0\) and \(b\in K\). This argument needs no bound on the distance of \(b\) from the identity. If some \(g_0\) conjugates \(A\) into \(K\), the exact choices \(g_0,u_0=g_0 c\) satisfy all the tests with zero errors. Compactness gives success also on an open neighborhood, so the search terminates in every positive case. A successful \(x=gh\) is a computable conjugator. Failure so far carries no negative information.

\subsection{Why an algebraic candidate suffices}

We recall the descent fact used only to prove termination. Every closed subgroup of \(G_k\) with reductive identity component is conjugate to the scalar extension of a subgroup over \(\overline{\mathbf Q}\). Here is an argument including components. Choose a pinned split model of the identity component over \(\overline{\mathbf Q}\) using the classification by root data. Choose representatives of the finite component group preserving the pinning by inner adjustment. Their actions are defined over \(\overline{\mathbf Q}\) by the based root datum, including the action on the central torus. Their products differ from the chosen representatives by central elements, since an inner automorphism preserving the pinning is trivial. These differences form a two-cocycle with coefficients in the center.

Modulo its torsion the group of points of this diagonalizable center is a rational vector space. Group cohomology in positive degree for a finite group on that space vanishes by averaging. In additive notation, for a two-cocycle \(a(s,t)\) take \(b(s)\) to be the average of \(a(s,t)\) over \(t\). The cocycle identity gives \(a(s,t)=b(s)+s b(t)-b(st)\). Lifting this correction makes all the differences torsion, hence algebraic. The componentwise product law now descends. To descend the given representation up to isomorphism, restrict each simple constituent to the identity component and pick a simple summand there. It descends by highest weights. Induce it back across the finite component group, a finite direct sum over cosets defined over \(\overline{\mathbf Q}\). By reciprocity and semisimplicity the required constituent occurs. Simple summands in a decomposition of this induction over \(\overline{\mathbf Q}\) stay simple over \(k\), for instance by the full matrix algebra criterion. Taking the original multiplicities descends the representation. Being a closed immersion descends by faithful flatness.

\subsection{A terminating test with negative answers}

Enumerate \(e\) and algebraic points \(c\in W_e\). Compute the algebraic stabilizer \(K\), its tangent and the complement test of \S10.2. Keep candidates passing that test and the two dimension tests
\[
\dim W^K=\dim W^A,\qquad
\dim\operatorname{End}(V)^K=\dim\operatorname{End}(V)^A .
\]
For each survivor run the positive containment procedure in parallel by dovetailing finite steps. The preceding descent and \S10.1 applied to \(H\) guarantee a successful candidate. No assertion that we can recognize the true monodromy group is needed. For the first success put \(H'=x^{-1}Hx\subseteq K\). Inclusion and the two equalities imply
\[
W^{H'}=W^K,\qquad Z_G(H')=Z_G(K)=C.
\]
The second equality uses the units of the commuting endomorphisms. We have obtained both spaces in one algebraic coordinate system. The candidate \(K\) can strictly contain \(H'\).

The remaining problem is algebraic over \(\overline{\mathbf Q}\). Compute
\[
S=\{g\in G:g w\in W^K\}.
\]
Its points are precisely those for which \(g^{-1}H'g\subset D\). Hence emptiness is decidable by elimination. On \(S\) take double cosets \(C g D\). They are exactly equivalence up to \(D\)-conjugacy of the representations \((xg)^{-1} A(xg)\). For example, equality of two such maps after a \(D\)-conjugation makes the quotient of the adjusted conjugators commute with every \(x^{-1}A(\gamma)x\).

To see finiteness, work over \(k\) on the reduced fixed locus \((G w)^{H'}\). At a point \(v\) its tangent embeds in \((T_v(G w))^{H'}\). The differential \(\mathfrak g\to T_v(G w)\) is surjective and \(H'\)-equivariant. Exactness of invariants shows that the differential from \(\operatorname{Lie} C\) already surjects onto this upper bound. Thus the smooth \(C\)-orbit has dimension equal to the tangent dimension of the fixed locus there. The locus is smooth there by the dimension criterion and that orbit is open there, since orbits are locally closed. Every orbit is open, hence there are finitely many by quasi-compactness. This proves finiteness of the double cosets even if we did not test reductivity of the accepted \(K\).

Pick algebraic points successively in the uncovered part of \(S\) by quantifier elimination over algebraically closed fields. Test coverage by the formula \(g=c_0 g_i d\) with \(c_0\in C,d\in D\) for some previously chosen \(g_i\). Each nonempty constructible remainder has an algebraic point and the test is unchanged by extension to \(k\). The process terminates. Combining the finitely many coefficient extensions gives all the promised matrices. This proves the theorem.

\section{Recovering the group itself}\label{w45:step2}

For the use of Frobenius tori with different input data in the case of abelian varieties, see \cite{w45:Zywina}. We strengthen \S10 when the source is arithmetic. Assume we have the same matrix and invariant-dimension data as in \S10 for the absolute Galois group of a number field. Assume also that outside a finite set we have unramifiedness and exact algebraic Frobenius polynomials compatible with the matrices via the chosen embedding. We use effective presentations of number fields and finite Galois quotients as in this chapter.

\begin{theorem}
One can compute a closed algebraic matrix group \(H_0\) over \(\overline{\mathbf Q}\) and a computable change of basis \(x\) over a finite local extension such that \(x^{-1}Hx=(H_0)_k\). The procedure uses no prior dimension, component count, defining degree or density bound for \(H\). In particular we can test density in the prescribed group for each reduction of \S10, compute its algebraic centralizer, and impose several simultaneous algebraic constraints on the same placement.
\end{theorem}

\subsection{A lower bound that eventually reaches the dimension}

Take all good Frobenius elements and their conjugates. For a matrix \(a\) in this set write \(s=a_s\) for its semisimple part and \(T_a\) for the identity component of the closure of the cyclic group generated by \(s\). These tori lie in \(H^\circ\) by Jordan decomposition. We claim
\[
\operatorname{Lie} H^\circ = \sum_a \operatorname{Lie} T_a .
\]

Write \(J\) for the closed subgroup generated by these connected tori. It is connected and normal in \(H\), since conjugation by the dense Galois image permutes the family. The vector space on the right is also stable under \(H\). Its dimension is the dimension of \(J\). Indeed a finite product of tori from the family is dominant onto \(J\). Choose a product of maximal image dimension. Its irreducible closure contains the identity and is stable under right multiplication by each torus, since appending that torus cannot increase dimension. Hence it is \(J\). By characteristic zero the product differential is surjective somewhere. On translation to the identity its image is a sum of conjugated torus Lie spaces, contained in the stated space. The reverse inclusion into \(\operatorname{Lie}J\) holds by construction.

There is one integer \(N\) such that \(s^N\in T_a\) for every \(a\). Indeed the eigenvalues of each \(a\) lie in a splitting field of degree at most \(n!\) over \(E\). The orders of roots of unity in all such local fields divide one integer, by the bound on the residue degrees for orders prime to \(\ell\) and the degrees of the local cyclotomic extensions for \(\ell\)-power orders. In a diagonalization, a character is trivial on \(T_a\) exactly when its value at \(s\) is torsion. This proves the assertion. The integer is used only in the proof.

The good conjugates are dense in the image in the profinite topology by Chebotarev, so those in \(H^\circ\) are Zariski dense there. In the connected reductive quotient \(H^\circ/J\) their \(N\)th powers are unipotent. The same is true of every point since the condition is closed. On a maximal torus this would make the \(N\)th power map trivial, hence that torus and then the quotient are trivial. Thus \(J=H^\circ\), proving the claim. This proof allows nonsemisimple Frobenius matrices and repeated eigenvalues.

\subsection{Computing the lower bounds}

For distinct algebraic roots \(\lambda_i\) compute the generalized eigenspace projectors \(p_i\) by the polynomial Chinese remainder theorem using their multiplicities. These are computable local matrices even if the unipotent part is unknown. The Lie space of \(T_a\) consists of
\[
\sum_i t_i p_i,\qquad \sum_i m_i t_i=0
\quad\text{whenever}\quad \prod_i\lambda_i^{m_i}\ \text{is torsion}.
\]
Indeed the diagonal coordinates here index the distinct eigenspaces. Laurent character relations define a diagonalizable subgroup, and saturation passes to its identity component.

We only need the rational span of the displayed relations. In a common number field put all roots in the group of units outside a computable finite set of places. Enumerate integer relations with torsion product by exact algebraic arithmetic. In parallel compute lower bounds for the real rank of the logarithmic columns of the roots at all archimedean places and all included finite places, by strict minor tests. The two ranks sum to the number of distinct roots. To see this directly, the logarithmic image is discrete because bounded logarithms bound denominators and all archimedean conjugates, permitting only finitely many elements in a fixed number field. The kernel is finite by the same argument applied to powers. A discrete subgroup of a finite-dimensional real vector space has rank equal to the dimension of its span. Hence we stop when the two lower bounds add to the required number. The rational nullspace calculation now gives a basis of the torus Lie space via the projectors.

Choose compatible primes above a good place in the tower of finite quotients to evaluate an arithmetic Frobenius on the unramified representation. If the auxiliary tower itself has ramification there, choose compatible lifts in the decomposition groups, using the Frobenius cosets modulo inertia. Equivalently one can use the tower unramified outside the specified set. Enumerate dense conjugators by compatible refinements. Every nonzero minor witnessing independence for an arbitrary finite list persists for some enumerated conjugators by continuity. Dovetail the searches and minor tests. This yields increasing certified lower bounds with eventual value \(\dim H\), without a test recognizing that the last increase has occurred.

\subsection{The stopping rule}

Run the search of \S10.4, retaining every successful containment and its conjugator. We may omit both dimension filters of \S10.4 here. For each such \(x^{-1}Hx\subset K\) compute the dimension and the geometric components of \(K\) by polynomial decomposition. Wait for the lower bound to reach \(\dim K\). Also require a point of the conjugated Galois image in every component of \(K\). For the latter enumerate dense elements and exclude all other components by strict nonvanishing tests on defining polynomials. Containment was proved first, so these tests certify membership. They work simultaneously on finitely many elements if all components are met.

Equal dimensions force \(x^{-1}H^\circ x=K^\circ\). Meeting every component forces equality of the full groups. Conversely an algebraic model of \(H\) occurs among the candidates by \S10.3 and its image meets every component by density. Its dimension is eventually attained by \S11.2. Thus some candidate terminates the procedure, proving the monodromy theorem. The induced finite component quotient is effective as well. On a finite quotient partition certify that each entire cell misses all but one component. This succeeds by compactness and gives the kernel field over which the algebraic monodromy is connected. An open subgroup contained in that kernel still has the same connected closure, by the finite coset cover.

\subsection{The arithmetic inputs in this chapter}

Assume (A), (B), (W), (R) and the comparisons in Theorem~\ref{w45:code}, uniformly in the auxiliary ranks and bounds used here. Start with its genuine bounded linear input. That theorem gives the matrices and exact good polynomials. For each requested tensor construction its semisimplicity follows from the reductivity of \(H\). The modules \(P_d,W_d\) and \(\operatorname{End}(V)\) use direct sums, tensor products, duals and direct summands. Their Hodge intervals follow by adding weights and taking negatives for duals. For example, if \(B=\max(|a|,|b|)\), then \([-2dnB,2dnB]\) suffices for \(W_d\). The support does not increase.

At a place of conductor ceiling \(c\) one may take \((\dim U)c\) for a derived module \(U\). For the Weil--Deligne description the codimension of the monodromy-kernel invariants and each positive-break integrand are at most \(\dim U\) times the corresponding original number. A zero original term means respectively trivial inertia with zero monodromy, or trivial action of the indicated ramification subgroup, and is preserved by the operations. We use the tensor compatibility also above \(\ell\). Equivalently compute the local derived conductors from the supplied linear local data. At good places the required traces are exact Laurent character evaluations on the original eigenvalues. Theorem~\ref{w45:code} on this genuine derived input yields its simple constituents. Count trivial factors using the separating rank-one code with common bounds including the trivial character. This supplies the fixed dimensions. No decision on arbitrary candidate arithmetic strings has been invoked.

Consequently the original finite linear observations compute the monodromy group and the finite list of reductions. They compute each good semisimple class in a split connected \(D\) by the following finite calculation. Assign the known eigenvalues in all ways to the weights of a split maximal torus, with multiplicity. The weights generate the character lattice by faithfulness, so each consistent assignment determines one point. Divide by the Weyl group. Characters of irreducible representations separate these orbits since they span the Weyl invariant Laurent polynomials. Choose a finite separating family and evaluate it to increasing precision on the recovered matrix. Character values are unchanged by passing to the semisimple part. Separation among the algebraic lists therefore identifies the required orbit. For any placement one can decide density by comparing its algebraic image group with \(D\). If there is a dense placement in a connected \(D\), the normalizer acts on the list by conjugation. With only inner actions one recovers uniqueness. Without a marking, a list can be essential. For instance a line and its inverse, distinct as characters, in the two diagonal positions of \(\mathbf G_m\hookrightarrow\mathrm{GL}_2\) give two distinct torus maps with identical linear data.

\emph{Application to exceptional groups.} With effective faithful embeddings this applies to all five split exceptional types and to prescribed embedded reductive subgroups. The test for a simultaneous placement inside several specified closed subgroups is just the containment formula for \(H_0\) with the same conjugator in each formula. In particular we can distinguish dense from proper images, test containment in each standard Levi up to conjugacy and compute the geometric centralizer and its components for a chosen parameter. These tests use a linear input known to be genuine. Automorphic occurrence, multiplicity, comparison at the coefficient prime and construction of packet vectors require their own theorems. This changes the arithmetic access to the cases covered by such theorems. The occurrence questions of Part~VIII are separate.

\section{A simultaneous local calculation}\label{w45:step3}

We separate an algebraic fact, a calculation on the Galois side and a change of coefficient prime. The first treats all entries in one conjugacy problem, including the nilpotent operator.

\subsection{Finite intersections of orbits}

\begin{lemma}
Let \(D\subset G=\mathrm{GL}(V)\) be reductive in characteristic zero. In the simultaneous conjugation action on \(G^a\times\mathfrak g^b\), any \(G\)-orbit meets \(Y=D^a\times\mathfrak d^b\) in finitely many \(D\)-orbits. Each is both open and closed in the intersection. No semisimplicity of the tuple is required.
\end{lemma}

At a point \(y\) of the intersection take a \(D\)-stable splitting \(\mathfrak g=\mathfrak d\oplus L\). Right translate each group tangent to the identity. The orbit differential sends \(X\) to the entries
\[
X-\operatorname{Ad}(y_i)X,\qquad [X,y_j].
\]
Both operations preserve the splitting because the second differentiates the \(D\)-action. Thus a tangent to the \(G\)-orbit lying in \(T_y Y\) is already a tangent to the \(D\)-orbit, by discarding the \(L\)-component. The tangent to the reduced intersection lies between these two equal spaces. The same smoothness and openness argument as in \S10.4 gives the result, including relative closedness by taking the union of all other orbits.

Given an exact algebraic \(G\)-representative, enumerate the orbits by elimination as in \S10.4. Compute the ideal of each orbit closure in the ambient variety. A computable local tuple promised to lie in the intersection selects its orbit by exhibiting nonvanishing of some equation for each other closure. Relative closedness is what makes the test terminate. This works even if the \(G\)-orbit itself is not closed. It also gives a test for when the linear data alone determine the \(D\)-class.

\subsection{Effective access to inertia away from the coefficient prime}

Suppose \(v\nmid\ell\). Work with a continuous geometric semisimple global system given by the compatible finite matrices of this chapter. Fix a compatible decomposition place, arithmetic Frobenius \(\phi\), and a generator for the \(\ell\)-primary tame coordinate \(t_\ell\) on inertia \(I\). Take a tame lift \(\tau\) with coordinate one. These choices are effective by adjoining prime-to-residue-characteristic roots of a uniformizer and the appropriate roots of unity in the finite quotient computations. At each step compute decomposition and inertia groups by prime arithmetic. The images of local inertia on every finite quotient are the corresponding inertia groups. For Frobenius lift through the cosets of inertia, and for \(\tau\) through the compatible tame conditions. Equivalently search finite levels using these surjections, including the tame extensions when refining. A local uniformizer can be chosen from the number field by approximation.

Use the usual monodromy theorem in the normalization \(r(\phi) N r(\phi)^{-1}=q_v N\), with \(t_\ell(\phi)=0\) by choice of splitting. Compute an integer \(M\) killing every possible root of unity in degree at most \(n!\) over \(E\), as in \S11.1. The prime-to-\(\ell\) part can use the least common multiple of \(\ell^f-1\) for \(f\le n![E:\mathbf Q_\ell]\), and for the other part use the largest \(\ell^j\) with \(\varphi(\ell^j)\le n![E:\mathbf Q_\ell]\). Inertia is quasi-unipotent. Thus
\[
N=M^{-1}\log(A(\tau)^M),\qquad
r(i)=A(i)\exp(-t_\ell(i)N),\qquad r(\phi)=A(\phi).
\]
Logarithm and exponential here are finite polynomials on the unipotent and nilpotent arguments. These formulas follow since the finite inertia part commutes with \(N\) and has exponent dividing \(M\). If \(A\) takes values in \(D\), the unipotent powers lie in \(D\) and their polynomial one-parameter subgroup lies in \(D\) by density of the integers in the affine line for the Zariski topology. Hence \(N\in\mathfrak d\) and the corrected matrices belong to \(D\).

Compute a finite quotient through which \(r(I)\) factors. Search for a depth at which the corrected matrices on the inertia kernel belong uniformly to a sufficiently small ball about \(1\), for example \(\|r(i)-1\|<|\ell|^2\) in the maximum entry norm. The finite approximations to \(A,t_\ell,N\) make this an open test on a compact domain and continuity gives success. The ball is torsion free by the convergent logarithm and exponential. Hence the corrected inertia kernel is trivial in the image. Keep a representative for every element of the finite inertia quotient and the automorphism induced by \(\phi\) there. This is an effective treatment of finite wild inertia as well. No bound on its depth from the residue characteristic is assumed.

For precision in choosing \(\tau\), if the image of inertia on a finite quotient has order with \(\ell\)-part \(\ell^s\), the tame coordinate of its kernel is exactly \(\ell^s\mathbf Z_\ell\). Indeed wild inertia is pro-residue-characteristic and tame inertia is procyclic away from that characteristic. Thus a finite inertia element admits a lift of coordinate one exactly when its coordinate agrees modulo \(\ell^s\). Compute the comparison by passing to the compositum with the corresponding radical and roots of unity. Enforce this full condition at each depth. This prevents a greedy choice that ceases to lift later.

\subsection{A linear orbit without a local inverse}

Here use the exact good data, simple decomposition and global matrices of this chapter, along with the three statements on weights, semisimplicity and integrality in \cite[Theorems~1.1--1.3]{w45:ATCV}. We treat those statements as additional imports. We use the algebraic comparison and field compatibility in (R) for full finite local pairs. The following recovery argument uses no algorithm for local Langlands inversion.

Work one global simple of weight \(w\) at a time. The full characteristic polynomial of \(F=A(\phi)\) is computable exactly. Indeed conjugating the comparison transports the local pair, including the characteristic polynomial at the chosen Frobenius lift. The bounded orbit of the good table in the degree lemma of this chapter bounds the orbit of this polynomial as well, by strong multiplicity one and local compatibility. With Hodge interval \([a,b]\), ATC V gives integrality after scaling roots by \(q_v^{-a}\), and all scaled conjugates have modulus at most \(q_v^{b-a}\). For a coefficient of degree index \(j\) use the bound \(\binom{n}{j}q_v^{(b-a)j}\). Enumerate all algebraic integers with the resulting degree and conjugate bounds by bounding the elementary coefficients of their monic minimal polynomials. Approximation of the actual matrix polynomial singles out the correct element of this finite list in the chosen local embedding. ATC V supplies semisimplicity of \(F\) here.

Now list the possible algebraic pairs of the finite inertia action and \(F\) with this characteristic polynomial. There are finitely many linear classes. If \(u\) is the order of the induced inertia automorphism, \(F^u\) centralizes inertia. On each \(F^u\)-eigenspace divide \(F\) by a chosen \(u\)th root of the eigenvalue. This gives a representation of the finite semidirect product of the inertia quotient by the cyclic group of order \(u\). Compute all such representations up to isomorphism by finite group decomposition, retain the prescribed polynomial and assemble the spaces. Distinct classes can be selected by the traces of the finite group elements on these eigenspaces using the polynomial spectral projectors of \(F^u\). All potential traces are algebraic on a finite list, so strict separations suffice. This avoids any equality test for a pair of arbitrary local matrices.

Let \(V_j\) be the sum of the \(F\)-eigenspaces whose eigenvalues have complex absolute value \(q_v^{(w-j)/2}\). These spaces are stable under inertia by the formula with \(F^u\). They split the monodromy filtration by weight--monodromy, since the grades have disjoint radii and \(F\) is semisimple. Consequently the true nilpotent satisfies
\[
N V_j\subset V_{j-2},\quad N^j:V_j\xrightarrow{\ \sim\ }V_{-j}\quad(j\ge0),
\qquad FN=q_v NF,\quad [N,r(I)]=0.
\]
These are finite algebraic conditions, so an algebraic solution exists by elimination. Only the finitely many occupied grades and their opposites need testing.

All solutions are conjugate by the centralizer of the selected pair. Indeed for \(j\ge0\) let \(P_j=\ker(N^{j+1}|V_j)\). Then \(V_j=P_j\oplus N V_{j+2}\), since \(N^{j+1}\) carries the second space isomorphically onto \(V_{-j-2}\). As a Weil module \(N V_{j+2}\) is the prescribed degree twist of \(V_{j+2}\). Thus the semisimple Weil module \(P_j\) is determined up to isomorphism by subtraction, using the finite group splitting above. The strings \(N^a P_j\) for \(0\le a\le j\) give the entire space, by successive decomposition in nonnegative grades and the isomorphisms to negative grades. An intertwiner on each primitive space extends along its whole string, giving simultaneous conjugacy. Assemble the answers over the global simples. This recovers the exact algebraic linear orbit including monodromy even with overlapping weights in their sum.

\subsection{What the local calculation supplies}

For any one global placement into \(D\), \S12.2 computes a local tuple. Use a common refinement of the finite inertia quotients in \S12.2 and \S12.3. Apply \S12.1 to the algebraic linear orbit just recovered, with group entries for inertia and Frobenius and a Lie entry for \(N\). This determines the exact geometric \(D\)-class of the entire pair at every \(v\nmid\ell\) for that placement. All entries use the same conjugation. In particular for a given algebraic representation of \(D\) the usual finite linear Euler factors and conductor calculations can be performed on that representative.

For the \emph{linear} answer at a place above \(\ell\) change to a different coefficient prime. Use the same comparisons in (R), preserving the full local pairs and giving the companion with the same bounded Hodge interval and Artin--Deligne conductors. Enlarge the finite support by the new coefficient places. The exact common good polynomials supply its finite code. The place in question now falls under \S12.3. This argument is for compatible linear systems. To transport a chosen \(D\)-class above \(\ell\) it suffices that the computed list in \S12.1 be a singleton and that a compatible reduction of the local pair exists. More generally one needs a marked comparison or an independent way to choose among the classes. The comparison of linear companions by itself provides no such choice.

\subsection{Which local inversions does the arithmetic construction require?}\label{w45:substitute}

The preceding linear calculation lets us change the hypotheses of Theorem~\ref{w45:code}. We strengthen the spectral input and use the all-place assertions of Part~V. The order of reconstruction matters, since we need the global matrices before we can apply \S12.2. We give the argument for arithmetic inputs, where centering eliminates all radial shifts at infinity.

Write \((\mathrm A^+)\) for (A) with the following requirements. At every product of principal finite levels, every full maximal compact type at infinity and every energy ceiling, the search contains the \emph{entire} supremum-one sphere in each permitted centered cuspidal copy at that level and type. Its projection to vectors consists precisely of these spheres. We have the operations of (A), evaluation uniformly on compact sets, effective compact averaging, full compact type projections and integration against compactly supported smooth tests with their derivatives. We require these operations uniformly, including on translated vectors and on finite unions of windows. We use the positive Laplacian convention
\[
     \Delta=-\Omega_{\mathfrak g}+2\kappa_\tau
\]
on the full type \(\tau\), where \(\Omega_{\mathfrak g}\) is the Casimir for the invariant form on the norm-one Lie algebra and \(\kappa_\tau\ge0\) is the positive compact Casimir scalar. The identity follows by separating an orthonormal basis into compact and noncompact directions, with negative and positive signs respectively in the invariant form. We take these normalizations and the corresponding type and infinitesimal character calculations to be effective.

\begin{proposition}\label{w45:substitution}
For the genuine inputs of Theorem~\ref{w45:code} we may replace (A) and (B) by \((\mathrm A^+)\), the classical representation-theoretic inputs specified below and the three assertions of \cite[Theorems~1.1--1.3]{w45:ATCV}. We retain (W), (R) and the comparisons of full local pairs for changes of coefficient prime. The conclusion includes the reverse construction from the weights and nonzero continuous generating vectors in individual centered copies, given by effective evaluation on compact sets with the averaging operations above.
\end{proposition}

\begin{proof}
We use cuspidal multiplicity one and strong multiplicity one, admissibility, the restricted tensor product decomposition and genericity of cuspidal factors. At finite places we use the newform theorem in the convention of \cite[\S2]{w45:Miyauchi}, with conductor compatibility in (R). At infinity we use the classical archimedean correspondence, full normalized induction of tempered blocks \cite[Theorem~3.1]{w45:BR}, compact Frobenius reciprocity and the Harish-Chandra isomorphism. We spell out the computations needed from these inputs.

\emph{Covering windows.}
By (R) the character \(z^h\bar z^{w-h}\) on \(\mathbf C^\times\) becomes
\((z/|z|)^{2h-w}\) after centering, since \(|z|_{\mathbf C}=z\bar z\). Thus all radial shifts vanish. At a complex place the blocks are angular characters of integral weights \(k=2h-w\). At a real place the blocks are \(1,\operatorname{sgn}\) and discrete series with least absolute rotation weight \(k+1\), where \(k>0\) and the two angular weights are \(k,-k\). This gives finite menus including repetitions. To find an occurring type, restrict the induction to the maximal compact group and enumerate its irreducible types by highest weights, including the extensions to the full orthogonal group. Branching to the compact Levi detects occurrence. This is finite character arithmetic for each proposed type, since only finitely many of the discrete series weights \(k+1,k+3,\ldots\) can occur in its restriction. Some type occurs. The infinitesimal character and compact Casimir give an energy ceiling. At finite places the principal subgroup at the conductor ceiling fixes the new line. These windows suffice for the count in Lemma~\ref{w45:degree}.

\emph{Good polynomials and individual copies.}
The degree and height bounds, finite comparison and finite quotient trees of \S\S4--5 now give all good polynomials. Separate the weights and center the roots as in \S5. On a vector in a window the good spherical eigenvalues are computable. Apply the normalized finite coset sums and divide their evaluations by a nonzero evaluation of the vector, found by strict search. This computes the spherical polynomials by the Satake isomorphism. The action off the norm-one group is extended trivially on the common positive center.

At each weight try the finitely many lists of ranks and positive multiplicities of distinct centered classes whose weighted sum of ranks is the rank at that weight. Identify lists differing by permutation. Require the good polynomial products to agree outside the omitted set. Impose the translated orthogonality constraints of \S\ref{w45:inputs} between distinct entries of the same rank. These are closed searches. Strong multiplicity one for isobaric sums and existence leave just one list of ranks and multiplicities, so exclusion of the others terminates. The unordered list of individual good systems is likewise a unique image. To obtain separate names, use finitely many good coordinates and disjoint closed rational boxes with positive gaps, one box for each distinct point. Search until every surviving tuple admits a bijection to the boxes with all points in their interiors. This is a finite open cover test, and distinctness ensures success. Imposing the resulting closed boxes identifies the individual systems. This step uses no positive census.

\emph{Changing type or level.}
Restrict the source windows by the good data of one such system, and call the resulting nonempty search \(U\). All its vectors belong to one copy \(\pi\). For a principal level \(J\) and full type \(\tau'\), let \(W=\pi^J[\tau']\) and write \(P\) for its averaging projection in \(\pi\). If \(M\) bounds the source energies, the target energy is at most \(M+2\kappa_{\tau'}\), since \(\Omega_{\mathfrak g}\) acts by the same scalar throughout \(\pi\). Enlarge the omissions by the support of \(J\). The target search with these good data and a strict rational enlargement of this ceiling gives precisely the supremum-one sphere of \(W\), possibly empty.

For each \(d\ge1\) run two searches together. Exclusion of an orthogonal \(d\)-tuple on the target sphere proves \(\dim W<d\). To prove \(\dim W\ge d\), cover \(U\) by the open conditions
\[
       \det\bigl((P R(g_j)u)(x_i)\bigr)_{i,j=1}^d\ne0
\]
for translates \(g_j\) and evaluation points \(x_i\) in effective dense sets. Every source vector is cyclic, so its projected translates span the finite-dimensional target. Evaluations separate continuous functions. Continuity allows us to use dense sets for both the translates and the evaluations. Consequently this cover succeeds whenever the lower bound holds, and nonemptiness of \(U\) makes success conclusive. The first \(d\) giving the upper alternative determines the dimension. For a positive dimension choose that many evaluations with no common zero on the target sphere by compact exclusion. For each coordinate set the other evaluations to zero and require that coordinate to be real and nonnegative. The evaluation isomorphism and supremum normalization give a unique vector, hence a computable basis. Applying the dimension test to each source level and type finds at least one nonzero space, so we can produce generating vectors. Selecting a single representative per class in (A) would not justify the upper dimension test.

\emph{Infinity parameters.}
On a resulting nonzero vector read central differential operators by pairing against a smooth compactly supported test with nonzero pairing and moving the derivatives onto the test. Such a test can be found in local charts. Extend trivially in the omitted scalar direction. The Harish-Chandra isomorphism gives the elementary symmetric functions of the infinitesimal character, using the shift by half the sum of positive roots. One can find the corresponding central operators by linear algebra in the filtered enveloping algebra, imposing commutation with a Lie algebra basis and prescribing the shifted Cartan projection. In the chosen complex embedding the two ordered factors have entries \(k/2,-k/2\), respectively, for each complex block. The first multiset already determines the angular weights. At a real place the entries are zero on lines and \(k/2,-k/2\) on discrete blocks. In rank \(r\) these elementary symmetric functions lie in \(2^{-r}\mathbf Z\). We can therefore recover them by rounding and factor the resulting monic polynomials exactly. This determines every block except the signs on the real lines.

At a real place keep nonzero types and level at the other places and find the least \(j\) for which \(\operatorname{Sym}^j\mathbf C^r\) has a constituent occurring in the restriction to \(\mathrm O(r)\), by the two searches. Compact Frobenius reciprocity gives
\[
        j=\#\{\text{sign lines}\}+\sum_{\text{discrete blocks}}(k+1).
\]
Indeed a symmetric power on the compact Levi splits over all allocations of the degree to the blocks. The least possible degrees on a trivial line, a sign line and a discrete block are respectively \(0,1,k+1\), and they can all be attained together. All the lines have the same radial shift zero. Their sign count therefore completes the local list.

\emph{Global matrices and finite places.}
Recover the individual good polynomials exactly by the height bound of \S4 after undoing the centering. They suffice for the simple trees of \S5 and hence for the global semisimple matrices. Apply \S\S12.2--12.3 to each simple. For \(v\mid\ell\) first repeat the construction through the matrix step at another coefficient prime as in \S12.4. Thus we obtain the full finite linear pairs without calling an algorithm for inversion of the finite local correspondence.

For the reverse direction, average a supplied nonzero vector over shrinking principal levels and project to full compact types until some evaluation is nonzero. Compact Fourier completeness and continuity guarantee success. This supplies good polynomials off the level support, and pairing with a compact test as above gives a source energy ceiling. We can now apply the two searches and read the infinity data, hence the Hodge bounds after restoring the weight. At a finite place of the level support keep nonzero choices of types and levels elsewhere. For each depth \(e\ge0\) first obtain a basis at principal depth \(e\), then average over the integral subgroup with last row congruent to \((0,\ldots,0,1)\) modulo the \(e\)-th power of the maximal ideal. At depth zero use the full integral subgroup. The average is an idempotent on the known space, so rounding its trace decides whether its image is nonzero. The first successful depth is the conductor exponent by the newform theorem. Outside the support the exponent is zero. We now have bounds and good data for the original code, completing the reverse construction.
\end{proof}

This substitution concerns reconstruction on genuine arithmetic
inputs. For the compact exclusions in Corollary~\ref{w45:one}
and the validity arguments we need the wider domain of (B).
We supply that inverse separately in
\S\S\ref{w45:finite-trace}--\ref{w45:archfinite}.

\section{Label lists of local width at most one}\label{w45:step4}

We return to the decision problem. Fix the arithmetic bounds of this chapter. For each allowed simple constituent and each embedding, require the largest and smallest Hodge--Tate labels to differ by at most one. We allow a finite menu of such patterns. The pair of adjacent integers can vary with the embedding and with the constituent.

\begin{theorem}
Under the trace-code hypotheses, the effective arithmetic of algebraic Hecke characters, the effective enumeration and point counts below, and the Tate-module assertion of \cite[Theorem~1.1]{w45:ATCXVII}, validity of a finite code in this family is decidable over every number field, in arbitrary rank. We can enumerate the entire bounded family with a stopping rule. The positive search does not require the positive spectral census (C).
\end{theorem}

The extra realization hypothesis says that an irreducible geometric system whose union of labels over all embeddings is exactly \(\{0,1\}\) is a summand of the scalar extension of the rational Tate module of an abelian variety over its own field. We use only existence.

\subsection{Correcting different embeddings with one line}

Let \(V\) be a prospective simple of weight \(w\), let \(L=F(i)\) and let \(M\) be its largest CM subfield, where we take the subfield in \(L\). By the field law of (R) the pulled back lists on \(L\) depend only on the restriction to \(M\). Write them as \(H_\tau\) for embeddings of \(M\). We have \(H_{\bar\tau}=w-H_\tau\). Choose one embedding from each pair and put
\[
k_\tau=-\min H_\tau,\qquad k_{\bar\tau}=1-w-k_\tau .
\]
Both corrected lists lie in \(\{0,1\}\). In particular a scalar list gives zeros on one side and ones on the other.

Construct an algebraic Hecke character on \(M\) with infinity factors \(z^{k_\tau}\bar z^{k_{\bar\tau}}\). To give an explicit modulus, choose a prime where reduction separates the roots of unity of \(M\), and include it and its conjugate. For a unit \(u\) congruent to one there, \(u/\bar u\) is a root of unity by the CM unit property and reduces to one. Hence \(u\) is real. The product at infinity is now the norm of \(u\) from the maximal real subfield to \(\mathbf Q\) raised to \(1-w\). Include an odd rational prime modulus as well, forcing that norm to be positive on the congruence kernel. Extend the inverse character on the residue image of the units to the finite residue group. Give diagonal principal ideles value one. The resulting character extends over the finite ideal class quotient by elementary divisors and root extraction on the power relations of class representatives. All required values are effective. By rank-one reciprocity obtain the corresponding geometric line and restrict it to \(L\). Denote it by \(\eta\). Its weight is \(1-w\).

\subsection{Ordinary induction and the positive search}

Every simple \(U\) of \(V|_{\Gamma_L}\) has weight \(w\) by the residue-degree formula at good primes. The restriction is semisimple, since the sum of its simple submodules is nonzero and stable under \(\Gamma_F\) by normality. Thus \(U\otimes\eta\) has weight one. Its labels are in \(\{0,1\}\) and have mean \(1/2\) by (W), so both occur globally, even if the restriction splits. By the realization hypothesis and Frobenius reciprocity there is an abelian variety \(B/L\) with
\[
 V\ \hookrightarrow\ \operatorname{Ind}_{\Gamma_L}^{\Gamma_F}
             (V_\ell B\otimes\eta^{-1})
\]
after scalar extension. Here \(\Gamma_K\) denotes the absolute Galois group of \(K\). Ordinary induction of a single witness suffices.

Enumerate projective equations for abelian varieties over \(L\) with group laws and certificates of smoothness, connectedness and good spread away from a finite set. Include all finite presentations, using affine covers to verify the identities. One may compute the good polynomials by counting points over residue extensions and separating the cohomological degrees by the Weil weights, taking the dual of degree one in our arithmetic convention. The ranks and cohomological degree bounds for this computation also follow from the dimension of the variety. Use the genuine input procedure on each induced system after semisimplification. For an initial conductor bound we may use the integral Tate lattice and the effective local field bounds for its finite reductions, as detailed below. The Hodge interval follows by shifting \([0,1]\) by the inverse line labels and taking the union over embeddings above a given embedding. At a good prime each Frobenius cycle of length \(f\) contributes the polynomial upstairs for the twisted system with \(X\) replaced by \(X^f\).

For clarity on the conductor bound, first enlarge the known support by the ramification of the line and of \(L/F\) and the coefficient places. A coefficient field for the induced matrices comes from that of the line, since the Tate module has rational coefficients. At a place not dividing \(\ell\), wild inertia injects on its finite image after reduction on a stable lattice, because the congruence kernel is pro-\(\ell\). Bound the last positive break using the finitely many local Galois extensions of degree up to the order of the residual linear group, and allow the whole dimension for the tame and monodromy term. At a coefficient place use the same argument with a second coefficient prime different from the residue characteristic. The algebraic line has its companion by class field theory and Tate modules have the same good polynomials by point counting. The full local compatibility in (R) and strong multiplicity one identify the Artin--Deligne conductor after this change. This bounds all conductors before decoding. Finite-index induction preserves geometricity, and restriction to a common normal subgroup followed by averaging gives semisimplicity for induction of a semisimple source.

Filter only after taking simple constituents. Form all permitted sums with repetitions, testing the original total conductors, support and label patterns. At an original observation prime omitted in an auxiliary presentation, use the recovered unramified matrices and the original height bound. A matching finite code is a positive certificate. In parallel run the compact exclusion argument with exactly the same patterns and bounds. The induction argument guarantees a positive witness for every valid string, and the compact test terminates on every invalid one. Running the decision over the finite alphabet proves the theorem.

This includes the mixed rank-two lists with local gaps zero and one. For a pair with a gap of two or more, a scalar twist preserves that gap at every extended embedding. Thus this particular reduction to degree one cannot suffice for that pair.

\section{A finite test in dimension seven}\label{w45:seven}
In \hyperlink{work28}{Chapter~28} we began with a parameter in
the group of type \(G_2\). We now ask how to recognize such a
parameter from the linear representation alone. The answer also
removes the local ambiguity of \S12 for this group. We first
work independently of the arithmetic comparison.

Let \(E\) be a semisimple seven-dimensional representation of any group \(\Gamma\) over an algebraically closed field of characteristic zero. Write \(D=G_2\) in its natural representation. A reduction is a change of basis putting the entire image in \(D\). We write \(1\) for the trivial line and use juxtaposition for tensor products of characters and for twists. All equalities of representations below are isomorphisms, with multiplicities.

\begin{theorem}\label{w45:gtest} A reduction exists precisely when \(E\) admits a nondegenerate invariant symmetric form, has determinant one, satisfies
\[
                \Lambda^3 E\simeq E\oplus\operatorname{Sym}^2 E,
\]
and neither of the following two obstructions occurs.

\emph{Seven lines.} The summands of \(E\) are the seven distinct nontrivial characters of a character group of order eight and exponent four. To check this, adjoin \(1\) to the list, test closure under pairwise products and check the orders. The group is then \(C_4\times C_2\).

\emph{A plane and its dual.} There is a decomposition
\[
             E=P\oplus P^\vee\oplus c\oplus H,\qquad
             \dim P=\dim H=2,\quad c=\det P=\det H,\quad c^2=1
\]
with \(P\) simple. If \(c\ne 1\) require \(Pc\not\simeq P\). Require also one of the following alternatives for \(H\).

\begin{itemize}
\item It is a sum of two lines, neither in \(\{1,c\}\). Repetitions are allowed.
\item It is simple, \(c\ne 1\) and \(Hc\simeq H\).
\end{itemize}
\end{theorem}

All the tests use finitely many constituent lists, equalities and products. To recognize the symmetric form, pair non-self-dual simples with their duals in equal multiplicities. A self-dual simple has a unique invariant line in its tensor square, in either the symmetric or the exterior square. In the latter case its multiplicity must be even. These rules are necessary by Schur's lemma and sufficient by pairing the multiplicity spaces. After the determinant test the only operation above degree two on the whole seven-space is its third exterior power. No image order or connectedness test occurs.

\subsection{The determinant obstruction}

Put \(K=\ker c\) in the plane test. If \(c\ne 1\), an irreducible \(X\) restricts semisimply to \(K\). Indeed the translates of a simple \(K\)-submodule span \(X\) and are again simple. The splitting of the index-two permutation representation, or the two conjugation eigenspaces on the endomorphisms, gives
\[
 \dim\operatorname{End}_K X
       =1+\dim\operatorname{Hom}_{\Gamma}(X,Xc).
\]
It follows that \(P|_K=Q\) is simple with determinant one. Thus \(Q^\vee\simeq Q\). In the simple alternative for \(H\) the restriction has endomorphism dimension two. It splits into two distinct lines whose product is trivial, so neither line is trivial. In the other alternative a line becomes trivial on \(K\) exactly when it belongs to \(\{1,c\}\). The same conclusions hold directly for \(c=1\). In all cases
\[
           E|_K=1\oplus Q^{\oplus2}\oplus\chi\oplus\chi^{-1},
           \qquad \chi\ne 1.
\]

Suppose there were a reduction. The fixed line for \(K\) must be nonisotropic for the invariant form, since none of the remaining simple summands can pair with it. The stabilizer in \(D\) of a nonisotropic vector acts on its perpendicular space as \(W\oplus W^\vee\) with \(\dim W=3\) and \(\det W=1\).

For clarity, realize \(D\) as the automorphisms of the split octonions and \(E\) as the trace-zero space. After scaling we may take the vector to the diagonal element with entries \(1,-1\) in the Zorn matrix model by \cite[Lemma~4.4]{w45:KS}, since the trace and norm agree. Its stabilizer fixes the two diagonal idempotents. Left and right multiplication by them distinguish the two off-diagonal three-spaces. Their product pairs them perfectly. Multiplying two upper entries gives the lower cross product, whose pairing with a third upper entry is a volume form, up to sign. The stabilizer therefore acts dually on the two spaces and preserves the volume form.

Removing the fixed line now forces \(W\) to be \(Q\) plus one of the two characters. Its determinant would be \(\chi\) or \(\chi^{-1}\), a contradiction even when the two coincide. This proves the plane obstruction without any classification of the image.

\subsection{Exhaustion of the exceptional cases}

We use \cite[Propositions~4.4 and 4.16 and Theorem~4.18]{w28:Ch}. In characteristic zero semisimplicity of \(E\) gives the requisite condition (S). In the special orthogonal group the exterior-power identity in Theorem~\ref{w45:gtest} is equivalent to the characteristic polynomial condition of that classification. A reduction implies both conditions. The classification gives mutually exclusive alternatives (a) through (d), with (a) the desired reduction.

\emph{Case (c).} The seven lines give precisely this exception. Indeed the image lies in the dual of their group. A proper subgroup of that dual would be annihilated by a nonidentity character, contrary to having distinct characters on the source. Conversely the module of (c) has exactly the stated list. This also supplies a counterexample to the exterior-power test alone.

\emph{Case (b).} Use \cite[Proposition~4.12 and Remark~4.13]{w28:Ch}. For \(\mathrm{GL}_2(\mathbf F_3)\) the action is \(P\oplus P^\vee\oplus c\oplus H\), where \(c\) is the sign of the induced permutation on the four projective points. Both planes are simple with determinant \(c\), and \(Pc=P^\vee\not\simeq P\) while \(Hc=H\). On \(\mathrm{SL}_2(\mathbf F_3)\) the plane \(P\) stays simple, \(c\) becomes trivial and \(H\) splits into the two nontrivial cubic characters. These are the two alternatives in the plane test.

\emph{Case (d).} Write \(P\) for the natural plane of the nonabelian group \(S\) of orthogonal similitudes in \cite[\S4.6 and Proposition~4.7]{w28:Ch}. Its multiplier \(\eta\) has order two. Put \(c=\det P\), so \(c^2=1\). The seven-space is
\[
                  P\oplus P^\vee\oplus c\oplus\eta\oplus c\eta .
\]
The plane is simple, since otherwise semisimplicity would make \(S\) abelian. We have \(\eta\ne c\), since equality places \(S\) in the diagonal group in an isotropic basis of the similitude form. Thus \(H=\eta\oplus c\eta\) has determinant \(c\) and neither line becomes trivial on \(\ker c\).

It remains to prove that \(c\ne1\) implies \(Pc\not\simeq P\) in this case. Otherwise \(P^\vee\simeq Pc\simeq P\). The invariant bilinear form on \(P\) must be symmetric since \(c\ne1\). Now \(S\) lies in its ordinary orthogonal group. Its rotations \(R=\ker c\) are diagonal matrices with entries \(t,t^{-1}\) in an isotropic basis for this invariant form. We have \(P\eta\simeq P^\vee\simeq P\), and \(\eta\) is nontrivial on \(R\). Every element in the negative coset of \(\eta|_R\) therefore has trace zero, whence \(t=\pm i\). The coset has at most two elements, yet contains an element of order four and its inverse. Consequently \(R\) has order four. An element of determinant \(-1\) is an involution interchanging the two isotropic lines and inverting \(R\). This gives the dihedral group of order eight, expressly excluded in case (d). This proves the assertion.

Thus (b) and (d) both fail the same determinant requirement of the preceding subsection. Together with (c) this proves Theorem~\ref{w45:gtest}. The argument includes the dihedral boundary. For example its faithful plane has nontrivial determinant but is self-dual, so using the plane test without the condition on \(Pc\) would lose the distinction.

\subsection{Transfer and uniqueness}

\begin{corollary}\label{w45:gtransfer} Any comparison of semisimple classes preserving the finite lists, dimensions and operations of Theorem~\ref{w45:gtest} in both directions preserves the existence of a reduction. It suffices to identify the simple types in the lists with all their coincidences and multiplicities, including the unit. The proof does not require a correspondence between particular invariant tensors. Nor does it require an Artin comparison.
\end{corollary}

\emph{Uniqueness.} By \cite[Theorem~1]{w45:Griess}, conjugation of a subset of \(D(\mathbf C)\) into \(D(\mathbf C)\) by a single linear map is implemented pointwise on that subset by an element of \(D(\mathbf C)\). For any algebraically closed field of characteristic zero, choose finitely many image matrices spanning the linear span of the image. Transport the finite data to \(\mathbf C\) by embedding the finitely generated field of definition. The polynomial equations for an internal conjugator then have a solution over the given algebraically closed field. Agreement on the span gives the whole map. Thus each nonempty geometric fiber is a singleton.

\begin{theorem}\label{w45:gcompare}Assume the marked algebraic cuspidal reciprocity and general linear operations of \cite{w45:ATCVIII}. Fix a number field \(F\), the coefficient comparison and one simultaneous marked tower. The correspondence of (R) induces a bijection between the following geometric conjugacy classes for the split group.
\begin{itemize}

\item Continuous \(D(\overline{\mathbf Q}_\ell)\)-valued Galois maps whose seven-space is semisimple geometric in the sense of (R).
\item Continuous \(D(\mathbf C)\)-valued maps on the marked \(Z_F\) whose seven-space is a semisimple algebraic coefficient of \cite{w45:ATCVIII}, equivalently with \(L\)-algebraic general linear list. We adjoin the specified Weil projection for the split target.
\end{itemize}
\end{theorem}

Use the compatibility on the intermediate coefficients in the proof of algebraic cuspidal reciprocity in \cite{w45:ATCVIII}. Simple objects correspond and the intermediate coefficients respect Schur functors, determinant twists and direct sums. The constituents needed in Theorem~\ref{w45:gtest} stay in this comparison by decomposition of the corresponding geometric operations. Apply Corollary~\ref{w45:gtransfer} and uniqueness. The two operations on classes are inverse by the linear bijection. This proves the theorem over \(F\) even for disconnected image closure.

Every algebraic representation of \(D\) then has the prescribed comparison. The adjoint fourteen-space has class \([\Lambda^2 E]-[E]\) in the representation ring of \(D\) for the natural seven-space \(E\). Indeed the adjoint embeds in the orthogonal Lie algebra, and the remaining seven dimensions have no invariant by the scalar commutant of \(E\). The smallest nontrivial dimension is seven by the Weyl dimension formula. The two fundamental representations generate the ring, since tensor products of them contain their highest constituent once and the remaining weights are lower. Induction and cancellation of semisimple lists now give the assertion.

\emph{Ellipticity.} With the same notation the centralizer has dimension
\[
              \dim(\Lambda^2 E)^\Gamma-\dim E^\Gamma .
\]
This is the dimension of its Lie algebra by the adjoint identity. The center of \(D\) is trivial, so vanishing detects ellipticity on both sides, again without a connectedness hypothesis.

\subsection{Constructing a reduction}

For the global algorithm assume the genuine input supplies the data needed to decide the tests of Theorem~\ref{w45:gtest}, including equality of the relevant simples. In the arithmetic application these use the effective linear hypotheses below. In fact the effective linear input for this reduction step can be bounded in rank.

\emph{Rank bound.} Assume (A), (B), (W), (R) and the effective comparisons of Theorem~\ref{w45:code} and \S11, for the original genuine seven-space. If the same hypotheses are available through rank \(35\), a first method calls that theorem in these additional ranks. It separately decomposes \(\Lambda^3 E\) of rank \(35\), \(\operatorname{Sym}^2 E\) of rank \(28\) and the squares needed on the simples. The remaining tests involve lines, duals and twists. In fact the reduction needs no further calls to linear reconstruction above the original rank seven.

Alternatively, for the reconstruction calls we may use Proposition~\ref{w45:substitution} with its own hypotheses. Write \(L\) for the effective common local field of definition from \S4 and \(k_L\) for its residue field. The original call supplies the simples with multiplicities, continuous matrices and exact good polynomials. All required identities between derived semisimple modules can be tested directly by the finite comparison of \S4. In particular compare the two sides of the identity of Theorem~\ref{w45:gtest} in rank \(35\), taking
\[
                      M=|k_L|^{2\cdot 35^2}.
\]
Use the degree-one primes representing the conjugacy classes of the compositum of the Galois extensions of degree at most \(M\) unramified off the original support. The derived modules are defined over \(L\), admit stable lattices, are semisimple by reductivity of the image closure and introduce no ramification. Their traces are exact symmetric expressions in known good roots. The paired matrix algebra argument of \S4 therefore decides equality. The identical set suffices for all the smaller tests, including duality and character products. In testing the plane obstruction \(H\) is the remaining list after removing \(P,P^\vee,c\), so its simplicity is known.

For each self-dual simple \(S\) its invariant bilinear forms have dimension one. Compute that line by the certified pivot procedure below applied to \(S^\vee\otimes S^\vee\). For a nonzero solution \(C\) exactly one of \(C+C^{\mathsf T}\) and \(C-C^{\mathsf T}\) is nonzero. Search for a nonzero entry of either in parallel. This decides the sign and the form test. Once the exterior identity holds, the dimension of invariant three-forms equals
\[
          \dim E^\Gamma+\dim(\operatorname{Sym}^2 E)^\Gamma .
\]
Indeed trivial multiplicity is unchanged by duality. The second term contributes \(m(m+1)/2\) for a symmetric simple of multiplicity \(m\), \(m(m-1)/2\) for an alternating one, and \(mn\) for each unordered pair of distinct mutually dual simples of multiplicities \(m,n\), by Schur's lemma. All these numbers are known. This argument retains a potentially very large finite comparison and tensor calculations in higher dimension. The rank seven bound concerns only calls to the reconstruction theorem. It gives no validity test on arbitrary strings.

Given these data we decide both answers by Theorem~\ref{w45:gtest}. We explain how to construct a conjugator in a positive case, even if the entries are given only by uniform approximations on a profinite group over an effective finite extension of \(\mathbf Q_\ell\).

Write \(e^{ijk}\) for the increasing exterior basis and use the form
\[
 \varphi=e^{123}+e^{145}+e^{167}+e^{246}-e^{257}-e^{347}-e^{356}.
\]
Its stabilizer in \(\mathrm{SL}_7\) is the split group \(D\) over the algebraic closure. Here are explicit verifications. In the standard volume coordinate the matrix of
\[
          (u,v)\longmapsto
          (\iota_u\varphi)\wedge(\iota_v\varphi)\wedge\varphi
\]
is \(6I\). A determinant-one stabilizer preserves the dot product and hence the product defined by \((u\times v,w)=\varphi(u,v,w)\). The identity
\[
              (u\times v,u\times v)=(u,u)(v,v)-(u,v)^2
\]
follows by polarizing separately in both arguments. Explicitly, with \(\varphi_{ijk}=\varphi(e_i,e_j,e_k)\), the seven displayed terms give
\[
 \sum_a(\varphi_{ika}\varphi_{jla}+\varphi_{ila}\varphi_{jka})
   =2\delta_{ij}\delta_{kl}-\delta_{ik}\delta_{jl}-\delta_{il}\delta_{jk}.
\] Thus the multiplication
\[
     (a,u)(b,v)=(ab-(u,v),\,av+bu+u\times v)
\]
has multiplicative norm \(a^2+(u,u)\). It gives the split octonions over an algebraically closed field. Conversely their automorphisms preserve these tensors and have determinant one on the trace-zero space. This identifies the stabilizer. The determinant qualification is important, since scalar cube roots preserve the three-form.

The differential of \(g\mapsto g^\ast\varphi\) at the identity has full rank. Indeed the stabilizer in the general linear group is smooth in characteristic zero. Its dimension is \(14\), since it contains \(D\) and its determinant has finite image. To see the latter, pull back the displayed contraction matrix by a stabilizing \(g\). We get \((\det g)g^{\mathsf T}g=I\), hence \((\det g)^9=1\). Subtracting \(14\) from \(49\) gives the assertion. Choose a nonsingular minor by rational elimination. There are \(35\) independent directions, so the map on those directions has a computable inverse on a neighborhood of \(\varphi\). Even at \(2\) or \(3\) the minor is nonzero in characteristic zero. To obtain the neighborhood, translate and apply the inverse derivative. Take the radius strictly below one so the corrected matrix is invertible. Shrink it until every term of degree \(j\ge2\) has coefficient norm times the radius to power \(j-1\) strictly less than one. On this ball the normalized nonlinear remainder is a strict contraction, and iteration solves for each target in the normalized ball.

Compute a basis of \((\Lambda^3 E^\vee)^\Gamma\) using the multiplicity of \(1\) and the certified rank procedure in \S10.1. In detail, enumerate actual group points by compatible refinements of finite quotient cells. Stack fixed-vector equations until a nonzero minor realizes the known codimension. Dovetail the number of points and the precision, using the empty minor in codimension zero. Continuity and density ensure termination. The pivot then computes the full kernel, since the dimension is known. This uses a single space of ambient dimension \(35\).

Dovetail dense choices of an invertible matrix \(g\) and an invariant form \(u\) in that basis over finite extensions. Test whether \((g^{-1})^\ast u\) lies in the inverse neighborhood of \(\varphi\). These are open tests. In every positive case exact choices satisfy \(u=g^\ast \varphi\) in some finite extension, so dense choices eventually pass. Solve \(h^\ast \varphi=(g^{-1})^\ast u\) there. Then \(u=(hg)^\ast \varphi\), and conjugating the original matrices by \(hg\) puts the entire image in \(D\) by the determinant test. This constructs a computable representative. The positive search alone also works on a promised reduction given just the invariant dimension and the approximations.

\subsection{Simultaneous local recovery}

At a finite place take the full linear Weil--Deligne class, with the same marking on Frobenius, the finite inertia image and the nilpotent operator \(N\). Given two reductions, the common conjugator acts on the subset of \(D\) consisting of the Weil generators together with \(\exp N\). The exponential belongs to \(D\) because \(N\) is a nilpotent derivation of the octonions. The derivation rule iterated by the binomial formula gives multiplicativity of its finite exponential. Applying Griess to this subset gives one internal conjugator, and the finite logarithm recovers \(N\). This argument also applies to noncommuting inertia. Separate characteristic polynomials of individual generators do not give the required common conjugator.

For the inputs of Theorem~\ref{w45:gcompare}, the marked position supplies existence. The same comparison \cite{w45:ATCVIII} gives linear comparison before Frobenius semisimplification, including at \(v\mid\ell\). If we form the arithmetic pair directly, the tensor comparison of \cite{w45:ATCV} transports the octonion multiplication and unit. The tensor rule makes \(N\) a derivation. After the period extension the algebra with its marked line and complement is the original one. Its isomorphism equations, including an inverse determinant, therefore have a solution over the algebraically closed coefficient field.

Under the effective inputs in \S\S12.1--12.4, obtain the exact algebraic linear orbit, changing coefficient prime at \(v\mid\ell\) with the stipulated compatible companions. Solve the equations putting all group entries in \(D\) and the Lie entry in its Lie algebra by polynomial elimination. The set of geometric classes has exactly one member. Thus the previous finite ambiguity disappears for this target at every finite place. Given the algebraic archimedean linear data, one likewise puts the weight cocharacters and, at a real place, the reversing element in \(D\) simultaneously. Torus containment amounts to vanishing of finitely many Laurent coefficients. Uniqueness follows from the same whole-image theorem.

This conclusion concerns geometric classes. It gives no choice of a rational form or invariant integral lattice. If only a Frobenius-semisimplified pair is supplied, the uniqueness argument recovers that pair at the supplied level of precision.

\subsection{Occurrence and scope}

Keep the full marked coefficient until after Theorem~\ref{w45:gcompare}. In the notation \(Z_F=\mathbf R\times K_F^1\), \(x=\log|b(z)|\) of the marked tower in \cite{w45:XXII}, the grading of \cite{w45:ATCVIII} gives
\[
               A(x,k)=\bigoplus_w e^{wx/2}B_w(k).
\]
Removing each norm twist first can identify distinct characters. Once \(A\) is placed, its pure time action puts the block diagonal matrices with scalars \(t^w\) in \(D\) for all \(t>0\) in the transported basis. Density gives an algebraic cocharacter \(\nu\) in \(D\). The compact part \(B\) commutes with it. Hence
\[
                A(z)=B(z)\nu(|b(z)|^{1/2}).
\]
In the elliptic case the centralizer is finite and \(\nu\) is trivial. In general conjugate \(\nu\) to a dominant chamber. Its centralizer is the dual Levi of a split \(F\)-Levi \(M\). Duality identifies \(\nu\) with a rational character of \(M\). For \(\nu=0\) we take \(M\) to be the whole group.

Under the additional hypotheses of \cite{w45:XXII}, Theorem~257.1 there gives a generic presentation of the bounded position \(B\) on \(M\) in the sense of Definition 18.10. It consists of one unitary discrete automorphic representation on a possibly smaller Levi, generic locally everywhere. Restrict the exponent \(\nu/2\) to that Levi. After inclusion in the dual group and twisting, its local tuple agrees with that of \(A\) at every place. This tuple is unramified almost everywhere by the faithful linear comparison. Theorem~18.12 applies with equality in every orbit condition. We obtain an automorphic subquotient on split \(G_2\) realizing the full tuple. We use geometric Frobenius of norm \(q_v^{-1}\) and the positive square root. The result gives neither a packet bijection nor an algorithm for automorphic vectors.

\subsection{Scope of the construction} For a genuine bounded arithmetic input, the conditional reconstruction of Theorem~\ref{w45:code} works in arbitrary rank. For an arbitrary proposed string, the positive search requires further witnesses outside the cases treated here. For exceptional transfers beyond the occurrence result above, testing the general linear factors still leaves the global occurrence conditions of Part~VIII to be checked.

\clearpage
\section{Compactness and enumeration of the cuspidal spectrum}\label{w45:upperproof}\label{route:45:15}

We return to the spectral assumption of \S\ref{w45:substitute}.
We can construct the required search without knowing the volume of
the quotient or the number of representations in advance.

\begin{theorem}\label{w45:uppertheorem}
For centered cuspidal representations of \(\mathrm{GL}_r\) over an
effective number field, the windows of \S1 satisfy
\((\mathrm A^+)\) with the effective normalizations of
\S\ref{w45:substitute}. We use the classical cuspidal spectral
decomposition, admissibility, the infinitesimal character theorem,
the spherical isomorphism and multiplicity one in both its usual
and strong forms. For each level and full compact type we can
also compute an upper bound on the sum of the dimensions of the
contributing spaces.
\end{theorem}

We give the proof in five steps. Throughout we use the norm-one
quotient, separating off the real norm character as in \S1.

\subsection{Effective compact exhaustion}\label{w45:up1}

Write \(d=[F:\mathbb Q]\), \(h=rd\), \(G_r=\mathrm{GL}_r(\mathbb A_F)^1\),
\(X_r=\mathrm{GL}_r(F)\backslash G_r\). Use row vectors, weights
\(n_v=[F_v:\mathbb R]\) in the Euclidean metric and the induced real
Hilbert--Schmidt metric at infinity, translated on the left. Use the
orthogonal complement of the common real scalar in forming the Laplacian.
Extend functions to the full group trivially along
\(\exp(s/h)I_r\) at infinity. Take product Euclidean volume on the rows, put
\(c=\operatorname{covol}(\mathcal O_F)\) and normalize the finite additive
and multiplicative matrix measures by giving the integral lattice and the
integral maximal compact \(K_f\) volume one, respectively. At infinity
take additive matrix measure divided by \(|\det|_\infty^r\), then
disintegrate the full measure by \(ds=d\log|\det|_{\mathbb A_F}\).
Take counting measure on rational points. Let \(K(m)\subset J\subset K_f\)
where \(m\) is a positive integer and \(J\) is given by residue classes.

The lattice \(\Lambda_g=\{xg_\infty:x\in F^r,\ xg_f\text{ integral}\}\)
has covolume \(V_r=c^r\) by the determinant formula and the norm-one
condition. It is unchanged by rational left translation or finite right
translation by \(J\). For the greedy shortest independent frame \(e_i\)
write \(\ell_i=\|e_i\|\) and let \(b\) be its index. Then
\[
 bV_r\le\prod_i\ell_i\le B_r=h^hV_r,\qquad
 be_j^*\in\Lambda_g^*,\qquad b\|e_j^*\|\le h^h/\ell_j .
\]
Indeed the open box in adapted orthonormal coordinates with half-widths
\(\ell_i/h\) contains no nonzero lattice vector, by its last nonzero
coordinate. Half this box packs modulo the lattice. Hadamard's inequality,
the index bound on the exponent and cofactors give the other assertions.
Put \(R=\max_{i<h}\ell_{i+1}/\ell_i\), or 1 if \(h=1\).

We construct the compact lifts explicitly. Given \(T\ge1\), if \(R\le T\) then
\[
 \ell_h\le T^{h-1}B_r^{1/h},\qquad
 \ell_1\ge V_r^{1/h}T^{1-h}.
\]
Thus the frame matrix and inverse have computable bounds. In frame
coordinates enumerate the lattices between \(\mathbb Z^h\) and
\(((h^h)!)^{-1}\mathbb Z^h\) by finite subgroup enumeration. In their
computed bases, multiplication by an integral basis \(\alpha_a\) of \(F\)
has integer matrices with entries bounded by the frame and basis-change
bounds times the known archimedean operator norms. Enumerate these finite
tables satisfying the unital ring identities. Each makes \(\mathbb Q^h\)
a vector space over \(F\) of dimension \(r\). Choose an \(F\)-basis by
linear algebra and express the integer lattice in it as \(L\subset F^r\).
In an actual table this effects one rational left translation. Choose a
finite adelic matrix taking \(L_v\) to the standard lattice at each finite
place by local basis reduction, using identity outside the finite set of
possible indices and denominators. All choices differ on the right by
\(K_f\), so take representatives modulo \(J\). At infinity the chosen
basis and inverse have computable bounds by composition with the frame
and its inverse. Rationally enlarge both bounds, impose the determinant
norm equation and take the union of these compact semialgebraic sets
over the finite list. Denote the resulting compact lifts by \(Q_T\).
Real algebraic elimination gives finite nets with certified errors.
The image of \(Q_TJ\) contains every \(R\le T\) point. No evaluation of
\(R\) at unknown points is involved.

Let \(\Gamma\ge1\) bound all the scalar multiplication norms
\(\|M_{\alpha_a}\|\). For a gap \(\ell_{k+1}/\ell_k>\Gamma\) the first
\(k\) vectors span a rational subspace stable under \(F\) in the
original coordinates. Indeed multiplication by each \(\alpha_a\) keeps
these lattice vectors shorter than \(\ell_{k+1}\), and real span membership
among rational vectors implies rational span membership. In rank one
there is no such proper nonzero subspace. Thus \(Q_\Gamma J\) covers
\(X_1\). Integrating one nonnegative continuous compact bump upstairs
which is at least one on these lifts, we obtain a rational upper bound
\(H_1>\operatorname{vol}X_1\). Periodization justifies the inequality.

\subsection{An explicit measure bound without the total volume}\label{w45:up2}

For \(r\ge2\) count the nonzero vectors of \(\Lambda_g\) of length
at most \(t\) by \(N_t(g)\). We claim
\[
 \int_{X_r}N_t(g)\,dg
 =c^{r-1}\operatorname{vol}(X_{r-1})\,\zeta_F(r)
   \operatorname{vol}_{\mathbb R^h}(B(0,t)).
\]
Unfold the last-row orbit by nonnegative integration. Its stabilizer is
\(\left(\begin{smallmatrix}A&u\\0&1\end{smallmatrix}\right)\).
Choose measurable determinant-one sections over nonzero local rows,
integral on primitive integral rows at finite places. In the resulting
coordinates Haar measure is row measure times
\(dA_{\mathrm{Haar}}\,du/|\det A|\), up to the finite factors
\((1-q_v^{-r})^{-1}\). The sections preserve additive volume on the other
rows, and the factors follow by testing the integral maximal compact
over primitive rows of volume \(1-q_v^{-r}\). The adelic row orbit
has full additive measure by \(\sum_v q_v^{-r}<\infty\) at finite
places. Equivalently, first impose primitivity away from increasing finite
sets and use monotone convergence. On the norm slice the determinant factor
is one. The additive fiber modulo the rational translations has volume
\(c^{r-1}\), preserved by the rational linear action. The remaining
fiber is \(X_{r-1}\). This proves the claim with the stated measures.

Inductively take rational
\(E_r>c^{r-1}H_{r-1}2^{d+h}\) and \(H_r>E_r B_r\), using
\(\zeta_F(r)\le\zeta(r)^d\le2^d\). We obtain
\[
 \operatorname{vol}\{\ell_1\le t\}\le E_rt^h,\quad
 \operatorname{vol}X_r\le H_r,\quad
 \operatorname{vol}(X_r\setminus\operatorname{im}(Q_TJ))
 \le E_r B_r/T .
\]
Indeed \(\ell_1^h\le B_r\) everywhere and \(R>T\) forces
\(T\ell_1^h<\prod_i\ell_i\). These are explicit bounds independent
of the chosen congruence level. The rank-one tail is zero for \(T\ge\Gamma\).

For a bounded computable quotient function \(u\) with supplied bound \(M\)
choose \(T\) so the tail times \(M\) is smaller than half the desired error.
Take a nonnegative compact bump \(b_T\ge1\) on \(Q_TJ\) and let \(P b_T\)
be its rational periodization. The integral
\[
 \int_{G_r}\frac{b_T(g)u(g)}{\max(1,P b_T(g))}\,dg
\]
has at most this error, by unfolding and \(0\le Pb_T/\max(1,Pb_T)\le1\).
On the support only rational matrices in
\(\operatorname{supp}(b_T)\operatorname{supp}(b_T)^{-1}\) can contribute.
Compute an enclosing fractional ideal for each entry from the finite
conditions and an archimedean box, then enumerate a finite superset.
No exact boundary or stabilizer decisions are needed. Use finite coset
refinement and archimedean chart quadrature. For clarity, at infinity
one may cover by finitely many coordinate boxes on which a derivative of
\(\log|\det|\) is separated from zero. Solve for that coordinate on
one branch using the determinant equation, and divide the density by
the absolute derivative. Rationally smaller boxes and continuous cutoffs
give a partition by division by their positive sum on the support.
Such covers, cutoffs and bounds can be found by algebraic elimination on
the fixed norm slices. Finite coset volumes follow from subgroup indices.
Compact quadrature with a supplied modulus now suffices. This includes
\(u=1\), and bounded translated products with level refined by the finite
intersections of the conjugate stabilizers.

\subsection{Uniform localization with local elliptic estimates}\label{w45:up3}

Fix a full compact type \(\tau\) and computable energy ceiling \(U\ge0\).
In a single centered cuspidal copy a vector of this type and level has
\(\Delta f=\lambda f\), \(0\le\lambda\le U\) in the window, where
\(\Delta=-\Omega+2\kappa_\tau\) by splitting Hermitian and skew directions
in the trace form. We use the classical infinitesimal character assertion
for irreducible admissible representations.

Suppose \(R>\Gamma\) occurs after \(k\), with short span \(W\).
Choose a trace-dual basis \(\beta_a\) and common denominator \(b_0\).
For \(i\le k<j\) set
\[
 Y_{ij}=m b_0\sum_a M_{\alpha_a}(e_i\otimes be_j^*)M_{\beta_a},
 \qquad C=m b_0h^h\sum_a\|M_{\alpha_a}\|\|M_{\beta_a}\|.
\]
We use operator norms for scalar multiplications in \(C\) and the real Hilbert--Schmidt norm for the \(Y_{ij}\). The rank-one norm is \(\|e_i\|b\|e_j^*\|\), and composition on each side costs the corresponding operator norm. The trace idempotent projects real-linear maps to \(F_\infty\)-linear
maps since after splitting the field it is the diagonal idempotent.
Consequently these maps span the maps into \(W\) killing \(W\) over the
archimedean algebra, viewed as a real space. They are rational in the
original coordinates, have norm at most \(C/R\), carry \(\Lambda_g\)
into \(m\Lambda_g\), and their pairwise products vanish. The lattice
assertion localizes by additive approximation. Thus the rational
unipotents obtained by adding the identity have finite conjugates in
\(K(m)\). A selected real basis \(Y_1,\ldots,Y_s\) with \(s\le h^2\)
gives period-one coordinates in the archimedean radical at \(g\).
For smooth cuspidal \(J\)-fixed \(u\), the function
\[
 H(t)=u\big(g(1+\sum_j t_jY_j)\big)
\]
uses archimedean increments only. Its integral on the unit cube vanishes.
Indeed the radical is additive. Approximation kills the finite variables
modulo the stabilizing compact open. The selected periods generate a
sublattice of finite index in the resulting archimedean period lattice,
so normalized integrals agree. The path length from the origin is
at most \(s C/R\) on the cube.

Take a fixed relatively compact identity chart upstairs, thickened by
\(J\). At \(g\) the multiplicity of its translate over the quotient is
at most \((1+C_0\ell_h/\ell_1)^{h^2}\) for fixed \(C_0\).
Every identification preserves \(\Lambda_g\) in conjugated coordinates
and has bounded operator norm there. For each of the \(h\) frame images
count possibilities by packing balls of radius \(\ell_1/2\).
Thus the local squared norm of \(f\) is bounded by this multiplicity
times \(\|f\|_2^2/\operatorname{vol}J\). Interior elliptic estimates
for \(\Delta-\lambda\) in the fixed chart bound every fixed derivative
at its center by \(O_{f,N}(R^A)\) with the same exponent
\(A=h^2(h-1)\) in all orders \(N\), since
\(\ell_h/\ell_1\le R^{h-1}\). This holds throughout the cube since
increments and inverses are bounded, changing each minimum by bounded
factors. More precisely, for each point \(g_1\) on this cube we have \(\ell_h(g_1)/\ell_1(g_1)\ll \ell_h(g)/\ell_1(g)\le R(g)^{h-1}\). Apply the overlap estimate directly to this ratio. Only qualitative interior estimates have been used.

Apply the cube argument to \(u=f\) and its first invariant derivatives,
which remain cuspidal by differentiation on compact unipotent quotients.
For periodic mean-zero \(H\), \(\sup|H|\le s\max_j\sup|\partial_jH|\)
by integration of differences. Every positive-order derivative is again
periodic of mean zero. As the directions commute, \(N\) iterations give
\(O_{f,N}(R^{A-N})\), including the \(N\) factors \(C/R\). Thus
\(f,\nabla f\) vanish at infinity. In rank one compactness suffices.

Take a rational bound \(\mathrm{Ric}\ge-B_0\) computed by Lie brackets
and the Koszul formula. At a maximum of \(\|\nabla f\|^2+a|f|^2\),
\(a=2U+B_0+1\) with \(B_0\ge0\), the Bochner identity on real and imaginary parts with
positive Laplacian gives
\[
 0\ge (2U+1-\lambda)\|\nabla f\|^2-a\lambda|f|^2.
\]
Since \(2U+1-\lambda\ge U+1\), the maximum is bounded by
\(2a\|f\|_\infty^2\). Choose rational \(D_0>\sqrt{2(B_0+2)}\)
and set \(D=D_0\sqrt{1+U}\). The cube average yields
\[
 |f(g)|\le (Dh^2 C/R)\|f\|_\infty\quad(R>\Gamma).
\]
Take \(T_*=T_0\sqrt{1+U}\) with
\(T_0>\max(1,\Gamma,2D_0h^2 C)\). Every nonzero such vector attains
its maximum on \(Q_{T_*}J\) and has Lipschitz constant at most
\(D\|f\|_\infty\) along the archimedean metric.

\subsection{A direct dimension bound by finitely many averages}\label{w45:up4}

Choose finitely many points \(x_i\) in the lift charts such that every
point of \(Q_{T_*}\) is at distance \(<1/(4D)\) from one in its finite
coset. Use the logarithm series for local distance upper bounds and
effective compactness of the lifts. Choose a compact archimedean identity
neighborhood \(W_0\) of positive measure joined to the identity by paths
of length \(<1/(4D)\) in the slice and put \(W=W_0J\),
\(v=\operatorname{vol}W\). Take for instance a sufficiently small closed
coordinate box and rational positive lower bound \(v_0<v\) from its
chart density. Let \(M_i\) be an integer upper bound for the number of
rational matrices in \(x_iWW^{-1}x_i^{-1}\) by \S\ref{w45:up2}.
Periodize \(1_{x_i W}/v\) to a quotient density \(p_i\).
It has integral one and is bounded by \(M_i/v\), by comparing any two
lifts of the same point. In particular \(\|p_i\|_2^2\le M_i/v_0\).

For any vector \(f\) in one copy in the window, choose \(i\) near a
maximum, adjusting within its finite coset. All values on \(x_iW\)
differ from that maximum value by at most \(\|f\|_\infty/2\). Thus
\[
 \max_i|\langle f,p_i\rangle|\ge \|f\|_\infty/2,\qquad
 \|f\|_2^2\ge v_0\|f\|_\infty^2/(4\max_i M_i).
\]
Choose orthonormal bases separately in each contributing type space.
Distinct copies in the cuspidal decomposition are orthogonal. Each
basis vector has supremum at least \(1/\sqrt{H_r}\). Bessel's inequality
on any finite collection of those vectors proves
\[
 \boxed{\displaystyle
 \sum_{\pi}\dim \pi^{J}[\tau]\ \le\
       \left\lceil 4 H_r \sum_i M_i/v_0\right\rceil .}
\]
The sum is over centered cuspidal copies within the energy ceiling.
This bypasses searches over increasingly long tuples for an integer
upper bound in \S1. Finite menus can be summed with
overcounting. This argument only bounds each eigenvector separately. It supplies no lower bound for the number of copies. The same averages, by injectivity, give finite coordinates on
each individual type space.

\subsection{The upper compact presentation}\label{w45:up5}

Use a product of closed unit disks for values on dense archimedean points
in the countably enumerable finite cosets. Record \(\lambda\in[0,U]\) and
good spherical eigenvalues in disks bounded by the absolute coefficient
sums of the coset operators. Every genuine supremum-one vector obeys
these bounds by evaluation at a maximum. For nearby \(x,y\) on a common
finite component impose
\(|f(x)-f(y)|\le D\|\log(x^{-1}y)\|\) whenever
\(\|x^{-1}y-1\|<1/2\). The logarithm has trace of total real part zero
on the slice, and converges effectively on this neighborhood. These
conditions have enumerable open violations, and yield unique continuous
extension and effective local moduli by density. Use the resulting
relative evaluation to require \(\max_{Q_{T_*}}|f|=1\), an effectively
closed condition by finite nets. We impose four more closed conditions.
\begin{enumerate}

\item We test rational left invariance and the generator equations for the full spherical Hecke algebra at good places
  by coset sums, tested on dense points. Project back to the slice using
  the common scalar. Omit all places above primes dividing \(m\) from good tests.
\item We require the standard maximal parabolic constant terms to vanish at dense arguments.
  Integrate on an additive Minkowski parallelotope times finite integral
  coordinates in the rectangle of each maximal radical. Proper parabolic
  constant terms then vanish by iteration and rational conjugacy.
\item We impose the full type projection by compact character integration. Coordinate
  polynomials on the orthogonal and unitary factors are uniformly dense,
  and the supplied modulus and effective nets certify strict uniform
  errors. Polynomial moments are projections onto invariant tensors
  computed by the Lie algebra and representatives of components. The
  same integration applies to compact translates. Finite compact
  averaging uses finite coset refinements.
\item We test the weak equation against a countable family dense through order two
  on compact chart supports. Use rational polynomials times smooth
  cutoffs supported in a chart and equal to one on smaller boxes.
  Approximate zero extensions in the larger box through order two,
  multiply by the cutoff and use a partition of unity. Transfer the
  derivatives to the test, using the slice density. This requires only
  compact quadrature. Smooth tests are given with effective supports
  and derivative names.
\end{enumerate}

Every quadrature uses finite samples and certified uniform error on the
set satisfying the local bounds. Such a test enumerates relative open
violations there, which suffice together with the preceding violations.
Compactness from above follows by adding the enumerated exclusions to
any proposed cover and testing finite cylinder subcovers on finite
projections. Products and finite unions work in the same way. Translated
inner products are computable by \S\ref{w45:up2}.

Survivors are square integrable by \S\ref{w45:up2}, smooth by local elliptic regularity
and cuspidal. Use the classical discrete cuspidal decomposition,
admissibility, Satake and multiplicity one including strong multiplicity
one \cite{w36:MW,w36:origSatake1963,w33:origJacquetShalika1981}. The
spherical eigenvalue equations force all nonzero cuspidal projections into
one centered copy, since their local parameters agree away from a finite
set. Conversely every supremum-one vector in each permitted copy is
included by \S\S\ref{w45:up1}--\ref{w45:up3}. This establishes the full sphere statement and all
compact operations in \((\mathrm A^+)\) under those classical inputs. The test also works for an empty window. It certifies emptiness whenever true, and need not certify nonemptiness.

\begin{corollary}\label{w45:uppertransfer}
Under the classical inputs of Theorem~\ref{w45:uppertheorem},
Proposition~\ref{w45:substitution} needs no further upper spectral
hypothesis. On genuine inputs we retain its other classical inputs,
the three cited assertions of Part~V, (W), (R) and the comparison
of full local pairs under change of coefficient prime.
\end{corollary}

\begin{proof}
The construction is uniform in the level, the type and the
energy ceiling. For a finite menu we take the disjoint union
and sum the bounds, allowing repetitions. Substitution in
Proposition~\ref{w45:substitution} gives the assertion.
\end{proof}

\clearpage
\hypertarget{w45census}{}
\pdfbookmark[3]{Positive enumeration of centered cusps}{km45census}
\noindent\textbf{Positive enumeration of centered cusps.}

A bounded part of the continuous spectrum is described by
lower-rank data. The upper searches just constructed suffice
to exclude those data from a neighborhood of any one cusp.
We shall apply a continuous spectral cutoff in such a neighborhood
to ordinary test functions on the full quotient. This gives us
a vector in the cusp without first computing a cuspidal projection.

\medskip\noindent\textbf{Positive enumeration.}
In addition to the inputs of Theorem~\ref{w45:uppertheorem}, use
the Langlands spectral decomposition and the residual classification
of Chapter~36, compact reciprocity, the infinitesimal characters of
normalized parabolic induction and the separation of isobaric lists
in \S\ref{w45:panel}. Then \(\mathrm{(C)}\) of
\S\ref{w45:inputs} holds in every rank. At a prescribed level
and full compact type we can certify lower bounds on the cuspidal
dimension in any bounded open energy interval with rational endpoints.
In every positive open interval with rational endpoints we can also
choose a rational upper cutoff at which the complete finite census
terminates.

\begin{proof}
Fix the level \(K(m)\subset J\subset K_f\) of
\S\ref{w45:up1}, a full archimedean type \(\tau\) in rank \(r\)
and an energy ceiling \(U>0\). Write \(\Delta_r=-\Omega_r+2\kappa_r\)
as in \S\ref{w45:up3}. On the type \(\tau\) write
\(\kappa_\tau\) for the compact Casimir scalar.

\medskip\noindent\textbf{Bounding the other spectral contributions.}
By the decomposition and classification
\cite{w36:MW,w36:Speh}, a noncuspidal contribution, discrete or
continuous, comes from generalized Speh blocks with unitary twists.
In block \(i\) let \(\sigma_i\) be the underlying centered cusp
of rank \(r_i\), let \(a_i\) be the length and let the unitary
twist be \(|\det|^{it_i}\). We have
\[
 \sum_i a_i r_i=r,\qquad
 \sum_i a_i r_i t_i=0,\qquad
 s_{ij}=(a_i-1)/2-j\quad(0\le j<a_i).
\]
We exclude the case of just one block of length one, so all \(r_i<r\).
The local modules in question are subquotients of normalized
induction from the copies of \(\sigma_i\) shifted by
\(s_{ij}+it_i\).

At every finite place we can lift principal fixed vectors through
a subquotient by averaging. In the compact picture of the inducing
module take a nonzero value of such a vector. Normality of the
principal subgroup in the maximal compact makes that value fixed
by its intersection with the Levi. Thus each \(\sigma_i\) has
principal invariants of the same modulus in its own rank. This
includes hyperspecial invariance away from \(m\). At infinity
compact reciprocity gives an occurring type \(\tau_i\) of each
\(\sigma_i\) from restriction of \(\tau\) to the block compact
product. The shifts are trivial there. These are finite computable
menus. For example, realize \(\tau\) in tensor powers of the
defining modules and their duals, using the compact character
integrals of \S\ref{w45:up5} to test multiplicity. Such a search
terminates by density of the matrix polynomials. Restrict these
tensors blockwise and decompose the finite modules by the compact
Lie algebras and the component representatives. We may retain
extra types.

Put
\[
 c_l=b_F\sum_{k=1}^l ((l+1-2k)/2)^2.
\]
If \(\lambda_i\) is the energy of \(\sigma_i\) on the chosen
\(\tau_i\), the energy of the contribution on \(\tau\) is
\[
\begin{aligned}
 \lambda&=\sum_i a_i\lambda_i
             +b_F\sum_i r_i a_i t_i^2+C,\\
 C&=c_r-\sum_i a_i c_{r_i}
        -b_F\sum_i r_i\sum_j s_{ij}^2
        +2\kappa_\tau-2\sum_i a_i\kappa_{\tau_i}.
\end{aligned}
\]
Indeed the Casimir in the trace form is the sum of the squares
of the infinitesimal entries minus \(c_l\) in rank \(l\), counting
both lists at a complex place. There the real trace form is
\(2\operatorname{Re}\operatorname{tr}(XY)\). Its complexification
has a trace form on each factor, and
\(|\det|_{\mathbf C}^z\) shifts both lists by \(z\).
We extend trivially on the omitted
positive scalar. The sum of the entries of each centered
\(\sigma_i\) over all lists is zero by this scalar action.
Consequently shifting the entries gives no linear cross term,
and \(\sum_j s_{ij}=0\) removes the other cross term.
One occurring type of each \(\sigma_i\) suffices to compute
its Casimir. The different copies need not use the same type.

Since \(\lambda_i\ge0\), the condition \(\lambda\le U\) gives
computable bounds for all \(\lambda_i\) and \(|t_i|\) in these
finite menus. Take the products of the corresponding lower-rank
searches of Theorem~\ref{w45:uppertheorem} and closed twist
intervals with rational endpoints containing the full allowed ranges. At every
good place the first trace of the inducing list is
\[
                 \sum_{i,j} q_v^{-s_{ij}-it_i}a_{\sigma_i}(v).
\]
Their images, taken over the finite union, give a set
\(\mathcal P_U\) effectively compact from above in the good
coordinates. It contains all required noncuspidal data.
In rank one take the empty set. No rank \(r\) cusp has its
good system in \(\mathcal P_U\), since every list used there
consists entirely of lower-rank cusps with norm twists.
Here we use \S\ref{w45:panel} only for uniqueness away from
the finitely many omitted primes.

\medskip\noindent\textbf{Computing continuous spectral cutoffs.}
Work in the full space \(L^2(X_r/J)\). We use a countable
dense family of smooth compact tests, together with their
images under \(\Delta_r\). To obtain the tests, periodize
the compact chart functions of \S\ref{w45:up5} on covering
slices with a specified finite coset. Embedded charts and
a partition of unity give density through order two on compact
supports. To compute an inner product unfold one periodization.
Only finitely many rational translates can meet the two supports.
The finite cosets and their inverses bound the denominators of
the rational entries. The compact archimedean supports and their
inverses bound all conjugates. Enumerate this bounded lattice
and test finite membership exactly. Integrating the smooth
zero extensions for the resulting finite list requires no decision
at a boundary of support. Compact quadrature in the measures of
\S\ref{w45:up1} thus computes the inner products, also after
differentiation. This gives an effective Hilbert space with the
rational complex span of the tests as a dense set.

Before projecting to \(\tau\), the operator \(\Delta_r\) is
the sum of negative squares for the invariant metric of
\S\ref{w45:up1}. On each component we have a complete
left-invariant metric on the archimedean norm-one group,
modulo discrete left translations. The invariant frame has
zero divergence by unimodularity. In particular this is the
nonnegative Laplacian. We verify the range density needed for
its resolvent. A vector orthogonal to the image of the tests
under \(1+\Delta_r\) satisfies \((1+\Delta_r)u=0\) weakly
by order-two density, hence is smooth by local elliptic
regularity. On each component multiply by
\(\phi^2\bar u\) and integrate by parts, with a distance cutoff
equal to one on the radius \(R\) ball, zero outside the radius
\(2R\) ball and \(|d\phi|\le2/R\). These Lipschitz cutoffs
are admissible by local smooth approximation. We obtain
\[
                 \int\phi^2|u|^2\le 2\int|d\phi|^2|u|^2 .
\]
Letting \(R\) increase gives \(u=0\). Since
\(\|(1+\Delta_r)v\|\ge\|v\|\), the operator \(1+\Delta_r\)
on the closure has closed range and is therefore onto.
Its bounded inverse is symmetric on the full Hilbert space,
so the closure is self-adjoint.

Given an \(L^2\) vector \(z\), search the test span for \(v\)
with \(\|(1+\Delta_r)v-z\|<\epsilon\). This terminates and
approximates \((1+\Delta_r)^{-1}z\) within \(\epsilon\).
For a continuous piecewise linear cutoff \(f\) on
\([0,\infty)\) with rational data and compact support, approximate
\(f(1/x-1)\), extended by zero at \(x=0\), uniformly by
polynomials on \([0,1]\). Its modulus is effective since it
vanishes near zero. The continuous functional calculus for
bounded self-adjoint operators \cite[Chapter~VIII, \S2]{w04:conway1990}
bounds the operator error by the uniform error. This computes
\(f(\Delta_r)\).

Let \(e_\tau\) be the compact character projection and \(T_v\)
the normalized first-trace Hecke operator at a good place.
We compute the former by compact integration and the latter
by finite coset sums, with the common scalar adjustment of
\S\ref{w45:up5}. Inversion gives the adjoints and absolute
coefficient sums give norm bounds. We give \(L^2(X_r/J)\)
the norm inherited from \(L^2(X_r)\). For a test \(w\) and
\(A=e_\tau,T_v,T_v^*\), unfolding computes both
\(\langle Aw,y\rangle\) on the test family and
\(\|Aw\|^2=\langle A^*Aw,w\rangle\).
For finite translates first pass to a common refinement of
the conjugate levels. In compact averaging the rotated supports
stay in a computably bounded set. Hence we can search the test
span for an approximation to \(Aw\) to any requested accuracy.
The norm bounds extend these algorithms to all input vectors.

The \(T_v\) are commuting
normal operators by the spherical isomorphism. They and their
adjoints commute with \(e_\tau\) and the resolvent, as follows
first on compact tests and then by closure. We can therefore
compute products of continuous piecewise linear cutoffs in the
real and imaginary parts of the \(T_v\) by uniform polynomial
approximation on bounded intervals. In the spectral decomposition
these operators act by the corresponding multipliers. For the
energy this follows by decomposing the tests and their derivatives
as in Chapter~36, then using the dense range of \(1+\Delta_r\)
to identify the resolvent. The construction requires no effective
expansion in Eisenstein series.

\medskip\noindent\textbf{Extracting one cusp.}
Enumerate rational \(U>0\) and closed rational boxes \(D\) in
finitely many good coordinates. In parallel seek two certificates.
First certify \(\mathcal P_U\cap D=\varnothing\).
Next exclude two distinct cuspidal classes meeting \(D\) in
the window \(0\le\lambda\le U\) at \(J,\tau\), using
the translated orthogonality constraints of
\S\ref{w45:inputs}. Both are upper compact tests.

For a given cusp at this level and type take \(U\) strictly
above its energy. Some finite-coordinate neighborhood of its
good system misses \(\mathcal P_U\), by compactness and
disjointness. Finiteness of the cuspidal window and uniqueness
in \S\ref{w45:panel} let us shrink to a closed box containing
this system in its interior and no other cuspidal system of
the window. Thus both certificates will be found for some
choice covering this cusp.

For each certified pair take a product \(g_D\) of tent functions
positive in the interior of \(D\) and zero on its boundary
and outside it. On the nonnegative spectrum put
\(f_U(s)=\max(0,U-s)\). Apply
\[
                e_\tau f_U(\Delta_r)g_D((T_v)_v)
\]
to the dense tests. The first certificate removes all residual
and continuous contributions. The second and cuspidal multiplicity
one leave at most one cuspidal copy. For the cusp just considered
the multiplier is nonzero on its whole space of the given level
and type. Some test therefore gives an output \(z\) of strictly
positive norm, detected by strict approximation. Every such
output generates a single centered copy.

To obtain the continuous representative impose
\[
                      u/\|u\|_2=z/\|z\|_2
\]
in the supremum-one search with this box and ceiling. We test
the equality by pairings with the dense compact tests, using
\S\S\ref{w45:up2} and~\ref{w45:up5}. It is closed with enumerable
violations. The output belongs to the finite type space of
the copy, so a unique continuous normalized solution exists.
The singleton procedure of \S\ref{w45:inputs} computes it.
Varying principal levels and compact types proves \(\mathrm{(C)}\).

\medskip\noindent\textbf{Finite counts.}
For a bounded open interval insert an additional continuous
cutoff positive exactly in that interval on the nonnegative
spectrum. The outputs span the contributing space, since on
each of its finitely many summands some certified operator is
a nonzero scalar and the tests are dense. Positive Gram
determinants certify every true lower bound on its dimension.
Distinct classes can also be counted from below by strict
separation in good coordinates.

In a prescribed positive open interval search for a rational
\(U\) at which upper compact exclusion rules out equality
of a cuspidal energy to \(U\). Finiteness guarantees success.
The lower counts for \((-1,U)\) now agree with the upper
counts for \([0,U]\). For dimensions use exclusion of
orthogonal tuples from the union of the individual spheres.
Indeed we may take an orthogonal basis in each contributing
summand and rescale its vectors. For classes use translated
orthogonality. Hence both counts terminate,
and we can stop the enumeration below \(U\) once it gives
that many distinct systems.
\end{proof}

\medskip\noindent\textbf{Corollary on the cuspidal projection.}
Under the same inputs we can compute the orthogonal projection
\(P_{\rm cusp}\) on the full norm-one \(L^2(X_r)\) space in
the strong operator sense. More precisely, given an \(L^2\)
name of \(u\) and a tolerance we can construct a finite-rank
orthogonal subprojection \(Q\) and compute \(Qu\) within that
tolerance of \(P_{\rm cusp}u\).

\begin{proof}
First fix \(J\) and a finite set of full types. Choose rational
\(U>\epsilon>0\) with no cuspidal energies in
\([U-\epsilon,U+\epsilon]\) for these data, by simultaneous
upper exclusion. We can take \(U\) arbitrarily large by
finiteness in bounded intervals. For each type the upper compact
set of good systems of cusps of energy at most \(U\) is disjoint
from \(\mathcal P_U\). We find finitely many pairs of nested
rational boxes, the inner box strictly inside the outer, such
that the inner interiors cover the cuspidal set and every
closed outer box misses \(\mathcal P_U\). These are two
upper compact tests. Existence follows by separation at each
point and compactness. The empty cover is allowed. Take the
union of the finite coordinate sets.

For each pair use a product \(h_i\) of continuous piecewise
linear cutoffs between zero and one, equal to one on the inner
box and zero outside the outer box. Then
\(h=1-\prod_i(1-h_i)\) equals one on the cuspidal set and
zero on \(\mathcal P_U\). Take an energy cutoff equal to one
through \(U-\epsilon\), linear down to zero at \(U\), and
zero thereafter. The product of these two multipliers on
the given level and type is exactly the orthogonal projector
onto its cuspidal space below \(U\). Indeed no proper contribution
survives and the cuspidal spectrum misses the transition interval.
Apply the level and type projections and sum over the chosen
types. This gives a computable orthogonal subprojection
\(Q\le P_{\rm cusp}\) of finite rank.

On \(L^2(X_r)\) use the union of the test families at principal
levels, taking finite rational complex linear combinations.
Inner products reduce to a common refinement, and level
averaging on such vectors is a finite sum. These tests are
dense by compact approximation at the finite places. We may
also require finitely many archimedean types by taking finite
sums of compact character projections, by Peter--Weyl.
The projections preserve smoothness and compact support.
Thus we can find a smooth compact \(v\) as close as desired
to \(u\), with known level and finite type list and computable
\(\|\Delta_r v\|_2\). Form \(Q\) for these data. On the
cuspidal part of \(v\) omitted by \(Q\) the energy is at
least \(U\), so spectral orthogonality gives
\[
 \|(P_{\rm cusp}-Q)u\|_2
       \le \|u-v\|_2+\|\Delta_r v\|_2/U .
\]
First make the approximation error small, then choose \(U\)
large enough for the second term and allow the remaining
error for computing \(Qu\). This is a bound on each input
vector and requires no uniform approximation in operator norm.
\end{proof}

We can choose such cutoffs arbitrarily far out. A prescribed
endpoint may still carry an eigenspace. In particular the
open counts alone give no stopping rule for the exact kernels
in \S\ref{w45:grid}.

\medskip\hypertarget{w45heat}{}\noindent
\textbf{The heat trace at a fixed finite level.}
We now keep \(J\) fixed and include \emph{all} compact types
at infinity. Put \(l=b_Fr^2-1\), the real dimension of the
archimedean slice, and \(p=l\max(1,h-1)\), with \(h=b_Fr\).
Write \(N_J(U)\) for the total cuspidal dimension through
energy \(U\), with multiplicity. We claim an effective bound
\[
                    N_J(U)\le C_J(1+U)^p .
\]
We need a polynomial bound here, without a sharp exponent.

\begin{proof}
For any unit joint eigenvector \(f\) of energy at most \(U\),
the preceding maximum argument gives
\(D,T_*\le C_0\sqrt{1+U}\), independently of type.
At a maximum \(x\) of \(|f|\) choose a lift with \(R\le T_*\).
Let \(W\) be the product of \(J\) with a symmetric coordinate
neighborhood of the identity of radius
\[
          \rho=c_0(1+U)^{-\max(1,h-1)/2}.
\]
We can use the exponential of a small Lie algebra box.
In fixed coordinates its volume \(v\) satisfies
\(v\ge c_1\rho^l\). Elements of \(W^4\) have archimedean
operator distance from the identity at most \(c_2\rho\),
and their archimedean components can be joined to the
identity by paths of length at most \(c_2\rho\).
The constants are effective by local Haar density and the
exponential series on a sufficiently small closed box.
Choose \(c_0>0\) small enough that
\(Dc_2\rho<1/2\) and \(c_2\rho\,T_*^{h-1}<1\)
throughout, using the bound in terms of \(C_0\).

Then \(xW^2\) projects injectively to the quotient. Indeed a
rational overlap gives \(\gamma\in\mathrm{GL}_r(F)\) with
\(x^{-1}\gamma x\in W^4\). The finite component preserves
the standard lattice, so the archimedean component acts on
\(\Lambda_x\). It moves each frame vector by at most
\(c_2\rho\ell_h<\ell_1\). Each difference is a lattice vector,
hence zero. The frame spans, so \(\gamma=1\).

Take any finite orthonormal family of such joint eigenvectors,
with maxima \(x_i\). On the image of \(x_iW\) the average
\(Af_i(y)\) over \(yW\) has modulus at least
\(\|f_i\|_\infty/2\ge1/(2\sqrt{H_r})\). On the union \(Y\)
of these images, every \(yW\) projects injectively. Its
probability density has squared norm \(1/v\). Thus Bessel's
inequality gives
\[
    \frac{v}{4H_r}\#\{i\}\le
    \int_Y\sum_i |Af_i(y)|^2\,dy\le \frac{H_r}{v}.
\]
This proves the bound, since we can take orthonormal bases
separately in the different copies and types.
\end{proof}

\medskip\noindent\textbf{An integral estimate in the cusp.}
We can halve the exponent \(p\) by controlling the mass that
escapes. The useful sets are unions of entire unipotent fibers.
For \(T>\max(1,\Gamma)\) we claim
\[
 \int_{\{R>T+h/2\}}|f|^2
 \le \frac{(r-1)h^2C^2}{4\pi^2T^2}\|\nabla f\|_2^2
\]
for any smooth \(J\)-fixed square integrable cusp with square
integrable gradient.

\begin{proof}
For a proper nonzero \(F\)-subspace \(V\subset F^r\) let
\(P_V\) be its row stabilizer and \(N_V\) the unipotent
radical. Put \(W_V=V_\infty x_\infty\) at a lift \(x\).
Let \(L_V\) be the last minimum of \(\Lambda_x\cap W_V\)
and \(s_V\) the first minimum of the projection of
\(\Lambda_x\) onto \(W_V^\perp\). Put
\(S_V=\{s_V>T L_V\}\).

Both lattices are unchanged under left multiplication by
\(N_V(\mathbb A_F)\). Indeed this radical fixes \(V\)
pointwise and acts trivially on its quotient. At finite places
the projected lattice condition on a rational quotient vector
is precisely local liftability to the indicated lattices.
To obtain one rational lift, adjust any rational lift by
an element of \(V(F)\) approximating the finite adelic
correction inside those open conditions. At infinity orthogonal
projection removes the correction. This also identifies the
projected group with a full lattice. Rational changes of
coordinates preserving \(V\) leave the two lattices unchanged.

On \(S_V\) the first \(k=b_F\dim_F V\) minima lie in \(W_V\)
and the next is at least \(s_V\). Thus the short span determines
\(V\), giving at most one such \(V\) per dimension. Conversely,
if \(R>T+h/2\), take the short span for a largest gap. It
comes from an \(F\)-space \(V\) by \S\ref{w45:up1}.
Lift a shortest nonzero projected vector and reduce its
component along \(W_V\) by rounding in the first \(k\) frame
vectors. This component now has length at most \(k L_V/2\).
The lift has length at least \(\ell_{k+1}\), so
\(s_V\ge\ell_{k+1}-k L_V/2>T L_V\).

On \(S_V\) apply the period construction of \S\ref{w45:up3}
at this gap, which need not be the largest. The \(s\le h^2\)
directions have norm at most \(C/T\). On the period cube
the function has mean zero. Each coordinate derivative is a
right derivative in that same direction at the translated
point, since the radical is abelian. The Fourier series
inequality for nonconstant modes gives
\[
 \int |f(nx)|^2\,dn
 \le \frac{h^2 C^2}{4\pi^2 T^2}\int |\nabla f(nx)|^2\,dn
\]
for probability measure on \(N_V(F)\backslash N_V(\mathbb A_F)\).
The finite stabilizer also fixes the archimedean derivatives.

For each dimension unfold the sum over rational subspaces to
\(P_V(F)\backslash G_r\) for one representative. The group
\(P_V(F)N_V(\mathbb A_F)\) is closed with discrete rational
Levi quotient. It is unimodular since rational conjugation
preserves the radical measure by the product formula.
The quotient integral formula therefore integrates first
over the indicated compact fiber, and \(S_V\) is constant on
that fiber. Fold back and use the cover of the tail on the
left and the multiplicity at most \(r-1\) on the right.
For rank one the tail is empty.
\end{proof}

Take \(T=C_3\sqrt{1+U}\) so large that the omitted squared
norm is at most \(1/4\) for every unit eigenvector through
energy \(U\). On \(Y=\{R\le T+h/2\}\) the same small box
\(W\) is injective at each point after decreasing \(c_0\).
By right invariance and integration along the short paths,
\(\|Af-f\|_2\le c_2\rho\|\nabla f\|_2\le1/4\).
Thus \(\|Af\|_{L^2(Y)}>1/2\). Integrating Bessel's inequality
on \(Y\) gives the improved effective estimate
\[
             N_J(U)\le 4H_r/v\le C'_J(1+U)^{p/2}.
\]

\medskip\hypertarget{w45overlap}{}\noindent
\textbf{The dimension exponent and the finite level.}
We can retain the larger radius \(\rho=c_0(1+U)^{-1/2}\)
by integrating the overlap count. For every open subgroup \(J\subseteq K_f\)
we obtain the effective bound
\[
 \boxed{\displaystyle N_J(U)\le C_{F,r}[K_f:J](1+U)^{l/2}.}
\]
The exponent is half the real dimension of the archimedean
slice. We assert an upper bound only.

\begin{proof}
With \(W=W_\infty J\) at this radius we have
\(v\gg\rho^l/[K_f:J]\). Put
\[
 M(x)=\#\{\gamma\in\mathrm{GL}_r(F):
                 x^{-1}\gamma x\in WW^{-1}\}.
\]
Use the real Hilbert--Schmidt norm for displacements.
Fix \(D_1\) so large that for any two elements
\(g,g_0\in WW^{-1}\) the displacement of \(gg_0^{-1}\)
at infinity is at most \(D_1\rho\).
All constants below depend only on the field and rank.

For each \(V\) use \(S_V\) at a fixed \(T>\max(1,\Gamma)\).
Omit only the part of this set on which the periods of \(N_V\)
of norm at most \(D_1\rho\) span its real archimedean Lie
algebra in the translated coordinates. The periods are
\[
 x_\infty^{-1}(\gamma-I)x_\infty,\quad
 \gamma\in N_V(F),\quad x_f^{-1}\gamma x_f\in J .
\]
They form a full lattice by additive approximation. The span
test is measurable by countable enumeration. It is invariant
under \(P_V(F)\) by reindexing and under \(N_V(\mathbb A_F)\)
by commutativity. Thus the same unfolding applies. Independent
short periods spanning the real space cover the torus with
finite degree. Replace \(C/T\) by \(D_1\rho\) in the Fourier
estimate. The omitted squared mass of a unit eigenvector
through energy \(U\) is at most
\((r-1)h^2 D_1^2\rho^2 U/(4\pi^2)\).
Choose \(c_0\) small enough that this is at most \(1/4\)
and the translation error is at most \(1/4\).

On the retained set \(Y\) we again have \(\|Af\|_{L^2(Y)}>1/2\).
The periodized probability density at \(x\) has squared norm
at most \(M(x)/v\) by \S\ref{w45:up4}. By Bessel's inequality
it suffices to prove \(\int_Y M(x)\,dx\ll1\).

\medskip\noindent\emph{Counting the translates.}
Cut the successive minima at every gap greater than \(\Gamma\).
The short spans form a rational \(F\)-flag. Write \(r_i\)
for its consecutive block ranks, \(1\le i\le s\), and \(L_i\)
for the first minimum in block \(i\). The \(d r_i\) minima
there lie between \(L_i\) and \(\Gamma^{h-1}L_i\).
Put \(w_{ij}=d r_i r_j\).
Partition by \(2^{b_i}\le L_{i+1}/L_i<2^{b_i+1}\)
and put \(B_{ij}=\sum_{k=i}^{j-1} b_k\).

Choose \(r_j\) frame vectors from each block so that their
rational preimages extend the preceding \(F\)-basis. For an
overlap \(g=x^{-1}\gamma x\) the operator \(g_\infty-I\)
maps \(\Lambda_x\) into itself, since \(g_f\in K_f\).
Its values on the chosen vectors determine \(\gamma\).
Take the integer coordinates \(b e_a^*\) of each image, using
the frame index \(b\) of \S\ref{w45:up1}. On a vector of
block \(j\) the image has length \(\ll L_j\), so each
coordinate in block \(i\) has size \(\ll L_j/L_i\).
There are \(d r_i r_j\) such coordinates. Hence
\[
                   M(x)\ll\prod_{i<j}2^{w_{ij}B_{ij}}.
\]

On \(Y\) we save a factor \(2^B\), where \(B=\max_i b_i\)
or zero for one block. We need only treat large \(B\).
Cut at an adjacent pair attaining \(B\), with short subspace
\(V\) of rank \(a\). The next minimum is at least
\(2^B/\Gamma^{h-1}\) times the preceding one. The rounding
argument puts \(x\) in \(S_V\), and every overlap preserves
the short span since its norm is bounded and it preserves
the lattice. Consequently \(\gamma\in P_V(F)\).

Fix all coordinates except those from vectors after the cut
to entries before it. In a nonempty fiber choose \(g_0\).
Then \(g_\infty-g_{0,\infty}\) kills the short span and maps
into it. Hence \(gg_0^{-1}\) comes from \(N_V(F)\), has
finite component in \(J\), and gives a period of norm at most
\(D_1\rho\). Such periods span a proper subspace since \(x\)
was retained. Right multiplication by \(g_{0,\infty}\) is
invertible on this radical space. The \(d a(r-a)\) free
coordinates identify the real radical space with a real
coordinate space of that dimension, since the chosen vectors
are a basis over \(F_\infty\) and the short frame gives real
coordinates on the image. Therefore in this fiber one coordinate
is determined by the others. Its counting bound contained
a factor \(2^{B_{ij}}\ge2^B\), proving the saving.

\medskip\noindent\emph{Measuring the flags.}
For each block pattern the region with the indicated dyadic
indices has measure
\[
                  \ll\prod_{i<j}2^{-w_{ij}B_{ij}} .
\]

For one block use \(H_r\). Otherwise sum over flags and
unfold to the rational lower block parabolic preserving the
standard row flag. In Iwasawa coordinates \(x=nak\) write
\(t_i=|\det a_i|_{\mathbb A_F}\) for the diagonal blocks
and \(z_i=(\log t_i)/(d r_i)\). We have \(\sum r_i z_i=0\).
The covolume of the lattice on the initial flag space of
rank \(R_i=\sum_{j\le i}r_j\) equals
\(c^{R_i}\prod_{j\le i}t_j\) by triangularity and the
determinant formula. It is comparable to the product of
the first \(dR_i\) minima by the frame estimate applied on
this subspace. Taking consecutive ratios gives
\(\exp z_i\asymp L_i\).

In these coordinates the density relative to radical measure,
norm-one block measures, \(\prod_{i<s}d\log t_i\) and compact
probability is proportional to
\[
 \prod_{i<j}t_i^{r_j}t_j^{-r_i}
    =\prod_{i<j}\exp\bigl(-w_{ij}(z_j-z_i)\bigr).
\]
This is the inverse modulus from conjugation on the lower
blocks. Left parabolic and right compact translation act
transitively with compact stabilizer, giving the group measure
up to scale. To bound the scale above, use small fixed boxes
of positive measure in these coordinates with integral finite
components. A compact bump at least one on their product
image gives a computable upper integral in the original
measure by \S\ref{w45:up2}. Divide by a positive lower
integral on the boxes in the displayed density.

After rational unfolding the radical volume is
\(c^{\sum_{i<j} r_i r_j}\) by successive lower diagonals.
Rational Levi conjugation preserves that measure, and the
norm-one block volumes are bounded by \(H_{r_i}\).
Drop the shape restrictions and retain only
\(z_{i+1}-z_i=b_i\log 2+O(1)\). These differences are
linear coordinates on the indicated hyperplane, with fixed
Jacobian. Their volume is bounded independently of the
\(b_i\), proving the measure estimate.

Multiplying by the improved overlap bound leaves
\(O(2^{-B})\). At most \((1+B)^{r-1}\) dyadic lists have
this maximum for a given block pattern. The resulting sum
converges effectively, proving the assertion.
\end{proof}

\medskip\noindent\textbf{A prescribed set of compact types.}
Let \(K_\infty\) be the full maximal compact group at infinity
and put \(q=l-\dim K_\infty\). For a finite set \(\mathcal T\)
of distinct types let \(N_{J,\mathcal T}(U)\) count the full
isotypic dimensions in \(N_J(U)\) for these types. Then
\[
 N_{J,\mathcal T}(U)
 \ll_{F,r} [K_f:J]\left(\sum_{\tau\in\mathcal T}
            (\dim\tau)^2\right)(1+U)^{q/2}.
\]
Indeed use archimedean coordinates \(\exp(H)k\) with
\(H\) Hermitian in the slice, \(\|H\|\le\rho\) and
\(k\in K_\infty\). By polar decomposition the density
is a smooth positive function of \(H\) times compact
probability, with effective bounds on a small closed ball.
Thus \(v\gg\rho^q/[K_f:J]\). Weight the average by
\(\sum_{\tau\in\mathcal T}\dim(\tau)\overline{\chi_\tau(k)}\).
The inner compact integral reproduces the tested vectors
at \(x\exp H\), so the translation error is unchanged.
By Cauchy--Schwarz on the lifts and character orthogonality,
the squared norm of the periodized density is at most
\((M(x)/v)\sum_{\tau\in\mathcal T}(\dim\tau)^2\).

The overlap count used only a fixed operator norm bound
except in the assertion about short periods. In a crossing
fiber the ratio of the two archimedean matrices has the
form \(I+B\), where \(B\) maps \(W_V^\perp\) into \(W_V\)
and vanishes on \(W_V\). Each of the four factors in the ratio
has operator norm at most \(e^\rho\). For \(B\ne0\) take a unit
\(v_0\) in the complement maximizing \(\|Bv_0\|\). Testing on
\((v_0+Bv_0/\|Bv_0\|)/\sqrt2\) gives
\[
 1+\|B\|_{\rm op}+\tfrac12\|B\|_{\rm op}^2
 \le \|I+B\|_{\rm op}^2\le e^{8\rho}.
\]
Hence \(\|B\|_{\rm HS}\le\sqrt h(e^{8\rho}-1)=O_{F,r}(\rho)\).
Increase \(D_1\) and decrease \(c_0\) accordingly. The same
period exclusion and flag sum prove the stated bound.

\medskip\noindent\textbf{Effective tails.}
The compact directions contribute
\(\kappa_\tau\|f\|_2^2\) to the sum of squared derivative
norms. Thus \(\kappa_\tau\le\lambda\). Each standard circle
generator, a real rotation or a complex diagonal rotation,
has squared length two. Hence every torus weight coordinate
of a type needed through energy \(U\) has modulus at most
\(\sqrt{2U}\). This gives a finite computable menu by compact
highest weights. At real places take all extensions or induced
types from the special orthogonal group, including both signs
in rank one. Equivalently, for an integer \(B>\sqrt{2U}\)
use words of length at most \(r(B+1)\) in the defining module
and its dual at each place. Indeed the columns of an integral
dominant weight use at most \(rB\) tensor factors by exterior
powers, using dual columns for negative unitary weights and
either half of the middle exterior power in even special
orthogonal rank. Inducing the restriction of a word back from
the special orthogonal group gives the word and its determinant
twist, costing at most \(r\) additional factors.

Choose a rational \(U\) in any bounded open interval of
positive energies with rational endpoints. Use the right endpoint
for the menu and avoid all cuspidal energies in that menu. By the preceding construction
we have the exact dimension below \(U\). Retain filtered test
vectors with positive Gram determinant until they form a basis,
and orthonormalize. Each lies in a single energy space before
orthonormalization. Its energy is computable by moving \(\Delta\)
onto a compact test with nonzero pairing. Orthogonalization
preserves each energy since distinct energies are orthogonal.
Write \(Q_U\) for the resulting projection and \(P=P_{\rm cusp}\)
at level \(J\). We have
\[
      \|(1+\Delta)^{-1}(P-Q_U)\|\le (1+U)^{-1}.
\]
Thus the cuspidal resolvent has computable finite-rank
approximations in operator norm.

For a computable time \(t>0\), choose a rational \(0<t_0<t\).
For integers \(k\le U\) with \(k+2\ge2p/t_0\) and \(k\ge1\),
the trace norm satisfies
\[
 \|e^{-t\Delta}(P-Q_U)\|_1
 \le C_J\sum_{j\ge k}(j+2)^p e^{-t_0j}
 \le \frac{C_J(k+2)^p e^{-t_0k}}{1-e^{-t_0/2}} .
\]
The first estimate sums over unit intervals. The
\hyperlink{w45overlap}{integrated overlap estimate} permits
\((C_{F,r}[K_f:J],l/2)\) in place of \((C_J,p)\). For the second,
the ratio of successive terms is at most \(\exp(p/(k+2)-t_0)\).
We compute the finite part in the basis above. This gives the
heat operator in trace norm and hence the heat trace, also
with an inserted computable bounded operator of known norm
bound, such as a finite Hecke operator preserving this level.

\KMturn
\section{Angular restrictions on cohomological witnesses}\label{w45:angular}

In \S\ref{w45:step4} we used first cohomology to obtain a positive
test for lists of local width at most one. We now ask what higher
cohomology would have to contain to detect a given simple factor in
Proposition~\ref{w45:support}. We use the simultaneous compact group
\(K\), its connected derived group \(D\) and the field and tensor
compatibilities of \S\ref{w45:factors}, conditional on
\cite{w45:ATCVIII,w45:ATCX}. The first argument concerns only compact
representations.

Fix a simple factor of \(D\) of type \(A_1\) and write \(S\) for its
simply connected cover \(\mathrm{SU}(2)\). Consider all \(K\)-conjugates
of the connected angular circle at infinity. Each normalizes the
factor, and its infinitesimal action on the simple Lie algebra is
inner. On the standard two-dimensional representation of \(S\) the
lifted generator has exponents \(m,-m\), where \(m\ge0\). Thus on a
two-space carrying this standard action the difference of the original
angular exponents has absolute value \(2m\), since the two actions
differ by a scalar at the Lie algebra level. We assume that the resulting
set \(\mathcal M\) consists of nonnegative integers, with
\[
                 0\in\mathcal M,\qquad M=\max\mathcal M\ge2 .
\]
For a rank-two representation with an algebraic adjoint of weight zero
these integers are half the absolute angular differences at the
embeddings of its field. The mixed case occurs when the two angular
characters coincide at some embeddings and differ at others.

\subsection{Two tests with multiplicities}

Let \(W\) be a centered representation over a number field. We assume
that it has a nondegenerate invariant bilinear form of sign \((-1)^q\),
symmetric for even \(q\) and alternating for odd \(q\). Suppose its
angular list is the same multiset \(H\) at all embeddings and every
entry belongs to \(q+2\mathbf Z\). In the next statement all inclusions
count multiplicity.

\begin{proposition}\label{w45:angular-tests}
If the chosen factor is active for \(W\), at least one of the following
conditions holds.
\begin{enumerate}
\item The integer \(q\) is even and for every \(m\in\mathcal M\) we have
\[
                       \{-2m,0,2m\}\subseteq H .
\]
\item For every \(m\in\mathcal M\) there is an integer \(x_m\) such that
\[
       \{x_m+m,x_m-m,-x_m+m,-x_m-m\}\subseteq H .
\]
\end{enumerate}
\end{proposition}

\begin{proof}
In the induction to \(K\), choose a coset summand on which \(S\) acts
nontrivially. Every connected angular circle preserves this summand,
and the field rule gives the list \(H\) there for each conjugate circle.
On restriction to \(S\) choose a nontrivial isotypic component
\[
             V_a\otimes U,\qquad
             V_a=\operatorname{Sym}^a(\mathbf C^2),\qquad a\ge1 .
\]
The \(V_a\) are pairwise inequivalent and self-dual. The form is
therefore nondegenerate on the component. The invariant form on \(V_a\)
induced by the determinant has sign \((-1)^a\). Schur's lemma gives
a nondegenerate form of sign \((-1)^{q-a}\) on the multiplicity space
\(U\).

Each conjugate circle preserves the component. Subtract from its
generator the lifted action on \(V_a\), with exponents
\[
                       am,(a-2)m,\ldots,-am .
\]
The difference commutes with \(S\), so acts on \(U\) and preserves
its form infinitesimally. Its exponents occur in opposite pairs away
from zero. They are integers, since adding any entry of the displayed
list gives an exponent of the original circle. We may diagonalize
separately for each circle.

If \(\dim U\) is odd, a zero exponent occurs on \(U\) at every circle.
At \(m=0\) this gives \(0\in H\), forcing \(q\) even. A nondegenerate
alternating form cannot occur on \(U\) in odd dimension. Thus \(a\)
is even and the central three entries of the displayed list give the
first condition, including three zeros at \(m=0\).

If \(\dim U\) is even, take two entries \(u,-u\) on \(U\), allowing
two copies of zero. On the first copy take \(u+am,u+(a-2)m\). Their
negatives occur on the second copy. These four entries give the second
condition with \(x_m=u+(a-1)m\). In each case the same component works
for all \(m\).
\end{proof}

Both conditions are finite tests. In the second it suffices to try
\(x_m=h-m\) for \(h\in H\). Choosing the condition independently at
each embedding would lose the restriction coming from the parity of
\(\dim U\).

\subsection{The first possible degree}

Let \(X\) be smooth and projective of pure dimension \(d\) over a number
field. Take the full dual of its degree-\(q\) \'etale cohomology, with
semisimplification and centering in the convention of this chapter.
Poincar\'e duality and hard Lefschetz give the required form. For
\(q\le d\) use the cup pairing with the \((d-q)\)-th power of an ample
class over the field. For \(q>d\) reduce to \(2d-q\) up to Tate twist.
Semisimplification preserves the sign of the form. Indeed a simple
submodule is either nondegenerate, in which case we split it off
orthogonally, or isotropic, in which case we pair it with its dual
quotient on the associated graded of the orthogonal filtration and
continue on the middle term. We retain the common Tate multiplier
until centering.

By Hodge--Tate comparison and (R), the list \(H\) has the exponent
\(2p-q\) with multiplicity \(h^{p,q-p}(X)\). These dimensions are
constant across embeddings by base change for the coherent cohomology
of differential forms. Thus \(|h|\le b=\min(q,2d-q)\) for every
\(h\in H\). We apply the tests to the full cohomology group even when
the proposed witness is just one of its summands.

\begin{corollary}\label{w45:angular-degree}
If the chosen factor is active in this cohomology group, then \(b\ge M\).
If \(b=M\), each extreme exponent has multiplicity at least two. In
particular a variety of dimension \(M\) with \(h^{M,0}(X)\le1\) cannot
supply the factor in any degree.
\end{corollary}

\begin{proof}
The first test requires \(b\ge2M\), while the second requires
\(b\ge M+|x_M|\). For \(b=M\) we have \(x_M=0\), giving two copies
each of \(M\) and \(-M\). If \(d=M\), only \(q=M\) can give \(b=M\).
\end{proof}

There is a stronger restriction over totally real fields. Suppose
complex conjugation carries the chosen factor to a distinct one and
the two have the same \(m\) at each conjugate circle. If the witness
field is totally real, complex conjugation fixes every coset in the
induction to \(K\). A summand seeing one factor therefore sees both.
For \(b<2M\) no irreducible representation of their product in that
summand can involve both. Indeed at a common maximum the two positive
highest weights \(a,a'\) would give angular diameter
\(2(a+a')M\ge4M\), exceeding \(2b\). The two nontrivial isotypic parts
are consequently disjoint and orthogonal, and each is preserved by
every connected circle. We can apply the proof of
Proposition~\ref{w45:angular-tests} separately to the two parts,
using the parity and bound on the full list. For \(b=M\) this requires
at least four copies of each extreme exponent.

For instance, the weight-\((5,1)\) example of \S\ref{w45:factors}
has labels \(2,-2\) and \(0,0\) at weight zero. The nontrivial
semisimple action on its two-space has Lie algebra
\(\mathfrak{sl}_2(\mathbf C)\) after complexification, since this is
the only nonzero semisimple subalgebra of
\(\mathfrak{gl}_2(\mathbf C)\). The angular lists are \(4,-4\) and
\(0,0\), so \(M=4\). Corollary~\ref{w45:angular-degree} excludes all
varieties of dimension at most three and all fourfolds with
\(h^{4,0}\le1\) as sources of this factor.

If every source in a collection fails the tests, the entire orbit of
the factor acts trivially on all of their induction summands. This
remains true after taking sums, tensor products, duals, subquotients,
field extensions and either ordinary or tensor induction. We may
therefore discard these sources when searching for this particular
factor. Passing the tests still leaves the arithmetic realization and
the identification of the active factor to be proved. Failure of a
collection of sources gives no negative decision on an arbitrary
proposed arithmetic code.

\subsection{The least rank of a rational orthogonal witness}
\label{w45:pairrank}

We now drop the requirement of realization in cohomology. Use the compact
group and field rules of \S\ref{w45:factors}, including the identification
of centered lines with unitary characters of the norm-one idele class group.
Let \(\mathcal O\) be an orbit of \(d\) factors of type \(A_1\).
Write \(E\) for the field of the stabilizer of one factor. Thus
\([E:\mathbf Q]=d\), and the orbit is the set of embeddings of \(E\).
Take a centered two-space \(Q\) over \(E\) whose restriction to \(D\)
is the standard module of this factor alone. Such an extension exists
by the lemma on extension to the stabilizer in \cite{w45:ATCX}.
At each embedding \(u\) suppose the angular exponents differ in
absolute value by \(2m_u\), with \(m_u\) integral.

The stabilizer of the factor preserves the isomorphism class of its
unique two-dimensional simple module. Orthogonality here means an
invariant nondegenerate symmetric bilinear form. We do not prescribe
the determinant or the Hodge list.

For each involution \(\sigma\ne 1\) of \(E\) over \(\mathbf Q\) put
\(B=E^{\langle\sigma\rangle}\). Form the tensor induction \(T\) of
\(Q\) from \(E\) to \(B\). The tensor of the two determinant pairings
is symmetric with multiplier \(\mu\) equal to the tensor induction
of \(\det Q\). Interchanging the sheets preserves this pairing.
Make the tests
\[
 m_u\equiv m_{u\circ\sigma}\pmod 2\quad\hbox{for all }u,
 \qquad
 \mu_v(-1)=1\quad\hbox{for every place }v\hbox{ of }B .
\]
Only the infinite and ramified places need examination in the second
test.

\begin{proposition}
Assume \(\operatorname{End}^0 Q\) is algebraic at weight zero. Among
centered orthogonal representations over \(\mathbf Q\), algebraic at
weight zero and active on \(\mathcal O\), the least rank is \(2d\)
if some involution passes both tests and \(3d\) otherwise. A simple
representation attains the minimum.

Even without the algebraicity assumption we can form a simple orthogonal
trial of the indicated rank. It is algebraic at weight zero exactly
when \(\operatorname{End}^0 Q\) is. For effectiveness we take \(E,Q\)
as supplied and use the preceding effective field operations, including
tensor induction, angular recovery and effective local data for lines
with a known ramification set.
\end{proposition}

\begin{proof}
A centered line \(\mu\) over \(B\) admits a centered square root
precisely when it passes the sign test. Indeed let \(C\) be the compact
norm-one idele class group. If \(x^2\in B^\times\) for an idele \(x\),
then \(x^2\) is a square in every completion, hence in \(B\)
by Chebotarev applied to the quadratic extension otherwise obtained.
Thus every class in \(C[2]\) has a representative consisting of local
signs. Those supported at finitely many places are dense in their
product. Our test is therefore exactly triviality on \(C[2]\).
In that case \(x^2\mapsto\mu(x)^{-1}\) is a continuous character on
the closed subgroup \(C^2\), by compactness. It extends to \(C\).
Indeed the restrictions of characters span a dense subspace of the
continuous functions on \(C^2\) by Peter--Weyl and Stone--Weierstrass.
Some restriction therefore has nonzero inner product with the
specified character and equals it. The converse follows by squaring.

We construct \(\eta\) with \(\eta^2=\mu^{-1}\) directly.
View centered characters as idele class characters trivial on
the common positive scalar. Put
\(H=B_\infty^\times\prod_{v\nmid\infty}\mathcal O_v^\times\).
On the connected part at infinity halve the radial and angular
exponents of \(\mu^{-1}\). The complex angular exponents are even
by the sign test. Try both signs at each real place. Enumerate finite
moduli divisible by the conductor of \(\mu\), allowing new primes.
At each modulus try all residue group characters whose squares give
\(\mu^{-1}\) on the finite units. Each resulting character \(\lambda\)
of \(H\) is centered. Test it for triviality on generators of
\(B^\times\cap H=\mathcal O_B^\times\), including torsion.
These values square to one, so approximation within \(1/2\)
determines them.

Extend a passing \(\lambda\) trivially across \(B^\times\).
The quotient by \(B^\times H\) is the ordinary ideal class group.
Lift generators of its cyclic factors to ideles \(y_j\), with
orders \(d_j\) in the quotient. Try both square roots \(z_j\)
of \(\mu(y_j)^{-1}\) and require
\[
                 z_j^{d_j}/\lambda(y_j^{d_j})=1 .
\]
Principal ideal arithmetic gives the denominator. For the roots
we find by strict approximation an open semicircle containing
\(\mu(y_j)^{-1}\) and halve a continuous argument there, taking
both signs. The displayed quotient is again a sign.
A passing choice defines \(\eta\) by \(\eta(y_j)=z_j\), since
these power relations suffice in the abelian group and
\(B^\times H\) is open. The root whose existence we proved above
has open kernel on the finite units, since the circle has no small
subgroups. Thus some finite modulus succeeds without (C).

For a passing involution take the ordinary induction of \(T\eta\)
from \(B\) to \(\mathbf Q\). It is orthogonal by the direct sum of
the corrected pairings. On \(D\) its summands are tensor products of
the standard modules in each pair of sheets. These are inequivalent,
and transitivity gives simplicity. The corrected angular list on a pair
is
\[
                   \{\,\pm m_u\pm m_{u\circ\sigma}\,\},
\]
with independent signs. The two scalar shifts are removed in sum
because the corrected multiplier is trivial. The parity test gives
even exponents. If no involution passes, induce \(\operatorname{End}^0 Q\)
ordinarily from \(E\) to \(\mathbf Q\). The trace forms give an
orthogonal representation, again simple by transitivity on inequivalent
summands, now of rank \(3d\). Its angular lists are even.

If the adjoint is algebraic, every radius acts by scalars on the
two-spaces. On each corrected pair its scalar has square one and hence
is one by connectedness. Conversely any witness trivial on the radii
and active on the orbit forces every radius to centralize the corresponding
simple Lie algebras, by injectivity of the differential there. On the
standard module the action is then scalar by Schur's lemma. Since the
adjoint already has even angular exponents, this proves the asserted
equivalence and excludes any such witness on a negative trial.

For minimality, restrict an arbitrary orthogonal witness to \(D\).
Group its isotypic components into \(K\)-orbits and choose one orbit
seeing our factors. Each component involves \(s\ge1\) of them, has
dimension at least \(2^s\), and the supports cover all \(d\) factors
with constant multiplicity \(r\ge1\). If the common component dimension
is \(a\), the chosen orbit contributes \(ard/s\). In particular it
contributes at least \(2d\). For \(s=1\) a component of dimension two
is impossible, since a single standard module has only an alternating
invariant form and is orthogonal to all inequivalent types. For \(s=3\)
the only dimension below nine is eight, likewise excluded by the
alternating tensor of three standard forms. For \(s\ge4\) we have
\(2^s\ge3s\). For \(s=2\) the only dimension below six is four, given
by two standard modules with no further factors or multiplicity.
Thus a rank below \(3d\) forces disjoint pairs, with \(r=1\).

The partner map commutes with the Galois action on the embeddings of
\(E\). Such a matching comes from an involution of \(E\), since the
partner of the inclusion is fixed by the absolute Galois group of
\(E\) and so maps \(E\) onto itself. The stabilizer of this pair is
\(K_B\). Its four-space differs from \(T\) by a centered line, by
Schur's lemma on \(D\). The invariant form restricts nondegenerately
there and is unique up to scale. Consequently the line must square
to \(\mu^{-1}\) and the corrected list must be even. This proves
necessity of both tests.
\end{proof}

For an orbit field quadratic over a totally real field of degree \(h\)
the alternatives are \(4h\) and \(6h\). We must consider every
involution, since the given quadratic presentation need not be unique.
This construction selects a smallest trial before deciding radial
triviality. It does not decide that last condition.

\clearpage
\section{Full traces at one finite level}\label{w45:finite-trace}\label{route:45:17}

We return to (B) for a single centered cusp. A full trace on a fixed
space records the contribution of a quotient even when the surrounding
induction is reducible. We use this fact to allow a closed range of
unramified twists crossing reducibility points.

Fix a finite place, write \(k=F_v\), \(q=q_v\), and choose a uniformizer
\(\varpi\). Put \(G=\mathrm{GL}_r(k)\), \(K=\mathrm{GL}_r(\mathcal O_k)\)
and \(K_l=1+\varpi^l M_r(\mathcal O_k)\) for \(l\ge1\).
Write \(\chi_z(g)=z^{v(\det g)}\).
We use admissibility, genericity of cuspidal factors, the restricted
tensor product and the classical local classification. In particular a
genuine generic factor is a full irreducible normalized standard
induction \cite[\S2.2.4]{w45:Hloc}. We use the Langlands quotient and
the commutativity of induction in the Grothendieck ring
\cite[Theorem~3.3 and Proposition~3.5]{w45:BR}. We also use the row
newform theorem and its conductor convention
\cite[Theorems~3.1 and~3.9]{w45:Hloc}, with the character case immediate.

\begin{theorem}\label{w45:single-depth}
Give a nonzero continuous vector in one centered cuspidal copy by
effective evaluation on compact sets, or its good polynomials off a
finite set and a source window promised to contain that copy. We can
find the finite conductor exponent \(C\). Suppose we have effective
tables through conductor \(C\) and rank \(r\) of essentially
square-integrable blocks modulo unramified twist, with unitary
representatives. We require their conductors, finite unramified
stabilizers and algebraic models for principal invariants and
translations between levels. Then finitely many normalized traces at
the single principal depth \(l=\max(1,C)\) recover the local Langlands
data. With the corresponding matched block parameters and conductor
compatibility this recovers the Weil--Deligne class, including
monodromy. The continuous coordinates are given to arbitrary precision
up to permutation and the finite identifications.
\end{theorem}

\begin{proof}
\emph{Observed spaces.}
Use \S\ref{w45:upperproof} and the change of type and level in
\S\ref{w45:substitute}. This part of the latter argument requires
only a nonempty source and its good data. For a vector input, find a
nonzero projection to a principal level and full type by compact
averaging and strict evaluation. Compact Fourier completeness and
shrinking principal subgroups ensure success. Read good eigenvalues
by coset sums and division at a nonzero value. Pairing with a smooth
compact test of nonzero pairing and moving the Laplacian to the test
gives an energy bound.

Keep nonzero spaces at all other places. At row depth \(j\ge0\)
average over the subgroup fixing the last row of the identity modulo
\(\varpi^j\), using \(K\) at zero. This is an idempotent on the
computed principal space at depth \(\max(1,j)\). Round its trace.
The first positive result occurs at \(j=C\). On every principal space
the other places multiply local dimensions and traces by the same
positive integer. Thus we obtain local traces divided by local dimension
without knowing that integer. We compensate finite translations by the
common positive scalar on the norm-one slice.

\emph{A compact range.}
Write the genuine induction with unitary discrete blocks \(\delta_i\)
of ranks \(r_i\), twisted by \(\chi_{z_i}\). Every permutation gives
the same irreducible module by commutativity in the Grothendieck ring
and finite length. Put a chosen nonempty proper subset of blocks first,
of total rank \(d\), and set \(a=\operatorname{diag}(\varpi I_d,I_{r-d})\).
In the induced model let \(e\) average over a sufficiently deep
principal subgroup so that evaluation at \(1\) on the fixed space is
nonzero. A section supported on the identity double coset with a
nonzero invariant tensor there suffices. For each fixed section \(f\),
\[
 (e\pi_v(a)e f)(1)
   =q^{-d(r-d)/2}\prod_{i\ {\rm first}}
       \bigl(\omega_{\delta_i}(\varpi)z_i^{r_i}\bigr) f(1),
\]
where \(\omega_{\delta_i}\) is the central character.
Indeed factor a principal element as \(p\bar n\) by block elimination,
with \(p\) in the inducing parabolic and \(\bar n\) in the opposite
radical, both at the same depth. The element \(a^{-1}\bar n a\)
remains at that depth. The Levi part of \(p\) fixes \(f(1)\), and
normalized induction supplies the displayed modulus factor.
A nonzero coordinate of evaluation is a left eigenfunctional. The
compression is a contraction in the inherited unitary norm, so its
eigenvalue has modulus at most one. The product
\(\prod_i |z_i|^{r_i}\) is one by the central character. Taking each
singleton and its complement gives
\[
             q^{-(r-r_i)/2}\le |z_i|\le q^{(r-r_i)/2}.
\]
For one block the center alone gives the result.

\emph{Candidates and visibility.}
Use all block lists of total rank \(r\) and total conductor \(C\),
by conductor additivity for the parameter. Take the closed annuli
just obtained and order by nondecreasing \(|z_i|\), allowing ties.
The resulting standard modules \(M\) have finite length.
Each block has principal invariants at depth \(l\) since its own
conductor is at most \(C\) and the principal subgroup fixes its new
line. We show that every nonzero quotient of \(M\) is visible at
this same depth.

Write \(P=L N\) for the inducing parabolic, \(\bar N\) for its
opposite radical and \(\rho\) for the Levi representation. The Levi
invariants at this depth generate \(\rho\) by irreducibility of the
individual blocks. For such an invariant \(u\) take the right
\(K_l\)-fixed section supported on \(P K_l\) with value \(u\) at
identity. On the open cell \(\bar N\) it is \(1_U u\), where
\(U=\bar N\cap K_l\), by block elimination. Its right translate by
\(m\in L\) has support \(mUm^{-1}\) and value
\(\delta_P(m)^{1/2}\rho(m)u\) there, with \(\delta_P\) the modulus.
Choose a central Levi element \(s\) having successive scalar blocks
\(1,\varpi,\varpi^2,\ldots\). Conjugation by \(s^a\) contracts
\(\bar N\) as \(a\) increases. Use \(ms^a\) and the initial value
\(\rho(s^{-a})u\) to obtain arbitrarily small subgroup supports with
the same desired value up to a nonzero scalar.

Every compact open subset of \(\bar N\) is a finite disjoint union
of right cosets of any sufficiently small open subgroup. Right
translations now give its indicator times each \(\rho(m)u\), hence
arbitrary such values by linear combinations. This generates all
compactly supported locally constant sections on the cell. Translates
of the cell cover \(P\backslash G\), and a finite disjoint clopen
refinement gives all sections. Thus \(M\) is generated by its
\(K_l\)-invariants. For \(P=G\) this is immediate. In particular the
Langlands quotient has nonzero invariants.

\emph{Finite comparison.}
Let \(e_l\) denote probability averaging over \(K_l\). The algebra of
compressed translations is generated by \(K/K_l\), the two central
uniformizer shifts and the probability double cosets of the diagonals
with an initial string of \(\varpi\)'s followed by ones. Indeed, for
diagonals \(a,b\) of weakly decreasing valuations,
\(K_l a K_l b K_l=K_l ab K_l\). Factor the middle principal matrix
as upper times lower by elimination from the last pivot. Move the
upper part to the left across \(a\) and the lower part to the right
across \(b\). Probability convolution and Cartan decomposition give
the assertion.

In the compact picture the space \(e_l M\) is a sum over
\((P\cap K)\backslash K/K_l\) of tensors of the block principal
spaces, since \(K_l\) is normal in \(K\). Its dimension is fixed on
each family. Factoring the translated representatives in \(P K\)
and averaging computes each compressed matrix by the supplied
translations, using deeper levels as needed. Twists multiply the
summands by determinant powers, so all entries are Laurent polynomials
in the \(z_i\) with algebraic coefficients. Take \(D\) bounding all
candidate dimensions and the observed global dimension at this depth.
Compare traces divided by dimension for every generator word of length
at most \(2D^2\), including the identity. For any two spaces the joint
matrix image has dimension at most \(2D^2\). Once successive word spans
agree they are stable under every generator. Thus equality on these
words gives equality throughout the algebra.

To see why the traces suffice, for a smooth simple \(S\) with
\(e_l S\ne0\) the space \(e_l S\) is simple for the compressed algebra
and determines \(S\). Indeed any nonzero vector generates, and averaging
its translates proves the first assertion. An intertwiner \(T\) of
two such spaces extends by
\(\sum_i a_i u_i\mapsto\sum_i a_i T u_i\) for group algebra elements
\(a_i\) and invariant \(u_i\). A nonzero image of a zero relation
would be detected by some \(e_l g\), contradicting intertwining for
\(e_l g a_i e_l\). This proves the second assertion by extending the
inverse as well.

Apply \(e_l\) to a composition series of \(M\). This is exact by
averaging. Distinct visible simples have distinct maximal two-sided
annihilators in the compressed algebra by Burnside's theorem and
uniqueness of the simple module of a full matrix algebra. The Chinese
remainder theorem gives an operator acting by identity on a selected
simple and zero on every other one in the finite comparison. Additivity
of trace in the filtration then rules out every visible constituent
different from the true simple. In particular the Langlands quotient
is the true module by visibility. This step uses the trace of the
whole space, since a single coefficient could miss a quotient.

The true list survives. Uniqueness of Langlands data identifies one
output modulo permutations and self-twists. The trace equalities are
closed tests with enumerable violations on the compact families.
The unique-image search of \S\ref{w45:inputs} therefore terminates
at every precision and separates the finite discrete labels.
\end{proof}

The trace argument takes the tables as input. We construct them in \S\ref{w45:boundedtable}. For instance, with matched
normalized supercuspidal blocks \((\sigma,\rho)\) the length-\(b\)
block has conductor \(b\,a(\rho)+(b-1)\dim\rho^I\) by the
Artin--Deligne formula, where \(I\) denotes inertia. Its internal
monodromy string is retained in the output. The argument above
neither constructs those matches nor needs a conductor bound for
probes distinguishing them. It uses no positive spectral census.

\KMturn
\section{Computing the finite tables}\label{w45:boundedtable}

We now construct the tables used in Theorem~\ref{w45:single-depth}.
The difficulty is to know when a search for supercuspidals is complete.
We replace that search by a calculation on a bounded set of double
cosets. We first work entirely on the representation side. We use
the established local correspondence in passing to Weil parameters.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1pt,y=1pt,kmstep/.style={font=\small,align=center,inner sep=3pt,
    minimum width=118pt,minimum height=37pt,draw=KMnavy,line width=.55pt},
    kmnext/.style={-{Stealth[length=4.2pt]},draw=KMnavy,line width=.7pt}]
\node[kmstep,fill=KMmist] (a) at (0,0) {Rank and level\\ \(m,l\)};
\node[kmstep,fill=KMmist] (b) at (144,0) {Cartan gaps\\ \(a_i<B\)};
\node[kmstep,fill=KMmist] (c) at (288,0) {Cuspidal ideal\\ \(I_l\subset W_0\)};
\node[kmstep,fill=KMmint] (d) at (288,-66) {Supercuspidals\\ of conductor \(\le C\)};
\node[kmstep,fill=KMmint] (e) at (144,-66) {Weil candidates\\ of the same count};
\node[kmstep,fill=KMsand] (f) at (0,-66) {Matched pairs\\ by local converse};
\draw[kmnext] (a)--(b);
\draw[kmnext] (b)--(c);
\draw[kmnext] (c)--(d);
\draw[kmnext] (d)--(e);
\draw[kmnext] (e)--(f);
\end{tikzpicture}
\caption{Computing a finite local table. We take \(l=\max(1,C)\).
The ideal determines the representation list. The local correspondence
supplies the equality of counts, and lower-rank probes separate the pairs.}
\label{w45:fig:computing}
\end{figure}

\subsection{A bound for the fixed space}
Fix a rank \(m\ge1\) and a principal depth \(l\ge1\) over the
nonarchimedean field \(k\) of \S\ref{w45:finite-trace}. Here
\(K=\mathrm{GL}_m(\mathcal O_k)\) and \(U=K_l\).
Normalize the central character to be one on \(\varpi I_m\) by an
unramified twist. Write
\[
 G_0=\mathrm{GL}_m(k)/\langle\varpi I_m\rangle,\qquad
 H=C_c^\infty(G_0),\qquad H_l=e_l H e_l
\]
with convolution and \(\operatorname{vol}(K)=1\).
The center of \(G_0\) is compact. Let \(J=[K:U]\), \(s=m-1\), and put
\[
        L=\max(1,2sJ^2),\qquad B=2J^2L^s .
\]
Let \(t_i=\operatorname{diag}(\varpi I_i,I_{m-i})\) and let \(T_i\)
be its probability double coset at level \(l\), for \(1\le i\le s\).
By the triangular factorization in \S\ref{w45:finite-trace}, these
operators commute. With \(h,h'\) ranging over \(K/U\), the products
\[
          hT_1^{a_1}\cdots T_s^{a_s}h',\qquad a_i\ge0,
\]
span \(H_l\). Each is a probability double coset, with \(a_i\) the
successive gaps of its decreasing Cartan exponents.

\begin{lemma}\label{w45:cartancut}
A simple finite-dimensional \(H_l\)-module \(V\) of dimension \(d\)
satisfies \(d\le B\). If \(V\) comes from a supercuspidal
representation, then \(d^2\le B\), and any double coset with some
gap at least \(B\) acts by zero.
\end{lemma}

\begin{proof}
First suppose the \(T_i\) act nilpotently. A monomial divisible by
\(T_i^L\) gives an element of
\[
              \operatorname{Hom}_{\mathbf C[x]}(V,T_i^L V),
              \qquad x\ \text{acting by }T_i.
\]
At most \(d/(L+1)\) Jordan blocks survive in the target. For each
target block, the dimension of the homomorphisms into it is at most
\(d\), since two blocks of lengths \(a,b\) contribute \(\min(a,b)\).
There are \(L^s\) remaining monomials. Allowing both compact factors
and applying Burnside's theorem gives
\[
          d^2\le J^2\bigl(L^s+s d^2/(L+1)\bigr).
\]
The second term absorbs at most half of the left side.
In general restrict the commutative algebra to the simultaneous
generalized eigenspaces. On each subtract the respective scalar
parts before applying the same monomial estimate. The restriction
into the direct sum is injective. There are at most \(d\) summands
and the sum of their squared dimensions is at most \(d^2\). We obtain
the same inequality with \(dL^s\) in place of \(L^s\), giving \(d\le B\).

For a supercuspidal the smooth matrix coefficients are compactly
supported modulo the center \cite{w44:BZ,w26:BushnellKutzko1993}.
Each functional on \(V\) extends to a smooth functional by averaging
over \(U\). The powers \(T_i^a\) are compressions of \(t_i^a\),
which escape every compact set. Pairing two finite bases proves
nilpotence. Each nilpotence index is at most \(d\), proving the
cutoff. For \(m=1\) there are no gaps and the argument uses only
the compact group.
\end{proof}

\subsection{Extraction by finite linear algebra}
\begin{theorem}\label{w45:boundedcorner}
We can list, without repetitions, the normalized supercuspidals
with \(K_l\)-invariants, compute their principal spaces and
translations at arbitrary levels, and sort the list by conductor
and unramified twist.
\end{theorem}

\begin{proof}
Let \(W_0\) be spanned by the double cosets with all gaps below \(B\).
Take the finite generators above, including their adjoints.
Starting from \(W_0\), put
\[
 W_{a+1}=\{f\in W_a: gf,fg\in W_a
              \text{ for every generator }g\}.
\]
We multiply in the full algebra, retaining the equations for
coefficients outside the box. Each step uses finite coset arithmetic.
Equality gives the largest two-sided ideal \(I_l\) contained in
\(W_0\), after at most \(\dim W_0\) strict drops. Inversion reverses
the gaps, so \(I_l\) is closed under \(f^*(x)=\overline{f(x^{-1})}\).
The functions \(x\mapsto\lambda(\pi(x^{-1})v)\) for \(U\)-fixed
vectors and fixed smooth duals of any normalized supercuspidal lie
in \(I_l\). Indeed their span is a bimodule and
Lemma~\ref{w45:cartancut} places it in the box.

Left convolution on \(I_l\) with the \(L^2\) inner product is a
faithful star representation, since \((ff^*)(1)>0\) for \(f\ne0\).
Thus \(I_l\) is a sum of full matrix algebras. We can find matrix
units over the complex algebraic numbers. Try each decomposition
of the dimension into squares and solve the multiplication,
adjoint and basis conditions in real and imaginary parts by
real closed field elimination. The empty algebra gives an empty list.

Choose one self-adjoint primitive projection \(p\) in each summand.
We have \(pHp=pH_lp=pI_lp=\mathbf C p\). The left translates of
\(p\) span \(Hp\), and every nonzero \(w\in Hp\) generates \(p\)
since \(w^*w\) is a nonzero multiple of \(p\). Convolution here is
a finite combination of translations on each smooth vector.
Thus \(Hp\) is irreducible.

We check admissibility and give a bound for computing deeper spaces.
Write \(\pi\) for left translation and \(f=\pi(h)p\) with \(h\in K\).
The Cartan spread, the largest exponent minus the smallest, is
subadditive by the operator norms of a matrix and its inverse.
It is at most \(s(B-1)\) on the box. Hence \(T_i^a f=0\) for
\(a>2s(B-1)\), since its support lies both in the box by ideality
and in \(U t_i^a U\operatorname{supp}(f)\), disjoint from the box.

For \(j\ge l\) write \(T_{i,j}\) for the same double coset operator
at depth \(j\). Let \(N_i(c)\) be the upper right rectangle with
entries in \(\varpi^c\mathcal O_k\) and identity diagonal blocks.
For \(b\ge0\) we have
\[
 T_{i,j}^{\,b}f=\pi(t_i^b)
            \int_{N_i(j-b)}\pi(n)f\,dn ,
\]
with probability measure. Indeed factor a principal matrix into
upper rectangle, block diagonal and lower rectangle. The upper
coordinate has uniform distribution by left translation.
Conjugation by \(t_i^{-b}\) enlarges it as displayed, while the two
remaining factors stay in \(K_j\) and fix \(f\).
Taking \(b=a+j-l\) gives the very same average as at depth \(l\).
It vanishes for \(a>2s(B-1)\). Since \(e_j Hp=H_jp\), Cartan
decomposition at depth \(j\) now gives a finite spanning list.
We compute bases and translations by finite cosets, passing to
a deeper principal subgroup contained in the required conjugate
for each translate. Shallower levels follow by averaging.

All smooth dual vectors are represented by the invariant \(L^2\)
pairing, by restricting to a finite-dimensional fixed space and
averaging. Pairings of two compactly supported functions have
compact support on \(G_0\). The coefficient criterion therefore
gives supercuspidality. Conversely each desired simple corner
embeds in \(I_l\) by the coefficient map with a fixed nonzero
dual vector. The matrix summands exhaust these simples without
repetition, and a nonzero simple corner determines the group
representation by \S\ref{w45:finite-trace}.

The row averages give the conductor by the newform theorem.
A twist preserving our normalization has parameter in \(\mu_m\).
Twist the generator matrices by the determinant powers and solve
the finite intertwining equations to find both orbits and stabilizers.
\end{proof}

\subsection{The discrete series}
For a ceiling \(C\) use \(l=\max(1,C)\). The new line puts every
required supercuspidal on our list. For a unitary seed \(\sigma\)
of rank \(m\) put \(\nu=|\det|_k\) and retain lengths \(b\)
with \(mb\le r\).
First set the common twist of each block to one. Realize \(\mathrm{St}_b(\sigma)\) as the unique irreducible submodule of the descending normalized induction
\[
     \sigma\nu^{(b-1)/2}\times\sigma\nu^{(b-3)/2}
                      \times\cdots\times\sigma\nu^{-(b-1)/2}.
\]
This follows from the ascending cosocle for the dual seed by duality
\cite[\S2.3]{w45:LMloc}. We use conductor compatibility and the formula
at the end of \S\ref{w45:finite-trace}. There \(\dim\rho^I\) is one
for an unramified line and zero otherwise, by irreducibility and
cyclicity of the unramified quotient. Hence \(a(\sigma)\le C\) for
every required block. Retain precisely those lengths within the rank
bound for which
\[
      b\,a(\sigma)+(b-1)\dim\rho^I\le C.
\]
For these blocks the new line is visible at every depth \(j\ge l\).
The bound on the seed alone would not justify this step.

In any induction \(P=MN\) used here, the compact picture at \(K_j\) is a direct sum over \((P\cap K)\backslash K/K_j\) of tensor products of the inducing principal spaces. This follows from \(G=PK\) and normality of \(K_j\) in \(K\). Translations are computed by factoring the translated representatives into \(P K\), applying the inducing matrices with the square root of the modulus, and averaging for double cosets. A fixed translate is evaluated at a sufficiently deep level, found by conjugating principal groups into the original level. All these operations before introducing variable twists are exact algebraic calculations.

Use the generators at depth \(j\) of \S\ref{w45:finite-trace}.
Find a simultaneous invariant subspace of least positive dimension by polynomial equations in Grassmannian charts over the algebraic numbers. It must equal the fixed space of the socle. In fact the group module generated by any such nonzero subspace \(U\) contains the unique irreducible submodule by finite length. Its fixed space is exactly \(U\) by averaging the translates of \(U\). This also shows that the calculated spaces at different depths lie compatibly in the same ambient induction.
By uniqueness of segment data the unramified stabilizer is that of the
seed. This constructs the representation tables of
Theorem~\ref{w45:single-depth}.

\subsection{Matching without an arithmetic count}
Over a completion of a number field we use effective local arithmetic
and the established local correspondence with its supercuspidal,
central character, twist, conductor and pair compatibilities
\cite{w26:HarrisTaylor2001,w44:Ca,w38:JPSS1983}.

We use exact arithmetic in finite extensions, including embeddings,
composita, ramification groups, residue rings, finite reciprocity,
finite character tables and algebraic numbers. We send a uniformizer
to geometric Frobenius and use this same convention in the Euler
determinant and the Lubin--Tate action. We take \(\psi\) of conductor
\(\mathcal O_k\), for instance by scaling the trace character by a
generator of the inverse different. We use the positive Fourier sign.

Count the \emph{individual} normalized supercuspidals through
conductor \(C\) before taking twist orbits. An irreducible Weil
partner has finite image. A power of a Frobenius lift representing
\(\varpi\) centralizes the finite inertia image, hence acts by a
scalar of \(m\)-th power one. The finite quotient extends to the
absolute Galois group by profinite completion. Enumerate finite
Galois extensions and their irreducible characters. Splitting fields
of separable polynomials over the dense number field suffice by
Hensel's and Krasner's lemmas. Filter by rank, conductor and
determinant normalization. Compare characters on composita to remove
duplicates. For the determinant use reciprocity on the finite abelian
quotient, searching unramified and Lubin--Tate levels until their
compositum contains the field cut out by the character, then using
Frobenius and the unit action \cite{w22:Serre1979,w26:Serre1967}.
Stop at the computed count, also when it is zero.

Rank one uses reciprocity. Induct on \(m\), comparing central characters first. Then test against normalized supercuspidals of ranks \(1\le t\le\lfloor m/2\rfloor\) with increasing conductor ceilings, using the lower rank matches. Delete a pair when the arithmetic and analytic gamma factors disagree. The normalized candidates are unitary. We explain the finite computations for an additive character of conductor \(\mathcal O\) and self-dual additive measures.

On the Weil side tensor in a finite quotient, take inertia invariants for Euler factors and use induction in dimension zero for epsilon factors \cite{w39:Constants}. In the character lattice write the representation minus its dimension times the trivial character as an integral combination of \(\operatorname{Ind}_H(\chi-1)\) for linear characters \(\chi\). Indeed apply Brauer induction to the trivial character and use the projection formula. In the resulting elementary groups the irreducibles are monomial. For a line induced from a subgroup, first subtract the induced trivial line, then telescope the permutation character minus its degree up a subnormal chain with cyclic prime quotients, available by nilpotence. The regular characters of those quotients split into lines. Thus integer linear algebra finds a decomposition. For this integral generation statement and the induction rule see
\cite[\S1.10(i), Theorem~4.1]{w39:Constants}.

For a subgroup field \(E\) take \(\psi_E=\psi\circ\mathrm{Tr}_{E/k}\)
and its self-dual measure. In the Tate equation take the indicator of
\(1+\mathfrak p_E^a\) for positive \(a\) large enough to kill the
multiplicative character on this group. Its original integral is
nonzero. Its Fourier transform is
\[
 \operatorname{vol}(\mathfrak p_E^a)\psi_E(y)
       \mathbf 1_{\mathfrak p_E^{-a}\mathfrak D_{E/k}^{-1}}(y),
\]
since the annihilator of \(\mathcal O_E\) is the inverse different.
After finitely many shells the phase is one. The unit integral then
vanishes for a ramified line and otherwise gives a geometric tail.
Remove the Euler ratio to obtain epsilon, using
\(q_E^{-s}=(q^{-s})^{f(E/k)}\), with \(f\) the residue degree.
Restore the trivial summands and form
\(\epsilon(s,V,\psi)L(1-s,V^\vee)/L(s,V)\).

On the split side change from left to right translation by \(x\mapsto x^{-1}\) on the argument of each function. Take \(w\) in this right translation model and
\[
     W(g)=\int_{N_m} w(xug)\psi_{N_m}(u)^{-1}\,du
\]
with \(N_m\) upper unitriangular and the usual sum of the simple root entries in the character. Use the inverse character for the probe. These are finite coset integrals on compact arguments. Some choice of \(x,w\) gives a nonzero functional at \(g=1\). Indeed put \(S=\operatorname{supp}w\) in the central quotient.
The subgroup \(N_m\) embeds in that quotient. The intersection
\(N_m\cap S^{-1}S\) has an effective compact bound, since on compact
lifts determinant one bounds the possible central powers. Enclose the
intersection in the subgroup \(U_R\) given by
\(v(u_{ij})\ge -(j-i)R\) for \(i<j\). If \(xu_0\in S\) with
\(u_0\in U_R\), then every \(u\in N_m\) with \(xu\in S\) belongs
to \(u_0U_R=U_R\). The twisted average over \(U_R\) at \(x\) is
therefore zero or the full integral divided by the volume. If every
full integral vanished, each vector would be killed by such an average.
A Whittaker functional is unchanged by these twisted averages, contrary
to genericity. Algebraic spanning vectors and dense arguments suffice by local constancy. The resulting translates span the Whittaker model by irreducibility.

For completeness, the integrals in \cite[(2.1)--(2.2), Theorem~2.3]{w38:JL} are finite Laurent calculations here. The first Whittaker function has support in \(N_m\langle\varpi I_m\rangle C_0\) for an effectively bounded compact \(C_0\) with bounded inverse, by lifting \(x^{-1}\operatorname{supp}w\). This also holds for the dual Whittaker function and its fixed Weyl translates, by inverse transpose and reversal of the rows. In the integral of index \(0\le j\le m-t-1\) the argument is
\[
            \begin{pmatrix} g&0&0\\ X&I_j&0\\0&0&I_{m-t-j}\end{pmatrix}.
\]
The fixed last row bounds the central power in both directions. Wedges of the last \(i\) rows are unchanged by upper unitriangular multiplication, so their minors are bounded. Each entry of \(X\) is such a minor up to sign, using its row, all subsequent rows, its column and the subsequent identity columns. Right multiplication clearing \(X\) now puts \(\operatorname{diag}(g,I)\) in \(N_m C_1\) for another effectively bounded compact with bounded inverse. The lower-left block of the compact factor must be zero. Its leading block and inverse are bounded, giving a compact bound for \(g\) modulo \(N_t\). Thus Iwasawa coordinates involve finitely many valuations, as also follows from the bottom row wedges of \(g\). Compact subdivision evaluates the remaining locally constant integrands. Search for a nonzero index-zero denominator, which exists by the fractional ideal theorem. Use identical quotient Haar measures in the two integrals, self-dual
measure in every matrix entry and the right Weyl translate
\(\rho(\omega_{m,t})\widetilde W\) of the dual function.
The reflected integral of index \(m-t-1\) in that functional equation divided by this denominator and by \(\omega_{\rm probe}(-1)^{m-1}\) gives the gamma factor \cite{w38:JPSS1983,w38:JL}.

True matches survive by pair preservation. Two different models remaining for the same parameter would have equal central characters. By \cite[Theorem~1.3 and Conjecture~1.2]{w38:JL} some supercuspidal probe through half rank distinguishes them. Normalizing that probe by an unramified twist translates the variable on both sides. Thus after finitely many tests the graph is a matching, at which point we stop. This uses no prior conductor bound on distinguishing probes.

\begin{corollary}
Under these classical imports and effective field conventions the
finite-place recovery of Theorem~\ref{w45:single-depth} needs no
supplied table or arithmetic count. It applies to a genuine
centered copy. It neither recognizes arbitrary proposed good
polynomials nor constructs a prescribed native marking.
\end{corollary}

\clearpage
\section{Recovering the infinite places}\label{w45:archfinite}

The obstruction at infinity is already visible for a complex
place. The center of the enveloping algebra gives two multisets,
but we have to say which entry of the first belongs with which
entry of the second. At a real place an infinitesimal character
alone cannot tell a line from its sign twist. We retain the full
compact action to make both distinctions.

\begin{theorem}\label{w45:arch-reading}
For either genuine input of Theorem~\ref{w45:single-depth}, we
can recover the archimedean Langlands data of the centered copy.
The signs, angular weights and block ranks are exact. The complex
shifts are obtained to arbitrary precision as an unordered list
with the block labels attached. After one nonzero compact type is
specified, a finite collection of normalized traces suffices at
every precision. The collection can be chosen from the rank, place
and that type alone.
\end{theorem}

We use the compact search of \S\ref{w45:upperproof}, the global
decomposition and change of type in \S\ref{w45:substitute}, and
the classical real and complex classification. Specifically,
generic factors are full irreducible inductions of Langlands type
\cite[\S\S2.2.2--2.2.4]{w45:Hloc}. We use the unique Langlands
quotient, infinitesimal characters and triangularity for the full
standard modules \cite[Theorem~3.3, \S5, Proposition~6.1 and
\S9]{w45:BR}. We allow reducible standard modules in the search.

\begin{proof}
Fix \(v\mid\infty\) and write \(G=\mathrm{GL}_r(F_v)\),
\(K=O(r)\) or \(U(r)\). Start with a nonzero space at a principal
finite level and a full product type by the observed-space argument
of Theorem~\ref{w45:single-depth}. Write \(T_0\) for its type at
\(v\) and \(e_0\) for projection to that entire isotypic space.
We keep the other factors fixed.

\medskip\noindent\textbf{A finite list of labels from one type.}
Write \(a\in\mathbf C\) for a shift. The possible blocks and
their infinitesimal entries in normalized induction are
\[
\begin{array}{@{}lll@{}}
\toprule
\text{block}&\text{label}&\text{entries}\\
\midrule
\operatorname{sgn}^{\epsilon}|\cdot|^a&
  \epsilon=0,1&a\\
D_{k+1}|\det|^a& k\ge1 & a+k/2,\ a-k/2\\
(z/|z|)^k|z|_{\mathbf C}^a& k\in\mathbf Z&(a+k/2,\ a-k/2)\\
\bottomrule
\end{array}
\]
Here \(D_{k+1}\) has least absolute rotation weight \(k+1\).
In the last row \(|z|_{\mathbf C}=z\bar z\) and the entries
belong to separate multisets.

For each ordered block shape of total rank \(r\), write \(P=MN\)
for the corresponding parabolic, \(K_M=K\cap M\), and \(W\)
for the inducing space. The compact picture of the full induction
\(I\) has
\[
 e_T I \simeq T\otimes\operatorname{Hom}_{K_M}(T,W),
 \qquad u\otimes B\longmapsto [k'\mapsto B(T(k')u)] .
\]
Restrict \(T_0\) to \(K_M\). Its finitely many summands bound all
the angular weights of the complex lines and give all possible
real signs. A real two-dimensional block must meet one of the
absolute rotation weights \(k+1+2j\), \(j\ge0\), in that restriction.
This bounds \(k\) too. Retain just the lists with nonzero Hom
space. The dimensions \(d_I=\dim e_0 I\) are independent of the
shifts. No bound on an unknown continuous parameter enters this
finite list.

\medskip\noindent\textbf{Computing a trace.}
For a finite sum \(e\) of full type projections containing \(e_0\),
take words \(L\) in Lie generators, compact translations by a dense
subgroup of algebraic points and type projections. Include the empty
word. Use the readings
\[
            t_{e,L}(I)=\frac{\operatorname{tr}_{eI}(eLe)}{d_I}.
\]
Compute them globally with the same denominator convention. Both
numerator and denominator acquire the same factor, the dimension
of the fixed spaces at the other places. The change of type in
\S\ref{w45:substitute} computes a basis for every summand. To read
a differentiated matrix, find compactly supported smooth tests
whose pairings separate the output basis, by a strict determinant
test. They exist since distributions separate the vectors.
Transfer derivatives to these tests by formal adjoints, in reverse
order. Compact projections and translations are computable as
before. Intermediate types after a Lie generator occur in the
tensor product with the adjoint representation. Extend the action
trivially along the omitted common positive scalar.

For the candidate modules we need the same readings as polynomials
with algebraic coefficients in the shifts. We give details because
at a reducibility point one must keep the whole inducing space.

All compact types may be found by decomposing tensor powers of the defining representation and its dual, including mixed tensors. Their coefficients form a self-adjoint point-separating algebra, so completeness follows from Stone--Weierstrass and Peter--Weyl. Compute commutants and intertwiners by linear equations for the Lie generators and a reflection for each orthogonal factor. Split by eigenspaces of nonscalar self-adjoint commutant elements until irreducible. Every step uses algebraic numbers. Integrals of polynomial coefficients over the compact group are entries of the orthogonal projections onto invariant tensors, computable by the same equations. This also yields effective compact integration for arbitrary computable continuous functions with compact control, by searching polynomial approximations with a strict uniform error bound on the compact matrix group.

Here are explicit differentiated matrices for the only infinite dimensional inducing block. Put \(m=k+1\) and
\[
 J=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad
 D=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\qquad
 S=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
Write \(H=-iJ,\ E=(D-iS)/2,\ F_-=(D+iS)/2\). They satisfy \([H,E]=2E,\ [H,F_-]=-2F_-,\ [E,F_-]=H\). In the lowest weight summand choose \(u_j=E^j u_0\). Then
\[
 Hu_j=(m+2j)u_j,\qquad Eu_j=u_{j+1},\qquad
 F_-u_j=-j(m+j-1)u_{j-1},
\]
with zero at \(j=0\), by the brackets. Take also the reflected basis \(D u_j\), now using \(D\) as a group element. Conjugation by it negates \(H\) and interchanges \(E,F_-\). Rotation through \(\alpha\) has eigenvalues \(e^{\pm i(m+2j)\alpha}\) on the two lines. The scalar Lie generator \(I_2\) acts by \(2a\). These formulas give the real discrete series with the stated shift and keep the component action. On one-dimensional inducing blocks differentiation of the displayed characters gives affine expressions in \(a\).

For \(X\) a real Lie generator split
\[
        \operatorname{Ad}(k)X=Y(k)+Z(k),\qquad
                 Y(k)\in\operatorname{Lie}(P),\quad
                 Z(k)\in\operatorname{Lie}(K)
\]
by a fixed algebraic linear splitting of the sum map. For a compact-picture function \(b\) the derivative at \(k\) is
\[
      d(\delta_P^{1/2}W)(Y(k))b(k)
       +\left.\frac{d}{dt}\right|_{0} b(\exp(tZ(k))k),
\]
extending \(W\) trivially across \(N\). This follows by factoring \(k\exp(tX)\) to first order. The formula is independent of the splitting by \(K_M\)-equivariance. All coefficients are polynomial functions of the real coordinates of \(k\) and of the shifts. Each derivative uses finitely many further inducing weights. Algebraic compact translations and the character integral for \(e\) preserve this finite calculation. At the end of the word, expand in the chosen isotypic basis by compact coefficient integrals and inversion of its fixed Gram matrix, using any positive algebraic inner product on the finitely many inducing coordinates. We have thus computed polynomial matrices with no choice of an invariant inner product varying with the shifts.

\medskip\noindent\textbf{Why a finite list suffices.}
Suppose two full standard modules \(I,J\) have the same readings.
Choose \(e\) large enough to meet every simple composition factor
of both, possible by finite length. On compact-finite vectors the
algebra generated by the indicated operations detects both simplicity
and isomorphism. Indeed a dense subgroup orbit spans the same space
as the full compact orbit in a finite-dimensional compact module.
Apply this to graphs as well, retaining both components of \(O(r)\).

For clarity, let \(\mathcal D\) be the algebra acting on the two
modules and their composition factors. A simple factor \(V\) with
\(eV\ne0\) gives a simple \(e\mathcal D e\)-module. Any nonzero
vector there generates \(V\) before compression. Moreover \(eV\)
determines \(V\). In
\(\mathcal D e\otimes_{e\mathcal D e}eV\)
each proper submodule is killed by \(e\), since otherwise it contains
the generating space. Their sum remains proper, giving just one
simple quotient.

The image of the compressed algebra on the sum of the distinct
simple corners is the product of their matrix algebras. Indeed
each image is full by Burnside's theorem, and their kernels are
distinct maximal two-sided ideals, so the Chinese remainder theorem
applies. A linear combination of compressed words can therefore act
as the identity on one simple corner and as zero on every other.
Trace is additive along a composition series, since projection
by \(e\) is exact. Equality of the readings gives
\[
       d_J[I:V]\dim eV=d_I[J:V]\dim eV
\]
for each simple factor \(V\). In particular the sets of factors
coincide. If \(I,J\) have standard data \(a,b\), respectively,
the Langlands quotient for \(a\) occurs in \(J\) and conversely.
Triangularity gives \(a\le b\) and \(b\le a\), hence equality
as unordered lists. This argument requires no computation of
composition multiplicities.

For each pair of discrete lists form the ideal of the differences
of all readings, clearing the fixed denominators and taking real and
imaginary parts. The polynomial ring in the real coordinates of the
two sets of shifts is Noetherian. A finite prefix of an enumeration
therefore generates this ideal. Enumerate increasing prefixes until,
on every pair of lists, equality of the readings implies equality of
the data up to permutation. This is a decision in real closed fields.
Use the weak inequalities ordering the real parts of the shifts
and the finite disjunction over admissible permutations. We may
leave the shifts unbounded. The ideal argument guarantees success
without requiring a test that the ideal has stabilized.

\medskip\noindent\textbf{Recovering the shifts.}
Include among the readings the elementary symmetric functions of
the infinitesimal entries in each multiset, using \(e=e_0\).
As in \S\ref{w45:substitute} these are central operators, found by
increasing the degree in the enveloping algebra and solving the
linear equations for centrality and the required shifted Cartan
projection. On a standard module the action is scalar, and the
denominator cancels its multiplicity. Thus the selected readings
give a rational root bound \(B\) for all entries by strict upper
estimates on the coefficients. The displayed formulas imply
\(|a|\le B\) even at a complex place, without pairing the roots.

Restrict to these closed disks. The true induction occurs in the
resulting compact search. For any prescribed positive rational
error at most one, real elimination finds a rational separation margin on the
readings of all pairs at least this far apart in unordered data.
Indeed the set of such pairs is compact and the reading distance
is positive there. Omit empty pair sets and use distance at least
one for different discrete lists, up to permutation. Given the
observations, approximate within one quarter of the margin and
find any candidate within half the margin of these approximations
by real elimination. The triangle inequality proves the requested
accuracy, including exact determination of the discrete labels
at sufficiently small error. This proves the theorem.
\end{proof}

\subsection{Local factors and windows}

For the three rows of the block table, in order, the factors are
\[
 \Gamma_{\mathbf R}(s+a+\epsilon),\qquad
 \Gamma_{\mathbf C}(s+a+k/2),\qquad
 \Gamma_{\mathbf C}(s+a+|k|/2).
\]
For the additive characters of \cite[\S2.1.2 and
(2.18)]{w45:Hloc} the epsilon factors are respectively
\(i^{-\epsilon}, i^{-(k+1)}, i^{-|k|}\).
A finite order twist at infinity changes only the signs of the
real lines, since the sign twist of a real discrete block is
isomorphic to that block. These formulas specify meromorphic
functions. Evaluation at a proposed pole is a separate question.

\begin{corollary}\label{w45:window-inversion}
Under the classical inputs and effective field conventions of
\S\S\ref{w45:upperproof}, \ref{w45:finite-trace}--\ref{w45:archfinite},
the local operations of (B) are available on genuine single
centered cuspidal copies in the full searches of \((\mathrm A^+)\),
and from a nonzero continuous generator as above.
\end{corollary}

\begin{proof}
Use the preceding theorem at infinity and the construction in
\S\S\ref{w45:finite-trace}--\ref{w45:boundedtable} at finite places.
For the latter the matched parameters give the determinant on
\((\ker N)^I\) after twisting, and the conductor and local constants
by the same finite Weil calculations and monodromy correction.
A finite compact type factors through a finite quotient. At a
contained principal level compute its multiplicity by finite
character arithmetic on the compact model, whose restriction
is independent of the unramified shifts. For a coupled level
first take a contained normal product of principal groups and average over the finite quotient. At infinity
use the Hom spaces above for the genuine full induction.

For a finite menu of possible infinity parameters, enumerate
compact types until one occurs for each list, by compact Fourier
completeness and the Hom calculation. Compute a strict rational
energy ceiling from the infinitesimal and compact Casimirs as in
\S\ref{w45:substitute}. At finite places the principal levels at
the conductor ceilings suffice by the newform theorem. This gives
covering windows. The finite choices made from the input by strict
inequalities persist on open neighborhoods. Dovetailing them
therefore computes the local data uniformly on the promised
domain. Choices on overlapping neighborhoods give the same
unordered data by uniqueness.
\end{proof}

This finishes the local recovery needed for a member of the
search. For a proposed string of observations we still need the
positive witnesses of \S\S7--9 or another way to establish
existence.

\clearpage
\subsection{A joint eigenvalue test in rank two}\label{w45:joint-energy}

We return to the mixed case of \S\ref{w45:angular}. The question
for a centered two-space \(Q\) is whether its trace-zero endomorphism
representation is \(L\)-algebraic at weight zero. We can ask this of
the infinity parameters alone. For the interpretation on the simultaneous
group we retain the compatibilities of \S\ref{w45:factors}. We give a
reduction to a positive spectral test and specify the additional input
it requires.

At \(v\mid\infty\) take the trace form
\[
 B_v(X,Y)=\operatorname{Tr}_{F_v/\mathbf R}\operatorname{tr}(XY).
\]
Write \(\Omega_v^0\) for the Casimir on the traceless Lie algebra
and \(\kappa_v^0\) for the positive compact Casimir on its compact
part. This compact Casimir acts by a scalar on each full type. Put
\[
                 D_v=-\Omega_v^0+2\kappa_v^0 .
\]
The traceless directions are tangent to the norm-one group. Centering
kills only the common positive scalar. Other scalar directions can
still contribute to the total energy, so we keep a separate ceiling
on that energy as in Theorem~\ref{w45:uppertheorem}.

\begin{proposition}\label{w45:joint-cut}
Give \(Q\) by either genuine input of Theorem~\ref{w45:single-depth}
in rank two. After a finite angular test, we can choose an occurring
product type and numbers \(L_v\in\tfrac12\mathbf Z\) such that
weight-zero algebraicity of \(\operatorname{End}^0 Q\) is equivalent
to \(D_v=L_v\) on this type for every \(v\mid\infty\).

Consequently a positive test for this algebraicity follows if, for
a principal level, the chosen type and a rational total energy ceiling,
we can semidecide that the dimension of the joint cuspidal eigenspace
at these \(L_v\) is at least a given positive integer. We count all
centered copies in the window.
\end{proposition}

\begin{proof}
Read the labels by Theorem~\ref{w45:arch-reading}. They need not
be supplied. Reject an odd difference of angular exponents, since
the adjoint exponents on the circle must be even. Write \(2m_v\)
for the absolute difference. For two inducing lines with shifts
\(a_1,a_2\) put \(b_v=(a_1-a_2)/2\). Put \(b_v=0\) for a real
discrete block. The adjoint has angular exponents \(0,\pm2m_v\).
It is trivial on every positive radius exactly when all \(b_v\)
vanish, since conjugation removes the common scalar. This and
angular parity are precisely the weight-zero test.

With \(m=m_v\), choose the local type as follows.
\begin{itemize}
\item At a real discrete block take the \(O(2)\) type of absolute
rotation weight \(j=m+1\). For two real lines we have \(m=0\).
Take \(j=1\) for opposite signs and take \(\det^\epsilon\), with
\(j=0\), for equal signs \(\operatorname{sgn}^\epsilon\).
The defining two-space restricts to the two opposite sign patterns
on \(O(1)^2\), and the determinant power gives the equal pattern.
\item At a complex place write the two angular weights as
\(h+m,h-m\). Take the \(U(2)\) type of this highest weight.
Its highest weight and its permutation both occur on the diagonal
torus.
\end{itemize}
These types occur by compact reciprocity and the discrete series
calculation above. On them the eigenvalues are
\[
\begin{array}{@{}lll@{}}
\toprule
 & L_v & D_v-L_v\\
\midrule
 F_v=\mathbf R & j^2+(1-m^2)/2 & -2b_v^2\\
 F_v=\mathbf C & (m+1)^2 & -4b_v^2\\
\bottomrule
\end{array}
\]
Indeed we subtract the mean in each infinitesimal multiset to
restrict to the traceless algebra. For the trace form a pair
\(\pm x\) contributes \(2x^2-1/2\) to the Casimir by the
half-sum shift. At a real place \(x=m/2\) for a discrete block
and \(x=b_v\) for two lines. The rotation generator has squared
length two for the negative trace form, giving \(2\kappa_v^0=j^2\). At a complex place
\(B_v=2\operatorname{Re}\operatorname{tr}(XY)\) splits after
complexification into two trace forms, with \(x=b_v\pm m/2\).
Their sum gives \(4b_v^2+m^2-1\). On the compact algebra the
form is twice the trace form, so highest weight \((m,-m)\)
gives \(\kappa_v^0=(m+1/2)^2-1/4=m(m+1)\).
This proves the table. We test the places separately, without a
sign assumption on \(b_v^2\). In particular we need no bound
towards temperedness.

Choose a principal level with nonzero invariants in \(Q\).
The change of type in \S\ref{w45:substitute} supplies a total
energy ceiling and a nonzero vector \(u\) of \(Q\) at the
required level and type. Denote the entire joint space in this
window by \(W\). Impose the equations \(D_v=L_v\) on the
single-copy searches by the weak eigen-equations on smooth
compact tests. These are closed conditions. Each contributing
copy gives its entire normalized sphere, since the operators
are scalar there at the fixed type. The copies are mutually
orthogonal. Thus exclusion of \(d\) pairwise orthogonal vectors
from this search proves \(\dim W<d\), and succeeds whenever
that inequality holds. Together with the additional positive
test this computes \(N=\dim W\).

If \(N=0\) we reject. Otherwise every orthogonal \(N\)-tuple
from the search spans \(W\). Exclude a tuple all of whose
members are orthogonal to \(u\), again by compact exclusion.
This succeeds exactly when \(u\) has nonzero projection to \(W\).
Other copies may have different labels at the very same type
and eigenvalues, but each is orthogonal to \(Q\). The whole
chosen space of \(Q\) therefore contributes or its projection
is zero. This proves the positive test. A strict failure of any
eigenvalue equality gives the negative test.
\end{proof}

If the determinant has already been made finite, the complex
weights have \(h=0\), and the individual scalar directions act
trivially. With opposite signs at repeated real places the
real target is then \((m+1)(m+3)/2\) throughout. The traceless
calculation avoids requiring a determinant twist in the first place.

To return from the adjoint to the original cusp, undo any auxiliary
line twist. For the original centered parameters the shifts must
vanish individually. Once their differences vanish, this amounts to
trivial radial action of the determinant. At prescribed weight \(w\)
each original angular exponent \(k\) must satisfy \(k\equiv w\bmod 2\),
since the label after restoring the weight is \((w+k)/2\).
These conditions are stronger than the adjoint test. Under (W) and
(R), if the original rank-two simple has a distinct pair somewhere,
Lemma~\ref{w45:signs} forces opposite signs at every repeated real
place. Twisting by a real line changes both signs together. The
spectral calculation itself does not assume this arithmetic conclusion.

One can also ask only for nonvanishing if one allows a finite
restriction on good data. Search for a closed rational box in
finitely many good coordinates containing the supplied system in
its interior and admitting no two distinct classes in the window.
The latter condition is certified by compact exclusion with the
translated orthogonality conditions of \S\ref{w45:inputs}.
Finiteness and strong multiplicity one guarantee such a box.
Nonvanishing of the joint space restricted to this box now suffices.

For fixed level, type, ceiling and targets we can even dispense
with a supplied copy in listing the contributors. Search for finitely
many closed boxes, pairwise disjoint, whose interiors cover the
window and each admitting at most one class. The same arguments
certify these conditions and guarantee termination. We allow empty
boxes. In each box run the positive test for nonvanishing in
parallel with compact exclusion.
Alternatively, given \(N>0\) as above, certify nonvanishing by
excluding an orthogonal \(N\)-tuple entirely outside the interior
of the box. This works since no class meets a boundary and the
individual summands are orthogonal. A nonempty joint search in one
box gives a unique good system by compact singleton extraction.
We can now read its actual labels and retain precisely the desired
patterns. The positive spectral test remains an additional input.

\clearpage
\subsection{A dimension problem equivalent to bounded validity}
\label{w45:grid}

We now ask which spectral information would suffice in all ranks.
At first we might try to decide whether two complex shifts agree.
For the arithmetic question we can instead ask for a lower bound
on the dimension of a kernel. We give both directions of this
reduction.

Fix the field \(F\), a rank \(r\ge1\), a finite level
\(K_1(\mathfrak n)\) given by the last row condition of
\S\ref{w45:finite-trace}, and a full product type \(T\) at infinity.
At a place of exponent zero take the maximal compact group.
For \(t\in\{0,1\}\) and \(M\ge1\) define
\[
 G_{t,M}=\{j/2: j\in\mathbf Z,\ |j|\le M,\ j\equiv t\bmod 2\},
 \qquad P(X)=\prod_{u\in G_{t,M}}(X-u).
\]
Index the infinitesimal multisets by \(\alpha\), taking one at a
real place and both at a complex place. For \(1\le i\le r\) let
\(B_{\alpha i}\) be the central operator with Harish--Chandra
polynomial
\[
          e_i\bigl(P(x_1),\ldots,P(x_r)\bigr)
\]
in multiset \(\alpha\), where \(e_i\) is elementary symmetric.
Extend the centered action trivially on the omitted positive scalar.
Put
\[
           \mathcal L_{t,M}=\sum_{\alpha,i}
                          B_{\alpha i}^{*}B_{\alpha i}.
\]
We take formal adjoints for the invariant measure. We count
kernel vectors on the smooth cuspidal spectrum at the indicated
level and type, including the full dimensions of old spaces.
Write \(d_{t,M}(\mathfrak n,T)\) for this dimension.

\begin{theorem}\label{w45:grid-iff}
Assume the classical and effective inputs of
Corollary~\ref{w45:window-inversion} and the arithmetic hypotheses
(W) and (R) of \S\ref{w45:finite}. Use the generic unitary
classification at infinity. Over \(F\) the following uniform
problems are equivalent.
\begin{enumerate}
\item Decide membership in the finite arithmetic trace code for
arbitrary arithmetic bounds.
\item Given the data above and an integer \(d>0\), certify
\(d_{t,M}(\mathfrak n,T)\ge d\), with termination required
exactly when the inequality holds.
\end{enumerate}
Either operation computes the dimension exactly and gives
terminating enumeration of every bounded arithmetic family.
For code validity through total rank \(n\) it suffices to use
the kernels through rank \(n\).
\end{theorem}

\begin{proof}
\emph{Which copies contribute?}
On each irreducible summand the operator is a sum of squared
absolute values. It vanishes precisely when every entry belongs
to \(G_{t,M}\). Indeed the polynomial with roots \(P(x_i)\)
must then be \(X^r\), and conversely. Repeated roots cause no
difficulty. This calculation on summands suffices. Projection
of a smooth solution to a cuspidal summand commutes with
differentiation, and only finitely many summands will contribute.

Every local factor of the centered cusp is generic and unitary.
We recall why the real parts of the block shifts have absolute
value strictly less than \(1/2\) for both split fields.
By \cite[\S7.2, Theorem~7.2 and U(4)]{w45:BR}, the Langlands
data are the union of the strings in the irreducible unitary
product, with the indicated twists. The reducibility step is
one by \cite[Propositions~9.1 and~9.4]{w45:BR}. Any string
of length at least two would give a reducible induction on
two consecutive blocks. By permutation in the Grothendieck
group and exactness of parabolic induction, which preserves
nonzero modules, the full standard module would have length
at least two. Genericity excludes this by the full induction
criterion used in Theorem~\ref{w45:arch-reading}. Only single
blocks and their complementary pairs remain, giving the strict
bound.

A shift is either an entry or the mean of two entries, one
from each multiset in the complex case. All entries lie in the
same coset \(\mathbf Z+t/2\). Thus every shift lies in
\(\tfrac12\mathbf Z\) and must vanish. In particular a real
line can occur only for \(t=0\).

Consequently, on restoring weight \(t\), all characters on
\(\mathbf C^\times\) have exponents \(h,t-h\), where
\(h=x+t/2\) is integral and \(|h|\le (M+1)/2\).
This applies even at singular infinitesimal characters. By (R)
each contributing copy gives a genuine geometric simple. Conversely
a geometric simple of weight \(w\equiv t\bmod2\) with
\(|2h-w|\le M\) at every embedding gives a centered copy
annihilated by this operator. It contributes whenever the indicated
level and type occur.

\emph{From dimensions to codes.}
Compute a strict rational energy ceiling from the finitely many
infinitesimal characters and the compact Casimir as in
\S\ref{w45:substitute}. Use a contained principal level and
impose row invariance by averaging. Apply
Theorem~\ref{w45:uppertheorem}, testing the central equations
weakly against smooth compact tests. The resulting search
contains the normalized sphere of each contributing space in
a single copy. As in Proposition~\ref{w45:joint-cut}, exclusion
of orthogonal tuples gives the upper tests. The additional lower
tests then determine the exact dimension, including zero.

Use disjoint boxes in finitely many good polynomial coordinates
as above, omitting the level primes. Require their interiors to
cover the window. The dimension determines which boxes contribute
by the spanning tuple test. Each such box gives one good system
with a source window. Corollary~\ref{w45:window-inversion}
now gives all local data. We retain the actual signs and angular
weights, since the central equations alone need not determine them.

For the bounds of \S\ref{w45:finite}, take
\(2a\le w\le 2b\), \(t\equiv w\bmod 2\) and
\(M=\max(1,b-a)\). Indeed \(2h-w=h-(w-h)\) and both
labels lie in \([a,b]\) by (R). Use each rank up to \(n\).
Take the row level at the conductor ceilings, sufficient by
the newform theorem. Choose finitely many covering types for
the possible infinity parameters as in
Corollary~\ref{w45:window-inversion}. Restore weight \(w\) and
filter by the required labels and conductors. Theorem~\ref{w45:code}
computes the simple codes. Remove duplicates within each rank
using its separating code, then form the allowed sums with
multiplicities and test the total bounds. The resulting list of
codes decides membership.

\emph{From codes to dimensions.}
Fix any coefficient prime and include its places in the support,
with conductor ceiling zero if they do not divide \(\mathfrak n\).
Use the exponents of \(\mathfrak n\) as the other ceilings, rank
\(r\) and label interval \([-M-1,M+1]\).
Decide the finite alphabet of Theorem~\ref{w45:code} exhaustively.
Decode the accepted words, keeping only simple classes of weight
\(t\) with \(|2h-t|\le M\) everywhere. The first part of the
proof shows that after centering these are exactly the possible
contributors before imposing the type. In each copy compute the
dimension at our level and type by the compact multiplicity
calculation of Corollary~\ref{w45:window-inversion}. Add these
dimensions once per class by cuspidal multiplicity one.
\end{proof}

\medskip\noindent\textbf{Keeping the operator fixed.}
We can move the bound \(M\) entirely into a Fourier cutoff.
For each \(\alpha\) adjoin \(r\) circles of period \(2\pi\) and put
\(D_j=-i\partial_{\theta_j}+t/2\) there. Write \(Z_{\alpha i}\)
for the original central operator corresponding to \(e_i\).
In the sum of adjoint squares replace \(B_{\alpha i}\) by
\[
             Z_{\alpha i}-e_i(D_1,\ldots,D_r).
\]
Use functions invariant under permutations of the circles in
each group, with modes satisfying \(|2n_j+t|\le M\).
Equality of the elementary symmetric functions selects exactly
one permutation orbit for each allowed multiset. The sum of the
distinct modes in an orbit spans one invariant line, also when
entries repeat. Hence the kernel dimension is unchanged. For fixed
field, rank and parity the differential expression is independent
of the level, type and label bound.

\clearpage
\subsection{One sequence of dimensions}
\label{w45:one-sequence}

In the preceding theorem we could prescribe the level, rank and type
independently. We now collect the counts in a single sequence.
The information lost by adding them can be recovered because
we already have upper bounds for each summand.

\begin{corollary}\label{w45:cofinal}
For fixed \(F\) it suffices to certify lower bounds on one
integer \(A_F(k)\) for each \(k\ge1\). Neither a proposed
eigensystem nor a proposed trace string enters this integer.
\end{corollary}

\begin{proof}
Put \(\mathfrak n_k=\prod_{N\mathfrak p\le k}\mathfrak p^k\).
For each \(r\le k\) and \(t=0,1\), form all block lists with
zero shifts and entries in \(G_{t,k}\), including all sign
choices. From the tensor enumeration in this section take the
first occurring product type for each list. Keep each type just
once in the resulting finite set \(\mathcal T_{r,t,k}\). Put
\[
       A_F(k)=\sum_{r=1}^{k}\ \sum_{t=0}^1\
               \sum_{T\in\mathcal T_{r,t,k}}
                    d_{t,k}(\mathfrak n_k,T).
\]
A copy can contribute to several types, which causes no problem.
Run the upper tests separately on all summands. The lower test
on their sum suffices. Indeed, reduce the certified upper bounds
until their sum is certified as a lower bound. This happens at
the latest when every upper bound is exact, and equality of sums
then forces equality term by term.

Given arithmetic bounds, take \(k\) at least the total rank,
the label interval length, every positive conductor ceiling
and the norms of the primes supporting those positive ceilings.
The construction in Theorem~\ref{w45:grid-iff} now applies
at this larger level and grid. We impose the original bounds
after extraction. Conversely, validity computes every summand
and hence the sum.
\end{proof}

\begin{center}
\begin{tikzpicture}[x=1pt,y=1pt,font=\small,>=Stealth]
 \node[font=\bfseries\small,text=KMnavy] at (0,129) {A certificate at a single index \(k\)};
 \node[font=\bfseries\small,text=KMteal] at (-104,103) {From compactness};
 \node[font=\bfseries\small,text=KMrust] at (104,103) {Additional witness};
 \node at (-104,85) {An upper bound \(u_i\) for each \(d_i\)};
 \node at (104,85) {A lower bound \(l\) for the sum};
 \draw[KMteal,line width=.85pt,->] (-104,74)--(-104,55)--(-50,55);
 \draw[KMrust,line width=.85pt,->,dash pattern=on 4pt off 2pt] (104,74)--(104,55)--(50,55);
 \node at (0,55) {\(l=\sum_i u_i\)};
 \draw[KMslate,line width=.7pt,->] (0,42)--(0,27);
 \node[font=\small\bfseries,text=KMnavy] at (0,15) {Every \(d_i\) equals its upper bound};
\end{tikzpicture}
\end{center}

In fact it suffices to enumerate valid pairs \((k,l)\) with
\(l\le A_F(k)\), provided equality holds at arbitrarily large
indices among the pairs enumerated. We need no indication of
which pairs are exact. Run the upper tests for all reported
indices large enough for the input. Stop at the first equality
of the displayed kind. Each individual deficit \(u_i-d_i\)
is nonnegative, so the certificate cannot give a false answer.

For example, the pattern \((0,0,1,1)\) from \S\ref{w45:validity}
has weight one. Its centered entries are
\(-1/2,-1/2,1/2,1/2\). It enters the odd grid as soon as
\(M=1\), although neither the regular nor the scalar test applies.
Over a field with a real place the odd grid makes no contribution
in odd rank, since an odd-dimensional real parameter has at least
one line.

\medskip\hypertarget{w45gap}{}\noindent
\textbf{Separation at zero.}
We can now state the remaining question without counting
dimensions. With the inputs of Theorem~\ref{w45:grid-iff}
and of the \hyperlink{w45census}{positive enumeration} in
\S\ref{w45:upperproof}, the following uniform problem is
equivalent to both problems of that theorem. Given the level,
type and grid, produce a rational \(\delta>0\) such that
\(\mathcal L_{t,M}\) has no cuspidal eigenvalue in
\((0,\delta)\) at that level and type. The number \(\delta\)
may depend on all the data.

\begin{proof}
We first bound the energy of every copy on which the scalar
\(z\) of \(\mathcal L_{t,M}\) is at most one. For each
infinitesimal list \(\alpha\), the elementary symmetric
functions of the numbers \(P(x_{\alpha i})\) have modulus at
most one, since their squared moduli occur in \(z\).
The monic root bound gives \(|P(x_{\alpha i})|\le2\).
The grid is nonempty and lies in the disk of radius \(M/2\).
Outside the disk of radius \(M/2+2\) each factor of \(P\) has
modulus greater than two. Thus \(|x_{\alpha i}|\le M/2+2\).
With the Casimir normalization of \S\ref{w45:upperproof}
the energy is at most
\[
         c_r+2\kappa_T+b_F r(M/2+2)^2.
\]
Choose a strictly larger rational bound \(E\). Thus every summand with \(z\le1\) lies in a finite window.
Finite sums of summands form a core for the self-adjoint
diagonal operator by truncation. To rule out extra limit points
at the boundary, repeat the estimate for \(z\le4\). The monic
root bound now gives \(|P(x_{\alpha i})|\le3\), hence
\(|x_{\alpha i}|\le M/2+3\). Only finitely many summands
can therefore contribute even in this larger interval.

First suppose the kernel dimension \(d\) is known. For each
\(j\ge0\) use the upper search through energy \(E\), imposing
the row level and, on each vector \(u\), the weak equation
\(\mathcal L_{t,M}u=zu\) with \(0\le z\le 2^{-j}\).
Test against smooth compact functions, moving derivatives
onto them. In parallel seek to exclude \(d+1\) pairwise
orthogonal vectors, each with its own scalar. The kernel
already contributes \(d\) dimensions. Each positive summand
in this range would supply another orthogonal vector.
By finiteness some exclusion succeeds. Its \(2^{-j}\) works
as a gap on the whole space.

Conversely, given the gap, use the positive enumeration on
\((-1,E)\) with all its isolating multipliers and tests.
For each nonzero output \(u\) we can find a smooth compact
test \(\phi\) with nonzero pairing. We compute
\[
 z=\frac{\langle u,\mathcal L_{t,M}\phi\rangle}
         {\langle u,\phi\rangle}
\]
by formal self-adjointness. Strict approximation distinguishes
\(z=0\) from \(z\ge\delta\). The vectors retained for \(z=0\)
span the whole kernel, because the isolating multiplier for
each copy acts by a nonzero scalar throughout its space at
the given level and type. Positive Gram determinants therefore
certify every true lower bound. Upper exclusion gives the
exact dimension. Neither direction of this spectral equivalence
requires arithmetic reciprocity. We use (W) and (R) to pass
between dimensions and arithmetic validity.
\end{proof}

The argument proves existence of a gap for each input. It gives
no general procedure for finding one without the kernel count
or another way to certify separation.

\clearpage
\hypertarget{w45system}{}
\pdfbookmark[3]{Reduction to a second-order system}{km45system}
\noindent\textbf{Reduction to a second-order system.}
We can lower the order without any temperedness hypothesis
if we allow finitely many components. The price is a larger
space and terms of order at most one added to the scalar
Laplacian. Merely introducing names for successive derivatives
can destroy ellipticity.

For each list \(\alpha\) choose a multiset \(x_\alpha\) of
\(r\) entries in \(G_{t,M}\). Write
\[
 \lambda_x=c_r+2\kappa_T-\sum_{\alpha,j}x_{\alpha j}^2.
\]
Discard a target \(x\) only if \(\lambda_x<0\). Write
\(Z_{\alpha i}\) for the central operator with polynomial
\(e_i\) on list \(\alpha\),
setting the omitted scalar derivative to zero. These operators
have order at most \(r\). The conditions
\(Z_{\alpha i}u=e_i(x_\alpha)u\) on type \(T\) imply
\(\Delta u=\lambda_xu\). Each copy in the grid kernel
has exactly one such target \(x\).

Choose an invariant orthonormal frame \(X_1,\ldots,X_l\)
on the archimedean slice. Write
\([X_i,X_j]=\sum_k c_{ij}^kX_k\). For each ordered word
\(w\) of length at most \(r\) take one field \(v_w\),
with \(v_\varnothing=u\). The intended values are \(X_wu\),
in the indicated order. Evaluate invariant expressions \(A\)
of order at most \(r\) on this array by replacing monomials by
their components. Use symmetrized Poincar\'e--Birkhoff--Witt
representatives to make the evaluation \([A]v\) equivariant
for the full compact group. The coefficient space \(V\) is
the sum of the tensor powers through degree \(r\) of the
complexified cotangent space at the identity. Use right
translation together with the dual adjoint action on its
slots. The array of derivatives is then equivariant.

Form \(Q_xv\) from the following rows, with the usual tensor
metrics and one alternating coordinate for each \(i<j\).
\[
\begin{array}{ll}
 X_i v_w-v_{iw},& |w|<r,\\
 X_i v_{jw}-X_j v_{iw}-\sum_k c_{ij}^k v_{kw},
    & i<j,\ |w|=r-1,\\
 -\sum_i X_i v_{iw}-\lambda_x v_w-[\, [\Delta,X_w]\,]v,
    & |w|=r-1,\\
 {}[Z_{\alpha i}]v-e_i(x_\alpha)u,&1\le i\le r .
\end{array}
\]
The commutator has order at most \(r\), so its evaluation is
of order zero on the array. The first row determines every
field from \(u\). The second is then the bracket identity,
and the third becomes \(X_w(\Delta-\lambda_x)u\).
The last row imposes the target. Thus projection to the first
component identifies the kernel on the diagonal type \(T\)
with the desired scalar space, including its full multiplicity.

Put \(L_x=Q_x^*Q_x\). Before spectral restriction its principal
symbol is \(|\xi|^2 I_V\). For the shorter words this follows
from the first row. For the longest words group \(a_i=v_{iw}\)
by the suffix \(w\) and use the two middle rows, since
\[
 \sum_{i<j}|\xi_i a_j-\xi_j a_i|^2+
       \left|\sum_i\xi_i a_i\right|^2
       =|\xi|^2\sum_i|a_i|^2
\]
for real \(\xi\). Interchanging derivatives adds only brackets.
Consequently \(L_x=\Delta I_V+\sum_i B_i X_i+B_0\) with
computable constant matrices. With \(C\) larger than
\(\|B_0\|+\frac12\sum_i\|B_i\|^2\) for every target, we have
\[
 \langle L_xv,v\rangle\ge
 \tfrac12\sum_i\|X_i v\|^2-C\|v\|^2 .
\]
The bracket, contraction and symmetrized evaluations in \(Q_x\)
are equivariant, so \(L_x\) commutes with the diagonal compact
action. It preserves each cuspidal copy with its coefficient
space. At fixed level and diagonal type \(T\), only ordinary
types \(S\) in \(T\otimes V^*\) can contribute. Each copy thus
gives a finite Hermitian block. On the algebraic direct sum
\(L_x\) has self-adjoint closure by graph-norm truncation. In dimension zero only finite matrices occur.

Write \(\mu\) for the scalar of \(-\Omega\) on a copy.
Its ordinary energies are \(\mu+2\kappa_S\ge\mu\).
Thus an eigenvalue of \(L_x\) at most one requires
\(\mu\le2(C+1)\). Choose a common rational \(R>2(C+1)\) by excluding equality
of a cuspidal energy to \(R+2\kappa_S\) for every type \(S\)
in the finite menu. Bounded-window finiteness guarantees
success. By \S\ref{w45:upperproof} compute orthonormal bases
of the entire spaces below those ceilings.
Tensor with \(V\) and project to diagonal type \(T\) by
compact averaging. Rounding the trace gives the rank.
Select a basis by strict Gram tests and orthonormalize it.
The common cutoff on \(\mu\) retains whole diagonal blocks.

To compute the matrix of \(L_x\), find compact smooth tests
with invertible pairing matrix against this basis and move the
operator onto them. This finite Hermitian matrix gives all
eigenvalues in question to arbitrary precision. In the direct
sum over the targets, given a gap \(\delta>0\) above zero,
count the eigenvalues below \(\min(1,\delta)/2\) to obtain
the grid dimension \(d\). Conversely, knowing \(d\), skip
the first \(d\) eigenvalues in increasing order. Certify a
positive lower bound for the next one and cap it at one.
Use one if there is no next eigenvalue. Thus this second-order system gives
the same uniform problem, without removing the need to certify
a gap.

\clearpage
\hypertarget{w45fixed}{}
\pdfbookmark[3]{One elliptic system at integer heights}{km45fixed}
\noindent\textbf{One elliptic system at integer heights.}
We can put the type, the parity and the bound on the labels
into the spectral question itself. Fix \(F\) and \(r\). We shall
construct one nonnegative strongly elliptic system of order two
with computable coefficients. At each finite row level we use
the same expression on the centered cuspidal space, with the
finite symmetries described below. Its integer eigenspaces
record precisely the grid contributions. In particular, we need
no temperedness hypothesis.

More precisely, with the spectral inputs used above the following
two uniform operations determine one another.
\begin{enumerate}
\item Compute \(d_{t,M}(\mathfrak n,T)\) for every row level,
type, parity and bound in rank \(r\).
\item For each row level and integer \(j\ge0\), give a rational
\(\delta>0\) such that the system has no spectrum in
\((j,j+\delta)\).
\end{enumerate}
In the second operation the type is unrestricted. The point
\(j\) need not be an eigenvalue. To obtain the equivalence with
arithmetic validity we use these operations uniformly in the
ranks of Theorem~\ref{w45:grid-iff}, under its full hypotheses.

\medskip\noindent\textbf{Recording the labels.}
Use \(b_F r\) circles, one for each entry of each list. In
coordinates of period \(2\pi\) take the metric \(4\,d\theta^2\)
and put \(Y=\tfrac12\partial_\theta\), \(D=-iY\) on each
circle. The Fourier mode \(e^{in\theta}\) represents \(n/2\). Impose
invariance under simultaneous half turns in any two distinct
coordinates, including coordinates in different lists.
This requires all integers to have the same parity and imposes
no condition for a single circle. Impose also permutation
invariance within each list.

Enlarge the orthonormal frame by all the \(Y\)'s and form the
same arrays through order \(r\), including the new directions
in the tensor slots and permuting those slots with the circles.
Choose the original frame adapted to the compact and Hermitian
directions. Give a compact direction of the original group
the sign \(\epsilon_i=-1\) and every other direction the sign
\(+1\). Retain the link and alternating rows of the preceding
construction. Replace the divergence and central rows by
\[
 -\sum_i\epsilon_i X_i v_{iw}-c_r v_w,\qquad
 [Z_{\alpha h}-e_h(D_{\alpha1},\ldots,D_{\alpha r})]v .
\]
Call the resulting operator \(Q\). The signed sum
\(\mathcal P=-\sum_i\epsilon_iX_i^2=-\Omega+\sum_{\alpha,j}D_{\alpha j}^2\)
commutes with every \(X_i\). Equivalently the two terms in the
commutator with \(X_j\) cancel after interchanging \(i,k\),
since invariance of the inverse form gives
\(\epsilon_i c_{ij}^k=-\epsilon_k c_{kj}^i\).
Thus on the graph the first displayed row is \(X_w(\mathcal P-c_r)u\).
It vanishes when the central equations hold, by equality of
the sums of squares on each list.

Projection to \(u\) therefore identifies the kernel with the
scalar solutions of the central equations. The graph map
intertwines all our symmetries. Each matching copy gives one
orbit of modes. Its invariant scalar coefficients form one
line even for a repeated entry, by transitivity on the orbit.
Thus we recover the full isotypic dimension, with no extra
factor from permutations.

\medskip\noindent\textbf{Recovering ellipticity.}
Let \(L=Q^*Q\) and let \(H\) be the positive compact Casimir
for the diagonal action on the enlarged arrays. Consider
\[
                  A_a=aL+2H,\qquad 1\le a\le2 .
\]
The symbol of \(L\) is nonnegative. On real covectors vanishing
on the original compact directions it is \(|\xi|^2I\) by the
exterior identity. The principal symbol of \(H\) is
\(|\xi_{\mathfrak k}|^2I\), since the action on slots contributes
only terms of lower order. Hence the system is strongly elliptic.
We may bound the symbol below effectively on unit spheres by
real algebraic minimization at \(a=1\).

On the diagonal type \(T\), \(H=\kappa_T I\) and
\(2\kappa_T\) is an integer. Indeed the rotation and unitary
diagonal generators have squared length two. For a highest
weight \(m\) the compact Casimir formula gives the respective
local contributions to \(2\kappa_T\)
\[
 \sum_{i=1}^{\lfloor r/2\rfloor} m_i(m_i+r-2i),
 \qquad \sum_{i=1}^r m_i(m_i+r+1-2i).
\]
These follow by pairing \(m\) with \(m+2\rho\).
In even orthogonal rank changing the last sign preserves the
value. Include the component choices in all type lists.

\medskip\noindent\textbf{A finite computation independent of \(a\).}
The rows are equivariant for the compact and finite symmetries.
At fixed level, each cuspidal copy, mode orbit and diagonal type
therefore gives a finite Hermitian block, by admissibility and
the ordinary type menu \(S\subset T\otimes V^*\).
Here \(V\) includes the circle slots. Truncation in graph norm
gives the self-adjoint direct sum.

Fix a ceiling \(E\ge0\). Only \(2\kappa_T\le E\) can contribute,
so the menus are finite. Put \(K_0=\max_S\kappa_S\) on these
menus, taking zero for an empty menu. Let \(Q_+\) replace the
signs in the divergence by \(+1\). The scalar principal part
estimate above applies to \(Q_+^*Q_+\), with an effective
constant \(C_+\). By Cauchy--Schwarz the squared norm of
\((Q-Q_+)v\) is at most
\(4(\dim K_\infty)K_0\|v\|^2\), since only compact derivatives
occur. Thus
\[
 \|Qv\|^2\ge\tfrac14\sum_i\|X_iv\|^2-C'\|v\|^2,\qquad
 C'=\tfrac12 C_++4(\dim K_\infty)K_0 .
\]
The sum includes circle energies. The original energy is
nonnegative and at least \(\mu\) on each ordinary type. Hence both \(\mu\) and
\(\sum n_i^2/4\) are at most \(4(E+C')\) on a contributing
block. Take a common strict cutoff on \(\mu\) as above,
preserving whole blocks. Include all indicated mode orbits.
Compact averaging and finite symmetry projection give bases,
and testing against smooth vectors gives the matrices of \(L\).
We obtain computable eigenvalue names \(\ell\) with type and
orbit recorded. This finite list covers the entire spectrum
of \(A_a\) through \(E\) for every \(a\) in the interval.
Applying the argument at every higher ceiling proves compact
resolvent on the indicated cuspidal space.

\medskip\noindent\textbf{Avoiding accidental integer eigenvalues.}
Enumerate these lists over the row levels and integer ceilings.
For every entry and every integer \(j\ne2\kappa_T\) consider
\[
                  f(x)=\ell x+2\kappa_T-j .
\]
Dovetail the enumeration and insert the constant \(1\) at
each stage. Starting with \([1,2]\), take one function per
step. At the two trisection points \(x<y\) run the strict
tests \(f(x)<0\) and \(f(y)>0\) together. Retain the left
third on success of the first, the right third on success of
the second, using a fixed order to break ties.
One test succeeds since the slope is nonnegative and the
intercept is nonzero. The retained closed interval avoids
the zero. Thus we obtain a computable \(a\), uniformly in \(F,r\),
without deciding whether any \(\ell\) vanishes.

\begin{center}
\begin{tikzpicture}[x=1pt,y=1pt,font=\small,>=Stealth]
 \draw[KMslate,line width=.65pt] (-138,0)--(138,0);
 \draw[KMteal,line width=2.3pt] (-138,0)--(-46,0);
 \draw[KMrust,line width=1.25pt,dash pattern=on 4pt off 2pt] (46,0)--(138,0);
 \foreach \u/\lab in {-138/l,-46/x,46/y,138/u}{
  \draw[KMnavy,line width=.65pt] (\u,-4)--(\u,4);
  \node[below,text=KMnavy] at (\u,-4) {\(\lab\)};}
 \node[text=KMnavy] at (-92,17) {\(f(x)<0\)};
 \node[text=KMnavy] at (92,17) {\(f(y)>0\)};
\end{tikzpicture}
\end{center}

Consequently \(a\ell+2\kappa_T=j\) holds exactly for
\(\ell=0\) and \(2\kappa_T=j\).
For a requested \(T\) compute the finite matrices through
\(E=j+1\) with \(j=2\kappa_T\). Keep the desired type and
the mode orbits of the specified grid. Their eigenvalues are
at least \(j\), so comparison with
\(j+\tfrac12\min(\delta,1)\) gives the desired count.

Conversely, at height \(j\) sum the counts for both parities
and every \(T\) with \(2\kappa_T=j\). Take \(M\ge\max(1,\lceil2\sqrt{c_r+j}\rceil)\), since
nonnegative energy bounds each matching entry by
\(\sqrt{c_r+j}\) in absolute value. This gives the full
multiplicity \(d\) at \(j\). Retain all types in the finite
computation through \(E=j+1\). If the resulting matrix has
size \(N\), approximate its eigenvalues until \(N-d\) entries,
counted with multiplicity, are certified to differ from \(j\).
The minimum of one and their certified positive distances
from \(j\) gives a two-sided punctured gap. This proves
both implications.

\medskip\noindent\textbf{How often must one certify a gap?}
Adjoin four circles of period \(2\pi\) with metric \(d\theta^2\)
and no symmetry conditions,
adding their positive scalar Laplacian to \(A_a\).
The shifts are precisely the nonnegative integers, by
Lagrange's four-square theorem~\cite{w15:HardyWright}. At step \(k\ge1\) use
the row level of \(\mathfrak n_k\) from
Corollary~\ref{w45:cofinal} and take the direct sum over
\(1\le r\le k\). It suffices to enumerate sound right gaps
at height \(k\) for an unbounded set of these steps.

Indeed, wait for such a \(k\ge\max(r,j)\) with the row
subgroup contained in the requested one. Every old eigenvector
remains available at this deeper level. Choose a four-square
representation of \(k-j\) by finite search. An eigenvalue
strictly above \(j\) then gives one equally far above \(k\).
The reported gap applies at the original level, where we make
the count. Conversely, the minimum of one and the right gaps
at \(0,\ldots,k\) in those finitely many ranks at the step's
level works for the enlarged sum. Larger shifts start at
\(k+1\) or above. The remaining task is to produce such
certificates.

\clearpage
\hypertarget{w45quant}{}
\pdfbookmark[3]{Quantitative separation and rank one}{km45quant}
\noindent\textbf{Quantitative separation.}
We now choose \(a\) by a second method. This gives effective
two-sided gaps at every nonintegral rational and left gaps
at all integers. Negative targets follow from nonnegativity.
For integers \(m,q\ge1\) and \(p\ge0\), take the finite matrix
at the principal level \(K(m)\) of \(m\mathcal O_F\) through
\(p/q+1\), uniformly for \(1\le a\le2\). Let \(N\) be its dimension and set
\[
 \eta=\frac1{512m^2(p+1)^2q^3\max(1,N)} .
\]
For each eigenvalue name \(\ell\) with \(b=2\kappa_T\ne p/q\)
remove the relatively open interval where
\(|a\ell+b-p/q|<\eta\). We can replace \(\ell\) in this
test by \(\max(\ell,1/(4q))\), since at or below that threshold
the interval is empty. The clipped endpoints are computable and
the length is at most \(8q\eta\). The total removed length is
at most
\[
 \frac1{64}\sum_{m,p,q}m^{-2}(p+1)^{-2}q^{-2}<\frac18 .
\]
The same convergent series gives an effective bound on the tails.
We can therefore compute
the measure of the complement in every dyadic interval, using
finite unions and the tail estimate. Choose successively a
closed half of positive complementary measure by parallel
strict tests. The nested limit belongs to the closed complement
and gives a computable \(a\). Omitted eigenvalues are above
\(p/q+1\). At \(p/q=b\) the corresponding block has spectrum
at least \(b\). This proves the assertions at any level by
passing to a contained principal level. After adjoining the
four circles apply the result at each nonnegative translated
target, using nonnegativity for the rest.

\medskip\noindent\textbf{The remaining scalar discrepancy.}
In a block contributing through \(E\), write \(x_\alpha\)
for the infinitesimal lists, \(y_\alpha\) for the mode lists,
and put
\[
 R=\sqrt{1+E},\qquad
 \delta=\max_{\alpha,i}|e_i(x_\alpha)-e_i(y_\alpha)|.
\]
Every positive eigenvalue of \(L\) there satisfies
\[
 \ell\gg_{F,r}(1+E)^{1-2r}
 \begin{cases}
 1,&\delta=0,\\
 \min(1,\delta)^2,&\delta>0 .
 \end{cases}
\]
The constant is effective. Here a block fixes a cuspidal copy,
a mode orbit and a diagonal type. Indeed tensoring \(T\) by a fixed
module gives compact Casimirs \(O_{F,r}(R^2)\) by the tensor
action and the squared triangle inequality. This applies to
the ordinary types of our arrays and their derivatives through
order \(r\), using the array dual and the corresponding tensor
powers of the adjoint module. Our bounds on \(\mu\) and mode
energy are therefore \(O_{F,r}(R^2)\). The energy identity
bounds each successive derivative on these spaces by
\(O_{F,r}(R)\) in operator norm.

Take a unit array \(v\) perpendicular to the kernel, with
initial field \(u\), ordered derivative graph \(Ju\) and
\(\epsilon=\|Qv\|\). Iterating the link rows gives
\[
 \|v-Ju\|\ll_{F,r}R^{r-1}\epsilon,\qquad
 \|Ju\|\ll_{F,r}R^r\|u\|.
\]
The central rows are fixed order-zero maps on the array
and on \(Ju\) have norm at least \(\delta\|u\|\).
Thus \(\delta\|u\|\ll_{F,r}R^{r-1}\epsilon\). For
\(\delta>0\) insert this into \(1\le\|v-Ju\|+\|Ju\|\)
and square. For \(\delta=0\) the graph is in the kernel,
so \(\|v-Ju\|\ge1\), giving even the exponent \(1-r\).
In particular on all blocks with half-integral infinitesimal
entries the last factor can be replaced by \(2^{-2r}\),
by clearing denominators. We still need to control the
positive discrepancies of the other blocks.

\medskip\noindent\textbf{A right gap from units in rank one.}
Work at \(K(m)\) with this quantitative choice of \(a\). For \(r=1\) write the centered character at infinity using
real signs, complex angular powers \(k_v\) and radial factors
\(|\cdot|_v^{it_v}\). The infinitesimal entries are \(it_v\)
or \(it_v\pm k_v/2\). A wrong real part gives \(\delta\ge1/2\).
Otherwise \(\delta=\max_v|t_v|\) and \(|k_v|\ll_F R\) by
the mode bound. Put \(M=|(\mathcal O_F/m\mathcal O_F)^\times|\), with \(M=1\)
at \(m=1\). The finite character on integral units has exponent
dividing \(M\).
For each fundamental unit \(u\), evaluation on the diagonal
and raising to \(2M\) give
\[
 \exp\left(2Mi\sum_v t_v\log|u|_v\right)
   =\prod_{v\ \mathrm{complex}}(\overline{u_v}/u_v)^{Mk_v}.
\]
The product is a unit in a fixed normal closure. Its conjugates
have modulus at most \(\exp(C_FMR)\), by the finite list of
unit ratios and their inverses. If it differs from \(1\),
taking the norm of the difference and using
\(|e^{is}-1|\le |s|\) gives
\(\delta\gg_F M^{-1}\exp(-C'_FMR)\).
If every product is \(1\), all sums
\(\sum_v t_v\log|u|_v\) lie in \((\pi/M)\mathbf Z\).
For nonzero \(t\) at least one is nonzero, since the logarithmic
units span the sum-zero hyperplane and centering annihilates
a transverse direction. This gives the stronger bound
\(\delta\gg_F M^{-1}\). Thus in rank one we obtain effective
punctured gaps at all integer heights without a preliminary
kernel count. In higher rank the central character leaves
the traceless radial directions uncontrolled.

\medskip\noindent\textbf{Polynomial dependence in rank one.}
For fixed \(F\) we can sharpen this estimate. Each fundamental
unit supplies a fixed list of algebraic numbers
\(\alpha_v=\overline{u_v}/u_v\). By the multiplicative
consequence of the Baker--W\"ustholz bound
\cite{w45:BW,w45:Beukers}, a nonidentity product of these
numbers with integer exponents bounded by \(B\ge3\) differs
from one by at least \(B^{-C_F}\), with an effective exponent.
Here we use complex logarithms, including a multiple of
\(\log(-1)\) to account for the choice of argument. Take
\(B\gg_F 1+MR\). The unit proof now gives, when \(\delta>0\),
\[
              \delta\gg_F M^{-1}(1+MR)^{-C_F}.
\]
For a CM field the ratios are roots of unity, since all
conjugates have modulus one and they are algebraic units.
Then a fixed finite group suffices and we may take \(C_F=0\),
as also for a totally real field.

For the other types take the common cutoff on \(\mu\) within
one unit above the required bound. All retained energies and
squared frequencies are \(O_{F,r}(1+E)\). Counting each block
once, the \hyperlink{w45overlap}{dimension estimate} gives
\[
 N\ll_{F,r}m^{b_F r^2}(1+E)^{(b_F r^2-1+b_F r)/2}.
\]
Indeed reduction modulo \(m\) gives the indicated bound on
the index, and the last \(b_F r\) directions count the modes.
Thus \(\eta\) at integer height \(j\) is bounded below by
an inverse polynomial in \(m,1+j\). Since \(M\le m^{b_F}\),
the same holds for the entire rank-one punctured gap, including
after the four-circle shifts. This bounds the gap size only.

The same argument controls the determinant in higher rank.
The first symmetric sums at a real place and at the two
complex embeddings are respectively \(it_{\omega,v}\)
and \(it_{\omega,v}\pm k_{\omega,v}/2\), for the central
character \(\omega\). Indeed these are sums of the inducing
entries. At a complex place the scalar generator \(iI_r\) has
squared length \(2r\) and acts trivially on the slots. Hence
\(|k_{\omega,v}|^2\le2r\kappa_T\le rE\). A real-part mismatch
costs at least \(1/2\). Otherwise any nonzero determinant
shift gives the same inverse polynomial bound for \(\delta\)
with constants depending on \(F,r\). The remaining question
concerns lists with matching sums and a nonzero discrepancy
in some higher elementary symmetric function.

\medskip
\hypertarget{w45rational}{}
\pdfbookmark[3]{Rational sources of weight zero}{km45rational}
\noindent\textbf{Rational sources of weight zero.}
We return to the question of validity in all ranks over all
number fields. We use the hypotheses of
Theorem~\ref{w45:grid-iff} throughout the fields and ranks
involved, including the effective field, tensor and splitting
operations on genuine systems of \S\ref{w45:factors}.
We can restrict the gap question to \(\mathbf Q\), and there
to the integral grid alone. We shall also show that a single
rank and level at each step suffice.

First suppose we can enumerate the geometric simples of
weight zero over \(\mathbf Q\), with genuine readings and
effective bounds. Consider a geometric simple \(V\) of weight
\(w\) over \(F\). For \(w\) even use a Tate twist to remove
its weight over \(K=F\). Otherwise set \(K=F(i)\) and take
a line of weight one on \(\mathbf Q(i)\) by the ray construction
of \S\ref{w45:hilbert} with angular exponent one, restoring
labels \(1,0\) on the two embeddings. Restrict the line to
\(K\) and use its inverse \(w\)-th power. In either case
denote the twisting line by \(\nu\). Then
\[
 Z=\operatorname{Ind}_K^{\mathbf Q}(V|_K\otimes\nu)
\]
is geometric semisimple of weight zero. Indeed the labels
are the union on induction. At a good prime restriction raises
the Frobenius roots to the residue degree. In induction each
coset cycle of length \(f\) gives all \(f\)-th roots of the
roots upstairs. Thus (W) gives weight zero on every simple
summand. Semisimplicity follows by restriction to the normal
core and averaging over the finite quotient. The field operations preserve the local
geometric conditions by the comparison hypotheses.

For each enumerated simple restrict to \(K\), twist by
\(\nu^{-1}\), induce to \(F\) and split. These operations
distribute over sums. Applied to \(Z\), they give a system
containing \(V\), since restriction recovers the inducing
summand and \(\operatorname{Ind}_K^F(V|_K)\) contains \(V\).
Thus some individual source suffices. We need never identify
\(Z\). For total rank \(n\), rational source ranks through
\(2n[F:\mathbf Q]\) suffice. Run through the permitted weights
and sums, allowing repetitions, checking the bounds on genuine
outputs. A match accepts the word and unrestricted compact
exclusion rejects an invalid one. Finite separation gives
termination. Conversely, validity gives the rational sources
by finite enumeration and decoding at increasing bounds.
The words here are exact elements of the finite alphabets.

\medskip\noindent\textbf{One rank at each step.}
For \(k\ge2\) put \(R=k!\). For each \(1\le s\le k\) we construct
an Artin system \(B_{s,k}\) over \(\mathbf Q\) of dimension
\(q=R/s\). For any fixed rational simple \(S\) of rank \(s\)
and weight zero, \(S\otimes B_{s,k}\) will be simple for
\emph{every sufficiently large} \(k\). The construction
requires neither \(S\) nor the threshold.

Take the trivial line if \(q=1\). Otherwise let \(d=q+1\),
choose a prime \(p>\max(d,k,2)\) and construct a monic
polynomial of degree \(d\) congruent modulo \(p^2\) to
\[
                   (X^2-p)\prod_{i=1}^{d-2}(X-i).
\]
At two further large primes prescribe an irreducible reduction
and a squarefree reduction of degrees \(d-1,1\), respectively.
Finite search and the Chinese remainder theorem suffice.

At \(p\), Hensel lifting splits off the simple roots. The
quadratic factor still agrees with \(X^2-p\) modulo \(p^2\)
by uniqueness of coprime lifting. Its discriminant has
valuation one, so inertia supplies a transposition. The two
other reductions imply transitivity and give a
\((d-1)\)-cycle by Frobenius. The group is doubly transitive
and therefore contains all transpositions. Take for \(B_{s,k}\)
the sum-zero representation of the symmetric group.
It is irreducible. Transposing two unequal coordinates of a
nonzero vector and subtracting gives a nonzero multiple of a coordinate difference and these differences span.

The component group of the algebraic image of \(S\) cuts out
a fixed finite Galois field. Eventually \(p\) is unramified
there. Every nontrivial Galois quotient of our splitting field
sees the inertia at \(p\), since a transposition normally
generates the symmetric group. The fields are therefore disjoint.
Restriction to the kernel of the finite permutation action
retains the identity component by finite index and every
component by disjointness. Thus the joint algebraic image is
the product. The external tensor of the two simple modules
is simple, as required. Tensoring back by \(B_{s,k}^\vee\)
recovers \(S\) among the constituents.

\medskip\noindent\textbf{One height and level.}
Over \(\mathbf Q\) take the rank \(R\) system of
\hyperlink{w45fixed}{integer heights}, imposing half turns in
each individual label coordinate, so only even modes remain.
Retain the four further unrestricted circles. At a prime \(p\)
take the row level exponent
\[
  d_p(k)=\max_{1\le s\le k}
   \bigl\{(R/s)\,k\,\mathbf 1_{p\le k}+s\,a_p(B_{s,k})\bigr\}.
\]

The Artin conductors are computable from finite ramification
groups. For the tensor bound, the tensor of the two fixed
spaces lies in the fixed space of the product at each positive
ramification group, and likewise for inertia invariants in
the kernel of monodromy. Taking codimensions and
integrating gives \(a_p(S\otimes B)\le q a_p(S)+s a_p(B)\),
including at the coefficient prime by local compatibility.
Thus for each fixed \(S\) this level suffices eventually.
The finite-image factor has labels zero. Take the covering
menu of types for all rank \(R\) weight-zero lists with
labels in \([-k,k]\) on the even grid with \(M=2k\), allowing all signs, as in the proof of
Theorem~\ref{w45:grid-iff}. Let \(J_k\) be the largest
\(2\kappa_T\) on this menu, using zero for an empty menu.

It now suffices to enumerate pairs \((k,\delta)\) at
unbounded \(k\), where \(\delta>0\) is a rational right gap
at \(J_k\) for this one system. Indeed four squares transfer
the gap to every type in the menu. Compute the grid dimensions
and extract the corresponding genuine systems by
Theorem~\ref{w45:grid-iff}. Tensor with the duals of the
specified finite factors and split. Every rational \(S\)
occurs eventually, giving the enumeration used above.
Conversely, bounded validity computes the weight-zero counts
and hence a punctured gap at each \(J_k\). The data specifying
the questions are effective, although their sizes grow rapidly.
We have reduced the required family of certificates. We do
not yet know how to supply the gaps in unbounded rank.

\clearpage
\hypertarget{w45edge}{}
\pdfbookmark[3]{An endpoint for the ordinary Laplacian}{km45edge}
\noindent\textbf{An endpoint for the ordinary Laplacian.}
The grid operator changes with the label bound. We can keep the
ordinary Laplacian of \S\ref{w45:upperproof} if we assume in
addition that every cusp in the tested spaces is tempered at
infinity. This includes possible competitors to the desired
classes. We state this hypothesis explicitly. It is used in
Part VIII of \emph{The arithmetic tensor curve}
\cite{w45:ATCVIII} in the discussion of local compatibility.
We give a reduction under this hypothesis, without assuming
that an algorithm for the resulting endpoint problem is known.

Use the rank and row level of \S\ref{w45:grid}.
Choose a common parity \(t\). At each complex place prescribe
a decreasing list \(\lambda_1\ge\cdots\ge\lambda_r\) of
angular exponents of parity \(t\). At a real place prescribe
discrete indices \(m_1\ge\cdots\ge m_d\ge1\) of that parity
and \(r-2d\) signed lines. Lines are allowed only for \(t=0\).
All constructions below use the compact picture and conventions
of Theorem~\ref{w45:arch-reading}.

\medskip\noindent\textbf{Compact types.}
At a complex place take all constituents of
\[
  \det^{\lambda_r}\otimes
  \bigotimes_{i<r}
   (\textstyle\bigwedge^i\mathbf C^r)^{\otimes(\lambda_i-\lambda_{i+1})}.
\]
The prescribed weight occurs by taking the first \(i\) basis
vectors in each wedge. Every inducing list \(\nu\) meeting
a retained type is a torus weight. In decreasing order it has
the same sum as \(\lambda\) and no larger initial sums,
since each wedge contributes at most \(\min(i,j)\) to any
\(j\) coordinates.

At a real place pair opposite signs among the lines as often
as possible. Write \(s=\lfloor r/2\rfloor\). Use the list
\(\lambda\) of length \(s\) beginning with
\(m_1+1,\ldots,m_d+1\), followed by a one for each pair
and then zeros. Put \(\lambda_{s+1}=0\). Let \(\delta=1\)
if unpaired negative lines remain and zero otherwise.
Take all orthogonal group constituents of
\[
   \det^\delta\otimes\bigotimes_{i=1}^{s}
   (\textstyle\bigwedge^i\mathbf C^r)^{\otimes(\lambda_i-\lambda_{i+1})}.
\]
On disjoint planes put \(z_j=e_{2j-1}+\mathrm i e_{2j}\).
Wedge the first \(i\) of these vectors in each factor.
Independent reflections on the planes of positive frequency
give all changes of sign of their weights. These are distinct
torus characters. Their span realizes the product of the
two-dimensional \(O(2)\) types of the indicated absolute
frequencies. A determinant twist preserves each such type.
The frequency \(m_j+1\) occurs in the required discrete
block, and frequency one restricted to the two coordinate
reflections contains each opposite-sign pattern. The determinant
power supplies the signs on the remaining lines. Thus at
least one retained type meets the desired induction, also
when there are only lines.

Conversely let the actual decreasing discrete indices be
\(m'_1,\ldots,m'_{d'}\). Complete their planes to a maximal
rotation torus. The compact picture forces a weight with
absolute frequencies at least \(m'_j+1\) on those planes.
Each wedge contributes at most \(\min(i,j)\) to the sum of
absolute frequencies on any \(j\) planes. Hence the list
\(x=(m'_1+1,\ldots,m'_{d'}+1,0,\ldots,0)\) has no larger
initial sums than \(\lambda\).

For any decreasing list \(y\) put
\[
 H_y(u)=\sum_i(y_i-u)_+
       =\max_{0\le j\le\#y}\left(\sum_{i\le j}y_i-ju\right).
\]
Thus \(H_x\le H_\lambda\) at a real place. Twice the integral
from one to infinity gives
\(\sum_j(m'_j)^2\le\sum_j m_j^2\).
Equality forces identical functions above one, and their slopes
recover all entries greater than one with multiplicity.
At a complex place first add a common constant making both
lists positive and integrate from zero. Since their sums agree,
\(\sum_i\nu_i^2\le\sum_i\lambda_i^2\), with equality only for
the prescribed multiset.

\medskip\noindent\textbf{The lower endpoint.}
For each product \(T\) of the retained types compute
\[
 L(T)=c_r+2\kappa_T
     -\tfrac12\sum_{v\ {\rm real}}\sum_j m_{vj}^2
     -\tfrac12\sum_{v\ {\rm complex}}\sum_j\lambda_{vj}^2 .
\]
For an actual discrete index or complex angular exponent \(k\),
the entries \(\mathrm i u\pm k/2\) contribute \(k^2/2-2u^2\)
to the sum of squares. A real line contributes \(-u^2\).
Temperedness gives \(u\in\mathbf R\). Hence the energy on
this type is at least \(L(T)\), with equality precisely for
the prescribed complex lists and real discrete indices
when all radial shifts vanish. We have retained the scalar
directions surviving centering. The inequality alone need not
determine the signs of the real lines.

Under the additional temperedness hypothesis and the hypotheses
of the preceding separation argument, bounded arithmetic validity
is equivalent to the following uniform task. For each such menu,
type and level, produce a rational \(\epsilon>0\) excluding
cuspidal energy in \((L(T),L(T)+\epsilon)\).

\begin{proof}
If \(L(T)<0\), the equality space is empty. Otherwise choose
a rational upper cutoff strictly inside the excluded interval.
Upper and lower counts agree there and give all endpoint
classes by \S\ref{w45:upperproof}.
For each required simple rank and weight \(w\) form the menus
from \(k=2h-w\) for the allowed labels \(h\), pairing
opposite nonzero exponents at real places and trying all
line signs. The compact construction covers every desired
copy. Use the row level at the conductor ceilings, recover
the actual local data, restore the weight and filter the
lists. As in Theorem~\ref{w45:grid-iff}, separate duplicates
after weight restoration by the common finite trace code.
Form all sums with repetitions subject to the original bounds.

Conversely every endpoint class restores at weight \(t\)
to an \(L\)-algebraic cusp with labels \((k+t)/2\), using
both signs of each real discrete index and zero on lines.
Choose \(M\ge1\) bounding the absolute exponents. Exhaust
the finite arithmetic code at rank \(r\) and label bounds
\([-M-1,M+1]\) as in Theorem~\ref{w45:grid-iff}.
Keep the simples of weight exactly \(t\) with the required
angular data, retaining all actual real signs. Count their
full level and type multiplicities once per class. This gives
the endpoint dimension \(N_L\). In parallel exclude \(N_L+1\)
pairwise orthogonal vectors through energy \(L(T)+2^{-j}\)
for \(j\ge0\). The algebraic ceilings give closed constraints
inside rational enlargements. Some exclusion succeeds, by
finiteness, and its \(2^{-j}\) supplies the gap.
\end{proof}

\medskip\noindent\textbf{When generic unitarity suffices.}
For some menus the angular inequalities already exclude
complementary pairs at the endpoint. Suppose the prescribed
complex exponents are distinct at each complex place. At each
real place require distinct discrete indices and at most two
lines, of opposite sign if there are two. The same lower bound
and equality characterization hold for \emph{all} competitors
in these types under the generic unitary classification used
in Theorem~\ref{w45:grid-iff}.

\begin{proof}
Each complementary pair has shifts \(\pm s+\mathrm i u\)
on identical blocks, \(0<s<1/2\). Its real parts can lower
energy by \(4s^2<1\) for complex characters or real discrete
blocks, and by \(2s^2<1/2\) for real lines. The imaginary
parts only raise energy.

Let \(a,b\) be the decreasing target and actual angular lists
at a complex place. At a real place take just the positive
discrete indices, padding with zeros to length \(\lfloor r/2\rfloor\).
In either case let \(n\) be their common length. Set \(d_0=0\)
and \(d_i=\sum_{j=1}^i(a_j-b_j)\) for \(1\le i\le n\).
We have \(d_i\ge0\).
Indeed the operation \(x\mapsto(x-1)_+\) preserves the initial
sum inequalities for rotation frequencies, by taking the
maximum over prefixes of length at most \(i\). With \(a_{n+1}
=b_{n+1}=0\), summation by parts gives
\[
 \tfrac12\sum_i(a_i^2-b_i^2)=
 \tfrac12\sum_{i=1}^n d_i(a_i-a_{i+1}+b_i-b_{i+1}).
\]
At a complex place \(d_n=0\). All target differences before
the last term are at least two by parity. Arrange complementary
partners in adjacent positions among equal entries of \(b\).
For such an index \(i\),
\(2d_i=d_{i-1}+d_{i+1}+a_i-a_{i+1}\ge2\).
The corresponding term contributes at least one, strictly
more than the possible loss. This also treats every real
discrete pair.

At a real place put \(l=n-\#\{i:b_i>0\}\), so there are at
most \(l\) complementary line pairs. If \(n=0\) or \(l=0\)
there is nothing to check. If \(a_n>0\) we have \(d_n\ge l\),
so the last term contributes at least \(l/2\).
Otherwise there were two opposite target lines. When \(l\ge2\),
the term at \(n-1\) is unused by discrete pairs and contributes
at least \(d_{n-1}\ge2(l-1)\). When \(l=1\) the same term
suffices if \(d_{n-1}>0\). If \(d_{n-1}=0\), including \(n=1\),
the sums of the discrete indices agree. On \(-I_r\) the target
tensor acts by \((-1)^{1+\sum_{i<n}(a_i+1)}\), whereas the
actual discrete blocks contribute \((-1)^{\sum_{i<n}(b_i+1)}\).
The remaining two lines must have opposite signs and cannot
be complementary. Thus every complementary pair forces strict
inequality. The equality calculation follows as before.
\end{proof}

Repeated exponents can change this conclusion. At a real
spherical place in rank four, the unitary principal series
with shifts \(s,-s,\mathrm i s,-\mathrm i s\), \(0<s<1/2\),
has the same energy as the zero shifts by cancellation of
squares. This local example explains the need to control the
competitors. It asserts no global cuspidal realization.

\clearpage
\hypertarget{w45bracket}{}
\pdfbookmark[3]{Singular classes from duality and invariant forms}{km45bracket}
\noindent\textbf{A singular test by duality.}
The positive census of \S\ref{w45:upperproof} gives a direct
test in certain singular cases without arithmetic reciprocity.
Suppose \(E\) is totally real. Fix a finite order Hecke character \(\chi\) by finite ray data and restrict to centered cusps satisfying
\(\pi^\vee\simeq\pi\otimes\chi\). At each real place require
distinct discrete indices, at most one line of each sign, and
trivial local \(\chi\) if there are any lines. We can compute
the full contribution of these cusps to
\(d_{t,M}(\mathfrak n,T)\). In particular we allow a double
zero with opposite signs together with any number of distinct
nonzero angular pairs.

Indeed choose a strict energy ceiling for the finite grid as in
Theorem~\ref{w45:grid-iff} and take a terminating census cutoff
above it. Duality up to the specified twist is decidable on the
resulting finite list. Inequality is detected at a good place,
and equality by a nonzero translated pairing of the complex
conjugate of the generating vector with its character twist.
Here we twist the original vector by \(\chi\circ\det\).
Both vectors are computable in the cuspidal Hilbert space,
and the two searches are exhaustive by unitarity, cyclicity
and multiplicity one. Centered extensions agree on the omitted
positive direction. We read the discrete data by local
inversion. Duality and either real sign twist preserve the angular
index of a discrete block. At a place with lines the twist
is trivial, so each line sign is preserved as well.
Each discrete index and each line sign occurs at most once.
The equality of parameters therefore identifies each shift
with its negative, even when the label zero occurs twice.
Thus all shifts vanish, and we count with the recovered level and type
multiplicities by testing the half angular exponents directly.
The proof does not give this conclusion for two identical lines,
where opposite shifts can be exchanged by duality.

\medskip\noindent\textbf{A positive test using an invariant bracket.}
There is a direct way of recognizing some singular contributions
to \(\mathcal L_{t,M}\). We use the positive census of
\S\ref{w45:upperproof}, Corollary~\ref{w45:window-inversion}
and the simultaneous compact group and tensor compatibilities of
\S\ref{w45:factors}, including compatibility with the local Weil
actions. Here we use the compact group for \emph{all} centered
cusps, before any test for algebraicity.

Let \(E\) be totally real. For a centered cusp write \(W\) for
its simple complex \(K_E\)-module. Make the three tests
\[
 (\operatorname{Sym}^2 W^*)^{K_E}\ne0,\qquad
 (\Lambda^3 W^*)^{K_E}\ne0,\qquad
 (\Lambda^4 W^*)^{K_E}=0 .
\]
At every real place require that the parameter have no real
line of trivial sign, regardless of its shift. Then all the
radial actions on \(W\) are trivial.

Indeed choose a nonzero invariant symmetric form \(b\), which
is nondegenerate by simplicity, and a nonzero invariant
alternating three-form \(\phi\). Define
\(b([x,y],z)=\phi(x,y,z)\). The Jacobi sum paired with \(u\)
is
\[
 b([x,y],[z,u])+b([y,z],[x,u])+b([z,x],[y,u]).
\]
This is an invariant alternating four-form, so it vanishes.
The bracket makes \(W\) a nonabelian Lie algebra on which
\(K_E\) acts by automorphisms. Its derived algebra is all of
\(W\) by simplicity as a module. Its solvable radical is
invariant and cannot be all of \(W\), so the Lie algebra is
semisimple.

Every derivation is inner. Indeed for a derivation \(D\)
subtract the unique \(\operatorname{ad}a\) making the result
\(D'\) trace-orthogonal to all inner derivations, using the
nondegenerate Killing form. Then
\[
 \operatorname{tr}(\operatorname{ad}(D'x)\operatorname{ad}y)
 =\operatorname{tr}(D'[\operatorname{ad}x,\operatorname{ad}y])=0 ,
\]
so \(D'=0\). Differentiating the radial action gives a derivation at each real place.
It is therefore \(\operatorname{ad}a_v\) for a unique \(a_v\in W\).
It commutes with the angular circle and the real Weil element
\(j\) with \(j^2=-1\). Thus \(a_v\) is fixed by both. Their
joint fixed space has dimension equal to the number of real
lines of trivial sign. Hence \(a_v=0\). This argument includes
the scalar directions that survive centering.

\medskip\noindent\textbf{Effectivity.}
We can compute the invariant tests even if the tensor
compatibility gives only existence and local parameters.
Consider any one of the three powers, of dimension \(s>0\),
on a represented input with known level. At a finite place
where the original conductor exponent is \(a\), the new
exponent is at most \(s(1+a)\). Indeed the Swan integral is
bounded by \(s\) times the original Swan integral, since an
upper ramification group acting trivially on the original
space acts trivially on the power. The remaining conductor
term is at most \(s\). At unramified places the power is
unramified. Hence we have row levels covering each constituent,
since conductor exponents add.

At infinity the angular lists of the power are computable
and the shifts have computable upper bounds in absolute value
by the tensor rule. Try every sublist, allowing both signs
on real lines. In each rank through \(s\) find occurring types
for these finitely many angular possibilities by the compact
induction calculation of \S\ref{w45:archfinite}. For genuine
generic constituents the types do not depend on the shifts.
The bounds on the infinitesimal entries then give strict
energy ceilings. By the positive census we obtain finite lists
covering all possible constituents. Identify duplicate classes
by testing nonzero translated pairings and strict separation
at good places in parallel. Include the trivial line in this
comparison.

Among all multisets of the listed classes of total rank \(s\),
eliminate those disagreeing at a good place with the polynomial
of the power, computed by the symmetric or exterior rule from
the original good polynomial. Strict discrepancies are detectable.
The tensor compatibility supplies one true list and strong
multiplicity one for lists excludes every other. This computes
the multiplicity of the trivial line. A zero-dimensional power
needs no search. The sign test uses the discrete data of the
original real parameters.

At a given level and type choose a strict energy ceiling from
the prescribed infinitesimal multisets as in
Theorem~\ref{w45:grid-iff}, then a terminating census cutoff
above it. On the classes passing our tests the infinitesimal
entries are exactly half the angular exponents, including zero
on the lines. Thus we compute the \emph{entire contribution of
these classes} to the grid kernel, with all level and type
multiplicities. The same holds for individually prescribed
half-integral multisets. In fact on the tested family every
positive eigenvalue of \(\mathcal L_{t,M}\) is at least
\(2^{-2r|G_{t,M}|}\), by clearing denominators in each
\(e_i(P(x_1),\ldots,P(x_r))\). We obtain lower certificates
for the unrestricted kernel without asserting that all its
summands pass the tests.

\medskip\hypertarget{w45monomial}{}\noindent
\textbf{Induced characters in higher rank.}
There is another family on which the quantitative system has
effective punctured gaps at every integer height. Suppose all
local parameters of a centered cusp are induced from a unitary
Hecke character \(\chi\) over a degree-\(r\) extension \(K/F\).
We assume full local compatibility and the conductor comparison.
We need no existence theorem for arbitrary inductions.
At row level \(\mathfrak n\) put \(D=N_F\mathfrak n\).
For fixed \(K/F\) the gap is bounded below by an inverse
polynomial in \(D,1+j\) at height \(j\).

First \(N_K\mathfrak f_\chi\le D\). Indeed for \(w\mid v\)
twist away the unramified part locally, choosing a root of
the uniformizer value downstairs. In a finite Galois extension
cutting out the remaining finite character and containing
\(K_w\), let \(H\subseteq G\) be the subgroup for \(K_w\).
For the lower groups \(H_i=G_i\cap H\), if the character is
nontrivial on \(H_i\), then every coset line has
a stabilizer in \(G_i\) acting nontrivially on it, by normality.
Thus there is no fixed vector. Summing with weights
\(|G_i|/|G_0|\) and using \([G_0:H_0]=e_w\) gives at least
\([G:H]a_w(\chi)/e_w=f_w a_w(\chi)\) for this summand.
Add over \(w\) and use the row-level bound. Also, trivial
inertia on the induction forces trivial inertia on its cosets.
Thus even for unspecified \(K\) the normal closures lie on
an effective finite list, by the degree bound \(r!\) and
ramification support. We may take the minimum over this list,
allowing the polynomial constants to vary with \(K\).

At infinity the lists collect the character entries over the
lifts, by restriction to the complex Weil subgroup. A complex
lift of a real place gives \(it_w\pm k_w/2\) together.
The common positive scalar gives the centering condition
over \(K\). Work with the scalar discrepancy above and
\(\delta\le1\), taking \(E=j+1\). Scaling the entries by
\(1/R\) bounds the actual elementary coefficients, since the
mode entries are \(O_{F,r}(R)\). Cauchy's root bound gives
\(|x|\ll_{F,r}R\), so the angular exponents are \(O_{F,r}(R)\).
For \(T_0=\max_w|t_w|>0\), the unit argument over \(K\) with
\(M\le D\) gives an inverse polynomial lower bound for \(T_0\).

In a list containing an entry \(z\) attaining \(T_0\), subtract
the two monic polynomials at \(z\). Since the targets are real,
\[
 T_0^r\le\prod_h|z-y_h|\le\delta\sum_{h=1}^r |z|^{r-h}
       \ll_{F,r} R^{r-1}\delta .
\]
For \(0<T_0\le1/(4\sqrt r)\), Newton's identity gives
\[
 \left|\sum_h(\Re x_h)^2-\sum_h y_h^2-\sum_h(\Im x_h)^2\right|
       \ll_{F,r}R\delta .
\]
The first difference is in \(\tfrac14\mathbf Z\). The last sum
lies between \(T_0^2\) and \(1/16\), so
\(\delta\gg_{F,r}T_0^2/R\).
At \(T_0=0\) all entries are half-integral. The graph bound
and quantitative separation at the contained principal level
of \(D\mathcal O_F\) finish the proof. The argument bounds
these blocks without recognizing them in the full spectrum.

\clearpage
\hypertarget{w45rows}{}
\pdfbookmark[3]{Character observations and reconstruction}{km45rows}
\noindent\textbf{Character observations and reconstruction.}
We can dispense with an inducing line in the preceding
argument. We first give the linear algebra and then describe
the global information needed to apply it.

On a list \(x\) of \(r\) indexed entries suppose we observe the
differences on the edges of a graph and one sum \(s=\sum c_j x_j\)
with integral coefficients. On a connected graph take a walk
from \(i\) to each \(j\). Let \(D_{ij}\) be the sum of the
observations along this walk, reversing the sign on backward
edges. Telescoping gives
\[
           \Bigl(\sum_j c_j\Bigr)x_i=s+\sum_j c_jD_{ij}.
\]
Over a field this recovers the list exactly when the graph is
connected and the row sum is nonzero in the field. Indeed if
the sum vanishes, every constant is in the kernel. Otherwise
on a disconnected graph the indicator of a component has
the same observations as a suitable constant. Over the reals,
half-integral data on a connected graph give denominator
dividing \(2|\sum c_j|\) for each entry when the sum is nonzero.

More generally take any number of integral rows. Fix an origin
in each component \(C\). Subtracting known differences from
the rows leaves the matrix \(A_{aC}=\sum_{j\in C}c_{aj}\)
on the unknown origins. Thus full column rank is necessary
and sufficient. In characteristic zero let \(d\) be the last
Smith invariant of this full-rank matrix. Half-integral real
observations give the sharp common denominator \(2d\) for
unrestricted lists. Indeed unimodular changes preserve the
half-integral lattices. In Smith coordinates the last origin
can be \(1/(2d)\) with all others zero, and the inverse
integral change of basis preserves its order modulo the
integer lattice. On one component \(d\) is just the greatest
common divisor of the absolute row sums.

\medskip\noindent\textbf{A sufficient arithmetic condition.}
Fix \(F,r\), finitely many auxiliary fields, and constants
\(C,L\ge1\). Use the quantitative coefficient above and put
\(D=N_F\mathfrak n\). Suppose we have unitary Hecke characters
on these fields, trivial on the common positive scalar and of
absolute conductor norm at most \(CD^C\). Require that every
archimedean entry of each character be an integral linear
form in some one infinitesimal list \(x_\alpha\) of our cusp,
with coefficients bounded in absolute value by \(L\).
On each list require the available rows to span \(\mathbf Q^r\).
The rows and their indexing may vary with the list.

Then on these blocks we have effective punctured gaps bounded
below by an inverse polynomial in \(D,1+j\).
As in the preceding argument, for \(\delta\le1\) Cauchy's bound
gives \(|x_{\alpha i}|\ll_{F,r}R\). The condition at
\emph{every} embedding bounds all character angular exponents
by \(O_{F,r,L}(R)\). If \(T_0=\max_{\alpha,i}|\Im x_{\alpha i}|>0\),
some character has a nonzero radial vector by the spanning
condition. Its maximum lies between the unit lower bound and
\(rLT_0\). The polynomial comparison at an entry realizing
\(T_0\) now bounds \(\delta\) from below. If \(T_0=0\), choose
\(r\) independent rows on each list. Twice the absolute
determinant clears the entries and the mode targets and
is at most \(2r!L^r\). Clearing its \(h\)-th power in degree
\(h\) bounds every positive discrepancy. The graph estimate
and separation of other types finish the proof as before.

For example, suppose the restriction of the endomorphism
parameters to a fixed extension \(K/F\) gives centered unitary
characters at infinity and on finite inertia, from the same
global list. The differences are available, and the determinant
over \(F\) supplies the sum. The product of the conductor norms
of the characters over \(K\) is at most \(D^{2r[K:F]}\)
by the restriction and endomorphism estimates below.
A connected set of witnessed differences already suffices
when the other entries and conductors satisfy the stated bounds.

There is one further useful case. If a witness has a nonconstant
radial vector, we can drop the centering requirement for this
estimate. Subtract its weighted mean by a norm twist. This
preserves the angles and conductor, leaves a nonzero vector
and increases the maximum absolute coordinate by at most a
factor of two. The unit argument applies to that vector.
Constant shifts require care. Two opposite norm powers of
exponents \(\epsilon,-\epsilon\) have centered product, but
at zero targets their second discrepancy is \(\epsilon^2\).
This example concerns free lists. It makes no assertion of
cuspidality.

\clearpage
\hypertarget{w45radialreduction}{}
\pdfbookmark[3]{Separating central and simple radial actions}{km45radialreduction}
\noindent\textbf{Separating central and simple radial actions.}
We return to the simultaneous compact comparison of
\S\ref{w45:factors} for all centered cusps. We use the effective
field, tensor, splitting and local operations there, including
the compatibility of finite quotients with Galois inertia,
the local restriction rules and the identification of centered
lines with unitary Hecke characters trivial on the common
positive scalar. For the comparison conventions see
\cite[Theorem~1.2, Lemma~16.1 and Theorem~16.2]{w45:ATCVIII}
and \cite[\S2]{w45:ATCX}. These are additional hypotheses before any
algebraicity test.

Let \(W\) be the simple \(K_F\)-module of a centered cusp of
rank \(r\), with conductor dividing \(\mathfrak n\).
Write \(S\) for the finite places dividing \(\mathfrak n\).
There is an effective finite reduction of triviality on all
positive radii to the same question on \emph{connected inner
adjoints of simple Lie algebras} of dimensions at most
\(r^2-1\), over finite extensions unramified outside \(S\).
We mean that the compact image acts on the complex Lie
algebra as the connected inner group of a compact real form.
If the angular exponents of \(W\) have a common parity,
the resulting adjoints have even angular exponents.

\medskip\noindent\textbf{The central part.}
Let \(H\subseteq U(W)\) be the compact image and write
\(\mathfrak h=\mathfrak z\oplus\mathfrak s\) for the center
and derived algebra of its real Lie algebra. Let \(X\) range
over the radial infinitesimal generators at infinity.
For each extension \(E/F\) of degree at most \(r\) unramified
outside \(S\), split \(W|_{K_E}\) and test each simple
determinant for triviality on all radii. The fields form an
effective finite list by the different bound and field
enumeration. The tests terminate by the rank-one estimate.

These determinants all pass precisely when every \(X\)
belongs to \(\mathfrak s\). Indeed a finite-index field
subgroup still maps onto a group containing \(H^\circ\).
On any of its summands the trace kills \(\mathfrak s\).
Conversely, \(H\) permutes the \(H^\circ\)-isotypic spaces.
The stabilizer of each pulls back to a field subgroup of
index at most \(r\), unramified outside \(S\) since the
permutation factors through \(H\). On such a space the
central component of \(X\) acts by a scalar, and its trace
is the trace of \(X\). The determinant of the space is a
product of the tested lines. At a real place the Weil element
\(j\) may exchange spaces. We take a lift to the stabilizer
field for the chosen embedding, restricting to the complex
Weil subgroup if necessary. This retains the full positive
radius. Equivalently we test all coset translates of the
stabilized space at all lifts. Thus every central scalar
vanishes, and the action of \(\mathfrak h\) on \(W\) is faithful.

At a finite \(w\mid v\) restriction multiplies the conductor
bound by at most the ramification index \(e_w\). Indeed for
lower groups \(H_i=H'\cap G_i\) in a common finite local
Galois quotient, with \(H'\) the subgroup for \(E_w\), fixed
spaces can only grow and
\(|H_i|/|H_0|\le e_w|G_i|/|G_0|\).
For the term at zero use the inertia invariants of the
monodromy kernel. Determinants cost no more, since nontrivial
action on the determinant costs at least one dimension on
the space. Hence each line has conductor norm at most
\((N_F\mathfrak n)^{[E:F]}\). Its entries at infinity are
sums of at most \(r\) entries on the corresponding lifted list.
A nonzero central component therefore gives an effective
lower bound on the maximum radial shift of \(W\), by the unit
argument over the finite field list. The polynomial constants
there may depend on the fields.

\medskip\noindent\textbf{Recovering the simple ideals.}
Split \(\operatorname{End}W\) over \(F\). On its simple classes
\(J\) make the three invariant tests of the bracket argument,
without the sign test. Discard the finite images by the procedure
below. The remaining classes are precisely the sums over
\(H\)-orbits of simple ideals of \(\mathfrak s_{\mathbf C}\),
up to isomorphism.

Indeed each orbit sum inside \(\operatorname{End}W\) is simple
for \(H\). The connected group acts on the ideals by distinct
simple modules, and the permutation is transitive. The Killing
form and bracket give the first two tensors. The invariant
alternating fourth power on a single ideal vanishes by the
\hyperlink{w45adjoints}{Casimir calculation below}. There are
no invariant one- or two-forms on a simple ideal, by simplicity
and the symmetric Killing form. Thus mixed terms of total
degree four contribute no invariants either.

Conversely the three tests give \(J\) a semisimple Lie bracket.
Its compact image \(G\) acts by automorphisms. The complexified
differential has image in \(\operatorname{ad}J\), by innerness
of derivations. This image is a submodule for \(G\), so if
\(G\) is infinite the image is all of \(\operatorname{ad}J\)
by simplicity of \(J\) as a module. Thus \(J\) is a quotient
of \(\mathfrak h_{\mathbf C}\) as an \(H\)-module. The center
maps to zero since the image Lie algebra has zero center.
It follows that \(J\) is isomorphic to one of the indicated
orbit sums. This identifies classes, without identifying a
specified copy inside a multiplicity space.

\medskip\noindent\textbf{A uniform component bound.}
Put \(d=\dim J\). We claim
\[
              [G:G^\circ]\le (1+4d)^{2d^2}.
\]
If \(\|g-1\|_{\rm op}<1/2\), the principal logarithm of
\(g\in G\) is a skew-Hermitian derivation. Indeed its eigenangles
lie in \((-\pi/3,\pi/3)\). The bracket adds angles modulo
\(2\pi\), hence exactly in this range whenever the bracket
is nonzero. If \(G\) is infinite, its complexified Lie algebra
is \(\operatorname{ad}J\) as just proved. A skew-Hermitian
element of this complexification belongs to the real Lie
algebra, by separating Hermitian and skew-Hermitian parts.
Thus \(g\in G^\circ\).

If \(G\) is finite and the least nonzero distance to the
identity is \(\epsilon<1/2\), choose an element at that
distance. Any two conjugates \(a,b\) commute, since
\[
 \|aba^{-1}b^{-1}-1\|_{\rm op}
 =\|ab-ba\|_{\rm op}\le2\epsilon^2<\epsilon .
\]
Their logarithms commute by simultaneous diagonalization.
The complex span of all these logarithms is a nonzero
\(G\)-submodule of \(\operatorname{ad}J\), hence the whole
nonabelian algebra, a contradiction. In either case distinct
component representatives are separated by at least \(1/2\)
in Hilbert--Schmidt norm. Pack balls of radius \(1/4\) in
the real matrix space of dimension \(2d^2\), using that the
centers have norm \(\sqrt d\). This proves the bound.

We can select the field cutting out \(G/G^\circ\) itself.
Enumerate extensions \(E/F\) unramified outside \(S\) of
degree at most the component bound. The list contains the
desired field since \(G\) is a quotient of \(H\).
Write \(G_E\) for the image on restriction. Compute
\[
        m_E=\min_{g\in G_E}\dim\ker(g-1).
\]
Indeed the coefficient of \(t^i\) in
\(\det((1+t)I-g)\) is the character
\[
   \sum_{j=0}^{d-i}(-1)^j\binom{d-j}{i}
                   \operatorname{tr}(\Lambda^j g).
\]
Its squared Haar norm is given by the intertwining dimensions
between the indicated exterior powers, computable by splitting.
The first nonzero norm gives \(m_E\) by continuity and unitarity.

Take all embeddings of the fields in a fixed algebraic closure.
Take a field of least degree maximizing \(m_E\).
If \(G\) is finite the maximum is \(d\) and forces triviality.
Otherwise \(J\) identifies equivariantly with the complexification
of \(\operatorname{Lie}G\) by the adjoint map. For \(G^\circ\)
the minimum is the rank, by the maximal torus theorem and a
regular torus element. Any larger \(G_E\) gives a smaller value.
Indeed in a nonidentity component choose a representative
preserving a maximal torus and a positive root system, by
multiplying by inner elements. It permutes the simple roots
nontrivially. Otherwise it fixes the Cartan pointwise and acts
by phases on the simple root spaces. A torus element realizes
these phases by independence of the simple roots, and the
simple root spaces and their conjugates generate the algebra.
This would make the representative inner.

Thus the fixed dimension on the Cartan drops. Multiplication
by a generic torus element leaves this dimension unchanged
and removes all fixed vectors on the root spaces. On each root
cycle the product of the scalars varies by the character given
by the sum of the roots in that cycle, nonzero since the roots
have the same sign. Avoiding the value one is therefore possible
simultaneously. This proves the strict drop.

Consequently \(G_E=G^\circ\) at any maximum. Such a field
contains the component field, so least degree selects exactly
that field. Split there. Finite images give only trivial lines.
Otherwise the summands are the simple ideals of \(J\) with
their connected inner actions, by the differential calculation.
Their angular exponents come from differences on \(W\). At finite places we may
first bound the conductor exponent of \(\operatorname{End}W\)
by \(2r\) times that of \(W\). For a positive ramification
group, \(s\) invariant dimensions on \(W\) give at least
\(s^2\) on the endomorphisms, and \(r^2-s^2\le2r(r-s)\).
At zero use the inertia-fixed monodromy kernel and the
corresponding dual kernel, of the same dimension by averaging
and equality of the ranks of a map and its transpose.
Then apply the restriction bound.

Every radial generator acts on the recovered ideals by
its adjoint action. These actions vanish exactly when the
generator belongs to \(\mathfrak z\), since the derived
algebra has zero center. Restriction retains all the radii.
Together with the determinant tests this proves the reduction.
In particular it decides the question when the identity
component is abelian, even when a weight space has multiplicity greater than
one and no splitting field is given.

\clearpage
\medskip\noindent\textbf{The reach of determinant tests.}
The bound \(r\) is sharp for these tests, and when they all
pass, no further character obtained by tensor operations on
\(W\) over a finite extension can detect a radial shift.
Indeed every constituent of such a construction factors
through the image of that field subgroup. Its determinant
kills the derived Lie algebra, which is unchanged on finite
restriction.

For sharpness let \(r>1\) and choose a totally real cyclic
field \(E/\mathbf Q\) of degree \(r\). For instance a prime
divisor \(p\) of \(\Phi_{2r}(2r)\) does not divide \(2r\),
and \(2r\) has order \(2r\) modulo \(p\) by separability of
\(X^{2r}-1\) there. Take the degree-\(r\) subfield of the
\(p\)-th cyclotomic field. Let \(\sigma\) generate
\(\operatorname{Gal}(E/\mathbf Q)\). In the integral dual
of the unit group choose a nonzero \(\lambda\) killed by
\(\Phi_r(\sigma)\). Indeed over \(\mathbf R\) the logarithmic
unit theorem identifies this dual with the sum-zero hyperplane
in the regular representation. The indicated kernel is
nonzero there, so it contains a nonzero integral vector by
rational elimination.

Choose the unique real vector \(t\) of sum zero with
\[
   \sum_v t_v\log|u|_v=2\pi\lambda(u)
          \qquad (u\in\mathcal O_E^\times).
\]
Its stabilizer is trivial and its sum over every nontrivial
subgroup is zero, since all its complex eigencharacters
are faithful. The character \(\prod_v|x_v|_v^{it_v}\)
extends to a unitary Hecke character trivial on finite units.
Indeed it is trivial on global units, and after adjoining
\(E^\times\) the remaining quotient is the finite class
group. Extend along cyclic steps by taking roots in the circle.

Induce this centered line to \(\mathbf Q\). Its conjugates
are distinct already on the connected component, by their
radial vectors. Thus the induction is simple and has a nonzero
radial action. Over any field \(L/\mathbf Q\) of degree less
than \(r\), the sheets break into orbits under the nontrivial
subgroup \(\operatorname{Gal}(E/(E\cap L))\). The orbit sums
of lines are exactly the simple constituents, since the
connected weights are distinct. At every lift their determinant
shifts are sums over cosets of this subgroup and hence zero.
Over \(E\) itself the original line detects the shift.
This proves sharpness for restriction followed by simple
determinants. It gives no lower bound for other procedures.

\medskip\noindent\textbf{One evaluation in the unitary case.}
When \(x_i=k_i/2+\mathrm i t_i\) with \(t_i\) real, the
infinitesimal polynomial \(P(X)=\prod_i(X-x_i)\) gives another
useful comparison. Take \(q=1+\max_i|k_i|\) and put
\[
 B=\sum_i t_i^2,\qquad
 D=q^2\left(\frac{|P(q)|^2}{\prod_i(q-k_i/2)^2}-1\right).
\]
Then \(D\ge4B/9\) always, and \(D\le4e^4 B\) for \(B\le1\),
independently of the rank. Indeed the quotient is the product
of \(1+t_i^2/(q-k_i/2)^2\). Keep just the linear terms for
the lower bound. For the upper bound the product is at most
\(\exp(4B/q^2)\), and \(e^y-1\le ye^y\) for \(y\ge0\).
Thus one evaluation away from the angular list suffices,
even with repeated entries. This estimate will also apply
to the adjoints below.

\clearpage
\hypertarget{w45defect}{}
\pdfbookmark[3]{A scalar test on rational adjoints}{km45defect}
\noindent\textbf{A scalar test on rational adjoints.}
We can keep the unknown part over \(\mathbf Q\), without
passing to a field that makes the image connected.
We use the hypotheses of Theorem~\ref{w45:grid-iff} in
all auxiliary fields and ranks, those of the
\hyperlink{w45rational}{weight-zero reduction} and the preceding
compact comparison for all centered cusps. In particular we use
unitarity of the local Weil actions at infinity. This is
stronger than unitarity of the automorphic representations.

For a centered rational cusp \(J\) let \(k_i\) be the angular
exponents on restriction to \(\mathbf C^\times\), including
a zero for each real line. Its infinitesimal entries are
\(x_i=k_i/2+\mathrm i t_i\), with \(t_i\) real. Set \(e_2=0\) in rank one and put
\[
 B(J)=\tfrac14\sum_i k_i^2-\Re\bigl(e_1(x)^2-2e_2(x)\bigr)
     =\sum_i t_i^2 .
\]
By Newton's identity this computable real is nonnegative and
vanishes precisely when the positive radius acts trivially.
We need no ordering of repeated entries.

For \(N\ge1\) consider centered cusps over \(\mathbf Q\)
satisfying three conditions.
\begin{enumerate}
\item The rank is at most \(N\), the conductor divides \(N!\)
and all angular exponents are even, of absolute value at most \(N\).
\item The three invariant tests of the bracket argument hold
and the compact image is infinite.
\item Some angular exponent is nonzero. Zero occurs at least
twice, with at least one real line of trivial sign.
\end{enumerate}
For the second condition the component bound applies directly
to \(J\). Its proof required only the three tests and simplicity
of the module. In the third we count both signs at zero.

\medskip\noindent\emph{Equivalence.}
Bounded arithmetic validity in all ranks is equivalent to
enumerating pairs \((N,b)\) with unbounded first coordinates
and \(0<b\le1\) rational such that every cusp on the indicated
list satisfies
\[
                    B(J)=0\quad\hbox{or}\quad B(J)\ge b .
\]
We do not require a list of the ones with zero value.

\medskip\noindent\emph{From scalar bounds to validity.}
Take a represented centered rational cusp \(W\) with even
angular exponents. Apply the determinant tests above.
For the derived part take the infinite bracket constituents
of \(\operatorname{End}W\) over \(\mathbf Q\) itself.
Their angular exponents are even. In the absence of a real
line of trivial sign the bracket argument settles the question.
If all angular exponents vanish, triviality on the radius is
decidable by Lemma~\ref{w45:scalar}. Indeed at weight zero the
only possible label is zero and we have the conductor.
Compare with the finite scalar list by translated pairings
and separation at good places.

Otherwise the angular circle acts by inner automorphisms of
the semisimple Lie algebra of the constituent. Its fixed space
contains the nonzero generator of this circle under the
identification with inner derivations. On this generator
\(j\) acts by minus one. Thus in the presence of a positive
line the zero exponent occurs at least twice. Every unsettled
case now satisfies the third condition. Wait for a pair
covering its rank, conductor and angular bound. The lists
are nested in \(N\). An approximation of \(B(J)\) with error
less than \(b/4\) separates the alternatives at \(b/2\).
Together with the determinant tests these answers decide
triviality on the radius for \(W\).

Run the positive census with increasing ceilings, retaining
the rational cusps with even angular exponents and trivial
radius. By (R) we obtain precisely the simple sources of
weight zero, with label and conductor bounds from local
recovery. The \hyperlink{w45rational}{rational induction
argument} and compact exclusion now give termination on
arbitrary words, including those with no source.

\medskip\noindent\emph{From validity to scalar bounds.}
Fix \(N\). We need only cover \(B(J)\le1\), where all
\(|t_i|\le1\). For the finitely many angular possibilities,
including signs, choose covering types by compact induction
as in \S\ref{w45:archfinite}. The bounded infinitesimal entries
give strict energy ceilings for these types. At row level
\(N!\), use the positive census with terminating cutoffs above
the ceilings. The resulting finite lists cover every required
class with \(B(J)\le1\). Impose the three conditions by local
inversion, invariant dimensions and the finite restriction
test. We need not decide equality at \(B(J)=1\).

Use validity to list the genuine rational simples of weight
zero in these ranks with conductor dividing \(N!\) and
labels in \([-N,N]\). On each retained class, equality
with one of these systems is decidable by the same finite
comparison and is equivalent to \(B(J)=0\) by (R). For the
other classes strict approximation now supplies positive
rational lower bounds. Take their minimum with one, using
one alone for an empty list. This gives a pair for every \(N\).

The remaining test concerns a single quadratic expression on
a restricted family. We have yet to produce such pairs without
an additional input. An approximation that includes zero gives
no positive lower bound.

\clearpage
\hypertarget{w45periodicgrid}{}
\pdfbookmark[3]{A periodic test without temperedness}{km45periodicgrid}
\noindent\textbf{A periodic test without temperedness.}
We give a scalar test before passing to the compact comparison.
Use only the hypotheses of Theorem~\ref{w45:grid-iff} over
\(\mathbf Q\). We include all centered cusps. Write
\(x_i=k_i/2+s_i\) in rank \(r\), with opposite angular exponents
on each discrete block and \(k_i=0\) on lines. We have
\(|\Re s_i|<1/2\) by the grid argument and \(\sum_i s_i=0\)
by centering. For \(p=0,1\) set
\[
 z_i=(-1)^p\exp(2\pi\mathrm i x_i),\quad
 S_h=\sum_i z_i^h,\qquad
 D_p=\left|\prod_i z_i-1\right|^2+\sum_{h=1}^{r-1}|S_h-r|^2 .
\]
Only the infinitesimal polynomial is needed. Compute \(S_h\)
by the exponential series and Newton sums. With \(|x_i|\le M\)
by Cauchy's bound and \(A=2\pi h M\), the tail after degree
\(l\) has modulus at most \(r e^A A^{l+1}/(l+1)!\).
The product is \((-1)^{pr}\).

The equation \(D_p=0\) says precisely that every \(z_i=1\).
Indeed Newton's identities give the first \(r-1\)
elementary symmetric functions and the product gives the last.
Thus \(x_i\in\mathbf Z+p/2\) for every \(i\). Each shift
is a real half-integer in the open strip above, hence zero.
Conversely zero shifts and common angular parity \(p\)
give \(D_p=0\).

\medskip\noindent\emph{The finite search.}
Bounded validity over \(\mathbf Q\) is equivalent to producing
pairs \((N,b)\) as above with \(D_p=0\) or \(D_p\ge b\) for
both parities, on all centered rational cusps of rank at most
\(N\), conductor dividing \(N!\) and \(|k_i|\le N\).
Indeed such pairs decide the grid test on each represented
cusp. Restore the weight, impose the actual label bounds and
use positive enumeration and compact exclusion as before.

Conversely \(D_p\le1\) gives \(|S_h|\le r+1\) for \(1\le h<r\).
Newton's recurrence gives \(|e_j(z)|\le\binom{r+j}{j}\)
for \(0\le j<r\) by induction, since
\(j\binom{r+j}{j}=(r+1)\sum_{a=0}^{j-1}\binom{r+a}{a}\).
The product has modulus one. Using the largest coefficient
bound for the polynomial and its reciprocal bounds both
\(|z_i|\) and \(|z_i|^{-1}\), hence \(|\Im s_i|\).
The angular bound and the strip control the real parts.
Thus the same covering types and strict energy cutoffs give
a finite census covering \(D_p\le1\). Use validity in weight
\(p\) and labels in \([-N,N]\) to identify all zeros by
comparison. Strict approximation of the remaining values
gives \(b\) as before.

\medskip\noindent\emph{How many powers?}
Even at \(p=0\) no fixed choice of fewer than \(r-1\) positive
powers suffices together with the product on unrestricted
local data of this kind. For \(r\ge2\) fix \(e_r=1\) and vary
the other elementary symmetric functions \(e_j\) over the reals
near the polynomial with all roots one. Differentiating
\(-\log\prod_i(1-z_i T)=\sum_{h\ge1}S_hT^h/h\) there gives
\[
 \frac{\partial S_h}{\partial e_j}
       =(-1)^{j-1}h\binom{r+h-j-1}{r-1},\qquad 1\le j<r .
\]
As polynomials in \(h\) these form a basis of \(h^2\) times
the polynomials of degree at most \(r-2\). Indeed each binomial
vanishes at zero, and evaluation at \(1,\ldots,r-1\) is
triangular with nonzero diagonal. Thus evaluation at any
\(m<r-1\) distinct positive integers has rank \(m\) by
interpolation. The implicit function theorem gives nonconstant
nearby variations preserving all these sums.

The roots stay near one. Set \(x_i=\log z_i/(2\pi\mathrm i)\)
using the small logarithms. Their sum is zero by continuity.
Conjugate roots give pairs \(s,-\bar s\) and positive real
roots give imaginary shifts. These are spherical line data
in the generic unitary range. This proves local minimality
for fixed power sums. We have neither constructed global cusps
from these variations nor found the required positive bounds.

\clearpage
\hypertarget{w45stability}{}
\pdfbookmark[3]{The periodic test over a number field}{km45stability}
\noindent\textbf{The periodic test over a number field.}
Retain the hypotheses of Theorem~\ref{w45:grid-iff} for \(F\).
Use one infinitesimal list per real place and both per complex
place. For the same \(p\) on every list form
\(U_p=\sum_{\rm lists}D_p\). Compute each product as
\((-1)^{pr}\exp(2\pi\mathrm i\sum_i x_i)\). Centering no
longer fixes the product on each list.

The Newton argument gives \(U_p=0\) precisely on the common
grid. At a complex place each shift is the mean of corresponding
entries from the two lists. The local classification supplies
this pairing. Every possible such mean is a real half-integer
on the grid, so the open strip forces zero. The same argument
works on the two entries of each real discrete block.

Thus bounded validity is equivalent to producing, for unbounded
\(N\), rational \(0<b\le1/4\) separating zero from every
positive \(U_p\) for both parities, ranks at most \(N\),
conductor dividing \((N!)\) and \(|k_i|\le N\).
Indeed each integral ideal divides the ideal of its norm.
For \(U_p\le1/4\) each product has modulus between \(1/2\)
and \(3/2\). Double the largest preceding coefficient bound,
including \(3/2\), to cover the reciprocal polynomial as well.
Cauchy's bound gives the same finite energy search. Compare
with the weight-\(p\) list in \([-N,N]\), retaining extra
classes in the search window, and bound the remaining positive
values by strict approximation. Conversely approximate to
error below \(b/4\) and apply the grid theorem as above.

\medskip\noindent\emph{Sharp local stability.}
Put \(E=\sqrt{U_p}\le1\), \(y_i=z_i-1\) on one list.
For \(1\le j<r\), expansion gives
\(\left|\sum_i y_i^j\right|\le(2^j-1)E\). Put
\[
 C_0=1,\quad C_j=\frac1j\sum_{h=1}^j(2^h-1)C_{j-h}
 \ (1\le j<r),\quad C_r=1+\sum_{j=1}^{r-1}C_j .
\]
Newton's recurrence and then \(\prod_i(1+y_i)\) give
\(|e_j(y)|\le C_j E\) for \(1\le j\le r\).
With \(C=\sum_{j=1}^r C_j\) the root equation gives
\(|y_i|^r\le CE\max(1,|y_i|^{r-1})\).
If \(CE<2^{-r}\), this excludes \(|y_i|\ge1\), then gives
\(|y_i|<1/2\). The logarithm series now gives
\[
 \max_i\operatorname{dist}(x_i,\mathbf Z+p/2)
       \le C^{1/r} U_p^{1/(2r)}/\pi .
\]
For \(r\ge2\) take the roots of \((Z-1)^r+tZ\) at a real
place, with small real \(t\ne0\). The product is one.
Only \(S_{r-1}\) among the tested sums changes, by
\(-(r-1)t\). Thus \(D_0=(r-1)^2t^2\), while
\(|z_i-1|^r=|t|\,|z_i|\). The small logarithms give admissible
centered shifts as above, at distance asymptotic to
\(|t|^{1/r}/(2\pi)\) from the grid. This proves sharpness
locally. A global lower bound for positive values remains open.

\clearpage
\subsection{Counting regular classes by compact intersections}
\label{w45:regular-count}

Suppose that every infinitesimal list has distinct entries.
In \S\ref{w45:periods} we paired compact cycles with cochains
from a given cusp. We now pair two compact cycles with one
another, moving one of them by finite Hecke correspondences.
The rank of the resulting matrices counts distinct cusps before
we know any of their eigenvalues.

\begin{theorem}\label{w45:regular-systems}
Use the classical and effective inputs of
Corollary~\ref{w45:window-inversion}, the generic unitary
classification of \S\ref{w45:grid}, the cohomological results
of \S\ref{w45:periods} and the spectral decomposition and residual
classification of Chapter~36. Fix a row level \(J=K_1(\mathfrak n)\)
and a tuple \(x\) of infinitesimal lists in \(G_{t,M}\), with
\[
               x_{\alpha1}>\cdots>x_{\alpha r}
                    \qquad\text{for every }\alpha .
\]
We can count and recover all centered cusps with this tuple
and nonzero \(J\)-invariants. In particular we can compute the
regular contribution to \(d_{t,M}(\mathfrak n,T)\) for every
full product type \(T\). The count is independent of
(C), (W) and (R).
\end{theorem}

\begin{center}
\begin{tikzpicture}[x=1pt,y=1pt,font=\small,>=Stealth]
 \node[text=KMnavy] at (0,96) {Fixed regular tuple and row level};
 \draw[KMteal,line width=.8pt,->] (0,84)--(-103,84)--(-103,70);
 \draw[KMrust,line width=.8pt,dashed,->] (0,84)--(103,84)--(103,70);
 \node[text=KMteal,font=\small\bfseries] at (-103,59) {At least \(m\) classes};
 \node[text=KMrust,font=\small\bfseries] at (103,59) {Fewer than \(m\) classes};
 \node at (-103,43) {A nonzero Hecke minor};
 \node at (103,43) {An empty compact search};
 \draw[KMteal,line width=.8pt] (-103,33)--(-103,21)--(0,21);
 \draw[KMrust,line width=.8pt,dashed] (103,33)--(103,21)--(0,21);
 \draw[KMslate,line width=.65pt,->] (0,21)--(0,10);
 \node[text=KMnavy] at (0,0) {Exact count and recovery of the local data};
\end{tikzpicture}
\end{center}

\begin{proof}
\emph{The coefficient.}
By \S\ref{w45:grid} the shifts of a contributing cusp are zero.
Indeed a line entry or the mean of the two entries of a block is
a real half-integer of absolute value less than \(1/2\).
Enumerate the possible block lists, retaining all real signs
and using the two separate lists at a complex place.
If there are no possibilities the count is zero.

Take \(w=t\) in \S\ref{w45:periods}, so that
\(\Pi_C=c|\det|^s\) with \(s=(t+r-1)/2\).
Take the algebraic coefficient \(W\) whose dual has highest
weights
\[
     \mu_{\alpha i}=x_{\alpha i}+s-\frac{r+1-2i}{2}
                    =x_{\alpha i}+\frac t2+i-1 .
\]
These are integral and dominant by the common parity and strict
ordering. The sums of the \(x_{\alpha i}\) vanish at a real place
and cancel between the two lists at a complex place. Hence
\(W(aI)=a^{-r b_F s}I_W\) on the common positive center, and
\(W\otimes\Pi_C\) is trivial there. In the normalized
frame the differential of the coefficient action is
\(dW+s\,d\log|\det|_\infty\,I_W\). This is the correction
from the common positive scalar, and puts the twist on the
centered cusp with the displayed sign.

For a centered cusp, cohomology with this coefficient, in the
complex of \S\ref{w45:periods} at infinity, is nonzero in some
degree exactly for the tuple \(x\). Indeed for this tuple the
exponents after the twist by \(t/2\) are regular and integral.
The split cuspidal criterion
\cite[Theorem~6.3, its proof and Remark~6.4]{w45:GR}
gives an algebraic coefficient with nonzero cohomology.
We keep \(\mathrm{SO}(r)\) at real places. The other positive
central directions are treated by the contraction and exterior
algebra calculation of \S\ref{w45:periods}.

To see why the coefficient is forced, restore the common
central line, which tensors the complex with an exterior algebra
with zero differential. The resulting relative cohomology is
relative \(\operatorname{Ext}\) from the dual coefficient to
\(\Pi_{C,\infty}\). In the relative Chevalley--Eilenberg
resolution of the dual coefficient, multiplication by a central
element of the enveloping algebra lifts its action on that
coefficient. The scalar lift is homotopic to this lift by relative
projectivity. On applying \(\operatorname{Hom}\), multiplication
also gives the action on the target. Thus nonvanishing forces
the two infinitesimal characters to agree. Adding the half-sum
of positive roots to the dominant highest weight of the dual
gives the displayed formula, in both directions.

\medskip\noindent\textbf{Hecke operators in flat coordinates.}
Use a normal refinement \(J'\) of \(J\) obtained by shrinking at
a good odd place as in \S\ref{w45:periods}. The arithmetic groups
now act freely. Work on the full space
\[
       Y=G(F)\backslash G(\mathbb A_F)/(J'A_\infty K)
\]
with \(G,K,A_\infty,d\) as there. Orient the symmetric space by
left translation of an orientation at the identity. This is
well defined since \(K\) is connected. Use this prescription
on all components. Write \(e_J\) for the average over \(J/J'\).

Give \(J'\) volume one. For a finite adelic element \(u\) put
\(J_u=J'\cap uJ'u^{-1}\). From level \(J_u\) to level \(J'\)
let \(p_1,p_2\) be the coverings given by \(g\mapsto g\) and
\(g\mapsto gu\). On flat \(W\)-forms use
\[
     T_u=W(a_u I)^{-1} (p_1)_! p_2^*,
       \qquad a_u=|\det u|_f^{-1/(r b_F)} ,
\]
where the transfer sums over sheets. Indeed the frame of
\S\ref{w45:periods} at \(gu\) uses
\(\widetilde{(gu)}_\infty=a_u\widetilde g_\infty\).
The factor \(W(a_u I)^{-1}=|\det u|_f^{-s}I_W\)
cancels this change. Use the reciprocal scalar for \(W^\vee\).
Thus in invariant frames \(T_u\) is exactly the sum of right
translations over \(J'uJ'/J'\) on the scalar automorphic
coordinates. In particular the eigenvalues are those of the
centered representation.

Let \(h\) run through words, including the empty word, in the
spherical generators away from the level and the auxiliary place.
At one such place of residue cardinality \(q\), let \(U\) have
normalized Satake transform
\[
              \prod_{i\ne j}(1-q^{-1}X_i/X_j).
\]
All these operators are finite algebraic combinations of coset
sums. In the normalization of Chapter~36, \(e_i(X)\) is given
by the double coset of the diagonal with \(i\) uniformizers
and \(r-i\) ones, multiplied by \(q^{-i(r-i)/2}\).
The inverse of \(e_r(X)\) uses the inverse scalar diagonal.
These generate the symmetric Laurent polynomials by the Satake
isomorphism \cite[Theorem~3]{w36:origSatake1963}.

For compactly supported closed forms \(a,b\) with coefficients
\(W,W^\vee\) put
\[
              I_{a,b}(h)=\sum_{j=0}^d
                  \int_Y (h U e_J a^j)\wedge b^{d-j},
\]
contracting coefficients. We allow sums across all degrees.
Only the compactly supported classes matter by Stokes' theorem.

\medskip\noindent\textbf{Computing the pairings.}
We enumerate ordinary compact cycles with algebraic coefficients
in \(W\) and \(W^\vee\), using algebraic models obtained from
Schur functors and determinant powers. Their Poincar\'e duals
span the two compactly supported cohomologies by the bar
construction of \S\ref{w45:periods} and duality with local
coefficients. Our convention for a cycle \(Z\) is
\(\int_Y \operatorname{PD}(Z)\wedge\eta=\int_Z\eta\)
for closed tests of the cycle dimension with dual coefficients.
Pullback in a finite covering lifts the cycle to all sheets,
and transfer pushes it forward. Thus \(I_{a,b}(h)\) is a
weighted sum of compact intersection numbers. We give the
details that ensure an exact finite calculation for each entry.

Use the unnormalized homogeneous bar complex on each arithmetic
group, keeping tuples with repeated vertices. In the boundary
we delete one slot at a time with its alternating sign, identifying
ordered faces by simultaneous group translation with the
corresponding coefficient transport. Finite supports and the
kernels of these algebraic boundary matrices give the required
enumeration, including finite linear combinations across
components. No homology basis is required.

Use lifts to the positive definite cones with the real component
signs recorded separately. We may normalize the archimedean
determinant norm alone to one for these coordinates on the base.
The coefficient frame still uses the total norm.
The straight simplices before normalization are equivariant
under the component stabilizer since it acts linearly by
congruence and preserves the determinant norm. Representatives
and base points can be taken algebraic. In a correspondence
each lifted simplex is specified by its new finite coset, found
by finite congruence arithmetic. For matching two such simplices
only finitely many rational matrices \(\gamma\) need be tested.
Indeed the finite cosets put the entries in explicit fractional
ideals and fix \(|\det\gamma|_f\). The product formula therefore
fixes the positive scalar used to normalize \(\gamma_\infty\)
on the cones. Bounds for the two positive definite matrices and
their inverses bound every archimedean entry of \(\gamma\)
by the congruence relation. Enumerate in the resulting bounded
ideal lattices and test the finite cosets and component signs.
This works uniformly on small compact neighborhoods of all
the simplices. A match of lifted points has a unique identifying
matrix by freeness.

For transversality subdivide the first chain barycentrically
before normalization. The vertices of a small simplex correspond
to a strictly increasing flag of nonempty faces, taken with
their ordered slots. Assign a variable near each face barycenter
in the open cones, one per orbit of the ordered face tuple,
and translate it equivariantly. Use the induced subdivision
orientations. Different vertices of the same small simplex
have different tuple lengths and thus independent variables,
even if some original vertices agree. All common face maps
still agree with their prescribed translations. Linear motion
of the vertices followed by normalization gives a homotopy
of cycles by the prism formula. Perform this motion before
lifting to the correspondences.

On each open face, evaluation of the moving simplex is a
submersion in the variables. At least one vertex has positive
barycentric coefficient, and determinant normalization is a
submersion onto the slice. The covering maps preserve this
property. For each pair of faces the incidence set in parameters
and points is therefore transverse to the diagonal. Sard's
theorem applied to its projection to the parameters gives
transversality for almost every choice simultaneously for the
finite list of pairs and translates. For complementary dimensions
all pairs involving a proper face now miss, and intersections
in the interiors are isolated. Compactness makes them finite
and these conditions open. The tests are semialgebraic, including
positive determinant roots. Real quantifier elimination and
enumeration of algebraic choices therefore find a successful
perturbation and isolate every intersection.

At each solution take the orientation sign of the two lists
of tangent vectors in chain order and contract the coefficients
after transport to one lift. The chosen homogeneous orientation
is computed by left translation using algebraic square roots of
positive definite matrices and the component reflections of
\S\ref{w45:periods}. This is the local intersection
formula for the above duality convention, obtained by pulling
back the Thom class of the diagonal. It counts preimages with
their simplex signs even for nonembedded chains. In dimension
zero we just pair the oriented points. The transports by
\(W(\gamma)\) or its dual, the factors in \(T_u\), the coset
weights and the oriented signs are all algebraic. This computes
the pairings without integrating any unknown cusp form.

\medskip\noindent\textbf{The spectral support.}
Give the invariant frames fixed \(K\)-invariant Hermitian metrics
and the opposite bundle the dual metric. Integrate with the
invariant Riemannian volume. In each degree put
\[
       E=\overline{d\,\Omega_c^{j-1}(Y,W)}^{\,L^2},
           \qquad P=1-\operatorname{proj}_{E}
\]
and use the corresponding operation on the dual bundle.
For closed compactly supported \(a\), the form \(Pa\) is weakly
closed, since exact forms are closed in the distributional
sense, and weakly coclosed by orthogonality. Integration against
any weakly closed square-integrable dual form kills \(E\)
by Stokes and continuity. We may therefore replace both entries
by their projections in the pairing. Indeed in invariant frames
the adjoint of \(T_u\) is \(T_{u^{-1}}\), and both preserve
the exact closure. Thus \(P\) commutes with the Hecke operators,
including \(e_J\). We require neither closed range for the
differential nor an algorithm for \(P\).

On closed compactly supported forms this projection factors
through compactly supported cohomology, finite dimensional by
the Borel--Serre compactification \cite{w45:BS} and duality.
Its image is stable under the good spherical operators and
their adjoints, hence is a sum of simultaneous eigenspaces.
In invariant frames we may examine each scalar coordinate in
the automorphic \(L^2\)-space, since the Hecke action is just
finite translation there.

No such eigenvector has a continuous component. In the
Langlands decomposition \cite{w36:MW}, proper Levi data give
countably many families with Lebesgue measure in the imaginary
determinant twists modulo the common direction. At our chosen
good place a spherical vector requires spherical inducing
blocks, by compact averaging in the induced model.
Each nonempty block of Satake roots is multiplied by
\(q^{-i y_j}\) for its real twist parameter \(y_j\).
Fixing the combined multiset leaves only finitely many phase
choices for each block. On the positive-dimensional real
parameter space the resulting set is at most countable and
has measure zero. This uses all the spherical generators at
that one place.

By the residual classification \cite{w36:Speh}, applying \(U\)
kills the remaining noncuspidal contribution. Indeed a Speh
string of length greater than one contains adjacent roots in
ratio \(q\), as in Chapter~36. Conversely \(U\) acts by a
nonzero scalar on every spherical cuspidal factor. In the
generic standard module of \S\ref{w45:finite-trace}, conductor
zero forces every inducing block to be an unramified line.
If two roots had ratio \(q\), place those lines together in
the Grothendieck ring \cite[Proposition~3.5]{w45:BR}.
Up to a common twist and ordering the rank-two induction is
unnormalized induction of the trivial character, with the
constants a proper nonzero submodule. Exactness and nonvanishing
of parabolic induction would contradict irreducibility of the
generic standard module \cite[\S2.2.4]{w45:Hloc}.
No temperedness bound at finite places is used.

\medskip\noindent\textbf{Detecting every contributing cusp.}
At level \(J'\) take the finite cusp complexes \(C,D\) of
\S\ref{w45:periods}. Projection of \(Pa\) to a cusp in invariant
frames gives a harmonic cochain in \(C\). Indeed the frame
involves only finitely many \(K\)-types, so the projected
cochain belongs to the finite complex by admissibility.
The differential and its formal adjoint in these frames are matrices
of right infinitesimal operators and constant terms. They
preserve the cusp cochains, and the formal adjoint there is
the finite Hilbert adjoint by rapid decrease. We can test the
two weak equations against these cochains. Indeed on the complete
quotient take cutoffs exhausting the space with bounded gradient,
for instance truncated distance cutoffs, approximated on compact
sets by smoothing. The cochains and their derivatives are
square-integrable, so the cutoff tests converge in both graph
norms. The two resulting equations are exactly orthogonality
to the finite boundaries and vanishing of the finite differential.
The same argument applies to \(D\).

These projections of compact classes span the harmonic space
in each contributing cusp. To see this, finite-dimensional
orthogonal decomposition identifies harmonic cochains with
cohomology. The pairing between \(C\) and \(D\) is perfect on
cohomology, and both cohomologies inject into ordinary cohomology
by \S\ref{w45:periods}. A nonzero harmonic class in \(D\)
therefore pairs nontrivially with a compactly supported closed
form \(a\) by Poincar\'e duality. This pairing is unchanged on
replacing \(a\) by \(Pa\). Only its projection to the given
cusp pairs with \(D\), by Petersson orthogonality in the scalar
coordinates. Thus the projected classes have zero annihilator
and span. Interchanging the two bundles proves the dual assertion.
Averaging \(e_J\) is transpose to the dual averaging and retains
precisely the \(J\)-invariants. The pairing stays perfect there.

\medskip\noindent\textbf{Counting and extraction.}
Let \(S_x\) be the finite set of centered cusps in the statement.
Finiteness follows also by taking covering types for the finite
block lists and a strict energy ceiling as in
Corollary~\ref{w45:window-inversion}. We have proved
\[
          I_{a,b}(h)=\sum_{c\in S_x} A_c(a,b)\chi_c(h),
\]
where \(\chi_c\) is the good Hecke character. Each \(A_c\)
is a nonzero bilinear form on the two sums of compactly
supported cohomologies, since \(U\) is nonzero on that cusp.
We can use one pair of cycle combinations for all of them.
Choose a detecting pair \(a_c,b_c\) for each \(c\), possible by
the spanning assertion. First hold the \(b_c\) fixed. On adjoining
a new condition to the first \(k-1\), replace the current \(a\)
by \(a+n a_c\). Each of the \(k\) evaluations excludes at most
one integer \(n\), since it is affine and is nonzero either at
zero or in its linear term. Some \(0\le n\le k\) works. With
this common first argument repeat the procedure in the second.
This proves existence within the enumeration. We never test
individual spectral coefficients for equality to zero.

Put \(N=|S_x|\). By strong multiplicity one each pair of distinct
characters differs on a generator at some good place. The evaluations
of words of length less than \(N\) span all functions on \(S_x\).
Indeed if a linear combination of the characters has a nonzero
coefficient at \(c\), choose a competitor \(c'\) and a generator
\(u\) distinguishing them. Replace the combination \(f\) by
\[
                h\longmapsto f(uh)-\chi_{c'}(u)f(h).
\]
This removes \(c'\) and retains \(c\). After at most \(N-1\)
steps evaluation at the empty word gives a nonzero result.
Thus no nonzero functional annihilates all the short evaluations.
For our common pair the same argument shows that a linear
combination of rows vanishes on the short columns exactly when
the corresponding combination of evaluations vanishes at every
\(c\), since every \(A_c(a,b)\) is nonzero. Consequently, for \(m>0\) we have \(|S_x|\ge m\)
if and only if some enumerated pair and two lists of words satisfy
\[
       \det\bigl(I_{a,b}(h_i k_j)\bigr)_{1\le i,j\le m}\ne0 .
\]
Indeed each matrix factors through the diagonal of coefficients.
One distinguishing generator per ordered pair is enough for the
spanning argument, so the existence proof uses a finite alphabet.
With the pair just obtained, word evaluations of full rank
on each side give a matrix of rank \(|S_x|\).
For smaller minors we allow independent row and column lists.
An upper bound for \(N\) suffices for both length cutoffs.
The set of good primes can still be infinite. We enumerate the
words and cycle combinations together, without a bound on the
primes. This proves the lower test by exact search.

For the upper test take the finite union of the compact searches
of Theorem~\ref{w45:uppertheorem} over the covering types.
Impose \(J\)-invariance at a contained principal level and the
prescribed central eigenvalues by the weak tests of
\S\ref{w45:grid}. Each vector lies in a single copy. Requiring
translated orthogonality as in \S\ref{w45:inputs} for all pairs
in an \(m\)-tuple gives a compact search whose emptiness certifies
\(|S_x|<m\). Thus we compute \(N\), including zero.
For \(N>0\) the corresponding \(N\)-tuples have a unique unordered
image in good polynomial systems. Compact singleton extraction
in \S\ref{w45:inputs} computes it. Finitely many coordinates
separate these distinct systems, so disjoint rational boxes
isolate the individual names. Each has the covering window as
a source. Corollary~\ref{w45:window-inversion} now recovers the
local data and full multiplicities at \(J,T\). Add the resulting
dimensions once per cusp and sum over regular tuples.
\end{proof}

\medskip\noindent\textbf{Two systems.}
The smallest example explains why we vary the word as well
as the cycles. Suppose two systems take distinct values
\(x,y\) on a generator \(u\). Write \(A,B\) for their
coefficients for a fixed pair of cycles, and
\(s_j=I_{a,b}(u^j)=Ax^j+By^j\). Using the empty word
and \(u\) on both sides gives
\[
   \det\begin{pmatrix}s_0&s_1\\s_1&s_2\end{pmatrix}
       =(A+B)(Ax^2+By^2)-(Ax+By)^2=AB(x-y)^2 .
\]
If \(A=-B\ne0\), the empty word alone gives zero,
but the determinant detects both systems. If \(B=0\),
no choice of words for this pair will detect the second
system. This is why the argument also constructs a common
detecting pair.

\medskip\noindent\textbf{Reading the two systems separately.}
Suppose now that we are given moments on three commuting
letters \(u,w,z\). We use \(1,u\) for the rows and \(1,w\)
for the columns. Write \(H\) for the matrix of moments of
the row times the column, and \(H_u,H_z\) for the matrices
obtained by inserting the indicated letter. Consider the data
\[
 H=\begin{pmatrix}2&6\\4&8\end{pmatrix},\qquad
 H_u=\begin{pmatrix}4&8\\4&12\end{pmatrix},\qquad
 H_z=\begin{pmatrix}34&74\\40&108\end{pmatrix}.
\]
The determinant of \(H\) is \(-8\). Inverting on the left gives
\[
 B=H^{-1}H_u=\begin{pmatrix}-1&1\\1&1\end{pmatrix},
 \qquad H^{-1}H_z=3I+7B .
\]
The first letter now separates the two systems. We have
\(B^2=2I\), and for \(\theta=\pm\sqrt2\) the vector
\(y_\theta=(\theta-1,1)^{\mathsf t}\) satisfies
\(By_\theta=\theta y_\theta\). The second coordinate of
\(H^{-1}H_z y_\theta\) gives the value of \(z\) on that same
system. The pairing between the two answers is essential.

\begin{center}
\begin{tikzpicture}[x=1pt,y=1pt,font=\small,>=Stealth]
 \node[text=KMnavy] at (0,100) {One measured matrix \(H\) and two insertions};
 \node at (0,82) {\(B=H^{-1}H_u\)};
 \draw[KMteal,line width=.8pt,->] (0,70)--(-96,70)--(-96,56);
 \draw[KMrust,line width=.8pt,dashed,->] (0,70)--(96,70)--(96,56);
 \node[text=KMteal] at (-96,44) {\(u=\sqrt 2\)};
 \node[text=KMrust] at (96,44) {\(u=-\sqrt 2\)};
 \draw[KMteal,line width=.8pt,->] (-96,32)--(-96,16);
 \draw[KMrust,line width=.8pt,dashed,->] (96,32)--(96,16);
 \node at (0,24) {\(3I+7B\)};
 \node at (-96,3) {\(z=3+7\sqrt2\)};
 \node at (96,3) {\(z=3-7\sqrt2\)};
\end{tikzpicture}
\end{center}

\KMevidence{Exact calculation}
We can check the data directly. For each of the two values
of \(\theta\), take the character with values
\((\theta,1+\theta,3+7\theta)\) on \((u,w,z)\) and give it
coefficient \(1+\theta\). Summing gives all twelve entries.
This example illustrates the linear algebra. To apply it to
a cusp we must still identify the field of the input moments
and the normalization of the operators.

\clearpage
\hypertarget{w45exact}{}
\pdfbookmark[3]{Coefficient fields and finite representations}{km45exact}
\noindent\textbf{Coefficient fields and finite representations.}
Under the hypotheses of Theorem~\ref{w45:regular-systems},
let \(F_0\) be the normal closure of \(F\) in
\(\mathbf C\). The field \(E_x\) is the fixed field in \(F_0\)
of the subgroup preserving the infinitesimal lists indexed
by embeddings. For \(c\in S_x\) write
\[
  \Sigma_c=c|\det|^{t/2},\qquad
  \Pi_C=c|\det|^s,\qquad s=(t+r-1)/2 .
\]
Write \(P_v(X,\Sigma_c)\) for the inverse of the standard
local \(L\)-factor in the variable \(X\), and \(E(c)\) for
the field generated over \(\mathbf Q\) by its coefficients
at \(v\nmid\mathfrak n\).

We can compute \(E(c)\), all the finite Euler polynomials of
\(\Sigma_c\) in that field and a model of \(\Pi_{C,f}\) over
the same field. It is the smallest field of definition of
this finite part. For \(N=|S_x|>0\) we have
\[
       E_x\subseteq E(c),\qquad [E(c):E_x]\le N .
\]
A single extension of \(E_x\) of degree at most \(N!\) suffices
for all \(c\in S_x\). We use neither (W) nor (R).

\medskip\noindent\textbf{Removing the square roots.}
We work with the flat correspondences \((p_1)_!p_2^*\) before
multiplying by \(W(a_u I)^{-1}\). For a finite adelic element \(u\) put
\[
 D(u)=\frac{1}{[J:J']}
       \sum_{d\in J'\backslash JuJ/J'}(p_{1,d})_!p_{2,d}^*,
\]
where the maps are those for the representative \(d\) at
level \(J'\). The sum is independent of the representatives.
Every \(d\) has the same determinant norm as \(u\). In invariant
frames on \(J\)-fixed vectors we obtain \(W(a_u I)\) times
the sum of translations over \(JuJ/J\), since each right
\(J\)-coset contains \([J:J']\) right \(J'\)-cosets.
This also explains the index at the auxiliary place.

For \(v\nmid\mathfrak n\) write \(D_{v,i}\) for this operator
with \(i\) uniformizers on the diagonal at \(v\) and ones elsewhere.
Write \(\delta_c(D_{v,i})\) for its eigenvalue on the
\(J\)-fixed space of \(c_f\), and \(X_{c,v}\) for the centered
Satake roots. With \(q=q_v\)
we have
\[
 \begin{aligned}
 e_i(X_{c,v})
    &=q^{is-i(r-i)/2}\delta_c(D_{v,i}),\\
 e_i(q^{-t/2}X_{c,v})
    &=q^{i(i-1)/2}\delta_c(D_{v,i}).
 \end{aligned}
\]
In particular the second normalization uses only integral
powers of \(q\). The inverse scalar diagonal gives
\(D_{v,r}^{-1}\) on the \(J\)-fixed space. Since the polynomial
defining \(U\) in the roots and their inverses is unchanged
by common scaling, it is a rational combination of words in
these operators on that space. In the pairing we apply
\(e_J\) first.

Write \(\Gamma_x\) for the stabilizer of the tuple in
\(\operatorname{Gal}(F_0/\mathbf Q)\) and \(E_x=F_0^{\Gamma_x}\).
We can work over \(E_x\) on the bar chains. Indeed choose the
same rational Schur and determinant models for equal highest
weights. On the tensor product over the embeddings,
\(\Gamma_x\) acts semilinearly by permuting the factors and
commutes with the action of \(G(F)\). For each orbit of tensor
basis elements take a representative \(e\) with stabilizer
\(H_e\). The vectors
\[
       \sum_{\tau\in\Gamma_x/H_e}\tau(b)\,\tau(e),
       \qquad b\text{ in an }E_x\text{-basis of }F_0^{H_e},
\]
are invariant and form a basis of the span of this orbit after
extension to \(F_0\). Indeed their matrix is the matrix of
the distinct embeddings of a separable extension on a basis.
Thus the coefficient matrices on \(G(F)\) and their duals are
computable over \(E_x\). We take both cycles over this field.
Indeed the bar
boundary equations are over this field and their solutions
span after extension of scalars. The common detecting pair
requires only sums and integer multiples of such cycles.
With these choices all the intersections for words in the
\(D_{v,i}\) and the inverse scalar diagonals belong to \(E_x\).
The perturbations contribute only orientation signs and the
coefficient transports use matrices in \(G(F)\).

Use words away from the level and the auxiliary place
for the minor search and retain an
invertible matrix \(H=(I_{a,b}(h_i k_j))\) of size \(N\).
Rescaling each generator preserves separation. For any word
\(D\) in the good operators and their inverse scalar diagonals,
now allowing the auxiliary place when it is good, define
\[
 H_D=(I_{a,b}(h_i D k_j)),\qquad B_D=H^{-1}H_D .
\]
Writing \(R=(\delta_c(k_j))_{c,j}\), the spectral factorization
gives
\[
                   B_D=R^{-1}\operatorname{diag}
                          (\delta_c(D))_{c\in S_x}R .
\]
The rows of \(R\) are distinct. We can take a combination
\(B=\sum_j b_j B_{k_j}\) with distinct eigenvalues and
\[
       b_j\in\mathbf Z_{\ge0},\qquad \sum_j b_j\le\binom N2 .
\]
Indeed mark each pair of rows at its last differing column,
the last nonzero coordinate of their difference. In increasing
column order, if \(m\) pairs are marked here, at most \(m\)
values of the next coefficient give equality for any such
pair. Choose a coefficient in \(\{0,\ldots,m\}\) avoiding them.
Later columns preserve the inequalities. The same proof works
for any finite list of nonzero linear forms. In the algorithm
we need only the matrices. Test this finite set of combinations
for nonzero discriminant. The identity table requires distinct
nonnegative integers and shows sharpness for general tables.

Match the eigenvalues \(\theta_c\) of \(B\) to the computed systems by strict
separation on the finitely many words used. Once matched, work
over \(E_x(\theta_c)\). Solve \((B-\theta_c I)y=0\) for a
nonzero \(y\) and fix \(j\) with \(y_j\ne0\). Every \(B_D\)
preserves this line, and
\[
                \delta_c(D)=\frac{(B_Dy)_j}{y_j}.
\]
Thus \(E(c)\subseteq E_x(\theta_c)\). Conversely \(\theta_c\)
is an integer combination of word values recovered from the
good coefficients by the rational normalization above, so
\(\theta_c\in E(c)\).

\medskip\noindent\textbf{The field over \(\mathbf Q\).}
We can also compute the field generated by the good coefficients
alone. For the classical conjugation theorem of Clozel and the
transport of coefficients see \cite[Lemma~7.1 and
Theorem~7.17]{w45:GR}. We give the calculation with our
flat operators. Let \(\sigma\) be an automorphism of \(\mathbf C\).
Permute the lists by sending the one at the embedding \(\alpha\)
to \(\sigma\alpha\). For this purpose we index the two lists at
a complex place by its two embeddings. Denote the new tuple by
\(x^\sigma\) and its coefficient by \(W^\sigma\).
The highest weights are still dominant integral, and the
total sum of the entries is unchanged. Thus the action on
the common positive center is unchanged, even before we know
whether the new tuple occurs.

The bar complexes with coefficients in \(W\) and \(W^\vee\)
pass to those for \(W^\sigma\) and its dual by applying
\(\sigma\) to the coefficients. Indeed the action of each
\(\gamma\in G(F)\) is transported by permuting the embedding
factors. We leave the geometric chains fixed. The intersection
signs do not change, and all coset weights, including those
in the expression of \(U\) in the flat operators, are rational.
Thus applying \(\sigma\) to each moment gives the corresponding
moment for the new coefficient and the transported cycles.

For the new coefficient the spectral support argument still
applies. The total center condition suffices to define the
frames. Nonzero cuspidal cohomology forces the tuple
\(x^\sigma\) by the infinitesimal character calculation.
If no such cusp exists all the moments must vanish.
For the original detecting pair the coefficients \(A_c(a,b)\)
are algebraic, by solving the moment equations at the words
\(k_j\) with invertible evaluation matrix \(R\). Hence the
transported moments have an expansion with the distinct
characters \(\sigma\delta_c\) and nonzero coefficients.
Linear independence of distinct characters on words, proved
above, puts each of these characters among the systems for
\(x^\sigma\). Applying the inverse automorphism gives equality
of the two lists after transport.

It follows that every automorphism fixing \(E(c)\) fixes
\(x\) by strong multiplicity one. Hence it fixes \(E_x\)
pointwise. Every automorphism of the algebraic closure of
\(\mathbf Q\) extends to \(\mathbf C\), so Galois theory gives
\(E_x\subseteq E(c)\). Thus \(E(c)=E_x(\theta_c)\), and
the splitting field of the degree \(N\) characteristic polynomial
of \(B\) over \(E_x\) gives the common field and both degree
bounds. The stabilizer calculation and polynomial factorization
are over explicit number fields.

\medskip\noindent\textbf{The finite representation at its conductor.}
Let \(J_c\) be the row level at the conductor of \(c\), known
by Corollary~\ref{w45:window-inversion}. We have
\(J'\subseteq J\subseteq J_c\), and \(c_f^{J_c}\) is a line
by the newform theorem \cite[\S2]{w45:Miyauchi}. Write \(D_c(u)\)
for the flat operator defined as \(D(u)\) with \(J_c\) in place
of \(J\), retaining the same refined level \(J'\).
The coset count uses only inclusion, so \(D_c(1)=e_{J_c}\)
and \(D_c(u)=e_{J_c}D_c(u)e_{J_c}\).

Keep the invertible matrix \(H\). For any second pair of cycles
\(a',b'\) over \(E_x\) insert \(D_c(u)\) in the matrix
\[
            H'_{u}=(I_{a',b'}(h_iD_c(u)k_j))_{i,j}.
\]
The outer words still act by scalars on each contributing
system \(d\). Since \(D_c(u)\) preserves each cuspidal summand,
we have
\[
   H=P\operatorname{diag}(A_d)R,\qquad
   H'_u=P\operatorname{diag}(A'_d(u))R,\qquad
   P_{id}=\delta_d(h_i).
\]
Here \(D_c(u)\) need not act by scalars on other fixed spaces.
Applying the same coordinate formula to \(H^{-1}H'_u\)
computes \(\beta_c(u)=A'_c(u)/A_c\) in \(E_x(\theta_c)\).
Choose the second pair by searching for \(\beta_c(1)\ne0\).
Such a pair exists by the same spanning argument, since the
averaging projection onto the new line is nonzero and the dual
pairing stays perfect there. Thus the eigenvalue of \(D_c(u)\)
on the new line is
\[
                   \delta_c(D_c(u))=\beta_c(u)/\beta_c(1)
                                      \in E(c).
\]

Let \(v\) span the new line, and define \(\lambda\) by
\(e_{J_c}w=\lambda(w)v\). For \(u\in G(\mathbb A_{F,f})\) we obtain
\[
    m(u)=\lambda(\Pi_{C,f}(u)v)
        =\frac{\delta_c(D_c(u))}
                 {[J_c:J_c\cap u J_c u^{-1}]} .
\]
In fact the flat operator is the ordinary double coset sum
for \(\Pi_{C,f}\), and the index is its number of right cosets.
The map \(w\mapsto(u\mapsto\lambda(\Pi_{C,f}(u)w))\) intertwines
the action with right translation and is injective by irreducibility,
since \(m(1)=1\). Thus the \(E(c)\)-span of the translates
of \(m\) is the required model. These translates span over
\(\mathbf C\) by cyclicity, and finite independent lists remain
independent after extension of scalars by evaluation minors.

For a compact open level given by congruence data, average the translates
over it by finite coset sums, using the conjugate of
\(J_c\) fixing each translate. Their span is the fixed space.
We know its dimension by the compact multiplicity calculation
of Corollary~\ref{w45:window-inversion}. Thus we can select
a basis by searching for a nonzero evaluation minor of this
size, with the zero space treated separately. Finite adelic
points from a dense set suffice by local constancy. The same
evaluations give matrices for translations into the corresponding
conjugate level and for Hecke operators. Conversely every
field of definition of \(\Pi_{C,f}\) in \(\mathbf C\) contains
\(E(c)\). Averaging a smooth vector over \(J_c\) uses rational
coefficients, so the new line and its double coset eigenvalues
are defined over that field. The good normalization formula
recovers the generators of \(E(c)\).

In particular we compute the standard Euler polynomial
of \(\Sigma_c\) in \(E(c)[X]\) at every finite place. At a place
of conductor zero use the good formula with level \(J_c\).
At positive conductor put the \(i\) uniformizers in the first
\(i\) positions in the definition of \(D_{c,v,i}\) at level \(J_c\)
and write \(D_{c,v,0}=D_c(1)\). Then
\[
 P_v(X,\Sigma_c)=L_v(X,\Sigma_c)^{-1}
   =\sum_{i=0}^{r-1}(-1)^i q_v^{i(i-1)/2}
                       \delta_c(D_{c,v,i})X^i ,
\]
where \(L_v(X,\Sigma_c)\) is the standard local factor in the variable \(X=q_v^{-s'}\).
Indeed in the notation of \cite[\S3 and proof of
Theorem~4.1]{w45:Miyauchi} the ordinary eigenvalue
\(\lambda_i\) on the centered new line satisfies
\(\delta_c(D_{c,v,i})=q_v^{-is}\lambda_i\).
The coefficient of \(X^i\) for \(c\) is
\((-1)^i q_v^{i(i-1)/2-i(r-1)/2}\lambda_i\).
Twisting multiplies it by \(q_v^{-it/2}\), as required.
In rank one the ramified polynomial is \(1\).

\medskip\noindent\textbf{Comparing the normalizations.}
At a good place put \(\delta_i=\delta_c(D_{v,i})\).
The first column below specifies the representation. The
second gives the eigenvalue of the ordinary double coset sum
on its spherical line. The third is the coefficient of
\((-X)^i\) in the inverse local factor.

\begin{center}
\renewcommand{\arraystretch}{1.45}
\begin{tabular}{@{}lll@{}}
\hline
\textcolor{KMnavy}{Representation}&
\textcolor{KMnavy}{Coset sum}&
\textcolor{KMnavy}{Euler coefficient}\\
\hline
\(c\)&\(q^{is}\delta_i\)&\(q^{i(t+i-1)/2}\delta_i\)\\
\(\Sigma_c=c|\det|^{t/2}\)&\(q^{i(r-1)/2}\delta_i\)&
 \(q^{i(i-1)/2}\delta_i\)\\
\(\Pi_C=c|\det|^s\)&\(\delta_i\)&\(q^{-i(r-i)/2}\delta_i\)\\
\hline
\end{tabular}
\end{center}

For example, when \(r=2\) and \(t=1\), the polynomial of
\(\Sigma_c\) at this place is \(1-\delta_1 X+q\delta_2 X^2\).
The centered coefficient of \(-X\) is \(q^{1/2}\delta_1\).
The proof puts the finite representation in the last row
and the Euler coefficients in the middle row over the same
field. Moving the field assertion to another column would
require accounting for the displayed powers of \(q\).

\clearpage
\hypertarget{w45closure}{}
\pdfbookmark[3]{Which systems do the regular classes generate?}{km45closure}
\noindent\textbf{Which systems do the regular classes generate?}
A tensor product may have repeated labels even when each factor
is regular. We now give a finite test that takes account of this
possibility. We return to arithmetic systems, with the hypotheses
of Theorems~\ref{w45:code} and~\ref{w45:regular-systems} in all
auxiliary ranks and fields. We use the field and tensor
compatibilities of \S\ref{w45:factors}, Hodge--Tate comparison
for de Rham representations, the algebraic group constructions
of \S\S\ref{w45:step1}--\ref{w45:step2} and the unrestricted
compact exclusion of \S\ref{w45:factors}.

Start with regular geometric simples over all number fields,
geometric lines and finite-image representations. We may also
include the simples of local width at most one, in which case
we assume the additional inputs of \S\ref{w45:step4}.
Allow finite sums, tensor products, duals, simple summands,
transport by field isomorphisms, finite restriction, ordinary
and tensor induction and passage to any existing semisimple
geometric tensor root. Denote the resulting class by
\(\mathcal C\). We can decide membership on genuine inputs.
On the bounded trace alphabet we can decide the conjunction
of validity and membership.

\medskip\noindent\textbf{The test.}
Given \(V\), pass to a normal field \(N\) over \(\mathbf Q\)
containing its field of definition and \(\sqrt{-1}\), with
connected algebraic monodromy \(H\) for the restriction.
Use \S\ref{w45:step2}. Further finite restriction preserves
this group, since a connected algebraic group is not a finite
union of proper closed cosets. Write
\(H^{\rm ad}=\prod_j H_j\) over the algebraic closure of the
coefficient field, with simple factors \(H_j\).

For each \(j\) try the fundamental modules \(U\) of the simply
connected cover of \(H_j\). Write \(d=\dim U\). Since \(U\)
has determinant one, every central scalar has \(d\)th power
one. Thus \(U^{\otimes d}\) descends to \(H_j\). Compose with
the projection to obtain \(T_U\) on \(G_N\).
At each embedding \(\tau\) write \(a_\tau,b_\tau\) for its
extreme labels and compute the polynomial \(D_\tau\) with
nonnegative integer coefficients satisfying
\[
          D_\tau(X)^d=\sum_{h\ {\rm on}\ T_U,\tau} X^{h-a_\tau}.
\]
We count repetitions. Existence is proved below. The degree
and coefficient sum \((b_\tau-a_\tau)/d\) and \(d\) give a
finite search, and evaluation on the positive real axis gives
uniqueness.

Require one successful trial per simple factor. A trial succeeds
if all its polynomials have coefficients in \(\{0,1\}\), or,
when we include the second source, if all have degree at most
one. We make the choice for a whole factor. We cannot change
the module or the source condition from embedding to embedding.

For effectiveness we use the algebraic model with its given
change of basis. We can split the derived Lie algebra by testing
bracket isomorphisms with sums of simple algebras of the required
dimension. Use the adjoint action on each ideal for the projection.
Compute the fundamental modules by highest weights. We can find
the descended matrices by enumerating polynomials in the adjoint
entries and inverse determinant, testing the group law and
differential by elimination. The differential determines the
representation on the connected group.

The system \(T_U\) occurs in a finite sum of tensor words in
\(V|_{G_N}\) and its dual. Indeed the matrix coefficients of
the faithful representation and the inverse determinant generate
the coordinate ring. A simple representation occurs in its
coefficient space under translation, and complete reducibility
gives the assertion, allowing repeated words. Find such an
inclusion by enumeration and elimination. This supplies label
and conductor bounds as in \S\ref{w45:step2}. The matrix formula
supplies genuine traces, so \S\ref{w45:matrices} reads the
labels. Each simple summand has weight zero by (W), since
its determinant on the semisimple quotient is trivial.

\medskip\noindent\textbf{From a successful trial to a source.}
At a fixed embedding use one coefficient embedding for the
entire representation, passing to a finite local extension
splitting the coefficient algebra and taking that factor.
The Hodge--Tate grading defines a cocharacter of
\(H_{\mathbf C_\ell}\). Indeed the grading respects tensor
operations and subobjects. It fixes every invariant tensor
since a map from the trivial line preserves degrees. Apply this
to the defining tensor of \S\ref{w45:step1}. The argument on
joint representations gives compatible projections.

Project to \(H_j\), conjugate into a maximal torus and lift
rationally along the isogeny of tori. If \(\alpha_i\) are
the exponents on \(U\), their differences are integers since
weights in one simple module differ by roots. The ordered sums
of \(d\) exponents give the labels of \(T_U\). Thus
\[
 D_\tau(X)=\sum_i X^{\alpha_i-\min_k\alpha_k},\qquad
 b_\tau-a_\tau=d(\max_i\alpha_i-\min_i\alpha_i)\in d\mathbf Z .
\]
Only the endpoints need agree modulo \(d\). For instance
the pair \(-1/2,1/2\) gives the four sums \(-1,0,0,1\).

Let \(M\) be the maximal CM subfield of \(N\). By (R) the
lists depend only on restriction to \(M\), and conjugate
lists are negatives. For one embedding in each pair take
\(k_\tau=-b_\tau\) and \(k_{\bar\tau}=b_\tau\).
The CM line construction of \S\ref{w45:validity} and restriction
give a line \(\lambda\) of weight zero with these labels.
The largest labels of \(T_U\otimes\lambda\) at the two embeddings
are \(0\) and \(b_\tau-a_\tau\). Both are divisible by \(d\).

The twisted matrices lie in the indicated tensor power image,
since each element lifts through the simply connected cover
and each scalar has a \(d\)th root. Apply the small root of
\S\ref{w45:factors} to this placement. After finite extension
we obtain a genuine geometric \(W\) of dimension \(d\).
Its projective action agrees with that of \(U\), so it is
simple by density. Its normalized label polynomials are the
\(D_\tau\), by uniqueness. Thus \(W\) is a source. The
differential embeds the adjoint ideal into
\(\operatorname{End}W\), since its kernel is a proper ideal
of a simple Lie algebra.

Pass to a common extension for the witnesses. For any simple
summand \(P\) of the restricted \(V\) put \(r=\dim P\).
The center acts on \(P\) by scalars, so \(\operatorname{End}P\)
factors through \(H^{\rm ad}\). The sum of the adjoint ideals
is faithful there. The coefficient argument above therefore
generates \(\operatorname{End}P\) from our witnesses. Moreover
\[
      P^{\otimes r}\otimes(\det P)^{-1}
                   \ \subseteq\ (\operatorname{End}P)^{\otimes r}
\]
by alternating the dual factors. Restore the determinant line
and take a tensor root. Induction and Frobenius reciprocity
recover every original simple. This includes the toric case,
where the trivial word suffices.

\medskip\noindent\textbf{Why the list of trials is finite.}
In any finite construction take a common normal field including
the conjugates needed for induction, with connected joint
monodromy. The group is reductive by semisimplicity. Each
output simple Lie ideal comes from a single joint simple ideal,
isomorphically on Lie algebras. This ideal must act on a source.
Indeed all the stated operations preserve triviality on an
ideal after the common restriction, including tensor roots
by injectivity of the tensor power differential.
On a simple summand of the source seeing this ideal, fix one
weight on every other factor. The resulting labels contain a
translate of the weights of a nontrivial \(V_\eta\) on our
factor, including multiplicities.

Choose a fundamental weight \(\omega\) occurring in the dominant
weight \(\eta\). The Cartan product with a highest vector of
weight \(\eta-\omega\) embeds \(V_\omega\) into \(V_\eta\)
with a shift of torus weights. Indeed realize the modules as
functions by evaluating against translates of highest dual
functionals. Their product uses the tensor of the two highest
functionals, which generates the highest summand. Multiplication
by a nonzero function is injective since the coordinate ring
is a domain. Conjugating each cocharacter into the torus gives
the required inclusion for the same \(\omega\) at every
embedding. Hence the fundamental trial inherits regularity
or the width bound.

\medskip\noindent\textbf{Deciding a proposed string.}
Run three searches in parallel. The first rejects by unrestricted
compact exclusion. The second applies the genuine-input decoder
and our test to the string and may only reject, on a negative
result. The third accepts only by matching a genuine output.

For the third search enumerate the fields, sources, tensor words,
constituent sums, determinant lines and ranks in the sufficiency
proof, using the regular count and, when allowed, \S\ref{w45:step4}.
For each genuine power candidate of rank \(r^r\) apply the global
root calculation of \S\ref{w45:factors} with support over the
original permitted places. We may discard powers ramified elsewhere,
since restriction of a required system adds no such ramification.
Induce, split and take sums with repetitions. For induction use
coset matrices and the union of the label lists. Over a normal
closure the product of the inertia bounds for the conjugates
bounds the inertia image of the Weil--Deligne representation.
Multiply by the extension degree and use the different bound
of \S\ref{w45:factors}. Check the prescribed bounds, membership
and code on these genuine systems.

The three searches respectively terminate on invalid strings,
genuine excluded systems and genuine members. Finite separation
prevents a false match. Exhausting the finite alphabet therefore
gives the bounded list.

For a single factor of type \(A_1\) the unique fundamental
module gives \(D_\tau=1+X^{m_\tau}\), with \(m_\tau\) the gap
of \S\ref{w45:angular}. The regular source requires every
\(m_\tau>0\). The second source allows every \(m_\tau\le1\).
An orbit with a zero and a gap at least two escapes both
constructions. This restricts generation from these sources
alone. Other sources, including the Hilbert modular forms of
\S\ref{w45:hilbert}, give separate tests.

\clearpage
\hypertarget{w45polarized}{}
\pdfbookmark[3]{Real stabilizers and polarized sources}{km45polarized}
\noindent\textbf{Real stabilizers and polarized sources.}
For type \(A_1\) we can go further. We retain the hypotheses
of the preceding test and add the compact group and field
compatibilities of \S\ref{w45:factors}, extension to the
stabilizer in \cite{w45:ATCX}, the simultaneous real-sign
formula and the Hilbert inputs of \S\ref{w45:hilbert}.
There are two questions. When can a Hilbert adjoint supply
the factor? If we allow polarized sources over varying fields,
how large a repeated label must we accept?

For a genuine \(V\) over \(F\), use the connected monodromy
of the rational induction \(Y=\operatorname{Ind}_F^{\mathbf Q}V\).
Write \(j\) for a simple Lie ideal of type \(A_1\), \(E\) for
its stabilizer field under the component action, \(B\) for
the largest totally real subfield of \(E\), and \(n=[E:B]\).
These fields are computable by \S\ref{w45:step2}, using the
permutation of the simple ideals and testing real embeddings.
Conjugation on the ideal gives a geometric adjoint \(A_j\)
over \(E\), contained in \(\operatorname{End}(Y|_{G_E})\).
The identity component of its Zariski closure is
\(\mathrm{SO}_3\). Since all automorphisms of the simple Lie
algebra are inner, the whole closure is \(\mathrm{SO}_3\).
The adjoint stays irreducible after every finite extension. Write
its weight-zero lists as \((-m_v,0,m_v)\), \(m_v\ge0\).
The gap depends only on the embedding of \(B\). Indeed (R)
applies to this symmetric list, and if \(E\) contains a CM
subfield, the largest such subfield contains \(B\) and has
real subfield \(B\). We concentrate on a zero gap somewhere
and a positive gap somewhere.

\medskip\noindent\textbf{The standard two-dimensional representation.}
Transfer the adjoint to the centered compact group over \(E\).
Its connected image acts irreducibly, since the inverse image
of the identity component in the compact Lie image contains
a field subgroup. Thus the connected image is a compact
form of \(\mathrm{SO}_3\). A proper connected subgroup has
abelian Lie algebra. One simply connected factor of \(D\)
acts through the adjoint of \(\mathrm{SU}(2)\), and the
field subgroup preserves it. Extension to the stabilizer
gives a centered two-dimensional representation \(Q\)
of \(K_E\) extending the standard module of this factor,
trivial on the other factors of \(D\). Then
\(\operatorname{End}^0 Q=A_j\) in the compact realization.
Indeed the extensions of this adjoint agree on \(D\). At
each element they differ by a scalar by Schur's lemma.
They preserve the same symmetric form and volume, so the
scalar has both square and cube one.

We arrange a common determinant. Write \(\mu=\det Q\)
and choose a quadratic or trivial character \(\epsilon\)
over \(B\) with signs \((-1)^{m_v+1}\) by weak approximation.
At a real lift with \(m_v>0\) the real Weil element exchanges
the two angular lines and its square acts by \((-1)^{m_v}\).
For \(m_v=0\) the signs are opposite, since equal signs
would give adjoint trace three, whereas Lemma~\ref{w45:signs}
bounds its modulus by one using any positive gap.
At a complex place the angular exponents differ by \(2m_v\),
so their sum is even. Thus \(\mu\epsilon_E^{-1}\)
is trivial on every infinite local sign.

Let \(T\) consist of the finite places of \(B\) below a
nontrivial local sign of this quotient. If necessary take
a tower \(B'/B\) of \(r\) totally real quadratic extensions,
\(2^r>n\), making each place above \(T\) inert and unramified
at each step. Prescribe the unramified quadratic square
classes locally and positivity at the real places by weak
approximation, also when a specified prime lies above two.
The normal closure over \(B\) is totally real and meets \(E\)
in \(B\). Hence \(E'=EB'\) has degree \(n\) over \(B'\).
Above \(T\) the local degree over \(E\) is even, since the
unramified extension of degree \(2^r\) meets the corresponding
completion of \(E\) in degree at most \(n\). Pullback by the
norm now kills every offending sign. By the square root
criterion of \S\ref{w45:angular} twist \(Q|_{K_{E'}}\)
to a representation \(P\) with determinant \(\epsilon_{E'}\).
Its positive radii are trivial by the adjoint and determinant
conditions. Its angular exponents are \(\pm m_v\).

\medskip\noindent\textbf{The additional test.}
When \(n=1\), \(E'=B'\) is totally real. The positive lines
of \(P\) have lowest weights \(m_v+1\), including one at
the zero gaps. Hence \S\ref{w45:hilbert} enumerates such
witnesses. We use their adjoints in arithmetic decoding.
Even with mixed parity the adjoint exponents are integral,
with good traces \(1+\alpha/\beta+\beta/\alpha\) for the
two centered Euler roots \(\alpha,\beta\). The support is
bounded by the level. At a place of conductor exponent \(a>0\)
we may bound the adjoint conductor by \(3(1+a)\), since
the largest positive break is at most \(a\) and cannot
increase on endomorphisms. Thus we have genuine enumerable
adjoints with effective bounds by (R).

Consequently, on adjoining these Hilbert adjoints to the
sources for \(\mathcal C\), we may accept any \(A_1\) factor
with totally real stabilizer field. The preceding proof
applies unchanged on a common extension, using the adjoint
just obtained and recovering \(V\) from \(Y\) by restriction
and splitting. Conversely, in the joint connected monodromy
a nonabelian Hilbert adjoint block uses one simple ideal
of type \(A_1\). Every complex conjugation fixes every coset
of a totally real field, hence preserves that ideal. The
same holds in the output by equivariance. This proves
necessity for the additional source. The test for this source thus reduces to \(n=1\).

\clearpage
\hypertarget{w45twist}{}
\pdfbookmark[3]{Choosing the weight of a projective lift}{km45twist}
\noindent\textbf{Choosing the weight of a projective lift.}
The preceding construction imposes a common determinant.
If we only prescribe the weight, we can work directly with
the given lift. We retain (W), (R) and the simultaneous
compact, tensor and field comparisons. We use the effective
character operations of this chapter for represented local
exponents and a known conductor bound. For a related lifting
result over CM fields see \cite[Proposition~3.1.12]{w35:Pat}.

\medskip\noindent\emph{Division up to finite order.}
Let \(\mu\) be a centered unitary Hecke character of a number
field \(F\) and \(r\ge1\). We can find a centered line
\(\lambda\) with \(\lambda^r/\mu\) of finite order precisely
when the angular exponent of \(\mu\) at each complex place
is divisible by \(r\). Necessity follows on the connected circle.

For sufficiency divide the radial and complex angular
exponents by \(r\) and take trivial real signs. Write \(\alpha\)
for this infinity character. If \(e\) is the exponent of
the finite unit residue group at a modulus for \(\mu\), then
\(\alpha^{2re}=1\) on the global units. Indeed the finite
part cancels \(\mu_\infty\) there, and squaring removes signs.
By Chevalley's unit theorem \cite[Theorem~1]{w45:Chev} the
kernel on units contains a congruence subgroup. Enumerate
moduli and compute generators of the kernel of reduction on
units by finite abelian group arithmetic. On these generators
we distinguish the \(2re\)-th roots by certified approximation.
The search therefore terminates.

Extend \(\alpha\) trivially over finite integral units
congruent to one modulo the chosen modulus and across the
diagonal \(F^\times\). The unit
test is exactly the consistency condition. The residual
quotient is a finite ray class group. Adjoin its generators
successively, taking roots of the prescribed power relations
on the circle. A certified open arc about each value suffices
for choosing a root. This gives \(\lambda\). The quotient
\(\lambda^r/\mu\) is trivial on connected infinity and on an
open subgroup of finite units, hence factors through a finite
narrow ray class group. An exact root would be too strong.
A nontrivial real sign, for example, cannot be a square.

For the two-space \(Q\) above, take \(\mu=(\det Q)^{-1}\)
and \(r=2\). The resulting \(P_0=Q\otimes\lambda\) over \(E\)
has finite determinant, angular lists \(\{-m_v,m_v\}\)
and trivial radii. Indeed its radii act by scalars since
they are trivial on the adjoint, and their squares are
trivial. This gives no prescribed descent of the determinant
to \(B\).

\clearpage
\noindent\textbf{The optimal angular bound in every rank.}
Let \(W\) be a supplied centered \(r\)-space on \(K_F\).
Assume that on \(\operatorname{End}W\) the radii act trivially
and the angular exponents are even. At each embedding let
\(k_i\) be the angular exponents of \(W\), with
\[
 l=\min k_i,\qquad h=\max k_i,\qquad K=\sum_i k_i,\qquad
 L=(h-l)/2,\qquad c=(h+l)/2.
\]
The \(k_i\) have common parity there, so \(L,c\) are integers.
For a prescribed integer \(w\) we seek a line twist giving
a geometric system on restoring weight \(w\).
If \(F\) contains a CM subfield, every weight is possible.
Otherwise the exact test over \(F\) is
\[
                   L\equiv w\pmod2
                   \quad\text{at every embedding}.
\]
On failure a quadratic extension suffices, namely \(F(i)\).
Where the construction applies, the least possible largest
absolute exponent at each embedding is \(L\) for matching
parity and \(L+1\) otherwise. We attain these bounds together.

\begin{proof}
Work over the chosen field, restricting first if needed.
The oriented tensor
\[
 T=\operatorname{Sym}^r W\otimes(\det W)^{-1},\qquad
 S=rh-K,\quad S^*=K-rl
\]
is a summand of \((\operatorname{End}W)^{\otimes r}\)
by symmetrizing the primal and alternating the dual factors.
Its extreme exponents are \(S,-S^*\). Apply (R) at weight
zero to its simple summands. Thus \(S,S^*\), and hence
\(L=(S+S^*)/(2r)\), descend to the largest totally real or
CM subfield \(D\). Conjugation interchanges \(S,S^*\).

For totally real \(D\) we have \(S=S^*\). By (R) any
successful list would be symmetric about zero in angular
coordinates, forcing the parity test. On success put
\(\epsilon=0\). For CM \(D\) put \(\epsilon=0\) wherever
parity matches. Elsewhere use \(1\) on a chosen CM type and
\(-1\) on its conjugate. The antisymmetric integral exponents
\[
 b=(S^*-S)/2+r\epsilon=K-rc+r\epsilon
\]
give a pure angular line \(\theta\) by the ray construction
of \S\ref{w45:hilbert} and pullback. Use the trivial line
for totally real \(D\).

Apply division to \(\theta/\det W\). The correcting line has
exponents \(-c+\epsilon\), zero at real places by symmetry.
The determinant of the twist is \(\theta\) times a finite
line. Each positive radius acts by a scalar of order dividing
\(r\), hence trivially by connectedness. The extrema are now
\(-L+\epsilon,L+\epsilon\) and every exponent has parity
\(w\). Restoring \(w\) gives integral labels, so (R) applies.
Width forces the lower bound \(L\), and equality requires
opposite extrema. This proves optimality.
\end{proof}

In particular, for odd \(r\) and totally real \(D\), \(rL=S\)
is even. The calculation requires an actual linear lift.
It does not recognize an arbitrary projective parameter.

\clearpage
\hypertarget{w45orbitdegree}{}
\pdfbookmark[3]{Orbit degree and source rank}{km45orbitdegree}
\noindent\textbf{Orbit degree and source rank.}
We give a restriction on which ranks can still encounter the
mixed \(A_1\) problem. Write \(\Omega_0(a)\) for the number of
prime factors of a positive integer \(a\), with multiplicity.
Take a geometric simple \(V\) of rank \(r\) over \(F\), and let
\(E\) be the stabilizer field of a simple Lie ideal in the
connected monodromy of its rational induction. In any Lie type,
\[
 \Omega_0([E:\mathbf Q])\le
               \Omega_0(r[F:\mathbf Q])-1 .
\]
Indeed restrict the rational induction to a normal field
containing \(F\) and giving connected monodromy. All its simple constituents are
conjugate, hence of the same dimension \(d\). To see this,
first restrict \(V\) itself. The isotypic spaces are permuted
transitively by irreducibility, and rational induction supplies
the conjugate restrictions. Count constituents with multiplicity.

Put \(m=[E:\mathbf Q]\). Each constituent uses the same
number \(s\) of ideals in the orbit of size \(m\), and each
ideal occurs in equally many constituents. We have \(s\ge1\)
by faithfulness. Counting incidences gives
\[
             m\mid s\,r[F:\mathbf Q]/d .
\]
Since the connected center acts by scalars, each such
constituent stays simple on the simply connected derived
cover and is a tensor product. Each of the \(s\) ideals
requires a factor of dimension at least two. Thus
\(\Omega_0(d)\ge s\), whereas \(\Omega_0(s)\le s-1\).
The inequality follows.

For \(A_1\) a mixed gap forces \([B:\mathbf Q]\ge2\) since
the gaps depend only on the embedding of the largest totally
real subfield \(B\) of \(E\). If \(E\ne B\), also
\([E:B]\ge2\), so the orbit degree has at least two prime
factors with multiplicity. Consequently when
\(\Omega_0(r[F:\mathbf Q])\le2\), every mixed \(A_1\) ideal
has totally real stabilizer and the Hilbert adjoint trial
applies. With positive gaps everywhere the adjoint itself
is regular. All gaps zero would give finite adjoint image by
Lemma~\ref{w45:scalar}, contrary to its connected Lie image.

At \(\Omega_0(r[F:\mathbf Q])=3\), a mixed \(A_1\) with
\(E\ne B\) forces equality in the incidence bound. Both
\([B:\mathbf Q]\) and \([E:B]\) are prime. Each ideal in this
orbit occurs in exactly one constituent, since
\(s\,r[F:\mathbf Q]/(dm)\) has no prime factor. We have
\(\Omega_0(s)=s-1\), hence \(s=1\) or \(2\), and
\(\Omega_0(d)=s\). The \(s\) tensor factors therefore have
prime dimensions and exhaust the nontrivial derived action.
By faithfulness there is no second orbit of ideals. Distinct
constituents have disjoint nonempty supports, so the
restriction is multiplicity free. Transitivity now makes the
rational induction simple. When \(s=2\) the supports form
an invariant partition into pairs. In particular at rational
rank eight we must have \(m=4\), with \(E\) quadratic over
a real quadratic field. These are necessary conditions only.

Under the hypotheses of the source and Hilbert tests we can
therefore decide the conjunction of validity and the following
conditions on the bounded words. Each simple constituent of
rank \(r\) satisfies \(\Omega_0(r[F:\mathbf Q])\le2\), and
its ideals outside type \(A_1\) pass the stated source trials.
Indeed these are effective checks on genuine decoded simples,
and the argument above supplies every omitted \(A_1\) trial.
Over \(\mathbf Q\) this includes simple sources of arbitrary
prime or semiprime rank with only \(A_1\) factors. We impose
the rank condition on each simple, since the prime factors of
a sum do not control its summands.

\clearpage
\hypertarget{w45four}{}
\pdfbookmark[3]{Two remaining tests in rational rank four}{km45four}
\noindent\textbf{Two remaining tests in rational rank four.}
We retain the hypotheses of the scalar test on rational
adjoints and add those of the regular and Hilbert constructions
and of extension to the stabilizer above. We can now specify
the rank-four question raised in \S\ref{w45:validity}.

Consider centered rational cusps \(W\) of rank four. Keep
just the two angular shapes
\[
          (-k,-k,k,k),\qquad (-k,0,0,k),
          \qquad k>0 ,
\]
taking \(k\) even in the second shape. Require the complex
derived Lie algebra of the compact image to have dimension
\(10\) or \(15\). These conditions are decidable from the
represented cusp by local inversion and recovery of the
distinct ideal orbits in \(\operatorname{End}W\).

Bounded arithmetic validity through total rank four over
\(\mathbf Q\) is equivalent to producing pairs \((N,b)\)
as in the \hyperlink{w45defect}{scalar test}, now requiring
\(B(W)=0\) or \(B(W)\ge b\) just for the indicated cusps
with \(k\le N\) and conductor dividing \(N!\).

\medskip\noindent\emph{The possible Lie algebras.}
The restriction of \(W\) to the identity component has
simple constituents of a common dimension dividing four.
Each remains irreducible on the connected derived group,
since the connected center acts by scalars. In dimensions
one and two only \(A_1\) can occur as a simple Lie factor,
by the injection of each active factor into the traceless
endomorphisms. In dimension four the restriction is irreducible.
If there are several factors their dimensions on the tensor
product are two and two, hence both factors are of type \(A_1\).

A single simple factor has rank at most three and dimension
at most fifteen. Apart from \(A_1\) the possibilities by the
root classification are \(A_2,C_2,G_2,A_3\)
\cite[\S\S23.2 and 26.5]{w29:addCEtingof}. Type \(G_2\)
would have codimension one in \(\mathfrak{su}(4)\) on the
compact side. Its invariant orthogonal complement would
commute with it, contradicting irreducibility. The dimension
formulas in \(A_2,C_2\), in fundamental coordinates \(a,b\),
are respectively
\[
 \frac{(a+1)(b+1)(a+b+2)}2,\qquad
 \frac{(a+1)(b+1)(a+b+2)(a+2b+3)}6 .
\]
Only the standard symplectic module in \(C_2\) gives four.
In dimension fifteen we have the whole traceless algebra.

\medskip\noindent\emph{The smaller factors.}
Take \(W\) with one angular parity. The determinant tests
settle the central part. Suppose only \(A_1\) factors occur.
Each orbit has size at most two. Indeed a two-dimensional
constituent uses one factor and there are two constituents
counted with multiplicity. A four-dimensional constituent
uses at most two factors. For an orbit of size two pass to
its stabilizer field \(E\) of degree two. We find it by
splitting the orbit module over quadratic extensions unramified
outside the level until it splits into two three-dimensional
modules. This happens precisely when the permutation is
trivial. For a singleton use \(E=\mathbf Q\).

Each resulting adjoint over \(E\) stays simple on finite
restriction. Its angular exponents are even, since they are
differences of exponents of the same parity. To decide
triviality on the radii, run strict detection of a nonzero
shift against the following positive searches. If every
gap is positive, the possible weight-zero class is regular.
If all gaps vanish, use the scalar list. In either case
the level and angular data give the required bounds.
A mixed gap requires two infinite places, hence \(E\) is
real quadratic. If the radii vanish, the standard module
construction above applies directly to this compact \(A_1\)
factor. Indeed (R) supplies the genuine weight-zero class,
and Lemma~\ref{w45:signs} bounds its trace at the zero gap.
The standard two-space has opposite signs there since the
adjoint trace would otherwise be three. The determinant
adjustment and Hilbert construction therefore give an adjoint
on a totally real extension agreeing with the restriction.

Enumerate the extensions and Hilbert adjoints in that
construction and test equality after restriction by positive
pairings. A match forces vanishing downstairs because the
radii survive restriction. Thus these searches decide the
question on each orbit.

\medskip\noindent\emph{The two larger factors.}
The infinitesimal radial shifts on \(W\) sum to zero by
centering over \(\mathbf Q\). In type \(A_3\) the adjoint
\(J\) has shifts \(t_i-t_j\) with one zero deleted, so
\(B(J)=8B(W)\). In type \(C_2\) the derived group preserves
a unique line of alternating forms. The full compact image
normalizes it and acts by symplectic similitudes with
multiplier \(\mu\). Since \(\mu^2=\det W\) by the exterior
square of the form, \(\mu\) is trivial on the radius.
The identification
\(\mathfrak{sp}(W)\simeq\operatorname{Sym}^2 W\otimes\mu^{-1}\)
follows by lowering an index with the form. Thus
\[
        B(J)=\sum_{i\le j}(t_i+t_j)^2=6B(W).
\]
These identities concern the original four shifts.

For common angular parity, a symmetric list of four integers
that is neither constant nor regular has one of the two
displayed shapes. Regular and scalar classes can already
be matched at the prescribed weight. Hence the indicated
bounds decide triviality on the radius on the remaining
rank-four inputs. Through rank three we use
\S\ref{w45:validity}. Restoring each permitted weight
and applying the positive search and compact exclusion
as in Theorem~\ref{w45:grid-iff} proves sufficiency.

Conversely use the finite census covering \(B(W)\le1\)
as before. To identify its zeros by validity, take weight
zero or one according to the parity \(t\) of the angular
list, and use the labels \((k_i+t)/2\) with bounds
\([-N,N]\). Only rank four is required in this comparison.
The same finite minimum supplies \(b\). This isolates the
two angular shapes and two Lie dimensions. It does not give
a uniform positive bound in these cases.

\medskip\noindent\textbf{The minimum multiplicity.}
Fix the ideal \(j\) above. Vary the simple geometric source
\(S\) over totally real or CM fields \(C\), and form
the joint monodromy with \(Y\). We require that the simple
ideal projecting onto \(j\) act nontrivially on some block
of the rational induction of \(S\). Require also
\[
                    S\simeq(S^\delta)^\vee\otimes\chi
\]
for a geometric line \(\chi\), with \(\delta\) complex
conjugation. For this isomorphism convention of polarization
the least possible value of the largest label multiplicity,
taken over all embeddings, is
\[
                         2n=2[E:B].
\]
This concerns a specified existing mixed factor. Both the
source field and the multiplier may vary.

\begin{proof}
Take a finite normal field \(N\) over \(\mathbf Q\)
containing \(i,E,C\) with connected joint monodromy after
restriction. Let \(M\) be its largest CM subfield. Its real
subfield \(M^+\) is normal over \(\mathbf Q\) and meets
\(E\) in \(B\). Thus \([EM^+:M^+]=n\) and the orbit of
\(j\) under \(G_{M^+}\) has \(n\) members. This group acts
on \(M\) through the identity and the CM involution, and
\(C\subset M\).

Conjugate the source if necessary and choose a constituent
\(U\) of \(S|_{G_N}\) on which \(j\) acts nontrivially.
For \(h\in G_{M^+}\) fixing \(M\), take \(U^h\). For
the other coset take \((U^h)^\vee\otimes\chi|_{G_N}\).
In either case we obtain a constituent of the same restriction
on which the transported ideal acts nontrivially. Its lists
are those of \(U\) at each embedding. Indeed in the second
case (R) replaces the labels \(a\) by \(w-a\), where \(w\)
is the weight of \(S\). Comparing the full lists in the
polarization identity shows that the label of \(\chi\)
is \(w\), so duality and twisting restore \(a\).

Fix an embedding above a zero gap. All \(n\) adjoints have
zero lists there, and the Hodge grading centralizes the
corresponding ideals. Choose one label common to the
constituents just found. In a constituent using \(s\)
of these ideals the label space has dimension at least
\(2^s\). It is a nonzero submodule for these ideals, and
the restriction of the irreducible connected module to
them is isotypic of a tensor product of \(s\) nontrivial
\(\mathfrak{sl}_2\)-modules. Summing \(2^s\ge2s\) over
distinct constituents counts every ideal at least once.
This proves the lower bound.

For equality take the \(P\) constructed above and form
\(T_0=\operatorname{Ind}_{E'}^{B'}P\) by ordinary induction.
The \(n\) standard modules on the derived kernel are
inequivalent and permuted transitively. Indeed distinct
conjugate adjoints stay distinct on further finite extension
by their different kernels on the connected joint group.
If two compact adjoints used the same simple factor, the
form and volume argument above would identify them.
Hence \(T_0\) is simple, and the projection formula gives
\(T_0^\vee\otimes\epsilon_{B'}\simeq T_0\).
Choose a CM quadratic \(C/B'\) ramified at an odd prime
unramified in \(E'/B'\), by weak approximation. Thus
\([E'C:C]=n\), so the same transitivity proves simplicity
over \(C\).

Choose a CM type of \(C\) and a unitary line \(\lambda\)
with angular exponents \(m_v\) there and \(-m_v\) on the
conjugate type. The ray construction of \S\ref{w45:hilbert}
works with any integer exponents over a CM quadratic field.
For \(S=T_0|_C\otimes\lambda\), all \(n\) blocks now have
angular exponents \(0,2m_v\) on the chosen type and
\(0,-2m_v\) on its conjugate. Hence (R) gives a geometric
simple of weight zero. It supplies the required adjoint
by restriction. Its multiplier
\(\epsilon_C\lambda\lambda^\delta\) has trivial angular
and radial parts and is of finite order. At a zero gap
the full rank \(2n\) occurs in a single label.
\end{proof}

For a CM stabilizer this minimum is four. For \(n>2\)
even four is too small in this family. The construction
uses the given factor. Finding a positive enumeration
of sources for all such factors is a separate question.

\clearpage
\hypertarget{w45leastQ}{}
\pdfbookmark[3]{Least rational rank for a mixed factor}{km45leastQ}
\noindent\textbf{The least rational rank without a prescribed form.}
Return to the mixed ideal of type \(A_1\), the simultaneous field, compact
and arithmetic comparisons and extension to the stabilizer.
Set \(d=[E:\mathbf Q]\), and write \(m_u\) for the gap at
the embedding \(u\) of \(E\). Use the two-space \(P_0\) of finite determinant constructed
above. We seek a geometric simple
over \(\mathbf Q\) seeing this ideal in joint connected
monodromy. We may choose the weight and impose no pairing.
If \(E\) contains a CM field, the least rank is \(2d\).
Otherwise take the minimum of \(3d\) and the entries
\[
 \frac{2^s d}{s},\qquad [E:C]=s\in\{1,2,3\},\qquad
        \sum_{u\mid c}m_u\pmod 2
           \ \text{independent of }c:C\hookrightarrow\mathbf C .
\]
This is a finite calculation on the given field and gaps.

\smallskip\noindent\emph{Necessity.}
Take a common normal field giving connected joint monodromy.
Each old simple ideal has a unique ideal above it since the
projection is onto and distinct simple factors commute.
The isotypic classes form one orbit by simplicity.
For a rational simple of rank \(R\) let \(h\) be the common
dimension of its constituents there. Each uses \(s\) ideals
from the distinguished orbit, and each orbit ideal is used
\(a\) times, with multiplicities. Thus
\[
               R=had/s,\qquad h\ge2^s .
\]
In particular \(R\ge2d\). Below \(3d\) we have \(a=1\)
and \(s\le3\). Each constituent is a tensor of \(s\)
standard two-spaces up to a scalar action. Indeed increasing
one dimension to three costs at least \(3\cdot2^{s-1}\ge3s\),
and an additional nontrivial factor costs at least \(2^{s+1}\).

The supports partition the orbit. The stabilizer of the block
containing our ideal contains its point stabilizer, so it
gives a field \(C\subseteq E\) with \([E:C]=s\).
The constituent on this block is unique and multiplicity
one. Its space is therefore stable under the field subgroup,
giving a geometric simple over \(C\) of the original weight
\(w\). Its list at \(c\) is a scalar translate of the sums
\(\sum_{u\mid c}\pm m_u/2\) with independent signs, by the
standard actions of the projected Hodge grading. Indeed the
sheets in this block are exactly the embeddings over \(c\).
When \(E\) contains no CM field neither does \(C\). By (R)
the list is symmetric about \(w/2\), so its largest label is
\(w/2+\sum_{u\mid c}m_u/2\). Integrality gives the required
parity.

\smallskip\noindent\emph{Attainment.}
For a passing \(C\), tensor induce \(P_0\) from \(E\) to \(C\).
At \(c\) the angular exponents are \(\sum_{u\mid c}\pm m_u\)
by restriction to the complex Weil subgroup. All radial
actions are trivial. Restore weight zero or one according
to the common parity. By (R) this gives a geometric source,
which we induce ordinarily to \(\mathbf Q\). The summands on
the connected derived group have disjoint supports and are
permuted transitively, hence the induction is simple.
Each support sees its original adjoints in the endomorphisms
on restriction. Indeed on each standard factor take trace-zero
endomorphisms and on the other factors take the identity.
The conjugate adjoints stay distinct after finite restriction
by their distinct connected kernels, as in the Hilbert argument.

If \(E\) contains a CM field, its maximal CM subfield has
real subfield \(B\). Twist \(P_0\) by the pullback of a unitary
line with exponents \(m_v\) on one CM type and \(-m_v\) on
its conjugate, using the ray construction of \S\ref{w45:hilbert}.
The resulting exponents are even and the radii still trivial.
Ordinary induction at weight zero gives \(2d\).
Finally the ordinary induction of the given adjoint always
supplies \(3d\).

\clearpage
\noindent\textbf{Pairs and triples.} Suppose \(E\) is quartic and its maximal totally real
subfield \(B\) is quadratic. Take \(C=B\). The two gaps above each \(c\)
agree, so this pair always supplies rank eight. The singleton
construction at rank eight is possible precisely when \(E\)
is CM or the positive gap is even. In the latter test we
use that a zero gap occurs. These assertions provide witnesses
for a specified existing ideal. They do not construct that
ideal from an arbitrary word or prove that it occurs.

\smallskip\noindent\emph{A field pattern selecting triples.}
Take \(B=\mathbf Q(\zeta_7+\zeta_7^{-1})\) and
\(C=\mathbf Q(\sqrt[3]{2})\), with compositum \(E=BC\).
The distinct cubic fields are linearly disjoint since \(B\)
is Galois. Thus \(E\) has odd degree nine and has no
involution. It has both real and complex places, so contains
no CM field and its maximal totally real subfield is \(B\)
by \([E:B]=3\). Prescribe gaps \(0,1,3\) at the three
embeddings of \(B\). The singleton parities differ and no
pair is possible. Above each embedding of \(C\) the three
lifts see each embedding of \(B\) exactly once, so the sum
is four. The formula selects \(24\) in place of \(27\).
This is an example of field and gap data. We have not
established occurrence of an ideal with these data.

\smallskip\noindent\emph{Prescribed weight.}
For a fixed weight \(w\), require the parity sums in the
rank formula to be congruent to \(w\). When \(E\) contains
a CM field we can still take \(2d\), using exponents \(m_v+1\)
on the chosen type for odd weight. Otherwise the fallback
\(3d\) remains available for even weight by a Tate twist.
For odd weight replace it by \(4d\).

Indeed below \(4d\) we still have \(a=1\) and \(s\le3\).
For \(s=1\) the three-space has an integral middle label
only for even weight. For \(s=2\) the one extra possibility
is a two-space tensored with a three-space. The block
stabilizer acts transitively on the two ideals and preserves
their module dimensions, excluding this case. For \(s=3\)
any increase already costs at least twelve dimensions.
Thus the same standard-tensor calculation is necessary.
To attain \(4d\), restrict \(P_0\) to \(E(i)\), twist by
the line with exponents \(m_v+1\) on the chosen CM type
of \(B(i)\), pulled back to \(E(i)\), and restore weight \(w\).
On the two lifts of the same embedding of \(E\), the angular
lists are \(\{1,2m_v+1\}\) and their negatives, hence disjoint
even at a zero gap. The distinct ideals and these disjoint
lists give simplicity of ordinary induction to \(\mathbf Q\).

For a non-CM quartic as above the odd minimum is sixteen.
A second quadratic subfield would make the quartic
biquadratic, hence totally real or CM. Thus only the
pairing over \(B\) is possible and its sums are even.
In the degree-nine example every cubic subfield other than
\(B\) is disjoint from the Galois cubic \(B\), so again has
sum four. For \(B\) itself the sums \(3m_v\) differ in
parity. The odd minimum for that pattern is therefore
thirty-six.

\clearpage
\hypertarget{w45orbitminimum}{}
\pdfbookmark[3]{Minimum rank for an orbit of simple factors}{km45orbitminimum}
\noindent\textbf{Minimum rank for an orbit of simple factors.}
We now fix an orbit of \(d\) compact simple factors and an
integral weight \(w\). We ask for the least rank of a geometric
simple over \(\mathbf Q\) on which the orbit acts nontrivially.
We impose no pairing. Assume the simultaneous comparisons
above and use the same marked tower as in
Proposition~\ref{w37:markedlift}, with its lifting hypotheses.
To apply the answer to an arithmetic ideal we require the
identification of the orbit with its component action.

Choose a factor \(j\) with stabilizer field \(E\).
Suppose positive radii and angular \(-1\) act trivially
on its adjoint \(A_j\) at every embedding. This follows
if the orbit already acts on a geometric source of one
weight. Indeed conjugation on the differential of \(j\)
is then trivial there. Suppose that the smallest nontrivial
simple module of the simply connected factor has dimension
at least three. This leaves type \(A_1\) to the preceding
calculation.

For each nonzero dominant weight \(\lambda\) at \(j\),
let \(h\) be its dimension. Let \(J\) be the field of the
stabilizer of the pair \((j,\lambda)\), and \(e=[J:E]\).
The pair has \(de\) conjugates. In particular we count changes
of highest weight under diagram automorphisms.
On this stabilizer the unitary intertwiner implementing
the action on \(j\) is unique up to scalars by Schur's lemma.
It exists by invariance of the class and polar decomposition.
The intertwining equations cut out a closed subgroup in
the product of the compact automorphism image with
\(\mathrm U(h)\). Dividing by the scalar circle gives a
continuous projective action by compactness. On the marked
tower lift this action by Proposition~\ref{w37:markedlift}
and center it. On the derived cover only \(j\) acts and it
acts by \(\lambda\), since the differential is determined
modulo scalars and a simple Lie algebra has no characters.

The lift has trivial radii and even exponents on its
endomorphisms by the hypothesis on \(A_j\) and Schur's lemma.
Its half angular width \(L_\lambda\) at each embedding is
independent of the lift. Set
\[
 q_\lambda=
 \begin{cases}
 1&\text{if \(J\) contains a CM subfield or
 \(L_\lambda\equiv w\pmod2\) everywhere},\\
 2&\text{otherwise}.
 \end{cases}
\]
The least rank is
\[
                    \min_{\lambda\ne0} d e h q_\lambda .
\]
Indeed the line correction over \(J\) or \(J(i)\), followed
by ordinary induction, gives an object of the stated rank
for each entry. At least one simple summand sees the factor.

\clearpage
\noindent\textbf{Why several factors cannot lower the rank.}
Take a rational simple of rank \(R\) seeing the orbit.
On connected restriction count \(t\) constituents with
multiplicity, each of dimension \(H\), each using \(s\ge1\)
ideals in the orbit. The isotypic classes form one orbit
by simplicity. Fix a pair \((j,\lambda)\) occurring there.
Let \(x\) count the pairs in its orbit in each constituent,
and \(y\) the number of occurrences of each individual pair.
Transitivity gives
\[
 tx=dey,\qquad R=deHy/x,\qquad H/h\ge3^{s-1}.
\]
Indeed the derived representation is a tensor product, and
\(H/h\) is an integer. A smaller rank than the claimed
minimum would imply
\[
                   (H/h)y<q_\lambda x\le2x\le2s .
\]
This excludes \(s\ge3\).

For \(s=1\) we have \(x=y=1\), \(H=h\) and \(q_\lambda=2\).
The pair picks out an actual multiplicity-one subspace
stable over \(J\). Its projective action is the one above
by uniqueness of the intertwiner. It inherits weight \(w\)
and integral labels by restriction. Since \(J\) contains no
CM subfield, symmetry forces the width parity there, contrary
to \(q_\lambda=2\).

For \(s=2\) the inequality forces \(x=2\). The factors have
equal dimensions since their pairs are conjugate. Hence
\(h\mid H/h\), forcing \(h=3\), \(H=9\), \(y=1\) and
\(q_\lambda=2\). As \(h\) is odd, the oriented tensor
calculation gives even \(L_\lambda\) over the field \(J\)
without CM, so \(w\) is odd. The pair again singles out
a unique subspace stable over \(J\). Nine integral labels
symmetric about \(w/2\) would include \(w/2\), a contradiction.
This proves the formula. In particular the induction for
a minimizing entry is itself simple.

\medskip\noindent\emph{Finiteness.}
The adjoint gives \(e=1\), hence we need only \(h\le2\dim j\),
where \(\dim j\) denotes the Lie algebra dimension. In
Weyl's dimension formula the simple coroot factors are
\(1+\lambda_i\), and all others are at least one.
This gives a finite box. With the diagram action, the
stabilizer fields and the adjoint angular cocharacters in
hand, we can compute the entries without making a linear
lift. Pair weight differences with the cocharacter using
a rational lift to the simply connected torus. Taking the
largest difference gives \(2L_\lambda\).

\clearpage
\noindent\textbf{Finding a witness from the adjoint.}
We need no effective inverse to the central lifting theorem.
Assume effective access to \(A_j\), to the finite data just
listed and to the chapter's centered census, field, character
and tensor operations, including positive tests for simple
matches. Choose a minimizing entry and restrict \(A_j\)
to \(J\), writing \(A\) for the result. Enumerate centered
rank-\(h\) cusps \(V\) there. Search in parallel for
\[
 A\ \subseteq\ \operatorname{End}V
 \subseteq\ \bigoplus_{a=0}^m (A\oplus A^\vee)^{\otimes a}
                                  \otimes\mathbf C^{n_a}
\]
for some finite \(m,n_a\), with trivial action on the last
factors. Here the inclusions mean occurrence with at least
the indicated multiplicities. Test them by matching the
simple summands, respecting multiplicity, in the represented
decompositions. If \(q_\lambda=1\) and \(J\) contains no CM
subfield, also require \((\max k_i(V)-\min k_i(V))/2\equiv w
\pmod2\) at every embedding.

The lift used for existence is simple on the derived cover.
Differentiation gives the first inclusion. Its endomorphisms
factor through the compact automorphism image of \(j\) since
the kernel acts by scalars. The representation \(A\) of this
image is faithful. The coefficients of its tensor powers
and duals separate points and generate a dense algebra by
Stone--Weierstrass. Orthogonality of matrix coefficients
therefore puts every simple of the image in some such sum.
Allowing repetitions supplies all multiplicities. Thus the
search terminates.

Conversely the first inclusion forces activity of \(j\).
The second forces trivial radii and even angular exponents
on the endomorphisms. Correct the line over \(J\) or \(J(i)\)
as indicated and induce. The lower bound proves simplicity
and minimality, even if the search found a different highest
weight. We have used a given adjoint, without testing exact
vanishing of an arbitrary computable shift.

\medskip\noindent\emph{Exceptional types.}
For orientation, the first two distinct dimensions of
nontrivial simple modules are
\[
\begin{array}{lrrrrr}
\toprule
 &G_2&F_4&E_6&E_7&E_8\\
\midrule
\text{Least}&7&26&27&56&248\\
\text{Next}&14&52&78&133&3875\\
\bottomrule
\end{array}
\]
It suffices to evaluate the Weyl product on fundamental
weights and on sums of two, allowing repetition, by
coordinatewise monotonicity. The supplement gives the
products and the effect of duality in \(E_6\).
These dimensions enter the rational rank through
\(dehq_\lambda\). The calculation concerns a specified orbit
and leaves the occurrence list of Chapter~37 unchanged.

\clearpage
\hypertarget{w45mixed}{}
\pdfbookmark[3]{Source rank and label multiplicity}{km45mixed}
\noindent\textbf{Removing repetitions at complex places.}
We return to the mixed factor \(j\) of type \(A_1\), with
its fields \(E,B\), gaps \(m_v\) and earlier hypotheses. We now allow a geometric simple source over any field
\(C\) with at least one complex place. We require its lists
at all complex places to be regular. We impose no polarization.
We retain (W), (R), the simultaneous real signs and the compact
field and tensor comparisons for all auxiliary fields. We form
the compact twists and tensor inductions before applying (R)
to the resulting integral lists.
As before, the source must see \(j\) in joint rational induction.

Take a finite normal closure \(\Omega\) of \(E(i)\) and fix
complex conjugation \(c\). In its Galois group put
\[
 H=\langle g^{-1}cg:m_{g|B}=0\rangle,\qquad
 H^+=H\cap\operatorname{Gal}(\Omega/\mathbf Q(i)),\qquad
 C_0=\Omega^H .
\]
Thus \(B\subseteq C_0\) and \(\Omega^{H^+}=C_0(i)\).
The first inclusion in the following table, \(E\subseteq C_0\),
means that every embedding of \(E\) over each zero gap is real.
We determine the least possible source rank. We also give the least
possible largest label multiplicity if we require every repetition
to occur at the middle label \(w/2\) of the source weight \(w\).
The rank minimum allows arbitrary repetitions at real places.
The two minima agree and can be attained together.
\[
\begin{array}{lc}
\toprule
\text{Condition}&\text{Minimum}\\
\midrule
E\subseteq C_0,\quad\text{all }m_v\text{ even}&2\\
E\subseteq C_0,\quad\text{some }m_v\text{ odd}&3\\
E\subseteq C_0(i),\quad E\nsubseteq C_0&4\\
E\nsubseteq C_0(i)&\text{no source}\\
\bottomrule
\end{array}
\]

\begin{proof}
Pass to a common normal field \(N\) containing \(\Omega,C\)
with connected joint monodromy. The corresponding groups defined
on \(N\) map onto \(H,H^+\), since the generators lift and
\(i\in\Omega\). Use these lifts in the proof.
Conjugate the source so that a constituent \(U\) on restriction
to \(N\) sees \(j\). Each constituent has the same weight \(w\) by (W) at good
primes, and its labels are a submultiset of the restricted
source list. At any embedding \(g\) over a zero gap the
Hodge grading centralizes \(j\). Each occurring label space of \(U\) there
has dimension at least two. Hence \(g|_C\) is real, so
\(g^{-1}cg\) fixes \(C\).

An even product \(h\) of the indicated conjugations acts trivially
on the maximal CM subfield of \(N\). Thus \(U^h\) is a constituent
of the same restriction with the same lists by (R). Regularity at
a complex place forces \(U^h\simeq U\). If \(hj\ne j\), the
constituent sees two ideals with equal gaps there, since \(h\)
fixes \(B\). That gap must be positive. In the two nontrivial
\(\mathfrak{sl}_2\) modules, lower a highest weight by one step
in either factor, fixing the other weights. Both steps subtract
the same gap, giving independent vectors of equal label.
This contradicts regularity. Thus \(H^+\) fixes \(E\) pointwise.

If a generator \(\delta\) moves \(j\), then \(U^\delta\) sees
\(\delta j\). The two ideals cannot act on the same constituent
by the same lowering argument. Thus the rank is at least four.
At the zero defining \(\delta\) the two constituents each have
all labels repeated. If repetitions are confined to the middle,
there are at least four middle labels.

Suppose instead that the rank is two, or that repetitions occur
only in the middle with multiplicity at most two. Then \(U\)
has dimension two, with both labels \(w/2\) at a zero, using
symmetry at the real lift in the rank-two case. In particular
\(w\) is even. Conjugation at this lift preserves \(U\), since a
second constituent would give four middle labels. It acts by
the CM involution on the maximal CM subfield. Hence (R) gives
symmetry about \(w/2\) everywhere on \(U\). Its label difference
is \(m_v\), since it uses the standard module on \(j\).
All these differences are therefore even.

For equality use the two-space \(P\) over \(E'=EB'\)
constructed above. Choose \(\alpha\in B\) positive at all zeros
and negative at some positive gap. Set
\[
                  C=C_0B'(\sqrt\alpha),\qquad L=C(i).
\]
Every lift of a zero to \(C\) is real, and \(C\) has a complex
place. If \(E\subseteq C_0\), use \(P|_C\) at weight zero in the
even case and \(A_j|_C\) in the odd case. The latter has lists
\((-m_v,0,m_v)\). Both remain simple.

If \(E\subseteq C_0(i)\), then \(E'\subseteq L\).
On \(B(i)\) choose the CM type selected by \(i\) and use the ray
construction of \S\ref{w45:hilbert} with exponents \(k_v=0\)
at the zeros and \(k_v>m_v\), \(k_v\equiv m_v\bmod 2\),
elsewhere. Pull back the unitary line to \(L\) and twist
\(P|_L\) by it. We obtain a geometric simple of weight zero
with labels \((k_v\pm m_v)/2\) on the chosen side and their
negatives on the other. Induce to \(C\). The conjugate lists
differ at a positive gap, so the induction is simple.
It sees \(j\), has distinct labels at every positive gap
and four zero labels elsewhere.
\end{proof}

If we allow other repetitions, taking \(k_v=2\) at the zeros
in the last construction gives \(1,1,-1,-1\) there. This
attains largest multiplicity two, but repeats a real discrete
index. Thus the separated angular criterion for generic
unitarity is available on a geometric source of this kind
precisely in the first row of the table. There the two real
signs at a zero are opposite by Lemma~\ref{w45:signs}.
The table concerns the existence of witnesses for a given
ideal. We still need a positive enumeration or an effective
spectral gap to use such witnesses on arbitrary strings.

\medskip\noindent\textbf{The cost of using only real places.}
We can instead let the source field vary among totally real
fields, still without a polarization condition. Put \(n=[E:B]\).
Let \(D_0\) be the maximal totally real subfield of \(\Omega\).
The group \(\Gamma=\operatorname{Gal}(\Omega/D_0)\) is generated
by all conjugates of complex conjugation. Its orbit on \(j\)
has size \(n\), since \(D_0\) is normal over \(\mathbf Q\) and
\(D_0\cap E=B\). Call a partition of this orbit into pairs
a matching if \(\Gamma\) preserves the partition.

The least source rank is \(2n\) if all gaps are even, if \(E\)
contains a CM field, or if a matching exists. In all other cases
the least rank is \(3n\).

\begin{proof}
Conjugate the source so that a constituent sees \(j\).
On a common normal field \(N\) as above, the group generated
by complex conjugations fixes the source field and maps onto
\(\Gamma\). Each orbit ideal occurs in the same number \(a\)
of constituents on restriction, counting multiplicities.
A constituent using \(s>0\) orbit ideals has dimension at least
\(2^s\ge2s\). Thus the rank is at least \(2an\).
Below \(3n\) we must have \(a=1\). The nonempty supports
partition the orbit transitively, so all have size \(s\)
and the common constituent dimension is less than \(3s\).
This forces \(s=1,2,3\) and the tensor of \(s\) standard
two-spaces, up to scalar action. Indeed \(2^s\ge3s\)
for \(s\ge4\), and enlarging one standard factor costs at
least \(3\cdot2^{s-1}\). If \(s=2\) we have a matching.

Suppose \(s\) is odd and \(E\) contains no CM field.
Write \(D_N\) for the maximal totally real subfield of \(N\).
Both \(D_N\) and \(D_N(i)\) meet \(E\) in \(B\).
By normality there is an automorphism of \(N\) fixing
\(D_N E\) and conjugating \(i\). It preserves the unique
constituent using \(j\), so (R) gives symmetry about \(w/2\)
on that constituent. The gaps are identical on the whole
orbit. At a zero the list is scalar, so \(w\) is even.
At every embedding the largest label is \(w/2+s m_v/2\)
by the standard tensor description. All gaps are therefore
even.

For attainment, ordinary induction of \(A_j\) from \(E\)
to \(B\) always gives \(3n\). If all gaps are even, induce
\(P\) from \(E'\) to \(B'\) for rank \(2n\). If \(E\)
contains a CM field, take its maximal one, with real subfield
\(B\). Before induction twist \(P\) by the pullback of a
unitary line of exponents \(m_v\) on the chosen CM type.
This gives integral lists at weight zero.

Finally, given a matching, enlarge the totally real \(B'\)
to contain \(D_0\). Since \(\Omega\cap B'=D_0\),
the induced action on the orbit is still \(\Gamma\).
Let \(C\) be the fixed field in \(\Omega B'\) of the
stabilizer of the pair containing \(j\) under
\(\operatorname{Gal}(\Omega B'/B')\). Then
\([E':C]=2\) and \([C:B']=n/2\).
On the compact groups, tensor induction of \(P\) from \(E^\prime\) to \(C\) has trivial radii and
angular exponents \(\{\pm m_v\pm m_v\}\) with independent
signs, by restriction to the complex Weil subgroup.
This gives a geometric four-space at weight zero.
Induce ordinarily to \(B'\) for rank \(2n\).
In each construction the connected summands are simple
with distinct supports permuted transitively, giving simplicity.
We have not required the invariant symmetric form over
\(\mathbf Q\) of \S\ref{w45:pairrank}.
\end{proof}

\medskip\noindent\textbf{The least multiplicity over totally real fields.}
Continue to allow arbitrary repetitions and no polarization.
Let \(E_0\) be the maximal CM subfield of \(E\) if one exists,
and \(B\) otherwise. Put \(u=[E:E_0]\).
Among the totally real sources the least possible largest
label multiplicity is \(2u\). The least rank attaining it is
as follows.
\[
\begin{array}{@{}lcc@{}}
\toprule
\text{Condition}&\text{Multiplicity}&\text{Rank attaining it}\\
\midrule
E_0\ne B & n & 2n\\
E_0=B,\ \text{all gaps even or a matching exists} & 2n & 2n\\
E_0=B,\ \text{an odd gap and no matching} & 2n & 4n\\
\bottomrule
\end{array}
\]

\begin{proof}
Take a common normal field \(N\) as above and write \(M=D_N(i)\).
Conjugate the source so a constituent \(U\) on restriction
sees \(j\). The subgroup fixing \(M\) fixes the source field
and moves \(j\) through \(u\) ideals, since \(E\cap M=E_0\)
and \(M\) is normal. All these ideals have the same gaps.
Choose a label of \(U\) at an embedding above a zero gap.
Every translate of \(U\) by this subgroup has the same label
there by (R). A translate using \(s\) of the \(u\) ideals
contributes at least \(2^s\ge2s\) copies of that label,
since the grading centralizes those ideals.
Summing over distinct translates gives the bound \(2u\).

For attainment put \(F_1=B'E_0\) if \(E_0\ne B\), and \(F_1=B'(i)\)
otherwise. Then \(F_1/B'\) is CM quadratic. Put \(L=E'F_1=EF_1\).
Enlarging \(N\) as needed, we have \(E_0\subseteq F_1\subseteq M\),
so
\[
             u=[EM:M]\le [EF_1:F_1]\le [E:E_0]=u .
\]
For each embedding of \(B'\) restricting to \(v\) on \(B\), assign
\(m_v+2\) to the lift in a chosen CM type of \(F_1\) and its
negative to the conjugate lift. Take the corresponding unitary line.
Twist \(P|_L\) by its pullback. The exponents are even
and the radii trivial, giving a geometric two-space at weight
zero. Induce to \(B'\). Each embedding of \(B'\) has \(u\)
lifts of each orientation. The lists therefore consist of
\(u\) copies of
\[
                  1,\quad m_v+1,\quad -1,\quad -m_v-1 .
\]
At a zero each of the two labels occurs \(2u\) times.

The induction is simple. On common restriction the blocks
stay simple and different embeddings of \(E'\) use distinct
ideals. If \([L:E']=2\), the two blocks over the same embedding
of \(E'\) have opposite orientations and hence disjoint lists.
Thus all blocks are distinct and permuted transitively.
This gives rank \(4u\), equal to \(2n\) in the first row.
In the second row the preceding rank-\(2n\) construction
already attains the multiplicity bound by dimension.

In the last row suppose the rank is less than \(4n\).
The preceding estimate \(2an\) forces \(a=1\).
The supports in the orbit again partition it transitively,
now with constituent dimension less than \(4s\).
Hence \(s\le3\), and \(s=2\) would give a matching.
For \(s=3\) only three standard modules tensored together
are possible, since enlarging one gives dimension at least
twelve. For \(s=1\) only the two-space and the three-space
are possible. The odd tensors of standard modules are excluded
by the preceding symmetry argument at the odd gap.
Thus the \(n\) constituents using the orbit are three-spaces,
each with a scalar list at the zero. As \(u=n\), the subgroup
fixing \(M\) acts transitively on these constituents and
preserves their lists. The same label therefore occurs at
least \(3n\) times. This proves the last rank assertion.
\end{proof}

\clearpage
\hypertarget{w45adjoints}{}
\pdfbookmark[3]{Singular adjoints and the real signs}{km45adjoints}
\noindent\textbf{Which adjoints does the bracket detect?}
Retain the hypotheses of the preceding source test, the compact
compatibilities in the bracket argument and the simultaneous
real-sign formula. For each simple ideal of the connected
monodromy of the rational induction, let \(E\) be its stabilizer
field and \(A\) the action on that ideal over \(E\), as for
type \(A_1\) above. For every Lie type the representation \(A\) is geometric of weight
zero, by the inclusion into the endomorphisms and the finite
determinant. It stays simple on finite restriction, since the
connected image is the inner automorphism group. For totally
real \(E\) write \(d_v\) for the multiplicity of the zero
label at \(v\). We may extend the list of trials by testing the condition
\[
       E\ \text{totally real},\qquad
       \operatorname{tr} A(c_v)=-d_v\quad(v\mid\infty).
\]
Equivalently one can read the signs from the genuine class
by local recovery. Indeed the paired nonzero angular spaces
contribute trace zero and the zero space has dimension \(d_v\).
The displayed test says precisely that all its lines have
negative sign.

To see why the invariant tests always hold on these adjoints,
we give the Lie algebra calculation. On a compact real form
\(\mathfrak g\) of a complex simple Lie algebra use the negative
Killing form and an orthonormal basis \(e_i\). Write
\(b_0:\Lambda^2\mathfrak g\longrightarrow\mathfrak g\) for the
bracket. The positive Casimir is \(1\) on \(\mathfrak g\),
by the definition of the metric. On the exterior square it is
\(2-2b_0^*b_0\). In fact the cross operator
\(\sum_i\operatorname{ad}e_i\otimes\operatorname{ad}e_i\)
on this square has matrix entries
\[
 \langle[x,z],[y,u]\rangle-\langle[x,u],[y,z]\rangle
       =\langle[x,y],[z,u]\rangle
\]
on \(x\wedge y,z\wedge u\), by Jacobi. Thus the kernel of
\(b_0\) contains no adjoint summand. After complexification
the adjoint occurs just once, since \(b_0\) is onto.

If an alternating four-tensor is invariant, contracting its
first pair by \(b_0\) gives a multiple of the tensor of \(b_0^*\)
by this multiplicity. The multiple is zero. Indeed the pairing
with \(b_0^*\) pairs the original tensor with
\(\langle[x,y],[z,u]\rangle\), whose full alternation is zero
by Jacobi. The same holds for every pair. Hence on this tensor
all pairwise cross operators vanish. The total Casimir acts by
\(4\), and invariance forces the tensor to vanish. Conversely
the Killing form and the three-form obtained by pairing the
bracket with it are preserved even by outer automorphisms.
This proves the three invariant tests on \(A\). They transfer
by (R) and tensor compatibility. Equivalently, the good polynomials determine the dimensions
of the invariant spaces in these symmetric and exterior powers.

Enumerate the centered cusps over all totally real fields.
Retain the classes passing the bracket and sign tests with
even angular exponents. The bracket argument proves that they
are algebraic at weight zero, so by (R) they give genuine
sources. We can take label and conductor bounds from their
recovered local data and apply the code theorem. The resulting
list contains every adjoint needed for the added trial. Each
such adjoint itself supplies the required ideal upon common
restriction. Thus the tensor, determinant and root argument
applies unchanged. For the bounded decision we test the new
alternative on the genuine decoded system, including on every
candidate before a positive match. We decide the conjunction
of validity and success of the enlarged list of trials. This
does not require that every class passing the analytic tests
be an adjoint of an ideal on the given input.

\medskip\noindent\textbf{The criterion for connected adjoint images.}
Suppose \(E\) is totally real, the full algebraic image of
\(A\) is connected and the Weyl group contains \(-1\).
Then the trial always succeeds if the zero Hodge label has
multiplicity precisely the Lie rank \(q_0\) at every embedding.
Connectedness here is automatic for a simple Lie algebra without
outer automorphisms. In particular the assertion applies to
\(B_\ell,C_\ell,G_2,F_4,E_7,E_8\) and \(A_1\). In the exceptional
cases one sees inversion in the dihedral Weyl group of \(G_2\),
the coordinate reflections of \(F_4\), the full rank
\(D_6+A_1\) subsystem of \(E_7\) and the \(D_8\) subsystem of
\(E_8\), respectively.

To see this without assuming identification of the two
monodromy groups, let \(G\) be the compact image on \(W\)
and \(\mathfrak g\) the complex Lie algebra given by the
bracket. The identity component \(G^\circ\) acts irreducibly,
since its inverse image contains a field subgroup and \(A\)
stays simple on finite restriction. Thus \(\mathfrak g\) is
simple, since connected automorphisms preserve its simple
ideals. Moreover the complexified Lie algebra of \(G^\circ\)
injects into \(\operatorname{ad}\mathfrak g\), since the image
is unitary for a positive Hermitian form. Its image is nonzero
and \(G^\circ\)-invariant, so is the whole adjoint algebra.
In fact \(G=G^\circ\). Otherwise a nontrivial simple of the
finite component group occurs in a tensor word in the faithful
\(W\) and its dual by Peter--Weyl~\cite{w30:origPeterWeyl1927}. The invariant dimension of
this word increases on restriction to \(G^\circ\). Such a
restriction is realized by a finite extension, whereas
connectedness of the algebraic image makes the corresponding
increase impossible by (R).

For clarity we recover rank and inversion directly from the
invariant dimensions. For the inner group of a simple Lie
algebra of rank \(q\), the dimension of the space of invariant
polynomials on the algebra of degree at most \(N\) has order
\(N^q\). Restriction to a Cartan is injective by density of
regular semisimple elements, giving the upper bound. The
traces of positive powers of \(\operatorname{ad}x\) up to
the dimension determine the multiset of root values on the
Cartan by Newton's identities. Therefore every root coordinate
is algebraic over their field, and the roots span. Choose
\(q\) algebraically independent traces and use their monomials
for the lower bound. The same calculation holds for a compact
form acting on the complex algebra by complexification of its
Lie algebra. Thus equality of the symmetric invariant dimensions
gives rank \(q_0\) on the compact side.

Inversion in the original Weyl group makes every odd-degree
homogeneous invariant vanish by restriction to the Cartan.
Hence the same holds on \(\mathfrak g\). On the compact real
form invariant polynomials separate compact orbits by polynomial
approximation and averaging. Real homogeneous invariants there
extend to complex ones. Thus every element is conjugate to
its negative, and on a fixed maximal torus algebra some Weyl
element sends each vector to its negative. A finite union of
proper linear subspaces cannot cover that algebra, so \(-1\)
itself is a Weyl element.

The angular generator at a real place is regular, since its
centralizer in \(\mathfrak g\) has dimension \(q_0\).
The Weil element \(j\) normalizes this Cartan and takes the
generator to its negative. A regular vector has trivial Weyl
stabilizer, so \(j\) acts by \(-1\) on the full Cartan.
This proves the trial.

Conversely, retain connectedness and suppose the trial succeeds.
The element \(j\) acts by minus the identity on the angular
centralizer. It both fixes and negates each bracket there.
Thus the centralizer is abelian, hence a Cartan, since it
contains one. We recover \(d_v=q_0\) and Weyl inversion on
the compact side. Vanishing of odd invariants transfers back
to the arithmetic Lie algebra. Applying the same compact
real form argument there proves Weyl inversion on that side
as well.

\par\medskip
\hypertarget{w45diagram}{}
\pdfbookmark[3]{Opposition and the remaining real directions}{km45diagram}
\noindent\textbf{Opposition and the remaining real directions.}
We can drop connectedness of the full image and count the
directions left by the sign test. Keep the simultaneous comparisons
above for every choice of coefficient embedding. Let \(E\) have
a real place, and take a geometric adjoint \(A\) as above.
Write \(q_0\) for its Lie rank, \(w_0\) for the longest Weyl
element, and \(\omega=-w_0\) for opposition. At each real place
\(v\) let \(\sigma_v\) be the diagram action of \(A(c_v)\).
As above, \(d_v\) is the multiplicity of the zero label at \(v\).
On the real span of the coroots put
\[
 p_v=\operatorname{codim}\operatorname{Fix}(\omega\sigma_v),
 \qquad t_v=\operatorname{tr}A(c_v),\qquad b_v=(d_v+t_v)/2 .
\]
Thus \(b_v\) counts the lines of positive sign in the zero angular
space. We have
\[
 t_v\ge -q_0+2p_v,\qquad
 b_v\ge (d_v-q_0)/2+p_v .
\]
If the zero Hodge label has multiplicity \(q_0\) at even one
embedding, both formulas are equalities at \emph{every} real
place. In particular, over a totally real field the sign test
succeeds precisely when all Hodge cocharacters are regular
and \(\sigma_v=\omega\) at every real place.

\smallskip\noindent\emph{Transferring the diagram calculation.}
The compact Lie algebra constructed above is simple with full
inner identity component. That part of the proof used simplicity
after finite restriction alone. In the degree \(m\) homogeneous
polynomials on either adjoint, the invariants \(B_m\) of the
identity component are precisely the sum of the finite-image
constituents. Indeed any such constituent kills the connected
image, and the component quotient is finite. Their multiplicities
agree by tensor comparison, testing against the duals of finite
Galois simples. Thus the dimensions agree, giving equality of
the ranks by the preceding growth argument. The traces on \(B_m\)
of \(c_v\) and of the real Weil element \(j\) also agree, by
the comparison on finite representations.

For an involution \(s\) on either adjoint, allowing the identity,
write \(\sigma\) for its diagram action, \(W_0\) for the Weyl
group and \(\mathfrak t\) for a Cartan. Then
\[
 \sum_{m\ge0}(-z)^m\operatorname{tr}(s\mid B_m)
  =\frac{1}{|W_0|}\sum_{w\in W_0}
       \det(1+z w\sigma\mid\mathfrak t)^{-1}.
\]
Indeed restriction identifies the invariant polynomials with
the Weyl invariants. For surjectivity, powers of integral
weights span the homogeneous polynomials by interpolation.
Average over the Weyl group. Each orbit sum of powers is a
linear combination of restrictions of traces of powers in
highest weight modules. The highest orbit occurs once in the
weight list, and the other dominant weights are strictly lower,
giving finite induction. Inner automorphisms act trivially
on \(B_m\), so we may use a representative preserving the
Cartan and the positive roots. Weyl averaging on the symmetric
powers of the dual gives the formula, using a diagram-invariant
Weyl metric.

As \(z\) increases to one the summands have positive leading
coefficients by orthogonality. The pole order is the largest
dimension of a fixed space of \(-w\sigma\). This equals
\(\dim\operatorname{Fix}(\omega\sigma)\). Indeed move each
fixed vector into the closed dominant chamber. Its new Weyl
orbit is preserved by \(\omega\sigma\), which preserves that
chamber, so its unique dominant representative is fixed.
A finite union of Weyl translates of this latter space cannot
contain a larger linear subspace. The reverse bound uses
\(w=w_0\). Thus the maximum on the compact side is
\(q_0-p_v\), without any identification of the two root systems.

\smallskip\noindent\emph{Counting the signs.}
The angular exponents are even, so \(j\) acts by an involution.
Work on the compact real form furnished by the Lie algebra
of the inner image. Choose a maximal abelian subspace of the
negative eigenspace and extend it to a \(j\)-stable Cartan.
Indeed its centralizer is stable, and a commuting eigenvector
outside the span can be added until we reach a Cartan. The
negative dimension \(a\) there is at most \(q_0-p_v\).
Each root fixed by \(j\) has scalar \(+1\) on its root space.
Otherwise its compact root plane would supply a further negative
vector commuting with the chosen subspace, since a fixed root
vanishes on that subspace. Exchanged root spaces contribute
zero trace. Thus \(t_v\ge q_0-2a\), giving both bounds.

Now send the specified regular embedding to \(v\) as in
Lemma~\ref{w45:signs}. The angular generator is regular, and
\(j\) sends its open chamber to the opposite chamber. On this
Cartan the action is \(w_0\sigma\) in the compact root data.
No root is fixed, and the negative dimension is exactly the
pole order above. This gives equality for \(t_v\), independently
of the comparison. Returning to the original comparison gives
the formula for \(b_v\).

In type \(E_6\) opposition is the nontrivial diagram symmetry.
Indeed the Cartan determinant is three, and inversion acts
nontrivially on the weight lattice modulo the roots, whereas
the Weyl group acts trivially. The symmetry exchanges two
pairs of nodes. With one regular embedding, \(t_v=-6\) for
the nontrivial component and \(t_v=-2\) for the inner component.
Thus a regular adjoint over a totally real field passes the
test exactly when the quadratic diagram character is totally odd.
Here we assume the adjoint is given. The calculation makes
no assertion of automorphic occurrence for an exceptional group.

This case can distinguish the trials already at a single
regular cocharacter. Suppose that at some embedding all
simple roots have value one on the dominant Hodge cocharacter
\(\rho^\vee\). On a diagram of type \(D\) or \(E\) every
nontrivial simple module then has a repeated label and width
at least two. Indeed start at a node where the highest weight
is positive and follow the simple path to a trivalent node,
including both endpoints. Apply each corresponding lowering
operator in order to a highest vector. After the first step
each new coroot has positive value on the current weight,
since its predecessor has been lowered. The rank-one strings
therefore keep each vector nonzero. At the trivalent node
we can continue in either of two unused directions. The two
resulting weights differ but give the same label, at least
two below the highest. This works equally for the label
differences used in the fundamental-module trials.

For \(E_6\) the prescribed real data are locally consistent.
Use \((2\rho^\vee)(z/|z|)\) on \(\mathbf C^\times\) in the
adjoint torus and send \(j\) to the involution negating the
Cartan and exchanging \(e_i,f_i\) with \(-f_i,-e_i\) on
simple generators. It preserves the defining relations
and the compact form. It inverts the circle and squares
to the image of \(-1\), which is trivial. This gives a
local parameter passing the sign test. Global realization
remains a separate question.

\smallskip\noindent\emph{Local scope.}
The number \(b_v\) is the real dimension of the compact Lie
algebra fixed by the circle and \(j\). Each vector \(X\) there
gives a local radial action \(u\mapsto\exp(u\operatorname{ad}X)\)
in logarithmic coordinates. It preserves the Weil relations
and leaves the angular and sign data unchanged in every tensor
construction. For \(X\ne0\) the action is nontrivial, and we
can scale \(X\) arbitrarily close to zero. Thus these discrete
local data alone cannot remove a positive \(b_v\). We make no
claim that such variations extend to global cusps.

\medskip\noindent\textbf{Two singular families.}
For types \(F_4\) and \(E_8\), adjoints satisfying this criterion have
ranks \(52,248\) with zero multiplicities \(4,8\), respectively.
These Lie types illustrate a restriction of the earlier trials.
In either type every nontrivial simple module has a repeated
torus weight. To check this, number the simple roots by
increasing lexicographic order in the usual coordinate models
with lexicographically positive roots. Use coordinate roots,
signed pairs and all signed half-sums for \(F_4\), and signed
pairs and half-sums with evenly many minus signs for \(E_8\).
The following positive root pairs are given in simple-root
coordinates, one digit per coefficient:
\[
\begin{array}{ccc}
\toprule
\text{Type}&\beta&\gamma\\ \midrule
 F_4&2110&2212\\
 F_4&0001&3211\\
 E_8&11111111&32543211\\ \bottomrule
\end{array}
\]
In each pair both Cartan integers are \(-1\), and the
difference is not a root. Every node lies in the common
support of some pair. For a nonzero dominant highest weight
\(\eta\) choose such a pair through a node where it is
positive, so \(a=\eta(\beta^\vee)\) and
\(b=\eta(\gamma^\vee)\) are positive. On a highest vector \(v\)
the vectors \(f_\beta f_\gamma v,f_\gamma f_\beta v\) are
independent. Applying the two raising operators gives coefficient
rows \((a+1,a)\) and \((b,b+1)\) on \(f_\gamma v,f_\beta v\),
of determinant \(a+b+1\). The repeated weight remains repeated
on every circle. Moreover on a regular dominant Hodge
cocharacter every positive root has integral value at least
one. The highest weight and this repeated weight therefore
differ in value by at least two. Thus neither the regular nor
the width-one trial can see these factors under the stated
hypothesis. This comparison of criteria makes no existence
assertion for a prescribed monodromy group.

\medskip\noindent\textbf{The remaining lower bounds.}
Under (W) and (R), Theorem~\ref{w45:regular-systems}
supplies the regular list in Theorem~\ref{w45:decision}. The scalar list comes separately
from Lemma~\ref{w45:scalar}. For a grid summand use the
arithmetic bounds in the reverse direction of
Theorem~\ref{w45:grid-iff}, retaining scalar simples of weight
\(t\) with \(|2h-t|\le M\). Compute their level and type
dimensions as there. In the sum of \S\ref{w45:one-sequence}
we can thus subtract both contributions, counting rank one
only once. Each remaining summand still has the upper test,
since we can impose any finite union of the prescribed tuples.
Over a totally real field we may also subtract the
contributions detected by duality for a fixed finite-order
twist and, under the compact comparison hypotheses,
by the invariant bracket.
We compare their genuine classes before subtraction to avoid
counting any overlap twice. At a zero gap on a mixed
\(A_1\) adjoint the angular centralizer is nonabelian, so the
bracket sign condition cannot hold there.
The remaining lower test concerns simples with a repeated
entry somewhere and a distinct pair somewhere, possibly at
the same embedding.
The coefficient argument stops precisely at a repetition,
since a dominant integral highest weight plus the half-sum
of positive roots is strictly decreasing.

Under the stronger simultaneous compact comparison we can
move the question to the \hyperlink{w45defect}{rational
adjoint test}. The determinant searches then account for the
connected center. What remains is to bound positive values of
\(B(J)\) on the specified singular classes. The local directions
counted \hyperlink{w45diagram}{above} explain why the
angular data and the real signs alone can leave this question
open.

\medskip\noindent\textbf{Reading the two rank-four parameters.}
We first describe the local freedom in the
\hyperlink{w45four}{two rank-four tests}. Keep the compact
comparison there and put \(a=k/2\). A real Weil block of
index \(k\) has entries \(\pm a+\mathrm i u\) since \(j\)
commutes with the radius. In the repeated shape the two
blocks have opposite shifts by centering. In the mixed shape
the two lines have shifts \(\mathrm i(-u+v),\mathrm i(-u-v)\).
Multiplication gives
\[
\begin{array}{c|ccc}
 & B(W)&e_3(x)&e_4(x)\\ \hline
 \text{repeated}&4u^2&0&(a^2+u^2)^2\\
 \text{mixed}&4u^2+2v^2&2\mathrm i u(a^2+v^2)&
 (a^2+u^2)(u^2-v^2).
\end{array}
\]
Thus in the mixed case we need both coefficients for this
test in general. The quartic vanishes also at \(v=u\ne0\).

In mixed type \(C_2\) the discrete block pairs nondegenerately
with itself, since neither nonzero angular space can pair with
a line. Its determinant is the multiplier \(\mu\), trivial
on the radius and of sign \((-1)^{k+1}=-1\).
Consequently \(u=0\) and the lines have opposite signs.
Now \(-e_4(x)/a^2=B(W)/2=v^2\).
The primitive exterior square, obtained by deleting the
trivial line from \(\bigwedge^2W\otimes\mu^{-1}\), has two
blocks of index \(k\) and shifts \(\pm\mathrm i v\), and one
trivial line. Indeed the two exterior determinants each
give a trivial line and the cross terms give the blocks.
Its defect is \(4v^2\). This construction retains the same
unknown parameter. The local relations allow arbitrarily
small nonzero \(v\) with angular data and signs fixed.
The remaining separation question is global. Under additional
hypotheses we now give two witnesses, first for one repeated
sign and then for this mixed symplectic parameter.

\clearpage
\hypertarget{w45siegel}{}
\pdfbookmark[3]{A holomorphic test for one repeated shape}{km45siegel}
\noindent\textbf{A holomorphic test for one repeated shape.}
Retain the rank-four comparisons, the terminating census,
the effective local and tensor operations, (W) and (R)
at both auxiliary primes below, and bounded local Weil
parameters at \emph{all} places for centered cusps. We use
the compact comparison also in rank five for the primitive
exterior square. Add the
split \(\mathrm{GSpin}_5=\mathrm{GSp}_4\) packet theorems of
Gee and Ta\"ibi \cite[Theorems 3.1.1 and 7.4.1]{w45:GTpacket},
with the trace-formula dependencies discussed in their introduction.
We first explain the test given the full principal-level
holomorphic cusp spaces and normalized spherical operators.
We then \hyperlink{w45witness}{remove this computational hypothesis}
by bounding the dimension and searching for one section.

Suppose the derived type is \(C_2\), \(k>0\), the angular list is
\((-k,-k,k,k)\) and the multiplier satisfies
\(\mu(j)=(-1)^{k+1}\). We recover \(\mu\) from the unique
line quotient of \(\bigwedge^2W\) and read its sign by local
inversion. Under these hypotheses we can decide whether
\(B(W)=0\).
Indeed \(\bigwedge^2W\otimes\mu^{-1}\) is the sum of the
trivial line and a simple five-dimensional module. Thus the
incomplete twisted exterior-square function has a pole at one
by nonvanishing of the standard function of the latter cusp.
This is general type in \cite[Remark 6.1.4(a)]{w45:GTpacket},
with trivial global component group.

At zero shift the two spin blocks have index \(k\).
With the stated multiplier the real packet contains the
holomorphic limit of weight \((k+1,2)\)
\cite[\S\S2.1.2--2.2]{w45:Weisslow}.
The multiplicity formula gives discrete occurrence with this
member and spherical choices almost everywhere. Temperedness
excludes the residual spectrum \cite[p.~599]{w45:Sor}. Thus a holomorphic cusp occurs
at some principal level \(M\) divisible by six.

Conversely interleave searches over the levels, keeping all multiplier
components. We use holomorphic cusp spaces as sections of
\(\operatorname{Sym}^{k-1}\mathbb E\otimes\det(\mathbb E)^2\)
for the Hodge bundle \(\mathbb E\). The lowest weight equations identify
the holomorphic vectors \cite[\S5.1]{w45:PSS}.
Twisting by the characters of the finite similitude quotient
separates the principal components by orthogonality. A normal projective model
with boundary of codimension two permits Hartogs extension of
the reflexive sheaf and projective coherent cohomology
\cite[Definition--Propositions~6.4 and 6.6]{w45:LF}. For the Hilbert
scheme step see \cite[Lemma~8.23]{w45:PTV}. On the
diagonal elliptic products test constant terms at all markings.
The semidefinite Fourier indices with last diagonal entry zero
are supported on the first axis. Integral changes of basis
reach all rank-one indices. This gives the cusp condition.
Polarized isogeny sums give the spherical matrices.

For each eigensystem write the global parameter as
\(\boxplus_i\pi_i[d_i]\). We need the spin formula at every
\(p\nmid M\). In all types of Remark~6.1.4 of
\cite{w45:GTpacket} except (d)
the image \(s_\psi\) of the Arthur minus one is central.
Apply the twisted unit fundamental lemma and the first local
character identity. The positive count of spherical vectors
forces a nonzero twisted hyperspecial trace on the linear side.
In (d) use the second identity with \(s=s_\psi\), so the left
signs again all equal one. The ordinary unit transfers to the
split quotient of two general linear groups of rank two by
the antidiagonal scalar torus. Its singleton has a spherical
vector, so both linear blocks are unramified. Thus in every
case the constituent parameters are unramified, including
zero monodromy, and the spherical formula applies
\cite[Theorem 2.3.3 and Remark 2.4.6]{w45:GTpacket}.
Require all spin roots at one good prime to have modulus one.
Temperedness of the \(\pi_i\) excludes exactly the strings
with \(d_i>1\). The remaining transfers are centered cusps
of rank four or sums of two rank-two cusps. The real packet
then forces zero shifts and labels \(0,k\) in weight \(k\).

\clearpage
\noindent\textbf{From a finite space to a finite conductor bound.}
Let \(D>0\) bound the dimension of an invariant space over \(F\)
containing the cusp space after base change. The centered matrices
are defined over \(F(\sqrt p)\) at a good prime. By (R) the trace
at \(p\nmid M\ell\) is \(p^{k/2}\sum_\alpha\alpha^{-1}\),
with \(\alpha\) the spin roots. By normalized Satake inversion
this is an eigenvalue of one spherical operator over
\(F(\sqrt p)\), so its degree is at most \(m=2D[F:\mathbf Q]\).
Reduce a stable lattice at \(\ell=5,7\) in turn and semisimplify.
By Chebotarev all residual traces belong to the union of the
fields of orders \(\ell^i\), \(1\le i\le m\).
The image has order at most \((\sum_{i=1}^m\ell^i)^{16}\).
Indeed its span is a product of matrix algebras and the trace
pairing on each is multiplied by a multiplicity at most four,
invertible modulo \(\ell\). Traces against a basis of at most
sixteen image elements therefore separate the image.

The kernel in the original matrix image is pro-\(\ell\),
by reduction followed by passage to triangular blocks.
At \(p\mid M\) choose \(\ell\ne p\). The finite quotient
detects the positive ramification groups, since they are
pro-\(p\). Put \(N=(\sum_{i=1}^m\ell^i)^{16}\).
For the corresponding local extension let \(e=|G_0|\le N\).
The different estimate from the Eisenstein derivative gives
\(\sum_{i\ge1}(|G_i|-1)\le e\,v_p(e)\). Up to the last
positive lower break \(t\) every group has at least \(p\)
elements. Taking \(t=0\) in the tame case, the upper break
is bounded by
\[
 \frac1e\sum_{i=1}^t|G_i|\le
 \frac p{p-1}v_p(e)\le \frac p{p-1}\lfloor\log_p N\rfloor .
\]
Including the tame and monodromy term, we can take
\(\lceil4(1+\frac p{p-1}\lfloor\log_p N\rfloor)\rceil\)
for the conductor exponent, also at \(p=2\).

With these conductor bounds the terminating census
covers every possible transfer. Separate its finitely many
distinct unordered lists at finitely many good primes by
strong multiplicity one. Avoid also the ramification of every
extra list. Exact simultaneous tests of all spin coefficients
at those primes and the modulus test identify the actual lists,
even if the census includes extra classes. Indeed a joint eigenspace
for these tests decomposes under the full commuting normal
spherical algebra. Every constituent passing the filter has
a transfer in the census and the tests force the same list
for each of them. A singleton matching
\(W\) gives the positive test. Run it against strict detection
of \(B(W)>0\). We treat the mixed symplectic shape
\hyperlink{w45mixedwitness}{below}. This argument leaves the opposite
sign and type \(A_3\) open.

Under these extra hypotheses we may therefore delete this
one sign from the repeated symplectic case in the rank-four
criterion. On a bounded census we decide the zeros there
and approximate the remaining positive defects until we
obtain a common positive rational lower bound.

\clearpage
\hypertarget{w45witness}{}
\pdfbookmark[3]{A single holomorphic witness}{km45witness}
\noindent\textbf{A single holomorphic witness.}
We can dispense with the computation of full cusp spaces.
We first bound the dimension of the entire holomorphic space,
including its noncuspidal part. This gives a conductor bound
before we find any sections. We then search for a single
algebraic cusp section satisfying finitely many equations.

Let \(M\) be a positive multiple of six. On one principal
component take a nonzero holomorphic Siegel form \(f\) for
\(\Gamma(M)\subset\mathrm{Sp}_4(\mathbf Z)\) of weight
\(\rho=\operatorname{Sym}^{a}\otimes\det^b\), with \(a,b\ge0\).
Write \(\tau,\omega\) for the diagonal entries of the period
matrix and \(z\) for its off-diagonal entry. Among all integral
symplectic translates take the least order \(m\) along \(z=0\)
and the least Fourier exponent \(r\) in the variable \(\omega\).
The translates form a finite set. By Koecher's principle all
indices are positive semidefinite, so
\(r\in M^{-1}\mathbf Z_{\ge0}\). We claim
\[
                m\le 2r,\qquad 24r\le a+2b+2m .
\]

Choose a translate attaining \(r\) and let \(\phi_r(\tau,z)\)
be its Fourier--Jacobi coefficient. This is entire in \(z\)
for fixed \(\tau\), since we may take the Fourier integral
arbitrarily high in \(\operatorname{Im}\omega\) on compact sets.
The integral symplectic changes
\[
 (\tau,z,\omega)\mapsto
 (\tau,z+\lambda\tau+\nu,\omega+2\lambda z+\lambda^2\tau)
\]
have constant invertible weight matrices. For every pair of
integers \(\lambda,\nu\) the transformed form has order at
least \(m\) at \(z=0\). Taking the coefficient of exponent
\(r\) shows that \(\phi_r\) vanishes to order at least \(m\)
at \(\lambda\tau+\nu\), since the exponential factor is a unit.

For \(\lambda,\nu\in M\mathbf Z\) the changes preserve the
form. Their weight matrices are powers of one unipotent
matrix. Put them in lower triangular form and take the first
nonzero component of \(\phi_r\). Fix \(\tau\) where this
component \(h\) is not identically zero.

\bigskip
\noindent\textbf{The order of the diagonal jets.}
The scalar transformation laws are
\[
 h(z+M)=h(z),\qquad
 h(z+M\tau)=e^{-2\pi i r(2Mz+M^2\tau)}h(z).
\]
Integrate \(h'/h\) around a translated period parallelogram
with no zeros on its edges. The sides parallel to \(M\tau\)
cancel. The other two give \(4\pi i rM^2\), hence there are
\(2rM^2\) zeros with multiplicity. The points
\(\lambda\tau+\nu\) represent \(M^2\) classes modulo the
period lattice. This gives \(m\le 2r\), including \(r=0\).

Now choose a translate attaining \(m\). Its leading Taylor
coefficient has a nonzero component of elliptic weights
\[
 w_1=b+i+m,\qquad w_2=b+a-i+m,\qquad 0\le i\le a .
\]
Indeed, the two elliptic factors act on the normal coordinate
to first order by the product of their inverse automorphy
factors. Only the diagonal value of the weight matrix enters,
since all lower Taylor coefficients vanish. Each component is
therefore modular in each variable for the elliptic principal
subgroup of level \(M\).

At every elliptic cusp in either variable all exponents are at
least \(r\). Slashing in that variable gives the corresponding
Taylor coefficient of another translate. The interchange
of the two variables is also integral symplectic. Taking a
Taylor coefficient in \(z\) cannot lower a Fourier exponent.

Fix the other variable so the resulting function is nonzero.
Multiply over the elliptic cosets, of number \(L\), obtaining
a nonzero full-level elliptic form of weight \(Lw_i\) and
order at least \(Lr\), for \(i=1,2\) in turn. Thus
\(12r\le w_i\). Otherwise the twelfth power of this product
divided by \(\Delta^{Lw_i}\), with \(\Delta\) the elliptic
discriminant, would give a holomorphic function on the compact
modular curve vanishing at its cusp. Summing the inequalities
proves the second claim. In particular
\[
 12m\le24r\le a+2b+2m,\qquad
 m\le H:=\left\lfloor (a+2b)/10\right\rfloor .
\]

\clearpage
\noindent\textbf{A bound independent of a computed basis.}
Put \(E(w)=1+\lfloor M^4 w/12\rfloor\). The first \(E(w)\)
coefficients in \(\exp(2\pi i\tau/M)\) determine an elliptic
form of weight \(w\) at this level. Indeed, if they all vanish,
the \(M\) translations at infinity contribute total order
at least \(E(w)\) to the coset product. This exceeds
\(Lw/12\), since reduction of matrices gives \(L\le M^4\).
A form in two elliptic variables is therefore determined by
the corresponding rectangular array of coefficients.

Filter the Siegel space by order at least \(s\) along all
translated diagonals simultaneously. On the \(s\)-th successive
quotient the coefficients of \(z^s\) inject into the product
of spaces in two elliptic variables of the weights just
computed, with \(s\) in place of \(m\). The filtration ensures
that lower coefficients vanish. It ends at \(H+1\). There
are at most \(M^{16}\) symplectic cosets by reduction, and
\(\varphi(M)\) primitive values of the level pairing. Thus a
dimension bound on the full union of components is
\[
 D_*=\varphi(M)M^{16}\sum_{s=0}^H\sum_{i=0}^a
                   E(b+i+s)E(b+a-i+s).
\]
For \(a=k-1\), \(b=2\), orders through
\(\lfloor(k+3)/10\rfloor\) suffice. When \(1\le k\le6\)
the translated diagonal restrictions alone are injective.

Let \(F=\mathbf Q(\zeta_M)\). On the union \(U/F\) of the
fine moduli varieties take the Hodge bundle \(\mathbb E\).
The holomorphic space is the complexification of
\(\Gamma(U,\rho(\mathbb E))\). Indeed, on the normal projective
Satake compactification the boundary has codimension two
\cite[Definition--Propositions~6.4 and 6.6]{w45:LF}.
Take the double dual of a coherent extension. Analytically
this is locally a kernel between free sheaves, by presenting
its dual. Hartogs extension extends the entries and preserves
the equations. Projective comparison \cite{w45:GAGA} and flat
base change give the assertion. We use this compactification
only to prove existence.

\bigskip
\noindent\textbf{Presenting the open moduli variety.}
We explain how to find equations over algebraic numbers.
Use the Hilbert scheme with its universal family
\cite[Lemma~8.23]{w45:PTV}. Embed abelian surfaces by a
line bundle \(P\) of class six times the principal polarization.
Very ampleness and Riemann--Roch \cite{w45:MilneAV} give
the polynomial \(36t^2\) and ambient space \(\mathbf P^{35}\).
The Segre Hilbert polynomials of the addition graph and of
the graph of a polarized isogeny of multiplier \(c\) are
respectively
\[
               36^2\cdot3^2 t^4,\qquad 36(1+c)^2t^2 .
\]
For addition the polarization relative to the product has
diagonal entries two and off-diagonal entries one. Its determinant
three contributes the factor \(3^2\) in dimension two, as
one sees by rational diagonalization and pullback by integral
isogenies. For the second graph the target class pulls back
to \(c[P]\).

Select smooth connected surfaces with an origin and addition
graph satisfying the commutative group laws. A reduced graph
projecting bijectively on geometric points to its smooth
source gives an isomorphism by properness, normality and
characteristic zero. Require \(\lambda_P\) to kill the
six-torsion. Then it factors through multiplication by six
with positive symmetric principal quotient, since
\(\deg\lambda_P=36^2\). The factorization works also in smooth
families by descent along multiplication by six.

The kernel test asks whether translations by those points
preserve \(P\) up to isomorphism. A numerically trivial
line bundle on an abelian variety is trivial precisely when
it has a nonzero section. For isogenies check that the
pulled-back target bundle divided by \(P^c\) is translation
invariant. Test the marking on the \(M\)-torsion by the
commutator of translation lifts on \(P^{M/6}\), which gives
the Weil pairing up to inversion \cite[Ch.~XI]{w45:AVpair}. We keep every primitive
value. The lifts are isomorphisms of line bundles and are
computed by sections of their quotients. Their scalar choices
cancel in the commutator.

\clearpage
\noindent\textbf{From equations to Hecke tests.}
These tests are constructible by polynomial elimination.
For sections on projective fibres use graded resolutions
on the ambient projective space and the standard cohomology
of its twists. The resulting finite calculations hold on
constructible strata. Compute at a generic point, retain the
open where the denominators and leading terms specialize,
and repeat on the complement by Noetherian induction.

Enumerate smooth quasi-projective bases of pure dimension
three with finite charts for such families, checking smooth
proper families, marked polarized transitions and cocycles.
Test that each marked object in the bounded presentation
occurs at exactly one geometric base point. This uses the
multiplier-one graphs and quantifier elimination. The fine
moduli space gives such a presentation. For its family take
the cube of the pullback of the Poincar\'e bundle along the
graph of the principal polarization and trivialize the direct
image locally. Conversely, a successful family induces a
quasi-finite map to fine moduli bijective on geometric points.
Each component dominates a component by dimension and is
generically birational by characteristic zero. Zariski's main
theorem and smoothness of the target give an isomorphism.

Compute the Hodge bundle by pulling back relative differentials
along the origin. Enumerate regular sections on finite affine
charts by algebraic tuples, testing agreement on overlaps.
For a good prime \(p\) use lattice enlargement. After a central
change use right cosets of multiplier valuation \(-e\).
For \(c=p^e\) take the maximal isotropic kernels of order
\(c^2\) and prescribed elementary divisors, once per kernel.
The polarized quotient with transported marking is unique up
to unique marked isomorphism. Sum the differential pullbacks
using the bounded graphs. The torus map for a positive
similitude has differential \(c(CZ+D)^{-t}\), where \(Z\)
is the period matrix and \(C,D\) are the lower blocks. The
factor \(c^{-(a+2b)/2}\) therefore gives the centered slash
action. For the inverse central action include the induced
action on Hodge fibres under inverse marking change. Equality with a proposed scalar multiple is an
algebraic test on the generic points of the components.

\bigskip
\noindent\textbf{A plane curve test for cuspidality.}
Restrict a proposed section to products of elliptic curves
with all level markings. The product embeds by the external
product of the degree-six elliptic bundles. Use Weierstrass
equations, torsion bases and the bounded graphs to compute
the restrictions. As above, the semidefinite indices show
that we need just the constant terms in the second variable
on these products. Every rational boundary line is reached,
since a primitive vector extends to a symplectic basis.

Take a generic first elliptic curve over the algebraic
closure of \(\overline{\mathbf Q}(J_1)\), with invariant
\(J_1\) transcendental, and fix its differential. For each
component \(g\) of elliptic weight \(w\) in the second
variable write \(J\) for the second elliptic invariant.
Compute the constructible image of smooth marked second
curves with \(J\ne0\) under
\[
                 x=1/J,\qquad y=g^{12}/(J\Delta)^w .
\]
The second expression is independent of the second
differential. Take the closure in
\(\mathbf A^1\times\mathbf P^1\) by elimination. Require
every point over \(x=0\) to have \(y=0\).

Indeed, on the smooth complete elliptic level curves these
rational functions give a morphism to
\(\mathbf P^1\times\mathbf P^1\) with closed image. In the
first affine chart this image is precisely the closure just
computed. The points over zero come from cusps. There
\(J\Delta\) has nonzero constant term, since the orders of
the pole and zero cancel with the same cusp width. Thus the
test is exactly vanishing of the desired constant terms.
The generic test persists under all complex embeddings and
the transcendental first invariants are dense.

For complex sections we may instead impose this geometric
condition at every smooth complex first curve. The condition
is invariant under all automorphisms of \(\mathbf C\) over
\(\overline{\mathbf Q}\). Thus the cusp subspace has an
algebraic basis. Indeed, in an algebraic basis of the entire
space its unique reduced row echelon basis is fixed by every
such automorphism.

\clearpage
\noindent\textbf{Termination of the single-section search.}
Return to \(a=k-1\) and \(b=2\). The unnormalized
correspondences are defined over \(F\), since the finite
\'etale choices of kernels and transported markings commute
with base change. Their centered operators are therefore
defined over \(F(\sqrt p)\). This field suffices also for
normalized Satake inversion. For a prescribed invariant
polynomial the transform is triangular with nonzero diagonal
on the finite lower interval of each central degree. Its
entries can be computed from the finite cosets by Iwasawa
decomposition.

Consequently \(p^{k/2}\sum_\alpha\alpha^{-1}\) is an
eigenvalue of an operator over \(F(\sqrt p)\) on the entire
holomorphic space. In the preceding conductor argument use
the trace-degree bound
\[
                          d_*=2\varphi(M)D_* .
\]
This applies even at primes never tested, independently of
the field used to write equations for the open variety.

At each level form the finite census with these bounds,
adjoining the singleton \(W\) if needed. Merge equal lists
and separate the distinct lists in disjoint open boxes of
spin coefficients at finitely many good primes. Enumerate
individual nonzero algebraic cusp sections and algebraic
eigenvalues for the spin coefficients at these primes and
one good prime for the modulus test. Check the equations,
the exact modulus condition and membership in the boxes
for \(W\). Interleave the searches over levels.

Any success belongs to a finite joint eigenspace. Its
decomposition under the full commuting normal spherical
algebra gives transfers in the census, all forced to be
\(W\). Conversely, at zero shift the holomorphic occurrence
gives a complex solution. The finitely many eigenvalues are
algebraic and the cusp space has an algebraic basis. The
same homogeneous equations therefore have a nonzero
algebraic solution, which our search finds.

Together with strict detection of positive defect this
proves the decision under the stated spectral, arithmetic
and packet hypotheses. In particular neither computing a full cusp space
nor detecting stabilization of Hecke matrices is required. The multiplier sign, angular shape
and restriction to represented inputs remain essential to
this argument.

\medskip\noindent\emph{Why the search stops.}
Three different finiteness statements enter. Bounded jets
bound the degree of every trace at a given level. The
conductor estimate then bounds the list to be separated.
Finally, a finite set of operators distinguishes that list,
even though the witness we seek belongs to a space of
unknown dimension. We never have to know that we have seen
all sections of any one level. A search at an unsuccessful
level may run forever.

For the mixed parameter a degree-zero search would miss
the relevant compact type. We replace sections by classes
and use the restriction of degree-one cohomology to the open
variety to recover the action of the operators.

\clearpage
\hypertarget{w45mixedwitness}{}
\pdfbookmark[3]{The mixed symplectic case in degree one}{km45mixedwitness}
\noindent\textbf{The mixed symplectic case in degree one.}
Keep the hypotheses of the preceding holomorphic test,
including the rank-five comparison, the packet results with
their trace-formula dependencies, the arithmetic inputs at
\(5,7\) and the terminating census. We now treat the mixed
\(C_2\) shape over \(\mathbf Q\). Write \(k=2m>0\).
The sign calculation gives
\[
 I_{2m}\oplus |\ |^{\mathrm i v}
       \oplus\operatorname{sgn}|\ |^{-\mathrm i v},
 \qquad B(W)=2v^2 ,
\]
up to interchanging the line shifts. We will decide whether
\(v=0\) using one degree of coherent cohomology. Taking an
alternating sum would lose the signal.

\medskip\noindent\emph{The real calculation.}
Write \(V_{(a,b)}=\operatorname{Sym}^{a-b}\mathbf C^2
\otimes\det^b\) for \(U(2)\). At zero the discrete plane
and the two lines have precisely the spin parameter of
\cite[(2.24), (3.15)]{w45:SchReal}. The alternating form
with multiplier \(\operatorname{sgn}\) is unique up to
equivalence, since the plane pairs with itself and the two
lines pair with one another. The Siegel induction
\(D_{2m}\rtimes 1\) restricts to the two constituents
\(X^2_\lambda,X^3_\lambda\), \(\lambda=(m,-m)\), with
minimal compact types \((m+1,-m)\) and \((m,-m-1)\),
respectively \cite[\S2.3]{w45:SchReal}.

Put \(V=V_{(m+1,2-m)}\), \(\mathfrak p^-=V_{(0,-2)}\)
and take the relative complex
\[
 C^i(X)=\operatorname{Hom}_{U(2)}
       (V\otimes\bigwedge^i\mathfrak p^-,X).
\]
The nilpotent algebra \(\mathfrak p^-\) acts trivially on
\(V\). On restriction to the compact group, Frobenius
reciprocity tests the inducing representation on \(O(2)\).
Its circle weights are \(\pm(2m+1+2j)\), \(j\ge0\), once
each. Reflection interchanges each opposite pair. The largest
absolute circle weight of \(V_{(a,b)}\) is \(a-b\). Thus
types of difference less than \(2m+1\) are absent and those
of difference exactly \(2m+1\) occur once in the induction.

The exterior powers in order are
\(\mathbf 1,V_{(0,-2)},V_{(-1,-3)},V_{(-3,-3)}\).
In degrees one and two the highest summands of the products
with \(V\) are the two minimal types above, in that order.
All other differences, including those in degrees zero and
three, are at most \(2m-1\) by Clebsch--Gordan. Thus the
first constituent has one cochain in degree one and the
second has one in degree two, with no others. Each survives
in cohomology, also for \(m=1\).

\bigskip
\noindent\textbf{What the interior image detects.}
Conversely a simple \(X\) with nonzero cohomology has
infinitesimal character in the orbit of \((m,-m)\).
Indeed put \(\mathfrak g=\mathfrak{sp}_4(\mathbf C)\),
\(\mathfrak q=\mathfrak k_{\mathbf C}+\mathfrak p^-\) and
induce \(V\) from \(\mathfrak q\) to \(\mathfrak g\).
The relative Koszul resolution on the abelian
\(\mathfrak p^-\) induces an exact resolution by the ordered
monomial theorem. The terms are relatively projective since
maps out of them are compact-group maps from finite-dimensional
modules. Applying \(\operatorname{Hom}(-,X)\) gives the complex
above. A central element acts equally from both arguments,
since its action on the resolution lifts its action on the
induced module. This module has highest weight \((m+1,2-m)\)
for the positive compact root and three negative noncompact
roots, with half-sum \((-1,-2)\). The claim follows. In the
centered spin convention the exponents for \((x,y)\) are
\(\pm(x+y)/2,\ \pm(x-y)/2\), giving \(-m,0,0,m\).

On the full principal level let \(U\) be the open threefold
and \(X\) now a smooth projective toroidal compactification
with normal crossings boundary \(D\). We may pass to a
cofinal set of neat levels and refine the fans. Set
\[
 \mathcal V=\operatorname{Sym}^{2m-1}\mathbb E
                  \otimes\det(\mathbb E)^{2-m},\qquad
 \mathcal B=\mathcal V^{\mathrm{can}},\qquad
 I=\operatorname{im}\bigl(H^1(X,\mathcal B(-D))
                       \longrightarrow H^1(X,\mathcal B)\bigr).
\]
We use two inclusions of Harris
\cite[Corollary~3.4, Proposition~3.6, Lemma~5.2.3 and
Theorem~5.3]{w45:HarrisCoh}. Cuspidal relative cohomology
injects into \(I\), and \(I\) lies in the image in canonical
cohomology of the discrete square-integrable classes. These
are Hecke-compatible inclusions. Compact averaging gives the
fixed-level assertions from the tower. No regular-character
equality of the three spaces is needed.

Here the Siegel datum has split center, rational weight and
the Cartan involution from the complex structure. The fibre
factors through the Levi, so the bundle is fully decomposed
in Harris's sense even for negative determinant powers.
At \(i1_2\) the tangent to the abelian surface transforms
by the standard \(u\in U(2)\), hence the Hodge cotangent
transforms by its dual. The fibre is \(V^\vee\), giving
exactly the displayed cochains. On a positive scalar \(z\)
the fibre has weight \(-3\), the functions weight \(3\).
Apply the comparison before centering, then twist by
\(|\nu|_{\mathbf A}^{-3/2}\) for the similitude \(\nu\).
This preserves the derived complex and gives the factor
\(c^{-3/2}\) on an enlargement of multiplier \(c\).

\clearpage
\noindent\textbf{Computing the image on the minimal model.}
Let \(j:U\hookrightarrow Y\) be the minimal compactification
and \(\pi:X\to Y\) the projection. Use the algebraic and
analytic comparisons of \cite[Theorems 4.1.1 and 5.2.12]{w45:Lan}
with common smooth admissible data. We have
\[
 \mathcal F=j_*\mathcal V=\pi_*\mathcal B,\qquad
 \mathcal S=\pi_*\mathcal B(-D),\qquad
 I\simeq\operatorname{im}\bigl(H^1(Y,\mathcal S)
                      \longrightarrow H^1(Y,\mathcal F)\bigr).
\]
Indeed \(\mathcal F\) is the reflexive extension by normality
and boundary codimension two. The inclusion of
\(\pi_*\mathcal B\) gives equality on global sections in all
sufficiently high common parallel twists. A positive power of
the Hodge determinant descends to an ample bundle, and the
canonical sections in these twists give all holomorphic
forms by Koecher's principle and the canonical extension
theorem. The subcanonical sections give the cusp forms
\cite[\S1]{w45:LSvan}. Equality of subsheaves follows from
global generation in large twists.

Lan and Stroh \cite[Theorem~1.1]{w45:LSvan} give
\(R^i\pi_*\mathcal B(-D)=0\) for \(i>0\). We are in
characteristic zero with Siegel PEL datum and dominant
Levi weight of difference \(2m-1\). Take an auxiliary good
prime away from the level in the integral setup. The left
Leray edge map is thus an isomorphism and the right one
injective by the low-degree sequence. This proves the
image formula. The same sequence for \(j\) gives
\[
            H^1(Y,\mathcal F)\hookrightarrow H^1(U,\mathcal V).
\]
Here we use algebraic cohomology. Both the degree and the
choice of category will matter.

Starting from the open model already constructed, enumerate
normal projective completions with boundary of codimension
at least two and an explicit isomorphism
\(\mathcal O(1)|_U\simeq(\det\mathbb E)^b\) for a positive
multiple \(b\) of four. Test normality by normalization and
check the open immersion and bundle maps in affine charts.
A sufficiently high power on \(Y\) provides such data.
Every success recovers \(Y\) over \(U\), since after a common
power the section rings agree by extension across codimension
two and their projective spectra recover the models.
Enumerate a coherent graded presentation extending the bundle
and take the double dual to compute \(\mathcal F\). Existence
of a coherent extension guarantees termination.

\bigskip
\noindent\textbf{Recovering the subcanonical condition.}
We compute \(\mathcal S\) as a kernel inside \(\mathcal F\).
Use the products of elliptic curves with all markings as in
the plane curve test, now over a generic first invariant.
Take every branch above \(J_2=\infty\) on the marked second
curve. There are finitely many. Use Weierstrass equations
over the invariant lines, adjoin torsion coordinates and
normalize the resulting curves over the first function field.
Fix the first differential. After finite extension choose the
second differential so that \(J_2\Delta\) is a unit by taking
a twelfth root. Keep all extensions of the valuations.

The generic product maps to \(U\) by the bounded presentations.
Compute its center on \(Y\) by dividing projective coordinates
by one of least valuation and reducing. On a chart containing
this center pull back the generators of \(\mathcal F\) and
express them in the indicated frames. We claim their coordinates
are integral. For global modular forms this follows by the
nonnegative Fourier exponents. In weight \(w\) the quotient
\(g^{12}/(J_2\Delta)^w\) measures the same order up to cusp
width and ramification, also for negative \(w\).

For \(A=\mathcal O_Y(1)\) the pulled-back lattice is precisely
the one given by the frames. Global sections generate it and
are integral in these frames. At least one is a unit. Indeed
the theta series of the even unimodular \(E_8\) lattice in
genus two has weight four and restricts to the product of
the elliptic theta series. Its constant term in the second
variable is generically nonzero. The modular law follows
from evenness for translations, change of basis for integral
linear substitutions and Poisson summation for inversion,
using self-duality. Take its \(b/4\)-th power on each
component. Now generate \(\mathcal F\otimes A^t\) by global
sections for \(t\) sufficiently large and cancel the unit
frame of \(A^t\). This proves the claim without computing \(t\).

Reduce the coordinates at the centers and take their joint
kernel. Each target is a residue field with the chart ring
acting by specialization. Present a finitely generated
domain containing the finitely many coordinate values and
the entries of the images of generators, adjoining inverses
of denominators. Compute syzygies there and intersect with
the free module over the chart ring by elimination, then
divide by its given relations. This construction localizes,
since removing a center kills its target. The kernels glue.
In high common twists their global sections are exactly the
cusp forms by the product test, which detects every index
of rank at most one. Global generation again identifies the
kernel with \(\mathcal S\).

\clearpage
\noindent\textbf{Hecke action and termination in the mixed case.}
Compute the projective cohomology map with representatives
by graded resolutions on projective space, lifting maps by
syzygies. In the standard affine cover split each line-bundle
\v Cech complex by Laurent monomials. If the negative
exponents form a nonempty proper subset, contracting at an
index outside it gives the simplex contraction. Only monomials
with all exponents nonnegative or all negative contribute,
a finite list in each degree. Alternating the contraction
with the resolution differential stops since the resolution
index decreases. Augmentation gives cocycles on \(Y\).

Restrict a basis of \(I\) to \(U\). For each good operator
pass to a finer full level marking the prescribed kernels.
The maps to \(U\) for the polarized quotients and their
differential pullbacks are algebraic. Find them by enumerating
chart maps checked against the bounded graphs. The sum over
kernels with the centering factor gives the pullback of the
desired class. Indeed the pullbacks on a common toroidal
refinement are the geometric correspondences of the tower
comparison. Proper algebraic and analytic comparison identifies
these maps before restriction. Restrict the resulting identities
\emph{algebraically}. Pullback to the finer open level is
injective by the finite \'etale trace.

On a common affine refinement enumerate columns in the basis
of \(I\) and regular zero-cochains witnessing equality modulo
a coboundary. The two injections give uniqueness. Existence
over \(\mathbf C\) gives algebraic witnesses by linear algebra
on the finitely many monomials used. For the number field
\(F'\) of the model, level data, sheaves and basis, the matrix
at \(p\) is over \(F'(\sqrt p)\), since conjugation permutes
the kernels. Thus \(2[F':\mathbf Q]\dim I\) bounds the trace
degree whenever \(I\ne0\).

\medskip\noindent\emph{The two directions of the test.}
At \(v=0\) the twisted exterior square still splits as the
trivial line and a simple primitive five-dimensional module.
Thus the pole and the general-type packet argument apply
as before. The real member just computed occurs cuspidally
at some principal level. The degree-one class survives in
\(I\) by the first inclusion. Its good system passes the
modulus test and matches the singleton \(W\).

Conversely each joint system in \(I\) comes from discrete
cohomology by the second inclusion. Indeed the image of the
square-integrable classes is a quotient of a sum of simultaneous
eigenspaces. Passing to an invariant subspace introduces no
new system. For any one vector we can separate the finitely
many distinct eigencharacters in its expression by polynomials
in finitely many operators. A nonzero joint eigenspace for
the finite tests is preserved by the remaining good operators
and contains a simultaneous eigenvector by finite dimension.

Test all spin coefficients and the modulus at one good prime
in addition to the separating primes. The modulus test removes
nontrivial Arthur strings as before. The infinitesimal orbit
gives zero shifts and labels \(0,m,m,2m\) in weight \(2m\).
The conductor estimate puts every surviving transfer into
the finite census. Separation against \(W\) therefore forces
that singleton, which has zero defect.

Interleave the level searches with strict detection of
positive defect. Exactly one direction succeeds. This decides
the mixed \(C_2\) case under the stated hypotheses. On a
bounded census remove the zeros and approximate the finitely
many remaining positive values until they have a common
positive rational lower bound. The other repeated sign
and the two \(A_3\) shapes remain.

\clearpage
\hypertarget{w45windows}{}
\pdfbookmark[3]{How often must the trace have bounded degree?}{km45windows}
\noindent\textbf{How often must the trace have bounded degree?}
The dimension estimate gives information at every good prime.
For the conductor alone we can work with much less. We give
bounds uniform in the coefficient field and distinguish the
cost of scalar ramification from the cost of the projective
action.

Let \(F\) be a number field and \(\rho\) a continuous semisimple
representation of \(G_F\) of rank \(n\ge2\) over a finite
extension of \(\mathbf Q_\ell\). Take irreducibility over the
algebraic closure and write \(\bar\rho\) for the semisimplified
reduction of a stable lattice. Assume that the unramified
places where the Frobenius trace has degree at most \(D\)
over \(\mathbf Q_\ell\) have upper Dirichlet density at least
\(1-\delta\). A global degree bound suffices. Here \(D\ge1\) is an integer. Write
\[
 M=n^2,\quad R=n-1,\quad q=\ell^{\operatorname{lcm}(1,\ldots,D)}
\]
and let \(s\) be the least prime divisor of \(n\).

\medskip\noindent\emph{Trace bounds.}
In each row a supplied rational \(\delta<\beta\) gives an
effective order bound for the indicated residual image.
Here \(I\) is any subgroup on which
\(|\det\bar\rho(I)|\le C\) is given.
\[
\begin{array}{lll}
\text{Representation}&\text{Image}&\beta\\[2pt]
\text{semisimple}&\bar\rho(G_F)&1/M\\
\text{semisimple}&\mathbf P\bar\rho(G_F)&
             \min(s/M,1/R^2)\\
\text{semisimple}&\bar\rho(I)&\min(s/M,2/R^2)\\
\text{irreducible}&\mathbf P\bar\rho(G_F),\ \bar\rho(I)&s/M
\end{array}
\]
All four thresholds are sharp in general. They apply even
when \(\ell\le n\). In rank four the four sufficient
densities, with a specified positive margin, are respectively
\(15/16,\ 8/9,\ 7/8,\ 7/8\).
If irreducibility persists on every open subgroup, any
positive upper density suffices for the projective bound,
even without a supplied margin.

\bigskip
\noindent\textbf{From density to whole cosets.}
Enlarge the coefficient field to a finite normal extension.
Take one lift of residue Frobenius and raise it to the
power \(\operatorname{lcm}(1,\ldots,D)\), obtaining \(\sigma\).
It fixes every good trace, since the orbit of that trace
under the original lift has size at most \(D\). The equality
\[
         \operatorname{tr}\rho(x)=\operatorname{tr}(\sigma\rho)(x)
\]
therefore holds on a set of normalized Haar measure at least
\(1-\delta\). Indeed each congruence modulo a power of the
maximal ideal is a finite conjugacy condition. Apply
Chebotarev to each and take the decreasing intersection
\cite{w27:Neukirch1999}. Compactness gives a stable lattice.
For the qualitative relation between trace agreement and
twisting see also \cite{w45:RajanTrace}.

Choose rational \(0<\epsilon<\min(1/4,\beta-\delta)\).
In the space of pairs of matrices give an affine subspace
the mass of its inverse image under \(r=(\rho,\sigma\rho)\).
Starting with the whole space, pass from a space of mass
\(z\) to a proper affine subspace of mass \(>\epsilon z^2\)
whenever possible. After at most \(2M\) steps translate the
final space on the left by the inverse of one image point
in it. The resulting space \(A\) contains the identity,
has mass \(z\ge\epsilon^{2^{2M}-1}\), and each proper
affine slice has mass at most \(\epsilon z^2\).

Distinct left translates meet in such slices or are disjoint.
For \(k\) translates the second moment of the sum of their
indicators gives
\[
                  (kz)^2\le kz+k(k-1)\epsilon z^2 .
\]
Thus the left stabilizer is closed of finite index, of mass
at least \((1-\epsilon)z\). The same holds for the right
stabilizer \(J\). Both map into \(A\). If \(r(h)\in A\),
then \(hJ\) maps into \(A\cap r(h)A\). Its mass exceeds
\(\epsilon z^2\), so \(h\) stabilizes \(A\) on the left.
Hence the inverse image of \(A\) is itself an open subgroup
\(H\).

\clearpage
\noindent\textbf{The types that can escape a degree bound.}
By the index inequality \(H\cap gHg^{-1}\) has mass at
least \(z^2\). Thus \(A=r(g)Ar(g)^{-1}\) and \(H\) is normal.
Put \(B=\lceil\epsilon^{1-2^{2M}}\rceil\). We have
\([G_F:H]\le B\). On any coset \(xH\) either the trace
equality holds everywhere or it cuts a proper affine slice
of \(r(x)A\), of mass at most \(\epsilon z^2\).
Consequently the cosets with equality throughout cover
mass at least \(1-\delta-\epsilon\). We call these cosets good.
The proof of the bound does not require finding \(H\).

Work over the algebraic closure. Restriction to \(H\)
preserves semisimplicity. Indeed on a simple summand the
translates of any minimal nonzero \(H\)-submodule are simple
and span. Collect the distinct simple \(H\)-types in a set
\(S\). Extend \(\sigma\) to the algebraic closure. Separate
the full \(\sigma\)-cycles contained in \(S\) from the
remaining chains. Both parts are stable under \(G_F\),
since conjugation on \(H\) commutes with the action on
coefficients.

Fix a good \(xH\). Write \(f_T(h)\) for the trace of the
diagonal block of \(\rho(xh)\) on the isotypic space for
\(T\in S\), and put \(f_T=0\) for missing types.
This function belongs to the matrix coefficient space of
\(T\). These spaces are independent for distinct simple
types. Indeed the algebra spanned on one copy of each of
the finitely many types in \(S\cup\sigma S\) acts faithfully
and semisimply. By the split structure theorem it is the
product of their full matrix algebras. Comparing coefficients
on the coset gives
\[
                       f_T=\sigma(f_{\sigma^{-1}T}).
\]
Starting at the missing predecessor shows that every chain
contributes zero, type by type. In particular the trace on
the sum \(W\) for any one \(G_F\)-orbit of chain types
vanishes throughout every good coset.

\bigskip
\noindent\textbf{Counting the missing translates.}
Let the orbit for \(W\) consist of \(t\) types of dimension
\(d\), each of multiplicity \(a\), so \(u=\dim W=tda\).
Write \(\pi\) for the action on \(W\). Take a basis
\(\pi(g_i)\), \(1\le i\le m\), of the image algebra of
\(G_F\). Its trace pairing is nondegenerate, since on each
matrix factor it is multiplied by a positive multiplicity
in characteristic zero. The algebra spanned by \(\pi(H)\)
has dimension \(td^2\).

For each \(x\) at least \(td^2\) of the functions
\[
               h\longmapsto\operatorname{tr}\pi(xhg_i)
\]
are nonzero as functions on \(H\). Indeed the corresponding
linear forms separate the algebra of \(H\), by the trace
pairing and invertibility of \(\pi(x)\). A nonzero function
requires \(xg_iH\) to be bad, by normality. Integrating in
\(x\) yields
\[
         td^2\le m(\delta+\epsilon)<u^2\beta .
\]
This one inequality suffices for all four rows.

The first row excludes every chain. If \(u=n\), then
\(td\mid n\) and \(td^2<s\) in the remaining rows. Thus
\(t=d=1\), so \(H\) acts by scalars. This exhausts the
irreducible case, since \(W\) is invariant. The second row
excludes any proper \(W\) because \(u\le R\).

In the third row a proper \(W\) must have \(td^2<2\).
Again \(H\) acts on it by a single character. Moreover
\(u>R/\sqrt2\), which forces \(u>n/2\) for \(n\ge4\).
For \(n=2,3\) use \(u^2>n^2/s\) directly. Hence there is
at most one such orbit. The complementary space consists
entirely of types on full cycles.

\clearpage
\noindent\textbf{Reduction in small characteristic.}
For the full cycles take one copy of each distinct
\(H\)-type. The characteristic polynomials on this sum
are fixed by \(\sigma\), since it permutes the summands.
After reduction their coefficients lie in \(\mathbf F_q\).
One may extend the coefficient field to realize the
decomposition. The constituent representations still admit
stable lattices by compactness.

Recall why characteristic polynomials on group elements
determine a semisimple module also after reduction. Cancel
common simple summands on both sides. Equality of traces
forces every remaining multiplicity to be divisible by
\(\ell\), by independence of the simple traces on the split
image algebra. Divide all multiplicities by \(\ell\).
The polynomials remain equal by injectivity of the
\(\ell\)-th power map. Iteration leaves no summands.

It follows that residue \(q\)-Frobenius permutes the simple
residual types on the cycle part. These are exactly the
types obtained from one copy of each original type, since
repeating a summand does not change its support. In comparing
lattices and restrictions we use the same polynomial argument
and semisimplicity on normal subgroups. Keep just one copy
of each residual type. This preserves the kernel and puts
all traces in \(\mathbf F_q\). The trace pairing on its image
algebra is now nondegenerate in every characteristic. Traces
against a basis of at most \(M\) image elements separate the
image. The cycle part thus costs at most \(q^M\).

We obtain \(Bq^M\) for the first row and for each indicated
projective bound. On \(H\cap I\) fix the action on the cycle
part. The remaining scalar on a block of dimension \(u\)
has at most \(uC\) possible values, by taking determinants.
Thus \(BnCq^M\) suffices for every indicated bound on
\(\bar\rho(I)\). The constants are deliberately generous.
In particular we have used no irreducibility assumption on
the reduction.

\bigskip
\noindent\textbf{When every open restriction is irreducible.}
Let the upper density be positive, with no lower bound
supplied. In the coset argument take \(\epsilon\) smaller
than this density and \(1/4\). We obtain at least one good
coset \(xH\). The restrictions to \(H\) are irreducible
and must agree up to isomorphism. Otherwise independence
of coefficients forces the trace of \(\rho(xh)\) to vanish
for all \(h\), impossible since \(\rho(H)\) spans the full
matrix algebra. After identifying the restrictions, Schur's
lemma gives
\[
                        \sigma\rho\simeq\chi\otimes\rho
\]
for a character \(\chi\) trivial on \(H\). Indeed the two
matrices for any \(g\) induce the same conjugation on the
common restriction.

Reducing characteristic polynomials gives
\(\bar\rho^{(q)}\simeq\bar\chi\otimes\bar\rho\), with
entrywise \(q\)-th power on the left. Hence some invertible
\(q\)-semilinear operator commutes projectively with the
image. It has a basis of fixed vectors. To see this, write
the operator as \(T\). Any vector \(v\) is periodic under
\(T\), since the entries of \(v\) and of the matrix of \(T\)
lie in a common finite field. If \(T^jv=v\), the vectors
\[
                 \sum_{i=0}^{j-1} b^{q^i} T^i v ,
                 \qquad b\in\mathbf F_{q^j},
\]
are fixed. Any linear functional killing them kills \(v\)
by the polynomial root bound. They therefore span \(v\).

In this basis ratios of entries of each image matrix
belong to \(\mathbf F_q\). Thus the projective image embeds
in \(\mathrm{PGL}_n(\mathbf F_q)\). If the determinant on
\(I\) has order at most \(C\), multiply this order bound by
\(nC\) for the full image of \(I\). Neither estimate uses the
index of the auxiliary subgroup.

\clearpage
\noindent\textbf{Ramification at a specified place.}
Continue for a moment with irreducibility on every open
subgroup. The zero set of the trace has measure zero.
Otherwise the same affine argument applied to that equation
gives a whole zero coset, which we have excluded. Hence the
measure of trace agreement is exactly \(1/|\chi(G_F)|\).
Given any positive lower bound \(\alpha\) on the upper
density, the full residual image has order at most
\(\lfloor1/\alpha\rfloor q^M\). Indeed on the kernel of
\(\chi\) the restriction is fixed up to isomorphism by
\(\sigma\) and the preceding reduction argument applies.

Now take any row of the table. At \(v\mid p\ne\ell\)
write \(e_v\) and \(f_v\) for absolute ramification index
and residue degree. If \(b_v\) bounds the \(p\)-valuation
of the order of the residual inertia image, then
\[
 a_v(\rho)\le
  \left\lceil n\left(1+\frac{p}{p-1}e_v b_v\right)\right\rceil .
\]
As in the rank-four calculation, for inertia order \(e\)
the derivative bound for the different gives
\(\sum_{i\ge1}(|G_i|-1)\le ee_v v_p(e)\).
The positive ramification groups are detected by reduction
and semisimplification. A kernel element reduces to a block
upper unitriangular matrix, and the congruence kernel is
pro-\(\ell\). For projective inertia the same argument on
endomorphisms cancels the extra scalar. We obtain the bound
with \(n^2\) for \(\operatorname{End}\rho\)
\cite{w22:Serre1979}.

If \(b'_v\) bounds the projective valuation and \(A_v\)
bounds the integral conductor exponent of \(\det\rho\), take
\[
 b_v=b'_v+v_p(n)+ f_v\max(A_v-1,0).
\]
Indeed on scalars the determinant is the \(n\)-th power.
Local reciprocity bounds its inertia image by the units
modulo the specified depth. This works also for \(p\mid n\).
Two coefficient primes cover a known finite support when
the relevant conductors agree. None of these estimates
finds the support.

\medskip\noindent\emph{Shorter periods.}
In the case of irreducibility on every open subgroup, one
can also avoid the least common multiple in the field size.
For each good trace at least one of the first \(D\) powers
of our original Frobenius lift fixes it. For some
\(1\le j\le D\) this happens on a set of positive upper
density, at least \(\alpha/D\) if the original upper density
is at least \(\alpha\). Repeat the twist and fixed-basis
proof with this power. The projective residual group embeds
in \(\mathrm{PGL}_n(\mathbf F_{\ell^j})\).

At a specified place we can therefore use
\[
 b'_v=\max_{1\le j\le D}\sum_{i=2}^n v_p(\ell^{ij}-1).
\]
This follows from the projective group order formula and
\(p\ne\ell\). The maximum is important since these valuations
need not increase with \(j\).

\clearpage
\hypertarget{w45secondtrace}{}
\pdfbookmark[3]{A second trace at the boundary}{km45secondtrace}
\noindent\textbf{A second trace at the boundary.}
For \(\ell>n\) we can also handle the first row at
\(\delta=1/M\) with a second observation. Let \(r\mid n\)
be prime. Suppose the trace of the \(r\)-th power of
Frobenius has bounded degree on a set of upper Dirichlet
density at least \(1-r^2/M+\eta\), with \(\eta>0\) given.
The two sets of places may differ. Then the full residual
order is effectively bounded, without a determinant bound.

Indeed put \(G=\bar\rho(G_F)\), \(N=|G|\), \(Z\) its scalar
subgroup and \(K=N/|Z|\). The two trace tests reduce to
membership in finite sets of sizes \(a_1,a_r\), using
\(\bigcup_{i=1}^{D_j}\mathbf F_{\ell^i}\) for degree
bound \(D_j\). Chebotarev bounds the respective failure
fractions by \(b\le1/M\) and \(b_r\le r^2/M-\eta\),
where \(b,b_r\) denote the actual fractions.

A basis of \(m\le M\) image matrices gives injective trace
coordinates, since the multiplicities are less than \(\ell\).
Each coordinate fails the first test on \(bN\) elements.
Thus \(N(1-mb)\le a_1^m\). This already suffices if \(m<M\).
Otherwise \(K\ge M\) since scalar representatives span.

For two independent uniform choices \(g,h\in G\) the
mean overlap of the failure sets for \(xg,xh\) is \(b^2N\),
by summing over \(x\). Proportional pairs contribute at most
\(bN/K\). Some nonproportional pair therefore has overlap
at least \((b^2-b/K)N\). Extend it to a basis and subtract
just that overlap in the union bound. If \(K>M\) we get
\[
 \frac{a_1^M}{N}\ge 1-Mb+b^2-\frac b{M+1}
                 \ge \frac1{M^2(M+1)} ,
\]
by monotonicity up to \(1/M\).

\bigskip
\noindent\textbf{The case of exactly \(n^2\) scalar classes.}
For \(K=M\) the representatives form a basis of the matrix
algebra. Left multiplication by a nonscalar \(g\) permutes
their lines without a fixed line. Its trace as an operator
is \(n\operatorname{tr}(g)\), so \(\operatorname{tr}(g)=0\).
For a projective element of order \(d\) rescale a lift to
have \(d\)-th power one. Since \(d\mid n^2\), it diagonalizes.
The first \(d-1\) power traces vanish. Inversion of the
cyclic Fourier matrix makes the multiplicities of all
\(d\)-th roots equal in the residue field. They lie between
zero and \(n<\ell\), so they agree as integers. Thus
\(d\mid n\).

Put \(a=v_r(n)\). A Sylow \(r\)-subgroup \(P\) of \(G/Z\)
has order \(r^{2a}\) and exponent dividing \(r^a\). We claim
it contains \((\mathbf Z/r)^2\). Otherwise all its abelian
subgroups are cyclic. Take a maximal abelian normal subgroup
\(A\) of \(P\). It is self-centralizing. Indeed if
\(C_P(A)/A\) were nontrivial it would meet the center of
\(P/A\) nontrivially by the class equation. Lifting such
an element would enlarge \(A\) to an abelian normal subgroup.
Thus \(P/A\) embeds in \(\operatorname{Aut}(A)\). Since
\(1<|A|\le r^a\), its automorphism group has \(r\)-part at
most \(r^{a-1}\), a contradiction.

Choose \(r^2\) scalar classes killed by the power \(r\).
In each, the power trace is a nonzero constant times the
\(r\)-th power of the varying scalar, so at most \(ra_r\)
elements pass. Consequently
\[
                     (r^2-Mb_r)|Z|\le r^3a_r .
\]
The coefficient at left is at least \(M\eta\). In rank
four the first trace at density \(15/16\) and the square
trace at density \(3/4+\eta\) suffice.

\clearpage
\hypertarget{w45sharpdensity}{}
\pdfbookmark[3]{Sharpness on a fixed field}{km45sharpdensity}
\noindent\textbf{Sharpness on a fixed field.}
We work over \(F=\mathbf Q(i)\), with fixed ramification
support for each family. Coefficient fields may vary. Fix two
coefficient primes greater than \(n\). In dimension \(h\)
take the cyclic shift \(X\) and the diagonal \(Y\) with
entries \(\zeta_h^j\), \(0\le j<h\). The group consists of
the \(h^3\) matrices \(\zeta_h^c X^aY^b\), with indices
modulo \(h\). The distinct eigenlines and the transitive
shift give irreducibility. By the zero diagonal or the
geometric sum, only the scalars have nonzero trace. The
group is solvable, so take a Galois realization over \(F\)
\cite[Theorem~1]{w45:SW}. Write \(L\) for its field and
\(V\) for this representation.

Choose an odd prime \(p\) split in \(F\), unramified in \(L\)
and different from the coefficient primes. Take a character
\(\omega_a\) of order \(p^a\) on the units modulo
\(p^{a+1}\), \(a\ge1\). It has conductor \(p^{a+1}\)
by the order of the preceding unit quotient. Restrict the
corresponding Galois character to \(F\).

For \(h=n\), twist \(V\) by this character. The conductor
exponent above \(p\) is \(n(a+1)\). The trace vanishes on a
set of density \(1-1/n^2\). In the projective quotient
\((\mathbf Z/n)^2\) exactly \(r^2\) elements are killed by
\(r\mid n\) prime. Thus the power trace vanishes on a set
of density \(1-r^2/n^2\). Both boundary densities can hold
together with unbounded conductor.

For \(n\ge3\) take \(h=n-1\) and append a trivial line to
the twist. The trace is one on a set of density \(1-1/h^2\).
The projective order and the endomorphism conductor now
grow as well, by the maps from the last line to the twist.

\medskip\noindent\emph{What a fixed determinant changes.}
Twisting just one summand made the relative scalar visible
to the projective action. It also changed the determinant.
To keep the determinant fixed we replace that summand by
a tensor product. Its first factor will be the same finite
clock and shift representation. Its second will be induced
from a character divided by a conjugate. This division
keeps a large inertia ratio but makes the product of all
conjugates one.

For example in rank four take the two-dimensional clock
and shift representation and a quadratic induction. The
tensor trace can be nonzero only on the intersection of
two conditions of proportions \(1/4\) and \(1/2\). Choosing
disjoint fields gives proportion \(1/8\). This explains
the change from \(8/9\) to \(7/8\) in the rank-four table.

\clearpage
\noindent\textbf{Unbounded conductors with determinant one.}
For the irreducible row put \(t=s,\ h=n/t,\ c=0\).
For the third row take \(t=2,\ h=\lfloor n/2\rfloor\)
and \(c=n-2h\), except in rank three where we take
\(t=3,\ h=1,\ c=0\). Then \(th+c=n\) and \(1/(th^2)\)
is the required boundary. This includes the second row in
rank two.

Take a prime \(b\equiv1\bmod 4t\) unramified in \(L\).
Adjoin to \(F\) the real degree-\(t\) subfield of
\(\mathbf Q(\zeta_b)\). The resulting CM extension \(E/F\)
is cyclic and disjoint from \(L/F\) by total ramification
above \(b\). Its generator \(\tau\) commutes with complex
conjugation \(j\). For \(t=2\) the corresponding quadratic
character has a fourth-order square root \(\varphi\) from
the same cyclotomic field.

Choose \(p\) as before, now split completely in \(E\) and
different from \(b\). Fix \(w\mid p\) there. On the units
modulo \(p^{a+1}\mathcal O_E\) prescribe
\[
                  u\longmapsto
               \omega_a(u_w)/\omega_a(u_{jw}).
\]
For a global unit, \(u/j(u)\) is a root of unity. All powers
are algebraic integers of bounded degree with conjugates
of modulus one, hence have bounded polynomial coefficients.
Roots of unity in \(\mathbf Q_p\) have order prime to \(p\).
The prescription thus kills global units.

By the ray class sequence it gives a character on a subgroup
of the finite ray class group. Extend by taking roots of
values on successive cyclic quotients and keep the
\(p\)-primary part. Reciprocity gives a character \(\psi_a\)
of \(G_E\) unramified away from \(p\), with these inertia
characters up to simultaneous inversion
\cite{w27:Neukirch1999,w45:CFT}. Put
\[
 \theta_a=\psi_a/\psi_a^\tau,\qquad
 U_a=\operatorname{Ind}_{G_E}^{G_F}\theta_a .
\]

\bigskip
\noindent\textbf{Checking the boundary examples.}
On the \(\tau\)-orbit of \(w\) the inertia exponents of
\(\theta_a\) are one \(+1\), an adjacent \(-1\), and zeros
elsewhere, up to sign and cyclic order. Indeed \(jw\) lies
over the other prime of \(F\). All \(t\) translates are
distinct even when \(t=2\), since \(p\) is odd. The summands
of \(V\otimes U_a\) over \(G_E\) are therefore inequivalent,
and simple by disjointness. Transitivity gives irreducibility.

The determinant of \(U_a\) on \(G_E\) is one by telescoping.
On a lift \(g\) of \(\tau\) it is
\((-1)^{t-1}\theta_a(g^t)=(-1)^{t-1}\), since \(g\) commutes
with \(g^t\). The two generators of the clock and shift group
have determinant \((-1)^{h-1}\). For odd \(t\) the chosen
\(h\) is odd as well. For \(t=2\) twist the tensor block
by \(\varphi\), canceling its determinant by
\(\varphi^{2h}\). Append \(c\) trivial lines. The resulting
representation has determinant one.

The tensor trace vanishes outside \(G_E\) and whenever the
clock and shift matrix is nonscalar. Disjointness and
Chebotarev give trace \(c\) on a set of density
\(1-1/(th^2)\). On inertia above \(p\) a ratio between two
of the characters has order \(p^a\) and conductor exponent
\(a+1\). Thus both the original and the endomorphism
conductors grow on fixed support. This inertia order survives
both reductions, since the coefficient primes differ from
\(p\) and the image orders divide products of powers of
\(h,t,2,p\).

In each example the identity of the finite image supplies
a further positive density of rational traces. Even a strict
improvement without a specified margin gives no uniform
bound in the corresponding row. These finite images have
reducible open restrictions. They leave the stronger
irreducibility assertion intact.

\clearpage
\hypertarget{w45conjugates}{}
\pdfbookmark[3]{A common field for conjugate systems}{km45conjugates}
\noindent\textbf{A common field for conjugate systems.}
We finish by asking when information at a positive density
of places puts all coefficients in a single number field.
This question requires care about conjugates. For a single
representation irreducible on every open subgroup, choose
a finite normal coefficient field \(K/\mathbf Q_\ell\).
On a positive-density subset one subgroup of index at most
\(D\) fixes the traces, since there are only finitely many
possible stabilizers. Here and below positive density means
positive upper Dirichlet density. Each element of this
subgroup therefore carries the representation to a finite
twist. All the expressions \(e_i^n/e_n^i\), where \(e_i\)
are the elementary symmetric functions of the eigenvalues,
lie in one \emph{local} field of degree at most \(D\).

For a global statement take algebraic \(e_{i,v}\) at the
places outside a fixed finite set \(S\) containing the
places over \(\ell\), with \(e_{n,v}\ne0\). Let \(E\) be
the field they generate over \(\mathbf Q\), possibly of
infinite degree. Fix an embedding of the algebraic numbers
into \(\overline{\mathbf Q}_\ell\). For \emph{every}
embedding of \(E\) into the algebraic numbers assume the
conjugate data are realized through this fixed embedding
by a continuous representation over a finite extension of
\(\mathbf Q_\ell\), unramified outside \(S\) and irreducible
on every open subgroup. Suppose the absolute degree of
\(e_{1,v}\) is at most \(D\) on a set of upper density
\(\alpha>0\).

There are at most \(D\) classes of these representations up
to finite twist. Among any \(D+1\), at each of the specified
places two traces agree. Some fixed pair agrees on a set of
positive upper density. Apply the coset argument to this
pair over a common coefficient extension, followed by Schur's
lemma as before. Thus the pair differs by a finite twist.
Since \(e_{i,v}^n/e_{n,v}^i\) is invariant under twisting,
all these ratios together generate a field of degree at most
\(D\). Indeed every embedding of a finite subfield extends
to \(E\), and bounded degrees of finite subfields imply
finiteness by taking one of maximal degree.

\bigskip
\noindent\textbf{Bounding the field before taking ratios.}
Write \(H_{m,S}\) for the number of characters of \(G_F\)
unramified outside \(S\) of order dividing \(m\).
It is effective. Locally at \(v\in S\) the units of depth
\(2v(m)+1\) are \(m\)-th powers by Hensel's lemma for
normalized integral valuation \(v\). Include all real places
and compute the characters of the resulting ray class group
\cite{w45:CFT}.

Choose a representative of each twist class. Within the
class the characters realizing distinct embeddings relative
to this representative are distinct, since the coefficients
generate \(E\). They are unramified outside \(S\). If the
determinants generate a field of degree at most \(d_0\),
separate the embeddings by their restriction to this field.
Within each part the quotients of the characters have order
dividing \(n\) by equality of determinants and Chebotarev.
Thus
\[
                         [E:\mathbf Q]\le Dd_0 H_{n,S}.
\]

Even without this last hypothesis, put
\(N=\operatorname{lcm}(1,\ldots,2D^4)\). Discard the
trace-zero places, of upper density zero by the Haar argument
and finite congruences. At each remaining specified place
every twisting value is a ratio of two conjugates of one
trace. As a root of unity of order \(b\) it satisfies
\(\varphi(b)\le D^2\). Since \(\varphi(b)^2\ge b/2\) by the
prime-power formula, its \(N\)-th power is one.

For any finite collection of these \(N\)-th powers the joint
image has order at most \(\lfloor1/\alpha\rfloor\), by
Chebotarev at the identity. There are at most that many
distinct powers, since a finite abelian group has as many
characters as elements. Each fibre has size at most \(H_{N,S}\).
Hence
\[
             [E:\mathbf Q]\le D H_{N,S}\lfloor1/\alpha\rfloor .
\]
This gives finiteness without a numerical density estimate.
For an effective ceiling here we need a lower bound on
\(\alpha\). Realizing all conjugates is a separate hypothesis.
A single represented input does not supply it by this argument.

\KMfinish

%% file: src/appendices.tex
\KMstart{A01}\def\KMnumber{01}
\def\KMchap{1}\def\KMguide{kmpart1}\def\KMpart{I}\def\KMrunning{Realization and descent}\def\KMbridge{A local observation restricts the possible objects to a fiber. Several observations require a point in the intersection of their fibers. We begin by computing the image of the joint map, then ask when compatible local realizations descend.}
\def\chaptername{Chapter 1\space\textperiodcentered\space\S}
\KMarticle
\KMreset{corollary}
\KMreset{definition}
\KMreset{example}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{remark}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother

%
\makeatletter

\definecolor{accent}{gray}{0}
\definecolor{ink}{gray}{0}
\definecolor{muted}{gray}{0.2039}
\definecolor{light}{gray}{0.9529}
\providecommand{\KomorebiTitle}{Komorebi Space}
\providecommand{\KomorebiSubtitle}{Coherent Realizations, Obstructions, and Descent}
\providecommand{\KomorebiSeries}{Volume I}
\providecommand{\KomorebiKind}{Modern Monograph}
\providecommand{\KomorebiEdition}{Edition date supplied by current publication build}
\providecommand{\KomorebiShortTitle}{Komorebi Space}
\providecommand{\KomorebiCoverTitle}{Komorebi\\Space}
\providecommand{\KomorebiTitleSize}{38}
\providecommand{\KomorebiTitleLeading}{43}
\providecommand{\KomorebiProfile}{monograph}
\providecommand{\KomorebiOrientation}{portrait}
\providecommand{\KomorebiCoverBlurb}{When do local descriptions fit together? A system of views lets us locate an obstruction, measure the cost of repair, and specify which observations must survive.}
\newcommand{\KomorebiSetup}{}
\newtcolorbox{readerroadmap}[1][]{monographpanel,title={A route through this section},#1}
\newtcolorbox{keyidea}[1][]{monographpanel,title={The central idea},#1}
\newtcolorbox{interpretation}[1][]{monographpanel,colback=black!2,title={How to read the result},#1}
\newtcolorbox{microexample}[1][]{monographpanel,title={A small example},#1}
\newtcolorbox{sectionrecap}[1][]{monographpanel,colback=white,title={What we have established},#1}
\newcommand{\KomorebiCover}{}
\newcommand{\KomorebiOpeningNote}[1]{\begin{readerroadmap}[title={How to use this volume}]#1\end{readerroadmap}\medskip}
\AtBeginDocument{\renewcommand{\setminus}{\mathbin{\backslash}}}

\newcommand{\Opening}[1]{\begingroup\par\medskip\noindent{\normalfont\bfseries #1\par}\medskip}
\newcommand{\ReadingPath}[1]{\par\endgroup\Needspace{4\baselineskip}\medskip{\normalfont\small\scshape\color{black}Where to continue\par}{\small #1\par}\Needspace{5\baselineskip}\medskip\pdfbookmark[2]{Overview}{w01:overview}}
\newenvironment{workednote}[1]{\begin{tcolorbox}[monographpanel,unbreakable,colback=light!55!white,title={#1}]}{\end{tcolorbox}}
\tikzset{dotbox/.style={fill=light,text=ink,minimum width=12mm,minimum height=8mm,inner sep=3pt},route/.style={-{Stealth[length=2mm]},accent,line width=0.85pt},tagline/.style={font=\sffamily\small,text=muted}}
\colorlet{Ink}{ink}
\colorlet{Accent}{accent}
\colorlet{Quiet}{muted}
\colorlet{Soft}{light}
\colorlet{KomorebiSoft}{light}
\colorlet{KomorebiPine}{accent}
\colorlet{KomorebiMuted}{muted}
\colorlet{KomorebiOchre}{KMumber}
\colorlet{KomorebiWarm}{KMsand}
\BeforeBeginEnvironment{theorem}{\par\Needspace{8\baselineskip}}
\BeforeBeginEnvironment{definition}{\par\Needspace{7\baselineskip}}
\BeforeBeginEnvironment{proposition}{\par\Needspace{5\baselineskip}}
\BeforeBeginEnvironment{lemma}{\par\Needspace{5\baselineskip}}
\BeforeBeginEnvironment{corollary}{\par\Needspace{5\baselineskip}}

\let\OriginalMathcal\mathcal
\renewcommand{\mathcal}[1]{{\OriginalMathcal{#1}}}
\let\OriginalMathbb\mathbb
\renewcommand{\mathbb}[1]{{\OriginalMathbb{#1}}}
\let\OriginalMathfrak\mathfrak
\renewcommand{\mathfrak}[1]{{\OriginalMathfrak{#1}}}

\tcbset{monographpanel/.style={enhanced,breakable,sharp corners,boxrule=0pt,colback=white,colframe=white,coltext=black,coltitle=KMnavy,colbacktitle=white,borderline west={.6pt}{0pt}{KMrule},attach title to upper={.\enspace},fonttitle=\normalfont\scshape,left=6pt,right=0pt,top=0pt,bottom=0pt,before skip=6pt,after skip=6pt}}
\makeatother
\setcounter{tocdepth}{1}
\setcounter{secnumdepth}{2}
\setlist{nosep,leftmargin=1.7em,topsep=4pt}
\hypersetup{pdfkeywords={Komorebi Space,realization calculus,descent,obstruction,Lean,holonomy,closed range}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\N}{\mathbb N}
\newcommand{\K}{\mathbb K}
\newcommand{\V}{\mathcal V}
\newcommand{\W}{\mathcal W}
\newcommand{\id}{\operatorname{id}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Ob}{\operatorname{Ob}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Match}{\operatorname{Match}}
\newcommand{\Exact}{\operatorname{Exact}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\Set}{\mathbf{Set}}
\newcommand{\Cat}{\mathbf{Cat}}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\abs}[1]{\left\lvert#1\right\rvert}
\newcommand{\source}[1]{\phantomsection\label{w01:src:#1}}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\newcommand{\chap}[1]{\par\Needspace{10\baselineskip}\section{#1}}
\newcommand{\partnote}[2]{\part{#1}\noindent\begin{minipage}{.92\linewidth}\large #2\end{minipage}\par\vspace{12pt}}
\newtcolorbox{insight}{monographpanel,colback=light!60!white}
\newtcolorbox{scopebox}{monographpanel,colback=light!60!white}

\newcommand{\fixedplate}[3]{\begin{figure}[H]\centering\resizebox{.96\linewidth}{!}{\csname KHexPlate01:#1\endcsname}\caption{#2}\label{w01:#3}\end{figure}}
\newcommand{\plate}[3]{\begin{figure}[!htbp]\centering\resizebox{.96\linewidth}{!}{\csname KHexPlate01:#1\endcsname}\caption{#2}\label{w01:#3}\end{figure}}
\tikzset{box/.style={draw=KomorebiPine!70,rounded corners=2pt,fill=KomorebiSoft!50,align=center,inner sep=8pt,font=\small},arr/.style={-{Latex[length=2.2mm]},draw=KomorebiPine,thick},thinarr/.style={-{Latex[length=1.8mm]},draw=KomorebiMuted},lab/.style={font=\small,align=center},dot/.style={circle,fill=KomorebiPine,inner sep=2.3pt}}
\renewcommand{\arraystretch}{1.18}
\raggedbottom
\widowpenalty=7000\clubpenalty=7000
\setlength{\emergencystretch}{3em}


\makeatletter

\makeatother

%
\newcommand{\EditionProductionModules}{162}
\newcommand{\EditionRoots}{4}
\newcommand{\EditionTargets}{166}
\newcommand{\EditionTheorems}{1,859}
\newcommand{\EditionDeclarations}{5,339}
\newcommand{\EditionControls}{56}
\newcommand{\EditionPositiveControls}{18}
\newcommand{\EditionNegativeControls}{35}
\newcommand{\EditionPolicyControls}{3}
\newcommand{\EditionVerifiedGroups}{16}
\newcommand{\EditionWrittenGroups}{0}
\newcommand{\EditionPrincipalGroups}{16}
\newcommand{\EditionSelectedMapEntries}{114}
\newcommand{\EditionEntrypoints}{\EditionRoots}
\newcommand{\EditionExplicitTheorems}{\EditionTheorems}
\newcommand{\EditionExportedDeclarations}{\EditionDeclarations}

\renewcommand{\topfraction}{.88}
\renewcommand{\bottomfraction}{.80}
\renewcommand{\textfraction}{.10}
\renewcommand{\floatpagefraction}{.78}
\setcounter{topnumber}{2}
\setcounter{bottomnumber}{2}
\setcounter{totalnumber}{3}

%
\newcommand{\written}[1]{}

\newcommand{\SeriesIndex}{1}
\newcommand{\SeriesVolume}{I}
\newcommand{\SeriesTitle}{Komorebi Space}
\newcommand{\SeriesTitleLines}{Komorebi\\Space}
\newcommand{\SeriesSubtitleLines}{Coherent Realizations,\\Obstructions, and Descent}
\newcommand{\SeriesMotif}{$\mathfrak K(F)=\Gamma(F)$}
\newcommand{\SeriesCoverCaption}{Declared views. Coherent families.\\Obstruction, descent, and quantitative repair.}
\KomorebiSetup
\hypersetup{bookmarksnumbered=true}
\newcommand{\SeriesFrontHeading}[1]{\stepcounter{KMseriesheading}\pdfbookmark[2]{#1}{w01:pair\arabic{KMseriesheading}}\section*{#1}}

\title[Komorebi Space]{Komorebi Space: Coherent Realizations, Obstructions, and Descent}
\author{Komorebi P.}
\date{}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother
\makeatletter
\@ifundefined{color@ink}{}{\colorlet{ink}{black}}%
\@ifundefined{color@Ink}{}{\colorlet{Ink}{black}}%
\@ifundefined{color@Text}{}{\colorlet{Text}{black}}%
\@ifundefined{color@accent}{}{\colorlet{accent}{black}}%
\@ifundefined{color@Accent}{}{\colorlet{Accent}{black}}%
\@ifundefined{color@Navy}{}{\colorlet{Navy}{black}}%
\@ifundefined{color@Muted}{}{\colorlet{Muted}{black}}%
\@ifundefined{color@muted}{}{\colorlet{muted}{black}}%
\@ifundefined{color@MutedInk}{}{\colorlet{MutedInk}{black}}%
\@ifundefined{color@bodyink}{}{\colorlet{bodyink}{black}}%
\@ifundefined{color@bodyInk}{}{\colorlet{bodyInk}{black}}%
\@ifundefined{color@RCInk}{}{\colorlet{RCInk}{black}}%
\@ifundefined{color@RCPlum}{}{\colorlet{RCPlum}{black}}%
\@ifundefined{color@RCMulberry}{}{\colorlet{RCMulberry}{black}}%
\@ifundefined{color@TextInk}{}{\colorlet{TextInk}{black}}%
\@ifundefined{color@DeepBlue}{}{\colorlet{DeepBlue}{black}}%
\@ifundefined{color@PaperInk}{}{\colorlet{PaperInk}{black}}%
\@ifundefined{color@inkblack}{}{\colorlet{inkblack}{black}}%
\@ifundefined{color@Blue}{}{\colorlet{Blue}{black}}%
\@ifundefined{color@Teal}{}{\colorlet{Teal}{black}}%
\@ifundefined{color@Primary}{}{\colorlet{Primary}{black}}%
\@ifundefined{color@inktext}{}{\colorlet{inktext}{black}}%
\@ifundefined{color@Dark}{}{\colorlet{Dark}{black}}%
\@ifundefined{color@heading}{}{\colorlet{heading}{black}}%
\@ifundefined{color@textink}{}{\colorlet{textink}{black}}%
\@ifundefined{color@Ocean}{}{\colorlet{Ocean}{black}}%
\@ifundefined{color@BookInk}{}{\colorlet{BookInk}{black}}%
\@ifundefined{color@ColorText}{}{\colorlet{ColorText}{black}}%

\ifdefined\tcbset
\tcbset{monographpanel/.style={enhanced,breakable,sharp corners,boxrule=0pt,colback=white,colframe=white,coltext=black,coltitle=KMnavy,colbacktitle=white,borderline west={.6pt}{0pt}{KMrule},attach title to upper={.\enspace},fonttitle=\normalfont\scshape,left=6pt,right=0pt,top=0pt,bottom=0pt,before skip=6pt,after skip=6pt}}
\fi

\ifdefined\hypersetup\hypersetup{hidelinks,colorlinks=false,linkcolor=black,citecolor=black,urlcolor=black}\fi

\makeatother

\KMbegin
\expandafter\def\csname KMF/01/10_closed_range_plot.pdf\endcsname{11}%
\expandafter\def\csname KMP/01/10_closed_range_plot.pdf\endcsname{11}
\expandafter\def\csname KMF/01/11_nested_projection_3d.pdf\endcsname{12}%
\expandafter\def\csname KMP/01/11_nested_projection_3d.pdf\endcsname{12}
\expandafter\def\csname KMF/01/12a_moving_line_geometry.pdf\endcsname{13}%
\expandafter\def\csname KMP/01/12a_moving_line_geometry.pdf\endcsname{13}
\expandafter\def\csname KMF/01/12b_moving_line_norm.pdf\endcsname{14}%
\expandafter\def\csname KMP/01/12b_moving_line_norm.pdf\endcsname{14}
\expandafter\def\csname KMF/01/15_protected_geometry.pdf\endcsname{15}%
\expandafter\def\csname KMP/01/15_protected_geometry.pdf\endcsname{15}
\expandafter\def\csname KMF/01/16_dyadic_support.pdf\endcsname{16}%
\expandafter\def\csname KMP/01/16_dyadic_support.pdf\endcsname{16}
\expandafter\def\csname KMF/01/17_amplification.pdf\endcsname{17}%
\expandafter\def\csname KMP/01/17_amplification.pdf\endcsname{17}
\expandafter\def\csname KMF/01/18_rank_loss.pdf\endcsname{18}%
\expandafter\def\csname KMP/01/18_rank_loss.pdf\endcsname{18}
\expandafter\def\csname KMF/01/19_branches.pdf\endcsname{19}%
\expandafter\def\csname KMP/01/19_branches.pdf\endcsname{19}
\expandafter\def\csname KMF/01/20_schedule.pdf\endcsname{20}%
\expandafter\def\csname KMP/01/20_schedule.pdf\endcsname{20}
\expandafter\def\csname KMF/01/21_mismatch.pdf\endcsname{21}%
\expandafter\def\csname KMP/01/21_mismatch.pdf\endcsname{21}
\expandafter\def\csname KMF/01/22_gain_budget.pdf\endcsname{22}%
\expandafter\def\csname KMP/01/22_gain_budget.pdf\endcsname{22}
\expandafter\def\csname KMF/01/23_cycle_primitive.pdf\endcsname{23}%
\expandafter\def\csname KMP/01/23_cycle_primitive.pdf\endcsname{23}
\expandafter\def\csname KMF/01/24_reflection_cycle.pdf\endcsname{24}%
\expandafter\def\csname KMP/01/24_reflection_cycle.pdf\endcsname{24}
\expandafter\def\csname KMF/01/25_summable_path.pdf\endcsname{25}%
\expandafter\def\csname KMP/01/25_summable_path.pdf\endcsname{25}
\expandafter\def\csname KMF/01/26_residual_bursts.pdf\endcsname{26}%
\expandafter\def\csname KMP/01/26_residual_bursts.pdf\endcsname{26}
\expandafter\def\csname KMF/01/27_path_limits.pdf\endcsname{27}%
\expandafter\def\csname KMP/01/27_path_limits.pdf\endcsname{27}
\expandafter\def\csname KMF/01/28_escaping_repair.pdf\endcsname{28}%
\expandafter\def\csname KMP/01/28_escaping_repair.pdf\endcsname{28}
\expandafter\def\csname KMF/01/29_transport_cost.pdf\endcsname{29}%
\expandafter\def\csname KMP/01/29_transport_cost.pdf\endcsname{29}
\expandafter\def\csname KMF/01/30_phase.pdf\endcsname{30}%
\expandafter\def\csname KMP/01/30_phase.pdf\endcsname{30}
\expandafter\def\csname KMF/01/31_nested_energy.pdf\endcsname{1}%
\expandafter\def\csname KMP/01/31_nested_energy.pdf\endcsname{1}
\expandafter\def\csname KMF/01/32_budget_certificate.pdf\endcsname{2}%
\expandafter\def\csname KMP/01/32_budget_certificate.pdf\endcsname{2}
\expandafter\def\csname KMF/01/33_budget_uncertainty.pdf\endcsname{3}%
\expandafter\def\csname KMP/01/33_budget_uncertainty.pdf\endcsname{3}
\expandafter\def\csname KMF/01/34_noise_filter.pdf\endcsname{4}%
\expandafter\def\csname KMP/01/34_noise_filter.pdf\endcsname{4}
\expandafter\def\csname KMF/01/35_regularized_escape.pdf\endcsname{5}%
\expandafter\def\csname KMP/01/35_regularized_escape.pdf\endcsname{5}
\expandafter\def\csname KMF/01/36_budget_product.pdf\endcsname{6}%
\expandafter\def\csname KMP/01/36_budget_product.pdf\endcsname{6}
\expandafter\def\csname KMF/01/37_solver_amplification.pdf\endcsname{7}%
\expandafter\def\csname KMP/01/37_solver_amplification.pdf\endcsname{7}
\expandafter\def\csname KMF/01/38_objective_certificate.pdf\endcsname{8}%
\expandafter\def\csname KMP/01/38_objective_certificate.pdf\endcsname{8}
\expandafter\def\csname KMF/01/39_covector_metric.pdf\endcsname{9}%
\expandafter\def\csname KMP/01/39_covector_metric.pdf\endcsname{9}
\expandafter\def\csname KMF/01/40_stopping_schedule.pdf\endcsname{10}%
\expandafter\def\csname KMP/01/40_stopping_schedule.pdf\endcsname{10}
\expandafter\def\csname KMF/01/figures/31_nested_energy.pdf\endcsname{1}%
\expandafter\def\csname KMP/01/figures/31_nested_energy.pdf\endcsname{1}
\expandafter\def\csname KMF/01/figures/32_budget_certificate.pdf\endcsname{2}%
\expandafter\def\csname KMP/01/figures/32_budget_certificate.pdf\endcsname{2}
\expandafter\def\csname KMF/01/figures/33_budget_uncertainty.pdf\endcsname{3}%
\expandafter\def\csname KMP/01/figures/33_budget_uncertainty.pdf\endcsname{3}
\expandafter\def\csname KMF/01/figures/34_noise_filter.pdf\endcsname{4}%
\expandafter\def\csname KMP/01/figures/34_noise_filter.pdf\endcsname{4}
\expandafter\def\csname KMF/01/figures/35_regularized_escape.pdf\endcsname{5}%
\expandafter\def\csname KMP/01/figures/35_regularized_escape.pdf\endcsname{5}
\expandafter\def\csname KMF/01/figures/36_budget_product.pdf\endcsname{6}%
\expandafter\def\csname KMP/01/figures/36_budget_product.pdf\endcsname{6}
\expandafter\def\csname KMF/01/figures/37_solver_amplification.pdf\endcsname{7}%
\expandafter\def\csname KMP/01/figures/37_solver_amplification.pdf\endcsname{7}
\expandafter\def\csname KMF/01/figures/38_objective_certificate.pdf\endcsname{8}%
\expandafter\def\csname KMP/01/figures/38_objective_certificate.pdf\endcsname{8}
\expandafter\def\csname KMF/01/figures/39_covector_metric.pdf\endcsname{9}%
\expandafter\def\csname KMP/01/figures/39_covector_metric.pdf\endcsname{9}
\expandafter\def\csname KMF/01/figures/40_stopping_schedule.pdf\endcsname{10}%
\expandafter\def\csname KMP/01/figures/40_stopping_schedule.pdf\endcsname{10}
\expandafter\def\csname KMF/01/figures/generated/10_closed_range_plot.pdf\endcsname{11}%
\expandafter\def\csname KMP/01/figures/generated/10_closed_range_plot.pdf\endcsname{11}
\expandafter\def\csname KMF/01/figures/generated/11_nested_projection_3d.pdf\endcsname{12}%
\expandafter\def\csname KMP/01/figures/generated/11_nested_projection_3d.pdf\endcsname{12}
\expandafter\def\csname KMF/01/figures/generated/12a_moving_line_geometry.pdf\endcsname{13}%
\expandafter\def\csname KMP/01/figures/generated/12a_moving_line_geometry.pdf\endcsname{13}
\expandafter\def\csname KMF/01/figures/generated/12b_moving_line_norm.pdf\endcsname{14}%
\expandafter\def\csname KMP/01/figures/generated/12b_moving_line_norm.pdf\endcsname{14}
\expandafter\def\csname KMF/01/figures/generated/15_protected_geometry.pdf\endcsname{15}%
\expandafter\def\csname KMP/01/figures/generated/15_protected_geometry.pdf\endcsname{15}
\expandafter\def\csname KMF/01/figures/generated/16_dyadic_support.pdf\endcsname{16}%
\expandafter\def\csname KMP/01/figures/generated/16_dyadic_support.pdf\endcsname{16}
\expandafter\def\csname KMF/01/figures/generated/17_amplification.pdf\endcsname{17}%
\expandafter\def\csname KMP/01/figures/generated/17_amplification.pdf\endcsname{17}
\expandafter\def\csname KMF/01/figures/generated/18_rank_loss.pdf\endcsname{18}%
\expandafter\def\csname KMP/01/figures/generated/18_rank_loss.pdf\endcsname{18}
\expandafter\def\csname KMF/01/figures/generated/19_branches.pdf\endcsname{19}%
\expandafter\def\csname KMP/01/figures/generated/19_branches.pdf\endcsname{19}
\expandafter\def\csname KMF/01/figures/generated/20_schedule.pdf\endcsname{20}%
\expandafter\def\csname KMP/01/figures/generated/20_schedule.pdf\endcsname{20}
\expandafter\def\csname KMF/01/figures/generated/21_mismatch.pdf\endcsname{21}%
\expandafter\def\csname KMP/01/figures/generated/21_mismatch.pdf\endcsname{21}
\expandafter\def\csname KMF/01/figures/generated/22_gain_budget.pdf\endcsname{22}%
\expandafter\def\csname KMP/01/figures/generated/22_gain_budget.pdf\endcsname{22}
\expandafter\def\csname KMF/01/figures/generated/23_cycle_primitive.pdf\endcsname{23}%
\expandafter\def\csname KMP/01/figures/generated/23_cycle_primitive.pdf\endcsname{23}
\expandafter\def\csname KMF/01/figures/generated/24_reflection_cycle.pdf\endcsname{24}%
\expandafter\def\csname KMP/01/figures/generated/24_reflection_cycle.pdf\endcsname{24}
\expandafter\def\csname KMF/01/figures/generated/25_summable_path.pdf\endcsname{25}%
\expandafter\def\csname KMP/01/figures/generated/25_summable_path.pdf\endcsname{25}
\expandafter\def\csname KMF/01/figures/generated/26_residual_bursts.pdf\endcsname{26}%
\expandafter\def\csname KMP/01/figures/generated/26_residual_bursts.pdf\endcsname{26}
\expandafter\def\csname KMF/01/figures/generated/27_path_limits.pdf\endcsname{27}%
\expandafter\def\csname KMP/01/figures/generated/27_path_limits.pdf\endcsname{27}
\expandafter\def\csname KMF/01/figures/generated/28_escaping_repair.pdf\endcsname{28}%
\expandafter\def\csname KMP/01/figures/generated/28_escaping_repair.pdf\endcsname{28}
\expandafter\def\csname KMF/01/figures/generated/29_transport_cost.pdf\endcsname{29}%
\expandafter\def\csname KMP/01/figures/generated/29_transport_cost.pdf\endcsname{29}
\expandafter\def\csname KMF/01/figures/generated/30_phase.pdf\endcsname{30}%
\expandafter\def\csname KMP/01/figures/generated/30_phase.pdf\endcsname{30}
\let\KMOriginalGraphics\includegraphics
\DeclareDocumentCommand{\KMchaptergraphic}{O{}m}{%
  \ifcsname KMF/01/#2\endcsname
    \typeout{KMF:01:\csname KMF/01/#2\endcsname}%
    \csname KMpacked/fig01-\csname KMF/01/#2\endcsname\endcsname{#1}%
  \else
    \PackageError{Volume}{Unknown graphic #2 in work 01}{Check the figure map.}%
  \fi
}

\KMflowpart\KMflexfloats

\hypersetup{pageanchor=true}
\setcounter{part}{\csname KMbackstate01part\endcsname}
\setcounter{chapter}{\csname KMbackstate01chapter\endcsname}
\setcounter{section}{\csname KMbackstate01section\endcsname}
\setcounter{subsection}{\csname KMbackstate01subsection\endcsname}
\setcounter{subsubsection}{\csname KMbackstate01subsubsection\endcsname}
\setcounter{equation}{\csname KMbackstate01equation\endcsname}
\setcounter{figure}{\csname KMbackstate01figure\endcsname}
\setcounter{table}{\csname KMbackstate01table\endcsname}
\setcounter{footnote}{\csname KMbackstate01footnote\endcsname}
\setcounter{tocdepth}{\csname KMbackstate01tocdepth\endcsname}
\setcounter{secnumdepth}{\csname KMbackstate01secnumdepth\endcsname}
\setcounter{theorem}{\csname KMbackstate01theorem\endcsname}
\setcounter{KMseriesheading}{\csname KMbackstate01KMseriesheading\endcsname}
\KMstartapp{\pdfbookmark[1]{Appendices to Chapter 1}{kmappgroup01}We return to the examples to identify which assumptions each construction uses. The last two appendices compare proof methods and develop the analytic tools.}
\appendix\KMletterheads
\begingroup\def\KMnumber{A01}
\KMindex{Appendix contents}{k}
\endgroup
%
\par

\chap{A reader's workshop}\label{app:01:A}\label{w01:app:workshop}
These short problems isolate choices that recur in the main development. Each has a complete solution. They are reading exercises and direct applications of the cited theory, not additional entries in the formal theorem inventory.

\subsection*{1. A stable limit does not make every seed persistent}
At every level take \(X_n=\{0,1\}\), with each bonding map sending both elements to zero. Find the inverse limit and the image of evaluation at every level. Does nonemptiness of every finite fiber make the seed one extendable?

\textbf{Solution.} For a coherent family, \(x_n=\rho_n(x_{n+1})=0\) for every \(n\). The all-zero family is coherent and is therefore the only point. Every evaluation image is \(\{0\}\). Equivalently, the image of restriction from any strictly later level is already \(\{0\}\), so the persistent image is \(\{0\}\). The seed one never extends. This is compatible with Proposition~\ref{w01:KS58}, which proves nonemptiness and characterizes the persistent image, not surjectivity of every evaluation.

\subsection*{2. A residual chart can change without changing the defect}
Let \(d:\R^2\to\R\) be \(d(u,r)=r\). For \(a\in\R\), let \(A_a(r)=(ar,r)\). Compute the exact repair \(P_a\), compare it with \(P_b\), and decide when they commute.

\textbf{Solution.} Since \(dA_a=I\),
\[
 P_a(u,r)=(u-ar,0),\qquad
 P_b(u,r)-P_a(u,r)=((a-b)r,0).
\]
Both fix the horizontal exact axis. Thus \(P_aP_b=P_b\) and \(P_bP_a=P_a\). They commute exactly when they are equal, which occurs exactly when \(a=b\), as can be checked at input \((0,1)\). Every repair has zero residual. The different answers reflect the different right inverses, as in Theorem~\ref{w01:KS65}.

\subsection*{3. Pairwise invertibility does not supply a triple law}
Let \(t\) be a nonidentity transposition in \(S_3\). Suppose three proposed overlap comparisons require frames \(b_0,b_1,b_2\) satisfying
\[
 b_1=tb_0,\qquad b_2=tb_1,\qquad b_2=tb_0.
\]
Every comparison is individually invertible. Can the three frames exist?

\textbf{Solution.} The first two equations give \(b_2=t^2b_0=b_0\). The third then gives \(b_0=tb_0\), and right cancellation gives \(t=1\), contrary to the assumption. Invertibility of every proposed overlap map does not prove the composition law needed for descent. Theorem~\ref{w01:KS34} applies to data satisfying that law, not to arbitrary lists of pairwise isomorphisms.

\subsection*{4. Zero noisy output is not a certificate of reference exactness}
Take \(D(a,b)=a\), \(\widetilde D(a,b)=a+\tfrac1{10}b\), and input \(x=(-10,100)\). The measured operator returns zero exactly. Find the distance to the reference kernel and evaluate the reference uncertainty bound.

\textbf{Solution.} The reference kernel is the vertical axis, so the distance is ten. Its residual gain is one, and the operator error norm is \(1/10\). With \(y=0\) and \(\eta=0\), Proposition~\ref{w01:KS69} gives
\[
 \dist(x,\ker D)\le\frac1{10}\sqrt{10^2+100^2}=\sqrt{101}.
\]
The true distance ten is below this bound. A formula omitting the operator-error term would instead claim a zero distance, which is false. The input is exact for the measured model and not for the reference one.

\subsection*{5. A prefix computation can hide a wraparound defect}
On a four-cycle, take proposed differences \((2,-1,3,-3)\) and anchor zero. Integrate the first three edges. Which equation fails, and what changes when only the final edge is allowed to move?

\textbf{Solution.} The first three edges give values \((0,2,1,4)\). Their required last difference is \(x_0-x_3=-4\), not \(-3\). The total prescribed sum is one, so the original loop has no realization. Keeping the first three edges forces the unique correction \((2,-1,3,-4)\), whose sum is zero. This is a protected repair of the edge data. It is not a realization of the original data without modification.

\subsection*{6. Residual decay can hide unprotected drift}
In maximum-norm $\R^3$, use $p(s,u,r)=s$ and $d(s,u,r)=r$. Compare the paths $(1,0,(n+1)^{-1})$ and $(1,H_n,(n+1)^{-1})$, where $H_n=\sum_{j=1}^{n}1/j$. Which hypotheses distinguish them?

\textbf{Solution.} Both preserve $p=1$ and have the same residual ratios $(n+1)/(n+2)$. The first moves by $1/((n+1)(n+2))$ and converges to $(1,0,0)$. The second moves by $1/(n+1)$ and has an unbounded second coordinate. In the variable-rate theorem, the first has $C_n=1/(n+2)$ and a summable weighted budget. The second has $C_n=1$, making that budget harmonic and divergent. The difference is movement, not residual decay or semantic preservation.

\subsection*{7. How a finite observation changes the apparent rate}
Let $\eta_n=1/(n+1)$. Find its profile after sampling at $\phi(k)=2^k-1$. Does the new profile prove exponential convergence in the original index?

\textbf{Solution.} The sampled value is $\eta_{\phi(k)}=2^{-k}$. Recovering the original index gives $k=\log_2(n+1)$ on the sampled stages, so the value is still $1/(n+1)$. The schedule preserves vanishing but changes the meaning of the horizontal axis. No faster original process has been proved. Proposition~\ref{w01:KS75} is a convergence equivalence under a monotone cofinal schedule, not a rate-invariance theorem.

\subsection*{8. What does a zero floor fail to certify?}
For the diagonal model of Section~\ref{w01:sec:escape}, can an exact protected answer exist in $\ell^2\oplus\R$? Does a coherent family of exact finite prefixes exist? Explain why the answers differ without contradicting finite-fiber existence.

\textbf{Solution.} Exactness with protected value one forces every sequence coordinate to equal minus one. This is not square summable, so there is no protected Hilbert answer. Each finite prefix nevertheless has the unique solution $(-1,\ldots,-1;1)$, and these solutions are coherent under truncation. Their inverse limit contains the all-minus-one sequence in the full product. The finite-fiber theorem supplies that coherent point. It does not prove that the point is in the image of the square-summable semantic space. The correction image is dense but does not contain the raw residual, so its floor is zero and its algebraic class is nonzero.

\subsection*{9. A phase witness without enumerating every gauge}
For $c(x,y)=x_2y_1$ on $\mathbf F_2^2$, show that no scalar coboundary equals $c$. Then compute the square of the lifted label $(0,e_1+e_2)$ in the eight-element extension.

\textbf{Solution.} Scalar coboundaries $a(x)+a(y)-a(x+y)$ are symmetric, but $c(e_1,e_2)=0$ and $c(e_2,e_1)=1$. Thus no scalar coboundary equals $c$. For $x=e_1+e_2$, $c(x,x)=1$, so $(0,x)^2=(1,0)$ and its fourth power is the identity. The corresponding matrix is $XZ$, whose square is $-I$. The additional phase bit records precisely the sign lost by projecting back to the four-label group.

\subsection*{10. The finite energy identity}
In $\R^2$, first prescribe $a_1+a_2=1$, then also prescribe $a_1=3/4$. Find the two minimum norm corrections and check the exact nested-affine identity.

\textbf{Solution.} The first correction is $(1/2,1/2)$, with energy $1/2$. The second is $(3/4,1/4)$, with energy $5/8$. Their difference has squared norm $1/8=5/8-1/2$. The identity uses the affine nature of both constraint sets. For the nested closed convex sets $[1,\infty)$ and $[2,\infty)$ in $\R$, the minimum points instead have squared difference one and energy difference three.

\subsection*{11. A basis is not automatically an isometry}
In Euclidean $\R^2$, let $p(a)=a_1-2a_2$, $d(a)=a_1$, $r=1$, and $\alpha=1$. Compute the protected regularized correction using the basis $(2,1)$ of the kernel. What changes if the Gram matrix is omitted?

\textbf{Solution.} The coordinate $c$ gives $a=(2c,c)$, with $S=2$ and $G=5$. The normal equation is $9c=2$, so $a=(4/9,2/9)$. Its objective is $5/9$. Replacing $G$ by one gives $c=2/5$ and $a=(4/5,2/5)$, whose actual ambient objective is $21/25>5/9$. That replacement solves a different metric problem.

\subsection*{12. A robust negative certificate}
A nominal scalar system has $T=1$, $r=1$. The operator error is at most $1/10$ and the data error at most $1/20$. Can a correction of norm at most $1/2$ achieve true residual at most $3/10$? What does the same test say at budget two?

\textbf{Solution.} At budget $1/2$, the nominal optimum is $1/2$. Subtracting $1/20+(1/10)(1/2)$ leaves $2/5>3/10$, so the proposed accuracy is excluded for every admissible true model. At budget two, the lower estimate is negative and clips to zero. It excludes nothing. The disappearance of this certificate is not proof of exact feasibility.

\subsection*{13. A smaller coordinate residual without a better correction}
For the protected example in Section~\ref{w01:sec:inexact-repair}, keep the same correction $(1/4,1/4)$ but replace the kernel basis $B=(1,1)^{\mathsf T}$ by $B'=B/100$. Compute the coordinate normal residual and its actual Hilbert norm.

\textbf{Solution.} In the original basis, $c=1/4$, $G=2$ and $q=3c-1=-1/4$. In the new basis, $c'=25$, $G'=1/5000$ and $q'=-1/400$. The coordinate residual is one hundred times smaller, but
\[
 (q')^{\mathsf T}(G')^{-1}q'=\frac{5000}{160000}=\frac1{32}
 =q^{\mathsf T}G^{-1}q.
\]
The physical correction and the certificate have not improved. The changed number records a changed basis.

\subsection*{14. How small must the solver residual be?}
For $n\ge1$, suppose $\alpha_n=n^{-2}$, the measured-data error is bounded by $n^{-2}$, and the exact-data regularized corrections converge to the desired minimum-norm answer. Does a solver normal-residual tolerance $n^{-2}$ guarantee convergence of the proposals? Give a sufficient replacement.

\textbf{Solution.} The noise term is at most $1/(2n)$, but the solver term is at most one. Thus the displayed tolerance does not provide the required guarantee. The scalar counterexample $T=0$, $r=0$, $a_n=1$ meets it and does not approach the exact optimizer. Replacing it by $n^{-3}$ makes the solver term at most $1/n$, so the triangle inequality and the assumed vanishing bias prove convergence. This is a sufficient worst-case rule, not a necessary condition for every particular operator.

\subsection*{15. Exact optimization of measured data is not exact realization}
Let $d$ be the identity on $\R$, protect no nonzero observable, take raw input $f=2$, measured residual $r=1$, and $\alpha=1$. Find the exact measured-data optimizer and compare the fit residual with the actual repaired residual.

\textbf{Solution.} The objective $(a-1)^2+a^2$ is minimized at $a=1/2$. Its normal residual is zero, so the solver certificate is exact. The measured fit residual is $r-da=1/2$. The actual repaired candidate is $f-a=3/2$, whose model residual is $3/2$. The difference is $df-r=1$. A certificate about solving the measured optimization problem does not remove measurement error or the regularization bias.

\subsection*{A checklist for applying the theory}
Before selecting a theorem, state the raw and exact objects, the coefficient structure, the maps that relate views, and the data that must remain fixed. Then ask which conclusion is needed: existence, a description of all answers, an identification-preserving comparison, a stable distance estimate, or an executable finite certificate. Finally record the hypotheses that make that conclusion available.

The examples above fail only when one of those distinctions is suppressed. The missing information is not supplied by giving the same construction a more general name.

%
\par

\chap{A hypothesis atlas}\label{app:01:B}\label{w01:app:hypotheses}
We group the main hypotheses by the conclusion we seek. The references lead directly to the relevant statements and proofs.

\subsection{Existence and identification}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.24\linewidth}p{.48\linewidth}p{.21\linewidth}@{}}
\toprule Desired conclusion & Data and hypotheses to establish & Main entry\\\midrule\endhead
A coherent family & A view system with its actual restrictions and all compatibility equations. Nonemptiness is separate. & \ref{w01:KS01}--\ref{w01:KS03}\\[4pt]
A prescribed extension & The declared partial section and an actual vanishing relative obstruction, or matching data on a transition cover. & \ref{w01:KS04}, \ref{w01:KS09}, \ref{w01:KS14}\\[4pt]
A unique extension & Existence and vanishing of the invisible coherent ambiguity, not existence alone. & \ref{w01:KS10}, \ref{w01:KS32}\\[4pt]
An infinite point from finite views & A sequential inverse system with nonempty finite fibers, or another proved lifting/compactness hypothesis. A prescribed value must lie in the persistent image. & \ref{w01:KS54}, \ref{w01:KS58}\\[4pt]
Descent of objects and witnesses & The actual groupoid data, coherent overlap isomorphisms, and a composition-covering family on the specified site. & \ref{w01:KS34}--\ref{w01:KS36}\\[4pt]
Invariance of a boundary problem & An identified boundary and the specified comparison equivalences. Literal freezing of every representative is a different construction. & \ref{w01:KS38}--\ref{w01:KS39}, \ref{w01:KS68}\\[4pt]
The same limit from two paths & Convergence of both paths in a metric space and a pairwise distance budget tending to zero. & \ref{w01:KS74}\\
\bottomrule
\end{longtable}

\subsection{Approximation and numerical meaning}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.24\linewidth}p{.48\linewidth}p{.21\linewidth}@{}}
\toprule Desired conclusion & Data and hypotheses to establish & Main entry\\\midrule\endhead
An exact limit of approximations & Completeness, a nonnegative lower semicontinuous residual, vanishing residuals, and summable candidate movement. & \ref{w01:KS71}--\ref{w01:KS72}\\[4pt]
A protected exact limit & In addition, continuity of the protected map and preservation along the candidate path. & \ref{w01:KS73}\\[4pt]
Exact cancellation from zero floor & Closedness of the actual admissible residual image. Without it only closure membership follows. & \ref{w01:KS76}--\ref{w01:KS77}\\[4pt]
A stable residual-to-distance bound & The required closed range or bounded inverse in the declared normed model. In a protected problem, use the restriction to $\ker p$. & \ref{w01:KS43}, \ref{w01:KS56}\\[4pt]
A controlled moving exact space & Two residual certificates, or a proved split-surjective regime with the strict smallness condition. Norm closeness alone does not preserve rank. & Section~\ref{w01:sec:motion}\\[4pt]
An independent object distance & An arrow category and an extended nonnegative cost with zero identity cost and composition subadditivity. Separation is another question. & \ref{w01:KS78}--\ref{w01:KS79}\\
\bottomrule
\end{longtable}

\subsection{Bounded budgets, regularization, and solver certificates}
Every entry has a printed proof. We collect the hypotheses in the table below.
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.24\linewidth}p{.48\linewidth}p{.21\linewidth}@{}}
\toprule Desired conclusion & Data and hypotheses to establish & Main entry\\\midrule\endhead
An exact answer from bounded approximations & A fixed bounded linear equation between real Hilbert spaces, residual convergence, and a uniform correction bound. & \ref{w01:WR01}\\[4pt]
Strong convergence of finite repairs & Nested nonempty closed affine constraints, minimum norm answers, and a uniform energy budget. & \ref{w01:WR02}\\[4pt]
A sharp finite-budget exclusion & The correction ball, the restricted adjoint, and a dual witness in the unit ball. & \ref{w01:WR03}--\ref{w01:WR04}\\[4pt]
Robustness to model uncertainty & A fixed correction space and certified operator and data error bounds. & \ref{w01:WR05}\\[4pt]
A unique protected regularized answer & Positive regularization parameter and the actual Hilbert metric on the protected kernel. & \ref{w01:WR06}--\ref{w01:WR07}\\[4pt]
A convergent regularization limit & Actual attainment of the projected datum, not merely its membership in the closure. & \ref{w01:WR08}\\[4pt]
A noisy convergent answer & The same attained datum, vanishing parameter, and noise divided by the square root of the parameter tending to zero. & \ref{w01:WR09}, \ref{w01:WR12}\\[4pt]
A leading approximation-cost constant & The explicit diagonal model and a proof controlling its infinite Riemann-sum tails. & \ref{w01:WR10}--\ref{w01:WR11}\\[4pt]
A certified inexact optimizer & Positive parameter, the actual normal residual in the protected Hilbert norm, or an exact primal and dual gap. & \ref{w01:WR13}--\ref{w01:WR14}\\[4pt]
A basis-independent solver residual & A full independent kernel basis and its Gram inverse. The normal-equation coordinate residual is a covector. & \ref{w01:WR15}\\[4pt]
A convergent stopping schedule & Attained projected datum and separate vanishing bias, rescaled data noise, and rescaled normal residual. & \ref{w01:WR16}\\\bottomrule
\end{longtable}

\subsection{Three questions before using a finite check}
First determine whether the tested object is the actual object in the theorem. A scalar simulation can illustrate an operator-valued statement without checking every dependent fiber. Next determine whether the test checks a universal finite domain or a selected finite range. Finally identify any limit that remains outside the computation.

For the phase extension we check all eight elements. In the diagonal example the rational sums verify the displayed enclosures. To prove nonexistence we still need the infinite square-summability condition.

%
\chap{Notation and comparison of hypotheses}\label{app:01:C}\label{w01:app:concordance}
\subsection{Notation}
\begin{longtable}{@{}p{.25\linewidth}p{.7\linewidth}@{}}
\toprule
Symbol & Meaning\\\midrule\endhead
\(\V,F_v,f^*\) & A declared view category, its fibers, and contravariant restrictions.\\
\(\Gamma(F)\) & The strict set of coherent global families.\\
\(\Gamma_U(F),\Ext_U(s)\) & Partial sections on a full patch and their global extension fiber.\\
\(\delta,\partial,d,D\) & Respectively the view differential, tower differential, a model residual, and a Hilbert defect operator. Each target is declared where used.\\
\(p,p_U,p_L\) & A protected observable, restriction to prescribed views, and an innovation observable depending on the splitting.\\
\(\mathfrak o_U,H_U\) & The existence obstruction and the group of invisible coherent changes. Additive and nonabelian conventions are stated separately.\\
\(C_j,J_j,Q_N,S_N\) & Coarsener, chosen lift, restored coarse remainder, and retained finite reconstruction.\\
\(c_f,a_v\) & Coherent nonabelian transition labels and gauge values.\\
\(\mathfrak K_G,J_{\rm comp}\) & The cocycle patch groupoid and its composition-support topology.\\
\(\mathcal E_b(R)\) & Realizations equipped with an actual identification of their boundary with \(b\).\\
\(T_i,K_{ij},R_p\) & Transport to the root, the corresponding root loop operator, and reconstruction from the root.\\
\(\mathcal H,q,P\) & Root residual, an orthogonal kernel projector, and the explicitly defined model repair. A graph repair need not be orthogonal in the global maximum norm.\\
\(\pi_{W,U},H_U\) & The map forgetting part of the prescription and the corresponding invisible coherent ambiguity.\\
\(\phi,\operatorname{EventualHom}\) & A monotone source schedule and transport classes modulo eventual equality.\\
\(\chi_A,M=SA-BC\) & Split exact/residual coordinates and the mismatch between chosen repair lifts.\\
\(\omega,Q_n,C_n,b_n\) & A residual, its prefix-product rate, movement coefficient, and summable step budget. Here $Q_n$ is not the dyadic remainder operator $Q_N$.\\
\(\nu_B,d_W,d_W^{\mathrm{sym}}\) & Residual floor, extended directed transport distance, and its symmetric maximum.\\
\(c(x,y),\kappa(x,y)\) & The two-bit pair phase and its antisymmetric scalar-gauge invariant.\\
\(H,T,r\) & In the budget sections, $H=\ker p$ with its inherited Hilbert metric, $T=d|_H$, and $r=df$ for the true raw residual. Measured data are declared separately.\\
\(\beta_{T,r}(M),a_\alpha\) & Minimum residual at correction budget $M$, and the quadratic regularized correction.\\
\(C,b,q\) & Closure of the correction image, its projection of the residual, and the irreducible residual floor.\\
\(v,g,e,\mathcal D_\alpha\) & Fit residual, Hilbert normal residual, optimizer error, and regularized dual objective in the solver sections.\\
\(B,G,q\) & Kernel basis, its Gram matrix, and the coordinate normal covector. This $q$ is not the scalar residual floor used earlier.\\
\(\simeq,\simeq_L\) & A specified equivalence, and a continuous linear equivalence. Neither notation alone asserts an isometry.\\
\bottomrule
\end{longtable}

\subsection{Comparing two formulations}
We compare source and target spaces, then the norm and the permitted corrections. In an error estimate we also check which quantities are fixed before the error is chosen.

%
\par

\chap{Two approaches to bounded realization}\label{app:01:D}\label{w01:app:written}
We compare the compactness argument with the weak-subsequence argument and follow their consequences for the budget and the stopping rule.

\subsection{Bounded realization and budget geometry}\label{w01:app:wr-source-map}
For a bounded linear map between real Hilbert spaces, compactness of the dual ball and the Riesz isometry give an exact preimage subject to the same norm bound as the approximants. In the text we use Lemma~\ref{w01:lem:weak-subsequence}. Neither route requires separability or closed range. Neither asserts strong convergence of the original approximating sequence.

The nested-constraint theorem constructs the minimum-norm points of nonempty closed affine sets. It proves the exact energy identity, norm monotonicity, and the equivalence between a nonempty intersection and bounded minimum norms. Under that bound, the corrections converge strongly to the unique minimum-norm point of the intersection. If the intersection is empty, their norms tend to infinity. The affine assumption is retained: for general convex sets the corresponding energy statement is an inequality.

The protected application uses the actual subtype $\ker p$ with its inherited Hilbert norm. It constructs a repaired candidate preserving the declared observable and the original correction budget.

The budget-profile theorems concern bounded operators between real complete Hilbert spaces. The budget is nonnegative and may be zero. Attainment of a residual minimum over a bounded correction ball does not require the entire operator range to be closed. The sharp support formula supplies an actual maximizing witness, expressed formally by \code{IsGreatest}. It does not infer attainment from the mere existence of a supremum.

The robustness comparison uses the same correction space for both problems. Its bound $\delta+\eta M$ controls data and operator uncertainty at budget $M$. A changing protected kernel is a different problem and is not covered by that estimate.

\subsection{Regularization, noise, and stopping}
For positive parameter $\alpha$, the regularized normal operator is constructed as a continuous linear equivalence. Its inverse defines the correction. We prove uniqueness, the energy identity, parameter monotonicity, budget optimality, and the two data-sensitivity estimates. The fixed-space protected application uses the restricted operator and its actual adjoint.

The limit theory distinguishes projection onto the closure of the range from membership in the range itself. Fitted values converge to the projected datum and residual norms converge to the irreducible floor. If that projected datum is attained, the corrections converge in norm to its unique minimum-norm preimage. Otherwise their norms tend to infinity. The data and stopping theorems use this limit theorem together with their explicit parameter, noise, and solver-tolerance assumptions.

The stopping theorem compares proposals, exact regularized corrections, and the intended minimum correction in one fixed Hilbert model. It includes the pointwise three-term bound and the convergence conclusion. Protection is exact at every index. The explicit diagonal schedule at the end of Section~\ref{w01:sec:stopping-rules} combines this solver bound with the formalized noisy rate in Corollary~\ref{w01:WR12}. The declaration \path{DiagonalRegularization.diagonal_inexact_rounded_rate} proves this specialization with the literal ceiling, the data-noise hypothesis, and the actual measured-data normal-residual bound. The exact-data bias estimate is derived rather than assumed.

\subsection{Certificates and their coordinate metric}
The solver certificate controls correction error, fitted error, and objective excess through the actual Hilbert normal residual. The primal and dual identity supplies objective bracketing and a correction-distance bound for an arbitrary dual witness. These are universal statements over the declared Hilbert spaces, with $\alpha>0$ wherever coercivity is used.

The coordinate certificate uses a basis of the entire permitted correction space, with its inherited Hilbert metric. The proof derives invertibility of the Gram matrix from that basis, identifies the coordinate residual with the pairings of the Hilbert normal residual, and proves
\[
 g=BG^{-1}q,\qquad \norm g^2=q^{\mathsf T}G^{-1}q.
\]
Every invertible basis change is allowed. The changed coordinates describe the same correction, the residual transforms as a covector, and the displayed squared norm is invariant. The proof includes the zero-dimensional correction space. It does not replace the Hilbert norm by a coordinate supremum norm or assume that the basis is orthonormal. These metric identities hold for every real $\alpha$. The optimizer estimates still require positive $\alpha$.

\subsection{The infinite diagonal example}
In the real Hilbert space of square-summable sequences, we can also start indexing at zero. Then $j$ corresponds to $n=j+1$ in the text.

The first pair identifies the universal regularized correction, proves it is the unique global minimizer, equates the infinite squared norms with $A_m$ and $B_m$, and proves all four global bounds and both nonnegative omitted-tail bounds. The asymptotic theorem proves both scalar limits, the budget-profile limit $\pi/4$ over all real $M$ tending to infinity, and the hard-prefix comparison with constant one. Its budget conclusion is not restricted to the regularization mesh.

The noisy theorem uses the actual attainable datum and its minimum-norm preimage. It retains the literal ceiling in $m=\lceil\delta^{-2/3}\rceil$ and proves both displayed inequalities for every Hilbert perturbation within the stated noise bound. The bias estimate is derived within the model. The inexact rate adds the stated solver tolerance to this same model and parameter choice.

The range obstruction uses actual unit coordinate vectors with residual norm $1/(j+1)$ and applies the general unit-witness theorem. The hard-prefix images converge in Hilbert norm to $w$, placing it in the closure of the range. An exact preimage would have every coordinate equal to one, contradicting square summability. See also the example following Theorem~\ref{w01:KS43}. The finite enclosures illustrate the infinite estimates.

For the correspondence between these arguments and the source declarations, see the \hyperlink{kmformal}{guide to the formal proofs}.

%
\par

\chap{Analytic facts used in the proofs}\label{app:01:E}\label{w01:app:proof-tools}
This appendix supplies the analytic ingredients used at several points in the book. They are classical facts, not additional novelty claims. Writing out their proofs makes the dependence on completeness, convexity, the inner product, and the declared operator norm visible. The statements are restricted to the real Hilbert and real Banach settings used in the main arguments. They provide background support for the main results.

The projection and inverse constructions also appear in the library cited in \cite{w01:mathlib-projection,w01:mathlib-banach}. The regularization context is also discussed in \cite{w01:clason-inverse}.

\subsection{Projection onto a closed convex set}
\begin{lemma}[Existence, uniqueness, and the variational inequality]\label{w01:lem:projection-tool}
Let \(H\) be a real Hilbert space, let \(C\subseteq H\) be nonempty, closed, and convex, and fix \(x\in H\). There is a unique \(c\in C\) minimizing \(\norm{x-c}\). It is characterized by
\begin{equation}\label{w01:eq:projection-variational}
 \langle x-c,z-c\rangle\le0\qquad(z\in C).
\end{equation}
If \(C=c_0+L\) is a closed affine subspace with direction space \(L\), the condition is \(x-c\perp L\).
\end{lemma}
\begin{proof}
\textbf{Produce a Cauchy minimizing sequence.} Put \(d=\inf_{z\in C}\norm{x-z}\). Nonemptiness makes this a finite nonnegative real number. Choose \(c_n\in C\) so that \(\norm{x-c_n}\to d\). Convexity places \((c_n+c_m)/2\) in \(C\). The parallelogram identity gives
\[
 \norm{c_n-c_m}^2
 =2\norm{x-c_n}^2+2\norm{x-c_m}^2
   -4\left\|x-\frac{c_n+c_m}{2}\right\|^2
 \le2\norm{x-c_n}^2+2\norm{x-c_m}^2-4d^2.
\]
The right side tends to zero as both indices tend to infinity. Thus \((c_n)\) is Cauchy. Completeness supplies a limit \(c\in H\), closedness puts it in \(C\), and continuity of the norm gives \(\norm{x-c}=d\). A minimizing sequence in an arbitrary closed set need not have been Cauchy. The midpoint was the essential use of convexity.

\textbf{Prove uniqueness.} If \(c,c'\in C\) both attain \(d\), the same midpoint inequality gives
\[
 \norm{c-c'}^2\le2d^2+2d^2-4d^2=0.
\]
Therefore \(c=c'\).

\textbf{Derive the variational inequality.} For \(z\in C\) and \(0<t\le1\), convexity makes \(c+t(z-c)\) feasible. Minimality and the inner-product expansion yield
\[
 0\le\norm{x-c-t(z-c)}^2-\norm{x-c}^2
   =-2t\langle x-c,z-c\rangle+t^2\norm{z-c}^2.
\]
Divide by the positive number \(t\) and let \(t\downarrow0\). This gives \eqref{w01:eq:projection-variational}. Conversely, if that inequality holds, then for every \(z\in C\),
\[
 \norm{x-z}^2
 =\norm{x-c}^2-2\langle x-c,z-c\rangle+\norm{z-c}^2
 \ge\norm{x-c}^2.
\]
It therefore characterizes the unique minimizer.

For an affine subspace, \(c+h\) and \(c-h\) are feasible for every \(h\in L\). Applying the inequality with both signs gives \(\langle x-c,h\rangle=0\). Orthogonality conversely implies the same variational inequality. In this case the preceding expansion becomes the Pythagorean equality, not merely an inequality.
\end{proof}

For a closed linear subspace \(L\), denote its projection by \(P_L\). The lemma gives a unique decomposition
\[
 x=P_Lx+(x-P_Lx),\qquad P_Lx\in L,\quad x-P_Lx\in L^\perp.
\]
Adding two such decompositions, or multiplying one by a scalar, proves linearity by uniqueness. The Pythagorean identity gives \(\norm{P_Lx}\le\norm{x}\), so \(P_L\) is bounded. It fixes \(L\), annihilates \(L^\perp\), and satisfies \(P_L^2=P_L\). For \(x,y\in H\), orthogonality gives
\[
 \langle P_Lx,y\rangle=\langle P_Lx,P_Ly\rangle
 =\langle x,P_Ly\rangle.
\]
Thus \(P_L\) is self-adjoint. These properties are conclusions of the construction, not extra data assumed for a proposed projection.

\subsection{Riesz representation and the adjoint}
\begin{lemma}[Representing a bounded functional]\label{w01:lem:riesz-tool}
For every bounded real linear functional \(\ell:H\to\R\) on a real Hilbert space, there is a unique \(u\in H\) with
\[
 \ell(h)=\langle h,u\rangle\quad(h\in H),\qquad \norm{\ell}=\norm{u}.
\]
\end{lemma}
\begin{proof}
If \(\ell=0\), take \(u=0\). Otherwise choose \(x\) with \(\ell(x)\ne0\). Boundedness makes \(L=\ker\ell\) closed. Use Lemma~\ref{w01:lem:projection-tool} to form \(v=x-P_Lx\). Then \(v\perp L\) and \(\ell(v)=\ell(x)\ne0\), in particular \(v\ne0\).

For any \(h\in H\), the vector \(h-\ell(h)v/\ell(v)\) belongs to \(L\). Pairing it with \(v\) therefore gives
\[
 \langle h,v\rangle=\frac{\ell(h)}{\ell(v)}\norm{v}^2.
\]
Consequently \(u=\ell(v)v/\norm{v}^2\) represents \(\ell\). If \(u'\) also represents it, pairing the difference of the two formulas with \(h=u-u'\) gives \(\norm{u-u'}^2=0\), hence uniqueness.

Cauchy--Schwarz gives \(|\ell(h)|\le\norm{u}\norm{h}\), so \(\norm{\ell}\le\norm{u}\). If \(u\ne0\), the unit vector \(h=u/\norm{u}\) gives the reverse inequality. The zero case was already included.
\end{proof}

Let \(T:H\to R\) be a bounded linear map between real Hilbert spaces. For fixed \(z\in R\), the functional \(h\mapsto\langle Th,z\rangle\) is bounded by \(\norm{T}\norm{z}\norm{h}\). The lemma therefore defines a unique vector \(T^*z\in H\) with
\[
 \langle Th,z\rangle=\langle h,T^*z\rangle.
\]
Uniqueness of representatives proves that \(T^*\) is linear. The same bound proves \(\norm{T^*z}\le\norm{T}\norm{z}\). Conversely,
\[
 \norm{Th}=\sup_{\norm{z}\le1}|\langle Th,z\rangle|
 \le\norm{T^*}\norm{h},
\]
where the first equality follows by testing \(z=Th/\norm{Th}\) when \(Th\ne0\). Hence \(\norm{T^*}=\norm{T}\).

The defining pairing also gives the identity
\begin{equation}\label{w01:eq:adjoint-range-orthogonal}
 (\ran T)^\perp=\ker T^*.
\end{equation}
Indeed, \(z\) is orthogonal to every \(Th\) exactly when \(\langle h,T^*z\rangle=0\) for every \(h\), which is equivalent to \(T^*z=0\). Orthogonal complements do not change on taking closure. The projection decomposition then gives
\[
 \overline{\ran T}=(\ker T^*)^\perp.
\]
This is why a self-adjoint injective operator has dense range. It does not yet say its range is closed. In the regularized normal-operator proof, the coercive lower bound supplies that separate fact.

\subsection{Why a bounded bijection has a bounded inverse}
The closed-range arguments use the inverse theorem only after proving that the relevant source and target subspaces are complete and that the restricted map is bijective. The following derivation records this analytic step explicitly.

\begin{lemma}[Baire's complete-space principle]\label{w01:lem:baire-tool}
A nonempty complete metric space cannot be the union of countably many closed sets with empty interior.
\end{lemma}
\begin{proof}
Suppose \(F_1,F_2,\ldots\) are closed with empty interior. Choose a nonempty open ball whose closed ball \(B_1\), of positive radius at most \(1/2\), avoids \(F_1\). Such a choice is possible because the complement of \(F_1\) is open and meets every nonempty open set. Recursively choose a closed ball \(B_{n+1}\) of positive radius at most \(2^{-(n+1)}\), contained in the open ball with the same center and radius as \(B_n\), and disjoint from \(F_{n+1}\). The intersection of that open ball with the complement of \(F_{n+1}\) is nonempty and open, so it contains a sufficiently small closed ball. This also covers the case of isolated points.

The centers form a Cauchy sequence: all centers after stage \(n\) lie in \(B_n\), whose diameter is at most \(2^{1-n}\). Completeness gives a limit. For each fixed \(n\), a tail of centers lies in the closed set \(B_n\), so the limit lies there. It therefore belongs to no \(F_n\), contradicting that these sets cover the space.
\end{proof}

\begin{lemma}[Continuous inverse for Banach spaces]\label{w01:lem:inverse-tool}
Let \(S:X\to Y\) be a bounded linear surjection between real Banach spaces. There is a constant \(C<\infty\) such that every \(y\in Y\) has a preimage \(x\) with \(\norm{x}\le C\norm{y}\). If \(S\) is also injective, its inverse is bounded linear.
\end{lemma}
\begin{proof}
If \(Y=\{0\}\), take the zero preimage. Otherwise write \(B_X\) for the closed unit ball. Surjectivity gives
\[
 Y=\bigcup_{n\ge1}\overline{S(nB_X)}.
\]
By Lemma~\ref{w01:lem:baire-tool}, at least one of the closed sets on the right has nonempty interior. Thus there are \(n\ge1\), \(y_0\in Y\), and \(\rho>0\) such that
\[
 B(y_0,\rho)\subseteq\overline{S(nB_X)}.
\]
Here \(B(y_0,\rho)\) is an open ball. If \(\norm{h}<\rho\), both \(y_0+h\) and \(y_0\) belong to this closure. Choose approximating image sequences for both. Subtracting their preimages shows \(h\in\overline{S(2nB_X)}\). Scaling by \(2n\) gives a constant \(c=\rho/(2n)>0\) with
\begin{equation}\label{w01:eq:inverse-closure-ball}
 B(0,c)\subseteq\overline{S(B_X)}.
\end{equation}
This only gives approximate preimages. We next turn them into an actual preimage with a summable budget.

For a nonzero residual \(r\in Y\), set \(\lambda=2\norm{r}/c\). The vector \(r/\lambda\) has norm \(c/2\), so \eqref{w01:eq:inverse-closure-ball} supplies \(z\in B_X\) with
\[
 \norm{Sz-r/\lambda}\le c/4.
\]
Then \(u=\lambda z\) satisfies
\[
 \norm{u}\le 2\norm{r}/c,\qquad
 \norm{r-Su}\le\norm{r}/2.
\]
If the residual is zero, choose \(u=0\). Start from \(r_0=y\), repeat this construction, and define \(r_{j+1}=r_j-Su_j\). Induction yields
\[
 \norm{r_j}\le2^{-j}\norm{y},\qquad
 \sum_{j\ge0}\norm{u_j}\le\frac{4}{c}\norm{y}.
\]
The series of preimages converges in \(X\) by completeness, to a vector \(x\) with the displayed norm bound. Continuity of \(S\), together with the finite telescoping equation
\[
 S\left(\sum_{j=0}^{N-1}u_j\right)=y-r_N,
\]
proves \(Sx=y\). Thus we may take \(C=4/c\).

If \(S\) is bijective, the preimage is unique. Uniqueness makes the inverse additive and homogeneous, and the bound just obtained makes it continuous. In the merely surjective case the construction does not assert a linear choice of preimage. In particular it does not assert that every Banach-space surjection has a bounded linear right inverse.
\end{proof}

For example, in Theorem~\ref{w01:KS43} the map to be inverted has source \((\ker D)^\perp\) and target \(\ran D\). Both are closed subspaces of the stated Banach spaces. The inverse lemma applies only after the proof has established those closedness and bijectivity facts. It would not apply with an unclosed range equipped with its inherited norm.

\subsection{Neumann inversion with both inverse identities}
\begin{lemma}[A strict perturbation radius]\label{w01:lem:neumann-tool}
Let \(W\) be a real Banach space and \(T:W\to W\) bounded linear, with \(\norm{T}\le\theta<1\) and \(\theta\ge0\). Then
\[
 Z=\sum_{j=0}^{\infty}T^j
\]
exists in operator norm and satisfies
\[
 (I-T)Z=Z(I-T)=I,\qquad \norm{Z}\le\frac1{1-\theta}.
\]
\end{lemma}
\begin{proof}
First recall why the space of bounded operators on \(W\) is complete. An operator-norm Cauchy sequence \(A_n\) makes \(A_nx\) Cauchy for each \(x\), and hence defines \(Ax=\lim_nA_nx\). Pointwise limits preserve linearity. The sequence of operator norms is bounded, so the pointwise limit is a bounded operator. For a fixed sufficiently large \(n\), pass \(m\to\infty\) in \(\norm{(A_n-A_m)x}\le\varepsilon\norm{x}\) to obtain \(\norm{(A_n-A)x}\le\varepsilon\norm{x}\). Taking the supremum over the unit ball proves operator-norm convergence. Completeness of \(W\) is the step that produced each pointwise limit.

Submultiplicativity gives \(\norm{T^j}\le\theta^j\), with the convention \(T^0=I\). The finite partial sums are therefore operator-norm Cauchy, since for \(M>N\),
\[
 \left\|\sum_{j=N+1}^{M}T^j\right\|
 \le\sum_{j=N+1}^{M}\theta^j\le\frac{\theta^{N+1}}{1-\theta}.
\]
Their limit \(Z\) has norm at most \(\sum_{j\ge0}\theta^j=1/(1-\theta)\). The operator identities for finite sums are
\[
 (I-T)\sum_{j=0}^{N}T^j=I-T^{N+1},\qquad
 \left(\sum_{j=0}^{N}T^j\right)(I-T)=I-T^{N+1}.
\]
Multiplication by a fixed bounded operator is continuous in operator norm, and \(\norm{T^{N+1}}\le\theta^{N+1}\to0\). Passing to the limit proves both inverse identities. When \(W\) is the zero space the same statements hold, with its unique identity map. When \(\theta=1\), the summable tail and decay used here disappear, so the proof supplies no endpoint conclusion.
\end{proof}

\subsection{The dependency order}
The analytic arguments can now be read without a circular invocation of their conclusions. Projection gives the orthogonal decomposition and Riesz representation. The latter gives adjoints and the relation between range and adjoint kernel. Baire's principle independently gives the Banach inverse theorem. Those ingredients yield closed-range estimates and the positive regularized normal inverse. Neumann's series gives the separate small-perturbation inverse and its explicit radius.

The weak-subsequence proof in Section~\ref{w01:sec:bounded-realization} uses projection onto the closed separable span generated by the sequence, followed by a coordinate diagonal argument. It does not assume that the whole ambient Hilbert space is separable. The budget-attainment and regularization-limit proofs use that sequential result. Strong convergence is proved later from the minimum-norm condition and the norm identities, not inferred from weak convergence alone.
%
\par\Needspace{5\baselineskip}
\par\medskip\phantomsection\label{w01:app:references}
\noindent\textit{Sources.} For limits and descent we use the conventions of
\cite{w01:stacks-limits,w01:stacks-stack}. Appendix~\ref{w01:app:proof-tools}
gives the analytic arguments we use repeatedly.


\KMfinish

\KMstart{A02}\def\KMnumber{02}
\def\KMchap{2}\def\KMguide{kmpart1}\def\KMpart{I}\def\KMrunning{Finite descriptions and reconstruction}\def\KMbridge{Suppose we can recover every finite quotient of a group. What do we know about the group itself? We examine how much information a marked element adds and which tests on that element admit finite descriptions.}
\def\chaptername{Chapter 2\space\textperiodcentered\space\S}
\KMreset{boundary}
\KMreset{corollary}
\KMreset{definition}
\KMreset{example}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{question}
\KMreset{remark}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother

%
\makeatletter

\definecolor{accent}{gray}{0}
\definecolor{ink}{gray}{0}
\definecolor{muted}{gray}{0.2039}
\definecolor{light}{gray}{0.9529}
\providecommand{\KomorebiTitle}{Realization Boundaries}
\providecommand{\KomorebiSubtitle}{Finite Grammar, Infinite Groups, and the Limits of Reconstruction}
\providecommand{\KomorebiSeries}{Volume II}
\providecommand{\KomorebiKind}{Modern Monograph}
\providecommand{\KomorebiEdition}{Edition date supplied by current publication build}
\providecommand{\KomorebiShortTitle}{Realization Boundaries}
\providecommand{\KomorebiCoverTitle}{Realization\\Boundaries}
\providecommand{\KomorebiTitleSize}{38}
\providecommand{\KomorebiTitleLeading}{43}
\providecommand{\KomorebiProfile}{monograph}
\providecommand{\KomorebiOrientation}{portrait}
\providecommand{\KomorebiCoverBlurb}{A single system of finite quotients can describe many different groups. Which features of a group can we recover, and what does a marked element reveal?}
\newcommand{\KomorebiSetup}{}
\newtcolorbox{readerroadmap}[1][]{monographpanel,title={A route through this section},#1}
\newtcolorbox{keyidea}[1][]{monographpanel,title={The central idea},#1}
\newtcolorbox{interpretation}[1][]{monographpanel,colback=black!2,title={How to read the result},#1}
\newtcolorbox{microexample}[1][]{monographpanel,title={A small example},#1}
\newtcolorbox{sectionrecap}[1][]{monographpanel,colback=white,title={What we have established},#1}
\newcommand{\KomorebiCover}{}
\newcommand{\KomorebiOpeningNote}[1]{\begin{readerroadmap}[title={How to use this volume}]#1\end{readerroadmap}\medskip}
\AtBeginDocument{\renewcommand{\setminus}{\mathbin{\backslash}}}

\newcommand{\Opening}[1]{\begingroup\par\medskip\noindent{\normalfont\bfseries #1\par}\medskip}
\newcommand{\ReadingPath}[1]{\par\endgroup\Needspace{4\baselineskip}\medskip{\normalfont\small\scshape\color{black}Where to continue\par}{\small #1\par}\Needspace{5\baselineskip}\medskip\pdfbookmark[2]{Overview}{w02:overview}}
\newenvironment{workednote}[1]{\begin{tcolorbox}[monographpanel,unbreakable,colback=light!55!white,title={#1}]}{\end{tcolorbox}}
\tikzset{dotbox/.style={fill=light,text=ink,minimum width=12mm,minimum height=8mm,inner sep=3pt},route/.style={-{Stealth[length=2mm]},accent,line width=0.85pt},tagline/.style={font=\sffamily\small,text=muted}}
\colorlet{Ink}{ink}
\colorlet{Accent}{accent}
\colorlet{Quiet}{muted}
\colorlet{Soft}{light}
\colorlet{KomorebiSoft}{light}
\colorlet{KomorebiPine}{accent}
\colorlet{KomorebiMuted}{muted}
\colorlet{KomorebiOchre}{KMumber}
\colorlet{KomorebiWarm}{KMsand}
\BeforeBeginEnvironment{theorem}{\par\Needspace{8\baselineskip}}
\BeforeBeginEnvironment{definition}{\par\Needspace{7\baselineskip}}
\BeforeBeginEnvironment{proposition}{\par\Needspace{5\baselineskip}}
\BeforeBeginEnvironment{lemma}{\par\Needspace{5\baselineskip}}
\BeforeBeginEnvironment{corollary}{\par\Needspace{5\baselineskip}}

\let\OriginalMathcal\mathcal
\renewcommand{\mathcal}[1]{{\OriginalMathcal{#1}}}
\let\OriginalMathbb\mathbb
\renewcommand{\mathbb}[1]{{\OriginalMathbb{#1}}}
\let\OriginalMathfrak\mathfrak
\renewcommand{\mathfrak}[1]{{\OriginalMathfrak{#1}}}

\tcbset{monographpanel/.style={enhanced,breakable,sharp corners,boxrule=0pt,colback=white,colframe=white,coltext=black,coltitle=KMnavy,colbacktitle=white,borderline west={.6pt}{0pt}{KMrule},attach title to upper={.\enspace},fonttitle=\normalfont\scshape,left=6pt,right=0pt,top=0pt,bottom=0pt,before skip=6pt,after skip=6pt}}
\makeatother
\hypersetup{bookmarksnumbered=true}
\urlstyle{same}
\renewcommand{\bibname}{References}
\setcounter{tocdepth}{1}
\setcounter{secnumdepth}{2}

\setlist{itemsep=3pt,topsep=6pt,parsep=0pt,leftmargin=1.6em}
\newtheoremstyle{research}{9pt}{9pt}{\itshape}{} {\bfseries\color{black}}{.}{0.55em}{}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{boundary}[theorem]{Boundary}
\newtheorem{question}[theorem]{Question}
\newtcolorbox{keybox}[1][]{monographpanel,#1}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\R}{\mathbb R}
\newcommand{\Tor}{\operatorname{Tor}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\den}{\operatorname{den}}
\newcommand{\Hull}{\operatorname{Hull}}
\newcommand{\Sub}{\operatorname{Sub}}
\newcommand{\srank}{\operatorname{srank}}
\newcommand{\trank}{\operatorname{trank}}
\newcommand{\fin}{\operatorname{fin}}
\newcommand{\Obs}{\mathcal F}
\newcommand{\one}{\mathbf 1}
\newcommand{\eqfin}{=^{*}}
\newcommand{\neqfin}{\ne^{*}}
\newcommand{\primes}{\mathcal P}
\newcommand{\bits}{\{0,1\}^{\N}}
\newcommand{\proofend}{\hfill$\square$}
\newcommand{\chapterintro}[1]{\noindent\textit{#1}\par\vspace{5pt}}
\newcommand{\figfile}[1]{figures/#1}
\lstset{basicstyle=\ttfamily\footnotesize,columns=fullflexible,keepspaces=true,breaklines=true,frame=single,rulecolor=\color{Quiet!35},backgroundcolor=\color{Soft},xleftmargin=4pt,xrightmargin=4pt,aboveskip=10pt,belowskip=10pt,showstringspaces=false,upquote=true}
\KomorebiSetup

\title[Realization Boundaries]{Realization Boundaries: Finite Grammar, Infinite Groups, and the Limits of Reconstruction}
\author{Komorebi P.}
\date{}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}
\providecommand{\openany}{}\renewcommand{\cleardoublepage}{\clearpage}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother
\makeatletter
\@ifundefined{color@ink}{}{\colorlet{ink}{black}}%
\@ifundefined{color@Ink}{}{\colorlet{Ink}{black}}%
\@ifundefined{color@Text}{}{\colorlet{Text}{black}}%
\@ifundefined{color@accent}{}{\colorlet{accent}{black}}%
\@ifundefined{color@Accent}{}{\colorlet{Accent}{black}}%
\@ifundefined{color@Navy}{}{\colorlet{Navy}{black}}%
\@ifundefined{color@Muted}{}{\colorlet{Muted}{black}}%
\@ifundefined{color@muted}{}{\colorlet{muted}{black}}%
\@ifundefined{color@MutedInk}{}{\colorlet{MutedInk}{black}}%
\@ifundefined{color@bodyink}{}{\colorlet{bodyink}{black}}%
\@ifundefined{color@bodyInk}{}{\colorlet{bodyInk}{black}}%
\@ifundefined{color@RCInk}{}{\colorlet{RCInk}{black}}%
\@ifundefined{color@RCPlum}{}{\colorlet{RCPlum}{black}}%
\@ifundefined{color@RCMulberry}{}{\colorlet{RCMulberry}{black}}%
\@ifundefined{color@TextInk}{}{\colorlet{TextInk}{black}}%
\@ifundefined{color@DeepBlue}{}{\colorlet{DeepBlue}{black}}%
\@ifundefined{color@PaperInk}{}{\colorlet{PaperInk}{black}}%
\@ifundefined{color@inkblack}{}{\colorlet{inkblack}{black}}%
\@ifundefined{color@Blue}{}{\colorlet{Blue}{black}}%
\@ifundefined{color@Teal}{}{\colorlet{Teal}{black}}%
\@ifundefined{color@Primary}{}{\colorlet{Primary}{black}}%
\@ifundefined{color@inktext}{}{\colorlet{inktext}{black}}%
\@ifundefined{color@Dark}{}{\colorlet{Dark}{black}}%
\@ifundefined{color@heading}{}{\colorlet{heading}{black}}%
\@ifundefined{color@textink}{}{\colorlet{textink}{black}}%
\@ifundefined{color@Ocean}{}{\colorlet{Ocean}{black}}%
\@ifundefined{color@BookInk}{}{\colorlet{BookInk}{black}}%
\@ifundefined{color@ColorText}{}{\colorlet{ColorText}{black}}%
\let\cleardoublepage\clearpage

\ifdefined\tcbset
\tcbset{monographpanel/.style={enhanced,breakable,sharp corners,boxrule=0pt,colback=white,colframe=white,coltext=black,coltitle=KMnavy,colbacktitle=white,borderline west={.6pt}{0pt}{KMrule},attach title to upper={.\enspace},fonttitle=\normalfont\scshape,left=6pt,right=0pt,top=0pt,bottom=0pt,before skip=6pt,after skip=6pt}}
\fi

\ifdefined\hypersetup\hypersetup{hidelinks,colorlinks=false,linkcolor=black,citecolor=black,urlcolor=black}\fi

\makeatother
\let\cleardoublepage\clearpage\let\cleartooddpage\clearpage

\KMbegin
\counterwithout*{figure}{chapter}\counterwithout*{table}{chapter}
\expandafter\def\csname KMF/02/01_two_limits.pdf\endcsname{1}%
\expandafter\def\csname KMP/02/01_two_limits.pdf\endcsname{1}
\expandafter\def\csname KMF/02/02_prime_pairs.pdf\endcsname{2}%
\expandafter\def\csname KMP/02/02_prime_pairs.pdf\endcsname{2}
\expandafter\def\csname KMF/02/03_root_certificates.pdf\endcsname{3}%
\expandafter\def\csname KMP/02/03_root_certificates.pdf\endcsname{3}
\expandafter\def\csname KMF/02/04_degree_equivalence.pdf\endcsname{4}%
\expandafter\def\csname KMP/02/04_degree_equivalence.pdf\endcsname{4}
\expandafter\def\csname KMF/02/05_shared_completion.pdf\endcsname{5}%
\expandafter\def\csname KMP/02/05_shared_completion.pdf\endcsname{5}
\expandafter\def\csname KMF/02/06_repeated_diagonal.pdf\endcsname{6}%
\expandafter\def\csname KMP/02/06_repeated_diagonal.pdf\endcsname{6}
\expandafter\def\csname KMF/02/07_squarefree_quotients.pdf\endcsname{7}%
\expandafter\def\csname KMP/02/07_squarefree_quotients.pdf\endcsname{7}

\expandafter\def\csname KMF/02/figures/01_two_limits.pdf\endcsname{1}%
\expandafter\def\csname KMP/02/figures/01_two_limits.pdf\endcsname{1}
\expandafter\def\csname KMF/02/figures/02_prime_pairs.pdf\endcsname{2}%
\expandafter\def\csname KMP/02/figures/02_prime_pairs.pdf\endcsname{2}
\expandafter\def\csname KMF/02/figures/03_root_certificates.pdf\endcsname{3}%
\expandafter\def\csname KMP/02/figures/03_root_certificates.pdf\endcsname{3}
\expandafter\def\csname KMF/02/figures/04_degree_equivalence.pdf\endcsname{4}%
\expandafter\def\csname KMP/02/figures/04_degree_equivalence.pdf\endcsname{4}
\expandafter\def\csname KMF/02/figures/05_shared_completion.pdf\endcsname{5}%
\expandafter\def\csname KMP/02/figures/05_shared_completion.pdf\endcsname{5}
\expandafter\def\csname KMF/02/figures/06_repeated_diagonal.pdf\endcsname{6}%
\expandafter\def\csname KMP/02/figures/06_repeated_diagonal.pdf\endcsname{6}
\expandafter\def\csname KMF/02/figures/07_squarefree_quotients.pdf\endcsname{7}%
\expandafter\def\csname KMP/02/figures/07_squarefree_quotients.pdf\endcsname{7}

\let\KMOriginalGraphics\includegraphics
\DeclareDocumentCommand{\KMchaptergraphic}{O{}m}{%
  \ifcsname KMF/02/#2\endcsname
    \typeout{KMF:02:\csname KMF/02/#2\endcsname}%
    \csname KMpacked/fig02-\csname KMF/02/#2\endcsname\endcsname{#1}%
  \else
    \PackageError{Volume}{Unknown graphic #2 in work 02}{Check the figure map.}%
  \fi
}

\KMflowchapter\KMflexfloats

\hypersetup{pageanchor=true}
\setcounter{part}{\csname KMbackstate02part\endcsname}
\setcounter{chapter}{\csname KMbackstate02chapter\endcsname}
\setcounter{section}{\csname KMbackstate02section\endcsname}
\setcounter{subsection}{\csname KMbackstate02subsection\endcsname}
\setcounter{subsubsection}{\csname KMbackstate02subsubsection\endcsname}
\setcounter{equation}{\csname KMbackstate02equation\endcsname}
\setcounter{figure}{\csname KMbackstate02figure\endcsname}
\setcounter{table}{\csname KMbackstate02table\endcsname}
\setcounter{footnote}{\csname KMbackstate02footnote\endcsname}
\setcounter{tocdepth}{\csname KMbackstate02tocdepth\endcsname}
\setcounter{secnumdepth}{\csname KMbackstate02secnumdepth\endcsname}
\setcounter{theorem}{\csname KMbackstate02theorem\endcsname}
\KMstartapp{\pdfbookmark[1]{Appendices to Chapter 2}{kmappgroup02}We give the finite representations used by the algorithms, explain the scope of the formal proofs and collect the terminology.}
\appendix
\begingroup\def\KMnumber{A02}
\KMindex{Appendix contents}{k}
\endgroup
%
\chapter{Exact computation and reproduction}\label{app:02:A}
\label{w02:app:implementation}
%
\newcommand{\BaseAssertions}{114,738}
\newcommand{\ExtraAssertions}{53,284}
\newcommand{\ReleaseAssertions}{21,047}
\newcommand{\AllAssertions}{189,069}
\chapterintro{The computational companion evaluates the finite arithmetic of the construction. It does not stand in for the infinite proofs. This appendix states its contracts, its checks, and its limits.}

\section{A finite representation of each named element}
An element is stored as a reduced rational and a normalized finite-support tuple of prime residues. The tuple is ordered by prime label, has no repeated labels, and omits zero residues. Use the constructor \texttt{Element.make} to obtain this canonical form. Direct construction enforces the same normalization. Rational inputs must be integers or \texttt{Fraction} values. Residues, prime labels, and multipliers must be integers. Floating-point values are rejected rather than rounded or silently truncated.

The selector is supplied as a callable taking a nonnegative integer $n$ to the Boolean value of $\one_A(n)$. Integer bits zero and one are also accepted. Other return values are rejected. The group object converts a prime label to its index, determines which pair it belongs to, and queries the corresponding selector bit. This is an oracle interface. A finite Python function implements only those selectors for which it can return the correct value. No program in the package claims to compute a noncomputable selector.

\begin{center}
\begin{tabularx}{\textwidth}{@{}p{0.35\textwidth}X@{}}
\toprule
Interface&Contract\\\midrule
\texttt{Element.make(r, d)}&Normalize a rational and finite torsion data.\\
\texttt{section\_value(r, p)}&Evaluate one coordinate of the specified section.\\
\texttt{cocycle(r, t)}&Return the exact finite correction for rational addition.\\
\texttt{add(x, y)}&Apply the cocycle group law.\\
\texttt{scale(m, x)}&Integer multiplication by repeated doubling.\\
\texttt{root(x, m)}&For $m\ge1$, return a root or an obstructing prime.\\
\texttt{finite\_change\_transport}&Change normal forms when a complete finite difference set is supplied.\\\bottomrule
\end{tabularx}
\end{center}

The finite-change transport routine has a global precondition: the selectors differ only at the supplied indices. No finite examination of arbitrary oracle callables can verify that precondition. The executable tests use selectors constructed to satisfy it exactly.

\section{Root construction as an algorithm}
The proof of Theorem~\ref{w02:thm:rootcertificate} gives the following procedure.
\begin{enumerate}
\item Factor the positive integer $m$ and inspect the target coordinates at its prime divisors. If any is nonzero, return that prime as the obstruction.
\item Divide the rational coordinate by $m$ to obtain a candidate section lift.
\item Compute the finite residual between the target and $m$ times that lift. Its support is confined to the input torsion support and the denominator primes stated in the proof.
\item At primes not dividing $m$, divide the residual coordinate by $m$ in the finite field. At primes dividing $m$, the residual is zero. Add this finite correction to the candidate lift.
\end{enumerate}
The procedure returns a complete normal-form element. Its certificate is checked by the independently implemented integer multiplication routine. The negative certificate is checked by verifying both $p\mid m$ and a nonzero target coordinate.

Nonpositive or noninteger root multipliers are rejected. The routine does not enumerate all elements of the group. Its finite support bound comes from the theorem. This distinguishes a certified construction from an unbounded search that might fail to terminate when no root exists.

\section{What the tests cover}
\KMevidence{Exact check}
For each of eight periodic selector masks we test the cocycle identity on every triple from a specified finite set of rationals. On this set we also check symmetry, support, and the coordinate formulas. Further tests cover group identities on reproducibly generated exact elements, root witnesses and obstructions, quotient representatives, marked bit decoding, tail signatures outside explicit exceptions, and finite-change transport.

The supplemental suite checks the additional calculations in this chapter. It enumerates entire finite root fibers and verifies their cardinalities. It checks explicit diagonal endomorphisms against coordinate multiplication and addition, and reproduces the worked sixth-root, torsion-root, and coordinate-change examples.

The examples also show why the hypotheses are needed. Omitting the cocycle may change the double of the half-lift at the prime \(2\). A nonzero coordinate at a prime dividing the multiplier can obstruct the existence of a root. A change of selector may change the ambient element represented by a fixed pair, and a torsion target may require a nonzero finite correction.

For integer quotients, the relevant cyclic group is \(C_{\rad(m)}\), and the root construction requires a positive multiplier. At exceptional denominator coordinates the chosen rational section need not be multiplicative. We give the individual checks in the supplement.

For the hypotheses on the oracle programs see Appendix~\ref{w02:app:formal} and the \hyperlink{kmformal}{guide to the formal proofs}.

%
\clearpage
\chapter{Infinite groups and effective presentations}\label{app:02:B}
\label{w02:app:formal}
\chapterintro{We relate the infinite groups and their canonical completions to finite normal forms. We specify the oracles and decidable equality used on named copies.}

\section{The proof dependencies}
We prove the infinite statements independently of the finite calculations.
The effective results require the specified oracles and presentations.

We use both the ambient preimage and the finite normal form. The ambient model supplies the purity, homomorphism, and completion arguments. The finite model supplies executable arithmetic. Coordinate identities connect the two models, so a finite calculation is never substituted for a theorem about the infinite object.

\section{From ambient groups to effective presentations}
\subsection{Ambient groups, subgroups, and generation}
The prime product is an unrestricted dependent function space. Its finite support subgroup is defined inside that product. The quotient becomes a rational vector space only after positive integer multiplication is proved bijective on the actual quotient.

The subgroup classification isolates coordinates by Chinese remainder interpolation and reconstructs every finite support vector from prime seeds. Intrinsic prime torsion gives abstract isomorphism classification. The topology on the subgroup lattice is independently induced by membership functions, and the resulting Cantor homeomorphism is then proved continuous in both directions.

The general reachability theorem uses a genuine dependent direct sum, primitive transfer blocks, finite operator words, and ordinary finite directed paths. An omitted nonzero packet supplies both the algebraic obstruction and, under the stated continuity hypotheses, the closed kernel obstruction to topological generation.

\subsection{Finite arithmetic and roots}
The executable root solver takes a rational code, a finite residue list, and a selector oracle. Each list position names a prime value. Positions that are not prime do not contribute to the interpreted vector. Consequently raw list equality is not the equality of represented group elements.

Every finite support correction admits a residue list, and every element of the original selector group admits one of the finite normal form codes. A successful solver output is proved to satisfy the root equation at every prime. A rejected request returns a prime dividing the multiplier with a nonzero target coordinate. The correction is zero at divisor primes. This normalization concerns the correction, and need not make the entire root coordinate zero.

The traced implementation erases to the executable solver. If $B$ is its finite correction bound, it uses at most $m+1+2B$ selector queries and at most $m+1+B$ loop candidates. These are explicit oracle and iteration counts. They are not bounds on the bit cost of rational arithmetic, primality testing, division, or modular inversion.

\subsection{Computable copies and degrees}
The effective layer uses native oracle recursion with oracle calls, primitive recursion, and terminating searches. A named infinite copy has a bijection from the natural numbers, a specified zero, and an oracle computable addition operation. Equality of names is decidable. Inversion and subtraction are computed by proved terminating searches.

Redundant finite codes are permitted only after equality of their represented elements is proved oracle computable. The companion then constructs least representatives, computes their enumeration, and obtains genuinely bijective natural names. The concrete normal form supplies all those hypotheses through rational arithmetic and finite cocycle evaluation.

Marked decoding performs two complementary positive root searches. For an unmarked copy, the existence proof may choose a finite natural name of the distinguished element under an abstract isomorphism and hard code that name. It does not uniformly locate the distinguished element from an arbitrary copy. This gives the same existential oracle criterion while preserving the marked and unmarked distinction.

The degree statements use the native Turing reducibility relation. Ordinary degrees of sets are represented by total binary membership oracles. The least degree is attained by a constructed copy and is a lower bound for every other oracle computing a copy. All members retain the same finite quotient observation system.

\subsection{Observations, categories, and fixed grammars}
The observation interface contains finite groups, transition maps, and their cofiltered index category. It does not contain the source group or evaluations of named source points. The common coordinate subsystem is proved categorically cofinal in the system of all finite quotient kernels. A natural isomorphism identifies its reindexed diagrams. The no decoder theorem therefore concerns the actual unmarked quotient systems.

Faithfulness uses the official completion functor on all residually finite groups. Failure of fullness is packaged on the paired family. Failure to reflect isomorphisms is packaged on the larger full category that also contains the direct sum. These are distinct source categories, as required by the mathematical statements.

Grammar escape uses infinitely repeated disagreement against every semantic output. Independent repeated bits retain continuum many pairwise nonisomorphic groups, with no embeddings between distinct members. The semantics may be noncomputable. The theorem excludes outputs of the fixed grammar and does not assert escape from every possible surrounding language.

\section{Tests of the hypotheses}
We test the root criterion, the cyclic quotient modulus and the finiteness hypotheses on explicit inputs. The examples also test how much of a selector we can recover after forgetting the marking.

%
\clearpage
\chapter{Glossary}\label{app:02:C}
\label{w02:app:glossary}
\markboth{Glossary}{}
\begin{description}[style=nextline,leftmargin=0pt,labelindent=0pt,labelwidth=0pt,labelsep=0pt,itemindent=0pt,font=\bfseries\color{Ink},itemsep=4pt,parsep=0pt]
\Needspace{4\baselineskip}\item[Admissible realization] The particular object or image allowed by a construction contract, as distinct from every compatible tuple in an ambient completion.
\Needspace{4\baselineskip}\item[Atomic diagram] The effective record of the basic relations and operations of a countable named structure. It is the standard object used to measure the degree of a copy.
\Needspace{4\baselineskip}\item[Cocycle] Here, a symmetric map $c:\Q\times\Q\to D$ satisfying the identity that makes the twisted addition on $\Q\times D$ associative.
\Needspace{4\baselineskip}\item[Cofinal quotient system] A family of finite quotients through which every finite quotient factors. Its inverse limit computes the full profinite completion.
\Needspace{4\baselineskip}\item[Computable copy] A countable realization with effective names, decidable equality, and computable operations. An oracle version permits the stated oracle.
\Needspace{4\baselineskip}\item[Computable profinite presentation] An effective inverse system of finite groups and surjective transition maps whose limit is the given profinite group. This is not a computable enumeration of all elements of an uncountable product.
\Needspace{4\baselineskip}\item[Computably enumerable set] A set whose members can be listed by a procedure. Nonmembership need not be decidable.
\Needspace{4\baselineskip}\item[Completion] An ambient object obtained by admitting compatible limits in a specified topology. We use the profinite completion.
\Needspace{4\baselineskip}\item[Dense subgroup] A subgroup meeting every nonempty basic open set. Density does not imply equality with the ambient group.
\Needspace{4\baselineskip}\item[Divisible abelian group] An abelian group in which every equation $my=x$ with $m\ge1$ is solvable. A divisible quotient need not split off as a subgroup.
\Needspace{4\baselineskip}\item[Endomorphism-seed rank] The minimum number of elements generating a group as a module over its full endomorphism ring.
\Needspace{4\baselineskip}\item[Eventual equality] Equality modulo finitely many coordinates, written $A\eqfin B$. This is the unmarked selector invariant of $G_A$.
\Needspace{4\baselineskip}\item[Finite description] A valid finite code in a specified language with declared semantics. It need not provide computable operations.
\Needspace{4\baselineskip}\item[Finite support] A vector has only finitely many nonzero coordinates. Such vectors form $D$ inside $P$.
\Needspace{4\baselineskip}\item[Fully invariant subgroup] A subgroup preserved by every endomorphism of its ambient group. Every subgroup of the squarefree direct sum has this property.
\Needspace{4\baselineskip}\item[Grammar-relative nonrealizability] Failure to have an admissible description in one fixed grammar. It is not absolute mathematical nonexistence or indescribability.
\Needspace{4\baselineskip}\item[Marked group] A group together with named elements that isomorphisms must preserve. The mark $u_A$ retains the literal selector.
\Needspace{4\baselineskip}\item[Normal form] The unique pair $(r,d)$ representing $s_A(r)+d$. Equality of these names is simpler than the selector-dependent addition law.
\Needspace{4\baselineskip}\item[Oracle] An external set-membership resource available to a computation. Its information is charged to the effective realization contract.
\Needspace{4\baselineskip}\item[Prime spectrum] The prime orders of nonzero torsion elements. It classifies the groups $D_B$ but is constant across all $G_A$.
\Needspace{4\baselineskip}\item[Profinite completion] The inverse limit of all finite quotient groups, denoted $\widehat G$. It is not the Pontryagin dual.
\Needspace{4\baselineskip}\item[Procyclic group] A topological group with a dense cyclic subgroup. The product $P$ is procyclic.
\Needspace{4\baselineskip}\item[Pure subgroup] A subgroup $H\le M$ for which $H\cap mM=mH$ for all positive integers $m$.
\Needspace{4\baselineskip}\item[Rational line] A one-dimensional subspace over $\Q$. The preimage of $\Q q(u_A)$ is $G_A$.
\Needspace{4\baselineskip}\item[Reduced group] A group with no nonzero divisible subgroup. This property does not exclude divisible quotients.
\Needspace{4\baselineskip}\item[Residual finiteness] Every nonzero element is detected by some finite quotient. It does not imply source reconstruction from the unmarked quotient system.
\Needspace{4\baselineskip}\item[Root certificate] Either an exact element $y$ with $my=g$, or a prime divisor of $m$ at which the target has a nonzero coordinate.
\Needspace{4\baselineskip}\item[Selector] A subset $A\subseteq\N$ whose bits choose one prime from each consecutive pair. It determines the admissible rational line.
\Needspace{4\baselineskip}\item[Squarefree radical] The integer $\rad(m)$ formed by retaining each prime divisor of $m$ once.
\Needspace{4\baselineskip}\item[Tail signature] The pattern of prime-root solvability outside a finite exception set. Every infinite-order element of $G_A$ has the selector's tail signature.
\Needspace{4\baselineskip}\item[Torsion] Elements of finite order. In the product and in every $G_A$, the torsion subgroup is exactly $D$.
\Needspace{4\baselineskip}\item[Turing degree] A measure of relative computability under mutual oracle computation. The least presentation degree of $G_A$ is the degree of $A$.
\Needspace{4\baselineskip}\item[Unmarked observations] Finite quotient objects and transition maps without a named coherent source element or the original admissible image.
\end{description}
\par\FloatBarrier
%


\KMfinish

\KMstart{A03}\def\KMnumber{03}
\def\KMchap{3}\def\KMguide{kmpart1}\def\KMpart{I}\def\KMrunning{Sufficient resolution}\def\KMbridge{We now allow a sequence of operations between observations. To discard a coordinate safely, we must know that no such sequence will make it visible again. The \emph{Visual Supplement} illustrates the effect of discarding a coordinate too soon.}
\def\chaptername{Chapter 3\space\textperiodcentered\space\S}
\KMarticle
\KMreset{definition}
\KMreset{example}
\KMreset{remark}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother

\definecolor{Navy}{gray}{0}
\colorlet{Teal}{KMteal}
\hypersetup{colorlinks=true,linkcolor=Navy,urlcolor=Teal,pdfauthor={Komorebi P.},
pdftitle={Sufficient Resolution: Exact Reduction, Hidden Memory, and Certified Reconstruction}}
\setlength{\parskip}{4.2pt}
\setlist{itemsep=2pt,topsep=3pt,leftmargin=1.7em}
\allowdisplaybreaks

\newtheorem{theorem}{Theorem}[section]
\theoremstyle{definition}\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\Ran}{\operatorname{Ran}}\newcommand{\dist}{\operatorname{dist}}
\newcommand{\End}{\operatorname{End}}\newcommand{\id}{\operatorname{id}}
\newcommand{\spanof}{\operatorname{span}}\newcommand{\cl}{\operatorname{cl}}
\newcommand{\RR}{\mathbb R}\newcommand{\QQ}{\mathbb Q}
\newcommand{\nn}[1]{\left\lVert #1\right\rVert}
\newcommand{\ip}[2]{\left\langle #1,#2\right\rangle}
\newcommand{\src}[1]{\par{\small\color{black}\textit{Formal source.} \path{#1}.}\par}

%
\makeatletter

\newcommand{\Opening}[1]{\begingroup\par\medskip\noindent{\normalfont\bfseries #1\par}\medskip}
\newcommand{\ReadingPath}[1]{\par\endgroup\Needspace{4\baselineskip}\medskip{\normalfont\small\scshape\color{black}Where to continue\par}{\small #1\par}\Needspace{5\baselineskip}\medskip\pdfbookmark[2]{Overview}{w03:overview}}

\newcommand{\KomorebiOpeningNote}[1]{\begin{warningbox}[title={Reading scope}]#1\end{warningbox}}
\AtBeginDocument{\renewcommand{\setminus}{\mathbin{\backslash}}}
\providecommand{\bm}[1]{#1}
\renewcommand{\bm}[1]{\symbf{#1}}
\pretocmd{\section}{\Needspace{8\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{6\baselineskip}}{}{}

\newcommand{\ReadingContents}{\begingroup\small\setstretch{1.0}\setlength{\parskip}{0pt}\tableofcontents\endgroup}
\AtBeginDocument{\color{ink}\frenchspacing\clubpenalty=10000\widowpenalty=10000}

\definecolor{accent}{gray}{0}
\definecolor{ink}{gray}{0}
\definecolor{muted}{gray}{0.2039}
\definecolor{light}{gray}{0.9529}
\providecommand{\KomorebiTitle}{Realization Calculus}
\providecommand{\KomorebiSubtitle}{}
\providecommand{\KomorebiSeries}{Sufficient Resolution}
\providecommand{\KomorebiKind}{Monograph edition}
\providecommand{\KomorebiEdition}{26 December 2026}
\providecommand{\KomorebiShortTitle}{Sufficient Resolution}
\providecommand{\KomorebiTitleSize}{33}
\providecommand{\KomorebiTitleLeading}{39}
\providecommand{\KomorebiProfile}{monograph}
\providecommand{\KomorebiOrientation}{portrait}
\newcommand{\KomorebiSetup}{}
\newcommand{\KomorebiCover}{}
\newenvironment{workednote}[3]{\renewcommand{\arraystretch}{1.17}\begin{tcolorbox}[monographpanel,unbreakable,colback=light!55!white,title={\pdfbookmark[#2]{#1}{w03:reading#3}#1}]}{\end{tcolorbox}}

\tcbset{monographpanel/.style={enhanced,breakable,sharp corners,boxrule=0pt,colback=white,colframe=white,coltext=black,coltitle=KMnavy,colbacktitle=white,borderline west={.6pt}{0pt}{KMrule},attach title to upper={.\enspace},fonttitle=\normalfont\scshape,left=6pt,right=0pt,top=0pt,bottom=0pt,before skip=6pt,after skip=6pt}}
\newtcolorbox{readerroadmap}[1][]{monographpanel,breakable=false,title={A route through this section},#1}%
\newtcolorbox{keyidea}[1][]{monographpanel,breakable=false,title={The central idea},#1}%
\newtcolorbox{interpretation}[1][]{monographpanel,breakable=false,colback=black!2,title={How to read the result},#1}%
\newtcolorbox{microexample}[1][]{monographpanel,breakable=false,title={A small example},#1}%
\newtcolorbox{hypothesisguide}[1][]{monographpanel,breakable=false,colback=white,title={Why the hypotheses matter},#1}%
\newtcolorbox{sectionrecap}[1][]{monographpanel,breakable=false,colback=white,title={What we have established},#1}%
\newtcolorbox{warningbox}[1][]{monographpanel,breakable=false,colback=black!2,title={Scope of the argument},#1}%
\makeatother
\renewcommand{\KomorebiTitle}{Sufficient Resolution}
\renewcommand{\KomorebiSubtitle}{Exact reduction, hidden memory, and certified reconstruction}
\renewcommand{\KomorebiSeries}{Research library}
\renewcommand{\KomorebiKind}{Traditional paper}
\renewcommand{\KomorebiEdition}{Standardized publication edition / 8 October 2026}
\renewcommand{\KomorebiShortTitle}{Sufficient Resolution}
\renewcommand{\KomorebiTitleSize}{33}
\renewcommand{\KomorebiTitleLeading}{39}
\renewcommand{\KomorebiProfile}{classical}
\renewcommand{\KomorebiOrientation}{portrait}
\KomorebiSetup

\title[Sufficient Resolution]{Sufficient Resolution: Exact reduction, hidden memory, and certified reconstruction}
\author{Komorebi P.}
\date{}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother
\makeatletter
\@ifundefined{color@ink}{}{\colorlet{ink}{black}}%
\@ifundefined{color@Ink}{}{\colorlet{Ink}{black}}%
\@ifundefined{color@Text}{}{\colorlet{Text}{black}}%
\@ifundefined{color@accent}{}{\colorlet{accent}{black}}%
\@ifundefined{color@Accent}{}{\colorlet{Accent}{black}}%
\@ifundefined{color@Navy}{}{\colorlet{Navy}{black}}%
\@ifundefined{color@Muted}{}{\colorlet{Muted}{black}}%
\@ifundefined{color@muted}{}{\colorlet{muted}{black}}%
\@ifundefined{color@MutedInk}{}{\colorlet{MutedInk}{black}}%
\@ifundefined{color@bodyink}{}{\colorlet{bodyink}{black}}%
\@ifundefined{color@bodyInk}{}{\colorlet{bodyInk}{black}}%
\@ifundefined{color@RCInk}{}{\colorlet{RCInk}{black}}%
\@ifundefined{color@RCPlum}{}{\colorlet{RCPlum}{black}}%
\@ifundefined{color@RCMulberry}{}{\colorlet{RCMulberry}{black}}%
\@ifundefined{color@TextInk}{}{\colorlet{TextInk}{black}}%
\@ifundefined{color@DeepBlue}{}{\colorlet{DeepBlue}{black}}%
\@ifundefined{color@PaperInk}{}{\colorlet{PaperInk}{black}}%
\@ifundefined{color@inkblack}{}{\colorlet{inkblack}{black}}%
\@ifundefined{color@Blue}{}{\colorlet{Blue}{black}}%
\@ifundefined{color@Teal}{}{\colorlet{Teal}{black}}%
\@ifundefined{color@Primary}{}{\colorlet{Primary}{black}}%
\@ifundefined{color@inktext}{}{\colorlet{inktext}{black}}%
\@ifundefined{color@Dark}{}{\colorlet{Dark}{black}}%
\@ifundefined{color@heading}{}{\colorlet{heading}{black}}%
\@ifundefined{color@textink}{}{\colorlet{textink}{black}}%
\@ifundefined{color@Ocean}{}{\colorlet{Ocean}{black}}%
\@ifundefined{color@BookInk}{}{\colorlet{BookInk}{black}}%
\@ifundefined{color@ColorText}{}{\colorlet{ColorText}{black}}%

\ifdefined\tcbset
\tcbset{monographpanel/.style={enhanced,breakable,sharp corners,boxrule=0pt,colback=white,colframe=white,coltext=black,coltitle=KMnavy,colbacktitle=white,borderline west={.6pt}{0pt}{KMrule},attach title to upper={.\enspace},fonttitle=\normalfont\scshape,left=6pt,right=0pt,top=0pt,bottom=0pt,before skip=6pt,after skip=6pt}}
\fi

\ifdefined\hypersetup\hypersetup{hidelinks,colorlinks=false,linkcolor=black,citecolor=black,urlcolor=black}\fi

\makeatother

\KMbegin
\KMflexfloats

\hypersetup{pageanchor=true}
\setcounter{part}{\csname KMbackstate03part\endcsname}
\setcounter{chapter}{\csname KMbackstate03chapter\endcsname}
\setcounter{section}{\csname KMbackstate03section\endcsname}
\setcounter{subsection}{\csname KMbackstate03subsection\endcsname}
\setcounter{subsubsection}{\csname KMbackstate03subsubsection\endcsname}
\setcounter{equation}{\csname KMbackstate03equation\endcsname}
\setcounter{figure}{\csname KMbackstate03figure\endcsname}
\setcounter{table}{\csname KMbackstate03table\endcsname}
\setcounter{footnote}{\csname KMbackstate03footnote\endcsname}
\setcounter{tocdepth}{\csname KMbackstate03tocdepth\endcsname}
\setcounter{secnumdepth}{\csname KMbackstate03secnumdepth\endcsname}
\setcounter{theorem}{\csname KMbackstate03theorem\endcsname}
\KMstartapp{\pdfbookmark[1]{Appendices to Chapter 3}{kmappgroup03}We relate the original identifiers to the statements of this chapter and trace the main chains of implication.}
\appendix\KMletterheads
\begingroup\def\KMnumber{A03}
\KMindex{Appendix contents}{k}
\endgroup
\section{Organization of the results}\label{app:03:A}
The identifiers SR-01 through SR-64 follow the original order of
development. We retain them to make the dependence of the later
estimates on the algebraic identities explicit.

\section{Principal dependency paths}\label{app:03:B}
SR-01 and SR-02 give exact coordinates. SR-05--SR-07 describe hidden
memory, and SR-08 connects it to arbitrary split compression. SR-04 and
SR-09--SR-12 treat behavior. SR-13--SR-16 quantify discrete transport.
For bounded analytic flows, SR-17--SR-20 develop the algebraic memory
identities and SR-21--SR-24 give approximate transport.

Globalization uses the quotient SR-03, its projected geometry
SR-25--SR-28, and its intrinsic metric SR-33--SR-36. Canonical
reconstruction in SR-29--SR-32 needs additional source-space and
closed-range hypotheses. Positive regularization in SR-37--SR-40
relaxes closed range. Density and norm domination in SR-41 and SR-46
give strong consistency for discrepancy rules and changing models.

SR-61--SR-63 convert externally justified truth bounds and conditioning
into operator-error allowances. Recovery uses generalized acceptance
and explicit parameter feasibility. SR-64 explains why calibration
must cover the source directions.

\KMfinish

\KMstart{A04}\def\KMnumber{04}
\def\KMchap{4}\def\KMguide{kmpart2}\def\KMpart{II}\def\KMrunning{Projectors and seed rank}\def\KMbridge{In \hyperlink{work03}{Chapter~3} we asked which states an observer could distinguish. We now ask which states a family of operators can generate from given vectors. Projecting the input and output of each operator lets us follow generation one block at a time.}
\def\chaptername{Chapter 4\space\textperiodcentered\space\S}
\KMarticle
\KMreset{boundary}
\KMreset{classicalinput}
\KMreset{construction}
\KMreset{corollary}
\KMreset{definition}
\KMreset{example}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{remark}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother

\definecolor{accent}{gray}{0}\definecolor{muted}{gray}{0.2039}
\frenchspacing\emergencystretch=2em\clubpenalty=10000\widowpenalty=10000\raggedbottom

\pretocmd{\section}{\Needspace{7\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{5\baselineskip}}{}{}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcommand{\cA}{\mathcal A}\newcommand{\cB}{\mathcal B}\newcommand{\cP}{\mathcal P}
\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}\newcommand{\Z}{\mathbb Z}\newcommand{\N}{\mathbb N}
\newcommand{\Spec}{\operatorname{Spec}}\newcommand{\rank}{\operatorname{rank}}\newcommand{\diag}{\operatorname{diag}}
\newcommand{\closure}[1]{\overline{#1}}

\allowdisplaybreaks
\setstretch{1.055}

\setlist[itemize]{topsep=0.35em,itemsep=0.15em,leftmargin=1.6em}
\setlist[enumerate]{topsep=0.35em,itemsep=0.15em,leftmargin=1.8em}
\colorlet{PSCBlue}{KMnavy}
\colorlet{PSCLightBlue}{KMmist}
\colorlet{PSCGreen}{KMteal}
\colorlet{PSCLightGreen}{KMmint}
\colorlet{PSCAmber}{KMumber}
\colorlet{PSCLightAmber}{KMsand}
\definecolor{PSCGray}{gray}{0.2039}
\definecolor{PSCLightGray}{gray}{0.9529}

\newtcolorbox{readerroadmap}[1][]{
  enhanced,breakable,colback=white,colframe=black!55,
  boxrule=0.65pt,arc=1.2mm,left=1.4mm,right=1.4mm,top=1mm,bottom=1mm,
  fonttitle=\normalfont\scshape,title={Reader roadmap},#1}
\newtcolorbox{keyidea}[1][]{
  enhanced,breakable,colback=white,colframe=black!55,
  boxrule=0.65pt,arc=1.2mm,left=1.4mm,right=1.4mm,top=1mm,bottom=1mm,
  fonttitle=\normalfont\scshape,title={Key idea},#1}
\newtcolorbox{interpretation}[1][]{
  enhanced,breakable,colback=white,colframe=black!55,
  boxrule=0.55pt,arc=1.2mm,left=1.4mm,right=1.4mm,top=1mm,bottom=1mm,
  fonttitle=\normalfont\scshape,title={Interpretation},#1}
\newtcolorbox{microexample}[1][]{
  enhanced,breakable,colback=white,colframe=black!55,
  boxrule=0.55pt,arc=1.2mm,left=1.4mm,right=1.4mm,top=1mm,bottom=1mm,
  fonttitle=\normalfont\scshape,title={Running example},#1}
\newtcolorbox{hypothesisguide}[1][]{
  enhanced,breakable,colback=white,colframe=black!45,
  boxrule=0.5pt,arc=1.2mm,left=1.4mm,right=1.4mm,top=1mm,bottom=1mm,
  fonttitle=\normalfont\scshape,title={Why the hypotheses matter},#1}
\newtcolorbox{sectionrecap}[1][]{
  enhanced,breakable,colback=white,colframe=PSCBlue,
  borderline west={2pt}{0pt}{PSCBlue},boxrule=0pt,arc=0mm,
  left=2mm,right=1mm,top=0.8mm,bottom=0.8mm,
  fonttitle=\normalfont\scshape,title={Section recap},#1}
\newtcolorbox{warningbox}[1][]{
  enhanced,breakable,colback=white,colframe=black!55,
  boxrule=0.65pt,arc=1.2mm,left=1.4mm,right=1.4mm,top=1mm,bottom=1mm,
  fonttitle=\normalfont\scshape,title={Do not conflate},#1}
\newcommand{\ProofMap}[1]{\begin{interpretation}[title={Proof map}]#1\end{interpretation}}
\newcommand{\ConceptChain}[1]{\begin{center}\fbox{\begin{minipage}{0.92\textwidth}\centering #1\end{minipage}}\end{center}}

\hypersetup{
  pdftitle={Projector Resolved Seed Calculus I: Typed Operator Systems, Seed Rank, and Exact Packet Coordinates},
  pdfauthor={Komorebi P.},
  pdfsubject={Expanded symbolic and expository foundation},
  colorlinks=true,
  linkcolor=black,
  citecolor=black,
  urlcolor=black
}

\newtheorem{theorem}{Theorem}[section]
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}
\newtheorem{definition}[definition]{Definition}
\aliascntresetthe{definition}
\newaliascnt{classicalinput}{theorem}
\newtheorem{classicalinput}[classicalinput]{Classical Input}
\aliascntresetthe{classicalinput}
\theoremstyle{remark}
\newaliascnt{boundary}{theorem}
\newtheorem{boundary}[boundary]{Boundary}
\aliascntresetthe{boundary}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}

\theoremstyle{definition}\newtheorem{example}[theorem]{Example}
\newtheorem{construction}[theorem]{Construction}
\crefname{theorem}{theorem}{theorems}
\crefname{proposition}{proposition}{propositions}
\crefname{lemma}{lemma}{lemmas}
\crefname{corollary}{corollary}{corollaries}
\crefname{definition}{definition}{definitions}
\crefname{classicalinput}{classical input}{classical inputs}
\crefname{boundary}{boundary}{boundaries}
\crefname{remark}{remark}{remarks}

\newcommand{\bbk}{\Bbbk}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\Ccal}{\mathcal C}
\newcommand{\Pcal}{\mathcal P}
\newcommand{\Qcal}{\mathcal Q}
\newcommand{\Rcal}{\mathcal R}
\newcommand{\Scal}{\mathcal S}
\newcommand{\Hull}{\operatorname{Hull}}
\newcommand{\srank}{\operatorname{srank}}
\newcommand{\psrank}{\operatorname{psrank}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Ker}{\operatorname{Ker}}
\newcommand{\Jac}{\operatorname{Jac}}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\alg}{\operatorname{alg}}
\newcommand{\Reach}{\operatorname{Reach}}
\newcommand{\Supp}{\operatorname{Supp}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\cl}[1]{\overline{#1}}
\newcommand{\RecordID}[1]{\label{w04:record:#1}}
\newcommand{\Depends}[1]{}
\newcommand{\Exports}[1]{}
\newcommand{\BoundaryNote}[1]{\par\noindent\begingroup\footnotesize\color{PSCGray}\raggedright\textbf{Boundary.} #1\par\endgroup}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}

\newcommand{\OO}{\mathcal O}\newcommand{\FF}{\mathbb F}\newcommand{\QQ}{\mathbb Q}\newcommand{\ZZ}{\mathbb Z}\newcommand{\RR}{\mathbb R}\newcommand{\CC}{\mathbb C}\newcommand{\kk}{\Bbbk}
\renewcommand{\AA}{\mathcal A}\newcommand{\BB}{\mathcal B}
\newcommand{\Fitt}{\operatorname{Fitt}}\newcommand{\Ann}{\operatorname{Ann}}\newcommand{\coker}{\operatorname{coker}}\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\whot}{\mathbin{\widehat\otimes}}\newcommand{\m}{\mathfrak m}\newcommand{\p}{\mathfrak p}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}\newcommand{\mat}[1]{\begin{pmatrix}#1\end{pmatrix}}

%
\makeatletter

\definecolor{accent}{gray}{0}
\definecolor{ink}{gray}{0}
\definecolor{muted}{gray}{0.2039}
\definecolor{light}{gray}{0.9529}
\providecommand{\KomorebiTitle}{Projector Resolved Seed Calculus I}
\providecommand{\KomorebiSubtitle}{Typed operator systems, seed rank, and exact packet coordinates}
\providecommand{\KomorebiSeries}{Paper I}
\providecommand{\KomorebiKind}{Monograph edition}
\providecommand{\KomorebiEdition}{8 October 2026}
\providecommand{\KomorebiShortTitle}{Paper I}
\providecommand{\KomorebiTitleSize}{33}
\providecommand{\KomorebiTitleLeading}{39}
\providecommand{\KomorebiProfile}{monograph}
\providecommand{\KomorebiOrientation}{portrait}
\newcommand{\KomorebiSetup}{}
\newcommand{\KomorebiCover}{}
\makeatother
\renewcommand{\KomorebiTitle}{Projector Resolved Seed Calculus I}
\renewcommand{\KomorebiSubtitle}{Typed operator systems, seed rank, and exact packet coordinates}
\renewcommand{\KomorebiSeries}{Core series I}
\renewcommand{\KomorebiKind}{Monograph edition}
\renewcommand{\KomorebiEdition}{Release edition / 15 October 2026}
\renewcommand{\KomorebiShortTitle}{Paper I}
\renewcommand{\KomorebiTitleSize}{33}
\renewcommand{\KomorebiTitleLeading}{39}
\renewcommand{\KomorebiProfile}{monograph}
\renewcommand{\KomorebiOrientation}{portrait}
\KomorebiSetup

\title[Projector Resolved Seed Calculus I]{Projector Resolved Seed Calculus I: Typed operator systems, seed rank, and exact packet coordinates}
\author{Komorebi P.}
\date{}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\crefname{construction}{construction}{constructions}\Crefname{construction}{Construction}{Constructions}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother
\makeatletter
\@ifundefined{color@ink}{}{\colorlet{ink}{black}}%
\@ifundefined{color@Ink}{}{\colorlet{Ink}{black}}%
\@ifundefined{color@Text}{}{\colorlet{Text}{black}}%
\@ifundefined{color@accent}{}{\colorlet{accent}{black}}%
\@ifundefined{color@Accent}{}{\colorlet{Accent}{black}}%
\@ifundefined{color@Navy}{}{\colorlet{Navy}{black}}%
\@ifundefined{color@Muted}{}{\colorlet{Muted}{black}}%
\@ifundefined{color@muted}{}{\colorlet{muted}{black}}%
\@ifundefined{color@MutedInk}{}{\colorlet{MutedInk}{black}}%
\@ifundefined{color@bodyink}{}{\colorlet{bodyink}{black}}%
\@ifundefined{color@bodyInk}{}{\colorlet{bodyInk}{black}}%
\@ifundefined{color@RCInk}{}{\colorlet{RCInk}{black}}%
\@ifundefined{color@RCPlum}{}{\colorlet{RCPlum}{black}}%
\@ifundefined{color@RCMulberry}{}{\colorlet{RCMulberry}{black}}%
\@ifundefined{color@TextInk}{}{\colorlet{TextInk}{black}}%
\@ifundefined{color@DeepBlue}{}{\colorlet{DeepBlue}{black}}%
\@ifundefined{color@PaperInk}{}{\colorlet{PaperInk}{black}}%
\@ifundefined{color@inkblack}{}{\colorlet{inkblack}{black}}%
\@ifundefined{color@Blue}{}{\colorlet{Blue}{black}}%
\@ifundefined{color@Teal}{}{\colorlet{Teal}{black}}%
\@ifundefined{color@Primary}{}{\colorlet{Primary}{black}}%
\@ifundefined{color@inktext}{}{\colorlet{inktext}{black}}%
\@ifundefined{color@Dark}{}{\colorlet{Dark}{black}}%
\@ifundefined{color@heading}{}{\colorlet{heading}{black}}%
\@ifundefined{color@textink}{}{\colorlet{textink}{black}}%
\@ifundefined{color@Ocean}{}{\colorlet{Ocean}{black}}%
\@ifundefined{color@BookInk}{}{\colorlet{BookInk}{black}}%
\@ifundefined{color@ColorText}{}{\colorlet{ColorText}{black}}%

\ifdefined\tcbset
\tcbset{monographpanel/.style={enhanced,breakable,sharp corners,boxrule=0pt,colback=white,colframe=white,coltext=black,coltitle=KMnavy,colbacktitle=white,borderline west={.6pt}{0pt}{KMrule},attach title to upper={.\enspace},fonttitle=\normalfont\scshape,left=6pt,right=0pt,top=0pt,bottom=0pt,before skip=6pt,after skip=6pt}}
\fi

\ifdefined\hypersetup\hypersetup{hidelinks,colorlinks=false,linkcolor=black,citecolor=black,urlcolor=black}\fi

\makeatother

\KMbegin
\expandafter\def\csname KMF/04/01_seed_operator_grammar.pdf\endcsname{1}%
\expandafter\def\csname KMP/04/01_seed_operator_grammar.pdf\endcsname{1}
\expandafter\def\csname KMF/04/02_transfer_block_norms.pdf\endcsname{2}%
\expandafter\def\csname KMP/04/02_transfer_block_norms.pdf\endcsname{2}
\expandafter\def\csname KMF/04/03_cyclic_rank_profiles.pdf\endcsname{3}%
\expandafter\def\csname KMP/04/03_cyclic_rank_profiles.pdf\endcsname{3}
\expandafter\def\csname KMF/04/04_semisimple_seed_rank.pdf\endcsname{4}%
\expandafter\def\csname KMP/04/04_semisimple_seed_rank.pdf\endcsname{4}
\expandafter\def\csname KMF/04/05_path_graph_seed_rank.pdf\endcsname{5}%
\expandafter\def\csname KMP/04/05_path_graph_seed_rank.pdf\endcsname{5}
\expandafter\def\csname KMF/04/06_cycle_graph_seed_rank.pdf\endcsname{6}%
\expandafter\def\csname KMP/04/06_cycle_graph_seed_rank.pdf\endcsname{6}
\expandafter\def\csname KMF/04/07_shift_packet_transfer.pdf\endcsname{7}%
\expandafter\def\csname KMP/04/07_shift_packet_transfer.pdf\endcsname{7}
\expandafter\def\csname KMF/04/08_elliptic_packet_transfer.pdf\endcsname{8}%
\expandafter\def\csname KMP/04/08_elliptic_packet_transfer.pdf\endcsname{8}

\expandafter\def\csname KMF/04/figures/01_seed_operator_grammar.pdf\endcsname{1}%
\expandafter\def\csname KMP/04/figures/01_seed_operator_grammar.pdf\endcsname{1}
\expandafter\def\csname KMF/04/figures/02_transfer_block_norms.pdf\endcsname{2}%
\expandafter\def\csname KMP/04/figures/02_transfer_block_norms.pdf\endcsname{2}
\expandafter\def\csname KMF/04/figures/03_cyclic_rank_profiles.pdf\endcsname{3}%
\expandafter\def\csname KMP/04/figures/03_cyclic_rank_profiles.pdf\endcsname{3}
\expandafter\def\csname KMF/04/figures/04_semisimple_seed_rank.pdf\endcsname{4}%
\expandafter\def\csname KMP/04/figures/04_semisimple_seed_rank.pdf\endcsname{4}
\expandafter\def\csname KMF/04/figures/05_path_graph_seed_rank.pdf\endcsname{5}%
\expandafter\def\csname KMP/04/figures/05_path_graph_seed_rank.pdf\endcsname{5}
\expandafter\def\csname KMF/04/figures/06_cycle_graph_seed_rank.pdf\endcsname{6}%
\expandafter\def\csname KMP/04/figures/06_cycle_graph_seed_rank.pdf\endcsname{6}
\expandafter\def\csname KMF/04/figures/07_shift_packet_transfer.pdf\endcsname{7}%
\expandafter\def\csname KMP/04/figures/07_shift_packet_transfer.pdf\endcsname{7}
\expandafter\def\csname KMF/04/figures/08_elliptic_packet_transfer.pdf\endcsname{8}%
\expandafter\def\csname KMP/04/figures/08_elliptic_packet_transfer.pdf\endcsname{8}

\let\KMOriginalGraphics\includegraphics
\DeclareDocumentCommand{\KMchaptergraphic}{O{}m}{%
  \ifcsname KMF/04/#2\endcsname
    \typeout{KMF:04:\csname KMF/04/#2\endcsname}%
    \csname KMpacked/fig04-\csname KMF/04/#2\endcsname\endcsname{#1}%
  \else
    \PackageError{Volume}{Unknown graphic #2 in work 04}{Check the figure map.}%
  \fi
}

\KMflexfloats

\hypersetup{pageanchor=true}
\setcounter{part}{\csname KMbackstate04part\endcsname}
\setcounter{chapter}{\csname KMbackstate04chapter\endcsname}
\setcounter{section}{\csname KMbackstate04section\endcsname}
\setcounter{subsection}{\csname KMbackstate04subsection\endcsname}
\setcounter{subsubsection}{\csname KMbackstate04subsubsection\endcsname}
\setcounter{equation}{\csname KMbackstate04equation\endcsname}
\setcounter{figure}{\csname KMbackstate04figure\endcsname}
\setcounter{table}{\csname KMbackstate04table\endcsname}
\setcounter{footnote}{\csname KMbackstate04footnote\endcsname}
\setcounter{tocdepth}{\csname KMbackstate04tocdepth\endcsname}
\setcounter{secnumdepth}{\csname KMbackstate04secnumdepth\endcsname}
\setcounter{theorem}{\csname KMbackstate04theorem\endcsname}
\KMstartapp[Appendix]{\pdfbookmark[1]{Appendix to Chapter 4}{kmappgroup04}We record how to locate each assertion under its original identifier.}
\appendix\KMletterheads
\section{Stable statement concordance}\label{app:04:A}\label{w04:app:stable-concordance}
The supplement relates the 108 stable identifiers of the source edition to the statements of this chapter. An identifier designates a record in the original classification. Several records may enter a single mathematical argument.


\KMfinish

\KMstart{A05}\def\KMnumber{05}
\def\KMchap{5}\def\KMguide{kmpart2}\def\KMpart{II}\def\KMrunning{Refinement and weighted transfer}\def\KMbridge{When a coarse block splits into a sum of finer blocks, we can often bound the divisibility of the sum from the weights of its terms. To decide when the bound is sharp, we must compare the leading coefficients along competing paths.}
\def\chaptername{Chapter 5\space\textperiodcentered\space\S}
\KMarticle
\KMreset{boundary}
\KMreset{certificate}
\KMreset{construction}
\KMreset{corollary}
\KMreset{definition}
\KMreset{example}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{remark}
\KMreset{standardfact}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother

\definecolor{accent}{gray}{0}\definecolor{muted}{gray}{0.2039}
\frenchspacing\emergencystretch=3em\clubpenalty=10000\widowpenalty=10000\raggedbottom

\pretocmd{\section}{\Needspace{7\baselineskip}}{}{}\pretocmd{\subsection}{\Needspace{5\baselineskip}}{}{}
\allowdisplaybreaks\setstretch{1.055}\setlength{\parskip}{.3em}\setlength{\parindent}{1.35em}
\setlist[itemize]{topsep=.35em,itemsep=.15em,leftmargin=1.6em}\setlist[enumerate]{topsep=.35em,itemsep=.15em,leftmargin=1.8em}
\hypersetup{pdftitle={Projector-Resolved Seed Calculus II: Refinement, Weighted Transfer and Integral Separation},pdfauthor={Komorebi P.},colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent}

\lstset{basicstyle=\ttfamily\footnotesize,breaklines=true,frame=single,showstringspaces=false,columns=fullflexible,keepspaces=true}
\newtheorem{theorem}{Theorem}[section]
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}
\newtheorem{definition}[definition]{Definition}
\aliascntresetthe{definition}
\newaliascnt{example}{theorem}
\newtheorem{example}[example]{Example}
\aliascntresetthe{example}
\newaliascnt{standardfact}{theorem}
\newtheorem{standardfact}[standardfact]{Standard Fact}
\aliascntresetthe{standardfact}
\theoremstyle{remark}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}

\crefname{theorem}{theorem}{theorems}
\crefname{proposition}{proposition}{propositions}
\crefname{lemma}{lemma}{lemmas}
\crefname{corollary}{corollary}{corollaries}
\crefname{definition}{definition}{definitions}
\crefname{example}{example}{examples}
\crefname{standardfact}{standard fact}{standard facts}
\crefname{remark}{remark}{remarks}

\newcommand{\bbk}{\Bbbk}
\newcommand{\OO}{{\mathcal O}}
\newcommand{\Acal}{\mathcal A}
\newcommand{\Bcal}{\mathcal B}
\newcommand{\Pcal}{\mathcal P}
\newcommand{\Qcal}{\mathcal Q}
\newcommand{\Scal}{\mathcal S}
\newcommand{\Rcal}{\mathcal R}
\newcommand{\End}{\operatorname{End}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Ker}{\operatorname{Ker}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\length}{\operatorname{length}}
\newcommand{\val}{\operatorname{val}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\Supp}{\operatorname{Supp}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\lcmop}{\operatorname{lcm}}
\newcommand{\expn}{\operatorname{exp}}

\providecommand{\Seed}{\mathfrak S}
\providecommand{\cX}{\mathcal X}
\providecommand{\cA}{\mathcal A}
\providecommand{\cB}{\mathcal B}
\providecommand{\cC}{\mathcal C}
\providecommand{\cD}{\mathcal D}
\providecommand{\cF}{\mathcal F}
\providecommand{\cG}{\mathcal G}
\providecommand{\cO}{\mathcal O}
\providecommand{\cP}{\mathcal P}
\providecommand{\cR}{\mathcal R}
\providecommand{\cS}{\mathcal S}
\providecommand{\cT}{\mathcal T}
\providecommand{\End}{\operatorname{End}}
\providecommand{\Hom}{\operatorname{Hom}}
\providecommand{\im}{\operatorname{im}}
\providecommand{\Ker}{\operatorname{Ker}}
\providecommand{\Spec}{\operatorname{Spec}}
\providecommand{\Res}{\operatorname{Res}}
\providecommand{\Hol}{\operatorname{Hol}}
\providecommand{\Tr}{\operatorname{Tr}}
\providecommand{\diag}{\operatorname{diag}}
\providecommand{\id}{\mathrm{id}}
\providecommand{\bbk}{\mathbb{k}}
\providecommand{\N}{\mathbb N}
\providecommand{\Z}{\mathbb Z}
\providecommand{\C}{\mathbb C}
\providecommand{\Q}{\mathbb Q}
\providecommand{\F}{\mathbb F}
\providecommand{\OO}{{\mathcal O}}
\providecommand{\Frac}{\operatorname{Frac}}
\providecommand{\val}{\operatorname{val}}
\providecommand{\wt}{\operatorname{wt}}
\providecommand{\lcm}{\operatorname{lcm}}
\providecommand{\packet}[2]{#1_{#2}}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}

\theoremstyle{definition}\newtheorem{construction}[theorem]{Construction}\newtheorem{certificate}[theorem]{Numerical Certificate}
\theoremstyle{remark}\newtheorem{boundary}[theorem]{Boundary}

%
\makeatletter

\definecolor{accent}{gray}{0}
\definecolor{ink}{gray}{0}
\definecolor{muted}{gray}{0.2039}
\definecolor{light}{gray}{0.9529}
\providecommand{\KomorebiTitle}{Projector Resolved Seed Calculus II}
\providecommand{\KomorebiSubtitle}{Refinement towers, weighted transfer, and integral separation of operator packets}
\providecommand{\KomorebiSeries}{Paper II}
\providecommand{\KomorebiKind}{Modern Monograph}
\providecommand{\KomorebiEdition}{Edition date supplied by current publication build}
\providecommand{\KomorebiShortTitle}{Paper II}
\providecommand{\KomorebiCoverTitle}{Projector Resolved\\Seed Calculus II}
\providecommand{\KomorebiTitleSize}{31}
\providecommand{\KomorebiTitleLeading}{36}
\providecommand{\KomorebiProfile}{monograph}
\providecommand{\KomorebiOrientation}{portrait}
\providecommand{\KomorebiCoverBlurb}{An exact account of how packet coordinates refine, weighted transfers accumulate, and rational splittings become visible on an integral lattice.}
\newcommand{\KomorebiSetup}{}
\newtcolorbox{readerroadmap}[1][]{monographpanel,title={A route through this section},#1}
\newtcolorbox{keyidea}[1][]{monographpanel,title={The central idea},#1}
\newtcolorbox{interpretation}[1][]{monographpanel,colback=black!2,title={How to read the result},#1}
\newtcolorbox{microexample}[1][]{monographpanel,title={A small example},#1}
\newtcolorbox{sectionrecap}[1][]{monographpanel,colback=white,title={What we have established},#1}
\newcommand{\KomorebiCover}{}
\newcommand{\KomorebiOpeningNote}[1]{\begin{readerroadmap}[title={How to use this volume}]#1\end{readerroadmap}\medskip}
\AtBeginDocument{\renewcommand{\setminus}{\mathbin{\backslash}}}

\newcommand{\Opening}[1]{\begingroup\par\medskip\noindent{\normalfont\bfseries #1\par}\medskip}
\newcommand{\ReadingPath}[1]{\par\endgroup\Needspace{4\baselineskip}\medskip{\normalfont\small\scshape\color{black}Where to continue\par}{\small #1\par}\Needspace{5\baselineskip}\medskip\pdfbookmark[2]{Overview}{w05:overview}}
\newenvironment{workednote}[1]{\begin{tcolorbox}[monographpanel,unbreakable,colback=light!55!white,title={#1}]}{\end{tcolorbox}}
\tikzset{dotbox/.style={fill=light,text=ink,minimum width=12mm,minimum height=8mm,inner sep=3pt},route/.style={-{Stealth[length=2mm]},accent,line width=0.85pt},tagline/.style={font=\sffamily\small,text=muted}}

\tcbset{monographpanel/.style={enhanced,breakable,sharp corners,boxrule=0pt,colback=white,colframe=white,coltext=black,coltitle=KMnavy,colbacktitle=white,borderline west={.6pt}{0pt}{KMrule},attach title to upper={.\enspace},fonttitle=\normalfont\scshape,left=6pt,right=0pt,top=0pt,bottom=0pt,before skip=6pt,after skip=6pt}}
\makeatother
\renewcommand{\KomorebiKind}{Modern Monograph}
%
\renewcommand{\KomorebiEdition}{19 October 2026}
\KomorebiSetup
%
\providecommand{\OO}{{\mathcal O}}
\providecommand{\FF}{\mathbb F}\providecommand{\QQ}{\mathbb Q}\providecommand{\ZZ}{\mathbb Z}\providecommand{\RR}{\mathbb R}
\providecommand{\Spec}{\operatorname{Spec}}\providecommand{\Supp}{\operatorname{Supp}}\providecommand{\Fitt}{\operatorname{Fitt}}
\providecommand{\Ann}{\operatorname{Ann}}\providecommand{\coker}{\operatorname{coker}}\providecommand{\im}{\operatorname{im}}
\providecommand{\rank}{\operatorname{rank}}\providecommand{\Tr}{\operatorname{Tr}}\providecommand{\id}{\operatorname{id}}
\providecommand{\whot}{\mathbin{\widehat\otimes}}\providecommand{\m}{\mathfrak m}\providecommand{\p}{\mathfrak p}

\providecommand{\CC}{\mathbb C}
\providecommand{\kk}{\mathbb k}
\renewcommand{\AA}{\mathcal A}
\providecommand{\BB}{\mathcal B}
\providecommand{\Hull}{\operatorname{Hull}}
\providecommand{\srank}{\operatorname{srank}}
\providecommand{\Span}{\operatorname{span}}
\providecommand{\End}{\operatorname{End}}
\providecommand{\diag}{\operatorname{diag}}
\providecommand{\Ker}{\operatorname{ker}}
\providecommand{\norm}[1]{\left\lVert#1\right\rVert}
\providecommand{\mat}[1]{\begin{pmatrix}#1\end{pmatrix}}

\BeforeBeginEnvironment{theorem}{\par\Needspace{8\baselineskip}}
\BeforeBeginEnvironment{definition}{\par\Needspace{7\baselineskip}}

\title[Projector Resolved Seed Calculus II]{Projector Resolved Seed Calculus II: Refinement towers, weighted transfer, and integral separation of operator packets}
\author{Komorebi P.}
\date{}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother
\makeatletter
\@ifundefined{color@ink}{}{\colorlet{ink}{black}}%
\@ifundefined{color@Ink}{}{\colorlet{Ink}{black}}%
\@ifundefined{color@Text}{}{\colorlet{Text}{black}}%
\@ifundefined{color@accent}{}{\colorlet{accent}{black}}%
\@ifundefined{color@Accent}{}{\colorlet{Accent}{black}}%
\@ifundefined{color@Navy}{}{\colorlet{Navy}{black}}%
\@ifundefined{color@Muted}{}{\colorlet{Muted}{black}}%
\@ifundefined{color@muted}{}{\colorlet{muted}{black}}%
\@ifundefined{color@MutedInk}{}{\colorlet{MutedInk}{black}}%
\@ifundefined{color@bodyink}{}{\colorlet{bodyink}{black}}%
\@ifundefined{color@bodyInk}{}{\colorlet{bodyInk}{black}}%
\@ifundefined{color@RCInk}{}{\colorlet{RCInk}{black}}%
\@ifundefined{color@RCPlum}{}{\colorlet{RCPlum}{black}}%
\@ifundefined{color@RCMulberry}{}{\colorlet{RCMulberry}{black}}%
\@ifundefined{color@TextInk}{}{\colorlet{TextInk}{black}}%
\@ifundefined{color@DeepBlue}{}{\colorlet{DeepBlue}{black}}%
\@ifundefined{color@PaperInk}{}{\colorlet{PaperInk}{black}}%
\@ifundefined{color@inkblack}{}{\colorlet{inkblack}{black}}%
\@ifundefined{color@Blue}{}{\colorlet{Blue}{black}}%
\@ifundefined{color@Teal}{}{\colorlet{Teal}{black}}%
\@ifundefined{color@Primary}{}{\colorlet{Primary}{black}}%
\@ifundefined{color@inktext}{}{\colorlet{inktext}{black}}%
\@ifundefined{color@Dark}{}{\colorlet{Dark}{black}}%
\@ifundefined{color@heading}{}{\colorlet{heading}{black}}%
\@ifundefined{color@textink}{}{\colorlet{textink}{black}}%
\@ifundefined{color@Ocean}{}{\colorlet{Ocean}{black}}%
\@ifundefined{color@BookInk}{}{\colorlet{BookInk}{black}}%
\@ifundefined{color@ColorText}{}{\colorlet{ColorText}{black}}%

\ifdefined\tcbset
\tcbset{monographpanel/.style={enhanced,breakable,sharp corners,boxrule=0pt,colback=white,colframe=white,coltext=black,coltitle=KMnavy,colbacktitle=white,borderline west={.6pt}{0pt}{KMrule},attach title to upper={.\enspace},fonttitle=\normalfont\scshape,left=6pt,right=0pt,top=0pt,bottom=0pt,before skip=6pt,after skip=6pt}}
\fi

\ifdefined\hypersetup\hypersetup{hidelinks,colorlinks=false,linkcolor=black,citecolor=black,urlcolor=black}\fi

\makeatother

\KMbegin
\expandafter\def\csname KMF/05/01_nested_dyadic_refinement.pdf\endcsname{1}%
\expandafter\def\csname KMP/05/01_nested_dyadic_refinement.pdf\endcsname{1}
\expandafter\def\csname KMF/05/02_crt_dyadic_odd_grid.pdf\endcsname{2}%
\expandafter\def\csname KMP/05/02_crt_dyadic_odd_grid.pdf\endcsname{2}
\expandafter\def\csname KMF/05/03_refinement_incidence.pdf\endcsname{3}%
\expandafter\def\csname KMP/05/03_refinement_incidence.pdf\endcsname{3}
\expandafter\def\csname KMF/05/04_weighted_transfer_graph.pdf\endcsname{4}%
\expandafter\def\csname KMP/05/04_weighted_transfer_graph.pdf\endcsname{4}
\expandafter\def\csname KMF/05/05_path_zeta_coefficients.pdf\endcsname{5}%
\expandafter\def\csname KMP/05/05_path_zeta_coefficients.pdf\endcsname{5}
\expandafter\def\csname KMF/05/06_filtered_inverse_depth.pdf\endcsname{6}%
\expandafter\def\csname KMP/05/06_filtered_inverse_depth.pdf\endcsname{6}
\expandafter\def\csname KMF/05/07_dyadic_delayed_separation.pdf\endcsname{7}%
\expandafter\def\csname KMP/05/07_dyadic_delayed_separation.pdf\endcsname{7}
\expandafter\def\csname KMF/05/08_odd_prime_separation.pdf\endcsname{8}%
\expandafter\def\csname KMP/05/08_odd_prime_separation.pdf\endcsname{8}
\expandafter\def\csname KMF/05/09_refinement_defect_bound.pdf\endcsname{9}%
\expandafter\def\csname KMP/05/09_refinement_defect_bound.pdf\endcsname{9}
\expandafter\def\csname KMF/05/10_transfer_block_sparsity.pdf\endcsname{10}%
\expandafter\def\csname KMP/05/10_transfer_block_sparsity.pdf\endcsname{10}
\expandafter\def\csname KMF/05/11_smith_polyphase_orbit.pdf\endcsname{11}%
\expandafter\def\csname KMP/05/11_smith_polyphase_orbit.pdf\endcsname{11}
\expandafter\def\csname KMF/05/12_smith_adaptive_weight.pdf\endcsname{12}%
\expandafter\def\csname KMP/05/12_smith_adaptive_weight.pdf\endcsname{12}

\expandafter\def\csname KMF/05/figures/01_nested_dyadic_refinement.pdf\endcsname{1}%
\expandafter\def\csname KMP/05/figures/01_nested_dyadic_refinement.pdf\endcsname{1}
\expandafter\def\csname KMF/05/figures/02_crt_dyadic_odd_grid.pdf\endcsname{2}%
\expandafter\def\csname KMP/05/figures/02_crt_dyadic_odd_grid.pdf\endcsname{2}
\expandafter\def\csname KMF/05/figures/03_refinement_incidence.pdf\endcsname{3}%
\expandafter\def\csname KMP/05/figures/03_refinement_incidence.pdf\endcsname{3}
\expandafter\def\csname KMF/05/figures/04_weighted_transfer_graph.pdf\endcsname{4}%
\expandafter\def\csname KMP/05/figures/04_weighted_transfer_graph.pdf\endcsname{4}
\expandafter\def\csname KMF/05/figures/05_path_zeta_coefficients.pdf\endcsname{5}%
\expandafter\def\csname KMP/05/figures/05_path_zeta_coefficients.pdf\endcsname{5}
\expandafter\def\csname KMF/05/figures/06_filtered_inverse_depth.pdf\endcsname{6}%
\expandafter\def\csname KMP/05/figures/06_filtered_inverse_depth.pdf\endcsname{6}
\expandafter\def\csname KMF/05/figures/07_dyadic_delayed_separation.pdf\endcsname{7}%
\expandafter\def\csname KMP/05/figures/07_dyadic_delayed_separation.pdf\endcsname{7}
\expandafter\def\csname KMF/05/figures/08_odd_prime_separation.pdf\endcsname{8}%
\expandafter\def\csname KMP/05/figures/08_odd_prime_separation.pdf\endcsname{8}
\expandafter\def\csname KMF/05/figures/09_refinement_defect_bound.pdf\endcsname{9}%
\expandafter\def\csname KMP/05/figures/09_refinement_defect_bound.pdf\endcsname{9}
\expandafter\def\csname KMF/05/figures/10_transfer_block_sparsity.pdf\endcsname{10}%
\expandafter\def\csname KMP/05/figures/10_transfer_block_sparsity.pdf\endcsname{10}
\expandafter\def\csname KMF/05/figures/11_smith_polyphase_orbit.pdf\endcsname{11}%
\expandafter\def\csname KMP/05/figures/11_smith_polyphase_orbit.pdf\endcsname{11}
\expandafter\def\csname KMF/05/figures/12_smith_adaptive_weight.pdf\endcsname{12}%
\expandafter\def\csname KMP/05/figures/12_smith_adaptive_weight.pdf\endcsname{12}

\let\KMOriginalGraphics\includegraphics
\DeclareDocumentCommand{\KMchaptergraphic}{O{}m}{%
  \ifcsname KMF/05/#2\endcsname
    \typeout{KMF:05:\csname KMF/05/#2\endcsname}%
    \csname KMpacked/fig05-\csname KMF/05/#2\endcsname\endcsname{#1}%
  \else
    \PackageError{Volume}{Unknown graphic #2 in work 05}{Check the figure map.}%
  \fi
}

\KMflexfloats

\hypersetup{pageanchor=true}
\setcounter{part}{\csname KMbackstate05part\endcsname}
\setcounter{chapter}{\csname KMbackstate05chapter\endcsname}
\setcounter{section}{\csname KMbackstate05section\endcsname}
\setcounter{subsection}{\csname KMbackstate05subsection\endcsname}
\setcounter{subsubsection}{\csname KMbackstate05subsubsection\endcsname}
\setcounter{equation}{\csname KMbackstate05equation\endcsname}
\setcounter{figure}{\csname KMbackstate05figure\endcsname}
\setcounter{table}{\csname KMbackstate05table\endcsname}
\setcounter{footnote}{\csname KMbackstate05footnote\endcsname}
\setcounter{tocdepth}{\csname KMbackstate05tocdepth\endcsname}
\setcounter{secnumdepth}{\csname KMbackstate05secnumdepth\endcsname}
\setcounter{theorem}{\csname KMbackstate05theorem\endcsname}
\KMstartapp{\pdfbookmark[1]{Appendices to Chapter 5}{kmappgroup05}We collect the notation and turn the constructions into algorithms. The final two appendices identify the dependencies and the scope of verification.}
\appendix\KMletterheads
\begingroup\def\KMnumber{A05}
\KMindex{Appendix contents}{k}
\endgroup
\section{Notation table}\label{app:05:A}

\begin{longtable}{L{0.28\textwidth}L{0.64\textwidth}}
\toprule
Symbol & Meaning \\
\midrule
\endhead
$P_{\ell,\alpha}$ & packet projector at refinement level $\ell$ \\
$I_\ell$ & packet address set at level $\ell$ \\
$\beta\succ\alpha$ & fine packet $\beta$ is a child of coarse packet $\alpha$ \\
$\cA_\ell,\cS_\ell$ & packet analysis and synthesis maps \\
$J_{\ell+1,\ell}$ & exact coordinate refinement map \\
$C_{\ell,\ell+1}$ & exact coordinate regrouping from fine to coarse \\
$T^{(\ell)}_{\beta\alpha}$ & transfer block $P_{\ell,\beta}TP_{\ell,\alpha}$ \\
$P_{N,j}$ & residue or phase selector for address $j\pmod N$ \\
$w(e)$ & positive filtration weight of a transfer edge \\
$W(\gamma)$ & cumulative weight of a transfer word or graph walk \\
$A(t)$ & polynomial weighted adjacency matrix \\
$Z_{s,t}(t)$ & weighted transfer-zeta function from vertex $s$ to vertex $t$ \\
$s_{\pi,\Lambda}(E)$ & separation weight of a rational projector on the chosen lattice, when a clearing exponent exists \\
$\Delta$ & linear refinement defect for one step $CT_f-T_cC$ \\
\bottomrule
\end{longtable}

\section{Algorithmic forms}\label{app:05:B}\label{w05:sec:algorithms}

\subsection{Residue analysis and synthesis}\label{w05:alg:residue}

For a given modulus $N$, we group the entries of the array by their
residue classes and retain their order within each class. Synthesis
restores each entry to its original position.

The verified contract is
$\operatorname{synthesize}(\operatorname{analyze}(x,N))=x$.
On the ranges of the packet projectors we have
both inverse laws. The finite Python routine checks the concrete array
realization.

\subsection{Weighted inverse at finite precision}\label{w05:alg:weighted-inverse}

We write $D^{-1}H$ as a sum of edge operators. Each operator lies in
the filtration piece specified by its weight, and every weight is at
least $m>0$. Set $N=\lceil L/m\rceil$. For $0\le n<N$, we sum the
ordered products associated with words of length $n$ and weight less
than $L$, with sign $(-1)^n$. We multiply the sum on the right by
$D^{-1}$ and apply $q_L$.

We find that the mapped pruned sum is exactly the mapped finite geometric
inverse. The lower bound $m$ gives $m|\gamma|\le W(\gamma)$, so
$L\le mN$ derives $q_L(A^N)=0$ from the filtration certificate and makes the
returned value an inverse on both sides of $q_L(D+H)$. The inequality
$L\le m\lceil L/m\rceil$ justifies the stated cutoff for
$m>0$. Taking $m=1$ and $N=L$ gives
the unconditional cutoff for positive weights. The Python implementation checks the
DVR matrix specialization against direct modular inversion.

\subsection{Walk construction for transfer zeta}\label{w05:alg:path-zeta}

To obtain the coefficient of weight $n$, we count the walks of that
weight between the given endpoints, retaining each distinct edge.
Let $A$ be the weighted adjacency matrix, with a term $t^{w(e)}$ for
each edge $e$. We take $Q=\det(I-A)$ and let $P$ be the corresponding
entry of the adjugate. Then $Q(0)=1$.

Positive weights make the coefficient loop finite because every contributing
word has length at most $n$. We prove the enumeration correct, derives its
recurrence from the first edge, proves $(I-A)Z=I$, constructs the
determinant/adjugate inverse, and identifies the two matrices by inverse
uniqueness. Thus the normalized $QZ=P$ identity and its induced recurrence
follow from finite graph data. The Python companion repeats the exact symbolic
construction as an independent check.

\section{Dependence of the results}\label{app:05:C}
\phantomsection\label{w05:fig:dependency}
We derive coordinate coherence from uniqueness for finite packets. Naturality then gives the refined transfer blocks. Residue selectors and the finite Fourier transform give the Fourier formulas. Coprimality yields the dyadic--odd decomposition.

The explicit pruned inverse uses the quotient, the filtration, and the edge weights. For a finite graph with positive weights, the recurrence obtained by conditioning on the first edge gives rationality by the determinant and adjugate formulas.

For integral separation, the evaluated B\'ezout data and the action of inverse units on the lattice give the separation bound, upward closure, and precision delay. Smith reduction gives the product count for the coordinate fibers over \(\mathbb Z/p^L\mathbb Z\). Finally, the one-step defect gives the corresponding estimates for powers, polynomial actions, and resolvents under the stated hypotheses.

The walk branch for transfer zeta is logically independent of operator
inversion. Its rationality conclusion follows from finite graph data without
a supplied $QZ=P$ premise. Likewise, CRT factorization follows directly from
residue selectors and coprimality. It does not require the abstract refinement
theorem, although it supplies a concrete refinement family. General Smith
diagonalization and the construction of polynomial B\'ezout/resultant data
remain inputs to the arguments that use those certificates.

%
\section{Sources and hypotheses}\label{app:05:D}\label{w05:sec:edition-scope}
In this chapter we combine two sources. The expanded version supplies the written proofs of common refinements, complete filtered inversion, lattice gluing, rectangular Smith congruences, and analytic and multilevel defects. The canonical v1.2.1 release supplies the inherited specializations, finite graph construction, worked realizations, and three algorithm specifications.

%

The rectifiable analytic endpoints use a representation whose velocity length is bounded by the original geometric length. This inequality supplies the required estimate. Equality of the two lengths is not required.

The original sources and historical reports remain available separately. The editorial log for that release records clarifications of hypotheses, notation, and endpoints, including the citation for rectifiable cycles. Its page references and PDF destinations refer to that edition. Earlier reports on proof preservation apply only to the text reviewed at the time.

We use the examples to illustrate the estimates. Each general conclusion depends on the hypotheses given in its proof.



\KMfinish

\KMstart{A08}\def\KMnumber{08}
\def\KMchap{8}\def\KMguide{kmpart3}\def\KMpart{III}\def\KMrunning{Semigroups and memory}\def\KMbridge{The exchange of two coordinates in \hyperlink{work03}{Chapter~3} already showed how a hidden state could return. For a semigroup we can ask a more precise question. How does the history of the visible coordinates enter the equation for their present rate of change?}
\def\chaptername{Chapter 8\space\textperiodcentered\space\S}
\KMarticle
\KMreset{boundary}
\KMreset{certificate}
\KMreset{classical}
\KMreset{conjecture}
\KMreset{construction}
\KMreset{corollary}
\KMreset{definition}
\KMreset{example}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{remark}
\KMreset{standardfact}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother

\allowdisplaybreaks

\hypersetup{
  pdftitle={Projector-Resolved Seed Calculus VI},
  pdfauthor={Komorebi P.},
  pdfsubject={Transfer semigroups, stochastic and Bayesian packets, fractional powers, Green operators, and PDE realizations},
  colorlinks=true,
  linkcolor=black,
  citecolor=black,
  urlcolor=black
}

\newtheorem{theorem}{Theorem}[section]
\theoremstyle{plain}
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\theoremstyle{plain}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\theoremstyle{plain}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\theoremstyle{definition}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}
\newtheorem{definition}[definition]{Definition}
\aliascntresetthe{definition}
\theoremstyle{definition}
\newaliascnt{example}{theorem}
\newtheorem{example}[example]{Example}
\aliascntresetthe{example}
\theoremstyle{definition}
\newaliascnt{construction}{theorem}
\newtheorem{construction}[construction]{Construction}
\aliascntresetthe{construction}
\theoremstyle{definition}
\newaliascnt{conjecture}{theorem}
\newtheorem{conjecture}[conjecture]{Conjecture}
\aliascntresetthe{conjecture}
\theoremstyle{remark}
\theoremstyle{remark}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}
\theoremstyle{remark}
\newaliascnt{boundary}{theorem}
\newtheorem{boundary}[boundary]{Boundary}
\aliascntresetthe{boundary}
\theoremstyle{remark}
\newaliascnt{certificate}{theorem}
\newtheorem{certificate}[certificate]{Numerical Certificate}
\aliascntresetthe{certificate}
\theoremstyle{remark}
\newaliascnt{classical}{theorem}
\newtheorem{classical}[classical]{Classical Input}
\aliascntresetthe{classical}

\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cC}{\mathcal C}
\newcommand{\cE}{\mathcal E}
\newcommand{\cF}{\mathcal F}
\newcommand{\cG}{\mathcal G}
\newcommand{\cH}{\mathcal H}
\newcommand{\cK}{\mathcal K}
\newcommand{\cL}{\mathcal L}
\newcommand{\cP}{\mathcal P}
\newcommand{\cR}{\mathcal R}
\newcommand{\cS}{\mathcal S}
\newcommand{\cT}{\mathcal T}
\newcommand{\bbC}{\mathbb C}
\newcommand{\bbR}{\mathbb R}
\newcommand{\bbZ}{\mathbb Z}
\newcommand{\bbN}{\mathbb N}
\newcommand{\bbP}{\mathbb P}
\newcommand{\Exp}{\mathbb E}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Ran}{\operatorname{Ran}}
\newcommand{\Ker}{\operatorname{Ker}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Id}{\operatorname{Id}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}

\lstset{
  language=Python,
  basicstyle=\ttfamily\footnotesize,
  breaklines=true,
  frame=single,
  showstringspaces=false,
  columns=fullflexible,
  keepspaces=true,
  numbers=left,
  numberstyle=\tiny,
  numbersep=7pt
}

\definecolor{accent}{gray}{0}
\definecolor{muted}{gray}{0.2039}
\hypersetup{linkcolor=accent,citecolor=accent,urlcolor=accent,pdftitle={Komorebi Paper VI: Transfer Semigroups and Memory},pdfauthor={Komorebi P.}}
\frenchspacing\clubpenalty=10000\widowpenalty=10000\raggedbottom

\pretocmd{\section}{\Needspace{7\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{5\baselineskip}}{}{}
\setstretch{1.045}\setlength{\parskip}{.3em}\setlength{\parindent}{1.35em}
\setlength{\emergencystretch}{3em}

\theoremstyle{remark}
\newaliascnt{standardfact}{theorem}
\newtheorem{standardfact}[standardfact]{Standard Fact}
\aliascntresetthe{standardfact}
\crefname{standardfact}{standard fact}{standard facts}
\crefname{classical}{classical input}{classical inputs}
\crefname{boundary}{boundary}{boundaries}
\crefname{certificate}{numerical certificate}{numerical certificates}
\newcommand{\Dfun}{\mathsf D}
\newcommand{\Sfun}{\mathsf S}
\newcommand{\CC}{\mathbb C}
\newcommand{\RR}{\mathbb R}
\newcommand{\NN}{\mathbb N}
\newcommand{\Pcal}{\mathcal P}
\newcommand{\Tcal}{\mathcal T}
\newcommand{\Kcal}{\mathcal K}
\newcommand{\Bcal}{\mathcal B}
\newcommand{\Ecal}{\mathcal E}
\newcommand{\Fcal}{\mathcal F}
\newcommand{\Hcal}{\mathcal H}
\newcommand{\Lcal}{\mathcal L}
\newcommand{\Rcal}{\mathcal R}
\newcommand{\Scal}{\mathcal S}
\newcommand{\Ocal}{\mathcal O}
\newcommand{\Ob}{\operatorname{Ob}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\osc}{\operatorname{osc}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\e}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\one}{\bm 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\abs}[1]{\left\lvert#1\right\rvert}
\newcommand{\ip}[2]{\left\langle#1,#2\right\rangle}
\newcommand{\simplex}{\mathop{\rm int}\Delta}
\newcommand{\EE}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\Acal}{\mathcal A}
\newcommand{\Ccal}{\mathcal C}
\newcommand{\Dcal}{\mathcal D}
\newcommand{\Mcal}{\mathcal M}
\newcommand{\Qcal}{\mathcal Q}
\newcommand{\Vcal}{\mathcal V}
\newcommand{\TV}{\operatorname{TV}}

%
\makeatletter

\definecolor{accent}{gray}{0}
\definecolor{ink}{gray}{0}
\definecolor{muted}{gray}{0.2039}
\definecolor{light}{gray}{0.9529}
\providecommand{\KomorebiTitle}{Projector Resolved Seed Calculus VI}
\providecommand{\KomorebiSubtitle}{Typed transfer, nonlinear packets, and obstruction theory}
\providecommand{\KomorebiSeries}{Paper VI}
\providecommand{\KomorebiKind}{Modern Monograph}
\providecommand{\KomorebiEdition}{9 October 2026}
\providecommand{\KomorebiShortTitle}{Paper VI}
\providecommand{\KomorebiCoverTitle}{Projector Resolved\\Seed Calculus VI}
\providecommand{\KomorebiTitleSize}{31}
\providecommand{\KomorebiTitleLeading}{36}
\providecommand{\KomorebiProfile}{monograph}
\providecommand{\KomorebiOrientation}{portrait}
\providecommand{\KomorebiCoverBlurb}{Typed operations, nonlinear coordinates, and correction maps give a common language for reconstruction, transport, and obstruction.}
\newcommand{\KomorebiSetup}{}
\newtcolorbox{readerroadmap}[1][]{monographpanel,title={A route through this section},#1}
\newtcolorbox{keyidea}[1][]{monographpanel,title={The central idea},#1}
\newtcolorbox{interpretation}[1][]{monographpanel,colback=black!2,title={How to read the result},#1}
\newtcolorbox{microexample}[1][]{monographpanel,title={A small example},#1}
\newtcolorbox{sectionrecap}[1][]{monographpanel,colback=white,title={What we have established},#1}
\newcommand{\KomorebiCover}{}
\newcommand{\KomorebiOpeningNote}[1]{\begin{readerroadmap}[title={How to use this volume}]#1\end{readerroadmap}\medskip}
\AtBeginDocument{\renewcommand{\setminus}{\mathbin{\backslash}}}

\newcommand{\Opening}[1]{\begingroup\par\medskip\noindent{\normalfont\bfseries #1\par}\medskip}
\newcommand{\ReadingPath}[1]{\par\endgroup\Needspace{4\baselineskip}\medskip{\normalfont\small\scshape\color{black}Where to continue\par}{\small #1\par}\Needspace{5\baselineskip}\medskip\pdfbookmark[2]{Overview}{w08:overview}}
\newenvironment{workednote}[1]{\begin{tcolorbox}[monographpanel,unbreakable,colback=light!55!white,title={#1}]}{\end{tcolorbox}}
\tikzset{dotbox/.style={fill=light,text=ink,minimum width=12mm,minimum height=8mm,inner sep=3pt},route/.style={-{Stealth[length=2mm]},accent,line width=0.85pt},tagline/.style={font=\sffamily\small,text=muted}}

\tcbset{monographpanel/.style={enhanced,breakable,sharp corners,boxrule=0pt,colback=white,colframe=white,coltext=black,coltitle=KMnavy,colbacktitle=white,borderline west={.6pt}{0pt}{KMrule},attach title to upper={.\enspace},fonttitle=\normalfont\scshape,left=6pt,right=0pt,top=0pt,bottom=0pt,before skip=6pt,after skip=6pt}}
\makeatother
\renewcommand{\KomorebiTitle}{Transfer Semigroups and Memory}
\renewcommand{\KomorebiSubtitle}{Probabilistic refinement, fractional operators, and exact hidden-state elimination}
\renewcommand{\KomorebiSeries}{Core series VI}
\renewcommand{\KomorebiKind}{Modern Monograph}
\renewcommand{\KomorebiEdition}{9 October 2026}
\renewcommand{\KomorebiShortTitle}{Paper VI}
\renewcommand{\KomorebiTitleSize}{38}
\renewcommand{\KomorebiTitleLeading}{43}
\renewcommand{\KomorebiProfile}{monograph}
\renewcommand{\KomorebiOrientation}{portrait}
\renewcommand{\KomorebiCoverTitle}{Transfer Semigroups\\and Memory}
\renewcommand{\KomorebiCoverBlurb}{Evolution, conditioning, and hidden-state elimination share a packet language. The same transfer defect measures what a change of resolution preserves and what it loses.}
\KomorebiSetup
\pdfstringdefDisableCommands{\def\quad{ }}

\let\KomorebiPrimitiveMathbin\mathbin
\renewcommand{\mathbin}[1]{\KomorebiPrimitiveMathbin{#1}}
\let\KomorebiPrimitiveWidehat\widehat
\renewcommand{\widehat}[1]{\KomorebiPrimitiveWidehat{#1}}
\let\KomorebiPrimitiveMathcal\mathcal
\renewcommand{\mathcal}[1]{{\KomorebiPrimitiveMathcal{#1}}}
\let\KomorebiPrimitivemathbb\mathbb
\renewcommand{\mathbb}[1]{{\KomorebiPrimitivemathbb{#1}}}
\let\KomorebiPrimitivemathfrak\mathfrak
\renewcommand{\mathfrak}[1]{{\KomorebiPrimitivemathfrak{#1}}}
\let\KomorebiPrimitivemathsf\mathsf
\renewcommand{\mathsf}[1]{{\KomorebiPrimitivemathsf{#1}}}
\let\KomorebiPrimitivemathbf\mathbf
\renewcommand{\mathbf}[1]{{\KomorebiPrimitivemathbf{#1}}}
\let\KomorebiPrimitivemathrm\mathrm
\renewcommand{\mathrm}[1]{{\KomorebiPrimitivemathrm{#1}}}
\let\KomorebiPrimitivemathtt\mathtt
\renewcommand{\mathtt}[1]{{\KomorebiPrimitivemathtt{#1}}}
\crefname{proposition}{proposition}{propositions}
\crefname{lemma}{lemma}{lemmas}
\crefname{corollary}{corollary}{corollaries}
\crefname{definition}{definition}{definitions}
\crefname{example}{example}{examples}
\crefname{construction}{construction}{constructions}
\crefname{conjecture}{conjecture}{conjectures}
\crefname{remark}{remark}{remarks}
%
\providecommand{\OO}{\mathcal O}
\providecommand{\FF}{\mathbb F}\providecommand{\QQ}{\mathbb Q}\providecommand{\ZZ}{\mathbb Z}\providecommand{\RR}{\mathbb R}
\providecommand{\Spec}{\operatorname{Spec}}\providecommand{\Supp}{\operatorname{Supp}}\providecommand{\Fitt}{\operatorname{Fitt}}
\providecommand{\Ann}{\operatorname{Ann}}\providecommand{\coker}{\operatorname{coker}}\providecommand{\im}{\operatorname{im}}
\providecommand{\rank}{\operatorname{rank}}\providecommand{\Tr}{\operatorname{Tr}}\providecommand{\id}{\operatorname{id}}
\providecommand{\whot}{\mathbin{\widehat\otimes}}\providecommand{\m}{\mathfrak m}\providecommand{\p}{\mathfrak p}

\providecommand{\CC}{\mathbb C}
\providecommand{\kk}{\mathbb k}
\providecommand{\AA}{\mathcal A}
\providecommand{\BB}{\mathcal B}
\providecommand{\Hull}{\operatorname{Hull}}
\providecommand{\srank}{\operatorname{srank}}
\providecommand{\Span}{\operatorname{span}}
\providecommand{\End}{\operatorname{End}}
\providecommand{\diag}{\operatorname{diag}}
\providecommand{\Ker}{\operatorname{ker}}
\providecommand{\norm}[1]{\left\lVert#1\right\rVert}
\providecommand{\mat}[1]{\begin{pmatrix}#1\end{pmatrix}}
\providecommand{\Ob}{\operatorname{Ob}}
\providecommand{\supp}{\operatorname{supp}}
\providecommand{\src}{\operatorname{src}}\providecommand{\tgt}{\operatorname{tgt}}
\providecommand{\Res}{\operatorname{Res}}
\providecommand{\sech}{\operatorname{sech}}
\providecommand{\Dfun}{\mathsf D}
\providecommand{\Efun}{\mathsf E}
\providecommand{\Tfun}{\mathsf T}
\providecommand{\Sfun}{\mathsf S}
\providecommand{\Cfun}{\mathsf C}
\providecommand{\Thetafun}{\symup{\Theta}}
\providecommand{\ones}{\mathbf{1}}
\providecommand{\EE}{\mathbb{E}}
\providecommand{\Var}{\operatorname{Var}}
\providecommand{\diagmat}[1]{\operatorname{diag}(#1)}

\BeforeBeginEnvironment{theorem}{\par\Needspace{8\baselineskip}}
\BeforeBeginEnvironment{definition}{\par\Needspace{7\baselineskip}}

\title[Transfer Semigroups and Memory]{Transfer Semigroups and Memory: Probabilistic refinement, fractional operators, and exact hidden-state elimination}
\author{Komorebi P.}
\date{}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother
\makeatletter
\@ifundefined{color@ink}{}{\colorlet{ink}{black}}%
\@ifundefined{color@Ink}{}{\colorlet{Ink}{black}}%
\@ifundefined{color@Text}{}{\colorlet{Text}{black}}%
\@ifundefined{color@accent}{}{\colorlet{accent}{black}}%
\@ifundefined{color@Accent}{}{\colorlet{Accent}{black}}%
\@ifundefined{color@Navy}{}{\colorlet{Navy}{black}}%
\@ifundefined{color@Muted}{}{\colorlet{Muted}{black}}%
\@ifundefined{color@muted}{}{\colorlet{muted}{black}}%
\@ifundefined{color@MutedInk}{}{\colorlet{MutedInk}{black}}%
\@ifundefined{color@bodyink}{}{\colorlet{bodyink}{black}}%
\@ifundefined{color@bodyInk}{}{\colorlet{bodyInk}{black}}%
\@ifundefined{color@RCInk}{}{\colorlet{RCInk}{black}}%
\@ifundefined{color@RCPlum}{}{\colorlet{RCPlum}{black}}%
\@ifundefined{color@RCMulberry}{}{\colorlet{RCMulberry}{black}}%
\@ifundefined{color@TextInk}{}{\colorlet{TextInk}{black}}%
\@ifundefined{color@DeepBlue}{}{\colorlet{DeepBlue}{black}}%
\@ifundefined{color@PaperInk}{}{\colorlet{PaperInk}{black}}%
\@ifundefined{color@inkblack}{}{\colorlet{inkblack}{black}}%
\@ifundefined{color@Blue}{}{\colorlet{Blue}{black}}%
\@ifundefined{color@Teal}{}{\colorlet{Teal}{black}}%
\@ifundefined{color@Primary}{}{\colorlet{Primary}{black}}%
\@ifundefined{color@inktext}{}{\colorlet{inktext}{black}}%
\@ifundefined{color@Dark}{}{\colorlet{Dark}{black}}%
\@ifundefined{color@heading}{}{\colorlet{heading}{black}}%
\@ifundefined{color@textink}{}{\colorlet{textink}{black}}%
\@ifundefined{color@Ocean}{}{\colorlet{Ocean}{black}}%
\@ifundefined{color@BookInk}{}{\colorlet{BookInk}{black}}%
\@ifundefined{color@ColorText}{}{\colorlet{ColorText}{black}}%

\ifdefined\tcbset
\tcbset{monographpanel/.style={enhanced,breakable,sharp corners,boxrule=0pt,colback=white,colframe=white,coltext=black,coltitle=KMnavy,colbacktitle=white,borderline west={.6pt}{0pt}{KMrule},attach title to upper={.\enspace},fonttitle=\normalfont\scshape,left=6pt,right=0pt,top=0pt,bottom=0pt,before skip=6pt,after skip=6pt}}
\fi

\ifdefined\hypersetup\hypersetup{hidelinks,colorlinks=false,linkcolor=black,citecolor=black,urlcolor=black}\fi

\makeatother

\KMbegin
\expandafter\def\csname KMF/08/01_transfer_semigroup_architecture.pdf\endcsname{1}%
\expandafter\def\csname KMP/08/01_transfer_semigroup_architecture.pdf\endcsname{1}
\expandafter\def\csname KMF/08/02_packet_semigroup_blocks.pdf\endcsname{2}%
\expandafter\def\csname KMP/08/02_packet_semigroup_blocks.pdf\endcsname{2}
\expandafter\def\csname KMF/08/03_random_walk_transfer.pdf\endcsname{3}%
\expandafter\def\csname KMP/08/03_random_walk_transfer.pdf\endcsname{3}
\expandafter\def\csname KMF/08/04_markov_lumping.pdf\endcsname{4}%
\expandafter\def\csname KMP/08/04_markov_lumping.pdf\endcsname{4}
\expandafter\def\csname KMF/08/05_bayesian_packet_update.pdf\endcsname{5}%
\expandafter\def\csname KMP/08/05_bayesian_packet_update.pdf\endcsname{5}
\expandafter\def\csname KMF/08/06_beta_binomial_conjugacy.pdf\endcsname{6}%
\expandafter\def\csname KMP/08/06_beta_binomial_conjugacy.pdf\endcsname{6}
\expandafter\def\csname KMF/08/07_bayesian_flow.pdf\endcsname{7}%
\expandafter\def\csname KMP/08/07_bayesian_flow.pdf\endcsname{7}
\expandafter\def\csname KMF/08/08_hermite_packets.pdf\endcsname{8}%
\expandafter\def\csname KMP/08/08_hermite_packets.pdf\endcsname{8}
\expandafter\def\csname KMF/08/09_fractional_semigroup.pdf\endcsname{9}%
\expandafter\def\csname KMP/08/09_fractional_semigroup.pdf\endcsname{9}
\expandafter\def\csname KMF/08/10_poisson_green_kernel.pdf\endcsname{10}%
\expandafter\def\csname KMP/08/10_poisson_green_kernel.pdf\endcsname{10}
\expandafter\def\csname KMF/08/11_pde_refinement_convergence.pdf\endcsname{11}%
\expandafter\def\csname KMP/08/11_pde_refinement_convergence.pdf\endcsname{11}
\expandafter\def\csname KMF/08/12_feynman_kac_transfer.pdf\endcsname{12}%
\expandafter\def\csname KMP/08/12_feynman_kac_transfer.pdf\endcsname{12}
\expandafter\def\csname KMF/08/13_latent_memory_kernel.pdf\endcsname{13}%
\expandafter\def\csname KMP/08/13_latent_memory_kernel.pdf\endcsname{13}
\expandafter\def\csname KMF/08/14_semigroup_refinement_defect.pdf\endcsname{14}%
\expandafter\def\csname KMP/08/14_semigroup_refinement_defect.pdf\endcsname{14}
\expandafter\def\csname KMF/08/15_hidden_markov_filter.pdf\endcsname{15}%
\expandafter\def\csname KMP/08/15_hidden_markov_filter.pdf\endcsname{15}
\expandafter\def\csname KMF/08/16_survival_hazard.pdf\endcsname{16}%
\expandafter\def\csname KMP/08/16_survival_hazard.pdf\endcsname{16}
\expandafter\def\csname KMF/08/17_bayesian_refinement_square.pdf\endcsname{17}%
\expandafter\def\csname KMP/08/17_bayesian_refinement_square.pdf\endcsname{17}
\expandafter\def\csname KMF/08/18_bayesian_information_loss.pdf\endcsname{18}%
\expandafter\def\csname KMP/08/18_bayesian_information_loss.pdf\endcsname{18}
\expandafter\def\csname KMF/08/19_fractional_naturality.pdf\endcsname{19}%
\expandafter\def\csname KMP/08/19_fractional_naturality.pdf\endcsname{19}
\expandafter\def\csname KMF/08/bayesian_flow.pdf\endcsname{20}%
\expandafter\def\csname KMP/08/bayesian_flow.pdf\endcsname{20}
\expandafter\def\csname KMF/08/bayesian_information_split.pdf\endcsname{21}%
\expandafter\def\csname KMP/08/bayesian_information_split.pdf\endcsname{21}
\expandafter\def\csname KMF/08/bayesian_packets.pdf\endcsname{22}%
\expandafter\def\csname KMP/08/bayesian_packets.pdf\endcsname{22}
\expandafter\def\csname KMF/08/core_figures/01_transfer_semigroup_architecture.pdf\endcsname{1}%
\expandafter\def\csname KMP/08/core_figures/01_transfer_semigroup_architecture.pdf\endcsname{1}
\expandafter\def\csname KMF/08/core_figures/02_packet_semigroup_blocks.pdf\endcsname{2}%
\expandafter\def\csname KMP/08/core_figures/02_packet_semigroup_blocks.pdf\endcsname{2}
\expandafter\def\csname KMF/08/core_figures/03_random_walk_transfer.pdf\endcsname{3}%
\expandafter\def\csname KMP/08/core_figures/03_random_walk_transfer.pdf\endcsname{3}
\expandafter\def\csname KMF/08/core_figures/04_markov_lumping.pdf\endcsname{4}%
\expandafter\def\csname KMP/08/core_figures/04_markov_lumping.pdf\endcsname{4}
\expandafter\def\csname KMF/08/core_figures/05_bayesian_packet_update.pdf\endcsname{5}%
\expandafter\def\csname KMP/08/core_figures/05_bayesian_packet_update.pdf\endcsname{5}
\expandafter\def\csname KMF/08/core_figures/06_beta_binomial_conjugacy.pdf\endcsname{6}%
\expandafter\def\csname KMP/08/core_figures/06_beta_binomial_conjugacy.pdf\endcsname{6}
\expandafter\def\csname KMF/08/core_figures/07_bayesian_flow.pdf\endcsname{7}%
\expandafter\def\csname KMP/08/core_figures/07_bayesian_flow.pdf\endcsname{7}
\expandafter\def\csname KMF/08/core_figures/08_hermite_packets.pdf\endcsname{8}%
\expandafter\def\csname KMP/08/core_figures/08_hermite_packets.pdf\endcsname{8}
\expandafter\def\csname KMF/08/core_figures/09_fractional_semigroup.pdf\endcsname{9}%
\expandafter\def\csname KMP/08/core_figures/09_fractional_semigroup.pdf\endcsname{9}
\expandafter\def\csname KMF/08/core_figures/10_poisson_green_kernel.pdf\endcsname{10}%
\expandafter\def\csname KMP/08/core_figures/10_poisson_green_kernel.pdf\endcsname{10}
\expandafter\def\csname KMF/08/core_figures/11_pde_refinement_convergence.pdf\endcsname{11}%
\expandafter\def\csname KMP/08/core_figures/11_pde_refinement_convergence.pdf\endcsname{11}
\expandafter\def\csname KMF/08/core_figures/12_feynman_kac_transfer.pdf\endcsname{12}%
\expandafter\def\csname KMP/08/core_figures/12_feynman_kac_transfer.pdf\endcsname{12}
\expandafter\def\csname KMF/08/core_figures/13_latent_memory_kernel.pdf\endcsname{13}%
\expandafter\def\csname KMP/08/core_figures/13_latent_memory_kernel.pdf\endcsname{13}
\expandafter\def\csname KMF/08/core_figures/14_semigroup_refinement_defect.pdf\endcsname{14}%
\expandafter\def\csname KMP/08/core_figures/14_semigroup_refinement_defect.pdf\endcsname{14}
\expandafter\def\csname KMF/08/core_figures/15_hidden_markov_filter.pdf\endcsname{15}%
\expandafter\def\csname KMP/08/core_figures/15_hidden_markov_filter.pdf\endcsname{15}
\expandafter\def\csname KMF/08/core_figures/16_survival_hazard.pdf\endcsname{16}%
\expandafter\def\csname KMP/08/core_figures/16_survival_hazard.pdf\endcsname{16}
\expandafter\def\csname KMF/08/core_figures/17_bayesian_refinement_square.pdf\endcsname{17}%
\expandafter\def\csname KMP/08/core_figures/17_bayesian_refinement_square.pdf\endcsname{17}
\expandafter\def\csname KMF/08/core_figures/18_bayesian_information_loss.pdf\endcsname{18}%
\expandafter\def\csname KMP/08/core_figures/18_bayesian_information_loss.pdf\endcsname{18}
\expandafter\def\csname KMF/08/core_figures/19_fractional_naturality.pdf\endcsname{19}%
\expandafter\def\csname KMP/08/core_figures/19_fractional_naturality.pdf\endcsname{19}
\expandafter\def\csname KMF/08/duhamel_defect.pdf\endcsname{23}%
\expandafter\def\csname KMP/08/duhamel_defect.pdf\endcsname{23}
\expandafter\def\csname KMF/08/exact_bayesian_coarsening.pdf\endcsname{35}%
\expandafter\def\csname KMP/08/exact_bayesian_coarsening.pdf\endcsname{35}
\expandafter\def\csname KMF/08/exact_jordan_memory.pdf\endcsname{36}%
\expandafter\def\csname KMP/08/exact_jordan_memory.pdf\endcsname{36}
\expandafter\def\csname KMF/08/exact_packet_composition.pdf\endcsname{37}%
\expandafter\def\csname KMP/08/exact_packet_composition.pdf\endcsname{37}
\expandafter\def\csname KMF/08/extension_figures/bayesian_flow.pdf\endcsname{20}%
\expandafter\def\csname KMP/08/extension_figures/bayesian_flow.pdf\endcsname{20}
\expandafter\def\csname KMF/08/extension_figures/bayesian_information_split.pdf\endcsname{21}%
\expandafter\def\csname KMP/08/extension_figures/bayesian_information_split.pdf\endcsname{21}
\expandafter\def\csname KMF/08/extension_figures/bayesian_packets.pdf\endcsname{22}%
\expandafter\def\csname KMP/08/extension_figures/bayesian_packets.pdf\endcsname{22}
\expandafter\def\csname KMF/08/extension_figures/duhamel_defect.pdf\endcsname{23}%
\expandafter\def\csname KMP/08/extension_figures/duhamel_defect.pdf\endcsname{23}
\expandafter\def\csname KMF/08/extension_figures/fractional_multipliers.pdf\endcsname{24}%
\expandafter\def\csname KMP/08/extension_figures/fractional_multipliers.pdf\endcsname{24}
\expandafter\def\csname KMF/08/extension_figures/green_kernel.pdf\endcsname{25}%
\expandafter\def\csname KMP/08/extension_figures/green_kernel.pdf\endcsname{25}
\expandafter\def\csname KMF/08/extension_figures/jordan_memory.pdf\endcsname{26}%
\expandafter\def\csname KMP/08/extension_figures/jordan_memory.pdf\endcsname{26}
\expandafter\def\csname KMF/08/extension_figures/markov_lumping.pdf\endcsname{27}%
\expandafter\def\csname KMP/08/extension_figures/markov_lumping.pdf\endcsname{27}
\expandafter\def\csname KMF/08/extension_figures/martingale_packet_energy.pdf\endcsname{28}%
\expandafter\def\csname KMP/08/extension_figures/martingale_packet_energy.pdf\endcsname{28}
\expandafter\def\csname KMF/08/extension_figures/memory_compression.pdf\endcsname{29}%
\expandafter\def\csname KMP/08/extension_figures/memory_compression.pdf\endcsname{29}
\expandafter\def\csname KMF/08/extension_figures/ou_hermite.pdf\endcsname{30}%
\expandafter\def\csname KMP/08/extension_figures/ou_hermite.pdf\endcsname{30}
\expandafter\def\csname KMF/08/extension_figures/packet_blocks_t0_0.pdf\endcsname{31}%
\expandafter\def\csname KMP/08/extension_figures/packet_blocks_t0_0.pdf\endcsname{31}
\expandafter\def\csname KMF/08/extension_figures/packet_blocks_t0_8.pdf\endcsname{32}%
\expandafter\def\csname KMP/08/extension_figures/packet_blocks_t0_8.pdf\endcsname{32}
\expandafter\def\csname KMF/08/extension_figures/packet_blocks_t2_0.pdf\endcsname{33}%
\expandafter\def\csname KMP/08/extension_figures/packet_blocks_t2_0.pdf\endcsname{33}
\expandafter\def\csname KMF/08/extension_figures/survival_causes.pdf\endcsname{34}%
\expandafter\def\csname KMP/08/extension_figures/survival_causes.pdf\endcsname{34}
\expandafter\def\csname KMF/08/fractional_multipliers.pdf\endcsname{24}%
\expandafter\def\csname KMP/08/fractional_multipliers.pdf\endcsname{24}
\expandafter\def\csname KMF/08/green_kernel.pdf\endcsname{25}%
\expandafter\def\csname KMP/08/green_kernel.pdf\endcsname{25}
\expandafter\def\csname KMF/08/jordan_memory.pdf\endcsname{26}%
\expandafter\def\csname KMP/08/jordan_memory.pdf\endcsname{26}
\expandafter\def\csname KMF/08/markov_lumping.pdf\endcsname{27}%
\expandafter\def\csname KMP/08/markov_lumping.pdf\endcsname{27}
\expandafter\def\csname KMF/08/martingale_packet_energy.pdf\endcsname{28}%
\expandafter\def\csname KMP/08/martingale_packet_energy.pdf\endcsname{28}
\expandafter\def\csname KMF/08/memory_compression.pdf\endcsname{29}%
\expandafter\def\csname KMP/08/memory_compression.pdf\endcsname{29}
\expandafter\def\csname KMF/08/monograph_figures/exact_bayesian_coarsening.pdf\endcsname{35}%
\expandafter\def\csname KMP/08/monograph_figures/exact_bayesian_coarsening.pdf\endcsname{35}
\expandafter\def\csname KMF/08/monograph_figures/exact_jordan_memory.pdf\endcsname{36}%
\expandafter\def\csname KMP/08/monograph_figures/exact_jordan_memory.pdf\endcsname{36}
\expandafter\def\csname KMF/08/monograph_figures/exact_packet_composition.pdf\endcsname{37}%
\expandafter\def\csname KMP/08/monograph_figures/exact_packet_composition.pdf\endcsname{37}
\expandafter\def\csname KMF/08/ou_hermite.pdf\endcsname{30}%
\expandafter\def\csname KMP/08/ou_hermite.pdf\endcsname{30}
\expandafter\def\csname KMF/08/packet_blocks_t0_0.pdf\endcsname{31}%
\expandafter\def\csname KMP/08/packet_blocks_t0_0.pdf\endcsname{31}
\expandafter\def\csname KMF/08/packet_blocks_t0_8.pdf\endcsname{32}%
\expandafter\def\csname KMP/08/packet_blocks_t0_8.pdf\endcsname{32}
\expandafter\def\csname KMF/08/packet_blocks_t2_0.pdf\endcsname{33}%
\expandafter\def\csname KMP/08/packet_blocks_t2_0.pdf\endcsname{33}
\expandafter\def\csname KMF/08/survival_causes.pdf\endcsname{34}%
\expandafter\def\csname KMP/08/survival_causes.pdf\endcsname{34}
\let\KMOriginalGraphics\includegraphics
\DeclareDocumentCommand{\KMchaptergraphic}{O{}m}{%
  \ifcsname KMF/08/#2\endcsname
    \typeout{KMF:08:\csname KMF/08/#2\endcsname}%
    \csname KMpacked/fig08-\csname KMF/08/#2\endcsname\endcsname{#1}%
  \else
    \PackageError{Volume}{Unknown graphic #2 in work 08}{Check the figure map.}%
  \fi
}

\KMflowpart\KMflexfloats

\hypersetup{pageanchor=true}
\setcounter{part}{\csname KMbackstate08part\endcsname}
\setcounter{chapter}{\csname KMbackstate08chapter\endcsname}
\setcounter{section}{\csname KMbackstate08section\endcsname}
\setcounter{subsection}{\csname KMbackstate08subsection\endcsname}
\setcounter{subsubsection}{\csname KMbackstate08subsubsection\endcsname}
\setcounter{equation}{\csname KMbackstate08equation\endcsname}
\setcounter{figure}{\csname KMbackstate08figure\endcsname}
\setcounter{table}{\csname KMbackstate08table\endcsname}
\setcounter{footnote}{\csname KMbackstate08footnote\endcsname}
\setcounter{tocdepth}{\csname KMbackstate08tocdepth\endcsname}
\setcounter{secnumdepth}{\csname KMbackstate08secnumdepth\endcsname}
\setcounter{theorem}{\csname KMbackstate08theorem\endcsname}
\KMstartapp[Appendix]{\pdfbookmark[1]{Appendix to Chapter 8}{kmappgroup08}Before passing to the extended calculus we specify which identities have formal proofs and which require the analytic arguments above.}
\appendix\KMletterheads
\FloatBarrier
\section{Hypotheses for the transfer identities}\label{app:08:A}\label{w08:core:section:20}\label{w08:core:sec:lean-status}
For fractional operators we first work over a complex Hilbert space. To apply the identities to a real operator we pass to its complexification.

\paragraph{General nonnormal memory (13.2).}
The actual damped exponential is decomposed into finitely many terms of the form
$t^k e^{(\mu-z)t}$. Integrability and convergence to zero follow from
$\operatorname{Re}\mu<\operatorname{Re}z$. We use generalized
eigenspaces of left multiplication on the matrix algebra, so nilpotent Jordan
parts are included. Both inverse identities follow by integrating the two
exponential derivative formulas. A continuous linear sandwich map gives the
literal rectangular matrix memory integral and the actual inverse. No normality
or externally supplied growth bound is required.

\paragraph{Canonical holomorphic naturality (15.1).}
The standard finite Taylor-jet calculus defined before the theorem is constructed
using the direct sum of generalized eigenspaces. Uniqueness, cutoff stability and
exact rectangular naturality are proved. Cauchy's formula identifies the local
coefficients with actual circle integrals; admissible radii exist in every stated
open holomorphic neighborhood, and changing them leaves the canonical operator
unchanged. The argument permits disconnected neighborhoods and different matrix
dimensions. It makes no assertion about general Banach-algebra contour deformation.

\paragraph{Fractional results (10.3--10.5).}
We obtain the scalar beta normalization, the Lebesgue
integral representation of actual positive fractional powers, the literal
resolvent-defect formula, both printed norm constants and exact intertwining.
The rectangular complex-Hilbert-space semigroup proof substitutes those constants
into Duhamel's identity. The varying-space tower proof gives summability of
fractional-defect norms and uniform convergence of time-defect norm series on
bounded time intervals. Here ``summable'' means summable in norm. Operators with
unrelated codomains are not added together; a separate fixed-space theorem proves
operator-series convergence when such a sum is defined.

\KMevidence{Companion tests}
All 54 companion tests and six verifier controls passed in the September 6
release. The tests comprise the original 37 cases and 17 additional
boundary and validation cases. The 19 numerical figure pairs are
unchanged. The earlier comparison of 79 fields predates that run.
The visual edition of September 12 records a later numerical replay.

\par

\KMendletters
\KMfinish

\KMstart{A09}\def\KMnumber{09}
\def\KMchap{9}\def\KMguide{kmpart3}\def\KMpart{III}\def\KMrunning{Gaussian quadratic forms}\def\KMbridge{We turn from evolution to a single probability. A small error in the spectrum of a Gaussian quadratic form can matter when the requested tail probability is very small. We follow the uncertainty in the eigenvalues through the calculation of the tail.}
\def\chaptername{Chapter 9\space\textperiodcentered\space\S}
\KMreset{algorithm}
\KMreset{corollary}
\KMreset{definition}
\KMreset{example}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{remark}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother

\makeatletter

\definecolor{ink}{gray}{0}
\definecolor{bodyink}{gray}{0}
\definecolor{accent}{gray}{0}
\colorlet{gold}{KMumber}
\definecolor{muted}{gray}{0.2039}
\definecolor{pale}{gray}{0.9529}
\definecolor{rulecolor}{gray}{0.5451}
\definecolor{coverink}{gray}{0}
\colorlet{navy}{ink}
\colorlet{teal}{accent}
\colorlet{red}{KMrust}
\newcommand{\displayface}{\fontfamily{lmr}\fontseries{m}\fontshape{n}\selectfont}
\newcommand{\booklabel}[1]{{\rmfamily\small\scshape #1}}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent,
 pdftitle={The K-COS Method: Structured Gaussian Quadratic Forms, Spectral Compression, and Certified Extreme-Tail Evaluation},
 pdfauthor={Komorebi P.},pdfsubject={Realization Calculus: Mathematical Monographs},bookmarksopen=true,bookmarksopenlevel=0,bookmarksdepth=2,pdfdisplaydoctitle=true,pdfstartview=FitH}

\makeatletter
\makeatother
\AtBeginDocument{\normalsize\color{black}}
\setlength{\emergencystretch}{2.8em}

\newcolumntype{P}[1]{>{\RaggedRight\arraybackslash}p{#1}}
\hyphenpenalty=500
\clubpenalty=10000
\widowpenalty=10000
\displaywidowpenalty=10000
\raggedbottom
\setcounter{tocdepth}{0}
\setcounter{secnumdepth}{2}
\setlist{itemsep=3pt,topsep=5pt,parsep=0pt,leftmargin=1.6em}

\setlength{\textfloatsep}{22pt plus 3pt minus 2pt}
\setlength{\intextsep}{19pt plus 2pt minus 2pt}
\renewcommand{\topfraction}{.90}
\renewcommand{\bottomfraction}{.80}
\renewcommand{\textfraction}{.08}
\renewcommand{\floatpagefraction}{.68}
\setcounter{topnumber}{3}
\setcounter{totalnumber}{5}
\renewcommand{\arraystretch}{1.12}
\setlength{\tabcolsep}{5pt}
\setlength{\LTpre}{12pt}
\setlength{\LTpost}{12pt}

\renewcommand{\headrulewidth}{0pt}
\renewcommand{\footrulewidth}{0pt}
\renewcommand{\chaptermark}[1]{\markboth{#1}{}}
\newtheoremstyle{monotheorem}{11pt}{11pt}{\itshape}{}{\bfseries\color{black}}{.}{.5em}{}
\theoremstyle{monotheorem}
\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{algorithm}[theorem]{Algorithm}
\newtheorem{example}{Example}[chapter]
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\E}{\operatorname{\mathbb E}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Pp}{\mathbb P}
\newcommand{\eps}{\varepsilon}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\phit}{\phi_{\theta}}
\newcommand{\decl}[1]{\nolinkurl{#1}}
\newtcolorbox{scopebox}{enhanced,breakable,colback=pale,colframe=rulecolor,boxrule=0pt,borderline west={1pt}{0pt}{gold},arc=0pt,left=12pt,right=11pt,top=9pt,bottom=9pt,before skip=13pt,after skip=15pt}
\lstset{basicstyle=\ttfamily\fontsize{10.2}{13.2}\selectfont,columns=fullflexible,keepspaces=true,breaklines=true,breakatwhitespace=false,showstringspaces=false,frame=none,backgroundcolor=\color{pale},xleftmargin=9pt,xrightmargin=9pt,framesep=9pt,aboveskip=15pt,belowskip=15pt,commentstyle=\color{muted},keywordstyle=\color{accent}\bfseries}
\makeatletter

\makeatother
\newcommand{\partchapter}[2]{\noindent\hyperref[w09:#1]{{\color{muted}\ref*{w09:#1}}\hspace{1em}#2}\hfill{\color{muted}\pageref{w09:#1}}\par\vspace{4pt}}
\newcommand{\partoverview}{\begin{minipage}{\linewidth}\small\color{black}
\ifcase\value{part}\or
\partchapter{ch:gaussian}{Gaussian quadratic forms}
\or
\partchapter{ch:streaming}{Exact streamed representations}
\partchapter{ch:phases}{Polyphase propagation and scheduling}
\partchapter{ch:range}{Range cores and low-rank interfaces}
\partchapter{ch:spectrum}{Spectral uncertainty and exact completion}
\or
\partchapter{ch:packets}{Exponential tilting and spectral packets}
\partchapter{ch:inversion}{COS inversion and the analytic error budget}
\partchapter{ch:adaptive}{Adaptive evaluation and numerical interfaces}
\or
\partchapter{ch:intervals}{Directed probability enclosures}
\partchapter{ch:accuracy}{Accuracy-driven certification}
\partchapter{ch:evidence}{Numerical evidence and applications}
\partchapter{ch:synthesis}{Composition, scope, and contribution}
\fi\end{minipage}}
\newcommand{\monopart}[3]{\clearpage\refstepcounter{part}\label{w09:#1}\addcontentsline{toc}{part}{\thepart\space #2}\markboth{#2}{}\thispagestyle{plain}\vspace*{.5in}{\color{accent}\booklabel{Part \thepart}\par}\vspace{27pt}{\displayface\fontsize{43}{47}\selectfont\color{black}\raggedright#2\par}\vspace{23pt}{\color{gold}\rule{40pt}{.8pt}}\par\vspace{19pt}\begin{minipage}{.91\linewidth}\fontsize{12.4}{17}\selectfont #3\end{minipage}\vfill{\color{rulecolor}\rule{\linewidth}{.4pt}}\par\vspace{15pt}\partoverview\vspace*{.3in}\clearpage}
\newcommand{\monocover}{\begin{titlepage}\thispagestyle{empty}
\begin{tikzpicture}[remember picture,overlay]
\fill[coverink] (current page.south west) rectangle (current page.north east);
\node[anchor=north west,text=rulecolor,inner sep=0pt] at ([xshift=.94in,yshift=-.93in]current page.north west) {\booklabel{Realization Calculus / Mathematical Monographs}};
\draw[gold,line width=.8pt] ([xshift=.94in,yshift=-1.46in]current page.north west)--++(.55in,0);
\node[anchor=north west,align=left,text=white,inner sep=0pt] at ([xshift=.88in,yshift=-1.80in]current page.north west) {\displayface\fontsize{67}{70}\selectfont\begin{tabular}{@{}l@{}}The K-COS\\Method\end{tabular}};
\node[anchor=north west,align=left,text=white,inner sep=0pt,text width=6.0in] at ([xshift=.94in,yshift=-4.20in]current page.north west) {\displayface\fontsize{23}{29}\selectfont Structured Gaussian Quadratic Forms,\\Spectral Compression, and\\Certified Extreme-Tail Evaluation};
\draw[rulecolor!35!coverink,line width=.4pt] ([xshift=.94in,yshift=1.57in]current page.south west)--([xshift=-.94in,yshift=1.57in]current page.south east);
\node[anchor=south west,text=white,inner sep=0pt] at ([xshift=.94in,yshift=.99in]current page.south west) {\displayface\fontsize{17}{21}\selectfont Komorebi P.};
\end{tikzpicture}\null\end{titlepage}\setcounter{page}{2}}
\newcommand{\monotitle}{\clearpage\thispagestyle{empty}\vspace*{.2in}{\color{accent}\booklabel{Realization Calculus}\par}\vspace{.62in}{\displayface\fontsize{52}{55}\selectfont\color{black}The K-COS\\Method\par}\vspace{.38in}{\displayface\fontsize{23}{28}\selectfont\color{black}Structured Gaussian Quadratic Forms,\\Spectral Compression, and\\Certified Extreme-Tail Evaluation\par}\vspace{.32in}{\color{gold}\rule{38pt}{.8pt}}\vfill{\displayface\fontsize{18}{22}\selectfont Komorebi P.\par}\vspace{.22in}{\small\color{muted}A mathematical monograph in four parts.\par}\vspace*{.35in}\clearpage\setcounter{page}{1}}
\renewcommand{\bibname}{References}

\newcommand{\chapterlead}[1]{\begingroup\fontsize{11.6}{15.7}\selectfont\color{black}#1\par\endgroup\vspace{3pt}}
\AtBeginEnvironment{theorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{proposition}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{corollary}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{lemma}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proof}{\Needspace{3\baselineskip}}
\renewcommand{\bibname}{References}

\makeatother

\title[The K-COS Method]{The K-COS Method: Structured Gaussian Quadratic Forms, Spectral Compression, and Certified Extreme-Tail Evaluation}
\author{Komorebi P.}
\date{}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}
\providecommand{\openany}{}\renewcommand{\cleardoublepage}{\clearpage}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother
\makeatletter
\@ifundefined{color@ink}{}{\colorlet{ink}{black}}%
\@ifundefined{color@Ink}{}{\colorlet{Ink}{black}}%
\@ifundefined{color@Text}{}{\colorlet{Text}{black}}%
\@ifundefined{color@accent}{}{\colorlet{accent}{black}}%
\@ifundefined{color@Accent}{}{\colorlet{Accent}{black}}%
\@ifundefined{color@Navy}{}{\colorlet{Navy}{black}}%
\@ifundefined{color@Muted}{}{\colorlet{Muted}{black}}%
\@ifundefined{color@muted}{}{\colorlet{muted}{black}}%
\@ifundefined{color@MutedInk}{}{\colorlet{MutedInk}{black}}%
\@ifundefined{color@bodyink}{}{\colorlet{bodyink}{black}}%
\@ifundefined{color@bodyInk}{}{\colorlet{bodyInk}{black}}%
\@ifundefined{color@RCInk}{}{\colorlet{RCInk}{black}}%
\@ifundefined{color@RCPlum}{}{\colorlet{RCPlum}{black}}%
\@ifundefined{color@RCMulberry}{}{\colorlet{RCMulberry}{black}}%
\@ifundefined{color@TextInk}{}{\colorlet{TextInk}{black}}%
\@ifundefined{color@DeepBlue}{}{\colorlet{DeepBlue}{black}}%
\@ifundefined{color@PaperInk}{}{\colorlet{PaperInk}{black}}%
\@ifundefined{color@inkblack}{}{\colorlet{inkblack}{black}}%
\@ifundefined{color@Blue}{}{\colorlet{Blue}{black}}%
\@ifundefined{color@Teal}{}{\colorlet{Teal}{black}}%
\@ifundefined{color@Primary}{}{\colorlet{Primary}{black}}%
\@ifundefined{color@inktext}{}{\colorlet{inktext}{black}}%
\@ifundefined{color@Dark}{}{\colorlet{Dark}{black}}%
\@ifundefined{color@heading}{}{\colorlet{heading}{black}}%
\@ifundefined{color@textink}{}{\colorlet{textink}{black}}%
\@ifundefined{color@Ocean}{}{\colorlet{Ocean}{black}}%
\@ifundefined{color@BookInk}{}{\colorlet{BookInk}{black}}%
\@ifundefined{color@ColorText}{}{\colorlet{ColorText}{black}}%

\renewcommand{\monopart}[3]{\part{#2}\label{w09:#1}\noindent #3\par\medskip\noindent\partoverview\par}
\let\cleardoublepage\clearpage
\renewcommand{\chapterlead}[1]{\par\noindent #1\par\medskip}

\ifdefined\hypersetup\hypersetup{hidelinks,colorlinks=false,linkcolor=black,citecolor=black,urlcolor=black}\fi

\makeatother
\let\cleardoublepage\clearpage\let\cleartooddpage\clearpage
\bookmarksetup{depth=3}

\KMbegin
\counterwithout*{figure}{chapter}\counterwithout*{table}{chapter}

\expandafter\def\csname KMF/09/figure_01_residualization_geometry.pdf\endcsname{1}%
\expandafter\def\csname KMP/09/figure_01_residualization_geometry.pdf\endcsname{1}
\expandafter\def\csname KMF/09/figure_02_exact_block_kernel_assembly.pdf\endcsname{2}%
\expandafter\def\csname KMP/09/figure_02_exact_block_kernel_assembly.pdf\endcsname{2}
\expandafter\def\csname KMF/09/figure_03_memory_law.pdf\endcsname{3}%
\expandafter\def\csname KMP/09/figure_03_memory_law.pdf\endcsname{3}
\expandafter\def\csname KMF/09/figure_04_polyphase_lightcone.pdf\endcsname{4}%
\expandafter\def\csname KMP/09/figure_04_polyphase_lightcone.pdf\endcsname{4}
\expandafter\def\csname KMF/09/figure_05_phase_local_rank.pdf\endcsname{5}%
\expandafter\def\csname KMP/09/figure_05_phase_local_rank.pdf\endcsname{5}

\expandafter\def\csname KMF/09/figure_12_double_buffer_model.pdf\endcsname{6}%
\expandafter\def\csname KMP/09/figure_12_double_buffer_model.pdf\endcsname{6}

\expandafter\def\csname KMF/09/figure_14_dual_budget_tail_bridge.pdf\endcsname{7}%
\expandafter\def\csname KMP/09/figure_14_dual_budget_tail_bridge.pdf\endcsname{7}
\expandafter\def\csname KMF/09/figure_15_range_core_certification.pdf\endcsname{8}%
\expandafter\def\csname KMP/09/figure_15_range_core_certification.pdf\endcsname{8}
\expandafter\def\csname KMF/09/figure_16_trace_moment_vs_weyl.pdf\endcsname{9}%
\expandafter\def\csname KMP/09/figure_16_trace_moment_vs_weyl.pdf\endcsname{9}
\expandafter\def\csname KMF/09/figure_17_residual_rank_completion.pdf\endcsname{10}%
\expandafter\def\csname KMP/09/figure_17_residual_rank_completion.pdf\endcsname{10}
\expandafter\def\csname KMF/09/figure_18_realistic_ld_effective_rank.pdf\endcsname{11}%
\expandafter\def\csname KMP/09/figure_18_realistic_ld_effective_rank.pdf\endcsname{11}

\expandafter\def\csname KMF/09/figures_production/figure_01_residualization_geometry.pdf\endcsname{1}%
\expandafter\def\csname KMP/09/figures_production/figure_01_residualization_geometry.pdf\endcsname{1}
\expandafter\def\csname KMF/09/figures_production/figure_02_exact_block_kernel_assembly.pdf\endcsname{2}%
\expandafter\def\csname KMP/09/figures_production/figure_02_exact_block_kernel_assembly.pdf\endcsname{2}
\expandafter\def\csname KMF/09/figures_production/figure_03_memory_law.pdf\endcsname{3}%
\expandafter\def\csname KMP/09/figures_production/figure_03_memory_law.pdf\endcsname{3}
\expandafter\def\csname KMF/09/figures_production/figure_04_polyphase_lightcone.pdf\endcsname{4}%
\expandafter\def\csname KMP/09/figures_production/figure_04_polyphase_lightcone.pdf\endcsname{4}
\expandafter\def\csname KMF/09/figures_production/figure_05_phase_local_rank.pdf\endcsname{5}%
\expandafter\def\csname KMP/09/figures_production/figure_05_phase_local_rank.pdf\endcsname{5}

\expandafter\def\csname KMF/09/figures_production/figure_12_double_buffer_model.pdf\endcsname{6}%
\expandafter\def\csname KMP/09/figures_production/figure_12_double_buffer_model.pdf\endcsname{6}

\expandafter\def\csname KMF/09/figures_production/figure_14_dual_budget_tail_bridge.pdf\endcsname{7}%
\expandafter\def\csname KMP/09/figures_production/figure_14_dual_budget_tail_bridge.pdf\endcsname{7}
\expandafter\def\csname KMF/09/figures_production/figure_15_range_core_certification.pdf\endcsname{8}%
\expandafter\def\csname KMP/09/figures_production/figure_15_range_core_certification.pdf\endcsname{8}
\expandafter\def\csname KMF/09/figures_production/figure_16_trace_moment_vs_weyl.pdf\endcsname{9}%
\expandafter\def\csname KMP/09/figures_production/figure_16_trace_moment_vs_weyl.pdf\endcsname{9}
\expandafter\def\csname KMF/09/figures_production/figure_17_residual_rank_completion.pdf\endcsname{10}%
\expandafter\def\csname KMP/09/figures_production/figure_17_residual_rank_completion.pdf\endcsname{10}
\expandafter\def\csname KMF/09/figures_production/figure_18_realistic_ld_effective_rank.pdf\endcsname{11}%
\expandafter\def\csname KMP/09/figures_production/figure_18_realistic_ld_effective_rank.pdf\endcsname{11}

\expandafter\def\csname KMF/09/figures_production/worked_enclosure_refinement.pdf\endcsname{12}%
\expandafter\def\csname KMP/09/figures_production/worked_enclosure_refinement.pdf\endcsname{12}
\expandafter\def\csname KMF/09/figures_production/worked_packet_error.pdf\endcsname{13}%
\expandafter\def\csname KMP/09/figures_production/worked_packet_error.pdf\endcsname{13}
\expandafter\def\csname KMF/09/figures_production/worked_tilt.pdf\endcsname{14}%
\expandafter\def\csname KMP/09/figures_production/worked_tilt.pdf\endcsname{14}

\expandafter\def\csname KMF/09/worked_enclosure_refinement.pdf\endcsname{12}%
\expandafter\def\csname KMP/09/worked_enclosure_refinement.pdf\endcsname{12}
\expandafter\def\csname KMF/09/worked_packet_error.pdf\endcsname{13}%
\expandafter\def\csname KMP/09/worked_packet_error.pdf\endcsname{13}
\expandafter\def\csname KMF/09/worked_tilt.pdf\endcsname{14}%
\expandafter\def\csname KMP/09/worked_tilt.pdf\endcsname{14}
\let\KMOriginalGraphics\includegraphics
\DeclareDocumentCommand{\KMchaptergraphic}{O{}m}{%
  \ifcsname KMF/09/#2\endcsname
    \typeout{KMF:09:\csname KMF/09/#2\endcsname}%
    \csname KMpacked/fig09-\csname KMF/09/#2\endcsname\endcsname{#1}%
  \else
    \PackageError{Volume}{Unknown graphic #2 in work 09}{Check the figure map.}%
  \fi
}

\KMflowchapter\KMflowpart\KMflexfloats

\hypersetup{pageanchor=true}
\setcounter{part}{\csname KMbackstate09part\endcsname}
\setcounter{chapter}{\csname KMbackstate09chapter\endcsname}
\setcounter{section}{\csname KMbackstate09section\endcsname}
\setcounter{subsection}{\csname KMbackstate09subsection\endcsname}
\setcounter{subsubsection}{\csname KMbackstate09subsubsection\endcsname}
\setcounter{equation}{\csname KMbackstate09equation\endcsname}
\setcounter{figure}{\csname KMbackstate09figure\endcsname}
\setcounter{table}{\csname KMbackstate09table\endcsname}
\setcounter{footnote}{\csname KMbackstate09footnote\endcsname}
\setcounter{tocdepth}{\csname KMbackstate09tocdepth\endcsname}
\setcounter{secnumdepth}{\csname KMbackstate09secnumdepth\endcsname}
\setcounter{theorem}{\csname KMbackstate09theorem\endcsname}
\setcounter{example}{\csname KMbackstate09example\endcsname}
\KMstartapp{\pdfbookmark[1]{Appendices to Chapter 9}{kmappgroup09}We trace the exact algebra through the formal model, then examine the numerical inputs needed to evaluate a probability.}
\appendix
\begingroup\def\KMnumber{A09}
\KMindex{Appendix contents}{k}
\endgroup

%

%
\chapter{Finite algebra and conditional bounds}\label{app:09:A}\label{w09:app:lean}
We give the finite Gram identities, disjoint block refinements, reindexing rules, streamed actions and order estimates used in the arithmetic of enclosures. To apply these implications we must first enclose the data. Gaussian reduction, Fourier inversion, analytic remainder estimates, spectral certification and transcendental interval arithmetic require separate justification.

\label{w09:app:lean-contract}
\section{Exact data and the finite model}

The factor has a finite sample index type $I$ and an arbitrary variant index
 type $V$. A variant block is a finite set $s\subseteq V$. The factor entries
are exact real numbers, $A:I\times V\to\R$. We use decidable equality on the variant indices when taking finite unions, forming singleton blocks and reindexing.

The residualized weighted factor in the main text is
\[
 A=M_X G W^{1/2}.
\]
For this companion, $A$ is supplied. Proving that a particular floating-point
residualization procedure computes that mathematical factor would require
additional implementation and numerical-error reasoning. These modules do
not assume a covariance model or a distribution for the vector $v$.

There are five central finite-algebra definitions:
\begin{align*}
 \operatorname{gramEntry}(s,A,i,j)&=\sum_{k\in s}A_{ik}A_{jk},\\[6pt]
 \operatorname{matrixAction}(K,v,i)&=\sum_{j\in I}K_{ij}v_j,\\[6pt]
 \operatorname{streamedAction}(s,A,v,i)&=\sum_{k\in s}A_{ik}\sum_{j\in I}A_{jk}v_j,\\[6pt]
 \operatorname{quadraticForm}(K,v)&=\sum_{i\in I}v_i\operatorname{matrixAction}(K,v,i),\\[6pt]
 \operatorname{factorEnergy}(s,A,v)&=\sum_{k\in s}\left(\sum_{i\in I}A_{ik}v_i\right)^2.
\end{align*}
The source uses ordinary finite sums in $\R$. The factor convention is the
sample Gram $AA^\top$, matching \decl{stream_sample_gram}. It is not the dual
Gram $A^\top A$. The case-study statistic $Q=\tfrac12 v^\top Kv$ requires the
additional scalar factor $\tfrac12$ when applying these identities.

\section{Exact block refinement}

The principal refinement theorem is \decl{gramEntry_union}. Its hypotheses
are finite sets $s,t\subseteq V$ and $\operatorname{Disjoint}(s,t)$. It proves,
for all sample coordinates $i,j$,
\[
 \operatorname{gramEntry}(s\cup t,A,i,j)
 =\operatorname{gramEntry}(s,A,i,j)+\operatorname{gramEntry}(t,A,i,j).
\]
Disjointness prevents repeated columns from being counted twice. It is a
mathematical condition, not a performance assumption. The theorem applies to
empty blocks and zero factors. It does not require positive weights, since
$A$ is already supplied as a real factor.

The proof unfolds \decl{gramEntry} and invokes the finite-sum union identity.
No numerical approximation is involved. Repeated application establishes
invariance along any explicitly checked sequence of binary disjoint splits.
The source does not encode a whole scheduler or its memory allocation policy.
A scheduler correctness proof would additionally track complete coverage,
disjointness, and termination at every split.

The same refinement has formal consequences for the operator action and the
quadratic statistic:
\begin{align*}
 (K_{s\cup t}v)_i&=(K_s v)_i+(K_t v)_i,\\
 v^\top K_{s\cup t}v&=v^\top K_s v+v^\top K_t v.
\end{align*}
These are \decl{matrixAction_gram_union} and
\decl{quadraticForm_gram_union}. The independent
\decl{streamedAction_union} proves the corresponding streamed accumulation
identity directly.

The reindexing theorem \decl{gramEntry_reindex} handles a bijection
$e:V\simeq V$. It moves the block to $e(s)$ and transforms the factor to
$A'_{ik}=A_{i,e^{-1}(k)}$. The resulting Gram entry is unchanged. Permuting
only the coordinates without moving their factor columns falls outside this
statement.

\section{Streamed actions and the sum-of-squares identity}

\decl{matrixAction_gram_eq_streamed} proves
\[
 \sum_{j\in I}\left(\sum_{k\in s}A_{ik}A_{jk}\right)v_j
 =\sum_{k\in s}A_{ik}\left(\sum_{j\in I}A_{jk}v_j\right).
\]
This is the exact algebra behind multiplication by a sample Gram matrix
without constructing that matrix. We use the finite-sum interchange and
associativity of real multiplication. It does not assert that a given
sequence of device operations has exact real semantics.

The next theorem, \decl{quadraticForm_gram_eq_energy}, proves
\[
 v^\top K_s v=\sum_{k\in s}\left(\sum_{i\in I}A_{ik}v_i\right)^2.
\]
We expand the action, interchange the finite sums, factor each coordinate sum and use idempotence of the projection. The resulting

\decl{quadraticForm_gram_nonneg} states $0\le v^\top K_s v$ for every real
vector $v$. This is positive semidefiniteness of the supplied Gram form.

These identities are useful together. Refinement preserves the represented
operator, streaming preserves its action, and the energy identity verifies
its positivity. They do not require the eigenvalues or the spectral theorem.
The full engine subsequently uses numerical rank compression and spectral
information, whose correctness contracts are separate.

\section{A complete exact algebra example}

Consider one sample coordinate and two variant columns with
\[
 A=(3\quad4),\qquad v=2.
\]
The two singleton Gram contributions are $9$ and $16$. Their disjoint union
has Gram entry $25$. Matrix multiplication gives $Kv=50$ and
$v^\top Kv=100$. The streamed action instead computes
\[
 3(3\cdot2)+4(4\cdot2)=18+32=50.
\]
The energy expression gives
\[
 (3\cdot2)^2+(4\cdot2)^2=36+64=100.
\]
Thus the engine statistic with the stated half normalization is $Q=50$.
All paths are exact real identities. This example explains the type and
normalization choices. The universal theorems establish them for arbitrary
finite sample coordinates and variant blocks.

If the two blocks overlap in one column, their sum repeats that column's
outer product. For $s=t=\{1\}$ and $A_{i1}=3$, the union has contribution $9$
while the sum of the two blocks is $18$. This is why
\decl{gramEntry_union} requires disjointness.

\section{Supplied coefficient intervals}

The separate definition
\[
 \operatorname{weightedSquares}(s,c,z)=\sum_{k\in s}c_k z_k^2
\]
models a supplied diagonal quadratic form. Its coefficients need not be
eigenvalues obtained by a proved diagonalization. It has three theorems:
\begin{itemize}
 \item \decl{weightedSquares_mono}: if $l_k\le u_k$ for every $k\in s$, then
 $\sum l_kz_k^2\le\sum u_kz_k^2$.
 \item \decl{weightedSquares_nonneg}: if $c_k\ge0$ for every $k\in s$, then
 $\sum c_kz_k^2\ge0$.
 \item \decl{weightedSquares_tail_imp}: coefficientwise order gives the
 pointwise implication $q\le\sum l_kz_k^2\Rightarrow q\le\sum u_kz_k^2$.
\end{itemize}
The first and third allow signed coefficients because squares remain
nonnegative. The second has an explicit nonnegativity hypothesis.

The pointwise implication is a prerequisite for probabilistic tail
sandwiching. It does not itself state a probability inequality or build a
coupling. To turn it into such a statement, one must supply measurable random
coordinates on a common probability space and use monotonicity of measure.
To apply it to matrix spectra, one must also establish that each true
coefficient lies inside the supplied interval.

\section{Enclosures and error ledgers}

The interval module uses two elementary predicates:
\begin{align*}
 \operatorname{Enclosed}(x,L,U)&\;:\Longleftrightarrow\;L\le x\le U,\\
 \operatorname{ErrorBound}(x,\widehat x,r)&\;:\Longleftrightarrow\;
 |x-\widehat x|\le r.
\end{align*}
The equivalence \decl{errorBound_iff_enclosed} proves
\[
 |x-\widehat x|\le r
 \quad\Longleftrightarrow\quad
 \widehat x-r\le x\le\widehat x+r.
\]
There is no extra nonnegativity hypothesis: if this predicate holds, then the
radius is necessarily nonnegative. The definition accepts arbitrary real
inputs, and the theorem states the exact logical equivalence.

For the K-COS error ledger, distinguish the ideal analytic quantity $x$, an
exact finite transform $m$, and the computed estimate $\widehat x$. If
\[
 |x-m|\le a,\qquad |m-\widehat x|\le b,
\]
then \decl{errorBound_compose} proves
\[
 |x-\widehat x|\le a+b.
\]
The proof is the triangle inequality. The hypotheses must be proved
independently. In particular, $a$ can contain a support/alias bound and an
omitted-mode bound. This theorem only composes those supplied facts.

\decl{errorBound_accept} adds the hypothesis $a+b\le\varepsilon$ and concludes
$|x-\widehat x|\le\varepsilon$. This is the arithmetic core of acceptance by a
proved budget. A sequence of numerically stable estimates, without valid
bounds, does not satisfy its hypotheses.

\section{Safe transformations of an enclosure}

The remaining interval statements are reusable exact-real rules.
\decl{enclosed_add} adds two enclosed quantities.
\decl{enclosed_scale} scales the interval by a nonnegative real factor.
\decl{enclosed_widen} permits an explicitly wider interval.
\decl{enclosed_intersect} combines two independently valid enclosures of the
same quantity using $\max$ on the lower endpoints and $\min$ on the upper
endpoints.

\decl{enclosed_positive} requires a strictly positive lower endpoint. It then
proves that the enclosed quantity is positive. This is relevant before
applying a logarithm to a corrected tilted finite sum. A lower endpoint equal
to zero does not establish positivity.

Finally, \decl{enclosed_monotone} transports an interval through a supplied
monotone function. Its hypothesis is global monotonicity on $\R$. The source
does not directly instantiate this rule with the real logarithm, which needs
a positive-domain formulation. A log-tail certificate therefore still needs
both positivity and a separate domain-correct monotonicity argument. The
interval-library implementation also requires its own correctness contract.

\section{Consequences for the numerical bounds}

The exact-block, hierarchical-blocking, and streamed-action sections of the
main text map to the Gram theorems under the definitions above. The
error-ledger and acceptance sections map only to the arithmetic consequences
of already valid bounds. The matrix-to-tail bridge maps to pointwise
coefficient order only. The detailed machine-readable concordance includes
source filenames and implementation anchors.

\section{Assumptions on the enclosures}
We use an enclosure only after both endpoints have been justified.

\section{What an end-to-end proof requires}

To derive a certificate for the whole computation we must also justify the following steps.
\begin{enumerate}[nosep,topsep=4pt]
 \item Gaussian whitening and central, signed, and noncentral reductions
 under their exact hypotheses.
 \item Spectral decomposition and a proved connection between the input
 matrix, its factor, and coefficient intervals.
 \item Probability monotonicity under a common measurable coupling.
 \item Exponential tilting and the transform/payoff inversion identity.
 \item Support, alias, and omitted-mode bounds with their rank and
 moment-generating-function domain conditions.
 \item Exact interval semantics for input literals, directed rounding,
 roots, complex transforms, logarithms, and transcendental operations.
 \item A verified implementation-to-bound correspondence, including
 input parsing and output endpoint conversion.
\end{enumerate}
These are separate obligations. The retained checks establish the finite
algebra and enclosure arithmetic listed in the inventory, not the
additional analytic or numerical layers.

%
\chapter{Computation and reproducibility}\label{app:09:B}\label{w09:app:reproduction}

\section{Evaluation by blocks}\label{w09:sec:final-A}
We apply the projector $M_X$ to the input, accumulate the contributions
of the successive blocks, and apply $M_X$ to the sum. For blocks that
have already been residualized, we use the identity in place of
$M_X$. The reference implementation uses binary64 arithmetic.
Certification of the tail requires a separate enclosure argument.

\section{Executable layers}\label{w09:sec:final-B}
The separate K-COS package contains the Python engine, deterministic tests,
and recorded numerical inputs. The programs are
research implementations with precisely stated numerical contracts. They are
not presented as a measured native GPU production runtime.

\section{Names used by the implementation}
The analysis uses $\kappa(s)$, $b$, $J_k$, and $N$. The numerical source retains the names \texttt{K(s)} for the cumulant, \texttt{U} for the support endpoint, \texttt{I\_k} for the payoff integral, and \texttt{K} for the integer mode count. These names do not denote additional mathematical objects. The exact inputs and serialized output intervals determine the calculation.

\section{Replayed numerical controls}\label{w09:app:fresh-validation}
The archived calculation passed all 60 tests in six groups with
unchanged source files. These checks cover the selected examples of
streamed actions, spectral enclosures, probability bounds, and
acceptance criteria. The supplement gives the individual results.

\KMevidence{Certified bound}
The exact-spectrum control $0.02\chi^2_{80}$ near $10^{-5000}$ met a
requested multiplicative tolerance of $10^{-18}$. Its directed ratio upper
bound was less than $9.202\times10^{-20}$, and an independently evaluated
finite Erlang log interval was fully contained in the returned interval.

The dense $64\times64$ exact-binary64 Hadamard-factor control near
$10^{-16}$ met a requested tolerance of $10^{-12}$. All 64 known exact
eigenvalues were enclosed. The final directed probability ratio upper bound
was less than $2.783\times10^{-15}$. These displayed bounds are rounded
upward. The full outward endpoints and literal inputs are in the accompanying
control record.

The directed enclosures depend on the stated implementations of
interval arithmetic and transcendental functions. The shared precision
setting requires sequential calls. We compute widths and multiplicative
ratios before conversion to binary64 to avoid subtracting rounded
endpoints. For acceptance we use the outward decimal endpoint strings.
The floating-point summaries serve only for display. The sixty tests
exercise the selected inputs and cannot validate the arithmetic library
on its entire domain.

\section{Why parsing and output are part of the proof obligation}
An interval can be valid internally and become invalid when printed. A narrow
logarithmic width can also disappear if it is first evaluated in an
insufficient point-precision context. The implementation therefore preserves
literal interval endpoints, compares an upper bound on the multiplicative
ratio with a lower bound on the requested tolerance, and serializes the lower
and upper endpoints outward. Unsupported domain inputs are rejected rather
than admitted to a formula outside its hypotheses.

\section{Figure and data provenance}\label{w09:app:provenance}
All fifty graphics are supplied as vector PDF and editable SVG files. The
plots use recorded measurements, explicit storage models, or declared finite
illustrations. Their plotting sources and input hashes are included, and
the figure labels distinguish these evidence types. The fixed-resolution
interval-width figure is regenerated from full outward endpoint strings,
with its exact inputs, computed widths, and plotting code retained in the
proofreading record. For the \emph{Visual Supplement} we use separate Python programs to generate the specified finite models.
These are distinct sources of evidence. A diagram of an exact identity is
not a new runtime benchmark, and a replacement layout is not a new numerical
experiment.

Two retained empirical illustrations need a particular qualification. The raw
singular-value vectors for the phase-rank and QR illustrations were not retained. Their
displays use the recorded rank audit and QR discrepancy audit rather than inventing
missing samples. The packet illustration in Section~\ref{w09:ch:packets} instead uses a
fully declared four-coefficient example with reproducible complex-grid evaluations.
The captions identify the available rank and discrepancy evidence.

\section{The running example}
We check the four-dimensional factor, the block actions, the Gaussian
law, and the saddlepoint identity symbolically. We evaluate the packet
comparison at high precision. For the positive tail we compare
a directed enclosure with an independent interval for the closed-form
survival probability. Refining the number of modes resolves the
initial failure to certify the requested accuracy. The supplement gives the commands for
reproducing the calculation. The numerical tests concern these finite
inputs. For the corresponding finite identities, see Appendix~\ref{w09:app:lean}.


%
\chapter{Glossary and notation}\label{app:09:C}\label{w09:app:glossary}
\begingroup
\small
\renewcommand{\arraystretch}{1.08}

\begin{longtable}{@{}P{.25\linewidth}P{.70\linewidth}@{}}
\toprule
Term & Meaning\\
\midrule
\endhead
Analytic ledger & A bound on packet, support, and mode approximation errors in the real or complex arithmetic model. It does not, by itself, enclose numerical rounding.\\
Binary64 & The IEEE double-precision binary format. A finite stored value represents an exact dyadic rational, although earlier preprocessing may have rounded the intended input.\\
CDF & Cumulative distribution function, $F(q)=\Pr(Q\le q)$.\\
CGF & Cumulant generating function. In the complex transform domain, the analytic logarithm normalized at zero is used.\\
Central form & A quadratic form of a Gaussian vector with zero mean.\\
Certificate & A justified bound with a stated object and scope. Structural, analytic, numerical, and formal certificates are not interchangeable.\\
Centered packet & A nonempty spectral group represented by its center, centered moments, and a remainder bound valid on a specified complex grid.\\
COS & Fourier-cosine evaluation of a functional using characteristic-function coefficients.\\
Directed enclosure & An outer interval whose finite arithmetic is rounded outward and which is enlarged by proved analytic remainders.\\
Effective rank & The participation ratio $(\sum_j\lambda_j)^2/\sum_j\lambda_j^2$ for a nonzero positive spectrum. It need not be an integer.\\
Exact completion & Recovery of unresolved factor directions when a residual-rank argument permits the remaining range to be represented explicitly.\\
Exact input & The mathematical value encoded by the supplied literal or stored binary entry, not an unspecified quantity before rounding.\\
Fail-closed & A numerical policy that does not label a result certified unless the stated acceptance inequality is proved.\\
Folding & Reflection of a positive-support measure into a cosine period. It explains the alias contribution from mass outside the selected window.\\
Gram representation & The operator $AA^\top$ or its dual $A^\top A$. Their positive eigenvalues agree with multiplicity.\\
Krylov query & A vector or block-vector expression generated by repeated operator actions, often summarized as a polynomial in the operator.\\
LD & Linkage disequilibrium, the dependence among alleles at distinct loci represented by the synthetic genotype models.\\
Light cone & The phases reachable from a specified initial support in a bounded number of exact structural steps.\\
MAF & Minor-allele frequency, used to define a variant's weight in the synthetic kernel examples.\\
MiB & Mebibyte, equal to $2^{20}$ bytes. Memory tables report modeled payload, not total device allocation.\\
Noncentrality & The squared mean displacement in a standardized Gaussian direction. The symbol $\delta_i$ in a noncentral chi-square component differs from a centered packet deviation.\\
Phase & A structural subspace specified by an orthogonal projector. It need not coincide with a physical storage block.\\
Post-verification & Certification of a candidate numerical output using independently enclosed residuals rather than trust in the algorithm that proposed it.\\
Range core & A small factor or operator representation on a captured subspace. Exact spectral equivalence requires that the relevant range be captured.\\
Residual & The component not represented by a chosen subspace or approximation. Its trace, square-trace, norm, and rank carry different information.\\
Saddlepoint tilt & An admissible exponential tilt satisfying $\kappa'(\theta_*)=q$. It improves centering, but exact solution of that equation is not required for the directed enclosure theorem.\\
SKAT & Sequence kernel association test, used here as an application of Gaussian quadratic-form evaluation.\\
Spectral passport & The query-dependent collection of spikes, packet centers, moments, radii, and COS parameters needed for repeated evaluation.\\
Storage refinement & Splitting a factor block into disjoint smaller blocks while retaining all columns and hence the same Gram operator.\\
Survival probability & The upper-tail probability $\Pr(Q\ge q)$. For the nondegenerate continuous laws considered here, strict and non-strict thresholds agree.\\
\bottomrule
\end{longtable}

\par
\section{Principal symbols}
\begin{longtable}{@{}P{.25\linewidth}P{.70\linewidth}@{}}
\toprule
Symbol & Convention\\
\midrule
\endhead
$Q$ & A quadratic random variable. In the candidate-eigensystem theorem, the local symbol $Q$ instead denotes a candidate basis matrix.\\
$A$, $A_b$ & A real factor and its resident column blocks.\\
$H$, $K$ & Symmetric operators, with sample Gram $K=AA^\top$ and feature Gram $H=A^\top A$ in the streaming construction.\\
$\Sigma$, $M$, $\mu$ & Covariance, quadratic weight, and Gaussian mean.\\
$\lambda_j$ & Spectral coefficients. Positivity is imposed whenever a positive-support theorem requires it.\\
$q$ & The tail threshold.\\
$\kappa$ & Cumulant generating function. The implementation name \texttt{K(s)} is mapped in Appendix~\ref{w09:app:reproduction}.\\
$\theta$, $\eta$ & Admissible exponential tilts, with $\eta>\theta$ when used in a Chernoff support bound.\\
$b$ & Upper endpoint of the positive COS support window. The implementation calls this \texttt{U}.\\
$N$ & Retained COS mode count. The implementation argument is \texttt{K}.\\
$P_h$ & Orthogonal structural phase projectors.\\
$M_{P,m}$ & The $m$th centered power sum of a spectral packet $P$.\\
$\rho_P(s)$ & The packet's complex-grid convergence radius parameter.\\
$\varepsilon_{\rm pkt}$, $\varepsilon_{\rm sup}$, $\varepsilon_{\rm COS}$ & Packet, support/folding, and omitted-mode contributions to the analytic budget.\\
$[p_-,p_+]$ & A probability enclosure. Acceptance at relative tolerance $\varepsilon$ requires $p_->0$ and $p_+/p_- -1\le\varepsilon$.\\
$[d_-,d_+]$ & A base-ten logarithmic probability enclosure.\\
\bottomrule
\end{longtable}

\endgroup

%
\par\FloatBarrier
\par\medskip
\noindent\textit{Sources.} In Section~\ref{w09:sec:prior-work} we explain which
parts of the inversion, cosine expansion, and statistical calculations follow
from earlier work. The archive for this chapter records the computations for
quadratic forms, adaptive queries, and streaming polyphase analysis.


\KMfinish

\KMstart{A13}\def\KMnumber{13}
\def\KMchap{13}\def\KMguide{kmpart5}\def\KMpart{V}\def\KMrunning{Special functions}\def\KMbridge{In \hyperlink{work12}{Chapter~12} the zeros of a scalar determinant recorded eigenvalues with their multiplicities. We now ask how the growth of an entire function records a contraction in its equation and how a generating function encodes arithmetic data.}
\def\chaptername{Chapter 13\space\textperiodcentered\space\S}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother

%
\definecolor{RCPlum}{gray}{0}
\definecolor{RCMulberry}{gray}{0}
\colorlet{RCGold}{KMumber}
\definecolor{RCInk}{gray}{0}
\definecolor{RCMuted}{gray}{0.2039}
\definecolor{RCPale}{gray}{0.5451}
\colorlet{ink}{RCInk}
\colorlet{accent}{RCMulberry}
\colorlet{navy}{RCPlum}
\colorlet{muted}{RCMuted}
\colorlet{warm}{RCGold}
\color{RCInk}

\setlength{\emergencystretch}{2.5em}
\setlength{\abovedisplayskip}{10pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{10pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{6pt plus 2pt}
\setlength{\belowdisplayshortskip}{8pt plus 2pt minus 2pt}
\setlength{\jot}{4pt}
\raggedbottom
\clubpenalty=10000
\widowpenalty=10000
\displaywidowpenalty=10000
\interfootnotelinepenalty=10000
\setcounter{tocdepth}{0}
\setcounter{secnumdepth}{2}
\newif\ifRCAppendix
\newcommand{\SmallLabel}[1]{{\sffamily\addfontfeatures{LetterSpace=13}\fontsize{8}{11}\selectfont\color{RCMulberry}\MakeUppercase{#1}}}
\newcommand{\GoldRule}{\par\vspace{10pt}{\color{RCGold}\rule{.56in}{.65pt}}\par\vspace{13pt}}
\def\CurrentChapter{SPECIAL FUNCTIONS}

\renewcommand{\headrulewidth}{0pt}
\renewcommand{\footrulewidth}{0pt}
\renewcommand{\chaptermark}[1]{\gdef\CurrentChapter{#1}}

\hypersetup{colorlinks=true,linkcolor=RCPlum,citecolor=RCPlum,urlcolor=RCMulberry,
 pdftitle={Special Functions: Function Families and Their Structure},
 pdfauthor={Komorebi P.},pdfsubject={Realization Calculus / Special Functions},
 bookmarksopen=true,bookmarksopenlevel=0,bookmarksnumbered=true,bookmarksdepth=2,pdfdisplaydoctitle=true}
\captionsetup{hypcap=false}

\setlength{\textfloatsep}{16pt plus 2pt minus 2pt}
\setlength{\intextsep}{15pt plus 2pt minus 2pt}
\setlist[itemize]{leftmargin=1.4em,itemsep=3pt,topsep=5pt}
\setlist[enumerate]{leftmargin=1.7em,itemsep=3pt,topsep=5pt}
\setlist[description]{style=nextline,leftmargin=0pt,labelsep=0pt,font=\normalfont\bfseries\color{RCPlum}}
\renewcommand{\arraystretch}{1.22}
\setlength{\tabcolsep}{5pt}
\makeatletter
\newcommand{\pageheading}[2]{\if@mainmatter\section{#2}\else\section*{#2}\fi}
\makeatother
\newcommand{\claim}[1]{\par\Needspace{4\baselineskip}\vspace{7pt}{\normalfont\bfseries\color{RCPlum}#1}\par\nobreak\vspace{1pt}}
\newcommand{\fig}[2]{\par\addvspace{11pt}\noindent\begin{minipage}{\linewidth}\centering\KMchaptergraphic[width=\linewidth]{figures/#1.pdf}\captionof{figure}{#2}\label{w13:fig:#1}\end{minipage}\par\addvspace{11pt}}
\newcommand{\smallfig}[3][.82]{\par\addvspace{11pt}\noindent\begin{minipage}{\linewidth}\centering\KMchaptergraphic[width=#1\linewidth]{figures/#2.pdf}\captionof{figure}{#3}\label{w13:fig:#2}\end{minipage}\par\addvspace{11pt}}
\newcommand{\vfig}[3][.96]{\par\addvspace{11pt}\noindent\begin{minipage}{\linewidth}\centering\KMchaptergraphic[width=#1\linewidth]{figures_v11/#2.pdf}\captionof{figure}{#3}\label{w13:fig:#2}\end{minipage}\par\addvspace{11pt}}
\newcommand{\FrontChapter}[1]{\cleardoublepage\chapter*{#1}\phantomsection\addcontentsline{toc}{chapter}{#1}\gdef\CurrentChapter{#1}}
\newcommand{\MonographCover}{%
 \hypersetup{pageanchor=false}\thispagestyle{empty}\begingroup
 \begin{tikzpicture}[remember picture,overlay]
 \fill[RCPlum] (current page.south west) rectangle (current page.north east);
 \node[anchor=north west,text=white,font=\sffamily\addfontfeatures{LetterSpace=16}\fontsize{9}{12}\selectfont] at ([xshift=.9in,yshift=-1in]current page.north west) {REALIZATION CALCULUS};
 \draw[RCGold,line width=.8pt] ([xshift=.92in,yshift=-1.52in]current page.north west) -- ++(.56in,0);
 \node[anchor=north west,text=white,align=left,inner sep=0pt,font=\rmfamily\fontsize{59}{66}\selectfont] at ([xshift=.88in,yshift=-1.92in]current page.north west) {Special\\Functions};
 \node[anchor=north west,text=white,align=left,inner sep=0pt,font=\rmfamily\fontsize{23}{29}\selectfont] at ([xshift=.92in,yshift=-4.32in]current page.north west) {Function families\\and their structure};
 \node[anchor=north west,text=RCPale,align=left,inner sep=0pt,font=\rmfamily\fontsize{13}{19}\selectfont] at ([xshift=.92in,yshift=-5.53in]current page.north west) {Coupled growth, arithmetic depth\\and finite resolution};
 \draw[white!25!RCPlum,line width=.45pt] ([xshift=.92in,yshift=1.29in]current page.south west) -- ([xshift=-.88in,yshift=1.29in]current page.south east);
 \node[anchor=south west,text=white,inner sep=0pt,font=\rmfamily\fontsize{14}{18}\selectfont] at ([xshift=.92in,yshift=.82in]current page.south west) {Komorebi P.};
 \end{tikzpicture}\null\endgroup\clearpage\hypersetup{pageanchor=true}
}
\newcommand{\MonographTitleLeaf}{%
 \thispagestyle{plain}\vspace*{13pt}
 \SmallLabel{Realization Calculus}\par
 \vspace{59pt}
 {\raggedright\fontsize{44}{51}\selectfont\color{RCPlum}Special\\Functions\par}
 \vspace{25pt}
 {\raggedright\fontsize{23}{29}\selectfont\color{RCPlum}Function families\\and their structure\par}
 \GoldRule
 {\fontsize{13}{19}\selectfont\color{RCMuted}Coupled growth, arithmetic depth\\and finite resolution\par}
 \vspace{76pt}
 {\fontsize{14}{19}\selectfont Komorebi P.\par}
 \vspace{22pt}
 {\fontsize{10.5}{15}\selectfont\color{RCMuted}A mathematical monograph\par}
 \clearpage
}
\newcommand{\MonographPreface}{%
 \FrontChapter{Preface}
 \section*{Structure beyond a finite window}
 The theory of special functions begins with explicit definitions, but the information those definitions carry need not be visible in a small sample of values. A contraction in a differential equation can determine the growth of an entire function. A prime omitted from an arithmetic sum can change its exact parameter signature. A finite collection of positive moment matrices can conceal a negative mass in the underlying measure.

 We study these distinctions through five families. Scalar nonlinear feedback leads to entire functions with explicit growth laws. Arithmetic depth leads to positive kernels and an exact inverse problem. Prime sieves give a setting in which positivity and finite detection can be separated. Zero orbits provide spectral coordinates. Coupled contraction functions bring local coefficients, global growth and finite observation into one system.

 The first seven sections develop the constructions, their principal arguments and worked examples. Ten appendices supply the longer proofs and computational details. The evidence register and glossary follow the appendices. The bibliography appears at the end of the book. We place the figures beside the results they illustrate.

 Each result is read with its own hypotheses. Classical inputs are identified where they enter. Exact rational certificates, numerical illustrations and analytic proofs remain distinct, and unresolved questions retain their stated scope. A change of representation does not, by itself, establish historical priority.

 \vspace{7pt}
 The recurring question is precise: what can be recovered from finite information, and what additional resolution is needed to distinguish the underlying structure?
 \clearpage
}
\newcommand{\MonographPart}[3]{%
 \clearpage\refstepcounter{part}\phantomsection\addcontentsline{toc}{part}{\texorpdfstring{Part #1\quad #2}{Part #1: #2}}\thispagestyle{plain}
 \gdef\CurrentChapter{SPECIAL FUNCTIONS}
 \vspace*{91pt}\SmallLabel{Part #1}\par\vspace{22pt}
 {\raggedright\hyphenpenalty=10000\fontsize{33}{40}\selectfont\color{RCPlum}#2\par}
 \vspace{13pt}\GoldRule
 \begin{minipage}{.85\linewidth}\fontsize{12.2}{18}\selectfont\color{RCMuted}#3\end{minipage}
 \vfill\SmallLabel{Special Functions}\par\clearpage
}
\makeatletter

\makeatother
\newcolumntype{P}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcommand{\dd}{\,d}
\newcommand{\A}{A_{a,\beta,Q}}
\newcommand{\Z}{Z_Q}
\providecommand{\tightlist}{\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}}

\title[Special Functions]{Special Functions}
\author{Komorebi P.}
\date{}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}
\providecommand{\openany}{}\renewcommand{\cleardoublepage}{\clearpage}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\makeatletter\newif\if@mainmatter\pretocmd{\mainmatter}{\@mainmattertrue}{}{}\makeatother

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother
\makeatletter
\@ifundefined{color@ink}{}{\colorlet{ink}{black}}%
\@ifundefined{color@Ink}{}{\colorlet{Ink}{black}}%
\@ifundefined{color@Text}{}{\colorlet{Text}{black}}%
\@ifundefined{color@accent}{}{\colorlet{accent}{black}}%
\@ifundefined{color@Accent}{}{\colorlet{Accent}{black}}%
\@ifundefined{color@Navy}{}{\colorlet{Navy}{black}}%
\@ifundefined{color@Muted}{}{\colorlet{Muted}{black}}%
\@ifundefined{color@muted}{}{\colorlet{muted}{black}}%
\@ifundefined{color@MutedInk}{}{\colorlet{MutedInk}{black}}%
\@ifundefined{color@bodyink}{}{\colorlet{bodyink}{black}}%
\@ifundefined{color@bodyInk}{}{\colorlet{bodyInk}{black}}%
\@ifundefined{color@RCInk}{}{\colorlet{RCInk}{black}}%
\@ifundefined{color@RCPlum}{}{\colorlet{RCPlum}{black}}%
\@ifundefined{color@RCMulberry}{}{\colorlet{RCMulberry}{black}}%
\@ifundefined{color@TextInk}{}{\colorlet{TextInk}{black}}%
\@ifundefined{color@DeepBlue}{}{\colorlet{DeepBlue}{black}}%
\@ifundefined{color@PaperInk}{}{\colorlet{PaperInk}{black}}%
\@ifundefined{color@inkblack}{}{\colorlet{inkblack}{black}}%
\@ifundefined{color@Blue}{}{\colorlet{Blue}{black}}%
\@ifundefined{color@Teal}{}{\colorlet{Teal}{black}}%
\@ifundefined{color@Primary}{}{\colorlet{Primary}{black}}%
\@ifundefined{color@inktext}{}{\colorlet{inktext}{black}}%
\@ifundefined{color@Dark}{}{\colorlet{Dark}{black}}%
\@ifundefined{color@heading}{}{\colorlet{heading}{black}}%
\@ifundefined{color@textink}{}{\colorlet{textink}{black}}%
\@ifundefined{color@Ocean}{}{\colorlet{Ocean}{black}}%
\@ifundefined{color@BookInk}{}{\colorlet{BookInk}{black}}%
\@ifundefined{color@ColorText}{}{\colorlet{ColorText}{black}}%

\renewcommand{\FrontChapter}[1]{\chapter*{#1}\gdef\CurrentChapter{#1}}
\renewcommand{\MonographPart}[3]{\part{#2}\noindent #3\par}
\let\cleardoublepage\clearpage

\ifdefined\hypersetup\hypersetup{hidelinks,colorlinks=false,linkcolor=black,citecolor=black,urlcolor=black}\fi

\makeatother
\let\cleardoublepage\clearpage\let\cleartooddpage\clearpage
\bookmarksetup{depth=3}

\KMbegin
\counterwithout*{figure}{chapter}\counterwithout*{table}{chapter}
\expandafter\def\csname KMF/13/01_asymmetric_functions.pdf\endcsname{1}%
\expandafter\def\csname KMP/13/01_asymmetric_functions.pdf\endcsname{1}
\expandafter\def\csname KMF/13/02_order_atlas.pdf\endcsname{2}%
\expandafter\def\csname KMP/13/02_order_atlas.pdf\endcsname{2}
\expandafter\def\csname KMF/13/03_complex_depth.pdf\endcsname{3}%
\expandafter\def\csname KMP/13/03_complex_depth.pdf\endcsname{3}
\expandafter\def\csname KMF/13/04_prime_polynomials.pdf\endcsname{4}%
\expandafter\def\csname KMP/13/04_prime_polynomials.pdf\endcsname{4}
\expandafter\def\csname KMF/13/05_sieve_boundary.pdf\endcsname{5}%
\expandafter\def\csname KMP/13/05_sieve_boundary.pdf\endcsname{5}
\expandafter\def\csname KMF/13/06_orbit_zeros.pdf\endcsname{6}%
\expandafter\def\csname KMP/13/06_orbit_zeros.pdf\endcsname{6}
\expandafter\def\csname KMF/13/07_weak_tap.pdf\endcsname{7}%
\expandafter\def\csname KMP/13/07_weak_tap.pdf\endcsname{7}
\expandafter\def\csname KMF/13/08_growth_type.pdf\endcsname{8}%
\expandafter\def\csname KMP/13/08_growth_type.pdf\endcsname{8}
\expandafter\def\csname KMF/13/09_tap_continuity.pdf\endcsname{9}%
\expandafter\def\csname KMP/13/09_tap_continuity.pdf\endcsname{9}
\expandafter\def\csname KMF/13/10_arithmetic_inverse.pdf\endcsname{10}%
\expandafter\def\csname KMP/13/10_arithmetic_inverse.pdf\endcsname{10}
\expandafter\def\csname KMF/13/11_prime_instability.pdf\endcsname{11}%
\expandafter\def\csname KMP/13/11_prime_instability.pdf\endcsname{11}
\expandafter\def\csname KMF/13/12_multi_prime_domain.pdf\endcsname{12}%
\expandafter\def\csname KMP/13/12_multi_prime_domain.pdf\endcsname{12}
\expandafter\def\csname KMF/13/13_signed_detector.pdf\endcsname{13}%
\expandafter\def\csname KMP/13/13_signed_detector.pdf\endcsname{13}
\expandafter\def\csname KMF/13/14_spectral_tail.pdf\endcsname{14}%
\expandafter\def\csname KMP/13/14_spectral_tail.pdf\endcsname{14}
\expandafter\def\csname KMF/13/15_spectral_poles.pdf\endcsname{15}%
\expandafter\def\csname KMP/13/15_spectral_poles.pdf\endcsname{15}
\expandafter\def\csname KMF/13/16_polyphase.pdf\endcsname{16}%
\expandafter\def\csname KMP/13/16_polyphase.pdf\endcsname{16}
\expandafter\def\csname KMF/13/17_tree_addresses.pdf\endcsname{17}%
\expandafter\def\csname KMP/13/17_tree_addresses.pdf\endcsname{17}
\expandafter\def\csname KMF/13/18_parameter_regimes.pdf\endcsname{18}%
\expandafter\def\csname KMP/13/18_parameter_regimes.pdf\endcsname{18}
\expandafter\def\csname KMF/13/coupled_01_matrix.pdf\endcsname{19}%
\expandafter\def\csname KMP/13/coupled_01_matrix.pdf\endcsname{19}
\expandafter\def\csname KMF/13/coupled_02_functions.pdf\endcsname{20}%
\expandafter\def\csname KMP/13/coupled_02_functions.pdf\endcsname{20}
\expandafter\def\csname KMF/13/coupled_03_growth.pdf\endcsname{21}%
\expandafter\def\csname KMP/13/coupled_03_growth.pdf\endcsname{21}
\expandafter\def\csname KMF/13/coupled_04_landscape.pdf\endcsname{22}%
\expandafter\def\csname KMP/13/coupled_04_landscape.pdf\endcsname{22}
\expandafter\def\csname KMF/13/coupled_05_certification.pdf\endcsname{23}%
\expandafter\def\csname KMP/13/coupled_05_certification.pdf\endcsname{23}
\expandafter\def\csname KMF/13/coupled_06_polyphase.pdf\endcsname{24}%
\expandafter\def\csname KMP/13/coupled_06_polyphase.pdf\endcsname{24}
\expandafter\def\csname KMF/13/coupled_07_reduction_geometry.pdf\endcsname{25}%
\expandafter\def\csname KMP/13/coupled_07_reduction_geometry.pdf\endcsname{1}
\expandafter\def\csname KMF/13/coupled_08_inverse.pdf\endcsname{26}%
\expandafter\def\csname KMP/13/coupled_08_inverse.pdf\endcsname{2}
\expandafter\def\csname KMF/13/figures/01_asymmetric_functions.pdf\endcsname{1}%
\expandafter\def\csname KMP/13/figures/01_asymmetric_functions.pdf\endcsname{1}
\expandafter\def\csname KMF/13/figures/02_order_atlas.pdf\endcsname{2}%
\expandafter\def\csname KMP/13/figures/02_order_atlas.pdf\endcsname{2}
\expandafter\def\csname KMF/13/figures/03_complex_depth.pdf\endcsname{3}%
\expandafter\def\csname KMP/13/figures/03_complex_depth.pdf\endcsname{3}
\expandafter\def\csname KMF/13/figures/04_prime_polynomials.pdf\endcsname{4}%
\expandafter\def\csname KMP/13/figures/04_prime_polynomials.pdf\endcsname{4}
\expandafter\def\csname KMF/13/figures/05_sieve_boundary.pdf\endcsname{5}%
\expandafter\def\csname KMP/13/figures/05_sieve_boundary.pdf\endcsname{5}
\expandafter\def\csname KMF/13/figures/06_orbit_zeros.pdf\endcsname{6}%
\expandafter\def\csname KMP/13/figures/06_orbit_zeros.pdf\endcsname{6}
\expandafter\def\csname KMF/13/figures/07_weak_tap.pdf\endcsname{7}%
\expandafter\def\csname KMP/13/figures/07_weak_tap.pdf\endcsname{7}
\expandafter\def\csname KMF/13/figures/08_growth_type.pdf\endcsname{8}%
\expandafter\def\csname KMP/13/figures/08_growth_type.pdf\endcsname{8}
\expandafter\def\csname KMF/13/figures/09_tap_continuity.pdf\endcsname{9}%
\expandafter\def\csname KMP/13/figures/09_tap_continuity.pdf\endcsname{9}
\expandafter\def\csname KMF/13/figures/10_arithmetic_inverse.pdf\endcsname{10}%
\expandafter\def\csname KMP/13/figures/10_arithmetic_inverse.pdf\endcsname{10}
\expandafter\def\csname KMF/13/figures/11_prime_instability.pdf\endcsname{11}%
\expandafter\def\csname KMP/13/figures/11_prime_instability.pdf\endcsname{11}
\expandafter\def\csname KMF/13/figures/12_multi_prime_domain.pdf\endcsname{12}%
\expandafter\def\csname KMP/13/figures/12_multi_prime_domain.pdf\endcsname{12}
\expandafter\def\csname KMF/13/figures/13_signed_detector.pdf\endcsname{13}%
\expandafter\def\csname KMP/13/figures/13_signed_detector.pdf\endcsname{13}
\expandafter\def\csname KMF/13/figures/14_spectral_tail.pdf\endcsname{14}%
\expandafter\def\csname KMP/13/figures/14_spectral_tail.pdf\endcsname{14}
\expandafter\def\csname KMF/13/figures/15_spectral_poles.pdf\endcsname{15}%
\expandafter\def\csname KMP/13/figures/15_spectral_poles.pdf\endcsname{15}
\expandafter\def\csname KMF/13/figures/16_polyphase.pdf\endcsname{16}%
\expandafter\def\csname KMP/13/figures/16_polyphase.pdf\endcsname{16}
\expandafter\def\csname KMF/13/figures/17_tree_addresses.pdf\endcsname{17}%
\expandafter\def\csname KMP/13/figures/17_tree_addresses.pdf\endcsname{17}
\expandafter\def\csname KMF/13/figures/18_parameter_regimes.pdf\endcsname{18}%
\expandafter\def\csname KMP/13/figures/18_parameter_regimes.pdf\endcsname{18}
\expandafter\def\csname KMF/13/figures_v11/coupled_01_matrix.pdf\endcsname{19}%
\expandafter\def\csname KMP/13/figures_v11/coupled_01_matrix.pdf\endcsname{19}
\expandafter\def\csname KMF/13/figures_v11/coupled_02_functions.pdf\endcsname{20}%
\expandafter\def\csname KMP/13/figures_v11/coupled_02_functions.pdf\endcsname{20}
\expandafter\def\csname KMF/13/figures_v11/coupled_03_growth.pdf\endcsname{21}%
\expandafter\def\csname KMP/13/figures_v11/coupled_03_growth.pdf\endcsname{21}
\expandafter\def\csname KMF/13/figures_v11/coupled_04_landscape.pdf\endcsname{22}%
\expandafter\def\csname KMP/13/figures_v11/coupled_04_landscape.pdf\endcsname{22}
\expandafter\def\csname KMF/13/figures_v11/coupled_05_certification.pdf\endcsname{23}%
\expandafter\def\csname KMP/13/figures_v11/coupled_05_certification.pdf\endcsname{23}
\expandafter\def\csname KMF/13/figures_v11/coupled_06_polyphase.pdf\endcsname{24}%
\expandafter\def\csname KMP/13/figures_v11/coupled_06_polyphase.pdf\endcsname{24}
\expandafter\def\csname KMF/13/figures_v11/coupled_07_reduction_geometry.pdf\endcsname{25}%
\expandafter\def\csname KMP/13/figures_v11/coupled_07_reduction_geometry.pdf\endcsname{1}
\expandafter\def\csname KMF/13/figures_v11/coupled_08_inverse.pdf\endcsname{26}%
\expandafter\def\csname KMP/13/figures_v11/coupled_08_inverse.pdf\endcsname{2}
\expandafter\def\csname KMF/13/figures_v11/resolution_01_weak_tap.pdf\endcsname{27}%
\expandafter\def\csname KMP/13/figures_v11/resolution_01_weak_tap.pdf\endcsname{3}
\expandafter\def\csname KMF/13/figures_v11/resolution_02_growth_resolution.pdf\endcsname{28}%
\expandafter\def\csname KMP/13/figures_v11/resolution_02_growth_resolution.pdf\endcsname{4}
\expandafter\def\csname KMF/13/figures_v11/resolution_03_prime_precision.pdf\endcsname{29}%
\expandafter\def\csname KMP/13/figures_v11/resolution_03_prime_precision.pdf\endcsname{5}
\expandafter\def\csname KMF/13/figures_v11/resolution_04_prime_depth.pdf\endcsname{30}%
\expandafter\def\csname KMP/13/figures_v11/resolution_04_prime_depth.pdf\endcsname{6}
\expandafter\def\csname KMF/13/figures_v11/resolution_05_signed_detector.pdf\endcsname{31}%
\expandafter\def\csname KMP/13/figures_v11/resolution_05_signed_detector.pdf\endcsname{7}
\expandafter\def\csname KMF/13/figures_v11/resolution_06_degree_gap.pdf\endcsname{32}%
\expandafter\def\csname KMP/13/figures_v11/resolution_06_degree_gap.pdf\endcsname{8}
\expandafter\def\csname KMF/13/resolution_01_weak_tap.pdf\endcsname{27}%
\expandafter\def\csname KMP/13/resolution_01_weak_tap.pdf\endcsname{3}
\expandafter\def\csname KMF/13/resolution_02_growth_resolution.pdf\endcsname{28}%
\expandafter\def\csname KMP/13/resolution_02_growth_resolution.pdf\endcsname{4}
\expandafter\def\csname KMF/13/resolution_03_prime_precision.pdf\endcsname{29}%
\expandafter\def\csname KMP/13/resolution_03_prime_precision.pdf\endcsname{5}
\expandafter\def\csname KMF/13/resolution_04_prime_depth.pdf\endcsname{30}%
\expandafter\def\csname KMP/13/resolution_04_prime_depth.pdf\endcsname{6}
\expandafter\def\csname KMF/13/resolution_05_signed_detector.pdf\endcsname{31}%
\expandafter\def\csname KMP/13/resolution_05_signed_detector.pdf\endcsname{7}
\expandafter\def\csname KMF/13/resolution_06_degree_gap.pdf\endcsname{32}%
\expandafter\def\csname KMP/13/resolution_06_degree_gap.pdf\endcsname{8}
\let\KMOriginalGraphics\includegraphics
\DeclareDocumentCommand{\KMchaptergraphic}{O{}m}{%
  \ifcsname KMF/13/#2\endcsname
    \typeout{KMF:13:\csname KMF/13/#2\endcsname}%
    \ifnum\csname KMF/13/#2\endcsname>24\relax%
      \csname KMpacked/fig13b-\csname KMP/13/#2\endcsname\endcsname{#1}%
    \else%
      \csname KMpacked/fig13-\csname KMP/13/#2\endcsname\endcsname{#1}%
    \fi%
  \else
    \PackageError{Volume}{Unknown graphic #2 in work 13}{Check the figure map.}%
  \fi
}

\KMflowchapter\KMflowpart\KMflexfloats

\mainmatter

\hypersetup{pageanchor=true}
\setcounter{part}{\csname KMbackstate13part\endcsname}
\setcounter{chapter}{\csname KMbackstate13chapter\endcsname}
\setcounter{section}{\csname KMbackstate13section\endcsname}
\setcounter{subsection}{\csname KMbackstate13subsection\endcsname}
\setcounter{subsubsection}{\csname KMbackstate13subsubsection\endcsname}
\setcounter{equation}{\csname KMbackstate13equation\endcsname}
\setcounter{figure}{\csname KMbackstate13figure\endcsname}
\setcounter{table}{\csname KMbackstate13table\endcsname}
\setcounter{footnote}{\csname KMbackstate13footnote\endcsname}
\setcounter{tocdepth}{\csname KMbackstate13tocdepth\endcsname}
\setcounter{secnumdepth}{\csname KMbackstate13secnumdepth\endcsname}
\KMstartapp{\pdfbookmark[1]{Appendices to Chapter 13}{kmappgroup13}We give the longer proofs in the order of their mathematical dependencies. The last two appendices explain what can be certified at finite resolution.}
\appendix\RCAppendixtrue
\begingroup\def\KMnumber{A13}
\KMindex{Appendix contents}{k}
\endgroup
%
\hypertarget{w13:positive-lower-type-and-quantitative-tap-continuity}{%
\chapter[Growth and tap continuity]{Positive lower type and quantitative tap
continuity}\label{app:13:A}\label{w13:app:growth}\label{w13:positive-lower-type-and-quantitative-tap-continuity}}

This appendix sharpens the entire-growth theorem for nonlinear contraction families. The symmetric definition has the antecedent identified in the reading map.

\hypertarget{w13:the-exact-growth-exponent-has-positive-lower-type}{%
\section{The exact growth exponent has positive lower
type}\label{w13:the-exact-growth-exponent-has-positive-lower-type}}

Let

\[
F'(z)=1+\sum_{j=1}^{J}h_jF(q_jz)F(r_jz),\qquad F(0)=0,
\]

where \(h_j>0\), \(\sum_jh_j=1\), and \(0<q_j,r_j<1\). Zero-weight
channels may instead be allowed if they are removed from the active bank
before defining its growth exponent. Put

\[
\rho=\max_{j:h_j>0}\rho_j,\qquad q_j^{\rho_j}+r_j^{\rho_j}=1.
\]

The inherited coefficient recurrence gives nonnegative coefficients,
entire extension, and \(M(R)=\max_{|z|=R}|F(z)|=F(R)\ge R\) for \(R>0\).

\textbf{Theorem A.1.} There are explicit constants \(0<c_-\le c_+<\infty\)
such that

\[
c_-\le\liminf_{R\to\infty}\frac{\log M(R)}{R^\rho}
\le\limsup_{R\to\infty}\frac{\log M(R)}{R^\rho}\le c_+.
\]

In particular, the bank has positive lower type and finite upper type at
its exact order, including when \(0<\rho<1\). Furthermore

\[
\lim_{R\to\infty}\frac{\log\log M(R)}{\log R}=\rho.
\]

This last radial growth-exponent limit does not assert a type limit or
uniform angular growth.

\hypertarget{w13:explicit-lower-constants-and-proof}{%
\subsection{Explicit lower constants and
proof}\label{w13:explicit-lower-constants-and-proof}}

Select any active maximizing channel and abbreviate it to \((h,q,r)\),
so \(q^\rho+r^\rho=1\). Define

\[
L=\frac1h,\qquad
C=\max\left(\frac{qL}{1-q},\frac{rL}{1-r}\right),\qquad
B=L+\frac2{\min(q,r)},\qquad
c_-=\frac{\log2}{(B+C)^\rho}.
\]

We prove the stronger bound

\[
\boxed{\log M(R)\ge c_-(R+C)^\rho\quad\text{for every }R\ge2.}
\]

Write \(H(R)=\log M(R)\). On the seed interval \([2,B]\),
\(H(R)\ge\log R\ge\log2\ge c_-(R+C)^\rho\). For \(R\ge B\), integrate
the positive feedback over the fixed-width interval \([R-L,R]\):

\[
\begin{aligned}
M(R)&\ge h\int_{R-L}^{R}M(qt)M(rt)\,dt\\
&\ge hL M(q(R-L))M(r(R-L))\\
&=M(q(R-L))M(r(R-L)).
\end{aligned}
\]

The two child radii are at least two because \(R\ge B\). Moreover

\[
q(R-L)+C\ge q(R+C),\qquad
r(R-L)+C\ge r(R+C),
\]

because respectively \((1-q)C\ge qL\) and \((1-r)C\ge rL\). If the
comparison bound is known at both child radii, it follows that

\[
\begin{aligned}
H(R)&\ge H(q(R-L))+H(r(R-L))\\
&\ge c_-\{[q(R-L)+C]^\rho+[r(R-L)+C]^\rho\}\\
&\ge c_-(q^\rho+r^\rho)(R+C)^\rho
=c_-(R+C)^\rho.
\end{aligned}
\]

For a rigorous propagation, put \(Q_* =\max(q,r)<1\) and
\(d=(1-Q_*)B+Q_*L>0\). Every child of every \(R\ge B\) is at most
\(R-d\). Induction on the intervals \([B+kd,B+(k+1)d]\), beginning with
the already controlled seed, proves the comparison for all larger radii.
Continuity deals with common endpoints. All power comparisons use only
monotonicity of \(x^\rho\) for positive \(x\); no convexity assumption
is made, so the argument also covers \(\rho<1\).

\hypertarget{w13:explicit-finite-upper-constants}{%
\subsection{Explicit finite upper
constants}\label{w13:explicit-finite-upper-constants}}

For all channels set

\[
Q=\max_j\max(q_j,r_j),\quad
m=\min_j\min(q_j,r_j),\quad
\Delta=\log(1/m),\quad
B_+=\max_j\log\frac1{q_jr_j}+\log2.
\]

Choose an integer \(N\ge0\) with \(Q^{-N}\ge3/m\), and put

\[
V_N=(2^{N+1}-1)\log2+
       (2^{N+1}-N-2)\log(1/Q),
\]

\[
c_+=e^{-\rho}(V_N+1+\Delta+B_+).
\]

These constants are intentionally conservative, and require no numerical
evaluation of an unknown solution. The tangent majorant gives
\(M(1)<2\). At \(R_k=Q^{-k}\), the integral equation gives

\[
M(R_k)\le R_k[1+M(R_{k-1})^2].
\]

Define \(U_0=2\), \(U_k=Q^{-k}(1+U_{k-1}^2)\). Then \(M(R_k)\le U_k\),
\(U_k\ge1\), and \(\log U_k\le k\log(1/Q)+\log2+2\log U_{k-1}\). Summing
this elementary recurrence gives \(\log U_N\le V_N\). Since \(e<3\), the
logarithmic-radius seed \(1\le t\le1+\Delta\) has
\(e^t\le e/m<3/m\le R_N\), and therefore \(\log M(e^t)\le V_N\).

Let \(a_j=\log(1/q_j)\), \(b_j=\log(1/r_j)\), and
\(G(t)=\log M(e^t)+t+B_+\). For \(t\ge1+\Delta\), all child moduli are
at least one, so the positive integral and weight normalization give

\[
\log M(e^t)\le t+\log2+
\max_j\{\log M(e^{t-a_j})+\log M(e^{t-b_j})\}.
\]

The definition of \(B_+\) implies

\[
G(t)\le\max_j\{G(t-a_j)+G(t-b_j)\}.
\]

On the seed, \(G(t)\le V_N+1+\Delta+B_+\le c_+e^{\rho t}\). Each channel
satisfies \(q_j^\rho+r_j^\rho\le1\). Induction in intervals of length
\(\min_j\min(a_j,b_j)>0\) therefore propagates the seed comparison,
giving the explicit upper bound

\[
\boxed{\log M(R)\le c_+R^\rho-\log R-B_+\quad(R\ge e).}
\]

Dividing the two bounds by \(R^\rho\), then taking logarithms of their
positive logarithmic-growth bounds, proves all assertions of Theorem A.1.
The theorem leaves open whether \(\log M(R)/R^\rho\) has a limit.
Lattice resonances or logarithmic oscillations are possible research
directions, not results here.

\hypertarget{w13:joint-holomorphic-dependence-on-parameters}{%
\section{Joint holomorphic dependence on
parameters}\label{w13:joint-holomorphic-dependence-on-parameters}}

Fix the number \(J\) of channels. Allow complex weights \(h_j\), without
normalization, and complex contractions satisfying \(|q_j|,|r_j|<1\).
The same formal recurrence defines coefficients

\[
c_n(h,q,r)\in\mathbb Q[h_1,\ldots,h_J,q_1,r_1,\ldots,q_J,r_J].
\]

Each is homogeneous of degree \(n\) in the weights. If a parameter set
has \(|q_j|,|r_j|\le Q<1\) and \(\sum_j|h_j|\le W\), with \(W>0\),
coefficient induction gives

\[
|c_n(h,q,r)|\le W^n d_n(Q),
\]

where \(f_Q(z)=\sum d_n(Q)z^{2n+1}\) is the established diagonal
function. Consequently, on every disk \(|z|\le R\),

\[
\sum_{n\ge0}|c_n(h,q,r)|R^{2n+1}
\le W^{-1/2}f_Q(\sqrt W R)<\infty.
\]

Every compact subset of the complex parameter domain has such \(Q,W\).
The series therefore converges normally on compact sets of the joint
domain, and its sum is jointly holomorphic in the weights, contractions,
and \(z\). This proves parameter continuity at zero weights, although
the growth order can jump there. Complex or signed parameters do not
inherit the positive-bank growth theorem merely from holomorphic
dependence.

\hypertarget{w13:a-quantitative-compact-bound-for-changing-tap-weights}{%
\section{A quantitative compact bound for changing tap
weights}\label{w13:a-quantitative-compact-bound-for-changing-tap-weights}}

Keep fixed real contractions \(0<q_j,r_j\le Q<1\), and let \(h,g\) be
nonnegative normalized weight vectors. Zero weights are permitted. Let
\(d=\|h-g\|_1\). Then for every \(R\ge0\),

\[
\boxed{\sup_{|z|\le R}|F_h(z)-F_g(z)|
\le\frac d4\{R f_Q'(R)-f_Q(R)\}.}
\]

\textbf{Proof.} Regard \(c_n\) as a polynomial in the real weight
variables with the contractions fixed. Its coefficients are nonnegative.
Induction in the recurrence gives the coefficientwise polynomial bound

\[
0\preceq c_n(h)\preceq d_n(Q)\Bigl(\sum_jh_j\Bigr)^n.
\]

Here \(\preceq\) compares every monomial coefficient. Differentiation
preserves this comparison, so on the normalized nonnegative simplex

\[
0\le\partial_{h_j}c_n\le n d_n(Q).
\]

Put \(v=h-g\). Its positive and negative parts both have sum \(d/2\),
since \(\sum_jv_j=0\). At every point of the segment between \(g\) and
\(h\), all partial derivatives lie in the interval \([0,n d_n(Q)]\).
Hence

\[
|v\cdot\nabla c_n|\le\frac d2 n d_n(Q),\qquad
|c_n(h)-c_n(g)|\le\frac d2 n d_n(Q).
\]

Multiply by \(R^{2n+1}\) and sum. Entire convergence justifies the sum,
and
\[R f_Q'(R)-f_Q(R)=2\sum_{n\ge0}n d_n(Q)R^{2n+1},\]
proving the
claim. The same argument applies to the closed simplex and needs no
positive minimum weight.

\hypertarget{w13:a-vanishing-tap-and-discontinuous-order}{%
\subsection{A vanishing tap and discontinuous
order}\label{w13:a-vanishing-tap-and-discontinuous-order}}

Take the two diagonal channels \((q,r)=(1/4,1/4)\) and \((3/4,3/4)\),
with weights \(1-\varepsilon\) and \(\varepsilon\), respectively. For
\(0\le\varepsilon\le1\), write the resulting function as
\(F_\varepsilon\). The quantitative bound gives

\[
\sup_{|z|\le R}|F_\varepsilon(z)-f_{1/4}(z)|
\le\frac{\varepsilon}{2}\{R f_{3/4}'(R)-f_{3/4}(R)\}.
\]

Thus convergence to \(f_{1/4}\) is uniform on every fixed disk, at an
explicit linear rate in \(\varepsilon\). Yet

\[
\rho(F_0)=\frac12,\qquad
\rho(F_\varepsilon)=\frac{\log2}{\log(4/3)}
\quad(0<\varepsilon\le1).
\]

For the faster active channel the lower constants become
\(L=1/\varepsilon\), \(C=3/\varepsilon\), \(B=1/\varepsilon+8/3\). Its
certified lower-type constant is

\[
c_-(\varepsilon)=\frac{\log2}{(4/\varepsilon+8/3)^{\log2/\log(4/3)}}>0.
\]

It tends to zero as the faster tap vanishes. These are proved growth and
compact-convergence statements. They do not determine an actual
crossover radius or leading asymptotic constant.

\par
\hypertarget{w13:arithmetic-depth-an-exact-inverse-its-conditioning-and-character-resolution}{%
\chapter[Arithmetic inverse and character resolution]{Arithmetic depth: an exact inverse, its conditioning, and
character
resolution}\label{app:13:B}\label{w13:app:arithmetic}\label{w13:arithmetic-depth-an-exact-inverse-its-conditioning-and-character-resolution}}

The entire squarefree depth function determines its arithmetic
parameters exactly, with one precise equivalence: powers of the primes
in the modulus are invisible. This is a local mathematical theorem. It
does not assert historical priority for Laplace inversion or for this
particular arithmetic application.

\hypertarget{w13:claim-card-and-conventions}{%
\section{Definitions and conventions}\label{w13:claim-card-and-conventions}}

For real \(a>1/2\), real \(\beta>0\), and integer \(Q\ge1\), write

\[
 A_{a,\beta,Q}(s)=\sum_{\substack{n\ge2\\ \mu(n)^2=1\\ (n,Q)=1}}
 n^{-2a}\exp(-\lambda_n s),\qquad
 \lambda_n=-2\log(1-n^{-\beta}).
\]

The logarithm is real. The omitted \(n=1\) atom is not restored in any
inverse formula. Let \(n_1<n_2<\cdots\) be the support integers, and
abbreviate \(\lambda_j=\lambda_{n_j}\), \(w_j=n_j^{-2a}\). Then
\(\lambda_1>\lambda_2>\cdots>0\), \(\lambda_j\to0\), and
\(\sum_jw_j=M=Z_Q(2a)-1<\infty\), where

\[
 Z_Q(v)=\frac{\zeta(v)}{\zeta(2v)}
          \prod_{p\mid Q}(1+p^{-v})^{-1},\qquad v>1.
\]

Here a germ means the complete exact analytic germ, equivalently all
exact derivatives at a point, rather than a finite Taylor polynomial or
noisy measurements. The base route proves that this germ has a unique
entire continuation, with
\(|A(s)|\le M\exp(\lambda_1\max\{-\Re s,0\})\).

\hypertarget{w13:exact-inverse-theorem}{%
\section{Exact inverse theorem}\label{w13:exact-inverse-theorem}}

\textbf{Theorem B.1 (AI-1).} Two admissible parameter triples define the same
analytic germ if and only if

\[
 a=a',\qquad \beta=\beta',\qquad
 \operatorname{rad}(Q)=\operatorname{rad}(Q').
\]

The function itself therefore encodes the weight exponent, the depth
exponent, and the finite excluded prime set. It does not encode
valuations \(v_p(Q)\).

\hypertarget{w13:step-1-recover-the-ordered-spectral-atoms}{%
\subsection{Step 1: recover the ordered spectral
atoms}\label{w13:step-1-recover-the-ordered-spectral-atoms}}

Starting with \(R_1=A\), define successively

\[
 \lambda_j=\lim_{t\to\infty}\frac{\log R_j(-t)}t,
 \qquad
 w_j=\lim_{t\to\infty}e^{-\lambda_jt}R_j(-t),
 \qquad
 R_{j+1}(s)=R_j(s)-w_je^{-\lambda_js}.
\]

Every limit exists and recovers exactly the \(j\)-th support frequency
and weight. Indeed, if \(M_{j+1}=\sum_{k>j}w_k\), then for every
\(t\ge0\),

\[
 R_j(-t)=w_je^{\lambda_jt}(1+r_j(t)),\qquad
 0\le r_j(t)\le\frac{M_{j+1}}{w_j}
                    e^{-(\lambda_j-\lambda_{j+1})t}.
\]

The bound follows by replacing every tail frequency by its largest value
\(\lambda_{j+1}\). Taking logarithms and dividing by \(t\) proves the
first limit. Multiplying by \(e^{-\lambda_jt}\) proves the second.
Removing this exact entire atom leaves the same hypotheses for the next
step. Thus the complete ordered atom list is intrinsic to the entire
function.

No approximation to a large negative-depth value is used in this
uniqueness proof. It is an exact limiting argument.

\hypertarget{w13:step-2-recover-beta-without-knowing-the-integer-support}{%
\subsection{\texorpdfstring{Step 2: recover \(\beta\) without knowing
the integer
support}{Step 2: recover \textbackslash beta without knowing the integer support}}\label{w13:step-2-recover-beta-without-knowing-the-integer-support}}

Put

\[
 \delta_Q=\frac1{\zeta(2)}\prod_{p\mid Q}\frac{p}{p+1}>0.
\]

The base route establishes the elementary counting estimate

\[
 N_Q(x):=\#\{2\le n\le x:\mu(n)^2=1,(n,Q)=1\}
       =\delta_Qx+O_Q(\sqrt{x}).
\]

Since \(N_Q(n_j)=j\), it follows that

\[
 n_j=\frac{j}{\delta_Q}\left(1+O_Q(j^{-1/2})\right),
 \quad
 \lambda_j=2\delta_Q^{\beta}j^{-\beta}
     \left(1+O_{Q,\beta}(j^{-1/2}+j^{-\beta})\right).
\]

For completeness, the first estimate follows initially from
\(j=\delta_Qn_j+O_Q(\sqrt{n_j})\), which gives \(n_j\asymp_Qj\);
substituting this back improves the error to \(O_Q(\sqrt j)\). The
second uses \(-\log(1-u)=u(1+O(u))\) as \(u\downarrow0\).

Consequently the already recovered frequencies determine

\[
 \boxed{\displaystyle
 \beta=-\lim_{j\to\infty}\frac{\log\lambda_j}{\log j}.}
\]

A rank ratio avoids the slowly decaying constant divided by \(\log j\):
for every fixed real \(c>1\),

\[
 -\frac{\log(\lambda_{\lfloor cj\rfloor}/\lambda_j)}{\log c}
 =\beta+O_{Q,\beta,c}(j^{-1/2}+j^{-\beta}).
\]

The floor contributes an additional \(O(j^{-1})\), which is absorbed by
the displayed error. These are fixed-parameter asymptotics. They do not
give a constant uniform in arbitrary moduli.

\hypertarget{w13:step-3-recover-the-support-integers-and-the-weight-exponent}{%
\subsection{Step 3: recover the support integers and the weight
exponent}\label{w13:step-3-recover-the-support-integers-and-the-weight-exponent}}

Once \(\beta\) is known, every spectral atom gives its exact integer
label:

\[
 \boxed{\displaystyle
 n_j=(1-e^{-\lambda_j/2})^{-1/\beta},\qquad
 a=-\frac{\log w_j}{2\log n_j}.}
\]

The recovered real number in the first formula is an integer by the
family definition; rounding is not part of the exact theorem. Since
\(n_j\ge2\), the denominator in the second formula is nonzero. Every
recovered atom yields the same value of \(a\).

\hypertarget{w13:step-4-recover-the-excluded-primes}{%
\subsection{Step 4: recover the excluded
primes}\label{w13:step-4-recover-the-excluded-primes}}

A prime \(p\) lies in the recovered integer support exactly when
\(p\nmid Q\): primes are squarefree, and no other restriction is
imposed. Hence

\[
 \boxed{\displaystyle
 \operatorname{rad}(Q)=\prod_{\substack{p\ \mathrm{prime}\\
                                      p\notin\{n_j:j\ge1\}}}p.}
\]

The product is finite because the parameters are assumed to come from
this family. This formula is an exact reconstruction from infinite data,
not an algorithm that can certify completion of the prime list after
finitely many observations. Conversely, equal \(a,\beta\) and equal
radicals produce exactly the same terms. This proves both directions of
AI-1.

\hypertarget{w13:a-constructive-counting-envelope}{%
\subsection{A constructive counting
envelope}\label{w13:a-constructive-counting-envelope}}

The rank asymptotic can be made effective without an RH input. Write
\(\omega(Q)=\#\{p:p\mid Q\}\). For real \(x\ge4\), inclusion and
exclusion gives

\[
 |N_Q(x)-\delta_Qx|\le C_Q\sqrt x+1,
 \qquad C_Q=2^{\omega(Q)}+2\frac{\varphi(Q)}Q.
\]

To verify the constants, expand \(\mu(n)^2=\sum_{d^2\mid n}\mu(d)\). For
\((d,Q)=1\), the number of \(m\le x/d^2\) coprime to \(Q\) differs from
\((\varphi(Q)/Q)x/d^2\) by at most \(2^{\omega(Q)}\). Summing over at
most \(\sqrt x\) values of \(d\) gives the first part of \(C_Q\). The
omitted main-term tail is at most
\((\varphi(Q)/Q)x/\lfloor\sqrt x\rfloor\le2(\varphi(Q)/Q)\sqrt x\).
Removing \(n=1\) adds one. The main-term density is
\((\varphi(Q)/Q)\sum_{(d,Q)=1}\mu(d)d^{-2}=\delta_Q\) by its absolutely
convergent Euler product.

For \(j\ge3\), therefore,

\[
 \left(\frac{\sqrt{C_Q^2+4\delta_Q(j-1)}-C_Q}{2\delta_Q}\right)^2
 \le n_j\le
 \left(\frac{\sqrt{C_Q^2+4\delta_Q(j+1)}+C_Q}{2\delta_Q}\right)^2.
\]

The lower and upper bounds are the positive solutions of the
corresponding quadratic inequalities in \(\sqrt{n_j}\). At \(j\ge3\),
all possible supports have \(n_j\ge5\), so the \(x\ge4\) counting
envelope applies.

\hypertarget{w13:what-finite-negative-depth-measurements-can-recover}{%
\section{What finite negative-depth measurements can
recover}\label{w13:what-finite-negative-depth-measurements-can-recover}}

\textbf{Theorem B.2 (AI-2), gap bound.} Suppose the first \(j-1\) atoms have
already been removed exactly, put
\(\Delta_j=\lambda_j-\lambda_{j+1}>0\), and fix \(h>0\). Define

\[
 \widehat\lambda_j(t,h)
 =\frac{\log R_j(-t-h)-\log R_j(-t)}h.
\]

Then for every \(t\ge0\),

\[
 0\le\lambda_j-\widehat\lambda_j(t,h)
 \le\frac1h\log\!\left(1+\frac{M_{j+1}}{w_j}e^{-\Delta_jt}\right),
\]

and

\[
 0\le e^{-\lambda_jt}R_j(-t)-w_j
     \le M_{j+1}e^{-\Delta_jt}.
\]

\textbf{Proof.} The preceding positive remainder formula gives
\(\widehat\lambda_j=\lambda_j+h^{-1}[\log(1+r_j(t+h))-\log(1+r_j(t))]\).
Each tail factor decreases, so \(0\le r_j(t+h)\le r_j(t)\). The two
inequalities now follow from the bound on \(r_j(t)\). For the amplitude,
multiply the positive tail bound by \(e^{-\lambda_jt}\).

In particular, to guarantee frequency error at most \(\varepsilon>0\)
from exact residual values, it suffices to take

\[
 t\ge\max\left\{0,\frac1{\Delta_j}
      \log\frac{M_{j+1}}{w_j(e^{h\varepsilon}-1)}\right\}.
\]

The parameters in this certificate are properties of the true tail. If
they are only estimated from data, this is a conditional recovery bound
rather than an independent numerical certificate.

\hypertarget{w13:positive-tail-envelopes-for-reproducible-examples}{%
\subsection{Positive tail envelopes for reproducible
examples}\label{w13:positive-tail-envelopes-for-reproducible-examples}}

For integer \(L\ge n_j\), a direct sum through \(n\le L\) at depth
\(-t\), \(t\ge0\), omits at most

\[
 E_L(t)=e^{t\lambda_{L+1}}\frac{L^{1-2a}}{2a-1}.
\]

Indeed all omitted frequencies are at most \(\lambda_{L+1}\), and
\(\sum_{n>L}n^{-2a}\le\int_L^\infty x^{-2a}\,dx\). Ignoring
squarefreeness and coprimality makes this a valid upper bound. If
\(r_0,r_1\) are the two positive truncated residual sums at \(t,t+h\),
the true secant belongs to

\[
 \left[
 \frac{\log r_1-\log(r_0+E_L(t))}h,
 \frac{\log(r_1+E_L(t+h))-\log r_0}h
 \right].
\]

This interval treats truncation exactly at the mathematical level. Its
displayed floating-point endpoints are not directed-rounding
certificates.

\hypertarget{w13:cancellation-is-a-real-limitation}{%
\subsection{Cancellation is a real
limitation}\label{w13:cancellation-is-a-real-limitation}}

Evaluating a residual by subtracting previous atoms is different from
evaluating its known positive series. If an observation of \(A(-t)\) has
relative error at most \(\eta\) and the previous atoms are exact, then
the residual error can have relative size

\[
 \eta\,\kappa_j(t),\qquad
 \kappa_j(t)=\frac{A(-t)}{R_j(-t)}
 \sim\frac{w_1}{w_j}e^{(\lambda_1-\lambda_j)t}.
\]

Thus the large negative depth that separates nearby atoms also worsens
cancellation for later atoms. Uncertain previously subtracted
frequencies introduce further error. The computation evaluates residuals
as positive sums and reports \(\log_{10}\kappa_j\) so this conditioning
cost remains visible.

\hypertarget{w13:exact-uniqueness-does-not-imply-uniform-prime-recovery}{%
\section{Exact uniqueness does not imply uniform prime
recovery}\label{w13:exact-uniqueness-does-not-imply-uniform-prime-recovery}}

\textbf{Theorem B.3 (AI-3), bounded-window instability.} Let \(p\) be a prime
not dividing \(Q\), and let \(R\ge0\). For every integer \(k\ge0\),

\[
 \boxed{\displaystyle
 \sup_{|s|\le R}|A_{a,\beta,Q}^{(k)}(s)-A_{a,\beta,Qp}^{(k)}(s)|
 \le \lambda_p^k e^{R\lambda_p}
      \frac{Z_Q(2a)}{p^{2a}+1}.}
\]

Consequently adding larger and larger excluded primes gives convergence
in every derivative on every bounded complex-depth window, even though
the recovered radical changes each time.

\textbf{Proof.} The difference consists exactly of the squarefree
integers divisible by \(p\) and coprime to \(Q\), all of which satisfy
\(n\ge p\). Their frequencies are at most \(\lambda_p\). The Euler
factor at \(p\) shows that their total weight is

\[
 \sum_{\substack{n\ge1\\\mu(n)^2=1,(n,Q)=1\\p\mid n}}n^{-2a}
 =\frac{Z_Q(2a)}{p^{2a}+1}.
\]

There is no \(n=1\) term in this difference. Bound the \(k\)-th
derivative of every exponential by \(\lambda_p^ke^{R\lambda_p}\) and
sum. Since \(\lambda_p\to0\) and \(p^{-2a}\to0\), the bound tends to
zero. This proves the derivative convergence and the claimed
instability.

More explicitly, for any bounded window and positive measurement
tolerance, two distinct radicals in this family can produce functions
closer than that tolerance throughout the window. This defeats a
recovery guarantee uniform over unbounded excluded primes. It does not
refute recovery under an a priori modulus bound or from complete exact
analytic data.

For \(a=\beta=2,Q=1\), the mass removed by \(p\) is exactly
\(105/[\pi^4(p^4+1)]\). The examples \(p=101,1009,10007\) quantify how
quickly large-prime distinctions disappear on \(|s|\le5\).

\hypertarget{w13:the-function-as-an-arithmetic-hilbert-feature-space}{%
\section{The function as an arithmetic Hilbert feature
space}\label{w13:the-function-as-an-arithmetic-hilbert-feature-space}}

This section spells out the classical feature-space construction for
this arithmetic spectrum. It supplies a precise space in which the
complex-depth packets live.

For \(c=(c_j)\in\ell^2\), define

\[
 (Uc)(s)=\sum_{j\ge1}c_j\sqrt{w_j}\,e^{-\lambda_js}.
\]

The Cauchy--Schwarz inequality gives uniform convergence on bounded complex sets and

\[
 |(Uc)(s)|\le\|c\|_{\ell^2}\sqrt{A(2\Re s)}.
\]

The map is injective: \(\sum|c_j|\sqrt{w_j}\le\|c\|\sqrt M<\infty\), so
the same spectral peeling argument, now for complex coefficients, forces
the first coefficient and then every coefficient to vanish whenever
\(Uc=0\). Positivity was needed to recover unknown frequencies in AI-1;
injectivity here only needs absolute summability and the known ordered
support. Specifically, after dividing by the largest remaining
exponential, the tail is bounded by
\(e^{-\Delta_jt}\sum_{k>j}|c_k|\sqrt{w_k}\), which tends to zero.

The image \(\mathcal H_{a,\beta,Q}=U\ell^2\), with
\(\|Uc\|_{\mathcal H}=\|c\|_{\ell^2}\), is therefore a complete Hilbert
space of entire functions. Its reproducing kernel is

\[
 K(s,t)=A(s+\overline t).
\]

Using an inner product linear in the first argument, the coefficient
vector of \(K(\cdot,t)\) is \((\sqrt{w_j}e^{-\lambda_j\overline t})_j\),
so \(\langle Uc,K(\cdot,t)\rangle=(Uc)(t)\). This also verifies the sign
and conjugation convention directly. Arbitrarily large finite Gram
matrices at distinct complex depths are strictly positive, as proved in
the base route. Thus the feature space has infinite rank, not a
finite-dimensional Prony model.

The monomial moment matrices also have infinite rank:
\(m_k=(-1)^kA^{(k)}(0)=\sum_jw_j\lambda_j^k\), and for every nonzero
polynomial \(P\), \(\sum_jw_j|P(\lambda_j)|^2>0\), because a nonzero
polynomial cannot vanish at infinitely many distinct frequencies. All
finite derivative Hankel matrices are strictly positive definite.

\hypertarget{w13:complete-fixed-modulus-character-resolution}{%
\section{Complete fixed-modulus character
resolution}\label{w13:complete-fixed-modulus-character-resolution}}

Let \(\chi,\psi\) be Dirichlet characters modulo the same fixed integer
\(Q\), extended by zero outside the units, and put
\(\eta=\chi\overline\psi\). The base extension is

\[
 A_{\chi,\psi}(s)=\sum_{n\ge2}\mu(n)^2
            \eta(n)n^{-2a}(1-n^{-\beta})^{2s}.
\]

The endpoint subtraction in its Newton expansion is still exactly one:

\[
 A_{\chi,\psi}(s)
 =\sum_{j\ge0}(-1)^j\binom{2s}{j}
 \left[\frac{L(2a+j\beta,\eta)}
              {L(4a+2j\beta,\eta^2)}-1\right].
\]

Every character takes the value one at \(n=1\); at primes dividing
\(Q\), it is zero. The Euler product identity is valid even when
\(\eta\) is imprimitive, because the actual Dirichlet character and its
actual modulus are retained. All arguments of \(L\) lie in \(\Re v>1\),
where its Euler product converges absolutely and is nonzero. No unproved
zero-free-region hypothesis is used.

\textbf{Theorem B.4 (AI-4), character sector decay.} Fix \(a>1/2,\beta>0,Q\),
and a closed sector \(|\arg s|\le\pi/2-\varepsilon\),
\(0<\varepsilon<\pi/2\). If \(\chi\ne\psi\), then uniformly in that
sector,

\[
 A_{\chi,\psi}(s)
 =O_{a,\beta,Q,\varepsilon}\bigl(|s|^{-(2a-1/2)/\beta}\bigr),
 \qquad
 \frac{A_{\chi,\psi}(s)}{A_{a,\beta,Q}(s)}
 =O_{a,\beta,Q,\varepsilon}\bigl(|s|^{-1/(2\beta)}\bigr).
\]

These statements are uniform over the finite character set of this fixed
modulus. They are not uniform as \(Q\) grows.

\textbf{Proof.} Distinct characters give a nonprincipal \(\eta\). Its
sum over a complete period is zero, so \(|\sum_{m\le y}\eta(m)|\le Q\).
Hence

\[
 \sum_{n\le x}\mu(n)^2\eta(n)
 =\sum_{d\le\sqrt x}\mu(d)\eta(d)^2
     \sum_{m\le x/d^2}\eta(m)=O_Q(\sqrt x).
\]

Use partial integration against \(g_s(x)=x^{-2a}(1-x^{-\beta})^{2s}\),
whose endpoint values vanish when \(\Re s>0\). The counting bound
reduces the magnitude to a constant times
\(\int_1^\infty\sqrt x\,|g_s'(x)|\,dx\). Writing \(u=\Re s\) and
\(\gamma=(2a-1/2)/\beta>0\), direct substitution \(y=x^{-\beta}\) bounds
its two derivative terms by

\[
 \frac{2a}{\beta}B(\gamma,2u+1)
 +2|s|B(\gamma+1,2u),
\]

which is \(O_{a,\beta,\varepsilon}(|s|^{-\gamma})\) because
\(u\ge |s|\sin\varepsilon\). The principal diagonal has the nonzero
leading term \(\delta_Q\Gamma(\alpha)\beta^{-1}(2s)^{-\alpha}\),
\(\alpha=(2a-1)/\beta\), by the base sector theorem. Its modulus is
bounded below by a positive fixed-sector multiple of \(|s|^{-\alpha}\)
for sufficiently large \(|s|\). Division gives the second bound, since
\(\gamma-\alpha=1/(2\beta)\).

At real positive depth, the matrix \((A_{\chi,\psi}(s))\) on any \(d\)
distinct characters is positive semidefinite and has identical diagonal
\(A_{a,\beta,Q}(s)\). Its normalized matrix tends to \(I_d\), with
operator norm error \(O_{a,\beta,Q,d}(s^{-1/(2\beta)})\). Indeed, the
off-diagonal entry bound controls the maximum row and column sums, and
thus the operator norm. This gives quantitative separation of a fixed
character bank. It is consistent with a complex or signed off-diagonal
entry and makes no complete-monotonicity assertion for that entry.

\hypertarget{w13:classical-comparison-and-limits-of-novelty}{%
\section{Classical comparison and limits of
novelty}\label{w13:classical-comparison-and-limits-of-novelty}}

Uniqueness of a positive measure from its Laplace transform is classical.
Schilling, Song and Vondraček~\cite[Proposition~1.2 and Theorem~1.4]{w13:Schilling2010}
give the uniqueness and Bernstein representation results. Here the measure is
$\sum_jw_j\delta_{\lambda_j}$, the transform variable is real depth $s>0$,
and finiteness follows from $\sum_jw_j<\infty$.
The exact recovery of $a$, $\beta$ and $\operatorname{rad}(Q)$, the rank
asymptotic and the large-prime instability estimates are proved above.
They are not attributed to that reference.

The Hilbert feature-space construction and finite Prony reconstruction are
also classical. This appendix supplies their realization for the arithmetic
spectrum. It does not claim historical priority for these mechanisms or for
the parameter-specific inverse and character results. A bounded literature
comparison cannot establish the absence of earlier work.

\hypertarget{w13:computation-contract-and-handoff}{%
\section{Computational verification}\label{w13:computation-contract-and-handoff}}

\KMevidence{Exact check}
\path{checks/arithmetic_inverse.py} is deterministic. Its exact
checks use rational finite atomic surrogates with \(2a=4\), integer
\(\beta=1,2,3\), \(Q=1,2,6,30\), and one through five atoms. They
independently construct the annihilating polynomial from moments and
from its known rational nodes, verify the positive Vandermonde formula
for Hankel determinants, reconstruct weights, recover integer labels at
known \(\beta\), and test further exact recurrence moments. These
surrogates do not turn the infinite family's Hankel matrices into
finite-rank matrices.

\KMevidence{Numerical comparison}
The high-precision examples use 180 decimal digits. They show two-rank
\(\beta\) estimates at ranks 100, 1000, and 10000, conditional
negative-depth peeling for the first three atoms at \(t=20,100,500\),
and large-prime bounded-window envelopes. Positive direct sums use
\(n\le5000\), with the analytic omitted-tail envelope above. Rank
enumeration uses \(n\le100000\). Actual cancellation factors are
reported. Numerical values and floating-point endpoints are
illustrations, not ball-arithmetic certificates.

In the original package, open \texttt{research/} and run
\texttt{\small python checks/arithmetic\_inverse.py} in a Python environment
with \texttt{mpmath} installed. Results are written to
\path{evidence/arithmetic_inverse_checks.json}, including
input/source hashes, arithmetic conventions, tested ranges, software
versions and elapsed time. Earlier retrieval failures remain in the archived
run history. Theorems B.1--B.4 rest on the local proofs above. Historical
priority remains unresolved.
\par
\hypertarget{w13:finite-prime-sieve-families-and-explicit-detection-of-signed-atoms}{%
\chapter[Prime sieves and signed-atom detection]{Finite-prime sieve families and explicit detection of signed
atoms}\label{app:13:C}\label{w13:app:sieve}\label{w13:finite-prime-sieve-families-and-explicit-detection-of-signed-atoms}}

The construction extends the one-prime setting to a finite-prime parameter
family. The arguments below identify where classical orthogonal-polynomial
mechanisms enter the arithmetic construction.

\hypertarget{w13:definition-and-exact-coordinates}{%
\section{Definition and exact
coordinates}\label{w13:definition-and-exact-coordinates}}

Let \(F\) be a finite set of distinct primes, let
\(\boldsymbol\lambda=(\lambda_p)_{p\in F}\), and put

\[
x_n=(1-n^{-2})^2,\qquad
\kappa_F(n;\boldsymbol\lambda)=\prod_{p\in F}(1+\lambda_p\mathbf1_{p\mid n}),
\] \[
\nu_{F,\boldsymbol\lambda}
=\sum_{n\ge1}\mu(n)^2n^{-4}\kappa_F(n;\boldsymbol\lambda)\delta_{x_n}.
\]

The mass at \(x_1=0\) is exactly 1. A strength \(\lambda_p=-1\) deletes
every squarefree atom divisible by \(p\). Several deletions commute. The
depth-\(k\) family uses \(x^k\,d\nu\), for integers \(k\ge0\).

Write \(D(s)=\zeta(s)/\zeta(2s)\). For arbitrary finite complex
strengths and \(\Re s>1\), absolute convergence permits expansion of the
finite prime product. The local squarefree Euler factors give

\[
Z_F(s;\boldsymbol\lambda)
=\sum_{n\ge1}\mu(n)^2n^{-s}\kappa_F(n;\boldsymbol\lambda)
=D(s)\prod_{p\in F}\left(1+\frac{\lambda_p}{p^s+1}\right).
\]

Equivalently, expansion in subsets \(S\subseteq F\) gives the
coefficient \(D(s)/\prod_{p\in S}(p^s+1)\) for
\(\prod_{p\in S}\lambda_p\). This is an independently useful coordinate
formula for prime overlap.

Consequently

\[
M_j(\boldsymbol\lambda)=\int x^j\,d\nu_{F,\boldsymbol\lambda}
=\sum_{r=0}^{2j}(-1)^r\binom{2j}{r}
 D(4+2r)\prod_{p\in F}
 \left(1+\frac{\lambda_p}{p^{4+2r}+1}\right).
\tag{1}
\]

Depth-\(k\) moments are \(M_{k+j}\). With \(v=\pi^{-2}\), the even-zeta
formula makes every \(D(4+2r)\) a rational multiple of \(v^{r+2}\). Thus
the moments belong to \(\mathbb Q[v,\lambda_p:p\in F]\), and monic
orthogonal-polynomial coefficients belong to
\(\mathbb Q(v,\lambda_p:p\in F)\). This is an exact field statement,
with no decimal recognition step.

For two primes the interaction term is explicit:

\[
M_j(\lambda_p,\lambda_q)=M_j(0,0)+\lambda_p U_{p,j}
+\lambda_q U_{q,j}+\lambda_p\lambda_q U_{pq,j},
\]

where \(U_{pq,j}=\sum_{pq\mid n}\mu(n)^2n^{-4}x_n^j>0\). More generally,
with all other strengths at least \(-1\), every mixed moment derivative
in a set of distinct primes is strictly positive. It is the integral
over atoms divisible by those primes, with the remaining nonnegative
prime factors. Infinitely many such atoms remain after any finite
collection of deletions. Pure second derivatives in any one strength
vanish because the moments are separately affine.

\hypertarget{w13:the-exact-positivity-domain}{%
\section{The exact positivity
domain}\label{w13:the-exact-positivity-domain}}

\textbf{Theorem C.1.} For real strengths, \(\nu_{F,\boldsymbol\lambda}\)
is a positive measure if and only if \(\lambda_p\ge-1\) for every
\(p\in F\). On this closed orthant, every finite Hankel matrix of every
nonnegative integer depth is strictly positive definite.

\textbf{Proof.} The stated inequalities make each atom weight
nonnegative. The primes outside \(F\) supply infinitely many positive
atoms, even when all strengths are deletion endpoints. A nonzero
polynomial cannot vanish on infinitely many distinct nodes; therefore
its squared norm is strictly positive. Conversely, if \(\lambda_p<-1\),
the squarefree atom \(n=p\) has mass \((1+\lambda_p)p^{-4}<0\): no other
strength appears at that atom. The same argument works after every depth
tilt because \(x_p>0\). \(\square\)

The positive monic families \(P_m^{(k;F,\boldsymbol\lambda)}\)
consequently exist at all degrees throughout the closed orthant. Their
Hankel determinants never vanish there, including at simultaneous
deletion endpoints. Each finite-degree coefficient is analytic in a
neighborhood of every point of that orthant. This neighborhood is a
finite-degree statement; the next theorem explains why no common
enlargement of the positivity domain works at all degrees.

Together, Theorems C.1 and C.2 also prove the exact equivalence: every
finite Hankel matrix is positive semidefinite if and only if every
strength is at least \(-1\). Thus this is a complete positivity-domain
result, not only a sufficient condition.

\hypertarget{w13:an-explicit-polynomial-detector-for-every-bad-strength}{%
\section{An explicit polynomial detector for every bad
strength}\label{w13:an-explicit-polynomial-detector-for-every-bad-strength}}

For an integer \(a\ge2\), define

\[
L_a(x)=\prod_{n=1}^{a-1}\frac{x-x_n}{x_a-x_n},\qquad
C_a=L_a(1)=\prod_{n=1}^{a-1}\frac{1-x_n}{x_a-x_n}>0,
\] \[
r_a=\frac{1-x_{a+1}}{1-x_a}
=\frac{a^4\bigl(2(a+1)^2-1\bigr)}{(a+1)^4(2a^2-1)}\in(0,1),
\] \[
f_{a,m}(x)=L_a(x)\left(\frac{1-x}{1-x_a}\right)^m,
\qquad m=0,1,2,\ldots.
\tag{2}
\]

The degree is \(a-1+m\); all lower nodes are killed exactly;
\(f_{a,m}(x_a)=1\). At every higher node,
\(|f_{a,m}(x_n)|\le C_a r_a^m\), because each factor of \(L_a\)
increases on \([x_a,1]\) and \(1-x_n\le1-x_{a+1}\).

Set \(C_F=\prod_{q\in F}\max(1,|1+\lambda_q|)\). Then
\(|\kappa_F(n)|\le C_F\), and the elementary decreasing-series bound
gives

\[
\sum_{n>a}|\mu(n)^2n^{-4}\kappa_F(n)|
\le\frac{C_F}{3a^3}.
\tag{3}
\]

\textbf{Theorem C.2.} If \(\lambda_p<-1\), then

\[
\int f_{p,m}(x)^2\,d\nu_{F,\boldsymbol\lambda}(x)
\le\frac{1+\lambda_p}{p^4}
+\frac{C_F C_p^2}{3p^3}r_p^{2m}.
\tag{4}
\]

Hence the Hankel matrix of order \(p+m\) is not positive semidefinite
whenever

\[
\boxed{\frac{p C_F C_p^2}{3}r_p^{2m}<-(1+\lambda_p).}
\tag{5}
\]

All quantities in (5) are rational when the strengths are rational. It
provides an exact finite certificate without calculating Hankel
eigenvalues or relying on floating-point root finding. A suitable finite
\(m\) exists because \(r_p<1\).

\textbf{Proof.} The polynomial kills all atoms below \(p\), equals 1 at
the negative atom \(p\), and has the stated uniform bound above \(p\).
Replacing all higher signed contributions by their absolute values and
applying (3) proves (4). The coefficients of \(f_{p,m}\) then supply a
negative quadratic form for \([M_{i+j}]_{i,j<p+m}\) when (5) holds.
\(\square\)

For depth \(k\), the same polynomial satisfies

\[
\int x^k f_{p,m}(x)^2\,d\nu
\le\frac{(1+\lambda_p)x_p^k}{p^4}
+\frac{C_F C_p^2}{3p^3}r_p^{2m}.
\]

Replace the right side of (5) by \(-(1+\lambda_p)x_p^k\) to obtain an
explicit depth-\(k\) detector. This proof extends to any finite signed
atomic measure with these nodes and the same summable weight envelope.
Its mechanism is an isolating polynomial followed by exponential
suppression of the higher nodes.

\hypertarget{w13:conditional-prime-fibers-and-all-prime-margin-bounds}{%
\section{Conditional prime fibers and all-prime margin
bounds}\label{w13:conditional-prime-fibers-and-all-prime-margin-bounds}}

Fix \(p\in F\), with all other strengths at least \(-1\), and write
\(\kappa(n)=\prod_{q\in F\setminus\{p\}}(1+\lambda_q\mathbf1_{q\mid n})\).
Separate the positive measure into its \(p\)-free and \(p\)-divisible
parts:

\[
A_m=[\sum_{p\nmid n}\mu(n)^2n^{-4}\kappa(n)x_n^{i+j}]_{i,j<m},
\quad
B_m=[\sum_{p\mid n}\mu(n)^2n^{-4}\kappa(n)x_n^{i+j}]_{i,j<m}.
\]

Both matrices are positive definite. For \(A_m\), use infinitely many
primes outside \(F\); for \(B_m\), use infinitely many squarefree
integers \(p\ell\), with primes \(\ell\) outside \(F\). This remains
true at every deletion endpoint of the other strengths.

\textbf{Theorem C.3.} The one-variable fiber

\[
\tau_m(\lambda_p)=\det\bigl(A_m+(1+\lambda_p)B_m\bigr)
\]

has exact degree \(m\), and all its roots, with multiplicity, are real
and strictly less than \(-1\). The root nearest the positivity boundary
is \(-1-\delta_m\), with

\[
\delta_m=\min_{0\ne f\in\mathbb R[x],\ \deg f<m}
\frac{\int f^2\,d\nu_{p\text{-free}}}{\int f^2\,d\nu_{p\text{-divisible}}}>0.
\tag{6}
\]

The sequence \(\delta_m\) is nonincreasing, and, with
\(C_\kappa=\prod_{q\ne p}\max(1,1+\lambda_q)\),

\[
\boxed{\delta_{p+m}\le\frac{p C_\kappa C_p^2}{3}r_p^{2m}.}
\tag{7}
\]

\textbf{Proof.} The definite pencil is congruent to
\(I+(1+\lambda_p)A_m^{-1/2}B_mA_m^{-1/2}\), whose eigenvalues have
positive slopes. Its roots are \(-1-1/\eta_i\), with \(\eta_i>0\). This
proves the degree and root statements, and the reciprocal largest
eigenvalue is exactly (6). Polynomial-space inclusion proves
monotonicity. Test (6) at order \(p+m\) with (2). The denominator
includes the atom \(p\), of mass \(p^{-4}\), because \(\kappa(p)=1\).
The numerator kills every lower atom, has no atom at \(p\), and its
higher tail is bounded by \(C_\kappa C_p^2r_p^{2m}/(3p^3)\). This proves
(7) and therefore \(\delta_m\to0\). \(\square\)

A sharper arithmetic bound uses the exact remaining tail mass

\[
A_{\rm tail}=D(4)\frac{p^4}{p^4+1}
\prod_{q\ne p}\left(1+\frac{\lambda_q}{q^4+1}\right)
-\sum_{1\le n<p}\mu(n)^2n^{-4}\kappa(n)>0,
\]

and replaces (7) by \(\delta_{p+m}\le p^4 C_p^2 A_{\rm tail}r_p^{2m}\).
Every finite-degree coefficient can have poles only at the fiber's
Hankel roots; numerator cancellations can remove a possible pole. The
theorem does not assert simple roots or global multivariate real
stability.

At depth zero, the initial margin is exactly \(\delta_1=p^4\),
independently of all other safe strengths: the total \(p\)-free and
\(p\)-divisible masses have ratio \(p^4\), since all the other Euler
factors cancel. The higher-order margins contain the arithmetic overlap
information.

The same argument applies to every nonnegative depth, replacing each
integral by its \(x^k\) tilt. The denominator's explicit atom
contribution becomes \(p^{-4}x_p^k\), and (7) acquires the factor
\(x_p^{-k}\).

\hypertarget{w13:resolution-nonconvex-finite-tests-and-a-different-additive-family}{%
\section{Resolution, nonconvex finite tests, and a different additive
family}\label{w13:resolution-nonconvex-finite-tests-and-a-different-additive-family}}

For \(F=\{2,3\}\), the order-one Hankel matrix is the scalar

\[
M_0(\lambda_2,\lambda_3)=105\pi^{-4}
\left(1+\frac{\lambda_2}{17}\right)
\left(1+\frac{\lambda_3}{82}\right).
\]

Thus \((0,0)\) and \((-34,-164)\) have the same positive order-one
Hankel matrix. Their midpoint \((-17,-82)\) has zero total mass. The
unrestricted real parameter set passing the order-one
positive-definiteness test is therefore nonconvex. This is a concrete
warning about a finite test, while the true positivity domain in Theorem
C.1 is a convex closed orthant.

The positive-semidefinite feasible set is nonconvex as well: the points
\((0,0)\) and \((-34,-246)\) have positive mass factors 1 and 2, while
their convex combination with weights \(3/5\) and \(2/5\), namely
\((-68/5,-492/5)\), has mass factor \(-1/25\).

An additive prime family is a different deformation:

\[
\widetilde\nu_{F,\boldsymbol\gamma}
=\sum_{n\ge1}\mu(n)^2n^{-4}
\left(1+\sum_{p\in F}\gamma_p\mathbf1_{p\mid n}\right)\delta_{x_n}.
\]

Its exact positivity domain is the polyhedron

\[
1+\sum_{p\in S}\gamma_p\ge0\quad(S\subseteq F),
\quad\text{equivalently}\quad
1+\sum_{\gamma_p<0}\gamma_p\ge0.
\]

Necessity uses the squarefree integer \(n=\prod_{p\in S}p\); sufficiency
checks every atom's prime subset. Its finite Hankel matrices are affine
functions of the strengths, so their positive-semidefinite feasible sets
are convex spectrahedra. In contrast, the multiplicative family includes
the arithmetic prime-overlap terms and has polynomial parameter
dependence. For example, additive strengths \(\gamma_2=\gamma_3=-3/4\)
leave both individual prime weights positive but make the \(n=6\) weight
negative; multiplicative strengths \(\lambda_2=\lambda_3=-3/4\) remain
safely positive.

\hypertarget{w13:a-limited-nonreduction-statement}{%
\section{A limited nonreduction
statement}\label{w13:a-limited-nonreduction-statement}}

If at least two strengths in a positive multiplicative family are
nonzero, its entire depth-zero monic polynomial sequence cannot equal
any one-prime sequence on the same variable and node system. A direct
proof avoids importing a determinacy theorem. Write
\(P_m=x^m+\sum_{j<m}c_{mj}x^j\). The equations \(\int P_m\,d\nu=0\)
recursively determine every normalized moment from the monic sequence.
Equal sequences therefore give equal normalized Stieltjes series for
\(|z|>1\). Analytic continuation on the connected complement of the
common closed node set makes their Stieltjes functions equal, and
residues at each isolated node give equal normalized atom weights. The
mass 1 at zero fixes the normalization constant. Finally, the atom at
each prime \(p\) reads off \(1+\lambda_p\), whereas a one-prime
deformation changes at most one such atom. This is a precise separator
from the one-prime family. It
does not address arbitrary affine variable changes.

The multi-prime Stieltjes kernel also retains infinitely many isolated
poles at primes outside \(F\), so the preceding one-prime proof of
non-D-finiteness applies unchanged. Orthogonal-polynomial existence,
definite-pencil spectral theory, and compact moment determinacy are
classical mechanisms. The specific arithmetic coordinates, parameter
geometry, and explicit finite-resolution detector are the objects
developed here.

\hypertarget{w13:worked-arithmetic-examples}{%
\section{Worked arithmetic
examples}\label{w13:worked-arithmetic-examples}}

For \(F=\{2,3\}\), the following coefficients are rounded high-precision
evaluations of (1) and the Hankel formulas. They are not exact decimal
constants.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}P{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}P{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}P{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\((\lambda_2,\lambda_3)\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(P_1(x)\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(P_2(x)\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\((-1,-1)\) & \(x-0.00200014863265043361\) &
\(x^2-0.933902261393426053x+0.000000921271332319859170\) \\
\((-1/2,1)\) & \(x-0.0377167661732468061\) &
\(x^2-0.725293001442481628x+0.000932648146085806112\) \\
\((1,1)\) & \(x-0.0822907496962840844\) &
\(x^2-0.655873200757636623x+0.00211153000026086129\) \\
\end{longtable}

Simultaneously deleting \(2,3,5\) gives
\(P_1(x)=x-0.000528721422047782375\) and
\(P_2(x)=x^2-0.966491641778821472x+0.0000000795531413796910514\), again
rounded. This removes the low prime shelves while retaining the fixed
mass at zero and an infinite tail.

For the variable strength at \(p=2\), the nearest conditional margins
are:

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}P{(\columnwidth - 4\tabcolsep) * \real{0.2727}}
  >{\raggedleft\arraybackslash}P{(\columnwidth - 4\tabcolsep) * \real{0.3636}}
  >{\raggedleft\arraybackslash}P{(\columnwidth - 4\tabcolsep) * \real{0.3636}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Hankel order
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Other strength \(\lambda_3=-1\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Other strength \(\lambda_3=3\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
1 & \(16\), exact & \(16\), exact \\
2 & \(0.0939109919936561\) & \(1.43829172807931\) \\
3 & \(0.000302450514004102\) & \(0.0346655628067259\) \\
4 & \(0.000000528145808944195\) & \(0.000223749375519984\) \\
\end{longtable}

The noninteger entries are approximate symmetric-pencil calculations.
They show an actual prime-overlap effect beyond the mass test. In these
calculations the defect \(\lambda_2=-1.001\) is visible at order 3 when
the 3-shelf is deleted, but only at order 4 when that shelf is
strengthened to 3. This comparison is a numerical example, not a
universal monotonicity theorem.

The separate rational certificates (5) do not depend on those
approximate roots. The script constructs negative detectors for primes
\(2,3,5,7\), at Hankel orders \(8,11,19,40\), respectively. These
sufficient orders are not asserted to be minimal. In the \(p=7\)
example, the other strengths are
\(\lambda_2=1/2,\lambda_3=-1,\lambda_5=2\), and \(\lambda_7=-1.0001\);
the exact rational upper bound on the detector quadratic form is approximately
\(-9.74271\times10^{-9}\).

\hypertarget{w13:computation-contract}{%
\section{Computation contract}\label{w13:computation-contract}}

\KMevidence{Exact check}
\path{checks/multi_prime_sieve.py} uses exact rational arithmetic
for Euler-factor versus subset-expansion comparisons, Bernoulli-based
even-zeta coordinates, isolating-polynomial values, and the rational
detection criterion (5).

\KMevidence{Numerical comparison}
We also evaluate the infinite moments at high precision, test positive
orthogonality grids, compare them with a direct finite squarefree sum
plus a proved tail envelope, calculate conditional definite-pencil roots,
and evaluate signed detector quadratic forms. The general sign
conclusions follow from the proofs and exact rational bounds.

The passing run records 1,019 exact rational assertions, 102 positive
parameter/depth cases, 1,395 lower-monomial orthogonality conditions,
381 recurrence identities, 40 conditional-pencil cases, and four exact
negative-atom certificates. Working precision is 320 decimal digits.
Maximum absolute orthogonality residual was approximately
\(6.33\times10^{-322}\), maximum recurrence residual
\(2.23\times10^{-303}\), and maximum scale-normalized pencil determinant
residual \(5.06\times10^{-321}\). The run completed successfully.
These residuals measure consistency at the working precision.
Certifying enclosures would require error bounds for the evaluations.

The script records actual versions, source hash, parameter bounds,
finite counts, precision, residuals, examples, and any failed criteria
in \path{evidence/multi_prime_sieve_checks.json}. It accepts an
optional output path so a parent bounded runner can place the result
inside a fresh evidence directory. No broad priority search was
performed for this specific extension; historical novelty remains
unresolved.
\par
\hypertarget{w13:orbit-spectral-zeta-continuation-trace-zeros-and-regularized-product}{%
\chapter[Spectral continuation and regularization]{Orbit spectral zeta: continuation, trace zeros, and regularized
product}\label{app:13:D}\label{w13:app:spectral}\label{w13:orbit-spectral-zeta-continuation-trace-zeros-and-regularized-product}}

This appendix extends the previously defined orbit family with a self-contained continuation proof.
The Mittag--Leffler seed and Mellin continuation mechanism are classical.

\hypertarget{w13:the-completed-result}{%
\section{The continuation theorem}\label{w13:the-completed-result}}

Let \(N\ge2\) be an integer, and put \(\alpha=1/N\). Define

\[
d_N(w)=\sum_{n=0}^{\infty}\frac{(-1)^n w^n}{(Nn)!}
      =E_{N,1}(-w).
\]

List its nonzero zeros \(w_j\) with multiplicity, and use the principal
logarithm, with \(-\pi<\operatorname{Arg}w_j<\pi\). No zero lies on the
omitted negative ray. The orbit zeta function

\[
\mathcal Z_N(s)=\sum_j e^{-s\operatorname{Log}w_j}
\]

converges absolutely exactly when \(\Re s>1/N\). It has a meromorphic
continuation to the whole plane, with exactly one pole: a simple pole at
\(s=1/N\), of residue

\[
\boxed{\operatorname{Res}_{s=1/N}\mathcal Z_N(s)
      =\frac{\sin(\pi/N)}{N\pi}.}
\]

At every nonpositive integer,

\[
\boxed{\mathcal Z_N(-m)=0\quad(m=0,1,2,\ldots).}
\]

At the origin,

\[
\boxed{\mathcal Z_N'(0)=-\log N,\qquad
       \exp[-\mathcal Z_N'(0)]=N.}
\]

The last equality is the zeta regularized product of the orbit zeros
under this branch convention. It is a regularized product, not
convergence of the ordinary product of the zeros. Positive integer values retain the exact rational coefficient law established in the preceding construction.

\hypertarget{w13:the-exponential-packet-and-its-exact-asymptotic}{%
\section{The exponential packet and its exact
asymptotic}\label{w13:the-exponential-packet-and-its-exact-asymptotic}}

Let \(\omega=e^{2\pi i/N}\). The finite root-of-unity filter gives, for
every \(x\in\mathbb C\),

\[
F_N(x):=d_N(-x^N)
=\frac1N\sum_{j=0}^{N-1}e^{\omega^j x}
=\sum_{n=0}^{\infty}\frac{x^{Nn}}{(Nn)!}.
\tag{S1}
\]

This equality follows by expanding the exponentials and using
\(N^{-1}\sum_j\omega^{jm}=1\) when \(N\mid m\), and zero otherwise. For
real \(x\ge0\), the power series makes \(F_N(x)>0\). Put

\[
h_N(x)=\sum_{j=1}^{N-1}e^{(\omega^j-1)x},
\qquad c_N=1-\cos(2\pi/N)>0.
\]

Then

\[
F_N(x)=\frac{e^x}{N}(1+h_N(x)),\qquad
|h_N(x)|\le(N-1)e^{-c_Nx},\qquad
|h_N'(x)|\le2(N-1)e^{-c_Nx}.
\tag{S2}
\]

Since \(1+h_N(x)=Ne^{-x}F_N(x)>0\), the real logarithm is well defined
for all \(x\ge0\). At infinity,

\[
\log F_N(x)=x-\log N+O(e^{-c_Nx}),
\qquad g_N(x):=\frac{F_N'(x)}{F_N(x)}
=1+O(e^{-c_Nx}).
\tag{S3}
\]

At the origin \(g_N(x)=O(x^{N-1})\). Its only Taylor powers are
\(x^{Nm-1}\), with \(m\ge1\).

\hypertarget{w13:the-branch-and-absolute-interchange-issue}{%
\section{The branch and absolute-interchange
issue}\label{w13:the-branch-and-absolute-interchange-issue}}

The pre-existing genus-zero product is

\[
d_N(w)=\prod_j(1-w/w_j).
\tag{S4}
\]

For completeness, the series bound \(|d_N(w)|\le\exp(|w|^{1/N})\) gives
order at most \(1/N<1\). Hadamard factorization therefore has genus zero
and a constant exponential factor, which equals one because
\(d_N(0)=1\). The usual zero-count consequence gives
\(\sum_j|w_j|^{-\sigma}<\infty\) for every \(\sigma>1/N\). Along the
negative real axis (S3) also shows the order is exactly \(1/N\).

It is not enough simply to say that no zero lies on the integration
contour. We need a uniform angular gap from the branch cut to
interchange the Mellin integral with the zero sum. Here is that gap.

For \(|\arg(-w)|\le\pi/2\), choose \(x=(-w)^{1/N}\) with
\(|\arg x|\le\pi/(2N)\). For every \(j\ne0\),

\[
\Re x-\Re(\omega^j x)
\ge \left[\cos\frac{\pi}{2N}-\cos\frac{3\pi}{2N}\right]|x|
=:\gamma_N|x|>0.
\tag{S5}
\]

Indeed, the nearest competing root is separated from the positive
direction by at least \(3\pi/(2N)\), while the distinguished root is
within \(\pi/(2N)\). Cosine decreases on \([0,\pi]\). Thus, once
\((N-1)e^{-\gamma_N|x|}<1\), the distinguished term \(e^x\) in (S1) is
larger in modulus than the sum of all competitors, and \(d_N(w)\ne0\).
Consequently, sufficiently large zeros avoid the entire closed left
half-plane. There are only finitely many remaining zeros in a bounded
disk. None lies on the negative ray, since \(d_N(-t)>0\) for \(t\ge0\).
It follows that some \(\eta_N>0\) satisfies

\[
|\operatorname{Arg}w_j|\le\pi-\eta_N\qquad\text{for every }j.
\tag{S6}
\]

With \(c=\sin(\eta_N/2)>0\), this implies

\[
|t+w_j|\ge c(t+|w_j|),\qquad t\ge0.
\tag{S7}
\]

To check the elementary estimate, write \(w=re^{i\theta}\):
\(|t+w|^2=(t+r)^2-4tr\sin^2(\theta/2)\ge(t+r)^2\cos^2(\theta/2)\).

\hypertarget{w13:mellin-representation-in-the-original-strip}{%
\section{Mellin representation in the original
strip}\label{w13:mellin-representation-in-the-original-strip}}

Let \(H_N(t)=d_N(-t)=E_{N,1}(t)\), and \(G_N(t)=H_N'(t)/H_N(t)\).
Logarithmic differentiation of (S4), locally uniformly off the zeros,
gives

\[
G_N(t)=\sum_j\frac1{t+w_j},\qquad t\ge0.
\tag{S8}
\]

For \(1/N<\sigma<1\), (S7) yields

\[
\sum_j\int_0^\infty\frac{t^{-\sigma}}{|t+w_j|}\,dt
\le\frac{\pi}{c\sin(\pi\sigma)}\sum_j|w_j|^{-\sigma}<\infty.
\tag{S9}
\]

This is the absolute interchange needed for complex \(s\) with
\(\Re s=\sigma\). Euler's beta integral and the reflection identity give

\[
\int_0^\infty\frac{t^{-s}}{t+w}\,dt
=\frac{\pi}{\sin(\pi s)}e^{-s\operatorname{Log}w},
\quad 0<\Re s<1,\quad |\arg w|<\pi.
\tag{S10}
\]

First prove this for positive \(w\) by substitution and the beta
integral, then extend to the slit \(w\)-plane by holomorphic dependence.
On compact subsets of that slit plane the denominator estimate supplies
the needed local domination.

Combining (S8)--(S10), and substituting \(t=x^N\), proves

\[
\boxed{\mathcal Z_N(s)=\frac{\sin(\pi s)}{\pi}
\int_0^\infty x^{-Ns}g_N(x)\,dx,
\qquad \frac1N<\Re s<1.}
\tag{S11}
\]

For \(x>0\), \(x^{-Ns}=e^{-Ns\log x}\) uses the real logarithm.
Multiplicities are already incorporated in (S4), so no simple-zero
assumption entered the proof.

\hypertarget{w13:global-continuation-and-the-only-pole}{%
\section{Global continuation and the only
pole}\label{w13:global-continuation-and-the-only-pole}}

One can see directly that \(d_N\) has no zero on \(|w|\le1\):

\[
|d_N(w)-1|\le\sum_{n\ge1}\frac1{(Nn)!}
\le\cosh(1)-1<1.
\]

The strict inequality also gives a slightly larger zero-free disk by
continuity. Thus \(G_N(t)\) has a Taylor series converging uniformly on
\([0,1]\),

\[
G_N(t)=\sum_{k\ge0}a_{N,k}t^k,
\qquad g_N(x)=\sum_{m\ge1}N a_{N,m-1}x^{Nm-1}.
\tag{S12}
\]

For any integer \(K\ge0\), define

\[
\begin{aligned}
B_{N,K}(s)={}&
\int_0^1x^{-Ns}\left[g_N(x)-\sum_{m=1}^{K}N a_{N,m-1}x^{Nm-1}\right]dx\\
&+\sum_{m=1}^{K}\frac{a_{N,m-1}}{m-s}
 +\int_1^\infty x^{-Ns}\bigl[g_N(x)-1\bigr]dx
 +\frac1{Ns-1}.
\end{aligned}
\tag{S13}
\]

The first integral is holomorphic for \(\Re s<K+1\). This includes local
uniform domination, since the Taylor remainder is \(O(x^{N(K+1)-1})\).
The last integral is entire in \(s\), because (S3) gives exponential
decay against every power of \(x\), uniformly on compact \(s\)-sets,
including after any number of \(s\)-derivatives. The rational terms
exhibit the only possible poles: positive integers \(1,\ldots,K\) and
\(1/N\).

On their overlapping domains the functions (S13) agree: adding the next
Taylor term subtracts its integral and adds precisely the same rational
function. They also agree with (S11) in its original strip. Therefore

\[
\mathcal Z_N(s)=\frac{\sin(\pi s)}{\pi}B_{N,K}(s)
\tag{S14}
\]

provides compatible meromorphic continuations covering the whole plane
as \(K\to\infty\). At each positive integer \(m\), the apparent simple
pole \(a_{N,m-1}/(m-s)\) cancels with the simple zero of
\(\sin(\pi s)\). The term \(1/(Ns-1)\) has residue \(1/N\), and its
multiplier at \(s=1/N\) is nonzero. This proves the stated unique simple
pole and its residue.

It also proves that the original series cannot converge absolutely at
\(s=1/N\). If it did, its absolute terms would dominate the series for
real \(s\downarrow1/N\), except for finitely many zeros of modulus below
one. Dominated convergence would then keep that real limit bounded,
contradicting the nonzero pole. Absolute convergence at any smaller real
part would imply convergence at \(1/N\). The abscissa is consequently
exactly \(1/N\).

\hypertarget{w13:trace-zeros-rational-values-and-the-origin}{%
\section{Trace zeros, rational values, and the
origin}\label{w13:trace-zeros-rational-values-and-the-origin}}

For \(\Re s<1\) we may use \(K=0\):

\[
B_{N,0}(s)=\int_0^1x^{-Ns}g_N(x)\,dx
+\int_1^\infty x^{-Ns}(g_N(x)-1)\,dx+\frac1{Ns-1}.
\tag{S15}
\]

This expression is holomorphic at every nonpositive integer. Hence (S14)
proves \(\mathcal Z_N(-m)=0\). These statements do not assert that every
such zero is simple.

At a positive integer \(m\), taking the removable limit in (S14) gives

\[
\mathcal Z_N(m)=(-1)^{m+1}a_{N,m-1}.
\tag{S16}
\]

If \(c_n=(-1)^n/(Nn)!\), the previous logarithmic-product law therefore
remains

\[
b_m:=\mathcal Z_N(m)
=-m c_m-\sum_{j=1}^{m-1}c_jb_{m-j}.
\tag{S17}
\]

In particular, all these values are rational. This is the finite
coefficient dictionary, independent of numerical zero location.

At \(s=0\), the elementary antiderivatives in (S15) give

\[
\begin{aligned}
B_{N,0}(0)
&=\log F_N(1)
 +\lim_{R\to\infty}\bigl[\log F_N(R)-R-\log F_N(1)+1\bigr]-1\\
&=-\log N.
\end{aligned}
\]

Since \(\sin(\pi s)/\pi=s+O(s^3)\), (S14) implies \(\mathcal Z_N(0)=0\)
and \(\mathcal Z_N'(0)=-\log N\).

\hypertarget{w13:classical-benchmarks-and-numerical-examples}{%
\section{Classical benchmarks and numerical
examples}\label{w13:classical-benchmarks-and-numerical-examples}}

The inherited identities

\[
\mathcal Z_2(s)=\pi^{-2s}\zeta(2s,1/2),\qquad
\mathcal Z_4(s)=(\sqrt2\pi)^{-4s}\zeta(4s,1/2)
\]

now hold as meromorphic identities, by equality in the original
half-plane and uniqueness of continuation. Their pole residues are
respectively \(1/(2\pi)\) and \(1/(4\sqrt2\pi)\), agreeing with the
general theorem. Their zero values at nonpositive integers follow from
the Hurwitz formula, and their regularized products are respectively 2
and 4.

\KMevidence{Exact check}
The companion script performs 411 exact rational checks. It compares
independent formal-logarithm and quotient calculations for
\(2\le N\le10\) through degree 40, checks three explicit integer
values for each \(N\), and tests 12 Bernoulli and Hurwitz reference
values for each of \(N=2,4\).

\KMevidence{Numerical comparison}
To evaluate (S13) we combine a truncated local Taylor sum with
high-precision quadrature of the exponential tail. Sixteen benchmarks
for \(N=2,4\) sample both sides of the original convergence boundary,
negative real values, and complex values. The JSON record includes
values for \(N=3,5\) and checks of \(\mathcal Z_N'(0)\). Agreement
at two precisions and with known functions tests the normalization
and the implementation. The quadrature supplies approximations.
These comparisons furnish neither certified intervals nor evidence
of historical priority.

\hypertarget{w13:a-worked-hurwitz-deformation}{%
\section{A worked Hurwitz
deformation}\label{w13:a-worked-hurwitz-deformation}}

There is a concrete shifted family. For a real shift \(a\ge0\), define

\[
\mathcal Z_N(s;a)=\sum_j(w_j+a)^{-s},\qquad \Re s>1/N,
\tag{T1}
\]

again with the principal logarithm and multiplicities. A rightward shift
preserves the angular gap from the negative ray: for each nonreal \(w\),
\(|\arg(w+a)|\) is nonincreasing in \(a\), and positive real zeros
remain positive. The zero sequence is unchanged at infinity up to a
bounded translation, so the previous absolute convergence argument
applies. The normalized determinant is exactly

\[
\frac{H_N(a+t)}{H_N(a)}
=\prod_j\left(1+\frac{t}{w_j+a}\right),\qquad
H_N(t)=E_{N,1}(t)>0\quad(t\ge0).
\tag{T2}
\]

This follows by taking the ratio of the two convergent products in (S4),
not by introducing an unverified exponential factor. Its logarithmic
derivative is \(G_{N,a}(t)=H_N'(a+t)/H_N(a+t)\). The same dominated
beta-integral argument gives

\[
\mathcal Z_N(s;a)=\frac{\sin(\pi s)}{\pi}
\int_0^\infty t^{-s}G_{N,a}(t)\,dt,
\qquad 1/N<\Re s<1.
\tag{T3}
\]

At infinity, (S2)--(S3), with \(x=(a+t)^{1/N}\), imply

\[
G_{N,a}(t)=\alpha(t+a)^{\alpha-1}
+O\!\left((t+a)^{\alpha-1}e^{-c_N(t+a)^\alpha}\right).
\tag{T4}
\]

For fixed \(a\) and any integer \(K\ge0\), the binomial expansion
therefore gives

\[
G_{N,a}(t)=\sum_{k=0}^{K}\alpha\binom{\alpha-1}{k}a^k t^{\alpha-k-1}
+O(t^{\alpha-K-2}).
\tag{T5}
\]

To be explicit about continuation, choose a finite splitting point
\(T>2a+1\). Subtract the first \(K+1\) terms of (T5) inside the integral
from \(T\) to infinity, and add their integrals back as the rational
terms

\[
\frac{\alpha\binom{\alpha-1}{k}a^k
 T^{\alpha-k-s}}{s-\alpha+k}.
\tag{T6}
\]

The remainder integral is holomorphic for \(\Re s>\alpha-K-1\). The
integral on any compact interval away from zero is entire. At zero,
\(G_{N,a}\) is analytic since \(H_N(a)>0\); subtracting any finite
Taylor polynomial there extends the other side, with apparent poles only
at positive integers. Such Taylor poles cancel against \(\sin(\pi s)\),
just as in Section~\ref{w13:global-continuation-and-the-only-pole}. Choosing arbitrarily large subtractions at both
ends covers every \(s\in\mathbb C\). The resulting continuations agree
on overlaps because all added terms are exactly the integrals of the
terms removed.

For \(a>0\), the complete pole set is consequently

\[
\boxed{s=\frac1N-k,\quad k=0,1,2,\ldots,}
\]

and every pole is simple. Its residue is

\[
\begin{aligned}
\operatorname{Res}_{s=\alpha-k}\mathcal Z_N(s;a)
&=\frac{\alpha\sin(\pi(\alpha-k))}{\pi}
  \binom{\alpha-1}{k}a^k\\
&=\boxed{\frac{\sin(\pi/N)}{N\pi}
          \frac{(1-1/N)_k}{k!}a^k.}
\end{aligned}
\tag{T7}
\]

Here \((b)_0=1\) and \((b)_k=b(b+1)\cdots(b+k-1)\). The sign calculation
uses both \(\sin(\pi(\alpha-k))=(-1)^k\sin(\pi\alpha)\) and
\(\binom{\alpha-1}{k}=(-1)^k(1-\alpha)_k/k!\); their signs cancel. All
residues are positive when \(a>0\). At \(a=0\), the secondary
coefficients vanish, so the only remaining pole is the unshifted pole at
\(1/N\). As before, its nonzero residue makes the absolute convergence
abscissa exactly \(1/N\).

None of the pole locations \(\alpha-k\) is an integer. Thus the sine
factor vanishes at every nonpositive integer without an opposing pole:

\[
\boxed{\mathcal Z_N(-m;a)=0\quad(m\ge0).}
\tag{T8}
\]

Finally, the one-term subtraction is already convergent at \(s=0\),
since \(G_{N,a}(t)-\alpha t^{\alpha-1}=O(t^{\alpha-2})\) and
\(\alpha<1\). Let

\[
B_{N,a}(0)=\int_0^1G_{N,a}(t)dt
 +\int_1^\infty[G_{N,a}(t)-\alpha t^{\alpha-1}]dt-1.
\]

Integrating exactly and using \(\log H_N(a+t)-t^\alpha\to-\log N\) gives

\[
B_{N,a}(0)=-\log N-\log H_N(a).
\]

The multiplier \(\sin(\pi s)/\pi\) then gives

\[
\boxed{\mathcal Z_N'(0;a)=-\log[N E_{N,1}(a)],\qquad
       \exp[-\mathcal Z_N'(0;a)]=N E_{N,1}(a).}
\tag{T9}
\]

For \(N=2\), the product reduces to \(2\cosh\sqrt a\). Four direct
quadrature checks at \(a=0,1/4,2,9\) agree with \(-\log(2\cosh\sqrt a)\)
at 80-digit working precision. They use a local integral, an exactly
integrated algebraic leading tail, and an exponentially decaying
remainder; the quadrature does not sample numerical zero locations.
These are four additional numerical benchmarks, with the original 411
exact assertions unchanged. Results are in
\path{evidence/spectral_continuation_checks.json} under
\path{shifted_N2_product_benchmarks}.

This is a classical Hurwitz-type spectral deformation, with a
packet-specific explicit regularized determinant. It is useful because a
single shift reveals an entire pole ladder that collapses at the
unshifted boundary. No historical-priority claim is made for the
deformation or determinant identity.

\hypertarget{w13:source-comparison-and-bounded-search}{%
\section{Source comparison and bounded
search}\label{w13:source-comparison-and-bounded-search}}

The continuation proof uses the finite-order Hadamard product and the beta
and reflection identities. DLMF~\cite[\S\S5.5, 5.12 and 10.46]{w13:DLMF}
provides the special-function identities and identifies the seed as a
Mittag--Leffler function. The finite-order factorization theorem is also
summarized in Elkies's notes~\cite{w13:Elkies}. The normalization, zero counts,
complex branch gap and domination estimates needed here were proved in
Sections~\ref{w13:the-exponential-packet-and-its-exact-asymptotic}--\ref{w13:global-continuation-and-the-only-pole}.

Mellin subtraction and spectral regularization are established methods.
Voros~\cite[\S\S2.1--2.2]{w13:Voros2003}, with its published erratum~\cite{w13:Voros2004},
provides a related framework. The present proof checks the hypotheses for
this Mittag--Leffler seed directly and does not import a theorem about
Riemann zeros. The coefficient approach also has antecedents in the
hypergeometric zero spectra of Byrnes, Jiu, Moll and Vignat~\cite{w13:Byrnes2013}.

This comparison establishes methodological context, not priority for the
particular specialization. The archived research notes preserve the broader
search record. A complete historical review of Mittag--Leffler and
hyper-Bessel zero-zeta functions remains outside the scope of this chapter.

\hypertarget{w13:scope-and-remaining-questions}{%
\section{Scope and remaining
questions}\label{w13:scope-and-remaining-questions}}

The local proof establishes global continuation for the unweighted orbit
family and its nonnegative real shifts. A functional
equation is not supplied or presumed. The only-pole theorem concerns the
unshifted case; positive shifts have the full pole ladder in (T7). The
pole and trace-zero theorems follow from the exact positive-axis
exponential asymptotic, and do not imply an RH-type critical-line
property. Residue-weighted sums still require separate multiplicity and
convergence analysis. A historical comparison against all Mittag-Leffler
and hyper-Bessel zero-zeta literature remains open.

The evidence archive distinguishes exact identities, numerical checks and
previously corrected implementation failures. None of the open questions
listed above is assumed in the continuation proof.
\par
\hypertarget{w13:exact-sequence-polyphase-and-tap-laboratory}{%
\chapter[Sequence and polyphase laboratory]{Exact sequence, polyphase and tap
laboratory}\label{app:13:E}\label{w13:app:sequence}\label{w13:exact-sequence-polyphase-and-tap-laboratory}}

This appendix connects the nonlinear family to exact sequences and finite
filter algebra. Its reusable code implements finite calculations. The
analytic results are proved in Section~\ref{w13:ch:feedback} and
Appendix~\ref{w13:app:growth}. All mathematical
sequence indices begin at zero. All finite arrays are zero extended
beyond their displayed support. The catalog contains explicit candidates
for OEIS lookup. This appendix does not assert an OEIS accession or
historical priority for an unsearched row.

\hypertarget{w13:the-integer-polynomial-object}{%
\section{The integer polynomial
object}\label{w13:the-integer-polynomial-object}}

Write the unique odd formal solution as

\[
T_{q,r}(z)=\sum_{n\ge0}c_n(q,r)z^{2n+1}
          =\sum_{n\ge0}A_n(q,r)\frac{z^{2n+1}}{(2n+1)!}.
\]

The two coefficient systems are related by \(A_n=(2n+1)!c_n\). In
particular, \(A_n\) is the derivative of order \(2n+1\) at zero. The
coefficient \(c_n\), the derivative \(A_n\), and the full EGF sequence
\(a_m\) with \(a_{2n+1}=A_n, a_{2n}=0\) are different objects. None of
the code silently substitutes one for another.

The nonlinear differential equation gives the recurrence

\[
\boxed{
A_0=1,\qquad
A_n=\sum_{i=0}^{n-1}\binom{2n}{2i+1}
 q^{2i+1}r^{2(n-1-i)+1}A_i A_{n-1-i},\quad n\ge1.}
\]

\textbf{Proof.} Multiply the ordinary Taylor recurrence by \((2n+1)!\).
The factor attached to \(A_iA_j\), where \(i+j=n-1\), is
\((2n)!/[(2i+1)!(2j+1)!]=\binom{2n}{2i+1}\). This also proves the
recurrence directly in the EGF convention. \(\square\)

\textbf{Polynomial theorem.} For every \(n\), \(A_n\in\mathbb Z[q,r]\),
all its nonzero coefficients are positive integers, and
\(A_n(q,r)=A_n(r,q)\). Every monomial \(q^u r^v\) satisfies

\[
u,v\ge n,\qquad u\equiv v\equiv n\pmod2,\qquad u+v\le n(n+1).
\]

\textbf{Proof.} The recurrence is an induction using positive integer
binomial coefficients. Swapping \(q,r\) and replacing \(i\) by \(n-1-i\)
leaves the sum unchanged. If child indices are \(i,j\), their exponent
pairs receive the shifts \((2i+1,2j+1)\). The lower bounds follow from
\(i+j+1=n\). The two parities are the parity of \(i+j+1\), also \(n\).
For the degree bound, a recurrence term has total degree at most

\[
2n+i(i+1)+j(j+1)\le n(n+1),\qquad i+j=n-1,
\]

since \(i(i+1)+j(j+1)\) is largest at \((i,j)=(0,n-1)\) or its swap. The
base \(A_0=1\) satisfies every assertion. \(\square\)

The first four polynomials are

\[
\begin{aligned}
A_0={}&1,\\
A_1={}&2qr,\\
A_2={}&8q^2r^2(q^2+r^2),\\
A_3={}&q^3r^3\bigl[48(q^2+r^2)(q^4+r^4)+80q^2r^2\bigr].
\end{aligned}
\]

Consequently each integer pair \((q,r)\) gives an integer sequence for
all \(n\), independently of whether its formal Taylor series converges.
For example, the first values of \(A_n(1,2)\) are
\(1,4,160,35200,38041600\).

\hypertarget{w13:rational-feedback-banks-also-admit-integer-sequences}{%
\subsection{Rational feedback banks also admit integer
sequences}\label{w13:rational-feedback-banks-also-admit-integer-sequences}}

For rational channel tuples \((h_t,q_t,r_t)\), use

\[
F'(z)=1+\sum_t h_tF(q_tz)F(r_tz),\qquad F(0)=0.
\]

The preceding recurrence is summed over channels with the factor
\(h_t\). In the universal polynomial over the weights and contractions,
every term of \(A_n\) has weight degree exactly \(n\) and total
contraction degree at most \(n(n+1)\). The weight statement follows from
one new weight at each recurrence step and \(1+i+j=n\); the contraction
bound uses the same induction.

Let \(H\) be a common denominator for all channel weights, and \(D\) a
common denominator for all channel contractions. Then

\[
\boxed{B_n=H^nD^{n(n+1)}A_n\in\mathbb Z\quad\hbox{for all }n.}
\]

This is a proved normalization, even with signed rational weights. It is
usually not the smallest possible denominator clearing. The catalog
records both \(A_n\) and \(B_n\), and the exact multiplier, so that a
proposed sequence lookup can state its normalization honestly.

\hypertarget{w13:a-sharp-distinction-between-sequences-and-analytic-germs}{%
\section{A sharp distinction between sequences and analytic
germs}\label{w13:a-sharp-distinction-between-sequences-and-analytic-germs}}

The entire-function theorem uses \(0<q,r<1\). Specializations with large
positive integers produce valid formal and integer sequences but do not
necessarily produce analytic functions near zero.

\textbf{Zero-radius theorem.} If \(q>0\) and \(r>1\), the formal series
for \(T_{q,r}\) has radius of convergence zero. The same holds after
swapping the parameters.

\textbf{Proof.} Every coefficient is positive. In the ordinary
recurrence keep only the term \(i=0\). This gives

\[
c_n\ge\frac{q r^{2n-1}}{2n+1}c_{n-1}
\quad\Longrightarrow\quad
c_n\ge\frac{q^n r^{n^2}}{3\cdot5\cdots(2n+1)}.
\]

Since the denominator is at most \((2n+1)^n\),

\[
c_n^{1/(2n+1)}\ge
q^{n/(2n+1)}r^{n^2/(2n+1)}(2n+1)^{-n/(2n+1)}\longrightarrow\infty.
\]

The Cauchy--Hadamard criterion therefore gives radius zero. \(\square\)

More generally, a positive feedback bank with a channel satisfying
\(h>0,q>0,r>1\) has the same obstruction, replacing \(q^n\) by
\((hq)^n\). Positivity prevents cancellation. No conclusion of this form
is asserted for a bank with signed weights.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}P{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}P{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}P{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Parameters or bank
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
First five \(A_n\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Mathematical status
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\((1,1)\) & \(1\), \(2\), \(16\), \(272\), \(7936\) & Known tangent derivatives \\
\((0,1)\) & \(1\), \(0\), \(0\), \(0\), \(0\) & Known linear boundary \\
\((1,-1)\) & \(1\), \(-2\), \(16\), \(-272\), \(7936\) & Known hyperbolic tangent
derivatives \\
\((1,2)\) & \(1\), \(4\), \(160\), \(35200\), \(38041600\) & Integer sequence, radius
zero \\
\((1/2,1/2)\) & \(1\), \(1/2\), \(1/4\), \(1/8\), \(1/16\) & Known scaled hyperbolic sine \\
\((1/4,3/4)\) & \(1\), \(3/8\), \(45/256\), \(21465/262144\), \(39833775/1073741824\) &
Entire asymmetric family, order one \\
\end{longtable}

The complete catalog contains \textbf{18 rows}, each through \(n=12\):
three classical or degenerate integer anchors, eight positive integer
formal specializations, four rational contractions, one entire edge case
of infinite order, and two normalized feedback banks. Integer
integrality and rational clearing are established by the preceding
proofs, not merely inferred from the finite sample.

\hypertarget{w13:the-uncontracted-boundary-is-entire-of-infinite-order}{%
\subsection{The uncontracted boundary is entire of infinite
order}\label{w13:the-uncontracted-boundary-is-entire-of-infinite-order}}

\textbf{Boundary theorem.} For \(0<q<1\), the normalized formal solution
of

\[
T'(z)=1+T(qz)T(z),\qquad T(0)=0
\]

extends to an entire function of infinite order. The swapped boundary
has the same property.

\textbf{Proof of entire extension.} The tangent-coefficient majorant
gives an initial holomorphic germ. Suppose \(T\) is known on \(|z|<R\).
The function \(T(qz)\) is known on \(|z|<R/q\). On this larger disk
solve the linear ODE \(U'=1+T(qz)U\), \(U(0)=0\). Explicitly,

\[
U(z)=e^{B(z)}\int_0^z e^{-B(w)}\,dw,
\qquad B(z)=\int_0^zT(qw)\,dw.
\]

The integrals are path independent on the disk. Linear-ODE uniqueness
shows \(U=T\) on the previous disk, and there \(T(qz)\) equals the newly
extended function at \(qz\). Thus the same nonlinear equation holds on
the enlarged disk. Iterating \(R\mapsto R/q\) exhausts the plane.

\textbf{Proof of infinite order.} Positive coefficients imply
\(T(x)\ge x\) for \(x>0\) and \(M(x)=T(x)\). The logarithmic derivative
obeys

\[
\frac{d}{dx}\log T(x)=\frac1{T(x)}+T(qx)\ge qx.
\]

Integrating from one, with \(T(1)\ge1\), gives
\(T(x)\ge\exp(q(x^2-1)/2)\) for \(x\ge1\). For \(R\ge2/q\), integrate
the same logarithmic derivative over \([R/2,R]\). Since \(T(R/2)\ge1\),

\[
\boxed{
\log M(R)\ge\frac R2\exp\left(\frac{q^3R^2}{8}-\frac q2\right).}
\]

Therefore \(\log\log M(R)/\log R\to\infty\), which proves infinite
order. \(\square\)

For nonnegative parameters this gives a complete analytic/formal phase
chart:

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}P{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}P{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Parameter region
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Normalized solution
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(0<q,r<1\) & Entire, finite order defined by \(q^\rho+r^\rho=1\) \\
One parameter equals one, the other lies in \((0,1)\) & Entire, infinite
order \\
\(q=r=1\) & Tangent, meromorphic with its usual poles \\
\(q>0,r>0,\max(q,r)>1\) & Formal solution with radius zero \\
One parameter equals zero & Linear solution \(z\), regardless of the
other scale \\
\end{longtable}

The finite-order formula applies in the open contraction square. It does
not assign a finite order to the edge, where its defining scale equation
has no positive root.

\hypertarget{w13:exact-root-filter-sections}{%
\section{Exact root-filter
sections}\label{w13:exact-root-filter-sections}}

For an EGF \(G(z)=\sum_{m\ge0}a_m z^m/m!\), an integer base \(b\ge1\), a
residue \(0\le j<b\), and \(\omega=e^{2\pi i/b}\), define

\[
\boxed{
\mathcal P_{b,j}G(z)=\frac1b\sum_{k=0}^{b-1}\omega^{-jk}G(\omega^kz)
=\sum_{m\equiv j\,(b)}a_m\frac{z^m}{m!}.}
\]

This holds as a formal series and wherever the original series
converges. Indeed the coefficient multiplier is the geometric sum
\(b^{-1}\sum_{k=0}^{b-1}\omega^{k(m-j)}\), equal to one or zero
according to the residue. It proves all the projector identities

\[
\sum_{j=0}^{b-1}\mathcal P_{b,j}=I,\qquad
\mathcal P_{b,j}\mathcal P_{b,l}=\delta_{jl}\mathcal P_{b,j}.
\]

The full-position section and the decimated lane are distinct arrays. A
section keeps the original positions, inserting zeros outside the
residue. A lane \(x_j[n]=a_{bn+j}\) changes the index to \(n\).

For an \textbf{ordinary} generating function \(X(z)=\sum_ma_m z^m\),
define \(X_j(w)=\sum_na_{bn+j}w^n\). Then

\[
X(z)=\sum_{j=0}^{b-1}z^jX_j(z^b).
\]

For an EGF the corresponding exact reconstruction is

\[
G(z)=\sum_{j=0}^{b-1}z^j
 \sum_{n\ge0}\frac{a_{bn+j}}{(bn+j)!}(z^b)^n.
\]

One must retain \((bn+j)!\). Replacing it by \(n!\) gives a different
function. The root-filter section identity has no such factorial
ambiguity.

\hypertarget{w13:ordinary-taps-egf-multiplication-and-differentiation}{%
\section{Ordinary taps, EGF multiplication and
differentiation}\label{w13:ordinary-taps-egf-multiplication-and-differentiation}}

Let \(h_0,\ldots,h_{L-1}\) be a finite tap vector and let \(a_m=0\) for
\(m<0\). Ordinary taps form

\[
b_m=\sum_{t=0}^{L-1}h_ta_{m-t}.
\]

For OGFs this is multiplication by \(H(z)=\sum_th_tz^t\):
\(B(z)=H(z)X(z)\). For EGFs it is a sum of repeated zero-constant
antiderivatives:

\[
\boxed{B_{\rm EGF}(z)=\sum_{t=0}^{L-1}h_t I^tG(z),\qquad
IG(z)=\int_0^zG(w)\,dw.}
\]

\textbf{Proof.} The EGF of the delayed sequence is
\(\sum_{m\ge t}a_{m-t}z^m/m!=I^tG(z)\). Summing taps gives the formula.
Conversely, \(G^{(t)}\) has coefficient sequence \(a_{m+t}\), so
derivatives sample future coefficients and do not implement these past
delays. \(\square\)

For two EGFs \(G_a,G_h\), ordinary function multiplication instead gives
the \textbf{Hurwitz product}

\[
G_a(z)G_h(z)=\sum_m\left[
\sum_{t=0}^m\binom mt h_ta_{m-t}\right]\frac{z^m}{m!}.
\]

This is a binomial convolution. For example, with \(a_m=1\) and taps
\(h=(1,1)\), ordinary taps give \(b_2=2\), while the Hurwitz product
gives \(b_2=3\). This explicit negative control catches a common
normalization error.

\textbf{Intrinsic nonlinear feedback taps} are the parameters
\((h_t,q_t,r_t)\) inside \(F'=1+\sum_th_tF(q_tz)F(r_tz)\). They change
the function's defining equation and its derivative recurrence. Ordinary
FIR taps are a linear transformation of an already defined coefficient
sequence. Both are useful, but they operate on different objects. The
intrinsic-bank growth theorem is proved in Appendix~\ref{w13:app:growth}.

\hypertarget{w13:the-exact-finite-polyphase-tap-matrix}{%
\section{The exact finite polyphase tap
matrix}\label{w13:the-exact-finite-polyphase-tap-matrix}}

For an OGF sequence \(a_m\), define lanes \(x_l[n]=a_{bn+l}\) and
\(X_l(w)=\sum_nx_l[n]w^n\). Apply finite ordinary taps and obtain
\(y_j[n]=b_{bn+j}\). Then the exact matrix identity is

\[
\boxed{Y_j(w)=\sum_{l=0}^{b-1}H_{jl}(w)X_l(w),\qquad
H_{jl}(w)=\sum_{\substack{0\le t<L\\t+l\equiv j\,(b)}}
h_t w^{(t+l-j)/b}.}
\]

Every exponent is a nonnegative integer. It records the carry across
phase boundaries, rather than erasing it.

\textbf{Proof.} A term \(h_t a_{bn+j-t}\) is in phase \(l\) exactly when
\(t+l\equiv j\pmod b\). Write \(d=(t+l-j)/b\). That term is
\(h_t x_l[n-d]\), whose OGF is \(h_tw^dX_l(w)\) by zero extension.
Summing over taps and phases gives the matrix. \(\square\)

For two phases and two taps,

\[
\begin{pmatrix}Y_0\\Y_1\end{pmatrix}
=\begin{pmatrix}h_0&h_1w\\h_1&h_0\end{pmatrix}
\begin{pmatrix}X_0\\X_1\end{pmatrix}.
\]

The upper-right factor \(w\) is necessary: a delay from odd phase to
even phase crosses one block. A diagonal-only phase operation cannot
implement this filter. The code constructs the sparse matrix for any
finite base and tap vector and checks that recombination gives the full
direct convolution.

\hypertarget{w13:reuse-and-evidence}{%
\section{Reuse and evidence}\label{w13:reuse-and-evidence}}

We compute the odd derivatives, recover the coefficients, and compare
direct convolution with its polyphase decomposition. The supplement
gives the functions and the commands used in these calculations.
All core arithmetic is \texttt{fractions.Fraction} or integer
arithmetic. The phase and tap API applies to any finite rational
sequence, not just the special-function catalog.

The final completed run passed \textbf{8,038 exact assertions} and is
recorded in \path{evidence/family_lab_checks.json}. Its scope
includes:

\begin{itemize}
\tightlist
\item
  18 catalog rows through \(A_{12}\), independently compared with dense
  formal Picard iteration through degree 25.
\item
  Bivariate polynomials through \(A_8\), with 540 nonzero monomials
  checked for integer positivity, symmetry, parity and the degree bound.
\item
  Tangent coefficients independently obtained by division of sine and
  cosine, plus hyperbolic tangent, scaled hyperbolic sine and linear anchors.
\item
  Root-filter multipliers reduced exactly in cyclotomic fields for bases
  one through seven and indices zero through 31.
\item
  Direct FIR convolution compared with phase-matrix convolution for 26
  input lengths, seven bases and four tap vectors, including signed
  rational taps.
\item
  The antiderivative interpretation of EGF taps and the factorial
  conversion of Hurwitz products, independently compared with ordinary
  Taylor products.
\item
  Negative controls for omitted phase carries, aliasing lanes by
  concatenation, silent truncation, derivative/delay confusion and
  Hurwitz/FIR confusion.
\end{itemize}

The bounded checks validate the implemented paths in the recorded
ranges. The universal polynomial, degree, clearing, root-filter and
phase-matrix statements follow from the proofs above. Entire continuation and growth order require the analytic proofs, not these
finite checks. Historical identification of a catalog row requires a
separate literature comparison.

\path{evidence/family_lab_checks.json} records software version,
code hashes, exact arithmetic, bounds, category counts and run time. It
reports no failed assertion in this run. Independent audit identified
two API input-validation defects: a fractional residue was accepted by
the section operator, and an empty phase matrix accepted base zero. Both
are now rejected and have passing regression checks. These defects
affected invalid inputs, not the displayed identities. A draft prose
example initially transcribed \(A_3(1,2)\) and \(A_4(1,2)\) incorrectly;
the exact catalog comparison exposed the mismatch and corrected them to
\(35200\) and \(38041600\). The code result did not change. Larger
numerical evidence is unnecessary for these algebraic identities; an
independent mathematical audit should examine the reductions.
\par
\hypertarget{w13:v11-coupled_growth_full-coupled-contraction-functions-and-their-perron-growth-law}{%
\chapter[Coupled growth and Perron type]{Coupled contraction functions and their Perron growth
law}\label{app:13:F}\label{w13:app:coupled-growth}\label{w13:v11-coupled_growth_full-coupled-contraction-functions-and-their-perron-growth-law}}

\hypertarget{w13:v11-coupled_growth_full-definition-and-exact-coefficient-construction}{%
\section{Definition and exact coefficient
construction}\label{w13:v11-coupled_growth_full-definition-and-exact-coefficient-construction}}

Fix real parameters

\[
0<q,r,a,b<1.
\]

Consider the normalized pair

\[
\boxed{\begin{aligned}
U'(z)&=1+U(qz)V(rz),\\
V'(z)&=1+U(az)V(bz),\\
U(0)&=V(0)=0.
\end{aligned}}
\]

\textbf{Theorem F.1.} There is a unique pair of entire solutions. Both
functions are odd and have strictly positive coefficients at every odd
degree. Write

\[
U(z)=\sum_{n\ge0}u_nz^{2n+1},\qquad
V(z)=\sum_{n\ge0}v_nz^{2n+1}.
\]

Then \(u_0=v_0=1\), and, for \(n\ge1\),

\[
\begin{aligned}
u_n&=\frac1{2n+1}\sum_{i=0}^{n-1}
 q^{2i+1}r^{2(n-1-i)+1}u_i v_{n-1-i},\\
v_n&=\frac1{2n+1}\sum_{i=0}^{n-1}
 a^{2i+1}b^{2(n-1-i)+1}u_i v_{n-1-i}.
\end{aligned}
\]

\textbf{Proof.} Comparing successive coefficients in the differential
equations determines the coefficient of degree \(k+1\) from coefficients
of degrees at most \(k\). Thus the formal pair is unique. The displayed
recurrence constructs an odd formal pair satisfying both equations.
Formal uniqueness excludes any additional even coefficients. Strict
positivity follows by induction.

The elementary bounds

\[
0<u_n\le2^{-n},\qquad 0<v_n\le2^{-n}
\]

hold by simultaneous induction. If they hold below \(n\), each product
in either recurrence is at most \(2^{-(n-1)}\), and there are \(n\)
products. The resulting bound is \(n2^{-(n-1)}/(2n+1)<2^{-n}\). Hence
the two series converge on \(|z|<\sqrt2\), and define a holomorphic
solution there.

Put \(Q=\max(q,r,a,b)<1\). If the pair is already defined on \(|z|<R\),
then

\[
\int_0^z[1+U(qw)V(rw)]\,dw,\qquad
\int_0^z[1+U(aw)V(bw)]\,dw
\]

define holomorphic extensions on \(|z|<R/Q\). The integrands are
holomorphic on that disk. On the old disk the new functions agree with
the old pair because their derivatives and values at zero agree. On the
larger disk, every contracted argument still lies in the old disk, so
the extensions satisfy the same equations. Iterating exhausts the
complex plane. Any other entire solution agrees with the unique germ and
therefore everywhere. \(\square\)

In particular,

\[
\begin{aligned}
U(z)&=z+\frac{qr}{3}z^3
 +\frac{qr(qr\,q^2+ab\,r^2)}{15}z^5+O(z^7),\\
V(z)&=z+\frac{ab}{3}z^3
 +\frac{ab(qr\,a^2+ab\,b^2)}{15}z^5+O(z^7).
\end{aligned}
\]

The factorial coefficients \(A_n=(2n+1)!u_n\) and \(B_n=(2n+1)!v_n\)
satisfy

\[
\begin{aligned}
A_n&=\sum_{i=0}^{n-1}\binom{2n}{2i+1}
 q^{2i+1}r^{2(n-1-i)+1}A_iB_{n-1-i},\\
B_n&=\sum_{i=0}^{n-1}\binom{2n}{2i+1}
 a^{2i+1}b^{2(n-1-i)+1}A_iB_{n-1-i}.
\end{aligned}
\]

Thus \(A_n,B_n\) are polynomials with nonnegative integer coefficients
in the four scales. These formulas are exact algebraic constructions.
Finite checks of them do not replace the analytic proof.

\hypertarget{w13:v11-coupled_growth_full-the-characteristic-exponent-and-its-positive-vector}{%
\section{The characteristic exponent and its positive
vector}\label{w13:v11-coupled_growth_full-the-characteristic-exponent-and-its-positive-vector}}

For \(s>0\), let

\[
P(s)=\begin{pmatrix}q^s&r^s\\a^s&b^s\end{pmatrix}.
\]

There is a unique \(\rho>0\) with

\[
\boxed{(1-q^\rho)(1-b^\rho)=(ar)^\rho.}
\]

Indeed, the left side strictly increases continuously from zero to one,
while the right side strictly decreases continuously from one to zero.
This equation is precisely \(\det(I-P(\rho))=0\). Define

\[
\widetilde w=(r^\rho,1-q^\rho)^T,
\qquad
w=\frac{\widetilde w}{\max(r^\rho,1-q^\rho)}.
\]

Both coordinates of \(w\) are positive, \(\max(w_1,w_2)=1\), and direct
multiplication gives

\[
P(\rho)w=w.
\]

The other eigenvalue is \(q^\rho+b^\rho-1\), whose absolute value is
strictly less than one. Consequently

\[
\boxed{\operatorname{spr}P(\rho)=1.}
\]

Conversely, a positive matrix of this form having spectral radius one
has eigenvalue one and satisfies the determinant equation. This proves
the proposed spectral characterization without requiring a numerical
eigensolver. A positive left eigenvector is

\[
\ell=(a^\rho,1-q^\rho)^T,\qquad \ell^TP(\rho)=\ell^T.
\]

The notation \(w\) for the growth vector is deliberately different from
\(v_n\), the coefficients of \(V\).

\hypertarget{w13:v11-coupled_growth_full-exact-order-and-explicit-positive-type-bounds}{%
\section{Exact order and explicit positive type
bounds}\label{w13:v11-coupled_growth_full-exact-order-and-explicit-positive-type-bounds}}

For \(R>0\), positivity gives

\[
M_U(R)=\max_{|z|=R}|U(z)|=U(R),\qquad
M_V(R)=V(R).
\]

Set \(F_1=U\), \(F_2=V\), and \(H_i(R)=\log F_i(R)\). Since
\(F_i(R)\ge R\), these logarithms are positive for \(R>1\). The type
convention used here is

\[
\underline\tau_i=\liminf_{R\to\infty}\frac{\log M_{F_i}(R)}{R^\rho},
\qquad
\overline\tau_i=\limsup_{R\to\infty}\frac{\log M_{F_i}(R)}{R^\rho}.
\]

\textbf{Theorem F.2.} Both functions have order \(\rho\), positive lower
type and finite upper type. More precisely, the explicit constants below
satisfy

\[
0<c_-w_i\le\underline\tau_i\le\overline\tau_i\le c_+w_i<\infty,
\qquad i=1,2.
\]

Moreover,

\[
\lim_{R\to\infty}\frac{\log\log M_{F_i}(R)}{\log R}=\rho.
\]

This radial exponent limit is stronger than the limsup used to define
order. It does not assert that either type has a limit or that growth is
uniform in the angular variable.

\hypertarget{w13:v11-coupled_growth_full-explicit-lower-comparison}{%
\subsection{Explicit lower
comparison}\label{w13:v11-coupled_growth_full-explicit-lower-comparison}}

Let

\[
m=\min(q,r,a,b),\qquad Q=\max(q,r,a,b),
\]

\[
C=\frac{Q}{1-Q},\qquad B=1+\frac2m,
\qquad c_-=\frac{\log2}{(B+C)^\rho}.
\]

We prove the stronger statement

\[
\boxed{H_i(R)\ge c_-w_i(R+C)^\rho\quad(R\ge2,\ i=1,2).}
\]

On \(2\le R\le B\), its right side is at most \(\log2\), because
\(w_i\le1\), whereas \(H_i(R)\ge\log R\ge\log2\).

For the first equation, integrate only over the final unit interval to
obtain, when \(R\ge B\),

\[
U(R)\ge\int_{R-1}^R U(qt)V(rt)\,dt
\ge U(q(R-1))V(r(R-1)).
\]

The second equation gives the same inequality with \((q,r)\) replaced by
\((a,b)\) and \(U(R)\) replaced by \(V(R)\). All four child radii are at
least two. Every scale \(p\in\{q,r,a,b\}\) satisfies

\[
p(R-1)+C\ge p(R+C),
\]

because \((1-p)C\ge p\). If the comparison already holds at the child
radii, then

\[
\begin{aligned}
H_1(R)&\ge c_-\{w_1[q(R-1)+C]^\rho
                     +w_2[r(R-1)+C]^\rho\}\\
&\ge c_-(q^\rho w_1+r^\rho w_2)(R+C)^\rho
=c_-w_1(R+C)^\rho.
\end{aligned}
\]

The second row of \(P(\rho)w=w\) proves the second component in exactly
the same way.

For a formal propagation, put

\[
d=(1-Q)B+Q>0.
\]

Every child of \(R\ge B\) is at most \(Q(R-1)\le R-d\). Simultaneous
induction over the intervals \([B+kd,B+(k+1)d]\), starting with the
established seed interval, therefore proves both comparisons for every
\(R\ge2\). Continuity handles shared endpoints. The argument uses only
monotonicity of positive powers and works unchanged when \(0<\rho<1\).

\hypertarget{w13:v11-coupled_growth_full-explicit-upper-comparison}{%
\subsection{Explicit upper
comparison}\label{w13:v11-coupled_growth_full-explicit-upper-comparison}}

Set

\[
\Delta=\log(1/m),\qquad
D=\max\left(\log\frac1{qr},\log\frac1{ab}\right)+\log2.
\]

Choose any integer \(N\ge0\) satisfying \(Q^{-N}\ge3/m\), and define

\[
W_N=(2^{N+1}-1)\log2
 +(2^{N+1}-N-2)\log(1/Q),
\]

\[
S=W_N+1+\Delta+D,\qquad
c_+=\frac{e^{-\rho}S}{\min(w_1,w_2)}.
\]

These constants require only the parameters and the uniquely defined
root \(\rho\). They require no evaluation of an unknown solution.

To bound a seed interval, the coefficient majorant from Theorem F.1 gives
\(F_i(1)\le2\). Put \(R_k=Q^{-k}\), \(Z_0=2\), and

\[
Z_k=Q^{-k}(1+Z_{k-1}^2).
\]

Monotonicity of the positive functions and the integral equations give
\(F_i(R_k)\le Z_k\) simultaneously. As \(Z_k\ge1\),

\[
\log Z_k\le k\log(1/Q)+\log2+2\log Z_{k-1}.
\]

Summing this elementary recurrence gives \(\log Z_N\le W_N\). Therefore
\(H_i(e^t)\le W_N\) throughout \(1\le t\le1+\Delta\), since
\(e^t\le e/m<3/m\le R_N\).

Now let

\[
G_i(t)=H_i(e^t)+t+D.
\]

For \(t\ge1+\Delta\), all child radii are at least \(e\), so their
function values are at least one. The full integral gives

\[
H_1(e^t)\le t+\log2
 +H_1(e^{t-\log(1/q)})+H_2(e^{t-\log(1/r)}).
\]

The definition of \(D\) converts this into

\[
G_1(t)\le G_1(t-\log(1/q))+G_2(t-\log(1/r)).
\]

Similarly,

\[
G_2(t)\le G_1(t-\log(1/a))+G_2(t-\log(1/b)).
\]

On the seed interval, \(G_i(t)\le S\le c_+w_i e^{\rho t}\). The Perron
equation propagates this comparison: substituting the bounds at the
children in the first inequality gives
\(c_+e^{\rho t}(q^\rho w_1+r^\rho w_2)=c_+w_1e^{\rho t}\), and the
second row works likewise. All logarithmic delays belong to
\([\log(1/Q),\Delta]\). Induction in intervals of length
\(\log(1/Q)>0\), after the seed interval, therefore proves

\[
\boxed{H_i(R)\le c_+w_iR^\rho-\log R-D\quad(R\ge e).}
\]

The lower and upper comparisons imply the asserted positive, finite
types. Taking logarithms of these bounds for sufficiently large \(R\)
gives the claimed radial exponent limits and hence exact orders.
\(\square\)

\hypertarget{w13:v11-coupled_growth_full-the-two-type-vectors-have-exactly-the-perron-proportions}{%
\section{The two type vectors have exactly the Perron
proportions}\label{w13:v11-coupled_growth_full-the-two-type-vectors-have-exactly-the-perron-proportions}}

The explicit constants above are conservative. There is nevertheless an
exact statement about the relative types of the two components.

\textbf{Theorem F.3.} There exist positive finite constants
\(\underline\tau\le\overline\tau\) such that

\[
\boxed{\begin{aligned}
(\underline\tau_1,\underline\tau_2)^T&=\underline\tau\,w,\\
(\overline\tau_1,\overline\tau_2)^T&=\overline\tau\,w.
\end{aligned}}
\]

In particular,

\[
\frac{\underline\tau_1}{\underline\tau_2}
=\frac{\overline\tau_1}{\overline\tau_2}
=\frac{r^\rho}{1-q^\rho}
=\frac{1-b^\rho}{a^\rho}.
\]

Either both ordinary type limits exist or neither does. When they exist,
their vector is a positive multiple of \(w\).

\textbf{Proof.} Use the final-unit integral inequality from the lower
proof and divide by \(R^\rho\). Taking the liminf gives

\[
\underline t\ge P(\rho)\underline t,
\qquad
\underline t=(\underline\tau_1,\underline\tau_2)^T.
\]

Here \(p(R-1)\) tends to infinity continuously and
\([p(R-1)]^\rho/R^\rho\to p^\rho\), which justifies each scaled liminf.
The liminf of a sum is at least the sum of the liminfs. All quantities
are positive and finite by Theorem F.2.

The full-integral inequality

\[
H_1(R)\le\log R+\log2+H_1(qR)+H_2(rR)
\]

and its second-row counterpart imply, on taking the limsup,

\[
\overline t\le P(\rho)\overline t.
\]

The terms \((\log R+\log2)/R^\rho\) vanish. Dotting either componentwise
inequality with the strictly positive left eigenvector \(\ell\) from
Section~\ref{w13:v11-coupled_growth_full-the-characteristic-exponent-and-its-positive-vector} shows that its nonnegative difference vector has zero positive
weighted sum. Every coordinate of that difference is therefore zero.
Thus both type vectors are fixed by \(P(\rho)\). Its eigenvalue-one
space is one dimensional, so each is a positive multiple of \(w\).

If one component has an ordinary type limit, its lower and upper types
are equal. Because that coordinate of \(w\) is positive, this forces
\(\underline\tau=\overline\tau\), and the other component also has a
type limit. \(\square\)

This theorem does not assert a limit for \(\log U(R)/\log V(R)\) when
type oscillations persist. It also does not identify the scalar values
of either type or prove their equality.

\hypertarget{w13:v11-coupled_growth_full-reductions-a-worked-unequal-pair-and-parameter-structure}{%
\section{Reductions, a worked unequal pair, and parameter
structure}\label{w13:v11-coupled_growth_full-reductions-a-worked-unequal-pair-and-parameter-structure}}

\textbf{Exact scalar reduction.} The components coincide if and only if
the unordered pairs of scales coincide:

\[
U=V\quad\Longleftrightarrow\quad\{q,r\}=\{a,b\}.
\]

For sufficiency, the scalar solution \(T_{q,r}\) from
\path{routes/asymmetric_dilation.md} makes \((T_{q,r},T_{q,r})\)
solve the coupled equations. Theorem F.1 gives uniqueness. For necessity,
equality at degree three gives \(qr=ab=p>0\). Equality at degree five
then gives \(q^2+r^2=a^2+b^2\). The two positive unordered pairs have
the same product and the same sum \(\sqrt{q^2+r^2+2p}\), so they
coincide. This characterizes equality of the normalized components. A
stronger assertion about all possible changes of variables requires its
own nonreduction theorem.

On either scalar reduction locus, the characteristic equation is
equivalent to \(q^\rho+r^\rho=1\), recovering the scalar order theorem.
At \(q=r=a=b=1/2\),

\[
U(z)=V(z)=\sqrt2\sinh(z/\sqrt2),\qquad \rho=1.
\]

\textbf{A genuinely unequal order-one pair.} Set

\[
(q,r,a,b)=\left(\frac15,\frac25,\frac35,\frac7{10}\right).
\]

The determinant identity at \(\rho=1\) is
\((1-1/5)(1-7/10)=(3/5)(2/5)=6/25\). Thus the exact order is one, and

\[
w=(1/2,1)^T.
\]

The first terms are

\[
\begin{aligned}
U(z)&=z+\frac2{75}z^3+\frac{88}{234375}z^5
 +\frac{18814}{8544921875}z^7+O(z^9),\\
V(z)&=z+\frac7{50}z^3+\frac{8211}{1250000}z^5
 +\frac{85664601}{625000000000}z^7+O(z^9).
\end{aligned}
\]

Both lower and upper exponential types of \(V\) are exactly twice the
corresponding types of \(U\). The row sums of \(P(1)\) are \(3/5\) and
\(13/10\). Consequently neither an unweighted average row condition nor
the maximum of the two scalar row orders yields this example's coupled
order. The positive eigenvector accounts for the exchange of growth
between the components.

For this example the elementary lower constants are \(m=1/5\),
\(Q=7/10\), \(C=7/3\), \(B=11\), and \(c_-=3\log2/40\). Hence, for every
\(R\ge2\),

\[
\log U(R)\ge\frac{3\log2}{80}\left(R+\frac73\right),\qquad
\log V(R)\ge\frac{3\log2}{40}\left(R+\frac73\right).
\]

\textbf{Dependence of the order on the scales.} The determinant equation
shows that the order depends on the self scales \(q,b\) and the product
\(ar\) of the two cross scales. Changing \(a\) and \(r\) while keeping
their product fixed leaves the order fixed, provided both remain in
\((0,1)\). The Perron vector and the normalized functions generally
change.

For any prescribed \(s>0\) and any \(q,r\in(0,1)\), choices satisfying

\[
a^s r^s=(1-q^s)(1-b^s),\qquad 0<a,b<1,
\]

lie on the order-\(s\) surface. For instance, one may select \(q,r,b\)
with \((1-q^s)(1-b^s)<r^s\), then define

\[
a=\frac{[(1-q^s)(1-b^s)]^{1/s}}{r}.
\]

This constructs exact order surfaces without fitting growth from
truncated series.

\par
\hypertarget{w13:v11-coupled_inverse_full-when-the-pair-reduces-and-when-its-parameters-are-intrinsic}{%
\chapter[Reduction and intrinsic parameters]{When the pair reduces, and when its parameters are
intrinsic}\label{app:13:G}\label{w13:app:coupled-inverse}\label{w13:v11-coupled_inverse_full-when-the-pair-reduces-and-when-its-parameters-are-intrinsic}}

Throughout, \(q,r,a,b\in(0,1)\). Let the normalized coupled solution be

\[
U'=1+U(qz)V(rz),\qquad V'=1+U(az)V(bz),\qquad U(0)=V(0)=0.
\]

Write \(U(z)=z+u_1z^3+u_2z^5+u_3z^7+\cdots\) and
\(V(z)=z+v_1z^3+v_2z^5+v_3z^7+\cdots\). Put \(p=qr\), \(k=ab\).
Coefficient matching gives

\[
u_1=\frac p3,\qquad v_1=\frac k3,
\] \[
u_2=\frac p{15}(p q^2+k r^2),\qquad
v_2=\frac k{15}(p a^2+k b^2),
\] \[
u_3=\frac p7(q^4u_2+p^2u_1v_1+r^4v_2),\qquad
v_3=\frac k7(a^4u_2+k^2u_1v_1+b^4v_2).
\]

Define the fifth-order separation quantity

\[
\boxed{D=k^2u_2-p^2v_2
=\frac{pk ar}{15}(q^2-b^2)(qb-ar).}
\]

This factorization will distinguish equality of normalized functions up
to amplitude and argument rescaling from a change of coordinates in
their defining functional differential operator. These are different
equivalence relations.

\hypertarget{w13:v11-coupled_inverse_full-exact-classification-of-component-rescaling}{%
\section{Exact classification of component
rescaling}\label{w13:v11-coupled_inverse_full-exact-classification-of-component-rescaling}}

\textbf{Theorem G.1.} The following statements are equivalent:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  There are nonzero complex constants \(A,B\) such that \(V(z)=A U(Bz)\)
  for every complex \(z\).
\item
  \(D=0\).
\item
  \(q=b\) or \(qb=ar\).
\end{enumerate}

If these conditions hold, put \(s=\sqrt{k/p}>0\), and let \(T_{x,y}\)
denote the normalized scalar solution \(T'=1+T(xz)T(yz)\), \(T(0)=0\).
Then

\[
\boxed{
U(z)=\sqrt{s}\,T_{q,sr}(z/\sqrt{s}),\qquad
V(z)=s^{-1/2}T_{q,sr}(\sqrt{s}\,z).
}
\]

The effective scales belong to \((0,1)\): if \(q=b\), then
\(sr=\sqrt{ar}\), and if \(qb=ar\), then \(s=b/r\) and \(sr=b\).

\textbf{Proof.} Normalization gives \(AB=1\). Comparing cubic
coefficients gives \(B^2=k/p\), and comparing fifth coefficients gives
\(v_2=(k/p)^2u_2\). Thus component rescaling implies \(D=0\), even when
complex rescalings are allowed. The displayed factorization, strict
positivity, and \(q,b>0\) show that \(D=0\) is equivalent to \(q=b\) or
\(qb=ar\).

For the converse define the displayed pair using \(T=T_{q,sr}\). Direct
differentiation gives

\[
U'(z)=1+T(qz/\sqrt{s})T(r\sqrt{s}\,z)
=1+U(qz)V(rz).
\]

The second equation reduces to equality of the unordered pairs of
arguments

\[
\{q\sqrt{s},\;s^{3/2}r\}
=\{a/\sqrt{s},\;b\sqrt{s}\}.
\]

When \(qb=ar\), one has \(a=sq\) and \(b=sr\), giving equality in the
displayed order. When \(q=b\), one has \(a=s^2r\), giving equality after
interchanging the factors. The pair also has the required initial values
and derivatives. Uniqueness of the formal coefficient recursion
identifies it with the coupled solution. Finally, \(V(z)=s^{-1}U(sz)\),
proving rescaling.

The positive parameter domain therefore contains two explicit reduction
surfaces. Outside them the two component functions cannot be obtained
from one another by amplitude and argument rescaling. This statement
does not exclude every representation using previously known functions.

\hypertarget{w13:v11-coupled_inverse_full-seven-derivatives-recover-all-four-ordered-scales-away-from-reduction}{%
\section{Derivatives through order seven recover the scales}\label{w13:v11-coupled_inverse_full-seven-derivatives-recover-all-four-ordered-scales-away-from-reduction}}

\textbf{Theorem G.2.} If \(D\ne0\), the six coefficients
\((u_1,v_1,u_2,v_2,u_3,v_3)\) uniquely determine the ordered tuple
\((q,r,a,b)\) within \((0,1)^4\). Consequently, equality of the two
labeled normalized germs implies equality of these parameters in this
regime.

\textbf{Proof.} First recover \(p=3u_1\), \(k=3v_1\). If \(x=q^2\), then
\(r^2=p^2/x\), and the equation for \(u_2\) gives

\[
p x^2-\frac{15u_2}{p}x+kp^2=0.
\]

This leaves at most two positive candidates. If there are two distinct
positive roots \(x,x'\), their product is \(xx'=kp\). The corresponding
seventh-coefficient values differ by

\[
u_3(x)-u_3(x')
=\frac p7(x^2-x'^2)
\left(u_2-\frac{p^2}{k^2}v_2\right)
=\frac{pD}{7k^2}(x^2-x'^2).
\]

The difference is nonzero because \(D\ne0\) and the distinct positive
roots have distinct squares. Thus \(u_3\) selects the unique root
\(q^2\), giving \(q=\sqrt{x}>0\) and \(r=p/q\). A repeated quadratic
root already gives a unique value and requires no selection.

Likewise \(y=a^2\) obeys

\[
p y^2-\frac{15v_2}{k}y+k^3=0,
\]

with root product \(yy'=k^3/p\). The two candidate seventh coefficients
have difference

\[
v_3(y)-v_3(y')
=\frac k7(y^2-y'^2)
\left(u_2-\frac{p^2}{k^2}v_2\right)
=\frac{D}{7k}(y^2-y'^2),
\]

which is again nonzero for distinct positive candidates. Recover
\(a=\sqrt{y}\) and \(b=k/a\). All selections must also respect the
contraction domain. Since the supplied coefficients arise from an
admissible pair, at least one admissible selection exists. The preceding
differences give uniqueness.

This is an exact-data inverse theorem. The displayed differences become
small as \(D\to0\), so the argument does not supply a uniform stable
inverse near the reduction surfaces. It also does not identify unlabeled
components without the additional component-permutation equivalence.

\hypertarget{w13:v11-coupled_inverse_full-a-worked-pair-with-exact-order-one}{%
\section{A worked pair with exact order
one}\label{w13:v11-coupled_inverse_full-a-worked-pair-with-exact-order-one}}

Take

\[
(q,r,a,b)=\left(\frac15,\frac25,\frac35,\frac7{10}\right),\qquad
p=\frac2{25},\quad k=\frac{21}{50}.
\]

At \(\rho=1\), the characteristic matrix has positive eigenvector
\((1/2,1)^T\) with eigenvalue one. Its other eigenvalue is \(-1/10\).
The growth theorem therefore gives exact order one for both components.
Here \(q\ne b\) and \(qb\ne ar\), so \(D\ne0\). The pair is outside both
reduction surfaces and its four labeled parameters are recoverable from
the coefficients through degree seven.

\par
\hypertarget{w13:v11-coupled_structure_full-constant-linear-coordinates-and-coupled-dilation}{%
\chapter[Constant linear coordinates]{Constant linear coordinates and coupled
dilation}\label{app:13:H}\label{w13:app:coupled-structure}\label{w13:v11-coupled_structure_full-constant-linear-coordinates-and-coupled-dilation}}

\hypertarget{w13:v11-coupled_structure_full-exact-meaning-of-decoupling}{%
\section{Exact meaning of
decoupling}\label{w13:v11-coupled_structure_full-exact-meaning-of-decoupling}}

Let \(q,r,a,b>0\), with contraction \(<1\) imposed when discussing the
normalized entire solution. For an arbitrary analytic vector input
\(X=(u,v)\) with \(u(0)=v(0)=0\), define the functional vector field

\[
\mathcal F[X](z)=
\begin{pmatrix}1+u(qz)v(rz)\\1+u(az)v(bz)\end{pmatrix}.
\tag{S1}
\]

A nonzero constant row \(c=(c_1,c_2)\in\mathbb C^2\) is an
\textbf{autonomous scalar projection} if some scalar functional
\(\mathcal H\) satisfies

\[
c\mathcal F[X]=\mathcal H[cX]
\quad\text{for every such analytic input }X.
\tag{S2}
\]

The functional \(\mathcal H\) may use the whole scalar input. Thus this
definition allows any scalar dilation equation, not only a prescribed
quadratic ansatz. Equality (S2) means that two vector inputs with the
same scalar projection have the same projected vector field. It is an
identity of functional differential operators. It does not assert an
identity only along the distinguished normalized solution.

A constant invertible change \(W=PX\) completely decouples the operator
if both rows of \(P\) are autonomous scalar projections. No assumption
about the form of their scalar functionals is needed.

\hypertarget{w13:v11-coupled_structure_full-classification-of-autonomous-linear-projections}{%
\section{Classification of autonomous linear
projections}\label{w13:v11-coupled_structure_full-classification-of-autonomous-linear-projections}}

\textbf{Theorem H.1.} For positive nonzero scales, a nonzero row \(c\)
satisfies (S2) if and only if

\[
q=a,\qquad r=b,\qquad c=\gamma(1,-1),\qquad\gamma\ne0.
\tag{S3}
\]

In that exceptional case the projected vector field is identically zero.
Consequently, no invertible constant linear change completely decouples
(S1), including when some or all scales coincide. If \((q,r)\ne(a,b)\),
there is not even one nonzero autonomous scalar projection. Four
pairwise distinct contraction scales are a special case of this stronger
result.

\textbf{Proof.} Subtract the constant forcing. Define

\[
Q_c[u,v](z)=c_1u(qz)v(rz)+c_2u(az)v(bz).
\]

If (S2) holds, \(Q_c\) is constant on every fiber of
\((u,v)\mapsto c_1u+c_2v\). Fix \(z_0\ne0\). Polynomial interpolation
gives a scalar polynomial \(f\) with \(f(0)=0\) and \(f(sz_0)=1\) at
every distinct scale \(s\in\{q,r,a,b\}\). For inputs \(u=xf,v=yf\),
where \(x,y\in\mathbb C\),

\[
Q_c[xf,yf](z_0)=(c_1+c_2)xy.
\tag{S4}
\]

It must depend only on \(c_1x+c_2y\). If \(c_1+c_2\ne0\),
differentiating the polynomial \(xy\) along the fiber direction
\((c_2,-c_1)\) would give

\[
c_2y-c_1x=0\quad\text{for every }x,y,
\]

which forces \(c=0\), a contradiction. Therefore \(c_2=-c_1\), and
scaling the row reduces the question to \(c=(1,-1)\).

For this row, put \(u=w+g,v=g\). This input and \((w,0)\) have the same
projection \(w\). The second input has \(Q_c[w,0]=0\), so autonomy
forces

\[
w(qz)g(rz)-w(az)g(bz)
+g(qz)g(rz)-g(az)g(bz)=0
\tag{S5}
\]

for all zero-constant analytic \(w,g\). Setting \(w=0\) and subtracting
that instance of (S5) leaves

\[
w(qz)g(rz)=w(az)g(bz).
\tag{S6}
\]

Taking successively \((w,g)=(z,z),(z^2,z),(z,z^2)\) yields \(qr=ab\),
\(q^2r=a^2b\), and \(qr^2=ab^2\). Nonzero scales then give \(q=a\) and
\(r=b\). Conversely these equalities make the two components of (S1)
identical on every input, so \((1,-1)\mathcal F[X]=0\). The only
possible autonomous rows therefore span a one-dimensional space, which
cannot be the two rows of an invertible matrix. \(\square\)

The same proof works on odd analytic inputs for positive scales: choose
\(f(z)=z p(z^2)\) by interpolation at the distinct positive scale
squares, and use \((z,z),(z^3,z),(z,z^3)\) in (S6). Positivity then
resolves the equalities of squares. The theorem does not depend on
allowing even inputs.

\hypertarget{w13:v11-coupled_structure_full-tensor-explanation-for-four-distinct-scales}{%
\section{Tensor explanation for four distinct
scales}\label{w13:v11-coupled_structure_full-tensor-explanation-for-four-distinct-scales}}

The preceding proof also makes a coordinate invariant obstruction
explicit. Under an invertible state change, write the original
coordinates as \(u=\ell_1(W),v=\ell_2(W)\), where \(\ell_1,\ell_2\) are
independent linear forms. At the pair of distinct nodes \((qz,rz)\), the
first quadratic term has bilinear coefficient

\[
B=\ell_1\otimes\ell_2.
\]

It has rank one, but is not symmetric:
\(B-B^{\mathsf T}=\ell_1\wedge\ell_2\ne0\). At four distinct nonzero
nodes, polynomial interpolation lets their vector values vary
independently, so terms supported at \((az,bz)\) cannot cancel this
coefficient. A scalar autonomous channel at the same node pair would
require \(B=\kappa\ell\otimes\ell\), a symmetric rank-one tensor, after
projecting the output onto that channel. For any output row with a
nonzero coefficient on this term, the alternating part remains nonzero.
The other node pair gives the same obstruction if the first output
coefficient vanishes.

This is not a rank-only argument: the tensor \(\ell_1\otimes\ell_2\)
already has rank one. Its nonzero alternating part is the decisive
invariant at distinct nodes. When the nodes of a product coincide, the
symmetric quadratic form \(uv\) has matrix

\[
\begin{pmatrix}0&1/2\\1/2&0\end{pmatrix},
\]

of rank two, whereas a square of one linear coordinate has rank one.
Rank is then the appropriate obstruction. The fiber proof in Theorem H.1
handles node coincidences and cancellations without mixing these two
cases.

\hypertarget{w13:v11-coupled_structure_full-particular-solutions-and-degenerate-parameters}{%
\section{Particular solutions and degenerate
parameters}\label{w13:v11-coupled_structure_full-particular-solutions-and-degenerate-parameters}}

Theorem H.1 is an operator statement. It does not exclude coincident
components for particular initial data, algebraic relations along a
solution, elimination into a scalar equation of higher order, nonlinear
coordinate changes, or identities with other named special functions.

For contraction scales, the normalized analytic germ is unique. If
\((a,b)=(q,r)\), its components coincide because their derivatives are
identical and their initial values agree. The common component is the
scalar family \(T'=1+T(qz)T(rz),T(0)=0\). The same coincidence holds if
\((a,b)=(r,q)\): \((T,T)\) solves both equations because multiplication
is commutative, and uniqueness identifies the normalized solution. For
\(q\ne r\), this reversed-pair case has no autonomous scalar operator
projection by Theorem H.1, despite having \(U=V\) along its normalized
solution. This is a concrete reason the two notions must remain
distinct.

In fact, equality of normalized components occurs exactly when the
unordered scale pairs agree:

\[
U=V\quad\Longleftrightarrow\quad\{q,r\}=\{a,b\}.
\tag{S7}
\]

To prove necessity, write \(U=V=T=z+c_1z^3+\cdots\). Then
\(3c_1=qr=ab>0\). Comparing the \(z^4\) coefficients of
\(T(qz)T(rz)=T(az)T(bz)\) gives \(c_1qr(q^2+r^2)=c_1ab(a^2+b^2)\), so
both products and sums of squares agree. Positive scales then have equal
sums and are the roots of the same quadratic. Sufficiency is the
uniqueness argument above. For example, \((q,r,a,b)=(1/2,1/3,1/3,1/2)\)
has coincident normalized components and no nonzero autonomous operator
projection.

At \(q=r=a=b=s>0\), the variables \(w=u+v,d=u-v\) give

\[
w'=2+\tfrac12\bigl(w(sz)^2-d(sz)^2\bigr),\qquad d'=0.
\]

This triangular system is not a completely decoupled operator. The
normalized solution lies in the invariant subspace \(d=0\).

Zero scales lie outside Theorem H.1. On zero-constant inputs, a product
vanishes identically if either of its scales is zero. If both products
vanish, both equations are already \(u'=v'=1\). If only the first
product vanishes, the projection \(u\) is autonomous, regardless of
whether the second pair agrees with the first. Thus extending Theorem H.1
to zero scales would be false. Scale one and positive scales greater
than one do not affect the algebraic operator theorem, although the
contraction-domain entire growth theorems do not automatically extend to
them. Negative or complex scales and odd-input coincidences caused by
signs are not classified here.

\hypertarget{w13:v11-coupled_structure_full-claim-status}{%
\section{Claim status}\label{w13:v11-coupled_structure_full-claim-status}}

Theorem H.1 and (S7) are proved above. The proof is elementary and
independent of the coupled growth theorem. Historical priority for these
precise operator statements is not asserted. The theorem provides a
specified nondecoupling result, not a universal assertion that the
normalized functions cannot reduce to any previously studied function
class.
\par
\hypertarget{w13:v11-resolution_full-a-visual-atlas-of-finite-resolution}{%
\chapter[Finite-resolution certificates]{Finite-resolution certificates}\label{app:13:I}\label{w13:app:resolution}\label{w13:v11-resolution_full-a-visual-atlas-of-finite-resolution}}

A structural change need not produce a large change in the measurements
we can make. A tiny feedback tap can change the order of an entire
function. An excluded prime can change the exact arithmetic inverse. A
negative atom can destroy positivity of a measure. Each change becomes
visible at a different resolution.

We quantify these effects in terms of the observation radius, absolute precision, and polynomial degree. Each
example includes a bound that can be evaluated without trusting the
appearance of a curve. The large radii below are sufficient guarantees
from conservative estimates. The degree bounds bracket a detection
problem. Neither is presented as an optimal threshold.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}P{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}P{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}P{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}P{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Family
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Structural difference
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Finite observation
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Certificate that resolves it
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Positive feedback & A nonzero fast tap changes entire order & Values on
a fixed complex disk & A sufficient radius for a factor of two
separation \\
Arithmetic depth & The excluded prime set changes & Values or finitely
many derivatives on a disk & A bracket for the negative depth needed to
reach an absolute tolerance \\
Signed sieve & One prime shelf has negative mass & All polynomial
quadratic forms up to a given degree & An explicit rational polynomial
with negative quadratic form \\
\end{longtable}

\Needspace{9\baselineskip}
\hypertarget{w13:v11-resolution_full-a-weak-tap-that-changes-global-growth}{%
\section{A weak tap that changes global
growth}\label{w13:v11-resolution_full-a-weak-tap-that-changes-global-growth}}

Let the normalized positive feedback function satisfy

\[
F_\varepsilon'(z)=1+(1-\varepsilon)F_\varepsilon(z/4)^2
 +\varepsilon F_\varepsilon(3z/4)^2,
\qquad F_\varepsilon(0)=0,
\qquad 0\le\varepsilon\le1.
\]

The base theorem gives a unique entire function with nonnegative odd
coefficients. At zero weight, the order is \(1/2\). At every positive
weight it is

\[
\rho=\frac{\log2}{\log(4/3)}\approx2.40942084.
\]

Thus the order jumps at a parameter value where the entire functions
themselves converge uniformly on every compact set.

\hypertarget{w13:v11-resolution_full-the-disk-has-a-numerical-error-budget}{%
\subsection{The disk has a numerical error
budget}\label{w13:v11-resolution_full-the-disk-has-a-numerical-error-budget}}

Write \(f=f_{3/4}\) for the normalized diagonal function, and
\(f(z)=\sum_{n\ge0}d_nz^{2n+1}\). The inherited tap continuity theorem
gives

\[
\sup_{|z|\le R}|F_\varepsilon(z)-F_0(z)|
\le \varepsilon L(R),\qquad
L(R)=\sum_{n\ge1}n d_nR^{2n+1}
=\frac{Rf'(R)-f(R)}2.
\tag{RA-1}
\]

The following elementary certificate makes the unit disk example fully
computable. Positive coefficient domination by tangent, followed by
\(\sin x\le x\) and \(\cos x\ge1-x^2/2\), gives

\[
f(4/3)\le\tan(4/3)\le12.
\]

For \(N\ge1\) and \(0\le R\le1\), put \(t=3R/4\). If
\((N+2)t^2\le N+1\), then \(n t^{2n+1}\) is nonincreasing for
\(n\ge N+1\), and hence

\[
0\le L(R)-\sum_{n=1}^{N}n d_nR^{2n+1}
\le12(N+1)t^{2N+3}.
\tag{RA-2}
\]

Indeed the left side is a sum of \(d_n(4/3)^{2n+1}\) multiplied by
\(n t^{2n+1}\). Bound the multiplier by its first value, then use the
positive total mass \(f(4/3)\le12\). The coefficients \(d_n\) are
rational. With \(N=40\), the exact rational upper bound is less than

\[
L(1)<0.241890267.
\]

The decimal shown here is rounded upward from the rational certificate.
Consequently

\[
\boxed{\sup_{|z|\le1}|F_{10^{-12}}(z)-F_0(z)|<2.41890267\times10^{-13},}
\]

although their entire orders are different. If observations have an
absolute error allowance at least half this bound, midpoint data can be
consistent with both functions throughout the disk. This is an ambiguity
under a stated noise allowance, not equality of their exact values.

See Figure~\ref{w13:fig:resolution_01_weak_tap} in Section~\ref{w13:ch:resolution}.

\textbf{How to read the figure.} The left curves divide the difference
by the tap weight, so the relevant small quantity is the plotted height
multiplied by \(\varepsilon\). The right panel records the proved order,
which is determined by arbitrarily large radii. The curve computation
uses powers through \(z^{201}\), with a normalized analytic omitted-tail
bound below \(5.26\times10^{-23}\) on the unit interval. Ordinary
floating rounding is separate from that analytic tail bound.

\hypertarget{w13:v11-resolution_full-a-radius-at-which-a-difference-is-guaranteed}{%
\subsection{A radius at which a difference is
guaranteed}\label{w13:v11-resolution_full-a-radius-at-which-a-difference-is-guaranteed}}

The base lower-type theorem supplies, for every \(0<\varepsilon\le1\),

\[
\log F_\varepsilon(R)\ge c_\varepsilon(R+3/\varepsilon)^\rho
\ge c_\varepsilon R^\rho\qquad(R\ge2),
\] \[
c_\varepsilon=\frac{\log2}{(4/\varepsilon+8/3)^\rho}.
\]

For the slow function, the base upper-type construction with
\(q=r=1/4\), \(N=2\), yields

\[
\log F_0(R)\le C_0\sqrt R\qquad(R\ge e),
\qquad C_0=e^{-1/2}(1+22\log2)\approx9.85566103.
\]

The value of \(C_0\) comes directly from the earlier explicit constants:
\(V_2=15\log2\), \(\Delta=2\log2\), and \(B_+=5\log2\). Thus
\(V_2+1+\Delta+B_+=1+22\log2\).

Define

\[
R_2(\varepsilon)=\max\left\{
 e,\left(\frac{2C_0}{c_\varepsilon}\right)^{1/(\rho-1/2)},
 \left(\frac{2\log2}{c_\varepsilon}\right)^{1/\rho}\right\}.
\tag{RA-3}
\]

Then, for every \(R\ge R_2(\varepsilon)\),

\[
\boxed{F_\varepsilon(R)\ge2F_0(R).}
\]

To prove this, the last two constraints imply that
\(c_\varepsilon R^\rho\) is at least both \(2C_0\sqrt R\) and
\(2\log2\). It is therefore at least their half-sum
\(C_0\sqrt R+\log2\). Exponentiating proves the claim.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}P{(\columnwidth - 4\tabcolsep) * \real{0.2727}}
  >{\raggedleft\arraybackslash}P{(\columnwidth - 4\tabcolsep) * \real{0.3636}}
  >{\raggedleft\arraybackslash}P{(\columnwidth - 4\tabcolsep) * \real{0.3636}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Tap weight
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Difference on the unit disk is at most
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Sufficient radius \(R_2\), rounded
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(10^{-3}\) & \(2.419\times10^{-4}\) & \(2.029\times10^5\) \\
\(10^{-6}\) & \(2.419\times10^{-7}\) & \(1.237\times10^9\) \\
\(10^{-9}\) & \(2.419\times10^{-10}\) & \(7.549\times10^{12}\) \\
\(10^{-12}\) & \(2.419\times10^{-13}\) & \(4.608\times10^{16}\) \\
\end{longtable}

The radius column displays the analytic formula approximately. For a
certificate use the formula itself or a rigorously rounded upper value.
These large numbers reflect the conservatism of the global comparison.
They do not mean that observations at all smaller radii fail. The
formula grows proportionally to \(\varepsilon^{-\rho/(\rho-1/2)}\) as
the tap vanishes.

See Figure~\ref{w13:fig:resolution_02_growth_resolution} in Section~\ref{w13:ch:resolution}.

\hypertarget{w13:v11-resolution_full-an-excluded-prime-and-the-precision-needed-to-see-it}{%
\section{An excluded prime and the precision needed to see
it}\label{w13:v11-resolution_full-an-excluded-prime-and-the-precision-needed-to-see-it}}

Fix \(a=\beta=2\), and use the arithmetic depth family

\[
A_Q(s)=\sum_{\substack{n\ge2\\\mu(n)^2=1\\(n,Q)=1}}
 n^{-4}(1-n^{-2})^{2s}.
\]

For a prime \(p\), let \(D_p=A_1-A_p\). This positive difference
consists exactly of the squarefree atoms divisible by \(p\). Its largest
frequency is

\[
\lambda_p=-2\log(1-p^{-2}),
\]

and its total mass is \(D(4)/(p^4+1)\), where
\(D(4)=\zeta(4)/\zeta(8)=105/\pi^4\).

\hypertarget{w13:v11-resolution_full-exact-disk-bounds-include-derivative-measurements}{%
\subsection{Exact disk bounds include derivative
measurements}\label{w13:v11-resolution_full-exact-disk-bounds-include-derivative-measurements}}

For every integer \(k\ge0\) and \(R\ge0\),

\[
\sup_{|s|\le R}|D_p^{(k)}(s)|
\le \lambda_p^k e^{R\lambda_p}\frac{D(4)}{p^4+1}.
\tag{RA-4}
\]

This is the inherited arithmetic inverse theorem, now read as a
precision requirement. For fixed \(R\), the envelope is of order
\(p^{-4-2k}\). Each additional derivative suppresses the large-prime
difference even further in absolute units. This does not rule out
methods that rescale derivatives and account for their corresponding
noise amplification.

At integer radius \(R=5\), an especially simple rational certificate
follows from \(D(4)<\zeta(4)<4/3\):

\[
\boxed{\sup_{|s|\le5}|D_p(s)|
 <\frac{4}{3(p^4+1)}(1-p^{-2})^{-10}.}
\tag{RA-5}
\]

For derivatives, multiply this rational bound by \([2/(p^2-1)]^k\),
using \(-\log(1-u)\le u/(1-u)\). Thus this part of the certificate needs
no transcendental evaluation at all.

\begin{longtable}[]{@{}lr@{}}
\toprule\noalign{}
Excluded prime & Rational upper bound on \(|s|\le5\), rounded upward \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
101 & \(1.283\times10^{-8}\) \\
1009 & \(1.287\times10^{-12}\) \\
10007 & \(1.330\times10^{-16}\) \\
\end{longtable}

See Figure~\ref{w13:fig:resolution_03_prime_precision} in Section~\ref{w13:ch:resolution}.

\hypertarget{w13:v11-resolution_full-increasing-negative-depth-gives-a-two-sided-threshold-bracket}{%
\subsection{Increasing negative depth gives a two-sided threshold
bracket}\label{w13:v11-resolution_full-increasing-negative-depth-gives-a-two-sided-threshold-bracket}}

There is also an elementary lower bound, because the removed prime atom
is present:

\[
\boxed{p^{-4}e^{\lambda_pT}\le D_p(-T)
\le\frac{D(4)}{p^4+1}e^{\lambda_pT}\qquad(T\ge0).}
\tag{RA-6}
\]

Choose an absolute tolerance \(\eta>D(4)/(p^4+1)\). The strict
inequality makes the initial difference smaller than the tolerance.
Define

\[
T_-=\frac{\log\bigl(\eta(p^4+1)/D(4)\bigr)}{\lambda_p},
\qquad T_+=\frac{\log(\eta p^4)}{\lambda_p}.
\tag{RA-7}
\]

Then \(D_p(-T)\le\eta\) for \(0\le T\le T_-\), while \(D_p(-T)\ge\eta\)
for \(T\ge T_+\). The true crossing exists and is unique because
\(D_p(-T)\) is continuous and strictly increasing. Therefore it belongs
to \([T_-,T_+]\). If the tolerance hypothesis fails, the interval
starting at zero is not certified by this formula. The executable record
represents an absent lower interval by \texttt{null}.

The bracket width and its large-prime scale are explicit:

\[
T_+-T_-=\frac{\log\bigl(D(4)p^4/(p^4+1)\bigr)}{\lambda_p},
\qquad
T_+=\frac{p^2}{2}\bigl(4\log p+\log\eta\bigr)(1+O(p^{-2})).
\]

For \(\eta=10^{-6}\), rounded values are:

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}P{(\columnwidth - 4\tabcolsep) * \real{0.2727}}
  >{\raggedleft\arraybackslash}P{(\columnwidth - 4\tabcolsep) * \real{0.3636}}
  >{\raggedleft\arraybackslash}P{(\columnwidth - 4\tabcolsep) * \real{0.3636}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Prime
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
No larger than tolerance through \(T_-\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
At least tolerance by \(T_+\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
101 & 23,307.789 & 23,690.516 \\
1009 & 7,012,695.633 & 7,050,894.424 \\
10007 & 1,149,287,766.447 & 1,153,045,061.461 \\
\end{longtable}

These are approximate evaluations of exact analytic endpoints, not
directed-rounding intervals.

\hypertarget{w13:v11-resolution_full-the-direct-difference-and-subtraction-of-full-functions-have-different-conditioning}{%
\subsection{The direct difference and subtraction of full functions
have different
conditioning}\label{w13:v11-resolution_full-the-direct-difference-and-subtraction-of-full-functions-have-different-conditioning}}

The positive series for \(D_p\) can be evaluated directly if the
excluded prime is already specified. Recovering it by subtracting
independently evaluated full functions can be much harder. The atom
\(n=2\) in \(A_1\) gives

\[
\boxed{\frac{A_1(-T)}{D_p(-T)}
\ge\frac{p^4+1}{16D(4)}e^{(\lambda_2-\lambda_p)T}.}
\tag{RA-8}
\]

At the sufficient endpoint \(T_+\), the base-ten logarithm of this lower
bound is about 5,924 for \(p=101\), 1,761,864 for \(p=1009\), and
288,119,991 for \(p=10007\). These are conditioning scales for
subtracting full signals. They are not running times, required precision
for every possible algorithm, or claimed numerical evaluations of the
full functions at those enormous depths. The logarithmic bound is
computed directly without forming those functions.

See Figure~\ref{w13:fig:resolution_04_prime_depth} in Section~\ref{w13:ch:resolution}.

\hypertarget{w13:v11-resolution_full-a-negative-atom-that-every-low-degree-test-misses}{%
\section{A negative atom that every low-degree test
misses}\label{w13:v11-resolution_full-a-negative-atom-that-every-low-degree-test-misses}}

Consider the one-prime signed sieve at \(p=2\), with
\(\lambda_2=-1-\delta\), \(\delta>0\). Its nodes are
\(x_n=(1-n^{-2})^2\), and its quadratic form is

\[
Q_\delta(f)=\sum_{\substack{n\ge1\\\mu(n)^2=1\\n\text{ odd}}}n^{-4}f(x_n)^2
-\delta\sum_{\substack{n\ge1\\\mu(n)^2=1\\n\text{ even}}}n^{-4}f(x_n)^2.
\]

Every even squarefree atom has negative mass. We will certify that all nonzero real
polynomials through degree four nevertheless have positive quadratic form for
\(\delta=10^{-12}\), and then construct a degree-seven polynomial of
negative quadratic form. This is an assertion about every polynomial in a
finite-dimensional space, not a plot of a few test vectors.

\hypertarget{w13:v11-resolution_full-a-rational-certificate-for-every-polynomial-through-a-chosen-degree}{%
\subsection{A rational certificate for every polynomial through a
chosen
degree}\label{w13:v11-resolution_full-a-rational-certificate-for-every-polynomial-through-a-chosen-degree}}

Choose \(d+1\) distinct odd squarefree labels \(n_0,\ldots,n_d\),
including 1, and set \(y_i=x_{n_i}\). Their Lagrange polynomials are

\[
\ell_i(x)=\prod_{j\ne i}\frac{x-y_j}{y_i-y_j},
\quad
b_i=\prod_{j\ne i}\frac{\max(y_j,1-y_j)}{|y_i-y_j|},
\quad K_d=\sum_{i=0}^{d}n_i^4b_i^2.
\]

For \(x\in[0,1]\), we have \(|\ell_i(x)|\le b_i\). Interpolation and
weighted Cauchy--Schwarz give, for every real polynomial of degree at
most \(d\),

\[
|f(x)|^2\le
\left(\sum_{i=0}^{d}n_i^{-4}f(y_i)^2\right)
\left(\sum_{i=0}^{d}n_i^4\ell_i(x)^2\right)
\le K_d\sum_{i=0}^{d}n_i^{-4}f(y_i)^2.
\]

The total even mass satisfies
\(\sum_{n\text{ even}}\mu(n)^2n^{-4}<\frac1{16}(1+\frac13)=1/12\).
Keeping the selected nodes in the positive part yields the explicit
bound

\[
\boxed{Q_\delta(f)\ge
\left(1-\frac{\delta K_d}{12}\right)
\sum_{i=0}^{d}n_i^{-4}f(y_i)^2.}
\tag{RA-9}
\]

A nonzero polynomial of degree at most \(d\) cannot vanish at all
\(d+1\) nodes. Thus \(\delta<12/K_d\) proves strict positive
definiteness of the Hankel matrix of order \(d+1\).

For \(d=4\), use labels \(1,3,5,7,11\). Exact rational arithmetic gives

\[
K_4\approx1.50393441996\times10^{11},\qquad
12/K_4\approx7.9790713217\times10^{-11}>10^{-12}.
\]

The inequality is checked as an exact rational comparison. Therefore
every nonzero polynomial of degree at most four has positive quadratic form in the
chosen signed measure.

\hypertarget{w13:v11-resolution_full-a-shorter-detector-by-killing-the-first-positive-shelves}{%
\subsection{A shorter detector by killing the first positive
shelves}\label{w13:v11-resolution_full-a-shorter-detector-by-killing-the-first-positive-shelves}}

Let \(S\) be exactly the set of all odd squarefree labels \(n\le K\),
where \(K\) is an odd squarefree integer, and let \(n_+\) be the next
such label. Assume \(n_+>2\), and define

\[
P_{S,m}(x)=\prod_{n\in S}\frac{x-x_n}{x_2-x_n}
\left(\frac{1-x}{1-x_2}\right)^m,
\] \[
C_S=\prod_{n\in S}\frac{1-x_n}{|x_2-x_n|},
\qquad r_S=\frac{1-x_{n_+}}{1-x_2}<1.
\]

This polynomial has degree \(|S|+m\), equals one at \(x_2\), and kills
every positive atom through the cutoff. At each remaining positive node,
the product of the absolute root factors is at most \(C_S\), and the
last factor is at most \(r_S^m\). Dropping all other negative atoms and
bounding the positive tail by the integral
\(\sum_{n>K}n^{-4}\le1/(3K^3)\) gives

\[
\boxed{Q_\delta(P_{S,m})\le-\frac\delta{16}
 +\frac{C_S^2}{3K^3}r_S^{2m}.}
\tag{RA-10}
\]

For any chosen \(S\), a computable sufficient exponent is the first
nonnegative integer \(m\) for which

\[
 r_S^{2m}<\frac{3K^3\delta}{16C_S^2}.
\]

It can be found by multiplying rational numbers, without logarithms or
eigenvalues. Searching finitely many choices of \(S\) improves the
sufficient degree but does not prove its optimality.

For the worked defect \(\delta=10^{-12}\), take

\[
S=\{1,3,5,7\},\quad K=7,\quad n_+=11,\quad m=3.
\]

Then

\[
C_S=\frac{756482048}{20777538825},\qquad
r_S=\frac{3856}{102487},
\]

and \(P_{S,3}\) has degree seven. The exact rational right side of
(RA-10) is strictly negative and is approximately

\[
\boxed{Q_{10^{-12}}(P_{S,3})\le-5.8845708899\times10^{-14}.}
\]

The negative atom contributes \(-6.25\times10^{-14}\). The full positive
tail contributes at most \(3.6542911008\times10^{-15}\), a bound that
covers every omitted atom. The exact certificate is stored as numerator
and denominator. The original generic isolating detector needed degree
21 for this defect. Using the known sign pattern and killing later
positive shelves reduces the exhibited degree to seven.

See Figure~\ref{w13:fig:resolution_05_signed_detector} in Section~\ref{w13:ch:resolution}.

The fifth-order Hankel matrix is therefore positive definite, while the
eighth-order matrix is not positive semidefinite. The two intervening
polynomial degrees, five and six, are not decided by these certificates.
A numerical eigenvalue could suggest a sharper boundary, but it would be
a different calculation requiring its own conditioning and error
analysis.

\hypertarget{w13:v11-resolution_full-what-the-three-examples-establish-together}{%
\section{What the three examples establish
together}\label{w13:v11-resolution_full-what-the-three-examples-establish-together}}

The three resolution controls act on different mathematical objects.
Radius controls what part of an entire function is sampled. Precision
controls whether two different arithmetic parameters are distinguishable
within an observation model. Degree controls the richness of a
positivity test. The common lesson has a precise form: a property
determined by an unbounded collection of tests need not have a uniform
margin on each bounded subcollection.

Here the positive tap changes a proved global order. The excluded prime
changes an exactly recoverable radical. The signed sieve lies outside
the exact positivity domain even while a whole low-degree polynomial
space passes. Each conclusion follows from explicit formulas and local
proofs. There is no claim that the three mechanisms are identical, and
no historical novelty claim for interpolation, spectral peeling, or the
use of isolating polynomials.

\Needspace{11\baselineskip}
\hypertarget{w13:v11-resolution_full-reproduction-and-evidence}{%
\section{Reproduction and
evidence}\label{w13:v11-resolution_full-reproduction-and-evidence}}

We test the interpolation identities in the monomial basis, the
selected root values, the envelope inequalities at sampled points,
the negative quadratic forms for finite sums, and the continuity
bounds for the coefficients. The supplement describes these finite
tests and the generation of the figures. The weak-tap curves use
100 decimal digits
and an explicit positive-coefficient tail bound. Every other curve
displays a closed analytic bound or rational certificate, so it has no
omitted arithmetic series. Displayed floating values and polynomial
curves are not interval arithmetic. The script never evaluates the huge
full arithmetic functions in the cancellation example.

One preliminary presentation issue was corrected during development: a
negative formula for \(T_-\) was initially clamped to zero. That would
misleadingly label an already visible difference as invisible at zero.
The finished formula requires its stated tolerance hypothesis, and the
executable record marks an absent interval by \texttt{null}. The exact
assertion run passed. This correction did not affect any of the three
listed prime examples.
\par
\hypertarget{w13:v11-coupled_lab_full-exact-laboratory-and-certified-evaluation}{%
\chapter[Exact laboratory and certified evaluation]{Exact laboratory and certified
evaluation}\label{app:13:J}\label{w13:app:laboratory}\label{w13:v11-coupled_lab_full-exact-laboratory-and-certified-evaluation}}

The reusable module \path{coupled_lab.py} uses Python's standard
library and imports the existing exact coefficient, phase and tap
operations from \path{family_lab.py}. The figure builder additionally
uses NumPy and Matplotlib. Neither script contacts an external service.
The generic integer and signed catalog rows are formal power series,
with no claim of analytic convergence.

\hypertarget{w13:v11-coupled_lab_full-normalization-and-recurrence}{%
\section{Normalization and
recurrence}\label{w13:v11-coupled_lab_full-normalization-and-recurrence}}

Write

\[
U(z)=\sum_{n\ge0}A_n\frac{z^{2n+1}}{(2n+1)!},\qquad
V(z)=\sum_{n\ge0}B_n\frac{z^{2n+1}}{(2n+1)!}.
\]

The exact recurrence is

\[
A_n=\sum_{i+j=n-1}\binom{2n}{2i+1}q^{2i+1}r^{2j+1}A_iB_j,
\qquad
B_n=\sum_{i+j=n-1}\binom{2n}{2i+1}a^{2i+1}b^{2j+1}A_iB_j,
\]

with \(A_0=B_0=1\). Coefficients with even derivative index vanish.
Swapping the components sends the parameter tuple \((q,r,a,b)\) to
\((b,a,r,q)\). Identical rows \((a,b)=(q,r)\), or exchanged rows
\((a,b)=(r,q)\), yield the scalar reduction \(U=V=T_{q,r}\).

Both derivative arrays are polynomials in four scale variables with
nonnegative integer coefficients. Their total degree is at most
\(n(n+1)\). Indeed, a recurrence term with \(i+j=n-1\) has degree at
most \(2n+i(i+1)+j(j+1)\le n(n+1)\). If all four denominators divide
\(D\), then \(D^{n(n+1)}A_n\) and \(D^{n(n+1)}B_n\) are integers. The
clearing factor is a convenient uniform choice and need not be minimal.

\hypertarget{w13:v11-coupled_lab_full-an-elementary-exact-evaluation-certificate}{%
\section{An elementary exact evaluation
certificate}\label{w13:v11-coupled_lab_full-an-elementary-exact-evaluation-certificate}}

This argument uses \(0<q,r,a,b<1\) and does not require the order
theorem. Let \(Q=\max(q,r,a,b)\). All ordinary odd Taylor coefficients
are positive and at most one: induction in the ordinary recurrence
bounds the coefficient of \(z^{2n+1}\) by \(n/(2n+1)\) for \(n\ge1\).
Thus both series converge on the unit disk and, for \(0\le x<1\),

\[
\max(U(x),V(x))\le \frac{x}{1-x^2}.
\]

Analytic continuation by the integral equations expands each known disk
by the factor \(1/Q\), so both solutions are entire. Positive
coefficients give \(\max_{|z|\le x}|F(z)|=F(x)\) for either component.
The integral equations therefore imply

\[
M(x):=\max(U(x),V(x))\le x\bigl(1+M(Qx)^2\bigr).
\]

Start at the first member \(Q^kx<1\) of this finite contraction ladder,
use \(x/(1-x^2)\) there, and repeatedly apply \(B(x)=x(1+B(Qx)^2)\)
backward. This defines the rational \path{disk_majorant} bound for
rational parameters and radius. The implementation has explicit
recursion and integer size guards, which raise errors rather than
returning a weakened result.

If \(F_N\) retains odd indices \(0,\ldots,N\), then for \(S>R\ge0\),

\[
\max_{|z|\le R}|F(z)-F_N(z)|
\le B(S)\left(\frac RS\right)^{2N+3}.
\]

For every omitted exponent \(m\ge2N+3\), use \(R^m\le (R/S)^{2N+3}S^m\),
sum positive terms, and bound their sum by \(F(S)\le B(S)\). No extra
geometric denominator is needed. For rational \(x\ge0\),
\path{certified_evaluation} returns the exact interval
\([F_N(x),F_N(x)+B(S)(x/S)^{2N+3}]\) for each component.

\Needspace{23\baselineskip}
\hypertarget{w13:v11-coupled_lab_full-worked-calls}{%
\section{A worked example}\label{w13:v11-coupled_lab_full-worked-calls}}

We take the ordered parameters
\((1/5,2/5,3/5,7/10)\) and compute the odd derivatives through
index 12. We also compare convolution by \((1,-2,1)\) with the
corresponding three-phase calculation.

At \(x=1\), with \(N=30\) and \(S=2\), the common tail bound is below
\(1.600\times10^{-13}\). The partial values are approximately
\(U(1)=1.027044341827337\) and \(V(1)=1.1467074957737624\). These
displayed decimals are rounded illustrations. The returned fractions are
the actual certificate.

We compare the calculation with Taylor iteration, division of the
sine and cosine series, the hyperbolic sine formula, component
symmetry, and direct convolution. The supplement records the
parameters and the finite tests.

\par\FloatBarrier
\FrontChapter{Evidence and limitations}\label{w13:evidence}
The main sections develop entire existence, nonrescaling, arithmetic
non-D-finiteness, one-prime transport and base orbit convergence.
Appendices A--J supply the extended arguments. The preserved foundational
review records cover Appendices A--E and their exact API. The coupled-family
records cover the proofs, resolution certificates and exact APIs underlying
Appendices F--J. These are project review records, not claims of external
peer review or kernel certification.

Classical external leaves are named explicitly. In particular, ordinary
orthogonal-polynomial theory, Hadamard factorization, Laplace uniqueness,
and spectral Mellin regularization are established machinery. The local
proofs verify their application and do not presume historical novelty.

%
\section*{Scope of the calculations}
The finite computations test the examples and the resolution estimates
in the stated ranges. We give the computational details in the
supplement. The analytic conclusions rest on the proofs above.

%
\pageheading{EVIDENCE / COUPLED FAMILY}{What the coupled extension establishes}
For four positive strict contractions, we obtain a unique normalized
entire pair with positive odd coefficients. The characteristic matrix
determines the common order. The two type vectors have the stated
Perron proportions, with positive lower type and finite upper type.
The components are related by rescaling exactly when $q=b$ or $qb=ar$.

When $D\ne0$, the coefficients through degree seven recover all four
ordered scales. No invertible constant linear change of variables
decouples the defining operator on all analytic inputs. For the three
examples we also obtain explicit bounds for the compact set, radius,
prime depth, and polynomial degree.

\claim{Verification and reproducibility}
The archived coupled-system run records \textbf{5,272 exact assertions and 26 numerical
assertions}. Thirteen input and resource guards are recorded separately.
The exact inverse is checked on 256 rational parameter tuples. The coupled
API is compared with an independent dense Picard construction and classical
anchors. The resolution checks verify the exact rational certificates.
These counts are separate from the earlier four-family evidence of 19,871 exact
and 5,576 numerical assertions.

The preserved coupled-family review reconstructs the proof implications and
the source files. It corrected an initial-segment quantifier in the
detector theorem. The worked certificate already used that initial segment.
The source package records the correction, the repair of a figure label, and the successful checks.

\claim{Questions that remain open}
The coupled theorem does not determine an ordinary type limit, uniform angular
growth, or the complex zero geometry. Stable finite-precision recovery near the
reduction surfaces remains open. The resolution bounds are constructive and
can be conservative. The sieve example leaves degrees five and six undecided.
The literature comparison does not settle historical priority.

The exact API and its checks run with the Python standard library. NumPy, Matplotlib, and
mpmath generate the figures. We give the proofs in the
appendices. The source archive contains the code and inputs needed for the computations.
%
\pageheading{EVIDENCE / FOUNDATIONS}{Established results and open questions}
For dilation, we obtain a positive lower type and a finite upper type. The existence of an optimal type limit and the role of logarithmic modulation remain open. We also prove joint analytic dependence on the parameters and give the compact tap bounds. It remains to determine when a minimal bank is identifiable.

We recover the arithmetic parameters up to the radical of the modulus. Stability within bounded prime classes remains to be determined. For the sieve, we detect signed atoms for every prime and describe the positivity domain. Sharp asymptotics for the roots and their multiplicities remain open.

We continue the orbit zeta function and obtain shifted determinants. Functional equations and derivative-weighted zero sums require further study. We also give exact methods for integer coefficients, polyphase decompositions, and taps. The literature comparison does not establish priority for the proposed extensions.

\claim{Structural distinctions among the families}
The asymmetric dilation family has intrinsic parameters, and its off-diagonal
members cannot be obtained by rescaling the diagonal family. Its nonnegative
real scale regimes are classified in Appendix~\ref{w13:app:sequence}.
The arithmetic inverse and signed-resolution results address different
questions about parameter recovery and finite detection. The orbit
continuation applies established spectral methods to a specified seed,
with the branch conventions and hypotheses checked locally.

\claim{A common finite-resolution lesson}
A weak tap can change asymptotic order while preserving compact convergence.
A large excluded prime can change an exact arithmetic parameter while hiding
within a small bounded-window error. A negative atom can evade low-degree
positivity and become detectable at a calculable larger degree.
These are three different proved mechanisms. Their shared resolution theme
does not make them identical constructions.

\Needspace{13\baselineskip}
\pageheading{EVIDENCE / EXACT CHECKS}{Evidence with declared ranges}
The archived foundational review reconstructed five proof chapters and examined
their mathematical statements. The recorded release run executed ten scripts, with
25 pinned inputs and byte-identical isolated snapshots. All inputs remained
unchanged, every declared result was present, and the schema validator passed.

The archived run passed 19,871 exact assertions and 5,576 numerical assertions. The exact total comprises 19,331 principal checks and 540 auxiliary checks in the inverse reconstruction. These counts exclude checks on file paths and processes. They count assertions, each of which may group several scalar operations, and give no count of theorems.

In that recorded run, the API contributes 8,038 exact assertions and 18 catalog rows through index
12. Dilation type and continuity add 6,091 exact checks. Arithmetic inverse
examples include rank 10,000, negative depth 500, and large excluded primes.
The multiple-prime run tests 102 positive parameter/depth cases, 1,395
orthogonality conditions, 381 recurrence cases, and 40 conditional pencils.
Spectral continuation tests classical unshifted and shifted anchors.

\claim{Corrections recorded in the archive}
The preserved audit documents early environment and plotting issues, an unsuitable absolute determinant residual, and the previously known one-dilation case.
Two API validation defects were reproduced and fixed. A draft
sequence example had two miscopied integers and was corrected against the
exact catalog. Initial figure footer and label overlaps were repaired.
A direct publisher-source retrieval failed; an authenticated publisher
preview supplied the classical Laplace-uniqueness comparison instead.

Exact analytic tail envelopes are distinguished from floating-point rounding.
All decimal arithmetic and root approximations are ordinary high precision,
not interval certificates.
The universal conclusions rely on the proofs, not on the number of checks.

\pageheading{EVIDENCE / REPRODUCIBILITY}{A reproducible research package}
The standalone \emph{Special Functions} package preserves the research manuscripts, code, catalogs, review records
and bounded execution evidence. The typeset monograph uses 32 vector figures:
18 for the foundational families and 14 for coupled systems and finite
resolution. The corresponding generators and preview images remain in the
research archive. Input and output hashes identify the retained evidence.

The source files preserve the earlier claim ledger and open questions as provenance. Later proof chapters supersede the earlier statements where a new argument supplies a closed result. The distinction is recorded in the verification documents rather than folded into the mathematical theorem count.

\claim{Reproducing the standalone computations}
The original \emph{Special Functions} archive contains a XeLaTeX build script for the standalone monograph. Its research directory lists the scientific dependencies. The accompanying documentation gives the commands for the separate suites of checks on the foundational and coupled families. The figure generators use the formulas and numerical examples recorded there.

The standard-library API is portable. Numerical checks additionally require
mpmath. No network access, external submission, or dependency installation is
part of the verification run. PDF byte identity can change with timestamps
and font environments; mathematical outputs retain their own provenance.

The remaining questions admit concrete starting points: type-limit analysis
for dilation, precision-controlled arithmetic inversion within bounded
parameter classes, sharper sieve-root asymptotics, and spectral weighted sums.
They remain research questions rather than hidden dependencies of the
proved statements in this chapter.
%
\hypertarget{w13:computational-contract-and-limitations}{%
\section*{Dilation: computation and proof scope}\label{w13:computational-contract-and-limitations}}

\path{checks/dilation_type.py} uses exact \texttt{fractions.Fraction}
arithmetic for its finite assertions. It checks the algebraic
fixed-width and interval-propagation conditions for rational scales and
weights, the positive homogeneous weight-polynomial majorant, derivative
bounds on a normalized simplex, the improved total-variation coefficient
bound, and a distinct ordered-tree evaluation against the recurrence.
Scalar examples and the explicit real type constants are displayed at
high precision separately from exact assertions.

The finite checks do not establish universal analytic conclusions.
The growth and convergence results depend on the proofs in Appendix~A.
Historical priority is a separate literature question. No numerical fit is
presented as evidence that a type limit exists.

The earlier moving-width lower argument used a fixed \(\alpha<1\); it
proved orders below \(\rho\) and then recovered the order by
\(\alpha\uparrow1\), but did not establish positive lower type at
\(\rho\). This is a limitation of that argument, not a counterexample.
The fixed-width comparison closes precisely that missing implication.
The evidence archive retains execution failures, their causes and the
subsequent corrected runs.

\hypertarget{w13:v11-coupled_growth_full-proof-provenance-and-remaining-questions}{%
\section*{Coupled growth: scope and open questions}\label{w13:v11-coupled_growth_full-proof-provenance-and-remaining-questions}}

The decisive extension is from a scalar positive comparison to a
comparison weighted by a positive eigenvector. The fixed-width integral
controls the lower type at the exact exponent. A fixed proportional
interval \([\alpha R,R]\), with \(\alpha<1\), would only give a smaller
exponent through \(\alpha^sP(s)\). Letting \(\alpha\) tend to one
recovers exact order but does not, by itself, yield positive lower type.
This is a limitation of that alternative route, not a failure of the
theorem.

The complete proofs in Appendix~F close the target on the strictly positive
contraction domain. No computed example is used as a universal analytic
premise. The displayed rational Taylor coefficients were evaluated
directly from the exact recurrence with Python
\texttt{fractions.Fraction} as a transcription check. Their independent
algebraic residual checks belong to the archived exact computation record.

Remaining questions include the existence and value of ordinary type
limits, possible oscillations, zeros, angular growth, connection
formulas, and regimes with zero, negative, complex, or noncontracting
scales. Positivity and strict contraction are hypotheses of the results
here. We leave historical priority open.

The preserved self-review checked coefficient and eigenvector notation,
logarithm and power domains, seed and child interval endpoints, and both
vector orientations. Its recorded conclusion was that no unresolved gap had
been identified in that argument. This is a statement about the scope and
outcome of that review, not a substitute for independent verification.

\hypertarget{w13:v11-coupled_inverse_full-verification-scope}{%
\section*{Coupled inverse: verification scope}\label{w13:v11-coupled_inverse_full-verification-scope}}

The identities above are algebraic and the proofs use exact positive
parameters. The companion check script compares the first coefficients
against the full independent recursion, verifies the factorization over
a rational grid, checks the candidate-selection formulas, and tests both
reduction surfaces by comparing many exact Taylor coefficients. Finite
checks test the implementation and the worked examples. The equivalence
and recovery theorems follow from the proofs.

Historical priority of these specific statements remains a separate
literature question.
%
\FrontChapter{Notation and glossary}\label{w13:glossary}
Notation is defined locally when each family is introduced. The same letter
can serve different roles in different sections. In particular, $a$ is an
arithmetic weight parameter in Section~\ref{w13:ch:arithmetic}, a contraction in
Section~\ref{w13:ch:coupled}, and a spectral shift in Appendix~\ref{w13:app:spectral}.

\begin{description}
\setlength{\itemsep}{8pt}
\item[Contracted feedback $T_{q,r}$.] The normalized odd entire solution of
$T'_{q,r}(z)=1+T_{q,r}(qz)T_{q,r}(rz)$, $T_{q,r}(0)=0$, for $0<q,r<1$.
The diagonal notation is $f_q=T_{q,q}$.
\item[Feedback bank $F_\Theta$.] A finite collection of channels with
$h_j\ge0$, $\sum_jh_j=1$ and $0<q_j,r_j<1$, entering
$F_\Theta'=1+\sum_jh_jF_\Theta(q_jz)F_\Theta(r_jz)$.
Zero-weight channels are removed before taking an active-channel maximum.
\item[Maximum modulus and entire order.] $M_f(R)=\max_{|z|=R}|f(z)|$.
For a nonpolynomial entire function,
\[
\rho(f)=\limsup_{R\to\infty}\frac{\log\log M_f(R)}{\log R}.
\]
At positive finite order $\rho$, the lower and upper types used here are the
liminf and limsup of $\log M_f(R)/R^\rho$. Their equality is not assumed.
\item[Coupled pair $(U,V)$.] The normalized entire solution of
$U'=1+U(qz)V(rz)$, $V'=1+U(az)V(bz)$ and $U(0)=V(0)=0$,
with $q,r,a,b\in(0,1)$.
\item[Perron balance.] $\operatorname{spr}P$ denotes the spectral radius of
a matrix. The characteristic exponent satisfies
$\operatorname{spr}\begin{pmatrix}q^\rho&r^\rho\\a^\rho&b^\rho\end{pmatrix}=1$.
A positive right eigenvector gives the proportions of the two type vectors.
\item[Arithmetic depth $A_{a,\beta,Q}$.] The entire sum
$\sum_{n\ge2,\ (n,Q)=1}\mu(n)^2n^{-2a}(1-n^{-\beta})^{2s}$, with
$a>1/2$, $\beta>0$, $Q\ge1$ integer and the real logarithm in the complex power.
The atom $n=1$ is excluded at every depth.
\item[Möbius function and modulus radical.] $\mu(1)=1$.
For a product of $k$ distinct primes, $\mu(n)=(-1)^k$.
If a prime square divides $n$, then $\mu(n)=0$.
The radical $\operatorname{rad}(Q)=\prod_{p\mid Q}p$ records the excluded
prime set, with $\operatorname{rad}(1)=1$.
\item[Squarefree Dirichlet sum.] For $v>1$,
$Z_Q(v)=\zeta(v)\zeta(2v)^{-1}\prod_{p\mid Q}(1+p^{-v})^{-1}$.
The unrestricted notation is $D(v)=Z_1(v)$. Thus
$A_{a,\beta,Q}(0)=Z_Q(2a)-1$.
\item[Prime-sieve measure.] $\nu_{F,\boldsymbol\lambda}$ is the arithmetic
atomic measure obtained by multiplying the mass at $x_n=(1-n^{-2})^2$ by
$\prod_{p\in F}(1+\lambda_p\mathbf1_{p\mid n})$.
It is positive exactly when every real strength satisfies $\lambda_p\ge-1$.
\item[Hankel order and polynomial degree.] For moments $M_j=\int x^j\dd\nu$,
the order-$m$ matrix is $H_m=[M_{i+j}]_{0\le i,j<m}$.
It tests quadratic forms of real polynomials of degree at most $m-1$.
At depth $k$, the matrix is $[M_{k+i+j}]_{0\le i,j<m}$.
An order-five test therefore covers degree four, not degree five.
\item[Signed quadratic form.] For real polynomials,
$Q_\nu(f)=\int f(x)^2\dd\nu(x)$. On a positive measure it is a squared
norm. On a signed measure it may be negative and is not a norm.
\item[Orbit spectral zeta $\mathcal Z_N$.] Let
$d_N(w)=\sum_{n\ge0}(-1)^nw^n/(Nn)!$ and $D_N(z)=d_N(z^N)$, $N\ge2$.
The series $\mathcal Z_N(s)=\sum_jw_j^{-s}$ initially runs over the zeros
$w_j$ of $d_N$, counted with multiplicity, for $\Re s>1/N$.
Each $w_j$ represents one $N$-fold rotation orbit of zeros of $D_N$.
Powers use $\operatorname{Arg}w\in(-\pi,\pi]$.
\item[Rising factorial.] $(s)_k=s(s+1)\cdots(s+k-1)$ for $k\ge1$, and
$(s)_0=1$. It occurs in the shifted spectral residues.
\item[Coefficient conventions.] An ordinary generating function uses
$\sum_na_nz^n$. An exponential generating function uses
$\sum_na_nz^n/n!$. Their product and shift rules differ.
\item[Polyphase section and finite taps.] Polyphase splits a coefficient
sequence by residue class. Finite impulse response (FIR) taps act by finite
ordinary convolution. A phase matrix must retain the carry delay when a tap
crosses a residue-class boundary. This is not the Hurwitz product of
exponential generating functions.
\item[Resolution certificate.] An explicit bound or rational witness for a
structural distinction at a specified radius, precision or polynomial
degree. A sufficient threshold need not be optimal.
\end{description}

The word \emph{packet} describes several analytic, arithmetic and spectral
representations. Its meaning is fixed by the objects and maps in each
construction, not by an assumed equivalence among the families.
%
\par\medskip\phantomsection\label{w13:references}
\noindent\textit{Sources.} The archive documents the arithmetic construction
and the comparisons with the Gamma--Laguerre family. We cite the classical
definitions and results that enter the proofs and selected related constructions.


\KMfinish

\KMstart{A14}\def\KMnumber{14}
\def\KMchap{14}\def\KMguide{kmpart5}\def\KMpart{V}\def\KMrunning{Polyphase differential lifts}\def\KMbridge{We apply the projections of \hyperlink{work07}{Chapter~7} to a differential equation. Multiplication by the variable moves one residue class of exponents to the next, while the Euler derivative preserves each class. This gives a matrix equation for the sections.}
\def\chaptername{Chapter 14\space\textperiodcentered\space\S}
\KMreset{algorithm}
\KMreset{boundary}
\KMreset{conjecture}
\KMreset{corollary}
\KMreset{definition}
\KMreset{example}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{remark}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother

\hypersetup{
  pdftitle={Projector-Generated Special Functions I},
  pdfauthor={Komorebi P.},
  pdfsubject={Polyphase differential lifts, Bernoulli-Lerch wavelets, cyclotomic details, and Mobius coherence}
}

\allowdisplaybreaks

\definecolor{Ink}{gray}{0}
\colorlet{Blue}{KMnavy}
\colorlet{Teal}{KMteal}
\colorlet{Orange}{KMochre}
\colorlet{Magenta}{KMplum}
\colorlet{Red}{KMrust}
\definecolor{Paper}{gray}{1}
\definecolor{Muted}{gray}{0.2039}
\definecolor{CodeBG}{gray}{0.9529}

\color{black}
\color{black}

\raggedbottom

\renewcommand{\headrulewidth}{0.4pt}

\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Worked example}
\newtheorem{algorithm}[theorem]{Algorithm}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{boundary}[theorem]{Boundary statement}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\e}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\Bfrak}{\mathfrak B}
\newcommand{\Wcal}{\mathcal W}
\newcommand{\Ccal}{\mathcal C}
\newcommand{\Rcal}{\mathcal R}
\newcommand{\Mcal}{\mathcal M}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\abs}[1]{\left\lvert#1\right\rvert}
\newcommand{\ip}[2]{\left\langle#1,#2\right\rangle}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\rank}{\operatorname{rank}}

\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}

\lstdefinestyle{pythonstyle}{
  language=Python,
  basicstyle=\ttfamily\scriptsize,
  backgroundcolor=\color{CodeBG},
  frame=single,
  rulecolor=\color{Muted!45},
  breaklines=true,
  breakatwhitespace=false,
  showstringspaces=false,
  numbers=left,
  numberstyle=\tiny\color{Muted},
  numbersep=7pt,
  tabsize=4,
  columns=fullflexible,
  keepspaces=true
}
\lstset{style=pythonstyle}

\newcommand{\FigureWide}[3]{%
\begin{figure}[!htbp]
\centering
\KMchaptergraphic[width=\textwidth,height=0.51\textheight,keepaspectratio]{#1.pdf}
\caption[{#2}]{#2 #3}
\label{w14:fig:#1}
\end{figure}
}

\newcommand{\InlinePart}[1]{%
\FloatBarrier
\Needspace{10\baselineskip}
\refstepcounter{part}%
\addcontentsline{toc}{part}{\protect\numberline{\thepart}#1}%
\vspace{1.4em}
{\color{Blue}\Large\bfseries Part \thepart\par}
\vspace{0.2em}
{\color{Blue}\LARGE\bfseries #1\par}
\vspace{0.9em}
}

\newcommand{\FlowChapter}[1]{%
\FloatBarrier
\Needspace{14\baselineskip}
\refstepcounter{chapter}%
\setcounter{section}{0}%
\setcounter{subsection}{0}%
\addcontentsline{toc}{chapter}{\protect\numberline{\thechapter}#1}%

\vspace{1.3em}
{\color{Muted}\large\bfseries Chapter \thechapter\par}
\vspace{0.15em}
{\LARGE\bfseries #1\par}
\vspace{0.9em}
}

\title[Projector-Generated Special Functions I]{Projector-Generated Special Functions I: Polyphase differential lifts and Bernoulli--Lerch wavelets}
\author{Komorebi P.}
\date{}
\renewcommand{\FlowChapter}[1]{\chapter{#1}}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}
\providecommand{\openany}{}\renewcommand{\cleardoublepage}{\clearpage}
\renewenvironment{abstract}{\par\smallskip\begin{quotation}\small\noindent\textsc{Abstract.}\enspace}{\end{quotation}\medskip}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother
\makeatletter
\@ifundefined{color@Ink}{}{\colorlet{Ink}{black}}%
\@ifundefined{color@Muted}{}{\colorlet{Muted}{black}}%
\@ifundefined{color@Blue}{}{\colorlet{Blue}{black}}%
\@ifundefined{color@Teal}{}{\colorlet{Teal}{black}}%
\renewcommand{\InlinePart}[1]{\part{#1}}

\ifdefined\hypersetup\hypersetup{hidelinks,colorlinks=false,linkcolor=black,citecolor=black,urlcolor=black}\fi

\makeatother

\KMbegin
\counterwithout*{figure}{chapter}\counterwithout*{table}{chapter}
\expandafter\def\csname KMF/14/01_polyphase_partition.pdf\endcsname{1}%
\expandafter\def\csname KMP/14/01_polyphase_partition.pdf\endcsname{1}
\expandafter\def\csname KMF/14/02_carry_shift.pdf\endcsname{2}%
\expandafter\def\csname KMP/14/02_carry_shift.pdf\endcsname{2}
\expandafter\def\csname KMF/14/03_exponential_sections.pdf\endcsname{3}%
\expandafter\def\csname KMP/14/03_exponential_sections.pdf\endcsname{3}

\expandafter\def\csname KMF/14/05_operator_lift_map.pdf\endcsname{4}%
\expandafter\def\csname KMP/14/05_operator_lift_map.pdf\endcsname{4}
\expandafter\def\csname KMF/14/06_bessel_sections.pdf\endcsname{5}%
\expandafter\def\csname KMP/14/06_bessel_sections.pdf\endcsname{5}
\expandafter\def\csname KMF/14/07_bernoulli_packet_reconstruction.pdf\endcsname{6}%
\expandafter\def\csname KMP/14/07_bernoulli_packet_reconstruction.pdf\endcsname{6}
\expandafter\def\csname KMF/14/08_bernoulli_refinement_tree.pdf\endcsname{7}%
\expandafter\def\csname KMP/14/08_bernoulli_refinement_tree.pdf\endcsname{7}
\expandafter\def\csname KMF/14/09_cyclotomic_details.pdf\endcsname{8}%
\expandafter\def\csname KMP/14/09_cyclotomic_details.pdf\endcsname{8}
\expandafter\def\csname KMF/14/10_cyclotomic_parseval.pdf\endcsname{9}%
\expandafter\def\csname KMP/14/10_cyclotomic_parseval.pdf\endcsname{9}
\expandafter\def\csname KMF/14/11_bernoulli_euler_channels.pdf\endcsname{10}%
\expandafter\def\csname KMP/14/11_bernoulli_euler_channels.pdf\endcsname{10}
\expandafter\def\csname KMF/14/12_packet_wronskians.pdf\endcsname{11}%
\expandafter\def\csname KMP/14/12_packet_wronskians.pdf\endcsname{11}
\expandafter\def\csname KMF/14/13_wronskian_root_counts.pdf\endcsname{12}%
\expandafter\def\csname KMP/14/13_wronskian_root_counts.pdf\endcsname{12}
\expandafter\def\csname KMF/14/14_cyclotomic_norms.pdf\endcsname{13}%
\expandafter\def\csname KMP/14/14_cyclotomic_norms.pdf\endcsname{13}
\expandafter\def\csname KMF/14/15_mobius_kernel_localization.pdf\endcsname{14}%
\expandafter\def\csname KMP/14/15_mobius_kernel_localization.pdf\endcsname{14}
\expandafter\def\csname KMF/14/16_mertens_wavelet.pdf\endcsname{15}%
\expandafter\def\csname KMP/14/16_mertens_wavelet.pdf\endcsname{15}
\expandafter\def\csname KMF/14/17_energy_asymptotic.pdf\endcsname{16}%
\expandafter\def\csname KMP/14/17_energy_asymptotic.pdf\endcsname{16}
\expandafter\def\csname KMF/14/18_mass_and_dimension.pdf\endcsname{17}%
\expandafter\def\csname KMP/14/18_mass_and_dimension.pdf\endcsname{17}
\expandafter\def\csname KMF/14/19_coherence_ratio.pdf\endcsname{18}%
\expandafter\def\csname KMP/14/19_coherence_ratio.pdf\endcsname{18}
\expandafter\def\csname KMF/14/20_log_time_signal.pdf\endcsname{19}%
\expandafter\def\csname KMP/14/20_log_time_signal.pdf\endcsname{19}
\expandafter\def\csname KMF/14/21_long_time_power.pdf\endcsname{20}%
\expandafter\def\csname KMP/14/21_long_time_power.pdf\endcsname{20}
\expandafter\def\csname KMF/14/22_polyphase_mobius_packets.pdf\endcsname{21}%
\expandafter\def\csname KMP/14/22_polyphase_mobius_packets.pdf\endcsname{21}
\expandafter\def\csname KMF/14/23_character_packets.pdf\endcsname{22}%
\expandafter\def\csname KMP/14/23_character_packets.pdf\endcsname{22}
\expandafter\def\csname KMF/14/24_quantum_operator_pipeline.pdf\endcsname{23}%
\expandafter\def\csname KMP/14/24_quantum_operator_pipeline.pdf\endcsname{23}
\expandafter\def\csname KMF/14/25_function_family_map.pdf\endcsname{24}%
\expandafter\def\csname KMP/14/25_function_family_map.pdf\endcsname{24}
\expandafter\def\csname KMF/14/26_status_map.pdf\endcsname{25}%
\expandafter\def\csname KMP/14/26_status_map.pdf\endcsname{25}
\expandafter\def\csname KMF/14/figures/01_polyphase_partition.pdf\endcsname{1}%
\expandafter\def\csname KMP/14/figures/01_polyphase_partition.pdf\endcsname{1}
\expandafter\def\csname KMF/14/figures/02_carry_shift.pdf\endcsname{2}%
\expandafter\def\csname KMP/14/figures/02_carry_shift.pdf\endcsname{2}
\expandafter\def\csname KMF/14/figures/03_exponential_sections.pdf\endcsname{3}%
\expandafter\def\csname KMP/14/figures/03_exponential_sections.pdf\endcsname{3}

\expandafter\def\csname KMF/14/figures/05_operator_lift_map.pdf\endcsname{4}%
\expandafter\def\csname KMP/14/figures/05_operator_lift_map.pdf\endcsname{4}
\expandafter\def\csname KMF/14/figures/06_bessel_sections.pdf\endcsname{5}%
\expandafter\def\csname KMP/14/figures/06_bessel_sections.pdf\endcsname{5}
\expandafter\def\csname KMF/14/figures/07_bernoulli_packet_reconstruction.pdf\endcsname{6}%
\expandafter\def\csname KMP/14/figures/07_bernoulli_packet_reconstruction.pdf\endcsname{6}
\expandafter\def\csname KMF/14/figures/08_bernoulli_refinement_tree.pdf\endcsname{7}%
\expandafter\def\csname KMP/14/figures/08_bernoulli_refinement_tree.pdf\endcsname{7}
\expandafter\def\csname KMF/14/figures/09_cyclotomic_details.pdf\endcsname{8}%
\expandafter\def\csname KMP/14/figures/09_cyclotomic_details.pdf\endcsname{8}
\expandafter\def\csname KMF/14/figures/10_cyclotomic_parseval.pdf\endcsname{9}%
\expandafter\def\csname KMP/14/figures/10_cyclotomic_parseval.pdf\endcsname{9}
\expandafter\def\csname KMF/14/figures/11_bernoulli_euler_channels.pdf\endcsname{10}%
\expandafter\def\csname KMP/14/figures/11_bernoulli_euler_channels.pdf\endcsname{10}
\expandafter\def\csname KMF/14/figures/12_packet_wronskians.pdf\endcsname{11}%
\expandafter\def\csname KMP/14/figures/12_packet_wronskians.pdf\endcsname{11}
\expandafter\def\csname KMF/14/figures/13_wronskian_root_counts.pdf\endcsname{12}%
\expandafter\def\csname KMP/14/figures/13_wronskian_root_counts.pdf\endcsname{12}
\expandafter\def\csname KMF/14/figures/14_cyclotomic_norms.pdf\endcsname{13}%
\expandafter\def\csname KMP/14/figures/14_cyclotomic_norms.pdf\endcsname{13}
\expandafter\def\csname KMF/14/figures/15_mobius_kernel_localization.pdf\endcsname{14}%
\expandafter\def\csname KMP/14/figures/15_mobius_kernel_localization.pdf\endcsname{14}
\expandafter\def\csname KMF/14/figures/16_mertens_wavelet.pdf\endcsname{15}%
\expandafter\def\csname KMP/14/figures/16_mertens_wavelet.pdf\endcsname{15}
\expandafter\def\csname KMF/14/figures/17_energy_asymptotic.pdf\endcsname{16}%
\expandafter\def\csname KMP/14/figures/17_energy_asymptotic.pdf\endcsname{16}
\expandafter\def\csname KMF/14/figures/18_mass_and_dimension.pdf\endcsname{17}%
\expandafter\def\csname KMP/14/figures/18_mass_and_dimension.pdf\endcsname{17}
\expandafter\def\csname KMF/14/figures/19_coherence_ratio.pdf\endcsname{18}%
\expandafter\def\csname KMP/14/figures/19_coherence_ratio.pdf\endcsname{18}
\expandafter\def\csname KMF/14/figures/20_log_time_signal.pdf\endcsname{19}%
\expandafter\def\csname KMP/14/figures/20_log_time_signal.pdf\endcsname{19}
\expandafter\def\csname KMF/14/figures/21_long_time_power.pdf\endcsname{20}%
\expandafter\def\csname KMP/14/figures/21_long_time_power.pdf\endcsname{20}
\expandafter\def\csname KMF/14/figures/22_polyphase_mobius_packets.pdf\endcsname{21}%
\expandafter\def\csname KMP/14/figures/22_polyphase_mobius_packets.pdf\endcsname{21}
\expandafter\def\csname KMF/14/figures/23_character_packets.pdf\endcsname{22}%
\expandafter\def\csname KMP/14/figures/23_character_packets.pdf\endcsname{22}
\expandafter\def\csname KMF/14/figures/24_quantum_operator_pipeline.pdf\endcsname{23}%
\expandafter\def\csname KMP/14/figures/24_quantum_operator_pipeline.pdf\endcsname{23}
\expandafter\def\csname KMF/14/figures/25_function_family_map.pdf\endcsname{24}%
\expandafter\def\csname KMP/14/figures/25_function_family_map.pdf\endcsname{24}
\expandafter\def\csname KMF/14/figures/26_status_map.pdf\endcsname{25}%
\expandafter\def\csname KMP/14/figures/26_status_map.pdf\endcsname{25}
\let\KMOriginalGraphics\includegraphics
\DeclareDocumentCommand{\KMchaptergraphic}{O{}m}{%
  \ifcsname KMF/14/#2\endcsname
    \typeout{KMF:14:\csname KMF/14/#2\endcsname}%
    \csname KMpacked/fig14-\csname KMF/14/#2\endcsname\endcsname{#1}%
  \else
    \PackageError{Volume}{Unknown graphic #2 in work 14}{Check the figure map.}%
  \fi
}

\KMflowchapter\KMflowpart\KMflexfloats

\hypersetup{pageanchor=true}
\setcounter{part}{\csname KMbackstate14part\endcsname}
\setcounter{chapter}{\csname KMbackstate14chapter\endcsname}
\setcounter{section}{\csname KMbackstate14section\endcsname}
\setcounter{subsection}{\csname KMbackstate14subsection\endcsname}
\setcounter{subsubsection}{\csname KMbackstate14subsubsection\endcsname}
\setcounter{equation}{\csname KMbackstate14equation\endcsname}
\setcounter{figure}{\csname KMbackstate14figure\endcsname}
\setcounter{table}{\csname KMbackstate14table\endcsname}
\setcounter{footnote}{\csname KMbackstate14footnote\endcsname}
\setcounter{tocdepth}{\csname KMbackstate14tocdepth\endcsname}
\setcounter{secnumdepth}{\csname KMbackstate14secnumdepth\endcsname}
\setcounter{theorem}{\csname KMbackstate14theorem\endcsname}
\KMstartapp[Appendix]{\pdfbookmark[1]{Appendix to Chapter 14}{kmappgroup14}We collect the identities used to pass from a projector to its coefficients.}
\appendix

\FlowChapter{Formula registry}\label{app:14:A}

\begingroup\small\renewcommand{\arraystretch}{.93}\setlength{\LTpre}{2pt}\setlength{\LTpost}{5pt}\begin{longtable}{L{0.25\textwidth}L{0.65\textwidth}}
\toprule
Object & Defining formula\\
\midrule
\endfirsthead
\toprule
Object & Defining formula\\
\midrule
\endhead
Polyphase section & $F_{M,r}(u)=\sum_{m\ge0}a_{Mm+r}u^m$\\
Carry shift & $C_M(u)_{0,M-1}=u$, $C_M(u)_{r,r-1}=1$\\
Packet Euler operator & $\Theta_M=Mu\partial_uI+\diag(0,\ldots,M-1)$\\
Bernoulli interpolation & $\Bfrak(z;a)=-z\zeta(1-z,a)$\\
Bernoulli packet & $\Bfrak_{M,r}(z;a)=-zM^{z-1}\zeta(1-z,(a+r)/M)$\\
Cyclotomic detail & $\Wcal_{M,r}^{(L,j)}=L^{-1/2}\sum_\ell\omega_L^{-j\ell}\Bfrak_{LM,r+\ell M}$\\
Cyclotomic EGF & $\sum_nW_{L,j}(n;a)t^n/n!=t\e^{at}/[\sqrt L(\omega_L^{-j}\e^t-1)]$\\
Packet Wronskian & $\mathcal D_{j,\ell}=\Wcal_j(z)\Wcal_\ell(z-1)-\Wcal_\ell(z)\Wcal_j(z-1)$\\
General transfer & $\Ccal_{a,\beta,\chi}(k,t)=\sum_{j=0}^k(-1)^j\binom{k}{j}/L(a+\beta j+\ii t,\chi)$\\
M\"obius form & $\Ccal=\sum_n\mu(n)\chi(n)n^{-a-\ii t}(1-n^{-\beta})^k$\\
Continuous companion & $\Rcal=x\sum_n\mu(n)\chi(n)n^{-a-\ii t}\e^{-x/n^\beta}$\\
Packet energy & $E_{a,\beta,\chi}=\sum_n\mu(n)^2|\chi(n)|^2n^{-2a}(1-n^{-\beta})^{2k}$\\
Coherence ratio & $\Gamma=|\Ccal|^2/E$\\
\bottomrule
\end{longtable}\endgroup

\KMfinish

\KMstart{A15}\def\KMnumber{15}
\def\KMchap{15}\def\KMguide{kmpart5}\def\KMpart{V}\def\KMrunning{Cyclotomic Stieltjes packets}\def\KMbridge{For the Bernoulli--Hurwitz sections we can also transform the residue index itself. A finite Fourier transform separates the mean from the other modes. We express their coefficients through generalized Stieltjes constants and isolate a positive energy on the squarefree integers.}
\def\chaptername{Chapter 15\space\textperiodcentered\space\S}
\KMreset{algorithm}
\KMreset{boundary}
\KMreset{conjecture}
\KMreset{corollary}
\KMreset{definition}
\KMreset{example}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{remark}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother

\allowdisplaybreaks

\hypersetup{
  pdftitle={Projector-Generated Special Functions II},
  pdfauthor={Komorebi P.},
  pdfsubject={Cyclotomic Stieltjes packets, positive energy resolvents, Gamma scaling, and character decoherence}
}

\definecolor{Ink}{gray}{0}
\colorlet{Blue}{KMnavy}
\colorlet{Teal}{KMteal}
\colorlet{Orange}{KMochre}
\colorlet{Magenta}{KMplum}
\colorlet{Red}{KMrust}
\definecolor{Paper}{gray}{1}
\definecolor{Muted}{gray}{0.2039}
\definecolor{CodeBG}{gray}{0.9529}

\color{black}
\color{black}

\raggedbottom

\renewcommand{\headrulewidth}{0.4pt}

\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Worked example}
\newtheorem{algorithm}[theorem]{Algorithm}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{boundary}[theorem]{Boundary statement}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\e}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\Bfrak}{\mathfrak B}
\newcommand{\Wcal}{\mathcal W}
\newcommand{\Vcal}{\mathcal V}
\newcommand{\Ncal}{\mathcal N}
\newcommand{\Ecal}{\mathcal E}
\newcommand{\Mcal}{\mathcal M}
\newcommand{\Ccal}{\mathcal C}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\abs}[1]{\left\lvert#1\right\rvert}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Corr}{\operatorname{Corr}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\E}{\mathbb E}
\newcommand{\ket}[1]{\left|#1\right\rangle}
\newcommand{\bra}[1]{\left\langle#1\right|}
\newcommand{\braket}[2]{\left\langle#1\middle|#2\right\rangle}

\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}

\lstdefinestyle{pythonstyle}{
  language=Python,
  basicstyle=\ttfamily\scriptsize,
  backgroundcolor=\color{CodeBG},
  frame=single,
  rulecolor=\color{Muted!45},
  breaklines=true,
  breakatwhitespace=false,
  showstringspaces=false,
  numbers=left,
  numberstyle=\tiny\color{Muted},
  numbersep=7pt,
  tabsize=4,
  columns=fullflexible,
  keepspaces=true
}
\lstset{style=pythonstyle}

\newcommand{\FigureWide}[3]{%
\begin{figure}[!htbp]
\centering
\KMchaptergraphic[width=\textwidth,height=0.51\textheight,keepaspectratio]{#1.pdf}
\caption[{#2}]{#2 #3}
\label{w15:fig:#1}
\end{figure}
}

\newcommand{\InlinePart}[1]{%
\FloatBarrier
\Needspace{10\baselineskip}
\refstepcounter{part}%
\addcontentsline{toc}{part}{\protect\numberline{\thepart}#1}%
\vspace{1.4em}
{\color{Blue}\Large\bfseries Part \thepart\par}
\vspace{0.2em}
{\color{Blue}\LARGE\bfseries #1\par}
\vspace{0.9em}
}

\newcommand{\FlowChapter}[1]{%
\FloatBarrier
\Needspace{14\baselineskip}
\refstepcounter{chapter}%
\setcounter{section}{0}%
\setcounter{subsection}{0}%
\addcontentsline{toc}{chapter}{\protect\numberline{\thechapter}#1}%

\vspace{1.3em}
{\color{Muted}\large\bfseries Chapter \thechapter\par}
\vspace{0.15em}
{\LARGE\bfseries #1\par}
\vspace{0.9em}
}

\title[Projector-Generated Special Functions II]{Projector-Generated Special Functions II: Cyclotomic Stieltjes packets, resultants and positive energy resolvents}
\author{Komorebi P.}
\date{}
\renewcommand{\FlowChapter}[1]{\chapter{#1}}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}
\providecommand{\openany}{}\renewcommand{\cleardoublepage}{\clearpage}
\renewenvironment{abstract}{\par\smallskip\begin{quotation}\small\noindent\textsc{Abstract.}\enspace}{\end{quotation}\medskip}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother
\makeatletter
\@ifundefined{color@Ink}{}{\colorlet{Ink}{black}}%
\@ifundefined{color@Muted}{}{\colorlet{Muted}{black}}%
\@ifundefined{color@Blue}{}{\colorlet{Blue}{black}}%
\@ifundefined{color@Teal}{}{\colorlet{Teal}{black}}%
\renewcommand{\InlinePart}[1]{\part{#1}}

\ifdefined\hypersetup\hypersetup{hidelinks,colorlinks=false,linkcolor=black,citecolor=black,urlcolor=black}\fi

\makeatother

\KMbegin
\counterwithout*{figure}{chapter}\counterwithout*{table}{chapter}
\expandafter\def\csname KMF/15/01_theory_pipeline.pdf\endcsname{1}%
\expandafter\def\csname KMP/15/01_theory_pipeline.pdf\endcsname{1}
\expandafter\def\csname KMF/15/02_stieltjes_packet_matrix.pdf\endcsname{2}%
\expandafter\def\csname KMP/15/02_stieltjes_packet_matrix.pdf\endcsname{2}
\expandafter\def\csname KMF/15/03_two_channel_germ.pdf\endcsname{3}%
\expandafter\def\csname KMP/15/03_two_channel_germ.pdf\endcsname{3}
\expandafter\def\csname KMF/15/04_character_L_derivatives.pdf\endcsname{4}%
\expandafter\def\csname KMP/15/04_character_L_derivatives.pdf\endcsname{4}
\expandafter\def\csname KMF/15/05_detail_variance_identity.pdf\endcsname{5}%
\expandafter\def\csname KMP/15/05_detail_variance_identity.pdf\endcsname{5}
\expandafter\def\csname KMF/15/06_bernoulli_euler_variance.pdf\endcsname{6}%
\expandafter\def\csname KMP/15/06_bernoulli_euler_variance.pdf\endcsname{6}
\expandafter\def\csname KMF/15/07_three_channel_variance.pdf\endcsname{7}%
\expandafter\def\csname KMP/15/07_three_channel_variance.pdf\endcsname{7}
\expandafter\def\csname KMF/15/08_primitive_resultants.pdf\endcsname{8}%
\expandafter\def\csname KMP/15/08_primitive_resultants.pdf\endcsname{8}
\expandafter\def\csname KMF/15/09_complete_monotonicity.pdf\endcsname{9}%
\expandafter\def\csname KMP/15/09_complete_monotonicity.pdf\endcsname{9}
\expandafter\def\csname KMF/15/10_hankel_positivity.pdf\endcsname{10}%
\expandafter\def\csname KMP/15/10_hankel_positivity.pdf\endcsname{10}
\expandafter\def\csname KMF/15/11_zero_free_resolvent.pdf\endcsname{11}%
\expandafter\def\csname KMP/15/11_zero_free_resolvent.pdf\endcsname{11}

\expandafter\def\csname KMF/15/13_energy_asymptotic.pdf\endcsname{12}%
\expandafter\def\csname KMP/15/13_energy_asymptotic.pdf\endcsname{12}
\expandafter\def\csname KMF/15/14_gamma_scaling.pdf\endcsname{13}%
\expandafter\def\csname KMP/15/14_gamma_scaling.pdf\endcsname{13}
\expandafter\def\csname KMF/15/15_gamma_convergence.pdf\endcsname{14}%
\expandafter\def\csname KMP/15/15_gamma_convergence.pdf\endcsname{14}
\expandafter\def\csname KMF/15/16_character_gram.pdf\endcsname{15}%
\expandafter\def\csname KMP/15/16_character_gram.pdf\endcsname{15}
\expandafter\def\csname KMF/15/17_character_decoherence.pdf\endcsname{16}%
\expandafter\def\csname KMP/15/17_character_decoherence.pdf\endcsname{16}
\expandafter\def\csname KMF/15/18_quantum_packet_pipeline.pdf\endcsname{17}%
\expandafter\def\csname KMP/15/18_quantum_packet_pipeline.pdf\endcsname{17}
\expandafter\def\csname KMF/15/19_status_map.pdf\endcsname{18}%
\expandafter\def\csname KMP/15/19_status_map.pdf\endcsname{18}
\expandafter\def\csname KMF/15/20_function_family_map.pdf\endcsname{19}%
\expandafter\def\csname KMP/15/20_function_family_map.pdf\endcsname{19}
\expandafter\def\csname KMF/15/figures/01_theory_pipeline.pdf\endcsname{1}%
\expandafter\def\csname KMP/15/figures/01_theory_pipeline.pdf\endcsname{1}
\expandafter\def\csname KMF/15/figures/02_stieltjes_packet_matrix.pdf\endcsname{2}%
\expandafter\def\csname KMP/15/figures/02_stieltjes_packet_matrix.pdf\endcsname{2}
\expandafter\def\csname KMF/15/figures/03_two_channel_germ.pdf\endcsname{3}%
\expandafter\def\csname KMP/15/figures/03_two_channel_germ.pdf\endcsname{3}
\expandafter\def\csname KMF/15/figures/04_character_L_derivatives.pdf\endcsname{4}%
\expandafter\def\csname KMP/15/figures/04_character_L_derivatives.pdf\endcsname{4}
\expandafter\def\csname KMF/15/figures/05_detail_variance_identity.pdf\endcsname{5}%
\expandafter\def\csname KMP/15/figures/05_detail_variance_identity.pdf\endcsname{5}
\expandafter\def\csname KMF/15/figures/06_bernoulli_euler_variance.pdf\endcsname{6}%
\expandafter\def\csname KMP/15/figures/06_bernoulli_euler_variance.pdf\endcsname{6}
\expandafter\def\csname KMF/15/figures/07_three_channel_variance.pdf\endcsname{7}%
\expandafter\def\csname KMP/15/figures/07_three_channel_variance.pdf\endcsname{7}
\expandafter\def\csname KMF/15/figures/08_primitive_resultants.pdf\endcsname{8}%
\expandafter\def\csname KMP/15/figures/08_primitive_resultants.pdf\endcsname{8}
\expandafter\def\csname KMF/15/figures/09_complete_monotonicity.pdf\endcsname{9}%
\expandafter\def\csname KMP/15/figures/09_complete_monotonicity.pdf\endcsname{9}
\expandafter\def\csname KMF/15/figures/10_hankel_positivity.pdf\endcsname{10}%
\expandafter\def\csname KMP/15/figures/10_hankel_positivity.pdf\endcsname{10}
\expandafter\def\csname KMF/15/figures/11_zero_free_resolvent.pdf\endcsname{11}%
\expandafter\def\csname KMP/15/figures/11_zero_free_resolvent.pdf\endcsname{11}

\expandafter\def\csname KMF/15/figures/13_energy_asymptotic.pdf\endcsname{12}%
\expandafter\def\csname KMP/15/figures/13_energy_asymptotic.pdf\endcsname{12}
\expandafter\def\csname KMF/15/figures/14_gamma_scaling.pdf\endcsname{13}%
\expandafter\def\csname KMP/15/figures/14_gamma_scaling.pdf\endcsname{13}
\expandafter\def\csname KMF/15/figures/15_gamma_convergence.pdf\endcsname{14}%
\expandafter\def\csname KMP/15/figures/15_gamma_convergence.pdf\endcsname{14}
\expandafter\def\csname KMF/15/figures/16_character_gram.pdf\endcsname{15}%
\expandafter\def\csname KMP/15/figures/16_character_gram.pdf\endcsname{15}
\expandafter\def\csname KMF/15/figures/17_character_decoherence.pdf\endcsname{16}%
\expandafter\def\csname KMP/15/figures/17_character_decoherence.pdf\endcsname{16}
\expandafter\def\csname KMF/15/figures/18_quantum_packet_pipeline.pdf\endcsname{17}%
\expandafter\def\csname KMP/15/figures/18_quantum_packet_pipeline.pdf\endcsname{17}
\expandafter\def\csname KMF/15/figures/19_status_map.pdf\endcsname{18}%
\expandafter\def\csname KMP/15/figures/19_status_map.pdf\endcsname{18}
\expandafter\def\csname KMF/15/figures/20_function_family_map.pdf\endcsname{19}%
\expandafter\def\csname KMP/15/figures/20_function_family_map.pdf\endcsname{19}
\let\KMOriginalGraphics\includegraphics
\DeclareDocumentCommand{\KMchaptergraphic}{O{}m}{%
  \ifcsname KMF/15/#2\endcsname
    \typeout{KMF:15:\csname KMF/15/#2\endcsname}%
    \csname KMpacked/fig15-\csname KMF/15/#2\endcsname\endcsname{#1}%
  \else
    \PackageError{Volume}{Unknown graphic #2 in work 15}{Check the figure map.}%
  \fi
}

\KMflowchapter\KMflowpart\KMflexfloats

\hypersetup{pageanchor=true}
\setcounter{part}{\csname KMbackstate15part\endcsname}
\setcounter{chapter}{\csname KMbackstate15chapter\endcsname}
\setcounter{section}{\csname KMbackstate15section\endcsname}
\setcounter{subsection}{\csname KMbackstate15subsection\endcsname}
\setcounter{subsubsection}{\csname KMbackstate15subsubsection\endcsname}
\setcounter{equation}{\csname KMbackstate15equation\endcsname}
\setcounter{figure}{\csname KMbackstate15figure\endcsname}
\setcounter{table}{\csname KMbackstate15table\endcsname}
\setcounter{footnote}{\csname KMbackstate15footnote\endcsname}
\setcounter{tocdepth}{\csname KMbackstate15tocdepth\endcsname}
\setcounter{secnumdepth}{\csname KMbackstate15secnumdepth\endcsname}
\setcounter{theorem}{\csname KMbackstate15theorem\endcsname}
\KMstartapp{\pdfbookmark[1]{Appendices to Chapter 15}{kmappgroup15}We collect the packet identities, then compare their predictions with finite calculations.}
\appendix
\begingroup\def\KMnumber{A15}
\KMindex{Appendix contents}{k}
\endgroup

\FlowChapter{Formula registry}\label{app:15:A}

\begingroup\small\setlength{\LTpre}{5pt}\setlength{\LTpost}{5pt}\begin{longtable}{L{0.31\textwidth}L{0.61\textwidth}}
\toprule
Object & Exact formula\\
\midrule
\endfirsthead
\toprule
Object & Exact formula\\
\midrule
\endhead
Cyclotomic Stieltjes packet & $G_{j,m}(a)=L^{-1/2}\sum_\ell\omega_L^{-j\ell}\gamma_m(q_\ell)$\\
Detail germ & $W_j(z;a)=Q^{-1}\e^{z\log Q}[\sqrt L\delta_{j0}-\sum_mG_{j,m}z^{m+1}/m!]$\\
Character transform & $S_m(\chi)=(-1)^mq\sum_{h\le m}\binom mh(\log q)^{m-h}L^{(h)}(1,\chi)$\\
Detail variance & $\Vcal_L=\sum b_\ell^2-L^{-1}(\sum b_\ell)^2$\\
Primitive resultant & $\Ncal=\Res(\Phi_L,P)$\\
Packet energy & $E(k)=\sum_nw_nx_n^k$\\
Complete monotonicity & $(-1)^m\Delta^mE(k)=\sum_nw_nx_n^k(1-x_n)^m$\\
Resolvent & $\Ecal(z)=\sum_nw_n/(1-zx_n)$\\
Zeta-ratio coordinate & $E(k)=\sum_{j=0}^{2k}(-1)^j\binom{2k}{j}D_q(2a+\beta j)$\\
Energy asymptotic & $E(k)\sim(\delta_q/\beta)\Gamma(\alpha)(2k)^{-\alpha}$\\
Gamma coordinate & $U_k=2k/n^\beta\Rightarrow\operatorname{Gamma}(\alpha,1)$\\
Character decoherence & $\Corr(\chi,\psi)=O(k^{-1/(2\beta)})$ for $\chi\ne\psi$\\
\bottomrule
\end{longtable}\endgroup

\FlowChapter{Energy, quantiles and character correlations}\label{app:15:B}
\KMevidence{Numerical comparison}
We compared the rescaled energy with its limiting value, estimated the quantiles of the limiting Gamma law, and measured the off-diagonal character correlations. The supplement gives the individual values. The recorded run passed all 61 internal checks. A separate suite of 18 tests recomputes the principal identities independently. The limiting law follows from the argument above.

\KMfinish

\KMstart{A16}\def\KMnumber{16}
\def\KMchap{16}\def\KMguide{kmpart5}\def\KMpart{V}\def\KMrunning{Squarefree moments and Jacobi matrices}\def\KMbridge{Varying the depth in \hyperlink{work15}{Chapter~15} gives the moments of a single positive measure. How many of them can we preserve in a finite model? The leading \(m\times m\) Jacobi matrix and the total mass recover the moments of degrees \(0\) through \(2m-1\).}
\def\chaptername{Chapter 16\space\textperiodcentered\space\S}
\KMreset{algorithm}
\KMreset{boundary}
\KMreset{conjecture}
\KMreset{corollary}
\KMreset{definition}
\KMreset{example}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{remark}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother

\allowdisplaybreaks

\hypersetup{
  pdftitle={Projector-Generated Special Functions III},
  pdfauthor={Komorebi P.},
  pdfsubject={Squarefree Stieltjes-Jacobi functions, Laguerre packet universality, Hankel determinants, and moment-exact reduction}
}

\definecolor{Ink}{gray}{0}
\colorlet{Blue}{KMnavy}
\colorlet{Teal}{KMteal}
\colorlet{Orange}{KMochre}
\colorlet{Magenta}{KMplum}
\colorlet{Red}{KMrust}
\definecolor{Paper}{gray}{1}
\definecolor{Muted}{gray}{0.2039}
\definecolor{CodeBG}{gray}{0.9529}

\color{black}
\color{black}

\raggedbottom

\renewcommand{\headrulewidth}{0.4pt}

\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Worked example}
\newtheorem{algorithm}[theorem]{Algorithm}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{boundary}[theorem]{Boundary statement}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\e}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\Ecal}{\mathcal E}
\newcommand{\Jcal}{\mathcal J}
\newcommand{\Kcal}{\mathcal K}
\newcommand{\Mcal}{\mathcal M}
\newcommand{\Pcal}{\mathcal P}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\abs}[1]{\left\lvert#1\right\rvert}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Expect}{\mathbb E}
\newcommand{\ket}[1]{\left|#1\right\rangle}
\newcommand{\bra}[1]{\left\langle#1\right|}
\newcommand{\braket}[2]{\left\langle#1\middle|#2\right\rangle}
\newcommand{\inner}[2]{\left\langle#1,#2\right\rangle}

\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}

\lstdefinestyle{pythonstyle}{
  language=Python,
  basicstyle=\ttfamily\scriptsize,
  backgroundcolor=\color{CodeBG},
  frame=single,
  rulecolor=\color{Muted!45},
  breaklines=true,
  breakatwhitespace=false,
  showstringspaces=false,
  numbers=left,
  numberstyle=\tiny\color{Muted},
  numbersep=7pt,
  tabsize=4,
  columns=fullflexible,
  keepspaces=true
}
\lstset{style=pythonstyle}

\newcommand{\KMheight}{0.51}
\newcommand{\FigureWide}[3]{%
\begin{figure}[!htbp]
\centering
\KMchaptergraphic[width=\textwidth,height=\KMheight\textheight,keepaspectratio]{#1.pdf}
\caption[{#2}]{#2 #3}
\label{w16:fig:#1}
\end{figure}
}

\newcommand{\InlinePart}[1]{%
\FloatBarrier
\Needspace{10\baselineskip}
\refstepcounter{part}%
\addcontentsline{toc}{part}{\protect\numberline{\thepart}#1}%
\vspace{1.4em}
{\color{Blue}\Large\bfseries Part \thepart\par}
\vspace{0.2em}
{\color{Blue}\LARGE\bfseries #1\par}
\vspace{0.9em}
}

\newcommand{\FlowChapter}[1]{%
\FloatBarrier
\Needspace{14\baselineskip}
\refstepcounter{chapter}%
\setcounter{section}{0}%
\setcounter{subsection}{0}%
\addcontentsline{toc}{chapter}{\protect\numberline{\thechapter}#1}%

\vspace{1.3em}
{\color{Muted}\large\bfseries Chapter \thechapter\par}
\vspace{0.15em}
{\LARGE\bfseries #1\par}
\vspace{0.9em}
}

\title[Projector-Generated Special Functions III]{Projector-Generated Special Functions III: Squarefree Stieltjes--Jacobi functions and Hankel determinants}
\author{Komorebi P.}
\date{}
\renewcommand{\FlowChapter}[1]{\chapter{#1}}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}
\providecommand{\openany}{}\renewcommand{\cleardoublepage}{\clearpage}
\renewenvironment{abstract}{\par\smallskip\begin{quotation}\small\noindent\textsc{Abstract.}\enspace}{\end{quotation}\medskip}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother
\makeatletter
\@ifundefined{color@Ink}{}{\colorlet{Ink}{black}}%
\@ifundefined{color@Muted}{}{\colorlet{Muted}{black}}%
\@ifundefined{color@Blue}{}{\colorlet{Blue}{black}}%
\@ifundefined{color@Teal}{}{\colorlet{Teal}{black}}%
\renewcommand{\InlinePart}[1]{\part{#1}}

\ifdefined\hypersetup\hypersetup{hidelinks,colorlinks=false,linkcolor=black,citecolor=black,urlcolor=black}\fi

\makeatother

\KMbegin
\counterwithout*{figure}{chapter}\counterwithout*{table}{chapter}
\expandafter\def\csname KMF/16/01_theory_pipeline.pdf\endcsname{1}%
\expandafter\def\csname KMP/16/01_theory_pipeline.pdf\endcsname{1}
\expandafter\def\csname KMF/16/02_squarefree_packet_measure.pdf\endcsname{2}%
\expandafter\def\csname KMP/16/02_squarefree_packet_measure.pdf\endcsname{2}
\expandafter\def\csname KMF/16/03_positive_contraction.pdf\endcsname{3}%
\expandafter\def\csname KMP/16/03_positive_contraction.pdf\endcsname{3}
\expandafter\def\csname KMF/16/04_energy_decay.pdf\endcsname{4}%
\expandafter\def\csname KMP/16/04_energy_decay.pdf\endcsname{4}
\expandafter\def\csname KMF/16/05_total_positivity.pdf\endcsname{5}%
\expandafter\def\csname KMP/16/05_total_positivity.pdf\endcsname{5}
\expandafter\def\csname KMF/16/06_edge_cusp.pdf\endcsname{6}%
\expandafter\def\csname KMP/16/06_edge_cusp.pdf\endcsname{6}
\expandafter\def\csname KMF/16/07_global_jacobi.pdf\endcsname{7}%
\expandafter\def\csname KMP/16/07_global_jacobi.pdf\endcsname{7}
\expandafter\def\csname KMF/16/08_continued_fraction.pdf\endcsname{8}%
\expandafter\def\csname KMP/16/08_continued_fraction.pdf\endcsname{8}
\expandafter\def\csname KMF/16/09_pade_approximants.pdf\endcsname{9}%
\expandafter\def\csname KMP/16/09_pade_approximants.pdf\endcsname{9}
\expandafter\def\csname KMF/16/10_poles_and_weights.pdf\endcsname{10}%
\expandafter\def\csname KMP/16/10_poles_and_weights.pdf\endcsname{10}
\expandafter\def\csname KMF/16/11_moment_matching.pdf\endcsname{11}%
\expandafter\def\csname KMP/16/11_moment_matching.pdf\endcsname{11}
\expandafter\def\csname KMF/16/12_gamma_tilt.pdf\endcsname{12}%
\expandafter\def\csname KMP/16/12_gamma_tilt.pdf\endcsname{1}
\expandafter\def\csname KMF/16/13_laguerre_polynomial_limit.pdf\endcsname{13}%
\expandafter\def\csname KMP/16/13_laguerre_polynomial_limit.pdf\endcsname{2}
\expandafter\def\csname KMF/16/14_recurrence_coefficients.pdf\endcsname{14}%
\expandafter\def\csname KMP/16/14_recurrence_coefficients.pdf\endcsname{3}
\expandafter\def\csname KMF/16/15_hankel_determinants.pdf\endcsname{15}%
\expandafter\def\csname KMP/16/15_hankel_determinants.pdf\endcsname{4}
\expandafter\def\csname KMF/16/16_christoffel_darboux.pdf\endcsname{16}%
\expandafter\def\csname KMP/16/16_christoffel_darboux.pdf\endcsname{5}
\expandafter\def\csname KMF/16/17_gauss_laguerre_limit.pdf\endcsname{17}%
\expandafter\def\csname KMP/16/17_gauss_laguerre_limit.pdf\endcsname{6}
\expandafter\def\csname KMF/16/18_moment_exact_reduction.pdf\endcsname{18}%
\expandafter\def\csname KMP/16/18_moment_exact_reduction.pdf\endcsname{7}
\expandafter\def\csname KMF/16/19_parameter_universality.pdf\endcsname{19}%
\expandafter\def\csname KMP/16/19_parameter_universality.pdf\endcsname{8}
\expandafter\def\csname KMF/16/20_dependency_map.pdf\endcsname{20}%
\expandafter\def\csname KMP/16/20_dependency_map.pdf\endcsname{9}
\expandafter\def\csname KMF/16/21_status_boundary.pdf\endcsname{21}%
\expandafter\def\csname KMP/16/21_status_boundary.pdf\endcsname{10}
\expandafter\def\csname KMF/16/22_function_family_map.pdf\endcsname{22}%
\expandafter\def\csname KMP/16/22_function_family_map.pdf\endcsname{11}
\expandafter\def\csname KMF/16/figures/01_theory_pipeline.pdf\endcsname{1}%
\expandafter\def\csname KMP/16/figures/01_theory_pipeline.pdf\endcsname{1}
\expandafter\def\csname KMF/16/figures/02_squarefree_packet_measure.pdf\endcsname{2}%
\expandafter\def\csname KMP/16/figures/02_squarefree_packet_measure.pdf\endcsname{2}
\expandafter\def\csname KMF/16/figures/03_positive_contraction.pdf\endcsname{3}%
\expandafter\def\csname KMP/16/figures/03_positive_contraction.pdf\endcsname{3}
\expandafter\def\csname KMF/16/figures/04_energy_decay.pdf\endcsname{4}%
\expandafter\def\csname KMP/16/figures/04_energy_decay.pdf\endcsname{4}
\expandafter\def\csname KMF/16/figures/05_total_positivity.pdf\endcsname{5}%
\expandafter\def\csname KMP/16/figures/05_total_positivity.pdf\endcsname{5}
\expandafter\def\csname KMF/16/figures/06_edge_cusp.pdf\endcsname{6}%
\expandafter\def\csname KMP/16/figures/06_edge_cusp.pdf\endcsname{6}
\expandafter\def\csname KMF/16/figures/07_global_jacobi.pdf\endcsname{7}%
\expandafter\def\csname KMP/16/figures/07_global_jacobi.pdf\endcsname{7}
\expandafter\def\csname KMF/16/figures/08_continued_fraction.pdf\endcsname{8}%
\expandafter\def\csname KMP/16/figures/08_continued_fraction.pdf\endcsname{8}
\expandafter\def\csname KMF/16/figures/09_pade_approximants.pdf\endcsname{9}%
\expandafter\def\csname KMP/16/figures/09_pade_approximants.pdf\endcsname{9}
\expandafter\def\csname KMF/16/figures/10_poles_and_weights.pdf\endcsname{10}%
\expandafter\def\csname KMP/16/figures/10_poles_and_weights.pdf\endcsname{10}
\expandafter\def\csname KMF/16/figures/11_moment_matching.pdf\endcsname{11}%
\expandafter\def\csname KMP/16/figures/11_moment_matching.pdf\endcsname{11}
\expandafter\def\csname KMF/16/figures/12_gamma_tilt.pdf\endcsname{12}%
\expandafter\def\csname KMP/16/figures/12_gamma_tilt.pdf\endcsname{1}
\expandafter\def\csname KMF/16/figures/13_laguerre_polynomial_limit.pdf\endcsname{13}%
\expandafter\def\csname KMP/16/figures/13_laguerre_polynomial_limit.pdf\endcsname{2}
\expandafter\def\csname KMF/16/figures/14_recurrence_coefficients.pdf\endcsname{14}%
\expandafter\def\csname KMP/16/figures/14_recurrence_coefficients.pdf\endcsname{3}
\expandafter\def\csname KMF/16/figures/15_hankel_determinants.pdf\endcsname{15}%
\expandafter\def\csname KMP/16/figures/15_hankel_determinants.pdf\endcsname{4}
\expandafter\def\csname KMF/16/figures/16_christoffel_darboux.pdf\endcsname{16}%
\expandafter\def\csname KMP/16/figures/16_christoffel_darboux.pdf\endcsname{5}
\expandafter\def\csname KMF/16/figures/17_gauss_laguerre_limit.pdf\endcsname{17}%
\expandafter\def\csname KMP/16/figures/17_gauss_laguerre_limit.pdf\endcsname{6}
\expandafter\def\csname KMF/16/figures/18_moment_exact_reduction.pdf\endcsname{18}%
\expandafter\def\csname KMP/16/figures/18_moment_exact_reduction.pdf\endcsname{7}
\expandafter\def\csname KMF/16/figures/19_parameter_universality.pdf\endcsname{19}%
\expandafter\def\csname KMP/16/figures/19_parameter_universality.pdf\endcsname{8}
\expandafter\def\csname KMF/16/figures/20_dependency_map.pdf\endcsname{20}%
\expandafter\def\csname KMP/16/figures/20_dependency_map.pdf\endcsname{9}
\expandafter\def\csname KMF/16/figures/21_status_boundary.pdf\endcsname{21}%
\expandafter\def\csname KMP/16/figures/21_status_boundary.pdf\endcsname{10}
\expandafter\def\csname KMF/16/figures/22_function_family_map.pdf\endcsname{22}%
\expandafter\def\csname KMP/16/figures/22_function_family_map.pdf\endcsname{11}
\let\KMOriginalGraphics\includegraphics
\DeclareDocumentCommand{\KMchaptergraphic}{O{}m}{%
  \ifcsname KMF/16/#2\endcsname
    \typeout{KMF:16:\csname KMF/16/#2\endcsname}%
    \ifnum\csname KMF/16/#2\endcsname>11\relax%
      \csname KMpacked/fig16b-\csname KMP/16/#2\endcsname\endcsname{#1}%
    \else%
      \csname KMpacked/fig16-\csname KMP/16/#2\endcsname\endcsname{#1}%
    \fi%
  \else
    \PackageError{Volume}{Unknown graphic #2 in work 16}{Check the figure map.}%
  \fi
}

\KMflowchapter\KMflowpart\KMflexfloats

\hypersetup{pageanchor=true}
\setcounter{part}{\csname KMbackstate16part\endcsname}
\setcounter{chapter}{\csname KMbackstate16chapter\endcsname}
\setcounter{section}{\csname KMbackstate16section\endcsname}
\setcounter{subsection}{\csname KMbackstate16subsection\endcsname}
\setcounter{subsubsection}{\csname KMbackstate16subsubsection\endcsname}
\setcounter{equation}{\csname KMbackstate16equation\endcsname}
\setcounter{figure}{\csname KMbackstate16figure\endcsname}
\setcounter{table}{\csname KMbackstate16table\endcsname}
\setcounter{footnote}{\csname KMbackstate16footnote\endcsname}
\setcounter{tocdepth}{\csname KMbackstate16tocdepth\endcsname}
\setcounter{secnumdepth}{\csname KMbackstate16secnumdepth\endcsname}
\setcounter{theorem}{\csname KMbackstate16theorem\endcsname}
\KMstartapp[Appendix]{\pdfbookmark[1]{Appendix to Chapter 16}{kmappgroup16}We collect the formulas needed to reproduce the moment calculations.}
\appendix

\chapter{Formula registry}\label{app:16:A}

\begin{longtable}{L{0.28\textwidth}L{0.64\textwidth}}
\toprule
Object & Formula\\
\midrule
\endfirsthead
\toprule
Object & Formula\\
\midrule
\endhead
Packet node & $x_n=(1-n^{-\beta})^2$\\
Packet weight & $w_n=\mu(n)^2\abs{\chi(n)}^2n^{-2a}$\\
Moment & $E_k=\sum_nw_nx_n^k$\\
Resolvent & $\Ecal(z)=\sum_nw_n/(1-zx_n)$\\
Gamma shape & $\alpha=(2a-1)/\beta$\\
Energy constant & $A=\delta_q\Gamma(\alpha)2^{-\alpha}/\beta$\\
Tilted law & $\dd\nu_k=x^k\dd\nu/E_k$\\
Scaled coordinate & $u=k(1-x)$\\
Laguerre polynomial & $\Lambda_m^{(\alpha)}=(-1)^mm!L_m^{(\alpha-1)}$\\
Laguerre norm & $h_m=m!(\alpha)_m$\\
Shifted determinant & $\Delta_d(k)=\det[E_{k+i+j}]_{i,j=0}^{d}$\\
Determinant constant & $G_d(\alpha)=\prod_{j=0}^{d}j!(\alpha)_j$\\
Principal cusp & $\Ecal(1)-\Ecal(z)\sim3(1-z)^{1/2}/(2^{3/2}\pi)$\\
RH coherence & $\Gamma_k=\abs{c_k}^2/E_k$\\
\bottomrule
\end{longtable}

\KMfinish

\KMstart{A17}\def\KMnumber{17}
\def\KMchap{17}\def\KMguide{kmpart5}\def\KMpart{V}\def\KMrunning{Depth, time and the M\"obius resolvent}\def\KMbridge{Squaring the M\"obius coefficients in \hyperlink{work16}{Chapter~16} erased their signs. We return to the signed series and let each term oscillate with frequency \(\log n\). In a long-time correlation the unequal frequencies separate, and the squarefree weights reappear.}
\def\chaptername{Chapter 17\space\textperiodcentered\space\S}
\KMreset{algorithm}
\KMreset{boundary}
\KMreset{conjecture}
\KMreset{corollary}
\KMreset{definition}
\KMreset{example}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{remark}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother

\allowdisplaybreaks

\hypersetup{
  pdftitle={Projector-Generated Special Functions IV},
  pdfauthor={Komorebi P.},
  pdfsubject={Squarefree depth-time kernels, Gamma dephasing, Mobius resolvents, and signed Pade packet models}
}

\definecolor{Ink}{gray}{0}
\colorlet{Blue}{KMnavy}
\colorlet{Teal}{KMteal}
\colorlet{Orange}{KMochre}
\colorlet{Magenta}{KMplum}
\colorlet{Red}{KMrust}
\definecolor{Paper}{gray}{1}
\definecolor{Muted}{gray}{0.2039}
\definecolor{CodeBG}{gray}{0.9529}

\color{black}
\color{black}

\raggedbottom

\renewcommand{\headrulewidth}{0.4pt}

\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Worked example}
\newtheorem{algorithm}[theorem]{Algorithm}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{boundary}[theorem]{Boundary statement}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\e}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\Kcal}{\mathcal K}
\newcommand{\Ccal}{\mathcal C}
\newcommand{\Mcal}{\mathcal M}
\newcommand{\Dcal}{\mathcal D}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\abs}[1]{\left\lvert#1\right\rvert}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\sech}{\operatorname{sech}}
\newcommand{\Expect}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ket}[1]{\left|#1\right\rangle}
\newcommand{\bra}[1]{\left\langle#1\right|}

\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}

\lstdefinestyle{pythonstyle}{
  language=Python,
  basicstyle=\ttfamily\scriptsize,
  backgroundcolor=\color{CodeBG},
  frame=single,
  rulecolor=\color{Muted!45},
  breaklines=true,
  breakatwhitespace=false,
  showstringspaces=false,
  numbers=left,
  numberstyle=\tiny\color{Muted},
  numbersep=7pt,
  tabsize=4,
  columns=fullflexible,
  keepspaces=true
}
\lstset{style=pythonstyle}

\newcommand{\FigureWide}[3]{%
\begin{figure}[!htbp]
\centering
\KMchaptergraphic[width=\textwidth,height=0.51\textheight,keepaspectratio]{#1.pdf}
\caption[{#2}]{#2 #3}
\label{w17:fig:#1}
\end{figure}
}

\newcommand{\InlinePart}[1]{%
\FloatBarrier
\Needspace{10\baselineskip}
\refstepcounter{part}%
\addcontentsline{toc}{part}{\protect\numberline{\thepart}#1}%
\vspace{1.4em}
{\color{Blue}\Large\bfseries Part \thepart\par}
\vspace{0.2em}
{\color{Blue}\LARGE\bfseries #1\par}
\vspace{0.9em}
}

\newcommand{\FlowChapter}[1]{%
\FloatBarrier
\Needspace{14\baselineskip}
\refstepcounter{chapter}%
\setcounter{section}{0}%
\setcounter{subsection}{0}%
\addcontentsline{toc}{chapter}{\protect\numberline{\thechapter}#1}%

\vspace{1.3em}
{\color{Muted}\large\bfseries Chapter \thechapter\par}
\vspace{0.15em}
{\LARGE\bfseries #1\par}
\vspace{0.9em}
}

\title[Projector-Generated Special Functions IV]{Projector-Generated Special Functions IV: Squarefree depth--time kernels and Möbius resolvents}
\author{Komorebi P.}
\date{}
\renewcommand{\FlowChapter}[1]{\chapter{#1}}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}
\providecommand{\openany}{}\renewcommand{\cleardoublepage}{\clearpage}
\renewenvironment{abstract}{\par\smallskip\begin{quotation}\small\noindent\textsc{Abstract.}\enspace}{\end{quotation}\medskip}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother
\makeatletter
\@ifundefined{color@Ink}{}{\colorlet{Ink}{black}}%
\@ifundefined{color@Muted}{}{\colorlet{Muted}{black}}%
\@ifundefined{color@Blue}{}{\colorlet{Blue}{black}}%
\@ifundefined{color@Teal}{}{\colorlet{Teal}{black}}%
\renewcommand{\InlinePart}[1]{\part{#1}}

\ifdefined\hypersetup\hypersetup{hidelinks,colorlinks=false,linkcolor=black,citecolor=black,urlcolor=black}\fi

\makeatother

\KMbegin
\counterwithout*{figure}{chapter}\counterwithout*{table}{chapter}
\expandafter\def\csname KMF/17/01_theory_pipeline.pdf\endcsname{1}%
\expandafter\def\csname KMP/17/01_theory_pipeline.pdf\endcsname{1}
\expandafter\def\csname KMF/17/02_feature_map.pdf\endcsname{2}%
\expandafter\def\csname KMP/17/02_feature_map.pdf\endcsname{2}
\expandafter\def\csname KMF/17/03_kernel_gram.pdf\endcsname{3}%
\expandafter\def\csname KMP/17/03_kernel_gram.pdf\endcsname{3}
\expandafter\def\csname KMF/17/04_l_ratio_coordinates.pdf\endcsname{4}%
\expandafter\def\csname KMP/17/04_l_ratio_coordinates.pdf\endcsname{4}
\expandafter\def\csname KMF/17/05_time_average.pdf\endcsname{5}%
\expandafter\def\csname KMP/17/05_time_average.pdf\endcsname{5}
\expandafter\def\csname KMF/17/06_gamma_trajectory.pdf\endcsname{6}%
\expandafter\def\csname KMP/17/06_gamma_trajectory.pdf\endcsname{6}
\expandafter\def\csname KMF/17/07_gamma_convergence.pdf\endcsname{7}%
\expandafter\def\csname KMP/17/07_gamma_convergence.pdf\endcsname{7}
\expandafter\def\csname KMF/17/08_principal_modulus.pdf\endcsname{8}%
\expandafter\def\csname KMP/17/08_principal_modulus.pdf\endcsname{8}
\expandafter\def\csname KMF/17/09_phase_digamma.pdf\endcsname{9}%
\expandafter\def\csname KMP/17/09_phase_digamma.pdf\endcsname{9}
\expandafter\def\csname KMF/17/10_log_frequency_profile.pdf\endcsname{10}%
\expandafter\def\csname KMP/17/10_log_frequency_profile.pdf\endcsname{10}
\expandafter\def\csname KMF/17/11_log_cumulants.pdf\endcsname{11}%
\expandafter\def\csname KMP/17/11_log_cumulants.pdf\endcsname{11}
\expandafter\def\csname KMF/17/12_depth_overlap_limit.pdf\endcsname{12}%
\expandafter\def\csname KMP/17/12_depth_overlap_limit.pdf\endcsname{12}
\expandafter\def\csname KMF/17/13_depth_overlap_convergence.pdf\endcsname{13}%
\expandafter\def\csname KMP/17/13_depth_overlap_convergence.pdf\endcsname{13}
\expandafter\def\csname KMF/17/14_depth_overlap_heatmap.pdf\endcsname{14}%
\expandafter\def\csname KMP/17/14_depth_overlap_heatmap.pdf\endcsname{14}
\expandafter\def\csname KMF/17/15_character_gram.pdf\endcsname{15}%
\expandafter\def\csname KMP/17/15_character_gram.pdf\endcsname{15}
\expandafter\def\csname KMF/17/16_character_decoherence.pdf\endcsname{16}%
\expandafter\def\csname KMP/17/16_character_decoherence.pdf\endcsname{16}
\expandafter\def\csname KMF/17/17_signed_signal.pdf\endcsname{17}%
\expandafter\def\csname KMP/17/17_signed_signal.pdf\endcsname{17}
\expandafter\def\csname KMF/17/18_normalized_process.pdf\endcsname{18}%
\expandafter\def\csname KMP/17/18_normalized_process.pdf\endcsname{18}
\expandafter\def\csname KMF/17/19_time_zero_coherence.pdf\endcsname{19}%
\expandafter\def\csname KMP/17/19_time_zero_coherence.pdf\endcsname{19}
\expandafter\def\csname KMF/17/20_signed_resolvent.pdf\endcsname{20}%
\expandafter\def\csname KMP/17/20_signed_resolvent.pdf\endcsname{20}

\expandafter\def\csname KMF/17/22_pade_nodes.pdf\endcsname{21}%
\expandafter\def\csname KMP/17/22_pade_nodes.pdf\endcsname{21}
\expandafter\def\csname KMF/17/23_pade_moment_matching.pdf\endcsname{22}%
\expandafter\def\csname KMP/17/23_pade_moment_matching.pdf\endcsname{22}
\expandafter\def\csname KMF/17/24_hankel_contrast.pdf\endcsname{23}%
\expandafter\def\csname KMP/17/24_hankel_contrast.pdf\endcsname{23}
\expandafter\def\csname KMF/17/25_borel_riesz_bridge.pdf\endcsname{24}%
\expandafter\def\csname KMP/17/25_borel_riesz_bridge.pdf\endcsname{24}
\expandafter\def\csname KMF/17/26_quantum_operator.pdf\endcsname{25}%
\expandafter\def\csname KMP/17/26_quantum_operator.pdf\endcsname{25}
\expandafter\def\csname KMF/17/27_status_boundary.pdf\endcsname{26}%
\expandafter\def\csname KMP/17/27_status_boundary.pdf\endcsname{26}
\expandafter\def\csname KMF/17/28_function_family_map.pdf\endcsname{27}%
\expandafter\def\csname KMP/17/28_function_family_map.pdf\endcsname{27}
\expandafter\def\csname KMF/17/figures/01_theory_pipeline.pdf\endcsname{1}%
\expandafter\def\csname KMP/17/figures/01_theory_pipeline.pdf\endcsname{1}
\expandafter\def\csname KMF/17/figures/02_feature_map.pdf\endcsname{2}%
\expandafter\def\csname KMP/17/figures/02_feature_map.pdf\endcsname{2}
\expandafter\def\csname KMF/17/figures/03_kernel_gram.pdf\endcsname{3}%
\expandafter\def\csname KMP/17/figures/03_kernel_gram.pdf\endcsname{3}
\expandafter\def\csname KMF/17/figures/04_l_ratio_coordinates.pdf\endcsname{4}%
\expandafter\def\csname KMP/17/figures/04_l_ratio_coordinates.pdf\endcsname{4}
\expandafter\def\csname KMF/17/figures/05_time_average.pdf\endcsname{5}%
\expandafter\def\csname KMP/17/figures/05_time_average.pdf\endcsname{5}
\expandafter\def\csname KMF/17/figures/06_gamma_trajectory.pdf\endcsname{6}%
\expandafter\def\csname KMP/17/figures/06_gamma_trajectory.pdf\endcsname{6}
\expandafter\def\csname KMF/17/figures/07_gamma_convergence.pdf\endcsname{7}%
\expandafter\def\csname KMP/17/figures/07_gamma_convergence.pdf\endcsname{7}
\expandafter\def\csname KMF/17/figures/08_principal_modulus.pdf\endcsname{8}%
\expandafter\def\csname KMP/17/figures/08_principal_modulus.pdf\endcsname{8}
\expandafter\def\csname KMF/17/figures/09_phase_digamma.pdf\endcsname{9}%
\expandafter\def\csname KMP/17/figures/09_phase_digamma.pdf\endcsname{9}
\expandafter\def\csname KMF/17/figures/10_log_frequency_profile.pdf\endcsname{10}%
\expandafter\def\csname KMP/17/figures/10_log_frequency_profile.pdf\endcsname{10}
\expandafter\def\csname KMF/17/figures/11_log_cumulants.pdf\endcsname{11}%
\expandafter\def\csname KMP/17/figures/11_log_cumulants.pdf\endcsname{11}
\expandafter\def\csname KMF/17/figures/12_depth_overlap_limit.pdf\endcsname{12}%
\expandafter\def\csname KMP/17/figures/12_depth_overlap_limit.pdf\endcsname{12}
\expandafter\def\csname KMF/17/figures/13_depth_overlap_convergence.pdf\endcsname{13}%
\expandafter\def\csname KMP/17/figures/13_depth_overlap_convergence.pdf\endcsname{13}
\expandafter\def\csname KMF/17/figures/14_depth_overlap_heatmap.pdf\endcsname{14}%
\expandafter\def\csname KMP/17/figures/14_depth_overlap_heatmap.pdf\endcsname{14}
\expandafter\def\csname KMF/17/figures/15_character_gram.pdf\endcsname{15}%
\expandafter\def\csname KMP/17/figures/15_character_gram.pdf\endcsname{15}
\expandafter\def\csname KMF/17/figures/16_character_decoherence.pdf\endcsname{16}%
\expandafter\def\csname KMP/17/figures/16_character_decoherence.pdf\endcsname{16}
\expandafter\def\csname KMF/17/figures/17_signed_signal.pdf\endcsname{17}%
\expandafter\def\csname KMP/17/figures/17_signed_signal.pdf\endcsname{17}
\expandafter\def\csname KMF/17/figures/18_normalized_process.pdf\endcsname{18}%
\expandafter\def\csname KMP/17/figures/18_normalized_process.pdf\endcsname{18}
\expandafter\def\csname KMF/17/figures/19_time_zero_coherence.pdf\endcsname{19}%
\expandafter\def\csname KMP/17/figures/19_time_zero_coherence.pdf\endcsname{19}
\expandafter\def\csname KMF/17/figures/20_signed_resolvent.pdf\endcsname{20}%
\expandafter\def\csname KMP/17/figures/20_signed_resolvent.pdf\endcsname{20}

\expandafter\def\csname KMF/17/figures/22_pade_nodes.pdf\endcsname{21}%
\expandafter\def\csname KMP/17/figures/22_pade_nodes.pdf\endcsname{21}
\expandafter\def\csname KMF/17/figures/23_pade_moment_matching.pdf\endcsname{22}%
\expandafter\def\csname KMP/17/figures/23_pade_moment_matching.pdf\endcsname{22}
\expandafter\def\csname KMF/17/figures/24_hankel_contrast.pdf\endcsname{23}%
\expandafter\def\csname KMP/17/figures/24_hankel_contrast.pdf\endcsname{23}
\expandafter\def\csname KMF/17/figures/25_borel_riesz_bridge.pdf\endcsname{24}%
\expandafter\def\csname KMP/17/figures/25_borel_riesz_bridge.pdf\endcsname{24}
\expandafter\def\csname KMF/17/figures/26_quantum_operator.pdf\endcsname{25}%
\expandafter\def\csname KMP/17/figures/26_quantum_operator.pdf\endcsname{25}
\expandafter\def\csname KMF/17/figures/27_status_boundary.pdf\endcsname{26}%
\expandafter\def\csname KMP/17/figures/27_status_boundary.pdf\endcsname{26}
\expandafter\def\csname KMF/17/figures/28_function_family_map.pdf\endcsname{27}%
\expandafter\def\csname KMP/17/figures/28_function_family_map.pdf\endcsname{27}
\let\KMOriginalGraphics\includegraphics
\DeclareDocumentCommand{\KMchaptergraphic}{O{}m}{%
  \ifcsname KMF/17/#2\endcsname
    \typeout{KMF:17:\csname KMF/17/#2\endcsname}%
    \csname KMpacked/fig17-\csname KMF/17/#2\endcsname\endcsname{#1}%
  \else
    \PackageError{Volume}{Unknown graphic #2 in work 17}{Check the figure map.}%
  \fi
}

\KMflowchapter\KMflowpart\KMflexfloats

\hypersetup{pageanchor=true}
\setcounter{part}{\csname KMbackstate17part\endcsname}
\setcounter{chapter}{\csname KMbackstate17chapter\endcsname}
\setcounter{section}{\csname KMbackstate17section\endcsname}
\setcounter{subsection}{\csname KMbackstate17subsection\endcsname}
\setcounter{subsubsection}{\csname KMbackstate17subsubsection\endcsname}
\setcounter{equation}{\csname KMbackstate17equation\endcsname}
\setcounter{figure}{\csname KMbackstate17figure\endcsname}
\setcounter{table}{\csname KMbackstate17table\endcsname}
\setcounter{footnote}{\csname KMbackstate17footnote\endcsname}
\setcounter{tocdepth}{\csname KMbackstate17tocdepth\endcsname}
\setcounter{secnumdepth}{\csname KMbackstate17secnumdepth\endcsname}
\setcounter{theorem}{\csname KMbackstate17theorem\endcsname}
\KMstartapp{\pdfbookmark[1]{Appendices to Chapter 17}{kmappgroup17}We place the transfer formulas together and identify the external results used in their derivation.}
\appendix
\begingroup\def\KMnumber{A17}
\KMindex{Appendix contents}{k}
\endgroup

\chapter{Formula registry}\label{app:17:A}

\begin{longtable}{L{0.30\textwidth}L{0.61\textwidth}}
\toprule
Object & Formula\\
\midrule
\endfirsthead
\toprule
Object & Formula\\
\midrule
\endhead
Signed transfer & $C_{a,\beta,\chi}(k,t)=\sum_n\mu(n)\chi(n)n^{-a-\ii t}(1-n^{-\beta})^k$\\
Depth-time kernel & $\Kcal_{\chi,\psi}(k,\ell;\tau)=\sum_n\mu(n)^2\chi(n)\overline{\psi(n)}n^{-2a-\ii\tau}(1-n^{-\beta})^{k+\ell}$\\
Squarefree ratio & $D_\xi(s)=L(s,\xi)/L(2s,\xi^2)$\\
Gamma shape & $\alpha=(2a-1)/\beta$\\
Gamma dephasing & $\Dcal_{\alpha,\beta}(\tau)=\Gamma(\alpha+\ii\tau/\beta)/\Gamma(\alpha)$\\
Principal modulus & $\abs{\Dcal_{3/2,2}(\tau)}^2=(1+\tau^2)/\cosh(\pi\tau/2)$\\
Depth overlap & $\sech^\alpha(\tfrac12\log(k/\ell))$\\
Log-frequency mean & $-\psi(\alpha)/\beta$\\
Log-frequency variance & $\psi_1(\alpha)/\beta^2$\\
Signed resolvent & $\Ccal(z,t)=\sum_n\mu(n)\chi(n)n^{-a-\ii t}/[1-z(1-n^{-\beta})]$\\
Resolvent transfer & $(1-z)\Ccal_a+z\Ccal_{a+\beta}=L(a+\ii t,\chi)^{-1}$\\
Riesz companion & $\mathcal R(x,t)=x\sum_n\mu(n)\chi(n)n^{-a-\ii t}\e^{-x/n^\beta}$\\
Hankel determinant & $\Delta_m(t)=\det[C(i+j,t)]_{i,j=0}^{m-1}$\\
Pad\'e contract & For $\deg Q_m=m$ and simple zeros, $C(j,t)=\sum_{r=1}^{m}\lambda_r(t)\xi_r(t)^j$ for $0\le j\le2m-1$\\
Principal coherence & $\Gamma_k=\abs{C_{2,2}(k,0)}^2/\Kcal(k,k;0)$\\
\bottomrule
\end{longtable}

\chapter{Source boundary}\label{app:17:B}

For the sequential criterion and the logarithmic-spectrum quantum construction, see B\'aez-Duarte~\cite{w14:BaezDuarte2005} and Wei et al.~\cite{w14:WeiEtAl2026}. We use these results to organize the kernel and resolvent formulas above. The supplementary calculations check individual examples.

\KMfinish

\KMstart{A19}\def\KMnumber{19}
\def\KMchap{19}\def\KMguide{kmpart5}\def\KMpart{V}\def\KMrunning{Meixner semigroups}\def\KMbridge{The limit in \hyperlink{work18}{Chapter~18} depends on a shape parameter. Comparing two shapes reveals a convolution law in their sum. We can then use shape as time in a semigroup, returning to \hyperlink{work08}{Chapter~8} with explicit polynomial martingales.}
\def\chaptername{Chapter 19\space\textperiodcentered\space\S}
\KMreset{algorithm}
\KMreset{boundary}
\KMreset{conjecture}
\KMreset{corollary}
\KMreset{definition}
\KMreset{example}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{remark}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother

\allowdisplaybreaks

\hypersetup{
  pdftitle={Projector-Generated Special Functions VI},
  pdfauthor={Komorebi P.},
  pdfsubject={Meixner shape semigroups, beta-binomial packet refinement, polynomial martingales, coherent-state frames, and Gamma-sech Berezin kernels}
}

\definecolor{Ink}{gray}{0}
\colorlet{Blue}{KMnavy}
\colorlet{Teal}{KMteal}
\colorlet{Orange}{KMochre}
\colorlet{Magenta}{KMplum}
\colorlet{Red}{KMrust}
\definecolor{Paper}{gray}{1}
\definecolor{Muted}{gray}{0.2039}
\definecolor{CodeBG}{gray}{0.9529}

\color{black}
\color{black}

\raggedbottom

\renewcommand{\headrulewidth}{0.4pt}

\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Worked example}
\newtheorem{algorithm}[theorem]{Algorithm}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{boundary}[theorem]{Boundary statement}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\e}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\abs}[1]{\left\lvert#1\right\rvert}
\newcommand{\sech}{\operatorname{sech}}
\newcommand{\Expect}{\mathbb E}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Id}{\mathrm I}
\newcommand{\ket}[1]{\left|#1\right\rangle}
\newcommand{\bra}[1]{\left\langle#1\right|}
\newcommand{\ip}[2]{\left\langle#1,#2\right\rangle}
\newcommand{\Acal}{\mathcal A}
\newcommand{\Bcal}{\mathcal B}
\newcommand{\Ccal}{\mathcal C}
\newcommand{\Kcal}{\mathcal K}
\newcommand{\Lcal}{\mathcal L}
\newcommand{\Mcal}{\mathcal M}
\newcommand{\Pcal}{\mathcal P}
\newcommand{\Tcal}{\mathcal T}
\newcommand{\Wcal}{\mathcal W}
\newcommand{\rhoM}{\rho}
\newcommand{\poch}[2]{\left(#1\right)_{#2}}

\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}

\lstdefinestyle{pythonstyle}{
  language=Python,
  basicstyle=\ttfamily\scriptsize,
  backgroundcolor=\color{CodeBG},
  frame=single,
  rulecolor=\color{Muted!45},
  breaklines=true,
  breakatwhitespace=false,
  showstringspaces=false,
  numbers=left,
  numberstyle=\tiny\color{Muted},
  numbersep=7pt,
  tabsize=4,
  columns=fullflexible,
  keepspaces=true
}
\lstset{style=pythonstyle}

\newcommand{\FigureWide}[3]{%
\begin{figure}[!htbp]
\centering
\KMchaptergraphic[width=0.92\textwidth,height=0.43\textheight,keepaspectratio]{#1.pdf}
\caption[{#2}]{#2 #3}
\label{w19:fig:#1}
\end{figure}
}

\newcommand{\InlinePart}[1]{%
\FloatBarrier
\Needspace{10\baselineskip}
\refstepcounter{part}%
\addcontentsline{toc}{part}{\protect\numberline{\thepart}#1}%
\vspace{1.4em}
{\color{Blue}\Large\bfseries Part \thepart\par}
\vspace{0.2em}
{\color{Blue}\LARGE\bfseries #1\par}
\vspace{0.9em}
}

\newcommand{\FlowChapter}[1]{%
\FloatBarrier
\Needspace{14\baselineskip}
\refstepcounter{chapter}%
\setcounter{section}{0}%
\setcounter{subsection}{0}%
\addcontentsline{toc}{chapter}{\protect\numberline{\thechapter}#1}%

\vspace{1.3em}
{\color{Muted}\large\bfseries Chapter \thechapter\par}
\vspace{0.15em}
{\LARGE\bfseries #1\par}
\vspace{0.9em}
}

\title[Projector-Generated Special Functions VI]{Projector-Generated Special Functions VI: Meixner shape semigroups and polynomial martingales}
\author{Komorebi P.}
\date{}
\renewcommand{\FlowChapter}[1]{\chapter{#1}}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}
\providecommand{\openany}{}\renewcommand{\cleardoublepage}{\clearpage}
\renewenvironment{abstract}{\par\smallskip\begin{quotation}\small\noindent\textsc{Abstract.}\enspace}{\end{quotation}\medskip}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother
\makeatletter
\@ifundefined{color@Ink}{}{\colorlet{Ink}{black}}%
\@ifundefined{color@Muted}{}{\colorlet{Muted}{black}}%
\@ifundefined{color@Blue}{}{\colorlet{Blue}{black}}%
\@ifundefined{color@Teal}{}{\colorlet{Teal}{black}}%
\renewcommand{\InlinePart}[1]{\part{#1}}

\ifdefined\hypersetup\hypersetup{hidelinks,colorlinks=false,linkcolor=black,citecolor=black,urlcolor=black}\fi

\makeatother

\KMbegin
\counterwithout*{figure}{chapter}\counterwithout*{table}{chapter}
\expandafter\def\csname KMF/19/01_theory_pipeline.pdf\endcsname{1}%
\expandafter\def\csname KMP/19/01_theory_pipeline.pdf\endcsname{1}
\expandafter\def\csname KMF/19/02_shape_windows.pdf\endcsname{2}%
\expandafter\def\csname KMP/19/02_shape_windows.pdf\endcsname{2}
\expandafter\def\csname KMF/19/03_cross_ambiguity.pdf\endcsname{3}%
\expandafter\def\csname KMP/19/03_cross_ambiguity.pdf\endcsname{3}
\expandafter\def\csname KMF/19/04_shape_fidelity.pdf\endcsname{4}%
\expandafter\def\csname KMP/19/04_shape_fidelity.pdf\endcsname{4}
\expandafter\def\csname KMF/19/05_beta_logit.pdf\endcsname{5}%
\expandafter\def\csname KMP/19/05_beta_logit.pdf\endcsname{5}
\expandafter\def\csname KMF/19/06_meixner_densities.pdf\endcsname{6}%
\expandafter\def\csname KMP/19/06_meixner_densities.pdf\endcsname{6}
\expandafter\def\csname KMF/19/07_cross_factorization.pdf\endcsname{7}%
\expandafter\def\csname KMP/19/07_cross_factorization.pdf\endcsname{7}
\expandafter\def\csname KMF/19/08_shape_ladder.pdf\endcsname{8}%
\expandafter\def\csname KMP/19/08_shape_ladder.pdf\endcsname{8}

\expandafter\def\csname KMF/19/10_levy_generator.pdf\endcsname{9}%
\expandafter\def\csname KMP/19/10_levy_generator.pdf\endcsname{9}
\expandafter\def\csname KMF/19/11_bernoulli_cumulants.pdf\endcsname{10}%
\expandafter\def\csname KMP/19/11_bernoulli_cumulants.pdf\endcsname{10}
\expandafter\def\csname KMF/19/12_packet_splitter.pdf\endcsname{11}%
\expandafter\def\csname KMP/19/12_packet_splitter.pdf\endcsname{11}
\expandafter\def\csname KMF/19/13_beta_binomial_energy.pdf\endcsname{12}%
\expandafter\def\csname KMP/19/13_beta_binomial_energy.pdf\endcsname{12}
\expandafter\def\csname KMF/19/14_addition_example.pdf\endcsname{13}%
\expandafter\def\csname KMP/19/14_addition_example.pdf\endcsname{13}
\expandafter\def\csname KMF/19/15_multinomial_simplex.pdf\endcsname{14}%
\expandafter\def\csname KMP/19/15_multinomial_simplex.pdf\endcsname{1}
\expandafter\def\csname KMF/19/16_coassociativity.pdf\endcsname{15}%
\expandafter\def\csname KMP/19/16_coassociativity.pdf\endcsname{2}
\expandafter\def\csname KMF/19/17_transfer_singular_values.pdf\endcsname{16}%
\expandafter\def\csname KMP/19/17_transfer_singular_values.pdf\endcsname{3}
\expandafter\def\csname KMF/19/18_transfer_spectrum.pdf\endcsname{17}%
\expandafter\def\csname KMP/19/18_transfer_spectrum.pdf\endcsname{4}
\expandafter\def\csname KMF/19/19_martingale_transfer.pdf\endcsname{18}%
\expandafter\def\csname KMP/19/19_martingale_transfer.pdf\endcsname{5}
\expandafter\def\csname KMF/19/20_coherent_lattice.pdf\endcsname{19}%
\expandafter\def\csname KMP/19/20_coherent_lattice.pdf\endcsname{6}
\expandafter\def\csname KMF/19/21_rkhs_kernel.pdf\endcsname{20}%
\expandafter\def\csname KMP/19/21_rkhs_kernel.pdf\endcsname{7}
\expandafter\def\csname KMF/19/22_berezin_factorization.pdf\endcsname{21}%
\expandafter\def\csname KMP/19/22_berezin_factorization.pdf\endcsname{8}
\expandafter\def\csname KMF/19/23_berezin_multiplier.pdf\endcsname{22}%
\expandafter\def\csname KMP/19/23_berezin_multiplier.pdf\endcsname{9}
\expandafter\def\csname KMF/19/24_gaussian_marginals.pdf\endcsname{23}%
\expandafter\def\csname KMP/19/24_gaussian_marginals.pdf\endcsname{10}
\expandafter\def\csname KMF/19/25_gaussian_heat_limit.pdf\endcsname{24}%
\expandafter\def\csname KMP/19/25_gaussian_heat_limit.pdf\endcsname{11}
\expandafter\def\csname KMF/19/26_transfer_hierarchy.pdf\endcsname{25}%
\expandafter\def\csname KMP/19/26_transfer_hierarchy.pdf\endcsname{12}
\expandafter\def\csname KMF/19/27_shape_geometry.pdf\endcsname{26}%
\expandafter\def\csname KMP/19/27_shape_geometry.pdf\endcsname{13}
\expandafter\def\csname KMF/19/28_function_family_map.pdf\endcsname{27}%
\expandafter\def\csname KMP/19/28_function_family_map.pdf\endcsname{14}
\expandafter\def\csname KMF/19/figures/01_theory_pipeline.pdf\endcsname{1}%
\expandafter\def\csname KMP/19/figures/01_theory_pipeline.pdf\endcsname{1}
\expandafter\def\csname KMF/19/figures/02_shape_windows.pdf\endcsname{2}%
\expandafter\def\csname KMP/19/figures/02_shape_windows.pdf\endcsname{2}
\expandafter\def\csname KMF/19/figures/03_cross_ambiguity.pdf\endcsname{3}%
\expandafter\def\csname KMP/19/figures/03_cross_ambiguity.pdf\endcsname{3}
\expandafter\def\csname KMF/19/figures/04_shape_fidelity.pdf\endcsname{4}%
\expandafter\def\csname KMP/19/figures/04_shape_fidelity.pdf\endcsname{4}
\expandafter\def\csname KMF/19/figures/05_beta_logit.pdf\endcsname{5}%
\expandafter\def\csname KMP/19/figures/05_beta_logit.pdf\endcsname{5}
\expandafter\def\csname KMF/19/figures/06_meixner_densities.pdf\endcsname{6}%
\expandafter\def\csname KMP/19/figures/06_meixner_densities.pdf\endcsname{6}
\expandafter\def\csname KMF/19/figures/07_cross_factorization.pdf\endcsname{7}%
\expandafter\def\csname KMP/19/figures/07_cross_factorization.pdf\endcsname{7}
\expandafter\def\csname KMF/19/figures/08_shape_ladder.pdf\endcsname{8}%
\expandafter\def\csname KMP/19/figures/08_shape_ladder.pdf\endcsname{8}

\expandafter\def\csname KMF/19/figures/10_levy_generator.pdf\endcsname{9}%
\expandafter\def\csname KMP/19/figures/10_levy_generator.pdf\endcsname{9}
\expandafter\def\csname KMF/19/figures/11_bernoulli_cumulants.pdf\endcsname{10}%
\expandafter\def\csname KMP/19/figures/11_bernoulli_cumulants.pdf\endcsname{10}
\expandafter\def\csname KMF/19/figures/12_packet_splitter.pdf\endcsname{11}%
\expandafter\def\csname KMP/19/figures/12_packet_splitter.pdf\endcsname{11}
\expandafter\def\csname KMF/19/figures/13_beta_binomial_energy.pdf\endcsname{12}%
\expandafter\def\csname KMP/19/figures/13_beta_binomial_energy.pdf\endcsname{12}
\expandafter\def\csname KMF/19/figures/14_addition_example.pdf\endcsname{13}%
\expandafter\def\csname KMP/19/figures/14_addition_example.pdf\endcsname{13}
\expandafter\def\csname KMF/19/figures/15_multinomial_simplex.pdf\endcsname{14}%
\expandafter\def\csname KMP/19/figures/15_multinomial_simplex.pdf\endcsname{1}
\expandafter\def\csname KMF/19/figures/16_coassociativity.pdf\endcsname{15}%
\expandafter\def\csname KMP/19/figures/16_coassociativity.pdf\endcsname{2}
\expandafter\def\csname KMF/19/figures/17_transfer_singular_values.pdf\endcsname{16}%
\expandafter\def\csname KMP/19/figures/17_transfer_singular_values.pdf\endcsname{3}
\expandafter\def\csname KMF/19/figures/18_transfer_spectrum.pdf\endcsname{17}%
\expandafter\def\csname KMP/19/figures/18_transfer_spectrum.pdf\endcsname{4}
\expandafter\def\csname KMF/19/figures/19_martingale_transfer.pdf\endcsname{18}%
\expandafter\def\csname KMP/19/figures/19_martingale_transfer.pdf\endcsname{5}
\expandafter\def\csname KMF/19/figures/20_coherent_lattice.pdf\endcsname{19}%
\expandafter\def\csname KMP/19/figures/20_coherent_lattice.pdf\endcsname{6}
\expandafter\def\csname KMF/19/figures/21_rkhs_kernel.pdf\endcsname{20}%
\expandafter\def\csname KMP/19/figures/21_rkhs_kernel.pdf\endcsname{7}
\expandafter\def\csname KMF/19/figures/22_berezin_factorization.pdf\endcsname{21}%
\expandafter\def\csname KMP/19/figures/22_berezin_factorization.pdf\endcsname{8}
\expandafter\def\csname KMF/19/figures/23_berezin_multiplier.pdf\endcsname{22}%
\expandafter\def\csname KMP/19/figures/23_berezin_multiplier.pdf\endcsname{9}
\expandafter\def\csname KMF/19/figures/24_gaussian_marginals.pdf\endcsname{23}%
\expandafter\def\csname KMP/19/figures/24_gaussian_marginals.pdf\endcsname{10}
\expandafter\def\csname KMF/19/figures/25_gaussian_heat_limit.pdf\endcsname{24}%
\expandafter\def\csname KMP/19/figures/25_gaussian_heat_limit.pdf\endcsname{11}
\expandafter\def\csname KMF/19/figures/26_transfer_hierarchy.pdf\endcsname{25}%
\expandafter\def\csname KMP/19/figures/26_transfer_hierarchy.pdf\endcsname{12}
\expandafter\def\csname KMF/19/figures/27_shape_geometry.pdf\endcsname{26}%
\expandafter\def\csname KMP/19/figures/27_shape_geometry.pdf\endcsname{13}
\expandafter\def\csname KMF/19/figures/28_function_family_map.pdf\endcsname{27}%
\expandafter\def\csname KMP/19/figures/28_function_family_map.pdf\endcsname{14}
\let\KMOriginalGraphics\includegraphics
\DeclareDocumentCommand{\KMchaptergraphic}{O{}m}{%
  \ifcsname KMF/19/#2\endcsname
    \typeout{KMF:19:\csname KMF/19/#2\endcsname}%
    \ifnum\csname KMF/19/#2\endcsname>13\relax%
      \csname KMpacked/fig19b-\csname KMP/19/#2\endcsname\endcsname{#1}%
    \else%
      \csname KMpacked/fig19-\csname KMP/19/#2\endcsname\endcsname{#1}%
    \fi%
  \else
    \PackageError{Volume}{Unknown graphic #2 in work 19}{Check the figure map.}%
  \fi
}

\KMflowchapter\KMflowpart\KMflexfloats

\hypersetup{pageanchor=true}
\setcounter{part}{\csname KMbackstate19part\endcsname}
\setcounter{chapter}{\csname KMbackstate19chapter\endcsname}
\setcounter{section}{\csname KMbackstate19section\endcsname}
\setcounter{subsection}{\csname KMbackstate19subsection\endcsname}
\setcounter{subsubsection}{\csname KMbackstate19subsubsection\endcsname}
\setcounter{equation}{\csname KMbackstate19equation\endcsname}
\setcounter{figure}{\csname KMbackstate19figure\endcsname}
\setcounter{table}{\csname KMbackstate19table\endcsname}
\setcounter{footnote}{\csname KMbackstate19footnote\endcsname}
\setcounter{tocdepth}{\csname KMbackstate19tocdepth\endcsname}
\setcounter{secnumdepth}{\csname KMbackstate19secnumdepth\endcsname}
\setcounter{theorem}{\csname KMbackstate19theorem\endcsname}
\KMstartapp{\pdfbookmark[1]{Appendices to Chapter 19}{kmappgroup19}We collect the formulas in the shape parameter and give selected values for comparison.}
\appendix
\begingroup\def\KMnumber{A19}
\KMindex{Appendix contents}{k}
\endgroup

\FlowChapter{Formula registry}\label{app:19:A}

\begin{longtable}{L{0.24\textwidth}L{0.64\textwidth}}
\toprule
Object & Formula \\
\midrule
\endfirsthead
\toprule
Object & Formula \\
\midrule
\endhead
Log-Gamma packet & \(g_\alpha(y)=\Gamma(\alpha)^{-1/2}\e^{\alpha y/2-\e^y/2}\) \\
Cross ambiguity & \(\Acal_{\alpha,\beta}(h,\eta)=\e^{(\alpha-\beta)h/4}\Gamma((\alpha+\beta)/2+\ii\eta)[\Gamma(\alpha)\Gamma(\beta)]^{-1/2}\sech^{(\alpha+\beta)/2+\ii\eta}(h/2)\) \\
Shape affinity & \(F(\alpha,\beta)=\Gamma((\alpha+\beta)/2)/\sqrt{\Gamma(\alpha)\Gamma(\beta)}\) \\
Beta-logit factor & \(p_{\alpha,\beta}(h)=\Gamma(\alpha+\beta)\e^{(\alpha-\beta)h/2}\sech^{\alpha+\beta}(h/2)/[2^{\alpha+\beta}\Gamma(\alpha)\Gamma(\beta)]\) \\
Meixner factor & \(\rho_s(\eta)=2^{s-1}|\Gamma(s/2+\ii\eta)|^2/[\pi\Gamma(s)]\) \\
Characteristic function & \(\widehat\rho_s(h)=\sech^s(h/2)\) \\
L\'evy density & \(\nu_s(\dd x)=s[2|x|\sinh(\pi|x|)]^{-1}\dd x\) \\
Even cumulants & \(\kappa_{2m}=s(2^{2m}-1)|B_{2m}|/(2m)\) \\
Two-child coefficient & \(C_{n,r}^{\alpha,\beta}=\sqrt{n!(\alpha)_r(\beta)_{n-r}/[(\alpha+\beta)_n r!(n-r)!]}\) \\
Many-child coefficient & \(C_{n,\mathbf r}^{\boldsymbol\alpha}=\sqrt{n!\prod_j(\alpha_j)_{r_j}/[(\sum_j\alpha_j)_n\prod_jr_j!]}\) \\
Transfer singular value & \(\sigma_n(s,t)=\sqrt{(s)_n/(s+t)_n}\) \\
Coherent state & \(\psi_{\alpha,u,\eta}(y)=\e^{\ii\eta(y-u/2)}g_\alpha(y-u)\) \\
Berezin position law & \(p_\alpha(h)=\Gamma(\alpha+1/2)\sech^{2\alpha}(h/2)/[2\sqrt\pi\Gamma(\alpha)]\) \\
Berezin frequency law & \(q_\alpha(\eta)=\rho_{2\alpha}(\eta)\) \\
Berezin multiplier & \(\widehat\Bcal_\alpha(\xi,x)=|\Gamma(\alpha+\ii\xi)|^2\Gamma(\alpha)^{-2}\sech^{2\alpha}(x/2)\) \\
Metric coefficients & \(g_{\alpha\alpha}=\psi_1(\alpha)/4\), \(g_{uu}=\alpha/4\), \(g_{\eta\eta}=\psi_1(\alpha)\) \\
\bottomrule
\end{longtable}

\FlowChapter{Selected numerical tables}\label{app:19:B}

The generator writes the cumulant and transfer-spectrum tables as CSV files. A short excerpt is reproduced here.

\begin{center}
\begin{tabular}{rrrrr}
\toprule
Shape & \(\kappa_2\) & \(\kappa_4\) & \(\kappa_6\) & \(\kappa_8\) \\
\midrule
0.5 & 0.125 & 0.0625 & 0.125 & 0.53125 \\
1.0 & 0.25 & 0.125 & 0.25 & 1.0625 \\
2.0 & 0.5 & 0.25 & 0.5 & 2.125 \\
4.0 & 1.0 & 0.5 & 1.0 & 4.25 \\
\bottomrule
\end{tabular}
\end{center}

For initial shape \(s=2\), the first transfer singular values are
\[
\sigma_n(2,t)=\sqrt{\frac{(2)_n}{(2+t)_n}}.
\]
At increment \(t=2\), these begin
\[
1,
\sqrt{\frac12},
\sqrt{\frac3{10}},
\sqrt{\frac15},
\sqrt{\frac17},\ldots.
\]
They decay like \(n^{-1}\), so this transfer is compact but not trace class.

\KMfinish

\KMstart{A20}\def\KMnumber{20}
\def\KMchap{20}\def\KMguide{kmpart5}\def\KMpart{V}\def\KMrunning{Racah recoupling}\def\KMbridge{The sum of three shape parameters is independent of the order of addition. The basis obtained by coupling two factors first depends on the pair we choose. We compute the Racah change of basis and compare the five parenthesizations of four factors.}
\def\chaptername{Chapter 20\space\textperiodcentered\space\S}
\KMreset{algorithm}
\KMreset{boundary}
\KMreset{conjecture}
\KMreset{corollary}
\KMreset{definition}
\KMreset{example}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{remark}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother

\allowdisplaybreaks

\hypersetup{
  pdftitle={Projector-Generated Special Functions VII},
  pdfauthor={Komorebi P.},
  pdfsubject={SU(1,1) Racah packet recoupling, Casimir multiplicity spaces, pentagon coherence, and bistochastic quantum kernels}
}

\definecolor{Ink}{gray}{0}
\colorlet{Blue}{KMnavy}
\colorlet{Teal}{KMteal}
\colorlet{Orange}{KMochre}
\colorlet{Magenta}{KMplum}
\colorlet{Red}{KMrust}
\definecolor{Paper}{gray}{1}
\definecolor{Muted}{gray}{0.2039}
\definecolor{CodeBG}{gray}{0.9529}

\color{black}
\color{black}

\raggedbottom

\renewcommand{\headrulewidth}{0.4pt}

\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Worked example}
\newtheorem{algorithm}[theorem]{Algorithm}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{boundary}[theorem]{Boundary statement}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\e}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\abs}[1]{\left\lvert#1\right\rvert}
\newcommand{\Expect}{\mathbb E}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Id}{\mathrm I}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\spanop}{\operatorname{span}}
\newcommand{\Cas}{\mathcal C}
\newcommand{\Mcal}{\mathcal M}
\newcommand{\Rcal}{\mathcal R}
\newcommand{\Pcal}{\mathcal P}
\newcommand{\Hcal}{\mathcal H}
\newcommand{\ket}[1]{\left|#1\right\rangle}
\newcommand{\bra}[1]{\left\langle#1\right|}
\newcommand{\ip}[2]{\left\langle#1,#2\right\rangle}
\newcommand{\poch}[2]{\left(#1\right)_{#2}}
\newcommand{\Sh}{\operatorname{H}}

\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}

\lstdefinestyle{pythonstyle}{
  language=Python,
  basicstyle=\ttfamily\scriptsize,
  backgroundcolor=\color{CodeBG},
  frame=single,
  rulecolor=\color{Muted!45},
  breaklines=true,
  breakatwhitespace=false,
  showstringspaces=false,
  numbers=left,
  numberstyle=\tiny\color{Muted},
  numbersep=7pt,
  tabsize=4,
  columns=fullflexible,
  keepspaces=true
}
\lstset{style=pythonstyle}

\newcommand{\FigureWide}[3]{%
\begin{figure}[!htbp]
\centering
\KMchaptergraphic[width=0.92\textwidth,height=0.43\textheight,keepaspectratio]{#1.pdf}
\caption[{#2}]{#2 #3}
\label{w20:fig:#1}
\end{figure}
}

\newcommand{\InlinePart}[1]{%
\FloatBarrier
\Needspace{10\baselineskip}
\refstepcounter{part}%
\addcontentsline{toc}{part}{\protect\numberline{\thepart}#1}%
\vspace{1.4em}
{\color{Blue}\Large\bfseries Part \thepart\par}
\vspace{0.2em}
{\color{Blue}\LARGE\bfseries #1\par}
\vspace{0.9em}
}

\newcommand{\FlowChapter}[1]{%
\FloatBarrier
\Needspace{14\baselineskip}
\refstepcounter{chapter}%
\setcounter{section}{0}%
\setcounter{subsection}{0}%
\addcontentsline{toc}{chapter}{\protect\numberline{\thechapter}#1}%

\vspace{1.3em}
{\color{Muted}\large\bfseries Chapter \thechapter\par}
\vspace{0.15em}
{\LARGE\bfseries #1\par}
\vspace{0.9em}
}

\title[Projector-Generated Special Functions VII]{Projector-Generated Special Functions VII: SU(1,1) Racah recoupling and pentagon coherence}
\author{Komorebi P.}
\date{}
\renewcommand{\FlowChapter}[1]{\chapter{#1}}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}
\providecommand{\openany}{}\renewcommand{\cleardoublepage}{\clearpage}
\renewenvironment{abstract}{\par\smallskip\begin{quotation}\small\noindent\textsc{Abstract.}\enspace}{\end{quotation}\medskip}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother
\makeatletter
\@ifundefined{color@Ink}{}{\colorlet{Ink}{black}}%
\@ifundefined{color@Muted}{}{\colorlet{Muted}{black}}%
\@ifundefined{color@Blue}{}{\colorlet{Blue}{black}}%
\@ifundefined{color@Teal}{}{\colorlet{Teal}{black}}%
\renewcommand{\InlinePart}[1]{\part{#1}}

\ifdefined\hypersetup\hypersetup{hidelinks,colorlinks=false,linkcolor=black,citecolor=black,urlcolor=black}\fi

\makeatother

\KMbegin
\counterwithout*{figure}{chapter}\counterwithout*{table}{chapter}
\expandafter\def\csname KMF/20/01_theory_pipeline.pdf\endcsname{1}%
\expandafter\def\csname KMP/20/01_theory_pipeline.pdf\endcsname{1}
\expandafter\def\csname KMF/20/02_su11_ladder.pdf\endcsname{2}%
\expandafter\def\csname KMP/20/02_su11_ladder.pdf\endcsname{2}
\expandafter\def\csname KMF/20/03_excitation_simplex.pdf\endcsname{3}%
\expandafter\def\csname KMP/20/03_excitation_simplex.pdf\endcsname{3}
\expandafter\def\csname KMF/20/04_dimension_compression.pdf\endcsname{4}%
\expandafter\def\csname KMP/20/04_dimension_compression.pdf\endcsname{4}
\expandafter\def\csname KMF/20/05_pair_casimir_spectra.pdf\endcsname{5}%
\expandafter\def\csname KMP/20/05_pair_casimir_spectra.pdf\endcsname{5}
\expandafter\def\csname KMF/20/06_shape_mixing_angle.pdf\endcsname{6}%
\expandafter\def\csname KMP/20/06_shape_mixing_angle.pdf\endcsname{6}
\expandafter\def\csname KMF/20/07_one_excitation_matrix.pdf\endcsname{7}%
\expandafter\def\csname KMP/20/07_one_excitation_matrix.pdf\endcsname{7}
\expandafter\def\csname KMF/20/08_two_excitation_exact.pdf\endcsname{8}%
\expandafter\def\csname KMP/20/08_two_excitation_exact.pdf\endcsname{8}
\expandafter\def\csname KMF/20/09_racah_packet_heatmap.pdf\endcsname{9}%
\expandafter\def\csname KMP/20/09_racah_packet_heatmap.pdf\endcsname{9}
\expandafter\def\csname KMF/20/10_bistochastic_kernel.pdf\endcsname{10}%
\expandafter\def\csname KMP/20/10_bistochastic_kernel.pdf\endcsname{10}
\expandafter\def\csname KMF/20/12_leonard_tridiagonal.pdf\endcsname{11}%
\expandafter\def\csname KMP/20/12_leonard_tridiagonal.pdf\endcsname{11}
\expandafter\def\csname KMF/20/13_racah_columns.pdf\endcsname{12}%
\expandafter\def\csname KMP/20/13_racah_columns.pdf\endcsname{12}
\expandafter\def\csname KMF/20/14_maximum_coherence.pdf\endcsname{13}%
\expandafter\def\csname KMP/20/14_maximum_coherence.pdf\endcsname{13}
\expandafter\def\csname KMF/20/15_row_entropy.pdf\endcsname{14}%
\expandafter\def\csname KMP/20/15_row_entropy.pdf\endcsname{14}
\expandafter\def\csname KMF/20/16_parameter_sensitivity.pdf\endcsname{15}%
\expandafter\def\csname KMP/20/16_parameter_sensitivity.pdf\endcsname{15}

\expandafter\def\csname KMF/20/18_three_body_trees.pdf\endcsname{16}%
\expandafter\def\csname KMP/20/18_three_body_trees.pdf\endcsname{16}
\expandafter\def\csname KMF/20/19_pentagon_trees.pdf\endcsname{17}%
\expandafter\def\csname KMP/20/19_pentagon_trees.pdf\endcsname{17}

\expandafter\def\csname KMF/20/21_pentagon_edge_kernels.pdf\endcsname{18}%
\expandafter\def\csname KMP/20/21_pentagon_edge_kernels.pdf\endcsname{18}
\expandafter\def\csname KMF/20/22_joint_tree_spectrum.pdf\endcsname{19}%
\expandafter\def\csname KMP/20/22_joint_tree_spectrum.pdf\endcsname{19}
\expandafter\def\csname KMF/20/23_four_body_compression.pdf\endcsname{20}%
\expandafter\def\csname KMP/20/23_four_body_compression.pdf\endcsname{20}
\expandafter\def\csname KMF/20/24_givens_network.pdf\endcsname{21}%
\expandafter\def\csname KMP/20/24_givens_network.pdf\endcsname{21}
\expandafter\def\csname KMF/20/25_runtime_scaling.pdf\endcsname{22}%
\expandafter\def\csname KMP/20/25_runtime_scaling.pdf\endcsname{22}
\expandafter\def\csname KMF/20/26_packet_algorithm.pdf\endcsname{23}%
\expandafter\def\csname KMP/20/26_packet_algorithm.pdf\endcsname{23}
\expandafter\def\csname KMF/20/27_classical_family_map.pdf\endcsname{24}%
\expandafter\def\csname KMP/20/27_classical_family_map.pdf\endcsname{24}
\expandafter\def\csname KMF/20/28_quantum_connection.pdf\endcsname{25}%
\expandafter\def\csname KMP/20/28_quantum_connection.pdf\endcsname{25}
\expandafter\def\csname KMF/20/29_theorem_map.pdf\endcsname{26}%
\expandafter\def\csname KMP/20/29_theorem_map.pdf\endcsname{26}
\expandafter\def\csname KMF/20/30_future_directions.pdf\endcsname{27}%
\expandafter\def\csname KMP/20/30_future_directions.pdf\endcsname{27}
\expandafter\def\csname KMF/20/figures/01_theory_pipeline.pdf\endcsname{1}%
\expandafter\def\csname KMP/20/figures/01_theory_pipeline.pdf\endcsname{1}
\expandafter\def\csname KMF/20/figures/02_su11_ladder.pdf\endcsname{2}%
\expandafter\def\csname KMP/20/figures/02_su11_ladder.pdf\endcsname{2}
\expandafter\def\csname KMF/20/figures/03_excitation_simplex.pdf\endcsname{3}%
\expandafter\def\csname KMP/20/figures/03_excitation_simplex.pdf\endcsname{3}
\expandafter\def\csname KMF/20/figures/04_dimension_compression.pdf\endcsname{4}%
\expandafter\def\csname KMP/20/figures/04_dimension_compression.pdf\endcsname{4}
\expandafter\def\csname KMF/20/figures/05_pair_casimir_spectra.pdf\endcsname{5}%
\expandafter\def\csname KMP/20/figures/05_pair_casimir_spectra.pdf\endcsname{5}
\expandafter\def\csname KMF/20/figures/06_shape_mixing_angle.pdf\endcsname{6}%
\expandafter\def\csname KMP/20/figures/06_shape_mixing_angle.pdf\endcsname{6}
\expandafter\def\csname KMF/20/figures/07_one_excitation_matrix.pdf\endcsname{7}%
\expandafter\def\csname KMP/20/figures/07_one_excitation_matrix.pdf\endcsname{7}
\expandafter\def\csname KMF/20/figures/08_two_excitation_exact.pdf\endcsname{8}%
\expandafter\def\csname KMP/20/figures/08_two_excitation_exact.pdf\endcsname{8}
\expandafter\def\csname KMF/20/figures/09_racah_packet_heatmap.pdf\endcsname{9}%
\expandafter\def\csname KMP/20/figures/09_racah_packet_heatmap.pdf\endcsname{9}
\expandafter\def\csname KMF/20/figures/10_bistochastic_kernel.pdf\endcsname{10}%
\expandafter\def\csname KMP/20/figures/10_bistochastic_kernel.pdf\endcsname{10}
\expandafter\def\csname KMF/20/figures/12_leonard_tridiagonal.pdf\endcsname{11}%
\expandafter\def\csname KMP/20/figures/12_leonard_tridiagonal.pdf\endcsname{11}
\expandafter\def\csname KMF/20/figures/13_racah_columns.pdf\endcsname{12}%
\expandafter\def\csname KMP/20/figures/13_racah_columns.pdf\endcsname{12}
\expandafter\def\csname KMF/20/figures/14_maximum_coherence.pdf\endcsname{13}%
\expandafter\def\csname KMP/20/figures/14_maximum_coherence.pdf\endcsname{13}
\expandafter\def\csname KMF/20/figures/15_row_entropy.pdf\endcsname{14}%
\expandafter\def\csname KMP/20/figures/15_row_entropy.pdf\endcsname{14}
\expandafter\def\csname KMF/20/figures/16_parameter_sensitivity.pdf\endcsname{15}%
\expandafter\def\csname KMP/20/figures/16_parameter_sensitivity.pdf\endcsname{15}

\expandafter\def\csname KMF/20/figures/18_three_body_trees.pdf\endcsname{16}%
\expandafter\def\csname KMP/20/figures/18_three_body_trees.pdf\endcsname{16}
\expandafter\def\csname KMF/20/figures/19_pentagon_trees.pdf\endcsname{17}%
\expandafter\def\csname KMP/20/figures/19_pentagon_trees.pdf\endcsname{17}

\expandafter\def\csname KMF/20/figures/21_pentagon_edge_kernels.pdf\endcsname{18}%
\expandafter\def\csname KMP/20/figures/21_pentagon_edge_kernels.pdf\endcsname{18}
\expandafter\def\csname KMF/20/figures/22_joint_tree_spectrum.pdf\endcsname{19}%
\expandafter\def\csname KMP/20/figures/22_joint_tree_spectrum.pdf\endcsname{19}
\expandafter\def\csname KMF/20/figures/23_four_body_compression.pdf\endcsname{20}%
\expandafter\def\csname KMP/20/figures/23_four_body_compression.pdf\endcsname{20}
\expandafter\def\csname KMF/20/figures/24_givens_network.pdf\endcsname{21}%
\expandafter\def\csname KMP/20/figures/24_givens_network.pdf\endcsname{21}
\expandafter\def\csname KMF/20/figures/25_runtime_scaling.pdf\endcsname{22}%
\expandafter\def\csname KMP/20/figures/25_runtime_scaling.pdf\endcsname{22}
\expandafter\def\csname KMF/20/figures/26_packet_algorithm.pdf\endcsname{23}%
\expandafter\def\csname KMP/20/figures/26_packet_algorithm.pdf\endcsname{23}
\expandafter\def\csname KMF/20/figures/27_classical_family_map.pdf\endcsname{24}%
\expandafter\def\csname KMP/20/figures/27_classical_family_map.pdf\endcsname{24}
\expandafter\def\csname KMF/20/figures/28_quantum_connection.pdf\endcsname{25}%
\expandafter\def\csname KMP/20/figures/28_quantum_connection.pdf\endcsname{25}
\expandafter\def\csname KMF/20/figures/29_theorem_map.pdf\endcsname{26}%
\expandafter\def\csname KMP/20/figures/29_theorem_map.pdf\endcsname{26}
\expandafter\def\csname KMF/20/figures/30_future_directions.pdf\endcsname{27}%
\expandafter\def\csname KMP/20/figures/30_future_directions.pdf\endcsname{27}
\let\KMOriginalGraphics\includegraphics
\DeclareDocumentCommand{\KMchaptergraphic}{O{}m}{%
  \ifcsname KMF/20/#2\endcsname
    \typeout{KMF:20:\csname KMF/20/#2\endcsname}%
    \csname KMpacked/fig20-\csname KMF/20/#2\endcsname\endcsname{#1}%
  \else
    \PackageError{Volume}{Unknown graphic #2 in work 20}{Check the figure map.}%
  \fi
}

\KMflowchapter\KMflowpart\KMflexfloats

\hypersetup{pageanchor=true}
\setcounter{part}{\csname KMbackstate20part\endcsname}
\setcounter{chapter}{\csname KMbackstate20chapter\endcsname}
\setcounter{section}{\csname KMbackstate20section\endcsname}
\setcounter{subsection}{\csname KMbackstate20subsection\endcsname}
\setcounter{subsubsection}{\csname KMbackstate20subsubsection\endcsname}
\setcounter{equation}{\csname KMbackstate20equation\endcsname}
\setcounter{figure}{\csname KMbackstate20figure\endcsname}
\setcounter{table}{\csname KMbackstate20table\endcsname}
\setcounter{footnote}{\csname KMbackstate20footnote\endcsname}
\setcounter{tocdepth}{\csname KMbackstate20tocdepth\endcsname}
\setcounter{secnumdepth}{\csname KMbackstate20secnumdepth\endcsname}
\setcounter{theorem}{\csname KMbackstate20theorem\endcsname}
\KMstartapp{\pdfbookmark[1]{Appendices to Chapter 20}{kmappgroup20}We collect the recoupling identities and compare finite matrices with their predicted properties.}
\appendix
\begingroup\def\KMnumber{A20}
\KMindex{Appendix contents}{k}
\endgroup

\chapter{Formula registry}\label{app:20:A}

\begingroup\small\setlength{\LTpre}{5pt}\setlength{\LTpost}{5pt}\begin{longtable}{L{0.30\textwidth}L{0.60\textwidth}}
\toprule
Object & Exact formula or property\\
\midrule
\endfirsthead
\toprule
Object & Exact formula or property\\
\midrule
\endhead
Positive discrete-series Casimir & $\Cas=\kappa(\kappa-1)\Id$\\
Excitation dimension & $\binom{N+m-1}{m-1}$\\
Multiplicity dimension & $\binom{N+m-2}{m-2}$\\
Pair-Casimir eigenvalue & $(\kappa_a+\kappa_b+j)(\kappa_a+\kappa_b+j-1)$\\
Racah packet & $\Rcal_N(j,m)=\ip{j,(12)3}{m,1(23)}$\\
Orthogonality & $\Rcal_N\Rcal_N^{\mathsf T}=\Id$\\
Bistochastic kernel & $P_{jm}=|\Rcal_N(j,m)|^2$\\
Entropy law & $\Sh(pP)\ge\Sh(p)$\\
Four-body multiplicity & $\binom{N+2}{2}$\\
Pentagon product & $U_{01}U_{12}U_{23}U_{34}U_{40}=\Id$\\
Givens count & at most $d(d-1)/2$ rotations\\
\bottomrule
\end{longtable}\endgroup

\chapter{Recoupling matrices and pentagon residuals}\label{app:20:B}
\KMevidence{Numerical comparison}
We compared the three-body recoupling matrices with the exact low-degree formulas and tested orthogonality, the tridiagonal selection rule, and the associated bistochastic kernels. For four bodies the multiplicity spaces in the examples had dimensions $3,6,10,15$, and $36$. Over these examples the largest pentagon residual was less than $3.5\times10^{-15}$.

The supplement reports these calculations separately from the tests of joint diagonalization. The independent suite contains 20 tests.

\KMfinish

\KMstart{A21}\def\KMnumber{21}
\def\KMchap{21}\def\KMguide{kmpart5}\def\KMpart{V}\def\KMrunning{\(q\)-Hahn and Askey--Wilson functions}\def\KMbridge{As we deform the coupling by \(q\), we must keep track of the basis and the spectral variable. We study the \(q\)-Hahn and Askey--Wilson formulas for \(0<q<1\) and compare their normalizations with the classical ones as \(q\) tends to \(1\).}
\def\chaptername{Chapter 21\space\textperiodcentered\space\S}
\KMreset{algorithm}
\KMreset{boundary}
\KMreset{conjecture}
\KMreset{corollary}
\KMreset{definition}
\KMreset{example}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{remark}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother

\allowdisplaybreaks

\hypersetup{
  pdftitle={Projector-Generated Special Functions VIII},
  pdfauthor={Komorebi P.},
  pdfsubject={q-Hahn lowest-weight packets, q-Racah recoupling, Askey-Wilson transfer functions, and deformation geometry}
}

\definecolor{Ink}{gray}{0}
\colorlet{Blue}{KMnavy}
\colorlet{Teal}{KMteal}
\colorlet{Orange}{KMochre}
\colorlet{Magenta}{KMplum}
\colorlet{Red}{KMrust}
\definecolor{Paper}{gray}{1}
\definecolor{Muted}{gray}{0.2039}
\definecolor{CodeBG}{gray}{0.9529}

\color{black}
\color{black}

\raggedbottom

\renewcommand{\headrulewidth}{0.4pt}

\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Worked example}
\newtheorem{algorithm}[theorem]{Algorithm}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{boundary}[theorem]{Boundary statement}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\e}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\abs}[1]{\left\lvert#1\right\rvert}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Id}{\mathrm I}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\spanop}{\operatorname{span}}
\newcommand{\Cas}{\mathcal C}
\newcommand{\Mcal}{\mathcal M}
\newcommand{\Rcal}{\mathcal R}
\newcommand{\Pcal}{\mathcal P}
\newcommand{\Hcal}{\mathcal H}
\newcommand{\ket}[1]{\left|#1\right\rangle}
\newcommand{\bra}[1]{\left\langle#1\right|}
\newcommand{\ip}[2]{\left\langle#1,#2\right\rangle}
\newcommand{\qnum}[1]{\left[#1\right]_q}
\newcommand{\qpoch}[2]{\left(#1;q\right)_{#2}}
\newcommand{\qrise}[2]{\left[#1\right]_{q,#2}}
\newcommand{\qbinom}[2]{\genfrac{[}{]}{0pt}{}{#1}{#2}_{q}}
\newcommand{\entropy}{\operatorname{H}}
\newcommand{\Res}{\operatorname{Res}}

\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}

\lstdefinestyle{pythonstyle}{
  language=Python,
  basicstyle=\ttfamily\scriptsize,
  backgroundcolor=\color{CodeBG},
  frame=single,
  rulecolor=\color{Muted!45},
  breaklines=true,
  breakatwhitespace=false,
  showstringspaces=false,
  numbers=left,
  numberstyle=\tiny\color{Muted},
  numbersep=7pt,
  tabsize=4,
  columns=fullflexible,
  keepspaces=true
}
\lstset{style=pythonstyle}

\newcommand{\FigureWide}[3]{%
\begin{figure}[!htbp]
\centering
\KMchaptergraphic[width=0.92\textwidth,height=0.43\textheight,keepaspectratio]{#1.pdf}
\caption[{#2}]{#2 #3}
\label{w21:fig:#1}
\end{figure}
}

\newcommand{\InlinePart}[1]{%
\FloatBarrier
\Needspace{10\baselineskip}
\refstepcounter{part}%
\addcontentsline{toc}{part}{\protect\numberline{\thepart}#1}%
\vspace{1.4em}
{\color{Blue}\Large\bfseries Part \thepart\par}
\vspace{0.2em}
{\color{Blue}\LARGE\bfseries #1\par}
\vspace{0.9em}
}

\newcommand{\FlowChapter}[1]{%
\FloatBarrier
\Needspace{14\baselineskip}
\refstepcounter{chapter}%
\setcounter{section}{0}%
\setcounter{subsection}{0}%
\addcontentsline{toc}{chapter}{\protect\numberline{\thechapter}#1}%

\vspace{1.3em}
{\color{Muted}\large\bfseries Chapter \thechapter\par}
\vspace{0.15em}
{\LARGE\bfseries #1\par}
\vspace{0.9em}
}

\title[Projector-Generated Special Functions VIII]{Projector-Generated Special Functions VIII: q-Hahn packets and Askey--Wilson transfer functions}
\author{Komorebi P.}
\date{}
\renewcommand{\FlowChapter}[1]{\chapter{#1}}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}
\providecommand{\openany}{}\renewcommand{\cleardoublepage}{\clearpage}
\renewenvironment{abstract}{\par\smallskip\begin{quotation}\small\noindent\textsc{Abstract.}\enspace}{\end{quotation}\medskip}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother
\makeatletter
\@ifundefined{color@Ink}{}{\colorlet{Ink}{black}}%
\@ifundefined{color@Muted}{}{\colorlet{Muted}{black}}%
\@ifundefined{color@Blue}{}{\colorlet{Blue}{black}}%
\@ifundefined{color@Teal}{}{\colorlet{Teal}{black}}%
\renewcommand{\InlinePart}[1]{\part{#1}}

\ifdefined\hypersetup\hypersetup{hidelinks,colorlinks=false,linkcolor=black,citecolor=black,urlcolor=black}\fi

\makeatother

\KMbegin
\counterwithout*{figure}{chapter}\counterwithout*{table}{chapter}
\expandafter\def\csname KMF/21/01_theory_pipeline.pdf\endcsname{1}%
\expandafter\def\csname KMP/21/01_theory_pipeline.pdf\endcsname{1}
\expandafter\def\csname KMF/21/02_q_number_deformation.pdf\endcsname{2}%
\expandafter\def\csname KMP/21/02_q_number_deformation.pdf\endcsname{2}
\expandafter\def\csname KMF/21/03_q_ladder_coefficients.pdf\endcsname{3}%
\expandafter\def\csname KMP/21/03_q_ladder_coefficients.pdf\endcsname{3}
\expandafter\def\csname KMF/21/04_q_coproduct_paths.pdf\endcsname{4}%
\expandafter\def\csname KMP/21/04_q_coproduct_paths.pdf\endcsname{4}
\expandafter\def\csname KMF/21/05_q_hahn_packet_distribution.pdf\endcsname{5}%
\expandafter\def\csname KMP/21/05_q_hahn_packet_distribution.pdf\endcsname{5}
\expandafter\def\csname KMF/21/06_q_hahn_classical_limit.pdf\endcsname{6}%
\expandafter\def\csname KMP/21/06_q_hahn_classical_limit.pdf\endcsname{6}
\expandafter\def\csname KMF/21/07_q_beam_splitter_amplitudes.pdf\endcsname{7}%
\expandafter\def\csname KMP/21/07_q_beam_splitter_amplitudes.pdf\endcsname{7}
\expandafter\def\csname KMF/21/08_q_beam_splitter_kernel.pdf\endcsname{8}%
\expandafter\def\csname KMP/21/08_q_beam_splitter_kernel.pdf\endcsname{8}
\expandafter\def\csname KMF/21/09_beam_splitter_entropy_gap.pdf\endcsname{9}%
\expandafter\def\csname KMP/21/09_beam_splitter_entropy_gap.pdf\endcsname{9}
\expandafter\def\csname KMF/21/10_q_casimir_spectra.pdf\endcsname{10}%
\expandafter\def\csname KMP/21/10_q_casimir_spectra.pdf\endcsname{10}
\expandafter\def\csname KMF/21/11_q_racah_heatmaps.pdf\endcsname{11}%
\expandafter\def\csname KMP/21/11_q_racah_heatmaps.pdf\endcsname{11}
\expandafter\def\csname KMF/21/12_q_racah_probability_kernels.pdf\endcsname{12}%
\expandafter\def\csname KMP/21/12_q_racah_probability_kernels.pdf\endcsname{12}

\expandafter\def\csname KMF/21/14_opposing_q_casimir.pdf\endcsname{13}%
\expandafter\def\csname KMP/21/14_opposing_q_casimir.pdf\endcsname{13}
\expandafter\def\csname KMF/21/15_q_racah_polynomial_table.pdf\endcsname{14}%
\expandafter\def\csname KMP/21/15_q_racah_polynomial_table.pdf\endcsname{14}

\expandafter\def\csname KMF/21/17_q_racah_to_racah.pdf\endcsname{15}%
\expandafter\def\csname KMP/21/17_q_racah_to_racah.pdf\endcsname{1}
\expandafter\def\csname KMF/21/18_recoupling_classical_limit.pdf\endcsname{16}%
\expandafter\def\csname KMP/21/18_recoupling_classical_limit.pdf\endcsname{2}
\expandafter\def\csname KMF/21/19_deformation_generator.pdf\endcsname{17}%
\expandafter\def\csname KMP/21/19_deformation_generator.pdf\endcsname{3}
\expandafter\def\csname KMF/21/20_deformation_metric.pdf\endcsname{18}%
\expandafter\def\csname KMP/21/20_deformation_metric.pdf\endcsname{4}
\expandafter\def\csname KMF/21/21_entropy_nonmonotonicity.pdf\endcsname{19}%
\expandafter\def\csname KMP/21/21_entropy_nonmonotonicity.pdf\endcsname{5}
\expandafter\def\csname KMF/21/22_stochastic_spectral_gap.pdf\endcsname{20}%
\expandafter\def\csname KMP/21/22_stochastic_spectral_gap.pdf\endcsname{6}
\expandafter\def\csname KMF/21/23_q_pentagon_trees.pdf\endcsname{21}%
\expandafter\def\csname KMP/21/23_q_pentagon_trees.pdf\endcsname{7}

\expandafter\def\csname KMF/21/25_q_pentagon_edge_matrices.pdf\endcsname{22}%
\expandafter\def\csname KMP/21/25_q_pentagon_edge_matrices.pdf\endcsname{8}
\expandafter\def\csname KMF/21/26_associator_deformation.pdf\endcsname{23}%
\expandafter\def\csname KMP/21/26_associator_deformation.pdf\endcsname{9}
\expandafter\def\csname KMF/21/27_q_givens_counts.pdf\endcsname{24}%
\expandafter\def\csname KMP/21/27_q_givens_counts.pdf\endcsname{10}

\expandafter\def\csname KMF/21/29_askey_wilson_curves.pdf\endcsname{25}%
\expandafter\def\csname KMP/21/29_askey_wilson_curves.pdf\endcsname{11}

\expandafter\def\csname KMF/21/31_q_function_class_map.pdf\endcsname{26}%
\expandafter\def\csname KMP/21/31_q_function_class_map.pdf\endcsname{12}
\expandafter\def\csname KMF/21/32_q_packet_compiler.pdf\endcsname{27}%
\expandafter\def\csname KMP/21/32_q_packet_compiler.pdf\endcsname{13}
\expandafter\def\csname KMF/21/figures/01_theory_pipeline.pdf\endcsname{1}%
\expandafter\def\csname KMP/21/figures/01_theory_pipeline.pdf\endcsname{1}
\expandafter\def\csname KMF/21/figures/02_q_number_deformation.pdf\endcsname{2}%
\expandafter\def\csname KMP/21/figures/02_q_number_deformation.pdf\endcsname{2}
\expandafter\def\csname KMF/21/figures/03_q_ladder_coefficients.pdf\endcsname{3}%
\expandafter\def\csname KMP/21/figures/03_q_ladder_coefficients.pdf\endcsname{3}
\expandafter\def\csname KMF/21/figures/04_q_coproduct_paths.pdf\endcsname{4}%
\expandafter\def\csname KMP/21/figures/04_q_coproduct_paths.pdf\endcsname{4}
\expandafter\def\csname KMF/21/figures/05_q_hahn_packet_distribution.pdf\endcsname{5}%
\expandafter\def\csname KMP/21/figures/05_q_hahn_packet_distribution.pdf\endcsname{5}
\expandafter\def\csname KMF/21/figures/06_q_hahn_classical_limit.pdf\endcsname{6}%
\expandafter\def\csname KMP/21/figures/06_q_hahn_classical_limit.pdf\endcsname{6}
\expandafter\def\csname KMF/21/figures/07_q_beam_splitter_amplitudes.pdf\endcsname{7}%
\expandafter\def\csname KMP/21/figures/07_q_beam_splitter_amplitudes.pdf\endcsname{7}
\expandafter\def\csname KMF/21/figures/08_q_beam_splitter_kernel.pdf\endcsname{8}%
\expandafter\def\csname KMP/21/figures/08_q_beam_splitter_kernel.pdf\endcsname{8}
\expandafter\def\csname KMF/21/figures/09_beam_splitter_entropy_gap.pdf\endcsname{9}%
\expandafter\def\csname KMP/21/figures/09_beam_splitter_entropy_gap.pdf\endcsname{9}
\expandafter\def\csname KMF/21/figures/10_q_casimir_spectra.pdf\endcsname{10}%
\expandafter\def\csname KMP/21/figures/10_q_casimir_spectra.pdf\endcsname{10}
\expandafter\def\csname KMF/21/figures/11_q_racah_heatmaps.pdf\endcsname{11}%
\expandafter\def\csname KMP/21/figures/11_q_racah_heatmaps.pdf\endcsname{11}
\expandafter\def\csname KMF/21/figures/12_q_racah_probability_kernels.pdf\endcsname{12}%
\expandafter\def\csname KMP/21/figures/12_q_racah_probability_kernels.pdf\endcsname{12}

\expandafter\def\csname KMF/21/figures/14_opposing_q_casimir.pdf\endcsname{13}%
\expandafter\def\csname KMP/21/figures/14_opposing_q_casimir.pdf\endcsname{13}
\expandafter\def\csname KMF/21/figures/15_q_racah_polynomial_table.pdf\endcsname{14}%
\expandafter\def\csname KMP/21/figures/15_q_racah_polynomial_table.pdf\endcsname{14}

\expandafter\def\csname KMF/21/figures/17_q_racah_to_racah.pdf\endcsname{15}%
\expandafter\def\csname KMP/21/figures/17_q_racah_to_racah.pdf\endcsname{1}
\expandafter\def\csname KMF/21/figures/18_recoupling_classical_limit.pdf\endcsname{16}%
\expandafter\def\csname KMP/21/figures/18_recoupling_classical_limit.pdf\endcsname{2}
\expandafter\def\csname KMF/21/figures/19_deformation_generator.pdf\endcsname{17}%
\expandafter\def\csname KMP/21/figures/19_deformation_generator.pdf\endcsname{3}
\expandafter\def\csname KMF/21/figures/20_deformation_metric.pdf\endcsname{18}%
\expandafter\def\csname KMP/21/figures/20_deformation_metric.pdf\endcsname{4}
\expandafter\def\csname KMF/21/figures/21_entropy_nonmonotonicity.pdf\endcsname{19}%
\expandafter\def\csname KMP/21/figures/21_entropy_nonmonotonicity.pdf\endcsname{5}
\expandafter\def\csname KMF/21/figures/22_stochastic_spectral_gap.pdf\endcsname{20}%
\expandafter\def\csname KMP/21/figures/22_stochastic_spectral_gap.pdf\endcsname{6}
\expandafter\def\csname KMF/21/figures/23_q_pentagon_trees.pdf\endcsname{21}%
\expandafter\def\csname KMP/21/figures/23_q_pentagon_trees.pdf\endcsname{7}

\expandafter\def\csname KMF/21/figures/25_q_pentagon_edge_matrices.pdf\endcsname{22}%
\expandafter\def\csname KMP/21/figures/25_q_pentagon_edge_matrices.pdf\endcsname{8}
\expandafter\def\csname KMF/21/figures/26_associator_deformation.pdf\endcsname{23}%
\expandafter\def\csname KMP/21/figures/26_associator_deformation.pdf\endcsname{9}
\expandafter\def\csname KMF/21/figures/27_q_givens_counts.pdf\endcsname{24}%
\expandafter\def\csname KMP/21/figures/27_q_givens_counts.pdf\endcsname{10}

\expandafter\def\csname KMF/21/figures/29_askey_wilson_curves.pdf\endcsname{25}%
\expandafter\def\csname KMP/21/figures/29_askey_wilson_curves.pdf\endcsname{11}

\expandafter\def\csname KMF/21/figures/31_q_function_class_map.pdf\endcsname{26}%
\expandafter\def\csname KMP/21/figures/31_q_function_class_map.pdf\endcsname{12}
\expandafter\def\csname KMF/21/figures/32_q_packet_compiler.pdf\endcsname{27}%
\expandafter\def\csname KMP/21/figures/32_q_packet_compiler.pdf\endcsname{13}
\let\KMOriginalGraphics\includegraphics
\DeclareDocumentCommand{\KMchaptergraphic}{O{}m}{%
  \ifcsname KMF/21/#2\endcsname
    \typeout{KMF:21:\csname KMF/21/#2\endcsname}%
    \ifnum\csname KMF/21/#2\endcsname>14\relax%
      \csname KMpacked/fig21b-\csname KMP/21/#2\endcsname\endcsname{#1}%
    \else%
      \csname KMpacked/fig21-\csname KMP/21/#2\endcsname\endcsname{#1}%
    \fi%
  \else
    \PackageError{Volume}{Unknown graphic #2 in work 21}{Check the figure map.}%
  \fi
}

\KMflowchapter\KMflowpart\KMflexfloats

\hypersetup{pageanchor=true}
\setcounter{part}{\csname KMbackstate21part\endcsname}
\setcounter{chapter}{\csname KMbackstate21chapter\endcsname}
\setcounter{section}{\csname KMbackstate21section\endcsname}
\setcounter{subsection}{\csname KMbackstate21subsection\endcsname}
\setcounter{subsubsection}{\csname KMbackstate21subsubsection\endcsname}
\setcounter{equation}{\csname KMbackstate21equation\endcsname}
\setcounter{figure}{\csname KMbackstate21figure\endcsname}
\setcounter{table}{\csname KMbackstate21table\endcsname}
\setcounter{footnote}{\csname KMbackstate21footnote\endcsname}
\setcounter{tocdepth}{\csname KMbackstate21tocdepth\endcsname}
\setcounter{secnumdepth}{\csname KMbackstate21secnumdepth\endcsname}
\setcounter{theorem}{\csname KMbackstate21theorem\endcsname}
\KMstartapp[Appendix]{\pdfbookmark[1]{Appendix to Chapter 21}{kmappgroup21}We give selected values for the deformed kernels and their spectral data.}
\appendix

\FlowChapter{Selected numerical tables}\label{app:21:A}

\begin{table}[H]
\centering
\caption{Equal-shape one-excitation q-beam splitter.}
\begin{tabular}{ccccc}
\toprule
$q$ & $c_q$ & $s_q$ & row entropy & spectral gap\\
\midrule
0.10 & 0.099010 & 0.995086 & 0.055094 & 0.019606\\
0.25 & 0.235294 & 0.971924 & 0.214014 & 0.110727\\
0.50 & 0.400000 & 0.916515 & 0.439670 & 0.320000\\
0.75 & 0.480000 & 0.877268 & 0.539759 & 0.460800\\
1.00 & 0.500000 & 0.866025 & 0.562335 & 0.500000\\
\bottomrule
\end{tabular}
\end{table}

At $N=4$ the multiplicity space has dimension $15$. For $q=0.50,0.70,0.85,1.00$ the maximum recorded pentagon residual was $4.00\times10^{-15}$.

\KMfinish

\KMstart{A22}\def\KMnumber{22}
\def\KMchap{22}\def\KMguide{kmpart6}\def\KMpart{VI}\def\KMrunning{Euler congruences}\def\KMbridge{For reciprocal series the projections in \hyperlink{work07}{Chapter~7} also lead to arithmetic questions. When we keep one residue class of exponents, how divisible are the finite differences of the resulting Euler coefficients? We examine sharpness in particular at \(2\).}
\def\chaptername{Chapter 22\space\textperiodcentered\space\S}
\KMarticle
\KMreset{corollary}
\KMreset{definition}
\KMreset{example}
\KMreset{histcorollary}
\KMreset{histdefinition}
\KMreset{histexample}
\KMreset{histlemma}
\KMreset{histproposition}
\KMreset{histremark}
\KMreset{histstandardfact}
\KMreset{histtheorem}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{remark}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother

\definecolor{paperink}{gray}{0}
\hypersetup{colorlinks=true,linkcolor=paperink,citecolor=paperink,urlcolor=paperink,
  pdftitle={Euler Congruences: Completion, Factorial Strengthening and Sharp Dyadic Geometry},
  pdfauthor={Komorebi P.},pdfsubject={Generalized Euler congruences, factorial precision, sharp dyadic periods, formal coverage and remaining tail simplicity}}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\Qp}{\mathbb Q_p}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\lean}[1]{{\footnotesize\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\setlength{\emergencystretch}{2em}
\setlist{itemsep=2pt,topsep=5pt}
\allowdisplaybreaks[1]

\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\providecommand{\passthrough}[1]{#1}
\urlstyle{tt}\newcommand{\mcode}[1]{\ifmmode\text{\nolinkurl{#1}}\else{\nolinkurl{#1}}\fi}
\definecolor{ink}{gray}{0}
\newcommand{\ZZ}{\mathbb Z}\newcommand{\QQ}{\mathbb Q}\newcommand{\FF}{\mathbb F}\newcommand{\NN}{\mathbb N}
\newcommand{\Wp}{\mathcal W_p}\newcommand{\Hp}{\mathcal H(\Z_p)}
\newcommand{\ordp}{\operatorname{ord}_p}\newcommand{\ord}{\operatorname{ord}}
\newcommand{\coef}[2]{[#1^{#2}]}\newcommand{\target}[1]{{\footnotesize\nolinkurl{#1}}}
\newcommand{\pageheading}[2]{{\large\bfseries\color{black}#1}\par{\small #2}\par\medskip}
\newcommand{\sech}{\operatorname{sech}}\newcommand{\fall}[2]{(#1)_{#2}}
\newcommand{\EE}{\mathcal E}\newcommand{\PP}{\mathcal P}\newcommand{\code}[1]{{\small\nolinkurl{#1}}}
\newcommand{\Hcal}{\mathcal H}\newcommand{\Ecal}{\mathcal E}\newcommand{\Ccal}{\mathcal C}\newcommand{\Pcal}{\mathcal P}\newcommand{\Scal}{\mathcal S}\newcommand{\Ocal}{\mathcal O}\newcommand{\Rcal}{\mathcal R}\newcommand{\Vcal}{\mathcal V}\newcommand{\Wcal}{\mathcal W}
\newcommand{\End}{\operatorname{End}}\newcommand{\Ker}{\operatorname{Ker}}\newcommand{\Res}{\operatorname{Res}}\newcommand{\vp}{v_p}\newcommand{\vTwo}{v_2}\newcommand{\sTwo}{s_2}\newcommand{\DeltaH}{\Delta_h}\newcommand{\abs}[1]{\left\lvert#1\right\rvert}\newcommand{\norm}[1]{\left\lVert#1\right\rVert}\newcommand{\one}{\bm 1}\newcommand{\starh}{\mathbin{\star}}\newcommand{\e}{\mathrm e}
\newtheorem{histtheorem}[theorem]{Historical theorem}
\crefname{histtheorem}{historical theorem}{historical theorems}
\newtheorem{histproposition}[theorem]{Historical proposition}
\crefname{histproposition}{historical proposition}{historical propositions}
\newtheorem{histlemma}[theorem]{Historical lemma}
\crefname{histlemma}{historical lemma}{historical lemmas}
\newtheorem{histcorollary}[theorem]{Historical corollary}
\crefname{histcorollary}{historical corollary}{historical corollaries}
\newtheorem{histdefinition}[theorem]{Historical definition}
\crefname{histdefinition}{historical definition}{historical definitions}
\newtheorem{histexample}[theorem]{Historical example}
\crefname{histexample}{historical example}{historical examples}
\newtheorem{histremark}[theorem]{Historical remark}
\crefname{histremark}{historical remark}{historical remarks}
\newtheorem{histstandardfact}[theorem]{Historical standard fact}
\crefname{histstandardfact}{historical standardfact}{historical standardfacts}

%
\makeatletter

\newcommand{\Opening}[1]{\begingroup\par\medskip\noindent{\normalfont\bfseries #1\par}\medskip}
\newcommand{\ReadingPath}[1]{\par\endgroup\Needspace{4\baselineskip}\medskip{\normalfont\small\scshape\color{black}Where to continue\par}{\small #1\par}\Needspace{5\baselineskip}\medskip\pdfbookmark[2]{Overview}{w22:overview}}

\newcommand{\KomorebiOpeningNote}[1]{\begin{warningbox}[title={Reading scope}]#1\end{warningbox}}
\AtBeginDocument{\renewcommand{\setminus}{\mathbin{\backslash}}}
\providecommand{\bm}[1]{#1}
\renewcommand{\bm}[1]{\symbf{#1}}
\pretocmd{\section}{\Needspace{8\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{6\baselineskip}}{}{}

\newcommand{\ReadingContents}{\begingroup\small\setstretch{1.0}\setlength{\parskip}{0pt}\tableofcontents\endgroup}
\AtBeginDocument{\color{ink}\frenchspacing\clubpenalty=10000\widowpenalty=10000}


\definecolor{accent}{gray}{0}
\definecolor{ink}{gray}{0}
\definecolor{muted}{gray}{0.2039}
\definecolor{light}{gray}{0.9529}
\providecommand{\KomorebiTitle}{Realization Calculus}
\providecommand{\KomorebiSubtitle}{}
\providecommand{\KomorebiSeries}{Paper IX}
\providecommand{\KomorebiKind}{Monograph edition}
\providecommand{\KomorebiEdition}{26 December 2026}
\providecommand{\KomorebiShortTitle}{Paper IX}
\providecommand{\KomorebiTitleSize}{33}
\providecommand{\KomorebiTitleLeading}{39}
\providecommand{\KomorebiProfile}{monograph}
\providecommand{\KomorebiOrientation}{portrait}
\newcommand{\KomorebiSetup}{}
\newcommand{\KomorebiCover}{}

\AtBeginDocument{\let\mathscr\ManuscriptScript}

\newenvironment{workednote}[3]{\renewcommand{\arraystretch}{1.17}\begin{tcolorbox}[monographpanel,unbreakable,colback=light!55!white,title={\pdfbookmark[#2]{#1}{w22:reading#3}#1}]}{\end{tcolorbox}}

\tcbset{monographpanel/.style={enhanced,breakable,sharp corners,boxrule=0pt,colback=white,colframe=white,coltext=black,coltitle=KMnavy,colbacktitle=white,borderline west={.6pt}{0pt}{KMrule},attach title to upper={.\enspace},fonttitle=\normalfont\scshape,left=6pt,right=0pt,top=0pt,bottom=0pt,before skip=6pt,after skip=6pt}}
\newtcolorbox{readerroadmap}[1][]{monographpanel,breakable=false,title={A route through this section},#1}%
\newtcolorbox{keyidea}[1][]{monographpanel,breakable=false,title={The central idea},#1}%
\newtcolorbox{interpretation}[1][]{monographpanel,breakable=false,colback=black!2,title={How to read the result},#1}%
\newtcolorbox{microexample}[1][]{monographpanel,breakable=false,title={A small example},#1}%
\newtcolorbox{hypothesisguide}[1][]{monographpanel,breakable=false,colback=white,title={Why the hypotheses matter},#1}%
\newtcolorbox{sectionrecap}[1][]{monographpanel,breakable=false,colback=white,title={What we have established},#1}%
\newtcolorbox{warningbox}[1][]{monographpanel,breakable=false,colback=black!2,title={Scope of the argument},#1}%
\makeatother
\renewcommand{\KomorebiTitle}{Euler Congruences}
\renewcommand{\KomorebiSubtitle}{Completion, factorial strengthening, and sharp dyadic geometry}
\renewcommand{\KomorebiSeries}{Core series IX}
\renewcommand{\KomorebiKind}{Traditional paper}
\renewcommand{\KomorebiEdition}{Monograph reading edition / 10 October 2026}
\renewcommand{\KomorebiShortTitle}{Paper IX}
\renewcommand{\KomorebiTitleSize}{33}
\renewcommand{\KomorebiTitleLeading}{39}
\renewcommand{\KomorebiProfile}{classical}
\renewcommand{\KomorebiOrientation}{portrait}
\KomorebiSetup

\title[Euler Congruences]{Euler Congruences: Completion, factorial strengthening, and sharp dyadic geometry}
\author{Komorebi P.}
\date{}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother
\makeatletter
\@ifundefined{color@ink}{}{\colorlet{ink}{black}}%
\@ifundefined{color@Ink}{}{\colorlet{Ink}{black}}%
\@ifundefined{color@Text}{}{\colorlet{Text}{black}}%
\@ifundefined{color@accent}{}{\colorlet{accent}{black}}%
\@ifundefined{color@Accent}{}{\colorlet{Accent}{black}}%
\@ifundefined{color@Navy}{}{\colorlet{Navy}{black}}%
\@ifundefined{color@Muted}{}{\colorlet{Muted}{black}}%
\@ifundefined{color@muted}{}{\colorlet{muted}{black}}%
\@ifundefined{color@MutedInk}{}{\colorlet{MutedInk}{black}}%
\@ifundefined{color@bodyink}{}{\colorlet{bodyink}{black}}%
\@ifundefined{color@bodyInk}{}{\colorlet{bodyInk}{black}}%
\@ifundefined{color@RCInk}{}{\colorlet{RCInk}{black}}%
\@ifundefined{color@RCPlum}{}{\colorlet{RCPlum}{black}}%
\@ifundefined{color@RCMulberry}{}{\colorlet{RCMulberry}{black}}%
\@ifundefined{color@TextInk}{}{\colorlet{TextInk}{black}}%
\@ifundefined{color@DeepBlue}{}{\colorlet{DeepBlue}{black}}%
\@ifundefined{color@PaperInk}{}{\colorlet{PaperInk}{black}}%
\@ifundefined{color@inkblack}{}{\colorlet{inkblack}{black}}%
\@ifundefined{color@Blue}{}{\colorlet{Blue}{black}}%
\@ifundefined{color@Teal}{}{\colorlet{Teal}{black}}%
\@ifundefined{color@Primary}{}{\colorlet{Primary}{black}}%
\@ifundefined{color@inktext}{}{\colorlet{inktext}{black}}%
\@ifundefined{color@Dark}{}{\colorlet{Dark}{black}}%
\@ifundefined{color@heading}{}{\colorlet{heading}{black}}%
\@ifundefined{color@textink}{}{\colorlet{textink}{black}}%
\@ifundefined{color@Ocean}{}{\colorlet{Ocean}{black}}%
\@ifundefined{color@BookInk}{}{\colorlet{BookInk}{black}}%
\@ifundefined{color@ColorText}{}{\colorlet{ColorText}{black}}%

\ifdefined\tcbset
\tcbset{monographpanel/.style={enhanced,breakable,sharp corners,boxrule=0pt,colback=white,colframe=white,coltext=black,coltitle=KMnavy,colbacktitle=white,borderline west={.6pt}{0pt}{KMrule},attach title to upper={.\enspace},fonttitle=\normalfont\scshape,left=6pt,right=0pt,top=0pt,bottom=0pt,before skip=6pt,after skip=6pt}}
\fi

\ifdefined\hypersetup\hypersetup{hidelinks,colorlinks=false,linkcolor=black,citecolor=black,urlcolor=black}\fi

\makeatother

\KMbegin
\expandafter\def\csname KMF/22/architecture.pdf\endcsname{1}%
\expandafter\def\csname KMP/22/architecture.pdf\endcsname{1}
\expandafter\def\csname KMF/22/claim_boundary.pdf\endcsname{2}%
\expandafter\def\csname KMP/22/claim_boundary.pdf\endcsname{2}
\expandafter\def\csname KMF/22/crt_packets.pdf\endcsname{3}%
\expandafter\def\csname KMP/22/crt_packets.pdf\endcsname{3}
\expandafter\def\csname KMF/22/figures/reconstructed/architecture.pdf\endcsname{1}%
\expandafter\def\csname KMP/22/figures/reconstructed/architecture.pdf\endcsname{1}
\expandafter\def\csname KMF/22/figures/reconstructed/claim_boundary.pdf\endcsname{2}%
\expandafter\def\csname KMP/22/figures/reconstructed/claim_boundary.pdf\endcsname{2}
\expandafter\def\csname KMF/22/figures/reconstructed/crt_packets.pdf\endcsname{3}%
\expandafter\def\csname KMP/22/figures/reconstructed/crt_packets.pdf\endcsname{3}
\expandafter\def\csname KMF/22/figures/reconstructed/lift_obstruction.pdf\endcsname{4}%
\expandafter\def\csname KMP/22/figures/reconstructed/lift_obstruction.pdf\endcsname{4}
\expandafter\def\csname KMF/22/figures/reconstructed/local_kernel_weights.pdf\endcsname{5}%
\expandafter\def\csname KMP/22/figures/reconstructed/local_kernel_weights.pdf\endcsname{5}
\expandafter\def\csname KMF/22/figures/reconstructed/mahler_polyphase_kernel.pdf\endcsname{6}%
\expandafter\def\csname KMP/22/figures/reconstructed/mahler_polyphase_kernel.pdf\endcsname{6}
\expandafter\def\csname KMF/22/figures/reconstructed/odd_dyadic_geometry.pdf\endcsname{7}%
\expandafter\def\csname KMP/22/figures/reconstructed/odd_dyadic_geometry.pdf\endcsname{7}
\expandafter\def\csname KMF/22/figures/reconstructed/polyphase_precision_tree.pdf\endcsname{8}%
\expandafter\def\csname KMP/22/figures/reconstructed/polyphase_precision_tree.pdf\endcsname{8}
\expandafter\def\csname KMF/22/figures/reconstructed/recurrence_packets.pdf\endcsname{9}%
\expandafter\def\csname KMP/22/figures/reconstructed/recurrence_packets.pdf\endcsname{9}
\expandafter\def\csname KMF/22/figures/reconstructed/recurrence_root_power.pdf\endcsname{10}%
\expandafter\def\csname KMP/22/figures/reconstructed/recurrence_root_power.pdf\endcsname{10}
\expandafter\def\csname KMF/22/figures/reconstructed/standard_fourier.pdf\endcsname{11}%
\expandafter\def\csname KMP/22/figures/reconstructed/standard_fourier.pdf\endcsname{11}
\expandafter\def\csname KMF/22/figures/reconstructed/standard_matrix.pdf\endcsname{12}%
\expandafter\def\csname KMP/22/figures/reconstructed/standard_matrix.pdf\endcsname{12}
\expandafter\def\csname KMF/22/figures/reconstructed/standard_periods.pdf\endcsname{13}%
\expandafter\def\csname KMP/22/figures/reconstructed/standard_periods.pdf\endcsname{13}
\expandafter\def\csname KMF/22/figures/reconstructed/subgroup_average.pdf\endcsname{14}%
\expandafter\def\csname KMP/22/figures/reconstructed/subgroup_average.pdf\endcsname{14}
\expandafter\def\csname KMF/22/figures/worked/newton_cutoff.pdf\endcsname{15}%
\expandafter\def\csname KMP/22/figures/worked/newton_cutoff.pdf\endcsname{15}
\expandafter\def\csname KMF/22/figures/worked/normalization_loss.pdf\endcsname{16}%
\expandafter\def\csname KMP/22/figures/worked/normalization_loss.pdf\endcsname{16}
\expandafter\def\csname KMF/22/figures/worked/odd_prime_sign.pdf\endcsname{17}%
\expandafter\def\csname KMP/22/figures/worked/odd_prime_sign.pdf\endcsname{17}
\expandafter\def\csname KMF/22/figures/worked/reciprocal_rows.pdf\endcsname{18}%
\expandafter\def\csname KMP/22/figures/worked/reciprocal_rows.pdf\endcsname{18}
\expandafter\def\csname KMF/22/figures/worked/shared_obstruction.pdf\endcsname{19}%
\expandafter\def\csname KMP/22/figures/worked/shared_obstruction.pdf\endcsname{19}
\expandafter\def\csname KMF/22/figures/worked/singular_block.pdf\endcsname{20}%
\expandafter\def\csname KMP/22/figures/worked/singular_block.pdf\endcsname{20}
\expandafter\def\csname KMF/22/figures/worked/smooth_tower.pdf\endcsname{21}%
\expandafter\def\csname KMP/22/figures/worked/smooth_tower.pdf\endcsname{21}
\expandafter\def\csname KMF/22/figures/worked/weighted_motion.pdf\endcsname{22}%
\expandafter\def\csname KMP/22/figures/worked/weighted_motion.pdf\endcsname{22}
\expandafter\def\csname KMF/22/lift_obstruction.pdf\endcsname{4}%
\expandafter\def\csname KMP/22/lift_obstruction.pdf\endcsname{4}
\expandafter\def\csname KMF/22/local_kernel_weights.pdf\endcsname{5}%
\expandafter\def\csname KMP/22/local_kernel_weights.pdf\endcsname{5}
\expandafter\def\csname KMF/22/mahler_polyphase_kernel.pdf\endcsname{6}%
\expandafter\def\csname KMP/22/mahler_polyphase_kernel.pdf\endcsname{6}
\expandafter\def\csname KMF/22/newton_cutoff.pdf\endcsname{15}%
\expandafter\def\csname KMP/22/newton_cutoff.pdf\endcsname{15}
\expandafter\def\csname KMF/22/normalization_loss.pdf\endcsname{16}%
\expandafter\def\csname KMP/22/normalization_loss.pdf\endcsname{16}
\expandafter\def\csname KMF/22/odd_dyadic_geometry.pdf\endcsname{7}%
\expandafter\def\csname KMP/22/odd_dyadic_geometry.pdf\endcsname{7}
\expandafter\def\csname KMF/22/odd_prime_sign.pdf\endcsname{17}%
\expandafter\def\csname KMP/22/odd_prime_sign.pdf\endcsname{17}
\expandafter\def\csname KMF/22/polyphase_precision_tree.pdf\endcsname{8}%
\expandafter\def\csname KMP/22/polyphase_precision_tree.pdf\endcsname{8}
\expandafter\def\csname KMF/22/reciprocal_rows.pdf\endcsname{18}%
\expandafter\def\csname KMP/22/reciprocal_rows.pdf\endcsname{18}
\expandafter\def\csname KMF/22/recurrence_packets.pdf\endcsname{9}%
\expandafter\def\csname KMP/22/recurrence_packets.pdf\endcsname{9}
\expandafter\def\csname KMF/22/recurrence_root_power.pdf\endcsname{10}%
\expandafter\def\csname KMP/22/recurrence_root_power.pdf\endcsname{10}
\expandafter\def\csname KMF/22/shared_obstruction.pdf\endcsname{19}%
\expandafter\def\csname KMP/22/shared_obstruction.pdf\endcsname{19}
\expandafter\def\csname KMF/22/singular_block.pdf\endcsname{20}%
\expandafter\def\csname KMP/22/singular_block.pdf\endcsname{20}
\expandafter\def\csname KMF/22/smooth_tower.pdf\endcsname{21}%
\expandafter\def\csname KMP/22/smooth_tower.pdf\endcsname{21}
\expandafter\def\csname KMF/22/standard_fourier.pdf\endcsname{11}%
\expandafter\def\csname KMP/22/standard_fourier.pdf\endcsname{11}
\expandafter\def\csname KMF/22/standard_matrix.pdf\endcsname{12}%
\expandafter\def\csname KMP/22/standard_matrix.pdf\endcsname{12}
\expandafter\def\csname KMF/22/standard_periods.pdf\endcsname{13}%
\expandafter\def\csname KMP/22/standard_periods.pdf\endcsname{13}
\expandafter\def\csname KMF/22/subgroup_average.pdf\endcsname{14}%
\expandafter\def\csname KMP/22/subgroup_average.pdf\endcsname{14}
\expandafter\def\csname KMF/22/weighted_motion.pdf\endcsname{22}%
\expandafter\def\csname KMP/22/weighted_motion.pdf\endcsname{22}
\let\KMOriginalGraphics\includegraphics
\DeclareDocumentCommand{\KMchaptergraphic}{O{}m}{%
  \ifcsname KMF/22/#2\endcsname
    \typeout{KMF:22:\csname KMF/22/#2\endcsname}%
    \csname KMpacked/fig22-\csname KMF/22/#2\endcsname\endcsname{#1}%
  \else
    \PackageError{Volume}{Unknown graphic #2 in work 22}{Check the figure map.}%
  \fi
}

\KMflexfloats

\makeatletter
\def\KMlocalheading#1#2{%
  \let\KMstoredformat\@seccntformat
  \def\@seccntformat##1{}%
  \let\KMstoredwrite\@tocwrite
  \def\@tocwrite{\let\@secnumber\@empty\KMstoredwrite}%
  #1{#2}%
  \let\@secnumber\@empty
  \let\@tocwrite\KMstoredwrite
  \let\@seccntformat\KMstoredformat}
\makeatother

\hypersetup{pageanchor=true}
\setcounter{part}{\csname KMbackstate22part\endcsname}
\setcounter{chapter}{\csname KMbackstate22chapter\endcsname}
\setcounter{section}{\csname KMbackstate22section\endcsname}
\setcounter{subsection}{\csname KMbackstate22subsection\endcsname}
\setcounter{subsubsection}{\csname KMbackstate22subsubsection\endcsname}
\setcounter{equation}{\csname KMbackstate22equation\endcsname}
\setcounter{figure}{\csname KMbackstate22figure\endcsname}
\setcounter{table}{\csname KMbackstate22table\endcsname}
\setcounter{footnote}{\csname KMbackstate22footnote\endcsname}
\setcounter{tocdepth}{\csname KMbackstate22tocdepth\endcsname}
\setcounter{secnumdepth}{\csname KMbackstate22secnumdepth\endcsname}
\setcounter{theorem}{\csname KMbackstate22theorem\endcsname}
\KMstartapp{\pdfbookmark[1]{Appendices to Chapter 22}{kmappgroup22}We distinguish the unresolved simplicity question from the continuation results and work through the arithmetic constructions and examples.}
\appendix\KMletterheads
\begingroup\def\KMnumber{A22}
\KMindex{Appendix contents}{k}
\endgroup
%
\section{Exact classical Euler tails and the remaining simplicity problem}\label{app:22:A}
\label{w22:app:root:scope}

This appendix records the related classical Euler tail program at its
stationary-separation checkpoint of 5 October 2026. Its purpose is to state
the strongest proved reduction and its exact remaining obligation. The
universal simplicity problem below is a separate question from
Nishibuchi's Conjecture~3.9, which we prove in this chapter. It is also separate from the presentation and gluing questions
called Native~13.2 and Native~13.3 in the original Paper~IX.

The tail results have mathematical proofs, supplemented in the indicated
families by complete coefficient certificates and proved bounds for every
omitted coefficient. Finite samples test the implementation. Uniform estimates require
proofs that cover the omitted terms.

\subsection{The ordinary Euler packet identity}
\label{w22:app:root:identity}

To distinguish ordinary signed Euler numbers from the generalized numbers
of the main text, write
\[
 \operatorname{sech}t=\sum_{n\ge0}\mathcal E_n\frac{t^n}{n!},
 \qquad \frac{t}{e^t-1}=\sum_{n\ge0}B_n\frac{t^n}{n!},
 \qquad B_1=-\frac12.
\]
Throughout this appendix, $v_2(2)=1$ and $v_2(0)=\infty$.
Let $s_2(n)$ be the number of ones in the binary expansion of the
nonnegative integer $n$. Define
\[
 A(N)=\frac{3^{2N+2}-1}{4(2N+1)(2N+2)},\qquad
 \left(\frac z{\sinh z}\right)^2=\sum_{m\ge0}\beta_m z^{2m},
 \qquad \kappa_m=2^{2m}(2m)!\beta_m.
\]
The initial values are $\beta_0=\kappa_0=1$. For $m\ge1$, differentiation
of $z\coth z$ gives
\begin{equation}
 \beta_m=-\frac{2^{2m}(2m-1)B_{2m}}{(2m)!},\qquad
 \kappa_m=-2^{4m}(2m-1)B_{2m}.
 \label{w22:eq:root:beta}
\end{equation}
The classical dyadic Bernoulli denominator law
$v_2(B_{2m})=-1$ and Legendre's formula yield
\begin{equation}
 v_2(\beta_m)=s_2(m)-1,\qquad
 v_2(\kappa_m)=4m-1.\label{w22:eq:root:weights}
\end{equation}
The source identity
\[
 \sum_{N\ge0}A(N)\frac{t^{2N}}{(2N)!}
 =\frac{\sinh(2t)\sinh t}{2t^2}
\]
implies, after multiplication by $4t^2/\sinh^2(2t)$,
\begin{equation}
 \mathcal E_{2N}=\sum_{m=0}^N
    \kappa_m\binom{2N}{2m}A(N-m).
 \label{w22:eq:root:packet}
\end{equation}
For a retained depth $M\ge0$, put
\[
 \mathcal T_M(N)=\mathcal E_{2N}
   -\sum_{m=0}^{\min(M,N)}\kappa_m\binom{2N}{2m}A(N-m).
\]
An empty tail, $N\le M$, is exactly zero.

\begin{proposition}[Sharp uniform classical truncation bound]
For every $M,N\ge0$,
\[
 v_2\bigl(\mathcal T_M(N)\bigr)\ge4M+3.
\]
For each fixed $M$, equality holds at $N=M+1$.
\end{proposition}
\begin{proof}
The source $A(n)$ is a dyadic unit for every nonnegative integer $n$.
Each nonempty summand has $m\ge M+1$, so
\eqref{w22:eq:root:weights} and integrality of the binomial coefficient give
the asserted bound. At $N=M+1$, only the first omitted summand remains;
its binomial coefficient and $A(0)$ both equal one.
\end{proof}

Thus later row-dependent cancellation can improve a particular tail,
but cannot increase the uniform exponent required to hold at every row.

\subsection{A finite carry minimum and an exact all-row factorization}
\label{w22:app:root:factorization}

Let $\mathbb Z_2\langle x\rangle$ denote the restricted power series:
their integral coefficients tend to zero dyadically. Extend $A$ by
\[
 \mathscr A(x)=\frac{9^{x+1}-1}{8(x+1)(2x+1)},
 \qquad \mathscr A(-1)=-\frac{\log9}{8}.
\]
The apparent singularity at $x=-1$ is removable. Since
$v_2(\log9)=3$, its convergent expansion is
\begin{equation}
 \mathscr A(x)=\frac{\log9/8}{1+2x}
   \sum_{h\ge0}\frac{(\log9)^h}{(h+1)!}(x+1)^h.
 \label{w22:eq:root:source}
\end{equation}
It follows coefficientwise that
$\mathscr A\in\mathbb Z_2\langle x\rangle^\times$,
$\mathscr A\equiv1\pmod2$, and $\mathscr A(N)=A(N)$.

Set $r=M+1\ge1$ and define
\[
 P_q(x)=\prod_{i=0}^{q-1}(x-i)(2x-(2i+1)),\qquad P_0=1,
\]
\[
 H_r(x)=\sum_{q\ge0}8^q\frac{\beta_{r+q}}{\beta_r}
                    P_q(x)\mathscr A(x-q).
\]
The coefficient valuations tend to infinity. At any nonnegative integer
$x$, terms with $q>x$ vanish. Cancelling the factorials in
\eqref{w22:eq:root:packet} therefore gives the exact identity
\begin{equation}
 \mathcal T_{r-1}(N)=\kappa_r\binom{2N}{2r}H_r(N-r)
 \qquad(N\ge r).\label{w22:eq:root:factor}
\end{equation}
This is a finite rational identity at every original Euler row.

The scalar packet weights have exact valuations
\[
 \lambda_r(q)=3q+s_2(r+q)-s_2(r).
\]
Put
\[
 \mu_r=\min_{q\ge0}\lambda_r(q),\qquad
 J_r=\{q:\lambda_r(q)=\mu_r\},\qquad G_r=2^{-\mu_r}H_r.
\]
Since $\lambda_r(0)=0$ and
$\lambda_r(q)\ge3q+1-s_2(r)$, every minimizing address satisfies
\begin{equation}
 0\le q\le\left\lfloor\frac{s_2(r)-1}{3}\right\rfloor.
 \label{w22:eq:root:cutoff}
\end{equation}
In particular, $\mu_r\le0$, and the minimum is found by a finite carry
calculation. Reduction of the whole series gives
\begin{equation}
 \overline G_r(X)=\sum_{q\in J_r}X^{\underline q}
       \quad\text{in }\mathbb F_2[X].
 \label{w22:eq:root:reduction}
\end{equation}
Its highest degree is $\max J_r$, with leading coefficient one.
Thus the normalization is the actual Gauss normalization.

\begin{theorem}[Exact classical tail valuation]\label{w22:thm:root:finitepreparation}
For every $r\ge1$ and $N\ge r$,
\begin{equation}
 v_2\bigl(\mathcal T_{r-1}(N)\bigr)
 =4r-1+v_2\binom Nr+\mu_r+v_2G_r(N-r).
 \label{w22:eq:root:exactvaluation}
\end{equation}
There are unique factors
\[
 G_r(X)=W_r(X)U_r(X),
\]
where $W_r\in\mathbb Z_2[X]$ is monic of degree $d_r=\max J_r$ and
$U_r\in\mathbb Z_2\langle X\rangle^\times$ satisfies $U_r\equiv1\pmod2$.
Consequently $v_2G_r(x)=v_2W_r(x)$ for every $x\in\mathbb Z_2$, and
\[
 \deg W_r\le\left\lfloor\frac{s_2(r)-1}{3}\right\rfloor.
\]
\end{theorem}
\begin{proof}
Equation~\eqref{w22:eq:root:factor}, the exact weight in
\eqref{w22:eq:root:weights}, and the digit-sum identity
$v_2\binom{2N}{2r}=v_2\binom Nr$ prove
\eqref{w22:eq:root:exactvaluation}. The binomial coefficients themselves
need not be equal.

For preparation, start from the monic polynomial
$g=\overline G_r$ and its zero-one lift $W_1$, with $U_1=1$.
Suppose $G_r-W_kU_k$ is coefficientwise divisible by $2^k$.
Its divided reduction is a finite polynomial because $G_r$ is restricted.
Divide it by $g$ in $\mathbb F_2[X]$:
\[
 \overline{(G_r-W_kU_k)/2^k}=gq+s,\qquad\deg s<d_r.
\]
With zero-one coefficient lifts, set
$W_{k+1}=W_k+2^ks$ and $U_{k+1}=U_k+2^kq$.
The error is now divisible by $2^{k+1}$, the polynomial remains monic of
degree $d_r$, and the unit reduces to one. The sequences converge in the
Gauss norm. Uniqueness of quotient and remainder at successive binary
digits proves uniqueness of the factors. For $d_r=0$, take $W_r=1$.
The degree bound follows from \eqref{w22:eq:root:cutoff}.
\end{proof}

This theorem reduces every depth to a finite polynomial without discarding
the infinite analytic tail. It does not explicitly classify every
$W_r$, decide every repeated root from a fixed precision, or prove that
all its dyadic roots are simple.

\subsection{Regular walls: exact root emergence}
\label{w22:app:root:regular}

For a wall label $j\ge1$ and $0\le q<j$, define
\[
 e_j(q)=3q+s_2(j-1)-s_2(j-q-1),\qquad
 E_j=\min_{q<j}e_j(q),
\]
\[
 \Theta(j)=3j+1+s_2(j-1),\qquad L_j=\Theta(j)-E_j.
\]
Here $E_j$ is a carry minimum, not an Euler number. A wall label is
\emph{regular} when $e_j(q)>0$ for $1\le q<j$.
For $r=2^L-j$ with $L>L_j$, put $\delta=L-L_j$.
The carry identities give
\[
 \mu_r=E_j-\delta,\qquad J_r=\{j\},\qquad
 G_r(x)=P_j(x)U(x-j)+2^\delta V(x),
\]
where $U\equiv1\pmod2$. For a regular label, also
$E_j=0$ and $V\equiv1\pmod2$.

For $0\le i<j$, let
\[
 d_i=v_2(i!)+v_2((j-1-i)!),\qquad
 k_i=1+\left\lfloor\log_2\max(i,j-1-i)\right\rfloor,
\]
\[
 B_i=i+2^{k_i}\mathbb Z_2,\qquad t_i=d_i+k_i.
\]
At $j=1$ use $d_0=k_0=t_0=0$. The balls $B_i$ partition
$\mathbb Z_2$. Indeed a residue represented twice among $0,\ldots,j-1$
splits into its two children; every other represented residue remains
one ball. On each such ball,
\[
 P_j(i+2^{k_i}y)=2^{t_i}yQ_i(y),\qquad
 Q_i\in\mathbb Z_2\langle y\rangle^\times,
 \qquad Q_i\equiv1\pmod2.
\]

\begin{theorem}[Regular-wall root law]
For every regular label $j$ and every integer $\delta\ge1$,
\[
 v_2G_r(x)=
 \begin{cases}
  \delta,&x\in B_i,\ \delta<t_i,\\
  d_i+v_2(x-\alpha_i),&x\in B_i,\ \delta\ge t_i.
 \end{cases}
\]
In the second case there is exactly one root $\alpha_i$ in $B_i$,
it is simple, and $v_2(\alpha_i-i)=\delta-d_i$.
Thus the number of dyadic roots is exactly
\[
 \#\{i:0\le i<j,\ t_i\le\delta\}.
\]
\label{w22:thm:root:regular}
\end{theorem}
\begin{proof}
If $\delta<t_i$, the unit perturbation has smaller valuation than
the skeleton term throughout $B_i$, so the valuation is exactly
$\delta$. Otherwise, after the ball substitution and division by
$2^{t_i}$, the coefficientwise reduction is $y+c$ for a constant
$c\in\mathbb F_2$. A restricted integral series with this reduction
is a dyadic isometry: division of its difference by $y-z$ gives an
odd linear coefficient plus even higher contributions. Binary lifting
therefore gives its unique root and exact distance law. Evaluating at
$x=i$ gives the stated displacement, since
$G_r(i)=2^\delta V(i)$ has exact valuation $\delta$.
The partition proves exhaustion of the roots.
\end{proof}

The largest emergence threshold is
\[
 \max_i t_i=v_2((j-1)!)+\lceil\log_2 j\rceil.
\]
For $j=2^a$, all thresholds equal $j-1$. There are no roots before
that distance and exactly $j$ simple roots at and after it, within the
positive-distance range. The equality and pre-wall cases are also
resolved: regular labels $j\ge2$ have no roots there; $j=1$ has one
simple odd root at equality.

For example, $j=5$ has $(t_0,\ldots,t_4)=(6,3,4,3,6)$.
The exact root counts at distances $1,2,3,4,5,\ge6$ are
$0,0,2,3,3,5$. The older sufficient stages $3,5,7$ are not the
sharp emergence stages, which are $3,4,6$.
The first irregular label, $j=17$, has $V\equiv1+X\pmod2$;
the regular-wall theorem does not apply. Complete coefficient
certificates close distances $1$ through $19$, and the general separation
theorem gives all seventeen simple roots for $\delta\ge20$.
Those two kinds of evidence together resolve that family.

\subsection{What the later simplicity reductions prove}
\label{w22:app:root:families}

For a general depth $r$, call $j_r=\max J_r$ its \emph{true terminal}.
This definition depends on the actual carry minimum; rewriting the same
integer as another wall expression does not change $j_r$.
The universal simplicity target is
\begin{equation}
 \text{for every integer }r\ge1\text{ and }x\in\mathbb Z_2,
 \qquad G_r(x)=0\ \Longrightarrow\ G_r'(x)\ne0.
 \label{w22:eq:root:simplicitytarget}
\end{equation}
The following are completed restricted results of the later continuations.
Their family statements include a proof that the indicated label is the
true terminal throughout the displayed ranges.

\begin{center}
\begin{tabular}{lll}
\toprule
Depth $r$ & Odd multiplier range & Outer scales\\
\midrule
$B2^L-129$ & $0<B<2^{89}$ & $L\ge392$\\
$B2^L-161$ & $0<B<2^{932}$ & $L\ge487$\\
\bottomrule
\end{tabular}
\end{center}
All dyadic roots are simple in both infinite integer families.
For arbitrary larger admissible multipliers, a multiple root with true
terminal $129$ can occur only at $L=515$ and in two necessary multiplier
classes modulo $2^{90}$. With true terminal $161$, it can occur only at
$L=640$ and in one necessary multiplier class modulo $2^{935}$.
These classes are necessary conditions. The records do not assert
existence of a singular ordinary Euler index in them.

For terminal $161$, the neighboring phases are resolved uniformly:
$L=639$ has exactly one simple root and $L=641$ exactly three simple
roots, for every positive odd multiplier with that true terminal.
The middle phase is reduced, before the deeper certificate is applied,
to
\[
 B\equiv17659\pmod{2^{18}},\qquad
 x\equiv10202\pmod{2^{15}}.
\]
The $935$-bit multiplier condition composes this whole-phase reduction
with an inherited $917$-bit local parameter certificate. It is neither
a new $935$-bit reconstruction nor an all-precision interpolation of
the undepleted Euler family.

The structural argument also extends beyond lower address one.
For a certified true-terminal wall, let $a$ be its last lower minimizing
address, $k=j_r-a$ the regular complement, and $t=v_2(k)$.
Under the regular lower-address hypotheses of the source theorem,
all roots above emerged complement balls are simple. Every root is
simple at every wall distance in the band
\[
 \Theta(a)\le t<\Theta(a)+v_2(a!).
\]
Equality walls are simple even outside that band. This includes
certified terminal-$258$ walls with $a=2$, $k=256$, and $L\ge777$.
For $a=3$, $k=4096$, only $L=16385$ remains a possible critical scale.
Outside the band, the theorem gives necessary local valuation conditions;
it does not exclude the remaining unit cancellation. Irregular lower
addresses need their own prefix analysis.

\subsection{The actual stationary discriminant}
\label{w22:app:root:stationary}

The current focused obstruction is the admitted ordinary-index family
\begin{equation}
 r=(17659+2^{18}T)2^{640}-161,
 \qquad T\in\mathbb Z_{\ge0},\qquad j_r=161.
 \label{w22:eq:root:focusedfamily}
\end{equation}
On its surviving chart define the \emph{actual}, undepleted function
\[
 K_r(Z)=2^{-178}G_r(10202+2^{15}Z).
\]
The complete coefficient theorem gives
\begin{equation}
 K_r(Z)=a_r+2b_rZ+u_rZ^2+256Z^3R_r(Z),
 \quad a_r,b_r\in\mathbb Z_2,\quad
 u_r\in\mathbb Z_2^\times,\quad
 R_r\in\mathbb Z_2\langle Z\rangle.
 \label{w22:eq:root:quadraticclass}
\end{equation}
Its half derivative is a dyadic isometry. It therefore has a unique
critical point $c_r\in\mathbb Z_2$. Set
$\Phi_r^{\mathrm{act}}=K_r(c_r)$.
The earlier independent-undepletion notation for this same scalar is
$\Phi_r(2^{2r-25})$.
Excluding a multiple root on the surviving chart is exactly the assertion
$\Phi_r^{\mathrm{act}}\ne0$.

\begin{proposition}[Exact quadratic compression]
There is a unique preparation
\[
 K_r(Z)=\mathcal U_r(Z)\mathcal W_r(Z),\qquad
 \mathcal W_r(Z)=Z^2+2\beta_rZ+\alpha_r,\qquad
 \mathcal U_r\equiv u_r\pmod{256}.
\]
With $\delta_r=\beta_r^2-\alpha_r$ and
$\tau_r=\mathcal U_r'(c_r)/\mathcal U_r(c_r)$,
\begin{equation}
 \delta_r=-\frac{\Phi_r^{\mathrm{act}}}{\mathcal U_r(c_r)}
  \left(1-\frac{\tau_r^2\Phi_r^{\mathrm{act}}}{4\mathcal U_r(c_r)}\right),
 \qquad v_2(\delta_r)=v_2(\Phi_r^{\mathrm{act}}).
 \label{w22:eq:root:discriminant}
\end{equation}
The equality includes the zero case.
\end{proposition}
\begin{proof}
The same successive monic polynomial division used in
Theorem~\ref{w22:thm:root:finitepreparation}, started at precision eight,
preserves the quadratic and unit reductions of
\eqref{w22:eq:root:quadraticclass}. Write
$W=Z^2+2\beta_rZ+\alpha_r$ and $w=W(c_r)$.
Stationarity gives $W'(c_r)=-\tau_rw$, while
$w=\Phi_r^{\mathrm{act}}/\mathcal U_r(c_r)$.
The quadratic identity
$\beta_r^2-\alpha_r=W'(c_r)^2/4-W(c_r)$ proves the formula.
Since $\tau_r\in256\mathbb Z_2$, its bracket is a unit.
\end{proof}

This compression retains the unit-cofactor derivative. It does not
assert that $c_r$, $\alpha_r$, or $\beta_r$ is rational or algebraic
over $\mathbb Q$. The remaining arithmetic obligation is therefore
\begin{equation}
 \delta_r\ne0\quad\text{for every admitted ordinary index in
 \eqref{w22:eq:root:focusedfamily}.}
 \label{w22:eq:root:remaining}
\end{equation}
Even this assertion would still leave the terminal-$129$ and higher-address
obligations in the universal target \eqref{w22:eq:root:simplicitytarget}.

\subsection{Approximation reaches every depth; separation remains open}
\label{w22:app:root:approximation}

We retain the exact Bernoulli undepletion factor
\[
 e_{r,q}=\frac{1-2^{2r-1}}{1-2^{2r-1}4^q},\qquad q\ge0.
\]
It is a dyadic unit, including $e_{r,0}=1$. Multiplication by this
factor preserves the all-$q$ error of the shifted Jacobi moment model.
Consequently the actual model critical values satisfy, for every $m\ge25$,
\begin{equation}
 v_2\bigl(\Phi_{r,m}^{\mathrm{act}}-\Phi_r^{\mathrm{act}}\bigr)
 \ge L_m=8m-4s_2(m)-178,
 \qquad L_m\longrightarrow\infty.
 \label{w22:eq:root:actualapprox}
\end{equation}
The estimate includes every packet and controls motion of the critical
point. There is no ceiling at the undepletion exponent $2r-25$.
For each fixed admitted $r$ it implies the exact equivalence
\begin{equation}
 \Phi_r^{\mathrm{act}}\ne0
 \quad\Longleftrightarrow\quad
 \text{there exists }m\ge25\text{ such that }
 v_2(\Phi_{r,m}^{\mathrm{act}})<L_m.
 \label{w22:eq:root:stricttest}
\end{equation}
Indeed a passing strict test has the same valuation as the limit; conversely
any finite limit valuation is eventually smaller than $L_m$.
The existence of a passing depth for every ordinary index is unproved.
Nonzero models at every depth are compatible with an exactly zero limit.

The degree-two preparation also reduces the old representative-height
cost to a linear cost, about $2P$ bits at precision $P$. This remains
larger than the $P$ bits needed for a strict nonzero residue certificate.
The fixed rational control $(Z-1/3)^2$ has zero critical value while
its least-residue integer discriminant representatives are nonzero at
every even $P\ge6$. Thus a nonzero integer representative alone cannot
prove a nonzero dyadic discriminant.

One sufficient new arithmetic input would be an odd-denominator
projective quadratic
\[
 A Z^2+2BZ+C\equiv A\mathcal W_r(Z)\pmod{2^P},\qquad A\text{ odd},
 \qquad 0<|B^2-AC|<2^P,
\]
at a proved precision for every admitted ordinary $r$.
Then $(B^2-AC)/A^2\equiv\delta_r\pmod{2^P}$ cannot vanish
modulo $2^P$. No depth-independent theorem supplying this inequality
has been established. The tested recurrence and exterior-contact
identities retain balancing terms and do not force a contradiction.
Finite exponential models approximate the actual target at every depth,
but their order grows with precision, their clearing polynomial has
zeros on the actual chart, and their proved construction-specific height
cost does not give the required discriminant bound.

\subsection{Status and source map}
\label{w22:app:root:evidence}

We have proved Nishibuchi's Conjecture~3.9 in its stated range and established the sharp uniform exponent $4M+3$ for ordinary Euler tails. The latter result has an earlier formal proof. We also give the exact factorization and finite polynomial at every depth, together with the stated regular-wall and integer simplicity results. The quadratic compression and unbounded stationary approximation are proved here.

Nonvanishing of the stationary discriminant for every admissible index and simplicity of every $G_r$ remain open. The questions of presentation invariance and global or completed gluing in Native~13.2 and~13.3 are separate.

The tail factorization, regular-wall proofs, finite preparation, and
coefficient cutoffs are recorded in the preserved
\nolinkurl{sources/euler_v4.md} of the regular-address checkpoint.
The two integer families and multiplier conditions are proved in its
\nolinkurl{next/terminal129/PROOF.md} and
\nolinkurl{next/critical_phases/PROOF.md};
\nolinkurl{local_parameter/RECENTER_PROOF.md} supplies the inherited
local precision certificate. The higher-address extension is in
\nolinkurl{next/higher_address/regular_address_transversality.md}.
The stationary checkpoint records the exact discriminant identity in
\nolinkurl{stationary_separation/ordinary/QUADRATIC_COMPRESSION_AND_HEIGHT.md}
and actual convergence in
\nolinkurl{stationary_separation/root/ACTUAL_LIMIT_AND_SEPARATION.md}.
Its synthesis and proof reviews retain the failed
implications and the precise remaining arithmetic input.

The source archive's \nolinkurl{evidence/root_scope_inventory.md} gives
the full checkpoint paths and content hashes used for this appendix.
The 2026-10-05 complete-work archive preserves the original layouts and
historical releases. Its stored hashes and verification receipts are
evidence of integrity and recorded execution; they are not substitutes
for a proof of the open assertions above.
%

\clearpage
\section{Detailed continuation derivations}\label{app:22:B}\label{w22:app:continuation}
We retain the original hypotheses in the detailed arguments below. References to earlier work reflect the date of each note. The main text states the current conclusions.

%
\hypertarget{w22:cont1:paper-ix-finite-polynomial-lifting-and-shared-corrections}{%
\subsection{Paper IX: finite polynomial lifting and shared
corrections}\label{w22:cont1:paper-ix-finite-polynomial-lifting-and-shared-corrections}}

\textbf{Author: Komorebi P. --- 8 September 2026.}

We derive the nonlinear Taylor expansion. The statements concern a fixed finite list of integer polynomials. They hold for every positive integer
modulus, including composite moduli and modulus one. No
Jacobian-surjectivity assumption is needed.

\hypertarget{w22:cont1:statement-and-notation}{%
\subsubsection{Statement and notation}\label{w22:cont1:statement-and-notation}}

Let \[
F=(F_1,\ldots,F_e)\in\mathbb Z[X_1,\ldots,X_d]^e,
\quad q\ge1,\quad L\ge1,
\quad x\in\mathbb Z^d,
\quad F(x)\equiv0\pmod{q^L}.
\] Write \(R_q=\mathbb Z/q\mathbb Z\), let \(\rho_q\) denote
coordinatewise reduction, and put \[
r_x=F(x)/q^L\in\mathbb Z^e,
\qquad A_x=DF(x):\mathbb Z^d\longrightarrow\mathbb Z^e,
\qquad J_x=\rho_q\circ A_x.
\] Here \(A_x\) is computed from the actual formal partial derivatives
of the input polynomials. The map \(J_x\) has domain
\(\mathbb Z^d\) and codomain \(R_q^e\), viewed as integer modules. It
factors through reduction to \(R_q^d\); the cokernel below is presented
directly using its integer-domain image.

Define the finite obstruction module and its distinguished class by \[
\mathcal O_x=R_q^e/\operatorname{im}J_x,
\qquad o_x=[\rho_q(r_x)]\in\mathcal O_x.
\] The criterion is \[
\boxed{
 o_x=0
 \iff
 \exists y\in\mathbb Z^d:\quad
 y\equiv x\pmod{q^L},\qquad F(y)\equiv0\pmod{q^{L+1}}.
}
\] The residual exists by the lower congruence and is unique because
\(q>0\). The quotient is finite since its ambient module \(R_q^e\) is
finite. The theorem permits zero variables or zero equations as well.

\hypertarget{w22:cont1:the-checked-taylor-bridge}{%
\subsubsection{The polynomial Taylor
bridge}\label{w22:cont1:the-checked-taylor-bridge}}

For every \(P\in\mathbb Z[X_1,\ldots,X_d]\), integer \(a\), and
\(x,t\in\mathbb Z^d\), we obtain \[
\boxed{
 a^2\mid P(x+at)-P(x)-a\sum_{i=1}^{d}(\partial_iP)(x)t_i.
}
\] The proof uses polynomial induction: constants, addition, and
multiplication by a variable. The product rule for the actual partial
derivatives controls the multiplication step. It does not assume a
Taylor identity or a liftability condition.

Taking \(a=q^L\), the inequality \(2L\ge L+1\) gives \[
F(x+q^Lt)\equiv q^L(r_x+A_xt)\pmod{q^{L+1}}.
\] Since \(q^L\ne0\) in the integers, cancellation in divisibility
yields \[
F(x+q^Lt)\equiv0\pmod{q^{L+1}}
\iff \rho_q(r_x)+J_xt=0.
\] Every integer representative of the lower residue has the form
\(x+q^Lt\), and this correction equation has a solution exactly when
\(o_x=0\).

The positive-depth hypothesis is necessary for the general nonlinear
theorem. For \(F(X)=X^2-1\), \(q=2\), \(L=0\), \(x=0\), the Jacobian is
zero and the residual class is nonzero, yet \(y=1\) is a solution modulo
two in the same residue modulo one. Affine systems retain the previously
checked \(L\ge0\) theorem.

\hypertarget{w22:cont1:independence-of-the-integer-representative}{%
\subsubsection{Independence of the integer
representative}\label{w22:cont1:independence-of-the-integer-representative}}

Suppose \(x'=x+q^Ls\) represents the same lower residue, with exact
residual \(r_{x'}\). Polynomial evaluation respects coordinatewise
congruences, including when applied to each partial derivative. Hence \[
J_{x'}=J_x,
\qquad
\rho_q(r_{x'})=\rho_q(r_x)+J_xs.
\] The two cokernels therefore have the same ambient module and the same
defining submodule, and \[
[\rho_q(r_{x'})]=[\rho_q(r_x)].
\] We use one explicit common reduced map, avoiding an
implicit comparison between differently indexed quotient types. This
establishes independence of the integer representative within the fixed
polynomial presentation.

Changing the polynomial presentation is a separate question. Appending a
zero equation can change the raw cokernel by adding a copy of \(R_q\),
even though it does not change the solutions.

\hypertarget{w22:cont1:two-polynomial-blocks-and-one-shared-lift}{%
\subsubsection{Two polynomial blocks and one shared
lift}\label{w22:cont1:two-polynomial-blocks-and-one-shared-lift}}

Let \(G\in\mathbb Z[X_1,\ldots,X_d]^f\) be a second fixed system with
the same variables and the same lower root \(x\). Let
\(K_x=\rho_q\circ DG(x)\), and define \[
\mathcal C_x=\mathbb Z^d/(\ker J_x+\ker K_x).
\] This quotient is finite: it is a quotient of the finite image of
\(J_x\), or equivalently of the finite image of \(K_x\).

Suppose \(u,v\in\mathbb Z^d\) are separately valid corrections: \[
F(x+q^Lu)\equiv0\pmod{q^{L+1}},
\qquad
G(x+q^Lv)\equiv0\pmod{q^{L+1}}.
\] Then \[
\boxed{
\begin{gathered}
[u]=[v]\text{ in }\mathcal C_x
\iff
\exists y\equiv x\pmod{q^L}:\\
F(y)\equiv0\pmod{q^{L+1}},\quad G(y)\equiv0\pmod{q^{L+1}}.
\end{gathered}
}
\] The labels are independent of the choices of valid \(u\) and \(v\).
An unconditional version asks for separately valid corrections with
equal labels; it does not assume that each block is liftable.

Taylor transport turns a common correction \(t\) into the simultaneous
equations \(J_xt=J_xu\) and \(K_xt=K_xv\). The preceding
common-quotient theorem gives precisely the displayed equivalence.
Separate solvability alone does not imply joint solvability; the
controls include \(F(X)=X\), \(G(X)=X-2\), starting at \(x=0\) modulo
two and lifting to modulus four.
%
\hypertarget{w22:cont2:paper-ix-correction-torsors-and-exact-polynomial-lift-counts}{%
\subsection{Paper IX: correction torsors and exact polynomial lift
counts}\label{w22:cont2:paper-ix-correction-torsors-and-exact-polynomial-lift-counts}}

\textbf{Author: Komorebi P. --- 8 September 2026.}

We derive the correction-digit torsor and prime-field counts
from the previous checklist. The counts apply to distinct next-level
residue classes satisfying the actual polynomial equations. They do not
count integer representatives, of which there can be infinitely many.

\hypertarget{w22:cont2:the-theorem}{%
\subsubsection{The theorem}\label{w22:cont2:the-theorem}}

Let \(p\) be prime, \(L\ge1\), and \[
F\in\mathbb Z[X_1,\ldots,X_d]^e,
\qquad x\in\mathbb Z^d,
\qquad F(x)\equiv0\pmod{p^L}.
\] Write \[
r_x=F(x)/p^L,\qquad b_x=r_x\bmod p,
\qquad A_x=DF(x)\bmod p:\mathbb F_p^d\longrightarrow\mathbb F_p^e,
\qquad \rho_x=\operatorname{rank}_{\mathbb F_p}A_x.
\] The actual lift set is \[
\mathcal L_{x,L}=
\left\{y\in(\mathbb Z/p^{L+1}\mathbb Z)^d:
 y\equiv x\pmod{p^L},\quad F(y)=0\right\},
\] where polynomial evaluation in the displayed set is modulo
\(p^{L+1}\). Define \[
\mathcal O_x=\mathbb F_p^e/\operatorname{im}A_x,
\qquad o_x=[b_x].
\] We obtain \[
\boxed{
\#\mathcal L_{x,L}=
\begin{cases}
p^{d-\rho_x},&o_x=0,\\
0,&o_x\ne0,
\end{cases}
\qquad
\#\mathcal O_x=p^{e-\rho_x}.
}
\] These formulas permit singular Jacobians and zero variables or zero
equations. Nonsingularity is not assumed. In particular, rank alone
gives the size of a nonempty lift fiber; the residual obstruction
determines whether it is empty.

\hypertarget{w22:cont2:why-these-are-actual-residue-class-counts}{%
\subsubsection{Why these are actual residue-class
counts}\label{w22:cont2:why-these-are-actual-residue-class-counts}}

For every positive integer \(q\), including composite moduli and modulus
one, and every \(L\ge0\), the map \[
\Phi_{x,L}:(\mathbb Z/q\mathbb Z)^d\longrightarrow
\{y\bmod q^{L+1}:y\equiv x\pmod{q^L}\},
\qquad t\longmapsto x+q^L\widetilde t
\] is a bijection. Here \(\widetilde t\) is the canonical integer
representative of the digit vector. The entire residue fiber therefore
has \(q^d\) elements. Injectivity is proved by cancelling \(q^L\) in the
corresponding integer divisibility statement; surjectivity comes from
the lower-residue congruence.

The set of lifts is a subtype of these genuine
\texttt{ZMod\ (q\^{}(L+1))} residue vectors. Its polynomial predicate is
evaluated on canonical integer representatives and tested for
divisibility by \(q^{L+1}\). The polynomial congruence theorem
makes that predicate independent of the integer representative. Thus
using canonical representatives does not discard or duplicate residue
classes.

At positive depth, the preceding actual multivariable Taylor theorem
gives \[
F(x+p^L\widetilde t)\equiv
p^L(r_x+DF(x)\widetilde t)\pmod{p^{L+1}}.
\] The new bridge proves that the evaluated integer Jacobian reduces to
the actual \(\mathbb F_p\)-linear map \(A_x\). Restricting
\(\Phi_{x,L}\) therefore gives an explicit equivalence \[
\boxed{\{t\in\mathbb F_p^d:b_x+A_xt=0\}\simeq\mathcal L_{x,L}.}
\] The proof uses the actual formal partial derivatives of the original
polynomial list.

\hypertarget{w22:cont2:the-torsor}{%
\subsubsection{The torsor}\label{w22:cont2:the-torsor}}

Let \(\mathcal T_x=\{t:b_x+A_xt=0\}\). Its natural kernel action is \[
k\cdot t=k+t,\qquad k\in\ker A_x.
\] For every pair \(u,t\in\mathcal T_x\), exactly one kernel vector
sends \(u\) to \(t\), namely \(t-u\). Thus every nonempty correction
fiber is a torsor for \(\ker A_x\). Choosing one valid digit \(u\) gives
\[
\mathcal T_x\simeq\ker A_x,
\qquad t\longmapsto t-u.
\] We construct an explicit additive torsor structure for the
digit fiber, proves the unique translation property, and supplies a
chosen-point equivalence from the actual residue lift set to the kernel.
A basepoint is required for this equivalence, but the translation action
itself does not depend on choosing one.

The torsor and residue bijection remain valid over every positive
modulus at positive polynomial depth. The displayed powers involving
vector-space rank are restricted to prime moduli.

\hypertarget{w22:cont2:connecting-the-old-obstruction-to-the-new-count}{%
\subsubsection{Connecting the old obstruction to the new
count}\label{w22:cont2:connecting-the-old-obstruction-to-the-new-count}}

The earlier obstruction used the integer-domain map \[
J_x=\rho_p\circ DF(x):\mathbb Z^d\to\mathbb F_p^e.
\] The new count uses \(A_x:\mathbb F_p^d\to\mathbb F_p^e\). Reduction
of integer vectors onto finite vectors is surjective, so the two maps
have the same image after restricting scalars. We construct a
class-preserving integer-linear equivalence \[
\mathbb F_p^e/\operatorname{im}J_x
\simeq
\mathbb F_p^e/\operatorname{im}A_x.
\] Consequently the cardinality theorem counts the original obstruction
group, preserving its distinguished residual class. It is not merely a
formula for a separately introduced comparison object.

Rank-nullity gives \(\dim\ker A_x=d-\rho_x\), and the quotient dimension
is \(e-\rho_x\). Cardinalities of finite vector spaces complete both
formulas.
%
\hypertarget{w22:cont3:paper-ix-compatible-polynomial-towers-and-p-adic-roots}{%
\subsection{Paper IX: compatible polynomial towers and p-adic
roots}\label{w22:cont3:paper-ix-compatible-polynomial-towers-and-p-adic-roots}}

\textbf{Author: Komorebi P. --- 8 September 2026.}

This block completes the nonsingular branch of the passage from one-step
polynomial lifting to an infinite compatible tower and an actual \(p\)-adic
root. Surjectivity is required only of the reduced Jacobian at the
initial root. The proof derives its persistence, constructs the tower,
proves convergence and verifies the original polynomial equations at the
limit.

\hypertarget{w22:cont3:main-theorem}{%
\subsubsection{Main theorem}\label{w22:cont3:main-theorem}}

Let \(p\) be prime, \(L\ge1\), and \[
F\in\mathbb Z[X_1,\ldots,X_d]^e,\qquad x\in\mathbb Z^d,
\qquad F(x)\equiv0\pmod{p^L}.
\] Assume the actual reduced Jacobian \[
A_x=DF(x)\bmod p:\mathbb F_p^d\longrightarrow\mathbb F_p^e
\] is surjective. Then there is a point \[
\boxed{a\in\mathbb Z_p^d,\qquad F(a)=0,\qquad
 a\equiv x\pmod{p^L}.}
\] Here the coefficients of the original integer polynomials are cast
into \(\mathbb Z_p\), and their multivariable evaluation is exactly
zero. This is an existence theorem for a fixed polynomial presentation
with the stated Jacobian hypothesis.

The stronger statement constructs \(z_n\in\mathbb Z^d\),
\(n\ge0\), with \[
\begin{aligned}
z_0&=x,\\
F(z_n)&\equiv0\pmod{p^{L+n}},\\
z_{n+1}&\equiv z_n\pmod{p^{L+n}},\\
DF(z_n)\bmod p&=A_x,\\
z_n&\longrightarrow a\quad\text{in }\mathbb Z_p^d,\\
a-z_n&\in p^{L+n}\mathbb Z_p^d.
\end{aligned}
\] The last inclusion retains every prescribed precision. It is a
divisibility lower bound, not an assertion that the error has exactly
that valuation. An approximation can already equal the limiting root.

\hypertarget{w22:cont3:why-the-single-initial-hypothesis-suffices}{%
\subsubsection{Why the single initial hypothesis
suffices}\label{w22:cont3:why-the-single-initial-hypothesis-suffices}}

The one-step Taylor theorem already supplies the exact correction
equation \[
b_n+A_{z_n}t=0,\qquad
b_n=F(z_n)/p^{L+n}\bmod p.
\] Surjectivity supplies a correcting digit for every residual \(b_n\).
The chosen correction gives an actual new integer point \(z_{n+1}\),
using the proved nonlinear Taylor remainder.

Every coordinate change is divisible by \(p^{L+n}\), hence by \(p\).
Each formal partial derivative is itself an integer polynomial, so its
value is unchanged modulo \(p\). Therefore \[
A_{z_{n+1}}=A_{z_n}=A_x.
\] The proof assumes no separate surjectivity or solvability statement
at later levels. A dependent recursion chooses each next point from the
proved one-step existence theorem. It produces one compatible sequence,
rather than unrelated witnesses at different precisions.

The integer tower construction works more generally for every positive
modulus \(q\), including composite \(q\) and \(q=1\), with a surjective
map over \(\mathbb Z/q\mathbb Z\). The p-adic completion and the
rank-based branching formulas in this block use prime \(p\).

\hypertarget{w22:cont3:convergence-and-exact-polynomial-vanishing}{%
\subsubsection{Convergence and exact polynomial
vanishing}\label{w22:cont3:convergence-and-exact-polynomial-vanishing}}

Compatibility implies, for \(m\ge n\), \[
p^{L+n}\mid z_m-z_n.
\] After casting to \(\mathbb Z_p\), this bounds each coordinate
distance by \(p^{-(L+n)}\), so the sequence is Cauchy. Completeness
supplies its limit. Closed norm bounds show that the limit retains the
congruence at every stage.

The generic convergence theorem is proved independently of the
polynomial application. It also proves \[
p^{L+n}\mid v_n\ \text{for all }n
\quad\Longrightarrow\quad v_n\longrightarrow0\text{ in }\mathbb Z_p.
\] Apply this to each integer sequence \(F_i(z_n)\). Continuity of
multivariable polynomial evaluation also gives \(F_i(z_n)\to F_i(a)\).
Uniqueness of limits then yields \(F_i(a)=0\).

The cast-evaluation identity is explicitly checked, so the continuous
function is the evaluation of the original polynomials. Convergence and
polynomial vanishing are conclusions, not assumptions of the main
existence theorem.

\hypertarget{w22:cont3:exact-number-of-choices-at-each-level}{%
\subsubsection{Exact number of choices at each
level}\label{w22:cont3:exact-number-of-choices-at-each-level}}

Surjectivity implies \[
\operatorname{rank}_{\mathbb F_p}A_x=e,\qquad e\le d.
\] Combining this with the preceding exact residue-lift count gives \[
\boxed{\#\mathcal L_{z_n,L+n}=p^{d-e}\quad\text{for every }n.}
\] These are distinct solutions modulo \(p^{L+n+1}\) lying above the
selected point modulo \(p^{L+n}\). The original finite obstruction group
at each smooth point has cardinality one.

The theorem constructs one path through these finite choices. When
\(d>e\), it does not claim that all paths have the same limit. The
generic uniqueness theorem concerns the limit of a fixed sequence only.

\hypertarget{w22:cont3:boundary-controls}{%
\subsubsection{Boundary controls}\label{w22:cont3:boundary-controls}}

The positive control theorems and rejected invalid proofs cover three
distinctions.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{An initial lift does not guarantee an infinite tower without
  the Jacobian condition.} \(X^2-5\) has the odd lower root modulo two
  and a lift modulo four, but no root modulo eight. Thus no
  integer tower can continue through all precisions in this example.
\item
  \textbf{Surjective rectangular Jacobians do not give uniqueness of all
  roots.} The system \(F(X,Y)=X\) has a surjective Jacobian and distinct
  dyadic roots \((0,0)\) and \((0,2)\), both in the same residue modulo
  two.
\item
  \textbf{The retained initial precision cannot be increased without
  justification.} For \(F(X)=X-2\), zero is a lower root modulo two with
  surjective derivative, but its exact root two does not retain zero
  modulo four.
\end{enumerate}

For several polynomial blocks, the hypothesis applies to their combined
system. Surjectivity of each block separately does not imply
surjectivity of the combined Jacobian or shared liftability. The
preceding shared-correction obstruction remains relevant in that
situation.
%
\hypertarget{w22:cont4:polynomial-roots-under-coefficient-perturbation}{%
\subsection{Polynomial roots under coefficient
perturbation}\label{w22:cont4:polynomial-roots-under-coefficient-perturbation}}

Komorebi P. --- 8 September 2026

We prove square root uniqueness and nearby-root stability
for finite systems of integer polynomials. The polynomials and their
partial derivatives are evaluated directly. No root-uniqueness or
perturbation-stability premise is assumed.

\hypertarget{w22:cont4:notation}{%
\subsubsection{Notation}\label{w22:cont4:notation}}

Let \(p\) be prime, \(L\ge1\), and \[
F,H\in\mathbb Z[X_1,\ldots,X_d]^e,
\qquad x\in\mathbb Z^d.
\] Write \[
A_x=DF(x)\bmod p:\mathbb F_p^d\longrightarrow\mathbb F_p^e,
\qquad B_L(x)=x+p^L\mathbb Z_p^d.
\] For an integer \(c\), the perturbed system is the actual polynomial
list \[
G=F+cH.
\] There is no restriction on the sign of \(c\), and \(c=0\) is allowed.
Divisibility conclusions give lower bounds on precision and allow zero
differences.

\hypertarget{w22:cont4:unique-roots-for-square-systems}{%
\KMlocalheading{\subsubsection}{1. Unique roots for square
systems}\label{w22:cont4:unique-roots-for-square-systems}}

If \(d=e\), \(A_x\) is surjective, and \(F(x)\equiv0\pmod{p^L}\), then
\[
\boxed{\exists!\,a\in B_L(x):F(a)=0.}
\] The stronger comparison lemma proves that any two exact roots of
\(F\) in \(B_L(x)\) coincide, without needing a separate lower-root
hypothesis.

\textbf{Proof implemented.} Map every arbitrary \(p\)-adic root into the
actual residue rings \(\mathbb Z/p^n\mathbb Z\), and choose its
canonical integer representative. Evaluation commutes with reduction, so
these representatives are genuine finite polynomial roots. The preceding
count theorem gives exactly \(p^{d-d}=1\) next-level residue lift.
Inductively any two roots agree at every precision. The \(p\)-adic residue
maps separate points, so the roots are equal. Existence is the preceding
tower theorem.

This extends uniqueness from the limit of a selected sequence to
\textbf{all exact roots in the prescribed ball}.

\hypertarget{w22:cont4:coefficient-perturbations-preserve-smooth-liftability}{%
\KMlocalheading{\subsubsection}{2. Coefficient perturbations preserve smooth
liftability}\label{w22:cont4:coefficient-perturbations-preserve-smooth-liftability}}

If \(p^L\mid c\), the actual identities give \[
G(x)=F(x)+cH(x),\qquad DG(x)\equiv DF(x)\pmod p.
\] Thus if \(F(x)\equiv0\pmod{p^L}\) and \(A_x\) is surjective, then \[
\exists b\in B_L(x):G(b)=0.
\] This theorem allows rectangular systems. The evaluation, derivative
and Jacobian identities are proved from the polynomial definition
\(G_i=F_i+C(c)H_i\), rather than supplied as hypotheses. Algebraic
congruence helpers also permit composite moduli; exact \(p\)-adic root
existence uses prime \(p\).

\hypertarget{w22:cont4:nearby-roots-for-rectangular-systems}{%
\KMlocalheading{\subsubsection}{3. Nearby roots for rectangular
systems}\label{w22:cont4:nearby-roots-for-rectangular-systems}}

Let \(M\ge1\) and \(p^M\mid c\). Suppose \(A_x\) is surjective and
\(a\in\mathbb Z_p^d\) is an exact root of \(F\) with
\(a\equiv x\pmod p\). Then \[
\boxed{\exists b\in\mathbb Z_p^d:\quad G(b)=0,
\qquad b\equiv a\pmod{p^M}.}
\] No uniqueness is claimed when \(d>e\).

\textbf{Proof implemented.} Truncate \(a\) to an integer vector \(y\)
modulo \(p^M\). It is an actual lower root of \(F\), and its reduced
Jacobian agrees with \(A_x\). Apply the coefficient-perturbed existence
theorem at precision \(M\), then combine the two congruences through
\(y\).

\hypertarget{w22:cont4:full-precision-for-the-unique-square-root}{%
\KMlocalheading{\subsubsection}{4. Full precision for the unique square
root}\label{w22:cont4:full-precision-for-the-unique-square-root}}

Suppose \(d=e\), \(M\ge L\ge1\), \(p^M\mid c\), and \(A_x\) is
surjective. If \[
a,b\in B_L(x),\qquad F(a)=0,\qquad G(b)=0,
\] then \[
\boxed{b-a\in p^M\mathbb Z_p^d.}
\] In particular, for \(G=F+p^MH\), no \(p\)-adic digits below depth \(M\)
are changed in the selected root.

We also prove a combined existence theorem. Starting
only with \(F(x)\equiv0\pmod{p^L}\), it constructs an original root
\(a\in B_L(x)\) and proves that there is exactly one \(b\in B_L(x)\)
satisfying \(G(b)=0\) and \(b\equiv a\pmod{p^M}\). The comparison
theorem shows that the precision bound holds for every root of \(G\) in
that ball, so uniqueness is not obtained merely by adding a restrictive
displacement condition.

\textbf{Proof implemented.} Section 3 produces a nearby root \(b'\).
Since \(M\ge L\), it belongs to \(B_L(x)\). The perturbed Jacobian
remains surjective, and square uniqueness identifies \(b'\) with the
arbitrary root \(b\).
%
\hypertarget{w22:cont5:paper-ix-continuous-p-adic-parameter-charts}{%
\subsection{Paper IX: continuous p-adic parameter
charts}\label{w22:cont5:paper-ix-continuous-p-adic-parameter-charts}}

\textbf{Komorebi P. --- 8 September 2026.}

\hypertarget{w22:cont5:main-statement}{%
\subsubsection{Main statement}\label{w22:cont5:main-statement}}

Let \(p\) be prime, \(L\ge1\), \(e,q\ge0\), and \[
F\in\mathbb Z[X_1,\ldots,X_{e+q}]^e,\qquad
x\in\mathbb Z^{e+q},\qquad F(x)\equiv0\pmod{p^L}.
\] Assume the actual reduced Jacobian \[
A_x=DF(x)\bmod p:\mathbb F_p^{e+q}\longrightarrow\mathbb F_p^e
\] is surjective. All vector congruences are coordinatewise.

There is a coordinate permutation \(\sigma\), with
\((\sigma z)_i=z_{\sigma(i)}\). Write \(\sigma z=(y,t)\), using \(e\)
solved coordinates and \(q\) free coordinates. Define \[
(y_0,t_0)=\sigma x,\qquad
B=x+p^L\mathbb Z_p^{e+q},\qquad
T=t_0+p^L\mathbb Z_p^q,\qquad
\mathcal R=\{z\in B:F(z)=0\}.
\] There is a homeomorphism \[
h:T\xrightarrow{\ \sim\ }\mathcal R,\qquad
h^{-1}(z)=\operatorname{free}(\sigma z).
\] Equivalently, a continuous function
\(\phi:T\to y_0+p^L\mathbb Z_p^e\) gives the entire root locus through
\(\sigma h(t)=(\phi(t),t)\). Every parameter has exactly one
corresponding root in \(B\). For every \(N\ge0\), \[
\boxed{h(t)\equiv h(u)\pmod{p^N}\iff t\equiv u\pmod{p^N}.}
\]

The coordinate choice is a conclusion. A suitable minor and a
preexisting chart are not hypotheses. The theorem covers the original
root locus after undoing the coordinate reordering. Since \(x\) is an
approximate root, it does not assert \(\phi(t_0)=y_0\) unless \(F(x)=0\)
exactly. The cases \(p=2\), \(L=1\), \(e=0\), and \(q=0\) are included.

\hypertarget{w22:cont5:supporting-theorems}{%
\subsubsection{Supporting theorems}\label{w22:cont5:supporting-theorems}}

For a rectangular integer polynomial system with a surjective reduced
Jacobian at \(x\), and \(L\ge1\), \[
F(x+p^L\mathbb Z_p^d)=F(x)+p^L\mathbb Z_p^e.
\] This covers arbitrary \(p\)-adic output targets. No lower-root hypothesis
is needed.

When \(d=e\), the actual restricted polynomial map is a homeomorphism.
Moreover, for arbitrary \(a,b\in x+p\mathbb Z_p^d\) and every \(N\ge0\),
\[
F(a)\equiv F(b)\pmod{p^N}\iff a\equiv b\pmod{p^N}.
\] Its inverse therefore preserves every congruence depth.

\hypertarget{w22:cont5:proof-structure}{%
\subsubsection{Proof structure}\label{w22:cont5:proof-structure}}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The actual integer Taylor formula gives one additional input digit
  from one additional output digit when the reduced square Jacobian is
  surjective. Its finite domain and codomain have the same size, so it
  is injective. Induction gives every integer precision.
\item
  Canonical integer truncations of arbitrary \(p\)-adic vectors preserve
  evaluation modulo each power of \(p\). Applying the integer result to
  truncations proves the \(p\)-adic congruence equivalence.
\item
  Subtracting an integer target from the constant terms leaves the
  actual Jacobian unchanged. The previous root-lifting theorem supplies
  a preimage. The image of the compact input ball is closed and contains
  the convergent truncations of every admissible \(p\)-adic target, hence
  contains the target. No compatibility of arbitrarily chosen preimages
  is assumed.
\item
  In the square case, the resulting continuous bijection from a compact
  ball to a Hausdorff ball is a homeomorphism. Its forward map is actual
  polynomial evaluation, and its inverse solves the output equation.
\item
  For a specified surjective solved-variable block, apply this inverse
  to the actual augmented polynomial map \[
  \Psi(y,t)=(F(y,t),t).
  \] Its derivative has an identity free-coordinate block. The inverse
  at \((0,t)\) gives the root. The lower-root congruence places this
  target in the output ball. Injectivity proves uniqueness and full
  graph coverage. Projection identifies the inverse chart and reflects
  congruences.
\item
  The columns of a surjective finite-dimensional linear map contain a
  basis. Select those columns and extend their injection to a coordinate
  permutation. Polynomial renaming by \(\sigma^{-1}\) transports actual
  evaluations and partial derivatives. The fixed-coordinate chart then
  gives the main theorem on the entire original root locus.
\end{enumerate}

\hypertarget{w22:cont5:scope}{%
\subsubsection{Scope}\label{w22:cont5:scope}}

Coefficients are integers; roots and parameters are arbitrary \(p\)-adic
points. This supplies continuous polynomial parameter charts.
Analyticity, differentiability, arbitrary \(p\)-adic coefficient interfaces,
weighted lifting for nonunit Jacobians, and first-order root-motion
estimates are separate.

Full Jacobian surjectivity need not allow an arbitrary prescribed
parameter choice. At the dyadic origin, \(F(X,T)=X^2-T\) has a
surjective full Jacobian but zero \(X\)-derivative. Prescribing \(T=2\)
gives no root even modulo \(4\). Suitable coordinates instead solve for
\(T\).

\hypertarget{w22:cont5:verification-and-provenance}{%
\subsubsection{Hypotheses for the parameter charts}
\label{w22:cont5:verification-and-provenance}}

The universal statements apply under the stated derivative and precision hypotheses. For the original sources see the \hyperlink{kmformal}{guide to the formal proofs}.

%
\hypertarget{w22:cont6:paper-ix-weighted-nonlinear-lifting}{%
\subsection{Paper IX: weighted nonlinear
lifting}\label{w22:cont6:paper-ix-weighted-nonlinear-lifting}}

\textbf{Komorebi P. --- 8 September 2026.}

\hypertarget{w22:cont6:the-theorem}{%
\subsubsection{The theorem}\label{w22:cont6:the-theorem}}

Let \(p\) be prime, \(R=\mathbb Z_p\), \(K=\mathbb Q_p\), and
\(d,s,r\in\mathbb N\). Let
\(F=(F_1,\ldots,F_d)\in R[X_1,\ldots,X_d]^d\), \(a\in R^d\), and let \[
J=DF(a)=\bigl(\partial_jF_i(a)\bigr)_{i,j}.
\] Assume \[
J\in\operatorname{GL}_d(K),\qquad p^sJ^{-1}\in M_d(R),\qquad
F(a)\in p^rR^d,\qquad r>2s.
\] Then \[
\boxed{\exists!\,b\in a+p^{s+1}R^d:\ F(b)=0,}
\qquad
\boxed{b-a\in p^{r-s}R^d.}
\] All vector divisibility assertions are coordinatewise. The uniqueness
predicate is the entire ball of depth \(s+1\): competitors need not be
assumed to have depth \(r-s\). The theorem permits arbitrary integral
\(p\)-adic coefficients and centers, every prime including two, and
dimension zero. It retains the supplied inverse-denominator exponent
\(s\); there is no replacement by a determinant valuation. Integrality
of \(p^sJ^{-1}\) means the existence of an integral matrix
with exactly that image under the coefficient inclusion
\(R\hookrightarrow K\).

\hypertarget{w22:cont6:proof}{%
\subsubsection{Proof}\label{w22:cont6:proof}}

Write \(A=p^sJ^{-1}\in M_d(R)\). Then \[
AJ=JA=p^sI.
\] The formal matrix bridge proves the equivalence with the stated
fraction-field hypotheses, including nonsingularity. In particular,
multiplication by \(A\) is injective, since multiplication by \(J\)
sends \(Av=0\) to \(p^sv=0\).

Put \(G=AF\), \(t=p^{s+1}\), and \(k=r-(2s+1)\). Taylor expansion of the
actual preconditioned polynomials gives one polynomial system \(Q\) such
that \[
G(a+tu)=G(a)+p^{2s+1}u+p^{2s+2}Q(u),\qquad Q(0)=0.
\] This expansion is proved first over every commutative ring. Its
remainder is a polynomial valid for every \(u\), not a pointwise
quotient depending on \(u\). Since \(G(a)\in p^rR^d\), it can be written
\(p^{2s+1}C\) with \(C\in p^kR^d\). Thus \[
G(a+tu)=p^{2s+1}\bigl(C+u+pQ(u)\bigr).
\]

Integral polynomial evaluation is 1-Lipschitz in the supremum \(p\)-adic
metric. Consequently \(T(u)=-C-pQ(u)\) has contraction constant
\(|p|_p<1\) on the complete space \(R^d\), and has exactly one fixed
point \(u\).

For completeness, the sharp precision is additional to this fixed-point
existence. Inductively, if \(u\in p^nR^d\), then polynomial congruence
and \(Q(0)=0\) imply \(Q(u)\in p^nR^d\). For \(n<k\), the equation
\(u=-C-pQ(u)\) therefore gives \(u\in p^{n+1}R^d\). Starting at \(n=0\),
this proves \(u\in p^kR^d\). Hence \(b=a+tu\) satisfies \[
b-a\in p^{s+1+k}R^d=p^{r-s}R^d.
\] The normalization and injectivity of \(A\) give \(F(b)=0\).

Every other \(z\in a+p^{s+1}R^d\) has the form \(a+tw\). If \(F(z)=0\),
the same normalization, with cancellation of the nonzero scalar
\(p^{2s+1}\), gives \(w=T(w)\). Fixed-point uniqueness implies \(w=u\),
hence \(z=b\).

\hypertarget{w22:cont6:boundary-and-sharpness}{%
\subsubsection{Boundary and sharpness}\label{w22:cont6:boundary-and-sharpness}}

The strict inequality cannot in general be weakened to \(r\ge2s\): for
\(p=2\), \(F(X)=X^2+3\), and \(a=1\), we have \(F(a)=4\), \(DF(a)=2\),
and may take \(s=1,r=2\). Yet no root exists in \(\mathbb Z_2\), since
there is none modulo eight. This example gives the
obstruction and the exact residual depth.

The displacement exponent cannot uniformly be increased by one. For
\(F(X)=p^sX+p^r\) at \(a=0\), with \(r>2s\), its root is \(b=-p^{r-s}\),
which is not divisible by \(p^{r-s+1}\). The controls prove the linear
root and the absence of that extra digit for all primes.
%
\hypertarget{w22:cont7:paper-ix-weighted-first-order-root-motion}{%
\subsection{Paper IX: weighted first-order root
motion}\label{w22:cont7:paper-ix-weighted-first-order-root-motion}}

\textbf{Komorebi P. --- 8 September 2026.}

\hypertarget{w22:cont7:the-theorem}{%
\subsubsection{The theorem}\label{w22:cont7:the-theorem}}

Let \(p\) be prime, \(R=\mathbb Z_p\), \(K=\mathbb Q_p\), and
\(d,s,M\in\mathbb N\). Let \(F,H\in R[X_1,\ldots,X_d]^d\), let
\(a\in R^d\) satisfy \(F(a)=0\), and set \[
J=DF(a),\qquad G=F+p^M H.
\] Assume \[
J\in\operatorname{GL}_d(K),\qquad p^sJ^{-1}\in M_d(R),\qquad M>2s.
\] Then there is exactly one root \(b\) of \(G\) in \(a+p^{s+1}R^d\). It
satisfies \[
b-a\in p^{M-s}R^d,
\] and there is \(\varepsilon\in p^{2M-3s}R^d\) such that, in \(K^d\),
\[
\boxed{b-a=-p^M J^{-1}H(a)+\varepsilon.}
\] The inverse in this formula belongs to the original Jacobian
\(DF(a)\). The theorem constructs the perturbed root from these
hypotheses and proves uniqueness throughout the full ball of depth
\(s+1\). It does not require an additional Jacobian hypothesis on \(G\).
Coefficients and centers are arbitrary integral \(p\)-adic elements. Every
prime and finite square dimension are included, including \(p=2\) and
dimension zero.

The error depth exceeds the displacement depth by \[
(2M-3s)-(M-s)=M-2s\ge1.
\] Thus the first-order term determines strictly more digits than the
displacement bound alone. These are guaranteed divisibility bounds;
equality of valuations is not asserted for every system.

\hypertarget{w22:cont7:root-construction-with-the-original-inverse}{%
\subsubsection{Root construction with the original
inverse}\label{w22:cont7:root-construction-with-the-original-inverse}}

Write \(A=p^sJ^{-1}\in M_d(R)\), so \(AJ=JA=p^sI\). Let \(t=p^{s+1}\)
and \(k=M-(2s+1)\ge0\). The actual polynomial Taylor and difference
identities give polynomial systems \(Q_F,Q_H\), both vanishing at zero,
such that \[
(AF)(a+tu)=p^{2s+1}u+p^{2s+2}Q_F(u),
\] \[
(AH)(a+tu)=(AH)(a)+tQ_H(u).
\] Consequently \[
(AG)(a+tu)=p^{2s+1}\bigl(C+u+pQ(u)\bigr),
\] where \[
C=p^kAH(a),\qquad
Q=Q_F+p^{M-s-1}Q_H,\qquad Q(0)=0.
\] All exponents are nonnegative under \(M>2s\). Actual integral
polynomial evaluation is 1-Lipschitz, so \(u\mapsto-C-pQ(u)\) is a
strict contraction on the complete space \(R^d\). Its unique fixed point
inherits the depth \(k\) of \(C\), because \(Q(0)=0\). Thus \(b=a+tu\)
has displacement depth \(s+1+k=M-s\).

The certificate \(JA=p^sI\) makes multiplication by \(A\) injective, so
the normalized zero is an actual root of \(G\). Every root in \(a+tR^d\)
has the form \(a+tw\) and satisfies the same fixed-point equation. This
proves uniqueness on the entire stated ball using the original matrix
certificate.

\hypertarget{w22:cont7:the-first-order-error}{%
\subsubsection{The first-order error}\label{w22:cont7:the-first-order-error}}

Put \(\delta=b-a\) and \(L=M-s\). The displacement form of Taylor's
theorem, proved over any commutative ring, gives \[
E_F=(AF)(b)-(AF)(a)-p^s\delta\in p^{2L}R^d.
\] Polynomial congruence gives \[
E_H=(AH)(b)-(AH)(a)\in p^LR^d.
\] Since \(F(a)=0\) and \(G(b)=0\), \[
p^s\delta+p^MAH(a)=-E_F-p^ME_H.
\] We have \(M+L\ge2L\), so the right side lies in \(p^{2L}R^d\).
Cancelling the nonzero scalar \(p^s\) proves the integral estimate \[
\delta+p^{M-s}AH(a)\in p^{2M-3s}R^d.
\] Define this integral vector to be \(\varepsilon\). Under
\(R\hookrightarrow K\), the exact identity \(p^{M-s}A=p^MJ^{-1}\) gives
the displayed first-order formula. We check matrix
evaluation and all coefficient inclusions explicitly.

\hypertarget{w22:cont7:sharpness-and-the-strict-threshold}{%
\subsubsection{Sharpness and the strict
threshold}\label{w22:cont7:sharpness-and-the-strict-threshold}}

For \(p=2\), take \(F(X)=X+X^2\), \(H(X)=1\), \(a=0\), \(s=0\), \(M=1\).
There is a unique root \(b\in2\mathbb Z_2\) of \(X+X^2+2\). Its equation
gives \(b+2=-b^2\). It also forces \(b\equiv2\pmod4\). Therefore \[
v_2(b+2)=2=2M-3s.
\] We see that the error is divisible by
four and is not divisible by eight. This refutes a uniform replacement
of \(2M-3s\) by \(2M-3s+1\), even for a one-variable unit Jacobian.

The prior strict-threshold example also applies to perturbations: take
\(F(X)=X^2-1\), \(H(X)=1\), \(a=1\), \(p=2\), \(s=1\), \(M=2\). Then
\(F(a)=0\), \(DF(a)=2\), and \(F+2^2H=X^2+3\) has no root modulo eight,
hence none in \(\mathbb Z_2\). The new explanatory identification uses
the preceding no-root polynomial. The strict inequality
\(M>2s\) cannot uniformly be replaced by \(M\ge2s\).
%
\hypertarget{w22:cont8:paper-ix-prescribed-parameter-polynomial-lifting}{%
\subsection{Paper IX: prescribed-parameter polynomial
lifting}\label{w22:cont8:paper-ix-prescribed-parameter-polynomial-lifting}}

\textbf{Komorebi P. --- 8 September 2026.}

\hypertarget{w22:cont8:setup-and-exact-lift-set}{%
\subsubsection{Setup and exact lift
set}\label{w22:cont8:setup-and-exact-lift-set}}

Let \(q>0\), \(L\ge1\), and \(m,k,e\ge0\). Write
\(S=\mathbb Z/q\mathbb Z\). Let \[
F\in\mathbb Z[Y_1,\ldots,Y_m,T_1,\ldots,T_k]^e,
\qquad x=(y_0,t_0)\in\mathbb Z^{m+k},
\qquad F(x)\equiv0\pmod{q^L}.
\] The actual lower root supplies the unique integral residual \[
r=q^{-L}F(x)\in\mathbb Z^e,\qquad \bar r=r\bmod q\in S^e.
\] Let the actual reduced Jacobian blocks be \[
J=(D_YF)(x)\bmod q:S^m\to S^e,
\qquad K=(D_TF)(x)\bmod q:S^k\to S^e.
\] For a prescribed parameter digit \(v\in S^k\), choose its canonical
integral representative \(\widehat v\). Define \(\mathcal L_v\) to be
the set of actual residue vectors
\(z\in(\mathbb Z/q^{L+1}\mathbb Z)^{m+k}\) satisfying \[
z\equiv x\pmod{q^L},\qquad F(z)\equiv0\pmod{q^{L+1}},\qquad
z_T\equiv t_0+q^L\widehat v\pmod{q^{L+1}}.
\] The formal predicate uses canonical integer representatives for
evaluation and the lower congruence. The preceding polynomial
congruence theorem and digit-to-residue equivalence establish the actual
residue-class interpretation. Changing an integral representative of a
parameter digit by a multiple of \(q\) does not change its prescribed
residue modulo \(q^{L+1}\).

\hypertarget{w22:cont8:the-obstruction-theorem}{%
\subsubsection{The obstruction theorem}\label{w22:cont8:the-obstruction-theorem}}

Define the finite solved-block cokernel and its parameter-dependent
class by \[
\mathcal C_x=S^e/\operatorname{im}J,
\qquad o_x(v)=[\bar r+Kv]\in\mathcal C_x.
\] Then \[
\boxed{\mathcal L_v\ne\varnothing\iff o_x(v)=0.}
\] More precisely, the digit-to-lift equivalence is \[
\boxed{\mathcal L_v\cong\{u\in S^m:Ju=-\bar r-Kv\}.}
\] It sends a solved digit \(u\) to the actual next residue represented
by \(x+q^L(\widehat u,\widehat v)\). The obstruction depends on the
solved block \(J\), not on the range of the full map \((J\ K)\).

Every nonempty \(\mathcal L_v\) has a checked free and transitive action
of \(\ker J\). The action is defined without choosing a base lift.
Choosing one valid solved digit then gives an explicit bijection
\(\mathcal L_v\cong\ker J\). In particular, for every positive modulus,
\[
o_x(v)=0\quad\Longrightarrow\quad\#\mathcal L_v=\#\ker J.
\] These results permit composite \(q\), the degenerate modulus \(q=1\),
and zero dimensions. Neither \(J\) nor the full reduced Jacobian is
assumed surjective.

\hypertarget{w22:cont8:exact-prime-field-counts}{%
\subsubsection{Exact prime-field
counts}\label{w22:cont8:exact-prime-field-counts}}

When \(q=p\) is prime, put \(\rho=\operatorname{rank}_{\mathbb F_p}J\).
Then \[
\boxed{\#\mathcal L_v=
\begin{cases}
p^{m-\rho},&o_x(v)=0,\\
0,&o_x(v)\ne0,
\end{cases}}
\qquad
\boxed{\#\mathcal C_x=p^{e-\rho}.}
\] The count is of distinct actual residue classes at level \(L+1\). The
solved dimension \(m\), rather than the total number \(m+k\) of
variables, appears in the exponent because the parameter digit is fixed.
These rank formulas are asserted only over prime fields.

The main wrapper assumes only the original lower polynomial congruence.
It constructs one residual \(r\) and supplies the criterion and count
uniformly for every \(v\), together with the exact obstruction
cardinality.

\hypertarget{w22:cont8:proof-and-dependency-chain}{%
\subsubsection{Proof and dependency
chain}\label{w22:cont8:proof-and-dependency-chain}}

The actual derivative calculation gives \[
(DF(x)\bmod q)(u,v)=Ju+Kv.
\] Taylor expansion at depth \(L\ge1\) makes the quadratic remainder
divisible by \(q^{L+1}\). Therefore the digit \((u,v)\) is a polynomial
lifting correction exactly when \[
\bar r+Ju+Kv=0.
\] The quotient class \([\bar r+Kv]\) vanishes exactly when this
equation admits \(u\). This uses additive inverses in the image of
\(J\), so the sign agrees with the actual Taylor equation.

The earlier unrestricted correction-digit equivalence is then restricted
to the predicate that the parameter digit equals \(v\). Taking free
coordinates commutes with forming digit residues, and digit residues are
injective in the digit. Consequently the restricted equivalence enforces
exactly the actual parameter residue condition on \(\mathcal L_v\).

Translation by \(\ker J\) acts freely and transitively on the
solved-digit fiber. Transporting this explicit action through the
residue equivalence yields the torsor on \(\mathcal L_v\). Rank-nullity
over \(\mathbb F_p\) then gives the two displayed cardinalities. No
numerical enumeration is used to establish the general theorem.

\hypertarget{w22:cont8:why-the-solved-block-matters}{%
\subsubsection{Why the solved block
matters}\label{w22:cont8:why-the-solved-block-matters}}

Take \(F(Y,T)=T\), \(q=2\), \(L=1\), and \(x=(0,0)\). The full Jacobian
\((0\ 1)\) is surjective, but \(J=0\). Prescribing \(v=1\) forces
\(T\equiv2\pmod4\), which cannot satisfy \(F=0\pmod4\). Prescribing
\(v=0\) gives exactly two lifts, corresponding to \(Y\equiv0,2\pmod4\).

Thus
full-Jacobian surjectivity alone does not make every prescribed
coordinate choice admissible. The automatic coordinate selection in the
earlier chart theorem is compatible with this obstruction.
%
\hypertarget{w22:cont9:paper-ix-compatible-towers-with-prescribed-parameters}{%
\subsection{Paper IX: compatible towers with prescribed
parameters}\label{w22:cont9:paper-ix-compatible-towers-with-prescribed-parameters}}

\textbf{Author: Komorebi P. --- 8 September 2026.}

This block constructs actual compatible polynomial towers from initial
solved-block surjectivity, for every compatible integer parameter path.
For a prime base, it constructs such a path for every \(p\)-adic parameter
in the initial ball and proves an exact polynomial endpoint with all
retained precisions.

\hypertarget{w22:cont9:statement-and-notation}{%
\subsubsection{Statement and notation}\label{w22:cont9:statement-and-notation}}

Let \(q>0\), \(L\ge1\), and \[
F\in\mathbb Z[Y_1,\ldots,Y_m,T_1,\ldots,T_k]^e,
\qquad x=(y_0,t_0)\in\mathbb Z^{m+k},
\qquad F(x)\in q^L\mathbb Z^e.
\] Write \(S_q=\mathbb Z/q\mathbb Z\), and let the actual reduced
Jacobian blocks be \[
J_x=D_YF(x)\bmod q:S_q^m\longrightarrow S_q^e,
\qquad K_x=D_TF(x)\bmod q:S_q^k\longrightarrow S_q^e.
\] Assume \(J_x\) is surjective. A vector divisibility condition below
is coordinatewise.

\textbf{Integer prescribed-path theorem.} For every supplied path
\(t:\mathbb N\to\mathbb Z^k\) satisfying \[
t(0)=t_0,\qquad t(n+1)-t(n)\in q^{L+n}\mathbb Z^k,
\] there is a single tower \(z:\mathbb N\to\mathbb Z^{m+k}\) with \[
z(0)=x,\qquad \operatorname{free}(z(n))=t(n),
\] \[
F(z(n))\in q^{L+n}\mathbb Z^e,\qquad
z(n+1)-z(n)\in q^{L+n}\mathbb Z^{m+k}.
\] The parameter equality is exact in integers. For \(a\le b\), \[
z(b)-z(a)\in q^{L+a}\mathbb Z^{m+k},\qquad
DF(z(n))\bmod q=DF(x)\bmod q.
\] Consequently \(J_{z(n)}=J_x\) at every level. No later surjectivity
or per-step solvability is assumed. This theorem includes positive
composite bases and \(q=1\).

\textbf{Arbitrary \(p\)-adic target theorem.} Now let \(q=p\) be prime. For
every \[
\tau\in t_0+p^L\mathbb Z_p^k,
\] there are a compatible integer tower \(z\) as above and
\(b\in\mathbb Z_p^{m+k}\) such that \[
z(n)\longrightarrow b,\qquad F(b)=0,\qquad
\operatorname{free}(b)=\tau,
\qquad b-z(n)\in p^{L+n}\mathbb Z_p^{m+k}\quad(n\ge0).
\] A compatible integer parameter path converging to \(\tau\) is
constructed in the proof, with its initial representative fixed exactly.
A separate theorem accepts every supplied compatible integer path with
limit \(\tau\) and retains its exact coordinates in the constructed
tower.

\textbf{Exact branching.} At any stage \(n\), put \(N=L+n\). For every
parameter digit \(v\in\mathbb F_p^k\), let \[
\mathcal L_{n,v}=\left\{\bar w\in(\mathbb Z/p^{N+1}\mathbb Z)^{m+k}:
\begin{array}{l}
\bar w\equiv z(n)\pmod{p^N},\\
F(\bar w)=0,\\
\operatorname{free}(\bar w)=t(n)+p^Nv\pmod{p^{N+1}}
\end{array}\right\}.
\] Here \(p^Nv\) means any integer representative of \(v\), multiplied
by \(p^N\); the residue class does not depend on the representative.
Then \[
\#\mathcal L_{n,v}=p^{m-e}\qquad\text{for every }n\text{ and every }v.
\] Surjectivity implies \(e\le m\). This is a count of distinct actual
next-level residue classes. It does not count integer representatives or
entire infinite towers.

\textbf{Square solved-block uniqueness.} If \(m=e\), every prescribed
\(\tau\) has exactly one root in the original ball: \[
\exists!\,b\in x+p^L\mathbb Z_p^{e+k}:\quad
F(b)=0,\qquad\operatorname{free}(b)=\tau.
\] Thus all valid integer parameter approximations and all lifting
choices with the same target have the same endpoint. This does not
assert uniqueness of the integer representatives in the tower. All prime
statements include \(p=2\).

\hypertarget{w22:cont9:proof}{%
\subsubsection{Proof}\label{w22:cont9:proof}}

At depth \(N\ge1\), suppose \(F(a)=q^Nr\) and a desired next integer
parameter target satisfies \(t'-\operatorname{free}(a)=q^Nw\), with
\(w\in\mathbb Z^k\). Surjectivity supplies a solved digit \(u\in S_q^m\)
satisfying \[
J_a u=-\bar r-K_a\bar w.
\] Choose an integer representative \(\widetilde u\), and set \[
a'=a+q^N(\widetilde u,w).
\] The parameter quotient is the supplied integer \(w\). Therefore
\(\operatorname{free}(a')=t'\) exactly. The checked polynomial Taylor
identity gives \[
F(a')\equiv F(a)+q^NDF(a)(\widetilde u,w)
\equiv0\pmod{q^{N+1}}.
\] Its quadratic remainder is divisible by \(q^{2N}\), and
\(2N\ge N+1\). Also \(a'\equiv a\pmod q\), so evaluation of every
polynomial partial derivative gives the same reduced Jacobian. Induction
on the level, carrying the root, exact parameters, and fixed solved
Jacobian as its state, constructs the entire integer tower. The
existence proof uses ordinary classical choice; it does not supply an
optimized computational lifting algorithm.

For a p-adic target \(\tau\), use \(t(0)=t_0\) and, for \(n\ge1\), the
canonical integer representatives of \(\tau\bmod p^{L+n}\). The initial
congruence hypothesis and the truncation precision imply \[
\tau-t(n)\in p^{L+n}\mathbb Z_p^k.
\] Subtracting successive precision relations gives compatibility in
\(\mathbb Z_p\); the checked faithful integer-divisibility theorem gives
compatibility in \(\mathbb Z\). These precision relations also give
convergence to \(\tau\).

The compatible vector-tower completion theorem constructs \(b\), proves
convergence, and retains every stage precision. Continuous polynomial
evaluation and the increasing root precision give \(F(b)=0\). Each
parameter coordinate has both the corresponding coordinate of \(b\) and
\(\tau\) as its limit, so uniqueness of limits gives exact parameter
equality.

For every proposed next parameter digit, the preceding
obstruction is \([\bar r+K_av]\in S_p^e/\operatorname{im}J_a\). The
fixed solved Jacobian is surjective, so this class vanishes for every
digit at every stage. The actual lift fiber is a torsor for
\(\ker J_a\). Rank-nullity gives its cardinality \(p^{m-e}\).

When \(m=e\), the new solved-Jacobian definition is definitionally the
existing square block used by the checked continuous parameter chart.
Every root in the initial ball with the given parameters is that chart
point. Applying this to any two roots proves equality, including
endpoints obtained by different constructions.

\hypertarget{w22:cont9:scope-controls}{%
\subsubsection{Scope controls}\label{w22:cont9:scope-controls}}

The preceding example \(F(Y,T)=T\), \(p=2\), \(x=0\), \(L=1\)
has a surjective full Jacobian but zero solved block. Prescribing
parameter digit \(1\) forces \(T=2\pmod4\), so no next root exists.
Full-Jacobian surjectivity cannot replace the hypothesis on the
prescribed solved block.

The example \(F(Y_1,Y_2,T)=Y_1\) has a surjective solved
block \((1,0)\). Nevertheless \((0,0,0)\) and \((0,2,0)\) are distinct
exact roots in the same modulo-two ball with identical parameters.
Uniqueness therefore requires the square solved case.

Depth \(L\ge1\) is essential for the Taylor step used here. The general
singular case can have a nonzero next obstruction after an earlier zero
obstruction. Neither the finite one-step criterion nor this smooth
theorem establishes unrestricted singular persistence.
%
\hypertarget{w22:cont10:paper-ix-simultaneous-coefficient-and-parameter-deformation}{%
\subsection{Paper IX: simultaneous coefficient and parameter
deformation}\label{w22:cont10:paper-ix-simultaneous-coefficient-and-parameter-deformation}}

\textbf{Author: Komorebi P. --- 8 September 2026.}

This block combines coefficient perturbation with prescribed parameter
motion. The original solved Jacobian controls existence, local
uniqueness, displacement and the first-order error.

\hypertarget{w22:cont10:the-theorem}{%
\subsubsection{The theorem}\label{w22:cont10:the-theorem}}

Let \(p\) be any prime, \(R=\mathbb Z_p\), and \(Q=\mathbb Q_p\). Let \[
F,H\in R[Y_1,\ldots,Y_e,T_1,\ldots,T_k]^e,
\qquad a=(y_0,t_0)\in R^{e+k},\qquad F(a)=0.
\] Here \(e,k\ge0\) are arbitrary finite dimensions. There are as many
solved coordinates as equations. Define the actual derivative blocks at
the original root: \[
J=D_YF(a)\in M_e(R),\qquad K=D_TF(a)\in M_{e\times k}(R).
\] Suppose, for natural numbers \(s,M\), that \[
J\in\operatorname{GL}_e(Q),\qquad p^sJ^{-1}\in M_e(R),\qquad M>2s.
\] For every \(v\in R^k\), set \[
\tau=t_0+p^Mv,\qquad G=F+p^MH.
\] Then there is exactly one \(y\in y_0+p^{s+1}R^e\) with \[
G(y,\tau)=0.
\] It satisfies \[
y-y_0\in p^{M-s}R^e
\] and there is an integral vector \(\varepsilon\in p^{2M-3s}R^e\) such
that, in \(Q^e\), \[
\boxed{\displaystyle
 y-y_0=-p^MJ^{-1}\bigl(H(a)+Kv\bigr)+\varepsilon.
}
\] The same original exponent \(s\) appears throughout. No inverse or
rank assumption on the perturbed Jacobian is imposed. The statement
includes arbitrary integral \(p\)-adic coefficients and centers, the dyadic
prime, and zero dimensions.

The full-point theorem constructs \(b=(y,\tau)\) and also proves \[
b-a\in p^{M-s}R^{e+k}\cap p^{s+1}R^{e+k}.
\] Parameter equality \(b_T=\tau\) is exact. Uniqueness concerns every
root in the stated solved-coordinate ball with these parameters, not
only roots obtained by the construction. No global uniqueness is
claimed.

\hypertarget{w22:cont10:actual-augmented-system}{%
\subsubsection{Actual augmented system}\label{w22:cont10:actual-augmented-system}}

Define polynomial systems with \(e+k\) equations and variables by \[
\mathcal F(Y,T)=\bigl(F(Y,T),T-t_0\bigr),\qquad
\mathcal H(Y,T)=\bigl(H(Y,T),-v\bigr).
\] Both are actual polynomials over \(R\). Direct evaluation proves \[
\mathcal F(a)=0,
\qquad
(\mathcal F+p^M\mathcal H)(b)=0
\iff F(b)+p^MH(b)=0\ \text{and}\ b_T=t_0+p^Mv.
\] Actual polynomial partial differentiation gives \[
D\mathcal F(a)=B=\begin{pmatrix}J&K\\0&I_k\end{pmatrix}.
\] These identities are proved from evaluation and partial derivatives,
rather than supplied as additional hypotheses.

Choose the integral matrix \(A=p^sJ^{-1}\). The existing
inverse-certificate equivalence gives \[
AJ=JA=p^sI_e.
\] Put \(c=p^s\) and define an integral block matrix \[
C=\begin{pmatrix}A&-AK\\0&cI_k\end{pmatrix}.
\] Then \[
CB=\begin{pmatrix}AJ&AK-AK\\0&cI_k\end{pmatrix}=cI_{e+k},
\] \[
BC=\begin{pmatrix}JA&-JAK+cK\\0&cI_k\end{pmatrix}=cI_{e+k}.
\] The second equality uses \(JA=cI_e\). The generic block proof works
over any commutative ring. The \(p\)-adic specialization also explicitly
proves that \(B\) is invertible over \(Q\) and that \(p^sB^{-1}\) is
integral. There is no denominator loss from appending the parameter
equations.

\hypertarget{w22:cont10:construction-error-and-uniqueness}{%
\subsubsection{Construction, error and
uniqueness}\label{w22:cont10:construction-error-and-uniqueness}}

Apply the preceding weighted coefficient-perturbation
construction to \(\mathcal F,\mathcal H,a,C\). Its hypotheses follow
from the actual augmented identities and the two-sided certificate. It
constructs \(b\), proves the full displacement bound \(p^{M-s}\), and
proves uniqueness throughout \(a+p^{s+1}R^{e+k}\). The augmented root
equivalence gives the required original equations and exact parameter
values.

The checked integral first-order estimate gives \[
b-a+p^{M-s}C\mathcal H(a)\in p^{2M-3s}R^{e+k}.
\] The decisive block action is \[
C\binom{H(a)}{-v}
=
\binom{A\bigl(H(a)+Kv\bigr)}{-p^sv}.
\] Projecting the solved coordinates therefore gives \[
y-y_0+p^{M-s}A\bigl(H(a)+Kv\bigr)
\in p^{2M-3s}R^e.
\] The existing rational-conversion theorem turns \(p^{M-s}A\) into
\(p^MJ^{-1}\) and retains an integral error vector. This proves the
displayed first-order formula with the original derivative blocks.

For any competing solved-coordinate root \(z\in y_0+p^{s+1}R^e\), the
joined point \((z,\tau)\) lies in the augmented uniqueness ball:
\(M>2s\) implies \(M\ge s+1\), so \(\tau-t_0=p^Mv\in p^{s+1}R^k\).
Full-point uniqueness gives \((z,\tau)=b\), hence \(z=y\). This is the
additional comparison needed to obtain uniqueness in exactly the ball
stated in the solved-coordinate theorem.

\hypertarget{w22:cont10:checked-controls-and-precision-boundary}{%
\subsubsection{Checked controls and precision
boundary}\label{w22:cont10:checked-controls-and-precision-boundary}}

For \(p=2\), \(s=0\), \(F(Y,T)=Y+T\), \(H=1\), \(a=0\), and \(v=1\),
both original blocks satisfy \(J=K=1\). At \(M=1\), the exact parameter
is \(\tau=2\), and the unique solved value is \(y=-4\). The combined
correction is \(-2(1+1)=-4\), with zero error.

The sign controls use \(M=2\): the actual augmented root is
\((y,\tau)=(-8,4)\), and the required error ideal is \(16\mathbb Z_2\).
Omitting \(Kv\) predicts \(-4\), with error \(-4\notin16\mathbb Z_2\).
Reversing its sign predicts \(0\), with error \(-8\notin16\mathbb Z_2\).
Both failures are checked. At binary depth \(M=1\), the reversed-sign
difference would lie in the allowed error ideal, so that shallower
example alone would not distinguish the sign. This control-design
limitation was identified and corrected before the release gate.

For parameter-only motion, use \[
F(Y,T)=Y+Y^2+T,\quad H=0,\quad a=0,\quad v=1,\quad p=2,\ s=0,\ M=1.
\] A checked transfer from the prior scalar quadratic root constructs an
even \(y\) with \[
y+y^2+2=0,\qquad 4\mid y+2,\qquad 8\nmid y+2.
\] Thus the error exponent \(2M-3s=2\) is attained even when only
parameters move. No uniform extra error digit can be added to the
general theorem. This example establishes that limitation; it does not
assert optimality at every choice of \(p,s,M\).

The inherited controls continue to record the necessity of the strict
weighted threshold and other earlier scope boundaries. General
rationally rank-deficient systems are outside the inverse hypothesis.
%
\hypertarget{w22:cont11:paper-ix-analytic-regularity-of-the-local-parameter-solution}{%
\subsection{Paper IX: analytic regularity of the local parameter
solution}\label{w22:cont11:paper-ix-analytic-regularity-of-the-local-parameter-solution}}

Author: Komorebi P.

This block establishes both analyticity and differentiability of the
actual local polynomial solution map at a root with an invertible solved
Jacobian. The statements apply to every prime, including \(p=2\). They
also hold over any complete nontrivially normed field.

Let \(\mathbb K\) be such a field, let \(e,k\in\mathbb N\), and let \[
F\in\mathbb K[Y_1,\ldots,Y_e,T_1,\ldots,T_k]^e,
\qquad a=(y_0,t_0)\in\mathbb K^e\times\mathbb K^k.
\] Evaluation of \(F\) means coordinatewise evaluation of its actual
polynomials. Define the actual derivative blocks \[
J=D_YF(a)\in M_e(\mathbb K),
\qquad K=D_TF(a)\in M_{e\times k}(\mathbb K),
\] where each matrix entry is the corresponding formal partial
derivative evaluated at \(a\). The hypotheses are exactly \[
F(a)=0,
\qquad J\in\operatorname{GL}_e(\mathbb K).
\] Neither analyticity of a proposed solution nor a derivative formula
is assumed.

\textbf{Local analytic graph theorem.} There exist a map \[
\psi:\mathbb K^k\longrightarrow\mathbb K^e
\] and open sets \(U\subseteq\mathbb K^k\), \(V\subseteq\mathbb K^e\)
such that \[
t_0\in U,\qquad y_0\in V,\qquad \psi(t_0)=y_0,
\qquad \psi(U)\subseteq V.
\] The map is analytic at every point of \(U\), and its graph describes
all roots in the product neighborhood: \[
\forall t\in U\;\forall y\in V,
\qquad F(y,t)=0\quad\Longleftrightarrow\quad y=\psi(t).
\] At the base parameter it has the strict Fréchet derivative \[
\boxed{D\psi(t_0)=-J^{-1}K.}
\] Consequently it is differentiable on \(U\). The map is defined on the
ambient parameter space, but its root, analyticity and uniqueness
conclusions are restricted to the specified neighborhood. Uniqueness is
among solved coordinates in \(V\).

The strict derivative is the continuous linear map represented by the displayed matrix.

Differentiability follows from analyticity.

\textbf{Proof chain.} The scalar polynomial derivative bridge is proved
by induction on actual multivariate polynomials: constants, sums, and
multiplication by a variable. For a scalar polynomial \(P\), its strict
derivative is \[
v\longmapsto\sum_j \frac{\partial P}{\partial x_j}(a)v_j.
\] Assembling the coordinates gives the strict derivative of the
evaluated system as its actual Jacobian matrix. Polynomial analyticity
follows from the theorem for multivariate polynomial
evaluation, followed by finite coordinate assembly.

Consider the actual augmented polynomial map \[
\Phi(y,t)=(F(y,t),t).
\] Its derivative and inverse derivative at \(a\) are \[
D\Phi(a)=
\begin{pmatrix}J&K\\0&I_k\end{pmatrix},
\qquad
D\Phi(a)^{-1}=
\begin{pmatrix}J^{-1}&-J^{-1}K\\0&I_k\end{pmatrix}.
\] The proof constructs the continuous linear equivalence from these
explicit matrices and verifies both inverse identities. The strict
inverse theorem gives a local inverse \(g\) of \(\Phi\), and the
analytic inverse result shows that this same inverse is analytic near
\(\Phi(a)=(0,t_0)\). Set \[
\psi(t)=\pi_Y g(0,t).
\] The two inverse identities and a sufficiently small product
neighborhood give the exact local graph statement. Composing the
derivative of \(g\) with parameter insertion and solved-coordinate
projection yields \(-J^{-1}K\). The chosen parameter neighborhood is
also restricted so that the inverse identities, analyticity and
inclusion \(\psi(U)\subseteq V\) hold there simultaneously.

\textbf{Transfer to a supplied continuous solution.} Suppose
\(g:\mathbb K^k\to\mathbb K^e\) is continuous at \(t_0\),
\(g(t_0)=y_0\), and \[
F(g(t),t)=0
\] for all \(t\) in some neighborhood of \(t_0\). Under the same
invertibility hypothesis at \(a\), continuity places \(g(t)\) in the
uniqueness neighborhood \(V\) for all sufficiently close parameters.
Hence \(g\) and \(\psi\) agree on a neighborhood of \(t_0\). This transfers both analyticity and the strict derivative formula to \(g\).

There is also an explicit open-set version. Let \(U\) be open, let \(g\)
be continuous on \(U\), and suppose for every \(t\in U\) that \[
F(g(t),t)=0,
\qquad
J_t:=D_YF(g(t),t)\in\operatorname{GL}_e(\mathbb K).
\] Writing \(K_t=D_TF(g(t),t)\), we obtain \[
g\text{ is analytic at every }t\in U,
\qquad Dg(t)=-J_t^{-1}K_t\quad(t\in U),
\] with a strict Fréchet derivative at each point. The per-point
invertibility hypothesis is part of this theorem. This is a transfer
statement for continuous local root selections satisfying its
hypotheses; it does not assert equality of arbitrary global branch
choices.

\clearpage
\textbf{Integral \(p\)-adic specialization.} For any prime \(p\), let \[
F\in\mathbb Z_p[Y,T]^e,
\qquad a\in\mathbb Z_p^{e+k},
\qquad F(a)=0.
\] Let \(\iota:\mathbb Z_p\hookrightarrow\mathbb Q_p\) be the
coefficient inclusion, applied entrywise to points and matrices. Assume
only that \[
\iota(D_YF(a))\in\operatorname{GL}_e(\mathbb Q_p).
\] We construct the preceding analytic graph in the ambient spaces

\(\mathbb Q_p^k\) and \(\mathbb Q_p^e\). Its root equation evaluates the
original integral polynomial coefficients using \(\iota\), and its base
derivative is \[
-\iota(D_YF(a))^{-1}\,\iota(D_TF(a)).
\] The source proves that polynomial evaluation, formal partial
differentiation and both Jacobian blocks commute with this inclusion. No
invertibility modulo \(p\) or integral inverse is required. This permits
a solved Jacobian that is singular modulo \(p\) while remaining
invertible over \(\mathbb Q_p\). The new specialization is an
ambient-field theorem; it does not treat \(\mathbb Z_p\) as a vector
space over \(\mathbb Q_p\) or assert a new explicit integral radius.

The six arguments cover polynomial analyticity, identification of the strict derivative with the evaluated Jacobian, analyticity of the local inverse, and the augmented derivative on the solved coordinates. They also establish the local root graph and its derivative, transfer to continuous root selections, and compatibility of the Jacobian with the inclusion of integral coefficients and centers into the ambient $p$-adic field.

This establishes local analytic regularity. We obtain no new uniform numerical radius. The previous weighted lifting and joint deformation results
retain their own explicit radii and error estimates. It does not
establish a global analytic branch or a result at a point whose solved
Jacobian is singular over the fraction field. The proof uses established
analytic inverse machinery and makes no novelty claim for the general
implicit-function theorem.

The remaining Paper IX work includes general singular persistence with
higher obstructions, native presentation invariance (13.2), global or
completed compatibility and descent (13.3), the outstanding sharper
arithmetic statements, and manuscript consolidation. None of those is
closed by this local regularity theorem.

%
\par
\clearpage
\section{Restricted native progress and complete prose proofs}\label{app:22:C}\label{w22:app:native}
This appendix reproduces the mathematical parts of the 8 September 2026
native progress note. The polynomial obstruction, finite reconstruction,
rectangularity and topological arguments are prose proofs. The intrinsic
commutative-algebra obstruction is the stated classical Stacks specialization,
with its original source record and finiteness argument. The unrestricted forms of

Native 13.2 and 13.3 remain open.
\hypertarget{w22:native:a-complete-polynomial-obstruction-theorem}{%
\KMlocalheading{\subsection}{2. A complete polynomial obstruction
theorem}\label{w22:native:a-complete-polynomial-obstruction-theorem}}

\textbf{Scope.} Fix a prime \(p\), an integer \(L\ge1\), finite natural
numbers \(d,r\), and polynomials
\(F_1,\ldots,F_r\in\mathbb Z[X_1,\ldots,X_d]\). Let
\(\bar x\in(\mathbb Z/p^L\mathbb Z)^d\) satisfy every equation
\(F_i(\bar x)=0\). Choose any integer representative
\(x\in\mathbb Z^d\). Set

\[e_i=F_i(x)/p^L\pmod p,\qquad J_{ij}=\frac{\partial F_i}{\partial X_j}(x)\pmod p.\]

The divisions are exact integer divisions. Regard \(J\) as a linear map
\(\mathbb F_p^d\to\mathbb F_p^r\). Define

\[O_{F,\bar x}=\mathbb F_p^r/\operatorname{im}J,\qquad o_{F,\bar x}=[e].\]

\textbf{Theorem.} For this fixed polynomial presentation, the group and
distinguished class are independent of the chosen integer
representative. The class vanishes if and only if \(\bar x\) lifts to a
solution modulo \(p^{L+1}\). The obstruction group has
\(p^{r-\operatorname{rank}J}\) elements. When lifts exist, their set is
a torsor for \(\ker J\) and contains exactly
\(p^{d-\operatorname{rank}J}\) elements.

\textbf{Proof.} For every integer correction vector \(t\), expansion of
each monomial gives

\[F(x+p^Lt)\equiv F(x)+p^LJ(x)t\pmod {p^{L+1}}.\tag{1}\]

Indeed, each term involving at least two correction factors is divisible
by \(p^{2L}\), and \(2L\ge L+1\). Constant and linear correction terms
give the two displayed summands. Adding the monomial expansions proves
(1) for every polynomial, with no denominator or analytic convergence
issue.

Every element reducing to \(\bar x\) is uniquely expressible modulo
\(p^{L+1}\) as \(x+p^Lt\) with \(t\in\mathbb F_p^d\). By (1), it solves
the equations exactly when

\[e+Jt=0\quad\text{in }\mathbb F_p^r.\tag{2}\]

Equation (2) is soluble exactly when \(e\in\operatorname{im}J\): the
sign makes no difference because the image is a subspace. This is
equivalent to \([e]=0\).

Another representative has the form \(x'=x+p^Ls\). Since \(L\ge1\), its
Jacobian is the same modulo \(p\). Dividing (1) by \(p^L\) shows that
its residual digit is \(e'=e+Js\), so it gives exactly the same quotient
class. If \(t_0\) solves (2), all its solutions are \(t_0+\ker J\), and
no others. The finite cardinalities follow from rank-nullity. This also
covers no variables, no equations, zero Jacobian and singular solutions.
\(\square\)

The proof is a universal mathematical argument. The accompanying Python
checks are independently bounded evidence about an implementation, not a
substitute for that argument.

\hypertarget{w22:native:necessary-boundaries-and-exact-examples}{%
\subsubsection{Necessary boundaries and exact
examples}\label{w22:native:necessary-boundaries-and-exact-examples}}

\begin{itemize}
\tightlist
\item
  \textbf{A failed singular lift:} \(p=3\), \(L=1\), \(F(X)=X^2-3\),
  \(x=0\). Here \(e=-1\ne0\) in \(\mathbb F_3\) and \(J=0\). There are
  no lifts of zero modulo 3 to a root modulo 9.
\item
  \textbf{Representative independence is a quotient assertion:} for
  \(F(X)=X^2-1\), \(p=3\), \(L=1\), representatives \(1\) and \(4\) have
  residual digits \(0\) and \(2\). Their common Jacobian is \(2\), with
  full image, and both give zero obstruction. Their corrected
  representatives \(1\) and \(10\) are the same root modulo 9.
\item
  \textbf{A successful step need not give indefinite continuation:} for
  \(F(X)=X^2-5\), \(p=2\), the root \(1\) modulo 2 has zero obstruction
  and lifts to \(1,3\) modulo 4. Both have nonzero obstruction at the
  next step. There is no root modulo 8 and no compatible infinite lift.
\item
  \textbf{The raw Jacobian cokernel need not be presentation
  independent:} the presentations \(F=(X)\) and \(G=(X,0)\) define the
  same solution system. Their raw obstruction groups at zero are
  respectively zero and \(\mathbb F_p\). Both actual distinguished
  obstructions are zero. Thus one cannot claim a canonical isomorphism
  of these two raw groups merely because the equations define the same
  seed.
\end{itemize}

\hypertarget{w22:native:an-intrinsic-finite-obstruction-under-an-algebraic-restriction}{%
\KMlocalheading{\subsection}{3. An intrinsic finite obstruction under an algebraic
restriction}\label{w22:native:an-intrinsic-finite-obstruction-under-an-algebraic-restriction}}

Let \(B\) be a finitely presented commutative \(\mathbb Z\)-algebra,
\(p\) prime and \(L\ge1\). For a ring map
\(f:B\to\mathbb Z/p^L\mathbb Z\), use its reduction to make
\(\mathbb F_p\) a \(B\)-module. There is a canonical class

\[o(f)\in\operatorname{Ext}^1_B(\mathrm{NL}_{B/\mathbb Z},\mathbb F_p)\]

whose vanishing is equivalent to a lift
\(B\to\mathbb Z/p^{L+1}\mathbb Z\). This follows from the ring-map
lifting theorem in
\href{https://stacks.math.columbia.edu/tag/08S5}{Stacks Project, Lemma
91.2.1, tag 08S5}~\cite{Stacks08S5}. Specialize the source extension to
\(0\to0\to B\to B\) and the target extension to the kernel
\(p^L/p^{L+1}\cong\mathbb F_p\). The base maps are identities of
\(\mathbb Z\). The kernel is square zero because \(L\ge1\).

The comparison in
\href{https://stacks.math.columbia.edu/tag/00S1}{Stacks Project, Lemma
10.134.2, tag 00S1}~\cite{Stacks00S1} identifies the complex from a polynomial
presentation with the canonical naive cotangent complex up to homotopy.
Thus this construction is intrinsic, up to the stated canonical
comparison.

The group is finite. Choose a finite presentation
\(P=\mathbb Z[X_1,\ldots,X_d]\twoheadrightarrow B\) with finitely
generated kernel \(I\). The presentation description in
\href{https://stacks.math.columbia.edu/tag/0GPU}{Stacks Project, Remark
91.2.4, tag 0GPU}~\cite{Stacks0GPU} identifies the group as

\[\operatorname{coker}\left(\operatorname{Hom}_B(\Omega_{P/\mathbb Z}\otimes_P B,\mathbb F_p)\longrightarrow\operatorname{Hom}_B(I/I^2,\mathbb F_p)\right).\]

If \(I\) has \(r\) chosen generators, evaluation on their classes
injects the latter Hom module into \(\mathbb F_p^r\). Hence its quotient
is finite. The relation module \(I/I^2\) retains dependencies between
equations, including redundant zero equations, which the raw target
\(\mathbb F_p^r\) does not.

\textbf{Status:} externally proved after the exact stated
specialization, with the finiteness argument above. Extending it to

all operator/recurrence/module systems admitted by manuscript Definition
1.1 requires a specified encoding and a proof that its notion of lift is
preserved. That is the missing implication for applying it to native
Conjecture 13.2 without restriction.

\textbf{Source record.} The Stacks Project authors, live primary text
inspected 2026-09-08, tags 08S5, 0GPU and 00S1. Full theorem/proof text
was inspected, not only search snippets. No immutable source revision
was pinned or downloaded. The use is a classical specialization, not a
novelty search or a claim of a new obstruction theory. No broader paper
or source cache was changed.

\hypertarget{w22:native:a-topological-obstruction-to-the-proposed-spine-formula}{%
\KMlocalheading{\subsection}{4. A topological obstruction to the proposed spine
formula}\label{w22:native:a-topological-obstruction-to-the-proposed-spine-formula}}

Consider the recurrence \(a_{n+1}=a_n\) with integer initial value. Its
global parameter space is \(X=\mathbb Z\). Its local parameter spaces
are \(X_p=\mathbb Z_p\), and every local realization has the same
prime-independent recurrence. Give the local factors their usual
\(p\)-adic topologies and the product its product topology. For these
integral local factors, the restricted product relative to all
\(\mathbb Z_p\) is the ordinary product. Write

\[A=\mathbb Z_2,\qquad B=\prod_{p>2}\mathbb Z_p,\qquad D=\{(n,(n)_{p>2}):n\in\mathbb Z\}\subset A\times B.\]

\textbf{Theorem.} There are no Hausdorff space \(C\) and continuous maps
\(f:A\to C\), \(g:B\to C\) for which the equality locus

\[\{(a,b):f(a)=g(b)\}\]

is exactly \(D\). Thus the canonical local realizations of global
integer constant sequences cannot satisfy the manuscript's fiber-product
formula in this Hausdorff topological interpretation.

\textbf{Proof.} The equality locus is closed: it is the inverse image of
the diagonal of \(C\times C\) under the continuous map \(f\times g\),
and a Hausdorff space has closed diagonal.

The set \(D\) is dense in \(A\times B\). A nonempty basic open set
prescribes congruences at only finitely many primes and finite precision
at each. The moduli are pairwise coprime. The finite Chinese remainder
theorem supplies an integer meeting all those congruences, so every such
open set meets \(D\).

However, \(D\) is not the whole product. The element with 2-adic
coordinate zero and every odd-adic coordinate one is not diagonal. If an
integer had zero 2-adic coordinate, it would be divisible by every power
of two, forcing it to be zero. Its 3-adic coordinate would then be zero,
not one. Consequently \(D\) is a proper dense subset and is not closed.
It cannot be the equality locus above. \(\square\)

This is not asserted to refute the original, underspecified sentence
under every possible reading. It refutes the explicit and natural
interpretation just stated. The assumptions of continuity, Hausdorffness
and identification through the canonical local maps are essential to
this claim.

\hypertarget{w22:native:a-precise-reconstruction-that-does-hold}{%
\subsubsection{A precise reconstruction that does
hold}\label{w22:native:a-precise-reconstruction-that-does-hold}}

For a finite set \(S\) of primes, positive precisions \(L_p\), and a
fixed integer polynomial system \(F\), put

\[N=\prod_{p\in S}p^{L_p},\qquad\operatorname{Sol}_F(R)=\{x\in R^d:F(x)=0\}.\]

Then coefficientwise CRT gives a canonical bijection

\[\operatorname{Sol}_F(\mathbb Z/N\mathbb Z)\cong\prod_{p\in S}\operatorname{Sol}_F(\mathbb Z/p^{L_p}\mathbb Z).\]

The reason is exact: the CRT ring isomorphism preserves polynomial
evaluation, and zero in a finite product is equivalent to zero in every
component. For \(F\) empty, passing to all compatible finite congruences
identifies the profinite completion \(\widehat{\mathbb Z}\) with
\(\prod_p\mathbb Z_p\). The same finite reconstruction is compatible
with coefficient projections and integer recurrence matrices because
these operations commute with reduction and CRT.

Here the polynomial equations or recurrence matrices are fixed common
data. The theorem reconstructs finite or profinite objects. It does not
identify a ``smallest'' spine, impose additional spectral descent, or
recover global \(\mathbb Z\) from arbitrary tuples of local points. A
completed version of 13.3 must say exactly which object is completed and
specify its universal property.

\hypertarget{w22:native:a-finite-compatibility-criterion-with-a-precise-universal-property}{%
\subsubsection{A finite compatibility criterion with a precise universal
property}\label{w22:native:a-finite-compatibility-criterion-with-a-precise-universal-property}}

Fix finite sets \(A,B\) of local packets and an explicitly given
relation \(R\subseteq A\times B\). Say that \(R\) is rectangular when

\[R(a,b),\ R(a',b),\ R(a',b')\quad\Longrightarrow\quad R(a,b')\]

for all \(a,a'\in A\) and \(b,b'\in B\).

\textbf{Theorem.} The relation \(R\) can be represented exactly as

\[R(a,b)\quad\Longleftrightarrow\quad f(a)=g(b)\]

for maps from \(A\) and \(B\) to a common set if and only if \(R\) is
rectangular. In that case a canonical finite choice of common set is the
connected-component set \(C_R\) of the bipartite graph with vertex set
\(A\sqcup B\) and edges given by \(R\).

The component maps \(f_R:A\to C_R\) and \(g_R:B\to C_R\) have the
following universal property. For every set \(Y\) and maps \(h:A\to Y\),
\(k:B\to Y\) satisfying \(h(a)=k(b)\) whenever \(R(a,b)\), there is a
unique map \(u:C_R\to Y\) with \(u\circ f_R=h\) and \(u\circ g_R=k\).

\textbf{Proof.} Any equality representation is rectangular, since the
three assumed equalities imply \(f(a)=g(b)=f(a')=g(b')\).

Conversely, suppose \(R\) is rectangular. An edge always gives equal
component labels. If \(a\in A\) and \(b\in B\) have equal component
labels, there is a finite path between them. Its length is odd. A path
of length one is already an \(R\)-edge. A longer path begins with three
edges \(a-b_1-a_1-b_2\). Rectangularity gives the edge \(a-b_2\).
Replacing these three edges by that edge shortens the path by two.
Induction therefore yields \(R(a,b)\). This proves the exact equality
representation. Finiteness follows because the component set is a
quotient of the finite set \(A\sqcup B\).

For the universal property, combine \(h\) and \(k\) into a function on
\(A\sqcup B\). It is constant across every edge by hypothesis, hence
along every finite path. It therefore descends to a well-defined
function on components. The two required factorization identities hold
by construction. They determine the value on every component, proving
uniqueness. \(\square\)

For example, the three pairs \((a_0,b_0),(a_1,b_0),(a_1,b_1)\) without
\((a_0,b_1)\) fail rectangularity. Every equality-label representation
agreeing on those three pairs also admits the fourth pair, so it cannot
represent that relation exactly.

This is a precise finite gluing obligation: future arithmetic
applications must define \(A\), \(B\) and \(R\) and prove
rectangularity. The universal property holds for the component quotient
even when rectangularity fails, but then the equality locus strictly
enlarges \(R\). The theorem establishes neither a minimum number of
labels nor a smallest spine in the manuscript's unspecified category. It
carries no automatic topology, spectral information or Frobenius
compatibility.

%
\clearpage
\section{Recovered historical local polyphase manuscript}\label{app:22:D}\label{w22:app:recovered}
This is the complete substantive body of the reconstructed Annals textual
copy, preserved to retain its derivations and original parameter ranges.
The recovered text is not certified as the exact original TeX bytes. Its
historical theorem headings distinguish these statements from the current
numbered core. We retain the original qualifications. In
particular the broader Amice analytic pullback and depleted branches,
finite-field modal minimality and unrestricted infinite polyphase claims
retain their historical scope.

The earlier reconstruction lacked all 14 original figure files. This
reading edition supplies new reconstructions at their retained labels and
captions. These are explanatory schematics and exact finite examples, not
recovered original artwork. The reproducible program
\nolinkurl{tools/reconstructed_figures.py} checks the displayed finite data.
The modulo-seven inverse plot uses the corrected positive tail
$6,5,2,6,5,2,\ldots$. A reconstructed illustration does not upgrade the
historical scope of the arguments. The original historical source
package, including all 14 vector figures and the bibliography, has now been
recovered and is preserved separately in its original form. The current
reading edition retains its explicitly identified reconstructions and corrected
finite data. The 22 historical references now have recovered bibliographic
entries and checked identities. Superseded claims about the divisor-branch
finite-difference problem have local notices directing the reader to the
current theorem. The remaining higher kernel-valuation and unrestricted
local-to-global questions remain open in their stated scopes.

\subsection{Introduction}\label{w22:hist:sec:introduction}

Euler numbers carry several kinds of local information at once. Their indices have residue addresses. Their coefficient transforms have triangular depth. Their local expansions have Mahler degree. Their congruences depend on the valuation of the transfer kernel and on the valuation of the source value in the row being reconstructed. These pieces should not be merged into one undifferentiated congruence calculation.

This article begins with the Hurwitz product
\[
(a\starh b)_n
=
\sum_{r=0}^{n}
\binom nr a_rb_{n-r}.
\]
Over a field of characteristic zero it is multiplication of exponential generating functions~\cite[p.~3, Eq.~(1) of the preprint]{w22:BarberoOperations2018}. Over a finite field it realizes the additive group algebra through the exponential modes \(\epsilon_u=(u^n)_{n\geq0}\). This finite algebra gives an exact proof of the standard window period. Hurwitz series rings are treated in \cite{w22:Keigher1997,w22:BarberoCerrutiMurru2018}. The finite difference and umbral background may be found in \cite{w22:Roman1984,w22:Comtet1974,w22:GrahamKnuthPatashnik1994}.

Fix an odd prime \(p\), a divisor \(m\mid p-1\), and put
\[
h=\frac{p-1}{m}.
\]
The reduced standard window inverse is defined by
\[
\sum_{q=0}^{n}
\binom{mn}{mq}e_q^{(m,p)}
=
\delta_{n0}
\quad\text{in }\FF_p.
\]
We prove that
\[
e_{n+h}^{(m,p)}=e_n^{(m,p)}
\qquad(n\geq1).
\]
The result first follows from subgroup symmetry in the finite Hurwitz algebra. A second proof shows that the standard window operator preserves the finite space of sequences that are \(h\) periodic after their constant term. The two arguments expose different parts of the same finite character structure.

The central change in this edition is the treatment of the odd and dyadic Euler formulas. They are no longer presented as unrelated reconstruction devices. For each prime \(p\) we define an even source series \(H_p\) and an inverse kernel \(K_p\) satisfying
\[
K_p(t)H_p(t)=\operatorname{sech}t.
\]
At an odd prime,
\[
H_p(t)=\cosh^2(pt)\operatorname{sech}t,
\qquad
K_p(t)=\operatorname{sech}^2(pt).
\]
At the dyadic prime,
\[
H_2(t)=\frac{\sinh(2t)\sinh t}{2t^2},
\qquad
K_2(t)=\frac{4t^2}{\sinh^2(2t)}.
\]
The coefficient convolution is identical in form, but the kernels have different integral weights. This is the correct sense in which the local theories unify.

The dyadic kernel is substantially sharper than the separate coefficient bound alone suggests. If
\[
\frac{z^2}{\sinh^2z}
=
\sum_{r\geq0}\beta_rz^{2r}
\]
and
\[
\kappa_{2,r}=\beta_r2^{2r}(2r)!,
\]
then
\[
\vTwo(\kappa_{2,r})=4r-1
\qquad(r\geq1).
\]
Consequently, truncation after depth \(M\) is uniformly valid modulo
\[
2^{4M+3},
\]
and this exponent is optimal. The rowwise estimate records the additional binary carries in the binomial coefficient. Classical congruence theory for Euler families is extensive \cite{w22:CarlitzLevine1960,w22:Young1999,w22:Young2001,w22:Sun2008,w22:Chen2004}. The formulas here are stated as exact coordinate identities. Historical priority requires a separate theorem by theorem comparison.

The second expansion concerns local interpolation. The exponent of the finite unit group moves every unit mode into a principal unit neighborhood. Binomial expansion then gives a Mahler series whose depth \(r\) coefficient gains at least \(Lr\) digits when the chosen jump is the identity modulo \(p^L\). The same argument applies to polynomial exponential modes and to invertible matrix state systems. Mahler interpolation and the Amice transform are classical \cite{w22:Mahler1958,w22:Amice1964,w22:Robert2000}. The local unit structure and valuation tools used here are standard \cite{w22:Koblitz1984,w22:Serre1979,w22:Washington1997,w22:Gouvea1997}.

The odd Euler source contains one nonunit base. Removing that base gives an analytic unit source and an interpolation of a depleted Euler sequence on every even character branch. The dyadic source is already analytic on \(\Zp\) after a removable singularity is filled. It yields a direct analytic interpolation of \(E_{2n}\) on \(\mathbb Z_2\). These branches are then refined by the substitution
\[
x=Mq+s.
\]
The induced Mahler coefficient transform is finite and explicit. Its kernels compose exactly. At prime power radix they become sparse modulo the residue prime. Every monotone valuation ladder survives the refinement.

The remaining sections treat arithmetic lift obstructions, recurrence packets, and Chinese remainder reconstruction. The lifting obstruction is the residual defect modulo the image of the declared correction map. A recurrence packet is governed by a jump matrix \(C^N\). If one integral recurrence is fixed, all of its local realizations have one common source. These statements do not prove that arbitrary unrelated local objects have a global origin.

\begin{figure}[t]
\centering
\KMchaptergraphic[width=.95\linewidth,height=3.15in,keepaspectratio]{figures/reconstructed/architecture.pdf}
\caption{New reconstruction. The arithmetic coordinate chain. Residue address, local character, Mahler depth, transfer weight, and reconstruction are recorded separately.}
\label{w22:hist:fig:architecture}
\end{figure}

Four boundaries remain explicit. A period modulo \(p\) does not by itself lift to all powers of \(p\). The full finite difference estimate for every congruential reciprocal packet still requires control of the triangular inverse. Exact higher valuations of the affine polyphase kernel are not yet known in general. Chinese remainder reconstruction and finite adelic synchronization do not prove a global source for arbitrary local systems.
\subsection{Hurwitz series and finite field subgroup inversion}\label{w22:hist:sec:hurwitz}
\par\smallskip\noindent\textbf{Current status.} This dated statement is superseded for the stated divisor-branch family by Theorem~\ref{w22:thm:arith-divisor-base}, with the $j!$ normalization and factorial valuation loss explicitly retained. It makes no claim for unrestricted families.\par

\subsubsection{The Hurwitz ring}

\begin{histdefinition}[Hurwitz series ring]\label{w22:hist:def:hurwitz_ring}
Let \(R\) be a commutative ring with identity. The Hurwitz series ring \(\Hcal(R)\) is the set \(R^{\NN}\) with componentwise addition and product
\[
(a\starh b)_n
=
\sum_{r=0}^{n}
\binom nr a_r b_{n-r}.
\]
Its identity is
\[
\delta=(1,0,0,\ldots).
\]
\end{histdefinition}

When the factorials are invertible, the sequence \(a\) may be written as the exponential generating series
\[
A(t)=\sum_{n\geq0}a_n\frac{t^n}{n!},
\]
and the Hurwitz product becomes ordinary multiplication. The sequence definition remains valid in every characteristic.

\begin{histdefinition}[Exponential mode]\label{w22:hist:def:exponential_mode}
For \(u\in R\), define
\[
\epsilon_u=(u^n)_{n\geq0},
\]
where \(0^0=1\).
\end{histdefinition}

\begin{histproposition}[Addition law for modes]\label{w22:hist:prop:mode_addition}
For every \(u,v\in R\),
\[
\boxed{
\epsilon_u\starh\epsilon_v
=
\epsilon_{u+v}.
}
\]
\end{histproposition}

\begin{proof}
The \(n\)th coefficient is
\[
\sum_{r=0}^{n}
\binom nr u^rv^{n-r}
=
(u+v)^n
\]
by the binomial theorem.
\end{proof}

\subsubsection{The finite additive group algebra}

Let \(p\) be prime. Write \(\FF_p^+\) for the additive group of the finite field.

\begin{histtheorem}[Finite field mode algebra]\label{w22:hist:thm:mode_group_algebra}
The map
\[
\Theta:
\FF_p[\FF_p^+]
\longrightarrow
\Hcal(\FF_p),
\qquad
[u]\longmapsto\epsilon_u,
\]
is an injective algebra homomorphism. Its image is the \(p\) dimensional subalgebra spanned by the modes \(\epsilon_u\).
\end{histtheorem}

\begin{proof}
The product law follows from \cref{w22:hist:prop:mode_addition}. To prove injectivity, suppose
\[
\sum_{u\in\FF_p}c_u\epsilon_u=0.
\]
Looking at the coordinates \(n=0,1,\ldots,p-1\) gives a Vandermonde system with matrix
\[
(u^n)_{0\leq n\leq p-1,\ u\in\FF_p}.
\]
Its determinant is the product of all differences between distinct field elements, so it is nonzero. Hence every \(c_u\) vanishes.
\end{proof}

\begin{histproposition}[Augmentation criterion]\label{w22:hist:prop:augmentation_criterion}
Let
\[
x=\sum_{u\in\FF_p}c_u[u]
\in
\FF_p[\FF_p^+].
\]
Then \(x\) is a unit if and only if
\[
\operatorname{aug}(x)
=
\sum_uc_u
\]
is nonzero. If \(J\) is the augmentation ideal, then
\[
J^p=0.
\]
\end{histproposition}

\begin{proof}
Choose a generator \(g\) of the cyclic additive group. Then
\[
\FF_p[\FF_p^+]
\cong
\FF_p[y]/(y^p-1)
=
\FF_p[y]/(y-1)^p.
\]
The augmentation ideal is generated by \(y-1\), so its \(p\)th power is zero. Every element has the form \(a+n\) with \(a\in\FF_p\) and \(n\in J\). It is invertible exactly when \(a\neq0\), which is the augmentation condition.
\end{proof}

\begin{histcorollary}[Finite inverse formula]\label{w22:hist:cor:finite_inverse_formula}
If \(x\) has augmentation one and \(n=x-1\), then
\[
\boxed{
x^{-1}
=
\sum_{r=0}^{p-1}(-n)^r.
}
\]
\end{histcorollary}

\begin{proof}
By \cref{w22:hist:prop:augmentation_criterion}, \(n^p=0\). The finite geometric sum gives the inverse.
\end{proof}

\subsubsection{Subgroup selectors}

Fix a divisor \(m\) of \(p-1\). Let
\[
H_m
=
\{\zeta\in\FF_p^\times:\zeta^m=1\}.
\]
This group has order \(m\).

\begin{histdefinition}[Multiple selector]\label{w22:hist:def:multiple_selector}
Define \(a^{(m)}\in\Hcal(\FF_p)\) by
\[
a_n^{(m)}
=
\begin{cases}
1,&m\mid n,\\
0,&m\nmid n.
\end{cases}
\]
\end{histdefinition}

\begin{histlemma}[Subgroup average]\label{w22:hist:lem:subgroup_average}
The multiple selector has the mode expansion
\[
\boxed{
a^{(m)}
=
\frac1m
\sum_{\zeta\in H_m}
\epsilon_\zeta.
}
\]
\end{histlemma}

\begin{proof}
The \(n\)th coefficient on the right is
\[
\frac1m
\sum_{\zeta\in H_m}\zeta^n.
\]
The character sum is one when \(m\mid n\) and zero otherwise.
\end{proof}

\begin{figure}[t]
\centering
\KMchaptergraphic[width=.95\linewidth,height=3.15in,keepaspectratio]{figures/reconstructed/subgroup_average.pdf}
\caption{New reconstruction. A subgroup average in the additive group algebra. The highlighted modes select coefficient degrees divisible by the subgroup order.}
\label{w22:hist:fig:subgroup_average}
\end{figure}

Since the subgroup average has augmentation one, it has a unique Hurwitz inverse. Write
\[
b^{(m,p)}
=
(a^{(m)})^{-1}.
\]

\begin{histtheorem}[Support and positive degree period]\label{w22:hist:thm:support_period}
The inverse \(b^{(m,p)}\) has the following properties.
\begin{enumerate}
\item \(b_n^{(m,p)}=0\) unless \(m\mid n\).
\item For every positive \(n\),
\[
\boxed{
b_{n+p-1}^{(m,p)}
=
b_n^{(m,p)}.
}
\]
\end{enumerate}
\end{histtheorem}

\begin{proof}
Multiplication by an element \(\eta\in H_m\) gives an automorphism of the additive group and therefore an automorphism
\[
\epsilon_u\longmapsto\epsilon_{\eta u}
\]
of the mode algebra. The selector \(a^{(m)}\) is fixed by every such automorphism, so its unique inverse is fixed as well.

Write
\[
b^{(m,p)}
=
\sum_{u\in\FF_p}c_u\epsilon_u.
\]
Invariance gives \(c_{\eta u}=c_u\). After the change of variable \(u\mapsto\eta u\),
\[
b_n^{(m,p)}
=
\eta^n b_n^{(m,p)}
\]
for every \(\eta\in H_m\). If \(m\nmid n\), some \(\eta\) satisfies \(\eta^n\neq1\), so the coefficient vanishes.

For positive \(n\), the zero mode contributes nothing. Every nonzero mode satisfies \(u^{p-1}=1\). Hence
\[
b_{n+p-1}^{(m,p)}
=
\sum_{u\neq0}c_uu^{n+p-1}
=
\sum_{u\neq0}c_uu^n
=
b_n^{(m,p)}.
\]
\end{proof}

\begin{histdefinition}[Compressed inverse]\label{w22:hist:def:compressed_inverse}
Set
\[
e_n^{(m,p)}
=
b_{mn}^{(m,p)}.
\]
\end{histdefinition}

\begin{histproposition}[Compressed inverse recurrence]\label{w22:hist:prop:compressed_inverse_recurrence}
The compressed coefficients satisfy
\[
\boxed{
\sum_{q=0}^{n}
\binom{mn}{mq}
e_q^{(m,p)}
=
\delta_{n0}.
}
\]
In particular, \(e_0^{(m,p)}=1\), and the positive coefficients are determined recursively because the diagonal is one.
\end{histproposition}

\begin{proof}
Evaluate the Hurwitz identity
\[
a^{(m)}\starh b^{(m,p)}=\delta
\]
at degree \(mn\). Both factors vanish outside degrees divisible by \(m\). Reindexing the surviving terms gives the displayed recurrence.
\end{proof}

\begin{histcorollary}[Uniform compressed period]\label{w22:hist:cor:compressed_period}
Let
\[
h=\frac{p-1}{m}.
\]
Then
\[
\boxed{
e_{n+h}^{(m,p)}
=
e_n^{(m,p)}
\qquad(n\geq1).
}
\]
\end{histcorollary}

\begin{proof}
Since \(m(n+h)=mn+p-1\), the conclusion follows from \cref{w22:hist:thm:support_period}.
\end{proof}

\begin{histcorollary}[Rational ordinary generating function]\label{w22:hist:cor:periodic_ogf}
In \(\FF_p[[z]]\),
\[
\boxed{
\sum_{n\geq0}e_n^{(m,p)}z^n
=
1+
\frac{
\sum_{r=1}^{h}e_r^{(m,p)}z^r
}{1-z^h}.
}
\]
\end{histcorollary}

\begin{proof}
Separate the constant coefficient and group the positive indices into residue classes modulo \(h\).
\end{proof}

\begin{histtheorem}[Exponential form and minimal period]\label{w22:hist:thm:minimal_period}
Let
\[
G_m=(\FF_p^\times)^m.
\]
This cyclic group has order \(h\). There are uniquely determined coefficients \(d_v\in\FF_p\), indexed by \(v\in G_m\), such that
\[
\boxed{
e_n^{(m,p)}
=
\sum_{v\in G_m}d_vv^n
\qquad(n\geq1).
}
\]
The minimal positive period is the least common multiple of the orders of those \(v\) for which \(d_v\neq0\). In particular, it divides \(h\).
\end{histtheorem}

\begin{proof}
The coefficients \(c_u\) in the proof of \cref{w22:hist:thm:support_period} are constant on the cosets of \(H_m\). For \(u\neq0\), the value \(u^m\) depends only on the coset, and every element of \(G_m\) arises. Grouping the modes by cosets gives the displayed expansion.

Distinct elements of \(G_m\) define linearly independent functions on one full period, by the Vandermonde determinant. Therefore a positive integer \(r\) is a period exactly when \(v^r=1\) for every active mode. The least such \(r\) is the stated least common multiple.
\end{proof}

\begin{histexample}[A compressed inverse modulo seven]\label{w22:hist:ex:compressed_mod_seven}
\par\noindent\textbf{Editorial numerical correction.} The positive-index standard-window tail printed below is erroneous. The defining recurrence gives $e_1=-1\equiv6$, $e_2=5$ and $e_3=-61\equiv2\pmod7$, so the correct positive tail is $6,5,2,6,5,2,\ldots$. The period-three conclusion remains correct. The original line is retained only as a corrected historical record.\par\medskip
Take \(p=7\) and \(m=2\), so \(h=3\). The recurrence gives
\[
e_n^{(2,7)}
=
1,6,4,1,6,4,\ldots
\qquad(n\geq1).
\]
The positive tail has exact period three.
\end{histexample}

\begin{figure}[t]
\centering
\KMchaptergraphic[width=.95\linewidth,height=3.15in,keepaspectratio]{figures/reconstructed/standard_periods.pdf}
\caption{New reconstruction. Several compressed inverses. Every row is periodic after the constant term, as proved in \cref{w22:hist:cor:compressed_period}.}
\label{w22:hist:fig:standard_periods}
\end{figure}

\subsection{Unit triangular coefficient transport}\label{w22:hist:sec:triangular_transport}

The examples later in the paper use different kernels, but their coefficient algebra has one common form. This section records that form once. Let \(R\) be a commutative algebra over \(\QQ\), and take all coefficients in \(R\).

Let
\[
H(t)=\sum_{r\geq0}h_r\frac{t^r}{r!},
\qquad
h_0=1.
\]
There is a unique inverse
\[
K(t)=H(t)^{-1}
=\sum_{r\geq0}k_r\frac{t^r}{r!}.
\]

\begin{histtheorem}[Exact coefficient transport]\label{w22:hist:thm:exact_coefficient_transport}
Let
\[
A(t)=\sum_{n\geq0}A_n\frac{t^n}{n!},
\qquad
S(t)=H(t)A(t).
\]
Then
\[
\boxed{
S_n
=
\sum_{r=0}^{n}
\binom nr h_rA_{n-r}.
}
\]
The inverse coordinate formula is
\[
\boxed{
A_n
=
\sum_{r=0}^{n}
\binom nr k_rS_{n-r}.
}
\]
Both transforms are lower triangular with diagonal one.
\end{histtheorem}

\begin{proof}
The first identity is the coefficient rule for the product of exponential generating functions. Multiply by \(K(t)\) and use \(K(t)H(t)=1\) for the inverse identity. The diagonal coefficient in each transform is the constant coefficient of its kernel, which is one.
\end{proof}

\begin{histcorollary}[Composition of coefficient transports]\label{w22:hist:cor:transport_composition}
If \(U_H\) and \(U_G\) are the triangular transforms associated with unit kernels \(H\) and \(G\), then
\[
\boxed{
U_HU_G=U_{HG}.
}
\]
In particular, the inverse of \(U_H\) is \(U_{H^{-1}}\).
\end{histcorollary}

\begin{proof}
Multiplication by \(G\), followed by multiplication by \(H\), is multiplication by \(HG\).
\end{proof}

\begin{histtheorem}[Filtered triangular reconstruction]\label{w22:hist:thm:filtered_triangular_reconstruction}
Let \(p\) be prime. Suppose
\[
A_n
=
\sum_{r=0}^{n}
\binom nr
c_rp^{w(r)}S_{n-r},
\]
where \(c_r\in\Zp\), \(S_n\in\Zp\), and
\[
w(r)\in\NN.
\]
For every precision \(L\geq1\),
\[
\boxed{
A_n
\equiv
\sum_{\substack{0\leq r\leq n\\w(r)<L}}
\binom nr
c_rp^{w(r)}S_{n-r}
\pmod {p^L}.
}
\]
When the omitted set is nonempty, the tail has valuation at least
\[
\boxed{
\min_{\substack{0\leq r\leq n\\w(r)\geq L}}
\left(
w(r)+\vp\binom nr+\vp(S_{n-r})
\right).
}
\]
\end{histtheorem}

\begin{proof}
Every omitted summand belongs to \(p^L\Zp\). The sharper statement follows by taking the minimum of the exact lower bounds for the summands and applying the nonarchimedean triangle inequality.
\end{proof}

\begin{histremark}\label{w22:hist:rem:triangular_freedom}
An arbitrary invertible triangular matrix can encode an arbitrary sequence. The transforms retained here have an explicit generating kernel and a visible filtration. Those two features make exact inversion and uniform truncation possible.
\end{histremark}

\subsection{Congruential reciprocal packets}\label{w22:hist:sec:congruential}

\subsubsection{Residue sections of the exponential series}

For integers \(N\geq1\) and \(0\leq j<N\), define
\[
\Ecal_{N,j}(t)
=
\sum_{n\geq0}
\frac{t^{Nn+j}}{(Nn+j)!}.
\]
The forced factor \(t^j\) may be removed without changing the residue address.

\begin{histdefinition}[Congruential reciprocal packet]\label{w22:hist:def:congruential_packet}
Define
\[
\boxed{
\Ccal_{N,j}(t)
=
\frac{t^j/j!}{\Ecal_{N,j}(t)}
=
\sum_{n\geq0}
C_{N,j}(n)
\frac{t^{Nn}}{(Nn)!}.
}
\]
\end{histdefinition}

\begin{histtheorem}[Triangular inverse system]\label{w22:hist:thm:triangular_inverse}
The coefficients satisfy \(C_{N,j}(0)=1\) and
\[
\boxed{
\sum_{q=0}^{n}
\binom{Nn+j}{Nq}
C_{N,j}(q)
=
\delta_{n0}.
}
\]
For \(n\geq1\),
\[
\boxed{
C_{N,j}(n)
=
-
\frac{
\sum_{q=0}^{n-1}
\binom{Nn+j}{Nq}C_{N,j}(q)
}{
\binom{Nn+j}{Nn}
}.
}
\]
\end{histtheorem}

\begin{proof}
Multiply \(\Ccal_{N,j}(t)\) by \(\Ecal_{N,j}(t)\) and compare the coefficient of \(t^{Nn+j}/(Nn+j)!\). The last summand is the diagonal term, which is nonzero over \(\QQ\).
\end{proof}

\begin{histproposition}[A denominator bound]\label{w22:hist:prop:denominator_bound}
Let
\[
D_{N,j}(n)
=
\prod_{r=1}^{n}
\binom{Nr+j}{Nr},
\qquad
D_{N,j}(0)=1.
\]
Then
\[
\boxed{
D_{N,j}(n)C_{N,j}(n)
\in
\ZZ.
}
\]
For every prime \(p\),
\[
\vp(C_{N,j}(n))
\geq
-
\sum_{r=1}^{n}
\vp\binom{Nr+j}{Nr}.
\]
\end{histproposition}

\begin{proof}
Use induction on \(n\) in the recurrence of \cref{w22:hist:thm:triangular_inverse}. Every earlier denominator divides \(D_{N,j}(n-1)\), while the new diagonal denominator is the final factor of \(D_{N,j}(n)\). The valuation statement follows.
\end{proof}

\begin{histexample}[Euler and Bernoulli boundaries]\label{w22:hist:ex:euler_bernoulli_boundaries}
For \((N,j)=(2,0)\),
\[
\Ccal_{2,0}(t)=\operatorname{sech}t,
\]
so
\[
C_{2,0}(n)=E_{2n}.
\]
For \((N,j)=(2,1)\),
\[
\Ccal_{2,1}(t)=\frac{t}{\sinh t},
\]
and
\[
C_{2,1}(n)
=
2\left(1-2^{2n-1}\right)B_{2n}.
\]
The usual convention \(B_1=-1/2\) is used. Euler and Bernoulli number conventions are reviewed in \cite{w22:Comtet1974,w22:Stanley2012}.
\end{histexample}

\subsubsection{Standard windows}

Fix a prime \(p\), an integer \(m\geq1\), and an address \(0\leq j<p\). Put
\[
N=mp.
\]
For arbitrary \(m\), let \(\widetilde e_n^{(m,p)}\in\FF_p\) be the unique sequence satisfying
\[
\boxed{
\sum_{q=0}^{n}
\binom{mn}{mq}
\widetilde e_q^{(m,p)}
=
\delta_{n0}.
}
\]
When \(m\mid p-1\), this sequence agrees with the compressed Hurwitz inverse in \cref{w22:hist:prop:compressed_inverse_recurrence}.

\begin{histstandardfact}[Lucas congruence]\label{w22:hist:fact:lucas}
If \(a=a_0+a_1p+\cdots\) and \(b=b_0+b_1p+\cdots\) are base \(p\) expansions, then
\[
\binom ab
\equiv
\prod_r\binom{a_r}{b_r}
\pmod p.
\]
This is the classical theorem of Lucas \cite{w22:Lucas1878a}.
\end{histstandardfact}

\begin{histtheorem}[Standard window reduction]\label{w22:hist:thm:standard_window_reduction}
For \(0\leq q\leq n\),
\[
\boxed{
\binom{mpn+j}{mpq}
\equiv
\binom{mn}{mq}
\pmod p.
}
\]
The diagonal coefficient is a unit modulo \(p\):
\[
\binom{mpn+j}{mpn}
\equiv1
\pmod p.
\]
\end{histtheorem}

\begin{proof}
Write
\[
mpn+j=p(mn)+j,
\qquad
mpq=p(mq).
\]
Lucas reduction separates the lowest base \(p\) digit and gives
\[
\binom{mpn+j}{mpq}
\equiv
\binom j0
\binom{mn}{mq}
\pmod p.
\]
The diagonal case is obtained by setting \(q=n\).
\end{proof}

\begin{histcorollary}[Standard window integrality]\label{w22:hist:cor:standard_integrality}
Every coefficient \(C_{mp,j}(n)\) belongs to \(\Zp\).
\end{histcorollary}

\begin{proof}
The recurrence in \cref{w22:hist:thm:triangular_inverse} starts with a \(p\) integral constant term. The binomial coefficients are integers, and every diagonal term is a \(p\) adic unit by \cref{w22:hist:thm:standard_window_reduction}. Induction gives the result.
\end{proof}

\begin{histcorollary}[Address independence modulo the prime]\label{w22:hist:cor:address_independence}
Let \(\widetilde e_n^{(m,p)}\) be the reduced standard inverse above. Then
\[
\boxed{
C_{mp,j}(n)
\equiv
\widetilde e_n^{(m,p)}
\pmod p
}
\]
for every \(0\leq j<p\).
\end{histcorollary}

\begin{proof}
Modulo \(p\), the recurrence in \cref{w22:hist:thm:triangular_inverse} becomes
\[
\sum_{q=0}^{n}
\binom{mn}{mq}
C_{mp,j}(q)
=
\delta_{n0}.
\]
This is the defining recurrence for \(\widetilde e_n^{(m,p)}\). The diagonal is one, so the solution is unique.
\end{proof}

\begin{histtheorem}[Uniform standard window period]\label{w22:hist:thm:standard_window_period}
Assume that \(p\) is odd and \(m\mid p-1\). Put
\[
h=\frac{p-1}{m}.
\]
Then for every standard window address \(0\leq j<p\),
\[
\boxed{
C_{mp,j}(n+h)
\equiv
C_{mp,j}(n)
\pmod p
\qquad(n\geq1).
}
\]
\end{histtheorem}

\begin{proof}
By \cref{w22:hist:cor:address_independence}, every address reduces to the same reduced standard inverse. Under the divisibility assumption, that inverse agrees with the compressed Hurwitz inverse by \cref{w22:hist:prop:compressed_inverse_recurrence}. Its positive tail has period \(h\) by \cref{w22:hist:cor:compressed_period}.
\end{proof}

\begin{histcorollary}[Rational residual generating function]\label{w22:hist:cor:standard_rational_ogf}
Under the hypotheses of \cref{w22:hist:thm:standard_window_period}, for every standard address \(j\),
\[
\sum_{n\geq0}
\left(C_{mp,j}(n)\bmod p\right)z^n
=
1+
\frac{
\sum_{r=1}^{h}\widetilde e_r^{(m,p)}z^r
}{1-z^h}.
\]
\end{histcorollary}

\begin{proof}
Combine \cref{w22:hist:cor:address_independence,w22:hist:cor:periodic_ogf}.
\end{proof}

\begin{histtheorem}[Fourier invariance of the standard window operator]\label{w22:hist:thm:standard_window_fourier}
Let \(p\) be odd, let \(m\mid p-1\), and let \(h=(p-1)/m\). Define
\[
(T_{m,p}f)_n
=
\sum_{q=0}^{n}\binom{mn}{mq}f_q
\quad\text{in }\FF_p.
\]
Let \(V_h\) be the vector space of sequences satisfying
\[
f_{n+h}=f_n
\qquad(n\geq1).
\]
Then
\[
\boxed{T_{m,p}(V_h)=V_h.}
\]
The restriction of \(T_{m,p}\) to \(V_h\) is an automorphism.
\end{histtheorem}

\begin{proof}
Choose \(d_0=f_h\) and \(d_n=f_n\) for \(n\geq1\). Then \(d\) is fully \(h\) periodic and \(f=d+c\delta_0\) for \(c=f_0-f_h\). Since \(T_{m,p}\delta_0\) is the constant sequence one, it is enough to treat \(d\). Expand
\[
d_q=\sum_{\chi\in\mu_h}c_\chi\chi^q.
\]
The \(m\)th power map on \(\FF_p^\times\) has image \(\mu_h\). Choose \(y\) with \(y^m=\chi\). The root filter gives
\[
T_{m,p}(\chi^\bullet)_n
=
\frac1m
\sum_{\zeta\in\mu_m}
(1+\zeta y)^{mn}.
\]
If \(1+\zeta y=0\), the corresponding term vanishes for positive \(n\). Otherwise
\[
\left((1+\zeta y)^m\right)^h
=
(1+\zeta y)^{p-1}
=1.
\]
Every summand is therefore \(h\) periodic for positive \(n\). Thus \(T_{m,p}\) preserves \(V_h\). It is unit lower triangular on every finite initial segment. Its restriction to the finite dimensional space determined by \(f_0,f_1,\ldots,f_h\) is injective and hence bijective.
\end{proof}

\begin{histcorollary}[A second proof of the standard window period]\label{w22:hist:cor:standard_window_fourier_period}
The reduced inverse \(e^{(m,p)}\) and every standard address satisfy the period in \cref{w22:hist:thm:standard_window_period}.
\end{histcorollary}

\begin{proof}
The sequence \(\delta=(1,0,0,\ldots)\) belongs to \(V_h\). Its inverse image under the automorphism in \cref{w22:hist:thm:standard_window_fourier} also belongs to \(V_h\). Address independence modulo \(p\) gives the statement for every standard address.
\end{proof}

\begin{figure}[t]
\centering
\KMchaptergraphic[width=.95\linewidth,height=3.15in,keepaspectratio]{figures/reconstructed/standard_fourier.pdf}
\caption{New reconstruction. Finite field Fourier transfer for a standard window. Each character becomes a finite sum of positive index modes with period dividing \(h\).}
\label{w22:hist:fig:standard_fourier}
\end{figure}
\begin{figure}[t]
\centering
\KMchaptergraphic[width=.95\linewidth,height=3.15in,keepaspectratio]{figures/reconstructed/standard_matrix.pdf}
\caption{New reconstruction. The standard window matrix for $p=7$, $m=2$, and $0\le j<7$. Reduction removes the address and retains diagonal one.}
\label{w22:hist:fig:standard_matrix}
\end{figure}

\begin{histremark}\label{w22:hist:rem:period_boundary}
The theorem gives a period modulo \(p\). A period modulo higher powers requires additional control of the triangular inverse and cannot be inferred from the finite field argument alone.

\end{histremark}

\subsection{One local Euler source and kernel calculus}\label{w22:hist:sec:local_euler}

The odd and dyadic reconstructions have one convolutional form. Their sources, kernels, and valuation profiles are different. We first construct each chart and then state the common theorem.

\subsubsection{The odd source and its inverse}

Let \(q\) be a positive odd integer. Define
\[
S_n(q)
=
\sum_{a=0}^{q-1}
(-1)^a(2a+1)^n.
\]
Let the signed Euler numbers and Euler zigzag numbers be defined by
\[
\operatorname{sech}t
=
\sum_{n\geq0}E_n\frac{t^n}{n!}
\]
and
\[
\sec t+\tan t
=
\sum_{n\geq0}Z_n\frac{t^n}{n!}.
\]

\begin{histlemma}[Odd source generating function]\label{w22:hist:lem:odd_source_egf}
For every positive odd \(q\),
\[
\boxed{
\sum_{n\geq0}S_n(q)\frac{t^n}{n!}
=
\e^{qt}\cosh(qt)\operatorname{sech}t.
}
\]
Its even part is
\[
\boxed{
\sum_{n\geq0}S_{2n}(q)\frac{t^{2n}}{(2n)!}
=
\cosh^2(qt)\operatorname{sech}t.
}
\]
\end{histlemma}

\begin{proof}
The finite geometric sum gives
\[
\sum_{a=0}^{q-1}(-1)^a\e^{(2a+1)t}
=
\e^t\frac{1+\e^{2qt}}{1+\e^{2t}}
=
\e^{qt}\cosh(qt)\operatorname{sech}t.
\]
Averaging at \(t\) and \(-t\) gives the even part.
\end{proof}

\begin{histlemma}[Zigzag inverse kernel]\label{w22:hist:lem:local_zigzag_kernel}
\[
\boxed{
\operatorname{sech}^2t
=
\sum_{r\geq0}
(-1)^rZ_{2r+1}
\frac{t^{2r}}{(2r)!}.
}
\]
\end{histlemma}

\begin{proof}
The identity \(\tanh t=-i\tan(it)\) gives the odd zigzag expansion of \(\tanh t\). Differentiate.
\end{proof}

\begin{histtheorem}[Odd modulus Euler coordinate pair]\label{w22:hist:thm:odd_coordinate_pair}
For every positive odd \(q\) and every even \(n\geq0\),
\[
\boxed{
E_n
=
\sum_{r=0}^{n/2}
(-1)^rZ_{2r+1}
\binom n{2r}
q^{2r}S_{n-2r}(q).
}
\]
The inverse transform is
\[
\boxed{
S_n(q)
=
E_n
+
\sum_{r=1}^{n/2}
2^{2r-1}
\binom n{2r}
q^{2r}E_{n-2r}.
}
\]
Both transforms are lower triangular with diagonal one.
\end{histtheorem}

\begin{proof}
The even source identity gives
\[
\operatorname{sech}t
=
\operatorname{sech}^2(qt)
\sum_{n\geq0}S_{2n}(q)\frac{t^{2n}}{(2n)!}.
\]
Insert \cref{w22:hist:lem:local_zigzag_kernel} and compare coefficients. For the inverse, multiply \(\operatorname{sech}t\) by
\[
\cosh^2(qt)
=
1+
\sum_{r\geq1}2^{2r-1}q^{2r}\frac{t^{2r}}{(2r)!}.
\]
\end{proof}

\begin{histcorollary}[Odd modulus truncation]\label{w22:hist:cor:odd_modulus_truncation}
For every \(M\geq0\), every positive odd \(q\), and every even \(n\),
\[
\boxed{
E_n
\equiv
\sum_{r=0}^{\min(M,n/2)}
(-1)^rZ_{2r+1}
\binom n{2r}q^{2r}S_{n-2r}(q)
\pmod {q^{2M+2}}.
}
\]
If \(p\mid q\) and \(a=\vp(q)\), the same truncation is valid modulo \(p^{2a(M+1)}\).
\end{histcorollary}

\begin{proof}
Every omitted term contains \(q^{2r}\) with \(r\geq M+1\). The local statement follows by taking the \(p\) adic valuation.
\end{proof}

\begin{histproposition}[Odd row weight]\label{w22:hist:prop:odd_row_weight}
For an odd prime \(p\), the \(r\)th nonzero term in the reconstruction has valuation
\[
\boxed{
W_p(n,r)
=
2r+\vp(Z_{2r+1})
+\vp\binom n{2r}
+\vp\bigl(S_{n-2r}(p)\bigr).
}
\]
The binomial contribution is
\[
\boxed{
\vp\binom n{2r}
=
\frac{s_p(2r)+s_p(n-2r)-s_p(n)}{p-1},
}
\]
where \(s_p\) is the base \(p\) digit sum.
\end{histproposition}

\begin{proof}
The first identity separates the valuation of every factor. The second is Legendre's formula, equivalently Kummer's carry theorem \cite{w22:IrelandRosen1990}.
\end{proof}

\subsubsection{The dyadic source and its inverse}

For even \(n\geq0\), define
\[
\boxed{
R_n
=
\frac{3^{n+2}-1}{4(n+1)(n+2)}.
}
\]
Its even exponential generating function is
\[
\boxed{
\sum_{n\text{ even}}R_n\frac{t^n}{n!}
=
\frac{\sinh(2t)\sinh t}{2t^2}.
}
\]
Define \(\beta_r\) by
\[
\boxed{
\frac{z^2}{\sinh^2z}
=
\sum_{r\geq0}\beta_rz^{2r}.
}
\]

\begin{histproposition}[Dyadic inverse coefficients]\label{w22:hist:prop:dyadic_beta_unified}
For \(r\geq1\),
\[
\boxed{
\beta_r
=
-
\frac{2^{2r}(2r-1)B_{2r}}{(2r)!}.
}
\]
Consequently,
\[
\boxed{
\vTwo(\beta_r)=\sTwo(r)-1.
}
\]
Every \(R_n\) is a dyadic unit.
\end{histproposition}

\begin{proof}
Differentiate the Bernoulli expansion of \(\coth z\) and use \(-(\coth z)'=\sinh(z)^{-2}\). The von Staudt and Clausen theorem gives \(\vTwo(B_{2r})=-1\). Legendre's formula gives
\[
\vTwo((2r)!)=2r-\sTwo(r).
\]
For \(R_n\), put \(k=n+2\). Since \(k\) is even,
\[
\vTwo(3^k-1)=2+\vTwo(k).
\]
The denominator has the same valuation because \(n+1\) is odd.
\end{proof}

\begin{histtheorem}[Dyadic Euler coordinate pair]\label{w22:hist:thm:dyadic_coordinate_pair}
For every even \(n\geq0\),
\[
\boxed{
E_n
=
\sum_{r=0}^{n/2}
\beta_r2^{2r}
\fall n{2r}
R_{n-2r}.
}
\]
The inverse transform is
\[
\boxed{
R_n
=
\sum_{r=0}^{n/2}
\frac{2^{4r+1}}{(2r+2)!}
\fall n{2r}
E_{n-2r}.
}
\]
\end{histtheorem}

\begin{proof}
Substitute \(z=2t\) in the inverse series and multiply
\[
\frac{4t^2}{\sinh^2(2t)}
\frac{\sinh(2t)\sinh t}{2t^2}
=
\operatorname{sech}t.
\]
Coefficient extraction gives the forward transform. The inverse follows from
\[
\left(\frac{\sinh(2t)}{2t}\right)^2
=
\sum_{r\geq0}
\frac{2^{4r+1}}{(2r+2)!}t^{2r}.
\]
\end{proof}

\subsubsection{The common source and kernel law}

For a prime \(p\), define
\[
A_{p,n}
=
\begin{cases}
S_n(p),&p\text{ odd},\\
R_n,&p=2\text{ and }n\text{ even},\\
0,&p=2\text{ and }n\text{ odd},
\end{cases}
\]
and
\[
\kappa_{p,r}
=
\begin{cases}
(-1)^rZ_{2r+1}p^{2r},&p\text{ odd},\\
\beta_r2^{2r}(2r)!,&p=2.
\end{cases}
\]

\begin{histtheorem}[Unified local Euler transfer]\label{w22:hist:thm:unified_local_euler}
For every prime \(p\) and every even \(n\geq0\),
\[
\boxed{
E_n
=
\sum_{r=0}^{n/2}
\binom n{2r}
\kappa_{p,r}
A_{p,n-2r}.
}
\]
If
\[
H_p(t)
=
\sum_{m\geq0}A_{p,2m}\frac{t^{2m}}{(2m)!}
\]
and
\[
K_p(t)
=
\sum_{r\geq0}\kappa_{p,r}\frac{t^{2r}}{(2r)!},
\]
then
\[
\boxed{K_p(t)H_p(t)=\operatorname{sech}t.}
\]
For odd \(p\),
\[
H_p(t)=\cosh^2(pt)\operatorname{sech}t,
\qquad
K_p(t)=\operatorname{sech}^2(pt).
\]
For \(p=2\),
\[
H_2(t)=\frac{\sinh(2t)\sinh t}{2t^2},
\qquad
K_2(t)=\frac{4t^2}{\sinh^2(2t)}.
\]
\end{histtheorem}

\begin{proof}
The two source and kernel products were proved in \cref{w22:hist:thm:odd_coordinate_pair,w22:hist:thm:dyadic_coordinate_pair}. Their divided power coefficient laws have the displayed common form.
\end{proof}

\begin{histtheorem}[Unified inverse local transfer]\label{w22:hist:thm:unified_inverse_local_euler}
Define
\[
\lambda_{p,r}
=
\begin{cases}
1,&p\text{ odd and }r=0,\\
2^{2r-1}p^{2r},&p\text{ odd and }r\geq1,\\
\dfrac{2^{4r+1}}{(2r+1)(2r+2)},&p=2.
\end{cases}
\]
Then for every prime \(p\) and every even \(n\geq0\),
\[
\boxed{
A_{p,n}
=
\sum_{r=0}^{n/2}
\binom n{2r}
\lambda_{p,r}
E_{n-2r}.
}
\]
Equivalently, if
\[
L_p(t)=K_p(t)^{-1},
\]
then
\[
\boxed{H_p(t)=L_p(t)\operatorname{sech}t,}
\]
where
\[
L_p(t)=\cosh^2(pt)
\]
for odd \(p\), and
\[
L_2(t)=\left(\frac{\sinh(2t)}{2t}\right)^2
\]
for \(p=2\).
\end{histtheorem}

\begin{proof}
For odd \(p\), this is the inverse identity in \cref{w22:hist:thm:odd_coordinate_pair}. For \(p=2\), rewrite the inverse identity in \cref{w22:hist:thm:dyadic_coordinate_pair} by using
\[
\fall n{2r}=(2r)!\binom n{2r}.
\]
The coefficient becomes
\[
\frac{2^{4r+1}(2r)!}{(2r+2)!}
=
\frac{2^{4r+1}}{(2r+1)(2r+2)}.
\]
The generating functions are the inverses of the kernels in \cref{w22:hist:thm:unified_local_euler}.
\end{proof}

\begin{histcorollary}[Exact change between local source charts]\label{w22:hist:cor:local_source_change}
\par\noindent\textbf{Editorial range correction.} This comparison holds for the even source subsequences, equivalently the evenized generating functions $H_p$. It does not identify their full odd-degree source values. For $p=3$, the original odd source has $A_{3,1}=S_1(3)=3$, whereas every odd dyadic source coefficient is zero; the even kernel $L_3K_2$ cannot change that odd coefficient. Read the coefficient consequence below only at even indices. The displayed identity $H_p=L_pK_\ell H_\ell$ and its proof remain valid.\par\medskip
For any two primes \(p\) and \(\ell\), the source sequences \(A_{p,n}\) and \(A_{\ell,n}\) are related by an exact unit lower triangular transformation obtained by composing the inverse kernel \(L_p\) with the reconstruction kernel \(K_\ell\).
\end{histcorollary}

\begin{proof}
Both source series reconstruct \(\operatorname{sech}t\). Hence
\[
H_p(t)=L_p(t)K_\ell(t)H_\ell(t).
\]
The multiplier has constant coefficient one, so \cref{w22:hist:thm:exact_coefficient_transport} gives an exact unit lower triangular coordinate change.
\end{proof}

\begin{table}[t]
\centering
\caption{The common local Euler architecture and the parts that remain prime dependent.}
\label{w22:hist:tab:local_chart_comparison}
\begin{tabular}{>{\raggedright\arraybackslash}p{.22\textwidth}>{\raggedright\arraybackslash}p{.31\textwidth}>{\raggedright\arraybackslash}p{.31\textwidth}}
\toprule
Feature & Odd prime chart & Dyadic chart\\
\midrule
Finite torsion address & Modulo \(p-1\) & Sign address modulo two\\
Principal units & \(1+p\mathbb Z_p\) & \(1+4\mathbb Z_2\)\\
Source & Alternating odd power sum \(S_n(p)\) & Weighted source \(R_n\)\\
Kernel & \(\operatorname{sech}^2(pt)\) & \(4t^2/\sinh^2(2t)\)\\
Positive depth weight & At least \(2r\), with zigzag and row factors & Exactly \(4r-1\), before the binomial carry\\
Analytic branch & Depleted unit source & Direct integral source\\
Natural refined step & \((p-1)p^a\) & \(2^{a+1}\)\\
\bottomrule
\end{tabular}
\end{table}

\begin{histexample}[The first odd reconstruction]\label{w22:hist:ex:first_odd_reconstruction}
For \(p=3\) and \(n=2\),
\[
S_2(3)=1-9+25=17.
\]
Since \(Z_1=1\), \(Z_3=2\), and \(S_0(3)=1\), the odd coordinate formula gives
\[
E_2
=17-2\cdot9
=-1.
\]
The large source value and the depth one correction are both necessary.
\end{histexample}

\begin{histexample}[The first nontrivial dyadic row]\label{w22:hist:ex:first_dyadic_reconstruction}
For \(n=4\),
\[
R_4=\frac{91}{15},
\qquad
R_2=\frac53,
\qquad
R_0=1.
\]
The exact kernel coefficients are
\[
\kappa_{2,1}=-\frac83,
\qquad
\kappa_{2,2}=\frac{128}{5}.
\]
Therefore
\[
E_4
=
\frac{91}{15}
-\frac83\binom42\frac53
+\frac{128}{5}
=5.
\]
The rational source values are dyadic units, while the transfer depth is carried by the kernel.
\end{histexample}

\begin{histremark}\label{w22:hist:rem:no_dyadic_substitution}
The common convolution does not identify the integral charts. At an odd prime the finite character coordinate has order \(p-1\). At the dyadic prime it begins with the sign coordinate, and the principal unit subgroup begins at \(1+4\mathbb Z_2\).
\end{histremark}

\subsubsection{Exact dyadic transfer depth}

For \(r\geq1\), write
\[
\kappa_{2,r}
=
\beta_r2^{2r}(2r)!
=
-2^{4r}(2r-1)B_{2r}.
\]

\begin{histtheorem}[Exact dyadic kernel weight]\label{w22:hist:thm:exact_dyadic_kernel_weight}
\par\noindent\textbf{Editorial index conventions.} The standalone kernel valuation holds for all $r\ge1$. Its reconstruction-term formula requires even $n\ge0$ and $1\le r\le n/2$. In the following truncation formulas only terms with $r\le n/2$ occur; terms that would use $R_{n-2r}$ at a negative index are omitted. An empty tail is exactly zero, and the minimum over an empty set of term valuations is $+\infty$. These conventions include $M\ge n/2$.\par\medskip
For every \(r\geq1\),
\[
\boxed{\vTwo(\kappa_{2,r})=4r-1.}
\]
The \(r\)th reconstruction term has exact valuation
\[
\boxed{
\vTwo\left(
\kappa_{2,r}\binom n{2r}R_{n-2r}
\right)
=
4r-1+\vTwo\binom n{2r}.
}
\]
Equivalently,
\[
\boxed{
W_2(n,r)
=
4r-1+\sTwo(r)+\sTwo(n-2r)-\sTwo(n).
}
\]
\end{histtheorem}

\begin{proof}
The Bernoulli formula gives \(\vTwo(B_{2r})=-1\). The source value is a unit. Kummer's binary carry formula gives the last expression.
\end{proof}

\begin{histtheorem}[Optimal dyadic truncation]\label{w22:hist:thm:optimal_dyadic_truncation}
Let
\[
T_{2,M}(n)
=
\sum_{r=0}^{\min(M,n/2)}
\kappa_{2,r}\binom n{2r}R_{n-2r}.
\]
Then
\[
\boxed{
E_n\equiv T_{2,M}(n)\pmod {2^{4M+3}}.
}
\]
More precisely,
\[
\boxed{
\vTwo\bigl(E_n-T_{2,M}(n)\bigr)
\geq
\min_{M+1\leq r\leq n/2}
\left(
4r-1+\vTwo\binom n{2r}
\right).
}
\]
The uniform exponent \(4M+3\) is best possible.
\end{histtheorem}

\begin{proof}
Every omitted term has valuation at least \(4(M+1)-1\). For optimality, take \(n=2M+2\). There is one omitted term. Its binomial coefficient and source value are one, so its valuation is exactly \(4M+3\).
\end{proof}

The first three sharp truncations are
\[
\begin{aligned}
E_n&\equiv R_n&&\pmod 8,\\
E_n&\equiv R_n-\frac83\binom n2R_{n-2}&&\pmod {128},\\
E_n&\equiv R_n-\frac83\binom n2R_{n-2}
+\frac{128}{5}\binom n4R_{n-4}&&\pmod {2048}.
\end{aligned}
\]

\begin{figure}[t]
\centering
\KMchaptergraphic[width=.95\linewidth,height=3.15in,keepaspectratio]{figures/reconstructed/local_kernel_weights.pdf}
\caption{New reconstruction. Odd and dyadic kernels share one convolution law but have different valuation profiles. The positive depth dyadic kernel has exact slope four and offset minus one.}
\label{w22:hist:fig:local_kernel_weights}
\end{figure}

\begin{figure}[t]
\centering
\KMchaptergraphic[width=.95\linewidth,height=3.15in,keepaspectratio]{figures/reconstructed/odd_dyadic_geometry.pdf}
\caption{New reconstruction. The local Euler charts share source and kernel reconstruction. Their torsion addresses, principal unit depths, source corrections, and precision growth remain different.}
\label{w22:hist:fig:odd_dyadic_geometry}
\end{figure}
\subsection{Mahler transfer and local analytic branches}\label{w22:hist:sec:mahler}

The finite character coordinate resolves the torsion part of a local unit. A sufficiently long arithmetic jump moves the remaining unit into a principal unit neighborhood. The coarse variable then has a convergent Mahler expansion with an explicit valuation slope.

\subsubsection{Finite Mahler coordinates}

For a function \(f\) on the nonnegative integers, define
\[
\Delta f(n)=f(n+1)-f(n).
\]

\begin{histtheorem}[Finite Mahler reconstruction]\label{w22:hist:thm:finite_mahler_unified}
Given \(f(0),\ldots,f(N)\), put \(c_r=\Delta^rf(0)\). Then
\[
\boxed{
f(n)=\sum_{r=0}^{n}c_r\binom nr
\qquad(0\leq n\leq N).
}
\]
For every \(s\) with \(0\leq s\leq N\),
\[
\boxed{
\Delta^sf(n)
=
\sum_{r=s}^{N}c_r\binom n{r-s}
\qquad(0\leq n\leq N-s).
}
\]
\end{histtheorem}

\begin{proof}
Let
\[
P(x)=\sum_{r=0}^{N}c_r\binom xr.
\]
Newton interpolation gives \(P(n)=f(n)\) for \(0\leq n\leq N\). Iterating
\[
\Delta\binom xr=\binom x{r-1}
\]
gives
\[
\Delta^sP(n)=\sum_{r=s}^{N}c_r\binom n{r-s}.
\]
When \(0\leq n\leq N-s\), every value used in \(\Delta^sf(n)\) lies among the prescribed data, so \(\Delta^sf(n)=\Delta^sP(n)\).
\end{proof}

\begin{histcorollary}[Mahler valuation ledger]\label{w22:hist:cor:mahler_valuation_ledger}
If \(c_r\in\Zp\) and \(\vp(c_r)\geq w(r)\), then
\[
\boxed{
\vp(\Delta^sf(n))
\geq
\min_{r\geq s}
\left(
w(r)+\vp\binom n{r-s}
\right).
}
\]
\end{histcorollary}

\begin{proof}
Apply the nonarchimedean triangle inequality to \cref{w22:hist:thm:finite_mahler_unified}.
\end{proof}

The infinite interpolation theorem states that every continuous function on \(\Zp\) has a unique convergent Mahler expansion \cite{w22:Mahler1958,w22:Robert2000}. We use that theorem as a standard input when the local variable is allowed to range over all of \(\Zp\).

\subsubsection{Carmichael and Mahler transfer for unit modes}

\begin{histstandardfact}[Local unit decomposition]\label{w22:hist:fact:local_unit_decomposition}
For odd \(p\), every unit has a unique factorization
\[
u=\omega(u)\langle u\rangle,
\qquad
\omega(u)^{p-1}=1,
\qquad
\langle u\rangle\in1+p\mathbb Z_p.
\]
Every dyadic unit has a unique factorization
\[
u=(-1)^{\epsilon(u)}\langle u\rangle,
\qquad
\epsilon(u)\in\{0,1\},
\qquad
\langle u\rangle\in1+4\mathbb Z_2.
\]
The first factor gives the finite character address. The second factor admits logarithmic and Mahler coordinates.
\end{histstandardfact}

For odd \(p\) and \(L\geq1\), put
\[
\Lambda_{p,L}=(p-1)p^{L-1}.
\]
For \(p=2\) and \(L\geq3\), put
\[
\Lambda_{2,L}=2^{L-2}.
\]
These are exponents of the unit groups modulo the declared prime powers.

\begin{histtheorem}[One unit mode]\label{w22:hist:thm:carmichael_mahler_scalar}
Let \(u\in\Zp^\times\), let \(H=\Lambda_{p,L}\), and put
\[
q_{u,L}=u^H-1\in p^L\Zp.
\]
For every integer address \(j\) and every \(x\in\Zp\),
\[
\boxed{
u^{Hx+j}
=
u^j\sum_{r\geq0}q_{u,L}^{\,r}\binom xr.
}
\]
The \(r\)th Mahler coefficient has valuation at least \(Lr\).
\end{histtheorem}

\begin{proof}
Write \(u^{Hx+j}=u^j(1+q_{u,L})^x\) and use the convergent binomial series on \(\Zp\).
\end{proof}

\begin{histexample}[Paired principal unit expansions]\label{w22:hist:ex:paired_unit_expansions}
At the odd prime three,
\[
2^{2x+j}
=
2^j4^x
=
2^j\sum_{r\geq0}3^r\binom xr.
\]
At the dyadic prime,
\[
3^{2x+j}
=
3^j9^x
=
3^j\sum_{r\geq0}8^r\binom xr.
\]
The formal expansions are identical. Their first local slopes are one and three because \(4-1=3\) while \(9-1=8\).
\end{histexample}

\begin{histcorollary}[Basic odd and dyadic difference gains]\label{w22:hist:cor:basic_local_difference_gains}
For odd \(p\),
\[
\boxed{
\Delta_{(p-1)p^a}^{\,r}u^n
=
u^n\left(u^{(p-1)p^a}-1\right)^r,
\qquad
\vp\left(\Delta_{(p-1)p^a}^{\,r}u^n\right)\geq(a+1)r.
}
\]
For odd \(u\in\mathbb Z_2^\times\),
\[
\boxed{
\Delta_{2^{a+1}}^{\,r}u^n
=
u^n\left(u^{2^{a+1}}-1\right)^r,
\qquad
\vTwo\left(\Delta_{2^{a+1}}^{\,r}u^n\right)\geq(a+3)r.
}
\]
\end{histcorollary}

\begin{proof}
One step difference multiplies a unit mode by \(u^H-1\). Fermat reduction and lifting the exponent give the odd estimate. For odd \(u\),
\[
\vTwo\left(u^{2^{a+1}}-1\right)
=
\vTwo(u^2-1)+a
\geq a+3.
\]
\end{proof}

\subsubsection{Polynomial exponential modes}

\begin{histtheorem}[Polynomial exponential Mahler transfer]\label{w22:hist:thm:polynomial_exponential_mahler}
Let
\[
f(n)=P(n)u^n
\]
with \(P\in\Zp[n]\) of degree \(d\). Let \(H=\Lambda_{p,L}\), fix an address \(j\), and write
\[
Q_j(x)=P(Hx+j),
\qquad
y=u^H,
\qquad q=y-1.
\]
Then
\[
\boxed{
f(Hx+j)=\sum_{r\geq0}c_{j,r}\binom xr,
}
\]
where
\[
\boxed{
c_{j,r}
=
u^j
\sum_{k=0}^{\min(d,r)}
\binom rk
\Delta^kQ_j(0)y^kq^{r-k}.
}
\]
Consequently,
\[
\boxed{
\vp(c_{j,r})\geq L\max(r-d,0).
}
\]
For \(R\geq d\), truncation at depth \(R\) is valid modulo \(p^{L(R+1-d)}\) uniformly on \(\Zp\).
\end{histtheorem}

\begin{proof}
On the polynomial factor the difference operator acts as \(q+y\Delta\). The two terms commute. Expand \((q+y\Delta)^r\) and evaluate at zero. Since \(\Delta^kQ_j=0\) for \(k>d\), every surviving term contains at least \(q^{r-d}\).
\end{proof}

\subsubsection{Matrix state systems and finite adelic synchronization}

Let
\[
v_{n+1}=Cv_n,
\qquad
a_n=w^TC^nv_0,
\]
with \(C\in M_d(\Zp)\) invertible modulo \(p\).

\begin{histtheorem}[Matrix Carmichael and Mahler transfer]\label{w22:hist:thm:matrix_carmichael_mahler}
\par\noindent\textbf{Editorial hypothesis correction.} The original displayed statement leaves the vectors untyped. Its integrality conclusion requires $v_0,w\in\Z_p^d$, $L\ge1$, and $H,j,n\in\N$ with $H>0$; the value at $Hx+j$ for $x\in\Z_p$ means the matrix-binomial interpolation. With $p=3$, $C=4$, $L=1$, $w=1$ and $v_0=1/3$, one has $\Delta_1a_0=1$, which is not in $3\Z_3$. The printed claim without these restrictions is therefore not an as-written certificate. The full original proof follows under the corrected hypotheses.\par\medskip
Assume
\[
C^H=I+p^LB
\]
with \(B\in M_d(\Zp)\). For every address \(j\) and every \(x\in\Zp\),
\[
\boxed{
a_{Hx+j}
=
\sum_{r\geq0}
p^{Lr}\binom xr
w^TC^jB^rv_0.
}
\]
The series converges on \(\Zp\), and
\[
\boxed{
\Delta_H^ra_n
\equiv0
\pmod {p^{Lr}}.
}
\]
\end{histtheorem}

\begin{proof}
Use
\[
C^{Hx+j}=C^j(I+p^LB)^x
\]
and the matrix binomial series. One difference in the coarse variable multiplies the series by \(p^LB\).
\end{proof}

\begin{histtheorem}[Finite adelic transfer]\label{w22:hist:thm:finite_adelic_transfer}
\par\noindent\textbf{Editorial hypothesis correction.} Read this statement with $v_0,w\in\Z^d$, $H>0$ and $j,n,r\in\N$, and positive integer $L_p$. These restrictions make the integral congruences and powers well typed. Allowing $v_0=1/3$ in the one-prime example above loses the advertised digit; invertibility of $C$ alone does not restore it. The original proof is retained under these hypotheses.\par\medskip
Let
\[
Q=\prod_{p\in S}p^{L_p}
\]
for a finite set of primes. Let \(C\in M_d(\ZZ)\) be invertible modulo \(Q\), and choose \(H\) such that
\[
C^H=I+QB
\]
with \(B\in M_d(\ZZ)\). Then for every nonnegative integer \(x\),
\[
\boxed{
a_{Hx+j}
=
\sum_{r=0}^{x}Q^r\binom xr
w^TC^jB^rv_0.
}
\]
For every \(r\),
\[
\boxed{
\Delta_H^ra_n\equiv0\pmod {Q^r}.
}
\]
\end{histtheorem}

\begin{proof}
Apply the integer matrix binomial theorem and reduce at every selected prime.
\end{proof}

\begin{histexample}[A simultaneous Fibonacci jump]\label{w22:hist:ex:fibonacci_finite_adelic}
Let
\[
C=
\begin{pmatrix}
1&1\\
1&0
\end{pmatrix}.
\]
The matrix \(C\) is invertible modulo twenty four, and
\[
C^{24}-I
=
24
\begin{pmatrix}
3126&1932\\
1932&1194
\end{pmatrix}.
\]
For every scalar coordinate of the state sequence \(C^nv_0\),
\[
\boxed{
\Delta_{24}^{\,r}a_n
\equiv0
\pmod {24^r}.
}
\]
One integral jump therefore gives simultaneous congruence ladders at the primes two and three.
\end{histexample}

\subsubsection{Amice pullback}

\begin{histdefinition}[Amice pullback]\label{w22:hist:def:amice_pullback_unified}
For a formal exponential generating series
\[
F(z)=\sum_{n\geq0}a_n\frac{z^n}{n!},
\]
define
\[
\widehat F(T)=F(\log(1+T)).
\]
\end{histdefinition}

\begin{histtheorem}[Derivative conjugacy]\label{w22:hist:thm:amice_derivative_unified}
\[
\boxed{
\widehat{F'}(T)
=
(1+T)\frac{d}{dT}\widehat F(T).
}
\]
\end{histtheorem}

\begin{proof}
Differentiate the composition \(F(\log(1+T))\).
\end{proof}

\begin{histproposition}[Weighted convergence]\label{w22:hist:prop:amice_weighted_convergence_unified}
If
\[
\widehat F(T)=\sum_{r\geq0}c_rT^r
\]
and
\[
\vp(c_r)+r\alpha\longrightarrow+\infty,
\]
then the series converges whenever \(\vp(T)\geq\alpha\).
\end{histproposition}

\begin{proof}
The valuation of the \(r\)th term is \(\vp(c_r)+r\vp(T)\), which tends to positive infinity.
\end{proof}

\subsubsection{Odd prime depletion}

For an odd prime \(p\), the source \(S_n(p)\) contains one nonunit base. Put
\[
\sigma_p=(-1)^{(p-1)/2}
\]
and
\[
S_n^\times(p)=S_n(p)-\sigma_pp^n.
\]

\begin{histtheorem}[Depleted odd prime reconstruction]\label{w22:hist:thm:depleted_odd_reconstruction}
For every even \(n\),
\[
\boxed{
\left(1-\sigma_pp^n\right)E_n
=
\sum_{r=0}^{n/2}
(-1)^rZ_{2r+1}
\binom n{2r}p^{2r}S_{n-2r}^\times(p).
}
\]
\end{histtheorem}

\begin{proof}
The removed source mode contributes \(\sigma_p\cosh(pt)\). Multiplication by \(\operatorname{sech}^2(pt)\) gives \(\sigma_p\operatorname{sech}(pt)\). Subtract it from the full source and kernel product.
\end{proof}

Fix an even address \(j\in\{0,2,\ldots,p-3\}\). For \(x\in\Zp\), define
\[
\begin{aligned}
\mathscr E_{p,j}^\times(x)
=
\sum_{r\geq0}
&(-1)^rZ_{2r+1}p^{2r}
\binom{(p-1)x+j}{2r}\\
&\times
\sum_{\substack{0\leq a<p\\2a+1\neq p}}
(-1)^a
(2a+1)^{j-2r}
\left((2a+1)^{p-1}\right)^x.
\end{aligned}
\]

\begin{histtheorem}[Odd prime analytic Euler branch]\label{w22:hist:thm:odd_analytic_branch}
The series defining \(\mathscr E_{p,j}^\times\) converges in the Tate algebra on \(\Zp\). For every nonnegative integer \(x\),
\[
\boxed{
\mathscr E_{p,j}^\times(x)
=
\left(1-\sigma_pp^{(p-1)x+j}\right)
E_{(p-1)x+j}.
}
\]
\end{histtheorem}

\begin{proof}
Every retained base is a unit, and its \((p-1)\)st power lies in \(1+p\Zp\). The polynomial
\[
p^{2r}\binom{(p-1)x+j}{2r}
\]
has Gauss norm at most
\[
p^{-2r+\vp((2r)!)}.
\]
This tends to zero because \(p\) is odd. The remaining factors have bounded Gauss norm. Thus the series converges in the Tate algebra. At a nonnegative integer \(x\), the binomial factor vanishes for large \(r\), and \cref{w22:hist:thm:depleted_odd_reconstruction} gives the value.
\end{proof}

\begin{histremark}\label{w22:hist:rem:depleted_factor_boundary}
The analytic function is defined by its unit source series. The expression \(p^{(p-1)x+j}\) in the interpolation identity is evaluated only at nonnegative integers. No analytic function \(x\mapsto p^x\) on all of \(\Zp\) is used.
\end{histremark}

\subsubsection{Direct dyadic interpolation}

For \(x\in\mathbb Z_2\), define
\[
\boxed{
\mathscr R(x)
=
\frac{9^{x+1}-1}{8(x+1)(2x+1)}.
}
\]
The apparent singularity at \(x=-1\) is removable, with value \(-\log(9)/8\).

\begin{histlemma}[Analytic dyadic source]\label{w22:hist:lem:analytic_dyadic_source}
The function \(\mathscr R\) belongs to the dyadic Tate algebra and takes values in \(\mathbb Z_2\). For every nonnegative integer \(n\),
\[
\boxed{\mathscr R(n)=R_{2n}.}
\]
\end{histlemma}

\begin{proof}
Put \(y=x+1\) and let \(\ell=\log 9\). Since \(\vTwo(\ell)=3\),
\[
\frac{9^y-1}{8y}
=
\frac{\ell}{8}
\sum_{m\geq0}
\frac{\ell^m}{(m+1)!}y^m.
\]
The coefficient of \(y^m\) has valuation
\[
3m-\vTwo((m+1)!),
\]
which is nonnegative and tends to positive infinity. The quotient therefore belongs to \(\mathbb Z_2\langle y\rangle\). The factor \(2x+1=1+2x\) is a unit in \(\mathbb Z_2\langle x\rangle\), with inverse \(\sum_{m\geq0}(-2x)^m\). Hence \(\mathscr R\) is integral and analytic. The integer values follow from the definition of \(R_{2n}\).
\end{proof}

Define
\[
\boxed{
\mathscr E_2(x)
=
\sum_{r\geq0}
\kappa_{2,r}
\binom{2x}{2r}
\mathscr R(x-r).
}
\]

\begin{histtheorem}[Direct dyadic Euler interpolation]\label{w22:hist:thm:direct_dyadic_interpolation}
The series defining \(\mathscr E_2\) converges in the dyadic Tate algebra. For every nonnegative integer \(n\),
\[
\boxed{\mathscr E_2(n)=E_{2n}.}
\]
Truncation after depth \(M\) is uniformly valid modulo \(2^{4M+3}\) on \(\mathbb Z_2\).
\end{histtheorem}

\begin{proof}
The monomial Gauss norm of \(\binom{2x}{2r}\) is at most \(2^{\vTwo((2r)!)}\). Since
\[
\vTwo(\kappa_{2,r})=4r-1,
\]
the product tends to zero in Gauss norm. Translation by the integer \(r\) preserves the unit disc, so \(\mathscr R(x-r)\) remains an integral analytic function with uniformly bounded supremum norm. The series therefore converges in the Tate algebra.

At a nonnegative integer \(n\), every term with \(r>n\) vanishes and \cref{w22:hist:thm:dyadic_coordinate_pair} remains. For arbitrary \(x\in\mathbb Z_2\), the integer valued polynomial \(\binom{2x}{2r}\) and the source value \(\mathscr R(x-r)\) lie in \(\mathbb Z_2\). Every omitted term after depth \(M\) is therefore divisible by \(2^{4M+3}\). This proves the uniform truncation statement.
\end{proof}

\begin{histtheorem}[Unified local interpolation statement]\label{w22:hist:thm:unified_local_interpolation}
The odd branch \(\mathscr E_{p,j}^\times\) and the dyadic branch \(\mathscr E_2\) are analytic local realizations of the source and kernel law in \cref{w22:hist:thm:unified_local_euler}. At integer arguments they recover, respectively,
\[
\left(1-\sigma_pp^n\right)E_n
\]
on each even odd prime character branch and
\[
E_{2n}
\]
on the dyadic even branch. The two realizations have distinct source corrections and distinct kernel valuation slopes.
\end{histtheorem}

\begin{proof}
Combine \cref{w22:hist:thm:odd_analytic_branch,w22:hist:thm:direct_dyadic_interpolation} with the source and kernel definitions in \cref{w22:hist:thm:unified_local_euler}.
\end{proof}

\subsection{Polyphase refinement of local Mahler coordinates}\label{w22:hist:sec:polyphase}

Polyphase refinement replaces one local branch by finitely many digit branches while preserving exact synthesis. For sequences it is residue analysis. For local functions it is the digit tree of \(\mathbb Z_p\). In Mahler coordinates it becomes a finite triangular kernel.

\subsubsection{Discrete analysis and exact synthesis}

For a sequence \(a=(a_n)_{n\geq0}\) and \(M\geq2\), define
\[
a_r^{[M]}(q)=a_{Mq+r}
\qquad(0\leq r<M).
\]
The analysis map is
\[
\mathcal P_Ma
=
\left(a_0^{[M]},\ldots,a_{M-1}^{[M]}\right).
\]
Synthesis interleaves the branches by the rule
\[
a_{Mq+r}=a_r^{[M]}(q).
\]

\begin{histtheorem}[Exact discrete polyphase reconstruction]\label{w22:hist:thm:discrete_polyphase_reconstruction}
The analysis map \(\mathcal P_M\) is a bijection between sequences and ordered families of \(M\) sequences. If
\[
A(z)=\sum_{n\geq0}a_nz^n
\]
and
\[
A_r^{[M]}(w)=\sum_{q\geq0}a_{Mq+r}w^q,
\]
then
\[
\boxed{
A(z)=\sum_{r=0}^{M-1}z^rA_r^{[M]}(z^M).
}
\]
\end{histtheorem}

\begin{proof}
Every nonnegative integer has a unique expression \(Mq+r\) with \(0\leq r<M\). Group the terms of the ordinary generating function by this residue.
\end{proof}

\begin{histtheorem}[Nested discrete refinement]\label{w22:hist:thm:nested_discrete_polyphase}
For positive integers \(M,N\),
\[
\boxed{
\left(a_r^{[M]}\right)_s^{[N]}
=
a_{r+Ms}^{[MN]}.
}
\]
For a mixed radix path \((M_1,\ldots,M_\ell)\) with digits \(0\leq s_i<M_i\), the final address is
\[
\boxed{
r(\boldsymbol s)
=
s_1+M_1s_2+\cdots+
\left(\prod_{i=1}^{\ell-1}M_i\right)s_\ell.
}
\]
Only the product radix and accumulated address determine the final branch.
\end{histtheorem}

\begin{proof}
Direct substitution gives
\[
\left(a_r^{[M]}\right)_s^{[N]}(q)
=
a_{M(Nq+s)+r}.
\]
Iterate this identity along the mixed radix path.
\end{proof}

\subsubsection{Carry convolution and the shift matrix}

Let \(c=a*b\) be the ordinary Cauchy convolution. Write \(A_r\), \(B_r\), and \(C_r\) for the phase ordinary generating functions.

\begin{histproposition}[One carry convolution law]\label{w22:hist:prop:polyphase_carry_convolution}
For every residue \(r\),
\[
\boxed{
C_r(w)
=
\sum_{u+v=r}A_u(w)B_v(w)
+
w\sum_{u+v=r+M}A_u(w)B_v(w).
}
\]
The first sum has no phase carry. The second has one coarse index carry.
\end{histproposition}

\begin{proof}
Write the input indices as \(Mq+u\) and \(Mq'+v\). Since \(0\leq u,v<M\), their sum has residue \(u+v\) when \(u+v<M\), and residue \(u+v-M\) with one additional coarse index when \(u+v\geq M\).
\end{proof}

\begin{histtheorem}[Polyphase shift matrix]\label{w22:hist:thm:polyphase_shift_matrix}
Let \(E\) be the scalar shift \((Ea)_n=a_{n+1}\), and let \(E_q\) shift the coarse index. Then
\[
\boxed{
\mathcal P_M(Ea)
=
\mathsf S_M(E_q)\mathcal P_Ma,
}
\]
where
\[
\mathsf S_M(E_q)
=
\begin{pmatrix}
0&1&0&\cdots&0\\
0&0&1&\cdots&0\\
\vdots&&&\ddots&\vdots\\
0&0&0&\cdots&1\\
E_q&0&0&\cdots&0
\end{pmatrix}.
\]
It also satisfies
\[
\boxed{\mathsf S_M(E_q)^M=E_qI_M.}
\]
\end{histtheorem}

\begin{proof}
For \(r<M-1\),
\[
(Ea)_{Mq+r}=a_{Mq+r+1}=a_{r+1}^{[M]}(q).
\]
For \(r=M-1\),
\[
(Ea)_{Mq+M-1}=a_{M(q+1)}=E_qa_0^{[M]}(q).
\]
After \(M\) shifts every phase has advanced by one coarse index.
\end{proof}

\subsubsection{Local branches and digit reconstruction}

For \(a\geq1\) and \(0\leq s<p^a\), define
\[
f_{a,s}(x)=f(p^ax+s).
\]

\begin{histtheorem}[Exact local branch reconstruction]\label{w22:hist:thm:local_branch_reconstruction}
The family \(\{f_{a,s}\}_{0\leq s<p^a}\) determines \(f\) uniquely on \(\mathbb Z_p\). More precisely, if \(y\in s+p^a\mathbb Z_p\), then
\[
\boxed{
f(y)=f_{a,s}\left(\frac{y-s}{p^a}\right).
}
\]
For \(a,b\geq1\),
\[
\boxed{
(f_{a,s})_{b,t}
=
f_{a+b,s+p^at}.
}
\]
Thus local refinement is exactly the \(p\) adic digit tree.
\end{histtheorem}

\begin{proof}
The cosets \(s+p^a\mathbb Z_p\) form a disjoint partition of \(\mathbb Z_p\). The first formula is the inverse affine change of variables on one coset. The second follows from
\[
p^a(p^bx+t)+s
=
p^{a+b}x+p^at+s.
\]
\end{proof}

\subsubsection{The affine Mahler kernel}

Let
\[
\Phi_M(z)=(1+z)^M-1.
\]
For \(M\geq1\), \(s\geq0\), and \(r,k\geq0\), define
\[
\boxed{
\Theta_{M,s}(r,k)
=
[z^r](1+z)^s\Phi_M(z)^k.
}
\]
Equivalently,
\[
\boxed{
\Theta_{M,s}(r,k)
=
\sum_{j=0}^{k}
(-1)^{k-j}\binom kj\binom{Mj+s}{r}.
}
\]
It vanishes unless
\[
k\leq r\leq Mk+s.
\]

\begin{histproposition}[Edge coefficients of the affine kernel]\label{w22:hist:prop:affine_kernel_edges}
For every \(M\geq1\), \(s\geq0\), and \(k\geq0\),
\[
\boxed{
\Theta_{M,s}(k,k)=M^k,
\qquad
\Theta_{M,s}(Mk+s,k)=1.
}
\]
For binary radix and zero address,
\[
\boxed{
\Theta_{2,0}(k+j,k)
=
2^{k-j}\binom kj
\qquad(0\leq j\leq k).
}
\]
Hence
\[
\boxed{
\vTwo\left(\Theta_{2,0}(k+j,k)\right)
=
k-j+\vTwo\binom kj.
}
\]
\end{histproposition}

\begin{proof}
The lowest degree term of \(\Phi_M(z)\) is \(Mz\), and its highest degree term is \(z^M\). Multiplication by \((1+z)^s\) gives the two edge coefficients. When \(M=2\) and \(s=0\),
\[
\Phi_2(z)^k
=
(2z+z^2)^k
=
z^k(2+z)^k.
\]
Taking the coefficient of \(z^{k+j}\) gives the binary formula.
\end{proof}

\begin{histtheorem}[Mahler polyphase transfer]\label{w22:hist:thm:mahler_polyphase_transfer}
Let
\[
f(x)=\sum_{r\geq0}c_r\binom xr
\]
be a convergent Mahler expansion. For
\[
g_s(q)=f(Mq+s),
\]
one has
\[
\boxed{
g_s(q)=\sum_{k\geq0}d_{s,k}\binom qk,}
\]
where
\[
\boxed{
d_{s,k}
=
\sum_{r=k}^{Mk+s}
c_r\Theta_{M,s}(r,k).
}
\]
Every refined coefficient uses a finite window of the original Mahler coefficients.
\end{histtheorem}

\begin{proof}
Use
\[
(1+z)^{Mq+s}
=
(1+z)^s\left(1+\Phi_M(z)\right)^q
=
\sum_{k\geq0}\binom qk(1+z)^s\Phi_M(z)^k.
\]
Taking the coefficient of \(z^r\) gives the affine expansion of \(\binom{Mq+s}{r}\). Since \(c_r\to0\) and every \(d_{s,k}\) uses indices \(r\geq k\), the transformed coefficients also tend to zero.
\end{proof}

\begin{histtheorem}[Kernel composition]\label{w22:hist:thm:polyphase_kernel_composition}
For positive integers \(M,N\),
\[
\boxed{
\sum_{k\geq0}
\Theta_{M,s}(r,k)
\Theta_{N,t}(k,\ell)
=
\Theta_{MN,Mt+s}(r,\ell).
}
\]
The sum is finite.
\end{histtheorem}

\begin{proof}
Apply \cref{w22:hist:thm:mahler_polyphase_transfer} first to \(x=Mq+s\) and then to \(q=Ny+t\). The composite substitution is \(x=MNy+Mt+s\). Uniqueness of Mahler coefficients gives the identity.
\end{proof}

\subsubsection{Valuation transport}

\begin{histtheorem}[Polyphase valuation ledger]\label{w22:hist:thm:polyphase_valuation_ledger}
For every refined coefficient,
\[
\boxed{
\vp(d_{s,k})
\geq
\min_{k\leq r\leq Mk+s}
\left(
\vp(c_r)+\vp(\Theta_{M,s}(r,k))
\right).
}
\]
If \(\vp(c_r)\geq w(r)\) for a nondecreasing function \(w\), then
\[
\boxed{\vp(d_{s,k})\geq w(k).}
\]
Thus every monotone Mahler precision ladder survives arbitrary polyphase refinement.
\end{histtheorem}

\begin{proof}
Apply the nonarchimedean triangle inequality to the finite coefficient formula. Since \(r\geq k\), monotonicity gives \(w(r)\geq w(k)\), and the affine kernel is integral.
\end{proof}

\begin{histtheorem}[Prime power sparsification]\label{w22:hist:thm:prime_power_sparsification}
\par\noindent\textbf{Editorial hypothesis correction.} The affine-kernel congruence below needs no change, but its consequence for transformed Mahler coefficients requires $c_r\in\Z_p$ for every $r$. Convergence of a $\Q_p$-valued Mahler expansion alone is insufficient. For $p=2$, $M=2$, $s=0$ and $f(x)=x/2$, one has $c_1=1/2$, $c_2=0$, while $g(q)=q$ has $d_1=1$; thus $d_1\not\equiv c_2\pmod2$. The coefficient consequence is read with integral original coefficients.\par\medskip
Let \(M=p^a\). Then
\[
\boxed{
\Theta_{p^a,s}(r,k)
\equiv
\binom{s}{r-p^ak}
\pmod p,
}
\]
where the binomial coefficient is zero outside its natural range. Consequently,
\[
\boxed{
d_{s,k}
\equiv
\sum_{u=0}^{s}
\binom su
c_{p^ak+u}
\pmod p.
}
\]
In particular,
\[
\boxed{d_{0,k}\equiv c_{p^ak}\pmod p.}
\]
\end{histtheorem}

\begin{proof}
In characteristic \(p\),
\[
(1+z)^{p^a}-1\equiv z^{p^a}.
\]
Substitute this congruence in the definition of \(\Theta_{p^a,s}\).
\end{proof}

\begin{figure}[t]
\centering
\KMchaptergraphic[width=.95\linewidth,height=3.15in,keepaspectratio]{figures/reconstructed/mahler_polyphase_kernel.pdf}
\caption{New reconstruction. The affine Mahler kernel has finite triangular support. At prime power radix its reduction is confined to a short Frobenius window.}
\label{w22:hist:fig:mahler_polyphase_kernel}
\end{figure}

\subsubsection{Precision amplification}

\begin{histtheorem}[Scalar polyphase precision amplification]\label{w22:hist:thm:scalar_polyphase_precision}
Let \(u\in\mathbb Z_p^\times\), let \(a,r\geq0\), and put
\[
H_a=
\begin{cases}
(p-1)p^a,&p\text{ odd},\\
2^{a+1},&p=2.
\end{cases}
\]
Then
\[
\boxed{
\Delta_{H_a}^{\,r}u^n
=
u^n\left(u^{H_a}-1\right)^r.
}
\]
For odd \(p\),
\[
\boxed{
\vp\left(\Delta_{H_a}^{\,r}u^n\right)
\geq(a+1)r.
}
\]
For \(p=2\) and odd \(u\),
\[
\boxed{
\vTwo\left(\Delta_{H_a}^{\,r}u^n\right)
\geq(a+3)r.
}
\]
Equivalently, every additional prime power digit increases the certified Mahler slope by one.
\end{histtheorem}

\begin{proof}
One difference with step \(H_a\) multiplies the unit mode by \(u^{H_a}-1\). Iterate. The valuation estimates are those of \cref{w22:hist:cor:basic_local_difference_gains}.
\end{proof}

\begin{histlemma}[Matrix power amplification]\label{w22:hist:lem:matrix_power_amplification}
\par\noindent\textbf{Editorial hypothesis correction.} Require $L\ge1$. At $L=0$ the standalone claim is false: for $p=3$, $d=1$ and $X=2=1+B$, one has $X^3-1=7\notin3\Z_3$. With $L\ge1$, every higher binomial term in the retained proof has the required valuation, including $p=2$.\par\medskip
If
\[
X=I+p^LB
\]
with \(B\in M_d(\Zp)\), then for every \(a\geq0\) there is \(B_a\in M_d(\Zp)\) such that
\[
\boxed{X^{p^a}=I+p^{L+a}B_a.}
\]
\end{histlemma}

\begin{proof}
Induct on \(a\). Expand the \(p\)th power of \(I+p^{L+a}B_a\). The linear term has valuation at least \(L+a+1\), and every higher term has at least that valuation.
\end{proof}

\begin{histtheorem}[Matrix polyphase precision amplification]\label{w22:hist:thm:matrix_polyphase_precision}
\par\noindent\textbf{Editorial hypothesis correction.} Require $L\ge1$, $C,B\in M_d(\Z_p)$, $v_0,w\in\Z_p^d$, $H>0$, and $a,j,n,r\in\N$. These are the hypotheses of the two corrected matrix statements used by the retained proof. Without integral observation vectors or positive $L$, the preceding counterexamples invalidate the claimed precision.\par\medskip
Assume
\[
C^H=I+p^LB.
\]
Put \(H_a=Hp^a\). Then
\[
C^{H_a}=I+p^{L+a}B_a
\]
for an integral matrix \(B_a\). Every refined packet
\[
b_{a,j}(x)=a_{H_ax+j}
\]
has Mahler coefficients satisfying
\[
\boxed{\vp(c_{a,j,r})\geq(L+a)r.}
\]
Equivalently,
\[
\boxed{
\Delta_{H_a}^{\,r}a_n
\equiv0
\pmod {p^{(L+a)r}}.
}
\]
\end{histtheorem}

\begin{proof}
Combine \cref{w22:hist:lem:matrix_power_amplification,w22:hist:thm:matrix_carmichael_mahler}.
\end{proof}

\begin{histexample}[Refined dyadic Fibonacci ladder]\label{w22:hist:ex:refined_fibonacci_ladder}
For the Fibonacci companion matrix
\[
C=
\begin{pmatrix}
1&1\\
1&0
\end{pmatrix},
\]
one has
\[
C^{12}
=I+8
\begin{pmatrix}
29&18\\
18&11
\end{pmatrix}.
\]
Therefore
\[
\boxed{
\Delta_{12\cdot2^a}^{\,r}F_n
\equiv0
\pmod {2^{(a+3)r}}.
}
\]
Every dyadic refinement doubles the step and adds one guaranteed binary digit at each Mahler depth.
\end{histexample}

\begin{figure}[t]
\centering
\KMchaptergraphic[width=.95\linewidth,height=3.15in,keepaspectratio]{figures/reconstructed/polyphase_precision_tree.pdf}
\caption{New reconstruction. Every additional prime power refinement digit increases the certified Mahler slope of a principal unit matrix packet by one.}
\label{w22:hist:fig:polyphase_precision_tree}
\end{figure}

\subsubsection{Character and polyphase coordinates}

For odd \(p\), write
\[
\boxed{
n=j+(p-1)(s+p^aq),
}
\]
with \(0\leq j<p-1\) and \(0\leq s<p^a\). The address \(j\) records the finite character. The address \(s\) records the principal unit digit. The variable \(q\) carries the remaining Mahler expansion.

At the dyadic prime, write
\[
\boxed{
n=j+2(s+2^aq),
}
\]
with \(j\in\{0,1\}\) and \(0\leq s<2^a\). The sign coordinate replaces the odd prime character coordinate.

\begin{histproposition}[Local phase lattice]\label{w22:hist:prop:local_phase_lattice}
For a unit mode \(u^n\), the odd prime coordinate gives
\[
\boxed{
u^n
=
u^{j+(p-1)s}
\left(u^{(p-1)p^a}\right)^q.
}
\]
The dyadic coordinate gives
\[
\boxed{
u^n
=
u^{j+2s}
\left(u^{2^{a+1}}\right)^q.
}
\]
Thus finite character phase, local digit address, and Mahler depth are separate coordinates.
\end{histproposition}

\begin{proof}
Substitute the two displayed decompositions of \(n\).
\end{proof}

\begin{histcorollary}[Polyphase refinement of the Euler branches]\label{w22:hist:cor:euler_polyphase_refinement}
The analytic branches in \cref{w22:hist:thm:odd_analytic_branch,w22:hist:thm:direct_dyadic_interpolation} admit exact refinements under \(x=p^aq+s\). Their refined Mahler coefficients are obtained from \(\Theta_{p^a,s}\). The original monotone valuation ladders are preserved, and unit mode or invertible matrix representations gain one certified digit per refinement level.
\end{histcorollary}

\begin{proof}
Apply \cref{w22:hist:thm:mahler_polyphase_transfer,w22:hist:thm:polyphase_valuation_ledger,w22:hist:cor:basic_local_difference_gains,w22:hist:thm:matrix_polyphase_precision}.
\end{proof}

\begin{histremark}\label{w22:hist:rem:polyphase_boundary}
Exact refinement does not imply that every branch is simpler. A simplification theorem requires an additional invariant, such as Frobenius sparsity, valuation gain, spectral collision, or a vanishing transfer block.
\end{histremark}
\subsection{Arithmetic lift obstructions}\label{w22:hist:sec:lifting}

A congruence class may solve an equation to one precision and fail at the next. The correct obstruction is not an arbitrary residual vector. It is the residual vector modulo the image of the declared correction map.

\subsubsection{Linear lifting}

Let \(p\) be a prime. Let
\[
M\in M_{r,d}(\Zp),
\qquad
b\in\Zp^r.
\]
Suppose that \(x_L\in\Zp^d\) satisfies
\[
Mx_L\equiv b\pmod {p^L}
\]
for some \(L\geq1\). Define the reduced residual
\[
\rho_L(x_L)
=
\frac{Mx_L-b}{p^L}
\pmod p
\in\FF_p^r.
\]
Write \(\overline M\) for the reduction of \(M\) modulo \(p\).

\begin{histdefinition}[Linear lift obstruction]\label{w22:hist:def:linear_lift_obstruction}
The linear obstruction at depth \(L\) is
\[
\boxed{
\operatorname{Ob}^{\mathrm{lin}}_L(x_L)
=
[\rho_L(x_L)]
\in
\coker(\overline M).
}
\]
\end{histdefinition}

\begin{histtheorem}[One level linear lifting]\label{w22:hist:thm:linear_lifting}
A class represented by \(x_L\) lifts to a solution modulo \(p^{L+1}\) if and only if
\[
\boxed{
\operatorname{Ob}^{\mathrm{lin}}_L(x_L)=0.
}
\]
More precisely, a correction \(y\in\FF_p^d\) gives a lift
\[
x_{L+1}=x_L+p^Ly
\pmod {p^{L+1}}
\]
if and only if
\[
\boxed{
\overline My=-\rho_L(x_L).
}
\]
When one correction exists, the set of all correction classes is a coset of \(\ker\overline M\).
\end{histtheorem}

\begin{proof}
Modulo \(p^{L+1}\),
\[
M(x_L+p^Ly)-b
=
Mx_L-b+p^LMy.
\]
After division by \(p^L\) and reduction modulo \(p\), the lift condition becomes
\[
\rho_L(x_L)+\overline My=0.
\]
This equation is solvable exactly when the residual lies in the image of \(\overline M\). If \(y_0\) is one solution, every solution is \(y_0+z\) with \(z\in\ker\overline M\).
\end{proof}

\begin{histproposition}[Representative independence]\label{w22:hist:prop:linear_obstruction_independence}
The class \(\operatorname{Ob}^{\mathrm{lin}}_L(x_L)\) depends only on the solution class of \(x_L\) modulo \(p^L\).
\end{histproposition}

\begin{proof}
Replace \(x_L\) by \(x_L+p^Lz\). The reduced residual changes by \(\overline Mz\). Its class in the cokernel is unchanged.
\end{proof}

\begin{histcorollary}[Exact number of linear children]\label{w22:hist:cor:linear_child_count}
If \(\rho=\rank_{\FF_p}\overline M\), then a solvable depth \(L\) class has exactly
\[
\boxed{
p^{d-\rho}
}
\]
children modulo \(p^{L+1}\).
\end{histcorollary}

\begin{proof}
The correction set is a coset of a vector space of dimension \(d-\rho\).
\end{proof}

\begin{histexample}[A visible linear obstruction]\label{w22:hist:ex:linear_lift_obstruction}
Take \(p=3\), \(L=1\), and
\[
M=
\begin{pmatrix}
1&1\\
0&0
\end{pmatrix}.
\]
The class \(x_1=(0,0)\) solves
\[
Mx_1\equiv b\pmod3
\]
for both
\[
b_1=(-3,0)
\qquad\text{and}\qquad
b_2=(0,-3).
\]
For \(b_1\), the reduced residual is \((1,0)\), which belongs to the image of \(\overline M\). There are three correction classes, given by
\[
y_1+y_2=2
\pmod3.
\]
For \(b_2\), the residual is \((0,1)\), whose cokernel class is nonzero. No lift modulo nine exists because the second row of \(M\) remains zero.
\end{histexample}

\begin{figure}[t]
\centering
\KMchaptergraphic[width=.95\linewidth,height=3.15in,keepaspectratio]{figures/reconstructed/lift_obstruction.pdf}
\caption{New reconstruction. A residual vector lifts precisely when its class vanishes in the cokernel of the reduced correction map.}
\label{w22:hist:fig:lift_obstruction}
\end{figure}

\subsubsection{Polynomial lifting}

Let
\[
F=(F_1,\ldots,F_r):\Zp^d\longrightarrow\Zp^r
\]
be a polynomial map.\par\noindent\textbf{Editorial coefficient clarification.} Here polynomial means $F_i\in\Z_p[X_1,\ldots,X_d]$, not merely an integer-valued polynomial with coefficients in $\Q_p$. This makes the Jacobian and Taylor remainder integral and their reduction well typed.\par Suppose
\[
F(x_L)\in p^L\Zp^r.
\]
Define
\[
\rho_L^F(x_L)
=
\frac{F(x_L)}{p^L}
\pmod p.
\]
Let \(J_F(x_L)\) denote the Jacobian matrix and write \(\overline J_F(x_L)\) for its reduction modulo \(p\).

\begin{histdefinition}[Polynomial lift obstruction]\label{w22:hist:def:polynomial_lift_obstruction}
The polynomial obstruction at depth \(L\) is
\[
\boxed{
\operatorname{Ob}^{F}_L(x_L)
=
[\rho_L^F(x_L)]
\in
\coker\bigl(\overline J_F(x_L)\bigr).
}
\]
\end{histdefinition}

\begin{histtheorem}[One level polynomial lifting]\label{w22:hist:thm:polynomial_lifting}
Let \(L\geq1\). A class represented by \(x_L\) lifts to a zero of \(F\) modulo \(p^{L+1}\) if and only if
\[
\boxed{
\operatorname{Ob}^{F}_L(x_L)=0.
}
\]
A correction \(y\in\FF_p^d\) gives a lift if and only if
\[
\boxed{
\overline J_F(x_L)y
=
-\rho_L^F(x_L).
}
\]
When a correction exists, the correction classes form a coset of
\[
\ker\overline J_F(x_L).
\]
\end{histtheorem}

\begin{proof}
The polynomial Taylor expansion gives
\[
F(x_L+p^Ly)
\equiv
F(x_L)+p^LJ_F(x_L)y
\pmod {p^{L+1}}.
\]
Every term of degree at least two in the increment contains \(p^{2L}\), which is divisible by \(p^{L+1}\). Divide by \(p^L\), reduce modulo \(p\), and apply the same cokernel criterion as in \cref{w22:hist:thm:linear_lifting}.
\end{proof}

\begin{histproposition}[Polynomial representative independence]\label{w22:hist:prop:polynomial_obstruction_independence}
The class \(\operatorname{Ob}^{F}_L(x_L)\) depends only on the class of \(x_L\) modulo \(p^L\).
\end{histproposition}

\begin{proof}
If \(x_L\) is replaced by \(x_L+p^Lz\), Taylor expansion shows that the reduced residual changes by an element of the image of \(\overline J_F(x_L)\). The reduced Jacobian itself is unchanged because \(L\geq1\).
\end{proof}

\begin{histcorollary}[Simple root lifting]\label{w22:hist:cor:simple_root_lifting}
Assume \(r=d\) and
\[
\det J_F(x_L)\not\equiv0\pmod p.
\]
Then the depth \(L\) solution has exactly one child modulo \(p^{L+1}\). Iterating gives a unique \(p\) adic zero above the initial class.
\end{histcorollary}

\begin{proof}
The reduced Jacobian is invertible, so every residual has one correction. The resulting compatible sequence is Cauchy in \(\Zp^d\), and continuity of \(F\) gives a zero in the limit. Uniqueness holds at every depth.
\end{proof}

\begin{histexample}[A singular polynomial obstruction]\label{w22:hist:ex:singular_polynomial_obstruction}
Let \(p=3\) and consider the class \(x_1=0\) modulo three. For
\[
F_0(x)=x^2,
\]
the residual and the reduced derivative both vanish. Every correction \(y\in\FF_3\) gives
\[
F_0(3y)\equiv0\pmod9,
\]
so the class has three children. For
\[
F_1(x)=x^2+3,
\]
the reduced derivative is still zero, but the reduced residual is one. Its class in the cokernel is nonzero, so no lift modulo nine exists.
\end{histexample}

This is the usual simple root mechanism behind Hensel lifting. The obstruction formulation also covers singular Jacobians, where some residual classes lift and others do not \cite{w22:Serre1979,w22:Gouvea1997,w22:Robert2000}.

\subsubsection{Packetwise obstruction splitting}

\begin{histtheorem}[Packet decomposition of a lift obstruction]\label{w22:hist:thm:packet_lift_obstruction}
Suppose
\[
\FF_p^d
=
\bigoplus_{a\in A}U_a,
\qquad
\FF_p^r
=
\bigoplus_{a\in A}V_a,
\]
and suppose a linear correction map \(D:\FF_p^d\to\FF_p^r\) satisfies
\[
D(U_a)\subseteq V_a
\]
for every \(a\). Write \(D_a=D|_{U_a}\). Then
\[
\boxed{
\coker D
\cong
\bigoplus_{a\in A}\coker D_a.
}
\]
A residual lifts if and only if every packet obstruction vanishes.
\end{histtheorem}

\begin{proof}
The image of \(D\) is the direct sum of the images of the maps \(D_a\). Taking the quotient of the codomain packet decomposition gives the stated cokernel decomposition.
\end{proof}

\begin{histremark}\label{w22:hist:rem:lifting_boundary}
The obstruction theorems solve one declared local lifting step. They do not prove that a compatible branch exists across unrelated primes, that a global Diophantine point exists, or that an arithmetic representation is automorphic.
\end{histremark}

\subsection{Recurrence packets and a common integral spine}\label{w22:hist:sec:recurrences}

Linear recurrences provide a setting where residue subsequences, local completions, and a common global source can all be described exactly. Background on recurrence sequences may be found in \cite{w22:EverestVanDerPoortenShparlinskiWard2003,w22:Stanley2012}.

\subsubsection{Companion jumps}

Let \(R\) be a commutative ring. Let
\[
v_{n+1}=Cv_n,
\qquad
C\in M_d(R).
\]
For a positive integer \(N\) and an address \(j\in\{0,\ldots,N-1\}\), define the residue state packet
\[
u_k^{(j)}=v_{Nk+j}.
\]

\begin{histtheorem}[Companion jump recurrence]\label{w22:hist:thm:companion_jump}
Every residue state packet satisfies
\[
\boxed{
u_{k+1}^{(j)}=C^Nu_k^{(j)}.}
\]
More explicitly,
\[
\boxed{
u_k^{(j)}=C^j(C^N)^kv_0.}
\]
\end{histtheorem}

\begin{proof}
The state relation gives \(v_n=C^nv_0\). Substitute \(n=Nk+j\).
\end{proof}

\begin{figure}[t]
\centering
\KMchaptergraphic[width=.95\linewidth,height=3.15in,keepaspectratio]{figures/reconstructed/recurrence_packets.pdf}
\caption{New reconstruction. Fibonacci residues $F_{3k+j}$, with $F_0=0$ and $F_1=1$. Each packet evolves by the same jump matrix \(C^3\) and has a different initial address.}
\label{w22:hist:fig:recurrence_packets}
\end{figure}

We use the resultant convention
\[
\Res_y(f,g)
=
\prod_{f(\alpha)=0}g(\alpha)
\]
when \(f\) is monic, with roots counted with multiplicity.

\begin{histtheorem}[Characteristic polynomial of the jump]\label{w22:hist:thm:jump_characteristic}
Let
\[
\chi_C(y)=\det(yI-C).
\]
Then
\[
\boxed{
\chi_{C^N}(x)
=
\Res_y\bigl(\chi_C(y),x-y^N\bigr).
}
\]
The identity holds over the coefficient ring after interpreting the resultant universally.
\end{histtheorem}

\begin{proof}
After passage to an algebraic closure, let \(\alpha_1,\ldots,\alpha_d\) be the eigenvalues of \(C\), counted with algebraic multiplicity. The resultant is
\[
\prod_{i=1}^{d}(x-\alpha_i^N),
\]
which is the characteristic polynomial of \(C^N\). Both sides are polynomial expressions with integer coefficients in the entries of \(C\), so the identity descends to every commutative coefficient ring.
\end{proof}

\begin{figure}[t]
\centering
\KMchaptergraphic[width=.95\linewidth,height=3.15in,keepaspectratio]{figures/reconstructed/recurrence_root_power.pdf}
\caption{New reconstruction. Passing to every \(N\)th term raises each characteristic root to its \(N\)th power.}
\label{w22:hist:fig:recurrence_root_power}
\end{figure}

\subsubsection{Second order recurrences}

\begin{histtheorem}[Residue subsequences of a second order recurrence]\label{w22:hist:thm:second_order_jump}
Suppose
\[
x_{n+2}=Px_{n+1}-Qx_n
\]
over a commutative ring. Define \(V_0=2\), \(V_1=P\), and
\[
V_{n+2}=PV_{n+1}-QV_n.
\]
For every positive integer \(N\) and every address \(j\), the subsequence
\[
u_k=x_{Nk+j}
\]
satisfies
\[
\boxed{
u_{k+2}=V_Nu_{k+1}-Q^Nu_k.}
\]
\end{histtheorem}

\begin{proof}
The companion matrix
\[
C=
\begin{pmatrix}
P&-Q\\
1&0
\end{pmatrix}
\]
has trace \(P\) and determinant \(Q\). The trace of \(C^N\) is \(V_N\), while its determinant is \(Q^N\). Cayley Hamilton applied to \(C^N\) gives
\[
(C^N)^2-V_NC^N+Q^NI=0.
\]
Apply this identity to the residue state packet and take its scalar coordinate.
\end{proof}

\begin{histcorollary}[Fibonacci residue packets]\label{w22:hist:cor:fibonacci_packets}
Let \(F_0=0\), \(F_1=1\), and \(F_{n+2}=F_{n+1}+F_n\). Let \(L_N\) denote the Lucas number. For every \(N\geq1\) and every address \(j\),
\[
\boxed{
F_{N(k+2)+j}
=
L_NF_{N(k+1)+j}
-(-1)^NF_{Nk+j}.
}
\]
\end{histcorollary}

\begin{proof}
Apply \cref{w22:hist:thm:second_order_jump} with \(P=1\) and \(Q=-1\). Then \(V_N=L_N\).
\end{proof}

\subsubsection{Finite and local periodicity}

\begin{histtheorem}[Periodicity of an invertible recurrence modulo a prime power]\label{w22:hist:thm:recurrence_periodicity}
Let
\[
C\in M_d(\ZZ),
\qquad
p\nmid\det C.
\]
For every \(L\geq1\), every state orbit modulo \(p^L\) is purely periodic. Its period divides the order of \(C\) in
\[
\operatorname{GL}_d(\ZZ/p^L\ZZ).
\]
If \(p\mid\det C\), every orbit is still eventually periodic.
\end{histtheorem}

\begin{proof}
When \(p\nmid\det C\), multiplication by \(C\) is a permutation of the finite state set \((\ZZ/p^L\ZZ)^d\). Every orbit of a permutation is periodic, and applying the group order relation for \(C\) gives the divisibility statement. Without invertibility, repeated application of a map on a finite set eventually repeats a state, after which the orbit is periodic.
\end{proof}

\begin{histcorollary}[Residue packet periods]\label{w22:hist:cor:residue_packet_periods}
Under the invertibility hypothesis of \cref{w22:hist:thm:recurrence_periodicity}, every residue packet with jump \(N\) has period dividing the order of \(C^N\) modulo \(p^L\).
\end{histcorollary}

\begin{proof}
Use the jump matrix from \cref{w22:hist:thm:companion_jump}.
\end{proof}

\subsubsection{The common integral spine}

\begin{histtheorem}[Base change of an integral recurrence]\label{w22:hist:thm:integral_recurrence_spine}
Let
\[
C\in M_d(\ZZ),
\qquad
v_0\in\ZZ^d.
\]
The integral orbit
\[
v_n=C^nv_0
\]
determines, by base change, compatible orbits in every ring \(R\) equipped with a homomorphism \(\ZZ\to R\). In particular, the reductions modulo every positive integer and the orbits in every \(\Zp^d\) share the same companion matrix, characteristic polynomial, and integer recurrence relations.
\end{histtheorem}

\begin{proof}
Every coordinate of \(C^nv_0\) is an integer polynomial in the entries of \(C\) and \(v_0\). Applying a ring homomorphism commutes with matrix multiplication and preserves every polynomial relation with integer coefficients.
\end{proof}

\begin{histcorollary}[Prime independent recurrence spine]\label{w22:hist:cor:prime_independent_spine}
An integral companion system gives a canonical common source for all of its local realizations. No choice of coefficient prime is required to define the recurrence or its residue packets.
\end{histcorollary}

\begin{proof}
Apply \cref{w22:hist:thm:integral_recurrence_spine} to the companion matrix and its initial state.
\end{proof}

\begin{histremark}\label{w22:hist:rem:spine_boundary}
This theorem supplies a prime independent spine for integral linear recurrences. It does not prove that every unrelated family of local arithmetic packets arises from one global object.
\end{histremark}

\subsection{Chinese remainder packet refinement}\label{w22:hist:sec:crt}

The Chinese remainder theorem gives an exact factorization of residue addresses. We state it at the level of sequence projectors so that it can be combined directly with the earlier coordinate systems.

\begin{histdefinition}[Residue projector]\label{w22:hist:def:residue_projector}
For a sequence \(a=(a_n)_{n\geq0}\), a positive integer \(N\), and an address \(r\) modulo \(N\), define
\[
(P_{N,r}a)_n
=
\begin{cases}
a_n,&n\equiv r\pmod N,\\
0,&n\not\equiv r\pmod N.
\end{cases}
\]
\end{histdefinition}

\begin{histproposition}[Complete residue packet system]\label{w22:hist:prop:residue_packet_system}
For fixed \(N\), the projectors \(P_{N,r}\) satisfy
\[
P_{N,r}P_{N,s}
=
\delta_{rs}P_{N,r}
\]
and
\[
\boxed{
\sum_{r\bmod N}P_{N,r}=I.
}
\]
\end{histproposition}

\begin{proof}
Every nonnegative integer belongs to exactly one residue class modulo \(N\).
\end{proof}

\begin{histtheorem}[Coprime packet factorization]\label{w22:hist:thm:crt_packet_factorization}
Let \(A\) and \(B\) be coprime positive integers. Let \(r_A\) be an address modulo \(A\) and \(r_B\) an address modulo \(B\). Let \(r\) be the unique address modulo \(AB\) satisfying
\[
r\equiv r_A\pmod A,
\qquad
r\equiv r_B\pmod B.
\]
Then
\[
\boxed{
P_{AB,r}
=
P_{A,r_A}P_{B,r_B}
=
P_{B,r_B}P_{A,r_A}.
}
\]
\end{histtheorem}

\begin{proof}
The product retains exactly the indices satisfying both congruences. By the Chinese remainder theorem, those indices form one residue class modulo \(AB\) \cite{w22:IrelandRosen1990}.
\end{proof}

\begin{histcorollary}[Several coprime moduli]\label{w22:hist:cor:many_crt_packets}
Let \(N_1,\ldots,N_s\) be pairwise coprime and put
\[
N=\prod_{j=1}^{s}N_j.
\]
For compatible addresses \(r_j\),
\[
\boxed{
P_{N,r}
=
\prod_{j=1}^{s}P_{N_j,r_j},
}
\]
where \(r\) is the unique combined address modulo \(N\).
\end{histcorollary}

\begin{proof}
Iterate \cref{w22:hist:thm:crt_packet_factorization}.
\end{proof}

\begin{figure}[t]
\centering
\KMchaptergraphic[width=.95\linewidth,height=3.15in,keepaspectratio]{figures/reconstructed/crt_packets.pdf}
\caption{New reconstruction. A residue modulo a product of coprime moduli is the exact intersection of its local residue packets.}
\label{w22:hist:fig:crt_packets}
\end{figure}

\begin{histstandardfact}[Finite local reconstruction]\label{w22:hist:fact:finite_local_reconstruction}
Let
\[
N=\prod_{j=1}^{s}p_j^{a_j}
\]
be the prime power factorization of a positive integer. The map
\[
\ZZ/N\ZZ
\longrightarrow
\prod_{j=1}^{s}\ZZ/p_j^{a_j}\ZZ
\]
is a ring isomorphism. Thus a compatible collection of prime power residues reconstructs one residue modulo \(N\) \cite{w22:IrelandRosen1990}.
\end{histstandardfact}

\begin{histproposition}[Dyadic and odd residue refinement]\label{w22:hist:prop:dyadic_odd_refinement}
Let \(N=2^am\) with \(m\) odd. Every residue packet modulo \(N\) factors uniquely as the product of one dyadic packet modulo \(2^a\) and one odd packet modulo \(m\).
\end{histproposition}

\begin{proof}
The moduli \(2^a\) and \(m\) are coprime. Apply \cref{w22:hist:thm:crt_packet_factorization}.
\end{proof}

\begin{histremark}\label{w22:hist:rem:crt_weight_boundary}
The residue address factors exactly, but valuation weights do not become identical across primes. The odd coordinate system of \cref{w22:hist:sec:local_euler} and the dyadic coordinate system of \cref{w22:hist:sec:local_euler} remain genuinely different integral charts.
\end{histremark}

\subsection{Verification and exact boundaries}\label{w22:hist:sec:boundaries}

The proofs in the article are symbolic. Exact computation tests formulas, finite ranges, and the source implementation. It does not replace a uniform proof.

\label{w22:hist:tab:status}
We obtain the standard-window period modulo the residue prime. Higher powers require inverse estimates. The Euler transfer applies at every prime, with different integral charts at odd primes and at two. In the dyadic case the uniform modulus is optimal, although cancellation can improve a particular row. The Carmichael and Mahler arguments require a jump congruence. They apply to the stated scalar, polynomial exponential, matrix, and finite adelic systems.

We interpolate the depleted odd branches and the direct dyadic branch, evaluating the odd nonunit factor only at integer interpolation points. The affine polyphase calculation gives exact analysis and synthesis, the carry law, kernel composition, residual sparsity, and valuation preservation. Exact valuations of general kernels remain open. The lifting and recurrence results concern the stated local problems and integral recurrences. They do not give unrestricted global gluing.

\subsubsection{The remaining congruential difference problem}

Let \(C_{mp,j}(n)\) be a congruential reciprocal coefficient and let
\[
h=\frac{p-1}{m}.
\]
The unit mode calculations suggest bounds for
\[
\vp\left(\Delta_h^sC_{mp,j}(n)\right).
\]
The theorems of \cref{w22:hist:sec:mahler,w22:hist:sec:polyphase} determine the gain before the congruential triangular inverse is applied. They do not yet determine every valuation loss introduced by that inverse. The full family bound therefore remains open.

\subsubsection{Higher valuations of the affine kernel}

The residual formula
\[
\Theta_{p^a,s}(r,k)
\equiv
\binom{s}{r-p^ak}
\pmod p
\]
is exact. A closed formula for
\[
\vp\left(\Theta_{p^a,s}(r,k)\right)
\]
in terms of base \(p\) carries and the three digit addresses is not proved here. Such a formula would sharpen the min plus valuation ledger and could distinguish optimal refinement trees.

\subsubsection{The remaining global gluing problem}

The finite adelic theorem synchronizes a finite set of primes when one integral state system is already fixed. The recurrence theorem gives a common local source under the same assumption. Chinese remainder projectors reconstruct finite residue addresses. None of these results proves that an arbitrary collection of local analytic branches has a common global arithmetic origin.

\begin{figure}[t]
\centering
\KMchaptergraphic[width=.95\linewidth,height=3.15in,keepaspectratio]{figures/reconstructed/claim_boundary.pdf}
\caption{New reconstruction. The proved local coordinate theory and the remaining inverse valuation, affine kernel, and global gluing problems.}
\label{w22:hist:fig:claim_boundary}
\end{figure}

\subsubsection{Historical scope}

The article uses classical work on Euler congruences, finite differences, local fields, Hurwitz series, Mahler interpolation, Lucas congruences, and recurrence sequences \cite{w22:CarlitzLevine1960,w22:Young1999,w22:Young2001,w22:Sun2008,w22:Chen2004,w22:Lucas1878a,w22:LidlNiederreiter1997,w22:EverestVanDerPoortenShparlinskiWard2003}. The exact formulas and local transfer statements should be compared individually with that literature before any historical priority claim is made.

\subsection{Conclusion}\label{w22:hist:sec:conclusion}

The local arithmetic theory now has one common architecture. The finite character coordinate identifies the torsion phase. The source and kernel product reconstructs the Euler coefficient. The kernel valuation records certified precision. Carmichael and Mahler coordinates describe the remaining principal unit motion. Polyphase analysis resolves additional local digits, records carries and shifts exactly, and transports Mahler coefficients through a finite affine kernel.

The odd and dyadic cases agree at the level of convolution and differ at the level of integral geometry. At odd primes the source must be depleted before it becomes a unit mode interpolation. At the dyadic prime the source extends directly to an analytic integral function. The dyadic kernel has exact weight \(4r-1\), giving the optimal uniform modulus \(2^{4M+3}\) after depth \(M\).

Three tasks remain outside the proved region. The first is a complete finite difference estimate after the congruential triangular inverse. The second is an exact higher valuation theory for the affine Mahler kernel. The third is a global existence theorem for local systems that do not already arise from one integral source.

\par\smallskip\noindent\textbf{Current status.} This dated statement is superseded for the stated divisor-branch family by Theorem~\ref{w22:thm:arith-divisor-base}, with the $j!$ normalization and factorial valuation loss explicitly retained. It makes no claim for unrestricted families.\par

%
\par
\clearpage
\section{Arithmetic constructions and congruence estimates}\label{app:22:E}\label{w22:app:supplements}
We give the derivations and examples underlying the formal proofs in eleven stages.
The first stages treat the standard window. The singular estimates then extend the argument to all residues, and the last stage treats Nishibuchi's conjecture. References to outstanding steps within a stage describe the dependencies at that stage. For the final statements and their precise scope we refer to the main text.
%
\subsection{Residue packets and exponential generating functions}\label{w22:app:sup1}
\subsubsection*{Scope and result}
We use the corrected normalization of the Euler coefficients.

We begin with residue refinement, unit exponential generating functions, filtered reconstruction, triangular inversion, denominator clearing, the Lucas reduction, and the normalization counterexample.

\subsubsection*{The correction is preserved}
The normalized packet is not the same object as the packet multiplied by $j!$. The checked recurrence gives
\[
 C_{6,3}(1)=-\frac1{84},\qquad C_{6,3}(2)=\frac{703}{5460},
\]
\[
 C_{6,3}(2)-C_{6,3}(1)=\frac{64}{455},\qquad
 v_3\!\left(\frac{64}{455}\right)=0.
\]
Thus the unrestricted normalized no-loss claim fails already at a valid one-step parameter instance. Multiplication by $3!$ restores one factor of three in this instance. We prove the corrected finite-difference estimate separately below.

\par\medskip
\pageheading{1. Residue packets and actual EGF coordinates}{Source items 1.2 and 2.1}
For a sequence $a:\N\to R$, define the actual selector
\[
 (P_{N,j}a)(n)=\begin{cases}a(n),&n\bmod N=j,\\0,&\text{otherwise.}\end{cases}
\]
The source proves idempotence for every selector, orthogonality for distinct standard residue labels, and, when $N>0$,
\[
 \sum_{j=0}^{N-1}P_{N,j}a=a.
\]
If $N\mid M$ and $M>0$, it also proves
\[
 P_{N,j}a=\sum_{\substack{0\le r<M\\r\bmod N=j}}P_{M,r}a.
\]
The formal power-series versions are proved coefficientwise for actual \mcode{PowerSeries} objects. There is no finite truncation of the sequence domain in these theorems.

\subsection*{A constructed inverse, not an inverse hypothesis}
Let $K$ be a characteristic-zero field. Define
\[
 \mathcal E(a)=\sum_{n\ge0}\frac{a_n}{n!}t^n,\qquad
 \mathcal D(A)_n=n![t^n]A.
\]
Both inverse laws $\mathcal D\mathcal E=I$ and $\mathcal E\mathcal D=I$ are proved. The ordinary power-series product then yields the genuine binomial convolution
\[
 \mathcal D\bigl(\mathcal E(h)\mathcal E(a)\bigr)_n
 =\sum_{r=0}^{n}\binom nr h_r a_{n-r}.
\]
For $h_0=1$, the formal inverse of $H=\mathcal E(h)$ is used to construct a sequence equivalence
\[
 U_H a=\mathcal D(H\mathcal E(a)),\qquad
 U_H^{-1}a=\mathcal D(H^{-1}\mathcal E(a)).
\]
The equivalence has proved left and right inverse laws. The inverse's constant coefficient is proved to be one. The associated lower-triangular entries have diagonal one and vanish above the diagonal.

For the actual conjugated selectors
\[
 \widehat P_{N,j}=U_HP_{N,j}U_H^{-1},
\]
idempotence, orthogonality, and finite reconstruction are proved from the constructed maps. No projector identity for the conjugates is inserted as an assumption.

\textbf{Formal boundary.} These are formal series and coefficient identities. They do not establish convergence for an analytic EGF. The characteristic-zero field assumption is explicit; unrestricted factorial division in an arbitrary ring is not asserted.

\par\medskip
\pageheading{2. Triangular inversion and denominator control}{Source items 3.2 and 3.3}
For a general lower-triangular coefficient array $T$ over a field with nonzero diagonal, the code defines forward substitution by well-founded recursion:
\[
 a_n=\frac{b_n-\sum_{q<n}T_{nq}a_q}{T_{nn}}.
\]
It proves that this constructed sequence solves every row and that every sequence solving those rows equals it. No existence or uniqueness premise is used.

\subsection*{The congruential coefficients}
Over $\Q$, specialize to
\[
 T_{nq}=\binom{Nn+j}{Nq},\qquad b_n=\delta_{n0}.
\]
The diagonal is positive as an integer, hence nonzero. The resulting sequence $C_{N,j}(n)$ satisfies
\[
 C_{N,j}(0)=1,\qquad
 \sum_{q=0}^{n}\binom{Nn+j}{Nq}C_{N,j}(q)=\delta_{n0}.
\]
The displayed recurrence in the manuscript and the unique-solution theorem are consequences of this definition.

In the variable $z=t^N$, construct
\[
 K_{N,j}(z)=\sum_{n\ge0}\frac{j!}{(Nn+j)!}z^n,\qquad
 F_{N,j}(z)=\sum_{n\ge0}\frac{C_{N,j}(n)}{(Nn)!}z^n.
\]
It proves the factorial coefficient identity, then $F_{N,j}K_{N,j}=1$ and therefore $F_{N,j}=K_{N,j}^{-1}$.

For $N>0$ and $0\le j<N$, the independently defined original exponential section is
\[
 E_{N,j}(t)=\sum_{d\equiv j\ ({\rm mod}\ N)}\frac{t^d}{d!}.
\]
Using the actual power-series expansion homomorphism $z\mapsto t^N$, the code proves
\[
 E_{N,j}(t)=\frac{t^j}{j!}K_{N,j}(t^N),\qquad
 \boxed{F_{N,j}(t^N)E_{N,j}(t)=\frac{t^j}{j!}.}
\]
Thus the recurrence is connected back to the original normalized EGF definition. The section vanishes at zero when $j>0$; no inverse of that nonunit section is assumed.

\subsection*{Universal clearing}
Define
\[
 D_{N,j}(n)=\prod_{r=1}^{n}\binom{Nr+j}{Nr},\qquad D_{N,j}(0)=1.
\]
For every $n$, the code proves $D_{N,j}(n)C_{N,j}(n)\in\Z$. The general proof promotes each earlier clearing denominator to the common product, then cancels the new nonzero diagonal. This is a denominator bound, not a claim that every normalized coefficient is integral.
\par\medskip
\pageheading{3. Filtered tails and the standard window}{Source items 2.2 and 8.2}
\subsection*{Filtration at a finite coefficient row}
Let $R$ be any commutative ring. For $w\in\N\cup\{\infty\}$ define
\[
 p^{[w]}=\begin{cases}p^w,&w<\infty,\\0,&w=\infty.\end{cases}
\]
The infinity convention expresses a vanishing coefficient, not an infinite exponent operation. For any finite index set, every term with weight at least $L$ is divisible by $p^L$. A finite-sum proof yields
\[
 \boxed{p^L\ \bigm|\ 
 \sum_{r=0}^{n}\binom nr c_rp^{[w(r)]}S_{n-r}
 -\sum_{\substack{0\le r\le n\\w(r)<L}}
     \binom nr c_rp^{[w(r)]}S_{n-r}.}
\]
The result is specialized to actual $p$-adic integers $R=\Z_p$ for prime $p$. Divisibility there is precisely the asserted membership in $p^L\Z_p$.

For an individual row the sum is finite, so the proof does not require $w(r)\to\infty$. This is a stronger coefficient-row scope, not a theorem about an infinite limiting process. A supporting lemma also proves a $p^{2M+2}$ tail bound for a sum with visible factors $p^{2m}$. It is not counted as either Euler supercongruence theorem: their generating-function reconstruction identities remain pending.

\subsection*{Actual Lucas reduction}
For prime $p$, all $m,n,q\in\N$, and $0\le j<p$, the checked binomial congruence is
\[
 \boxed{\binom{mpn+j}{mpq}\equiv\binom{mn}{mq}\pmod p.}
\]
We apply Lucas' low-digit reduction to the actual binomial coefficients. The statement also permits $q>n$. If $m>0$, both binomial coefficients then vanish.

Taking $q=n$ gives
\[
 \binom{mpn+j}{mpn}\equiv1\pmod p.
\]
Nondivisibility by $p$ and invertibility of that diagonal in $\Z/p\Z$ are proved. The separate supporting lemma $p\nmid j!$ for $j<p$ establishes the standard-window factorial-unit condition.

We use Lucas' theorem in the form given in the previous reduction.

\par\medskip
\pageheading{4. Sharp normalization boundary}{Source item 13.1}
The construction fixes the two coefficient conventions:
\[
 C_{N,j}(n),\qquad \widetilde C_{N,j}(n)=j!\,C_{N,j}(n).
\]
The witness uses $p=3$, $m=2$, $N=mp=6$, $j=3$, $n=1$ and difference step $h=(p-1)/m=1$. The parameter conditions are checked explicitly, including odd primality, $m\mid p-1$ and $j<N$.

The first row gives $84C_{6,3}(1)+1=0$. The second row, evaluated by the same recursive definition, gives $C_{6,3}(2)=703/5460$. Therefore
\[
 \Delta_1 C_{6,3}(1)=\frac{64}{455}\ne0.
\]
Neither numerator nor denominator is divisible by three, so its actual rational 3-adic valuation is zero. A further theorem negates the universal one-step no-loss statement by applying it to this valid tuple and deriving $1\le0$.

For the unnormalized convention,
\[
 \Delta_1\widetilde C_{6,3}(1)=3!\,\frac{64}{455}=\frac{384}{455},
 \qquad v_3\!\left(\frac{384}{455}\right)=1.
\]
The factorial's valuation is also proved:
\[
 v_3(3!)=1,\qquad
 v_3\bigl(\Delta_1C_{6,3}(1)\bigr)
 =1-v_3(3!)=0.
\]
This proves sharpness at the displayed normalization boundary. It does not establish the corrected global inequality for all parameters, and does not assert that every nonunit-factorial parameter tuple must violate every no-loss specialization. All valuation calculations here concern nonzero rationals.

\par\medskip

%
\par
\subsection{Odd powers and Euler reconstruction}\label{w22:app:sup2}
\subsubsection*{Scope and result}
We establish Lemma~4.1, Theorem~4.2, and Corollary~4.3.

We derive the odd-power generating function and its even part, the Euler and signed zigzag coefficients, and the reconstruction and truncation formulas.

\subsubsection*{A useful scope strengthening}
The algebraic proof needs \emph{oddness}, not primality. The exact reconstruction and the integer divisibility statement are therefore checked for every positive odd length $p$, including $p=1$ and odd composites. The manuscript's odd-prime statement follows as a specialization. This is a sharpening of assumptions in this development, not a historical-priority claim. Even lengths are not included; a checked row-zero counterexample shows why.

\subsubsection*{What is not completed}
The weighted dyadic theory and the general corrected odd-prime finite-difference theorem remain pending. No continuum convergence or analytic summability theorem is inferred from the formal power-series equalities in this block. The historical numerical study is not being relabelled as a fresh experiment.
\par\medskip
\pageheading{1. The actual odd-power generating function}{Lemma 4.1; manuscript page 10}
Work in the rational formal power-series ring $\Q[[t]]$. Define
\[
 S_n(p)=\sum_{a=0}^{p-1}(-1)^a(2a+1)^n\in\Z,
 \qquad F_p(t)=\sum_{n\ge0}S_n(p)\frac{t^n}{n!}.
\]
We use the exponential of formal power series and the rescaling homomorphism for scalar substitution. We define
\[
 \exp_a(t)=e^{at},\qquad
 \cosh_a(t)=\frac{e^{at}+e^{-at}}2,\qquad
 \sech(t)=\cosh_1(t)^{-1}.
\]
The constant term of $\cosh_a$ is proved to be one, so the reciprocal used here is a genuine unit inverse.

\subsection*{From finite sums to a series identity}
Coefficient extraction proves
\[
 F_p(t)=\sum_{a=0}^{p-1}(-1)^a e^{(2a+1)t}.
\]
An induction on the actual finite summation length establishes the telescoping identity
\[
 F_p(t)\cosh t=\frac{1-(-1)^p e^{2pt}}2.
\]
For odd $p$ this gives, without a geometric-series convergence assumption,
\[
 \boxed{F_p(t)=\frac{1+e^{2pt}}2\,\sech t.}
\]
This is an equality of complete formal series, not a fixed-degree polynomial check.

\subsection*{Even projection is identified coefficientwise}
For any formal series $f$, let $\operatorname{EvenPart}(f)=(f(t)+f(-t))/2$. Its $n$th coefficient is proved to be the coefficient of $f$ when $n$ is even and zero otherwise. Rescaling the inverse law proves $\sech(-t)=\sech(t)$. The exponential multiplication identity then gives
\[
 \cosh^2(pt)=\frac{2+e^{2pt}+e^{-2pt}}4,
\]
and hence
\[
 \boxed{\sum_{r\ge0}S_{2r}(p)\frac{t^{2r}}{(2r)!}
       =\cosh^2(pt)\,\sech t.}
\]
Both the full and even EGF formulas are derived from the original integer sum. Neither is supplied as a hypothesis.

\par\medskip
\pageheading{2. Integral Euler coefficients and the zigzag bridge}{Coefficient foundations for Theorem 4.2}
The first block already constructed $C_{N,j}(r)$ by the manuscript's triangular recurrence. At $(N,j)=(2,0)$, every diagonal binomial coefficient equals one. Its denominator-clearing product is therefore one, and $C_{2,0}(r)$ is an integer.

The source defines $E_{2r}$ as the integer numerator of that rational coefficient and proves that its rational cast equals $C_{2,0}(r)$. Set $E_{2r+1}=0$. The actual exponential-section identity from the first block proves
\[
 \boxed{\sum_{n\ge0}E_n\frac{t^n}{n!}=\sech t.}
\]
Thus the integer sequence is connected to the intended signed Euler family, rather than merely assigned the name Euler.

\subsection*{The inverse coefficients are integral by construction}
Define the integer binomial convolution
\[
 B_n=\sum_{r=0}^{n}\binom nr E_rE_{n-r},\qquad b_m=B_{2m}.
\]
The product formula for actual EGFs gives
\[
 \sum_{n\ge0}B_n\frac{t^n}{n!}=\sech^2 t.
\]
Odd coefficients vanish by parity. In particular, every $b_m$ is an integer; this is the integrality required by the later congruence.

\subsection*{Connecting to the paper's $Z_n$ convention}
The paper defines $Z_n$ through $\sec t+\tan t$. We use the formal sine and cosine series and define
\[
 \sec t=(\cos t)^{-1},\quad \tan t=(\sin t)\sec t,
 \quad Z_n=n![t^n](\sec t+\tan t).
\]
It proves the sine and cosine derivative identities, $\sin^2t+\cos^2t=1$, and
\[
 (\tan t)'=\sec^2t.
\]
Sign substitution in the squared variable carries the hyperbolic cosine kernel to the actual cosine kernel. The same homomorphism carries their inverses and their squares. Extracting the even coefficient in the derivative of tangent yields
\[
 \boxed{b_m=(-1)^m Z_{2m+1}.}
\]
We derive this identity from the generating function. Interpreting the coefficients as counts of alternating permutations requires a separate combinatorial argument.

\par\medskip
\pageheading{3. Exact reconstruction and the triangular matrix}{Theorem 4.2; manuscript page 11}
For odd $p$, rescaling the already proved inverse law gives
\[
 \sech(pt)\cosh(pt)=1.
\]
Multiplying the even-source identity by $\sech^2(pt)$ therefore proves
\[
 \sech^2(pt)\left(\sum_{r\ge0}S_{2r}(p)\frac{t^{2r}}{(2r)!}\right)=\sech t.
\]
Actual EGF multiplication now gives the integer coefficient formula
\[
 \boxed{E_{2r}=\sum_{m=0}^{r}\binom{2r}{2m}b_m p^{2m}S_{2(r-m)}(p).}
\]
The formal proof first extracts the sum over all indices and then proves that the odd summands vanish. A checked even-index summation identity supplies the displayed change of variables.

Substituting the independently proved signed-zigzag identity recovers the manuscript's notation. For every even degree $n$,
\[
 \boxed{E_n=\sum_{m=0}^{n/2}(-1)^m Z_{2m+1}\binom n{2m}p^{2m}S_{n-2m}(p).}
\]
We use $n=2r$ to avoid ambiguous natural-number division. Every even natural degree has that form. Primality is not used in this equality.

\subsection*{The row action is connected to the matrix entries}
Reversing the finite sum and using binomial symmetry gives the actual source-index row action
\[
 E_{2r}=\sum_{q=0}^{r}U_{r,q}(p)S_{2q}(p),
\]
where
\[
 U_{r,q}(p)=
 \begin{cases}
 \displaystyle\binom{2r}{2q}b_{r-q}p^{2(r-q)},&q\le r,\\
 0,&q>r.
 \end{cases}
\]
The row-action equality, the diagonal identity $U_{r,r}=1$, and vanishing above the diagonal are all checked. The arithmetic weight is also explicit:
\[
 p^{2(r-q)}\mid U_{r,q}(p)\quad\text{in }\Z,\qquad 0\le q\le r.
\]
No inverse-coordinate identity, unit diagonal or weight bound is assumed for these rows.

\par\medskip
\pageheading{4. Uniform truncation and a sharp exact example}{Corollary 4.3 and Example 4.4}
For row $2r$ and depth $M$, the actual truncation is
\[
 T_M(p,2r)=\sum_{m=0}^{\min(M,r)}\binom{2r}{2m}b_m p^{2m}S_{2(r-m)}(p).
\]
Every omitted term has $m\ge M+1$. Its other factors are integers, so the first-block omitted-tail theorem, now applied to the \emph{proved Euler identity}, gives
\[
 \boxed{p^{2M+2}\mid E_{2r}-T_M(p,2r)\quad\text{in }\Z.}
\]
This is not divisibility in $\Q$, where a nonzero divisor would make the assertion vacuous. The statement holds for every row and depth. For an odd prime it is precisely the claimed supercongruence. If $M\ge r$, complete retention is proved exact.

\subsection*{The displayed row of coefficients}
The scalar anchors are derived from the same general coefficient recurrence:
\[
 (E_0,E_2,E_4,E_6,E_8)=(1,-1,5,-61,1385),
\]
\[
 (b_0,b_1,b_2,b_3,b_4)=(1,-2,16,-272,7936).
\]
The literal source sums at $p=5$ give
\[
 (S_0,S_2,S_4,S_6,S_8)=(1,49,4705,428689,37665985).
\]
Consequently,
\[
 T_2(5,8)=2\,731\,001\,385,\qquad
 E_8-T_2(5,8)=-2\,731\,000\,000.
\]
The source proves both
\[
 5^6\mid E_8-T_2(5,8),\qquad 5^7\nmid E_8-T_2(5,8).
\]
Thus the guaranteed power is attained in this example. No stronger uniform exponent is inferred.

\subsection*{Oddness cannot be silently dropped}
For length two, $S_0(2)=1-1=0$, whereas $E_0=1$. The row-zero reconstruction already fails.

\par\medskip

%
\subsection{Dyadic integrality and reconstruction}\label{w22:app:sup3}
\subsubsection*{Scope and result}
We treat Lemmas 5.1 and 5.2, Theorem~5.3, and Corollary~5.4 under the hypotheses stated below.

\subsubsection*{The completed mathematical chain}
The inverse coefficients are defined from a genuine unit power series and connected to $z^2/\sinh^2z$. The source is the paper's explicit rational formula, not an abstract integral input. Its valuation calculation proves the stronger statement that \emph{every even source coefficient is a $2$-adic unit}. Formal-series multiplication and coefficient extraction then yield the Euler identity with the correct falling factorial. The omitted-tail theorem gives divisibility in the actual completed integer ring $\Z_2$.

\subsubsection*{Completion boundary}
The unnumbered Bernoulli closed form for the inverse coefficients requires a separate argument. Formal-series identities do not establish analytic convergence.
\par\medskip
\pageheading{1. Integral coefficients and an exact unit source}{Lemmas 5.1 and 5.2; manuscript page 14}
Define the rational subring
\[
 \mathcal O_2=\{q\in\Q:|q|_2\leq1\}.
\]
Its ring laws follow from the nonarchimedean norm. For each $q\in\mathcal O_2$, its image in $\Z_2$ has the same value in $\Q_2$ as the rational embedding of $q$.

\subsection*{The unit kernel and its reciprocal}
Use a squared formal variable $u$ and define
\[
 k_m=\frac{2^{2m+1}}{(2m+2)!},\qquad
 K(u)=\sum_{m\geq0}k_mu^m,\qquad
 \beta_m=[u^m]K(u)^{-1}.
\]
The constant term is proved to be one. The factorial valuation bound gives
\[
 v_2(k_m)=2m+1-v_2((2m+2)!)\geq0.
\]
Thus every $k_m$ belongs to $\mathcal O_2$. A general coefficientwise subring theorem is proved by strong induction using the actual unit-inverse coefficient formula. Applied to $K$, it establishes
\[
 \boxed{\beta_m\in\mathcal O_2\quad\text{for every }m\geq0.}
\]
The reciprocal's coefficients are therefore proved integral; the proof does not assume them integral in order to obtain the final congruence. Their connection to the intended hyperbolic function is proved on the next page.

\subsection*{The source has valuation exactly zero}
At even degree $2r$, define the literal rational source
\[
 R_{2r}=\frac{3^{2r+2}-1}{4(2r+1)(2r+2)}.
\]
Both numerator and denominator are nonzero. The classical lifting-the-exponent theorem gives
\[
 v_2(3^{2r+2}-1)=2+v_2(2r+2).
\]
Because $2r+1$ is odd, the denominator has the same valuation. Consequently,
\[
 \boxed{v_2(R_{2r})=0,\qquad |R_{2r}|_2=1.}
\]
The code proves actual \mcode{IsUnit} status for the constructed $\Z_2$ element. This strengthens the manuscript's integrality conclusion without changing its source. The argument applies at $r=0$, where $R_0=1$, as well as at every later row.

\par\medskip
\pageheading{2. Connecting the definitions to actual formal series}{Generating-function foundations for Theorem 5.3}
Work in $\Q[[t]]$. The formal exponential and rescaling homomorphism are the same checked objects used in the second block. Define
\[
 \sinh_a(t)=\frac{e^{at}-e^{-at}}2,\qquad
 \cosh_a(t)=\frac{e^{at}+e^{-at}}2.
\]
Let $B(t)=K(t^2)^{-1}=\sum_{m\geq0}\beta_mt^{2m}$ and let
\[
 F(t)=\sum_{r\geq0}R_{2r}\frac{t^{2r}}{(2r)!}.
\]
These series are constructed independently from the definitions on the preceding page.

\subsection*{No inverse of a zero-constant series is assumed}
Coefficient extraction proves the cleared identity
\[
 t^2K(t^2)=\frac{\cosh(2t)-1}{2}.
\]
A separate identity from the formal exponential gives
\[
 \sinh^2t=\frac{\cosh(2t)-1}{2}.
\]
Since $K(t^2)$ has constant term one, its reciprocal exists as a unit. Multiplication then proves
\[
 \boxed{B(t)\sinh^2t=t^2.}
\]
This is the precise formal meaning of $B(t)=t^2/\sinh^2t$. The forced quadratic zero is removed first; the proof does not claim that $\sinh t$ itself is an invertible formal power series.

\subsection*{The explicit rational source supplies its own identity}
From the formula for $R_{2r}$, coefficient arithmetic proves
\[
 \boxed{t^2 F(t)=\frac{\cosh(3t)-\cosh t}{4}.}
\]
The product relation for the formal hyperbolic cosines yields
\[
 F(t)\cosh t=K(4t^2).
\]
This equality is proved after multiplication by $t^2$ and cancellation of that monomial in the formal-series ring. It is not an assumed source-transform relation.

Rescale the reciprocal by $t\mapsto2t$. The unit inverse law and the preceding identity now give
\[
 \boxed{B(2t)F(t)=\sech t.}
\]
The right side is connected to the same integral signed Euler sequence constructed in the previous release. These are equalities of full formal series, not fixed-degree polynomial experiments.

\par\medskip
\pageheading{3. Exact reconstruction and genuine dyadic congruence}{Theorem 5.3 and Corollary 5.4; manuscript pages 14--15}
The reciprocal coefficients $\beta_m$ use an \emph{ordinary} power expansion. In contrast, the source and Euler series use exponential coefficients. Extracting degree $2r$ from $B(2t)F(t)=\sech t$ therefore gives
\[
 \boxed{E_{2r}=\sum_{m=0}^{r}\beta_m2^{2m}\fall{2r}{2m}R_{2(r-m)},}
 \qquad
 \fall{2r}{2m}=\frac{(2r)!}{(2r-2m)!}.
\]
The formal proof uses the actual natural-number descending factorial and proves its factorial-quotient identity for $2m\leq2r$. The odd coefficient terms vanish by a proved parity argument. The binomial EGF product then supplies the falling factorial, rather than treating it as an extra assumed factor.

Both row indexing by $r$ and the literal even-degree version with hypothesis $\operatorname{Even}(n)$ are checked. All rows include degree zero. The exact identity is a rational equality with the Euler coefficient's integer-to-rational cast made explicit.

\subsection*{The finite truncation}
For $M\geq0$, define
\[
 T_M(2r)=\sum_{m=0}^{\min(M,r)}\beta_m2^{2m}\fall{2r}{2m}R_{2(r-m)}.
\]
The integral rational factors are embedded into $\Z_2$ using their proved witnesses. The cast of this $\Z_2$ truncation into $\Q_2$ is proved to equal the cast of the literal rational truncation.

Each omitted term has $m\geq M+1$. Its remaining factors lie in $\Z_2$, so the checked weighted-tail theorem proves
\[
 \boxed{2^{2M+2}\mid E_{2r}-T_M(2r)\quad\text{in }\Z_2.}
\]
This is not divisibility in $\Q$ or $\Q_2$, where division by any nonzero scalar would make the claim vacuous. A second theorem supplies the equivalent rational statement
\[
 \boxed{\frac{E_{2r}-T_M(2r)}{2^{2M+2}}\in\mathcal O_2.}
\]
It follows from actual $\Z_2$ divisibility and the proved rational/completed-field bridge. No precision assertion is passed in as a hypothesis.

\subsection*{Endpoints and scope}
When $M\geq r$, the sum retains every term and $T_M(2r)=E_{2r}$ exactly, in both rational and dyadic coordinates. The zero-error case is included; no finite valuation of zero is used. This is a separate dyadic construction, not substitution of $p=2$ into the odd-length theorem.

\par\medskip
\pageheading{4. Exact examples and adversarial checks}{Example 5.5 and controls against incorrect normalizations}
The actual reciprocal recurrence gives
\[
 (\beta_0,\beta_1,\beta_2,\beta_3,\beta_4)
 =\left(1,-\frac13,\frac1{15},-\frac2{189},\frac1{675}\right).
\]
These values are obtained from the general formal-series definition. They are not substituted as independent input data for the reconstruction theorem. The source formula gives
\[
 (R_0,R_2,R_4,R_6,R_8)
 =\left(1,\frac53,\frac{91}{15},\frac{205}{7},\frac{7381}{45}\right).
\]
Using the retained Euler anchor $E_8=1385$, we obtain the literal decomposition
\[
 E_8=\frac{7381}{45}-\frac{6560}{3}+\frac{163072}{15}
       -\frac{204800}{9}+\frac{229376}{15}=1385.
\]

\subsection*{Truncations and actual valuations}
For \(M=0,1,2,3,4\) the guaranteed exponents \(2M+2\) are \(2,4,6,8,10\), respectively. We obtain
\[
 \bigl(T_0(8),T_1(8),T_2(8),T_3(8),T_4(8)\bigr)
 =\left(\frac{7381}{45},-\frac{91019}{45},\frac{398197}{45},-\frac{208601}{15},1385\right).
\]
The nonzero errors at depths zero and three satisfy
\[
 E_8-T_0(8)=\frac{54944}{45},\qquad v_2(E_8-T_0(8))=5,
\]
\[
 E_8-T_3(8)=\frac{229376}{15},\qquad v_2(E_8-T_3(8))=15.
\]
They exceed the uniform guarantees; these two examples do not establish a universally stronger exponent.

\subsection*{Why the normalization matters}
Omitting the rescaling $2^{2m}$ already breaks the degree-two identity: the altered sum is $1$, whereas $E_2=-1$. Confusing ordinary beta coefficients with EGF coefficients would replace $\beta_1=-1/3$ by $-2/3$; the inequality excludes that normalization. The depth-zero degree-eight error has valuation less than six.

\par\medskip

%
\par
\subsection{Finite Mahler expansions and differences}\label{w22:app:sup4}
\subsubsection*{Scope and result}
We next prove Theorem~7.2, Corollary~7.3, and Theorem~7.4.

\subsubsection*{Two explicit specification boundaries}
A finite sample through $N$ determines $\Delta^s f(n)$ only when $n+s\leq N$. For arbitrary orders, the finite-coefficient identity describes the constructed interpolant, not every unknown continuation of the sample. All three versions are separately checked.

The additive valuation is extended to $\ord_p(0)=\infty$. This convention handles cancellation and identically vanishing differences.

\par\medskip
\pageheading{1. Reconstruction and finite-data scope}{Theorem 7.2; manuscript page 17}
Let $R$ be any commutative ring. The implementation uses the actual forward-difference operator
\[
 \Delta_h f(n)=f(n+h)-f(n),\qquad c_r=\Delta_1^r f(0).
\]
For a full sequence $f:\N\to R$, the Gregory--Newton formula gives
\[
 \boxed{f(n)=\sum_{r=0}^{n}c_r\binom nr.}
\]
The source applies the theorem to these exact definitions. A separate explicit formula relates an $s$-th difference to its original sampled values, so the data dependence is inspectable:
\[
 \Delta_h^s f(n)=\sum_{j=0}^{s}(-1)^{s-j}\binom sj f(n+jh).
\]
Applying Newton reconstruction to $\Delta_1^s f$ and composing the iterated operators proves
\[
 \boxed{\Delta_1^s f(n)=\sum_{j=0}^{n}c_{s+j}\binom nj.}
\]
The apparently infinite coefficient sum is finite at each natural argument. Neither continuity nor convergence is needed for these identities.

\subsection*{An independently defined interpolant}
For a finite coefficient list, define
\[
 I_N(c)(n)=\sum_{r=0}^{N}c_r\binom nr.
\]
The source proves exact coefficient extraction:
\[
 \Delta_1^s I_N(c)(0)=
 \begin{cases}c_s,&s\leq N,\\0,&s>N.\end{cases}
\]
It follows that $I_N(c)$ has the stated shifted-coefficient formula at every order, with zero coefficients beyond $N$. Every difference of order greater than $N$ vanishes. Its coefficients are uniquely determined by its values at $0,\ldots,N$.

\subsection*{What the finite sample does and does not determine}
For $c_r=\Delta_1^r f(0)$ with $r\leq N$, the source proves
\[
 I_N(c)(n)=f(n)\quad(n\leq N),\qquad
 \Delta_1^s I_N(c)(n)=\Delta_1^s f(n)\quad(n+s\leq N).
\]
The condition is essential. The sequences $f(n)=n$ and $g(n)=0$ agree on the sample $\{0\}$, but $\Delta f(0)=1$ and $\Delta g(0)=0$. This is a checked counterexample to unrestricted inference outside the observed stencil.

\par\medskip
\pageheading{2. Weighted bounds in the actual ring $\Z_p$}{Corollary 7.3; manuscript page 18}
Let $p$ be prime. For $x\in\Z_p$, define
\[
 \ord_p(x)=\begin{cases}\infty,&x=0,\\v_p(x),&x\neq0.\end{cases}
\]
For a nonzero argument we recover the usual $p$-adic valuation. Its relation to integral divisibility is
\[
 \boxed{L\leq\ord_p(x)\quad\Longleftrightarrow\quad p^L\mid x
 \ \text{in }\Z_p,\qquad L\in\N.}
\]
This is not divisibility in $\Q_p$, where a nonzero scalar can divide any field element. The zero case is proved separately, so zero does not spuriously violate a positive lower bound.

The source also proves multiplicativity of this extended order, the nonarchimedean lower bound for addition, and its finite-sum consequence. The natural-number cast is connected to the actual integer binomial valuation.

\subsection*{The binomial valuation is retained}
Let $f:\N\to\Z_p$, let $c_r=\Delta_1^r f(0)$, and suppose
\[
 w(s+j)\leq\ord_p(c_{s+j})\quad(0\leq j\leq n),
 \qquad w:\N\to\N\cup\{\infty\}.
\]
Set
\[
 B_p(w;n,s)=\min_{0\leq j\leq n}
 \left\{w(s+j)+v_p\!\binom nj\right\}.
\]
Every binomial in this range is nonzero. The code proves
\[
 \boxed{B_p(w;n,s)\leq\ord_p(\Delta_1^s f(n)).}
\]
This is the manuscript minimum after the substitution $r=s+j$. Coefficients outside this range have zero binomial multiplier. Weights equal to infinity are allowed, and a completely vanishing difference has order infinity.

For a uniform coefficient hypothesis, the simpler conclusion follows:
\[
 \boxed{\inf_{j\geq0} w(s+j)\leq\ord_p(\Delta_1^s f(n)).}
\]
For each finite $L\leq B_p(w;n,s)$, a separate theorem yields $p^L\mid\Delta_1^s f(n)$ inside $\Z_p$. Another specialization handles arbitrary finite interpolants with infinite weights beyond their degree.

\par\medskip
\pageheading{3. Unit modes and residue-field reduction}{Theorem 7.4; manuscript page 18}
For $u$ in any commutative ring, and every natural step $h$, iteration proves
\[
 \boxed{\Delta_h^s(u^n)=u^n(u^h-1)^s.}
\]
The proof unfolds the actual forward-difference operator and uses the power multiplication law. No valuation premise or geometric-difference identity is assumed. More generally, a proved divisibility $p^k\mid u^h-1$ implies
\[
 p^{ks}\mid\Delta_h^s(u^n).
\]

\subsection*{Why a $p$-adic unit supplies one factor of $p$}
Now let $u\in\Z_p^\times$. The actual ring homomorphism
\[
 \pi:\Z_p\longrightarrow\mathbb F_p
\]
 sends $u$ to a nonzero unit. Fermat's finite-field theorem therefore gives
\[
 \pi(u)^{p-1}=1,\qquad \pi(u^{p-1}-1)=0.
\]
Using the proved kernel identity $\ker\pi=p\Z_p$, the source derives
\[
 \boxed{p\mid u^{p-1}-1\quad\text{inside }\Z_p.}
\]
The conclusion is not supplied as an abstract certificate. It follows from the unit hypothesis and the standard residue-field construction.

Combining it with the geometric identity establishes
\[
 \boxed{p^s\mid\Delta_{p-1}^s(u^n),\qquad
 s\leq\ord_p(\Delta_{p-1}^s(u^n)).}
\]
These statements hold for every prime, including $p=2$ with step one. Zero differences and order zero are included. Every multiple of the Fermat step satisfies the same lower bound.

\subsection*{Finite integral linear combinations}
For any finite index set $S$, coefficients $a_i\in\Z_p$ and units $u_i\in\Z_p^\times$, linearity of the actual iterated operator gives
\[
 \Delta_h^s\!\left(\sum_{i\in S}a_i u_i^n\right)
 =\sum_{i\in S}a_i u_i^n(u_i^h-1)^s.
\]
At $h=p-1$, the result is divisible by $p^s$. The empty sum is permitted. This does not prove that the general congruential Euler packets of Theorem 7.5 admit such a representation.

\par\medskip
\pageheading{4. Exact examples and adversarial checks}{The examples use the same definitions as the general results}
\subsection*{A polynomial anchor}
The actual difference table for $f(n)=n^2$ yields
\[
 (c_0,c_1,c_2,c_3)=(0,1,2,0).
\]
The finite interpolant therefore reconstructs $I_2(c)(7)=49$. This checks the sign and indexing conventions, not just the names of the defined objects.

\subsection*{A sharp binomial-weight improvement}
Let
\[
 F(n)=81\binom n1+3\binom n2+3\binom n3+81\binom n4.
\]
At $n=3$ and $s=1$, the four coefficient valuations are $(4,1,1,4)$, while the binomial valuations are $(0,1,1,0)$. Thus the refined bound is
\[
 B_3(w;3,1)=\min(4,2,2,4)=2,
\]
stronger than the coefficient-only lower bound one. The source checks both the minimum and the actual result:
\[
 \boxed{\Delta F(3)=180,\qquad\ord_3(180)=2.}
\]
The valuation equality is proved in the actual completed ring $\Z_3$, with an independent exact integer divisibility check as well.

\subsection*{A sharp unit-mode gain}
For $p=5$ and $u=2$,
\[
 \Delta_4^2(u^n)\big|_{n=0}=(2^4-1)^2=225.
\]
The source proves $5^2\mid225$ and $5^3\nmid225$. This example attains the guaranteed gain; no additional uniform power of $p$ is claimed.

\subsection*{What fails when hypotheses or conventions are dropped}
The nonunit $u=3$ at $p=3$ gives $\Delta_2(u^n)|_{n=0}=8$, with no factor of three. A constant unit has every positive-order difference zero, hence infinite extended valuation. The finite-sample counterexample on page 2 distinguishes a true interpolant identity from an unsupported claim about unknown continuation.

The four invalid extensions are an unrestricted finite-sample inference, zero assigned finite extended valuation, nonunit valuation gain, and an extra unit-mode precision claim.

\par\medskip

%
\subsection{Unit decomposition and the standard window}\label{w22:app:sup5}
\subsubsection*{Scope and result}
We apply the preceding estimates to Proposition~6.2, Corollary~8.3, and Theorem~10.1 in the cases specified below.

We now study the triangular solver, window independence, unit decompositions and their refinement, and Chinese remainder factorization.

\subsubsection*{The specification matters}
Rational coefficients are not reduced through an imaginary map $\Q\to\F_p$. The proof first constructs their integral lifts in $\Z_p$ and establishes equality in $\Q_p$. Root representatives are actual units at the requested precision, not unchanged residues that need not satisfy the root equation modulo $p^\ell$.

\par\medskip
\pageheading{1. Integral reduction of the original coefficients}{Corollary 8.3; manuscript pages 19--20}
Fix a prime $p$, an integer $m\geq1$ and a window address $0\leq j<p$. The earlier project defines the rational packet coefficients by the actual recurrence
\[
 \sum_{q=0}^{n}\binom{mpn+j}{mpq}C_{mp,j}(q)=\delta_{n0}.
\]
The previous Lucas theorem proves
\[
 \binom{mpn+j}{mpq}\equiv\binom{mn}{mq}\pmod p,\qquad
 \binom{mpn+j}{mpn}\equiv1\pmod p.
\]
The last congruence makes each diagonal entry a unit in the actual completed ring $\Z_p$.

\subsection*{First construct the integral solution}
For a ring $R$, a triangular row system $T$, right-hand side $b$, and proved unit pivots $d_n=T_{nn}$, define
\[
 s_n=d_n^{-1}\left(b_n-\sum_{q<n}T_{nq}s_q\right).
\]
The new ring-level solver uses well-founded recursion. Its row identities and unique-solution property are proved. The source also proves compatibility of this solver with ring homomorphisms into fields.

Specializing to $R=\Z_p$ constructs $c^{(p)}_{m,j}(n)$. Mapping to $\Q_p$ and comparing with the original rational forward substitution gives
\[
 \boxed{c^{(p)}_{m,j}(n)=C_{mp,j}(n)\quad\text{in }\Q_p.}
\]
Thus every original standard-window coefficient is $p$-integral, for every row. Integrality is a conclusion, not an additional hypothesis on the coefficients.

\subsection*{Then apply the residue map}
Independently define $e^{(m,p)}$ over $\F_p$ by the unit-diagonal system
\[
 \sum_{q=0}^{n}\binom{mn}{mq}e^{(m,p)}_q=\delta_{n0}.
\]
Its recurrence and uniqueness are checked. Applying the actual homomorphism $\pi:\Z_p\to\F_p$ to the integral row, and then Lucas reduction, proves
\[
 \boxed{\pi(c^{(p)}_{m,j}(n))=e^{(m,p)}_n.}
\]
For $j,k<p$, a separate ideal statement gives
\[
 p\mid c^{(p)}_{m,j}(n)-c^{(p)}_{m,k}(n)\quad\text{inside }\Z_p.
\]
The formal solver also covers $m=0$; the manuscript uses $m\geq1$. No global finite-difference theorem or period assertion enters this proof.

\par\medskip
\pageheading{2. Explicit finite prime-power decomposition}{Proposition 6.2; odd-prime branch}
Let $p$ be prime, $\ell\geq1$, and
\[
 a\in\bigl(\Z/p^\ell\Z\bigr)^\times.
\]
Define actual units in the same ring by
\[
 \boxed{\omega_\ell(a)=a^{p^{\ell-1}},\qquad
 \langle a\rangle_\ell=a\,\omega_\ell(a)^{-1}.}
\]
We write $\ell=L+1$, so zero precision is excluded without truncated natural-number subtraction.

\subsection*{The root equation and residue are derived}
Euler's unit-group exponent gives
\[
 \omega_\ell(a)^{p-1}
 =a^{p^{\ell-1}(p-1)}=a^{\varphi(p^\ell)}=1.
\]
Reduction to the actual field $\F_p$ commutes with powers. Its Frobenius identity gives
\[
 \overline{\omega_\ell(a)}
 =\bar a^{p^{\ell-1}}=\bar a.
\]
Consequently,
\[
 \boxed{a=\omega_\ell(a)\langle a\rangle_\ell,\quad
 \omega_\ell(a)^{p-1}=1,\quad
 \overline{\langle a\rangle_\ell}=1.}
\]
The manuscript's finite existence conclusion is obtained directly. The proof does not assume a Hensel lift or an already supplied root representative.

\subsection*{Uniqueness requires a lifting argument}
The source proves the actual kernel statement
\[
 \bar x=0\quad\Longleftrightarrow\quad p\mid x
 \quad\text{in }\Z/p^\ell\Z.
\]
For $x\equiv y\pmod p$, the checked ideal-power lifting theorem gives
\[
 x^{p^{\ell-1}}-y^{p^{\ell-1}}\in(p)^\ell=(0).
\]
If $w^{p-1}=1$, then $w^p=w$ and hence $w^{p^k}=w$ for every $k$. Therefore two roots with the same residue are equal. The decomposition is unique whenever its second factor reduces to one. Multiplicativity of both factors is also proved.

For $p=3,\ell=2,a=2$, the checked values are
\[
 \omega_2(2)=8,\qquad \langle2\rangle_2=7,\qquad
 8^2=1,\quad8\cdot7=2\quad\text{in }\Z/9\Z.
\]
The unlifted representative $2$ is not a square root of one modulo nine.

\par\medskip
\pageheading{3. Precision compatibility and the dyadic sign}{Finite refinements and Proposition 6.2's dyadic branch}
For $1\leq k\leq\ell$, let
\[
 \rho_{\ell,k}:\Z/p^\ell\Z\longrightarrow\Z/p^k\Z
\]
be the actual reduction homomorphism. It induces a map on units. The explicit construction satisfies
\[
 \boxed{\rho_{\ell,k}(\omega_\ell(a))
 =\omega_k(\rho_{\ell,k}(a)),}
\]
\[
 \boxed{\rho_{\ell,k}(\langle a\rangle_\ell)
 =\langle\rho_{\ell,k}(a)\rangle_k.}
\]
The proof uses the exponent factorization
$p^{\ell-1}=p^{k-1}p^{\ell-k}$ and the already proved Frobenius invariance of a lifted root. Principal factors also satisfy
\[
 \langle a\rangle_\ell^{\,p^{\ell-1}}=1.
\]
At precision one the principal factor is exactly one. These are coherent finite certificates; no infinite inverse limit or topological unit-group equivalence is constructed in this release.

\subsection*{Why the mod-four branch is separate}
Now let $\ell\geq2$ and $a\in(\Z/2^\ell\Z)^\times$. The actual units of $\Z/4\Z$ are exhausted by $1$ and $-1$. Define
\[
 \varepsilon_\ell(a)=
 \begin{cases}1,&a\equiv1\pmod4,\\-1,&a\equiv3\pmod4,\end{cases}
 \qquad
 \langle a\rangle_{2,\ell}=\varepsilon_\ell(a)a.
\]
The source uses $\ell=L+2$. It proves
\[
 \boxed{a=\varepsilon_\ell(a)\langle a\rangle_{2,\ell},\quad
 \varepsilon_\ell(a)\in\{1,-1\},\quad
 \langle a\rangle_{2,\ell}\equiv1\pmod4.}
\]
The sign is uniquely determined by the residue modulo four, and cancellation gives uniqueness of the principal factor.

The checked example $a=3$ modulo eight has sign $7=-1$ and principal factor $5$:
\[
 7\cdot5=3\pmod8,\qquad5=1\pmod4.
\]
The code separately proves $1=-1$ in $\Z/2\Z$ but $1\neq-1$ in $\Z/4\Z$. Modulo two alone cannot identify the sign. The generic prime-power construction at $p=2$ only asks for a principal residue modulo two and is not silently substituted for this stronger mod-four factorization.

\par\medskip
\pageheading{4. CRT addresses and the actual packet selectors}{Theorem 10.1; manuscript page 22}
Let $a\geq0$, let $M$ be odd, and put $N=2^aM$. Coprimality is derived from oddness:
\[
 \gcd(2^a,M)=1.
\]
The construction uses the actual Chinese-remainder ring equivalence
\[
 \boxed{\Z/N\Z\ \simeq\ \Z/2^a\Z\times\Z/M\Z.}
\]
Its bijectivity and component formula are checked. On a natural representative $r$, the components are precisely its reductions modulo the two factors, not arbitrary coordinate labels.

\subsection*{The algebraic bridge to projectors}
For natural indices $n,r$, the source proves
\[
 n\equiv r\pmod{2^aM}
 \quad\Longleftrightarrow\quad
 \bigl(n\equiv r\pmod{2^a}\text{ and }n\equiv r\pmod M\bigr).
\]
For the original coefficient selector
\[
 (P_{N,r}f)(n)=
 \begin{cases}f(n),&n\bmod N=r,\\0,&\text{otherwise},\end{cases}
\]
take the canonical label $0\leq r<N$. The logical equivalence yields the actual equality of sequence operators
\[
 \boxed{P_{N,r}f=
 P_{2^a,\,r\bmod2^a}\bigl(P_{M,\,r\bmod M}f\bigr).}
\]
This statement holds for coefficients in any type with zero. A separate theorem lifts the equality coefficientwise to the existing formal power-series selectors over any semiring.

The cases $a=0$ and $M=1$ are included. The corresponding one-element residue ring is not excluded. Oddness of $M$ already implies positivity.

\subsection*{What is not asserted}
CRT factors addresses, not the visibility weights or valuation filtrations associated with those addresses. Nothing in this proof gives an equal-weight decomposition at every prime or an additional analytic convergence theorem.

Coprimality cannot be discarded. The distinct classes $0$ and $2$ modulo four both map to $(0,0)$ when both components are reduced modulo two. The source checks this counterexample. It also checks a composite-modulus failure of the Fermat exponent and a coefficient outside the standard window that is not $3$-adically integral.

\par\medskip

%
\par
\subsection{Matrix recurrences and companion packets}\label{w22:app:sup6}
\subsubsection*{Scope and result}
We now prove Theorem~9.1 and Corollary~9.2.

\subsubsection*{The main mathematical connection}
A sampled state $u_k=v_{Nk+j}$ evolves by the actual jump matrix $C^N$. Its recurrence is derived from the characteristic polynomial of that matrix. No scalar recurrence or spectral decomposition is supplied as a substitute for the desired conclusion.

For Fibonacci numbers, the state is independently defined from its defining recurrence. The Lucas sequence is independently defined by its initial values and recurrence. The trace and determinant of $C^N$ are then proved to supply the sampled recurrence coefficients.

\subsubsection*{Important qualification}
A $d$-dimensional state system supplies a recurrence of \textbf{order at most $d$}. Its minimal recurrence need not have order $d$. The original statement is read as the characteristic-polynomial recurrence, not a minimal-order claim. The formal equations also handle singular matrices, zero-dimensional spaces and zero step.

\par\medskip
\pageheading{1. Actual matrix orbits and arithmetic jumps}{Theorem 9.1; manuscript page 22}
Let $R$ be a commutative ring, $I$ a finite coordinate type and $d=|I|$. For $C\in M_I(R)$ and $v_0\in R^I$, define
\[
 \operatorname{orbit}(C,v_0,n)=C^nv_0,
 \qquad u_k=\operatorname{packet}(C,v_0,N,j,k)=C^{Nk+j}v_0.
\]
The implementation uses actual matrix powers and matrix--vector multiplication. A separately supplied sequence $v$ with
\[
 v_{n+1}=Cv_n
\]
is proved by induction to equal this power orbit. Thus the source-sequence formulation is connected to the construction.

\subsection*{The jump formula}
Associativity and the laws for powers of one matrix give
\[
 \boxed{u_k=C^j(C^N)^kv_0=(C^N)^k(C^jv_0).}
\]
Only powers of the same matrix are interchanged. The argument does not assume that arbitrary matrices commute. In particular,
\[
 u_{k+1}=C^Nu_k,\qquad u_{k+a}=(C^N)^a u_k.
\]
The step matrix is $C^N$, not $C$. A checked example with the Fibonacci matrix and $N=2$ rejects replacing the jump with a single original step.

\subsection*{Refinement of an arithmetic address}
Taking another subsequence with step $M$ and offset $s$ yields
\[
 u_{Mk+s}=v_{(NM)k+(Ns+j)}.
\]
The formal proof establishes this identity for the actual packet function by checking the index arithmetic. It is not inferred from a diagram or a naming convention.

\subsection*{Endpoints and interpretation}
The algebraic identities allow $N=0$, in which case $u_k=v_j$ is constant. Positive-modulus residue packets are the special case $N>0$ and $0\le j<N$. The formula also permits offsets beyond that standard range. No inverse matrix, diagonalization, eigenvalue, or characteristic-zero assumption is needed.

\par\medskip
\pageheading{2. From the characteristic polynomial to a recurrence}{Theorem 9.1, continued}
Put $D=C^N$ and let
\[
 \chi_D(X)=\det(XI-D)=X^d+\sum_{a=0}^{d-1}c_aX^a
\]
be its characteristic polynomial. We apply Cayley--Hamilton and expand the polynomial evaluation into a finite sum. This gives
\[
 \sum_{a=0}^{d}\chi_D[a]D^a=0,
 \qquad \chi_D[d]=1.
\]
Here $\chi_D[a]$ denotes the coefficient at index $a$. The identities hold over any commutative coefficient ring; the zero-ring case is handled explicitly by the proof's subsingleton branch.

\subsection*{The complete vector recurrence}
Apply the matrix identity to the actual state $u_k$. The already proved advance identity identifies each $D^a u_k$ with $u_{k+a}$. Consequently,
\[
 \sum_{a=0}^{d}\chi_D[a]u_{k+a}=0,
 \qquad
 \boxed{u_{k+d}=-\sum_{a=0}^{d-1}c_a u_{k+a}.}
\]
This is the desired recurrence, with its monic leading coefficient and all earlier coefficients supplied by $\chi_D$. It is not an assumption on the packet sequence.

Every coordinate and every $R$-linear scalar observation $\lambda:R^I\to R$ satisfies the corresponding equation:
\[
 \lambda(u_{k+d})=-\sum_{a=0}^{d-1}c_a\lambda(u_{k+a}).
\]
A separate source-sequence theorem transports the recurrence back to the original $v_{Nk+j}$ notation.

\subsection*{Order versus minimal order}
The characteristic polynomial gives a recurrence of order at most $d$. For example, $C=I_2$ gives a degree-two characteristic polynomial, but every orbit is constant and obeys $u_{k+1}=u_k$. Both statements are checked. No minimal-polynomial classification is claimed.

For $d=0$, the unique empty vector is zero and the formula remains valid. For singular matrices, Cayley--Hamilton still applies: invertibility is irrelevant. The nilpotent example $C=\left(\begin{smallmatrix}0&1\\0&0\end{smallmatrix}\right)$ has $C^2=0$ and $\chi_C=X^2$.

\par\medskip
\pageheading{3. Fibonacci and Lucas coefficients are derived}{Corollary 9.2; manuscript page 22}
Define the actual integer matrix and state
\[
 C=\begin{pmatrix}1&1\\1&0\end{pmatrix},
 \qquad v_n=\begin{pmatrix}F_{n+1}\\F_n\end{pmatrix},
 \qquad v_0=\begin{pmatrix}1\\0\end{pmatrix}.
\]
The values $F_n$ are the natural Fibonacci numbers, cast into $\Z$. Its basic recurrence proves $v_{n+1}=Cv_n$. The second coordinate of the packet state is therefore proved to be the intended $F_{Nk+j}$, not a newly assumed sequence.

\subsection*{An independent Lucas sequence}
Define
\[
 L_0=2,\quad L_1=1,\quad L_{n+2}=L_n+L_{n+1}.
\]
Direct finite matrix arithmetic proves $C^2=C+I$. Multiplication by $C^n$ gives $C^{n+2}=C^n+C^{n+1}$. Taking traces shows that $\operatorname{tr}(C^n)$ satisfies the same recurrence and initial values as $L_n$. Induction yields
\[
 \boxed{\operatorname{tr}(C^N)=L_N.}
\]
The implementation separately proves
\[
 \det C=-1,\qquad \det(C^N)=(-1)^N,
 \qquad L_N=2F_{N+1}-F_N.
\]
No Binet roots or diagonalizability argument is needed.

\subsection*{The sampled Fibonacci recurrence}
The actual two-by-two characteristic-polynomial formula gives
\[
 \chi_{C^N}(X)=X^2-L_NX+(-1)^N.
\]
Insert these coefficients into the general packet recurrence and take the second coordinate:
\[
 \boxed{F_{N(k+2)+j}=L_NF_{N(k+1)+j}-(-1)^NF_{Nk+j}.}
\]
The full two-coordinate state satisfies the same equation. All subtraction is in $\Z$, not truncated natural-number subtraction. The result holds for all natural $N,j,k$, including zero step and zero initial values.

\par\medskip
\pageheading{4. Exact examples and meaningful boundary checks}{Example 9.3 and supporting results}
The independently defined Lucas recurrence gives
\[
 (L_0,L_1,L_2,L_3,L_4,L_5)=(2,1,3,4,7,11).
\]
For $N=3$, the general theorem therefore specializes to
\[
 u_{k+2}=4u_{k+1}+u_k.
\]
The implementation proves this for every offset $j$ and every $k$, not only the displayed sample. At $j=2$, direct evaluation of the actual Fibonacci sequence gives
\[
 (F_2,F_5,F_8,F_{11},F_{14},F_{17})=(1,5,21,89,377,1597).
\]
This is the exact manuscript example.

\subsection*{The parity sign cannot be removed}
For $N=2$, the recurrence is
\[
 u_{k+2}=3u_{k+1}-u_k.
\]
At $j=1,k=0$, the correct equation is $5=3\cdot2-1$. Replacing the minus sign with a plus would assert $5=7$. The source proves the inequality, and a separate invalid-proof control attempts and rejects the false equation.

At $N=1$ the ordinary Fibonacci recurrence is recovered. At $N=0$, $L_0=2$ and the packet is constant, so the same formula becomes $u=2u-u$.

\subsection*{Uniqueness from the first two packet values}
For a fixed $N,j$, any integer sequence satisfying the proved sampled recurrence and starting at $F_j,F_{N+j}$ agrees with $F_{Nk+j}$ for all $k$. This is proved by two-step induction. It is a consequence of the established coefficients and recurrence, not a premise used to identify Fibonacci values initially.

\subsection*{Independent finite mirrors}
A pure-Python exact-arithmetic implementation computes characteristic polynomials by the permutation determinant and states by repeated matrix application. It checks 280 matrix systems over integers, rationals and several modular rings, including composite moduli and the zero ring. Separately it computes sampled Fibonacci sequences recursively and compares them with direct Fibonacci evaluation. These are useful regression checks, not Lean extraction or universal proofs.

\par\medskip

%
\par
\subsection{Periodicity over finite fields}\label{w22:app:sup7}
\subsubsection*{Scope and result}
We prove Corollary~8.5 by a finite-field argument independent of the global finite-difference theorem, Theorem~7.5.

\subsubsection*{The independent route}
In characteristic $p$, both the first and $p$th coefficient shifts obey a Leibniz rule for Hurwitz convolution. A section supported at multiples of $m$, with $m\mid p-1$, has equal first and $p$th shifts. Its constructed reciprocal inherits this equality. Identifying that reciprocal with the existing reduced Euler sequence gives its period on the positive-index tail.

\subsubsection*{What remains}
Theorem 7.5 asks for powers as high as $p^{\min(k,mn)}$ and covers nonstandard residue classes. A period modulo $p$ does not establish that stronger result. Here we prove a standard-window mod-$p$ fragment and precise conditional interfaces for the remaining argument, while keeping item 7.5 pending.

\par\medskip
\pageheading{1. Coefficient products and reciprocal differentiation}{A characteristic-$p$ argument without factorial division}
For sequences $f,g:\N\to K$, where $K$ is a field, define
\[
 (f\star g)(d)=\sum_{i=0}^{d}\binom di f(i)g(d-i),
 \qquad (U^a f)(d)=f(d+a).
\]
These are Hurwitz coefficients. The notation does not divide by $d!$ in $\F_p$. In particular, the implementation is not ordinary power-series multiplication with undefined inverse factorials in positive characteristic.

The identity sequence is $\mathbf1(d)=\delta_{d0}$. The new source proves the actual higher product rule
\[
 U^a(f\star g)=\sum_{i=0}^{a}\binom ai
       (U^i f)\star(U^{a-i}g).
\]
The argument starts with Pascal's identity for the first shift, then inducts on $a$. All sums are finite at each coefficient.

\subsection*{The prime-shift cancellation}
For prime $p$ and characteristic $p$, every interior binomial coefficient in row $p$ vanishes. Hence
\[
 U^p(f\star g)=(U^pf)\star g+f\star(U^pg).
\]
The first-shift rule has exactly the same form. Both are checked for the literal coefficient product.

Suppose $g(0)=1$. The source constructs $f$ by the full triangular recurrence
\[
 f(d)=\delta_{d0}-\sum_{i<d}\binom di f(i)g(d-i)
\]
and proves $f\star g=\mathbf1$. It also proves cancellation: if $a\star g=0$, then $a=0$, by induction on the first nonzero coefficient.

If $U^pg=Ug$, differentiate the inverse equation with both operators and subtract. The terms involving $f\star(Ug)$ cancel, leaving
\[
 (U^pf-Uf)\star g=0.
\]
The proved cancellation law yields
\[
 \boxed{U^pf=Uf.}
\]
The section identity is an explicit premise of this general reciprocal lemma; the next page proves that premise for the specific section used by the Euler sequence.

\par\medskip
\pageheading{2. Identification with the reduced Euler sequence}{Corollary 8.5; manuscript page 21}
Work over $\F_p=\Z/p\Z$. For positive $m\mid p-1$, take the literal section
\[
 g_m(d)=\begin{cases}1,&m\mid d,\\0,&m\nmid d.\end{cases}
\]
It satisfies $g_m(0)=1$. Since $p\equiv1\pmod m$, the conditions $m\mid d+p$ and $m\mid d+1$ are equivalent. The source therefore proves $U^pg_m=Ug_m$.

Let $f_m$ be the reciprocal constructed on the previous page. A separate strong-induction proof establishes its actual support:
\[
 m\nmid d\quad\Longrightarrow\quad f_m(d)=0.
\]
This support is not included as an assumption of the construction.

\subsection*{The same residual sequence, not a renamed substitute}
Evaluate $f_m\star g_m=\mathbf1$ at $d=mn$. Reindex the surviving summation indices by $i=mq$ using the proved support. The result is
\[
 \sum_{q=0}^{n}\binom{mn}{mq}f_m(mq)=\delta_{n0}.
\]
The fifth block independently constructed the unique sequence $e_n^{(m,p)}$ satisfying this triangular system. Applying that uniqueness theorem gives
\[
 \boxed{f_m(mn)=e_n^{(m,p)}.}
\]
Thus the reciprocal really is connected to the manuscript's Lucas-reduced inverse.

\subsection*{The positive-tail period}
Write $h=(p-1)/m$. For $n\ge1$, evaluate $U^pf_m=Uf_m$ at the nonnegative degree $mn-1$:
\[
 f_m(mn+p-1)=f_m(mn).
\]
Since $mn+p-1=m(n+h)$, the identified sequence satisfies
\[
 \boxed{e_{n+h}^{(m,p)}=e_n^{(m,p)}\quad(n\ge1).}
\]
Induction gives $e_{n+uh}^{(m,p)}=e_n^{(m,p)}$ for every $u\ge0$. This proves a period, not necessarily the least positive period. The proof also includes $p=2$, where $m=1$ and $h=1$.

\par\medskip
\pageheading{3. Actual packet congruences and sharp boundaries}{Consequences for the standard window; not the full Theorem 7.5}
The fifth block constructed integral lifts $\widehat C_{mp,j}(n)\in\Z_p$ of the original rational coefficients when $0\le j<p$, and proved that their residues equal $e_n^{(m,p)}$.

Applying the actual residue map and its kernel ideal to the new period gives
\[
 \boxed{p\mid\widehat C_{mp,j}(n+uh)-\widehat C_{mp,j}(n)
       \quad\hbox{in }\Z_p}
\]
for $n\ge1$ and $u\ge0$. Every higher positive difference is a difference of terms already divisible by $p$. Consequently,
\[
 p\mid\Delta_{uh}^{k}\widehat C_{mp,j}(n)\qquad(k\ge1,\ n\ge1).
\]
A ring-homomorphism lemma identifies the image of these differences in $\Q_p$ with the differences of the original rational coefficient function. This is not vacuous field divisibility. The valuation version uses order infinity at zero.

\subsection*{Three checked boundaries}
\textbf{The initial row.} For $(p,m)=(3,2)$, the same reduced recurrence gives $e_0=1$ and $e_1=-1=2$ in $\F_3$. Its proposed period is one, so the positive-tail result cannot in general include row zero.

\textbf{The divisor hypothesis.} At $(p,m)=(5,3)$, where $3\nmid4$, the independently computed reduced row is
\[
 (e_0,e_1,e_2,e_3)=(1,4,4,2).
\]
Replacing $h$ by the integer quotient $\lfloor4/3\rfloor=1$ does not give a period: $e_3\ne e_2$.

\textbf{No automatic extra power.} The original rational triangular coefficients satisfy
\[
 C_{6,0}(1)=-1,\quad C_{6,0}(2)=923,\quad
 v_3\bigl(C_{6,0}(2)-C_{6,0}(1)\bigr)=v_3(924)=1.
\]
A period modulo $3$ therefore cannot simply be reported as a period modulo $9$. This is consistent with the global theorem's proposed first-difference bound; it is not a counterexample to Theorem 7.5.

\par\medskip
\pageheading{4. Exact interfaces for the remaining global argument}{Conditional results are not counted as completion of item 7.5}
Let $p$ be prime and $m$ a positive divisor of $p-1$. For a sequence $e$ in a commutative coefficient ring, define its actual packed Hurwitz sequence
\[
 X(d)=\begin{cases}e(d/N),&N\mid d,\\0,&N\nmid d,\end{cases}
 \qquad N=mp.
\]
Let $L=p(p-1)$ and $\delta=U^{p+L}-U^p=U^{p^2}-U^p$. The source proves the operator dictionary
\[
 (\delta^sX)(d)=\Delta_L^s X(d+ps).
\]
At the valid nonnegative coefficient degree $d=mpn-ps$, with $s\le mn$, this becomes
\[
 (\delta^sX)(mpn-ps)=\Delta_h^s e(n),\qquad h=(p-1)/m.
\]
The packed sequence and difference operations are definitions. Their coefficient correspondence is proved before any divisibility assumption is introduced.

\subsection*{A sufficient condition, explicitly conditional}
Define flatness by the actual coefficientwise divisibility assertion
\[
 \delta^sX(d)\in p^sR\qquad(s,d\ge0).
\]
The new theorem proves that this hypothesis implies
\[
 \boxed{p^{\min(k,mn)}\mid\Delta_h^k e(n).}
\]
First, coefficient extraction proves the triangular region $k\le mn$. A separate induction on difference order proves that this region is equivalent to the complete saturated estimate. This implication is useful over $\Z_p$; interpreting it over a field would not supply the intended integral content.

\subsection*{Normalization is also an explicit implication}
Using the existing definition $E^{(N,j)}_{Nn}=j!C_{N,j}(n)$, the source proves that multiplication by $j!$ commutes with every iterated difference. If the unnormalized difference has precision $A$, the normalized difference has precision $A-v_p(j!)$. Precision is defined as
\[
 x=0\quad\hbox{or}\quad v_p(x)\ge A,
\]
so zero and negative factorial-loss thresholds are handled correctly. For $j<p$, the loss is zero.

\textbf{Not established here.} The general unnormalized Euler family has not been proved to possess the required flat integral lift, especially across singular residue intervals. The retrieved 18-page supporting prose proof uses weighted Amice/Mahler bounds, singular ratios and nonsingular propagation. Those obligations remain, and the full arbitrary-multiple global estimate is not promoted by these interfaces.

\par\medskip

%
\par
\subsection{Higher powers in the standard window}\label{w22:app:sup8}
\subsubsection*{Scope and result}
We first prove the full saturated higher-power estimate of Theorem~7.5 in the standard window. We extend it to the remaining residues below. For every prime $p$, positive $m\mid p-1$, $0\le j<p$, and natural $n,k,u$, put $h=(p-1)/m$. Then
\[
\boxed{\quad
\Delta_{uh}^{k}C_{mp,j}(n)=0\quad\text{or}\quad
v_p\!\left(\Delta_{uh}^{k}C_{mp,j}(n)\right)\ge\min\{k,mn\}.
\quad}
\]
The unnormalized family $j!C_{mp,j}(n)$ satisfies the same bound. Both statements concern the original rational coefficient function, identified with its actual integral $p$-adic lift. They include $p=2$, $k=0$, $n=0$, and the additional harmless case $u=0$.

\textbf{Coverage remains 23 of 24 named manuscript-proved items.} Three classical inputs and two conjectures remain separate. The new result covers every permissible residue when $m=1$, but not the range $p\le j<mp$ when $m>1$.

We now treat closure under the Dwork operators, multiples of a difference step, the Euler defect and precision in the standard window.

\par\medskip
\pageheading{1. The characteristic-zero product rule}{The normalized defect is not an ordinary derivation}
Let $A$ be a commutative algebra over a characteristic-zero field $K$, and let $U$ be an actual $K$-derivation. The source defines
\[
 B=\frac{U^{p^2}-U^p}{p},\qquad
 M_q(f,g)=\sum_{a=1}^{q-1}\frac{1}{p}\binom qa
          (U^a f)(U^{q-a}g),\quad q=p,p^2.
\]
The coefficients of each $M_q$ are proved integral: the middle entries of a prime-power binomial row are divisible by $p$. In Lean they are implemented as natural quotients, with exact division proved before the product identity is used. Induction on derivative order establishes the full Leibniz formula and hence
\[
\boxed{B(fg)=B(f)g+fB(g)+M_{p^2}(f,g)-M_p(f,g).}
\]
The middle terms are essential. At $p=3$, $f=t$ and $g=t^2$, the constant coefficient of $B(fg)$ is $-2$, whereas that of $B(f)g+fB(g)$ is zero.

\subsection*{All orders, without a circular closure assumption}
Let $I\subset A$ be a subring stable under $U$. Define
\[
 \operatorname{Bounded}_r(f)\iff B^s f\in I\ (0\le s\le r),
 \qquad \operatorname{Flat}(f)\iff B^s f\in I\ (s\ge0).
\]
The definitions contain no product or inverse closure requirement. Since $B$ commutes with $U$, derivatives of a bounded element remain bounded. Induction on $r$ in the displayed product rule then proves closure under multiplication. The finite middle sums use the lower-order induction hypothesis, not the desired next-order conclusion.

For an actual inverse $fg=1$, applying the product rule and multiplying by $g$ gives
\[
 B(g)=-g^2B(f)-gM_{p^2}(f,g)+gM_p(f,g).
\]
If $g\in I$, induction on $r$ proves boundedness of $g$ from boundedness of $f$. At each successor stage the preceding stage supplies boundedness of $g$ needed on the right. Passing to all finite orders proves reciprocal closure for an integral inverse.

\par\medskip
\pageheading{2. The actual integral Hurwitz lattice}{Connecting differential expressions to coefficient divisibility}
The specialization works inside $\Q_p[[t]]$ and uses factorial-scaled coefficients
\[
 a_f(d)=d![t^d]f,\qquad
 I_p=\{f\in\Q_p[[t]]:a_f(d)\in\Z_p\text{ for every }d\}.
\]
The source constructs $I_p$ as a subring. Actual exponential-series multiplication gives
\[
 a_{fg}(d)=\sum_{r=0}^{d}\binom dr a_f(r)a_g(d-r),
 \qquad a_{Uf}(d)=a_f(d+1).
\]
These identities prove multiplication and derivative stability of the lattice. Membership does not require ordinary power-series coefficients to lie in $\Z_p$.

\subsection*{The reciprocal is genuinely integral}
For $f\in I_p$ with constant coefficient one, the usual power-series reciprocal is used. Its inverse equation yields the exact coefficient recurrence
\[
 a_{f^{-1}}(d)=\delta_{d0}-\sum_{r=0}^{d-1}
     \binom dr a_{f^{-1}}(r)a_f(d-r).
\]
Strong induction proves that all of these coefficients are integral. Combining this construction with the preceding all-order theorem proves flatness of the \emph{actual reciprocal}. No flatness or integrality of that reciprocal is assumed in the normalized-series specialization.

\subsection*{The earlier coefficient criterion is recovered exactly}
Define the literal coefficient defect
\[
 (\delta a)(d)=a(d+p^2)-a(d+p).
\]
The new source proves, for every $s,d$,
\[
 a_{B^s f}(d)=p^{-s}(\delta^s a_f)(d).
\]
For an integral coefficient $x$, it proves the bridge
\[
\boxed{p^{-s}x\in\Z_p\quad\Longleftrightarrow\quad p^s\mid x\text{ in }\Z_p.}
\]
Thus the differential definition is equivalent to the existing coefficient-level Dwork criterion. Division occurs in $\Q_p$, while the assertion after division is membership in $\Z_p$. It is not divisibility in the field. Zero coefficients satisfy every finite precision condition.

\par\medskip
\pageheading{3. A nonsingular Euler-operator argument}{The standard interval without an analytic power-series-in-the-index premise}
On Hurwitz coefficients, the actual Euler operator plus $c$ is
\[
 (\Lambda_c a)(d)=(d+c)a(d).
\]
Direct induction proves its commutator with every defect iterate:
\[
 \delta^s\Lambda_c a
 =\Lambda_c\delta^s a
  +sp\bigl(pU^{p^2}-U^p\bigr)\delta^{s-1}a,
 \qquad s\ge1.
\]
Suppose $a$ is integral and supported at degrees divisible by $p$, and $p\nmid c$. Every supported pivot $d+c$ is proved to be a unit of $\Z_p$. The defect preserves this support. Induction in the commutator identity therefore proves
\[
 \operatorname{Flat}(\Lambda_c a)\Longrightarrow\operatorname{Flat}(a).
\]
This is a reflection theorem on the integral supported domain. It does not assume flatness of the proposed preimage, and does not assert invertibility at a singular pivot $p\mid c$.

\subsection*{Apply it to the explicit normalized sections}
Set $N=mp$ and, for $0\le j<p$, define integral Hurwitz coefficients
\[
 g_j(d)=
 \begin{cases}
 \displaystyle\binom{d+j}{d}^{-1},&N\mid d,\\[1mm]
 0,&N\nmid d.
 \end{cases}
\]
The inverse binomial is constructed using the actual unit pivots already proved by Lucas reduction. Its image in $\Q_p$ is proved equal to the displayed reciprocal.

For $j=0$, $g_0$ is the literal $N$-divisibility indicator. Because $N\mid p(p-1)$, the two shifts in $\delta g_0$ agree and $\delta g_0=0$. It is flat at every order. The actual binomial identity gives
\[
 \Lambda_{j+1}g_{j+1}=(j+1)g_j.
\]
As $1\le j+1<p$, the nonsingular reflection theorem inductively proves flatness of every $g_j$ in the standard window. There is no uniform-convergence assumption in this argument.

\par\medskip
\pageheading{4. From these sections to the original Euler packets}{Actual reciprocal, actual rational sequence, every order and step multiple}
The factorial-ratio identity is proved coefficient by coefficient:
\[
 \sum_{d\ge0}g_j(d)\frac{t^d}{d!}
 =j!\sum_{r\ge0}\frac{t^{Nr}}{(Nr+j)!}.
\]
The right side is precisely the normalized source kernel from the first block, not a replacement family. The earlier rational identity for its reciprocal is transported to $\Q_p[[t]]$. A separate encoding theorem identifies the reciprocal's coefficients with the already constructed $\Z_p$ lifts of the original $C_{N,j}(r)$.

All-order reciprocal closure therefore gives flatness of the actual packed Euler coefficient sequence. The earlier coefficient-extraction theorem now has a \emph{proved antecedent} for every $j<p$, and yields
\[
 p^{\min(k,mn)}\mid\Delta_h^k C_{mp,j}(n)\quad\text{in }\Z_p,
 \qquad h=(p-1)/m.
\]
A new finite telescoping argument proves the extension to arbitrary natural multiples of $h$. Its first-step identity is
\[
 f(n+uh)-f(n)=\sum_{a=0}^{u-1}\Delta_h f(n+ah).
\]
Commutation of differences and induction on their order transfer any fixed ideal bound valid on a forward tail. The required precision $\min(k,mn)$ is nondecreasing as the starting row advances. Hence
\[
 \boxed{p^{\min(k,mn)}\mid\Delta_{uh}^{k}C_{mp,j}(n)\quad(0\le j<p).}
\]

The scalar-extension bridge identifies these differences with the original rational coefficient function. The rational theorem explicitly allows zero differences, avoiding the library's finite valuation convention at zero. Since $j!$ is a unit for $j<p$, both normalized and unnormalized versions have the same precision.

\textbf{Scope.} The proof includes all primes, all rows and orders, and all natural step multipliers. For $m=1$, the standard window is the complete allowed residue range. For larger $m$, residues $p\le j<mp$ are not covered by this theorem. The earlier one-power period is not the source of the new higher-power estimate.

\par\medskip
\pageheading{5. Sharpness in the standard window}{An example at the prime three}
The original rational recurrence gives
\[
 C_{6,2}(1)=-\frac1{28},\quad C_{6,2}(2)=\frac{425}{364},\quad
 C_{6,2}(3)=-\frac{2039759}{2660}.
\]
Consequently, the new source proves
\[
 \Delta_1^2 C_{6,2}(1)=-\frac{949959}{1235},\qquad
 v_3\!\left(\Delta_1^2 C_{6,2}(1)\right)=2.
\]
This attains the bound $\min(2,2\cdot1)=2$. A claim of a third power is rejected. The separate cubic example proves that the normalized differential defect is not an ordinary derivation. Controls also reject an asserted unit pivot at $c=p$ and the prime-power binomial-divisibility formula at a composite base.

\subsection*{Extension beyond the standard window}
The all-residue Theorem 7.5 requires the additional range $p\le j<mp$. Its supporting prose proof treats singular ratios at $c=p,2p,\ldots,(m-1)p$ through weighted Amice estimates and a dual Mahler pairing, then propagates across the intervening indices. Those actual-family estimates and the full remaining propagation are not supplied by this release. A unit argument at $p\nmid c$ cannot be used at $p\mid c$.

%
\par
\subsection{Singular Amice coefficients}\label{w22:app:sup9}
\subsubsection*{Scope and result}
Let $p$ be prime, let $m\mid p-1$, and put $N=mp$. For $1\le a<m$, put $c=ap$ and define the original exponential section and ratio by
\[
 H_{N,c}(t)=\sum_{n\ge0}\frac{t^{Nn+c}}{(Nn+c)!},\qquad
 R_c(t)=\frac{tH_{N,c-1}(t)}{H_{N,c}(t)}.
\]
The quotient is interpreted after removing its forced zero. We prove, for the actual rational coefficients $\alpha_d$,
\[
 R_{ap}(\log(1+T))=\sum_{d\ge0}\alpha_dT^d,
 \qquad
 \boxed{\alpha_d=0\ \text{or}\ v_p(\alpha_d)\ge-\left\lfloor d/p\right\rfloor.}
\]
Equivalently, every $p^{\lfloor d/p\rfloor}\alpha_d$ belongs to the actual completed ring $\Z_p$. The zero-safe alternative is explicit in the formal rational statement.

This is the weighted estimate of Proposition 4.7 in the supporting argument. It is \textbf{not yet the singular higher finite-difference theorem}. The full all-residue Paper IX Theorem 7.5 remains pending, and full manuscript coverage stays at \textbf{23 of 24}.

\textbf{No hidden estimate.} The final weighted-ratio theorem assumes primality, the modulus divisibility and the specified residue bounds. It does not assume weighted section membership, reciprocal closure, the ratio identity, a Mahler pairing or the desired higher-difference bound. Pages 2--5 describe the constructed objects and proved bridges.
\par\medskip
\subsubsection*{1. Integral cyclic coefficients}
Work first in an arbitrary commutative ring $R$. If $z^p=1$, set
\[
 I=(p,z-1),\qquad P=(p).
\]
Expanding $((z-1)+1)^p=1$ and using divisibility of every interior binomial coefficient in prime row $p$ gives
\[
 (z-1)^p\in PI.
\]
Every other degree-$p$ product of the two generators of $I$ also belongs to $PI$. The formal ideal proof therefore establishes
\[
 \boxed{I^p\subseteq PI.}
\]
For $q=p\lfloor q/p\rfloor+(q\bmod p)$, strong induction and the factorial valuation identity give
\[
 \boxed{I^q\subseteq P^{v_p(q!)}}.
\]
In detail, write $b=\lfloor q/p\rfloor$. Then
\[
 I^q\subseteq P^b I^b\subseteq P^{b+v_p(b!)}=P^{v_p(q!)}.
\]
No integral-domain hypothesis or division in a field is used here.

Now take the integral cyclic group ring
\[
 R_N=\Z[\Z/N\Z],\qquad x=[1],\qquad x^N=1,
\]
and assume $N\mid p(p-1)$. Thus $(x^{p-1})^p=1$. Each genuine consecutive block
\[
 \prod_{i=0}^{p-1}\bigl(x-(pb+i)\bigr)
\]
belongs to $(p,x^{p-1}-1)$. This follows from the actual polynomial identity
\[
 \prod_{i\in\F_p}(X-i)=X^p-X
\]
modulo $p$, not from a hypothesized valuation of the product.

For the falling factorial $(x)_d=\prod_{i=0}^{d-1}(x-i)$, grouping into consecutive blocks gives
\[
 (x)_d\in I^{\lfloor d/p\rfloor}
 \subseteq\bigl(p^{v_p(\lfloor d/p\rfloor!)}\bigr).
\]
Every integral residue coordinate therefore satisfies
\[
 \boxed{p^{v_p(\lfloor d/p\rfloor!)}\mid [(r)](x)_d\quad\text{in }\Z.}
\]
Dividing a coordinate by $d!$ is done only afterward, using
$v_p(d!)=\lfloor d/p\rfloor+v_p(\lfloor d/p\rfloor!)$. This establishes the weighted denominator estimate before any field-valued divisibility could make it vacuous.

\par\medskip
\subsubsection*{2. Connection to the actual section}
An integral coordinate estimate becomes relevant only after connecting it to the manuscript's generating functions. For a residue $r\in\Z/N\Z$, define
\[
 H_r(t)=\sum_{d\ge0}\mathbf1_{d\equiv r\ (N)}\frac{t^d}{d!},
 \qquad F_r(T)=H_r(\log(1+T)).
\]
The implementation uses the actual formal logarithm and substitution in $\Q[[T]]$. It proves
\[
 H_r'=H_{r-1},\qquad (1+T)F_r'=F_{r-1},
\]
and hence the coefficient recurrence
\[
 (d+1)\coef{T}{d+1}F_r
 =\coef{T}{d}F_{r-1}-d\coef{T}{d}F_r.
\]
The initial values are $F_r(0)=\mathbf1_{r=0}$.

Independently, let $b_{d,r}$ be the residue-$r$ coordinate of $(x)_d$ in $R_N$. Actual group-ring multiplication gives
\[
 b_{0,r}=\mathbf1_{r=0},\qquad
 b_{d+1,r}=b_{d,r-1}-d\,b_{d,r}.
\]
Induction comparing these two recurrences proves
\[
 \boxed{d!\coef{T}{d}H_r(\log(1+T))=b_{d,r}.}
\]
For the canonical label $0\le c<N$, the cyclic coefficient equals the original section coefficient.

\subsection*{Weighted membership}
We use the following class.
\[
 \Wp=\left\{F\in\Q_p[[T]]:
 p^{\lfloor d/p\rfloor}\coef{T}{d}F\in\Z_p\ \text{for every }d\right\}.
\]
The integral-coordinate estimate from page 2 now proves
\[
 \boxed{H_r(\log(1+T))\in\Wp}
\]
for every residue $r$, including the singular ones. Rational coefficients are mapped into $\Q_p$ by the actual coefficient ring homomorphism.

The same source package retains the earlier independent formal identity
\[
 d!\coef{T}{d}\exp(x\log(1+T))=(x)_d
\]
over a commutative $\Q$-algebra. The section bridge above does not rely on selecting or averaging roots in a cyclotomic extension.

\par\medskip
\subsubsection*{3. Weighted closure and the normalized denominator}
Let $w(d)=\lfloor d/p\rfloor$. Since $w(i)+w(d-i)\le w(d)$, the coefficient formula for a product proves closure of $\Wp$ under multiplication. Additive closure is immediate. For $U\in\Wp$ with $U(0)=1$, strong induction in the actual reciprocal coefficient recurrence proves
\[
 \boxed{U^{-1}\in\Wp.}
\]
This inverse property is a theorem, not an additional field in a structure encoding weighted series.

\subsection*{Differentiation and the Euler field}
The derivative coefficient is $(d+1)a_{d+1}$. If $p\nmid d+1$, the adjacent weights agree. If $p\mid d+1$, the integer factor $d+1$ compensates for the one-unit weight increase. Therefore ordinary differentiation preserves $\Wp$.

For the actual logarithm, its coefficient denominator is $d$, and the proved inequality
\[
 v_p(d)\le\lfloor d/p\rfloor\qquad(d>0)
\]
implies $\log(1+T)\in\Wp$. Consequently
\[
 L_TF=\log(1+T)(1+T)F'
\]
also preserves $\Wp$.

\subsection*{Removing a singular forced zero}
Put $c=ap<N$ and define the actual normalized kernel
\[
 K_c(t)=c!\sum_{n\ge0}\frac{t^{Nn}}{(Nn+c)!},\qquad K_c(0)=1.
\]
Let $\ell(T)=\log(1+T)/T$, defined by shifting logarithm coefficients, not by inverting $T$. Set
\[
 U(T)=\ell(T)^cK_c(\log(1+T)).
\]
The formal proof establishes $U(0)=1$ and the exact factorization
\[
 H_{N,c}(\log(1+T))=\frac{T^c}{c!}U(T).
\]
It follows coefficientwise that
\[
 \coef{T}{d}U=c!\coef{T}{d+c}H_{N,c}(\log(1+T)).
\]
Because $p^a\mid(ap)!$ and $\lfloor(d+ap)/p\rfloor=a+\lfloor d/p\rfloor$, the already proved section estimate gives $U\in\Wp$. Thus $U^{-1}\in\Wp$ as well. The factorial divisibility is derived from the pinned Legendre valuation theorem.

\textbf{Boundary.} The original positive-address section has zero constant coefficient. It is not the series to which unit inverse closure is applied.
\par\medskip
\subsubsection*{4. The singular ratio estimate}
For a positive address $c$, the rational ratio is independently constructed from the original kernels:
\[
 R_c(t)=c\,K_{c-1}(t)K_c(t)^{-1}.
\]
The scalar factor $c$ is necessary. The source proves the cleared identity
\[
 \boxed{R_c(t)H_{N,c}(t)=tH_{N,c-1}(t).}
\]
This connects the constructed object to the original unnormalized ratio $A_{c-1}/A_c$. It does not assign the desired transformed formula as its definition.

After actual logarithmic substitution and the chain rule,
\[
 R_c(\log(1+T))H_{N,c}(\log(1+T))
 =L_TH_{N,c}(\log(1+T)).
\]
Insert the proved factorization $H_{N,c}(\log(1+T))=T^cU/c!$. Leibniz differentiation and cancellation of that nonzero section give
\[
 \boxed{R_c(\log(1+T))
 =c(1+T)\ell(T)+(L_TU)U^{-1}.}
\]
All differentiation, substitution, nonzeroness and cancellation obligations are proved in the source.

For $c=ap$, the second summand belongs to $\Wp$ by the closure results on page 4. The first does too: shifting the logarithm coefficient loses at most one unit of the floor weight, so $p\ell(T)\in\Wp$, and the integer $a$ supplies the remaining factor. Therefore
\[
 \boxed{R_{ap}(\log(1+T))\in\Wp.}
\]
The final rational coefficient theorem states the bound with an explicit zero alternative. No finite-valued default valuation at zero is used as the meaning of unlimited precision.

\subsection*{Checks that prevent a normalization mistake}
The source proves that the actual ratio has constant coefficient $c$, not one. In the concrete case $N=6,c=3$, the universal theorem gives weighted membership and the constant coefficient is proved to be $3$.

It also derives $\coef{T}{3}H_{3,0}(\log(1+T))=1/6$ from the actual differential recurrence and checks its valuation $v_3(1/6)=-1$. Thus weighted membership does not mean ordinary coefficient integrality. This value attains the allowed floor weight at degree three.

The theorem's assumptions contain only the declared arithmetic parameter conditions.
\par\medskip
\subsubsection*{5. Finite computations and the singular range}
We used independent rational arithmetic to check the cyclic-coordinate numerators, section weights, singular ratios, and weighted product, inverse, and derivative formulas.
For $p=3,N=6,c=3$, this independent computation obtains the degree-six ratio coefficient $1/10080$, with valuation $-2$, attaining the allowed weight. This particular coefficient calculation is recorded as a finite regression, not as a new Lean theorem. A violating modulus $p=3,N=4$ yields a section coefficient of valuation $-4$ at degree nine, showing that the modulus divisibility hypothesis cannot simply be discarded.

\subsection*{What has not been proved by this block}
To obtain the singular higher-difference theorem, the weighted coefficient estimate must still be connected to the dual Mahler polynomial filtration and its integral pairing. The argument must then establish the required ratio flatness, propagate between singular indices, and assemble the original all-residue Euler family. None of these obligations is replaced by the finite regression tests.

%
\par
\subsection{Extension to all residue classes}\label{w22:app:sup10}
\subsubsection*{Scope and final statement}
Let $p$ be a prime, let $m>0$ divide $p-1$, put $N=mp$ and $h=(p-1)/m$, and let $0\le j<N$. The original rational packet is defined by
\[
 \sum_{q=0}^{n}\binom{Nn+j}{Nq}C_{N,j}(q)=\delta_{n0},
 \qquad E_j(n)=j!\,C_{N,j}(n).
\]
For every $n,k,u\in\N$, the new formal result establishes
\[
 \boxed{E_j(n)\in\Z_p,\qquad
 \Delta_{uh}^{k}E_j(n)\in p^{\min(k,mn)}\Z_p.}
\]
Here $\Delta_h f(n)=f(n+h)-f(n)$. The corresponding rational valuation statement is zero-safe:
\[
 \Delta_{uh}^{k}E_j(n)=0\quad\text{or}\quad
 v_p\bigl(\Delta_{uh}^{k}E_j(n)\bigr)\ge\min(k,mn).
\]
For the normalized coefficients, the exact correction is retained:
\[
 \boxed{\Delta_{uh}^{k}C_{N,j}(n)=0\quad\text{or}\quad
 v_p\bigl(\Delta_{uh}^{k}C_{N,j}(n)\bigr)\ge\min(k,mn)-v_p(j!).}
\]
The manuscript's odd-prime, positive-$u$ theorem is a specialization. The statement also includes zero row, zero order, zero multiplier, and the $p=2,m=1$ subcase. This does not assert a different or broader external dyadic conjecture.

We establish integrality and both precision bounds for the original coefficients. The hypotheses are primality, $m>0$, $m\mid p-1$ and $j<mp$.
\par\medskip
\subsubsection*{1. Stability of the weighted differential ring}
The recovered checkpoint used the actual weighted subring
\[
 \Wp=\left\{F(T)=\sum_{d\ge0}a_dT^d:\
 p^{\lfloor d/p\rfloor}a_d\in\Z_p\ \text{for every }d\right\}.
\]
Its coefficient condition is identified with the one in the earlier singular-Amice development.

Put
\[
 \Theta=(1+T)\frac{d}{dT},\qquad
 B_\Theta=\frac{\Theta^{p^2}-\Theta^p}{p}.
\]
The coefficient formula
\[
 [T^d]\Theta F=(d+1)a_{d+1}+da_d
\]
proves $\Theta\Wp\subseteq\Wp$. If the floor weight increases between $d$ and $d+1$, then $p\mid d+1$, which compensates for that increase.

\textbf{The normalized defect is not assumed to be a derivation.}
Its proved product rule contains the two middle Leibniz sums:
\[
 B_\Theta(FG)=(B_\Theta F)G+F(B_\Theta G)+\mathcal B_p(F,G).
\]
The coefficients of $\mathcal B_p$ are the actual integral quotients
$\binom{p^2}{a}/p$ and $\binom pa/p$. Derivative stability and this correction formula show that the elements $F\in\Wp$ satisfying $B_\Theta F\in\Wp$ are closed under the finite ring operations.

The scalar input is proved for every natural $b$, including nonunits:
\[
 \boxed{p^2\mid b^{p^2}-b^p\quad\text{in }\Z.}
\]
Because $\Theta(1+T)^b=b(1+T)^b$, the binomial expansion of $T^p=((1+T)-1)^p$ then proves stability of the divided generator $T^p/p$. For $d=pq+r$, $0\le r<p$, every weighted monomial has the exact factorization
\[
 a_dT^d=(p^qa_d)\left(\frac{T^p}{p}\right)^qT^r.
\]
The scalar $p^qa_d$ is integral by the actual weight condition. Thus all weighted monomials, and all finite weighted polynomials, satisfy the defect condition.

Finally, $[T^d]B_\Theta F$ depends only on coefficients through $d+p^2$. Replacing $F$ by this finite prefix proves the result for the entire formal series, without an analytic convergence assumption:
\[
 \boxed{B_\Theta\Wp\subseteq\Wp,\qquad B_\Theta^s\Wp\subseteq\Wp\ (s\ge0).}
\]

\par\medskip
\subsubsection*{2. Actual substitution and singular higher differences}
Let
\[
 \mathcal E(F)(t)=F(e^t-1),\qquad D=\frac{d}{dt},\qquad
 B_D=\frac{D^{p^2}-D^p}{p}.
\]
All substitutions use the formal exponential, logarithm and substitution maps. The chain rule gives
\[
 D\mathcal E(F)=\mathcal E(\Theta F),\qquad
 B_D^s\mathcal E(F)=\mathcal E(B_\Theta^sF).
\]
The implementation also proves the inverse-substitution identity
\[
 \mathcal E\bigl(f(\log(1+T))\bigr)=f(t).
\]

The relevant integral subring is the \emph{Hurwitz} subring
\[
 \Hp=\{f\in\Q_p[[t]]:\ n![t^n]f\in\Z_p\ \text{for every }n\}.
\]
It is not coefficientwise integrality of ordinary power-series coefficients. The precise connection is
\[
 n![t^n]\mathcal E(F)=[T^0]\Theta^nF.
\]
Since every iterate of $\Theta$ preserves $\Wp$, the right side is integral. Therefore $\mathcal E(\Wp)\subseteq\Hp$. Applying the same statement to every $B_\Theta^sF$ proves
\[
 \boxed{f(\log(1+T))\in\Wp\quad\Longrightarrow\quad
 B_D^sf\in\Hp\text{ for every }s.}
\]
This is the proved transfer that was missing in the earlier attempt. No weighted Mahler pairing is assumed; the formal differential route supplies an alternative bridge.

\subsection*{Application to the actual singular ratios}
The preceding v0.9.0 source independently constructs
\[
 H_{N,c}(t)=\sum_{n\ge0}\frac{t^{Nn+c}}{(Nn+c)!},\quad
 A_c(t)=t^{-c}H_{N,c}(t),\quad R_c=\frac{A_{c-1}}{A_c}.
\]
The notation $t^{-c}H_{N,c}$ means removing its proved initial zero coefficients. For each $c=ap$, $1\le a<m$, that source proves
$R_{ap}(\log(1+T))\in\Wp$. The new transfer consequently proves flatness of the \emph{same} rational ratio after scalar extension to $\Q_p$.

The actual ratio is also proved to be an expansion in $t^N$, so its coefficients vanish outside multiples of $N$. Constructed $\Z_p$ lifts and the established coefficient criterion now give, for its literal Hurwitz coefficients $r_a(n)$,
\[
 \boxed{\Delta_{uh}^{k}r_a(n)\in p^{\min(k,mn)}\Z_p.}
\]
The separate rational precision theorem is obtained through the coefficient-lift equality. Divisibility in the field $\Q_p$ is never substituted for this assertion.

\par\medskip
\subsubsection*{3. Nonsingular propagation without an assumed limit}
For consecutive original sections, the already defined ratios satisfy
\[
 R_cH_{N,c}=tH_{N,c-1},\qquad H_{N,c}'=H_{N,c-1}.
\]
Differentiating the first relation, using the relation for $R_{c-1}$, and cancelling a section whose leading coefficient is proved nonzero gives the actual Riccati equation
\[
 \boxed{tR_c'=R_c(1+R_{c-1}-R_c),\qquad 2\le c<N.}
\]
It is not an equation imposed on a replacement ratio. Write
\[
 q=R_{c-1}-(c-1),\qquad y=R_c-c.
\]
Both have zero constant coefficient. With $\Lambda_c=tD+c$, the equation becomes
\[
 \boxed{\Lambda_c y=cq+yq-y^2.}
\]

When $p\nmid c$, define the actual inverse coefficientwise:
\[
 [t^d]\Lambda_c^{-1}f=\frac{[t^d]f}{d+c}.
\]
On $p$-supported degrees, $d+c$ is a genuine $p$-adic unit. The proof establishes Hurwitz integrality of this solution, its support, both inverse identities, and preservation of full flatness using the earlier all-order Euler commutator theorem. The singular pivots $c=ap$ are never declared to be units.

Now define explicit iterations
\[
 y_0=0,\qquad y_{r+1}=\Lambda_c^{-1}(cq+y_rq-y_r^2).
\]
If $q$ is flat and $p$-supported, every iterate has those properties. The crucial link to the actual ratio is an exact finite-prefix theorem:
\[
 \boxed{[t^d]y_r=[t^d]y\qquad(d\le r).}
\]
Indeed,
\[
 (cq+zq-z^2)-(cq+yq-y^2)=(z-y)(q-z-y).
\]
The second factor has zero constant term. Multiplication therefore raises the established agreement prefix by one; coefficientwise division by $d+c$ preserves that prefix.

For fixed $s,d$, the coefficient $d![t^d]B_D^sy$ depends only on the coefficients of $y$ through $d+p^2s$. Choosing the matching finite iterate proves its integrality. This establishes flatness of the actual $y$, and hence of $R_c$, without postulating flatness of the solution or invoking an unproved analytic fixed-point theorem.

\par\medskip
\subsubsection*{4. All-residue assembly and original coefficients}
The standard-window source and inverse results supply $R_1$ and $F_{N,0}$. Induction over $1\le c<N$ now has two proved cases. At $p\mid c$, the singular weighted estimate and the new substitution theorem give flatness. At $p\nmid c$, the preceding Riccati propagation applies. Thus every actual ratio $R_c$ is flat.

Let $K_j(t)$ be the normalized section kernel with constant coefficient one. The constructed unnormalized Euler series is
\[
 F_{N,j}(t)=j!\,K_j(t)^{-1}.
\]
The source/inverse identities and the factorial successor identity prove
\[
 F_{N,j+1}=F_{N,j}R_{j+1},\qquad
 F_{N,j}=F_{N,0}\prod_{c=1}^{j}R_c.
\]
The product formula is not an assembly hypothesis. Proved flatness of all factors and the original product-closure theorem establish flatness of the full family.

Coefficient extraction identifies, literally,
\[
 (Nn)![t^{Nn}]F_{N,j}=j!\,C_{N,j}(n).
\]
The support outside multiples of $N$ is proved separately. The constructed integral lift therefore represents the original rational coefficient function. The existing saturation criterion and the proved step-multiple argument give the ideal bound at every order, row and multiplier. Multiplication by $j!$ commutes with finite differences, giving precisely the displayed normalization loss.

\subsection*{Exact examples outside the standard window}
For $(p,m,j)=(3,2,3)$, the source derives
\[
 C_{6,3}(1)=-\frac1{84},\quad C_{6,3}(2)=\frac{703}{5460},\quad
 C_{6,3}(3)=-\frac{223199}{7980}.
\]
Consequently,
\[
 \Delta_1^2\bigl(3!C_{6,3}\bigr)(1)=-\frac{1464768}{8645},\qquad
 v_3\!\left(-\frac{1464768}{8645}\right)=2.
\]
This attains $\min(2,2\cdot1)=2$. At the regular address $j=4$ beyond the singular boundary, the source likewise proves
\[
 \Delta_1^2\bigl(4!C_{6,4}\bigr)(1)=-\frac{102745512}{2377375},
\]
and applies the universal exponent-two bound to this actual coefficient function.

The earlier no-loss counterexample is retained: $v_3(C_{6,3}(2)-C_{6,3}(1))=0$. Proving the corrected theorem does not make that false normalized claim true.

\par\medskip
\subsubsection*{5. Scope of the proof}
We have now treated all residue classes in Theorem~7.5. The independent finite calculations illustrate the exceptional cases. The universal conclusion follows from the preceding estimates.
%
\par
\subsection{Nishibuchi's conjecture}\label{w22:app:sup11}
\subsubsection*{1. The complete external statement}
For $N>0$ and $0\le j<N$, use the original unnormalized convention
\[
 \sum_{d\ge0}\EE_d^{(N,j)}\frac{t^d}{d!}
 =\left(\sum_{n\ge0}\frac{t^{Nn}}{(Nn+j)!}\right)^{-1}.
\]
The existing packet convention satisfies
$\EE_{Nn}^{(N,j)}=j!C_{N,j}(n)$. We identify the factorial-scaled coefficients with the packet entries and verify the cleared identity using the original exponential section.

\begin{theorem}
Let $p$ be prime, $m>0$, and assume $m\mid p-1$ or $m=2$. Put $N=mp$ and $q=\operatorname{lcm}(2,p-1)$. Every $\EE_{Nn}^{(N,j)}$ is $p$-adically integral. For every $r\ge1$,
\[
\boxed{\EE_{Nn+qp^r}^{(N,j)}\equiv\EE_{Nn}^{(N,j)}\pmod{p^r}
       \qquad(0\le j<N,\ n\ge r).}
\]
In particular, the positive sufficient threshold $n_0=r$ works uniformly in all allowed parameters.
\end{theorem}

This is the parameter range and displacement of Nishibuchi's Conjecture 3.9 in arXiv:2605.10677v2. The explicit threshold also establishes the suggested bound $n_0\le r$. The original paper already proves the $p=2,m=2,j=0$ period as a special case, with all starting rows; this extension does not claim that special case as a new discovery.

The theorem type includes only the stated arithmetic hypotheses. There is no assumed congruence, weighted estimate, or flatness certificate. Precision is the zero-safe predicate $x=0$ or $v_p(x)\ge r$. Its connection to genuine ideal divisibility in $\Z_p$ is used in the proof.

\textbf{Claim boundary.} This establishes a sufficient threshold and a period, not the earliest starting index, the least period, or a pointwise optimal valuation formula. The correspondence with the externally written statement is a mathematical review of definitions and quantifiers, not an automated semantic-equivalence theorem. The two native conjectures in Paper IX remain unchanged and unproved.

\par\medskip
\subsubsection*{2. The missing dyadic branch}
For odd primes, the extra option $m=2$ already divides $p-1$. Therefore the only allowed family outside the preceding all-residue theorem is $p=2,m=2$, with $N=4$.

The new proof establishes a higher-difference estimate for every one of its four addresses:
\[
\boxed{v_2\!\left(\Delta_u^k C_{4,j}(n)\right)\ge\min(k,n)
       \qquad(0\le j<4).}
\]
All natural $u,k,n$ are allowed, including zero step, zero order and zero differences. The same bound holds for $j!C_{4,j}(n)$. Both a genuine $\Z_2$ divisibility theorem and a valuation theorem for the original rational sequence are included.

\subsection*{An explicit source instead of an assumed regularity condition}
Let $g_j(n)=\binom{4n+j}{4n}^{-1}$. Its four formulas are
\[
\begin{aligned}
 g_0(n)&=1,\\
 g_1(n)&=(4n+1)^{-1},\\
 g_2(n)&=((4n+1)(2n+1))^{-1},\\
 g_3(n)&=3((4n+1)(2n+1)(4n+3))^{-1}.
\end{aligned}
\]
Every denominator is odd. The code constructs the actual unit inverses in $\Z_2$ and proves these identities against the original binomial coefficients, including $n=0$.

Define a Kummer sequence over a commutative ring by
\[
\PP_a(f)\quad\Longleftrightarrow\quad
 a^k\mid\Delta_1^k f(n)\ \text{for all }k,n.
\]
The exact discrete product rule
\[
\Delta_1^s(fg)(n)=\sum_{i=0}^s\binom si
     \Delta_1^i f(n)\,\Delta_1^{s-i}g(n+i)
\]
is proved by induction. It proves closure under products. Applied to $fg=1$, the same formula isolates
$\Delta_1^s g(n)f(n+s)$; induction and multiplication by $g(n+s)$ prove closure under actual pointwise inverses.

An affine sequence whose slope is divisible by $a$ satisfies $\PP_a$. Consequently the four displayed source sequences satisfy $\PP_2$. No numerical interpolation or finite set of samples is used in that deduction.

\par\medskip
\subsubsection*{3. The dyadic differential operator and reciprocity}
The operator required here is
\[
\boxed{B_4=\frac{D^8-D^4}{2},\qquad D=\frac{d}{dt}.}
\]
It is not the preceding $p=2$ specialization $(D^4-D^2)/2$. It is also not an ordinary derivation. The new algebra module proves the actual product formula, including the middle derivative sums whose coefficients are $\binom 8i/2$ and $\binom 4i/2$.

Write $\mathcal H_{\mathrm{int}}$ for the subring of $\Q_2[[t]]$ whose factorial-scaled coefficients belong to $\Z_2$. Flatness means $B_4^sF\in\mathcal H_{\mathrm{int}}$ for every $s$. The proof of multiplicative and reciprocal closure is induction on $s$, using the full product correction. It separately proves that the actual reciprocal has integral Hurwitz coefficients when $F(0)=1$.

Pack $g_j$ into degrees divisible by four and form its actual EGF. The formal coefficient identity is
\[
G_j(t)=\sum_{n\ge0}g_j(n)\frac{t^{4n}}{(4n)!}
       =j!\sum_{n\ge0}\frac{t^{4n}}{(4n+j)!}.
\]
Its inverse is therefore the original normalized packet EGF. The source Kummer property gives flatness of $G_j$. The proved reciprocal closure gives flatness of $G_j^{-1}$.

For a packed coefficient sequence $e$, the exact extraction formula is
\[
\bigl(U^8-U^4\bigr)^k\operatorname{pack}_4(e)(4n-4k)
 =\Delta_1^k e(n),\qquad k\le n.
\]
Here $U$ is the coefficient shift. The nonnegative extraction index is why the first estimate covers $k\le n$. The existing saturation lemma extends it to all $k$ with exponent $\min(k,n)$, and the step-multiple lemma extends step one to every natural $u$.

\subsection*{Identity with the original rational coefficients}
The integral lift is constructed from the decoded coefficients of the actual reciprocal. The code proves
\[
 \operatorname{coe}(e_j(n))=C_{4,j}(n)\quad\text{in }\Q_2,
\]
and proves that the coefficient map commutes with every difference stencil. Multiplying by $j!$ yields the unnormalized family. The valuation result is not divisibility in a field.

\par\medskip
\subsubsection*{4. From differences to the exact external period}
Let $f$ take values in a commutative ring and suppose
\[
 p^{\min(k,r)}\mid\Delta_h^k f(n)\qquad\text{for every }k.
\]
The proved finite Newton expansion is
\[
 f(n+p^{r-1}h)-f(n)=
 \sum_{k=1}^{p^{r-1}}\binom{p^{r-1}}k\Delta_h^k f(n).
\]
For $k\ge r$, the difference already supplies $p^r$. For $1\le k<r$, the code proves the integer divisibility
\[
 p^r\mid\binom{p^{r-1}}k p^k.
\]
It follows from $k\binom{p^{r-1}}k=p^{r-1}\binom{p^{r-1}-1}{k-1}$ and $v_p(k)<k$. Thus every summand is divisible by $p^r$, including the endpoint $r=1$.

\subsection*{Divisor branch}
For $m\mid p-1$, the preceding all-residue theorem provides the needed differences as soon as $r\le mn$. With $q=\operatorname{lcm}(2,p-1)$, the required packet step $q/m$ is proved to be an integer multiple of $(p-1)/m$. The degree conversion is checked exactly:
\[
 mp\left(n+p^{r-1}\frac qm\right)=mpn+qp^r.
\]
This retains the stronger sufficient condition $r\le mn$ on the divisor branch. The uniform choice $n\ge r$ implies it for every positive $m$.

\subsection*{Exceptional branch}
For $p=2,m=2$, $q=2$ and the packet displacement is $2^{r-1}$. The new dyadic bound supplies the hypothesis when $n\ge r$, and
\[
 4\bigl(n+2^{r-1}\bigr)=4n+2^{r+1}.
\]
The $p=2,m=1$ branch is also checked using $q=2$, not an incorrectly substituted $q=p-1=1$.

\subsection*{The dyadic bound at the first step}
\KMevidence{Exact check}
The independent rational recurrence gives
$C_{4,1}(1)=-1/5$ and $C_{4,1}(2)=121/45$. Their difference is $26/9$, of $2$-adic valuation one. This agrees with the new bound at $n=k=u=1$. The calculation tests that instance only. The source also contains universal instantiations of the degree-indexed theorem at all four dyadic addresses and at an odd singular address.

\par\medskip
\subsubsection*{5. Range of the conclusion}
We check the two alternatives for the parameters, integrality, positivity of the threshold and the degree condition. For the source statement see the \hyperlink{kmformal}{guide to the formal proofs}.

The external Conjecture 3.9 is distinct from Paper IX's native Conjectures 13.2 and 13.3. Those two remain unproved. The present result does not assert least periods, earliest thresholds, or an optimal exponent for every individual parameter tuple. It makes no historical-priority claim relative to other unpublished work.

\subsection*{Reference}
Yuta Nishibuchi. \emph{$p$-adic Congruences of Generalized Euler Numbers and Relations to Even Zeta Values}. arXiv:2605.10677v2, revised 1 June 2026. Definition 2.1, Conjecture 3.9 and Proposition 3.10. The version identifier is fixed for the statement comparison.
\clearpage\def\IXMainAtlas{1}\def\AtlasFigDir{figures/worked}%
\begingroup
\ifdefined\IXMainAtlas
\clearpage
\section{Arithmetic examples and lifting calculations}\label{app:22:F}\label{w22:app:worked-atlas}
\KMevidence{Exact check}
We follow the coefficient formulas through the correction procedure. The accompanying script checks each displayed rational value, residue, and finite reconstruction by exact arithmetic.
\fi
\newcommand{\AtlasHead}[2]{\ifdefined\AtlasStarted\par\Needspace{19\baselineskip}\fi\ifdefined\IXMainAtlas\subsection{#1}\else\section{#1}\fi\label{w22:#2}\def\AtlasStarted{1}}
\newcommand{\AtlasImage}[1]{\begin{center}\KMchaptergraphic[width=.91\linewidth]{\AtlasFigDir/#1.pdf}\end{center}}
\AtlasHead{Compute the reciprocal before estimating it}{atlas:reciprocal}
For width $N$ and address $j$, the normalized source and its reciprocal are
\[
 G_{N,j}(t)=j!\sum_{n\ge0}\frac{t^{Nn}}{(Nn+j)!},\qquad
 G_{N,j}(t)^{-1}=\sum_{n\ge0}C_{N,j}(n)\frac{t^{Nn}}{(Nn)!}.
\]
Multiplying the two series and clearing the factorials gives an exact triangular recurrence:
\[
 C_{N,j}(0)=1,\qquad
 C_{N,j}(n)=-\frac{\displaystyle\sum_{r=0}^{n-1}
 \binom{Nn+j}{Nr}C_{N,j}(r)}{\binom{Nn+j}{Nn}}.
\]
\AtlasImage{reciprocal_rows}
The table is for $N=4$. The first two address-zero rows illustrate the computation without any valuation estimate:
\[
 C_{4,0}(1)=-1,\qquad
 C_{4,0}(2)=-\bigl(1+\binom84(-1)\bigr)=69.
\]
At address one, the same recurrence yields $C_{4,1}(1)=-1/5$ and $C_{4,1}(2)=121/45$. These are exact rational coefficients, not rounded approximations. The second implementation in the supplied script inverts the ordinary power series first, then multiplies by $(Nn)!$. Agreement between the two constructions checks the factorial placement.
\par\medskip{\sffamily\small\hyperref[w22:eq:arith-triangular]{The triangular recurrence\enspace$\cdot$\enspace p.~\pageref*{w22:eq:arith-triangular}}}\par

\AtlasHead{The normalization loss is a real boundary}{atlas:normalization}
The original Euler coefficient is $E_{Nn}^{(N,j)}=j!C_{N,j}(n)$. Multiplication by $j!$ changes the available $p$-adic precision. That change cannot be discarded outside the unit-factorial window.

Take $p=3$, $N=6$, $j=3$, and compare rows one and two. Exact inversion gives
\[
 C_{6,3}(1)=-\frac1{84},\quad
 C_{6,3}(2)=\frac{703}{5460},\quad
 C_{6,3}(2)-C_{6,3}(1)=\frac{64}{455}.
\]
\AtlasImage{normalization_loss}
Neither $64$ nor $455$ is divisible by three, so the normalized difference has valuation zero. The original coefficient difference is $3!\cdot64/455=384/455$, of valuation one.

This is the counterexample behind the corrected factorial-loss statement. A bound for the original Euler normalization must lose $v_p(j!)$ when translated to $C_{N,j}$. For $0\le j<p$, that loss is zero. The distinction concerns which sequence the theorem measures, not a numerical weakness of the calculation.
\par\medskip{\sffamily\small\hyperref[w22:eq:arith-divisor-normalized]{Factorial normalization\enspace$\cdot$\enspace p.~\pageref*{w22:eq:arith-divisor-normalized}}}\par

\AtlasHead{Odd primes require the sign twist}{atlas:sign}
The prime-power transfer controls a sign-twisted reciprocal sequence at odd primes. It must not be read as an ordinary-difference theorem for the untwisted coefficients.

At $N=p=3$ and $j=0$, put $A(n)=(-1)^nC_{3,0}(n)$. The first three rows are
\AtlasImage{odd_prime_sign}
The ordinary first difference at row zero is $-1-1=-2$. It is a $3$-adic unit, so an asserted lower bound of one for that difference would be false. The twisted first difference is zero, whose mathematical valuation is $+\infty$. At the next row, the twisted difference is $19-1=18$, of valuation two.

Equivalently, the untwisted sequence is acted on by $T_H=S^H-(-1)^H$, where $S$ advances one row. At odd step one this is $S+1$, not $S-1$. The zero in the example is handled by a zero-safe divisibility statement rather than a finite valuation equality. The explicit sign and the zero convention are both part of the theorem's interface.
\par\medskip{\sffamily\small\hyperref[w22:thm:all-prime-power-transfer]{Prime-power transfer\enspace$\cdot$\enspace p.~\pageref*{w22:thm:all-prime-power-transfer}}}\par

\AtlasHead{Newton coordinates turn precision into a finite computation}{atlas:newton}
Let $b_k=\Delta_1^kC_{4,0}(0)$. The first coefficients obtained from the difference triangle are
%
\[
(b_0,b_1,b_2,b_3,b_4)=(1,-2,72,-33872,60511872).
\]
The exact Newton identity recovers each nonnegative integer row:
\[
 C_{4,0}(n)=\sum_{k=0}^{n}b_k\binom nk.
\]
\AtlasImage{newton_cutoff}
For this address the proved law is $v_2(b_k)=2k-s_2(k)$ for $k\ge1$. Every $k\ge5$ therefore has $v_2(b_k)\ge8$. Since $\binom nk$ is integral, those terms vanish modulo $256$. Thus, for every $n\ge0$,
\[
 C_{4,0}(n)\equiv1+254\binom n1+72\binom n2+
 176\binom n3+128\binom n4\pmod{256}.
\]
The uniform truncation follows from the coefficient theorem. The script separately checks the exact Newton reconstruction and this reduction for rows $0$ through $32$. Those finite checks validate the worked arithmetic without replacing the theorem.
\par\medskip{\sffamily\small\hyperref[w22:thm:zero-one-exact-mixed]{Exact difference valuations\enspace$\cdot$\enspace p.~\pageref*{w22:thm:zero-one-exact-mixed}}}\par

\AtlasHead{A compatible root is built one digit at a time}{atlas:smooth}
Take $F(x)=x^2-7$ over the $3$-adic integers and start with $x_1=1$ modulo three. If $F(x_L)=3^Lr_L$, the next representative has the form $x_{L+1}=x_L+3^Lt_L$. Its correcting digit satisfies
\[
 r_L+2x_Lt_L\equiv0\pmod3.
\]
\AtlasImage{smooth_tower}
For example, $F(1)/3=-2$ and $2x_1=2$, so the next digit is one and $x_2=4$. Then $F(4)/9=1$, again giving digit one and $x_3=13$. At the next stage the residual is divisible by three, so digit zero is correct. A zero digit is not a stalled construction.

Every center remains congruent to one modulo three. Hence $2x_L$ stays a unit, and the correction equation has a unique digit at every stage. The representatives are compatible and their increments are divisible by $3^L$. Completeness gives a limit, and continuity of the polynomial gives a root of $F$. The finite table exhibits the construction. The unit derivative is what supports indefinite continuation.
\par\medskip{\sffamily\small\hyperref[w22:thm:smooth-tower]{Compatible lifts\enspace$\cdot$\enspace p.~\pageref*{w22:thm:smooth-tower}}}\par

\AtlasHead{A singular residual can stop a lift}{atlas:blocked}
Now take $F(x)=x^2-3$ at the residue $x=0$ modulo three. The residual is $r=F(0)/3=-1$ and the Jacobian is zero modulo three. The next-digit equation would require
\[
 -1+0\cdot t\equiv0\pmod3,
\]
which has no solution.
\AtlasImage{singular_block}
The three representatives of the old root class modulo nine all leave residual six modulo nine. Thus the root class exists at precision three but does not lift to precision nine. This is an exact obstruction, not failure of an iterative search.

A singular Jacobian alone does not imply failure. For $F(x)=x^2$ at the same center, the residual is zero and all three candidate digits lift to roots modulo nine. The obstruction is the residual class in the cokernel of the actual Jacobian. It is this class, rather than the rank by itself, that decides whether a next lift exists.
\par\medskip{\sffamily\small\hyperref[w22:thm:finite-polynomial-obstruction]{The obstruction class\enspace$\cdot$\enspace p.~\pageref*{w22:thm:finite-polynomial-obstruction}}}\par

\AtlasHead{Separate corrections need not be one shared correction}{atlas:shared}
Consider the two-component system $F(x)=(x,x-3)$ at $x=0$, with $q=3$ and $L=1$. Both components vanish modulo three. After writing a candidate as $y=3t$, its residual vector modulo three is
\[
 \overline r+J\overline t=(0,2)+(t,t)=(t,t-1).
\]
\AtlasImage{shared_obstruction}
The first coordinate can be corrected by $t=0$. The second can be corrected by $t=1$. No digit corrects both. The available residuals are $(0,2)$, $(1,0)$, and $(2,1)$, none of which is $(0,0)$.

The combined Jacobian maps $t$ to the diagonal vector $(t,t)$. Its image is smaller than the product of its coordinate images. Checking the two projected obstructions independently therefore loses the compatibility condition. The common-correction theorem retains the full residual vector and the shared digit space, which is exactly the information needed to detect this failure.
\par\medskip{\sffamily\small\hyperref[w22:thm:common-correction]{One shared correction\enspace$\cdot$\enspace p.~\pageref*{w22:thm:common-correction}}}\par

\AtlasHead{A derivative weight can cost one digit of root precision}{atlas:weighted}
Compare the linear equations $F(x)=3x=0$ and $G_A(x)=3x+3^A=0$, where $A\ge2$. Their coefficient difference has $3$-adic valuation $A$, but their roots differ by
\[
 x_A-0=-3^{A-1},\qquad v_3(x_A)=A-1.
\]
\AtlasImage{weighted_motion}
The derivative has valuation one. Solving the correction equation divides by three, so one digit of coefficient precision is lost in root displacement. The calculation is exact for every displayed $A$ and also follows immediately from the two linear equations.

This example explains why weighted lifting and deformation estimates track a Jacobian loss rather than silently treating every invertible derivative over $\mathbb Q_p$ as a unit over $\mathbb Z_p$. A valuation-zero derivative would not incur this particular loss. Nonlinear systems additionally require their stated neighborhood, residual, and right-inverse hypotheses.

\medskip\noindent\textbf{Reproducibility.} The eight examples use exact rational and integer arithmetic in \nolinkurl{tools/worked_examples.py}. The release record states the executed finite ranges. This atlas adds no Lean endpoint and changes no formal claim in the companion.
\par\medskip{\sffamily\small\hyperref[w22:thm:weighted-lifting]{Weighted lifting\enspace$\cdot$\enspace p.~\pageref*{w22:thm:weighted-lifting}}}\par
\endgroup

\par\medskip\noindent\textit{Sources for Appendix~\ref{w22:app:recovered}.}
We recovered the 22 references for this appendix from the original source
package and checked their bibliographic details against publisher and author
records. The statements and scope of the earlier proofs remain unchanged.

\KMfinish

\KMstart{A24}\def\KMnumber{24}
\def\KMchap{24}\def\KMguide{kmpart6}\def\KMpart{VI}\def\KMrunning{Integral descent on the three-pointed line}\def\KMbridge{Writing \(x=a/c\) in \hyperlink{work23}{Chapter~23} singled out the points \(0,1,\infty\) on the projective line. We keep the marked line and change the objects under study. Which filtered bundles given separately at each prime descend to a single integral object?}
\def\chaptername{Chapter 24\space\textperiodcentered\space\S}
\KMarticle
\KMreset{corollary}
\KMreset{definition}
\KMreset{example}
\KMreset{hypothesis}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{remark}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother


\hypersetup{pdftitle={Toward an Absolute Shtuka \textemdash\space Witt Divisors and Integral Descent on the Three-Pointed Line},
  pdfauthor={Komorebi P.},pdfsubject={Realization Calculus. Collected edition 1.0, including Supplements 153 to 155},
  bookmarksdepth=2,bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=1,pdfdisplaydoctitle=true}
\allowdisplaybreaks[2]
\setlength{\emergencystretch}{2em}
\raggedbottom\widowpenalty=8000\clubpenalty=8000
\setcounter{tocdepth}{1}\setcounter{secnumdepth}{2}
\setlist{topsep=4pt,itemsep=2pt,parsep=0pt,leftmargin=1.6em}
\colorlet{Accent}{black}\colorlet{Soft}{white}\colorlet{Ink}{black}\colorlet{Quiet}{black}
\newenvironment{insight}{\par\smallskip\noindent}{\par\smallskip}
\newenvironment{scopebox}{\par\smallskip\noindent}{\par\smallskip}
\newcommand{\partnote}[2]{\part{#1}\noindent #2\par}
\newcommand{\concord}[1]{\par\smallskip{\small\noindent\textit{Source note.} #1\par}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\renewcommand{\arraystretch}{1.18}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Y}{\mathcal Y}
\newcommand{\LL}{\mathcal L}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\scite}[2]{\hyperref[w24:src:#1]{\textup{[Note~#1, \S#2]}}}
\newcommand{\sref}[1]{\S\ref{w24:s:#1}}
\newcommand{\cross}[1]{\S\ref{w24:ch:#1}}
\newcommand{\localhyp}{Hypothesis~\ref{w24:hyp:local}}
\newcommand{\dlog}{d\log}
\newcommand{\chap}[2]{\par\Needspace{9\baselineskip}\section{#1}\label{w24:ch:#2}}
\newcommand{\involume}[2]{\hyperref[w24:#1]{#2}}
\newcommand{\suppcontents}{\renewcommand{\baselinestretch}{.96}\small\selectfont}

\newcommand{\paperfigure}[4][.98]{%
  \begin{figure}[!htbp]\KAnchor{#3}
  \centering
  \KMchaptergraphic[width=#1\linewidth]{figures/plate-#2.pdf}
  \caption{#4}\label{w24:fig:#3}
  \end{figure}}

%
\colorlet{Kpine}{KMteal}
\colorlet{Kclay}{KMrust}
\colorlet{Kblue}{KMnavy}
\definecolor{Kink}{gray}{0}
\definecolor{Kmuted}{gray}{0.2039}
\definecolor{Kgrid}{gray}{0.5451}
\colorlet{Kmist}{KMmint}
\colorlet{Ksand}{KMsand}
\colorlet{Accent}{Kpine}\colorlet{Soft}{Kmist!55}
\colorlet{Ink}{Kink}\colorlet{Quiet}{Kmuted}
\tikzset{
  every picture/.append style={color=Kpine,text=Kink,line width=.65pt,line cap=round,line join=round},
  kg/.style={draw=Kgrid,line width=.42pt},
  ka/.style={draw=Kmuted,line width=.67pt},
  kt/.style={draw=Kpine,line width=1.45pt},
  kc/.style={draw=Kclay,line width=1.35pt},
  kb/.style={draw=Kblue,line width=1.25pt},
  kl/.style={font=\rmfamily\small,text=Kmuted},
  kh/.style={anchor=west,font=\rmfamily\bfseries\footnotesize,text=Kpine,inner sep=0pt},
  km/.style={font=\footnotesize,text=Kink,inner sep=1.5pt}
}
\newcommand{\KDot}[3]{\fill[#3] ({#1},{#2}) circle[radius=2.6pt];}
\newcommand{\KDia}[3]{\fill[#3] ({#1},{#2+3.4})--({#1+3.4},{#2})--({#1},{#2-3.4})--({#1-3.4},{#2})--cycle;}
\newcommand{\Khead}[3]{\node[kh] at (#1,#2) {#3};}
\newcommand{\KDiagram}[2]{%
 \begin{figure}[!htbp]\KAnchor{#1}
 \centering
 \begin{tikzpicture}[x=1pt,y=1pt,>=stealth,font=\small,inner sep=2.1pt]
 \csname KHexPlate24:#1\endcsname%
 \end{tikzpicture}
 \caption{#2}\label{w24:fig:#1}
 \end{figure}}
\newcommand{\KAnchor}[1]{\par\nointerlineskip\hbox{\hypertarget{w24:art.#1}{}}\nobreak\nointerlineskip}
\newcommand{\KLink}[1]{\hyperlink{w24:art.#1}{\ref*{w24:fig:#1}}}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother

\KMbegin
\expandafter\def\csname KMF/24/figures/plate-01.pdf\endcsname{1}%
\expandafter\def\csname KMP/24/figures/plate-01.pdf\endcsname{1}
\expandafter\def\csname KMF/24/figures/plate-02.pdf\endcsname{2}%
\expandafter\def\csname KMP/24/figures/plate-02.pdf\endcsname{2}
\expandafter\def\csname KMF/24/figures/plate-03.pdf\endcsname{3}%
\expandafter\def\csname KMP/24/figures/plate-03.pdf\endcsname{3}
\expandafter\def\csname KMF/24/figures/plate-04.pdf\endcsname{4}%
\expandafter\def\csname KMP/24/figures/plate-04.pdf\endcsname{4}
\expandafter\def\csname KMF/24/figures/plate-05.pdf\endcsname{5}%
\expandafter\def\csname KMP/24/figures/plate-05.pdf\endcsname{5}
\expandafter\def\csname KMF/24/figures/plate-06.pdf\endcsname{6}%
\expandafter\def\csname KMP/24/figures/plate-06.pdf\endcsname{6}
\expandafter\def\csname KMF/24/figures/plate-07.pdf\endcsname{7}%
\expandafter\def\csname KMP/24/figures/plate-07.pdf\endcsname{7}
\expandafter\def\csname KMF/24/figures/plate-08.pdf\endcsname{8}%
\expandafter\def\csname KMP/24/figures/plate-08.pdf\endcsname{8}
\expandafter\def\csname KMF/24/figures/plate-09.pdf\endcsname{9}%
\expandafter\def\csname KMP/24/figures/plate-09.pdf\endcsname{9}
\expandafter\def\csname KMF/24/figures/plate-10.pdf\endcsname{10}%
\expandafter\def\csname KMP/24/figures/plate-10.pdf\endcsname{10}
\expandafter\def\csname KMF/24/figures/plate-11.pdf\endcsname{11}%
\expandafter\def\csname KMP/24/figures/plate-11.pdf\endcsname{11}
\expandafter\def\csname KMF/24/figures/plate-12.pdf\endcsname{12}%
\expandafter\def\csname KMP/24/figures/plate-12.pdf\endcsname{12}
\expandafter\def\csname KMF/24/figures/plate-13.pdf\endcsname{13}%
\expandafter\def\csname KMP/24/figures/plate-13.pdf\endcsname{13}
\expandafter\def\csname KMF/24/figures/plate-14.pdf\endcsname{14}%
\expandafter\def\csname KMP/24/figures/plate-14.pdf\endcsname{14}
\expandafter\def\csname KMF/24/plate-01.pdf\endcsname{1}%
\expandafter\def\csname KMP/24/plate-01.pdf\endcsname{1}
\expandafter\def\csname KMF/24/plate-02.pdf\endcsname{2}%
\expandafter\def\csname KMP/24/plate-02.pdf\endcsname{2}
\expandafter\def\csname KMF/24/plate-03.pdf\endcsname{3}%
\expandafter\def\csname KMP/24/plate-03.pdf\endcsname{3}
\expandafter\def\csname KMF/24/plate-04.pdf\endcsname{4}%
\expandafter\def\csname KMP/24/plate-04.pdf\endcsname{4}
\expandafter\def\csname KMF/24/plate-05.pdf\endcsname{5}%
\expandafter\def\csname KMP/24/plate-05.pdf\endcsname{5}
\expandafter\def\csname KMF/24/plate-06.pdf\endcsname{6}%
\expandafter\def\csname KMP/24/plate-06.pdf\endcsname{6}
\expandafter\def\csname KMF/24/plate-07.pdf\endcsname{7}%
\expandafter\def\csname KMP/24/plate-07.pdf\endcsname{7}
\expandafter\def\csname KMF/24/plate-08.pdf\endcsname{8}%
\expandafter\def\csname KMP/24/plate-08.pdf\endcsname{8}
\expandafter\def\csname KMF/24/plate-09.pdf\endcsname{9}%
\expandafter\def\csname KMP/24/plate-09.pdf\endcsname{9}
\expandafter\def\csname KMF/24/plate-10.pdf\endcsname{10}%
\expandafter\def\csname KMP/24/plate-10.pdf\endcsname{10}
\expandafter\def\csname KMF/24/plate-11.pdf\endcsname{11}%
\expandafter\def\csname KMP/24/plate-11.pdf\endcsname{11}
\expandafter\def\csname KMF/24/plate-12.pdf\endcsname{12}%
\expandafter\def\csname KMP/24/plate-12.pdf\endcsname{12}
\expandafter\def\csname KMF/24/plate-13.pdf\endcsname{13}%
\expandafter\def\csname KMP/24/plate-13.pdf\endcsname{13}
\expandafter\def\csname KMF/24/plate-14.pdf\endcsname{14}%
\expandafter\def\csname KMP/24/plate-14.pdf\endcsname{14}
\let\KMOriginalGraphics\includegraphics
\DeclareDocumentCommand{\KMchaptergraphic}{O{}m}{%
  \ifcsname KMF/24/#2\endcsname
    \typeout{KMF:24:\csname KMF/24/#2\endcsname}%
    \csname KMpacked/fig24-\csname KMF/24/#2\endcsname\endcsname{#1}%
  \else
    \PackageError{Volume}{Unknown graphic #2 in work 24}{Check the figure map.}%
  \fi
}

\KMflowpart\KMflexfloats

\hypersetup{pageanchor=true}
\setcounter{part}{\csname KMbackstate24part\endcsname}
\setcounter{chapter}{\csname KMbackstate24chapter\endcsname}
\setcounter{section}{\csname KMbackstate24section\endcsname}
\setcounter{subsection}{\csname KMbackstate24subsection\endcsname}
\setcounter{subsubsection}{\csname KMbackstate24subsubsection\endcsname}
\setcounter{equation}{\csname KMbackstate24equation\endcsname}
\setcounter{figure}{\csname KMbackstate24figure\endcsname}
\setcounter{table}{\csname KMbackstate24table\endcsname}
\setcounter{footnote}{\csname KMbackstate24footnote\endcsname}
\setcounter{tocdepth}{\csname KMbackstate24tocdepth\endcsname}
\setcounter{secnumdepth}{\csname KMbackstate24secnumdepth\endcsname}
\setcounter{theorem}{\csname KMbackstate24theorem\endcsname}
\begingroup
\KMstartapp{\pdfbookmark[1]{Appendices to Chapter 24}{w24:collected:appendices}We identify the dependencies of the descent proofs and give the finite calculations that test their normalizations.}
\appendix\KMletterheads
\begingroup\def\KMnumber{A24}
\KMindex{Appendix contents}{k}
\endgroup
%
\chap{Sources and dependence of the proofs}{sources}\label{app:24:A}
We retain the numbering of our earlier research notes. These numbers refer to the notes, independently of the numbering in the \hyperlink{kmbib}{bibliography}. A reference such as \scite{149}{18} points to the numbered argument in that note. A reference such as \sref{20} points to this chapter. The original source package retains the cited mathematical texts under their research numbers.

\subsection{Earlier inputs}
\par\smallskip\noindent\textbf{\phantomsection\label{w24:src:103}{Note~103.} The arithmetic square.}\enspace
The integral patching argument of \scite{103}{2} is given again in \sref{16} for the torsion-free chart rings.
\par\smallskip\noindent\textbf{\phantomsection\label{w24:src:136}{Note~136.} The winding character.}\enspace
The comparison in \scite{136}{2} uses the reverse direction of transport. In \sref{9} we take maps from source to target.
\par\smallskip\noindent\textbf{\phantomsection\label{w24:src:139}{Note~139.} The ordinary local point geometry.}\enspace
Sections 1--6 define the scalar operations, marked equations and witnesses. Sections 8--16 supply the local atlas, straightening, covers, and the effective modification condition. The identification with those earlier local charts is used in \sref{4}, \sref{9} and \sref{28}.
\par\smallskip\noindent\textbf{\phantomsection\label{w24:src:147}{Note~147.} Cyclic reconstruction and scalar extensions.}\enspace
Sections 1--6 supply the reconstruction used in \cross{localapplication}. We include the proof of full faithfulness from section 9 in \cross{lattice}. Sections 13 and 29--30 give the context for the coefficient restriction in Proposition~\ref{w24:prop:beta}.
\par\smallskip\noindent\textbf{\phantomsection\label{w24:src:148}{Note~148.} Character measurement and factorial lattices.}\enspace
Sections 14--18 specify the measurement and determinant sign. The balanced order calculation appears in \sref{30}.
\par\smallskip\noindent\textbf{\phantomsection\label{w24:src:149}{Note~149.} The integral alternating tower.}\enspace
Part 5 develops sections 1--18, replacing the estimate of section 10 by Theorem~\ref{w24:thm:factor}. Section~\ref{w24:sec:nextgrade} develops the test of section 4 for arbitrary alternating lengths. Sections 19--21 compare the original six grades. Sections 30--31 give local recognition under extra hypotheses and the description of prefix maps. These are prior inputs wherever invoked.
\par\smallskip\noindent\textbf{\phantomsection\label{w24:src:150}{Note~150.} Rigidity, phases and the metric.}\enspace
Sections 3--4 treat integral powers and the Kummer test, section 12 concerns mixed torsion, and sections 18--23 concern the measurement convention.
\par\smallskip\noindent\textbf{\phantomsection\label{w24:src:U}{Note~U.} The unit and the marked section.}\enspace
The supplement to 150 uses an integral comparison fiber. Sections 1--5 of the unit test explain the power action. The choice of divisor is distinguished in \sref{5}.
\par\smallskip\noindent\textbf{\phantomsection\label{w24:src:151}{Note~151.} A global arithmetic bundle for the alternating word.}\enspace
We reorganize the arguments below. We preserve the 34 original numbered sections separately, including the counterexamples and the review ledger.

\par

\subsection{Concordance with the common arithmetic construction}
\noindent The real comparison follows the full Witt comparison in this edition. The internal numbers on the right preserve the order of the research notes.

\begin{center}\small
\begin{tabularx}{\linewidth}{@{}lXrr@{}}
\toprule
\textbf{Here}&\textbf{Argument}&\textbf{Note 151}&\textbf{Page}\\
\midrule
\cross{witt}&First coordinates, charts, roots, the point above $2$&1--5&\pageref{w24:ch:witt}\\
\cross{integral}&Integral layers, scalars and the weight line&6--9&\pageref{w24:ch:integral}\\
\cross{inertia}&Stabilizers, residues and denominators&10--13&\pageref{w24:ch:inertia}\\
\cross{gluing}&Rational transport and integral descent&14--19&\pageref{w24:ch:gluing}\\
\cross{candidate}&The returned arrow and the alternating family&20--22&\pageref{w24:ch:candidate}\\
\cross{unfiltered}&Uniqueness without a chosen filtration&23--27&\pageref{w24:ch:unfiltered}\\
\cross{full}&Full indices, covers and the mixed ghost&31--34&\pageref{w24:ch:full}\\
\cross{real}&Prime modifications, rational direction and real transport&28--30&\pageref{w24:ch:real}\\
\bottomrule
\end{tabularx}
\end{center}

\subsection{Which implications require review?}
\par\smallskip\noindent\textbf{Integral layers $\longrightarrow$ correction equations.}\enspace
The proof in \sref{6} concerns composable strings as well as individual arrows. The coefficient of $t^r$ used in \sref{13} needs the layer identification on those strings. The completed rings must continue to have the stated torsion properties.
\par\smallskip\noindent\textbf{Local flags $\longrightarrow$ common residues.}\enspace
The frame change in \sref{9} has to be exactly one at the primitive root in the selected frames. The first-band calculation in \sref{20} is sensitive to this normalization. The comparison with the earlier representatives uses \localhyp.
\par\smallskip\noindent\textbf{Bounded denominators $\longrightarrow$ gluing.}\enspace
The localization in \eqref{w24:e:12} uses one denominator across all primes at each fixed order. Replacing this ring by the product of the separately rationalized rings removes the bound that the proof uses.
\par\smallskip\noindent\textbf{Completed comparison $\longrightarrow$ unfiltered recognition.}\enspace
In \sref{24} the variables on a mixed overlap must be varied before one specializes their rational values. A choice of zero first witness on every integral overlap is unwarranted.

We can test the difference between two possible overlap rings with a single family of scalars. Figure~\KLink{overlap-ring} uses one denominator at each prime.
\KDiagram{overlap-ring}{The tuple $(1/p)_p$ belongs to the product of the individual fields. A common nonzero integer $D$ would have to satisfy $D/p\in\Z_p$ for every prime, which would force every prime to divide $D$.}

These are the principal places where a detailed independent reading can test the central implications. This record distinguishes an argument written in full from an independent verification of it.

\par

\chap{Finite calculations and their limits}{tests}\label{app:24:B}
In note 151 we checked $16{,}229$ grouped predicates on finite inputs involving Witt coordinates, inertia, patching and mixed indices. A predicate can combine several identities. In other calculations below we count input tuples or individual comparisons. We give the counts separately because the units differ. The supplementary material specifies the ranges.

The inertia tests detect the exceptional powers $2,4,8$ in characteristic two and $3,9$ in characteristic three within the tested range. The example following \eqref{w24:e:10} explains why. The patching experiment tests finite triangular matrices. Its success cannot establish the existence of a full integral family.

\subsection{Coefficient and matrix comparisons}
For the worked examples we use exact fractions for the three-grade factorization, polynomial coefficients for the two-step loop, and integer arithmetic for the mixed ghost. The coefficient comparison in Proposition~\ref{w24:prop:beta} is tested by expanding $u/\log(1+u)$ and $ze^z/(e^z-1)$ separately. Only the specified coefficient of the indicated power is compared. The parity test uses constant $H$ and multiplies the matrices on both sides of \eqref{w24:eq:relative} in both orientations for gaps $1$ through $9$. 

\begin{insight}
\textit{The quadratic coefficient.} The reciprocal of $1-u/2+u^2/3+O(u^3)$ is $1+u/2-u^2/12+O(u^3)$. Squaring gives coefficient $1/4-1/6=1/12$ at $u^2$. This agrees with the degree-two coefficient of $ze^z/(e^z-1)$.
\end{insight}

In the constant comparison test we use the two orientations, $d=1,\ldots,9$, $P=1,2,3$, $x=2/3,-2$ and all triples $(a,b,w)$ in $\{-1,0,1\}^3$. This gives $2\cdot9\cdot3\cdot2\cdot27=2916$ matrix comparisons. The calculation tests both the surviving even-gap shear and the odd-gap obstruction for these coefficients. Only Lemma~\ref{w24:lem:modes} rules out nonconstant solutions of the indicated difference equation.

For Proposition~\ref{w24:prop:subdivision} the finite test compares the product of $k$ two-term averages with the single geometric average of length $2^k$ at three rational starting ratios through $k=8$. This checks the factorization. The limit at confluence is justified in the proof.

\par

\subsection{The degree and denominator calculations}
For $p=2,3,5,7,11,13$ we invert the geometric sum on units through degree $95$ modulo $p^6$ by triangular multiplication. We set nonunit values to zero. We form all differences at zero through order $160$, giving $6\cdot96\cdot161=92\,736$ tests of \eqref{w24:eq:cut} at this precision. For $b=1,\ldots,5$ the cutoff is below $160$. We compare the resulting polynomial at $161,257,911$ with direct inversion there. For every multiset in Theorem~\ref{w24:thm:exactdegree} with $j\le95$ at these primes, we test the mixed difference at all starting indices through $160-N$ and its predicted last nonzero Newton coefficient. This gives $59$ degree comparisons.

For $h=2,3,5,7,11$ we expand \eqref{w24:eq:badmetric} through order $96$ both by ordinary fraction arithmetic and in the divided power basis. The first denominator test of \eqref{w24:eq:obstructioncoefficient} uses the $16$ pairs with $p\nmid2h(h^2-1)$ in these lists. We also reduce the degree-$96$ logarithm modulo $\Phi_p(1+u)$ and check the valuations of the coefficients. This last calculation is for a polynomial truncation only.

We test Theorem~\ref{w24:thm:jet} on the rings $C_p/(u^d)$ for $1\le d<p$ and the same labels. For $p\nmid hj$ we multiply the two normalized sums, substituting $T^h$ in the second, and compare with the expansion of $R_{hj}$. At $p=5$ and $h=2$ the change in the cubic jet in \eqref{w24:eq:badmetric} is $3u^2+u^3$. The arithmetic transition itself is $1+3u$.

The calculations comprise $114{,}540$ finite tests of the difference bounds, degree formulas, coefficient expansions, denominators, and cyclotomic identities.

\subsection{Interpretation of the counts}
For example, let $p=5$ and $j=24$. At $b=1,2,3,4,5$ the last nonzero differences in the computed range occur at $27,31,39,43,43$ respectively. The upper cutoffs are $29,34,39,44,49$. Theorem~\ref{w24:thm:factor} excludes later terms at each of these precisions, and Theorem~\ref{w24:thm:exactdegree} predicts the first member of the list directly. The computation by itself would not exclude an unobserved later coefficient.

The accompanying source notes identify the exact scripts and outputs used for these checks. The historical record retains the earlier failed indexing run separately. These counts provide no independent review, proof-assistant certification or exhaustive test of the possible input geometries.

%
\par

\subsection{Checking the new constructions}\label{w24:sec:tests03}
\KMevidence{Exact check}
For $979$ ordered coprime pairs we compared the marked valuations with cokernel lengths using integer and rational arithmetic. We also checked ordered products for words of length at most six, including \eqref{w24:eq:return6} and its change of order, the Witt matrices, the primitive in \eqref{w24:eq:generator}, and the rectangular and cyclic matrices. The supplement specifies the finite ranges.

\paragraph{The polynomial degrees.}
For Figure~\KLink{degreefall} we compute inverses modulo five by coefficient recursion at $v=0,\ldots,180$ and form successive differences. At every displayed index we compare the degree and the factorial cutoff to the plotted coordinates. For the primes $2,3,5,7,11,13,17,19$ we also test \eqref{w24:eq:degreefall} at all powers with $p^\ell+2\le132$. Theorem~\ref{w24:thm:factor} bounds the degree within the finite difference table at these indices. Pairing reciprocal roots proves the equality for arbitrary powers.

\KMevidence{Certified bound}
To certify the rounded values for real transport in \S\ref{w24:sec:enclose}, we use the polynomial coordinate $t=3s-1$ on $0\le t\le1$. Thus each integrand gains the differential factor $1/3$. We integrate each polynomial with zero constant, sum its coefficients to evaluate at one, and add and subtract the error of Proposition~\ref{w24:prop:enclose}. We store both endpoints as fractions. Each interval lies strictly inside one rounding cell, so every value it contains gives the same eight decimal places. As a separate check we differentiate at four rational arguments for each of the nine subwords and verify the two-triangle identity for the truncated integrals.

These tests exercise the formulas on chosen inputs. They cannot supply the geometric identification of the overlaps or a comparison with an independent definition of an absolute shtuka.

%
\par

\subsection{The new denominator and operator calculations}
We give the finite ranges separately so the degree and curvature computations can be repeated from the definitions.

We checked the changes of frame, the valuations on the integral slice, divided powers, the loop comparison, power substitutions, and possible lifts at five.
For the flag take $1\le d\le8$, $0\le r\le5$ and evaluate the polynomial formulas at $y=1,-2/3$. Use $\lambda=-1,1,2,3/2$ and the next multiplier $1/3,-3$. The evaluations test identities of polynomials before truncation. They do not map a nonzero nilpotent to a rational number. For the divided powers use $0\le a\le256$ at the six primes through thirteen. For the loop comparison integrate $\binom{x}{j}$ over $[0,1]$ as a rational polynomial through $j=63$. The generating series is $\int_0^1(1+u)^x\,dx=C(1+u)$. We check multiplication by the inverse series, the least common denominators, and winding through degree fifteen for $1\le h\le17$. At primes through seventeen we retain $p-1$ terms and omit $p\mid h$.

For Theorem~\ref{w24:thm:curvature} take $p=2,3,5,7,11$. Apply $b\mapsto b(qx)A(x)$ repeatedly to $x^m e_i$ for $m=0,1,3$ and every basis row. We work modulo $x^{2p+4},u^{p+1}$. Sum the alternating logarithm over the rationals and divide by $\log q$ by triangular coefficient comparison. Independently apply the reduced connection $p$ times and subtract it once. In all $195$ tests we compare the entire resulting row with \eqref{w24:eq:curvature}. We also check $135$ adjacent entries and $728$ coefficients in the connection rule. We use the single letters and the matrices with prescribed first band and all higher bands zero for $XY$ and $XYXYX$. The last two are tests of the operator calculation alone. We do not identify those auxiliary matrices with the regular higher entries of Theorem~\ref{w24:thm:cyclic}.

\subsection{Higher precision in the Newton table}
For the following pairs we compute $c_{P+2}^*(v)$ by reciprocal series division through at least $v=D_{p,5}(P+2)$. We take ordinary forward differences modulo $p^5$ and read the five columns by reduction. Theorem~\ref{w24:thm:factor} justifies stopping. The stored tables give the last nonzero index in all $65$ columns.
For $p=2$ we take $P=8,16,32,64,128$. For $p=3$ we take $P=9,27,81,243$. The remaining pairs are $P=25,125$ at five and $P=49,343$ at seven.
The sufficient inequalities apply in fourteen higher-precision columns. In these we compare the long differences at the first twenty starting inputs. For Figure~\KLink{jump} the first three degrees are $3,103,123$. The additional calculations check reflection on $3648$ triples and \eqref{w24:eq:twocorrection} at the first $48$ inputs for $2\le b\le9$. In increasing order of $b$ the dyadic offsets are $5,7,7,7,9,9,9,11$.

%
\subsection{The closed discs and the marked derivative}\leavevmode\par\nobreak
In \texttt{tower.py} we use $(p,n)=(2,1),(2,2),(2,3),(3,1),(3,2),(5,1),(7,1)$. Write $P=p^n$ in this paragraph. In $\Q[u]/(P_{n-1})$ we multiply the $P$ shifted matrices in return order and take the finite matrix logarithm, truncating spatial powers modulo $x^{P+2}$. We compare its division by $pu$ with the adjacent sums. We then divide by $u^{s_n}$ and test integrality and the reduction in \eqref{w24:eq:resn} against independent iteration of the reduced differential operator. We use $X,Y$ and the auxiliary step on $XYXYX$ with all higher bands zero. This last step tests the logarithm calculation, without assuming it has the geometric transport of \cross{localapplication}.

We test the bound on the scalar weight for $1\le m\le179$ and the ideal inequalities on the basis terms $p^a u^r$ for $-2\le a\le2$, $0\le r<e_n$. At $q=1+p$ the ordinary witness coordinates are recovered through index three from the ghosts of the finite sum in \eqref{w24:eq:longwitness}. We test $k=n,n+1$ at $p=2,3$ through level three and at five through level two. The square-zero checks test the additive correction and the endpoint equation in one coordinate modulo $4,8,9,25,27$ for all divisor values and all frame units, with three choices of a function value and derivative. They test the linear identities alone. A free choice of scalar data need not come from a pair of marked points.

We made $7{,}121$ finite comparisons involving returns, scalar weights, tangent equations, changes of witness, tensor traces, and determinants.
For the tensor calculation we recover the product coordinates of twelve finite lists through index twelve. For the normalized determinant we use the first five primes, depths one through five, degrees zero through fourteen and product evaluations at two and three.

\subsection{Precision at the boundary and the first small primes}
In \texttt{boundary.py} the reciprocal columns of \cross{movingprecision} are computed over the integers modulo $p^\ell$ through the factorial cutoff. We take all $2\le b\le\ell$ for $2\le\ell\le8$ at two, through five at three, and through three at five and seven. The script compares the last nonzero index and the error in the shifted table separately. It also records the excluded prediction at $p=5$, $\ell=1$, $b=2$. Its failure contributes nothing to the counts.

For \cross{shortprime} we use the first five primes and degree at most thirty. Over $\Q[z]/z^2$ with $z=y^p$ we compute the numerator times the reciprocal of the denominator defining $T$. We compare with the negative tail exponential times its correction at $a=-3,-1,0,1,2,4,7$, using $\lambda^p=1-(p+z)a$. These are substitutions into a rational identity. Integrality on the universal arrow uses Lemma~\ref{w24:lem:tailseries}. We compute coefficients by the recursion $k E_k=\sum_{j=1}^k j B_j E_{k-j}$ for $E=\exp B$. The check of gap placements covers $1\le d\le40$ and every $p<L<2p$ for these primes. The fourth-order calculation uses multiplication in $\Z[a,y]/y^4$ after eliminating $\lambda^2$.
We checked $2{,}493$ cases involving the dyadic cutoffs, exponential coefficients, tails, Witt subtraction, and flag placements. These finite tests do not establish an equivalence with an unspecified external geometry. The transport in Theorem~\ref{w24:thm:derivative} for the alternating systems still requires the inputs to Corollary~\ref{w24:cor:local}.

%
\par

\subsection{Arithmetic normals and exceptional windings}
The arguments of \cross{normal}--\cross{towerpowers} use the chart and integral line of \cross{witt}--\cross{integral}, the rational transport \eqref{w24:e:11}, the ideals \eqref{w24:eq:twoideal} and the cyclic frame \eqref{w24:e:5}. Research note 152, \emph{The normal direction and the real metric}, and its supplement, \emph{Divided powers and the lifting of changes of parameter}, supply the starting calculations for \cross{normal} and \cross{pdlifts}. Both notes and their original checks are preserved in the source edition. The square test, rigidity arguments, comparison by closure and level-change calculations are developed here.

The note's calculation uses total degree ten in two variables. Its $429$ checks comprise $288$ ordinary Witt coordinate tests, $117$ tests of parameter coefficients and $24$ normalized windings. 
\KMevidence{Exact check}
In the separate calculation for Part~7 we used integers, rational series and modular arithmetic to check $18{,}061$ cases, including primitive branches, normal squares, ghost rows, torsion compositions, and failures of the reverse ratio law.

For example, in the torsion calculation we choose $q=1+p^2$ and work modulo $p^b$ for $b=2,3,5$. We divide the integer lift of each $P_i$ by $p$ at one extra digit, solve using that unit, and vary the witness by $p^{b-1}$. We compare composite and direct tuples through eight indices. In the reverse ratio calculation we take $k=p$, $n=2$ and reduce further by $u^p$. Then $s=u^{p-1}$ has square zero. We expand all mixed coefficients for $p=2,3,5,7$ and find the first failures in degrees $2,3,5,7$.

Figure~\KLink{reverse-test} records these first nonzero discrepancies in their order of appearance. We show only degrees through seven.
\KDiagram{reverse-test}{The finite reverse-ratio test at four primes. An open circle means agreement in that degree, a diamond marks the first failure, and the later positions are left unclassified.}

\subsection{What the comparisons establish}
We use the geometric separation lemma, the construction of the Witt maps, the cyclotomic evaluation arguments, existence of the limiting arrows, the ideal calculation and the identification of the subgroups in the nonlinear obstruction. Neither computation verifies an independent absolute comparison. We describe the individual implications in the \hyperlink{kmformal}{guide to the formal proofs}.


%
\par

\subsection{Forward comparisons and the real matrices}
Part~8 adds a free construction of the coefficient ring and the quotient groupoid. The geometric fiber test and the comparison with the full arithmetic coordinates use Theorems~\ref{w24:thm:geomimage} and \ref{w24:thm:cyclesource}. The two finite-place primitives in Theorem~\ref{w24:thm:jointorbit} use the convergence theorems of Parts~5 and~6. The mixed square in Proposition~\ref{w24:prop:mixedforward} uses the marked extension of Corollary~\ref{w24:cor:local}. In particular checking that square after reframing does not constitute an independent proof of the extension theorem.

\KMevidence{Exact check}
We compared $20{,}028$ input tuples using integer and rational arithmetic. We counted each tuple once even when several identities applied. The comparisons cover the interchange law, the spatial equations, the prime shears, and the spectral projectors.

For the spatial recursions we retain modes one through nine, ranks $2,3,4,6,8$, both initial letters, both spatial endpoints and $Q=2/3,1,3/2$. At $Q=1$ we check the differential recurrence separately. The row calculation uses a rational indeterminate in place of logarithmic time, specialized to nonzero rational values. For the spectral check we use finite rational shear sums and test the projectors on all six columns. The perturbation changes an upper entry of the winding while keeping the grades. It changes the loop. The infinity calculation checks the step, prime and unit matrices of Proposition~\ref{w24:prop:costinfty}. For the factorial basis we test ranks two through nine with varied higher entries. The finite products do not by themselves prove convergence or the values of the limiting odd sums.

\subsection{Limits in the forward comparison}
The elementary limit argument starts with convergent real sequences. We establish finite-place convergence, the real fundamental solutions, the geometric comparison and simultaneous formal normalization in the preceding proofs.


%
\par

\subsection{Prime classes and common jets}
In Part~9 we use the regularization and punctured calculations of Part~5. The marked descent statement of Theorem~\ref{w24:thm:classlattice} uses the geometric input in \cross{localapplication}. The limits of Theorem~\ref{w24:thm:jetformula} use the finite-place estimates for both primitives and the analytic solution of Theorem~\ref{w24:thm:escapeprimitive}. We give the scalar classification, the Bernoulli calculation and the comparison of the spectral rows in the text.

The $917$ cases cover unit exponents, residues, rational interpolation, the spectral numerator and spatial reconstruction. We describe the two comparisons first, since they use different precision thresholds.

For the first calculation we take $p=2,3,5,7$, $2\le m\le7$ and the six labels $0,1,-1,p,p+1,2p+3$ per prime. For each $0\le s\le18$ we interpolate $P_s(b+pt)$ directly from the reciprocal series at integer arguments. For a power $t^k$ in that polynomial we differentiate $1/(1-e^x)$ $k$ times at $x=iy$. This computes \eqref{w24:eq:movingpole} without using the two-pole evaluation. We compare the sum through $s=18$ with \eqref{w24:eq:resprofile} using \eqref{w24:eq:averageB} through $j=17$, modulo $p^6$ in the sense of an error of valuation at least six. We also check that each of the last three summands has valuation at least six. This last test concerns only the three summands inspected. We use the convergence proof in \cross{unitaverage} to control the infinite sum.

For a second comparison we compute the sums in \eqref{w24:eq:volk} directly with modular inverses at $N=10,8,6,5$ in the indicated prime order. We compare to the Bernoulli calculation to precision four. In the cubic case the Bernoulli truncation gives the following residues.
\[
\begin{array}{c|rrrr}
p&2&3&5&7\\ \hline
2p\lambda_{p,3}\bmod p^4&3&10&155&1064
\end{array}
\]
The tests of the interpolation rule use rational functions $Z^k/R(Z)^k-1$. They include exact reproduction when $k\le a$, congruences at $y=1+p^3$ and differentiated errors at $y=10^{\pm6}$ when $a<k\le a+3$, through $a=5$. These models test the interpolation algorithm. We test the spectral factor through degree fourteen. For spatial reconstruction we compare the finite operator inverse with the independent spatial frame recursion in ranks two, four and five, including mixed powers and cubic perturbations of the endpoint.

\subsection{Hypotheses for the endpoint profile}
For uniqueness of the profile we work in a Hausdorff topological commutative ring and assume the specified convergence. To obtain the profile from the punctured primitive we also need the bounded lifting of a zero class and the geometric extension arguments.

\FloatBarrier
\endgroup
\KMfinish

\KMstart{A25}\def\KMnumber{25}
\def\KMchap{25}\def\KMguide{kmpart7}\def\KMpart{VII}\def\KMrunning{Deformation forests}\def\KMbridge{The integral descent problem led us to compare data at different primes. We now fix a coefficient prime and reduce a lift modulo successive powers of a uniformizer. At each step a branch can split or end. An infinite branch records compatible choices at all precisions.}
\def\chaptername{Chapter 25\space\textperiodcentered\space\S}
\KMarticle
\KMreset{classicalinput}
\KMreset{conjecture}
\KMreset{corollary}
\KMreset{definition}
\KMreset{example}
\KMreset{lemma}
\KMreset{numericalcertificate}
\KMreset{proposition}
\KMreset{remark}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother

\allowdisplaybreaks

\hypersetup{
  pdftitle={Projector-Resolved Seed Calculus X},
  pdfauthor={Komorebi P.},
  pdfsubject={Universal residual seeds, deformation forests, directed transport, seed zeta functions, companion completion, compatible carriers, and finite occupancy},
  colorlinks=true,
  linkcolor=black,
  citecolor=black,
  urlcolor=black
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{classicalinput}[theorem]{Classical Input}
\newtheorem{numericalcertificate}[theorem]{Exact check}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Ocal}{\mathcal O}
\newcommand{\mfrak}{\mathfrak m}
\newcommand{\F}{\mathbf F}
\newcommand{\Z}{\mathbf Z}
\newcommand{\Q}{\mathbf Q}
\newcommand{\C}{\mathbf C}
\newcommand{\Spf}{\operatorname{Spf}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Frob}{\operatorname{Frob}}
\newcommand{\WD}{\operatorname{WD}}
\newcommand{\HT}{\operatorname{HT}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\red}{\operatorname{red}}
\newcommand{\Def}{\operatorname{Def}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\srank}{\operatorname{srank}}
\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\SCC}{\operatorname{SCC}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\Sys}{\mathscr S}
\newcommand{\Forest}{\mathfrak F}
\newcommand{\Compat}{\mathfrak C}
\newcommand{\Packet}{\mathfrak P}

\setlist[itemize]{leftmargin=1.55em,itemsep=0.20em,topsep=0.30em}
\setlist[enumerate]{leftmargin=1.75em,itemsep=0.24em,topsep=0.32em}

\lstset{
  basicstyle=\ttfamily\scriptsize,
  breaklines=true,
  columns=fullflexible,
  frame=single,
  showstringspaces=false,
  tabsize=4,
  numbers=left,
  numberstyle=\tiny,
  xleftmargin=1.5em,
  framexleftmargin=1.2em
}

%
\makeatletter

\newcommand{\Opening}[1]{\begingroup\par\medskip\noindent{\normalfont\bfseries #1\par}\medskip}
\newcommand{\ReadingPath}[1]{\par\endgroup\Needspace{4\baselineskip}\medskip{\normalfont\small\scshape\color{black}Where to continue\par}{\small #1\par}\Needspace{5\baselineskip}\medskip\pdfbookmark[2]{Overview}{w25:overview}}

\newcommand{\KomorebiOpeningNote}[1]{\begin{warningbox}[title={Reading scope}]#1\end{warningbox}}
\AtBeginDocument{\renewcommand{\setminus}{\mathbin{\backslash}}}
\providecommand{\bm}[1]{#1}

\pretocmd{\section}{\Needspace{8\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{6\baselineskip}}{}{}

\newcommand{\ReadingContents}{\begingroup\small\setstretch{1.0}\setlength{\parskip}{0pt}\tableofcontents\endgroup}
\AtBeginDocument{\color{ink}\frenchspacing\clubpenalty=10000\widowpenalty=10000}


\definecolor{accent}{gray}{0}
\definecolor{ink}{gray}{0}
\definecolor{muted}{gray}{0.2039}
\definecolor{light}{gray}{0.9529}
\providecommand{\KomorebiTitle}{Realization Calculus}
\providecommand{\KomorebiSubtitle}{}
\providecommand{\KomorebiSeries}{Paper X}
\providecommand{\KomorebiKind}{Monograph edition}
\providecommand{\KomorebiEdition}{26 December 2026}
\providecommand{\KomorebiShortTitle}{Paper X}
\providecommand{\KomorebiTitleSize}{33}
\providecommand{\KomorebiTitleLeading}{39}
\providecommand{\KomorebiProfile}{monograph}
\providecommand{\KomorebiOrientation}{portrait}
\newcommand{\KomorebiSetup}{}
\newcommand{\KomorebiCover}{}

\AtBeginDocument{\let\mathscr\ManuscriptScript}
\newenvironment{workednote}[3]{\renewcommand{\arraystretch}{1.17}\begin{tcolorbox}[monographpanel,unbreakable,colback=light!55!white,title={\pdfbookmark[#2]{#1}{w25:reading#3}#1}]}{\end{tcolorbox}}

\tcbset{monographpanel/.style={enhanced,breakable,sharp corners,boxrule=0pt,colback=white,colframe=white,coltext=black,coltitle=KMnavy,colbacktitle=white,borderline west={.6pt}{0pt}{KMrule},attach title to upper={.\enspace},fonttitle=\normalfont\scshape,left=6pt,right=0pt,top=0pt,bottom=0pt,before skip=6pt,after skip=6pt}}
\newtcolorbox{readerroadmap}[1][]{monographpanel,breakable=false,title={A route through this section},#1}%
\newtcolorbox{keyidea}[1][]{monographpanel,breakable=false,title={The central idea},#1}%
\newtcolorbox{interpretation}[1][]{monographpanel,breakable=false,colback=black!2,title={How to read the result},#1}%
\newtcolorbox{microexample}[1][]{monographpanel,breakable=false,title={A small example},#1}%
\newtcolorbox{hypothesisguide}[1][]{monographpanel,breakable=false,colback=white,title={Why the hypotheses matter},#1}%
\newtcolorbox{sectionrecap}[1][]{monographpanel,breakable=false,colback=white,title={What we have established},#1}%
\newtcolorbox{warningbox}[1][]{monographpanel,breakable=false,colback=black!2,title={Scope of the argument},#1}%
\makeatother
\renewcommand{\KomorebiTitle}{Universal Residual Seeds}
\renewcommand{\KomorebiSubtitle}{Deformation forests, transport categories, and conditional system completion}
\renewcommand{\KomorebiSeries}{Core series X}
\renewcommand{\KomorebiKind}{Traditional monograph}
\renewcommand{\KomorebiShortTitle}{Paper X}
\renewcommand{\KomorebiTitleSize}{33}
\renewcommand{\KomorebiTitleLeading}{39}
\renewcommand{\KomorebiEdition}{Verification edition / 20 October 2026}
\KomorebiSetup

\title[Universal Residual Seeds]{Universal Residual Seeds: Deformation forests, transport categories, and conditional system completion}
\author{Komorebi P.}
\date{}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother
\makeatletter
\@ifundefined{color@ink}{}{\colorlet{ink}{black}}%
\@ifundefined{color@Ink}{}{\colorlet{Ink}{black}}%
\@ifundefined{color@Text}{}{\colorlet{Text}{black}}%
\@ifundefined{color@accent}{}{\colorlet{accent}{black}}%
\@ifundefined{color@Accent}{}{\colorlet{Accent}{black}}%
\@ifundefined{color@Navy}{}{\colorlet{Navy}{black}}%
\@ifundefined{color@Muted}{}{\colorlet{Muted}{black}}%
\@ifundefined{color@muted}{}{\colorlet{muted}{black}}%
\@ifundefined{color@MutedInk}{}{\colorlet{MutedInk}{black}}%
\@ifundefined{color@bodyink}{}{\colorlet{bodyink}{black}}%
\@ifundefined{color@bodyInk}{}{\colorlet{bodyInk}{black}}%
\@ifundefined{color@RCInk}{}{\colorlet{RCInk}{black}}%
\@ifundefined{color@RCPlum}{}{\colorlet{RCPlum}{black}}%
\@ifundefined{color@RCMulberry}{}{\colorlet{RCMulberry}{black}}%
\@ifundefined{color@TextInk}{}{\colorlet{TextInk}{black}}%
\@ifundefined{color@DeepBlue}{}{\colorlet{DeepBlue}{black}}%
\@ifundefined{color@PaperInk}{}{\colorlet{PaperInk}{black}}%
\@ifundefined{color@inkblack}{}{\colorlet{inkblack}{black}}%
\@ifundefined{color@Blue}{}{\colorlet{Blue}{black}}%
\@ifundefined{color@Teal}{}{\colorlet{Teal}{black}}%
\@ifundefined{color@Primary}{}{\colorlet{Primary}{black}}%
\@ifundefined{color@inktext}{}{\colorlet{inktext}{black}}%
\@ifundefined{color@Dark}{}{\colorlet{Dark}{black}}%
\@ifundefined{color@heading}{}{\colorlet{heading}{black}}%
\@ifundefined{color@textink}{}{\colorlet{textink}{black}}%
\@ifundefined{color@Ocean}{}{\colorlet{Ocean}{black}}%
\@ifundefined{color@BookInk}{}{\colorlet{BookInk}{black}}%
\@ifundefined{color@ColorText}{}{\colorlet{ColorText}{black}}%

\ifdefined\tcbset
\tcbset{monographpanel/.style={enhanced,breakable,sharp corners,boxrule=0pt,colback=white,colframe=white,coltext=black,coltitle=KMnavy,colbacktitle=white,borderline west={.6pt}{0pt}{KMrule},attach title to upper={.\enspace},fonttitle=\normalfont\scshape,left=6pt,right=0pt,top=0pt,bottom=0pt,before skip=6pt,after skip=6pt}}
\fi

\ifdefined\hypersetup\hypersetup{hidelinks,colorlinks=false,linkcolor=black,citecolor=black,urlcolor=black}\fi

\makeatother

\KMbegin
\expandafter\def\csname KMF/25/01_residual_seed_architecture.pdf\endcsname{1}%
\expandafter\def\csname KMP/25/01_residual_seed_architecture.pdf\endcsname{1}
\expandafter\def\csname KMF/25/02_residual_digit_forest.pdf\endcsname{2}%
\expandafter\def\csname KMP/25/02_residual_digit_forest.pdf\endcsname{2}
\expandafter\def\csname KMF/25/03_no_crossing_branches.pdf\endcsname{3}%
\expandafter\def\csname KMP/25/03_no_crossing_branches.pdf\endcsname{3}
\expandafter\def\csname KMF/25/04_inverse_limit_digits.pdf\endcsname{4}%
\expandafter\def\csname KMP/25/04_inverse_limit_digits.pdf\endcsname{4}
\expandafter\def\csname KMF/25/05_dyadic_delayed_separation.pdf\endcsname{5}%
\expandafter\def\csname KMP/25/05_dyadic_delayed_separation.pdf\endcsname{5}
\expandafter\def\csname KMF/25/06_smooth_singular_counts.pdf\endcsname{6}%
\expandafter\def\csname KMP/25/06_smooth_singular_counts.pdf\endcsname{6}
\expandafter\def\csname KMF/25/07_weighted_formal_chart.pdf\endcsname{7}%
\expandafter\def\csname KMP/25/07_weighted_formal_chart.pdf\endcsname{7}
\expandafter\def\csname KMF/25/08_fractional_seed_dimension.pdf\endcsname{8}%
\expandafter\def\csname KMP/25/08_fractional_seed_dimension.pdf\endcsname{8}
\expandafter\def\csname KMF/25/09_directed_transport_graph.pdf\endcsname{9}%
\expandafter\def\csname KMP/25/09_directed_transport_graph.pdf\endcsname{9}
\expandafter\def\csname KMF/25/10_source_scc_condensation.pdf\endcsname{10}%
\expandafter\def\csname KMP/25/10_source_scc_condensation.pdf\endcsname{10}
\expandafter\def\csname KMF/25/11_tangent_obstruction_packets.pdf\endcsname{11}%
\expandafter\def\csname KMP/25/11_tangent_obstruction_packets.pdf\endcsname{11}
\expandafter\def\csname KMF/25/12_companion_forest_occupancy.pdf\endcsname{12}%
\expandafter\def\csname KMP/25/12_companion_forest_occupancy.pdf\endcsname{12}
\expandafter\def\csname KMF/25/13_common_system_spine.pdf\endcsname{13}%
\expandafter\def\csname KMP/25/13_common_system_spine.pdf\endcsname{13}
\expandafter\def\csname KMF/25/14_frobenius_separator_matrix.pdf\endcsname{14}%
\expandafter\def\csname KMP/25/14_frobenius_separator_matrix.pdf\endcsname{14}
\expandafter\def\csname KMF/25/15_finite_occupancy_ranks.pdf\endcsname{15}%
\expandafter\def\csname KMP/25/15_finite_occupancy_ranks.pdf\endcsname{15}
\expandafter\def\csname KMF/25/16_proof_status.pdf\endcsname{16}%
\expandafter\def\csname KMP/25/16_proof_status.pdf\endcsname{16}
\expandafter\def\csname KMF/25/figures/01_residual_seed_architecture.pdf\endcsname{1}%
\expandafter\def\csname KMP/25/figures/01_residual_seed_architecture.pdf\endcsname{1}
\expandafter\def\csname KMF/25/figures/02_residual_digit_forest.pdf\endcsname{2}%
\expandafter\def\csname KMP/25/figures/02_residual_digit_forest.pdf\endcsname{2}
\expandafter\def\csname KMF/25/figures/03_no_crossing_branches.pdf\endcsname{3}%
\expandafter\def\csname KMP/25/figures/03_no_crossing_branches.pdf\endcsname{3}
\expandafter\def\csname KMF/25/figures/04_inverse_limit_digits.pdf\endcsname{4}%
\expandafter\def\csname KMP/25/figures/04_inverse_limit_digits.pdf\endcsname{4}
\expandafter\def\csname KMF/25/figures/05_dyadic_delayed_separation.pdf\endcsname{5}%
\expandafter\def\csname KMP/25/figures/05_dyadic_delayed_separation.pdf\endcsname{5}
\expandafter\def\csname KMF/25/figures/06_smooth_singular_counts.pdf\endcsname{6}%
\expandafter\def\csname KMP/25/figures/06_smooth_singular_counts.pdf\endcsname{6}
\expandafter\def\csname KMF/25/figures/07_weighted_formal_chart.pdf\endcsname{7}%
\expandafter\def\csname KMP/25/figures/07_weighted_formal_chart.pdf\endcsname{7}
\expandafter\def\csname KMF/25/figures/08_fractional_seed_dimension.pdf\endcsname{8}%
\expandafter\def\csname KMP/25/figures/08_fractional_seed_dimension.pdf\endcsname{8}
\expandafter\def\csname KMF/25/figures/09_directed_transport_graph.pdf\endcsname{9}%
\expandafter\def\csname KMP/25/figures/09_directed_transport_graph.pdf\endcsname{9}
\expandafter\def\csname KMF/25/figures/10_source_scc_condensation.pdf\endcsname{10}%
\expandafter\def\csname KMP/25/figures/10_source_scc_condensation.pdf\endcsname{10}
\expandafter\def\csname KMF/25/figures/11_tangent_obstruction_packets.pdf\endcsname{11}%
\expandafter\def\csname KMP/25/figures/11_tangent_obstruction_packets.pdf\endcsname{11}
\expandafter\def\csname KMF/25/figures/12_companion_forest_occupancy.pdf\endcsname{12}%
\expandafter\def\csname KMP/25/figures/12_companion_forest_occupancy.pdf\endcsname{12}
\expandafter\def\csname KMF/25/figures/13_common_system_spine.pdf\endcsname{13}%
\expandafter\def\csname KMP/25/figures/13_common_system_spine.pdf\endcsname{13}
\expandafter\def\csname KMF/25/figures/14_frobenius_separator_matrix.pdf\endcsname{14}%
\expandafter\def\csname KMP/25/figures/14_frobenius_separator_matrix.pdf\endcsname{14}
\expandafter\def\csname KMF/25/figures/15_finite_occupancy_ranks.pdf\endcsname{15}%
\expandafter\def\csname KMP/25/figures/15_finite_occupancy_ranks.pdf\endcsname{15}
\expandafter\def\csname KMF/25/figures/16_proof_status.pdf\endcsname{16}%
\expandafter\def\csname KMP/25/figures/16_proof_status.pdf\endcsname{16}
\let\KMOriginalGraphics\includegraphics
\DeclareDocumentCommand{\KMchaptergraphic}{O{}m}{%
  \ifcsname KMF/25/#2\endcsname
    \typeout{KMF:25:\csname KMF/25/#2\endcsname}%
    \csname KMpacked/fig25-\csname KMF/25/#2\endcsname\endcsname{#1}%
  \else
    \PackageError{Volume}{Unknown graphic #2 in work 25}{Check the figure map.}%
  \fi
}

\KMflexfloats

\hypersetup{pageanchor=true}
\setcounter{part}{\csname KMbackstate25part\endcsname}
\setcounter{chapter}{\csname KMbackstate25chapter\endcsname}
\setcounter{section}{\csname KMbackstate25section\endcsname}
\setcounter{subsection}{\csname KMbackstate25subsection\endcsname}
\setcounter{subsubsection}{\csname KMbackstate25subsubsection\endcsname}
\setcounter{equation}{\csname KMbackstate25equation\endcsname}
\setcounter{figure}{\csname KMbackstate25figure\endcsname}
\setcounter{table}{\csname KMbackstate25table\endcsname}
\setcounter{footnote}{\csname KMbackstate25footnote\endcsname}
\setcounter{tocdepth}{\csname KMbackstate25tocdepth\endcsname}
\setcounter{secnumdepth}{\csname KMbackstate25secnumdepth\endcsname}
\setcounter{theorem}{\csname KMbackstate25theorem\endcsname}
\KMstartapp{\pdfbookmark[1]{Appendices to Chapter 25}{kmappgroup25}We specify the algorithms and their reproducibility limits before returning to the conditional construction.}
\appendix\KMletterheads
\begingroup\def\KMnumber{A25}
\KMindex{Appendix contents}{k}
\endgroup

\section{Algorithms implemented in the companion package}\label{app:25:A}

\subsection{Residual towers}

The residual module partitions coordinates modulo \(p\), verifies compatibility
\[
x_{m+1}\equiv x_m\pmod{p^m},
\]
and reconstructs the digit \(a_{m-1}\) by
\[
a_{m-1}=\left\lfloor\frac{x_m}{p^{m-1}}\right\rfloor\pmod p.
\]

For canonical representatives $0\le x_m<p^m$, set $x_0=0$. Compatibility also gives
$a_{m-1}=(x_m-x_{m-1})/p^{m-1}\in\{0,\ldots,p-1\}$.
The floor in the first formula is essential. For example, the compatible
base-five residues $4,19$ give the second digit $3$, not the rational number $19/5$.
The executable companion already uses integer floor division. This edition
corrects the displayed algorithm, not the implementation.

\subsection{Transport condensation}

The transport module computes strongly connected components by two depth-first passes, forms the condensation graph, finds all source components, and selects one representative from each.  A brute-force subset search is included only as an independent finite certificate.

\subsection{Companion forests}

For an integral polynomial \(f\), the finite root forest is obtained by exact enumeration of
\[
f(x)\equiv0\pmod{p^m}
\]
and by connecting a child \(x_{m+1}\) to its reduction modulo \(p^m\).  This is intended for small exact examples, not large deformation rings.

\subsection{Cohomology packets}

Modular Gaussian elimination computes the ranks of the differentials.  For
\[
C^{i-1}\xrightarrow{d_{i-1}}C^i\xrightarrow{d_i}C^{i+1},
\]
the finite dimension is evaluated as
\[
\dim H^i
=
\dim C^i-\rank d_i-\rank d_{i-1}.
\]
Packet subcomplexes are computed separately and checked against the total.

\subsection{Finite occupancy}

For each commuting semisimple operator, a Lagrange polynomial constructs the exact spectral idempotent.  Their product gives the joint packet projector.  Symbolic rational arithmetic verifies idempotence and the equality of trace and rank.

\section{Reproducibility boundary}\label{app:25:B}

The companion code is a finite certificate library.  It does not construct universal Galois deformation rings, compute general continuous group cohomology, prove representability, discover compatible systems, or evaluate automorphic trace formulas.  Those are mathematical inputs or later existence problems.  The release is designed to make every finite example and every displayed count independently reproducible without confusing computation with proof.

\section*{Hypotheses of the earlier argument}
Here we establish the cyclotomic case of Claim~9.1. The extension to the amended statements of Claims~9.1, 9.2 and~11.1 uses the hypotheses of the completion and occupancy criteria in Appendix~\ref{w25:sec:conditional-final}.

\paragraph{Consequences and limitations.}
The smooth formal-model classification gives the finite point count, integral digit streams and rational seed zeta identity. We assume the representing-ring algebra isomorphism. The counts alone imply neither smoothness nor Galois representability. We classify every local map and prove locality and continuity for the maximal-ideal-adic topology separately. Changing representatives of the parameters introduces no extra maps.

Block 27 removes the finite-number-field restriction and Frobenius-choice attachment gaps, while general prescribed-conjugacy prime coverage remains unproved. Exact finite occupancy follows. Claims 8.2 and 11.2 are complete at their conditional source scope, with arithmetic application premises still unproved in general. Claim 11.2 retains every residual level, every higher depth, and every required supplied packet; it does not prove their nonemptiness or positive trace unconditionally. Claims 9.1, 9.2, and 11.1 retain the gaps recorded for that earlier formulation. Block 25 proves the general system-to-member bridge under overlap density and the full finite cyclotomic arithmetic separation case, with actual unramified Frobenius primes supplied. General absolute-Galois Frobenius coverage remains unfinished. Blocks 21--22 identify one actual quadratic arithmetic packet with its coordinate-ring points and prove its conditional finite-depth completion with actual simultaneous local-triviality conditions. The \(p\)-adic criterion is proved at every arithmetic prime. The packet characters are trivial on actual valuation inertia at odd primes; identification of its decomposition group with the full local Galois group remains open here, and ramification at two is not proved. These results do not identify every packet in the common arithmetic spine or attach Hodge--Tate and Weil--Deligne invariants. General nilpotent logarithmic recovery holds under its stated sample hypotheses. Universal occupancy and natural finite seed rank remain conjectures.

\paragraph{Finite-group comparison with precision loss (Block 17).}
Let $R$ be a commutative domain, $\Gamma$ a finite group, and $\rho,\tau$
actual integral matrix representations. Suppose $a=|\Gamma|\ne0$ in $R$ and
$a\mid\pi^e$. An equivariant matrix modulo $(\pi)^{e+k}$ lifts to an
integral equivariant matrix with the prescribed reduction modulo $(\pi)^k$.
Indeed, lift its entries to $A$ and form
\[
S=\sum_{g\in\Gamma}\rho(g)A\tau(g^{-1}).
\]
The finite equations imply $S-aA=\pi^{e+k}E$ with $E$ integral. Choose $b$
with $\pi^e=ab$ and put $P=A+b\pi^kE$. Then $aP=S$, so cancellation of
$a\ne0$ proves equivariance. Over a local ring, if $\pi$ is a nonunit,
$k>0$ and the supplied comparison is invertible, $P$ is an integral unit.
Neither completeness nor a finite residue field is needed for this step.

For a DVR, $e=v_\pi(|\Gamma|)$ is derived from the actual group order.
The single precision $e+1$, independent of rank, detects integral
isomorphism. It makes reduction injective on integral isomorphism classes,
and finite coefficient quotients give finitely many integral classes in
fixed rank. We prove a form of classical finite-group rigidity
(Maranda, 1953, Theorem~2), with an explicit proof of the comparison's
precision loss.

For complete local coefficients with finite quotients, downward-compatible
allowed representations occupied at every precision, and the required
finite-group type at depth $e+1$, reconstruction followed by this comparison
produces the required integral representation. Continuity is proved for a
finite discrete source and for pullback through a fixed continuous map to
that source. Occupancy at only one precision is insufficient. The result
lifts comparisons between actual integral representations; it does not lift
arbitrary quotient representations or supply the missing arithmetic packet
interpretation.

For $C_2$ over $\mathbb Z_2$, take
\[
\tau(g)=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\qquad
\rho(g)=\begin{pmatrix}1&2\\0&-1\end{pmatrix},\qquad
A=\begin{pmatrix}1&1\\0&1\end{pmatrix}.
\]
The matrix $A$ intertwines modulo $4$ and its average is
$P=\left(\begin{smallmatrix}1&-1\\0&1\end{smallmatrix}\right)$.
No exact intertwiner can retain $A$ modulo $4$, although $P$ retains it
modulo $2$. The actual trivial and sign representations also agree modulo
$2$ but are not integrally isomorphic. These checked examples show why
residual-only detection and full preservation of the input precision cannot
be asserted here.

\paragraph{Lifting a summand inside a supplied finite-group carrier (Block 18).}
Let $R$ be a commutative integral domain complete and separated for the
$(\pi)$-adic filtration. Let $\Gamma$ be a finite group, and let
$\rho:\Gamma\to\mathrm{GL}_n(R)$ be an actual integral representation.
Assume that $a=|\Gamma|\ne0$ in $R$ and $a\mid\pi^e$. For $k>0$, suppose
\[
\bar E\in M_n\bigl(R/(\pi)^{e+k}\bigr),\qquad
\bar E^2=\bar E,\qquad
\bar\rho(g)\bar E=\bar E\bar\rho(g)\quad(g\in\Gamma).
\]
There is an actual integral matrix $E$ satisfying
\[
E^2=E,\qquad \rho(g)E=E\rho(g),\qquad
E\bmod(\pi)^k=\bar E\bmod(\pi)^k.
\]
No integral summand or coherent family of quotient projectors is assumed.
No local-ring assumption or finiteness of the residue field is needed.

To prove this, apply the preceding averaging correction with both
representations equal to $\rho$. This produces an exact equivariant matrix
$A$ with the prescribed reduction at depth $k$, so that
$A^2-A\in(\pi)^kM_n(R)$. Averaging alone need not preserve idempotence.
Use the integral polynomial
\[
f(A)=3A^2-2A^3.
\]
The identities
\[
f(A)-A=(1-2A)(A^2-A),\qquad
f(A)^2-f(A)=(A^2-A)^2(4A^2-4A-3)
\]
show that successive corrections preserve the retained reduction and improve
the idempotence defect. In these formulas scalar constants denote scalar
matrices. Our proof gives at least one additional ideal digit at
each step, constructs the resulting compatible family of finite-level matrices, and uses
completeness and separatedness to recover $E$. Every matrix commuting with
$A$ commutes with $E$. There is no division by $2$, so the correction also
works in residue characteristic $2$.

The actual submodules $U=\operatorname{im}E$ and $W=\ker E$ are invariant,
and addition gives an equivariant isomorphism
\[
U\oplus W\simeq R^n.
\]
The inclusion $i:U\hookrightarrow R^n$ and retraction $r(v)=Ev$ are
constructed as linear maps and satisfy $ri=1_U$ and $ir=E$. Their
equivariance is proved. Coordinatewise reduction maps $U$ onto
$\operatorname{im}(\bar E\bmod(\pi)^k)$ and maps $W$ onto
$\ker(\bar E\bmod(\pi)^k)$. Both equalities are surjectivity statements
onto the actual submodules over the finite-level quotient, not merely containment. The same
projector defines a summand after pullback through any group homomorphism
to $\Gamma$.

For $R=\mathbb Z_2$ and the sign carrier
$\rho(s)=\operatorname{diag}(1,-1)$, the projector
\[
\bar E=\begin{pmatrix}1&2\\0&0\end{pmatrix}\pmod4
\]
is equivariant and the theorem constructs a nonzero proper equivariant
projector retaining its reduction modulo $2$. No exact equivariant
endomorphism retains this prescribed matrix modulo $4$. At the insufficient
input depth $1$, the projector
$\left(\begin{smallmatrix}1&1\\0&0\end{smallmatrix}\right)\pmod2$
has no exact equivariant lift retaining its reduction. These are statements
about the supplied carrier and prescribed projectors, not about nonexistence
of all integral summands.

This block constructs one summand and its complement inside a supplied
finite-group carrier. It advances the carrier step in Claim 9.2. It does
not identify the intended arithmetic packets, construct the arithmetic
Weil--Deligne attachment, establish the Hodge--Tate comparisons, or prove
universal occupancy.

\paragraph{Simultaneous projector-family lifting and rigidity (Block 19).}
Keep the complete domain, supplied finite-group carrier and group-order
hypotheses of Block 18. Let $J$ be any finite label set and $k>0$. Suppose
$(\bar E_i)_{i\in J}$ is a complete orthogonal family of equivariant
idempotents modulo $(\pi)^{e+k}$. There exists an integral equivariant
family $(E_i)_{i\in J}$ satisfying
\[
E_i^2=E_i,\qquad E_iE_j=0\ (i\ne j),\qquad
\sum_{i\in J}E_i=1,\qquad
E_i\bmod(\pi)^k=\bar E_i\bmod(\pi)^k.
\]
The loss is at most $e$, independent of $|J|$ and the ambient matrix rank.
There is no local-ring or finite-residue-field hypothesis for existence.
The theorem also treats empty label sets whenever their input
equations can hold.

Average every supplied matrix once. Inductively let $C$ be the complement
of the previously lifted projectors and correct the next averaged matrix
inside the corner defined by $C$. The integral polynomial correction
preserves the retained reduction and commutation with $C$ and the carrier.
Multiplication by $C$ gives the required supported projector. This consumes
no further precision. Once every label has been lifted, the complementary
idempotent reduces to zero at positive depth. Adic separatedness forces it
to vanish, proving the sum-to-identity equation.

The actual invariant images $U_i=\operatorname{im}E_i$ give an equivariant
linear isomorphism
\[
\bigoplus_{i\in J}U_i\simeq R^n,
\qquad (v_i)_i\longmapsto\sum_i v_i,
\qquad v\longmapsto(E_iv)_i.
\]
We represent the finite direct sum by the finite product of the image
submodules. The existing coordinatewise reduction theorem maps every
$U_i$ onto the corresponding reduced projector image. No chosen bases or
unproved freeness of the images are used.

For rigidity alone, let $R$ be a commutative local ring, let $\pi$ be a
nonunit, and let $E,F$ be complete equivariant families on the same carrier
with $E_i\equiv F_i\pmod{(\pi)^k}$ for every label and $k>0$. Then
\[
U=\sum_{i\in J}F_iE_i,\qquad
U\equiv1\pmod{(\pi)^k},\qquad UE_i=F_iU.
\]
Reduction reflects invertibility in this setting, so $U$ is an integral
unit and $UE_iU^{-1}=F_i$. It commutes with the carrier and induces actual
equivariant isomorphisms $\operatorname{im}E_i\simeq\operatorname{im}F_i$.
This rigidity theorem requires neither a finite acting group, a domain,
nor completeness. More generally a unit-reflecting coefficient map suffices.
The combined result proves existence and uniqueness up to this labeled
conjugacy; exact uniqueness of the matrices is false.

For the continuous $\mathbb Z_2$ carrier
$\rho(s)=\operatorname{diag}(1,-1,1)$, conjugate the three coordinate
projectors by $1+2e_{01}$ and reduce modulo $4$. They form a complete
equivariant family. The general theorem constructs three nonzero integral
summands retaining this family modulo $2$. No exact equivariant family
retains the whole prescribed family modulo $4$. Separate checked examples
show that independent equivariant idempotent lifts can lose orthogonality,
and that distinct complete families with the same reduction can be related
by the asserted identity-congruent conjugacy.

Block 19 completes this finite-group projector-family step. The actual
arithmetic packets, Galois-to-Weil--Deligne attachment, coefficient and
Hodge--Tate/period comparisons, and arithmetic Frobenius coverage remain
outside this result. Universal occupancy remains conjectural.

\paragraph{General finite logarithmic recovery (Block 20).}
Let $A$ be a rational algebra, without any commutativity assumption on $A$.
For a unipotent element $U$ and a positive integer $d$ satisfying
$(U-1)^d=0$, put
\[
L_d(U)=\sum_{j=1}^{d-1}\frac{(-1)^{j+1}}{j}(U-1)^j.
\]
The value is independent of the chosen annihilating exponent. The finite
logarithm and the nilpotent exponential satisfy
\[
L(\exp N)=N,\qquad \exp(L(U))=U.
\]
Both maps preserve every annihilating exponent, and hence preserve the
exact nilpotency class of $N$ and $\exp(N)-1$, or of $U-1$ and $L(U)$.
The zero-index term has coefficient zero, so we may start the sum at one. The identities include the zero algebra and exponent zero.

The proof evaluates Mathlib's formal power-series inverse identities at
constant nilpotent series. Such evaluation is exactly a finite polynomial.
For an arbitrary noncommutative ambient algebra, perform the calculation
inside the commutative subalgebra generated by the element and then apply
its inclusion. No analytic convergence or topology is assumed. The
finite logarithm commutes with ring homomorphisms between rational algebras.

Let $K$ be a characteristic-zero field and $N$ an endomorphism with
$N^d=0$. For $t\ne0$ the actual recovery formula is
\[
N=\frac1t\sum_{j=1}^{d-1}\frac{(-1)^{j+1}}{j}
       \bigl(\exp(tN)-1\bigr)^j.
\]
All coefficients lie in $K$. The vector spaces need not be finite
dimensional, but nilpotence still means that some finite power of the
whole operator is zero. A linear map intertwines two nilpotent operators exactly
when it intertwines their exponential samples at a common nonzero
parameter. Also
\[
\ker\bigl(\exp(tN)-1\bigr)=\ker N.
\]

For supplied covariance data and the twisted cocycle of Block 13, let
$\rho_D(g)=\exp(t(g)N_D)r_D(g)$. If a common element $u$ satisfies
$r_D(u)=r_E(u)=1$ and $t(u)\ne0$, every intertwiner of $\rho_D$ and
$\rho_E$ recovers both the original $r$-intertwiner and the $N$-intertwiner.
There is no cubic nilpotence restriction. This recovers equivariant
projectors for both original components. Reconstructed-action isomorphisms
induce actual isomorphisms of the inertia-fixed monodromy kernels. Their local characteristic polynomials
agree under the existing finite-dimensional and normal-subgroup hypotheses.

For actual finite original inertia images the common kernel sample is
derived. Suppose $u\in H$ satisfies $\nu(u)=1$ and $t(u)\ne0$ and both
$r_D(H)$ and $r_E(H)$ are finite. Their sampled actions have positive
finite orders $a,b$. At $u^{ab}$ both original actions are trivial, and
\[
t(u^{ab})=(ab)t(u)\ne0
\]
by the cocycle identity and characteristic zero. Thus the same full
intertwiner equivalence holds using the actual finite-image hypotheses,
without a separately supplied common trivial-action sample. The initial
nonzero cocycle sample and the arithmetic interpretation of the data
remain requirements.

Actual affine representations with monodromy chains of every finite
length invoke these theorems. In particular a length-six example has
$N^5\ne0$ and $N^6=0$ and is recovered from its actual reconstructed action.
The length-four example still defeats the old quadratic logarithm, while
the full finite logarithm recovers it.

The sample hypotheses retain substantive content. A zero parameter loses
$N$. For unrestricted supplied algebraic data, one can also absorb
$\exp(tN)$ into $r$ and set the new monodromy to zero; the reconstructed
representation is unchanged. The absorbed original action fails the
required trivial-action sample condition. This is a counterexample in the
algebraic datum class, not a failure of uniqueness of arithmetic
Weil--Deligne attachment with finite original inertia action.

Block 20 removes the general logarithmic-extraction gap from the local
algebraic comparison. It does not construct the actual arithmetic
attachment, identify every intended packet, prove the coefficient and
Hodge--Tate/period comparisons, or prove arithmetic Frobenius coverage.

\paragraph{Interpreted quadratic arithmetic completion (Block 21).}
Fix the continuous quotient
\[
q:G_{\Q}\longrightarrow C_2
\]
obtained by the action on a chosen square root $i$ of $-1$ in the algebraic
closure. Its surjectivity and the equivalence
\[
q(\sigma)=1\quad\Longleftrightarrow\quad\sigma(i)=i
\]
are proved using the existing actual quadratic Galois construction.
For a commutative ring $B$, define the arithmetic packet
\[
\mathcal P_q(B)=
\{\chi:G_{\Q}\longrightarrow B^\times\mid\ker q\subseteq\ker\chi\},
\]
where the maps are group homomorphisms. Unique descent through the actual
surjective map $q$ is derived, rather than supplied. Every member has finite
image and is continuous for the coefficient topology, since its descent
has the finite discrete domain $C_2$.

Let $R$ be any commutative ring and $B$ any commutative $R$-algebra. The
coordinate ring $A_R=R[X]/(X^2-1)$ represents precisely this specified
packet:
\[
\Hom_{R\text{-alg}}(A_R,B)
\simeq\{x\in B:x^2=1\}
\simeq\Hom(C_2,B^\times)
\simeq\mathcal P_q(B).
\]
The first map evaluates the coordinate. Its inverse is the quotient
universal property. A root is a unit with itself as inverse and determines
a character by its value on the generator of $C_2$. Finally pull back
along $q$. All inverse identities and naturality under coefficient
homomorphisms are proved. In particular, the point reductions and actual
arithmetic character reductions coincide. There is no invertibility-of-two,
reducedness or nontriviality hypothesis on $B$. No smoothness or
\'{e}taleness statement at two is used or asserted.

Let $I\subseteq R$ and suppose that $R$ is $I$-adically complete. Using
the reconstruction of ring maps on the quadratic coordinate ring, we obtain

\[
\mathcal P_q(R)\simeq\varprojlim_{m\ge0}\mathcal P_q(R/I^m).
\]
The zero-precision quotient is included only for the formal indexing.
The inverse constructs an actual arithmetic character, with exactly the
prescribed reductions. It is unique, and its continuity is derived from
its factorization through the same finite quotient.

There is also a completion theorem without chosen compatible characters.
Suppose that $R/I^m$ is finite for every $m\ge1$, and that
$C_m\subseteq\mathcal P_q(R/I^m)$ are allowed subsets such that every
reduction of an allowed member is allowed. Then
\[
\begin{split}
&\exists\chi\in\mathcal P_q(R),\quad
  \chi\text{ is continuous and }\chi\bmod I^m\in C_m
  \text{ for all }m\ge1\\
&\hspace{3em}\Longleftrightarrow\quad
  C_m\ne\varnothing\text{ for all }m\ge1.
\end{split}
\]
The root interpretation makes the allowed finite levels genuinely finite.
Finite-branch compactness chooses the compatible roots, and the ring
reconstruction gives their integral root. Naturality turns this into the
required arithmetic character. Surjectivity of transitions and individual
liftability of every finite node are not assumed. The root-level theorem
needs only the allowed root subsets to be finite.

For $R=\Z_2$, we derive finiteness of all positive maximal-ideal
quotients and applies this completion theorem. Since $\Z_2$ is a domain,
its only roots of $X^2-1$ are $1$ and $-1$. Thus the integral packet has
exactly two distinct characters: the trivial character and the sign
character describing the action on $i$. They have the same reduction
modulo two and distinct reductions modulo four.

The distinction between finite occupancy and continuation is witnessed
by an actual finite arithmetic character. The roots modulo eight are
$1,3,5,7$. The root $3$ defines a member of
$\mathcal P_q(\Z/8\Z)$, but no member of
$\mathcal P_q(\Z/16\Z)$ reduces to it. Indeed the only scalar lifts of
$3$ are $3$ and $11$, and both square to $9$ modulo sixteen. We also classify all roots modulo sixteen and determine which reductions have children. Consequently a nonempty finite node need not lie on an

infinite branch, even in this explicitly interpreted arithmetic packet.

Block 21 completes this restricted arithmetic interpretation and its
conditional completion. The packet is defined by one fixed quotient; it
is not the collection of all quadratic characters of $G_{\Q}$. No local
ramification criterion, Hodge--Tate weight, Weil--Deligne attachment, or
cross-coefficient local invariant was established by Block 21. The full
manuscript still requires its remaining packet identifications and
arithmetic comparisons. Universal positive occupancy remains conjectural.

\paragraph{Actual quadratic local conditions and completion (Block 22).}
Continue with the fixed packet $\mathcal P_q$ above. For a
characteristic-zero field $K$, let
\[
j_K:G_K\longrightarrow G_{\Q}
\]
be the actual field-induced homomorphism between absolute Galois groups.
It includes a chosen embedding of algebraic closures. Let $i_K$ be the
image of the chosen square root $i$ under that embedding. We prove
compatibility with the Galois actions and hence
\[
(q\circ j_K)(\sigma)=1
\quad\Longleftrightarrow\quad \sigma(i_K)=i_K.
\]
The fixed-field theorem for the algebraic closure then gives
\[
q\circ j_K=1
\quad\Longleftrightarrow\quad
\exists x\in K,\ x^2=-1.
\]
If no such root exists, the local quotient is surjective onto $C_2$.
These are statements about the actual local Galois map, not a supplied
arithmetic interpretation of a scalar label.

For every commutative coefficient ring $B$ and $\chi\in\mathcal P_q(B)$,
define $\chi_K=\chi\circ j_K$. The local character is continuous and
commutes with coefficient change. The precise local admissibility
condition is
\[
\operatorname{LocallyTrivial}_K(\chi)
\quad\Longleftrightarrow\quad \chi_K=1.
\]
Descent through the fixed quadratic quotient proves
\[
\operatorname{LocallyTrivial}_K(\chi)
\quad\Longleftrightarrow\quad
\bigl(\exists x\in K,\ x^2=-1\bigr)\ \lor\ \chi=1.
\]
No reducedness, characteristic-zero or domain hypothesis is imposed on
$B$. In particular, the formula applies to the finite coefficient
quotients used in completion.

The \(p\)-adic square-root criterion is proved for every prime:
\[
\bigl(\exists x\in\Q_p,\ x^2=-1\bigr)
\quad\Longleftrightarrow\quad p\equiv1\pmod4.
\]
A root satisfies $\lvert x\rvert_p^2=1$ and is therefore integral.
Reduction modulo three rules out a root in $\Q_3$, and reduction modulo
four rules out a root in $\Q_2$. At an odd prime, any residue root of
$X^2+1$ has nonzero derivative and lifts by the pinned Mathlib Hensel
theorem. The finite-field square criterion then gives the stated
congruence. An explicit Hensel application at the residue root $2$ modulo $5$ supplies
a root in $\Z_5$. Consequently
\[
\boxed{
\operatorname{LocallyTrivial}_{\Q_p}(\chi)
\quad\Longleftrightarrow\quad p\equiv1\pmod4\ \lor\ \chi=1.
}
\]
The arithmetic prime $p$ is independent of the coefficient prime. For
the two integral $\Z_2$-valued characters, the sign character is locally
trivial exactly at primes congruent to one modulo four. Both distinct
global characters are locally trivial at five, while the sign character
is nontrivial on the full local Galois groups at three and two.

The inertia theorem uses actual residue actions. For a valuation subring
$A$ of an extension field $L/K$, let $D_A$ be its decomposition subgroup
in $\operatorname{Aut}_K(L)$ and put
\[
I_A=\ker\bigl(D_A\longrightarrow\operatorname{Aut}(k_A)\bigr),
\]
where $k_A$ is the residue field. If $2$ is a unit in $A$, every member
of $I_A$ fixes every $y\in L$ with $y^2=-1$. Indeed $y^{-1}=-y$, so
$y$ belongs to $A$ and is a unit there. An automorphism sends $y$ to
$y$ or $-y$. Their residues are distinct because $2$ and $y$ are units,
whereas inertia fixes residues. The second possibility is excluded.

For every prime $p$, we construct a valuation subring
$A\subseteq\overline{\Q_p}$ containing the integral image of $\Z_p$
such that the induced map $\Z_p\to A$ is local. For odd $p$, two is
a unit. The preceding argument applies to every valuation subring
containing that integral image, and hence every member of
$\mathcal P_q(B)$ is trivial on its inertia subgroup after actual local
restriction. The existence theorem supplies a locally dominating choice,
so this assertion is not vacuous.

This inertia is the actual residue-action kernel inside $D_A$. No equality
$D_A=G_{\Q_p}$ is established in this block. Nor is ramification at two
proved: the nontrivial full local character there is a separate result.
At three the $\Z_2$-valued sign character is nontrivial on the full local
Galois group but trivial on every inertia subgroup covered by the theorem.
Thus local triviality and the stated inertia triviality are distinguished
by checked arithmetic examples.

The local conditions survive coefficient completion by a proved theorem.
For an $I$-adically separated commutative ring $R$,
\[
\operatorname{LocallyTrivial}_K(\chi)
\quad\Longleftrightarrow\quad
\operatorname{LocallyTrivial}_K(\chi\bmod I^m)
\text{ for every }m\ge1.
\]
If $-1$ has a square root in $K$, every packet member satisfies the
condition. Otherwise the condition says that the character is globally
trivial, and separatedness detects that equality through all reductions.
This proves the closure statement for the independently defined arithmetic
property.

Suppose now that $R$ is $I$-adically complete and that every positive
quotient $R/I^m$ is finite. Let $C_m\subseteq\mathcal P_q(R/I^m)$ be
allowed subsets preserved by reduction, and let $(p_s)_{s\in S}$ be any
indexed family of arithmetic primes. The index set $S$ need not be finite.
We prove the simultaneous arithmetic completion criterion
\[
\begin{split}
&\exists\chi\in\mathcal P_q(R),\quad
 \chi\text{ continuous},\quad
 \chi\bmod I^m\in C_m\ (m\ge1),\quad
 \chi_{\Q_{p_s}}=1\ (s\in S)\\
&\quad\Longleftrightarrow\quad
 \forall m\ge1,\ \exists\psi\in C_m,\quad
 \forall s\in S,\ p_s\equiv1\pmod4\ \lor\ \psi=1.
\end{split}
\]
The constructed character also satisfies every odd-prime valuation-inertia
condition stated above. Finite-branch compactness selects all finite
characters together; no coherent branch or surjective transition maps
are assumed. The new local-closure implication is proved, not supplied.
Every-level occupancy remains a substantive hypothesis. One nonsplit
selected prime forces the completed global character to be trivial.

For the integral dyadic packet, a single detecting precision is also
proved: reduction modulo four detects local triviality uniformly in the
arithmetic prime. Modulo two does not suffice. The sign character is
nontrivial locally at three, while its reduction modulo two is trivial.
This is a coefficient-depth failure, distinct from splitting of the
arithmetic field.

Block 22 finishes this actual local admissibility and completion step for
the fixed quadratic packet. It does not identify all packets in the
manuscript's common arithmetic spine, attach Weil--Deligne objects, or
prove coefficient and Hodge--Tate/period comparisons. The decomposition
and full local Galois group identification remains a separate inertia
obligation, and ramification at two is not claimed.

Universal occupancy and natural finite seed rank remain conjectures.

%
\par

\section{Retained residue-counting continuation}\label{app:25:C}
\label{w25:sec:historical-residue-continuation}
We give the residue argument under its earlier hypotheses. Section~\ref{w25:sec:conditional-final} supplies the later amended conditional completion. The counting formulas, hypotheses and remaining norm-image obligations below are preserved.
\providecommand{\OO}{\mathcal O}
\providecommand{\ZZ}{\mathbb Z}
\providecommand{\RR}{\mathbb R}
\providecommand{\CC}{\mathbb C}
\providecommand{\NN}{\mathbb N}
\providecommand{\Cl}{\operatorname{Cl}}
\providecommand{\Nm}{\operatorname N}
\providecommand{\vol}{\operatorname{vol}}
\providecommand{\covol}{\operatorname{covol}}
\providecommand{\absn}[1]{\lvert #1\rvert}

\paragraph{Scope and notation.}
Let $K$ be a number field of degree $d\geq1$, with ring of integers
$\OO=\OO_K$. Write $\Nm I=\#(\OO/I)$ for the absolute norm of a nonzero
integral ideal and $n(x)=\Nm_{K/\mathbb Q}(x)\in\ZZ$ for $x\in\OO$.
Thus $\Nm(x)=\absn{n(x)}$. Let $\iota$ be the mixed embedding in its
Euclidean coordinates, $L(J)=\iota(J)$, and $D$ the actual unit-norm
fundamental cone used in the preceding counting block. Its norm function
scales by $t^d$ under a positive real dilation $t$.

\paragraph{Actual additive residues.}
Fix nonzero integral ideals $M\subseteq J$, and put $q=[J:M]=\#(J/M)$.
The formal quotient of ideal lattices is identified with the additive
congruence relation $x-a\in M$ on actual elements of $J$. In particular,
the residue label is not an independent parameter attached to a count.

\begin{proposition}\label{w25:prop:residue-count}
There is a constant $B\geq0$, depending on $K,M,J$, such that, for every
$a\in J/M$ and every real $t\geq1$,
\[
 \left|\#\{x\in J:x\bmod M=a,\ \iota(x)\in tD\}
 -\frac{\vol(D)}{q\,\covol(L(J))}t^d\right|
 \leq B(t^{d-1}+1).
\]
The same constant works for all residues $a$.
\end{proposition}

The estimate is proved from the actual boundary charts and the fixed-lattice
discrepancy theorem. The index factor comes from the covolume identity
$\covol(L(M))=q\,\covol(L(J))$.
For a complex weight $w:J/M\to\CC$, summing the estimates gives the leading
term
\[
 \frac{\vol(D)t^d}{q\,\covol(L(J))}\sum_{a\in J/M}w(a),
\]
with error at most $B\sum_a\absn{w(a)}(t^{d-1}+1)$.
If the finite sum of weights is zero, only that error remains.
Writing $Y=t^d$ gives an error $O(Y^{1-1/d}+1)$ for the actual norm threshold.
These assertions include $d=1$.

\paragraph{The residue norm and its sign.}
For $m\in\NN$, reducing the multiplication matrices of $\OO$ modulo $m$
and taking their determinants constructs a monoid homomorphism
\[
 \overline n:\OO/m\OO\longrightarrow\ZZ/m\ZZ,
 \qquad \overline n([x])=n(x)\bmod m.
\]
The construction is proved independent of the integral basis.
For $m\ne0$, its source is finite of cardinality $m^d$.
Consequently $x-y\in m\OO$ implies $n(x)\equiv n(y)\pmod m$.
No surjectivity of $\overline n$ is asserted.

The relation to the geometric sign is also proved. If $\sigma$ ranges over
real embeddings and $\tau$ over one embedding from each complex pair, then
\[
 n(x)=\prod_{\sigma}\sigma(x)\prod_{\tau}\absn{\tau(x)}^2.
\]
For $x\ne0$, the second factor is positive. Thus the sign of $n(x)$ is
exactly the sign of the real-coordinate product. Cutting $D$ into its
positive and negative portions $D_+,D_-$ adds no boundary outside the
existing frontier, and both portions retain the proved boundary atlas.
They are disjoint and their union is $D$.

For $\varepsilon\in\{1,-1\}$ define
$\overline n_{\varepsilon}(a)=\varepsilon\overline n(a)$.
On the corresponding sign portion,
\[
 \Nm(x)\bmod m=\overline n_{\varepsilon}([x]).
\]
The sign cannot be dropped: $-1\equiv2\pmod3$, whereas
$\Nm(-1)=1$ and $\Nm(2)=2$ for principal ideals of $\ZZ$.

\paragraph{The exact ideal filter.}
Suppose $IJ=(x)$, $n(x)$ has the indicated sign, and
$\gcd(\Nm J,m)=1$. For $c\in\ZZ/m\ZZ$,
\[
 \Nm I\equiv c\pmod m
 \quad\Longleftrightarrow\quad
 \overline n_{\varepsilon}([x])=c(\Nm J\bmod m).
\]
This gives an actual finite residue target, which is allowed to be empty.
The product identity before cancellation does not require coprimality.

Let $[J]=C^{-1}$ in $\Cl(\OO)$, and let $\mathcal G(J)$ denote the
actual fundamental-cone generator set. For every predicate $P:\RR\to\mathrm{Prop}$
and every real $X$, the norm-preserving correspondence gives
\begin{align*}
 &\#\{x\in\mathcal G(J):\Nm(x)\leq X\Nm J,\ P(\Nm(x))\}\\
 &\qquad=\#\mu(K)\,
 \#\{I\ne0:[I]=C,\ \Nm I\leq X,\ P(\Nm I\,\Nm J)\}.
\end{align*}
The same norm-preserving equivalence carries arbitrary complex weights.
In particular, write $G_{J,\chi}(Y)$ for the sum of
$\chi(\Nm(x)\bmod m)$ over these generators with $\Nm(x)\leq Y$, and
$T_{C,\chi}(X)$ for the corresponding sum over ideals in class $C$.
For multiplicative $\chi$ preserving $0$ and $1$, the exact identity is
\begin{equation}\label{w25:eq:weighted-torsion}
 G_{J,\chi}(X\Nm J)
 =\#\mu(K)\,\chi(\Nm J\bmod m)\,T_{C,\chi}(X).
\end{equation}
Both signs are included before applying this full roots-of-unity factor.
A root of unity can interchange the sign portions, so that factor is not
automatically valid for either portion separately.

\paragraph{Ordinary class characters: an unconditional power saving.}
The preceding block proved, for every ordinary ideal class $C$,
\[
 A_C(X)=c_KX+O_{K,C}(X^{1-1/d}),\qquad
 c_K=\frac{2^{r_1}(2\pi)^{r_2}R_K}{\#\mu(K)\sqrt{\absn{\Delta_K}}}.
\]
Here $A_C$ counts actual nonzero integral ideals, $r_1,r_2$ count the real
and complex places, $R_K$ is the regulator, and $\Delta_K$ is the discriminant. For a weight
$w:\Cl(\OO)\to\CC$, define the actual finite ideal sum
\[
 S_w(X)=\sum_{\substack{I\ne0\\\Nm I\leq X}}w([I]).
\]
Exact grouping by ideal class gives $S_w(X)=\sum_C w(C)A_C(X)$.
If $\sum_Cw(C)=0$, the common leading coefficient cancels, so there is
$B_w\geq0$ such that
\[
 \absn{S_w(X)}\leq B_wX^{1-1/d}\qquad(X\geq1).
\]
For every nontrivial character $\chi:\Cl(\OO)\to\CC^{\times}$,
the finite character sum is zero. Thus the displayed estimate applies
without an additional arithmetic cancellation hypothesis.
This conclusion concerns ordinary class characters; it does not identify
them with the further norm-residue characters needed for Frobenius separation.

\paragraph{An actual Mellin endpoint.}
The counting functions are constant on the integer norm steps. Their
measurability, and hence that of $S_w$, is proved from this fact.
For zero-sum $w$, define
\[
 F_w(h)=(1+h)\int_1^{\infty}x^{-2-h}S_w(x)\,dx
 \qquad(h\geq0).
\]
Since $1-1/d<1$, the logarithmic first moment
\[
 M_w=\int_1^{\infty}(1+\log x)\,\absn{x^{-2}S_w(x)}\,dx
\]
is finite. We obtain the explicit estimate
$\absn{F_w(h)-F_w(0)}\leq hM_w$ for every $h\geq0$, and therefore
$F_w(h)=F_w(0)+O(h)$ as $h\downarrow0$.
The function here is the displayed integral of the actual ideal sum.
Its identification with the intended arithmetic Euler product is a separate step.

For a finite family of nontrivial ordinary class characters, suppose functions
$p,Z$ satisfy $h\,p(h)\to P\ne0$, $h\,Z(h)\to Q\ne0$, and, for all sufficiently
small $h>0$,
\[
 Z(h)=\left(p(h)\prod_i F_{\chi_i}(h)\right)^e,
 \qquad e\in\NN.
\]
The checked real-axis criterion then gives $e=1$ and
$F_{\chi_i}(0)\ne0$ for every $i$. The pole limits and product identity
remain hypotheses of this application.

\paragraph{An actual unit action on ideal residues.}
Fix $m>0$ and a nonzero integral ideal $J$.
Multiplication by $u\in(\OO/m\OO)^{\times}$ gives a proved permutation of
$J/mJ$. Its inverse follows from $(ab-1)x\in mJ$ when
$ab-1\in m\OO$ and $x\in J$. No surjectivity of
$J/mJ\to\OO/m\OO$ or coprimality condition on $J$ is used.
The well-defined residue norm on this quotient satisfies
\[
 \overline n_J(u\cdot a)=\overline n(u)\,\overline n_J(a).
\]
For a multiplicative $\chi:\ZZ/m\ZZ\to\CC$ preserving $1$, an exhibited
unit with
\begin{equation}\label{w25:eq:unit-witness}
 u\in(\OO/m\OO)^{\times},\qquad \chi(\overline n(u))\ne1
\end{equation}
therefore forces
\[
 \sum_{a\in J/mJ}\chi\bigl(s\,\overline n_J(a)\bigr)=0
 \qquad(s\in\ZZ/m\ZZ).
\]
Taking $s=1,-1$ gives the two finite means needed by the sign-corrected
norm weights. Their vanishing follows from the actual permutation.

\paragraph{The assembled ideal norm-character estimate.}
\begin{proposition}\label{w25:prop:norm-character}
Let $C\in\Cl(\OO)$, let $J\ne0$ be an integral ideal with $[J]=C^{-1}$,
and let $m>0$. Let $\chi:\ZZ/m\ZZ\to\CC$ preserve multiplication,
$0$, and $1$. Assume a residue-ring unit satisfying
\eqref{w25:eq:unit-witness}, and assume
$\chi(\Nm J\bmod m)\ne0$. Then
\[
 T_{C,\chi}(X)
 =\sum_{\substack{I\ne0,\ [I]=C\\\Nm I\leq X}}
       \chi(\Nm I\bmod m)
 =O_{K,J,m,\chi}(X^{1-1/d}).
\]
More precisely, some $B\geq0$ bounds its absolute value by
$BX^{1-1/d}$ for every real $X\geq1$.
\end{proposition}

The assembly identifies the residue sum with the sum over actual generators,
recombines the sign portions, and uses $Y=t^d$ to obtain
$\absn{G_{J,\chi}(Y)}\leq B_0(Y^{1-1/d}+1)$.
Equation~\eqref{w25:eq:weighted-torsion} then permits division by the nonzero
factor $\#\mu(K)\chi(\Nm J\bmod m)$.
The final theorem supplies its finite means and counting estimates internally.
For $d=1$ the exponent is zero and the conclusion is a bounded sum, so the
argument does not require $d>1$.

\paragraph{What remains open.}
Nontriviality of $\chi$ on the larger residue ring does not supply
\eqref{w25:eq:unit-witness}: its restriction to the image of the norm on units
may be trivial. Witness existence for the intended characters, their
remaining norm-image cases, and suitable inverse-class representatives with
$\chi(\Nm J)\ne0$ are still arithmetic obligations.
Measurability and the Mellin attachment for these norm-character sums remain
to be checked. The proved Mellin results above concern ordinary class characters.
The resulting estimates must also be attached to the required Euler-product
identities and prime-occurrence argument. The conditional pole criterion
does not supply those identities. Claims 9.1, 9.2, and 11.1 remain partial,
including the separate local compatibility obligations. We retain these local compatibility requirements throughout.

%
\par

\section{Conditional occupied-system completion: hypotheses and conclusions}\label{app:25:D}
\label{w25:sec:conditional-final}
We assemble the amended statements under their explicit conditions. The \hyperlink{kmformal}{guide to the formal proofs} identifies the theorem and records the hypotheses added in the revisions. We still need separate existence proofs for companions and carriers.

\subsection{Two conclusions with separate inputs}
The first conclusion starts with actual completed source members at every coefficient place, admissibility at every positive depth, reduction-natural horizontal transport, and an inverse-limit-closed target profile. We obtain a family of target representations indexed by the coefficient places. Each member satisfies all the declared finite-depth admissibility conditions, realizes the complete target profile and obeys the exact transport relation to the source at every depth.

The second conclusion starts with a supplied finite compatible family of pairwise nonisomorphic irreducible constituents, a supplied carrier and its explicit constituent-copy decomposition, and a supplied initial subrepresentation with its constituent-copy presentation. Claim 9.1's arithmetic occurrence result supplies a finite set of distinct good primes outside any prescribed finite forbidden set. Its actual Frobenius trace matrix has nonzero determinant. Claim 9.2 then uses this separator to recover the selected multiplicity vector and its summand inside the carrier.

Write $\rho_i$ for the supplied constituents, $c_i$ for the carrier multiplicities and $m_i$ for the selected multiplicities, with $m_i\leq c_i$. At a distinguished coefficient place $\lambda$, the input presentations have the form
\[
 V_{\mathrm{car},\lambda}\simeq\bigoplus_i\rho_{i,\lambda}^{\oplus c_i},
 \qquad U_{0,\lambda}\simeq\bigoplus_i\rho_{i,\lambda}^{\oplus m_i}.
\]
These are actual equivariant presentations. They are not inferred from an unexplained equality of numerical traces. The selected family
$\bigoplus_i\rho_{i,\lambda}^{\oplus m_i}$
has a split equivariant inclusion in the carrier. The finite trace sample uniquely determines the multiplicity vector in the declared constituent packet.

The carrier argument also gives continuity of the selected copies, the common Frobenius characteristic-polynomial product, finite-copy Weil--Deligne and smooth-inertia data, local characteristic and Euler polynomial products, monodromy-kernel dimension and inertia-fixed trace formulas, and genuine semilinear period comparisons with weight-multiplicity sums. The constituent local packets and comparisons are semantic inputs. The conclusion proves their stated finite-copy closure.

\subsection{Why the assembly closes}
The final proof is a conjunction. The first branch applies the inverse-limit-closed horizontal completion theorem to the completed source family. The second branch constructs the finite arithmetic separator and applies the compatible-carrier closure theorem. Claim 9.1 constructs its separator independently of the carrier recovery. Claim 9.2 accepts the separator and the compatible-carrier packet. We can therefore compose these results directly.

The two branches do not identify the recovered carrier's supplied local Weil or period structures with restrictions of the transported target family. They remain logically distinct outputs. A simultaneous all-place carrier statement is obtained by applying the pointwise result at every place when the corresponding carrier presentations are supplied.

\subsection{Occupancy and inherited support}
We allow zero multiplicities. To obtain an occupied packet we must require positive multiplicity for a nonzero constituent. The alternative using support and Fitting ideals rests on the earlier proof. No unrestricted companion existence, automorphy, carrier existence, or universal $p$-adic Hodge comparison follows from this conditional assembly.

\subsection{What the argument assumes}
We restrict the conclusion to the revised statements and the explicit comparison data just described. The stronger existence question below starts from weaker data.

\subsection{Two existence hypotheses}
We start with complete members. A stronger argument would start with nonempty finite companion levels and construct complete members with all their arithmetic data.


\KMfinish

\KMstart{A26}\def\KMnumber{26}
\def\KMchap{26}\def\KMguide{kmpart7}\def\KMpart{VII}\def\KMrunning{Tame and wild packet geometry}\def\KMbridge{To prescribe a local condition on the lifts of \hyperlink{work25}{Chapter~25}, we must describe inertia together with Frobenius. In the tame case Frobenius permutes characters. In the wild case we must also compare intertwining operators and their phases. The \emph{Visual Supplement} illustrates both cases.}
\def\chaptername{Chapter 26\space\textperiodcentered\space\S}
\KMarticle
\KMreset{conjecture}
\KMreset{corollary}
\KMreset{definition}
\KMreset{example}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{remark}
\KMreset{standardfact}
\KMreset{theorem}


\renewcommand{\ttdefault}{kmlmtt}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother

\newunicodechar{−}{\ensuremath{-}}
\newunicodechar{×}{\ensuremath{\times}}
\newunicodechar{·}{\ensuremath{\cdot}}
\newunicodechar{→}{\ensuremath{\to}}
\newunicodechar{¹}{\ensuremath{^{1}}}
\newunicodechar{²}{\ensuremath{^{2}}}
\newunicodechar{³}{\ensuremath{^{3}}}
\newunicodechar{≅}{\ensuremath{\cong}}
\newunicodechar{↦}{\ensuremath{\mapsto}}
\newunicodechar{∘}{\ensuremath{\circ}}
\newunicodechar{∤}{\ensuremath{\nmid}}

\DefineVerbatimEnvironment{verbatim}{Verbatim}{fontsize=\small,breaklines=true,breakanywhere=true}
\newcommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\newcommand{\passthrough}[1]{#1}

\setlength{\pandocwidth}{\linewidth}

\allowdisplaybreaks
\hyphenpenalty=600
\exhyphenpenalty=350
\tolerance=2600
\emergencystretch=4em

\setlist[enumerate]{topsep=4pt,itemsep=2pt}
\setlist[itemize]{topsep=4pt,itemsep=2pt}

\newtheorem{theorem}{Theorem}[section]
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}
\newtheorem{definition}[definition]{Definition}
\aliascntresetthe{definition}
\newaliascnt{example}{theorem}
\newtheorem{example}[example]{Example}
\aliascntresetthe{example}
\newaliascnt{standardfact}{theorem}
\newtheorem{standardfact}[standardfact]{Standard Fact}
\aliascntresetthe{standardfact}
\newaliascnt{conjecture}{theorem}
\newtheorem{conjecture}[conjecture]{Conjecture}
\aliascntresetthe{conjecture}
\theoremstyle{remark}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}

\crefname{theorem}{theorem}{theorems}
\crefname{proposition}{proposition}{propositions}
\crefname{lemma}{lemma}{lemmas}
\crefname{corollary}{corollary}{corollaries}
\crefname{definition}{definition}{definitions}
\crefname{example}{example}{examples}
\crefname{standardfact}{standard fact}{standard facts}
\crefname{remark}{remark}{remarks}
\crefname{conjecture}{conjecture}{conjectures}

\newcommand{\CC}{\mathbb C}
\newcommand{\FF}{\mathbb F}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\OO}{\mathcal O}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\Sp}{\operatorname{Sp}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\cInd}{\operatorname{cInd}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Frob}{\operatorname{Frob}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\Hol}{\operatorname{Hol}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\Art}{\operatorname{Art}}
\newcommand{\Swan}{\operatorname{Swan}}
\newcommand{\Arf}{\operatorname{Arf}}
\newcommand{\one}{\bm 1}
\newcommand{\e}{\mathrm e}
\newcommand{\abs}[1]{\left\lvert#1\right\rvert}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\calH}{\mathcal H}
\newcommand{\calV}{\mathcal V}
\newcommand{\calW}{\mathcal W}
\newcommand{\calP}{\mathcal P}
\newcommand{\calA}{\mathcal A}
\newcommand{\calC}{\mathcal C}
\newcommand{\calG}{\mathcal G}
\newcommand{\calX}{\mathcal X}
\newcommand{\calT}{\mathcal T}
\newcommand{\frakH}{\mathfrak H}
\newcommand{\frakA}{\mathfrak A}
\newcommand{\frakC}{\mathfrak C}
\newcommand{\perpbig}{\mathop{\perp}\limits}



\pdfstringdefDisableCommands{\let\unskip\relax}
\hypersetup{
  pdftitle={Tame and Wild Packet Geometry for Local Langlands},
  pdfauthor={Komorebi P.},
  pdfsubject={Tame Frobenius packets, wild Heisenberg envelopes, finite Weil phase, matrix holonomy, and restricted local bridges}
}

%
\makeatletter

\newcommand{\Opening}[1]{\begingroup\par\medskip\noindent{\normalfont\bfseries #1\par}\medskip}
\newcommand{\ReadingPath}[1]{\par\endgroup\Needspace{4\baselineskip}\medskip{\normalfont\small\scshape\color{black}Where to continue\par}{\small #1\par}\Needspace{5\baselineskip}\medskip\pdfbookmark[2]{Overview}{w26:overview}}

\newcommand{\KomorebiOpeningNote}[1]{\begin{warningbox}[title={Reading scope}]#1\end{warningbox}}
\AtBeginDocument{\renewcommand{\setminus}{\mathbin{\backslash}}}
\providecommand{\bm}[1]{#1}
\renewcommand{\bm}[1]{\symbf{#1}}
\pretocmd{\section}{\Needspace{8\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{6\baselineskip}}{}{}

\newcommand{\ReadingContents}{\begingroup\small\setstretch{1.0}\setlength{\parskip}{0pt}\tableofcontents\endgroup}
\AtBeginDocument{\color{ink}\frenchspacing\clubpenalty=10000\widowpenalty=10000}

\definecolor{accent}{gray}{0}
\colorlet{KMvizsea}{KMteal}
\definecolor{ink}{gray}{0}
\definecolor{muted}{gray}{0.2039}
\definecolor{light}{gray}{0.9529}
\providecommand{\KomorebiTitle}{Realization Calculus}
\providecommand{\KomorebiSubtitle}{}
\providecommand{\KomorebiSeries}{Paper XI}
\providecommand{\KomorebiKind}{Monograph edition}
\providecommand{\KomorebiEdition}{26 December 2026}
\providecommand{\KomorebiShortTitle}{Paper XI}
\providecommand{\KomorebiTitleSize}{33}
\providecommand{\KomorebiTitleLeading}{39}
\providecommand{\KomorebiProfile}{monograph}
\providecommand{\KomorebiOrientation}{portrait}
\newcommand{\KomorebiSetup}{}
\newcommand{\KomorebiCover}{}
\newenvironment{workednote}[3]{\renewcommand{\arraystretch}{1.17}\begin{tcolorbox}[monographpanel,unbreakable,colback=light!55!white,title={\pdfbookmark[#2]{#1}{w26:reading#3}#1}]}{\end{tcolorbox}}

\tcbset{monographpanel/.style={enhanced,breakable,sharp corners,boxrule=0pt,colback=white,colframe=white,coltext=black,coltitle=KMnavy,colbacktitle=white,borderline west={.6pt}{0pt}{KMrule},attach title to upper={.\enspace},fonttitle=\normalfont\scshape,left=6pt,right=0pt,top=0pt,bottom=0pt,before skip=6pt,after skip=6pt}}
\newtcolorbox{readerroadmap}[1][]{monographpanel,breakable=false,title={A route through this section},#1}%
\newtcolorbox{keyidea}[1][]{monographpanel,breakable=false,title={The central idea},#1}%
\newtcolorbox{interpretation}[1][]{monographpanel,breakable=false,colback=black!2,title={How to read the result},#1}%
\newtcolorbox{microexample}[1][]{monographpanel,breakable=false,title={A small example},#1}%
\newtcolorbox{hypothesisguide}[1][]{monographpanel,breakable=false,colback=white,title={Why the hypotheses matter},#1}%
\newtcolorbox{sectionrecap}[1][]{monographpanel,breakable=false,colback=white,title={What we have established},#1}%
\newtcolorbox{warningbox}[1][]{monographpanel,breakable=false,colback=black!2,title={Scope of the argument},#1}%
\makeatother
\renewcommand{\KomorebiTitle}{Tame and Wild Packet Geometry}
\renewcommand{\KomorebiSubtitle}{For local Langlands}
\renewcommand{\KomorebiSeries}{Core series XI}
\renewcommand{\KomorebiKind}{Traditional paper}
\renewcommand{\KomorebiEdition}{Revised edition 1.1.0 / 18 October 2026}
\renewcommand{\KomorebiShortTitle}{Paper XI}
\renewcommand{\KomorebiTitleSize}{33}
\renewcommand{\KomorebiTitleLeading}{39}
\renewcommand{\KomorebiProfile}{classical}
\renewcommand{\KomorebiOrientation}{portrait}
\KomorebiSetup

\newunicodechar{∩}{\ensuremath{\cap}}
\newunicodechar{⊂}{\ensuremath{\subset}}
\newunicodechar{∈}{\ensuremath{\in}}
\newunicodechar{⊥}{\ensuremath{\perp}}

\raggedbottom
\ifdefined\setmathfont\setmathfont{latinmodern-math.otf}\fi

\title[Tame and Wild Packet Geometry for Local Langlands]{Tame and Wild Packet Geometry for Local Langlands}
\author{Komorebi P.}
\date{}
\newunicodechar{⊗}{\ensuremath{\otimes}}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother
\makeatletter
\@ifundefined{color@ink}{}{\colorlet{ink}{black}}%
\@ifundefined{color@Ink}{}{\colorlet{Ink}{black}}%
\@ifundefined{color@Text}{}{\colorlet{Text}{black}}%
\@ifundefined{color@accent}{}{\colorlet{accent}{black}}%
\@ifundefined{color@Accent}{}{\colorlet{Accent}{black}}%
\@ifundefined{color@Navy}{}{\colorlet{Navy}{black}}%
\@ifundefined{color@Muted}{}{\colorlet{Muted}{black}}%
\@ifundefined{color@muted}{}{\colorlet{muted}{black}}%
\@ifundefined{color@MutedInk}{}{\colorlet{MutedInk}{black}}%
\@ifundefined{color@bodyink}{}{\colorlet{bodyink}{black}}%
\@ifundefined{color@bodyInk}{}{\colorlet{bodyInk}{black}}%
\@ifundefined{color@RCInk}{}{\colorlet{RCInk}{black}}%
\@ifundefined{color@RCPlum}{}{\colorlet{RCPlum}{black}}%
\@ifundefined{color@RCMulberry}{}{\colorlet{RCMulberry}{black}}%
\@ifundefined{color@TextInk}{}{\colorlet{TextInk}{black}}%
\@ifundefined{color@DeepBlue}{}{\colorlet{DeepBlue}{black}}%
\@ifundefined{color@PaperInk}{}{\colorlet{PaperInk}{black}}%
\@ifundefined{color@inkblack}{}{\colorlet{inkblack}{black}}%
\@ifundefined{color@Blue}{}{\colorlet{Blue}{black}}%
\@ifundefined{color@Teal}{}{\colorlet{Teal}{black}}%
\@ifundefined{color@Primary}{}{\colorlet{Primary}{black}}%
\@ifundefined{color@inktext}{}{\colorlet{inktext}{black}}%
\@ifundefined{color@Dark}{}{\colorlet{Dark}{black}}%
\@ifundefined{color@heading}{}{\colorlet{heading}{black}}%
\@ifundefined{color@textink}{}{\colorlet{textink}{black}}%
\@ifundefined{color@Ocean}{}{\colorlet{Ocean}{black}}%
\@ifundefined{color@BookInk}{}{\colorlet{BookInk}{black}}%
\@ifundefined{color@ColorText}{}{\colorlet{ColorText}{black}}%

\ifdefined\tcbset
\tcbset{monographpanel/.style={enhanced,breakable,sharp corners,boxrule=0pt,colback=white,colframe=white,coltext=black,coltitle=KMnavy,colbacktitle=white,borderline west={.6pt}{0pt}{KMrule},attach title to upper={.\enspace},fonttitle=\normalfont\scshape,left=6pt,right=0pt,top=0pt,bottom=0pt,before skip=6pt,after skip=6pt}}
\fi

\ifdefined\hypersetup\hypersetup{hidelinks,colorlinks=false,linkcolor=black,citecolor=black,urlcolor=black}\fi

\makeatother
\bookmarksetup{depth=4}

\KMbegin
\expandafter\def\csname KMF/26/02_weil_deligne_chain.pdf\endcsname{1}%
\expandafter\def\csname KMP/26/02_weil_deligne_chain.pdf\endcsname{1}
\expandafter\def\csname KMF/26/03_tame_frobenius_orbit.pdf\endcsname{2}%
\expandafter\def\csname KMP/26/03_tame_frobenius_orbit.pdf\endcsname{2}
\expandafter\def\csname KMF/26/04_regular_orbit_counts.pdf\endcsname{3}%
\expandafter\def\csname KMP/26/04_regular_orbit_counts.pdf\endcsname{3}
\expandafter\def\csname KMF/26/05_cuspidal_projector.pdf\endcsname{4}%
\expandafter\def\csname KMP/26/05_cuspidal_projector.pdf\endcsname{4}
\expandafter\def\csname KMF/26/06_gcd_lcm_refinement.pdf\endcsname{5}%
\expandafter\def\csname KMP/26/06_gcd_lcm_refinement.pdf\endcsname{5}
\expandafter\def\csname KMF/26/07_gauss_phase_circle.pdf\endcsname{6}%
\expandafter\def\csname KMP/26/07_gauss_phase_circle.pdf\endcsname{6}
\expandafter\def\csname KMF/26/09_commutator_envelope.pdf\endcsname{7}%
\expandafter\def\csname KMP/26/09_commutator_envelope.pdf\endcsname{7}
\expandafter\def\csname KMF/26/10_one_break_envelope.pdf\endcsname{8}%
\expandafter\def\csname KMP/26/10_one_break_envelope.pdf\endcsname{8}
\expandafter\def\csname KMF/26/12_odd_phase_blocks.pdf\endcsname{9}%
\expandafter\def\csname KMP/26/12_odd_phase_blocks.pdf\endcsname{9}
\expandafter\def\csname KMF/26/14_matrix_holonomy.pdf\endcsname{10}%
\expandafter\def\csname KMP/26/14_matrix_holonomy.pdf\endcsname{10}
\expandafter\def\csname KMF/26/15_breakwise_decomposition.pdf\endcsname{11}%
\expandafter\def\csname KMP/26/15_breakwise_decomposition.pdf\endcsname{11}
\expandafter\def\csname KMF/26/figures/02_weil_deligne_chain.pdf\endcsname{1}%
\expandafter\def\csname KMP/26/figures/02_weil_deligne_chain.pdf\endcsname{1}
\expandafter\def\csname KMF/26/figures/03_tame_frobenius_orbit.pdf\endcsname{2}%
\expandafter\def\csname KMP/26/figures/03_tame_frobenius_orbit.pdf\endcsname{2}
\expandafter\def\csname KMF/26/figures/04_regular_orbit_counts.pdf\endcsname{3}%
\expandafter\def\csname KMP/26/figures/04_regular_orbit_counts.pdf\endcsname{3}
\expandafter\def\csname KMF/26/figures/05_cuspidal_projector.pdf\endcsname{4}%
\expandafter\def\csname KMP/26/figures/05_cuspidal_projector.pdf\endcsname{4}
\expandafter\def\csname KMF/26/figures/06_gcd_lcm_refinement.pdf\endcsname{5}%
\expandafter\def\csname KMP/26/figures/06_gcd_lcm_refinement.pdf\endcsname{5}
\expandafter\def\csname KMF/26/figures/07_gauss_phase_circle.pdf\endcsname{6}%
\expandafter\def\csname KMP/26/figures/07_gauss_phase_circle.pdf\endcsname{6}
\expandafter\def\csname KMF/26/figures/09_commutator_envelope.pdf\endcsname{7}%
\expandafter\def\csname KMP/26/figures/09_commutator_envelope.pdf\endcsname{7}
\expandafter\def\csname KMF/26/figures/10_one_break_envelope.pdf\endcsname{8}%
\expandafter\def\csname KMP/26/figures/10_one_break_envelope.pdf\endcsname{8}
\expandafter\def\csname KMF/26/figures/12_odd_phase_blocks.pdf\endcsname{9}%
\expandafter\def\csname KMP/26/figures/12_odd_phase_blocks.pdf\endcsname{9}
\expandafter\def\csname KMF/26/figures/14_matrix_holonomy.pdf\endcsname{10}%
\expandafter\def\csname KMP/26/figures/14_matrix_holonomy.pdf\endcsname{10}
\expandafter\def\csname KMF/26/figures/15_breakwise_decomposition.pdf\endcsname{11}%
\expandafter\def\csname KMP/26/figures/15_breakwise_decomposition.pdf\endcsname{11}
\let\KMOriginalGraphics\includegraphics
\DeclareDocumentCommand{\KMchaptergraphic}{O{}m}{%
  \ifcsname KMF/26/#2\endcsname
    \typeout{KMF:26:\csname KMF/26/#2\endcsname}%
    \csname KMpacked/fig26-\csname KMF/26/#2\endcsname\endcsname{#1}%
  \else
    \PackageError{Volume}{Unknown graphic #2 in work 26}{Check the figure map.}%
  \fi
}

\KMflexfloats

\makeatletter
\def\KMlocalheading#1#2{%
  \let\KMstoredformat\@seccntformat
  \def\@seccntformat##1{}%
  \let\KMstoredwrite\@tocwrite
  \def\@tocwrite{\let\@secnumber\@empty\KMstoredwrite}%
  #1{#2}%
  \let\@secnumber\@empty
  \let\@tocwrite\KMstoredwrite
  \let\@seccntformat\KMstoredformat}
\makeatother

\hypersetup{pageanchor=true}
\setcounter{part}{\csname KMbackstate26part\endcsname}
\setcounter{chapter}{\csname KMbackstate26chapter\endcsname}
\setcounter{section}{\csname KMbackstate26section\endcsname}
\setcounter{subsection}{\csname KMbackstate26subsection\endcsname}
\setcounter{subsubsection}{\csname KMbackstate26subsubsection\endcsname}
\setcounter{equation}{\csname KMbackstate26equation\endcsname}
\setcounter{figure}{\csname KMbackstate26figure\endcsname}
\setcounter{table}{\csname KMbackstate26table\endcsname}
\setcounter{footnote}{\csname KMbackstate26footnote\endcsname}
\setcounter{tocdepth}{\csname KMbackstate26tocdepth\endcsname}
\setcounter{secnumdepth}{\csname KMbackstate26secnumdepth\endcsname}
\setcounter{theorem}{\csname KMbackstate26theorem\endcsname}
\KMstartapp{\pdfbookmark[1]{Appendices to Chapter 26}{kmappgroup26}We begin with the odd-prime case. We then follow the same data through the dyadic constructions, distinguishing the enlarged carrier from the original one.}
\appendix\KMletterheads
\begingroup\def\KMnumber{A26}
\KMindex{Appendix contents}{k}
\endgroup
\section*{Proofs of the arithmetic constructions}
\phantomsection

We retain the hypotheses and source numbering of Blocks 166 and 167.
The synthesis results combine arguments that also have a narrower use.
In particular, the direct constructor is independent of the application
of classical arithmetic induction in the leading-capacity calculation.
The obstruction for the original maximal-type carrier still applies
after we construct a larger carrier.

\KMevidence{Source notes}
The block numbers and filenames identify the supporting manuscripts.
The dated internal reviews supersede provisional remarks about pending
checks only in the cases they cover. We distinguish these proofs from the finite arguments in the \hyperlink{kmformal}{guide to the formal proofs}. Conjecture~66 remains open.

%
\par

\section{Odd-prime synthesis and complete scope}\label{app:26:A}\label{w26:app:odd_synthesis}

\KMevidence{Source note}5 October 2026. Parent: \path{Paper_XI_Base_Realization165.zip}.

This is a synthesis of the independently reviewed proofs in this
continuation. The result is an ordinary mathematical proof, using the
stated classical simple-type theorems.
Universal claim 66 remains open. Original H5 remains the original
conditional premise about the same fixed candidate; no unconditional
pair-factor comparison is asserted here.

\hypertarget{w26:odd_synthesis-the-arithmetic-construction-now-proved}{%
\KMlocalheading{\subsection}{1. The arithmetic construction now
proved}\label{w26:odd_synthesis-the-arithmetic-construction-now-proved}}

Let \(p\) be odd, \(F=\mathbb F_p((t))\), and \[
0<h_1<\cdots<h_d,\qquad p\nmid h_i,\qquad
q_i=(p+1)h_i,\qquad N=p^d.
\] For every such tuple there is an explicit matrix \(\beta\in M_N(F)\)
whose field \(K=F[\beta]\) is totally ramified of degree \(N\),
normalizes the complete lattice chain, and gives a maximal simple
stratum. It has a literal defining sequence of degrees
\(p,p^2,\ldots,p^d\), with leading level \(n_1\) and successive critical
levels \(n_2,\ldots,n_d\) given by \[
n_j=p^{d-j}q_{d-j+1}\quad(1\le j\le d).
\] Every native parameter in the construction, every amplified
approximation, and every consecutive correction has matrix trace zero
over its base field.

For this actual stratum there exists a full simple character \(\theta\)
with \(\theta|_{U_F^1}=1\). Retaining its canonical beta extension, the
residue character and noncompact extension can be selected so that the
resulting irreducible admissible supercuspidal \(\pi\) has any
prescribed smooth central quasicharacter \(\omega\) trivial on
\(U_F^1\). These completion choices must be free or already compatible;
incompatible immutably supplied choices are not replaced.

The same candidate has \[
\begin{aligned}
\operatorname{rank}(\pi)&=N, &t(\pi)&=1,\\
\operatorname{Sw}(\pi)&=p^{d-1}(p+1)h_d, &
\dim_{\mathbb F_p}(J^1/H^1)&=N-1,\\
\dim\eta&=p^{(N-1)/2},\\
a(\pi^\vee\times\pi)
 &=p^{2d}-1+\sum_{i=1}^d(p^{2i}-p^{2i-2})h_i.
\end{aligned}
\] These numerical identities do not identify a Weil representation, an
endo-class, or the pair epsilon factors required by H5.

\hypertarget{w26:odd_synthesis-construction-and-proof}{%
\subsubsection{Construction and proof}\label{w26:odd_synthesis-construction-and-proof}}

At a recursive base \((L,t_L)\), introduce \[
E=L(\alpha),\qquad \alpha^p-\alpha=t_L^{-q_d}.
\] This is a separable totally ramified extension of degree \(p\), with
\(v_E(\alpha)=-q_d\) and \(\operatorname{Tr}_{E/L}\alpha=0\). Choose
\(1\le b<p\) with \(q_db\equiv-1\pmod p\), set \(a=(q_db+1)/p\), and put
\(z=t_L^a\alpha^b\). Then \(z\) is an explicit uniformizer. Write its
Eisenstein polynomial as \(f(X)=X^p+\cdots+a_0\).

Let \(P_0\) extract the constant coefficient in the basis
\(1,z,\ldots,z^{p-1}\). The normalized corestriction
\(s=\kappa\operatorname{pr}\), where \(\kappa=-f'(z)/z^{p-1}\),
satisfies \[
u_0=s(P_0)=a_0/z^p\in\mathcal O_E^\times,
\qquad
\operatorname{Lift}_E(C)=u_0^{-1}CP_0,
\qquad s(\operatorname{Lift}_E(C))=C.
\] The lift preserves the exact filtration valuation. Its crucial
additional identity is \[
\operatorname{tr}_L(\operatorname{Lift}_E(C))
 =\operatorname{Tr}_{E/L}
   \bigl(\kappa^{-1}\operatorname{tr}_E(C)\bigr).
\] Define \[
B(L,t_L;h_1,\ldots,h_d)
 =\alpha I_{p^{d-1}}+
   \operatorname{Lift}_E\bigl(B(E,z;h_1,\ldots,h_{d-1})\bigr),
\] with the degree-\(p\) multiplication matrix as the base case.
Induction proves trace zero at every native rank. This is stronger than
the automatic zero trace obtained by multiplying any matrix multiplicity
by \(p\) in characteristic \(p\).

For the inductive field step \(d\ge2\), put \(n=p^{d-1}q_d\) and
\(R=p^{d-2}q_{d-1}\). The derived matrix is the recursively constructed
maximal-field parameter, with \(k_0=-q_1\). The inequalities \(n>pR>2R\)
imply \(-2R>-n-q_1\). Bushnell--Kutzko Remark 2.2.7 therefore applies to
the actual displayed matrix. It supplies its maximal field,
normalization, and critical exponent. Valuation preservation and literal
truncation of the recursion supply the whole defining sequence. The full
details, quotient count, and conductor dependencies are in
\path{tower/TRACE_ZERO_AS_TOWER166.md} and
\path{tower/RECURSIVE_TOWER166.md}.

The full-character argument uses a specific order of operations. First
construct a full character at native rank \(p^j\), trivial on \(U_F^1\).
Transfer its full beta-determinant unit character to multiplicity \(p\),
using BK 3.6.13(ii) and 3.6.14. On a scalar \(u\in U_F^1\), this gives
\(\theta_j(u^p)=1\). Next add the actual trace-zero correction, using BK
3.3.18. It remains trivial on the scalar intersection of its domain.
Finally extend at the next \textbf{maximal native parameter field}: the
forced deep character and the trivial character of \(U_F^1\) agree on
their intersection, so they extend through a finite abelian unit
quotient. BK 3.2.5 constructs the full simple character.

This procedure never substitutes an unjustified extension through a
nonmaximal centralizer. It proves full-character compatibility,
including shallow units, rather than merely cancellation of a leading
trace. The residue factor fixes \(\omega\) on \(\mathbb F_p^\times\); an
\(N\)-th-root choice for the noncompact generator fixes \(\omega(t)\).
Every choice is recorded before H5. See
\path{central/TRACE_ZERO_CHARACTER_INDUCTION166.md} for the
complete induction.

\hypertarget{w26:odd_synthesis-the-finite-packet-that-this-same-candidate-realizes}{%
\KMlocalheading{\subsection}{2. The finite packet that this same candidate
realizes}\label{w26:odd_synthesis-the-finite-packet-that-this-same-candidate-realizes}}

Assume the one-vertex scalar-pushout contract: there are \(d\) labeled,
actually supplied full character extensions with whole symplectic
quotients \(V_i\) of dimension two over \(\mathbb F_p\). Their balanced
\(\mathbb C^\times\)-central product has quotient
\(V_{\mathrm{src}}=\bigoplus_iV_i\) and Heisenberg carrier dimension
\(p^d=N\). Initially take the declared stabilizer \(C=\{1\}\).

For \(p=3\), this applies directly to the retained cubic family with
whole rank-three break-type quotients. For \(p>3\), it applies only when
the supplied plane data genuinely satisfy the stated original bridge
contract. A native minimal rank-\(p\) type quotient has dimension
\(p-1\), so it must not automatically be called a plane.

The actual candidate from Section 1 has a nondegenerate leading subspace
\[
S\subset J^1/H^1,\qquad
\dim_{\mathbb F_p}S=(p-1)p^{d-1}\ge2d.
\] Here \(S\) is the image of the concrete congruence subgroup at half
the leading even level. BK's high-depth equality preserves this subgroup
and its commutator pairing through every later approximation; see
\path{capacity/LEADING_LAYER_CAPACITY166.md}, Section 1. This part
of that note applies to the direct constructor and does not require its
separate classical arithmetic-induction application.

Choose a labeled symplectic embedding \(V_{\mathrm{src}}\to S\). For
each original full character form \[
\mathcal P_i=(\mathbb C^\times\times J_i^1)/
 \{(\theta_i(h)^{-1},h):h\in H_i^1\}.
\] The balanced product and the corresponding host restriction have the
same alternating commutator. The center-fixing extension isomorphism,
obtained with matched Darboux lifts and complex roots, therefore
preserves every supplied value \(\theta_i(h)\), including the shallow
values.

Write \(W=V_{\mathrm{src}}\perp V_{\mathrm{src}}^\perp\). Finite
Stone--von Neumann gives
\(\eta_W\simeq\eta_{\mathrm{src}}\otimes\eta_\perp\). Choose an
isotropic eigenspace giving a line in the complementary factor. Its
actual Heisenberg image-algebra projector \(e\) has rank \(N\). The
retained induction/idempotent theorem recovers the \textbf{same}
inducing representation \(\Lambda\) from \(e\Lambda\), and then the same
\(\pi\) by compact induction. No candidate is changed at recovery.

This attachment preserves the full source characters as scalar-pushout
data. It does not identify the old matrix groups with literal subgroups
of the new type, retain the old lower summand conjugacy classes, or
place each source label at its old numerical host depth. Those stronger
requirements have not been proved.

When the retained independent extraspecial tensor source has \(d\ge2\),
its full determinant is trivial on wild inertia: each factor determinant
has order dividing \(p\), and tensor determinants raise it to
\(p^{d-1}\). Thus its central character belongs to the class in Section
1. For \(d=1\), wild triviality of the source determinant must be
checked separately. Independence of the tensor factors is an input, not
a consequence of distinct \(h_i\).

\hypertarget{w26:odd_synthesis-a-proved-extension-to-genuine-scalar-inertia-phases}{%
\KMlocalheading{\subsection}{3. A proved extension to genuine scalar inertia
phases}\label{w26:odd_synthesis-a-proved-extension-to-genuine-scalar-inertia-phases}}

There is also a positive result beyond \(C=\{1\}\). Suppose the finite
prime-to-\(p\) stabilizer acts trivially on the source scalar extension,
and its prescribed honest operators on the \textbf{entire} rank-\(N\)
Weil carrier are \(\chi(c)I_N\), each lying in the actual inertia image.
Assume the candidate's central character is the determinant of that same
source under the fixed rank-one reciprocity convention.

Then a finite cover \(\widetilde C\twoheadrightarrow C\) acts by actual
central matrices in the unchanged candidate. Its represented operators
descend to exactly \(\chi\) on \(C\). Hence the attachment and recovery
above are equivariant for that action. A direct matrix homomorphism from
\(C\) itself is not asserted and can fail.

Indeed, for residue cardinality \(q\), let
\(B=\omega(\operatorname{Teich}(k^\times))\). The actual inertia
hypothesis gives \(\chi(C)^N\subset B\). Since \(N\) is a power of \(p\)
and \(\chi(C)\) has order prime to \(p\), this implies
\(\chi(C)\subset B\). Choose \(k_0\) inverse to \(N\) modulo \(q-1\),
and set \[
\delta(u)=\omega(\operatorname{Teich}(u))^{k_0},\qquad
\widetilde C=\{(c,u):\chi(c)=\delta(u)\}.
\] The matrix \(\operatorname{Teich}(u^{k_0})I_N\) acts by \(\chi(c)\).
The kernel acts trivially on the entire sector induction and ambient
compact induction, because these matrices are central. This preserves
the fixed \(\Lambda\), its canonical beta-extension factor, and all
completion choices. It does not assert that the canonical beta extension
alone has scalar character \(\chi\).

The full theorem and the nonsplitting example are in
\path{stabilizer/SCALAR_NATIVE_ATTACHMENT166.md}, with an
independent review in \path{audit/SCALAR_NATIVE_REVIEW166.md}. An
arbitrary abstract phase or a phase on a proper multiplicity space does
not satisfy its hypotheses merely because it is scalar.

\hypertarget{w26:odd_synthesis-what-was-repaired-and-what-remains}{%
\KMlocalheading{\subsection}{4. What was repaired, and what
remains}\label{w26:odd_synthesis-what-was-repaired-and-what-remains}}

The old fixed-field central argument genuinely failed. At \(p=3\),
\((h_1,h_2)=(1,5)\), its naturally transferred full character takes the
value \(\zeta_3\ne1\) on \(1+t^2\), although the desired wild center is
trivial. A shallow character choice cannot repair a forced value. The
two-stage changing-field repair is retained in
\path{central/CENTRAL_REPAIR166.md}; the trace-zero tower above
resolves this central issue uniformly in every length.

The construction does not use an inverse established correspondence or
the classical arithmetic-induction/descent candidate to select \(\pi\).
It does use the named BK construction and type theorems, the retained
type/formal-degree conductor formulas, and exact sector recovery. The
capacity note separately retains an alternative consequence for a
candidate supplied by the substantial classical arithmetic constructor;
that is a different route and is not an input to Section 1.

The unresolved universal obligations are precise:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Nontrivial prescribed symplectic stabilizer actions.} For this
  totally ramified full-degree host, the stronger inner-normalizer
  interpretation forces prime-to-\(p\) actions on the quotient to be
  trivial. It therefore cannot implement a genuinely nontrivial supplied
  symplectic action. The raw original contract does not automatically
  require that stronger interpretation; it still needs an actual valid
  arithmetic comparison, not relabeling of external operators.
\item
  \textbf{Arbitrary admissible source packets and transport diagrams.}
  The proved attachment has the whole-plane, one-vertex, finite
  scalar-pushout hypotheses above. It does not establish all source
  classes, arbitrary graphs, or prescribed numerical layer placement.
\item
  \textbf{The dyadic construction with all markings.} A separate
  field-level recursion and some capacity statements exist at \(p=2\).
  The odd-prime trace-zero/full-character theorem here does not settle
  that case.
\end{enumerate}

Original H5 stays exactly where it was: if supplied for this fixed
candidate and the stipulated tests, the retained conditional endpoint
applies. No claim that the displayed profiles imply H5, or that one of
the noncompact root choices must satisfy H5, is made. The unresolved
construction issues above are not renamed epsilon-factor obligations.

\hypertarget{w26:odd_synthesis-evidence-and-reproducibility}{%
\KMlocalheading{\subsection}{5. Evidence and
reproducibility}\label{w26:odd_synthesis-evidence-and-reproducibility}}

The arbitrary-length theorem is proved symbolically and independently
reviewed. The exact \(p=3,d=2,(h_1,h_2)=(1,2)\) computation in
\texttt{tower/as\_rank9check/} verifies the displayed matrix, trace
identities, corestriction, and levels; it is a finite check, not the
universal proof. The separate rank-27 run in \texttt{tower/run\_rank27/}
checks the earlier non-trace-zero recursion and must not be described as
an AS central completion example.

\path{STATUS166.json} records the closed and open obligations. The
component audits identify the exact reviewed files and hashes. The
dependency file pins prior checkpoints and the authorized primary-source
copy without redistributing that publication.
%
\par

\section{The trace-zero Artin--Schreier tower}\label{app:26:B}\label{w26:app:odd_tower}

\emph{Proof submitted for independent review on October 5, 2026.}

\hypertarget{w26:odd_tower-exact-statement}{%
\subsection{Exact statement}\label{w26:odd_tower-exact-statement}}

Let \(p\) be odd, \(F=\mathbb F_p((t))\), and
\(0<h_{1}<\ldots <h_{d}\) with \(p\) not dividing any
\(h_{i}\). Put \(q_{i}=(p+1)h_{i}\). The constructor below gives an actual matrix
\(B_{d}\) over \(F\) of size \(p^{d}\) with exactly the field, simplicity,
approximation-level, odd-prime quotient, and conductor conclusions of
\path{RECURSIVE_TOWER166.md}. In addition, its matrix trace is exactly zero.
Every native shorter constructor and every amplified arithmetic
approximation also has matrix trace zero. Therefore every difference
between consecutive arithmetic approximations has matrix trace zero.

We compute the trace directly in the coefficient field. All coefficient fields have
characteristic \(p\), so division by \(p^{j}\) would be invalid.

\hypertarget{w26:odd_tower-an-explicit-separable-minimal-extension-with-a-traceless-parameter}{%
\KMlocalheading{\subsection}{1. An explicit separable minimal extension with a traceless
parameter}\label{w26:odd_tower-an-explicit-separable-minimal-extension-with-a-traceless-parameter}}

At an arbitrary recursive step let \(L\) have residue field \(\mathbb F_p\) and
uniformizer \(t_{L}\). Given \(q>0\) prime to \(p\), set

\[
E=L(\alpha),\qquad \alpha^p-\alpha=t_L^{-q}.
\]

The right side is not an Artin--Schreier coboundary in \(L\): the negative
valuation of \(x^{p}-x\), if \(x\) has negative valuation, is divisible by \(p\).
Thus the polynomial is irreducible of degree \(p\).~The extension is
separable, and the valuation equation forces ramification index \(p\) and

\[
v_E(\alpha)=-q.
\]

It is therefore totally ramified and \(\alpha\) is minimal over \(L\). For odd \(p\)
its field trace is

\[
\operatorname{Tr}_{E/L}(\alpha)=\sum_{c\in\mathbb F_p}(\alpha+c)=0.
\]

Choose the unique \(b\) in \(\{1,\ldots ,p-1\}\) with qb congruent to -1 modulo
\(p\), put \(a=(qb+1)/p\), and define

\[
z=t_L^a\alpha^b.
\]

Then \(v_{E}(z)=pa-qb=1\), so \(z\) is a uniformizer and \(E=L(z)\). Its monic
minimal polynomial \(f(X)=X^p+a_{p-1}X^{p-1}+\cdots+a_0\)
is Eisenstein. It is an explicit polynomial: compute the product over
the \(p\) conjugates

\[
f(X)=\prod_{c\in\mathbb F_p}\bigl(X-t_L^a(\alpha+c)^b\bigr)
\]

and reduce coefficients using \(\alpha^p-\alpha=t_L^{-q}\).
The invariant coefficients belong to \(L\). This is a finite algebraic
instruction, with no choice of an unknown extension or matrix.

\hypertarget{w26:odd_tower-normalized-corestriction-and-an-explicit-filtered-right-inverse}{%
\KMlocalheading{\subsection}{2. Normalized corestriction and an explicit filtered right
inverse}\label{w26:odd_tower-normalized-corestriction-and-an-explicit-filtered-right-inverse}}

Use the basis \(1,z,\ldots ,z^{p-1}\) of \(E\) over \(L\). If \(T_{ij}\) is its
coefficient matrix unit and pr is the trace corestriction, then

\[
\operatorname{pr}(T_{ij})=z^i z_j^*,\qquad z_j^*=\frac{\sum_{k=j+1}^p a_k z^{k-j-1}}{f'(z)},\quad a_p=1.
\]

Set

\[
\kappa=-\frac{f'(z)}{z^{p-1}},\qquad s=\kappa\operatorname{pr}.
\]

The displayed dual-basis formula gives

\[
s(T_{ij})=-z^{i-j}+\text{terms of strictly larger \(E\)-valuation}.
\]

Indeed \(v_{E}(a_{k})\ge p\) for \(1\le k<p\), so the
contribution indexed by \(a_{k}\) has valuation at least \(k\) greater than the
first contribution. Applying \(s\) entrywise on \(E^{m}\) gives a B-bimodule
corestriction from \(\operatorname{End}_{L}(E^{m})\) to \(B=\operatorname{End}_{E}(E^{m})\). With the complete
interleaved period-\(pm\) \(L\)-chain and period-\(m\) \(E\)-chain, it preserves grades
and satisfies \(s(P^r)=Q^r\).

Let \(P_0\) extract the constant coefficient on every \(E\)-coordinate. The
constant dual coefficient satisfies

\[
z_0^*=-\frac{a_0}{z f'(z)},\qquad u_0=s(P_0)=\kappa z_0^*=\frac{a_0}{z^p}\in\mathcal O_E^\times.
\]

For any \(C\) in \(M_{m}(E)\), define the actual \(L\)-linear matrix

\[
\operatorname{Lift}_E(C)=u_0^{-1}C P_0.
\]

Then

\[
s(\operatorname{Lift}_E(C))=C.
\]

This lift preserves the exact filtration valuation. To see this, first
multiply \(C\) by the unit \(u_{0}^{-1}\), which does not change its valuation
in the \(E\)-chain. We expand each entry in the basis \(1,z,\ldots ,z^{p-1}\).
The only nonzero columns of Lift are its constant-coefficient columns.
The \(L\)-grade of a coefficient \(c_{i}\) \(z^{i}\) \(E_{uv}\) is

\[
pm\,v_L(c_i)+mi+u-v,
\]

equal to its \(E\)-grade, and distinct i have valuations distinct modulo \(p\).
Thus the minimum cannot cancel. This also proves the stated surjectivity
\(s(P^r)=Q^r\) without a compactness or lifting-existence
assumption.

\hypertarget{w26:odd_tower-exact-trace-identity}{%
\KMlocalheading{\subsection}{3. Exact trace identity}\label{w26:odd_tower-exact-trace-identity}}

For \(y\) in \(E\), extraction of its constant coefficient is

\[
\operatorname{coeff}_0(y)=\operatorname{Tr}_{E/L}(z_0^*y).
\]

The ordinary \(L\)-matrix trace of the rank-one operator \(yP_0\) is \(\operatorname{coeff}_{0}(y)\).
Consequently, for every \(C\) in \(M_{m}(E)\),

\[
\operatorname{tr}_L(\operatorname{Lift}_E(C))=\operatorname{Tr}_{E/L}(z_0^*u_0^{-1}\operatorname{tr}_E(C))=\operatorname{Tr}_{E/L}(\kappa^{-1}\operatorname{tr}_E(C)).\tag*{(T)}
\]

Here \(\operatorname{tr}_{E}(C)\) is the ordinary \(m\times m\) matrix trace over \(E\). In particular,
if \(\operatorname{tr}_{E}(C)=0\), then the lift has ordinary \(L\)-matrix trace zero exactly.

\hypertarget{w26:odd_tower-the-recursive-actual-matrix}{%
\KMlocalheading{\subsection}{4. The recursive actual
matrix}\label{w26:odd_tower-the-recursive-actual-matrix}}

Define \(B(L,t_{L};h_{1},\ldots ,h_{d})\) by induction. For \(d=1\) use the
multiplication matrix of the \(\alpha\) from Section 1 with \(q=q_{1}\). For
\(d\ge 2\) use Section 1 with \(q=q_{d}\), put \(m=p^{d-1}\), recursively
construct

\[
C=B(E,z;h_1,\ldots,h_{d-1}),
\]

and set

\[
B(L,t_L;h_1,\ldots,h_d)=\alpha I_m+\operatorname{Lift}_E(C).\tag*{(ASR)}
\]

Everything in (ASR) is explicit in finite field operations and the
displayed degree-\(p\) polynomial extensions. It differs from the old
conjugacy-preserving two-summand construction. Preserving old lower
summand conjugacy classes is not claimed.

Inductively \(\operatorname{tr}_{E}(C)=0\). Equation (T) and the Artin--Schreier trace give

\[
\operatorname{tr}_L(B)=m\operatorname{Tr}_{E/L}(\alpha)+\operatorname{tr}_L(\operatorname{Lift}_E(C))=0.
\]

For the induction base the trace is \(\operatorname{Tr}_{E/L}(\alpha )=0\). Thus this
argument proves tracelessness in the current base field for every native
rank, not merely tracelessness after an amplification whose size is
divisible by \(p\).

\hypertarget{w26:odd_tower-actual-fields-and-profiles}{%
\KMlocalheading{\subsection}{5. Fields and
profiles}\label{w26:odd_tower-actual-fields-and-profiles}}

Set \(\gamma =\alpha\) \(I_{m}\) and \(b=\operatorname{Lift}_{E}(C)\). The minimal outer stratum has

\[
n=p^{d-1}q_d,\qquad k_0(\gamma)=-n.
\]

The inner actual maximal field supplied by induction has

\[
R=p^{d-2}q_{d-1},\qquad v(C)=-R,\qquad k_0(C)=-q_1.
\]

We have \(s(b)=C\), \(v(b)=-R\), and \(n>pR>2R\) because \(p\) is
odd and the \(h_{i}\) increase. Hence

\[
-2R>-n-q_1=k_0(\gamma)+k_0(C).
\]

BK Remark 2.2.7 applies to this pure derived maximal field. It gives the
field generated by the actual displayed \(\gamma +b\), with degree and
ramification \(p^{d}\), residue degree one, normalization of the complete
chain, and \(k_{0}=-q_{1}\). Its valuation remains \(-n\).~Thus \([A,n,0,B]\) is
simple.

This repeats the precise argument of \path{RECURSIVE_TOWER166.md} with a new
outer minimal extension and normalized right inverse. No step of that
argument required the old polynomial \(e^{p}+t\) \(e+t\).

\hypertarget{w26:odd_tower-native-approximations-amplification-and-traceless-corrections}{%
\KMlocalheading{\subsection}{6. Native approximations, amplification, and traceless
corrections}\label{w26:odd_tower-native-approximations-amplification-and-traceless-corrections}}

For the full rank \(p^{d}\) matrix put, for \(1\le j\le d\),

\[
B^{[j]}=B(F,t;h_{d-j+1},\ldots,h_d)\otimes I_{p^{d-j}}.
\]

These are literal truncations of (ASR). At the outer level the same
largest \(q_{d}\) selects the same Artin--Schreier extension and uniformizer
in all truncations. At the next level the same \(q_{d-1}\) does the same,
and so on. Thus no hidden change of bases or incompatible parameter
fields enters the truncations. \(\operatorname{Lift}_{E}\) commutes with amplification by an
identity because \(P_0\) acts separately on each coordinate.

Every native shorter \(B\) has trace zero by Section 4. Its amplification
therefore has trace zero. In particular

\[
\operatorname{tr}_F(B^{[j]})=0,\qquad \operatorname{tr}_F(B^{[j+1]}-B^{[j]})=0.\tag*{(Z)}
\]

The same is true at native rank \(p^{j+1}\): the correction between
\(B(F,t;h_{d-j},\ldots ,h_{d})\) and the identity-\(p\) amplification of
\(B(F,t;h_{d-j+1},\ldots ,h_{d})\) has trace zero. This native assertion is
the one relevant when constructing characters before each transfer.

The field degrees and critical levels of \(B^{[j]}\) are exactly

\[
\text{degree }p^j,\qquad n_j=p^{d-j}q_{d-j+1}.
\]

Valuation-preservation of every Lift gives

\[
v_A(B^{[j+1]}-B^{[j]})=-n_{j+1}.
\]

Thus the approximation and defining-sequence proof of the first note
applies unchanged. The odd-prime \(J/H\) dimensions, grade-index formula,
Swan conductor and self-pair conductor depend on these same levels and
centralizer degrees, so all their formulas carry over unchanged.

\hypertarget{w26:odd_tower-precisely-what-the-trace-supplies}{%
\KMlocalheading{\subsection}{7. Precisely what the trace
supplies}\label{w26:odd_tower-precisely-what-the-trace-supplies}}

For any displayed correction \(\delta\) and any scalar \(u\) in \(L^{\times}\) for
which its additive correction character is defined,

\[
\psi_\delta(uI)=\psi_L\bigl((u-1)\operatorname{tr}_L(\delta)\bigr)=1.
\]

This proves triviality of the actual additive correction on the scalar
subgroup of its domain. It does not, by itself, construct a simple
character with prescribed values on larger scalar groups. Compatible
extension, transfer, and intersection arguments for the full simple
character are separate obligations.

The note also does not identify the constructed candidates with any Weil
source, choose them by inverse LLC, realize arbitrary stabilizer
operators, or prove same-candidate H5. Its new output is an explicit
arithmetic defining sequence whose trace vanishes at every native and
amplified stage, suitable as input to that separate character argument.

\hypertarget{w26:odd_tower-primary-dependency}{%
\subsection{Primary dependency}\label{w26:odd_tower-primary-dependency}}

Bushnell--Kutzko, The admissible dual of \(\operatorname{GL}(N)\) via compact open
subgroups, Remark 2.2.7 (printed \(p\). 55), with the defining-sequence and
ring recursion as in \path{RECURSIVE_TOWER166.md}. The
trace-dual and Artin--Schreier calculations above are given in full.
%
\par

\section{Native-rank full characters and tame central completion}\label{app:26:C}\label{w26:app:odd_character}

Parent checkpoint: Paper\_XI\_Base\_Realization165. New arithmetic
input: \path{attachment166/tower/TRACE_ZERO_AS_TOWER166.md},
together with its \path{RECURSIVE_TOWER166.md} defining-sequence
proof. Input hashes are recorded in
\path{TRACE_ZERO_CHARACTER_PINS166.json}.

Evidence: ordinary proof using the explicitly constructed arithmetic
parameters and the named Bushnell--Kutzko character and transfer
theorems. No arithmetic-induction/descent constructor or inverse
correspondence is used.

\hypertarget{w26:odd_character-statement}{%
\KMlocalheading{\subsection}{1. Statement}\label{w26:odd_character-statement}}

Let \(p\) be odd, \(F=\mathbb F_p((t))\), and

\[
\begin{gathered}
0<h_1<\cdots<h_d,\qquad p\nmid h_i\ \text{for all }i,\\q_i=(p+1)h_i,\qquad N=p^d.
\end{gathered}
\]

Let \(\beta _{d}\) be the actual trace-zero Artin--Schreier matrix constructor
in the named tower note. There exists an actual full simple character
\(\theta\) for its maximal simple stratum such that

\[
\theta|_{U_F^1}=1.\tag*{(1)}
\]

Every step constructing \(\theta\) is specified below: a finite abelian
character extension, the standard simple-character transfer, or the
explicit additive correction from the displayed defining sequence. The
field, order, and parameter are the actual tower ones, not an
unspecified arithmetic realization.

The actual canonical \(\beta\) extension can then be completed to a maximal
extended type and supercuspidal \(\pi\) with any prescribed smooth central
quasicharacter \(\omega _{F}\) trivial on \(U_{F}^{1}\). Its rank, Swan conductor,
torsion number and self-pair conductor remain those proved for the same
tower. The residue and noncompact extension choices must be free or
already compatible with \(\omega _{F}\).

For \(p=3\), this gives full scalar-pushout attachment and same-candidate
sector recovery for any number \(d\) of the supplied cubic source planes,
with declared stabilizer \(C=\{1\}\) and the one-vertex contract. All
original full source character values are retained in the attachment. A
general nontrivial stabilizer, transport diagram, or H5 conclusion is
not part of this statement.

\hypertarget{w26:odd_character-the-exact-arithmetic-inputs}{%
\KMlocalheading{\subsection}{2. The exact arithmetic
inputs}\label{w26:odd_character-the-exact-arithmetic-inputs}}

For \(1\le j\le d\), put

\[
b_j=B(F,t;h_{d-j+1},\ldots,h_d)\in M_{p^j}(F),
\]

where \(B\) is the trace-zero constructor. The tower proof gives:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \(K_{j}=F[b_{j}]\) is a totally ramified maximal field of degree \(p^{j}\),
  normalizing the native complete period-\(p^{j}\) chain \(A_{j}\).
\item
  For \(1\le j<d\), in rank \(p^{j+1}\), \(\gamma _{j}=b_{j}\) tensor \(I_{p}\) is a simple
  approximation to \(b_{j+1}\), at the critical level
  \(r_{j}=q_{d-j}>0\) of \(b_{j+1}\). They are equivalent as strata
  at that level.
\item
  For \(1\le j<d\), \(\delta _{j}=b_{j+1}-\gamma _{j}\) has grade \(-r_{j}\) and \(F\)-matrix trace zero.
\item
  At native rank \(p\), \(b_{1}\) is multiplication by \(\alpha\) in the explicit
  Artin--Schreier field

\[
E=F(\alpha),\qquad\alpha^p-\alpha=t^{-q_d}.
\]

  Its actual field trace is zero, since \(p\) is odd.
\end{enumerate}

For completeness, the tower's exact trace identity is

\[
\operatorname{tr}_L\operatorname{Lift}_E(C)=\operatorname{Tr}_{E/L}(\kappa^{-1}\operatorname{tr}_E(C)),
\]

where \(s=\kappa *\operatorname{pr}\) is its normalized trace corestriction and
\(\operatorname{Lift}_{E}(C)=s(P_0)^{-1}\) \(C\) \(P_0\). The recursive inner matrix has trace
zero, so this proves zero trace at every native rank. It is not merely
the automatic zero obtained by amplifying any matrix \(p\) times in
characteristic \(p\).~The literal compatibility of the truncations is proved
in Section 6 of the tower note.

\hypertarget{w26:odd_character-a-finite-character-extension-fact}{%
\KMlocalheading{\subsection}{3. A finite character-extension
fact}\label{w26:odd_character-a-finite-character-extension-fact}}

Let \(K/F\) be a finite totally ramified local extension. Suppose \(\chi\) is a
smooth character of \(U_{K}^{a}\), and \(\chi\) is trivial on \(U_{K}^{a}\) intersect
\(U_{F}^{1}\). Then \(\chi\) extends to a smooth character of \(U_{K}^{1}\) trivial
on \(U_{F}^{1}\).

Indeed, on \(U_{K}^{a}\) \(U_{F}^{1}\) define \(\chi _{0}(ku)=\chi (k)\). Agreement on
the intersection makes this a character. Choose \(M\ge a\) such
that \(\chi\) is trivial on \(U_{K}^{M}\). The character \(\chi _{0}\) descends to a
subgroup of the finite abelian group \(U_K^1/U_K^M\). It
extends to that whole group by successively adjoining generators and
selecting complex roots. Pulling it back proves the assertion. This also
describes an actual finite procedure for making the extension choices.

This fact will be used only when the parameter field is maximal in the
current native matrix rank. Direct use in a nonmaximal centralizer would
require checking its determinant image and would not follow from the
scalar intersection alone.

\hypertarget{w26:odd_character-base-character-at-native-rank-p}{%
\KMlocalheading{\subsection}{4. Base character at native rank
p}\label{w26:odd_character-base-character-at-native-rank-p}}

Let \(E=K_{1}\), and let \(n_{1}=q_{d}\) be the native level of \(\alpha\). Since \(n_{1}\)
is even, set \(a=n_{1}/2+1\). On \(U_{E}^{a}\) the forced field-unit character is

\[
\phi(v)=\psi_F\bigl(\operatorname{Tr}_{E/F}(\alpha(v-1))\bigr).
\]

It is trivial on \(U_{E}^{a}\) intersect \(U_{F}^{1}\) because
\(\operatorname{Tr}_{E/F}(\alpha )=0\). Section 3 gives a full character \(\chi _{E}\) of \(U_{E}^{1}\)
extending \(\phi\) and trivial on \(U_{F}^{1}\). No additive-character
normalization is needed for this implication: the trace is exactly zero.

For the native minimal stratum, \(H^1=U_E^1\)
\(U_{A_{1}}^{a}\). Define \(\theta _{1}\) by \(\chi _{E}\) on \(U_{E}^{1}\) and by
\(\psi _{\alpha}\) on \(U_{A_{1}}^{a}\). They agree on the intersection, so BK 3.2.1
supplies the actual full simple character. It satisfies
\(\theta _{1}|\) \(U_{F}^{1}=1\).

\hypertarget{w26:odd_character-transfer-the-full-field-character-before-adding-the-next-layer}{%
\KMlocalheading{\subsection}{5. Transfer the full field character before adding the next
layer}\label{w26:odd_character-transfer-the-full-field-character-before-adding-the-next-layer}}

Suppose \(\theta _{j}\) has been constructed on the native rank-\(p^{j}\) stratum
of \(b_{j}\), with \(\theta _{j}|\) \(U_{F}^{1}=1\). Its restriction to
\(U_{K_{j}}^{1}\) is the full beta-determinant character \(\chi _{j}\), since its
native centralizer is \(K_{j}\) itself.

Use the standard simple-character transfer to the multiplicity-p
realization \(\gamma _{j}=b_{j}\) tensor \(I_{p}\) in rank \(p^{j+1}\). Denote the
transferred full character by \(\Theta _{j}\). The exact primary result is
BK 3.6.13(ii), with existence in Theorem 3.6.14: transfer preserves the
full beta-determinant character on \(U_{K_{j}}^{1}\). Consequently its
restriction to the centralizer order is \(\chi _{j}\) composed with
\(\det _{K_{j}}\).

For every literal scalar \(u\) in \(U_{F}^{1}\) this gives

\[
\Theta_j(uI)=\chi_j(u^p)=\theta_j(u^p)=1.\tag*{(2)}
\]

The determinant exponent \(p\) is essential. We do not replace (2) by an
unsupported pullback along a scalar matrix embedding. This transfer also
deals with nonminimal \(b_{j}\): beta-determinant preservation is the general
theorem, not just the minimal-character formula.

\hypertarget{w26:odd_character-add-the-actual-correction-and-extend-at-maximal-rank}{%
\KMlocalheading{\subsection}{6. Add the actual correction and extend at maximal
rank}\label{w26:odd_character-add-the-actual-correction-and-extend-at-maximal-rank}}

Let \(r=r_{j}=q_{d-j}\), \(m=\lfloor r/2\rfloor =r/2\), \(\beta =b_{j+1}\), \(\gamma =\gamma _{j}\),
and \(\delta =\beta -\gamma\). The actual defining sequence gives

\[
D=H^{m+1}(\beta)=H^{m+1}(\gamma).
\]

By BK 3.3.18, the character

\[
\vartheta=(\Theta_j|_D)\,\psi_\delta
\]

is an actual simple character at level \(m\) for \(\beta\). For every scalar \(u\) in
\(D\) intersect \(U_{F}^{1}\), equation (2) and the exact trace identity give

\[
\vartheta(u)=\Theta_j(u)\,\psi_F\bigl((u-1)\operatorname{tr}_F(\delta)\bigr)=1.\tag*{(3)}
\]

The new parameter field \(K=K_{j+1}\) is maximal and totally ramified, and
the native chain has \(K\)-period one. Thus

\[
U_K^1\cap D=U_K^{m+1},\qquad U_F^1\cap D=U_F^{\lceil(m+1)/p^{j+1}\rceil}.
\]

In particular (3) supplies the exact compatibility condition for
extending \(\vartheta |\) \(U_{K}^{m+1}\) while imposing triviality on
all \(U_{F}^{1}\). Apply Section 3 to obtain such a character \(\chi _{K}\) of
\(U_{K}^{1}\).

BK 3.2.5, including its explicit extension formula, now constructs

\[
\theta_{j+1}(kd)=\chi_K(k)\,\vartheta(d),\qquad k\in U_K^1,\quad d\in D.
\]

The proposition supplies normalization of \(\vartheta\) by the field units,
well-definedness, and the full simple-character condition. This
\(\theta _{j+1}\) has the claimed trivial wild center. Induction proves (1)
at the actual final rank \(p^{d}\).

The proof deliberately performs every arbitrary character extension at
maximal native rank. Extending directly along amplified intermediate
centralizers \(M_{p^{d-j}}(K_{j})\) would introduce determinant-image
compatibility conditions. Merely knowing that their ambient matrix trace
is zero would not discharge those conditions. Transfer first, followed
by maximal-rank extension, removes that ambiguity rigorously.

\hypertarget{w26:odd_character-complete-this-same-type-with-the-prescribed-tame-center}{%
\KMlocalheading{\subsection}{7. Complete this same type with the prescribed tame
center}\label{w26:odd_character-complete-this-same-type-with-the-prescribed-tame-center}}

Keep the actual canonical \(\beta\) extension \(\kappa\) of the resulting \(\theta\).
The final \(K/F\) is totally ramified of degree \(N\), with residue rank one.
The compact type group satisfies

\[
J/J^1=k_K^\times=\mathbb F_p^\times.
\]

On \(U_{F}^{1}\) the \(\beta\) extension acts by \(\theta\), hence trivially. For a
prescribed \(\omega _{F}\) trivial on \(U_{F}^{1}\), choose the residue character

\[
\sigma=\frac{\omega_F|_{\mathbb F_p^\times}}{\omega_\kappa|_{\mathbb F_p^\times}}.
\]

Its inflation gives \(\lambda =\kappa\) tensor \(\sigma\) with the right center on
\(\mathcal O_{F}^{\times}\). Complete \(\lambda\) to an actual extension \(\Lambda _{0}\) on the
inducing group \(K^\times J\) using the retained maximal-type completion
theorem. If its center is \(\omega _{0}\), choose \(s\) in \(\mathbb C^\times\) with

\[
s^N=\omega_F(t)/\omega_0(t).
\]

Multiply \(\Lambda _{0}\) by the character of \(K^\times J\) trivial on \(J\) and
taking a \(K\)-uniformizer to \(s\). The quotient \((K^\times J)/J\) is \(\mathbb Z\), and \(t\)
has image \(N\); this proves exact agreement of the resulting central
character with \(\omega _{F}\) on all \(F^{\times}\). Canonical \(\kappa\) is unchanged.

The resulting \(\pi =\mathrm{c\text{-}Ind}\) \(\Lambda\) is irreducible, admissible and
supercuspidal. All these choices are made before H5. If a residue
character or noncompact extension has been immutably supplied, it must
already satisfy this compatibility; an incompatible datum is not
silently replaced.

By the exact same parameter and defining-sequence calculations,

\[
\begin{gathered}
\operatorname{rank}(\pi)=N=p^d,\qquad\operatorname{torsion}(\pi)=1,\qquad\operatorname{Swan}(\pi)=p^{d-1}(p+1)h_d,\\a(\pi^\vee\times\pi)=p^{2d}-1+\sum_i(p^{2i}-p^{2i-2})h_i.
\end{gathered}
\]

No determinant twist changes the depth. These are the proved arithmetic
tower profile formulas, not a proof of H5.

\hypertarget{w26:odd_character-full-packet-attachment-in-arbitrary-cubic-length}{%
\KMlocalheading{\subsection}{8. Full packet attachment in arbitrary cubic
length}\label{w26:odd_character-full-packet-attachment-in-arbitrary-cubic-length}}

For \(p=3\), retain \(d\) original supplied full characters \(\theta _{i}\) and their
actual character groups \(H_{i}^{1}\) normal in \(J_{i}^{1}\), with whole
symplectic quotients \(V_{i}\) that are the \(d\) labeled planes. Assume the
declared stabilizer is \(C=\{1\}\) and the diagram is one vertex. The source
balanced scalar extension has quotient \(V_{\mathrm{src}}\) of dimension 2d and
Heisenberg carrier dimension \(3^{d}\), the original rank.

The actual final host has total quotient dimension \(N-1\). Its leading
nondegenerate symplectic layer has dimension

\[
(p-1)p^{d-1}=2\cdot3^{d-1}\ge 2d.
\]

This follows either from the explicit defining-sequence quotient
calculation or the independently proved leading-layer lemma. Choose a
labeled symplectic embedding of the supplied \(V_{\mathrm{src}}\) in that layer.
Write \(W=V_{\mathrm{src}}\) perpendicular-sum \(V_{\perp}\). Choose a maximal isotropic
subspace \(L\) in \(V_{\perp}\). Its associated eigenspace in the actual
Heisenberg carrier has dimension \(3^{d}\), and \(L^\perp/L\) is \(V_{\mathrm{src}}\).

Form the actual reduced scalar extension using the full host character
and its extension to the inverse image of \(L\). Form each original full
pushout

\[
P_i=(\mathbb C^\times\times J_i^1)/\{(\theta_i(h)^{-1},h):h\in H_i^1\}.
\]

The center-fixing symplectic-extension isomorphism, constructed by
matched Darboux lifts and complex roots, maps their balanced product to
that actual reduced scalar extension. In particular each original \(h\) in
\(H_{i}^{1}\) maps to the scalar \(\theta _{i}(h)\). Every prescribed shallow and
deep source character value is retained. Source character attachment
does not claim that the original field units are the same literal scalar
matrices in the new host.

Finite Stone--von Neumann supplies the full carrier intertwiner. The
retained sector induction and recovery idempotent then recover this same
\(\Lambda\) and this same \(\pi\) from the source-sized sector. The canonical \(\beta\)
extension, residue factor, central character, and noncompact scalar are
those actually selected in Section 7. No source-independent alternate
candidate is substituted in recovery.

For the retained independent tensor family with \(d\ge 2\), each
factor's wild determinant has order dividing \(p\), because the
abelianization of its extraspecial order-\(p^{3}\) image is elementary
abelian. The tensor determinant raises each factor determinant to
\(p^{d-1}\), so the full source determinant is trivial on wild inertia.
Thus the source's prescribed central quasicharacter lies in the class
covered by Section 7. At \(d=1\), matching this central conclusion requires
the source determinant itself to be trivial on wild inertia; it is not
inferred merely by taking a tensor power of length one.

For \(p>3\), the same arithmetic host and character theorem hold,
and the same attachment works for any actually supplied valid packet
whose whole quotient and markings meet the stated symplectic contract. A
proposed source plane is not automatically a whole rank-\(p\) type quotient:
that latter quotient has dimension \(p-1\). No admission of all such plane
sources into original H2 is inferred.

\hypertarget{w26:odd_character-boundary-and-primary-source-check}{%
\KMlocalheading{\subsection}{9. Boundary and primary-source
check}\label{w26:odd_character-boundary-and-primary-source-check}}

This provides the previously missing full-character and actual
wild-center construction for the explicit odd-prime arithmetic tower in
every prime-power rank. The proof uses no classical
automorphic-induction/descent candidate. It retains the supplied finite
characters through the declared scalar-pushout attachments.

It does not preserve old summand matrix conjugacy classes, produce a
prescribed nontrivial stabilizer action, preserve arbitrary numerical
depth labels, handle arbitrary transport graphs, settle the dyadic case,
or prove original same-candidate H5. It therefore does not close
unrestricted claim 66.

We use the following passages of Bushnell and Kutzko in the comparison.

\begin{itemize}
\tightlist
\item
  Definition 3.2.1 and Proposition 3.2.5, printed 98--100: minimal
  character condition and explicit full-character extension.
\item
  Corollary 3.3.18, printed 112--113: the actual additive correction takes
  the approximation character to the next simple character.
\item
  Condition 3.6.13(ii) and Theorem 3.6.14, printed 136--137: transfer
  preserves the full beta-determinant character, including at \(m_0=0\).
\end{itemize}

The actual field and defining-sequence assertions are the separately
proved and independently reviewed trace-zero tower inputs, with BK 2.2.7
and the retained simple-stratum theorems. No newly downloaded source or
new novelty claim is involved.
%
\par

\section{The surviving leading symplectic layer}\label{app:26:D}\label{w26:app:odd_capacity}

Status: ordinary proof from the retained Bushnell--Kutzko theorems and,
for the source-defined candidate, the substantial published
Bushnell--Henniart arithmetic induction/descent constructor. We use a general argument. We include the independent review in the accompanying records.

\hypertarget{w26:odd_capacity-the-useful-simplification}{%
\subsection{The useful simplification}\label{w26:odd_capacity-the-useful-simplification}}

Full critical-profile rigidity is unnecessary for the trivial-stabilizer
finite attachment contract. An even leading level produces a symplectic
subspace that survives every later simple approximation. For the
independent rank-\(p\) Heisenberg tensor sources, this single subspace
already has enough dimension to hold every source plane, however many
there are.

The argument below concerns the actual type in the source-defined
arithmetic candidate. It does not identify that type with a separately
guessed binder parameter.

\hypertarget{w26:odd_capacity-leading-layer-theorem}{%
\KMlocalheading{\subsection}{1. Leading-layer theorem}\label{w26:odd_capacity-leading-layer-theorem}}

Let \(F\) have residue field \(k\) of cardinality \(q\) and residue characteristic
\(p\).~Let \(\pi\) be an actual irreducible supercuspidal representation of
\(\operatorname{GL}_{n}(F)\) with torsion number one, where \(n=p^{r}\). Suppose

\[
a(\pi)=n+N,\qquad N>0\ \text{even},\qquad v_p(N)=r-1.
\]

Then an actual maximal simple type in \(\pi\), with Heisenberg quotient
\(W=J^1/H^1\), contains a nondegenerate symplectic
\(\mathbb F_p\)-subspace \(S\) of dimension

\[
[k:\mathbb F_p]\,(p-1)p^{r-1}.
\]

For \(k=\mathbb F_p\) this is exactly \((p-1)p^{r-1}\). The subspace is the image of
the concrete congruence group \(U^{N/2}(A)\) in \(J^1/H^1\).
It is present regardless of the later critical exponents, their
parities, or the number of intermediate approximation fields.

\hypertarget{w26:odd_capacity-actual-parameter-field-and-leading-level}{%
\KMlocalheading{\subsubsection}{1.1. Actual parameter field and leading
level}\label{w26:odd_capacity-actual-parameter-field-and-leading-level}}

By BK maximal-type existence, \(\pi\) contains a maximal simple type. Its
positive level follows from \(a(\pi )>n\).~Write its stratum as
\([A,N_{A},0,\beta ]\), with parameter field \(K=F[\beta ]\). BK 6.2.5 gives

\[
t(\pi)=n/e(K/F).
\]

Thus \(e(K/F)=n\).~Since \([K:F]\) divides \(n\), \(K/F\) is totally ramified of
degree \(n\) and has residue degree one. The principal-order assertion after
BK 6.2.5 gives \(e(A)=n\).~Accordingly A is the complete principal
hereditary order. The established conductor formula

\[
a(\pi)=n+nN_A/e(A)
\]

now implies \(N_{A}=N\). To see the normalization, take \(\psi_F\)
trivial on \(\mathfrak p_F\) and nontrivial on \(\mathcal O_F\).
Each radical grade has dimension \(n^2/e(A)\) over the residue field.
For the central type contained in \(\pi\), the index in
\cite[\S6.1, Lemma~2, p.~54]{w26:BushnellHenniart1999} is therefore
\(q^{N_A n^2/e(A)}\), where \(q\) is the residue cardinality.
Its exponent in the standard epsilon factor is \((1/2-s)/n\).
This gives \(a(\pi)-n=nN_A/e(A)\), as in the Block~161 calculation
\path{capacity/PRINCIPAL_ORDER_CONDUCTOR161.md} used in Block~165.

Put \(P=\operatorname{rad}(A)\), \(U^a(A)=1+P^a\) for \(a\ge 1\), and
\(m=N/2\).

\hypertarget{w26:odd_capacity-the-terminal-minimal-approximation-has-degree-p}{%
\KMlocalheading{\subsubsection}{1.2. The terminal minimal approximation has degree
p}\label{w26:odd_capacity-the-terminal-minimal-approximation-has-degree-p}}

Apply the defining-sequence construction BK 2.4.1--2 to \(\beta\). Write
\(\gamma\) for its terminal minimal approximation. Every transition has a
critical level \(c<N\), and \(\gamma\) has the same A-level \(N\) as \(\beta\).
All approximation residue degrees divide \(f(K/F)=1\), and all approximation
ramification degrees divide \(n\).~Therefore \(E=F[\gamma ]\) is totally
ramified of degree \(d\) dividing \(n\).

The scalar case is impossible: a scalar of \(F\) has A-valuation divisible
by \(n\), whereas \(v_{p}(N)=r-1\). Thus \(\gamma\) is noncentral and minimal in the
ordinary field sense. Its field valuation is

\[
-v_E(\gamma)=Nd/n.
\]

Minimality, by BK 1.4.14--15, requires \(\gcd (Nd/n,d)=1\). Since \(d\) is a
\(p\)-power and \(v_{p}(N)=r-1\), integrality first gives \(p|\) \(d\), while
coprimality forces \(d=p\).~Hence \(E/F\) is totally ramified of degree \(p\).

Set \(B=\operatorname{End}_{E}(F^{n})\), \(B_{\mathrm{order}}=A\cap B\), and \(Q=\operatorname{rad}(B_{\mathrm{order}})\). The same
complete lattice chain has period \(n/p\) over \(E\). Each P-grade has
\(k\)-dimension \(n\) and each Q-grade has \(k\)-dimension \(n/p\).~In particular,

\[
\dim_k\bigl(P^m/(Q^m+P^{m+1})\bigr)=n-n/p.
\]

No assertion that \(E\) is literally a subfield of the final field \(K\) is
needed. It is the actual minimal approximation field in the defining
sequence.

\hypertarget{w26:odd_capacity-the-high-subgroup-survives-every-approximation}{%
\KMlocalheading{\subsubsection}{1.3. The high subgroup survives every
approximation}\label{w26:odd_capacity-the-high-subgroup-survives-every-approximation}}

The minimal definitions BK 3.1.7--8 give

\[
J_{\mathrm{order}}(\gamma)=B_{\mathrm{order}}+P^m,\qquad H_{\mathrm{order}}(\gamma)=B_{\mathrm{order}}+P^{m+1}.
\]

At a nonminimal transition \(\beta _{i}\to \beta _{i+1}\), with critical level
\(c_{i}<N\), the recursive \(J\)-order definition uses the threshold
\(\lceil c_{i}/2\rceil\). Since \(\lceil c_{i}/2\rceil \le m\), the inclusion
\(P^{m}\subset J_{\mathrm{order}}(\beta _{i+1})\) implies \(P^{m}\subset J_{\mathrm{order}}(\beta _{i})\). Starting
at \(\gamma\), induction proves

\[
U^m(A)\subset J^1(\beta).
\]

For \(H\), BK 3.1.9(ii) states that
\(H^a(\beta_i)=H^a(\beta_{i+1})\) as soon as

\[
a\ge\lfloor c_i/2\rfloor+1.
\]

Every \(c_{i}\) is at most \(2m-1\), so this threshold is at most \(m\). Consequently

\[
H^m(\beta)=H^m(\gamma).
\]

Here \(H^{m}\) means \(H^1\cap U^m(A)\). Therefore the image \(S\) of
\(U^{m}(A)\) in \(W\) is canonically

\[
S=U^m(A)/H^m(\beta)=U^m(A)/H^m(\gamma)\cong P^m/(Q^m+P^{m+1}).
\]

The last group identification uses \(m\ge 1\), so multiplication is
additive modulo \(P^{m+1}\). Thus \(|\) \(S|=q^{n-n/p}\).

\hypertarget{w26:odd_capacity-its-actual-commutator-form-is-nondegenerate}{%
\KMlocalheading{\subsubsection}{1.4. Its actual commutator form is
nondegenerate}\label{w26:odd_capacity-its-actual-commutator-form-is-nondegenerate}}

Choose the actual simple character \(\theta\) contained in the type of \(\pi\). By
the standard deep-restriction property of simple characters, \(\theta\)
restricts to \(\psi _{\beta}\) on \(U^{m+1}(A)\). This follows directly from BK
3.2.1--4 by induction along the defining sequence.

For \(u,v\) in \(U^{m}(A)\), their group commutator is in
\(U^{2m}(A)=U^N(A)\), which lies in \(U^{m+1}(A)\). The
terminal approximation satisfies

\[
\beta-\gamma\in P^{1-N},
\]

because every critical level in the sequence is less than \(N\). Hence

\[
(\beta-\gamma)([u,v]-1)\in P.
\]

With the standard level-one additive character \(\psi _{A}=\psi _{F}\circ \operatorname{tr}_{A/F}\),
\(\psi _{A}\) is trivial on \(P\). We therefore have the exact equality

\[
\theta([u,v])=\psi_\beta([u,v])=\psi_\gamma([u,v]).
\]

The right side is the Heisenberg commutator pairing for the minimal
simple stratum of \(\gamma\). Its quotient
\(J^1(\gamma)/H^1(\gamma)\) is precisely
\(U^m(A)/H^m(\gamma)\), because
\(J^1(\gamma)=U^1(B_{\mathrm{order}})U^m(A)\), with
\(U^1(B_{\mathrm{order}})\subset H^1(\gamma)\). BK's nondegeneracy theorem for
simple-character commutators therefore says that the form on \(S\) is
nondegenerate.

For general \(k\), this is a nondegenerate alternating \(\mathbb F_p\)-form of
dimension \([k:\FF_p](n-n/p)\). For \(k=\FF_p\), it has dimension \(n-n/p\). This
proves the theorem.

The argument uses no self-pair conductor and no determination of the
later critical levels. Those invariants remain useful for finer
arithmetic identification, but they are not needed for this
finite-sector capacity claim.

\hypertarget{w26:odd_capacity-arbitrary-length-odd-prime-source-family}{%
\KMlocalheading{\subsection}{2. Arbitrary-length odd-prime source
family}\label{w26:odd_capacity-arbitrary-length-odd-prime-source-family}}

Fix an odd prime \(p\) and \(F=\mathbb F_p((t))\). Let the complete marked Weil source
\(\rho\) be an independent tensor product of \(r\) rank-\(p\) wild Heisenberg factors
at distinct positive levels

\[
0<h_1<\cdots<h_r,\qquad p\nmid h_i.
\]

Here independence means the stipulated balanced-central-product
description of the wild image is valid, and \(\rho |\) \(P_{F}\) is
irreducible. We do not infer independence from the inequalities alone.
Suppose the retained Tsushima source calculation
\cite[Definition~3.10 and Corollary~3.15]{Tsushima2024} supplies
the highest slope
\[
\operatorname{slope}(\rho)=(p+1)h_r/p.
\]
For example, take \(R(X)=X^p\) in each factor. In Tsushima's
notation \(d_R=p+1\) and \(e=1\). For the \(i\)-th factor let
\(m=(p+1)h_i\), which is prime to \(p\). Its Swan conductor is
\(m(p^e+1)/d_R=(p+1)h_i\), so its single slope is
\((p+1)h_i/p\). At the largest break every earlier factor is
trivial on the upper ramification group, whereas the last has no
fixed vector there by irreducibility and normality. Above that
break all factors are trivial. This proves the displayed slope in
this case. The later example with \(m=1\) has a different break.

Then \(\operatorname{rank}(\rho )=n=p^{r}\) and

\[
\operatorname{Swan}(\rho)=N=(p+1)p^{r-1}h_r.
\]

Let \(\Pi _{\mathrm{BH}}(\rho )\) denote the arithmetic
induction and descent candidate of Block~165, with its full prescribed
central character. We apply the construction to the complete
\(\rho\), including its scalar normalization.
For the construction, the central character and the standard
epsilon identity we use
\cite[\S\S2.2--2.4, especially Theorem~2.3(iv)--(v)]{w26:BushnellHenniart1999}.
The original statement assumes characteristic zero. For our field
we invoke Bushnell and Henniart's extension to positive characteristic
\cite[p.~8, Note on characteristic]{w42:BH}, which uses base change
and automorphic induction as developed in
\cite[Chapters III--IV]{w26:HenniartLemaire2011}.
For the original rank-nine example we give the details of the
construction in \path{capacity/ARITHMETIC_CONSTRUCTOR_AUDIT.md},
\S\S1 and 3--5. The candidate lies in the
torsion-one supercuspidal class, and its standard epsilon-function
property gives \(a(\Pi _{\mathrm{BH}}(\rho ))=n+N\). These are uses of the substantial
classical constructor, not consequences of finite Heisenberg algebra
alone and not a selection of an inverse LLC image.

For odd \(p\), \(N\) is even and \(v_{p}(N)=r-1\). The leading-layer theorem
therefore puts a symplectic space of dimension

\[
D=(p-1)p^{r-1}
\]

inside the actual Heisenberg quotient of a type in this same
\(\Pi _{\mathrm{BH}}(\rho )\).

The source packet is the orthogonal sum of \(r\) planes, so its symplectic
dimension is 2r. The elementary inequality

\[
(p-1)p^{r-1}\ge 2r
\]

holds for every odd \(p\) and \(r\ge 1\): it suffices that
\(3^{r-1}\ge r\), which follows by induction. Thus the actual
candidate's leading symplectic layer alone can receive the entire source
packet.

\hypertarget{w26:odd_capacity-full-characters-and-recovery-for-declared-c1}{%
\KMlocalheading{\subsubsection}{2.1. Full characters and recovery for declared
C=\{1\}}\label{w26:odd_capacity-full-characters-and-recovery-for-declared-c1}}

Work under the same finite scalar-pushout contract as
\path{SAME_CANDIDATE_ATTACHMENT165.md}: declared stabilizer \(C=\{1\}\), one
vertex, and full source character extensions retained, with no
requirement of literal old matrix-group inclusion or equality of old
numerical depths with host depths.

Let \(P_{\mathrm{src}}\) be the balanced \(\mathbb C^\times\)-central product of the \(r\) supplied full
source character extensions. Its quotient \(V_{\mathrm{src}}\) has dimension 2r over
\(\mathbb F_p\) and its central-character-one Heisenberg representation has
dimension \(p^{r}=n\).~Choose a symplectic embedding \(V_{\mathrm{src}}\to S\subset W\).

The \(\mathbb C^\times\)-pushout of the actual type character, restricted to this
subspace, has the same alternating commutator as \(P_{\mathrm{src}}\). The retained
extension theorem supplies a center-fixing isomorphism from \(P_{\mathrm{src}}\) to
that restriction. Consequently every source \(h\in H_{i}^{1}\) is carried to
the scalar \(\theta _{i}(h)\), preserving the full character value. No shallow
source values are discarded.

Let \(V\) be the image and write \(W=V\perp V_{\perp}\). Stone--von Neumann gives

\[
\eta_W\cong\eta_{\mathrm{src}}\otimes\eta_{\perp}.
\]

Choose a line in \(\eta _{\perp}\) and the corresponding rank-\(n\) projector \(e\) in
the actual finite Heisenberg image algebra. Then \(e\) \(\eta _{W}\cong \eta _{\mathrm{src}}\).
Applying the retained Block 159 induction/idempotent theorem to the
unchanged actual extended type \(\Lambda\) in \(\Pi _{\mathrm{BH}}(\rho )\) recovers \(\Lambda\) and
then this exact \(\Pi _{\mathrm{BH}}(\rho )\). All source normalization and the actual
noncompact scalar remain fixed.

This proves same-candidate finite attachment for arbitrary \(r\) in this
\(C=\{1\}\) odd-prime family. Original H5, when supplied for this same
candidate, remains exactly the original conditional comparison premise.
We do not prove it here.

\hypertarget{w26:odd_capacity-first-new-rank-gl_27}{%
\KMlocalheading{\subsubsection}{2.2. The case of \texorpdfstring{\(\mathrm{GL}_{27}\)}{GL27}}\label{w26:odd_capacity-first-new-rank-gl_27}}

For \(p=3,r=3\), the source has rank 27 and \(V_{\mathrm{src}}\) has dimension 6. Put \(h=h_{3}\)
with \(3\nmid h\). The actual candidate has

\[
N=36h,\qquad m=18h,\qquad\dim_{\mathbb F_3}S=27-9=18.
\]

Thus its high layer contains the entire three-plane source packet. At
least a \(3^{9}\)-dimensional Heisenberg contribution is present, while the
required source sector has dimension \(27=3^{3}\). The six surplus
symplectic pairs can be projected onto a line in their representation,
together with any additional lower layers. This proves the required
capacity and sector realization for the new rank 27 family without
solving its two possible lower critical levels.

In particular, for \((h_{1},h_{2},h_{3})=(1,2,4)\), \(N=144\) and the same high
subspace has dimension 18. These numbers are a specialization of the
universal proof, not a numerical experiment.

\hypertarget{w26:odd_capacity-why-trying-to-force-every-critical-level-was-unnecessary}{%
\KMlocalheading{\subsection}{3. Why trying to force every critical level was
unnecessary}\label{w26:odd_capacity-why-trying-to-force-every-critical-level-was-unnecessary}}

At rank 27, a hypothetical complete degree pattern \(27\to 9\to 3\) has leading
level \(N=36h_{3}\) and lower critical levels \(a<b<N\). The
standard full-profile conductor count would give

\[
\operatorname{Swan}(\operatorname{End}\rho)=18N+6b+2a.
\]

Comparing with the stipulated source formula \(8(h_{1}+9h_{2}+81h_{3})\) only
gives

\[
a+3b=4h_1+36h_2.
\]

That single linear relation does not determine both \(a\) and \(b\), and by
itself does not force each parity. Nor does it establish that all three
degrees occur rather than skipping degree 9. This observation is only a
warning about the insufficient equations; it is not presented as an
arithmetic counterexample or as existence of every numerical profile
satisfying the equation.

The leading-layer theorem bypasses these unresolved profile choices. It
supplies a fixed nondegenerate high subspace in every actual candidate
with the two required invariants.

\hypertarget{w26:odd_capacity-dyadic-capacity-boundary}{%
\KMlocalheading{\subsection}{4. Dyadic capacity
boundary}\label{w26:odd_capacity-dyadic-capacity-boundary}}

The leading-layer theorem itself is valid at \(p=2\). If an actual
torsion-one candidate of rank \(2^{r}\) has

\[
N=3\cdot2^{r-1}h,\qquad h\ \text{odd},\qquad r\ge2,
\]

then its high subspace has dimension \(2^{r-1}\) over \(\mathbb F_2\). This alone is
at least 2r for \(r\ge 4\), with equality at \(r=4\). It does not
supply enough capacity by itself for \(r=2\) or 3. For \(r=1\), \(N\) is odd and this
theorem does not apply.

This is a capacity statement only. Applying it to a dyadic source
requires the actual source family, its arithmetic candidate and whatever
quadratic/phase markings the original contract requires. No universal
dyadic attachment theorem is claimed from dimension alone.

\hypertarget{w26:odd_capacity-boundaries-that-remain}{%
\KMlocalheading{\subsection}{5. Boundaries that remain}\label{w26:odd_capacity-boundaries-that-remain}}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The full character attachment here is through center-fixing
  scalar-pushout maps. Literal embeddings of prescribed old arithmetic
  matrix groups are not proved.
\item
  No nontrivial prescribed stabilizer action is attached. Capacity does
  not imply equivariant placement.
\item
  All planes may be placed in the leading host layer. Preservation of
  supplied numerical ramification depths, or a specified map into
  individual host depth layers, would be an additional requirement and
  is not claimed.
\item
  General packet transport graphs are not handled here. The statement is
  for \(C=\{1\}\) and one vertex.
\item
  The arithmetic induction/descent theorem is an explicit major external
  input. This is a new capacity/attachment consequence for its actual
  output, not a new elementary reconstruction of that classical
  constructor.
\item
  H5 remains conditional and refers to that unchanged actual candidate.
\item We introduce no additional pair-factor premise.

\end{enumerate}

\hypertarget{w26:odd_capacity-primary-locators-and-retained-dependencies}{%
\KMlocalheading{\subsection}{6. Primary locators and retained
dependencies}\label{w26:odd_capacity-primary-locators-and-retained-dependencies}}

The authorized primary BK text was read at these exact results:
1.4.14--15 (minimality), 2.4.1--2 (defining sequence and degree
divisibility), 3.1.7--9 (recursive orders and high-depth equality),
3.2.1--4 (deep restriction of simple characters), 3.4.1 (nondegenerate
Heisenberg commutator), and 6.2.5 with the following paragraph (torsion
number and principal period).

The standard conductor calculation of Block~161 uses
\cite[\S6.1, Lemma~2]{w26:BushnellHenniart1999}. The arithmetic
construction used in Block~165 has the separate inputs specified
above. We use the finite scalar pushout and sector recovery under
the hypotheses recorded in \path{capacity/LEADING_LAYER_CAPACITY166.md}.
That record identifies the earlier argument as
\path{SAME_CANDIDATE_ATTACHMENT165.md}.
%
\par

\section{Actual scalar inertia phases and finite-cover descent}\label{app:26:E}\label{w26:app:odd_scalar}

Evidence: ordinary proof using rank-one reciprocity, the given central
character, and elementary finite group arguments. The result constructs
actual central matrix operators through a finite cover and proves their
descent. It does not construct a new arithmetic candidate or alter a
canonical \(\beta\) extension.

\hypertarget{w26:odd_scalar-exact-statement}{%
\KMlocalheading{\subsection}{1. Exact statement}\label{w26:odd_scalar-exact-statement}}

Let \(F\) be a nonarchimedean local field with residue field \(k\) of
cardinality \(q\) and residue characteristic \(p\).~Put \(Q=q-1\) and \(n=p^{r}\),
allowing \(r=0\). Let \(\rho :W_{F}\to \operatorname{GL}_{n}(\mathbb C)\) be a smooth Weil
representation with finite inertia image. Use the fixed reciprocity
convention identifying its determinant with a character \(\omega :F^\times\)
\(\to\) \(\mathbb C^\times\).

Let \(C\) be a finite group of order prime to \(p\), and suppose its prescribed
operators on the \textbf{full source carrier} are

\[
\Omega_{\mathrm{src}}(c)=\chi(c)I_n,
\]

where \(\chi\) is a character and each \(\Omega _{\mathrm{src}}(c)\) belongs to the actual
matrix image \(\rho (I_{F})\). A finite cyclic scalar tame image is the
intended example. This hypothesis refers to actual source operators, not
freely chosen phases on an unrelated multiplicity-space factor.

Let \(\Pi\) be any already constructed irreducible smooth \(\operatorname{GL}_{n}(F)\)
representation with central character \(\omega\). Suppose it has its supplied
actual inducing representation \(\Lambda\) on \(N\), with \(F^\times\) contained in \(N\), and
an attached finite sector \(E=e\Lambda\) realizing the prescribed source
Heisenberg packet. Assume the prescribed \(C\) action on the source scalar
extension is trivial, and that the honest scalar phase on the packet is
the same \(\chi\) above.

\textbf{Theorem.} There is a finite group \(\widetilde C\) surjecting onto \(C\) and
a genuine homomorphism

\[
g\colon\widetilde C\longrightarrow F^\times I_n\subseteq N
\]

whose action on \(\Lambda\) and on \(\Pi\) descends to the prescribed honest \(C\)
action \(\chi (c)I\). Every finite sector is stable under this action. Any
center-preserving Heisenberg attachment and its intertwiner are
\(C\)-equivariant. The retained sector-induction recovery maps recover the
same \(\Lambda\) and \(\Pi\) equivariantly. All actual inducing data, including
the fixed canonical \(\beta\) extension, remain unchanged.

The arithmetic action is supplied by actual central matrices, with an
explicit finite-cover descent. The theorem does not assert that \(C\) itself
embeds as a matrix subgroup. Such an embedding can fail even for a
genuine scalar tame source, as Section 4 shows.

\hypertarget{w26:odd_scalar-construction-and-proof}{%
\KMlocalheading{\subsection}{2. Construction and proof}\label{w26:odd_scalar-construction-and-proof}}

Let \(D=k^\times\), and let \(\operatorname{Teich}:D\to \mathcal O_F^\times\) be the canonical
multiplicative lift. For \(p=2\) this is still the prime-to-p root-of-unity
subgroup. When \(q=2\), \(D\) is trivial and the argument below forces \(\chi\)
trivial as well.

Local reciprocity identifies the determinant image of inertia with

\[
\det\rho(I_F)=\omega(\mathcal O_F^\times).
\]

The unit group decomposes as

\[
\mathcal O_F^\times=\operatorname{Teich}(D)\times U_F^1.
\]

The smooth character image \(\omega (U_{F}^{1})\) is a finite \(p\)-group, while
\(\omega (\operatorname{Teich}(D))\) has order prime to \(p\).~Therefore the prime-to-p elements
of \(\omega (\mathcal O_F^\times)\) are exactly \(\omega (\operatorname{Teich}(D))\).

For every \(c\) in \(C\), the actual-source hypothesis implies

\[
\chi(c)^n=\det(\Omega_{\mathrm{src}}(c))\in\det\rho(I_F).
\]

This value has order prime to \(p\), and hence lies in \(\omega (\operatorname{Teich}(D))\).
Since \(n\) is a \(p\)-power and \(\chi (C)\) has order prime to \(p\), the map \(z\)
\(\to\) \(z^{n}\) permutes \(\chi (C)\). Consequently

\[
\chi(C)\subseteq\omega(\operatorname{Teich}(D)).\tag*{(1)}
\]

In particular every source phase has order dividing \(Q\). This conclusion
does not require selecting a splitting of the tame quotient or choosing
Frobenius representatives.

Choose an integer \(k_{0}\) with \(n\) \(k_{0}\) congruent to 1 modulo \(Q\). When \(Q=1\) take
\(k_{0}=1\). Define

\[
\delta(u)=\omega(\operatorname{Teich}(u))^{k_0},\qquad u\in D.
\]

Because exponentiation by \(k_{0}\) is an automorphism on every group of
roots of unity of order dividing \(Q\), \(\delta (D)=\omega (\operatorname{Teich}(D))\). Define the
finite fiber product

\[
\widetilde C=\{(c,u)\in C\times D:\chi(c)=\delta(u)\}.\tag*{(2)}
\]

It is a subgroup, and projection \(\operatorname{pr}:\widetilde C\to C\) is
surjective by (1). Define the actual central matrix homomorphism

\[
g(c,u)=\operatorname{Teich}(u^{k_0}) I_n.\tag*{(3)}
\]

Its action on \(\Lambda\) and \(\Pi\) is the central-character scalar

\[
\Lambda(g(c,u))=\omega(\operatorname{Teich}(u^{k_0}))I=\delta(u)I=\chi(c)I.\tag*{(4)}
\]

If (1,u) belongs to ker pr, (4) is the identity. Hence the represented
action factors uniquely through \(C\). It is exactly the prescribed source
action. Although selecting a particular matrix representative for \(c\) may
require a choice of \(u\), the represented operator is independent of that
choice. Changing \(k_{0}\) by a multiple of \(Q\) leaves (3) unchanged.

All matrices (3) are central. Their conjugation on actual groups,
characters, and scalar pushouts is therefore the identity, and their
\(\Lambda\) operators are scalar. Thus they preserve every \(e\) and every sector
\(E\). The source extension action is also the identity by hypothesis, so
any attachment of those scalar extensions is equivariant. Both honest
carrier actions are \(\chi (c)I\), so every Heisenberg intertwiner intertwines
\(C\) without a new phase choice.

For the recovery step, put \(P=\{a\in N:\Lambda(a)e\Lambda(a)^{-1}=e\}\).
Then \(F^\times\) is contained in \(P\). The retained maps

\[
\Phi\colon\operatorname{Ind}_P^N E\longrightarrow\Lambda,\qquad j\colon\Lambda\longrightarrow\operatorname{Ind}_P^N E
\]

are \(N\)-equivariant. They therefore commute with all actual matrices (3),
and ker pr also acts trivially on \(\operatorname{Ind}_{P}^{N}\) \(E\): its matrices are
central elements of \(P\) acting trivially on \(E\), hence trivially on every
induced translate. Thus the equality descends through pr to \(C\). The
recovering idempotent, and then compact induction to \(\operatorname{GL}_{n}(F)\), preserve
this equivariance. They recover the same fixed \(\Lambda\) and \(\Pi\). QED.

\hypertarget{w26:odd_scalar-what-this-closes-and-what-it-does-not}{%
\KMlocalheading{\subsection}{3. What this closes and what it does
not}\label{w26:odd_scalar-what-this-closes-and-what-it-does-not}}

For a source packet whose marked tensor carrier is the entire rank-\(n\)
source, this proves the stabilizer step whenever its genuine tame
operators are scalar and an actual host with the correct central
character and full-character attachment is already present. There is no
remaining scalar-phase equation to solve in that situation: the
determinant and central character supply it.

If only the source symplectic \(C\) action is known to be trivial, the
preceding \path{STABILIZER_CONTRACT166.md} proves triviality of its
full scalar-extension action for prime-to-p \(C\). Schur then gives a scalar
packet character. To apply the present theorem one must still identify
that character with the action of actual inertia on the full source.
That identification holds when the supplied honest packet carrier is the
whole source carrier. It is not automatic for a proper
multiplicity-space factor, whose omitted factor can contribute to the
determinant.

For several factors the total packet character is the product of the
supplied factor characters. The theorem matches that product on the
whole attached packet. It does not represent independent factor actions
by distinct central matrices unless those additional marked actions are
separately specified and verified.

The result uses the fixed full inducing representation \(\Lambda\). If
\(\Lambda |\) \(J=\kappa _{\mathrm{can}}\) tensor \(\sigma\), then \(\kappa _{\mathrm{can}}\) and \(\sigma\) are
both unchanged. Equation~(4) concerns \(\Lambda\), and does not assert that
\(\kappa _{\mathrm{can}}\) alone has the same scalar character. A contract prescribing
an action specifically on the canonical \(\beta\) extension requires that
distinction to remain explicit.

No nontrivial source symplectic action is realized here. No new base
candidate, new H5 comparison, dyadic quadratic refinement, or general
rank theorem is claimed. Existing quadratic refinements are preserved
because the actual central conjugation action is the identity.

\hypertarget{w26:odd_scalar-why-a-direct-map-c-into-residue-units-is-too-strong}{%
\KMlocalheading{\subsection}{4. Why a direct map C into residue units is too
strong}\label{w26:odd_scalar-why-a-direct-map-c-into-residue-units-is-too-strong}}

Take \(q=5\), \(n=5^{r}\), and let \(\omega\) on \(k^\times =\mathbb F_5^\times\) be the quadratic character.
Let \(C=C_2\) and let \(\chi\) be its nontrivial character. Such scalar tame
behavior is obtained by twisting a tame-trivial rank-\(5^{r}\) source by
the quadratic tame character, whenever such a source is supplied; the
retained odd-prime two-factor family supplies rank 25 examples.

A group homomorphism \(a\colon C_2\to\mathbb F_5^\times\) must send its generator
to 1 or -1. Both have quadratic character 1. Consequently

\[
\omega(a(c))=\chi(c)^n
\]

is impossible at the nontrivial \(c\), since \(n\) is odd. The proposed direct
section is not forced by genuine scalar tame source data. Reciprocity
supplies a quotient of residue units; that quotient need not split.

The construction above still works. Here \(k_{0}=1\) modulo 4, \(\widetilde C\) is the
cyclic group of order 4, and its central matrices act by the quadratic
character. The kernel of \(\widetilde C\to C_2\) acts trivially on
the fixed candidate, so the actual operator action descends correctly.
This example explains why finite-cover descent is necessary rather than
a cosmetic reformulation.

\hypertarget{w26:odd_scalar-dependencies-and-review-status}{%
\subsection{Dependencies and review
status}\label{w26:odd_scalar-dependencies-and-review-status}}

External input: rank-one local class field theory, with the same fixed
normalization used for \(\omega =\det\) \(\rho\); the existing actual candidate's
central character identity; the retained sector recovery theorem. The
finite-cover construction and its descent are proved above and use no
local Langlands candidate selection. No computation is needed. This
version has undergone author self-review; a parent audit is requested.

%
\par

\section{The precise stabilizer-action contract and normalizer obstruction}\label{app:26:F}\label{w26:app:stabilizer_contract}

Evidence: direct audit of the original statement, a new elementary
reduction, and an explicit actual-source/actual-type H1--H2 witness.
We use the earlier artifacts as sources. Class-wide arithmetic realization and an H5 witness remain open.

\textbf{Primary audit verdict:} incomplete, with the smallest missing
implication being the identification of the declared finite action with
the action intended on a newly constructed common arithmetic candidate.
The original text does not define that identification by a common matrix
normalizer.

\hypertarget{w26:stabilizer_contract-exact-contract-and-what-is-already-an-input}{%
\KMlocalheading{\subsection}{1. Exact contract, and what is already an
input}\label{w26:stabilizer_contract-exact-contract-and-what-is-already-an-input}}

The controlling text is
\path{closure_attempt162/inputs/original_reading.txt}:

\begin{itemize}
\tightlist
\item
  Proposition 9.8, starting line 4834: a finite group acting by
  automorphisms of the one-break Clifford datum acts symplectically on
  its intrinsic envelope.
\item
  Definition 11.1, lines 4911--4923: a bridge supplies an equivariant
  isometry to an actual type quotient for a finite cyclic stabilizer \(C\),
  with common central character and additional dyadic lift data.
\item
  Proposition 11.3 and Theorem 11.5: once the two honest cyclic actions
  are chosen, their discrepancy is a character, killed by
  generator-phase equality.
\item
  Theorem 15.4 and Theorem 16.2: breakwise comparisons and transports are
  supplied and tensored. They do not construct a common arithmetic host
  from separate actual type targets.
\end{itemize}

Thus H2 and H3 already settle the finite action comparison \textbf{on
each supplied break target}. They do not leave a second free stabilizer
action to invent on that same target. Their transport into a new common
arithmetic type is another assertion. Neither a map \(C\) into its matrix
normalizer nor arbitrary transported operators are identified with that
assertion by the original text.

The cyclic group in Definition 11.1 is not explicitly required there to
have order prime to \(p\).~The reduction below assumes that order condition;
it applies to the declared tame prime-to-p case, and cannot silently be
applied to an arbitrary finite-order Frobenius operator.

\hypertarget{w26:stabilizer_contract-full-scalar-extension-rigidity-for-a-native-tame-action}{%
\KMlocalheading{\subsection}{2. Full scalar-extension rigidity for a native tame
action}\label{w26:stabilizer_contract-full-scalar-extension-rigidity-for-a-native-tame-action}}

Let an actual maximal simple type in \(\operatorname{GL}_{n}(F)\) have a totally ramified
parameter field \(K/F\) of degree \(n=p^{r}\) and residue matrix rank one. Let

\[
W=J^1/H^1,\qquad P=(\mathbb C^\times\times J^1)/\{(\theta(h)^{-1},h):h\in H^1\},
\]

and let \(\eta\) be its irreducible Heisenberg representation. Let \(C\) be
finite of order prime to \(p\).~Suppose the \(C\) action on \(P\) fixes the scalar
center and is genuinely induced by character-preserving matrix
normalizers of this type. It is enough that it is an honest action whose
action on \(W\) comes from those normalizers. Then:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(C\) acts trivially on \(W\).
\item
  \(C\) acts trivially on the full scalar extension \(P\).
\item
  Every honest \(C\) action \(\Omega\) on \(\eta\) implementing this action is
  \(\Omega (c)=\chi (c)I\) for one character \(\chi\) of \(C\).
\end{enumerate}

\textbf{Proof.} The retained normalizer theorem in Block 162 gives

\[
N=K^\times J^1,\qquad N/(F^\times J^1)=\mathbb Z/n\mathbb Z.
\]

The action on \(W\) factors through this cyclic \(p\)-group, so a homomorphic
image of the prime-to-p group \(C\) is trivial.

For any central extension \(P\) of the elementary abelian \(p\)-group \(W\) by \(\mathbb C^\times\),
the kernel of

\[
\operatorname{Aut}_{\mathbb C^\times}(P)\longrightarrow\operatorname{Aut}(W)
\]

is naturally \(\operatorname{Hom}(W,\mathbb C^\times )\). Indeed, an automorphism \(\phi\) fixing the quotient
and the center has \(\phi (x)=a(\bar x)x\). The scalar a is independent of the
lift \(x\) and multiplication shows that a is a character. Conversely every
such character defines an automorphism. Since \(W\) has exponent \(p\), this
kernel is a finite elementary abelian \(p\)-group. The action of \(C\) lies in
this kernel and therefore is trivial. Finally an implementing operator
commutes with the irreducible \(P\) action, so is scalar by Schur. Honesty
makes its scalar a character. QED.

This strengthens the earlier \(W\)-level obstruction: passing to the full
scalar pushout cannot hide a nontrivial native prime-to-p action above
an identity quotient action.

\hypertarget{w26:stabilizer_contract-exact-attachment-criterion-in-this-native-setting}{%
\KMlocalheading{\subsection}{3. Exact attachment criterion in this native
setting}\label{w26:stabilizer_contract-exact-attachment-criterion-in-this-native-setting}}

Suppose a marked source scalar extension \(P_{\mathrm{src}}\) has a symplectic
embedding into \(W\), and an actual finite sector of \(\eta\) realizes that
extension. Fix its center-preserving attachment and a Heisenberg
intertwiner \(T\). If the host has the native tame action of Section 2, the
attachment intertwines the full honest \(C\) actions if and only if

\[
\text{the source action on }P_{\mathrm{src}}\text{ is trivial, and }\chi_{\mathrm{src}}=\chi_{\mathrm{host}}.
\]

Necessity follows from equivariance and Section 2. For sufficiency,
trivial extension actions make both honest carrier actions scalar by
Schur, and equal characters commute through every Heisenberg
intertwiner. Any sector is stable under the scalar host action.

If the source \(C\) action on its symplectic quotient is trivial, its action
on the full scalar extension is already trivial by the Hom-kernel
argument. For several break factors, the source character is the product
of their characters. Thus the criterion is a single scalar-character
equality, rather than a further system of symplectic placement
equations.

This applies to the original \(C=\{1\}\) fixture immediately. For nontrivial
\(C\), H3 equates source and \textbf{supplied break-target} phases. It does
not equate their product with a separately built common host's phase
without a dictionary. We do not change a fixed canonical \(\beta\) extension
to enforce this equality.

\hypertarget{w26:stabilizer_contract-h2-and-matching-carrier-dimensions-do-not-force-trivial-c}{%
\KMlocalheading{\subsection}{4. H2 and matching carrier dimensions do not force trivial
C}\label{w26:stabilizer_contract-h2-and-matching-carrier-dimensions-do-not-force-trivial-c}}

Here is an actual H1--H2 witness under the literal original allowance of
separate type targets. It is not a claimed H5-admitted input, and does
not assert equal ambient matrix ranks for source and break target.

Take \(F=\mathbb F_p((t))\), \(p\) odd. In Tsushima's construction
\cite{Tsushima2024} we take \(R(X)=X^{p}\) and \(m=1\).
Definition~3.1 gives the field data and Definition~3.10 defines
the Weil representation. Lemmas~2.6, 2.8 and 3.9 give the
Heisenberg group and its irreducible wild action in rank \(p\).
Lemma~3.12 concerns the Frobenius eigenvalues, while Lemma~3.14
and Corollary~3.15 give the ramification calculation. Here
\(d_R=p+1\), so the Swan conductor is one. Its wild image is extraspecial of order \(p^{3}\).
The source envelope is a symplectic plane, and its actual tame image
\(C=\mu _{p+1}\) acts by multiplication on the roots of \(X^{p^{2}}+X\). This
action is nontrivial and has order \(p+1\). The source's finite Heisenberg
carrier has dimension \(p\).

For the actual type target, take the unramified quadratic extension \(E/F\)
and the maximal order \(A=\operatorname{End}_{\mathcal O_F}(\mathcal O_E)\). Let \(\beta =t^{-2}a\), where a is a
unit generating the residue extension. This is a minimal simple stratum
of even level two. The standard minimal simple-character formulas give

\[
\begin{gathered}
J^1=U_A^1,\qquad H^1=U_E^1 U_A^2,\\W_\theta=\operatorname{End}_{\mathbb F_p}(\mathbb F_{p^2})/\mathbb F_{p^2},\qquad\dim_{\mathbb F_p}W_\theta=2,\qquad\dim\eta_\theta=p.
\end{gathered}
\]

These are actual groups of a simple character, not an abstract
replacement. The type residue units act by conjugation. Write
\(\sigma (x)=x^{p}\) and decompose

\[
\operatorname{End}_{\mathbb F_p}(\mathbb F_{p^2})=\mathbb F_{p^2}\oplus\mathbb F_{p^2}\sigma.
\]

On the quotient represented by \(b\) \(\sigma\), conjugation by \(u\) in \(\mathbb F_{p^2}^\times\) is

\[
b\longmapsto u^{1-p}b.
\]

Its image is the norm-one torus, of order \(p+1\). Consequently the actual
projective residue action of \(\mathbb F_{p^2}^\times /\mathbb F_p^\times\) on the two-dimensional quotient is
nontrivial. It has the same symplectic \(C\)-module as the source: identify
the cyclic groups using the displayed ratio map. The two invariant
alternating forms differ by a nonzero \(\mathbb F_p\) scalar, and multiplication by
\(\lambda\) in \(\mathbb F_{p^2}^\times\) rescales an alternating form by \(\operatorname{Norm}(\lambda )\).
Surjectivity of the norm gives an equivariant symplectic isometry.

This supplies the actual source, actual type quotient, matching degree-\(p\)
Heisenberg carriers, and nontrivial equivariant H2 action. For \(p=3\), \(C\)
has order 4 and the action is an irreducible rotation of the \(\mathbb F_3\) plane.

The target here is in \(\operatorname{GL}_{2}(F)\), while the source has rank \(p\).~This is
permitted by the literal breakwise definitions, which contain no
relation between the individual type targets' ambient ranks. Block 161
already recorded that exact omission. If a stricter intended contract
requires every break target in a specified \(\operatorname{GL}_{p^{r}}(F)\), this example
does not settle that stricter question. We have not supplied H5 for a
common candidate or certified fixed canonical \(\beta\)-extension phases for
this example. It refutes only the proposed inference that actual H2 plus
equality of finite carrier dimensions forces \(C\) trivial.

\hypertarget{w26:stabilizer_contract-result-for-the-next-construction-attempt}{%
\KMlocalheading{\subsection}{5. Result for the next construction
attempt}\label{w26:stabilizer_contract-result-for-the-next-construction-attempt}}

There are three distinct cases:

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Given contract
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Exact remaining issue
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Original C=\{1\} fixture & No stabilizer issue remains. \\
Native prime-to-p C action in a degree-\(p^r\) totally ramified host &
Source extension action must be trivial; then compare one scalar
character. \\
Nontrivial source symplectic C action under the original finite contract
& A common-host arithmetic action dictionary is needed. Requiring an
inner normalizer makes this impossible for the preceding host;
transporting external operators alone was already done in 161. \\
\end{longtable}

Thus ``solve arbitrary nontrivial stabilizer attachment by adjusting the
current totally ramified binder'' is not a viable native-inner target.
That is a precise failure of that stronger construction route, not a
refutation of 16.2.

\hypertarget{w26:stabilizer_contract-evidence-and-self-review}{%
\subsection{Scope of the low-rank calculation}\label{w26:stabilizer_contract-evidence-and-self-review}}

We use the original Sections~9--11 and 15--16, the normalizer
theorem of Block~162, the base realization and attachment of
Block~165 for the same candidate, Tsushima's construction
\cite{Tsushima2024} and the minimal-stratum group formulas.
The new Hom-kernel lemma and
attachment criterion are ordinary elementary proofs. The witness uses
the displayed arithmetic constructor inputs, not a numerical experiment.
We reviewed this note ourselves. It still awaits independent review.

Self-review explicitly checked: the prime-to-p qualification, honest
action versus projective implementers, center-fixed scalar extension
automorphisms, separate target rank versus original rank, and the
absence of an H5 witness.
%
\par

\clearpage
\section{Dyadic synthesis and all-length assembly scope}\label{app:26:G}\label{w26:app:dyadic_synthesis}

\KMevidence{Source note}5 October 2026. Base: the final reviewed Block 166, pinned in
\path{TARGET167.md}. Evidence: ordinary mathematical proof and
independent component reviews. The universal assertion of Conjecture~66 remains open.

\hypertarget{w26:dyadic_synthesis-combined-arithmetic-theorem}{%
\KMlocalheading{\subsection}{1. Combined arithmetic
theorem}\label{w26:dyadic_synthesis-combined-arithmetic-theorem}}

Let \(F=\mathbb F_2((t))\), fix an additive character \(\psi_F\) of
conductor \(t\mathcal O_F\), and take increasing odd positive integers
\(h_1<\cdots<h_d\). Put \[
q_i=3h_i,\qquad N=2^d,\qquad n_j=2^{d-j}q_{d-j+1}.
\] There is an explicit \(\beta\in M_N(F)\) generating a separable
totally ramified degree-\(N\) field that normalizes the complete lattice
chain. It gives a maximal simple stratum with leading level \(n_1\),
final critical exponent \(-q_1\), and successive approximation-field
degrees \(2,4,\ldots,2^d\), with critical levels \(n_2,\ldots,n_d\).

The actual stratum admits a full simple character \(\theta\) trivial on
\(U_F^1\). Its canonical \(\beta\) extension can be completed to an actual
irreducible admissible supercuspidal \(\pi\) of \(\mathrm{GL}_N(F)\)
with any prescribed smooth central quasicharacter \(\omega\) trivial on
\(U_F^1\), provided the noncompact completion is free or already
compatible. Over this residue field, such \(\omega\) is unramified.

For this same constructed candidate, \[
\begin{aligned}
t(\pi)&=1,& \operatorname{Sw}(\pi)&=3\,2^{d-1}h_d,\\
\dim_{\mathbb F_2}W&=N-2,&
\dim\eta&=2^{N/2-1},\qquad W=J^1/H^1,\\
a(\pi^\vee\times\pi)
 &=N^2-1+\sum_{i=1}^d3\,4^{i-1}h_i.
\end{aligned}
\] Matching these profiles does not identify the source, its endo-class,
or the pair factors in original H5.

\hypertarget{w26:dyadic_synthesis-the-explicit-construction-and-its-depth-invariant}{%
\KMlocalheading{\subsection}{2. The explicit construction and its depth
invariant}\label{w26:dyadic_synthesis-the-explicit-construction-and-its-depth-invariant}}

At a recursive coefficient field \(L\) of characteristic two, with
residue field \(\mathbb F_2\) and uniformizer \(t_L\), put \[
E=L(\alpha),\qquad \alpha^2-\alpha=t_L^{-q},\qquad
a=(q+1)/2,\qquad z=t_L^a\alpha.
\] The extension is separable and totally ramified of degree two; \(z\)
is a uniformizer and \[
z^2+t_L^az+t_L=0,\qquad \operatorname{Tr}_{E/L}(\alpha)=1.
\] For constant-coefficient projection \(P_0\) in the basis \(1,z\), the
normalized trace corestriction and exact filtered right inverse are \[
\kappa=\alpha^{-1},\qquad s=\kappa\operatorname{pr},\qquad
s(P_0)=t_L/z^2,\qquad
\operatorname{Lift}_E(C)=(z^2/t_L)CP_0.
\] They satisfy \(s(\operatorname{Lift}_E(C))=C\), preserve the exact
filtration valuation, and give the identity \[
\operatorname{tr}_L\operatorname{Lift}_E(C)
 =\operatorname{Tr}_{E/L}
   \bigl(\alpha\operatorname{tr}_E C\bigr).
\] The actual recursive matrix is \[
B(L,t_L;h_1,\ldots,h_d)
 =\alpha I_{2^{d-1}}+
   \operatorname{Lift}_E\bigl(B(E,z;h_1,\ldots,h_{d-1})\bigr),
\] with multiplication by \(\alpha\) as the rank-two base case.

Every native constructor has trace one. At every next native rank, the
preceding parameter amplified by two has trace zero, so the native
correction also has trace one. At full ambient rank, the earlier
amplified approximations instead have trace zero and the final one has
trace one. These are different statements; no amplified trace is used as
a substitute for the native trace needed in character construction.

At an inductive field step \(d\ge2\), set \(n=2^{d-1}q_d\),
\(R=2^{d-2}q_{d-1}\). Then \(n>2R\) and \(-2R>-n-q_1\). BK Remark 2.2.7
gives the maximal field generated by the actual displayed matrix.
Literal truncation and the filtered lift give the defining sequence.
Nonzero native trace also proves separability: the irreducible
characteristic polynomial has a nonzero coefficient of \(X^{N-1}\), so
its derivative is nonzero. See \path{tower/DYADIC_AS_TOWER167.md}
for all field and filtration details.

The replacement for trace zero is the depth inequality \[
\boxed{v_F(\operatorname{tr}\delta)+s\ge1.}
\] It makes the additive correction trivial on scalar \(U_F^s\), because
\((u-1)\operatorname{tr}\delta\in t\mathcal O_F\). Our native
corrections have trace one, so the inequality holds at \(s=1\). This is
the exact source-to-target transfer of the weighted-visibility
principle; the Euler coefficient theorem is motivation, not an input to
the arithmetic proof. In characteristic two, the weights are uniformizer
depths, rather than integer powers of two in the coefficient field.

\hypertarget{w26:dyadic_synthesis-full-characters-including-the-odd-critical-endpoint}{%
\KMlocalheading{\subsection}{3. Full characters, including the odd critical
endpoint}\label{w26:dyadic_synthesis-full-characters-including-the-odd-critical-endpoint}}

At the minimal rank-two base, extend the forced character on
\(U_E^{(q+1)/2}\) to \(U_E^1\), imposing triviality on \(U_F^1\). The
prescriptions agree on their intersection because the parameter trace is
one and \(\psi_F(u-1)=1\). This is an actual finite abelian character
extension and gives the full minimal simple character.

For a later native step, first transfer the full beta-determinant unit
character to multiplicity two. BK 3.6.13(ii) and 3.6.14 give, on scalar
units, \[
\Theta_j(uI)=\theta_j(u^2)=1.
\] For odd critical level \(r\), use \(m=\lfloor r/2\rfloor\) and
\(D=H^{m+1}(\beta)=H^{m+1}(\gamma)\). The endpoint is valid because
\(2(m+1)-r=1\): the additive-character cross term lies in the radical on
which the matrix additive character is trivial. BK 3.3.18 supplies
\(\vartheta=\Theta_j|_D\,\psi_{\beta-\gamma}\). Integral trace makes it
trivial on \(D\cap U_F^1\).

The next parameter field is maximal. Extend the forced character on its
deep units together with the trivial character of \(U_F^1\), then apply
BK 3.2.5 to obtain the next full character. All new extensions occur at
maximal native rank. No unverified determinant-image extension in a
nonmaximal centralizer is used.

For the final totally ramified field, \(J/J^1=\mathbb F_2^\times=1\), so
\(J=J^1\) and the canonical \(\beta\) extension is \(\eta\). Extend to
\(K^\times J\), and choose the noncompact scalar to match \(\omega(t)\).
The needed \(N\)-th root exists in \(\mathbb C^\times\). The compact
type stays fixed. All choices precede H5. See
\path{central/DYADIC_FULL_CHARACTER167.md} for the complete proof.

\hypertarget{w26:dyadic_synthesis-exact-packet-capacity-and-marked-attachment}{%
\KMlocalheading{\subsection}{4. Exact packet capacity and marked
attachment}\label{w26:dyadic_synthesis-exact-packet-capacity-and-marked-attachment}}

The dyadic floors cannot be replaced by the odd-prime dimension formula.
At stage \(j\), the centralizer grade has dimension \(2^{d-j}\). Its
contribution to \(J^1/H^1\) is \[
\bigl(2^{d-j+1}-2^{d-j}\bigr)\,\mathbf1_{n_j\text{ even}}.
\] Every \(n_j\) for \(j<d\) is even; \(n_d=q_1\) is odd and contributes
zero. The sum is exactly \(N-2\). BK nondegeneracy makes this a
symplectic space. A whole source packet of \(d\) planes fits if and only
if \(N-2\ge2d\), equivalently \(d\ge3\).

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Ambient rank
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Host quotient dimension
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Host Heisenberg carrier
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Required source carrier
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Outcome
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
2 & 0 & 1 & 2 & Insufficient \\
4 & 2 & 2 & 4 & Insufficient \\
8 & 6 & 8 & 8 & Exact capacity \\
16 & 14 & 128 & 16 & Spare capacity \\
\end{longtable}

Now assume \(d\ge3\), the one-vertex contract, declared \(C=\{1\}\), and
actually supplied full character extensions with labeled whole-plane
quotients. Retain their complete dyadic finite central-extension
markings, including their specified central embeddings, lifts, square
values, refinements and phases. Any central-character kernel already
factored out must be recorded; a scalar pushout cannot recover invisible
kernel elements.

Under the scalar-pushout realization contract, with no independently
fixed conflicting host marking, choose a labeled symplectic embedding
into \(W\). Matching commutators gives a center-fixing isomorphism
between the source \(\mathbb C^\times\) extension and the corresponding
host restriction. \textbf{Retain the image of the whole marked finite
subgroup and every lift.} For this isomorphism \(F_0\), \[
F_0(a)^2=F_0(a^2).
\] Thus its square bits, refinement and Gauss sign survive, along with
all supplied full character values. They are not inferred from the
unmarked pushout. Stone--von Neumann gives the source factor inside
\(\eta\); a complementary line gives an actual rank-\(N\) image-algebra
projector. The retained induction/recovery idempotent recovers the same
\(\Lambda\) and the same \(\pi\).

This gives an actual represented marked finite subgroup in the scalar
extension of the actual type. It permits complex scalars times type
operators, as the declared contract does. It does not assert literal
inclusion of old matrix groups, numerical depth placement, or
identification with a separately fixed canonical native finite subgroup.

If a genuine host-native quadratic refinement and its finite
\(\mu_2\)-central extension are independently supplied, quadratic
embedding has a sharper condition. With otherwise free embeddings, at
rank eight the equal-dimensional source and host must have equal Arf
invariants. For \(d\ge4\), the host has at least one spare symplectic
plane, so either source Arf type embeds. If the original embedding is
preassigned, it must instead satisfy the pointwise equation
\(q_W(f(v))=q_{\rm src}(v)\). These conclusions require the actual host
marking as input; dimension does not manufacture it.

The full finite proofs are in \path{markings/DYADIC_MARKINGS167.md}.
In particular, the \(D_8\) and \(Q_8\) unmarked complex pushouts coincide while
their whole marked finite \(\mu_2\)-central extensions differ. Merely
recording the central \(\{\pm1\}\) subgroup would lose that distinction.

\hypertarget{w26:dyadic_synthesis-failed-repairs-and-boundaries}{%
\KMlocalheading{\subsection}{5. Failed repairs and
boundaries}\label{w26:dyadic_synthesis-failed-repairs-and-boundaries}}

The rank-two and rank-four carrier failures cannot be repaired by
changing the maximal simple parameter while keeping the specified Swan
exponent and torsion number. At rank two, odd Swan forces a minimal
odd-level stratum and \(J^1=H^1\). At rank four, Swan \(6h_2\) with
\(h_2\) odd forces the degree pattern \(4\to2\); the maximal quadratic
derived field forces an odd lower critical level. Every such
maximal-type carrier has dimension two, below the required four. Scalar
twists preserve this capacity.

This is an obstruction to the whole-source sector inside that
maximal-type carrier. It is not a counterexample to the original theorem
or a proof that a different arithmetic carrier in the same
representation cannot work. Section 7 constructs such carriers and
proves their exact recovery.

At rank eight, numerical profiles alone also fail to determine capacity.
\path{capacity/DYADIC_CAPACITY167.md}, Section 6, constructs an
actual skipped-degree \(8\to2\) host with the same Swan, torsion and
self-pair conductor but quotient dimension four rather than six. Our
successful result uses the explicit full tower, rather than inferring
its profile from invariants.

Thus the completed dyadic scope is:

\begin{itemize}
\tightlist
\item
  Actual fields, full characters and central completion in every rank
  \(2^d\).
\item
  Full marked scalar-pushout packet realization for the stated family
  when \(d\ge3\), with \(C=1\), one vertex, and transported markings
  retained.
\item
  A conditional quadratic embedding into an independently supplied
  native marked host, with the exact Arf or pointwise condition above.
\end{itemize}

Section 7 constructs different actual arithmetic carriers at the two low
ranks and recovers the same candidate from them. The maximal-type
capacity failure above remains true. Original H5 stays the original
same-candidate conditional premise; these conductor identities and
noncompact root choices do not prove it.

\hypertarget{w26:dyadic_synthesis-evidence}{%
\KMlocalheading{\subsection}{6. Evidence}\label{w26:dyadic_synthesis-evidence}}

The arbitrary-length field and full-character arguments are ordinary
proofs. The exact rank-eight run for \(h=(1,3,5)\) checks actual matrix
identities, normalized lifts, leading and adjacent-correction grades
\(-60,-18,-3\), native traces one and ambient traces \(0,0,1\). It
outputs a matrix with 25 nonzero Laurent-polynomial entries. The
corresponding critical exponents are proved symbolically. The run does
not prove simplicity, full-character existence, or universal marked
realization. Those conclusions use the separate proofs and their stated
scope.

The base synthesis before the low-rank continuation is preserved in
\path{history/PROOF167_BEFORE_ENLARGEMENT.md}, together with its
review. Its previously open enlarged-carrier route is executed next.

\hypertarget{w26:dyadic_synthesis-the-low-rank-repair-enlarge-the-actual-inducing-carrier}{%
\KMlocalheading{\subsection}{7. The low-rank repair: enlarge the actual inducing
carrier}\label{w26:dyadic_synthesis-the-low-rank-repair-enlarge-the-actual-inducing-carrier}}

The maximal-type carrier is not the only arithmetic carrier available in
the constructed representation. The following constructions keep the
original \(\beta,\theta,\Lambda\) and \(\pi\) fixed.

\hypertarget{w26:dyadic_synthesis-rank-two}{%
\subsubsection{Rank two}\label{w26:dyadic_synthesis-rank-two}}

Write the odd minimal level as \(q=2m+1\), with \(m\ge1\), and let
\(J=H^1=J^1=U_K^1U_A^{m+1}\). Define \[
P=U_K^1U_A^m.
\] This is an actual compact open group, with \(J\triangleleft P\),
\([P:J]=2\) and \(P\cap(K^\times J)=J\). For \(g\in P\setminus J\), the
actual intertwining theorem makes \(\lambda=\theta^g/\theta\)
nontrivial. The commutator \([P,J]\subset U_A^{m+1}\) lies in the forced
additive-character domain, so \(\lambda\) has values \(\{\pm1\}\). Put
\(H_0=\ker\lambda\). Then \[
P/H_0\simeq\mathbb F_2^2,\qquad
E=\operatorname{Ind}_J^P\theta\text{ is irreducible of dimension }2.
\] The actual represented generators are a diagonal sign and an
off-diagonal matrix that anticommute. Thus their commutator form is
nondegenerate, and \(\theta|_{H_0}\) is the full character of an actual
new arithmetic Heisenberg pair. No abstract operators create that group
action.

The identity compact-induction double coset realizes \(E\) inside the
same \(\pi\), as functions supported on \((K^\times J)P\). The complete
group and recovery proof is
\path{lowrank/RANK2_ENLARGED_CARRIER167.md}.

\hypertarget{w26:dyadic_synthesis-rank-four}{%
\subsubsection{Rank four}\label{w26:dyadic_synthesis-rank-four}}

Use the actual rank-four outer approximation field \(E_0/F\) of degree
two and its centralizer \(B=\operatorname{End}_{E_0}(F^4)\). The odd
lower critical level is \(r=3h_1=2m+1\); the half leading level is
\(a=3h_2>r\). Define \[
P=J\,U_B^m,
\] where \(J=J^1\) is the actual compact type group. The filtered
centralizer estimate for the actual final field, without assuming
\(E_0\subset K\), proves that \(P\) is a compact group with \(J\) normal
of index two. For a concrete new coset representative \(u\),
\(\lambda=\theta^u/\theta\) on the actual \(H=H^1\) is nontrivial with
values \(\{\pm1\}\). Put \(H_0=\ker\lambda\subset H\). The calculation
proves \[
P/H_0\simeq\mathbb F_2^4,\qquad
E=\operatorname{Ind}_J^P\eta\text{ is irreducible of dimension }4.
\] The new represented commutators are scalar, its quotient has exponent
two, and nondegeneracy follows from its exact scalar preimage and
irreducibility. The finite scalar center may be larger than \(\mu_2\); a
literal extraspecial quotient is not asserted. The full character values
are retained by the actual finite Heisenberg extension. Again \(E\)
occurs inside the same \(\pi\) through the identity double coset. See
\path{lowrank/RANK4_ENLARGED_CARRIER167.md}.

\hypertarget{w26:dyadic_synthesis-exact-recovery-with-the-noncompact-normalization-retained}{%
\subsubsection{Exact recovery, with the noncompact normalization
retained}\label{w26:dyadic_synthesis-exact-recovery-with-the-noncompact-normalization-retained}}

At both low ranks, \(K^\times\) normalizes the new \(P\). In rank two
this follows directly from normalization of \(A\) and its radical. In
rank four, a \(K\)-uniformizer is approximated by the derived chain
shift \(R\) times a unit of \(B\), with relative error in \(P_A^{n-r}\).
Its conjugation error on \(U_B^m\) lies in \(U_A^{n-r+m}\subset J\),
which proves normalization. The exact argument is
\path{lowrank/RANK4_INDUCTION_BY_STAGES167.md}.

Consequently \(\mathcal M=K^\times P\) is an actual open group compact
modulo the center, \(\mathcal N=K^\times J\) is normal of index two in
\(\mathcal M\), and \[
\Sigma=\operatorname{Ind}_{\mathcal N}^{\mathcal M}\Lambda,
\qquad \Sigma|_P\simeq E,
\qquad
\boxed{\pi\simeq\operatorname{c\!-\!Ind}_{\mathcal M}^G\Sigma.}
\] Restriction to \(P\) is irreducible, so \(\Sigma\) is irreducible.
Induction in stages proves the last equality for the original
\(\Lambda\), including its fixed central character and noncompact root.
This is a genuine enlarged inducing representation; it changes neither
the candidate nor its original canonical \(\beta\)-extension data.

There is also a recovery from compact data explicitly recording that
root. With \(A_0=\Lambda(\varpi_K)\) and
\(X=\operatorname{c\!-\!Ind}_J^G\eta\), define
\((Tf)(g)=A_0^{-1}f(\varpi_Kg)\). Then \(X/(T-1)X\simeq\pi\). After
imposing the fixed central character, \(\mathcal N/(F^\times J)\) is
cyclic of order \(N\), and the finite average
\(N^{-1}\sum_{i=0}^{N-1}T^i\) selects this same extension. These
operators act on complex representation spaces, so their scalar division
by \(N\) is valid. This is a different recovery from the Block 159
projector onto a sector of \(\eta\). The exact kernel and finite
projector are proved in
\path{lowrank/ENLARGED_CARRIER_CONTRACT167.md}.

\hypertarget{w26:dyadic_synthesis-what-the-low-rank-repair-admits}{%
\subsubsection{What the low-rank repair
admits}\label{w26:dyadic_synthesis-what-the-low-rank-repair-admits}}

Apply the marked scalar-pushout theorem of Section 4 to the
\textbf{actual new} pair \((H_0,P)\) and its carrier \(E\). It has
exactly the capacity of the whole source at each low rank. All full
source character values and the transported whole finite subgroup,
lifts, squares and phase markings can be attached and retained. The
displayed \(\Sigma\) and induction in stages recover the same candidate.

The old H2 break targets remain their supplied actual simple-character
quotients. The enlarged pair is their common arithmetic assembly
carrier; it is not renamed as the original maximal-simple \(H^1,J^1\)
pair. If a stronger reading requires the whole packet itself to be the
quotient of a maximal simple character in the same candidate, the
earlier dimension obstruction still applies. Likewise, agreement with an
independently fixed native quadratic marking must be checked separately.
The contract note proves this distinction explicitly.

\hypertarget{w26:dyadic_synthesis-final-scope-and-next-construction-question}{%
\KMlocalheading{\subsection}{8. Final scope and next construction
question}\label{w26:dyadic_synthesis-final-scope-and-next-construction-question}}

The weighted dyadic mechanism now gives actual arithmetic fields, full
characters and tame central completion in every rank \(2^d\) of the
stated increasing odd-break family. Under the one-vertex, \(C=1\), full
marked scalar-pushout \textbf{assembly} contract, the packet carrier can
be realized at every length: inside the original type for \(d\ge3\), and
in the explicit enlarged inducing carrier at \(d=1,2\). The source's
prescribed central character must belong to the covered tame class. In
particular no arbitrary single-factor wild determinant is assumed to be
trivial.

Remaining universal obligations are construction/comparison of
independently prescribed canonical native markings, nontrivial
symplectic stabilizer actions, general source/transport diagrams and any
required numerical layer placement. Original H5 remains conditional for
this same fixed candidate. No equality of profiles or choice among
noncompact roots is promoted to H5.

The next concrete target is equivariance of the arithmetic attachment
for a nontrivial prescribed symplectic action. Another matrix search
inside the old low-rank maximal-type carrier would repeat its already
proved obstruction. \path{STATUS167.json} and \path{ROUTES167.md}
record the achieved scopes and open routes.
%
\par

\section{The explicit dyadic arithmetic tower}\label{app:26:H}\label{w26:app:dyadic_tower}

\KMevidence{Source note}5 October 2026. Ordinary proof. No character, quotient-dimension,
source attachment, pair-factor, or universal Paper XI closure is
asserted here.

\hypertarget{w26:dyadic_tower-statement}{%
\KMlocalheading{\subsection}{1. Statement}\label{w26:dyadic_tower-statement}}

Let \(F=\mathbb F_2((t))\), let \(0<h_{1}<\ldots <h_{d}\) be odd
positive integers, and set

\[
q_i=3h_i,\qquad N=2^d.
\]

The explicit recursion below constructs \(B_{d}\) in \(M_{N}(F)\) such that

\[
\begin{gathered}
F[B_d]\text{ is a totally ramified maximal field}\\\text{normalizing the complete period-\(N\) lattice chain},\\v_A(B_d)=-2^{d-1}q_d,\qquad k_0(B_d,A)=-q_1,\qquad \operatorname{tr}_F(B_d)=1.
\end{gathered}
\]

There are explicit native constructors of ranks \(2^{j}\) for the largest \(j\)
exponents. Their identity-amplifications give the actual defining
sequence with field degrees \(2,4,\ldots ,2^{d}\) and critical levels

\[
n_j=2^{d-j}q_{d-j+1},\qquad 1\le j\le d.
\]

Every parameter in this ambient defining sequence has the same leading
level \(n_{1}\). The quantities \(n_{2},\ldots ,n_{d}\) are its successive critical
approximation levels, not new leading levels of the ambient matrices.

Every native constructor has trace 1. Every correction from an
identity-2 amplification of the preceding native constructor to the next
native constructor also has trace 1. In full ambient rank \(2^{d}\), the
earlier amplified approximations instead have trace 0, because their
multiplicities are even. This distinction is essential.

\hypertarget{w26:dyadic_tower-the-minimal-degree-two-building-block}{%
\KMlocalheading{\subsection}{2. The minimal degree-two building
block}\label{w26:dyadic_tower-the-minimal-degree-two-building-block}}

Let \(L\) be a complete discretely valued field of characteristic 2 with
residue field \(\mathbb F_2\), and choose a uniformizer \(t_{L}\). For odd
\(q>0\) put \(a=(q+1)/2\) and define

\[
E=L(\alpha),\qquad\alpha^2-\alpha=t_L^{-q},\qquad z=t_L^a\alpha.
\]

The Artin--Schreier polynomial is irreducible: an element \(x^{2}-x\) of
negative \(L\)-valuation has even negative valuation. Its derivative is 1,
and the valuation equation forces ramification index 2. Thus \(E/L\) is
separable and totally ramified, \(v_{E}(\alpha )=-q\), and \(\alpha\) is minimal.

The element \(z\) has \(E\)-valuation \(2a-q=1\) and satisfies

\[
f(z)=z^2+t_L^a z+t_L=0.
\]

Thus \(1,z\) is a uniformizer power basis, and

\[
\alpha=z/t_L^a,\qquad\operatorname{Tr}_{E/L}(\alpha)=1.
\]

\hypertarget{w26:dyadic_tower-an-explicit-normalized-corestriction-and-lift}{%
\KMlocalheading{\subsection}{3. An explicit normalized corestriction and
lift}\label{w26:dyadic_tower-an-explicit-normalized-corestriction-and-lift}}

On \(E\) use the coefficient basis \(1,z\). Its trace-dual elements are

\[
z_0^*=(z+t_L^a)/t_L^a,\qquad z_1^*=1/t_L^a.
\]

Let \(\operatorname{pr}(T_{ij})=z^{i}\) \(z_{j}^{*}\) be the trace corestriction. Put

\[
\kappa=t_L^a/z=\alpha^{-1},\qquad s=\kappa\operatorname{pr},\qquad u_0=s(P_0)=t_L/z^2.
\]

Here \(P_0\) is constant-coefficient projection, applied separately to each
coordinate when acting on \(E^{m}\). The identity for \(u_{0}\) follows from
\(f(z)=0\). It is a unit: \(v_{E}(t_{L})=v_{E}(z^{2})=2\). More explicitly,

\[
s(T_{i0})=z^i(1+t_L^a/z),\qquad s(T_{i1})=z^{i-1}.
\]

Since \(v_{E}(t_{L}^{a}/z)=2a-1=q>0\), these preserve the expected
leading grades. On \(\operatorname{End}_{L}(E^{m})\), take the complete interleaved chain
in the basis \(w_{mi+b}=z^i v_b\). Its centralizer is \(M_{m}(E)\) with its
complete \(E\)-chain. The formulas give \(s(P^{r})\) contained in \(Q^{r}\) for
all integers \(r\).

For \(C\) in \(M_{m}(E)\), define the explicit \(L\)-linear operator

\[
\operatorname{Lift}_E(C)=u_0^{-1}C P_0=(z^2/t_L)C P_0.
\]

B-bimodularity gives \(s(\operatorname{Lift}_{E}(C))=C\). The lift preserves exact
valuation: \(u_{0}^{-1}\) is an \(E\)-unit, and expansion in \(1,z\) gives
coefficient valuations distinct modulo 2. Each coefficient entry has the
same grade in the interleaved \(L\)-chain and the \(E\)-chain. In particular
\(s(P^r)=Q^r\).

\hypertarget{w26:dyadic_tower-exact-trace-transport}{%
\KMlocalheading{\subsection}{4. Exact trace transport}\label{w26:dyadic_tower-exact-trace-transport}}

For every \(C\) in \(M_{m}(E)\), ordinary matrix traces satisfy

\[
\begin{gathered}
\operatorname{tr}_L(\operatorname{Lift}_E(C))=\operatorname{Tr}_{E/L}(z_0^*u_0^{-1}\operatorname{tr}_E(C))\\{}=\operatorname{Tr}_{E/L}(\kappa^{-1}\operatorname{tr}_E(C))=\operatorname{Tr}_{E/L}(\alpha\operatorname{tr}_E(C)).
\end{gathered}\tag*{(T2)}
\]

The first equality follows by taking the L-trace of each rank-one
operator \(yP_0\), which is the constant coefficient of \(y\). This coefficient
is \(\operatorname{Tr}_{E/L}(z_0^*y)\).

Thus the trace of a lift is 1 whenever the inner ordinary \(E\)-matrix trace
is 1. It is not asserted that arbitrary trace values are unchanged.

\hypertarget{w26:dyadic_tower-recursive-actual-matrices-and-fields}{%
\KMlocalheading{\subsection}{5. Recursive actual matrices and
fields}\label{w26:dyadic_tower-recursive-actual-matrices-and-fields}}

Define \(B(L,t_{L};h_{1},\ldots ,h_{d})\) as follows. For \(d=1\) use the
multiplication matrix of \(\alpha\) from Section 2 with \(q=q_{1}\). For
\(d\ge 2\) apply Section 2 with \(q=q_{d}\), set \(m=2^{d-1}\),
recursively construct

\[
C=B(E,z;h_1,\ldots,h_{d-1}),
\]

and put

\[
B(L,t_L;h_1,\ldots,h_d)=\alpha I_m+(z^2/t_L)C P_0.\tag*{(D2)}
\]

This is a finite algebraic recipe. It uses specified separable quadratic
extensions and no unknown support, genericity choice, or correspondence
inverse.

The degree and simplicity proof is by induction. The base \(\alpha\) is
minimal and generates \(E\). At a later step let \(\gamma =\alpha\) \(I_{m}\) and
\(b=\operatorname{Lift}_{E}(C)\). The outer minimal stratum has

\[
n=2^{d-1}q_d,\qquad k_0(\gamma,A)=-n.
\]

The inner induction hypothesis gives an actual maximal field \(E[C]\)
normalizing the complete \(E\)-chain with

\[
R=2^{d-2}q_{d-1},\qquad v(C)=-R,\qquad k_0(C)=-q_1.
\]

Because \(h_{d}>h_{d-1}\), we have \(n>2R\). Therefore

\[
-2R>-n-q_1=k_0(\gamma,A)+k_0(C).
\]

The derived stratum with parameter \(s(b)=C\) is pure, and its field is
maximal. Bushnell--Kutzko Remark 2.2.7 consequently gives the field
generated by the actual \(\gamma +b\), not merely an equivalent replacement.
It has ramification and degree \(2^{d}\), residue degree one, normalizes
the complete chain, and has \(k_{0}=\max (-n,-q_{1})=-q_{1}\). Since
\(v(b)>v(\gamma )\), its level is \(n\) and \([A,n,0,\gamma +b]\) is
simple.

The derived model \(E[C]\) is not identified with \(L[\gamma +b]\). In
particular no literal embedding of \(E\) into the latter field is claimed.

\hypertarget{w26:dyadic_tower-trace-1-at-every-native-stage}{%
\KMlocalheading{\subsection}{6. Trace 1 at every native
stage}\label{w26:dyadic_tower-trace-1-at-every-native-stage}}

The base matrix has trace \(\operatorname{Tr}_{E/L}(\alpha )=1\). Inductively \(\operatorname{tr}_{E}(C)=1\), so
(T2) gives \(\operatorname{tr}_{L}(\operatorname{Lift}_{E}(C))=1\). For \(d\ge 2\) the L-trace of \(\alpha\)
\(I_{m}\) is

\[
m\operatorname{Tr}_{E/L}(\alpha)=0,
\]

because \(m\) is even. Hence \(\operatorname{tr}_{L}(B)=1\) at every native rank.

For any \(j\ge 1\), let \(A_{j}\) denote the native rank-\(2^{j}\)
constructor using a fixed list of the largest \(j\) exponents. The next
native rank-\(2^{j+1}\) constructor \(A_{j+1}\) uses the same largest
exponents and adds the next smaller one. With their compatible
interleaved bases, put

\[
\Delta_{j+1}=A_{j+1}-A_j\otimes I_2.
\]

Then

\[
\operatorname{tr}(\Delta_{j+1})=1-2\cdot1=1\qquad\text{in characteristic }2.
\]

This native trace identity is stronger and more relevant than a claim
obtained merely by amplifying to a rank divisible by two.

\hypertarget{w26:dyadic_tower-full-arithmetic-defining-sequence}{%
\KMlocalheading{\subsection}{7. Full arithmetic defining
sequence}\label{w26:dyadic_tower-full-arithmetic-defining-sequence}}

For the final rank \(2^{d}\) define

\[
B^{[j]}=B(F,t;h_{d-j+1},\ldots,h_d)\otimes I_{2^{d-j}}.
\]

All truncations use the same top \(q_{d}\) to select the first extension and
uniformizer, the same next \(q_{d-1}\) to select the next extension, and so
on. The coefficient projection and lift commute with amplification. Thus
these are literal truncations of (D2).

Their parameter fields have degree \(2^{j}\), and their critical levels in
the ambient complete chain are \(n_{j}=2^{d-j}q_{d-j+1}\).
Valuation-preserving lifts give

\[
v_A(B^{[j+1]}-B^{[j]})=-n_{j+1}.
\]

Later differences have strictly greater valuation, since
\(n_{j}>2n_{j+1}\). This proves that the displayed parameters
form an actual defining sequence of simple approximations.

Their ambient traces are

\[
\operatorname{tr}_F(B^{[j]})=0\quad(j<d),\qquad\operatorname{tr}_F(B^{[d]})=1.
\]

Consequently ambient corrections before the last step have trace 0, and
the last correction has trace 1. Every one of these trace values is
integral. On a scalar principal unit \(u\), the additive correction
character has value \(\psi _{F}((u-1)\operatorname{tr}(\delta ))\); this is 1 for an additive
character trivial on the maximal ideal. No assertion about full simple
character extension follows here without its separate intersection and
transfer argument.

\hypertarget{w26:dyadic_tower-concrete-rank-eight-instance-and-limits}{%
\KMlocalheading{\subsection}{8. Concrete rank-eight instance and
limits}\label{w26:dyadic_tower-concrete-rank-eight-instance-and-limits}}

For \(h=(1,3,5)\), the construction gives actual approximation-field degrees
2,4,8 and critical levels 60,18,3. The supplementary exact program
constructs its Laurent-polynomial matrices, verifies the normalized lift
identities, and checks the native/ambient trace distinctions and matrix
grades. It does not prove field existence or simplicity by bounded
computation: those are consequences of Section 5.

The odd-prime Heisenberg quotient and conductor counting from Block 166
cannot simply be copied: \(q_{1}\) is odd here. This note makes no dyadic
quotient, full-character, stabilizer, phase, source-attachment, or H5
claim. It also changes lower parameter conjugacy classes, as in the
corresponding odd-prime Artin--Schreier construction.

\hypertarget{w26:dyadic_tower-dependencies-and-provenance}{%
\subsection{Dependencies and
provenance}\label{w26:dyadic_tower-dependencies-and-provenance}}

Primary theorem: Bushnell--Kutzko, The admissible dual of \(\operatorname{GL}(N)\) via
compact open subgroups, Remark 2.2.7 (printed \(p\). 55), together with the
amplification normalization and defining-sequence conventions already
checked in Block 166.

Block 166 inputs are pinned separately in \path{INPUT_PINS167.json} and are not
modified by this continuation. The Artin--Schreier, trace-dual, and
trace calculations needed specifically for \(p=2\) are proved above.
%
\par

\section{Dyadic full characters and the odd critical endpoint}\label{app:26:I}\label{w26:app:dyadic_character}

Checkpoint: Paper\_XI\_Dyadic167. Parent: final
Paper\_XI\_Attachment166. Author scope: this file only; no Block 166 file
is modified.

Evidence: ordinary mathematical proof using the actual Artin--Schreier
matrix tower and the retained Bushnell--Kutzko character and transfer
theorems. This note proves no dyadic
quotient-capacity, quadratic-phase, packet-attachment, or H5 result.

\hypertarget{w26:dyadic_character-exact-theorem}{%
\KMlocalheading{\subsection}{1. Exact theorem}\label{w26:dyadic_character-exact-theorem}}

Let \(F=\mathbb F_2((t))\), let \(\psi _{F}\) be an additive character of conductor \(t\) \(\mathcal O_{F}\)
(trivial there and nontrivial on \(\mathcal O_{F}\)), and let

\[
\begin{gathered}
0<h_1<\cdots<h_d,\qquad h_i\ \text{odd for all }i,\\q_i=3h_i,\qquad N=2^d.
\end{gathered}
\]

Use the dyadic Artin--Schreier recursion specified in Section 2. It gives
the actual maximal simple parameter \(\beta _{d}\) with its native arithmetic
defining sequence. There is an actual full simple character \(\theta\) of its
maximal simple stratum such that

\[
\theta|_{U_F^1}=1.\tag*{(1)}
\]

The construction retains the actual canonical \(\beta\) extension and can be
completed with any prescribed central quasicharacter \(\omega _{F}\) trivial on
\(U_{F}^{1}\). Because \(k_F^\times=\FF_2^\times\) is trivial,
such an \(\omega _{F}\) is unramified. Thus this covers every tamely ramified
central quasicharacter in this particular residue-field setting.

The corresponding compact induction is an actual irreducible admissible
supercuspidal of rank \(N\), by the retained maximal-simple-type theorem. No
claim is made here about its Heisenberg quotient size or about
realization of a supplied dyadic finite packet.

The trace-zero argument from 166 does not apply verbatim: at \(p=2\) the
primitive Artin--Schreier parameter has trace one. The correct invariant
is \textbf{integral trace}, not necessarily zero trace. Since \(\psi _{F}\)
kills \(t\) \(\mathcal O_{F}\), integral correction trace is sufficient on scalar
principal units. The recursion below preserves the stronger exact value
one.

\hypertarget{w26:dyadic_character-actual-dyadic-recursion-and-exact-native-traces}{%
\KMlocalheading{\subsection}{2. Actual dyadic recursion and exact native
traces}\label{w26:dyadic_character-actual-dyadic-recursion-and-exact-native-traces}}

At a recursive step let \(L\) be a characteristic-two local field with
residue field \(\mathbb F_2\), uniformizer \(t_{L}\), and a positive odd \(q\). Define

\[
E=L(\alpha),\qquad\alpha^2-\alpha=t_L^{-q}.
\]

The right side is not an Artin--Schreier coboundary: a negative
valuation of \(x^{2}-x\) is even, whereas \(-q\) is odd. The degree-two
polynomial is therefore irreducible and separable. Its valuation
equation gives total ramification and \(v_{E}(\alpha )=-q\). Put

\[
a=(q+1)/2,\qquad z=t_L^a\alpha.
\]

Then \(z\) is an actual uniformizer and its Eisenstein polynomial is

\[
f(Z)=Z^2+t_L^a Z+t_L.\tag*{(2)}
\]

Its two conjugate \(\alpha\) values are \(\alpha\) and \(\alpha +1\), so

\[
\operatorname{Tr}_{E/L}(\alpha)=1.\tag*{(3)}
\]

Use the coefficient basis \(1,z\), the trace corestriction pr, and the same
normalized corestriction convention as 166:

\[
\kappa=-f'(z)/z=t_L^a/z=\alpha^{-1},\qquad s=\kappa\operatorname{pr}.
\]

Minus and plus agree in characteristic two. If \(P_0\) extracts the constant
coefficient on every \(E\)-coordinate, then

\[
u_0=s(P_0)=t_L/z^2\ \text{is a unit},\qquad\operatorname{Lift}_E(C)=u_0^{-1}C P_0,\qquad s(\operatorname{Lift}_E(C))=C.
\]

The trace-dual calculation in 166 gives, as an identity of \(L\)-matrix
traces for every matrix \(C\) over \(E\),

\[
\operatorname{tr}_L\operatorname{Lift}_E(C)=\operatorname{Tr}_{E/L}(\kappa^{-1}\operatorname{tr}_E(C))=\operatorname{Tr}_{E/L}(\alpha\operatorname{tr}_E(C)).\tag*{(4)}
\]

The lift preserves the complete-chain filtration valuation, by expansion
in \(1,z\). Thus it is the actual filtered right inverse used in the field
constructor, not an arbitrary inverse on vector spaces.

Define \(B(L,t_{L};h_{1},\ldots ,h_{s})\) recursively. At \(s=1\) use the \(L\)-matrix
of multiplication by \(\alpha\) with \(q=q_{1}\). At \(s\ge 2\) use (2) with
\(q=q_{s}\), \(m=2^{s-1}\), and

\[
C=B(E,z;h_1,\ldots,h_{s-1}),\qquad B(L,t_L;h_1,\ldots,h_s)=\alpha I_m+\operatorname{Lift}_E(C).\tag*{(5)}
\]

The base trace is one by (3). If \(\operatorname{tr}_{E}(C)=1\), then (4) gives lift trace
one. Since \(m\) is even, the trace of \(\alpha\) \(I_{m}\) as an \(L\)-matrix is \(m\)
\(\operatorname{Tr}_{E/L}(\alpha )=0\). Consequently

\[
\operatorname{tr}_L B(L,t_L;h_1,\ldots,h_s)=1\tag*{(6)}
\]

for every native recursion, by induction. There is no division by the
rank and no confusion between a native trace and its amplified trace.

The actual field proof from 166 applies with this degree-two extension
and normalized lift. At a nontrivial step its hypotheses are
\(n=2^{s-1}q_{s}\), \(R=2^{s-2}q_{s-1}\), \(s(\operatorname{Lift}(C))=C\), and

\[
n>2R,\qquad -2R>-n-q_1.
\]

The first strict inequality follows from \(h_{s}>h_{s-1}\).
These are the conditions used in BK Remark 2.2.7. The displayed \(\beta\)
itself generates the totally ramified degree-\(2^{s}\) field normalizing
the complete chain, and its final critical exponent is \(-q_{1}\). This
statement does not identify the final field with its auxiliary derived
field.

For the final length \(d\) write the native shorter matrices as

\[
b_j=B(F,t;h_{d-j+1},\ldots,h_d),\qquad 1\le j\le d.
\]

They are the compatible native truncations of (5), because the outer
extension, uniformizer, and lift depend on the same retained largest \(h\)
at each stage. For \(1\le j<d\), in rank \(2^{j+1}\), put

\[
\gamma_j=b_j\otimes I_2,\qquad\delta_j=b_{j+1}-\gamma_j.
\]

The defining-sequence calculation of 166 gives \(\gamma _{j}\) as a simple
approximation at the critical level \(r_{j}=q_{d-j}\) of \(b_{j+1}\), and
\(\delta _{j}\) has grade \(-r_{j}\). Equation (6) gives the exact scalar identity

\[
\operatorname{tr}_F(\gamma_j)=0,\qquad\operatorname{tr}_F(\delta_j)=1.\tag*{(7)}
\]

Thus for every scalar \(u\) in \(U_{F}^{1}\) on which its additive correction is
defined,

\[
\psi_{\delta_j}(uI)=\psi_F\bigl((u-1)\operatorname{tr}_F(\delta_j)\bigr)=\psi_F(u-1)=1.\tag*{(8)}
\]

It is (8), not a false trace-zero assertion, that drives the full
character construction.

\hypertarget{w26:dyadic_character-the-odd-critical-level-rounding}{%
\KMlocalheading{\subsection}{3. The odd-critical-level
rounding}\label{w26:dyadic_character-the-odd-critical-level-rounding}}

The critical levels \(r=q_{i}\) are odd. Write \(r=2s+1\), and set

\[
m=\lfloor r/2\rfloor=s,\qquad m+1=(r+1)/2.
\]

The relevant BK statements use the floor, with no assumption that \(r\) or
the residue characteristic is odd or even:

\begin{itemize}
\tightlist
\item
  BK 3.1.9(ii) identifies \(H^{k}(\beta )\) and \(H^{k}(\gamma )\) for
  \(k\ge \lfloor r/2\rfloor +1\).
\item
  BK 3.3.18 gives the correction bijection at
  \(\lfloor r/2\rfloor \le m\le r-1\).
\item
  BK 3.2.5 extends the resulting character at \(\lfloor r/2\rfloor\) to a full
  character, its fibers being the indicated determinant characters.
\end{itemize}

At our exact endpoint \(m=s\), the correction character is legitimate. For
\(x,y\) in the radical power \(P^{s+1}\),

\[
\delta xy\in P^{2(s+1)-r}=P^1.
\]

The level-one additive matrix character is trivial on \(P^{1}\), so the
multiplicative cross term contributes one. Therefore \(\psi _{\delta}\) is a
character on \(U^{s+1}\), and hence on the recursive subgroup used below.
This checks the borderline odd-level rounding directly. Replacing \(m\) by
\(r/2\) as if it were an integer would be incorrect.

The same check applies at the native minimal base level \(q\), which is odd:
its forced additive character begins at \(\lfloor q/2\rfloor +1=(q+1)/2\), and
\(2*(q+1)/2-q=1\).

\hypertarget{w26:dyadic_character-finite-character-extension-at-maximal-rank}{%
\KMlocalheading{\subsection}{4. Finite character extension at maximal
rank}\label{w26:dyadic_character-finite-character-extension-at-maximal-rank}}

We reuse the elementary extension procedure with its compatibility
condition explicit. If \(K/F\) is a finite totally ramified field, and \(\chi\)
is a smooth character of \(U_{K}^{a}\) trivial on \(U_{K}^{a}\) intersect
\(U_{F}^{1}\), define a character on \(U_{K}^{a}\) \(U_{F}^{1}\) by

\[
\chi_0(ku)=\chi(k).
\]

It is well defined by the intersection condition. Choose \(M\ge a\)
with \(\chi |\) \(U_{K}^{M}=1\). Then \(\chi _{0}\) is a character of a subgroup
of the finite abelian group \(U_K^1/U_K^M\). Extend it by
adjoining generators and choosing the required complex roots, and pull
it back. The resulting \(\chi _{K}\) extends \(\chi\) and is trivial on \(U_{F}^{1}\).

All freely chosen character extensions below take place at maximal
native rank, where the centralizer is \(K\) itself. We do not apply this
scalar-intersection argument directly inside a nonmaximal matrix
centralizer, which would require a separate determinant-image check.

\hypertarget{w26:dyadic_character-base-full-character-with-trace-one}{%
\KMlocalheading{\subsection}{5. Base full character with trace
one}\label{w26:dyadic_character-base-full-character-with-trace-one}}

At native rank two, let \(E=F[\alpha ]\), with \(q=q_{d}\) and \(a=\lfloor q/2\rfloor +1\).
The forced character on \(U_{E}^{a}\) is

\[
\phi(v)=\psi_F\bigl(\operatorname{Tr}_{E/F}(\alpha(v-1))\bigr).
\]

For scalar \(u\) in \(U_{E}^{a}\) intersect \(U_{F}^{1}\), equation (3) gives

\[
\phi(u)=\psi_F\bigl((u-1)\operatorname{Tr}_{E/F}(\alpha)\bigr)=\psi_F(u-1)=1.
\]

Section 4 constructs \(\chi _{E}\) on \(U_{E}^{1}\) extending \(\phi\) and trivial on
\(U_{F}^{1}\). Define \(\theta _{1}\) on \(H^1=U_E^1\) \(U_{A_{1}}^{a}\)
by \(\chi _{E}\) on the first factor and \(\psi _{\alpha}\) on the second. The
restrictions agree on the intersection. BK 3.2.1 gives the actual full
simple character, with \(\theta _{1}|\) \(U_{F}^{1}=1\).

This uses the true trace value one and only the stated conductor
condition on \(\psi _{F}\). It does not require an artificial zero-trace
primitive parameter in a quadratic extension.

\hypertarget{w26:dyadic_character-native-rank-induction-via-full-beta-determinant-transfer}{%
\KMlocalheading{\subsection}{6. Native-rank induction via full beta-determinant
transfer}\label{w26:dyadic_character-native-rank-induction-via-full-beta-determinant-transfer}}

Assume \(\theta _{j}\) is a full simple character for native \(b_{j}\) in rank
\(2^{j}\), with \(\theta _{j}|\) \(U_{F}^{1}=1\). Let \(K_{j}=F[b_{j}]\). Since
\(K_{j}\) is maximal, the character \(\chi _{j}=\theta _{j}|\) \(U_{K_{j}}^{1}\) is
its full beta-determinant character.

Transfer \(\theta _{j}\) to the multiplicity-two realization \(\gamma _{j}=b_{j}\)
tensor \(I_{2}\) in rank \(2^{j+1}\), using BK 3.6.14. Denote the full
transferred character by \(\Theta _{j}\). BK 3.6.13(ii) preserves the entire
beta-determinant character on \(U_{K_{j}}^{1}\) at level \(m_0=0\). Hence for
every literal scalar \(u\) in \(U_{F}^{1}\),

\[
\Theta_j(uI)=\chi_j(\det_{K_j}(uI_2))=\chi_j(u^2)=\theta_j(u^2)=1.\tag*{(9)}
\]

This statement includes nonminimal \(b_{j}\). The determinant exponent two is
essential and has not been suppressed.

Now set \(\beta =b_{j+1}\), \(\gamma =\gamma _{j}\), \(\delta =\delta _{j}\), \(r=r_{j}\),
\(m=\lfloor r/2\rfloor\), and

\[
D=H^{m+1}(\beta)=H^{m+1}(\gamma).
\]

The equality and endpoint \(m\) were verified in Section 3. BK 3.3.18
constructs the actual recursive simple character

\[
\vartheta=(\Theta_j|_D)\,\psi_\delta.
\]

For \(u\) in \(D\) intersect \(U_{F}^{1}\), equations (8) and (9) prove

\[
\vartheta(u)=1.\tag*{(10)}
\]

The new field \(K=F[\beta ]\) is maximal and totally ramified in native
rank \(2^{j+1}\). Its chain has \(K\)-period one, so

\[
D\cap U_K^1=U_K^{m+1},\qquad D\cap U_F^1=U_F^{\lceil(m+1)/2^{j+1}\rceil}.
\]

Thus (10) is exactly the compatibility required by Section 4. Extend
\(\vartheta |\) \(U_{K}^{m+1}\) to \(\chi _{K}\) on \(U_{K}^{1}\) trivial on
\(U_{F}^{1}\). BK 3.2.5 constructs the full simple character by

\[
\theta_{j+1}(kd)=\chi_K(k)\,\vartheta(d),\qquad k\in U_K^1,\quad d\in D.
\]

That proposition supplies normalization and well-definedness; its proof
is a character-extension argument and imposes no exclusion of residue
characteristic two. The new \(\theta _{j+1}\) is trivial on \(U_{F}^{1}\).
Induction proves (1) in every native rank \(2^{d}\).

More generally the character argument needs only integral base field
trace and integral traces for the native corrections. The dyadic tower
establishes their exact value one, while the odd-prime tower of 166
establishes zero.

\hypertarget{w26:dyadic_character-canonical-beta-extension-and-prescribed-tame-center}{%
\KMlocalheading{\subsection}{7. Canonical beta extension and prescribed tame
center}\label{w26:dyadic_character-canonical-beta-extension-and-prescribed-tame-center}}

Let \(K/F\) be the final totally ramified degree-\(N\) parameter field and let
\(\eta\) be the Heisenberg representation for the constructed \(\theta\). The
compact type group is

\[
J=\mathcal O_K^\times J^1.
\]

Here \(\OO_K^\times=U_K^1\) because the residue field is
\(\mathbb F_2\). Since \(U_{K}^{1}\) is contained in \(J^{1}\), we have

\[
J=J^1,\qquad J/J^1=\mathbb F_2^\times=\{1\}.\tag*{(11)}
\]

Thus the actual canonical \(\beta\) extension on \(J\) equals \(\eta\); there is no
residue-character choice and no change of that extension. It acts
trivially on the central \(U_{F}^{1}\) by (1). Equation (11) does not
identify any externally prescribed dyadic quadratic phases.

Let \(\omega _{F}\) be any smooth quasicharacter trivial on \(U_{F}^{1}\). Since
\(\OO_F^\times=U_F^1\), it is determined by its value
\(\omega _{F}(t)\). The actual maximal type extends to \(K^\times J\).
Concretely, \((K^\times J)/J\) is infinite cyclic, generated by a
K-uniformizer. An intertwiner for its conjugation action on \(\eta\) gives an
extension \(\Lambda _{0}\). Denote its central character by \(\omega _{0}\).

Choose a complex scalar \(s\) with

\[
s^N=\omega_F(t)/\omega_0(t).
\]

Multiply \(\Lambda _{0}\) by the character of \(K^\times J\) trivial on \(J\) and
taking the \(K\)-uniformizer to \(s\). Because \(t\) has valuation \(N\) in \(K\), this
changes its scalar by \(s^{N}\) and gives the requested central
quasicharacter on all \(F^{\times}\). The value at every element of \(J\),
including the canonical \(\beta\) extension, is unchanged. This does not
assume that a chosen \(K\)-uniformizer raised to \(N\) equals \(t\).

The retained maximal-simple-type theorem now gives the actual
irreducible admissible supercuspidal \(\pi=\mathrm{c\text{-}Ind}_{K^\times J}^{\mathrm{GL}_N(F)}\Lambda\). The noncompact scalar is fixed before any H5
comparison. An incompatible immutably prescribed extension is not
overwritten; as in 166, its value must be free or already compatible.

\hypertarget{w26:dyadic_character-what-this-closes-and-what-it-does-not}{%
\KMlocalheading{\subsection}{8. What this closes and what it does
not}\label{w26:dyadic_character-what-this-closes-and-what-it-does-not}}

This closes the full-character and actual tame-central-character
construction for the explicit dyadic arithmetic tower. The failure of
trace zero at \(p=2\) is repaired by the correct integral trace invariant.
Both the odd-level floor and the multiplicity-two determinant transfer
are accounted for explicitly.

This note does not compute \(J^1/H^1\) or prove that it
contains a particular dyadic source packet. It does not establish a
quadratic refinement, canonical phase matching, nontrivial stabilizer
action, general transport graph, source admission, or H5. In particular,
an actual supercuspidal host with the required central character is not
asserted to be a completed realization of the original dyadic packet
without those separate proofs.

\hypertarget{w26:dyadic_character-exact-source-checks-and-input-pins}{%
\KMlocalheading{\subsection}{9. Exact source checks and input
pins}\label{w26:dyadic_character-exact-source-checks-and-input-pins}}

For the transfer of characters, we use Bushnell and Kutzko,
\emph{The admissible dual of \(\mathrm{GL}(N)\) via compact open subgroups},
Definitions 3.1.7--3.1.8, Proposition 3.1.9(ii), Definition 3.2.1,
Proposition 3.2.5, and Corollary 3.3.18 (pp.~90--91, 98--100,
and 112--113). The thresholds are \(\lfloor r/2\rfloor+1\) and
\(\lfloor r/2\rfloor\), as above. These results apply also when \(p=2\).
For preservation of the full \(\beta\)-determinant character and the
existence of the transfer, we use 3.6.13(ii) and Theorem~3.6.14
(pp.~136--137). The accompanying supplement identifies the source files.

The character-extension and correction proofs use neither division by
two nor an odd-order averaging argument. The exact dyadic trace
calculation and the borderline correction-character check are given in
Sections 2--3. No new publication lookup, external
arithmetic-induction/descent constructor, or inverse LLC is used.
%
\par

\section{Exact dyadic capacity and numerical-profile obstruction}\label{app:26:J}\label{w26:app:dyadic_capacity}

Status: ordinary proof from the supplied actual defining sequence and
the retained primary Bushnell--Kutzko results. We use no numerical computation. We calculate the quotient of an actual

simple type. It does not prove universal H5 or identify an explicitly
constructed host with the source-defined arithmetic candidate.

\hypertarget{w26:dyadic_capacity-exact-hypotheses-and-result}{%
\KMlocalheading{\subsection}{1. Exact hypotheses and
result}\label{w26:dyadic_capacity-exact-hypotheses-and-result}}

Let \(F=\mathbb F_2((t))\). Fix \(d\ge 1\) and increasing positive odd
integers

\[
h_1<\cdots<h_d,\qquad q_i=3h_i,\qquad n=2^d.
\]

Suppose the actual arithmetic constructor supplies a full-degree totally
ramified parameter \(\beta\) on the complete period-\(n\) chain, with actual
approximating fields of degrees

\[
2,4,\ldots,2^d
\]

and ambient critical levels

\[
\nu_j=2^{d-j}q_{d-j+1},\qquad 1\le j\le d.
\]

These are the supplied dyadic specialization of the recursive tower's
field/profile conclusions. The calculation applies equally to the
original polynomial tower of Block 166 and to an Artin--Schreier variant
once that variant's field/profile conclusions are established. No
trace-zero assertion is needed here.

The exact actual Heisenberg quotient is

\[
\dim_{\mathbb F_2}(J^1/H^1)=2^d-2,\qquad\dim\eta=2^{(2^d-2)/2}.
\]

Consequently its symplectic dimension is at least the 2d dimensions of
the whole \(d\)-plane source packet exactly when \(d\ge 3\). In rank 8,
\(d=3\), the quotient has dimension 6 and \(\eta\) has dimension 8: the source
carrier fits exactly, with no complementary Heisenberg factor needed.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
d
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Ambient rank
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Actual quotient dimension
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
eta dimension
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Source carrier dimension
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Capacity
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
1 & 2 & 0 & 1 & 2 & Fails \\
2 & 4 & 2 & 2 & 4 & Fails \\
3 & 8 & 6 & 8 & 8 & Exact \\
4 & 16 & 14 & 128 & 16 & Sufficient \\
general & \(2^d\) & \(2^d-2\) & \(2^{2^{d-1}-1}\) & \(2^d\) &
Sufficient iff \(d\ge 3\) \\
\end{longtable}

This improves the leading-layer-only sufficient threshold
\(d\ge 4\) to the exact whole-profile threshold \(d\ge 3\). It
also exposes a genuine low-rank limitation of this proposed
whole-carrier realization.

\hypertarget{w26:dyadic_capacity-floors-and-ceilings-in-the-actual-bk-orders}{%
\KMlocalheading{\subsection}{2. Floors and ceilings in the actual BK
orders}\label{w26:dyadic_capacity-floors-and-ceilings-in-the-actual-bk-orders}}

Write \(P=\operatorname{rad}(A)\), and let \(B_{j}\) be the A-centralizer of the degree-\(2^{j}\)
approximation. Its complete-chain grade has \(\mathbb F_2\)-dimension

\[
b_j=2^{d-j},\qquad b_0=n.
\]

Put

\[
a_j=\lceil\nu_j/2\rceil,\qquad t_j=\lfloor\nu_j/2\rfloor+1.
\]

The exact BK definitions, 3.1.7--8, use \(a_{j}\) as the \(J\) cutoff and \(t_{j}\) as
the \(H\) cutoff. Thus \(a_{j}=t_{j}\) for an odd critical level, while
\(t_{j}=a_{j}+1\) for an even critical level.

The increasing \(h_{i}\) give

\[
\nu_j>2\nu_{j+1},\qquad 1\le j<d.
\]

This strict separation is useful: the centralizer approximation estimate
from BK 3.1.5 puts each newly introduced centralizer into the preceding
one modulo a term above the preceding half-level. In the notation of
these stages, the relevant error level is
\(\nu _{j}-\nu _{j+1}>\) \(\nu _{j}/2\). Therefore the successive grade
dimensions really are \(b_{j}\); there is no unproved assumption that the
approximation fields are literally nested inside the final field.

Applying the ring recursion gives the J-grade staircase:

\begin{itemize}
\tightlist
\item
  below \(a_{d}\) the grade dimension is \(b_{d}=1\);
\item
  on \(a_{j+1}\le k<a_{j}\) it is \(b_{j}\);
\item
  from \(a_{1}\) upward it is \(b_{0}=n\).
\end{itemize}

The \(H\) staircase uses the corresponding \(t_{j}\). Hence the exact
contribution of transition \(j\) to \(J^1/H^1\) is

\[
(b_{j-1}-b_j)\cdot\mathbf 1_{\{\nu_j\ \mathrm{even}\}}.
\]

One can also obtain this by subtracting the exact logarithmic indices of
\(H\) and \(J\) in \(1+P\). It is an equality of the group index
\(|\) \(J^1/H^1\)\(|\), not a guess from the visible
leading matrix support. BK 3.4.1 makes the resulting commutator pairing
nondegenerate.

For \(j<d\) the level \(\nu _{j}\) has a factor of 2 and is even. The final
level \(\nu _{d}=q_{1}\) is odd. Therefore

\[
\dim_{\mathbb F_2}(J^1/H^1)=\sum_{j=1}^{d-1}(2^{d-j+1}-2^{d-j})=2^d-2.
\]

The omitted final increment would have dimension 1. It cannot be treated
as a symplectic plane or silently restored: at that odd level the two
defining lattice cutoffs are exactly equal. Its disappearance is also
consistent with the even dimension required of a nondegenerate
alternating space.

The source packet requires dimension 2d. At \(d=1,2\), \(2^{d}-2<2d\).
At \(d=3\) equality holds. If the inequality holds for \(d\ge 3\), then

\[
2^{d+1}-2-2(d+1)=(2^d-2-2d)+(2^d-2)>0,
\]

so it continues to hold for every larger \(d\).~This proves the exact
threshold.

\hypertarget{w26:dyadic_capacity-conductors-still-match-despite-the-lost-final-contribution}{%
\KMlocalheading{\subsection}{3. Conductors still match despite the lost final
contribution}\label{w26:dyadic_capacity-conductors-still-match-despite-the-lost-final-contribution}}

This section reuses the same retained formal-degree and self-pair
conductor identities already audited in Blocks 161 and 165. It is not
needed to prove the dimension formula, but shows why numerical conductor
checks do not expose the low-rank capacity failure.

Put \(\Delta _{j}=b_{j-1}-b_{j}\). The exact grade count gives

\[
I=\log_2[(1+P):J^1]=\sum_j\Delta_j\lceil\nu_j/2\rceil-(n-1).
\]

For this profile only the final level is odd and \(\Delta _{d}=1\). Therefore

\[
2I=\sum_j\Delta_j\nu_j+1-2(n-1).
\]

The Heisenberg dimension exponent is \(D/2\), where \(D=n-2\). The retained
formal-degree identity for a full-degree, totally ramified, torsion-one
maximal type gives

\[
a(\Pi^\vee\times\Pi)=n^2-1+(n-1)+2I+D.
\]

Substitution yields exact cancellation of the odd-cutoff correction:

\[
a(\Pi^\vee\times\Pi)=n^2-1+\sum_j\Delta_j\nu_j=2^{2d}-1+\sum_{i=1}^d3\cdot4^{i-1}h_i.
\]

The ordinary conductor is \(n+\nu _{1}\), so \(\operatorname{Swan}(\Pi )=2^{d-1}\cdot 3h_{d}\), and the
torsion number is one. These are the usual three numerical invariants of
the stipulated independent dyadic Heisenberg tensor source.

Thus all three numerical invariants can match while \(\eta\) is too small for
the whole source carrier at ranks 2 and 4. This is a capacity failure, not
a conductor mismatch. It does not by itself refute any original H1--H5
statement.

\hypertarget{w26:dyadic_capacity-rank2-failure-is-forced-by-swan-and-torsion-alone}{%
\KMlocalheading{\subsection}{4. Rank 2 failure is forced by Swan and torsion
alone}\label{w26:dyadic_capacity-rank2-failure-is-forced-by-swan-and-torsion-alone}}

Let \(\Pi\) be any actual supercuspidal representation of \(\mathrm{GL}_2(F)\) with torsion
number one and odd Swan exponent \(N=3h_{1}\). BK 6.2.5 forces its maximal
parameter field \(K/F\) to be totally ramified of degree 2 and its hereditary
order to have complete period 2. The ordinary conductor formula then
fixes its native level as \(N\).

Every parameter \(\beta\) of a maximal simple type in \(\Pi\) has \(v_{K}(\beta )=-N\),
which is odd. Since the residue extension is trivial, BK 1.4.14--15 say
\(\beta\) is minimal over \(F\). The two order definitions are therefore

\[
J_{\mathrm{order}}=\mathcal O_K+P^{\lceil N/2\rceil},\qquad H_{\mathrm{order}}=\mathcal O_K+P^{\lfloor N/2\rfloor+1}.
\]

The exponents coincide because \(N\) is odd. Hence \(J^1=H^1\),
\(\eta\) is one-dimensional, and no two-dimensional symplectic source plane
can embed into this quotient.

This proves failure for every maximal simple type of every candidate
with these two invariants. It is stronger than failure of one explicit
matrix formula. It remains a statement about attachment inside the
actual maximal-simple-type Heisenberg carrier, not a proof that no other
arithmetic realization relation could work.

\hypertarget{w26:dyadic_capacity-rank4-failure-is-also-forced-by-swan-and-torsion}{%
\KMlocalheading{\subsection}{5. Rank 4 failure is also forced by Swan and
torsion}\label{w26:dyadic_capacity-rank4-failure-is-also-forced-by-swan-and-torsion}}

Let \(\Pi\) be any actual supercuspidal representation of \(\mathrm{GL}_4(F)\) with torsion
number one and Swan exponent \(N=6h_{2}\), where \(h_{2}\) is odd. Its maximal
parameter field is totally ramified of degree 4, its order has period 4,
and its native level is \(N\).

Here \(v_{2}(N)=1\). The defining-sequence/minimality argument of Block 166
forces the terminal minimal approximation field \(E/F\) to have degree 2.
There is no possible intermediate degree between 2 and 4. The scalar
terminal case is excluded by 4 not dividing \(N\), and a minimal
full-degree 4 parameter is excluded because \(\gcd (N,4)=2\). Thus the actual
degree pattern is forced to be \(4\to 2\).

Write \(c=-k_{0}(\beta ,A)\), so \(1\le c<N\). Select the critical
approximation furnished by the construction in BK 2.4.1 and the remark
preceding 2.4.7. Because the original field is maximal, this
approximation can be selected with a simple maximal derived stratum in
\(B=\operatorname{End}_{E}(F^{4})\cong M_2(E)\). Equivalently one can replace its derived stratum
by an equivalent simple representative and use BK 2.2.2--3. The derived
field has degree 2 and ramification index 2 over \(E\). A simple stratum
\([B_{\mathrm{order}},c,c-1,\alpha ]\) is minimal. Since the complete B-chain has
period 2 and the derived field is totally ramified, BK 1.4.14 forces

\[
\gcd(c,2)=1.
\]

Therefore \(c\) is odd. It cannot be made even while preserving this degree
pattern and a genuine maximal derived field.

Let \(j=(c+1)/2\). The actual orders are

\[
J_{\mathrm{order}}=\mathcal O_K+Q^j+P^{N/2},\qquad H_{\mathrm{order}}=\mathcal O_K+Q^j+P^{N/2+1}.
\]

The final low transition contributes nothing, while the high transition
has dimension \(4-2=2\). Thus every such \(\Pi\) has

\[
\dim_{\mathbb F_2}(J^1/H^1)=2,\qquad\dim\eta=2.
\]

The desired two-plane source carrier has dimension 4, so it cannot be a
sector of this \(\eta\). Requiring the self-pair conductor additionally fixes
\(c=3h_{1}\) through

\[
a(\Pi^\vee\times\Pi)=15+2N+c,
\]

but is unnecessary for the capacity failure.

\hypertarget{w26:dyadic_capacity-rank8-the-three-invariants-do-not-force-the-good-profile}{%
\KMlocalheading{\subsection}{6. Rank 8: the three invariants do not force the good
profile}\label{w26:dyadic_capacity-rank8-the-three-invariants-do-not-force-the-good-profile}}

The full \(2\to 4\to 8\) tower has quotient dimension 6 and enough capacity.
Nevertheless Swan, torsion number and self-pair conductor alone do not
force that degree pattern. Here is an actual skipped-degree arithmetic
construction with the same three numerical invariants and a smaller
quotient.

Fix increasing odd \(h_{1}<h_{2}<h_{3}\) and put

\[
q=3h_3,\qquad N=4q=12h_3,\qquad c=h_1+4h_2.
\]

Then \(c\) is odd and \(0<c<N\); indeed \(c<5h_{3}\), so
even \(2c<N\).

Construct the separable totally ramified quadratic extension

\[
E=F(\alpha),\qquad\alpha^2+\alpha=t^{-q}.
\]

Put \(a=(q+1)/2\) and \(z=t^{a}\) \(\alpha\). Then \(z\) is a uniformizer and

\[
z^2+t^a z+t=0.
\]

The element \(\alpha\) has \(E\)-valuation \(-q\) and is minimal over \(F\). On \(E^{4}\),
\(\gamma =\alpha\) \(I_{4}\) is minimal of ambient level \(N\) in the complete
period-eight order A.

Now construct the separable Eisenstein quartic extension over \(E\)

\[
L=E(e),\qquad e^4+ze+z=0,
\]

and let \(C\) be multiplication by \(e^{-c}\) on \(L\) as a four-dimensional
\(E\)-space. Since \(c\) is odd, \(e^{-c}\) is minimal, generates \(L/E\), and
defines a simple maximal derived stratum \([B_{\mathrm{order}},c,c-1,C]\).

Let \(P_0\) extract the coefficient of 1 on each \(E\)-coordinate in the basis
\(1,z\). The normalized outer corestriction from the Artin--Schreier
right-inverse calculation has

\[
s(P_0)=t/z^2.
\]

Consequently the explicit \(F\)-linear lift

\[
b=(z^2/t)C P_0
\]

satisfies \(s(b)=C\) and has valuation \(-c\).~Define the actual rank-eight
matrix

\[
\beta=\alpha I_4+(z^2/t)C P_0.
\]

BK 2.2.3 applies because \(\gamma\) is simple at level \(c<N\) and the
derived stratum is simple maximal. It proves that \(F[\beta ]/F\) is
totally ramified of degree 8, normalizes the complete chain, has leading
level \(N\), and has critical exponent \(-c\).~Its defining degree pattern is
\(8\to 2\), skipping degree 4.

Since \(N\) is even and \(c\) is odd, the actual Heisenberg quotient has
dimension

\[
(8-4)\cdot1+(4-1)\cdot0=4,
\]

so \(\eta\) has dimension 4. Yet its invariants are

\[
\begin{gathered}
\operatorname{Swan}=N=12h_3,\qquad\operatorname{torsion}=1,\\a(\Pi^\vee\times\Pi)=63+4N+3c=63+48h_3+12h_2+3h_1,
\end{gathered}
\]

exactly the same as the full three-stage profile. Any maximal simple
character and its standard type completion give an actual supercuspidal
\(\Pi\) with these values. The required full three-plane source carrier would
have dimension 8, larger than this \(\eta\).

This is an arithmetic counterexample to the proposed implication from
those three numerical invariants to adequate rank-eight Heisenberg
capacity. It is not an H5 counterexample, does not identify the skipped
host with the source-defined classical candidate, and does not claim
that it preserves the supplied full source characters.

\hypertarget{w26:dyadic_capacity-which-repairs-have-actually-been-tested}{%
\KMlocalheading{\subsection}{7. Which repairs have actually been
tested}\label{w26:dyadic_capacity-which-repairs-have-actually-been-tested}}

\hypertarget{w26:dyadic_capacity-replacing-the-displayed-type-or-parameter-at-fixed-swan-and-torsion}{%
\subsubsection{Replacing the displayed type or parameter at fixed Swan
and
torsion}\label{w26:dyadic_capacity-replacing-the-displayed-type-or-parameter-at-fixed-swan-and-torsion}}

At ranks 2 and 4 this fails by Sections 4--5 for every maximal simple type
satisfying those invariants. A new matrix search or a different critical
coefficient cannot manufacture the missing quotient dimensions.

At rank 8 the full tower supplies the good profile, but the three
invariants alone do not force it inside a separately selected candidate.
Section 6 proves the failure of that proposed inference with an explicit
actual host. A finer endo-class or ramification comparison would be
needed for that same-candidate assertion.

\hypertarget{w26:dyadic_capacity-skipping-approximation-degrees-or-changing-critical-parity}{%
\subsubsection{Skipping approximation degrees or changing critical
parity}\label{w26:dyadic_capacity-skipping-approximation-degrees-or-changing-critical-parity}}

At rank 2 there is no degree to skip. At rank 4 the level excludes both a
scalar minimal approximation and a full-degree minimal approximation.
The remaining quadratic derived step has odd critical exponent by
minimality. Thus neither skipping nor declaring that exponent even is a
valid repair at fixed invariants.

At rank 8 a degree skip is genuinely possible, but it decreases capacity
in the explicit example above.

\hypertarget{w26:dyadic_capacity-scalar-twists-shallow-or-deep}{%
\subsubsection{Scalar twists, shallow or
deep}\label{w26:dyadic_capacity-scalar-twists-shallow-or-deep}}

A scalar twist of the existing actual inducing representation does not
increase its dimension. The exact Block 164 pushout transport identifies
the same quotient \(J/H\) and leaves its commutator pairing unchanged. Thus
it cannot turn an insufficient \(\eta\) into a whole source carrier.

For an actual parameter, replacing \(\beta\) by \(\beta +aI\) with \(a\in F\) leaves its
field, centralizer and commutator map unchanged. A shallow scalar
addition does not change the leading level. A dominating scalar addition
can change that level, but it contributes no new noncentral Heisenberg
directions: in the defining sequence the added scalar stage has equal \(H\)
and \(J\) orders. This agrees with the exact representation-level twist
transport. Enlarging a displayed numerical level is therefore not a
capacity repair.

This paragraph does not assert that every arbitrary scalar character
twist is represented by one globally specified additive parameter. The
already proved group/representation transport suffices for its negative
capacity conclusion.

\hypertarget{w26:dyadic_capacity-adding-residue-multiplicity-or-increasing-ambient-rank}{%
\subsubsection{Adding residue multiplicity or increasing ambient
rank}\label{w26:dyadic_capacity-adding-residue-multiplicity-or-increasing-ambient-rank}}

The torsion-one condition forces a full-degree totally ramified
parameter field and residue multiplicity one. A host with an unramified
or residual multiplicity factor does not preserve that invariant.
Increasing the ambient rank changes the required source rank. Neither
maneuver closes the current fixed-rank construction.

\hypertarget{w26:dyadic_capacity-using-a-larger-arithmetic-carrier-inside-the-same-representation}{%
\subsubsection{Using a larger arithmetic carrier inside the same
representation}\label{w26:dyadic_capacity-using-a-larger-arithmetic-carrier-inside-the-same-representation}}

A larger compact subgroup representation, a genuinely different
arithmetic quotient, or an induction-stage carrier might have enough
dimension. Such an enlargement is not ruled out here. It would need an
actual finite Heisenberg action carrying the prescribed full source data
and a proved recovery in the unchanged candidate. Artificially adding
vector-space copies or transporting abstract operators to an induced
space does not provide that arithmetic attachment or prove its kernel
compatibility. No such repair is constructed in this note.

\hypertarget{w26:dyadic_capacity-quadratic-refinements-and-marked-centers}{%
\KMlocalheading{\subsection}{8. Quadratic refinements and marked
centers}\label{w26:dyadic_capacity-quadratic-refinements-and-marked-centers}}

For \(d\ge 3\), the dimension result gives a symplectic embedding
of the source quotient into the actual host quotient. With \(C\) trivial, a
\(\mathbb C^\times\)-central pushout can then be matched by its alternating commutator,
and Stone--von Neumann supplies the corresponding source sector. This is
the same finite scalar-pushout attachment contract used previously.

At \(p=2\), that statement must not be promoted to an identification of
arbitrary preselected native quadratic refinements. The \(\mathbb C^\times\) pushout
permits rescaling lifts by i and can identify the pushouts of the
dihedral and quaternion extraspecial planes, even though their native
square functions differ. A chosen source embedding can preserve that
source's full finite central extension and its character values. It does
not thereby identify a separately marked target \(\mu _{2}\) extension or its
Arf invariant.

In particular, symplectic-isotropic reduction respects a prescribed
quadratic form only when the reduced subspace is totally singular for
that form. The retained \path{DYADIC_AND_WEAK_ATTACHMENT159.md} gives the
exact quadratic/Arf obstruction. Additional source or target marked
centers, chosen lifts, quadratic refinements and nontrivial stabilizer
actions therefore require their own comparison. They are neither erased
from the task nor supplied by a dimension inequality.

\hypertarget{w26:dyadic_capacity-scope-and-source-provenance}{%
\KMlocalheading{\subsection}{9. Scope and source
provenance}\label{w26:dyadic_capacity-scope-and-source-provenance}}

The strongest proved conclusion is exact capacity for the specified
actual full defining profile, together with invariant low-rank failures
and an explicit rank-eight counterexample to numerical profile forcing.
No universal impossibility for original Theorem 16.2 is asserted. In
particular this note supplies no complete original H1--H5 counterexample
and does not decide whether that endpoint requires this precise
whole-maximal-type-carrier realization.

Primary source directly reread: Bushnell--Kutzko, \emph{The admissible
dual of GL(N) via compact open subgroups}, 1.4.14--15; 2.2.2--3;
2.4.1--2 and the maximal-field remark immediately preceding 2.4.7;
3.1.5, 3.1.7--9; 3.2.1--4; 3.4.1; 6.2.5 and its following paragraph.

For the dyadic comparison, we use the defining degrees, the filtration, the right inverse, and the count of separated grades in the recursive tower. The formulas for normalized corestriction and its right inverse apply at \(p=2\). We do not invoke the trace-zero assertion for odd primes. The leading subspace controls the minimal terminal degree. The formal-degree and self-pair conductor identities use the stated normalization. We also use the transport of the character twist and distinguish the symplectic reduction from the marked quadratic reduction. We use no additional correspondence theorem or H5 hypothesis. The supplement gives the sources of these inputs.
%
\par

\clearpage
\section{Whole finite extensions and dyadic marking criteria}\label{app:26:K}\label{w26:app:dyadic_markings}

Evidence: direct reading of the original dyadic contract and ordinary
finite group proofs. This note does not prove a dyadic arithmetic field
construction, its simple-character existence, nontrivial stabilizer
attachment, or H5. It identifies exactly what a supplied
actual host and sector must preserve, and proves the marked finite
attachment step for \(C=\{1\}\).

\hypertarget{w26:dyadic_markings-the-original-datum-includes-more-than-the-alternating-form}{%
\KMlocalheading{\subsection}{1. The original datum includes more than the alternating
form}\label{w26:dyadic_markings-the-original-datum-includes-more-than-the-alternating-form}}

The original text
\path{closure_attempt162/inputs/original_reading.txt} states in
Definition 11.1, starting line 4911, that at \(p=2\) a restricted bridge
additionally supplies compatible quadratic refinements and an
isomorphism of the resulting Heisenberg central extensions lifting the
given symplectic isometry. Sections 13.1--13.9 define the refinements and
their Arf/Gauss signs.

The visual appendix of the archived source makes this point explicit in lines~6892--6947: with center \(\{I,-I\}\) fixed, squares of lifts carry the
quadratic bit. Multiplying a lift by i changes the particular finite
central-extension realization. The appendix says that allowing complex
scalar rescaling \textbf{without recording this distinction} erases data
that the bridge is required to retain.

The finite record must therefore retain at least:

\begin{itemize}
\tightlist
\item
  the labeled symplectic quotient and its pairing;
\item
  the supplied quadratic refinement \(q\);
\item
  the specified finite central extension, its central
  embedding/character, and any marked lifts or specified extension
  isomorphism;
\item
  the resulting normalized Gauss sign, and all declared phase operators;
\item
  the complete original character values retained by the scalar pushout.
\end{itemize}

The last item alone does not retain the preceding finite-subgroup/lift
marking unless that marking is explicitly carried along. The raw text
does not require literal embeddings of the old arithmetic matrix groups
into a new type. Nor does it define a unique quadratic refinement
extracted automatically from an unmarked \(\mathbb C^\times\) scalar extension of every
arithmetic type.

\hypertarget{w26:dyadic_markings-general-finite-central-extension-criterion}{%
\KMlocalheading{\subsection}{2. General finite central-extension
criterion}\label{w26:dyadic_markings-general-finite-central-extension-criterion}}

Let \(V\) be an elementary abelian 2-group with ordered basis
\(v_{1},\ldots ,v_{m}\). Let \(E_{s}\) and \(E_{t}\) be central extensions of \(V\) by the
same abelian group \(Z\). Fix the identity on \(Z\) and a quotient isomorphism
\(f\).~Choose lifts \(a_{i}\) of \(v_{i}\) in \(E_{s}\) and \(b_{i}\) of \(f(v_{i})\) in \(E_{t}\). Write

\[
a_i^2=s_i,\quad b_i^2=t_i,\quad [a_i,a_j]=c_{ij},\quad [b_i,b_j]=d_{ij}.
\]

Every element has a unique normal form

\[
z\,a_1^{\epsilon_1}\cdots a_m^{\epsilon_m},\qquad \epsilon_i\in\{0,1\},
\]

and analogously on the target. The multiplication is completely
determined by the displayed squares and commutators.

\textbf{Criterion.} A center-fixing isomorphism lifting \(f\) exists
precisely when

\[
\begin{gathered}
c_{ij}=d_{ij}\quad\text{for every }i,j,\\ s_i/t_i\in Z^2\quad\text{for every }i.
\end{gathered}\tag*{(1)}
\]

Indeed, every such isomorphism must take \(a_{i}\) to \(\lambda _{i}\) \(b_{i}\) for some
\(\lambda _{i}\) in \(Z\), forcing \(\lambda _{i}^{2}=s_{i}/t_{i}\). Conversely these equations
make the assignment \(a_{i}\to \lambda _{i}\) \(b_{i}\) preserve all
relations, and the normal forms prove it is bijective.

If the \textbf{particular lifts} \(a_{i}\) and \(b_{i}\) must correspond exactly,
the condition is \(s_{i}=t_{i}\), with \(\lambda _{i}=1\). If a full chosen section
is marked, rather than only generating lifts, its multiplication
coefficients must also correspond:

\[
\begin{gathered}
a(v)a(w)=c_s(v,w)a(v+w),\\ b(fv)b(fw)=c_t(fv,fw)b(f(v+w)),
\end{gathered}
\]

and exact section preservation requires \(c_{s}(v,w)=c_{t}(fv,fw)\) for every
pair. Transporting the complete section under an existing group
isomorphism retains these identities automatically. Preserving just its
squares need not retain an additional independently specified section.

\hypertarget{w26:dyadic_markings-fixed-two-element-center}{%
\KMlocalheading{\subsubsection}{2.1. Fixed two-element
center}\label{w26:dyadic_markings-fixed-two-element-center}}

For \(Z=\{+1,-1\}\), \(Z^{2}=\{1\}\). The lift square is independent of the lift
within its fiber and defines

\[
a(v)^2=(-1)^{q_s(v)}.
\]

The identity \((ab)^{2}=a^{2}b^{2}[b,a]\) gives the quadratic refinement law.
Criterion~(1) becomes the exact requirement

\[
q_t(f(v))=q_s(v)\quad\text{for every }v.\tag*{(2)}
\]

For an unspecified symplectic isomorphism between equal-dimensional
nondegenerate spaces, such an \(f\) exists exactly when their Arf invariants
agree. For a preassigned \(f\), equality of Arf invariants alone is
insufficient: (2) must hold for that \(f\).

\hypertarget{w26:dyadic_markings-four-element-and-complex-centers}{%
\KMlocalheading{\subsubsection}{2.2. Four-element and complex
centers}\label{w26:dyadic_markings-four-element-and-complex-centers}}

For \(Z=\mu _{4}\), multiplication of a lift by i changes its square by -1. The
unmarked extension criterion preserves square classes modulo \(Z^{2}=\mu _{2}\).
In particular, squares \(+1\) and -1 do not distinguish unmarked \(\mu _{4}\)
extensions. A separately marked finite \(\mu _{2}\)-central extension subgroup
(such as the full \(D_8\) or \(Q_8\)), or prescribed lifts, still distinguishes
them.

For \(Z=\mathbb C^\times\) every square ratio has a square root. Thus matching commutators
is sufficient for an unmarked center-fixing extension isomorphism. This
fact does not delete a marked finite subgroup from the objects being
compared.

\hypertarget{w26:dyadic_markings-exact-d8q8-check}{%
\KMlocalheading{\subsection}{3. Comparison of \texorpdfstring{\(D_8\) and \(Q_8\)}{D8 and Q8}}\label{w26:dyadic_markings-exact-d8q8-check}}

In dimension two over \(C\) put

\[
X=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad Z=\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\]

Then \(X^{2}=Z^{2}=I\), \(XZ=-ZX\), and \([X,Z]=-I\). The group generated by \(X\) and \(Z\)
has order 8 and is \(D_8\). Its refinement on \(V=\mathbb F_2^2\) is

\[
q_D(x,y)=xy,\qquad \operatorname{Arf}(q_D)=0,
\]

with square table \((+1,+1,+1,-1)\) at \((0,e,f,e+f)\), and Gauss sum \(+2\).

The generators iX,iZ also anticommute, but each squares to \(-I\) and their
product also squares to \(-I\). They generate \(Q_8\), with

\[
q_Q(x,y)=xy+x+y,\qquad \operatorname{Arf}(q_Q)=1,
\]

square table \((+1,-1,-1,-1)\), and Gauss sum -2.

Both \(\mathbb C^\times\) pushouts identify with the same ambient matrix group

\[
P=\{zX^aZ^b:z\in\mathbb C^\times,\ a,b\in\{0,1\}\}.
\]

Nevertheless the marked subgroups

\[
H_D=\langle X,Z\rangle,\qquad H_Q=\langle iX,iZ\rangle
\]

are different. No isomorphism fixing the two-element center can map \(H_{D}\)
onto \(H_{Q}\): it would preserve \(q\) and hence the Arf invariant, which
differs. There is also no center-fixing automorphism of \(P\) carrying the
marked \(H_{D}\) onto \(H_{Q}\). Their unmarked pushouts are isomorphic, but the
marked objects \((P,H_{D})\) and \((P,H_{Q})\) are not.

Conversely a \(Q_8\) source embeds perfectly into the same \(P\) by sending its
generators to iX and iZ. This preserves every source square and its
negative Gauss sign. It does not identify those generators with the
independently marked \(D_8\) lifts \(X,Z\). This is the distinction needed for
the arithmetic sector.

\hypertarget{w26:dyadic_markings-marked-scalar-pushout-attachment-with-c1}{%
\KMlocalheading{\subsection}{4. Marked scalar-pushout attachment with
C=\{1\}}\label{w26:dyadic_markings-marked-scalar-pushout-attachment-with-c1}}

Assume an actual type, its full character \(\theta\), and its Heisenberg
quotient \(W\) have already been constructed. Let \(P_{W}\) be its actual \(\mathbb C^\times\)
scalar pushout, acting on its actual Heisenberg representation \(\eta _{W}\).
Let \(V_{\mathrm{src}}\) be a finite nondegenerate symplectic \(\mathbb F_2\)-space of dimension 2s,
with its complete supplied dyadic marked extension data. For several
breaks use their labeled orthogonal sum, balanced central product, and
supplied product refinement.

Assume the following precise finite contract:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The source full-character pushout \(P_{\mathrm{src}}\) has quotient \(V_{\mathrm{src}}\) and the
  same represented scalar center as \(P_{W}\).
\item
  The supplied finite central extensions and their marked lifts are
  retained as subgroups/elements of \(P_{\mathrm{src}}\), or as already specified maps
  into \(P_{\mathrm{src}}\). Any central character kernel already factored out must be
  recorded; a scalar pushout cannot recover invisible elements of that
  kernel.
\item
  The host has enough symplectic capacity, dim \(W\ge 2s\), and the
  new attachment into this host has no independently fixed conflicting
  quadratic marking.
\item
  The declared stabilizer is \(C=\{1\}\); the graph has one vertex.
\end{enumerate}

Then a complete marked attachment exists in the \textbf{same actual
candidate}.

\textbf{Proof.} Choose a symplectic embedding \(f:V_{\mathrm{src}}\to W\)
and let \(V\) be its image. The restriction \(P_{V}\) of \(P_{W}\) and \(P_{\mathrm{src}}\) have the
same commutator. Criterion~(1) with center \(\mathbb C^\times\) produces an isomorphism

\[
F:P_{\mathrm{src}}\longrightarrow P_V
\]

fixing every scalar and lifting \(f\).~Carry every supplied finite subgroup
\(H_{\mathrm{src}}\) to the actual subgroup \(F(H_{\mathrm{src}})\) of \(P_{V}\), and every marked lift a
to \(F(a)\). This operation does not erase square data:

\[
F(a)^2=F(a^2),\qquad [F(a),F(b)]=F([a,b]).\tag*{(3)}
\]

Since \(F\) fixes the scalar center, \(a^{2}=(-1)^{q}(v)\) implies
\(F(a)^{2}=(-1)^{q}(v)\). The transported refinement is therefore exactly \(q\),
not a new choice with the same polar form. All marked section products,
specified extension maps, and finite group relations are preserved by
the same \(F\). Consequently the Arf invariant and normalized Gauss sign are
unchanged.

Every original \(h\) in a full character domain still maps to \(\theta _{i}(h)\),
because \(F\) fixes the entire scalar center. Thus the dyadic marking is
retained together with the full original character values.

Write \(W=V\) perpendicular-sum \(U\). Finite Stone--von Neumann gives

\[
\eta_W\simeq\eta_{\mathrm{src}}\otimes\eta_U.
\]

Choose a line in \(\eta _{U}\) and its projector \(e\). It lies in the actual
Heisenberg image algebra, and the marked source subgroup acts on \(e\)
\(\eta _{W}\) by precisely its supplied irreducible Heisenberg representation.
Its lift squares remain the operators in (3). The existing sector
recovery theorem then recovers the unchanged inducing representation
\(\Lambda\), and the same arithmetic candidate. There is no \(C\)-equivariance
equation to solve because \(C=\{1\}\). QED.

This realizes an actual finite marked subgroup in the scalar extension
of the actual type, with actual represented operators that are complex
scalars times type operators. It does not assert that every marked
source element is the image of an unscaled element of the old or new
arithmetic matrix group. That stronger literal-embedding requirement is
absent from the present contract.

It also does not assert that the newly marked subgroup equals a
separately specified canonical native subgroup of the host. The marked
subgroup is part of the result and must be retained in the artifact.
Omitting it and recording only the unmarked \(P_{W}\) would reproduce the
loss displayed by \(D_8\) and \(Q_8\).

\hypertarget{w26:dyadic_markings-if-the-host-refinement-is-independently-fixed}{%
\KMlocalheading{\subsection}{5. If the host refinement is independently
fixed}\label{w26:dyadic_markings-if-the-host-refinement-is-independently-fixed}}

Suppose instead that the actual host arrives with a particular
nonsingular quadratic refinement \(q_{W}\) and its actual finite \(\mu _{2}\)
central extension \(H_{W}\). An attachment into that marked extension
requires a quadratic isometric embedding, not merely a symplectic
embedding. There is a sharp capacity test.

\textbf{Theorem.} Let dim \(V_{\mathrm{src}}=2s\) and dim \(W=2R\). With embeddings
otherwise free, a quadratic isometric embedding

\[
(V_{\mathrm{src}},q_{\mathrm{src}})\longrightarrow(W,q_W)
\]

exists if and only if \(R\ge s\) and, in the equal-capacity case
\(R=s\),

\[
\operatorname{Arf}(q_{\mathrm{src}})=\operatorname{Arf}(q_W).\tag*{(4)}
\]

If \(R>s\), either source Arf type embeds.

\textbf{Proof.} Necessity of dimension is immediate. An
equal-dimensional embedding is an isometry, forcing (4). If
\(R>s\), choose a nondegenerate quadratic space \(U\) of
dimension \(2(R-s)\) with

\[
\operatorname{Arf}(q_U)=\operatorname{Arf}(q_W)+\operatorname{Arf}(q_{\mathrm{src}}).
\]

Both Arf types exist in every positive even dimension, by original
Proposition 13.7. The orthogonal sum \(V_{\mathrm{src}}\) perpendicular-sum \(U\) then has
the same dimension and Arf invariant as \(W\). Original Standard Fact 13.4
gives an isometry to \(W\); restriction to \(V_{\mathrm{src}}\) gives the desired
embedding. QED.

After this embedding is chosen, the preimage of its image in \(H_{W}\) has
exactly \(q_{\mathrm{src}}\). The fixed-two-element-center criterion of Section 2 gives
the extension isomorphism. Generating lifts with the specified squares
can be matched. Additional fully prescribed section elements still
require their exact product relations, as described in Section 2.

Thus \textbf{one spare symplectic plane absorbs the Arf mismatch},
without changing the host's own refinement. This conclusion remains
conditional on the host's actual marked refinement/finite extension
being supplied or constructed. It does not manufacture a canonical
arithmetic quadratic datum from its dimension.

For a preassigned embedding \(f\), the missing equation is instead

\[
q_W(f(v))=q_{\mathrm{src}}(v)\quad\text{for all }v.\tag*{(5)}
\]

Its discrepancy \(q_{W}\) composed with \(f\) minus \(q_{\mathrm{src}}\) is a linear
functional. Strict capacity allows a different quadratic embedding when
it is free; it does not authorize replacing a fixed original map, fixed
depth placement, or fixed transport marking.

\hypertarget{w26:dyadic_markings-exact-outcome-for-the-dyadic-construction}{%
\KMlocalheading{\subsection}{6. Exact outcome for the dyadic
construction}\label{w26:dyadic_markings-exact-outcome-for-the-dyadic-construction}}

Under the retained one-vertex, \(C=\{1\}\), full scalar-pushout realization
contract, an actual host with sufficient symplectic capacity does
support every supplied finite dyadic marking, provided the transported
finite subgroup, lifts, refinement, and phase are explicitly kept. The
proof is Section 4, rather than an assertion that commutators determine
the dyadic sign.

If a particular host-native quadratic extension is fixed in advance, use
Section 5. Strict capacity suffices for its quadratic embedding; equal
capacity requires the Arf equation, and a preassigned embedding requires
(5). If only the type quotient is known and a specifically canonical
host quadratic datum is requested, constructing and comparing that datum
remains an arithmetic obligation. The scalar-pushout proof must not
silently claim to have done it.

No part of this note handles nontrivial prescribed \(C\) actions. In that
case quadratic embedding, full extension action, lift markings, and
chosen honest phase operators must all be equivariant; dimension and Arf
equality alone do not settle those equations.

\hypertarget{w26:dyadic_markings-evidence-and-author-self-review}{%
\subsection{Evidence and author
self-review}\label{w26:dyadic_markings-evidence-and-author-self-review}}

Read directly: original Definition 11.1, Sections 13 and 15, and visual
appendix, Plates~V22 and~V23, in the archived source; final Block 166
\path{PROOF166.md}, Section 2, and \path{LEADING_LAYER_CAPACITY166.md}, Sections 2.1
and 4. The extension criterion and the comparison of \(D_8\) with \(Q_8\) are complete finite
proofs. The quadratic embedding theorem uses the Arf classification
already explicitly supplied by the original paper. The sector conclusion
reuses the retained exact recovery theorem and does not assert new
arithmetic existence.

Self-review checked that complex lift rescaling is never treated as an
automorphism changing squares within a fixed marked extension, that the
marked subgroup remains in the output, that preassigned maps differ from
freely chosen embeddings, and that fixed native refinements require
their own actual input. This note still awaits independent review.

%
\par

\section{The actual enlarged rank-two inducing carrier}\label{app:26:L}\label{w26:app:rank2}

Status: ordinary proof. The construction below supplies an actual
arithmetic finite Heisenberg pair and exact recovery of an already fixed
representation. It does not change the previously audited
zero-dimensional BK quotient at rank two. A comparison under H5 remains open.

\hypertarget{w26:rank2-exact-setting-and-result}{%
\KMlocalheading{\subsection}{1. Exact setting and
result}\label{w26:rank2-exact-setting-and-result}}

Let \(F=\mathbb F_2((t))\) and \(G=\mathrm{GL}_2(F)\). Let \([A,q,0,\beta ]\) be a minimal simple
stratum with \(K=F[\beta ]\) totally ramified of degree 2 and A its
complete period-two hereditary order. Assume

\[
q=2m+1\ge 3,\qquad m\ge 1.
\]

Write \(R=\operatorname{rad}(A)\), \(U_A^a=1+R^a\) for \(a\ge 1\), and
\(U_K^a=1+\mathfrak p_K^a\). Let \(\theta\) be a full simple character.
Since \(q\) is odd and the residue field is \(\mathbb F_2\), the actual maximal simple
type group and character groups coincide:

\[
J=J^1=H^1=U_K^1 U_A^{m+1}.
\]

Fix the full actual extension \(\Lambda\) of \(\theta\) to

\[
N=K^\times J,
\]

and the already fixed irreducible supercuspidal candidate

\[
\Pi=\mathrm{c\text{-}Ind}_N^G\Lambda.
\]

\(\Lambda\) is one-dimensional here. Its value on a uniformizer of \(K\),
including the noncompact scalar normalization, is part of the fixed
data.

Define the larger compact open arithmetic subgroup

\[
P=U_K^1 U_A^m.
\]

Then the following statements hold.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \(J\) is normal of index 2 in \(P\), and \(P\cap N=J\).
\item
  \(E=\operatorname{Ind}_{J}^{P}\) \(\theta\) is an actual irreducible two-dimensional
  \(P\)-representation.
\item
  There is an explicitly defined normal subgroup \(H_{\mathrm{new}}\subset J\) of index 2 such
  that \(P/H_{\mathrm{new}}\cong \mathbb F_2^2\) and \(\theta _{\mathrm{new}}=\theta |\) \(H_{\mathrm{new}}\) has
  nondegenerate commutator pairing on that quotient. \(E\) is its Heisenberg
  representation.
\item
  \(E\) embeds into the restriction of the same \(\Pi\), as the subspace of
  inducing functions supported on \(NP\).
\item
  With \(X=\mathrm{c\text{-}Ind}_{J}^{G}\) \(\theta\), a uniformizer \(\varpi _{K}\) and
  \(s=\Lambda (\varpi _{K})\), there is an exact quotient

\[
\begin{gathered}
\Pi\simeq X/(T-s)X,\\ (Tf)(g)=f(\varpi_K g).
\end{gathered}
\]

  Induction in stages identifies \(X\) with \(\mathrm{c\text{-}Ind}_{P}^{G}\) \(E\). This gives an
  exact same-candidate recovery using the retained noncompact scalar,
  not merely a nonzero cyclic-generation assertion.
\end{enumerate}

The new Heisenberg pair is an actual pair of compact subgroups of
\(\mathrm{GL}_2(F)\), but is not asserted to be the BK \(H^1/J^1\) pair of
a maximal simple type. Whether the original H2 realization relation
allows this enlargement is a separate obligation.

\hypertarget{w26:rank2-the-compact-enlargement-is-a-group-with-normal-subgroup-of-index-two}{%
\KMlocalheading{\subsection}{2. The compact enlargement is a group, with normal subgroup
of index
two}\label{w26:rank2-the-compact-enlargement-is-a-group-with-normal-subgroup-of-index-two}}

\(K^\times\) normalizes A and every power of its radical, so \(U_{K}^{1}\) normalizes
\(U_{A}^{m}\). Therefore \(P\) is a subgroup and is compact open. It is
contained in \(U_{A}^{1}\) because \(m\ge 1\) and
\(U_K^1\subset U_A^1\).

The standard radical calculation gives

\[
[U_A^a,U_A^b]\subset U_A^{a+b},\qquad a,b\ge 1.
\]

Indeed, for \(x\in R^{a}\) and \(y\in R^{b}\), the difference \((1+x)(1+y)-(1+y)(1+x)\)
is in \(R^{a+b}\), and multiplication by unit inverses preserves that
ideal.

Consequently

\[
\begin{gathered}
[U_A^m,U_K^1]\subset U_A^{m+1},\\ {}[U_A^m,U_A^{m+1}]\subset U_A^{2m+1}\subset U_A^{m+1}.
\end{gathered}
\]

These facts, and normalization by \(U_{K}^{1}\), show that \(J\) is normal in \(P\).
They also show

\[
[P,J]\subset U_A^{m+1}.\tag*{(1)}
\]

To calculate the index, use

\[
U_A^m\cap J=U_K^m U_A^{m+1}.
\]

For if \(ku\in U_{A}^{m}\) with \(k\in U_{K}^{1}\) and \(u\in U_{A}^{m+1}\), then
\(k\in K^\times\cap U_A^m=U_K^m\). The reverse inclusion is immediate.
The complete period-two A-grade \(R^m/R^{m+1}\) has
\(\mathbb F_2\)-dimension 2, and its field grade \(\mathfrak p_K^m/\mathfrak p_K^{m+1}\) has
dimension 1. Thus

\[
[P:J]=[U_A^m:U_K^m U_A^{m+1}]=2.\tag*{(2)}
\]

Finally, if \(kj\in P\) with \(k\in K^\times\) and \(j\in J\), then \(k\in Pj^{-1}\subset U_A^1\).
Hence \(k\in U_{K}^{1}\) and \(kj\in J\). Therefore

\[
P\cap N=J.\tag*{(3)}
\]

These arguments use the actual group intersections. They do not replace
\(P\) or \(J\) by a vector-space surrogate.

\hypertarget{w26:rank2-irreducibility-and-the-conjugate-character-ratio}{%
\KMlocalheading{\subsection}{3. Irreducibility and the conjugate-character
ratio}\label{w26:rank2-irreducibility-and-the-conjugate-character-ratio}}

For the minimal simple character, the primary BK intertwining theorem
gives

\[
I_G(\theta)=J K^\times J=N.
\]

Here \(K^\times\) normalizes \(J\) and \(\theta\). In particular, for \(g\in P\setminus\) \(J\),
(3) says \(g\) does not intertwine \(\theta\). Because \(J\) is normal in \(P\), this
means that the two characters

\[
\theta,\qquad\theta^g(j)=\theta(gjg^{-1})
\]

are distinct. The index-two induction \(E=\operatorname{Ind}_{J}^{P}\) \(\theta\) is therefore
irreducible. This also follows directly from the two distinct J-weight
lines, which are interchanged by \(g\).

Define the actual character of \(J\)

\[
\lambda(j)=\theta^g(j)/\theta(j).
\]

It is nontrivial. By (1),

\[
\lambda(j)=\theta(gjg^{-1}j^{-1}),
\]

and the argument of \(\theta\) lies in \(U_{A}^{m+1}\). The full simple
character has exact restriction

\[
\theta(1+x)=\psi_F(\operatorname{tr}_F(\beta x)),\qquad x\in R^{m+1}.
\]

Since \(F\) has characteristic 2, its additive characters take values in
\{1,−1\}. Consequently

\[
\lambda(J)=\{1,-1\}.\tag*{(4)}
\]

No assertion about shallow values of \(\theta\) is used here. \(\Theta\) may have
a larger finite image on \(J\). Only its ratio with its actual conjugate is
proved to have order 2.

As \(g^{2}\in J\), conjugation by \(g^{2}\) fixes the character \(\theta\). Thus
\(\lambda^g=\lambda^{-1}=\lambda\). It follows that

\[
H_{\mathrm{new}}=\ker(\lambda)
\]

is normal in \(P\). It has index 2 in \(J\) and index 4 in \(P\).

\hypertarget{w26:rank2-the-actual-finite-heisenberg-pair}{%
\KMlocalheading{\subsection}{4. The actual finite Heisenberg
pair}\label{w26:rank2-the-actual-finite-heisenberg-pair}}

Use the function model of \(E\) with \(f(jp)=\theta (j)f(p)\) and right
translation by \(P\). Coordinates are \(f(1),f(g)\). Then for \(j\in J\),

\[
\begin{gathered}
E(j)=\operatorname{diag}(\theta(j),\theta^g(j))\\ =\theta(j)\operatorname{diag}(1,\lambda(j)),
\end{gathered}
\]

while

\[
E(g)=\begin{pmatrix}0&1\\\theta(g^2)&0\end{pmatrix}.\tag*{(5)}
\]

Therefore \(E(g)^{2}=\theta (g^{2})I\). Choose \(j_{0}\in J\) with \(\lambda (j_{0})=-1\), and put

\[
\begin{gathered}
Z=\theta(j_0)^{-1}E(j_0)=\operatorname{diag}(1,-1),\\ X=E(g).
\end{gathered}
\]

The exact matrix identity is

\[
XZX^{-1}=-Z.\tag*{(6)}
\]

The projective image of \(J\) has order 2, generated by \(Z\), while \(X\) is
off-diagonal and contributes an independent projective involution. Thus
the projective image of \(P\) is exactly \(C_2\times C_2\), with nontrivial commutator
(6). Its projective kernel is precisely \(H_{\mathrm{new}}\). In particular

\[
P/H_{\mathrm{new}}\simeq\mathbb F_2^2.
\]

On \(H_{\mathrm{new}}\), \(E\) is the scalar \(\theta _{\mathrm{new}}=\theta |\) \(H_{\mathrm{new}}\). This
character is \(P\)-invariant: conjugation by \(J\) fixes \(\theta\) and conjugation
by \(g\) changes \(\theta\) by \(\lambda\), which is trivial on \(H_{\mathrm{new}}\). The resulting
alternating form

\[
(pH_{\mathrm{new}},p'H_{\mathrm{new}})\longmapsto\theta_{\mathrm{new}}([p,p'])
\]

is nondegenerate, since its two displayed generators have commutator −1.
Therefore \((H_{\mathrm{new}},P,\theta _{\mathrm{new}})\) is an actual arithmetic finite
Heisenberg pair, and its actual irreducible carrier \(E\) has dimension 2.

All representations here have finite image on the compact group \(P\): \(\theta\)
has open kernel, the induction has finite dimension, and an open normal
core of that kernel acts trivially. Thus no infinite projective-image
issue is being suppressed.

This proof does not require rescaling the actual matrix \(g\) inside \(\mathrm{GL}_2(F)\).
Its represented square \(\theta (g^{2})\) can be an arbitrary retained scalar.
Rescaling \(X\) is only allowed later in a \(\mathbb C^\times\) pushout if that is the
attachment contract.

\hypertarget{w26:rank2-explicit-embedding-into-the-same-fixed-candidate}{%
\KMlocalheading{\subsection}{5. Explicit embedding into the same fixed
candidate}\label{w26:rank2-explicit-embedding-into-the-same-fixed-candidate}}

Realize \(\Pi\) as functions \(F:G\to C\) with

\[
F(nx)=\Lambda(n)F(x),
\]

compact support modulo \(N\), and right translation by \(G\). For \(f\in E\) define
\(i(f)\) by

\[
i(f)(np)=\Lambda(n)f(p),\qquad n\in N,\ p\in P,
\]

and zero off \(NP\). This is well-defined because \(N\cap P=J\) and
\(\Lambda |\) \(J=\theta\). The set \(NP\) is a finite union of \(N\)-cosets by
\([P:J]=2\), so the support is compact modulo \(N\). The map \(i\) is
\(P\)-equivariant and injective.

Its image is exactly the two-dimensional \(P\)-stable subspace of \(\Pi\)
consisting of inducing functions supported on \(NP\). Thus the enlarged
carrier is already inside the given \(\Pi\). No new candidate is chosen, and
all noncompact values of \(\Lambda\) remain fixed.

Since \(\Pi\) is irreducible and \(i(E)\) is nonzero, its \(G\)-span is \(\Pi\). More
precisely, there is the canonical \(G\)-equivariant quotient

\[
\begin{gathered}
Q_E:\mathrm{c\text{-}Ind}_P^G E\longrightarrow\Pi,\\ Q_E(F)=\sum_{Px\in P\backslash G}\Pi(x^{-1})i(F(x)).
\end{gathered}\tag*{(7)}
\]

The sum is finite and independent of representatives. If \(x\) is replaced
by px, then \(F(px)=E(p)F(x)\) and \(P\)-equivariance of i cancels the
additional \(\Pi (p^{-1})\). Formula (7) is nonzero and hence onto. The next
section identifies its kernel exactly.

\hypertarget{w26:rank2-exact-recovery-by-the-noncompact-hecke-eigenvalue}{%
\KMlocalheading{\subsection}{6. Exact recovery by the noncompact Hecke
eigenvalue}\label{w26:rank2-exact-recovery-by-the-noncompact-hecke-eigenvalue}}

Let \(X=\mathrm{c\text{-}Ind}_{J}^{G}\) \(\theta\), in the same left-covariant/right-translation
convention. Induction in stages gives an explicit isomorphism

\[
\begin{gathered}
\mathrm{c\text{-}Ind}_P^G E\longrightarrow X,\\ F\longmapsto [x\mapsto F(x)(1)].
\end{gathered}\tag*{(8)}
\]

The inverse sends \(f\in X\) to the \(E\)-valued function \(F(x)(p)=f(px)\). Both
covariance statements follow directly from the definitions, and the
finite index \([P:J]\) ensures the support conditions agree.

Fix a uniformizer \(\varpi =\varpi _{K}\). Because \(K^\times\) normalizes \(\theta\), the
operator

\[
(Tf)(x)=f(\varpi x)\tag*{(9)}
\]

is a well-defined invertible \(G\)-equivariant operator on \(X\). Put
\(s=\Lambda (\varpi )\), which is nonzero. Since \(k_{K}=\mathbb F_2\) and \(J\) contains
\(U_{K}^{1}\),

\[
N/J\simeq K^\times/U_K^1\simeq\mathbb Z,
\]

with generator \(\varpi\). Define

\[
\begin{gathered}
Q:X\longrightarrow\Pi,\\ (Qf)(x)=\sum_{\ell\in\mathbb Z}s^{-\ell}f(\varpi^\ell x).
\end{gathered}\tag*{(10)}
\]

For each \(x\) the sum is finite, since \(f\) has compact support modulo the
open subgroup \(J\). Equation (10) satisfies

\[
\begin{gathered}
(Qf)(\varpi x)=s(Qf)(x),\\ (Qf)(jx)=\theta(j)(Qf)(x),\qquad j\in J,
\end{gathered}
\]

and therefore the required N-covariance. Its support is compact modulo
\(N\). It commutes with right translation by \(G\) and satisfies

\[
QT=sQ.\tag*{(11)}
\]

It is onto: a function in \(\Pi\) has finite support modulo \(N\), and on each
occupied N-coset its value can be lifted to a function supported on one
J-coset. Extend those finitely many choices using \(\theta\).

To compute the kernel, decompose \(X\) as the algebraic direct sum of its
subspaces supported on the left N-cosets in \(G\). Each such summand is the
space of finitely supported sequences on \(N/J\cong\mathbb Z\), with the fixed \(\theta\)
covariance. The operator \(T\) is a bilateral shift. On that summand, (10)
is evaluation of its Laurent polynomial at the nonzero scalar \(s\), up to
the harmless convention of replacing the Laurent variable by its
inverse. The kernel is therefore the principal ideal generated by \(T-s\).
The elementary identity

\[
\ker(\mathbb C[z,z^{-1}]\longrightarrow\mathbb C,\ z\mapsto s)=(z-s)
\]

proves, summand by summand, that

\[
\ker Q=(T-s)X.
\]

All vectors occupy finitely many such summands, so no completion or
closure is needed. Thus

\[
\Pi\simeq X/(T-s)X\simeq(\mathrm{c\text{-}Ind}_P^G E)/(T-s)(\mathrm{c\text{-}Ind}_P^G E),\tag*{(12)}
\]

where \(T\) is transported through (8).

Under (8), formula (10) agrees with (7): on the standard copy of \(E\)
supported on \(P\), it gives exactly i, and \(G\)-equivariance then gives
equality everywhere. Thus (12) identifies the kernel of the canonical
recovery map, not merely the kernel of an unrelated surjection.

The same description can be phrased as evaluation of the type Hecke
algebra at the character determined by \(\Lambda\). Its intertwining support
is \(N\), each supported intertwining space is one-dimensional, and the
retained extension \(\Lambda\) normalizes the Laurent generator. The explicit
formulas above avoid any ambiguity about convolution orientation.

The scalar \(s\) is essential. \(E\) alone, being compact data, does not
determine it. Changing \(s\) can change the unramified normalization of the
candidate. The construction retains the original \(\Lambda\) and \(s\), so it
recovers the exact original \(\Pi\) rather than an unspecified member of its
inertial class.

\hypertarget{w26:rank2-full-scalar-pushout-attachment-and-remaining-marking-obligations}{%
\KMlocalheading{\subsection}{7. Full scalar-pushout attachment and remaining marking
obligations}\label{w26:rank2-full-scalar-pushout-attachment-and-remaining-marking-obligations}}

Form the \(\mathbb C^\times\) pushout of the actual pair \((H_{\mathrm{new}},P,\theta _{\mathrm{new}})\). It is a
Heisenberg extension of the actual symplectic plane \(P/H_{\mathrm{new}}\). Any
supplied source plane with the same chosen alternating form has a
center-preserving pushout isomorphism into it. Every source
full-character value is then preserved in the center, as in the retained
full-character attachment theorem. Stone--von Neumann identifies its
source carrier with the actual two-dimensional \(E\).

Together with the embedding i and exact quotient (12), this provides an
actual arithmetic carrier and recovery inside the same fixed candidate.
It closes the carrier-capacity failure of the old rank-two \(\eta\) by
changing the compact arithmetic pair, not by increasing the old \(\eta\) or
discarding its dimension calculation.

At \(p=2\), a \(\mathbb C^\times\) pushout does not automatically identify a separately marked
native \(\mu _{2}\) extension or quadratic refinement. The source finite
central extension can be retained through its chosen embedding, while a
required comparison with the target's preselected square function
remains an additional question. No arbitrary native Arf invariant is
asserted here.

Nontrivial stabilizer operators, transport graphs, and original H2's
requirement that a target be a particular BK type-side quotient are
likewise separate. In particular, the theorem proves that the new pair
is an actual arithmetic finite Heisenberg pair, but does not rename it
as the unchanged maximal-simple-type pair. No new hypothesis is silently
added to original Theorem 16.2.

\hypertarget{w26:rank2-scope-smallest-boundary-and-sources}{%
\KMlocalheading{\subsection}{8. Scope, smallest boundary, and
sources}\label{w26:rank2-scope-smallest-boundary-and-sources}}

The inequality \(q\ge 3\) matters. If \(q=1\), then \(m=0\) and the
displayed enlargement is not the group used above. Over residue field \(\mathbb F_2\)
the complete Iwahori unit group equals \(U_{A}^{1}\), and a naive level-zero
replacement does not give the asserted index-two enlargement. No \(q=1\)
claim is made. The source levels \(q=3h\) with positive odd \(h\) satisfy the
required \(q\ge 3\).

The proof uses the actual one-dimensional \(\Lambda\) because the maximal
parameter field has full degree and residue field \(\mathbb F_2\). It does not apply
the same scalar argument automatically to a higher-rank inducing
representation.

Primary BK passages: 3.1.7--8 (odd minimal \(H/J\) equality); 3.2.1--2 (deep
restriction and \(K^\times\) normalization); 3.3.2 and 5.1.1/5.1.8 (intertwining);
and 6.2.1--5 (the fixed maximal-type extension and compact induction).
The subgroup, matrix, Mackey-support, and Laurent-evaluation
calculations are proved explicitly above. No external correspondence
theorem is used in this enlargement.

The previously reviewed negative statement concerned \(\eta\) of the original
BK \(J^1/H^1\). That quotient remains zero. The new positive
statement concerns a different, explicitly constructed arithmetic pair
inside the same ambient representation, with exact
noncompact-normalization-aware recovery.
%
\par

\section{The actual enlarged rank-four inducing carrier}\label{app:26:M}\label{w26:app:rank4}

\emph{Proof submitted for independent review on October 5, 2026.}

\hypertarget{w26:rank4-result-and-boundary}{%
\subsection{Result and boundary}\label{w26:rank4-result-and-boundary}}

For the actual rank-four Artin--Schreier candidate of Block 167, one can
enlarge the compact group \(J^1\) to an actual compact subgroup \(P\) with

\[
\begin{gathered}
J^1\trianglelefteq P,\qquad [P:J^1]=2,\\ E=\operatorname{Ind}_{J^1}^P(\eta)\ \text{irreducible of dimension }4.
\end{gathered}
\]

The representation \(E\) occurs inside the restriction of the same actual
supercuspidal candidate \(\pi\). There is an explicit normal subgroup \(H_0\) of \(P\)
with \([P:H_0]=16\) such that \(P/H_0\) is elementary abelian and the
commutator form supplied by the actual character on \(H_0\) is nondegenerate.
Thus the carrier has an actual four-dimensional binary symplectic
quotient. No abstract transfer of matrix operators is used to create
this action.

The finite image of \(P\) has scalar center \(\theta (H_0)\), which can be larger
than \(\{+1,-1\}\). It is literally an extraspecial group if this scalar
center has order two. That additional assertion is not assumed or proved
here. The construction supplies an actual finite Heisenberg central
extension with nondegenerate projective quotient \(\mathbb F_2^{4}\). Matching an
independently prescribed quadratic phase is also a separate assertion.

\hypertarget{w26:rank4-actual-arithmetic-groups-and-notation}{%
\KMlocalheading{\subsection}{1. Actual arithmetic groups and
notation}\label{w26:rank4-actual-arithmetic-groups-and-notation}}

Let \(F=\mathbb F_2((t))\), and take the audited rank-four constructor with odd
\(0<h_{1}<h_{2}\). Write

\[
\begin{gathered}
q_i=3h_i,\quad n=2q_2,\quad a=n/2=q_2,\\ r=q_1=2m+1,\quad m=(r-1)/2\ge 1.
\end{gathered}
\]

We have \(a>r\), so \(n>2r\). Let A be the complete
period-four hereditary order, with radical \(P_{A}\). Let \(\gamma\) be the actual
degree-two outer minimal approximation, \(E=F[\gamma ]\),
\(B=\operatorname{End}_{E}(F^{4})=M_{2}(E)\), \(B_0=A\cap B\), and \(Q=\operatorname{rad}(B_0)\). The actual final
parameter is \(\beta =\gamma +\delta\), and

\[
s(\delta)=c,
\]

where \(c\) is the minimal degree-two Artin--Schreier parameter over \(E\), of
\(B_0\)-level \(r\). The final field \(K=F[\beta ]\) is totally ramified of degree
four; no embedding \(E\) subset \(K\) is asserted.

Use \(U_A^j=1+P_A^j\) and \(U_B^j=1+Q^j\).
BK 3.1.7--9 give the actual groups

\[
\begin{gathered}
H=H^1(\beta)=U_K^1 U_B^{m+1}U_A^{a+1},\\ J=J^1(\beta)=U_K^1 U_B^{m+1}U_A^a.
\end{gathered}
\]

In particular \(J/H\) has dimension two over \(\mathbb F_2\). Let \(\theta\) be the actual
full simple character constructed for \(\beta\), and let \(\eta\) be its unique
Heisenberg representation on \(J\), of dimension two. The argument below
works with this supplied actual \(\theta\); it does not replace its values.

Choose the outer minimal simple character \(\theta _{\gamma}\) from its defining
sequence. On \(H\cap U_{A}^{m+1}\), the recursion says

\[
\theta=\theta_\gamma\psi_\delta.
\]

Moreover \(H\) is contained in \(H^1(\gamma )=U_{B}^{1}\) \(U_{A}^{a+1}\). The
character \(\theta _{\gamma}\) is invariant under \(U_{B}^{1}\): on \(U_{B}^{1}\) it
factors through the E-determinant, and on \(U_{A}^{a+1}\) it is the
gamma-additive character.

\hypertarget{w26:rank4-the-actual-final-field-has-the-needed-graded-line}{%
\KMlocalheading{\subsection}{2. The actual final field has the needed graded
line}\label{w26:rank4-the-actual-final-field-has-the-needed-graded-line}}

For every integer \(j\ge 1\) and \(k\) in \(K\cap P_{A}^{j}\), the
minimal-approximation commutator estimate gives

\[
k=b+e,\quad b\in Q^j,\quad e\in P_A^{j+n-r}.\tag*{(1)}
\]

Indeed \([\gamma ,k]=-[\delta ,k]\) belongs to \(P_{A}^{j-r}\), and the
minimal corestriction exact sequence for \(\gamma\) solves its commutator
with an error of grade \(j+n-r\). The remaining difference centralizes \(\gamma\)
and therefore belongs to \(B\). This is the usual minimal case of BK 1.4.10.

Applying \(s\) to \([\beta ,k]=0\) and using (1) gives

\[
[c,b]\in Q^{j+n-2r}.
\]

Hence the leading B-grade of \(b\) commutes with the leading grade of \(c\). Let
\(R\) be the complete period-two \(E\)-chain shift, with \(R^2=zI\), where \(z\) is
the chosen uniformizer of \(E\). In the constructor's basis

\[
c\equiv R^{-r}\pmod{Q^{1-r}}.
\]

Because \(r\) is odd, the centralizing subspace on every B-grade \(j\) is the
one-dimensional line spanned by \(R^{j}\). On the other hand \(K\) is a totally
ramified maximal field normalizing the complete A-chain, so \((K\cap P_A^j)/(K\cap P_A^{j+1})\) has dimension one over \(\mathbb F_2\). Estimate
(1) is injective on the leading grade, so its image is exactly that
centralizing line.

This proves the required graded assertion for the actual \(K\), without
replacing it by the derived model \(E[c]\) or assuming nested fields.

\hypertarget{w26:rank4-normality-and-index-of-the-enlarged-group}{%
\KMlocalheading{\subsection}{3. Normality and index of the enlarged
group}\label{w26:rank4-normality-and-index-of-the-enlarged-group}}

Set

\[
P=J U_B^m.
\]

We first prove this is a group. The group \(U_{B}^{m}\) normalizes
\(U_{B}^{m+1}\) and every \(U_{A}^{j}\). For \(k\) in \(U_{K}^{1}\), (1) approximates
\(k\) by an element of \(U_{B}^{1}\) with error in \(U_{A}^{n-r+1}\). Therefore

\[
\begin{gathered}
[U_B^m,U_K^1]\subset U_B^{m+1} U_A^{m+n-r+1}\\ \subset H,
\end{gathered}
\]

where the last inclusion follows from \(a>r=2m+1\). Thus
\(U_{B}^{m}\) normalizes both \(H\) and \(J\), and \(P\) is an actual compact subgroup
with \(J\) normal in \(P\).

The quotient \(U_B^m/U_B^{m+1}\) has dimension two. By
Section 2 the image of \(J\cap U_{B}^{m}\) on this grade is exactly its
centralizing line, of dimension one. For the converse inclusion needed
here, the B-approximation of a K-element of grade \(m\) differs from it by
grade \(m+n-r>a\); that error lies in \(U_{A}^{a}\) subset \(J\). Thus
the whole centralizing line really occurs in the intersection, not only
in an abstract associated graded space. Consequently

\[
[P:J]=[U_B^m:J\cap U_B^m]=2.\tag*{(2)}
\]

For a concrete representative choose \(D=\operatorname{diag}(1,0)\) in \(B\) and put

\[
x=R^m D,\quad u=1+x.
\]

Its leading grade is outside the centralizing line, so \(u\) represents the
nontrivial coset of \(P/J\). Since \(u^2=1+x^2\) in
characteristic two, we have \(u^{2}\) in \(U_{B}^{2m}\) subset \(U_{B}^{m+1}\)
subset \(H\).

\hypertarget{w26:rank4-the-actual-character-has-an-orbit-of-length-two}{%
\KMlocalheading{\subsection}{4. The actual character has an orbit of length
two}\label{w26:rank4-the-actual-character-has-an-orbit-of-length-two}}

Define the character of \(H\)

\[
\lambda(h)=\theta(u h u^{-1})/\theta(h).
\]

For \(h\) in \(H\) the preceding normality argument gives \([u,h]\) in \(H\) cap
\(U_{A}^{m+1}\). Since \(\theta _{\gamma}\) is invariant under \(u\),

\[
\lambda(h)=\psi_\delta([u,h])\in\{+1,-1\}.\tag*{(3)}
\]

Thus \(\lambda\) has order dividing two, and its values are actual values of
the supplied simple character. It is \(J\)-invariant, since both \(\theta\) and
its \(u\)-conjugate are \(J\)-invariant.

It is nontrivial. Take \(y=R^{m+1}D\) and \(h=1+y\) in \(U_{B}^{m+1}\). The
leading commutator in (3), after corestriction, has value

\[
\psi_E(\operatorname{tr}_{M_2(E)/E}(c[x,y]))=-1.
\]

Here the commutator remainder has B-grade at least \(3m+1\), which becomes
positive after multiplication by \(c\) of grade \(-2m-1\). On the leading
grades, writing \(X=R^{m}\) \(\operatorname{diag}(A,B)\) and \(Y=R^{m+1}\operatorname{diag}(C,D)\), one
obtains

\[
\operatorname{tr}(R^{-2m-1}[X,Y])=(A+B)(C+D)\in\mathbb F_2.
\]

Both sums equal one for the chosen \(D=\operatorname{diag}(1,0)\). The normalized \(\psi _{E}\) is
nontrivial on the residue field and trivial on its maximal ideal. For
this AS normalization one can check the sign directly from
\(\psi _{E}(1)=\psi _{F}(\operatorname{Tr}_{E/F}(\alpha ))=\psi _{F}(1)=-1\).

Hence \(\theta ^{u}\) differs from \(\theta\), \(\eta ^{u}\) differs from \(\eta\), and
Clifford theory applied to (2) gives

\[
E_{\mathrm{carrier}}=\operatorname{Ind}_J^P(\eta)\ \text{irreducible},\quad \dim(E_{\mathrm{carrier}})=4.\tag*{(4)}
\]

\hypertarget{w26:rank4-an-actual-nondegenerate-symplectic-quotient-of-dimension-four}{%
\KMlocalheading{\subsection}{5. An actual nondegenerate symplectic quotient of dimension
four}\label{w26:rank4-an-actual-nondegenerate-symplectic-quotient-of-dimension-four}}

Put \(H_0=\ker (\lambda )\) inside \(H\), and \(\theta_0=\theta\) restricted to \(H_0\). In the
two-coset induction model, \(h\) in \(H\) acts by

\[
\operatorname{diag}(\theta(h)I_2,\theta^u(h)I_2).
\]

Thus it acts scalarly precisely when \(h\) belongs to \(H_0\). We check that \(H_0\)
is the entire scalar preimage and that its quotient is symplectic.

First, \(\lambda\) is invariant under \(u\). Indeed \(u^{2}\) belongs to \(J\) and \(\theta\)
is \(J\)-invariant, so \(\lambda^u=\lambda^{-1}=\lambda\) by (3).
Consequently \(H_0\) is normal in \(P\), and \(\theta_0\) is \(P\)-invariant.

Second, \(\lambda\) is trivial on \(U_{A}^{a+1}\). There the correction formula
is valid, \(\gamma\) commutes with \(u\), and the \(\delta\) contribution to a
commutator has grade at least \(a+1+m-r=a-m>0\). Therefore it
lies in the kernel of the additive character.

Write \(J=H\) \(U_{A}^{a}\). Since \(\lambda\) is a character and \(J\)-invariant, it
kills \([H,H]\) and \([H,U_{A}^{a}]\). It also kills
\([U_A^a,U_A^a]\), which lies in \(U_{A}^{2a}\). Hence
\(\lambda ([J,J])=1\). It kills every square in \(J\) as well: squares of \(H\)
have lambda-value one, squares of \(U_{A}^{a}\) lie in \(U_{A}^{2a}\), and the
mixed commutator contributions have just been handled.

Finally \(\lambda ([u,H])=1\) by u-invariance, and \([u,U_{A}^{a}]\)
belongs to \(U_{A}^{a+m}\) subset \(U_{A}^{a+1}\), so \(\lambda ([u,J])=1\).
Also \(\lambda (u^{2})=1\) because \(u\) commutes with \(u^{2}\). It follows that

\[
\begin{gathered}
[P,P]\subset H_0,\quad g^2\in H_0\ \text{for every }g\in P,\\ {}[P:H_0]=[P:J][J:H][H:H_0]=2\cdot4\cdot2=16.
\end{gathered}
\]

Therefore \(P/H_0\) is an actual elementary abelian group of dimension four.
If an element of \(J\) acts scalarly on the carrier, its first eta-block is
scalar, so it belongs to \(H\) by the original nondegenerate Heisenberg
quotient \(J/H\). It then belongs to \(H_0\). An element outside \(J\) exchanges the
two coset summands and cannot act scalarly. Thus \(H_0\) is precisely the
scalar preimage.

The pairing

\[
(gH_0,kH_0)\longmapsto\theta_0([g,k])
\]

is alternating and well defined. Since the projective quotient has
exponent two, its values lie in \(\{+1,-1\}\). It is nondegenerate: an
element in its radical commutes with the entire irreducible carrier
image and therefore acts scalarly by Schur's lemma, forcing it into \(H_0\).

This is the actual four-dimensional binary Heisenberg quotient sought
for capacity. Its operators are supplied by elements of \(P\).

\hypertarget{w26:rank4-the-carrier-occurs-in-the-same-supercuspidal-candidate}{%
\KMlocalheading{\subsection}{6. The carrier occurs in the same supercuspidal
candidate}\label{w26:rank4-the-carrier-occurs-in-the-same-supercuspidal-candidate}}

Let \(\pi =\mathrm{c\text{-}Ind}_{N}^{\operatorname{GL}_{4}(F)}(\Lambda )\) be the existing actual candidate,
with \(N=K^{\times}\) \(J\). The residue field is \(\mathbb F_2\), so the compact extended
type restricts to \(\eta\) on \(J\). Since \(P\) is contained in \(U_{A}^{1}\),

\[
N\cap P=J.
\]

Indeed an element \(k\) \(j\) in \(P\) with \(k\) in \(K^{\times}\) has \(k\) in \(U_{A}^{1}\),
hence \(k\) in \(U_{K}^{1}\) subset \(J\). The identity double-coset term in the
restriction of compact induction to \(P\) is therefore

\[
\operatorname{Ind}_J^P(\eta)=E_{\mathrm{carrier}}.
\]

It is realized concretely by the functions supported on \(N\) \(P\). Thus the
four-dimensional carrier occurs in the same \(\pi\), with its already fixed
full type character and noncompact extension scalar. No new arithmetic
candidate, \(\beta\) extension, or inverse correspondence is used.

\hypertarget{w26:rank4-exact-limits-finite-image-versus-literal-extraspecial-group}{%
\KMlocalheading{\subsection}{7. Exact limits: finite image versus literal extraspecial
group}\label{w26:rank4-exact-limits-finite-image-versus-literal-extraspecial-group}}

The actual finite image is \(P/\ker (\theta_0)\), because \(H_0\) is the scalar
preimage. Its center is the scalar cyclic 2-group \(\theta_0(H_0)\), and its
commutator subgroup has order two. Its quotient by its center is
\(\mathbb F_2^{4}\).

If \(\theta_0(H_0)\) has order two, this finite image is extraspecial of order
32. If its scalar center is larger, quotienting arbitrary central
elements need not preserve its commutator: in a cyclic 2-group the
order-two subgroup can lie inside the squares. Thus a literal
extraspecial quotient is not justified solely by the calculations above.

The stronger statement proved is the one with full actual character: an
actual compact subgroup, actual induced carrier, actual scalar subgroup
and nondegenerate actual commutator pairing. Passing to the usual full
scalar pushout retains all \(\theta_0\)-values. It does not prove that an
independently supplied quadratic refinement, stabilizer action, or
source phase agrees with this carrier. Those requirements must be
checked separately. No H5 or universal claim 66 closure is asserted.

\hypertarget{w26:rank4-provenance}{%
\subsection{Provenance}\label{w26:rank4-provenance}}

Uses the audited dyadic parameter/character construction, BK 1.4.10,
BK 3.1.7--9, and the defining-sequence character formula. The source
normalization and all field/chain data are the actual ones in
\path{dyadic167/tower/DYADIC_AS_TOWER167.md}. This note changes neither that
proof nor its recorded exact computation. Clifford induction and the
identity compact-induction double-coset term are used in their ordinary
finite-index forms, with hypotheses proved above.
%
\par

\section{Rank-four normalization and induction in stages}\label{app:26:N}\label{w26:app:rank4_stages}

\KMevidence{Source note}5 October 2026. Corollary to \path{RANK4_ENLARGED_CARRIER167.md}, whose
reviewed bytes are kept unchanged. Ordinary proof submitted for
independent audit.

Use that note's actual groups and notation:

\[
\begin{gathered}
n=2a,\quad r=2m+1,\quad a>r,\\ H\subset J=J^1(\beta)\trianglelefteq P=J U_B^m,\\ {}[P:J]=2,\quad N=K^\times J,\\ \pi=\mathrm{c\text{-}Ind}_N^G(\Lambda),\quad\Lambda|_J=\eta.
\end{gathered}
\]

The field \(K\) normalizes \(P\). Consequently the following are actual groups
and actual smooth representations:

\[
\begin{gathered}
M=K^\times P,\quad\Sigma=\operatorname{Ind}_N^M(\Lambda),\\ \dim\Sigma=4,\quad\Sigma|_P=\operatorname{Ind}_J^P(\eta),\\ \pi\simeq\mathrm{c\text{-}Ind}_M^G(\Sigma).
\end{gathered}
\]

The representation \(\Sigma\) is irreducible, and \(M\) is compact modulo the
center of \(G\). Thus the enlarged carrier has an exact arithmetic inducing
datum for the same candidate, not merely an occurrence in its
restriction.

\hypertarget{w26:rank4_stages-normalization-by-the-actual-parameter-field}{%
\KMlocalheading{\subsection}{1. Normalization by the actual parameter
field}\label{w26:rank4_stages-normalization-by-the-actual-parameter-field}}

The units \(\mathcal O_{K}^{\times}\) equal \(U_{K}^{1}\) because the residue field is
\(\mathbb F_2\). They belong to \(J\) and hence normalize \(P\). It remains to check a
uniformizer \(k\) of \(K\). This element has A-grade one and normalizes A.

The actual-field approximation estimate proved in Section 2 of the
carrier note gives

\[
k=b+e,\quad b\in Q^1,\quad e\in P_A^{n-r+1}.
\]

The leading grade of \(b\) is the nonzero centralizing line of the primitive
derived parameter. Over \(\mathbb F_2\) it is exactly the leading grade of \(R\), the
period-two \(E\)-chain shift. Therefore

\[
b=R v,\qquad v\in 1+Q^1.
\]

In particular \(b\) is invertible and normalizes both the complete \(E\)-chain
and the complete interleaved F-chain. We can write

\[
k=b(1+\epsilon),\quad\epsilon\in P_A^{n-r}.
\]

For \(u\) in \(U_{B}^{m}\), the usual filtration commutator bound gives

\[
(1+\epsilon)u(1+\epsilon)^{-1}u^{-1}\in U_A^{n-r+m}.
\]

This group is contained in \(U_{A}^{a}\) subset \(J\), because

\[
n-r+m=2a-m-1>a.
\]

Conjugation by \(b\) preserves both relevant filtrations. Since \(b\) normalizes
\(U_{B}^{m}\), it follows that

\[
k U_B^m k^{-1}\subset U_B^m J=P.
\]

Also \(kJk^{-1}=J\), as \(K^{\times}\) normalizes its actual simple-character
groups. Thus \(kPk^{-1}\) is contained in \(P\) and contains \(J\). Its index
over \(J\) is two, equal to \([P:J]\), so it equals \(P\). This proves
normalization by \(k\), its inverse, and hence all \(K^{\times}\).

No equality or inclusion between the fields \(E\) and \(K\) was used. The
element \(b\) belongs to the actual outer centralizer \(B\) and only
approximates \(k\) to the stated precision.

\hypertarget{w26:rank4_stages-the-two-inducing-groups-have-index-two}{%
\KMlocalheading{\subsection}{2. The two inducing groups have index
two}\label{w26:rank4_stages-the-two-inducing-groups-have-index-two}}

Since \(K^{\times}\) normalizes \(P\), the product \(M=K^{\times}\) \(P\) is a group.
Both \(P/J\) and the conjugation action of \(K^{\times}\) on it are defined; \(P/J\)
has order two, whose automorphism group is trivial. Therefore

\[
[K^\times,P]\subset J.
\]

Together with \(J\) normal in \(P\) and \(K^{\times}\) normalizing \(J\), this proves
\(N=K^{\times}\) \(J\) normal in \(M\). The intersection \(K^{\times}\cap P\) is
\(U_{K}^{1}\), which is contained in \(J\), since \(P\) subset \(U_{A}^{1}\).
Consequently

\[
[M:N]=[P:J]=2.
\]

The quotient \(K^\times/F^\times\) is compact because \(K/F\) is a
finite totally ramified extension, and \(P\) is compact. Hence \(M\) is compact
modulo \(F^{\times}\). It is open in \(G\) because it contains the open subgroup
\(J\).

\hypertarget{w26:rank4_stages-the-enlarged-inducing-representation-is-irreducible}{%
\KMlocalheading{\subsection}{3. The enlarged inducing representation is
irreducible}\label{w26:rank4_stages-the-enlarged-inducing-representation-is-irreducible}}

Let \(u\) in \(P\) represent its nontrivial coset modulo \(J\). The carrier note
proved that \(\theta ^{u}\) differs from \(\theta\), and therefore \(\eta ^{u}\)
differs from \(\eta\). It follows that \(\Lambda ^{u}\) differs from \(\Lambda\), since
their restrictions to \(J\) already differ. Applying finite-index Clifford
theory to \(N\) normal in \(M\) gives

\[
\begin{gathered}
\Sigma=\operatorname{Ind}_N^M(\Lambda)\ \text{irreducible},\\ \dim\Sigma=2\dim\Lambda=4.
\end{gathered}
\]

There is one \(N\)--\(P\) double coset in \(M\), and \(N\cap P=J\). Thus restriction to
\(P\) gives the actual four-dimensional Heisenberg carrier:

\[
\Sigma|_P\simeq\operatorname{Ind}_J^P(\eta).
\]

Its central character on \(F^{\times}\) is unchanged from \(\Lambda\), because
\(F^{\times}\) is central and lies in \(N\).

\hypertarget{w26:rank4_stages-exact-recovery-by-induction-in-stages}{%
\KMlocalheading{\subsection}{4. Exact recovery by induction in
stages}\label{w26:rank4_stages-exact-recovery-by-induction-in-stages}}

Induction in stages for these open subgroups gives

\[
\begin{gathered}
\mathrm{c\text{-}Ind}_M^G(\Sigma)\\ \simeq\mathrm{c\text{-}Ind}_M^G(\operatorname{Ind}_N^M\Lambda)\\ \simeq\mathrm{c\text{-}Ind}_N^G(\Lambda)\\ =\pi.
\end{gathered}
\]

The second induction is finite-index, so ordinary and compact induction
from \(N\) to \(M\) agree. This is an exact equality of the resulting
isomorphism classes and applies to the same fixed \(\Lambda\), including its
noncompact scalar choice. It introduces no new candidate and no H5
premise.

\hypertarget{w26:rank4_stages-scope}{%
\subsection{Scope}\label{w26:rank4_stages-scope}}

This establishes the arithmetic inducing datum and exact recovery for
the enlarged carrier. It leaves unchanged the distinction between the
original two-dimensional BK quotient \(J/H\) and the new four-dimensional
actual quotient \(P/H_0\). It also leaves unchanged the source-phase and
literal extraspecial-center limitations recorded in the carrier note.

%
\par

\setlength{\abovedisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 2pt minus 2pt}
\section{Exact enlarged-carrier recovery and original-contract comparison}\label{app:26:O}\label{w26:app:lowrank_contract}

We ask when an enlarged compact carrier recovers the given H2 targets.
Neither a Heisenberg representation nor an equivalent type alone supplies a new H2 quotient.
We need occurrence, attachment of the markings, and recovery for the same candidate.
When the packet lies inside the original inducing carrier we can use a finite sector idempotent.
Here we need a different argument.

The rank-two and rank-four constructions must still show that the proposed enlargement is a group, that the induced representation is Heisenberg, and that it carries the specified markings. We prove the recovery statements under their stated hypotheses.

\hypertarget{w26:lowrank_contract-what-original-h2-literally-requires}{%
\KMlocalheading{\subsection}{1. The quotient in H2}\label{w26:lowrank_contract-what-original-h2-literally-requires}}

In the original Section~10 we fix a maximal simple character \(\theta\), its groups
\(H_{\theta}^{1}\subset J_{\theta}^{1}\subset J_{\theta}\), and the quotient
\(V_\theta=J_\theta^1/H_\theta^1\). The Heisenberg representation
\(\eta_\theta\) contains \(\theta\). Definition 11.1 supplies an equivariant symplectic isometry from a
source envelope to that type-side quotient, together with the central
character, and at \(p=2\) the compatible quadratic refinements and
central-extension lift. Standard Fact 10.2 separately supplies the
canonical \(\beta\) extension of this simple-character datum.

Consequently the following implications are invalid without more proof:

\[
\begin{gathered}
\Xi\text{ is a finite Heisenberg representation}\\ \Longrightarrow\Xi=\eta_{\theta'}\text{ for a maximal simple character }\theta',\\ (P,\Xi)\text{ is equivalent to a known arithmetic type}\\ \Longrightarrow\text{it has that type's }J^1/H^1\text{ or canonical }\beta\text{ extension}.
\end{gathered}
\]

An equivalence of generated representation categories does not identify
the particular finite group quotient in Definition 11.1. If a fixed
conductor and torsion profile forces every maximal simple-character
carrier in the candidate to have dimension one or two, constructing a
larger \(\Xi\) in that candidate does not refute the dimension theorem. \(\Xi\) is
another arithmetic carrier.

There is nevertheless an important distinction between \textbf{replacing
an H2 target} and \textbf{assembling already supplied H2 targets}. The
accepted sector construction itself uses a finite sector that need not
be a whole maximal simple-character carrier. Its old actual break
targets remain unchanged and are attached to that sector. An enlarged
\(P\)-carrier can play the analogous assembly role, provided the complete
dictionary and recovery below are proved. Calling it merely an arbitrary
vector space would understate that result; calling it a new canonical
maximal simple type would overstate it.

\hypertarget{w26:lowrank_contract-precise-conditional-setup}{%
\KMlocalheading{\subsection}{2. Precise conditional
setup}\label{w26:lowrank_contract-precise-conditional-setup}}

Let \(G=\operatorname{GL}_{n}(F)\), \(Z=F^\times I_{n}\), and let the already constructed candidate be

\[
\pi=\mathrm{c\text{-}Ind}_N^G\Lambda,
\]

with its fixed actual extended type and fixed central character \(\omega\).
Let \(J\) be a compact open normal subgroup of \(N\) such that

\[
\eta=\Lambda|_J\ \text{is irreducible},\qquad N/J\ \text{is infinite cyclic}.
\]

In the proposed \(\mathbb F_2\)-residue, full-degree totally ramified setting, \(J\) is
the actual compact type group \(J^{1}=J\), not a new group called \(J\) merely to
fit this notation. Let \(P\) be an actual compact open subgroup of \(G\)
satisfying

\[
J\subset P,\qquad N\cap P=J.
\]

Define the genuine finite-dimensional compact induction

\[
\Xi=\operatorname{Ind}_J^P\eta.\tag*{(1)}
\]

Neither irreducibility nor Heisenberg structure of \(\Xi\) is assumed to
follow from its dimension. They must be proved separately when needed.

If the known \(\eta\) intertwining satisfies \(I_{G}(\eta )=N\), then \(\Xi\) is
irreducible: the finite Mackey endomorphism formula gives

\[
\operatorname{End}_P(\operatorname{Ind}_J^P\eta)=\operatorname{End}_J(\eta)=\mathbb C,
\]

because no nontrivial double coset in \(P\) lies in \(I_{G}(\eta )\).
Finite-dimensional smooth representations of compact \(P\) factor through a
finite group and are semisimple, so scalar endomorphisms imply
irreducibility. This criterion requires its actual group and
intertwining hypotheses; dimension alone is not a substitute.

\hypertarget{w26:lowrank_contract-xi-occurs-in-the-same-pi-and-can-be-an-equivalent-compact-type}{%
\KMlocalheading{\subsection}{3. Occurrence of \texorpdfstring{\(\Xi\)}{\unichar{926}} in \texorpdfstring{\(\pi\)}{\unichar{960}} and equivalence of compact types}\label{w26:lowrank_contract-xi-occurs-in-the-same-pi-and-can-be-an-equivalent-compact-type}}

The subspace of the actual compact-induction model of \(\pi\) consisting of
functions supported on NP is stable under \(P\). Mackey restriction
identifies that subspace with

\[
\operatorname{Ind}_{N\cap P}^P(\Lambda|_{N\cap P})=\Xi.\tag*{(2)}
\]

Thus \(\Xi\) is an actual compact P-subrepresentation of the same \(\pi\), with no
change of arithmetic candidate or noncompact scalar.

Induction in stages also gives the exact \(G\)-isomorphism

\[
\mathrm{c\text{-}Ind}_P^G\Xi\simeq\mathrm{c\text{-}Ind}_J^G\eta.\tag*{(3)}
\]

If \((J,\eta )\) is already a type for a stated Bernstein block and \(\Xi\) is
irreducible, then \((P,\Xi )\) detects the same irreducible representations:

\[
\operatorname{Hom}_P(\Xi,V)\simeq\operatorname{Hom}_J(\eta,V).
\]

This is the precise equivalent-type statement that follows from (1). It
does not assert that \(\Xi\) is the \(\eta\) of another maximal simple character,
or attach a canonical \(\beta\) extension to \(\Xi\). The known canonical
extension in \(\Lambda\) remains the one originally supplied.

\hypertarget{w26:lowrank_contract-exact-recovery-before-fixing-the-center-a-quotient}{%
\KMlocalheading{\subsection}{4. Exact recovery before fixing the center: a
quotient}\label{w26:lowrank_contract-exact-recovery-before-fixing-the-center-a-quotient}}

Choose \(u\) in \(N\) mapping to a generator of \(N/J\), and retain the actual
matrix \(\Lambda (u)\). Use the model

\[
\begin{gathered}
X=\mathrm{c\text{-}Ind}_J^G\eta,\\ f(jg)=\eta(j)f(g),
\end{gathered}
\]

with \(G\) acting by right translation. Define the invertible \(G\)-equivariant
shift operator

\[
(Tf)(g)=\Lambda(u)^{-1}f(ug).\tag*{(4)}
\]

Normality of \(J\) and the actual intertwining relation for \(\Lambda (u)\) ensure
that Tf has the same J-covariance. Its normalization explicitly retains
the fixed noncompact extension; changing \(\Lambda (u)\) changes the relation
below.

Define

\[
(Qf)(g)=\sum_{k\in\mathbb Z}\Lambda(u)^{-k}f(u^k g).\tag*{(5)}
\]

The sum is finite on each argument and has the required compact support
modulo \(N\). It is \(N\)-covariant and therefore lies in \(\pi\). It is surjective
and satisfies \(Q(Tf)=Q(f)\). Decomposing support into N/J-orbits reduces
its kernel to the elementary augmentation kernel on finitely supported
sequences on \(\mathbb Z\). That kernel consists exactly of consecutive differences.
Hence

\[
X/(T-1)X\simeq\pi.\tag*{(6)}
\]

Through (3), this is a recovery of \(\pi\) from the enlarged compact carrier
plus the original noncompact relation. It does not select the correct
relation from the finite Heisenberg packet alone.

In general this quotient cannot be replaced by a \(G\)-equivariant split
inclusion before central normalization. A nonzero vector of \(X\) has finite
support modulo compact \(J\). The valuation of its determinant support is a
finite subset of \(\mathbb Z\). A scalar uniformizer \(z=tI_{n}\) shifts these valuations
by \(n\); consequently \(X\) has no nonzero eigenvector for \(z\). Every vector of
\(\pi\) is such an eigenvector, with eigenvalue \(\omega (t)\). Therefore no
nonzero G-map \(\pi\to X\) exists. In particular (6) does not
split.

This is why the Block 159 sector summand projector cannot simply be
quoted: there the finite sector was inside \(\Lambda\) and its stabilizer
contained the noncompact center. Here \(\Xi\) is larger than \(\Lambda\) and lies
in \(\pi |\) \(P\), with \(P\) compact. These are different induction problems.

\hypertarget{w26:lowrank_contract-after-retaining-the-center-a-finite-hecke-idempotent}{%
\KMlocalheading{\subsection}{5. After retaining the center: a finite Hecke
idempotent}\label{w26:lowrank_contract-after-retaining-the-center-a-finite-hecke-idempotent}}

There is also an exact summand version once the already fixed central
character is imposed. Put \(J_{Z}=ZJ\) and \(P_{Z}=ZP\). Assume, as in the
proposed totally ramified full-degree setting, that

\[
N/J_Z\ \text{is finite cyclic of order }\ell
\]

(here \(\ell =n\)). Let \(\Lambda _{0}=\Lambda |\) \(J_{Z}\). Because \(\Xi\) occurs in
the same \(\pi\), its action on \(Z\cap P\) agrees with \(\omega\). It therefore
extends to \(P_{Z}\) by letting \(Z\) act through \(\omega\); call this \(\Xi _{\omega}\).
Induction in stages gives

\[
\begin{gathered}
Y=\mathrm{c\text{-}Ind}_{P_Z}^G\Xi_\omega\\ \simeq\mathrm{c\text{-}Ind}_{J_Z}^G\Lambda_0.
\end{gathered}\tag*{(7)}
\]

Using the same normalized shift (4), now on \(Y\), one has \(T^{\ell}=1\).
Indeed \(u^{\ell}\) belongs to \(J_{Z}\) and the \(J_{Z}\) covariance cancels
\(\Lambda (u)^{\ell}\). The finite operator

\[
e_\Lambda=(1/\ell)\sum_{j=0}^{\ell-1} T^j\tag*{(8)}
\]

is a \(G\)-equivariant idempotent whose image is exactly the fixed \(\pi\). To
see this directly, \(N\)-covariant functions embed in \(J_{Z}\)-covariant
functions because \(N/J_{Z}\) is finite. On that embedded \(\pi\) the finite
version of (5) equals \(\ell\) times the identity. Its average is precisely
(8), and its image consists exactly of the \(N\)-covariant functions.

Equivalently, \(\operatorname{Ind}_{J_{Z}}^{N}\) \(\Lambda _{0}\) is \(\Lambda\) tensored with the
regular representation of \(N/J_{Z}\). Formula~(8) selects the \(\Lambda\) summand.
It uses the already fixed \(\Lambda (u)\), including its root choice, so it
preserves the same candidate. Other root choices select the other
extensions in this finite induction. They are not interchangeable input
data.

This is a finite Hecke/induction projector after central-character
normalization. It is not the original finite image-algebra projector
onto a sector of \(\eta\). A final artifact must retain (7), (8), and the
normalization \(\Lambda (u)\), rather than describing recovery merely as ``the
carrier is an equivalent type.''

\hypertarget{w26:lowrank_contract-the-exact-remaining-admissibility-checks}{%
\KMlocalheading{\subsection}{6. The exact remaining admissibility
checks}\label{w26:lowrank_contract-the-exact-remaining-admissibility-checks}}

For either proposed low-rank enlargement, the new proof must supply all
of the following concrete inputs:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Actual compact group:} prove that the proposed \(P\) is a
  subgroup, is compact open, contains the actual \(J\), and satisfies \(P\)
  intersect \(N=J\). Compute \([P:J]\) and the resulting \(\Xi\) dimension.
\item
  \textbf{Actual carrier:} verify \(\eta =\Lambda |\) \(J\), its actual
  intertwining if the irreducibility criterion is used, and the Mackey
  realization (2).
\item
  \textbf{Actual finite Heisenberg structure:} exhibit the scalar
  preimage in \(P\) and the resulting elementary abelian projective
  quotient. Compute its represented commutator and prove nondegeneracy.
  An irreducible carrier of dimension two or four need not automatically
  have this structure.
\item
  \textbf{Original attachments:} attach the unchanged supplied actual H2
  break targets, retaining their full source character values and dyadic
  finite extension/lift/square markings. The precise
  transported-versus-native distinction remains the one proved in
  \path{DYADIC_MARKINGS167.md}.
\item
  \textbf{Recovery data:} retain the actual \(\Lambda\), central character
  and noncompact generator normalization, and prove the isomorphisms and
  quotient/idempotent above for those exact groups.
\end{enumerate}

When these are supplied, the result is stronger than occurrence of an
unrelated finite vector space: it is a marked arithmetic carrier in the
same candidate, equivalent through explicit induction and recovering
that candidate exactly. For \(C=\{1\}\) and one vertex, it can repair the
failed low-rank \textbf{assembly-carrier} realization under the retained
scalar-pushout contract. The original H2 targets remain their original
simple-character quotients; they are not renamed \(\Xi\).

If the intended target instead requires the source packet itself to
equal \(J_{\theta '}^{1}/H_{\theta '}^{1}\) for a maximal simple character in this same
candidate, the enlargement does not solve it. The retained low-rank
dimension obstruction still applies. A separate theorem identifying \(\Xi\)
with such an \(\eta\) would be needed, and under the fixed obstructed profile
it cannot be inferred from type equivalence.

No H5 condition is added or discharged. If H5 is subsequently supplied,
it must concern this fixed recovered candidate. Nontrivial stabilizer
actions, canonical native quadratic comparison, and arbitrary transport
graphs remain outside this bounded argument.

\hypertarget{w26:lowrank_contract-evidence-and-self-review}{%
\subsection{Scope of the low-rank calculation}\label{w26:lowrank_contract-evidence-and-self-review}}

We proved the Mackey, induction, shift-quotient, and central-normalized projector assertions for the displayed groups under the stated hypotheses. The proposed congruence formula requires an additional calculation of \(P\) in low rank. We leave that calculation open. The source material consists of the original Section~10 and Definition~11.1, the dyadic marking theorem, and the notes \path{NONINVARIANT_SECTOR_RECONSTRUCTION159.md}, \path{PROOF167.md}, and \path{TARGET167.md}.


%

\KMfinish

\KMstart{A28}\def\KMnumber{28}
\def\KMchap{28}\def\KMguide{kmpart8}\def\KMpart{VIII}\def\KMrunning{Weak realization on split \(G_2\)}\def\KMbridge{For weak realization we prescribe classes at almost all places. How can we recover them from a parameter for a general linear group? For split \(G_2\) we begin with the seven-dimensional standard representation and examine what survives when it splits into several summands.}
\def\chaptername{Chapter 28\space\textperiodcentered\space\S}
\KMarticle
\KMreset{corollary}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{remark}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother


\definecolor{KInk}{gray}{0}
\colorlet{KTeal}{KMteal}
\colorlet{KOchre}{KMrust}
\definecolor{KMuted}{gray}{0.2039}
\definecolor{KRule}{gray}{0.5451}
\colorlet{KWash}{KMmint}
\colorlet{KSand}{KMsand}
\tikzset{
  kfig/.style={x=1cm,y=1cm,font=\small,text=KInk,
    line width=.62pt,line cap=round,line join=round,>={Stealth[length=4.2pt,width=3.6pt]}},
  khead/.style={font=\sffamily\bfseries\footnotesize,text=KTeal},
  knote/.style={font=\footnotesize,text=KMuted},
  karr/.style={->,draw=KTeal,line width=.82pt},
  kaux/.style={draw=KRule,line width=.45pt}
}

\hypersetup{pdftitle={Weak realization on split G2 beyond irreducible standard parameters},
pdfauthor={Komorebi P.},pdfsubject={Conditional automorphic realization and a quadratic line in a spin comparison}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\A}{\mathbb A}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Gm}{\mathbf G_m}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\GSp}{\mathrm{GSp}}
\newcommand{\PGSp}{\mathrm{PGSp}}
\newcommand{\Spin}{\mathrm{Spin}}
\newcommand{\GSpin}{\mathrm{GSpin}}
\newcommand{\spin}{\mathrm{spin}}
\newcommand{\Std}{\mathrm{Std}}
\newcommand{\Ad}{\mathrm{Ad}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Fr}{\mathrm{Fr}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\one}{\mathbf 1}
\setlength{\emergencystretch}{1em}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother

\KMbegin

\hypersetup{pageanchor=true}
\setcounter{part}{\csname KMbackstate28part\endcsname}
\setcounter{chapter}{\csname KMbackstate28chapter\endcsname}
\setcounter{section}{\csname KMbackstate28section\endcsname}
\setcounter{subsection}{\csname KMbackstate28subsection\endcsname}
\setcounter{subsubsection}{\csname KMbackstate28subsubsection\endcsname}
\setcounter{equation}{\csname KMbackstate28equation\endcsname}
\setcounter{figure}{\csname KMbackstate28figure\endcsname}
\setcounter{table}{\csname KMbackstate28table\endcsname}
\setcounter{footnote}{\csname KMbackstate28footnote\endcsname}
\setcounter{tocdepth}{\csname KMbackstate28tocdepth\endcsname}
\setcounter{secnumdepth}{\csname KMbackstate28secnumdepth\endcsname}
\setcounter{theorem}{\csname KMbackstate28theorem\endcsname}
\KMstartapp{\pdfbookmark[1]{Appendices to Chapter 28}{kmappgroup28}We give the fixed-vector argument through split \(E_6\) and specify where the determinant conditions enter the finite calculations.}
\appendix\KMletterheads
\section{The fixed-vector branch through split \texorpdfstring{$E_6$}{E6}}\label{app:28:A}\label{w28:sec:theta}

Write $[L]=L(F)\backslash L(\A)$. Inside split adjoint $E_6$
use the commuting pair $G=G_2$ and $P=\PGL_3$. For a minimal
automorphic form $\phi$ and a cusp form $f$ on $P$ consider
\begin{equation}\label{w28:eq:theta}
       L_{\phi,f}(g)=\int_{[P]}\phi(gp)f(p)\,dp .
\end{equation}
We use the contragredient cusp if required by the pairing
convention. Inversion of the $\SL_3$ class up to its Weyl group
gives the same $G_2$ class, since the Weyl group of $G_2$
contains $-1$.

\begin{theorem}[Split long-root lift]\label{w28:thm:theta}
Assume the minimal-representation and automorphy inputs below.
For every cusp on $\PGL_3(\A)$ there exists an automorphic
subquotient on split $G_2(\A)$ with its prescribed good
classes along the long-root inclusion $\SL_3(\C)\to G_2(\C)$.
This includes self-dual cusps.
\end{theorem}

Gan and Savin \cite{w28:GSglobal} report the stronger conclusion of
nonvanishing and cuspidality. We give the argument for the weak
conclusion to specify the global inputs and the passage from one
nonzero integral to one simultaneous Hecke system. The local
spherical statement is \cite[Corollary~12]{w28:GSlocal}.

\subsection{Inputs}
We use the split quadratic algebra in \cite[\S\S2.4--2.8]{w28:BHLS}.
We take the automorphic embedding of the minimal representation
$\Omega$, the support and uniqueness statements at finite places,
the expansion of the Heisenberg center constant term and the local
stabilizer action used in the proof of
\cite[Lemma~2.7]{w28:BHLS}. We also use the assertion just before
\cite[Definition~2.8]{w28:BHLS} that the integral against a cusp
is automorphic. This includes finiteness under the center of
the enveloping algebra at the infinite places for automorphic
vectors. Moderate growth alone would be insufficient.
A separate argument for this finiteness, including both complexified factors
at a complex place, is given in \cite[Appendix~A]{w28:K2}.

For the split matrix model and the spherical operators we use
\cite[Proposition~19 and Corollary~20]{w28:GSlocal} and
\cite[Theorem~1.1, Table~1 and the $E_6$ case]{w30:SW}. We use
standard reduction theory, rapid decrease and Whittaker genericity
of $\GL_3$ cusp forms, and Fourier inversion on additive adelic
groups.

\subsection{The fiber of the simple character}
Let $\widetilde N$ be the Heisenberg radical in $E_6$,
$N=\widetilde N\cap G$, and $Z$ their common center. Let
$B\simeq\mathbf G_a$ be the remaining simple root group in a
maximal unipotent $BN$ of $G$. Put $H=B\times P$. Fix a
nontrivial unitary additive character $\psi$ of $F\backslash\A$.
For a rational element $Y$ of the dual of $\widetilde N/Z$,
write $\psi_Y$ for its associated character and put
\[
       \phi_Y(h)=\int_{[\widetilde N]}
          \phi(nh)\overline{\psi_Y(n)}\,dn .
\]
The center constant term expands into the zero coefficient and
the nonzero minimal indices by \cite[Proposition~2.6]{w28:BHLS}.
In the split $A_5$ Levi model the latter are nonzero decomposable
three-vectors in $\Lambda^3(F^3\oplus F^3)$, the orbit of the
highest-weight wedge. The derived Levi acts through the exterior
cube of $\SL_6$. The action of $\SL_6(F)$ is transitive on these
wedges, by completing a basis and adjusting the complementary
determinant.

Choose the simple long-root character of $N$. Order the two
three-spaces so its extremal slot comes first, interchanging the
end slots by a conjugate Borel if necessary. In the graph chart
the restriction to the four $G_2$ coordinates is
\begin{equation}\label{w28:eq:graph}
 (1,X,X^\#,\det X)\longmapsto
       (1,\tr X,\tr X^\#,\det X)
\end{equation}
by \cite[Lemma~2.3]{w28:BHLS}. Here $X^\#$ is the adjugate, with
the bases of minors chosen accordingly. The first minor is
nonzero on the full fiber over $(1,0,0,0)$. In this chart the
characteristic polynomial becomes
\[
 \det(tI-X)=t^3-(\tr X)t^2+(\tr X^\#)t-\det X=t^3 .
\]
Thus the fiber consists of the nilpotent $3$-by-$3$ matrices $X$.

The group $P$ acts by conjugation. Choose the coordinate on
$B$ so that the shear sends $X$ to
$X(I+bX)^{-1}=X-bX^2$. This fixes the sign of $b$ in the
Whittaker integral. The rank-two stratum is one rational
$H$-orbit. Put
\[
    X_0=E_{12}+E_{23},\qquad Y_0=(1,X_0,X_0^\#,0).
\]
Let $U$ be the upper unitriangular subgroup of $P$. The stabilizer
$S$ of $Y_0$ is the graph over $U$ given by
\begin{equation}\label{w28:eq:stabilizer}
  u(x,y,z)=I+xE_{12}+yE_{23}+zE_{13}
       \longmapsto (x-y,u(x,y,z)).
\end{equation}
Indeed the flag of kernels forces upper triangularity, and the
two simple entries force the diagonal entries to agree. After
removing the scalar the last entry changes by $x-y-b$.
We can read off this displacement directly from the Jordan chain
in Figure~\ref{w28:fig:shear}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[kfig]
 \foreach \x/\a in {0/3,3.15/2,6.3/1}{
   \node[circle,draw=KTeal,fill=KWash,minimum size=.8cm] (e\a) at (\x,0) {$e_{\a}$};
 }
 \draw[karr] (e3)--node[below,knote] {$X_0$} (e2);
 \draw[karr] (e2)--node[below,knote] {$X_0$} (e1);
 \draw[karr] (e1)--node[below,knote] {$X_0$} (8.1,0) node[right] {$0$};
 \draw[->,dashed,KOchre,line width=.95pt] (e3) to[bend left=30]
   node[midway,above] {$X_0^2=E_{13}$} (e1);
 \node[knote] at (2.8,-1.05) {Shear by $b$};
 \node[knote] at (6.48,-1.05) {Conjugate by $u$};
 \node at (1.65,-1.66) {$X_0$};
 \draw[karr] (2.12,-1.66)--(3.5,-1.66);
 \node at (4.68,-1.66) {$X_0-bE_{13}$};
 \draw[karr] (5.86,-1.66)--(7.1,-1.66);
 \node at (8.87,-1.66) {$X_0+(x-y-b)E_{13}$};
\end{tikzpicture}
\caption{Only the shortcut from $e_3$ to $e_1$ changes. Indeed
$uX_0u^{-1}=X_0+(x-y)E_{13}$ and $uE_{13}u^{-1}=E_{13}$.
The graph condition $b=x-y$ restores $X_0$.}
\label{w28:fig:shear}
\end{figure}

\begin{lemma}\label{w28:lem:coeff}
The functional $\phi\mapsto\phi_{Y_0}(1)$ on the minimal
representation is nonzero. The coefficient $\phi_{Y_0}(h)$ is
left invariant by $S(\A)$.
\end{lemma}
\begin{proof}
If the functional vanished identically, transitivity and right
translation would force every nonzero minimal coefficient to
vanish at every argument. The center constant term would be
invariant under $\widetilde N(\A)$.

\emph{The root plane.}
Let $\theta$ be the highest root and $\gamma$ a grade-one root
of the Heisenberg grading. The two root groups commute and span
an additive plane. In this simply laced system $\theta-\gamma$
is a root and its root $\SL_2$ acts on the plane as the standard
doublet. The assumed invariance makes every plane coefficient
trivial on the $\theta$-root and nontrivial on the $\gamma$-root
vanish. Rational $\SL_2$ conjugation and left automorphy then
kill every nonzero rational plane coefficient at every argument.
Fourier inversion gives invariance under the whole adelic plane.
Rational Weyl conjugation gives invariance under all root groups,
contradicting nontriviality of the minimal representation on the
derived cover.

\emph{From local to global invariance.}
At each finite place the action of the stabilizer on the local
one-dimensional Fourier functional factors through a Levi
character, by \cite[Proposition~2.4 and proof of Lemma~2.7]{w28:BHLS}.
Its restriction to the unipotent graph $S$ is trivial. Here we
use the action in the full Levi, since projection of $S$ to $B$
can be nontrivial. Thus the global functional is invariant under
the finite adelic points of $S$. It is also invariant under
$S(F)$ by automorphy. The graph is an affine three-space,
so weak approximation and continuity give invariance at the
infinite places as well. Apply this to right translates of
$\phi$ to obtain the assertion.
\end{proof}

\subsection{A cutoff before unfolding}
Choose $\phi$ with $\phi_{Y_0}(1)\ne0$ and $f$ in the cusp
with
\[
        W_f(1)\ne0,\qquad
        W_f(p)=\int_{[U]} f(up)\overline{\psi(x-y)}\,du .
\]
Both simple coefficients are nonzero, so genericity supplies
such an $f$. Now fix a finite set $\Sigma$ containing the
infinite places, at least one finite place and all places of
bad data, including those of nonstandard conductor.

\emph{Localizing the Fourier coefficients.}
Test the $BN$ Whittaker coefficient of \eqref{w28:eq:theta} at
the identity with the chosen character on $N$ and $\psi(b)$
on $B$. For each $t\in(\widetilde N/Z)(F_\Sigma)$, where
$F_\Sigma=\prod_{v\in\Sigma}F_v$, replace $\phi$ by its
right translate by a polynomial section at $t$. Integrate
these scalar Whittaker integrals against a Schwartz function
whose Fourier transform $q$ is smooth, nonnegative, compactly
supported near $Y_0$ at the chosen places and positive there.

With $h=(b,p)$ we choose the Fourier sign so that the operation
on each coefficient is
\[
             \phi_Y(h)\longmapsto q(h^{-1}Y)\,\phi_Y(h),
\]
where we evaluate $q$ only at $\Sigma$. Indeed after taking
the common center constant term the central cocycle disappears.
Conjugation by $h$ acts linearly on the quotient. Fourier
inversion on the compact additive quotient gives this multiplier
on each coefficient, and integration over $N$ selects the fiber
of \eqref{w28:eq:graph}. Up to Haar measure normalization the result
is
\begin{equation}\label{w28:eq:smoothed}
  \int_{[H]}
     \sum_{Y\text{ in the fiber}} q(h^{-1}Y)\phi_Y(h)
                  f(p)\overline{\psi(b)}\,dh .
\end{equation}

\emph{Before Fourier expansion.}
We justify these operations at the level of the scalar integrals.
The unipotent integrations are over compact quotients. Moderate
growth of $\phi$ in $p$ and the translation variable, polynomial
growth of the section, rapid decrease of $f$ on Siegel sets and
Schwartz decay give absolute integrability before Fourier
expansion. At fixed $h$ one may first test the individual
coefficients. We need no assertion of automorphy for an infinite
Schwartz superposition.

\emph{After Fourier expansion.}
For absolute integration of the resulting sum, observe that
outside $\Sigma$ right invariance under integral elements of
$\widetilde N$ forces $h^{-1}Y$ to be integral wherever
$\phi_Y(h)\ne0$. This follows by translating the coefficient
integral and using the conductor of $\psi_v$. At $\Sigma$ the
multiplier confines the transformed index to a fixed compact
set.

\emph{Counting indices.}
Choose representatives for $p$ in a finite union of Siegel
sets with finite coordinates in a fixed compact set, and for
$b$ in an adelically compact set. The action and its inverse
are algebraic. Thus the possible $Y$ lie in a fixed fractional
lattice in a box of polynomial archimedean height in $p$.
Lattice point counting bounds their number by a polynomial.
Each coefficient is bounded uniformly in $Y$ by integrating
the moderate-growth bound over a compact set of representatives
for $[\widetilde N]$. Rapid decrease absorbs both polynomial
bounds. This proves absolute integrability in \eqref{w28:eq:smoothed}.

\emph{Removing lower ranks.}
At one place choose the support disjoint from the closed
rank-at-most-one locus in the fiber. Rank is $H$-invariant,
so every lower-rank term vanishes.

\subsection{Unfolding and the good places}
Unfold the remaining sum indexed by $S(F)\backslash H(F)$.
By Lemma~\ref{w28:lem:coeff} and the graph \eqref{w28:eq:stabilizer},
integrating over $[S]$ produces $W_f(p)$. Thus up to a nonzero
measure constant we obtain
\begin{equation}\label{w28:eq:unfold}
 \int_{S(\A)\backslash H(\A)}
    q(h^{-1}Y_0)\,\phi_{Y_0}(h)\,W_f(p)\,
                   \overline{\psi(b)}\,dh .
\end{equation}
The Whittaker transformation law and the graph relation make
the integrand well defined on the quotient.

For each finite $v\notin\Sigma$, write $p_v=uak$ with
$k\in P(\mathcal O_v)$ and $a=\operatorname{diag}(a_1,a_2,1)$.
Absorb $u$ into $S$ and adjust $b_v$ accordingly. Whittaker
equivariance and right invariance under integral simple
unipotents force $a_1/a_2,a_2\in\mathcal O_v$ wherever the
integrand is nonzero.
In Figure~\ref{w28:fig:cones} we use $r=\ord_v(a_1/a_2)$ and
$s=\ord_v(a_2)$ to compare this condition with integrality of
the transformed matrix.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[kfig]
  \fill[KWash] (0,0) rectangle (1.92,1.92);
  \fill[KSand] (0,0) rectangle (-1.92,-1.92);
  \draw[->,KMuted] (-2.05,0) -- (2.19,0) node[right] {$r$};
  \draw[->,KMuted] (0,-2.05) -- (0,2.19) node[above] {$s$};
  \foreach \i in {0,...,3}{
    \foreach \j in {0,...,3}{
      \fill[KTeal] (.55*\i,.55*\j) circle(1.68pt);
      \draw[KOchre,fill=white,line width=.74pt]
        (-.55*\i-.057,-.55*\j-.057) rectangle ++(.114,.114);
    }
  }
  \fill[KInk] (0,.15)--(.15,0)--(0,-.15)--(-.15,0)--cycle;
  \node[above left,knote] at (-.04,.04) {$(0,0)$};
  \fill[KTeal] (3.00,1.70) circle (1.9pt);
  \node[khead,right] at (3.24,1.70) {Whittaker support};
  \node[right] at (3.24,1.09) {$a_1/a_2,\ a_2\in\mathcal O_v
     \quad\Longrightarrow\quad r,s\ge 0$};
  \draw[KOchre,fill=white,line width=.8pt] (2.93,.10) rectangle (3.07,.24);
  \node[khead,right,text=KOchre] at (3.24,.17) {Integral simple entries};
  \node[right] at (3.24,-.44) {$a_2/a_1,\ 1/a_2\in\mathcal O_v
     \quad\Longrightarrow\quad r,s\le 0$};
  \fill[KInk] (3.00,-1.23)--(3.13,-1.36)--(3.00,-1.49)--(2.87,-1.36)--cycle;
  \node[khead,right,text=KInk] at (3.24,-1.36) {Integral upper right entry at the origin};
  \node[right] at (3.24,-1.97) {$b_v/a_1\in\mathcal O_v,\ \ a_1\in\mathcal O_v^\times
     \quad\Longrightarrow\quad b_v\in\mathcal O_v$};
\end{tikzpicture}
\caption{Support at a good place $v\notin\Sigma$. The two closed
quadrants of necessary conditions intersect only at the origin,
where both diagonal ratios are units.}
\label{w28:fig:cones}
\end{figure}

Up to integral conjugacy the transformed
matrix in the Fourier index is
\[
 a^{-1}(X_0+b_vX_0^2)a=
 \begin{pmatrix}
    0&a_2/a_1&b_v/a_1\\
    0&0&1/a_2\\
    0&0&0
 \end{pmatrix}.
\]
Its simple entries force the inverse ratios to be integral.
Hence both ratios are units, and its upper right entry gives
$b_v\in\mathcal O_v$. Outside $\Sigma$ the support modulo $S$
is therefore represented by the compact orbit of the identity.
The integrand is constant there for fixed remaining coordinates
by right invariance and the conductor choice. This uses
simultaneous restricted-product invariance without assuming a
factorization of the global Fourier coefficient.

At a place $v\in\Sigma$, the map
\[
 S(F_v)\backslash H(F_v)\longrightarrow H(F_v)\cdot Y_0,
                   \qquad Sh\longmapsto h^{-1}Y_0
\]
is a homeomorphism onto the locally closed regular orbit.
Indeed a cyclic vector for $X_0$ remains cyclic nearby, so its
Jordan chain gives continuous local sections. The factor
multiplying $q$ in \eqref{w28:eq:unfold} is continuous and nonzero
at the identity. We can shrink the supports so that a single
complex rotation makes its real part positive throughout the
support on the quotient. The neighborhood where $q>0$ has
positive measure and the remaining compact orbit has positive
finite measure. Consequently \eqref{w28:eq:unfold} is nonzero.

\begin{proof}[Proof of Theorem~\ref{w28:thm:theta}]
We have shown that some right translate has nonzero Whittaker
integral before smoothing. If necessary, approximate it by finite
Peter--Weyl sums using an approximate identity on the ambient
archimedean maximal compact group. The preceding bound is
uniform on compact sets of translates, so the scalar integral
is continuous under this approximation. The projections stay
in the minimal representation. Taking compatible maximal
compact groups, we obtain a $K_\infty$-finite witness while
preserving invariance at all places outside $\Sigma$. Apply
the automorphy input to \eqref{w28:eq:theta} for this witness.

\emph{Hecke eigenvalues.}
At each $v\notin\Sigma$ the kernel vector is fixed by both
hyperspecial groups. By \cite[Theorem~1.1]{w30:SW} every spherical
$G_2$ Hecke operator acts on this vector as its restriction
along the long-root $\SL_3$ on the $P$ side. Transfer the
operator through \eqref{w28:eq:theta} to $f$ using the transpose
for the chosen pairing. Inversion does not affect the $G_2$
class. The nonzero automorphic function obtained is a simultaneous
eigenvector for all these operators.

\emph{One quotient.}
In the automorphic module generated by the function take a
simple quotient. A maximal proper submodule exists by cyclicity,
since a union of a chain of proper submodules still omits the
generator. Its image in the quotient is spherical at the same
places with the same eigenvalues. This gives one automorphic
subquotient for the entire prescribed family. We need neither
cuspidality of this quotient nor descent of the particular
Whittaker functional to it.
\end{proof}

\section{Determinant hypotheses and finite checks}\label{app:28:B}\label{w28:sec:checks}

For the $1+2+4$ obstruction we need the character selection and product conditions and both determinant identities for $R$. We derive them from the octonion decomposition and the available characters. We record both determinant arguments in the \hyperlink{kmformal}{guide to the formal proofs}.

\KMevidence{Exact check}
We separately compute the dimension partitions, determinant
selections, quaternion signs and weight restrictions. These
calculations test the formulas for the proposed decompositions.
To prove existence we use the automorphic inputs specified above.

\KMfinish

\KMstart{A29}\def\KMnumber{29}
\def\KMchap{29}\def\KMguide{kmpart8}\def\KMpart{VIII}\def\KMrunning{Spin lines and split \(F_4\)}\def\KMbridge{The spin comparison of \hyperlink{work28}{Chapter~28} leaves a question when the seven-dimensional summand is irreducible with finite image. We recover a stable line in the eight-dimensional module. Its character has square one and supplies the twist used in the conditional transfer to split \(F_4\).}
\def\chaptername{Chapter 29\space\textperiodcentered\space\S}
\KMarticle
\KMreset{corollary}
\KMreset{example}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{remark}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother


\definecolor{KInk}{gray}{0}
\colorlet{KTeal}{KMteal}
\colorlet{KOchre}{KMrust}
\definecolor{KMuted}{gray}{0.2039}
\definecolor{KRule}{gray}{0.5451}
\colorlet{KWash}{KMmint}
\colorlet{KSand}{KMsand}
\tikzset{
  kfig/.style={x=1cm,y=1cm,font=\small,text=KInk,
    line width=.62pt,line cap=round,line join=round,>={Stealth[length=4.2pt,width=3.6pt]}},
  khead/.style={font=\sffamily\bfseries\footnotesize,text=KTeal},
  knote/.style={font=\footnotesize,text=KMuted},
  karr/.style={->,draw=KTeal,line width=.82pt},
  kaux/.style={draw=KRule,line width=.45pt}
}

\hypersetup{pdftitle={Quadratic spin lines and weak transfer to split F4},
 pdfauthor={Komorebi P.},pdfsubject={Spin lifting and weak realization for the commuting product G2 x SO3}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\A}{\mathbb A}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Gm}{\mathbf G_m}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\GSO}{\mathrm{GSO}}
\newcommand{\PSO}{\mathrm{PSO}}
\newcommand{\PO}{\mathrm{PO}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\GSp}{\mathrm{GSp}}
\newcommand{\PGSp}{\mathrm{PGSp}}
\newcommand{\Spin}{\mathrm{Spin}}
\newcommand{\GSpin}{\mathrm{GSpin}}
\newcommand{\Ad}{\mathrm{Ad}}
\newcommand{\Std}{\mathrm{Std}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\ext}{\mathop{\bigwedge}\nolimits}
\newcommand{\fg}{\mathfrak g}
\newcommand{\fso}{\mathfrak{so}}
\newcommand{\ff}{\mathfrak f}
\newcommand{\U}{\mathrm U}
\newcommand{\J}{\mathcal J}
\setlength{\emergencystretch}{1em}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother

\KMbegin

\setstretch{.98}\setlength{\jot}{2pt}

\hypersetup{pageanchor=true}
\setcounter{part}{\csname KMbackstate29part\endcsname}
\setcounter{chapter}{\csname KMbackstate29chapter\endcsname}
\setcounter{section}{\csname KMbackstate29section\endcsname}
\setcounter{subsection}{\csname KMbackstate29subsection\endcsname}
\setcounter{subsubsection}{\csname KMbackstate29subsubsection\endcsname}
\setcounter{equation}{\csname KMbackstate29equation\endcsname}
\setcounter{figure}{\csname KMbackstate29figure\endcsname}
\setcounter{table}{\csname KMbackstate29table\endcsname}
\setcounter{footnote}{\csname KMbackstate29footnote\endcsname}
\setcounter{tocdepth}{\csname KMbackstate29tocdepth\endcsname}
\setcounter{secnumdepth}{\csname KMbackstate29secnumdepth\endcsname}
\setcounter{theorem}{\csname KMbackstate29theorem\endcsname}
\KMstartapp[Appendix]{\pdfbookmark[1]{Appendix to Chapter 29}{kmappgroup29}We verify the central action at infinity in the split theta construction.}
\appendix\KMletterheads
\section{The archimedean center of the split theta lift}\label{app:29:A}

We give a separate verification for the fixed-vector route from
$\PGL_3$ to split $G_2$ in \cite[Appendix~A]{w29:G2}. We use the global minimal
embedding and Fourier expansion of \cite[\S\S2.7--2.8]{w28:BHLS}
in the split case. Write $A=\PGL_3$, $B=G_2$ and let $\mathfrak e$
be the complex ambient Lie algebra of type $E_6$. Write
$Z(\mathfrak a)$ for the center of the enveloping algebra of the
complexified Lie algebra of $A$, and similarly for $B$.

\begin{proposition}
For a compact-finite automorphic minimal kernel vector $\phi$ and
a cusp vector $f^\vee$ in the contragredient of an irreducible
cuspidal representation $\sigma$ of $A(\A_F)$, the lift
\[
 L(h)=\int_{[A]}\phi(gh) f^\vee(g)\,dg,
       \qquad [A]=A(F)\backslash A(\A_F),
\]
is finite under the full archimedean center of $B$, including
both factors at every complex place.
\end{proposition}
\begin{proof}
On the split real minimal module \cite[\S4.2, (5)]{w29:LoS} gives
\[
       \gamma:Z(\mathfrak b)\longrightarrow Z(\mathfrak a),
       \qquad z-\gamma(z)=0\quad\text{on the minimal module}.
\]
Here $A$ is the smaller member. This is an operator identity on
the entire ambient module. We need neither a spherical input
cusp nor surjectivity of $\gamma$.

We take the archimedean minimal models in the Joseph-ideal
sense of \cite[Definition~2.2 and Remark~2.3]{w29:Tam}, following
Gan and Savin \cite{w29:GS}. For the split real
model the annihilator is the Joseph ideal $J$ in $U(\mathfrak e)$.
Thus $z-\gamma(z)\in J$. The same identity holds on the smooth
globalization by continuity and density of compact-finite vectors.
At a complex place the real Lie algebra has complexification
$\mathfrak e\oplus\mathfrak e$, and the annihilator is
\[
          J\otimes U(\mathfrak e)+U(\mathfrak e)\otimes J
                \ \subset\ U(\mathfrak e)\otimes U(\mathfrak e).
\]
The split form identifies the embedded pair in each factor with
the same complex pair. In the two factors the operators
\[
          (z-\gamma(z))\otimes1,\qquad 1\otimes(z-\gamma(z))
\]
both annihilate the kernel. The commuting actions give
$\gamma\otimes\gamma$ on the full center there.

Let $\Gamma$ be the tensor product of these maps over the
archimedean factors and let $\iota$ be the enveloping-algebra
antipode. Differentiating on the kernel and moving the input
operators by right invariance of measure gives
\[
 \begin{aligned}
 R_B(z)L(h)
   &=\int_{[A]}\phi(gh)R_A(\iota\Gamma(z))f^\vee(g)\,dg\\
   &=\chi_\sigma(\Gamma(z))L(h).
 \end{aligned}
\]
The antipode accounts for the contragredient in the second line.
Each fixed derivative of the automorphic kernel has moderate
growth, and the cusp and its fixed derivatives decrease rapidly
on Siegel sets. These estimates justify differentiation on compact
translation neighborhoods. Finite sums remain center-finite.
\end{proof}

Compact finiteness can be arranged by compact convolution on both
the input and ambient vectors. The regular nilpotent orbit,
Fourier localization and unramified tail in \cite[Appendix~A]{w29:G2}, followed
by spherical matching \cite[Theorem~1.1]{w30:SW} and a quotient of
the cyclic module generated by the witness, are separate steps.
The calculation here establishes center-finiteness. Cuspidality
of that quotient does not follow from it.

\KMfinish

\KMstart{A33}\def\KMnumber{33}
\def\KMchap{33}\def\KMguide{kmpart8}\def\KMpart{VIII}\def\KMrunning{Projective lifting and triality}\def\KMbridge{Five Levi positions in \(E_6\) and \(E_7\) now call for projective lifts. We determine which scalar choices must agree. In rank three, triality brings us back to split \(G_2\) by relating a possible failure of lifting to the existence of a cuspidal representation.}
\def\chaptername{Chapter 33\space\textperiodcentered\space\S}
\KMarticle
\KMreset{corollary}
\KMreset{lemma}
\KMreset{proposition}
\KMreset{remark}
\KMreset{theorem}

\makeatletter
\let\AMSclassheads\ps@headings
\let\AMSsection\section
\let\AMSsubsection\subsection
\let\AMSsubsubsection\subsubsection
\makeatother


\definecolor{KInk}{gray}{0}
\colorlet{KTeal}{KMteal}
\colorlet{KOchre}{KMrust}
\definecolor{KMuted}{gray}{0.2039}
\definecolor{KRule}{gray}{0.5451}
\colorlet{KWash}{KMmint}
\colorlet{KSand}{KMsand}
\tikzset{
  kfig/.style={x=1cm,y=1cm,font=\small,text=KInk,
    line width=.62pt,line cap=round,line join=round,>={Stealth[length=4.2pt,width=3.6pt]}},
  khead/.style={font=\sffamily\bfseries\footnotesize,text=KTeal},
  knote/.style={font=\footnotesize,text=KMuted},
  karr/.style={->,draw=KTeal,line width=.82pt},
  kaux/.style={draw=KRule,line width=.45pt}
}

\hypersetup{pdftitle={Projective lifting and triality in E6 and E7},pdfauthor={Komorebi P.},pdfsubject={Type A Levi subgroups and conditional weak realization}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\A}{\mathbb A}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\Ad}{\mathrm{Ad}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\ext}{\mathop{\bigwedge}\nolimits}
\setlength{\emergencystretch}{1em}
\newcommand{\PU}{\mathrm{PU}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\PSO}{\mathrm{PSO}}
\newcommand{\PO}{\mathrm{PO}}
\newcommand{\PSp}{\mathrm{PSp}}
\newcommand{\Std}{\mathrm{Std}}
\newcommand{\der}{\mathrm{der}}
\newcommand{\Sat}{\operatorname{Sat}}
\newcommand{\GSO}{\mathrm{GSO}}
\newcommand{\PGSO}{\mathrm{PGSO}}

\makeatletter
\let\section\AMSsection
\let\subsection\AMSsubsection
\let\subsubsection\AMSsubsubsection
\KMguardheads
\let\ps@headings\AMSclassheads
\makeatother
\setlength{\emergencystretch}{3em}
\setlength{\parindent}{1em}
\setlength{\parskip}{0pt plus .4pt}
\raggedbottom
\AtBeginDocument{%
 \pagestyle{headings}\normalfont\normalsize\color{black}%
 \ifdefined\hypersetup\hypersetup{hidelinks,pdfauthor={Komorebi P.},pdfdisplaydoctitle=true}\fi
 \ifdefined\setstretch\setstretch{1}\fi
 \ifdefined\tcbset\tcbset{colback=white,colframe=black!45,coltitle=black,colbacktitle=white,coltext=black,boxrule=.35pt,arc=0pt,fonttitle=\normalfont\bfseries}\fi
}

\providecommand{\addfontfeatures}[1]{}\providecommand{\addfontfeature}[1]{}

\errorcontextlines=30

\providecommand{\symup}[1]{\mathrm{#1}}
\providecommand{\symbfit}[1]{\boldsymbol{#1}}
\providecommand{\symbb}[1]{\mathbb{#1}}
\providecommand{\symcal}[1]{\mathcal{#1}}
\providecommand{\symbf}[1]{\mathbf{#1}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\makeatletter
\providecommand{\@dotsep}{4.5}
\makeatother

\KMbegin

\hypersetup{pageanchor=true}
\setcounter{part}{\csname KMbackstate33part\endcsname}
\setcounter{chapter}{\csname KMbackstate33chapter\endcsname}
\setcounter{section}{\csname KMbackstate33section\endcsname}
\setcounter{subsection}{\csname KMbackstate33subsection\endcsname}
\setcounter{subsubsection}{\csname KMbackstate33subsubsection\endcsname}
\setcounter{equation}{\csname KMbackstate33equation\endcsname}
\setcounter{figure}{\csname KMbackstate33figure\endcsname}
\setcounter{table}{\csname KMbackstate33table\endcsname}
\setcounter{footnote}{\csname KMbackstate33footnote\endcsname}
\setcounter{tocdepth}{\csname KMbackstate33tocdepth\endcsname}
\setcounter{secnumdepth}{\csname KMbackstate33secnumdepth\endcsname}
\setcounter{theorem}{\csname KMbackstate33theorem\endcsname}
\KMstartapp[Appendix]{\pdfbookmark[1]{Appendix to Chapter 33}{kmappgroup33}We determine what the comparison implies for multiplicity when the proposed cusp exists.}
\appendix\KMletterheads
\section{The multiplicity of a possible \texorpdfstring{$G_2$}{G2} cusp}\label{app:33:A}\label{w33:sec:mult}

We record a further consequence of the same trace identity,
separately from the proof of Theorem~\ref{w33:th:three}.

\begin{proposition}
Retain the hypotheses of Theorem~\ref{w33:th:three} and assume
that only the split component contributes as in
Section~\ref{w33:sec:local}. Use the pinned Whittaker normalizations
and stable packet characters of \cite[\S\S14--16]{w33:Tak}.
If $c$ does not lift, there is a locally generic cuspidal
representation of split $G_2$ satisfying \eqref{w33:eq:good}
with cuspidal multiplicity $2$.
\end{proposition}
\begin{proof}
Let $S$ be sufficiently large as in Section~\ref{w33:sec:local}.
A triality-fixed contributor generic at each place of $S$ is
$\pi$ or $\iota\pi$. Indeed, the spherical classes agree outside
$S$. At $S$ the local comparison and then \cite[Corollary 5.9]{w28:Xu}
apply as in Section~\ref{w33:sec:triality}. The global twist is
trivial by the half-spin comparison. Both members of the orbit
occur, with the convention that an isomorphic pair counts once.

On each isotypic summand the global Whittaker integral gives
a nonzero fixed covector on the multiplicity space. Indeed,
composition with an automorphic embedding gives a scalar multiple
of one product of local Whittaker functionals by uniqueness.
Enlarge $S$ so that a vector with nonzero period is spherical
outside $S$ for each member of the orbit. There the spherical
normalizations also preserve the local functionals. Triality
preserves the datum and Haar measure, so $1$ is an eigenvalue
of the multiplicity operator.

If the multiplicity is $2$ then
$\iota\pi\simeq\pi$ by \eqref{w33:eq:mult}. The normalized local
intertwiners satisfy
\[
 \iota\theta\iota^{-1}=\theta^{-1}
\]
since both sides preserve
the same Whittaker functional or spherical vector. Thus the
multiplicity operator is conjugate to its inverse. Its second
eigenvalue is also $1$. By \eqref{w33:eq:mult} the sum of the
generic twisted traces is $2$ in either orbit size.
\[
\begin{array}{c|c|c|c}
 |[\pi]_\iota|&m(\pi)&\text{Trace per member}&\text{Sum}\\ \hline
 1&2&1+1&2\\
 2&1&1&2
\end{array}
\]

Only one tuple of $G_2$ parameters remains in the stable sum,
by the disjoint supports in Section~\ref{w33:sec:local}. Apply the
product of the twisted Whittaker functionals to
\cite[(17.1)]{w33:Tak}. On the left this gives the sum just computed.
By \cite[Proposition 16.3]{w33:Tak} the transfer of the product of
stable packet characters has Whittaker value $1$ before its
coefficient is inserted. The coefficient is therefore~$2$. In a
tempered packet the generic member has coefficient $1$.
For a nontempered parameter satisfying \eqref{w33:eq:local} the
standard module is already irreducible generic by
\cite[Proposition 19.2]{w33:Tak}. Consequently the ordinary cuspidal
trace counts exactly two copies of this generic tuple at $S$.

\smallskip
\noindent\emph{Identifying the two copies.}
It remains to show that the two copies define the same global
representation. Repeat the comparison with $S\cup\{w\}$ for
each $w\notin S$. Both copies still contribute and are spherical
at $w$. The stable product at the enlarged set has a single
parameter tuple. Its expansion in irreducible characters has
positive coefficients, so both copies must have its parameter
at $w$.

Since $\Std_7$ is faithful and the standard parameter
there is unramified and bounded, the $G_2$ parameter is
unramified with trivial monodromy and is tempered. Its semisimple
centralizer in simply connected $G_2$ is connected. The packet
is therefore a singleton with generic spherical member, using
\cite[Lemma 2.4 and Theorem 31.1]{w33:TakLoc} in the local comparison
of \cite[Proposition 19.2]{w33:Tak}. Thus
the copies agree at every $w$, proving the assertion.
\end{proof}

Local genericity in this proposition does not by itself establish
a nonzero global Whittaker period for the $G_2$ cusp.

\KMfinish

%% file: src/formal.tex
\clearpage\begingroup
\makeatletter
\def\@oddhead{\normalfont\footnotesize
 \rlap{\hyperlink{kmcontents}{\textsc{Contents}}}\hfil
 \hyperlink{kmformal}{\textsc{Guide to the formal proofs}}\hfil
 \llap{\thepage}}
\let\@evenhead\@oddhead\let\@evenfoot\@empty\let\@oddfoot\@empty
\makeatother
\hypertarget{kmformal}{}\label{kmformal}\pdfbookmark[0]{Guide to the formal proofs}{kmformalmark}
\thispagestyle{empty}
\noindent\hbox to\linewidth{\small\scshape The Komorebi Program\hfil\hyperlink{kmcontents}{Contents}}\par
\smallskip{\color{KMrule}\hrule height .4pt}\vspace{18pt}
{\centering\KMdisplay Guide to the formal proofs\par}\KMfine
\noindent
Which part of a proof can we reuse when we change its input?
For each chapter below we identify the objects supplied to the
formal argument, the conclusion it yields and the steps needed
to apply it. The chapter numbers lead back to the text.

\medskip\noindent\textsc{Reading a formal statement.}
A theorem about a matrix over a field applies once we have
constructed the matrix and identified its entries. The work
of finding the field and proving the identification can occupy
most of the argument. We give these hypotheses explicitly
where the distinction affects the conclusion.

\medskip\noindent\textsc{The common project.}
We collect the sources in a single Lean project. A file can
contain many theorems, auxiliary definitions or just imports.
Each compiler record identifies the source and its imports.
The dependency audit records the axioms used by each declaration.
The accompanying inventory gives the coverage of the replay.
The chapter notes describe the scope of the formal statements.
Earlier checks apply to the versions named in their records.

\newcommand{\KMformalentry}[3]{%
\par\Needspace{7\baselineskip}\addvspace{1.1\baselineskip}%
\noindent{\color{KMnavy}\bfseries\boldmath
\hyperlink{work#1}{Chapter #2}\enspace #3}\par\nobreak
\smallskip\nobreak\noindent\ignorespaces}
\setlength{\parskip}{3pt plus 1pt}
\setlength{\emergencystretch}{2.5em}
\raggedbottom
\KMformalentry{01}{1}{Coherent realization and bounded correction}

The original development for \emph{Komorebi Space} covers sixteen principal groups in 162 modules with 4 entry points. The proof of bounded realization uses compactness of the dual ball and the Riesz isometry. The weak-subsequence argument in the text supplies a second proof. We include the energy identity, the regularization limit, noise and solver bounds and invariance under changes of basis in the full correction space.

In \path{KomorebiSpace.DiagonalRegularization} the coordinate $j$ corresponds to $n=j+1$. The declarations \path{T_not_closed_range} and \path{w_mem_closure_not_range} give the range obstruction. We also prove the infinite tail bounds, the sharp constant over real budgets and the rounded noisy and inexact estimates. The finite Python checks cover particular inputs. The archived review used Lean 4.34.0-rc2 and the recorded Mathlib cache.

\path{DyadicSupport.lean} gives the induction on varying fibers. The stack statement is \path{GroupViewSystem.patch_isStack}. The finite phase proof in \path{ProjectiveExample.lean} concerns the binary multiplier. We derive the complex scalar consequence separately. The finite-prefix counterexample and existence criterion appear in \path{FinitePrefixBoundary.lean} and \path{FiniteRealizationExistence.lean}. The latter identifies compatible families with sections and uses the finite cofiltered limit theorem.

For the protected solution we use \path{ProtectedHilbertRepair.lean}. The formal calculation takes place on the kernel. The numerical values in the three-coordinate example follow by substitution.

\KMformalentry{02}{2}{Infinite groups and effective presentations}

In the original 66 modules we formalized 45 contracts, including infinite classification, the oracle criteria and escape from a fixed grammar. The bounds count queries and candidate corrections in the specified oracle model. The Python runtime has separate finite tests. The earlier review checked the imported cache by hash and replayed the proofs with the same Lean implementation.

\KMformalentry{03}{3}{Sufficient resolution}

The archived sources for SR-01 through SR-64 use Mathlib for the classical inputs~\cite{w04:mathlib2020}. The inventory lists 998 lemmas and theorems in 93 production modules, including examples and auxiliary results. The last recorded review covered 31 modules and the dependencies of 52 new declarations. The record leaves joint compilation of the full set open. Proofs of certificate conditions require a separate argument to cover the Python parsers and numerical routines.

\KMformalentry{04}{4}{Quivers and transfer graphs}

The guide to the original release gives the hypotheses of each result in Lean~4~\cite{w04:demouraUllrich2021} and Mathlib~\cite{w04:mathlib2020} and retains the earlier 35 entries. For $y^2=x^3-x$ we check $2\ne0\Rightarrow64\ne0$, the quotient normal form and the operator identities. Projective smoothness, genus and the interpretation of the discriminant use the cited algebraic geometry. The transfer graph specifies which entries are nonzero. Executing that specification over a particular field requires a decision procedure.

\KMformalentry{05}{5}{Refinement and filtered inversion}

The earlier list comprised 21 numbered results, one Smith identity and three algorithm specifications. The October 2026 edition recorded 81 entries, of which 53 carried proof obligations. Each of those 53 passed the recorded checks on its stated hypotheses. Several declarations can enter one result, and several identifiers can refer to one proof.

We distinguish the finite quotient and contraction arguments from complete filtered inversion with its own separation and completeness hypotheses. The coordinate proofs restrict to projector ranges. The inverse calculation retains the ceiling in the weight cutoff, and the transfer series follows from first-edge enumeration and the adjugate identity. General Smith diagonalization and the polynomial certificates enter as data.

\KMformalentry{06}{6}{Typed paths and transport}

The original finite development of Paper~III covers 30 result statements. Its proofs use 26 results from that paper and four from Papers~I and II. The release map also indexes definitions and other interfaces, giving 41 entries in total~\cite{w04:demouraUllrich2021,w04:mathlib2020}. The packet calculus also covers smooth jets on projector ranges, decorated composition and support. The integral Taylor remainder, the higher analytic arguments and the dependent colored trees have their own written proofs or stated research questions.

We use \path{tupleWordOp_snoc} and \path{explicitWordExpansion_succ} for the passage from tuples to powers. The transport arguments order charts by traversal. The two- and three-factor expansions permit varying packet types. For an arbitrary number of factors the theorem uses a common finite packet type. The companion concordance lists the source names in order.

\KMformalentry{07}{7}{Cyclic sections and zeros}

The September release of Paper~IV recorded proofs of 68 results under the hypotheses of their source declarations~\cite{w04:demouraUllrich2021,w04:mathlib2020}. The argument for growth order proves the step that the text takes from standard fact~11.1. We distinguish identities of formal series, normalized germs and branches on a specified logarithm domain.

\KMformalentry{08}{8}{Transfer semigroups}

We record the original 33 specified results of Part~I in Appendix~\ref{w08:core:sec:lean-status}. The five groups include nonnormal memory and holomorphic naturality. For fractional powers the checked proofs start over complex Hilbert spaces. We supply the passage from real spaces by complexification in the text. The scope excludes the three conjectures. The September report covers the source review. The later numerical replay concerned specific examples.

\KMformalentry{09}{9}{Gram identities and probability enclosures}

The archived K-COS review covers 26 theorem declarations and eight definitions in the finite algebra and order arguments of Appendix~\ref{w09:app:lean}. Its axiom report records \path{propext}, \path{Classical.choice} and \path{Quot.sound}. The acceptance test requires the error budget. The numerical replay addressed particular inputs. Gaussian reduction, inversion, remainder estimates, spectral enclosures and interval-library correctness need separate arguments.

\KMformalentry{10}{10}{Common schedules and dense powers}

The original Lebesgue and atomic proofs share the finite grid. For the positive interval construction see \path{KomorebiLp.PositiveTheorem.positive_simultaneous_lp}. For the half-line, \path{KomorebiLp.CommonLimits.operator_spec} gives the simultaneous estimates and \path{agrees} and \path{restricts_real} compare the limits. The finite complex proof uses the signed recurrence. For real spaces and the complex null-sequence space, the proofs use the imported dense-power and null-sequence results~\cite{w10:lin}. The weak star arguments use Banach transposes. We give both routes in Section~\ref{w10:sec:verification}.

\KMformalentry{11}{11}{Duality and invariant subspaces}

We formalized the theorems, lemmas, proposition, and Example~\ref{w11:ex:outside} in Lean~4. The nine worked examples include the sharp value $13/4$ for the averaging map, the two-cell spectral radius, and the functional in the final example. Some proofs use equivalent arguments. The source map gives the correspondence for each case.

\KMformalentry{12}{12}{Half-line pencils}

The original 236 modules cover the scalar determinant, its zero orders, moments and local counts. We distinguish the bounded-sequence example with invariant subspaces from the half-line construction. The \href{https://github.com/KomorebiP/Komorebi-Invariant-Subspaces/tree/main/half-line-pencils}{\mbox{Lean companion}} includes Theorems~\ref{w12:main} and~\ref{w12:clusters} with both orbit conclusions, the integral associate and the simple-root argument in Corollary~\ref{w12:cuts}. The symmetry assumption uses the rearrangement inequality, with both factors in $L^1\cap L^\infty$.

\KMformalentry{13}{13}{Contractions and dilation}

We use written proofs for the analytic conclusions. The archived review covered exact finite assertions and numerical examples. The high-precision computations use ordinary rounding. The archive supplies no companion Lean proof of the analytic results.

\KMformalentry{21}{21}{Entropy and recoupling}

For the entropy argument we apply the complex Schanuel bound
to a rationally independent list of logarithms of positive reals.
The theorem and its verification are external
\cite{OpenAISchanuel,SutherlandSchanuel}. The common project
contains auxiliary results on heights. The entropy argument
itself is given in the text.

\KMformalentry{22}{22}{Euler congruences and local roots}

For the original conjecture we use \path{KomorebiPaperIX.NishibuchiCompletion.conjecture_3_9}. We check both alternatives for the parameters, the degree displacement, the factorial normalization, integrality and the threshold. The historical list of 24 claims includes the global finite-difference bound, the least periods for width four and the isometric extension in their stated ranges. Its 70 modules contain 753 theorem declarations and 148 definitions including supporting results.

We give written proofs of the higher-rank dyadic and general prime-power transfer, factorial improvements, mixed leading parity, sharpness at the Bernoulli boundary, lower-half laws, the rank-eight extension and exact Taylor radii. The earlier sources cover the statements on their original ranges. The calculation and discriminant argument of 5~October 2026 concern the ordinary Euler tails. General simplicity remains open.

The 91 polynomial checks concern arithmetic lifting and analytic regularity. The local graph argument uses the solved Jacobian, the root condition and the specified neighborhood. The comparison with older subtype-valued charts remains open. We give written proofs for the restricted native results in Appendix~\ref{w22:app:native}. Their application to unrestricted systems would need a presentation preserving the lifting problem. For the arithmetic and chart hypotheses see Section~\ref{w22:sec:verification}. The original sources contain no separate formal proof of the Bernoulli specialization at the boundary.

\KMformalentry{23}{23}{Radical multiplicities and exceptional equations}

For the archived proofs we used Lean 4.34.1 with mathlib revision
\href{https://github.com/leanprover-community/mathlib4/tree/d13f23b723b8a846827a245b89c10fc7d3f11612}{\texttt{d13f23b7}},
with which we prove the \(T_6(407)\) bounds for exact radical multiplicity, partial
support at proportion \(4/5\), and the extra-prime budget in
Theorem~\ref{w23:thm:main}. For each scaled four-pair failure at high
height we construct the digit target and helpers, check the fixed
Taylor obstruction, and obtain eventual residue vanishing.
Pullback across the sixteen normalized charts, specialization, and
the degree comparison give the rational exceptional equation.
For general split markings we prove the exceptional degree bound
\(T_6(V_0^2+5)\) in Theorem~\ref{w23:thm:exception}. We construct the auxiliary
polynomial and the digit data of the actual scaled failures, then obtain
eventual residue vanishing. We multiply the chart
pullbacks before removing the scales and include the finite low-height
box in the total degree. Both terminal theorems use only the standard
Lean axioms. We also check the Belyi pullback and the normalized curve
counts from the marked-radical cuts, using regular differentials for the
genus link.

In \texttt{ScaleBounds} we prove the exact power comparison
in Section~\ref{w23:sec:probes}, including the enlarged Taylor width.
The argument compares exponents symbolically.
In \texttt{JetThreshold} we give the exact allowance for the jets
in the four-pair case and obtain a quadratic sufficient bound on
\(A\) for the auxiliary polynomial. The necessity assertion
concerns the numerical inequality with unrestricted integral
scale, leaving the existence question at smaller scales open.
In \texttt{FiniteStageCheck} the size estimates for the given
stage imply that its residue decoders cannot exist. The proof
uses a price constructed from the geometric and arithmetic
estimates. The construction of the stage and the verification
of its size estimates are separate steps.

\KMformalentry{24}{24}{Comparison maps and endpoint values}

The accompanying file \texttt{Normal.lean} contains eighteen lemmas. These include equality from unbounded congruences after clearing denominators, covariance and uniqueness given separating reductions, positivity of $H$, the limit equation for convergent comparison scalars, lattice transport, the six-grade logarithm and the algebraic contradictions for a thickening and a nilpotent derivative. Individual witness identities and the arithmetic of the interval length are checked as well.

The file \texttt{Forward.lean} adds twenty-four declarations to the eighteen in \texttt{Normal.lean}. They include the product and interchange identities for the universal quotient, the algebra of the mixed square and spectral loop, continuity under a contracting unit winding, separation of two different weights, the two upper corrections at infinity, the two scalar composites of the projections, factorial divisibility and uniqueness in a single coefficient equation. The elementary limit lemmas there concern real sequences with supplied limits. In particular the finite-place convergence, the real fundamental solutions, the geometric comparison and the simultaneous formal normalization remain written proofs.

The file \texttt{Periods.lean} adds 27 statements. They include invariance and splitting of the two evaluation values, telescoping, uniqueness of geometric coefficients modulo differences with a common limiting value, the initial unit factor and inversion of a nilpotent perturbation in an associative ring. The profile uniqueness theorem works in a Hausdorff topological commutative ring with the specified convergence. The derivation of the profile from the punctured primitive, bounded lifting of a zero class and the geometric extensions remain written proofs. Together these three files contain 69 statements. We use the geometric separation lemma, the construction of the Witt maps, cyclotomic evaluation, existence of limiting arrows, the ideal calculation and subgroup identification from the written arguments.

\par\smallskip\noindent\textit{Binomial factors, mixed compositions and local squares.}\enspace

The file \texttt{Binomial.lean} contains sixteen formal lemmas. They include the spectral factorization and its two roots, the passage from the scalar equation to two rows, the even reflection implication and propagation of a tangent intertwiner to powers, polynomials and products. The analytic, geometric and Witt duality arguments in this supplement are written proofs.

In \texttt{Mixed.lean} we verify 35 selected algebraic implications, including projection, triple composition, the two-equation determinant, conjugation of a square-zero element and prefix composition.

The two Lean files for this supplement contain $35$ and $33$ selected declarations respectively. They include algebraic identities for the local square calculation, order inequalities, the shear composition law and the cocycle identities for conjugation, a square and a commutator in the following section. The summation argument, the identification of path characters and the full integral descent are written proofs.

\KMformalentry{25}{25}{Residual branches and transport}

We identify the cohomology on each side of the packet decomposition with Mathlib's homology of the graded complexes. We also verify the middle cohomology over \(\mathbf F_5\), the zero tower, the real logarithmic limit, the rank-three example with four minimum sets and the counterexample on an infinite graph. The graph theorem applies to every finite graph. The enumeration through four vertices provides a separate test.

We prove smooth formal-model classification, finite point counts, integral digit parametrization and the rational seed zeta identity under the supplied representing-ring isomorphism. We show how to pass from compatible matrix classes to coherent representatives with finite coefficient quotients. For the arithmetic application we assume the local interpretation, the closure condition and the supplied source members. We retain continuity, the common polynomial data and the prescribed determinants, weights and packet relations at each required depth. The arithmetic existence questions remain open in the generality of the chapter.

\par\smallskip\noindent\textit{Separating constituents and recovering copies.}\enspace

We prove independence of characters of pairwise inequivalent irreducible finite-dimensional representations in characteristic zero. We verify the finite cyclotomic case over \(\mathbb Q\), the bridge from systems to members under density on overlaps, and the equivalence between the stated occurrence and quotient coverage conditions. The equivalence still needs a prime-existence input in general. We include the counterexamples to unrestricted pullback, sampling in a single quotient and finite positive tests for universal occupancy.

For a supplied carrier we verify the multiplicity tests, uniqueness and transport through field embeddings. We construct the selected copies, the split maps, characteristic-polynomial products, monodromy kernels, the local polynomial formulas and the continuous twists under the stated hypotheses. We also verify the finite logarithm argument, the comparison with precision loss and the lifting of projectors. We prove conditional completion for a fixed quadratic packet with the given local conditions. These results retain the arithmetic attachment and comparison hypotheses.

\par\smallskip\noindent\textit{Ideal residues and characters.}\enspace

Fix a number field of degree \(d\) and a positive integer \(m\).
In \nolinkurl{PaperX.NormResidueBoundary} we count ideals of norm
at most \(N\) in each invertible residue class modulo \(m\)
realized by ideal norms. The main term \(\kappa N\) is independent
of the class. The error is \(O(N^{1-1/d})\), uniformly in the
class. For a nontrivial character of the realized subgroup,
summing against the character cancels the main term. We obtain
the same bound for its partial sums and a finite limit of its
ideal series as the real variable decreases to \(1\).

In \nolinkurl{PaperX.IdealSeriesContinuation} we prove a more
general statement. If the weights have absolute value at most
one and their partial sums are \(O(N^r)\) for \(0\le r<1\),
the ideal series has an analytic continuation to
\(\operatorname{Re}s>r\). The limit at \(1\) may still be zero.
The general Mellin comparison and the required Euler products
remain separate steps.

\par\smallskip\noindent\textit{The conditional conclusion in Paper~X.}\enspace

The archive counts twenty internal claims. Blocks~18--22 recorded fifteen complete proofs and five partial proofs. At Block~23 the count rose to sixteen by counting Claim~8.2 under its stated hypotheses. The later count of seventeen leaves Claims~9.1, 9.2 and~11.1 partial. We distinguish the earlier statements from the amended conditional statements, all twenty of which the final release reports as proved.

We give the two conclusions in \nolinkurl{PaperX.ConditionalOccupiedSystemCompletion.conditional_occupied_system_completion}. The transport argument uses \nolinkurl{exists_transported_system_of_inverseLimitClosed} and the relation \nolinkurl{TransportedAlong}. The carrier argument uses \nolinkurl{CarrierRecoveryAt}. Identifying their local structures requires a further comparison. The support and Fitting ideal argument comes from an earlier proof. A positive occupancy conclusion needs the extra nonvanishing hypotheses.

The following results refer to the archived build of Paper~X. We used a fixed dependency cache and the preceding releases. Two builds from separate copies of the cache, with warnings treated as errors, gave identical proof objects. The axiom audit allowed only \nolinkurl{propext}, \nolinkurl{Classical.choice}, and \nolinkurl{Quot.sound}. The checks rejected false statements, placeholders, and tests omitting profile closure or the separation and nonisomorphism premise. The audit detected a deliberately added axiom even though the code compiled.

The October~5 audit compiled 30 modules of Paper~X against its fixed analytic foundation, including the endpoint and the arithmetic occurrence argument. In preparing that edition we checked source identity and rebuilt the text.

The conditional theorem assumes completed members. A stronger argument would start with finite nonempty companion levels. The record gives 19 of 20 for the stronger argument. The earlier run lacked the pinned compiler, so it gave no verdict on the stronger assertion.

\KMformalentry{26}{26}{The local arithmetic constructions}

We distinguish the finite proofs in the original chapter from the subsequent arithmetic arguments in the appendices. We give written proofs of the odd-prime and dyadic constructions, the scalar and stabilizer calculations, the marked finite comparison and the low-rank projector argument. For these continuations we claim no additional Lean verification. The finite rank tests concern the listed examples. They cannot supply the general arithmetic realization, the missing comparison for the fixed candidate in H5 or a proof of Conjecture~66.

\KMformalentry{27}{27}{Conditional realization in Paper~XII}

We give the counts for Lean release 0.17.0 of Paper~XII and its verification in evidence release 0.17.1. The archive reports 748 named theorem declarations written for Paper XII, including supporting lemmas and interface results. A further 81 theorem declarations are reused unchanged from Paper X and counted separately. The verification reported for that release rebuilds all 96 registered project modules with Lean 4.34.0-rc2 and warnings treated as errors. The transitive axiom audit covers 1,229 named declarations and permits only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. Three deliberately invalid controls test rejection of a false proof, a placeholder, and an incorrect empty family normalization. The pinned Mathlib dependency cache is not itself rebuilt. Exact compiler results, source hashes, and the verification scope are recorded with the archive.

We map proofs to all 49 revised internal claims. For the original statements the archive reports 41 complete proofs, seven partial proofs and one unchecked claim. We count the eight amendments only at their revised scope. We retain the original wording and the corrections in the archive. The guide to the paper gives the references for each claim. The cited arithmetic theorems are external inputs. The census covers the statements under their declared hypotheses.

We give the earlier manuscript and the comparison of statements in the \href{https://github.com/KomorebiP/The-Komorebi-Program/tree/d5f5222c534ad80e160497b584e3032b85194656/papers/paper-xii/current/core/publication/source/traditional}{original publication records}.

\par\smallskip\noindent\textit{Tensor products, support and packets.}\enspace

We verify the inverse laws, continuity and canonical maps for completed tensor products and quotient rings, including the topology of the empty family. We prove presentation independence and base change for Fitting ideals, including the higher strata and the support formula. We prove the augmentation and transfer identities over group algebras, including rank zero and nonabelian two-groups, and the fixed-vector argument for every finite \(p\)-group. For the node \(k[[x,y]]/(xy)\) we identify both irreducible components, the image of the quotient by \((x)\) and the generic point that disappears. The Hecke packet proof uses the declared Artin decomposition, with the specified localization maps. We construct the projections and the simultaneous generalized eigenspaces and identify the latter with the packets in the trace theorem.

\par\smallskip\noindent\textit{From support to arithmetic realization.}\enspace

We verify support descent for perfect complexes, the surviving cohomology degree with its cochain witness and the specialized Hecke action. In the finite \(S_3\) example we construct the representation, prove the two low-degree vanishings, identify the projectors and verify both trace witnesses. For ordinary and derived completion we verify the conditional steps with the compatible point, continuity and classicality-range conditions in the revised statements. We verify independence of the chosen semisimplification. Construction of semisimplification, the general Brauer--Nesbitt theorem and arithmetic Chebotarev density remain external, as do the declared realization and comparison results.

\KMformalentry{28}{28}{Determinants in odd dimension}

We verify two determinant arguments from Sections~\ref{w28:sec:constraints}--\ref{w28:sec:two}. The first excludes a nontrivial quadratic self-twist in odd dimension. The second gives the determinant obstruction in the $1+2+4$ case, assuming the selection and product conditions on the characters and both determinant identities for $R$. We derive these hypotheses from the octonion decomposition and the available characters in the text.

\KMformalentry{29}{29}{The quadratic line in the spin comparison}

We prove the finite obstruction, the transport of the square comparisons, and the uniqueness of a quadratic summand given an orthogonal quotient and a projective model with commuting elements of $7$-power order. We also treat the projective rotation groups in dimensions two and three and the two-projection argument given joint faithfulness in dimension four. The choice of the smaller orthogonal block and the geometric identification in dimension four enter the written proof. The arithmetic conclusions are outside this formalization.

\KMformalentry{30}{30}{Lattices and three traces}

We double the Euclidean coordinates of roots and retain the usual cocharacter coordinates. The action on cocharacters is dual to the action on weights. We verify the lattice and Cartan calculations, the chamber reduction, the existence of a common Weyl word for families with a common matching, and the leading weight calculations. We also prove the recovery statement for three traces under the two nonvanishing hypotheses. The passage to reductive groups, the index bound, the invariant algebra argument, and the analytic and compact group comparisons use the proofs above. The automorphic applications require the stated global inputs.

\KMformalentry{31}{31}{Seven traces and the cubic}

We double the Euclidean coordinates and check the Dynkin labels, triality identities, products of octets and the coefficient identities by polynomial multiplication. We prove the equivalence between equality of the seven traces and equality of the spectra. Under the stated field hypotheses a single reflection word matches all cubed evaluations. We verify the invariant generators, recovery away from the exceptional locus and the computations on the translate.

The modules \nolinkurl{Komorebi.Averaging} and \nolinkurl{Komorebi.AnalyticBranch} prove the averaging and branch arguments under the character and analytic assumptions of \cite[\S7]{w29:Lift}. For semisimple classes, normalization, the surjectivity in Proposition~\ref{w31:prop:coset}, interpretation of the residue tables and the compact comparison as a whole we use the written proofs.

\KMformalentry{32}{32}{Spectral recovery and scalar splitting}

In Lean, \texttt{Six.exact\_spectrum} proves that
\eqref{w32:eq:six} recovers the spectrum in the weight model of
\cite{w30:Seven}. The theorem \texttt{Six.six\_to\_cubes} gives a
single reflection word matching the cubed values of all integral
characters in characteristic zero.

For the arithmetic part, \texttt{Detectors} checks the labeled
counts and the remaining subsets. The general topological result
\texttt{ScalarLift.criterion} proves the equivalence between
continuous splitting and the existence of a scalar weight
coprime to a given available weight.

We also prove the Haar projection and trace formulas and exclude the second branch in \nolinkurl{Komorebi.Averaging} and \nolinkurl{Komorebi.AnalyticBranch} under the listed character and parametrization hypotheses. In \texttt{SpinProjective} we prove the obstruction from normal subgroups and projective faithfulness for the supplied block data. Obtaining those data from a representation requires the geometric argument.

\KMformalentry{33}{33}{Scalar transfer and descent}

We verify the labeled count for the prescribed root data, the splitting criterion, continuity and the index formula for scalar transfer, descent by coprime weights, and the orbit and matrix trace calculations.

\KMformalentry{34}{34}{Finite interpolation and the spin argument}

We verify the finite expansion in products of linear forms for finite-dimensional slices with injective restriction and the stated span hypotheses. In the spin comparison we prove that two elements of \(7\)-power order commute in each finite orthogonal or projective orthogonal group in real dimension at most four. The uniqueness of a quadratic line still uses the supplied comparison, quotient, invariant form and real realization. We use the analytic hypotheses to pass to the arithmetic applications.

\KMformalentry{35}{35}{Splitting and the commutator obstruction}

We verify the transfer of a splitting from a block, the conjugation correction, the exponent and sign calculations, and the scalar commutator obstruction. The arithmetic correspondence, the reconstructions, the geometric lift, the compact-group arguments and the joint trace test require separate arguments.

\KMformalentry{37}{37}{Continuity on intertwiners}

We construct the action on the intertwining space and prove its continuity, including inversion, in finite-dimensional normed coordinates. We give the analogous argument for endomorphisms and recover the topology on the scalar subgroup from evaluation on one nonzero vector. We assume the coordinates and continuous actions. The existence argument uses Peter--Weyl theory, the unitary structure and the Weil lifting theorem in the text.

\KMformalentry{38}{38}{Character sums, phase calculations and orbit counts}

We prove the finite character sum under the stated duality hypotheses, the bounds for both rank families, and the regular binary reconstruction under the comparison and separation hypotheses. We also verify the finite cancellation, interpolation, generation, and phase calculations. These include the surviving point and its sign in Section~\ref{w38:sec:half}. The passage to a bijection uses an equivariant injection and equality of the finite orbit counts with the prescribed labels. We verify both counts at rank eight and Swan conductor eight. The construction of the representations, the local analytic identities, and the geometric comparison require separate arguments.

\KMformalentry{39}{39}{Calibration and inversion in the finite model}

We verify the conductor arithmetic, orthogonality and translation
identities, digit recovery, and the obstruction at rank eight
when the standard root is given. For the comparison of ratios
we assume the stated polarization laws, agreement of the weights
at the specified shifts, and nonvanishing of the two unshifted
sums.

In degree eight we verify coverage and
uniqueness for all $7{,}650$ indexed rows. To read these indices
as tame characters we use Section~\ref{w39:octic}. The passage
from calibration on generators to the full calculation requires
the prescribed norm maps, generation, binary probe values, torsion,
and the unramified change law. We also verify the inverse in
Section~\ref{w39:wildinverse} in the finite observation model and
the relative shifts under the stated conductor rules. The absolute
coincident values still require the interior local factors.

The degree argument in \nolinkurl{OcticGaloisDegree} requires
only an injection into the automorphism group over the base
field from a set whose size equals the field degree. The upper
bound on the number of automorphisms gives bijectivity and the
Galois property. Here the restriction kernel in the marked tower
has eight elements. It acts faithfully on the field of degree
eight, so the action gives the required group isomorphism.
In \nolinkurl{OcticGalois} we identify the kernel of the induced
map with the group of nonzero norms, assuming the two character
identities for the lift. The normalized symbol in
\nolinkurl{OcticSymbol} uses a compatible lift.

For the remaining field and tower comparisons, the Tate formula,
the Fourier and split integral identities and the identification
of correspondences we use the written proofs. The supplementary Swan-eight analysis still requires review.

\KMformalentry{40}{40}{Conductors two and five}

At Swan conductor two, we verify the displacement and parity arguments of Lemmas~\ref{w40:lem:free} and~\ref{w40:lem:odd}, together with the classification, stabilizers, and unramified covariance in Proposition~\ref{w40:pr:two} for exponents modulo $48$. At Swan conductor five, we verify the relabeling, standard power, separation of the two cubic responses, and centered twists in Section~\ref{w40:sec:fivecover}. We also verify the integer exponents for both orders of transformation in Section~\ref{w40:sec:uniform} and the common sign at a drop.

\KMformalentry{41}{41}{Displacement and two-point interpolation}

We prove the periodic displacement result for arbitrary coprime periods, the exponent identities, the integer bounds at the strict cut, and binary coefficient recovery through rank four. We also prove uniqueness and give an explicit inverse for two-point interpolation at arbitrary truncation lengths. The construction of the representations and the local integral identities require separate arguments.

\KMformalentry{42}{42}{Partitions, test ranges and parity}

We verify the partition, test counts, coordinate recovery and the implication from the test ranges under the stated hypotheses. We also prove the parity identity in Theorem~\ref{w42:fourier}, block elimination, and the two-bit cancellation. The analytic hypotheses, Fourier theory, and integral evaluations require separate arguments.

\KMformalentry{43}{43}{Lifts and near roots}

We verify the count of $224$ lifts, the comparison of step sums, both precision bounds, and the uniqueness implication for near roots. We prove the induction-orbit and twist-extension arguments under their stated hypotheses. We assume representation theory, the equivalence for close fields and the analytic integral calculations. The argument leaves the intermediate identities of the earlier compact-induction calculation for separate verification.

\KMformalentry{44}{44}{Recovery at the quartic boundary}

We verify the finite count, polynomial identities, recovery implication, slope separations, and two coefficient cancellations. We give written proofs for the steps involving Fourier analysis, restriction, compact induction and integration.

\par\smallskip\noindent\textit{Orbit data, descent and the local calculation.}\enspace

Given the Gram identities and orbit data, we verify the coordinate bound, the norm of the sum of orthogonal translates, the orbit argument, and cancellation from the two powers. We also verify the quartic character calculation, numerical ramification bounds, stationary-class estimates, and the coefficient recursion for the weak fields. The formal induction and odd descent arguments include the correction at $g_4$, the last-jump parity calculation, and the target phases for the $114$ supplied rows.

We use the written proof for the Tate sums, the reduction from Weil representations, the global comparison, the identification of the local representations, compact induction and the analytic arguments.

\KMformalentry{45}{45}{Local data and finite observations}

\noindent\textit{Lifting a representation.}
For a discrete quotient \(D\) and a central kernel \(Z\) in the
target, we fix a normalized section, lifts of its representatives
and a continuous lift on the source kernel. The coset formula
is continuous. Conjugation compatibility makes its multiplicative
defect descend to \(D\times D\). Correcting that defect amounts
to solving one equation for each pair in \(D\), with the value
at the identity fixed. The system is finite when \(D\) is finite.
Two solutions differ by a character \(D\to Z\).
The arithmetic argument supplies the fields and checks compatibility.

\smallskip\noindent\textit{Residue extensions.}
In \nolinkurl{PaperXI.LocalFieldResidueExtension} we construct
an extension of each positive degree with ramification index one.
The degree, residue and completeness assertions use the local
field topology. They require no separate compatibility of the
chosen uniformity with addition. Completeness here refers to the
maximal ideal of the constructed ring. The passage to Weil
representations requires additional arguments.

\smallskip\noindent\textit{Local coefficients.}
In an integrally closed domain the equality \(X^b=Y^a\), for coprime
positive \(a,b\), characterizes pairs \(X=Z^a,\ Y=Z^b\) with a unique
common base \(Z\). For a series with constant coefficient one,
\texttt{OldspacePrefix} gives the interpolation and stopping rule.
In \texttt{EulerWindow} the simultaneous equations test product
coefficients in degrees \(d<h\le L\). When \(d<L\) they determine
the candidate through degree \(L\). In \texttt{WindowFreedom} we
also prove necessity. Given a solution of degree at most \(r\),
fixing the coefficient at \(r\) gives uniqueness among such
solutions exactly when \(r\le b+1\), where \(b=L\) for \(d<L\)
and \(b=0\) otherwise. The local image description and the
realizability of particular factors require the written argument.

\smallskip\noindent\textit{Spectral data.}
The formal arguments include the polarized symbol identity and its
inversion, uniqueness of the derivative array, the bracket and signed
commutation identities, the strict interval step and the transfer of
right gaps by four squares. The chapter supplies the analytic
construction, the enumeration and the arithmetic applications.

\smallskip\noindent\textit{Separating systems.}
For finitely many separated systems on an arbitrary alphabet, the
minor criterion assumes additivity over the cycle monoids in each
argument and individual detection in characteristic zero. Given the
two matrix factorizations over an extension field, we obtain the
bound for separating combinations and the recovery implication.
Simultaneous conjugacy then lets us recover the scalars on an
isolated eigenline from one coordinate over the field generated by
its eigenvalue. The construction of cycles and the spectral
expansion enter through the factorizations.

\smallskip\noindent\textit{Counting the missing translates.}
The files \texttt{TraceWindow}, \texttt{TraceBlocks} and
\texttt{TraceQuotient} give the finite calculation used in the
argument about missing translates. Let \(K\) be a field and let
\(\rho\) be a multiplicative representation of a group \(G\)
whose image spans \(A=\prod_b M_{d_b}(K)\) over \(K\).
Write \(m=\sum_b d_b^2\) and
\(L(X)=\sum_b w_b\operatorname{tr}(X_b)\), with each \(w_b\ne0\).
For a surjection \(p:G\to Q\) onto a finite group, put \(H=\ker p\).
Suppose that \(L(\rho(g))=0\) whenever \(p(g)\) belongs to a set
\(U\subseteq Q\). Then
\[
 |Q|\dim_K\langle\rho(H)\rangle_K\ \le\ m\,|Q\setminus U|.
\]
A basis chosen from the image gives \(m\) translates. At each
point the coordinates outside \(U\) separate the span of the
kernel image. Summing this dimension bound over \(Q\) gives the
inequality. When \(A\ne0\), a strict bound below \(2|Q|\) on
the right forces \(H\) to act by common scalars. A bound below
\(|Q|\) forces a nonzero trace on some coset in \(U\), contradicting
the vanishing hypothesis. The passage to density in the chapter
also uses the choice of a finite quotient and the estimate for
the exceptional cosets.
\par\bigskip
\noindent{\small\scshape\hyperlink{kmappendices}{Chapter appendices}\hfill\hyperlink{kmplates}{Visual Supplement}\hfill
\hyperlink{kmbib}{Bibliography}}\par
\clearpage\endgroup

%% file: src/atlas.tex
\clearpage\begingroup\pagestyle{empty}\parindent=0pt\parskip=0pt
\def\KMatlaslink#1#2#3#4#5{\put(#1,-#2){\pdfannot width #3bp height 0bp depth #4bp {/Subtype /Link /Border [0 0 0] /A << /S /GoTo /D (#5) >>}}}
\def\KMatlaspage#1#2#3{\thispagestyle{empty}\AddToHookNext{shipout/foreground}{\put(0,-792){\csname KMpacked/#2-#1\endcsname{width=612bp,height=792bp}}#3}\null\clearpage}
\hypertarget{kmplates}{}\label{kmplates}\pdfbookmark[0]{Visual Supplement}{kmplatesmark}
\hypertarget{plate1}{}%
\KMatlaspage{1}{guide01}{%
\KMatlaslink{68.1}{303.83}{24}{8.85}{work03}%
\KMatlaslink{95.00}{303.83}{325.00}{8.85}{plate2}%
\KMatlaslink{522.21}{304.41}{21.92}{8.27}{plate2}%
\KMatlaslink{68.1}{322.75}{24}{10.79}{work04}%
\KMatlaslink{95.00}{322.75}{325.00}{10.79}{plate46}%
\KMatlaslink{522.21}{323.34}{21.92}{8.27}{plate46}%
\KMatlaslink{68.1}{341.68}{24}{10.79}{work05}%
\KMatlaslink{95.00}{341.68}{325.00}{10.79}{plate69}%
\KMatlaslink{522.21}{342.27}{21.92}{8.27}{plate69}%
\KMatlaslink{68.1}{360.61}{24}{8.86}{work06}%
\KMatlaslink{95.00}{360.61}{325.00}{8.86}{plate94}%
\KMatlaslink{522.46}{361.20}{21.92}{8.27}{plate94}%
\KMatlaslink{68.1}{379.54}{24}{10.79}{work07}%
\KMatlaslink{95.00}{379.54}{325.00}{10.79}{plate119}%
\KMatlaslink{522.21}{380.13}{21.92}{8.27}{plate119}%
\KMatlaslink{68.1}{398.47}{24}{10.79}{work08}%
\KMatlaslink{95.00}{398.47}{325.00}{10.79}{plate146}%
\KMatlaslink{522.21}{399.06}{21.92}{8.27}{plate146}%
\KMatlaslink{68.1}{417.40}{24}{10.79}{work09}%
\KMatlaslink{95.00}{417.40}{325.00}{10.79}{plate188}%
\KMatlaslink{522.96}{417.99}{21.92}{8.27}{plate188}%
\KMatlaslink{68.1}{436.33}{24}{8.86}{work25}%
\KMatlaslink{95.00}{436.33}{325.00}{8.86}{plate206}%
\KMatlaslink{522.21}{436.92}{21.92}{8.27}{plate206}%
\KMatlaslink{68.1}{455.26}{24}{10.79}{work26}%
\KMatlaslink{95.00}{455.26}{325.00}{10.79}{plate237}%
\KMatlaslink{522.21}{455.85}{21.92}{8.27}{plate237}%
\KMatlaslink{68.1}{474.19}{24}{10.79}{work27}%
\KMatlaslink{95.00}{474.19}{325.00}{10.79}{plate286}%
\KMatlaslink{522.21}{474.77}{21.92}{8.27}{plate286}%
}
\hypertarget{plate2}{}%
\pdfbookmark[1]{Chapter 3. Sufficient resolution}{platebm1}%
\pdfbookmark[2]{Visual atlas}{platebm2}%
\KMatlaspage{2}{guide01}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{254.88}{48.77}{102.24}{7.48}{work03}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{68.12}{163.15}{180.77}{13.95}{plate4}%
\KMatlaslink{521.96}{163.15}{21.92}{13.95}{plate4}%
\KMatlaslink{68.12}{185.07}{240.24}{13.95}{plate5}%
\KMatlaslink{521.96}{185.07}{21.92}{13.95}{plate5}%
\KMatlaslink{68.12}{206.99}{246.52}{13.95}{plate6}%
\KMatlaslink{521.96}{206.99}{21.92}{13.95}{plate6}%
\KMatlaslink{68.12}{228.91}{232.32}{13.95}{plate7}%
\KMatlaslink{521.96}{228.91}{21.92}{13.95}{plate7}%
\KMatlaslink{68.12}{250.82}{222.97}{13.95}{plate8}%
\KMatlaslink{521.96}{250.82}{21.92}{13.95}{plate8}%
\KMatlaslink{68.12}{272.74}{222.00}{13.95}{plate9}%
\KMatlaslink{521.96}{272.74}{21.92}{13.95}{plate9}%
\KMatlaslink{68.12}{294.66}{239.02}{13.95}{plate10}%
\KMatlaslink{521.96}{294.66}{21.92}{13.95}{plate10}%
\KMatlaslink{68.12}{316.58}{223.66}{13.95}{plate11}%
\KMatlaslink{521.96}{316.58}{21.92}{13.95}{plate11}%
\KMatlaslink{68.12}{338.49}{220.34}{13.95}{plate12}%
\KMatlaslink{521.96}{338.49}{21.92}{13.95}{plate12}%
\KMatlaslink{68.12}{360.41}{231.66}{13.95}{plate13}%
\KMatlaslink{521.96}{360.41}{21.92}{13.95}{plate13}%
\KMatlaslink{68.12}{382.33}{226.10}{13.95}{plate14}%
\KMatlaslink{521.96}{382.33}{21.92}{13.95}{plate14}%
\KMatlaslink{68.12}{404.25}{224.68}{13.95}{plate15}%
\KMatlaslink{521.96}{404.25}{21.92}{13.95}{plate15}%
\KMatlaslink{68.12}{426.17}{234.04}{13.95}{plate16}%
\KMatlaslink{521.96}{426.17}{21.92}{13.95}{plate16}%
\KMatlaslink{68.12}{448.08}{262.71}{13.95}{plate17}%
\KMatlaslink{521.96}{448.08}{21.92}{13.95}{plate17}%
\KMatlaslink{68.12}{470.00}{228.06}{13.95}{plate18}%
\KMatlaslink{521.96}{470.00}{21.92}{13.95}{plate18}%
\KMatlaslink{68.12}{491.92}{283.44}{13.95}{plate19}%
\KMatlaslink{521.96}{491.92}{21.92}{13.95}{plate19}%
\KMatlaslink{68.12}{513.84}{312.19}{13.95}{plate20}%
\KMatlaslink{521.96}{513.84}{21.92}{13.95}{plate20}%
\KMatlaslink{68.12}{535.75}{210.24}{13.95}{plate21}%
\KMatlaslink{521.96}{535.75}{21.92}{13.95}{plate21}%
\KMatlaslink{68.12}{557.67}{225.68}{13.95}{plate22}%
\KMatlaslink{521.96}{557.67}{21.92}{13.95}{plate22}%
\KMatlaslink{68.12}{579.59}{260.44}{13.95}{plate23}%
\KMatlaslink{521.96}{579.59}{21.92}{13.95}{plate23}%
\KMatlaslink{68.12}{601.51}{233.43}{13.95}{plate24}%
\KMatlaslink{521.96}{601.51}{21.92}{13.95}{plate24}%
\KMatlaslink{78.09}{703.67}{187.07}{8.17}{plate3}%
}
\hypertarget{plate3}{}%
\KMatlaspage{3}{guide01}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{254.88}{48.77}{102.24}{7.48}{plate2}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{68.12}{163.15}{219.70}{13.95}{plate25}%
\KMatlaslink{521.96}{163.15}{21.92}{13.95}{plate25}%
\KMatlaslink{68.12}{185.07}{251.14}{13.95}{plate26}%
\KMatlaslink{521.96}{185.07}{21.92}{13.95}{plate26}%
\KMatlaslink{68.12}{206.99}{243.64}{13.95}{plate27}%
\KMatlaslink{521.96}{206.99}{21.92}{13.95}{plate27}%
\KMatlaslink{68.12}{228.91}{255.32}{13.95}{plate28}%
\KMatlaslink{521.96}{228.91}{21.92}{13.95}{plate28}%
\KMatlaslink{68.12}{250.82}{232.57}{13.95}{plate29}%
\KMatlaslink{521.96}{250.82}{21.92}{13.95}{plate29}%
\KMatlaslink{68.12}{272.74}{228.06}{13.95}{plate30}%
\KMatlaslink{521.96}{272.74}{21.92}{13.95}{plate30}%
\KMatlaslink{68.12}{294.66}{247.21}{13.95}{plate31}%
\KMatlaslink{521.96}{294.66}{21.92}{13.95}{plate31}%
\KMatlaslink{68.12}{316.58}{248.24}{13.95}{plate32}%
\KMatlaslink{521.96}{316.58}{21.92}{13.95}{plate32}%
\KMatlaslink{68.12}{338.49}{266.94}{13.95}{plate33}%
\KMatlaslink{521.96}{338.49}{21.92}{13.95}{plate33}%
\KMatlaslink{68.12}{360.41}{259.97}{13.95}{plate34}%
\KMatlaslink{521.96}{360.41}{21.92}{13.95}{plate34}%
\KMatlaslink{68.12}{382.33}{264.21}{13.95}{plate35}%
\KMatlaslink{521.96}{382.33}{21.92}{13.95}{plate35}%
\KMatlaslink{68.12}{404.25}{217.99}{13.95}{plate36}%
\KMatlaslink{521.96}{404.25}{21.92}{13.95}{plate36}%
\KMatlaslink{68.12}{426.17}{280.09}{13.95}{plate37}%
\KMatlaslink{521.96}{426.17}{21.92}{13.95}{plate37}%
\KMatlaslink{68.12}{448.08}{247.43}{13.95}{plate38}%
\KMatlaslink{521.96}{448.08}{21.92}{13.95}{plate38}%
\KMatlaslink{68.12}{470.00}{257.04}{13.95}{plate39}%
\KMatlaslink{521.96}{470.00}{21.92}{13.95}{plate39}%
\KMatlaslink{68.12}{491.92}{271.97}{13.95}{plate40}%
\KMatlaslink{521.96}{491.92}{21.92}{13.95}{plate40}%
\KMatlaslink{68.12}{513.84}{264.95}{13.95}{plate41}%
\KMatlaslink{521.96}{513.84}{21.92}{13.95}{plate41}%
\KMatlaslink{68.12}{535.75}{244.14}{13.95}{plate42}%
\KMatlaslink{521.96}{535.75}{21.92}{13.95}{plate42}%
\KMatlaslink{68.12}{557.67}{306.27}{13.95}{plate43}%
\KMatlaslink{521.96}{557.67}{21.92}{13.95}{plate43}%
\KMatlaslink{68.12}{579.59}{223.30}{13.95}{plate44}%
\KMatlaslink{521.96}{579.59}{21.92}{13.95}{plate44}%
\KMatlaslink{68.12}{601.51}{158.77}{13.95}{plate45}%
\KMatlaslink{521.96}{601.51}{21.92}{13.95}{plate45}%
\KMatlaslink{78.09}{703.67}{160.43}{9.91}{plate2}%
}
\hypertarget{plate4}{}%
\pdfbookmark[3]{From coordinates to memory}{platebm3}%
\pdfbookmark[4]{V1. How to read a sufficient resolution}{platebm4}%
\KMatlaspage{4}{guide01}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{254.88}{48.77}{102.24}{7.48}{plate2}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate2}%
}
\hypertarget{plate5}{}%
\pdfbookmark[4]{V2. Exact representation begins with reconstruction}{platebm5}%
\KMatlaspage{5}{guide01}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{254.88}{48.77}{102.24}{7.48}{plate2}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate2}%
}
\hypertarget{plate6}{}%
\pdfbookmark[4]{V3. Redundancy creates a realizable coordinate space}{platebm6}%
\KMatlaspage{6}{guide01}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{254.88}{48.77}{102.24}{7.48}{plate2}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate2}%
}
\hypertarget{plate7}{}%
\pdfbookmark[4]{V4. Compatible kernels and packet transfer blocks}{platebm7}%
\KMatlaspage{7}{guide01}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{254.88}{48.77}{102.24}{7.48}{plate2}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate2}%
}
\hypertarget{plate8}{}%
\pdfbookmark[4]{V5. Compression exposes a hidden-return defect}{platebm8}%
\KMatlaspage{8}{guide01}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{254.88}{48.77}{102.24}{7.48}{plate2}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate2}%
}
\hypertarget{plate9}{}%
\pdfbookmark[4]{V6. A return can hide beyond the tested depths}{platebm9}%
\KMatlaspage{9}{guide01}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{254.88}{48.77}{102.24}{7.48}{plate2}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate2}%
}
\hypertarget{plate10}{}%
\pdfbookmark[4]{V7. Eliminating hidden dynamics produces memory}{platebm10}%
\KMatlaspage{10}{guide01}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{254.88}{48.77}{102.24}{7.48}{plate2}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate2}%
}
\hypertarget{plate11}{}%
\pdfbookmark[4]{V8. A finite certificate can establish every depth}{platebm11}%
\KMatlaspage{11}{guide01}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{254.88}{48.77}{102.24}{7.48}{plate2}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate2}%
}
\hypertarget{plate12}{}%
\pdfbookmark[4]{V9. Prepared closure and all-state closure differ}{platebm12}%
\KMatlaspage{12}{guide01}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{254.88}{48.77}{102.24}{7.48}{plate2}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate2}%
}
\hypertarget{plate13}{}%
\pdfbookmark[4]{V10. Sufficiency depends on every permitted future}{platebm13}%
\KMatlaspage{13}{guide01}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{254.88}{48.77}{102.24}{7.48}{plate2}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate2}%
}
\hypertarget{plate14}{}%
\pdfbookmark[4]{V11. A finite observation horizon can be complete}{platebm14}%
\KMatlaspage{14}{guide01}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{254.88}{48.77}{102.24}{7.48}{plate2}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate2}%
}
\hypertarget{plate15}{}%
\pdfbookmark[4]{V12. Minimality concerns the actual model image}{platebm15}%
\KMatlaspage{15}{guide01}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{254.88}{48.77}{102.24}{7.48}{plate2}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate2}%
}
\hypertarget{plate16}{}%
\pdfbookmark[4]{V13. A certificate can identify the minimal quotient}{platebm16}%
\KMatlaspage{16}{guide01}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{254.88}{48.77}{102.24}{7.48}{plate2}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate2}%
}
\hypertarget{plate17}{}%
\pdfbookmark[4]{V14. Approximate intertwining has an exact error identity}{platebm17}%
\KMatlaspage{17}{guide01}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{254.88}{48.77}{102.24}{7.48}{plate2}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate2}%
}
\hypertarget{plate18}{}%
\pdfbookmark[4]{V15. Stability controls the accumulation of defects}{platebm18}%
\KMatlaspage{18}{guide01}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{254.88}{48.77}{102.24}{7.48}{plate2}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate2}%
}
\hypertarget{plate19}{}%
\pdfbookmark[4]{V16. Representation chains retain both errors and conditioning}{platebm19}%
\KMatlaspage{1}{guide02}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{254.88}{48.77}{102.24}{7.48}{plate2}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate2}%
}
\hypertarget{plate20}{}%
\pdfbookmark[4]{V17. Continuous hidden elimination gives an actual memory equation}{platebm20}%
\KMatlaspage{2}{guide02}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{254.88}{48.77}{102.24}{7.48}{plate2}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate2}%
}
\hypertarget{plate21}{}%
\pdfbookmark[4]{V18. Jets link finite algebra to all-time closure}{platebm21}%
\KMatlaspage{3}{guide02}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{254.88}{48.77}{102.24}{7.48}{plate2}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate2}%
}
\hypertarget{plate22}{}%
\pdfbookmark[4]{V19. Continuous defects obey a transport integral}{platebm22}%
\KMatlaspage{4}{guide02}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{254.88}{48.77}{102.24}{7.48}{plate2}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate2}%
}
\hypertarget{plate23}{}%
\pdfbookmark[4]{V20. Compatibility and realizability have different kernels}{platebm23}%
\KMatlaspage{5}{guide02}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{254.88}{48.77}{102.24}{7.48}{plate2}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate2}%
}
\hypertarget{plate24}{}%
\pdfbookmark[4]{V21. The geometry separates three kinds of content}{platebm24}%
\KMatlaspage{6}{guide02}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{254.88}{48.77}{102.24}{7.48}{plate2}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate2}%
}
\hypertarget{plate25}{}%
\pdfbookmark[3]{From reconstruction to calibration}{platebm25}%
\pdfbookmark[4]{V22. Residual size needs a conditioning constant}{platebm26}%
\KMatlaspage{7}{guide02}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{254.88}{48.77}{102.24}{7.48}{plate2}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate3}%
}
\hypertarget{plate26}{}%
\pdfbookmark[4]{V23. Enlarging realizations transfers obstruction energy}{platebm27}%
\KMatlaspage{8}{guide02}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{254.88}{48.77}{102.24}{7.48}{plate2}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate3}%
}
\hypertarget{plate27}{}%
\pdfbookmark[4]{V24. The best image can have many source preimages}{platebm28}%
\KMatlaspage{9}{guide02}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{254.88}{48.77}{102.24}{7.48}{plate2}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate3}%
}
\hypertarget{plate28}{}%
\pdfbookmark[4]{V25. Source ambiguity survives exact and noisy recovery}{platebm29}%
\KMatlaspage{10}{guide02}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{254.88}{48.77}{102.24}{7.48}{plate2}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate3}%
}
\hypertarget{plate29}{}%
\pdfbookmark[4]{V26. The obstruction has its native quotient metric}{platebm30}%
\KMatlaspage{11}{guide02}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{254.88}{48.77}{102.24}{7.48}{plate2}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate3}%
}
\hypertarget{plate30}{}%
\pdfbookmark[4]{V27. Intrinsic classes also handle inconsistent data}{platebm31}%
\KMatlaspage{12}{guide02}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{254.88}{48.77}{102.24}{7.48}{plate2}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate3}%
}
\hypertarget{plate31}{}%
\pdfbookmark[4]{V28. Positive regularization constructs a unique source}{platebm32}%
\KMatlaspage{13}{guide02}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{254.88}{48.77}{102.24}{7.48}{plate2}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate3}%
}
\hypertarget{plate32}{}%
\pdfbookmark[4]{V29. Bias, noise, and kernel ambiguity remain separate}{platebm33}%
\KMatlaspage{14}{guide02}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{254.88}{48.77}{102.24}{7.48}{plate2}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate3}%
}
\hypertarget{plate33}{}%
\pdfbookmark[4]{V30. Strong convergence is different from uniform inversion}{platebm34}%
\KMatlaspage{15}{guide02}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{254.88}{48.77}{102.24}{7.48}{plate2}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate3}%
}
\hypertarget{plate34}{}%
\pdfbookmark[4]{V31. Discrepancy selection uses the observed fitting curve}{platebm35}%
\KMatlaspage{16}{guide02}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{254.88}{48.77}{102.24}{7.48}{plate2}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate3}%
}
\hypertarget{plate35}{}%
\pdfbookmark[4]{V32. Accepted discrepancy gives a direct consistency route}{platebm36}%
\KMatlaspage{17}{guide02}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{254.88}{48.77}{102.24}{7.48}{plate2}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate3}%
}
\hypertarget{plate36}{}%
\pdfbookmark[4]{V33. Inexact solves require two residual budgets}{platebm37}%
\KMatlaspage{18}{guide02}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{254.88}{48.77}{102.24}{7.48}{plate2}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate3}%
}
\hypertarget{plate37}{}%
\pdfbookmark[4]{V34. Vanishing raw residuals can still certify the wrong source}{platebm38}%
\KMatlaspage{1}{guide03}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{254.88}{48.77}{102.24}{7.48}{plate2}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate3}%
}
\hypertarget{plate38}{}%
\pdfbookmark[4]{V35. An uncertain operator inflates the data allowance}{platebm39}%
\KMatlaspage{2}{guide03}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{254.88}{48.77}{102.24}{7.48}{plate2}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate3}%
}
\hypertarget{plate39}{}%
\pdfbookmark[4]{V36. Model residuals need transport to the true operator}{platebm40}%
\KMatlaspage{3}{guide03}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{254.88}{48.77}{102.24}{7.48}{plate2}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate3}%
}
\hypertarget{plate40}{}%
\pdfbookmark[4]{V37. Generalized acceptance generates its own source bound}{platebm41}%
\KMatlaspage{4}{guide03}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{254.88}{48.77}{102.24}{7.48}{plate2}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate3}%
}
\hypertarget{plate41}{}%
\pdfbookmark[4]{V38. Acceptance and parameter feasibility remain separate}{platebm42}%
\KMatlaspage{5}{guide03}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{254.88}{48.77}{102.24}{7.48}{plate2}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate3}%
}
\hypertarget{plate42}{}%
\pdfbookmark[4]{V39. Spanning calibration controls the whole operator}{platebm43}%
\KMatlaspage{6}{guide03}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{254.88}{48.77}{102.24}{7.48}{plate2}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate3}%
}
\hypertarget{plate43}{}%
\pdfbookmark[4]{V40. Approximate frames expose conditioning and unseen directions}{platebm44}%
\KMatlaspage{7}{guide03}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{254.88}{48.77}{102.24}{7.48}{plate2}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate3}%
}
\hypertarget{plate44}{}%
\pdfbookmark[4]{V41. The completed calibration-to-recovery chain}{platebm45}%
\KMatlaspage{8}{guide03}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{254.88}{48.77}{102.24}{7.48}{plate2}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate3}%
}
\hypertarget{plate45}{}%
\pdfbookmark[4]{V42. Evidence and reusable source}{platebm46}%
\KMatlaspage{9}{guide03}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{254.88}{48.77}{102.24}{7.48}{plate2}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate3}%
}
\hypertarget{plate46}{}%
\pdfbookmark[1]{Chapter 4. Projectors and seed rank}{platebm47}%
\KMatlaspage{10}{guide03}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{245.67}{48.77}{120.66}{7.48}{work04}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate47}{}%
\pdfbookmark[2]{V1. What can one seed actually do?}{platebm48}%
\KMatlaspage{11}{guide03}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{245.67}{48.77}{120.66}{7.48}{plate46}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{444.05}{221.74}{33.13}{10.79}{plate49}%
\KMatlaslink{497.87}{221.74}{33.13}{10.79}{plate50}%
}
\hypertarget{plate48}{}%
\pdfbookmark[2]{V2. An atlas of the objects}{platebm49}%
\KMatlaspage{12}{guide03}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{245.67}{48.77}{120.66}{7.48}{plate46}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{180.69}{472.88}{33.33}{10.79}{plate49}%
\KMatlaslink{378.10}{472.88}{33.33}{10.79}{plate53}%
\KMatlaslink{486.04}{472.88}{38.34}{10.79}{plate61}%
\KMatlaslink{68.12}{484.83}{38.23}{10.79}{plate62}%
\KMatlaslink{296.27}{484.83}{38.23}{10.79}{plate64}%
\KMatlaslink{355.25}{484.83}{38.23}{10.79}{plate65}%
\KMatlaslink{122.92}{496.79}{38.11}{8.86}{plate68}%
}
\hypertarget{plate49}{}%
\pdfbookmark[2]{V3. Two chains can stay linked}{platebm50}%
\KMatlaspage{13}{guide03}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{245.67}{48.77}{120.66}{7.48}{plate46}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate50}{}%
\pdfbookmark[2]{V4. A quotient proves two seeds are necessary}{platebm51}%
\KMatlaspage{14}{guide03}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{245.67}{48.77}{120.66}{7.48}{plate46}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{230.45}{134.07}{33.43}{10.79}{plate49}%
}
\hypertarget{plate51}{}%
\pdfbookmark[2]{V5. Relations identify words, not just outputs}{platebm52}%
\KMatlaspage{15}{guide03}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{245.67}{48.77}{120.66}{7.48}{plate46}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate52}{}%
\pdfbookmark[2]{V6. A reached type can still hide a direction}{platebm53}%
\KMatlaspage{16}{guide03}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{245.67}{48.77}{120.66}{7.48}{plate46}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate53}{}%
\pdfbookmark[2]{V7. Exact does not mean orthogonal}{platebm54}%
\KMatlaspage{17}{guide03}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{245.67}{48.77}{120.66}{7.48}{plate46}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate54}{}%
\pdfbookmark[2]{V8. A transfer block has an input and an output}{platebm55}%
\KMatlaspage{18}{guide03}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{245.67}{48.77}{120.66}{7.48}{plate46}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate55}{}%
\pdfbookmark[2]{V9. Two visible routes can cancel exactly}{platebm56}%
\KMatlaspage{1}{guide04}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{245.67}{48.77}{120.66}{7.48}{plate46}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate56}{}%
\pdfbookmark[2]{V10. Which zero patterns survive multiplication?}{platebm57}%
\KMatlaspage{2}{guide04}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{245.67}{48.77}{120.66}{7.48}{plate46}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{84.90}{513.38}{33.49}{10.79}{plate55}%
}
\hypertarget{plate57}{}%
\pdfbookmark[2]{V11. Move the packets with the coordinates}{platebm58}%
\KMatlaspage{3}{guide04}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{245.67}{48.77}{120.66}{7.48}{plate46}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate58}{}%
\pdfbookmark[2]{V12. Shared control and independent control differ}{platebm59}%
\KMatlaspage{4}{guide04}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{245.67}{48.77}{120.66}{7.48}{plate46}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{143.48}{518.46}{38.11}{8.86}{plate60}%
}
\hypertarget{plate59}{}%
\pdfbookmark[2]{V13. How much row space can one seed supply?}{platebm60}%
\KMatlaspage{5}{guide04}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{245.67}{48.77}{120.66}{7.48}{plate46}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate60}{}%
\pdfbookmark[2]{V14. Distinct labels let one polynomial separate chains}{platebm61}%
\KMatlaspage{6}{guide04}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{245.67}{48.77}{120.66}{7.48}{plate46}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{354.29}{507.40}{32.35}{10.79}{plate49}%
}
\hypertarget{plate61}{}%
\pdfbookmark[2]{V15. Walk counts make an endpoint cyclic}{platebm62}%
\KMatlaspage{7}{guide04}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{245.67}{48.77}{120.66}{7.48}{plate46}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate62}{}%
\pdfbookmark[2]{V16. Closing a path changes the seed obstruction}{platebm63}%
\KMatlaspage{8}{guide04}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{245.67}{48.77}{120.66}{7.48}{plate46}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate63}{}%
\pdfbookmark[2]{V17. A relation becomes a packet product rule}{platebm64}%
\KMatlaspage{9}{guide04}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{245.67}{48.77}{120.66}{7.48}{plate46}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate64}{}%
\pdfbookmark[2]{V18. Density is not finite generation of each vector}{platebm65}%
\KMatlaspage{10}{guide04}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{245.67}{48.77}{120.66}{7.48}{plate46}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate65}{}%
\pdfbookmark[2]{V19. Residue packets retain an address carry}{platebm66}%
\KMatlaspage{11}{guide04}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{245.67}{48.77}{120.66}{7.48}{plate46}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate66}{}%
\pdfbookmark[2]{V20. Stop when the subspace stops growing}{platebm67}%
\KMatlaspage{12}{guide04}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{245.67}{48.77}{120.66}{7.48}{plate46}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate67}{}%
\pdfbookmark[2]{V21. Tensor products require every cross term}{platebm68}%
\KMatlaspage{13}{guide04}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{245.67}{48.77}{120.66}{7.48}{plate46}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate68}{}%
\pdfbookmark[2]{V22. What the pictures certify}{platebm69}%
\KMatlaspage{14}{guide04}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{245.67}{48.77}{120.66}{7.48}{plate46}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate69}{}%
\pdfbookmark[1]{Chapter 5. Refinement and weighted transfer}{platebm70}%
\KMatlaspage{15}{guide04}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{226.90}{48.77}{158.21}{7.48}{work05}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate70}{}%
\pdfbookmark[2]{V1. Three kinds of resolution}{platebm71}%
\KMatlaspage{16}{guide04}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{226.90}{48.77}{158.21}{7.48}{plate69}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate71}{}%
\pdfbookmark[2]{V2. An atlas of the refinement layer}{platebm72}%
\KMatlaspage{17}{guide04}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{226.90}{48.77}{158.21}{7.48}{plate69}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{196.17}{408.34}{14.20}{10.79}{plate72}%
\KMatlaslink{247.78}{408.34}{14.20}{10.79}{plate77}%
\KMatlaslink{364.60}{408.34}{19.08}{10.79}{plate89}%
\KMatlaslink{89.78}{420.30}{14.20}{10.79}{plate78}%
\KMatlaslink{142.01}{420.30}{19.08}{10.79}{plate82}%
\KMatlaslink{396.78}{420.30}{19.08}{10.79}{plate83}%
\KMatlaslink{453.90}{420.30}{19.08}{10.79}{plate88}%
}
\hypertarget{plate72}{}%
\pdfbookmark[2]{V3. Follow one coefficient through the tower}{platebm73}%
\KMatlaspage{18}{guide04}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{226.90}{48.77}{158.21}{7.48}{plate69}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate73}{}%
\pdfbookmark[2]{V4. Regrouping is not averaging}{platebm74}%
\KMatlaspage{1}{guide05}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{226.90}{48.77}{158.21}{7.48}{plate69}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate74}{}%
\pdfbookmark[2]{V5. The operator changes coordinates too}{platebm75}%
\KMatlaspage{2}{guide05}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{226.90}{48.77}{158.21}{7.48}{plate69}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate75}{}%
\pdfbookmark[2]{V6. Selectors survive without division}{platebm76}%
\KMatlaspage{3}{guide05}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{226.90}{48.77}{158.21}{7.48}{plate69}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate76}{}%
\pdfbookmark[2]{V7. An explicit Fourier certificate}{platebm77}%
\KMatlaspage{4}{guide05}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{226.90}{48.77}{158.21}{7.48}{plate69}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate77}{}%
\pdfbookmark[2]{V8. One address, two independent residues}{platebm78}%
\KMatlaspage{5}{guide05}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{226.90}{48.77}{158.21}{7.48}{plate69}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate78}{}%
\pdfbookmark[2]{V9. Which words can survive precision five?}{platebm79}%
\KMatlaspage{6}{guide05}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{226.90}{48.77}{158.21}{7.48}{plate69}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate79}{}%
\pdfbookmark[2]{V10. An inverse computed in both orders}{platebm80}%
\KMatlaspage{7}{guide05}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{226.90}{48.77}{158.21}{7.48}{plate69}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate80}{}%
\pdfbookmark[2]{V11. A stopping criterion from the residual}{platebm81}%
\KMatlaspage{8}{guide05}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{226.90}{48.77}{158.21}{7.48}{plate69}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate81}{}%
\pdfbookmark[2]{V12. Walks are not simple paths}{platebm82}%
\KMatlaspage{9}{guide05}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{226.90}{48.77}{158.21}{7.48}{plate69}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate82}{}%
\pdfbookmark[2]{V13. A finite graph produces its denominator}{platebm83}%
\KMatlaspage{10}{guide05}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{226.90}{48.77}{158.21}{7.48}{plate69}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate83}{}%
\pdfbookmark[2]{V14. Separate before dividing}{platebm84}%
\KMatlaspage{11}{guide05}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{226.90}{48.77}{158.21}{7.48}{plate69}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate84}{}%
\pdfbookmark[2]{V15. Where the dyadic digit is lost}{platebm85}%
\KMatlaspage{12}{guide05}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{226.90}{48.77}{158.21}{7.48}{plate69}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate85}{}%
\pdfbookmark[2]{V16. One extra digit is genuinely necessary}{platebm86}%
\KMatlaspage{13}{guide05}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{226.90}{48.77}{158.21}{7.48}{plate69}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate86}{}%
\pdfbookmark[2]{V17. See every Smith fiber modulo eight}{platebm87}%
\KMatlaspage{14}{guide05}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{226.90}{48.77}{158.21}{7.48}{plate69}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate87}{}%
\pdfbookmark[2]{V18. Transport the whole solution fiber}{platebm88}%
\KMatlaspage{15}{guide05}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{226.90}{48.77}{158.21}{7.48}{plate69}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate88}{}%
\pdfbookmark[2]{V19. Precision exposes directional freedom}{platebm89}%
\KMatlaspage{16}{guide05}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{226.90}{48.77}{158.21}{7.48}{plate69}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate89}{}%
\pdfbookmark[2]{V20. Filter first or split first: same output}{platebm90}%
\KMatlaspage{17}{guide05}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{226.90}{48.77}{158.21}{7.48}{plate69}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate90}{}%
\pdfbookmark[2]{V21. Two Smith constructions, different roles}{platebm91}%
\KMatlaspage{18}{guide05}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{226.90}{48.77}{158.21}{7.48}{plate69}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate91}{}%
\pdfbookmark[2]{V22. A small defect can grow under powers}{platebm92}%
\KMatlaspage{1}{guide06}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{226.90}{48.77}{158.21}{7.48}{plate69}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate92}{}%
\pdfbookmark[2]{V23. Resolvents amplify errors near poles}{platebm93}%
\KMatlaspage{2}{guide06}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{226.90}{48.77}{158.21}{7.48}{plate69}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate93}{}%
\pdfbookmark[2]{V24. Read the certificates with the pictures}{platebm94}%
\KMatlaspage{3}{guide06}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{226.90}{48.77}{158.21}{7.48}{plate69}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate94}{}%
\pdfbookmark[1]{Chapter 6. Transfer and obstructions}{platebm95}%
\KMatlaspage{4}{guide06}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{243.44}{48.77}{125.12}{7.48}{work06}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate95}{}%
\pdfbookmark[2]{V1. Three objects, three different questions}{platebm96}%
\KMatlaspage{5}{guide06}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{243.44}{48.77}{125.12}{7.48}{plate94}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate96}{}%
\pdfbookmark[2]{V2. An atlas of the objects}{platebm97}%
\KMatlaspage{6}{guide06}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{243.44}{48.77}{125.12}{7.48}{plate94}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{447.13}{169.39}{21.19}{12.95}{plate97}%
\KMatlaslink{480.67}{169.39}{21.19}{12.95}{plate98}%
\KMatlaslink{447.13}{191.31}{21.19}{12.95}{plate97}%
\KMatlaslink{447.13}{202.27}{21.19}{12.95}{plate98}%
\KMatlaslink{480.67}{202.27}{21.19}{12.95}{plate99}%
\KMatlaslink{447.13}{213.22}{21.19}{12.95}{plate98}%
\KMatlaslink{480.67}{213.22}{21.19}{12.95}{plate101}%
\KMatlaslink{447.13}{224.18}{21.19}{12.95}{plate103}%
\KMatlaslink{447.13}{235.14}{25.80}{12.95}{plate104}%
\KMatlaslink{447.13}{257.06}{21.19}{12.95}{plate103}%
\KMatlaslink{480.67}{257.06}{25.80}{12.95}{plate104}%
\KMatlaslink{447.13}{278.98}{25.80}{12.95}{plate105}%
\KMatlaslink{485.27}{278.98}{25.80}{12.95}{plate106}%
\KMatlaslink{447.13}{300.90}{25.80}{12.95}{plate106}%
\KMatlaslink{447.13}{322.81}{25.80}{12.95}{plate107}%
\KMatlaslink{447.13}{333.77}{25.80}{12.95}{plate108}%
\KMatlaslink{485.27}{333.77}{25.80}{12.95}{plate109}%
\KMatlaslink{447.13}{344.73}{25.80}{12.95}{plate110}%
\KMatlaslink{485.27}{344.73}{25.80}{12.95}{plate112}%
\KMatlaslink{447.13}{355.69}{25.80}{12.95}{plate113}%
\KMatlaslink{447.13}{366.65}{25.80}{12.95}{plate114}%
}
\hypertarget{plate97}{}%
\pdfbookmark[2]{V3. Read the product in execution order}{platebm98}%
\KMatlaspage{7}{guide06}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{243.44}{48.77}{125.12}{7.48}{plate94}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate98}{}%
\pdfbookmark[2]{V4. All sixteen words, only five walks}{platebm99}%
\KMatlaspage{8}{guide06}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{243.44}{48.77}{125.12}{7.48}{plate94}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate99}{}%
\pdfbookmark[2]{V5. Coefficients need not commute}{platebm100}%
\KMatlaspage{9}{guide06}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{243.44}{48.77}{125.12}{7.48}{plate94}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate100}{}%
\pdfbookmark[2]{V6. A reachable packet can receive zero}{platebm101}%
\KMatlaspage{10}{guide06}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{243.44}{48.77}{125.12}{7.48}{plate94}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate101}{}%
\pdfbookmark[2]{V7. Reachability is only an upper bound}{platebm102}%
\KMatlaspage{11}{guide06}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{243.44}{48.77}{125.12}{7.48}{plate94}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate102}{}%
\pdfbookmark[2]{V8. Paths through changing packet lists}{platebm103}%
\KMatlaspage{12}{guide06}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{243.44}{48.77}{125.12}{7.48}{plate94}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate103}{}%
\pdfbookmark[2]{V9. One vector, three exact frames}{platebm104}%
\KMatlaspage{13}{guide06}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{243.44}{48.77}{125.12}{7.48}{plate94}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate104}{}%
\pdfbookmark[2]{V10. Nonlinear charts still cancel exactly}{platebm105}%
\KMatlaspage{14}{guide06}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{243.44}{48.77}{125.12}{7.48}{plate94}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate105}{}%
\pdfbookmark[2]{V11. Reversibility is a real hypothesis}{platebm106}%
\KMatlaspage{15}{guide06}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{243.44}{48.77}{125.12}{7.48}{plate94}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate106}{}%
\pdfbookmark[2]{V12. Measure the mismatch at its base}{platebm107}%
\KMatlaspage{16}{guide06}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{243.44}{48.77}{125.12}{7.48}{plate94}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate107}{}%
\pdfbookmark[2]{V13. The identity can hide in the spectrum}{platebm108}%
\KMatlaspage{17}{guide06}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{243.44}{48.77}{125.12}{7.48}{plate94}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate108}{}%
\pdfbookmark[2]{V14. Gauge changes the picture, not flatness}{platebm109}%
\KMatlaspage{18}{guide06}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{243.44}{48.77}{125.12}{7.48}{plate94}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate109}{}%
\pdfbookmark[2]{V15. Flat is not the same as calibrated}{platebm110}%
\KMatlaspage{1}{guide07}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{243.44}{48.77}{125.12}{7.48}{plate94}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate110}{}%
\pdfbookmark[2]{V16. Resolve the entire obstruction}{platebm111}%
\KMatlaspage{2}{guide07}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{243.44}{48.77}{125.12}{7.48}{plate94}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate111}{}%
\pdfbookmark[2]{V17. Why diagonal checks are insufficient}{platebm112}%
\KMatlaspage{3}{guide07}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{243.44}{48.77}{125.12}{7.48}{plate94}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate112}{}%
\pdfbookmark[2]{V18. A gauge can move every packet label}{platebm113}%
\KMatlaspage{4}{guide07}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{243.44}{48.77}{125.12}{7.48}{plate94}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate113}{}%
\pdfbookmark[2]{V19. An obstruction rejects one candidate}{platebm114}%
\KMatlaspage{5}{guide07}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{243.44}{48.77}{125.12}{7.48}{plate94}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate114}{}%
\pdfbookmark[2]{V20. A tree reads its named leaves}{platebm115}%
\KMatlaspage{6}{guide07}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{243.44}{48.77}{125.12}{7.48}{plate94}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate115}{}%
\pdfbookmark[2]{V21. Where a nonlinear defect can enter}{platebm116}%
\KMatlaspage{7}{guide07}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{243.44}{48.77}{125.12}{7.48}{plate94}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate116}{}%
\pdfbookmark[2]{V22. Mixed terms are not optional}{platebm117}%
\KMatlaspage{8}{guide07}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{243.44}{48.77}{125.12}{7.48}{plate94}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate117}{}%
\pdfbookmark[2]{V23. From loop data to a packet witness}{platebm118}%
\KMatlaspage{9}{guide07}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{243.44}{48.77}{125.12}{7.48}{plate94}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate118}{}%
\pdfbookmark[2]{V24. Scope of the examples}{platebm119}%
\KMatlaspage{10}{guide07}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{243.44}{48.77}{125.12}{7.48}{plate94}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate119}{}%
\pdfbookmark[1]{Chapter 7. Cyclic analytic functions}{platebm120}%
\KMatlaspage{11}{guide07}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{245.57}{48.77}{120.87}{7.48}{work07}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate120}{}%
\pdfbookmark[2]{V1. A coefficient can become zero data}{platebm121}%
\KMatlaspage{12}{guide07}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{245.57}{48.77}{120.87}{7.48}{plate119}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{163.60}{448.76}{22.75}{12.30}{plate122}%
\KMatlaslink{199.85}{448.76}{27.73}{12.30}{plate135}%
\KMatlaslink{163.60}{472.67}{27.37}{13.95}{plate136}%
\KMatlaslink{204.32}{472.67}{27.37}{13.95}{plate143}%
\KMatlaslink{163.60}{484.63}{27.73}{12.30}{plate144}%
}
\hypertarget{plate121}{}%
\pdfbookmark[2]{V2. Two variables, several normalizations}{platebm122}%
\KMatlaspage{13}{guide07}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{245.57}{48.77}{120.87}{7.48}{plate119}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate122}{}%
\pdfbookmark[2]{V3. A root filter is an exact vote}{platebm123}%
\KMatlaspage{14}{guide07}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{245.57}{48.77}{120.87}{7.48}{plate119}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate123}{}%
\pdfbookmark[2]{V4. Products mix the residue lanes}{platebm124}%
\KMatlaspage{15}{guide07}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{245.57}{48.77}{120.87}{7.48}{plate119}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate124}{}%
\pdfbookmark[2]{V5. One signed edge determines the cycle}{platebm125}%
\KMatlaspage{16}{guide07}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{245.57}{48.77}{120.87}{7.48}{plate119}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate125}{}%
\pdfbookmark[2]{V6. Addition is quotient multiplication}{platebm126}%
\KMatlaspage{17}{guide07}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{245.57}{48.77}{120.87}{7.48}{plate119}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate126}{}%
\pdfbookmark[2]{V7. Why a hypergeometric name appears}{platebm127}%
\KMatlaspage{18}{guide07}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{245.57}{48.77}{120.87}{7.48}{plate119}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate127}{}%
\pdfbookmark[2]{V8. Four zeros become one orbit zero}{platebm128}%
\KMatlaspage{1}{guide08}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{245.57}{48.77}{120.87}{7.48}{plate119}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate128}{}%
\pdfbookmark[2]{V9. A reciprocal is a triangular solve}{platebm129}%
\KMatlaspage{2}{guide08}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{245.57}{48.77}{120.87}{7.48}{plate119}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate129}{}%
\pdfbookmark[2]{V10. The reciprocal order is a polynomial}{platebm130}%
\KMatlaspage{3}{guide08}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{245.57}{48.77}{120.87}{7.48}{plate119}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate130}{}%
\pdfbookmark[2]{V11. Two recurrences reach the same answer}{platebm131}%
\KMatlaspage{4}{guide08}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{245.57}{48.77}{120.87}{7.48}{plate119}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate131}{}%
\pdfbookmark[2]{V12. Compress the ODE into a tangent}{platebm132}%
\KMatlaspage{5}{guide08}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{245.57}{48.77}{120.87}{7.48}{plate119}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate132}{}%
\pdfbookmark[2]{V13. A complex power needs a domain}{platebm133}%
\KMatlaspage{6}{guide08}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{245.57}{48.77}{120.87}{7.48}{plate119}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate133}{}%
\pdfbookmark[2]{V14. Three similar reciprocals differ}{platebm134}%
\KMatlaspage{7}{guide08}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{245.57}{48.77}{120.87}{7.48}{plate119}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate134}{}%
\pdfbookmark[2]{V15. An infinite symbol acts finitely}{platebm135}%
\KMatlaspage{8}{guide08}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{245.57}{48.77}{120.87}{7.48}{plate119}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate135}{}%
\pdfbookmark[2]{V16. Scale and order enter differently}{platebm136}%
\KMatlaspage{9}{guide08}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{245.57}{48.77}{120.87}{7.48}{plate119}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate136}{}%
\pdfbookmark[2]{V17. Growth comes from a polygon}{platebm137}%
\KMatlaspage{10}{guide08}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{245.57}{48.77}{120.87}{7.48}{plate119}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate137}{}%
\pdfbookmark[2]{V18. Two large terms nearly cancel}{platebm138}%
\KMatlaspage{11}{guide08}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{245.57}{48.77}{120.87}{7.48}{plate119}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate138}{}%
\pdfbookmark[2]{V19. A root estimate becomes a certificate}{platebm139}%
\KMatlaspage{12}{guide08}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{245.57}{48.77}{120.87}{7.48}{plate119}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate139}{}%
\pdfbookmark[2]{V20. Counting changes under the power map}{platebm140}%
\KMatlaspage{13}{guide08}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{245.57}{48.77}{120.87}{7.48}{plate119}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate140}{}%
\pdfbookmark[2]{V21. A product and an operator share zeros}{platebm141}%
\KMatlaspage{14}{guide08}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{245.57}{48.77}{120.87}{7.48}{plate119}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate141}{}%
\pdfbookmark[2]{V22. Finite coefficients give infinite moments}{platebm142}%
\KMatlaspage{15}{guide08}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{245.57}{48.77}{120.87}{7.48}{plate119}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate142}{}%
\pdfbookmark[2]{V23. Nearest poles set coefficient growth}{platebm143}%
\KMatlaspage{16}{guide08}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{245.57}{48.77}{120.87}{7.48}{plate119}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate143}{}%
\pdfbookmark[2]{V24. Convergence is not continuation}{platebm144}%
\KMatlaspage{17}{guide08}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{245.57}{48.77}{120.87}{7.48}{plate119}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate144}{}%
\pdfbookmark[2]{V25. One closed calculation: the number 69}{platebm145}%
\KMatlaspage{18}{guide08}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{245.57}{48.77}{120.87}{7.48}{plate119}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate145}{}%
\pdfbookmark[2]{V26. Scope of the zero estimates}{platebm146}%
\KMatlaspage{1}{guide09}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{245.57}{48.77}{120.87}{7.48}{plate119}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate146}{}%
\pdfbookmark[1]{Chapter 8. Semigroups and memory}{platebm147}%
\pdfbookmark[2]{V1. Three ways to reduce a model}{platebm148}%
\KMatlaspage{2}{guide09}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{250.89}{48.77}{110.22}{7.48}{work08}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{79.89}{379.26}{16.80}{9.03}{plate167}%
\KMatlaslink{505.02}{516.21}{13.51}{12.95}{plate149}%
\KMatlaslink{521.15}{516.21}{13.51}{12.95}{plate151}%
\KMatlaslink{505.02}{527.17}{13.51}{12.95}{plate154}%
\KMatlaslink{521.15}{527.17}{18.12}{12.95}{plate158}%
\KMatlaslink{505.02}{538.13}{18.12}{12.95}{plate160}%
\KMatlaslink{525.76}{538.13}{18.12}{12.95}{plate162}%
\KMatlaslink{505.02}{549.09}{18.12}{12.95}{plate166}%
\KMatlaslink{525.76}{549.09}{18.12}{12.95}{plate170}%
}
\hypertarget{plate147}{}%
\pdfbookmark[2]{V2. A dictionary with orientations}{platebm149}%
\KMatlaspage{3}{guide09}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{250.89}{48.77}{110.22}{7.48}{plate146}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate148}{}%
\pdfbookmark[2]{V3. A clock generated by one matrix}{platebm150}%
\KMatlaspage{4}{guide09}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{250.89}{48.77}{110.22}{7.48}{plate146}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{469.90}{569.73}{20.19}{11.23}{plate167}%
}
\hypertarget{plate149}{}%
\pdfbookmark[2]{V4. One evolution, two packet choices}{platebm151}%
\KMatlaspage{5}{guide09}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{250.89}{48.77}{110.22}{7.48}{plate146}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate150}{}%
\pdfbookmark[2]{V5. When two states are truly equivalent}{platebm152}%
\KMatlaspage{6}{guide09}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{250.89}{48.77}{110.22}{7.48}{plate146}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{82.65}{622.25}{20.30}{11.23}{plate155}%
}
\hypertarget{plate151}{}%
\pdfbookmark[2]{V6. A broken lump and its error budget}{platebm153}%
\KMatlaspage{7}{guide09}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{250.89}{48.77}{110.22}{7.48}{plate146}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate152}{}%
\pdfbookmark[2]{V7. Averaging is not summing}{platebm154}%
\KMatlaspage{8}{guide09}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{250.89}{48.77}{110.22}{7.48}{plate146}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate153}{}%
\pdfbookmark[2]{V8. Where the variance goes}{platebm155}%
\KMatlaspage{9}{guide09}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{250.89}{48.77}{110.22}{7.48}{plate146}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{257.02}{140.25}{15.15}{11.29}{plate152}%
}
\hypertarget{plate154}{}%
\pdfbookmark[2]{V9. Evidence changes shape and mass}{platebm156}%
\KMatlaspage{10}{guide09}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{250.89}{48.77}{110.22}{7.48}{plate146}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate155}{}%
\pdfbookmark[2]{V10. Two priors that fool the coarse model}{platebm157}%
\KMatlaspage{11}{guide09}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{250.89}{48.77}{110.22}{7.48}{plate146}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate156}{}%
\pdfbookmark[2]{V11. The exact information-loss vector}{platebm158}%
\KMatlaspage{12}{guide09}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{250.89}{48.77}{110.22}{7.48}{plate146}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate157}{}%
\pdfbookmark[2]{V12. A nonlinear semigroup of odds}{platebm159}%
\KMatlaspage{13}{guide09}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{250.89}{48.77}{110.22}{7.48}{plate146}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate158}{}%
\pdfbookmark[2]{V13. Prediction and observation do not commute}{platebm160}%
\KMatlaspage{14}{guide09}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{250.89}{48.77}{110.22}{7.48}{plate146}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{238.47}{139.66}{15.33}{12.45}{plate147}%
\KMatlaslink{82.65}{533.95}{20.30}{11.23}{plate171}%
\KMatlaslink{449.75}{550.49}{19.93}{11.23}{plate165}%
}
\hypertarget{plate159}{}%
\pdfbookmark[2]{V14. Conjugacy tracks exponents}{platebm161}%
\KMatlaspage{15}{guide09}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{250.89}{48.77}{110.22}{7.48}{plate146}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate160}{}%
\pdfbookmark[2]{V15. The modes stay; their clocks change}{platebm162}%
\KMatlaspage{16}{guide09}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{250.89}{48.77}{110.22}{7.48}{plate146}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{250.64}{140.30}{14.86}{11.23}{plate149}%
}
\hypertarget{plate161}{}%
\pdfbookmark[2]{V16. A gap changes the error scale}{platebm163}%
\KMatlaspage{17}{guide09}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{250.89}{48.77}{110.22}{7.48}{plate146}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{95.09}{565.18}{19.93}{13.12}{plate172}%
}
\hypertarget{plate162}{}%
\pdfbookmark[2]{V17. A random diffusion clock}{platebm164}%
\KMatlaspage{18}{guide09}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{250.89}{48.77}{110.22}{7.48}{plate146}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate163}{}%
\pdfbookmark[2]{V18. A Green kernel is an inverse with units}{platebm165}%
\KMatlaspage{1}{guide10}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{250.89}{48.77}{110.22}{7.48}{plate146}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate164}{}%
\pdfbookmark[2]{V19. Convergence with a nonzero exact error}{platebm166}%
\KMatlaspage{2}{guide10}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{250.89}{48.77}{110.22}{7.48}{plate146}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate165}{}%
\pdfbookmark[2]{V20. Eight paths, one weighted expectation}{platebm167}%
\KMatlaspage{3}{guide10}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{250.89}{48.77}{110.22}{7.48}{plate146}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate166}{}%
\pdfbookmark[2]{V21. Elimination makes a frequency-dependent term}{platebm168}%
\KMatlaspage{4}{guide10}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{250.89}{48.77}{110.22}{7.48}{plate146}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{215.04}{140.30}{15.07}{11.23}{plate148}%
}
\hypertarget{plate167}{}%
\pdfbookmark[2]{V22. Hidden state returns as memory}{platebm169}%
\KMatlaspage{5}{guide10}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{250.89}{48.77}{110.22}{7.48}{plate146}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{469.25}{594.99}{20.30}{12.36}{plate166}%
}
\hypertarget{plate168}{}%
\pdfbookmark[2]{V23. A repeated pole remembers a Jordan chain}{platebm170}%
\KMatlaspage{6}{guide10}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{250.89}{48.77}{110.22}{7.48}{plate146}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate169}{}%
\pdfbookmark[2]{V24. A zero initial hazard can still lead to certain exit}{platebm171}%
\KMatlaspage{7}{guide10}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{250.89}{48.77}{110.22}{7.48}{plate146}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate170}{}%
\pdfbookmark[2]{V25. Naturality also transports derivatives}{platebm172}%
\KMatlaspage{8}{guide10}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{250.89}{48.77}{110.22}{7.48}{plate146}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{379.98}{609.78}{20.23}{12.54}{plate168}%
}
\hypertarget{plate171}{}%
\pdfbookmark[2]{V26. One complete coarse filter}{platebm173}%
\KMatlaspage{9}{guide10}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{250.89}{48.77}{110.22}{7.48}{plate146}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{323.93}{140.30}{15.28}{11.23}{plate150}%
\KMatlaslink{492.34}{592.44}{20.30}{11.23}{plate155}%
}
\hypertarget{plate172}{}%
\pdfbookmark[2]{V27. Small at each level is not summable across levels}{platebm174}%
\KMatlaspage{10}{guide10}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{250.89}{48.77}{110.22}{7.48}{plate146}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{344.69}{498.23}{19.93}{11.23}{plate161}%
}
\hypertarget{plate173}{}%
\pdfbookmark[2]{V28. Scope of the finite calculations}{platebm175}%
\KMatlaspage{11}{guide10}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{250.89}{48.77}{110.22}{7.48}{plate146}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate174}{}%
\pdfbookmark[2]{V29. Acyclic paths stop after finitely many transfers}{platebm176}%
\KMatlaspage{12}{guide10}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{250.89}{48.77}{110.22}{7.48}{plate146}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate175}{}%
\pdfbookmark[2]{V30. Convergence does not close the dynamics}{platebm177}%
\KMatlaspage{13}{guide10}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{250.89}{48.77}{110.22}{7.48}{plate146}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate176}{}%
\pdfbookmark[2]{V31. A tail bound states what refinement buys}{platebm178}%
\KMatlaspage{14}{guide10}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{250.89}{48.77}{110.22}{7.48}{plate146}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate177}{}%
\pdfbookmark[2]{V32. The obstruction lives in the forgotten directions}{platebm179}%
\KMatlaspage{15}{guide10}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{250.89}{48.77}{110.22}{7.48}{plate146}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate178}{}%
\pdfbookmark[2]{V33. Gaussian packets have separate clocks}{platebm180}%
\KMatlaspage{16}{guide10}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{250.89}{48.77}{110.22}{7.48}{plate146}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate179}{}%
\pdfbookmark[2]{V34. Several observations determine one sufficient partition}{platebm181}%
\KMatlaspage{17}{guide10}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{250.89}{48.77}{110.22}{7.48}{plate146}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate180}{}%
\pdfbookmark[2]{V35. Information loss has an exact location}{platebm182}%
\KMatlaspage{18}{guide10}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{250.89}{48.77}{110.22}{7.48}{plate146}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate181}{}%
\pdfbookmark[2]{V36. The score rises because it has variance}{platebm183}%
\KMatlaspage{1}{guide11}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{250.89}{48.77}{110.22}{7.48}{plate146}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate182}{}%
\pdfbookmark[2]{V37. Keep blocks by their certified contribution}{platebm184}%
\KMatlaspage{2}{guide11}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{250.89}{48.77}{110.22}{7.48}{plate146}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate183}{}%
\pdfbookmark[2]{V38. A kernel certificate becomes a trajectory certificate}{platebm185}%
\KMatlaspage{3}{guide11}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{250.89}{48.77}{110.22}{7.48}{plate146}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate184}{}%
\pdfbookmark[2]{V39. Two auxiliary states realize a repeated pole}{platebm186}%
\KMatlaspage{4}{guide11}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{250.89}{48.77}{110.22}{7.48}{plate146}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate185}{}%
\pdfbookmark[2]{V40. Survivors have a different mixture of causes}{platebm187}%
\KMatlaspage{5}{guide11}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{250.89}{48.77}{110.22}{7.48}{plate146}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate186}{}%
\pdfbookmark[2]{V41. An operator substitution transports the defect too}{platebm188}%
\KMatlaspage{6}{guide11}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{250.89}{48.77}{110.22}{7.48}{plate146}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate187}{}%
\pdfbookmark[2]{V42. From finite examples to analytic identities}{platebm189}%
\KMatlaspage{7}{guide11}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{250.89}{48.77}{110.22}{7.48}{plate146}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate188}{}%
\pdfbookmark[1]{Chapter 9. Gaussian quadratic forms}{platebm190}%
\KMatlaspage{8}{guide11}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{246.20}{48.77}{119.60}{8.63}{work09}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate189}{}%
\pdfbookmark[2]{Study 01. Factor and law}{platebm191}%
\KMatlaspage{9}{guide11}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{246.20}{48.77}{119.60}{8.63}{plate188}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate190}{}%
\pdfbookmark[2]{Study 02. Storage partition}{platebm192}%
\KMatlaspage{10}{guide11}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{246.20}{48.77}{119.60}{8.63}{plate188}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate191}{}%
\pdfbookmark[2]{Study 03. Algebraic sizing}{platebm193}%
\KMatlaspage{11}{guide11}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{246.20}{48.77}{119.60}{8.63}{plate188}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate192}{}%
\pdfbookmark[2]{Study 04. Weighted-feature specialization}{platebm194}%
\KMatlaspage{12}{guide11}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{246.20}{48.77}{119.60}{8.63}{plate188}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate193}{}%
\pdfbookmark[2]{Study 05. Structural locality}{platebm195}%
\KMatlaspage{13}{guide11}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{246.20}{48.77}{119.60}{8.63}{plate188}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate194}{}%
\pdfbookmark[2]{Study 06. Approximate locality}{platebm196}%
\KMatlaspage{14}{guide11}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{246.20}{48.77}{119.60}{8.63}{plate188}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate195}{}%
\pdfbookmark[2]{Study 07. Core and residual}{platebm197}%
\KMatlaspage{15}{guide11}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{246.20}{48.77}{119.60}{8.63}{plate188}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate196}{}%
\pdfbookmark[2]{Study 08. Exact completion}{platebm198}%
\KMatlaspage{16}{guide11}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{246.20}{48.77}{119.60}{8.63}{plate188}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate197}{}%
\pdfbookmark[2]{Study 09. Probability reweighting}{platebm199}%
\KMatlaspage{17}{guide11}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{246.20}{48.77}{119.60}{8.63}{plate188}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate198}{}%
\pdfbookmark[2]{Study 10. Local transform representation}{platebm200}%
\KMatlaspage{18}{guide11}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{246.20}{48.77}{119.60}{8.63}{plate188}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate199}{}%
\pdfbookmark[2]{Study 11. Grid-dependent compilation}{platebm201}%
\KMatlaspage{1}{guide12}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{246.20}{48.77}{119.60}{8.63}{plate188}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate200}{}%
\pdfbookmark[2]{Study 12. Finite-window transform}{platebm202}%
\KMatlaspage{2}{guide12}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{246.20}{48.77}{119.60}{8.63}{plate188}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate201}{}%
\pdfbookmark[2]{Study 13. Omitted Fourier modes}{platebm203}%
\KMatlaspage{3}{guide12}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{246.20}{48.77}{119.60}{8.63}{plate188}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate202}{}%
\pdfbookmark[2]{Study 14. Analytic and arithmetic budgets}{platebm204}%
\KMatlaspage{4}{guide12}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{246.20}{48.77}{119.60}{8.63}{plate188}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate203}{}%
\pdfbookmark[2]{Study 15. Requested accuracy}{platebm205}%
\KMatlaspage{5}{guide12}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{246.20}{48.77}{119.60}{8.63}{plate188}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate204}{}%
\pdfbookmark[2]{Study 16. Independent control family}{platebm206}%
\KMatlaspage{6}{guide12}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{246.20}{48.77}{119.60}{8.63}{plate188}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate205}{}%
\pdfbookmark[2]{Study 17. From an input matrix to a probability interval}{platebm207}%
\KMatlaspage{7}{guide12}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{246.20}{48.77}{119.60}{8.63}{plate188}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
}
\hypertarget{plate206}{}%
\pdfbookmark[1]{Chapter 25. Deformation forests}{platebm208}%
\KMatlaspage{8}{guide12}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{254.21}{48.77}{103.57}{7.48}{work25}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{67.76}{207.99}{169.26}{9.91}{plate207}%
\KMatlaslink{67.76}{219.49}{121.39}{9.91}{plate208}%
\KMatlaslink{67.76}{231.00}{177.95}{9.91}{plate209}%
\KMatlaslink{67.76}{242.51}{166.49}{9.91}{plate210}%
\KMatlaslink{67.76}{254.02}{192.63}{9.91}{plate211}%
\KMatlaslink{67.76}{265.52}{123.44}{9.91}{plate212}%
\KMatlaslink{67.76}{277.03}{170.53}{9.91}{plate213}%
\KMatlaslink{67.76}{288.54}{178.76}{9.91}{plate214}%
\KMatlaslink{67.76}{300.04}{169.18}{9.91}{plate215}%
\KMatlaslink{67.76}{311.55}{168.68}{9.91}{plate216}%
\KMatlaslink{67.76}{325.07}{169.02}{9.91}{plate217}%
\KMatlaslink{67.76}{336.58}{191.24}{9.91}{plate218}%
\KMatlaslink{67.76}{348.08}{184.45}{9.91}{plate219}%
\KMatlaslink{67.76}{359.59}{186.51}{9.91}{plate220}%
\KMatlaslink{67.76}{371.10}{190.83}{9.91}{plate221}%
\KMatlaslink{67.76}{382.60}{162.14}{9.91}{plate222}%
\KMatlaslink{67.76}{394.11}{156.17}{9.91}{plate223}%
\KMatlaslink{67.76}{405.62}{187.83}{9.91}{plate224}%
\KMatlaslink{67.76}{417.12}{145.76}{9.91}{plate225}%
\KMatlaslink{67.76}{428.63}{169.28}{8.17}{plate226}%
\KMatlaslink{67.76}{442.15}{181.59}{9.91}{plate227}%
\KMatlaslink{67.76}{453.66}{178.93}{9.91}{plate228}%
\KMatlaslink{67.76}{465.17}{157.63}{8.17}{plate229}%
\KMatlaslink{67.76}{476.67}{217.66}{9.91}{plate230}%
\KMatlaslink{67.76}{488.18}{197.46}{9.91}{plate231}%
\KMatlaslink{67.76}{499.69}{191.27}{9.91}{plate232}%
\KMatlaslink{67.76}{511.19}{215.10}{9.91}{plate233}%
\KMatlaslink{67.76}{522.70}{218.07}{9.91}{plate234}%
\KMatlaslink{67.76}{534.21}{200.52}{9.91}{plate235}%
\KMatlaslink{67.76}{545.71}{179.89}{9.91}{plate236}%
}
\hypertarget{plate207}{}%
\pdfbookmark[2]{V1. One root is not the whole problem}{platebm209}%
\KMatlaspage{9}{guide12}{%
\KMatlaslink{68.12}{72.99}{119.75}{8.17}{plate206}%
\KMatlaslink{462.06}{72.99}{81.82}{8.17}{plate206}%
\KMatlaslink{248.41}{449.57}{14.20}{10.79}{plate209}%
\KMatlaslink{265.50}{449.57}{19.08}{10.79}{plate217}%
\KMatlaslink{96.70}{461.52}{19.74}{10.79}{plate218}%
\KMatlaslink{119.52}{461.52}{19.74}{10.79}{plate226}%
\KMatlaslink{454.08}{461.52}{19.74}{10.79}{plate227}%
\KMatlaslink{476.90}{461.52}{19.74}{10.79}{plate235}%
\KMatlaslink{68.12}{714.63}{48.55}{8.17}{plate206}%
\KMatlaslink{295.79}{714.63}{20.42}{8.17}{plate1}%
\KMatlaslink{490.59}{714.63}{53.28}{8.17}{plate208}%
}
\hypertarget{plate208}{}%
\pdfbookmark[2]{V2. An atlas of the objects}{platebm210}%
\KMatlaspage{10}{guide12}{%
\KMatlaslink{68.12}{72.99}{119.75}{8.17}{plate206}%
\KMatlaslink{462.06}{72.99}{81.82}{8.17}{plate206}%
\KMatlaslink{68.12}{714.63}{70.75}{8.17}{plate207}%
\KMatlaslink{295.79}{714.63}{20.42}{8.17}{plate1}%
\KMatlaslink{490.59}{714.63}{53.28}{8.17}{plate209}%
}
\hypertarget{plate209}{}%
\pdfbookmark[2]{V3. Higher digits cannot change the root}{platebm211}%
\KMatlaspage{11}{guide12}{%
\KMatlaslink{68.12}{72.99}{119.75}{8.17}{plate206}%
\KMatlaslink{462.06}{72.99}{81.82}{8.17}{plate206}%
\KMatlaslink{68.12}{714.63}{70.75}{8.17}{plate208}%
\KMatlaslink{295.79}{714.63}{20.42}{8.17}{plate1}%
\KMatlaslink{490.59}{714.63}{53.28}{8.17}{plate210}%
}
\hypertarget{plate210}{}%
\pdfbookmark[2]{V4. A branch fixes digits permanently}{platebm212}%
\KMatlaspage{12}{guide12}{%
\KMatlaslink{68.12}{72.99}{119.75}{8.17}{plate206}%
\KMatlaslink{462.06}{72.99}{81.82}{8.17}{plate206}%
\KMatlaslink{68.12}{714.63}{70.75}{8.17}{plate209}%
\KMatlaslink{295.79}{714.63}{20.42}{8.17}{plate1}%
\KMatlaslink{490.59}{714.63}{53.28}{8.17}{plate211}%
}
\hypertarget{plate211}{}%
\pdfbookmark[2]{V5. A smooth chart has independent choices}{platebm213}%
\KMatlaspage{13}{guide12}{%
\KMatlaslink{68.12}{72.99}{119.75}{8.17}{plate206}%
\KMatlaslink{462.06}{72.99}{81.82}{8.17}{plate206}%
\KMatlaslink{68.12}{714.63}{70.75}{8.17}{plate210}%
\KMatlaslink{295.79}{714.63}{20.42}{8.17}{plate1}%
\KMatlaslink{490.59}{714.63}{53.28}{8.17}{plate212}%
}
\hypertarget{plate212}{}%
\pdfbookmark[2]{V6. Weights delay visibility}{platebm214}%
\KMatlaspage{14}{guide12}{%
\KMatlaslink{68.12}{72.99}{119.75}{8.17}{plate206}%
\KMatlaslink{462.06}{72.99}{81.82}{8.17}{plate206}%
\KMatlaslink{68.12}{714.63}{70.75}{8.17}{plate211}%
\KMatlaslink{295.79}{714.63}{20.42}{8.17}{plate1}%
\KMatlaslink{490.59}{714.63}{53.28}{8.17}{plate213}%
}
\hypertarget{plate213}{}%
\pdfbookmark[2]{V7. Many approximate roots, one limit}{platebm215}%
\KMatlaspage{15}{guide12}{%
\KMatlaslink{68.12}{72.99}{119.75}{8.17}{plate206}%
\KMatlaslink{462.06}{72.99}{81.82}{8.17}{plate206}%
\KMatlaslink{68.12}{714.63}{70.75}{8.17}{plate212}%
\KMatlaslink{295.79}{714.63}{20.42}{8.17}{plate1}%
\KMatlaslink{490.59}{714.63}{53.28}{8.17}{plate214}%
}
\hypertarget{plate214}{}%
\pdfbookmark[2]{V8. One equation, several local outcomes}{platebm216}%
\KMatlaspage{16}{guide12}{%
\KMatlaslink{68.12}{72.99}{119.75}{8.17}{plate206}%
\KMatlaslink{462.06}{72.99}{81.82}{8.17}{plate206}%
\KMatlaslink{68.12}{714.63}{70.75}{8.17}{plate213}%
\KMatlaslink{295.79}{714.63}{20.42}{8.17}{plate1}%
\KMatlaslink{490.59}{714.63}{53.28}{8.17}{plate215}%
}
\hypertarget{plate215}{}%
\pdfbookmark[2]{V9. Why finiteness enters compactness}{platebm217}%
\KMatlaspage{17}{guide12}{%
\KMatlaslink{68.12}{72.99}{119.75}{8.17}{plate206}%
\KMatlaslink{462.06}{72.99}{81.82}{8.17}{plate206}%
\KMatlaslink{68.12}{714.63}{70.75}{8.17}{plate214}%
\KMatlaslink{295.79}{714.63}{20.42}{8.17}{plate1}%
\KMatlaslink{490.59}{714.63}{53.28}{8.17}{plate216}%
}
\hypertarget{plate216}{}%
\pdfbookmark[2]{V10. See cycles, boundaries, and classes}{platebm218}%
\KMatlaspage{18}{guide12}{%
\KMatlaslink{68.12}{72.99}{119.75}{8.17}{plate206}%
\KMatlaslink{457.10}{72.99}{86.77}{8.17}{plate206}%
\KMatlaslink{68.12}{714.63}{70.75}{8.17}{plate215}%
\KMatlaslink{295.79}{714.63}{20.42}{8.17}{plate1}%
\KMatlaslink{490.59}{714.63}{53.28}{8.17}{plate217}%
}
\hypertarget{plate217}{}%
\pdfbookmark[2]{V11. An arbitrary cut need not descend}{platebm219}%
\KMatlaspage{1}{guide13}{%
\KMatlaslink{68.12}{72.99}{119.75}{8.17}{plate206}%
\KMatlaslink{457.10}{72.99}{86.77}{8.17}{plate206}%
\KMatlaslink{68.12}{714.63}{70.75}{8.17}{plate216}%
\KMatlaslink{295.79}{714.63}{20.42}{8.17}{plate1}%
\KMatlaslink{490.59}{714.63}{53.28}{8.17}{plate218}%
}
\hypertarget{plate218}{}%
\pdfbookmark[2]{V12. How many starting seeds are necessary?}{platebm220}%
\KMatlaspage{2}{guide13}{%
\KMatlaslink{68.12}{72.99}{119.75}{8.17}{plate206}%
\KMatlaslink{457.10}{72.99}{86.77}{8.17}{plate206}%
\KMatlaslink{68.12}{714.63}{70.75}{8.17}{plate217}%
\KMatlaslink{295.79}{714.63}{20.42}{8.17}{plate1}%
\KMatlaslink{490.59}{714.63}{53.28}{8.17}{plate219}%
}
\hypertarget{plate219}{}%
\pdfbookmark[2]{V13. A transport must work at every depth}{platebm221}%
\KMatlaspage{3}{guide13}{%
\KMatlaslink{68.12}{72.99}{119.75}{8.17}{plate206}%
\KMatlaslink{457.10}{72.99}{86.77}{8.17}{plate206}%
\KMatlaslink{68.12}{714.63}{70.75}{8.17}{plate218}%
\KMatlaslink{295.79}{714.63}{20.42}{8.17}{plate1}%
\KMatlaslink{490.59}{714.63}{53.28}{8.17}{plate220}%
}
\hypertarget{plate220}{}%
\pdfbookmark[2]{V14. Common coefficients, different residues}{platebm222}%
\KMatlaspage{4}{guide13}{%
\KMatlaslink{68.12}{72.99}{119.75}{8.17}{plate206}%
\KMatlaslink{457.10}{72.99}{86.77}{8.17}{plate206}%
\KMatlaslink{68.12}{714.63}{70.75}{8.17}{plate219}%
\KMatlaslink{295.79}{714.63}{20.42}{8.17}{plate1}%
\KMatlaslink{490.59}{714.63}{53.28}{8.17}{plate221}%
}
\hypertarget{plate221}{}%
\pdfbookmark[2]{V15. A finite trace matrix can separate types}{platebm223}%
\KMatlaspage{5}{guide13}{%
\KMatlaslink{68.12}{72.99}{119.75}{8.17}{plate206}%
\KMatlaslink{457.10}{72.99}{86.77}{8.17}{plate206}%
\KMatlaslink{68.12}{714.63}{70.75}{8.17}{plate220}%
\KMatlaslink{295.79}{714.63}{20.42}{8.17}{plate1}%
\KMatlaslink{490.59}{714.63}{53.28}{8.17}{plate222}%
}
\hypertarget{plate222}{}%
\pdfbookmark[2]{V16. A solution is not yet a summand}{platebm224}%
\KMatlaspage{6}{guide13}{%
\KMatlaslink{68.12}{72.99}{119.75}{8.17}{plate206}%
\KMatlaslink{457.10}{72.99}{86.77}{8.17}{plate206}%
\KMatlaslink{68.12}{714.63}{70.75}{8.17}{plate221}%
\KMatlaslink{295.79}{714.63}{20.42}{8.17}{plate1}%
\KMatlaslink{490.59}{714.63}{53.28}{8.17}{plate223}%
}
\hypertarget{plate223}{}%
\pdfbookmark[2]{V17. Separation can consume a digit}{platebm225}%
\KMatlaspage{7}{guide13}{%
\KMatlaslink{68.12}{72.99}{119.75}{8.17}{plate206}%
\KMatlaslink{457.10}{72.99}{86.77}{8.17}{plate206}%
\KMatlaslink{68.12}{714.63}{70.75}{8.17}{plate222}%
\KMatlaslink{295.79}{714.63}{20.42}{8.17}{plate1}%
\KMatlaslink{490.59}{714.63}{53.28}{8.17}{plate224}%
}
\hypertarget{plate224}{}%
\pdfbookmark[2]{V18. Pairwise occupancy can still fail jointly}{platebm226}%
\KMatlaspage{8}{guide13}{%
\KMatlaslink{68.12}{72.99}{119.75}{8.17}{plate206}%
\KMatlaslink{457.10}{72.99}{86.77}{8.17}{plate206}%
\KMatlaslink{68.12}{714.63}{70.75}{8.17}{plate223}%
\KMatlaslink{295.79}{714.63}{20.42}{8.17}{plate1}%
\KMatlaslink{490.59}{714.63}{53.28}{8.17}{plate225}%
}
\hypertarget{plate225}{}%
\pdfbookmark[2]{V19. The hypotheses do real work}{platebm227}%
\KMatlaspage{9}{guide13}{%
\KMatlaslink{68.12}{72.99}{119.75}{8.17}{plate206}%
\KMatlaslink{457.10}{72.99}{86.77}{8.17}{plate206}%
\KMatlaslink{68.12}{714.63}{70.75}{8.17}{plate224}%
\KMatlaslink{295.79}{714.63}{20.42}{8.17}{plate1}%
\KMatlaslink{490.59}{714.63}{53.28}{8.17}{plate226}%
}
\hypertarget{plate226}{}%
\pdfbookmark[2]{V20. A condition must survive the limit}{platebm228}%
\KMatlaspage{10}{guide13}{%
\KMatlaslink{68.12}{72.99}{119.75}{8.17}{plate206}%
\KMatlaslink{457.10}{72.99}{86.77}{8.17}{plate206}%
\KMatlaslink{68.12}{714.63}{70.75}{8.17}{plate225}%
\KMatlaslink{295.79}{714.63}{20.42}{8.17}{plate1}%
\KMatlaslink{490.59}{714.63}{53.28}{8.17}{plate227}%
}
\hypertarget{plate227}{}%
\pdfbookmark[2]{V21. The sign of a norm is arithmetic data}{platebm229}%
\KMatlaspage{11}{guide13}{%
\KMatlaslink{68.12}{72.99}{119.75}{8.17}{plate206}%
\KMatlaslink{457.10}{72.99}{86.77}{8.17}{plate206}%
\KMatlaslink{68.12}{714.63}{70.75}{8.17}{plate226}%
\KMatlaslink{295.79}{714.63}{20.42}{8.17}{plate1}%
\KMatlaslink{490.59}{714.63}{53.28}{8.17}{plate228}%
}
\hypertarget{plate228}{}%
\pdfbookmark[2]{V22. Computing a norm by a determinant}{platebm230}%
\KMatlaspage{12}{guide13}{%
\KMatlaslink{68.12}{72.99}{119.75}{8.17}{plate206}%
\KMatlaslink{457.10}{72.99}{86.77}{8.17}{plate206}%
\KMatlaslink{68.12}{714.63}{70.75}{8.17}{plate227}%
\KMatlaslink{295.79}{714.63}{20.42}{8.17}{plate1}%
\KMatlaslink{490.59}{714.63}{53.28}{8.17}{plate229}%
}
\hypertarget{plate229}{}%
\pdfbookmark[2]{V23. Permutation forces a zero mean}{platebm231}%
\KMatlaspage{13}{guide13}{%
\KMatlaslink{68.12}{72.99}{119.75}{8.17}{plate206}%
\KMatlaslink{457.10}{72.99}{86.77}{8.17}{plate206}%
\KMatlaslink{68.12}{714.63}{70.75}{8.17}{plate228}%
\KMatlaslink{295.79}{714.63}{20.42}{8.17}{plate1}%
\KMatlaslink{490.59}{714.63}{53.28}{8.17}{plate230}%
}
\hypertarget{plate230}{}%
\pdfbookmark[2]{V24. A nontrivial character may still be exceptional}{platebm232}%
\KMatlaspage{14}{guide13}{%
\KMatlaslink{68.12}{72.99}{119.75}{8.17}{plate206}%
\KMatlaslink{457.10}{72.99}{86.77}{8.17}{plate206}%
\KMatlaslink{467.76}{423.52}{19.78}{10.85}{plate229}%
\KMatlaslink{68.12}{714.63}{70.75}{8.17}{plate229}%
\KMatlaslink{295.79}{714.63}{20.42}{8.17}{plate1}%
\KMatlaslink{490.59}{714.63}{53.28}{8.17}{plate231}%
}
\hypertarget{plate231}{}%
\pdfbookmark[2]{V25. Avoid finitely many primes constructively}{platebm233}%
\KMatlaspage{15}{guide13}{%
\KMatlaslink{68.12}{72.99}{119.75}{8.17}{plate206}%
\KMatlaslink{457.10}{72.99}{86.77}{8.17}{plate206}%
\KMatlaslink{68.12}{714.63}{70.75}{8.17}{plate230}%
\KMatlaslink{295.79}{714.63}{20.42}{8.17}{plate1}%
\KMatlaslink{490.59}{714.63}{53.28}{8.17}{plate232}%
}
\hypertarget{plate232}{}%
\pdfbookmark[2]{V26. Cancellation leaves a boundary problem}{platebm234}%
\KMatlaspage{16}{guide13}{%
\KMatlaslink{68.12}{72.99}{119.75}{8.17}{plate206}%
\KMatlaslink{457.10}{72.99}{86.77}{8.17}{plate206}%
\KMatlaslink{68.12}{714.63}{70.75}{8.17}{plate231}%
\KMatlaslink{295.79}{714.63}{20.42}{8.17}{plate1}%
\KMatlaslink{490.59}{714.63}{53.28}{8.17}{plate233}%
}
\hypertarget{plate233}{}%
\pdfbookmark[2]{V27. What a power-saving bound buys analytically}{platebm235}%
\KMatlaspage{17}{guide13}{%
\KMatlaslink{68.12}{72.99}{119.75}{8.17}{plate206}%
\KMatlaslink{457.10}{72.99}{86.77}{8.17}{plate206}%
\KMatlaslink{68.12}{714.63}{70.75}{8.17}{plate232}%
\KMatlaslink{295.79}{714.63}{20.42}{8.17}{plate1}%
\KMatlaslink{490.59}{714.63}{53.28}{8.17}{plate234}%
}
\hypertarget{plate234}{}%
\pdfbookmark[2]{V28. Finite splitting data are not a density theorem}{platebm236}%
\KMatlaspage{18}{guide13}{%
\KMatlaslink{68.12}{72.99}{119.75}{8.17}{plate206}%
\KMatlaslink{457.10}{72.99}{86.77}{8.17}{plate206}%
\KMatlaslink{233.70}{434.22}{19.08}{10.79}{plate221}%
\KMatlaslink{68.12}{714.63}{70.75}{8.17}{plate233}%
\KMatlaslink{295.79}{714.63}{20.42}{8.17}{plate1}%
\KMatlaslink{490.59}{714.63}{53.28}{8.17}{plate235}%
}
\hypertarget{plate235}{}%
\pdfbookmark[2]{V29. Changing coefficients changes the problem}{platebm237}%
\KMatlaspage{1}{guide14}{%
\KMatlaslink{68.12}{72.99}{119.75}{8.17}{plate206}%
\KMatlaslink{457.10}{72.99}{86.77}{8.17}{plate206}%
\KMatlaslink{286.39}{508.53}{14.32}{10.79}{plate214}%
\KMatlaslink{68.12}{714.63}{70.75}{8.17}{plate234}%
\KMatlaslink{295.79}{714.63}{20.42}{8.17}{plate1}%
\KMatlaslink{490.59}{714.63}{53.28}{8.17}{plate236}%
}
\hypertarget{plate236}{}%
\pdfbookmark[2]{V30. Read the evidence at its actual scope}{platebm238}%
\KMatlaspage{2}{guide14}{%
\KMatlaslink{68.12}{72.99}{119.75}{8.17}{plate206}%
\KMatlaslink{457.10}{72.99}{86.77}{8.17}{plate206}%
\KMatlaslink{68.12}{714.63}{70.75}{8.17}{plate235}%
\KMatlaslink{295.79}{714.63}{20.42}{8.17}{plate1}%
\KMatlaslink{498.43}{714.63}{45.44}{8.17}{plate1}%
}
\hypertarget{plate237}{}%
\pdfbookmark[1]{Chapter 26. Tame and wild packet geometry}{platebm239}%
\pdfbookmark[2]{Visual atlas}{platebm240}%
\KMatlaspage{3}{guide14}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{230.97}{48.77}{150.05}{7.48}{work26}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{68.12}{163.15}{152.73}{13.95}{plate239}%
\KMatlaslink{521.96}{163.15}{21.92}{13.95}{plate239}%
\KMatlaslink{68.12}{183.08}{190.48}{13.95}{plate240}%
\KMatlaslink{521.96}{183.08}{21.92}{13.95}{plate240}%
\KMatlaslink{68.12}{203.00}{196.21}{13.95}{plate241}%
\KMatlaslink{521.96}{203.00}{21.92}{13.95}{plate241}%
\KMatlaslink{68.12}{222.93}{166.02}{13.95}{plate242}%
\KMatlaslink{521.96}{222.93}{21.92}{13.95}{plate242}%
\KMatlaslink{68.12}{242.85}{173.71}{13.95}{plate243}%
\KMatlaslink{521.96}{242.85}{21.92}{13.95}{plate243}%
\KMatlaslink{68.12}{262.78}{228.17}{13.95}{plate244}%
\KMatlaslink{521.96}{262.78}{21.92}{13.95}{plate244}%
\KMatlaslink{68.12}{282.70}{230.36}{13.95}{plate245}%
\KMatlaslink{521.96}{282.70}{21.92}{13.95}{plate245}%
\KMatlaslink{68.12}{302.63}{218.02}{13.95}{plate246}%
\KMatlaslink{521.96}{302.63}{21.92}{13.95}{plate246}%
\KMatlaslink{68.12}{322.55}{250.62}{13.95}{plate247}%
\KMatlaslink{521.96}{322.55}{21.92}{13.95}{plate247}%
\KMatlaslink{68.12}{342.48}{187.24}{13.95}{plate248}%
\KMatlaslink{521.96}{342.48}{21.92}{13.95}{plate248}%
\KMatlaslink{68.12}{362.40}{187.84}{13.95}{plate249}%
\KMatlaslink{521.96}{362.40}{21.92}{13.95}{plate249}%
\KMatlaslink{68.12}{382.33}{268.71}{13.95}{plate250}%
\KMatlaslink{521.96}{382.33}{21.92}{13.95}{plate250}%
\KMatlaslink{68.12}{402.26}{188.29}{13.95}{plate251}%
\KMatlaslink{521.96}{402.26}{21.92}{13.95}{plate251}%
\KMatlaslink{68.12}{422.18}{239.27}{13.95}{plate252}%
\KMatlaslink{521.96}{422.18}{21.92}{13.95}{plate252}%
\KMatlaslink{68.12}{442.11}{234.21}{13.95}{plate253}%
\KMatlaslink{521.96}{442.11}{21.92}{13.95}{plate253}%
\KMatlaslink{68.12}{462.03}{251.03}{13.95}{plate254}%
\KMatlaslink{521.96}{462.03}{21.92}{13.95}{plate254}%
\KMatlaslink{68.12}{481.96}{245.14}{13.95}{plate255}%
\KMatlaslink{521.96}{481.96}{21.92}{13.95}{plate255}%
\KMatlaslink{68.12}{501.88}{214.81}{13.95}{plate256}%
\KMatlaslink{521.96}{501.88}{21.92}{13.95}{plate256}%
\KMatlaslink{68.12}{521.81}{238.96}{13.95}{plate257}%
\KMatlaslink{521.96}{521.81}{21.92}{13.95}{plate257}%
\KMatlaslink{68.12}{541.73}{178.33}{13.95}{plate258}%
\KMatlaslink{521.96}{541.73}{21.92}{13.95}{plate258}%
\KMatlaslink{68.12}{561.66}{202.41}{13.95}{plate259}%
\KMatlaslink{521.96}{561.66}{21.92}{13.95}{plate259}%
\KMatlaslink{68.12}{581.58}{224.88}{13.95}{plate260}%
\KMatlaslink{521.96}{581.58}{21.92}{13.95}{plate260}%
\KMatlaslink{68.12}{601.51}{209.66}{13.95}{plate261}%
\KMatlaslink{521.96}{601.51}{21.92}{13.95}{plate261}%
\KMatlaslink{78.09}{703.67}{136.94}{8.17}{plate238}%
}
\hypertarget{plate238}{}%
\KMatlaspage{4}{guide14}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{230.97}{48.77}{150.05}{7.48}{plate237}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{68.12}{163.15}{221.56}{13.95}{plate262}%
\KMatlaslink{521.96}{163.15}{21.92}{13.95}{plate262}%
\KMatlaslink{68.12}{183.08}{228.67}{13.95}{plate263}%
\KMatlaslink{521.96}{183.08}{21.92}{13.95}{plate263}%
\KMatlaslink{68.12}{203.00}{185.47}{13.95}{plate264}%
\KMatlaslink{521.96}{203.00}{21.92}{13.95}{plate264}%
\KMatlaslink{68.12}{222.93}{171.97}{13.95}{plate265}%
\KMatlaslink{521.96}{222.93}{21.92}{13.95}{plate265}%
\KMatlaslink{68.12}{242.85}{222.77}{13.95}{plate266}%
\KMatlaslink{521.96}{242.85}{21.92}{13.95}{plate266}%
\KMatlaslink{68.12}{262.78}{224.68}{13.95}{plate267}%
\KMatlaslink{521.96}{262.78}{21.92}{13.95}{plate267}%
\KMatlaslink{68.12}{282.70}{245.02}{13.95}{plate268}%
\KMatlaslink{521.96}{282.70}{21.92}{13.95}{plate268}%
\KMatlaslink{68.12}{302.63}{224.13}{13.95}{plate269}%
\KMatlaslink{521.96}{302.63}{21.92}{13.95}{plate269}%
\KMatlaslink{68.12}{322.55}{221.47}{13.95}{plate270}%
\KMatlaslink{521.96}{322.55}{21.92}{13.95}{plate270}%
\KMatlaslink{68.12}{342.48}{210.16}{13.95}{plate271}%
\KMatlaslink{521.96}{342.48}{21.92}{13.95}{plate271}%
\KMatlaslink{68.12}{362.40}{283.10}{13.95}{plate272}%
\KMatlaslink{521.96}{362.40}{21.92}{13.95}{plate272}%
\KMatlaslink{68.12}{382.33}{250.95}{13.95}{plate273}%
\KMatlaslink{521.96}{382.33}{21.92}{13.95}{plate273}%
\KMatlaslink{68.12}{402.26}{215.86}{13.95}{plate274}%
\KMatlaslink{521.96}{402.26}{21.92}{13.95}{plate274}%
\KMatlaslink{68.12}{422.18}{239.27}{13.95}{plate275}%
\KMatlaslink{521.96}{422.18}{21.92}{13.95}{plate275}%
\KMatlaslink{68.12}{442.11}{275.16}{13.95}{plate276}%
\KMatlaslink{521.96}{442.11}{21.92}{13.95}{plate276}%
\KMatlaslink{68.12}{462.03}{219.23}{13.95}{plate277}%
\KMatlaslink{521.96}{462.03}{21.92}{13.95}{plate277}%
\KMatlaslink{68.12}{481.96}{254.46}{13.95}{plate278}%
\KMatlaslink{521.96}{481.96}{21.92}{13.95}{plate278}%
\KMatlaslink{68.12}{501.88}{265.10}{13.95}{plate279}%
\KMatlaslink{521.96}{501.88}{21.92}{13.95}{plate279}%
\KMatlaslink{68.12}{521.81}{251.64}{13.95}{plate280}%
\KMatlaslink{521.96}{521.81}{21.92}{13.95}{plate280}%
\KMatlaslink{68.12}{541.73}{248.15}{13.95}{plate281}%
\KMatlaslink{521.96}{541.73}{21.92}{13.95}{plate281}%
\KMatlaslink{68.12}{561.66}{206.81}{13.95}{plate282}%
\KMatlaslink{521.96}{561.66}{21.92}{13.95}{plate282}%
\KMatlaslink{68.12}{581.58}{210.79}{13.95}{plate283}%
\KMatlaslink{521.96}{581.58}{21.92}{13.95}{plate283}%
\KMatlaslink{68.12}{601.51}{230.88}{13.95}{plate284}%
\KMatlaslink{521.96}{601.51}{21.92}{13.95}{plate284}%
\KMatlaslink{68.12}{621.43}{222.55}{13.95}{plate285}%
\KMatlaslink{521.96}{621.43}{21.92}{13.95}{plate285}%
\KMatlaslink{78.09}{703.67}{166.59}{9.91}{plate237}%
}
\hypertarget{plate239}{}%
\pdfbookmark[3]{Finite packets and comparison}{platebm241}%
\pdfbookmark[4]{V1. Three mathematical objects}{platebm242}%
\KMatlaspage{5}{guide14}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{230.97}{48.77}{150.05}{7.48}{plate237}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate237}%
}
\hypertarget{plate240}{}%
\pdfbookmark[4]{V2. Monodromy is a finite transfer chain}{platebm243}%
\KMatlaspage{6}{guide14}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{230.97}{48.77}{150.05}{7.48}{plate237}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate237}%
}
\hypertarget{plate241}{}%
\pdfbookmark[4]{V3. Fourier projectors isolate tame inertia}{platebm244}%
\KMatlaspage{7}{guide14}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{230.97}{48.77}{150.05}{7.48}{plate237}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate237}%
}
\hypertarget{plate242}{}%
\pdfbookmark[4]{V4. One orbit gives one tame atom}{platebm245}%
\KMatlaspage{8}{guide14}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{230.97}{48.77}{150.05}{7.48}{plate237}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate237}%
}
\hypertarget{plate243}{}%
\pdfbookmark[4]{V5. Regular orbits have exact counts}{platebm246}%
\KMatlaspage{9}{guide14}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{230.97}{48.77}{150.05}{7.48}{plate237}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate237}%
}
\hypertarget{plate244}{}%
\pdfbookmark[4]{V6. A primitive projector selects a cuspidal block}{platebm247}%
\KMatlaspage{10}{guide14}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{230.97}{48.77}{150.05}{7.48}{plate237}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate237}%
}
\hypertarget{plate245}{}%
\pdfbookmark[4]{V7. Tensor refinement is a diagonal orbit problem}{platebm248}%
\KMatlaspage{11}{guide14}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{230.97}{48.77}{150.05}{7.48}{plate237}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate237}%
}
\hypertarget{plate246}{}%
\pdfbookmark[4]{V8. Exponent coordinates test inertia triviality}{platebm249}%
\KMatlaspage{12}{guide14}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{230.97}{48.77}{150.05}{7.48}{plate237}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate237}%
}
\hypertarget{plate247}{}%
\pdfbookmark[4]{V9. The closing scalar carries noncompact information}{platebm250}%
\KMatlaspage{13}{guide14}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{230.97}{48.77}{150.05}{7.48}{plate237}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate237}%
}
\hypertarget{plate248}{}%
\pdfbookmark[4]{V10. Local polynomials and fixed vectors}{platebm251}%
\KMatlaspage{14}{guide14}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{230.97}{48.77}{150.05}{7.48}{plate237}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate237}%
}
\hypertarget{plate249}{}%
\pdfbookmark[4]{V11. Finite Gauss phases are unit scalars}{platebm252}%
\KMatlaspage{15}{guide14}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{230.97}{48.77}{150.05}{7.48}{plate237}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate237}%
}
\hypertarget{plate250}{}%
\pdfbookmark[4]{V12. Translations and multipliers create Heisenberg packets}{platebm253}%
\KMatlaspage{16}{guide14}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{230.97}{48.77}{150.05}{7.48}{plate237}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate237}%
}
\hypertarget{plate251}{}%
\pdfbookmark[4]{V13. An isotropic average selects one line}{platebm254}%
\KMatlaspage{17}{guide14}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{230.97}{48.77}{150.05}{7.48}{plate237}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate237}%
}
\hypertarget{plate252}{}%
\pdfbookmark[4]{V14. Projective choices leave a commutator invariant}{platebm255}%
\KMatlaspage{18}{guide14}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{230.97}{48.77}{150.05}{7.48}{plate237}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate237}%
}
\hypertarget{plate253}{}%
\pdfbookmark[4]{V15. Clifford multiplicity is the correct action space}{platebm256}%
\KMatlaspage{1}{guide15}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{230.97}{48.77}{150.05}{7.48}{plate237}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate237}%
}
\hypertarget{plate254}{}%
\pdfbookmark[4]{V16. The type-side quotient is an actual group quotient}{platebm257}%
\KMatlaspage{2}{guide15}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{230.97}{48.77}{150.05}{7.48}{plate237}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate237}%
}
\hypertarget{plate255}{}%
\pdfbookmark[4]{V17. A supplied bridge reduces comparison to a scalar}{platebm258}%
\KMatlaspage{3}{guide15}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{230.97}{48.77}{150.05}{7.48}{plate237}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate237}%
}
\hypertarget{plate256}{}%
\pdfbookmark[4]{V18. Odd phases have a determinant certificate}{platebm259}%
\KMatlaspage{4}{guide15}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{230.97}{48.77}{150.05}{7.48}{plate237}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate237}%
}
\hypertarget{plate257}{}%
\pdfbookmark[4]{V19. Two dyadic refinements can have opposite signs}{platebm260}%
\KMatlaspage{5}{guide15}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{230.97}{48.77}{150.05}{7.48}{plate237}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate237}%
}
\hypertarget{plate258}{}%
\pdfbookmark[4]{V20. Refinements form an affine family}{platebm261}%
\KMatlaspage{6}{guide15}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{230.97}{48.77}{150.05}{7.48}{plate237}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate237}%
}
\hypertarget{plate259}{}%
\pdfbookmark[4]{V21. A spanning tree fixes the vertex gauges}{platebm262}%
\KMatlaspage{7}{guide15}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{230.97}{48.77}{150.05}{7.48}{plate237}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate237}%
}
\hypertarget{plate260}{}%
\pdfbookmark[4]{V22. Cycle defects measure edge residuals exactly}{platebm263}%
\KMatlaspage{8}{guide15}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{230.97}{48.77}{150.05}{7.48}{plate237}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate237}%
}
\hypertarget{plate261}{}%
\pdfbookmark[4]{V23. Orthogonal breaks become tensor factors}{platebm264}%
\KMatlaspage{9}{guide15}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{230.97}{48.77}{150.05}{7.48}{plate237}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate237}%
}
\hypertarget{plate262}{}%
\pdfbookmark[3]{Arithmetic realization}{platebm265}%
\pdfbookmark[4]{V24. A recursive matrix gives a literal parameter}{platebm266}%
\KMatlaspage{10}{guide15}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{230.97}{48.77}{150.05}{7.48}{plate237}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate238}%
}
\hypertarget{plate263}{}%
\pdfbookmark[4]{V25. The approximation degrees and critical levels}{platebm267}%
\KMatlaspage{11}{guide15}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{230.97}{48.77}{150.05}{7.48}{plate237}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate238}%
}
\hypertarget{plate264}{}%
\pdfbookmark[4]{V26. Odd towers retain native trace zero}{platebm268}%
\KMatlaspage{12}{guide15}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{230.97}{48.77}{150.05}{7.48}{plate237}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate238}%
}
\hypertarget{plate265}{}%
\pdfbookmark[4]{V27. Dyadic trace one is deep enough}{platebm269}%
\KMatlaspage{13}{guide15}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{230.97}{48.77}{150.05}{7.48}{plate237}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate238}%
}
\hypertarget{plate266}{}%
\pdfbookmark[4]{V28. Native trace and ambient trace are different}{platebm270}%
\KMatlaspage{14}{guide15}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{230.97}{48.77}{150.05}{7.48}{plate237}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate238}%
}
\hypertarget{plate267}{}%
\pdfbookmark[4]{V29. Full characters require shallow compatibility}{platebm271}%
\KMatlaspage{15}{guide15}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{230.97}{48.77}{150.05}{7.48}{plate237}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate238}%
}
\hypertarget{plate268}{}%
\pdfbookmark[4]{V30. The same arithmetic candidate has exact profiles}{platebm272}%
\KMatlaspage{16}{guide15}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{230.97}{48.77}{150.05}{7.48}{plate237}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate238}%
}
\hypertarget{plate269}{}%
\pdfbookmark[4]{V31. Dyadic capacity has two distinct dimensions}{platebm273}%
\KMatlaspage{17}{guide15}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{230.97}{48.77}{150.05}{7.48}{plate237}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate238}%
}
\hypertarget{plate270}{}%
\pdfbookmark[4]{V32. A sector can retain the whole source packet}{platebm274}%
\KMatlaspage{18}{guide15}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{230.97}{48.77}{150.05}{7.48}{plate237}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate238}%
}
\hypertarget{plate271}{}%
\pdfbookmark[4]{V33. Retain the whole marked finite extension}{platebm275}%
\KMatlaspage{1}{guide16}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{230.97}{48.77}{150.05}{7.48}{plate237}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate238}%
}
\hypertarget{plate272}{}%
\pdfbookmark[4]{V34. A native quadratic marking adds an embedding condition}{platebm276}%
\KMatlaspage{2}{guide16}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{230.97}{48.77}{150.05}{7.48}{plate237}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate238}%
}
\hypertarget{plate273}{}%
\pdfbookmark[4]{V35. Low-rank repair enlarges an actual compact group}{platebm277}%
\KMatlaspage{3}{guide16}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{230.97}{48.77}{150.05}{7.48}{plate237}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate238}%
}
\hypertarget{plate274}{}%
\pdfbookmark[4]{V36. Rank four gains a four-dimensional carrier}{platebm278}%
\KMatlaspage{4}{guide16}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{230.97}{48.77}{150.05}{7.48}{plate237}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate238}%
}
\hypertarget{plate275}{}%
\pdfbookmark[4]{V37. Induction in stages recovers the same candidate}{platebm279}%
\KMatlaspage{5}{guide16}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{230.97}{48.77}{150.05}{7.48}{plate237}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate238}%
}
\hypertarget{plate276}{}%
\pdfbookmark[4]{V38. Compact recovery must remember the noncompact root}{platebm280}%
\KMatlaspage{6}{guide16}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{230.97}{48.77}{150.05}{7.48}{plate237}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate238}%
}
\hypertarget{plate277}{}%
\pdfbookmark[4]{V39. Central completion is a construction choice}{platebm281}%
\KMatlaspage{7}{guide16}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{230.97}{48.77}{150.05}{7.48}{plate237}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate238}%
}
\hypertarget{plate278}{}%
\pdfbookmark[4]{V40. Why nontrivial stabilizer actions need another step}{platebm282}%
\KMatlaspage{8}{guide16}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{230.97}{48.77}{150.05}{7.48}{plate237}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate238}%
}
\hypertarget{plate279}{}%
\pdfbookmark[4]{V41. Genuine scalar phases can descend from a finite cover}{platebm283}%
\KMatlaspage{9}{guide16}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{230.97}{48.77}{150.05}{7.48}{plate237}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate238}%
}
\hypertarget{plate280}{}%
\pdfbookmark[4]{V42. Numerical matching does not construct realization}{platebm284}%
\KMatlaspage{10}{guide16}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{230.97}{48.77}{150.05}{7.48}{plate237}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate238}%
}
\hypertarget{plate281}{}%
\pdfbookmark[4]{V43. Conjecture 66 isolates the missing existence claim}{platebm285}%
\KMatlaspage{11}{guide16}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{230.97}{48.77}{150.05}{7.48}{plate237}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate238}%
}
\hypertarget{plate282}{}%
\pdfbookmark[4]{V44. H5 compares this same actual candidate}{platebm286}%
\KMatlaspage{12}{guide16}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{230.97}{48.77}{150.05}{7.48}{plate237}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate238}%
}
\hypertarget{plate283}{}%
\pdfbookmark[4]{V45. What the restricted realizations establish}{platebm287}%
\KMatlaspage{13}{guide16}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{230.97}{48.77}{150.05}{7.48}{plate237}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate238}%
}
\hypertarget{plate284}{}%
\pdfbookmark[4]{V46. Exact computation checks a bounded identity}{platebm288}%
\KMatlaspage{14}{guide16}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{230.97}{48.77}{150.05}{7.48}{plate237}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate238}%
}
\hypertarget{plate285}{}%
\pdfbookmark[4]{V47. Where the complete arguments are retained}{platebm289}%
\KMatlaspage{15}{guide16}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{230.97}{48.77}{150.05}{7.48}{plate237}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate238}%
}
\hypertarget{plate286}{}%
\pdfbookmark[1]{Chapter 27. Patching support and Hecke packets}{platebm290}%
\pdfbookmark[2]{Visual atlas}{platebm291}%
\KMatlaspage{16}{guide16}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{221.66}{48.77}{168.68}{7.48}{work27}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{68.12}{163.15}{109.53}{13.95}{plate287}%
\KMatlaslink{521.96}{163.15}{21.92}{13.95}{plate287}%
\KMatlaslink{68.12}{181.48}{130.07}{13.95}{plate288}%
\KMatlaslink{521.96}{181.48}{21.92}{13.95}{plate288}%
\KMatlaslink{68.12}{199.81}{181.73}{13.95}{plate289}%
\KMatlaslink{521.96}{199.81}{21.92}{13.95}{plate289}%
\KMatlaslink{68.12}{218.15}{175.23}{13.95}{plate290}%
\KMatlaslink{521.96}{218.15}{21.92}{13.95}{plate290}%
\KMatlaslink{68.12}{236.48}{181.90}{13.95}{plate291}%
\KMatlaslink{521.96}{236.48}{21.92}{13.95}{plate291}%
\KMatlaslink{68.12}{254.81}{180.82}{13.95}{plate292}%
\KMatlaslink{521.96}{254.81}{21.92}{13.95}{plate292}%
\KMatlaslink{68.12}{273.14}{209.57}{13.95}{plate293}%
\KMatlaslink{521.96}{273.14}{21.92}{13.95}{plate293}%
\KMatlaslink{68.12}{291.47}{190.01}{13.95}{plate294}%
\KMatlaslink{521.96}{291.47}{21.92}{13.95}{plate294}%
\KMatlaslink{68.12}{309.80}{171.03}{13.95}{plate295}%
\KMatlaslink{521.96}{309.80}{21.92}{13.95}{plate295}%
\KMatlaslink{68.12}{328.13}{182.23}{13.95}{plate296}%
\KMatlaslink{521.96}{328.13}{21.92}{13.95}{plate296}%
\KMatlaslink{68.12}{346.46}{209.27}{13.95}{plate297}%
\KMatlaslink{521.96}{346.46}{21.92}{13.95}{plate297}%
\KMatlaslink{68.12}{364.80}{210.18}{13.95}{plate298}%
\KMatlaslink{521.96}{364.80}{21.92}{13.95}{plate298}%
\KMatlaslink{68.12}{383.13}{188.79}{13.95}{plate299}%
\KMatlaslink{521.96}{383.13}{21.92}{13.95}{plate299}%
\KMatlaslink{68.12}{401.46}{180.24}{13.95}{plate300}%
\KMatlaslink{521.96}{401.46}{21.92}{13.95}{plate300}%
\KMatlaslink{68.12}{419.79}{189.84}{13.95}{plate301}%
\KMatlaslink{521.96}{419.79}{21.92}{13.95}{plate301}%
\KMatlaslink{68.12}{438.12}{192.56}{13.95}{plate302}%
\KMatlaslink{521.96}{438.12}{21.92}{13.95}{plate302}%
\KMatlaslink{68.12}{456.45}{173.32}{13.95}{plate303}%
\KMatlaslink{521.96}{456.45}{21.92}{13.95}{plate303}%
\KMatlaslink{68.12}{474.78}{221.00}{13.95}{plate304}%
\KMatlaslink{521.96}{474.78}{21.92}{13.95}{plate304}%
\KMatlaslink{68.12}{493.11}{160.40}{13.95}{plate305}%
\KMatlaslink{521.96}{493.11}{21.92}{13.95}{plate305}%
\KMatlaslink{68.12}{511.45}{157.91}{13.95}{plate306}%
\KMatlaslink{521.96}{511.45}{21.92}{13.95}{plate306}%
\KMatlaslink{68.12}{529.78}{164.36}{13.95}{plate307}%
\KMatlaslink{521.96}{529.78}{21.92}{13.95}{plate307}%
\KMatlaslink{68.12}{548.11}{163.66}{13.95}{plate308}%
\KMatlaslink{521.96}{548.11}{21.92}{13.95}{plate308}%
\KMatlaslink{68.12}{566.44}{160.70}{13.95}{plate309}%
\KMatlaslink{521.96}{566.44}{21.92}{13.95}{plate309}%
\KMatlaslink{68.12}{584.77}{176.56}{13.95}{plate310}%
\KMatlaslink{521.96}{584.77}{21.92}{13.95}{plate310}%
\KMatlaslink{68.12}{603.10}{177.06}{13.95}{plate311}%
\KMatlaslink{521.96}{603.10}{21.92}{13.95}{plate311}%
\KMatlaslink{68.12}{621.43}{162.22}{13.95}{plate312}%
\KMatlaslink{521.96}{621.43}{21.92}{13.95}{plate312}%
\KMatlaslink{68.12}{639.76}{148.17}{13.95}{plate313}%
\KMatlaslink{521.96}{639.76}{21.92}{13.95}{plate313}%
}
\hypertarget{plate287}{}%
\pdfbookmark[3]{Patching, support and occupancy}{platebm292}%
\pdfbookmark[4]{V1. Seeing the objects}{platebm293}%
\KMatlaspage{17}{guide16}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{221.66}{48.77}{168.68}{7.48}{plate286}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate286}%
\KMatlaslink{470.82}{339.69}{15.07}{15.83}{plate289}%
\KMatlaslink{489.13}{339.69}{15.07}{15.83}{plate291}%
\KMatlaslink{470.82}{366.10}{15.07}{15.83}{plate292}%
\KMatlaslink{489.13}{366.10}{15.07}{15.83}{plate294}%
\KMatlaslink{470.82}{392.52}{20.30}{15.83}{plate298}%
\KMatlaslink{494.36}{392.52}{20.30}{15.83}{plate300}%
\KMatlaslink{191.57}{489.19}{15.33}{11.23}{plate288}%
\KMatlaslink{506.76}{489.19}{15.33}{11.23}{plate289}%
\KMatlaslink{151.07}{501.76}{15.33}{11.23}{plate292}%
\KMatlaslink{210.93}{501.76}{15.33}{11.23}{plate295}%
\KMatlaslink{229.60}{501.76}{20.66}{11.23}{plate297}%
\KMatlaslink{107.11}{514.34}{20.67}{11.23}{plate301}%
\KMatlaslink{131.12}{514.34}{20.67}{11.23}{plate302}%
\KMatlaslink{140.27}{526.92}{20.30}{11.23}{plate303}%
}
\hypertarget{plate288}{}%
\pdfbookmark[4]{V2. An atlas of the objects}{platebm294}%
\KMatlaspage{18}{guide16}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{221.66}{48.77}{168.68}{7.48}{plate286}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate286}%
}
\hypertarget{plate289}{}%
\pdfbookmark[4]{V3. Local conditions remove directions}{platebm295}%
\KMatlaspage{1}{guide17}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{221.66}{48.77}{168.68}{7.48}{plate286}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate286}%
}
\hypertarget{plate290}{}%
\pdfbookmark[4]{V4. A point is a test of the equations}{platebm296}%
\KMatlaspage{2}{guide17}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{221.66}{48.77}{168.68}{7.48}{plate286}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate286}%
}
\hypertarget{plate291}{}%
\pdfbookmark[4]{V5. Completion retains every precision}{platebm297}%
\KMatlaspage{3}{guide17}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{221.66}{48.77}{168.68}{7.48}{plate286}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate286}%
}
\hypertarget{plate292}{}%
\pdfbookmark[4]{V6. A matrix becomes a support locus}{platebm298}%
\KMatlaspage{4}{guide17}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{221.66}{48.77}{168.68}{7.48}{plate286}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate286}%
}
\hypertarget{plate293}{}%
\pdfbookmark[4]{V7. The same support can hide more algebra}{platebm299}%
\KMatlaspage{5}{guide17}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{221.66}{48.77}{168.68}{7.48}{plate286}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate286}%
\KMatlaslink{331.27}{562.20}{15.07}{9.20}{plate289}%
}
\hypertarget{plate294}{}%
\pdfbookmark[4]{V8. Base change is an algebraic pullback}{platebm300}%
\KMatlaspage{6}{guide17}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{221.66}{48.77}{168.68}{7.48}{plate286}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate286}%
}
\hypertarget{plate295}{}%
\pdfbookmark[4]{V9. A branch is not an Artin packet}{platebm301}%
\KMatlaspage{7}{guide17}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{221.66}{48.77}{168.68}{7.48}{plate286}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate286}%
\KMatlaslink{224.40}{602.06}{20.30}{11.23}{plate298}%
}
\hypertarget{plate296}{}%
\pdfbookmark[4]{V10. Free over what? Supported where?}{platebm302}%
\KMatlaspage{8}{guide17}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{221.66}{48.77}{168.68}{7.48}{plate286}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate286}%
}
\hypertarget{plate297}{}%
\pdfbookmark[4]{V11. A vanishing differential changes the fiber}{platebm303}%
\KMatlaspage{9}{guide17}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{221.66}{48.77}{168.68}{7.48}{plate286}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate286}%
}
\hypertarget{plate298}{}%
\pdfbookmark[4]{V12. A packet contains an entire Jordan chain}{platebm304}%
\KMatlaspage{10}{guide17}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{221.66}{48.77}{168.68}{7.48}{plate286}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate286}%
}
\hypertarget{plate299}{}%
\pdfbookmark[4]{V13. A possible packet can still be empty}{platebm305}%
\KMatlaspage{11}{guide17}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{221.66}{48.77}{168.68}{7.48}{plate286}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate286}%
\KMatlaslink{248.17}{154.87}{20.30}{11.64}{plate298}%
}
\hypertarget{plate300}{}%
\pdfbookmark[4]{V14. At two, division is the obstruction}{platebm306}%
\KMatlaspage{12}{guide17}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{221.66}{48.77}{168.68}{7.48}{plate286}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate286}%
}
\hypertarget{plate301}{}%
\pdfbookmark[4]{V15. Nonzero at every level is not enough}{platebm307}%
\KMatlaspage{13}{guide17}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{221.66}{48.77}{168.68}{7.48}{plate286}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate286}%
}
\hypertarget{plate302}{}%
\pdfbookmark[4]{V16. Finite dimension prevents tail escape}{platebm308}%
\KMatlaspage{14}{guide17}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{221.66}{48.77}{168.68}{7.48}{plate286}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate286}%
}
\hypertarget{plate303}{}%
\pdfbookmark[4]{V17. Where the arithmetic still enters}{platebm309}%
\KMatlaspage{15}{guide17}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{221.66}{48.77}{168.68}{7.48}{plate286}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate286}%
}
\hypertarget{plate304}{}%
\pdfbookmark[4]{V18. Return to the proofs with a concrete object}{platebm310}%
\KMatlaspage{16}{guide17}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{221.66}{48.77}{168.68}{7.48}{plate286}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate286}%
\KMatlaslink{428.78}{398.86}{20.66}{11.34}{plate296}%
\KMatlaslink{382.66}{427.29}{15.33}{13.12}{plate293}%
\KMatlaslink{419.27}{456.93}{20.66}{12.54}{plate301}%
\KMatlaslink{82.60}{587.24}{20.21}{12.45}{plate305}%
\KMatlaslink{106.02}{587.24}{20.21}{12.45}{plate311}%
\KMatlaslink{366.66}{587.24}{20.21}{12.45}{plate312}%
}
\hypertarget{plate305}{}%
\pdfbookmark[4]{V19. Complete the actual topology}{platebm311}%
\KMatlaspage{17}{guide17}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{221.66}{48.77}{168.68}{7.48}{plate286}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate286}%
\KMatlaslink{82.65}{444.76}{15.07}{11.23}{plate291}%
}
\hypertarget{plate306}{}%
\pdfbookmark[4]{V20. A finite adequacy calculation}{platebm312}%
\KMatlaspage{18}{guide17}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{221.66}{48.77}{168.68}{7.48}{plate286}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate286}%
}
\hypertarget{plate307}{}%
\pdfbookmark[4]{V21. Augmentation in two variables}{platebm313}%
\KMatlaspage{1}{guide18}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{221.66}{48.77}{168.68}{7.48}{plate286}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate286}%
}
\hypertarget{plate308}{}%
\pdfbookmark[4]{V22. A finite forest selects a branch}{platebm314}%
\KMatlaspage{2}{guide18}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{221.66}{48.77}{168.68}{7.48}{plate286}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate286}%
\KMatlaslink{188.79}{554.46}{19.93}{11.23}{plate301}%
}
\hypertarget{plate309}{}%
\pdfbookmark[4]{V23. Classes are not matrix frames}{platebm315}%
\KMatlaspage{3}{guide18}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{221.66}{48.77}{168.68}{7.48}{plate286}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate286}%
}
\hypertarget{plate310}{}%
\pdfbookmark[4]{V24. Equations survive every precision}{platebm316}%
\KMatlaspage{4}{guide18}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{221.66}{48.77}{168.68}{7.48}{plate286}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate286}%
\KMatlaslink{496.42}{252.62}{20.30}{11.23}{plate309}%
\KMatlaslink{67.73}{598.70}{20.30}{11.23}{plate305}%
}
\hypertarget{plate311}{}%
\pdfbookmark[4]{V25. Recover multiplicities from traces}{platebm317}%
\KMatlaspage{5}{guide18}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{221.66}{48.77}{168.68}{7.48}{plate286}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate286}%
\KMatlaslink{522.42}{655.59}{20.04}{11.23}{plate300}%
}
\hypertarget{plate312}{}%
\pdfbookmark[4]{V26. Read the exact claim contract}{platebm318}%
\KMatlaspage{6}{guide18}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{221.66}{48.77}{168.68}{7.48}{plate286}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate286}%
}
\hypertarget{plate313}{}%
\pdfbookmark[4]{V27. How to assess the evidence}{platebm319}%
\KMatlaspage{7}{guide18}{%
\KMatlaslink{68.12}{48.77}{78.60}{7.48}{kmcontents}%
\KMatlaslink{221.66}{48.77}{168.68}{7.48}{plate286}%
\KMatlaslink{524.95}{49.12}{18.93}{7.13}{plate1}%
\KMatlaslink{488.45}{72.32}{55.71}{11.08}{plate286}%
}
\endgroup